\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{textalpha}
\usepackage{amsmath,amssymb}
\usepackage[nointegrals]{wasysym}
\usepackage{etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,trimclip,adjustbox,pdflscape}
\usepackage{tikz}\usetikzlibrary{decorations.pathreplacing}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage,lastpage]{zref}
\usepackage{multicol}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{glyphsource}
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}\definecolor{Faint}{HTML}{8A9AA3}
\newcommand{\Pre}{Battani-}
\hypersetup{pdflinkmargin=0pt,pdftitle={al-Battānī, al-Zīj al-Ṣābiʾ. Opus astronomicum, edited and translated by C. A. Nallino},
 pdfsubject={Arabic text and Nallino's Latin translation, commentary, tables, glossary and indexes, with an English translation. Generated under the coordination of Floris Alderliefste.},
 pdfauthor={al-Battānī; edited by Carlo Alfonso Nallino},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15

\makeatletter
\newcommand{\Uni}[2]{\ifmmode\text{\Real{#1}{#2}}\else\Real{#1}{#2}\fi}
\newcommand{\Real}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\newcommand{\DotB}[1]{\setbox0\hbox{#1}\rlap{\hbox to\wd0{\hss\raisebox{-.52ex}{.}\hss}}#1}
\newcommand{\BrB}[1]{\setbox0\hbox{#1}\rlap{\hbox to\wd0{\hss\raisebox{-1.45ex}{\u{}}\hss}}#1}
\newcommand{\Ast}[1]{{\normalfont\upshape#1}}
\newcommand{\Vulg}[2]{\textsuperscript{#1}\kern-.1em/\kern-.12em\textsubscript{#2}}
\newcommand{\Asterism}{\raisebox{-.35ex}{\shortstack{\(\ast\)\\[-.9ex]\(\ast\,\ast\)}}}
\newdimen\Sc@dim
\newcommand{\ScaleText}[1]{\Sc@dim=#1\dimexpr\f@size\p@\relax\Sc@dim=2\Sc@dim\Sc@cnt=\numexpr\Sc@dim/65536\relax\Sc@dim=.5\dimexpr\Sc@cnt\p@\relax\fontsize{\strip@pt\Sc@dim}{\f@baselineskip}\selectfont}
\newcount\Sc@cnt
\newcommand{\RtoL}[1]{\leavevmode{\GS@rtltrue\beginR#1\endR}}
\newcommand{\AR}[1]{\leavevmode{\ScaleText{1.14}\GlyphFace{AR}\GS@rtltrue\beginR#1\GS@flush\endR}}
\newcommand{\Wd}[2]{\leavevmode\begingroup\GlyphFace{#1}\ifcsname GS@u@#1@\detokenize{#2}\endcsname\edef\GS@word{\csname GS@u@#1@\detokenize{#2}\endcsname}\else\def\GS@word{#2}\fi\GS@flush\endgroup}
\newcommand{\WK}[3]{\expandafter\gdef\csname GS@u@#1@\detokenize{#2}\endcsname{#3}}
\newcommand{\Gr}[1]{{\fontencoding{LGR}\selectfont\hyphenchar\font=-1 #1}}
\DeclareFontFamily{U}{eur}{\skewchar\font'177}\DeclareFontShape{U}{eur}{m}{n}{<-6>eurm5<6-8>eurm7<8->eurm10}{}
\newcommand{\ThetaTwo}{{\fontencoding{U}\fontfamily{eur}\fontseries{m}\fontshape{n}\selectfont\char35}}
\newcommand{\Over}[1]{\leavevmode\vbox{\hrule\@height.4\p@\kern1.1\p@\hbox{#1}}}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\Pre#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\ArMarks\newmarks\NaMarks\newmarks\UnMarks\newif\ifFirstPage
\newcommand{\Here}{en}\newcommand{\HereName}{English}
\newcommand{\LangName}[1]{\csname L@#1\endcsname}
\def\L@ar{Arabic}\def\L@la{Latin}\def\L@en{English}
\newcommand{\Enter}[1]{\clearpage\renewcommand{\Here}{#1}\renewcommand{\HereName}{\LangName{#1}}\setcounter{footnote}{0}}
\newcommand{\CurMark}[1]{\ifFirstPage\firstmarks#1\else\topmarks#1\fi}\let\Cur\CurMark
\newcommand{\HeadLine}[2]{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries al-Battānī}\quad #1\hfil #2}\kern4pt\Rule}}
\newcommand{\OtherLinks}[1]{\@for\LC:=ar,la,en\do{\ifx\LC\Here\else\quad\edef\@tempa{\LC-a#1}\Go{\@tempa}{\LangName{\LC}}\fi}}
\def\ps@zij{\def\@oddhead{\HeadLine{\HereName\enspace\textcolor{Hairline}{/}\enspace\Cur\UnMarks}{\Go{contents}{Contents}\quad\textcolor{Hairline}{\textbar}\enspace Arabic p.~\Cur\ArMarks\OtherLinks{\Cur\ArMarks}}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\def\ps@zijfirst{\ps@zij\def\@oddhead{\FirstPagetrue\HeadLine{\HereName}{\Go{contents}{Contents}}}}
\def\ps@guide{\def\@oddhead{\HeadLine{}{\Go{contents}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{notation}{Notation}\quad\Go{edition}{Edition}}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\newcommand{\Foot}{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}
\long\def\@makefntext#1{\noindent\hangindent=1.7em\hangafter=1 \hb@xt@1.7em{\hss\@makefnmark\kern.35em}#1}
\makeatother
\newcommand{\SideR}[1]{\vbox to 0pt{\vss\hbox to\hsize{\hfil\rlap{\hskip 4.5mm\normalfont\sffamily\footnotesize #1}}\kern\dp\strutbox}}
\newcommand{\SideLand}[1]{\vbox to 0pt{\vss\hbox to\hsize{\llap{\normalfont\sffamily\footnotesize #1\hskip 3mm}\hfil}\kern\dp\strutbox}}% on the sideways pages the number stands at the left
\AddToHook{env/landscape/begin}{\let\SideR\SideLand}
\newlength{\SideGap}
\newcommand{\SideL}[1]{\vbox to 0pt{\vss\hbox to\hsize{\llap{\normalfont\sffamily\footnotesize #1\hskip\SideGap}\hfil}\kern\dp\strutbox}}
\newcommand{\ArBack}{ar}
\newcommand{\Ar}[1]{\leavevmode\strut\AtKey{\Here-a#1}\marks\ArMarks{#1}\vadjust{\SideR{\Go{\ArBack-a#1}{#1}}}}
\newcommand{\ArRep}[1]{\leavevmode\strut\marks\ArMarks{#1}\vadjust{\SideR{\Go{\ArBack-a#1}{#1}}}}
\newcommand{\ArSay}[1]{\leavevmode\marks\ArMarks{#1}\Go{\ArBack-a#1}{\LangName{arp}#1}}
\newcommand{\ArHid}[1]{\AtKey{\Here-a#1}\marks\ArMarks{#1}}
\newcommand{\ArAlso}[1]{\leavevmode\AtKey{\Here-a#1}\marks\ArMarks{#1}\Go{\ArBack-a#1}{\LangName{arp}#1}}
\newcommand{\Ln}[1]{\leavevmode\strut\vadjust{\SideL{\scriptsize\textcolor{Faint}{#1}}}}
\newcommand{\UnitHead}[5]{\par\setcounter{footnote}{0}\addvspace{20pt plus 6pt minus 4pt}\needspace{7\baselineskip}\noindent\Drop{\Here-c#2}{1}{#5}\marks\UnMarks{\unexpanded{#1}}%
 {\interlinepenalty=10000 \noindent\Series{\MakeUppercase{#1}}\par\nobreak\vskip 4pt\noindent{\large\bfseries\color{Ink}\raggedright\strut#3#4\par}}\nobreak\vskip 7pt\nobreak}

\newcommand{\LatinHyphens}{\ifcsname l@latin\endcsname\language\csname l@latin\endcsname\fi\lefthyphenmin=2 \righthyphenmin=2 }
\newcommand{\EnglishHyphens}{\ifcsname l@english\endcsname\language\csname l@english\endcsname\fi\lefthyphenmin=2 \righthyphenmin=3 }
\makeatletter\newcommand{\EndRtl}{\GS@rtlfalse\def\GS@rpar{}}\makeatother
\newcommand{\ChItem}[3]{\par\noindent\hangindent=2.3em\hangafter=1 \hbox to 2.3em{\Go{\Here-c#1}{#2.}\hss}#3{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{\sffamily\footnotesize\Go{\Here-c#1}{\PageFor{\Here-c#1}}}\parfillskip=0pt \finalhyphendemerits=0 \par}}
\newcommand{\NoteComma}{\textsuperscript{,\kern.08em}}

\newcommand{\PartTitle}[3]{\clearpage\setcounter{footnote}{0}\noindent\Drop{\Here-#1}{1}{#3}\marks\UnMarks{\unexpanded{#2}}{\huge\color{Ink}#2\par}\vspace{8pt}\Rule\vspace{12pt}}
\newcommand{\TabHead}[3]{\setcounter{footnote}{0}\noindent\Drop{\Here-#1}{2}{#3}{\large\bfseries\color{Ink}#2\par}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}\newcolumntype{R}[1]{>{\raggedleft\arraybackslash}p{#1}}
\newcommand{\LangTitle}[4]{\noindent\Drop{\Here-start}{0}{#4}\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vskip 5pt{\large\noindent #3\par}\vspace{9pt}\Rule\vspace{12pt}}
\makeatletter
\def\DefWords#1#2#3#4#5#6{\@namedef{W@#1@cont}{#2}\@namedef{W@#1@arp}{#3}\@namedef{W@#1@ar}{#4}\@namedef{W@#1@la}{#5}\@namedef{W@#1@en}{#6}}
\DefWords{en}{Contents}{Arabic p.~}{Arabic}{Latin}{English}
\DefWords{la}{Index}{Arab.\ p.~}{Arabice}{Latine}{Anglice}
\DefWords{ar}{\AR{الفهرس}}{\AR{صفحة} }{\AR{العربيّة}}{\AR{اللاتينيّة}}{\AR{الإنجليزيّة}}
\renewcommand{\LangName}[1]{\csname W@\Here @#1\endcsname}
\def\AraCode{ar}
\renewcommand{\Enter}[1]{\clearpage\renewcommand{\Here}{#1}\renewcommand{\HereName}{\LangName{#1}}\setcounter{footnote}{0}\marks\UnMarks{}\renewcommand{\ArBack}{ar}\ifx\Here\AraCode\renewcommand{\ArBack}{en}\fi}
\newcommand{\UnitWord}{\if\relax\detokenize\expandafter{\firstmarks\UnMarks}\relax\else\enspace\textcolor{Hairline}{/}\enspace\firstmarks\UnMarks\fi}
\def\ps@zij{\def\@oddhead{\HeadLine{\HereName\UnitWord}{\Go{contents}{\LangName{cont}}\quad\textcolor{Hairline}{\textbar}\enspace\LangName{arp}\Cur\ArMarks\OtherLinks{\Cur\ArMarks}}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\def\ps@zijfirst{\ps@zij\def\@oddhead{\HeadLine{\HereName}{\Go{contents}{\LangName{cont}}}}}
\newcommand{\PrMark}[1]{\nobreak\hbox{\textsuperscript{\normalfont\footnotesize#1)}}}
\newcommand{\PrText}[3]{\begingroup\def\@thefnmark{}\long\def\@makefntext##1{\EndRtl\normalfont\linespread{1}\footnotesize\noindent\hangindent=1.7em\hangafter=1 ##1}\@footnotetext{\hbox to 1.7em{#1)\hss}{\sffamily\scriptsize[#2]}\enspace #3}\endgroup}
\newcommand{\PrNote}[3]{\PrMark{#1}\PrText{#1}{#2}{#3}}
\newcommand{\Name}[1]{\textls[60]{#1}}
\newcommand{\Fo}[1]{*\vadjust{\SideR{\hskip 1.9em\textcolor{Ochre}{\scriptsize#1}}}}
\newcommand{\FoOnly}[1]{\vadjust{\SideR{\hskip 1.9em\textcolor{Ochre}{\scriptsize#1}}}}
\newcommand{\ArText}{\fontsize{13.5}{21}\selectfont\emergencystretch=2em \parindent=0pt \parskip=5pt plus 2pt}
\newcommand{\ArHead}[5]{\par\setcounter{footnote}{0}\addvspace{22pt plus 6pt minus 4pt}\needspace{5\baselineskip}%
 \begingroup\interlinepenalty=10000 \leftskip=0pt plus 5em \begingroup\color{Ochre}\noindent\Drop{ar-c#2}{1}{#4}\marks\UnMarks{\unexpanded{#5}}#1\par\endgroup\nobreak\vskip-2pt
 \begingroup\fontsize{15}{22}\selectfont\bfseries\color{Ink}\noindent#3\par\endgroup\endgroup\nobreak\vskip 5pt\nobreak}
\newcommand{\ArTitle}[4]{\begingroup\color{Ochre}\noindent\Drop{\Here-start}{0}{#4}{\large\bfseries#1}\par\endgroup\vspace{4pt}\begingroup\color{Ink}\noindent{\fontsize{27}{36}\selectfont#2}\par\endgroup\vskip 3pt\noindent{\large#3}\par\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\ArItem}[2]{\par\hangindent=-2.6em\hangafter=1 \noindent\hbox to 2.6em{\beginR\Over{#2}\hss\endR}\def\ArItemKey{#1}}
\newcommand{\ArItemEnd}{\strut\vadjust{\SideL{\Go{ar-c\ArItemKey}{\PageFor{ar-c\ArItemKey}}}}\par}
\newcommand{\ArCenter}[1]{\par\addvspace{8pt}{\leftskip=0pt plus 1fil\rightskip=0pt plus 1fil\parfillskip=0pt\noindent\large#1\par}\addvspace{6pt}}
\newcommand{\ArFig}[1]{\par\addvspace{8pt}\hbox to\hsize{\hfil\beginL\GS@rtlfalse #1\endL\hfil}\par\addvspace{8pt}}
\newcommand{\ArLab}[1]{\AR{#1}}
\makeatother
\newsavebox{\TPbox}\newcommand{\TPkey}{}
\newcommand{\TabKey}[2]{\gdef\TPkey{\Drop{\Here-#1}{2}{#2}}}
\newcommand{\TabHere}[2]{\Drop{\Here-#1}{2}{#2}}
\newenvironment{TablePage}[2]{\par\addvspace{9mm}\marks\ArMarks{#1}\setcounter{footnote}{0}\def\TPmark{\Ar{#1}}\def\TPafter{\marks\ArMarks{#1}}\begin{lrbox}{\TPbox}\begin{minipage}[t]{#2}\setlength{\parindent}{0pt}\raggedbottom\TPset}%
 {\end{minipage}\end{lrbox}\setbox\TPbox\hbox{\adjustbox{max width=\linewidth,max totalheight=.965\textheight}{\usebox{\TPbox}}}%
 \noindent\vbox{\hsize=\linewidth\noindent\TPkey\TPmark\par\nobreak\vskip-\baselineskip\noindent\hbox to\linewidth{\hfil\box\TPbox\hfil}}\par\TPafter\gdef\TPkey{}}
\newcommand{\TPset}{\ifx\Here\AraCode\renewcommand{\arraystretch}{1.3}\else\renewcommand{\arraystretch}{1.18}\fi}
\newmarks\NbMarks\newcommand{\NV}{}\newcommand{\NVshow}{}\newcommand{\PartTwo}{\renewcommand{\NV}{II.}\renewcommand{\NVshow}{II, }}\newcommand{\PartOne}{\renewcommand{\NV}{}\renewcommand{\NVshow}{}}
\newcommand{\NalKey}[1]{\AtKey{\Here-n\NV#1}\marks\NaMarks{\NV#1}\marks\NbMarks{\NVshow#1}}
\def\LaCode{la}\newcommand{\NalGo}[1]{\ifx\Here\LaCode\Go{en-n\NV#1}{#1}\else\Go{la-n\NV#1}{#1}\fi}
\newcommand{\Nal}[1]{\leavevmode\strut\NalKey{#1}\vadjust{\SideL{\bfseries\NalGo{#1}}}}
\newcommand{\NalHid}[1]{\leavevmode\AtKey{\Here-n\NV#1}}
\newcommand{\NalAt}[1]{\leavevmode\AtKey{\Here-nII.#1}}
\newcommand{\Sic}[1]{{\itshape[in textu #1]} }
\newcommand{\LDisp}[2]{\par\addvspace{5pt plus 2pt}\noindent\hbox to\linewidth{\hbox to 0pt{#1\hss}\hfil\adjustbox{max width=.93\linewidth}{#2}\hfil}\par\addvspace{5pt plus 2pt}}
\newcommand{\LFig}[1]{\par\addvspace{9pt}\noindent\hbox to\linewidth{\hfil\adjustbox{max width=.86\linewidth,max totalheight=.72\textheight}{#1}\hfil}\par\addvspace{9pt}}
\newcommand{\LStarHead}[1]{\par\addvspace{5pt}\needspace{3\baselineskip}{\centering#1\par}\nobreak}
\newcommand{\LCenter}[1]{\par\addvspace{6pt}{\leftskip=0pt plus 1fil\rightskip=0pt plus 1fil\parfillskip=0pt\noindent#1\par}\nobreak\addvspace{4pt}}

\newcommand{\LRule}{\par\addvspace{5pt}\noindent\hbox to\linewidth{\hfil\vrule width 18mm height .4pt\hfil}\par\addvspace{5pt}}
\newcommand{\LHang}{\noindent\hangindent=2em\hangafter=1 }
\newcommand{\LMark}[1]{\par\noindent#1\par\nobreak\vskip-\baselineskip\nobreak}
\newcommand{\LArab}[1]{\par\addvspace{5pt}\begin{RightToLeft}{AR}\fontsize{12}{19}\selectfont\noindent #1\par\end{RightToLeft}\addvspace{5pt}}
\newcommand{\LVerse}[2]{\par\noindent\hbox to\linewidth{\hfil#2\hskip 9mm#1\hfil}\par}
\newcommand{\DL}[1]{\par\noindent\strut#1\strut\par}
\newcommand{\CenterLine}[1]{\makebox[\linewidth][c]{#1}}

\newcommand{\qfrac}[2]{{}^{#1}\!/_{#2}}
\newlength{\FullSourceWidth}\newsavebox{\LBbox}
\newenvironment{LBlock}[2]{\par\addvspace{7pt}\def\LBl{#1}\def\LBr{#2}\begin{lrbox}{\LBbox}\begin{minipage}[t]{188mm}\setlength{\parindent}{0pt}\def\bfdefault{b}\fontsize{10.2}{13.8}\selectfont}%
 {\end{minipage}\end{lrbox}\noindent\hbox to\linewidth{\hfil\adjustbox{max width=\linewidth,max totalheight=.96\textheight}{\hbox{\hskip-\LBl\usebox{\LBbox}\hskip-\LBr}}\hfil}\par\addvspace{7pt}}
\newcommand{\LOldTable}[1]{\par\addvspace{8pt}\noindent\hbox to\linewidth{\hfil\adjustbox{max width=\linewidth}{\begin{minipage}{118mm}\centering#1\end{minipage}}\hfil}\par\addvspace{8pt}}
\newcommand{\ComHead}[4]{\par\addvspace{22pt plus 6pt minus 4pt}\needspace{8\baselineskip}\noindent\Drop{\Here-#2}{1}{#4}\marks\UnMarks{\unexpanded{#1}}{\large\bfseries\color{Ink}\strut#3#1\par}\nobreak\vskip 5pt\nobreak}
\newcommand{\ComPar}[4]{\par\ifnum\lastpenalty=10000 \else\addvspace{9pt plus 3pt}\needspace{4\baselineskip}\fi\noindent\if\relax#1\relax\else\AtKey{\Here-#1}\fi#4{\bfseries\itshape\color{Ochre}#2)}\enspace{\itshape #3}\par\nobreak\vskip 2pt\nobreak}
\makeatletter
\newcommand{\NalLangs}{la,en}\newcommand{\NalLinks}[1]{\@for\LC:=\NalLangs\do{\ifx\LC\Here\else\quad\edef\@tempa{\LC-n#1}\Go{\@tempa}{\LangName{\LC}}\fi}}
\def\ps@nal{\def\@oddhead{\HeadLine{\HereName\UnitWord}{\Go{contents}{\LangName{cont}}\quad\textcolor{Hairline}{\textbar}\enspace Nallino \Cur\NbMarks\NalLinks{\Cur\NaMarks}}}\let\@evenhead\@oddhead\def\@oddfoot{\Foot}\let\@evenfoot\@oddfoot}
\makeatother
\providecommand{\MoonFont}{}
\newcommand{\ARsign}{\mbox{\clipbox{0pt 0pt {.48\width} 0pt}{A}\kern-.10em R}}
\newcommand{\EndVal}[1]{{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\LTab}[2]{\par\addvspace{5pt}\noindent\hbox to\linewidth{\hfil\adjustbox{max width=\linewidth}{\begin{tabular}[t]{#1}#2\end{tabular}}\hfil}\par\addvspace{5pt}}
\newcommand{\NalPart}[3]{\setcounter{footnote}{0}\marks\UnMarks{\unexpanded{#2}}\noindent\Drop{\Here-part-#1}{1}{#3}\thispagestyle{zijfirst}{\huge\color{Ink}#2\par}\vspace{8pt}\Rule\vspace{12pt}}
\newcommand{\NHead}[3]{\par\addvspace{16pt plus 5pt minus 3pt}\needspace{5\baselineskip}\noindent\ifx\relax#1\relax\else\Drop{\Here-#1}{2}{#3}\fi{\large\bfseries\color{Ink}\raggedright\strut#2\par}\nobreak\vskip 5pt\nobreak}
\newcommand{\LEnt}{\noindent\hangindent=1.6em\hangafter=1 }
\newcommand{\InCols}{\footnotesize\setlength{\columnsep}{7mm}\raggedcolumns\renewcommand{\LEnt}{\noindent\hangindent=1.1em\hangafter=1 }\renewcommand{\Nal}[1]{\leavevmode\NalKey{##1}{\sffamily\scriptsize\bfseries[\NalGo{##1}]}\enspace}}
\newcommand{\LIn}{\noindent\hangindent=2em\hangafter=0 \hspace*{1.35em}}
\newcommand{\AcK}{\leavevmode\hbox{\ooalign{\hidewidth\'{}\hidewidth\cr κ\cr}}}
\newcommand{\RawBlock}[1]{\par\vspace{3pt}\noindent#1\par\vspace{3pt}}
\newcommand{\sa}{\textsuperscript{\textit{a}}}\newcommand{\sm}{\textsuperscript{\textit{m}}}\newcommand{\sd}{\textsuperscript{\textit{d}}}
\newcommand{\ArOver}[1]{\Over{#1}}
\newcommand{\NalOnly}[1]{\leavevmode\NalKey{#1}}
\DeclareFontFamily{T1}{lmten}{}\DeclareFontShape{T1}{lmten}{m}{n}{<-> ec-lmr10}{}\DeclareFontShape{T1}{lmten}{m}{it}{<-> ec-lmri10}{}\DeclareFontShape{T1}{lmten}{m}{sl}{<-> ec-lmri10}{}\DeclareFontShape{T1}{lmten}{b}{n}{<-> ec-lmb10}{}\DeclareFontShape{T1}{lmten}{bx}{n}{<-> ec-lmb10}{}\DeclareFontShape{T1}{lmten}{b}{it}{<-> ec-lmb10}{}\DeclareFontShape{T1}{lmten}{bx}{it}{<-> ec-lmb10}{}
\DeclareFontFamily{TS1}{lmten}{}\DeclareFontShape{TS1}{lmten}{m}{n}{<-> ts1-lmr10}{}\DeclareFontShape{TS1}{lmten}{m}{it}{<-> ts1-lmri10}{}\DeclareFontShape{TS1}{lmten}{m}{sl}{<-> ts1-lmri10}{}\DeclareFontShape{TS1}{lmten}{b}{n}{<-> ts1-lmb10}{}\DeclareFontShape{TS1}{lmten}{bx}{n}{<-> ts1-lmb10}{}\DeclareFontShape{TS1}{lmten}{b}{it}{<-> ts1-lmb10}{}\DeclareFontShape{TS1}{lmten}{bx}{it}{<-> ts1-lmb10}{}
\DeclareFontFamily{LGR}{lmten}{}\DeclareFontShape{LGR}{lmten}{m}{n}{<-> grmn1000}{}\DeclareFontShape{LGR}{lmten}{m}{it}{<-> grmi1000}{}\DeclareFontShape{LGR}{lmten}{m}{sl}{<-> grmi1000}{}\DeclareFontShape{LGR}{lmten}{b}{n}{<-> grxn1000}{}\DeclareFontShape{LGR}{lmten}{bx}{n}{<-> grxn1000}{}\DeclareFontShape{LGR}{lmten}{b}{it}{<-> grxn1000}{}\DeclareFontShape{LGR}{lmten}{bx}{it}{<-> grxn1000}{}
\newlength{\Dw}\newlength{\Mw}\def\NTlib{S}\newcommand{\NTn}{}
\newcommand{\NTfonts}[2]{\def\NTx{#1}\fontfamily{lmten}\selectfont\ifx\NTx\NTlib\def\bfdefault{b}\def\normalsize{\fontsize{10.1}{13.4}\selectfont}\def\small{\fontsize{9.2}{11.8}\selectfont}\def\footnotesize{\fontsize{8.3}{10.6}\selectfont}\def\scriptsize{\fontsize{7.35}{9.3}\selectfont}\def\tiny{\fontsize{5.6}{6.8}\selectfont}\def\large{\fontsize{11}{13.6}\selectfont}\fi\normalsize\settowidth{\Dw}{#2}\settowidth{\Mw}{00}}
\newenvironment{NTab}[4]{\clearpage\setcounter{footnote}{0}\def\NTn{#1}\begin{lrbox}{\TPbox}\begin{minipage}[t]{#2}\setlength{\parindent}{0pt}\renewcommand{\arraystretch}{1.18}\NTfonts{#3}{#4}}%
 {\end{minipage}\end{lrbox}\noindent\TPkey\Nal{\NTn}\par\nobreak\vskip-\baselineskip\noindent\hbox to\linewidth{\hfil\adjustbox{max width=\linewidth,max totalheight=.965\textheight}{\usebox{\TPbox}}\hfil}\par\gdef\TPkey{}}
\newcommand{\WidePages}{\clearpage\setlength{\SideGap}{2.5mm}\newgeometry{left=14mm,right=14mm,top=19.5mm,bottom=17mm,headheight=16pt,headsep=9pt,footskip=20pt}\renewcommand{\NalLangs}{la,en}\PartTwo\pagestyle{nal}\let\Cur\firstmarks}
\newcommand{\NormalPages}{\clearpage\setlength{\SideGap}{4.5mm}\let\Cur\CurMark\restoregeometry\renewcommand{\NalLangs}{la,en}}
\makeatletter\newcommand{\TNote}[1]{\ifnum\value{#1}>26 \@alph{\numexpr(\value{#1}-14)/26\relax}\@alph{\numexpr\value{#1}-26*((\value{#1}-14)/26)\relax}\else\@alph{\value{#1}}\fi}\makeatother
\newcommand{\MoonSym}{\ifmmode\text{☾}\else ☾\fi}\newcommand{\SunSym}{\ifmmode\text{⊙}\else ⊙\fi}
\makeatletter\newcommand{\TnKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}}\makeatother
\newcommand{\TnPage}[1]{\leavevmode\strut\marks\NaMarks{\NV#1}\marks\NbMarks{\NVshow#1}\vadjust{\SideL{\bfseries\NalGo{#1}}}}
\newcommand{\TnHead}[2]{\par\addvspace{9pt plus 3pt}\needspace{3\baselineskip}\noindent\TnKey{en-tc-#1}{\bfseries\color{Ink}#2}\par\nobreak\vskip 2pt\nobreak}
\newcommand{\TnNote}[3]{\par\noindent\hangindent=1.6em\hangafter=1 \leavevmode#1{\bfseries#2.}\enspace #3\par}
\newcommand{\TnRow}[2]{\leavevmode\TnKey{en-row-#1}\Go{en-tn-#1}{#2}}
\newcommand{\TnStar}[2]{\leavevmode\TnKey{en-row-#1}\llap{\Go{en-tn-#1}{\sffamily\scriptsize #2}\hskip 1.3mm}\ignorespaces}
\newcommand{\TnPlain}[1]{\leavevmode\llap{\textcolor{Faint}{\sffamily\scriptsize #1}\hskip 1.3mm}\ignorespaces}\newcommand{\TnNone}{}
\newcommand{\Work}[2]{\par\noindent\hangindent=1.4em\hangafter=1 \AtKey{w-#1}#2\par\vskip 3pt}
\newcommand{\Cell}[2]{\vtop{\hsize=#1\parindent=0pt\raggedright\strut#2\strut}}
\newcommand{\CPage}[1]{\hbox to 11.5mm{\hfil\if\relax\detokenize{#1}\relax\textcolor{Hairline}{–}\else\Go{#1}{\PageFor{#1}}\fi}}
\newcommand{\CHead}{{\sffamily\footnotesize\bfseries\color{Ink}\hbox to\linewidth{\hfil\hbox to 11.5mm{\hfil Arabic}\hbox to 11.5mm{\hfil Latin}\hbox to 11.5mm{\hfil English}}}}
\newcommand{\CSub}[1]{\par\addvspace{8pt}\needspace{3\baselineskip}\noindent{\bfseries\color{Ink}#1}\par\nobreak\vskip 2pt\nobreak}
\newcommand{\CRow}[5]{\par\noindent\hbox to\linewidth{\hbox to 7mm{#1\hfil}\Cell{112mm}{\hangindent=1em\hangafter=1 #2}\hfil\CPage{#3}\CPage{#4}\CPage{#5}}\par}
\newcommand{\GRow}[5]{\par\noindent\hbox to\linewidth{\Cell{39mm}{\AR{}#1\\\emph{#2}}\hskip2mm\Cell{34mm}{#3}\hskip2mm\Cell{48mm}{#4}\hskip2mm\Cell{31mm}{#5}\hfil}\par\vskip 1.5pt\Rule\vskip 1.5pt}
\newcommand{\SRow}[2]{\par\noindent\hbox to\linewidth{\Cell{45mm}{#1}\hskip5mm\vtop{\hsize=108mm\parindent=0pt\strut#2\strut}\hfil}\par\vskip 3pt\Rule\vskip 3pt}
\newcommand{\GSsize}[2]{\fontsize{#1}{#2}\selectfont}

\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{ē}{\Uni{0113}{\={e}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{Ī}{\Uni{012A}{\={I}}}
\newunicodechar{Ū}{\Uni{016A}{\={U}}}
\newunicodechar{Ō}{\Uni{014C}{\={O}}}
\newunicodechar{Ē}{\Uni{0112}{\={E}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{Ḥ}{\Uni{1E24}{\DotB{H}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{Ṣ}{\Uni{1E62}{\DotB{S}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{Ṭ}{\Uni{1E6C}{\DotB{T}}}
\newunicodechar{ḍ}{\Uni{1E0D}{\DotB{d}}}
\newunicodechar{Ḍ}{\Uni{1E0C}{\DotB{D}}}
\newunicodechar{ẓ}{\Uni{1E93}{\DotB{z}}}
\newunicodechar{Ẓ}{\Uni{1E92}{\DotB{Z}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{ḳ}{\Uni{1E33}{\DotB{k}}}
\newunicodechar{Ḳ}{\Uni{1E32}{\DotB{K}}}
\newunicodechar{ṛ}{\Uni{1E5B}{\DotB{r}}}
\newunicodechar{Ẹ}{\Uni{1EB8}{\DotB{E}}}
\newunicodechar{ọ}{\Uni{1ECD}{\DotB{o}}}
\newunicodechar{ḅ}{\Uni{1E05}{\DotB{b}}}
\newunicodechar{ạ}{\Uni{1EA1}{\DotB{a}}}
\newunicodechar{ǵ}{\Uni{01F5}{\'{g}}}
\newunicodechar{Ǵ}{\Uni{01F4}{\'{G}}}
\newunicodechar{ĕ}{\Uni{0115}{\u{e}}}
\newunicodechar{Ĕ}{\Uni{0114}{\u{E}}}
\newunicodechar{ŏ}{\Uni{014F}{\u{o}}}
\newunicodechar{ŭ}{\Uni{016D}{\u{u}}}
\newunicodechar{ĭ}{\Uni{012D}{\u{\i}}}
\newunicodechar{ṅ}{\Uni{1E45}{\.{n}}}
\newunicodechar{ṡ}{\Uni{1E61}{\.{s}}}
\newunicodechar{ġ}{\Uni{0121}{\.{g}}}
\newunicodechar{ṯ}{\Uni{1E6F}{\b{t}}}
\newunicodechar{ḏ}{\Uni{1E0F}{\b{d}}}
\newunicodechar{Ḏ}{\Uni{1E0E}{\b{D}}}
\newunicodechar{ḫ}{\Uni{1E2B}{\BrB{h}}}
\newunicodechar{Ḫ}{\Uni{1E2A}{\BrB{H}}}
\newunicodechar{ǹ}{\Uni{01F9}{\`{n}}}
\newunicodechar{ǧ}{\Uni{01E7}{\v{g}}}
\newunicodechar{ı}{\Uni{0131}{\i}}
\newunicodechar{ŋ}{\Uni{014B}{\ng}}
\newunicodechar{ʿ}{\Uni{02BF}{\textquoteleft}}
\newunicodechar{ʾ}{\Uni{02BE}{\textquoteright}}
\newunicodechar{‛}{\Uni{201B}{\textquoteleft}}
\newunicodechar{ʹ}{\Uni{02B9}{\ensuremath{'}}}
\newunicodechar{′}{\Uni{2032}{\ensuremath{'}}}
\newunicodechar{″}{\Uni{2033}{\ensuremath{''}}}
\newunicodechar{‴}{\Uni{2034}{\ensuremath{'''}}}
\newunicodechar{⁗}{\Uni{2057}{\ensuremath{''''}}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{−}{\Uni{2212}{\ensuremath{-}}}
\newunicodechar{×}{\Uni{00D7}{\ensuremath{\times}}}
\newunicodechar{±}{\Uni{00B1}{\ensuremath{\pm}}}
\newunicodechar{∓}{\Uni{2213}{\ensuremath{\mp}}}
\newunicodechar{÷}{\Uni{00F7}{\ensuremath{\div}}}
\newunicodechar{·}{\Uni{00B7}{\textperiodcentered}}
\newunicodechar{∗}{\Uni{2217}{\ensuremath{\ast}}}
\newunicodechar{†}{\Uni{2020}{\textdagger}}
\newunicodechar{…}{\Uni{2026}{\ldots}}
\newunicodechar{√}{\Uni{221A}{\ensuremath{\surd}}}
\newunicodechar{≈}{\Uni{2248}{\ensuremath{\approx}}}
\newunicodechar{≥}{\Uni{2265}{\ensuremath{\geq}}}
\newunicodechar{≤}{\Uni{2264}{\ensuremath{\leq}}}
\newunicodechar{⁄}{\Uni{2044}{\textfractionsolidus}}
\newunicodechar{⁂}{\Uni{2042}{\Asterism}}
\newunicodechar{☾}{\Uni{263E}{\Ast{\leftmoon}}}
\newunicodechar{☽}{\Uni{263D}{\Ast{\rightmoon}}}
\newunicodechar{⊙}{\Uni{2299}{\Ast{\astrosun}}}
\newunicodechar{☉}{\Uni{2609}{\Ast{\astrosun}}}
\newunicodechar{♈}{\Uni{2648}{\Ast{\aries}}}
\newunicodechar{♉}{\Uni{2649}{\Ast{\taurus}}}
\newunicodechar{♊}{\Uni{264A}{\Ast{\gemini}}}
\newunicodechar{♋}{\Uni{264B}{\Ast{\cancer}}}
\newunicodechar{♌}{\Uni{264C}{\Ast{\leo}}}
\newunicodechar{♍}{\Uni{264D}{\Ast{\virgo}}}
\newunicodechar{♎}{\Uni{264E}{\Ast{\libra}}}
\newunicodechar{♏}{\Uni{264F}{\Ast{\scorpio}}}
\newunicodechar{♐}{\Uni{2650}{\Ast{\sagittarius}}}
\newunicodechar{♑}{\Uni{2651}{\Ast{\capricornus}}}
\newunicodechar{♒}{\Uni{2652}{\Ast{\aquarius}}}
\newunicodechar{♓}{\Uni{2653}{\Ast{\pisces}}}
\newunicodechar{♀}{\Uni{2640}{\Ast{\female}}}
\newunicodechar{♂}{\Uni{2642}{\Ast{\male}}}
\newunicodechar{♃}{\Uni{2643}{\Ast{\jupiter}}}
\newunicodechar{♄}{\Uni{2644}{\Ast{\saturn}}}
\newunicodechar{☿}{\Uni{263F}{\Ast{\mercury}}}
\newunicodechar{☊}{\Uni{260A}{\Ast{\ascnode}}}
\newunicodechar{☋}{\Uni{260B}{\Ast{\descnode}}}
\newunicodechar{⁰}{\Uni{2070}{\textsuperscript{0}}}
\newunicodechar{¹}{\Uni{00B9}{\textsuperscript{1}}}
\newunicodechar{²}{\Uni{00B2}{\textsuperscript{2}}}
\newunicodechar{³}{\Uni{00B3}{\textsuperscript{3}}}
\newunicodechar{⁴}{\Uni{2074}{\textsuperscript{4}}}
\newunicodechar{⁵}{\Uni{2075}{\textsuperscript{5}}}
\newunicodechar{⁶}{\Uni{2076}{\textsuperscript{6}}}
\newunicodechar{⁷}{\Uni{2077}{\textsuperscript{7}}}
\newunicodechar{⁸}{\Uni{2078}{\textsuperscript{8}}}
\newunicodechar{⁹}{\Uni{2079}{\textsuperscript{9}}}
\newunicodechar{ᵖ}{\Uni{1D56}{\textsuperscript{p}}}
\newunicodechar{ᵐ}{\Uni{1D50}{\textsuperscript{m}}}
\newunicodechar{ᵈ}{\Uni{1D48}{\textsuperscript{d}}}
\newunicodechar{ʰ}{\Uni{02B0}{\textsuperscript{h}}}
\newunicodechar{ˢ}{\Uni{02E2}{\textsuperscript{s}}}
\newunicodechar{ʳ}{\Uni{02B3}{\textsuperscript{r}}}
\newunicodechar{ᵛ}{\Uni{1D5B}{\textsuperscript{v}}}
\newunicodechar{ᵉ}{\Uni{1D49}{\textsuperscript{e}}}
\newunicodechar{ᵗ}{\Uni{1D57}{\textsuperscript{t}}}
\newunicodechar{ⁱ}{\Uni{2071}{\textsuperscript{i}}}
\newunicodechar{ⁿ}{\Uni{207F}{\textsuperscript{n}}}
\newunicodechar{ᵃ}{\Uni{1D43}{\textsuperscript{a}}}
\newunicodechar{ᵒ}{\Uni{1D52}{\textsuperscript{o}}}
\newunicodechar{ª}{\Uni{00AA}{\textordfeminine}}
\newunicodechar{º}{\Uni{00BA}{\textordmasculine}}
\newunicodechar{₀}{\Uni{2080}{\textsubscript{0}}}
\newunicodechar{₁}{\Uni{2081}{\textsubscript{1}}}
\newunicodechar{₂}{\Uni{2082}{\textsubscript{2}}}
\newunicodechar{₃}{\Uni{2083}{\textsubscript{3}}}
\newunicodechar{₄}{\Uni{2084}{\textsubscript{4}}}
\newunicodechar{₅}{\Uni{2085}{\textsubscript{5}}}
\newunicodechar{₆}{\Uni{2086}{\textsubscript{6}}}
\newunicodechar{₇}{\Uni{2087}{\textsubscript{7}}}
\newunicodechar{₈}{\Uni{2088}{\textsubscript{8}}}
\newunicodechar{₉}{\Uni{2089}{\textsubscript{9}}}
\newunicodechar{½}{\Uni{00BD}{\Vulg{1}{2}}}
\newunicodechar{¼}{\Uni{00BC}{\Vulg{1}{4}}}
\newunicodechar{¾}{\Uni{00BE}{\Vulg{3}{4}}}
\newunicodechar{⅓}{\Uni{2153}{\Vulg{1}{3}}}
\newunicodechar{⅔}{\Uni{2154}{\Vulg{2}{3}}}
\newunicodechar{⅕}{\Uni{2155}{\Vulg{1}{5}}}
\newunicodechar{⅖}{\Uni{2156}{\Vulg{2}{5}}}
\newunicodechar{⅗}{\Uni{2157}{\Vulg{3}{5}}}
\newunicodechar{⅘}{\Uni{2158}{\Vulg{4}{5}}}
\newunicodechar{⅙}{\Uni{2159}{\Vulg{1}{6}}}
\newunicodechar{⅚}{\Uni{215A}{\Vulg{5}{6}}}
\newunicodechar{⅛}{\Uni{215B}{\Vulg{1}{8}}}
\newunicodechar{⅜}{\Uni{215C}{\Vulg{3}{8}}}
\newunicodechar{ϑ}{\Uni{03D1}{\ThetaTwo}}
\newunicodechar{ϰ}{\Uni{03F0}{\ensuremath{\varkappa}}}
\newunicodechar{⸿}{\Wd{SI}{2E3F}}
\newunicodechar{ꝛ}{\Wd{SI}{A75B}}
\newunicodechar{ʒ}{\Wd{SI}{0292}}
\newunicodechar{ſ}{\Wd{SI}{017F}}
\newunicodechar{ə}{\Wd{SI}{0259}}
\newunicodechar{ɘ}{\Wd{SI}{0258}}
\newunicodechar{ɔ}{\Wd{SI}{0254}}
\newunicodechar{✜}{\Wd{SX}{271C}}
\newunicodechar{ }{~}
\newunicodechar{ }{\enspace{}}
\newunicodechar{ }{\quad{}}
\newunicodechar{ }{\,}
\newunicodechar{ }{\,}

\input{zero}
\input{ar-glyphs}
\GlyphSourceBegin{SY}{0}{UBRKDT+NotoSansSyriac-Regular}{-195 -415 1324 762}{926}{-486}{1 [930] 2 [930] 3 [930] 4 [870] 5 [958] 6 [968] 7 [740] 8 [730] 9 [945] 10 [718] 11 [539] 12 [525] 13 [930] 14 [942] 15 [610] 16 [598] 17 [275] 18 [277] 19 [727] 20 [541] 21 [514] 22 [999] 23 [621] 24 [243] 25 [257] 26 [310] 27 [278] 28 [886] 29 [643] 30 [673] 31 [652] 32 [338] 33 [341] 34 [894] 35 [896] 36 [880] 37 [678] 38 [278] 39 [296] 40 [291] 41 [886] 42 [891] 43 [895] 44 [890] 45 [500] 46 [709] 47 [843] 48 [620] 49 [616] 50 [626] 51 [556] 52 [845] 53 [676] 54 [665] 55 [539] 56 [525] 57 [945] 58 [544] 59 [739] 60 [743] 61 [730] 62 [0] 63 [0] 64 [0] 65 [0] 66 [0] 67 [0] 68 [0] 69 [0] 70 [0] 71 [0] 72 [525] 73 [986] 74 [986] 75 [750]}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
75 beginbfchar
<0001> <0710>
<0002> <0710>
<0003> <0710>
<0004> <0710>
<0005> <0712>
<0006> <0712>
<0007> <0712>
<0008> <0712>
<0009> <0713>
<000A> <0713>
<000B> <0715>
<000C> <0715>
<000D> <0717>
<000E> <0717>
<000F> <0718>
<0010> <0718>
<0011> <0719>
<0012> <0719>
<0013> <071A>
<0014> <071A>
<0015> <071A>
<0016> <071B>
<0017> <071B>
<0018> <071D>
<0019> <071D>
<001A> <071D>
<001B> <071D>
<001C> <071F>
<001D> <071F>
<001E> <071F>
<001F> <0720>
<0020> <0720>
<0021> <0720>
<0022> <0721>
<0023> <0721>
<0024> <0721>
<0025> <0722>
<0026> <0722>
<0027> <0722>
<0028> <0722>
<0029> <0723>
<002A> <0723>
<002B> <0723>
<002C> <0723>
<002D> <0725>
<002E> <0725>
<002F> <0726>
<0030> <0726>
<0031> <0726>
<0032> <0728>
<0033> <0728>
<0034> <0729>
<0035> <0729>
<0036> <0729>
<0037> <072A>
<0038> <072A>
<0039> <072B>
<003A> <072B>
<003B> <072B>
<003C> <072C>
<003D> <072C>
<003E> <07120730>
<003F> <072A0733>
<0040> <07230735>
<0041> <07290736>
<0042> <07290739>
<0043> <0721073D>
<0044> <07120741>
<0045> <07100304>
<0046> <07170307>
<0047> <07210308>
<0048> <072A0308>
<0049> <0710>
<004A> <0710>
<004B> <0713>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{9684}
\GA{07100304071A072A0733071D}{2212}{07100304071A072A0733071D}{1 0 0 1 0 0 Tm<0018>Tj 1 0 0 1 457 142 Tm<003F>Tj 1 0 0 1 243 0 Tm<0038>Tj 1 0 0 1 768 0 Tm<0015>Tj 1 0 0 1 1674 -50 Tm<0045>Tj 1 0 0 1 1282 0 Tm<0001>Tj}
\GA{07100715072A071D07180723}{3770}{07100715072A071D07180723}{[<00290010001B0037000B0001>]TJ}
\GA{07100718071F071D072C}{3253}{07100718071F071D072C}{[<003D001A001E000F0001>]TJ}
\GA{071007180726071D07290718072A07180723}{5751}{071007180726071D07290718072A07180723}{[<0029000F>24 <003700100035001A0031000F0001>]TJ}
\GA{071007180726071D0729072A07180723}{5163}{071007180726071D0729072A07180723}{[<0029000F00380035001A0031000F0001>]TJ}
\GA{07100718072A0713072207180722}{4369}{07100718072A0713072207180722}{[<002500100027000A0037000F0001>]TJ}
\GA{07100720071F072307220715072A07180723}{5641}{07100720071F072307220715072A07180723}{[<0029000F>24 <0037000C0027002B001D00210001>]TJ}
\GA{0710072A0712071D0710}{3379}{0710072A0712071D0710}{[<0004001A000800370001>]TJ}
\GA{0710072A0712071D072907180722}{4461}{0710072A0712071D072907180722}{[<002500100035001A000800370001>]TJ}
\GA{0710072A0723071A}{3086}{0710072A0723071A}{[<0013002C00370001>]TJ}
\GA{0710072A0723071F}{3245}{0710072A0723071F}{[<001C002C00370001>]TJ}
\GA{0710072A07230721}{3253}{0710072A07230721}{[<0022002C00370001>]TJ}
\GA{0710072A0729071B0718072A07180723}{5364}{0710072A0729071B0718072A07180723}{[<0029000F>24 <003700100017003600370001>]TJ}
\GA{0710072A072B071F}{2836}{0710072A072B071F}{[<001C>173 <003B>85 <00370001>]TJ}
\GA{07120712071D072C}{2510}{07120712071D072C}{[<003D001A00070008>]TJ}
\GA{071207170733071D}{1915}{071207170733071D}{1 0 0 1 0 0 Tm<0018>Tj 1 0 0 1 708 -2 Tm<003F>Tj 1 0 0 1 243 0 Tm<000E>Tj 1 0 0 1 1185 0 Tm<0008>Tj}
\GA{07120720071B072B0728072A}{3328}{07120720071B072B0728072A}{[<00370033003A001700200008>]TJ}
\GA{071207210308071807190713071D071707180722}{5757}{071207210308071807190713071D071707180722}{1 0 0 1 0 0 Tm<0025>Tj 1 0 0 1 678 0 Tm<000F>Tj 1 0 0 1 1288 0 Tm<000E>Tj 1 0 0 1 2230 0 Tm<001A>Tj 1 0 0 1 2540 0 Tm<000A>Tj 1 0 0 1 3258 0 Tm<0011>Tj 1 0 0 1 3533 0 Tm<0010>Tj 1 0 0 1 4613 -17 Tm<0047>Tj 1 0 0 1 4131 0 Tm<0023>Tj 1 0 0 1 5027 0 Tm<0008>Tj}
\GA{0712072A}{1255}{0712072A}{[<00380008>]TJ}
\GA{0712072C072A0717}{2929}{0712072C072A0717}{[<000D0037003D0008>]TJ}
\GA{07120730071B072207330722}{1825}{07120730071B072207330722}{1 0 0 1 0 0 Tm<0026>Tj 1 0 0 1 394 -5 Tm<003F>Tj 1 0 0 1 278 0 Tm<0027>Tj 1 0 0 1 574 0 Tm<0017>Tj 1 0 0 1 1436 -23 Tm<003E>Tj 1 0 0 1 1095 0 Tm<0008>Tj}
\GA{07120730072A}{1255}{07120730072A}{1 0 0 1 0 0 Tm<0038>Tj 1 0 0 1 866 -23 Tm<003E>Tj 1 0 0 1 525 0 Tm<0008>Tj}
\GA{071307220712072A0710}{3209}{071307220712072A0710}{[<0002003800070027000A>]TJ}
\GA{0713072A0712071D0710}{3153}{0713072A0712071D0710}{[<0004001A00080038000A>]TJ}
\GA{0715071203080722071D0722072B0710}{3641}{0715071203080722071D0722072B0710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 926 0 Tm<003A>Tj 1 0 0 1 1470 0 Tm<0027>Tj 1 0 0 1 1766 0 Tm<001A>Tj 1 0 0 1 2076 0 Tm<0027>Tj 1 0 0 1 2713 -23 Tm<0047>Tj 1 0 0 1 2372 0 Tm<0008>Tj 1 0 0 1 3102 0 Tm<000B>Tj}
\GA{0715071207120720}{2661}{0715071207120720}{[<001F00070008000B>]TJ}
\GA{07150712071707180722}{3499}{07150712071707180722}{[<0025000F000E0008000B>]TJ}
\GA{071507120726071807210717}{4309}{071507120726071807210717}{[<000E0024001000300008000B>]TJ}
\GA{0715071207260722071D072C}{3225}{0715071207260722071D072C}{[<003D001A002700300008000B>]TJ}
\GA{07150712072C072A}{2538}{07150712072C072A}{[<0037003D0008000B>]TJ}
\GA{07150713072203040712072A0710}{3748}{07150713072203040712072A0710}{1 0 0 1 0 0 Tm<0002>Tj 1 0 0 1 930 0 Tm<0038>Tj 1 0 0 1 1455 0 Tm<0007>Tj 1 0 0 1 2311 -5 Tm<0045>Tj 1 0 0 1 2195 0 Tm<0027>Tj 1 0 0 1 2491 0 Tm<000A>Tj 1 0 0 1 3209 0 Tm<000B>Tj}
\GA{071507170718071D0718}{2955}{071507170718071D0718}{[<0010001B000F000D000B>]TJ}
\GA{0715071D072007220710071D072C}{3409}{0715071D072007220710071D072C}{[<003D001B004A>60 <00270020001B>-24 <000B>]TJ}
\GA{0715071F030807200715071D0710}{3223}{0715071F030807200715071D0710}{1 0 0 1 0 0 Tm<0004>Tj 1 0 0 1 870 0 Tm<001B>Tj 1 0 0 1 1148 0 Tm<000C>Tj 1 0 0 1 1673 0 Tm<0020>Tj 1 0 0 1 2262 -20 Tm<0047>Tj 1 0 0 1 2011 0 Tm<001E>Tj 1 0 0 1 2684 0 Tm<000B>Tj}
\GA{071507210722}{1697}{071507210722}{[<00260024000B>]TJ}
\GA{071507220723071D072A03080710}{3490}{071507220723071D072A03080710}{[<00020048001A002B0028000B>]TJ}
\GA{07150722073307120730071A}{2297}{07150722073307120730071A}{1 0 0 1 0 0 Tm<0013>Tj 1 0 0 1 1069 -23 Tm<003E>Tj 1 0 0 1 727 0 Tm<0007>Tj 1 0 0 1 1584 -5 Tm<003F>Tj 1 0 0 1 1467 0 Tm<0028>Tj 1 0 0 1 1758 0 Tm<000B>Tj}
\GA{0715072307180726}{2870}{0715072307180726}{[<002F0010002C000B>]TJ}
\GA{071507290308072207230710}{3381}{071507290308072207230710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 986 0 Tm<002B>Tj 1 0 0 1 1881 0 Tm<0027>Tj 1 0 0 1 2514 -18 Tm<0047>Tj 1 0 0 1 2177 0 Tm<0036>Tj 1 0 0 1 2842 0 Tm<000B>Tj}
\GA{07150729071D07180723}{2998}{07150729071D07180723}{[<00290010001A0036000B>]TJ}
\GA{07150729071D072207180723}{3294}{07150729071D072207180723}{[<002900100027001A0036000B>]TJ}
\GA{07150729071D0723}{2405}{07150729071D0723}{[<002A001A0036000B>]TJ}
\GA{0715072A071D0718072B}{2899}{0715072A071D0718072B}{[<00390010001B0037000B>]TJ}
\GA{07150733072907360722072307330710}{3381}{07150733072907360722072307330710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1444 -51 Tm<003F>Tj 1 0 0 1 986 0 Tm<002B>Tj 1 0 0 1 1881 0 Tm<0027>Tj 1 0 0 1 2514 -18 Tm<0041>Tj 1 0 0 1 2177 0 Tm<0036>Tj 1 0 0 1 3043 -17 Tm<003F>Tj 1 0 0 1 2842 0 Tm<000B>Tj}
\GA{07150735072907390722072307350710}{3381}{07150735072907390722072307350710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1444 -51 Tm<0040>Tj 1 0 0 1 986 0 Tm<002B>Tj 1 0 0 1 1881 0 Tm<0027>Tj 1 0 0 1 2541 -98 Tm<0042>Tj 1 0 0 1 2177 0 Tm<0036>Tj 1 0 0 1 3043 -17 Tm<0040>Tj 1 0 0 1 2842 0 Tm<000B>Tj}
\GA{07170307072207180722}{2497}{07170307072207180722}{1 0 0 1 0 0 Tm<0025>Tj 1 0 0 1 678 0 Tm<0010>Tj 1 0 0 1 1276 0 Tm<0028>Tj 1 0 0 1 2031 -2 Tm<0046>Tj 1 0 0 1 1567 0 Tm<000D>Tj}
\GA{071707300718}{1540}{071707300718}{1 0 0 1 0 0 Tm<000F>Tj 1 0 0 1 1074 -2 Tm<003E>Tj 1 0 0 1 610 0 Tm<000D>Tj}
\GA{07180710071807260729072A07180723}{5378}{07180710071807260729072A07180723}{[<0029000F003800350031000F0001>85 <000F>]TJ}
\GA{07180710071D071F}{2619}{07180710071D071F}{[<001C001B0001>85 <000F>]TJ}
\GA{0718071707300718}{2150}{0718071707300718}{1 0 0 1 0 0 Tm<000F>Tj 1 0 0 1 1074 -2 Tm<003E>Tj 1 0 0 1 610 0 Tm<000D>Tj 1 0 0 1 1540 0 Tm<000F>Tj}
\GA{07180723071D072A071D07180722}{3889}{07180723071D072A071D07180722}{[<00250010001B0038001A002C000F>]TJ}
\GA{071B}{999}{071B}{[<0016>]TJ}
\GA{071D03080720072A0710}{2071}{071D03080720072A0710}{1 0 0 1 0 0 Tm<0002>Tj 1 0 0 1 930 0 Tm<0038>Tj 1 0 0 1 1455 0 Tm<0020>Tj 1 0 0 1 1918 -135 Tm<0047>Tj 1 0 0 1 1793 0 Tm<001B>Tj}
\GA{071D07210710}{2100}{071D07210710}{[<0049>60 <0023001B>]TJ}
\GA{071F07180308071F07120710}{3595}{071F07180308071F07120710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 911 0 Tm<0007>Tj 1 0 0 1 1651 0 Tm<001E>Tj 1 0 0 1 2602 -5 Tm<0047>Tj 1 0 0 1 2324 0 Tm<0010>Tj 1 0 0 1 2922 0 Tm<001E>Tj}
\GA{071F072007120710}{2662}{071F072007120710}{[<0049>75 <00070020001E>]TJ}
\GA{071F072C071203080710}{3044}{071F072C071203080710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1252 -23 Tm<0047>Tj 1 0 0 1 911 0 Tm<0008>Tj 1 0 0 1 1641 0 Tm<003D>Tj 1 0 0 1 2371 0 Tm<001E>Tj}
\GA{071F072C071D0712}{2649}{071F072C071D0712}{[<0006001B003D001E>]TJ}
\GA{0720071F}{1227}{0720071F}{[<001C0021>]TJ}
\GA{0721071007210710}{3612}{0721071007210710}{[<0049>60 <0024004A>60 <0024>]TJ}
\GA{072107150712072A07220710}{3877}{072107150712072A07220710}{[<0049>60 <002800380008000C0024>]TJ}
\GA{07210715071D0710}{2553}{07210715071D0710}{[<0004001B000C0024>]TJ}
\GA{072107150722071A0710}{3223}{072107150722071A0710}{[<004900140028000C0024>]TJ}
\GA{0721071507300712072A0733072207330710}{3937}{0721071507300712072A0733072207330710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1103 -5 Tm<003F>Tj 1 0 0 1 986 0 Tm<0028>Tj 1 0 0 1 1491 142 Tm<003F>Tj 1 0 0 1 1277 0 Tm<0038>Tj 1 0 0 1 1802 0 Tm<0008>Tj 1 0 0 1 2733 -17 Tm<003E>Tj 1 0 0 1 2532 0 Tm<000C>Tj 1 0 0 1 3057 0 Tm<0024>Tj}
\GA{07210718071907130710}{3457}{07210718071907130710}{[<0049000A001100100024>]TJ}
\GA{072107210710}{2677}{072107210710}{[<0049>60 <0023>25 <0024>]TJ}
\GA{07210722}{1158}{07210722}{[<00260024>]TJ}
\GA{072107220710}{2102}{072107220710}{[<0049>60 <00270024>]TJ}
\GA{0721072C071707130713}{4235}{0721072C071707130713}{[<0009004B000D003D0024>]TJ}
\GA{0721072C071F073007220710}{3505}{0721072C071F073007220710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 926 0 Tm<0027>Tj 1 0 0 1 1473 -20 Tm<003E>Tj 1 0 0 1 1222 0 Tm<001E>Tj 1 0 0 1 1895 0 Tm<003D>Tj 1 0 0 1 2625 0 Tm<0024>Tj}
\GA{0721072C072907150710}{3730}{0721072C072907150710}{[<0002000C0036003D0024>]TJ}
\GA{0721072C0729072A0710}{3730}{0721072C0729072A0710}{[<000200380036003D0024>]TJ}
\GA{07210730072107300710}{2677}{07210730072107300710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1408 -17 Tm<003E>Tj 1 0 0 1 926 0 Tm<0023>Tj 1 0 0 1 2281 -17 Tm<003E>Tj 1 0 0 1 1797 0 Tm<0024>Tj}
\GA{07210730072107300710071D07300710}{3941}{07210730072107300710071D07300710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1111 -135 Tm<003E>Tj 1 0 0 1 986 0 Tm<001B>Tj 1 0 0 1 1264 0 Tm<004A>Tj 1 0 0 1 2672 -17 Tm<003E>Tj 1 0 0 1 2190 0 Tm<0023>Tj 1 0 0 1 3545 -17 Tm<003E>Tj 1 0 0 1 3061 0 Tm<0024>Tj}
\GA{07210733072107330710}{2677}{07210733072107330710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1408 -17 Tm<003F>Tj 1 0 0 1 926 0 Tm<0023>Tj 1 0 0 1 2281 -17 Tm<003F>Tj 1 0 0 1 1797 0 Tm<0024>Tj}
\GA{0721073D071807190733071307330710}{3457}{0721073D071807190733071307330710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1257 44 Tm<003F>Tj 1 0 0 1 986 0 Tm<000A>Tj 1 0 0 1 1792 -5 Tm<003F>Tj 1 0 0 1 1704 0 Tm<0011>Tj 1 0 0 1 1979 0 Tm<0010>Tj 1 0 0 1 3061 -17 Tm<0043>Tj 1 0 0 1 2577 0 Tm<0024>Tj}
\GA{0722071D03080719071F0710}{2537}{0722071D03080719071F0710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 986 0 Tm<001E>Tj 1 0 0 1 1659 0 Tm<0012>Tj 1 0 0 1 2073 -122 Tm<0047>Tj 1 0 0 1 1936 0 Tm<001A>Tj 1 0 0 1 2246 0 Tm<0028>Tj}
\GA{0722071D0719071F0710}{2537}{0722071D0719071F0710}{[<0049001E0012001A0028>]TJ}
\GA{07220723071D072A03080710}{2951}{07220723071D072A03080710}{[<00020048001A002B0028>]TJ}
\GA{07220728071D071A0710}{2652}{07220728071D071A0710}{[<00490014001B00330028>]TJ}
\GA{072207300712072A07360308072B072C073307220733071D07360710}{4612}{072207300712072A07360308072B072C073307220733071D07360710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1123 -122 Tm<0041>Tj 1 0 0 1 986 0 Tm<001A>Tj 1 0 0 1 1413 -5 Tm<003F>Tj 1 0 0 1 1296 0 Tm<0028>Tj 1 0 0 1 1984 182 Tm<003F>Tj 1 0 0 1 1587 0 Tm<003D>Tj 1 0 0 1 2317 0 Tm<003B>Tj 1 0 0 1 3247 140 Tm<0041>Tj 1 0 0 1 3056 0 Tm<0048>Tj 1 0 0 1 3581 0 Tm<0007>Tj 1 0 0 1 4438 -5 Tm<003E>Tj 1 0 0 1 4321 0 Tm<0028>Tj}
\GA{07220730071D0719071F07330710}{2537}{07220730071D0719071F07330710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1237 -20 Tm<003F>Tj 1 0 0 1 986 0 Tm<001E>Tj 1 0 0 1 1659 0 Tm<0012>Tj 1 0 0 1 1936 0 Tm<001A>Tj 1 0 0 1 2363 -5 Tm<003E>Tj 1 0 0 1 2246 0 Tm<0028>Tj}
\GA{07220733071B072A}{1437}{07220733071B072A}{1 0 0 1 0 0 Tm<0038>Tj 1 0 0 1 525 0 Tm<0017>Tj 1 0 0 1 1263 -5 Tm<003F>Tj 1 0 0 1 1146 0 Tm<0028>Tj}
\GA{07230718072107290710}{3914}{07230718072107290710}{[<0004003500240010002C>]TJ}
\GA{0723071D072A071D07180722}{3279}{0723071D072A071D07180722}{[<00250010001B0038001A002C>]TJ}
\GA{07230725072A0308071D0722}{2471}{07230725072A0308071D0722}{[<0026001B0048002D002C>]TJ}
\GA{0723073307200729}{2073}{0723073307200729}{1 0 0 1 0 0 Tm<0034>Tj 1 0 0 1 845 0 Tm<0020>Tj 1 0 0 1 1641 -51 Tm<003F>Tj 1 0 0 1 1183 0 Tm<002C>Tj}
\GA{07250718071207410710}{2948}{07250718071207410710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1503 -42 Tm<0044>Tj 1 0 0 1 911 0 Tm<0008>Tj 1 0 0 1 1641 0 Tm<0010>Tj 1 0 0 1 2239 0 Tm<002E>Tj}
\GA{07250733072A0712}{2192}{07250733072A0712}{1 0 0 1 0 0 Tm<0005>Tj 1 0 0 1 958 0 Tm<0038>Tj 1 0 0 1 1705 -54 Tm<003F>Tj 1 0 0 1 1483 0 Tm<002E>Tj}
\GA{0726072A03080728071807260710}{3904}{0726072A03080728071807260710}{[<0049>75 <0031000F003200480031>]TJ}
\GA{0726072A0728071807260710}{3904}{0726072A0728071807260710}{[<0049>75 <0031000F003200380031>]TJ}
\GA{0726072B071A0710}{2687}{0726072B071A0710}{[<00490014003A0031>]TJ}
\GA{07260736072B071A07330710}{2687}{07260736072B071A07330710}{1 0 0 1 0 0 Tm<0049>Tj 1 0 0 1 1228 -84 Tm<003F>Tj 1 0 0 1 986 0 Tm<0014>Tj 1 0 0 1 1527 0 Tm<003A>Tj 1 0 0 1 2305 92 Tm<0041>Tj 1 0 0 1 2071 0 Tm<0031>Tj}
\GA{07280307}{626}{07280307}{1 0 0 1 326 -270 Tm<0046>Tj 1 0 0 1 0 0 Tm<0032>Tj}
\GA{0728030707250726071D}{2174}{0728030707250726071D}{1 0 0 1 0 0 Tm<0019>Tj 1 0 0 1 219 0 Tm<0030>Tj 1 0 0 1 839 0 Tm<002E>Tj 1 0 0 1 1874 -270 Tm<0046>Tj 1 0 0 1 1548 0 Tm<0032>Tj}
\GA{072907150721071D072C0710}{4040}{072907150721071D072C0710}{[<0003003D001A0024000C0036>]TJ}
\GA{07290723072A}{2085}{07290723072A}{[<0038002B0036>]TJ}
\GA{0729072A0308071D0722}{1746}{0729072A0308071D0722}{[<0026001B00480036>]TJ}
\GA{072A07120718072C0710}{3540}{072A07120718072C0710}{[<0003003C001000080037>]TJ}
\GA{072C07180712}{2311}{072C07180712}{[<0005000F003C>]TJ}
\GA{072C072A0730071D073307220733071D}{2145}{072C072A0730071D073307220733071D}{1 0 0 1 0 0 Tm<0019>Tj 1 0 0 1 373 -5 Tm<003F>Tj 1 0 0 1 257 0 Tm<0027>Tj 1 0 0 1 678 -135 Tm<003F>Tj 1 0 0 1 553 0 Tm<001B>Tj 1 0 0 1 1078 140 Tm<003E>Tj 1 0 0 1 863 0 Tm<0037>Tj 1 0 0 1 1402 0 Tm<003C>Tj}
\WK{SY}{ܐ̄ܚܪܳܝ}{07100304071A072A0733071D}
\WK{SY}{ܐܕܪܝܘܣ}{07100715072A071D07180723}
\WK{SY}{ܐܘܟܝܬ}{07100718071F071D072C}
\WK{SY}{ܐܘܦܝܩܘܪܘܣ}{071007180726071D07290718072A07180723}
\WK{SY}{ܐܘܦܝܩܪܘܣ}{071007180726071D0729072A07180723}
\WK{SY}{ܐܘܪܓܢܘܢ}{07100718072A0713072207180722}
\WK{SY}{ܐܠܟܣܢܕܪܘܣ}{07100720071F072307220715072A07180723}
\WK{SY}{ܐܪܒܝܐ}{0710072A0712071D0710}
\WK{SY}{ܐܪܒܝܩܘܢ}{0710072A0712071D072907180722}
\WK{SY}{ܐܪܣܚ}{0710072A0723071A}
\WK{SY}{ܐܪܣܟ}{0710072A0723071F}
\WK{SY}{ܐܪܣܡ}{0710072A07230721}
\WK{SY}{ܐܪܩܛܘܪܘܣ}{0710072A0729071B0718072A07180723}
\WK{SY}{ܐܪܫܟ}{0710072A072B071F}
\WK{SY}{ܒܒܝܬ}{07120712071D072C}
\WK{SY}{ܒܗܳܝ}{071207170733071D}
\WK{SY}{ܒܠܛܫܨܪ}{07120720071B072B0728072A}
\WK{SY}{ܒܡ̈ܘܙܓܝܗܘܢ}{071207210308071807190713071D071707180722}
\WK{SY}{ܒܪ}{0712072A}
\WK{SY}{ܒܬܪܗ}{0712072C072A0717}
\WK{SY}{ܒܰܛܢܳܢ}{07120730071B072207330722}
\WK{SY}{ܒܰܪ}{07120730072A}
\WK{SY}{ܓܢܒܪܐ}{071307220712072A0710}
\WK{SY}{ܓܪܒܝܐ}{0713072A0712071D0710}
\WK{SY}{ܕܒ̈ܢܝܢܫܐ}{0715071203080722071D0722072B0710}
\WK{SY}{ܕܒܒܠ}{0715071207120720}
\WK{SY}{ܕܒܗܘܢ}{07150712071707180722}
\WK{SY}{ܕܒܦܘܡܗ}{071507120726071807210717}
\WK{SY}{ܕܒܦܢܝܬ}{0715071207260722071D072C}
\WK{SY}{ܕܒܬܪ}{07150712072C072A}
\WK{SY}{ܕܓܢ̄ܒܪܐ}{07150713072203040712072A0710}
\WK{SY}{ܕܗܘܝܘ}{071507170718071D0718}
\WK{SY}{ܕܝܠܢܐܝܬ}{0715071D072007220710071D072C}
\WK{SY}{ܕܟ̈ܠܕܝܐ}{0715071F030807200715071D0710}
\WK{SY}{ܕܡܢ}{071507210722}
\WK{SY}{ܕܢܣܝܪ̈ܐ}{071507220723071D072A03080710}
\WK{SY}{ܕܢܳܒܰܚ}{07150722073307120730071A}
\WK{SY}{ܕܣܘܦ}{0715072307180726}
\WK{SY}{ܕܩ̈ܢܣܐ}{071507290308072207230710}
\WK{SY}{ܕܩܝܘܣ}{07150729071D07180723}
\WK{SY}{ܕܩܝܢܘܣ}{07150729071D072207180723}
\WK{SY}{ܕܩܝܣ}{07150729071D0723}
\WK{SY}{ܕܪܝܘܫ}{0715072A071D0718072B}
\WK{SY}{ܕܳܩܶܢܣܳܐ}{07150733072907360722072307330710}
\WK{SY}{ܕܵܩܹܢܣܵܐ}{07150735072907390722072307350710}
\WK{SY}{ܗ̇ܢܘܢ}{07170307072207180722}
\WK{SY}{ܗܰܘ}{071707300718}
\WK{SY}{ܘܐܘܦܩܪܘܣ}{07180710071807260729072A07180723}
\WK{SY}{ܘܐܝܟ}{07180710071D071F}
\WK{SY}{ܘܗܰܘ}{0718071707300718}
\WK{SY}{ܘܣܝܪܝܘܢ}{07180723071D072A071D07180722}
\WK{SY}{ܛ}{071B}
\WK{SY}{ܝ̈ܠܪܐ}{071D03080720072A0710}
\WK{SY}{ܝܡܐ}{071D07210710}
\WK{SY}{ܟܘ̈ܟܒܐ}{071F07180308071F07120710}
\WK{SY}{ܟܠܒܐ}{071F072007120710}
\WK{SY}{ܟܬܒ̈ܐ}{071F072C071203080710}
\WK{SY}{ܟܬܝܒ}{071F072C071D0712}
\WK{SY}{ܠܟ}{0720071F}
\WK{SY}{ܡܐܡܐ}{0721071007210710}
\WK{SY}{ܡܕܒܪܢܐ}{072107150712072A07220710}
\WK{SY}{ܡܕܝܐ}{07210715071D0710}
\WK{SY}{ܡܕܢܚܐ}{072107150722071A0710}
\WK{SY}{ܡܕܰܒܪܳܢܳܐ}{0721071507300712072A0733072207330710}
\WK{SY}{ܡܘܙܓܐ}{07210718071907130710}
\WK{SY}{ܡܡܐ}{072107210710}
\WK{SY}{ܡܢ}{07210722}
\WK{SY}{ܡܢܐ}{072107220710}
\WK{SY}{ܡܬܗܓܓ}{0721072C071707130713}
\WK{SY}{ܡܬܟܰܢܐ}{0721072C071F073007220710}
\WK{SY}{ܡܬܩܕܐ}{0721072C072907150710}
\WK{SY}{ܡܬܩܪܐ}{0721072C0729072A0710}
\WK{SY}{ܡܰܡܰܐ}{07210730072107300710}
\WK{SY}{ܡܰܡܰܐܝܰܐ}{07210730072107300710071D07300710}
\WK{SY}{ܡܳܡܳܐ}{07210733072107330710}
\WK{SY}{ܡܽܘܙܳܓܳܐ}{0721073D071807190733071307330710}
\WK{SY}{ܢܝ̈ܙܟܐ}{0722071D03080719071F0710}
\WK{SY}{ܢܝܙܟܐ}{0722071D0719071F0710}
\WK{SY}{ܢܣܝܪ̈ܐ}{07220723071D072A03080710}
\WK{SY}{ܢܨܝܚܐ}{07220728071D071A0710}
\WK{SY}{ܢܰܒܪܶ̈ܫܬܳܢܳܝܶܐ}{072207300712072A07360308072B072C073307220733071D07360710}
\WK{SY}{ܢܰܝܙܟܳܐ}{07220730071D0719071F07330710}
\WK{SY}{ܢܳܛܪ}{07220733071B072A}
\WK{SY}{ܣܘܡܩܐ}{07230718072107290710}
\WK{SY}{ܣܝܪܝܘܢ}{0723071D072A071D07180722}
\WK{SY}{ܣܥܪ̈ܝܢ}{07230725072A0308071D0722}
\WK{SY}{ܣܳܠܩ}{0723073307200729}
\WK{SY}{ܥܘܒ݁ܐ}{07250718071207410710}
\WK{SY}{ܥܳܪܒ}{07250733072A0712}
\WK{SY}{ܦܪ̈ܨܘܦܐ}{0726072A03080728071807260710}
\WK{SY}{ܦܪܨܘܦܐ}{0726072A0728071807260710}
\WK{SY}{ܦܫܚܐ}{0726072B071A0710}
\WK{SY}{ܦܶܫܚܳܐ}{07260736072B071A07330710}
\WK{SY}{ܨ̇}{07280307}
\WK{SY}{ܨ̇ܥܦܝ}{0728030707250726071D}
\WK{SY}{ܩܕܡܝܬܐ}{072907150721071D072C0710}
\WK{SY}{ܩܣܪ}{07290723072A}
\WK{SY}{ܩܪ̈ܝܢ}{0729072A0308071D0722}
\WK{SY}{ܪܒܘܬܐ}{072A07120718072C0710}
\WK{SY}{ܬܘܒ}{072C07180712}
\WK{SY}{ܬܪܰܝܳܢܳܝ}{072C072A0730071D073307220733071D}

\GlyphSourceBegin{HE}{0}{HLPOHO+NotoSerifHebrew-Regular}{-38 -276 689 873}{896}{-290}{1 [589] 2 [539] 3 [377] 4 [492] 5 [605] 6 [326] 7 [302] 8 [630] 9 [637] 10 [324] 11 [501] 12 [550] 13 [503] 14 [582] 15 [629] 16 [367] 17 [583] 18 [534] 19 [570] 20 [531] 21 [569] 22 [484] 23 [727] 24 [606] 25 [228] 26 [0] 27 [0] 28 [0] 29 [0] 30 [0] 31 [0] 32 [0] 33 [0] 34 [0]}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
34 beginbfchar
<0001> <05D0>
<0002> <05D1>
<0003> <05D2>
<0004> <05D3>
<0005> <05D4>
<0006> <05D5>
<0007> <05D6>
<0008> <05D7>
<0009> <05D8>
<000A> <05D9>
<000B> <05DA>
<000C> <05DB>
<000D> <05DC>
<000E> <05DD>
<000F> <05DE>
<0010> <05E0>
<0011> <05E1>
<0012> <05E2>
<0013> <05E4>
<0014> <05E6>
<0015> <05E7>
<0016> <05E8>
<0017> <05E9>
<0018> <05EA>
<0019> <05F3>
<001A> <05E905C1>
<001B> <05D805B0>
<001C> <05DE05B4>
<001D> <05D105B505BC>
<001E> <05E405B6>
<001F> <05E605B705BC>
<0020> <05D905B8>
<0021> <05D505B9>
<0022> <05D505BC>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{4148}
\GA{05D005D105D505F3}{1682}{05D005D105D505F3}{[<0019000600020001>]TJ}
\GA{05D005D505DB05D905EA}{2395}{05D005D505DB05D905EA}{[<0018000A000C00060001>]TJ}
\GA{05D005DC05DB05D905E805DA}{2916}{05D005DC05DB05D905E805DA}{[<000B0016000A000C000D>35 <0001>]TJ}
\GA{05D105B505BC05DC05B005D805B005E905B705C105D005E605B705BC05E8}{4000}{05D105B505BC05DC05B005D805B005E905B705C105D005E605B705BC05E8}{1 0 0 1 0 0 Tm<0016>Tj 1 0 0 1 570 0 Tm<001F>Tj 1 0 0 1 539 -57 Tm<0022>Tj 1 0 0 1 484 0 Tm<0014>Tj 1 0 0 1 1015 0 Tm<0001>Tj 1 0 0 1 1772 0 Tm<001F>Tj 1 0 0 1 2138 0 Tm<001A>Tj 1 0 0 1 1594 0 Tm<0017>Tj 1 0 0 1 2556 0 Tm<001B>Tj 1 0 0 1 2321 0 Tm<0009>Tj 1 0 0 1 3086 0 Tm<001B>Tj 1 0 0 1 2958 0 Tm<000D>Tj 1 0 0 1 3580 0 Tm<001D>Tj 1 0 0 1 3614 0 Tm<0022>Tj 1 0 0 1 3461 0 Tm<0002>Tj}
\GA{05D105B505BC05DC05B005E905B705C105D005E605B705BC05E8}{3363}{05D105B505BC05DC05B005E905B705C105D005E605B705BC05E8}{1 0 0 1 0 0 Tm<0016>Tj 1 0 0 1 570 0 Tm<001F>Tj 1 0 0 1 539 -57 Tm<0022>Tj 1 0 0 1 484 0 Tm<0014>Tj 1 0 0 1 1015 0 Tm<0001>Tj 1 0 0 1 1772 0 Tm<001F>Tj 1 0 0 1 2138 0 Tm<001A>Tj 1 0 0 1 1594 0 Tm<0017>Tj 1 0 0 1 2449 0 Tm<001B>Tj 1 0 0 1 2321 0 Tm<000D>Tj 1 0 0 1 2943 0 Tm<001D>Tj 1 0 0 1 2977 0 Tm<0022>Tj 1 0 0 1 2824 0 Tm<0002>Tj}
\GA{05D105D005E005E005D0}{2421}{05D105D005E005E005D0}{[<0001>20 <00100010>10 <00010002>]TJ}
\GA{05D105D5}{865}{05D105D5}{[<00060002>]TJ}
\GA{05D105D905D005E005D0}{2378}{05D105D905D005E005D0}{[<0001>20 <0010>10 <0001000A0002>]TJ}
\GA{05D105DE05D005DE05E8}{2840}{05D105DE05D005DE05E8}{[<0016000F>20 <0001000F>10 <0002>]TJ}
\GA{05D105E905D905E605D9}{2435}{05D105E905D905E605D9}{[<000A0014000A0017>10 <0002>]TJ}
\GA{05D205BC05D105B005D405D505BC05EA}{2433}{05D205BC05D105B005D405D505BC05EA}{[<0018>1 <0022>19 <00060005>-178 <001B>178 <0002>-48 <0022>48 <0003>]TJ}
\GA{05D205DD}{959}{05D205DD}{[<000E0003>]TJ}
\GA{05D405E905D505D4}{2263}{05D405E905D505D4}{[<0005000600170005>]TJ}
\GA{05D505D905E705D505D505DE05D4}{3085}{05D505D905E705D505D505DE05D4}{[<0005000F>20 <000600060015000A0006>]TJ}
\GA{05D505D905E705E105DE05D4}{3036}{05D505D905E705E105DE05D4}{[<0005000F00110015000A0006>]TJ}
\GA{05D605DB05D505EA}{1764}{05D605DB05D505EA}{[<0018>20 <0006000C0007>]TJ}
\GA{05D905B805EA05B505D3}{1422}{05D905B805EA05B505D3}{[<0004>-190 <001D>190 <0018>-46 <0020>46 <000A>]TJ}
\GA{05D905D105D005E805D5}{2262}{05D905D105D005E805D5}{[<0006001600010002000A>]TJ}
\GA{05D905DB05D505E005D5}{1893}{05D905DB05D505E005D5}{[<000600100006000C000A>]TJ}
\GA{05D905EA05D3}{1422}{05D905EA05D3}{[<00040018000A>]TJ}
\GA{05DB05BC05B605E405B605DC}{1613}{05DB05BC05B605E405B605DC}{[<000D>-110 <001E>120 <0013>-129 <001E>-42 <0022>171 <000C>]TJ}
\GA{05DC05D405E405E805D905D3}{2978}{05DC05D405E405E805D905D3}{[<0004000A001600130005000D>]TJ}
\GA{05DC05E005D005DC05D405D0}{3101}{05DC05E005D005DC05D405D0}{[<00010005000D>35 <0001>20 <0010000D>]TJ}
\GA{05DC05E005D605D505DC05D405D0}{3175}{05DC05E005D605D505DC05D405D0}{[<00010005000D>20 <000600070010000D>]TJ}
\GA{05DE05B405DE05B005E105B805DA05B0}{2342}{05DE05B405DE05B005E105B805DA05B0}{1 0 0 1 119 409 Tm<001B>Tj 1 0 0 1 0 0 Tm<000B>Tj 1 0 0 1 667 0 Tm<0020>Tj 1 0 0 1 501 0 Tm<0011>Tj 1 0 0 1 1327 0 Tm<001B>Tj 1 0 0 1 1084 0 Tm<000F>Tj 1 0 0 1 1958 0 Tm<001C>Tj 1 0 0 1 1713 0 Tm<000F>Tj}
\GA{05DE05B405E605B005D505D505B905EA}{2398}{05DE05B405E605B005D505D505B905EA}{[<0018>-114 <0021>134 <00060006>-139 <001B>139 <0014>-245 <001C>245 <000F>]TJ}
\GA{05DE05D005DE05E8}{2311}{05DE05D005DE05E8}{[<0016000F>20 <0001000F>]TJ}
\GA{05DE05DB05D005E005D4}{2710}{05DE05DB05D005E005D4}{[<00050010>10 <0001>20 <000C000F>]TJ}
\GA{05DE05DB05D005E005D405D0}{3299}{05DE05DB05D005E005D405D0}{[<000100050010>10 <0001>20 <000C000F>]TJ}
\GA{05DE05DE05D4}{1863}{05DE05DE05D4}{[<0005000F000F>]TJ}
\GA{05DE05DE05D9}{1582}{05DE05DE05D9}{[<000A000F000F>]TJ}
\GA{05DE05E105E405D905E7}{2675}{05DE05E105E405D905E7}{[<0015000A00130011000F>]TJ}
\GA{05DE05E205DC05D505EA}{2578}{05DE05E205DC05D505EA}{[<0018>20 <0006000D0012000F>]TJ}
\GA{05DE05E905D505DC05D7}{2795}{05DE05E905D505DC05D7}{[<0008000D>20 <00060017000F>]TJ}
\GA{05E005DB05D105D3}{1948}{05E005DB05D105D3}{[<00040002000C0010>]TJ}
\GA{05E205B505E805B605DA05B0}{1519}{05E205B505E805B605DA05B0}{1 0 0 1 119 409 Tm<001B>Tj 1 0 0 1 0 0 Tm<000B>Tj 1 0 0 1 747 0 Tm<001E>Tj 1 0 0 1 501 0 Tm<0016>Tj 1 0 0 1 1106 0 Tm<001D>Tj 1 0 0 1 985 0 Tm<0012>Tj}
\GA{05E205DC05D905D505EA}{2273}{05E205DC05D905D505EA}{[<0018>20 <0006000A000D0012>]TJ}
\GA{05E405E905D505D8}{2260}{05E405E905D505D8}{[<0009000600170013>]TJ}
\GA{05E705B605E605B605D1}{1639}{05E705B605E605B605D1}{[<0002>-80 <001E>80 <0014>-175 <001E>175 <0015>]TJ}
\GA{05E905B405C105D105BC05D505BC05E8}{2056}{05E905B405C105D105BC05D505BC05E8}{[<0016>1 <0022>19 <0006>-153 <0022>153 <0002>-233 <001C>-311 <001A>544 <0017>]TJ}
\GA{05E905C105D105D505E8}{2056}{05E905C105D105D505E8}{[<0016>20 <00060002>-544 <001A>544 <0017>]TJ}
\WK{HE}{אבו׳}{05D005D105D505F3}
\WK{HE}{אוכית}{05D005D505DB05D905EA}
\WK{HE}{אלכירך}{05D005DC05DB05D905E805DA}
\WK{HE}{בֵּלְטְשַׁאצַּר}{05D105B505BC05DC05B005D805B005E905B705C105D005E605B705BC05E8}
\WK{HE}{בֵּלְשַׁאצַּר}{05D105B505BC05DC05B005E905B705C105D005E605B705BC05E8}
\WK{HE}{באננא}{05D105D005E005E005D0}
\WK{HE}{בו}{05D105D5}
\WK{HE}{ביאנא}{05D105D905D005E005D0}
\WK{HE}{במאמר}{05D105DE05D005DE05E8}
\WK{HE}{בשיצי}{05D105E905D905E605D9}
\WK{HE}{גּבְהוּת}{05D205BC05D105B005D405D505BC05EA}
\WK{HE}{גם}{05D205DD}
\WK{HE}{השוה}{05D405E905D505D4}
\WK{HE}{ויקוומה}{05D505D905E705D505D505DE05D4}
\WK{HE}{ויקסמה}{05D505D905E705E105DE05D4}
\WK{HE}{זכות}{05D605DB05D505EA}
\WK{HE}{יָתֵד}{05D905B805EA05B505D3}
\WK{HE}{יבארו}{05D905D105D005E805D5}
\WK{HE}{יכונו}{05D905DB05D505E005D5}
\WK{HE}{יתד}{05D905EA05D3}
\WK{HE}{כֶּפֶל}{05DB05BC05B605E405B605DC}
\WK{HE}{להפריד}{05DC05D405E405E805D905D3}
\WK{HE}{לנאלהא}{05DC05E005D005DC05D405D0}
\WK{HE}{לנזולהא}{05DC05E005D605D505DC05D405D0}
\WK{HE}{מִמְסָךְ}{05DE05B405DE05B005E105B805DA05B0}
\WK{HE}{מִצְווֹת}{05DE05B405E605B005D505D505B905EA}
\WK{HE}{מאמר}{05DE05D005DE05E8}
\WK{HE}{מכאנה}{05DE05DB05D005E005D4}
\WK{HE}{מכאנהא}{05DE05DB05D005E005D405D0}
\WK{HE}{ממה}{05DE05DE05D4}
\WK{HE}{ממי}{05DE05DE05D9}
\WK{HE}{מספיק}{05DE05E105E405D905E7}
\WK{HE}{מעלות}{05DE05E205DC05D505EA}
\WK{HE}{משולח}{05DE05E905D505DC05D7}
\WK{HE}{נכבד}{05E005DB05D105D3}
\WK{HE}{עֵרֶךְ}{05E205B505E805B605DA05B0}
\WK{HE}{עליות}{05E205DC05D905D505EA}
\WK{HE}{פשוט}{05E405E905D505D8}
\WK{HE}{קֶצֶב}{05E705B605E605B605D1}
\WK{HE}{שִׁבּוּר}{05E905B405C105D105BC05D505BC05E8}
\WK{HE}{שׁבור}{05E905C105D105D505E8}

\GlyphSourceBegin{CO}{0}{IECIQO+NotoSansCoptic-Regular}{-473 -240 761 760}{1069}{-293}{1 [0] 2 [816] 3 [525] 4 [574] 5 [576] 6 [495] 7 [637] 8 [605] 9 [258] 10 [534] 11 [746] 12 [632] 13 [605] 14 [624] 15 [530] 16 [480] 17 [567] 18 [508] 19 [725] 20 [529] 21 [816]}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
20 beginbfchar
<0002> <03E3>
<0003> <03E9>
<0004> <2C81>
<0005> <2C83>
<0006> <2C89>
<0007> <2C8F>
<0008> <2C91>
<0009> <2C93>
<000A> <2C95>
<000B> <2C990304>
<000C> <2C9B>
<000D> <2C9F>
<000E> <2CA1>
<000F> <2CA3>
<0010> <2CA5>
<0011> <2CA7>
<0012> <2CA9>
<0013> <2CAB>
<0014> <2CAD>
<0015> <2CB1>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{2100}
\GA{03E92C812C912CB12CA3}{3050}{03E92C812C912CB12CA3}{[<0003000400080015000F>]TJ}
\GA{2C812C912CB12CA3}{2525}{2C812C912CB12CA3}{[<000400080015000F>]TJ}
\GA{2C892CA12C8F2CA1}{2380}{2C892CA12C8F2CA1}{[<0006000E0007000E>]TJ}
\GA{2C892CA12C8F2CA12C93}{2638}{2C892CA12C8F2CA12C93}{[<0006000E0007000E0009>]TJ}
\GA{2C912C9F2C9F2CA92CA7}{2890}{2C912C9F2C9F2CA92CA7}{[<0008000D000D00120011>]TJ}
\GA{2C912CB12C9F2CA92CA7}{3101}{2C912CB12C9F2CA92CA7}{[<00080015000D00120011>]TJ}
\GA{2C99030403E32C932CA3}{2350}{2C99030403E32C932CA3}{1 0 0 1 0 0 Tm<000B>Tj 1 0 0 1 693 18 Tm<0001>Tj 1 0 0 1 746 0 Tm<0002>Tj 1 0 0 1 1562 0 Tm<0009>Tj 1 0 0 1 1820 0 Tm<000F>Tj}
\GA{2C992C892CA52CB12CA32C8F}{3704}{2C992C892CA52CB12CA32C8F}{[<000B000600100015000F0007>]TJ}
\GA{2C992C892CAD2C932CA3}{2558}{2C992C892CAD2C932CA3}{[<000B000600140009000F>]TJ}
\GA{2CA12C8103E32CB12C9B2CA5}{3942}{2CA12C8103E32CB12C9B2CA5}{[<000E000400020015000C0010>]TJ}
\GA{2CA12C812C9F2CA12C89}{2922}{2CA12C812C9F2CA12C89}{[<000E0004000D000E0006>]TJ}
\GA{2CA12C812C9F2CA12C93}{2685}{2CA12C812C9F2CA12C93}{[<000E0004000D000E0009>]TJ}
\GA{2CA12C812CA32C9903E92C812CA7}{4140}{2CA12C812CA32C9903E92C812CA7}{[<000E0004000F000B000300040011>]TJ}
\GA{2CA12C812CA32C992C9F2CA92CA72C89}{4649}{2CA12C812CA32C992C9F2CA92CA72C89}{[<000E0004000F000B000D001200110006>]TJ}
\GA{2CA12C812CB12C9B2C89}{3141}{2CA12C812CB12C9B2C89}{[<000E00040015000C0006>]TJ}
\GA{2CA12C812CB12C9B2C93}{2904}{2CA12C812CB12C9B2C93}{[<000E00040015000C0009>]TJ}
\GA{2CA72CB12C832C89}{2454}{2CA72CB12C832C89}{[<0011001500050006>]TJ}
\GA{2CA72CB12C832C93}{2217}{2CA72CB12C832C93}{[<0011001500050009>]TJ}
\GA{2CAB2C812C992C892C9B2CB12C91}{4593}{2CAB2C812C992C892C9B2CB12C91}{[<00130004000B0006000C00150008>]TJ}
\GA{2CAB2C812CA32C992C9F2CA92C912C93}{4551}{2CAB2C812CA32C992C9F2CA92C912C93}{[<00130004000F000B000D001200080009>]TJ}
\GA{2CAD2C9F2C932C8103E92C95}{3025}{2CAD2C9F2C932C8103E92C95}{[<0014000D000900040003000A>]TJ}
\GA{2CAD2C9F2C932C812C95}{2500}{2CAD2C9F2C932C812C95}{[<0014000D00090004000A>]TJ}
\WK{CO}{ϩⲁⲑⲱⲣ}{03E92C812C912CB12CA3}
\WK{CO}{ⲁⲑⲱⲣ}{2C812C912CB12CA3}
\WK{CO}{ⲉⲡⲏⲡ}{2C892CA12C8F2CA1}
\WK{CO}{ⲉⲡⲏⲡⲓ}{2C892CA12C8F2CA12C93}
\WK{CO}{ⲑⲟⲟⲩⲧ}{2C912C9F2C9F2CA92CA7}
\WK{CO}{ⲑⲱⲟⲩⲧ}{2C912CB12C9F2CA92CA7}
\WK{CO}{ⲙ̄ϣⲓⲣ}{2C99030403E32C932CA3}
\WK{CO}{ⲙⲉⲥⲱⲣⲏ}{2C992C892CA52CB12CA32C8F}
\WK{CO}{ⲙⲉⲭⲓⲣ}{2C992C892CAD2C932CA3}
\WK{CO}{ⲡⲁϣⲱⲛⲥ}{2CA12C8103E32CB12C9B2CA5}
\WK{CO}{ⲡⲁⲟⲡⲉ}{2CA12C812C9F2CA12C89}
\WK{CO}{ⲡⲁⲟⲡⲓ}{2CA12C812C9F2CA12C93}
\WK{CO}{ⲡⲁⲣⲙϩⲁⲧ}{2CA12C812CA32C9903E92C812CA7}
\WK{CO}{ⲡⲁⲣⲙⲟⲩⲧⲉ}{2CA12C812CA32C992C9F2CA92CA72C89}
\WK{CO}{ⲡⲁⲱⲛⲉ}{2CA12C812CB12C9B2C89}
\WK{CO}{ⲡⲁⲱⲛⲓ}{2CA12C812CB12C9B2C93}
\WK{CO}{ⲧⲱⲃⲉ}{2CA72CB12C832C89}
\WK{CO}{ⲧⲱⲃⲓ}{2CA72CB12C832C93}
\WK{CO}{ⲫⲁⲙⲉⲛⲱⲑ}{2CAB2C812C992C892C9B2CB12C91}
\WK{CO}{ⲫⲁⲣⲙⲟⲩⲑⲓ}{2CAB2C812CA32C992C9F2CA92C912C93}
\WK{CO}{ⲭⲟⲓⲁϩⲕ}{2CAD2C9F2C932C8103E92C95}
\WK{CO}{ⲭⲟⲓⲁⲕ}{2CAD2C9F2C932C812C95}

\GlyphSourceBegin{ET}{0}{KNWTQU+NotoSerifEthiopic-Regular}{5 -99 830 819}{1069}{-293}{1 [694] 2 [665] 3 [704] 4 [827] 5 [679] 6 [585] 7 [639] 8 [803] 9 [639] 10 [645] 11 [806] 12 [641] 13 [578] 14 [855] 15 [696] 16 [734] 17 [706] 18 [648] 19 [661] 20 [699] 21 [268]}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
21 beginbfchar
<0001> <1208>
<0002> <120B>
<0003> <120D>
<0004> <1215>
<0005> <122B>
<0006> <122D>
<0007> <1230>
<0008> <1234>
<0009> <1235>
<000A> <1243>
<000B> <1264>
<000C> <1270>
<000D> <12A0>
<000E> <12AC>
<000F> <12AD>
<0010> <12C8>
<0011> <12CE>
<0012> <12EE>
<0013> <12F0>
<0014> <12F3>
<0015> <1361>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{3452}
\GA{1215122D1243120D}{2761}{1215122D1243120D}{[<00040006000A0003>]TJ}
\GA{12301264120B}{2110}{12301264120B}{[<0007000B0002>]TJ}
\GA{12A0122D123412351361}{2873}{12A0122D123412351361}{[<000D0006000800090015>]TJ}
\GA{12C812081270}{1959}{12C812081270}{[<0010>40 <0001>70 <000C>]TJ}
\GA{12C8120D12F01361}{2368}{12C8120D12F01361}{[<0010>40 <0003>-41 <00130015>]TJ}
\GA{12F3122B1361}{1646}{12F3122B1361}{[<001400050015>]TJ}
\GA{12F312AC12CE12351361}{3131}{12F312AC12CE12351361}{[<0014000E>36 <001100090015>]TJ}
\GA{12F312AD12EE12351361}{2950}{12F312AD12EE12351361}{[<0014000F001200090015>]TJ}
\GA{1361}{268}{1361}{[<0015>]TJ}
\WK{ET}{ሕርቃል}{1215122D1243120D}
\WK{ET}{ሰቤላ}{12301264120B}
\WK{ET}{አርሴስ፡}{12A0122D123412351361}
\WK{ET}{ወለተ}{12C812081270}
\WK{ET}{ወልደ፡}{12C8120D12F01361}
\WK{ET}{ዳራ፡}{12F3122B1361}
\WK{ET}{ዳኬዎስ፡}{12F312AC12CE12351361}
\WK{ET}{ዳክዮስ፡}{12F312AD12EE12351361}
\WK{ET}{፡}{1361}

\GlyphSourceBegin{SI}{0}{APFFNO+NotoSerif-Regular}{13 -240 610 790}{1069}{-293}{1 [355] 3 [492] 4 [535] 5 [535] 6 [547] 7 [488] 8 [651]}
\GlyphSourceData{78DA65534D681B57109EF7D6DAC58AB6CE2AFA892DF967F7C92BD9B2647957BB32B154ABC17164E29F36C64E1A132D92D5D4ADADBAD4A1B56B528A1B9F1A4C5A0A0D24219750E82597904B4EBD148CED5329D450023DB5A624A539A4B4D04A995DE142DA07C3CEBCF7E6FBE67B330B040078C80385AE3797D62E8D04BF780440BA00387EE18D52452D6E0EE38D2534730137F83B2E09FDBB689185EAE555EF16F91CFD033B5E5A9E2F7111EE57CCF760ECAB9656DF8516388FFE365A17D85C94FBA167632F6FB5649F81C0D979F0E8E3EFBEB1BFBF9C5DBC0362FD282D7301A72A0A8D85794D89DA8F98FC299E3FC4F3037871353BD8CD90020E54F4C90BA718D3F35024F320520631F218180D82E6981D1F400C916376CD90851554F73D69221E92279F600D4504F88BEE20B200A04BB2D42D4B7291DCACDD20466D97EEFC63EAB4821C22DEFB9AA310C25B86AE99869436752DE0F7F12CAD3285F74BBE80AEFB4551495967275F4E46C26ABC2BA5A8BDADFD64FF752BDA196AEFD04E0ED73AFB5B7BED9A63F5A3E4313D0EDD004145550D44F30502086C1A69C68C0C420A02CBC87EAE832209FF647C9629B136B3B7AF10DF0E7EFB80B5BAE8004FAEEE9FAAE60B977FEF4804DB59C850A23323F77A9E86D94BB7076A7F37F55D9C3C574D231BABFF411E50056487AD41668B48AB4EEDCE962DC7D6C3EF4F5D4AC6BBCD5CBE7330AAB1BE44FAB59E7C65E844C5AD9D688F16CCD5B72F546223FDED0A4B04F4F5C5F2DA20B60E3464F8091982D0F1AFA28C2328231B874F75AC41F7E7D094EA11BC63E9C2195ABBBF5C5A5C593FEECA0E6607DC72D2277AB9507CBE9AFC6075EBDAC675726A76AEF4EA7FF15D58B0213B60827A583BE247918DF902849696C9043D53488F79058F3A35545D5F796B30EBFA79C0BDF67EF29D723CC479455F52BEBE716DCB9C9B9D2AD7EB87FDA08DB924F6BC90DF904F0190514D346AD89DF91F232F04EDB693BD3EA3DB7F757A72C4C814C2C291C474E6E24A6A947D144DBA8E84DBBE0AB95FD1342DA2B8BCEEB664787A2C95539ABF4CF4E2D4C5EA9F397F440419FBF1E51AB3D5783E43F7EBB6F999649B33604C6292A44B4CE079BF2F10DCC579DBBC72653367E52C6B6626A588B72CCBCA4D8C8E4E2CDBA347DC1F16E7D63D93E3E3E35AEDB656071C3FF25E6D8BDC25F34DE2B9D3C3E51694FB1C451AD226}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
7 beginbfchar
<0001> <017F>
<0003> <0254>
<0004> <0258>
<0005> <0259>
<0006> <0292>
<0007> <A75B>
<0008> <2E3F>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{1064}
\GA{017F}{355}{017F}{[<0001>]TJ}
\GA{0254}{492}{0254}{[<0003>]TJ}
\GA{0258}{535}{0258}{[<0004>]TJ}
\GA{0259}{535}{0259}{[<0005>]TJ}
\GA{0292}{547}{0292}{[<0006>]TJ}
\GA{2E3F}{651}{2E3F}{[<0008>]TJ}
\GA{A75B}{488}{A75B}{[<0007>]TJ}
\WK{SI}{ſ}{017F}
\WK{SI}{ɔ}{0254}
\WK{SI}{ɘ}{0258}
\WK{SI}{ə}{0259}
\WK{SI}{ʒ}{0292}
\WK{SI}{⸿}{2E3F}
\WK{SI}{ꝛ}{A75B}

\GlyphSourceBegin{SX}{0}{GONCJX+NotoSansSymbols2-Regular}{51 -8 783 724}{1069}{-630}{1 [834]}
\GlyphSourceData{78DA63606460606063706060625048CFA94CDBB6CBAF1528F203886332521353E4E67C7C0A64E700B159065080BD909109C85E02C42A19B92515ACB3182601D92F809823273F3991418F4104C8FE00323537B1A28081954110C83E01C40A0C20BB9898788A58A68AC4F3DB7C65606606E963B8F2C1A11B443F0FCA9ECF60FCFF07333FD315B0AB40368100501F8BEEDF2E0606662706630663667EB049C8800962368300540FBA3C035304433C583703D07D7A60B5F140653F994E313033B03330180B2A0AAA2A0A2AC633CEFA3793D1F4DF69A6537FCD8C995280EA602EE266E06760603555363536351635165516553736556654FDF4E9C7A74F1F9E3DE300D13F3EFD7AC1000079444595}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
1 beginbfchar
<0001> <271C>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{340}
\GA{271C}{834}{271C}{[<0001>]TJ}
\WK{SX}{✜}{271C}

\input{armilla}

\usepackage{onepass}
\begin{document}
\pagestyle{zij}
\Enter{en}\pagestyle{guide}\Drop{cover}{0}{al-Battānī, The Sabian Zīj}
\thispagestyle{empty}\noindent\Series{READING EDITION IN ARABIC, LATIN AND ENGLISH}\par
\vspace*{7mm}
\noindent{\LARGE\color{Ink}al-Battānī}\par
\vskip 7mm
\noindent{\color{Ink}\GSsize{31}{40}\AR{كتاب الزيج الصابئ}\par}
\vskip 5mm
\noindent{\fontsize{27}{32}\selectfont\color{Ink}The Sabian Zīj\par}
\vskip 3.5mm
\noindent{\Large\color{Ink}Opus astronomicum\par}
\vskip 5mm\Rule\vskip 5mm
\noindent{\large al-Battānī (Albategnius, died 929) observed the sky at Raqqa on the Euphrates and wrote this handbook of astronomy: 57 chapters of rules, with their reasons, and the tables to reckon with. Here are the Arabic text and tables after the edition of Carlo Alfonso Nallino (Milan, 1899–1907); Nallino's Latin translation, commentary, notes, glossary and indexes; and an English translation of the Arabic and of all that Nallino wrote around it.\par}
\vskip 8mm
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent\Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{16}{19}\selectfont #2}\kern 4pt\hbox{\normalsize\color{Ink}#3}}\hfil\raisebox{8pt}{\normalsize\sffamily p.~\PageFor{#1}\enspace{\large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 5pt\Rule
\ReadingChoice{ar-start}{Arabic\enspace\AR{العربيّة}}{the text and the tables of the Escorial manuscript, as Nallino printed them}
\ReadingChoice{la-start}{Latin}{Nallino's translation and all that he wrote on the book, with his tables}
\ReadingChoice{en-start}{English}{the book from the Arabic, and Nallino's writings on it from his Latin}
\vskip 9mm
\noindent\begin{minipage}[t]{.47\linewidth}\Series{CONTENTS}\par\vskip 6pt\raggedright
\Go{contents}{The parts of the book, in three languages}\par\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}\Series{EDITORIAL APPENDIX}\par\vskip 6pt\raggedright
\Go{glossary}{Glossary: Arabic, Latin, English}\par\smallskip\Go{notation}{Numbers and signs}\par\smallskip\Go{made}{How the English was made}\par\smallskip\Go{edition}{Text, sources and credits}\par\end{minipage}\par
\vfill
\noindent\begin{minipage}{\linewidth}\raggedright\small The numbers in the right margin are the pages of Nallino's Arabic text; each opens the Arabic at that page, and from the Arabic the English. The bold numbers in the left margin are the pages of Nallino's Latin; each opens the same page in Latin or in English. The line at the head of each page leads to the same place in the other languages.\par\end{minipage}
\vskip 3.5mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\clearpage\Drop{contents}{0}{Contents}
\Banner{CONTENTS}{The parts of the book, in three languages}
\noindent The titles are those of the English translation. At its beginning each text has the list of its chapters in its own language. The numbers are pages of this reader and lead there.\par\medskip
\noindent\CHead\par\nobreak\vskip 3pt\Rule\vskip 3pt
{\small
\CSub{Before the text}
\CRow{}{Nallino's preface: al-Battānī's life and works, the translations and the manuscript}{}{la-part-pre}{en-part-pre}
\CRow{}{Books and manuscripts that Nallino cites; his additions and corrections to Part I}{}{la-P25}{en-P25}
\CSub{The Sabian Zīj}
\CRow{}{Opening and list of the chapters}{ar-start}{la-n1}{en-start}
\CRow{1}{On the opening of the book}{ar-c01}{la-c01}{en-c01}
\CRow{2}{On dividing the circle of the sphere, multiplication, roots, and division}{ar-c02}{la-c02}{en-c02}
\CRow{3}{On finding the lengths of the chords for the degrees of the circle, entering the halves of the chords of the doubled arcs in the tables, and all the work with them that follows from this}{ar-c03}{la-c03}{en-c03}
\CRow{4}{On finding the measure of the inclination of the ecliptic to the equator, its divisions, and its directions and ranks in ascent and descent; this is the declination of the sun from the right sphere}{ar-c04}{la-c04}{en-c04}
\CRow{5}{On finding the ascensions of the signs in the right sphere}{ar-c05}{la-c05}{en-c05}
\CRow{6}{On the properties of the lines parallel to one another and to the equator, the places on the inhabited earth whose longitude and latitude are known, and what goes with that}{ar-c06}{la-c06}{en-c06}
\CRow{7}{On finding the winter and summer risings and settings on the horizon circles of localities from the excess of the longest day or from the altitude of the pole, when one of the two is known}{ar-c07}{la-c07}{en-c07}
\CRow{8}{On finding the altitude of the pole from the excess of the longest day}{ar-c08}{la-c08}{en-c08}
\CRow{9}{On finding the excess of the longest day and the smaller excesses of the day from the altitude of the pole}{ar-c09}{la-c09}{en-c09}
\CRow{10}{On finding the altitude and the shadow, either from the other, by calculation or from the table}{ar-c10}{la-c10}{en-c10}
\CRow{11}{On finding the azimuth of the altitude and the shadow on the horizon circle for any locality you want, at all times}{ar-c11}{la-c11}{en-c11}
\CRow{12}{On finding the meridian line, which is the direction of south}{ar-c12}{la-c12}{en-c12}
\CRow{13}{On finding the ascensions of the signs in every locality in two ways, by calculation and by the table, and the further calculations that use them, inshallah}{ar-c13}{la-c13}{en-c13}
\CRow{14}{On finding the latitudes of localities by observation}{ar-c14}{la-c14}{en-c14}
\CRow{15}{On finding the altitude of the sun at noon on any day you choose}{ar-c15}{la-c15}{en-c15}
\CRow{16}{On using a measurement of the sun to find how many hours of the day have passed, and on finding the ascendant}{ar-c16}{la-c16}{en-c16}
\CRow{17}{On finding the altitude from the hours}{ar-c17}{la-c17}{en-c17}
\CRow{18}{On finding the distances of the stars from the equator and which degrees of the signs culminate with them}{ar-c18}{la-c18}{en-c18}
\CRow{19}{On finding a star’s arc of the day and the times of its hours in every locality}{ar-c19}{la-c19}{en-c19}
\CRow{20}{On finding the degree of the ecliptic with which a star rises and the one with which it sets in every locality}{ar-c20}{la-c20}{en-c20}
\CRow{21}{On using a measurement of a star to find how many hours of the night have passed, and on finding the ascendant}{ar-c21}{la-c21}{en-c21}
\CRow{22}{On finding the altitude of the stars from the hours of the night in every locality}{ar-c22}{la-c22}{en-c22}
\CRow{23}{On finding the azimuth of any star from its altitude and its position on the sphere}{ar-c23}{la-c23}{en-c23}
\CRow{24}{On finding a star’s distance from the equator and the degree that culminates with it from knowing which degree of the signs rises or sets and the amplitude of its rising and setting points on the circle of the horizon}{ar-c24}{la-c24}{en-c24}
\CRow{25}{On finding the degree in which a star lies and the latitude of the star from its distance from the equator and the degree of the zodiac that culminates with it}{ar-c25}{la-c25}{en-c25}
\CRow{26}{On finding the distances between stars as they are drawn on the sphere and their positions relative to one another, and thus finding the true distance of the moon from the sun, taking the moon’s latitude into account}{ar-c26}{la-c26}{en-c26}
\CRow{27}{On finding the length of the year and the sun’s motion during it}{ar-c27}{la-c27}{en-c27}
\CRow{28}{On finding the anomaly in the sun’s motion and, along with it, the position of its farthest distance from the center of the earth}{ar-c28}{la-c28}{en-c28}
\CRow{29}{On finding how days with their nights differ and converting one kind to the other}{ar-c29}{la-c29}{en-c29}
\CRow{30}{On the description of the moon’s spheres and the anomalies of its motions, the waxing and waning of its light, the causes of the two kinds of eclipse, and the distances of the two luminaries from the center of the earth, their diameters, and the size of their bodies when compared with the earth}{ar-c30}{la-c30}{en-c30}
\CRow{31}{On the form of the spheres of the five stars and their states}{ar-c31}{la-c31}{en-c31}
\CRow{32}{On finding the eras of the Arabs, Romans, Copts, and Persians and converting from one to another}{ar-c32}{la-c32}{en-c32}
\CRow{33}{On finding the mean position of the sun and the true position at which it is seen on the ecliptic, by the Roman and Arab eras}{ar-c33}{la-c33}{en-c33}
\CRow{34}{On finding the hours of computation in any city; these are the equal hours, called mean hours, after noon in the city of al-Raqqa}{ar-c34}{la-c34}{en-c34}
\CRow{35}{On setting up the ascendant and the twelve houses from the hours, and finding the hours from the ascendant}{ar-c35}{la-c35}{en-c35}
\CRow{36}{On finding the true position of the moon on the ecliptic}{ar-c36}{la-c36}{en-c36}
\CRow{37}{On finding the position of the northern node, called the Dragon’s Head}{ar-c37}{la-c37}{en-c37}
\CRow{38}{On finding the moon’s latitude from the belt of the signs and the directions of that latitude}{ar-c38}{la-c38}{en-c38}
\CRow{39}{On finding the parallax that occurs for the moon in longitude and latitude, the cause of its occurrence, and finding it by calculation and by table}{ar-c39}{la-c39}{en-c39}
\CRow{40}{On finding the moon’s distance from the earth by its parallax in the circle of altitude, when that parallax is known}{ar-c40}{la-c40}{en-c40}
\CRow{41}{On the seeing of the crescent at the beginnings and ends of the months, the azimuth of the position where it is seen, high or low, and the shape it presents, according to how much light it contains and to the uprightness of its two tips and their inclination from the belt of the signs}{ar-c41}{la-c41}{en-c41}
\CRow{42}{On calculating the conjunctions and oppositions of the sun and the moon by the Roman and Coptic eras and finding their times in every locality}{ar-c42}{la-c42}{en-c42}
\CRow{43}{On finding the eclipse of the moon by calculation and by table, and finding the magnitudes and times of the eclipse and the direction of the darkening and clearing on the different horizon circles of the localities}{ar-c43}{la-c43}{en-c43}
\CRow{44}{On finding the eclipse of the sun, its magnitudes and times in each locality, and the directions of its darkening and clearing, by calculation and by table}{ar-c44}{la-c44}{en-c44}
\CRow{45}{On finding the positions of the wandering stars in the ecliptic by the eras of the Arabs and the Romans}{ar-c45}{la-c45}{en-c45}
\CRow{46}{On finding the retrogradation of the wandering stars}{ar-c46}{la-c46}{en-c46}
\CRow{47}{On finding the latitudes of the five wandering stars}{ar-c47}{la-c47}{en-c47}
\CRow{48}{On finding the rising and setting of the five wandering stars, that is, their appearance and disappearance}{ar-c48}{la-c48}{en-c48}
\CRow{49}{On finding the nine configurations that the fixed stars and some of the wandering stars have with the sun}{ar-c49}{la-c49}{en-c49}
\CRow{50}{On finding the distances of the stars, their diameters, the sizes of their bodies, and the spans of their spheres, with a plain account of them in the manner of the ancients and the earliest writers}{ar-c50}{la-c50}{en-c50}
\CRow{51}{On finding by testing the motion of the fixed stars, whether they move in their sphere or their sphere moves with them, and on finding from the tables the positions of those that are needed}{ar-c51}{la-c51}{en-c51}
\CRow{52}{On what the masters of talismans said when they claimed that the sphere has a motion of displacement, advancing and retreating, and where their claim proves unsound}{ar-c52}{la-c52}{en-c52}
\CRow{53}{On finding the times of the revolutions of the years, their ascendants, and the positions of the stars when [the sun] returns to the degree it was in at the root}{ar-c53}{la-c53}{en-c53}
\CRow{54}{On finding the exact measures of the applications that depend on the latitudes of the stars}{ar-c54}{la-c54}{en-c54}
\CRow{55}{On finding the ascensions of the signs between the cardines in the quarters of the sphere}{ar-c55}{la-c55}{en-c55}
\CRow{56}{On making a horizontal instrument and a vertical instrument, with either of which you can tell, in any locality, how much of the day has passed in seasonal hours; each is also called a sundial}{ar-c56}{la-c56}{en-c56}
\CRow{57}{On concluding the book and making the egg, the brick, and the alidade for observation}{ar-c57}{la-c57}{en-c57}
\CRow{A}{On finding from the tables the beginnings of the years and months of the Arabs used for dating}{ar-c57A}{la-c57A}{en-c57A}
\CRow{B}{On finding the beginnings of the Roman months from the era of Dhū l-Qarnayn, divided by 28 with a year added}{ar-c57B}{la-c57B}{en-c57B}
\CRow{C}{On finding dates in the eras of the Arabs and the Romans, and finding each from the other, from these tables}{ar-c57C}{la-c57C}{en-c57C}
\CRow{D}{On finding the direct motion, stations, and retrogradation of the planets, and how they traverse their epicycles}{ar-c57D}{la-c57D}{en-c57D}
\CRow{E}{On finding the times and ascendants of the revolutions of the years, and how much the planets’ means at those revolutions exceed their means at the root, using the tables set out for that purpose at the end of the book}{ar-c57E}{la-c57E}{en-c57E}
\CRow{F}{On directing degrees from wherever you wish to wherever you like, approximately}{ar-c57F}{la-c57F}{en-c57F}
\CRow{G}{On finding the ascensions of the signs in the right sphere in steps of ten degrees, and the halved chords of these ascensions, to make it easy to find the ascensions of the signs for any locality you want}{ar-c57G}{la-c57G}{en-c57G}
\CRow{H}{Chapter}{ar-c57H}{la-c57H}{en-c57H}
\CSub{The tables}
\CRow{}{Nallino's notice before the tables}{ar-tab-notice}{}{en-tab-notice}
\CRow{}{Kings and caliphs}{ar-tab-chronology}{la-tf-kings}{en-tab-chronology}
\CRow{}{Weekday signs of the years and months}{}{la-tf-signs}{en-tf-signs}
\CRow{}{The years of the Hijra and of the Romans}{}{la-tf-concordance}{en-tf-concordance}
\CRow{}{Mean motions in Roman years}{}{la-tf-motions1}{en-tf-motions1}
\CRow{}{Mean syzygies in Roman years}{}{la-tf-syzygies1}{en-tf-syzygies1}
\CRow{}{Regions and cities}{ar-tab-geography}{la-tf-places}{en-tab-geography}
\CRow{}{Sines, declinations, shadows and ascensions}{}{la-tf-spherical}{en-tf-spherical}
\CRow{}{Mean motions in Arabic years}{}{la-tf-motions2}{en-tf-motions2}
\CRow{}{Equations of the Sun and the Moon}{}{la-tf-equations}{en-tf-equations}
\CRow{}{Mean syzygies in Arabic years}{}{la-tf-syzygies2}{en-tf-syzygies2}
\CRow{}{Eclipses}{}{la-tf-eclipses}{en-tf-eclipses}
\CRow{}{The figure of the seven climes}{ar-tab-climes}{la-tf-climes}{en-tab-climes}
\CRow{}{Parallaxes}{}{la-tf-parallax}{en-tf-parallax}
\CRow{}{Mean motions of the planets in Arabic years}{}{la-tf-motions3}{en-tf-motions3}
\CRow{}{Equations of the five planets}{}{la-tf-planets}{en-tf-planets}
\CRow{}{Stations of the planets}{}{la-tf-stations}{en-tf-stations}
\CRow{}{Latitudes of the planets}{}{la-tf-latitudes}{en-tf-latitudes}
\CRow{}{Appearances and disappearances of the planets}{}{la-tf-apparitions}{en-tf-apparitions}
\CRow{}{The catalogue of the fixed stars}{ar-tab-stars}{la-tf-stars}{en-tab-stars}
\CRow{}{The stars for the year 1211}{ar-tab-status1211}{la-tf-status}{en-tab-status1211}
\CRow{}{Revolutions of the years; altitudes and azimuths of the hours}{}{la-tf-revolutions}{en-tf-revolutions}
\CRow{}{The astrological figure}{ar-tab-astrological}{la-nII.299}{en-tab-astrological}
\CSub{Nallino on the text and the tables}
\CRow{}{Notes to his translation (in the Latin at the foot of the pages)}{}{la-n1}{en-part-nte}
\CRow{}{Commentary on the chapters}{}{la-part-com}{en-part-com}
\CRow{}{Preface to the tables; additions and corrections to the three parts}{}{la-part-int}{en-part-int}
\CRow{}{Notes under the tables of the places and the stars}{}{la-tf-places}{en-part-tno}
\CRow{}{Notes on the tables}{}{la-part-not}{en-part-not}
\CRow{}{Glossary of al-Battānī's Arabic}{}{la-part-glo}{en-part-glo}
\CRow{}{Indexes}{}{la-part-ind}{en-part-ind}
}
\clearpage
\pagestyle{zij}
\Enter{ar}\thispagestyle{zijfirst}
\begin{RightToLeft}{AR}\ArText
\ArTitle{النصّ العربيّ}{كتاب الزيج الصابئ}{تأليف ابي عبد اللّٰه محمّد بن سنان بن جابر الحرّانيّ المعروف بالبتّانيّ}{Arabic: \86\103\86\052\86\047\86\050 \86\047\86\104\86\062\86\112\86\054 \86\047\86\104\86\065\86\047\86\050\86\046}
\ArCenter{\Ar{1}بسم اللّٰه الرحمن الرحيم\FoOnly{fol. 1v.}}

\ArCenter{صلّى اللّٰه على النبيّ محمّد رسوله الكريم وعلى آله وصحبه وسلّم}

جامع ما وضع محمّد بن جابر بن سنان الحرّانيّ المعروف بالبَتّانيّ عفا اللّٰه عنه في حساب النجوم ومواضع مسيرها الممتحن وجملة ما فيه من الأبواب سبعة\PrNote{1}{1}{Cod. \AR{سبع}} وخمسون بابًا وهذا تفسيرها.

\ArItem{01}{ا} في صدر الكتاب\ArItemEnd

\ArItem{02}{ب} في تقسيم دائرة الفلك وضرب الأجزاء بعضها في بعض وتجذيرها وقسمتها بعضها على بعض\Ln{15}\ArItemEnd

\ArItem{03}{ج} في معرفة اقدار اوتار اجزاء الدائرة وإِثبات أنصاف اوتار أضعاف القسيّ في الجداول وما يتبع ذلك من العمل بها\ArItemEnd

\ArItem{04}{د} في مقدار ميل فلك البروج عن فلك معدّل النهار ونجزية هذا الميل وجهاته ومراتبه في صعوده وهبوطه وهو ميل الشمس عن الفلك المستقيم\ArItemEnd

\ArItem{05}{ه} في معرفة اقدار ما يطلع من فلك معدّل النهار مع قسيّ فلك البروج المفروضة\PrNote{2}{1}{Excidisse videtur \AR{في البلدان التي}} تحت معدّل النهار\Ln{20} الذي يسمَّى خطّ الاستواء وبهذه الاقدار ايضًا تمرّ البروج وتجوز في فلك نصف النهار في كلّ موضع من الارض ويسمَّى لذلك مطالع البروج في الفلك المستقيم\ArItemEnd

\ArItem{06}{و} \Ar{2}في معرفة خواصّ كلّ خطّ من الخطوط الموازية لمعدّل النهار المائل عنه الى الشمال وذكر مواضع الارض العامرة المعلومة الطول والعرض في كتاب صورة الارض\ArItemEnd

\ArItem{07}{ز} في معرفة سعة مشارق الشتاء والصيف ومغاربها من دوائر آفاق البلدان وهي القسيّ التي تكون بين فلك معدّل النهار ومواضع فلك البروج في دائرة الافق ويسمَّى سمت المطالع والمغارب من دائرة الافق\Ln{5}\ArItemEnd

\ArItem{08}{ح} في معرفة ارتفاع القطب الشماليّ من قبل زيادة النهار الاطول اذا كان مفروضًا\ArItemEnd

\ArItem{09}{ط} في معرفة زيادة \Fo{f. 2r.}النهار الاطول من قبل ارتفاع القطب المفروض\ArItemEnd

\ArItem{10}{ى} في معرفة الارتفاع والظلّ احدهما من قبل الآخر اذا كان الظلّ بسيطًا ومعرفة ذلك اذا كان الظلّ قائمًا\ArItemEnd

\ArItem{11}{يا} في معرفة سمت الارتفاع والظلّ من دائرة الافق في كلّ بلد وفي كلّ وقت من النهار في جميع\Ln{10} اجزاء فلك البروج وهو ما تقطع القوس التي تجوز على سمت الرؤس والشمس من دائرة الافق من حدّ المطلع والمغيب\ArItemEnd

\ArItem{12}{يب} في معرفة خطّ نصف النهار في كلّ بلد وهو سمت الجنوب وما يظهر معه من سمت مشرق الاعتدال ومعرفته بجهات شتَّى\ArItemEnd

\ArItem{13}{يج} في معرفة قدر ما يطلع من فلك معدّل النهار مع اجزاء فلك البروج المفروضة من الافق في كلّ\Ln{15} موضع من مواضع الارض ويسمَّى مطالع البروج في كلّ بلد وما يتبع ذلك من معرفة مطالع ايّ وجه شئت في هذه المطالع وفي مطالع الفلك المستقيم ومعرفة اجزاء فلك البروج من قبل هذه المطالع ومقدار قوس النهار والليل وساعاتها المعتدلة وازمان ساعات النهار والليل الزمانيّة وتحويل بعضها الى بعض\ArItemEnd

\ArItem{14}{يد} في معرفة عروض البلدان وهو ارتفاع القطب الشماليّ بها عن الافق بالرصد\Ln{20}\ArItemEnd

\ArItem{15}{يه} في معرفة ارتفاع الشمس في وقت إِنصاف النهار في كلّ يوم\ArItemEnd

\ArItem{16}{يو} في معرفة ما يمضي من النهار من ساعة وما يطلع من قبل قياس الشمس ومعرفة الارتفاع والظلّ القائم\ArItemEnd

\ArItem{17}{يز} في معرفة الارتفاع من قبل ما يمضي من ساعات النهار\ArItemEnd

\ArItem{18}{يج} \Ar{3}في معرفة ابعاد الكواكب الثابتة او المتحيّرة عن فلك معدّل النهار اذا كانت مائلةً عن نطاق البروج في العرض واجزاء فلك البروج التي تتوسّط السماء معها من قبل مواضعها من \Fo{f. 2v.}فلك البروج في الطول والعرض\ArItemEnd

\ArItem{19}{يط} في معرفة نصف\PrNote{1}{3}{Deest in codice.} قوس نهار احد الكواكب وهو نصف مكثه فوق الارض وتحتها ايضًا وازمان ساعاته فوق الارض وتحتها\Ln{5}\ArItemEnd

\ArItem{20}{ك} في معرفة الدرجة من فلك البروج التي يطلع معها احد الكواكب والدرجة التي معها يغيب\ArItemEnd

\ArItem{21}{كا} في معرفة ما يمضي من الليل من ساعة بقياس بعض الكواكب\ArItemEnd

\ArItem{22}{كب} في معرفة ارتفاع بعض الكواكب من قبل الساعات الماضية من الليل\ArItemEnd

\ArItem{23}{كج} في معرفة سمت احد الكواكب من قبل ارتفاعه عن الافق\ArItemEnd

\ArItem{24}{كد} في معرفة بعد احد الكواكب عن فلك معدّل النهار وما يتوسّط السماء معه من اجزاء البروج\Ln{10} من قبل معرفة سمت الموضع الذي يطلع منه او يغيب من دائرة الافق. وبه يُعْلَم ايضًا ميل الجزء من فلك البروج عن فلك معدّل النهار\ArItemEnd

\ArItem{25}{كه} في معرفة الجزء الذي فيه الكوكب من اجزاء فلك البروج وعرض الكوكب من قبل بعده عن فلك معدّل النهار والجزء الذي يتوسّط السماء معه اذا كان معلومًا\ArItemEnd

\ArItem{26}{كو} في معرفة ابعاد ما بين الكواكب على ترتيب مواضعها في الفلك في الطول والعرض\Ln{15}\ArItemEnd

\ArItem{27}{كز} في معرفة مقدار طول ازمان\PrNote{2}{3}{Cod. \AR{زمان}} السنة الشمسيّة الموجودة بالرصد وحركة الشمس الوسطى في الايّام والشهور والسنين من قبل ذلك\ArItemEnd

\ArItem{28}{كح} في معرفة اختلاف حركة الشمس وما يظهر معه من مواضع بعدها الأبعد من اجزاء البروج\ArItemEnd

\ArItem{29}{كط} في معرفة اقدار اختلاف الايّام بلياليها اذا قيس نهار يوم مع ليلته الى نهار يوم آخر مع ليلته وكيف\Ln{20} تحوَّل وتُنْقَل من بعضها الى بعض\ArItemEnd

\ArItem{30}{ل} في صفة افلاك القمر وحركاته وما يظهر فيها من الاختلاف في اوقات الاجتماعات والمقابلات \Ar{4}الشمسيّة وما يتركّب مع ذلك من الاختلاف الثاني من قبل ابعاده عن الشمس \Fo{f. 3r.}وعلل الكسوفين وبعد النيّريْن عن الارض وزيادة ضوء القمر ونقصانه ببعده عن الشمس\ArItemEnd

\ArItem{31}{لا} في صفة افلاك الكواكب المتحيّرة وحالاتها\ArItemEnd

\ArItem{32}{لب} في معرفة تأريخ العرب والروم والفرس والقبط ومعرفة بعض ذلك من بعض\ArItemEnd

\ArItem{33}{لج} في معرفة موضع الشمس الذي تُرَى فيه من فلك البروج بتأريخ الروم والعرب ايّهما شئتَ\Ln{5}\ArItemEnd

\ArItem{34}{لد} في معرفة ساعات التقويم في كلّ بلد وهي الساعات المعتدلة الوسطى التي تكون من بعد انتصاف النهار بمدينة الرَّقَّة وبها تُستخْرَج الحركات في كلّ حين فيُعْرَف وسط الكوكب في ذلك الوقت من اوقات النهار والليل وتحويل هذه الساعات الى ساعات البلدان\ArItemEnd

\ArItem{35}{له} في إِقامة الطالع والبيوت الاثناعشر من قبل ساعات النهار والليل ومعرفة الساعات من قبل الطالع\ArItemEnd

\ArItem{36}{لو} في معرفة موضع القمر الحقيقيّ من فلك البروج في كلّ يوم وفي كلّ وقت\Ln{10}\ArItemEnd

\ArItem{37}{لز} في معرفة موضع العقد الشماليّ والجنوبيّ وهما الرأس والذنب اللذين يكون عليهما مجاز القمر في العرض\ArItemEnd

\ArItem{38}{لح} في معرفة عرض القمر وهو بعده عن نطاق البروج الى جهة الجنوب والشمال\ArItemEnd

\ArItem{39}{لط} في معرفة اختلاف المنظر الذي يعرض في القمر في الطول والعرض واقداره في نواحي الافق والسبب الذي يعرض عنه ذلك فيه بجهات شتَّى\Ln{15}\ArItemEnd

\ArItem{40}{م} في معرفة بعد القمر عن الارض من قبل اختلاف منظره في دائرة الارتفاع التي فيما بين سمت الرؤس والافق القاطعة لموضع القمر من فلك البروج\ArItemEnd

\ArItem{41}{ما} في معرفة رؤية الهلال\PrNote{1}{4}{Cod. \AR{الاهلة}} في اوائل الشهور واواخرها وسمت موضعه الذي يُرَى فيه من السماء وارتفاعه عند ذلك عن الافق وصورته على ما \Fo{f. 3v.}فيه من الضوء واعتدال طرفيْه او ميلهما\ArItemEnd

\ArItem{42}{مب} في معرفة اجتماعات ومقابلات الشمس والقمر الوسطى والحقيقيّة بتأريخ الروم والقبط ايّهما شئت\Ln{20}\ArItemEnd

\ArItem{43}{مج} في معرفة الكسوفات القمريّة واقدارها واوقاتها في البلدان والناحية التي منها يبتدئ الكسوف والناحية التي منها يكون الانجلاء من دائرة القمر وصورة ذلك وعمله بالحساب والجدول\ArItemEnd

\ArItem{44}{مد} \Ar{5}في معرفة كسوف الشمس واقداره المختلفة في كلّ بلد واوقاته فيه ومعرفة الناحية التي منها يبتدئ وينجلى الكسوف من دائرة الشمس وصورة ذلك وعمله بالحساب والجدول\ArItemEnd

\ArItem{45}{مه} في معرفة مواضع الخمسة الكواكب المتحيّرة من فلك البروج في كلّ حين\ArItemEnd

\ArItem{46}{مو} في معرفة مقام الكواكب الخمسة المتحيّرة ورجوعها\ArItemEnd

\ArItem{47}{مز} في معرفة عروض الكواكب الخمسة المتحيّرة وجهاتها\Ln{5}\ArItemEnd

\ArItem{48}{مح} في معرفة ظهور الكواكب الخمسة المتحيّرة واختفائها\ArItemEnd

\ArItem{49}{مط} في معرفة الاشكال التسعة التي تكون للكواكب الثابتة وبعض المتحيّرة عند الشمس\ArItemEnd

\ArItem{50}{ن} في ذكر ابعاد الكواكب عن الارض واقطارها وعظم اجرامها وسعة افلاكها\ArItemEnd

\ArItem{51}{نا} في معرفة حركة سائر الكواكب\PrNote{1}{5}{Pro \AR{سائر الكواكب}, in capite ipso et apud Platonem legitur \AR{الكواكب الثابتة}} بالرصد ورسم مواضع ما يحتاج اليه منها في الجدول في الطول والعرض\Ln{10}\ArItemEnd

\ArItem{52}{نب} فيما ذكر اصحاب الطلسمات انّ للفلك حركة انتقال مقبلةً ومدبرةً وما يظهر فيه من الخلل\ArItemEnd

\ArItem{53}{نج} في معرفة اوقات تحاويل السنين الكائنة\PrNote{2}{5}{Cod. \AR{الكائن}} عند عودة الشمس الى الموضع الذي كانت فيه في الاصل\ArItemEnd

\ArItem{54}{ند} في تحقيق اقدار الاتّصالات التي تكون بحسب عروض الكواكب اذا ألقت الشعاع على فلك البروج\ArItemEnd

\ArItem{55}{نه} في معرفة مطالع البروج فيما بين ارباع الفلك\Ln{15}\ArItemEnd

\ArItem{56}{نو} في عمل \Fo{f. 4r.}الرخامة القائمة المسطوحة لمعرفة ساعات النهار الزمانيّة في كلّ بلد وتقويم نصبها وسمت الجنوب وكيف يُعْرَف سمت القبلة في الرخامة وهو سمت مكّة المحروسة\ArItemEnd

\ArItem{57}{نز} في ختم الكتاب وصفة ضعة الآلة التي على هيئة الفلك وتسمَّى البيْضة وضعة الآلتين اللّتان\PrNote{3}{5}{Cod. \AR{التي}} للرصد.\ArItemEnd

وهذا تفسير تفصيل الكتاب وهو سبعة وخمسون نوعًا والحمد للّٰه على عونه وصلّى اللّٰه على محمّد.\Ln{20}

\ArHead{الباب الاوّل}{01}{في صدر الكتاب\Ar{6}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\047\86\110\86\121\86\104. \86\101\86\112 \86\065\86\057\86\061 \86\047\86\104\86\103\86\052\86\047\86\050}{\AR{الباب} 1}

قال إِنّ اوّلَ ما أُبْتُدِئَ به كلُّ امر وأُسْتُفْتِحَ به كلُّ قول حمد اللّٰه جلّ ذكره والثناء عليه بآلائه\Ln{5} والصلاة على خاتم رُسُله وأنبيائه عليهم السلام ورحمة اللّٰه وبركاته. ﴿ الحمد للّٰه الذي خلق الخلائق بقدرته ودبّر الامور بمشيئته وأتقنها بحكمته ﴾ فأَحاطَ بِكُلِّ شَيْءٍ عِلْمًا\PrNote{1}{6}{Qor. LXV, 12.} وَأَحْصَى كُلَّ شَيْءٍ عَدَدًا\PrNote{2}{6}{Qor. LXXII, 28.} لا يَعْزُبُ عَنْهُ مِثْقالُ ذَرَّةٍ في ٱلسَّماواتِ وَلا في ٱلْأَرْضِ وَلا أَصْغَرُ مِنْ ذَلِكَ وَلا أَكْبَرُ إِلَّا في كِتَابٍ مُبِينٍ\PrNote{3}{6}{Qor. XXXIV, 3.} واشهدُ أَن لا اله إِلَّا اللّٰه وحْدَه لا شريكَ له واشهدُ أَنَّ محمّدًا عبده ورسوله أَرْسَلَهُ بِٱلهُدَى وَدِينِ ٱلْحَقِّ لِيُظْهِرَهُ عَلَى ٱلدِّينِ كُلِّهِ ولَوْ كَرِهَ ٱلْمُشْرِكُونَ\PrNote{4}{6}{Qor. IX, 33 et XLI, 9.} فهدى به المؤمنين وقَطَعَ بِهِ دَابِرَ ٱلكَافِرِينَ\PrNote{5}{6}{Cfr. Qor. VII, 70 et VIII, 7.}\Ln{10} وجعله حجّة على العالمين صلّى اللّٰه عليه وعلى آله الطيّبين وعلى اصحابه المنتخبين وعلى التابعين لسنّته الى يوم الدين. ﴿ امّا بعد ﴾ إِنّ من اشرف العلوم منزلةً واسناها مرتبةً واحسنها حِلْيةً واعلقها بالقلوب والمعها بالنفوس واشدّها تحديدًا للفكر والنظر وتذكيةً للفهْم ورياضةً للعقل بعد العلم بما لا يسع الانسانَ جهلُه من شرائع الدين وسنّته علْم صناعة النجوم لِمَا في ذلك من جسيم الحظّ وعظيم الانتفاع بمعرفة مُدّة السنين والشهور \Fo{f. 4v.}والمواقيت وفصول الازمان وزيادة النهار واللّيل ونقصانها ومواضع النيّريْن\Ln{15} وكسوفهما ومسير الكواكب في استقامتها ورجوعها وتبدّل اشكالها ومراتب افلاكها وسائر مناسَباتها الى ما يُدْرِك بذلك مَنْ أنعم النظر وأدام الفكر فيه من إِثبات التوحيد ومعرفة كُنْه عظمة الخالق وسَعة حكمته وجليل قدرته ولطيف صنعه قال عزّمَن قائل\PrNote{6}{6}{Cod. \AR{قابل}.} إِنَّ في خَلْقِ ٱلسَّماوَاتِ وَٱلْأَرْضِ وَٱخْتِلَافِ ٱللَّيْلِ وَٱلنَّهَارِ لَآيَاتٍ لِأُولِي ٱلْأَلْبَابِ\PrNote{7}{6}{Qor. III, 187.} وقال تبارك وتعالى تَبَارَكَ ٱلَّذِي جَعَلَ في ٱلْسَّمَآء بُرُوجًا.\PrNote{8}{6}{Qor. XXV, 62.} وقال عزّ وجلّ هُوَ ٱلَّذِي جَعَلَ ٱللَّيْلَ وَٱلْقَمَرَ نُورًا خِلْفَةً.\PrNote{9}{6}{Qor. XXV, 63.} وقال سبحانه هُوَ ٱلَّذِي جَعَلَ ٱلشَّمْسَ ضِيَاءً وَٱلْقَمَرَ نُورًا\Ln{20} وَقَدَّرَهُ مَنَازِلَ لِتَعْلَمُوا عَدَدَ ٱلسِّنِينَ وَٱلْحِسَابَ.\PrNote{10}{6}{Qor. X, 5.} وقال جلّ ذكره ٱلشَّمْسُ وَٱلْقَمَرُ بِحُسْبَانٍ\PrNote{11}{6}{Qor. LV, 4.} مع اقتصاص \Ar{7}كثير في كتاب اللّٰه عزّ وجلّ يطول وصْفه ويتّسع القول بذكره واستشهاده. ﴿ وإِنّي\PrNote{1}{7}{Cod. \AR{وان}} لمّا اطَالتُ النظر ﴾ في هذا العلم وادمنتُ الفكر فيه ووقفتُ على اختلاف الكتب الموضوعة لحركات النجوم وما تَهَيَّأَ\PrNote{2}{7}{Cod. \AR{تهي}} على بعض واضعيها من الخَلَل فيما أَصَّلوه فيها من الاعمال وما ابتنوها\PrNote{3}{7}{Cod. \AR{ابتدوها}} عليه وما اجتمع ايضًا في حركات النجوم على طول الزمان لمّا قيست أرصادها الى الأرصاد القديمة وما وُجِدَ في ميْل فلك البروج عن فلك معدِّل النهار من التقارب وما تغيّر بتغيّره من اصناف الحساب واقدار ازمان السنين واوقات\Ln{5} الفصول واتّصالات النيّريْن التي يُستدلّ عليها بازمان الكسوفات واوقاتها اجريتُ في تصحيح ذلك وإِحكامه على مذهب بطلميوس في الكتاب المعروف بالمجسطيّ بعد إنعام النَظَر وطول الفكر والرؤية مقتفيًا اثره متّبعًا ما رسمه اذ كان قد تَقَصَّى ذلك من وجوهه ودلّ على العلل والاسباب العارضة \Fo{f. 5r.}فيه بالبرهان الهندسيّ والعدديّ الذي لا تُدْفَع صحّته ولا يُشَكّ في حقيقته فأمر بالمِحْنة والاعتبار بعده وذكر انّه قد يجوز أن يُسْتَدْرَكَ عليه في أرصاده على طول الزمان كما استدرك هو على إِبَّرْخُس\PrNote{4}{7}{Cod. semper \AR{برخس}: sed ceteri Arabes ut recepi. Plato: «Abrachis».}\Ln{10} وغيره من نظرائه لجلالة الصناعة ولأنّها سمائيّة جسيمة لا تُدْرَك الّا بالتقريب ووضعتُ في ذلك كتابًا اوضحتُ فيه ما ٱستعجم وفتحتُ ما ٱستغلق وبيّنتُ ما أشكل من اصول هذا العلم وشذّ من فروعه وسهّلتُ به سبيل الهداية لمن يأثَر به ويعمل عليه في صناعة النجوم\PrNote{5}{7}{Deest in cod.} وصحّحتُ فيه حركات الكواكب ومواضعها من مِنْطَقة فلك البروج على نحو ما وجدتها بالرصد وحساب الكسوفيْن وسائر ما يُحتاج اليه من الاعمال وأَضفتُ الى ذلك غيره ممّا يُحتاج اليه وجعلتُ ٱستخراج حركات الكواكب فيه من الجداول\Ln{15} لوقت انتصاف النهار من اليوم الذي يُحْسَب فيه بمدينة الرَّقَّة وبها كان الرصد والامتحان على تحذيق ذلك كلّه إِن شاء اللّٰه تعالى وباللّٰه التوفيق.

\ArHead{الباب الثاني}{02}{في تقسيم دائرة الفلك والضرب والجذور والقسمة\Ar{8}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\106\86\112. \86\101\86\112 \86\052\86\102\86\063\86\112\86\105 \86\057\86\047\86\046\86\061\86\051 \86\047\86\104\86\101\86\104\86\103 \86\110\86\047\86\104\86\066\86\061\86\050 \86\110\86\047\86\104\86\054\86\060\86\110\86\061 \86\110\86\047\86\104\86\102\86\063\86\105\86\051}{\AR{الباب} 2}

قال إِنَّ الاوائل جزأوا دائرة الفلك بثلاثمائة وستّين جزءًا واحتجّوا في ذلك بغير حجّة منها قرْب\Ln{5} عدد هذه الاجزاء من عدد ايّام السنة التي تكمُل بمجاز الشمس على نقطة\PrNote{1}{8}{Cod. \AR{نقطته}} غير متحرّكة من الفلكَ الى ان تعود اليها وبإِنّه عددٌ له نصف وثُلْث ورُبْع وغير ذلك من الكسور التي ليست صحيحةً لكثير من الاعداد وألقوا الشمس على اربع نقط من الفلك تُوجب اعتداليْن وانقلابيْن وتقسم السنة بأربعة اقسام متباينة ربيعَ وصيف وخريف وشتاء ونسبوا كلّ نقطة منها الى الفصل الذي يحدُث عنه اجتياز الشمس بها. ولمّا كان كلّ ذي بُعْد ذا وسط وطرْفيْن كان كلّ \Fo{f. 5v.}فصل من هذه الفصول ينقسم الى\Ln{10} ثلثة اقسام ووجب لذلك ان تكون اقسام دائرة الفلك اثناعشر قسمًا ووجدوا النقطة الربيعية افضل هذه النقط واولاها بالابتداء لأنّ النهار يبتدئ منها بالزيادة من بعد الاعتدال والشمس في الصعود الى نصف فلكها الشماليّ فتقوى الحرارة وطبعُ هذا الفصل رَطْب مائل الى الحرارة مُشاكل لابتداء النشوّ وكون الاشياء فجعلوا ابتداء حساب الفلك منها. ثمّ وجدوا الصُّوَر التي تلي هذهَ الاثنا عشر قسمًا المسمّاة أبراج اثنتاعشر صورةً فسمّوا كلّ بُرْج منها بٱسم الصورة التي تليه وان كانت هذه الصُّوَر\Ln{15} قد تزول عن مواضع الابراج المسمّاة بها على طول الزمان فصار القسم الاوّل منه ﴿ الحَمَل ﴾ ثمّ ﴿ الثوْر ﴾ ثمّ ﴿ الجوْزاء ﴾ ثمّ ﴿ السَّرَطان ﴾ ثمّ ﴿ الأَسَد ﴾ ثمّ ﴿ السُّنْبُلة ﴾ ثمّ ﴿ الميزان ﴾ ثمّ ﴿ العَقْرَب ﴾ ثمّ ﴿ القوْس ﴾ ثمّ ﴿ الجَدْي ﴾ ثمّ ﴿ الدَلْو ﴾ ثمّ ﴿ الحُوت ﴾. ووجب لكلّ برج من هذا الأبراج ثلثون جزءًا فحصّته من اجزاء دائرة الفلك الثلثمائة والستّين وهذه الاجزاء تسمَّى ايضًا دَرَجًا وكلّ درجة منها تنقسم الى ستّين قسمًا تسمّى الدقائق وكلّ دقيقة منها تنقسم الى ستّين\Ln{20} قسمًا ايضًا تسمّى الثواني وكلّ ثانية منها تنقسم الى ستّين ثالثة وما بعد ذلك فعلى هذا الرسم من القسمة الى العواشر وما بعدها ممّا يتلوه من الاجناس البائنة. ﴿ وامّا معنى الضرب ﴾ فهو أن تُضاعف احدَ عدديْن \Ar{9}بقدر آحاد الآخر اعني ضرب الآحاد في الآحاد. وامّا ضرب الكسور في الآحاد فهو أن تُضاعف الكسورَ بقدر الآحاد او أن تجزّئ الآحادَ بقدر الكسور من الواحد. وامّا ضرب الكسور في الكسور فهو ان تجزّئ احدَ الكسريْن ايّهما شئتَ بقدر الكسر الآخر من الواحد. وذلك أنّ الدرج اذا ضُربت في الدرج \Fo{f. 6r.}كان ما يجتمع من الضرب درجًا واذا ضُربت في الدقائق كان دقائق واذا ضُربت في الثواني كان المجتمع ثوانيَ وكذلك ما يُضْرَب منها في الثوالث والروابع وما يتلوها فإِنّ الذي يجتمع من ذلك هو\Ln{5} من جنس الاقلّ الذي ضُرب فيه وما دون الدرج من الدقائق وغيرها فإِنّه اذا ضُرب كلّ جنس منها في نفسه كان ما يجتمع منه منحطًّا عنه بقدر انحطاطه\PrNote{1}{9}{Cod. \AR{انحظاط}} هو عن الدرج ﴿ مثال ذلك ﴾ أنّ الدقائق اذا ضُربت في الدقائق فإِنّ المجتمع ثوانٍ واذا ضُربت في الثواني كان ثوالث وكذلك ما يُضْرَب في الثوالث والروابع يجري\PrNote{2}{9}{Cod. \AR{يجزي}} على هذا الرسم في الانحطاط. وامّا الثواني فإِنّها اذا ضُربت في الثواني كان المجتمع روابع واذا ضُربت في الثوالث كان المجتمع خوامس وكلّما بعُد ذلك عن هذه الاجناس مَجْرَاه هذا\Ln{10} المجرى وعلى هذا الرسم. وكلّ عدد يجتمع من جنس من هذه الاجناس بضرب او باضافة فانّه اذا قُسِم على الستّين التي ينتهي اليها واليها\PrNote{3}{9}{Cod. \AR{انتهب}} نسبة سائر الكسور كان ما يحصُل من ذلك راجِعًا الى الجنس الذي هو اعلى منه وكلّ عدد من جنسين من هذه الاجناس او اكثر من ذلك احتيج ان يُنْقَص من احدهما اكثر ممّا فيه من العدد فانّه يُكْسَر له من الجنس الذي هو اعلى منه واحدًا فيُحْسَب ستّين جزءًا ثم يُضاف اليه ويُنْقَص من ذلك بقدر الحاجة ويحتسب بما يبقَى من ذلك مع ما بقِيَ من الجنس الاعلى.\Ln{15} فامّا الدرج فما اجتمع منها من فصول الحركات بالاضافة فانّ نسبته الى الادوار فان كان الذي يجتمع منها اكثر من دوْر واحد او ادوار ومقدار الدوْر ثلثمائة وستّون جزءًا أُسقطتْ الادوار واحتُسبتْ بما يبقى. واذا احتيج ان يُنقَص من الدرج ما لا يَفِي\PrNote{4}{9}{Cod. \AR{بقي}} به عددها أُضيف\PrNote{5}{9}{Cod. \AR{ضيف}} اليه دوْر فينقص من المجتمع بقدر الحاجة ويُحْتَسَب بما يبقى. \Fo{f. 6v.}فاذا اردتَّ ان تضرب جنسًا من اجناس الدرج او الكسور في جنس منها فتعلَم من ايّ جنس يصير ما يجتمع لك منها بهذا الجدْوَل فخذ من احد سطريْ \Over{اب} البيت المرسوْم فيه ذلك الجنس\Ln{20} الذي تريد ان تضربه في ايّ جنس شئتَ من الاجناس وأُخرج من ذلك البيت على استقامة حتّى توازيَ الجنس الآخر الذي اردتّ في البيت الذي يوازيه من اجناس الكسور فهو الجنس الذي يصير اليه ذلك الشيء الذي اجتمع لك من الضرب. ﴿ ومثال ذلك ﴾ انّك اردتّ ان تضرب روابع في

\ArFig{\adjustbox{max width=\linewidth}{\normalsize\renewcommand{\arraystretch}{1.5}\setlength{\tabcolsep}{3.2pt}\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|}\hline
\AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} \\\hline
\AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} \\\hline
\AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} \\\hline
\AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{ورابع} & \AR{ثوالث} \\\hline
\AR{روابع عشر} & \AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} \\\hline
\AR{خوامس عشر} & \AR{روابع عشر} & \AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} \\\hline
\AR{سوادس عشر} & \AR{خوامس عشر} & \AR{روابع عشر} & \AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} \\\hline
\AR{سوابع عشر} & \AR{سوادس عشر} & \AR{خوامس عشر} & \AR{روابع عشر} & \AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} \\\hline
\AR{ثوامن عشر} & \AR{سوابع عشر} & \AR{سوادس عشر} & \AR{خوامس عشر} & \AR{روابع عشر} & \AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} & \AR{ثوامن} \\\hline
\AR{تواسع عشر} & \AR{ثوامن عشر} & \AR{سوابع عشر} & \AR{سوادس عشر} & \AR{خوامس عشر} & \AR{روابع عشر} & \AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} & \AR{تواسع} \\\hline
\AR{عواشرين} & \AR{تواسع عشر} & \AR{ثوامن عشر} & \AR{سوابع عشر} & \AR{سوادس عشر} & \AR{خوامس عشر} & \AR{روابع عشر} & \AR{ثوالث عشر} & \AR{ثواني عشر} & \AR{حوادي عشر} & \AR{عواشر} \\\hline
\end{tabular}}}

\Ar{10}ثوالث فاخذتّ من جدول \Over{اب} الذي في عرض الورقة ايّ الجنسين شئت وليكن اوّلًا الثوالث فخرجت منه موازيًا للروابع في جدول \Over{اب} الذي في طول الورقة فوجدتّ في البيت الذي يوازيه سوابع وهو\Ln{20} الجنس الذي صار اليه المضروب. وكذلك لو اخذتّ من جدول \Over{اب} الروابع وخرجتْ منها بإِزاء الثوالث التي في جدول \Over{اب} الآخر وجدتّ فيه سوابع وكذلك تفعل بكلّ ما تُريد من الاجناس ان شاء اللّٰه \Fo{f. 7r.}﴿ وامّا معنى الجذر ﴾ فهو انّ جِذْرَ كلّ عدد مُطْلَق من ايّ الاعداد كان هو ما اذا ضُربَ في مثله كان المجتمع منه هو ذلك العدد المفروض. وامّا تجذير هذه الاجناس فليس بلازم لهذا الشرط \Ar{11}لما قد وصفنا ايضًا من اختلاف ما يقع من ضرب بعض هذه الاجناس في بعض بل انّما يلزَمه جنس الدرج فقط فانّ جذر الدرج هو درج ايضًا وذلك أنّ الدرج اذا ضُربت في الدرج فانّ المجتمع من ذلك درج. فامّا الكسور التي دون الدرج من سائر الاجناس الباقية فما كان منها من جنس الازواج كالثواني والروابع والسوادس وما شاكل ذلك فانّ جذره يكون من الجنس الذي هو ارفع منه بمقدار الضعف مثل الثواني التي جذرها دقائق والروابع التي جذرها ثوانٍ وامّا ما كان من جنس الافراد كالدقائق\Ln{5} والثوالث وما شاكل ذلك فليس له جذر محدود الّا أن يُبْسَط الى الجنس الذي دونه حتّى يصير الى جنس الازواج فتلرَمه هذه الشريطة كالدقائق تبسط الى الثواني وكالثوالث تُبْسَط الى الروابع. ﴿ وامّا القِسْمة ﴾ فهي ان تُعْرَف ما يكون من اضعاف الاكثر بالاقلّ اذا عُدّ الاكثر بالاقلّ وأن تُعْرف جزءُ الاقلّ من الاكثر اذا كان الاقلّ هو المقسوم\PrNote{1}{11}{Cod. ......\AR{ال}} واذا أجريْنا في ذلك الى عكس ما كنّا استعملناه في الضروب والجذور على تلك الشريطة فقسمنا درجًا على درج كان الحاصل بالقسمة درجًا. وامّا باقي\Ln{10} الاجناس التي دون الدرج فانّه اذا قُسِم الاسفل على الاعلى كيف كانت مرتبته ولِيَتْه او لم تَلِهِ فانّ الحاصل من القسمة يقع من الجنس الذي اذا ضُرب في الجنس الذي قُسم عليه كان الذي يجتمع منه عائدًا الى الجنس المقسوم كقسمة الثواني على الدقائق فانّها اذا قُسمت حصل منها دقائق وكذلك ايضًا اذا قُسمت السوادس \Fo{f. 7v.}على الروابع كان ما يحصُل ثواني. وامّا اذا قُسم جنس اعلى على اسفل فانّ الوجه في ذلك ان يُبْسَط الجنس الاعلى الى الاسفل ثمّ يُقْسَم عليه فيكون الحاصل درجًا. وكقسمة\Ln{15} الدقائق على السوادس فانّها اذا بُسطت الى السوادس ثمّ قسمت على تلك السوادس كان ما يحصُل من تلك القسمة درجًا كما وصفنا. واذا اردتَّ ان تعرِف ما يحصُل لك من قسمة اجناس الكسور المتسافلة على الاجناس التي هي ارفع منها بهذا الجَدْوَل المتقدّم ذكره فٱطلب في جدول \Over{اب} او في \Fo{f. 8r.}جدول \Over{اد}\PrNote{2}{11}{Cod. \AR{ب}} ايّهما شئت الجنس الذي تُريد ان تقسمه على جنس اعلى منه في المرتبة وَلِيَهُ او لم يَلِهِ وأُخرج بإِزائه الى\PrNote{3}{11}{Deest in cod.} ان توازي الجنس الذي هو ارفع منه في الجدول الآخر فالجنس الذي\Ln{20} تنتهي\PrNote{4}{11}{Cod. \AR{ينتهي}} اليه من أجناس الكسور فهو الذي يحصُل لك بالقسمة من المقسوم من تلك الاجناس والذي اذا ضربْتَه في الجنس الاعلى الذي قسمْتَه عليه عاد الى الجنس المقسوم. وكذلك اذا اردتّ

\ArFig{\adjustbox{max width=\linewidth}{\normalsize\renewcommand{\arraystretch}{1.5}\setlength{\tabcolsep}{3.2pt}\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|}\hline
\AR{عواشر} & \AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} \\\hline
\AR{تواسع} & \AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثولنٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} \\\hline
\AR{ثوامن} & \AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{ثوانٍ} \\\hline
\AR{سوابع} & \AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{توانٍ} & \AR{ثوالث} \\\hline
\AR{سوادس} & \AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{ثوانٍ} & \AR{ثوالث} & \AR{روابع} \\\hline
\AR{خوامس} & \AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{ثوانٍ} & \AR{ثوالث} & \AR{روابع} & \AR{خوامس} \\\hline
\AR{روابع} & \AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{ثوانٍ} & \AR{ثوالث} & \AR{روابع} & \AR{خوامس} & \AR{سوادس} \\\hline
\AR{ثوالث} & \AR{ثوانٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{ثوانٍ} & \AR{ثوالث} & \AR{روابع} & \AR{خوامس} & \AR{سوادس} & \AR{سوابع} \\\hline
\AR{ثوانٍ} & \AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{ثوانٍ} & \AR{ثوالث} & \AR{روابع} & \AR{خوامس} & \AR{سوادس} & \AR{سوابع} & \AR{ثوامن} \\\hline
\AR{دقايق} & \AR{درج} & \AR{دقايق} & \AR{ثوانٍ} & \AR{ثوالث} & \AR{روابع} & \AR{خوامس} & \AR{سوادس} & \AR{سوابع} & \AR{ثوامن} & \AR{تواسع} \\\hline
\AR{درج} & \AR{دقايق} & \AR{ثوانٍ} & \AR{ثوالث} & \AR{روابع} & \AR{خوامس} & \AR{سوادس} & \AR{سوابع} & \AR{ثوامن} & \AR{تواسع} & \AR{عواشر} \\\hline
\end{tabular}}}

\Ar{12}ان تقسِم جنسًا اعلى على اسفل فبسَطتّ الاعلى الى الاسفل ونظرت في احد الجدولين الى الجنس الذي يصير اليه ذلك المبسوط فخرجت بإِزائه الى ان توازي الجنس الذي اردتّ ان تقسمه عليه\Ln{20} حصل لك درجًا. وكذلك كلَّما قسمتَ جنسًا على مثله خرج لك درجًا ان شاء اللّٰه تعالى وباللّٰه التوفيق.

\ArHead{الباب الثالث}{03}{في معرفة اقدار اوتار اجزاء الدارة وإِثبات أنصاف اوتار أضعاف القسيّ في الجداول وجميع ما يتبع ذلك من العملْ بها.\Ln{5}\Ar{13}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\104\86\053. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\102\86\057\86\047\86\061 \86\047\86\110\86\052\86\047\86\061 \86\047\86\054\86\062\86\047\86\041 \86\047\86\104\86\057\86\047\86\061\86\051 \86\110\86\045\86\120\86\053\86\050\86\047\86\052 \86\043\86\106\86\065\86\047\86\101 \86\047\86\110\86\052\86\047\86\061 \86\043\86\066\86\071\86\047\86\101 \86\047\86\104\86\102\86\063\86\112\86\121 \86\101\86\112 \86\047\86\104\86\054\86\057\86\047\86\110\86\104 \86\110\86\054\86\105\86\112\86\071 \86\105\86\047 \86\112\86\052\86\050\86\071 \86\060\86\104\86\103 \86\105\86\106 \86\047\86\104\86\071\86\105\86\104\86\122 \86\050\86\107\86\047.}{\AR{الباب} 3}

قال قد اختلف الاوائل في مقدار قُطْر الدائرة من مُحيطها غيْرَ انّهم قرِبوه فذكر قوم انّ محيط الدائرة ثلثة امثال قُطرها وسُبع المثل. وقال آخرون انه ثلثة امثاله وعشرة اجزاء وشيء من احد وسبعين. والذي عمل عليه بطلميوس الفاضل واصحاب النجوم فهو ما بين\PrNote{1}{13}{Cod. \AR{مايتين}} هذين القدرين وهو ثلثة وعُشر المثل وربُع سُدس المثل الواحد ولسْنا مضطرّين الى علم حقيقة ذلك في وضع الاوتار اذا كانت القسيّ\Ln{10} والاوتار\PrNote{2}{13}{Deest in cod.} ليس لبعضها من بعض قدر معلوم وانّما يُعْلَم ذلك من قِبَل اوتارها ولم يضرّ علينا في ذلك ضرر في ان نفرِض القُطر كم شئنا ولذلك أنزله\PrNote{3}{13}{Cod. \AR{ما نزله}} بطلميوس مائة وعشرين جزءًا لسُهولة مخارج الحساب على هذا الرسم وعليه ايضًا نعمَل في هذا الكتاب. \Fo{f. 8v.}وقد وُضح بالبرهان انّ وَتَر السُّدس من كلّ دائرة هو مقدار نصف قُطْرها ومقدار سُدس دائرة الفلك فقد بان انّه ستون جزءًا على ما أصْل الحساب وهو بالمقدار الذي به تكون الدائرة ثلثمائة وستّين جزءًا ويكون وَتَر السُّدس ستّين جزءًا ايضًا بالمقدار\Ln{15} الذي يكون القُطْر مائة وعشرين واذا ضُرب وتر السُّدس من الدائرة في مثله ونُقص من جملة القُطر مضروبًا في مثله وأُخذ جِذْر ما يبقى كان هو وَتَر ثُلْث الدائرة. وكذلك كلّ قوْس معلومة الوتر من دائرة ما اذا ضُرب وتر تلك القوْس في نفسه ونُقص ما يجتمع من ذلك من جميع القطر مضروبًا في نفسه واخذ جذر ما يبقى كان ما يحصُل منه هو وتر القوس الباقية لتمام نصف الدائرة. وإِنّ وتر رُبْع الدائرة هو جذر ما يجتمع من ضِعْف ضرب نصف قُطرها في نفسه. وانّ وتر العُشر من كلّ دائرة\Ln{20} يكون ما يحصُل من ضرب نصف قطرها في نفسه اذا أُضيف الى ما يجتمع من ذلك رُبع قطرها مضروبًا في نفسه ثمّ أُخذ جذر الجميع فنُقص منه مقدار رُبع قطر الدائرة وما بقي هو وتر العُشر من \Ar{14}تلك الدائرة. وانّ وتر خُمْس الدائرة هو ما يكون من ضرب وتر عُشرها في نفسه اذا أُضيف الى ذلك نصف قطرها مضروبًا في نفسه واخذ جذر ما يجتمع من ذلك فيكون هو الخُمس من تلك الدائرة. وانّ كلّ قوسيْن معلومتيْن\PrNote{1}{14}{Cod. \AR{معلومين}} الوَتَريْن من دائرة يكون وتر القوس التي بينهما في التفاضل معلومًا ايضًا وذلك بأَنْ تضرب وتر كلّ واحدة\PrNote{2}{14}{Cod. \AR{واحد}} من القوسين في وتر ما يبقى لنمام الآخر الى نصف الدائرة ثمّ يُؤْخَذ الفضل الذي بينهما فيُقسَم على القطر فما حصل فهو وتر تلك القوس التي بين القوسين في\Ln{5} التفاضل. وانّ كلّ \Fo{f. 9r.}قوس معلومة الوتر من دائرة فإِنّ وتر نصفها يكون معلومًا ايضًا وذلك بأنْ تنقص وتر ما بقي لتمام تلك القوس الى نصف الدائرة من قطر الدائرة كلّه ثمّ يُؤْخذ نصف ما يبقى فيضرب في القطر كلّه ثمّ يؤخذ جذر ذلك فما حصل فهو وتر نصف تلك القوس. وانّ كلّ قوسين معلومتين الوترين من الدائرة اذا رُكّبت احداهما على الاخرى فجمعنا حتّى تصيرا قوسًا واحدة فانّ وتر تلك القوس المجموعة يكون معلومًا ايضًا وذلك بأَنْ تضرب وتر كلّ واحدة من القوسيْن في الاخرى ووتر ما\Ln{10} يبقى لتمام كلّ واحدة منهما الى نصف الدائرة في الاخرى ايضًا ثمّ يؤخذ فضل ما بينهما فيقسم على القطر كلّه فما يحصل فهو وتر ما يبقى لتمام تلك القوس المجموعة الى نصف الدائرة فاذا ضرب في نفسه ونقص من جملة القطر مضروبًا في نفسه واخذ جذر ما يبقى كان هو وتر تلك القوس المجموعة من القوسين. وعلى هذا الرسم وبهذه الجهات المذكورة تُستخرج جميع الاوتار الباقية المعلومة في نصف الدائرة. وامّا الاوتار التي ليست بمعلومة بالبرهان مثل الوتر الذي للجزء الواحد وما يتضاعف منه مثل\Ln{15} الاثنين والاربعة والثمانية وما اشبه ذلك فانّها لا تُخرَج بالحساب على طريق البرهان كما تخرج تلك القسيّ وتلك الاوتار ولكنّه يُعْلَم بالبرهان انّ نسبة وتر القوس الصغرى الى قوسها اعظم من نسبة وثر القوس العظمى الى قوسها ولمّا كان وتر الجزء والنصف ووتر النصف والرُّبع معلوميْن بالبرهان وكان ما حصل من ثُلثيْ وتر الجزء والنصف مساويًا للّذي يحصل من وتر النصف والربع جزء اذا زيد عليه مثل ثُلْثه وليس بينهما اختلاف يُحَسّ ولا يقع من قِبَله ضرر في الحساب واذا\PrNote{3}{14}{Deest in cod.} أُخِذَ وتر الثلثة ارباع\Ln{20} فزيد عليه مثل ثُلثه صار ما يجتمع من ذلك وتر الجزء الواحد \Fo{f. 9v.}فلمّا عُلم وتر الجزء الواحد على هذه الجهة صارت جميع اوتار اجزاء نصف الدائرة معلومةً ايضًا. ولمّا كان ما يُحتاج اليه في اقدار القسيّ \Ar{15}المتقاطعة في القسيّ المعلومة انّما يُعْلم باوتار أضعاف القسي المعلومة وكانت الدائرة متى قُسمت بخطّيْن يتقاطعان على مركزها على زوايا قائمة انقسمت لذلك ارباعًا متساوية على اربع زوايا يحيط بكل زاوية منها تسعين جزءًا من المحيط وخطّان يخرجان من المركز الى المحيط مقدار كل واحد منهما نصف القُطر ويحيط بالزاويتيْن القائمتين اللّتان\PrNote{1}{15}{Cod. \AR{التي}} تحت الربْعين جميعًا خطّ\PrNote{2}{15}{Cod. \AR{خطا}} مستقيم وهو القطر كلّه وبَيّنٌ انّه ضِعْف كلّ واحد من ذَيْنِك\PrNote{3}{15}{Cod. \AR{ديناك}} الخطّين المحيطين بالزاوية الواحدة القائمة التي تحت الربع الواحد فصار لذلك\Ln{5} نسبة كلّ واحد من الخطّين المحيطين بالزاوية القائمة الى القُطْر المحيط بالزاويتيْن القائمتين كنسبة رُبْع الدائرة الى نصفها وصارت لذلك اوتار القسيّ الباقية في نصف الدائرة يفصِلها القطر بفصْليْن نصفيْن ويفصِل ايضًا القسيّ معها عن جنبيْه بنصفين فتكون نسبة وتر كلّ قوس منها الى جميع القطر كنسبة نصف ذلك الوتر الذي تحت نصف تلك القوس\PrNote{4}{15}{Deest in codice.} الى نصف القطر وهو نصف وتر ضعف\PrNote{5}{15}{Cod. addit \AR{نصف}} القوس التي عن جنبَيِ القطر التي في كلّ رُبع من الربعيْن منها النصف وايّاه نعني وهو الذي نستعمل في وجوه\Ln{10} الحساب لكَيْ\PrNote{6}{15}{Cod. \AR{لكني}} لا نحناج الى تضعيف القوس فيما نحاول معرفته وانّما فعل ذلك بطلميوس لاقامة البرهان فاما نحن فانّا أخذنا نصف وَتَر ضِعْف كلّ قوس من قسيّ رُبْع الدائرة فأَثبتْناه تحت حصّة\PrNote{7}{15}{Cod. \AR{حاصة}} تلك القوس الواقعة في الربع وجعلنا تفاضُل القسيّ في الجداول بنصف جزء الى تمام التسعين الجزء \Fo{f. 10r.}التي تحيط بجميع الربع كلّه فوقع لذلك نصف وتر الجزء الواحد تحت النصف جزء ونصف وتر الستّين تحت الثلثين جزءًا ونصف وتر المائة والعشرين\PrNote{8}{15}{Cod. sine articulo.} وتحت الستّين ونصف وتر المائة والثمانين جزءًا التي هي نصف الدائرة ووترها\Ln{15} القُطر كلّه تحت التسعين التي هي اجزاء الربع كلّه وهو نصف القطر ومقداره ستّون جزءًا واليه تقع نسبة جميع هذه الاوتار المنصَّفة المذكورة المرسومة في هذا الكتاب ولكيلا يحتاج ان يتكرّر القول فِيما يستأْنف نُبين\PrNote{9}{15}{Cod. \AR{يبين}} انّ كلّما لفَظْنا به في كتابنا هذا من ذكر الاوتار فانّما نعني به هذه الاوتار المنصَّفة الّا ما خصصْناه منها بٱسمه فسمَّيْناه وَتَرًا تامًّا وهو\PrNote{10}{15}{Cod. \AR{و}} ما اقلّ جاجتنا اليه في اكثر الامر. ﴿ فاذا اردتّ ﴾ ان تعرف وتر ايّ درجة شئت من هذه الاوتار المنصَّفة من قِبَل الجداول فٱطلب في جَدْوَل الاوتار\Ln{20} المنصَّفة في سَطْر الاعداد\PrNote{11}{15}{Cod. \AR{المدد}} المتفاضلين بنصف جزء فحيث ما اصبْتَ مثل العدد الذي معك فخُذْ ما تِلْقاءَهُ من الدرج والدقائق والثواني المرسومة في جدول الاوتار فما كان فهو وتر تلك الدرج التي اردتّ \Ar{16}فإِنْ كان مع الدرج دقائق وكانت اكْثَرَ من ثلثين دقيقةً او اقلّ من ثلثين دقيقةً فخُذْ ما تلقاءَ الدرج التامَّة او الدرج والأنصاف ايّهما كانَ اقرب الى الدرج التي معك والدقائق ممّا هو اقلّ منها فما خرج تِلْقاءَهُ من جدول الاوتار فٱحفَظْه ثمّ ٱنقُص العدد الذي وجدتّ في السَّطْر من الذي معك فما بقي من الدقائق فٱضرِبْه في فضل ما بين الوتر الذي حفظتّ والوتر الذي تِلْقاءَ ما هو اكثر منه بنصف جزء فما بلغ فٱقسِمْه على ثلثين دقيقةً التي بها يتفاضل العدد في سطرَيِ القسيّ فما حصل من القسمة\Ln{5} من الدقائق والثواني فزدْه على الوتر الذي كنت حفِظتّ ان كان هو الاقلّ \Fo{f. 10v.}وأُنقصه منه ان كان هو الاكثر فما بلغ بعد الزيادة او النقصان فهو وتر تلك الدرج والدقائق التي معك. وإِن شئت أن تعرف مقدار الدقائق التي تفضُل معك كم هو من ثلثين دقيقةً فان كان نصفًا او ثُلثًا او اقلّ من ذلك او اكثر اخذتّ بقدره من تفاضل الاوتار فسلكت به ذلك المسلك في الزيادة والنقصان فما حصل فهو وتر تلك القوس التي اردتّ. ﴿ وان اردتّ ﴾ ان تعرف القسيّ من قبل هذه الاوتار فاطلب\Ln{10} مثل الوتر في جدول الاوتار فحيث ما اصبْت مثله او ما هو اقرب اليه ممّا هو اقلّ منه فخُذْ ما تلقاءَه في السطر الاوّل من سطرَيِ العدد فما كان فهي القوس التي تريد فاحفظْها ثمّ ٱنقص الوتر الذي اصبْتَ في الجداول من الوتر الذي معك فما حصل من شيء فٱضربْه في ثلثين دقيقةً فما بلغ فٱقسمه على فضل ما بين الوتر الذي اصبْت واوتر الذي يتلوه فما حصل من الدقائق والثواني فزدْه على تلك القوس التي حفظت فما بلغَت القوس\PrNote{1}{16}{Deest in cod.} فهي قوس ذلك الوتر المنصَّف الذي تريده. وان شئت فٱنظر مقدار\Ln{15} تلك الدقائق والثواني التي تفضُل معك كم تكون من فضل ما بين ذلك الوتر الذي اصبْت والوتر الذي بتلوه فما كانت من شيء اخذت بقدره من ثلثين دقيقة فردْته على القوس التي كنتَ حفظت على نحو ما تقدّم والمعنى واحد ويسمَّى هذا الباب تقويس الاوتار. ﴿ واذا اردت ﴾ ان تعرف الاوتار الراجعة من قِبَل القسيّ فٱنظر فإِن كان العدد الذي تريد ان تعرف وتره راجعًا اقلّ من تسعين درجة فٱنقصه من تسعين فما بقي فٱعرف وتره على الرسم المتقدّم فما حصل فٱنقصه من ستّين درجة التي هي\Ln{20} نصف القطر فما بقي فهو الوتر الراجع لتلك القوس. وان كان العدد اكثر من تسعين فاعرف ما زاد على تسعين \Fo{f. 11r.}فاعرف وتره فما بلغ فزده على ستّين درجة فما بلغ فهو الوتر الراجع لتلك القوس التي اردت. \Ar{17}وان اردت ان تعرف القسيّ الراجعة من قبل هذه الاوتار فانظر فان كان الوتر الذي تريد اقلّ من ستّين درجة فانقصه من ستّين فما بقي فاعرف قوسه على ذلك الرسم فما بلغت القوس فانقصه من تسعين فما بقي فهو مقدار القوس الراجعة. وان كان ذلك الوتر اكثر من ستّين\PrNote{1}{17}{Cod. \AR{تسعين}} فألْقِ منه ستّين واعرف قوسه\PrNote{2}{17}{Deest in cod.} فما حصلت فزدْه على تسعين درجة فما بلغ فهو مقدار القوس الراجعة. وليست لك حاجة في معرفة القسيّ والاوتار الى اكثر ممّا رسمتُ لك وقد تكتفي في معرفة هذه الاوتار المنصَّفة بمعرفة اوتار\Ln{5} ما بين درجة الى تسعين درجة وذلك انّ ما جاوز التسعين الى تمام المائة والثمانين فإِنّ وتره مثل وتر التسعين معكوسًا. وكذلك في الاوتار التامَّة ليس بك حاجة الى اكثر من معرفة اوتار نصف الدائرة الذي هو من جزء الى مائة وثمانين لأنّ اوتار النصف الباقي مثل اوتار المائة والثمانين معكوسة. وامّا معرفة الاوتار التامّة من قبل القسيّ والقسيّ من قبل هذه الاوتار فانّك اذا اردتّ معرفة وتر ايّ درجة شئت تامًّا اخذت نصف تلك الدرج فعرفت وتره المنصّف من الجدول فما بلغ من شيء أضعفْتَه فما\Ln{10} حصل فهو اوتر التامّ لتلك الدرج التي اردت. وان اردت ان تقوّس الاوتار التامّة بالجداول ايضًا فخذ نصف ذلك الوتر فقوّسْهُ من الجدول على تلك الجهة المتقدّمة فما حصلت القوس فأَضعفْه فما بلغ فهو قوس ذلك الوتر التامّ التي اردت. وكلّما ضُرب احد هذه الاوتار المنصّفة في نفسه ونُقص من نصف القطر مضروبًا في نفسه كان جذر ما يبقى هو وتر ما يبقى \Fo{f. 11v.}لتمام تلك القوس الى رُبع الدائرة. واذا نُقص\PrNote{3}{17}{Cod. \AR{انقص}} وتر ايّ جزء كان من هذه الاوتار المنصّفة من نصف القطر وضُرب ما يبقى في ثلثين جزءًا\Ln{15} وأُخذ جذر ذلك كان وتر نصف ما يبقى لتمام تلك القوس الى ربع الدائرة ان شاء اللّٰه.

\ArHead{الباب الرابع}{04}{في معرفة مقدار ميل فلك البروج عن فلك معدّل النهار وتجزئة هذا الميل وجهاته ومراتبه في صعوده وهبوطه وهو ميل الشمس عن الفلك المستقيم\Ln{20}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\061\86\047\86\050\86\071. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\102\86\057\86\047\86\061 \86\105\86\112\86\104 \86\101\86\104\86\103 \86\047\86\104\86\050\86\061\86\110\86\054 \86\071\86\106 \86\101\86\104\86\103 \86\105\86\071\86\057\86\121\86\104 \86\047\86\104\86\106\86\107\86\047\86\061 \86\110\86\052\86\054\86\062\86\046\86\051 \86\107\86\060\86\047 \86\047\86\104\86\105\86\112\86\104 \86\110\86\054\86\107\86\047\86\052\86\107 \86\110\86\105\86\061\86\047\86\052\86\050\86\107 \86\101\86\112 \86\065\86\071\86\110\86\057\86\107 \86\110\86\107\86\050\86\110\86\067\86\107 \86\110\86\107\86\110 \86\105\86\112\86\104 \86\047\86\104\86\064\86\105\86\063 \86\071\86\106 \86\047\86\104\86\101\86\104\86\103 \86\047\86\104\86\105\86\063\86\052\86\102\86\112\86\105}{\AR{الباب} 4}

قال إنّ ميْل فلك البروج الذي يحدّه مَدار الشمس الذي تُرَى عليه عن فلك معدِّل النهار الذي عليه مدار الكرة العظمى التي تدور على قُطْبَيْه انّما يُعْرَف برصْد الشمس وتفقُّد مجازها على نُقْطتَيْ \Ar{18}الانقلابيْن في فلك نصف النهار الذي هو دائرة وسط السماء القاطعة لقطبيْ فلك معدِّل النهار ونقطة سمت الرأس ودائرة الافق\PrNote{1}{18}{Cod. \AR{الارض}} وقد ذكر إِبَّرْخُس وحكى بطلميوس في كتابه انّ مقدار القوس التي بين منقلَبَيِ الشتاء والصيف في فلك نصف النهار سبعة واربعون جزءًا واثنتان واربعون دقيقة وانّ الميْل نصف ذلك وهو ثلثة وعشرون جزءًا واحدى وخمسون دقيقة ورصدْنا نحن في عصرنا هذا مِرارًا كثيرة بالعِضادة الطويلة واللِّبْنة المذكور عملها وضَعَتُها في كتاب المجسطيّ بعد تدقيق القسمة وإِحكام نصْب\Ln{5} الآلة بغاية ما تهيّأَ فوجدنا اقرب قُرْب الشمس بمدينة الرَّقَّة من نقطة سمت الرؤس في فلك نصف النهار اثناعشر جزءًا وستًّا وعشرين دقيقة وابعد بُعْدها تسعة وخمسين جزءًا وستًّا وثلثين دقيقة فوضَح لنا بذلك انّ مقدار القوس التي بين المنقلبيْن على الحقيقة يكون سبعة واربعين جزءًا وعشر دقائق وانّ ميْل فلك البروج عن فلك معدِّل النهار انّما يكون نصف هذه الاجزاء \Fo{f. 12r.}وهو ثلثة وعشرون جزءًا وخمس وثلثون دقيقة وهو بُعْد ما بين قطبي الفلكيْن وعليه نعمل في كتابنا هذا اذ كان عِيَانًا والاوّل خَبَرًا وبذلك\Ln{10} علمنا انّ بُعْد مدينة الرقَّة التي بها كان الرصْد عن فلك معدِّل النهار في دائرة نصف النهار ستّة وثلثون جزءًا وهو ارتفاع قطب فلك معدّل النهار الشماليّ بها عن الافق وهو ايضًا بعد فلك معدّل النهار عن نقطة سمت الرأس الى الجنوب. ﴿ فاذا اردت ﴾ ان تحسب هذا الميل فتعرفَ حصّة كلّ درجة تريد منه الى تمام تسعين درجة التي تستكمل الميل وهو \Over{كج له} فخذْ وتر درجة او درجتين او اكثر من ذلك الى تمام تسعين درجة وهو من اوّل الحَمَل الى آخر الجوْزاء فاذا عرفت وتر الدرج التي اردت فٱضربه في\Ln{15} وتر الميل كلّه فما بلغ فاقسمه على نصف القطر وهو ستّون فما حصل من القسمة فقوّسْه فما بلغت القوس فهو مقدار ميل تلك الدرجة التي اردت عن فلك معدّل النهار في فلك نصف النهار. ﴿ فاذا اردت ﴾ إِثبات ذلك في الجدول لدرجة درجة فاعرف ميل كلّ درجة تريد الى تسعين درجة فأَثبتْ ما لكلّ درجة تحتها فاذا فعلت ذلك فقد عرفت ميل جميع اجزاء فلك البروج وذلك انّ ميل ما جاوز تسعين\PrNote{2}{18}{Cod. \AR{ماية وثمانين}} الى تمام المائة والثمانين مثل ميل\PrNote{3}{18}{Deest in codice.} التسعين المرسومة معكوسًا. وما جاوز مائة وثمانين الى تمام المائتيْن والسبعين\Ln{20} فانّ ميْله كميْل التسعين مستويًا ايضًا وما جاز على المائتيْن والسبعين الى تمام الثلثمائة والستّين فانّ ميْله مثل ميل التسعين معكوسًا وقد رسمنا ذلك في الجدول على تفاضل درجة درجة وجعلنا سطور الاعداد \Ar{19}فيه اربعة اسطر اثبتنا في السطر الاوّل منها ما كان من اعداد فلك البروج من جزء الى تسعين وفي السطر الثاني ما ينقص اعداد السطر الاوّل من المائة والثمانين وفي السطر الثالث ما تزيد اعداد السطر الاوّل على المائة والثمانين مُجْمَلًا وفي السطر الرابع ما ينقص اعداد السطر \Fo{f. 12v.}الاوّل من الثلثمائة والستّين لكَىْ اذا وقع العدد في السطر الاوّل والثاني منه علمنا انّ الميل الى ناحية الشمال من فلك معدّل النهار وان وقع في السطريْن الباقيين علمنا انّه الى ناحية الجنوب. ﴿ واذا اردت ﴾ ان تعرف ميل الشمس\Ln{5} او غيرها من درج البروج فخذْ من اوّل الحَمَل الى درجة الشمس او غيرها ممّا تُريد ان تعرف ميله فما كان فهو حصّة الميل فاطلب مثله في سطور الاعداد الاربعة المرسومة في جداول الميل وخذ ما تِلْقاءَه من الدرج والدقائق والثواني المرسومة فيه فما كان فهو ميل تلك الدرج التي اردت. فان كان مع الدرج دقائق فخذْ لها بحصّتها من تفاضل على الجهة التي أريْتك في تفاضل الاوتار وذلك ان تنظر كم تكون الدقائق من ستّين دقيقة التي بها يتفاضل العدد فما كان من شيء اخذت بقدره من الفضل الذي بين\Ln{10} ميل الدرج التامّة\PrNote{1}{19}{Cod. \AR{والتامه}} وميل ما هو اكثر منها بدرجة واحدة فما حصل فانظر فان كان الميل للدرجة التي معك اقلّ زدْته عليه وان كان هو الاكثر نقصته منه فما حصل من الميل بعد الزيادة او النقصان فهو ميل الدرج والدقائق التي اردت عن فلك معدّل النهار. فان كانت من \Over{\AbjadZero{}} الى \Over{ص} فالميل زائدًا والشمس في صعود الشمال وان كانت من \Over{ص} الى \Over{قف} فالميل ناقص والشمس هابطة من الشمال وان كانت من \Over{قف} الى \Over{رع} فالميل زائد والشمس تهبُط الى الجنوب وان كانتَ من \Over{رع} الى \Over{شس} فالميل ناقص\Ln{15} والشمس تصعَد في الجنوب. وبالجملة اذا كانت حصّة الميل من \Over{\AbjadZero{}} الى \Over{قف} فالميل شماليّ ومتى كانت من \Over{قف} الى \Over{شس} فالميل جنوبيّ. وبهذا الحساب تعرف ميل الشمس وجهتها وصعودها وهبوطها. وقد قسموا الميل ستّ مراتب في الصعود *والهبوط وجعلوا كلّ خمس عشرة درجة من مسير الشمس في كل ربْع من هذه الارباع مرتبةً من مراتب الصعود والهبوط الى تمام التسعين\PrNote{2}{19}{Cod. sine articulo.} درجة التي تستكمل الستّ\FoOnly{f. 13r.} مراتب فاذا كانت في الخمس عشرة درجة الاوّلة من احد الارباع قالوا إِنّها في المرتبة الاولى واذا كانت\Ln{20} في الخمس عشرة درجة الثانية قالوا إِنّها في المرتبة الثانية الى بلوغ المرتبة السادسة.

\ArHead{الباب الخامس}{05}{في معرفة مطالع البروج في الفلك المستقيم\Ln{5}\Ar{20}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\056\86\047\86\105\86\063. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\067\86\047\86\104\86\071 \86\047\86\104\86\050\86\061\86\110\86\054 \86\101\86\112 \86\047\86\104\86\101\86\104\86\103 \86\047\86\104\86\105\86\063\86\052\86\102\86\112\86\105}{\AR{الباب} 5}

قال اذا اردتَّ معرفة مقدار ما يطلع من ازمان فلك معدِّل النهار الثلثمائة والستين مع الاجزاء المفروضة من فلك البروج وهو مطالع البروج في موضع خطّ الاستواء وهو الموضع الذي لا عرضَ له وعليه مَدار فلك معدّل النهار فاللّيل والنهار في جميع ايّام السنة فيه مستويَانِ ابدًا ومَمرّ البروج في وسط السماء في كل بلد من البلدان يكون بقدر طلوعها في هذا الخطّ وبه تمرّ ايضا في وسط السماء هناك ولذلك سُمّيتْ بمطالع البروج في الفلك المستقيم وكلّ ثلثة بروج فانّ طلوعها في الفلك المستقيم مع\Ln{10} تسعين زمانًا من ازمان معدّل النهار. ﴿ فاذا اردت ﴾ ان تحسب مطالع ايّ درجة شئت من درج البروج في الفلك المستقيم فخذ الميل كلّه وهو \Over{كج له} فاعرف وتره وهو وتر الميل كلّه ثم انقص الميل كلّه من تسعين واعرف وتر ما يبقى وهو وتر تمام الميل كلّه ثم خذ من اوّل الحمل الى الدرجة التي تريد فاعرف ميل نلك الدرجة فما كان فاعرف وتره وهو وتر ميل الدرجة ثم انقص ميل الدرجة من تسعين واعرف وتر ما يبقى وهو وتر تمام ميل الدرجة ثم اضرب وتر\PrNote{1}{20}{Cod. \AR{وتر تمام}} ميل الدرجة في وتر تمام الميل\Ln{15} كلّه فما بلغ فاقسمه على وتر الميل كلّه فما حصل فاضربه في نصف القطر وهو ستّون فما بلغ فاقسمه على وتر تمام ميل الدرجة فما حصل فقوّسْه فما بلغت القوس فهو \Fo{f. 13v.}مقدار ما يطلع في فلك معدّل النهار من اوّل الحمل الى تلك الدرجة التي اردت. فان كنت حسبت لثلثين درجة فهو مطالع برج الحَمَل كلّه وان كنت حسبت لستّين فهو مطالع الحَمَل والثوْر جميعًا فأَلْقِ منه مطالع الحمل تبقى مطالع الثوْر ثم انقص مطالع الحمل والثور جميعًا من تسعين فما بقي فهو مطالع الجوْزاء. فاذا عرفت مطالع الحمل فانّ\Ln{20} مطالع السُّنْبُلة والحُوت والميزان مثله ومطالع الأسَد والدَّلْو والعَقْرَب مثل مطالع الثور ومطالع القوْس والجَدْي والسَّرَطان مثل مطالع الجوزاء وعلى هذا الرسم تَستخرج مطالع درجة بدرجة وتُثْبِت ذلك \Ar{21}في الجداول وتَبتدئ من اوّل الجدْي لكيْ تعلم مطالع البروج في وسط السماء لكلّ بلد منه ويكون العدد الذي يُعلم به ما يتوسّط السماء وما يطلع من الاجزاء\PrNote{1}{21}{Cod. \AR{الافق}} في كلّ بلد عددًا واحدًا بعينه وسنُبين كيف تَجَدْوَل المطالع عند ذكر مطالع البروج في الاقاليم لكيْلا يتكرّر القول.

\ArHead{الباب السادس\Ln{5}}{06}{في خواصّ الخطوط المتوازية الموازية لمعدّل النهار ومواضع الارض العامرة المعلومة في الطول والعرض وما يتبع ذلك}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\057\86\063. \86\101\86\112 \86\056\86\110\86\047\86\065\86\121 \86\047\86\104\86\056\86\067\86\110\86\067 \86\047\86\104\86\105\86\052\86\110\86\047\86\062\86\112\86\051 \86\047\86\104\86\105\86\110\86\047\86\062\86\112\86\051 \86\104\86\105\86\071\86\057\86\121\86\104 \86\047\86\104\86\106\86\107\86\047\86\061 \86\110\86\105\86\110\86\047\86\066\86\071 \86\047\86\104\86\047\86\061\86\066 \86\047\86\104\86\071\86\047\86\105\86\061\86\051 \86\047\86\104\86\105\86\071\86\104\86\110\86\105\86\051 \86\101\86\112 \86\047\86\104\86\067\86\110\86\104 \86\110\86\047\86\104\86\071\86\061\86\066 \86\110\86\105\86\047 \86\112\86\052\86\050\86\071 \86\060\86\104\86\103}{\AR{الباب} 6}

قال ينبغي ان نبتدئ بذكر فلك معدّل النهار ثمّ ذكر الافلاك الباقية المائلة عنه الى ناحية الشمال\Ln{10} وما يُسامِت هذه الافلاك من مواضع الارض فنقول إِنّ الخطّ الذي تحت فلك معدّل النهار من الارض هو الخطّ الذي يسمَّى خطّ الاستواء وهو الذي لا عرضَ له ومَدار فلك معدّل النهار عليه وفوقه من المشرق الى المغرب والنهار واللّيل فيه مستويان ابدًا في جميع ايّام السنة كما ذكرنا بدئًّا وهذا الخطّ وحده فقط اذا جازت عليه الشمس اعتدل النهار والليل وتساويا في الحِسّ في جميع الارض والشمس عند ذلك تقع على النقطة المشتركة من فلك البروج وفلك معدّل النهار \Fo{f. 14r.}وذلك انّه موضع تقاطُع\Ln{15} الفلكيْن وهي نقطة رأس ]الحَمَل ورأس[\PrNote{2}{21}{Deest in cod.} الميزان وعند ذلك فقط تظَلّ الشمس فوق رؤس من كان يسكُن هذا الخطّ في اوقات انتصاف النهار ولا يكون للقائمين عند ذلك هناك ظلّ واذا كان مَجْرَى الشمس في نصف فلك البروج الشماليّ كان ميل أظلال القائمين في وقت انتصاف النهار هناك الى ناحية الجنوب واذا كان مجراها في النصف الجنوبيّ من فلك البروج كان ميل الأظلال حينئذ في اوقات انتصاف النهار الى ناحية الشمال وهذا الخطّ وحده فقط هو الذي يُحدّ ناحية الجنوب من جميع الرُّبْع\Ln{20} المسكون. وايضًا فانّ جميع الكواكب تطلع وتغرُب هنالك لأنّ قطبَيِ الكرة تكون هناك في نفس دائرة الأُفق ودوْر الفلك هناك دَوْلابيّ وهو السَّنْويّ. وليس بمعلوم على الحقيقْة انّ هذا الخطّ من الارض \Ar{22}المسكون لأنّه لم نَرَ أحدًا يُزْعَم انّه انتهى اليه في زماننا هذا ولا ذكر بطلميوس ذلك في كتابه ولكنّه معروف عند اهل الفهم انّ مِزاج هذا الخطّ معتدل لأنّ الشمس لا تبعَد عنه بُعْدًا مفرِطًا ولا يطول اظلالُها على سمته لسُرْعة مَمرّها عند ذلك في الميْل فلذلك يكون الصيْف والشتاء فيه حَسَنَيِ المزاج. فقد يظهر مثل ما وصفنا فيما قرِب منه مثل بلد صَنْعاءَ وعَدَن وغيرهما من بلد اليَمَن التي تقرَب اليه. ﴿ وامّا سائر الخطوط الباقية ﴾ المائلة عن هذا الخطّ الى ناحية الشمال وهي الخطوط المتوازية الموازية\Ln{5} لهذا الخطّ المذكور فانّ جميع الكواكب التي تقع في خطّ منها في الدائرة التي مركزها قطب فلك معدّل النهار الشماليّ المخطوطة ببُعْد ارتفاع القطب في ذلك الخطّ عن الأُفق لا تغيب في ذلك الخطّ بتّةً. والكواكب الخارجة عن هذه الدائرة فما كان منها قريبًا من هذه الدائرة فقد يُرَى في اللّيلة مرّتيْن في اوّل اللّيل مرّةً وفي آخره اخرى \Fo{f. 14v.}ويغيب فيما بين ذلك والكواكب التي على سمت الرؤس منها هي التي تقطع من الفلك الذي على قطبَيْ معدّل النهار قوسًا فيما بين الكوكب وبيْن معدّل النهار مساويةً لما\Ln{10} بين الخطّ وبين معدّل النهار. والكواكب الأَبَديّة الخَفاء هي التي تقع في الدائرة التي مركزها قطب معدّل النهار الجنوبيّ المخطوطة ببعد انخفاض القطب عن الافق وامّا سائر الكواكب الباقية الخارجة عن هذه الصفة فانّها تطلع وتغيب ولذلك اذا رُصِد احد الكواكب التي تكون في الدائرة التي مركزها قطب فلك معدّل النهار الشماليّ المخطوطة ببعد ارتفاع القطب عن الأُفق فأُخذ ارتفاعه اعلى ما يكون وذلك عند مجازه على خطّ وسط السماء\PrNote{1}{22}{Cod. \AR{وتر الضياء}} من فوْق القطب حيث يكون بين سمت الرؤس والقطب\Ln{15} ثمّ أُمهل حتّى يصير على خطّ وسط السماء من تحت القطب فيما بين القطب والافق وذلك اخفض وأُخذ ارتفاعه عند ذلك فعُلم ما بين الارتفاعيْن من الفضل فزِيد نصفه على اقلّ الارتفاعين كان ذلك هو ارتفاع القطب الشماليّ عن الافق هناك. وكذلك إِن جُمع ايضًا الارتفاعان جميعًا ثمّ أُخذ نصف ما يجتمع منهما كان هو ارتفاع القطب وهو يكون عرض ذلك الموضع في الشمال. ﴿ وكلّ خطّ من هذه الخطوط ﴾ يكون بُعده عن معدّل النهار اقلّ من الميل فانّ الشمس تجوز على سمت الرؤس في\Ln{20} كلّ خطّ منها في السنة مرّتين وذلك معروف من جدول الميل وفي ايّ اجزاء فلك البروج يكون ذلك اعني الجزء الذي تكون الشمس فيه يومئذٍ لانّها اذا كانت في اوّل برج الحَمَل او الميزان كان مجازها \Ar{23}في وقت انتصاف النهار على سمت الرؤس في خطّ الاستواء كما قد تقدّم القول فيه ايضًا وذلك لا ينتهي هناك في السنة الّا مرّة واحدة واذا كانت في ناحية الشمال من هاتين النقطتين فانها توافق سمت رؤس من كان يسكُن \Fo{f. 15r.}تحت مجازها في الميل وهو ان يكون ارتفاع القطب هناك مثل ميل الدرجة التي تكون فيها الشمس يومئذٍ اذا كان الميل الى ناحية الشمال ومعلوم انّ بُعد معدّل النهار عن سمت الرؤس يقع بمقدار الميل ولا يكون للقائمين هنالك يومئذ في وقت انتصاف النهار ظلّ فاذا ولَّت\Ln{5} عنهم كان أظلال القائمين في وقت انتصاف النهار الى ناحية الجنوب حتّى ترجع اليهم فتظلّ فوق رؤسهم ثانية فلا يكون ايضا للقائمين حينئذٍ ظلّ حتَّى تولّى عنهم فتميل اظلال القائمين عند ذلك الى ناحية الشمال. ﴿ وما كان من الخطوط الباقية ﴾ التي بُعدها عن معدّل النهار اكثر من مقدار الميل فانّ الشمس لا تبلُغ سمت رؤس اهلها ابدًا ولا تميل اظلال القائمين فيهَا الى ناحية الجنوب في وقت انتصاف النهار ويزيد اختلاف الليل والنهار في الطول والقصر فيها الى ان ينتهي الى الخطّ الذي بُعده عن\Ln{10} معدّل النهار ستّ وستّون درجة وخمس وعشرون دقيقة التي هي مقدار ما ينقُص الميل كلّه من تسعين ففي هذا الخطّ وحده اذا صارت الشمس في نقطة المُنقلَب الصيفيّ التي تُدْعَى رأس السَّرَطان تكون زيادة النهار فيه اثنتا عشرة ساعة ولذلك يكون اليوم والليلة جميعًا يومًا واحدًا نهارًا كلّه ويصير الليل مثل ذلك اذا صارت الشمس في نقطة المنقلب الشتويّ التي تُدْعَى رأس الجَدْي وهذا الخطّ وحده فقط هو اوّل الخطوط التي تميل فيها اظلال القائمين الى جميع نواحي الافق لانّ انتصاف النهار\PrNote{1}{23}{Deest in cod.} فيما وراء\Ln{15} هذا الخطّ الى ناحية الشمال غير محدود ويكون فلك البروج في هذا الخطّ وحده فقط هو الافق نفسه اذا اشرقت منه نقطة الاعتدال الربيعيّ وذلك انّ رأس السَّرَطان يطلع من نقطة الشمال ومع ذلك تكون نقطة رأس الحَمَل على الافق الشرقيّ طالعة من مطلع الاعتدال ولذلك اذا جازت اشمس على نقطة المنقلب الصيفيّ لا تغيب يومًا وليلة بل يكون مجازها حول الافق \Fo{f. 15v.}بابعاد مختلفة عنه\PrNote{2}{23}{Cod. \AR{منه}} الى ان تعود الى نقطة الشمال فلا يكون لذلك\PrNote{3}{23}{Cod. \AR{ذلك}} اليوم ليل بَتّةً. ﴿ قال ﴾ فامّا باقي الخطوط المائلة عن هذا\Ln{20} الخطّ الى ناحية الشمال فانّ اظلال القائمين تدور حوْلها في كلّ خطّ منها الى جميع النواحي من الافق ويكون طول النهار في كلّ خطّ منها معلومًا من جدول الميل وذلك انّ ميل الاجزاء التي تبعَد الشمس \Ar{24}في هذه الخطوط عن نقطة المنقلب اذا أُنقصَتْ من تسعين كان الذي يبقى هو بُعْد الخطّ الموازي لمعدّل النهار عن معدّل النهار اعني ارتفاع القطب في ذلك الخطّ. والاجزاء التي تقطع الشمس من ناحيتيْ نقطة المنقلب تكون إِمّا ابديّة الظهور وإِمّا ابديّة الخَفاء ولذلك يكون طول النهار في بعض هذه الخطوط الشهر والشهرين والثلثة والاقلّ والاكثر والليل في ضِدّ ذلك مثله الى ان ينتهي الى الخطّ الذي يكون بُعده عن معدّل النهار جميع اجزاء الربع وهو الذي يكون ارتفاع القطب فيه تسعين\Ln{5} جزءًا فهناك يكون طول النهار ودور ظلّ القائمين حولها الى جميع نواحي الافق قريبًا من ستّة اشهر لانّه هنالك لا يكون نصف فلك البروج الشماليّ الذي من اوّل الحمل الى آخر السنبلة غائبًا تحت الارض ابدًا ولا نصفه الباقي الجنوبيّ ظاهر فوق الارض ابدًا ولذلك تكون السنة كلّها يومًا واحدًا نصف نهارٌ ونصف ليلٌ وعند ذلك فقط يكون القطب الشماليّ فوق سمت الرؤس ويكون فلك معدّل النهار في موضع ابديّ الظهور وابديّ الخفاء وذلك انّه في نفس موضع الافق هناك وبيّنٌ انّ دور الفلك\Ln{10} هنالك رَحاويّ. وفيما بين خطّ الاستواء وهذا الخطّ تختلف المدارات فيما بين الدوْلابيّ والرحاويّ فيميل بحسب ميْل الموضع عن خطّ الاستواء في قُرْبه وبُعْده من كلّ واحد من الخطّين واللّٰه اعلم. ﴿ ونضع مثالًا ﴾ لبعض اقدار النهار في بعض هذه الخطوط ليكون القياس اليه \Fo{f. 16r.}ونجعله في الخطّ الذي بُعده عن فلك معدّل النهار تسعة وستّون جزءًا واربع واربعون دقيقة وهو ارتفاع القطب عن هذا الخطّ فاذا نقصْنا ذلك من تسعين بقي عشرون جزءًا وست عشرة دقيقة ونجد الشمس توافق مثل\Ln{15} هذه الاجزاء من ميل الشمال اذا كان بُعدها عن نقطة المنقلب الصيفيّ عن كلّ الجهتين ثلثين جزءًا وذلك من حين تكون في اوّل الجوزاء فلا تزال ظاهرة فوق الارض تدور حول الافق الى ان تنتهي الى اوّل برج الأَسَد ولذلك لا تغيب في هذا الخطّ بتّةً ما دامت في هذه الستين الجزء الذي على جنبَيْ نقطة المنقلب فيكون طول النهار ودوْر ظلّ القائمين حولها الى جميع نواحي الافق حتّى تقطع الشمس هذه الاجزاء المذكورة وذلك في قريب من شهريْن. واذا كان\PrNote{1}{24}{Cod. \AR{ان}} كلّ بُعدها عن نقطة المنقلب الشِّتَويّ\Ln{20} فيما بين الجزءَيْن المنقلبيْن لهذين الجزءين لم تظهر فوق الارض وذلك من حين توافق اوّل القوس الى ان ننتهي الى اوّل الدَّلْو ولذلك يكون طول الليل قريبًا من شهرين ايضا. وامّا\PrNote{2}{24}{Deest in cod.} الخطّ الذي بُعده عن \Ar{25}معدّل النهار \Over{عح كح} فانّ الشمس لا تغيب تحت الارض اذا وافقت من ميل الشمال مقدار ما تنقص هذه الاجزاء المذكورة من تسعين ولا تظهر فوق الارض اذا وافقت من ميل الجنوب مثل ذلك ومقدار ما وصفنا \Over{يا لب} ونجد الشمس توافق مثل هذا المقدار من الميل عند مسيرها الى اوّل الثوْر واوّل السُّنْبُلة فيكون بُعدها عن نقطة المنقلب الصيفيّ عند هذين الموضعين من كلّ ناحية ستّين جزءًا ولذلك يكون طول النهار ودوْر اظلال القائمين حولها قريبًا من اربعة اشهر وكذلك تغيب تحت الارض اذا\Ln{5} وافق مسيرها من اوّل العَقْرَب الى اوّل الحُوت فيكون طول اللّيل ايضًا مثل ذلك. ﴿ وامّا مواضع الارض المعلومة ﴾\PrNote{1}{25}{Quae sequuntur, usque ad finem capitis, iam edidit \Name{Reinaud}, codicis lectiones servans.} والبلدان المسكونة في الطول والعرض فقد اوضحْنا بالقياس الذي قد ذكره بطلميوس ووافقه عليه غيره \Fo{f. 16v.}من القدماء انّ الارض مستديرة وانّ مركزها في وسط الفلك والهواء\PrNote{2}{25}{Cod. \AR{الهوى}; Reinaud perperam \AR{الهدار} quod αἰθήρ esse putavit.} محيط بها من كلّ الجهات وانّها عند فلك البروج مثل منزلة النقطة قِلَّةً. ﴿ وامّا عُمْرانها ﴾ فإِنّهم اخذوا حدوده من الجزائر العامرة التي تُسمَّى الخالدات\PrNote{3}{25}{Cod. \AR{الخاليات}, sed Plato « Alcha- lidec ».} التي في بحر أُوقِيَانُس الغربيّ وهي ستّ جزائر\Ln{10} عامرة الى أقصى عمران الصّين فوجدوا ذلك اثنتيْ عشرة ساعة فعلموا انّ الشمس اذا غابت في اقصى عمران الصين كان اوّل طلوعها على اوّل الجزائر العامرة المذكورة انّها في بحر اوقيانس الغربيّ واذا غابت في هذه الجزائر صار اوّل طلوعها على اقصى عمران الصّين وذلك نصف دائرة الارض وهو طول العمران الذي وقف عليه ومقداره من الأميال ثلثة عشر الفًا وخمسمائة مِيل من الأميال التي عمِلوا عليها في مساحة الارض ثم نظروا في العرض فوجدوا العمران من موضع خطّ الاستواء الى ناحية\Ln{15} الشمال ينتهي الى جزيرة ثولي\PrNote{4}{25}{Hic et infra cod. \AR{تولى}} التي في بَرْطانية حيث يكون طول النهار الأطْول عشرين ساعة. وذكروا انّ خطّ الاستواء من الارض يُقْطَع من المشرق الى المغرب فيما بين الهِنْد والحَبَش في جزيرة هناك من ناحية الجنوب من معدّل النهار فتعترض\PrNote{5}{25}{Cod. \AR{فيعترض} et postea \AR{ويحد}} هنالك وتحدّ ما بين الشمال والجنوب. والخطّ الذي يَقْطَع هذا الخطّ من ناحية الشمال الى ناحية الجنوب في النصف ممَّا بين هذه الجزائر المذكورة أنّها في بحر اوقيانس واقصى عمران الصِّين وهو قبّة الارض المعروفة بما وصفنا وموضعها موضع التقاطع والعرض من\Ln{20} خطّ الاستواء الى جزيرة ثولي يكون قريبًا من ستّين جزءًا وذلك سُدْس دائرة الارض فإِذا ضُرِب \Ar{26}هذا السدس الذي هو مقدار العرض في النصف الذي هو مقدار الطول كان ما يظهر من العمران من ناحية الشمال مقدار نصف سُدْس الارض وهو جُزْءٌ من اثنيْ عشر جزءًا ﴿ وقدّروا بحر الهِنْد ﴾ وقالوا أنّ طوله يَعُدّ من المغرب الى المشرق من اقصى الحَبَش الى اقصى الهنْد ثمانية آلاف ميل وعرضه الفانِ \Fo{f. 17r.}وسبعمائة ميل ويُجاوز من جزيرة استواء الليل والنهار الى ناحية الجنوب الفًا وتسعمائة ميل وله خليج بأَرض الحَبَش يمدّ الى ناحية البَرْبَر\PrNote{1}{26}{Ita quoque \Name{Ibn Rosteh} 84, \Name{Qodāmah} 230, et \Name{al-Kharaqī} in loco quem ad versio- nem nostram adduximus. Est Berberā.} يُسمَّى الخليج البَرْبَرِيّ وطوله خمسمائة ميل وعرض طريقه مائة\Ln{5} ميل. وخليج آخر يخرج نحو ارض أَيْلَةَ وهو بحر القُلْزُم طوله الف واربعمائة ميل وعرض طريقه الذي يُسمَّى البحر الأخْضَر\PrNote{2}{26}{Cfr. quae ad versionem adnotavimus.} مائتَا ميل وعرضه في الاصل سبعمائة ميل. وخليج آخر يخرج نحو ارض فارِس يُسمَّى الخليج الفارِسِيّ وهو بحر البَصْرَة طوله الف واربعمائة ميل وعرضه في الاصل خمسمائة ميل وعرض طريقه مائة وخمسون ميلًا. ويكون بين\PrNote{3}{26}{Deest in cod.} هذين الخليجيْن اعني خليج أيْلة وخليج فارِس ارض الحِجَاز واليَمَن ويكون ما بين هذين الخليجين الفًا وخمسمائة ميل. ويخرج منه ايضًا خليج آخر الى اقصى\Ln{10} ارض الهنْد عند تمامه يسمّى الخليج الأخْضَر طوله الف وخمسمائة ميل. وفي هذا البحر كلّه اعني بحر الهند والصّين من الجزائر العامرة وغيرها الف وثلثمائة وسبعون جزيرة منها جزيرة في اقصاه عند بلد الصين تسمّي طَبْرُبَانِي وهي سَرَنْدِيب يُحيط بها ثلثة آلاف ميل مقابل الهند من ناحية المشرق وفيها جبال عظام وانهار كثيرة منها يخرج الياقوت الاحمر ولون السماء وحولها تسع وخمسون جزيرة عامرة فيها مدن وقُرًى كثيرة. ﴿ فامّا بحر اوقيَانس ﴾ الغربِيّ الذي يُدْعَى المُحِيط فإِنّه لا يُعْرَف منه الّا\Ln{15} ناحية المغرب والشمال من اقصى ارض الحَبَش الى بَرْطَانية وهو بحر لا تجري فيه السفن والستّ الجزائر التي فيه مقابل ارض الحَبَش هي الجزائر العامرة وتُسمَّى ايضًا جزائر السُّعَدَآء. وجزيرة اخرى مقابل الأَنْذَلُس تسمّى غَدِيرَةَ عند الخليج وهذا الخليج يخرج منه وعرض موضعه الذي يخرج منه سبعة اميال وهو بين الأَنْدَلُس وطَنْجَةَ يُسمَّى سبطا\PrNote{4}{26}{Cod. \AR{نبنطا}; Plato « Rembata »; \Name{Ibn Rosteh} 85 \AR{شَبْطَى}; \Name{Qodāmah} 231; \AR{سبطا}; \Name{Maçoudi} I, 257 \AR{سيطا}} يخرج الى بحر الرُّوم وفيه ايضًا من ناحية الشمال جزائر بَرْطَانية وهي اثنتا عشرة جزيرة \Fo{f. 17v.}ثم يبعَد عن العمران فلا يعرف احد كيف هو ولا ما فيه. ﴿ وامّا بحر\Ln{20} الروم ومِصْر ﴾ فإِنّه يخرج من عند الخليج الذي يخرج من بحر أُوقيانس الغربيّ عندِ الجزيرة التي تسمَّى \Ar{27}غَدِيرَةَ مقابل الأنْدلس الى صُور وصَيْدَاء من ناحية المشرق وطوله خمسة الاف ميل وعرضه في مكان ستّمائة ميل وفي مكان سبعمائة ميل وفي مكان ثماني مائة ميل وفيه خليج واحد يخرج الى ناحية الشمال قريبًا من رُومِيَةَ طوله خمسمائة ميل يُسمَّى أَذْرِيَس\PrNote{1}{27}{Cod. \AR{اذرس}; \Name{al-Kharaqī} \AR{ادرس}; \Name{Ibn Rosteh} ut recepi.} وخليج آخر يخرج نحو\PrNote{2}{27}{Cod. \AR{من بحر}; sed Plato « ver- sus terram Verbonensem »; \Name{Ibn Rosteh} 85, \Name{Qodāmah} 231 et \Name{al-Kharaqī} \AR{الى}.} ارض نربونة\PrNote{3}{27}{Cod. \AR{بربوتيه}} طوله مائتا ميل وفي هذا البحر كلّه من الجزائر مائة واثنتان وستّون جزيرة عامرة منها خمس عظام احداها جزيرة قُرْنُس يحيط بها مائتا ميل وسَرْدَانِيَة يحيط بها ثلثمائة ميل وقُبْرُس يحيط بها ثلثمائة وخمسون ميلا وصقِلِّية يحيط بها خمسمائة ميل وإِقْرِيطِش يحيط بها ثلثمائة ميل. ﴿ وبحر بُنْطُس\PrNote{4}{27}{Cod. hic et infra \AR{نيطس}} ﴾ يمدّ من لَاذِقَة الى القسطنطينيّة العظمى طوله الف وستّون ميلًا وعرضه ثلثمائة ميل يدخل فيه النهر الذي يسمَّى طَنَايِس\PrNote{5}{27}{Cod. \AR{طيانس}} ومجراه من ناحية الشمال من البحيرة التي تسمّى مَايُطِس وهو بحر ضخم وان كان يسمَّى بحيْرةً طوله من المشرق الى المغرب ثلثمائة ميل وعرضه مائة ميل وعند القسطنطينيّة ينفجر منه خليج يجري كانه نهر ويصبّ\PrNote{6}{27}{Cod. \AR{ونصب}} في بحر مصر وعرضه عند القسطنطينيّة قدر ثلثة اميال والقسطنطينيّة عليه.\Ln{10} ﴿ وبحر جُرْجان ﴾ وهو بحر الباب طوله من المغرب الى المشرق ثماني مائة ميل وعرضه ستّمائة ميل وفيه جزيرتان قِبالةَ جُرْجان كانتا فيما مضى عامرتيْن وهذه المواضع العامرة من موضع بحر الارض المعروف واللّٰه بذلك اعلم. ﴿ وقد قُسِمَت الارض ﴾ بثلثة اقسام الأوّل منها من البحر الاخضر من ناحية الشمال والخليج الذي يخرج من بنطس الى البحر الاكبر وما بين بحيرة مايُطس\PrNote{7}{27}{Cod. \AR{نابلس}} الى بنطس\PrNote{8}{27}{Ita recte cod.} فصارت حدود \Fo{f. 18r.}هذه الناحية من المغرب والشمال البحر الغربيّ وهو اوقيانس ومن ناحية الجنوب بحر\Ln{15} مصر والروم ومن ناحية المشرق طنَايِس\PrNote{9}{27}{Cod. \AR{طيانس}} وبحيرة مايطس\PrNote{10}{27}{Cod. \AR{ماينطس}} وصارت هذه الارض شبه الجزيرة وسمّوها اوروفي.\PrNote{11}{27}{Cod. \AR{اورنقى}} ﴿ والقسم الثاني ﴾ من ناحية الجنوب من بحر مصر الى بحر الحَبَش وحدود هذه الناحية من المغرب البحر الاخضر ومن الشمال بحر مصر والروم ومن المشرق العَريش ومن الجنوب بحر الحَبَش ويسمَّى هذا القسم لوبيا. ﴿ والقسم الثالث ﴾ جميع ما بقي من عمران الارض الى اقصى ذلك وحدوده من المغرب طنايس\PrNote{12}{27}{Cod. \AR{طيانس}} والنهر والخليج والعَرِيش وأيْلة ومن الجنوب بحر اليمن والهند ومن\Ln{20} المشرق اقصى عمران الصين من ناحية المشرق والصين نفسها ويسمَّى هذا القسم اشيا الكبرى. فهذه \Ar{28}الثلثة الاقسام قد جمعت الاقاليم والكُوَر وسائر البلدان العامرة. وامّا ما لا يُعْرَف عمرانه ولا خَرابه فهو احد عشر جزءًا من اثنيْ عشر جزءًا وامّا الجزء الذي فيه العمران المعروف من موضع خطّ الاستواء ففيه البحور والمفاوز. فان قال قائل هل في هذه الاحد عشر جزءًا نبات وحيوان وعمران كان القول فيه من جهة القياس والرأي وامّا ما كان من عمران الارض قبلنا فانّه لا يجوز الحدّ والأفراق التي ذكرنا وامّا الذي وراءَ ذلك فانه لم يُجْرِهِ احد\PrNote{1}{28}{Reinaud \AR{يجر واحد}} الينا ولكن الرأي والظنّ يقع على ما لا يُنْكِره احد من ذوي\Ln{5} المعرفة على جهة القياس انّ الشمس والقمر والكواكب تجري عندنا فيكون بحركتها وقربها وبعدها صيف وشتاء ونبات وحيوان وعمران وما يعرفه كلّ احد فانْ كانت الشمس تطلع على كلّ مكان من دائرة الارض الباقية والكواكب مثل ما عندنا فيُمْكن انْ يكون هنالك نبات وحيوان وبحور وجبال مثل ما عندنا وينبغي ان يكون كذلك. وتكون حصّة الدرجة الواحدة من هذه الاميال \Fo{f. 18v.}المذكورة قريبًا من خمسة وستّين ميلًا وهو مسيرة يوميْن بالتقريب واللّٰه اعلم. ﴿ فامّا طول المدن وعرضها ﴾ على ما رُسِمَ\Ln{10} في كتاب صورة الارض فان مواضعها من الطول الذي هو مسافة ما بين المغرب والمشرق فانهم ابتدأوا به من الجز ائرالعامرة التي في بحر ارقيانس الغربيّ الى ناحية المشرق على حسب ما وجدوا اوقات كسوفات القمر خاصّةً بتقدُّم بعضها بعضًا في البلدان فعلِموا بذلك ان انتصاف النهار في كلّ بلد يتقدّم انتصاف النهار في غيره من ناحية المغرب باجزاء من ازمان معدّل النهار يكون مقدارها مقدار ازمان ما بين الكسوف في البلديْن ومن ذلك ما اخذوه من الاخبار ممَّنْ يسلُك الطُّرُق بالتقريب. وامّا عروض المدن\Ln{15} فانّهم اخذوها من قبل قياس الشمس في اوقات انتصاف النهار في البلدان فعرفوا بُعْدها وقُرْبها من نقطة سمت الرؤس على نحو ما بيّنّا\PrNote{2}{28}{Perperam apud Reinaud \AR{بينا}, quod corrigere vult \AR{بيّنّن} (sic).} فيما تقدّم من هذا الكتاب فعلموا بُعْد كلّ بلد عن خطّ الاستواء وهو مسافة ما بين الجنوب والشمال ورسموا تحت كلّ مدينة بُعْدها عن الجزائر الخالدات\PrNote{3}{28}{Cod. \AR{الخاليات} ut pag. 25.} في الطول وعن خطّ الاستواء في العرض بالتقريب وقد أثْبَتْنا ذلك على الرسم الذي وجدناه في كتاب صورة الارض المعروف وذِكْرَ أوساط البلدان والكُوَر المعلومة ايضًا ذكرًا مُفْرَدًا كما فعل بطليموس وهي\Ln{20} اربعة وتسعون بلدًا. وقد يوجد في هذا الكتاب خلل في الاطوال والعروض وسنُعيد ذكر ما يحتاج اليه من ذلك فيما يستأنف من كتابنا هذا.

\ArHead{الباب السابع}{07}{في معرفة مشارق الشتاء والصيف ومغاربهما من دوائر آفاق البلدان من قِبَل زيادة النهار الاطول ومن قبل ارتفاع القطب اذا كان احدهما معلومًا.\Ln{5}\Ar{29}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\050\86\071. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\064\86\047\86\061\86\102 \86\047\86\104\86\064\86\052\86\047\86\041 \86\110\86\047\86\104\86\065\86\112\86\101 \86\110\86\105\86\072\86\047\86\061\86\050\86\107\86\105\86\047 \86\105\86\106 \86\057\86\110\86\047\86\046\86\061 \86\042\86\101\86\047\86\102 \86\047\86\104\86\050\86\104\86\057\86\047\86\106 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\062\86\112\86\047\86\057\86\051 \86\047\86\104\86\106\86\107\86\047\86\061 \86\047\86\104\86\047\86\067\86\110\86\104 \86\110\86\105\86\106 \86\102\86\050\86\104 \86\047\86\061\86\052\86\101\86\047\86\071 \86\047\86\104\86\102\86\067\86\050 \86\047\86\060\86\047 \86\103\86\047\86\106 \86\047\86\055\86\057\86\107\86\105\86\047 \86\105\86\071\86\104\86\110\86\105\86\113\86\047.}{\AR{الباب} 7}

قال اذا اردتّ ان تعرف اقدار القسيّ من دائرة الأُفْق التي تقع فيما بين فلك معدّل النهار \Fo{f. 19r.}وفلك البروج عند الافق في كلّ بلد وهو سَمْت مطلع كلّ جزء تريد من اجزاء فلك البروج ومغيبه فخذْ زيادة النهار الاطول المفروض فاعرف مبلغه من الدرج وذلك بأَنْ تضرب كلّ ساعة منه في خمس عشرة درجة فما بلغ فخذ نصفه وزدْه على تسعين فما حصل فهو نصف قوس النهار الاطول ثم خذ الميْل\Ln{10} كلّه وهو ميْل نقطة اوّل السَّرَطان وٱنقُصْه من تسعين فما بقِيَ فاعرفْ وَتَره وهو وتر تمام ميْل السرطان فاضربْه في وتر نصف قوس النهار الاطول فما حصل فاقسمه على نصف القُطْر فما بلغ فقوّسْه فما حصل من القوس فانقصه من تسعين فما بقي فهو مقدار ما بين مطلع اوّل السرطان ومغيبه وبين فلك معدّل النهار في دائرة الافق الى ناحية الشمال من معدّل النهار. وكذلك اذا عملت بنصف قوس النهار الاقصر الذي هو نهار اوّل الجَدْي كان المعنى واحدًا في المقدار ومعلومٌ انّ مطلع الجدي ومغيبه يكون من ناحية\Ln{15} الجنوب من معدّل النهار. وبيّنٌ انّ سمت رأس السرطان في الشمال مثل سمت رأس الجدي في الجنوب وهذه المشارق والمغارب الصيْفيّة والشتويّة فالتي منها من ناحية الشمال تسمَّى الصيفيّة والتي منها في الجنوب تسمَّى الشتويّة. وان شئت أن تعرف سمت مطلع ومغيب غير هاتين النقطتين من فلك البروج فخذْ ميْل ايّ درجة شئت فانقصه من تسعين فما بقي فاعرف وتره ثمّ اعرف نصف\PrNote{1}{29}{Deest in cod.} قوس نهار تلك الدرجة او ٱفرِضْه كم شئتَ وخذ وتره واضرِبْه في وتر تمام ميل الدرجة فما بلغ فاقسمه على نصف القطْر\Ln{20} فما حصل فقوّسْه فما خرج فانقصه من تسعين فما بقي فهو سمت مطلع تلك الدرجة ومغيبها في دائرة الافق فان كان الميل شماليًّا \Fo{f. 19v.}فهو الى ناحية الشمال من معدّل النهار وان كان جنوبيًّا فهو الى ناحية \Ar{30}الجنوب. فان كان عرض البلد مفروضا واردت ان تعرف سمت مطلع ومغيب ايّ درجة شئت من قِبَل ذلك فانقصْ عرض البلد من تسعين فما بقي فهو ارتفاع اوّل الحمل فيه فاعرف وتره ثمّ خذ ميل الدرجة التي تريد واعرف وتره ثمّ اضربه في نصف القُطر فما بلغ فاقسمه على وتر ارتفاع اوّل الحمل فما حصل فقوّسه فما بلغت القوس فهو بُعْد مطلع تلك الدرجة ومغيبها عن مطلع اوّل الحمل ومغيبه من دائرة الافق الى جهة الميل وهو السمت ان شاء اللّٰه.\Ln{5}

\ArHead{الباب الثامن}{08}{في معرفة ارتفاع القطب من قبل زيادة النهار الاطول\Ln{10}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\105\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\061\86\052\86\101\86\047\86\071 \86\047\86\104\86\102\86\067\86\050 \86\105\86\106 \86\102\86\050\86\104 \86\062\86\112\86\047\86\057\86\051 \86\047\86\104\86\106\86\107\86\047\86\061 \86\047\86\104\86\047\86\067\86\110\86\104}{\AR{الباب} 8}

قال اذا اردتَّ ان تعرف ارتفاع قُطْب معدِّل النهار الشماليّ عن الافق وهو عرض البلد من قِبَل زيادة النهار الأطْول على النهار المعتدل او من قِبَل نقصان النهار الاقصر فخذ نصف زيادة النهار الاطول الذي هو نهار اوّل جزء من السرطان فما بلغ من الدرج فزده على تسعين فما بلغ فهو نصف قوس النهار الاطول وان شئت ان تنقصه من تسعين فما بقي نصف قوس النهار الاقصر وبأَيّهما عمِلتَ فالمعنى واحد ثمّ انقص الميل كلّه من تسعين فما بقي فاعرف وَتَره وهو وتر تمام الميل كلّه ثمّ اضرب\Ln{15} وتر نصف قوس النهار في وتر تمام الميل كلّه فما خرج فاقسِمه على نصف القطر فما حصل فقوّسه وما بلغت القوس فهو بُعْد مطلع اوّل السرطان عن نقطة الشمال فانقصه من ٩٠\PrNote{1}{30}{Ita codex ipse.} فما بقي فهو بُعْد مطلع رأس السرطان عن نقطة مشرق الاعتدال وقد بيّنّا ذلك في الباب الذي قبل هذا. ثمّ اضرب وتر نصف زيادة النهار الاطول \Fo{f. 20r.}في وتر بعد مطلع اوّل السرطان عن نقطة الشمال فما بلغ فاقسمه على وتر بُعْد مطلع اوّل السرطان عن مطلع اوّل الحمل فما خرج فاضربه في نصف القُطْر واقسم ما اجتمع من\Ln{20} ذلك على وتر نصف قوس النهار الاطول فما حصل فقوّسه فما حصلت القوس فهو ارتفاع القطب حيث يكون زيادة النهار الاطول ذلك القدر المفروض الذي عملت عليه.

\ArHead{الباب التاسع}{09}{في معرفة زيادة النهار الاطول وما دونه من زيادات النهار من قبل ارتفاع القطب.\Ln{5}\Ar{31}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\052\86\047\86\063\86\071. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\062\86\112\86\047\86\057\86\051 \86\047\86\104\86\106\86\107\86\047\86\061 \86\047\86\104\86\047\86\067\86\110\86\104 \86\110\86\105\86\047 \86\057\86\110\86\106\86\107 \86\105\86\106 \86\062\86\112\86\047\86\057\86\047\86\052 \86\047\86\104\86\106\86\107\86\047\86\061 \86\105\86\106 \86\102\86\050\86\104 \86\047\86\061\86\052\86\101\86\047\86\071 \86\047\86\104\86\102\86\067\86\050.}{\AR{الباب} 9}

قال اذا اردتّ ان تعرف مقدار زيادة النهار الاطول ونقصان النهار الاقصر من النهار المعتدل من قِبَل ارتفاع القُطْب اذا كان مفروضًا فخذ عرض البلد فاعرف وَتَره ثمّ انقُصْ عرض البلد من تسعين فاعرف وتر ما يبقى وهو وتر تمام عرض البلد ثمّ اعرف وتر الميل كلّه ووتر ما يبقى لتمام الميل كلّه الى تسعين ثمّ اضرب وتر عرض البلد في وتر الميل كلّه فما بلغ فاقسِمه على وتر تمام الميل كلّه فما حصل فاضربه في نصف القطر فما بلغ فاقسمه على وتر تمام عرض البلد فما خرج فقوّسه فما بلغت القوس فهو\Ln{10} نصف زيادة النهار الاطول. وكذلك يكون نصف نقصان النهار الاقصر فأَضْعِف ذلك فما بلغ فهو زيادة النهار الاطول ونقصان النهار الاقصر كلّها. وكلّ خمس عشرة درجة من ذلك ساعة معتدلة فما حصل من الساعات فزده على الاثنتيْ عشر ساعة التي هي طول النهار المعتدل فما بلغ فهو ساعات النهار الاطول وانقص تلك الزيادة من اثنيْ عشر فما بقي فهو ساعات النهار الاقصر. وان شئت ان تعلم زيادة نهار غير هذين الجزءيْن من فلك البروج فخذ ميل ايّ درجة شئت من درج البروج فاعمل به بَدَلَ الميل\Ln{15} كلّه فما حصل في آخر العمل على تلك الجهة فهو اختلاف النهار في تلك الدرجة. فان كان ميل الدرجة \Fo{f. 20v.}شماليًّا فهو زيادة النهار فان كان جنوبيًّا فهو نقصان في تلك الدرجة.

\ArHead{الباب العاشر\Ln{20}}{10}{في معرفة الارتفاع والظلّ احدهما من قبل الآخر بالحساب او الجدول}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\071\86\047\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\104\86\047\86\061\86\052\86\101\86\047\86\071 \86\110\86\047\86\104\86\070\86\104\86\121 \86\047\86\055\86\057\86\107\86\105\86\047 \86\105\86\106 \86\102\86\050\86\104 \86\047\86\104\86\042\86\056\86\061 \86\050\86\047\86\104\86\055\86\063\86\047\86\050 \86\047\86\110 \86\047\86\104\86\054\86\057\86\110\86\104}{\AR{الباب} 10}

قال اذا اردتّ ان تعرف الظلّ من قِبَل الارتفاع فاعرف وَتَر الارتفاع ووتر ما يبقى لتمام الارتفاع الى تسعين ثمّ ٱفرِض اجزاء المقياس كم شئت واضرب وتر تمام الارتفاع في اجزاء المقياس فما بلغ \Ar{32}فاقسمه على وتر الارتفاع فما خرج فهو مقدار انبساط الظلّ وامتداده على بسيط الارض بالمقدار الذي تكون به اجزاء المقياس تلك الاجزاء. والذي عمل عليه اصحاب الحساب وعليه عملنا اقدار الظلّ في هذا الكتاب في مقدار طول المقياس هو انّ اجزاء المقياس اثنا عشر جزءًا وقد يجوز انْ يُجْزَأَ بأَقلّ من ذلك وبأَكثر بحسب ما يُريد الحاسب لانّ اجزاء الظلّ انما تُنْسَب الى اجزاء المقياس فيُقال انّ طول الظلّ كذا وكذا جزءًا بالمقدار الذي جُعل به المقياس كذا وكذا. ﴿ وان اردتّ ﴾ ان تعرف\Ln{5} الارتفاع من قِبَل الظلّ المبسوط الذي ذكرنا فاضرب الكلّ في مثله وزدْ على ما يجتمع من ذلك اجزاء المقياس مضروبة في مثلها وهي على ما اصّلنا عليه الحساب مائة واربعة واربعون اذا كانت اجزاء المقياس اثنيْ عشر جزءًا فما اجتمع من ذلك فخذ جِذْره فما اجتمع فهو قطر مُثلَّثة الظلّ فاحفَظْه ثمّ اضرب اجزاء المقياس في نصف القطر ومبلغ ذلك ابدًا سبعمائة وعشرون على هذا الاصل الذي اصّلنا فاقسم هذه السبعمائة والعشرين على قطر مثلّثة الظلّ الذي حفظت فما حصل فقوّسه فما بلغت القوس فهو مقدار\Ln{10} الارتفاع. وان شئت ان تحسِبه بجهة اخرى فاضرب الظلّ في نصف القطر \Fo{f. 21r.}فما بلغ فاقسمه على قطر مثلّثة الظلّ فما حصل فقوّسه فما حصلت القوس فهو بُعْد درجة الشمس او غيرها عن نقطة سمت الرأس في دائرة الارتفاع فانقصه من تسعين فما بقي فهو الارتفاع. ﴿ وامّا الظلّ المنتصَب ﴾ اعني القائم فانّه على عكس البسيط وذلك انّه اطول ما يكون في وقت انتصاف النهار واقصر ما يكون عند طلوع الشمس فاذا اردتّ ان تعرف هذا الظلّ من قِبَل الارتفاع فاضرب وتر الارتفاع في مقدار اجزاء\Ln{15} المقياس فما بلغ فاقسمه على وتر ما يبقى لتمام الارتفاع الى تسعين فما حصل فهو مقدار الظلّ باجزاء المقياس. وان اردتّ معرفة الارتفاع من قبل هذا الظلّ القائم فاضرب الظلّ في مثله وزد على ذلك ما يجتمع من ضرب اجزاء المقياس في مثلها فما بلغ فخذ جِذْره وهو قُطر مثلَّثة الظلّ فان شئت فاضرب اجزاء المقياس في نصف القطر فما بلغ فاقسمه على قطر مثلَّثة الظلّ فما حصل فقوّسه فما بلغ فهو مقدار ما بين درجة الشمس وبين نقطة سمت الرؤس في دائرة الارتفاع فانقصه من تسعين فما بقي فهو\Ln{20} الارتفاع. وان شئت فاضرب الظلّ في نصف القطر واقسمه على قطر مثلَّثة الظلّ فما حصل فقوّسه فما بلغت القوس فهو الارتفاع. ﴿ وان اردت ان تعرف ﴾ كلّ واحد من الظلَّيْن من قبل الارتفاع بالجدول واردت الظلّ المبسوط فاطلُب في جدول الارتفاع والظلّ في سطور الارتفاع مثل ما معك من الارتفاع وخذ ما تِلْقاءَه في جدول الظلّ فما كان فهو مقدار ظلّ ذلك الارتفاع. وان اردتّ ان \Ar{33}تعرف الارتفاع من قبل هذا الظلّ فاطلب مثل الظلّ الذي تُريد في جدول اصابع الظلّ فحيث ما اصَبْتَ مثله فخذ ما بإِزائه من درج الارتفاع المرسومة في سطر الارتفاع فما بلغ \Fo{f. 21v.}فهو مقدار الارتفاع لذلك الظلّ. وان كان مع درج الارتفاع دقائق او كان مع اصابع الظلّ دقائق فخذ ذلك بالتعديل على ما رسمت لك في باب الميْل وهو اذا كان مع الارتفاع دقائق نظرتَ كم مقدارها من ستّين فاخذت من فضل الدرج التامَّة وما هو اكثر منها بدرجة مثل ذلك المقدار فنقصته ابدًا من اصابع الظلّ التامَّة\Ln{5} اذا كان كلّ ما كثُر من الارتفاع اقلّ من ظلّ ما قلّ منه فما بقي فهو ظلّ ذلك الارتفاع. وان كان مع الظلّ الذي تريد ان تعرف ارتفاعه دقائق نظرت الى الظلّ الذي تجده في الجدول فتنقصه من الظلّ الذي معك فما بقي عرفت قدره من فضل ما بين ذلك الظلّ وما هو اقلّ منه بدرجة من درج الارتفاع فما كان اخذت بقدره من ستّين دقيقة التي بها تتفاضل سطور الارتفاع فما حصل من الدقائق نقصته من الارتفاع الذي وجدت بإِزاء الظلّ الذي اخذت في الجدول ممّا هو اقرب الى\Ln{10} الظلّ الذي كان معك ممّا هو اقلّ منه فما بقي فهو الارتفاع. ﴿ فان اردتّ ان تعرف ﴾ الظلّ المنتصَب وهو الظلّ القائم من قبل الارتفاع بالجدول المرسوم فانقص الارتفاع من تسعين فما بقي فخذ ما بإِزائه من الظلّ بالتعديل على ذلك الرسم فما حصل فهو الظلّ القائم. وان اردت ان تعرف الارتفاع من قبل هذا الظلّ فاطلب مثل الظلّ الذي تريد في الجدول وخذ ما بازائه في سطر الارتفاع بالتعديل فما بلغ فانقصه من تسعين فما بقي فهو الارتفاع وقد رُسم الظلّ في هذا الجدول على\Ln{15} انّ مقدار المقياس اثنا عشر جزءًا فكلّما عملت به من الظلّ فهو على ان مقدار المقياس اثنتا عشرة إِصبعًا.

\ArHead{الباب الحادي عشر}{11}{في معرفة سمت الارتفاع والظلّ من دائرة الافق في كلّ بلد تريد في جميع الاوقات.\Ln{20}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\055\86\047\86\057\86\112 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\063\86\105\86\052 \86\047\86\104\86\047\86\061\86\052\86\101\86\047\86\071 \86\110\86\047\86\104\86\070\86\104\86\121 \86\105\86\106 \86\057\86\047\86\046\86\061\86\051 \86\047\86\104\86\047\86\101\86\102 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\104\86\057 \86\052\86\061\86\112\86\057 \86\101\86\112 \86\054\86\105\86\112\86\071 \86\047\86\104\86\047\86\110\86\102\86\047\86\052.}{\AR{الباب} 11}

قال اذا اردتّ ان تعرف سمت الارتفاع والظلّ في كلّ جزء من اجزاء البروج كلّها \Fo{f. 22r.}في كلّ بلد تريد فخذ ميْل ذلك الجزء فاعرف وتره وجهة الميل ثمّ انقص ذلك الميل من تسعين فاعرف وتر ما يبقى وهو وتر تمام الميل للجزء ثمّ اعرف وتر عرض البلد ووتر ما يبقى لتمام عرض البلد الى تسعين ثمّ خذ \Ar{34}الارتفاع لأيّ وقت شئت من النهار واعرف وتره ووتر ما يبقى لتمام الارتفاع الى تسعين ثمّ اضرب وتر ميل الجزء في نصف القطر فما بلغ فاقسمه على وتر تمام عرض البلد فما حصل فهو وتر سعة المشرق فاحفَظ واعرف جهته وهي جهة الميل ثمّ اضرب وتر الارتفاع في وتر عرض البلد فما بلغ فاقسمه على وتر تمام عرض البلد فما حصل فهو وتر اختلاف الافق وهو جنوبيّ ابدًا فان كان وتر سعة المشرق ووتر اختلاف الافق في جهة واحدة فٱجْمَعْهما وان كانا مختلفَيْن فانقص الاقلّ من الاكثر واعرف جهة ما يبقى فما\Ln{5} حصل من الجمع او النقصان فاضربه في نصف القطر واقسمه على وتر تمام الارتفاع فما خرج فقوّسه فما بلغ فهو سمت الارتفاع. والظلّ حينئذ في ذلك الجزء الذي حسَبت له فان كان الجزء عند ذلك فيما بين الطالع ووسط السماء فانّ ذلك السمت من نقطة مطلع اوّل الحمل والميزان\PrNote{1}{34}{Deest in codice.} في دائرة الافق الى تلك الجهة\PrNote{2}{34}{Hoc loco, ut e Platonis versione patet, in codice haec desiderantur: \AR{التي وَجَدتَ فيها الوترين او الاكثر منهما اذا كانا مختلفين وان كان الجزء فيما بين وسط السماء والغارب فانّ ذلك السمت من نقطة مغيب اول الحمل والميزان في دائرة الافق الى تلك الجهة}} التي حصلت لك. وقد تَعْرِف السمت ايضًا بباب آخر بالزوايا التي يُعْمَل عليها في معرفة اختلاف المنظر التي سنُبيّنها فيما يستأنف من هذا الكتاب.\Ln{10}

\ArHead{الباب الثاني عشر}{12}{في معرفة خطّ نصف النهار وهو سمت الجنوب\Ln{15}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\106\86\112 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\056\86\067\86\121 \86\106\86\065\86\101 \86\047\86\104\86\106\86\107\86\047\86\061 \86\110\86\107\86\110 \86\063\86\105\86\052 \86\047\86\104\86\054\86\106\86\110\86\050}{\AR{الباب} 12}

قال اذا اردت ان تعرف سمت الجنوب وهو خطّ نصف النهار في كلّ بلد تُريد في ايّ وقت شئت من اوقات السنة فان لم يكن لك موضع الشمس معلومًا فٱعْمِد الى موضع منكشِف الافق سَلِس الوجه موْزون السطح غير مائل فأَدِرْ فيه دائرة بأيّ قدر شئت وأثبِتْ في مركز الدائرة عودًا رقيقًا محدود الرأس مستويًا لا ٱعْوِجاجَ \Fo{f. 22v.}له\PrNote{3}{34}{Deest in codice.} واحسَنُ اقداره ان يكون طوله مثل رُبْع قُطْر الدائرة وقدِّره بالمقدار من اربع نواحي الدائرة الى طَرَف العود ليصِحَّ قيامه على المركز ثمّ ٱرصُد الظلّ في اوّل النهار\Ln{20} وهو مستطيل فلا يزال يقصُر حتَّى اذا انتهى الى محيط الدائرة وكاد ان يدخل فتعلِم على موضعه من \Ar{35}محيط الدائرة نقطة تكون علامة على طَرَف الظلّ ثمّ أَمهِل الظلّ الى ان يجوز نصف النهار ويبتدئ الظلّ بالزيادة حتى اذا انتهى الى محيط الدائرة وكاد ان يخرج فتعلم على طَرَف موضعه في محيط الدائرة نقطة ثانية تكون ]علامة على طرف الظلّ[\PrNote{1}{35}{Addidi ex coniectura.} ثمّ اقسم القوس التي بين النقطتين بنصفين وتعلِم على موضع نصف\PrNote{2}{35}{Deest in codice.} القوس نقطة وأَخرِجْ من هذه النقطة خطًّا مستقيمًا يجوز على مركز الدائرة الى الجانب الآخر من المحيط وأَنْفِذْه كم شئت وصَنْعة ذلك ان تجعل حرْف المِسْطَرة على النقطة التي في نصف القوس وعلى\Ln{5} المركز وتخُطّ خطًّا يجوز على النقطة وعلى المركز جميعًا الى محيط الدائرة من الجانب الآخر فيكون هذا الخطّ هو خطّ نصف النهار ابدًا فمتى وقع ظلّ العود الذي في المركز على هذا الخطّ فهو وقت انتصاف النهار طال الظلّ ام قصُر وهذا الخطّ هو سمت ما بين الجنوب والشمال ثمّ رَبّع الدائرة بخطّ آخر يجوز على مركز الدائرة وعلى زوايا قائمة وتنقسم الدائرة بهذين الخطّيْن ارباعًا متساوية ويكون هذا الخطّ سمت ما بين المشرق والمغرب ثم ٱرسُم على اطراف الخطوط جهات الافق اعني المشرق والمغرب والشمال\Ln{10} والجنوب. وكلّما قرِبت الشمس من نقطة المنقلَب ايّ المنقلبيْن كان أصحَّ الرصْدِ لإِبْطاء حركة الشمس فيما بين الرصديْن في الميْل اعني رصدَيِ الظلّ. ومعلوم انّ وقت انتصاف النهار غير محدود بالحقيقة لسُرْعة مَرّ الشمس في الميل\PrNote{3}{35}{Addidi, Platonem sequens.} في فلك نصف النهار ولكنّه يُعْرَف وقتُ انتصاف النهار \Fo{f. 23r.}او اقرب الاوقات اليه. ﴿ وهذا مثال الدائرة ﴾ المذكورة ان شاء اللّٰه تعالى.

\ArFig{\begin{tikzpicture}\draw[line width=1.64pt] (124.10pt,116.26pt) circle[radius=95.09pt];
\draw[line width=1.32pt] (123.51pt,211.34pt) -- (124.82pt,21.18pt);
\draw[line width=1.32pt] (29.01pt,115.99pt) -- (219.18pt,116.70pt);
\draw[line width=1.32pt] (57.30pt,48.59pt) -- (191.91pt,49.61pt);
\draw[line width=1.31pt] (124.16pt,116.74pt) -- (57.89pt,48.01pt);
\draw[line width=1.40pt] (124.17pt,115.73pt) -- (192.00pt,49.70pt);
\node[inner sep=0pt] at (121.62pt,227.04pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt, rotate=-45.0] at (99.93pt,141.09pt) {\scriptsize \ArLab{العمود الموري}};
\node[inner sep=0pt] at (129.06pt,121.80pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (248.64pt,111.18pt) {\scriptsize \ArLab{مغرب}};
\node[inner sep=0pt] at (227.16pt,115.32pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (23.58pt,113.34pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (0.00pt,111.48pt) {\scriptsize \ArLab{مشرق}};
\node[inner sep=0pt, rotate=-45.0] at (168.36pt,86.58pt) {\scriptsize \ArLab{الظلّ الّذي ينقص}};
\node[inner sep=0pt, rotate=45.0] at (80.76pt,85.80pt) {\scriptsize \ArLab{الظلّ الّذي يزيد}};
\node[inner sep=0pt] at (195.30pt,43.98pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (128.94pt,44.16pt) {\normalsize \ArLab{و}};
\node[inner sep=0pt] at (48.72pt,44.46pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (127.56pt,0.00pt) {\normalsize \ArLab{ج}};\end{tikzpicture}}

قال تخُطّ دائرة على مركز \Over{ه}\Ln{15} وتُثبِت العَمود الموري في موضع نقطة \Over{ه} وترْسُم على موضع طَرَف الظلّ الذي قبل انتصاف النهار نقطة \Over{ا} وعلى موضع طرفه الذي بَعْد انتصاف النهار علامة \Over{ب} وتقسم\Ln{20} قوس \Over{اب} بنصفين على علامة \Over{ج} وتُخْرِج خطّ \Over{ج} الى علامة \Over{د} فخطّ \Over{ج} \Over{ه} \Over{د} خطّ نصف النهار \Ar{36}ونقطة \Over{د} هي جهة الجنوب ونقطة \Over{ج} جهة الشمال ثم تقسم قوس \Over{ج} \Over{ا} \Over{د} بنصفين على نقطة \Over{ط} وتُجرّ\PrNote{1}{36}{Cod. \AR{تجبر}} على نقطتيْ \Over{ط} \Over{ه} خطًّا\PrNote{2}{36}{Cod. \AR{خط}} يخرج الى نقطة \Over{ز} فتكون نقطة \Over{ز} جهة المشرق ونقطة \Over{ط} جهة المغرب فكلّما وقع ظلّ العمود الموري على خطّ \Over{ه} \Over{ج} كان وقت انتصاف النهار أبدًا. ﴿ وامّا اذا ﴾ كان لك موضع الشمس معلومًا فاعرف سمت ايّ الارتفاعات اردتّ في بعض اوقات النهار وٱرصُد الارتفاع المفروض حتّى اذا صار الارتفاع مثله فتعلم على ظلّ الموري في محيط الدائرة علامة \Fo{f. 23v.}تكون\Ln{5} على وسط عرض ظلّ العَمود الموري ثم اقسم الرُبْع الذي تقع فيه هذه النقطة من الدائرة بتسعين جزءًا وٱعدُد من تلك النقطة الى خلاف جهة سمت ذلك الارتفاع بقدر سمت الارتفاع فما وقع عليه من تلك الاقسام فهو نقطة المشرق او المغرب بحسب ما عمِلْتَ عليه من الوقت في الارتفاع إِمّا قبل نصف النهار وإِمّا بعده فأَخْرِجْ من تلك العلامة خطًّا يجوز على مركز الدائرة ورَبِّعْ عليه الدائرة بخطّ آخر يجوز على المركز على زوايا قائمة فتعرف حينئذٍ خطّ نصف النهار بهذا الخطّ وخطّ المشرق والمغرب\Ln{10} بالخطّ الذي قبله. وكذلك ان كانت هذه الدائرة ظاهرة الافق عند طلوع الشمس او غروبها كانت نقطة المشرق او المغرب معلومة من قبل معرفة سمت طلوع جزء الشمس او مغيبه من دائرة الافق التي قد جعلنا رسمها \Over{ا ب ج د} وان شئت ان تعرف خطّ ما بين المشرق والمغرب بجهة اخرى ثمّ تعرف به خطّ ما بين الشمال والجنوب وهي بمعرفة الارتفاع الذي لا ميْلَ لسمته عن مطالع الاعتدال او مغربه ولا يتهيّأ\PrNote{3}{36}{Cod. \AR{يتهي}} ذلك الّا اذا كانت الشمس في البروج الشماليّة التي هي من اوّل الحمل الى آخر السنبلة\Ln{15} فقط. ومعرفة هذا الارتفاع يكون بأنْ تعرف موضع الشمس من فلك البروج في اليوم الذي تُريد وارتفاعها في وقت انتصاف النهار من ذلك اليوم الذي عملت عليه ثم اعرف وتر هذا الارتفاع ووتر ما يبقى لتمامه الى \Over{ص} ثمّ اعرف سمت مطلع الشمس او مغيبها بموضعه من فلك البروج في وقت انتصاف النهار الذي عملت عليه وهو ابدًا شماليّ على ما شرَطْنا ثمّ خُذْ وتر هذا السمت فاضربه في وتر الارتفاع فما بلغ فاقسمه على وتر السمت ووتر تمام الارتفاع \Fo{f. 24r.}جميعًا مجموعيْن فما حصل فقوّسه فما بلغت\Ln{20} القوس فهو الارتفاع الذي لا ميْلَ لسمته. فاذا عرفت هذا الارتفاع فارصُد الشمس حتَّى اذا صار الارتفاع مثل ذلك الارتفاع فتعلم على وسط ظل الموري من محيط الدائرة نقطة تكون نقطة المشرق او المغرب \Ar{37}بحسب الوقت الذي تَقيس فيه وهو مشرق الاعتدال او مغربه فرَبِّع الدائرة على هذه النقطة بخطّيْن متقاطعين على المركز على الزوايا القائمة فتعلم بهما جهات الافق. ﴿ ونجعل لذلك مثالًا ﴾ ونصيّره في الاقليم الرابع حيث يكون ارتفاع القطب \Over{لو} \Over{كب} ونفرِض موضع الشمس في اوّل السرطان فيكون لذلك ارتفاع الشمس في وقت انتصاف النهار \Over{عز} \Over{يج} وارتفاعها في وقت انتصاف الليل عن افق الشمال \Over{ل} \Over{ج} ومعلوم انّه مثل ارتفاع الجزء المقابل له فوق الارض في خطّ وسط السماء الذي هو \Over{ل} \Over{ج}.\Ln{5} ﴿ ونعلم ذلك ايضًا ﴾ بوجه آخر وجهة اخرى وهي بأَنْ نضعف ارتفاع اوّل الحمل في الاقليم المذكور فما بلغ نقصنا منه ارتفاع اوّل السرطان في وسط السماء وبيّنٌ انّ ارتفاع اوّل الحمل في وسط السماء في هذا الاقليم \Over{نج} \Over{لح} وضِعْف ذلك \Over{قز يو} فاذا نُقص من ذلك \Over{عز} \Over{يج} بقي ارتفاعها في وسط السماء من تحت الارض \Over{ل} \Over{ج} وسمت اوّل السرطان عند طلوعه في هذا الاقليم نُبيّن انّه يكون الى ناحية الشمال من مشرق الحمل \Over{ل} \Over{\AbjadZero{}}\PrNote{1}{37}{Cod. \AR{ج}} جزءًا ﴿ واذ ذلك على ما وصفنا نرسُمْ دائرة لوسط السماء ﴾ عليها\Ln{10} \Over{ا ب ل} على مركزها \Over{ه} وقطر \Over{ل} \Over{ب}\PrNote{2}{37}{Cod. \AR{ا ج}} وليكن قطر \Over{ل} \Over{ب}\PrMark{2} نصف الافق ولتكن نقطة \Over{ا} موضع سمت الرؤس ونصِلْ نقطة \Over{ا} بنقطة \Over{ه} فتكون قوس \Over{ب ا} ربع الدائرة التي بين سمت الرؤس والافق وتكون نقطة \Over{ه} هي موضع مطلع اوّل الحمل \Fo{f. 24v.}ونقطة \Over{ج} موضع مطلع اوّل السرطان وذلك انّ \Over{ه ب} نصف الافق الجنوبيّ وخطّ \Over{ه ل} خط نصف الافق\PrNote{3}{37}{Cod. \AR{الفلك}} الشماليّ وخطّ \Over{ه ا} خطّ ربع الدائرة التى تجوز على نقطة سمت الرؤس ومطلع اوّل الحمل. وترسُم على نقطة اوّل السرطان من دائرة وسط السماء نقطة\Ln{15} \Over{ز} فقوس \Over{ب ز} ارتفاع الشمس في\PrNote{4}{37}{Deest in cod.} نصف النهار وقوس \Over{ز ا} بُعْدها عن سمت الرؤس الذي هو تمام الارتفاع الى ربع الدائرة وترسم على ارتفاع الشمس نصف اللّيل نقطة \Over{ط} فيكون قوس \Over{ط ل} قوس الارتفاع نصف اللّيل من تحت الارض وتُخْرِج\PrNote{5}{37}{Cod. \AR{يخرج}} خطّ \Over{ط ز} يجوز على نقطة \Over{ج} التي يطلع منها اوّل السرطان والموضع المشترك من خطّ \Over{ط ز} وخطّ \Over{ه ا} هو الموضع الذي اذا ارتفعتِ الشمس اليه صارت على سمت \Over{ه} التي يطلع منها اوّل الحمل ولذلك لا يكون لها حينئذٍ ميْل عن سمت مطالع الاعتدال\Ln{20} اذا كان الخطّ الذي من سمت الرؤس يجوز على موضع الشمس وعلى نقطة \Over{ه} من الافق فترسُم على موضع الشمس من خطّ \Over{ه ا}\PrNote{6}{37}{Cod. \AR{خط ل}} علامة \Over{م}. فبيّنٌ هو في هذا الشكل انّ خطّ \Over{ه} \Over{ج}\PrNote{7}{37}{Cod. \AR{ج}} هو خطّ سمت \Ar{38}مطلع اوّل السرطان وهو وتر السمت المنصَّف. وايضًا تُخْرِج\PrNote{1}{38}{Cod. \AR{يخرج}} من نقطة \Over{ز} عمودًا الى خطّ \Over{ه ب} موازيًا لخطّ \Over{ه ا} وهو عمود \Over{ز ك} وهو وتر الارتفاع نصفَ النهار ولذلك يبقى خطّ \Over{ك ه} وتر قوس \Over{ز ا} التي هي تمام الارتفاع فنُريد وجود خطّ \Over{ه م} الذي هو وتر الارتفاع الذي لا ميْلَ لسمته اذ كان خطّ \Over{ه م} مساويًا لعمود \Over{د ح} الذي يظهر انّه وتر قوس \Over{ب د} التي هي مقدار هذا الارتفاع المطلوب اذا كانت دائرة \Over{ا ب ل} مارّةً على سمت الرؤس ونقطة اوّل السرطان فلِأَنَّ مثلَّث \Over{ز ك ج} \Fo{f. 25r.}القائم الزاوية قد صار معلوم الأضلاع\Ln{5} وهو مناسب\PrNote{2}{38}{Cod. \AR{مناسبة}} لمثلَّث \Over{م ه ح} الصغير اذا كانت زاوية \Over{م ه ج} مساويةً لزاوية \Over{ز ك ه} وزاوية \Over{ج م ه} مساوية لزاوية \Over{ك ز ج} وزاوية \Over{ك ج ز} مشتركة للمثلَّثيْن فلذلك تكون نسبة خطّ \Over{ز ك} الى خطّ \Over{ك ج} مثل خطّ \Over{م ه} الى خطّ \Over{ه ج}. وايضًا فانّ نسبة خطّ \Over{ه ج} الى خطّ \Over{ج ك} كنسبة \Over{ه م} الى \Over{ك ز} وهي ايضًا نسبة خطّ \Over{ج م} الى خطّ \Over{ج ز} فاذا القيْنا من خطّ \Over{ك ز} نسبة ]خطّ \Over{ج م} الى خطّ \Over{ج ز}[\PrNote{3}{38}{Cod. \AR{خط ك ج الى نسبة خط ج م}} بقِيَتْ لنا نسبة خطّ \Over{ه م} الى خطّ \Over{ك ز} وكذلك هو اذا اخذنا من خطّ \Over{ك ز} بقدر خطّ \Over{ج ه} من خطّ \Over{ج ك} صارت لنا نسبة \Over{ه م} الى \Over{ك ز}.\Ln{10} حساب ذلك انْ تضرب خطّ \Over{ه ج} الذي قد ظهر انّه \Over{ل} جزءً في خطّ \Over{ك ز} الذي هو \Over{نح لا} وهو وتر قوس \Over{ب ز} المنصَّف فيبلغ الف وسبعمائة وخمسة\PrNote{4}{38}{Deest in cod.} وخمسين جزءًا ونصف جزء وخطّ \Over{ك ه}\Ln{15} الذي هو وتر تمام الارتفاع يكون \Over{يج يز} فخطّ\PrNote{5}{38}{Cod. \AR{قوس}} \Over{ه ج} و \Over{ه ك} مجموعين يكونان \Over{مج يز} وهو خطّ \Over{ك ج} كلّه فاذا قسمنا ذلك \Fo{f. 25v.}على خطّ \Over{ك ج} حصل \Over{م لج} وهو مقدار خطّ \Over{ه م} المطلوب وخطّ \Over{د ح} مثله ولذلك\Ln{20} يكون قوس \Over{د ب} اثنين واربعين جزءًا واثنتين وثلثين دقيقة وهي الارتفاع الذي لا ميْلَ لسمته وذلك ما اردْنا انْ نُبيّن ان شاء اللّٰه.

\ArFig{\begin{tikzpicture}\draw[line width=1.42pt] (122.20pt,109.83pt) circle[radius=109.83pt];
\draw[line width=1.20pt] (121.18pt,219.65pt) -- (123.05pt,0.01pt);
\draw[line width=1.32pt] (12.37pt,109.23pt) -- (232.02pt,110.87pt);
\draw[line width=1.31pt] (69.36pt,206.11pt) -- (219.21pt,58.35pt);
\draw[line width=1.32pt] (69.31pt,206.08pt) -- (69.36pt,109.65pt);
\draw[line width=1.20pt] (21.68pt,154.07pt) -- (121.74pt,154.65pt);
\draw[line width=1.44pt] (21.50pt,153.67pt) -- (22.10pt,109.30pt);
\node[inner sep=0pt] at (123.60pt,236.26pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (62.76pt,210.94pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (127.38pt,157.84pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (16.26pt,155.14pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (242.16pt,114.10pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (161.88pt,102.16pt) {\normalsize \ArLab{ج}};
\node[inner sep=0pt] at (117.06pt,104.62pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (68.82pt,101.68pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (22.56pt,100.78pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (0.00pt,107.56pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (225.60pt,58.06pt) {\normalsize \ArLab{ط}};\end{tikzpicture}}

\ArHead{الباب الثالث عشر}{13}{في معرفة مطالع البروج في كلّ بلد بجهتيْن بالحساب وبالجدول وما يتبع ذلك من العمل بها ان شاء اللّٰه.\Ln{5}\Ar{39}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\104\86\053 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\067\86\047\86\104\86\071 \86\047\86\104\86\050\86\061\86\110\86\054 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\104\86\057 \86\050\86\054\86\107\86\052\86\112\86\122\86\106 \86\050\86\047\86\104\86\055\86\063\86\047\86\050 \86\110\86\050\86\047\86\104\86\054\86\057\86\110\86\104 \86\110\86\105\86\047 \86\112\86\052\86\050\86\071 \86\060\86\104\86\103 \86\105\86\106 \86\047\86\104\86\071\86\105\86\104 \86\050\86\107\86\047 \86\047\86\106 \86\064\86\047\86\041 \86\047\86\104\86\104\86\121\86\160\86\107.}{\AR{الباب} 13}

قال امّا مطالع البروج في موضع معدِّل النهار فقد ذكرناها فيما تقدّم وانّها تمُرّ هناك في وسط السماء وفي الافق بمقدار واحد من ازمان معدّل النهار وكذلك به ممرّها في وسط السماء في كلّ بلد. وامّا في غير ذلك الموضع من المواضع المائلة عنه الى الشمال في جميع البلدان فانّ مطالعها تختلف في الآفاق وذلك انّ البلد اذا كان له عرض اعني اذا مال عن معدّل النهار اختلفت مطالع البروج عليه\Ln{10} فزادت على مطالعها في وسط السماء التي مطالعها في الفلك المستقيم او نقَصت منها فكلّ برج يطلع في بلد من البلدان بأكثر من طلوعه في الفلك المستقيم فإِنّ نظير ذلك البرج يطلع في ذلك البلد بأَقلّ من طلوعه في الفلك المستقيم بمقدار تلك الزيادة ويكون غروب كلّ برج في كلّ بلد بقدر طلوع نظيره فيه. ﴿ فاذا اردت ان تعلم ﴾ مقدار ما يطلع من فلك معدّل النهار مع الاجزاء المفروضة من فلك البروج في كلّ بلد تُريد فخذْ من اوّل الحمل الى الدرجة التي تريد من فلك البروج بمطالع الفلك\Ln{15} المستقيم فما كان فاعرف وتره واضربه في وتر نصف زيادة النهار الاطول في ذلك البلد فما بلغ فاقسمه على نصف القطر فما حصل فقوّسه فما \Fo{f. 26r.}بلغت القوس فهو حصّة ما بين اوّل جزء من الحمل الى تلك الدرجة من اختلاف النهار في ربع الدائرة فاحفَظْه. وان شئت ان تعرف ذلك بجهة اخرى فاضرب وتر عرض البلد في وتر ميل الدرجة فما بلغ فاقسمه على وتر ما يبقى لتمام عرض البلد الى تسعين فما حصل فاضربه في نصف القطر واقسمه على وتر ما يبقى لتمام ميل الدرجة الى تسعين فما حصل فقوّسه\Ln{20} فما بلغت القوس فهو اختلاف النهار في ربع الدائرة من الفلك. فاذا عرفت هذه الحصّة بأَيّ الجهتيْن شئت فانظر فان كان ميل الدرجة شماليًّا فانقص الحصّة التي خرجت لك من ازمان المطالع التي فيما بين اوّل الحمل الى تلك الدرجة في الفلك المستقيم فان كان الميل للدرجة جنوبيًّا فزِد الحِصّة على تلك المطالع فما بلغَتِ المطالع بعد الزيادة او النُقْصان فهو مطالع ما بين اوّل الحمل الى تلك الدرجة في \Ar{40}ذلك البلد. ﴿ واعلَمْ ﴾ أنَّ مطالع الحوت مثل مطالع الحَمَل ومطالع السُّنْبُلة مثل مطالع الميزان ومطالع الدَّلْو مثل مطالع الثَّوْر ومطالع الجَدْي مثل مطالع الجَوْزاء ومطالع القَوْس مثل مطالع السَّرَطان ومطالع الأَسَد مثل مطالع العَقْرَب فقد تكتفي في معرفة المطالع بمعرفة حِصَص ما بين اوّل الحمل الى اوّل السرطان وذلك من درجة الى تسعين درجةً. ﴿ وإِن شئت ﴾ أن تجدْوِلَ المطالع لدرجةٍ درجةٍ او لأكثرَ من ذلك فاعرف حِصّة درجة واحدة من اختلاف النهار وحصّة درجتَيْنِ وثٰلث واربع الى تمام\Ln{5} التسعين\PrNote{1}{40}{Cod. sine articulo.} الّتي تستكمل اختلاف رُبْع الدائرة كلّه فإِذا فعلت ذلك فخُذْ مطالع اوّل\PrNote{2}{40}{Deest in codice.} درجة من الحَمَل بالفلك المستقيم فضَعْها في مَكانَيْن ثمّ ٱنقُص حِصّة الدرجة من احد المكانين وزِدْه على الآخر فالمنقوص منه \Fo{f. 26v.}هو مطالع اوّل درجة من الحمل والمُزاد عليه هو مطالع اوّل درجة من الميزان فزدْه على مائة وثمانين فما بلغ فهو مطالع ما بين اوّل الحمل الى اوّل درجة من الميزان فٱنقُصْه من مائة وثمانين\PrNote{3}{40}{Cod. \AR{ثلثمايه وستين}} فما بقِيَ فهو مطالع ما بين اوّل الحمل الى تسع وعشرين درجة من السُّنْبُلة وٱنقُص ايضًا مطالع الدرجة من\Ln{10} الحمل من ثلثمائة وستين فما بقي فهو مطالع ما بين اوّل الحمل الى تسع وعشرين درجة من الحوت. وكذلك تفعَل بحِصّة درجتين وثٰلث واربع الى تمام تسعين حتّى تجزِّئَه لجميع الفلك على حَسَب ما تُريد من تفاضُل الاجزاء إِن شاء اللّٰه. ﴿ وقد أثْبَتْنَا مَطالع البروج بمدينَة الرَّقّة ﴾ على تفاضُل درجةٍ بدرجةٍ كاملًا وفي باقي الاقاليم على تفاضُل عشر درجات لقِلّة ما يقع فيما بين المطالع من الاختلاف في مقدار هذا التفاضل وجعَلْنا تفاضُل زيادة النهار في المطالع المرسومة في الجداول برُبْع ساعة معتدلة\Ln{15} ليكون أصحَّ فيما يُحْتاج اليه من عمل المطالع واحْكَمَ من المطالع الّتي عُمِلتْ بتفاضُل نصف ساعة. ﴿ فان شئتَ ﴾ ان تعرِف مطالع ايّ درجة شئتَ بالجَدْول فٱطلُب مثل تلك الدرج الّتي تُريد معرفة مطالعها من ايّ البروج شئتَ في سَطْر العدد المُشترِك في جدول مطالع البروج في الإِقليم المحدود او في مطالع الفلك المستقيم ايّهما اردتَّ وقَدْر ما تلقاءَه من ازْمان المطالع الّتي تلقاءَه في جَدْوَل البُرْج الّذي ذلك العدد منه فان كان عَمَلك بمطالع الاقاليم فهي مطالع ما بين اوّل الحمل الى تلك الدرجة وإِن\Ln{20} كان عَمَلك بمطالع الفلك المستقيم فهي مطالع ما بين اوّل الجدي الى تلك الدرجة فإِن كان مع الدرج دقائق فٱعرِف مقدارها من ستّين اذا كان تفاضُل العدد بدرجة واحدة فما كان فخُذْ بقَدْره من فَضْل \Ar{41}ما بين تلك المطالع والمطالع الّتي تتلوها بدرجة فما حصل فزِدْه على المطالع \Fo{f. 27r.}الّتي حصلت لك بإِزاء الدرج التامّة فما بلغ فهو مطالع الدرجة والدقيقة الّتي اردتّ. وان كان تفاضُل العدد بعَشَر درجاتٍ نظرتَ الى ما يفضُل معك من الدرج والدقائق الزائدة على ما تَجِدُ في الجدول كم يكون مقدارُها من العَشَر درجاتٍ فما كان اخذتَّ بقَدْره من فُضول المطالع في الجدول أَعْنِي المطالعَ الّتي أصَبْتَ وما هو اكثر منها في العدد بعشر درجات فما بلغ فزدْه على المطالع الّتي تحت العَشَرَات فما حصَل فهو\Ln{5} مطالع تلك الدرجة. ﴿ وإِن اردتَّ ﴾ أن تعرِف درج البروج من قِبَل المطالع ويُسمَّى تَقْويسَ المطالع وتَحْويلَها الى درج السَّوَاء الّتي هي درج البروج فٱطلُب مثل عدد أزمان المطالع الّتي معك في جَدْوَل مطالع الفلك المستقيم او مطالع الإِقليم ايّهما اردتَّ فحيْثُ ما أَصَبْتَ مِثلَه او ما هو أقربُ اليه ممّا هو أقلّ منه فخُذْ ما تلقاءَه من درج البروج المرسومة في سَطْر العدد المُشْترِك فما كان فهي الدرجة الّتي تُريد من ذلك البرج الّذي وجدتَّ عدد الأزمان فيه ثم انقُص الازمان الّتي معك فما\Ln{10} بقِيَ معك نظرتَ فإِن كان تفاضُل العدد بدرجة ضربتَه في ستّين دقيقةً وإِن كان تفاضُله بعَشَر درجاتٍ ضربتَه في ستّمائة دقيقةٍ فما بلغ قسَمْتَه على تفاضُل المطالع الّتي بين ذلك الباب والباب الّذي يتلوه فما حصَل من الدرج والدقائق بعد القِسْمة فزِدْه على الدرج الّتي خرجتْ لك بَدْئًِّا\PrNote{1}{41}{Cod. scribit semper \AR{بديا}} فما بلغتْ بعد ذلك فهو مقدار ما يطلُع من ذلك البرج أو\PrNote{2}{41}{Cod. \AR{و}} يتوسّط السماءَ ايّهما عملت به. ﴿ وإِن شئتَ ﴾ أَن تنظُر الى الفَضْل الّذي يبقَى معك كم يكون من تفاضُل المطالع فتأْخذ بقَدْره من تفاضُل العدد فما كان فزِدْه\Ln{15} على ما كان حصَل لك من الدرج. ﴿ وإِن اردتَّ أَن تعرِف ﴾ قوس النهار والليل بالجدول وذلك مقدار ما يطلُع من فلك معدِّل النهار من وقت طُلوع الشمس \Fo{f. 27v.}الى وقت غُروبها أو من وقت مَغيب الشمس الى وقت طلوعها من غَدٍ فٱعرِف الجزء الّذي فيه الشمس في ذلك اليوم الّذي تريد وخُذْ ما تلقاءَه من ازمان المطالع الّتي تلقاءَه في الإِقليم المحدود الّذي يكون عَرْض تلك المدينة مثْلَه او اقربَ اليه من غيره من الاقاليم فانقُصْه من المطالع الّتي تلقاءَ الجزء من المقابِل لجزء الشمس في ذلك الإِقليم\Ln{20} فما بقِيَ فهو مقدار قوس النهار. فان كانت مطالع درجة الشمس اكثرَ من مطالع الدرجة المقابِلة لها وهي الّتي هي نظيرة درجة الشمس زِدْتَّ على مطالع نظيرة درجة الشمس دوْرًا ثمّ نقَصْتَ من المجتمع \Ar{42}مطالع درجة الشمس يكون الباقي قوْسَ النهار. فاذا عرَفْتَ قوس النهار فانقصه من دَوْرة يكون الباقي قوس الليل. ﴿ وإِن شئتَ قوس النهار بجِهَة أُخْرَى ﴾ فخُذْ ازمان المطالع الّتي بازاء\PrNote{1}{42}{In cod. semper scribitur \AR{بازى}} جزء الشمس في الاقليم وازمان المطالع الّتي بإِزاء جزء الشمس ايضًا في الفلك المستقيم فما كانت فانقُص منها تسعين لتبقَى من اوّل الحمل فاذا فعلت ذلك فخُذْ فضْل ما بينها\PrNote{2}{42}{Cod. \AR{بينهما}} وبين المطالع الّتي خرجتْ لك من الاقاليم ثمّ ٱنظُر فإِنْ كانت ازمان مطالع الاقاليم هي الاكثر فانقُص ذلك الفضل من تسعين وإِن كانت\Ln{5} هي الاقلّ فزِدْ ذلك الفضل على تسعين فما\PrNote{3}{42}{Cod. \AR{فلما}} بلغَت التسعون بعد الزيادة او النُّقْصان فهو مقدار نصف قوس النهار فأضْعِفْه يكون قوْسَ النهار كُلِّه. ﴿ وٱعْلَم ﴾ أنّ هذا الفضْل الّذي بين المطالع هو حِصّة جزء الشمس من الاختلاف أعْني اختلافَ النهار فاذا عرفتَه نظرت الى درجة الشمس فإِن كانت في البروج الشَّماليّة زدْتَ ذلك على تسعين وإِن كانت في الجنوبيّة نقَصْتَه من تسعين فما حصَل من ذلك فهو نصف قوس النهار وذلك هو ما يكون من فلك معدِّل النهار من طلوع الشمس الى توسُّطها السماءَ\Ln{10} في وقت انتصاف \Fo{f. 28r.}النهار وضِعْف ذلك هو قوس النهار كلِّه والمَعْنَى واحدٌ في العَمَليْن. ﴿ فإِن اردت ﴾ أن تعْلَمَ مقدار ساعات النهار وساعات الليل المُعْتَدِلة فٱقسِمْ قوس النهار او قوس الليل على خمسة عشر فما بلغ فهو ساعات أيّهما حسَبْتَ له فإِذا عرفتَ ساعات احدهما نقصتَها من اربع وعشرين يكون الباقي ساعاتِ الآخر. وإِن اردتَّ معرفة ازمان ساعات النهار والليل الزمانيّة الّتي تكون أبدًا اثنتيْ عَشْرة ساعة والليل مثلها وتُسمَّى الساعات المُعوَّجة فاقسِمْ قوس ايّهما شئتَ من النهار او الليل على اثنيْ عشر\Ln{15} فما بلغ فهو ازمان ساعاته فانقُصْ ازمان ساعات ايّهما حسَبْتَ له من ثلثين تبقَى لك ازمان ساعات الآخر. وذلك أنّ هذه الثلثين هي ازمان ساعتين معتدلتين فما نقَص من ازمان الساعة من الليل او من النهار زاد في الأُخْرى. ﴿ وإِن اردت ﴾ أن تعلَم ازمان الساعات بجِهَةٍ أُخْرَى فخذْ سُدْس فَضْل اختلاف النهار الّذي قد تقدَّم ذكره في هذا الباب فإِن كانت الشمس او الدرجة الّتي تُريد في نصف الفلك الشَّماليّ فزدْ ذلك السدْس على خَمْس عشْرة وإِن كان في النصف الجنوبيّ فانقُصْه من\Ln{20} خمس عشْرة فما حصَل بعد الزيادة او النُّقْصان فهو ازمان ساعات النهار. ﴿ فان شئتَ ﴾ أن تعرِف ازمان ساعات النهار بالجدول فأَدْخِلْ جزء الشمس او غيرها من درج البروج في جدول مطالع الاقاليم \Ar{43}المحدود الى تلك المدينة منه في سَطْر العدد المشترك وخذْ ما بإِزائه من ازمان الساعات المرسومة في جدول البرج الّذي ذلك العدد منه فما حصل فهو ازمان ساعات النهار. وان شئتَ أن تعلَم ازمان ساعات الليل فأَدْخِلْ نظير درجة الشمس المقابِلة لها او نظير الدرجة الّتي تُريد في تلك المطالع وخذْ ما بإِزائها من ازمان الساعات على تلك الجهة فما كان فهو ازمان ساعات الليل. \Fo{f. 28v.}وقد يُعْرَف احدهما من الآخر اذا نُقِص احدُهما من ثلثين درجة فتبقَى ازمان الآخر. ﴿ وإِن اردت أن تعرِف ﴾ قوس\Ln{5} النهار من قِبَل ازمان الساعات او قوس الليل منها ايّهما شئتَ منها فٱضرِبْ ازمان ايّهما اردتَ في ستّة وما بلغ فهو قوس نصف النهار او الليل ايّهما كنت حسَبْت له ثمّ أَضْعِفْ ذلك فما بلغ فهو قوسه كلُّها. وإِن ضربْتَ اجزاء\PrNote{1}{43}{Plato « unum » vertit. Auctor fortasse \AR{اجزاء احد} scripserat.} الازمان في اثنيْ عشر كان مقدار قوس النهار او الليل للدرجة الّتي حسَبْتَ لها. ﴿ وإِن اردت أن تحوِّلَ ﴾ ساعات الاعتدال الى الزمانيّة فاضرِب الساعات المعتدلة في خمسة عشر واقسِمْها على ازمان ساعات النهار او\PrNote{2}{43}{Cod. \AR{و}} الليل ايّهما شئت فما كان فهو ساعات زمانيّة من الليل او\Ln{10} النهار على حَسَب ما كانت تلك المعتدلة. وإِن اردتَّ أن تُحوِّل الساعات الزمانيّة الى المعتدلة ضربتَ ما كان من ساعات النهار في أزمان ساعات النهار وما كان من ساعات الليل في ازمان ساعات الليل فما اجتمع قسَمْتَه على خَمْسَةَ عَشَرَ فما بلغ فهو ساعات معتدلة\PrNote{3}{43}{Deest in cod.} وكسورها إن بقِيَ كَسْر إِن شاء اللّٰه.

\ArHead{الباب الرابع عشر\Ln{15}}{14}{في معرفة عروض البلدان بالرصد.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\061\86\047\86\050\86\071 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\071\86\061\86\110\86\066 \86\047\86\104\86\050\86\104\86\057\86\047\86\106 \86\050\86\047\86\104\86\061\86\065\86\057.}{\AR{الباب} 14}

قال اذا اردتَّ أنْ تعرِف عرض ايّ بلد شئت وهو ارتفاع القُطْب الشماليّ فيه وبُعْده ايضًا عن معدّل النهار فٱعرِف ارتفاع الشمس في وقت انتصاف النهار من ايّ جهة\PrNote{4}{43}{Deest in cod.} شئتَ وذلك حيْثُ تجوز الشمس\Ln{20} على خطّ نصف النهار بالرُبْع او بمعرفة الظِلّ فإِذا عرفتَ الارتفاع بأيّ الجهتيْن كان فاعرفْ مَيْل درجة الشمس في ذلك الوقت فإِن كان شماليًّا فٱنقُصْه من الارتفاع وإِن كان جنوبيًّا فزِدْه عليه فما بلغ الارتفاع \Ar{44}بعد الزيادة او النُّقْصان فهو ارتفاع أوّل الحَمَل او\PrNote{1}{44}{Cod. \AR{و}} اوّل الميزان في ذلك البلد فانقُصْه من تسعين فما بَقِيَ فهو عرض ذلك البلد. وإِن عرفتَ عرض البلد من جَدْوَل عرض المُدُن كان ذلك بالتقريب وليس في الصِّحّة كالمأخوذة بالرصد.\PrNote{2}{44}{Quae, pauci momenti, Plato addit, vide in versione nostra.}

\ArHead{الباب الخامس عشر\Ln{5}\FoOnly{f. 29r.}}{15}{في معرفة ارتفاع الشمس في وقت انتصاف النهار في كلّ يوم تُريد.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\056\86\047\86\105\86\063 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\061\86\052\86\101\86\047\86\071 \86\047\86\104\86\064\86\105\86\063 \86\101\86\112 \86\110\86\102\86\052 \86\047\86\106\86\052\86\065\86\047\86\101 \86\047\86\104\86\106\86\107\86\047\86\061 \86\101\86\112 \86\103\86\104\86\121 \86\112\86\110\86\105 \86\052\86\117\86\061\86\112\86\057.}{\AR{الباب} 15}

قال اذا أردتَّ أن تعرِفَ ارتفاع الشمس في وقت انتصاف النهار من كلّ يوم تُريد\PrNote{3}{44}{Deest in cod.} فاعرفْ مَيْل الجزء الّذي فيه الشمس فإِن كان شماليًّا فانقُصْه من عرض البلد وان كان جنوبيًّا فزدْه عليه فما بَلَغَ عرضُ البلد بعد الزيادة عليه او النُّقْصان منه فانقصْه من تسعين فما بقي فهو ارتفاع الشمس في وقت\Ln{10} نصف النهار. وان كان الميل اكثر من عرض البلد علِمْتَ أنّ الشمس في ناحية الشَّمال من نُقْطة سَمْت الرُّؤُس فزدْ على عرض البلد تسعين وانقصْ منه ميل الدرجة فما بقي فالارتفاع مثله عن أُفْق الشمال. ﴿ وان اردتَّ أن تعلم ﴾ ارتفاع الشمس نصفَ النهار بجهة اخْرَى فانقصْ عرض البلد من تسعين فما بقي فهو ارتفاع أوّل الحمل فإِن كان الميل شماليًّا فزده على ارتفاع ]اوّل الحمل[\PrNote{4}{44}{Deest in cod.} وإِن كان جنوبيًّا فانقصْه منه فما بلغ ارتفاع اوّل الحمل بعد الزيادة او النقصان فهو ارتفاع الشمس نصف النهار\Ln{15} فإِن زاد ذلك على تسعين فانقصْه من مائة وثمانين فما بقي فهو الارتفاع عن أُفْق الشمال.

\ArHead{الباب السادس عشر}{16}{في معرفة ما يمضي من النهار من ساعة بقياس الشمس ومعرفة الطالع.\Ln{20}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\057\86\063 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\047 \86\112\86\105\86\066\86\112 \86\105\86\106 \86\047\86\104\86\106\86\107\86\047\86\061 \86\105\86\106 \86\063\86\047\86\071\86\051 \86\050\86\102\86\112\86\047\86\063 \86\047\86\104\86\064\86\105\86\063 \86\110\86\105\86\071\86\061\86\101\86\051 \86\047\86\104\86\067\86\047\86\104\86\071.}{\AR{الباب} 16}

قال اذا اردتَّ أن تعلَم ما مضَى من النهار من ساعة بقِيَاس الشمس فٱعرِف ارتفاع الشمس في وقت انتصاف النهار من ذلك اليوم ثمّ اعرفْ نصف قوس النهار في ذلك اليوم ثمّ قِسِ ارتفاع \Ar{45}الشمس برُبْع او بالظِّلّ واذا عرفتَ الارتفاع في ايّ وقت شئتَ من النهار فٱعرف وَتَر نصف قوْس النهار رَاجِعًا\PrNote{1}{45}{Expectandum potius erat \AR{الراجع}; sed ita quoque in cap. XVII, XXI et XXII legitur. Videtur ergo \AR{حال} pronominis secundae personae esse, a verbo \AR{فاعرف} pendens.} على الجهة المرسومة في صَدْر الكتاب في باب معرفة الأوْتار الراجعة من قِبَل القِسِيّ ثمّ خُذْ وَتَر ارتفاع الشمس في وقت القياس فٱضرِبْه في وتر نصف قوس النهار الراجع فما بلغ فاقسِمْه على وَتَر ارتفاع نصف النهار فما حصَل من القِسْمة فانقُصْه من وَتَر نصف قوس النهار الراجع فما بَقِيَ فٱعرف قوسه \Fo{f. 29v.}الراجعة على ما رسَمْتُ في تَقْويس الأوتار الراجعة فما بلَغَت القوْسُ الراجعة حفِظْتَّه فإِن كان\Ln{5} القياس قبْل نصف النهار نقَصْتَ تلك القوس من نصف قوس النهار وإِن كان القياس بعد نصف النهار زِدْتَّ القوس الراجعة على نصف قوس النهار فما بلغ نِصْفُ قوس النهار بعد الزيادة او النُّقْصان فهو ما دار من الفَلَك مُنْذُ طلَعَت الشمس الى وقت القياس. فاقسِمْه على ازمان ساعات النهار أَعْني ذلك اليوم المأْخوذة بجزء الشمس فما بلغ فهو ما مَضَى من النهار من ساعة زمانيّة. وإِن قسَمْتَه على خمْسَةَ عَشَرَ كانت ساعات معتدلة. ﴿ فإِذا اردتَّ أن تعرِفَ الطالع ﴾ من قِبَل ما دار من الفَلَك فزِدْ ما\Ln{10} دار من الفلك على ازمان المطالع الّتي بإِزاء جزء الشمس في الإِقْليم فما بلغ عرفتَ به الطالع على تلك الجهة الّتي بَيَّنَّا مَأْخَذَها في صَدْر الكتاب. وإِن شئتَ أن تأخُذ القوس الراجعة الّتي تحصُل لك فهي بُعْد الشمس عن خطّ وَسَط السماء فتقْسِمُها على ازمان ساعات النهار فما حصل تنقُصُه من ستّ ساعات اذا كان القياس قَبْل نِصْف النهار وتَزيدُه\PrNote{2}{45}{Cod. \AR{ترده}} على ستّ ساعات اذا كان القياس من بَعْد نصف النهار فما بلغ فهو ما مضى من النهار من ساعة زمانيّة وتُحوِّلُها الى ساعات الاعتدال إِن شئت. وإِن\Ln{15} اردتَّ معرفة الطالع من قِبَل هذه القوس الراجعة فانقُصْها من مطالع درجة الشمس في الفلك المستقيم اذا كان القياس من قَبْل نصف النهار وزدْها على المطالع اذا كان القياس من بَعْد نصف النهار فما بلَغَتِ المطالع عرفْتَ بها الطالع ووَسَط السماء وذلك بأَنْ تُقوِّس هذه المطالع في الاقليم وفي الفلك المستقيم وتعْلَمَ ما يُقابِلُها من دَرَج البروج على الجهة المذكورة في باب معرفة درج البروج من قِبَل ازمان المطالع.\Ln{20}

\ArHead{الباب السابع عشر\FoOnly{f. 30r.}}{17}{في معرفة الارتفاع من قِبَل الساعات.\Ln{5}\Ar{46}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\050\86\071 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\104\86\047\86\061\86\052\86\101\86\047\86\071 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\047\86\104\86\063\86\047\86\071\86\047\86\052.}{\AR{الباب} 17}

قال اذا اردتَّ أن تعرِفَ الارتفاع من قِبَل ما يمضي من ساعات النهار فخُذِ الساعات من طلوع الشمس الى الساعة المفروضة فإِن كانت من ساعات الاعتدال فٱضرِبْها في خمْسَةَ عَشَرَ وإِن كانت زمانيّةً ففي ازمان ساعات ذلك اليوم فما اجتمع من إِحْدَى الجِهَتَيْن نظرْتَ فإِن كان ذلك اقلَّ من نصف قوس النهار نقصْتَه من نصف قوس النهار وإِن كان اكثرَ منه ألقَيْتَ منه نصف قوس النهار فما حصَل بعد ذلك فهو بُعْد الشمس عن وَسَط السماء فٱعرفْ وَتَرَه راجعًا\PrNote{1}{46}{Cf. cap. praecedens, p. \AR{٤٥}, adnot. 1.} وانقُصْه من وتر نصف قوس\Ln{10} النهار الراجع فما بَقِيَ فاضربْه في وتر ارتفاع الشمس في نصف نهار ذلك اليوم فما بلغ فاقسِمْه على وتر نصف قوس النهار الراجع فما حصل فقَوِّسْه على ما رسَمْتُ لك في تَقْوِيس الأوتار فما بلغَتِ القوس فهو مقدار الارتفاع عن الأُفْق في تلك الساعة المفروضة قبْل نصف النهار فالارتفاع من ناحية المَشْرِق وإِن كان بعده فهو من ناحية المَغْرِب.\Ln{15}

\ArHead{الباب الثامن عشر}{18}{في معرفة ابعاد الكواكب عن فلك معدِّل النهار وما يتوسّط السماءَ معها من اجزاء البروج.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\105\86\106 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\050\86\071\86\047\86\057 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\071\86\106 \86\101\86\104\86\103 \86\105\86\071\86\057\86\120\86\121\86\104 \86\047\86\104\86\106\86\107\86\047\86\061 \86\110\86\105\86\047 \86\112\86\052\86\110\86\063\86\121\86\067 \86\047\86\104\86\063\86\105\86\047\86\041\86\116 \86\105\86\071\86\107\86\047 \86\105\86\106 \86\047\86\054\86\062\86\047\86\041 \86\047\86\104\86\050\86\061\86\110\86\054.}{\AR{الباب} 18}

قال اذا اردتَّ أن تعرِفَ أَبْعاد الكواكب عن فلك مُعَدِّل النهار والجزء الّذي يتوسَّط السماءَ من\Ln{20} اجزاء البروج بَحسَب مواضعها في الطول والعَرْض فأَمّا كلُّ كوكب يكون على دائرة البروج أعْني لا عَرْضَ له فإِنَّ مَجْراه مَجْرَى الشمس في مَيْله عن معدِّل النهار الّذي هو بُعْدها عنه وأمّا ما كان \Ar{47}منها له عرض في إِحْدَى الجهتيْن فإِنَّ بُعْدَه عن معدِّل النهار يقع اقلَّ من عرضِهِ وميْلِ الجزء الّذي هو فيه اذا جُمِعَا جَميعًا او نُقِصَ احدُهما من الآخر بَحسَب الاستحقاق. وذلك أنّ عرض الكوكب يخرُج من قوس نجوز\PrNote{1}{47}{Cod. \AR{يجوز}} على قُطْبَيْ فلك البروج وموضِع الكوكب في الطول والعرض وبُعْدُه عن مُعَدِّل النهار يخرُج من قوس تجوز\PrMark{1} على قُطْبَيْ معدّل النهار *وعلى مَوْضِع الكوكب ولذلك يكون توسُّط السماء مع غير الجزء الّذي هو له من اجزاء البروج\PrNote{2}{47}{Deest in cod.} اذا كان له عرض إِلّا ما وافَقَ منها في مسيره نُقْطةَ أوّل\Ln{5}\FoOnly{f. 30v.} السَّرَطان وأوَّل الجَدْي فإِنّه عند ذلك فقط يخرُج\PrNote{3}{47}{Cod. \AR{فخرج}} بُعْده عن معدّل النهار وعرضه من قوس واحدة فيكون مُساوِيًا للميْل مع ما يُزاد عليه او يُنْقَص منه من عرض الكوكب ولذلك يكون توسُّط السماء مع النقطة الّتي هي فيها من النقطتَيْن فما كان من الكواكب ذات العرض فيما بين أوّل السرطان الى آخِر القوس فإِنّه اذا كان عرضه في الشمال من نِطاق البروج توسَّط السماءَ من بعد توسُّط الدرجة الّتي هو فيها واذا كان عرضه في الجنوب توسَّطها من قَبْل توسُّط الدرجة الّتي هو فيها. وما كان منها فيما\Ln{10} بين اوّل الجدْي الى آخِر الجَوْزاء فإِنّه اذا كان عرضه في الشمال توسَّط السماءَ مع اجزاءٍ تتقدّم الجزء الّذي هو فيه\PrNote{4}{47}{Cod. \AR{فيها}} أعْني قبل توسُّط الجزء الّذي هو فيه\PrMark{4} وامّا إِن كان عرضه في الجنوب توسَّطها مع اجزاءٍ تالية للجزء الّذي هو فيه أعْني من بَعْد توسُّط الجزء الّذي هو فيه من اجزاء البروج. ﴿ فاذا اردتَّ أن تعرِفَ بُعْد احد الكواكب ﴾ ذات\PrNote{5}{47}{Cod. \AR{ذوات}} العُروض عن فلك معدِّل النهار ومع ايّ اجزاء البروج يتوسّط السماءَ فٱعرِفْ عرض الكوكب وجهته وميل الجزء الّذي يتّفِق فيه فإِنْ كان العرض والميل في\Ln{15} جهة واحدة فٱجْمَعْهما جميعًا وإِن كانا في جهتيْن مُخْتَلِفتين فانْقُصِ الأقلَّ من الأكثر فما حصَل فهو العرض المعدَّل فاعرفْ جهته الّتي يحصُل فيها ثمّ خُذْ وَتَر هذا العرض المعدَّل فٱضرِبْه في وتر ما يبقى لتمام الميل كلّه الى تسعين فما بلغ فاقسِمْه على وتر ما يبقى لتمام الجزء الى تسعين وهو تمام ميله فما حصل فقَوِّسْه فما بلغَتِ القوس فهو بُعْد الكوكب عن فلك معدِّل النهار في جهة العرض المعدَّل *فاحفَظْه ثمّ خذْ بُعْد الدرجة الّتي فيها الكوكب عن رأْس السرطان او رأْس الجدْي الى ايّهما كانت الدرجة اقربَ\Ln{20}\FoOnly{f. 31r.} من أَمَامه او خَلْفه وذلك بأَنْ تأخُذَ أزمان المطالع الّتي تِلقاءَ\PrNote{6}{47}{Cod. \AR{يلقا}} الجزء الّذي فيه الكوكب من الفلك المستقيم فإِن كان اقلَّ من تسعين اخذتَّها بعَيْنها وإِن كانت اكثرَ من مائتين وسبعين نقَصْتَها من \Ar{48}ثلثمائة وستّين فما حصَل من ايّ الجهتين كان\PrNote{1}{48}{Deest in cod.} فهو بُعْد الكوكب عن رأس الجدي. وإِن كانت اكثرَ من تسعين الى مائة وثمانين نقصْتَها من مائة وثمانين فما بقي اخذتَّه وإِن كانت اكثرَ من مائة وثمانين الى تمام مائتَيْن وسبعين القَيْتَ منها \Over{قف} فما حصَل من إِحدَى الجهتين فهو بُعْد الدرجة عن رأْس السرطان فأَيّ ذلك اتّفق فاحفَظْه واعرِفْ وَتَره ايضًا ثمّ خذْ وتر عرض الكوكب فاضرِبْه في وتر الميل كلّه فما بلغ فاقسِمْه على وتر تمام بُعْد الكوكب عن فلك معدِّل النهار الى تسعين فما حصل فاضربه\Ln{5} في وتر بعد الدرجة الّتي فيها الكوكب عن رأْس السرطان او رأْس الجدي في الفلك المستقيم الّذي قد حفظتّه فما بلغ فاقسِمْه على ]وتر ما يَبْقَى لتَمام مَيْل الدرجة الّتي فيها الكوكب الى تسعين[\PrNote{2}{48}{Verba quae uncis inclusa addidi, fortasse lineam vetusti exemplaris im- plebant, quam scriptor apographi, ex quo codex noster et codex Platonis orti sunt, neglegentia omisit. Postea lector aliquis, rerum mathematicarum haud valde peritus, lacunam supplevit verbis \AR{نصف القطر}, quae codex noster et Plato inepte habent.} فما حصل فقَوِّسْه فما بلغَتِ القوس فهو اختلاف مَجاز الكوكب في وَسَط السماء فإِن كان الكوكب فيما بين اوّل السرطان الى آخِر القوس وكان عرضه شماليًّا فزِدِ اختلاف مَجازه في وسط السماء على ازمان المطالع الّتي تلقاءَ الجزء الّذي فيه الكوكب في الفلك المستقيم. وإِن كان عرضه جَنوبيًّا فانقُصِ اختلاف\Ln{10} مَجازه من هذه الازمان وٱتْبَع العَمَلَ الأوّل. وإِن كان الكوكب فيما بين اوّل الجدي الى آخِر الجَوْزاء وكان عرضه شَماليًّا فانقُصِ اختلاف مَجازه من الازمان المذكورة وإِن كان عرضه جَنوبيًّا فزد اختلاف مجازه على الازمان فما بلغت ازمان مطالع درجة الكوكب في الفلك المستقيم \Fo{f. 31v.}بَعْدَ الزيادة عليها او النُّقْصان منها فخُذْ ما بإِزائها من درج البروج في مطالع الفلك المستقيم فما كان فهو الجزء الّذي يتوسَّط السماءَ مع الكوكب من اجزاء البروج أعْني البرج الّذي وجدتَّ عدد الازمان فيه إِن شاءَ اللّٰه.\Ln{15}

\ArHead{الباب التاسع عشر}{19}{في معرفة قوس نهار احد الكواكب وازمان ساعاته\PrNote{3}{48}{Cod. \AR{ساعات}} في كلّ بلد.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\052\86\047\86\063\86\071 \86\071\86\064\86\061. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\102\86\110\86\063 \86\106\86\107\86\047\86\061 \86\047\86\055\86\057 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\110\86\047\86\062\86\105\86\047\86\106 \86\063\86\047\86\071\86\047\86\052\86\107 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\104\86\057.}{\AR{الباب} 19}

قال اذا اردتَّ أنْ تعْلَمَ قوس نهار أيّ كوكب شئتَ وهو مكانه فَوْقَ الارض من حِينِ يطلُع الى\Ln{20} أن يَغيب وهو ما يطلُع من فلك معدِّل النهار من طلوع الكوكب الى مَغيبه فاضرِبْ وَتَر بُعْد الكوكب \Ar{49}عن معدِّل النهار في وَتَر عَرْض البلد فما بلغ فاقسِمْه على وتر ما يبقَى لتمام عرض البلد الى تسعين فما حصل فاضربه في نِصْف القُطْر فما بلغ فاقسمْه على وتر ما يبقى لتمام بُعْد الكوكب عن فلك معدِّل النهار الى تسعين فما حصَل من فلك فقوّسْه فما بلغَتِ القوس فهو اختلاف رُبْع دائرة الكوكب فان كان بُعْد الكوكب عن فلك معدِّل النهار شَماليًّا فزِدِ اختلاف رُبْع دائرته على تسعين وإِن كان جَنوبيًّا فانقُصْه من تسعين فما حصل بَعْدَ الزيادة او النُّقْصان فهو نصف قوس نهار الكوكب فاحفَظْه ثمّ خُذْ\Ln{5} سُدْسه فما بلغ فهو ازمان ساعاته فوْق الارض ثمّ أَضْعِفْ نصف قوس نهاره فما بلغ فهو قوس نهار الكوكب كلِّه فَوْق الارض فانقُصْه من ثلثمائة وستّين فما بقِيَ فهو قوس ليله كلِّه تَحْتَ الارض وكذلك تنقُص ازمان ساعاته النهاريّة من ثلثين فما بقي فهو ازمان ساعاته الليليّة الّتي تحت الارض. وامّا ما كان من الكواكب لا عَرْضَ له فإِنّ قوس نهاره هو قوس نهار الدَّرَجة الّتي هو فيها لا حَوْلَ عنها لأنّ مَجْراه مجرى الشمس سَوَاءً.\Ln{10}

\ArHead{الباب الموفي عشرين}{20}{في معرفة الدرجة الّتي يطلُع معها الكوكب والّتي معها يَغيب من فلك البروج في كلّ بلد.\Ln{15}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\105\86\110\86\101\86\112 \86\071\86\064\86\061\86\112\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\104\86\057\86\061\86\054\86\051 \86\047\86\104\86\121\86\052\86\112 \86\112\86\067\86\104\86\117\86\071 \86\105\86\071\86\107\86\047 \86\047\86\104\86\103\86\110\86\103\86\050 \86\110\86\047\86\104\86\121\86\052\86\112 \86\105\86\071\86\107\86\047 \86\112\86\116\86\072\86\112\86\050 \86\105\86\106 \86\101\86\104\86\103 \86\047\86\104\86\050\86\061\86\110\86\054 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\104\86\057.}{\AR{الباب} 20}

قال اذا اردتَّ أن تعرِفَ الدرجة الّتي يطلُع معها الكوكب والّتي معها يَغيب من درج \Fo{f. 32r.}البروج فخُذْ نِصْف قَوْس نهار الكوكب ونصف قوس نهار الدرجة الّتي تتوسَّط السماءَ معه واعرِفْ ما بينهما من الفَضْل فما كان فهو نصف اختلاف النهاريْن فاحفَظْه ثمّ انظُرْ فإِن كان نصف قوس نهار الكوكب اكثرَ من نصف قوس نهار الدرجة الّتي تتوسَّط السماءَ معه فانقُصْ نصف اختلاف النهارَيْن من ازمان المطالع الّتي بإِزاء الجزء الّذي يتوسَّط السماءَ مع الكوكب في الإِقْليم المحدود وإِن كان نصف قوس\Ln{20} نهار الكوكب هو الاقلُّ فزِدْ نصف اختلاف النهارَيْن على تلك الازمان فما بلغت ازمان الجزء الّذي يتوسَّط السماءَ مع الكوكب في الإِقْليم بَعْدَ الزيادة او النُّقْصان فهي ازمان مطالع الدرجة الّتي يطلُع معها الكوكب في ذلك البلد فاعرفْ ما بإِزائها من درج البروج في مطالع الاقليم فما كان فهو الجزء الّذي يطلُع معه الكوكب في ذلك البلد من ذلك البرج الّذي وقع عدد الازمان فيه. ﴿ وان اردت أن \Ar{50}تعرف الدرجة ﴾ الّني يغيب معها ذلك الكوكب فخُذِ الازمان الّتي بإِزاء الدرجة النظيرة للدرجة الّتي تتوسَّط السماءَ مع الكوكب في ذلك الاقليم ثمّ انظُرْ فإِن كان نصف قوس نهار الكوكب اكثرَ من نصف قوس نهار الدرجة الّتي تتوسَّط السماءَ معه فزِدْ نصف اختلاف النهارين على تلك الازمان فإِن كان نصف قوس نهار الكوكب هو الاقلُّ فانقُصْ نصف اختلاف النهارين من تلك الازمان فما بلغَتِ الازمان بَعْدَ الزيادة او النقصان فهي ازمان مطالع الدرجة المقابِلة للدرجة الّتي معها يغيب\Ln{5} الكوكب فخُذْ ما بإِزائها من درج البروج في مطالع الاقليم فما كان فهي الدرجة المقابلة للدرجة الّني يغيب معها الكوكب فاعرِفْ نظيرة تلك الدرجة فهي الدرجة الغاربة من فلك البروج مع مَغيب الكوكب. ومعلوم أنّه اذا لم يكن له عرض لم يختلِفْ مَمَرُّه في وسط السماء وكان طلوعه وغروبه مع الجزء الّذي هو فيه من اجزاء فلك البروج. وإِن شئتَ \Fo{f. 32v.}أن تَزيد قوس نهار الكوكب كلَّها على ازمان مطالع الدرجة الّتي يطلُع معها في الإِقليم فما بلغ فهو مطالع الدرجة النظيرة للدرجة الّني يغيب معها\Ln{10} فاعرفْ ما يقابِلها من درج البروج فما كان فإِنّه يغيب مع نظيرة تلك الدرجة. وقد تعرِفُ الدرجة الّني يطلُع والّتي يغيب معها الكوكب بجهةٍ أُخْرَى وذلك بأنْ تأْخُذَ ازمان مطالع الجزء الّذي يتوسَّط السماءَ مع الكوكب في الفلك المستقيم فتزيد عليها نصف قوس نهار الكوكب وتنقُص منها ايضًا نصف قوس نهاره فالمُزاد عليه هو مطالع نظير الدرجة الّتي يغيب معها والمنقوص منه هو مطالع الدرجة الّتي يطلُع معها في الإِقليم فتأْخُذ ما بإِزائهما من درج البروج على الرَّسْم.\Ln{15}

\ArHead{الباب الواحد والعشرون}{21}{في معرفة ما يَمْضِي من الليل من ساعة بقياس احد الكواكب ومعرفة الطالع.\Ln{20}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\110\86\047\86\055\86\057 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\047 \86\112\86\116\86\105\86\122\86\066\86\120\86\112 \86\105\86\106 \86\047\86\104\86\104\86\112\86\104 \86\105\86\106 \86\063\86\047\86\071\86\051 \86\050\86\102\86\112\86\047\86\063 \86\047\86\055\86\057 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\110\86\105\86\071\86\061\86\101\86\051 \86\047\86\104\86\067\86\047\86\104\86\071.}{\AR{الباب} 21}

قال اذا اردتَّ أن تعرف ما مضَى من الليل من ساعة بقياس احد الكواكب فاعرِفِ الدرجة الّتي تتوسَّط السماءَ مع الكوكب ونصف قوس نهار الكوكب والدرجة الّتي يطلُع معها الكوكب بما قد تقدّم لك بَيَانُهُ فيما قَبْلَ هذا الباب واعرفْ مع ذلك ارتفاع الكوكب في وسط السماء وذلك بأَنْ تأْخُذَ بُعْدَ الكوكب عن فلك معدِّل النهار فإِن كان شَماليًّا فزِدْه على ارتفاع أوّل الحَمَل في ذلك \Ar{51}البلد وإِن كان جَنوبيًّا فانقُصْه منه فما بلغ ارتفاع الحمل بَعْدَ الزيادة عليه او النقصان منه فهو ارتفاع ذلك الكوكب في وسط السماء فمَتَى وقع ذلك اكثرَ من تسعين فانقصه من مائة وثمانين فما بقِيَ فهو ارتفاعه عن أُفْق الشَّمال والكوكب حِينَئذٍ في ناحية الشمال من ناحية سَمْت الرأس ثمّ اعرِفْ وَتَر نصف قوس نهار الكوكب راجعًا\PrNote{1}{51}{Cfr. cap. XVI, pag. \AR{٤٥}.} واضرِبْه في وَتَر ارتفاع الكوكب في وقت القياس فما بلغ فاقسِمْه على وتر ارتفاع الكوكب في وسط السماء فما حصَل فانقُصْه من وتر قوس نهار الكوكب الراجع فما بقي\Ln{5} فقوَسْه قَوْسًا راجعةً فما بلغَتِ القوس الراجعة فاحفَظْها. وإِن \Fo{f. 33r.}كان الكوكب في وقت القياس في ناحية المشرق من وَسَط السماء فانقصْ تلك القوس الراجعة من نصف قوس نهار الكوكب فإِن كان الكوكب في ناحية المغرب فزِدْها عليه فما بلغ نصف قوس نهار الكوكب بعد الزيادة او النُّقْصان فهو مقدار ما دار من الفلك مُنْذُ طَلَعَ الكوكب الى ساعة القياس فاحفَظْه ثمّ انظُرْ فإِن كان الجزء الّذي يطلُع معه الكوكب فيما بين درجة الشمس الى درجة نظيرها فإِنَّ الكوكب طلَع نهارًا وإِن كان فيما بين نظير\Ln{10} درجة الشمس الى درجة الشمس فإِنّه طلع ليلًا. فإِنْ كان طُلوعه نهارًا فخُذْ ازمان مطالع الدرجة الّتي طلع معها ذلك الكوكب في الإِقْليم المحدود فانقُصْه من ازمان المطالع الّتي بإِزاء نظيرة جزء الشمس المقابِل له في ذلك الاقليم فما بقي فانقصْه ممّا دار من الفلك من وقت طلوع الكوكب التي حفِظْت فما بقي فهو مقدار ما دار من الفلك من وقت غروب الشمس الى ساعة القياس فاقسِمْه على ازمان ساعات الليل وما بلغ فهو ما مَضَى منَ الليل من ساعة زمانيّة وإِن كان الكوكب طلع ليلًا فانقص\Ln{15} ازمان المطالع الّتي بإِزاء نظيرة درجة الشمس من الازمان الّتي بإِزاء الجزء الّذي طلع معه الكوكب في ذلك الاقليم فما بقي فزِدْه على ما دار من الفلك من وقت طلوع الكوكب فما بلغ فهو مقدار ما دار من الفلك مُنْذُ غرَبَتِ الشمس الى ساعة القياس فاقسِمْه على ازمان ساعات الليل على تلك الجهة فما بلغ فهو ما مضى من الليل من ساعة زمانيّة. وإِن قسَمْتَ ما دار من الفلك من غُروب الشمس على خَمْسَةَ عَشَرَ كان الّذي يحصُل لك ساعاتٍ مُعْتَدِلةً مضَت من الليل. وإِن شِئْتَ أن تعرف الطالع\Ln{20} من قِبَل ما دار من الفلك من وقت طلوع الكوكب فزِدْ ما دار من الفلك من وقت طُلوع الكوكب على ازمان المطالع الّتي بإِزاء الجزء الّذي يطلُع معه الكوكب في الاقليم فما بلغ فاعرف به الطالع ووسط \Ar{52}السماء \Fo{f. 33v.}على الرَّسْم المتقدِّم. فإِن شئتَ أن تعرف الطالع بجهة أُخْرَى فخُذْ تلك القوس الراجعة الّني خرجَتْ لك فتنقُصها من ازمان المطالع الّتي تتوسَّط السماءَ مع الكوكب في الفلك المستقيم اذا كان الكوكب في ناحية المَشْرِق وتزيدها على هذه المطالع اذا كان في ناحية المغرب فما بَلَغَتِ الازمان بَعْدَ الزيادة او النقصان عرَفْت بها الطالع على تلك الجهة ووسط السماء ايضًا. ﴿ وامّا اذا كان قياسك بالقمر خاصَّةَ ﴾ فانَّك تَحْتاج الى معرفة اختلاف مَنْظَره حتَّى يصِحَّ لك مَوْضِعُه المَرْئِيُّ أَعْني الّذي\Ln{5} يُرَى فيه في الطول والعرض ثمّ تعرِف بذلك بُعْدَه المَرْئِيَّ عن معدِّل النهار والجزء المرئيّ الّذي يتوسَّط السماءَ معه ونصف قوس نهار موضعه المرئيّ من فلك البروج ونصف قوس نهار الجزء المرئيّ الّذي يتوسَّط السماءَ معه والدرجة المرئيّة الّتي معها يطلُع فاذا عرفْتَ ذلك كلَّه اخذتَّ الارتفاع من القمر فعمِلْتَ به بَعْدَ أن تعلَم ارتفاع القمر في وسط السماء ببُعْده المرئيّ عن معدِّل النهار.\Ln{10}

\ArHead{الباب الثاني والعشرون}{22}{في معرفة ارتفاع الكواكب من قِبَل ساعات الليل في كلّ بلد.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\106\86\112 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\061\86\052\86\101\86\047\86\071 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\063\86\047\86\071\86\047\86\052 \86\047\86\104\86\104\86\112\86\104 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\104\86\057.}{\AR{الباب} 22}

قال اذا اردت أن تعلَم ارتفاع ايّ كوكب شئتَ من قِبَل الساعات فخُذِ الدرجة الّني تتّفق في\Ln{15} وسط السماء في ذلك الوقت والدرجة الطالعة والغاربة ثمّ اعرفْ بُعْد الكوكب الّذي تُريد عن خطّ وسط السماء في ذلك الوقت وذلك بأنْ تأْخُذَ الازمان الّتي بين جزء وسط السماء وبين الجزء الّذي يتوسَّط السماءَ مع الكوكب في الفلك المستقيم. فإِن كانت الدرجة الّتي تتوسَّط السماء مع الكوكب في ناحية المشرق من درجة وسط السماء فإِنّك تنقُص ازمان مطالع درجة وسط السماء من ازمان مطالع الدرجة الّتي تتوسّط السماءَ مع الكوكب واذا كانت في ناحية المغرب فانقُصْ ازمان\Ln{20} مطالع تلك الدرجة من ازمان مطالع درجة وسط السماء فما حصل بَعْدَ الزيادة او النُّقْصان فهو بُعْد \Fo{f. 34r.}الدرجة الّتي تتوسَّط السماء مع الكوكب عن خطّ وسط السماء. ﴿ وإِن شئتَ ﴾ أن تعلَم ذلك بجهة أُخْرَى فخُذِ الأزمان الّتي تِلقاءَ الجزء الّذي يطلُع معه الكوكب في الإِقليم وخذ الازمان الّتي تلقاءَ نظير الجزء الّذي يغيب معه الكوكب فإِن كان الجزء الّذي يتوسَّط السماء مع \Ar{53}الكوكب في ناحية المشرق من وسط السماء فانقُص الازمان الّتي تلقاءَ الدرجة الّتي يطلُع معها الكوكب من الازمان الّتي تلقاءَ الجزء الطالع. وإِن كانت الدرجة في ناحية المغرب من وسط السماء فانقص الازمان الّتي تلقاءَ الجزء الطالع من الازمان الّتي تلقاءَ نظير الجزء الّذي يَغيب معه الكوكب فما حصل من أيّ الجهتين اتّفق فهو بُعْده عن الأُفْق فانقُصْ ذلك من نصف قوس نهار الكوكب فما بقِيَ فهو بُعْد الكوكب عن خطّ وسط السماء. فاذا عرَفتَ بُعْد الكوكب عن خطّ وسط السماء من أيّ الجِهات\Ln{5} كان فاعرِفْ وَتَر هذا البُعْد راجعًا\PrNote{1}{53}{Cfr. cap. XVI, pag. \AR{٤٥}.} وانقُصْه من وَتَر نصف قوس النهار\PrNote{2}{53}{Cod. addit \AR{الى}} الراجع فما بقي فاضرِبْه في وتر ارتفاع الكوكب في وسط السماء فما بلغ فاقسِمْه على وتر نصف قوس النهار الراجع للكوكب فما حصَل فقوِّسْه مُسْتَوِيًا كما تُقَوِّس الأوتار فما حصل من القوس فهو ارتفاع الكوكب في تلك الساعة. ومعلوم أنّه اذا كان الجزء الّذي يطلُع معه الكوكب تالِيًا للجزء الّذي يطلُع في ذلك الوقت إِنَّ الكوكب لم يطلُع بَعْدُ وإِن كان متقدِّمًا للجزء الطالع فإِنّه قد طلَع وهو فوْقَ الارض. واذا كان الجزء الّذي يَغيب\Ln{10} معه الكوكب تاليًا للجزء الغارب فإِنَّ الكوكب لم يغِبْ بَعْدُ وهو فوْقَ الارض وإِن كان متقدِّمًا له فإِنّ الكوكب قد غاب وذلك أنّ الكوكب لا يطلُع حتَّى يطلُعَ الجزء الّذي يطلُع معه ولا يغيب حتَّى يغيب الجزء الّذي يغيب معه. وأمّا القمر فإِنَّك تعلَم ارتفاعه المَرْئِيَّ ببُعْده عن معدِّل النهار ان شاء اللّٰه.

\ArHead{الباب الثالث والعشرون\Ln{15}\FoOnly{f. 34v.}}{23}{في معرفة سَمْت أيّ الكواكب من قِبَل ارتفاعه وموضعه من\PrNote{3}{53}{Cod. \AR{عن}} الفلك.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\104\86\053 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\063\86\116\86\105\86\122\86\052 \86\043\86\112\86\121 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\047\86\061\86\052\86\101\86\047\86\071\86\107 \86\110\86\105\86\110\86\066\86\071\86\107 \86\105\86\106 \86\047\86\104\86\101\86\104\86\103.}{\AR{الباب} 23}

قال اذا اردتَّ أن تعرِف سَمْت أيّ كوكب شئتَ من دائرة الأُفْق فاعرِفِ ارتفاع الكوكب في ذلك الوقت وبُعْد الكوكب عن معدِّل النهار وعرض البلد ثمّ اسلُكْ به ذلك المَسْلَك الّذي وصَفْت\Ln{20} لك في باب معرفة سمت الارتفاع والظِلّ لا تغادرْ شَيْئًا غَيْرَ أَنّك تستعمل بُعْد الكوكب عن معدِّل النهار بَدَلَ ميْلِ الدرجة الّتي للشمس. واذا اردت معرفة سمت القمر فاعمَلْ ذلك ببُعْده المَرْئيّ عن \Ar{54}معدِّل النهار ليصِحَّ لك سَمْت القمر في دائرة الارتفاع وكذلك كلّ كوكب تُريد أن تعرِف سَمْته من دائرة الأُفْق إِن شاء اللّٰه.

\ArHead{الباب الرابع والعشرون}{24}{في معرفة بُعْد الكوكب عن فلك معدِّل النهار والجزء الّذي يتوسَّط السماء معه من قِبَل معرفة\Ln{5} ما يطلُع او يغيب من اجزاء البروج وسَعْت مَطْلَعه ومَغِيبه من دائرة الأُفق.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\061\86\047\86\050\86\071 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\050\86\117\86\071\86\122\86\057 \86\047\86\104\86\103\86\110\86\103\86\050 \86\071\86\106 \86\101\86\104\86\103 \86\105\86\071\86\057\86\120\86\121\86\104 \86\047\86\104\86\106\86\107\86\047\86\061 \86\110\86\047\86\104\86\054\86\062\86\041 \86\047\86\104\86\121\86\060\86\112 \86\112\86\052\86\110\86\063\86\116\86\121\86\067 \86\047\86\104\86\063\86\105\86\047\86\041 \86\105\86\071\86\107 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\105\86\071\86\061\86\101\86\051 \86\105\86\047 \86\112\86\067\86\104\86\117\86\071 \86\047\86\110 \86\112\86\072\86\112\86\050 \86\105\86\106 \86\047\86\054\86\062\86\047\86\041 \86\047\86\104\86\050\86\061\86\110\86\054 \86\110\86\063\86\116\86\071\86\122\86\052 \86\105\86\116\86\067\86\122\86\104\86\116\86\071\86\107 \86\110\86\105\86\116\86\072\86\120\86\112\86\050\86\107 \86\105\86\106 \86\057\86\047\86\046\86\061\86\051 \86\047\86\104\86\043\86\117\86\101\86\102.}{\AR{الباب} 24}

قال اذا اردت أن تعلم أيّ درجة من درج البروج تتوسَّط السماء مع الكوكب وبُعْد الكوكب عن فلك معدِّل النهار من قِبَل سمت مَطْلَعه ومَغيبه والجزء الّذي يطلُع او يَغيب معه من فلك البروج اذا كان ذلك معلومًا ببعض القِيَاسات فاضْرِبْ وَتَر ارتفاع أوّل الحَمَل في ذلك البلد في وتر سمت\Ln{10} مطلع الكوكب او مغيبه فما بلغ فاقسِمْه على نِصْف القُطْر فما حصَل من القِسْمة فقَوِّسْه فما بلغَتِ القوس فهو بُعْد الكوكب عن معدّل النهار في جهة السَّمْت. فٱعرِفْ بذلك نصف قوس نهاره على تلك الجهة المذكورة في معرفة نصف قوس نهار الكوكب من قِبَل بُعْده عن معدِّل النهار ثمّ انظُرْ فإِن كان على الأُفق الشَّرْقيّ فزِدْ نصف قوس نهاره على ازمان مطالع الدرجة الّتي تطلُع معه في الإِقْليم وإِن كان على الأُفق الغَرْبيّ فانقُصْ نصف قوس نهاره من مطالع الجزء الّذي يَغيب معه نفسُهُ فما حصَل من\Ln{15} إِحْدَى الجِهتيْن فأَدْخِلْه الى مطالع الفلك \Fo{f. 35r.}المسنقيم وخُذْ ما بإِزائه من درج البروج فما كان فهو الجزء الّذي يتوسَّط السماء مع الكوكب.

\ArHead{الباب الخامس والعشرون}{25}{في معرفة الجزء الّذي فيه الكوكب وعرض الكوكب من قِبَل بُعْده عن فلك معدِّل النهار\Ln{20} وما يتوسَّط السماءَ معه من درج البروج.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\056\86\047\86\105\86\063 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\104\86\054\86\062\86\041 \86\047\86\104\86\121\86\060\86\112 \86\101\86\112\86\107 \86\047\86\104\86\103\86\110\86\103\86\050 \86\110\86\071\86\061\86\066 \86\047\86\104\86\103\86\110\86\103\86\050 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\050\86\117\86\071\86\122\86\057\86\107 \86\071\86\106 \86\101\86\104\86\103 \86\105\86\071\86\057\86\120\86\121\86\104 \86\047\86\104\86\106\86\107\86\047\86\061 \86\110\86\105\86\047 \86\112\86\052\86\110\86\063\86\116\86\121\86\067 \86\047\86\104\86\063\86\105\86\047\86\041\86\116 \86\105\86\071\86\107 \86\105\86\106 \86\057\86\061\86\054 \86\047\86\104\86\050\86\061\86\110\86\054.}{\AR{الباب} 25}

قال فإِن اردتَّ أن تعلَم الجزء الّذي فيه الكوكب وعرض الكوكب من قِبَل بُعْده عن فلك معدّل النهار وما يتوسَّط السماء معه اذا كان ذلك معلومًا بقياس ارتفاع الكوكب في وسط السماء والدرجة \Ar{55}التي تتوسَّط السماء معه او بقياسه عند الأُفْق وذلك أنَّ الكوكب اذا أُخِذ ارتفاعه في وسط السماء وعُرِفَ فَضْل ما بينه وبين ارتفاع رأْس الحَمَل في ذلك البلد كان ذلك هو بُعْده عن معدِّل النهار في الجهة الّتي تتَّفِقُ فيها لأَنَّه اذا كان الارتفاع اكثرَ من ارتفاع اوّل الحَمَل كان البُعْد في الشَّمال ومتى كان اقلَّ من ارتفاع رأْس الحمل كان البُعْد في الجَنوب. وأمّا الجزء الّذي يتوسَّط السماءَ معه عند ذلك فإِنّه يُعْلَم من قِبَل ما يتوسَّط السماء في تلك الساعة من اجزاء البروج بقياس كوكب آخرَ معلوم\Ln{5} الموضِع او بغيره من القياسات التي يتهيّأ\PrNote{1}{55}{Cod. \AR{يتهى}} أنْ يُؤْخَذ بها جزء وسط السماء وإِن كان ذلك إِنَّما يُعْرَف من قِبَل مَطْلَع الكوكب او مَغيبه في دائرة الأُفق والجزء الّذي يطلُع او يَغيب معه على ما قد بَيَّنَّا في الباب المتقدِّم فيما يتَهَيَّأ أنْ يُعْلَم به الجزء الطالع او الغارب من فلك البروج وسَمْته من الأُفْق. فإِذا عرفتَ ذلك بأَيّ الجهات وقعَتْ معرفة ذلك فخُذْ مَيْل الجزء الّذي يتوسَّط السماء مع الكوكب وبُعْده عن معدِّل النهار فإِن كانا في جهة واحدة جميعًا فانقُصِ الاقلَّ من الاكثر وما يبقى فهو البُعْد المُعَدَّل\Ln{10} فاحفَظْه واعرِفْ وَتَره ووَتَر ما يبقى لتمام هذا البُعْد الى تسعين ثمّ اعرِفْ وتر الميل كلِّه ووتر ما يبقى لتمام الميل \Fo{f. 35v.}كلّه الى تسعين ثمّ انقُصْ وَتَر تمام الميل كلّه من مائة وعشرين فما بقِيَ فهو الوَتَر الأَطْوَل\PrNote{2}{55}{Cod. \AR{الاول}} ثمّ انقُصْ ميل الجزء الّذي يتوسّط السماء مع الكوكب من تسعين فما بقِيَ فاعرِفْ وتره ثمّ انقُصْه ايضًا من مائة وعشرين فما بقِيَ فهو الوتر الزائد فاحفَظْ ذلك كلَّه بأَسْمائه ثمّ اضرِبْ وتر الميل كلِّه في نِصْف القُطْر فما بلغ فاقسِمْهُ على وتر ما يبقى لتمام ميل الجزء الذي يتوسَّط السماء مع الكوكب الى\Ln{15} تسعين فما حصل فهو وتر الميل المعدَّل فاحفَظْه بٱسْمه وجهته ثمّ قَوِّسْه بَعْدَ ذلك فما بلغَتِ القوس فانقُصْه من تسعين واعرِفْ وتر ما يبقى وهو وتر تمام الميل المعدَّل ثمّ اضرِبْ وتر الميل المعَدَّل الّذي حفِظْتَّ في وتر البُعْد المعدَّل المذكور فيما تقدَّم من هذا الباب فما بلغ فاقسِمْه على وتر تمام البُعْد المعدَّل فما حصل فاضرِبْه في الوتر الزائد واقسِمْ ما اجتمع من ذلك على الوتر الأطول فما حصل فاضرِبْه في وتر تمام الميل كلّه واقسِمْه على وتر تمام الميل المعدَّل فما حصل فاضربْه في وتر بُعْد الدرجة الّتي تتوسَّط\Ln{20} السماء مع الكوكب عن رأْس السَّرَطان او رأْس الجَدْي الى ايّهما كانت اقربَ من إِحْدَى\PrNote{3}{55}{Cod. \AR{اخرى}} الجهتَيْن أَعْني من وَرَائها او من أَمامها بمطالع الفلك المستقيم فما حصل فاقسِمْه على نصف القطر فما خرج فقَوِّسْه \Ar{56}فما بلغَتِ القوس فهو اختلاف الكوكب فاحفَظْه ثمّ انظُرْ فإِن كان الجزء الّذي يتوسَّط السماء مع الكوكب فيما بين اوّل السَّرَطان الى آخِر القَوْس وكان بُعْد الكوكب عن معدِّل النهار شَماليًّا فانقصِ اختلاف الكوكب من ازمان مطالع الجزء الّذي يتوسَّط السماء مع الكوكب في الفلك المستقيم وإِن كَان جَنوبيًّا فزِدْه عليها. وإِن كان الكوكب فيما بين أوّل الجَدْي الى آخِر الجَوْزاء وبُعْده عن معدّل النهار شَماليًّا عكَسْتَ ذلك فزدتَّ اختلاف الكوكب على تلك الازمان وإِن كان جنوبيًّا\Ln{5} فانقصْه منها فما بلغَتِ الازمان بَعْدَ الزيادة عليها او النُّقصان منها فاعرِف ما بإِزائها من درج البروج في مطالع الفلك \Fo{f. 36r.}المسنقيم فما حصل فهو الجزء والدقيقة\PrNote{1}{56}{Cod. \AR{والدرجه}} التي فيها الكوكب من درج البروج إِن شاء اللّٰه. ﴿ وامّا اذا كان بُعْد الكوكب ﴾ عن معدِّل النهار ومَيْل الجزء الّذي يتوسَّط السماء مع الكوكب في جِهَتَيْن مختلفتين فإِنّ وَجْهَ العَمَل في ذلك أنْ تجمَعَهما جميعًا فما بلغ فهو البُعْد المعدَّل فاضرِبْ وَتَر الميل كلِّه في وتر بُعْد الكوكب عن معدِّل النهار فما حصل فاقسِمْه على وَتَر ما يبقى لتمام البُعْد المعدَّل الى\Ln{10} تسعين فما حصل فاضرِبْه في وتر ما يبقى لتمام ميل الجزء الّذي يتوسَّط السماء مع الكوكب الى تسعين فما بلغ فاقسمْه على نصف القطْر فما حصل فهو وتر الميل المعدَّلِ فاضربْه في وتر بُعْد الكوكب عن فلك معدِّل النهار ايضًا فما بلغ فاقسمْه على وتر تمام بُعْد الكوكب عن فلك معدِّل النهار الى تسعين فما حصل فاضربْه في الوتر الزائد فما اجتمع فاقسمْه على الوتر الأَطْول فما خرج فهو المقسوم فاحفَظْه بٱسْمِهِ ثمّ قَوِّسْ وتر الميلِ المعدَّلِ الّذي يخرُج لك فما بلغَتِ القوس فانقصْها من تسعين وخُذْ وتر ما\PrNote{2}{56}{Deest in codice.} بقِيَ فاضرِبْه في\Ln{15} المقسوم الّذي حفِظْتَّ فما بلغ فاقسِمْه على وتر تمام الميل كلِّه فما حصل فاضربْه في وتر بُعْد الجزء الّذي يتوسَّط السماء مع الكوكب من أوّل السَّرَطان او اوّل الجَدْي الى ايّهما كان اقربَ من أَمامه او خَلْفه بالفلك المستقيم فما بلغ فاقسمْه على نصف القطْر فما حصل فقوّسْه فما بلغت القوس فهو اختلاف الكوكب فٱمتثِلْ فيه الرَّسْم الأوّل حتَّى تعلَم الجزء الّذي فيه الكوكب من فلك البروج. ﴿ واذا اردتَّ أن تعرِف ﴾ عرض الكوكب وجهة عرضه فاضربْ وتر بُعْد الكوكب عن معدِّل النهار في وتر ما يبقى\Ln{20} لتمام ميل الدرجة الّتي حصل لك فيها الكوكب الى تسعين فما بلغ فاقسمْه على وتر ما يبقى لتمام الميل كلّه الى تسعين فما حصل فقوّسْه فما بلغَتِ القوس نظرتَ فإِن كان اكثرَ من ميل الدرجة الّتي وجدتَّ فيها \Ar{57}الكوكب فانقُصْ منها ميل تلك الدرجة. وإِن كانت القوس هي الاقلُّ \Fo{f. 36v.}فانقصْها من ميل تلك الدرجة فما حصل بعد الزيادة او النقصان فهو عرض الكوكب. فإِن اردتَّ أن تعرِف جهة العرض نظرتَ فإِن كانت القوس اكثرَ من ميل الدرجة الّتي فيها الكوكب فإِنَّ العرض في جهة ذلك الميل وإِن كانت اقلَّ فإِنّ العرض في خِلاف جهة الميل الّذي لدرجة الكوكب.\Ln{5}

\ArHead{الباب السادس والعشرون}{26}{في معرفة ابعاد ما بين الكواكب في رسمها في الفلك ومواضع بعضها من بعض وبه يُعْلَم بُعْد القمر عن الشمس على الحقيقة بحسَب عرض القمر.\Ln{10}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\057\86\063 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\050\86\071\86\047\86\057 \86\105\86\047 \86\050\86\112\86\106 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\101\86\112 \86\061\86\063\86\105\86\107\86\047 \86\101\86\112 \86\047\86\104\86\101\86\104\86\103 \86\110\86\105\86\110\86\047\86\066\86\071 \86\050\86\071\86\066\86\107\86\047 \86\105\86\106 \86\050\86\071\86\066 \86\110\86\050\86\107 \86\112\86\117\86\071\86\122\86\104\86\116\86\105 \86\050\86\117\86\071\86\122\86\057 \86\047\86\104\86\102\86\105\86\061 \86\071\86\106 \86\047\86\104\86\064\86\105\86\063 \86\071\86\104\86\111 \86\047\86\104\86\055\86\102\86\112\86\102\86\051 \86\050\86\055\86\063\86\116\86\050 \86\071\86\061\86\066 \86\047\86\104\86\102\86\105\86\061.}{\AR{الباب} 26}

قال نُريد أن نُبيّن كيف يُعْلَم مقادير ابعاد ما بين الكواكب\PrNote{1}{57}{Cod. \AR{الكوكب}} من المَدار الأعظم الّذي بين قُطْبَيْ فلك البروج وهو دائرة البروج وقد وَضَحَ بالبُرْهان أنّ كلّ ذي اربعة أضْلاع يقَعُ\PrNote{2}{57}{Cod. \AR{تقع}} في دائرة فضُرِب كلُّ ضِلْعين متقابِلين من اضلاعه احدُهما في الآخر اذا جُمِعَ ذلك كان مساويًا لما يكون من ضَرْب احد قُطْرَيْه في الآخر. وكلّ ذي اربعة اضلاع يقع في دائرة\PrNote{3}{57}{Cod. \AR{كرى او بسيط}} فإِذْ ضِلْعانِ من أضلاعه متوازيانِ فالضِّلْعانِ\PrNote{4}{57}{Cod. \AR{و} pro \AR{ف}} الباقِيَانِ مُتَقابِلان وهما لِمَا قد تقدَّم ذِكْرُه متساوِيان. وكذلك اذا أُخْرِجَا فإِنّهما يَلْتَقَيَانِ على نقطة فإِنَّ\Ln{15} قُطْرَيْه ايضًا متساوِيَانِ وضَرْب احدهما في الآخر مُساوٍ لما يكون من صَرْب احد الضلْعَيْن الموازِيَيْن في الآخر ومن ضرب احد الضلعَيْن المتقابلَيْن في الآخر مجموعَيْن. ﴿ وإِذ ذلك كذلك ﴾ نَرْسُم خَطًّا لقِطْعَة من فلك البروج فنُعلِّم على طَرَفَيْه \Over{ا} \Over{ب} ونُخْرِج نُقْطَتَيْ \Over{ا} \Over{ب} خطَّيْن يلتقيان على \Over{ز} ولتكنْ نقطةُ \Over{ز} قُطْبَ فلك البروج ايّ القطبَيْن\PrNote{5}{57}{Cod. \AR{النقطتين}} كان فيقَعُ لذلك كلُّ واحد من خطّيْ\PrNote{6}{57}{Cod. \AR{خط}} \Over{ا ز} و\Over{ب ز} خطَّ رُبْع الدائرة الّتي تجوز على قطبَيْ فلك البروج وموضِعَيْ الكوكبَيْنِ ونفرِض احد الكوكبيْنِ في موضِع نُقطةِ \Over{ا} من\Ln{20} فلك البروج والآخرَ مائلًا عن فلك البروج في العرض على نقطة \Over{ط} وموضعُه من فلك البروج معلومٌ أنّه نقطة \Over{ب} فقَوْس \Over{ب ط} هي عرض الكوكب وتُخْرِج خطَّ \Over{ا ط} الّذي هو مقدار \Fo{f. 37r.}ما بين الكوكبيْن في البُعْد \Ar{58}ومعرفة خطّ \Over{ا ط} وقوس \Over{ا ط} يكون بأَنْ تُخْرِجَ خطًّا من نقطة \Over{ط} موازِيًا لخطّ \Over{ب ا} وهو خطّ \Over{ط ه} ومن نقطة \Over{ز} الّتي هي القطْب خطًّا الى نصف خطّ \Over{ب ا} وهو خطّ \Over{ز ج} وتَرْسُمَ على موضعه الّذي يقْطَع فيه خطّ \Over{ط ه} عَلامةَ \Over{م} فقد صار مُرَبَّع \Over{ط ب ا ه} ذا اربعة اضلاع ضِلْعَا \Over{ب ا} و\Over{ط ه} منه مُتَوازيانِ و\Over{ط ب} و\Over{ه ا} منه متساوِيانِ متقابِلانِ يلْتَقَيانِ اذا أُخْرِجَا على نقطة \Over{ز} وبَيِّن هو في الكُرِيّ أنّ كلّ واحدة من قِسِيّ \Over{ز ا} و\Over{ز ب} و\Over{ز ج} رُبْع دائرة ]وتقع لذلك قسيّ \Over{ز ط} و\Over{ز م} و\Over{ز ه} متساويةً ولذلك يكون كلّ واحدة\Ln{5} من قسيّ \Over{ط ب} و\Over{م ج} و\Over{ه ا} متساويةً[\PrNote{1}{58}{Verba uncis inclusa videntur additio imperiti lectoris; cfr. p. \AR{٤٨}.} وخطّ \Over{ط م} ايضًا بما تقدَّم ذكره قد بانَ أنّه نصف خطّ \Over{ط ه} فلأَنَّ مُثَلَّثَ \Over{ب ج ز} القائمَ الزاوية يُشْبِهُ مثلَّث \Over{ط م ز} الصغير القائم الزاوية يكون خطّ \Over{ط م} معلوم القَدْر من خطّ \Over{ب ج} الّذي قد تقدَّمتْ به المعرفة وهما في مثلَّث واحد يكون قَدْر \Over{ط م} عند \Over{ب ج} كقدر \Over{ز ط} عند \Over{ز ب} وكقدر \Over{ز م} عند \Over{ز ج} ايضًا. وإِذا عُلِمَ خطّ \Over{ط م} كان خطّ \Over{ط ه} كلُّه معلومًا لأنّه ضِعْف \Over{ط م} فلتكن قوس \Over{ا ب} الّتي بين الكوكبَيْن في الطول ستّين جزءًا فلذلك تكون قوس \Over{ب ج} نِصْف ذلك وهو ثلثين جزءًا.\Ln{10} ﴿ ونفْرِض عرض الكوكب ﴾ الّذي هو موضِعه في الطول نقطة \Over{ب} ثلثين جزءًا وهي قوس \Over{ب ط} فتكون بما تقدَّم ذكره في الكُرِيّ قوس \Over{م ج} ايضًا ثلثين جزءًا ولذلك تبقى قوس \Over{م ز} ستّين جزءًا\PrNote{2}{58}{Locus corruptus videtur, ut ad versionem notavi.} ووَتَرها المنصَّف الّذي خطّ \Over{م ز} يكون ]واحدًا وخمسين جزءًا و[\PrNote{3}{58}{Desunt in cod.} سبعًا وخمسين دقيقةً\PrNote{4}{58}{Cod. \AR{جزوا}} واثنتين واربعين ثانية\PrNote{5}{58}{\AR{دقيقه}} بالتقريب وقوس \Over{ب ج} فقد بانَ أَنَّها\PrNote{6}{58}{Cod. \AR{انهما}} ثلثون ويكون وَتَرُها المنصَّف الّذي هو خطّ \Over{ب ج} ثلثين جزءًا ايضًا وقوس \Over{ز ج} كلّها \Fo{f. 37v.}رُبْع دائرة وخطّ \Over{ز ج} وترها المنصَّف وهو ستّون جزءًا وذلك نصف القطْر فإِذا أُخِذ من\Ln{15} خطّ \Over{ب ج} نِسْبة خطّ \Over{ز م} الى \Over{ز ج} بَقِيَتْ نسبة خطّ \Over{ط م} الى خطّ \Over{ب ج}\PrNote{7}{58}{Cf. quae adnotavi ad versionem.} وذلك ما أَرَدْنا أن نُبيِّن.

\ArFig{\begin{tikzpicture}\draw[line width=1.44pt] (10.97pt,19.21pt) -- (99.33pt,19.88pt);
\draw[line width=1.47pt] (54.83pt,117.51pt) -- (10.97pt,19.21pt);
\draw[line width=1.42pt] (54.83pt,117.51pt) -- (99.33pt,19.88pt);
\draw[line width=1.44pt] (54.63pt,117.05pt) -- (55.29pt,19.55pt);
\draw[line width=1.38pt] (25.72pt,52.26pt) -- (84.35pt,52.76pt);
\draw[line width=1.49pt] (25.69pt,52.19pt) -- (99.57pt,19.89pt);
\draw[line width=1.54pt] (84.21pt,53.05pt) -- (12.37pt,19.22pt);
\node[inner sep=0pt] at (46.62pt,116.10pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (90.18pt,54.84pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (59.88pt,59.76pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (18.54pt,55.92pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (105.60pt,22.86pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (0.00pt,16.80pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (55.62pt,0.00pt) {\normalsize \ArLab{ج}};\end{tikzpicture}}

قال ومعرفة ذلك حِسابًا أنْ تضْرِبَ \Over{ز م} في \Over{ب ج} فيبلُغ ألْفًا وخمسمائة وثمانية وخمسين جزءًا وإِحْدَى وخمسين دقيقةً بالتقريب فإِذا قُسِم ذلك على خطّ \Over{ز ج} حصَل منه \Over{كه} \Over{نح} \Over{نا} بالتقريب وهو مِقْدار خطّ \Over{ط م} ولذلك تكون قوس \Over{ط م} خمسة وعشرين جزءًا\PrNote{8}{58}{Deest in cod.} وتسعًا وثلثين دقيقةً ونصْفًا\Ln{20} وقوس \Over{ط ه} كلّها ضِعْف ذلك وهو \Over{نا يط}\PrNote{9}{58}{Cod. \AR{نط}} فقد صار مُرَبَّع \Over{ب ط ه ا} معلومَ \Ar{59}الاضلاع وقُطْر \Over{ط ا} معلوم ايضًا بما قد تقدَّم ذكره من معرفة الأوتار التامَّة الّتي تقع في\PrNote{1}{59}{Deest in cod.} هذه الاضلاع وإِذْ كان وتر \Over{ط م} المنصَّف قد بانَ أنَّه \Over{كه نح نا} فلذلك يكون خطّ \Over{ط ه} الّذي هو وَتَر \Over{ط ه} التامّ ضِعْف ذلك وهو \Over{نا نز مب}. وايضًا وتر قوس \Over{ب ا} التامّ ضِعْف \Over{ب ج} المنصَّف وهو ستّون جزءًا وامّا وتر قوس \Over{ط ب} التامّ فإِنّه \Over{لا ج ل} وذلك هو وتر الثلثين جزءًا الّتي عرض الكوكب وخطّ \Over{ط ب}\PrNote{2}{59}{Cod. \AR{ه ب}} مثله ايضًا وهو وتر الخَمْسَةَ عَشَر جزءًا المنصَّف \Fo{f. 38r.}اذا أُضْعِف وهذه الخمسة عشر هي نصف قوس \Over{ط ب} فإِذا ضُرِب ضلع\Ln{5} \Over{ب ا} في ضلع \Over{ط ه} الموازي له بلغ ثلثة آلاف ومائة وسبعة عشر جزءًا واثنتين واربعين دقيقةً وضَرْب \Over{ط ب} في \Over{ه ا} المساوي له يكون تسعمائة واربعة وستّين جزءًا وسبعًا وثلثين دقيقة بالتقريب فإِذا جُمِعَا كانا مثل ضرْب \Over{ط ا} في نفسه إِذا كان \Over{ط ا} مثل \Over{ه ب} ولذلك يكون \Over{ط ا} في نفسه اربعة الاف واثنين وثمانين جزءًا وتسع عَشْرَةَ دقيقة وجِذرها ثلثة وستّون جزءًا واربع وخمسون دقيقة بالتقريب وهو مقدار خطّ \Over{ط ا} ولذلك يكون قوس \Over{ط ا} الّتي هي قوس الوتر التامّ \Over{سد يط} وهو بُعْد ما بين الكوكبَيْن على\Ln{10} الحقيقة والّذي كان بينهما اوّلا في الطول ستّون درجة فقط. ﴿ وايضًا فإِنّ الكوكبَيْن ﴾ اذا كانا جميعًا في الطول على نقطة \Over{ب} واحدهما في العرض على نقطة \Over{ط} يصير بُعْد ما بينهما مِقدارَ العرض وحْدَه فقَطْ وهو قوس \Over{ط ب} وإِذا كان احدهما على نقطة \Over{ط} والآخر على نقطة \Over{ه} وكانا متساوِيَيْن العرض في هذا الشَّكْل كان\PrNote{3}{59}{Cod. \AR{وكان}} بُعْد ما بين الكوكبَيْن قوس \Over{ط ه} وكذلك لو كان احدهما على نقطة \Over{ه}\PrNote{4}{59}{Cod. addit \AR{م}} والآخر في موضع \Over{د} لكان بُعْد ما بينهما معلومًا وذلك بأنْ يُخْرَج خطّ \Over{د ك} موازِيًا لخطّ \Over{ب ا} ولخطّ \Over{ط ه} ويُعْرَف\Ln{15} مقدار \Over{د ك} بما قد وصَفْنا فيصير مربَّع \Over{د ط ه ك} معلومَ الاضلاع ويكون خطّ \Over{ه د} الّذي بين الكوكبَيْنِ قُطْرُ المربَّع معلومًا لذلك ايضًا وإِنّ بُعْد الكوكب الّذي يكون في نقطة \Over{د} عن الّذي يكون في نقطة \Over{ا} معلوم من قِبَل مربَّع \Over{د ب ا ك}.\PrNote{5}{59}{Deest in cod. figura, quam in versione supplevi.} ﴿ وكذلك إِذا اردت أن تعلَم بُعْد ما بين الكوكبَيْن ﴾ فانظُرْ فإِن كان احدهما لا عَرْضَ له مثل الشمس او غيرها من الكواكب الّتي تكون على نِطاق البروج والآخر له عرض في ايّ الجهتَيْن كان \Fo{f. 38v.}فخُذْ مقدار ما بينهما من درج الطول فهو الضِلْع الاوّل ثمّ\Ln{20} خذْ نصفه واعرِفْ وَتَره المنصَّف فما حصَل فاضرِبْه في وتر ما يبقى لتمام عرض الكوكب الى تسعين فما \Ar{60}بلغ فاقسمْه على نصف القُطْر فما حصل فاحفَظْه بعينه ثمّ خذْ قوس ذاك فما بلَغَتِ القوس فأَضْعِفْها فهي الضِلْع الثاني ثم اعرفْ وتر عرض الكوكب التامَّ على الرَّسْم الّذي أُوتِيَك في صَدْر الكتاب وهو أن تأُخذ وتر نصف العرض المنصَّفَ فتُضْعِفه فما بلغ فهو وتر العرض التامُّ ثمّ اعرف وتر الضلع الاوّل التامَّ ووتر الضلع الثاني التامَّ ايضًا وامّا الضلع الرابع فإِنّه مثل الثالث الّذي وتر العرض التامُّ فإِذا فعَلْتَ ذلك فاضربْ وتر الضلع الاوّل التامَّ في وتر الضلع الثاني التامّ وأَضِفْ الى ذلك ضَرب وتر العرض التامّ في\Ln{5} مثله الّذي هو ضرْب الضلع الثالث في الرابع فما بلغ فخذْ جِذْره فما حصل فقوّسْه كما تقوِّس الأوتارَ التامَّة وهو أن تأُخذ نصفه وتقوِّسه ثمّ تُضْعِف القوس فما بلغَتْ فهو بُعْد ما بين الكوكبَيْن. ﴿ وإِن كان للكوكبين جميعًا عرض ﴾ وكان في جهة واحدة وكلّ واحد من العرضين مساوٍ للآخر فاعرفْ قوس الضلع الثاني فهو مقدار ما بينهما وإِن اختلف العرض في جهة واحدة فانقُص الاقلَّ من الاكثر فما بَقِيَ فهو الضلع الثالث والضلع الرابع مثله ايضًا فاحفَظْه ثمّ انقُصْ عرض كلّ واحد منهما من تسعين\Ln{10} فما بقي فاعرفْ وتره المنصَّف واضرِبْه في وتر نصف ما بينهما من اجزاء الطول المنصَّف ايضًا فما بلغ كلّ واحد منهما فاقسِمْه على نصف القُطْر فما حصل فقوّسْه فما بلغ فأَضْعِفه فما بلغ فهو مقدار كلّ واحد من ضِلْعَيِ الطول وأطْولهما هو الضلع الاوّل والأقصَر هو الثاني فاعرفْ وترَيْهما التامَّيْن وهو ضِعْف ما يحصُل من كلّ واحد منهما بالقِسْمة واضربْ احد الوترَيْن في الآخر فما بلغ فزِدْ عليه الضلع الثالث مضروبًا في مثله فما بلغ فخذْ جِذْره فما حصل \Fo{f. 39r.}الجذر فخذْ نصفه فقوّسْه فما بلغَتِ القوس فأَضعِفْها فما بلغ\Ln{15} فهو بُعد ما بين الكوكبين. ﴿ وإِن كان عرض الكوكبين ﴾ في جهتَيْن مختلِفتَيْن فاجمَعْ العرضين جميعًا فما بلغ فهو الضلع الثالث والضلع الرابع مثله ثمّ انقصْ كلّ واحد من العرضين من تسعين واعرف الوتر المنصَّف لكلّ واحد منهما وهو وتر ما يبقى لتمام كلّ واحد منهما الى تسعين ثمّ اضربْه في الوتر المنصَّف الذي لنصف ما بينهما من درج الطول واقسِمْ ما يجتمع من كلّ واحد منهما على نصف القُطْر فما خرج فأَضعفْه فما حصل من كلّ واحد منهما فهو وتر الضلع الأوّل ووتر الضلع الثاني التامَّيْن فاضربْ احدهما في\Ln{20} الآخر فما بلغ فزِدْ عليه وتر الضلع الثالث التامّ مضروبًا في مثله فما بلغ فخذْ جذره فما كان فخذْ نصفه فما حصل فقوّسْه وأَضعِف القوس فما بلغ فهو بُعْد ما بين الكوكبين. ومعلوم انّه متَى كان الكوكبان معًا في درجة واحدة وكان لأحدهما فقط عرض او كان لهما جميعًا عرض في جهة واحدة او جهتين مختلفتين إِنّ الّذي بينهما في البُعْد إِنّما هو بمقدار ما بينهما من اجزاء العرض وإِذا لم يكن لأحدهما عرض فإِنَّ بُعْد ما \Ar{61}بينهما هو مقدار اجزاء الطول كائن ما كان وأكثرُ ما يُحْتاج الى\PrNote{1}{61}{Deest in cod.} هذا الباب في عًمل التَسْيِيرات\PrNote{2}{61}{Cod. \AR{التسيرات}} في المواليد.

\ArHead{الباب السابع والعشرون\Ln{5}}{27}{في معرفة مقدار طول ازمان السنة وسير الشمس فيها.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\050\86\071 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\102\86\057\86\047\86\061 \86\067\86\110\86\104 \86\047\86\062\86\105\86\047\86\106 \86\047\86\104\86\063\86\106\86\051 \86\110\86\063\86\112\86\061 \86\047\86\104\86\064\86\105\86\063 \86\101\86\112\86\107\86\047.}{\AR{الباب} 27}

قال قد اختلف الاوّلون في مقدار ازمان السنة فذكر بَعْضُهم من قُدَماء اهل مِصْرَ وبابِلَ أنّه ثلثمائة وخمسة وستّون يومًا ورُبْع يوم وجزء من مائة وعشرين من اليوم وذكر بطلميوس انّهم عمِلوا على انّ ذلك من مفارقة الشمس بعضَ الكواكب الثابتة الى ان تعود اليه فاعاب ذلك عليهم وذكر\Ln{10} انّه في غاية الشَناعة لأنّه لو جاز هذا الرأْي لم نُمْنَعْ قليلًا ايضًا ان تقول\PrNote{3}{61}{Cod. \AR{يقول}} انّ زمان السنة هو من مفارقة الشمس كوكبَ زُحَل او غيره من الكواكب المتحيِّرة \Fo{f. 39v.}الى ان تعود اليه وهذا رأْي فاسد ظاهر الفَساد جِدًّا وإِنّ زمان السنة انّما هو من مفارقة الشمس نقطة غير متحرّكة من الفلك الى ان تعود اليها إِمّا من احدى نقطتي الاعتدالين الى مثلها او من احدى نقطتي الانقلابين الى مثلها فانّه لا مَبادِئَ من فلك البروج أوْلى من هذه النُّقَط. فأَمّا إِبَّرْخُس\PrNote{4}{61}{Cod. hic \AR{بُرْخُس}} فانّه عمِل على انّ طول زمان السنة ثلثمائة وخمسة\Ln{15} وستّون يومًا ورُبع يوم فقط على انّه قد تَبَيَّنَ له انّه اقلّ من ذلك بما حكى بطلميوس عنه حين جمع آراءه فقال إِنّ زمان السنة ثلثمائة يوم وخمسة وستّون يومًا واقلّ من ربع يوم بالحقيقة لانّه وجد الانقلاب الصيْفيّ قد تقدَّم زمانه زمانَ الربع اليوم التامّ الزائد على الثلثمائة وخمسة وستّين يومًا وفي ذلك ما تداخله الشكّ في مسير الشمس حتّى توهَّم انّ لها فلك آخر خارج المركز عن مركزي الفلكين. واكثر ما اخذ الاوّلون ذلك من الأرصاد الصيفيّة التي تؤْخَذ بمَجاز الشمس على نقطة الانقلاب الصيفيّ\Ln{20} وليست تُرَى في الصِحّة مثل الأرصاد التي تكون بمجاز الشمس على احدى نقطتي الاعتدالين سيَّما نقطة الاعتدال الخريفيّ لصَفاء الجوّ ونَقائه في ذلك الزمان اكثر من صفائه ونقائه في زمان الاعتدال \Ar{62}الربيعيّ. وذلك انّ الشمس اذا جازت على نقطة المنقلب كانت بطيئة الحركة في الميْل واذا كان مجازها على نقطتي الاعتدالين كانت حركتها في الميل سريعةً جِدًّا ولذلك ما اعتمد بطلميوس إِلّا\PrNote{1}{62}{Deest in cod.} على الأرصاد الخريفيّة وجعل قياسه اليها وكان احد أرصاد إِبَّرْخُس الذي عمِل عليه ولم يشُكّ في حقيقته الرصْد الذي ذكره فقال انّه وجد الشمس جازت على نقطة الاعتدال الخريفيّ في سنة مائة وثمانٍ وسبعين من مَمات الإِسْكَنْدَر في اليوم الثالث من الايّام الخمسة اللواحق في وقت انتصاف الليل بالإِسْكندريّة\Ln{5} من الليلة التي صَبيحتها اليوم الرابع من اللواحق وصحّ ذلك عنده. \Fo{f. 40r.}﴿ ورصد بطلميوس ﴾ من بَعْدِ مائتين وخمس وثمانين سنة مِصْريّة وهو الرصْد الذي ذكر في كتابه انّه حقّقه ودقّقه بغاية التدقيق فوجد الشمس جازت على نقطة الاعتدال الخريفيّ في السنة الثالثة من ملك انطونينوس\PrNote{2}{62}{Cod. \AR{انطينش}} وهو سنة اربعمائة\PrNote{3}{62}{Cod. \AR{خمس ماية}} وثلث وستّين من ممات الإِسكندر في اليوم التاسع من اتور من شهور القِبْط بعد طلوع الشمس بالإِسكندريّة بساعة واحدة بالتقريب فلمّا أخذ الزمان الذي بين الرصْدين وجده على الحقيقة مائتين\Ln{10} وخمسًا وثمانين سنة مصريّة وسبعين يومًا ورُبْع يوم وجزءًا من عشرين من يوم مَكانَ الواحد والسبعين والربع يوم التي كانت تَجِبُ أن تجتمع من الأرباع التامّة في هذه المائتين وخمس وثمانين سنة وتكون نسبة هذا اليوم الواحد إِلّا الجزء من عشرين من يوم الذي تقدّم به زمانُ الرصد زمانَ الربع اليوم الزائد على ثلثمائة وخمسة وستّين يومًا الى مائتين وخمس وثمانين سنة التي بين الرصدين كنسبة اليوم الواحد الى الثلثمائة سنة. فصار زمان السنة المأْخوذ بهذين الرصدين ثلثمائة وخمسةَ وستّين يومًا وربع\Ln{15} يوم الّا جزء من ثلثمائة من اليوم وهو جزء وخُمْس جزء من ثلثمائة وستّين جزءًا ﴿ وذكر انّه ايضًا ﴾ اخذ الأرصاد الصيفيّة القديمة التي كانت قبل ابّرخس وهو الرصد الذي كان على عهد افسودس\PrNote{4}{62}{Cod, \AR{اقشورس}} ملك اثينس\PrNote{5}{62}{Cod. \AR{اثيذوس}} الذي كان مجاز الشمس فيه على نقطة المنقلب الصيفيّ قبل ممات الاسكندر بمائة وثماني سنين\PrNote{6}{62}{Cod. \AR{وستين سنه}} مصريّة صَبيحةَ اليوم الحادي والعشرين من فارموث\PrNote{7}{62}{Cod. \AR{فامبوث}} من شهور القِبْط من تلك السنة وانّه رصد الشمس فوجدها جازت على نقطة المنقلب الصيفيّ في سنة اربعمائة وثلث وستّين من ممات الاسكندر\Ln{20} في احدى عشر يومًا من مسري\PrNote{8}{62}{Cod. \AR{مشرى}} من شهور القبط من بعد انتصاف الليل من الليلة التي صبيحتها اليوم الثاني عشر منه بقريب من ساعتين. \Fo{f. 40v.}﴿ وكان ما بين هذين الرصْدين ﴾ قريب من خمسمائة واحدى \Ar{63}وسبعين سنة مصريّة ومائة واربعين يومًا ونصف وثُلْث يوم مكانَ مائة واثنين واربعين يومًا ونصف ورُبْع يوم تجتمع من أرباع السنين المذكورة لو كانت الارباع تامّةً في السنين. فوجد الانقلاب الصيفيّ قد تقدّم زمانُه زمانَ الربْع التامّ بيوم واحد وثُلْثَيْ يوم ورُبع يوم ونسبة هذا اليوم والثلْثَيْ\PrNote{1}{63}{Cod. \AR{والثلثين}} يوم والربْع يوم الى الخمسمائة والاحدى والسبعين سنة المذكورة كنسبة اليومين التامّين الى الستّمائة سنة فوافق ذلك ما عمِل عليه اذا كان الرصْد قد تقدّم زمانَ الربْع اليومّ التامّ في كلّ ثلثمائة سنة بيوم واحد وان\Ln{5} كانت هذه الأرصاد الصيفيّة ليست في الثِقة كالخريفيّة للعِلّة التي ذكرناه. وبَيِّنٌ انّ الرصد الذي كان قبل ابّرخس كان قبل رصد ابّرخس بقريب من الزمان الذي بين رصد ابّرخس ورصد بطلميوس وذلك انّه قبل ابّرخس بمائتي سنة وستّ\PrNote{2}{63}{Deest in cod.} وثمانين سنة. ﴿ ثمّ رصَدْنا نحن بمدينة الرَّقّة ﴾ فكان احد أرصادنا الخريفيّة الذي نعتمد\PrNote{3}{63}{Cod. \AR{يعتمد}} عليه ونثِق\PrNote{4}{63}{Cod. \AR{يثق}} بصِحّته فيما ظهَر لنا بالآلة الرصد الذي كان بعد رصد بطلميوس الخريفيّ الذي قد تقدّم ذكره بسبعمائة وثلث واربعين سنة وذلك لمّا قِسْنا فوجدنا الشمس جازت على\Ln{10} نقطة الاعتدال الخريفيّ في سنة الف ومائة واربع وتسعين من سِنِي ذي القَرْنَيْن التي هي من بعد ممات الاسكندر سنة الف ومائتين وستّ من قبل طلوع الشمس من اليوم التاسع عشر من أيْلول من شهور الروم وهو اليوم الثامن من باخون\PrNote{5}{63}{Cod. \AR{ناحور}} من شهور القِبْط بأربع ساعات ونصف وربْع ساعة بالتقريب ولانّ فلك نصف النهار بالإِسكندريّة يتقدّم فلك نصف النهار بالرَّقّة بقريب من ثُلْثَيْ ساعة معتدِلة يكون بين الرصدين اعني رصْدنا ورصد بطلميوس الخريفيّ سبعمائة وثلث واربعون سنة مصريّة ومائة وثمانية\Ln{15} \Fo{f. 41r.}وسبعون يومًا ونصف وربْع غيْرَ خُمْسَيْ ساعة بالتقريب مكانَ مائة وخمس وثمانين يومًا ونِصْف ورُبْع يوم كان يَجِب انْ تجتمع من الأرباع في هذه السنين لو كانت الأرباع تامّةً فيما بين الرصدين. فاذا قسمنا هذه السبعة الايّام والخمسيْ ساعة التي تقدّم بها زمانُ الرصد زمانَ الربع اليوم الزائد على الثلثمائة والخمسة والستّين على السبعمائة والثلث والاربعين السنة التي بين الرصدين كانت حِصّة السنة الواحدة من تلك ثلثةَ اجزاء واربعًا وعشرين دقيقة من الثلثمائة\PrNote{6}{63}{Cod. sine articulo.} والستّين\PrMark{6} جزءًا التي هي مقدار دَوْر يوم وليلهِ\Ln{20} فاذا انقصْنا ذلك من زمان الربع اليوم الذي هو تسعون جزءًا بَقِيَ مقدار الزيادة على الثلثمائة والخمسة والستّين يومًا التامّة ستّة وثمانين جزءًا وستًّا وثلثين دقيقة فصار زمان السنة الحقيقيّ ثلثمائة وخمسة \Ar{64}وستّين يومًا واربع عشرة دقيقة وستًّا وعشرين ثانية بالتقريب فاذا قسمنا اجزاء دائرة الفلك الثلثمائة والستّين على مقدار زمان السنة الموجود صارت حركة الشمس الوُسْطَى في اليوم وليلته \Over{\AbjadZero{}} \Over{نط} \Over{ح} \Over{ك} \Over{مو} \Over{نو} \Over{يد} وفي الثلثين يومًا التي هي مقدار الشهر المصريّ \Over{كط}\PrNote{1}{64}{Cod. \AbjadZero{} \AR{كط}} \Over{لد} \Over{ي} \Over{كج} \Over{كح} \Over{و} \Over{مز} وفي الثلثمائة والخمسة والستّين يومًا التي هي مقدار السنة المصريّة ثلثمائة وتسعة وخمسين جزءًا وخمسًا واربعين دقيقة وستًّا واربعين ثانية وخمسًا وعشرين ثالثة واثنتين\PrNote{2}{64}{Cod. \AR{واحدى}} وثلثين رابعة وخامستيْن واحدى وثلثين سادسة\Ln{5} بالتقريب. وكذلك أضَفْنا هذه الحركات واثبتْناها في الجداول في السنين المجموعة والمبسوطة والشهور والايّام والساعات بتأريخ العرب وتأريخ الروم لتسهُلَ المعرفةُ بٱستخراج موضِع مَسير الشمس بحركتها الوُسْطَى التي تُسمَّى وَسَطَ الشمس في كلّ وقت نُريد\PrNote{3}{64}{Cod. \AR{تريد}} بأيّ التأَريخين شئنا. فبيّنٌ هو أنّ زمان السنة الذي حصَل لنا بالرصْد \Fo{f. 41v.}اقلّ من الزمان الذي ذكره بطلميوس بجزءَيْن وخُمْس جزء وصارت لذلك حركة الشمس التي وجدنا تزيد على الحركة التي ذكر بطلميوس في اليوم \Over{\AbjadZero{}} \Over{\AbjadZero{}} \Over{\AbjadZero{}}\PrNote{4}{64}{Cod. quartum \AbjadZero{} addidit.} \Over{ج} \Over{لج}\PrNote{5}{64}{Cod. \AR{ل}} \Over{مج} \Over{مج}\PrNote{6}{64}{Cod. \AR{مب}}.\Ln{10} وفي السنة المصريّة \Over{\AbjadZero{}} \Over{\AbjadZero{}}\PrNote{7}{64}{Cod. tertium \AbjadZero{} addidit.} \Over{كا} \Over{م} \Over{ي} \Over{ن} \Over{نو} بالتقريب ان شاء اللّٰه.

\ArHead{الباب الثامن العشرون}{28}{في معرفة اختلاف حركة الشمس وما يظهَر ايضًا معه من موضع بُعْدها الأبعد عن مركز الارض.\Ln{15}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\105\86\106 \86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\056\86\052\86\104\86\047\86\101 \86\055\86\061\86\103\86\051 \86\047\86\104\86\064\86\105\86\063 \86\110\86\105\86\047 \86\112\86\070\86\107\86\116\86\061 \86\047\86\112\86\066\86\113\86\047 \86\105\86\071\86\107 \86\105\86\106 \86\105\86\110\86\066\86\071 \86\050\86\117\86\071\86\122\86\057\86\107\86\047 \86\047\86\104\86\043\86\050\86\071\86\057 \86\071\86\106 \86\105\86\061\86\103\86\062 \86\047\86\104\86\047\86\061\86\066.}{\AR{الباب} 28}

قال وبعد فَراغِنا من علم زمان السنة وحركة الشمس الوُسْطَى نحاول انْ نبيّن ما يظهَر في مسير الشمس من الاختلاف ونهايته وما يظهَر مع ذلك من موضع نقطة بُعْدها الأبْعَد عن مركز الارض في فلك البروج وتتبَع في ذلك مَذْهَب بطلميوس الذي عمِل عليه في كتابه من قِبَل قَطْع الشمس أرباع فلك البروج بقياسات وقفت لنا في سنين متوالية جدّدنا أرصادها بغاية ما تهيَّأَ\PrNote{8}{64}{Cod. \AR{تهى}} لنا حتّى وقفنا على\Ln{20} انّها تقطَع من نقطة الاعتدال الخريفيّ الى نقطة الاعتدال الربيعيّ في مائة وثمانية وسبعين يومًا واربعَ عَشْرَةَ ساعةً ونِصْف بالتقريب. وانّ قَطْعها لما بين نقطة الاعتدال الربيعيّ الى نقطة الاعتدال الخريفيّ \Ar{65}في زمانٍ أطْوَلَ من ذلك والذي وجدناه بالرصد بحَسَب الاجتهاد يكون مسيرها الحقيقيّ الذي يُرَى بالقياس في مائة وستّة وثمانين يومًا واربع عشرة ساعة معتدلة ونصف وربع ساعة بالتقريب. فتبيَّن بما ذكرنا انّ نقطة بُعْدها الابعد في هذا النصف المذكور ثمّ رصدنا فوجدناها تقطَع من اوّل الحًمل الى اوّل السَّرَطان وذلك من نقطة الاعتدال الربيعيّ الى نقطة الانقلاب الصيفيّ في ثلثة وتسعين يومًا واربع عشرة ساعة معتدلة بالتقريب وكان ذلك الى النُّقْصان قليلًا ويتبيَّن ايضًا انّ قطعها لما بين نقطة\Ln{5} الاعتدال الربيعيّ الى نقطة المنقلب الصيفيّ \Fo{f. 42r.}يكون في زمان اطول من الزمان الذي تقطع فيه من نقطة المنقلب الصيفيّ الى نقطة الاعتدال الخريفيّ فعلِمْنا لذلك انّ نقطة البُعد الابعد ومركز الفلك الخارج الذي تقع عليه نقطة البعد الابعد وعلى فلك البروج في هذا الربع الذي هو أبْطأُ زمانًا من الربع الباقي ووجدنا حركة الشمس الوسطى في المائة والستّة والثمانين اليوم والاربع عشرة ساعة والنصف والربع ساعة \Over{قفج} جزءًا و\Over{نو} دقيقة و\Over{ب} ثانية. وفي الثلثة والتسعين يومًا والاربع عشرة ساعة \Over{صب} جزءًا\Ln{10} \Over{يد} دقيقة و\Over{ي} ثوانٍ بالتقريب. ﴿ واذ ذلك كذلك فنرسُم دائرة لفلك البروج ﴾ عليها \Over{ا} \Over{ب} \Over{ج} \Over{د} على مركز \Over{ه} وقطري \Over{اج} و\Over{ب د} على زوايا قائمة ونفرِض نقطة \Over{ا} نقطة الاعتدال الربيعيّ وتقع لذلك علامة \Over{ب} نقطة الانقلاب الصيفيّ وعلامة \Over{ج} نقطة الاعتدال الخريفيّ ونقطة \Over{د} نقطة المنقلب الشِّتَوِيّ ونرسُم في رُبْع الدائرة الذي عليه \Over{اب} لما تقدّم بَيانه علامة \Over{ز} ونتّخذها مركزًا نُدير عليه دائرة الفلك الخارج المركز الشمسيّ تكون في داخل الدائرة الأُولَى ونرسُم عليها \Over{ك ل م ن} على قطريْ \Over{ك م} و\Over{ل ن} يتقاطَعَانِ\Ln{15} على مركز \Over{ز} على زوايا قائمة ونرسم على الموضع المشترِك من خطّيْ \Over{ب د} و\Over{ك م} علامة \Over{ف} وعلى الموضع الذي يقطَع فيه قُطْرُ \Over{اج} دائرة \Over{ك ل م ن} ممّا يلي ]نقطة \Over{ا}[ علامة \Over{لا} وعلى الموضع الذي يقطَع فيه قُطْر \Over{ب د} دائرة \Over{ك ل م ن} ممّا يلي ]نقطة \Over{ب}[ علامة \Over{ض} ونُخْرِج عَمود قوس \Over{لا ك} من نقطة \Over{لا} الى علامة \Over{ي} من قطر \Over{ك م}\PrNote{1}{65}{Cod. \AR{ض}} وايضًا عَمود \Over{ض ح} ونُخْرِج خطّ \Over{ه ز} الذي يجوز على المركزين ونُنْفِذه\PrNote{2}{65}{Cod. \AR{وينفذه}} الى فلك البروج الذي هو دائرة \Over{ا ب ج د} ونرسُم على موضعه منها علامة \Over{ط} وعلى الموضع الذي يقطع فيه دائرة \Over{ك ل م ن} علامة \Fo{f. 42v.}\Over{ع}\Ln{20} ﴿ فقد صحّ ﴾ انّ قوس \Over{اب} تسعون جزءًا وانّ قوس \Over{ك ل} تسعون جزءًا ايضًا من دائرة الفلك الخارج ونقطة \Over{لا} من دائرة الفلك الخارج هي نقطة اوّل الحَمَل منه ونقطة \Over{ض} موضع اوّل السَّرَطان فقوس \Ar{66}\Over{لا ك ل ض م س} من الفلك الخارج مقدار ما يفضَل الشمس من دائرة الفلك الخارج بمسيرها الأَوْسَط فيما بين اوّل الحمل الى اوّل الميزان وهو كما قد تقدّم ذكره \Over{قفج} جزءًا و\Over{نو} دقيقة و\Over{ب} ثانية وقوس \Over{ك ل ض م} يكون نصف دائرة الفلك الخارج وهي \Over{قف} جزءًا فتبقَى كلّ واحدة من قوسيْ \Over{ك ل} و\Over{س م} نصف هذه الثلثة الاجزاء والستّ والخمسين الدقيقة والاثنتيْ عشرة ثانية التي فضِلت الشمس بمسيرها الاوسط فضْلًا على المائة والثمانين وهو جزء وثمانٍ وخمسون دقيقة وستّ ثوانٍ فقوس \Over{لا ك} يكون هذا\Ln{5} المقدار وقوس \Over{م س} مثله. ومعلوم ايضًا انّ قوس \Over{لا ك ل ض}\PrNote{1}{66}{Littera \AR{ض} omissa est in cod.} هي التي تقطَع الشمس من الفلك الخارج من اوّل الحَمَل الى اوّل السَّرَطان بمسيرها الاوسط ولذلك تكون قوس \Over{لا ل ض}\PrNote{2}{66}{Deest \AR{ض} in cod.} من دائرة الفلك الخارج من الاثنين والتسعين جزءًا والاربع عشرة الدقيقة والعشر الثواني ولانّ قوس \Over{لا ك ل} منها معلوم بما قد تقدَّم ذكره وهي احد وتسعون جزءًا وثمانٍ وخمسون دقيقة وستّ ثوانٍ ولذلك تكون قوس \Over{ل ض} ستّ عشرة دقيقة واربع ثوانٍ وظاهرٌ انّ عَمود \Over{لا ي} يكون نِصْف وَتَر ضِعْف قوس \Over{لا ك} وانّ عمود\Ln{10} \Over{ض ح} هو نِصْف وَتَر ضِعْف قوس \Over{ل ض} ولذلك يكون عمود \Over{لا ي} جزءَيْن وثلث دقائق وتسعًا وثلثين ثانية بالتقريب وعمود \Over{ض ح} ستّ عشرة دقيقة وخمسًا واربعين ثانية بالتقريب وهو الوَتَر المنصَّف لكلّ واحدة من قوسَيْ \Over{لا ك} و\Over{ل ض} ولأنّ خطّ \Over{ك م} مُوَازٍ لخطّ \Over{اج} يكون خطّ \Over{ه ف} مثل خطّ \Over{لا ي} \Fo{f. 43r.}وايضًا لأنّ خطّ \Over{ل ن} موازٍ لخطّ \Over{ب د} يكون خطّ \Over{ز ف} مُساويًا لخطّ \Over{ض ح} فضِلْع \Over{ه ز} من مثلَّث \Over{ه ف ز} القائم الزاوية معلومٌ وخطّ \Over{ه ف} في نفسه يكون اربعة اجزاء واربع عشرة دقيقة وثمانِيَ واربعين ثانية بالتقريب\Ln{15} وخطّ \Over{ز ف} في نفسه اربع دقائق واحدى واربعين ثانية فخطّ \Over{ه ز} الذي يوتِّر الزاوية القائمة في نفسه مثل الذي يجتمع من \Over{ه ف} و\Over{ز ف} المضروب كلّ واحد منهما في نفسه ولذلك يكون خطّ \Over{ه ز} في نفسه اربعة اجزاء وتسع عشرة دقيقة وتسعًا وعشرين ثانية وجِذْر ذلك جزءَانِ واربع دقائق ونصف ورُبْع وهو خطّ \Over{ه ز} الذي بين المركزين فبالمقدار الذي به يكون ربع الدائرة المحيطة بمثلّث \Over{ه ف ز} القائم الزاوية تسعين جزءًا ونصف قُطْرها ستّين جزءًا فبه تكون قوس \Over{ه ز} جزءًا وتسعًا وخمسين دقيقة بالتقريب وهو جميع\Ln{20} اختلاف حركة الشمس الذي ظهَر لهذه الأرصاد. ﴿ ثمّ نطلُب من بَعْدِ ذلك عِلْم مقدار ﴾ قوس \Over{ب ط} من فلك البروج التي بمعرفتها تكون قوس \Over{ط ا} الباقيةُ معلومةَ القَدْر وذلك انّ نقطة \Over{ع} هي نقطة \Ar{67}البُعْد الابعد من الفلك الخارج الشمسيّ لأنّه لمّا اخرجنا خطّ \Over{ه ز} الذي يجوز على المركزين وانفذناه الى فلك البروج قطع دائرة \Over{ك ل م ن} على نقطة \Over{ع} وفلك البروج على نقطة \Over{ط} فنُريد انْ نعلَم ما نسبة خطّ \Over{ه ز} الى خطّ \Over{ه ط} الذي هو نصف القُطْر ومقدار قوس \Over{ب ط} من فلك البروج ولانّه قد تَبَيَّنَ انّ خطّ \Over{ه ز} جزءَان واربع دقائق ونصف وربع بالمقدار الذي به نصف القطر ستّون جزءًا وخطّ \Over{ه ط} بالمقدار الذي يكون به نصف القطر ستّين جزءًا فبه يكون مثل ذلك ايضًا لأنّه مُساوٍ لخطّ \Over{ه ب} فخطّ \Over{ه ط} يعُدّ\PrNote{1}{67}{Cod. \AR{يفذ}}\Ln{5} \Over{ه ز} ثمانيَ وعشرين مَرَّة ونصفًا وثُلْثًا بالتقريب. \Fo{f. 43v.}﴿ وايضًا ﴾ فلأنَّ خطّ \Over{ف ز} هو كما بانَ اوّلًا اذا جُعِلَ خطّ \Over{ه ز} ستّين جزءًا كان خطّ \Over{ف ز} بذلك المقدار ثمانية اجزاء واربع دقائق بالتقريب. وذلك انّه اذا ضُوعِفَ ثَمانٍ وعشرون مرّة ونصف وثُلْث حصَل كذلك. وإِن شئتَ انْ تضرِب خطّ \Over{ف ز} في خطّ \Over{ه ط} الذي هو نصف قطر\PrNote{2}{67}{Deest in cod.} الفلك فيبلُغ على حَسَب ترتيب الضَّرْب ستّ عشرة درجة وخمسًا واربعين دقيقة فيُقْسَم ذلك على خطّ \Over{ه ز} الذي قد بان انّه جزءان واربع دقائق ونصف وربع دقيقة فيحصُل\Ln{10} منه ثمانية اجزاء واربع دقائق وذلك هو وَتَر\PrNote{3}{67}{Deest in cod.} مقدار زاوية \Over{ب ه ط} ولذلك تكون قوس \Over{ب ط} سبعة اجزاء وثلثًا واربعين دقيقة بالتقريب. فبيّنٌ انّ نقطة البُعْد الابعد من الفلك الخارج المركز التي هي نقطة \Over{ع} تقع على سبعة اجزاء وثلث واربعين دقيقة من نقطة المنقلَب الصيفيّ الى الجهة المتقدِّمة من فلك البروج وذلك على اثنين وثمانين جزءًا وسبع عشرة دقيقة من اوّل الحَمَل وذلك ما ارَدْنا انْ نبيّن. \Fo{f. 44r.}﴿ وكان الرصد الذي عمِلنا عليه ﴾ في هذا القياس\Ln{15} في سنة الف ومائة واربع وتسعين من سِنِي ذي القَرْنين وذلك حين رصدْنا مسير الشمس من اوّل الحَمَل الى اوّل السَّرَطَان والى اوّل الميزان.

\ArFig{\begin{tikzpicture}\draw[line width=1.37pt] (100.39pt,111.20pt) circle[radius=91.75pt];
\draw[line width=1.33pt] (77.89pt,128.47pt) circle[radius=54.62pt];
\draw[line width=1.08pt] (100.60pt,202.94pt) -- (100.34pt,19.45pt);
\draw[line width=1.08pt] (8.64pt,110.97pt) -- (192.14pt,111.43pt);
\draw[line width=1.20pt] (78.29pt,183.09pt) -- (78.58pt,73.85pt);
\draw[line width=1.08pt] (23.27pt,128.28pt) -- (132.51pt,128.49pt);
\draw[line width=1.15pt] (27.15pt,166.46pt) -- (100.78pt,111.20pt);
\draw[line width=0.96pt] (78.31pt,177.45pt) -- (100.56pt,177.37pt);
\draw[line width=0.74pt] (26.64pt,128.29pt) -- (27.61pt,111.01pt);
\node[inner sep=0pt] at (99.24pt,216.90pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (107.46pt,184.56pt) {\normalsize \ArLab{لا}};
\node[inner sep=0pt] at (77.94pt,190.56pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (71.34pt,173.34pt) {\normalsize \ArLab{ي}};
\node[inner sep=0pt] at (20.46pt,170.94pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (35.94pt,151.50pt) {\LARGE ʿ};
\node[inner sep=0pt] at (139.38pt,128.82pt) {\normalsize \ArLab{ع}};
\node[inner sep=0pt] at (82.92pt,135.42pt) {\normalsize \ArLab{ن}};
\node[inner sep=0pt] at (17.46pt,131.04pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (199.44pt,114.42pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (104.94pt,115.50pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (70.08pt,118.50pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (33.90pt,120.54pt) {\normalsize \ArLab{ف}};
\node[inner sep=0pt] at (0.00pt,109.92pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (19.44pt,102.96pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (108.90pt,76.02pt) {\normalsize \ArLab{ض}};
\node[inner sep=0pt] at (78.72pt,65.94pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt] at (102.96pt,0.00pt) {\normalsize \ArLab{م}};\end{tikzpicture}}

﴿ والذي بَقِيَ علينا ﴾ من ذلك هو تَجْزِئَة هذا الاختلاف لأجزاء البروج ومعرفة حِصّة درجة\Ln{20} منه بدرجة وإِثباتها في الجداول ليكون الوُقوف على تعديل حركة الشمس سَهِلًا عند الحاجة. وقد بيّن بطلميوس واوضح أنّ الحركات المختلِفة تُرَى \Ar{68}وتُظَنّ على جهتين احداهما ان يُتوهّم أنّ للكوكب فلكًا مركزه مركز فلك البروج وعلى هذا الفلك فلك آخر معلَّق عليه يجري مركره على دائرة هذا الفلك ويدور عليه ويكون هذا الفلك الثاني فلكًا صغيرًا غير مُحيط بالارض ويكون الفلك الكبير هو الذي يُدير مركز هذا الفلك الصغير الى توالي البروج بقَدْر حركة الطُّول التي تُعْرَف للكوكب الى جهة توالي البروج ايّ هاتين الجهتين كان ويتحرَّك الكوكب نفسه في فلك التدوير الذي هو الصغير إِمَّا الى الجهة المتقدِّمة وإِمَّا الى التالية او\Ln{5} يكون هذا الفلك الصغير هو الذي يُدير الكوكبَ الى احدى الجهتين ايّ هاتين كانت ايضًا وتكون هذه الحركة هي حركة الاختلاف الخاصّ للكوكب. والجهة الثانية\PrNote{1}{68}{Cod. \AR{التاليه}} من الجهتين المتقدِّمتين هو ان يُتوهّم انّ للكوكب فلكًا مركزه مركز فلك البروج وفلك آخر بسَعَته مركزه غير مركز الفلك الاوّل خارجًا عنه يقطع دائرته دائرة الفلك الاوّل في\PrNote{2}{68}{Cod. \AR{من}} موضعين ويكون الكوكب على هذا الفلك الخارج المركز إِمَّا ان يُدير الفلك الكوكبَ وإِمّا ان يدور الكوكبُ عليه ايّ الجهتين توهّمتَ فالمعنى واحد في\Ln{10} هذا الاختلاف وما يظهَر منه فنبتدئ بالجهة الاولى فنجعَل لها مِثالًا ﴿ فنرسُم مِثالًا لدائرة البروج ﴾ عليها \Over{ا ب ج د} على مركز \Over{ه} ونفرِض مركز فلك التدوير بدئًا على نقطة \Over{ا} \Fo{f. 44v.}ونُدير دائرةً لفلك التدوير عليها \Over{ط ز}\PrNote{3}{68}{Cod. \AR{ط ز ع}. In figura codicis et Platonis desunt punctum \AR{ن} lineaque \AR{ن ع}; punctum \AR{ع} autem ponitur loco quo epicyclus \AR{ز ط} secat eclipticam.} ونُخرج قُطْر \Over{اج} ونُنْفِذه الى نقطة \Over{ط} التي هي نقطة البُعْد الابعد من فلك التدوير ونفرِض موضع الشمس من فلك التدوير نقطة \Over{ز} ونُخرج منها\PrNote{4}{68}{Deest in cod.} عمودًا على خطّ \Over{ا ط} ونرسُم على طَرَفه \Over{م} ونُخرج ايضًا خطّ \Over{ا ز} وهو مثل خطّ \Over{ا ط} لأنّ مقدار كلّ واحد منهما نِصْف قُطْر الدائرة من فلك\Ln{15} التدوير. وقد كان وضَح بما تقدَّم في هذا الباب انّ نصف قطر فلك التدوير هو خطّ \Over{ه ز} الذي قد عُرِفَ في الشَّكْل الاوّل وَبيِّنٌ انّه جزءَانِ واربع دقائق ونصف ورُبْع واذ قد بان ما وصفنا فانظُرْ حركة الشمس في فلك التدوير الى خلاف توالي البروج اعني الى الجهة المتقدِّمة او يكون فلك التدوير يُحرِّك الشمس الى هذه الجهة في كلّ يوم كحركة الشمس الوسطى في اليوم بالمقدار الذي به تكون دائرة فلك التدوير\PrNote{5}{68}{Cod. addit \AR{شس وتلك}} ثلثمائة وستّين جزءًا. وتكون حركة الشمس الوسطى التي تظهَر بالقياس هي حركة\Ln{20} مركز فلك التدوير الى الجهة التالية التي هي الحركة الموضوعة ايضًا بالمقدار الذي به تكون دائرة \Ar{69}\Over{ا ب ج د} ثلثمائة\PrNote{1}{69}{Deest in cod.} وستّين جزءًا. ونفرِض بَعْدَ ذلك قوس \Over{ط ز} التي بين الشمس وبين نقطة البُعْد الابعد من فلك التدوير ثلثين جزءًا بالمقدار الذي به فلك التدوير \Over{شس} ونُخرج خطّ \Over{ه ز} في هذا الشَّكْل ونطلب وُجود قوس خطّ\PrNote{2}{69}{Deest in cod.} \Over{ز م} التي هي اختلاف حركة الشمس هناك وقد كان تَبَيَّنَ انّ خطّ \Over{ه ا} هو نصف قُطْر الفلك الممثَّل بفلك البروج ومقداره ستّون جزءًا على ما أجْرَيْنا عليه الحِساب بالمقدار الذي به قطر \Over{اج} مائة وعشرون فخطّ \Over{ه ط} الذي من مركز الفلك الممثَّل الى نقطة البعد الابعد من\Ln{5} فلك التدوير \Fo{f. 45r.}التي منها يكون ابتداء الحركة في فلك التدوير \Over{سب} \Over{د} \Over{مه} ولأنّ مثلَّث \Over{ز م ا} قائم الزاوية يكون \Over{ا ز} في نفسه مثل \Over{ا م} و\Over{ز م} كلّ واحد منهما في نفسه مجموعين وزاوية \Over{م ا ز}\PrNote{3}{69}{Cod. \AR{ط ه ز}} معلومة فخطّ \Over{ز م} لذلك معلوم فاذا عُلم خطّ \Over{ز م} كان خطّ \Over{ا م} الباقي من اضلاع المثلَّث معلومًا وهو وَتَر\PrNote{4}{69}{Deest in cod.} ما يبقى لتمام زاوية \Over{ز ا ط}\PrNote{5}{69}{Cod. \AR{ز ط}} وقوس \Over{ز ط} الى رُبْع دائرتها ولذلك يكون خطّ \Over{ه م} معلومَ القدر ومثلَّث \Over{ز م ه} قائم الزاوية وخطّ \Over{ه ز} منه يُوتّر الزاوية القائمة وهو لذلك معلوم فخطّ \Over{ز م} معلوم القدر منه والقوس\Ln{10} التي عليه هي قوس الاختلاف. واذا كانت قوس \Over{ز ط} ثلثين جزءًا كما هي مفروضة كان وَتَرها المنصَّف ثلثين جزءًا ايضًا بالمقدار الذي به يكون خطّ \Over{ا ز} الذي هو نصف القطر ستّين جزءًا ولكن بالمقدار الذي يكون به خطّ \Over{ا ز} جزءَين واربع دقائق ونصفًا وربعًا فبه يكون خطّ \Over{ز م} جزءًا ودقيقتين واثنتين وعشرين ثانية ونصفًا وبه يكون خطّ \Over{ا م} الباقي جزءًا وثمانِيَ واربعين دقيقة وثانيتين وخطّ \Over{ه م}\PrNote{6}{69}{Cod. \AR{ه ز}} احدًا وستّين جزءًا وثمانِيَ واربعين دقيقة وثانيتين ايضًا فبَيِّنٌ ]انّ خطّ \Over{ه ز}[\PrNote{7}{69}{Cod. \AR{انه}} يكون احدى وستّين درجة وثماني\Ln{15} واربعين دقيقة وخمسًا وثلثين ثانية بالتقريب. وامّا بالمقدار الذي به يكون خطّ \Over{ه ز} ستّين جزءًا فقط فبه يكون خطّ \Over{ز م} جزءًا وثلثًا وثلثين ثانية والقوس التي عليها سبعًا وخمسين دقيقة وتسعًا واربعين ثانية بالتقريب وهو مقدار قوس \Over{ط ز} التي هي اختلاف حركة الشمس ولذلك يكون قوس \Over{ع ا} من فلك البروج تسعًا وعشرين درجة ودقيقتين واحدى عشرة ثانية وقد كانت قوس \Over{ع ا} من فلك البروج ثلثين جزءًا لأنّ مركز فلك التدوير قد تحرّك من نقطة \Over{ع} الى نقطة \Over{ا} كما تحرّكت الشمس *في فلك\Ln{20} التدوير من نقطة \Over{ط} الى نقطة \Over{ز}. وايضًا نجعَل مركز فلك التدوير نقطة \Over{ب} ونُدير عليه دائرةً لفلك التدوير عليها \Over{ح ي ق}\PrNote{8}{69}{Cod. \AR{ح ب ق}} ونفرِض موضع الشمس منه نقطة \Over{ح} وقوس \Over{ق ح}\PrNote{9}{69}{Cod. \AR{م ح}} التي قطعت الشمس من نقطة\FoOnly{f. 45v.} \Ar{70}\Over{ق} التي هي البعد الابعد مائة وخمسين جزءًا فتبقى قوس \Over{ي ح} التي من موضع الشمس الى نقطة البعد الاقرب ثلثين جزءًا ايضًا ونُخرج خطّ \Over{ه ح} وعَمود \Over{ح ك} فبَيِّن ايضًا انّ مثلَّث \Over{ب ك ح} ومثلَّث \Over{ح ك ه} كلّ واحد منهما قائم الزاوية وكلّ واحد من ضِلْعَيْ \Over{ب ح} و\Over{ب ه} معلوم امّا \Over{ب ح} فإِنّه نصف قطر فلك التدوير\PrNote{1}{70}{Cod. \AR{البروج}} وامّا \Over{ب ه} فانّه نصف\PrNote{2}{70}{Deest in cod.} قطر فلك البروج وزاوية \Over{ح ي} وقوس \Over{ح ي} مفروضة فعَمود \Over{ح ك} معلوم ايضًا. واذا كانت قوس \Over{ح ي} ثلثين جزءًا كما هي مفروضة فوَتَرها المنصَّف ايضًا ثلثون جزءًا والقوس\Ln{5} التي على \Over{ك ب} لتمام الربع ستّون ووترها احد وخمسون جزءًا وسبع وخمسون دقيقة واحدى واربعون ثانية فانّ بالمقدار الذي به يكون خطّ \Over{ب ح} جزءَيْن واربع دقائق ونصفًا وربعًا فبه يكون عمود \Over{ك ح} جزءًا ودقيقتين واثنتين وعشْرين ثانية ونصفًا\PrNote{3}{70}{Deest in cod.} ويبقى خطّ \Over{ب ك} بذلك المقدار جزءًا وثماني واربعين دقيقة وثانيتين ولذلك يكون خطّ \Over{ه ك} ثماني وخمسين درجة واحدى عشرة دقيقة وثماني وخمسين ثانية بالتقريب. وامّا خطّ \Over{ه ح} فإِنّه يصير لذلك قريبًا\PrNote{4}{70}{Cod. \AR{قوسا}} من ثمانية\Ln{10} وخمسين جزءًا واثنتَيْ عشرة دقيقة واربع وثلثين ثانية ولكن بالمقدار الذي به يكون خطّ \Over{ه ح} ستّين جزءًا فبه يكون عمود \Over{ك ح} جزءًا واربع دقائق وسبع عشرة ثانية والقوس التي عليه جزءًا \Fo{f. 46r.}ودقيقة واحدة واربعًا وعشرين ثانية بالمقدار الذي به تكون\Ln{15} الدائرة المستديرة على مثلَّث \Over{ب ك ح} القائم الزاوية \Over{شس} وهي قوس الاختلاف التي هي قوس \Over{ح ي} ولذلك تكون قوس \Over{ن ب}\PrNote{5}{70}{Cod. \AR{ف ب}} من فلك البروج احدًا وثلثين جزءًا ودقيقة\PrNote{6}{70}{Cod. \AR{واربع دقايق}} واربعًا وعشرين ثانية. وذلك ما اردنا انْ نُبيّن. ﴿ قال وايضًا نبيّنه ﴾ على الجهة الثانية\PrNote{7}{70}{Cod. \AR{التاليه}} الني تُرَى على الفلك الخارج المركز فنرسُم دائرةً لفلك البروج عليها \Over{ا ب ج} على قُطْر \Over{اج} ومركز\Ln{20} \Over{ه} ودائرة للفلك الخارج المركز عليها \Over{ز م ح} على مركزها نقطة \Over{ط} فقطر \Over{اج} يجوز على المركزين فتصير نقطة \Over{ز} البعد الابعد من الفلك الممثَّل بالبروج ونقطة \Over{ح} البعد الاقرب منه ونفرض موضع \Ar{71}الشمس من الفلك الخارج المركز بدئًا نقطة \Over{م} وقوس \Over{ز م} \Fo{f. 46v.}التي قد تحرّكت الشمس في الفلك الخارج ثلثين جزءًا فزاوية \Over{ز ط م}\PrNote{1}{71}{Cod. \AR{ز ط}} تكون ايضًا ثلثين جزءًا وخطّ \Over{ه ط} الذي بين المركزين فقد كان تَبَيَّنَ انّه جزءان واربع دقائق ونصف وربع دقيقة. واذ ذلك على ما رسمنا نُخرج خطّ \Over{ط م} الذي هو نصف قطر الفلك الخارج وخطّ \Over{ه م} ونَصِل خطّ \Over{ط م} بنقطة \Over{ل} على استقامة ونُخرج من نقطة \Over{ل} عَمودًا الى \Over{م ل}\PrNote{2}{71}{Cod. \AR{ه ا}} وهو عمود \Over{ل ه} ومثلَّث \Over{ط ل ه} قائم الزاوية وزاوية \Over{ل ط ه} منه مساوية لزاوية \Over{ز ط م} المفروضة والقوس التي على\Ln{5} \Over{ه ل} من الدائرة التي تستدير على مثلَّث \Over{ط ل ه} اذا كانت الدائرة ثلثمائة وستّين تكون\PrNote{3}{71}{Cod. addit \AR{ايضا}} ثلثين جزءًا ووَتَرها المنصّف ايضًا ثلثين جزءًا بالمقدار الذي به يكون ما بين المركزين ستّين جزءًا وهو خطّ \Over{ط ه} ويبقى خطّ \Over{ل ط} لتمام الربع احدى وخمسين درجة وسبعًا وخمسين دقيقة واحدى واربعين ثانية وذلك انّ قوس \Over{ل ط} تبقى لتمام الربع وهو ستّون جزءًا وامّا\PrNote{4}{71}{Deest in cod.} بالمقدار الذي به يكون خطّ \Over{ط ه} الذي بين المركزين جزءَين واربع دقائق ونصفًا وربعًا فيكون بهذا المقدار خطّ \Over{ه ل} جزءًا ودقيقتين واثنتين وعشرين ثانية ونصفًا\Ln{10} وخطّ \Over{ل ط} الباقي لتمام الربع جزءًا وثماني واربعين دقيقة وثانيتين. ولذلك يكون خطّ \Over{ل م} كلّه احدًا وستّين جزءًا وثماني واربعين دقيقة وثانيتين. ومثلَّث \Over{م ل ه} قائم الزاوية فخطّ \Over{ه م} منه الذي يوتّر الزاوية القائمة معلوم وهو \Over{سا مح له} ولكن بالمقدار الذي به يكون خطّ \Over{ه م} ستّين جزءًا فبه يكون \Over{ه ل} جزءًا وثلثًا وثلثين دقيقة\PrNote{5}{71}{Cod. \AR{ثانيه}} والقوس التي عليه \Over{\AbjadZero{}} \Over{نز} \Over{مط} اذا كانت الدائرة المستديرة على مثلَّث \Over{ط ل ه} \Over{شس} ولذلك تبقى قوس \Over{ا ب} من فلك البروج \Over{كط} \Over{ب} \Over{يا} بالتقريب. وايضًا نجعَل الشمس على نقطة \Over{د} من الفلك\Ln{15} \Fo{f. 47r.}الخارج المركز الشمسيّ ونفرِض قوس \Over{ز د}\PrNote{6}{71}{Cod. \AR{ا د}} مائة وخمسين ولذلك تبقى قوس \Over{د ح} التي هي موضع الشمس الى البعد الاقرب ثلثين جزءًا ايضًا ونُخرج خطّيْ \Over{ه ك} \Over{ط د} وكلّ واحد منهما نصف قطر فلكه ونُخرج ايضًا عَمود \Over{ه س} فلأنّ مثلَّث \Over{ط س ه} قائم الزاوية وضِلْع \Over{ه ط} الذي بين المركزين منه معلوم وضلع \Over{ه س} وزاوية \Over{د ط ح}\PrNote{7}{71}{Cod. \AR{ط د ح}} معلومة يكون ضلع \Over{ط س} وزاوية \Over{ط ه س}\PrNote{8}{71}{Cod. \AR{ط س}} الباقية معلومة ويبقى خطّ \Over{د س} لذلك معلومًا و\Over{ه د} الذي يوتّر الزاوية القائمة من مثلَّث \Over{ه س د} القائم الزاوية معلوم فلأنّ قوس \Over{د ح} وزاوية\Ln{20} \Over{ح ط د}\PrNote{9}{71}{Cod. \AR{خط د}} معلوم مفروض وهو ثلثون جزءًا كما قد تبيّن ووَتَرها المنصَّف ايضًا ثلثون جزءًا وكذلك قوس \Over{ه س} من الدائرة التي تستدير على مثلَّث \Over{ه س ط} القائم الزاوية ثلثون اذا كانت هذه \Over{شس} ووَتَرها المنصَّف \Ar{72}الذي هو عَمود \Over{ه س} ثلثون جزءًا ايضًا بالمقدار الذي به يكون خطّ \Over{ه ط} ستّين جزءًا وهو نصف قطر هذه الدائرة وامّا بالمقدار الذي به يكون خطّ \Over{ط ه} جزءَين واربع دقائق ونصفًا وربعًا فبه يكون عمود \Over{ه س} جزءًا ودقيقتين واثنتين وعشرين ثانية ونصفًا ولذلك يبقى خطّ \Over{س ط} لتمام اضلاع المثلَّث جزءًا وثماني واربعين دقيقة وثانيتين وخطّ \Over{ط د} نصف قُطْر الفلك الخارج وهو ستّون فاذا أُلْقِيَ منه \Over{س ط} بَقِيَ خطّ \Over{س د} ثمانية وخمسين جزءًا واحدى عشرة دقيقة وثماني وخمسين ثانية فخطّ \Over{ه د} الذي يوتّر الزاوية القائمة\Ln{5} من مثلَّث \Over{ه س د} يكون قريبًا من ثمانية وخمسين جزءًا واثنتي عشرة دقيقة واربع وثلثين ثانية وامّا بالمقدار الذي به يكون خطّ \Over{ه د} ستّين جزءًا فبه يكون عمود \Over{ه س} جزءًا واربع دقائق وسبع عشرة ثانية والقوس التي عليه جزءًا واربع دقائق واربعًا وعشرين ثانية وهي مقدار الاختلاف. ولذلك تكون \Fo{f. 47v.}قوس \Over{ك ج} من فلك البروج احدًا وثلثين جزءًا\PrNote{1}{72}{Cod. tantum \AR{جزؤ} habet (1°).} ودقيقة واربعًا وعشرين ثانية بالتقريب. وفي هذا كفاية لِمَا في هذا الاختلاف. وذلك ما أَرَدْنا ان نُبيّن.\Ln{10}

\ArFig{\begin{tikzpicture}\draw[line width=1.46pt] (113.42pt,94.15pt) circle[radius=75.13pt];
\draw[line width=1.33pt] (113.43pt,169.38pt) circle[radius=31.40pt];
\draw[line width=1.33pt] (38.41pt,94.53pt) circle[radius=31.64pt];
\draw[line width=1.20pt] (113.68pt,200.78pt) -- (113.30pt,19.02pt);
\draw[line width=1.21pt] (113.67pt,194.35pt) -- (132.83pt,194.07pt);
\draw[line width=1.29pt] (113.62pt,169.32pt) -- (132.98pt,193.95pt);
\draw[line width=1.29pt] (132.78pt,194.11pt) -- (113.46pt,92.67pt);
\draw[line width=1.20pt] (6.77pt,94.19pt) -- (113.46pt,94.52pt);
\draw[line width=1.15pt] (38.38pt,94.29pt) -- (61.89pt,115.75pt);
\draw[line width=1.20pt] (62.06pt,115.56pt) -- (62.10pt,94.36pt);
\draw[line width=1.26pt] (61.63pt,116.03pt) -- (113.46pt,94.30pt);
\draw[line width=1.22pt, dash pattern=on 2.95pt off 0.55pt] (60.37pt,40.95pt) -- (166.46pt,147.36pt);
\node[inner sep=0pt] at (114.78pt,214.26pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (139.68pt,196.02pt) {\normalsize \ArLab{ن}};
\node[inner sep=0pt] at (109.08pt,191.04pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (109.56pt,162.12pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (176.40pt,149.58pt) {\LARGE ʿ};
\node[inner sep=0pt] at (39.84pt,133.98pt) {\normalsize \ArLab{ع}};
\node[inner sep=0pt] at (68.22pt,122.16pt) {\normalsize \ArLab{ف}};
\node[inner sep=0pt] at (0.00pt,96.54pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (30.18pt,87.54pt) {\normalsize \ArLab{ق}};
\node[inner sep=0pt] at (59.82pt,85.80pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (76.44pt,86.28pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (119.94pt,93.96pt) {\normalsize \ArLab{ي}};
\node[inner sep=0pt] at (195.60pt,97.26pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (56.64pt,35.88pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (115.80pt,0.00pt) {\normalsize \ArLab{ن}};\end{tikzpicture}}

\ArFig{\begin{tikzpicture}\draw[line width=1.38pt] (79.48pt,71.89pt) circle[radius=71.62pt];
\draw[line width=1.35pt] (122.30pt,71.67pt) circle[radius=71.67pt];
\draw[line width=1.20pt] (7.86pt,72.56pt) -- (193.97pt,71.25pt);
\draw[line width=1.30pt] (12.66pt,46.11pt) -- (117.49pt,86.89pt);
\draw[line width=1.33pt] (117.49pt,86.89pt) -- (122.61pt,71.75pt);
\draw[line width=1.29pt] (12.67pt,46.09pt) -- (122.28pt,71.75pt);
\draw[line width=1.28pt] (79.67pt,72.05pt) -- (146.11pt,45.62pt);
\draw[line width=1.31pt] (122.25pt,71.75pt) -- (170.61pt,18.72pt);
\draw[line width=1.25pt] (123.04pt,71.75pt) -- (116.69pt,57.33pt);
\node[inner sep=0pt] at (115.86pt,96.02pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (46.74pt,79.40pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (79.02pt,81.32pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (126.36pt,75.74pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (205.50pt,69.32pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (0.00pt,69.14pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (159.06pt,63.86pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (61.38pt,50.84pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (114.42pt,50.84pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt] at (151.74pt,48.38pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (8.70pt,40.40pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (176.46pt,15.62pt) {\normalsize \ArLab{ك}};\end{tikzpicture}}

قال على هذا الرسم حصّلناه لدرجة درجة واثبتناه في الجداول من نقطة البعد الابعد وعلى هذا الرسم يُعْمَل تعديل القمر المُفْرَد وتعديل الكواكب الأَوْسَط الذي هو نصف قُطْر فلك تدوير كلّ واحد منها\PrNote{2}{72}{Cod. \AR{منهم}} اذا أُخِذَ وَتَرُه المنصَّف ثمّ سُلِكَ في\Ln{15} تجزئَته هذا المَسْلك. وكلَّما اردتَّ ان تَعْمَل ذلك حسابًا فانظُرْ الى الاجزاء التي يقطع الكوكب او الشمس او القمر من فلك التدوير من نقطة البعد الابعد وهي الحاصّة المذكورة للشمس والقمر وسائر الكواكب فان كانت هذه الحاصّة اقلَّ من \Over{قف} فاعمِلْ بها وان كانت اكثر من \Over{قف} فانقُصْها من \Over{شس} واعمل بما يبقى. ووَجْه العَمَل أنْ تأخُذ الاجزاء التي تحصُل لك من احدى الجهتين فان كان اقلَّ من \Over{ص} فخُذْ وَتَره ووتر ما \Fo{f. 48r.}يبقى لتمام\Ln{20} ذلك الى \Over{ص} فاضرِبْ كلّ واحد من الوترين في نصف قطر فلك التدوير للكوكب الذي هو وتر جُمْلة التعديل المنصَّف فما بلغ فاقسِمْه على نصف القطر فما حصَل لوتر تمام الاجزاء فزِدْه على \Ar{73}الستّين\PrNote{1}{73}{Cod. sine articulo.} التي هي نصف القُطْر فما بلغ فاضرِبْه في مثله وزِدْ عليه ما يحصُل لوتر الاجزاء مضروبًا في مثله وخُذْ جِذْر ما اجتمع فاحفَظْه. ثمّ عُدْ الى ما حصَل لتلك الاجزاء ايضًا فاضربْه في نصف القطر واقسِمْه على الجذر الذي حفِظتَّ فإِن كانت الاجزاء التي تعمَل بها اكثرَ من تسعين فأَلْقِ منها تسعين فما بَقِيَ فخذ وتره ووتر ما يبقى لتمامه الى تسعين فاضرِبْ كلّ واحد من الوترين في نصف فلك التدوير فما بلغ فاقسِمْه على نصف القطر فما حصل للاجزاء فانقُصْه من ستّين فما بقي فاضربه في مثله وزد عليه\Ln{5} ما حصل لتمام الاجزاء مضروبًا في مثله وخذ جذر ما اجتمع فاحفَظْه ثمّ عُدْ ايضًا الى الذي حصل لتمام الاجزاء فاضربه في نصف القطر واقسِم على الجذر الذي حفِظتَّ فما حصل فقَوِّسْه فما بَلَغَتِ القوس من ايّ الجهتين اتّفقَتْ لك اعني من الجهة الاولى التي حصَلَتْ من قِسْمة الجزء الاوّل او من قسمة هذا الجزء الثاني فهو حِصّة تلك الاجزاء التي للخاصّة التي عمِلْتَ بها لأيّ الكواكب قصَدت من اختلاف حركته وهو تعديل الكوكب. ويكون نصف قطر فلك تدوير الشمس \Over{ب} \Over{د} \Over{مه}\PrNote{2}{73}{Cod. \AR{ب ه مه}} ونصف\Ln{10} قطر فلك تدوير القمر \Over{ه} \Over{يه}\PrNote{3}{73}{Cod. \AR{و يه}} ونصف قطر فلك تدوير زُحَل \Over{و} \Over{كط} \Over{ن} ونصف قطر فلك تدوير المُشْتَرِي \Over{يا} \Over{ل} \Over{\AbjadZero{}} ونصف قطر فلك تدوير المِرِّيخ \Over{لط}\PrNote{4}{73}{Cod. \AR{يط}} \Over{كه} \Over{كب} ونصف قطر فلك تدوير الزُّهَرَة \Over{مج ط \AbjadZero{}} ونصف قطر فلك تدوير عُطارِدَ \Over{كب}\PrNote{5}{73}{Cod. \AR{كط}} \Over{ل} \Over{ل} وهذا فيما قد بانَ بالأرصاد واتَّفق عليه الحِساب وهو وَتَر التعديل الاوسط المنصَّف لجميع الكواكب إِن شاء اللّٰه.\Ln{15}

\ArHead{الباب التاسع والعشرون\FoOnly{f. 48v.}}{29}{في معرفة اختلاف الايّام بلياليها ونَقْل بعضها الى بعض.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\052\86\047\86\063\86\071 \86\110\86\047\86\104\86\071\86\064\86\061\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\056\86\052\86\104\86\047\86\101 \86\047\86\104\86\047\86\112\86\121\86\047\86\105 \86\050\86\104\86\112\86\047\86\104\86\112\86\107\86\047 \86\110\86\106\86\116\86\102\86\122\86\104 \86\050\86\071\86\066\86\107\86\047 \86\047\86\104\86\111 \86\050\86\071\86\066.}{\AR{الباب} 29}

قال امّا عند كثير من الناس والعَوَامّ فإِنّ الايّام بلياليها متساوية الازمان فيما يظُنّون اعني انّ كلّ\Ln{20} يوم مع ليلته عندهم اربع وعشرون ساعةً وليست بالحقيقة كذلك لأنّ اليوم الواحد الاوسط مع ليلته هو طُلوع ازمان مُعَدِّل النهار الثلثمائة والستّين كلِّها من دائرة الأُفْق او دائرة نصف النهار وزيادة ما \Ar{74}يطلُع من ازمان معدِّل النهار ايضًا مع التسع والخمسين الدقيقة التي تسيرها الشمس بحركتها الوُسْطَى في اليوم والليلة. واليوم الواحد المختلف مع ليلته هو الذي تطلُع ازمان معدّل النهار الثلثمائة والستّون كلّها مع زيادة ما يطلُع مع مسير الشمس المختلف في اليوم والليلة الذي يقع الاضطرار عليه انّه\PrNote{1}{74}{Deest in cod.} إِمَّا اكثر من تسع وخمسين دقيقة وإِمّا اقلُّ منها ولمّا كان الابتداء من دائرة الأُفق يتغيَّر ويختلِف في كلّ موضع باختلاف مطالع البروج فيه وكان الابتداء الذي من انتصاف النهار ثابتًا على حالة واحدة لا يتغيَّر ولا\Ln{5} يختلف وذلك لٱستواء طُلوع البروج في فلك نصف\PrNote{2}{74}{Cod. addit \AR{معدل}} النهار في كلّ بلد لم يُجْعَلِ ٱبتداء الايّام في حِساب الكواكب وتقويم مواضعها من طُلوع الشمس ولا من غُروبها لكنَّه يُجْعَلُ من وقت انتصاف النهار او انتصاف الليل وايضًا فلأنَّ سائر الحركات الموضوعة للكواكب في الجداول انّما وُضِعَتْ على ايّام وُسْطَى متساوية الازمان اذًا أُغْفِلَ ما يجتمع ممّا بين الايّام بلياليها المختلفة وبين الايّام بلياليها الوسطى. امّا في مسير الشمس وغيرها من الكواكب فليس له مقدار يتبيَّن من قِبَلِه خَلَلٌ محْسوس وامّا في القمر\Ln{10} فانّه فيه ظاهرٌ جِدًّا لسُرْعة حركته وذلك انّ اكثر ما يجتمع ممّا بين الايّام المختلفة \Fo{f. 49r.}وبين الايّام الوسطى يكون قريبًا من نصف ساعة وتكون حركة القمر في بعض الاوقات في هذه المُدَّة مقدار ثمانَ عشرة دقيقة. وامّا الذي فيما بين الايّام الزائدة على الايّام الوسطى والايّام الناقصة منها فانّه ضِعْف ذلك. ويتركّب هذا الاختلاف من جهتين احداهما اختلاف حركة الشمس الذي هو التعديل والاخرى اختلاف مَمَرّ البروج في وَسْط السماء اذ كانت لا تطلُع كلّها هنالك بمقدار واحد واكثر ما يجتمع من\Ln{15} قِبَل اختلاف حركة الشمس قريب من ثلثة اجزاء ورُبْع وعُشْر والذي يجتمع من ممرّ البروج في وسط السماء اكثر ما يبلُغ حينئذٍ قريب من اربعة اجزاء ورُبْع وخُمْس فيصير ما يجتمع من الجهتين جميعًا سبعة اجزاء وثماني واربعين دقيقة وذلك هو نصف ساعة وخُمْسُ عُشْرِ ساعة معتدِلة بالتقريب. وموضع النُّقْصان هو قريب من ثُلْثَيِ الدَّلْو الى قريب من اوّل العَقْرَب وموضع الزيادة هو قريب من اوّل العَقْرَب الى قريب من ثلثي الدلو. وقد وضَعْنا الحركات الوسطى في الجداول في كتابنا هذا\Ln{20} على انّ موضع الشمس المفروض بحركتها الوسطى في ثمانَ عشرة درجة وتسع عشرة دقيقة وبالحركة الحقيقيّة التي تُرَى فيها في عشرين جزءًا منه والى هذا اليوم بليلته تَقِيس باقِيَ الايّام من السنة في \Ar{75}هذا الكتاب. ﴿ قال ﴾ فاذا اردتَّ انْ تحوِّل الايّام المختلفة فتنقُلها الى الايّام الوسطى التي بها تَسْتَخْرِج الحركات الوسطى من الجداول فخُذْ ما بين موضع الشمس الاوّل الاوسط المفروض وبين موضعها الثاني الذي تسير اليه بالمسير الاوسط ايضًا فما كان من الاجزاء فاحفَظْه ثمّ خُذْ ايضًا ما بين موضعها الاوّل الحقيقيّ الذي كانت فيه والموضع الثاني الذي تسير اليه بحركتها الحقيقيّة ايضًا بأَزمان مطالع البروج في الفلك المستقيم \Fo{f. 49v.}فان كان عدد هذه الازمان اكثرَ من اجزاء الحركة الوسطى التي\Ln{5} حفِظتَّ عرَفْتَ قَدْر الفَضْل الذي بينهما كم هو من الساعة المعتدِلة فما كان زِدْته على الايّام المختلفة المفروضة وإِن كان عدد الازمان اقلَّ نقَصْتَه منها فما بلَغَتِ الايّامُ بعد الزيادة عليها او النقصان منها فهو المحوَّل من الايّام المختلفة الى الايّام الوسطى في ايّ البُعْدين كان اعني من وقت انتصاف النهار او وقت انتصاف الليل ايّ وقت كان العَمَل عليه في ابتداء الايّام. وإِن اردت أن تحوِّل من الايّام الوسطى التي تَخْرُج من الجداول الى الايّام المختلفة الموجودة عمِلْتَ بعَكْس ذلك فزِدْت ذلك\Ln{10} الفضل على الايّام الوسطى اذا كان عدد الازمان اقلَّ ونقصته منها اذا كان عدد الازمان هو الاكثر فما بلغَتِ الايّام الوسطى بعد الزيادة او النقصان فهو المحوَّل من الايّام الوسطى الى الايّام المختلفة الموجودة. وعلى هذا الأصْل الذي اصّلنا في كتابنا هذا من موضع الشمس المفروض يكون ابدًا عدد الازمان هو الاقلّ الى انقضاء مُدّة طويلة من الزمان يكثُر فيها تغير موضع بُعْد الشمس الابعد الذي وجدناه فيه من فلك البروج فيتغيّر لذلك ما يقع من قِبَل اختلاف حركة الشمس ولمّا كان ذلك على\Ln{15} ما وصفنا زدنا على\PrNote{1}{75}{Deest in cod.} موضع القمر الاوسط في اصل الحساب \Over{يح} دقيقة واخذنا حِصّة كلّ جزء من اجزاء البروج من مقدار اختلاف الايّام بلياليها فاثبتناه في جداول مطالع الفلك المستقيم في الجدول الذي يتلو المطالع في كلّ بُرْج فاذا اخذنا ما بإِزاءِ جزء الشمس الحقيقيّ من ذلك فعُرِف مقداره من الساعة المعتدلة فنُقِصَ مِن الايّام المختلفة كان الذي يبقى هو الايّام الوسطى التي تُسْتَخْرَج بها الحركات من الجداول واذا زِيدَ على الايّام الوسطى كان الذي يجتمع منها هو الايّام المختلفة الموجودة بالقياس.\Ln{20}

\ArHead{الباب الموفي ثلثين\FoOnly{f. 50r.}}{30}{في صفة افلاك القمر واختلاف حركاته وزيادة ضَوْئه ونُقْصَانه وعِلَل الكُسُوفين وابعاد النَيِّرين عن مركز الارض واقطارهما وعِظْم اجرامهما اذا قِيسَا الى الارض.\PrNote{1}{76}{Supplevi ex coniectura. In codice tantum pars superior litterarum \AR{ال الا} legitur.}\Ln{5}\Ar{76}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\105\86\110\86\101\86\112 \86\053\86\104\86\053\86\112\86\106. \86\101\86\112 \86\065\86\101\86\051 \86\047\86\101\86\104\86\047\86\103 \86\047\86\104\86\102\86\105\86\061 \86\110\86\047\86\056\86\052\86\104\86\047\86\101 \86\055\86\061\86\103\86\047\86\052\86\107 \86\110\86\062\86\112\86\047\86\057\86\051 \86\066\86\116\86\110\86\122\86\046\86\107 \86\110\86\106\86\117\86\102\86\122\86\065\86\116\86\047\86\106\86\107 \86\110\86\071\86\120\86\104\86\116\86\104 \86\047\86\104\86\103\86\117\86\063\86\117\86\110\86\101\86\112\86\106 \86\110\86\047\86\050\86\071\86\047\86\057 \86\047\86\104\86\106\86\116\86\112\86\120\86\121\86\061\86\112\86\106 \86\071\86\106 \86\105\86\061\86\103\86\062 \86\047\86\104\86\047\86\061\86\066 \86\110\86\047\86\102\86\067\86\047\86\061\86\107\86\105\86\047 \86\110\86\071\86\120\86\070\86\122\86\105 \86\047\86\054\86\061\86\047\86\105\86\107\86\105\86\047 \86\047\86\060\86\047 \86\102\86\120\86\112\86\063\86\116\86\047 \86\047\86\104\86\111 \86\047\86\104\86\047\86\061\86\066.}{\AR{الباب} 30}

قال إِنَّ القمر لمَّا افتُقِدَتْ حركاته وُجِدَ له اختلافان احدهما مُفْرَد بذاته يظهَر فيه على انفراده عند اوقات الاجتماعات والمقابَلات الشمسيّة فقط التي تكون بمسير الشمس والقمر الاوسط بحسب موضع القمر من فلك تدويره. والاختلاف الثاني يظهَر من قِبَل ابعاده عن الشمس فيتركّب مع الاختلاف الاوّل فيصيران مَعًا ويُحاط بمعرفة ذلك بالبُرْهان بالخطوط المِساحيّة وذلك بأَنْ يُتوهَّم انّ\Ln{10} للقمر اربعة افلاك احدها ممثَّل بفلك البروج معتدِل تحته يتحرّك بحركته لا يَزيغ عنه ومركزه مركز فلك البروج والفلك الثاني مائل عنه الى جهة الشَّمال والجَنوب وسَعَته مثل سعة هذا الفلك الممثَّل بفلك البروج ومركزهما واحد واكثر مَيْله الى كلّ جهة خمسة اجزاء بالتقريب وهو مقدار بُعْد القمر عن نِطاق البروج في العَرْض. وحركة هذا الفلك المائل الى خِلاف توالي البروج في اليوم قريبة من ثلث دقائق وهي حركة العَقْدَيْن\PrNote{2}{76}{Cod. \AR{العقدتين}} اللّذان\PrNote{3}{76}{Cod. \AR{الذى}} يسمَّى احدهما الرَّأْسَ ومنه مجاز القمر في العرض الى ناحية الشَّمال ويسمَّى\Ln{15} الآخر الذَّنَبَ ومنه مجاز القمر الى ناحية الجَنوب وهذان العَقْدان هما موضع تقاطُع الفلك المائل والفلك الممثَّل بفلك البروج. وفي داخل هذا الفلك المائل فلك ثالث مركزه خارج عن مركزَيِ الفلكين يتعلَّق بالفلك المائل ويلاصقه على نقطة هي ارفع موضع منه وتسمَّى تلك النقطة البُعْد الأَبْعَد من الارض ويتحرّك في باطن الفلك المائل الى خِلاف توالي البروج في اليوم قريبًا من احدى عَشَرَ جزءًا واثنتيْ عَشْرَةَ دقيقةً \Fo{f. 50v.}وفلك رابع يسمَّى فلك التَّدْوِير الخاصّ للقمر ومركزه على دائرة الفلك الخارج ويتحرّك\Ln{20} هذا المركز على دائرة الفلك الخارج الى جهة توالي البروج قريبًا من اربعة وعشرين جزءًا وثلث وعشرين دقيقة ويبتدئ في الحركة من نقطة البعد الابعد من الفلك الخارج المفروضة مع موضع \Ar{77}الشمس الاوسط ولذلك يقَعُ مركز فلك التدوير على نقطة البعد الابعد مَرَّتَيْن في الشَّهْر القمريّ عند الاجتماع الاوسط مرّةً وعند المقابلة أُخْرَى والقمر يتحرّك على دائرة فلك التدوير في اليوم قريبًا من ثلث عشرة درجة واربع دقائق ويبتدئ من نقطة البعد الابعد التي تُرَى على مركز الفلك الخارج الى خِلاف تَوَالي البروج في فلك التدوير. واذ كان مركز فلك التدوير يَقَع على دائرة الفلك المائل في هذين الوقتين كما ذكرنا فليس شيء يمنَع على هذه الجهة ان يكون مركز فلك التدوير يتحرّك على دائرة الفلك\Ln{5} المائل في اليوم ثلث عشرة درجة واربع عشرة دقيقة بالتقريب وهذه هي حركته في العرض وترُدّه العُقْدة التي في\PrNote{1}{77}{Cod. \AR{من}} تقاطُع الفلكين الى خلاف توالي البروج الثلث دقائق التي ذكرنا انّها حركة الفلك المائل فتبقى حركته في الطول الى توالي البروج في اليوم ثلث عشرة درجة واحدى عشرة دقيقة بالتقريب وتكون حركة القمر في فلك التدوير هي الحركة الأُولَى المذكورة وبَيِّنٌ هو ممّا قد وصَفنا انّه لا يقَع في حركة القمر من قِبَل الفلك الخارج المركز عند هذين الوقتين شيء اذ كان القمر لا يبعَد\Ln{10} فيهما عن موضع الشمس الاوسط او مقابلته ولذلك لا يُخالِط الاختلافَ المُفْرَدَ شيْءٌ من الثاني حينئذ حتّى يبعَدَ القمر عن الشمس ففي تلك الأبعاد يتركَّب معه الاختلاف الثاني الذي من قِبَل الفلك الخارج بحَسَب أبعاده عن الشمس. \Fo{f. 51r.}﴿ وهذه صورة افلاك القمر الاربعة فبمَثَل\PrNote{2}{77}{Cod. \AR{فتمثل}} رُسُومها يظهَر لك البُرْهانُ ﴾.

\ArFig{\begin{tikzpicture}\draw[line width=1.41pt] (107.64pt,118.39pt) circle[radius=97.13pt];
\draw[line width=1.33pt] (107.48pt,137.62pt) circle[radius=77.67pt];
\draw[line width=1.31pt] (107.88pt,215.33pt) circle[radius=22.66pt];
\draw[line width=1.23pt] (50.56pt,84.92pt) circle[radius=23.26pt];
\draw[line width=1.21pt] (107.57pt,60.23pt) circle[radius=22.48pt];
\draw[line width=1.41pt, dash pattern=on 3.55pt off 0.46pt] (107.59pt,137.10pt) circle[radius=97.08pt];
\draw[line width=1.20pt] (107.97pt,237.99pt) -- (107.33pt,21.26pt);
\draw[line width=1.23pt] (107.62pt,117.74pt) -- (82.07pt,228.17pt);
\draw[line width=1.29pt] (107.67pt,136.04pt) -- (115.72pt,123.45pt);
\draw[line width=1.04pt] (115.72pt,123.45pt) -- (107.62pt,119.05pt);
\draw[line width=1.24pt] (107.67pt,137.43pt) -- (50.05pt,84.20pt);
\draw[line width=1.25pt] (107.62pt,118.63pt) -- (30.79pt,72.67pt);
\draw[line width=1.26pt] (107.62pt,118.49pt) -- (46.49pt,42.92pt);
\draw[line width=1.26pt] (107.62pt,118.86pt) -- (80.35pt,52.34pt);
\draw[line width=1.14pt] (107.45pt,60.49pt) -- (87.56pt,70.47pt);
\draw[line width=1.15pt] (107.90pt,214.90pt) -- (86.42pt,209.35pt);
\draw[line width=1.06pt] (50.82pt,84.65pt) -- (68.95pt,70.69pt);
\draw[line width=1.15pt, dash pattern=on 3.03pt off 0.70pt] (27.91pt,79.63pt) -- (107.56pt,99.44pt);
\node[inner sep=0pt] at (104.46pt,222.00pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (81.96pt,201.66pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (116.82pt,184.44pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (112.86pt,141.78pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (0.00pt,125.58pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (212.52pt,130.74pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (122.52pt,125.70pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (112.20pt,115.08pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (68.34pt,112.86pt) {\normalsize \ArLab{ض}};
\node[inner sep=0pt] at (24.84pt,83.66pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (50.24pt,76.26pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (28.24pt,69.31pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (81.72pt,74.28pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (114.36pt,73.02pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (68.59pt,61.16pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (99.84pt,54.16pt) {\normalsize \ArLab{ف}};
\node[inner sep=0pt] at (41.58pt,38.04pt) {\normalsize \ArLab{ن}};
\node[inner sep=0pt] at (115.68pt,34.50pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt] at (108.84pt,0.00pt) {\normalsize \ArLab{ج}};\end{tikzpicture}}

قال رسَمْتُ دائرةً للفلك الممثَّل بفلك\Ln{15} البروج عليها \Over{ا ب ج د} وعلى مركزها \Over{ه} ورسمت دائرة للفلك المائل عليها \Over{ا ب ج د} ايضًا وليكن مركزها نقطة \Over{ه} ايضًا وكذلك تقَع في الكُرِيّ الذي يدور على قُطْبَيْه ونُخْرِج قُطْر \Over{ا س} ونرسُم عليه \Fo{f. 51v.}مركز الفلك الخارج على نقطة\Ln{20} \Over{ز} فيما بين مركز الفلكين وعلامة \Over{ا} ونُدير على مركز \Over{ز} دائرة لفلك الخارج المركز عليها \Over{ا م ف} مخطوطة ببُعْد \Over{ا ز} ونفرِض قوس \Over{ا م} \Ar{78}حركة مركز فلك التدوير من نقطة \Over{ا} التي هي نقطة البعد الابعد وموضع الشمس الى نقطة \Over{م} كَمْ شِئْنا ونتّخِذ نقطة \Over{م}\PrNote{1}{78}{Deest in cod.} مركزًا لفلك التدوير ونُدير عليه دائرةً لفلك التدوير عليها \Over{ح ط ض ك}\PrNote{2}{78}{Aliquid fortasse excidit in archetypo ex quo orti sunt codex noster et Platonis versio.} ونُخْرِج خطَّيْ \Over{ه م ط} و\Over{ز م ح} فتكون نقطة \Over{ط} من فلك التدوير موضع البُعْد الابعد الذي يُرَى من مركز نقطة \Over{ه} التي هي مركز الارض ومركز فلك البروج وتكون \Over{ح} موضع البعد الابعد الحَقّيّ التي تُرَى من مركز \Over{ز} اعني من مركز الفلك الخارج فبين انّ قوس \Over{ط ح} اختلاف حركة القمر في مسيره الخاصّ له في فلك التدوير\Ln{5} وهو الاختلاف المرسوم في الجدول الثالث من جداول تعديل القمر ونفرِض حركة القمر في فلك التدوير من نقطة \Over{ح} الى نقطة \Over{ط} ثمّ الى \Over{ض} ونجعَل موضعه الذي انتهى اليه من فلك التدوير علامة \Over{ك} ونُخرِج خطّ \Over{ه ك ن}\PrNote{3}{78}{Cod. \AR{ك ن}} يماسّ فلك التدوير ونُخْرِج خطّ \Over{م ك} وهو نصف قُطْر فلك التدوير المنحرِف ببُعْد مركز فلك التدوير المنحرِف عن نقطة \Over{ا} من الفلك الخارج ولأنّ القمر في الخطّ المُماسّ لفلك التدوير يكون نصف قطر فلك التدوير هو الاختلاف المُفْرَد كلّه مع ما يتركَّب معه من الاختلاف\Ln{10} الثاني بحَسَب بعد القمر عن الشمس الذي هو نقطة \Over{ا} وبَيِّنٌ هو في هذا الشَّكْل أنّ القمر اذا كان في النصف الاوّل من فلك التدوير الذي عليه \Over{ح ط ض} إِنّ موضعه الحقيقيّ من فلك البروج الذي يُرَى على مركز \Over{ه} اقلّ من موضعه الاوسط في الطول وهو موضع مركز فلك التدوير ولذلك يُنْقَص التعديل من وَسَط القمر \Fo{f. 52r.}اذا كانت الحاصّة اقلَّ من ثمانين ومائة درجة. واذا كان في النصف الثاني الذي عليه \Over{ض ك ح} كان موضعه الحَقّيّ اكثرَ من موضعه الاوسط في فلك البروج ولذلك اذا كانت\Ln{15} حاصَّته اكثرَ من نصف الدَّوْر يُزَاد التعديل على الوَسَط من القمر ان شاء اللّٰه. وامّا التعديل المُفْرَد الذي يظهَر في اوقات الاجتماعات والمقابلات المرسوم في كتابنا هذا في الجَدْوَل الثاني من جداول التعديل فقد بَيَّنَّا مَأْخَذ حِسابه على الجهة التي عمِلنا بها في حساب تعديل الشمس وتجزِئته في الجداول. واكثر ما يبلُغ اختلافُ القمر المُفْرَد هذا الذي ذكرنا هو\PrNote{4}{78}{Cod. \AR{وهو}} خمسة اجزاء ودقيقة واحدة ووَتَره المنصَّف الذي هو عند ذلك نِصْف قُطْر فلك التدوير خمسة اجزاء ورُبْع جُزْء بالتقريب وذلك هو\Ln{20} نِسْبة الستّين التي هي نصف القطر الى الخمسة الاجزاء والرُّبْع\PrNote{5}{78}{Cod. sine articulo.} وهو الذي ذكره بطلميوس وبيَّنه بالكسوفات القمريّة التي يَجِب فيها ضَرورةً ان يكون موضع القمر الحَقّيّ مُقابِلَ موضع الشمس الحَقّيّ \Ar{79}الذي يُرَى فيه من فلك البروج فيكون عند ذلك ما بين موضع القمر بمَسِيره الاوسط وبين الجزء المقابل لجزء الشمس الحقيقيّ هو اختلاف حركة القمر المُفْرَد بحَسَب موضع القمر من فلك التدوير ويصير لذلك جميع هذا الاختلاف المفرد معلومًا. وقد رصَدْنا نحن ايضًا كُسوفات قمريّة كثيرة وقَفْنا على حقيقة اوقاتها واوساطها فوجَدْنا مِقدار هذا الاختلاف المُفْرَد على ما وصَفْنا\PrNote{1}{79}{Cod. \AR{رصدنا}}. وامّا الاختلاف الثاني الموجود ببُعْد القمر عن الشمس فانّ اكثر ما وجدوه يبلُغ قريبًا من جُزْءَيْن وثُلْثَيْ جزء. واذا\Ln{5} تركَّبَ مع الخمسة الاجزاء والدقيقة التي للمُفْرَد كان جميع الاختلافَيْن قريبًا من سبعة اجزاء واربعين دقيقة. ويتهيّأُ ذلك اذا كان مركز فلك التدوير على نقطة \Over{ف}\PrNote{2}{79}{Ex iis quae Plato habet, excidisse patet: \AR{التي هي نقطة البعد الاقرب من الفلك الخارج المركز}} \Fo{f. 52v.}اذا كانت في البعد عن نقطة \Over{ا} مقدار نصف\PrNote{3}{79}{Deest in codice.} الفلك فيكون نصف قُطْر فلك التدوير المُنْحَرِف قريبًا من ثمانية اجزاء وهو الوَتَر المنصَّف للسبعة الاجزاء والثُّلْثَيْ جزء. ويتبيَّن بما وصَفْنا انّ خطّ \Over{ه ز} الذي بين المركزين يكون عشرة اجزاء وتسع عشرة دقيقة وبُرْهان ذلك كما أَصِف نُدير ايضًا على نقطة \Over{ا} التي هي البعد الابعد في الفلك الخارج\Ln{10} دائرةً لفلك التدوير عليها \Over{ط ح} ونُخْرِج خطّ \Over{ه ط} مُمَاسًّا لفلك التدوير ونُخْرِج خطّ \Over{ا ط} فمن أجْل انّ القمر في الخطّ المماسّ يستكمل الاختلاف كلّه المُفْرَد الذي قد ظهَر انّه \Over{ه} \Over{ا} بالمقدار الذي به تكون الاربع الزوايا\PrNote{4}{79}{Cod. sine articulo.} القائمة \Over{شس} ووَتَرها المنصَّف \Over{ه يه}\PrNote{5}{79}{Cod. \AR{ه كه}} بالمقدار الذي به يكون نِصْف القُطْر ستّين جزءًا وهو نصف قطر الفلك الممثَّل المائل في هذا الشَّكْل وايضًا نجعَل مركز فلك التدوير علامة \Over{ف} التي هي نقطة البعد الاقرب من الفلك الخارج وندير عليه دائرةً لفلك التدوير عليها \Over{ط ح} ايضًا ونُخْرِج خطّ\Ln{15} \Over{ه ط} مُمَاسًّا لفلك التدوير وخطّ \Over{ف ط} فلأنّ القمر في الخطّ المماسّ اعني موضع \Over{ط} يستكمل جميع الاختلافَيْن الذي هو \Over{ز} \Over{م} ووترها المنصَّف \Over{ح} بالتقريب بالمقدار الذي به تكون الاربع الزوايا\PrNote{6}{79}{Cod. sine ar- ticulo.} القائمة \Over{شس} ونصف القطر \Over{س} وهو خطّ \Over{ه ا} وخطّ \Over{ف ط} فهو مِثْل خطّ \Over{ا ط} وقد كان تبيّن انّ خطّ \Over{ا ط} خمسة اجزاء ورُبْع بالمقدار الذي به خطّ \Over{ه ا} ستّين جزءًا ولمّا صار مركز فلك التدوير\PrNote{7}{79}{Cod. addit \AR{وتر}} في موضع يتغيّر فيه\PrNote{8}{79}{Cod. \AR{في}} القياس لقُرْبه من نقطة \Over{ه} التي هي مركز الارض وموضع النظر الحقيقيّ فصار فيما يُرَى بالقياس\Ln{20} قريبًا من ثمانية اجزاء بالمقدار الذي به خطّ \Over{ه ا} ستّون فبالمقدار الذي به تكون الثمانية الاجزاء \Fo{f. 53r.}ستّين \Ar{80}جزءًا فبه يكون الخمسة الاجزاء والرُّبْع\PrNote{1}{80}{Cod. sine articulo.} تسعًا وثلثين درجة واثنتين وعشرين دقيقة وذلك هو مقدار خطّ \Over{ه ف} الذي من مركز الارض الى نقطة البعد الاقرب من الفلك الخارج وكذلك ايضًا بالعكْس لهذه النِسْبة بالمقدار الذي به تكون الثمانية الاجزاء خمسةَ اجزاء ورُبْعًا فبه تكون الستّين جزءًا تسعةً وثلثين جزءًا واثنتين وعشرين فإِذ قد وضَح مقدار خطّ \Over{ه ف} بأنّه \Over{لط} جزءًا و\Over{كب} دقيقة فاذا أُضِيفَ الى خطّ \Over{ه ا} الذي هو ستّون بلَغ \Over{صط} \Over{كب} وهو قُطْر الفلك الخارج المركز كلّه فاذا أُخِذَ نصفه كان\Ln{5} نصف قطر الفلك الخارج \Over{مط ما}\PrNote{2}{80}{Ex Platonis versione, excidisse patet \AR{فيكون ما بين المركزين ي يط بالمقدار الذي به يكون خطّ اه ستّين جزءًا}} واذ قد عُرِفَ نصف قطر فلك التدوير بحَسَب انحرافه عن الشمس وعُرِفَ ما بين المركزين ونصف قطر الفلك الخارج فانّ الذي يبقى من تمام ما في ذلك من المعرفة ايضاح حِساب قوس \Over{ط ح} المرسومة في الجَدْوَل الثالث وايضاح ما يتركَّب من التعديل المُفْرَد مع\PrNote{3}{80}{Cod. \AR{من}} الثاني فيما بين البُعْدَيْن على الجهة التي رَسَمْتُ في الجداول وأثْبَتُّ من ذلك في الجَدْوَل الرابع والخامس امّا الذي في الرابع فإِنّه اذا كانت هذه الدرجتَيْن والاربعين الدقيقة ستّين وهي المُثْبَتة في الخامس كم يكون\Ln{10} مقدار ما يتركَّب منها وما نِسْبَتُهُ الى الستّين ومعرفة ذلك كما أَصِف نُخْرِج خطّ \Over{م ه} الى علامة \Over{ل} ونَصِل نقطة \Over{ل} بنقطة \Over{ز} فيصير مثلَّث \Over{م ل ز} متناسب الأَضْلاع معلوم الزوايا ونفرِض قوس \Over{ا م} كما فرَضها بطلميوس في هذا الباب \Over{قك} جزءًا وهي بُعْد القمر المُضْعَف عن الشمس. ولأَنَّا جعَلْنا نِسْبة الاوتار المنصَّفة الى نصف القطر تكون زاوية \Over{ل ه ز}\PrNote{4}{80}{Cod., ut Plato, \AR{ا ه م}} ثلثين جزءًا وزاوية \Over{ز ه ل} لتمام الرُّبْع ستّين جزءًا بالمقدار الذي به تكون الدائرة التي تستدير على مثلَّث \Over{ز ه ل} \Over{شس} جزءًا وايضًا فإِنّ وَتَر زاوية \Over{ل ه ز}\PrNote{5}{80}{Cod. \AR{ا ه م}} \Fo{f. 53v.}تكون\Ln{15} ايضًا ثلثين جزءًا ووتر زاوية \Over{ز ه ل} تكون قريبًا من \Over{نا نح}\PrNote{6}{80}{Cod. \AR{يا يج}} بالمقدار الذي به يكون\PrNote{7}{80}{Deest in codice.} خطّ \Over{ه ز} ستّين وامّا بالمقدار الذي به يكون خطّ \Over{ه ز} \Over{ي} \Over{يط} فبه يكون خطّ \Over{ه ل} قريبًا من \Over{ه} \Over{ي} وخطّ \Over{ز ل} يكون \Over{ط} \Over{يو} واذا كان ايضًا في الشَّكْل خطّ \Over{ه ك ن} مُمَاسًّا لفلك التدوير وموضع القمر من فلك التدوير نقطة \Over{ك} يكون اكثر ما يجتمع من الاختلاف الاوّل مع ما يتركَّب معه من الاختلاف الثاني واذ خطّ \Over{م ك} نصف قُطْر فلك التدوير وخطّ \Over{ز م} نصف قطر الفلك الخارج وبه علِمْتَ هذه الأقدار فمن نسبة \Over{ز م} و\Over{ز ل}\Ln{20} تكون نسبة \Over{ل م} معلومة ولذلك يكون \Over{م ل} كلّه \Over{مح نج} فإِذا أُلْقِيَ منه خطّ \Over{ه ل} الذي قد ظهَر انّه \Over{ه} \Over{ي} \Ar{81}بقي خطّ \Over{ه م} الذي من المركز \Over{مج} \Over{مج} وخطّ \Over{م ك} الذي هو نصف قطر فلك التدوير فقد كان ظهَر انّه \Over{ه يه} ولكن بالمقدار الذي به يكون خطّ \Over{ه م} الذي من المركز ستّين فبه يكون خطّ \Over{ك م} وهو نصف قطر فلك التدوير المنحرِف سبعة اجزاء واثنتيْ عشرة دقيقة بالتقريب والقوس التي عليه قريبة من ستّة\PrNote{1}{81}{Cod. \AR{خمسة}} اجزاء واربع وخمسين دقيقة وذلك هو مقدار قوس \Over{م ك} فإِذا طُرِحَ من ذلك الخمسة الاجزاء والدقيقة التي هي قدر الاختلاف المفرد كلّه بقي الذي يتركَّب معه من الاختلاف الثاني جزءًا وثلثًا\Ln{5} وخمسين دقيقة واذا كانت الدرجتانِ والثُّلْثا درجة بالتقريب ستّين كانت هذه الدرجة والثلث والخمسون\PrNote{2}{81}{Cod. sine articulo.} دقيقة من الستّين \Over{مب لح} وهي المرسومة تحت \Over{قك} في الجدول الرابع وقد حصَلت بنسبة الدقائق الى الجزء الواحد وهي نسبة \Over{\AbjadZero{} مب} \Over{لح} الى ستّين واذا مُدَّت هذه الاثنان والاربعون والثماني والثلثون فجُعِلَتْ ستّين كان الجزء والثلثة والخمسون\PrMark{2} دقيقة حينئذ \Fo{f. 54r.}جزءَيْن وتسعًا وثلثين دقيقة وهي المرسومة في الخامس تحت \Over{قك}. وايضًا نعلَم ما بين البعد الابعد الحقّيّ والبعد الاوسط الذي هو قوس \Over{ط ح} على الرسم\Ln{10} الموضوع بأن نفرِض بُعْد القمر عن الشمس بمسيرها الاوسط المُضْعَف \Over{ص ل} كما جعَله بطلميوس في الشكل الذي انتهت اليه دَلالته على ما ذكرنا لتكون حركة القمر في فلك تدويره من نقطة \Over{ط} \Over{شلج} \Over{يب} ونرسُم هذه الدائرة مِثالًا لذلك.

\ArFig{\begin{tikzpicture}\draw[line width=1.47pt] (95.09pt,91.25pt) circle[radius=71.70pt];
\draw[line width=1.37pt] (28.92pt,62.95pt) circle[radius=23.81pt];
\draw[line width=1.32pt] (95.01pt,162.95pt) -- (95.33pt,19.55pt);
\draw[line width=1.43pt] (95.17pt,90.94pt) -- (29.87pt,62.66pt);
\draw[line width=1.34pt] (102.65pt,74.84pt) -- (5.48pt,58.77pt);
\draw[line width=1.33pt] (5.20pt,64.98pt) -- (95.25pt,56.52pt);
\draw[line width=1.30pt] (95.17pt,89.78pt) -- (102.65pt,74.84pt);
\draw[line width=1.12pt] (89.10pt,72.60pt) -- (95.25pt,57.48pt);
\draw[line width=1.34pt] (29.49pt,62.69pt) -- (14.07pt,44.34pt);
\node[inner sep=0pt] at (94.62pt,178.80pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (100.44pt,93.48pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (108.54pt,79.44pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (87.84pt,76.83pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt] at (99.12pt,70.68pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (89.46pt,49.80pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (28.26pt,55.08pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (0.00pt,72.42pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (1.08pt,52.44pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (12.36pt,35.94pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (96.66pt,0.00pt) {\normalsize \ArLab{ج}};\end{tikzpicture}}

قال هذه دائرة الفلك الخارج عليها \Over{ا ب ج} على مركز \Over{د}\PrNote{3}{81}{Cod. \AR{ه}} وقُطْر \Over{ا ج} وعليه يقَع مركز فلك البروج في موضع علامة\Ln{15} \Over{ه}\PrNote{4}{81}{Cod. \AR{د}} والدائرة على نقطة \Over{ب} هي المسمَّاة بفلك التدوير عليها \Over{م ح ط} ونُخْرِج خطّ \Over{ب م} وخطّ \Over{ه ب ح} ونَصِل خطّ \Over{ب ه} بنقطة \Over{ك} ونَصِل نقطة \Over{ك} بنقطة \Over{د} فتكون زاوية \Over{ك د ه} من المثلَّث النصف الجزء الزائد على \Over{ص} وقوس \Over{ه ك} نصف جزء بالمقدار الذي به تكون الدائرة المستديرة\Ln{20} على مثلَّث \Over{د ك ه} \Over{شس} جزءًا ووَتَرها المنصَّف \Over{\AbjadZero{} لا كه} بالمقدار الذي به يكون خطّ \Over{ه د} الذي هو نصف القطر ستّين وتبقى زاوية \Over{ك ه د} \Fo{f. 54v.}\Over{فط ل} وقوس \Over{ك د} لذلك \Ar{82}\Over{فط ل} ووترها المنصَّف قريبًا من ستّين ولكن بالمقدار الذي به كان خطّ \Over{د ه} الذي بين المركزين \Over{ي يط} فبه يكون خطّ \Over{ه ك} قريبًا من خمس دقائق وخطّ \Over{ك د} قريبًا من \Over{ي يط} وايضًا لاختلاف المراكز فيما وصَفْنا نجعَل خطّ \Over{ه ز} مثل \Over{د ه} وخطّ \Over{ه س} مثل \Over{ه ك} وخطّ \Over{س ز} مثل خطّ \Over{د ك} فخطّ \Over{د ب} الذي من مركز الفلك الخارج الى دائرته فقد بان انّه \Over{مط ما} بالمقدار الذي به يكون خطّ \Over{م ب} الذي هو نصف قطر فلك التدوير \Over{ه يه} ولِمَا وَصَفْنا يكون خطّ \Over{ب ك} كلّه \Over{مح لو} واذا أُنْقِصَ منه \Over{ه ك} الذي قد بان انّه\Ln{5} خمس دقائق بقي خطّ \Over{ه ب} بذلك المقدار \Over{مح لا} ولأنّ خطّ \Over{ه س} ايضًا خمس دقائق يبقى خطّ \Over{س ب} بذلك المقدار \Over{مح كو} ومن نسبة \Over{س ز} و\Over{س ب} تعرِف نسبةَ خطّ \Over{ب ز} ويكون لذلك \Over{مط لا} بالتقريب بالمقدار الذي به كان خطّ \Over{س ز} قريبًا من \Over{ي يط} واذا مُدّ خطّ \Over{ب ز} فجُعِلَ ستّين فبه يكون خطّ \Over{س ز} قريبًا من \Over{يب لب} والقوس التي عليه قريبًا من \Over{يب ا} بالمقدار الذي به تكون الزاوية الواحدة القائمة \Over{ص} وذلك هو مقدار قوس \Over{ط ح} ولذلك تكون حركة القمر الحقيقيّة في فلك التدوير التي تُرَى على مركز الفلك وهي\Ln{10} من نقطة \Over{ح} ثلثمائة وخمسة واربعين جزءًا وثلث عشرة دقيقة ولذلك اذا كان البعد المُضْعَف اقلَّ من \Over{قف} زِيدَتْ قوس \Over{ط ح} على حاصّة القمر التي تحصُل بالجَدْوَل واذا كانت اكثر من \Over{قف} نُقِصت قوس \Over{ط ح} من تلك الحاصّة. وذلك انّ مركز فلك التدوير \Fo{f. 55r.}يكون بدئًّا فيما بين نقطة\PrNote{1}{82}{Deest in cod.} \Over{ا} من الفلك الخارج الى نقطة \Over{ف} ممّا يَلي \Over{م} ثمّ ينتقِل الى نصفه الآخر الذي فيما بين \Over{ف} الى \Over{ا} من ناحية \Over{د} وهذه الاجزاء الاثنا عشر والدقيقة الواحدة هي المرسومة في الجَدْوَل الثالث تحت التسعين جزءًا والنصف\PrNote{2}{82}{Cod. sine articulo.}.\Ln{15} ﴿ قال ﴾ فامّا حركة القمر في الطول فإِنّا نَجِدُها على ما بقي في كتاب بطلميوس بَعْدَ ان نُزيد عليها ما كُنّا استدركنا في حركة الشمس وكذلك اثبتناها في الجداول وكذلك حركته في الاختلاف هي الحركة الموضوعة في كتاب بطلميوس لحاصّة القمر لا زيادةَ عليها ولا نُقْصانَ منها. وامّا حركته في العرض فإِنّا وجَدْناها تزيد في كتاب بطلميوس مقدار \Over{كز} دقيقة فجزَّأْنا هذه الدقائق على ما وقَع بَيْنَنا وبينه من الزمان ونقَصْناها من حركة العرض واثبتنا ما حصَل منها بَعْدُ في الجداول واستغنَيْنا عن\Ln{20} وَضْع جداول البُعْد ما بين الشمس والقمر المُضْعَف لمعرفتنا بمقدار ما يقَع بين الشمس والقمر بمسيرهما الاوسط في كلّ وقت نُريد فإِذا اضعفنا ذلك كان هو الذي نستعمله بَدَلًا من الذي يحصُل من الجداول \Ar{83}بغير زيادة ولا نقصان كذلك وجَدْنا عرض القمر ينتهي الى مقدار خمسة اجزاء بالتقريب وهو المرسوم في الجَدْوَل السابع من جداول التعديل فأَثبتناه على هَيْئَته غيْرَ انَّ حِصَّته\PrNote{1}{83}{Cod. \AR{حاصته}} تَزيد في زَماننا وزمانه مقدار نصف وربع جزء فنقَصْنا ذلك من مسيره الخاصّ له وبَقِيَ ما تَجِدُه هنالك إِن شاء اللّٰه تعالى. ﴿ واما عِلَّة الكُسُوف القمريّ ﴾ فهي أنّ الشمس اعظم من الارض والارض اعظم من القمر وشُعَاع الشمس يخرُج مع جوانب الارض حتّى ينتهي في الهواء من الجانب الآخر على شَكْل جُمْجُمَة\PrNote{2}{83}{Lectio incerta.} الصَّنَوْبَرَة ولذلك سُمِّيَ\Ln{5} ظِلّ الارض الصَّنَوْبَريّ وتكون نهايته فوق فلك عُطارِدَ فإِذا كان مَجاز القمر على احدى عُقْدَتَيْ فلكه في اوقات مُقابَلته الشمس صار مركزه في\PrNote{3}{83}{Deest in codice, qui antea \AR{مركز} habet.} فلك البروج \Fo{f. 55v.}فوقع على نِطاق البروج وسامَتَ الشمس على قُطْر الفلك ولم يكن له عرض يميل به عن الشمس وقصَد سَمْتَها فتَحُول الارض بين القمر وبين الشمس وتستُره عنها فيقَع في ظلّ الارض الصَّنَوْبَريّ المذكور ويُظْلِم نورُهُ وينكسِف بقَدْر ما توافق طريقته في البعد والقُرْب من نِطاق البروج الذي هو وَسَط الظِلّ وإِن لم يكن له عرض بَتَّةً وكان في نفس\Ln{10} العَقْد كان مجازه في وسط الكُسُوف على خطّ وسط الظلّ فيكون كُسوفه عند ذلك اتمّ ما يكون من الكسوفات واطولها مُدَّةً في المَكْث ولذلك صار كَمَال الضَّوْء في القمر معدومًا وذلك انّه إِنّما يستحقّ جميع الضوء حين يقَع الشمس على نصف دائرته التي يُوَاجِهُها ولا يتهيّأُ ذلك إِلّا اذا كان على قُطْر الشمس حَيْثُ يكون بينه وبينها نصف الفلك ولا يتمكَّن من ذلك إِلّا وهو تحت الظُّلَم في وَسَط الكسوف فإِن مال عن طريقة الشمس في العرض الى جهة الشَّمال او الى الجَنوب فإِنّه لا يقَع بينه\Ln{15} وبينها الّا اقلُّ من نصف دائرة الفلك ولا تكون مُقابَلته الشمس على قطر قائم ولذلك اذا قابَلَ الشمس وهو مائل عن طريقتها في العرض كان كُسوفه بحَسَب ما يوافق مقادير عرضه الى ان ينتهِيَ في العرض الى اكثر ما يُمْكِن ان تُماسّ دائرته دائرة الظلّ فيبِين بما قد ذكرنا انّه لا يُمْكِن ان ينكسف شيء من الكواكب عند مُقابَلتها الشمس لأنّ الظلَّ لا يَصِل الى مراكزها وعُطارِدُ فليس يبعَد عن الشمس بُعْدَ المقابلة فيقع في الظلّ عند ذلك ولكن القمر قد يكسِف سائر الكواكب ويستُرها عن الابصار اذا\Ln{20} وافقت طريقته المَرْئيَّة في الطول والعرض وذلك انّه عند ذلك يقع في الخطّ الذي يخرج عن البصر الى الكوكب المقصود. وقد تكسِف الكواكب بعضها بعضًا اذا مرّ السُّفْلَى منها تحت ما فوقه من \Ar{84}الكواكب فصار على مَجْرَاه \Fo{f. 56r.}في الطول والعرض. ولو كانت الشمس مثل الارض لكان عرض الظلّ من أَسْفَلِه الى أعْلَاهُ بمقدار واحد ولم يكن له في الهواء نهاية بَلْ كان متصاعِدًا بلا نهاية فكان كُسوف القمر لذلك في أعْلَى فلك تدويره او اسفله بمقدار واحد وكان يبطُؤ في الكُسوف اكثر من إِبْطائه الموجود ولكانت الكواكب\PrNote{1}{84}{Fortasse excidit \AR{العُلْيَا}.} كلّها تنكسف عند مقابلتها الشمس. ولو كانت الشمس اصغرَ من الارض لكان اعلى الظلّ اعرض من اسفله ولكن متصاعدًا في السماء بلا نهاية وكلَّما ارتفع عرض الظلّ فكان\Ln{5} القمر والكواكب تنكسف وتبطُؤ في الكسوف أيّامًا مختلفة بحَسَب مسيرها من مسير الشمس. ﴿ وامّا الشمس فإِنّ عِلّة كُسوفها ﴾ القمر وذلك انّه اذا وافق في اوقات الاجتماعات ان يُرَى مركزه على نِطاق البروج حال بين ابصار الناظرين الى الشمس وبين الشمس لوقوعه في الخطّ الذي يخرُج من البَصَر الى الشمس اذ كان هو اقرب منها الى الارض وكذلك الشيء الصغير لا يَزَال يُرَى دائمًا ابدًا ويستر الشيء الكبير اذا كان اقرب الى الابصار منه. وعلى قدر ما يتّفق عرض القمر في الرُّؤْية تكون اقدار\Ln{10} الكسوف الى ان ينتهِيَ الى الغاية التي لا يُمْكِن ان يستُر دائرته شيئًا من دائرة الشمس ولذلك صار كسوف الشمس مختَلِف الاقدار في المواضع المختلفة العرضَ وكسوف القمر في جميع المواضع يُرَى مقدارًا واحدًا. ﴿ وامّا أبعاد الشمس ﴾ والقمر واقطارهما وعظم أجرامهما في قياسهما الى الارض فإِنّ بطلميوس قدّم لمعرفة ذلك كسوفين قمريَّيْن جعَل القياس عليهما واجراه على انّ القمر يستُر الشمس كلّها عن الابصار اذا كان في بعده الابعد عن الارض في اوقات الاجتماعات وكان يُرَى على نطاق\Ln{15} البروج ولم يجعَل لقُطْر الشمس في بُعْدها وقُرْبها من الارض اختلافًا محسوسًا مع القمر بل جعَل معه بمقدار واحد \Fo{f. 56v.}ولم يذكُر في كتابه شيئًا من أَرصاد الكسوفات الشمسيّة ولم يستعملها ولَسْنَا نُحيط عِلْمًا بما صنَعه من ذلك ولكنّا لم نَرَ في ما رصَدْنا من اقدار الكسوفات الشمسيّة ما يُوجب ان تطبَق دائرة القمر دائرة الشمس وتستُرها عن الابصار على هذه النِسْبة المذكورة بل وجدنا مع ذلك ايضًا لقطر الشمس تغييرًا ظاهرًا بَيِّنًا مع القمر فيما بين بعده الابعد والاقرب على حساب ما يُوجِبه القياس البُرهانيّ\Ln{20} وإِن كان في ذاتها هو قليل غير محسوس ﴿ ونجعَل ﴾ بُرْهاننا على ما وصفنا كسوفَيْن شمسيَّيْن من الكسوفات المشهورة التي رصدناها في زماننا كانت الشمس والقمر في احدهما في ناحية بعدهما الابعد \Ar{85}وكانت الشمس في الثاني في ناحية بعدها الاقرب والقمر قريبا من بعده الاوسط وكان وسط الكسوف الاوّل على ما وجدناه بالرصد في سنة الف ومائتين واثنين لذي القَرْنَيْن التي هي سنة \Over{ا ريد} من مَمَات الاسكندر من بَعْدِ انتصاف النهار في اليوم الثامن من آب بمدينة الرَّقَّة مِقْدار ساعة زمانيّة وانكسف من الشمس اكثر من ثُلْثَيْها في المَنْظَر وكانت الشمس بحِسَابنا في وقت الاجتماع امّا بمسيرها الاوسط ففي \Over{ك ند} من الأَسَد وامّا بالمسير الحَقّيّ ففي \Over{يط يد} منه وكان القمر بمسيره الاوسط في \Over{يز ز}\PrNote{1}{85}{Cod. \AR{يد ز}} من الأَسَد\Ln{5} وبالحقيقة بالٱضطِرار مع جزء الشمس ولذلك كان مسيره الخاصّ في فلك التدوير من موضع البعد الابعد الحقّيّ \Over{شلج يز}\PrNote{2}{85}{Cod. \AR{شلب نز}} وكانت حركته الوُسْطَى في العرض \Over{قعد} \Over{مج} وبالحقيقة \Over{قعو نا} وكان الاجتماع المَرْئِيّ الذي هو وَسَط الكسوف بعد وقت الاجتماع الحَقّيّ بقريب من ثُمْن ساعة ولذلك صارت حركته في العرض لوسط الكسوف \Over{قعو نه} وصار عرضه المَرْئِيّ في ناحية الجَنوب مقدار ستّ دقائق وكان عرضه الحقيقيّ \Fo{f. 57r.}في الشمال قريبًا من ستّ عشرة دقيقة وكان يَجِب على حِساب بطلميوس وعلى تلك النسبة\Ln{10} أنْ يكون مقدار ما ينكسف من الشمس اكثرَ من النصف والربع وأن يكون وسط الكسوف قبل الوقت الذي وقع بالقياس بقريب من ساعة. وإِنّ وَسَط الكُسوف الثاني على ما وجدناه بالرَّصْد بمدينة أَنْطَاكِيَة في سنة الف ومائتين واثنتَيْ عشرة سنة من سِنِي ذي القَرْنَيْن التي هي \Over{ا ركد} من ممات الاسكندر قبل انتصاف النهار من اليوم الثالث والعشرين من كانون الثاني بقريب من ثلث ساعات وثُلْثَيْ ساعة معتدِلة وكان مقدار ما انكسف من الشمس اكثرَ من النصف في الرُّؤْية بقليل وكان\Ln{15} وَسَط الكسوف بالرَّقَّة على ما أُخِذَ لنا وقته قبل انتصاف النهار بثلث ساعات واقلّ من نصف ساعة مُعْتَدِلة وكان ما انكسف من الشمس اقلَّ من ثُلْثَيْها في المَنْظَر وكان موضع الشمس الاوسط بحِسابنا في وقت الاجتماع الحَقّيّ \Over{ز ط} من الدَّلْو وبالحقيقة \Over{ح له} منه وكان القمر بمسيره الاوسط في \Over{يب مط} من الدَّلْو وبالحقيقة بالاضطرار مع جزء الشمس ولذلك كان مسيره في الاختلاف من نقطة البعد الحقّيّ في فلك التدوير \Over{قكو لز}\PrNote{3}{85}{Cod. \AR{لب}} وحركته الوُسْطَى في العرض \Over{قع كه} وبالحقيقة \Over{قسط يا}\PrNote{4}{85}{Cod. \AR{قضط يا} (\AR{ض} error pro \AR{ص}, quae apud Maghrebinos significat 60).} وكان وسط الكسوف\Ln{20} في الرُّؤْية قَبْل وقت الاجتماع بقريب من نصف وثلْث ساعة معتدلة وعرضه المَرْئِيّ قريبًا من عشر دقائق وكان عرضه الحَقّيّ قريبًا من درجة الّا دقيقة الّا أنّ حركته في العرض كانت في وَسَط \Ar{86}الكسوف \Over{قسح مه}\PrNote{1}{86}{Cod. \AR{قضح مه} (\AR{ض} pro \AR{ص}).} وكان يَجِب على حساب بطلميوس وعلى تلك النِّسَب أن تكون الشمس قد انكسفت كلّها وأن يكون وسط الكسوف متأَخِّرًا عن الوقت الموجود بقريب من ساعتين وهذا خَلَلٌ لا يجوز التساهُل بمِثْله في الحساب بَتَّةً. \Fo{f. 57v.}﴿ ونذكُر ايضًا كسوفيْن قمريّيْن ﴾ من كسوفات زماننا يصلُح القياس عليهما فيما قصَدْنا اليه من هذا النَّوْع كان الكسوف الاوّل منهما في سنة الف ومائة واربعة وتسعين من سِنِي ذي القَرْنَيْن التي هي سنة \Over{ا ر و} من مَمَات الإِسْكَنْدَر في اليوم الثالث وعشرين من تَمُّوز\Ln{5} ورصَدْنا وكان وسط الكسوف بمدينة الرَّقَّة من بَعْدِ انتصاف النهار من هذا اليوم بثماني ساعات وشيْءٍ يسيرٍ من ساعات الاعتدال وانكسف من القمر اكثر من نصف وثُلْث قُطْره بشيءٍ يسير وكانت الشمس بحسابنا بمسيرها الاوسط في \Over{ه كا} من الأَسَد وبالحقيقة في \Over{د ب} منه وموضع القمر الاوسط \Over{ح مه} من الدَّلْو وبالحقيقة والاضطرار قُبالةَ جزء الشمس ولذلك حركته في الاختلاف من نقطة البعد الابعد الاوسط في فلك التدوير \Over{قيج} م\PrNote{2}{86}{Fortasse addendum \AR{ح}} وبالحقيقة \Over{قيد ط} وكانت حركته الوسطى في العرض\Ln{10} \Over{قص مط} وبالحقيقة \Over{قفو ه} ولذلك كان عرضه في وقت الاستقبال في الجَنوب قريبًا من \Over{لب} دقيقة وكان يَجِب على حساب بطلميوس أن يكون الذي انكسف من القمر مقدار نصف وثُلْث وثُمْن قُطْره وأن يتقدَّم زمانُ وَسَط الكسوف الزمانَ الذي وجدناه فيه بقريب من نِصْف ورُبْع ساعة معتدلة. ﴿ وكان الكسوف الثاني ﴾ في سنة الف ومائتين واثنتَيْ عشرة من سِنِي ذي القَرْنَيْن التي هي سنة \Over{ا ر كد} من مَمَات الاسكندر ورصدنا نحن فكان وسط الكسوف بمدينة أنْطَاكِيَةَ من بعد انتصاف النهار من اليوم\Ln{15} الثاني من آب بخمس عشرة ساعة وثُلْث ساعة معتدلة بالتقريب وبالرَّقَّة بعد نصف النهار بخمس عشرة ساعة وثُلْث ورُبْع ساعة بالتقريب وهو \Fo{f. 58r.}وقت الاستقبال وانكسف من القمر اقلُّ من قُطْره بشيءٍ يسير وكانت الشمس بحسابنا بالمسير الاوسط في \Over{يد ي} من الأَسَد وبالحقيقة في \Over{يد لو} منه وكان موضع القمر الاوسط في \Over{يط كد} من الدَّلْو وبالحقيقة بالٱضطرار في قُبالة جزء الشمس الحَقّيّ ولذلك كان مسيره في الاختلاف من نقطة البعد الابعد الاوسط في فلك التدوير \Over{قي ز}\PrNote{3}{86}{Cod. \AR{قي د}} وبالحقيقة \Over{قيا ه} وكانت حركته\Ln{20} الوسطى في العرض \Over{قص ي} وبالحقيقة \Over{قفه كا} ولذلك كان عرضه الحقّيّ في وسط الكسوف الذي هو وقت الاستقبال قريبًا من \Over{كح} دقيقة. وكان يجب على حساب بطلميوس وعلى تلك النِّسَب أن يكون \Ar{87}الذي انكسف من القمر نصف وثلْث قطره فقط وأن يتقدّم زمانُ وسط الكسوف الزمانَ الذي وقع بالرَّصْد بقريب من نِصْف وثُلْث ساعة معتدلة. فقد اختلفت اوقات الكسوفات وأقدارها ومواضع النَّيِّرَيْن في سائر ما قد ذكرنا ومثْل ذلك واقلّ منه واكثر وجدنا في كُسُوفات كثيرة شمسيّة وقمريّة رصَدْنا اوقاتها ووقَفْنا على أقدارها واكتفَيْنا بذِكْر هذَيْن الكسوفَيْن القمريَّيْن وكانت فيهما الشمس في ناحية بُعْدها الابعد والقمر فيهما في موضع واحد في البعد وهو في مقدار بعده الاوسط اقلّ منه بجزء\Ln{5} ونصف بالتقريب وعرض القمر فيهما جميعَا في جهة واحدة وكان بين عرضه الاوّل وبين عرضه الثاني \Over{\AbjadZero{} ج ن} واتّفق بين الكسوفَيْن في التفاضُل مقدار جزء من ثمانية ونصف ورُبْع جزء من قطر القمر فإِذا ضُرِبَ ذلك في هذه الدقائق التي بين العَرْضَيْن حصَل قطر القمر كلّه في هذين الكسوفين قريبًا من \Over{\AbjadZero{} لج ل} واذا كانت نسبة قطر الظِلّ الى قطر القمر \Fo{f. 58v.}النسبة التي ذكرها بطلميوس وهي مَرَّتَيْن وثلثة أخماس مِثْل قُطْر القمر كلّه بالتقريب كان نصف قطر الظلّ في موضع مَجاز القمر قريبًا من \Over{\AbjadZero{} مج ل}.\Ln{10} وبالمقدار الذي به تكون الستّة والثلثون الدقيقة والعَشَر الثواني التي يسيرها القمر في اوقات الاجتماعات والاستقبالات في الساعة وهي اعظم مسيره عند تلك الاوقات وتكون\PrNote{1}{87}{Deest in codice.} خمس وثلثون دقيقة وثُلْث دقيقة التي هي مقدار قطر القمر حينئذ فبه تكون الثلثون دقيقة والاثنتا عشرة ثانية التي يسيرها القمر في الساعة في تلك الاوقات وهي اقلّ المسير عند ذلك ويتهيّأُ ذلك اذا كان في بعده الابعد تسعة وعشرين دقيقة ونصفًا بالتقريب وهو قطر القمر حينئذ وامّا بطلميوس فإِنّه عمِل على أنّه \Over{\AbjadZero{} لا ك}\PrNote{2}{87}{Pro \AR{ك} cod. \AR{لج}} واجرى\Ln{15} الحساب على ذلك واستخراج الابعاد والأقطار. واذ قد وَضَح ما أرَدْنا وبانَ قطر القمر بحَسَب مَجازه في كلّ واحد من البعدَيْن وجعلْنا نسبة قطر الظلّ الى قطر القمر تلك النسبة المذكورة فبها يكون نصف قطر الظلّ في ابعد مجاز القمر قريبًا من \Over{\AbjadZero{} لح ل} اذا كانت الشمس في بعدها الابعد واذا كانت الشمس في بعدها الابعد والقمر في بعدها الاقرب كان نصف قطر الظلّ قريبًا من \Over{مو} دقيقة فبَيِّنٌ أنّ نصف قطر الظلّ في مجاز القمر الابعد اقلّ من الذي عمِل عليه بطلميوس بقريب من دقيقتين\Ln{20} وسُدْس لِمَا وقع في قطر القمر على حسابه من الزيادة. وامّا نصف قطر الظلّ في مجاز القرب الاقرب فإِنّه متساوٍ في القدر في الحسابين ويَجِبُ ايضًا أن يكون لنصف قطر الظلّ فيما بين بُعْدَيِ الشمس \Ar{88}الابعد والاقرب اختلافًا يُوجبه بالقياس يكون مقداره قريبًا من خمسين ثانية وذلك أنّه يجب أن يكون نصف قطر الظلّ \Fo{f. 59r.}في قرب الشمس الاقرب اقلّ منه اذا كانت في بعدها الابعد بهذا المقدار. ﴿ وامّا الكسوفات الشمسيّة ﴾ فإِنّ بطلميوس عَمِلَ فيها على ما ذكرنا وجعَل قطر القمر اذا كان في بعده الابعد يوتّر قوسًا من فلك البروج مقدارها\PrNote{1}{88}{Cod. \AR{مقداره}} \Over{\AbjadZero{} لا ك} وأنّه يستُر الشمس كلّها عند ذلك في اوقات الاجتماعات المَرْئيَّة اذا كان على نِطاق البروج في الرُّؤْية وبهذه العِلّة\PrNote{2}{88}{Cod. addit \AR{ما}} صَيَّرَ قطر الشمس مِثْل قطر القمر وإِن كان\Ln{5} اعظم منه بأَضعاف مُضْعَفة فأَنّه يستُره ولم يجعَلْ لقطر الشمس مع القمر تَعْيِيرًا فيما بين بعدَيْها كما جعَل للقمر وقد كان بانَ لنا بالقياس أنّ قطر القمر في مجازه الابعد يوتّر قوسًا من الفلك مقدارها\PrNote{3}{88}{Cod. \AR{مقداره}} تسع وعشرون دقيقة ونصف وأنّه لا يتهيّأ أن يستُر الشمسَ كلَّها عن الأبْصار اذا كان في بعده الابعد لأنّ قطرها اعظم من قطره اذا كان يوتّر \Over{\AbjadZero{} لا ك} وذلك حين تكون الشمس في بعدها الابعد وذلك حين يكون مسيرها في الساعة \Over{\AbjadZero{} ب كج} وامّا اذا كانت في بعدها الاقرب فإِنّ مسيرها في الساعة يكون\Ln{10} \Over{\AbjadZero{} ب لج} وبالمقدار الذي به تكون الدقيقتان وثلث وعشرون ثانية احدى وثلثين دقيقة وثُلْث فبه تكون الدقيقتان وثلث وثلثون ثانية ثلْثًا وثلثين دقيقة وثُلْثَيْ دقيقة بالتقريب فنَجِدُ قطر الشمس يتغيّر مع القمر فيما بين بعدَيْها بدقيقتين وثُلْث وبذلك صَحَّتْ لنا اقدار الكسوفات الشمسيّة وبانَ أنّ نصف قطر الظلّ في ابعد مجاز القمر يوتّر قوسًا من دائرة الفلك مقدارها \Over{\AbjadZero{} لح ل} ونصف قطْره في اقرب مجاز القمر يوتّر قوسًا مقدارها قريب من \Over{مو} دقيقة. فلنُحاولْ أن نبيِّن بُعْد الشمس وما يظهَر معه ولا\Ln{15} يتهيّأ ذلك \Fo{f. 59v.}على الجهة التي تقرَب من رأْي بطلميوس الذي عمِل عليه إِلّا بإِعادة الشَّكْل على هَيْئَته وعلى تلك النِّسَب المذكورة في كتابه ثمّ نقْسِم ذلك على ما وجدنا بأَرصادنا لأَنّا مَتَى عمِلْنا على ما وجَدنا بأَرصادنا لم تصِحّ النسب وتضاعَفَ البعد أضعافًا كثيرة مستَشْنَعة ﴿ فنرسُم هذا الشكل ﴾ ثمّ نُتْبِع القَوْل عليه فٱمْتَثِلْ ما رُسِمَ لك فيه وٱمْتَثِلْ كيف عَمَلُه تُصِبْ إِن شاء اللّٰه\PrNote{4}{88}{In figura codicis et Platonis deest linea \AR{ض ن}}.

بدأْتُ بعَوْن اللّٰه فأَدَرْتُ ثلث دوائِر مراكزها على خطّ مستقيم تقابل بعضها بعضًا وبعضها اعظم\Ln{20} من بعض ورسَمْتُ على الدائرة الكُبْرَى منها وهي دائرة الارض \Over{ا ب ج} والدَّال بمركزها وعلى التي بَعْدَها في العظم وهي دائرة الارض \Over{ك ل م} وعلى مركزها \Over{ن} وعلى الدائرة الصُّغْرَى المتوسِّطة وهي \Ar{89}دارة القمر الثالثة \Over{ه ز ح} وعلى مركزها \Over{ط} وجعلْتُها فيما بين دائرة الشمس والارض واخرجْتُ خطَّيِ الشُّعاع على طَرَفَيْ قُطْر الشمس وهما علامتَيْ \Over{ا} \Over{ج} يُماسّان\PrNote{1}{89}{Cod. \AR{تماس}} دائرة الارض على نقطتيْ \Over{ك} \Over{م} ويلتقِيَانِ من الجانب الآخر على نقطة \Over{س} فيكون مثلَّث \Over{ا س ج} المخروط وخطّ \Over{د س} يقسِمه بنصفَيْن فيصير لذلك مثلَّثَيْن وكلّ واحد منهما قائم الزاوية\Ln{5} وأَخرجْتُ ايضًا من مركز الارض وهي علامة \Over{ن} خطَّيْن يُماسّانِ دائرة القمر على علامتَيْ \Over{ح} \Over{ه} ويجوزانِ على علامتي \Over{ا} \Over{ج} فيماسّان دائرة الشمس عليهما من أَجْل الكُسوفات الشمسيّة التي يستُر القمر فيها الشمس كلَّها عن علامة \Over{ن} ونُخْرِج قُطْر \Over{ا ج} وقطر \Over{ه ح} ونُنْفِذه الى نقطة \Over{ق} ونُخْرِج ايضًا قطر \Over{ك م} ونفرِض موضع القمر\Ln{10} اذا كان في بُعْده الابعد عن الارض في اوقات الكسوفات القمريّة نقطة \Over{ف} ونجعَل خطّ \Over{ط ن} مثل خطّ \Over{ف ن} فمن أجْل انّ خطّ \Over{د س} يجوز على المراكز كلّها تَبَيَّنَ في هذا الشَّكْل انّ خطّ \Over{د ا} هو نصف قطر الشمس وخطّ \Over{ط ح} نصف قطر القمر وخطّ \Over{م ن} نصف قطر الارض ونُخْرِج ايضًا خطّ \Over{ع ف ض} الذي هو قطر الظلّ فيكون\Ln{15} خطّ \Over{ف ض} نصف قطر الظلّ. والذي كان عمِل عليه بطلميوس وعليه مَجْرَى الحساب أنّ خطّ \Over{ا س} يكون ستّين جزءًا بالمقدار الذي به يكون القطر \Over{قك} جزءًا \Fo{f. 60v.}ومثلَّث \Over{ا د س} قائم الزاوية والبعْد كثير فخطّ \Over{د س} ايضًا قريب من ستّين جزءًا بذلك المقدار وزاوية \Over{ح ن ط}\PrNote{2}{89}{Cod. \AR{ح ط ن}. Cf. adnotationes ad versionem.} يكون \Over{\AbjadZero{} يه م} بالمقدار الذي تكون الاربع الزوايا القائمة من الدائرة المستديرة على مثلَّث \Over{ا د س} القائم الزاوية \Over{شس}\Ln{20} وزاوية \Over{ض ن ف}\PrNote{3}{89}{Cod. \AR{ض س ف}} تكون بهذا المقدار \Over{\AbjadZero{} م م} فامّا وَتَر \Over{ط ح} المنصَّف الذي يوتّر زاوية \Over{ح ن ط} فانّه يكون \Over{\AbjadZero{} يو كد}\PrNote{4}{89}{Cod. \AbjadZero{} omittit.} وهو خطّ \Over{ط ح} وامّا وَتَر زاوية \Over{ض ن ف}\PrNote{5}{89}{Cod. \AR{ض س ف}} فإِنّه \Over{\AbjadZero{} مب له} وهو خطّ \Over{ف ض} بالمقدار الذي به \Ar{90}يكون خطّ \Over{ف ن}\PrNote{1}{90}{Cod. \AR{د س}} ستّين جزءًا ولكن بالمقدار الذي به كان خطّ \Over{م ن} الذي هو نصف قطر الارض جزءًا واحدًا وبه كان خطّ \Over{ف ن}\PrNote{2}{90}{Cod. \AR{م ن}} الذي هو بعد القمر عن مركز الارض \Over{سد ي} فبه يكون خطّ \Over{ط ح} \Over{\AbjadZero{} يز لج}\PrNote{3}{90}{Pro \AR{يز} cod. \AR{يو}} وبه يكون خطّ \Over{ف ض} \Over{\AbjadZero{} مه لح} فنِسْبة \Over{ف ض} الى \Over{ط ح} نسبة الاثنين والثلثة اخماس الى الواحد بالتقريب وامّا خطّ \Over{ط ن} فمساوٍ لخطّ \Over{ف ن}\PrNote{4}{90}{Cod. \AR{ف ل}} فلذلك يكون خطّ \Over{ف ض} وخطّ \Over{ط ق}\PrNote{5}{90}{Cod. \AR{ط ن}} جميعًا مِثْل ضِعْف\PrNote{6}{90}{Deest in codice.} خطّ \Over{م ن} واذا جُمِعَ خطّ \Over{ف ض} الذي قد بان أنّه \Over{\AbjadZero{} مه لح} وخطّ \Over{ط ح} الذي قد بان انّه \Over{\AbjadZero{} يز لج} كان\Ln{5} مَبْلَغ ذلك جزءًا وثلٰث دقائق واحدى عشرة ثانية من المَثلَيْن\PrNote{7}{90}{Cod. \AR{المثلثين}} فإِذا أُسْقِطَ من ذلك خطّ \Over{م ن} الذي المَثل الواحد بقي خطّ \Over{ط ن} ثلٰث دقائق واحدى عشرة ثانية وخطّ \Over{د ل} تمام المَثلَيْن\PrNote{8}{90}{Cod. \AR{المثلثين}} وهو ستّ وخمسون دقيقة وتسع واربعون ثانية. وكذلك ايضًا خطّ \Over{ط ن}\PrNote{9}{90}{Cod. \AR{ط ح}} يكون \Over{\AbjadZero{} ج يا} وخطّ \Over{د ط}\PrNote{10}{90}{Cod. \AR{د ا}} يكون \Over{\AbjadZero{} نو مط} فإِذا جُعِل خطّ \Over{د ن} كلّه جزءًا واحدًا كان خطّ \Over{د ن} يعُدُّ خطّ \Over{ط ن} ثمانِيَ عَشْرَةَ مرّةً واربعة أخماس بالتقريب. وكذلك خطّ \Over{د ا} يعُدّ خطّ \Over{ط ح} كذلك ثماني عشرة مرّة واربعة اخماس ايضًا بالتقريب وهي نِسْبة خطّ\Ln{10} \Over{د ن}\PrNote{11}{90}{Cod. \AR{ط ن}} الى خطّ \Over{ط ن}\PrNote{12}{90}{Cod. \AR{ط ح}} \Fo{f. 61r.}وخطّ \Over{ط ن} فقد بانَ أنّه \Over{سد ي} بالمقدار الذي به يكون \Over{م ن}\PrNote{13}{90}{Deest in cod.} خطًّا من جزء واحد فلذلك يكون خطّ \Over{د ن} الذي هو بُعْد الشمس عن مركز الارض مِثْل خطّ \Over{م ن} الذي هو نصف قُطْر الارض الفًا ومائتين وعشر مرّة\PrNote{14}{90}{Deest in cod.} بالتقريب وامّا قطر الشمس فمثْل قطر القمر ثماني عشرة مرّة واربعة اخماس بالتقريب ولكن قطر الارض مثل قطر القمر ثلث مرّات وخُمْسَي مرّة بالتقريب فقطر الشمس مثل قطر الارض خمس مرّات ونصفًا. ﴿ والمُكَعَّب ﴾ ذو الطُّول والعَرْض والغَمْق الذي يكون\Ln{15} من ضرب الواحد في مثله ثمّ في واحد يكون واحدًا اعني مكعَّب الارض. والمكعَّب الذي يكون من ضرب الخمسة والنصف\PrNote{15}{90}{Cod. sine articulo.} في مثلها ثمّ في خمسة ونصف يكون مائة وستّة وستّين ورُبْعًا وثُمْنًا. والمكعَّب الذي يكون من ضرب الثماني عشرة والاربعة\PrNote{16}{90}{Cod. sine articulo.} اخماس في مثلها ثمّ في ثمانِيَةَ عَشَرَ واربعة اخماس يكون ستّة آلاف وستّمائة واربعة واربعين ونصفًا. والمكعَّب الذي يكون من ضرب قطر القمر في مثله ثمّ في قطر القمر الذي هو خطّ \Over{ه ح} يكون جزءًا من تسعة وثلثين\PrNote{17}{90}{Cod. \AR{اربعين}} ورُبْع من مكعّب الواحد ﴿ فعِظْم الشمس ﴾\Ln{20} مِثْل عِظْم الارض مائة وستًّا وستّين مرّة وربعًا وثمنًا ولكنَّه مثل عِظْم القمر ستّة آلاف مرّة وستّمائة \Ar{91}واربعًا واربعين مرّة ونصفًا ولكن عظم الارض مثل عظم القمر تسعًا وثلثين مرّة ورُبْعًا. وايضًا فإِنّه اذا كان خطّ \Over{م ن} جزءًا واحدًا كان\PrNote{1}{91}{Cod. \AR{وكان}} خطّ \Over{ف ض} \Over{\AbjadZero{} مه لح} وخطّ \Over{ف ن} بذلك المقدار ايضًا \Over{سد ي} فإِذا جُعِلَ خطّ \Over{س ن} كلّه جزءًا واحدًا كان خطّ \Over{ف س} منه \Over{\AbjadZero{} مه لح} وخطّ \Over{ف ن} \Over{\AbjadZero{} يد كب} الباقية لتمام الجزء الواحد واذا\PrNote{2}{91}{Deest in cod.} كان خطّ \Over{س ف} ]الى خطّ \Over{ف ن}[\PrNote{3}{91}{Deest in cod.} نِسْبة الخمس والاربعين دقيقة والثماني والثلثين ثانية الى الاربع عشرة دقيقة والاثنتين والعشرين ثانية فخطّ \Over{س ف} يكون مائتين وثلثة ونِصْفًا وثُلْثًا بالمقدار الذي به\Ln{5} \Fo{f. 61v.}يكون خطّ \Over{ف ن} اربعة وستّين وسُدْسًا واذا أُضِيفَ خطّ \Over{ف ن} الى خطّ \Over{س ف} كان خطّ \Over{س ن} الذي من طَرَف الظِّلّ الى مركز الارض مائتين وثماني وستّين مرّة مِثْل نصف قطر الارض بالتقريب ولكن الذي من مركز الشمس\PrNote{4}{91}{Cod. \AR{الارض}} الى طَرَف الظلّ وهو خطّ \Over{د س} يكون الفًا واربعمائة وثماني وسبعين مرّة مثل نصف قطر الارض الذي هو خطّ \Over{م ن} فهذه النِّسَب التي استخرجها بطلميوس والأبعاد على ما عمِل عليه من مقدار قطر الظلّ ومقدار قطر القمر والشمس. ﴿ واذ كُنّا قد اوضحْنا ما ظهَر في ذلك ﴾ من\Ln{10} الاختلاف وأمّا\PrNote{5}{91}{Cod. \AR{انما}} قطر القمر في ابعد مَجَازه انّما يكون \Over{\AbjadZero{} كط ل} ونصف قطر الظلّ في ابعد مجاز القمر\PrNote{6}{91}{Cod. \AR{الشمس}} \Over{\AbjadZero{} لح ل} وقطر الشمس قد كان على ما ذُكِرَ \Over{\AbjadZero{} لا ك} وعلى هذا الرَّسْم نَجِد قطر القمر ينقُص عن قطر الشمس دقيقة ونصفًا وثُلْثًا فإِذا اخذنا مقدارها من الخمس الدقائق والنصْف والثُّلْث التي يختلِف بها القمر في بُعْده وقُرْبه من الارض وجدناها تكون من ذلك الثُّلْث الّا خُمْس العُشْر بالتقريب. واذا اخذنا من العشرة الاجزاء والثُّلْث التي هي قطر فلك التدوير كلُّه وبها يختلف بُعْد القمر عن الارض\Ln{15} في اوقات الاجتماعات والمقابَلات كان مَبْلَغه ثلثة اجزاء وخُمْس جزء بالتقريب. فإِذا انقَصْنا ذلك من \Over{سد ي} التي هي ابعد بُعْد القمر عن الارض وجدنا انّ بُعْد القمر عن مركز الارض في الموضع الذي يكون قطره فيه \Over{\AbjadZero{} لا ك} وهو الذي يُمْكِن أنْ يستُر الشمس كلَّها هُناك عن الابصار ستّون مرّة ونِصْف وثُلْث وعُشْر وثُلْثُ عُشْرٍ بالتقريب. واذا كان قطر القمر \Over{\AbjadZero{} لا ك} كان نصف قطر الظلّ في موضع مجاز القمر قريبًا من \Over{\AbjadZero{} م م} وهذا قريب \Fo{f. 62r.}من المقدار الذي عَمِلَ عليه بطلميوس فإِذا ضَرَبْنا الثمانية عشر\Ln{20} والاربعة الاخماس في الستّين والنصف والثُّلْث والعُشْر والثلْث عُشْرٍ كان بعد الشمس عن مركز الارض اذا كانت في بعدها الابعد الفًا ومائة وستًّا واربعين مرّة مثل نصف قطر الارض واذا قسَمْنا ذلك \Ar{92}على الاربعة الاجزاء والنِّصْف التي بين قطر الارض وقطر الشمس بالتقريب كان الذي من مركز الارض الى طَرَف الظلّ مائتين واربعًا وخمسين مرّة وثُلْثَيْ مرّة مثل نصف قطر الارض. واذا كان قطر فلك تدوير الشمس كلُّه الذي هو ضِعْف ما بين المركزَيْن كما قد كان ظهَر فيما تقدَّم من هذا الكتاب وهو قريب من اربعة اجزاء وسُدْس كان اختلاف بُعْد الشمس عن مركز الارض قريبًا من ستّ وسبعين مرّة مثل نصف قُطْر الارض ونصف ذلك هو ثمانية وثلثون وهو حِصَّة البعد الاوسط فبعد\Ln{5} الشمس الاقرب عن مركز الارض يكون الفًا وسبعين مرّة مِثْل نصف قطر الارض وبعدها الاوسط يكون الفًا ومائة وثمانية وبعدها الابعد الفًا ومائة وستّة واربعين على ما كان تَبَيَّنَ والقمر يستُر الشمس عن الأبْصار اذا كان بينه وبينها الف وخمس وثمانون مرّة مثل نصف قطر الارض بالتقريب وهذه النسبة التي ظهَرَتْ لنا بالكسوفات الشمسيّة. ﴿ وامّا قبول القمر الضوء ﴾ فمن الشمس تكون الزيادة والنُّقْصان في ضَوْئِهِ بحَسَب بعده وقُرْبه منها وذلك أن كلّ مُجَسَّم مستدير فإِنّما يقَع البَصَر على النصف\Ln{10} الذي يُوَاجِهُ البَصَر منه فقط فنصف كُرَة القمر التي تُوَاجِهُ الارض هو النصف الذي يواجه الشمس اذا رَأَيْنا القمر مُمْتَلِىءَ الضَّوْء وذلك يكون في اوقات انتصاف الشهر القمريّ فإِذا كان النصف الذي يواجه الارض خِلاف النصف الذي يواجه الشمس \Fo{f. 62v.}وكان الذي يواجهها هو النصف الباقي لم نَرَ فيه شيْئًا من الضوء ويكون ذلك وقت المُحَاق وفيما بين ذلك فإِنّما نَرَى الضَّوْء فيه بحَسَب ما يقَع في النصف الذي يواجه الأبْصار من النصف الذي يواجه الشمس من النور وهو كلَّما بَعِدَ عن الشمس\Ln{15} من وقت المُحَاق كثُر الضوء فيه ويَزِيد الى أن يُقابلها على قريب من\PrNote{1}{92}{Cod. addit \AR{نصف}} قطر الفلك فيَمْتَلِىءُ الضوء فيه ثمّ يَبْدَأُ بالنقصان كما كان في الزيادة الى أن يَضْمَحِلّ\PrNote{2}{92}{Cod. \AR{يضطحل}} في آخِر الشَّهْر. ﴿ ونرسُم مِثال ذلك ﴾ دائرةً لفلك القمر على مركز \Over{ي} وقطر \Over{ز ن} ونمُدُّ قطر \Over{ز ن} الى نقطة \Over{ب} ونتّخِذ نقطة \Over{ب} مركزًا ونُدير عليه دائرةً للشمس على قطر \Over{ا ج} ولتكن نقطة \Over{ي} مركز الارض وخطّ \Over{ب ي} بعد الشمس عن الارض في القُوّة ونتّخِذ نقطة \Over{ن} من الفلك القمريّ المائل مركزًا ونُدير عليه دائرةً للقمر لوقت الاجتماع حَيْثُ\Ln{20} يكون مركز دائرته تحت مركز دائرة الشمس في السَّمْت اعني على الخطّ الذي يجوز على مركز الشمس والارض ثمّ يبعَد مركز دائرة القمر عن نقطة \Over{ن} في فلكه بحَسَب مَسِيره في اليوم او في اكثر من \Ar{93}اليوم او اقلَّ الى أن ينتهِيَ الى المُقَابَلة فيكون مركز دائرته نقطة \Over{ز} ونجعَل مراكز دَوَايِر القمر فيما بين نقطتَيْ \Over{ز} \Over{ن} على علامة \Over{د} يَتْلُو بعضها بعضًا. ونُخْرِج\PrNote{1}{93}{Cod. \AR{يخرج}} من طَرَفَيْ قطر الشمس اللّذان هما علامتَيْ\PrNote{2}{93}{Cod. \AR{التي هي علامة}} \Over{ا} \Over{ج} خُطُوطًا الى دَوَايِر القمر كلِّها يُماسّ كلَّ دائرة منها خَطَّان على طَرَفَيْ قطر دائرة القمر ونرسُم عليهما في جميع الدَّوَايِر علامتَيْ \Over{ك} \Over{ط} ونَصِل بين نُقْطَتَيْ \Over{ك} \Over{ط} من كلّ دائرة بخَطّ يجوز على مركز \Over{د} فنُحَمِّر فيه النصف المَضِيءَ الذي يُوَاجِهُ الشمس من دائرة القمر ونَطْمِس النصف الآخر\Ln{5} الذي لا تَرَاه الشمس \Fo{f. 63r.}ثمّ نُخْرِج من نقطة \Over{ي} التي لمركز الارض الى كلّ دائرة من دَوَايِر القمر خطَّيْن يُماسَّانِ دائرة القمر ونرسُم على موضع المُمَاسَّة من كلّ دائرة علامتيْ \Over{م} \Over{ل} ونصِل بينهما بخطّ يجوز على نقطة \Over{د} من كلّ دائرة فنَجِد النصف الذي يقَع عليه البَصَر من تلك الدائرة وهو النصف الذي يواجه الارض فبحَسَب ما يقَع في هذا النصف الذي يواجه الارض ويقع عليه البصَر من النصف المَضِيء الذي يواجه الشمس يكون مقدار الضَّوْء الذي يُرَى في القمر فبَيّنٌ في هذا الشَّكْل انّ\Ln{10} نقطتَيْ \Over{م} \Over{ل} في دائرة القمر عند المُحَاق تقعانِ في موضع نقطتيْ \Over{ك} \Over{ط} فإِذا بَعُدَ القمر عن الشمس وقَع من نصف دائرته الذي يواجه الشمس في النصف الذي يواجه الارض قِطْعة صغيرة فكلَّما زاد بعده عن الشمس زاد عِظْم القِطْعة الى ان ينتهي رُبْع الشَّهْر فيكون النصف مقدار النصف من النصف الذي يواجه الارض ثمّ لا تَزَال القطعة تعظُم وتزيد على ذلك المقدار الى ان يُقابِل القمرُ الشمسَ فيكون النصف الذي يواجه الشمس كلّه هو الذي يواجه الارض فتصير نقطتي \Over{م} \Over{ل} في مَوْضِعَيْ\PrNote{3}{93}{Cod. \AR{موضع}.} \Over{ك} \Over{ط} ﴿ وسنصوِّر\Ln{15} هذا الشكل ﴾ ونوقِّع فيه عشر دوايِرَ للقمر يكون بُعْد القمر عن الشمس في كلّ دائرة من التسع دَوَايِرَ التي بَعْدَ دائرة الاجتماع عشرين جزءًا من اجزاء نصف الفلك ويصير شَكْل الضَّوْء في دائرة القمر على حَسَب مقادير هذه الأبْعاد عن سَمْت موضع الشمس الذي هو نقطة \Over{ب} واذ ذلك كذلك فقد وَضَحَ في هذا الشكْل زيادة ضوء القمر ونُقْصانه على الجهة التي تَرَى في بسيط الدائرة وامّا في المجسَّم المستدير فإِنّه ضِعْف كلّ قِطْعة لأنّ زاويته على الجهة الكُرِيَّة على خِلاف هذا الشكْل وسنُمَثِّله فيما يستأْنف\Ln{20} إِن شاء اللّٰه تعالى وباللّٰه التوفيق\PrNote{4}{93}{Fol. 64,r. nihil continetur. In figura litteras, quae in imagine codicis et Platonis omnino desunt, ad mentem auctoris restituimus; omisimus contra omnes rectas \AR{ا ك} et \AR{ج ط}, ne perspicuitas imaginis minueretur.}\Fo{f. 63v.} \Ar{94}\Fo{f. 64v.}وقد تَبَيَّنَ بما قد ظهَر انّ بالمقدار الذي به تكون دائرة القمر التي يُرَى فيها الضَّوْء كاملًا خَمْسَةَ عَشَرَ فبه يكون كلّ اثنَيْ عشر جزءًا من بُعْده عن الشمس جزءًا واحدًا الى تمام \Over{قف} التي تستكمل\Ln{5} الخمس عشرة كلَّها واذا كانت دائرة القمر \Over{يب} جزءًا كان كلّ خمسة عشر جزءًا من البعد جزءًا واحدًا من اجزاء الضوء وعلى هذه النِّسَب رَسَمْنا الدائرتَيْن وبَيَّنَّاهما إِن شاء اللّٰه تعالى.\Ln{10}

\ArFig{
}

\ArHead{الباب الواحد والثلاثون}{31}{في صِفَة أَفلاك الكواكب الخمسة وحالاتها.\Ln{5}\Ar{95}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\110\86\047\86\055\86\057 \86\110\86\047\86\104\86\053\86\104\86\047\86\053\86\110\86\106. \86\101\86\112 \86\065\86\120\86\101\86\116\86\051 \86\043\86\116\86\101\86\104\86\047\86\103 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\047\86\104\86\056\86\105\86\063\86\051 \86\110\86\055\86\047\86\104\86\047\86\052\86\107\86\047.}{\AR{الباب} 31}

قال امّا صِفَة أَفْلاك الكواكب الخمسة وحالاتها التي عُرِفَتْ لها باختلاف مسيرها على طريق البُرْهان فإِنّ لكلّ كوكب منها اربعة افلاك على هَيْئَة افلاك القمر احدها المُمَثَّل بفلك البروج مركزه مركز فلك البروج معتدِل تحته وحركته كحركته والثاني الفلك المائل ومركزه مركز الفلك الممثَّل وسَعَتُه كسَعَته ومَيْله عن دائرة الفلك الممثَّل اكثر ما يكون الى ناحية الشَّمال والجَنوب بقَدْر عرض الكوكب كلّه وفي داخل هذا الفلك فلك آخر خارج المركز عن مركز الفَلَكَيْن متعلِّق به يُلاصِقه على نقطة\Ln{10} هي نقطة البُعْد الأَبْعَد وبقَدْر ما بين مركزَيِ الفلكيْن يُعْلَم تعديل الحاصَّة والمركز لكلّ كوكب منها على حَسَب ما تَبَيَّنَ في القمر والفلك الرابع فلك تدوير الكوكب ومركزه يَجْرِي على هذا الفلك الخارج من نقطة البعد الابعد الى جِهَة تَوَالي البروج بقدر حركة الكوكب الوُسْطَى في الطُّول في اليوم والكوكب يتحرّك في فلك التدوير من نقطة البعد التي تُرَى على مركز فلك البروج الى جهة تَوَالي البروج ايضًا بقدر حركة الكوكب الحاصّة له في كلّ يوم ونِصْف قُطْر كلّ فَلَك من أفلاك تداوير\Ln{15} الكواكب يكون بقدر تعديله الأوْسَط وله انحراف \Fo{f. 65r.}في اسفل الدائرة واعلاها يكثُر في اسفلها فيزيد على الاوسط ويقِلّ في اعلاها فينقُص عن الاوسط وهذا التعديل الاوسط هو المرسوم في الجَدْوَل السادس من جداول تعديل الكوكب وأقدار النقصان هي المرسومة في الجَدْوَل الخامس واقدار الزيادة هي المرسومة في الجَدْوَل السابع وامّا المرسوم في الجَدْوَل الرابع فهو الدقائق التي يُؤْخَذ بقدْرها من الزيادة والنقصان على الجهة التي جَاْتُ في القمر للزيادة. وامّا المرسوم في الجَدْوَل الثالث فهو تعديل\Ln{20} الحاصَّة والمركز الذي يخرُج ممّا بين المركزين وهذه أَمْثَال الأَفْلَاك التي ذكَرْنا أنَّنا نرسُمها\PrNote{1}{95}{Figuram damus quam codex ineptissime praebet.}

\ArFig{\begin{tikzpicture}\draw[line width=1.35pt] (143.42pt,130.06pt) circle[radius=99.43pt];
\draw[line width=1.35pt] (143.38pt,115.04pt) circle[radius=99.32pt];
\draw[line width=1.35pt] (143.34pt,130.03pt) circle[radius=81.52pt];
\draw[line width=1.32pt] (44.29pt,118.68pt) circle[radius=39.31pt];
\draw[line width=1.35pt] (243.07pt,127.01pt) circle[radius=38.26pt];
\draw[line width=1.44pt] (142.90pt,229.49pt) -- (144.18pt,15.72pt);
\draw[line width=1.17pt] (8.68pt,135.32pt) -- (64.14pt,112.54pt);
\draw[line width=1.38pt] (12.84pt,95.10pt) -- (64.14pt,112.54pt);
\draw[line width=1.17pt] (50.37pt,78.92pt) -- (64.14pt,112.54pt);
\draw[line width=1.35pt] (64.14pt,112.54pt) -- (143.53pt,130.06pt);
\draw[line width=1.32pt] (64.14pt,112.54pt) -- (143.66pt,114.88pt);
\draw[line width=1.29pt] (11.99pt,64.22pt) -- (143.66pt,114.88pt);
\draw[line width=1.32pt] (143.53pt,130.06pt) -- (224.68pt,124.71pt);
\draw[line width=1.32pt] (143.66pt,114.88pt) -- (242.41pt,126.89pt);
\draw[line width=1.32pt] (242.41pt,126.89pt) -- (270.62pt,153.56pt);
\draw[line width=1.32pt] (242.41pt,126.89pt) -- (277.59pt,110.50pt);
\draw[line width=1.23pt] (143.66pt,114.88pt) -- (265.04pt,81.12pt);
\draw[line width=1.23pt] (223.95pt,124.88pt) -- (217.30pt,95.74pt);
\node[inner sep=0pt] at (144.00pt,246.84pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (135.90pt,202.50pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (138.48pt,136.38pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (139.20pt,108.78pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (137.70pt,57.36pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (137.34pt,38.46pt) {\normalsize \ArLab{ج}};
\node[inner sep=0pt] at (144.30pt,0.00pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (0.00pt,138.36pt) {\normalsize \ArLab{ف}};
\node[inner sep=0pt] at (38.52pt,128.28pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (35.64pt,115.26pt) {\normalsize \ArLab{ص}};
\node[inner sep=0pt] at (69.12pt,121.08pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (75.72pt,106.92pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt] at (6.54pt,90.66pt) {\normalsize \ArLab{ق}};
\node[inner sep=0pt] at (49.20pt,69.18pt) {\LARGE ʿ};
\node[inner sep=0pt] at (15.66pt,58.20pt) {\normalsize \ArLab{ع}};
\node[inner sep=0pt] at (274.02pt,161.10pt) {\normalsize \ArLab{ن}};
\node[inner sep=0pt] at (217.08pt,149.58pt) {\normalsize \ArLab{لا}};
\node[inner sep=0pt] at (218.70pt,134.34pt) {\normalsize \ArLab{و}};
\node[inner sep=0pt] at (246.78pt,136.98pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (284.04pt,106.32pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (205.50pt,89.34pt) {\normalsize \ArLab{ي}};
\node[inner sep=0pt] at (265.56pt,73.62pt) {\normalsize \ArLab{ش}};\end{tikzpicture}}

\Ar{96}قال اوّل ما رسَمْتُ دائرة الفلك الممثَّل عليها \Over{ا ب ج د} مركز على \Over{ه} ودائرة \Fo{f. 65v.}أُخْرَى للفلك المائل\PrNote{1}{96}{Deest in cod.} عليها \Over{ح ب ز د} مركزها ايضًا نقطة\Ln{5} \Over{ه} كما تقع في الكُرِيّ ودائرة ثالثة للفلك الخارج عليها \Over{ح ط ك ل} وعلى مركزها \Over{م} فبَيِّنٌ أنّ نقطة \Over{ح} هي البعد الابعد ونقطة \Over{ك} البعد\Ln{10} الاقرب من الفلك الخارج المركز ونجعَل نقطة \Over{ط} من الفلك الخارج مركزًا لدائرة فلك التدوير ونُدير عليها دائرة فلك التدوير عليها \Over{ف ق س} ونُخْرِج منه\PrNote{2}{96}{Cod. \AR{من}} خطّ \Over{م ط ق} وخطّ \Over{ه ط ف} ونفرِض مَوْضِع الكوكب من فلك التدوير نقطة \Over{ع} ونُخْرِج خطّ \Over{ه ع ن}\PrNote{3}{96}{Pro \AR{ع} cod. \AR{ف}} الذي تُرَى عليه حركة الكوكب في فلك البروج وبيّن انَّ قطر \Over{ا ز} يجوز على المراكز وايضًا نتّخِذ نقطة \Over{ل} من الفلك الخارج مركزًا ونُدير عليه دائرة لفلك التدوير عليها \Over{ي لا س}\PrNote{4}{96}{Cod. \AR{ي لا ع}} ونُخْرِج خطَّيْ \Over{م ل ي} و\Over{ه ل لا} ونَجْعَل الكوكب في موضع \Over{س} من\Ln{15} فلك التدوير ونُخْرِج خطّ \Over{ه ش ض} الذي يُرَى عليه في فلك البروج فبَيِّنٌ هو في هذه الدَّوَايِر انّه اذا كانت نقطة \Over{ا} سَمْت البعد الابعد في فلك البروج وكان الكوكب في نقطة \Over{ع} من فلك التدوير الذي مركزه \Over{ط} وكان مركز فلك التدوير في نقطة \Over{ح} إِنّ الخطّ الذي يخرُج من نقطة \Over{ه} يجوز على مركز \Over{م} ونقطة \Over{ا} و\Over{ح} ونَجِد نقطة البعد الابعد في فلك التدوير على علامة \Over{ق} التي في\PrNote{5}{96}{Cod. \AR{الذي قد}} خطّ \Over{م ط ق} وذلك أنّ خطّ \Over{م ط ق} عند ذلك يكون موضع خطّ \Over{ه م ا} ويكون موضع \Over{ق} حينئذٍ موضع \Over{ا}\Ln{20} فيكون البعد الابعد الاوسط والحقيقيّ سَوَاءً بِلَا اختلاف لأنّ خطّ \Over{ه ط ف} الذي عليه تُرَى نقطة البعد الابعد الحقيقيّة حينئذٍ يصير موضع خطّ \Over{ه ا} \Fo{f. 66r.}ايضًا ولكن اذا صار مركز فلك التدوير في موضع \Ar{97}\Over{ط} الذي هو فيما بين نقطتَيْ \Over{ح} \Over{ك} من الفلَك الخارج وذلك اقلّ من نصف دائرته كان موضع البعد الحَقّيّ في فلك التدوير نقطة \Over{ف} وموضع البعد الابعد الاوسط نقطة \Over{ق} ومنها يكون مسير الكوكب في فلك التدوير الخاصّ له وذلك هو قوس \Over{ق ع} ولذلك يكون مسيره في الحاصّة اكثر من قوس \Over{ق ع} بقوس \Over{ق ف} التي هي الاختلاف. وكذلك ايضًا يكون موضع مركز فلك التدوير الذي يُرَى على نقطة \Over{ه} في فلك البروج اقلّ من الذي يُرَى على مركز \Over{م} بقوس \Over{ق ف} ايضًا وذلك أنّ نقطة\Ln{5} \Over{ف} اقرب الى نقطة \Over{م} من نقطة \Over{ق} وكذلك اذا جَعَلْنا مركز فلك التدوير في نصف الدائرة الثاني على نقطة \Over{ل} صار موضع مركز فلك التدوير الذي يُرَى فيه من فلك البروج على مركز \Over{ه} اكبر من الموضع الذي يُرَى فيه على مركز \Over{م} بقوس \Over{لا ي} فصار البعد الابعد الحقّيّ الذي يرى على مركز \Over{ه} اقلَّ من البعد الابعد الاوسط الذي يرى على مركز \Over{م} بقوس \Over{لا ي} ايضًا وذلك أنّ الكوكب في رَسْم \Over{ش} من فلك التدوير وحركته الوُسْطَى في فلك التدوير الخاصّ له من نقطة \Over{ي} الى نقطة \Over{لا} ثمّ الى\Ln{10} نقطة \Over{ش} وحركته الحقيقيّة تكون من نقطة \Over{لا} فقوس \Over{لا ش} من فلك التدوير اصغر من قوس \Over{ي لا ش} بقوس \Over{ي لا} ولذلك يُزاد تعديل الحاصَّة والمركز على المركز اذا كانت حركة مركز فلك التدوير فيما بين نقطة البعد الابعد من الفلك الخارج الى نقطة البعد الاقرب منه ممّا يَلي علامة \Over{ل} ويُنْقَص من الحاصّة واذا كان مركز فلك التدوير في النصف الثاني من الفلك الخارج الذي هو ممّا يَلي علامة \Over{ط} يُنْقَص تعديل الحاصَّة والمركز \Fo{f. 66v.}الذي هو قوس \Over{ي لا} من المركز ويُزاد على الحاصّة فإِذا عُرِفَ موضع المركز\Ln{15} الحقّيّ من فلك البروج عُلِمَ به حِصَص الاختلاف من الزيادة والنُّقْصان الذي يكون لفلك التدوير عند انحرافه فإِنّه في الفلك الخارج\PrNote{1}{97}{Deest in codice.} وايضًا فإِنّه اذا كان الكوكب في موضع \Over{ع} من فلك التدوير كان بعده عن نقطة \Over{ق} اقلَّ من نصف دائرة فلك التدوير فلذلك يكون موضعه الذي يُرَى فيه من فلك البروج اكثر من موضعه الذي فيه مركز \Over{ط} من فلك البروج بالقوس التي على عمود \Over{ع ط}\PrNote{2}{97}{Cod. \AR{ع ص}} واذا كان الكوكب في موضع \Over{ش} كانت قوس \Over{لا ش} من فلك التدوير اكثر من نصف دائرته فلذلك\Ln{20} يكون موضعه الذي يُرَى فيه من فلك البروج اقلّ من الموضع الذي يُرَى فيه مركز \Over{ل} بالقوس التي تقَع على عمود \Over{ل ش} ولذلك يُزَاد تعديل الكوكب الاوسط المعدَّل بانحراف فلك التدوير على المركز \Ar{98}المعدَّل اذا كانت حاصَّة الكوكب المعدَّلة اقلَّ من \Over{قف} ويُنقَص منه اذا كانت الحاصّة المعدَّلة اكثرَ من \Over{قف} فيكون ما يحصُل بَعْدَ تلك الزيادة او ذلك النُّقْصان هو بُعْد الكوكب في فلك البروج عن نقطة البعد الابعد من الفلك الخارج المحدودة الموضع في فلك البروج. ﴿ وامّا عِلَّة الرُّجُوع في الكواكب المتحيِّرة ﴾ فهي انّ اختلاف تعديل الكوكب في الزيادة والنقصان في اليوم الواحد في بعض مواضعه من فلك التدوير اكثر من مسيره الاوسط التي هي حركة مركز فلك التدوير في الفلك\Ln{5} الخارج ليوم فإِذا قُوِّمَ موضع الكوكب الحقّيّ في اليوم ثمّ زِيدَ على وَسَطه مسيره ليوم آخر ثمّ نُقِصَ\PrNote{1}{98}{Cod. \AR{ينقص}} من ذلك ما هو اكثر من التعديل الاوّل باكثر من مسيره الاوسط في ذلك اليوم او زِيدَ على ذلك من التعديل ما هو اقلّ من التعديل الاوّل باكثر من مسير الكوكب الاوسط في اليوم كان موضع الكوكب في فلك البروج اقلّ من الموضع الذي كان فيه بَدْئًِّا ولا يتهيّأُ ذلك إِلّا اذا كان الكوكب في نصف\PrNote{2}{98}{Deest in cod.} فلك تدويره الاقرب الذي \Fo{f. 67r.}هو بالٱضْطِرَار اقلّ من النصف الأَعْلَى لأنَّ قوس\Ln{10} الفلك الخارج تُحدّ هٰذَيْن النِّصْفَيْنِ. فأَمّا النصف الأَسْفَل فهو قوس \Over{ش و} وامّا النصف الأَعْلَى فهو قوس \Over{و لا ي ش} ولذلك اذا انتهى مسير الكوكب من نقطة البعد الابعد في فلك التدوير الى نقطة \Over{و} كان فيه كالواقف المنصوب في الدائرة فإِنّه يقَع عند ذلك في الخطّ المُمَاسّ لفلك التدوير الذي يخرُج من نقطة \Over{ه} فيكون عند ذلك نقصان وزيادة اختلاف تعديله ليوم مثل مسيره الاوسط ليوم فلا تظهَر له حركة حتَّى يجوز نقطة \Over{و} فيقع في النصف الاسفل فلا تَزال حركته في فلك البروج تُرَى\Ln{15} الى الجهة المتقدِّمة من البروج حتّى ينتهي الى علامة \Over{ش} فيقع في الخطّ المماسّ ثانيةً فيكون كالواقف المُتَرَفِّع في الدائرة على تلك الجهة فإِذا تَرَفَّعَ عن نقطة \Over{ش} بَدَأَتْ حركته تُرَى الى جهة تَوَالي البروج ما دام في النصف الأَعْلَى من فلك التدوير. وإِن كان الكوكب في ذاته لا\PrNote{3}{98}{Cod. \AR{الا}} رُجُوعَ له في مسيره وإِنّما يَعْرِض له ذلك عندنا لاختلاف مراكز افلاكه وحاله في فلك التدوير. وأمّا الشمس والقمر فإِنّهما لا يَعْرِض لهما ذلك عندنا وذلك لأنّ مسير كلّ واحد منهما في اليوم اكثر من اختلاف تعديله في اليوم\Ln{20} أَضْعَافًا كثيرة فليس ببَيِّنٍ\PrNote{4}{98}{Cod. \AR{بين}} فيهما حال الرُّجُوع وإِن كانا لا بُدَّ لهما في ذاتهما من مسير في النصف الاقرب\PrNote{5}{98}{Vel \AR{الاسفل}; cod. \AR{الاقل}} من فلك تدويره ولكنّه لا يُحَسُّ لهما ذلك. ﴿ وقد امتحنَّا حركة كلّ كوكب ﴾ من هذه \Ar{99}الكواكب الخمسة المتحيِّرة كثيرًا في مواضع من افلاك تداويرها احدها اذا وافق الكوكب نقطة البعد الابعد منه والثاني اذا وافق نقطة البعد الاوسط والثالث حين يوافق نقطة البعد الاقرب وفي غير ذلك من المواضع التي تكون لمركز فلك التدوير في الفلك الخارج على جهة البعد عن نقطة البعد الابعد منه والقرب منها حتَّى وَقَفْنا على ما ظهَر من حركاتها الوُسْطَى في الطول من الزيادة \Fo{f. 67v.}على الحركات الموضوعة في كتاب بطلميوس ومع ذلك ايضًا على معرفة ما ظهَر من اختلاف حركاتها ومواضع بعدها\Ln{5} الابعد في افلاكها الخارجة من فلك البروج وصَحَّحْنَاه وأثْبَتْنَاه في الجداول بَعْدَ أن أَلْحَقْنَا في مسيرها في الطول ما وجَدْناه في كلّ واحد منها من الاستدراك وامّا تعاديلها فإِنّا وجدناها مقارِبة لِمَا في كتاب بطلميوس وكذلك مواضع أبْعادها فأَثبتناها بحالها إِلّا ما كان من بُعْد المُشْتَرِي الابعد فإِنّا قِسْنَاه بالقمر مِرَارًا كثِيرة بحَسَب موضع القمر المَرْئِيّ في اوقات القياسات فوجدناه نَقَصَ من المقدار الموضوع بقريب من ثمانية اجزاء. ولمَّا كانت حركات الكواكب العَلَوِيّة في افلاك تداويرها هي ما يبقى من\Ln{10} مسير الشمس الاوسط اذا أُنْقِصَ منه حركة الكوكب الوُسْطَى في الطول وكان مسير الزُّهَرَة وعُطارِدَ الاوسط مثل مسير الشمس الاوسط فأَمّا حاصَّتهما فإِنّها تخرُج من الجداول ونَجِدُ حاصّة الزُّهَرَة اكثر من حاصّتها الموضوعة بقريب من اربعة اجزاء ونصف وحاصّة عُطَارِدَ قريبًا من جزءَيْن ونصف\PrNote{1}{99}{Sed differentia est unius gradus; cfr. adnotationes ad versionem.} فقَسَمْنا ذلك على الزمان الذي بَيْنَنَا وبين بطلميوس وزِدْنا ما حصَل اليوم الواحد من ذلك في مسير حاصّة كلّ واحد منهما ليوم ولم نُغْفِلْ شيْئًا نَرَى أنّه يقع من قِبَله خَلَل بقَدْر الطاقة إِلّا وأحْكَمْناه\PrNote{2}{99}{Cod. sine \AR{و}} وإِن كانت\Ln{15} حركاتها غيرَ مُدْرَكَة بالحقيقة ولا يُمْكِن إِدْرَاك حركات النَيِّرَيْن وذلك أنّ أرصادها إِنّما وقَعَتْ عند مُوَافَقَتها لبعض الكواكب الثابتة بالتقريب. ولمّا كانت ايضًا أَبْعادها البعيدة تتحرَّك بحركة فلك الكواكب الثابتة استَغْنَيْنا عن وَضْع جداول الحركات لحاصّة كلّ كوكب من الكواكب العَلَوِيَّة ولمسير الكوكبَيْن السُّفْلَيَيْن وعن قِيَاس أَبْعادها الى قَلْب الأَسَد او غيره من الكواكب الثابتة وأَلْقَيْنَا ايضًا ذِكْر الأرْصاد \Fo{f. 68r.}التي كانت لها عندنا في المواضع المذكورة طَلَبَ الإِيجاز ولِكَيْلَا تكثُر الخَطْب فيما نُحاوِل من البَيَان في\Ln{20} كلّ كوكب منهما. وأمّا عُرُوض الثلثة الكواكب العلويّة أعْنِيهم زُحَل والمُشْتَرِي والمِرِّيخ فإِنّها تُقارِبُ ما وجدناها من الأَقْدار في كتاب بطلميوس فأَقْرَرْناها بحالها في تَعَرُّف عُرُوضها وامّا الزُّهَرَة وعُطارِد \Ar{100}فإِنَّا وجدنا في عروضها اختلافًا كثيرًا وقَع فيما نَرَى من قِبَل ما يُعْمَل به في معرفة العَرْض فغَيَّرْنا مَأْخَذ العَمَل الذي وجدناه لهما في كتاب بطلميوس الى ما رَأَيْنَاه يُقَارِب ويُوَافِق ما نَجِدُ من عروضهما بالرَّصْد. وقد يُمْكِن أن يكون ما وقع في العَمَل في كتاب بطلميوس من قِبَل المُتَرْجِم للَفْظه اليُونَانيّ او خَلَل وقع في النُّسْخَة التي منها تَرْجَمَ الكتاب واللّٰه أَعْلَمُ.\Ln{5}

\ArHead{الباب الثاني والثلثون}{32}{في معرفة تأْريخ العَرَب والروم والقِبْط والفُرْس وتحويل بعضها الى بعض.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\106\86\112 \86\110\86\047\86\104\86\053\86\104\86\053\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\052\86\043\86\122\86\061\86\112\86\056 \86\047\86\104\86\071\86\116\86\061\86\116\86\050 \86\110\86\047\86\104\86\061\86\110\86\105 \86\110\86\047\86\104\86\102\86\120\86\050\86\122\86\067 \86\110\86\047\86\104\86\101\86\117\86\061\86\122\86\063 \86\110\86\052\86\055\86\110\86\112\86\104 \86\050\86\071\86\066\86\107\86\047 \86\047\86\104\86\111 \86\050\86\071\86\066.}{\AR{الباب} 32}

قال إِنّ أسْمَاء شهور العَرَب المُحَرَّمُ صَفَرٌ رَبيعٌ الأوَّلُ رَبيعٌ الآخِرُ جُمَادَى الأُولَى جُمَادَى الآخِرَةُ\Ln{10} رَجَبٌ شَعْبَانُ رَمَضَانُ شَوّالٌ القَعْدَةُ الحِجَّةُ وهي شَهْرٌ ثلثون يومًا وشَهْرٌ تسعة وعشرون يومًا إِلّا ذو الحِجَّة فهو من تسعة وعشرين يومًا وخُمْس وسُدْس. ﴿ أسْماء شهور الرُّوم ﴾ على ابتداء اليونانيّين واهل مِصْرَ أيْلُولُ \Over{ل} يومًا تِشْرِين الاوّل \Over{لا} يومًا تِشْرِينُ الثاني \Over{ل} يومًا كانُون الاوّل \Over{لا} يومًا كانُون الآخِرُ \Over{لا} يومًا ايضًا سُبَاطٌ \Over{كح} يومًا ورُبْع يوم فيُضاف الربْع الى الربْع ثلٰث احوال مُتَوَالِيَات وتُكْبَس السنة في الرابعة فيكون فيها سُباط \Over{كط} يومًا آذَارُ \Over{لا} يومًا نِيسَانُ \Over{ل} يومًا أَيَّارُ \Over{لا} يومًا حَزِيرَانُ \Over{ل}\Ln{15} يومًا تَمُّوزُ \Over{لا} يومًا آبُ \Over{لا} يومًا فجميع ايّام السنة العَجَمِيّة \Over{شسه} يومًا ورُبْع يوم وفي السنة الكَبِيسَة \Over{شسو} وهي السنة التي يكون فيها سُباط من تسعة وعشرين كاملة إِن شاء اللّٰه. \Fo{f. 68v.}﴿ أسْماء شهور الفُرْس ﴾ فَرْوَرْدِين\PrNote{1}{100}{Cod. semper \AR{افروزدين}; Plato: Afrosdmeh, Efrosdmeth, Affrosdmec, Effrosdimec, cet.} ماه ]اوّل يوم منه النَّيْرُوز[\PrNote{2}{100}{Haec in cod. post \AR{اردبهشت ماه} leguntur.} أَرْدِبِهِشْت\PrNote{3}{100}{Cod. \AR{ارديهشت}} ماه خُرْدَاذ ماه تِيرْماه مُرْدَاذ ماه\PrNote{4}{100}{Cod. \AR{امرداذماه}} شَهْرِيوَرْ ماه\PrNote{5}{100}{Cod. \AR{شهريرماه}} مِهْرماه آبان ماه اليوم السادس والعشرون من آبان ماه الفَرْوَرْدَجَان\PrNote{6}{100}{Cod. \AR{الفرودجان}} وهي عشرة ايّام خمسة منها بَقيّة آبان ماه الى الثلَثين الواجبة له وخمسة ايّام تُطْرَح ولا تُعَدّ من الشهور واليوم السادس عشر\PrNote{7}{100}{Cod. \AR{وعشرين}} من مِهْر\Ln{20} ماه المِهْرَجان آذَرْماه دَيْماه بَهْمَن ماه إِسْفَنْدَارْمَذْ ماه وكلّ شهر منها ثلثون يومًا وخمسة بعد آبان ماه \Ar{101}زيادة مَلْقِيّة فجميع ايّام السنة الفارِسيّة ثلثمائة وخمسة وستّون يومًا بِلا كَسْر فيها إِن شاء اللّٰه. ﴿ أسْمَاء شهور القِبّط ﴾ تُوت بابَه أَتُور كِيَهْك طُوبَه أَمْشِير\PrNote{1}{101}{Cod. \AR{امسير}} بَرْمَهَات بَرْمُوذَه بَشَنْس بَؤُنَه أَبِيب مِسْرَى\PrNote{2}{101}{Cod. \AR{مشرى}} كلّ شهر منها ثلثون يومًا وخمسة ايّام تُلْقَى بعد الشهور تسمَّى اللَّواحِقَ فجميع ايّام السنة القِبْطِيّة ثلثمائة وخمسة وستّون يومًا ورُبْع يوم وفي السنة الرابعة \Over{شسو} يومًا وتأْريخ الرُّوم والقِبْط هو من مَمَات الإِسْكَنْدَرِ الماقَذُونِيّ لأَهْل مِصْرَ وللرُّوم من سِنِي ذي القَرْنَيْن الإِسْكَنْدَر وبينهما اثنتا عشرة سنة مصريّة.\Ln{5} ﴿ فإِذا اردتَ انْ تعرِف ﴾ بسِنِي الهِجْرَة رَأْس كلّ شهر تُريد من سني العَرَب فخُذْ سني الهجرة التامّة فٱضْرِبْها في ثلثمائة واربعة وخمسين يومًا وخُمْس وسُدْس يوم فما بلغ ٱنْظُرْهُ فإِن وقَع فيه كَسْر وذلك الكسر اقلّ من نصف يوم فأَسْقِطْه ولا تعتَدّ به وإِن كان أكثر من نصف يوم فٱحْتَسِبْ به يومًا وزِدْه فيما يجتمع من الأيّام فما بلغ عدد الأيّام فهو ما مَضَى من اوّل الهجرة الى آخِر تلك السنة التامّة من الايّام وهو الأَصْل فٱحْفَظْه ثمّ خُذْ هذا الأَصْل وزِدْ عليه خمسة ايّام وأَلْقِ المجتمع سبعةً بسبعة\Ln{10} \Fo{f. 69r.}فما بَقِيَ دون سبعة او سبعة فهو علامة السنة المستَقْبِلة فألْقِه من يوم الأَحَد يخرُج بك الحساب الى اليوم الذي يدخُل به المحرّم من السنة التي انت فيها وهي المنكسِرَة. ﴿ وإِن أرَدْت غيره من الشهور ﴾ فزِدْ على علامة السنة لِمَا مَضَى من شهور السنة التامّة لشهر يوْمَيْن ولشهر آخَر يومًا يكون ذلك لكلّ شهرَيْن تامَّيْن من الشهور القمريّة ثلثة ايّام فإِنْ كان شهر واحد او بقي شهر مُفْرَد فخُذْ له يوْمَيْن ثمّ ألْقِ ذلك سبعةً سبعةً وأَلْقِ ما يَبْقَى دون سبعة او سبعة من يوم الأَحَد يَقِفْ بك الحساب\Ln{15} في اليوم الذي يدخُل به ذلك الشهر الذي طلَبْتَ علامتَه. وهذا هو الحساب الذي يُعْمَل عليه في الزِّيجَات والتَّوَارِيخ فلا تَتَعَدَّه\PrNote{3}{101}{Cod. \AR{تتعداه}} الى غيره زاد او نقَص. ﴿ وإِن اردتَّ أن تعرِف اوائل الشهور الروميّة ﴾ بتأْريخ ذي القَرْنَيْن على ابْتِدَاء المِصْرِيّين فخُذْ سِني ذي القرْنين التامَّة فزِدْ عليها رُبْعها فما بلَغ إِن وقَع فيه كَسْر فلا تعتَدّ به زاد على النصف او نقَص منه ثمّ ٱضْرِبْ مَبْلَغ ذلك في ثلثمائة وخمسة وستّين يومًا وأَلْقِ ما بلَغ ذلك سبعةً سبعةً فما بقي دون سبعة او سبعة فهو علامة السنة فأَلْقِها\Ln{20} على الرَّسْم الاوّل تخرُج الى اوّل يوم من أيْلول من السنة المستقبلة التي انت فيها فإِن وقع الكَسْرُ نِصْفًا سَوَاءً فإِنّ السنة الداخلة عليك كبيسة أَعْنِي السنةَ المستَقْبِلة وإِن زاد على النصف او نقَص بك فلا\PrNote{4}{101}{Deest in cod.}. \Ar{102}وإِن اردتَّ غيْرَ أَيْلول من الشهور فزِدْ على علامة السنة لِمَا مَضَى من السنة من الشهور التامَّة لكلّ شهر يكون ثلثين يومًا يومَيْن ولكلْ شهر يكون من احد وثلثين يومًا ثلثة ايّام ولا تَأْخُذْ لسُبَاط شيْئًا إِلّا أن تكون السنة كبيسة فتأْخذ له يومًا واحدًا فما بلَغ فأَلْقِه سبعةً سبعةً وأَجْرِ فيه على الرَّسْم المتقدِّم من الطَّرْح تخرُجْ الى اوّل يوم من الشهر الذي تُريد إِن شاء اللّٰه. \Fo{f. 69v.}﴿ وإِن اردتَّ أن تعرِف اوائل الشهور الفارِسِيَّة ﴾ بسِنِيهم المعلومة فخُذْ سِنِي يَزْدَجِرْدَ بنِ شَهْرِيَارَ\PrNote{1}{102}{Cod. \AR{سهرياز}; postea deest \AR{بن}} بن كِسْرَى مَلِك الفُرْس التامَّة فزِدْ عليها أَبَدًا ثلثة فاضرِبْها\Ln{5} في ثلثمائة وخمسة وستّين فما بلَغ فأَلْقِه\PrNote{2}{102}{Cod. addit \AR{من}} سبعةً سبعةً فما بقي دون سبعة او سبعة فألْقِه من يوم الأَحَد يكون اليوم الذي يقِف فيه العَدَد هو\PrNote{3}{102}{Cod. \AR{وهو}} اوّل يوم من فَرْوَرْدِين ماه\PrNote{4}{102}{Cod. \AR{افروزدين ماه}} وهو يوم النَّيْرُوز. وإِن اردت غيره من الشهور الفارسيّة فزدْ على علامة السنة الذي عرَفْتَ به يوم النيروز لِمَا مضى من السنة من الشهور التامَة لكلّ شهر يومَيْن غير آبان ماه فلا تَأْخُذْ منه شيئًا ثمّ أَلْقِ ذلك سبعَةً سبعةً وأَجْرِ على الرسم من إِلْقَائها من يوم الاحد\PrNote{5}{102}{Deest in cod.} وخُذِ اليوم الذي يَقِف فيه العدد مَبْدَأً للشهر الذي طلَبْتَ. ﴿ وٱعْلَمْ ﴾ انّ\Ln{10} القِبْط يتقدّمون اليونانيّين من اهل مِصْر في مَدْخَل ايلول بثلثة ايّام وهم يَسْبِقونهم في التأْريخ في كلّ اربع سِنِين بيوم ﴿ فإِذا اردت أن تعرِف رُؤُس شهور القِبْط ﴾ فخُذْ سني ذي القرنين التامّة فزِدْ عليها ابدًا ستّة\PrNote{6}{102}{Cod. \AR{سبعه}} وٱضْرِبْه في ايّام السنة فما بلَغ فأَلْقِه سبعةً سبعةً وما بقي دون سبعة او سبعة فأَجْرِه على الرَّسْم المتقدِّم فحيْثُ انتهى بك العَدَد هو اوّل يوم من ايلول وهو تُوت من السنة المستقبلة. وإِن اردت غيره من الشهور فزد على علامة السنة لِمَا مضى من السنة من الشهور التامَّة لكلّ شَهْر تامّ\Ln{15} يومَيْن فما بلغ فأَلْقِه سبعةً سبعةً وأَلْقِ ما بقي دون سبعة او سبعة من يوم الأَحَد يكون اليوم الذي تنتهي اليه بالعدد اوّل ذلك الشهر الذي تُريد فإِنِ ٱنْقَضَتِ الشهور كلّها فألْقِ بَعْدَ ذلك خمسة ايّام وحينئذٍ تدخُل السنة التي تستقبل لأنّ تلك الايّام هي اللَّوَاحِق التي لا تُعَدّ من الشهور إِن شاء اللّٰه. ﴿ وإِن اردت أن تعرِف تاريخ الرُّوم بتاريخ الهِجْرة ﴾ وهو التَّحْويل \Fo{f. 70r.}فتَعْلِمَ اليوم الذي انت فيه من شهور الروم وكَمْ سنةً لذي القَرْنَيْن فخُذِ الأصْل العَرَبِيّ الذي أَمَرْتُك بحِفْظه فزِدْ عليه ثلثمائة وسبعة عشر\Ln{20} فما بلغ فزد عليه ما مضى من السنة من الشهور العربيّة والايّام فما اجتمع فٱقْسِمْه على ثلثمائة وخمسة وستّين يومًا ورُبْع يوم فما خرج فسِنُون تامّة فزد عليها ابدًا تسعمائة واثنتين وثلثين سنة فما اجتمع فهو \Ar{103}سِنو ذي القرنين التامّة فاحفَظْها وما بقي من الايّام التي دون السنة فأَلْقِ منها لكلّ شهر عدد ايّامه وٱبْدَأْ من ايلول فما حصَل فشهور تامّة وما لم يُتِمّ شَهْرًا فهو ما مضى من الشهر الذي انتهيْتَ اليه وهو الشهر المستقبل الذي انت فيه من الايّام فإِنْ فضِل معك كَسْر فلا تَعْتَدّ به وإِن وقع الكسْر نِصْفًا سَوَاءً فتلك السنة التي انت فيها وهي السنة المستقبلة التي لم تدخُلْ في عدد السِّنِين التي حفِظْتَّ كبيسة فخذ لسُبَاط في تلك السنة تسعة وعشرين يومًا كاملة إِن شاء اللّٰه. ﴿ وإِن اردت أن تعْلَم تاريخ\Ln{5} القبط من قِبَل تاريخ الروم بالحقيقة ﴾ فخذ سني ذي القرنين مع السنة التي انت فيها ولو لم يدخُلْ منها إِلّا يوم واحد ثمّ أَلْقِ من ذلك مائتَيْن وسبعة وثمانين فما بقي فخذ رُبْعه فإِن وقَع فيه كسْر فلا تعتَدّ به او لم يقَعْ فيه كسر فإِنّ تلك السنة التي انت فيها كبيسة فإِذا لم يقَعْ كسر فألْقِ ممّا يجتمع لك من الأَرْباع يومًا واحدًا الّا أن ينقضِيَ سُبَاط فإِذا ما انقضى سُباط فزد ذلك اليوم الى الارباع فما حصَل فزد عليه ابدًا ثلثة ايّام التي بها تتقدّم القِبْط لليونانيّين في مَدْخَل ايلول وهو تُوت فما بلغ فزد عليه من\Ln{10} اوّل ايلول الى اليوم الذي انت فيه فإِن زاد ذلك على \Over{شسه} فألْقِها منه أَعْني ألْقِ منه \Over{شسه} وزد على سني ذي القرنين التي معك سنة تامّة. \Fo{f. 70v.}وإِن كانت السنة كَبِيسَةً وكان سُباط قد انقضى فخذ \Over{كط} يومًا وألقِ ممّا اجتمع لك من الأيّام \Over{شسو} يومًا فما بقي من الأيّام بَعْدَ ذلك فهو ما مضى من ايّام القِبْط من تلك السنة التي انت فيها من سني القبط فألْقِ لكلّ شهر ثلثين يومًا وٱبْدَأْ من توت فما خَرَجَ فشهور تامّة وما بقي دون ثلثين فهو ما مضى من ايّام الشهر الذي انت فيه من شهور القبط وبهذا\Ln{15} التأْريخ تُسْتَخْرَج حركات الكواكب بقانون ثاوُن بَعْدَ أن يُزَاد على السنين \Over{يب} سنة لتكون من مَمَات الاسكندر الماقَذُونيّ ولا تُدْخِل الشهر الاوّل المرسوم في الجداول في عدد الشهور. ﴿ وإِن اردت أن تعرِف تاريخ الفُرْس من قِبَل تاريخ الهِجْرَة ﴾ بالحِساب فخذ الأَصْل العربيّ الذي أمَرْتُك بحِفْظه فزد عليه لِمَا مضى من السنة لشهر ثلثين يومًا ولشهر تسعة وعشرين يومًا وزد على ذلك ايضًا ما مضى من الشهر العربيّ الذي انت فيه من الايّام فما بلغ فهو ما مضى من اوّل الهِجْرة الى اليوم الذي اردت من\Ln{20} عَدَد الايّام فانقُصْ من ذلك ثلثة آلاف وستّمائة واربعة وعشرين يومًا وهي التي بين الهجرة وبين يَزْدَجِرْدَ من الايّام فما بقي فاقسِمْه على \Over{شسه} فما خرَج فسِنُون تامّة من مَوْت يَزْدَجِرْد وما بقي دون \Over{شسه} فخُذْ لكلّ شهر عدد ايّامه وٱبْدَأْ بفَرْوَرْدِين ماه\PrNote{1}{103}{Cod. \AR{بافروزدين ماه}} فاليوم الذي تنتهي اليه هو اليوم الماضي من \Ar{104}ذلك الشهر المستَقْبِل الذي اردتَّ من شهور الفُرْس واذا عدَدْتَّ آبان ماه فاحسِبْ له خمسة وثلثين يومًا وذلك للخمسة الايّام اللَّوَاحِق التي تُضَاف معه اعني تُطْرَح بَعْدَه ولا يُعْتَدّ بها والذي يَتْلُو اليوم الذي يَتِمُّ به عددُ ايّام السنة الفارسيّة من الايّام فيه يوم النَّيْرُوز من شهور الفُرْس\PrNote{1}{104}{Cod. \AR{العرب}} فاعْلَمْ ذلك وتَفَهَّمْه تَجِدِ الصَّوَاب إِن شاء اللّٰه. \Fo{f. 71r.}﴿ وإِن اردت أن تعرِف تاريخ الهِجْرَة من قِبَل تاريخ الرُّوم ﴾ على ابتداء المِصْرِيّين فانقُصْ من سني ذي القَرْنَيْن التامّة تسعمائة واثنتين وثلثين سنة فما بقي فاضربْه\Ln{5} في ثلثمائة وخمسة وستّين يومًا ورُبْع يوم فإِن وقع كَسْر فاحفَظْه ثمّ انقُصْ ممّا يجتمِع لك من الايّام ثلثمائة وسبعة عشر يومًا فما بقي فزِدْ عليه ما مضى من السنة التي انت فيها من اوّل أَيْلُول الى اليوم الذي انت فيه فما بلَغ فهو الذي مضى من الايّام من اوّل سنة الهِجْرة الى اليوم الذي اردتَّ فاقسِمْه على \Over{شند} يومًا وخُمْس وسُدْس يوم فما حصَل فسِنُون تامّة مَضَتْ من اوّل الهجرة وما بقي دون ذلك إِن كان فيه كَسْر وكان اقلّ من نصف فأَلْقِه ولا تَعْتَدّ به وإِن كان اكثر من نصف فتَمِّمْ يومًا\PrNote{2}{104}{Cod. \AR{فتمه يوم}} وزدْه\Ln{10} على الايّام ثُمَّ أخْرِج الايّام من المحرَّم لكلّ شهر عدد ايّامه وهو شهر \Over{ل} يومًا وشهر \Over{كط} يومًا فما خَرَجَ فشُهُور تامّة ماضية من السنة المُقْبِلة أعْني المُسْتَقْبِلة التي انت فيها من سني الهجرة وهي التي لم تَدْخُلْ في عدد السنين وما بقي من الايّام دون شهر فهو ما مضى من ذلك الشهر الذي انت فيه من شهور العَرَب. ﴿ وإِن طلَبْت تاريخ الهجرة من تاريخ الفُرْس ﴾ فخذ سني يَزْدَجِرْدَ التامّة فاضْرِبْها في \Over{شسه} يومًا فما بلغ فزِدْ عليه من اوّل فَرْوَرْدِين ماه\PrNote{3}{104}{Cod. \AR{افروزدين ماه}} الى اليوم الذي تُريد فما اجتمع فزد عليه ثلثة آلاف وستّمائة واربعة وعشرين\Ln{15} فما بلغ فهو ما مضى من اوّل الهجرة من الايّام فاجعَلْه سِنِينَ عَرَبيّة على الرَّسْم المتقدِّم. ﴿ وإِن اردت أن تعلَم ما مضى لتاريخ الفرْس من قِبَل تاريخ الرُّوم ﴾ بالحساب فخذ سني ذي القرنين التامَّة وأَلْقِ منها تسعمائة وثلثًا واربعين سنة فما بقي فهي السنين التي تُريد فاحفَظْها ثمّ خُذْ رُبْعها فإِن وقع فيه كَسْر فلا تَعْتَدّ به فما بلَغَتْ \Fo{f. 71v.}ايّام الأرْباع فزِدْ عليها أبدًا سبعة وسبعين يومًا فما بلغ فزد عليه من اوّل ايلول الى اليوم الذي تُريد فإِن كان ما يجتمع اكثر من \Over{شسه} يومًا فألْقِ منه \Over{شسه} يومًا وزد على تلك السنين\Ln{20} التي حفِظْت سنة أُخْرَى وما بقي من الايّام فألْقِ لكلّ شهر عدد ايّامه وٱبْدَأْ من اوّل فَرْوَرْدِين ماه\PrNote{4}{104}{Cod. \AR{افروزدين ماه}} على الرسم المتقدِّم فإِنْ وَقَعَ الكسر الذي يحصُل من الارباع ثلثة ارباع فتلك السنة كبيسة فخذ \Ar{105}لسُبَاط فيها \Over{كط} يومًا وإِنِ ٱحْتَجْتَ أن تعرِف ايّ يوم يقع فيه\PrNote{1}{105}{Deest in codice.} النَّيْرُوز من السنة المستقبلة من شهور الرُّوم فخذ ما يجتمع من الارباع مع السبعة والسبعين فانقصْه أَبَدًا من \Over{شسو} فما بقي فالقِهِ من أَيْلُول لكلّ شهر عدد ايّامه فاليوم الذي تنتهي اليه من ذلك الشهر الروميّ هو يوم النيروز وهو اوّل يوم من السنة المستقباة التي انت فيها من سني الفُرْس وما بعد النيروز من ايّام الفُرْس وشهورهم فعلى ما قد وصَفْتُ. ﴿ وإِن اردت أن تعلَم ما مضى لتأْريخ الروم من قِبَل تأْريخ الفرس ﴾ بالحساب فخذ سني الفُرْس\Ln{5} التامّة فاضْرِبْها في \Over{شسه} يومًا وزد على ذلك من اوّل فَرْوَرْدِين\PrNote{2}{105}{Cod. \AR{افروزدين}} ماه الى اليوم الذي تُريده فما بلَغ فاقسِمْه على \Over{شسه} يومًا ورُبْع يوم فما حصَل فسِنُون تامّة فزد عليها تسعمائة وثلثًا واربعين سنة فما بلَغ فهو سِنُو ذي القرنين التامّة وما بقي من الايّام فألْقِه من ايلول لكلّ شهر عدد ايّامه ولا تَعْتَدّ بكَسْر فإِن لم يَبْقَ كسر فالسنة كبيسة فأَخْرِج لسُباط تلك السنة \Over{كط} يومًا. ﴿ وان اردت ان تعلم تأْريخ الروم يتأريخ القِبْط ﴾ فخُذْ سني القِبْط وهي سني ذي القرنين المصريّة التامّة فأَلْقِ منها مائتَيْنِ وسبعة وثمانين\Ln{10} واعرِف رُبْع ما يبقى فما كان فانقُصْه من الايّام الماضية من السنة المستقبلة التي انت فيها من سني \Fo{f. 72r.}القبط من اوّل تُوتَ الى اليوم الذي تُريده فما بقي فأَلْقِ منه ثلثة ايّام وما بقي فأَلقه من اوّل أيْلُول فحيْثُ بلغْتَ فهو اليوم الماضي من الشهر الروميّ الذي انت فيه. وان كانت ايّام الارباع اكثر من الايّام التي تجتمع من اوّل تُوت فانقُصْ من سني القِبْط سنة وزد على الايّام التي معك \Over{شسه} يومًا وانقص منها تلك الايّام التي تحصُل من الارباع وما بقي فأَخْرِجْه من ايْلول على الرَّسْم المتقدِّم واذا\Ln{15} وقع في الارباع كسر فلا تَعْتَدّ به. ﴿ وان زِدْتَّ على سني القِبْط التامّة ﴾ \Over{يب} سنة تكون من مَمَات الإِسْكَنْدَر الماقَذُونيّ ثمّ زِدْت على ذلك اربعمائة واربعًا وعشرين سنة مِصْرِيّة كان الذي يجتمع من ذلك هو سِنُو كتاب بطلميوس الذي عمِل عليه في استخراج الحركات وهو من اوّل مُلْك بُخْتَنَصَّرَ الاوّل الى السنة التي تنتهي اليها من سني القِبْط وايّامهم التي من السنة المستقبلة. ﴿ وقد جعَلنا لتأْريخ العَرَب والرُّوم ﴾ جداول يُعْرَف بعضها ببعض وجداول يُعْرف بها اوائل شُهُورهم وبَيَّنَّا العَمَل\Ln{20} بها عند تلك الجداول لتسهُل المَعْرِفة بما يُحْتَاج اليه من ذلك في كلّ وقت تُريده إِن شاء اللّٰه.

\ArHead{الباب الثالث والثلثون}{33}{في معرفة موضع الشمس الاوسط والحقّيّ الذي تُرَى\PrNote{1}{106}{Cod. \AR{يرا}} فيه من فلك البروج بتأْريخ الروم والعرب.\Ln{5}\Ar{106}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\104\86\053 \86\110\86\047\86\104\86\053\86\104\86\053\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\110\86\066\86\071 \86\047\86\104\86\064\86\105\86\063 \86\047\86\104\86\047\86\110\86\063\86\067 \86\110\86\047\86\104\86\055\86\102\86\121\86\112\86\121 \86\047\86\104\86\060\86\112 \86\052\86\117\86\061\86\116\86\111 \86\101\86\112\86\107 \86\105\86\106 \86\101\86\104\86\103 \86\047\86\104\86\050\86\061\86\110\86\054 \86\050\86\052\86\043\86\122\86\061\86\112\86\056 \86\047\86\104\86\061\86\110\86\105 \86\110\86\047\86\104\86\071\86\061\86\050.}{\AR{الباب} 33}

قال اذا اردتَّ ان تعلَم مَوْضِع الشمس من فلك البروج بتأْريخ الروم فٱمْسِكْ سِنِي ذي القَرْنَيْن التامّة ولا تُدْخِلِ السنة المنكَسِرَة التي انت فيها في العدد حتّى ينقضِيَ آخِر يوم من سُباط وَقْتَ انتصاف النهار منه وحينئذٍ تُدْخِلها في العدد ثمّ اطلُبْ مِثْل عدد السِّنِين التي معك في سَطْر العدد في جداول السنين المجموعة الروميّة المتفاضِلة بعشرين عشرين سنة فحيْثُ ما أَصَبْتَ مثله او ما هو اقرب اليه ممّا هو اقلّ منه فخُذْ ما بإِزائه من الدَّرَج والدقائق والثواني المرسومة في جَدْوَل وَسَط الشمس\Ln{10} \Fo{f. 72v.}فأَثْبِتْها ثمّ انقُص السنين التي وجدتَّ في الجَدْوَل من السنين التي كانت معك فما بقي فهو سِنُون مبسوطة فاطلُبْ مثلها في سَطْر العدد من جداول السنين الروميّة المبسوطة وخذ ما بإِزائه ايضًا في جَدْوَل وَسَط الشمس من الدرج والدقائق والثواني فأَثْبِتْ كلَّ جِنْس تحت جنْسه تحت الذي اثبَتَّ اوّلًا ثمَّ اطلُب في جَدْوَل الشهور الروميّة ٱسْمَ الشَّهْر الروميّ التامّ الذي قَبْلَ الشهر الذي انت فيه وخذ ما بإِزائه في جَدْوَل وَسَط الشمس وأَثْبِتْ تلك الدَّرَج والدقائق والثواني تحت الذي أَثْبَتَّه قَبْلُ\Ln{15} كلَّ جِنْس تحت جنسه ثمّ أَدْخِلْ عند ذلك عدد الايّام الماضية من الشهر الذي انت فيه من شهور الروم في جَدْوَل الأيّام من جَدْوَل وَسَط الشمس وخذ ما بإِزائه ايضًا من الدرج والدقائق والثواني وأَثْبِتْها مع الذي اثبتَّ من الثلٰث الجِهات المتقدِّم ذكرها ثمّ ٱبْدَأْ بلَقْط الثواني فأَجْمِلْها ثمّ أَلْق منها\PrNote{2}{106}{Cod. \AR{القها من}} ستّين وٱحسِبْ لكُلّ مَرَّة تُلْقِيها دقيقةً وٱرفَعْ ذلك الى الدقائق وما بقي دون الستّين فأَثْبِتْه تحت الثواني ثمّ أَجْمِل الدقائق مع ما ارتفع اليها من قِسْمة الثواني فما بلغَتْ فأَلق منها\PrNote{3}{106}{Cod. \AR{فالقها من}} ستّين واحتسِبْ لكلّ مرّة\Ln{20} تُلْقيها دَرَجَةً وٱرْفَعْ ذلك الى الدرج وما بقي من الدقائق دون ستّين فأَثبتْه تحت الدقائق ثمّ أَجْمِل الدرج مَعَ ما ارتفع اليها من قِسْمة الدقائق فإِنْ كان ما يجتمع اكثر من دَوْر واحد او أَدْوَارًا ومِقْدَار \Ar{107}الدَّوْر \Over{شس} درجة فأَلْقِ منها الادوار وما بقي دون \Over{شس} فأَثْبِتْه تحت الدرج فما حصَل من الدرج والدقائق والثواني فهو وَسَط الشمس المجتمع من الاربعة أَبْوَاب وهو مَوْضِع الشمس بمَسِيره الأَوْسَط من فلك البروج من اوّل الحَمَل فأَلْقِ من الدرج لكلّ بُرْج ثلثين وما بقي دون ذلك فهي الدرج والدقائق والثواني الذي قَطَعَتِ الشمس من ذلك البُرْج الذي لم يُتِمّ ثلثين. \Fo{f. 73r.}﴿ وإِن اردت أن تعرِف وسط الشمس ﴾ بسني العَرَب فخذ سني الهِجْرَة مع السنة التي انت فيها فأَدْخِلْها في جداول حركة الشمس\Ln{5} في سَطْر السنين المجموعة من سني العرب وهي المتفاضلة ثلثين ثلثين وانظُرْ ما هو مثلها او ما هو اقرب اليها ممّا هو اقلّ منها بعدد المبسوطة وٱمتثِل الرَّسْم المتقدِّم الذي مَثَّلْتُ في سني الروم وفي شهورهم فما اجتمع من حركة الشمس في الأَبْوَاب الاربعة بَعْدَ إِلْقَاء الأَدْوَار يكون وَسَط الشمس والمَعْنَى واحد بأَيّ التأْريخَيْن عمِلْتَ فليكن لك هذا الوَصْف مِثَالًا تعمَلُ عليه في استخراج اوساط الكواكب الباقية والحِصَص. ﴿ فإِذا عرَفْتَ وسط الشمس ﴾ فانقُصْ بُعْدها الابعد من وَسَطها تبقَ حاصّتها فتُثْبِتها\Ln{10} تحت وسط الشمس ثمّ ادخُلْ بحاصّة الشمس الى جداول تعديل الشمس في سَطْرَيِ العَدَد وخُذْ ما بإِزائها من الدرج والدقائق والثواني المرسوم في الجَدْوَل الاوّل الذي بَعْدَ سَطْرَيِ العدد الموقَّع عليه تعديل الشمس وأثبتْها تحت الحاصّة ثمّ انظُر فإِن كانت حاصّة الشمس التي اخذتَّ بها التعديل اقلَّ من \Over{قف} درجة فانقُص التعديل من الوسط بعَيْنه وان كانت هذه الحاصّة اكثر من \Over{قف} فزِدِ التعديل على الوسط يكون ما حصَل منه بعد الزيادة او النُّقْصان موضع الشمس الحقيقيّ الذي تُرَى فيه من\Ln{15} فلك البروج فأَلْقِه من اوّل الحَمَل وأعْطِ لكلّ بُرْج ثلثين درجة يَقِف بك العدد على الثانية من الدقيقة من الدرجة من البرج التي هي فيها. ﴿ وهذا التعديل هو لوقت انتصاف النهار ﴾ بمدينة الرَّقَّة من اليوم الذي حسَبْتَ فيه فإِن كان مع الحاصّة دقائق فخذ التعديل الذي بإِزاء الدرجة التامّة فاحفَظْه واعرِف فَضْل ما بينه وبين التعديل الذي بإِزاء ما هو اكثر منه بدرجة واحدة فما بلغ فخذ منه بقَدْر تلك الدقائق من ستّين فما حصَل فانقُصْه من التعديل الذي حفِظْتَّ إِن كان هو الاكثر\Ln{20} \Fo{f. 73v.}وزده عليه ان كان هو الاقلّ فما حصَل التعديل الذي بإِزاء الدرج التامّة المحفوظة بعد الزيادة او النُّقْصان فهو التعديل المُحْكَم لتلك الحاصّة. فليكن لك ذلك مِثَالًا تعمَل عليه في سائر الدقائق التي تَجِدُ مع حاصّة القمر والكواكب إِن شاء اللّٰه. ﴿ وكان بُعْد الشمس الابعد في سنة \Over{اقصا} ﴾ لذي القرنَيْن في اوّل يوم من آذار في \Over{كب يه} من بُرْج الجَوْزَاء بالتقريب وذلك هو \Over{فب يه} من اوّل الحَمَل. \Ar{108}فإِذا اردت أن تقوّم مَوْضِع الشمس لِما قَبْلَ هذه السنة المذكورة او ما بَعْدَها فاعرِفْ فَضْل ما بين هذه السنة والسنة التي اردت التقويم فيها وخذ لكلّ ستّ وستّين سنة روميّة درجة واحدة فما حصَل من الدرج والدقائق فانقُصْه من \Over{فب يه} إِن كان وقت التقويم قبْل السنة المذكورة وزده عليها إِن كان وقت التقويم بَعْدَها فما بلَغ بُعْد الشمس بَعْدَ الزيادة او النقصان فهو بُعْدها الابعد في تلك السنة التي قوَّمْتَ فيها. ﴿ وذلك أنّ بُعْدها الابعد ﴾ يتحرَّك بحركة فلك الكواكب الثابتة التي هي على ما\Ln{5} وجَدْنا بالرَّصْد في كلّ \Over{سو} سنة روميّة دَرَجَةً. وذلك هو ايضًا في كلّ \Over{سح} سنة قمريّة درجة واحدة بالتقريب. واذا كان حِسَابك بتأْريخ العَرَب أَجْرَيْتَه على ما وَصَفْتُ لك.

\ArHead{الباب الرابع والثلثون\Ln{10}}{34}{في معرفة ساعات التقويم في كلّ بلد وهي الساعات المعتدلة وهي التي تسمَّى الساعات الوُسْطَى التي تكون من بَعْدِ انتصاف النهار بمدينة الرَّقَّة.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\061\86\047\86\050\86\071 \86\110\86\047\86\104\86\053\86\104\86\053\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\063\86\047\86\071\86\047\86\052 \86\047\86\104\86\052\86\102\86\110\86\112\86\105 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\104\86\057 \86\110\86\107\86\112 \86\047\86\104\86\063\86\047\86\071\86\047\86\052 \86\047\86\104\86\105\86\071\86\052\86\057\86\104\86\051 \86\110\86\107\86\112 \86\047\86\104\86\052\86\112 \86\052\86\063\86\105\86\116\86\121\86\111 \86\047\86\104\86\063\86\047\86\071\86\047\86\052 \86\047\86\104\86\110\86\117\86\063\86\122\86\067\86\116\86\111 \86\047\86\104\86\052\86\112 \86\052\86\103\86\110\86\106 \86\105\86\106 \86\050\86\116\86\071\86\122\86\057\86\120 \86\047\86\106\86\052\86\065\86\047\86\101 \86\047\86\104\86\106\86\107\86\047\86\061 \86\050\86\105\86\057\86\112\86\106\86\051 \86\047\86\104\86\061\86\116\86\121\86\102\86\116\86\121\86\051.}{\AR{الباب} 34}

قال إِذا اردتَّ أن تعرِف ساعات التقويم في كلّ بلد تُريده وهي الساعات التي بها تُسْتَخْرَج حركات الكواكب في هذا الكتاب إِذْ كُنَّا جعَلْنا تقويم الكواكب فيه على وقت انتصاف النهار من\Ln{15} اليوم الذي تحسِب فيه بمدينة الرَّقَّة وهو وقت انتصاف النهار من غَدٍ \Fo{f. 74r.}فصارت لذلك الساعة السابعة الزمانيّة من النهار الساعة الأُولَى من اليوم الذي يتلوه كذلك الى غُرُوب الشمس تكون السادسة منه كذلك الى السادسة من الليل تكون الثانية عشر منه كذلك الى طُلُوع الشمس من غَدٍ الى انتصاف النهار منه ينقضي ايضًا اليوم الذي يَلِيه. ﴿ فإِذا عرَفْتَ عَدَد الساعات ﴾ من وقت انتصاف النهار الى الساعة المفروضة من النهار او من الليل فٱضْرِبْ كلّ ما كان من ساعات النهار في ازمان ساعات النهار\Ln{20} المأْخوذة بجزء الشمس من درجها في الاقليم المحدود وما كان من ساعات الليل فاضربه في ازمان ساعات الليل المأْخوذة بنظيرة درجة الشمس وان كانت الساعات مُعْتَدِلَةً فاضرِبْها كلّها في \Over{يه} فما بلغ ذلك من ايّ الجهات كان فانقُص منه الدرج والدقائق المرسومة تحت جزء الشمس في جداول تعديل الايّام بلَيَالِيها المرسوم في مَطَالِع الفَلَك المستقيم في البُرْج الذي فيه الشمس فما بَقِيَ فاقسِمْه على \Ar{109}خمسة عشر فما حصَل فهو الساعات المعتدلة الوُسْطَى التي قد حُوِّلَتْ من الايّام المختلِفة الى الايّام الوُسْطَى التي بعد انتصاف النهار. فإِن كان حِسابك بمدينة الرَّقَّة فهي ساعات التقويم وإِن كان في مدينة غيرها فخذ مِقْدار ما بين الرَّقَّة وبين تلك المدينة من الطول المرسوم في جداول أطْوَال المُدُن فما كان فاقسِمْه على خمسة عشر فما حصَل من ساعة واجزاء من ساعة فهو ساعات البُعْد فاحفَظْها ثمّ انظُر فإِن كان طول المدينة اكثر من طول الرقّة الذي هو \Over{عج يه} فانقُص ساعات البُعْد من تلك الساعات\Ln{5} المعتدلة الوُسْطَى التي حصَلَتْ من بَعْدِ انتصاف النهار في تلك المدينة وذلك أنّ تلك المدينة تكون في ناحية المشرق من الرّقّة فإِن كان بُعْد المدينة هو اقلّ فزِدْ ساعات البُعْد على تلك الساعات فما كان منها بَعْدَ الزيادة او النُّقْصان فهي الساعات المعتدلة التي تكون من بَعْدِ انتصاف النهار بالرَّقَّة وهي ساعات التقويم فأدْخِلْها في جداول الساعات \Fo{f. 74v.}وخذ ما بإِزائها من حركة الشمس والقمر والكواكب فزدْها على اوساطها المستَخْرَجة لوقت انتصاف النهار من اليوم الذي تحسِب فيه. وإِن\Ln{10} كانت الساعات المفروضة قَبْلَ انتصاف النهار من اليوم الذي تحسِب فيه فانقُص من الايّام الماضية من الشهر الى اليوم الذي تحسِب فيه يومًا واحدًا ثمّ خذ الساعات من وقت انتصاف النهار من اليوم المتقدّم الى تلك الساعة المفروضة وٱمْتَثِلْ فيها ما كُنْتَ امتثلْتَ بَدْئًِّا.

\ArHead{الباب الخامس والثلثون\Ln{15}}{35}{في إِقامة الطالع والبُيُوت الاثنَيْ عشر بالساعات ومَعْرِفة الساعات من قِبَل الطالع.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\056\86\047\86\105\86\063 \86\110\86\047\86\104\86\053\86\104\86\053\86\110\86\106. \86\101\86\112 \86\045\86\120\86\102\86\047\86\105\86\051 \86\047\86\104\86\067\86\047\86\104\86\071 \86\110\86\047\86\104\86\050\86\117\86\112\86\117\86\110\86\052 \86\047\86\104\86\047\86\053\86\106\86\116\86\112\86\122 \86\071\86\064\86\061 \86\050\86\047\86\104\86\063\86\047\86\071\86\047\86\052 \86\110\86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\047\86\104\86\063\86\047\86\071\86\047\86\052 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\047\86\104\86\067\86\047\86\104\86\071.}{\AR{الباب} 35}

قال اذا اردتَّ أن تعرِف الطالِع وسائر البيوت الاثني عشر من قِبَل الساعات الماضية من النهار او من الليل وان كان ذلك قد تقدَّم ذكره في هذا الكتاب في باب مَعْرِفة الساعات من قِبَل\Ln{20} الارتفاع ذِكْرًا مُرْسَلًا فانظُر فإِن كان الوقت نهارًا فخذ الساعات من طُلُوع الشمس الى الساعة المفروضة وان كان الوقت لَيْلًا فخذها من غروب الشمس فإِن كانت من ساعات الاعتدال فٱضْرِبْها في \Over{يه} من ايّ الوقتَيْن حصَلَتْ لك أَعْني من الليْل او النهار وان كانت زمانيّة وكانت من ساعات النهار فاضربْها في أزمان ساعات النهار وان كانت من ساعات الليْل فاضربْها في أزمان ساعات الليل فما بلغتْ ازمان \Ar{110}ساعات النهار بَعْدَ الضَّرْب فزِدْه على ازمان المطالع المرسومة تحت جُزْء الشمس في الإِقْلِيم المحدود وما اجتمع من ضَرْب ساعات الليْل فزدْه على ازمان المطالع المرسومة تحت الجزء المُقابِل لجزء الشمس في الإِقْليم فما بلَغ أحَدُهما إِن كان اكثر من دَوْر فأَلْقِ منه دَوْرًا فما حصَل بَعْدَ ذلك او قَبْلَه إِن كان اقلّ من دوْر فاعرِف به الطالع ووَسَط السماء على الجِهَة المرسومة في صَدْر الكتاب وهو أن تنقُلَ العدد الذي يحصُل لك الى جداول مطالع الإِقليم وتأْخُذَ ما بإِزائها من درج \Fo{f. 75r.}البروج المُشْتَرِك على\Ln{5} تلك الجهة فما كان فهو الجزء الطالع من البُرْج الذي وجَدْتَّ العدد فيه. وكذلك تُدْخِل ذلك العَدَدَ بعَيْنه في مطالع الفلك المستقيم فتأْخُذ ما بإِزاء من درج البروج فما كان فهو جُزْء وَسَط السَّماء. فإِذا عرَفْتَ الطالع فالغارب نَظِيرُهُ وجزء الرابع نظير وَتَد وَسَط السَّماء ﴿ وإِن اردتَّ أن تعرِف الطالع ﴾ من قِبَل الساعات المأْخوذة من وقت انتصاف النهار اخذتَّ عِدَّتها من وقت انتصاف النهار\PrNote{1}{110}{Deest in cod.} الى الساعة المفروضة فإِن كانت من ساعات الاعتدال ضرَبْتَها في \Over{يه} وإِن كانت زمانيّة فاضرِبْ ما كان منها\Ln{10} من ساعات النهار في أزمان ساعات النهار وما كان من ساعات الليْل ففي أزمان ساعات الليْل فما حصَل لك من ايّ الوقتين كان فزِدْ عليه مَطالِع جزء الشمس نَفْسِهِ في الفلك المستقيم فما بلَغ عرَفْتَ به الطالع ووَسَط السماء على تلك الجهة إِن شاء اللّٰه. ﴿ وإِن اردتّ أنْ تُقِيمَ باقي البيوت الاثنَيْ عشر ﴾ فخُذْ أزمان ساعات درجة الطالع في ذلك الإِقليم فأَضْعِفْها وزدها على المطالع التي عرَفْتَ بها الطالع ووَسَط السماء وهي ازمان مطالع درجة الطالع في الاقليم فما بلغ فاطلُبْه في مطالع الفلك\Ln{15} المستقيم وخذ ما بإِزائه من دَرَج البروج فما كان فهو اوّل البيت الحادي عشر من البُرْج الذي يقَع العدد فيه ثمّ زد هذه الازمان التي عرفتَ بها اوّل البيت الحادي عشر على ازمان مطالع درجة الطالع المُضْعَفَة ايضًا فما بلغ فخذ ما بازائه من درج البروج في مطالع الفلك المستقيم فما كان فهو اوّل البيت الثاني عشر من ذلك البرج الذي وقع فيه العَدَد ثمّ زِدْ ايضًا تلك الأَزمان المضاعَفة بعيْنها على العدد الذي عرفتَ به اوّل البيت الثاني عشر وخذ ما بإِزائه في مطالع الفلك المستقيم فإِنّه يُوَافِق درجة\Ln{20} الطالع بالحقيقة. ﴿ ثمّ انقص الازمان المضاعَفة ﴾ من ستّين فما بقي فهو بَقِيّة الازمان المضاعفة \Fo{f. 75v.}ايضًا فاحفَظْها وزدها على العدد الذي عرفتَ به درجة الطالع في الفلك المستقيم وهو الذي عرَّفتُك أنّه \Ar{111}يوافق درجة الطالع فما بلغ فخذ ما بإِزائه من درج البروج في مطالع الفلك المستقيم ايضًا فما كان فهو اوّل البيت الثاني ثمّ زد بقيّة الازمان المضاعفة ايضًا على العدد الذي عرفتَ به اوّل البيت الثاني وخذ ما بإِزاء ما يجتمع من ذلك من درج البروج في مطالع الفلك المستقيم فما كان فهو اوّل البيت الثالث. وكذلك لو زِدْتَّ بقيّة الازمان على هذا العدد الذي عرفتَ به اوّل البيت الثالث لَوَافَقَ درجة الرابع. فإِذا عَرَفْتَ اوائل هذه البُيُوت فإِنّ اوّل الخامس هو نظير اوّل الحادي عشر واوّل السادس\Ln{5} هو نظير اوّل الثاني عشر\PrNote{1}{111}{Addendum est \AR{واوّل السابع هو نظير الطالع}} واوّل الثامن نظير اوّل البيت الثاني واوّل التاسع نظير اوّل الثالث ومَعْنَى النَّظِير هو الجزء المُقَابِل له على قُطْر الفَلَك المُوَازِي لمائة وثمانين درجة منه فإِذا فعَلْتَ هذا فقد قوَّمْت اوائل البيوت الاثنَيْ عشر من اجزاء البروج. ﴿ وامّا معرفة الساعات ﴾ من قِبَل الطالع فهو أن تنظُر الطالع المفروض فإِن كان فيما بين درجة الشمس الى نظيرتها على تَوَالِي البروج فالوَقْت نهارًا فإِن كانت فيما بين درجة نظيرة الشمس الى درجة الشمس فالوقت ليلًا. فإِن كان الوقت نهارًا فانقُصْ\Ln{10} مطالع درجة الشمس من مطالع درجة الطالع في الإِقْلِيم فما بَقِيَ فهو ما دار من الفلك مُنْذُ طُلوع الشمس الى طُلوع تلك الدرجة. وإِن كان الوقت ليلًا فانقُصْ ازمان مطالع نظير درجة الشمس من ازمان مطالع درجة الطالع فما بقي فهو ما دار من الفلك من مَغِيب الشمس الى طلوع تلك الدرجة فان كان الوقت نهارًا فٱقْسِم الدائر من الفلك على ازمان ساعات النهار فما خرج فساعات وما بقي فكَسْر من ساعة \Fo{f. 76r.}وإِن كان الوقت لَيْلًا فاقسِمْ ما دار من الفلك على ازمان ساعات الليل فما حصَل فهو\Ln{15} ما مَضَى من الليْل من ساعة زمانيّة. وإِن قسَمْتَ ذلك على \Over{يه} كان الذي يخرُج من ساعات الاعتدال.

\ArHead{الباب السادس والثلثون}{36}{في مَعْرِفة مَوْضِع القمر الحقيقيّ من فلك البروج.\Ln{20}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\057\86\063 \86\110\86\047\86\104\86\053\86\104\86\053\86\110\86\106. \86\101\86\112 \86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\105\86\116\86\110\86\122\86\066\86\120\86\071 \86\047\86\104\86\102\86\105\86\061 \86\047\86\104\86\055\86\102\86\112\86\102\86\112\86\121 \86\105\86\106 \86\101\86\104\86\103 \86\047\86\104\86\050\86\061\86\110\86\054.}{\AR{الباب} 36}

قال اذا اردتَّ معرفة مَوْضِع القمر الحقيقيّ الذي يُرَى فيه من فلك البروج في كلّ وقت تُريده فٱسْتَخْرِجْ وَسَط القمر وحاصَّته لليوم الذي تُريد والساعة المطلوبة على الرَّسْم الذي أَرَيْتُك من\PrNote{2}{111}{Cod. \AR{فى}} \Ar{112}الأَبْواب الاربعة وساعات التقويم واعرِفْ وَسَط الشمس ايضًا لذلك الوقت ثمّ انقُصْ وسط الشمس من وسط القمر فما بقي فأضْعِفْه فما بلَغ فهو البُعْد المُضْعَف فإِن كان اكثر من دَوْر أَلْقَيْتَ منه دَوْرًا\PrNote{1}{112}{Cod. \AR{من دور}} وادخُلْ بالباقي في سَطْرَيِ العَدَد من جداول تعديل القمر وخُذْ ما بإِزائه في الجَدْوَل الثالث والدقائق التي بازاء ذلك ايضًا في الجَدْوَل الرابع واجعَلْ كلّ واحد منهما على حَدَّته وٱسْمه أعْني أنّ الذي يحصُل في الجَدْوَل الثالث هو تعديل الحاصَّة فأَثْبِتْه تحت الحاصّة وما حصَل من الجَدْوَل الرابع فهو حِصَص\Ln{5} الاختلاف فاثبتها ناحِيَةً ثمّ انظُرْ فإِن كان البُعْد المُضْعَف الذي عرفْتَ به التعديل اقلّ من \Over{قف} درجة فزد ما حصَل لك من تعديل الحاصّة على الحاصّة وان كان اكثر من \Over{قف} درجة فانقُصْه من الحاصّة فما بلَغَتْ حاصّة القمر بعد الزيادة او النُّقْصان فهي الحاصّة المُعَدَّلة فاطلُب مِثْلها في سُطُور العدد من جداول تعديل القمر ايضًا وخذ ما بإِزائها في الجَدْوَل الخامس المرسوم عليه البُعْد الأَقْرَب فما كان فأَثْبِتْه تحت دقائق الجَدْوَل الرابع ثمّ خذ ايضًا ما بإِزاء تلك الحاصّة المعدَّلة في الجَدْوَل الثاني المرسوم\Ln{10} عليه التعديل المُفْرَد فما حصَل فهو تعديله المُفْرَد فأَثبتْه ناحِيَةً ثمّ اعرف مقدار دقائق الجَدْوَل الرابع من ستّين وسَمِّها بنِسْبَتها إِن كانت نِصْفًا او رُبْعًا او ثُلْثًا \Fo{f. 76v.}او اقلَّ من ذلك او اكثر فخذ من الذي أَثْبَتَّ في الجَدْوَل الخامس بقَدْره فما كان فزده ابدًا على التعديل المُفْرَد الذي أَثْبَتَّ فما بلغ فهو التعديل المركَّب فزد هذا التعديل المركَّب على وَسَط القمر اذا زادت حاصَّتها المعدَّلة على مائة وثمانين درجة ولو بدقيقة وانقُصْه منه اذا كانت اقلّ من \Over{قف} درجة فما بلغ وَسَط القمر بَعْدَ الزيادة عليه او النُّقْصان منه فهو\Ln{15} مَوْضِع القمر الحقيقيّ الذي يُرَى عليه من فلك البروج فأَلْقِه من اوّل الحَمَل على الرَّسْم المتقدِّم تخرُج الى الدرجة والدقيقة\PrNote{2}{112}{Cod. \AR{الدرجة و} omittit.} من البُرْج الذي هو فيه إِنْ شاء اللّٰه ﴿ ثمّ انظُر ﴾ فإِن كانت حاصّة القمر المعدَّلة اقلَّ من \Over{قف} فالقمر زائد\PrNote{3}{112}{Cod. \AR{زايدا} ut postea \AR{ناقصا}} في السَّيْر وان كانت اكثر فهو ناقص منه ومَتَى كانت من \Over{\AbjadZero{}} الى \Over{صه} كان مَسِيره اقلَّ من المسير الاوسط ومتى كانت من \Over{صه} الى \Over{قف} كان مسيره اكثر من المسير الاوسط وكذلك من \Over{قف} الى \Over{رسه} فإِنّ مسيره اكثر من مسيره الاوسط ومن \Over{رسه} الى تمام الدَوْرة اقلّ من المسير\Ln{20} الاوسط وكذلك الشمس ايضًا على هذا الرَّسْم.

\ArHead{الباب السابع والثلاثون}{37}{في مَعْرِفة موضع العَقْد الشَّماليّ ويُسمَّى رأْس الجَوْزَهَر.\Ln{5}\Ar{113}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\050\86\071 \86\110\86\047\86\104\86\053\86\104\86\047\86\053\86\110\86\106. \86\101\86\112 \86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\105\86\110\86\066\86\071 \86\047\86\104\86\071\86\116\86\102\86\122\86\057 \86\047\86\104\86\064\86\116\86\121\86\105\86\047\86\104\86\112\86\121 \86\110\86\112\86\117\86\063\86\105\86\116\86\121\86\111 \86\061\86\043\86\122\86\063 \86\047\86\104\86\054\86\116\86\110\86\122\86\062\86\116\86\107\86\116\86\061.}{\AR{الباب} 37}

قال اذا اردتَّ أن تعرِف موضع العَقْد الشَّماليّ ويُسَمَّى الرَّأْسَ فاستخرِجْ وَسَطه للوقت المطلوب على الرسم المذكور في استخراج الاوساط فما بلغ فانقُصْه أَبَدًا من \Over{شس} درجة فما بقي فهو موضع العَقْد الشماليّ من فلك البروج. فأَلْقِه من اوّل الحَمَل على الرسْم وامّا موضع العَقْد الجَنُوبيّ ويُسَمَّى الذَّنَبَ فإِنّه يقَع على\PrNote{1}{113}{Cod. addit \AR{نصف}} قُطْر فَلَكه وهو الجُزْء المُقابِل لجزء الرأْس درجةً بدرجةٍ لا يَزُوغ\PrNote{2}{113}{Cod. \AR{يروغ}} عنه.\Ln{10}

\ArHead{الباب الثامن والثلاثون}{38}{في معرفة عَرْض القمر عن نِطاق البروج وجِهاتها.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\105\86\106 \86\110\86\047\86\104\86\053\86\104\86\047\86\053\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\071\86\116\86\061\86\122\86\066 \86\047\86\104\86\102\86\105\86\061 \86\071\86\106 \86\106\86\120\86\067\86\047\86\102 \86\047\86\104\86\050\86\061\86\110\86\054 \86\110\86\054\86\120\86\107\86\047\86\052\86\107\86\047.}{\AR{الباب} 38}

قال اذا اردتَّ أن تعرِف عَرْض القمر وهو بُعْده عن نِطاق البروج فانقُصْ موضع الرأْس المقوَّم\Ln{15} من موضع القمر المقوَّم الحقيقيّ فما بقي فهو حِصّة العرض. وإِن شئْتَ \Fo{f. 77r.}فزد على موضع القمر الحقيقيّ وَسَط الرأْس فما بلغ ان كان اكثر من دَوْر القيْتَ منه دَوْرًا فما حصَل بَعْدُ او قَبْلُ فهو حِصّة العرض والمَعْنَى في الأمْرَيْن واحد. فإِذا عَرَفْتَ حِصّة العرض بأَيّ الجِهَتَيْن كان فأَدْخِلْها في سَطْرَيِ العَدَد من جداول تعديل القمر وخذ ما بإِزائها في الجَدْوَل السادس المُوَقَّع عليه عرض القمر فما حصَل فهو عرضه في ذلك الوقت. ﴿ وإِن شئْتَ ﴾ أن تعلَم ذلك حِسَابًا فخُذْ وَتَر حِصّة العرض فٱضْرِبْه في\Ln{20} خمسة اجزاء وثَلَثَ عَشْرَةَ دقيقة التي هي وَتَر جميع العرض فما بلغ فٱقْسِمْه على نصف القُطْر فما حصل فقوّسْه فما بلَغَتِ القوس فهو عرض القمر. فاذا عرفتَ عرض القمر بأَيِّ الوَجْهَيْن كان فانظُرْ فإِن كانت \Ar{114}حِصّة العرض من \Over{\AbjadZero{}} الى \Over{قف} فالعرض\PrNote{1}{114}{Cod. \AR{فالاخر}} في جِهة الشَّمال من فلك البروج وإِن كانت من \Over{قف} الى \Over{شس} فالعرض في جِهة الجَنُوب. واذا اردتَّ ان تعلَم صاعد هو أمْ هابِط في جهته فانظُر فإِن كانت حِصّة العرض من \Over{\AbjadZero{}} الى \Over{ص} فالقمر زائد\PrNote{2}{114}{Cod. hic et infra \AR{زايدا}, \AR{صاعدا}, \AR{هابطا} (ut \AR{١١٢}, 18).} في العرض صاعد في الشمال وان كانت من \Over{ص} الى \Over{قف} فهو ناقص في العرض هابط من الشمال ومن \Over{قف} الى \Over{رع} زائد في العرض هابط في\PrNote{3}{114}{Cod. \AR{من}} الجَنوب ومن \Over{رع} الى \Over{شس} ناقص في العرض صاعد من الجَنوب. وبالجُمْلة إِنّ القمر اذا فارَقَ الرأْس فهو شَماليّ الى أن\Ln{5} ينتهِيَ الى الذَّنَب فإِذا جاوَزَ الذنب فهو جَنُوبيّ الى ان ينتهي الى الرأْس لأنّ عُقْدَة الرأْس منها يكون مَجَازُه الى ناحية الشمال ومن عُقْدَة الذَّنَب يكون مجازه الى ناحية الجنوب إِن شاء اللّٰه.

\ArHead{الباب التاسع والثلاثون\Ln{10}}{39}{في معرفة اختلاف المَنْظَر الذي يَعْرِض في القمر في الطول والعرض والسَّبَب الذي عنه يعرِض ومعرفة ذلك بالحساب والجَدْوَل.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\052\86\047\86\063\86\071 \86\110\86\047\86\104\86\053\86\104\86\047\86\053\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\056\86\052\86\104\86\047\86\101 \86\047\86\104\86\105\86\116\86\106\86\122\86\070\86\116\86\061 \86\047\86\104\86\060\86\112 \86\112\86\116\86\071\86\122\86\061\86\120\86\066 \86\101\86\112 \86\047\86\104\86\102\86\105\86\061 \86\101\86\112 \86\047\86\104\86\067\86\110\86\104 \86\110\86\047\86\104\86\071\86\061\86\066 \86\110\86\047\86\104\86\063\86\116\86\121\86\050\86\116\86\050 \86\047\86\104\86\060\86\112 \86\071\86\106\86\107 \86\112\86\071\86\061\86\120\86\066 \86\110\86\105\86\071\86\061\86\101\86\051 \86\060\86\104\86\103 \86\050\86\047\86\104\86\055\86\063\86\047\86\050 \86\110\86\047\86\104\86\054\86\116\86\057\86\122\86\110\86\116\86\104.}{\AR{الباب} 39}

قال أمّا اختلاف مَنْظَر القَمَر فهو مِقْدار ما يُخالِف مَوْضِعُه الذي يُرَى فيه بالقِيَاس \Fo{f. 77v.}للموْضع الذي هو فيه بالحقيقة الذي يُدَلّ عليه بالحساب وذلك أنّ قَدْر الارض عند فلك القمر أعْظم منه عند أفلاك\Ln{15} سائر الكواكب لقُرْبه منها الى أن ينتهي الى فلك البروج فيكون قدْر الارض عنده كالنُّقْطة ولأنَّ مَرْكَز الارض هو مَرْكَز فلك البروج الذي هو مَوْضِع المَنْظَر الحقيقيّ فإِنّما يَخْتَلف المَنْظَر باختلاف ما بين مركز الارض وظَهْرها الذي هو موضع منظر الأَبْصَار ومقدار ذلك نصف قُطْر الارض ولذلك صار اختلاف المنظر في القمر اكثر منه في غيره وأَبْيَنَ للحِسّ ويقَع ذلك ويختلِف مع وُقُوعه بسَبَبَيْن مختلفَيْن احدهما من قِبَل اختلاف بُعْد القمر عن الارض والثاني من قِبَل اختلاف بُعْده\Ln{20} عن نقطة سَمْت الرُّؤُس في نواحي الفلك وذلك في دائرة الارتفاع الى ان\PrNote{4}{114}{Le- gendum potius videtur \AR{التي}; postea \AR{تجوز}} يجوز على قُطْب الأُفْق وهو سَمْت الرُّؤُس وعلى القمر والأُفْق. واذا كان الموضع الذي نقطة\PrNote{5}{114}{Melius fortasse \AR{تَقْطَعه} (Plato: abscindit); cfr. \AR{١١٥}, 18.} هذه الدائرة في النِّصْف ممّا بين \Ar{115}الجُزْء الغارب من فلك البروج وذلك بُعْد \Over{ص} عن الطالع التي هي نصف الدائرة وهي نصف المائة والثمانين وهو مِقْدار الزاوية القائمة من زَوَايَا الفلك الأَرْبع كان اختلاف المَنْظَر عند ذلك يقَع في العَرْض وَحْدَه فقَطْ دُونَ الطُّول ولا يتهيّأ ذلك أن يكون على خطّ وَسَط السماء الّا في نُقْطَتَيْن من فلك البروج وهما نقطتي المنقلبَيْن أَعْني اوّلَ السَّرَطَان واوّل الجَدْي وذلك انّ كلّ واحدة منهما اذا كانت على خطّ وَسَط السماء كانت إِحْدَى نقطتي الاعتدالَيْن اعْني اوّل الحَمَل واوّل الميزان على\Ln{5} الأُفْق الشَّرْقيّ والأُخْرَى على الأُفْق الغَرْبيّ في جميع الارض ولذلك\PrNote{1}{115}{Cod. addit \AR{ما}} كانت الزوايا الاربع كلّ واحدة منها قائمة ومقدار الزاوية القائمة تسعون جزءًا \Fo{f. 78r.}وامّا باقي اجزاء الفلك فإِنّها اذا كانت على خطّ وسط السماء اختلفت أَبْعادها عن الافق فزادت على تسعين او نقَصَتْ\PrNote{2}{115}{Cod. \AR{انقصت}} منها واختلفت الزوايا فصغُرَتْ وعظُمتْ فما كان من اجزاء فلك البروج فيما بين اوّل السَّرَطَان الى آخِر القَوْس على خطّ وسط السماء فإِنّ موضع النصف فيما بين الجزء الطالع والجزء الغارب من فلك البروج يطلُع في سائر الاقاليم مائلًا\Ln{10} عن خطّ وسط السماء الى ناحية المغرب وما كان منها هنالك فيما بين اوّل الجَدْي الى آخِر الجَوْزاء فإِنّ النصف ممّا بين\PrNote{3}{115}{Cod. \AR{يلى}} الطالع والغارب هنالك يَمِيل الى جِهَة المَشْرِق ويقَع اختلاف المَنْظَر في هٰذَيْن المَيْلَيْن في خطّ وسط السماء في الطول والعرض مَعًا. وكذلك في نواحي الفلك اذا كان بُعْد الجزء المقصود عن الطالع اكثر من \Over{ص} او اقلّ من \Over{ص} لأنّ الزاوية عند ذلك تقَعُ اقلَّ من قائمة وتكون نِسْبَة اختلاف المَنْظَر في العرض الى اختلافه في الطول كنِسْبة وَتَر الزاوية الى وَتَر ما يبقى لتَمام زاوية\Ln{15} قائمة فيقَع ضَرْب كلّ واحد من الاختلافَيْن في نفسه اذا جُمِعَا مِثْل ضرب اختلاف المَنْظَر الذي يكون فيما بين نقطة سَمْت الرُّؤُس والقمر في دائرة الارتفاع في نفسه. ويكون أَبَدًا مَيْل\PrNote{4}{115}{Cod. \AR{مثل} ut parum infra.} اختلاف المنظر في العرض الى جهة الجزء الذي تقطعه هذه الدائرة اذا كانت هي دائرة وسط السماء من نقطة سَمْت الرؤس وميْل اختلافه في الطْول الى ناحية الافْق الذي يكون جزء القمر مائلًا اليه أعْني انْ يكون القمر مائلًا بالقُرْب الى ذلك الافْق الشرقيّ او الغربيّ منه الى الآخر. والذي يقطِم الى مَعْرِفة هذا\Ln{20} الاختلاف في اكثر الأَمْر هو عِلّة الكُسُوفات الشمسيّة فإِنّه لا تُمْكِن الإِحاطة بمعرفتها دون الاحاطة بمعرفة مقدار هذا الاختلاف في كلّ مواضع الافْق. وامّا في الكسوفات القمريّة فليست لنا اليه حاجة \Ar{116}اذا كان القمر ليس هو العِلّة في كُسُوفه \Fo{f. 78v.}كما هو العلّة في كسوف الشمس وإِنّ\PrNote{1}{116}{Cod. \AR{انما}} العلّة في كسوفه غيره. وهذا الاختلاف ايضًا محسوس في الزُّهَرَة وعُطَارِدَ غيْرَ أنّه في\PrNote{2}{116}{Deest in cod.} عُطارِد اكثر لقربه من القمر ولا سيَّما اذا كان عطارد في بُعْده الاقرب فإِنّ اختلاف مَنْظَره يكون عند ذلك مثل اختلاف مَنْظَر القمر في بعده الابعد. وامّا الشمس فإِنّه فيها غير محسوس كما هو في غيرها من الثلثة المذكورة وهو على ما رَسَمَه بطلميوس بنِسْبة الواحد الى الأَلْف والمائتَيْن والعَشْرَة التي جَعَلَها بُعْد الشمس المُرْسَل عن مركز الارض.\Ln{5} ونجِدُ موضع الشمس\PrNote{3}{116}{Cod. \AR{القمر}} المَرْئِيّ مُوَافِقًا لموضع الشمس الحقيقيّ لأنّ اختلاف منظر الشمس قد دخل في حِساب الشمس في وقت الرَّصْد اذ كان إِنّما عُلِمَ حَدّ فَلك البروج وبُعْده عن معدِّل النهار برَصْد الشمس وقد كان ظهَر فيما تقدَّم أنّ نقطة البعد الابعد من الفلك القمريّ الخارج المركز ستّين جزءًا عن مركز الارض فإِذا كان نصف قُطْر الارض جزءًا واحدًا كان بعد القمر عن ظَهْر الارض عند ذلك \Over{نط} جزءًا وبهذا المقدار تكون الخمسة اجزاء والرُبْع\PrNote{4}{116}{Cod. sine articulo.} التي هي نصف قُطْر فلك التدوير خَمْسَةَ اجزاء وسُدْسًا\Ln{10} بالتقريب وقطر فلك التدوير كلّه عشرة اجزاء وثُلْثًا. ولذلك اذا كان مركز فلك التدوير في نقطة البعد الابعد من الفلك الخارج ويتهيّأ ذلك في اوقات الاجتماعات والمُقابَلات الوُسْطَى وكان القمر في نقطة البعد الابعد من فلك التدوير يكون بعده الابعد عن الارض \Over{سد ي} وهو الحَدّ الاوّل واذا كان في اسفل فلك التدوير كان بعده عن الارض \Over{نج ن}\PrNote{5}{116}{Cod. \AR{لج ن}} وهو الحدّ الثاني وامّا اذا كان مركز فلك التدوير على نقطة البعد الاقرب الذي قد كان بان أَنّ بعده عن مركز الارض \Over{لط}\PrNote{6}{116}{Cod. \AR{نط}} \Over{كب} ويكون ذلك بذلك المقدار\Ln{15} \Over{لح مج}\PrNote{7}{116}{Cod. \AR{مح مج}} وانَّما يتهيّأ ذلك في تَرْبِيعَيِ الشَّهْر اللذَيْن عن جَنْبَيِ الٱمْتِلَاء فإِذا كان القمر في أَعْلَى فلك تدويره كان بعده عن الارض \Over{مج نج}\PrNote{8}{116}{Cod. \AR{نج نج}} \Fo{f. 79r.}وهو الحَدّ الثالث واذا كان في اقرب قربه من فلك التدوير كان بعده عن الارض \Over{لج لج}\PrNote{9}{116}{Cod. \AR{نح نج}} وهو الحَدّ الرابع. وفيما بين هذه الحُدُود الاربعة حدود تكون مختلفة الأبْعاد. فإِذا اردتّ أنْ تعرِف بُعْد القمر عن الارض فخذ حاصّة القمر المعدَّلة فإِن كانت اقلَّ من \Over{قف} فاعمَلْ بها وإِن كانت اكثر من \Over{قف} فانقُصْها من \Over{شس} واعمَلْ بما يبقى ووَجْهُ العَمَل بذلك أن تنظُر فإِن كان العدد\Ln{20} الذي أَمَرْتُك ان تعمَل به اقلَّ من تسعين فخذ وَتَره ووَتَر ما يبقى لتَمامه الى تسعين فٱضرِبْ كلّ واحد من الوتريْن في \Over{ه يه} التي هي نصف قطر فلك التدوير فما اجتمع من كلّ واحد منهما فٱقسِمْه على نصف \Ar{117}القطر فما بلَغ فاحفَظْه فما حصل من وَتَر تمام العَدَد فزِدْه على ستّين فما بلغ فاضربْه في مِثْله وزد عليه ما حصل من وتر العدد مضروبًا في مثله وخذ جِذْر ما اجتمع من ذلك. وان كان العدد الذي امرتُك ان تعمَل به اكثر من تسعين فأَلْقِ منه تسعين فما بَقِيَ فاعرِف وتره ووتر ما يبقى لتمام العدد الى تسعين ثمّ اضرِبْ كلّ واحد من الوتريْن في \Over{ه يه} واقسِمْه على نصف القطر فما حصل لوتر العدد فانقُصْه من ستّين وما بقي فاضربه في مثله وزد على ما اجتمع من ذلك ما حصل لوتر تمام العدد مضروبًا في\Ln{5} مثله وخذ جِذْر ما اجتمع فما حصل من احد الجذرَيْن فهو قطر القمر اعني بعده عن مركز الارض في وقت الاجتماع والاستقبال الاوسطَيْن فانقُص من كلّ درجة من هذا البعد دقيقة فما بقي فهو بعد القمر عن الارض. وان كان القمر فيما بين الاجتماع والمقابلة من إِحْدَى\PrNote{1}{117}{Deest in cod.} الناحيتَيْن فخُذْ ما يحصُل من ضَرْب دقائق الجَدْوَل الرابع من جداول تعديل القمر في الجَدْوَل الخامس منها وهو الذي امرتُك ان تَزيده على تعديل القمر المُفْرَد في وقت التقويم وزده أَبَدًا على الخمسة اجزاء والدقيقة التي هي جُمْلة التعديل\Ln{10} المُفْرَد فما بلَغ \Fo{f. 79v.}فاعرِف وَتَره المنصَّف فما بلغ فهو نصف قطر فلك التدوير المنحرِف\PrNote{2}{117}{Multa desunt, quae restituta legantur in adnotationibus ad versionem.} فاستعْمِلْه بَدَلَ الخمسة الاجزاء والربع\PrNote{3}{117}{Cod. sine articulo.} على تلك الجِهة بعيْنها فما حصل فهو قطر القمر المعدَّل بانحراف فلك التدوير فاحفَظْه ثمّ خذ البعد المُضْعَف الذي بين الشمس والقمر بمسيرهما الاوسط فان كان من \Over{\AbjadZero{}} الى \Over{قف} فٱعْمَل به وان كان من \Over{قف} الى \Over{شس} فانقُصه من \Over{شس} واعمل بما يبقى ووَجْه العَمَل بذلك أن تنظُر فإِن كان العدد الذي تعمَل به اقلَّ من \Over{ص} فانقصه من \Over{ص} وان كان اكثر من تسعين فأَلْقِ منه تسعين واعرِف وَتَر\Ln{15} ايّ هذَيْن اتّفق لك وهو الوَتَر الاوّل واحفَظْه بهذا الٱسْم ثمّ انقُصْ ذلك العدد الذي عرفتَ وتره من تسعين واعرِف وتر ما يبقى وهو الوتر الثاني ثمّ خذ نصف قطر الفلك الخارج الذي قد ظهَر انّه \Over{مط ما} فاضرِبْه في مثله ومَبْلَغ ذلك هو أَلْفانِ واربعمائة وثمانٍ وستّون درجة وستّ وعشرون دقيقة ]ثمّ اضر[ب\PrNote{4}{117}{In cod. \AR{ب} tantum legitur.} الوَتَر الثاني في \Over{ي يط}\PrNote{5}{117}{Cod. \AR{ه يد}} التي هي مقدار ما بين المركزَيْن فما بلغ فاقسِمه على نصف القطر فما حصل فاضربه في مثله وانقُصه من الأَلْفَيْن والاربعمائة والثماني والستّين درجة والستّ والعشْرين الدقيقة\Ln{20} فما بقي فخذ جِذْره وهو الضِّلْع المعدَّل فاحفَظْه ثمّ اضرِب الوَتَر الاوّل في عشرة اجزاء وتسع عشرة دقيقة ايضًا فما بلغ فاقسمه على نصف القطر فما حصل فاحفَظْه. فإِن كان العدد الذي عمِلت به اقلَّ من \Ar{118}تسعين زدتَّ ما حفِظت على الضِّلْع المعدَّل وان كان اكثر نقَصت المحفوظ من الضلْع المعدَّل فما بلغ الضلع المعدّل بَعْدَ الزيادة او النُّقْصان فانقصه ابدًا من ستّين فما بقي فهي الحِصَّة من ضِعْف ما بين المركزَيْن فانقُصْه من قطر القمر المعدَّل بانحراف فلك التدوير فما بقي فانقص لكلّ درجة منها دقيقة وما بقي فهو بُعْد القمر عن الارض. وبذلك الرَّسْم الاوّل الذي \Fo{f. 80r.}في هذا الباب يُعْرَف بعد الشمس عن الارض اذا استعملْتَ الجزءَيْن والاربع دقائق والنصف والرُّبْع\PrNote{1}{118}{Cod. \AR{ونصف وربع}; ita infra \AR{وربع}} التي بين المركزين للشمس بَدَلَ\Ln{5} الخمسة الاجزاء والربع التي هي للقمر نصف قطر فلك التدوير فما حصَل من بُعْد الشمس عن الارض ضرَبْتَه في \Over{يح مو كد}\PrNote{2}{118}{Cod. \AR{لح مو كد}} فما بلغ فهو بُعْد الشمس عن الارض بحَسَب موضعها المعلوم بالحساب المتقدِّم الذِّكْر في الشَّكْل الصَّنَوْبَرِيّ. ﴿ فإِن اردتَّ ان تعرِف اختلاف منظر القمر ﴾ في دائرة الارتفاع فخذ ارتفاع القمر في الوقت الذي تُريد واعرِف ما ينقُص الارتفاع من تسعين وهو بعد القمر عن نقطة سَمْت الرُّؤُس فاعرِف وَتَر كلّ واحد منهما واضرِبه في دقيقة واحدة تكون كلّ درجة من الوتر دقيقة\Ln{10} وتَرْجِع الى الجزء الواحد\PrNote{3}{118}{Cod. \AR{جزو واحد}} الذي هو مقدار نصف قُطْر الارض فما حصل من دقائق وَتَر الارتفاع فانقُصْه من بُعْد القمر عن الارض فما بقي فهو البعد المعدَّل فاحفَظْه ثمّ اضرِب دقائق وتر بعد القمر عن نقطة سمت الرؤس في ستّين فما بلغ فاقسِمْه على البعد المعدَّل الذي حفِظتَّ فما حصَل فهو دقائق فقوّسْها فما بلغت القوس فهو اختلاف منظر القمر في دائرة الارتفاع التي تجوز على سمت الرؤس والقمر وقد رسَم بطلميوس قَدْر هذا الاختلاف في الجداول في الحُدُود الاربعة المذكورة للقمر وجعَله للشمس ببُعْد واحد.\Ln{15} ﴿ فإِذا اردت ان تعرف اختلاف منظر القمر ﴾ في دائرة الارتفاع بتلك الجداول التي قد رَسَمْناها في كتابنا هذا على تلك الجهة حتَّى تعلَم بذلك مَوْضِع القمر الذي يُرَى فيه من فلك البروج في الطول والعرض من قِبَل القِسِيّ والزَّوَايَا التي تحدُث من تقاطُع فلك البروج ودائرة الارتفاع فاعرِف الجزء الذي يتَّفِق في وَسَط السماء والجزء الذي يتّفق في أُفْق المَشْرِق أَعْني الجزء الطالع من اجزاء فلك البروج في الوقت الذي يتهيّأ ان يكون القمر فيه فَوْقَ الارض في الإِقليم المحدود ثمّ اعرف مقدار ما\Ln{20} بين الجزء الطالع \Fo{f. 80v.}والجزء الذي يتهيّأ في وسط السماء من اجزاء البروج وايضًا ما بين الجزء المقصود الذي فيه القمر وبين الجزء الطالع ثمّ اعرف ارتفاع الجزء الذي يتَّفِق في وَسَط السماء كما أَصِف وان \Ar{119}كان ذلك قد تقدّم في صَدْر الكتاب وهو أنْ تنظُر الى ميْل الجزء الذي في وَسَط السماء وإِن كان شَماليًّا نقصته من عرض الإِقْليم وان كان جَنوبيًّا زدته عليه فما بلغ عرض الاقليم بعد الزيادة او النقصان فانقصه من تسعين فما بقي فهو ارتفاع جزء وسط السماء فإِن كان مَيْل جزء وسط السماء شماليًّا واردتَّ أن تنقُصه من عرض البلد فوجَدتَّ عرض البلد اقلَّ من ذلك الميل فانظُر ما بينهما فانقُصْه من تسعين فما بقي فهو ارتفاع جزء وَسَط السماء عن أُفْق الشَّمال وهو حينئذٍ معكوس الحِسَاب فإِذا عرَفْتَ ما\Ln{5} وصَفْتُ لك فاضرِبْ وَتَر بُعْد الجزء المقصود عن الطالع في نِصْف القُطْر فما بلَغ فاقسِمْه على وَتَر ما بين الطالع وجزء وسط السماء فما بلغ فاضربه في وتر ارتفاع جزء وسط السماء فما بلغ فاقسمه على نصف القطر فما خرَج فقوِّسْه فما حصَلت القوس فهو ارتفاع الجزء المقصود في ذلك الوقت في ايّ الجهتين كان من الأُفْق أعْني في المَشْرِق او في المَغْرِب فاحفَظْه واحفظ وتره الذي عرفتَه به ثمّ انقُص ارتفاع الجزء المقصود من تسعين فما بقي فهو بُعْد الجزء المقصود عن نقطة سَمْت الرُّؤُس فاحفَظه فبه تعلَم\Ln{10} مِقْدار اختلاف المَنْظَر في دائرة الارتفاع من قِبَل هذه الجداول. ثمّ انظُر فإِن كان بُعْد الجزء المقصود عن الطالع تسعين درجة فإِنّ الزاويةَ قائمةٌ وعند ذلك يقَع اختلاف المَنْظَر في العَرْض فقَطْ دُونَ الطول ويكون اختلاف المنظر الذي يحصُل في دائرة الارتفاع هو اختلاف المنظر في العرض وان كان بُعْد الجزء المقصود عن الطالع اقلَّ من تسعين نقَصْتَه من تسعين وعمِلْتَ \Fo{f. 81r.}بما يبقى وإِن كان اكثر من تسعين نقصت منه تسعين وعمِلت بما يبقى. ووَجْه العَمَل بذلك أن تأْخُذ الزيادة على تسعين او النقصان\Ln{15} منها فتعرِف وَتَره وتضرِبه في وتر ارتفاع الجزء المقصود في تلك الساعة وهو الوتر الذي أَمَرْتُك بحِفْظه بٱسْمه فما بلغ فاقسِمْه على وَتَر بُعْد الجزء المقصود عن الطالع فما خرَج فاضربه في نصف القطر فما بلغ فاقسمه على وَتَر بُعْد الجزء المقصود عن نقطة سمت الرؤُس فما خرج فقَوِّسْه فما بلغت القوس فهو مقدار زاوية الطُول من جميع الزاوية الواحدة القائمة فانقُصْه من التسعين جزءًا التي هي مقدار الزاوية القائمة فما بقي فهو مقدار زاوية العَرْض فاحْفَظْ جميع ذلك على جِهَته بٱسْمه الّا أن يكون الارتفاع عن\Ln{20} أُفْق الشمال فينعكس الأَمْر وتصير القوس التي تحصُل لك من الجَدْوَل زاوية العرض وتَمامها الى تسعين زاوية الطول. ولا يتَهَيَّأُ ذلك في سائر البلاد التي يكون عرضها اكثر من الميْل وما يتَّفِق من عرض القمر اذا كان شماليًّا. ثمّ أَدْخِل بُعْد الجزء المقصود الذي فيه القمر عن نقطة سَمْت الرُّؤُس الذي امرتُك بحِفْظه الى جداول اختلاف مَنْظَر القمر في دائرة الارتفاع في سَطْر العدد المتفاضِل بجزْءَيْن وخُذْ ما \Ar{120}بإِزائه في الجداول الاربعة التي بَعْدَ جَدْوَل الشمس المرسوم عليه اختلاف منظر الشمس وهي الجدْول الثالث والرابع والخامس والسادس فأَثْبِتْ ما يحصُل من كلّ واحد منهما على جهته ثمّ خذ حاصّة القمر المعدَّلة فإِن كانت اقلَّ من \Over{قف} فخذ نصفها وان كانت اكثر من \Over{قف} فانقُصْها من \Over{شس} وخذ نصف ما يبقى فأَيّ هٰذَيْن النصفَيْن حصَل لك فأَدْخِلْه في سَطْرَيِ العَدَد من هذه الجداول وخذ ما بإِزائه من الدقائق المرسومة في الجَدْول السابع والجَدوَل الثامن المُوَقَّع عليهما فلك التدوير فما حصَل من\Ln{5} الجدْوَل السابع فاضربْه في الدقائق التي اخذتَّ \Fo{f. 81v.}من الجدْول الرابع وما حصل من الجدْول الثامن فاضرِبه في الدقائق التي أثبتَّ من الجَدْوَل السادس فما اجتمع من كلّ واحد منهما فٱقْسِمْه على ستّين فما حصَل من الجَدْوَل السابع من الدقائق فزده على الذي أَثْبَتَّ من الجَدْوَل الثالث وما حصل من الجَدْوَل الثامن من الدقائق فزده على الذي أثْبَتَّ من الجَدْوَل الخامس. وان شِئْتَ أن تعمَل بجِهَة أُخْرَى فتنظُر مقدار دقائق الجَدْوَل السابع كَمْ تكون من ستّين فما كان اخذتَّ بقَدْره ممّا اثبتَّ من\Ln{10} من الجدْول الرابع فزِدْته على ما اثبتَّ من الجَدْوَل الثالث ثمّ نظَرْتَ الى مقدار الدقائق التي حصَلَتْ من الجَدْوَل الثامن كم هو من ستّين فما كان اخذتّ بقَدْر تلك النِّسْبة من الذي اثبتَّ من الجَدْوَل السادس فزدته على الذي اثبتَّ من الجدْول الخامس والمَعْنَى واحد بأَيّ هذين عَمِلْتَ أَصَبْتَ. فما بلغ الجدْول الثالث والجدْول الخامس كلّ واحد منهما بَعْدَ الذي تَزيد عليه وهو مقدار اختلاف مَنْظَر القمر في حَدَّيِ البُعْد الابعد والبعد الاقرب من فلك التدوير في دائرة الارتفاع فاحفَظْهما واعرِف فَضْل ما\Ln{15} بينهما وهو اختلاف\PrNote{1}{120}{Cod. \AR{وهما اختلافا}} منظر القمر والشمس جميعًا. ثمّ خُذْ بُعْد القمر عن الشمس بحركتهما الوُسْطَى إِمّا من جزء الشمس الاوسط وإِمّا من الجزء المقابل له الى ايّهما كان اقرب من أمَامه او وَرَائه ليكون غاية البُعْد \Over{ص} جزءًا فما حصَل فأدْخِلْه في سَطْر العَدَد من تلك الجداول ايضًا وخذ ما بإِزائه من الدقائق المرسومة في الجدْول التاسع المُوَقَّع عليه الفلك الخارج فما كانت الدقائق فاعرِف مِقْدارها من ستّين فما كان فخذ بقَدْره من فَضْل ما بين الجدْول الثالث والجدْول الخامس المعدَّلين اللذَيْن امرتُك\Ln{20} بحِفْظهما فما حصل لك من ذلك الفضْل من الدقائق فزده ابدًا على الجَدْوَل الثالث المعدَّل الذي حفِظتَّ فما بلغ \Fo{f. 82r.}فهو اختلاف منظر الشمس والقمر جميعًا في دائرة الارتفاع بحَسَب مَوْضِع القمر وبعده \Ar{121}عن الارض فاحفَظْه ثمّ خذ ما بإِزاء قَوْس البُعْد الذي للجزء المقصود عن نقطة سمْت الرؤس ايضًا من اختلاف منظر الشمس المرسوم في الجَدْوَل الثاني فما حصل من الدقائق والثواني فزِدْ عليه ابدًا مقدار الثُّمْن منه من أَجْل ما وقَع في بُعْد الشمس عن الارض من التَّغْيِير فما بلغ فاحفَظْه ثمّ أدْخِل حاصّة الشمس الى جَدْوَل التَّقْويم ثمّ خذ ما بإِزائها في الجدْول الثالث من دقائق الحِصَص فما كان فاعرِف مقداره وٱنْسِبْه الى ستّين فما كان فخذ بقَدْره من الثلث\PrNote{1}{121}{Cod. \AR{ثلثه}} عشرة ثانية التي بها تختلِف اختلاف\Ln{5} مَنْظَر الشمس فيما بين بُعْدها الابعد والاقرب فما حصَل فزده على الذي حفِظت فما بلَغ اختلاف منظر الشمس بَعْدَ هذَيْن العَمَلَيْن فهو اختلاف منظرها\PrNote{2}{121}{Cod. \AR{منظر}} في دائرة الارتفاع بحَسَب موضعها في البعد عن الارض فانقُصْ ذلك من اختلاف منظر الشمس والقمر في دائرة الارتفاع الذي\PrNote{3}{121}{Cod. \AR{التى}} كُنْتَ حفِظتَّ في آخِر العَمَل فما بقي فهو اختلاف منظر القمر في دائرة الارتفاع وهو الذي يظْهَر للقمر عند موضع الشمس الحقيقيّ فاحفَظْه وعليه فليكن عَمَلُك ثمّ خذ زاوية الطول فاعرِف وَتَرها واضربه في اختلاف منظر القمر في\Ln{10} دائرة الارتفاع هذا الذي ذكرتُ فما بلغ فاقسِمْه على ستّين فما حصَل فهو اختلاف منظر جزء القمر في الطول فاحفَظه ثمّ خذ وَتَر زاوية العرض فاضربه في اختلاف منظر القمر في دائرة الارتفاع ايضًا وٱقْسِم ما اجتمع على ستّين فما حصَل فهو اختلاف منظر القمر\PrNote{4}{121}{Deest in cod.} في العَرْض. ﴿ وإِن شِئْتَ أن تعلَم بجِهة أُخْرَى ﴾ وذلك بأن تنظُر الى وَتَر زاوية الطول ووَتَر زاوية العرض كم تكون كلّ واحدة منهما من الستّين التي هي نصف القُطْر فما كان من شيء اخذتَّ بقَدْره من اختلاف منظر القمر في دائرة\Ln{15} الارتفاع فما حصل \Fo{f. 82v.}لزاوية الطول فهو اختلاف المنظر في الطول وما حصل لزاوية العرض فهو اختلاف المنظر في العرض وبأيّ الوَجْهَيْن عمِلْتَ فالمَعْنَى واحد في المقدارَيْن فإِذا عرَفْتَ ذلك فزد اختلاف المنظر في الطول على موضع القمر الحقيقيّ من فلك البروج اذا كان بُعْد الجزء الذي فيه القمر عن الطالع اقلَّ من تسعين لأنّ القمر حينئذٍ يكون الى أُفْق المشرِق اقربَ واذا كان بعد الجزء الذي فيه القمر عن الطالع اكثر من تسعين نقَصْتَ اختلاف المنظر في الطول من موضع القمر الحقيقيّ لأنّ القمر حينئذ\Ln{20} الى أُفْق المغرِب اقربُ فما حصَل موضع القمر بَعْدَ الزيادة او النُّقْصان فهو موضع القمر الذي يُرَى فيه من فلك البروج في مسير الطول. وأمّا اختلاف المنظر للقمر في العرض فأنّك تنظُر فإِن كان \Ar{122}موضع القمر الى ناحية الجَنوب من نقطة سَمْت الرُّؤُس اذا صار جزء القمر في وَسَط السماء فإِنّ اختلاف المنظر عند ذلك يكون الى ناحية الجنوب فإِن كان موضع القمر في دائرة وسط السماء الى ناحية الشَّمال من نقطة سمت الرؤس فإِنّ اختلاف المنظر في العرض حينئذٍ يكون الى ناحية الشمال وهو جَنوبيّ ابدًا في البلاد التي يكون عرضها اكثرَ من ميْل الشمس وما يتَّفِق من عرض القمر\PrNote{1}{122}{Deest in codice.} الشَّماليّ بالتقريب فإِذا كان عرض القمر الحَقّيّ واختلاف منظر القمر في العرض في جِهة واحدة فٱجْمَعْهما\Ln{5} جميعًا واذا كانا مختلفَيْن فانقُص الاقلّ من الاكثر واعرِفْ جِهَة ما يبقى فما حصَل بعد الجَمْع او النُّقْصان فهو عرض القمر الذي يُرَى فيه بالقِياس. ﴿ وان كان جزء القمر ﴾ المقصود على احد الأُفْقَيْن فمعلوم أنّ بعده عند ذلك عن نقطة سمْت الرُّؤُس تسعون جزءًا في دائرة الارتفاع. فإِن اردتَّ أن تعلَم زاويته على الافق الشَّرْقيّ فاعرف ميْل الجزء الذي يتَّفِق عند ذلك \Fo{f. 83r.}في وَسَط السماء فإِن كان ميْله شَماليًّا فانقصه من عرض الإِقْليم وان كان جَنوبيًّا فزده عليه فما بلغ عرض الاقليم بعد الزيادة او النقصان\Ln{10} فهو عرضه المعدَّل فاحفَظْه وانقُصْه من تسعين فما بقي فاعرف وَتَره واضربه في نصف القُطْر فما بلغ فاقسِمْه على وَتَر ما بين درجة وسط السماء ودرجة الطالع التي هي عند ذلك الدرجة المقصودة التي فيها القمر اذا كان الجزء المقصود على الأُفْق الشَّرْقيّ فما بلغ فقوّسْه فما بلَغَت القَوْس فهو مقدار زاوية الطُّول فانقُص ذلك من تسعين فما بقي فهو مقدار زاوية العرض وتكون\PrNote{2}{122}{Cod. \AR{التى تكون}} كلّ واحدة منهما\PrNote{3}{122}{Deest in cod.} الجزء المقصود على أُفْق المَشْرِق أَعْنِي به الطالع. وإِن كان عرض الإِقْليم اقلَّ من ميْل جزء وَسَط السماء\Ln{15} اذا كان الميْل شماليًّا فخذ فَضْل ما بينهما فما كان فاعرِف وَتَره واضرِبْه في نصف القُطْر فما حصَل فاقسِمه على وَتَر ما بين الطالع ووَسَط السماء فما حصل فقوّسْه فما بلغت القوْس فهو مقدار زاوية العرض وقد بَيَّنَّا ذلك فيما تقدَّم من مَعْرِفة الزَّوَايا اذا كان الميْل اكثر من عرض الإِقليم. وان كان الجزء المقصود على أُفْق المَغْرِب فاعرِف زاوية الجزء المُقَابِل له وهو الجزء الطالع حينئذٍ على تلك الجهة المرسومة التي تُعْلَم بها زاوية الجزء على افْق المشرق فما بلغ فهو زاوية ذلك الجزء على افْق\Ln{20} المغرب. ﴿ وامّا اذا كان الجزء ﴾ المقصود على خطّ وَسَط السَّماء فإِنّ بُعْدَه حينئذٍ عن نُقْطَة سَمْت الرُّؤُس يكون بمقدار ما ينقُص ارتفاع الجزء المقصود في وَسَط السماء من تسعين وزاويته تخرُج بالعَمَل \Ar{123}الذي رسَمْناه ]في الباب الاوّل من هذه الأَبواب[\PrNote{1}{123}{Ita cod. pro \AR{في اوّل هذا الباب} vel \AR{فيما تقدّم من هذا الباب}. Plato: « in primo huius capituli ».} وقَدْرها واحد في جميع الأَرْض. وإِن شِئْتَ أن تعرِفها بجهة أُخْرَى فخُذْ بُعْد الجزء المقصود عن اوّل الحَمَل او اوّل الميزان الى ايّهما كان اقرب من أَمامه او من خَلْفه لِكَيْلَا \Fo{f. 83v.}يتجاوَزَ ذلك تسعين ثمّ اعرِف وَتَر هذا البُعْد ووَتَر ما يبقى لتَمام هذا البعد الى تسعين ثمّ خذ ميْل الجزء المقصود فاعرف وتره ووتر ما يبقى لتمام ميْل الجزء المقصود الى تسعين ثمّ اضرِبْ وَتَر ميْل الجزء في وتر تمام البعد فما بلغ فاقسِمْه على وتر تمام ميْل الجزء فما خرَج فاضربه في\Ln{5} نصف القطر فما بلَغ فاقسِمْه على وتر بعد الجزء فما حصَل فقوّسْه فما بلغت القَوْس فهو مقدار زاوية الطُّول فانقُصْه من تسعين فما بقي فهو مقدار زاوية العرض في وَسَط السماء وهي ايضًا زاويته عند الافْق في موضع خطّ الاستواء. وهذه الزوايا المذكورة هي مقدار سَمْت الجزء المقصود من دائرة الأُفق اذا أَخْرَجْتَه من سَمْت الجزء الطالع او الغارب منها الى ناحية وسط السماء بحَسَب مَوْضِع الجزء المقصود وذلك أنّ القَوْس التي تكون فيما بين سمت مَطْلَع الجزء الطالع وسَمْت الجزء المقصود من دائرة الأُفْق\Ln{10} مِثْل مقدار زاوية العرض. ولأنّ اختلاف المَنْظَر الذي وَصَفْنا إِنّما يُعْلَم بهذه الجِهات على الحقيقة اذا كان القمر على نِطاق البروج فقَطْ وأمّا اذا مال عن مِنْطَقَة فلك البروج في العرض فإِنّ الزوايا والقِسِيّ تختلِف وتتغيَّر فيكون ما يقَع في اختلاف المَنْظَر من قِبَل ذلك في اكثر الأَمْر قريبًا من ستّ دقائق. وأمّا عند الكُسُوفات الشمسيّة فإِنّ اكثر ما يتهيّأ أن يقَع من قِبَل ذلك دقيقة ونصف في الفَرْط وفي المواضع الكثيرة البعد عن مُعَدِّل النهار. ﴿ فإِن اردت أن تُحْكِم ﴾ ذلك حتَّى لا يقع من قِبَله شيء من\Ln{15} التَّغْيير فخذ بعد الجزء الذي فيه القمر عن نقطة سمت الرؤس وزاوية العرض وزاوية الطول التي تحصُل لذلك الجزء ثمّ اعرِف عرض القمر الحقيقىّ وخذ وَتَره واضرِبه في وتر زاوية العرض ووتر زاوية الطول ثمّ \Fo{f. 84r.}اقسِمْ كلّ واحد منهما على نصف القطر فما حصَل لزاوية العرض فقوِّسْه فما بلَغَتِ القَوْس فانقُصه من بعد الجزء الذي فيه القمر عن نقطة سمت الرؤس اذا كان القمر الى ناحية سمت الرؤس من فلك البروج وزده عليه اذا كان فلك البروج اقرب الى سمت الرؤس من القمر فما بلغتْ قَوْس بعد الجزء\Ln{20} الذي فيه القمر عن نقطة سمت الرؤس بَعْدَ الزيادة او النُّقْصان فاعرِفْ وَتَرها واضرِبْه في مِثْله فما بلَغ فزِدْ عليه ما كان حصَل لزاوية الطول بالقِسْمة مضروبًا في نفسه فما بلَغ فخُذْ جِذْره فما بلغ فقوِّسْه \Ar{124}فما حصَلَت القَوْس فهي قوس بُعْد القمر عن نقطة سَمْت الرُّؤُس المعدَّلة فاستعْمِلْها بَدَلَ القوس الأُولَى التي لبُعْد جُزْء القمر عن نُقْطة سَمْت الرؤس. ثمّ خُذْ ايضًا ما حصَل لزاوية الطول من تلك القِسْمة\PrNote{1}{124}{Forte addendum est: \AR{فاضرِبْه في نصف القُطْر فما بلَغ فاقسِمْه على وتر بُعْد القمر عن نقطة سَمْت الرؤس المعدَّل فما حصَل}} فقَوِّسْه فما بلَغ فهو اختلاف الزاوية وإِن كانت القَوْس المعدَّلة اقلَّ من القوس الأُولَى فانقُصْ ذلك من زاوية العَرْض وزِدْه على زاوية الطول وإِن كانت القَوْس المعدَّلة اكثر من الاولى فزِدْ ذلك على زاوية العرض وانقُصْه من زاوية ]الطول[ فما حصَل من كلّ واحدة منهما بعد ذلك فهي الزاوية المعدَّلة\Ln{5} فاستَعْمِلْها بَدَلَ الزاويتَيْن الأَوَّلَتَيْن. ﴿ وان اردتَّ أَن تعرِف اقدار اختلاف مَنْظَر القمر ﴾ بالجداول التي وَضَعَها ثاوُنُ المُنَجِّم الإِسْكَنْدَرَانيّ التي قد رَسَمْناها في هذا الكتاب على الجهة التي وضَعها وهو أنّه جعَل اختلاف مَنْظَر القمر في الطُّول والعَرْض في سبعة أَقاليم على تفاضُل نِصْف ساعة في طول النهار الأَطْوَل ورَسَمَ ذلك على أنّ القمر في رُؤُس البروج بَعْدَ أن نقَص اختلاف مَنْظَر الشمس من اختلاف منظر القمر على الجهة المرسومة في كتاب بطلميوس على حَسَب الميْل الذي عَمِلَ عليه وجعَل\Ln{10} مَعْرِفة ذلك بالساعات المعْتَدِلة \Fo{f. 84v.}التي تكون لجزء القمر في بُعْده عن دائرة نصف النهار فصار مَأْخَذ اختلاف المنظر بهذه الجداول يختلِف فيما يَلي نصف النهار الذي هو خطّ وَسَط السماء في النهار والليْل ولَيْسَتْ هذه الأَقْدار كٱلتي تخرُج بعَمَل الزَّوَايا والقِسِيّ لأَسْباب شَتَّى تعترِض فيها وإِن كانت أَسْهَلَ مَأْخَذًا من تلك. فأَمّا وَجْه العَمَل بهذه الجداول فهو ما أَصِفُ أن تعرِف بُعْد الجزء الذي يكون فيه القمر عن خطّ وَسَط السماء لَيْلًا كان او نهارًا لتَعْلَم كَمْ ساعةً معْتَدِلةً يكون بُعْد جزء القمر\Ln{15} عن نصف النهار او نصف الليْل الى جِهَة المَشْرِق او المَغْرِب في أيّهما كان القمر ومَعْرِفة ذلك تكون بما أَصِفُ وهي أنْ تأْخُذ أَزْمان مَطالع الفلك المستقيم التي بإِزاء جزء وَسَط السماء وازمان مطالع الفلك المستقيم التي بإِزاء الجزء الذي فيه القمر ايضًا فتنقُص ازمان مطالع جُزْء وَسَط السماء من ازمان مَطالع جزء القمر اذا كان القمر في ناحية المشرِق من خطّ وَسَط السماء وتنقُص ازمان مطالع جزء القمر من ازمان مطالع جزء وَسَط السماء اذا كان القمر في ناحية المغرب من خطّ وَسَط السماء فما\Ln{20} حصَل من ايّ الجِهَتَيْن فاقسِمْه على \Over{يه} فما خرَج فهو ساعات بُعْد القَمر عن خطّ وَسَط السماء بساعات الاعتِدال في الجهة التي فيها القمر ثمّ انظُرْ هَلِ القمر فَوْقَ الأَرْض أوْ تَحْتَها وذلك أنّه اذا \Ar{125}كان جزء القمر فيما بين جزء الغارب وجزء الطالع ممّا يَلي وَسَط السماء فهو فوْق الارض وإِن خالَفَ ذلك كان تحت الارض. واذا علِمْتَ أنّ القمر فوق الارض فأَدْخِلْ ساعات بُعْد جزء القمر عن وَسَط السماء الى جداول اختلاف المنظر في الإِقْليم المحدود الذي يكون عرض بَلَدك اليه اقرب واطلُبْ مِثْلها في سَطْر الساعات المرسومة في جَدْوَل البُرْج الذي فيه القمر \Fo{f. 85r.}من الأُفْق وذلك أنّه اذا كان القمر فيما\PrNote{1}{125}{Cod. \AR{ما}} يَلي المغرِب من خطّ وَسَط السماء طلَبْتَ في الساعات التي بَعْدَ الزَّوَال واذا كان فيما\Ln{5} يَلي المشرِق طلبْتَ في الساعات التي قَبْلَ الزَّوَال بَعْدَ أن تكون الساعات التي معك اقلَّ من الساعات المرسومة في طَرَفَيِ الجداول التي للبُرُوج وإِنْ يَتَهَيَّأْ أن يكون اكثرَ منها إِلّا اذا كان جزء القمر تحت الارض ثمّ خُذْ ما يُقابِل تلك الساعات في جَدْوَل البُرْج الذي فيه القمر وجَدْوَل البُرْج الذي يَتْلُو بُرْج القمر من دقائق الطول ودقائق العرض المرسومة هُنَالِكَ بالتَّعْديل وذلك أنّه اذا كان مع الساعات كَسْر نظَرْتَ مِقْدَار الكَسْر من ساعة فأَخَذْتَّ بقَدْره من تفاضُل ما بين الساعة التامّة والتي هي اكثر\Ln{10} منها بساعة فما حصَل للطُّول زِدْته على الطول الذي بإِزاء الساعة إِن كان هو الاقلّ ونقَصْتَه منه إِن كان هو الاكثر وكذلك تعمَل بما حصَل للعرض ايضًا ثُمَّ تنظُر الى مقدار ما سار القمر في بُرْجه من الدَّرَج فتعرِف مقدارها من أجْزاء البرج التي هي ثلثون دَرَجَةً فما كانت من شيْء اخذتَّ بقَدْره من فَضْل ما بين دقائق الطول التي أَثْبَتَّ لبرج القمر وللبرج الذي يَتْلُوه فما حصَل زِدْتَه على دقائق الطول التي لبرج القمر إِن كانت هي الاقلَّ ونقصْتَه منها اذا كانت هي الاكثر وتفعَل في فَضْل\Ln{15} دقائق العرض مِثْلَ ذلك فما حصَلَتْ دقائق برج القمر في الطول والعرض بعد الزيادة او النُّقْصان فهي دقائق جزء القمر فاحفَظْها ثمّ أَدْخِلْ حاصَّة القمر المعدَّلة في ذلك الوَقْت في سَطْرَيِ العَدَد من جداول التَّقْويم المتفاضِلَيْن بسِتّة اجزاء وخُذْ ما بإِزائها في الجَدْوَل الرابع فما حصَل من الدقائق فاعرِف مقداره من ستّين فما كان من شيْء فخذْ بقَدْره من دقائق الطول ومن دقائق العرض فما حصَل للطول فزِدْه على الطول وما حصَل للعرض فزِدْه على العرض فما بلغَتْ دقائق الطول \Fo{f. 85v.}ودقائق العرض بَعْدَ\Ln{20} ذلك فهي الدقائق المقوَّمة بالجَدْوَل الرابع فاحفَظْها ثمّ أَدْخِلْ بُعْد ما بين الشمس والقمر بمسيرهما الأَوْسَط المُضْعَف وهو البُعْد المُضْعَف الذي ذكَرْنا في تقويم القمر في سَطْرَيِ العدد من جداول تقويم \Ar{126}المَنْظَر ايضًا وخُذْ ما بإِزائه من الجَدْوَل الخامس فما حصَل من الدقائق فاعرف مقداره من ستّين فما كان فخُذْ بقَدْره من دقائق الطول والعرض المقَوَّمَيْن بالجَدْوَل الرابع فما بلَغ كلّ واحد منهما فزِدْه على نفسه كما فعلت بَدْئًّا أَعْني ما حصَل ممّا اخذتَّ من الطول فزِدْه على الطول وما حصَل ممّا اخذتَّ من العرض فزِدْه على العرض. فما بلغ كلّ واحد منهما بَعْدَ ذلك فهو الدقائق المقَوَّمة\PrNote{1}{126}{Cod. \AR{المعدلة}} بالجَدْوَل الرابع والخامس وذلك هو اختلاف مَنْظَر القمر في الطول والعرض بحَسَب بُعْده عن الارض فاحفَظْ ذلك\Ln{5} وعليه فَلْيَكُنْ عَمَلك ثمّ اعرِفْ عرض القمر الحقيقيّ وجِهَته على ما رسَمْنا في باب مَعْرِفة عرض القمر واعرِفْ جهة اختلاف المنظر في العرض من التوقيع الذي يكون في سَطْر العرض فإِن كان عرض القمر واختلاف مَنْظَره في العرض في جهة واحدة فاجْمَعْهما جميعًا وإِن كانا مختلفَيْن فانقُصِ الأقلَّ من الاكثر واعرِف جِهَة ما يَبْقَى فما حصَل بَعْدَ الجَمْع او النقْصان فهو عرض القمر المَرْئِيّ بالقِيَاس في الجهة التي يحصُل فيها. ﴿ وامّا اختلاف المنظر في الطول ﴾ فإِنَّك تَزِيده على مَوْضِع القمر الحقّيّ اذا\Ln{10} كان بُعْد القمر عن الطالع اقلَّ من تسعين وتنقُصه منه اذا كان بعده عن الطالع اكثرَ من تسعين دَرَجَةً فما حصَل موضِع القمر الحقّيّ في الطول والعرض فهو الموضع الذي يُرَى فيه القمر من فلك البروج. وقد يُمْكِن أنْ يكون القمر فيما قَرِبَ من وَسَط السماء بمقدار ساعة فما دُونَها الى اكثر من ساعة بكَسْر \Fo{f. 86r.}الى ناحية المغرِب من وَسَط السماء بالقِيَاس وهو مائل الى ناحية المشرِق في البُعْد عن الطالع وأن يكون في ناحية المَشْرِق من وَسَط السماء على مِثْل هذا البُعْد وهو مائل الى المغرِب فتَفَقَّدِ\Ln{15} اختلاف المَنْظَر في الطُّول خاصَّةً دُونَ العرض إِذا اخذتّه من هذه الجداول فيما يَلي وَسَط السماء في الناحية التي يكون فيها اختلاف المنظر في الطول في الساعة التي تَلي الزَّوَال اقلّ من اختلافه للزَّوَال او أن يكون في الساعة الثانية من الزَّوَال اقلّ منه في الساعة الأُولَى التي تلي الزَّوَال من إِحْدَى الناحيتَيْن حتَّى تعلَم أَيْنَ يَنْبَغِي أن يَفْنَى اختلاف منظر القمر في الطول ولا يكون منه شَيْء وذلك حيْثُ يقَع بُعْد درجة القمر عن الطالع تسعين جزءًا فقط. فإِذا وقَع الأَمْر على هذه الجِهَة وكانت ساعات\Ln{20} البُعْد في الناحية التي تَفْنَى فيها دقائق الطول وفيما قرِب من وَسَط السماء فإِنّ وَجْهَ العَمَل بذلك أَنْ تَجْمَعَ دقائق الطول التي للزَّوَال والتي للساعة التي تَلِيه او لتلك التي تَلِيه والساعة التي تليها بقَدْر \Ar{127}الكَسْر الذي معك من الساعة فإِن كان الذي يحصُل لك زائدًا على الطول الأَوَّل الذي بإِزاء الساعة التامّة او ناقصًا منه فاعرِفْ زيادَتَه عليه او نُقْصَانه منه فما كان فهو اختلاف المَنْظَر للبُرْج الذي فيه القمر او البرج الذي يَتْلُوه ايّهما تَهَيَّأَ أنْ يقَع الأَمْر فيه على حَسَب ما وَصَفْنا او فيهما جميعًا ثمّ خُذْ ما بين الطول الذي لبرج القمر وللبرج الذي يتلوه من التفاضُل فاضْرِبْه في اجزاء القمر من البرج الذي هو فيه واقسِمْ ما يَجْتَمِعُ من ذلك على ثلثين فما بلَغ فزِدْه على دقائق برج القمر إِن كانت هي\Ln{5} الاقلَّ او انقُصْه منها إِن كانت هي الاكثرَ فما بلَغ فقوِّمْه بجَدْوَل التقويم الرابع والخامس على تلك الجهة وٱسْلُكْ به في الزيادة والنُّقْصان من موضِع القمر الحقّيّ ذلك المَسْلَكَ. \Fo{f. 86v.}ورُبَّمَا يتَهَيَّأُ أن يكون الذي يحصُل لبرج القمر مخالفًا للبرج الذي يَتْلُوه في الميْل الى احد الأُفْقَيْن فإِذا وقَع كذلك فاجْمَعْ ما يحصُل لكلّ واحد من البُرْجَيْن وخُذْ من ذلك بقَدْر الدرج الذي سار القمر في برجه من ثلثين فما حصَل إِن كان اكثرَ من اختلاف بُرْج القمر فخُذْ ما يَزيد عليه وإِن كان اقلَّ فخذْ ما ينقُص عنه فما\Ln{10} حصَل من الزيادة او النقصان فقَوِّمْه بالجَدْوَل الرابع والخامس على تلك الجهة وٱسْلُكْ به ذلك المَسْلَك فتكون قد عَرَفْتَ اختلاف منظر القمر على جِهَته في الطُّول والعَرْض ويكون ذلك أَقْرَبَ الى الصِّحَّة اذا كان القمر على نِطاق البروج إِن شاء اللّٰه.

\ArHead{الباب الاربعون\Ln{15}}{40}{في معرفة بعد القمر عن الارض من قِبَل اختلاف منظره في دائرة الارتفاع إِذا كان ذلك معلومًا.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\050\86\071\86\057 \86\047\86\104\86\102\86\105\86\061 \86\071\86\106 \86\047\86\104\86\047\86\061\86\066 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\047\86\056\86\052\86\104\86\047\86\101 \86\105\86\106\86\070\86\061\86\107 \86\101\86\112 \86\057\86\047\86\046\86\061\86\051 \86\047\86\104\86\047\86\061\86\052\86\101\86\047\86\071 \86\045\86\120\86\060\86\047 \86\103\86\047\86\106 \86\060\86\104\86\103 \86\105\86\071\86\104\86\110\86\105\86\113\86\047.}{\AR{الباب} 40}

قال إِذا اردتَّ أن تعلَم بُعْد القمر عن الارض من قِبَل اختلاف مَنْظَره في دائرة الارتفاع إِمّا أن يكون ذلك بالرَّصْد وإِمّا من قِبَل الجداول فزدْ على اختلاف منظر القمر المقوَّم في الطول والعرض اذا اخذْتَّه من جداول ثاوُنَ جزءًا من ثمانية عشر\PrNote{1}{127}{Cod. \AR{ثمانيه وثلثين}} منه فما بلَغ كلّ واحد من الاختلافَيْن ضرَبْتَه في مِثْلِه\Ln{20} وجَمَعْتَهما واخذتَّ جِذْر ما اجتمع فهو اختلاف منظر القمر مع الشمس في دائرة الارتفاع وإِن اخذتَّ من جداول اختلاف المنظر في دائرة الارتفاع لم تنقُص منه\PrNote{2}{127}{Cod. \AR{لم تنقصه من}} اختلاف منظر الشمس ليكون هو اختلاف منظره مع الشمس في دائرة الارتفاع. وإِن اردتَّ أَخْذَه بالرَّصْد كان أَخْذك إِيّاه على ما أَصِفُ تَرْصُد \Ar{128}ارتفاع القمر على تسعين جزءً من الطالع برُبْع عظيم او بالعِضَادَتَيْن الطويلتَيْن المذكور عَمَلهما في كتاب بطلميوس ليكون أَصَحَّ أَخْذُ الارتفاع وادَقَّ فإِذا عرفتَ ارتفاعه في ذلك المكان حفِظْتَّه ثُمَّ عرَفْتَ مَوْضِع القمر الحقّيّ من فلك البروج في الطول والعرض فعلِمْتَ بذلك بُعْده عن مُعَدِّل النهار على جهة ما شرَحْنا \Fo{f. 87r.}في صَدْر الكتاب فإِن كان بُعْده عن مُعْدِّل النهار في الشَّمال نقَصْته من عرض البَلَد المأْخوذ بالرَّصْد وإِن كان في ناحية الجَنُوب زِدْته عليه فما بلَغ عرض البَلَد بَعْدَ الزيادة او النقصان نقَصْتَه من تسعين فما\Ln{5} بَقِيَ فهو الذي يَجِبُ أن يكون ارتفاعه في وَسَط السماء ثُمّ تعلَم من قِبَل ارتفاعه في وَسَط السماء ما يَجِب أن يكون ارتفاعه اذا كان على تسعين جُزْءًا من الطالع على الجهة التي بَيَّنَّا في ارتفاع جزء القمر فتَقِيس ذلك الى ارتفاع القمر الذي عرَفْتَه بالرَّصْد وهو على بُعْد تسعين جزءًا عن الطالع فكلّ ما نقَص الارتفاع المأْخوذ بالرصْد عن الارتفاع المعلوم بالحِسَاب فهو اختلاف منظر القمر مع الشمس في دائرة الارتفاع. ويكثُر ذلك كُلَّما بَعِدَ القمر عن سَمْت الرُّؤُس وذلك اذا كان في البروج الجَنُوبيّة وخاصَّةً\Ln{10} رَأْس الجَدْي فإِنّه مع ما وَصَفْنا اذا كان عرضه في الجَنُوب كان بُعْده عن مُعَدِّل النهار مِثْلَ المَيْل كُلِّه وما يحصُل معه من عرض القمر ﴿ وكذلك ﴾ اذا كان عرضه في الشَّمال كان بُعْده عن مُعَدِّل النهار مقدار الميْل كلّه إِلّا ما يكون من عرض القمر اذا كان المَيْل والعَرْض عند ذلك فقَطْ يَخْرُجانِ من قَوْس واحدة. وأمّا رأْس السَّرَطان الذي هو مِثْلُ رَأْس الجَدْي في المَعْنَى فإِنّ اختلاف المنظر يقِلّ فيه لقُرْب القمر من سَمْت الرُّؤُس. فإِذا عرفْتَ اختلاف منظر القمر مع\PrNote{1}{128}{Cod. \AR{من}} الشمس في دائرة الارتفاع\Ln{15} فخذْ بُعْده المَرْئِيّ عن نقطة سَمْت الرُّؤُس وهو ما يَبْقَى لتمام ارتفاع القمر الى تسعين فاعرِفْ وَتَره ووَتَر ارتفاع القمر المَرْئيّ ايضًا ثُمَّ اعرف وَتَر اختلاف المنظر في دائرة الارتفاع فإِن كان اكثرَ من درجة فاجعَلْه دقائق كلَّه واحفَظْه وإِن كان اقلَّ من درجة فهو دقائق ثمّ اضرِبْ وَتَر البُعْد في نِصْف القُطْر فما بلَغ فاقسِمْه على وتر اختلاف المَنْظَر للقمر الذي رسَمْتُ لك فما حصَل\PrNote{2}{128}{Hoc loco in codice et apud Platonem haec sunt procul dubio addenda: \AR{فهو بعد القمر عن الارض}. \AR{وإِن شئت فخذ بعد القمر الحقّيّ عن نقطة سمت الرؤُس وهو ما يبقى لتمام ارتفاع القمر الحقّيّ الى تسعين فاعرف وتره ووتر ارتفاع القمر الحقّيّ ايضًا ثمّ اضرب وتر البعد في نصف القطر فما بلغ فاقسمه على وتر اختلاف المنظر للقمر الذي رسمت لك فما حصل}} فهو اجزاء فزِدْ عليها لكلّ درجة من دَرَج وَتَر الارتفاع دقيقة واحدة فما بلَغَتِ الاجزاء \Fo{f. 87v.}بَعْدَ ذلك فهي بُعْد القمر عن الارض\Ln{20} بالمقدار الذي به يكون نِصْف قُطْر الارض جُزْءًا واحدًا.

\ArHead{الباب الواحد والاربعون}{41}{في رؤية الهلال في اوائل الشهور واواخرها وسمت موضعه الذي يرى به في ارتفاعه وانخفاضه وشكل صورته على حسب ما فيه من الضوء واعتدال طرفيه وميلهما عن نطاق البروج.\Ln{5}\Ar{129}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\110\86\047\86\055\86\057 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\061\86\044\86\112\86\051 \86\047\86\104\86\107\86\104\86\047\86\104 \86\101\86\112 \86\047\86\110\86\047\86\046\86\104 \86\047\86\104\86\064\86\107\86\110\86\061 \86\110\86\047\86\110\86\047\86\056\86\061\86\107\86\047 \86\110\86\063\86\105\86\052 \86\105\86\110\86\066\86\071\86\107 \86\047\86\104\86\060\86\112 \86\112\86\061\86\111 \86\050\86\107 \86\101\86\112 \86\047\86\061\86\052\86\101\86\047\86\071\86\107 \86\110\86\047\86\106\86\056\86\101\86\047\86\066\86\107 \86\110\86\064\86\103\86\104 \86\065\86\110\86\061\86\052\86\107 \86\071\86\104\86\111 \86\055\86\063\86\050 \86\105\86\047 \86\101\86\112\86\107 \86\105\86\106 \86\047\86\104\86\066\86\110\86\041 \86\110\86\047\86\071\86\052\86\057\86\047\86\104 \86\067\86\061\86\101\86\112\86\107 \86\110\86\105\86\112\86\104\86\107\86\105\86\047 \86\071\86\106 \86\106\86\067\86\047\86\102 \86\047\86\104\86\050\86\061\86\110\86\054.}{\AR{الباب} 41}

قال ولمّا كانت المَعْرِفة برُؤْية الهِلال في اوائل الشهور واواخرها مِنْ أَنْفَعِ ما تقدَّمَتْ به المعرفة اذ كان تأْريخ العَرَب واوائل شهورهم يَجْرِي على رؤْية الأَهِلَّة وعِلْم ذلك على الحقيقة فيه بعض الصُّعُوبة من جِهات شَتَّى منها قُرْب القمر وبُعْده من الشمس وبُعْده وقُربه من الارض واختلاف عرض القمر في الجهة الشَّمالِيَّة والجَنُوبيّة ثُمَّ اختلاف المَنْظَر الذي يعرِض في طُول القمر وعَرْضه في كلّ بَلَد\Ln{10} وقَصْر مَطالِع ومَغارِب البروج في الاقاليم وطولها وكَثْرة الضَّوْء فيه وقِلَّته. ولذلك ما وقَع من الخَطأ في معرفة رُؤْية الأَهِلَّة على قَوْم التمسوا عِلْم ذلك من أَهْل زَمَاننا وقصَروا عن بُلُوغ حقائق الاشياء حتَّى توهَّموا أنّ بُعْد الكوكب عن مُعَدِّل النهار وعَرْض الكوكب يَخْرُجانِ مَعًا من قَوْس واحدة وعَمِلوا على أنّ اختلاف مَنْظَر القمر لَيْسَ من قِبَل اختلافه في دائرة الارتفاع وانّه ممّا يقَع ببُعْده عن وَسَط السماء بدَرَج البروج وضرَبوا قِسِيًّا في اوتار مع اصول تقدَّمتْ لهم لا يُوجِبُها القِيَاس ولا تصِحُّ بالبُرْهان.\Ln{15} وامّا القُدَمَاء فإِنّهم لم يكونوا مُضْطَرِّين الى عِلْم ذلك لأنّ التأْريخ عندهم والذي يَعْمَلون عليه سِنُو الشمس لأنّ اوائل الشهور القمريّة عندهم معلومة بأوقات الاجتماعات التي يدُلّ على حقيقتها الحِسَاب ولذلك ما أَلْقَوْا ذِكْرَه مع كَثْرة ما يعرِض فيه ممّا ذكرنا إِلّا بالقَوْل المُطْلَق فإِنّهم ذكَروا أنّه لا يُمْكِن أن يُرَى الهِلال لأَقَلَّ من يوم وليلة واذا تُقُصِّيَتْ أَسْبَاب الرُّؤْية وُجِدَ هذا\PrNote{1}{129}{Cod. \AR{وجدها}} القَوْل هو الأَصْل الذي يُعْمَل عليه \Fo{f. 88r.}وذلك أنّ مقدار الرؤْية الموجود بالأَرْصَاد وإِن كان مقاربًا للمقدار الذي\Ln{20} يظهَر بهذه الجهة المذكورة فإِنّه اذا مِيزَ الأَمْر فيه عُلِمَ أنّه لا يُمْكِن إِدْرَاكه على أَحَقّ حقيقته وإِنّ الذي يُدْرَك منه إِنّما\PrNote{2}{129}{Cod. \AR{وانما}} يُدْرَك بالتقريب. ولمّا كانت المَعْرِفة برُؤْية الهِلال الموجود بالرَّصْد إِنّما تصِحُّ من \Ar{130}قِبَل اقدار القِسِيّ من مُعَدِّل النهار التي تكون بين الشمس والقمر عند طُلُوع الشمس او غُرُوبها اذا رُصِدَتْ هذه القسيّ في احد الاقاليم فعِلْمُ المقدار في إِقْليم واحد واذا عُلِمَ ذلك في إِقليم واحد كان ذلك معلومًا في سائر الاقاليم هو\PrNote{1}{130}{Deest in cod.} الذي تجتمع آرَاء الناس عليه في مقدار قَوْس الرؤْية وهو على ما\PrNote{2}{130}{Deest in cod.} وجَدْنا بالرَّصْد اثْنَا عَشَرَ جُزْءًا من أزْمَان مُعَدِّل النهار بالتقريب وقد وَضَحَ أنّ مَسِير القمر اذا فارَقَ الشمسَ يكون في اليوم والليلة اذا ما أُسْقِط منه مسير الشمس الاوسط في اليوم والليلة اثْنَيْ عَشَرَ جزءًا وإِحْدَى\Ln{5} عَشْرَةَ دقيقة وهو مقدار البُعْد الذي يقَع بين الشمس والقمر بأَجْزاء البُرُوج وذلك مُوَافِقٌ لِمَا يُؤْخَذ بالرَّصْد بالتقريب اذا كانت هذه الاجزاء من معدِّل النهار ومن البَيِّن أنّ مقدار هذه الازمان المذكورة يكون قريبًا من اربعة اخماس ساعة ونَجِدُ سَبْق القمر للشمس مِثْلَ هذا المقدار من الساعة المعْتَدِلة قريبًا من خُمْسَيْ جُزْء فإِذا غابت الشمس وبينها وبين القمر أزمان معدِّل النهار احد عشر ونِصْف ورُبْع بالتقريب لم يَغِبِ القمر حتَّى تستكمل الاثنَيْ عشر جزءًا والإِحْدَى عشرة دقيقة ولذلك يكون قَوْس الرؤْية الوُسْطَى\Ln{10} على هذا القِيَاس أَحَدَ عشر جزءًا ونِصْف ورُبْع جزء من ازمان معدِّل النهار التي هي مَطالِع ومَغارِب البروج في البُلْدَان. والذي يُضِيءُ من دائرة القمر اذا كان \Fo{f. 88v.}بُعْد القمر عن الشمس بمقدار هذه الاجزاء من فلك البروج ]يكون[ قريبًا\PrNote{3}{130}{Cod. \AR{من دايرة القمر فى مقدار هذه الاجزا من فلك البروج اذا كان بعد القمر من الشمس قريبا}} من اربعة اخماس جزء اذا كان جميع دائرة القمر اثنَيْ عشر جزءًا. وقد يبعَد القمر عن الشمس اكثرَ واقلَّ من هذا المقدار في اوقات الرُّؤْيَة فيكثُر الضَّوْء فيه ويقِلّ بحَسَب اقدار البُعْد فيُرَى على اقلَّ من هذه القَوْس واكثر ومع ذلك فقد يقرَب من الارض ويبعَد عند تلك\Ln{15} الاوقات من قِبَل مَوْضِعه من فلك التدوير فيكون ذلك زيادةً في هذه الاقدار ونُقْصَانًا منها ولذلك لا يُمْكِن أنْ يُرَى الهِلال من قَوْس واحدة بعَيْنها بَلْ تكون رؤْيته من قِسِيّ مختلِفة. ﴿ فإِذا اردتَّ أن تعلَم ﴾ هَلْ يُرَى الهِلال أَمْ لا يُرَى على هذه الجهة فقَوِّمِ الشمس والقمر لوقت مَغِيب الشمس من اليوم الثاني من الاجتماع وذلك يوم تسعة وعشرين من الشَّهْر العَرَبِيّ واعرِفْ مَوْضِعهما الحقّيّ من فلك البروج في البَلَد الذي تُرِيد واعرِفْ عَرْض القمر الحقيقيّ مع ذلك وجهته ثمَّ استَخْرِجْ مقدار اختلاف\Ln{20} مَنْظَر القمر في وَقْت مَغيب الشمس في الطول والعرض على تلك الجهات حتَّى يصِحَّ لك موضع القمر المَرْئِيّ في الطول والعرض من فلك البروج وجهة العرض فإِذا عرَفْتَ ذلك فاعرِفْ بُعْده المرئيّ عن \Ar{131}معَدِّل النهار والجزء الذي يتوسَّط السماءَ معه ثمّ اعرِفْ بذلك نصف قَوْس نهار القمر وهو نِصْف مَكْثه فَوْقَ الارض على الجهة المشروحة في صَدْر الكتاب في باب معرفة بُعْد الكوكب عن مُعَدِّل النهار والجزء الذي يتوسَّط السماء معه من قِبَل عَرْض الكوكب ومَيْل الجزء الذي هو فيه وفي\PrNote{1}{131}{Cod. \AR{في}} باب معرفة نِصْف قَوْس نهار احد الكواكب من قِبَل بُعْده عن مُعَدِْل النهار فما حصَل من نصف قوس نهار القمر فزِدْه على أزمان مطالع الجزء الذي يتوسَّط السماءَ معه في الفلك المستقيم فما بلَغ \Fo{f. 89r.}فهو ازمان\Ln{5} مطالع نَظِير الدَّرَجَة التي تَغيب معها القمر\PrNote{2}{131}{Cod. \AR{الشمس}} في ذلك الإِقليم. فانقُصْ منها ازمان المطالع التي بإِزاء الجزء المقابِل لجزء الشمس في ذلك الاقليم فما بَقِيَ فهو بُعْد ما بين الشمس والقمر بدَرَج المغارب فاحفَظْه ثُمَّ اعرِفْ الجزء الحقّيّ الذي كان فيه القمر وعَرْضه الحقيقيّ وخُذْ ما بيْن جزء الشمس وبين جزء القمر الحقيقيَّيْنِ فما كان فاضرِبْه في مِثْله وزِدْ عليه عرض القمر مضروبًا في مثله وخُذْ جِذْر ما اجتمع فما بلَغ فهو بُعْد القمر عن الشمس بالتقريب. ﴿ وإِن شئتَ أن تعرِف ذلك ﴾ من قِبَل ما ذكَرْنا في صَدْر\Ln{10} الكتاب في باب معْرِفة أبْعاد ما بين الكواكب في رَسْمها في الفَلك كان أَصَحَّ وأَحْكَمَ فإِنْ كان بُعْد القمر عن الشمس ]اكثر من[ \Over{يب يا} اخذتَّ ما يَزيد على \Over{يب يا} فإِنْ كان اقلَّ عرَفْتَ ما ينقُص عنها ونسَبْتَ مقدار الزيادة او النقصان برَسْمه ثمّ نظَرْتَ كَمْ تكون تلك الزيادة او ذلك النقصان من \Over{يب يا} التي هي مقدار الضوْء الذي في القمر للرؤية فما كان من شيْء اخذتَّ بقَدْره من الزيادة او من النقصان فهو الجزء ليكون ذلك ما يَزيد قَوْس الرؤْية او تنقُص ثمّ تُدْخِل حاصَّة القمر المعدَّلة الى\Ln{15} جَدْوَل التقويم وتأْخُذ ما بإِزائها من الدقائق التي في الجَدْوَل الثالث المرسوم فيه حِصَص أَبْعاد القمر فإِن كانت تلك الدقائق ثلثين دقيقة سَوَاءً فإِنّ القمر في بُعْده الاوسط عن الارض وإِن كان ذلك الجزء برَسْم النُّقْصان زِدْتَّ ذلك على \Over{يا مه} التي هي مقدار قوْس الرؤْية فإِن كان برَسْم الزيادة نقَصْتَه من \Over{يا مه}\PrNote{3}{131}{Cod. \AR{ما مه}} وان كانت الدقائق اكثر من ثلثين او اقلَّ من ثلثين نظَرْتَ الى ما يَزيد او ينقُص عن الثلثين فعرَفْتَ مقداره من الثلثين دقيقة فما كان من شيْء اخَذْتَّ بقَدْره من الجزء فما حصَل اخذتَّ منه\Ln{20} نِصْفَ سُدْسِهِ كما يختلِف قُطْر القمر فيكون زيادته ونقصانه عن قُطْره الاوسط مقدار نِصْف \Fo{f. 89v.}سُدْس قطره الاوسط بالتقريب فما حصَل لك من نصف السُّدْس من ذلك فزِدْه على الجزء اذا\PrNote{4}{131}{Cod. \AR{واذا}} كان الجزء \Ar{132}برَسْم الزيادة وكانت دقائق الجَدْوَل الثالث اكثرَ من ثلثين وان كان دقائق الجَدْوَل الثالث اقلَّ من ثلثين فانقُصْ ذلك النِّصْف السُّدْس من الجزء وامَّا اذا كان الجزء برَسْم النُّقْصان وكانت الدقائق اكثر من ثلثين فانقُصْ ذلك النصف سُدْس الذي خرَج لك من ذلك الجزء وان كانت الدقائق اقلَّ من ثلثين فزدْه على الجزء فما بلغ الجزء بَعْدَ الزيادة او النُّقْصان فانظُرْ فإِن كان برَسْم الزيادة على \Over{يب يا} فانقُصْ ذلك من \Over{يا مه}\PrNote{1}{132}{Cod. hic et infra \AR{ما مه}} وان كان برسم النقصان فزِدْ ذلك على \Over{يا مه} فما بلَغ فهو مقدار قوس الرؤْية المعدَّل بزيادة\Ln{5} ضَوْء القمر ونُقْصانه في بُعْده عن الارض عند ذلك. فإِن كان الذي حفِظْتَ ممّا بين الشمس والقمر من درج المغارب مِثْل قَوْس الرؤْية المعدَّل\PrNote{2}{132}{Ita quoque in linea sequenti et p. \AR{١٣٣} l. 11 pro \AR{معدَّلة}. Nisi error est amanuensis, auctor ante \AR{قوس} subaudit \AR{مقدار}, quod l. 5 et p. \AR{١٣٣} l. 20 legitur.} او اكثر منه فإِنّ الهلال يُرَى وإِن كان اقلَّ من قوْس الرؤية المعدَّل فإِنَّه لا يُرَى في ذلك البَلَد. ﴿ وقد يُعِين على رؤية الهلال ﴾ صَفاءُ الجَوّ ونَقَاؤُه ويعُوق عن ذلك غِلْظه وكُدْرَته مع ما يعرِض من ذلك من تفاضُل الأَبْصار عند النَّظَر في القُوَّة والضُّعْف وقد يكون الشَّفَق غَليظًا ثُمَّ يرِقّ بَعْدَ ذلك قَبْلَ أن يَغْرُب القمر من الأُفْق ويصير في حَدّ المَغِيب\Ln{10} فيُرَى الهِلال عند ذلك من بَعْدِ وقت الرؤْية الذي يُعْمَل عليه ولذلك ينبغي أن لا يُوأَسَ من رؤْية الهِلال حتَّى يُعْلَم أنّه قد غاب اذا كان في موضع الرؤْية ويتحقَّق أنّه قد انحدر عن الأُفْق وحِينَئِذٍ يُوأَس منه. ومن قِبَل هذه الأَسْباب يُمْكِن أنْ يُرَى في مَوْضِع ولا يُرَى في موضع آخر ويعرِض مِثْل ذلك ايضًا من قِبَل اختلاف مطالع ومغارب البروج في البُلْدان في الطُّول والقَصْر. وامَّا الذي يَمِيل اليه الرأْي ولا يُشَكُّ\PrNote{3}{132}{Cod. \AR{يوشك}} \Fo{f. 90r.}في حقيقته على ما رَسَمَتِ الأَوَائِل في رؤْية الهِلال فيما وَضَعوا ووَصَفوا أنّه لا\Ln{15} يُرَى لأقَلَّ من يوم وليلة فإِن\PrNote{4}{132}{Cod. addit \AR{اذا}} اخَذْنا بُعْد القمر عن الشمس اذا سار القمر مَسِيرَه الأَصْغَر وسارت الشمس مسيرَها الأَعْظَم وذلك اذا كان القمر في بُعْده الأَبْعَد من فلك التدوير والشمس في بعدها الأَقْرَب وجَدْنا بُعْده عن الشمس يكون في اليوم والليلة عشرة اجزاء ونِصْف وثُلث جُزْء وذلك هو مقدار قوْس الرؤْية من مُعَدِّل النهار على هذا القِيَاس وامّا اذا سار القمر مَسِيرَه الاعظم وسارت الشمس مَسِيرَها الاصغر وذلك حيْثُ يكون القمر في بعده الاقرب والشمس في بعدها الابعد من فلك التدوير فإِنّا نجِد\Ln{20} بُعْد القمر عن الشمس في اليوم والليلة يكون ثلثة عشر جزءًا وثُلْثَيْ جزء بالتقريب فنستعمِل\PrNote{5}{132}{Cod. \AR{فيستعمل}, sed Plato « utemur ».} هذا \Ar{133}المقدار من فلك البروج في الضَّوْء الذي يكون في القمر في وقت الرؤية فنقول إِنّه اذا كان بين الشمس والقمر عشرة اجزاء ونِصْف وثُلْث من ازمان معدِّل النهار ويكون بُعْده عن الشمس بأَجْزاء البروج ثلثة عشر جزءًا وثُلْثَيْ جزء إِنّه في موضع رؤْيته الّا أن يعُوق عن ذلك شيْء ممّا ذكَرْنا من حال الجَوّ لا يتداخَلنا في ذلك شَكٌّ ولأَنّ القمر قد يجوز أن يبعَد عن الشمس اكثر من هذه الاجزاء المذكورة من فلك البروج واقلَّ ويبعَد في فَلَك التدوير عن نُقْطة البُعْد الابعد الى ما\Ln{5} يلي بُعْدَه الاقرب فيتغيَّر لذلك مقدار الرؤية\PrNote{1}{133}{Cod. \AR{الزاوية}} كما قُلْنا آنِفًا. ﴿ فإِذا اردتَّ أن تعلَم ﴾ حقيقة الرؤية على هذه الجِهَة فقَوِّم الشمس والقمر للوقت المذكور على تلك الجهات حتَّى تعرِف بعده عن الشمس بأجزاء مغارب البَلَد ثمَّ تعرِف بعد القمر عن الشمس بأجزاء البروج بحَسَب ما يكون من عرض القمر على تلك الجِهَة فإِنْ زاد على \Over{يج م} عرَفْتَ مقدار الزيادة وإِن نقَص من ذلك عرفتَ مقدار النقصان فنظَرْتَ \Fo{f. 90v.}كَمْ يكون احدهما من \Over{يج م} فأَخَذْتَّ منه بقَدْر ذلك فهو الجزء فإِن كان القمر\Ln{10} في بعده الابعد الذي كان فيه وقتَ مقدار قَوْس الرؤْية المفروض ويتهيَّأُ ذلك اذا كانت حاصَّة القمر المعدَّلة نَحْوَ \Over{شس} ولا تكون زيادة عليها ولا نقصان منها الّا بما لا قَدْرَ له فانقُصْ ذلك الجزء من \Over{ي ن}\PrNote{2}{133}{Hic et bis infra cod. \AR{صد ن} (apud Maghrebinos \AR{ص} = 60).} اذا كان برسم الزيادة وزده على \Over{ي ن} اذا كان برَسْم النقصان فما بلَغ بَعْدَ ذلك فهو قَوْس الرُّؤْية المعدَّل\PrNote{3}{133}{Cfr. \AR{١٣٢}, 7.}. وإِن كان القمر قد فارَقَ بُعْده الابعد فأَدْخِل حاصَّته المعدَّلة\PrNote{4}{133}{Cod. \AR{المعدل}} الى جداول التقويم وخُذ الدقائق التي في الجَدْوَل الثالث فاعرِفْ مِقْدارها من سِتّين فما كان فخُذْ بقَدْره من الجزء فما حصَل فخُذْ مقدار\Ln{15} الخُمْس منه كما يكون قَدْر زيادة قُطْر القمر\PrNote{5}{133}{Cod. \AR{الشمس}} الاعظم على قُطْره الاصغر من قطره الاصغر فما حصَل من الخُمْس فانقُصْه من ذلك الجزء الذي خرَج لك اذا كان الجزء برَسْم النقصان وزدْه عليه اذا كان برسم الزيادة فما حصَل الجزء بعد الزيادة او النقصان نظَرْتَ كم يكون بأَزْمان مُعَدِّل النهار فما كان زِدْته على \Over{ي ن} اذا كان الجزء برسم النقصان من \Over{يج م} وتنقُصه من ذلك اذا كان برسم الزيادة فما بلَغ فهو مقدار قوْس الرؤْية المعدَّل فان كان مِثْل البعد الذي بين الشمس والقمر من ازمان المغارب او اقلَّ\Ln{20} منه عَلِمْتَ أنّ القمر في مَوْضِع الرُّؤْية لا شَكَّ فيه عَاقَ ذلك بَعْضُ ما ذكَرْنا او لم يعُقْ وإِن كانت القوس المعدَّلة اكثر من ازمان المغارب علِمْتَ أنّه لا يُمْكِن أن يُرَى الهِلال في ذلك البَلَد. ﴿ ونَعْلَم \Ar{134}مِقْدار ما يحصُل ﴾ من الجزء كم يكون بأَزمان معدِّل النهار بأَنْ نُدْخِل الازمان التي وَصَفْنا أنّها ازمان مطالع الجزء المُقَابِل لجزء القمر في الإِقْليم ونعرِف ما بإِزائها من درج البروج \Fo{f. 91r.}فهو الجزء المقابل للجزء الذي يَغيب معه القمر فنَزيد عليه ما حصَل من الجزء فما بلَغ حفِظْنَاه ونَفْعَل ذلك اذا كان الجزء برَسْم الزيادة واذا كان الجزء برَسْم النقصان نقَصْنا من الدرج التي حصَلَتْ لنا من درج البروج ما\PrNote{1}{134}{Cod. \AR{مما}} حصَل من الجزء فما بَقِيَ حفِظْناه فأيّ الامرين اتَّفَقَ لنا عرَفْنا ما بإِزائه من ازمان المطالع\Ln{5} فما كانت نظَرْنا مقدار ما تَزيد على تلك الازمان الاوَّلة التي هي ازمان مطالع الجزء المُقَابِل لجزء القمر او مقدار ما ينقُص منها فما حصَل فهو مقدار الجزء الحاصل بأَزْمان معدِّل النهار فننقُصه من قَوْس الرؤْية او نْزيده عليها بحَسَب الاستحقاق إِن شاء اللّٰه. ﴿ وامّا رُؤْيَة القمر بالغَدَوَات ﴾ في اواخر الشهور فهو على هذا الرَّسْم إِلّا أَنَّك تستعمِل أَزمان مطالع جزء الشمس نفسه وازمان مطالع جزء القمر نفسه وتعلَم ازمان مطالع جزء القمر بأَنْ تنقُص نصف قَوْس نهار القمر من ازمان مطالع الجزء\Ln{10} الذي يتوسَّط السماءَ معه في الفلك المستقيم وما بَقِيَ فهو ازمان مطالع الجزء الذي يطلُع معه القمر في الإِقليم وتنقُص من ذلك ازمان\PrNote{2}{134}{Deest in cod.} مطالع جزء الشمس فما بَقِيَ فهو مقدار ما بين الشمس والقمر من ازمان المطالع اذا كان القمر في ناحية المَشْرِق فإِن كان قوْس الرؤْية التي تحصُل مِثْلَ بُعْد ما بين الشمس والقمر من أَزمان المطالع او اقلَّ منه فإِنّ القمر يُرَى قَبْلَ طُلُوع الشمس بالغَدَاة وإِن كان اكثرَ منه فإِنّه قد ٱخْتَفَى بالشِّعاع فلا يُرَى ويَنْبَغِي أن يُجْعَل تقويم الشمس والقمر لوَقْت طُلوع الشمس\Ln{15} من اليوم الثامن والعشرين من الشهر العَرَبِيّ وهو قَبْل الاجتماع بيَوْم. ﴿ فإِذا اردتَّ أن تصوّر ﴾ صُورة الهِلال على حالته التي يُرَى عليها من اعتدال طَرَفَيْه او\PrNote{3}{134}{Locus in cod. tineis corrosus.} مَيْلهما ومِقْدَار ما فيه من الضَّوْء فاقسِم البُعْد الذي ما بين الشمس والقمر بأَجزاء البروج بحَسَب عرض القمر على \Over{يه} ليكون ما يحصُل \Fo{f. 91v.}من ذلك جزءًا من اثنَيْ عشر جزءًا من دائرة القمر فما حصَل فهو أَصابع الضَّوء ثُمَّ أَدِرْ دائرة بأَيّ قَدْر شِئتَ ورَبِّعْها بخَطَّيْن يتقاطعَانِ على المَرْكَز على زوايا قائمة وارسُمْ على اطراف الخطوط جِهاتها من\Ln{20} الأُفْق واقسِمْ كلّ رُبْع من الدائرة بتسعين جُزْءًا ثمَّ ارسُمْ على عَرْض القمر الحقّيّ من نقطة المشرق ونقطة المغرب الى جهة عرض القمر علامتَيْن ليكون\PrNote{4}{134}{Cod. \AR{لتكونا}} مقدار كلّ واحد من القَوْسَيْن بقَدْر عرض القمر \Ar{135}ثمّ ضَعْ حَرْف المِسْطَرَة على العلامتَيْن وأَخْرِجْ عليها خَطًّا مستقيمًا يجوز على العلامتين ويكون مُوَازِيًا لقُطْر الدَّائرة وأَنْفِذْه من مُحيط الدائرة الى جِهَة المَشْرِق بمقدار نِصْف قُطْر الدائرة فعلى هذا الخطّ يكون مَجَاز القمر في الطول في وقته ذلك وفي باقِي الاوقات بقَدْر ما يتَّفِق من عرضه في وقت مَهِلّه الى وقت انتصاف ضَوْئِه فإِنّ مَرْكَز دائرته عند ذلك يقَع على الموضع من مُحيط الدائرة وهذا الخطّ ومن وقت انْتِصافه في الضوْء الى وقت امْتِلائه يكون مركز دائرته على الخطّ الخارج من مُحيط الدائرة\Ln{5} النافذ الى ناحية المشرِق الى أن ينتهِيَ الى طَرَف الخطّ فيما بين دائرته ودائرة الشمس فتكون تلك الدائرة الأُولَى المرسومة بالشمس هي دائرة القمر عند امتلائه ثمّ اعدُدْ في محيط الدائرة من نُقْطة الشَّمال الى ناحية المَشْرِق مِثْلَ العَدَد الذي بين الشمس والقمر وكذلك من ناحية الجَنُوب الى ناحية المشرق وتعلِم عليه علامتَيْن\PrNote{1}{135}{Cod. \AR{عامتين}} وصِلْ إِحْدَى العلامتين بالأُخْرَى بخطّ مستقيم فحيْثُ تقاطَعَ الخطَّانِ فهو مَرْكَز دائرة القمر فأَدِرْ عليه دائرة بقَدْر الدائرة الأُولَى فالهِلال الذي يقَع بين القَوْسَيْن هو على شَكْل\Ln{10} الهلال وصُورة مَنْظَره ثمّ صِلْ بين النُّقْطَتَيْن اللّتانِ عليهما تقاطَعَتِ الدائرتانِ \Fo{f. 92r.}بخطّ مستقيم يكون قُطْرًا ثانيًا\PrNote{2}{135}{Cod. \AR{تاليا}} للدائرة وأَخْرِج ايضًا خطًّا مستقيمًا يجوز على مركزَيِ الدائرتَيْن وعلى القوْسَيْن فيقسِم الهلال بنِصْفَيْنِ فمن قِبَل ذلك يتبيَّن لك كم يَميل كلّ طَرَف من طَرَفَيِ الهِلال عن وَسَط نِطاق البُرُوج من قِبَل الأَجْزَاء التي قَسَمْتَ في المحيط لأنّ فلك البروج عند ذلك معلوم الحدّ من الأُفْق من قِبَل سَمْت ما يطلُع ويغيب معه في ذلك الوقت من دائرة الأُفْق ولتكُنْ دائرة الشمس هي التي عليها \Over{ا ب ج د} على\Ln{15} مَرْكَز \Over{ه} وقُطْرَيْ \Over{ا ج} \Over{ب د} ونفرِض \Over{ا} سَمْت الجَنُوب و\Over{ج} سَمْت الشمال و\Over{ب} سَمْت المشرِق ونُقْطة \Over{د} سَمْت المغرِب ونفرِض عَرْض القمر في الشَّمال خمسة اجزاء وبُعْده الحقّيّ عن الشمس اثنَيْ عشر جزءًا ونفصِل من الدائرة من نُقْطَتَيْ \Over{ب} \Over{د} مِثْل عرض القمر الى جهة الشمال التي هي نقطة \Over{ج} ونرسُم عليه \Over{ط ك} ونصِل بينهما بخطّ مستقيم وهو خطّ \Over{ط ك} ونُنْفِذه الى علامة \Over{ل} ولْيَكُنْ خطّ \Over{ك ل} مثل خطّ \Over{ه ب} ونفصِل من نقطتَيْ \Over{ا} \Over{ج} الى جهة \Over{ب} قوْسَيْن مقدار كلّ واحدة منهما مثل الذي\Ln{20} بين الشمس والقمر ونرسُم على طَرَفَيِ القوْسَيْن علامتَيْ \Over{م} \Over{س} ونصِل بينهما بخطّ \Over{م س} المستقيم ونرسُم على الموْضِع الذي يقطَع فيه خطّ \Over{ط ك} علامة \Over{ز} ونتَّخِذها مركزًا ونُدِير عليها دائرةً للقمر بمقدار الدائرة \Ar{136}الأُولَى ونرسُم على تقاطُع الدائرتَيْن علامتَيْ \Over{ف} \Over{ق} ونُخْرِج ايضًا خطّ \Over{ه ز} ونُنْفِذه الى علامة \Over{ع} من الدائرة الأُولَى فعلامة \Over{ع} تقَع على نِصْف قَوْس \Over{ف ق} ونرسُم على محيط الدائرة التي للقمر حيْثُ يقطَعها خطّ \Over{ز ه ع} علامة \Over{ح} فخطّ \Over{ع ح} وَسَط تَقْوِيس الهِلال ومَوْضِع وَسَط الضَّوْء وهو مقدار ما في القمر من اصابع الضوْء وعلامتَيْ \Over{ف} \Over{ق} هما طَرَفَيِ الهِلَال ومَيْلهما على خطّ الاعتدال القائم على فلك البروج \Fo{f. 92v.}معلوم بقوْس \Over{ا ف} وقوْس \Over{ج ق} وذلك أنّ نُقْطة \Over{ا} حينَئِذٍ تكون على سَمْت الجزء الغارب ونقطة\Ln{5} \Over{ب} سَمْت الجزء الطالع من دائرة الأُفْق فيكون خطّ \Over{ب د} خطّ نِصْف فَلَك البروج وبهذا الرَّسْم تعلَم شَكْل ضَوْء الهلال في\Ln{10} جميع اوقات الشَّهْر بحَسَب بُعْده عن الشمس ومقدار ما يقَع له من العرض وكلَّما كان القمر في بُعْده الاقرب كان أَحَدَّ الطَّرفَيْن\Ln{15} لعِظْم دائرته اكثرَ من الشمس. وذلك ما أَرَدْنا أن نُبَيّن إِن شاء اللّٰه.\PrNote{1}{136}{In codice figura, ut semper fieri solet, neglegenter descripta est; arcus quadrantis \AR{ج ب} in gradus dividitur, qua re sub schemate legitur \AR{وعلى مثل هذا الربع تنقسم الدائرة كلّها ان شاء اللّه}.}

\ArFig{\begin{tikzpicture}\draw[line width=1.17pt] (175.15pt,108.82pt) circle[radius=76.74pt];
\draw[line width=1.14pt] (153.62pt,96.08pt) circle[radius=76.85pt];
\draw[line width=0.96pt] (175.27pt,185.56pt) -- (174.67pt,32.08pt);
\draw[line width=1.08pt] (98.41pt,108.26pt) -- (251.89pt,109.12pt);
\draw[line width=1.08pt] (0.00pt,95.14pt) -- (250.88pt,96.40pt);
\draw[line width=0.96pt] (154.25pt,182.65pt) -- (153.79pt,35.11pt);
\draw[line width=1.09pt] (126.18pt,167.90pt) -- (202.27pt,37.03pt);
\draw[line width=1.03pt] (87.20pt,57.43pt) -- (241.59pt,147.21pt);
\node[inner sep=0pt] at (175.02pt,220.14pt) {\scriptsize \ArLab{الجنوب}};
\node[inner sep=0pt] at (175.08pt,198.72pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (157.44pt,191.34pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (122.10pt,175.32pt) {\normalsize \ArLab{ف}};
\node[inner sep=0pt] at (246.06pt,155.10pt) {\LARGE ʿ};
\node[inner sep=0pt] at (217.86pt,123.06pt) {\normalsize \ArLab{ع}};
\node[inner sep=0pt] at (285.00pt,111.24pt) {\scriptsize \ArLab{ح}};
\node[inner sep=0pt] at (256.50pt,111.90pt) {\normalsize \ArLab{المغرب}};
\node[inner sep=0pt] at (179.16pt,116.22pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (90.36pt,110.04pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (56.64pt,112.02pt) {\scriptsize \ArLab{ب}};
\node[inner sep=0pt] at (257.04pt,95.28pt) {\normalsize \ArLab{المشرق}};
\node[inner sep=0pt] at (147.48pt,85.26pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (93.06pt,87.78pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (4.38pt,85.20pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (202.86pt,29.34pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (174.60pt,27.36pt) {\normalsize \ArLab{ق}};
\node[inner sep=0pt] at (149.88pt,28.92pt) {\normalsize \ArLab{ج}};
\node[inner sep=0pt] at (176.22pt,0.00pt) {\scriptsize \ArLab{س}};\end{tikzpicture}}

فإِذا اردتَّ أن تعرِف مَوْضِع الهلال الذي يُرَى فيه من الفَلَك بحَسَب ارتفاعه عن أُفْق المغرِب في اوائل الشهور وسمت موضعه الذي يُرَى فيه من دائرة الارتفاع التي تجوز على سَمْت الرُّؤُس وعلى القمر والافْق بإِشارة يخرُج خطّ البَصَر مع سَمْتها \Fo{f. 93r.}الى مَوْضِع الهِلال فزِدْ على الجُزْء الذي يتوسَّط السماءَ مع القمر قَدْرَ اربع دقائق ليكون ذلك هو الجزء الذي يتوسَّط السماءَ معه في وَقْت الرُّؤْية\Ln{20} وذلك أنّ شُعَاع الشمس يمنَع من رؤْيته مع مَغِيب الشمس حتَّى تنْحَطّ عن الأُفْق مِقْدَارَ ثُمْن ساعة بالتقريب ثمّ اعرِفِ ارتفاع القمر المَرْئِيّ بَعْدَ مَغِيب الشمس بثُمْن ساعة معْتَدِلة بالتقريب واعرِفْ \Ar{137}القمر من دائرة الأُفْق في ذلك الوَقْت على الجِهَات التي رَسَمْنا ثمَّ ٱعْمِدْ الى مَوْضِع مُنْكَشِف الافْق فأَقِمْ فيه عَمودًا او ما يُشْبِهُ العَمود ممّا يكون ارتفاعه عن الافْق مقدار القامة لِكَيْ يتمكَّن الناظر\PrNote{1}{137}{Addendum videtur \AR{أَن ينظُر}; Plato: « inspector .... aspicere possit ».} منه الى القمر وليكُنْ سَطْحه مُسْتَوِيًا مَوْزُونًا بالشَّاقول\PrNote{2}{137}{Cod. \AR{بالساقول}} مُوازيًا لسَطْح الافق واتّخِذْ فيه مَرْكَزًا وأَدِر عليه دائرة بأَيّ قَدْر شئتَ وارسُمْ سَمْت المَشْرِق والمَغْرِب والجَنُوب والشَّمَال على الجِهة المذكورة في معرفة خطّ نصف النهار واقسِمْ رُبْع الدائرة التي في جهة الهلال بتسعين جزءًا ثمّ اتَّخِذْ مِسْطَرَة\Ln{5} مُسَتَوِيَةً او أُنبُوبًا مُجَوَّفًا وضَعْ حَرْف المِسْطَرة او وَسَط غِلْظ الأُنْبُوب على مركز الدائرة وعلى مقدار بُعْد سَمْت الهلال عن نُقْطة المشرق او المغرب ايّهما كان الهلال في جِهته في الجهة التي فيها السَمْت ثمّ عَلِّقْ ذات الصفائح بيَدِك بَعْدَ أن تجعَل طَرَف العِضَادة على مِثْل ارتفاع القمر المَرْئِيّ الذي خرَج لك وارفَعْ طَرَف المِسْطَرة او الأُنبوب الذي يَلِي الهِلال عن سَطْح الدائرة بما يُسْنِده من غير أن يَمِيل عن سمت القمر وعن مركز الدئراة لِكَيْ يرتفِعَ الطَّرَف الذي يَلي الهلال وينخفِض الطرف الذي\Ln{10} يلي النَّظَر وينفُذ البَصَر مع ثَقْبَيِ العِضادة مع حَرْف المِسْطرة او وَسَط الأُنْبوب فيكون خطًّا مستقيمًا من مَوْضِع البَصَر الى موضع الهلال على ذلك السمت واذا نظر \Fo{f. 93v.}الناظر في وَقْت الرؤْية رَأَى الهلال مع سَمْت حَرْف المِسْطرة او من الانبوب وهذا شَكْل ما وَصَفْنَاه إِن شاء اللّٰه.

\ArFig{\begin{tikzpicture}\draw[line width=1.41pt] (153.60pt,115.06pt) circle[radius=76.43pt];
\draw[line width=1.41pt] (41.79pt,42.36pt) circle[radius=41.79pt];
\draw[line width=1.20pt] (153.03pt,191.49pt) -- (153.30pt,38.63pt);
\draw[line width=1.20pt] (77.17pt,114.49pt) -- (230.03pt,114.93pt);
\draw[line width=1.32pt] (217.97pt,156.28pt) -- (6.86pt,19.41pt);
\draw[line width=1.35pt] (18.67pt,77.17pt) -- (65.10pt,7.67pt);
\draw[line width=1.29pt] (230.02pt,113.96pt) arc[start angle=16.52, end angle=162.29, radius=79.97pt];
\node[inner sep=0pt] at (150.71pt,226.44pt) {\scriptsize \ArLab{الجنوب}};
\node[inner sep=0pt] at (150.23pt,204.96pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (224.33pt,163.38pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (208.67pt,158.46pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (147.17pt,162.24pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (208.49pt,142.38pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (263.93pt,118.44pt) {\scriptsize \ArLab{المغرب}};
\node[inner sep=0pt] at (235.25pt,119.58pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (66.29pt,115.62pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (34.37pt,119.76pt) {\scriptsize \ArLab{المشرق}};
\node[inner sep=0pt] at (149.09pt,106.92pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (78.17pt,77.16pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (18.83pt,65.70pt) {\LARGE ʿ};
\node[inner sep=0pt] at (156.23pt,18.30pt) {\normalsize \ArLab{ع}};
\node[inner sep=0pt] at (2.99pt,13.44pt) {\normalsize \ArLab{ج}};
\node[inner sep=0pt] at (66.29pt,1.98pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (154.91pt,0.00pt) {\scriptsize \ArLab{س}};\end{tikzpicture}}

قال\PrNote{3}{137}{Figuram satis ineptam codicis servamus. Quae corrigenda sint vide in adnotationibus ad versionem.} نرسُم دائرة الأُفْق المذكورة عليها \Over{ا ب ج د} على\Ln{15} مركز \Over{ه} ولتكُنْ نقطة \Over{ه} موضع مركز دائرة الأُفْق في البَسِيط وهو سمت الرؤس ونقطة \Over{ا} نقطة الجَنوب ونقطة \Over{ب} نقطة المشرِق ونقطة \Over{ج} نقطة الشَّمَال\Ln{20} ونقطة \Over{د} نقطة المغرِب ونُخْرِج خطَّيْ \Over{ا ج} \Over{ب د} ونفرِض القمر في \Ar{138}ناحية المغرب الذي هو رُبْع \Over{ا د} ونجعَل نقطة \Over{ب} من فلك البروج اوّل الحَمَل فتصير لذلك نقطة \Over{د} اوّل المِيزَان وهما الطالع والغارب من فلك البروج ونفرِض نصف \Fo{f. 94r.}فلك البروج الجنوبيّ قوْس \Over{د ل ب} فبَيِّنٌ أنّ خطّ \Over{ج ل} موضع اوّل الجَدْي الذي على خطّ وَسَط السماء وليكن الجزء الذي يتوسَّط السماء مع القمر نقطة \Over{ط} من فلك البروج وهي اوّل العَقْرَب ونفرِض على موضع القمر في عرضه الجنوبيّ علامة \Over{ز} ونجعَل خطّ \Over{ك ه ط ز ح} موضع حرْف المِسْطَرة او وَسَط غِلْظ *الأُنْبُوب الذي يَجوز على\Ln{5} مركز الدائرة وعلى موضع القمر والجزء الذي يتوسَّط السماءَ معه. ونجِدُ قوْس \Over{د ح} من الافْق فبَيِّنٌ أنّ قوْس \Over{ط ح} ارتفاع الجزء الذي يتوسَّط السماء مع القمر عن الافق وقوْس \Over{ز ح} ارتفاع القمر عنه وكذلك قوْس \Over{ا ل} ارتفاع اوّل الجَدْي في وَسَط السماء وقوْس \Over{د ط} من فلك البروج من نقطة اوّل الميزان الى الجزء الذي يتوسَّط السماء مع القمر ونقطة \Over{ح} سمت القمر فقوس \Over{د ح} من الافق هي بُعْد سمت القمر عن نقطة مغرب الاعتدال فإِذا ٱرْتَفَعَ خطّ \Over{ك ح} عن نقطة \Over{ه} ونقطة \Over{ح} بقَدْر ارتفاع\Ln{10} القمر المرسوم في ذات الصفائح الى ما يَلي الهَوَاءَ انخفَضَ موضع \Over{ك} منه الى ما يلي الارض ونفَذ البَصَر من ثَقْبَيْ عِضادة ذات الصفائح اللّذَانِ هما نقطْتا \Over{م} \Over{ك} واتَّصل الخطُّ كلّه فصار خطّ \Over{م ح} كلّه خطًّا واحدًا مستقيمًا فإِذا نظَر الناظر من موضع \Over{ك} او موضع \Over{م} رَأَى الهلال مع تلك الإِشارة على سمت خطّ \Over{ك ح} اذا كان الهَوَاء صافِيًا رقيقًا فلا شَكَّ في ذلك فإِن كان الجَوّ متغيِّرًا كَدِرًا يمنَع من رؤْيته في تلك البَلْدَة وإِنّه يُرَى في غيرها من البُلْدان التي يكون بُعْدها عن معدِّل النهار مثل بعد تلك البَلْدَة\Ln{15} اذ كان ليْس بالواجب أن يكون تغيُّر الجَوّ شاملًا لكلّ بَلَد ولذلك يُمْكِن ايضًا أَلَّا يُرَى فيما يقرَب منها من القُرَى والمساكن.

\ArHead{الباب الثاني والاربعون\FoOnly{f. 94v.}}{42}{في مَعْرِفة حساب الاجتماعات والمقابلات بين الشمس والقمر بتأْريخ الرُّوم وتأْريخ القِبْط ومعرفة\Ln{20} اوقاتها في كلّ بلد.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\106\86\112 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\055\86\063\86\047\86\050 \86\047\86\104\86\047\86\054\86\052\86\105\86\047\86\071\86\047\86\052 \86\110\86\047\86\104\86\105\86\102\86\047\86\050\86\104\86\047\86\052 \86\050\86\112\86\106 \86\047\86\104\86\064\86\105\86\063 \86\110\86\047\86\104\86\102\86\105\86\061 \86\050\86\052\86\043\86\122\86\061\86\112\86\056 \86\047\86\104\86\061\86\117\86\121\86\110\86\105 \86\110\86\052\86\043\86\122\86\061\86\112\86\056 \86\047\86\104\86\102\86\120\86\050\86\122\86\067 \86\110\86\105\86\071\86\061\86\101\86\051 \86\047\86\110\86\102\86\047\86\052\86\107\86\047 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\104\86\057.}{\AR{الباب} 42}

قال اذا اردتَّ أن تعلَم حساب الاجتماعات او الاستقبالات في ايّ شَهْر شئتَ من شُهُور الرُّوم فخُذْ سِنِي ذي القَرْنَيْن ولا تُدْخِلْ سنتك التي انت فيها في العَدَد حتَّى ينقضِيَ سُبَاطٌ فما حصَل لك \Ar{139}من السِّنين فاطلُبْ مثله في سَطْر السنين المجموعة من جداول الاجتماع او الاستقبال ايّهما اردتَّ فحيْثُ ما أَصَبْتَ مثله اعني مثل ذلك العدد او ما هو اقرب اليه ممّا هو اقلّ منه فخُذْ ما بإِزائه من الاربعة جداول التي للأيّام ووَسَط الشمس والقمر وحاصّة القمر وحركة العرض ثمّ انظُرْ ما يَبْقَى معك من السنين الفاضلة على التي اصبْتَ في الجَدْوَل فأَدْخِلْه في سَطْر السنين المبسوطة وخُذْ ما بإِزائه في تلك الجداول الاربعة فأَثْبِتْ ما تجِد في كلّ واحد منها مع نظيره اعني كلّ جِنْس تحت جِنْسه ثمَّ خُذْ ما\Ln{5} بإِزاء الشَّهْر التامّ الذي هو قَبْلَ ذلك الشهر الذي تُرِيد أن تَحْسِب فيه من أيّام الشهور القمريّة المرسومة في الجَدْوَل الاوّل من الجداول الاربعة فأَضِفْه الى ما يَجْتَمِع لك من الايّام التي حصَلَتْ من السنين المجموعة والمبسوطة التي أَثْبَتَّ فإِن كان الذي يجتمع من ذلك كلّه اكثر من عَدَد ايّام الشهور الروميّة المرسومة تحت ذلك الشهر التامّ واقلّ من الايّام التي تحت الشهر الذي انت فيه وهو الشهر الذي تُريد ان تحسِب فيه فأَثْبِتْ تلك الايّام التي وجَدتَّ بإِزاء الشهر التامّ وما تحتها في الجداول\Ln{10} الثلثة الباقية وان كان ما يجتمع من الايّام اكثرَ من الايّام الروميّة المرسومة تحت الشهر الذي تُريد ان تحسِب فيه فخُذِ الايّام التي بإِزاء الشهر الذي قَبْلَ الشهر التامّ وما تحتها في الجداول الثلثة الباقية \Fo{f. 95r.}فأَثْبِتْه مع الذي أَثْبَتَّ من جداول السنين المجموعة والمبسوطة فما بلَغ كلّ واحد من الجداول الاربعة بَعْدَ أَنْ تُجْمِله فأَثْبِتْه على الرَّسْم المتقدِّم ثمّ انقُص الايّام الروميّة التي بإِزاء الشهر التامّ الذي قَبْلَ الشهر الذي تُريد ان تحسِب فيه من الايّام التي حصَلَتْ من جُمْلة ما في الجداول الثلثة التي للمجموعة\Ln{15} والمبسوطة والشهور فما بَقِيَ من الايّام والدقائق فهي ايّام ماضِيَة من الشهر الذي اردتَّ ان تحسِب فيه وساعات معتدِلة من بَعْدِ انتصاف النهار من اليوم الماضي من ذلك الشهر الى وقت الاجتماع او الاستقبال الذي يكون للشمس والقمر في ذلك الوَقْت بمسيرهما الاوسط ]ومن الجداول الثلثة الباقية حصلت مواضع الشمس والقمر في ذلك الوقت بمسيرهما الاوسط[\PrNote{1}{139}{Supplevi, Platonem secutus.} وحاصّة القمر وحَرَكَة العَرْض\PrNote{2}{139}{Quae sequuntur ita corrigenda videntur: \AR{ووسط القمر هو وسط الشمس لوقت الاجتماع وامّا لوقت المقابلة فضرورةً يكون الخ}.} وهو وسط الشمس لوقت المُقابَلة وضَرُورةً يكون وَسَط القمر مُقابِل وَسَط الشمس حينَئِذٍ. ﴿ وإِن\Ln{20} اردتَّ أن تحسِب الاجتماع والاستقبال ﴾ بتأْريخ القِبْط فخُذْ سِنِي ذي القَرْنَيْن مع السنة التي انت فيها ولو لم يَدْخُلْ من أَيْلُولَ إِلّا يوم واحد ثمّ اطرَحْ من السنين مائتَيْن وسبعة وثمانين فما بَقِيَ فخذْ رُبْعه \Ar{140}فما حصَل فهو ايّام الارباع فإِن وقَع فيه كَسْر فلا تعتَدّ به وإِن لم يقَع كَسْر فتلك السنة كَبِيسة واذا كانت السنة كبيسةً فأَلْقِ من ايّام الارباع يومًا واحدًا إِلّا أن ينقضِيَ سُبَاطٌ ويخرُج\PrNote{1}{140}{Cod. \AR{ونخرج}} تسعة وعشرين يومًا فإِذا انقضى سُباط فزِدْ ذلك اليوْم الذي كُنْتَ نقَصْتَه الى الايّام فما حصَل من ايّام الأَرْباع فزِدْ عليها ابدًا الثلثة ايّام التي تتقدِّم بها القِبْط لليونانيّين في تُوت فما بلَغَتِ الايّام بَعْدَ ذلك فزِدْ عليها من اوّل أَيْلُولَ الى آخِر الشهر الروميّ الذي قَبْلَ الشهر الذي تُريد او الشهر الذي تحسِب فيه. وإِن كان ما يجتمِع من\Ln{5} الايّام اكثرَ من \Over{شسه} يومًا فأَلْقِ منه \Over{شسه} وزِدْ على سِنِي ذي القَرْنَيْن \Fo{f. 95v.}التي لم تنقُصْ منها شَيْئًا سنةً وإِن كانت السنة كبيسةً وكان سُبَاط قد انقضى أَخْرَجْتَ السنة \Over{شسو} يومًا فما حصَل بعد إِلْقَاء السنة من الايّام اذا كانت اكثرَ من سنة او الايّام بعيْنها اذا كانت اقلّ من سنة فهي ايّام القِبْط فأَثْبِتْها ناحية ثمّ أَدْخِلْ ما حصَل لك من سني ذي القرنيْن مع زيادة السنة التي من قِبَلِ\PrNote{2}{140}{Cod. addit \AR{السنه التى من قبل}} الايّام إِن وَقَعَتْ الى جَدْوَل السنين المجموعة المِصْريّة المتفاضِلة بخَمْس وعِشْرين في سَطْر السنين المجموعة التي في جداول\Ln{10} الاجتماع او الاستقبال ايّهما اردتَّ فحيْثُ ما أَصَبْتَ مِثْلَ تلك السنين او ما هو اقرب اليها ممّا هو اقلّ منها فخُذْ ما بإِزائها في الجداول الاربعة على تلك الجهة وما بَقِيَ من السنين فاطلُبْ مِثْلَه في سَطْر السنين المبسوطة وخُذْ ما بإِزائه في الجداول الاربعة ايضًا ثمّ انظُرْ الى ايّام القِبْط فأَلْقِها من ثلثين فما حصَل من الشهور التامّة فأَدْخِلْه الى سَطْر العَدَد من جداول الشهور القِبْطِيَّة وخذْ ما بإِزائه من جَدْوَل الايّام فأَجْمِلْه مع الايّام التي حصَلَتْ لك من جَدْوَلَيِ المجموعة والمبسوطة فإِن كان ما يجتمِع من ذلك\Ln{15} مثل عدد ايّام القِبْط أَو اكثر منه بأَقلّ من شَهْر قَمَريّ فأَثْبِتْ تلك الايّام وما تحتها في الجداول الثلثة الباقية وإِن كان الذي يجتمع من الايّام اكثر من ايّام القِبْط بأَكثر من شهر قمريّ فانقُصْ من عدد الشهور القبطيّة التامّة التي كُنْتَ أَدْخَلْتَ الى الجَدْوَل شهرًا واحدًا فما بَقِيَ من عدد الشهور القبطيّة التامّة فخذ ما بإِزائه من الجداول الاربعة فأَثْبِتْه ثُمَّ أَجْمِلْ ذلك على الرَّسْم فما حصَل من الايّام فانقُصْ منه ايّام القِبْط فما بَقِيَ من الايّام والدقائق فهي ايّام الاجتماع او الاستقبال وساعاته الماضية من الشهر\Ln{20} الذي اردتَّ أن تحسِب فيه وما حصَل من الجداول الثلثة فهو وَسَط الشمس \Fo{f. 96r.}والقمر وحاصَّة القمر وحَرَكَة العَرْض فإِذا عرَفْتَ ذلك بأَيّ التأْريخَيْن شِئْتَ فانظُرِ الدقائق التي تجتمع من الايّام فاحسِبْ \Ar{141}كلّ دقيقتَيْن ونِصْف تجتمع منها ساعة مُعْتَدِلةً وما لم يُتِمّ دقيقتَيْن ونصفًا فأَجْزاء من ساعة فما حصَل من الابّام والساعات فهي ايّام الاجتماع او الاستقبال الاوسط وساعاته التي من بَعْدِ انتصاف النهار بمدينة الرَّقَّة فاحفَظْها ثمَّ أَثْبِتْ وَسَط الشمس والقمر\PrNote{1}{141}{Deest in cod.} في مكان آخرَ واجعَلْ أَحَد المكانَيْن للشمس والآخر للقمر ثمّ قَوِّمِ الشمس والقمر كالعادة غَيْرَ أَنَّك لا تَحْتَاج في القمر حينَئِذٍ إِلَّا الى التعديل المُفْرَد فقَطْ فإِنَّه لَيْسَ يقَع بيْن الشمس والقمر من البعد\PrNote{2}{141}{Cod. \AR{التعديل}} ما يَدْخُل من قِبَله خَطَأٌ مَحْسوس من التعديل\Ln{5} الثاني فإِن اسْتَوَتِ الشمس والقمر في دقيقة واحدة فذلك وَقْت الاجتماع الحقيقيّ او الاستقبال فامْتَثِلْ في حركة العرض ما امْتَثَلْتَ في وَسَط القمر وذلك أن تَزيد التعديل المُفْرَد على حركة العرض اذا زِدْته على وَسَط القمر وتنقُصه منها اذا نقَصْتَه من وَسَط القمر. فإِن اختلف موضع الشمس والقمر فخُذْ فَضْل ما بَيْنَهما من الدَّرَج والدقائق فاعرِفْ سُدْسه وثُمْنه فإِن كان الفَضْل للشمس فزِدْ ذلك السُّدْس والثمْن على حاصَّة القمر وإِن كان الفَضْل للقمر فانقُصْه منها فما بلَغَتِ الحاصَّة بَعْدَ الزيادة\Ln{10} او النُّقْصان فهي الحاصّة المعدَّلة فأَدْخِلْها في جداول تعديل القمر الى سَطْرَيِ العَدَد وخُذْ مُقابِلها من التعديل المُفْرَد المرسوم في الجَدْوَل الثاني ايضًا فإِن كانت هذه الحاصَّة اقلَّ من \Over{قف} فانقُصْ هذا التعديل من وَسَط القمر نفسه ومن حركة العرض نفسها وان كان عدد الحاصَّة اكثر من \Over{قف} فزِدِ التعديل على وَسَط القمر وعلى حركة العرض فما بلَغ وَسَط القمر بَعْدَ الزيادة عليه او النُّقْصان منه فهو موضع القمر الحقّيّ ثمّ خُذْ فَضْل ما بين الشمس والقمر ايضًا فاعرِفْه ثمّ خُذْ حركة الشمس والقمر\Ln{15} \Fo{f. 96v.}في الساعة وذلك بأَنْ تُدْخِل حاصَّة القمر المعدَّلة التي عرَفْتَ بها تعديل القمر وحاصَّة الشمس التي عرَفْتَ بها تعديل الشمس في جداول مَسِير الشمس والقمر المختلِف في سَطْرَيِ العَدَد المتفاضِلة بستَّة اجزاء فتأْخُذ ما تحتهما في جَدْوَل مسير كلّ واحد منهما بالتعديل بَعْدَ أن تزيد على مَسِير القمر او تنقُص منه ما تَجِد من الثواني المرسومة تحت الفضل الذي بين الشمس والقمر على الجِهَة التي قد شَرَحْنَاها في ذلك الباب عند تلك الجداول ثُمَّ تنقُص حَرَكَة الشمس من حركة القمر فما بَقِيَ فهو سَبْق\Ln{20} القمر المختلِف للشمس في الساعة فاقْسِمِ الفَضْل الذي بين الشمس والقمر على سَبْق القمر فما حصَل من ساعة وجزء من ساعة فهي ساعات الفضل فاحفَظْها فإِن كان الفضل للشمس فزِدْ ساعات الفضل \Ar{142}على ساعات الاجتماع الاوسط التي حصَلَتْ من الجداول وإِن كان الفضل للقمر فانقُصْها منها فما حصَلَتْ ساعات الاجتماع الاوسط بَعْدَ الزيادة او النقصان فهي ساعات الاجتماع الحقّيّ المُطْلَقة فإِن كانت اكثرَ من \Over{كد} ساعة فانقُصْ منها اربعًا وعشرين ساعة وزدْ على الايّام الماضية من الشهر يومًا واحدًا فإِن احْتَجْتَ أن تنقُص ساعات الفَضْل من ساعات الاجتماع الاوسط فكانت ساعات الفَضْل اكثر من ساعات الاجتماع الاوسط فانقُصْ من الايّام الماضية من الشهر يومًا واحدًا واحتسِبْ\Ln{5} به \Over{كد} ساعة وزدْها على ساعات الاجتماع الاوسط ثمّ انقُصْ ما يجتمع لك من ذلك من ساعات الفضل فما حصَل من ساعات الاجتماع الاوسط بعد الزيادة او النقصان فهي الساعات الماضية المعتدِلة التي تكون بعد انتصاف النهار بمدينة الرَّقَّة من اليوْم الذي حصَل لك من الايّام الماضية من الشهر فاضرِبْ ساعات الفضل في مَسِير الشمس ومَسِير القمر في الساعة واحفَظْه فإِن كان الفَضْل \Fo{f. 97r.}للشمس فزِدْ ما حصَل للشمس على مَوْضع الشمس وما حصَل للقمر على موضع القمر وعلى حركة العرض وزِد\Ln{10} عليها ايضًا مع ذلك حركة العَقْد الشَّماليّ في مِقْدار تلك الساعات وإِن كان الفضل للقمر فاستَعْمِل النُّقْصان في جميع ذلك مَكانَ الزيادة حتَّى تُصَحِّح موضع الشمس والقمر حينَئِذٍ. وإِن شِئْتَ أن تعمَل بغَيْر هذه الجِهَة بالتقريب فاعرِفْ نِصْفَ سُدْسِ الفضل الذي بين الشمس والقمر فإِن كان الفضل للشمس فزِدْ نِصْف سُدْس الفضل على الشمس والفضل كلّه مع نصف سُدْسه على القمر وعلى حركة العرض وإِن كان الفضل للقمر فانقُص نصف سدس الفضل من الشمس والفضل كلّه مع نصف سدسه\Ln{15} من القمر ]ومن حركة العرض[\PrNote{1}{142}{Supplevi hic et infra, Platonem sequens.} فإِنَّهما يَسْتَوِيَانِ في دقيقة واحدة ثمّ اقْسِم ]الفضل كلّه[ ونصف سُدْسه على حركة القمر المختَلِفة في الساعة فما حصَل فهو ساعات الفضل فانقُصْها من ساعات الاجتماع الاوسط اذا كان الفضل للقمر وزدها عليها اذا كان الفضل للشمس على ذلك الرَّسْم غَيْرَ أنّ العَمَل الاوَّل هو أصَحّ. ويَنْبَغِي أيْضًا أن تعرِف حاصَّة القمر لوَقْت ]الاجتماع والاستقبال[ وذلك بأَن تُدْخِل ساعات الفَضْل الى جَدْوَل الساعات وتأْخُذ مسير حاصَّة القمر فيها فتزيده على حاصّة القمر المعدَّلة اذا كان الفضل\Ln{20} للشمس وتنقُصه منها اذا كان الفضل للقمر فما بلَغَتْ بعد ذلك فهي حاصّة القمر المعدَّلة لوقت الاجْتِمَاع إِن كان حِسابك للاجتماع فإِن كان حِسابك للاسْتِقْبال فهي حاصَّة القمر المعدَّلة\PrNote{2}{142}{Cod. et Plato addunt \AR{وحركه العرض}} لوقت الاسْتِقْبال فزِدْ \Ar{143}عند ذلك على مَوْضِع القمر الذي كُنْتَ عمِلْتَه بمِثْل وَسَط الشمس مائة وثمانين درجة ليكون موضع القمر الحقّيّ مقابِل موضع الشمس الحقّيّ الذي يُرَى فيه. فإِذا عرَفْتَ ساعات الاجتماع المعتَدِلة المُطْلَقة التي هي الوُسْطَى فحَوِّلْها الى ساعات الايّام المختَلِفة وذلك بأَن تُدْخِل جُزْء الشمس الى جداول الفلك المستقيم وتأْخُذ الاجزاء والدقائق التي بإِزائه في جَدْوَل تعديل الايّام المرسوم في بُرْج الشمس \Fo{f. 97v.}فما كان قسَمْتَه على \Over{يه} فما حصَل فساعات وما بَقِيَ فجزء من ساعة فزِدْه ابدًا على ساعات الاجتماع الحقيقيّ\Ln{5} الوُسْطَى\PrNote{1}{143}{Cod. \AR{الاوسط}} فما بلغتْ بعد ذلك فهي ساعات الاجتماع الحقيقيّ المعتدِلة المُحَوَّلة الى الايّام المختلفة الموجودة بالقِيَاس من بَعْدِ انتصاف النهار بمدينة الرَّقَّة فحَوِّلْها الى ساعات البَلَد الذي تُريد. ومَعْرِفة ذلك أن تأْخُذ فَضْل ما بَيْنَ طُول المدينة التي تُريد وبين طول مدينة الرَّقَّة الذي هو \Over{عج يه} فتقْسِمه على \Over{يه} فما حصَل من ساعة او جزء من ساعة فزِدْه على ساعات الاجتماع الحقيقيّة المحصَّلة إِن كان طول المدينة اكثرَ من طول الرَّقَّة وانقُصْه منها إِن كان طول المدينة اقلَّ من طول الرَّقَّة فما بلَغَتِ الساعات بَعْدَ الزيادة\Ln{10} او النُّقْصان فهي الساعات المعتدِلة الحقيقيّة التي تكون من بَعْدِ انتصاف النهار في تلك المدينة. ﴿ فإِن اردتَّ أن تعرِفَ طالع الاجتماع ﴾ فاضْرِبْ جميع هذه الساعات في \Over{يه} فما بلَغ فزِدْه على مَطالع دَرَجَة الشمس في الفَلَك المستقيم فما بلَغ عرَفْتَ به الطالع ووَسَط السماء كالعادة. وإِن شِئتَ أن تحوِّل هذه الساعات المعتدِلة المذكورة الى الساعات الزَّمانيَّة فاضْرِبْها في خمس عشرة درجة فما خرَج فاحفَظْه ثُمَّ اعرِفْ ساعات اللَّيْل والنهار بجُزْء الشمس في ذلك الإِقْليم ثمّ أَخْرِج ممّا حفِظتَّ من الضَّرْب\Ln{15} أَزْمان ساعات النهار الى تَمَام سِتّ ساعات فإِن كان اقلَّ من ستّة فزِدْ على ما يحصُل لك منها ستّ ساعات زمانيّة وهي التي تكون من طُلوع الشمس الى نِصْف النهار فما بلَغ فهو ما مَضَى من النهار من طلوع الشمس الى وَقْت الاجتماع من الساعات الزمانيّة. وإِن كان ما أَخْرَجْتَ سِتَّ ساعات كاملة وبَقِيَ معك بَقِيَّة فأَخْرِجْها بأَزمان ساعات الليْل الى تَمَام اثنتَيْ عَشْرَةَ ساعة فإِن بَقِيَتْ ايضًا بقيّة أُخْرَى اخرجْتَها بأَزمان ساعات النهار ثانيةً فيكون ما يحصُل منها ما مَضَى من ساعات النهار \Fo{f. 98r.}من\Ln{20} طُلوع الشمس من غَدِه. وإِن شِئْتَ أن تعرِف الطالع من قِبَل هذه الساعات عرَفْتَه كالعادة ومعلوم أنّه اذا كانت ساعات الاجتماع اكثر من نصف ساعات نهار ذلك اليوم المعتَدِلة ثمّ نقَصْتَها من اثنتي \Ar{144}عشرة ساعة إِن كانت اقلَّ من اثنَيْ عشر كان الذي يَبْقَى هو مقدار ما يتقدَّم الاجتماعُ وَقْتَ انتصاف الليْل من الساعات المعتدلة وإِن كانت الساعات اكثرَ من \Over{يب} الى تمام نصف ساعات تلك اللَّيْلة المعتدِلة وأَلْقَيْتَ منها اثنتي عشرة ساعة كان الباقي هو مِقْدار ما يتأَخَّر الاجتماع بعد وقت انتصاف الليْل من ساعات الاعتدال. وان كانت اكثر من اثني عشر مع ما يُضاف اليْها من نصف ساعات الليل فانقُصْها من \Over{كد} ساعة فما بَقِيَ فهو مقدار ما يتقدَّم الاجتماع وقتَ انتصاف النهار من الغَدِ من\Ln{5} ساعات الاعتدال فبِمَا قد وَصَفْنا تعلَم وقت الاجتماع او الاستقبال ومواضع الشمس والقمر وحاصَّة القمر وحَرَكة العَرْض في تلك الاوقات. والذي يَضْطَرّ الى تعديل حاصَّة القمر بسُدْس وثُمْن الفَضْل هو أنّه لا يتهيَّأُ وليْس بالواجب في كلّ حِين أن يكون وقت الاجتماع الاوسط هو وقت الاجتماع الحقيقيّ فإِذا اغْفَلْنا ما يقَع في الحاصّة من قِبَل البُعْد المضْعَف الذي بين الشمس والقمر أَمْكَنَ أن يقَع في وقت الاجتماع او في وقت الاستقبال اختلاف يتهيَّأُ اكثرُ ما يبلُغ في المِقْدار رُبْع ساعة بالتقريب وذلك\Ln{10} أنّه اذا كان تعديل الشمس مقدار جُزْءَيْن ومقدار تعديل القمر ثلثة اجزاء اجتمع من ذلك اذا كان احد التعديلَيْن زائدًا على المسير الاوسط والآخر ناقصًا منه مِقْدَار خمسة اجزاء وضِعْفها عشرة اجزاء وهو البُعْد المضعَف وتجِد تعديل الحاصَّة عند مِثْل هذا البعد إِمّا بالزيادة وإِمّا بالنقصان قريبًا من درجة ونصف وهذا هو مقدار سُدْس وثُمْن الفَضْل بالتقريب واذا كان القمر من فلك التدوير حيْثُ يَجِب أن يكون تعديله \Fo{f. 98v.}المقوَّم ثلثة اجزاء كانت حِصّة الدرجة والنصف من ذلك قريبًا من ثُمْن جزء\Ln{15} ويقَع ذلك بسَبْق القمر قريبًا من رُبْع ساعة. ﴿ وامّا بطلميوس ﴾ فإِنّه جعَل القِيَاس في ذلك على اكثر التعديلَيْن حيْثُ يكون تعديل القمر خمسة اجزاء والشمس جُزْءَيْن وثلثًا وعشرين دقيقة لحسابه الذي عمِل عليه فيجتمع من فَضْل ما بين الشمس والقمر سبعة اجزاء و\Over{كج} دقيقة وضِعْف ذلك هو \Over{يد} جزءًا \Over{مو} دقيقة بالتقريب وعلى هذا القِيَاس لا يُوجب أن يقَع من ذلك اكثر من ثُمْن ساعة كما ذُكِرَ\PrNote{1}{144}{Melius forte \AR{ذكَرنا}; Plato: « diximus ».} ولكِنَّه اذا كان تعديل القمر خمسة اجزاء لم تكُنْ حِصَّة الجزء الواحد والجُزْءَيْن التي تُزاد على حاصَّة القمر حينئِذٍ\Ln{20} او تُنْقَص منها إِلّا شَيْئًا يسيرًا لا مِقْدارَ له وهو عند الثلثة اجزاء اكثر اختلافًا منه عند الخمسة اجزاء ولذلك ما يتهيّأ أن يكون الأمْر فيه\PrNote{2}{144}{Aut \AR{ما} antecedens « id quod » significat, aut \AR{إِلّا} addendum est; Plato: « qua re ita res se habet ut diximus ». Cfr. \AR{٦٢}, 2, ubi Plato: « quare Ptole- maeus in autumnali observatione confidens ».} كما ذكَرْنا. ومن البَيِّنِ ايضًا أنّه اذا قسَمْنا الفضل الذي بين \Ar{145}الشمس والقمر على سَبْق القمر المأْخوذ بالحاصّة التي تكون فيما بين الاجتماع الاوسط والحقّيّ إِنّ ذلك هو أَصحُّ وأَحْكَم. ومَعْرِفة ذلك أن تأْخُذ نصف الفضل الذي بين الشمس والقمر فتَزيد عليه نِصْفَ سُدْسِه ثمَّ تنقُصه من الحاصّة المعدَّلة اذا كان الفَضْل للقمر وتَزيده عليها اذا كان الفضل للشمس فتصِحّ لنا حاصّة القمر لوَسَط ما بين الاجتماع الحقيقيّ والاوسط فتأْخُذ بها مَسِير القمر في الساعة وتنقُص منه مسير الشمس وتعمَل على سَبْق القمر الباقي في قِسْمة الفضل فقَطْ. ﴿ وإِن شِئْتَ أَنْ تحسِب الاوقات ﴾\Ln{5} بجِهَة أُخْرَى على مَذْهَب الدقائق وهو المذهب الذي يكون به اليوم والليلة ستّين دقيقة فانظُرْ الى ساعات الاجتماع المعتدلة الحقيقيّة التي من بَعْدِ انتصاف النهار في المدينة فاضرِبْها في دقيقتَيْن ونصف فإِن كان ما اجتمع منه ثلثين دقيقة فالاجتماع نصف الليل وان كان اقلّ من ذلك فهو قَبْلَ نصف الليل وان كان اكثر فبَعْدَ نصف الليل فأَنْزِلْ هذه \Fo{f. 99r.}الدقائق التي تحصُل لك بمَنْزِلة الدرج\PrNote{1}{145}{Cod. \AR{البروج}} لتكون مَكانَ كلّ دقيقة منها دَرَجَةٌ ومَكانَ كلّ ثانية دقيقةٌ ثمّ اعرِفْ أزْمان ساعات النهار والليْل وإِن كانت\Ln{10} تلك الدرج\PrMark{1} اقلَّ من ازمان ساعات النهار فالاجتماع نهارًا فاقسِمْها على سُدْس ازمان ساعات النهار فما بلَغ فهو ساعات زَمَانيّة من بَعْدِ ٱنْتِصاف النهار وإِن كان تلك الدرج\PrMark{1} اكثرَ من ازمان ساعات النهار الى تَمام ثلثين فانقُصْ منها ازمان ساعات النهار وما بَقِيَ فاقْسِمْه على سُدْس ازمان ساعات الليْل فما خرَج فهو ما يَمْضِي من اوّل الليْل من الساعات الزمانيّة الى نِصْف الليل وإِن كانت اكثرَ من ثلثين فأَلْقِ منها ثلثين وما بَقِيَ إِن كان اقلَّ من ازمان ساعات الليْل فاقسِمْه على سُدْس ازمان\Ln{15} ساعات الليل فما خرَج فساعات زمانيّة من بعد انتصاف الليل وإِن كانت الدرج\PrMark{1} اكثرَ من ازمان ساعات الليْل فانقُصْ منها ازمان ساعات الليْل فما بَقِيَ فاقسِمْه على سُدْس ازمان ساعات النهار فما خرَج فساعات زمانيّة ماضية من طُلوع الشمس من غَدٍ إِن شاءَ اللّٰه.

\ArHead{الباب الثالث والاربعون}{43}{في معرفة كُسُوف القمر بالحِساب والجَدْوَل ومَعْرِفة أقْدار الكسوف واوْقاته وجهة الظُّلْمة والانجلاء من دَوَائِر الآفاق المختلِفة للبُلدان.\Ln{5}\Ar{146}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\104\86\053 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\103\86\117\86\063\86\117\86\110\86\101 \86\047\86\104\86\102\86\105\86\061 \86\050\86\047\86\104\86\055\86\120\86\063\86\047\86\050 \86\110\86\047\86\104\86\054\86\116\86\057\86\122\86\110\86\116\86\104 \86\110\86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\043\86\102\86\122\86\057\86\047\86\061 \86\047\86\104\86\103\86\063\86\110\86\101 \86\110\86\047\86\110\86\122\86\102\86\047\86\052\86\107 \86\110\86\054\86\107\86\051 \86\047\86\104\86\070\86\117\86\121\86\104\86\122\86\105\86\051 \86\110\86\047\86\104\86\047\86\106\86\054\86\104\86\047\86\041 \86\105\86\106 \86\057\86\116\86\110\86\116\86\047\86\046\86\120\86\061 \86\047\86\104\86\042\86\101\86\047\86\102 \86\047\86\104\86\105\86\056\86\052\86\104\86\120\86\101\86\051 \86\104\86\104\86\050\86\117\86\104\86\057\86\047\86\106.}{\AR{الباب} 43}

قال اذا اردتَّ أن تعرِف كُسُوف القمر فتفقَّدْ حَرَكة العَرْض الوُسْطَى في الاسْتِقْبالات فإِن كانت فيما بين الحُدُود الكُسُوفيّة المرسومة في صَفْح شُهور الاجْتِماعات والمُقَابَلات فإِنّه قد يُمْكِن أن ينكسِف القمر وإِن زاد على تلك الاقدار او نقَص منها لم يُمْكِنْ أن ينكسِف فإِن كان في المُمْكِن ان ينكسِف فانظُرْ الى حَرَكة العَرْض المعدَّلة لوقت الاستقبال فإِن كانت \Over{شس} دَرَجَة سَوَاءً فالقمر في\Ln{10} نَفْس عُقْدَة الرَّأْس وإِن كانت \Over{قف} درجة سَوَاءً فالقمر في نَفْس عُقْدَة الذَّنَب. فإِن زاد على احد هٰذَيْن العَدَدَيْن فقد جاوَز العُقْدة بقَدْر \Fo{f. 99v.}الزيادة وإِن كان اقلَّ فهو دُونَ العَقْد وبقَدْر النقصان فإِذا كان القمر في نفْس العَقْد كان الكُسوف اتمَّ ما يكون. وإِن كان بُعْده عن إِحْدَى\PrNote{1}{146}{Cod. \AR{احد}} من العُقْدَتَيْن اكثرَ من \Over{يب} درجة من أَمَامها او من خَلْفها فإِنّه لا يُمْكِن أن ينكسِف وان كان اقلَّ من ذلك انكسَف وكان كُسوفه على قَدْر بُعْده وقُرْبه من العُقْدَة. فإِن كان وقت الاستقبال ليلًا او قُرْبَ طُلوع\Ln{15} الشمس او غُروبها فإِنّ الكسوف يُرَى كلّه او بَعْضه بحَسَب الوقت فإِذا علِمْتَ أنّه ينكسِف ويُرَى الكُسوف او بَعْضه فأَدْخِلْ حركة العرض المقوَّمة لوقت الاستقبال الى جداول التعديل وخُذْ عرض القمر واعرِفْ جِهَته وإِن شِئْتَ فاعرِفْه ببُعْد القَمَر عن العُقْدة والمَعْنَى واحد في الأَمْرَيْن جميعًا فما حصَل عرض القمر ]الحقيقيّ لوَسَط الكُسُوف[\PrNote{2}{146}{Supplevi iuxta Platonis versionem.} فاحفَظْه ثمّ أَدْخِلْ حاصَّة القمر المصحَّحة لوقت الاستقبال الى جداول التقويم وخُذْ ما تحتها في الجَدْوَل الثالث الذي فيه حِصَص البُعْد فما بلَغ من الدقائق\Ln{20} فاعرِفْ مِقْداره من ستّين فما كان فخُذْ من الخَمْس الدقائق والنِّصْف والرُّبْع التي بها يختَلِف قُطْر القمر مِثْلَ ذلك فما حصَل فزِدْه ابدًا على تِسْع وعشرين دقيقة وثلثين\PrNote{3}{146}{Cod. \AR{واربعين}} ثانية التي هي قُطْر القمر في أَرْفَعِ \Ar{147}بُعْده فما بلَغ فهو قطر القمر المعدَّل فاحفَظْه وكذلك ايضًا تأْخُذ قَدْر دقائق الجَدْوَل الثالث من ستّين من السَّبْع الدقائق ونِصْف التي بها يتفاضَل نصف قطر الظِّلّ فما حصَل فزِدْه على ثمانٍ وثلثين دقيقة ونصف التي هي مقدار ]نصف[ قطر الظِّلّ في أَبْعَد بُعْد القمر فما بلَغ فهو قُطْر الظلّ المعدَّل. ﴿ وإِنْ شِئْتَ أن تعلَم ذلك حِسابًا ﴾ بجِهَة أُخْرَى فخُذْ حركته المختلِفة في الساعة فاضرِبْها في ستّة غَيْر ثُمْن فما بلَغ من الدقائق فخُذْ سُدْسها فما حصَل فهو مِقْدار قطر القمر المعدَّل. فإِذا اردتَّ أن تعرِف\Ln{5} نصف قطر الظِّلّ المعدَّل فاضرِبْ نصف قطر القمر ]المعدَّل[ في اثنَيْنِ وثلثة أَخْماس فما بلَغ فهو مِقْدار نصف قطر الظِّلّ \Fo{f. 100r.}المعدَّل. فإِذا عرفْتَ قُطْر القمر ونِصْف قطر الظِّلّ بأيّ الجهتَيْن شِئْتَ فخُذْ نصف قطر القمر المعدَّل فزده على نصف قطر الظلّ المعدّل فما بلَغ فهو نصف القُطْرَيْن فاحفَظْه ثُمَّ انظُرْ فإِن كان عرض القمر الحقّيّ مثل نصف القطريْن فإِنّه يُماسّ خطّ الظلّ الأَقْصَى ولا ينكسِف منه شيْء وان كان اقلّ من نصف القطريْن فانقُصْه من نصف القطريْن فما بَقِيَ فانظُرْه إِن كان مثل قطر القمر فإِنّ\Ln{10} القمر ينكسِف كلّه ولا يكون له مَكْث وإِن كان اكثرَ من قُطْر القمر فإِنّه ينكسف كلّه ويكون له مَكْث. وان كان اقلَّ فإِنّه لا ينكسِف كلّه فاضرِبْ تلك الدقائق التي فضِلَتْ لك حِينَ نقَصْتَ عَرْض القمر من نصف القطريْن في اثنَيْ عشر فما بلَغ فاقسِمْه على قطر القمر المعدَّل فما خرَج فهو مقدار ما ينكسِف من قطر القمر بالمقدار الذي يكون قطره \Over{يب} جزءًا ويُسَمَّى ذلك اصابعَ الكُسوف فاحفَظها وان كان للقمر مَكْث فانقُصْ قطر القمر المعدَّل من تلك الدقائق الباقية فما بَقِيَ فهو دقائق المكث\Ln{15} فاضرِبها ايضًا في \Over{يب} فما بلَغ فاقسِمْه على قطر القمر فما خرج من الاصابع فزِدْه على اثنتَيْ عشرة اصبعًا التي هي قطر القمر كلّه فما بلَغ فهو اصابع الكسوف من بَدْء\PrNote{1}{147}{Cod. semper \AR{بدو} scribit, ut \AR{جزو} pro \AR{جزء}} الكسوف الى وَسَطه فاحفَظْها. وان شِئتَ أن تضرِب تلك الدقائق الباقية من\PrNote{2}{147}{Cod. \AR{فى}} نصف القطريْن ناقصة كانت من قطر القمر أمْ زائدة عليه في \Over{يب} وتقسِم ما يجتمع من ذلك على قطر القمر فما حصَل فهو اصابع الكسوف. ثمّ اضرِب نصف القطريْن في مثله فما بلَغ فانقُصْ منه عرض القمر مضروبًا في مثله فما بَقِيَ فخُذْ جِذْره فما حصَل فهو\Ln{20} دقائق السُّقوط والمكْث جميعًا إِن كان للقمر مَكْث وإِن لم يكُنْ له مكث فهي دقائق السقوط. فأَيّ هٰذَيْن اتَّفَقَ فاقسِمْه على سَبْق القمر فما حصَل فهو ساعات السُّقوط \Fo{f. 100v.}او ساعات السقوط والمكْث على \Ar{148}حَسَب ما يتَّفِق فانقُصْها من ساعات الاستقبال التي هي ساعات وَسَط الكُسوف فما بَقِيَ فهو ساعات بَدْء الكسوف وزدْها ايضًا على ساعات وَسَط الكسوف فما بلَغَتْ فهي ساعات تَمام الانْجِلَاء المُعْتَدِلَة. فإِن كان للقمر مَكْث فانقُص قطر القمر المعدَّل من نصف القطريْن فما بَقِيَ فهو دقائق مقدار المَكْث كلّه فاضرِبْها في مثلها فما بلَغَتْ فانقُص منها عرض القمر مضروبًا في مثله فما بَقِيَ فخُذْ جِذْره فما حصَل فاقسِمه على سَبْق القمر فما خرَج فهو ساعات المكْث فانقُصْها من وَسَط الكسوف فما بَقِيَ فهو\Ln{5} ساعات بَدْء المكث وزِدْها ايضًا على ساعات وَسَط الكسوف فما بلَغ فهو ساعات بَدْء الٱنْجِلَاء. فإِذا لم ينكسِفِ القمر كلّه كان له في الكُسوف ثلثة أزمان وكذلك إِن انكسف كلّه ولم يكُنْ له مَكْث وأمّا اذا كان له مكث كانت له خمسة ازمان وهذه الازمان المذكورة هي بالقَوْل المُطْلَق ولَيْسَتْ على أَحَقّ الحقيقة في الحِساب وذلك أنّ عَرْض القمر يتغيَّر فيما بيْن أوّل الكسوف الى وسطه ومن وسطه الى آخِر الانجلاء فتتغيَّر أَقدار الأَزْمِنة التي عن جَنْبَيْ وسط الكسوف بتغيُّر عرض القمر وأمّا وسط\Ln{10} الكسوف فبَيِّنٌ أنّه لا يتغيَّر. فإِذا اردتَّ أن تُحْكِم ذلك حتَّى لا يقَع من قِبَله خَلَل في الحساب فخُذْ دقائق السقوط والمكث او دقائق السقوط أيّهما اتّفق وهي التي أَمَرْتُك أن تقسِمها على سَبْق القمر فزِدْ عليه نصف سُدْسها فما بلَغ فانقُصه من حَرَكة العرض المقوَّمة لوقت الاستقبال فما بقي فهو حركة العرض لبَدْء الكُسوف المُطْلَق فاحفَظْها ثُمَّ زِدْ تلك الدقائق مع نِصْف سُدْسها ايضًا على حركة العرض المقوَّمة لوَقْت الاستقبال \Fo{f. 101r.}فما بلَغت فهي حركة العرض لتَمَام الانجلاء المُطْلَق فاعرِف عرض القمر في\Ln{15} كلّ واحد من الزَّمانَيْن بحركة العرض فيه ثمّ اضرِب عرض القمر لبَدْء الكسوف في نفسه وانقُصه من نصف القطْرَيْن مضروبًا في مثله فما بَقِيَ فزِدْ عليه فَضْل ما بيْن عرض القمر لبدء الكُسوف وبين عرضه لوَسَط الكسوف مضروبًا في نفسه وخُذْ جِذْر ما اجتمع فما حصَل فهو دقائق السُّقوط من اوّل الكسوف الى وسطه فاقسِمْها على سَبْق القمر فما خرَج من الساعات فانقُصه من ساعات الاستقبال فما بَقِيَ فهو ساعات بَدْء الكسوف المُحْكَم ثمّ اضرِب عرض القمر لتَمَام الانجلاء في مثله وانقصه من\Ln{20} نصف القطريْن مضروبًا في نفسه فما بقي فزِدْ عليه فَضْل ما بين عرض القمر لوسط الكسوف وبين عرضه لتمام الانجلاء مضروبًا في مثله فما بقي فخذ جذره فما حصَل فهو دقائق السقوط والمكث فاقسِمها على سَبْق القمر فما حصَل فزده على ساعات الاستقبال فما بلغت فهي ساعات تمام الانجلاء المُحْكَم. وكذلك اذا اردتَّ أن تُحْكِم زمان بدء المكث وزمان بدء الانجلاء نقَصْتَ دقائق المكث التي امرْتُك \Ar{149}أن تقسِمها على سَبْق القمر مع نِصْف سُدْسها من حركة العرض لوقت الاستقبال وزِدْتها ايضًا على حركة العرض لوقت الاستقبال حتَّى تعرِف حركة العرض للوقتَيْن ثمّ تعلَم بها عرض القمر على تلك الجهة في كلّ واحد من الزمانَيْن فتنقُصه من نصف القُطْرَيْن فما بقي اخذتَّ زيادته على قطر القمر فضرَبْتَها في مثلها فما اجتمع نقصته من جُمْلة دقائق المكث المضروبة في مثلها فما بقي لك من كلّ واحد منهما حفِظتَّه. ثمّ زدتَّ عليه ما بين عرض القمر لوسط الكسوف وعرضه في ذلك الزمان\PrNote{1}{149}{Plato omnino ut codex; sed locus post verba \AR{من الزمانين} procul dubio est corruptus et hoc modo restituendus: \AR{فتنقصه مضروبًا في نفسه من نصف القطرين المضروب في نفسه ايضًا الذي هو جُمْلة دقائق المكث كلّه المضروبة في مثلها فما بقي لك من كلّ واحد منهما حفظته}. \AR{ثمّ زدت عليه ما بين عرض القمر لوسط الكسوف وعرضه في ذلك الزمان مضروبًا في مثله}} واخذتَّ\Ln{5} جِذْر ما يجتمع من ذلك وقسَمْتَه على سَبْق القمر فما حصَل لزمان الابتداء نقصته من ساعات \Fo{f. 101v.}الاستقبال وما حصل لزمان الانجلاء زدتَّه على ساعات الاستقبال فما بلَغ كلّ واحد منهما فهو ساعات بَدْء المكْث وبدء الانجلَاء. ﴿ فإِن لم ينكسِفِ القمر كلّه ﴾ واردْتَّ أن تُعَدِّد اصابع الكُسوف بالحِساب فتعلَمَ تَكْسِير ما يقَع في دائرة الظِّلّ من دائرة القمر بالمقدار الذي به يكون تكسير دائرة القمر \Over{يب} جُزْءًا وهي التي تسمَّى بالأصابع فخُذْ نصف قُطْر القمر المعدَّل فانقُصْ منه \Over{\AbjadZero{} يد ن} التي هي نصف قطره الأَبْعَد\Ln{10} فما بَقِيَ فاضرِبه في سِتَّة فاقسِمْه على نصف قطر القمر الابعد المذكور فما حصَل من إِصْبَع او جزء من اصبع فزِدْه على الستّ اصابع الني هي نصف قطر القمر الابعد فما حصَل من الاصابع فهو اصابع نصف قطر القمر المعدَّلة\PrNote{2}{149}{Forte melius \AR{المعدَّل}} فاحفَظْها ثمّ أَضْعِفْ ذلك فما بلَغ فهو اصابع قطر القمر كلّه فاضرِبها في ثلثة اجزاء وثماني دقائق ونصف التي هي قَدْر الدائرة من القمر فخُذْ نِصْفه واضرِبْه في اصابع نصف قطر القمر فما حصَل فهو تَكْسير دائرة القمر فاحفَظْه ثمّ خذ زيادة نصف قطر الظِّلّ المعدَّل على \Over{\AbjadZero{} لح ل}\PrNote{3}{149}{Cod. \AbjadZero{} \AR{يح ل}} فما كان\Ln{15} فاضعفه فما بلغ فاضرِبه في \Over{يب} واقسِمْه على سَبْعة وسبعين التي هي قطر الظِّلّ الأَبْعَد كلّه فما حصَل فأصابع فزدها على إِحْدَى وثلثين إِصْبَعًا وحُمْس إِصبع التي هي اقلّ قطر الظلّ في ابعد بُعْد القمر فما بلغ فهو اصابع قطر الظلّ فاضرِبها في ثلثة اجزاء وثماني دقائق ونصف فما بلغ فهو محيط دائرة الظلّ فخُذْ نصفه فاضربه في اصابع نصف قطر الظلّ فما بلَغ فهو تكسير دائرة الظلّ ثمّ اجمَعْ اصابع قطر الظلّ واصابع قطر القمر فما بلغ فهو اصابع القطرَيْن فاحفَظْه ثمّ اضرِب اصابع الكسوف في اصابع قطر القمر\Ln{20} \Ar{150}فما بلغ فاقسِمْه على \Over{يب} فما خرَج فهو اصابع الكسوف المقوَّمة فأَضْعِفْها فما بلغ فانقُصْه من اصابع القطريْن فما بَقِيَ فهو ضِعْف ما بين المَرْكَزَيْن ثمّ انقُص اصابع \Fo{f. 102r.}الكسوف المقوَّمة من اصابع قطر القمر فما بقي فاضربه في اصابع الكسوف المقوَّمة فما بلغ فاقسمه على ضِعْف ما بين المركزيْن فما حصَل فهو سَهْم الدائرة من الظلّ فانقصه من اصابع الكسوف المقوَّمة فما بقي فهو سَهْم دائرة القمر فانقصه من اصابع قطر القمر فما بقي فاضربه في سَهْم دائرة القمر فما بلغ فخذ جِذْره فهو نصف الوَتَر المُشْتَرِك فاحفَظْه. ثمّ\Ln{5} خذ اصابع الكُسوف المقوَّمة فإِن كانت اقلَّ من اصابع نصف قطر القمر فانقُصْها من اصابع نصْف قطر القمر وان كانت اكثر منها فانقص منها اصابع نصف القطر من القمر فما حصَل من النُّقْصان فأَضِفْه الى سَهْم الظلّ\PrNote{1}{150}{Cod. et Plato \AR{دايرة القمر}} وما حصَل من الزيادة فخذ فَضْل ما بيْنَه وبين سَهْم الظلّ\PrNote{2}{150}{Correxi pro \AR{دايرة القمر}} فما حصل من إِحْدَى الجِهَتَيْن فاضرِبْه في نصف الوَتَر المشترِك فما بلَغ فهو تكسير مُثلَّثة القمر فاحفَظْه ثمّ خُذْ اصابع نصف قطر الظلّ فانقص منها سَهْم الظلّ\PrNote{3}{150}{Correxi ut supra.} فما بَقِيَ فاضربه في نصف الوَتَر المشترِك فما بلَغ فهو تَكْسير مُثلَّثة الظلّ\Ln{10} فاحفَظْه ثمّ اضرب نصف الوتر المشترك في سِتّة فما بلَغ فاقسمه على اصابع نصف قطر القمر فما بلغ فاضربه في عشرة اجزاء لتصير على حِصَّته من نصف القطر فما بلغ فقَوِّسْه من جَدْوَل الأَوْتار المنصَّفة فما حصل من القَوْس فاضرِبه في اصابع رُبْع\PrNote{4}{150}{Ad- didi Platone duce.} محيط الدائرة من القمر فما بلَغ فهو حِصَّة القوْس فٱقْسِمه على تسعين فما حصل فهو قوس القمر فاضربه في اصابع نصف قطر القمر فما بلغ فهو تكسير قوس القمر فاعرِفْه. ثمّ خُذْ نصف الوَتَر المشترِك ايضًا فاضربه في \Over{يه} جزءًا وثلثة اخماس الجزء التي هي اصابع نصف قطر\Ln{15} الظلّ الاقلّ فما بلغ فاقسمه على اصابع نصف قطر الظلّ فما حصَل فاضربه في ثلثة اجزاء وخمسين دقيقة ونصف وربع دقيقة وخُمْس\PrNote{5}{150}{Ex coniectura restitui verbum tineis erosum; Plato nihil habet.} عُشْر الدقيقة ليصير على حِصَّته من نصف القطر فما بلغ فقَوِّسْه في جداول الاوتار المنصَّفة فما حصل من القوس فاضربه في رُبْع مُحيط دائرة الظلّ واقسِمه على تسعين فما حصل \Fo{f. 102v.}فهو قوس الظلّ فاضربه في اصابع نصف قطر الظلّ فما بلغ فهو تكسير قوس الظلّ فأَضِفْه الى تكسير قوس القمر فما بلغ فانقص منه تكسير مثلَّثة القمر مع تكسير مثلَّثة الظلّ جميعًا فما بَقِيَ فهو تكسير القِطْعَة\Ln{20} المنكسِفَة من دائرة القمر فاضربه في \Over{يب} واقسمه على تكسير دائرة القمر التي حفِظْتَّ بَدْئًّا فما حصل من الأصابع فهو مقدار ما ينكسف من دائرة القمر بالمقدار الذي يكون جميع تكسيرها \Over{يب}. ﴿ وان \Ar{151}اردتَّ أن تعلَم سَمْت ﴾ الناحية التي منها\PrNote{1}{151}{Cod. \AR{بينها}; cfr. statim infra.} يكون ابتداء الظُّلْمة في دائرة القمر والناحية التي منها يَنْجَلي من دائرة الأُفْق وصورة الكُسوف فأَقِمْ طالع كلّ زمان من أزمان الكسوف وٱعْرِفْ سَمْت طالع كلّ زمان منها من دائرة الافق على الرَّسْم المتقدِّم في صَدْر الكتاب ثمّ خُذْ عرض القمر في زَمان بَدْء الكسوف وزمان تَمام الانجلاء اذا لم ينكسِفِ القمر كلّه وأمّا اذا انكسف القمر كلّه وكان له مَكْث فخذْ عرضه لبَدْء الانجلاء ايضًا فما حصَل لك من هذه العُروض فاضرِب كلّ واحد منها في\Ln{5} نصف القطر واحفَظْه فما حصل لبدء المكث وبدء الانجلاء فاقسمه على جميع دقائق المكث كلّه وما حصل لبدء الكسوف وتَمام الانجلاء فاقسمه على نصف القطرَيْن فما حصل فدَرَج فقَوِّسْها في جَدْوَل الاوتار المنصَّفة فما بلَغَتِ القوس لكلّ واحد من تلك الأزْمِنَة فهو مقدار ٱنْحِراف ظُلْمة الكسوف في ذلك الزمان فاحفَظْ كلّ واحد منها على جِهَته فإِن كان مركز القمر الحقيقيّ على نطاق البُروج أعني لا عَرْضَ له في احد الأَزْمِنَة أمّا اذا كان في اوّل الكسوف واوّل الانجلاء فانّ ابتداء اوّل الظُّلْمه\Ln{10} واوّل الانجلاء من جِهة سَمْت الطالع في كلّ واحد من الزمانَيْن وأمّا إِن كان ذلك في ابتداء المَكْث وتَمَام الانجلاء فإِنّهما من جِهة سَمْت الجزء الغارب في كلّ واحد من الزمانَيْن. وامّا اذا لم يكُنِ القمر على نطاق البروج \Fo{f. 103r.}وكان له عرض في إِحْدَى الجهتَيْن فأَخْرِج انحراف الكُسوف في زمان بَدْء الكسوف وتمام\PrNote{2}{151}{Cod. \AR{وبدو}} الانجلاء. أمّا في زمان بدء الكسوف فمن حَدّ سَمْت الطالع بَدْء الكسوف في دائرة الأُفْق الى خِلاف جِهة عرض القمر وامّا في زمان تمام الانجلاء فمن حَدّ سمت غاربه الى خِلاف عرض\Ln{15} القمر ايضًا وامّا في زمان بدء الانجلاء وزمان بدء المَكْث فإِنّك تُخْرِج ٱنْحِراف ظُلْمة الكسوف في زمان بدء الانجلاء من حَدّ سَمْت الجزء الطالع فيه الى جِهة عرض القمر وكذلك تُخْرِج ايضًا انحراف زمان بدء المكث من حدّ سمت الجزء الغارب فيه الى جِهة عرض القمر فحَيْثُ ٱنتهى بك العَدَد في كلّ واحد من الازمان من دائرة الأُفْق فإِلى سَمْت ذلك الجزء من دائرة الافق يكون انحراف الظُّلْمة والانجلاء من دائرة القمر. وإِن لم ينكسفِ القمر كلّه فإِنّ انحراف الظلمة في وَسَط\Ln{20} الكسوف يقَع ابدًا على زاوية قائمة على فلك البروج وذلك حيْثُ تحُدّه القَوْس التي تجوز على قُطْبَيْ فلك البروج وعلى موضِع القمر ودائرة الأُفْق. ومَعْرِفة ذلك بأنْ تأخُذَ زاوية الطول المعلومة لزمان\PrNote{3}{151}{Cod. \AR{بزمان}} \Ar{152}وَسَط الكسوف على الجهة التي ذكَرْنا في استخراجها لمعرفة اختلاف مَنْظَر القمر فتُخْرِجها من حَدّ سَمْت طالع وسط الكسوف الى خِلاف جهة عرض القمر اذا كان القمر فيما يَلي المشْرِق واذا كان فيما يلي المغرِب أَخْرَجْتَها من حدّ سمت غارب وسط الكسوف الى خلاف جهة عرض القمر ايضًا فحيثُ انتهى بك العَدَد من دائرة الافق فإِلى ذلك الجزء منها يجوز مَيْل سَمْت الظُّلْمة في وسط الكسوف هذا اذا كان عرض القمر في الشَّمال وامّا اذا كان في الجَنوب وكان في ناحية المشرِق اخرجتَ الزاوية\Ln{5} من سمت الغارب وان كان في ناحية المغرب فمن سمت الطالع الى خِلاف جِهة عرض القمر. ﴿ وإِن اردتَّ معرفة ﴾ كسوف القمر بالجَدْوَل بالتقريب فأَدْخِل عرض القمر الحقّيّ لوقت الاستقبال الى جَدْوَلَيْ كسوف القمر \Fo{f. 103v.}اللّذَيْن للبُعْد الابعد والبعد الاقرب فإِن وجَدتَّه في جَدْوَل البعد الاقرب وَحْدَه دُونَ الابعد فخُذْ ما بإِزائه من الاصابع ودقائق السُّقوط فخذ من كلّ واحد منهما بقَدْر ما تكون دقائق حِصَص البعد التي في الجَدْوَل الثالث المرسومة بإِزاء حاصَّة القمر المعدَّلة لوقت الاستقبال في جداول\Ln{10} التَّقْويم من ستّين دقيقة فما حصل من كلّ واحد منهما فهو مقدار اصابع الكسوف ومقدار السُّقوط. وان وقَع عرض القمر في الجَدْوَلَيْن جميعًا فخُذْ ما بإِزائه في كلّ واحد منهما من الاصابع والسقوط والمَكْث إِن كان للقمر مكث فأثْبِتْ ما يحصُل من كلّ واحد من الجَدْوَلَيْن على جِهَته وخذ فَضْل ما بين الجدْولَيْن في الاصابع والسقوط والمكث وخذ من كلّ واحد من هذه الفُضُول بمقدار ما تكون دقائق الجَدْوَل الثالث من جداول التقويم التي بإِزاء حاصَّة القمر من ستّين دقيقة فما حصَل من\Ln{15} كلّ واحد منها\PrNote{1}{152}{Cod. \AR{منهما}} فزده على نَظِيره من\PrNote{2}{152}{Cod. \AR{مع}} الذي حصَل من الجَدْوَل الأَوَّل الذي للبُعْد الابعد أَبَدًا فما بلَغَتْ اصابع الجَدْوَل الاوّل ودقائق السقوط والمكث فيه بَعْدَ الزيادة فهو اصابع الكسوف من قُطْر القمر ومقدار السقوط ومقدار المكث إِن وجدتَّ للقمر مَكْثًا فإِن كانت هذه الاصابع اقلَّ من \Over{يب} فإِنّ القمر لا ينكسِف كلُّه ولا تَجِدُ له عند ذلك مَكْثًا وإِن كانت اكثر من \Over{يب} انكسف القمر كلّه وكان له مكث بقَدْر ما يدخُل في الظُّلْمة وإِن كانت الاصابع \Over{يب} سَوَاءً فإِنّ القمر ينكسف كلّه فقَطْ.\Ln{20} ثمَّ ٱقْسِم دقائق السقوط على سَبْق القمر وكذلك دقائق المكث إِن كان للقمر مكث فما حصَل فهو ساعات السقوط وساعات المكث إِن كان للقمر مكث فإِن لم تَجِدْ له مكثًا فانقُص ساعات السقوط \Ar{153}من ساعات الاستقبال فما بَقِيَ فهو ساعات بَدْء الكسوف وزِدْها ايضًا على ساعات الاستقبال فما بلَغَتْ فهو ساعات تَمَام الانجلاء وأمّا ساعات وَسَط الكسوف فإِنّها ساعات الاستقبال \Fo{f. 104r.}فإِذا كان للقمر مكث فٱجْمَع ساعات السقوط والمكث جميعًا فانقُصْها من ساعات الاستقبال فما بقي فهو ساعات بدء الكسوف وزِدْ ذلك ايضًا على ساعات الاستقبال فما بلغت فهو تَمَام ساعات الانجلاء ثمّ انقُصْ ساعات المكث وَحْدَها من ساعات الاستقبال فما بقي فهو ساعات بدء المكث وزِدْها ايضًا على ساعات\Ln{5} الاستقبال فما بلَغ فهو ساعات بدء الانجلاء بالتقريب. وإِن كانت اصابع الكسوف اقلّ من \Over{يب} فأَدْخِلْها في جَدْوَل أَقْدَار الكُسُوف في سَطْر العَدَد وخُذْ ما تَحْتَها في الجَدْوَل الثاني المرسوم عليه أقدار كسوف القمر فما كان فهو مقدار ما ينكسِف من دائرة القمر بالمقدار الذي يكون تكسيرها \Over{يب}. فإِذا اردتَّ أن تعرِف الناحية التي منها تبتدِئُ ظُلْمَة الكُسوف والناحية التي منها يكون تَمَام الانجلاء فأَدْخِلْ اصابع الكسوف التي من قُطْر القمر في سَطْر عَدَد الاصابع من جداول انحراف الظُّلَم وخذ ما بإِزائها في\Ln{10} الجَدْوَل الثالث وايضًا في الجَدْوَل الرابع إِن كان للقمر مكث فما حصَل من الجَدْوَل الثالث فهو انحراف زمانِ ابتداء الكسوف وتمام الانجلاء وما حصَل من الجَدْوَل الرابع فهو انحراف زمانِ المَكْث وبَدْء الانجلاء فاحفَظْه ثُمَّ اطلُب في دائرة السَّمْت المرسوم فيها السبع الدَّوَائِر للأَقاليم السبعة وخُذ السمت المرسوم تحت البرج الطالع والغارب في الإِقْليم المحدود وتحت البرج الذي يتلوه ثمَّ خذ فَضْل ما بين سَمْتَيِ البُرْجَيْن فاضرِبه في دَرَجات الطالع فما بلَغ فاقسِمْه على ثلثين فما حصَل فزِدْه على سمت\Ln{15} برج الطالع إِن كان هو الاقلّ وانقُصه إِن كان هو الاكثر فما حصل سمت الطالع او الغارب بعد الزيادة او النُّقْصان فهو سمت دَرَجَة طالع كلّ زمان وغاربه. واعلَمْ أنّ سَمْت الغارب مثل سمت\FoOnly{f. 104v.} الطالع الى خِلاف جهَته إِن كان سمت الطالع شَمَاليًّا *فسمت الغارب جَنُوبيّ\PrNote{1}{153}{Cod. \AR{جنوبيا}} فأَيّهما عرَفْتَ سَمْته فقد عرفت به سمت الآخر ومَعْرِفة جِهة السمت تُعْرَف من رُسُوم الدائرة في الجهات المرسومة التي قد وقَع عليها المشارق والمغارب الصَّيْفِيَّة والشِّتَوِيَّة وذلك أنّ الصيفيّة شَمَاليّة والشتويّة جَنوبيّة. فإِذا عرفت\Ln{20} ذلك فأَخْرِجْ اجزاء\PrNote{2}{153}{Cod. \AR{اخر}} الجَدْوَل الثالث من حَدّ سمت طالع بَدْء الكسوف الى خِلاف جهة العَرْض اعني عرض القمر وتُخْرِجها ايضًا من حدّ سمت غارب تمام الانجلاء الى خِلاف جهة عرض القمر. وأمّا اذا \Ar{154}كان للقمر مَكْث فإِنّك تُخْرِج اجزاء\PrNote{1}{154}{Cod. \AR{اخر}} الجَدْوَل الرابع من حدّ سمت الغارب من بَدْء المكث ومن حَدّ سمت الجُزْء الطالع في بَدْء الانجلاء الى جهة عرض القمر فحيْثُ انْتَهَى بك العَدَد من دائرة الافْق فهو سَمْت الظُّلْمَة والانجلاء الذي يحدُث في دائرة القمر. وهذه صورة الكُسوف على جهته وجهات الظلْمة فيه والانجلاء إِن شاء اللّٰه.

\ArFig{\begin{tikzpicture}\draw[line width=1.27pt] (130.37pt,128.70pt) circle[radius=110.62pt];
\draw[line width=1.26pt] (130.45pt,128.50pt) circle[radius=83.69pt];
\draw[line width=1.19pt] (130.54pt,128.43pt) circle[radius=61.71pt];
\draw[line width=1.23pt] (54.03pt,162.20pt) circle[radius=22.08pt];
\draw[line width=1.22pt] (130.63pt,150.14pt) circle[radius=21.78pt];
\draw[line width=1.23pt] (213.65pt,137.94pt) circle[radius=21.99pt];
\draw[line width=1.08pt] (130.30pt,239.32pt) -- (130.38pt,18.07pt);
\draw[line width=1.08pt] (19.74pt,128.82pt) -- (240.98pt,128.02pt);
\draw[line width=1.08pt] (53.28pt,162.52pt) -- (130.33pt,162.33pt);
\draw[line width=1.21pt] (53.30pt,162.29pt) -- (214.74pt,137.81pt);
\draw[line width=1.19pt] (53.74pt,162.85pt) -- (231.18pt,83.17pt);
\draw[line width=1.08pt] (130.34pt,136.94pt) -- (214.44pt,138.00pt);
\draw[line width=1.11pt] (20.49pt,115.88pt) -- (214.41pt,138.21pt);
\node[inner sep=0pt] at (130.74pt,252.30pt) {\scriptsize \ArLab{جنوب}};
\node[inner sep=0pt] at (133.38pt,232.50pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (138.78pt,202.44pt) {\normalsize \ArLab{ض}};
\node[inner sep=0pt] at (48.66pt,160.50pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (135.60pt,162.78pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (134.70pt,146.64pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (78.18pt,143.52pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (135.84pt,137.04pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (220.32pt,141.12pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (185.46pt,131.88pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt] at (0.00pt,125.70pt) {\scriptsize \ArLab{مشرق}};
\node[inner sep=0pt] at (28.20pt,135.66pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (237.00pt,123.60pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (260.82pt,124.26pt) {\scriptsize \ArLab{مغرب}};
\node[inner sep=0pt] at (134.64pt,119.52pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (29.76pt,108.96pt) {\normalsize \ArLab{ق}};
\node[inner sep=0pt] at (226.08pt,92.82pt) {\normalsize \ArLab{لا}};
\node[inner sep=0pt] at (123.18pt,26.46pt) {\normalsize \ArLab{ج}};
\node[inner sep=0pt] at (130.26pt,0.00pt) {\scriptsize \ArLab{شمال}};\end{tikzpicture}}

\Fo{f. 105r.}قال نَبْدَأُ بعَوْن اللّٰه فنخُطّ\Ln{5} خَطًّا مستقيمًا ونقسِمه بأَقسام متساوية كم شِئْتَ بَعْدَ أن يكون مثل عَدَد نِصْف القُطْرَيْن او اكثر منه ثمّ خذ من هذا الخطّ بقدر نصف القطربْن فأَدِرْ به\Ln{10} دائرة وهي دائرة نصف القطريْن التي عليها يقَع مَرْكَز القمر في وقت الابتداء وتمام الانجلاء ثمّ خذ ايضًا بقَدْر نصف قطر الظلّ فأدِرْ به دائرة على مركز الدائرة\Ln{15} الأُولَى تقَع في داخِل تلك الدائرة وهي دائرة الظِّلّ ثمّ رَبِّعِ الدائرتَيْن أَرْباعًا متساوية واكتُبْ على أطراف الخُطوط جِهات المشرِق والمغرِب والشَّمال والجَنُوب ثمّ خُذْ من الخطّ المقسوم ايضًا بقَدْر عرض القمر لوَسَط الكسوف بالمِدْوَار وضَعْ احد طَرَفَيْه على مركز الدائرتَيْن وأدِرْ طَرَفه الآخر الى جهة عرض القمر فحيْث وقَع من خطّ الشَّمال او الجَنوب فتعلِم عليه عَلامة على الخطّ تكون مَرْكَزًا للقمر لوَسط الكسوف ثمّ خذ من ذلك الخطّ ايضًا بقَدْر عرض القمر لبدْء الكسوف\Ln{20} وافعَلْ به مثل ذلك وتعلِم على موضعه من الخطّ في جهة عرض القمر علامة ثانية وكذلك تفعَل بعرض القمر لتمام الانجلاء وتعلِم على موضعه من الخطّ علامة أُخْرَى في جهة العرض ثمّ أَخْرِج من \Ar{155}علامتَيْ عرض القمر لبدء الكسوف وتمام الانجلاء خطًّا موازيًا لخطّ ما بين المشرِق والمغرِب امّا الذي لبدء الكسوف فإِنّك تُخْرِجه الى ناحية المغرب من مركز الدائرة وامّا الذي لتمام الانجلاء فَلْيَكُنْ إِخراجك إِيّاه من مركز الدائرة الى ناحية المشرق وتعلِم على موضع الخطَّيْن من محيط دائرة نصف القُطْرَيْن علامتَيْن وصِلْ بينهما بخطّ مستقيم يجوز على مركز القمر لوسط الكسوف فعلى ذلك الخطّ يكون مَجَاز القمر من اوّل الكسوف الى تمام الانجلاء ويكون الخطّ الذي \Fo{f. 105v.}من مُحيط الدائرة الغَرْبيّ\Ln{5} الى علامة عرض القمر لوسط الكسوف هو مقدار دقائق السُّقوط والمكث من اوّل الكسوف الى وَسَطه ويَبْقَى الخطّ الذي من تلك العلامة الى النُّقْطة الشَّرْقيّة من الدائرة بقدر دقائق السقوط والمكث من وَسَط الكسوف الى تمام الانجلاء وبالٱضْطِرار يكون كلّ واحد من الخطَّيْن مُخالِفًا للآخر في المقدار ثمّ خُذْ من الخطّ المقسوم ايضًا نصف قطر القمر ايضًا وأَدِرْ به ثلث دَوَائِر يكون مركز إِحْدَاها النقطة الغربيّة من الدائرة التي لنصف القطريْن التي يحُدّها الخطّ الموازي ومركز الدائرة\Ln{10} الثانية النقطة المشرقيّة من الدائرة فإِنَّ هاتَيْن الدائرتَيْن تُماسُّ كلّ واحدة منهما دائرة الظِّلّ ضَرورةً والتي على المركز الغربيّ هي دائرة القمر لبدء الكسوف والتي على المركز الشرقيّ هي دائرته لتمام الانجلاء والدائرة التي مركزها علامة عرض القمر لوسط الكسوف فإِنْ وقَعَتْ كلّها في دائرة الظلّ فإِنَّ القمر ينكسِف كلّه ويمكُث في الظُّلْمة بحَسَب ما بين دائرته ودائرة الظلّ وإِنْ كانت دائرة القمر داخِلَ دائرة الظلّ مُمَاسَّة لدائرة الظلّ انكسف القمر كلّه ولم يكُنْ له مَكْث وإِن لم تقَع دائرة القمر\Ln{15} كلّها في دائرة الظلّ انكسف من دائرة القمر مِقْدَار ما يفصِل منها دائرةُ الظلّ وهي القِطْعة التي تقَع في دائرة الظلّ وقُطْرها وتكسيرها معلوم. وَلْيَكُنْ مِثال ذلك دائرة القطرَيْن عليه \Over{ك م} على مركز \Over{ز} وعلى دائرة الظلّ التي داخِلَها \Over{س ح} ومركزها هو ايضًا نقطة \Over{ز} وأمّا نُريد أن نُبَيِّن سَمْتَ ٱنْحِرَاف الظُّلَم والانجلاء من دائرة الأُفْق نُدِير ايضًا على مركز \Over{ز} دائرة ثالثة عظيمة تكون دائرة نصف القطرَيْن في داخِلِها \Fo{f. 106r.}وتكون هذه الدائرة للأُفْق ونرسُم عليها \Over{ا ب ج د} ونُرَبِّع الدَّوَائِر الثلثة بخَطَّيْن يتقاطَعانِ\Ln{20} على مركز \Over{ز} على زَوَايَا قائمة وهما قُطْرَا \Over{ا ج} و\Over{ب د} ولتكُن علامة \Over{ا} نقطة الجَنوب وعلامة \Over{ج} نقطة الشَّمال وعلامة \Over{ب} نقطة المَشْرِق وعلامة \Over{د} نقطة المَغْرِب ونفرِض عَرْض القمر في الجَنوب ونرسُم على عرضه لبَدْء الكُسوف نقطة \Over{ط} وعلى عرضه لوَسَط الكسوف نُقْطة \Over{ه} وعلى عرضه لتمام الانجلاء نقطة \Over{ل} ونُخْرِج خطَّيْ \Over{ط ك} \Over{ل م} يتوازَيَانِ قُطْر \Over{ب د} ونصِل نقطة \Over{ك} بنقطة \Over{م} بخطّ يجوز على نقطة \Ar{156}\Over{ه} فتكون نقطة \Over{ك} مركز دائرة القمر لوَسَط الكسوف ونقطة \Over{م} مركز دائرته لتمام الانجلاء وخطّ \Over{ك ه م} يجوز على المراكز الثلثة التي لدوائر القمر ويكون عليها مجاز القمر من اوّل الكسوف الى تمام الانجلاء فقد وضَح أنّ الدائرة التي مركزها \Over{ك} تُمَاسّ دائرة الظلّ على علامة \Over{س} والتي مركزها \Over{م} تماسّ دائرة الظلّ على نقطة \Over{ح} ولذلك اذا أُخْرِجَ خطّ \Over{م ح ز لا} وخطّ \Over{ك س ز ق} كان خطّ \Over{ك س ز ق} سَمْت بَدْء الكسوف في دائرة \Over{ا ب ج د} التي تحُدّها قَوْس \Over{ب ق} وخطّ \Over{م ح ز لا} سمت تَمام الانجلاء في دائرة \Over{ا ب ج د}\Ln{5} التي تحُدّها قَوْس \Over{د لا} ومعلوم أنّ نقطة \Over{د} هي سمت الجزء الغارب ونقطة \Over{ب} هي سمت الجزء الطالع في كلّ زمان ولأَنّ\PrNote{1}{156}{Cod. \AR{وان}} كلّ واحد من مثلَّثيْ \Over{ز ط ك}\PrNote{2}{156}{Cod. addit \AR{ومثلثى}} \Over{ز ل م} قائم الزاوية يكون كلّ واحد من خطَّيْ \Over{ز ك} و\Over{ز م} مِقْدار نِصْف القُطْرَيْن المعلوم وايضًا كلّ واحد من خطَّيْ \Over{ز ط} و\Over{ز ل} معلوم ولذلك كلّ واحد من خطَّيْ \Over{ط ك} و\Over{ل م} معلوم ايضًا وهما الخطَّانِ الباقِيانِ من كلّ واحد من المثلَّثيْن وايضًا فلِأَنَّ \Fo{f. 106v.}كلَّ واحدة من زاويتَيْ مُثلَّثَيْ \Over{م ل ه} و\Over{ك ط ه} قائمة وكلّ واحد من خطَّيْ \Over{ل ه} و\Over{ط ه} معلوم القَدْر ايضًا يكون كلّ\Ln{10} واحد من خطَّيْ \Over{ك ه} و\Over{ه م} معلومَ القدر وهما مقدار السُّقوط والمَكْث امّا خطّ \Over{ك ه} فمن أوَّل الكسوف الى وَسَطه وامّا خطّ \Over{ه م} فمن وسط الكسوف الى تمام الانجلاء وبَيِّنٌ هو في هذا الشَّكْل المتقدِّم الذِّكْر أنّ خطّ \Over{ك ه} أَعْظَم من خطّ \Over{ه م} وذلك ما أَرَدْنا أَن نُبَيِّن. ﴿ ومن البَيِّن ايضًا ﴾ أنّ دائرة القمر التي مركزها \Over{ه} لوسط الكسوف فإِذا\PrNote{3}{156}{Cod. \AR{فما}} دخَلَتْ في دائرة الظِّلّ ولم تُماسّها من جهة من الجهات إِنّ القمر ينكسِف كلّه ويدخُل في الظُّلْمة بمقدار المكْث ممّا بين الدائرتَيْن وإِنَّ سمت الظلمة في وسط\Ln{15} الكسوف اذا لم ينكسف\PrNote{4}{156}{Cod. \AR{يكن}} القمر كلّه يكون ابدًا على خطّ \Over{ز ض} الذي هو على زاوية قائمة على فلك البروج وذلك أنّ خطّ \Over{ب د} ابدًا هو خطّ نصف فلك البروج اذ هي نقطة \Over{ب} نقطة المَشْرِق الذي يطلُع منها الجُزْء الطالع ونقطة \Over{د} نقطة المغرب التي يُعْرَف منها الجزء الغارب في دائرة الافْق فحيث\PrNote{5}{156}{Cod. \AR{حيث}} كان منها في بُعْده عن نقطة المشرِق او المغرِب فإِليه يميل سَمْت الظُّلْمة في وسط الكسوف.\Ln{20}

\ArHead{الباب الرابع والاربعون}{44}{في مَعْرِفة كُسوف الشمس وأقداره وأوقاته في كلّ بَلَد من البُلْدان وجهات ظلمته وجهات انجلائه بالحساب وبالجَدْوَل.\Ln{5}\Ar{157}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\061\86\047\86\050\86\071 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\103\86\117\86\063\86\110\86\101 \86\047\86\104\86\064\86\105\86\063 \86\110\86\043\86\102\86\057\86\047\86\061\86\107 \86\110\86\043\86\110\86\102\86\047\86\052\86\107 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\116\86\104\86\116\86\057 \86\105\86\106 \86\047\86\104\86\050\86\117\86\104\86\122\86\057\86\047\86\106 \86\110\86\054\86\107\86\047\86\052 \86\070\86\104\86\105\86\052\86\107 \86\110\86\054\86\107\86\047\86\052 \86\047\86\106\86\054\86\104\86\047\86\046\86\107 \86\050\86\047\86\104\86\055\86\063\86\047\86\050 \86\110\86\050\86\047\86\104\86\054\86\116\86\057\86\122\86\110\86\116\86\104.}{\AR{الباب} 44}

قال اذا اردتَّ أنْ تحسِب كسوف الشمس فتفقَّدِ ٱجْتِماعاتِ الشمس والقمر فاذا وقَعَتْ حَرَكة العرض الوُسْطَى فيها فيما بين الحُدُود الكسوفية المرسومة للشمس في أَعْلَى صَفْح شُهور الاجتماع والامتلاء فإِنَّه يُمْكِن أن تنكسِف الشمس وإِن زادت على ذلك او نقَصت لم يُمْكِنْ أن تنكسِف في احد الأَقاليم فإِنْ علِمْتَ \Fo{f. 107r.}أنّه يُمْكِن أن تنكسف فتَفَقَّدْ وَقْت الاجتماع هَلْ يكون وُقوعه نهارًا او قُرْبَ طُلوع الشمس\Ln{10} او غُروبها لتعلَم إِن تَهَيَّأَ كُسوف هل يُمْكِن أن يُرَى كلّه او بَعْضه واذا علِمْتَ أنّه يُمْكِن شيْئًا من ذلك فٱعْرِفْ ساعات الاجتماع المُعْتَدِلة الحقيقيّة التي تكون من بَعْدِ ٱنْتِصاف النهار في البَلَد الذي تُريد وأقِمِ الطالع ووَسَط السماء من فلك البروج في ذلك الوقت ثُمَّ اعرِفِ اختلاف مَنْظَر القمر في الطُّول فقَطْ بحِساب الزوايا وقِسيّ البُعْد عن سَمْت الرُّؤُس في دائرة الارتفاع على ما قد شرَحْتُ في صَدْر الكتاب من قِبَل اختلاف المنظر في دائرة الارتفاع المنقوص منه اختلاف منظر الشمس المعمول\Ln{15} على ذلك الرَّسْم فما حصَل فاقسِمْه على حَرَكة القمر المُخْتَلِفة في الساعة فما حصل فهو ساعات الاختلاف الأَوَّل فإِن كان بُعْد دَرَجَة الاجتماع عن الطالع أقلَّ من تسعين فالقمر في الرُّبْع الشَّرْقيّ من الفَلَك فانقُصْ ساعات الاختلاف الاوَّل من ساعات الاجتماع ودقائق الاختلاف من مَوْضِع القمر وحاصَّته لوقت الاجتماع. وإِن كان بُعْد دَرَجَة الاجتماع عن الطالع اكثرَ من تسعين فالقمر في الرُّبْع الغَرْبيّ فزِدْ ساعات الاختلاف الاوَّل على ساعات الاجتماع ودقائق الاختلاف على موضع القمر\Ln{20} وحاصَّته فما بلَغَتْ ساعات الاجتماع بَعْدَ الزيادة عليها او النُّقْصان منها فاعرِفْ بها الطالع ثانيةً وأَخْرِج اختلاف منظر القمر في الطُّول ثانيةً ايضًا على تلك الجِهة بمَوْضِع القمر الثاني وحاصَّته فما حصَل لك من هذا الاختلاف الثاني فاقسِمْه على سَبْق القمر للشمس في تلك الساعة فما حصَل من ساعة او جُزْء من ساعة فهو ساعات الاختلاف الثاني فانقُصْها من ساعات الاجتماع الحقيقيّ اذا كان بُعْد القمر \Ar{158}عن هذا الطالع الثاني اقلَّ من تسعين وانقُصْ دقائق الاختلاف الثاني من مَوْضِع القمر وحاصَّته وإِن كان بعد القمر عن هذا الطالع الثاني اكثرَ من \Over{ص} \Fo{f. 107v.}زدْتَّ ساعات الاختلاف الثاني على ساعات الاجتماع الحقيقيّ ودقائق الاختلاف الثاني على موضع القمر وحاصّته ومَعْنَى قَوْلي موضع القمر وحاصَته إِنَّما أُرِيد به موضعه في وقت الاجتماع الحقيقيّ فبَطِّلْ\PrNote{1}{158}{Cod. \AR{ونبطل}, at Plato « dele ».} ما كنتَ أَثْبَتَّه من قِبَل الاختلاف الاوَّل فما حصَلَتْ ساعات الاجتماع الثاني أَعْنِي هذه الأَخيرة فاعرِفْ بها الطالع ووَسَط السماء كالعادة وٱستخْرِجْ\Ln{5} به وبموضع القمر وحاصّته اختلاف المنظر في الطول ثالثةً على تلك الجهة بعَيْنها فإِن كان هذا الاختلاف الثالث مثل الثاني بعَيْنه فإِنّ تلك الساعات التي حصلتْ لك من ساعات الاجتماع المُحَصَّلة بساعات الاختلاف الثاني هي ساعات وَسَط الكسوف وذلك أنّ مِقْدار اختلاف المنظر في الطول يقَع مثل الدقائق التي تتَّفِقُ بين الشمس والقمر في ذلك الوقت بغير زيادة ولا نُقْصان. وإِن كان الاختلاف الثالث اكثرَ من الثاني فإِنّ اختلاف المنظر في ذلك الوقت يكون اكثر من الدقائق التي\Ln{10} بين الشمس والقمر فيه بمقدار زيادة الاختلاف الثالث على الثاني وإِن كان الاختلاف الثالث اقلَّ من الثاني علِمْتَ أنّ اختلاف المنظر في ذلك الوقت يكون اقلَّ من الدقائق التي بين الشمس والقمر فيه بمقدار ما ينقُص الاختلاف الثالث من الثاني فلذلك ينبغي أنْ يُمَيَّز الوقت الذي يَجِب أن يكون مقدار ما بين الشمس والقمر فيه مِثْلَ اختلاف المنظر للقمر فيه في الطُّول ليكون هو وَسَط الكسوف المَرْئِيّ وتَمْيِيز ذلك وجِهة مَعْرِفته كما أَصِف ﴿ تنظُر ﴾ فإِن كان الاختلاف اكثر من الاختلاف الثاني\Ln{15} نقَصْتَ من تلك الساعات التي حصَلَتْ لك ما لا تخرُج به عن تَمام ساعة كاملة وذلك بأَنْ تنظُر فإِن كان مع تلك الساعات التي حصَلَتْ لك وعرَفْتَ بها الاختلاف الثالث \Fo{f. 108r.}كَسْرٌ وكان\PrNote{2}{158}{Cod. \AR{او كان}} اكثرَ من سُدْس ساعة نقَصْتَ منها سُدْس ساعة وإِن كان اقلَّ من سُدْس ساعة نقَصْتَ منها ثُمْن ساعة او عُشْر ساعة على حَسَب ما يُمْكِن وما لا تَحْتَاج معه أنْ تكسِر من الساعات ساعةً وتستعْمِل هذا النُّقْصان اذا كان بُعْد القمر عن الطالع حِينَئذٍ اقلَّ من تسعين وإِن كان بُعْد القمر عن الطالع اكثر من تسعين\Ln{20} استعملْتَ الزيادة بَدَلًا من النقصان على تلك الشريطة وهي أَلَّا تجعَل ما تَزيد على تلك الساعات ما يَتِمُّ به ساعةٌ كاملةٌ وهو أنّه اذا كان الكَسْر اقلَّ من نِصْف وثُلْث زدْتَّ عليه سُدْس ساعة واذا \Ar{159}كان اكثر من نصف وثُلْث زدتَّ عليه ثُمْن ساعة بمقدار ما لا يُتِمّ ساعةً وإِنّما أمرْتُك بذلك لتعلُّمه من قِبَل جداول ثاوُنَ التي وُضِعَتْ في الاقاليم لِكَيْلا يخرُج تفاضُل الاختلاف عن تلك الساعة وأمّا اذا عمِلْتَه بالقِسِيّ والزَّوايا استعمَلْتَ زيادة سُدْس ساعة ونُقْصان سُدْس ساعة فقَطْ ثُمَّ عرَفْتَ اختلاف المنظر في الطول بما حصَل من هذه الساعات بَعْدَ زيادة السُّدْس او نقصانه فما حصَل لك من اختلاف المنظر في احد الوقتَيْن الذي تستعمِل منهما فانظُر ما يَزيد على الاختلاف الثالث فاضرِبْه\Ln{5} في سِتّة إِن كُنْتَ عمِلْتَه بالزوايا وكذلك بجداول ثاوُنَ إِن كنتَ استعمَلْتَ في الزيادة او النقصان سُدْس ساعة وإِن كنت استعملت ثُمْن ساعة ضرَبْتَه في ثمانية وكذلك إِن كنت استعملت عُشْر ساعة ضربته في عشرة ليكون ما يجتمع من ذلك الاختلاف لمقدار ساعة مُعْتَدِلة فإِذا فعَلْتَ ذلك فانقُصه من سَبْق القمر للشمس في تلك الساعة فما بَقِيَ فهو المسير المعدَّل فاقسِمْ عليه فَضْل الاختلاف الثالث على الاختلاف الثاني فما حصَل فجُزْء من ساعة فأَضِفْه الى ساعات الاختلاف المعروفة لسَبْق القمر فما\Ln{10} بلَغَتْ فهي ساعات الاختلاف الثاني المعدَّلة فاحفَظْها \Fo{f. 108v.}فإِن كان اختلاف المنظر الثالث اقلَّ من الثاني عمِلْتَ بعَكْس ذلك كما فعَلْتَ أَوَّلًا وذلك بأَنْ تزيد على تلك الساعات التي حصَلَتْ لك سُدْس ساعة اذا كان بُعْد القمر عن الطالع اقلَّ من تسعين وتنقُص سُدْس ساعة اذا كان بُعْد القمر عن الطالع اكثر من تسعين فما حصَل من الساعات استخرجْتَ بها اختلاف المنظر في الطول في الوقت الذي يحصُل لك من الوَقْتَيْن على تلك الجهة ثمّ تنظُر ما ينقُص عن الاختلاف الثالث فتضرِبه في ستّة\Ln{15} وإِن كنت استعمَلْتَ اقلَّ من السدس مثل الثُّمْن او العُشْر جعلْتَ ما تضرِبه فيه على حَسَب ذلك حتَّى يصير\PrNote{1}{159}{Cod. \AR{تصير}; Plato « invenias ».} لساعة تامّة فما حصَل من الضرب زدْتَّه على سَبْق القمر للشمس حِينَئِذٍ فما بلَغ فهو المسير المعدَّل فاقسِمْ عليه ما ينقُص الاختلاف الثالث عن الثاني فما خرَج فجُزْء من ساعة فانقُصْه من ساعات الاختلاف الثاني وقُلْ ما يتهيَّأُ ذلك إِلّا اذا كان القمر قُرْبَ الأُفْق ويكون التفاضُل بين الاختلافَيْن حينَئِذٍ قليلًا في القَدْر فما بَقِيَ فهو ساعات الاختلاف الثاني المُعَدَّلة\PrNote{2}{159}{Cod. \AR{المعتدله} ut quoque statim infra.} فإِذا عرفْتَ ساعات الاختلاف\Ln{20} الثاني المعدَّلة فاضرِبها في مسير القمر المختلِف في الساعة وفي مسير الشمس المختلِف في الساعة فاعرِفْ مقدار ما يحصُل من كلّ واحد منهما فإِن كان بُعْد القمر عن الطالع اقلّ من تسعين فانقُصْ ساعات \Ar{160}الاختلاف الثاني المعدَّلة من ساعات الاجتماع الحقيقيّ وانقص ما حصَل من مسير القمر من مَوْضِع القمر في وقت الاجتماع الحقيقيّ ومن حاصَّة القمر ومن حَرَكة العرض ايضًا وانقُص من حركة العرض مع ذلك ايضًا حركة العَقْد الشماليّ في ساعات الاختلاف الثاني المعدَّلة وانقص ما حصَل للشمس من موضع الشمس ومعلوم أنّ موضع الشمس والقمر هو موضع الاجتماع. وإِن كان بُعْد القمر \Fo{f. 109r.}عن الطالع اكثر من تسعين فاستعمل الزيادة في جميع ما رسَمْتُ لك بَدَلًا من النقصان فما بلَغَتْ\Ln{5} ساعات الاجتماع الحقّيّ بَعْدَ الزيادة عليها او النقصان منها فهي ساعات وَسَط الكسوف المَرْئِيّ ومواضع الشمس والقمر وحاصّة القمر وحركة العرض فيه. وكذلك اذا كان الاختلاف الثالث مثل الاختلاف الثاني بعَيْنه ضرَبْتَ ساعات الاختلاف الثاني التي قد صارت حينَئِذٍ هي المعدَّلة في مسير القمر والشمس والعَقْد الشماليّ في الساعة فما حصَل زِدْته على موضع الشمس والقمر وحاصّة القمر وحركة العرض اذا زِدْتَّ الساعات على ساعات الاجتماع ونقَصْتَ ذلك من هذه المواضع اذا نقصت تلك\Ln{10} الساعات من ساعات الاجتماع وتستعمِل حركة العَقْد في حركة العرض خاصَّةً دُونَ غيْرها ليَصِحَّ لك موضع كلّ واحد منهما على الحقيقة وبالٱضْطِرار أن يكون مقدار ما يحصُل لك من اختلاف المنظر في الطول في ذلك الوقت مثل ما بين الشمس والقمر ومعلوم ايضًا اذا كان بعد القمر في وقت الاجتماع الحقيقيّ عن الطالع تسعين أنّ ساعات الاجتماع الحقيقيّ هي ساعات وَسَط الكسوف بِلا اختلاف وكذلك موضع الاجتماع هو موضع القمر المَرْئِيّ وموضع الشمس مَعًا. ثُمَّ أَقِمِ الطالع لوَسَط الكسوف\Ln{15} واعرِفْ به وبموضع القمر فيه اختلاف مَنْظَر القمر في العَرْض على تلك الجهة وذلك ٱلرَّسْم المتقدِّم ثمَّ عرض القمر الحقيقيّ بحركة العرض المقوَّمة لوَسَط الكسوف على تلك الجهة إِمَّا بالجَدْوَل وإِمَّا بالحِساب واعرِفْ جهة هذا العرض الحقيقيّ وجهة اختلاف المنظر في العرض فإِن كان عرض القمر الحقيقيّ واختلاف منظره في الطول في جهة واحدة فاجْمَعْهما وإِن كانا مختلفَيْن فانقص الأقلَّ من الاكثر واعرف جهة ما يَبْقَى \Fo{f. 109v.}فما حصَل بَعْدَ الجَمْع او النقصان فهو عرض القمر المَرْئِيّ في جِهته التي\Ln{20} يحصُل فيها لوسط الكسوف فإِن كان ذلك اكثر من \Over{\AbjadZero{} لد ل}\PrNote{1}{160}{Cod. \AbjadZero{} \AR{لو لط}} فإِنّ الشمس لا تنكسِف وان كان اقلَّ فإِنّها تنكسف ورُبَّما لم تنكسف الى أنْ ينتهِيَ عرض القمر المَرْئِيّ الى \Over{\AbjadZero{} ل كه}\PrNote{2}{160}{Cod. \AbjadZero{} \AR{لد لو}} فإِذا كان اقلَّ من ذلك \Ar{161}كان الكسوف لا مَحالَةَ وإِنَّما يقَع الشَّكّ فيما بين \Over{\AbjadZero{} لد ل}\PrNote{1}{161}{Cod. \AbjadZero{} \AR{لو لط}} الى \Over{\AbjadZero{} ل كه}\PrNote{2}{161}{Cod. \AbjadZero{} \AR{لد لو}} من قِبَل ما يتهيَّأُ أن يجتمع من نِصْف قُطْرَيِ الشمس والقمر في بُعْدهما عن مَرْكَز الارض. ﴿ فإِذا علِمْتَ أنّ الشمس تنكسف ﴾ او أنْ\PrNote{3}{161}{Cod. \AR{لم} ut p. \AR{١٦٦},13} يُمْكِن أن تنكسف فخُذْ حاصَّة الشمس لوَسَط الكُسوف فأَدْخِلْها في سَطْرَيِ العَدَد من جداول التقويم فاعرِف ما تَحْتَها من دقائق الجَدْوَل الثالث وما حصَل فاعرِفْ مقداره من سِتِّين فما كان فخُذْ بقدره من دقيقتَيْن ورُبْع\PrNote{4}{161}{Forte error archetypi pro \AR{وثُلْث}} دقيقة التي بها يختلِف قطر الشمس عند القمر فيما بين بُعْد\Ln{5} الشمس الابعد والاقرب فما حصَل فزِدْه على \Over{\AbjadZero{} لا ك}\PrNote{5}{161}{Cod. \AbjadZero{} \AR{لا كح}} الذي هو قُطْر الشمس في بُعْدها الابعد فما حصل فهو قطر الشمس المعدَّل. ]وإِن شِئتَ أن تعلَم ذلك حِسابًا فينبغِي أن تُعَدِّل القِسِيّ لجُزْء القمر من سَمْت الرُّؤُس والزوايا ايضًا بعرض القمر على تلك الجهة فإِنّه أَصَحُّ للحِساب[\PrNote{6}{161}{Cfr. quae ad versionem notavimus.} فإِذا عرَفْتَ قطر الشمس بأَيّ الجهتَيْن شِئْتَ فاعرِفْ قطر القمر على الجهة المرسومة في كسوف القمر ثمّ اجْمَعْ قطر الشمس المعدَّل وقطر القمر المعدَّل وخُذْ نصف ما اجتمع فما حصَل فهو نصف القُطْرَيْن فاحْفَظْه فإِذا كان عرض القمر\Ln{10} المَرْئِيّ مثل نصف القطريْن او اكثر منه لم تنكسف الشمس واذا كان اقلَّ من نصف القطريْن فإِنّها تنكسف. فإِذا علِمْت أنّها تنكسف بِلَا مَحالة فانقُص عرض القمر المَرْئيّ من نصف القطريْن فما بَقِيَ فهو مقدار ما ينكسِف من قُطْر الشمس فاضرِبْه في \Over{يب} فما بلَغ فاقسِمْه على قطر الشمس المعدَّل فما حصَل فهو أَصابع الكسوف \Fo{f. 110r.}التي تنكسف من الشمس بالمقدار الذي به يكون قطرها كلّه \Over{يب} جُزْءًا وتُسَمَّى الاصابع. ثمَّ اضرِب عرض القمر المَرْئِيّ في مثله فما بلغ فانقُصْه من نصف القطريْن مضروبًا\Ln{15} في مثله ايضًا فما بقي فخُذْ جِذْره فما حصل فهو دقائق السُّقوط المُطْلَقة فاقْسِمْها على سَبْق القمر لساعة فما خرَج فهو ساعات السقوط فانقُصْها من ساعات وسط الكسوف فما بَقِيَ فهو ساعات بَدْء الكسوف المُطْلَق وزِدْها ايضًا على ساعات وَسَط الكسوف المُطْلَق فما بلَغَتْ فهي ساعات تَمام الانجلاء المُطْلَق ثمَّ اعرِفْ حَرَكة الشمس والقمر في ساعات السقوط وذلك بأَنْ تضرِب ساعات السقوط في مَسِير الشمس والقمر في الساعة كالعادة فما حصل لكلّ واحد منهما فاحفَظْه ثمَّ انقُصْ ما حصل\Ln{20} للشمس من موضع الشمس الحَقّيّ لوَسَط الكسوف وما حصل للقمر من موضع القمر الحقّيّ لوسط الكسوف ومن حاصّة القمر ومن حركة العرض وزِدْ ذلك ايضًا على هذه المواضع المذكورة في وسط \Ar{162}الكسوف واستَعْمِلْ في حركة العرض خاصَّةً مع ذلك زيادة مَسِير العُقْدَة ونقصانها في ساعات السقوط فالمواضع الناقصة هي مواضعها للابتداء المُطْلَق والمواضع الزائدة هي مواضعها عند الانجلاء المُطْلَق ثُمَّ اعرِف عرض القمر الحَقّيّ في كلّ واحد من الزمانَيْن بحركة العرض فيه واعرِف جهة العرض ثمّ أَقِمْ طالع كلّ واحد من الزمانيْن واعرف اختلاف منظر القمر فيه في الطول والعرض على تلك الجهات بعَيْنها حتَّى يصِحَّ لك موضع القمر المَرْئِيّ في الطول والعرض كالعادة ثمّ اضرِبْ\Ln{5} عرض القمر المرئيّ في كلّ واحد من الزمانيْن في نفسه وانقُصْ ذلك من نصف القطريْن مضروبًا في نفسه وخُذْ جِذْر ما بَقِيَ وهو دقائق السقوط لكلّ واحد من الزمانيْن فأَثْبِتْ دقائق سُقوط كلّ زمان منهما على حِدَته وجهته واعرِف فَضْل ما بين الشمس والقمر بموضع القمر المَرْئِيّ وموضع الشمس الحقّيّ \Fo{f. 110v.}في كلّ واحد من الزمانَيْن وإِن كانت دقائق السقوط التي تحصُل لزمان الابتداء المُطْلَق مثل الدقائق التي بين الشمس والقمر فيه فإِنّ زمان الابتداء المُطْلَق هو زمان الابتداء المرئيّ الموجود وإِن كانت ايضًا\Ln{10} دقائق السقوط للانجلاء المُطْلَق مثل الدقائق التي بين الشمس والقمر فيه كان سبيله ذلك السبيل بِلَا اختلاف. وإِن اختلف ذلك في احد الزمانَيْن او فيهما جميعًا فلَيْسَ زَمان الابتداء المَرْئِيّ الموجود مثل زمان الابتداء المُطْلَق ولا زمان الانجلاء كذلك ايضًا وإِنَّما يقَع ذلك من قِبَل ما يَعْرِض من اختلاف مَنْظَر القمر في الطول وتغيُّرها في تلك الأَوْقات ويكون تصحيح حِساب ذلك كما أَصِف وهو أنْ تنظُر الى الابتداء المُطْلَق والى الانجلاء المُطْلَق اللّٰذَيْن قد عرَفْتَهما فيما تقدَّم ومواضع القمر منهما المقوَّمة\Ln{15} باختلاف منظره في الطول وهي مواضعه المَرْئِيَّة واختلاف منظر القمر الذي وقَع لك فيهما في الطول فثَبِّتْ ذلك على هَيْئَته ثمّ تنظُر بَعْدَ ذلك الى زمان الابتداء المطلَق فإِن كانت الدقائق التي بين الشمس والقمر فيه اقلّ من دقائق سُقوط الابتداء المُطْلَق علِمْتَ أنّ القمر قد ستَر الشمس قَبْلَ وقت الابتداء المُطْلَق\PrNote{1}{162}{Perperam cod. addit \AR{بسدس ساعة}, quod recte Plato non habet. Poterat forte corrigi \AR{بكَسْر ساعة} vel \AR{بجُزء ساعة} quod tamen minus probabile.} فإِذْ ذلك\PrNote{2}{162}{Vel \AR{فلذلك}; cod. \AR{وذلك بان}. Plato « quare ».} تنقُص من ساعات الابتداء المُطْلَق سُدْس ساعة ثمّ تُقِيم الطالع وتستخرِج اختلاف منظر القمر في الطول على تلك الجهة فإِن كان هذا الاختلاف المذكور اكثر من اختلاف الابتداء المُطْلَق\Ln{20} اخذتَّ ما يزيد عليه فضرَبْتَه في ستّة ليصير ساعة كاملة ثمَّ تنقُص ذلك من سَبْق القمر وإِن كان اقلَّ \Ar{163}منه ضرَبْتَ ما ينقُص عنه في ستّة وزِدْته على سَبْق القمر فما حصَل سبق القمر فهو المسير المعدَّل فاقسِمْ فَضْل ما بين الدقائق التي بين الشمس والقمر في وقت الابتداء \Fo{f. 111r.}المطلق وبين دقائق سقوطه على هذا المسير المعدَّل فما حصَل فهو جُزْء من ساعة فانقصْه من ساعات الابتداء المطلق وإِن كانت الدقائق التي بين الشمس والقمر اكثر من دقائق السقوط فإِنّ القمر لم يبلُغ الى الموضع الذي يتهيَّأ أن يستُر فيه شَيْئًا من الشمس فزِدْتَّ على ساعات الابتداء المُطْلَق سُدْس ساعة ثمّ عرَفْتَ اختلاف منظر القمر\Ln{5} في الطول على ذلك الرَّسْم فإِن كان هذا الاختلاف المذكور اكثر من اختلاف الابتداء المُطْلَق اخذتَّ ما يزيد عليه فضرَبْتَه في ستّة وزِدْته على سَبْق القمر وان كان اقلَّ منه ضرَبْتَ ما ينقُص عنه في ستّة فما بلَغ نقَصْتَه من سَبْق القمر فما حصَل سَبْق القمر بعد ذلك فهو المسير المعدَّل فاقسِم الفَضْل الذي بين الدقائق التي بين الشمس والقمر وبين دقائق السقوط على هذا المسير المعدَّل فما حصَل فجُزْء من ساعة فزِدْه على ساعات الابتداء المُطْلَق فما بلغت بعد الزيادة او النقصان فهي ساعات\Ln{10} الابتداء المَرْئِيّ. وأمّا في زَمان الانجلاء المُطْلَق فإِذا كانت الدقائق التي بين الشمس والقمر فيه اكثر من دقائق سقوطه علِمْتَ أنّ القمر قد جَاوَزَ الموضع الذي يستُر فيه الشمس فنقَصْتَ من ساعات الانجلاء المُطلَق سُدْس ساعة ثمّ عرَفْتَ اختلاف منظر القمر في الطول على ذلك الرَّسْم فإِن كان هذا الاختلاف المذكور اكثر من اختلاف وقت الانجلاء المطلق اخذتَّ ما يزيد عليه فضرَبْتَه في ستّة وزدته على سَبْق القمر وان كان اقلَّ اخذتَّ ما ينقُص عنه فضربته في ستة ونقصته من سبق القمر فما\Ln{15} حصل بعد ذلك فهو المسير المعدَّل فاقسِم فَضْل ما بين الدقائق التي بين الشمس والقمر وبين دقائق سقوط الانجلاء المطلق على هذا المسير المعدَّل فما خرج فجزء من ساعة فانقصه من ساعات الانجلاء المطلق وان كانت الدقائق التي بين الشمس والقمر فيه اقلّ \Fo{f. 111v.}من دقائق السقوط علِمْتَ أنّ القمر لم يبلُغ الموضع الذي يفارق الشمس فيه ولا يُمْكِن أن يستُرها فيه فزِدْتَّ عند ذلك على ساعات الانجلاء المطلق سدس ساعة وعرفت به اختلاف منظر القمر في الطول بذلك على الرَّسْم المتقدِّم فإِن كان هذا الاختلاف\Ln{20} المذكور اكثر من اختلاف الانجلاء المطلق اخذتَّ ما يزيد عليه فضرَبْتَه في ستّة ونقَصْتَه من سَبْق القمر وان كان اقلّ منه اخذتَّ ما ينقُص عنه وضربته في ستّة وزِدْته على سَبْق القمر فما حصَل بعد الزيادة او النقصان فهو المَسِير المعدَّل فاقسِمْ فَضْل ما بين الدقائق التي بين الشمس والقمر وبين دقائق السقوط على هذا المسير المعدَّل فما حصل فجُزْء من ساعة فزِدْه على ساعات الانجلاء المُطْلَق فما بلَغَتْ بعد \Ar{164}الزيادة او النقصان فهي ساعات الانجلاء المَرْئِيّ الموجود. ﴿ فإِذا ﴾ عرَفْتَ هذَيْن الزَّمانَيْن المَرْئِيَّيْن أَعْنِي زمان الابتداء وزمان الانجلاء فاضرِب ذلك الجزء من ساعة الذي حصل لزمان الابتداء المعدَّل في مسير القمر المختلِف في الساعة فما حصل فزِدْه على مَوْضِع القمر لوقت الابتداء المُطْلَق اذا كان زمان الابتداء المَرْئِيّ بعد الزمان المطلَق وانقُصْه منه اذا كان قَبْلَه وافعَل في حَرَكة العرض مثل ذلك وكذلك تضرِب الجزء من الساعة الذي حصل للانجلاء في مسير القمر وتزيده على مَكان القمر وعلى\Ln{5} حركة العرض في وقت الانجلاء المطلق اذا كان وقت الانجلاء المرئيّ بَعْدَ وقت الانجلاء المطلق وتنقصه منها اذا كان قَبْلَه فما بلَغ موضع القمر وحركة العرض بعد الزيادة او النقصان في كلّ واحد من الزمانَيْن فهو موضعه فيه فأَقِمِ الطالع واعرِف اختلاف منظر القمر في العرض عند ذلك على تلك الجهة واعرِف عرض القمر ايضًا في كلّ واحد من الزمانَيْن وجهته حتّى تعلَم عرض القمر المرئِيّ في كلّ واحد من الزمانَيْن على \Fo{f. 112r.}ذلك الرَّسْم واحفَظْه. فإِن اردتَّ أن تُعَدِّل اصابع الكُسوف حتّى تعلَم\Ln{10} مِقْدار ما ينكسِف من دائرة الشمس في الرُّؤْية اذا كان جميع تكسيرها \Over{يب} فإِنَّ الوَجْه في ذلك أن تُصَيِّر قطر الشمس ابدًا اثنتَيْ عَشْرَةَ إِصْبَعًا صغُر قُطْرها او عظُم وتضرِبه في ثلثة اجزاء وثماني دقائق ونِصْف فما بلَغ فهو مُحيط دائرة الشمس وهو \Over{لز مب}\PrNote{1}{164}{Cod. \AR{لز كب}} إِصْبَعًا ودقيقة من إِصْبَع فتأْخُذ نِصْف هذه الاصابع وهو \Over{يح نا}\PrNote{2}{164}{Cod. \AR{يح يا}} فتضرِبه في اصابع نِصْف قطر الشمس وهو ستّة فيبلُغ تكسير دائرة الشمس \Over{قيج و}\PrNote{3}{164}{Cod. \AR{قٮج و}} ثمَّ خُذْ نصف قُطْر القمر المعدَّل فاضرِبْه في ستّة واقسِمه على نصف قطر الشمس المعدَّل فما حصل فهو اصابع نصف\Ln{15} قطر القمر فاحفَظْها ثمَّ أَضْعِفْها فما بلَغ فهو اصابع قطر القمر كلّه فاضرِبْها في ثلثة اجزاء وثماني دقائق ونصف فما بلَغ فهو مُحيط دائرة القمر فاحفَظْه ثمَّ زِدْ على اصابع نصف قطر القمر ستّ اصابع التي هي نصف قطر الشمس فما بلغ فانقص منه اصابع الكسوف فما بَقِيَ فهو مقدار ما بين المركزَيْن فأَضْعِفْه فما بلغ فهو ضِعْف ما بين المركزيْن ثمّ انقُص اصابع الكسوف من اثنَيْ عشر فما بقي فاضرِبه في اصابع الكسوف فما بلَغ فاقسِمه على ضِعْف ما بين المركزَيْن فما حصَل فهو سَهْم دائرة القمر فانقصه من\Ln{20} اصابع الكسوف فما بقي فهو سَهْم دائرة الشمس فانقصه من اثنَيْ عشر فما بَقِيَ فاضرِبه في سَهْم دائرة الشمس فما بلغ فخُذْ جِذْره فما حصل فهو نصف الوَتَر المُشْتَرِك فاحفَظْه ثمّ انظُر فإِن كانت \Ar{165}اصابع الكسوف اقلَّ من ستّة فانقُصها من ستّة وان كانت اكثر من ستّة فخُذْ منها ما يزيد على الستّة فما حصَل من النُّقْصان فأَضِفْه الى سَهْم دائرة القمر وما حصل من الزيادة فانقصه من سَهْم دائرة القمر فما بلغ سَهْم دائرة القمر بَعْدَ ذلك فاضرِبه في نصف الوَتَر المشترِك فما بلغ فهو تكسير مُثَلَّثة الشمس فاحفَظه ثمّ اضرِب نصف الوَتَر المشترِك في عشرة\PrNote{1}{165}{Cod. \AR{سته}} ليصير على حِصّته من نصف القطر فما بلَغ فقَوِّسْه في جداول الأَوْتار \Fo{f. 112v.}المُنَصَّفة فما حصل فاضرِبه في رُبْع مُحيط دائرة الشمس الذي هو\Ln{5} \Over{ط كه ل}\PrNote{2}{165}{Cod. \AR{كط كو لد}} فما بلَغ فاقسِمْه على تسعين فما حصل فهو قَوْس الشمس فاضرِبه في ستّ اصابع فما بلغ فهو تكسير قوس الشمس فاحفَظْه ثمّ خُذْ سَهْم دائرة القمر الذي حصل لك بعد أن زِدْتَّ عليه نقصان اصابع الكسوف من ستّة او نقَصْتَ منه زيادتها على ستّ فانقصه ممّا بين المركزَيْن الذي حفِظْتَّ فما بَقِيَ فاضرِبْه في نِصْف الوَتَر المشترِك فما بلغ فهو تكسير مُثَلَّثة القمر فاحفَظْه ثُمَّ اضرِب نصف الوَتَر المشترِك في ستّة واقسِمه على اصابع نصف قطر القمر فما حصَل فاضرِبه في عشرة اجزاء فما بلَغ فقَوِّسْه\Ln{10} فما حصَلَتِ القَوْس فاضرِبْه في رُبْع مُحيط دائرة القمر واقسِمْه على تسعين فما حصل فهو قوس القمر فاضربه في اصابع قطر القمر فما بلغ فهو تكسير قوس القمر فأضِفْه الى تكسير قوس الشمس فما اجتمع فانقُص منه تكسير مُثَلَّثة الشمس مع تكسير مثلَّثة القمر جميعًا فما بَقِيَ فهو تكسير ما ينكسف من دائرة الشمس فاضربه في اثنَيْ عشر فاقسمه على \Over{قيج و}\PrNote{3}{165}{Cod. \AR{قٮج و}} الذي قد بان أنّه تكسير سَطْح دائرة الشمس فما حصَل فهو مِقْدار ما ينكسِف من دائرة الشمس بالمقدار الذي يكون جميع تكسيرها \Over{يب}. ﴿ فإِذا\Ln{15} اردتَّ أن تعرِف نَوَاحي ﴾ ظُلْمة الكُسوف والانجلاء من دائرة الأُفْق فانظُر فإِن كان مَرْكَز القمر المَرْئِيّ في احد أَزْمان الكسوف أيّها اتّفَقَ على نِطاق البُرُوج فإِنَّ بَدْء الكسوف من جِهة سَمْت الجُزْء الغارب من فَلَك البروج حينَئذٍ ولتَمام الانجلاء يكون اذا تهيَّأَ ذلك من جهة سَمْت الطالع في ذلك الوقت وأمّا وَسَط الكسوف فلا جِهَةَ له اذا أحاطَتِ الظُّلْمة بجميع دائرة الشمس واذا كان مَرْكَز القمر المَرْئِيّ على غير نِطاق البروج فخُذْ عرض القمر المرئيّ في كلّ\Ln{20} واحد من الزمانَيْن أعْني زمان الابتداء المرئيّ وزمان الانجلاء المرئيّ الذي قد أَمَرْتُك بعَمَله وعِلْمه \Fo{f. 113r.}وحِفْظه فاضرِبه في ستّين واقسِمه على نصف القُطْرَيْن جميعًا فما حصل فدَرَجٌ فقَوِّسْها من جَدْوَل \Ar{166}الأَوْتار فما بلَغَتِ القوْس فهو مقدار انحراف الظلمة او الانجلاء في كلّ واحد من الزمانَيْن. فأمّا بَدْء الكسوف فإِنَّك تُخْرِج ٱنْحِرَاف الظلْمة فيه من حَدّ سمت الجزء الغارب حِينَئِذٍ من دائرة الأُفْق الى جهة عرض القمر المَرْئِيّ فيه وأمّا تَمام الانجلاء فإِنَّك تُخْرِج القوْس التي تحصُل لك من حَدّ سَمْت الجُزْء الطالع عند ذلك الى جهة عرض القمر المَرْئِيّ في وقت الانجلاء فأمَّا وَسَط الكسوف فإِنّ جهة الظلْمة فيه تكون على زاوية قائمة على فلك البروج وتحُدّ سَمْتَها من دائرة الأُفْق القَوْسُ التي تجوز على\Ln{5} قُطْبَيْ فَلَك البُروج وعلى مَرْكَز القمر والافْق بحَسَب بُعْد الشمس والقمر عن فلك مُعَدِّل النهار. فإِذا اردتَّ أن تعرِف جهة الظُّلْمة في وَسَط الكُسوف فاعرِف زاوية الطُّول فيه على الجهة التي تستخرجها في معرفة اختلاف منظر القمر ثمّ أَخْرِجْها من حَدّ سَمْت طالع وَسَط الكسوف او غاربه من دائرة الافق بحَسَب مَوْضِع الكسوف من احد الأُفْقَيْن الى جهة عرض القمر فحَيْثُ ٱنْتَهَى من دائرة الافق فإِلى سمت ذلك الجزء من الافْق تميل الظُّلْمة في وَسَط الكسوف اعني إِن كانت الشمس\Ln{10} فيما يَلي المغرِب عدَدتَّ من جهة سمت الجزء الغارب وإِن كانت فيما يَلي المشرِق فمن جهة سمت الجزء الطالع. ﴿ وان اردتَّ أن تعرِف كسوف الشمس ﴾ بالجداول بالتقريب فإِذا علِمْتَ أنّ الشمس تنكسِف او أن\PrNote{1}{166}{Cod. \AR{لم} ut p. \AR{١٦١},3.} يُمْكِن أن تنكسِف فخُذْ بُعْد ساعات الاجتماع الحقيقيّة المعْتَدِلة عن وقت انتصاف النهار في البَلَد الذي تُريد ومعرفة ذلك بأن تحوِّل ساعات الاجتماع الى ساعات ذلك البَلَد ثمّ تنظُر فإِن كان الاجتماع قَبْلَ انتصاف النهار نقَصْتَ الساعات من اربع وعشرين ساعة وان كان بَعْدَ نصف\Ln{15} النهار الى غروب الشمس اخذتَّ الساعات \Fo{f. 113v.}بعَيْنها فما حصَل بإِحْدَى الجهتَيْن فهو بُعْد ساعات الاجتماع عن خطّ نصف النهار فاعرف بها اختلاف مَنْظَر القمر في الطول من قِبَل الجداول المرسومة لاختلاف منظر القمر في الاقاليم حتّى تعرِف اختلاف منظره المقوَّم بالجَدْوَل الرابع\PrNote{2}{166}{Iam in archetypo excidisse videtur \AR{والخامس}, quod etiam Plato omittit. Eadem lacuna l. 22, et p. \AR{١٦٨},1, \AR{١٦٩},1.} من جداول التقويم للجزء الذي فيه القمر على ذلك الرَّسْم فإِذا عرَفْتَ ذلك فاقسِمْه على مَسِير القمر في الساعة فما حصَل فهو ساعات الاختلاف الأوّل فإِن كان بُعْد القمر عن الطالع اقلّ من تسعين فانقُص ساعات الاختلاف\Ln{20} الاوّل من ساعات الاجتماع الحقّيّ وان كان البُعْد اكثر من \Over{ص} فزِدْها على ساعات الاجتماع ثمّ خُذْ بُعْدها عن نصف النهار ثانيةً واعرِف بها اختلاف منظر جزء القمر في الطول مقوَّمًا بالجَدْوَل الرابع\PrNote{3}{166}{Addendum videtur \AR{والخامس}.} \Ar{167}من جداول التقويم على تلك الجهة فما حصل فهو الاختلاف الثاني فاقسِمْه على سَبْق القمر فما خرَج فهو ساعات الاختلاف الثاني فإِن كان بُعْد الاجتماع أَعْني جزء القمر عن الطالع اقلَّ من تسعين فانقصها من ساعات الاجتماع الحقّيّ وان كان اكثر من تسعين فزدها على ساعات الاجتماع الحقّيّ وخذ بُعْدها عن نصف النهار ايضًا ثالثةً فاعرِف بها اختلاف منظر جُزْء القمر المقوَّم في الطول ثالثةً فإِن كان مثل الاختلاف الثاني فإِنّ الساعات التي حصَلَتْ لك من ساعات الاجتماع الحقّيّ بَعْدَ أن زِدْتَّ عليها\Ln{5} ساعات الاختلاف الثاني او نقَصْتَها منها هي ساعات وَسَط الكسوف. وإِن زاد الاختلاف الثالث على الثاني عرَفْتَ ما يزيد عليه ثمّ زِدتَّ على ساعات بُعد الاجتماع عن نصف النهار التي حصَلَتْ لك بالاختلاف الثاني سُدْس ساعة وعرَفْتَ بذلك اختلاف منظر جزء القمر المقوَّم في الطول على تلك الجهة فأخذتَّ زيادته على الاختلاف الثاني فما كان ضرَبْته في ستّة ونقَصْتَه من سَبْق القمر لساعة فما بَقِيَ فهو المسير المعدَّل فاقسِم عليه زيادة الاختلاف الثالث على الثاني \Fo{f. 114r.}الذي أَمَرْتُك بحِفْظه فما حصل\Ln{10} فجزء من ساعة فزِدْه على ساعات الاختلاف الثاني فما بلَغَتْ فهي الساعات المُحْكَمَة وإِن كان الاختلاف الثالث اقلَّ من الثاني فخُذْ ما ينقُص عنه فاضرِبه في ستّة فما حصل فزده على سَبْق القمر فما بلَغ فهو المسير المعدَّل فاقسِم عليه نُقْصان الاختلاف الثالث من الثاني فما حصل فجزء من ساعة فانقُصه من ساعات الاختلاف الثاني فما بلَغَتْ ساعات الاختلاف الثاني بَعْدَ ذلك فهي الساعات المُحْكَمَة. فإِذا عرَفْتَ ساعات الاختلاف المُحْكَمَة من أيّ الجِهتَيْن وَقَعَتْ فاضرِبها في مَسِير القمر ومَسِير الشمس المختلِفَيْن\Ln{15} في تلك الساعة واحفَظ ما يحصُل من كلّ واحد منهما فإِن كان بُعْد القمر عن الطالع في ذلك الوَقْت اقلَّ من تسعين فانقص ساعات الاختلاف الثاني المُحْكَمة من ساعات الاجتماع الحقّيّ وحَرَكة الشمس في ذلك المقدار من مَوْضِع الاجتماع وكذلك تنقُص حركة القمر من موضع الاجتماع ومن حاصَّة القمر ومن حركة العرض وتنقُص من حركة العرض مع ذلك مَسِير العَقْد في مقدار ساعات الاختلاف الثاني فإِن كان بُعد القمر عن الطالع اكثر من تسعين استعْمَلْتَ الزيادة في جميع ذلك بَدَلًا\Ln{20} من النقصان فما حصلت ساعات الاجتماع الحقّيّ بَعْدَ الزيادة او النقصان فهي ساعات وَسَط الكسوف وكذلك موضع الشمس والقمر وحركة العرض وحاصّة القمر المقوَّمة لوَسَط الكسوف فاعرِف عند ذلك عرض القمر وجِهَته بحركة العرض في وسط الكسوف فاحفَظها ثمّ خُذْ بُعد ساعات وسط الكسوف عن نصف النهار واعرف بها اختلاف منظر القمر في العرض على ذلك الرَّسْم بَعْدَ أن \Ar{168}تُقَوِّمَه بالجَدْوَل الرابع\PrNote{1}{168}{Addendum \AR{والخامس}; cfr. p. \AR{١٦٦}, adn. 2.} من جداول التقويم وتعرِف جِهة اختلاف المَنْظَر فإِن كان عرض القمر واختلاف منظره في العرض في جهة واحدة جَمعْتَهما جميعًا وإِن اختلفا نقَصْت الاقلَّ من الاكثر \Fo{f. 114v.}وعرفت ما يَبْقَى وجهته فما حصل من بَعْدِ الزيادة او النقصان فهو عرض القمر المَرْئِيّ لوسط الكسوف فاطلُب مِثْله في جَدْوَل عرض القمر المرسوم في جَدْوَلَيْ كسوف الشمس فإِن وجَدْتَّه في الجَدْوَل الثاني الذي للبُعد الأَصْغَر ولم تَجِدْه في الجَدْوَل الاكبر فخُذْ ما تَحْتَه في الجَدْوَل الاصغر\Ln{5} من الاصابع ودقائق السقوط ثمَّ أَدْخِلْ حاصَّة القمر الى جداول التقويم وخُذْ ما تحتها من دقائق الحِصَص المرسومة في الجَدْوَل الثالث فاعرِف مقدارها من ستّين فما كان فخُذْ من تلك الاصابع ومن دقائق السقوط مثله فما كان فهو مقدار ما ينكسِف من قُطْر الشمس من الاصابع ودقائق السقوط هي مقدار الكسوف في مُدَّته من أوَّله الى وَسَطه وان كان عرض القمر يقَع في الجَدْوَلَيْن جميعًا فخذ ما تحته في الجدْوَل الاكبر الاوَّل وفي الاصغر الثاني من الاصابع ودقائق السقوط ثمّ اعرِف فَضْل\Ln{10} ما بين الجدْوَلَيْن في الاصابع ودقائق السقوط وخُذْ من كلّ واحد منهما بقدر دقائق الجَدْوَل الثالث التي تحصُل بإِزاء حاصَّة القمر في جداول التقويم من ستّين فما حصل من الاصابع فزدْه على الاصابع التي خرَجَتْ لك من جدْوَل البعد الاكبر الاوَّل وكذلك ما حصَل للسُّقوط زِدْته على دقائق السقوط التي للجَدْوَل الاكبر فما حصل كلّ واحد منهما فهو مقدار اصابع الكسوف ودقائق السقوط. ومعلوم أنّك اذا لم تَجِدْ عرض القمر في احد الجدْوَلَيْن إِنّ الشمس لا تنكسِف. ثمّ خذ دقائق\Ln{15} السقوط فاقسِمها على سَبْق القمر فما حصل فهو ساعات السقوط فانقصها من ساعات وسط الكسوف فما بَقِيَ فهو ساعات الابتداء المُطْلَق وزدْها على ساعات وسط الكسوف فما بلَغَتْ فهي ساعات الانجلاء المُطْلَق. ﴿ فإِن شِئْتَ أن تَمْتَثِل في ذلك ما رَسَمْتُ ﴾ في اوّل الباب\PrNote{2}{168}{Cod. \AR{في الباب الاول}; Plato « in huius primordio capituli ». Cfr. \AR{١٢٣},1.} حتَّى تُصَحِّحَ وقت الابتداء او وقت الانجلاء المَرْئِيّ مُبَيَّنًا على تلك الجهة وإِن شِئْتَ أن تعلَم ذلك \Fo{f. 115r.}بالتقريب فتُدْخِل ساعات بُعْد كلّ واحد من هذه الأزْمان الثلثة عن نصف النهار الى جداول الاختلاف المرسوم في\Ln{20} الاقاليم فتأْخُذ ما تحت كلّ واحد منها في جَدْوَل اختلاف المنظر في الطول فقَطْ في بُرج القمر وفي البرج الذي يتلوه على تلك الجهة حتّى تعرِف اختلاف منظر جزء القمر في الطول من غير أن تُقَوِّمه \Ar{169}بالجَدْوَل الرابع\PrNote{1}{169}{Addendum forte \AR{والخامس}; cfr. p. \AR{١٦٦}, adn. 2.} من جداول التقويم ليكون ذلك أَسْهَلَ في الحِساب ثمّ تعرِف فَضْل ما بين اختلاف منظر الزمان الاوسط وما بين كلّ واحد من الزمانَيْن فتقسِم كلّ واحد منهما على سَبْق القمر فما حصل فجزء من ساعة فضَعْ ساعات السُّقوط التي كانت حصَلَتْ في مَكانَيْن وزِدْ على احد المكانيْن احد القِسْمَيْن الذي حصل لك من الاختلاف والقِسْم الآخر على المَكان الآخر ثمّ تنظُر الى اكثر القسميْن الذي اجتمع لك من ساعات السقوط مع الذي زِدْتَّ عليها فنقَصْتَه من ساعات وسط\Ln{5} الكسوف اذا كان الكسوف مائلًا الى جِهة المغرِب من وسط السماء فيما\PrNote{2}{169}{Cod. \AR{ما}} بين الطالع والغارب وذلك اذا كان بُعد وسط الكسوف عن الطالع اكثر من تسعين وتزيد القِسْم الاصغر على ساعات وَسَط الكُسوف فإِن كان الكسوف فيما يَلي المشرِق وذلك اذا كان بُعْد وسط الكسوف عن الطالع اقلَّ من تسعين فانقص اصغر القِسْمَيْن من ساعات وسط الكسوف وزد القِسْم الاكبر على ساعات وسط الكسوف وذلك أنّ أَطْوَل الزمانَيْن إِنّما يقَع ابدًا قُرْبَ وَسَط الفَلَك الذي هو وسط ما بين الطالع\Ln{10} والغارب فأَيّ الزمانَيْن كان مائلًا الى وسط الفلك كان هو الأطْوَل فما بلَغَتْ ساعات وسط الكسوف بَعْدَ الزيادة عليها او النقصان منها عرفته فالناقصة هي ساعات بَدْء الكسوف والزائدة هي ساعات تمام الانجلاء. وان اردتَّ أن تُعَدِّل اصابع الكسوف بالجَدْوَل فأَدْخِل هذه الاص]ابع[ \Fo{f. 115v.}التي تحصُل لك الى جداول أَقْدار الكسوف في سُطور العَدَد وخذ ما تحتها في الجَدْوَل الثاني المرسوم عليه أقدار كسوف الشمس فما حصل فهو مقدار الكسوف في الرُّؤْية. وكذلك إِن اردتَّ أن تعرِف نَوَاحي\Ln{15} الظُّلْمة في دائرة الكسوف أدْخَلْتَ اصابع الكسوف التي تنكسف من قُطْر الشمس وهي الاصابع التي تخرُج من الجَدْوَل قَبْلَ أن تُعَدِّلها الى جَدْوَل انحرافات الظُّلَم واخذتَّ ما يُقابلها في الجَدْوَل الثاني المرسوم عليه اوّل كسوف الشمس وآخِر انجلائها فما حصَلَتْ فهو اجزاء الانحراف فاحفَظْها ثمّ اعرِف سَمْت الجُزْء الطالع والغارب في زمان الابتداء والانجلاء على الرَّسْم المذكور من الدَّوَائِر المرسومة للاقاليم على ما قد شرَحْتُه في باب كُسوف القمر وأَخْرِج اجزاء الانحراف بعيْنها من حَدّ سمت الجزء\Ln{20} الطالع لتمام الانجلاء الى جهة عرض القمر ومن حَدّ سمت الجزء الغارب لبَدْء الكسوف الى جهة عرض القمر فحَيْثُ انتهَيْتَ من دائرة الأُفْق فهُناك سمت الظُّلْمة والانجلاء من دائرة الافق. ﴿ وإِن اردتَّ أن \Ar{170}تُصَوِّر كُسوف الشمس ﴾ على الجهة التي صوَّرْتَ كسوف القمر فخُذْ من الخطّ المقسوم بقَدْر نصف القُطْرَيْن فأَدِرْ به دائرة ورَبِّعْها بخَطَّيْن بَتَقاطَعانِ على المركز على زوايا قائمة ثمّ خُذْ ايضًا من الخطّ بقَدْر نصف القطر الشمسيّ فأَدِرْ به دائرة ثانية على ذلك المركز الاوَّل فإِنّها تقَع في داخل دائرة نصف القطرَيْن وارسُم على أطْراف الخُطوط من الدائرة الكُبْرَى جِهات الآفاق ثمّ خذ من الخطّ ايضًا بقَدْر عرض القمر المَرْئِيّ لبَدْء الكسوف بالمِدْوَار وذلك أن تضَع احد طَرَفَيْه على مركز الدائرتَيْن وأَدِرِ\Ln{5} الطَّرَف الآخر الى جهة عرض القمر المرئيّ وتعلِم على مَوْقِعه من الخطّ عَلامة تكون لبَدْء الكسوف ثمّ خذ بقَدْر عرضه لوَسَط الكسوف وعرضه لتمام الانجلاء فٱفْعَلْ به مثل ذلك \Fo{f. 116r.}حتَّى تفرُغ من الثلث علامات ثمّ أَخْرِجْ من علامة العرض لبَدْء الكسوف الى ناحية المغرِب خطًّا مُوَازِيًا للقُطْر ومن علامة تمام الانجلاء الى ناحية المشرق خطًّا موازيًا للقطر ايضًا وتعلِم على طَرَفَي الخَطَّيْن في مُحِيط الدائرة الكُبْرَى علامتَيْن ثمّ خُذْ من الخطّ المقسوم ايضًا قَدْر نصف قطر القمر فأَدِرْ به دائرة على علامة عرض\Ln{10} القمر لوسط الكسوف فما وقَع من دائرة الشمس في هذه الدائرة فهو ما ينكسِف من الشمس فأدِرْ ايضًا دائرة أُخْرَى غيرها على العلامة التي وقَعَتْ في مُحيط الدائرة الغَرْبِيّ فإِنّها تُماسُّ دائرة الشمس وهي دائرة بَدْء الكسوف وكذلك تُدير على العلامة الشرْقِيَّة التي في مُحيط الدائرة دائرة ثالثة هي دائرة تمام الانجلاء. ﴿ ومِثال ذلك ﴾ أَنَّا نُدير دائرة نصف القطرَيْن \Over{ا ب ج د} على مركز \Over{ه} ولتكُنْ علامة \Over{ا} نقطة المغرِب وعلامة \Over{ب} نقطة الجَنوب وعلامة \Over{ج} نقطة المشرِق وعلامة \Over{د} نقطة الشَّمال\Ln{15} ونُخْرِج قُطْرَيْ \Over{ا ج} و\PrNote{1}{170}{Cod. \AR{وخطى}}\Over{ب د} ونُدير على مَرْكَز \Over{ه} دائرة الشمس عليها \Over{ز ك ض ل} ونفرِض عرض القمر المَرْئيّ في جِهة الشَّمال ونرسُم على علامة عرضه لبَدْء الكسوف نقطة \Over{ع}\PrNote{2}{170}{Cod. \AR{م}} وعلى عرضه لوَسَط الكسوف علامة \Over{ح} وعلى عرضه لتمام الانجلاء علامة \Over{م}\PrNote{3}{170}{Cod. \AR{ع}} ونُخْرِج خطّ \Over{م س} وخطّ \Over{ع ق} مُوَازِييْن لقُطْر \Over{ا ج} ونُدير على علامة \Over{ق} دائرة للقمر لبدء الكسوف فتُماسُّ دائرة الشمس على نقطة \Over{ط} ونُدير ايضًا على علامة \Over{س} دائرة أُخْرَى لتمام الانجلاء تُماسُّ دائرة الشمس على علامة \Over{ن} وكذلك نُدير دائرة أُخْرَى\Ln{20} على علامة \Over{ح} لوسط الكسوف فيقَع فيها من دائرة الشمس قِطْعَة \Over{ك ض ل}\PrNote{4}{170}{Cod. \AR{ب ك ض}} ونُخْرِج خَطَّيْ \Over{ه ق} و\Over{ه س} لسمت الظلمة والانجلاء فيَبِين أنّ بَدْء الكسوف من نقطة \Over{ط} وهي في السمت من دائرة الأُفْق \Over{ا ق} \Ar{171}وكذلك تمام الانجلاء من نقطة \Over{ن} وهي في السمت من دائرة الأُفْق قوْس \Over{س ج}\PrNote{1}{171}{In cod. superest tantum prima pars litterae \AR{س}} \Fo{f. 116v.}ومعلوم أنّ نقطة\PrNote{2}{171}{Cod. \AR{سمت}} \Over{ا} هي سمت الجزء الغارب وعلامة \Over{ج} علامة سمت الجزء\Ln{5} الطالع وكذلك سمت وَسَط الكسوف يكون على زاوية قائمة حَيْثُ تقطَع خطّ \Over{ه د} دائِرةَ\PrNote{3}{171}{Cod. \AR{من}; Plato pro \AR{دائرة الافق} habet « hemisphaerium ».} الأُفْق بحَسَب بُعْده عن وسط الفلك وقُرْبه من الأُفْق كما\Ln{10} بَيَّنَّا في القمر والشمس وفي هذا كَفَى به شامِلُهُ وذلك ما أَرَدْنا أن نُبَيِّن إِن شاء اللّٰه.

\ArFig{\begin{tikzpicture}\draw[line width=1.22pt] (124.26pt,120.70pt) circle[radius=106.33pt];
\draw[line width=1.25pt] (124.13pt,120.67pt) circle[radius=67.21pt];
\draw[line width=1.29pt] (228.82pt,101.25pt) circle[radius=39.31pt];
\draw[line width=1.15pt] (46.85pt,47.86pt) circle[radius=39.26pt];
\draw[line width=1.21pt] (124.25pt,76.10pt) circle[radius=39.24pt];
\draw[line width=1.20pt] (123.64pt,227.03pt) -- (124.28pt,14.37pt);
\draw[line width=1.20pt] (17.93pt,120.04pt) -- (230.59pt,121.27pt);
\draw[line width=1.15pt] (123.96pt,120.87pt) -- (229.44pt,101.47pt);
\draw[line width=1.07pt] (123.96pt,120.79pt) -- (46.59pt,47.81pt);
\draw[line width=1.08pt] (124.02pt,101.09pt) -- (229.45pt,101.66pt);
\draw[line width=1.08pt] (46.75pt,47.96pt) -- (124.18pt,48.74pt);
\fill (123.84pt,76.65pt) circle[radius=1.75pt];
\node[inner sep=0pt] at (123.24pt,241.20pt) {\scriptsize \ArLab{جنوب}};
\node[inner sep=0pt] at (132.06pt,218.16pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (128.64pt,180.12pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (226.14pt,128.82pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (25.62pt,128.10pt) {\normalsize \ArLab{ج}};
\node[inner sep=0pt] at (128.88pt,124.80pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt] at (244.74pt,122.58pt) {\scriptsize \ArLab{مغرب}};
\node[inner sep=0pt] at (0.00pt,120.84pt) {\scriptsize \ArLab{مشرق}};
\node[inner sep=0pt] at (185.76pt,115.50pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (233.64pt,97.32pt) {\normalsize \ArLab{ق}};
\node[inner sep=0pt] at (131.28pt,92.22pt) {\LARGE ʿ};
\node[inner sep=0pt] at (131.82pt,75.36pt) {\normalsize \ArLab{ع}};
\node[inner sep=0pt] at (66.96pt,75.42pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (93.72pt,71.10pt) {\normalsize \ArLab{ن}};
\node[inner sep=0pt] at (132.72pt,61.26pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (164.58pt,58.80pt) {\normalsize \ArLab{ض}};
\node[inner sep=0pt] at (129.54pt,46.62pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (37.98pt,45.96pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (129.42pt,19.62pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt] at (124.26pt,0.00pt) {\scriptsize \ArLab{د}};\end{tikzpicture}}

\ArHead{الباب الخامس والاربعون}{45}{في مَعْرِفة مواضع الكواكب المتحيِّرة من فلك البروج بتأْريخ العَرَب والرُّوم.\Ln{15}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\056\86\047\86\105\86\063 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\105\86\110\86\047\86\066\86\071 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\047\86\104\86\105\86\052\86\055\86\112\86\120\86\121\86\061\86\051 \86\105\86\106 \86\101\86\104\86\103 \86\047\86\104\86\050\86\061\86\110\86\054 \86\050\86\052\86\043\86\122\86\061\86\112\86\056 \86\047\86\104\86\071\86\116\86\061\86\116\86\050 \86\110\86\047\86\104\86\061\86\117\86\121\86\110\86\105.}{\AR{الباب} 45}

قال اذا اردتَّ معرفة موضع أيّ الكواكب المُتَحَيِّرة اردتَّ فٱعْرِف وَسَط الكوكب في اليوم الذي تُريد والساعة المفروضة بساعات الرَّقَّة بأَيّ التأْريخَيْن شِئْتَ على ما وصَفْتُ \Fo{f. 117r.}في معرفة وَسَط الشمس واعرف وسط الشمس ايضًا في ذلك الوَقْت الذي تعرِف فيه وسط الكوكب وإِن كان حِسابك لزُحَلَ والمُشْتَرِي والمِرِّيخ فانقُص وسط أيّها حسَبْتَ له من وسط الشمس فما بَقِيَ فهو حاصَّة الكوكب وان\Ln{20} كان حِسابك للزُّهَرَة وعُطارِدَ فإِنّ الذي يخرُج لك من الجَدْوَل هو حاصَّة الكوكب ووَسَط الشمس \Ar{172}هو المستعْمَل عِوَضًا من وَسَطَيْهما اذ هو الذي يسُوق مواضِعَهما فإِذا عرَفْتَ وسط الكوكب وحاصّته فانقُص بُعْد الكوكب الابعد من وسط الكوكب وما بَقِيَ فهو المَرْكَز فاطلُب مثله في سَطْرَيِ العَدَد من جداول تعديل الكوكب وخُذْ ما بإِزائه في الجَدْوَل الثالث المرسوم عليه تعديل الحاصَّة والمَرْكَز فأَثْبِتْه تحت الحاصّة والمركز جميعًا فإِن كان المركز اقلَّ من \Over{قف} درجة فانقُص التعديل من المركز وزِدْه على الحاصّة وان كان المركز اكثر من \Over{قف} فزِدِ التعديل على المركز وانقُصه من الحاصَّة فما بلَغ\Ln{5} كلّ واحد منهما بَعْدَ الزيادة عليه او النُّقْصان منه فهو المركز المعدَّل والحاصّة المعدَّلة فٱدْخُل بالمركز المعدَّل في سَطْرَيِ العَدَد وخُذْ ما بإِزائه من دقائق اختلاف البُعْدَيْن المرسومة في الجدْول الرابع واعرِف زائدة هي ام ناقصة وتعرِف ذلك من التوْقيع الذي على رَأْس السطر او من قِبَل زيادته او نقصانه على تأليف زيادة العدد غير عطارد فإِنّ زيادة ذلك ونقصانه إِنّما يُعْلَم من التوْقيع فقَطْ وذلك أنّه لسُرْعة حَرَكته في فَلَك تَدْويره يقَع في ناحية بُعْده الاقرب مَرَّتَيْن في دَوْرة البروج فإِن كانت\Ln{10} هذه الدقائق ناقصة فأَدْخِل حاصَّة الكوكب المعدَّلة الى جداول تعديل الكوكب في سَطْرَيِ العدد وخُذْ ما بإِزائها في الجدْول الخامس المرسوم عليه البعد الابعد وايضًا في الجدْول السادس المرسوم عليه البعد الاوسط فإِن كانت الدقائق زائدة فخُذْ ما بإِزاء الحاصَّة المعدَّلة في الجَدْوَل السادس \Fo{f. 117v.}والجدْول السابع المرسوم عليه البعد الاقرب فما حصَل من الجدْول الخامس فاضرِبه في الدقائق التي حصَلَتْ لك من الجدْول الرابع فاقسِمه على سِتِّين فما خرَج فانقُصه مِمَّا أَثْبَتَّ من الجدْول السادس وما حصل من\Ln{15} الجدْول السابع فاضرِبه في دقائق الجدْول الرابع واقسِمه على سِتّين فما خرَج فزدْه على الذي اثبتَّ من الجدْول السادس فما حصل الجدْول السادس بَعْدَ الزيادة او النُّقْصان فانقُصه من المَرْكَز المعدَّل بالجدْول الثالث اذا كان عدد الحاصّة المعدَّلة اكثر من \Over{قف} وزده عليه اذا كانت الحاصّة المعدَّلة اقلّ من \Over{قف} فما بلَغ المركز بعد الزيادة او النقصان فهو مَوْضِع الكوكب من نُقْطة البعد الابعد فزِدْ عليه بُعْد الكوكب الابعد الذي كُنْتَ تقَصْتَه من وَسَطه في اوّل الأَمْر فما بلغ فهو تقويم الكوكب\Ln{20} فأَلْقِه من اوّل الحَمَل لكلّ بُرْج ثلثين على الرَّسْم فحيْثُ بلَغ فهُناكَ موضع الكوكب من فلك البروج. وان كانت مع المركز او الحاصّة دقائق فخذ لها بحِصّتها من اختلاف التعديل وتفاضُله على الرَّسْم الذي أَرَيْتُك في صَدْر الكتاب في تعديل الشمس والقمر. ﴿ وكانت أبعاد الكواكب ﴾ البعيدة عن الارض في أفلاك تداويرها في سنة الف ومائة وإِحْدَى وتسعين من سِنِي ذي القَرْنَيْن \Ar{173}ابن فيلفوس\PrNote{1}{173}{Cod. \AR{قيلقوس}} الإِسْكَنْدَر زُحَل \Over{رمد كح} مشتري \Over{قسد كح} مِرِّيخ \Over{قكو يح} زُهَرَة \Over{فب يد} والشمس مِثْلها عُطارِد \Over{را كح} وقد أَعَدْنا ذلك وحقَّقْناه وأثْبَتْناه لكلّ واحد منها في اوّل جداول تعديله وهذه الابعاد التي رَسَمْناها تتحرَّك ايضًا بحَرَكة فلك الكواكب الثابتة في كلّ سِتّ وسِتّين سنة شمسيّة دَرَجَة واحدة وفي كلّ ثمانِ وستّين سنة قمريَّة درجة واحدة ايضًا فخُذْ مِقْدار الحركة في السِّنِين التي بين هذه السنة \Fo{f. 118r.}المذكورة والسنة التي تُريد فإِن كانت بَعْدَ سنة \Over{اقصا}\PrNote{2}{173}{Cod. \AR{اقضى}; apud Maghrebinos \AR{ض} = 90 ut \AR{ص} apud Orientales.} فزده على هذه الأبْعاد وان كانت قَبْلَ\Ln{5} سنة \Over{اقصا} فانقُصه من هذه الابعاد واعمَلْ بها على الرَّسْم.

\ArHead{الباب السادس والاربعون}{46}{في معرفة رُجُوع الكواكب المتحيِّرة.\Ln{10}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\057\86\063 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\061\86\117\86\054\86\117\86\110\86\071 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\047\86\104\86\105\86\052\86\055\86\112\86\120\86\121\86\061\86\051.}{\AR{الباب} 46}

قال اذا اردتَّ أن تعرِف رُجُوع احد الكواكب المتحيِّرة واستقامته فأَدْخِل مركز الكوكب المعدَّل بالجدْول الثالث في سَطْرَيِ العَدَد المتفاضِلَيْن بستّة ستّة اجزاء في جداول رُجوع الكواكب وخُذْ ما بإِزائه في جدْول الكوكب الذي اردتَّ فأَثْبِتْ ما في الجدْول الاوّل من المَقام الاوّل وما في الجدْول الثاني من المقام الثاني فإِذا عرفتَ المقام الاوّل والثاني فانظُر فإِن كانت حاصّة الكوكب المعدَّلة اقلَّ\Ln{15} من المقام الثاني واكثر من المقام الاوّل فإِنَّ الكوكب راجع وان زاد على المَقام الثاني ونقَص من الاوّل فهو مستقيم السَّيْر. وان كان الكوكب راجعًا واردتَّ أن تعلَم مُذْ كَمْ رجَع فانقُص المقام الاوّل من الحاصّة المعدَّلة فما بَقِيَ فاقسِمه على مَسير حاصّة الكوكب ليَوْم وهو زُحَل \Over{\AbjadZero{} نز} مُشْتَرِي \Over{\AbjadZero{} ند} مِرِّيخ \Over{\AbjadZero{} كح} زُهَرة \Over{\AbjadZero{} لز}\PrNote{3}{173}{Cod. \AbjadZero{} \AR{لو}} عطارد \Over{ج و} فما حصَل فمُذْ تلك الأيّام رجَع. وان اردتَّ أن تعلَم الى كَمْ يومًا يستقيم فانقُص تلك الحاصّة المعدَّلة من المقام الثاني فما بَقِيَ فامتَثِلْ به هذا الرَّسْم. وكذلك اذا اردتَّ أن\Ln{20} تعلَم مَتَى يرجِع اذا كان مستقيمًا فانقُص حاصّته المعدَّلة من المقام الاوّل فما بقي فاسلُك به ذلك المَسْلَك.

\ArHead{الباب السابع والاربعون}{47}{في معرفة عُروض الكواكب الخمسة المتحيِّرة.\Ar{174}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\050\86\071 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\071\86\117\86\061\86\110\86\066 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\047\86\104\86\056\86\105\86\063\86\051 \86\047\86\104\86\105\86\052\86\055\86\112\86\120\86\121\86\061\86\051.}{\AR{الباب} 47}

قال اذا اردتَّ أن تعلَم عُروض الكواكب الخمسة المتحيِّرة وجِهاتها فإِنْ كان حِسابك لزُحَلَ والمُشْتَرِي والمِرِّيخ فأَدْخِلْ مَرْكَز احدهم المعدَّل بالجَدْوَل الثالث أمّا لزُحَل فبزيادة خمسين وامّا للمُشْتَرِي فبنُقْصان عشرين وامّا للمِرِّيخ فعلى حاله بغير زيادة ولا نقصان \Fo{f. 118v.}في سَطْرَيِ العَدَد من جداول عروض الخمسة المتحيِّرة المتفاضِلَيْن بستّة ستّة اجزاء فخُذْ ما بإِزائها من دقائق حِصَص العرض للجميع المرسومة في آخِر تلك الجداول وهو الجدْول التاسع منها فما حصَل فأَثْبِتْه فإِن وقَع العَدَد الذي\Ln{10} أدْخَلْتَ في النِّصْف الأَعْلَى الذي هو من نصف العَدَد من \Over{\AbjadZero{}} الى \Over{ص} ومن \Over{رع} الى \Over{شس} فأَدْخِلْ حاصّة الكوكب المعدَّلة في سَطْرَيِ العدد من تلك الجداول وخُذْ ما بإِزائها في جدْول عرض الكوكب الشَّماليّ المُسَمَّى افيجيون\PrNote{1}{174}{Cod. \AR{افنجيون}, Plato « effregion ».} الشَّمال فخذْ منه بمِقْدار دقائق حِصَص العرض من ستّين. واذا وقَع في النصف الأَسْفَل الذي هو من \Over{ص} الى \Over{قف} ومن \Over{قف} الى \Over{رع} فخذ ما بإِزاء تلك الحاصّة المعدّلة في جدْول عرض الكوكب الجَنُوبيّ المسمَّى فريجيون\PrNote{2}{174}{Cod. \AR{فرنجيون}, Plato rursus « effregio ».} الجَنُوب فخُذْ منه بمقدار دقائق الحِصَص من ستّين فما حصل من\Ln{15} ايّ الجِهَتَيْن اتَّفَقَتْ لك فهو عَرْض الكوكب في جِهته التي تَجِده فيها. وان كان حِسابك للزُّهَرَة وعُطارِدَ فأَدْخِل حاصّتهما المعدَّلة الى تلك الجداول وخذ ما بإِزائهما في جدْول المَيْل وجَدْول الٱنْحِراف فأَثْبِتْ كلَّ واحد منهما على حاله فإِن كان حِسابك للزُّهَرة فاتْرُكه على رَسْمه وان كان لعُطارِد خاصَّةً وكان المركز\PrNote{3}{174}{In co- dice \AR{ز} tantum superest.} المعدَّل بالجدْول الثالث يقَع في النصف الأعْلَى المذكور فانقُص من الانحراف وَحْدَه فقَطْ مقدار العُشْر منه أعْنِي جُزْءًا من عشرة اجزاء منه فإِن كان يقَع في النصف الأَسْفَل فزِدْ\Ln{20} على الانحراف وَحْدَه فقَطْ جُزْءًا من عشرة اجزاء منه فما بلغ بَعْدَ الزيادة او النقصان فهو انحراف عُطارِد المعدَّل فأَثبِتْه بَدَلَ الذي كان حصَل لك من الجدْول وأَبْطِل الاوّل ثمّ زِدْ على المركز المعدَّل \Ar{175}بالجدْول الثالث في الزُّهَرَة \Over{ص} وفي عطارد \Over{رع} فما حصل معك بَعْدَ إِلْقاء الدَّوْر اذا كان اكثر من الدَّوْر فأَدْخِلْه في تلك الجداول وخُذْ ما بإِزائه في الجدْول التاسع المرسوم بحِصَص العرض للجميع فما حصل لك من الدقائق فاعرف مقداره من ستّين فما كان فخذ \Fo{f. 119r.}بقَدْره من الميْل الذي أَثْبَتَّ فما حصل فهو العرض الاوّل فاحفَظْه فإِن كان عدد المركز المعدَّل بزيادة الكوكب الذي عرَفْتَ به دقائق الجدْول التاسع وحاصّة الكوكب المعدَّلة يقَعَانِ جميعًا في نصف واحد أيّ النِّصْفَيْن كان إِمّا الأَعْلَى وإِمّا\Ln{5} الاسفل فإِنّ ذلك العرض الذي اثبتَّ جَنُوبيّ وان اختلفا وكان احدهما في نصف والآخر في نصف آخرَ فإِنّ ذلك العَرْض شَماليّ فاعرِفه بجهته ثمّ خذ المَرْكَز المعدَّل بالجَدْوَل الثالث\PrNote{1}{175}{Cod. \AR{السادس}} أمّا في الزُّهَرة فكما هو على حاله وأمّا في عُطارد فبزيادة \Over{قف} فأَدْخِل ما حصل لك من المركز بعد إِلْقاء الدَّوْر إِن فاقَه في تلك الجداول ايضًا وخذ ما بإِزائه من دقائق الحِصَص المرسومة في الجدْول التاسع فأَثْبِتْها في موضِعَيْن واعرِف مقدار احد الموضعَيْن من ستّين فما كان فخذ بقدْره من الانحراف فما بلغ فهو العرض\Ln{10} الثاني فأثبِتْه فإِن كان العَدَد الذي عرفتَ به هذه الدقائق وقَع في النصف الأعْلَى والحاصّة المعدَّلة اقلّ من \Over{قف} فإِنّ الذي حصَل لك من العرض الثاني شَماليّ\PrNote{2}{175}{Cod. \AR{جنوبى}} وان كانت الحاصّة اكثر من \Over{قف} فإِنّ العرض جَنوبيّ\PrNote{3}{175}{Cod. \AR{شمالى}} وان كان واقعًا في النصف الاسفل والحاصَّة اقلّ من \Over{قف} فإِنّ العرض جَنوبيّ\PrNote{4}{175}{Cod. \AR{شمالى}} وان كانت اكثر من \Over{قف} فإِنّه شَماليّ\PrNote{5}{175}{Cod. \AR{جنوبى}} ثمّ خُذْ من تلك الدقائق التي اثبَتَّها في الموْضِع الآخر ان كان حسابك للزُّهَرَة فسُدْسها وهو ابدًا شماليّ وان كان حسابك لعُطارِدَ فنِصْفها ورُبْعها وهو ابدًا جَنوبيّ فما حصل\Ln{15} من هذه العُروض الثلثة في جهة واحدة فاجمَعْها وان خالَفَ فأَلْقِ الاقلَّ من الاكثر واعرِف جِهة ما يَبْقَى فهو الحاصل من العرض للكوكب في الجهة التي يحصُل فيها ﴿ واعلَم ﴾ أنّ جميع عرض زُحَلَ في الشَّمال على ما وجَده بطلميوس \Over{ج ب}\PrNote{6}{175}{Cod. \AR{ح ب}} وفي الجنوب \Over{ج ه}\PrNote{7}{175}{Cod. \AR{لج ه}} وجميع عرض المشتري في الشمال \Over{ب د}\PrNote{8}{175}{Cod. \AR{يج}} وفي الجَنوب \Over{ب ح}\PrNote{9}{175}{Cod. \AR{يز ح}} وجميع عرض المِرِّيخ في الشمال \Over{د كا}\PrNote{10}{175}{Cod. (ut Plato) \AR{و}} وفي الجَنوب \Over{ز ز}\PrNote{11}{175}{Cod. (ut Plato) \AR{وايضا}}. \Fo{f. 119v.}وجميع عرض الزهرة في الشَّمال والجَنوب بالسَّوِيَّة \Over{ح نو}\PrNote{12}{175}{Cod. sine punctis.} وجميع عرض عُطارد في الشمال والجَنوب بالسويّة \Over{د يح}\PrNote{13}{175}{Cod. s. p.} ايضًا. ﴿ وإِن\Ln{20} اردتَّ أن تعلَم ﴾ هَلِ الكوكب صاعِد ام هابط في الجهة التي هو فيها فقَوِّمْ عرضه بَعْدَ عشْرة أيّام \Ar{176}فإِن كان في الشمال ووجَدتَّ عرضه قد زاد فإِنّه صاعد وان وجَدْته قد نقَص فإِنّه هابط وان كان عرضه في الجَنوب ووجدتَّ عرضه زائدًا فإِنّه هابط وإِن وجدتَّ عرضه قد نقَص فإِنّه صاعد. وان كان في الشمال ووجَدتَّه قد تَحَوَّلَ للجَنوب علِمْت أنّه كان في هُبوط الشمال وان كان في الجَنوب ووجدتَّه قد تحوَّل الى الشمال علِمْتَ أنّه كان في صُعود الجنوب. فأمّا زُحَل والمُشْتَرِي والمِرِّيخ فإِنّ لهم جهةً أُخْرَى يُعْلَم بها ذلك لهم وذلك أنّه اذا كان عرض احدهم في الشمال وكانت حاصّته اقلّ من\Ln{5} \Over{قف} فهو صاعد وان كانت اكثر من \Over{قف} فهو هابط. وان كان عرضه في الجَنوب وكانت حاصَّته اقلَّ من \Over{قف} فهو هابط وان كانت اكثر من \Over{قف} فهو صاعد. وأمّا الزُّهَرَة وعُطارِد فلسُرْعة حركتهما حَوْلَ الشمس وان\PrNote{1}{176}{Aut est \AR{مَعَ أَنَّ} legendum, aut \AR{كان} addendum et \AR{يكون} postea delendum.} اكثر عرضهما يكون عند مُقَارَنَتهما لها يعسَر الوُقوف على حالهما إِلّا على الجِهة المتقدِّمة.

\ArHead{الباب الثامن والاربعون\Ln{10}}{48}{في معرِفة طلوع الكواكب الخمسة المتحيِّرة وعُروبها وهو الظُّهور والاختفاء.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\105\86\106 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\120\86\101\86\051 \86\067\86\104\86\110\86\071 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\047\86\104\86\056\86\105\86\063\86\051 \86\047\86\104\86\105\86\052\86\055\86\112\86\120\86\121\86\061\86\051 \86\110\86\071\86\117\86\061\86\110\86\050\86\107\86\047 \86\110\86\107\86\110 \86\047\86\104\86\070\86\117\86\121\86\107\86\110\86\061 \86\110\86\047\86\104\86\047\86\056\86\052\86\101\86\047\86\041.}{\AR{الباب} 48}

قال اذا اردتَّ أن تعلَم تشريق الكواكب وتغريبها وهو الطُّلوع والاختفاء فأمّا زُحَل والمشتري والمِرِّيخ فإِذا كانت حاصّة كلّ واحد منهم من \Over{\AbjadZero{}} الى \Over{قف} فهو في\PrNote{2}{176}{Deest in cod.} طُلوع الغَدَوَات ومن \Over{قف} الى \Over{شس}\Ln{15} فهو في\PrNote{3}{176}{Deest in cod.} غُروب العَشِيَّات. وأمّا الزُّهَرَة وعُطارِدُ فلمَدارهما حَوْلَ الشمس وسُرْعة حَرَكتهما وإِبْطائهما يكون لهما عند الشمس اربعة أشْكال فأمّا الزهرة فإِنّه اذا كانت حاصّتها المعدَّلة من \Over{\AbjadZero{}} الى \Over{قلز}\PrNote{4}{176}{Cod. \AR{قلو}} فهي في طُلوع العَشِيَّات وذلك حِينَ تُرَى على أُفْق المغرِب وهي عند ذلك اسْرَع حَرَكَةً من الشمس وهي من \Over{قلز} الى \Over{قف} \Fo{f. 120r.}في غروب العَشِيّات وذلك حين تُبْطِئُ وترجِع وتلحَقها الشمس ومن \Over{قف} الى \Over{ركج} في طُلوع الغَدَوَات وهي عند ذلك أبْطَأُ حركةً من الشمس ومن \Over{ركج} الى \Over{شس} تغرُب بالغَدَوَات حتَّى\Ln{20} تلحَق الشمس وتختفِيَ بالشِّعاع وهي عند ذلك اسرَعُ حركةً من الشمس. ﴿ وأمّا عُطارد ﴾ فإِذا كانت حاصَّته المعدَّلة\PrNote{5}{176}{Cod. \AR{المعتدله}} من \Over{\AbjadZero{}} الى \Over{قيب} فهو يطلُع بالعَشِيَّات ومن \Over{قيب} الى \Over{قف} يغرُب بالعَشِيَّات ومن \Over{قف} الى \Ar{177}\Over{رمح} يطلُع بالغَدَوَات ومن \Over{رمح} الى \Over{شس} يغرُب بالغَدَوَات وحاله في السُّرْعة والإِبطاء مثل ما حدَّدْنا في حال الزُّهَرة. ﴿ فإِذا اردتَّ أن تعرِف ﴾ اوّل ظُهور زُحَل والمُشْتَرِي والمِرِّيخ عند الغَدَوَات في المشرِق وهو اوّل خُروجهم من تحت الشِّعاع لحَدّ الرُّؤْية وقد جاوَزَتهم الشمس فاحسِب لاحدهم فان كانت حاصّته المعدَّلة نَحْوَ من \Over{ك}\PrNote{1}{177}{Cod. \AR{كو}} دَرَجَة فقُل يُرَى وأمّا لغُروبه بالعَشِيَّات حِينَ تلحَقه الشمس فتَخْفِيه وتستُره بشِعاعها فتحسُبه\PrNote{2}{177}{Cod. \AR{فتحسب}} لذلك اذا كانت الحاصَّة المعدَّلة نَحْوَ من \Over{شم}\PrNote{3}{177}{Cod. \AR{سح} (\AR{س} = 300 apud Maghrebinos, ut \AR{ش} apud Orien- tales).} وأمّا الزُّهَرة وعُطارد فإِذا كانت حاصّة\Ln{5} احدهما نحو من \Over{ك}\PrNote{4}{177}{Cod. \AR{كو}} فهو اوّل ظُهوره بالعَشِيَّات في المغرِب واذا كانت نحو من \Over{شم}\PrNote{5}{177}{Cod. \AR{سح}} درجة فهو اوّل اختفائه بالغَدَوَات في المشرِق واذا كانت نحو من \Over{قس} فهو اوّل اختفائه بالعَشِيَّات في المغرِب واذا كانت نحو من \Over{ر}\PrNote{6}{177}{Cod. \AR{قع}} فهو اوّل ظُهوره بالغَدَوَات في المشرِق. ﴿ فإِذا اردتَّ ان تعلَم اوّل طُلوع احدها واختفائه حِسابًا فاعرف قوْس الرُّؤْية من معدِّل النهار لكلّ واحد منها ومقدار قوْس الرُّؤْية لزُحَل \Over{يد}\PrNote{7}{177}{Cod. \AR{يو}} درجة وللمشتري \Over{يب مه} وللمرّيخ \Over{يد ل}\PrNote{8}{177}{Cod. \AR{يو ل}} وللزهرة \Over{ه م}\PrNote{9}{177}{Cod. \AR{و م}} ولعطارد \Over{يا ل} ثمّ اعرِف بُعْد الكوكب عن مُعَدِّل النهار\Ln{10} والدَّرَجَة التي تتوسَّط السماء معه بحَسَب ما يَتَّفِق له في العَرْض واعرِفْ بذلك نِصْف قَوْس نهاره \Fo{f. 120v.}الذي هو نصف مَكْثه فَوْقَ الارض وأزْمان مَطلِع الدَّرَجة التي يطلُع معها او يَغِيب على تلك الجهات المذكورة فإِنْ كان بيْن الكوكب وبين الشمس من دَرَج المَطالِع او من دَرَج المَغارِب مِثْل قوْس الرُّؤْية المذكورة له فإِنَّ الكوكب يُرَى في ذلك اليوم او يخْتَفِي فإِن كان حِسابك للرُّؤْية والظُّهور من تَحْتَ الشِّعاع وكان الذي بينه وبين الشمس اقلَّ من قوْس الرؤْية فإِنّه لم يظهَر وان كان اكثر فإِنّه\Ln{15} قد ظهَر وان كان حِسابك للاختفاء وكان البُعْد الذي بينه وبين الشمس بأزمان المغارب والمطالم بحَسَب الأُفْق الذي يكون عنده اقلّ من قوْس الرُّؤْية فإِنّه قد ٱخْتَفَى وان كان اكثر فإِنّه لم يَخْتَفِ ﴿ وينبغِي ﴾ أن تُقوِّم الكوكب لطُلوع الشمس او لمَغيبها في الوقت الذي يتهيَّأُ أن تكون حاصَّته المعدَّلة نَحْوَ ما وصَفْنا. فإِن اردتَّ أن تعلَم مُنْذُ كَمْ طلَع او الى كَمْ يطلُع او مُنْذُ كم اختفَى او الى كم يختفِي فاعرِفْ مقدار ما بين قوْس الرُّؤْية وبُعْد الكوكب عن الشمس فاحفَظْه ثُمّ اقسِمْ ذلك على\Ln{20} مَسير الكوكب الحَقِّيّ المعدَّل. ﴿ ومَعْرِفة ذلك ﴾ كما أَصِفُ تُقوِّم الكوكب إِمّا بَعْدَ ذلك اليَوْم بيَوْم واحد وإِمّا قَبْلَه بيوم بحَسَب الحاجة فما كان بين الموْضِعَيْن فهو حركة الكوكب الحقيقيّة فتنقُصها من \Ar{178}حركة الشمس الحقيقيّة في اليوم فما بَقِيَ فهو المسير الحقّيّ المعدَّل هذا في الثلثة العَلَوِيَّة. وأَمّا الزُّهَرَة وعُطارِدُ فإِنّك تجمَع مَسِير احدهما مع مسير الشمس اذا كانا راجعَيْن وتأْخُذ فَضْل ما بينهما اذا كانا مستقيمَيْن فما حصَل فهو مَسير احدهما المعدَّل فما خرَج لك من القِسْمَة فإِلى عَدَد تلك الايّام والساعات يطلُع او يَغيب او مثل عَدَد تلك الايّام والساعات طلَع او غاب. ﴿ وقد وَضَعْتُ لها\PrNote{1}{178}{Cod. \AR{لهما}} ﴾ أقدار الرُّؤْية بدَرَج البروج في كلّ إِقْليم على ما رُصِد من ظُهورها في كلّ بُرْج ورُسِمَ ذلك في رُؤُس البُروج \Fo{f. 121r.}وان\Ln{5} كان ذلك لَيْسَ على الحقيقة من قِبَل ما يَعْرِض من اختلاف عروضها\PrNote{2}{178}{Cod. \AR{عروضهما}} ولذلك اقتصَرْنا على إِثبات هذه الاقدار في إِقليم واحد لتكون معرِفة ذلك من هذا الجَدْوَل سَهِلَة بالتقريب وجَعَلْناه للإِقْليم الرابع. فإِذا اردتَّ أن تعلَم رُؤْيَة الكوكب واختفاءَه فخُذْ ما تحت البُرْج الذي فيه الكوكب من أقدار الرؤْية والاختفاء المرسوم في جَدْوَل طُلوع الغَدَوَات واختفاء العَشِيّات للثلثة العَلَوِيَّة وما تحت البُرْج الذي بَعْدَه ثُمَّ خُذْ فَضْل ما بين البُرْجَيْن فاضرِبه في دَرَج الكوكب من ذلك البرج الذي هو فيه فما بلَغ فاقسِمه\Ln{10} على ثلثين فما حصَل فزِدْه على مقدار الرُّؤْية او الاختفاء ايّهما كنْتَ حسَبْتَ له والذي يحصُل لك تحت البرج الذي فيه الكوكب إِن كان هو الاقلَّ وانقُصه منه إِن كان هو الاكثر فما بَقِيَ فهو قوْس الرؤْية في ذلك المَوْضِع بأَجزاء فلك البروج وقوْس الاختفاء ان كان ذلك مُساوِيًا لِما بين الشمس والكوكب من درج البروج ففي ذلك اليوْم طلَع او اخْتَفَى وإِن اختلف ذلك امتثَلْتَ فيه ما قد رسَمْتُه وشرَحْتُه في هذا الباب. ومعلوم أنّ عَمَل الرُّؤْية بالحِساب على نَحْوِ ما رسَمْتُ بَدْئيًّا\Ln{15} أصَحُّ وأحْكَمُ ممّا يخرُج من هذه الجداول. وأمّا الزهرة وعُطارد فإِنّك تأْخُذ لهما الاشكال الاربعة المذكورة على هذه الجهة التي ذكَرْنا من الكواكب العَلَوِيّة.

\ArHead{الباب التاسع والاربعون}{49}{في مَعْرِفة الأَشْكال التِّسْعة التي تكون للكواكب الثابتة وبعض المتحيِّرة عند الشمس.\Ar{179}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\052\86\047\86\063\86\071 \86\110\86\047\86\104\86\047\86\061\86\050\86\071\86\110\86\106. \86\101\86\112 \86\105\86\116\86\071\86\122\86\061\86\120\86\101\86\051 \86\047\86\104\86\043\86\116\86\064\86\122\86\103\86\047\86\104 \86\047\86\104\86\052\86\120\86\121\86\063\86\122\86\071\86\051 \86\047\86\104\86\052\86\112 \86\052\86\103\86\110\86\106 \86\104\86\104\86\103\86\110\86\047\86\103\86\050 \86\047\86\104\86\053\86\047\86\050\86\052\86\051 \86\110\86\050\86\071\86\066 \86\047\86\104\86\105\86\052\86\055\86\112\86\120\86\121\86\061\86\051 \86\071\86\106\86\057 \86\047\86\104\86\064\86\105\86\063.}{\AR{الباب} 49}

قال ولأنّ مَدار الكواكب الثابتة والمتحيِّرة في مسيرها على قُطْبَيْ فَلَك البُروج ]مُنْذُ عُلِمَتْ\Ln{5} حَرَكتها في الطول والعرض[\PrNote{1}{179}{Quae uncis sunt inclusa mihi inepta videntur; desunt apud Platonem.} ومَدار الكُرَة المستقيمة على قُطْبَيْ مُعَدِّل النهار صار طُلوعها وغُروبها من ناحِيَتَيْ خَطّ وَسَط السماء مُتَسَاوِيَيِ القَدْر في مَوْضِع معدِّل النهار ابدًا\PrNote{2}{179}{Cod. addit \AR{لما}} لم يُعْلَمْ لحَرَكَتها تَغْيِير أمّا في الأفْلاك المائلة عن فلك معدِّل النهار فإِنّه لا يكون طُلوعها وغُروبها من ناحِيَتَيْ خطّ وسط السماء بالسَّوِيَّة بَلْ يختلِف ذلك فتكون الجَنُوبيّة منها \Fo{f. 121v.}أَبْطَأَ طُلوعًا من الشَّماليّة وكذلك تسبِق\Ln{10} بغُروبها ولذلك صار كلّ ما لم يكُنْ منها على نِطاق البُروج لا يَسْتَوِي طُلوعه وغُروبه وتوسُّطه السماء مع جُزْء واحد من أجزاء البروج بَلْ مع أجزاء مختلِفة فتختلف لذلك أشْكالها مع بعض الكواكب الجارية وهي السَّيَّارة المتحيِّرة في نَوَاحي فلك البروج ونواحي الأُفْق ومع الشمس والقمر ايضًا وأظْهَرها قُوَّةً التي يكون لها عند الشمس فيقَع ذلك على تِسْعة أصناف \Over{ا} فالصَّنْف الاوّل منها تشريق الغَدَوَات وذلك اذا كان الكوكب مع الشمس في أُفْق المشرِق وذلك على وَجْهَيْن احدهما يُدْعَى الصُّبْحِيَّ فهو\Ln{15} أن يكون الكوكب غيْرَ ظاهر في المشرِق ثمّ يطلُع من بَعْدِ ذلك من بَعْد طُلوع الشمس والآخر يُدْعَى صُبْحِيَّ مَشْرِقٍ وذلك أنْ يطلُع مع الشمس من المشرِق وقد يُقال التشريق اذا طلَع الكوكب قَبْلَ الشمس. \Over{ب} والصَّنْف الثاني يُسَمَّى وَسَط سَماء التشريق وذلك اذا كان الكوكب عند طُلوع الشمس على وسط السماء الذي من فَوْقِ الارض وتَحْتِها وهذا ايضًا على وَجْهَيْن احدهما الذي يُدْعَى صُبْحِيًّا وهو أن يتوسَّط السماء بعد طُلوع الشمس والآخر يُدعَى صُبْحِيًّا مُتَوَسِّطًا وذلك أن يكون الكوكب في\Ln{20} وَسَط السماء والشمس في المشرِق. \Over{ج} والصَّنْف الثالث يُقال له تغريب الصُّبْح وذلك أن تكون الشمس في المطلَع والكوكب قَريب من أُفْق المغرِب وذلك ايضًا على وُجُوه شَتَّى منها أن يكون الكوكب \Ar{180}عند طُلوع الشمس في المغرِب فيُدْعَى صُبْحِيَّ التغريب وذلك حِينَ يغرُب بَعْدَها ومنها أن يكون مَغيب الكوكب مع طلوع الشمس ومنها أن يسبِق الشمس بالغُروب. \Over{د} والصَّنْف الرابع يُسَمَّى جَنُوبِيَّ التشريق وذلك أن تكون الشمس على خَطّ وسط السماء والكوكب في الشَّرْق وذلك على وُجُوه شَتَّى منها أن يكون بالنهار والشمس على وَسَط السماء\PrNote{1}{180}{Platone duce, addatur \AR{فلا يُرَى الكوكب}} ومنها أن يكون ليلًا والشمس \Fo{f. 122r.}على وَتَد الارض فيُرَى الكوكب على أُفْق المشرِق على تلك الجهات إِمَّا أن يسبِق الشمس وإِمَّا أن يُساويها وإِمّا أن يتأَخَّر عنها فيطلُع\Ln{5} بعد توسُّطها السماء. \Over{ه} والصَّنْف الخامس يُدْعَى وَسَطَ السماء الجَنوبيَّ وذلك اذا كانت الشمس والكوكب في وسط السماء وذلك على وَجْهَيْن احدهما أن يكون نهارًا والشمس فَوْقَ الارض فلا يُرَى او يكون ليلًا والشمس معه في وَتَد الارض فلا يُرَى ايضًا. والآخر أن تكون الشمس في وَتَد الارض والكوكب في وسط السماء من فوْقِ الارض فيُرَى على تلك الجِهات من السَّبْق والٱسْتِوَاء والتَّأَخُّر. \Over{و} والصَّنْف السادس يُقال له مغرِب جَنوبيّ وذلك اذا كانت الشمس في وسط السماء والكوكب في\Ln{10} المغرِب وذلك ايضًا على وُجُوه منها ان يكون ذلك نهارًا والشمس في وسط السماء فلا يُرَى الكوكب ومنها أن يكون ليلًا والشمس في وَتَد الارض فيُرَى على تلك الجهات المذكورة من السَّبْق والاستواء والتأَخُّر. \Over{ز} والصَّنْف السابع يُقال له طُلوع العَشِيَّاتِ وذلك اذا كانت الشمس في المغرِب والكوكب في أُفْق المشرِق وذلك على وُجُوه منها أن تَغيب الشمس والكوكب يُرَى في المشرق لطُلوعه قَبْلَها ومنها ان يطلُع مع غُروبها فيُدْعَى العَشَوِيَّ ومنها ان يكون في حال المطلَع اذا غابت الشمس فلا يُرَى\Ln{15} حتَّى يطلُع بعد مَغيبها. \Over{ح} والصَّنْف الثامن يُدْعَى وَسَطَ سماءٍ عَشَوِيًّا وذلك اذا كانت الشمس في افق المغرب والكوكب في وسط السماء من فوْقِ الارض وتحتها وذلك على وُجُوه منها أن يكون مع مَغيب الشمس فوق الارض فيُرَى وان يكون تحت الارض فلا يُرَى ومنها ان يسبِق بتوسُّطه او يُساوي او يتأَخَّر. \Over{ط} والصَّنْف التاسع يُقال له تغريب العَشِيّات وذلك أن يكون الكوكب مع الشمس في افق المغرب وهذا على جهات منها ان يُرَى الكوكب في المغرب قَبْلَ دُخوله في الشِّعَاع فيَغيب بعد مَغيب\Ln{20} الشمس \Fo{f. 122v.}ومنها ان يكون الكوكب والشمس جميعًا على الأُفْق فيَغِيبانِ مَعًا ومنها ان يسبِق الكوكبُ الشمسَ بمَغيبه فيصير مُشرِفًا عنها في الغروب الى أن يظهَر في المشرِق قبْل الشمس. ﴿ وقد اوضَحْنا ﴾ \Ar{181}معرِفة أبعاد ما بين الكواكب في رَسْمها في الفَلَك وبَيَّنَّا معرفة الأجزاء التي تطلُع وتَغيب وتتوسَّط السماء معها من فلك البروج فيما تقدَّم من هذا الكتاب. وأمّا رُؤْيَة الكواكب التي تُسَمَّى الثابتةَ واختفاؤُها من قِبَل الشمس فإِنّه اذا عُلِمَ المِقْدار الذي يظهَر منه ويختفِي كلّ صَنْف من أصْناف أقدارها السِّتَّة المذكورة في العِظْم كان حِسابك لذلك كما وصَفْنا في الرؤْية. وقد يُقال إِنّ مقدار القَوْس التي تظهَر وتختفي منها ما كان من الكواكب في العِظْم الاوّل مِثْل الشِّعْرَى اليَمانِيّة والشَّامِيّة وقَلْب الأَسَد\Ln{5} والسِّماكَيْن ومُؤَخَّر النَّهْر وما شاكَلَ ذلك في العِظْم فهو خمسةَ عَشَرَ جُزْءًا أعْنِي القَوْسَ التي تظهَر منه وتختفي وهذه الأجزاء من أزمان معدِّل النهار وباقي اصنافها التي هي دُونَ هذا العِظْم فعَلَى ترتيب العِظْم تكون زيادة القوْس على خمسة عشر جزءًا الى أن ينتهي الى العِظْم الأصْغَر منها الذي في العِظْم فَيُرَى ويختفي على مقدار بُرْج بالتقريب.\Ln{10}

\ArHead{الباب الموفي خمسين}{50}{في معرفة أَبْعاد الكواكب واقطارها وعظم أجْرامها\PrNote{1}{181}{Cod. \AR{اجزايها}} وسَعَة أفْلاكها وذِكْرها مُرْسَلًا\PrNote{2}{181}{Cod. \AR{من سلا}} على نَحْوِ ما ذَكَرتْه القُدَمَاء والأوائل.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\105\86\110\86\101\86\112 \86\056\86\105\86\063\86\112\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\043\86\116\86\050\86\122\86\071\86\047\86\057 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\110\86\047\86\102\86\067\86\047\86\061\86\107\86\047 \86\110\86\071\86\070\86\105 \86\043\86\054\86\122\86\061\86\047\86\105\86\107\86\047 \86\110\86\063\86\116\86\071\86\116\86\051 \86\043\86\101\86\122\86\104\86\047\86\103\86\107\86\047 \86\110\86\060\86\120\86\103\86\122\86\061\86\107\86\047 \86\105\86\117\86\061\86\122\86\063\86\116\86\104\86\113\86\047 \86\071\86\104\86\111 \86\106\86\116\86\055\86\122\86\110\86\120 \86\105\86\047 \86\060\86\116\86\103\86\116\86\061\86\052\86\122\86\107 \86\047\86\104\86\102\86\117\86\057\86\116\86\105\86\116\86\047\86\041 \86\110\86\047\86\104\86\043\86\110\86\047\86\046\86\104.}{\AR{الباب} 50}

قال أمّا بُعْد الشمس والقمر وأقْطارهما وعِظْم أَجْرَامهما فقد بيَّنَّاه على ما جَرَى به القوْل في\Ln{15} كتاب المِجِسْطِي وما وقَع لنا بقِيَاس الكُسوفات فلنَبْتَدِئ ذِكْر ما سِوَى ذلك من الأَفْلاك الى فَلَك زُحَلَ وفلك الكواكب الثابتة على نحو ما تَكَلَّفَه المتأَخِّرْون من الفُضَلاء الحُكَماء قَبْلَ\PrNote{3}{181}{Plato melius « post ».} بطلميوس فكان قوْلهم في ذلك أنّه قد بان أنّ \Fo{f. 123r.}بُعْد القمر الابعد عن الارض بالمقدار الذي به نِصْف قُطْر الارض جُزْء واحد يكون \Over{سد ي} وذلك هو اقرب قُرْب عَطارِدَ وفَلَكَا عُطارد والزُّهَرَة فيما بين ابعد بُعْد القمر\Ln{20} الى اقرب قُرْب الشمس وإِنّ نهاية الهَوَاء والنار هي اقرب قُرْب القمر من الارض وذلك اذا كان عن جَنْبَيِ الامْتِلاء أعني على تربيع الشمس الأَوْسَط وقد بان أنّ بُعْده عند ذلك عن الارض يكون \Ar{182}بذلك المقدار \Over{لج لج}\PrNote{1}{182}{Cod. \AR{لح لح}} وما فوْقَ ذلك فهو الأَيْثَر الذي تَجْرِي فيه الكواكب وأمّا الأُسْطُقُصَّانِ الباقِيَانِ اللذَانِ هما الماء والارض فإِنّ نِهايَتهما هي مقدار نصف قُطْر الارض فهذه الاربعة الأُسْطُقُسَّات التي هي الارض والماء والهَوَاء والنار أُصول الطبائع الأَرْضيّة وهي سَبَب الكوْن والفَساد وبٱختلافها تختلِف الأشْياء بقَدْر ما يَعْلُوها من الشمس والقمر والنجوم وتغيُّرها على ما بين اقرب قُرْب القمر من الارض وبذلك يتغيَّر كلّ شيء من الحَيَوَان والنَّبَات فالذي في هذا الحَدّ الذي بين مَرْكَز الارض والأَيْثَر هو كما\Ln{5} ذكَرْنا أنّ بُعْده عن الارض \Over{لج لج}\PrNote{2}{182}{Cod. \AR{لح لح}} بالمقدار الذي به يكون نصف قُطْر الارض جُزْءًا واحدًا وذلك أقْصَى الارض والهَوَاء والماء والنار وما فوْقَ ذلك فهو طَبيعة خامسة لا يُقال فيها حقيقة ولا يَنِيلها الحِسّ ولا يُحيط العَقْل بكَيْفِيَّتها ومنه فلك ﴿ عُطارد ﴾ الذي فوْق فلك القمر والذي ظهَر من بُعْده وعِظْمه على ما أَدْرَكُوه فإِنَّهم ذُكِرَ أنَّهم قاسوا عِظْمه في ابعد بُعْده واقرب قُرْبه من الارض فوجَدوا اختلاف عِظْمه كقَدْر الاثنَيْن والثلْث والرُّبْع عند الواحد فإِذا كان بعد عطارد الاقرب مثل بعد القمر\Ln{10} الابعد الذي قد ظهَر انّه \Over{سد ي} فإِذا ضُرِبَ ذلك في الاثنيْن والثلْث والربْع التي هي اختلاف عظم قُطْره صار بعده الابعد مائة وسِتًّا وسِتّين مَرَّة مثل نصْف قُطْر الارض واذا أُخِذَ نصف ما بين بعده الابعد \Fo{f. 123v.}وبعده الاقرب فزِيدَ على بعده الاقرب كان بعده الاوسط \Over{قيه} ثمّ قاسوا عِظْمه لمّا صار في وَسَط بعده الى الشمس في وسط بعدها فوجَدوا قطره جُزْءًا من خمسة عشر من قُطْر الشمس فإِذا قُسِمَتِ المائة والخمسة عشر على الخمسة عشر بلَغ سبعة اجزاء وثُلْثا جُزْء ولمّا كان قطر الشمس مثل قطر\Ln{15} الارض خمس مَرَّات ونصفًا فإِذا جُعِلَ قطر الشمس الاوسط \Over{اقح}\PrNote{3}{182}{Cod. \AR{رع}} على نحو ما بَيَّنَّا نحن بالقياس كان قطر الارض بذلك المقدار مائتَيْن وواحدًا ونصفًا واذا قيسَتْ تلك السبعة الأجزاء وثُلثَيْ جزء على المائتين والواحد والنصف وُجِدَتْ جزءًا من ستّة وعشرين ورُبْع منها بالتقريب. ولمّا كان قُطْر الارض يُوَتِّر دَرَجَة وسبعًا وخمسين\PrNote{4}{182}{Cod. \AR{واربعين}} دقيقة من دائرة الفلك كان قطر عُطارد يوتّر اربع دقائق ونِصْف وسُدْس دقيقة بالتقريب. واذا ضُرِبَ ذلك في الطُّول والعَرْض والغُمْق صار عِظْم جِرْم عُطارد جزءًا من سبعة\Ln{20} عشر\PrNote{5}{182}{Error codicis pro \AR{ثمانية عشر الف}} جزءًا من جِرْم الارض بالتقريب. ثمّ نظَروا في عِظم ﴿ الزّهَرة ﴾ وبُعْدها فوجَدوا اختلاف عظمها فيما بين بعدها الابعد والاقرب كقَدْر الاثنين من الثلثة\PrNote{6}{182}{Cod. \AR{السته}} عشر فإِذا ضُرِبَت المائة والستّة \Ar{183}والستّين\PrNote{1}{183}{Cod. \AR{والسبعه والسبعين}} التي هي ابعد بُعْد عُطارد واقرب قُرْب الزهرة في السنّة والنصف التي هي قَدْر اختلاف عِظْم الزهرة عند الواحد كان بُعْد الزهرة الابعد الفًا وسبعين وهو اقرب قرْب الشمس ويكون وَسَط بُعْدها لذلك ستّمائة وثَمانَ عَشْرَةَ وقاسوا قُطْر الزُّهَرَة الى قُطْر الشمس لمّا صارت في بعدها الاوسط فوجَدوه جُزْءًا من عَشْرة من قُطْر الشمس فإِذا أُخِذَ من الستّمائة والثمانية عَشَرَ جزءًا\PrNote{2}{183}{Cod. addit \AR{من}} عُشْرُهُ كان احد وستّون جزءًا واربعة أخماس فإِذا قُسِمَ ذلك على المائتَيْن \Fo{f. 124r.}وواحد ونصف كان ذلك من قُطْر الارض\Ln{5} الرُّبْع ونِصْف العُشْر وشيْئًا يَسِيرًا لا يَنْحَصِر. ولذلك يُوَتِّر قُطْرها من دَائرة الفلك اثنتيْن وثلثين دقيقة وسَبْعًا وعشرين ثانية فإِذا ضُرِبَ ذلك في الطول والعَرْض والغُمْق كان عِظْم الزُّهَرة جزءًا من ستّة وثلثين من عِظْم الارض بالتقريب وامّا مَرْكَز فلك تدوير عُطارِدَ والزُّهَرة فإِنّ مَسيرهما على دائرة الفَلَك الخارج مثل مَسير مركز فلك تدوير الشمس ويُعْلَم عِظْم قُطْر فلك تدوير كلّ واحد منهما من\PrNote{3}{183}{Videtur \AR{ممّا بين} legendum; cfr. tamen \AR{١٨٤}, l. 17.} البُعْد الابعد الى مَقامه الاوّل الذي هو اكثر بعده عن الشمس في الجِهة المتقدِّمة من البُروج\Ln{10} واكثر بُعْد عُطارِدَ عن الشمس يكون ستّة وعشرين جزءًا اذا كانت الشمس مُقابَل\PrNote{4}{183}{Hic et l. 13 vocales adposui interpretans « id quod prospicitur a »; sed forte codicis error pro \AR{تُقَابِل}} مَرْكَز فلك التدوير وكان مركز فلك التدوير في ابعد بعد الفلك الخارج وعُطارد يكون مَرَّةً أَمامَ الشمس ومَرَّةً خَلْفَها. وأمّا اكثر بعد الزُّهَرَة عن الشمس فإِنّه \Over{مو} دَرَجَة اذا كانت الشمس مُقابَلَ مركز فلك التدوير ومركز فلك التدوير في نقطة البعد الابعد من الفلك الخارج والزهرة تكون مَرَّةً بين يَدَيِ الشمس ومرّةً أمام الشمس ومرّةً خَلْفَها واقلّ بُعْد الزهرة عن الشمس من المقام الاوّل الى المَقام الثاني وهو \Over{ما} جزءًا\Ln{15} واقلّ بعد عُطارد عن الشمس مِقْدار ما بين المقامَيْن وهو \Over{كا} جزءًا فمن ذلك تَبَيَّنَ أنّ قُطْر فَلَك تدوير عُطارِدَ يُوَتِّر \Over{مز} دَرَجَة وقطر فلك تدوير الزهرة يوتّر \Over{فز} درجة. وأمّا ﴿ المِرِّيخ ﴾ فبُعْده وعِظْم جِرْمه على حَسَب ما قِيلَ فيه لمّا قاسوا اختلاف عظمه وذكَروا ايضًا أنّهم وجَدوا عظمه في بعده الاقرب سبعة أمثال عِظْمه اذا كان في بعده الابعد وبعده الاقرب هو بعد الشمس الابعد الذي هو على ما وجَدْناه بالقِياس \Over{اقمو}\PrNote{5}{183}{Cod. sine \AR{ا}} فإِذا ضُرِبَ ذلك في السبعة امثال بلَغ ثمانية آلاف واثنيْن وعِشْرين ويكون وَسَط\Ln{20} بعده اربعة آلاف \Fo{f. 124v.}وخمسمائة واربعة وثمانين وقاسوه وهو في بعده الاوسط فوجَدوا قطره جزءًا من \Ar{184}عشرين من قطر الشمس فإِذا قُسِمَ بعده الاوسط على العشرين بلَغ \Over{ركط}\PrNote{1}{184}{Cod. \AR{قكط}} مرّة وخُمْس مَرَّة فإِذا قُسِم ذلك على \Over{را ل} الذي هو قطر الارض بلَغ قطره مثل قطر الارض مَرَّة واقلَّ من سُبْع مرّة بالتقريب. ولذلك يُوَتِّر قطر المِرِّيخ دَرَجَتَيْن ودقيقة وسبْعًا وثلثين ثانية بالتقريب من دائرة الفلك فإِذا ضُرِبَ ذلك في الطول والعَرْض والغُمْق صار عظْم المِرِّيخ مثل عظم الارض مَرَّةً وثُلْثًا غير شيء يَسِير لا يَنْحَصِر. فأَمّا عِظْم فلك تدويره وسَعَته فإِنّه يُعْرَف من حَرَكَة كوكب المِرِّيخ\Ln{5} من مَقامه الاوّل الى مَقامه الثاني. وفلك التدوير يَسير في اليوم \Over{\AbjadZero{} لا} والمِرِّيخ يتحرَّك في فلك التدوير في اليوم \Over{\AbjadZero{} كح} فتَبْقَى حَرَكته مِقْدَار \Over{ج} دقائق فمن ذلك يُعْلَم أنّه يُقِيم في البُرْج الخمسة الأَشْهُر والسِّتّة لاختلاف حركته فيما يُرَى وأمّا بالحقيقة فإِنّه لا يَزيد ولا ينقُص وإِنّما هي حركة واحدة الدَّهْرَ كلّه له ولسائر الكواكب فقطر فلك تدوير المِرِّيخ يُوَتِّر \Over{فب} دَرَجَة و\Over{كح}\PrNote{2}{184}{Forte \AR{كا} legendum.} دقيقة. ﴿ المُشْتَرِي ﴾ وأمّا بُعْد المشتري وعِظْمه فإِنّهم وجَدوا عظمه اذا كان في بعده الاقرب عند عظمه اذا صار في بعده الابعد\Ln{10} كالسبعة والثلثين\PrNote{3}{184}{Cod. \AR{كالتسعه الثمانين}} عند الثلثة\PrNote{4}{184}{Cod. \AR{السته}} والعشرين وذلك واحد ونصف وتُسْع فإِذا ضُرِبَ ذلك في بعد المِرِّيخ الابعد الذي هو ثمانية آلاف واثنانِ وعشرون بلَغ بعد المشتري الابعد اثنَيْ عَشَرَ ألْفًا وتسعمائة واربعة وعشرين بالتقريب وبعده الاوسط يكون كذلك عشرة آلاف واربعمائة وثلثة وسبعين فوجَدوا عظم المشتري في وسط بعده جزءًا من اثنَيْ عشر من قطر الشمس فإِذا قُسِمَ بعده الاوسط بلَغ قطره ثمانمائة واثنين وتسعين ونِصْفًا ورُبْعًا \Fo{f. 125r.}بالتقريب واذا قِيسَ الى المائتَيْن والواحد ونصف كان مَثَل قُطْر الارض\Ln{15} اربع مَرَّات وثُلْثًا غيْرَ شيء يَسِير واذا ضُرِب ذلك في الطول والعَرْض والغُمْق كان عظمه مثل عظم الارض قريبًا من احْدَى وثمانين مَرَّة ويُوَتِّر قطرُه من دائرة الفلك \Over{ح يح}\PrNote{5}{184}{Cod. \AR{ق صج} (apud Maghrebinos \AR{ص} est 60).} بالتقريب ومن ]حركته من[\PrNote{6}{184}{Ex coniectura.} مَقامه الاوّل الى مَقامه الثاني وحَرَكة فلك تدويره التي هي في اليوم خمس دقائق الى تَوَالي البُروج وحَرَكته في اسفل فلك تدويره في كلّ يوم \Over{ند}\PrNote{7}{184}{Cod. \AR{مد}} دقيقة فيما يُرَى كأَنَّها الى المغرِب يَبِين أنّ قطر فلك تدويره يُوَتِّر \Over{كب} دَرَجَة. وأمّا بعد ﴿ زُحَلَ ﴾ فإِنّ اختلاف عظمه في الرُّؤْية فيما بين اقرب قُرْبه\Ln{20} وابعد بُعْده يكون على ما وجَدوه كقَدْر الواحد وخُمْسَيِ الواحد\PrNote{8}{184}{Cod. \AR{والخمس واحد}} عند الواحد وذلك قَدْر السبعة عند الخمسة فإِذا ضُرِبَ ذلك في بعد المُشْتَرِي الابعد صار بعد زُحَل الابعد ثمانية عشر الفًا واربعة وتسعين\PrNote{9}{184}{Cod. \AR{وسبعين}} \Ar{185}فيكون بعده الاوسط لذلك خمسة عشر الفًا وخمسمائة وتسعة\PrNote{1}{185}{Cod. \AR{وسبعه}} ووجَدوا قطر زُحَل في اوسط بعده جُزْءًا من ثمانية عشر من قطر الشمس فإِذا قُسِمَ بعده الاوسط على ذلك بلَغ قطر زُحَلَ ثمانمائة وإِحْدَى وستّين ونصفًا وثُمْنًا بالتقريب واذا قِيسَ ذلك الى المائتَيْن وواحد ونصف الذي هو قطر الارض كان قطره مثل قطر الارض اربع مَرَّات وسُدْسًا وثُمْنًا بالتقريب واذا ضُرِبَ ذلك في الطول والعَرْض والغُمْق صار عِظْم زُحَلَ مثل عظم الارض قريبًا من تسعة وسبعين\PrNote{2}{185}{Cod. \AR{وتسعين}} مرّة وقطر زُحَل يُوَتِّر من دائرة\Ln{5} الفلك \Over{ح يب}\PrNote{3}{185}{Cod. \AR{ولط}} وامّا سَعَة فلك تدويره فمعلوم ]من حركته[\PrNote{4}{185}{Ex coniectura, ut \AR{١٨٤},17; cfr. \AR{١٨٤},5-6.} من مَقامه الاوّل الى مَقامه الثاني وحَرَكة فلك تدويره التي هي في اليوم دقيقتَانِ وحَرَكته في أسْفَل فلك التدوير في اليوم \Over{\AbjadZero{} نز}\PrNote{5}{185}{Cod. \AbjadZero{} \AR{م}} كأنَّها تُرَى الى المغرِب فقطر فلك تدويره يُوَتِّر \Over{يب كو}\PrNote{6}{185}{Cod. \AR{لب كو}} وينبغي ان يكون قطر الشمس \Fo{f. 125v.}يُوَتِّر من دائرة ]الفلك[ \Over{لط مح}\PrNote{7}{185}{Cfr. quae ad versionem adnotata sunt.}. وأمّا بُعْد الكواكب الثابتة وعِظْمها فإِنّهم ذكروا \Over{يه} كوكبًا في العظم الاوّل فقالوا إِنّ بُعْدها يكون على نحو ما وصفنا قريبًا من تسعة عشر الف مَرَّة مِثْل نصف قُطْر الارض وقاسوا عِظْمها من الشمس فوجَدوه جُزْءًا\Ln{10} من عشرين من الشمس فإِذا قُسِمَ بُعْدها على ذلك كان قُطْر كلّ كوكب منها تسعمائة وخمسين فإِذا قِيسَ ذلك الى قطر الارض كان مثله اربع مرّات وثُلْثَيْ مرّة ونصف عُشْر مرّة بالتقريب فإِذا ضُرِبَ ذلك في الطُّول والعَرْض والغُمْق كان عِظْم كلّ كوكب منها مثل عظم الارض قريبًا من مائة مرّة وخَمْس مرّات. وقد قسَمْنا الكواكب الثابتة التي في الصُّوَر على ستّة اقدار فكلّ طَبَقَة دون هذه الخمسة عشر كوكبًا المذكورة ينقُص عِظْمه الى أن ينتهِيَ الى القَدْر السادس فيكون عظم الكوكب منها\Ln{15} مثل عظم الارض ستّ عشرة مرّة. فأعظم المخلوقات من اجرام العالَم الشمس والثاني الخمسة عشر كوكبًا المذكورة في القدر الاوّل وهي التي في العظم الاوّل والثالث المُشْتَرِي والرابع زُحَلُ والخامس باقي الكواكب الثابتة الأُخَر الذي في العظم الثاني ]الى السادس[\PrNote{8}{185}{Addidi ex coniec- tura. Plato tantum habet: « quinto reliquae fixae stellae ».} والسادس المِرِّيخ والسابع الارض والثامن القمر والتاسع الزُّهَرة والعاشر عُطارِدُ وهو اصغر اجرام العالَم. ﴿ فمَنْ اراد ان يعوِّد ﴾ مِحْنَة شيء من هذه الأقطار فلْيَتَّخِذ عِضادة ويركِّب فيها شُطْبَتَيْن مثقوبتَيْن مُتقابِلتَيِ الثَّقْبَيْن ويجعَل\Ln{20} الثَّقْب الذي يَلِي البصَر صغيرًا والذي يلي الكوكب بمقدار ما يجتمع فيه جِرْم الكوكب كلّه لا يزيد \Ar{186}ولا ينقُص ويَقِيس الشمسَ بعِضادة أُخْرَى على هذا القِيَاس فيَعْرِف قُطْر الثَّقْب الذي قاس به الشمس ويقيس اليه الثقب الذي قاس به الكوكب وليكن القياس في موضِع واحد من الأُفْق. \Fo{f. 126r.}والذي بَقِيَ\PrNote{1}{186}{Addendum forte \AR{أن نبيّن}} من الذي وصَفْنا من اقدار الكواكب هي\PrNote{2}{186}{Cod. \AR{وهى}; postea excidisse in archetypo videtur \AR{الاقدار}.} التي توتِّر اقطارها من دائرة الفلك في بُعْدها الاوسط ونبيِّن ايضًا الاقدار التي يَجِب أن توتّر في القياس اذا كانت في بعدها الابعد وبُعْدها الاقرب ﴿ الشمس ﴾ أمّا قطر الشمس فإِنّا قد بَيَّنَّا أنّه \Over{لط مح}\PrNote{3}{186}{Tot numeri tot errores; nec minus mendosi qui apud Plat. leguntur.} ونُقِرّه بحاله في جميع مراتب ابعادها اذا كان\Ln{5} لا يقَع لتغيُّره قَدْر محسوس. ﴿ المُقاتِل ﴾ وامّا قطر زُحَلَ فإِنّه يوتّر في بعده الابعد \Over{يو كب} وفي الاوسط \Over{لو لط} وفي الاقرب \Over{لج لو}. ﴿ المُشْتَرِي ﴾ وامّا المشتري فإِنّه يوتّر قطره في بعده الابعد \Over{له لو} وفي الاوسط \Over{يد مه} وفي الاقرب \Over{كط لو}. ﴿ المِرِّيخ ﴾ وامّا المِرِّيخ قطره يوتّر من دائرة الفَلَك في بعده الابعد \Over{لو ي} وفي الاوسط \Over{يو يد} وفي الاقرب \Over{لج لو}. ﴿ الزُّهَرَة ﴾ وامّا الزهرة فإِنّ قطرها يوتّر من الفلك في بعدها الابعد \Over{\AbjadZero{} ي} وفي الاوسط \Over{\AbjadZero{} لط} وفي الاقرب \Over{\AbjadZero{} لو}. ﴿ الكاتِب ﴾ وامّا قطر عُطارِدَ فإِنّه يوتّر قطره من دائرة الفلك\Ln{10} في بعده الابعد \Over{\AbjadZero{} لج} وفي الاوسط \Over{\AbjadZero{} و} وفي الاقرب \Over{\AbjadZero{} يد}. ﴿ القمر ﴾ وامّا قطر القمر فقد بان أنّه يوتّر من دائرة الفلك في بعده الابعد \Over{\AbjadZero{} كط م} وفي الاوسط \Over{\AbjadZero{} لط لو} وفي الاقرب \Over{\AbjadZero{} لو كب}. وتختلف هذه الاقدار فيما بين هذه الابعاد المذكورة بحَسَب مراتب الكواكب في ابعادها وذلك معلوم من تعاديلها. امّا بُعْد الكوكب عن نقطة البعد الابعد من فلك التدوير وعن نقطة البعد الاقرب فيُعْلَم من قِبَل التعديل الاوسط المعدَّل بالجدول الخامس او السابع. وامّا بعد مركز فلك التدوير عن نقطة البعد الابعد من\Ln{15} الفلك الخارج فيُعْلَم من تعديل الحاصّة ومن هٰذَيْن التعديلَيْن يُعْرَف مَرْتَبة الكوكب في بُعْده وقُرْبه من الارض اذا قيس ذلك الى الستّين التي هي نصف القطر على ما بيَّنَّا في معرِفة ابعاد القمر من قِبَل اختلاف حركاته.\Ln{20}

\ArHead{الباب الواحد والخمسون\FoOnly{f. 126v.}}{51}{في معرفة حَرَكة الكواكب الثابتة التي تتحرّك في فلكها او يتحرّك فلكها بها بالمِحْنَة ومعرِفة مواضع ما يحتاج اليه منها من قِبَل الجداول.\Ln{5}\Ar{187}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\110\86\047\86\055\86\057 \86\110\86\047\86\104\86\056\86\105\86\063\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\055\86\116\86\061\86\116\86\103\86\051 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\047\86\104\86\053\86\047\86\050\86\052\86\051 \86\047\86\104\86\052\86\112 \86\052\86\052\86\055\86\061\86\121\86\103 \86\101\86\112 \86\101\86\104\86\103\86\107\86\047 \86\047\86\110 \86\112\86\052\86\055\86\061\86\121\86\103 \86\101\86\104\86\103\86\107\86\047 \86\050\86\107\86\047 \86\050\86\047\86\104\86\105\86\120\86\055\86\122\86\106\86\116\86\051 \86\110\86\105\86\071\86\061\86\120\86\101\86\051 \86\105\86\110\86\047\86\066\86\071 \86\105\86\047 \86\112\86\055\86\052\86\047\86\054 \86\047\86\104\86\112\86\107 \86\105\86\106\86\107\86\047 \86\105\86\106 \86\102\86\120\86\050\86\116\86\104 \86\047\86\104\86\054\86\057\86\047\86\110\86\104.}{\AR{الباب} 51}

قال امّا احوال الكواكب الثابتة في طُلوعها وغُروبها وتوسُّطها السماء ومَكْثها فوق الارض وتحتها وحال ما قرِب وبعِد منها من القُطْب في كلّ بَلَد فقد قدَّمْنا ذكره في هذا الكتاب ومَدار الكواكب الثابتة فهو على قُطْبَيْ فلك البروج لم تَزَلْ عنه مُنْذُ عُرِفَت لها حركة وكذلك عرضها عرض واحد لا تتغيَّر عنه وهي على هذه الحال ما لم يُعْرَفْ لحركتها تغيير وكذلك ابعاد ما بينها ثابتة على حال واحدة\Ln{10} مُنْذ رُصِدَتْ وبذلك سُمِّيَت الكواكب الثابتة وإِنَّما ارادوا الثابتة الابعاد وذلك أنّ حركتها كلّها معًا حركة واحدة كأنّها في فلك واحد إِمّا أن تتحرَّك معًا فيه وإِمّا أن يحرِّكها هو بحركته فينقُلها من سَمْت مكان من الفَلَك الى سمت غيره من الفلك ايضًا من المغرب الى المشرِق كسائر حركات الكواكب الجارية وهي السبع السَّيَّارة ووجَدْنا مواضعها في الطول والعرض في كتاب بطلميوس لاوّل سنة من ملك انطنينوس\PrNote{1}{187}{Cod. \AR{انطيلبوس}} وهي سنة ثمانمائة وستّ وثمانين من ملك بُخْتَنَصَّر الاوّل وكان احد أرصادها\Ln{15} الذي عَمِلَ عليه بطلميوس الرَّصْد الذي ذكره مانالاوس\PrNote{2}{187}{Cod. \AR{مايالاوس}} من سنة ثمانمائة وخمس واربعين من ملك بختنصَّر المذكور فذكر انّ الكوكب الشَّماليّ من التي بين عيْنَيِ العَقْرَب كان في تلك السنة لمّا امتحنه بالقمر بذات الحَلَق في خمسة اجزاء وخمس وخمسين دقيقة من العقرب وكان يَجِب على ما رسَم في كتابه ان يكون قَلْب الأَسَد في هذه السنة المذكورة في جُزْءَيْن وسُدْس جُزْء من الاسد وتكون الشِّعْرَى اليَمانِيَّة في سبع عشرة درجة من التَّوْءَمَيْن. ورصَدْنا نحن هذه الكواكب \Fo{f. 127r.}التي ذكرنا وغيرها من\Ln{20} الكواكب الثابتة مِرارًا كثيرة في سنين متوالية وكان احد ارصادنا التي نعتمد عليها في سنة الف ومائة وإِحْدَى وتسعين من سني ذي القَرْنَيْن ورصَدْنا بالقمر وبمسير الكواكب في وَسَط السماء فعرَفْنا أبعادها \Ar{188}عن مُعَدِّل النهار وما يتوسَّط السماء معها من اجزاء البروج ثمّ علِمْنا\PrNote{1}{188}{Cod. \AR{عملنا}} من قِبَل ذلك في ايّ اجزاء البروج تَوَافَقَ مواضعها في الطول والعَرْض عن دائرة البروج في الجهة التي وجَدْناها فيها فوجدنا الكوكب الشماليّ من التي بين عَيْنَيِ العَقْرَب في \Over{يز مه} من العقرب والشِّعْرَى اليَمانيَّة في \Over{كح ن} من التَّوْءَمَيْن وقَلْب الأَسَد في \Over{يد} من الاسد وكانت هذه السنة التي رصدنا فيها هذا الرَّصْد سنة الف وستّمائة وسبع وعشرين من ملك بُخْتَنَصَّر الاوّل المذكور فإِذا قسَمْنا هذه الأحد عشر جُزْءًا والخمسين\Ln{5} دقيقة التي بين مواضعها الأُوَّلة والمواضع التي انتهَتْ اليها في وقت رصْدنا على السبعمائة والاثنتَيْن والثمانين السنة التي بين الرصْدَيْن وجَدْنا حركتها في كلّ ستّ وستّين سنة شمسيّة درجة واحدة وكذلك رسَمْناها في جدول\PrNote{2}{188}{Cod. \AR{جداول}} حَرَكات الكواكب الثابتة التي تُسْتَخْرَج منه بالسِّنِين المجموعة والمبسوطة والشهور وكذلك زِدْنا هذه الأَحَدَ عَشَرَ جُزْءًا ونِصْف الثُّلْث\PrNote{3}{188}{Cod. (ut Plato) \AR{والنصف والثلث}} على المواضع التي وجدنا رَسْمَها في كتاب بطلميوس وأثْبَتْنَا مواضعها في سنة \Over{اقصا} من سني ذي القرنيْن ولم نَجِد فيما رصَدْنا في كثير من الكواكب\Ln{10} اختلافًا بَيِّنًا في العرض إِلّا ما لا قَدْرَ له ويُمْكِن أن يتجافَى عن مثله فجعَلْنا لها جداول رسَمْنا فيها مواضعها في الطُّول والعَرْض والجِهَة والعِظْم لتكون مواضعها التي تنتهي اليها بعد هذه السنة معلومة من قِبَل حركاتها المأْخوذة من الجداول إِن زِيدَتْ على مواضعها في سنة \Over{اقصا} وكذلك مواضعها فيما قَبْلَ هذه السنة تكون معلومة من قِبَل ما ذكَرْنا. \Fo{f. 127v.}﴿ والكواكب التي ذكر بطلميوس ﴾ في كتاب المجسطي عِدّتها الف واثنان وعشرون كوكبًا سِوَى كواكب الذُّؤَابَة والفَرْد\PrNote{4}{188}{Cod. \AR{القرد}} والمِرْزَم ونزَّل عِظْمها ستّ\Ln{15} منازل أعْظَمها القَدْر الاوّل واصغرها القَدْر السادس وذكر أنّ هذه الكواكب المذكورة مركَّبة من خمس\PrNote{5}{188}{Le- gendum videtur \AR{ثماني}} واربعين خِلْقة فمنها في ناحية الجَنوب خمس عشرة صورة وستّ صُوَر من صُوَر البروج الجنوبيّة التي هي الميزان والعَقْرَب والقَوْس والجَدْي والدَّلْو والحُوت. ومنها في ناحية الشَّمال ثمان عشرة\PrNote{6}{188}{Ita cod. et Plato; forte error pro \AR{احدى وعشرون}} صورة والستّ الصُّوَر الباقية من صُوَر البروج. وقد تتغيّر جهاتها على طول الزمان فتصير الشماليّة منها جَنوبيّة والجنوبيّة منها شَماليّة فمن هذه الكواكب الشماليّة في صُوَر البروج وغيرها كواكب الحَمَل وهي \Over{يج}\Ln{20} كوكبًا وفيه الشَّرْطانِ وهما على قَرْنَيْه والبُطَيْن وهي على أَلْيَته ثمّ كواكب الثوْر وهي \Over{لج} كوكبًا فالثُّرَيَّا على قَرْنه والدَّبَرَان على ظَهْره ثمّ التَّوْءَمانِ وكواكبهما \Over{يح} وفيه مُقَدَّم الذِراعيْن والهَقْعَة والهَنْعَة ثمّ \Ar{189}السَّرَطانُ وكواكبه \Over{ط} وفيه النَّثْرَة. ثمّ الأَسَد وكواكبه \Over{كز} كوكبًا وفيه الذُّؤَابة والطَّرْف والجَبْهَة وهي قَلْب الاسد والزُّبْرَة والصَّرْفَة ثمّ السُّنْبُلَة وكواكبها \Over{كو} كوكبًا منها العَوَّاء والسِّماك الأَعْزَل فهذا ما في النِّصْف الشَّماليّ من صُوَر البروج. ﴿ وامّا التي في الناحية الجَنوبيّة ﴾ منها اعني من صُوَر البروج المِيزَان وكواكبه \Over{ح}\PrNote{1}{189}{Cod. \AR{يح}; postea \AR{كوكبا}} كواكب فيها الغَفْر ثمّ العَقْرَب وفيها من الكواكب \Over{كا} كوكبًا فيها الزُّبانَيَانِ والإِكْلِيل والقَلْب والشَّوْلَة ثمّ القَوْس وفيها من الكواكب \Over{لا} كوكبًا فيها النَّعائم والبَلْدَة ثمّ الجَدْي وفيه\Ln{5} من الكواكب \Over{كح} كوكبًا فيه سَعْدُ الذابِح وسَعْد بُلَعَ\PrNote{2}{189}{Cod. \AR{بلغ}} ثمّ الدَّلْو وفيه من الكواكب \Over{مب} كوكبًا فيها سَعْد السُّعُود وسَعْد الأَخْبِيَة \Fo{f. 128r.}ثمّ الحُوت فيها \Over{لد} كوكبًا فيها الفَرْغ المُقَدَّم والفَرْغ المُؤَخَّر فجميع الكواكب التي في صُوَر البروج ثلاثمائة وستّة واربعون كوكبًا وجميع الكواكب التي في الثماني عشرة صورة الشماليّة المُسَمَّاة في الجَدْوَل المرسومة ثلثمائة وستّون كوكبًا وجميع ما في هذه الخمس عشرة صورة الجنوبيّة من الكواكب ثلثمائة وستّة\PrNote{3}{189}{Cod. \AR{اثنا}} عشر كوكبًا فجميع هذه الكواكب المُحْصاة الف واثنان وعشرون كوكبًا منها في العِظْم الاوّل\Ln{10} خمسة عشر وفي العِظْم الثاني \Over{مه} كوكبًا وفي العظم الثالث \Over{رح} وفي الرابع \Over{تعد}\PrNote{4}{189}{Cod. \AR{قصد}} وفي العظم الخامس \Over{ريز}\PrNote{5}{189}{Cod. \AR{ريد}} وفي السادس \Over{مط}\PrNote{6}{189}{Cod. \AR{شمط}} كوكبًا والسَّحابيّة أَشْباه الغَمام خمسة ومن المظْلِمة \Over{ط}\PrNote{7}{189}{Cod. \AR{ح}} كواكب. وكواكب الذُّؤَابَة والفَرْد والمِرْزَم. فالذي اثبَتْنا من هذه الكواكب ما وجدنا له مِزاج معلوم في كتاب بطلميوس من الصُّوَر الخارجة عن فلك البروج سِيَّما ما عظُم منها والتي في صُوَر البروج فقد ذكرنا مِزاجها وقوّتها مُشاكَلَة لقوّة النَّيِّرَيْن والكواكب المتحيِّرة. ورسَمْنا بَعْدَ ذلك لِما في العِظْم الاوّل والثاني وبعض الثالث منها جداول\Ln{15} مُفْرَدة ذكرنا فيها ابعادها عن معدِّل النهار ونصف مَكْثها فوق الارض وارتفاعها في وَسَط السماء ومع ايّ اجزاء البروج تطلُع وتتوسَّط السماء وتَغِيب حيث يكون ارتفاع القُطْب الشماليّ عن الأُفْق ستّة وثلثين جزءًا وهو عرض مدينة الرَّقَّة وجعَلْنا حالاتها المذكورة التي وصفنا في سنة \Over{اريا}\PrNote{8}{189}{Cod. \AR{ارنا}} من سني ذي القرنَيْن ورسَمْنا في الجداول التي قَبْلَ هذه مواضعَها في الطول من اوّل الحَمَل فإِذا اردتَّ أن تعرِف موضع ايّ كوكب شِئْتَ من هذه الكواكب الثابتة التي رسمنا في الجداول فخذ حَرَكتها في السِّنِين\Ln{20} التي تجتمع من\PrNote{9}{189}{Cod. \AR{فى}} سنة \Over{اقصا} من سني ذي القرنيْن فزِدْها على مواضعها المرسومة في الجداول وأَلْقِ ذلك من اوّل الحَمَل فحيث انتهى بك العَدَد \Fo{f. 128v.}فهُناك موضِع الكوكب من البُرْج الذي ينتهي اليه وعرضه \Ar{190}هو المرسوم في الجَدْوَل في الجهة المرسومة وكذلك عظمه من الأقدار الستّة وكذلك تعرِف الاجزاء التي تطلُع معها وتغيب وتتوسَّط السماء من الجداول المؤَخَّرة بأَنْ تأْخُذ ما في كلّ واحد من الجداول الثلثة فتُلْقِيه من اوّل الحَمَل وفيما بَعْدَ هذه السنة التي رسمنا فيها هذه الجداول بهذه الحالات تزيد على ما في الجداول بحَسَب ما تستحقّ من الزيادة اذ كان كثيرَ التغيُّر يَحْتاج ان يُسْتَقْصَى حِسابه في كلّ حين وإِنَّما رسَمْناه في زماننا ليكون معلومًا فيه بالتقريب والمَأْخَذ الذي به تعلَم هذه الجهات\Ln{5} مشروح فيما تقدَّم من هذا الكتاب ومن قِبَل هذه الجداول يُعْلَم في زماننا الأَشْكال التِّسْعة المذكورة التي تكون للكواكب مع الشمس سِيَّما ما عظُم منها وهي المرسومة في الجداول.

\ArHead{الباب الثاني والخمسون\Ln{10}}{52}{في معرفة ما ذكره اصحاب الطِّلْسَمات في قولهم أنّ للفلك حَرَكة انتقال مُقْبلة ومُدْبرَة وما يظهَر من فَساد قوْلهم.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\106\86\112 \86\110\86\047\86\104\86\056\86\105\86\063\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\105\86\047 \86\060\86\103\86\061\86\107 \86\047\86\065\86\055\86\047\86\050 \86\047\86\104\86\067\86\120\86\121\86\104\86\122\86\063\86\116\86\105\86\047\86\052 \86\101\86\112 \86\102\86\110\86\104\86\107\86\105 \86\043\86\106\86\121 \86\104\86\104\86\101\86\104\86\103 \86\055\86\116\86\061\86\116\86\103\86\051 \86\047\86\106\86\052\86\102\86\047\86\104 \86\105\86\117\86\102\86\122\86\050\86\104\86\051 \86\110\86\105\86\117\86\057\86\122\86\050\86\061\86\116\86\051 \86\110\86\105\86\047 \86\112\86\070\86\107\86\116\86\061 \86\105\86\106 \86\101\86\116\86\063\86\047\86\057 \86\102\86\110\86\122\86\104\86\107\86\105.}{\AR{الباب} 52}

قال وقد ذكَر بطلميوس في كتابه أنّ اصحاب الطِّلْسَمات زعَموا انّ للفلك حركة انتقال بَطيئة\Ln{15} الزمان في كلّ ثمانين سنة درجة وقالوا إِنّ هذه الحركة تتناهَى الى ثمانية اجزاء تُقْبِل ثمّ تُدْبِر ومَعْنَى قوْلهم أنّ فلك البُروج يتحرّك من المغرِب الى المشرِق مع حركة فلك الكواكب الثابتة ايضًا الى هذه الجهة ثمانية اجزاء ثمّ يتحرّك من المشرِق الى المغرِب ثمانية اجزاء ايضًا وذلك على خِلاف الحركة الأُولَى ومع ذلك فيَجِب أن يتحرّك بحركة الكواكب الثابتة الحركة الأُولَى التي من المغرِب الى المشرِق ولا يكون ذلك ولا يتهيّأ إِلّا أن يكون غيْرُه يحرِّكه او تكون الكواكب الثابتة هي التي\Ln{20} تتحرّك عليه وذلك أنّ الجِرْم الواحد لا يُمْكِن أن يتحرّك حركتَيْن في جهتَيْن مختلفتين معًا وذكروا أنَ مُنْتَهَى \Fo{f. 129r.}الإِقْبال كان قَبْلَ ملك اغسطس بمائة وثمان وعشرين سنة مصريّة وذلك هو سنة مائة وستّ وستّين للإِسْكَنْدَر الماقَدُونيّ وإِنّه يَجِب أن يُؤْخَذ ما بعد ذلك من السنين فيُحْسَب لكلّ ثمانين سنة منه درجة فما حصَل من ذلك ]يُنْقَص[ الى ان ينتهي الى ثماني درج فما بَقِيَ زِيدَ على حركات \Ar{191}الكواكب المتقدِّمة\PrNote{1}{191}{Cod. \AR{المقدمه}} فإِذا تَمَّتْ ثمانية أُسْقِطَتْ وأُخِذَ ما زاد على ثمانية بعينه فزِيدَ على مواضع الكواكب الى تمام ثمانية ثمّ يُعاد الامر الاوّل وكان زمان السنة الذي كان يعمَل عليه هٰؤُلاء الذين ذهَبوا هذا المَذْهَب اكثر من \Over{شسه} يومًا ورُبْع يوم بمقدار خُمْس ساعة ونَحْوَه فتقَع لذلك حَرَكة الشمس الوُسْطَى في السنة المصريّة \Over{شنط} \Over{مد} \Over{مج}\PrNote{2}{191}{Cod. \AR{مد مح}} وأمّا إِبَّرْخُس\PrNote{3}{191}{Cod. \AR{بُرْخَسْ}} وهو بَعْدَ هٰؤلاء فعمِل على أنّ زمان السنة \Over{شسه} يومًا ورُبْع يوم فقط فتقَع حركة الشمس في زمان السنة المصريّة \Over{شنط} \Over{مه} \Over{يج}\PrNote{4}{191}{Cod. \AR{شنط ما نج}} وكان يزعَم انّه قد وقَف\Ln{5} على انّه اقلّ من الرُّبْع يوم. ثمّ رصَد بطلميوس من بَعْدِ إِبَّرْخُس\PrNote{5}{191}{Cod. \AR{برخس}} بمائتَيْن وخمس وثمانين سنة فوجَد زمان السنة فيما عمِل عليه \Over{شسه} يومًا واقلّ من رُبْع يوم بجُزْء من ثلثمائة فكانت لذلك حركة الشمس في السنة المصريّة \Over{شنط} \Over{مه}\PrNote{6}{191}{Cod. \AR{مد}} \Over{كه} ورصَدنا نحن بعد بطلميوس بسبعمائة\PrNote{7}{191}{Cod. \AR{بتسع مايه}} وثلٰث واربعين سنة فوجدنا زمان السنة \Over{شسه} يومًا واقلّ من رُبْع يوم بثلثة اجزاء وخُمْسَيْ جُزْء من ثلثمائة وستّين فصارت حركة الشمس لذلك في السنة المصريّة \Over{شنط} \Over{مه} \Over{مو} فهذه الحركات كلّها متزيّدة من لَدُن زمان بُخْتَنَصَّرَ ونحوه فقد\Ln{10} بطَل ان يكون هذا الذي وصَفوا مُوافِقًا لشيء من قوْلهم في كَمِّيّة الاجزاء ولا في مقدار الحركة ولا في التزايُد والتناقُص ولكنّا نَرَى هذا التزيُّد يكون على غير ترتيب في الإِبْطاء والسُّرْعة وذلك أنّ بطلميوس استدرك على إِبَّرْخُس\PrNote{8}{191}{Cod. \AR{برخس}} في زُهاء ثلثمائة سنة قريبًا من يَوْم واستدركنا نحن على بطلميوس في زُهاء سبعمائة وخمسين سنة \Fo{f. 129v.}مقدار اربعة ايّام ورُبْع سِوَى اليوم الذي كان هو قد استدركه على إِبّرخس\PrNote{9}{191}{Cod. \AR{برخس}} وإِن يكُنْ\PrNote{10}{191}{Cod. \AR{يكون}} هذه الزيادة إِنّما وقَعت من قِبَل خَطَأ وقَع في الآلات التي رُصِدَ بها من قِبَل\Ln{15} قسْمتها او تغيُّرها على طول الزمان فقد يَجِب ضَرورةً أن تقَع\PrNote{11}{191}{Forte addendum \AR{خطأٌ}} في أرصادنا بعد مُدّة من الزمان اذ كانت قِياساتنا في أرصادنا إِنّما هي الى تلك الأرصاد وإِن كان ذلك من قِبَل حَرَكة في الفَلَك لم تظهَر لنا حقيقتها ولم نُحِطْ بمعرفتها نحن ولا غيرنا من المتقدِّمين فإِنَّ طَلَب الحَقّ وأتباعه أن يُرْصَد في كلّ زمان فما وُجِدَ من شيء واُسْتُدْرِكَ فيه اصلح كما اصلح في الزمان الذي قَبْلَه. وأمّا ما يقَع به الظَّنّ ويُوجِبُه\PrNote{12}{191}{Cod. \AR{يوحيه}} القياس فإِنّه لمّا كانت هذه الزيادة شاملة في جميع حركات الكواكب كلّها إِنّ ذلك إِنّما وقَع\Ln{20} من قِبَل حركة فلك الكواكب الثابتة وذلك أنّ بطلميوس ذكَر أنّ هذه الحركة فيما وجَد بأَرصاده وعلى \Ar{192}حَسَب ما عُمِلَ عليه من قَبْله ايضًا تكون في كلّ مائة سنة درجة واحدة ولم يكُنْ بين أرصاد بطلميوس وبين الأرصاد التي قاس اليها من المُدّة ما يُوجِب أن يظهَر معه في مثل هذه الحركة تغيير بَيِّن وذلك أنّ بين الرَّصْد الذي رصَده هو والرصْد الذي قاس اليه زُهاء مائتَيْن\PrNote{1}{192}{Forte est \AR{وثمانين} addendum.} سنة فقط وإِنّه لمّا طال الزمان بيْننا وبيْنه تَبَيَّنَت في هذه الحَرَكَة الزيادة حتَّى وُجِدت في كلّ ستّة وستّين سنة شمسيّة درجة واحدة ومن قِبَل اختلاف هذيْن المسيرَيْن ما وقَعت من\PrNote{2}{192}{Deest in cod.} الزيادة مع الكلّ.\Ln{5}

\ArHead{الباب الثالث والخمسون}{53}{في معرفة اوقات تحاويل السِّنين وطَوَالعها ومواضع الكواكب عند عَوْدتها الى الجُزْء الذي كانت فيه في الأصْل.\Ln{10}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\053\86\047\86\104\86\053 \86\110\86\047\86\104\86\056\86\105\86\063\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\101\86\051 \86\047\86\110\86\102\86\047\86\052 \86\052\86\055\86\047\86\110\86\112\86\104 \86\047\86\104\86\063\86\120\86\121\86\106\86\112\86\106 \86\110\86\067\86\116\86\110\86\116\86\047\86\104\86\071\86\107\86\047 \86\110\86\105\86\110\86\047\86\066\86\071 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\071\86\106\86\057 \86\071\86\116\86\110\86\122\86\057\86\052\86\107\86\047 \86\047\86\104\86\111 \86\047\86\104\86\054\86\117\86\062\86\122\86\041 \86\047\86\104\86\060\86\112 \86\103\86\047\86\106\86\052 \86\101\86\112\86\107 \86\101\86\112 \86\047\86\104\86\043\86\065\86\122\86\104.}{\AR{الباب} 53}

قال اذا اردتَّ أن تعرِف تَحْويل ايّ سنة شِئْتَ من سِنِي المواليد وغيرها ممّا يُعْمَل لها على ابتداء قائم بعَيْنه وهو الوقت الذي تعود فيه الشمس الى الجُزْء \Fo{f. 130r.}الذي كانت فيه في وقت الابتداء فاعرِف السنة التي كان فيها الابتداء من سِني ذي القَرْنَيْن والسنة التي تُرِيد أن تعرِف التحويل فيها ايضًا ثمّ انقُص الاقلّ من الاكثر فما بَقِيَ فهو ما مضَى للمَوْلِد او الابتداء الذي اردتَّ من السنين\Ln{15} التامّة الى مِثْل اليوْم الذي كان فيه الموْلد او الابتداء من الشَّهْر الروميّ فاضرِب هذه السنين التامّة في ستّ وثمانين درجة وستّ وثلثين دقيقة التي هي زيادة زمان السنة على الأيّام التامّة فما بلَغ فأَلْق منه الأَدْوار وما بَقِيَ دُونَ الدَّوْر من شيء فاقسِمْه على \Over{يه} فما حصَل فساعات معتدِلة فزِدْها على ساعات التقويم في الأصْل فإِنْ بلَغَتْ اقلّ من اربعة وعشرين فخُذْها بعيْنها مع اليوْم الماضي من الشهْر وان زادت على \Over{كد} فأَلْقِ منها \Over{كد} وزِدْ على الأيّام الماضية من الشهر يومًا واحدًا فما بلَغَتِ الايّام\Ln{20} والساعات بعد ذلك فاحفَظْها فإِن كانت السنة كَبِيسة وكان سُباط قد انقضى فانقُص من الايّام الماضية من الشهر يومًا واحدًا فما حصَل فهو يوم التقويم وان لم تكُن السنة كبيسة ترَكْتَ الايّام بحالها فما \Ar{193}حصل من الايّام الماضية من الشهر والساعات فهي ايّام التقويم وساعاته فاستخرِجْ بها وَسَط الشمس في تلك السنة التي اردتَّ على الجهة المتقدِّمة فإِنّ وَسَط الشمس يخرُج مثل الوَسَط الذي كان في الأَصْل بعَيْنه. وإِن شِئْتَ أن تضرِب ما حصَل معك من السنين في ثلثة اجزاء واربع وعشرين دقيقة وهي مقدار ما ينقُص زمان السنة عن تمام الرُّبْع اليوْم الزائد على \Over{شسه} فما بلَغ حفِظْتَّه ثمّ تُلْقِي ما حصل معك من السنين اربعة اربعة فإِن بَقِيَ معك واحد اخذتَّ له تسعين جُزْءًا وإِن بقي اثنان اخذتَّ\Ln{5} لهما \Over{قف} وإِن بَقِيَ ثلثة اخذتَّ لها \Over{رع} وان بقي اربعة اخذت لها \Over{شس} فأَيّ ذلك حصَل لك القيْتَ منه ما حفِظتَّ فما بَقِيَ \Fo{f. 130v.}حسَبْتَ لكلّ \Over{يه} درجة ساعة فزِدْته على ساعات التقويم على الرَّسْم بعينه والمَعْنَى في هذَيْن البابَيْن واحد فما يخرُج لك من أيّ الوَجْهَيْن اتَّفق فهو التأْريخ فقَوِّمْ وَسَط الشمس عليه على الرَّسْم الاوّل كالعادة ثمّ قوّمْه فإِن خرج موضِع الشمس الحقيقيّ مثل الموضِع الاوّل فذلك وقت التحويل وان زاد على موضع الشمس الحقيقيّ في الأصْل فانظُر مقدار ما يَزيد عليه كم يكون\Ln{10} بمسير الشمس في الساعة فانقُصه من ساعات التقويم وان نقَص فانظُر ما ينقُص عنه كم يكون بمسير الشمس في الساعة فزده على ساعات التقويم حتَّى تُصحِّح ساعات التقويم التي بها تُعدِّد الشمس الى الموضِع الحَقّيّ الذي كانت فيه في الأصْل فتُقَوِّم عليها ايضًا موضِع القمر وسائر الكواكب المتحيِّرة ثمّ تُحَوِّلها الى ساعات الايّام المختلفة الموجودة وذلك بأَنْ تنقُص ما بإِزاء جُزْء الشمس من تعديل الايّام في مطالع الفلك المستقيم بَعْدَ أن تعرِف مقداره من الساعة المعتدلة فما كان فهو ساعات معتدلة من\Ln{15} بَعْدِ انتصاف النهار\PrNote{1}{193}{Deest in cod.} فتعلَم بها الطالع والأوْتاد على جَرْي العادة. وإِنَّما يقَع هذا الاختلاف في موضع الشمس الحقّيّ من قِبَل حَرَكة بُعْدها الابعد في السنين التي بين سنة الأصْل وسنة التحويل فمَتَى كانت الشمس قُرْبَ البعد الابعد لم يكن التغيير إِلّا يسيرًا غير محسوس وكذلك ايضًا قُرْبَ بعدها الاقرب فكلَّما بعِدَتْ عن هاتَيْن النُّقْطَتَيْن كان اكثر الاختلاف فيها. ومعلوم انّ اوقات التحاويل كلَّما انقضَتْ مائة وستّ سنين تقدَّمتِ اليَوْمَ الذي كانت فيه في الأصْل من الشهر بيَوْم واحد. وقد\Ln{20} جعَلْنا لأوقات تحاويل السنين الوُسْطَى واوساط الكواكب فيها جداول مستأْنَفة شرَحْنا \Fo{f. 131r.}العَمَل بها في آخِر الابواب عند خَتْم الكتاب ليسهُل العمل بها عند الحاجة.

\ArHead{الباب الرابع والخمسون}{54}{في تحقيق اقدار الاتِّصالات التي تكون بحَسَب عُروض الكواكب.\Ln{5}\Ar{194}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\061\86\047\86\050\86\071 \86\110\86\047\86\104\86\056\86\105\86\063\86\110\86\106. \86\101\86\112 \86\052\86\055\86\102\86\112\86\102 \86\047\86\102\86\057\86\047\86\061 \86\047\86\104\86\047\86\052\86\120\86\121\86\065\86\047\86\104\86\047\86\052 \86\047\86\104\86\052\86\112 \86\052\86\103\86\110\86\106 \86\050\86\055\86\116\86\063\86\116\86\050 \86\071\86\117\86\061\86\110\86\066 \86\047\86\104\86\103\86\110\86\047\86\103\86\050.}{\AR{الباب} 54}

قال ولمّا كانت دائرة البروج مقسومة باثنَيْ عَشَرَ بُرْجًا ولم يكُن يُوجَد للاثني عشر شيء يعُدّها ممّا له منها جُزْء صحيح اعني نِسْبة قائمة إِلّا الستّة مرَّتَيْن والاربعة ثلث مرّات والثلثة اربع مرّات والاثنانِ ستّة مرّات اُسْتُعْمِلَت هذه الاقدار دون غيرها وهي اربعة اشكال سِوَى المُقارَنة فمنها المُقابَلة وهي من ستّة بُروج وتُحيط بزاويتَيْن قائمتَيْن وبمائة وثمانين درجة وسَبَبها\PrNote{1}{194}{Cod. \AR{سيبها} et postea \AR{سيب}} سَبَبٌ بَيِّنٌ من نفسه في القُوّة وبَعْدَه شكْل التربيع وهو نصف المقابَلة ويُحيط بالثلاثة ابراج وبزاوية قائمة وبتسعين جُزْءًا ثمّ التثليث\Ln{10} ويُحيط بأَربعة ابراج وبزاوية قائمة وثُلْث زاوية وبمائة وعشرين درجة ثمّ التسديس وهو نصف التثليث ويُحيط ببُرْجَيْن وبثُلْثَيْ زاوية قائمة وبستّين درجة وامّا سَبَب\PrNote{2}{194}{Cod. \AR{سيب}} المقارَنة فغير مُشاكِل فهذه الاجزاء من فلك البروج هي التي تشترِك بعضها مع بعض في الاشكال دون غيرها وتسمَّى البروج التي هذه حالُ بَعْضِها عند بَعْضٍ البروج المُرْتَبِطة والباقية التي لا ترتبط بعضها مع بعض ولا تشترِك في الاشكال هي التي بُعْد ما بيْنها بُرْج واحد وخمسة ابراج وسبعة ابراج. ولمّا كانت شَعاعات الكواكب عند\Ln{15} اشتراكها في الاشكال الاربعة إِنَّما تجتمع في مَرْكَز الارض وتلتقي هُناك صار النَّظَر في عُروضها عند ذلك من الفَضْل ولكن اكثر ما يَحْتاج الى النَّظَر في عروضها عند المُقارَنة فقط لأنّ الكوكَبَيْن اذا كان التقاؤُهما التقاءً جِسْمانِيًّا ولم يكُنْ عَرْضهما معًا في جِهة واحدة وبمقدار واحد لم يكُن اقترانهما اقترانًا صحيحًا ولم يستُر الاسفلُ منهما الأعْلَى \Fo{f. 131v.}لأنّ اقترانهما اذا كان على الحالة التي ذكرنا يقَع بالطول والعرض فإِذا لم يكونا في جهة واحدة وبمقدار واحد كان اقترانهما في الطول دون العرض وليس تُسَمَّى تلك\Ln{20} المقارنة بمُجاسَدة صحيحة سِيَّما اذا كانا في جِهَتَيْن مختلفتَيْن فإِنّه لا يُعَدُّ لهما التقاء عند ذلك. فإِذا تَجاسَدَا بالطول والعرض والجهة لم يَزَالا مُقْتَرِنَيْن حتَّى يبعَد احدهما عن صاحبه بمقدار نصف جِرْمَيْهما. \Ar{195}ويُقال ايضًا في الاتِّصالات إِنّه اذا كانت كواكب ذاهبة الى تسديس او تربيع او مقابلة كواكب أُخَرَ فهي\PrNote{1}{195}{Cod. \AR{وهى}} مُتَّصِلة بها فإِذا ساوَتْها في العَدَد فقد تمّ الاتّصال فإِذا جَاوَزَتِ الخِفافُ الثِّقالَ فهي مُنْصَرِفة عن الثِّقال الى أن تتَّصِل بكواكب أُخَرَ فإِن لم تتّصل بغيرها سُمِّيَتْ منصرِفة. وكذلك انوار الكواكب وقُوّتها في الاتّصالات يُقال انّ قُوَّة الشمس في الاتّصالات تقَع على خمس عشرة درجة أمامَها ومثل ذلك خَلْفَها وقُوّة القمر تقَع على اثنتَيْ عشرة درجة من أمامه وخَلْفه وكذلك قوّة المشتري تقَع على\Ln{5} اثنتَيْ عشرة درجة ايضًا أمامه وخلْفه وقوّة الزُّهَرَة ثمانية اجزاء من امامها وخلفها وقوّة المِرّيخ سبعة اجزاء من امامه وخلفه وقوّة عُطارِدَ كذلك سبعة اجزاء من امامه وخلفه وقوّة زُحَلَ كذلك ايضًا سبعة اجزاء من امامه وخلفه ﴿وقوّة الاقدار القويّة﴾ فإِنّها هي الاقدار التي ذكرنا في باب عِظْم الأجرام وما تُوتِّر اقطارها من دائرة الفلك سِيَّما العَلَوِيّة منها وقد بَيَّنَّا ذلك بَيانًا شافيًا فيما تقدّم. وقد ذُكِرَ ايضًا أنّ الاجزاء التي بُعْدها عن نُقْطَتَيِ المُنْقَلَبَيْن وهما رأْس السَّرَطان ورأْس الجَدْي بُعْد واحد في\Ln{10} الجهة المتقدِّمة والجهة المتأَخِّرة التي تتلو من اجزاء البروج ينظُر بعضها الى بعض وتستوي في القُوة لأنَّ نهار كلّ واحد جُزْء منهما مُساوٍ لنهار \Fo{f. 132r.}الآخر. ومِثال ذلك أنّ عشرة اجزاء من السَّرَطان تساوي في القوّة عشرين جُزْءًا من الجَوْزاء لأنّ بُعْد هذيْن الجزءَيْن من اوّل السَّرَطان بُعْد واحد ونهار احدهما مُساوٍ لنهار الآخر وتُسمَّى التي تنظُر بعضها الى بعض من هذه الاجزاء مُسْتَوِيَة\PrNote{2}{195}{Cod. \AR{المستويا}} في القُوّة لهذه العِلّة وكذلك الاجزاء التي بُعْدها عن رأس الجَدْي بعد واحد مُتَساوِيَة\PrNote{3}{195}{Cod. \AR{بعدا واحدا متساويا}} ايضًا في القوّة ومِثٰل\Ln{15} ذلك كَوْكب في خمسة اجزاء من القَوْس وكوكب آخر في خمسة وعشرين جزءًا من الجَدْي فهما في هذيْن البُعْدَيْن متساويانِ في القوّة. وكذلك ايضًا الاجزاء التي بعدها عن إِحْدَى نقطتَيِ الاعتداليْن بُعْد واحد في الجهة المتقدِّمة من البروج والجهة التالية تسمَّى الآمِرَة والمُطِيعَة ويُقال ايضًا انّها العالِيَة والمُنْخَفِضة فالتي تسمَع وتُطِيع بعضها لبعض هي المُنْخَفِضة والتي تُطاع العالية فالاجزاء التي في نصف الفلك الجنوبيّ وهي من اوّل الميزان الى آخِر الحُوت هي المنخفِضة والاجزاء التي هي في نصف الفلك\Ln{20} الشماليّ وهي من اوّل الحَمَل الى آخِر السُّنْبُلة هي العالية على تلك الاجزاء وذلك أنّ مِقْدار زيادة النهار في هذة الاجزاء الشماليّة هو مقدار نُقْصانه في تلك الجَنُوبيّة اذا كانت مساوِيَةَ البُعْدَيْن من \Ar{196}إِحْدَى هاتين النقطتَيْن ومِثال ذلك أنّ عشرين دَرَجَة من الحُوت تسمَع وتُطيع لعَشْرة اجزاء من الحَمَل لأنّ زيادة نهار عشرة من الحَمَل مِثْل نُقْصان عشرين من الحُوت وقد يُمْكِن أن تتَّفِق هذه الاقدار التي ذكرنا في هذَيْن الصَّنْفَيْن فتقَع من احدى المُشاكَلات كما يتَّفق ويتهيَّأُ أن يكون اوّل القَوْس يتَّصِل بأَوّل الدَّلْو ويشترِك معه في الشَّكْل من التسديس وبُعْدهما عن اوّل الجَدْي بعد واحد فيجْمَع الأَمْرَينِ وكذلك ايضًا اوّل الحُوت يشترِك مع اوّل الثوْر في الشَّكْل واوّل الحُوت\Ln{5} سامِع لأوّل الثوْر فيَجْمَع الامرَيْن ايضًا. \Fo{f. 132v.}وقد يقَع ذلك من التثليث والتربيع والمُقابلة كما قد يكون نصف الثوْر على تربيع نصف الأَسَد ونصف الدَّلْو على تربيع نصف الثوْر واوّل الثوْر على تثليث اوّل السُّنْبُلَة واوّل الجَدْي على تثليث اوّل الثوْر ورأس السَّرَطان على مُقابَلة رأس الجَدْي وبُعْد هذه الاجزاء عن نقطة الانقلاب ونقطة الاعتدال بُعْد مُتَساوٍ وكذلك اوّل الحَمَل يُقابِل اوّل الميزان. وقد تتَّصِل الكواكب المتحيِّرة بالكواكب الثابتة اذا بيْنهما بُعْد تسديس وتثليث وتربيع ومُقابَلة\Ln{10} وكذلك ايضًا تُلْقِي الكواكبُ المتحيِّرة والثابتة الشِّعاعَ على دائرة فَلَك البروج بأَقدار مختلِفة تزيد وتنقُص بقَدْر اختلاف العُروض فإِذا عُرِفَ مقدار ما بين الكوكبَيْن عُلِمَ إِن كانا على شَكْل من اشكال الاتِّصالات. وامّا الكواكب الثابتة فلإِبْطاء حَركتها لا يُعْمَل على اتِّصال المتحيِّرة بها ولا بإِلْقاء شِعاعها على دائرة البروج اذا كان بُعْدها عن دائرة البروج بُعْدًا واحدًا بهذه الأشكال ولكن يُنْظَر الى الاشكال التي تكون لها معها عند الأوْتاد والمُجاسَدة سِيَّما مع الشمس وامّا المتحيِّرة يُحْتاج الى معرِفة\Ln{15} ابعاد بعضها عن بعض والاقدار التي تُلْقِي منها الشِّعاع على دائرة البروج بحَسَب عُروضها عند المواليد والتسْيِير من بعضها الى بعض. وامّا المقابَلة فبَيِّنٌ أنّها لا تقَع على التمام إِلّا يكون الكوكبان معًا على دائرة البروج أو يكون عرض كلّ واحد من الكوكبَيْن مُساوِيًا للآخر ويكونا مُخْتَلِفَيِ الجِهَتَيْن وان كان احد الكوكبين على دائرة البروج والآخر مائلًا عنها في العرض فإِنّ البُعْد الذي بينهما عند ذلك يكون اقلَّ من بعد المقابَلة بقَدْر عرض الكوكب وان كان عرض الكوكبيْن عرضًا واحدًا في\Ln{20} جِهَة واحدة فإِنّ بعد ما بينهما يقَع اقلَّ من المقابلة بمقدار العَرْضَيْن جميعًا. \Fo{f. 133r.}وأمّا التربيع الذي يقَع من سائر الكواكب على دائرة البروج فإِنّه ابدًا بحال واحدة لا يزيد ولا ينقُص عن تسعين كثُر العَرْض أم قَلَّ وذلك بَيِّنٌ في الكُرَة التي تقَع الدَّوَاير على قُطْبَيْها. وامّا التسديس فإِنّه اذا كان للكوكب عَرْض أُلْقِيَ شِعاعُه على دائرة البروج على اقلَّ من ستّين جُزْءًا من الجزء الذي هو فيه ويُلْقَى شِعاعُه من \Ar{197}التثليث على اكثر من مائة وعشرين بمثل ما ينقُص من التسديس. ﴿فإِذا اردتَّ أن تعلَم﴾ على كَمْ جُزْءًا يُلْقِي الكَوْكَبُ شِعاعَه من التسديس والتثليث على دائرة البروج اذا كان له عرض فانقُصْ عرض الكوكب من تسعين واعرِفْ وَتَر ما يبقَى في جداول الأوتار المُنصَّفة فإِنّه يقَع ابدًا وَتَر الضِّلْع الثاني التامّ الذي قد ذكرناه في باب اقطار المُرَبَّعات فيما تقدَّم من هذا الكتاب وفي\PrNote{1}{197}{Cod. \AR{و} omittit.} هذا الباب الذي نحن فيه في هذا المَوْضِع فقط فاحْفَظْه وهو وَتَر الضِّلْع الثاني ثمَّ اعرِف وَتَر عرض الكوكب تامًّا\PrNote{2}{197}{Cfr. pag. \AR{٤٥}, adn. 1.} وذلك\Ln{5} بأنْ تأْخُذ نصف عرضه وتعرِف وَتَره المنصَّف وتُضْعِفه فما بلَغ فهو وَتَر عرض الكوكب التامّ فاضرِبْه في نفسه فما بلَغ فاحفَظْه برَسْمه ثمّ خُذْ وَتَر الضِّلْع الثاني التامّ الذي حفِظتَّ فاضرِبه في ستّين فما بلَغ فزِدْ عليه هذا المضروب في نفسه الذي حفِظتّه برَسْمه فما بلَغ فخُذْ جِذْره فما حصل فخُذْ ما يزيد على ستّين فاضرِبه في مثله فما بلغ فاقسِمْه على وَتَر الضلع الثاني التامّ الذي حفِظته فما حصَل بالقِسْمة فانقُصه من ستّين فما بَقِيَ فهو الوَتَر المُعَدَّل فاحفَظْه ثمَّ خُذْ زيادة الجِذْر على الستّين ايضًا ثانيةً فاضرِبها في وتر\Ln{10} الضلع الثاني التامّ المحفوظ فما بلَغ فاقسِمْه على الوتر المعدَّل فما حصل فهو حِصّة التقويم فاحفَظها ثمّ خذ وتر عرض الكوكب التامّ المضروب في مثله فانقُصه من ثلثة آلاف وستّمائة التي هي ضَرْب وتر التسديس التامّ في نفسه فما بَقِيَ فخذ جِذْره \Fo{f. 133v.}فما حصَل الجذر فانقُص منه حِصّة التقويم الني حفِظتَّ فما بقي فهو الضِّلْع الثاني المعدَّل فاعرِفه ثمّ انقُص وتر العرض التامّ المضروب في نفسه ايضًا من ثلثة آلاف وستّمائة ايضًا فما بَقِيَ فاقسمه على الضلع الثاني المعدَّل فما حصل فهو الوتر الذي تُريد فقَوِّسْه كما\Ln{15} تُقوِّس الاوتار التامّة وذلك بأَنْ تأْخُذ نِصْفه فتقوِّسه في الجدول فما خرَجَتِ القوْس أَضْعَفْتَها فما بلَغت القوْس فهو مِقْدار تسديس الكوكب في ايّ الجهتَيْن كان عرضه فانقُصه من \Over{قف} فما بقي فهو مقدار تثليث الكوكب فانقُص كلّ واحد من هذَيْن المقدارَيْن من جُزْء الكوكب وزدْ كلّ واحد منهما ايضًا على جُزْء الكوكب فما بلَغ جُزْء الكوكب بعد الزيادة او النُّقْصان فاعرِفه فالمَوْضِع الناقص هو موضع تسديسه وتثليثه الاوّل والموضع الزائد هو موضع التثليث والتسديس الثاني الذي يقَعانِ منه على دائرة\Ln{20} البروج إِن شاء اللّٰه.

\ArHead{الباب الخامس والخمسون}{55}{في معرِفة مَطالِع البروج فيما بين الأوتاد في ارباع الفلك.\Ln{5}\Ar{198}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\056\86\047\86\105\86\063 \86\110\86\047\86\104\86\056\86\105\86\063\86\110\86\106. \86\101\86\112 \86\105\86\071\86\061\86\120\86\101\86\051 \86\105\86\116\86\067\86\047\86\104\86\120\86\071 \86\047\86\104\86\050\86\061\86\110\86\054 \86\101\86\112\86\105\86\047 \86\050\86\112\86\106 \86\047\86\104\86\043\86\110\86\052\86\047\86\057 \86\101\86\112 \86\047\86\061\86\050\86\047\86\071 \86\047\86\104\86\101\86\104\86\103.}{\AR{الباب} 55}

قال ولمّا كان الذي يَجِب أن يتبَع ما وصَفْنا في اقدار الشِّعاع على دائرة البروج هو معرِفة مَطالع البروج فيما بين الاوتاد اذا كانت مَطالِعها إِنّما عُرِفَتْ في الفَلَك المستقيم وهي مَطالعها في وَتَد وَسَط السماء ووَتَد الارض في الأقاليم التي هي مَطالعها ومَغاربها عند الأُفُقَيْن اللذان هما وتد الطالع ووتد الغارب من دائرة افق كلّ بَلَد وكان هذا الذي وصَفْنا مختلِف الاقدار صار الذي بَقِيَ من نوْع المطالع هو أن تعلَم مطالع البروج فيما بين هذه الاوتاد في نواحي الفلك لتعلَم في كَمْ زمانَ مُعدِّل النهار يكون\Ln{10} طُلوع احد البروج في كلّ موْضع من الفلك وبذلك تعلَم مقدار ما يقَع من ازمان مُعدِّل النهار فيما بين الدرجة المتقدِّمة من فلك البروج والدرجة التالية \Fo{f. 134r.}بأَزمان مَمَرّ الدرجة المتقدّمة في ذلك المَوْضع. ومِثال ذلك أنّ بُرْج الحَمَل كلّه يطلُع في وَسَط السماء مع \Over{كز نج} من ازمان معدّل النهار ويمُرّ في وتد الارض ايضًا بمِثْل ذلك ويطلُع في الإِقْليم الرابع مع \Over{يط يب} من ازمان معدّل النهار ويغرُب في هذا الاقليم بقَدْر طُلوع الميزان فيه وهو \Over{لو لد} والذي بين كلّ واحد من هذه الاوتاد والوتد الذي يَلِيه ستّ\Ln{15} ساعات زمانيّة وهي ساعات الرُّبْع الواحد من ارباع النهار والليْل فما كان من ذلك في الرُّبْعَيْن اللّٰذانِ فوْق الارض كانت ساعاته نهاريّة وما كان تحت الارض من الربعيْن البافِيَيْن كانت ساعاته ليْليّة فإِذا مال بُرْج الحمل عن احد هذه الاوتاد اختلفت اقدار مطالعه فزادت على هذه الاقدار التي ذكرنا او نقَصت منها بحَسَب ما يتَّفِق من عدد الساعات الزمانيّة التي تبعَد اوّل الحَمَل عن الوتد الذي يكون القِياس اليه فنفرِض اوّلًا بُعْد اوّل الحَمَل عن وسط السماء الى ناحية المشرِق بساعتَيْن زمانيّتَيْن\Ln{20} فتصير لذلك مطالع الحمل هنالك اقلّ من مطالعه في وسط السماء بمقدار \Over{ب ند} التي هي ثُلْث ما بين مطالعه في وسط السماء ومطالعه في الإِقليم من الافْق المشرقيّ كما أنّ الساعتَيْن اللّتانِ بَعِدَ بهما عن وسط السماء ثُلْث الستّ الساعات التي بين وسط السماء والطالع واذا كان بعد اوّل الحَمَل عن وسط السماء في هذه الجهة ثلث ساعات زمانيّة كان طُلوعه هنالك اقلّ من طلوعه في الفلك المستقيم بمقدار \Ar{199}\Over{د ك} وهي نصف ما بين طلوعه في الفلك المستقيم وطلوعه من أُفْق الإِقْليم الى أن ينتهِيَ الى الطالع فيكون طلوعه هنالك اقلّ من طلوعه في الفلك المستقيم بمقدار \Over{ح ما} وذلك هو جميع الاختلاف الذي بينهما في المطالع. ونفرِض ايضًا بُعْد اوّل الحَمَل عن وسط السماء الى ناحية المغرِب بساعتَيْن \Fo{f. 134v.}زمانِيَّتَيْن فلِأنّ مَغاربه في هذا النِّصْف الغَربيّ مثل مطالع الميزان تكون مغاربه في مقدار هذا البعد اكثر من مطالعه في الفلك المستقيم بثُلْث هذا الاختلاف وهو \Over{ب ند} واذا كان بُعْده ثلث ساعات في هذه الجهة\Ln{5} كان مَمَرّه هُنالِك بأَكثر من مَمَرّه في الفلك المستقيم بمقدار نصف الاختلاف وهو \Over{د ك} الى ان ينتهي الى افْق المغرِب فيكون ممرّه ومَجازه هُنالِك في غُروبه بأَكثر من طُلوعه في الفلك المستقيم بمقدار الاختلاف كلّه وهو \Over{ح ما} وكذلك اذا كان بُعْده عن وَتَد الارض الى ما يَلي الطالع كانت سَبيله السبيل التي بين وسَط السماء والطالع واذا كان بُعْده عن وتد الارض الى ما يَلي الغارب كان الأَمْر فيه مثل الأمْر الذي كان فيما بين وسط السماء والمغرب. ﴿فإِذا اردتَّ أن تعرِف مَطالع﴾ ايّ درجة\Ln{10} شِئْتَ في ايّ نواحي الفلك اردتَّ فٱبْدَأْ بمعرِفة بُعْد الدرجة التي تُريد او الكوكب الذي تُريد عن احد الاوتاد ومعرفة ذلك بأَنْ تنظُر الى الدرجة التي تُريد او الكوكب الذي تُريد فإِنْ لم يكُنْ له عرض فإِنّ سبيله سبيل الدرجة التي هو فيها من درج البروج فاعرِف ازمان ساعات الدرجة النهاريّة والليْليّة من ايّ دَرَج الفلك شِئْتَ وهي الدرجة التي يكون فيها الكوكب او غيرها من درج البروج فإِن كان للكوكب عرض فاعرِف الدرجة التي تتوسَّط السماءَ معه وازمان ساعاته فوْق الارض وتحْتها وذلك بأَن تُخْرِج\Ln{15} نصف مَكْثه فوْق الارض فتأْخُذ سُدْسه فما كان فهو ازمان ساعة فوق الارض وتنقُص ذلك من ثلثين فما بَقِيَ فهو ازمان ساعاته تحت الارض\PrNote{1}{199}{Cod. \AR{فوق الارض وتحتها}} على نحو ما بَيَّنَّا في صَدْر الكتاب فتستعمل الدرجة التي تتوسَّط السماءَ معه مَكانَ الدرجة التي هو فيها ]اذا كان له عرض وتستعمل الدرجة التي هو فيها[\PrNote{2}{199}{Supplevi Platone duce.} اذا لم يكُنْ له عرض وكذلك ازمان ساعات \Fo{f. 135r.}الكوكب مكانَ ازمان ساعات درجته التي ]تَتَوَسَّط السماءَ معه[\PrNote{3}{199}{Pro his cod. \AR{هو فيها}; sed recte Plato ut recepi.} فإِن كانت إِحْدَى الدرجتَيْن ايّهما استعملْتَ فوق الارض فخذ بُعْدها عن\Ln{20} جزء وسط السماء بمَطالع الفلك المستقيم فإِن كانت تحت الارض فخذ بُعْدها عن جزء وَتَد الارض بمطالع الفلك المستقيم ايضًا وذلك بأَنْ تنقُص مطالع درجة وسط السماء من مطالع الدرجة التي تستعمل \Ar{200}اذا كانت في ناحية المشرق من وسط السماء وتنقُص مطالع تلك الدرجة من مطالع درجة وسط السماء اذا كانت في ناحية المغرب وكذلك تفعَل بمطالعها ومطالع جزء وتد الارض في الفلك المستقيم حتَّى تعرِف البعد الذي بين الدرجة التي اردتَّ وبين درجة وسط السماء او وتد الارض بالفلك المستقيم فما حصَل لك من ازمان البعد فاقسِمْه على ازمان الساعات النهاريّة اذا كانت الدرجة المستَعْمَلَة فوق الارض او على ازمان ساعات الليْل اذا كانت تحت الارض فما بلَغت الساعات فهي بُعْد الكوكب او\Ln{5} الدرجة عن احد الوتدَيْن إِمّا وتد وسط السماء وإِمّا وتد الارض ومعرِفة الكوكب او الدرجة هل هي تحت الارض او فوقها على ما أَصِف وذلك بأَنْ تنظُر الى الجزء الذي تُريد أن تستعمِله من الجُزْءَيْن فإِن كان فيما بين درجة الطالع ودرجة الغارب على تَوَالي البروج فإِنّ تلك الدرجة تحت الارض وان كان فيما بين درجة الغارب ودرجة الطالع على توالي البروج فهو فوق الارض. وتعلَم ذلك بجهة أُخْرَى ايضًا وذلك أن تنظُر الى نصف مكث الكوكب فوق الارض فإِن كان اكثر من الازمان التي بين\Ln{10} درجة وسط السماء والدرجة التي تتوسّط السماء مع الكوكب في الفلك المستقيم علِمْتَ أَنّ الكوكب فوق الارض وإِن كان نصف مَكْثه فوق الارض هو الاقلّ علِمْتَ انّه تحت الارض فإِذا عرَفت بُعْد الكوكب او الدرجة \Fo{f. 135v.}التي هو فيها عن وسط السماء او عن وتد الارض كم يقَع من الساعات الزمانيّة واردتَّ ان تعلَم بُعْده عن الطالع او عن الغارب نقَصت تلك الساعات من ستّة فما بَقِيَ فهو بُعْده عن احد هذيْن الوَتَدَيْن اعني وتد المشرق او وتد المغرب فكلَّما اردتَّ أن تعلَم مطالع ايّ درجة شِئْتَ\Ln{15} في المَوْضِع الذي تتَّفِق فيه تلك الدرجة من نواحي الفلك فبَيِّنٌ بما وصَفْنا انّه بذلك يُعْرَف مقدار ما بين الدرجة المتقدِّمة من فلك البروج والدرجة التي في الجهة التالية لها من ازمان مُعَدِّل النهار كما قد يُعْلَم مقدار ما بين الدرجتَيْن بمطالع الإِقليم ومطالع الفلك المستقيم وذلك هو أن تعلَم في كَمْ\PrNote{1}{200}{Deest in cod.} زمانًا من ازمان مُعَدِّل النهار تسير الدرجة التالية من فلك البروج الى الموضع الذي كانت فيه الدرجة المتقدِّمة فانظُر فإِن كانت الدرجة المتقدِّمة المفروضة فيما بين وسط السماء ووتد الارض من ناحية\Ln{20} المشرق فهي في نصف الفلك الشرقيّ وان كانت فيما بين وسط السماء ووتد الارض ممّا يَلي المغرِب فهي في نصف الفلك الغربيّ فإِذا كانت في النصف الشرقيّ من الفلك فاعرِف بعدها عن وسط السماء \Ar{201}او وتد الارض او الطالع ايّ ذلك شِئْتَ كم يكون من الساعات الزمانيّة فاحفَظْها ثمّ انظُر الى الدرجة التالية فإِن كانت معها في نصف الفلك الشرقيّ فخذ بُعْد ما بين الدرجتَيْن بمطالع الفلك المستقيم وبُعْد ما بينهما بمطالع الإِقليم المحدود فإِن استوى العَدَدَانِ فهو بعد الدرجة المتقدِّمة عن الدرجة التالية بأَزمان مُعدِّل النهار وان اختلفا فانقُص الاقلّ من الاكثر فما بَقِيَ فخذ سُدْسه وهو حِصّة الساعة الواحدة من الاختلاف فاضرِبْه في ساعات بُعْد الدرجة المتقدِّمة عن بعد الاوتاد ايّها شِئْتَ أن تجعَل القياس اليه\Ln{5} اعني إِمّا وسط السماء وإِمّا وتد الطالع وإِمّا وتد \Fo{f. 136r.}الارض فما بلَغ إِن كنت ضرَبْته في ساعات بُعْد الدرجة عن وسط السماء او وتد الارض زِدْتَّ ذلك على ازمان المطالع التي حصَلَتْ ممّا بين الدرجتَيْن بالفلك المستقيم اذا كانت اقلّ من التي بينهما بمطالع الإِقليم ونقَصْت ذلك منها اذا كانت هي الاكثر وان كنت ضربته في ساعات بعد الدرجة عن الطالع فزِدْ ذلك على الازمان التي بين الدرجتَيْن بمطالع الاقليم إِن كانت هي الاقلّ وانقُصه منها ان كانت هي الاكثر فما بلَغَتْ ازمان مطالع الوتد\Ln{10} الذي قِسْتَ اليه بَعْدَ الزيادة عليه او النُّقْصان منه فهو بُعْد ما بين تيْنِك\PrNote{1}{201}{Cod. \AR{تلك}} الدرجتَيْن بمطالع مَوْضِع الدرجة المتقدِّمة الذي هي فيه من نصف الفلك الشرقيّ. وان كانت الدرجة المفروضة المتقدِّمة في\PrNote{2}{201}{Cod. \AR{من}} نصف الفلك الغَرْبيّ والدرجة التالية معها ايضًا في هذا النصف فخُذْ ازمان المطالع بينهما في الفلك المستقيم وازمان المطالع التي بين الدرجتيْن المُتَقابِلَتَيْن لتَيْنِكَ\PrNote{3}{201}{Cod. \AR{لتلك}} الدرجتَيْن في ذلك الاقليم وهو مِقْدار ما بين الدرجتيْن بأَزمان مغارب الإِقليم ثمّ تأْخُذ سُدْس الفَضْل الذي بين هذيْن العَدَدَيْن وتضرِبه في ساعات\Ln{15} بُعْد الدرجة عن ايّ الوتدَيْن شِئْتَ إِمّا عن وتد الارض وإِمّا عن وتد المغرب او عن وتد وَسَط السماء ايّ ذلك اردتَّ فما بلغ فزِدْه على ازمان المطالع او المغارب التي حصَلَتْ لك من الوتد الذي قِسْتَ اليه إِن كانت هي الاقلَّ وتنقُصه منها إِن كانت هي الاكثر على ذلك الرَّسْم المتقدِّم اعني إِن كان قِياسُك الى وَتَد المغرِب زِدْت ذلك على مغارب ما بين الدرجتَيْن في الإِقليم إِن كانت هي الاقلّ ونقَصْتَها منها إِن كانت هي الاكثر ممّا بينهما بالفلك المستقيم وان كُنْتَ قِسْتَ الى وتد الارض او\Ln{20} وسط السماء زدتَّ ذلك على الذي بين الدرجتَيْن بمطالع الفلك المستقيم ان كانت هي الاقلّ ونقَصْتَه منها ان كانت هي الاكثر فما حصَل فهو بُعْد ما بين الدرجتَيْن بمغارب المَوْضِع \Fo{f. 136v.}الذي كانت فيه \Ar{202}الدرجة المتقدِّمة من الفلك وان كان موضع الدرجة المتقدّمة المفروضة في احد نِصْفَيِ الفلك والدرجة التالية في النصف الآخر فاعرِف ما بين الدرجة المتقدّمة وبين وسط السماء اذا كانت في النصف الغَرْبيّ وان كانت في النصف الشَّرْقيّ فاعرِف ما بينها\PrNote{1}{202}{Cod. \AR{بينهما}} وبين وَتَد الارض بهذا العَمَل الذي وصَفْتُ لك فما حصل فزِدْ عليه ما بين جُزْء وسط السماء او وتد الارض وبين الدرجة التالية بمَطالع فلك المستقيم فما بلَغ فهو مِقْدار ما بين تَيْنِكَ\PrNote{2}{202}{Cod. \AR{تلك}} الدرجتَيْن. وإِن شِئْتَ أن تعرِف ذلك بجهة أُخْرَى فاعرِف\Ln{5} ساعات بُعْد الدرجة المفروضة المتقدِّمة عن الوَتَد كما وصَفْتُ لك ثمّ انظُر فإِن كانت الدرجة المتقدِّمة والتالية فيما بين وسط السماء والطالع او كان الجزء المتقدِّم هُناك والجزء التالي فيما بين الطالع ووتد الارض وذلك أن يكونا جميعًا في النصف الشرقيّ فاضرِب ازمان ساعات الجزء التالي النهاريّة التي هي ازمان ساعات الجزء نفسه في ساعات بُعْد الجزء المتقدّم عن وسط السماء فما بلَغ فانقُصه من الازمان التي بين جزء وسط السماء وبين الجزء التالي بمطالع الفلك المستقيم. وان كان الجزء المتقدّم\Ln{10} والجزء التالي في نصف الفلك الغربيّ الذي من وتد الارض الى وسط السماء ممّا\PrNote{3}{202}{Cod. \AR{فما}} يَلي المغرب فاضرب ازمان ]ساعات الجزء التالي الليْليّة في[\PrNote{4}{202}{Supplevi, Platone duce.} ساعات بُعْد الجزء المتقدّم عن وتد الارض فما بلَغ فانقُصه من ازمان المطالع التي بين جزء وتد الارض والجزء التالي في الفلك المستقيم. وان كان الجزء المتقدّم في نصف والجزء التالي في نصف آخر وذلك أن يكون الجزء المتقدّم فيما بين الطالع ووتد الارض والجزء التالي فيما بين وتد الارض والغارب فاضرِب ازمان ساعات الجزء التالي الليْليّة المأْخوذة بالنَّظير في\Ln{15} ساعات بُعْد الدرجة المتقدّمة عن وتد الطالع فما حصَل فانقُصه من ازمان المطالع التي بين الجزء الطالع \Fo{f. 137r.}والجزء التالي بمطالع الإِقليم. وان كان الجزء المتقدّم فيما بين المغرب ووسط السماء والجزء التالي فيما بين وسط السماء والطالع وذلك أن يكون في نِصْفَيْن مختلِفَيْن فاضرِب ازمان ساعات الجزء التالي النهاريّة في ساعات بُعْد الجزء المتقدّم عن وتد المغرب فما بلَغ فانقُصه من ازمان المطالع التي بين الدرجة التي تُقابِل درجة الغارب والتي هي تقابل الدرجة التالية في الإِقْليم المحدود فما بَقِيَ من ايّ\Ln{20} الأعداد اتَّفَقَ فهو\PrNote{5}{202}{Cod. \AR{وهى}} بعد ما بين الدرجتَيْن بأَزمان مطالع الدرجة الأَوَّلة او مَغارِبها. وكذلك يُعْلَم ايضًا بالعَكْس مُنْذُ كم زمانًا من ازمان مُعَدِّل النهار فارَقَ الجزءُ المتقدِّمُ موضعَ الجزء التالي. واكثر ما \Ar{203}يُحْتاج الى معرِفة هذه الأقدار في المواليد في تَسْيِير الأدِلَّاء في مواضعها وهو الذي ذكَره بطلميوس في كتاب الاربع مقالات التي وضَعها في تَقْدِمة المعرِفة بالكائنات من قِبَل عِلْم النُّجوم وعلى مثْل هذا سُيِّرَ الهَيْلاجات للأعْمار.

\ArHead{الباب السادس والخمسون\Ln{5}}{56}{في عَمَل آلة بسيطة وقائمة يُعْرَف بكلّ واحدة منهما ما يَمْضِي من النهار من ساعة زمانيّة في كلّ بَلَد وتُدْعَى بالرُّخامة ايضًا.}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\057\86\063 \86\110\86\047\86\104\86\056\86\105\86\063\86\110\86\106. \86\101\86\112 \86\071\86\116\86\105\86\116\86\104 \86\042\86\104\86\051 \86\050\86\063\86\112\86\067\86\051 \86\110\86\102\86\047\86\046\86\105\86\051 \86\112\86\117\86\071\86\122\86\061\86\116\86\101 \86\050\86\103\86\104\86\121 \86\110\86\047\86\055\86\057\86\051 \86\105\86\106\86\107\86\105\86\047 \86\105\86\047 \86\112\86\116\86\105\86\122\86\066\86\120\86\112 \86\105\86\106 \86\047\86\104\86\106\86\107\86\047\86\061 \86\105\86\106 \86\063\86\047\86\071\86\051 \86\062\86\105\86\047\86\106\86\112\86\121\86\051 \86\101\86\112 \86\103\86\104\86\121 \86\050\86\116\86\104\86\116\86\057 \86\110\86\052\86\117\86\057\86\122\86\071\86\116\86\111 \86\050\86\047\86\104\86\061\86\117\86\121\86\056\86\047\86\105\86\051 \86\047\86\112\86\066\86\113\86\047.}{\AR{الباب} 56}

قال اذا اردتَّ أن تعلَم ما يمضِي من النهار من الساعات الزمانيّة من وقت طُلوع الشمس الى غُروبها بالآلة البسيطة من قِبَل سَطْح ظِلّ الشمس فاتّخِذْ رُخامة او صفيحة نُحاس مستوية السَّطْح\Ln{10} سَلِسَة الوَجْه بأَيّ قَدْر شِئْتَ واحسن ما تتَّخِذ أن يكون العَرْض مثل ثُلْثَيِ الطُّول وتعلِم على مِقْدار ثُلْثي العرض في نصف الطول نُقْطة وتتّخِذها مَرْكَزًا وتُدير عليها دائرة بأَيّ قَدْر شِئْتَ ثمّ تُربِّع الدائرة بخَطَّيْن يتقاطَعانِ على مركزها على زوايا قائمة ويقسِمانِ الدائرة ارباعًا متساوية ثمّ جَزِّئْ كلّ رُبْع بتسعين جُزْءًا تَجْزِئَةً صحيحةً على تفاضُل درجة او اكثر بحَسَب ما يتهيَّأ لك ويُمْكِن في سَعَة الدائرة وضَيْقها \Fo{f. 137v.}ثمّ اعرِف ظِلّ اوّل السَّرَطان ورأْس الجَدْي لساعة ولساعتَيْن ولثلث ولاربع ولخمس ولستّ\Ln{15} ساعات زمانيّة وسَمْت الظلّ في كلّ ساعة منها من دائرة الأُفْق بالجهات التي\PrNote{1}{203}{Deest in cod.} تقدَّمَتْ لك في صَدْر الكتاب في باب معرِفة سَمْت الظِّلّ والارتفاع في اجزاء البروج في كلّ بَلَد وذلك بأَنْ تعرِف ارتفاع كلّ ساعة من هذه الساعات ثمّ تعرِف به ظِلّه وسَمْته على الرَّسْم المتقدِّم في ايّ بلد شِئْتَ ثمّ اتَّخِذْ مِسْطَرَة مُسْتَوِيَة الحُروف ويكون أَحَد سُطوحها مقسومًا بأَقسام مستوية كم شِئْتَ بَعْدَ أن تكون مثل عَدَد ظِلّ رأْس الجَدْي او اكثر منه ثمّ اجعَل النُّقْطة الأُولَى التي منها بدأْتَ من حَرْف المِسْطَرة\Ln{20} على نقطة مَرْكَز الدائرة وأَقِرّ حَرْف المِسْطرة على سَمْت ظلّ ساعة واحدة من ساعات الجَدْي الى الجهة الواسعة من الرُّخامة واجعَل ابتداء عدد السمت من نقطة المشرِق في مُحيط الدائرة ثمّ تعُدّ من \Ar{204}اجزاء المسطرة من نقطة المركز بقَدْر ظِلّ الساعة الواحدة وترسُم عليه مع حرف المسطرة نقطة تكون علامة لظلّ\PrNote{1}{204}{Cod. \AR{لكل}} ساعة ثمّ تفعَل مثل ذلك لظلّ ساعتَيْن وسَمْت ساعتَيْن وثلث واربع وخمس الى ان تنتهِيَ الى ستّ ساعات فترسُم مَوْقِع الظلّ فيها على الخطّ\PrNote{2}{204}{Deest in cod.} الذي يقطَع بين الشَّمال والجَنوب الى الناحية الواسعة وهو خَطّ نِصْف النَّهار ثمّ تُدير المِسْطَرة على الرُّبْع الآخر الذي يَلي خَطّ نصف النهار فتفعَل فيه كما فعَلْتَ في الرُّبْع الذي قَبْلَه حتَّى يقَع ظِلّ ساعة وساعتَيْن وثلث واربع وخمس عن جَنْبَيْ خطّ\Ln{5} نصف النهار من ناحية السَّعَة من الرُّخامة في جِهة المشرِق والمغرِب لأوّل الجَدْي وترسُم على ظلّ كلّ ساعة نقطة ثمّ تفعَل بسَمْت ساعات رأْس السَّرَطان مثل ذلك وتجعَل ظلّها في الجهة الأُخْرَى الضَّيِّقة\PrNote{3}{204}{Cod. \AR{الصيفيه}} من الرُّخامة كما فعَلْتَ بساعات \Fo{f. 138r.}الجَدْي عن جَنْبَيْ خطّ نصف النهار حتّى يقَع ظلّ آخِرِ الساعة السادسة على خطّ نصف النهار. ومعلوم أنّ السمت اذا كان شَماليًّا كان الى ما يَلي الناحية الضَّيِّقة\PrNote{4}{204}{Cod. \AR{الصيفية}} من الرُّخامة من خطّ ما بين المشرِق والمغرِب واذا كان جَنوبيًّا كان الى ناحية السَّعَة من هذا الخطّ ثمّ تَصِل ما\Ln{10} بين النُّقَط المرسومة للساعات التي لرأْس السَّرَطان ورأْس الجَدْي بخُطوط على استقامة تخرُج من نقطة الساعة الواحدة من ساعات السَّرَطان الى نقطة الساعة الواحدة من ساعات الجَدْي وكذلك من نقطة ساعتَيْن الى نقطة ساعتَيْن الى تمام الخمس الساعات التي عن جَنْبَيْ خطّ نصف النهار. وكذلك ايضًا تصِل بين نُقَط ساعات الجَدْي كلّها بعضها ببعض وبين نُقَط ساعات السَّرَطان بخُطوط مُتَعرِّضة في الرُّخامة تنتهي من كلّ الجهتَيْن من نقطة الساعة الواحدة الى السادسة المرسومة على خطّ نصف\Ln{15} النهار وليكُنْ مَوْضِع الظلّ مَجازًا معلومًا من الرُّخامة لا يُتجاوَز. ثمّ تُقيم في مَرْكَز الدائرة التي في الرخامة مُورِيًا من نُحاس او حَديد مُدَوَّرًا مَخْرُوطًا في الشِّهْر\PrNote{5}{204}{Vocales in cod.} محدود الرأْس وتجعَل ما يظهَر منه فوق سَطْح الرُّخامة اثنَيْ عَشَرَ جُزْءًا من اجزاء مِسْطَرتك التي اخَذْتَّ بها اقدار الظلّ وتقرِّر هذا المُورِيَ بالمِدْوار في نواحي الدائرة الى طَرَفه المحدَّد لتعلَم صِحّة قِيامه على المَرْكَز وتجعَل مَوْضِع الثَّقْب الذي تثقُبه للموري في موضع المركز نافذًا الى الجانب الآخر من الرُّخامة ليشتَدّ طَرَف الموري الذي\Ln{20} يدخُل في الثَّقْب من الجانب الآخر شِدًّا مُحْكَمًا لا يقلَق به ولا يزول معَه ثمّ تجعَل ناحية السَّعَة من الرُّخامة الناحية الشَّماليّة منها والناحية الضَّيِّقَة\PrNote{6}{204}{Cod. \AR{الصيفيه}} الناحية الجَنوبيّة فتقَع نقطة الشمال على خطّ نصف النهار \Ar{205}بما يَلي السعة ونقطة الجَنوب على خطّ نصف النهار بما يلي الناحية الضَّيِّقَة\PrNote{1}{205}{Cod. \AR{الصيفيه}} وتقَع نقطة المشرِق ونقطة المغرِب \Fo{f. 138v.}على مَوْضِعها من الخطّ الذي يُربِّع خطّ نصف النهار وهو خطّ ما بين المشرق والمغرب وتبتدئ بالساعات من ناحية المغرب في سَعَة الرخامة فتكتُب الساعة الأُولَى والثانية والثالثة تحت كلّ نُقْطة من نُقَط ساعات الجَدْي الى تَمام الحادية عشرة ولا يتهيَّأُ أن تعرِف بالرُّخامة اكثر ممّا بين ساعة ماضية من النهار الى تَمام إِحْدَى عشرة ساعة لٱمْتِداد الظِّلّ وطُوله في طَرَفَيِ النهار وإِنّه يَحْتاج الى آلة\Ln{5} عظيمة يقَع عليها سَطْح الظِّلّ. وإِن شِئْتَ أن تقسِم فيما بين الساعات أَنْصافًا وأَثْلاثًا واكثر واقلّ فتعلَّمْ سمت كلّ كَسْر يقع بين تلك الساعات وظِلّه فترسُمه على حَسَب ما تُريد فإِنّ ذلك غير مُتَعَذِّر. ﴿فإِذا فرَغْتَ من عَمَل الرُّخامة﴾ فاعمِدْ الى موضع ظاهر الأُفْق مُنْذُ ساعة من النهار الى تَمام إِحْدَى عشرة ساعة فأَدِرْ فيه دائرة وتعرِف فيها خطّ نصف النهار على الجهة المذكورة في صَدْر هذا الكتاب ثمّ اجعَل خطّ نصف النهار المرسوم في الرُّخامة على سَطْح خطّ نصف النهار الذي عرَفْتَه بالدائرة مُنْطَبِقًا عليه غَيْرَ\Ln{10} مائل ولا مُنْحَرِفٍ ليكون سَمْت الجَنوب من الرُّخامة وهو الناحية الضَّيِّقة\PrMark{1} مُوَاجِهًا للجَنوب من الخطّ على سَمْته فتصير لذلك الناحية الشَّماليّة الواسعة على سَمْت خطّ نصف النهار بما يَلي الشَّمال وليكُن سَطْح الرُّخامة الأَعْلَى مُوازيًا بسَطْح الأُفْق مَوْزونًا بالشَّاقول غيْرَ مائل الى جِهة من الجهات فمن مَوْقِع طَرَف ظِلّ المُورِي على خطوط الساعات يُعْلَم ما مضَى من النهار من الساعات الزمانيّة في كلّ بَلَد عَرْضه مثل العرض الذي عمِلْتَ عليه الرُّخامة. ﴿وقد يُمْكِن أن تقوِّم﴾ نَصْب الرُّخامة بجهة أُخْرَى\Ln{15} وذلك بأَنْ تعرِف الارتفاع الذي لا مَيْلَ لسَمْته على الجهة التي شرَحْتُ \Fo{f. 139r.}لك في صَدْر الكتاب ثمّ ترصُد الارتفاع حتّى اذا صار على قَدْر الارتفاع الذي عمِلْتَ ]عليه[\PrNote{2}{205}{Ex coniectura.} أدَرْتَ الرُّخامة حتّى يقَع ظِلّ المُورِي على خطّ ما بين المشرق والمغرب واذا استوى ذلك فقد استوى نَصْب الرخامة بَعْدَ أن يكون وَجْهُها مَوْزونًا غير مائل. فإِن شِئْتَ أن تعرِف ارتفاع ساعة او ساعتَيْن او ثلث فإِذا عرَفْتَه بالحِساب رصَدْت الظِلّ فإِذا صار على مثل ذلك الارتفاع الذي اردتّ أدَرْتَ الرُّخامة حتّى يقَع ظِلّ\Ln{20} الموري على خطّ الساعة التي عرَفْت الارتفاع فيها ويتهيّأُ ايضًا أن تعرِف سَمْت ذلك الارتفاع الذي تُريد فترصُد الارتفاع فإِذا صار مِثْل الارتفاع الذي عرَفْتَ سَمْته أدَرْتَ الرُّخامة حتَّى يقَع ظلّ الموري \Ar{206}على مِقْدار سمت ذلك الارتفاع من الدائرة المرسومة فإِن لم يبلُغ الظِّلُّ مُحيط الدائرة شدَدتَّ في أصْل الموري خيْطًا رقيقًا ومدَدْته على مقدار السمت من حَدّ المشرِق او المغرِب في الجهة التي يكون فيها وَقْتَ الرَّصْد ثمّ تُدير الرخامة حتّى يقع وسط ظلّ الموري على ذلك الخيْط فتستوي الرخامة ويقَع خَطّ الساعة السادسة مُوَازِنًا لخطّ نصف النهار على سمته إِن شاء اللّٰه. ﴿وإِن اردتَّ أن تعرِف سَمْت مَكَّةَ﴾ الذي هو سمت القِبْلة للصَّلاة من هذا الباب فتُخْرِج عليه خَطًّا من مَرْكَز الدائرة\Ln{5} فيكون ذلك الخطّ هو سمت القِبْلة في ذلك البَلَد فاعرِف عَرْض البَلَد الذي انت فيه وعَرْض مَكَّةَ واعرِف جِهة مكّة المحروسة من ذلك البلد في الشَّمال كان منها او في الجَنوب واعرف طول مَكّة وطول المدينة فانقُص اقلّهما من اكثرهما حتّى تعرِف مِقْدار ما بَيْنهما في الطول وأَيْنَ مَوْضِع مَكّة من تلك المدينة فيما يَلي المشرِق هو او فيما يلي المغرِب وذلك أنّه اذا كان طول مكّة اكثر من طول المدينة المرسوم في جداول عُروض المُدُن واطوالها فإِنّ مكّة شَرْقيّ المدينة وان كان اقلَّ فإِنّ مكّة\Ln{10} \Fo{f. 139v.}غَرْبيّ المدينة ثمّ ضَعْ طَرَف المِسْطَرة على عَدَد العرض الذي بينهما وٱبْدَأْ به من خطّ المشرِق الى الجهة التي فيها مكّة في العرض وكذلك من خطّ المغرب الى تلك الجهة في مُحيط الدائرة حتى يجوز حَرْف المِسْطَرة على مثل العرض الذي بينهما وخُطّ مع حَرْف المِسْطرة خَطًّا يَصِل بين العَلامة الشرقيّة والغربيّة وخُذْ ايضًا فَضْل ما بينهما في الطول فعُدّ مثله في مُحيط الدائرة من خطّ نصف النهار الى الناحية التي فيها مَكَّة في الطول ممّا يَلي الجَنوب من مُحيط الدائرة وعُدّ مثله ايضًا في مُحيطها الذي\Ln{15} يَلي الشمال وضَعْ حَرْف المِسْطرة على العَلامتَيْن وتخُطّ مع حرفها خطًّا مستقيمًا فحيْث تَقاطَع هذانِ الخطّانِ فهو موضِع مكّة في سمتها من ذلك البَلَد فضَعْ حرف المسطرة على مركز الدائرة وعلى موضِع التقاطُع وخُطّ عليه خَطًّا مستقيمًا تُنْفِذه في الرُّخامة الى ما يَلي مُحيط الدائرة الجَنوبيّ فذلك الخَطّ هو سَمْت القِبْلَة في ذلك البَلَد. ﴿وإِن اردتَّ أن تعلَم مِقْدار سمت القِبْلَة﴾ حِسابًا فخُذْ وَتَر ما بين البَلَدَيْن في الطول ووَتَر ما بينهما في العرض فاضرِب كلّ واحد منهما في نفسه واجمَعْهما وخُذْ جِذْر\Ln{20} ما اجتمع فما خرَج فهو قُطْر المُثلَّث الذي يُوتِّر الزاوية القائمة وهو بُعْد ما بين مركز الدائرة وموضِع التقاطُع الحادث من تقاطُع خَطَّيِ الطول والعرض في مُحيط الدائرة فاحفَظْه ثمّ عُدْ الى وَتَر ما بين البلدَيْن في العرض فاضرِبه في نصف القُطْر واقسِمه على قُطْر المثلَّثة فما بلَغ فقَوِّسْه فما بلَغَتِ القوْس فهو سَمْت مَكّة فعُدّ مثله في مُحيط الدائرة من نُقْطة سمت المشرِق او المغرِب بحَسَب موضع مَكَّة من \Ar{207}ذلك البَلَد في الطُّول الى ناحية مكّة التي هي فيها في العرض فحيْث بلَغ فتَعلَّمْ عليه عَلامة في مُحيط الدائرة وأَخْرِجْ خَطًّا مستقيمًا من مَرْكَز الدائرة الى تلك العَلامة فذلك الخطّ هو سَمْت مَكّة من ذلك البَلَد.\PrNote{1}{207}{Cod. addit \AR{وصورة الرخامه هو} (sic) \AR{مصور} (sic) \AR{في الوجه الاخر}}\FoOnly{f. 140r.} وعلى نحو قِسْمة هذَيْن الرُّبْعَيْن تقسِم الرُّبْعَيْن الباقِيَيْن\PrNote{2}{207}{Cod. \AR{الباقيه}} ان شاء اللّٰه

\ArFig{
}

قال تتَّخِذ رُخامة واسعة مُرَبَّعة مُسْتَطِيلة وترسُم على اطرافها \Over{ا} \Over{ب} \Over{ج} \Over{د} وتتَّخِذ في ثُلْثَيْ\Ln{20}\FoOnly{f. 140v.} عَرْضها ووَسَط طُولها مَرْكَزًا عليه عَلامة \Over{ه} وتُدير عليه دائرة وتُربِّعها بخَطَّيْن يتقاطَعَانِ على زَوَايا قائمة وتُنْفِذهما الى اطراف الرُّخامة وتجعَل الخطّ الواحد الأطْوَل الذي يمتَدّ في طول الرخامة خطّ ما بين \Ar{208}المشرِق والمغرِب والخطّ الأصْغَر الذي يمتَدّ في عرض الرخامة خطّ ما بين الشَّمال والجَنوب وترسُم عليه خطّ نصف النهار وترسُم على اطراف الخُطوط جِهات الأُفْق وتجعَل ابتداء السَّمْت في مُحيط الدائرة نُقْطَتَيِ المشرِق والمغرِب من الخطّ الاطْول فما كان منه جَنوبيًّا عدَدْناه الى جهة الشمال وما كان منه شَماليًّا عدَدْناه الى جهة الجنوب بَعْدَ أن نقسِم كلّ رُبْع من الدائرة بتسعين جُزْءًا بسَوَاد او بحَمْرة لِكَيْلا يُؤَثِّرَ في وَجْه الرُّخامة أَثَرًا باقِيًا وكذلك الدائرة ايضًا فأَمّا قُطْرَيِ الدائرة وهما الخطّانِ\Ln{5} المذكورانِ فإِنّا نخُطُّهما بحَفْر يبقَى أَثَره في سَطْح الرخامة ونرسُم على كلّ سَمْت من سُموت ساعات السَّرَطان عَلامة \Over{م} وعلى سمت كلّ ساعة من ساعات الجَدْي علامة \Over{ل} وعلى موضِع ظِلّ كلّ ساعة ما يُعْلَم به عَدَدُها ونبتدِئُ به من ناحية المغرب ونصِل بين النُّقَط في طول الرُّخامة وعرضها الخُطوط بين شَكْل الساعات وظِلّها فيها ونجعَل مَكَّةَ في ناحية المشرِق والجَنوب ونرسُم على القَوْس التي بينهما في العرض \Over{م ك} ونأْخُذ بقَدْرها من جانب المغرب ونُخْرِج على علامتَيْ \Over{ك}\PrNote{1}{208}{Cod. \AR{ك م}} خطًّا مُوازيًا لخطّ المشرِق\Ln{10} والمغرِب ونرسُم على قوْس ما بينهما\PrNote{2}{208}{Plura hoc loco in cod. et Platone desiderantur.} \Over{ن ض} وعلى موضِع تقاطُع الخطَّيْن \Over{لا} ونُخرِج\PrNote{3}{208}{Cod. addit \AR{على}} خطّ \Over{ه لا ع} وهو سَمْت مَكَّةَ ونجعَل طول المُورِي من علامة \Over{ه}\PrNote{4}{208}{Cod. \AR{ه س}} وهو خطّ \Over{ه س} الظاهر ونجعَله قائمًا على مَرْكَز \Over{ه} وذلك ما أرَدْنا \Fo{f. 141r.}أن نُبيِّن. وقد جعَلْنا جداول لسَمْت ساعات الجَدْي والسَّرَطان وظِلّها وارتفاعها حيْث يكون العرض \Over{لو} درجة. وامّا عَمَل الرُّخامة القائمة التي يُواجِه سَطْحُها القائم جِهة الجَنوب فإِنّه على هذا العَمَل في السَّمْت وإِنَّما تتغيَّر الأظْلال فقط على جهة ما وصَفْنا في معرِفة الظلّ القائم فإِذا\Ln{15} فرَغْتَ من الرخامة على اقدار الظلّ القائم ثمّ جعَلْتَ وَجْه الرخامة قائمًا على خطّ المشرق والمغرب صار وجه الرخامة نحو الجنوب معترِضًا فيما بين المشرق والمغرب وتكون ناحية السَّعَة الى ما يَلي الارض والناحية الضَّيِّقة الى ما يَلي العُلْو ومعلوم انّ الظلّ الاطْوَل في هذه الرُّخامة في رأْس السَّرَطان وأقْصَره في رأْس الجَدْي وليكُن المُورِي ايضًا اثنَيْ عشر جُزْءًا من اجزاء المِسْطَرة التي اليها قِياس الظلّ فمن مَوْقِع طَرَف الظلّ على خُطوط الساعات تعلَم كلّ ما يمضِي من النهار من الساعات الزمانيّة وقد تُعْرَف\Ln{20} الساعات بأَنْحاء كثيرة وآلات مختلفة وهاتانِ الآلَتانِ أَصحُّ ما عمِلْتُ به\PrNote{5}{208}{Cod. \AR{بها}} واسْلَمُه\PrNote{6}{208}{Vel \AR{أَسْهَله}; cod. \AR{اسلهه}. Totus hic locus apud Plat. deest.} في المعرِفة إِن شاء اللّٰه.

\ArHead{الباب السابع والخمسون}{57}{في خَتْم الكتاب وصَنْعة البَيْضَة واللِّبْنَة والعِضادة للرَّصَد.\Ln{5}\Ar{209}}{\86\047\86\104\86\050\86\047\86\050 \86\047\86\104\86\063\86\047\86\050\86\071 \86\110\86\047\86\104\86\056\86\105\86\063\86\110\86\106. \86\101\86\112 \86\056\86\116\86\052\86\122\86\105 \86\047\86\104\86\103\86\052\86\047\86\050 \86\110\86\065\86\116\86\106\86\122\86\071\86\051 \86\047\86\104\86\050\86\116\86\112\86\122\86\066\86\116\86\051 \86\110\86\047\86\104\86\104\86\120\86\121\86\050\86\122\86\106\86\116\86\051 \86\110\86\047\86\104\86\071\86\120\86\066\86\047\86\057\86\051 \86\104\86\104\86\061\86\116\86\121\86\065\86\116\86\057.}{\AR{الباب} 57}

قال أمّا ما ذكَرْنا ورسَمْنا في كتابنا من علَل الأشْياء ومَخارِج أُصول الحِساب الجاري على طريق البُرْهان الهَنْدَسيّ فهو على حالة لا تتغيَّر ولا يعترِض فيه الشّكّ في حال من الأحْوال في سائر الدُّهور وأمّا ما كان الوُقوف عليه بالقِياسات والأرْصاد والمِحَن والاعتِبارات فقد يُمْكِن أَن يُسْتَدْرَك فيه الزيادة والنُّقْصان فما كان منه من قِبَل الوُقوف على حقيقة الشيء بعَيْنها والتقصير عن ذلك فإِنّه اذا قُسِم على الزمان الطويل قَلَّ ذلك الذي يعرِض فيه وإِن كان محسوسًا وما قُسِم على زمان قصير كثُر وإِن\Ln{10} كان قليلًا وامّا ما وقَع الخَطَأُ فيه من قِبَل الآلة في قِسْمتها \Fo{f. 141v.}ونَصْبها وتَقْويمها فإِنّه إِن ٱمْتُحِنَ بتلك الآلة بعَيْنها وهي\PrNote{1}{209}{Cod. \AR{وهو}} على الحالة الأُولَى كان الخطأ واحدًا في الوَقْتَيْن وان كان الخَطَأ من قِبَل القِسْمة فقط قد يُمْكِن أن يُصَحَّح نَصْبُها وتقويمها إِن يُغَيَّر ويبقَى الخطأُ بحاله من قِبَل القِسْمة فإِذا رُصِدَ بغيرها ظهَر الاختلاف. وقد يُمْكِن أن تتغير على طُول الزمان عن حال ما هي عليه في الاتِّساع والانْضِمام والاعْوِجاج وما شاكَلَه في ذلك فإِنّ الذي يقَع من قِبَل ذلك من الخَطَأ يتهيّأُ أن يَزيد وينقُص بحَسَب\Ln{15} القِلّة والكَثْرة فإِذا قِيسَ بعد ذلك بقياس صحيح لا شَكَّ فيه فلا بُدَّ أن يجتمع فيه من بَعْد في مثل تلك المُدّة التي بين الوَقْتَيْن مثل ذلك الخَطَأ الأوّل إِن كان جاريًا على رَسْم واحد لا يتغيَّر عنه وإِنّما تصِحّ الأشياء التي هذه سبيلها اذا كان القياس بآلتَيْن مُتْقَنَتَيْن في سائر أُمورهما او بآلة واحدة صحيحة لم تتغيَّر عن الحالة الأُولَى في شيء من الاشياء وإِنّ\PrNote{2}{209}{Cod. \AR{ولان}} الذي يكون فيها من تقصير الانسان في طَبيعته عن بُلُوغ حَقائق الاشياء في الأفْعال كما يبلُغها في القُوّة يكون\PrNote{3}{209}{Cod. \AR{ويكون}} يسيرًا غير محسوس عند الاجتهاد\Ln{20} والتحرُّز ولا سِيَّما في المُدَد الطِّوَال وقد يُعِين الطَّبْع وتُسْعِد الهِمّة وصِدْق النَّظَر واعْمال الفِكْر والصَّبْر على الاشياء وإِن عسَر إِدْراكها وقد يَعُوق عن كثير من ذلك قِلّة الصّبْر ومَحَبَّة الفَخْر والحِظْوَة عند مُلُوك \Ar{210}الناس بإِدراك ما لا يُمْكِن ادراكه على الحقيقة في سُرْعة او ادراك ما ليْس في طَبِيعَته أن يُدْرِكه احد. واذ قد انتهَيْنا في هذا الكتاب الى هذا الموضِع فوصَفْنا الآلة التي هَيْئَتها على هَيْئة الفلك وتُسَمَّى البَيْضَةَ والآلَتَيْن الموصوفتَيْن للرَّصَد إِن شاء اللّٰه. \Fo{f. 142r.}﴿صَنْعَة الآلَة التي على هَيْئَة الفلك المرسوم عليها كواكب الأَثْير وتُدْعَى البَيْضة. قال نتَّخِذ كُرة من نُحاس مُحْكَمة الاستدارة\PrNote{1}{210}{Cod. \AR{الاستداه}} صحيحة من كلّ جهة سَلِسَة السَّطْح مخروطة في الشِّهْر\PrNote{2}{210}{Vocalis in cod.} بأَيّ عِظْم شِئْتَ ونتعلَّم فيها قُطْبَيْن مُتقابِلَين على قطرها ونقسِم ما\Ln{5} بين القطبَيْن على ظَهْر الكُرة بنِصْفَيْن ونُدير على احدهما دائرة تقطَع الكُرة بنصفيْن ونقسِمْها ارباعًا متساوية وننقُط على كلّ رُبْع نقطة ونتَّخِذ احدى النُّقَط مَرْكَزًا ونُدير عليه دائرة بقَدْر الدائرة الأُولَى تجوز على قُطبَيِ الكُرة الاوّلَيْن وتقطَع الدائرة الأُولَى بنِصْفَيْن مُتقابِلَيْن ونقسِم احد ارباع الدائرة الأُولَى بتسعين ونأْخُذ منه بقَدْر المَيْل كلّه وهو ثلثة وعشرون جُزْءًا وخمس وثلثون دقيقة ونأْخُذ بالمِدْوار مثل عَدَد الاجزاء من اجزاء الرُّبْع ونضَع احد طَرَفَيْه على احد القُطْبَيْن ونُدير الطَّرَف الآخر الى\Ln{10} الدائرة الثانية التي قُطْبها احدى النُّقَط فنتعلَّم عليه نُقْطة وكذلك نفعَل بالقُطْب الآخر ونجعَل طَرَف المِدْوار الى خِلاف الجِهة الأُولَى لتُقابِل إِحْدَى هاتَيْن النقطتَيْن الأُخْرَى على قُطْر الدائرة ايضًا ونتَّخِذ إِحْداهما قطبًا ونُدير عليها دائرة في منتصَف هاتَين النقطتَيْن فنكون قد خطَطْنا دائرتَيْن تتقاطَعانِ على نقطتَيْن مُتَقابِلتَيْن ونجعَل إِحْدَى الدائرتَيْن دائرة\PrNote{3}{210}{Cod. \AR{دايرتى}} مُعَدِّل النهار والأُخْرَى دائرة فلك البروج ومعلوم انّ دائرة فلك البروج يقَع قُطْبها تحت قطب مُعدِّل النهار الى ناحية الشَّمال وتكون الدائرة التي تجوز على\Ln{15} الاقطاب دائرة السَّرَطان والجَدْي والنقطة التي من دائرة فلك البروج فوْق مُعدِّل النهار هي نُقْطة رأْس السَّرَطان والنقطة التي تحت فلك معدّل النهار هي نقطة رأْس الجَدْي والنقطتانِ اللّتانِ تتقاطَع عليهما دائرة فلك البروج ودائرة معدّل النهار إِحْداهما نقطة رأْس الحَمَل \Fo{f. 142v.}والأُخْرَى نقطة رأْس المِيزَان ونرسُم البروج على تَوَاليها ونجعَل كلّ رُبْع ثلثة ابراج بقِسْمة مستوية كلّ بُرْج بستّة ابيات في كلّ بيت خمسة اجزاء ونرسُم على الابيات جُمَل العَدَد بحِساب الجُمَّل الى تمام ثلثين جُزْءًا ونُتِمّ قِسْمة دائرة\Ln{20} مُعدِّل النهار بثلثمائة وستّين جُزْءًا تقَع فيها اثنان وسبعون بَيْتًا ونرسُم في كلّ بيْت عَدَده بحُروف الجُمَّل الى تمام ثلثمائة وستّين جزءًا ونجعَل اوّل الرَّسْم من النقطة التي تقطَع رأْس الحَمَل ليكون تمام \Ar{211}الثلثمائة والستّين عند اوّل هذه النقطة ايضًا وهي آخِر البُرْج الثاني عشر منه ونرسُم مواضع الكواكب الثابتة التي في الصُّوَر كلّها او ما شِئْنا منها على نحو ما أَصِف نأْخُذ من دائرة مُعدِّل النهار بالمِدْوار بقَدْر عرض الكوكب ثمّ نضَع احد طَرَفَيِ المِدْوار على الجزء الذي فيه الكوكب ونُدير الطَّرَف الآخر الى جهة العرض فنخُطّ خطًّا خَفِيًّا غير باقي الأَثَر في الكُرة ثمّ نتَّخِذ مِدْوارًا آخر نفرِج بين رَأْسَيْه\PrNote{1}{211}{Cod. \AR{راسه}} بقَدْر رُبْع الدائرة التي تدور على الكُرة ونضَع احد طَرَفيه على تربيع جُزْء الكوكب من دائرة البروج\Ln{5} وذلك على بُعْد تسعين جزءًا عن درجة الكوكب فيقَع الطَّرَف الآخر ضَرورةً على الجزء الذي فيه الكوكب ثمّ نُديره الى جهة الخطّ الذي خطَطْنا بالمِدْوار الآخر للعَرْض فحيْث تقاطَعَ الخَطَّانِ فهو مَرْكَز الكوكب فنرسُمه هُنالِك الى أن نفرُغ من جميع ما نُريده منها على هذا العَمَل بحَسَب مَوْضِع كلّ واحد منها في الطول والعرض بَعْدَ أن نكون قد أَجَزْنا على كلّ بُرْج دائرةً تدور عليه وعلى قُطْبَيْ فلك البُروج إِن شِئْنا ليكون أبْيَن لقُطوع البروج فتكون اثنتا عشرة دائرة على ظَهْر الكُرة تجوز على قطبَيْ فلك\Ln{10} البروج وتفصِل بين البروج ثمّ تتَّخِذ\PrNote{2}{211}{Mutationem personae ut in cod. servavi.} حَلْقة من نُحاس قائمة السُّطوح صحيحة الاستدارة والحُروف يكون سَمْكها بقَدْر عرض الإِبْهام وثَخَنُها مقدار ما \Fo{f. 143r.}تحتاج الى قُوّته لِكَيْلا تضطرِب وتتَّخِذ مثلها ايضًا حَلْقة أُخْرَى على هذا الرَّسْم تضرِب باطِنَها بمِدْوار باطِن تلك وظاهِرها بمدْوار ظاهِرها وتبرُدها حتَّى تستوي من كلّ جهة وتصِحّ استدارتها وتجعَل سَعَة كل واحدة من هاتَيْن الحَلْقَتَيْن مِقْدار قُطْر الكُرة ليكون دَوْر الكُرة في داخل هاتين الحلقتَيْن مقدار قطر الكُرة غاصًّا فيها وتتَّخِذ حلقتَيْن أُخْرَيَيْن\PrNote{3}{211}{Cod. \AR{اخراتين}}\Ln{15} تجعَل سَمْك إِحْدَاهما ثُلْث سَمْك إِحْدَى الحلقتَيْن والأُخْرَى مثل ثُلْثَيِ السَّمْك لِكَيْ اذا وقَعَتْ احدى الحلقتَيْن الصُّغْرَى منها في الكُبْرَى كانَتا مثل حَلْقة واحدة من الحلقتَيْن وذلك أن تضرِب باطن الصُّغْرَى بمدْوار باطِن الحلقتيْن وظاهرها كما ينبغي وتضرِب باطن الكُبْرَى بمدوار ظاهر الصُّغْرَى وظاهرها بمدوار ظاهر الحَلْقَتَيْن وتتَّخِذ ايضًا حلقة أُخْرَى خامسة تضرِب باطنها بمِدْوار ظاهر الحَلَق العِظام التي ذكَرْنا آنِفًا وظاهرها كما ينبغي ليكون مَدَار هذه الحَلَق في باطن هذه الحلقة غاصًّا فيها من غير\Ln{20} قَلَق في احدى هذه الحَلَق ولا اضطراب وتكون مستوية السُّطوح ثمّ تتَّخِذ إِحْدَى الحلْقتَيْن الأوّلتَيْن حلقة الأُفْق وتقسِمها وسائر الحَلَق الباقية ارباعًا متساوية وتقسِم كلّ رُبْع بثمانية عشر بيتًا وكلّ بَيْت \Ar{212}منها خمسة اجزاء ليقَع في كلّ رُبْع تسعون جُزْءًا وتكتُب في البُيوت بحُروف الجُمَّل ما وجَب لها وتتّخِذ ابتداء العِدَّة من احد الارباع الى تمام التسعين من الجانِبَيْن وكذلك تقسِم الرُّبع الذي يُقابِله وتكتُبه بحُروف الجُمَّل ايضًا لتُلْقِيَ التسعين في اربعة مواضع من الحلقة في موْضِعَيْن منها ثابتَيْن\PrNote{1}{212}{Cod. \AR{ثلثين}} عند نِهاية كلّ رُبْع وتكتُب على احد الموضعيْن الذي تلتقي فيه التسعون نقطة الشمال وعلى الموضع الذي يُقابِله نقطة الجَنوب وتفرِض في الحَلْقة الصُّغْرَى عَلامة \Fo{f. 143v.}على احد ارباعها وتجعَله قُطْب الشَّمال والذي يُقابِله\Ln{5} على نِصْف الحلقة قطب الجَنوب وتثقُب هذه الحلقة على هذيْن الموْضِعَيْن المتقابلَيْن ثَقْبًا في وَسَط عَرْضها وسَمْكها وكذلك تثقُب قُطْبَيْ فلك مُعَدِّل النهار في الكرة وتُثْبِت الكُرة في هذه الحلقة الصُّغْرَى في هذيْن الموضعيْن ونسمِرها\PrNote{2}{212}{In sequentibus cod. rursus prima persona pluralis utitur.} بمِسْمارَيْن مبرودَيْن مع ظاهر الحلقة ليكون مَدار الكُرة على قطبَيْ معدِّل النهار وهما هاذانِ القطبانِ ثمّ نركِّب عليه الحلقة التي تكون هذه في باطنها بَعْدَ أن نقسِمها بثلثمائة وستّين جُزْءًا واثنين وسَبْعين بَيْتًا ونكتُب عليها بحروف الجُمَّل كما كتَبْنا قَبْلُ إِلّا أنّ الكِتابة\Ln{10} التي تقَع في البُيوت تكون نافذة الى طَرَف الحلقة والتي تقع في دائرة الأُفْق تكون الى مقدار ثُلْثَيْها ونجعَل الكتاب على ذلك الرَّسْم المتقدِّم لتلتقي التسعون في موضعَيْن متقابِلَيْن في كلّ موْضِع مرَّتَيْن ثمّ نحيِّز من الموضِع الذي ٱبْتُدِئَ منه بالعَدَد الى ما يَلي اسْفَل الحَلْقة حِيزًا غائصًا في هذه الحَلْقة الى مِقْدار نِصْف سَمْكها ونجعَل مِقْدار الفَرْض بقَدْر غِلْظ حلقة الأُفْق ويكون هذا الفرض من ظاهر هذه الحلقة وكذلك نفرِض في الموضع الذي يُقابِله مثل هذا الفرض ايضًا ثمّ نفرِض في حلقة الافق\Ln{15} في باطنها فرضًا بمقدار سَمْك الفرض الذي في الحلقة الأُخْرَى ومقدار سمك الحلقة الصُّغْرَى ونجعَل الفرض عن جَنْبَيْ خطّ الشَّمال والجَنوب باستواء بقَدْر غِلْظ الحلقة التي فرَضْنا فيها الفرض الأوّل ثمّ نركِّب إِحْدَى الحلقتَيْن في الأُخْرَى على الكُرة فيقَع سَطْح دائرة الافق قاطعًا لنصف الكرة الاعْلَى وغِلْظ الحلقة الى ما يَلي النصف الأسْفَل وتخلُص لنا من كلّ جانب من سَطْح حَلْقة الأُفْق الى رأْس القُبَّة\PrNote{3}{212}{Cod. \AR{القنه}} تسعون جُزْءًا ثمّ نحُزَّ \Fo{f. 144r.}ظاهر حَلْقة الأُفْق عن جَنْبَي خطّ المشرِق والمغرِب حَزَّيْن\PrNote{4}{212}{Cod. \AR{جزوين}} مستوِيَيْن\Ln{20} مُتَقابِلَيْن بقدر نصف سَمْكها ونفرِض في باطن الحلقة الأُخْرَى الباقية من الحَلَق على جَنْبَي الرُّبْعَيْن المُتَقابِلَيْن منها فرْضًا بقَدْر فرض الحلقة الأُخْرَى ونركِّبها على حلقة الأُفْق بَعْدَ أن نكون فرَضْنا ايضًا في \Ar{213}ظاهر حلقة وَسَط السَّماء عن جَنْبَي خطّ القُبّة ووَتَد الارض المُقابل للقُبّة فرضًا بقدر نصف سمك الحلقة العُلْيا وفرَضْنا في هذه الحلقة من باطنها فرضًا عن جنبَيِ الرُّبْعَيْن الباقِيَيْن بقدر ذلك الفرض وبقدر سمك الحلقة الصُّغْرَى التي فيها القُطْبانِ فإِذا فعَلْنا ذلك فقد صارت الحلقة القائمة على حلقة الافق القاطعة بين الشَّمال والجَنوب حلقة وسط السماء ومَوْضِع خطّ نِصْف السماء في نصف غِلْظها وصارت الحلقة الأُخْرَى القاطعة فيما بين المشرِق والمغرِب تحُدّ ما بين الشمال والجنوب من الكُرة وموضع خطّ المشرق والمغرب\Ln{5} في وسط غِلْظها ثمّ تقسِم ارباع الحلقة العُظْمَى التي تدور فيها هذه الحَلَق بتسعين جُزْءًا وثمانية عشر بَيْتًا ونُثْبِت في كلّ بيْت عَدَده بحروف الجُمَّل الى تمام التسعين كما فعَلْنا آنِفًا ونثقُب في وسط غِلْظ هذه الحلقة ثَقْبًا نافذًا عن جَنْبَيْ خطّ الرُّبْع الذي ابتدأْنا منه بالقِسْمَة ونفرِض فوقه فَرْضًا في أَعْلَى الحلقة عن جنبي الخطّ بقدر رُبْع الحلقة ونعمَل قِطْعة من نُحاس مُرَبَّعة بقدر غِلْظ الحلقة وعرض الفرض ونحُزّ في وَسَطها خطًّا مستقيمًا يقطَعها بنصفيْن مُسْتَوِيَيْن ونبرُد عن جَنْبَيْ هذا الخطّ بالمِبْرَد وندُقّه الى\Ln{10} أسْفَل القِطْعة بَرْدًا مستديرًا ونجعَل طَرَفه الاسفل حادًّا شَبيهًا بالمِسْمار ونجعَل طُوله بمقدار ما يدخُل في طرف الحلقة ويُماسّ طَرَفه الاسفل المحدَّد وَجْه الكُرَة ونفرِض من تربيعه الباقي في الفَرْض بقَدْر سَمْك الفرض \Fo{f. 144v.}ويكون ما يظهَر منه فوق الحلقة بمقدار الإِبْهام او كما يحسُن ليكون هذا الظاهر مُورِيًا للشِعاع والارتفاع ومَتَى شِئْنا اثبتْناه في مَوْضِعه ثمّ نركِّب هذه الحلقة في مِلْزَمَيْن يُشْبِهانِ قُطْب ذات الصَّفائح ويكون لها طَرَفانِ مُحدَّدانِ نثقُب لهما ثَقْبًا في وَسَط غِلْظ حلقة وَسَط السماء ووسط غِلْظ حلقة ما\Ln{15} بين المشرق والمغرب وتكون الحلقة تجري في حُجْرَتَيْ هٰذَيْن القُطْبَيْن بمَنْزِلة الفَرَس الذي في قُطْب ذات الصَّفائح الى نحو الشَّمال والجَنوب ونجعَل الأَعْلَى منها عُرْوَة وحلْقة لتعلَق الكُرة بها كما تعلَق ذات الصَّفائح ونحتال في أن نشُدّ طَرَفَيِ القطبَيْن لنُثْبِت الحلقة في مَوْضِعها وتدور بدَوْر القطبيْن الى جهة المشرق والمغرب ونحتال لها بأن نفرِض في الحلقة العُظْمَى فرضًا بقَدْر طول طَرَف القُطب الذي يدخُل في الثَّقْب حتَّى اذا استوى في موضعه شدَدْناه بقِطْعة نُحاس تملَأُه فلا يزول عن موضعه إِن شاء اللّٰه.\Ln{20} ﴿فإِذا أرَدْنا أن نأْخُذ الارتفاع﴾ في ايّ بَلَد شِئْنا رفَعْنا قُطْب مُعَدِّل النهار الشَّماليَّ المرسوم في الحَلْقة الصُّغْرَى عن الأُفْق الشماليّ بقدر عرض البلد واثْبَتْناه على حالته ثمّ ركَّبْنا مُورِي الشِّعاع والارتفاع في مَوْضِعه وعلَّقنا الكُرة بأَيْدِينا كما تُعَلَّق ذات الصفائح بعِلاقتها ووجَّهْنا الموري نحو الشمس في الرُّبْع الذي هي فيه من الأُفْق وأدَرْنا الحَلْقة نحو الشَّمال والجَنوب حتّى يُظِلّ الموري نفسَه ولا يكون ذلك \Ar{214}إِلّا حِينَ يُسامِت الشمس ثمّ نعرِف جُزْء الشمس الذي هي فيه من البروج ونُدير ذلك الجزء الى الرُّبْع الذي فيه الشمس ونُقِرّ الحلقة على حالها فما ارتفع عن دائرة الأُفْق من اجزاء الرُّبْع \Fo{f. 145r.}فهو مقدار الارتفاع فإِذا حرَّكْنا الحلقة نَحْوَ جُزْء الشمس لم نزَلْ نُحرِّكه ونحرّك جزء الشمس حتّى يقَع طَرَف المُورِي المحدّد الذي يماسّ الكُرة على جزء الشمس المرسوم في خطّ فلك البُروج ولَنْ يتهيَّأُ أن يقَع ذلك كما وصَفْنا إِلّا في الموضع الذي تكون فيه الشمس في ذلك الوَقْت من الفلك بحَسَب ارتفاعها عن الافْق\Ln{5} فإِذا وقَع لنا كذلك فقد قام لنا الفلك على هَيْئَته في ذلك الوقت وما قطَعَتْ حَلْقة الأُفْق من فلك البروج من ناحية المشرِق فهو الجزء الطالع في ذلك الوقت وما قطَعَتْ منه في جزء المغرِب فهو الجزء الغارب وما قطَع وَسَط غِلْظ حَلْقة وَسَط السماء من فلك البروج فهو الجزء الذي في وسط السماء وكذلك وَتَد الارض في قُبالته. فإِذا أَرَدْنا\PrNote{1}{214}{Pro hac voce in cod. spatium vacuum.} أن نعلَم ما مضَى من النهار من ساعة نظَرْنا الى ما قطَعَتْ حَلْقة الافق من فلك مُعَدِّل النهار من حين يطلُع جزء الشمس في الكُرة الى ان يطلُع ذلك الجزء\Ln{10} الطالع في ذلك الوقت فهو ما دار من الفلك مُنْذُ طُلوع الشمس الى ساعة القياس وفي كلّ خمس عشرة درجة منه ساعة مُسْتَوِيَة واذا قُسِم على ازمان ساعات جزء الشمس دَلَّ على الساعات الزمانيّة وكلَّما رفَعْنا القُطْب تَبَيَّنَ لنا دَوْر البروج وزيادات النهار الى ان نرفَعه تسعين جُزْءًا وتتبيَّن مَطالِع البروج في كلّ بَلَد على الرَّسْم وغير ذلك من الأشْياء. وينبغي أن نكتُب على حلقة الافق في الثُّلْث\PrNote{2}{214}{Videtur error pro \AR{الرُّبْع}} الباقي منها الى ما يَلي الشَّمال المشارق الصَّيْفِيَّة والى ما يلي الجَنوب من خط المشرِق المشارق الشِّتَوِيَّة\Ln{15} وكذلك من خطّ المغرِب الى ما يلي الشمال المغارب الصيْفيّة والى ما يلي الجنوب المغارب الشِّتَوِيَّة لنكون قد بيَّنَّا جميع ما يُحتاج اليه من سَمْت \Fo{f. 145v.}المطالع والمغارب. واذا وجَّهْنا جزء الشمس والمُورِي على حالته عليه يُحاذِي\PrNote{3}{214}{Cod. \AR{تحاذى}} الشمس فقد صارت حَلْقة وَسَط السماء تُحاذِي خَطّ نِصْف النهار.

وهذه صُورة اللّبْنَة التي للرَّصَد حتّى يقَع القَوْل عليها

\ArFig{\begin{tikzpicture}[scale=0.9769]\draw[line width=0.96pt] (7.35pt,232.10pt) -- (220.37pt,232.22pt);
\draw[line width=0.96pt] (220.37pt,232.22pt) -- (220.43pt,20.55pt);
\draw[line width=1.20pt] (7.25pt,20.78pt) -- (220.43pt,20.55pt);
\draw[line width=1.20pt] (7.35pt,232.10pt) -- (7.25pt,20.78pt);
\draw[line width=1.02pt] (220.37pt,232.45pt) -- (90.08pt,103.15pt);
\draw[line width=0.80pt] (33.83pt,215.95pt) -- (16.75pt,214.39pt);
\draw[line width=0.80pt] (35.93pt,200.06pt) -- (19.09pt,197.05pt);
\draw[line width=0.80pt] (39.49pt,183.99pt) -- (23.02pt,179.53pt);
\draw[line width=0.80pt] (44.38pt,168.48pt) -- (28.40pt,162.62pt);
\draw[line width=0.80pt] (50.66pt,153.33pt) -- (35.28pt,146.12pt);
\draw[line width=0.80pt] (58.16pt,138.93pt) -- (43.48pt,130.43pt);
\draw[line width=0.80pt] (66.81pt,125.34pt) -- (52.93pt,115.62pt);
\draw[line width=0.80pt] (76.70pt,112.42pt) -- (63.73pt,101.54pt);
\draw[line width=0.80pt] (87.51pt,100.56pt) -- (75.52pt,88.63pt);
\draw[line width=0.80pt] (99.70pt,89.34pt) -- (88.82pt,76.40pt);
\draw[line width=0.80pt] (112.86pt,79.22pt) -- (103.16pt,65.37pt);
\draw[line width=0.80pt] (126.73pt,70.39pt) -- (118.28pt,55.73pt);
\draw[line width=0.80pt] (141.14pt,62.89pt) -- (133.98pt,47.55pt);
\draw[line width=0.80pt] (156.15pt,56.68pt) -- (150.33pt,40.75pt);
\draw[line width=0.80pt] (171.95pt,51.70pt) -- (167.55pt,35.30pt);
\draw[line width=0.80pt] (187.90pt,48.18pt) -- (184.95pt,31.43pt);
\draw[line width=0.80pt] (203.94pt,46.08pt) -- (202.43pt,29.10pt);
\draw[line width=0.70pt] (15.95pt,228.26pt) -- (11.76pt,228.16pt);
\draw[line width=0.70pt] (16.06pt,224.72pt) -- (11.88pt,224.55pt);
\draw[line width=0.70pt] (16.26pt,220.87pt) -- (12.09pt,220.62pt);
\draw[line width=0.70pt] (16.48pt,217.52pt) -- (12.33pt,217.21pt);
\draw[line width=0.70pt] (16.75pt,214.39pt) -- (12.60pt,214.01pt);
\draw[line width=0.70pt] (17.07pt,211.12pt) -- (12.94pt,210.68pt);
\draw[line width=0.70pt] (17.52pt,207.29pt) -- (13.41pt,206.77pt);
\draw[line width=0.70pt] (18.02pt,203.64pt) -- (13.92pt,203.05pt);
\draw[line width=0.70pt] (18.56pt,200.15pt) -- (14.48pt,199.49pt);
\draw[line width=0.70pt] (19.10pt,196.98pt) -- (15.03pt,196.26pt);
\draw[line width=0.70pt] (19.73pt,193.61pt) -- (15.69pt,192.82pt);
\draw[line width=0.70pt] (20.51pt,189.84pt) -- (16.49pt,188.97pt);
\draw[line width=0.70pt] (21.35pt,186.14pt) -- (17.35pt,185.20pt);
\draw[line width=0.70pt] (22.18pt,182.74pt) -- (18.20pt,181.74pt);
\draw[line width=0.70pt] (23.03pt,179.50pt) -- (19.07pt,178.43pt);
\draw[line width=0.70pt] (24.01pt,175.99pt) -- (20.09pt,174.85pt);
\draw[line width=0.70pt] (24.88pt,173.08pt) -- (20.98pt,171.89pt);
\draw[line width=0.70pt] (26.08pt,169.30pt) -- (22.20pt,168.04pt);
\draw[line width=0.70pt] (27.21pt,165.95pt) -- (23.36pt,164.62pt);
\draw[line width=0.70pt] (28.43pt,162.52pt) -- (24.62pt,161.12pt);
\draw[line width=0.70pt] (29.65pt,159.28pt) -- (25.87pt,157.82pt);
\draw[line width=0.70pt] (30.88pt,156.19pt) -- (27.12pt,154.67pt);
\draw[line width=0.70pt] (32.33pt,152.70pt) -- (28.61pt,151.11pt);
\draw[line width=0.70pt] (33.82pt,149.30pt) -- (30.13pt,147.65pt);
\draw[line width=0.70pt] (35.31pt,146.05pt) -- (31.66pt,144.34pt);
\draw[line width=0.70pt] (36.87pt,142.80pt) -- (33.25pt,141.03pt);
\draw[line width=0.70pt] (38.28pt,139.99pt) -- (34.69pt,138.16pt);
\draw[line width=0.70pt] (39.93pt,136.83pt) -- (36.38pt,134.94pt);
\draw[line width=0.70pt] (41.62pt,133.72pt) -- (38.11pt,131.77pt);
\draw[line width=0.70pt] (43.48pt,130.43pt) -- (40.01pt,128.42pt);
\draw[line width=0.70pt] (45.15pt,127.60pt) -- (41.72pt,125.54pt);
\draw[line width=0.70pt] (46.89pt,124.77pt) -- (43.49pt,122.65pt);
\draw[line width=0.70pt] (48.72pt,121.87pt) -- (45.37pt,119.70pt);
\draw[line width=0.70pt] (50.81pt,118.71pt) -- (47.50pt,116.49pt);
\draw[line width=0.70pt] (52.93pt,115.62pt) -- (49.67pt,113.34pt);
\draw[line width=0.70pt] (54.84pt,112.95pt) -- (51.61pt,110.61pt);
\draw[line width=0.70pt] (56.87pt,110.19pt) -- (53.69pt,107.80pt);
\draw[line width=0.70pt] (59.30pt,107.01pt) -- (56.17pt,104.57pt);
\draw[line width=0.70pt] (61.37pt,104.41pt) -- (58.28pt,101.92pt);
\draw[line width=0.70pt] (63.73pt,101.54pt) -- (60.69pt,99.00pt);
\draw[line width=0.70pt] (65.93pt,98.96pt) -- (62.94pt,96.37pt);
\draw[line width=0.70pt] (68.48pt,96.07pt) -- (65.54pt,93.43pt);
\draw[line width=0.70pt] (70.77pt,93.57pt) -- (67.88pt,90.88pt);
\draw[line width=0.70pt] (73.17pt,91.03pt) -- (70.33pt,88.29pt);
\draw[line width=0.70pt] (75.47pt,88.68pt) -- (72.68pt,85.90pt);
\draw[line width=0.70pt] (78.17pt,86.02pt) -- (75.43pt,83.19pt);
\draw[line width=0.70pt] (80.60pt,83.70pt) -- (77.91pt,80.84pt);
\draw[line width=0.70pt] (83.38pt,81.14pt) -- (80.75pt,78.23pt);
\draw[line width=0.70pt] (86.08pt,78.75pt) -- (83.50pt,75.79pt);
\draw[line width=0.70pt] (88.82pt,76.40pt) -- (86.29pt,73.40pt);
\draw[line width=0.70pt] (91.54pt,74.15pt) -- (89.07pt,71.10pt);
\draw[line width=0.70pt] (94.27pt,71.96pt) -- (91.86pt,68.88pt);
\draw[line width=0.70pt] (97.42pt,69.55pt) -- (95.06pt,66.42pt);
\draw[line width=0.70pt] (100.26pt,67.44pt) -- (97.96pt,64.28pt);
\draw[line width=0.70pt] (103.19pt,65.35pt) -- (100.95pt,62.15pt);
\draw[line width=0.70pt] (106.02pt,63.40pt) -- (103.83pt,60.17pt);
\draw[line width=0.70pt] (109.05pt,61.39pt) -- (106.93pt,58.12pt);
\draw[line width=0.70pt] (112.21pt,59.38pt) -- (110.15pt,56.07pt);
\draw[line width=0.70pt] (115.14pt,57.58pt) -- (113.13pt,54.24pt);
\draw[line width=0.70pt] (118.34pt,55.70pt) -- (116.39pt,52.32pt);
\draw[line width=0.70pt] (120.95pt,54.22pt) -- (119.05pt,50.82pt);
\draw[line width=0.70pt] (124.33pt,52.37pt) -- (122.50pt,48.94pt);
\draw[line width=0.70pt] (127.78pt,50.57pt) -- (126.02pt,47.11pt);
\draw[line width=0.70pt] (131.01pt,48.96pt) -- (129.31pt,45.47pt);
\draw[line width=0.70pt] (134.04pt,47.52pt) -- (132.40pt,44.00pt);
\draw[line width=0.70pt] (137.13pt,46.11pt) -- (135.55pt,42.56pt);
\draw[line width=0.70pt] (140.37pt,44.69pt) -- (138.85pt,41.12pt);
\draw[line width=0.70pt] (143.86pt,43.24pt) -- (142.41pt,39.64pt);
\draw[line width=0.70pt] (147.02pt,42.00pt) -- (145.63pt,38.37pt);
\draw[line width=0.70pt] (150.33pt,40.75pt) -- (149.00pt,37.11pt);
\draw[line width=0.70pt] (153.42pt,39.65pt) -- (152.15pt,35.98pt);
\draw[line width=0.70pt] (156.74pt,38.53pt) -- (155.53pt,34.84pt);
\draw[line width=0.70pt] (160.62pt,37.29pt) -- (159.49pt,33.58pt);
\draw[line width=0.70pt] (164.15pt,36.25pt) -- (163.08pt,32.52pt);
\draw[line width=0.70pt] (167.55pt,35.30pt) -- (166.55pt,31.55pt);
\draw[line width=0.70pt] (170.49pt,34.53pt) -- (169.54pt,30.77pt);
\draw[line width=0.70pt] (174.10pt,33.65pt) -- (173.22pt,29.88pt);
\draw[line width=0.70pt] (177.87pt,32.81pt) -- (177.06pt,29.02pt);
\draw[line width=0.70pt] (181.26pt,32.12pt) -- (180.52pt,28.31pt);
\draw[line width=0.70pt] (184.95pt,31.43pt) -- (184.27pt,27.61pt);
\draw[line width=0.70pt] (188.40pt,30.84pt) -- (187.79pt,27.01pt);
\draw[line width=0.70pt] (192.18pt,30.28pt) -- (191.64pt,26.43pt);
\draw[line width=0.70pt] (195.79pt,29.80pt) -- (195.32pt,25.95pt);
\draw[line width=0.70pt] (199.20pt,29.41pt) -- (198.79pt,25.55pt);
\draw[line width=0.70pt] (202.50pt,29.09pt) -- (202.16pt,25.22pt);
\draw[line width=0.70pt] (205.78pt,28.82pt) -- (205.50pt,24.95pt);
\draw[line width=0.70pt] (209.52pt,28.59pt) -- (209.31pt,24.71pt);
\draw[line width=0.70pt] (213.31pt,28.41pt) -- (213.17pt,24.53pt);
\draw[line width=0.70pt] (216.95pt,28.31pt) -- (216.88pt,24.43pt);
\draw[line width=1.02pt] (64.41pt,94.69pt) -- (57.43pt,87.60pt);
\draw[line width=1.02pt] (57.43pt,87.60pt) -- (74.61pt,70.58pt);
\draw[line width=0.93pt] (74.61pt,70.58pt) -- (81.14pt,77.87pt);
\draw[line width=0.90pt] (72.61pt,85.97pt) -- (66.12pt,78.98pt);
\draw[line width=2.34pt] (36.54pt,232.15pt) arc[start angle=180.21, end angle=270.02, radius=183.81pt];
\draw[line width=0.81pt] (33.10pt,232.18pt) arc[start angle=180.09, end angle=270.06, radius=187.10pt];
\draw[line width=0.81pt] (15.89pt,232.17pt) arc[start angle=180.26, end angle=269.91, radius=204.82pt];
\draw[line width=0.84pt] (11.69pt,232.16pt) arc[start angle=180.37, end angle=269.89, radius=209.12pt];
\node[inner sep=0pt] at (8.65pt,239.45pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (220.05pt,246.60pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (0.00pt,225.15pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt, rotate=92.6] at (23.63pt,223.66pt) {\normalsize \ArLab{ه}};
\node[inner sep=0pt, rotate=97.7] at (26.03pt,206.90pt) {\normalsize \ArLab{ي}};
\node[inner sep=0pt, rotate=102.6] at (29.38pt,189.77pt) {\normalsize \ArLab{يه}};
\node[inner sep=0pt, rotate=107.6] at (33.19pt,173.79pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt, rotate=112.6] at (39.17pt,157.95pt) {\normalsize \ArLab{كه}};
\node[inner sep=0pt, rotate=117.6] at (46.77pt,141.94pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt, rotate=122.5] at (55.23pt,127.40pt) {\normalsize \ArLab{له}};
\node[inner sep=0pt, rotate=127.5] at (64.21pt,113.71pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt, rotate=132.4] at (75.45pt,100.92pt) {\normalsize \ArLab{مه}};
\node[inner sep=0pt, rotate=137.4] at (87.01pt,88.02pt) {\normalsize \ArLab{ن}};
\node[inner sep=0pt, rotate=142.5] at (100.75pt,76.91pt) {\normalsize \ArLab{نه}};
\node[inner sep=0pt, rotate=147.5] at (114.94pt,67.65pt) {\normalsize \ArLab{س}};
\node[inner sep=0pt, rotate=152.5] at (129.64pt,58.53pt) {\normalsize \ArLab{سه}};
\node[inner sep=0pt, rotate=157.5] at (145.08pt,51.69pt) {\normalsize \ArLab{ع}};
\node[inner sep=0pt, rotate=162.5] at (161.73pt,45.58pt) {\normalsize \ArLab{عه}};
\node[inner sep=0pt, rotate=167.5] at (177.59pt,40.72pt) {\normalsize \ArLab{ف}};
\node[inner sep=0pt, rotate=172.5] at (194.73pt,38.02pt) {\normalsize \ArLab{فه}};
\node[inner sep=0pt, rotate=177.5] at (211.84pt,37.31pt) {\normalsize \ArLab{ص}};
\node[inner sep=0pt] at (26.35pt,138.85pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (61.10pt,75.10pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (74.05pt,78.25pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (130.90pt,35.20pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (13.00pt,29.10pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (6.45pt,4.25pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (220.50pt,0.00pt) {\normalsize \ArLab{ج}};\end{tikzpicture}}

\Ar{215}قال تتّخِذ لِبْنَة نُحاس او حَجَرِيَّة او خَشَبِيَّة مُربَّعة يكون تربيعها قَدْر ذِراعَيْن وكلَّما عظُمَتْ كان اصحّ وهي لِبْنَة \Over{ا ب ج د} ونتّخِذ نقطة \Over{ا} مَرْكَزًا ونُدير عليه بقَدْر \Over{ا ب} \Over{ا ج}\PrNote{1}{215}{Cod. \AR{ا ب ج}} وهي قوْس \Over{ب ج} ونقسِمها بتسعين قِسْمًا بقدر اجزاء\Ln{5} الربع بخُطوط مَجازها على المركز والاقسام المرسومة في القَوْس وفيما بين الاجزاء بما أمْكَنَ من الدقائق ويكون وَجْه اللِّبْنة سَلِسًا مُحْكَم الاسْتِوَاء غير مائل ولا مُضْطرِب لتصِحّ الاقسام \Fo{f. 146r.}فيه ثمّ نأْخُذ وَتدَيْن من نُحاس مُتَساوِيَيِ\Ln{10} القَدْرَيْن مخروطيْن في الشِّهْر محدودَيِ الطّرَفيْن فنُثْبِت احدهما في مَرْكَز نُقْطة \Over{ا} ونُثْبِت الآخر في مركز نقطة \Over{ج}\PrNote{2}{215}{Cod. \AR{ب}} ونكون قد تقدَّمْنا في استخراج خطّ نصف النهار وهو خطّ \Over{ه ز} بإِرْسالنا خَيْط الشَّاقُول من طَرَف العُود\PrNote{3}{215}{Vix dubito legendum esse \AR{الوتد}} الذي في مَرْكَز \Over{ا} على طَرَف الوَتَد الذي في مَرْكَز \Over{ج}\PrNote{4}{215}{Cod. \AR{ب}} لِكَيْلَا يميلَ وَجْه اللِّبْنَة ولا نَصْبها فيكون الوَجْه الذي فيه الرُّسوم والأقْسام مُواجِهًا للمشرِق وجانبها الذي عليه \Over{ا ب} على سَمْت الجَنوب\PrNote{5}{215}{Cod. \AR{القبله}} ونرصُد الظِّلّ في اوقات انتصاف النهار فنعلَم مَوْضِع ظِلّ الوَتَد في مركز \Over{ا}\Ln{15} من اقسام الرُّبْع في كلّ يوم ونتَّخِذ قِطْعة من نُحاس مُلازِمة التَّقْويس لقَوْس \Over{ب ج} وهي قِطْعة \Over{ط} ونتّخِذ في وَسَطها خَطًّا وهو الخطّ الذي في موضع \Over{ط} لتصير هذه القِطْعة تحت مَوْضِع الظلّ حتَّى يَبِين موضعه من الاجزاء لكيْلَا يشتكِل علينا تَمْيِيزه ويكون خطّ \Over{ط} على وسط عرض ظِلّ الوَتَد فنعلَم على ايّ خطّ يقَع من اجزاء الاقسام ودقائقها ومن قِبَل ذلك نعلَم نِهاية بُعْد الشمس عن سَمْت رُؤُسنا في الصَّيْف والشتاء ولتكُنْ نُقْطة \Over{ح} النِّهاية الصّيْفيّة ونقطة \Over{ك} النهاية الشِّتَوِيّة ولذلك\Ln{20} يكون قوْس \Over{ك ح} قوْس ما بين المُنْقلَبَيْن ونصفها هو عَلامة \Over{ل} فمتَى جازت الشمس على نقطة الاعتدال الرَّبِيعيّة او الخريفيّة\PrNote{6}{215}{Cod. \AR{الشتويه}} كان مَوْقِع ظِلّ الوَتَد الذي في موضع \Over{ا} على نقطة \Over{ل} من تقويس \Over{ب ج} \Ar{216}ويُعْلَم بذلك ابدًا بُعْد الشمس عن نقطة سَمْت الرُّؤُس في كلّ يوم وارتفاعه عن الأُفْق إِن شاء اللّٰه تعالى وباللّٰه التَّوْفيق. \Fo{f. 146v.}ويَجِب ايضًا أن يكون تربيع اللّبْنة تربيعًا مُسْتَوِيًا وتكون بٱتِّفاق عَدَد زاوية قائمة إِن شاء اللّٰه تعالى.

\ArFig{\begin{tikzpicture}\draw[line width=2.19pt] (21.77pt,234.33pt) circle[radius=3.87pt];
\draw[line width=1.41pt] (22.07pt,65.60pt) circle[radius=2.94pt];
\draw[line width=1.26pt] (21.55pt,234.20pt) -- (107.71pt,86.96pt);
\draw[line width=1.23pt] (24.19pt,65.40pt) -- (212.81pt,114.09pt);
\draw[line width=0.99pt] (27.58pt,66.28pt) -- (26.89pt,68.95pt);
\draw[line width=1.14pt] (33.04pt,67.69pt) -- (32.31pt,70.50pt);
\draw[line width=0.99pt] (38.81pt,69.18pt) -- (38.04pt,72.14pt);
\draw[line width=1.11pt] (44.35pt,70.61pt) -- (43.61pt,73.45pt);
\draw[line width=0.99pt] (49.37pt,71.90pt) -- (48.23pt,76.32pt);
\draw[line width=0.99pt] (54.84pt,73.32pt) -- (54.12pt,76.13pt);
\draw[line width=0.99pt] (60.12pt,74.68pt) -- (59.37pt,77.58pt);
\draw[line width=0.99pt] (65.78pt,76.14pt) -- (65.04pt,79.02pt);
\draw[line width=0.99pt] (71.63pt,77.65pt) -- (70.89pt,80.53pt);
\draw[line width=0.99pt] (77.20pt,79.09pt) -- (76.08pt,83.42pt);
\draw[line width=1.11pt] (82.96pt,80.57pt) -- (82.21pt,83.48pt);
\draw[line width=1.11pt] (88.06pt,81.89pt) -- (87.31pt,84.80pt);
\draw[line width=1.11pt] (93.85pt,83.38pt) -- (93.10pt,86.29pt);
\draw[line width=1.11pt] (99.39pt,84.82pt) -- (98.64pt,87.75pt);
\draw[line width=1.05pt] (103.99pt,86.00pt) -- (102.91pt,90.19pt);
\draw[line width=0.87pt] (110.08pt,87.57pt) -- (109.41pt,90.19pt);
\draw[line width=1.11pt] (115.65pt,89.01pt) -- (114.95pt,91.74pt);
\draw[line width=0.99pt] (121.09pt,90.42pt) -- (120.38pt,93.18pt);
\draw[line width=1.02pt] (127.00pt,91.94pt) -- (126.27pt,94.76pt);
\draw[line width=0.99pt] (131.80pt,93.18pt) -- (130.68pt,97.51pt);
\draw[line width=0.87pt] (137.68pt,94.70pt) -- (136.95pt,97.52pt);
\draw[line width=1.11pt] (143.24pt,96.13pt) -- (142.49pt,99.01pt);
\draw[line width=1.11pt] (149.13pt,97.66pt) -- (148.37pt,100.62pt);
\draw[line width=0.87pt] (154.15pt,98.95pt) -- (153.42pt,101.77pt);
\draw[line width=1.11pt] (159.81pt,100.41pt) -- (158.70pt,104.71pt);
\draw[line width=0.99pt] (165.33pt,101.84pt) -- (164.64pt,104.51pt);
\draw[line width=1.11pt] (170.44pt,103.16pt) -- (169.70pt,106.03pt);
\draw[line width=1.11pt] (175.88pt,104.56pt) -- (175.10pt,107.55pt);
\draw[line width=1.23pt] (181.31pt,105.96pt) -- (180.57pt,108.84pt);
\draw[line width=1.23pt] (187.33pt,107.52pt) -- (186.20pt,111.90pt);
\draw[line width=0.98pt] (50.94pt,183.97pt) -- (54.71pt,186.17pt);
\draw[line width=1.12pt] (52.09pt,182.01pt) -- (55.85pt,184.21pt);
\draw[line width=1.28pt] (54.46pt,186.59pt) -- (56.14pt,183.73pt);
\draw[line width=1.10pt] (82.00pt,130.89pt) -- (85.54pt,132.96pt);
\draw[line width=1.08pt] (83.08pt,129.05pt) -- (86.62pt,131.12pt);
\draw[line width=1.16pt] (85.27pt,133.43pt) -- (86.89pt,130.65pt);
\draw[line width=1.32pt] (21.96pt,244.58pt) -- (21.96pt,239.70pt) -- (21.78pt,236.30pt) -- (21.78pt,227.70pt) -- (21.90pt,207.70pt) -- (21.96pt,187.70pt) -- (22.02pt,167.70pt) -- (22.14pt,147.70pt) -- (22.14pt,127.70pt) -- (22.14pt,107.70pt) -- (22.08pt,87.70pt) -- (22.08pt,73.70pt) -- (22.27pt,67.40pt) -- (22.01pt,61.20pt) -- (22.13pt,57.70pt) -- (22.25pt,53.70pt) -- (22.25pt,49.70pt) -- (22.31pt,45.70pt) -- (22.31pt,39.70pt) -- (22.37pt,35.70pt) -- (22.37pt,32.23pt);
\draw[line width=1.14pt] (5.14pt,42.24pt) -- (39.59pt,42.43pt) -- (39.66pt,21.14pt) -- (5.39pt,20.92pt) -- (5.14pt,42.24pt) -- (39.59pt,42.43pt);
\fill (21.61pt,234.41pt) circle[radius=1.75pt];
\fill (22.33pt,65.42pt) circle[radius=1.43pt];
\fill (22.16pt,32.23pt) circle[radius=1.59pt];
\node[inner sep=0pt] at (16.50pt,223.85pt) {\normalsize \ArLab{ز}};
\node[inner sep=0pt] at (15.70pt,75.15pt) {\normalsize \ArLab{ط}};
\node[inner sep=0pt] at (108.60pt,78.15pt) {\normalsize \ArLab{ل}};
\node[inner sep=0pt] at (187.00pt,99.85pt) {\normalsize \ArLab{ك}};
\node[inner sep=0pt] at (209.90pt,104.90pt) {\normalsize \ArLab{م}};
\node[inner sep=0pt] at (0.00pt,46.95pt) {\normalsize \ArLab{ا}};
\node[inner sep=0pt] at (45.05pt,45.45pt) {\normalsize \ArLab{د}};
\node[inner sep=0pt] at (30.80pt,31.40pt) {\normalsize \ArLab{ح}};
\node[inner sep=0pt] at (8.20pt,0.10pt) {\normalsize \ArLab{ب}};
\node[inner sep=0pt] at (43.10pt,0.00pt) {\normalsize \ArLab{ج}};\end{tikzpicture}}

وهذه صورة العِضادة الطويلة

قال نتَّخِذ ثلث مَساطر\PrNote{1}{216}{Cod. \AR{مساطير}} من خَشَب\Ln{5} مُسْتَوِيَة مربَّعة السُّطوح ونخُطّ في وسط كلّ مِسْطَرة منها خطًّا مارًّا في سَطْح طُولها ونجعَل حِكاية الخُطوط التي تمرّ في اوساط المساطِر\PrNote{2}{216}{Cod. \AR{مساطير}} هذه الصورة وهي مِسْطرة \Over{ز ح} ومسطرة \Over{ز ل} ومسطرة \Over{ط م} ونتعلَّم على مسطرة \Over{ز ح} على الخطّ\Ln{10} عَلامة \Over{ط} ونجعَل خطّ \Over{ز ط} خمس أَذْرُع ونُثْبِت خطّ \Over{ط ح} الباقي من المسطرة في حَجَر او عَمود إِثْباتًا مُحْكَمًا لا يزول ولا يتغيَّر ولا يقلَق ثمّ نأْخُذ المِسْطرة الثانية وهي أَصْغَر \Fo{f. 147r.}من الثالثة\PrNote{3}{216}{Exspectandum erat \AR{الصُّغْرَى من الثلٰث}; Plato: « ex minima trium regularum ».} فنجعَل خطّ \Over{ز ل} منها مُساوِيًا لخطّ \Over{ز ط} ونجعَل عليها شُطْبَتَيْن من نُحاس في عرضها الذي يمُرّ على سَطْح\Ln{15} مِسْطَرة \Over{ز ط} مُتَساوِيَتَيِ القَدْر مثل شُطْبة الأَسْطرْلاب نُركِّبهما في وَجْه المسطرة تركيبًا مُحْكَمًا ونصير\PrNote{4}{216}{Forte legendum \AR{ونثقُب}} في اوساطهما ثَقْبَيْن مُتَقابلَيْن ونُركِّب إِحْدَى الشُّطْبَتَيْن قُرْبَ نُقْطة \Over{ز} والأُخْرَى قُرْب نقطة \Over{ل} ونثقُب هاتَيْن المِسْطَرتيْن\PrNote{5}{216}{Cod. \AR{الشطبتين}} على عَلامة \Over{ز} وننظِمهما بقُطْب\PrNote{6}{216}{Cod. \AR{نقطب}} ونشُدّه كما نشُدّ قُطْب ذات الصَّفائح لنحرِّك مِسْطَرة \Over{ز ل} الى جِهة الشَّمال والجَنوب على حَسَب ما نُريد من غير ٱضْطِراب ولا قَلَق ولا ٱعْوِجاج ثمّ نأْخُذ مِسْطَرة \Over{ط م} فنجعَل خطّ \Over{ط ك} منها مُساوِيًا لكلّ واحد من خطَّيْ \Over{ز ط} و\Over{ز ل} ثمّ نقسِم خطّ \Over{ط ك} بثلثين\Ln{20} جُزْءًا ونقسِم بين الاجزاء بما أَمْكَن من الدقائق قِسْمة صحيحة مُتساوية الاقدار ونقسِم خطّ \Over{ك م} \Ar{217}الباقي من المسطرة على قَدْر تلك الاقسام على حَسَب ما نُريد من القِلّة والكَثْرة الى تَمام وَتَر خمسة واربعين جزءًا المُنَصَّف ليكون اكثر ما تبلُغ اقسام خطّ \Over{ط م} اثنَيْن واربعين جزءًا ونصْفًا بالتقريب وما بَقِيَ من المِسْطَرة حَذَقْناه ثمّ نثقُب مسطرتَيْ \Over{ز ط} و\Over{ط م} على نقطة \Over{ط} ثَقْبَيْن مُسْتَدِيرَيْن كما ثقَبْنا الاوّلَيْن وننظِمهما بقُطْب ونشُدّه كما ننظِم قُطْب الأَسْطُرْلاب لنحرِّك مِسْطرة \Over{ط م} حيْث شِئْنا من الشَّمال والجَنوب ولا تقلَق ولا تضطرِب ونفرِض في مسطرة \Over{ط م} من خطّ \Over{ط م} فَرْضًا في نصف عَرْضها ونِصْفها\Ln{5} الأَعْلَى الخارج بقَدْر نصف غِلْظ المِسْطرة في كلّ الطول وكذلك نفرِض في طَرَف مسطرة \Over{ز ل} بقدر نصف غِلْظ مسطرة \Over{ط م} وعرضها ونحذِف اطراف تربيع مسطرة \Over{ز ل} من الجانِبَيْن قليلًا قليلًا \Fo{f. 147v.}ليسهُل ويسلَس مَدارها وحَرَكتها على خطّ \Over{ط م} ويقَع وَجْه المسطرتَيْن من قِبَل الفَرْض الذي قد فرَضنا سَطْحًا واحدًا لا يَعْلُو احدهما على الآخر ويَنْتُو عليه ثمّ نُدير عَمود \Over{ا ب ج د} الذي قد اثْبَتْنا فيه مِسْطرة \Over{ز ط ح} حتَّى يَقُوم على خطّ \Over{ب ج} من تربيعه على خطّ نصف النهار ويقَع خطّ الشَّاقول اذا أُرْسِل من\Ln{10} نقطة \Over{ز}\PrNote{1}{217}{Cod. \AR{د}} الى نقطة \Over{ط} ليكون قِيام المسطرة على زَوَايا قائمة ويكون وَجْه سَطْح المسطرة قائمًا على خطّ نصف النهار مَوْزونًا عليه مُواجِهًا للمشرِق وكذلك الشُّطْبَتانِ المركَّبتانِ في المِسْطَرة الثانية وكذلك الأقسام التي في مسطرة \Over{ط م} تُواجِه المشرِق وتكون مرسومة على طول نصف المسطرة الذي وقع الفَرْض في النصف الثاني منه فإِذا جازَتِ الشمس على خطّ نصف النهار حرّكنا المسطرة التي فيها الشُّطْبَتانِ نحو الشَّمال والجَنوب حتَّى تُظِلّ الشُّطْبة العُلْيا ]الشُّطْبة السُّفْلى[\PrNote{2}{217}{Deest in cod.} كلّها وينفُذ شِعاع الشمس من ثَقْب\Ln{15} الشُّطْبة العُلْيا في ثَقْب الشطبة السُّفْلَى ونمُدّ مع ذلك مسطرة \Over{ط م} ونحرِّكها نحو الشمال والجنوب حتّى نُلْصِق خطّ \Over{ط م} الذي في عرض المسطرة المفروضة بنقطة \Over{ل} التي من مسطرة \Over{ز ل} من أَجْل الفَرْضَيْن اللّذانِ فرَضْناهما ونعلَم على كمْ من العَدَد المقسوم في مسطرة \Over{ط م} وقعت نقطة \Over{ل} فنُدْخِل ذلك الى جَدْوَل الاوتار المنصَّفة فنقوِّسه فما خرَجَتِ القَوْس اضْعَفْناها فما بلَغت فهو بُعْد الشمس عن نُقْطة سَمْت الرُّؤُس اذا كان ابتداء عَدَد المسطرة من نقطة \Over{ط} وكذلك لو قسَمْنا خطّ \Over{ط ك} بستّين\Ln{20} جُزْءًا على قدر نصف \Fo{f. 148r.}القُطْر وقسَمْنا خطّ \Over{ك م} الى تمام خمسة وثمانين جزءًا ثمّ اخَذْنا العَدَد الذي تقَع عليه نقطة \Over{ل} فعرَفْنا نصفه فقَوَّسْناه وما بلَغَتِ القَوْس اضْعَفْناها. كان المَعْنَى واحد. والرَّصْد بهذه \Ar{218}المسطرة يقَع اصحَّ لأنّه يقَع من دائرة قُطْرها عشر أَذْرُع. وكذلك لو جعَلْنا طول مِسْطَرة \Over{ز ل} مثله مرَّتَيْن او اقلّ حتَّى نجوز الى عَلامة \Over{ع} وركَّبْنا الشُّطْبة التي عند قُرْب \Over{ز} في موضع \Over{ع} كان ابعد لِما بين الشُّطْبتَيْن واصحّ لذلك وقد يُؤْخَذ بهذه المساطِر الارتفاع في كلّ وقت اذا رُكِّبَتْ مسطرة \Over{ز ح} تركيبًا مُحْكَمًا في عَمود \Over{ا ب ج د} لِكَيْ نُديرها الى نواحي الأُفْق حيْث كانت الشمس من الافق. وكذلك إِن ٱحْتِيج أَن يُؤْخَذ بها ارتفاع القمر وغيره من الكواكب عُلِمَ اذا أُنْقِصَ قَوْس\Ln{5} البُعْد عن سمت الرؤُس من تسعين كَم يكون الارتفاع وذلك الذي يبقَى من سَمْت الرؤس الى تسعين اذا أُنْقِصَ منه قَوْس البُعْد إِن شاء اللّٰه.

\ArHead{\LR{A}}{57A}{باب معرِفة استخراج اوائل سِنِي العَرَب وشُهورهم التي يُعْمَل علَيْها في التأْريخ بالجَداول.\Ln{10}}{A. \86\050\86\047\86\050 \86\105\86\071\86\061\86\120\86\101\86\051 \86\047\86\063\86\052\86\056\86\061\86\047\86\054 \86\047\86\110\86\047\86\046\86\104 \86\063\86\120\86\106\86\120\86\112 \86\047\86\104\86\071\86\116\86\061\86\116\86\050 \86\110\86\064\86\117\86\107\86\110\86\061\86\107\86\105 \86\047\86\104\86\052\86\112 \86\112\86\117\86\071\86\122\86\105\86\116\86\104 \86\071\86\104\86\116\86\112\86\122\86\107\86\047 \86\101\86\112 \86\047\86\104\86\052\86\043\86\122\86\061\86\112\86\056 \86\050\86\047\86\104\86\054\86\116\86\057\86\047\86\110\86\104.}{A}

قال اذا اردتَّ أن تعلَم عَلامة السنة التي انت فيها من سِنِي العَرَب وهي سِنُو الهِجْرَة فانظُر الى ما زادَتْ سنو الهِجْرة على مائتَيْن وعشر سِنِين فأَسْقِطْها مائتَيْن وعشرًا مائَتَيْن وعشرًا واعمَل بما يبقَى دون ذلك وذلك انّها تعود في كلّ مائتَيْن وعشر سِنِين الى الرَّسْمِ الأوّل دائمًا أَبَدًا فإِذا عرَفْتَ ما يحصُل من السنين مع السنة التي انت فيها ولو لم يَدْخُل منها إِلَّا يَوْم واحد فاطلُب مثله في سُطور العَدَد من جداول السنين المجموعة وخُذْ ما بإِزائه من عَلامات السنين وان لم تَجِدْ مثل العَدَد الذي\Ln{15} معك في السنين المجموعة فاطلُب ما هو اقرب اليه ممّا هو اقلّ منه فحيْث ما اصَبْتَ مثله فخُذْ ما تحته من عَلامات \Fo{f. 148v.}السِّنين ثمّ انظُر ما بَقِيَ من السنين الى السنة التي انت فيها فأَدْخِلْه في سَطْر السنين المبسوطة وخذ ما تحته من عَلامات السنين وأضِفْه الى العلامة الأُولَى التي كنت حفِظتَّ ممّا بإِزاء السنين المجموعة فما بلَغ إِن كان اكثر من سبعة فأَلْقِ منه سبعة فما بَقِيَ معك فهو علامة السنة التي تُريد فإِن كان ما ادخَلْتَ من عدد في السنين المجموعة ولم يَبْقَ معك ما\PrNote{1}{218}{Cod. \AR{بما}} تُدْخِل في المبسوطة فزِدْ على\Ln{20} ما تجِد تحت السنين المجموعة من العدد واحدًا أَبَدًا وإِن شِئْتَ فخُذْ في المجموعة ما دون ما اجتمع لك بثلثين وخُذْ ما بإِزاء ثلثين في المبسوطة وأضِفْه بعضه الى بعض تُوافِق الصَّواب بأَيّ الجِهَتَيْن عمِلْتَ وهو \Ar{219}عَلامة السنة التي انت فيها فأَلْقِ العَدَد من يَوْم الاحد فحيْث وافق\PrNote{1}{219}{Locus tineis erosus; supersunt \AR{فح}‍. . .\AR{افق}} حِسابك فبذلك اليوم تدخُل السنة وهو اوّل يوم من المُحَرَّم لتلك السنة. وان اردتَّ غيره من الشُّهور فخُذْ علامة الشهْر الذي تُريد من جَدْوَل الشهور وزِدْه على علامة السنة فان كان ما اجتمع اكثر من سبعة فأَلْقِ منه سبْعة وأَلْقِ ما بَقِيَ او ما حصَل دون سبعة من يوْم الأَحَد يَقِفْ بك العَدَد عند تَمامه على ٱسْم اليوم الذي يدخُل به ذلك الشهر الذي تُريد وعلى هذا الحِساب تعمَل في استخراج حَرَكات الكواكب في\Ln{5} الجداول الموضوعة لتأْريخ العَرَب ولا تلتفِتْ الى غيره ان\PrNote{2}{219}{Legendum videtur \AR{فإِنّه}} زاد او نقَص. وان اردتَّ معرِفة كَبِيسة العَرَب تُسْقِط سِني الهِجْرة ثلثين ثلثين وتَقِي ما بَقِيَ بهذه الحُروف فأَيّ سنة وافَقَتْ حَرْفًا من هذه الحُروف فتلك السنة كبيسة وما لم يُوافِقْها فلَيْسَت بكَبِيسة والحروف \Over{ب} \Over{ه} \Over{ز}\PrNote{3}{219}{Cod. \AR{ح}} \Over{ى} \Over{يج} \Over{يو} \Over{يح}\PrNote{4}{219}{Cod. \AR{يط}} \Over{كا} \Over{كد} \Over{كو}\PrNote{5}{219}{Cod. \AR{كز}} \Over{كط} وسأُبَيِّن ذلك في مبسوطة سني العرب من جَدْوَل استخراج العَلامات إِن شاء اللّٰه تعالى وباللّٰه التَّوْفيق لا بغَيْره.\Ln{10}

\ArHead{\LR{B}}{57B}{باب معرِفة اوائل شُهور الرُّوم بتأْريخ ذي القَرْنَيْن المقسوم على \Over{كح} بزيادة سنة.\FoOnly{f. 149r.}}{B. \86\050\86\047\86\050 \86\105\86\071\86\061\86\120\86\101\86\051 \86\047\86\110\86\047\86\046\86\104 \86\064\86\117\86\107\86\110\86\061 \86\047\86\104\86\061\86\117\86\121\86\110\86\105 \86\050\86\052\86\043\86\122\86\061\86\112\86\056 \86\060\86\112 \86\047\86\104\86\102\86\116\86\061\86\122\86\106\86\116\86\112\86\122\86\106 \86\047\86\104\86\105\86\102\86\063\86\110\86\105 \86\071\86\104\86\111 \86\103\86\055 \86\050\86\062\86\112\86\047\86\057\86\051 \86\063\86\106\86\051.}{B}

قال اذا اردتَّ أن تعرِف اوّل كلّ شهر تُريد من شهور الرُّوم وفي ايّ يوْم يقَع من ايّام الجُمْعة فخُذْ سِنِي ذي القَرْنَيْن مع السنة التي انت فيها من دُخول أَيلُولَ ولو لم يدخلْ منها إِلّا يوْم واحد\Ln{15} فزِدْ على ذلك سنة واحدة أَصْلًا ماضِيًا\PrNote{6}{219}{Ex coniectura; cod. \AR{ماصلا} ut p. \AR{٢٢١}, l. 9.} أَبَدًا فما بلَغ فأَلْقِه ثمانية وعشرين ثمانية وعشرين فما بَقِيَ اقلّ من ثمانية وعشرين او ثمانية وعشرين فاطلُب مثله في جداول السنين الروميّة المبسوطة فخُذْ ما بإِزائه في سَطْر الشَّهْر الذي تُريد من شهور الروم فما حصَل فهو علامة ذلك الشهر الذي تُريد فألْقِه من يوم الأَحَد يُخْرِجك بإِزاء العَدَد الى ٱسْم اليوم الذي يدخُل به ذلك الشهر واوّل أيْلول هو اوّل يوم من السنة. ومَعْرِفة السنة الكَبِيسة من التَّوْقيع الذي تجِده بإِزاء شَهْر سُباط فإِنّك تجِد عليه كَبِيسة في كلّ\Ln{20} اربع سنين إِن شاء اللّٰه.

\ArHead{\LR{C}}{57C}{باب معرفة تأْريخ العَرَب والرُّوم وبعض ذلك ببعض من هذه الجداول.\Ar{220}}{C. \86\050\86\047\86\050 \86\105\86\071\86\061\86\101\86\051 \86\052\86\043\86\122\86\061\86\112\86\056 \86\047\86\104\86\071\86\116\86\061\86\116\86\050 \86\110\86\047\86\104\86\061\86\117\86\121\86\110\86\105 \86\110\86\050\86\071\86\066 \86\060\86\104\86\103 \86\050\86\050\86\071\86\066 \86\105\86\106 \86\107\86\060\86\107 \86\047\86\104\86\054\86\057\86\047\86\110\86\104.}{C}

قال اذا اردتَّ أن تعرِف تأْريخ الرُّوم من تأريخ الهِجْرة فاطلُب في سنين الهِجْرة المرسومة في السطور\PrNote{1}{220}{Cod. \AR{الشهور}} الأوّلة مثل عَدَد السنين التي معك فحيْث ما اصَبْتَ مثله فخُذْ ما تحته من عدد السنين\Ln{5} الروميّة التي في الجَدْوَل المرسوم فيه سنو ذي القرنَيْن وعدد الايّام الماضية من الشهر المرسوم تحت السنين فما حصَل من السنين والشهور التامّة والأيّام الماضية من الشهر الروميّ فاعرِفه فهو ما مضَى من سني ذي القرنَيْن مع السنة التي انت فيها واليوم الماضي من الشهر الروميّ الى اوّل يوم من المُحَرَّم من السنة التي انت فيها من سني الهِجْرة فاعرِف في\PrNote{2}{220}{Deest in cod.} ايّ يوم يقَع من ايّام الجمْعة وذلك بأنْ تأْخُذ ما تحت تلك السنة التي انت فيها \Fo{f. 149v.}من سني الهِجْرة من عدد ايّام الجُمْعة التي في الجَدْول المُوَقَّع عليه\Ln{10} اوّل المحرَّم وهو اليوم الماضي من ذلك الشهر الروميّ الذي وجَدْت في الجَدْوَل وهو مُوافق التأْريخ الذي رسَمْنا في اوّل الكتاب فإِن اردتَّ غير ذلك الشهر من شُهور الرُّوم من قِبَل الشهر الذي انت فيه من شُهور العَرَب فاعرِف اوّل الشهر العَرَبيّ الذي تُريد في ايّ يوم يقَع من ايّام الجُمْعة وذلك بأَنْ تأْخُذ عدد الايّام الذي عرَفْتَ بها اوّل المحرّم وتَزيد عليها عَلامة الشهر الذي تُريد من شُهور العَرَب المرسوم في جَدْوَل علامات الشهور العربيّة فإِن كان اكثر من سبعة القَيْتَ منه سبعة وما لم\Ln{15} يُتِمّ سبعة فأَلْقِه من يوم الأَحَد فاليوم الذي تنتهي اليه فهو اوّل يوم من ذلك الشهر العربيّ الذي اردتَّ واعرِف ما مضَى من ذلك الشهر من الايّام على الابتداء ثمّ خُذْ من اوّل المحرَّم الى اليوم الذي اردتَّ من ذلك الشهر واحسِب لكلّ شهر مضَى من السنة عدد ايّامه وهو شهر ثلثون يومًا وشهر تسعة وعشرون يومًا فما بلَغَتِ الايّام كلّها مع الايّام التي مضَتْ من الشهر الذي اردتَّ فانقُص منه يومًا واحدًا فما بَقِيَ فزِدْ عليه عدد الايّام الماضية من الشهر الروميّ الذي وجَدتَّ في الجَدْوَل فما بلَغ\Ln{20} فاطرَحْه من اوّل ذلك الشهر الروميّ لكلّ شهر عدد ايّامه فاليوم الذي ينتهي اليه من الشهر الذي يقَع ذلك العدد منه هو اليوم الذي انت فيه من الشهر الروميّ من السنة التي وجدتَّ في الجَدْوَل \Ar{221}من سني ذي القرنَيْن الى ان تنتهي الى أَيْلول فإِن دخَل من ايْلول يوم واحد فزِدْ على سني ذي القرنيْن سنة أُخْرَى فإِن كانت السنة كبيسة وبلَغ العدد الى سُباط فخُذْ له تسعة وعشرين يومًا في تلك السنة. ومعرِفة السنة الكبيسة من التَّوْقيع المرسوم \Fo{f. 150r.}في الجَدْوَل الموضوع لعَلامات شهور الرُّوم. وكذلك تعلَم اليوم الذي انت فيه من الشهر العربيّ من السنة التي انت فيها من سني الهِجْرة من قِبَل تأْريخ الروم وهو أن تنظُر في هذا الجَدْوَل في سَطْر سني ذي القرنَيْن فتأْخُذ ما بإِزاء السنة التي انت فيها\Ln{5} من سني ذي القرنَيْن من الايّام الماضية من الشهر الروميّ ففي ذلك اليوم الماضي من الشهر يقَع اوّل المُحرَّم من السنة التي انت فيها من سِنِي الهِجْرة فاحفَظْه ثمّ تأْخُذ ما بَقِيَ من ذلك الشهر الروميّ من الايّام فتزيد عليها ما يحصُل لك من الشهر والايّام التي بعد ذلك الشهر الى اليوم الذي تُريد فتأْخُذ لكلّ شهر عدد ايّامه فما بلَغ فزِدْ عليه يومًا واحدًا أَصْلًا ماضِيًا\PrNote{1}{221}{Cod. \AR{ماصلا}; cf. p. \AR{٢١٩},16.} أَبَدًا ثمّ القِ ما اجتمع من المحرَّم لكلّ شهر عدد ايّامه فاليوم الذي تنتهي اليه هو يوم\PrNote{2}{221}{Cod. \AR{اول}} ذلك الشهر الذي انت فيه من الشهر العربيّ من\Ln{10} تلك السنة التي وجَدْتَّ من سِنِي الهِجْرة الى أن تنتهي الى المحرَّم فإِذا انتهيْتَ اليه ودخَل منه يوْم واحد فزِدْ على السنين التي معك من سني الهِجْرة سنة أُخْرَى وعلى هذا التأْريخ يكون عمَلك إِن شا اللّٰه.

\ArHead{\LR{D}}{57D}{باب معرِفة استقامة الكواكب ومَقاماتها ورُجُوعها وقَطْعها افلاك تداويرها.\Ln{15}}{D. \86\050\86\047\86\050 \86\105\86\071\86\061\86\120\86\101\86\051 \86\047\86\063\86\052\86\102\86\047\86\105\86\051 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\110\86\105\86\116\86\102\86\047\86\105\86\047\86\052\86\107\86\047 \86\110\86\061\86\117\86\054\86\117\86\110\86\071\86\107\86\047 \86\110\86\102\86\116\86\067\86\122\86\071\86\107\86\047 \86\047\86\101\86\104\86\047\86\103 \86\052\86\057\86\047\86\110\86\112\86\061\86\107\86\047.}{D}

قال إِنّ\PrNote{3}{221}{Addendum forte \AR{من}} الكواكب ﴿ زُحَلُ ﴾ يسير على استقامة من أعْلَى فلك تدويره مائة وثمانية عشر يومًا ونِصْفًا ثمّ يُقيم يَوْمَيْن ونصفًا ورُبْعًا وثُمْنًا ثمّ يرجع في مَسيره مائة وخمسة وثلثين يومًا وثُلْثًا ورُبْعًا ثمّ يُقيم ثانيةً مثل مَقامه الاوّل ثمّ يستقيم مثل استقامته الأُولَى حتَّى يرجِع الى أعْلَى فلك تدويره فجميع ايّامه التي يقطَع فيها فلك التدوير ثلثمائة وثمانية وسبعون يومًا وساعَتانِ بالتقريب. واذا كانت حاصَّته\Ln{20} المعدَّلة من \Over{\AbjadZero{}} الى \Over{قيب مه}\PrNote{4}{221}{Cod. \AR{قيب مد}} فهو مستقيم فإِذا جاوز ذلك الى تَمام \Fo{f. 150v.}\Over{قيه كط} فهو مُقيم فإِذا تجاوز ذلك الى تمام \Over{رمد لا} فهو راجع فإِذا تجاوز ذلك الى تمام \Over{رمز يه}\PrNote{5}{221}{Cod. \AR{رمز يد}} فهو مُقيم والى تمام الدَّوْرة مستقيم إِن شاء اللّٰه. \Ar{222}﴿ والمُشْتَرِي ﴾ يَسِير على استقامة من اعْلَى فلك تدويره سَبْعة وثلثين ومائة يوم ونصفًا ثمّ يُقيم ثلثة ايّام ورُبْعًا وخُمْسًا ثمّ يرجِع في مَسيره مائة يوم وسبعة\PrNote{1}{222}{Cod. \AR{وستة}} عشر يومًا ثمّ يُقيم ثانيةً كالمَقام الاوّل ثمّ يستقيم كاستقامته الأُولَى فجميع ايّامه التي يقطَع فيها فلك تدويره ثلثمائة وتسعة وتسعون\PrNote{2}{222}{Cod. \AR{وستين}} يومًا إِلّا ساعتانِ بالتقريب واذا كانت حاصَّته المعدَّلة من \Over{\AbjadZero{}} الى \Over{قكد ه} فهو مستقيم والى تمام \Over{قكز يا} فهو مُقيم والى تمام \Over{رلب مط} فهو راجع والى تمام \Over{رله} \Over{نه}\PrNote{3}{222}{Cod. \AR{رله}} مُقيم والى تَمام الدوْرة مستقيم. ﴿ والمِرِّيخ ﴾ يسير على استقامة من\Ln{5} أعْلَى فلك تدويره ثلثمائة يوم وأَحَدًا واربعين يومًا وخُمْسًا ثمّ يُقيم خمسة\PrNote{4}{222}{Cod. \AR{اربعه}} وعشرين يومًا وثُلْثًا ثمّ يرجِع في مَسيره ستّة واربعين يومًا وثُلْثَيْ يوم ثمّ يُقيم ثانيةً مثل مَقامه الاوّل ثمّ يستقيم مثل استقامته الأُولَى ايضًا فجميع ايّامه التي يقطَع فيها فلك تدويره سبعمائة وثمانون\PrNote{5}{222}{Deest in cod.; sed super \AR{سبع مايه} recte scribitur \AR{ذف}.} إِلّا عُشْر يوم بالتقريب فإِذا كانت حاصَّته المعدَّلة من \Over{\AbjadZero{}} الى \Over{قنز لج}\PrNote{6}{222}{Cod. \AR{قصز لب} (\AR{ص} apud Maghrebinos = \AR{س} 60).} فهو مستقيم والى تمام \Over{قسط يد} فهو مُقيم والى تَمام \Over{قص مو} فهو راجع والى تمام \Over{رب كز}\PrNote{7}{222}{Cod. \AR{رب كو}} فهو مُقيم والى تمام الدوْرة مستقيم. ﴿ والزُّهَرة ﴾ تسير من أعْلَى فلك تدويرها على استقامة\Ln{10} مائتَيْن وتسعة وستّين يومًا ونِصْف سُدس يوم ثمّ تُقيم اربعة\PrNote{8}{222}{Cod. \AR{ثلثة}} ايّام ثمّ ترجع في مسيرها سبعة وثلثين يومًا واربعة اخماس يوم ثمّ تُقيم ثانيةً مثل المَقام الاوّل ثمّ تستقيم مثل استقامتها الأُولَى فجميع ايّامها التي تقطَع فيها فلك تدويرها خمسمائة\PrNote{9}{222}{Cod. \AR{اربعمايه}} يوم وثلثة وثمانون يومًا وثُلْثا يَوْم ورُبْع يوم بالتقريب. فإِذا كانت حاصَّتها المعدَّلة من \Over{\AbjadZero{}} الى \Over{قسه نج} \Fo{f. 151r.}فهي مستقيمة السَّيْر والى تمام \Over{قسح كا} فهي مُقيمة والى تمام \Over{قصا لط} فهي راجعة في السَّيْر والى تمام \Over{قصد ز} فهي مُقيمة والى تمام الدوْرة مستقيمة. ﴿ والكاتب ﴾ يسير على استقامة\Ln{15} من أعْلَى فلك تدويره ستّة واربعين يومًا وثُلْث ورُبْع يوم ثمّ يُقيم قريبًا من عشرين ساعة ثمّ يرجِع في مَسيره احدًا وعشرين يومًا وعُشْر يوم ثمّ يُقيم ثانيةً مثل مَقامه الاوّل ثمّ يستقيم مثل استقامته الأُولَى فجميع ايّامه التي يقطَع فيها فلك تدويره مائة يوم وخمسة عشر يومًا ونِصْف ورُبْع وثُمْن يوم بالتقريب واذا كانت حاصَّته المعدَّلة من \Over{\AbjadZero{}} الى \Over{قمد م} فهو مستقيم والى تمام \Over{قمز يج} فهو مُقيم والى تمام \Over{ريب مز} راجع والى تمام \Over{ريه} \Over{ك}\PrNote{10}{222}{Cod. \AR{ريه}} فهو مُقيم والى تمام الدوْرة فهو مستقيم السيْر واللّٰه أعْلَمُ.\Ln{20}

\ArHead{\LR{E}}{57E}{باب معرِفة اوقات تحاويل السِّنِين وطَوَالِعها وزيادات اوساط الكواكب فيها على اوساطها في الأصْل وذلك بالجداول الموضوعة لذلك في آخر الكتاب.\Ar{223}}{E. \86\050\86\047\86\050 \86\105\86\071\86\061\86\120\86\101\86\051 \86\047\86\110\86\102\86\047\86\052 \86\052\86\055\86\047\86\110\86\112\86\104 \86\047\86\104\86\063\86\120\86\121\86\106\86\120\86\112\86\106 \86\110\86\067\86\116\86\110\86\116\86\047\86\104\86\120\86\071\86\107\86\047 \86\110\86\062\86\112\86\047\86\057\86\047\86\052 \86\047\86\110\86\063\86\047\86\067 \86\047\86\104\86\103\86\110\86\047\86\103\86\050 \86\101\86\112\86\107\86\047 \86\071\86\104\86\111 \86\047\86\110\86\063\86\047\86\067\86\107\86\047 \86\101\86\112 \86\047\86\104\86\043\86\065\86\122\86\104 \86\110\86\060\86\104\86\103 \86\050\86\047\86\104\86\054\86\057\86\047\86\110\86\104 \86\047\86\104\86\105\86\110\86\066\86\110\86\071\86\051 \86\104\86\060\86\104\86\103 \86\101\86\112 \86\042\86\056\86\061 \86\047\86\104\86\103\86\052\86\047\86\050.}{E}

قال كلَّما اردتَّ أن تعرِف اوقات تحاويل السنين وطوالعها وزياداتها في الاوساط على اوساط\Ln{5} الكواكب الأَصْليّة فخُذ ما مضَى للمَوْلِد من السنين التامّة من سنة الأَصْل الى سنة التحويل وتكون قد عرَفْتَ مَوْضِع الشمس الاوسط والحَقّيّ في الأصْل ثمّ اطلُب مثل عَدَد السنين التامَّة التي معك في جَدْوَل السنين المجموعة الروميّة فحيْث ما اصَبْتَ او ما هو اقرب اليه ممّا هو اقلّ منه فخُذْ ما اصَبْتَه تحته من ازمان المطالع فاحفَظْه ثمّ ٱدخُل بما بَقِيَ معك من فَضْلة السنين في جَدْوَل السنين المبسوطة وخُذْ ما بإِزائها من تلك الازمان ايضًا فأَضِفْه الى الاوّل فما بلَغ بعد إِلْقاء الدَّوْر إِن كان اكثر من دَوْر\Ln{10} فاحفَظْه واقسِمه على \Over{يه} فما حصَل فساعات مُعْتَدِلة \Fo{f. 151v.}فزِدْها على ساعات التقويم في الأَصْل فما بلَغَتِ الساعات فان كانت اكثر من اربعة وعشرين فأَلْقِ منها اربعة وعشرين وزِدْ على الأيّام الماضية من شهر الاصْل يومًا وان كانت اقلّ من اربعة وعشرين عمِلْتَ بها فما حصَلَتِ الايّام الماضية من الشهر والساعات فانظُر فإِن كانت السنة كبيسة وكان سُباط قد انقضى فانقُص من الايّام الماضية من الشهر يومًا واحدًا وان لم تَكُنْ كبيسة فلا تنقُصْ شَيْئًا ثمّ قَوِّمِ الشمس في ذلك التأْريخ من تلك السنة فإِنّ\Ln{15} وَسَط الشمس يخرُج لك كالوسط الاوّل من الاصْل فقَوِّمْه بالتعديل بحَسَب مَوْضِع بُعْدها الابعد في سنة التحويل فإِن خرَج موضع الشمس الحَقّيّ مثل الاوّل وإِلّا فاعرِفْ زيادته على الاوّل أو نُقْصانه منه واقسِم تلك الزيادة او ذلك النقصان على مَسير الشمس المُخْتَلِف في الساعة فما حصَل لك من ساعة فزِدْه على ساعات التقويم إِن كان مَوْضِع الشمس الثاني اقلَّ من الاوّل وانقُصْه منها ان كان هو الاكثر فما حصَل من ساعات التقويم بَعْدَ ذلك فحَوِّلْها الى ساعات الأيّام المختلِفة وذلك بأنْ تنظُر\Ln{20} الى ما بإِزاء جُزْء الشمس من تعديل الايّام المرسوم في الفلك المستقيم فتعرِف مِقْداره من الساعات المعْتَدِلة وتزيده على ساعات التقويم فما بلَغَتْ فهو ساعات وَقْت التحويل فاقسِمْها على خمسة عشر وزِدْ عليها مَطالع جُزْء الشمس في الفلك المستقيم واعرِفْ به الطالع ووَسَط السماء كالعادة. ثمّ ادخُل بعَدَد السنين التامَّة في جداول حَرَكة القمر والكواكب في سني التحويل وخُذْ ما بإِزاء ذلك فما حصَل \Ar{224}من زيادة اوساط الكواكب والعَقْد امّا في القمر وحاصَّته والعَقْد فإِنّك تزيد ما حصَل لكلّ واحد منها على وَسَطه في الاصْل وامّا الثلثة \Fo{f. 152r.}العَلَوِيَّة فزدْه على اوساطها في الاصْل وانقُصه من حاصّة\PrNote{1}{224}{God. \AR{حصة}} كلّ واحد منها في الأصْل. وامّا الزُّهَرَة وعُطارِد فتزيد ما يحصُل لكلّ واحد منهما على حاصّته في الأَصْل وامّا أوْساطهما فإِنّها مثل وَسَط الشمس فإِذا فعَلْت ذلك قَوَّمْتَها كالعادة واعلَم أنّ اوقات التحاويل تنقُص في كلّ مائة سنة وستّ سنين\PrNote{2}{224}{Cod. \AR{وستين سنه}} يومًا واحدًا فكلَّما تجاوَزَتْ مائة وستّ سنين\PrNote{3}{224}{Cod. \AR{وستين}} فانقُص من الايّام الماضية\Ln{5} من الشهر الذي للأصْل يومًا واحدًا أبَدًا إِن شاء اللّٰه وهذا لا يتهيَّأُ في المواليد وإِنَّما يتهيّأُ في أعْمار المُدُن والدُّوَل والمِلَل عند الحاجة الى تحويلها إِن شاء اللّٰه تعالى.

\ArHead{\LR{F}}{57F}{باب تَسْيِير الدَّرَجات من حَيْث شِئْتَ الى حيْث احبَبْتَ بالتقريب\Ln{10}}{F. \86\050\86\047\86\050 \86\052\86\116\86\063\86\122\86\112\86\120\86\112\86\061 \86\047\86\104\86\057\86\116\86\121\86\061\86\116\86\054\86\047\86\052 \86\105\86\106 \86\055\86\116\86\112\86\122\86\053 \86\064\86\120\86\046\86\122\86\052\86\116 \86\047\86\104\86\111 \86\055\86\112\86\122\86\053 \86\047\86\055\86\050\86\116\86\050\86\122\86\052\86\116 \86\050\86\047\86\104\86\052\86\102\86\061\86\112\86\050}{F}

واعلَم أنّ هذا التسْيِير هو ما شرَحه بطلميوس في تسيُّر الهَيْلَاج وسمَّى المَطالع فيه الجُوِي راسْت\PrNote{4}{224}{Cod. semper \AR{جواراسب}} فقال جُوِي راسْت الجَدْي وهي مطالع الفلك المستقيم وجُوِي راسْت البَلَد وهي مطالع البَلَد وهو تعديل بُعْدها عن الاوتاد إِن شاء اللّٰه تعالى. قال اذا اردتَّ تَسْيِير دَرَجة مّا الى مَوْضِع مّا فانظُر الى الدرجة التي تُريد أن تَسِير منها وهي الدرجة الأُولَى والى الدرجة الثانية التي تُريد ان تَسير اليها وهي الأُخْرَى ثمّ أَسْقِطْ مَطالع فلك مستقيم الدرجة الأُولَى من مطالع فلك مستقيم الدرجة الثانية وما\Ln{15} بَقِيَ فهي الفَضْلَة الأُولَى فاحفَظْها ثمّ أَسْقِطْ مطالع الدرجة الأُولَى في الإِقْليم من مَطالِع الدرجة الثانية في ذلك الاقليم على نحو ما فعَلْت اوّلًا بها في مطالع الفلك المستقيم وما بَقِيَ فهي الفَضْلة الثانية فاحفَظْها ايضًا ثمّ تأْخُذ فَضْل ما بين الفَضْلة الأُولَى والفضْلة الثانية وتعلَم لِمَن الفضل منهما ألِلْفَضْلة الأُولَى أمْ لِلْفَضْلة الثانية فاحفَظْها وبَيِّنْ بٱسْمها \Fo{f. 152v.}وهي فَضْلة الفَضْلَتَيْن ثمّ خُذْ بُعْد الأُولَى عن درجة الوَتَد الذي قَبْلَه فإِن كان الوَتَد الذي قَبْلَه العاشِر فسَمِّ هذا البُعْد من نصف قوْس النهار وخُذْ ذلك\Ln{20} الٱسْم من فضْلة الفضلتَيْن فما كان فهو الحاصِل ثمّ انظُر فان كان الفَضْل للفَضْلة الأُولَي فانقُص الحاصل من الفضلة الأُولَى وان كان الفضل للفضلة الثانية فزِدِ الحاصل عليها فما كان من الفَضْلة الاولى بَعْدَ الزيادة \Ar{225}عليها او النقصان منها فهو عَدَد دَرَجات التَّسْيِير إِن شاء اللّٰه فإِن كان الوَتَد الذي قَبْلَه الرابع فخذْ ما بين الدَّرَجة التي تَسِير منها وبين درجة الرابع وسَمِّ ذلك من نصف قوْس الليْل وخُذْ ذلك الٱسْم من فَضْلَة الفَضْلَتَيْن فما كان فهو الحاصِل ثمّ انظُر فإِن كان الفضل للفضلة الأُولَى فانقُص الحاصل من الفضلة الأُولَى وان كان الفضل للفضلة الثانية فزد الحاصِل عليها اعني على الفضلة الأُولَى فما كان من الفضلة الأُولَى بَعْدَ الزيادة عليها او النُّقْصان منها فهو عَدَد دَرَجات التسيير. فإِن كان الوَتَد الذي\Ln{5} قَبْلَه الطالع فخُذْ البَيْن الذي بين الجزء الطالع وبين الدرجة التي تَسِير منها فما كان فانسِبْه من نِصْف قوْس الليْل وخُذْ بقَدْر تلك النِّسْبة من فَضْلة الفضلتَيْن فما كان فهو الحاصِل فاحفَظْه ثمّ انظُر فان كانت الفضلة الثانية اكثر من الفضلة الأُولَى فانقُص الحاصل من الفضلة الثانية فان كانت هي الاقلّ فزد الحاصل على الفضلة الثانية فما كان من الفضلة الثانية بعد الزيادة او النُّقْصان فهو عَدَد درجات التَّسْيير. فان كان الوَتَد الذي قَبْلَه السابع فخذ البُعْد الذي بين الدرجة التي تسير منها وبين درجة\Ln{10} الوَتَد السابع فانسِب ذلك من نِصْف قَوْس النهار \Fo{f. 153r.}وخُذْ بقَدْر تلك النِّسْبة من فضلة الفضلتَيْن فما كان فهو الحاصل فاحفَظْه ثمّ انظُر فإِن كانت الفضلة الثانية اكثر من الفضلة الأُولَى فانقُص الحاصل من الفضلة الثانية وان كانت الفضلة الثانية اقلّ من الفضلة الأُولَى فزد الحاصل عليها فما كان من الفضلة الثانية بَعْدَ الزيادة عليها او النقصان منها فهو عَدَد درجات التَّسْيير وهي الاجزاء المعدَّلة الممزوجة من مَطالع البَلَد والفلك المستقيم.\Ln{15}

\ArHead{\LR{G}}{57G}{باب معرِفة مطالع البروج في الفلك المستقيم بتفاضُل عشرة عشرة اجزاء واوتار هذه المطالع المنصَّفة لتسهُل\PrNote{1}{225}{Cod. \AR{ولتسهل}} المعرِفة بمطالع البُروج لكلّ بَلَد تُريد.}{G. \86\050\86\047\86\050 \86\105\86\071\86\061\86\120\86\101\86\051 \86\105\86\067\86\047\86\104\86\071 \86\047\86\104\86\050\86\061\86\110\86\054 \86\101\86\112 \86\047\86\104\86\101\86\104\86\103 \86\047\86\104\86\105\86\063\86\052\86\102\86\112\86\105 \86\050\86\052\86\101\86\047\86\066\86\117\86\104 \86\071\86\064\86\061\86\051 \86\071\86\064\86\061\86\051 \86\047\86\054\86\062\86\047\86\041 \86\110\86\047\86\110\86\052\86\047\86\061 \86\107\86\060\86\107 \86\047\86\104\86\105\86\067\86\047\86\104\86\071 \86\047\86\104\86\105\86\106\86\065\86\116\86\121\86\101\86\051 \86\104\86\052\86\063\86\107\86\117\86\104 \86\047\86\104\86\105\86\071\86\061\86\120\86\101\86\051 \86\050\86\105\86\067\86\047\86\104\86\071 \86\047\86\104\86\050\86\117\86\061\86\110\86\054 \86\104\86\103\86\104\86\121 \86\050\86\116\86\104\86\116\86\057 \86\052\86\117\86\061\86\112\86\057.}{G}

أثْبَتْنا مطالع كلّ عشرة اجزاء مُجْمَلًا مع ما قَبْلَه الى تمام تسعين في الفلك المستقيم ورسَمْنا اوتار\Ln{20} المطالع المنصَّفة تحتها. فإِذا اردْنا معرفة المطالع عمِلْنا على الرسْم المتقدِّم في صَدْر الكتاب فاخَذْنا وتر نصف زيادة النهار الاطْوَل في ذلك البَلَد فضرَبْناه في اوتار هذه العَشَرَات المرسومة تحتها فما حصل قوَّسْناه \Ar{226}فما بلَغَتِ القوْس فهو حِصّة العَشَرَات المجموعة من اختلاف النهار فسلَكْنا فيه ذلك حتّى نُجَدْوِله لجميع البروج بتفاضُل عشْرة اجزاء ففيها كِفاية فيما يُحتاج اليه من عِلْم المطالع المُفْرَدة للبَلَد ولِما وافَقَ عرضه. وهذا العَمَل بالجُدَيْوِل المرسوم تحت تربيعة مَرَاتِب المَيْل.

\ArHead{\LR{H}}{57H}{﴿ باب ﴾ اذا اردتَّ معرِفة مَسِير القمر المختلِف في الساعة لحِساب الاجتماع والاستقبال فخذ\Ln{5}}{H. \9375\077 \86\050\86\047\86\050 \9375\076 \86\047\86\060\86\047 \86\047\86\061\86\057\86\052\86\116\86\121 \86\105\86\071\86\061\86\120\86\101\86\051 \86\105\86\116\86\063\86\120\86\112\86\061 \86\047\86\104\86\102\86\105\86\061 \86\047\86\104\86\105\86\056\86\052\86\104\86\120\86\101 \86\101\86\112 \86\047\86\104\86\063\86\047\86\071\86\051 \86\104\86\055\86\120\86\063\86\047\86\050 \86\047\86\104\86\047\86\054\86\052\86\105\86\047\86\071 \86\110\86\047\86\104\86\047\86\063\86\052\86\102\86\050\86\047\86\104 \86\101\86\056\86\060}{H}

فضل ما بين الشمس والقمر المُحْكَم واعرِف ما يُقابِله في جَداول الزيادة والنُّقصان من حَرَكة القمر في الساعة وهو لكلّ درجة خاصَّةً فما كان من الدقائق فانقُصه من مسير القمر المُخْتَلِف في الساعة اذا كانت حاصَّة القمر المعدَّلة التي عرَفْتَ مسيرها\PrNote{1}{226}{Cod. \AR{مسيره}} في الساعة من \Over{\AbjadZero{}} الى \Over{صه} ومن \Over{رسه} الى \Over{شس} وزده على ذلك المسير اذا كانت تلك الحاصّة من \Over{صه} الى \Over{رسه} فما بلَغ بعد الزيادة او النقصان فهو المسير المُحْكَم فانقُص منه حَرَكة الشمس في الساعة فما بَقِيَ فهو سَبْق القمر.\Ln{10}

\end{RightToLeft}
\marks\UnMarks{\unexpanded{\AR{الجداول}}}
\input{zijtab-ar}
\Enter{la}\thispagestyle{zijfirst}\LatinHyphens
\LangTitle{VERSIO LATINA}{Opus astronomicum}{Latine versum, adnotationibus instructum a Carolo Alphonso Nallino}{Latin: Opus astronomicum, translated by C. A. Nallino}
\pagestyle{nal}\NalPart{pre}{Praefatio}{Praefatio}\NHead{P00}{\Nal{I}AL-BATTĀNĪ {\fontsize{9.5}{11}\selectfont sive} ALBATENII OPUS ASTRONOMICUM}{AL-BATT\81\000N\81\052 sive ALBATENII OPUS ASTRONOMICUM}

\noindent \Nal{III}PUBBLICAZIONI DEL REALE OSSERVATORIO DI BRERA IN MILANO. N. XL. Parte I. AL-BATTĀNĪ {\fontsize{9.5}{11}\selectfont sive} ALBATENII OPUS ASTRONOMICUM. AD FIDEM CODICIS ESCURIALENSIS ARABICE EDITUM LATINE VERSUM, ADNOTATIONIBUS INSTRUCTUM A CAROLO ALPHONSO NALLINO. PARS PRIMA VERSIO CAPITUM CUM ANIMADVERSIONIBUS. MEDIOLANI INSUBRUM PROSTAT APUD ULRICHUM HOEPLIUM REGIUM BIBLIOPOLAM IN XYSTO CHRISTOPHORIANO, NN. 58-63. 1903. \Nal{IV}ROMAE MCMIII. — Excudebat C. DE LUIGI. \Nal{V}PARENTIBVS MEIS OPTIMIS NVNQVAM SATIS MEMOR ET GRATVS D. D

\Nal{VII}§ 1, \textit{Albatenii vita}: I. de Albatenii vita testes Arabici; II. observationes in testes Arabicos. — § 2, \textit{Albatenii scripta minora}: I. de ascensionibus inter paxillos; II. de quantitatibus applicationum; III. commentarius in Tetrabiblum. — § 3, \textit{Scripta spuria}: I. Archimedis compendium; II. de instrumentis observatoriis; III. Almagesti compendium; IV. commentarius in Centiloquium V. de planetis et ascendente; VI. Almagesti parvum; VII. tria opuscula astrologica. — § 4, \textit{Opus} \textit{astronomicum}: I. operis nomen ac aetas; II. de Albatenio posteri quid senserint; III. nostra de opere astronomico sententia; IV. trigonometria Albateniana; V. operis astronomici versiones (Latina Roberti Cestrensis, Latina Platonis Tiburtini, Hispanica ignoti auctoris); VI. codices Arabici; VII. qua ratione opus Albatenianum ediderim ac Latine verterim. Conclusio.

§ 1. Albatenii vita.

I. \textit{De Albatenii vita testes Arabici.} — \Name{Albatenii} vitam narraturo etiam hodie non alii fere Arabici fontes succurrunt quam quibus \Name{D. Chwolsohn}\PrNote{1}{VII}{\textit{Die Ssabier und der Ssabismus}, St. Petersburg 1856, t. I, p. 611-15.} et \Name{M. Steinschneider}\PrNote{2}{VII}{\textit{Vite di matematici arabi tratte da un'opera inedita di} \Name{B. Baldi}, \textit{con note di} \Name{M. Steinschneider}, in Bullettino di bibliografia e di storia delle scienze matematiche e fisiche, t. V, Roma 1872, adnot. p. 450-458. Liber bis seorsum etiam editus; primum anno 1873 (108 pp.), nulla mutatione facta; postea anno 1874 (100 pp.), qua in editione nonnulla emendata et omissa, alia addita, perpauca mendose impressa sunt. Hanc alteram editionem siglo \textit{extr.} indicabo; notae Steinschneider ad Albatenium pertinentes sunt p. 26-31. Ceterum Steinschneider nonnisi textum Baldianum illustrare volebat; qua re de Albatenio non omnia quae Arabes narraverunt exposuit. — Brevissime vitam et scripta nostri narrant \Name{C. Brockelmann}, \textit{Geschichte der Arabischen Litteratur}, Berlin 1898-1902, t. I, p. 222, atque \Name{H. Suter}, \textit{Die Mathematiker und Astronomen} \textit{der Araber und ihre Werke}, Leipzig 1900, p. 45-47, nr. 89 (cf. eiusdem \textit{Nachträge und Berichtigungen}, in Abhandlungen zur Geschichte der mathematischen Wissenschaften, fasc. XIV, Leipzig 1902, p. 164).} usi sunt; novis tamen subsidiis comparatis, possunt quaedam ab Arabibus tradita rectius quam duobus illis clarissimis viris contigerit intelligi aut etiam emendari. Albateniana autem scripta nobis longe melius et certius nunc cognita sunt.

\Nal{VIII}Duo praesertim Arabum scriptores de Albatenio notitias nobis tradiderunt, \Name{an-Nadīm}\PrNote{1}{VIII}{\textit{Kitāb al-Fihrist mit Anmerkungen herausgegeben von} \Name{G. Flügel}, Leipzig 1871-1872, t. I, p. 279; \textit{Das Mathematiker-Verzeichniss im Fihrist} \textit{des} \Name{an-Nadīm} \textit{übersetzt von H. Suter}, in Abhandl. z. Gesch. der Mathematik, fasc. VI, Leipzig 1892, p. 35. — Scripsit sub finem IV saec. heg.} scilicet ac \Name{Ibn al-Qifṭī}\PrNote{2}{VIII}{In inedita « \textit{Sapientum historia} »; locus de Albatenio Arabice et Latine apud \Name{M. Casiri}, \textit{Bibliotheca Arabico-Hispana Escurialensis}, Matriti 1760-70, t. I, p. 344, et, cum aliquot additamentis ex operis codicibus Parisiensibus, apud \Name{Sédillot} in praefatione ad textum \Name{Oloug-Beg}, p. xxxi-ii. Contuli etiam codicem in Bibliotheca Regiae Academiae Lyncaeorum Romae asservatum. — Auctor mortuus est die 13 ramaḍān 646 (30 Dec. 1248).}. Haec narrant\PrNote{3}{VIII}{Quae solus \Name{Ibn al-Qifṭī} habet Italicis seu inclinatis litteris impressa sunt; quae solus \Name{an-Nadīm} uncis fractis < > inclusa; quae ad sensum melius declarandum addo uncis quadratis [ ] contenta.}:

« Abū ‘Abd Allāh Muḥammad ibn Ǵābir ibn Sinān <ar-Raqqī> al-Ḥarrānī, [cognomine] \Name{al-Battānī} notus, \textit{unus illustrium in observandis sideribus [virorum], et principum} \textit{in scientia geometriae ac astronomiae, in cognitione stellarum, in arte astrologica Est} \textit{ei insigne opus astronomicum}\PrNote{4}{VIII}{Arabice \textit{zīǵ}; cfr. quae in § 4, nr. I dicam, de hoc opere agens.}, \textit{quo Solis et Lunae observationes ab eo factae continentur et emendatio eorum motuum in libro Ptolemaei, qui Almagestum inscribitur,} \textit{constitutorum. Eo in [opere] motus quinque errantium stellarum, iuxta correctiones} \textit{quas inferre potuit, exponit simul cum reliquis sphaerae caelestis supputationibus quae} \textit{opus sunt.}

« \textit{Pars eius observationum, quas in opere astronomico memorat, anno 267 heg.}\PrNote{5}{VIII}{Perperam \Name{Ibn al-Qifṭī} 269, quia in fonte \AR{تسعة} « novem » loco \AR{سبعة} « septem » invenerat. Error in Arabica scriptura facillimus et frequentissimus. — Annus 267 heg. incepit die 11 Aug. 880 Chr., iuxta \textit{Arabicorum astronomorum} usum, quem semper in indicando initio annorum hegirae sequor. Iuxta usum civilem, die 12 Augusti.} \textit{fuerunt, pars anno 287}\PrNote{6}{VIII}{Inc. 6 Ian. 900.}. \textit{Nullus in Islamismo cognoscitur, qui eum in sideribus} \textit{exacte observandis ac eorum motibus investigandis adaequaverit.} Origine Sabius, ab [urbe] Ḥarrān. Observare coepit, iuxta quae narrat Ǵa‘far ibn al-Muktafī\PrNote{7}{VIII}{\Name{Abū ’l-faḍl Ǵa‘far Ibn al-Muktafī}, khalifae al-Muktafī (289-295 heg.) filius, valde in multis scientiis et in veterum recentiorumque sapientum historia versatus. Natus anno 294 (inc. 21 Oct. 906), mortuus mense ṣafar 377 (Iunio 987); iuvenis admodum igitur erat cum Albatenium interrogabat. Unus ex an-Nadīm fontibus (\textit{Kitāb al-Fihrist}, p. 16, 275, 269). De eo \Name{Suter}, \textit{Die Mathematiker}, p. 64-65, nr. 142; \Name{Ibn al-Qifṭī} apud \Name{Casiri} I, 422 et \Name{Sédillot} p. xiv et xlvi-vii; \Name{Abū} \Name{’l-faraǵ}, \textit{Ta’rīkh ad-duwal} edit. Ṣālḥānī, Beyrūt 1890, p. 306-307.}, \textit{ab ipso} \textit{[Albatenio ea accipiens]}\PrNote{8}{VIII}{\AR{عن لسانه}. Pro his \Name{an-Nadīm}: « dicens se illum interrogavisse, eumque respondisse quod inceperat..... ».}, anno 264\PrNote{9}{VIII}{Inc. 12 Sept. 877.}, usque ad annum 306\PrNote{10}{VIII}{Inc. 13 Iunii 918.} \textit{[pergens]}; stellas fixas in opere astronomico suo ad annum 299\PrNote{11}{VIII}{Falsum pro 267, ut in adnotationibus ad II tomum ostendam. Error in scriptura Arabica non difficilis: \AR{تسعة وتسعين} pro \AR{سبعة وستين}.} posuit. Venit Baghdād cum [gente vocata] Banū az-Zayyāt, ex incolis [urbis] ar-Raqqah, ut tributa iniuste illis\PrNote{12}{VIII}{An hoc pronomine al-Battānī quoque designetur, e textu Arabico (\AR{لهم}) non liquet.} exacta repeteret\PrNote{13}{VIII}{Arabice \AR{وورد الى بغداد..... في ظلامات كانت لهم}, a nostratibus non recte intellectum (\Name{Casiri}: « lectica vectus »!). Cfr. \Name{Dozy}, \textit{Supplément aux dictionn. arabes} II, 291, s. v. \AR{في}; de peculiari sensu vocis \AR{مَظْلَمَة} vel \AR{ظُلَامَة} vide \textit{Glossarium ad Annales} \Name{aṭ-Ṭabarī}, p. cccxlii, s. v. \AR{ظلم}.}. Inde rediens, in itinere obiit in Qaṣr al-Ǵiṣṣ anno 317\PrNote{14}{VIII}{Inc. 13 Febr. 929.}. Eius opera haec sunt: Opus astronomicum\Nal{IX} in duabus editionibus, <priore et altera; altera priore melior>. — Liber <cognitionis> ascensionum signorum <in spatiis inter quartas sphaerae caelestis>. — \textit{Liber}\PrNote{1}{IX}{\Name{An-Nadīm}: « Et nota est eius epistula... ». At postea miro modo \AR{عمله} « \textit{eum} composuit », ut apud \Name{Ibn al-Qifṭī}, loco \AR{عملها} « eam composuit ». Error negligentia ortus in fonte transcribendo, cuius \AR{كتاب} « librum » antea in \AR{رسالة} « epistulam » mutaverat. Ergo quae \Name{Steinschneider} et \Name{Suter} coniecerunt respuenda sunt, ut in § 2, nr. II, ostendam.} <verificationis> quantitatum applicationum; eum pro Abū ’l-ḥasan Ibn al-Furāt composuit\PrNote{2}{IX}{Verba « eum pro etc. » desunt in textu \Name{Ibn al-Qifṭī} apud \Name{Casiri}, sed in codicibus Parisiensibus (apud \Name{Sédillot}) et Lyncaeorum exstant.}. — \textit{Liber Commentarii in Tetrabiblum Ptolemaei} »\PrNote{3}{IX}{Deest apud \Name{an-Nadīm}, qui tamen alio loco (p. 268, in vers. \Name{Suter} p. 20) al-Battānī iis qui Tetrabiblum explicaverint adnumerat.}.

Quae solus Ibn al-Qifṭī habet, ab historia universali \textit{at-ta‘rīf bi ṭabaqāt al-umam} inscripta, cuius auctor \Name{Ṣā‘id al-Andalusī}\PrNote{4}{IX}{Almeriae, in Hispania, natus anno 420 heg. (inc. 19 Ian. 1029); iudex Toleti, qua in urbe die 4 shawwāl 462 (16 Iul. 1070) obiit. Illius operis perpauca fragmenta supersunt.}, provenire existimo; verba enim ab « insigne opus astronomicum » usque ad « sphaerae caelestis supputationibus » refert \Name{Ḥāǵǵī Khalīfah} ex illo Ṣā‘idi opere\PrNote{5}{IX}{\Name{Haji Khalfae} \textit{Lexicon bibliographicum et encyclopaedicum, primum edidit, Latine} \textit{vertit et commentario indicibusque instruxit G. Flügel}, Leipzig-London 1835-58, t. III, p. 568, nr. 6961. Ibi pro \AR{المثبتة} « constitutorum » minus bene \AR{المبينة} « explanatorum »; falso autem \AR{واصلاحه لحركاته} loco \AR{واصلاحه لحركاتهما} (Ibn al-Qifṭī \AR{واصلاح حركاتها}). — \Name{Ṣā‘id} in opere suo Albatenium memoravisse testatur etiam nota ad unum codicum Vindobonensium Ibn al-Qifṭī, apud \Name{Chwolsohn} I, 611, adn. 1.}.

A libro illius an-Nadīm originem ducit Albatenii vita, quam in lexicon suum biographicum recepit \Name{Ibn Khallikān}\PrNote{6}{IX}{\Name{Ibn Challikan}, \textit{Vitae illustrium virorum, edidit F. Wüstenfeld}, Gottingae 1835-42, nr. 719; \textit{Wafāyāt al-a‘yān}, Kahirae, typogr. al--Waṭan, 1299 heg., t. II, p. 506-508; \Name{Ibn Khallikan’s} \textit{biographical dictionary translated by Mac} \textit{Guckin de Slane}, Paris-London 1843-71, t. IV, p. 317-20. — Auctor obiit Damasci die 26 raǵab 681 (30 Oct. 1282).}: « Abū ‘Abd Allāh Muḥammad ibn Ǵābir ibn Sinān, Ḥarrānensis origine, \textit{incola ar-Raqqah}\PrNote{7}{IX}{Haec in editione dumtaxat Wüstenfeldiana sunt.}, al-Battānī, calculator et astronomus praeclarus, auctor operis astronomici Sabii [appellati]. Sunt ei admirabiles operationes, observationesque accuratissime perfectae. Observare anno 264 coepit, usque ad annum 306 [pergens]; stellas fixas in opere astronomico suo ad annum 299 posuit. Unicus aetatis suae in arte sua; operationes eius magnam eius excellentiam vastamque doctrinam indicant. Obiit anno 317, a Baghdād rediens, loco Qaṣr al-Ḥaḍr\PrNote{8}{IX}{Al-Ḥaḍr \AR{الحضر} corruptelam esse exemplaris quo Ibn Khallikān usus est, loco veri nominis, \AR{الجص} al-Ǵiṣṣ, sub finem § 1 ostendam.} appellato. Eum islamiticam fidem amplexum esse non comperi; sed nomen eius [Muḥammad] eum Muslimum factum esse indicat. Eius scripta haec sunt: Opus astronomicum, in duabus editionibus, prior et altera; altera melior. — Liber cognitionis ascensionum signorum in spatiis inter quartas sphaerae caelestis. — Epistula de \textit{quantitate} \textit{applicationum. — Liber quo explanarit}\PrNote{9}{IX}{Ita ed. Wüstenfeld et versio Anglica De Slane. Editiones in Aegypto impressae \AR{فيه} omittunt, qua re sensus fit: « Liber commentarii quatuor quartarum ..... ».} \textit{quatuor quartas sphaerae caelestis. — Epistula de}\PrNote{10}{IX}{Verba Italicis seu inclinatis litteris impressa, in omnibus editionibus exstant; sed manifeste e dittographia in codice quem Ibn Khallikān prae manibus habuit, orta sunt. Quod evidentius e textu Arabico elucet, ubi verba delenda uncis includo: \AR{وكتاب معرفة مطالع البروج فيما بين ارباع الفلك ورسالة في ]مقدار الاتصالات وكتاب شرح فيه اربعة ارباع الفلك ورسالة في[ تحقيق اقدار الاتصالات وشرح اربع مقالات بطلميوس}.} verificatione quantitatum applicationum. — Commentarius Tetrabibli Ptolemaei. \Nal{X}Et alia [scripta]. [Nomen] al-Battānī vocalem \textit{a} habet post litteram \textit{B}; [at] Abū Muḥammad Hibat Allāh Ibn al-Akfānī\PrNote{1}{X}{Quem De Slane, ad fidem auctoris libri \textit{an-Nuǵūm}, anno 523 (inc. 24 Dec. 1128) mortuum dicit.} vocalem \textit{i} esse affirmat. Est nomen a B..ttān derivatum, pago (\AR{ناحية}) agri (\AR{من اعمال}) Ḥarrānensis\PrNote{2}{X}{Sequuntur nonnulla de vetustissimi oppidi al-Ḥaḍr historia.} ..... In alia historia legi eum Baghdād intrasse, postea ab ea profectum esse, ac in itinere, anno supra memorato, in Qaṣr al-Ǵiṣṣ\PrNote{3}{X}{Editiones omnes et versio De Slane hic et infra Qaṣr al-Ḥaḍr ut antea. Sed manifeste illis « \textit{in} \textit{alia historia legi} ..... » auctor notitias de Albatenio a praecedentibus discrepantes se etiam memoratas invenisse significare volebat; quod sane non fit si iterum Qaṣr al-Ḥaḍr legitur. Omnem dubitationem dirimit locus \Name{Yāqūt} statim infra ab auctore allatus, qui re vera exstat in opere: \Name{Jacut’s} \textit{Moschtarik, das ist Lexicon geographischer Homonyme, herausgegeben von F. Wüstenfeld}, Göttingen 1846, p. 348. — Celeber geographus Yāqūt die 20 ramaḍān 626 obiit (12 Aug. 1229).} obiisse. Dicit Yāqūt al-Ḥamawī in libro suo al-mushtarik inscripto: Qaṣr al-Ǵiṣṣ, prope Sāmarrā, e palatiis ab al-Mu‘taṣim exstructis. — Deus altissimus [omnia] melius scit ».

\Name{Abū ’l-fidā’}, praeclarus historiae et geographiae scriptor qui die 23 muḥarram 732 (26 Oct. 1331) summum diem obiit, in \textit{Annalibus}, s. a. 317, Ibn Khallikān sequitur, sed opus astronomicum ipse in manibus habuisse videtur\PrNote{4}{X}{Edit. Constantinopolitanae, anno 1286 heg. impressae, t. II, p. 79; quam mihi benevolentissime C. Schiaparelli suppeditavit. In editione Reiskiana (\Name{Abulfedae} \textit{Annales Muslemici, Arabice et Latine opera et studiis J. J. Reiskii}, Hafniae 1784-94, t. II, p. 358) verba Italicis litteris impressa (\AR{واسمه يدلّ على اسلامه وكذلك خطبته في زيجه قال ابن خلكان ولم اعلم انه اسلم و}) desiderantur; sed exstant quoque in codice Annalium in Bibliotheca Nationali Augustae Taurinorum asservato (nr. 57 Catalogi mei), quem rogatu meo humanissime I. Pizzi inspexit.}: « Hoc anno [317] mortuus est Muḥammad ibn Ǵābir ibn Sinān, Ḥarrānensis origine, al-Battānī, calculator et astronomus praeclarus, auctor operis astronomici Sabii [appellati]. \textit{Nomen eius eum Muslimum factum} \textit{esse indicat; item eius praefatio in opus astronomicum. Dicit Ibn Khallikān: Eum islamiticam fidem amplexum esse non comperi.} Sunt ei observationes accuratissime perfectae. Observare anno 264 coepit, usque ad annum 306 [pergens]; stellas fixas in opere astronomico suo ad annum 299 posuit. Eius opus astronomicum in duabus est editionibus, prior et altera; altera melior. Al-Battānī, cum \textit{a} post \textit{B} (vel cum \textit{i}, ut ab aliis dicitur) est nomen a B..ttān derivatum, qui est pagus agri Ḥarrānensis ».

Nullius momenti et ex Ibn al-Qifṭī hausta sunt quae \Name{Abū ’l-faraǵ} (Barhebraeus) in \textit{historia dynastiarum} narrat\PrNote{5}{X}{Ed. Ṣālḥānī p. 274. — Auctor mortuus est in urbe Marāghah, prope lacum Ūrmiyah, die 6 ǵumādà II 685 (30 Iul. 1286).}: « Anno 317 mortuus est Muḥammad ibn Ǵābir ibn Sinān Abū ‘Abd Allāh al-Battānī, e praeclaris viris in observatione stellarum. Nullus in Islamismo cognoscitur qui eius excellentiam in sideribus exacte observandis ac eorum motibus investigandis assecutus sit. Origine Sabius, ab [urbe] Ḥarrān ».

Demum \Name{al-‘Aynī}, qui Kahirae die 4 dhū ’l-ḥiǵǵah 855 (28 Dec. 1451) obiit, in chronico inedito \textit{‘iqd al-ǵumān}, omnia fere Ibn Khallikāni verba, teste \Name{Chwolsohn} I, 615, transcripsit.

Auctores omnes hucusque commemorati ab unico vetere fonte manare videntur. Diversam originem fortasse habent alii duo, qui tamen nihil fere novi dicunt; scilicet Ẓahīr ad-dīn \Nal{XI}\Name{‘Alī ibn Abī ’l-Qāsim al-Bayhaqī}, in \textit{ta’rīkh ḥukamā’ al-islām} « historia sapientum Islamismi\PrNote{1}{XI}{Fol. 9,v.-10,r. codicis Berolinensis (\Name{Ahlwardt}, \textit{Verzeichniss}, t. IX, p. 457, nr. 10052).} » paulo post 553 heg. (inc. 1 Febr. 1158) scripta, et, saeculo VII heg. (XIII Chr.), \Name{Muḥammad ibn Maḥmūd ash-Shahrazūrī} in \textit{Nuzhat al-arwāḥ wa rawḍat al-ifrāḥ} « animorum delectamentum et oblectationis horti\PrNote{2}{XI}{Fol. 146,r.-v. cod. Berolinensis (\Name{Ahlwardt} IX, 459, nr. 10055).} ». Ambo inedita; de Albatenio locos, quos in illis esse deprehenderam e magno Catalogo Ahlwardtiano codicum Arabicorum Berolinensium, Dr. Eugenius \Name{Mittwoch} libentissime in usum meum transcripsit. Quae solus ‘Alī al-Bayhaqī habet, in textu uncis fractis < > includo, in versione litteris Italicis imprimo; vocales a me, non a codicibus proveniunt: \AR{محمد بن جابر البتاني <هو محمد بن جابر بن سنان بن ثابت بن قرة الحراني> صاحب الرصد المشهور بعد ايّام المأمون وكان <حكيماً> عارفاً بتفاصيل أَجْزاء}\PrNote{3}{XI}{Al-Bayhaqī \AR{اجراء}.} \AR{علوم الحكمة وقد انفق اموالاً في الرصد وبتان قرية <في حدود}\PrNote{4}{XI}{Pro his ash-Shahrazūrī \AR{من قرى}.} \AR{> حرّان واليها يُنْسَب <محمد بن جابر}\PrNote{5}{XI}{Pro his ash-Shahr. \AR{الشيخ الفاضل}; reliqua non habet.} \AR{ومما نُقلَ عنه كُدُورة العمر في جار السَّوْء والولد العاقّ}

\AR{والمرأَة السَّيِّئة الأخلاق وقال اشياءُ لا يُسْتَقَلّ قليلُها الدَّيْن والعداوة والمرض>} « Muḥammad Ibn Ǵābir al-Battānī, \textit{scilicet Muḥammad ibn Ǵābir ibn Sinān ibn Thābit ibn Qurrah al-Ḥarrānī}\PrNote{6}{XI}{Al-Bayhaqī manifeste Sinān avum Albatenii confundit cum Sinān filio Thābit ibn Qurrah, medico, astronomo et mathematico, qui 14 annos post Albatenium obiit!}, dominus speculae\PrNote{7}{XI}{Hoc sensu \AR{رَصَد} usurpari satis colligitur e locis a \Name{Dozy}, \textit{Supplément aux dictionn. arabes}, I, 533,\textit{a} laudatis, \Name{al-Kutubī}, \textit{Fawāt al-wafayāt}, ed. altera, Būlāq 1299 heg., t. II, p. 151 (in vita Naṣīr ad-dīn, ubi pro \AR{برجيس} et \AR{البيناني} restituantur \AR{ابرخس} et \AR{البتاني}), et \Name{Ḥāǵǵi Khalīfah} III, p. 465--70, nr. 6460 sqq.} celeberrimae, post aetatem al-Ma’mūn. Erat \textit{sapiens}, in subtiliter distinguendo partes disciplinarum philosophiae\PrNote{8}{XI}{\textit{Al-ḥikmah} est philosophia sensu latissimo, speculativa nempe et naturalis; cfr. \Name{Ali Dschordschani}, \textit{Definitiones, ed. G. Flügel}, Lipsiae 1845, p. 96; \Name{at-Tahānawī}, \textit{Kashf iṣṭilāḥāt al-funūn}, Constantinopoli 1317 heg. sqq., introductionis p. 41--47. Scientiarum autem \textit{partes} sunt earum obiectum (\textit{mawḍū‘}), quaestiones singulae (\textit{masā’il}), principia fundamentalia (\textit{mabādi’}); vide \Name{at-Tahānawī}, introd. p. 8-14.} versatus. Divitias impendit in speculam. Battān vicus est \textit{in finibus}\PrNote{9}{XI}{Ash-Shahrazūrī: « e vicis ».} Ḥarrān; ab eo nomen relativum \textit{Muḥammad ibn Ǵābir}\PrNote{10}{XI}{Ash-Shahrazūrī: « insignis vir ». Sequentia non habet.} accepit. \textit{Ex iis quae [tanquam] ab illo [dicta] feruntur: Vitae afflictio est in filio non obedienti et vicino pravo et muliere malis moribus praedita. Dixit} [\textit{etiam}]: \textit{Sunt res quarum parva quantitas nunquam pauca censetur; debita pecunia, inimicitia, morbus} ».

Utrum hae sententiae ab al-Battānī proveniant, an potius ‘Alī al-Bayhaqī, ut in initio vitae, nostrum cum alio viro confuderit, iudicare non audeo.

II. \textit{Observationes in testes Arabicos.} — Restat ut Arabica haec testimonia illustremus, emendationes etiam et additamenta illis interdum inferentes.

Pauca de nominibus propriis Arabicis praemittenda sunt\PrNote{11}{XI}{Materies nec parva nec facilis; nobis necessaria dumtaxat expono. Vide \Name{Garcin de Tassy}, \textit{Mémoires sur les noms propres et les titres musulmans}, in Journal Asiatique, ser. V, t. 3, 1854, p. 422-510 (multis additionibus auctus anno 1878 iterum Parisiis impressus); \Name{T. E. Colebrooke}, \textit{On the proper names of the Muhammadans}, in Journal of the R. Asiatic Society, New Series, t. XI, 1879, p. 171-237; item Arabica commentaria in librum grammaticum \textit{Alfiyyah}, cap. \AR{العَلَم}.}. Apud Muslimos parentes liberis \textit{nomina} seu \textit{praenomina (ism)} imponunt, quorum numerus exiguus; vix centum attingunt\Nal{XII} quae frequentius usurpantur. Cognomina, seu familiarum nomina, omnino fere desunt, pro quibus solet \textit{nomen patris}, saepe etiam avi, proavi, abavi etc. indicari. Ita in nostro astronomo: Muḥammad (quod praenomen est) filius (\textit{ibn}) Ǵābir filii Sinān. Praeterea adultis non raro additur quod Arabes \textit{kunyah} appellant, seu nomen voce \textit{Abū} « pater » compositum\PrNote{1}{XII}{Longe rarius voce \textit{ibn} « filius ».}; ita in nostro: Abū ‘Abd Allāh « pater Abdallae », probabiliter quia primus eius filius nomen ‘Abd Allāh habuit\PrNote{2}{XII}{Interdum kunyah nonnisi honoris causa imponitur: \textit{Abū ’l-makārim} « nobilium facinorum pater », \textit{Abū ’l-faḍl} « pater liberalitatis », \textit{Abū ’l-futūḥ} « victoriarum pater » etc.}. Adhibentur demum quoque \textit{nomina relativa (nisbah)}, a nominibus regionum, urbium, tribuum, artium etc. tanquam gentilicia vel patronymica vel possessiva ducta; suffixo \textit{—ī}, rarius \textit{—ānī, —āwī}, formantur. Ita in nostro, al-Ḥarrānī virum indicat ab urbe Ḥarrān oriundum, aut in ea natum, aut eam incolentem; similiter ar-Raqqī hominem ad urbem ar-Raqqah quolibet modo pertinentem designat. Complures \textit{nisbah} unus vir sumere potest, ut nostro evenit (al-Ḥarrānī, ar-Raqqī, al-Battānī, aṣ-Ṣābi’). Interdum patris nisbah, sibi non bene convenientem, filius etiam accipit.

Nomen relativum, seu nisbah, al-Battānī a scriptoribus priorum quinque saeculorum hegirae explicatum non invenio. Sexto saeculo \Name{Ibn al-Akfānī}, sacrarum traditionum cognitione praestantissimus vir (\textit{muḥaddith}), nomen esse al-Bittānī efferendum, contra vulgatam lectionem, affirmat\PrNote{3}{XII}{Testibus \Name{Ibn Khallikān} iam adducto, \Name{Yāqūt} quem in adnot. 5 laudabo, et lexico \textit{Tāǵ} \textit{al-‘arūs} t. IX, p. 134. Cfr. quoque Albatenii vitam apud \Name{Abū ’l-fidā’}.}; sed unde petitum nescio an etiam docuerit. — Eodem saeculo \Name{as-Sam‘ānī}\PrNote{4}{XII}{Mortuus mense rabī‘ I 562 (Ianuario 1167).}, in celeberrimo sed adhuc inedito nominum relativorum lexico, al-Battānī non memorat, sicut clar. vir \Name{de Rosen} me docet, qui, rogatu meo, codicem Petropolitanum lexici humanissime pervolvit.

At inde ab eiusdem VI saeculi heg. medietate non desunt qui Battānī nomen a pago quodam \textit{Battān}, in tractu Ḥarrānensi, ductum censeant. Primus \Name{‘Alī al-Bayhaqī}, ut vidimus p. xi. Postea \Name{Yāqūt}, in magno Lexico geographico\PrNote{5}{XII}{\Name{Jacut’s} \textit{geographisches Wörterbuch herausgegeben von F. Wüstenfeld}; Leipzig 1866-73, t. I, p. 487. — De auctoris aetate v. supra p. x, adn. 3.}, scribit: « Battān, e pagis (\AR{نواحي}) Ḥarrān. Ex eo nomen cepit Muḥammad ibn Ǵābir al-Battānī, astronomici operis auctor, quem Ibn al-Akfānī memorat cum vocali \textit{i} post \textit{b}\PrNote{6}{XII}{In huius Lexici geographici compendio \textit{Marāṣid al-iṭṭilā‘} inscripto et a \Name{Ṣafī ad-dīn ‘Abd} \Name{al-Mu’min ibn ‘Abd al-Ḥaqq} (m. 739, inc. 19 Iul. 1338) confecto: « B..ttān ex pagis Ḥarrān » (\textit{Lexicon geographicum cui titulus est} \AR{مراصد الاطّلاع} \textit{Arabice ed. T. G. J. Juynboll}, Lugduni Batav. 1850--64, t. I, p. 125).} ».

\Name{Ash-Shahrazūrī, Ibn Khallikān} et \Name{Abū ’l-fidā’} iam attuli; \Name{adh-Dhahabī}, in Lexico nominum propriorum quae facile inter se in scriptura confunduntur\PrNote{7}{XII}{\textit{Al-Moschtabih, auctore Schamso ’d-din} \textit{Abu Abdallah Mohammed} \Name{ad-Dhahabī}, \textit{editus} \textit{a P. de Jong}, Lugduni Batavorum 1881, p. 56. — Auctor mortuus 3 Dhū ’l-qa‘dah 748, sive 4 Febr. 1348.}, dicit: « Al--Bittānī\PrNote{8}{XII}{Vocalis \textit{i} in textu Arabico impresso nescio an ex codd. auctoritate sit ab editore apposita.}. Muḥammad ibn Ǵābir ibn Sinān al-Ḥarrānī al-Bittānī aṣ-Ṣābi’, operis astronomici auctor; mortuus post [annum] 300. Bittān\PrNote{9}{XII}{In textu ambabus vocalibus littera \textit{B} instructa.} e vicis (\AR{قرى}) Ḥarrān ».

Demum \Name{al-Fīrūzābādī}, die 12 shawwāl 817 (25 Dec. 1414) mortuus, in celeberrimo lexico \textit{Qāmūs} haec habet, quibus, intra signa < >, addo explicationes commentarii quem in \Nal{XIII}illud lexicon composuit \Name{Murtaḍà az-Zabīdī}\PrNote{1}{XIII}{\textit{Tāǵ al-‘arūs}, Kahirae 1307 heg., t. IX, pag. 134.}: « B..ttān, cum \textit{i} <iuxta \Name{Ibn al-Akfānī}> vel cum \textit{a} <quae est vulgata lectio> et duplici \textit{t} <in utraque lectione>, vicus in Ḥarrān, a quo Aḥmad <ita in codicibus, sed potius, iuxta quae in at-tabṣīr\PrNote{2}{XIII}{Titulus lexici nominum propriorum inter se facile confundendorum, auctore \Name{Ibn Ḥaǵar al-‘Asqalānī}, m. 28 Dhū ’l-ḥiǵǵah 852 seu 23 Februarii 1449. Opus ineditum.} et al-mu‘ǵam\PrNote{3}{XIII}{Titulus magni lexici geographici \Name{Yāqūt}.} sunt, Muḥammad> ibn Ǵābir <ibn Sinān al-Ḥarrānī> al-Battānī <aṣ-Ṣābi’> astronomus <operis astronomici auctor; mortuus est post [annum] 800>\PrNote{4}{XIII}{Scripturae error (\AR{ثمانمائة}) loco \AR{ثلاثمائة} 300 quod recte \Name{adh-Dhahabī} habet.} ».

Sed frustra de vico aut pago Battān (Bittān) historicos et geographicos Arabum scriptores, excepto nuper adducto Yāqūt, interrogavi; frustra mappas et libros a viatoribus aetatis nostrae conscripta evolvi. Perpauca quae Yāqūt et biographi de Battān narrant talia sunt ut vehementi suspicioni locum praebeant eos nomen vici, sibi aliunde prorsus ignotum, ex ipsa nisbah al-Battānī eruisse; quod plane in lexico Yāqūtiano plus semel evenit. Et quia de Ḥarrānensi origine Albatenii nulla est dissensio, fictum vicum in vicinia celeberrimae urbis ex facili coniectura collocare potuerunt. — Ceterum nihil obstat quin Battān viam potius vel regionem urbis Ḥarrān fuisse censeamus, aut nomen al-Battānī e dialecto Ḥarrānensi sumptum. Nec nisbah Battānī necessario a \textit{Battān} ducenda, cum etiam ex aliis nominibus, ut \textit{Batt,} \textit{Battà, Battā’}, effici possit. Prudentius existimo ignorantiam nostram confiteri, quam vanis coniectationibus indulgere; sat nobis certissime constare al-Battānī eiusque genus a \textit{tractu} \textit{Ḥarrānensi} ortos esse.

Aliam sententiam \Name{Chwolsohn} I, 611 protulit: « Iuxta an-Nadīm et [Ibn] al-Qifṭī originem a Ḥarrān ducebat; sed, aperto Ibn Khallikāni testimonio, ar-Raqqah incolebat. Nos e contrario eum in Battān (Batne) natum arbitramur, ar-Raqqah incoluisse, ac propterea tantum al-Ḥarrānī vocatum esse quod Sabius fuisset; hi [i. e. Sabii] enim fere omnes illud nomen habebant ». Sabiusne fuerit noster infra videbimus; reliqua errore niti duco. Nam \Name{Chwolsohn} I, 480, \textit{Battân} putat veterum \textit{Bathnas} vel \textit{Batnas} (\Gr{Βάτναι}) esse, Osrhoënis urbem, medium fere locum inter Edessam (hodie Ūrfah) et Bīreǵik \AR{بيره‌جك} (ad Euphratem) obtinentem\PrNote{5}{XIII}{In mappa \Name{R. Kiepert}, \textit{Syrien und Mesopotamien} 1 : 850000, fol. I (adiecta operi \Name{M. von} \Name{Oppenheim}, \textit{Vom Mittelmeer zum Persischen} \textit{Golf}, Berlin 1899-1900), est 38° 27′ E Gr., 36° 58′ N. Situs antea in mappa \Name{Černik} male collocatus.}; a Macedonibus conditam, a Traiano anno 116 Chr. expugnatam. Celeberrima apud Syros nomine \RtoL{\Wd{SY}{ܒܰܛܢܳܢ}} \textit{Baṭnān}\PrNote{6}{XIII}{Urbis territorium Syri vocabant \textit{Srūg}, unde saepe apud eos memoratam invenimus \textit{Baṭnān} \textit{d-ba-Srūg} « B. quae est in Sarūg », vel \textit{Baṭnān} \textit{da-Srūg} « B. [regionis appellatae] Sarūg »; multa exempla apud \Name{J. S. Assemani}, \textit{Bibliotheca Orientalis Clementino-Vaticana}, Romae 1719-28, passim. Territorii nomen Arabes ipsi urbi simul et amplissimae planitiei ab eius austro patenti tribuerunt.}, ab Arabibus \textit{Sarūǵ} nuncupata, hodie \textit{Eskī Sarūǵ}. In \Name{Isidori Characeni} \textit{Mansionibus Parthicis}, cap. III\PrNote{7}{XIII}{\textit{Geographi Graeci minores ed. Miller}, Parisiis 1849, t. I, p. 246.}, memoratur castellum \Gr{Κοραία ἡ} \Gr{ἐν Βατάνῃ}, ubi \Gr{Βατάνη}, nomen oppidi, ad eius agrum translatum videtur\PrNote{8}{XIII}{Quid autem fuerit castellum \Gr{Κοραία} ignoratur. \Name{Mannert} illud esse \Gr{Κάρραι} i. e. Ḥarrān putabat; \Name{Ritter}, \textit{Erdkunde} t. X, p. 1118-19, prope Sarūǵ collocat, situm exacte non determinans.}; unus codicum \Gr{Βιτάνῃ} habet. Id causa fuit cur Chwolsohn Battān esse Batnas duxerit. Sed quam lubrico fundamento talis sententia nitatur inde statim elucet, quod genuina nominis forma, a Syris usurpata,\Nal{XIV} \textit{Baṭnān} erat, a qua nullo modo Arabicum \textit{Battān} oriri poterat; nunquam enim \textit{ṭ} \RtoL{\Wd{SY}{ܛ}} Syrorum ab Arabibus in \textit{t} \AR{ت} conversa est, sive vocabula Syriaca per vulgare sermonem in Arabicum recepta sunt, sive per virorum doctorum scripta\PrNote{1}{XIV}{Difficultas etiam in priore \textit{n} deperdito. — Aliud minoris longe ponderis attamen non inutile argumentum contra Chwolsohni sententiam est quod oppidum Sarūǵ, Albatenii etiam aetate, florentissimum perhibetur; vix igitur illud in tabula geographica t. II, p. 37-54, qua multae urbes non maiores Sarūgo enumerantur, Albatenius praeteriisset si in eo natus esset. Ḥarrān e contrario, unde originem saltem procul dubio ducebat, non solum non praetermisit (t. II, p. 41, nr. 152), sed ad latitudinem eius voluit peculiarem ascensionum obliquarum tabulam condere (t. II, p. 67).}.

Neque de Albatenii pueritia neque de rebus domesticis certi quidquam constat. Eum ante annum 244 heg. (inc. 18 Apr. 858) natum esse non dubito, cum anno iam 264 observare incepisset, ac tribus post annis nonnullas e praecipuis suis observationibus perfecisset. Pater eius fuisse videtur ille \Name{Ǵābir ibn Sinān al-Ḥarrānī}\PrNote{2}{XIV}{Quod primus \Name{Flügel} in adnot. ad \Name{an--Nadīm} (t. II, p. 135) feliciter coniecit. False omnino \Name{Bailly}, \textit{Histoire de l’astronomie moderne}, Paris 1779, t. I, p. 592: « On imagine que ce Geber, de qui il est fils, est le fameux Geber, le pere des Alchimistes... Si le pere eut une certaine célébrité, le fils en a une plus réelle et plus solide ».}, qui ab \Name{an-Nadīm} p. 284 (vers. Suter p. 42) inter praeclaros instrumentorum astronomicorum artifices\PrNote{3}{XIV}{Eorum novem \Name{an-Nadīm} I, 284 (vers. Suter 41-42) recenset qui Ḥarrānenses erant; his enim etiam ‘Alī ibn ‘Īsà al-Asṭurlābī adnumerandum esse ostendit \Name{aṣ-Ṣūfī}, ed. Schjellerup, p. 31. — \Name{Steinschneider}, \textit{Arabische Mathematiker und Astronomen}, in Orient. Litteratur-Zeit., t. V, 1902, col. 3-5, octo dumtaxat memorat, ‘Alī ibn ‘Īsà omisso.} memoratur. Quapropter mirum non est al-Battānī, ab ipso patre fortasse rudimentis scientiae imbutum, non solum in observandis sideribus maximam excellentiam adeptum esse, sed etiam novam eamque commodissimam sphaeram armillarem imaginatum esse.

Ḥarrān\PrNote{4}{XIV}{Ad dexteram fluvii Belīkh (arx vero ad sinistram). In mappa \Name{R. Kiepert} 39° 8′ E Gr., 36° 53′ N; latitudo Albateniana (36° 40′) iam apud \Name{al-Khuwārizmī}, eademque apud geographos Arabum seriores. De urbe qualis hodie, veteribus magnitudine et gloria amissis, exsistit, vide \Name{Ritter}, \textit{Erdkunde}, t. X (1843) et XI (1844) passim; \Name{G. P. Badger}, \textit{The Nestorian and their rituals}, London 1852, t. I, p. 340 sqq.; \Name{E. Sachau}, \textit{Reise in Syrien und Mesopotamien}, Leipzig 1883.}, in inscriptionibus Assyrio-babyloniis cuneatis \textit{Ḫarrān}, in Veteri Testamento et Syrorum libris \textit{Ḥārān}, a Romanis \textit{Carrhae} (\Gr{Κάρραι}) vocata, celeberrima fuit quondam urbs, inde ab antiquissimis temporibus praecipua sedes cultus Dei \textit{Sīn} i. e. Lunae\PrNote{5}{XIV}{Ut nunc ex inscriptionibus cuneatis elucet, etiam eius uxor Ningal, filia Ištar (seu Malkatu), filius Nusku, aliique Dii minores antiquissimo tempore Ḥarrāni colebantur.}; religioni Christianae pertinaciter obstitit, quamobrem a Syris \textit{mdītta d-ḥanpāyē} vel \textit{d-ḥanpē} « paganorum urbs » saepe nuncupata. Plena Graecarum disciplinarum atque eruditissimis hominibus liberalissimisque studiis adfluens, Deorum paganorum cultum etiam quatuor primis ab hegira saeculis servavit\PrNote{6}{XIV}{Vide laudatum opus \Name{Chwolsohn}, quo Graeca, Latina, Syria, Arabica, Iudaica de religione Ḥarrānensium testimonia summa diligentia colliguntur. Quaedam nunc esse aliter iudicanda mirum non est, cum post Chwolsohni librum editum valde aetas nostra in studiis rerum orientalium profecerit; primus tamen ille clarissimus vir incredibilem prorsus confusionem abstulit, in qua viri docti de Sabiis, Sabaeis et Mandaeis versabantur.}, dum viri docti doctrinas metaphysicas profitebantur in quibus elementa Orientalia et Graeca inter se commixta erant, ut apud Gnosticos et philosophos Alexandrinos\PrNote{7}{XIV}{Cfr. quoque \Name{Dozy}, \textit{Nouveaux documents} \textit{pour l’étude de la religion des Harraniens, mémoire posthume achevé par} \Name{De Goeje}, in Actes du 6\textsuperscript{me} Congrès international des Orientalistes, 2\textsuperscript{e} partie, section sémitique, Leyde 1885.}; Ḥarrānenses tamen, inde ab anno 215 heg., 830 Chr., ut religionem suam libere \Nal{XV}profiteri possent, annuo tantum tributo (\textit{ǵizyah}) penso quod iure Muslimico « genti libri\PrNote{1}{XV}{Ita in Qorano appellantur Christiani, Iudaei et Ṣābi’ūn, quoniam libros a Deo revelatos possidebant. Si tributum Muslimis pendant, non possunt ad Islamiticam fidem amplectendam cogi.} » imponitur, audacissima fraude \textit{Sabios}, non paganos, se esse dixerunt. Sabii (\textit{Ṣābi’} pl. \textit{Ṣābi’ūn}) enim qui in Qorano « genti libri » adnumerantur, a Ḥarrānensibus toto caelo differebant\PrNote{2}{XV}{Etiam nunc Sabios Qorani cum veteribus Ḥarrānensibus perperam confundit \Name{H. Winckler}, \textit{Arabisch-semitisch-orientalisch, kulturgeschichtlich-mythologische Untersuchung}, Berlin 1901-02, p. 90 (= Mitteilungen der vorderasiatischen Gesellschaft, VI Jahrg., 1901, fasc. IV et V).}; Elcesaitae erant et Mandaei, ambo Gnosticorum sectae qui Babyloniam praesertim incolebant et multos paganos, Iudaeos, Christianos, Persicos ritus simul acceperant\PrNote{3}{XV}{Librorum Mandaeorum doctrinas collegit \Name{W. Brandt}, \textit{Die Mandäische Religion, ihre Entwickelung und geschichtliche Bedeutung}, Leipzig 1889, et \textit{Mandaeische Schriften übersetzt und} \textit{erläutert}, Göttingen 1893; nomen \textit{Mandāyī} (pl. \textit{Mandāyē}) significat asseclas « gnosis vitae » (\textit{mandā} \textit{d-hayyē}, \Gr{γνῶσις ζωῆς}). Hodie Arabice vocantur \textit{Subbī}, plur. \textit{Ṣubbah} (cfr. pluralia \AR{الصبَاء} et \AR{الصُّبَاة} iam in Glossario ad \textit{Annales} \Name{aṭ-Ṭabarī}, p. cccxxi, s. v. \AR{صبأ}), aut \textit{Yaḥyāwī}, pl. \textit{Yaḥyāwiyyah}; aliquot vicos incolunt Mesopotamiae australis (al-‘Imārah, al-Qurnah, al-Baṣrah, Sūq ash-Shiyūkh, an-Nāṣiriyyah etc.), vix numerum 2000 attingentes, paucique etiam urbes al-Muḥammarah et al-Ḥuwayzah in Khūzistān. Qui in urbibus Dizfūl et Shushter erant, a Persis vexati ante 14 annos in Mesopotamiam migraverunt. Optima sunt quae de eorum hodiernis institutis sacris et moribus (non vero quae de eorum historia) narrat Pater \Name{Anastās al-Karmalī}, \textit{aṣ-Ṣābi’ah aw al-Mandā’iyyah}, in periodico Arabico al--Mashriq, t. III, 1900, p. 486-89, 680-85, 777-85, t. IV, 1901, p. 400-06, 550-54, 684-89, 779-84, 924-30, 1121--1126, t. V, 1902, p. 307-11, 392-96, 488-97; multos errores corrigens in quos lapsus erat \Name{N. Siouffi}, \textit{Etudes sur la religion des Soubbas ou Sabéens,} \textit{leurs dogmes, leurs moeurs}, Paris 1880.}. Quid vero hi Sabii fuissent iam vetustissimos Qorani expositores ignorasse latissime patet ex \Name{aṭ-Ṭabarī}, \textit{Ǵāmi‘} \textit{al-bayān fī tafsīr al-Qur’ān}, Kahirae (typ. al-Maymaniyyah), 1319 heg. et sqq., t. I, p. 242––243; qua re minus difficile Ḥarrānensibus fuit khalifam ipsum in errorem ducere.

Eo quod inter nomina Albatenio tributa epitheton etiam Sabii (\textit{aṣ-Ṣābi’}) est, nonnulli et Arabes et nostrates\PrNote{4}{XV}{\Name{Reiske}, in additamentis ad versionem Germanicam libri \Name{D’Herbelot}, \textit{Orientalische Bibliothek}, Halle 1785-90, pars I, s. v. Albattani: « Dieser war ein Sabier von Religion, d. h. einer von denjenigen, welche man Johannischristen zu nennen pflegt », ubi etiam Mandaeos (male interdum Christianos S. Johannis vocatos) cum Sabiis Harranensibus confundit. — \Name{J. F. Montucla}, \textit{Histoire des mathématiques}, nouv. éd., Paris an VII-X, t. I, p. 363: « Albatenius n’étoit point un musulman, mais de la religion des Sabéens ». \Name{Reinaud}, \textit{La Géographie} \Name{d’Aboulféda} \textit{traduite}, Paris 1848-83, t. I (introduction générale), p. lxii, nullo prorsus fundamento asserit: « Albateny était Sabéen, et malgré son nom de Mohammed, il mourut dans cette religion ». \Name{Steinschneider} tacet; \Name{Chwolsohn} I, 611 et 615 ad sententiam inclinat eum nunquam Islamismum esse amplexum; \Name{Brockelmann} I, 222: « war als Ṣàbier in Ḥarràn geboren »; \Name{C. Huart}, \textit{Littérature arabe}, Paris 1902, p. 294: « était un sabien de Harran »; \Name{Suter}, p. 46, nihil de Albatenii religione affirmare audet (sed eius adn. \textit{b} innititur non recta interpretatione loci de quo dixi p. viii, adn. 13). Nullus vero dubitat Albatenium natum esse Sabium.} eum \textit{Sabiorum} sectae addictum arbitrati sunt, licet, ut vidimus, iam \Name{Ibn Khallikān} et \Name{Abū ’l-fidā’} non effugisset vix id posse cum nomine Muḥammad conciliari, a Muslimis tantum usurpato\PrNote{5}{XV}{Christianos ad gentes Bogos pertinentes, in boreali Coloniae Erythraeae parte, nomina Muḥammad et Maḥmūd interdum usurpare testis quidem est \Name{C. Conti Rossini}, \textit{Tradizioni storiche dei} \textit{Mensa}, in Giornale della Società Asiatica Italiana, t. XIV, 1901, p. 86, adn. Quod duabus omnino peculiaribus causis fit; altera quod abhinc paucos annos maxima illius gentis pars islamiticam fidem amplexi sunt; altera quod adeo barbari sunt omnes, ut religionis suae, Christianae aut Muslimicae, perpaululam nec semper rectam notionem habeant.}. Difficultas dirimitur si consideremus nomina relativa\Nal{XVI} (\textit{nisbah}), ut supra monui, a patre in filium interdum transferri\PrNote{1}{XVI}{Primis hegirae saeculis saepissime tradebantur nomina derivata a vetustissima tribu Arabica unde maiores primam originem duxerant.}; Albatenium igitur Sabium appellari potuisse non ex sua religione, sed e patris et maiorum. Exempla non desunt hominum qui, licet nati sint Muslimi, ea causa \textit{an-Naṣrānī} « Christiani », \textit{al-Maǵūsī} « Zoroastriani », \textit{al-Isrā’īlī} « Israelitae » nomen susceperint. Item, VI heg. saeculo, memoratur qāḍī, seu iudex Muslimus, Muḥammad ibn Aḥmad ibn Bakhtiyār ibn ‘Alī ibn Muḥammad ibn Ibrāhīm ibn Ǵa‘far \Name{al-Mandā’ī}\PrNote{2}{XVI}{De quo \Name{Ibn Khallikān} in vita al--Ḥarīrī (ed. Wüstenfeld, nr. 546, ubi \AR{المنداني}, et vers. de Slane II, 491-93); cfr. \Name{Chwolsohn} I, 136-37, adn. Natus in urbe Wāsiṭ die 8 rabī‘ II 517 (5 Maii 1123), mortuus sub finem mensis sha‘bān 605 (initio Martii 1209).}, cuius maiores a Mandaeorum religione iam IV saeculo defecerant. Demum non impossibile est nomen Sabii ei inditum a serioribus scriptoribus fuisse nulla alia causa quam quod Ḥarrān oriundus, cuius viri docti maximam partem usque ad finem IV saec. hegirae Sabii fuerant.

Poterit quis fortasse suspicari al-Battānī sero Islamiticam fidem amplexum esse; tunc igitur pro nomine a parentibus imposito nomen Muḥammad suscepisse. At illa aetate, quantum e copiosissimis exemplis iudicare possumus, qui Islamismum amplectebantur nomen non mutabant nisi a lingua Arabica aut a religione Muslimica prorsus abhorreret. Quod sane in nominibus propriis Ḥarrānensium non eveniebat; quamobrem nec Thābit ibn Qurrah, nec eius filius Sinān, nec alii Sabii qui, iam aetate provecti, Muslimi facti sunt nomen mutavere.

Ceterum, utut res se habet, de Muslimica fide Albatenii certissimum sunt testimonium praefatio ipsius operis astronomici, qua multi Qorani versiculi laudantur, et Mahumeticae dictiones per totum librum, praesertim in fine cuiusque capitis, dispersae.

Complures Ḥarrānenses, tertio saeculo hegirae, octavo Chr., domicilium sibi in urbe \textit{ar--Raqqah} constituisse notum est, multosque eorum religionem Sabiam servasse. Erat eo tempore ar-Raqqah\PrNote{3}{XVI}{Antiquissima, ut videtur, urbs; quarto saeculo ante Chr. ineunte vel tertio exeunte, colonia Macedonum \Gr{Νικηφόριον} vocata; quarto saec. Chr. et sequentibus, usque ad imperium Muslimicum, \Gr{Καλλί}- \Gr{νικον} nomen habuit. Paulum ab occasu loci quo fluvius Balīkh in Euphratem influit. — In versione sua Plato Tiburtinus nomen recte \textit{Aracca} scripserat, in editionibus impressis \textit{Aracta} corruptum.} florentissima ad Euphratis sinistram urbs, cui tam proxima erant tria alia oppida \textit{ar-Raqqah as-sawdā’} i. e. « nigra » (ad Euphratis dexteram), \textit{Wāsiṭ ar-Raqqah} et \textit{ar-Rāfiqah}, ut saepissime nomine ar-Raqqah aggregatum harum quatuor urbium designaretur. Sexcenties ab historicis scriptoribus octavi, noni et decimi saeculi Chr. memoratur; khalifa Hārūn ar-Rashīd (786–809 Chr.), ut in ea posset frequentius commorari, palatium sibi exstruxerat, cuius ruinas anno 1836 Chesney vidit\PrNote{4}{XVI}{Non 1835 ut perperam p. 226, adn. 2, et t. II, p. 41, adn. 150 impressum. Ruinarum descriptio et urbis historia apud \Name{Ritter}, \textit{Erdkunde}, t. X (Berlin 1843), p. 1125-48, qui etiam partem ineditam operis Chesney prae manibus habuit. Perpauca, sed cum ruinarum imagine, apud \Name{Fr. R. Chesney}, \textit{Narrative of the Euphrates expedition carried on by} \textit{order of the British Government during the years} \textit{1835, 1836 and 1837}, London 1868, p. 243-44. In III mappa adiecta operi magno, sed nunquam absoluto, \Name{Chesney}, \textit{The expedition for the survey} \textit{of the rivers Euphrates and Tigris}, London 1850, vallum vetus urbis ad instar fere circuli delineatum apparet, cuius circuitus in summa boreali parte a fluminis ripa 1 $\tfrac{1}{2}$ km. circiter distat. In parte orientali urbis, 0,740 km. a ripa, sunt ruinae palatii Hārūn ar-Rashīd, 39° 3′ 58″,5 E Gr., 35° 55′ 35″ N. Observatio astronomica uno die aut duobus facta est mense Maio 1836 a Murphy (\Name{Chesney}, \textit{Narrative}, p. 244). — Urbs, circa medietatem saeculi XIX deserta fere, post annum 1880 rursus florere coepit, qua re hodie 200 domos et emporium complectitur, teste \Name{Sachau}, \textit{Am Euphrat und Tigris, Reisenotizen aus dem Winter 1897–98}, Leipzig 1900, pag. 141.}.

\Nal{XVII}Ex iis qui Ḥarrāno Raqqam migravere patrem etiam nostri astronomi fuisse non improbabile est. Ex ipso opere astronomico latissime patet al-Battānī maximam vitae suae partem illa in urbe degisse. In qua caelestia longissimo annorum spatio observavit ut elementa tabularum constitueret (p. 6, l. 2–3) ad meridianum et latitudinem illius urbis accommodata; per multos subsequentes annos diligentissime cursum Solis metiens (p. 43), solstitia et aequinoctia saepe at praesertim annis 882 et 883 determinans (p. 42, 44), anno 879–880 longitudines quarumdam fixarum constituens (p. 124), demum annis 883 et 891 eclipses Solis Lunaeque observans (p. 56, 57). — Anno tamen 901 \textit{Antiochiae} non brevi tempore commoratus est, nam in ea, astronomicis etiam instrumentis adhibitis, eclipsim Solis (23 Ianuarii) et Lunae (2 Augusti) observare potuit (p. 56, 57).

Unde falsa notitia sumpta, quae non raro a nostratibus\PrNote{1}{XVII}{\Name{Riccioli}, \textit{Almagestum Novum}, Bononiae 1651, t. II, p. xxix: « dynasta Syriae »; \Name{Halley}, in \textit{Philosophical Transactions}, 1693, t. XVII, nr. 204, p. 915: « creditur Vir Nobilis, a quibusdam etiam patriae suae Princeps »; \Name{J. F. Montucla}, \textit{Histoire des mathématiques}, nouv. éd., Paris an VII--X, t. I, p. 363: « il fut commandant pour les califes en Syrie »; \Name{J. La Lande}, \textit{Astronomie}, 3\textsuperscript{me} éd., Paris 1792, t. I, p. 123, § 355: « Albategnius, prince arabe, vivoit en 879 et 912 »; \Name{Delambre}, \textit{Astron.} \textit{du moyen âge}, p. 4: « C’était un prince de Syrie dont la résidence était à Aracte ou Racha en Mésopotamie »; item \Name{Fr. Baily}, \textit{The catalogues} \textit{of Ptolemy, Ulugh Beigh etc.}, in Memoirs of the R. Astronomical Society, t. XIV, London 1843, praefat. p. 20: « Albategnius was a prince of Syria residing at Aracte in Mesopotamia, about the close of the ninth century; but D’Herbelot considers his origin somewhat low ».} circumfertur, al-Battānī principem seu regem Syriae fuisse, ignoro; nihil huiusmodi unquam apud Arabicos scriptores inveni.

Studiis penitus intentum, eum vanas abhorruisse laudes nec gratias principum consectatum esse potest deduci ex iis quae p. 139 bonis observatoribus facienda praecipit; magis vero elucet ex ipsius summa modestia, de qua in § 4, nr. III dicam. Eum tamen magni fecisse iam homines doctos illius aetatis indicia certa sunt et epistula quam ab eo petierat Ibn al-Furāt, et eius cum Ǵa‘far ibn al-Muktafī colloquia, et eius observationes iam a Thābit ibn Qurrah memoratae (v. p. 302).

De Banū az-Zayyāt\PrNote{2}{XVII}{I. e. filii aut posteri viri appellati az-Zayyāt.} illis cum quibus al-Battānī se Baghdād contulit, nihil auctores narrant. Summopere probabile censeo eos fuisse stirpem celeberrimi Abū Ǵa‘far Muḥammad ibn ‘Abd al-Malik ibn Abān az-Zayyāt, saepe breviter Ibn az-Zayyāt nuncupati, qui humili genere natus, sed bonus poeta ac in litterarum studiis praestantissimus vir, khalifarum al-Mu‘taṣim (833–842 Chr.) et al-Wāthiq (842–847) minister (wazīr) fuit, et iussu al-Mutawakkil necatus die 19 rabī‘ I 233 heg. i. e. 2 Nov. 847\PrNote{3}{XVII}{Praeter historiae scriptores cfr. \textit{Kitāb al--Fihrist} p. 122; \textit{Aghānī} XX, 46-56 et passim; \Name{Ibn} \Name{Khallikān} ed. Wüstenfeld nr. 706 (ed. Kahirae, typ. Waṭan, 1299 heg., t. II, p. 458–63; vers. de Slane t. III, p. 249–56); \Name{al-Ya‘qūbī}, \textit{Kitāb al-buldān}, ed. de Goeje, p. 257, 262; \Name{al-Bīrūnī}, \textit{Chronol.} p. 273 (= 265 vers.); \Name{al-‘Āmilī}, \textit{al-Kashkūl}, Kahirae 1305, p. 213; \Name{Aḥmad b. Yaḥyā b. al-Murtaḍā}, \textit{al-Mu‘tazilah ed. by T. W. Arnold}, Leipzig 1902 sqq., pars I, p. 38-39. In libro \textit{Abulḳâsim ein bagdâder Sittenbild von} \Name{Muḥammad ibn Aḥmad} \Name{Abulmuṭahhar} \textit{hrsg. von A. Mez}, Heidelberg 1902, p. 74, scripto priore medietate V saeculi heg., homini se nimium iactanti dicunt: « Putasne te esse Ibn az-Zayyāt wazīrum? ». — Eius carmina (\textit{dīwān}) exstant in codice olim ad \Name{C. de Landberg}, hodie ad \textit{Yale University} in Princeton (America boreali) pertinenti (deest apud \Name{Brockelmann}).}. Eius filius Abū Mūsà Hārūn ibn Muḥammad\Nal{XVIII} ibn ‘Abd al-Malik az-Zayyāt summo studio carmina et narrationes collegit\PrNote{1}{XVIII}{\textit{Kitāb al-Fihrist} p. 123; \textit{Aghānī} V, 22 (qui locus in \textit{Tables alphabétiques} desideratur) et IX, 32-33.}; abnepos autem Abū Ṭālib Aḥmad ibn al-Ḥusayn ibn ‘Alī ibn Aḥmad ibn Muḥammad ibn ‘Abd al-Malik az-Zayyāt amicus fuit Ibn Waḥshiyyah scriptoris, cuius tradidit libros\PrNote{2}{XVIII}{E quibus celeberrima \textit{Agricultura Nabathaea}, ubi, ad Arabicam stirpem deprimendam, fabulosa de summa « Nabathaeorum » i. e. veterum Babyloniorum gloria narrantur. Si praefationi fides aliqua tribui potest, anno 291 heg. (inc. 23 Nov. 903) Ibn Waḥshiyyah librum e lingua Syriaca verterat et anno 318 (inc. 2 Febr. 930) illi Abū Ṭālib Aḥmad ibn az-Zayyāt dictaverat. Sed \Name{Nöldeke}, \textit{Noch} \textit{Einiges über die nabatäische Landwirthschaft}, in Zeitschr. d. deutsch. morgenländischen Gesellschaft, t. XXIX, 1875, p. 453-55, non improbabile putat librum pseudepigraphicum esse, eiusque auctorem Abū Ṭālib ipsum. — Longa operis fragmenta sunt etiam apud \Name{Muḥammad Rāghib bāshā}, \textit{Safīnat} \textit{ar-rāghib}, Būlāq 1282, p. 670–75 (p. 671 annus perperam 271 pro 291, i. e. \AR{سبعين} « septuaginta » loco \AR{تسعين} « nonaginta »).}, et Albatenio aliquot annis iunior.

Aetate iam longe provectus, cum 55 anni lunares, 54 fere solares, a tempore quo observare inceperat elapsi essent, mortuus est al-Battānī loco quodam \textit{Qaṣr al-ǵiṣṣ} vel \textit{Qaṣr al--ǵaṣṣ}, i. e. « Palatium gypsi », vocato\PrNote{3}{XVIII}{\Name{G. Le Strange}, \textit{Description of Mesopotamia and Baghdād written about the year 900} \textit{A. D. by} \Name{Ibn Serapion}, in Journal of the R. Asiatic Society, 1895, p. 265 et 266; \Name{M. Streck}, \textit{Die} \textit{alte Landschaft Babyloniens nach den arabischen} \textit{Geographen}, Leiden 1900 sqq., p. 211; \Name{al-Muqaddasī}, ed. de Goeje, p. 28, 54, 115; \Name{Yāqūt}, \textit{Mu‘ǵam}, ed. Wüstenfeld, IV, 110; \Name{Yāqūt}, \textit{al-Mushtarik}, ed. Wüstenfeld, p. 348; \textit{Marāṣid al-Iṭṭilā‘} II, 419. — Apud \Name{Ed. Corn. Vandyck}, \textit{Iktifā’} \textit{al-qunū‘ bi mā huwa maṭbū‘}, Kahirae 1897, p. 243, in Albatenii vita e fontibus Europaeis hausta, nomen corruptum \AR{قلعة جاص}! Sed quo modo Vandyck nomina Arabica in libris suis Arabicis deturpet satis ostendi in periodico \textit{al-Mashriq}, t. I, Bayrūt 1898, p. 811-12; alium de Albatenio errorem infra, § 4, n. VI, memorabo.}. Erat hoc unum e palatiis quae khalifa al-Mu‘taṣim (833–842 Chr.) in vicinia urbis Sāmarrā’ exstruxerat; paulum ab occasu Tigridis, ad canalem cui nomen Nahr al-Isḥāqī, et a borea palatii al-Ma‘shūq nuncupati (vel, ut hodie dicunt, al--Ma‘shūqah) cuius ruinas memorat \Name{von Oppenheim}, \textit{Vom Mittelmeer zum Persischen} \textit{Golf}, Berlin 1899–1900, t. II, p. 221. In eo, iuxta auctores quosdam, die 8 shawwāl 372 (26 Martii 983), ‘Aḍud ad-dawlah, Persidis dynasta, a patruele Bakhtiyār ibn Mu‘izz ad-dawlah interfectus est; post illud tempus palatii, probabiliter diruti, nulla mentio fit apud Arabicos scriptores. — Nomen autem \textit{Qaṣr al-ḥaḍr} in vita ab \Name{Ibn Khallikān} conscripta, nonnisi \textit{taṣḥīf}, ut Arabes aiunt, seu scripturae corruptela est fontis quo celeberrimus auctor usus erat, loco Qaṣr al-ǵiṣṣ; eo facilius orta quod vetustissimum oppidum al-Ḥaḍr\PrNote{4}{XVIII}{\textit{Hatra} apud Romanos scriptores, in deserta fere planitie quae ab austro Sinǵār et occasu Tigridis porrigitur, ad flumen Tharthār. Iam IV saec. Chr. magna ex parte diruta; insignes eius ruinae a \Name{Ross} (1836) et \Name{Ainsworth} (1840) descriptae. De urbe \Name{Ritter}, t. XI (1844), p. 466-92; \Name{M. Amari} in notis ad \textit{Solwan el Mota’ ossiano conforti politici} \textit{di} \Name{Ibn Zafer}, \textit{versione italiana}, Firenze 1851, p. 324–41; \Name{Tabari}, \textit{Gesch. der Perser und der Araber übers. v. Th. Nöldeke}, Leiden 1879, p. 33-34, adn.}, licet post Islamismum magna ex parte esset dirutum, insignem habebat locum in antiquis Arabum historiis et omnibus notum erat, alter vicus e contrario plerisque ignotus. Ipse tamen Ibn Khallikān se alio libro \textit{Qaṣr al-ǵiṣṣ} scriptum invenisse fatetur\PrNote{5}{XVIII}{De errore in editionibus et in versione Anglica dixi p. x, adn. 3.}; quam esse veram lectionem, praeter certissimum Ibn an-Nadīm, Ibn al-Qifṭī et Abū ’l-fidā’ testimonium, hoc ipsum ostendit quod nec unquam nomini al-Ḥaḍr, sexcenties ab Arabibus memorato, vox Qaṣr praemissa invenitur, nec verisimile est virum Baghdado Raqqam proficiscentem, eumque longe aetate provectum, \Nal{XIX}per ruinas al-Ḥaḍr iter fecisse, quod devium fuisset atque inter al-Ḥaḍr et ar-Raqqah ob interiecta deserta quam maxime difficillimum.
\NHead{}{§ 2. Albatenii scripta minora.}{\80\247 2. Albatenii scripta minora.}

I. \textit{Kitāb ma‘rifat maṭāli‘ al-burūǵ fī mā bayna arbā‘ al-falak} « Liber cognitionis ascensionum signorum in spatiis inter sphaerae caelestis quartas ».

Quid hic titulus significaret nostrates qui de Albatenio scripsere non intellexisse\PrNote{1}{XIX}{\Name{Chwolsohn} excipiendus, qui scripta minora al-Battānī non memorat.} mirum non est, cum apud astronomos Arabicos et Persas adhuc sua lingua editos eadem alio nomine indicentur. \Name{De Slane}, in versione \Name{Ibn Khallikān} IV, 317: « knowledge of the rising-places of the zodiacal signs in the interval between the quarters of the sphere » vertit, quibus hanc adnotationem apposuit: « This is perhaps a treatise on the mode of calculating the amplitude of the signs of the Zodiac for every latitude. Such a work would be useful for the history of spherical astronomy\PrNote{2}{XIX}{Quae \Name{Jarrett} postea transcripsit: « Among other works he [i. e. al-Battānī] wrote a treatise on the mode of calculating the amplitude of the Zodiacal signs for every latitude, which would be of use in the history of spherical trigonometry » (\Name{Abul Fazl Mubárak i ’Allámí}, \textit{The Áín} \textit{i Akbarí translated from the original Persian by} \textit{H. Blochmann and H. S. Jarrett}, Calcutta 1873––94, t. II, p. 4, adn. 3).} ». — \Name{Steinschneider} ad \Name{Baldi} p. 457, adn. 17 (Extr. p. 30): « Libro della scienza delle ascensioni dei segni del Zodiaco secondo che sono (?) nei quattro quarti della sfera »; at quid hoc esset manifeste ignoravit, cum huius libri partes putavisset scriptum Albatenianum de applicationibus et libellum de ortu triplicitatum. — \Name{Suter}, \textit{Die Mathematiker}, p. 46: « Ueber die Kenntniss der Aufgänge der Häuser nach den vier Quadranten der Sphäre ».

Ex ipso titulo clarissime elucet hoc libello idem argumentum tractari quod LV capite operis astronomici (t. I, p. 131–34) et adpendice spuria F (p. 149), calculum scilicet \textit{directionum} astrologicarum, quem satis exposui p. 313–17. An novam exactisque geometricis regulis magis consentaneam solutionem quam Ptolemaicam (attamen sufficientem) in eo proposuerit, nescio; libellus enim ad aetatem nostram non pervenit. Idem problema etiam in Commentario Albatenii in Tetrabiblum, locum obtinere debuit.

II. \textit{Risālah fī taḥqīq aqdār al-ittiṣālāt} « Epistula de verificatione quantitatum applicationum\PrNote{3}{XIX}{Pro « quantitatum », \Name{Steinschneider} ad \Name{Baldi} p. 457 (extr. p. 30): « della potenza »; \Name{Suter}: « Wirkungen ». At fortitudo seu vis (\Gr{ἐνέργεια}) astrologica semper \textit{quwwah} ab al-Battānī vocatur (t. III, p. 195, l. 3–15 et passim = t. I, p. 130); qua re t. III, p. 195, l. 8, apertissime \textit{qadr} a \textit{quwwah} distinguitur: \AR{وقوّة الاقدار القويّة} « vis fortiorum quantitatum ». — \textit{Ittiṣālāt} sensu astrologico non esse « coniunctiones » (ut \Name{De Slane, Steinschneider,} \Name{Suter} verterunt) sed « applicationes » (\Gr{συναφαί}) ex ipso LIV capite deducitur.} ».

Hoc scriptum quoque ad nos non pervenit; titulus idem est qui LIV capitis (t. I, p. 129––131), minus barbare a me t. I, p. 4 et 129 versus « de veris quantitatibus applicationum ». Primum fortasse in illo doctrinam proiectionis radiorum ad veras rationes geometricas restituerat; ceterum de epistulae argumento cfr. adnotationes meas p. 305–13.

Epistulam pro Abū ’l-ḥasan ‘Alī ibn Muḥammad ibn Mūsà ibn al-Ḥasan \Name{Ibn al-Furāt} composuit, qui, die 22 rabī‘ II 241 (9 Sept. 855) natus, ter minister fuit khalifae al-Muqtadir\PrNote{1}{XX}{Iuxta \Name{‘Arīb}, munus ministri gessit a 21 rabī‘ I 296 ad 4 dhū ’l-ḥiǵǵah 299, postea ab 8 dhū ’l-ḥiǵǵah 304 ad 26 rabī‘ II 306, demum a 20 rabī‘ I 311 ad 9 rabī‘ I 312. Parvae discrepantiae apud alios scriptores.},\Nal{XX} cuius iussu die 13 rabī‘ II 312 (19 Iul. 924) interfectus; poetis et studiorum litterarumque cultoribus summopere favit. De eo praesertim \Name{Weil}, \textit{Geschichte der Chalifen}, Mannheim 1846–51, t. II, p. 543–56; \Name{Ibn Khallikān} ed. Wüstenfeld nr. 498 (edit. Kahirae, Waṭan 1299, t. II, p. 79–85); \Name{‘Arīb}, \textit{Tabari continuatus} ed. de Goeje, passim inter p. 28 et 121; \Name{Ibn al-Athīr}, \textit{Annales} ed. Kahirae 1301–02, t. VIII, passim inter p. 3 et 57; \Name{al-Mas‘ūdī}, \textit{Prairies}, t. VIII, p. 251, 266, 272–73; \Name{an-Nadīm}, \textit{Kitāb al-Fihrist}, p. 128, l. 23, 151.

Putaverunt quidam\PrNote{2}{XX}{\Name{Steinschneider} ad \Name{Baldi} p. 457, adnot. 17 (extr. p. 30); \Name{Suter} in versione libri Fihrist p. 35 (sed p. 68, adn. 211, dubitationes non reticuit, et in \textit{Mathemat.} p. 46, optime duos libellos distinxit).} hanc epistulam non differre a libro ascensionum signorum, locum Ibn an-Nadīm, de quo p. ix, adn. 1 dixi, ita vertentes: « Liber cognitionis ascensionum signorum in spatiis inter quartas sphaerae caelestis, et notus est [etiam titulo] epistula eius de verificatione quantitatum applicationum; eum pro Abū ’l-ḥasan Ibn al-Furāt composuit ». Ita interpretati sunt ad difficultatem vitandam quae e pronomine masculino (« \textit{eum} composuit ») oritur; sed Charibdim vitantes in Scyllam inciderunt. Nam ad lectionem \AR{عمله} « \textit{eum} composuit » salvandam, opus esset et \AR{تعرف} « \textit{nota} est » in \AR{يعرف} « \textit{notus} est » mutare, et pro \AR{رسالته} « epistula eius » emendare \AR{بالرسالة} ut grammaticae Arabicae regulae postularent. Longe verisimilior mea emendatio; an-Nadīm enim \textit{libros} Albatenii antea recensuerat, nunc vero addit: « Et etiam celebris est eius \textit{epistula} etc. ». Ibn al-Qifṭī et Ibn Khallikān meam interpretationem confirmant; quae certissima fit si consideremus libro ascensionum signorum quaestionem agi a problemate applicationum toto Caelo diversam.

III. \textit{Sharḥ al-maqālāt al-arba‘ li Baṭlamyūs} « Commentarius in Tetrabiblum Ptolemaei ».

Olim in Bibliotheca Escurialensi exstitisse scimus e \textit{Bibliotheca Arabico-Hispana} \Name{Casirii}, qui, t. I, p. 399, codicem ita descripsit: « Cod. CMLXVI, nr. 2°: Commentarius in Quadripartitum Ptolemaei de Astrorum Iudiciis: subiectis Tabulis. Auctor est vir clarissimus Mohammad Ben Geber Albategnius ». At codicem nunc cum aliis deperditum esse iam monuit \Name{H. Derenbourg}, \textit{Les manuscrits arabes de l’Escurial}, Paris 1884, t. I, p. xxiv; nec reperiri potuit mense Octobri 1894, cum ego Escuriali commorarer. Mense Septembri 1901, codicibus Arabicis iterum a Bibliothecariis recognitis, nullum libri vestigium apparuit, sicut ad me Pater Pedro Blanco Soto humanissime scripsit.

Verisimile est hoc commentario praesertim mathematicas astrologiae rationes al-Battānī explanavisse; nam et « \textit{subiectae tabulae} » nonnisi ad eas inservire poterant, et auctor noster paulum indulsisse astrologiae iudiciariae deliramentis videtur.

In Bibliotheca Regia Berolinensi codex Arabicus asservatur, 124 paginas complectens et mutilus ob primum folium deperditum, cui haec est in fine subscriptio\PrNote{3}{XX}{\Name{W. Ahlwardt}, \textit{Verzeichniss der arabischen Handschriften der k. Bibliothek zu Berlin}, Berlin 1887-99, t. V, p. 273-74, nr. 5875. Codicem circa annum 800 heg. (1397 Chr.) scriptum existimat Ahlwardt.}: « Explicit \textit{liber} \textit{Tetrabibli, commentarius} \Name{al-Battānī}\PrNote{4}{XX}{\AR{تم كتاب الاربعا} (sic) \AR{شرح البتاني}.}, Dei gratia. Eum scripsit\PrNote{5}{XX}{\AR{علّقه}, de qua voce \Name{Dozy}, \textit{Supplément}, t. II, p. 161.} Aḥmad ibn Tamīm, Deo gratias ob eius beneficia agens, et praecans pro Muḥammad Propheta », etc. Catalogi \Nal{XXI}auctor de libro ita iudicat: « Hunc esse commentarium in librum Ptolemaei sic [i. e. Tetrabiblum] inscriptum, nullo modo apparet; opus per se ipsum consistens (\textit{ein selbstständiges} \textit{Werk}) videtur, atque haud dubio nonnisi pro nova redactione (\textit{Bearbeitung}) libri originalis, difficilis intellectu, habendum. Hic, ut nomen ipsum ostendit, in quatuor libros dividitur, quorum nullum in codice vestigium..... Opus multa capita (quae tamen nomine « \textit{capitis} » sunt destituta) complectitur, nullo numero insignita ».

Ut melius de libro possit iudicari, Arabicas inscriptiones capitum, quales in Catalogo Ahlwardtiano referuntur, Latine reddo, numeros capitum correspondentium \textit{Tetrabibli} addens, iuxta vulgatam et iuxta Francofurtensem editionem (cfr. p. 305, adn. 2):

De fortitudinibus (\textit{quwà}) planetarum iuxta configurationes (\textit{ashkāl}) quas cum Sole habent; I, 8 = Franc. 6.

De fortitudinibus quatuor temporum anni, deque aetatibus (\textit{asnān}) animalium; I, 10 = Franc. 8.

De fortitudinibus quatuor angulorum\PrNote{1}{XXI}{\textit{Zawāyā}; sed in opere astronomico Albatenii nonnisi \textit{awtād} « paxilli » vocantur.} et quatuor locorum horizontis; I, 11 = Franc. 8.

De signis fixis, mobilibus et bicorporibus\PrNote{2}{XXI}{Signa fixa, \Gr{ζώδια στερεά}, \textit{burūǵ thābitah}, sunt Taurus, Leo, Scorpius, Aquarius; mobilia, \Gr{τρο}- \Gr{πικά}, \textit{munqalibah}, Aries, Cancer, Libra, Capricornus; bicorpora seu communia, \Gr{δίσωμα}, \textit{dhawāt al--ǵasadayn}, Gemini, Virgo, Sagittarius, Pisces.}; I, 12 = Franc. 9.

De consociatione (\textit{ishtirāk}) signorum in aspectibus (\textit{ashkāl}); I, 14 = Franc. 11.

De signis masculinis, femineis, et de aliis eorum statibus; I, 13 = Franc. 11.

De masculino sexu (\textit{tadhkīr}) et femineo planetarum iuxta eorum situm respectu Solis et respectu etiam horizontis\PrNote{3}{XXI}{Fortasse altera pars capitis praecedentis.}.

De almugea, splendore et similibus\PrNote{4}{XXI}{In Graeco \Gr{περὶ ἰδιοπροσώπων καὶ λαμπηνῶν} \Gr{καὶ θρόνων} (var.: \Gr{τῶν τοιούτων}) « de [planetis] faciem suam peculiarem habentibus, de regis curribus et thronis (var.: et similibus) ». Iuxta \Name{Ptolemaeum}, habet suam peculiarem faciem, i. e. \Gr{ἰδιοπρόσωπος} est planeta cum eandem servat ad Solem aut Lunam figurationem (\Gr{σχηματισμός}), quam domicilium (\Gr{οἶκος}) eius habet ad eorum domicilia; ut, exempli gratia, Venus, cum de sextili aspectu a luminaribus distet, a Sole quidem vespertina, a Luna matutina, nam ita sunt eorum domicilia collocata. Arabes hanc \Gr{ἰδιο}- \Gr{προσωπία} verterunt \textit{al-muwāǵahah} « obversa facie cum aliquo esse », unde apud astrologos aetatis mediae « \textit{almugea, visio invicem faciei ad faciem,} \textit{videre facie ad faciem} ». — Fulgor seu splendor (\textit{al-inārah}, unde in Latina versione Tetrabibli ex Arabico « \textit{alchinara} ») est pro Graeco \Gr{λαμπήνη} i. e. currus seu carpentum regium. « \textit{Suis} autem \textit{regiis} \textit{curribus} et \textit{thronis} et \textit{huiusmodi} [excellentiis] tum esse [planetae] dicuntur, cum duobus aut pluribus modis antea expositis contubernales fiunt locis in quibus deprehenduntur. Nam quia tunc potissimum ipsorum vis efficacia augitur, propter similitudinem et auxilium familiaritatis homogeneae signorum, ideo \textit{suis thronis insidere} et \textit{fulgere} dicuntur » \Gr{ἐν λαμπήναις δὲ ἰδίαις λέγονται εἶναι} \Gr{καὶ θρόνοις καὶ τοῖς τοιούτοις, ὅταν κατὰ δύο ἢ κατὰ} \Gr{πλείους τῶν προεκτεθειμένων τρόπων συνῳκειωμένοι τυγ}- \Gr{χάνωσι τοῖς τόποις ἐν οἷς καταλαμβάνονται}. \Gr{τότε γὰρ μά}- \Gr{λιστα τῆς δυνάμεως αὐτῶν αὐξανομένης πρὸς ἐνέργειαν} \Gr{διὰ τὸ ὅμοιον καὶ συμπρακτικὸν τῆς τῶν δωδεκατημορίων} \Gr{ὁμοφυοῦς οἰκειώσεως, ἰδιοθρονεῖν καὶ λάμπειν λέγονται}. Ita \Name{Ptolemaeus}, cui \Name{Hephaestion Thebanus} consentit. Arabicus interpres manifeste vocem \Gr{λαμπήνη} e verbo \Gr{λάμπειν} « fulgere », quod in fine loci adducti occurrit, duxit in titulo capitis vertendo; illa vero \Gr{ἐν λαμπήναις δὲ ἰδίαις λέγονται εἶναι καὶ θρό}- \Gr{νοις} aliter eum interpretatum esse elucet ex ambabus Latinis ex Arabico versionibus: « in loco \textit{sui} \textit{gaudii et honoris} ». Vox ceterum iam antiquis obscura fuisse videtur; scholiastes quidam in Tetrabiblum: \Gr{λαμπήνη λέγεται ἡ ἕδρα ἡ ἀργυρᾶ ὑψηλή, ἐν ᾗ} \Gr{ὁ ἄρχων ἱδρυνθεὶς λαμπρότερος φαίνεται}. \Gr{θρόνος δὲ ὁ} \Gr{τούτου κατώτερος καὶ ἐκ ξύλων ἀποτελεσθείς} « \Gr{λαμπήνη} dicitur sella argentea sublimis, in qua princeps sedens splendidior apparet. \Gr{θρόνος} vero quod eo « inferius est, e lignis confectum » (apud \Name{H. van} \Name{Herwerden}, \textit{Lexicon Graecum suppletorium et} \textit{dialecticum}, Lugduni Batavorum 1902, p. 489, quem locum debeo amicissimo \Name{C. O. Zuretti}).}; I, 23 = Franc. 20.

\Nal{XXII}De congruentia (\textit{mushākalah}) triplicitatum cum regionibus terrestribus et planetis; II, 3 = Franc. II, 2.

De cognoscendis ab eclipsibus rebus in Terrae regionibus eventuris; II, 7 = Franc. 6.

De coloribus eclipsium et cometis; II, 9 = Franc. 8.

De cognitione vicissitudinum (\textit{aḥwāl}) anni\PrNote{1}{XXII}{I. e. de iis quae singulis anni temporibus eventura sunt.}; II, 10–12 = Franc. 9–11.

De significationibus (\textit{dalā’il}) quae ex metheoris (\textit{al-āthār al-‘alawiyyah}) accipiuntur; II, 13 = Franc. 12.

Cognitio rerum nativitatum et significationes ab iis capiendae; III, 1.

Cognitio gradus ascendentis in nato; III, 2.

De partitione sermonis de nativitatibus (\textit{fī qismat al-qawl ‘alà ’l-mawālīd}, \Gr{διαίρεσις} \Gr{γενεθλιαλογική}); III, 3.

De ambobus parentibus; III, 4.

De fratribus; III, 5.

De maribus et feminis; III, 6.

De generatione geminorum; III, 7.

De monstris (\textit{fī mushawwahī ’l-khilaq}); III, 8.

De iis qui non nutrientur, de iis qui non educabuntur, de iis qui educabuntur; III, 9.

De vita (\textit{al-‘umr}, \Gr{περὶ χρόνων ζωῆς}); III, 10 = Franc. 10–15.

De figura, forma (\textit{ḥilyah}) et temperamento corporis nati; III, 11 = Franc. 16.

De laesionibus (\textit{‘ilal}) et morbis (\textit{amrāḍ}) evenientibus in corpore nati\PrNote{2}{XXII}{\Gr{Περὶ σινῶν καὶ παθῶν σωματικῶν}. Differentiam inter \Gr{τὸ σῖνος} et \Gr{τὸ πάθος} Ptolemaeus ita explicat: « Laesio semel tantum corrumpit membrum aliquod, nec adfert postea cruciatus intensionem; morbus vero, aut assidue, aut per intervalla, correptos excruciat ».}; III, 12 = Franc. 17.

De animae qualitate in nato; III, 13 = Franc. 18.

De morbis animae (\textit{fī ’l-āfāt an-nafsāniyyah}); III, 14 = Franc. 19.

De prosperitate (\textit{bakht}) nati quoad divitias; IV, 1 = Franc. IV, 2.

De prosperitate nati quoad dignitatem (\textit{ḥiẓwah}); IV, 2 = Franc. 3.

De qualitate magisterii et artis nati (\textit{fī ḥāl ṣinā‘at al-mawlūd wa ‘amalihi}); IV, 3 = Franc. 4.

De filiis; IV, 5 = Franc. 6.

De amicis, inimicis et servis; IV, 6 = Franc. 7–8.

De migratione (\textit{ghurbah}) et itineribus; IV, 7 = Franc. 9.

De genere mortis nati (\textit{fī maniyyat al-mawlūd}); IV, 8 = Franc. 10.

De temporum ad [vitam] nati pertinentium divisione (\Gr{περὶ χρόνων διαιρέσεως}); IV, 9 = Franc. 11.

Ergo, nisi aliquot folia exciderint aut nonnullae inscriptiones Ahlwardt effugerint, haec tantum Tetrabibli capita omissa videntur, praeter septem priora folio aut foliis certe deperditis contenta: I, 9, 15–22; II, 1, 2, 4, 5, 6, 8; IV, 4. Iuxta catalogum Ahlwardtianum, caput I, 8 incipit: « Recipiunt Luna et tres planetae superiores incrementum », quod sane cum \Nal{XXIII}textu Graeco et ambabus Latinis versionibus ex Arabico congruit. — Capitis de filiis (IV, 5) prima verba sunt: « oportet ut quoad filios inspiciamus planetas qui sunt in loco »; apud Ptolemaeum: « Quoniam, post matrimonium, de filiis est tractandum, oportet ut inspiciamus planetas qui sunt in loco ». Codex igitur prima Ptolemaei verba non habet; at non habet quoque caput praecedens (IV, 4), quo de matrimonio agebatur. — Ultima codicis verba in Tetrabiblo non invenio: « Oportet nos ita etiam per duodecim zodiaci signa in annis operari. Dicunt alii: Sumes quotidie [intervallum] a Sole ad Lunam, idque proiicies ab ascendente originis nati, [quod?] pro nato eo die determinabis loco partis Fortunae ». Investigandum esset an haec ad adpendicem aliquam pertineant. — Demum nullum habetur \textit{tabularum} vestigium, quas Casiri in codice Escurialensi commentarii Albateniani viderat. Suspicioni etiam locum dat vox \textit{zawāyā}, nunquam illo sensu in opere astronomico occurrens, ut pag. xxi, adn. 1, monui.

Descriptione igitur Ahlwardtiana et his omnibus perpensis, pro verisimili habeo codicem Berolinensem nonnisi longissima excerpta e Tetrabiblo complecti, nihilque ad al-Battānī pertinere. Fortasse compositor ea omnia e Tetrabibli exemplari sumpserat quo etiam Albatenii commentarius continebatur; inde mira codicis Berolinensis subscriptio.

Commentarium Albatenianum ignoravit \Name{‘Alī ibn Riḍwān} (Haly Heben Rodan), qui aperte testatur se nullam « glosam » unquam in Tetrabiblum vidisse\PrNote{1}{XXIII}{Loca collegit \Name{Steinschneider} ad \Name{Baldi}, p. 471–72 (extr. p. 42, sed longe brevius). ‘Alī ibn Riḍwān, Aegyptius, anno 453 (inc. 25 Ian. 1061) mortuus est.}. Non ita vero Abū ’l-ḥasan ‘Alī \Name{Ibn Abī ’r-Riǵāl}; narrat enim\PrNote{2}{XXIII}{\Name{Albohazen Haly filii Abenragel} \textit{de iudiciis astrorum libri octo, doctorum aliquot virorum opera in Latinum sermonem conversi, postremo a barbarie vindicati et puritati} \textit{linguae donati per A. Stupam}, Basileae 1571, lib. VIII, cap. I, p. 352. Circa medietatem XI saec. Chr. scripsit.}: « Etiam sunt aliqui sapientum primorum, qui accipiunt has omnes significationes\PrNote{3}{XXIII}{I. e. prognostica maiorum eventuum seu « accidentium », ut sunt epidemiae, pluviae, ubertas aut caritas annonae, terrae motus etc.} ab eclipsibus quae accidunt in annis coniunctionum planetarum, commiscendo eas cum revolutionibus annorum: in qua opinione est \Name{Ptolemaeus}, eiusque maior fiducia est in omnibus istis iudiciis: cui subscribit \Name{Mahomet} \Name{filius Geber Albategni}, et omnes illi qui sequuntur viam Ptolemaei ».
\NHead{}{§ 3. Scripta spuria.}{\80\247 3. Scripta spuria.}

Exstant nonnulla Latine scripta, ab Arabicis scriptoribus nunquam memorata, quae Albatenio aut ab ipsis codicibus aut a viris doctis aetatis nostrae perperam tributa sunt. Arabica nomina incredibili prorsus modo a Latinis aetatis mediae corrupta esse notum est, qua re saepe auctores diversissimos inter se confundi. Ita \Name{Ibn al-Baṭrīq} medicus factus est \textit{Albaterich, Albaterius}, indeque interdum \textit{Albatenius}\PrNote{4}{XXIII}{Ita apud \Name{Baldi} aliosque; vide \Name{Steinschneider} p. 451–52 (extr. 26–27).}. Nec semper e solis scripturae erroribus confusio provenit. Codex Latinus nr. 16658 Bibliothecae Nationalis Parisiensis, XIII saeculo exaratus, Tabulas Toletanas Arzachelis (az-Zarqālī) complectens, inscribitur: « \textit{Doctrina tabularum secundum} \Name{Arzerchel Hyspanum}, \textit{qui dictus est} \Name{Albaitegni}\PrNote{5}{XXIII}{\Name{L. Delisle}, \textit{Inventaire des manuscrits} \textit{latins de la Sorbonne}, in Bibliothèque de l’École des Chartes, 31\textsuperscript{me} année, 1870, p. 157. Errorem iam animadverterat \Name{F. Wüstenfeld}, \textit{Die Uebersetzungen arabischer Werke in das Lateinische seit dem} \textit{XI Jahrhundert}, in Abhandlungen der k. Gesellschaft der Wissenschaften zu Göttingen, hist.-philol. Classe, t. XXII, 1877, p. 79.} »; eaedemque\Nal{XXIV} tabulae in codice Vaticanae Bibliothecae, Ottob. 309, hoc titulo insigniuntur: « \textit{Canones} \textit{astronom.} \Name{Albategni}\PrNote{1}{XXIV}{Apud \Name{M. Steinschneider}, \textit{Études sur} \textit{Zarkali et ses ouvrages}, § 21, in Bullettino di bibliografia e di storia delle scienze matematiche e fisiche, t. XX, Roma 1887-88, p. 13.} ». \Name{Albertus Magnus} e converso, in \textit{Speculo} suo \textit{Astronomico}, al-Battānī certissime indicans loquitur de « \Name{Azarchele Hispano}, \textit{qui dictus est} \Name{Albategni}\PrNote{2}{XXIV}{\Name{Alberti Magni} Ratisbonensis Episcopi \textit{Opera, recognita per P. Jammy}, Lugduni 1651, t. V, p. 657 (\textit{Speculi} cap. II).} ».

Praeterea Albatenio interdum haec false tributa sunt:

I. \textit{Operum Archimedis compendium.} In catalogo inscripto \textit{Libri imprimendi in lingua} \textit{Arabica Romae in typographia Serenissimi Magni Ducis Hetruriae cui praeest Io. Bapt.} \textit{Raymundus}, memorantur « \textit{Archimedis opera geometrica in compendium redacta per} \Name{Albettam} »\PrNote{3}{XXIV}{In \Name{Ph. Labbei}, \textit{Nova Bibliotheca manuscriptorum librorum}, Parisiis 1653, p. 256; iterum apud \Name{G. Libri}, \textit{Histoire des sciences mathématiques en Italie}, Paris 1838-41, t. I, p. 245. — I. B. Raymundus (Raimondi), Cremonae anno circiter 1540 natus, post 1610 mortuus.}, quod nomen est ex \Name{Alheitam} = [\Name{Ibn}] \Name{al-Heytham}\PrNote{4}{XXIV}{De quo, anno 430 heg. exeunte (1039 Chr.) mortuo, \Name{Suter}, \textit{Mathematiker}, p. 91-95, nr. 204, et \textit{Nachträge und Berichtigungen}, p. 169-170.} corruptum. At \Name{Baldi} (n. 1553, m. 1617), \Name{Montucla}\PrNote{5}{XXIV}{\textit{Histoire des mathématiques}, nouvelle édition, Paris an VII-X, t. I, p. 409.}, \Name{Wenrich}\PrNote{6}{XXIV}{\textit{De auctorum graecorum versionibus et} \textit{commentariis Syriacis, Arabicis, Armeniacis, Persicisque commentatio}, Lipsiae 1842, p. 195.}, \Name{Chwolsohn} (t. I, p. 613), et \Name{Steinschneider} ad Baldi p. 458 (extr. 31) putaverunt esse \textit{Albettani} legendum, nostrumque astronomum fecere illius compendii auctorem. Ipse tamen \Name{Steinschneider} postea\PrNote{7}{XXIV}{\textit{Die arabischen Uebersetzungen aus dem} \textit{Griechischen}, in Zeitschr. d. deutsch. morgenl. Gesellsch., t. L, 1896, p. 178–79, § 100, nr. 12.} rem in dubium vocavit, nomenque Ibn al-Haytham recte suspicatus est in illo \textit{Albettani} (vel potius \textit{Albettam}, ut in catalogo est) latere.

II. Vindobonae codex miscellaneus Latinus exstat, quo, praeter alia scripta, hoc \textit{Tabulae} \textit{codicum manu scriptorum praeter graecos et orientales in Bibliotheca Palatina Vindobonensi asservatorum}, Vindobonae 1864–75, t. IV, p. 77, recensent: « Nr. 2528 ..... 12) f. 75,\textit{a}–76,\textit{b} \Name{Albategnius}, \textit{Tractatus de instrumentis observatoriis quae in Almagesto ponuntur.} Incip.: \textit{Almagesti abbreviato libro primo.} — Expl.: \textit{usque ad medium lunam quae relinquitur} ».

Hunc libellum, trium tantum paginarum, iam \Name{Steinschneider} ad Baldi (nonnisi in extr. p. 31) memoravit, iudicans: « Dubito molto, che questo trattato sia d’Albattani\PrNote{8}{XXIV}{Et \textit{Die arabischen Uebersetzungen}, p. 206, § 114: « Das lateinische ms. Wien 5258..... ist noch zu untersuchen ». Perperam utrobique « abbreviatio » loco « abbreviato » Steinschneider impressit.} ». Cui sententiae libenter subscribo; opusculum excerpta ex Almagesto aut summum ex ultimo Albatenii capite praebere censeo.

III. \textit{Almagesti compendium.} — De Ptolemaeo disserens, \Name{Ibn al-Qifṭī} (apud \Name{Casiri} I, 384) iis qui Almagestum in epitomen redegerint al-Battānī adnumerat; unde factum est ut \Name{Ḥāǵǵī Khalīfah}\PrNote{9}{XXIV}{\Name{Haji Khalfae} \textit{Lexicon bibliogr. et encyclopaedicum}, t. V, p. 386, nr. 11413.}, \Name{Wenrich}\PrNote{10}{XXIV}{\textit{De auctorum Graecor. versionibus}, p. 234.} et \Name{Chwolsohn} I, 613, Albatenio etiam compendium Almagesti tribuerent. Illis tamen verbis Ibn al-Qifṭī nonnisi operi astronomico, doctrinas Ptolemaicas\Nal{XXV} complectenti, innuisse, optime \Name{Steinschneider} animadvertit\PrNote{1}{XXV}{\textit{Die arab. Uebersetzungen}, p. 205–06, § 114.}. \Name{Plato} ipse \Name{Tiburtinus} in praefatione ad suam Albatenii versionem, « cumque eius [scilicet Ptolemaei] », ait, « imitatorem perfectum inter Arabes et Albategnium depraehenderem, quique Ptolemaei prolixitatem compendiosae [sic] coartat eiusque errores emendans, quae [sic] quidem rarissimi sunt, non ipsi sed Abrachis [i. e. Hipparchi] radici imputat..... ». Similiter \Name{Rudolphus Brugensis} in praefatione qua Maslamae recensionem Planisphaerii Ptolemaei a se ex Arabico anno 1144 Latine redditam instruxit: « \textit{Almagesti} quidem \Name{Albeten} commodissime restringit\PrNote{2}{XXV}{Praefatio est in editione Planisphaerii contenta libro miscellaneo cui titulus: \textit{Sphaerae atque} \textit{astrorum coelestium ratio, natura et motus, ad} \textit{totius mundi fabricationis cognitionem}, [Basileae] 1536 (scripta etiam Iac. Ziegler, Procli Diadochi, Berosi et Arati complectitur). Locus a me relatus est ibi p. 229; iam notus ex \Name{Steinschneider} ad \Name{Baldi} p. 452 (in extr. p. 27 minus accurate) et in \textit{Zeitschrift für Mathematik und Physik}, t. XVI, 1871, p. 382, adn. *).} », ad opus astronomicum alludens. Item demum \Name{Albertus Magnus}, loco supra memorato: « Quod tamen in eo [i. e. Almagesti] diligentiae causa dictum est prolixe, commode restringitur ab Azarchele Hispano, qui dictus est \Name{Albategni} in libro suo, qui sic incipit: \textit{Universa}, etc. ibique corriguntur quaedam quae ipse dixit non ex errore Ptolemaei, sed ex suppositione radicis Abrachis accidisse, quae tamen contra fidem pugnare non videntur\PrNote{3}{XXV}{Ita in editione Jammy, l. c. Minus bonae lectiones mihi videntur plerumque quas dedit \Name{M.} \Name{Steinschneider}, \textit{Zum Speculum Astronomicum des Albertus Magnus}, in Zeit. f. Math. u. Phys., XVI, 1871, p. 359: « Quod autem in almagesti obligetur et in Commentario Geber tam prolixe dictum commode..... ». Melius tamen postea: « qui sic incipit: \textit{Item universa} etc...... ». Albertus ex Albatenio manare existimavit praefationem \Name{Platonis} \Name{Tiburtini}, re vera incipientem: « \textit{Inter universa liberalium artium studia} ».} ».

In gravissimum errorem, ut \Name{Steinschneider}, \textit{Die arab. Uebersetzungen}, p. 206, § 114 monuit, lapsus est \Name{Ahlwardt}\PrNote{4}{XXV}{\textit{Verzeichniss der arabischen Handschriften}, t. V, p. 141, nr. 5653.}, putans « Almagesti reformationem » (\textit{iṣlāḥ al-maǵisṭī}), recte in codice Berolinensi adscriptam notissimo Ǵābir ibn Aflaḥ, Albatenio tribuendam esse; quem errorem \Name{Brockelmann}, \textit{Gesch. d. arab. Litteratur}, Weimar 1898–1902, t. I, p. 222 repetiit.

IV. \textit{Commentarius in Centiloquium seu} \Gr{Καρπός} \Name{Pseudo-Ptolemaei}. — Memoratur a \Name{Steinschneider}, \textit{Die arabischen Uebersetzungen}, p. 212, § 118, nr. 4, qui male interpretatus est hanc notitiam catalogi \Name{Casiri} I, p. 399, cod. CMLXVI: « 2º. Commentarius in Quadripartitum Ptolemaei..... Auctor est..... Albategnius. 3º. Eiusdem tractatus de Astrologiae fructu, cum commentariis: ubi Aphorismi centum astrologici occurrunt ».

Illud \textit{eiusdem} ad Ptolemaeum, non ad Albatenium, referri latissime patet.

V. Apud \Name{W. Schum}, \textit{Beschreibendes Verzeichniss der Amplonianischen Handschriften-Sammlung zu Erfurt}, Berlin 1887, p. 591 (Quart nr. 352, III, fol. 11,v.–17,r.) opusculum Latinum memoratur a manu posteriore inscriptum: \Name{Albategni} \textit{tractatus de planetis et} \textit{ascendente}. Incipit: « Dixit Sadan: audivi Albumazar dicentem ». Explicit: « pronunciare de qua est interrogacio. Expl. ».

E primis verbis apparet titulum esse falsum. Opusculum enim Latine etiam in aliis bibliothecis occurrit; tres codices recensentur a \Name{Steinschneider}, \textit{Zur Geschichte der Uebersetzungen aus dem Indischen ins Arabische} (Zeitschr. d. deutsch. morgenl. Gesellsch., XXV, \Nal{XXVI}1871, p. 415–16), variis titulis insigniti: \textit{Liber Sadan, sive Albumasar in Sadan;} — \textit{Liber} \textit{Albumasaris qui Adan dicitur;} — \textit{Albumasar et Zadan de astrologia.} In libro \Name{Abraham Iudaei} (i. e. Ibn ‘Ezrā, Avenezra) \textit{de nativitatibus}, bis memoratur \textit{Scheden, Albumasaris discipulus}, ut \Name{Steinschneider} l. c. refert, qui (p. 415) etiam locum \Name{Ibn al-Qifṭī} antea ineditum de ‘Omar Ibn al-Farrukhān evulgavit, ubi haec occurrunt: « Narrat etiam Abū Ma‘shar [i. e. Albumasar] in libro \textit{Colloquiorum} (\textit{al-mudhākarāt}) [cuius auctor] \Name{Shādhān ibn Baḥr}, quod...\PrNote{1}{XXVI}{Eodem fere tempore hic locus prodiebat in Flügelii adnotationibus ad \textit{Kitāb al-Fihrist}, t. II, p. 111, ubi perperam \AR{بن بحران} pro \AR{بن بحر أنّ} (qua re in indice: Shādhān ibn Baḥrān).} ». Arabice liber exstat in Bibliotheca Cantabrigensi, post breves laudes Dei ita incipiens: « Haec sunt \textit{colloquia} \Name{Abū Ma‘shar} \textit{de secretis scientiae stellarum}, et \textit{interrogationes} (\textit{su’āl}) \Name{Abū Sa‘īd Shādhān ibn Baḥr} ad (\AR{عن}) Abū Ma‘shar, et \textit{responsa} (\textit{ǵawābāt}) \Name{Abū Ma‘shar} ad eum in iis in quibus respondit (\AR{بما اجابه}). Dicit Shādhān: Audivi Abū Ma‘shar dicentem.....\PrNote{2}{XXVI}{\Name{Ed. Browne}, \textit{A hundlist of the muhammadan manuscripts of Cambridge}, Cambridge 1900, p. 200-01, nr. 1028. Illius \textit{Kitāb al-mudhākarāt} mentio deest apud \Name{Suter}; habetur in Additamentis ad \Name{Brockelmann}, \textit{Gesch. d. arab. Litteratur}, t. II, p. 694. — \Name{Steinschneider} ad \Name{Baldi} p. 440 (extr. p. 15) monet librum memoratum esse ab \Name{Ibn} \Name{Nubātah}, teste \Name{Reiske} in additamentis ad d’Herbelot, censetque nostrum Shādhān eundem esse virum ac \Name{Shādhān al-Balkhī} (i. e. urbe Balkh natus, aut oriundus, aut incola) cuius verba affert \Name{Ibn Khaldūn} in \textit{Prolegomenis}, vers. de Slane, II, p. 220. Perperam autem in auctario ad \Name{Baldi}, extr. p. 94, Ibn Shādhān, in \textit{Fihrist} memoratum, etiam adducit, virum a nostro prorsus diversum.} ». — Ex eodem libro excerpta puto quae Ḥamzah al-Iṣfahānī habet de prognosticis ab astris capiendis circa islamiticae sectae victoriam super reliquas religiones: « Narrat \Name{Shādhān ibn Baḥr al-Kirmānī} se edocuisse Abū Ma‘shar quod Muḥammad ibn Mūsà al-Khuwārizmī.....\PrNote{3}{XXVI}{\Name{Hamzae Ispahanensis} \textit{Annalium} \textit{libri X, edidit I. M. E. Gottwaldt}, Petropoli et Lipsiae 1844–48, lib. X, cap. IV, p. 153–55 textus.} ». — Apud \Name{Ibn Abī Uṣaybi‘ah}, ed. Müller, Kairo–Königsberg 1884, t. I, p. 207, haec sunt: « Dicit \Name{Abū Ma‘shar} in libro \textit{colloquiorum} [cuius auctor] \Name{Shādhān} (\AR{في كتاب المذاكرات لشاذان}): Acutissimi interpretum in islamismo quatuor sunt: Ḥunayn ibn Isḥāq..... ». — Longa excerpta ita inducit \Name{al-Bīrūnī}, \textit{Chron.} p. 81–82 (= 94–96 vers.): « De hoc Abū Ma‘shar al-Balkhī refert Abū Sa‘īd Shādhān in libro \textit{colloquii} cum eo (\AR{مذاكرته}) de secretis (\AR{بالاسرار}), quod ille ..... ». — \Name{Albohazen Haly}, lib. II, cap. II, p. 54: « Albumasar quoque Dorothium secutus in hoc errore fuit, et dixit hanc eandem rationem in 3. parte libri sui, quem nominat \textit{librum rememorationum} » (ita Latinus interpres pro \textit{colloquiorum}).

Satis ex iis patet codicem Erfurtensem nullo modo ad Albatenium pertinere.

VI. In Bibliotheca Laurentiana Florentiae codex membranaceus asservatur, nota \textit{Conventi} \textit{soppressi 414} insignitus, 63 foliorum, 194 mm. altus, 140 mm. latus, et f. 1,r.–45,r. opus ignoti auctoris complectens cui tamen manus posterior hanc inscriptionem apposuit: « Incipit \textit{liber} \Name{Albategni} \textit{qui dicitur Almagesti parvum} ». Post brevem introductionem, cuius exordium: « Omnium recte philosophantium non solum visibilibus et credibilibus argumentis sed etiam firmis rationibus deprehensum est formam celi spericam esse motumque ipsius orbicularem circa terram..... », ita prosequitur: « Que cum ita sint superest ut proposita aggrediamur. — Data circuli diametro. latera decagoni. pentagoni. exagoni. tetragoni atque trianguli omnium ab eodem circulo circumscriptorum reperire ». Sex complectitur libros \Nal{XXVII}quorum argumenta cum sex priorum Almagesti congruunt; \textit{primo} enim, f. 1,r.–3,v., propositiones sunt de chordis, de mensura obliquitatis eclipticae, de Solis declinationibus et de ascensionibus rectis; \textit{secundo}, f. 4,r.–8,v., de ascensionibus obliquis, arcubus semidiurnis, horis temporalibus et aequinoctialibus, longitudine diei, angulis interceptis ecliptica et horizonte, altitudinibus etc.; \textit{tertio}, f. 9,v.–14,v., universa de motu Solis doctrina; \textit{quarto}, f. 14,v.–20,r., de mediis Lunae motibus et prima inaequalitate; \textit{quinto}, f. 20,v.–33,v., de inaequalitatibus motuum lunarium, distantiis Lunae a Terra, parallaxibus, luminarium magnitudinibus; \textit{sexto} demum, f. 34,r.–45,r., de coniunctionibus, oppositionibus et eclipsibus Solis et Lunae. Ultimum sexti libri caput est: « Flexus tenebrarum sive in solis sive in lune defectu patentes assignare ».

In singulis libris primo definitiones necessariae exponuntur; postea propositiones, adiectis semper demonstrationibus geometricis, non vero numeralibus commixtis ut in Almagesto fit. Quo modo observationes astronomicae sint faciendae interdum docetur; ita f. 3,r.: « maximam declinationem per instrumenti artificium et considerationem reperire », et f. 9,v.: « Anni quantitatem per considerationes instrumentis deprehendere ».

Liber ex Arabico translatus minime videtur; linguam Arabicam non redolet. Ignotus auctor semper elementa astronomica et rationes Albatenii adducit, quando a Ptolemaicis discrepant; eadem optime cum Platonis versione congruunt\PrNote{1}{XXVII}{Ita $\frac{1}{130}$ in longitudine anni veterum Aegyptiorum et Babyloniorum, f. 10,r.; cfr. quae dixi p. 204 et in Addendis. « Albategni » etiam laudatur f. 3,v., 10,r. (aequinoctia et magnitudo anni), 12,r. (Solis excentricitas et apogeum), 19,v (anomaliae lunaris motus), 20,r. (motus latitudinis Lunae), 29,v.–30,v. (magnitudines Solis et Lunae per eclipses deductae), f. 36,r.–v. (coniunctionum apparentium supputatio), 37,r.–38,r. (termini eclipsium Solis et Lunae), 39,r.–v. (eclipsium quantitates). Ex Albatenio procul dubio manant quae de tabulis parallaxium Theonis (« Theun ») narrantur f. 32,v.}. Interdum etiam \textit{Tabulas Toletanas} Arzacelis (az-Zarqālī) memorat. Nullum dubium est hunc librum eundem esse quem \Name{Albertus Magnus}, l. c., post Ptolemaeum et Albatenium commemoratos, ita describit: « Ex his quoque duobus libris collegit quidam vir librum secundum Euclidis stilum, cuius commentarium continet sententiam utriusque, Ptolemaei scilicet atque Albategni, qui sic incipit: \textit{Omnium recte philosophantium} etc. ». — Idem « \textit{Almagesti minus} » laudatum reperio a \Name{Iohanne de Capua}, in fine \textit{Canonum eclipsium} (anni 1332), quam in § 4, nr. II referam.

His perpensis, quo tempore auctor floruerit potest circiter determinari; posterior enim esse debet anno 1175, quo Gherardus Cremonensis Almagestum Latine vertit; anterior autem Alberto Magno, anno 1280 mortuo.

Idem opus, nullo auctoris nomine, invenio apud \Name{L. Delisle}, \textit{Inventaire des manuscrits} \textit{de la Sorbonne}, in Bibliothèque de l’École des Chartes, 31\textsuperscript{me} année, 1871, p. 157, nr. 16657, quo codice, post Albatenii librum, continentur (f. 82,v.–132,v.) « \textit{Almagesti minoris libri VI} ».

— Nec aliud opus, ut e primis ultimisque verbis in catalogo adductis elucet, est « \Name{Geber} \textit{astronomi commentarius in Ptolemaei librum cui Almagest inscribitur} », in duobus codicibus exstans apud \Name{W. Schum}, \textit{Beschreibendes Verzeichniss der Amplonianischen} \textit{Handschriften-Sammlung zu Erfurt}, p. 269 (Fol. nr. 383, I) et 597 (Quart nr. 356, I). Nomen Gebri (Ǵābir ibn Aflaḥ) falsum esse latissime patet ex operis collatione cum Gebri astronomia, Norimbergae 1534 impressa.

\Nal{XXVIII}VII. Tria opuscula astrologica, Latine scripta, quorum auctor \Name{Bethem} appellatur. Quinquies, quantum scio, impressa:

1.º \textit{Liber Quadripartiti} \Name{Ptholemei}. \textit{Centiloquium eiusdem. Centiloquium} \Name{Hermetis}. \textit{Eiusdem de stellis beibenijs. Centiloquium} \Name{Bethem}. \textit{et de horis planetarum. Eiusdem de significatione triplicitatum ortus.} etc. Venetiis 1493.

2.º \textit{Quadriparti.} \Name{Ptolo.} \textit{Que in hoc volumine continentur hec sunt. Libri Quadripartiti} \Name{Ptolomei}. \textit{Centiloquium eiusdem. Centiloquium} \Name{Hermetis}. \textit{Eiusdem de stellis} \textit{beibenijs. Centiloquium} \Name{Bethem}. \textit{et de horis planetarum. Eiusdem de significatione triplicitatum ortus.} etc. Venetiis 1519. — Opuscula sunt p. 108,v.–109,v.\PrNote{1}{XXVIII}{In ambabus his editionibus Tetrabiblus instructa est « glosa Haly Heben Rodan », scilicet commentario \Name{‘Alī ibn Riḍwān} (m. 453 heg., 1061 Chr.); Centiloquium Pseudo-Ptolemaei commentario \Name{Aḥmad ibn Yūsuf Ibn ad-Dāyah}, mortui post 300 heg.}.

3.º \Name{Abrahe Avenaris Iudei} \textit{astrologi peritissimi in re iudiciali opera a Petro} \textit{de Abano in Latinum traducta}, Venetiis 1507. Adiecta sunt opuscula illa f. 93,r.–96,r.; auctor scribitur \Name{Bethen}. — Huius editionis notitias hausi e \Name{Steinschneider} ad \Name{Baldi}, p. 456, adn. 17 (brevius in extr. p. 30).

4º et 5º. In collectaneis astrologicis adiectis libro: \Name{Iulii Firmici Materni} \textit{iunioris} \textit{Astronomicōn libri VIII, per Nicolaum Prucknerum nuper ab innumeris mendis vindicati}, Basileae 1533 et rursus 1551. — Ambae editiones eundem paginarum numerum eosdemque errores servant; opuscula sunt p. 89–93 (Centiloquium) et 100–102 (perperam in edd. 110–112!).

Nec infrequentes sunt codices manu exarati qui illa opuscula praebeant, auctoris nomine multifariam corrupto: \textit{Bereni, Bareni} etc., ut monuit \Name{Steinschneider} ad \Name{Baldi} 456–57 (extr. 29–30); in codice membranaceo Bibliothecae Nationalis Florentiae (\textit{Conventi soppressi I,} \textit{III, 28}), f. 103,r.–104,r., « \textit{Centiloquium Boetem}\PrNote{2}{XXVIII}{Hic codex est qui a \Name{B. de Montfaucon}, \textit{Bibliotheca Bibliothecarum manuscriptorum nova}, Parisiis 1739, t. I, p. 429, memoratur; tunc ad Bibliothecam S. Marci pertinebat.} ». — Iuxta codicem quendam Parisiensem opuscula versa sunt a \Name{Iohanne Hispalensi}, XII saeculo.

\Name{Baldi}, \Name{Steinschneider} (ad Baldi, 458 = extr. 31) et \Name{Suter}\PrNote{3}{XXVIII}{\textit{Das Mathematiker-Verzeichniss im Fihrist}, p. 67-68, adn. 211; \textit{Die Mathematiker}, p. 47.} putaverunt \textit{Bethem} seu \textit{Bethen} esse ex al-Battānī corruptum; atque libellum de triplicitatum ortu (Steinschneider) aut tria omnia (Suter) probabiliter excerpta e libro \textit{de ascensionibus signorum}\PrNote{4}{XXVIII}{\Name{Steinschneider} l. c.: « Mi pare che il trattato latino o appendice ‘ de ortu triplicitatum ’ sia preso dal libro ‘ delle ascensioni dei quarti ’, il zodiaco essendo diviso presso gli astrologi in quattro triplicità o trigoni, e così è accertato che ‘ Bethen ’ non è altro che al-Battani ».}. Ut de hac coniectura iudicemus oportet nos longius tria illa opuscula examinare. Textum praebeo editionum 1493 et 1519; littera V edit. 1507, B ambas Basileenses, F codicem Florentinum (Centiloquii) indico\PrNote{5}{XXVIII}{In editionibus annorum 1493, 1519, ambabusque Basileensibus, perperam nr. 1 apponitur primis verbis, nr. 2 primo aphorismo; qua re aphorismus centesimus numero caret.}.

\textit{Centiloquium.} — Ita exorditur: « Incipit centiloquium Bethem\PrNote{6}{XXVIII}{In V: « Incipit liber de consuetudinibus in iudiciis astrorum: et est centiloquium Bethen. breve admodum ».}. Hunc (V nunc) inchoabo librum de consuetudinibus in (F et) iudiciis (B iudicio) stellarum (V astrorum). 1. Scias quod quando planetae sunt retrogradi sunt ut vir infirmus, stupefactus, sollicitus. \Nal{XXIX}2. Cadens vero est quasi mortuus cui non est motus ». Sequuntur reliqui astrologiae aphorismi, quorum ultimus: « 100. Quando planeta infortuna erit (V infortunatus fuerit) in angulis receptus (V et receptus), dabit et applicabit quaerentis negocium: tamen accipiet ab eo quod dedit sibi: scientia receptionis est, quando fuerit planeta in domo sui (V sua), aut domo exaltationis suae salvus (F salutis) ab infortuna ».

\textit{Libellus de horis planetarum} sic orditur: « De horis planetarum et primo de hora Saturni. Cum fuerit hora Saturni bonum est emere res gravis naturae. ut ferrum, stamnum, plumbum, et omnia metalla, et lapidem, et pannos nigros, et incipere hortos fodere, et aliquas fraudes excogitare contra inimicos..... ». Similiter horae omnium septem planetarum, quorum ultimus Luna, recensentur; quibus absolutis, sequitur: « \textit{De ortu triplicitatum} et primo de ortu primae triplicitatis. Si fuerit in ortu Aries, Leo vel Sagittarius, quia ista signa sunt ignea, bonum est sub eorum ortu incipere ea quae pertinent ad ignem, sicut fornacem incendere, aurum, argentum, plumbum, stamnum, auricalcum colorare..... ». Quatuor omnibus triplicitatibus ita recognitis, brevissima adpendix subsequitur: « De hora Saturni et signo eius ascendente. Haec [sic] tantum diligentius est attendendum quod si fuerit hora Saturni, et signum Saturni ascendat, mirabile est facere omnia quae dicta sunt de horis Saturni: et idem intellige de omnibus aliis horis et signis, et si potes, concordes horas cum signis, quia optimum est. et quod diximus de Saturno, sic intellige de omnibus aliis planetis. Explicit de horis planetarum Bethem\PrNote{1}{XXIX}{B desinunt voce « planetis »; V Bethen.} ».

Haec omnia toto caelo a reliquis, iisque certis, scriptis Albatenii differre nemo est qui non videat; nec e libro ascensionum signorum inter Caeli quartas, quo de dirigendis aphetis agitur, possunt illae astrologiae iudiciariae propositiones excerptae esse, nec indoli et menti Albatenii, quales aliunde apparent, consentaneae censeri. Praeterea Iohannes \Name{Stöffler} (m. 1531), iudex in his rebus peritus, de libello ita sentit: « Babilonios [sic] secuti sunt plures astrologi viri doctissimi: et praecipue Bethen, qui de horis planetarum proprium composuit tractatum, cuius principium est: Cum fuerit hora Saturni etc.\PrNote{2}{XXIX}{\Name{Ioh. Stoeflerini} \textit{variorum astrolabiorum compositio seu fabrica, necnon eorundem} \textit{usuum ac variarum utilitatum explanatio}, [Moguntiae] 1535, f. 43,r. Mihi innotuit ex additamento \Name{B. Boncompagni} ad \Name{Steinschneider}, Baldi, p. 457 (deest in extr.). — De horarum planetarum significationibus iuxta Albumasar aliosque (non vero Ptolemaeum) vide \Name{Albohazen Haly} VII, cap. C, p. 341–42.} ». Cum principiis igitur astrologicis Ptolemaei haud consentire libellus videtur, quae tamen al-Battānī secutum esse deprehendimus\PrNote{3}{XXIX}{Praeter alia multa in hac praefatione passim dicta, cfr. p. xxiii, in fine § 2.}

Nulla igitur causa est cur astronomo nostro illa opuscula tribuamus praeter nominis auctoris similitudinem. Quod fallacissimum esse argumentum nemo qui vocabula Arabica incredibili prorsus modo a nostratibus aevi medii deturpata cognoverit negare audebit. Certissimum indicium autem Bethem vel Bethen nihil ad al-Battānī pertinere ex ipso nomine capiendum puto, ut in sequentibus ostendam.

Nominum propriorum Arabicorum duo genera sunt; alterum articulo \textit{al}\PrNote{4}{XXIX}{Littera \textit{l} ante \textit{d, ḍ, dh, n, r, s, ṣ, sh, t,} \textit{ṭ, th, z, ẓ}, in pronunciatione his litteris assimilatur; qua re \textit{aṣ-Ṣūfī} pro \textit{al-Ṣūfī}.} semper instructum, alterum articulo constanter destitutum. Alterius generis nomina propria nunquam \Nal{XXX}possunt ad alterum transduci. Firmissima autem regula fuit iis qui, aetate media, libros Arabicos Hebraice, Latine, Hispanice verterent, ergo etiam nostro \Name{Iohanni Hispalensi}, articulum propriorum nominum servandi quotiescumque in Arabico reperiretur; cuius rei certissimum testimonium sunt \textit{Albategnius, Albenait, Alcabitius, Alchindus, Alcharsi, Alchasibi,} \textit{Alchorismus, Alfraganus, Algazelus, Alhazen, Alkasem, Almansor, Almeon, Alpetragius,} \textit{Alpharabius, Anaritius, Asaphar, Azarchel} seu \textit{Arzachel, Azophi}, aliaque multa virorum nomina\PrNote{1}{XXX}{Unica exceptio \textit{Rhàzes} (\textit{ar-Rāzī}) medicus, qui occidentalibus primum per Graecorum tramitem innotuisse videtur; Graeci enim articulum Arabicum semper omittunt. Ita \Gr{Πατανῆς} pro al-Battānī.}. Quin etiam nomina voce \textit{Abū} (i. e. pater) composita interdum falso articulo instructa ab interpretibus fuere, ut \textit{Albohali, Albohazen, Albubather, Albucasis, Albumasar}.

Nec aliter in nominibus \textit{geographicis} operati sunt, quorum copiosissima exempla praebent \Name{Iohannes Hispalensis} in versione Alfragani\PrNote{2}{XXX}{\textit{Brevis ac perutilis compilatio} \Name{Alfragani} \textit{astronomi, peritissimi, totum id continens, quod} \textit{ad rudimenta astronomica est opportunum}, Norimbergae 1537, cap. IX, f. 9,r.–10,r.} et Alcabitii\PrNote{3}{XXX}{\textit{Libellus ysagogicus} \Name{Abdilazi}. \textit{id est} \textit{servi gloriosi Dei: qui dicitur} \Name{Alchabitius} \textit{ad} \textit{magisterium iuditiorum astrorum, interpretatus} \textit{a Iohanne Hispalensi}, Venetiis 1485, diff. I, cap. de significationibus signorum, f. aa7,r.–v., et diff. II, cap. I, f. bb5,r.–cc,r. — Postea pluries impressus.}, \Name{Plato Tiburtinus} in versione Tetrabibli\PrNote{4}{XXX}{Lib. II, cap. 3: \textit{Ascade} et \textit{Asaede} = \textit{aṣ-Ṣoghd} (Sogdiana), \textit{Alhabei} et \textit{Alhabas} = al-Ḥabash (Aethiopia), \textit{Algizira} = al-Ǵazīrah (Mesopotamia).} et Albatenii\PrNote{5}{XXX}{Cap. VI, ed. Norimbergensis f. 11,r.–12,v.}, interpretes astrologiae Ibn Abī ’r-Riǵāl\PrNote{6}{XXX}{\Name{Albohazen Haly} etc., Basileae 1571, lib. VIII, cap. 37, p. 406-08.}, aliique. Item in \textit{stellarum} nomina, quae nunc recensere longius est\PrNote{7}{XXX}{Praesertim in Catalogo \textit{Almagesti} et in \textit{Libros del saber de astronomia}. — \textit{Rigel} (\Gr{β} Orionis) articulo etiam in Arabico caret (\textit{riǵl al-ǵawzā’}).— Nomina articulo destituta (\textit{Arneb, Deneb, Dubhe,} \textit{Gemma, Hamel, Markab, Menkar, Thuban} etc.) non e libris sed ex astrolabiis petita sunt, seriore aetate quam illorum interpretum. Praeterea in astrolabiis, brevitatis causa, saepe iam Arabes articulos omittebant.}. Demum in ipsis \textit{vocibus technicis} scientiarum interpretes Latini et Hispani articulum servaverunt, quamquam in iis Arabice hic ponitur aut demitur pro opportunitate, sicut in linguis nostris fit: \textit{Alchata, alcoranum, regula alchatain, alhigera, alkali, alkekengi, alchimia, alambicus, alchermes, alkohol, algebra} etc., et, astronomiam atque astrologiam quod attinet, \textit{almagesti} seu \textit{almagestum, almanach, almanar, almuri, alhidada, alcora, alchitoth, alferath, almehuar, asaphaea, almucantarat, azimuth}\PrNote{8}{XXX}{\textit{Zenith} et \textit{nadir}, quoniam in libris astronomicis Arabum semper post se aliud vocabulum in casu genitivo habent (zenith capitis, nadir alicuius gradus), iuxta grammaticae Arabicae leges articulo carent. — In stellis \textit{beibeniis}, beibeniae adiectivum est; cfr. in versione \Name{Anaritii} ed. Curtze p. 6 \textit{leulavie} (\textit{lawlabiyyah}, spirales) et 165 « \textit{mutasicha} » (\Gr{ὁμόλογα}). At in versione \textit{Centiloquii} nr. 36: « vel aliqua stella ex \textit{albemenia} » (l. \textit{albeibeniis}), quia hic quasi substantivum est.}, \textit{almunchariff, alchinchirefet, attacium} (pro \textit{attacuim}), \textit{athazir,} \textit{alcobol, almenen, alichorad, alfazim, alhylech, alcochoden, algebugthar, azemena}, praeter alias complures libris astrologiae et rei medicae inspersas. Tam serviliter vertebant, ut non raro articulum Arabicum ponerent aut omitterent ad regulas grammaticae Arabicae; praeter quae in adn. 8 dixi, duo sufficiant exempla ex Alcabitio a \Name{Iohanne Hispalensi} translato: diff. IV, cap. 10 (ed. 1485, f. dd5,v.–dd6,r.): « et ex hoc \textit{amanbaharat} [corr. \textit{anaubaharat} = \textit{an-nawbahrāt}] que sunt novenarie », at postea: « eritque \textit{nauhahar} i. novenarium 19. gradus Aquarii Iovis »; item diff. IV, cap. 11 (f. dd6,r.): « et ex hoc \textit{adorogen} \Nal{XXXI}[\textit{ad-darīǵan}]..... », at infra: « erit eius \textit{dorongen} Sol.....\PrNote{1}{XXXI}{\Name{M. Curtze} in praefatione ad \Name{Anaritii} \textit{in decem libros priores Elementorum Euclidis Commentarii, ex interpretatione Gherardi Cremonensis}, Lipsiae 1899, p. xiii–xiv, monet: « In sua versione Gherardus paene nunquam superlativo utitur. sed solo comparativo cum sensu superlativi. Exempli gratia p. 5, l. 22 legimus: \textit{brevior dimensio} pro \textit{brevissima dimensio}, et ibidem 1, 34: \textit{cum} \textit{breviori linea} pro \textit{cum brevissima linea}. Eodem modo utuntur fere omnes mathematici scriptores medii aevi, huiusque usus memor esse debet, qui in eorum studia incumbit ». Hoc inde forte provenit quod Arabes eadem adiectivi forma \textit{af‘al} tam comparativum quam superlativum designant; at apud eos constructio phrasis confusionem non gignit quam interpretes Latini vitare nequeunt.} ». Eadem causa in versione \textit{Commentarii} \Name{Anaritii} \textit{in Euclidem}, ed. Curtze, p. 7: « sicut \textit{meguar} » (i. e. sicut axis, \textit{miḥwar}), quia in textu indeterminatum.

Itaque \Name{al-Battānī} interpretes aetatis mediae, et praesertim Iohannem Hispalensem, in \textit{Bethem} sine articulo convertisse, credere nequeo; nomen ipsum igitur confirmat quae ab ipsa opusculorum materie antea deduxeram, scilicet tres illos libellos minime esse scriptis Albatenianis adnumerandos.

Hunc \textit{Bethem, Bethen, Bereni} etc. eundem esse virum ac \textit{Beleni, Belini} (i. e. Apollonium Thyaneum) cui libelli astrologici et magici ex Arabico in Latinum versi tribuuntur\PrNote{2}{XXXI}{Recensentur a \Name{M. Steinschneider}, \textit{Zum Speculum astronomicum}, in Zeitschr. f. Mathem. u. Physik, t. XVI, 1871, p. 369 et 395.}, affirmare non audeo, immo parum verisimile puto.
\NHead{P10}{§ 4. Opus astronomicum.}{\80\247 4. Opus astronomicum.}

I. \textit{Operis nomen ac aetas.} — Nulla est ei inscriptio in codice Escurialensi; tituli autem qui in versionis Platonianae editionibus reperiuntur, « \textit{de motu stellarum} », « \textit{de scientia} \textit{stellarum} », « \textit{de numeris stellarum} », ex ipso libri initio (p. 1) petiti sunt. Procul dubio auctor librum suum nonnisi \textit{zīǵ} appellaverat, quo nomine\PrNote{3}{XXXI}{E Pehlevico \textit{zīk}, Neo-persico \AR{زيگ} \textit{zīg}, i. e. filamenta quibus phrygiones texturam seu exordium aptant ut normam ex iis habeant in vestibus variegatis texendis. A linearum similitudine, iam VII Chr. saec. Persae tabulas astronomicas \textit{zīk} vocaverant.}, male \textit{Tabulis} a nostratibus verso\PrNote{4}{XXXI}{Tabulae semper \textit{ǵadwal} vocantur, ob columnarum cum rivulis (\textit{ǵadwal}) similitudinem.}, Arabes designant libros qui, cosmographiae rudimentis plerumque omissis, astronomiae sphaericae doctrinas altiores calculorumque caelestium rationes exponant, atque omnes necessarias tabulas complectantur\PrNote{5}{XXXI}{Recte igitur \Gr{Περσικὴ σύνταξις ἀστρονομίας}, Graece anno 1323 ab ignoto homine ex praelectionibus Persici \Gr{Σὰμψ μπουχαρής} (Shams ad-dīn al-Bukhārī) confecta (de qua re \Name{Suter}, \textit{Mathematiker}, p 219-20, \Name{Useneri} sententiam emendans), ita exorditur: \Gr{Τὸ βίβλιον τόδε καθ’ Ἕλληνας μὲν σύνταξις} \Gr{λέγεται, κατὰ δὲ τὴν τῶν Περσῶν διάλεκτον ζῆσι} « hic liber a Graecis \textit{Syntaxis} [quod est verum Almagesti nomen] vocatur, Persarum lingua vero \textit{zīǵ} » (\textit{Catalogus codicum astrologorum Graecorum}, Brussellis 1898 sqq., t. I, p. 3); idemque semper \Gr{σύνταξις} appellat opera astronomica (\textit{zīǵ}) al-Battānī, al-Khāzinī, aliorumque (\textit{Cat. codd. astrol.}, t. I, p. 88 et 89). Multa de vocis \Gr{ζῆσι} significatione exponit idem Graecus scriptor apud \Name{Usener}, \textit{Ad historiam astronomiae symbola}, Bonnae 1876 (Universitäts-Progr.), p. 22 (cfr. 15, adn.). — \Name{G. Chrysococces}, in \textit{Expositione compositionis Persarum} (\Gr{Ἐξήγησις εἰς τὴν} \Gr{σύνταξιν τῶν Περσῶν}) anno 1346 scripta: \Gr{τὸ ζῆσι τόδε} \Gr{ἤτοι ἡ σύνταξις} « hic \textit{zīǵ} scilicet Syntaxis » (in calce \Name{Ism. Bullialdi}, \textit{Astronomia philolaica}, Parisiis 1545, pars II, p. 213).}. Nec alio quam « \textit{zīǵ al-Battānī} » nomine liber innotuit antiquioribus de Albatenii vita testibus, ut vidimus, et astronomis Arabicis. At eo quod nostrum Sabium fuisse putaverant, seriores bibliographi non raro \textit{az-zīǵ aṣ-ṣābi’} « opus astronomicum\Nal{XXXII} Sabium » hunc librum vocaverunt; ita Ibn Khallikān et Abū ’l-fidā’, in § 1 memorati, et Ḥāǵǵī Khalīfah\PrNote{1}{XXXII}{\Name{Haji Khalfae} \textit{Lexicon bibliogr. et encyclop.}, t. III, p. 564, nr. 6946, ex libro Persico \textit{maǵmū‘eh i sī faṣl}. At III, 568, nr. 6961, ex alio fonte, \textit{zīǵ al-Battānī}, quasi aliud opus esset!}.

Duas operis editiones al-Battānī prodidisse fertur, vel potius, quod \textit{nuskhah} proprie significat, duo exemplaria; posterius priori antecellens. Non mirum quidem; nam in huiusmodi libris auctor ipse, aliquot post annos, nonnulla addenda aut emendanda censere potest. Eum tamen priori editioni mutationes magni ponderis attulisse parum probabile duco, praesertim si, ut Ibn al-Muktafī narrare cognovimus, anno 264 heg. (inc. 12 Sept. 877 Chr.) observationes suas orditus fuerit; radices enim mediorum motuum et magnus fixarum catalogus, pro 1 ādhār 1191 a Dhū ’l-qarnayn seu 1 Martii 880 Chr. constituta, necessario iam in priore libri editione locum habuisse censenda sunt.

Quo anno primum liber in lucem prodierit nescio; procul dubio ante 288 heg. (inc. 25 Dec. 900), nam LII caput iam a Thābit ibn Qurrah, mortuo mense Februario 901, memoratur (v. p. 301-02, et addenda). Unde etiam consequitur \textit{alteram} esse editionem quam codex Escurialensis et versio Platonis exhibent; nam duae memorantur observationes fundamentales mensibus Ianuario et Augusto 901 Chr. (1211 a Dhū ’l-qarnayn) Antiochiae factae\PrNote{2}{XXXII}{Pag. 56 et 57. Fortasse etiam epocham medii motus Solis anno 1211 a Dh. constituerat; cfr. pag. 246.}. Certum est omnia, nec parva sunt, quae ex Albatenio habent Ibn Hibintà, al-Mas‘ūdī, aṣ-Ṣūfī, al--Bīrūnī, Ibn Yūnus, az-Zarqālī, al-Khāzinī, Alpetragius, Abrāhām bar Ḥiyyā’ aliique, in adnotationibus meis suis locis adducta, in editione nostra reperiri.

II. \textit{De Albatenio posteri quid senserint.} — Opus Albatenianum uno ore laudibus Arabes extollunt; non exceptis \Name{aṣ-Ṣūfī} et \Name{Ibn Yūnus}, qui tamen parvas mendas, nec iure semper, in eo reprehendunt\PrNote{3}{XXXII}{Censuras \Name{aṣ-Ṣūfī} retuli p. 295-96, 297, et t. II, p. 162 (nr. 9 Sagittarii), 163 (nr. 12 eiusdem) ac in animadversionibus generalibus ad Catalogum fixarum. — Locis ex \Name{Ibn Yūnus} relatis p. 235, 261, 283, 306, quibus noster obiurgatur, hic est addendus (introd. \Name{Caussin} p. 75): \AR{ومن ذلك رسالة محمد بن جابر بن سنان البتاني في بعد الكوكب اذا كان له عرض عن معدل النهار فانها خطا واضح} « Ex iis [quae a veritate aberrant] sunt praecepta Muḥammad ibn Ǵābir ibn Sinān al-Battānī de distantia stellae, cum latitudinem habeat ab aequatore; sunt enim patens error ». Vult cap. XXVI, de quo p. 200-01 et 203–04 disserui; obscuriorem Albatenii textum Ibn Yūnus non intellexit. « \textit{Ab aequatore} » puto errorem esse codicis pro « \textit{ab ecliptica} ». Aliter verterat Caussin, « \textit{distantiam} » cum « \textit{ab aequatore} » coniungens, et XVIII caput Albatenii intelligens: « ce que dit.... Albattani sur la déclinaison d’une étoile qui a une latitude, renferme une erreur évidente ». Quod sane non impossibile est, licet parum cum constructione Arabica consentaneum. Vocis \AR{رسالة} sensu « \textit{praeceptorum, processus calculi} » aliud exemplum praebet certissimum \Name{Ibn Yūnus}, eadem pagina, l. 11: \AR{وانما ثبتُّ اماكن الغلط لئلّا يجد واحد في عمل واحد رسالتين في زيجي هذا وفي غيره من الازياج فلا يعلم اين الصواب فيبقى حائراً فاذا قرأ هذه الرسالة علم ان الخلاف التي} (sic) \AR{فيه لغيره من الازياج وقع عن علم بالصواب}, ubi prior \textit{risālatayn} recte a Caussin vertitur « deux procédés ». Tertium exemplum apud \Name{Ḥabash} f. 168,r.: « similiter iuxta \textit{praecepta} quae haec antecesserunt (\AR{الرسالة التي قبل هذه}) », ubi de duabus calculi rationibus agitur in eodem capite expositis.}. Ex adnotationibus huic tomo et sequenti adiectis satis colligitur quam saepe eius observationes ac calculi a serioribus et commemorentur et in tabulis construendis adhibeantur; item elementa Albateniana in libris etiam occurrere, in quibus nulla sit astronomi nostri mentio\PrNote{4}{XXXII}{Exempla in apogeis planetarum ab \Name{Ibn} \Name{as-Samḥ, al-Kharaqī} et \Name{al-Ǵaghmīnī} receptis, quae p. 240 retuli.}. Scriptoribus a me passim adductis, ut \Name{Thābit ibn Qurrah}, \Nal{XXXIII}\Name{al-Mas‘ūdī, Ibn Hibintà, al-Bīrūnī, az-Zarqālī, al-Khāzinī}, Indo–Persa \Name{Abū} \Name{’l-faẓl ‘Allāmi}, et iis quos vidimus Albatenii vitam scripsisse, alii facile possunt addi. \Name{Maslamah al-Maǵrīṭī}, anno 398 heg. (inc. 16 Sept. 1007) mortuus, tabulas Albatenianas aequationum Solis, Lunae et quinque planetarum in compendium redegit\PrNote{1}{XXXIII}{Testibus \Name{Ibn Abī Uṣaybi‘ah} II, 39, et \Name{Ibn al-Qifṭī} apud \Name{Casiri} I, 378 vel \Name{Sédillot} p. lxxix.}, fortasse etiam eas ad Arabum aeram accommodans, ut fecerat in tabulis al-Khuwārizmī; tabulas autem aequationis Solis \Name{Kūshiyār ibn Labbān}, intra annos circiter 360–420 heg. (971–1029 Chr.) florens, in suum \textit{az-zīǵ al-ǵāmi‘} recepit\PrNote{2}{XXXIII}{« De stellarum [fixarum] locis determinandis iuxta opera astronomica Ḥabash, al-Battānī, Ibn al-A‘lam, Yaḥyà ibn Abī Manṣūr, et de qualitate discrepantiae inter eorum quemque », in indice capitum libri apud \Name{Ahlwardt}, \textit{Verzeichniss} \textit{der arab Handschriften}, t. V, nr. 5751, p. 205,\textit{b}; item « tabula aequationis Solis iuxta al-Battānī et Ḥabash », ibid. p. 206,\textit{a}.}. Priore V saec. heg. (XI Chr.) medietate, ‘Alī ibn Aḥmad \Name{an-Nasawī} hoc protulit iudicium, a \Name{Ḥāǵǵī Khalīfah} III, 564, nr. 6946 nobis relatum: « Operum astronomicorum ad observationes inservientium perfectissimum quidem est (\AR{انّ اصحّ الزيجات الرصدية}) \textit{zīǵ al-Battānī}, quia [omnium] veritati proximum; attamen ad aeras Romanorum et hegirae conditum est, quarum usus, ob bisextiles et fractiones, difficilem reddit eius ad aeram Persarum accommodationem\PrNote{3}{XXXIII}{Multi aera Persarum seu Yezdegerdis utebantur, quia eius anni, ut Aegyptii in Almagesto, e 365 diebus sine intercalatione constabant.} ». Eodem V saeculo \textit{zīǵ al-Battānī} memorat in libro suo \textit{tasṭīḥ aṣ-ṣuwar wa tabṭīḥ al-kuwar}, de astrolabii conficiendi doctrina, \Name{anonymus} discipulus praeclari Aḥmad as-Siǵzī\PrNote{4}{XXXIII}{Vide \textit{Catalogum codd. Orientalium Bibliothecae Academiae Lugduno-Batavae}, Lugduni Batavorum 1851–77, t. III, p. 95–96, nr. 1078. — Deest libri mentio apud \Name{Brockelmann} et \Name{Suter}.}; \Name{al-Bīrūnī} autem, quem vidimus in operibus suis al-Battānī laudibus commemorasse, testatur etiam se librum scripsisse cui titulus \textit{ǵalā’ al-adhhān fī zīǵ al-Battānī} « nitor intelligentiarum in opere astronomico Albatenii\PrNote{5}{XXXIII}{In indice operum a se ipso confectorum, apud \Name{Sachau} in introductione in textum \textit{Chronol.} p. xlvi, ult. l.} ». Altera demum XIV saec. Chr. medietate, celeberrimus historicus \Name{Ibn Khaldūn}\PrNote{6}{XXXIII}{\textit{Kitāb al-‘ibar wa dīwān al-mubtada’ wa} \textit{’l-khabar}, Būlāq 1284 heg., t. I, p. 408; \textit{Les Prolégomènes d’} \Name{Ibn Khaldoun} \textit{traduits par de Slane}, Paris 1863–68, t. III, p. 148.} praestantissimis astronomiae libris adnumerat opera al-Battānī et Ibn al-Kammād.

Falsum est quod \Name{Ch. H. Slonimski}\PrNote{7}{XXXIII}{In libro Hebraice scripto \textit{Yĕsōdē hā ‘ibbūr} « Fundamenta calendarii », ed. II, Szytomir 1865, p. 53 et 57; ed. III, Warschau 1889, p. 47 et 64 (a \Name{Steinschneider}, unde notitiam sumo, pluribus scriptis memorato).} asseruit, annum Iudaeorum, cuius inventio Rabbī Addā bar Ahăbā tribuitur, esse annum solarem Albatenii et primum X saeculo Chr. in Hispaniam illatum; ille enim 365 dierum, 5\textsuperscript{h} 55\textsuperscript{m} 23\textsuperscript{s} 20\textsuperscript{t} $\frac{6}{19}$ est\PrNote{8}{XXXIII}{Annus \Gr{τοῦ} Rabbī Addā saepe vocatus; iam X Chr. saeculo in extrema parte orientali imperii Muslimici optime notus, et passim ab \Name{al-Bīrūnī}, \textit{Chron.}, memoratus, qui calendarii Iudaici regulas exponit.}, quae reperiuntur dividendo enneadecateridem Methonis (235 menses synodicos Hipparchi complectentem) per 19, cum annus tropicus Albatenii 365 dierum 5\textsuperscript{h} 46\textsuperscript{m} 24\textsuperscript{s} sit.

Hebraice versum esse opus Albatenianum non constat\PrNote{9}{XXXIII}{Cfr. \Name{M. Steinschneider}, \textit{Die hebräischen Uebersetzungen des Mittelalters}, Berlin 1893, p. 549, § 340,\textit{b}.}; attamen non defuit eius cognitio Iudaeis Hebraica lingua scribentibus, saeculo XII Chr. et sequentibus. Illud in promptu habuisse et laudasse \Name{Abrāhām bar Ḥiyyā’} patet ex adnotationibus meis p. 6, 287, 298, \Nal{XXXIV}302–03; eademque aetate Albatenium commemorat eiusque tabulas commendat \Name{Abrāhām} \Name{Ibn ‘Ezrā}\PrNote{1}{XXXIV}{In praefatione ad \textit{Ṭa‘amē lūḥōt al-Khuwārizmī}, Hebraice et Germanice apud \Name{M. Steinschneider}, \textit{Zur Geschichte der Uebersetzungen} \textit{aus dem Indischen ins Arabische}, in Zeitschr. d. deutsch. morgenl. Gesellschaft, t. XXIV, 1870, p. 356; item in aliis libris, \Name{Steinschneider}, l. c. p. 351. In libro \textit{de mundo}, ad inveniendas mansiones lunares iubet antea locum aequatum (i. e. longitudinem veram) Lunae « secundum viam tab. Albategni » deprehendere; vide \Name{Steinschneider}, \textit{Ueber} \textit{die Mondstationen}, in Zeit. d. d. morg. Ges. t. XVIII, 1864, p. 161.}. Tacite nostrum astronomum sequitur celeberrimus \Name{Maimonides}\PrNote{2}{XXXIV}{Cordubae 30 Martii 1135 natus; mortuus Kahirae 13 Dec. 1204; vide \Name{H. Graetz}, \textit{Geschichte} \textit{der Juden}, ed. altera, Leipzig 1870 sqq., t. VI. — Anni apud \Name{Suter}, \textit{Die Mathematiker}, pag. 132, emendandi.}, in VIII tractatu operis \textit{Mishnēh Tōrāh} « Repetitionis legis », qui \textit{hilkōt qiddūsh hā ḥōdesh} « regulae de consecratione novilunii » inscribitur, cap. XII; ibi enim motum medium Solis ponit 28° 35′ 1″ in 29 diebus, aut 348° 55′ 15″ in anno « ordinato » seu lunari, quae exacte cum tabulis Albatenianis congruunt (t. II, p. 22 et 20), motumque apogei solaris 54″ quotannis\PrNote{3}{XXXIV}{Col. 312 editionis quam illius VIII tractatus, cum interpretatione Latina L. Compiegne de Veil, dedit \Name{Bl. Ugolinus}, \textit{Thesaurus antiquitatum} \textit{sacrarum}, Venetiis 1744-69, t. XVII. In eo Albatenium memorari, ut \Name{Steinschneider}, \textit{Die hebr.} \textit{Uebers.} p. 550, affirmat, verum non est.}. Tamen in supputando arcu apparitionis Lunae novae, rationem sequitur faciliorem, sed minus exactam, Albateniana\PrNote{4}{XXXIV}{Cap. XVII eiusdem octavi tractatus (\Name{Ugolinus}, col. 354). Statuit Lunam novam pro certo apparere, arcu visionis inter 11° et 12° exstante, elongatione a Sole 11° vel amplius; aut arcu a 12° ad 13°, elongatione 10° et amplius; aut arcu a 9° ad 10°, elongatione 13° vel amplius. De Maimonidis principiis in hoc calculo disseruit \Name{E. Baneth}, \textit{Maimuni’s Neumondsberechnung}, Berlin 1898-1902, 3 partes (Beigaben zu den Berichten über die Lehranstalt für die Wissenschaft des Judentums in Berlin), quem librum mihi inspicere non contigit.}. — Nomen Albatenii plus semel in \textit{yĕsōd ‘ōlām} « Mundi fundamento » occurrere, ab \Name{Isaaco Israelita} anno 1310 confecto, testis est \Name{Steinschneider} ad \Name{Baldi} p. 450 et 455 (extr. p. 26 et 29). Quid e nostro astronomo \Name{Lēwī ben Gersōn} (Leo de Balneolis) sumpserit, videbimus infra. Memoratu dignum, ni error in Steinschneideri notitia inest\PrNote{5}{XXXIV}{\Name{Steinschneider}, \textit{Mondstationen}, p. 174, adn. 79.}, in inedito \textit{‘ērek hā ḥălōph}, anno 1365 Tarasconae scripto, \Name{‘Immānū’ēl} \Name{ben Ya‘ăqōb} (Bonfils) tabulas astronomicas iuxta Albatenii condidisse. Demum \Name{Ēliyyāh} \Name{ben Mōsheh Bashyaṣī}, Qaraitarum sectae addictus, anno 1490 mortuus, tabulas motuum lunarium et solarium construxit « ad latitudinem Constantinopolis [41° $\tfrac{1}{2}$] iuxta doctrinam al-Battānī et doctrinam sapientis ‘Immānū’ēl, auctoris libri [sex] alarum » \textit{bĕ ōphaq Qōsṭandūnā lĕ da‘at al-Battānī wĕ lĕ da‘at hā ḥākām ‘Immānū’ēl ba‘al hak-kĕnāphīm}\PrNote{6}{XXXIV}{Locus allatus ab \Name{J. Selden}, \textit{De anno civili veteris ecclesiae seu reipublicae Iudaicae dissertatio}, denuo edita in \Name{Ugolini} \textit{Thesauro}, t. XVII, col. 202. Perperam Selden verterat: « Emanuelis geographi ». Est ipse ‘Immānū’el ben Ya‘ăqōb antea memoratus; liber « \textit{sex alarum} », anno quoque 1365 scriptus, de rebus caelestibus agit. — Iudaeis qui supputationes Albatenii cognoverint aut adhibuerint, \Name{Steinschneider}, \textit{Die hebr. Uebers.}, p. 550, adnumerat \Name{‘Obadyāh ben Dāwid} (circa 1341 Chr.), \Name{Yĕhūdāh Shĕmū’ēl ben ‘Abbās}, \Name{Yĕhūdāh Moscono} Ochridensem (XIV saec.); sed in his rebus non semper esse Steinschneidero attendendum vidimus.}.

Nec Orientis finibus tantum fama eius est contenta; nam, post versiones Roberti Cestrensis (seu Retinensis) et Platonis Tiburtini, nomen Albatenii Europae etiam terras peragravit. Iam \Name{Robertus} ille « \textit{Canones in motibus caelestium corporum ad meridiem urbis Londoniarum} » composuerat, in duas partes divisos, quarum prior supputata est pro anno 1169 ad fidem \Nal{XXXV}Tabularum Toletanarum Arzachelis, altera pro anno 1150 « \textit{iuxta Albaten} (var. \textit{Albategnium}) \textit{Harecensis} », i. e. al-Battānī ar-Raqqī\PrNote{1}{XXXV}{Duos codices memorat \Name{Steinschneider}, \textit{Zum Speculum Astronomicum}, p. 392.}. Arabicum astronomum commode Almagesti doctrinas in compendium redegisse affirmat \Name{Rudolphus Brugensis}, anno 1143 aut 1144 Tolosae scribens, ut supra (p. xxv) monui; semperque eum in promptu habuit ignotus vir, qui, exeunte XII saec. vel XIII ineunte, suum \textit{Almagestum parvum} composuit, de quo satis in § 3, n. III, p. xxvi–xxvii, disserui. \Name{Guilelmus Alvernus}, anno 1249 mortuus, eum nobilem philosophum praedicat, qui solum nomen (Muḥammad seu Mahometum) cum exsecrando Arabum propheta commune habuerit\PrNote{2}{XXXV}{« Nec autem opineris ipsum fuisse Macometum philosophum, qui vocatus est Albategin: huius enim librum de astrologia, Plato Tiburtinus ex Arabico eloquio transtulit in Latinum, quae libris illius nobilitas philosophica, atque profunda solum nomen Macometi ipsum habuisse, commune tamen cum homine illo, ne dicam rusticano, sed, ut ait quidam verissime vaccino, atque porcino, comprobat evidenter. Absit enim ut tantus philosophus ita desiperet, itaque peculiariter sentiret » (\Name{Guilielmi Alverni} \textit{opera omnia}, Aureliae 1674, t. I, p. 50; apud \Name{Boncompagni}, \textit{Delle versioni fatte da Platone Tiburtino}, Atti dell’Accad. Pont. de’ Nuovi Lincei, t. IV, Roma 1851, p. 247–48).}; \Name{Henricus Bates}, in \textit{Magistrali compositione astrolabii} anno 1274 scripta, quantum al-Battānī perlegerit quantique fecerit plane ostendit\PrNote{3}{XXXV}{Praeter quam loco a me p. 308-09 adducto, f. c8,r. (de horis temporalibus et aequinoctialibus loquens): « causam autem huius diversitatis inter has horas duplices satis declarant \Name{Ptholemeus:} \Name{Geber: Albategni: Abraham} et ceteri magistri considerationum ». Alibi, postquam dixit instrumentum suum ad theoriam trepidationis fixarum seu motus octavae sphaerae accommodatum esse, ita pergit (f. d4,r.–v.): « \Name{Ptholemeus} vero: et \Name{Geber: Albategni: Abraham}que \Name{Iudeus} [Ibn ‘Ezrā]: et \Name{Açophius} [aṣ-Ṣūfī] ceteri quoque magistri probationum et maxime orientales astronomi motus planetarum secundum nonam speram considerantes radices suas super hoc fundaverunt: et hoc patet in tabulis \Name{Ptholomei: Albategni} et \Name{Abrahe:} in tabulis \textit{Pisanis Vuintoniensibus} et alijs ». Ex hoc loco tamen non licet inferre Henricum Bates praeter capita etiam \textit{tabulas} Albatenianas cognovisse.}. — \Name{Gherardus a Sabloneta} (Sabbionetta), astronomus XIII saeculi qui non raro cum Gherardo Cremonensi (saec. XII) confunditur, Albatenii opus auditu, non visu, cognovit; nam in sua \textit{Theorica planetarum}, Bononiae 1480 (in calce Ioannis de Sacrobusto Anglici Spera mundi), f. 35,v., de apogeo et excentricitate Solis determinandis brevissime agens, ita pergit: « et hoc modo \textit{dicitur} Albategni invenisse quantum auges planetarum moventur in anno mense et die: et tabulas ad hoc composuit: et magnum habuit astrolabium [sic!] tricubitum videlicet vel maioris quantitatis ». Alibi autem falsa omnino narrat; f. 34,v.: « Compositores tabularum super Arim quae est civitas in India dicuntur fuisse Nembroth\PrNote{4}{XXXV}{Nembroth gigas ab aliis etiam aevi medii scriptoribus adnumeratur astronomis vetustissimis; v. \Name{Steinschneider}, \textit{Zum Speculum Astronomicum des Albertus Magnus}, p. 380-81.}: Hermes: Hyconimus\PrNote{5}{XXXV}{\Name{Steinschneider}, \textit{Zum Speculum}, p. 381, eum suspicatur esse \Name{Armanum} seu \Name{Humenum} astronomicarum tabularum auctorem, de quo \Name{Steinschneider} p. 365-66. Hunc autem Humenum, cuius tabulas az-Zarqālī denuo ediderat, puto esse \Name{Ammonium} Alexandrinum mathematicum, rhetorem et philosophum sub finem V saeculi, quem tabulas condidisse ad aeram Philippi Aridaei testatur \Name{Stephanus philosophus} (prima medietate VIII saeculi) in libro \Gr{περὶ τῆς μαθηματικῆς τέχνης} « \textit{de arte mathematica} »: \Gr{ὁ δέ γε Θέων καὶ Ἡράκλειος} \Gr{καὶ ὁ Ἀμμώνιος τοῖς τοῦ Φιλίππου} [\Gr{ἔτεσιν ἐχρήσατο}] \Gr{καὶ μησὶν Αἰγυπτιακοῖς} (locum edidit \Name{Fr. Cumont} in \textit{Catalogo codicum astrologorum graecorum}, Brussellis 1899 sqq., t. II, p. 182). Tractatus de astrolabio qui in codicibus saepe Ammonio tribuitur, auctorem habet Nicephorum Gregoram (\Gr{Νικηφόρος ὁ} \Gr{Γρηγορᾶς}), sicut ostendit \Name{P. Tannery} in \textit{Revue} \textit{de philologie}, t. XII, 1888, p. 61.}: Ptholomaeus: Albategni: Albumazar: Algorismus »; et f. 35,r., de augibus seu apogeis\Nal{XXXVI} planetarum: « Item dicuntur moveri ab Albategni in . 60 . annis et quattuor mensibus uno gradu semper ad orientem\PrNote{1}{XXXVI}{Eadem, cum aliis, iisdem fere verbis sunt in libello anonymo \textit{de motu octave spere}, in calce \textit{Theoricae planetarum} (Bononiae 1480) impresso, f. 39,r. Suspicor illius libelli auctorem esse ipsum Gherardum a Sabloneta. — Vehementer errat \Name{Steinschneider}, in compluribus suis scriptis, hunc confundens cum inedito libro eiusdem tituli a \Name{Thābit ibn Qurrah} conscripto; praeterea Steinschneider librum Thābit etiam Venetiis anno 1518 (impensa heredum Octaviani Scoti) prodiisse affirmat, cum haec editio \Name{Tebith} \textit{de imaginatione} \textit{Sphere} praebeat (cfr. \Name{Boncompagni}, \textit{Delle versioni fatte da Platone Tiburtino}, p. 261 et 269-70). Steinschneideri auctoritas in errorem induxit \Name{Suter}, \textit{Nachträge und Berichtigungen zu} « \textit{Die Mathematiker und Astronomen der Araber} », in Abhandlungen zur Gesch. der mathematischen Wissenschaften, t. XIV, 1902, p. 163.} ». \Name{Albertus Magnus}, loco p. xxiv et xxv adducto, opus Albatenii, sibi e versione Platonis notum, commendat; \Name{Alphonsus} X Castiliae scripta collegit in \textit{Libros del saber de astronomia}, quae non raro auctoritate nostri innituntur, sicut in adnotationibus meis docui. \Name{Iohannes de Lineriis}\PrNote{2}{XXXVI}{Jean de Lignères, prope Ambianos (Amiens) natus et Parisiis anno 1322 vivens. De eo \Name{Steinschneider}, \textit{Intorno a Iohannes de Lineriis e} \textit{Iohannes Siculus}, in Bullettino di Bibliografia e di storia delle scienze matematiche, t. XII, 1879, p. 345––351 (et addit. \Name{Boncompagni} p. 375-77); \textit{Notice} \textit{sur les tables astronomiques attribuées à Pierre III} \textit{d’Aragon}, in Bullett. XIII, 1880, p. 422-26; \Name{M. Curtze}, \textit{War Johannes de Lineriis ein Deutscher, ein} \textit{Italiener oder ein Franzose?}, in Bibliotheca Mathematica hrsg. von G. Eneström, Neue Folge, t. IX, 1895, p. 105-06; \Name{von Braunmühl}, \textit{Vorlesungen} \textit{über die Geschichte der Trigonometrie}, Leipzig 1900, t. I, p. 107.}, in XXVIII capite \textit{Canonum ad Tabulas Alphonsinas}, nostrum memorat et excentricitatem orbitae solaris ab illo constitutam\PrNote{3}{XXXVI}{Quem locum, e cod. Vaticano, dedit \Name{Steinschneider}, \textit{Études sur Zarkali}, § 14, in Bullet. XVII, 1884-85, p. 782, adn. 1.}; fortasse etiam, si coniecturam mihi proponere licet, opere astronomico perlecto, primum cepit consilium \textit{tabulae} suae \textit{sinuum}\PrNote{4}{XXXVI}{Adhuc inedita est, ut eiusdem tractatus de trigonometria.} condendae. Eadem aetate \Name{Iohannes} \Name{de Ianua} ineditos adhuc \textit{Canones eclipsium} (anni 1332) his concludit verbis: « Modum autem rectificandi [tempora eclipsium] vide in Albategni et in canonibus magistri Io. de Lineriis..... Expliciunt canones eclipsium quos magister Iohannes de Ianua compilavit extrahendo eos partim a canonibus communibus partim ab Albategni partim a minori Almagesti\PrNote{5}{XXXVI}{De quo § 3, nr. VI, p. xxvi–xxvii, dixi.} partim a magistro Iohanne de Scicilia..... »\PrNote{6}{XXXVI}{Apud \Name{C. de Simoni}, \textit{Intorno alla vita} \textit{ed ai lavori di Andalò di Negro}, in Bullett. VII, 1874, p. 330-31. — \Name{Steinschneider}, \textit{Zarkali}, p. 780 eum fortasse eundem virum ac \Name{Ioh. de Saxonia} putat.}. Celeberrimus \Name{Lēwī ben Gersōn} seu \Name{Leo de} \Name{Balneolis} Iudaeus, in Latina redactione astronomiae suae, cod. Vatic. Lat. 3098, observationes \textit{Albetem}, scilicet al-Battānī, plus semel adducit. Nec praetermittendum est, etiam altera medietate XV saeculi, Iohannes Lucilius \Name{Santritter} Heilbronnensis, \textit{In tabulas Alfonsi} \textit{canones seu propositiones}, prop. XXXII, praecepta Albateniana exponere de limitibus eclipsium Solis\PrNote{7}{XXXVI}{Locum p. 281 retuli, perperam tribuens ipsis Tabulis Alphonsinis; nullo enim discrimine aut titulo Canones illi praemittuntur Tabulis in editione Venetiis, sumptibus P. Liechtenstein, 1518 impressa (ita in libri fronte, at in fine, f. 120,v., 1521). In initio f. 28,v. tantum, ante erratorum conspectum, scriptum invenitur: « Expliciunt canones sive propositiones in tabulas Alfonsi: clarorum Germanorum Ioannis Saxoniensis: et Ioannis Lucilii Santritter Heilbronnensis ». — Quae ex Albatenio narrantur ad Santritter, non ad Iohannem de Saxonia, pertinere, elucet e collatione editionum 1492 (Venetiis, opera Iohannis Hamman de Landoia) et 1518 (seu 1521) cum editione anni 1483 (Venetiis, opera Erhardi Ratdolt Augustensis) qua soli « \Name{Iohannis Saxoniensis} \textit{in tabulas Alfontij canones} » continentur.} atque de supputanda coniunctione apparenti luminarium\PrNote{8}{XXXVI}{Edit. 1518, f. 19,r.–22,r. docet calculum « diversitatum aspectuum » i. e. parallaxium in eclipsium Solis, modo simili praeceptis Albatenianis (p. 104––105), concludens: « Hoc autem raro evenit, scilicet quod secunda [parallaxis] excedit tertiam: id est quod tertia est minor secunda: nisi tunc luna fuerit prope horizontem. et tunc inter duas diversitates [i. e. parallaxes] differentia minima apparebit. Et haec est sententia Albategni in diversitate aspectus lunae pro eclipsi solis invenienda: quando diversitas aspectus tertia fuerit maior aut minor secunda » (cfr. al-Battānī p. 105, l. 35–37). — Ab Albatenio manifeste quoque proveniunt quae sunt in XXVII propos. (f. 14,v. ed. 1518) de latitudinibus trium planetarum superiorum: « accipe latitudinem septentrionalem: quae dicitur Effregion septentrionalis [sic].....: accipe de inferiori medietate latitudinem meridionalem: quae dicitur Effregion meridionale [sic] ». Hic locus iis addatur quae p. 282 retuli.}.

\Nal{XXXVII}His scriptoribus alios etiam facile addet qui tot mathematica et astronomica opuscula aevi medii, oblivione hodie in nostris bibliothecis obruta, evolvere poterit et iudicare quid Albatenio debeant, etiam si eius nomen sileant\PrNote{1}{XXXVII}{\Name{C. de Simoni}, \textit{Intorno ad Andalò di} \textit{Negro}, p. 322, tabulam culminationum et declinationum praecipuarum fixarum ab Andalone (XIV saeculo) in fine tractatus de astrolabio positam, idcirco censet esse ex Albatenio sumptam, quod, simul cum aliis praecipuis stellis (ut \Gr{α} Cor. borealis), omittitur \Gr{α} Hydrae seu Alphard, « della quale ultima omissione in specie Albategnio viene accusato dall’Arabo es-Sufi ». Sed \Name{aṣ-Ṣūfī} (cuius verba p. 295 adduxi) minime ait al-Battānī stellam illam omisisse; re vera \Gr{α} Hydrae indicatur in tabula Albateniana t. II, p. 185, nr. 66.}.

Ignotum contra opus astronomicum fuisse videtur \Name{Byzantinis} scriptoribus\PrNote{2}{XXXVII}{Tertium fragmentum libri \textit{de astronomia} \Name{Georgii Pachymerae} (\Gr{Γεώργιος ὁ Παχυμήρης}, XIII saec.), quod \Name{Th. H. Martin} Graece et Latine edidit in calce operis \Name{Theonis Smyrnaei} \textit{Liber de astronomia}, Parisiis 1849, p. 402 sqq., ipse Martin idcirco inscripsit « de inerrantium stellarum motu, e diversis Ptolemaei et Albatenii observationibus.... », quod Pachymeres, p. 404 text., 405 vers., dicit « octavam sphaeram proprium habere motum ab occidente in orientem, unumque gradum moveri, eodem versus quo et universum, 100 annis, sive, \textit{secundum alios}, annis 66 ». At motum 1 gradus in 66 annis a multis scriptoribus receptum esse ostendi p. 292–93; qua re non licet cognitionem operis Albateniani Pachymerae tribuere. False \Name{Steinschneider} ad \Name{Baldi} p. 454 (extr. p. 28), ab inscriptione Martini deduxit: « L’autore Greco Gr. Pachymeres ne [i. e. Albatenii libro] ha fatto uso ».}, quamquam fama eius ad illos pervenit per Graecam redactionem praelectionum astronomicarum Persici \Gr{Σὰμψ μπουχαρής} (cfr. supra, p. xxxi, adn. 5), qua \Gr{Σύνταξις}, cuius auctor \Gr{ὁ Πατανῆς}, memoratur\PrNote{3}{XXXVII}{Locum (\textit{Catal. codd. astrol. graec.} I, 88) dabo in adnotationibus ad tabulas mediorum motuum Solis et Lunae t. II, p. 72–77.}; unde procul dubio notitiam de Albatenio sumpsit \Name{Theodorus Meliteniota}, in sua \Gr{Ἀστρονομικὴ Τρίβιβλος}, circa 1361 scripta\PrNote{4}{XXXVII}{Tertio libro, post indicem capitum, \Gr{Πατανῆς} \Gr{μὲν γάρ τις τῶν παρ’ αὐτοῖς} [i. e. \Gr{Πέρσαις καὶ Ἄραψι}] \Gr{ἀστρολόγων}; apud \Name{Usener}, \textit{Ad historiam astronomiae symbola}, Bonnae 1876 (Universitäts-Programm), p. 15.}.

Ineunte vero apud nos maxima illa artium studiorumque instauratione, quae aevum medium concludit ac novae aetatis exordium est, magis etiam fortasse quam antea contigerit magnum pondus libri Albatenii patuit. Illius aetatis mathematicorum et astronomorum princeps \Name{Regiomontanus} (6 Iun. 1436—6 Iul. 1476), summam operam dedit exactae cognitioni operis Albateniani adipiscendae; cuius rei complura exstant vestigia. Versio Platonis Tiburtini anno 1537 Norimbergae primum typis expressa prodiit, iuxta exemplar quod Regiomontanus manu sua passim adnotationibus instruxerat\PrNote{5}{XXXVII}{Earum sex, « additiones Ioh. de Monteregio » inscriptae, in editionibus typis expressis occurrunt: in medio cap. III, f. 6,v. edit. Norimbergensis; in fine eiusdem, f. 8,r.; in XI cap. (perperam duodecimo interiecta), f. 16,r. (de qua dixi p. 185); in XXVI, f. 25,r.–v. (de qua p. 200); in XXX, f. 37,v.; et in L, f. 77,v. — Fortasse est Regiomontani etiam parva nota, a me p. 204 memorata.}. In epistulis suis, ad refellendas Tabularum \Nal{XXXVIII}Alphonsinarum doctrinas de motu octavae sphaerae seu trepidatione, innititur observationibus suis, Ptolemaei et Albatenii\PrNote{1}{XXXVIII}{Epistulae nunc editae sunt a \Name{M. Curtze}, \textit{Urkunden zur Geschichte der Mathematik im Mittelalter und der Renaissance}, fasc. I, Leipzig 1902, p. 192-336 (= Abhandlungen zur Gesch. der mathematischen Wissenschaften, t. XII). — De loco a me, ex \Name{Delambrii} auctoritate p. 198 adducto, vide \textit{Addenda}.}; et in \textit{Almagesti epitome}\PrNote{2}{XXXVIII}{\Name{Iohannis de Monteregio} \textit{et} \Name{Georgii Purbachii} \textit{Epitome, continens propositiones et annotationes, quibus totum Almagestum.....} \textit{dilucida et brevi doctrina..... declaratur et exponitur}, Basileae 1543.} saepe nostri astronomi adducit auctoritatem, ut lib. III, prop. 2, p. 47–48, in magnitudine anni tropici; III, 13, p. 56–57, in longitudine quatuor anni partium, excentricitate orbitae solaris et maxima Solis aequatione; IV, 12, p. 78, in correctionibus quas al-Battānī mediis motibus lunaribus Ptolemaei intulerat; V, 21, p. 100–103, in Solis eclipsibus, distantiis, diametris; V, 35, p. 107, praecepta Albateniana (p. 80, l. 37 usque ad 81, l. 3) referens ad parallaxes altitudinis e tabulis eliciendas\PrNote{3}{XXXVIII}{Ubi recte Albatenium interpretatus est: « Ideo », i. e. ob distantias geocentricas Solis diversas ab unica Ptolemaica sumptas, « si quaeris ex tabulis Ptolemaei volens diversitatem aspectus Solis rectificare, adde super eam \textit{decimamnonam} sui partem » (cfr. adn. meas p. 257-58). « ... Ideo pro aliis locis ecentrici Solis [i. e. extra apogeum] cum argumento [i. e. anomalia] Solis iubet intrandum Albategni tabulam aequationum Lunae pro minutis proportionalibus..... ».}; VI, 7, p. 118, in terminis eclipsium solarium, et VI, 8, p. 119, in terminis eclipsium Lunae (quae loca videas in meis adnotationibus ad t. II, p. 32 tabularum); VII, 6, p. 145, in motu fixarum et doctrina trepidationis; demum IX, 1, 163. — Quid vero utilitatis e nostro astronomo ceperit Regiomontanus, aliis etiam eius operum locis apparet in quibus nomen Albatenii non memoratur. Duo exempla retuli in adnotationibus meis p. 193 et 322; at longe maioris ponderis est quod primus \Name{von Braunmühl}, \textit{Vorlesungen über die Gesch. der Trigonometrie}, t. I, p. 130–31 animadvertit, Regiomontanum\PrNote{4}{XXXVIII}{\Name{Ioh. de Monte Regio}, \textit{De triangulis} \textit{omnimodis libri quinque}, Norimbergae 1533, lib. V.} scilicet usum \textit{sinuum versuum} et \textit{proiectionis orthographicae} in problematis trigonometriae sphaericae ab Albatenio didicisse\PrNote{5}{XXXVIII}{Attamen verum non puto quod \Name{von Braunmühl} p. 131 affirmat, Regiomontanum in secunda propositione V libri eisdem uti figura et solutione quibus in additamento ad XI cap. Albatenii; similitudo quaedam intercedit, non identitas.}.

Reliqui eiusdem et serioris aetatis astronomi non parvi observationes Albatenianas fecerunt ad tabulas motuum caelestium emendandas, et in scriptis suis persaepe retulere. \Name{Nicolaus Cusanus} (1401–64) eas adducit in \textit{Reparatione calendarii} et \textit{Correctione tabularum} \textit{Alphonsi}\PrNote{6}{XXXVIII}{Ita \Name{G. Uzielli}, \textit{La vita e i tempi di Paolo} \textit{dal Pozzo Toscanelli}, in Raccolta di documenti e studi pubblicati dalla R. Commissione Colombiana, Roma 1892-94, parte V, vol. I, p. 269 et 270. — De Albatenii cognitione apud \Name{Ioh. Bianchini}, vide \textit{Addenda} (ad p. 198).}; item \Name{Copernicus} (1473–1543), qui nostrum vocat « Mahometum Aractensem », \Name{Tycho Brahe}\PrNote{7}{XXXVIII}{Fuit annis 1546–1601. Praeter loca quae p. 290 et 294 retuli, cfr. eius \textit{Progymnasmata}, t. I, p. 37-39 (de magnitudine anni tropici), 52 (de apogeo Solis), 138–39 et 253–55 (de longitudinibus et motu fixarum).}, \Name{Riccioli} (1598–1671).

Celeberrimus etiam \Name{Halley} (1656–1742), ex illius tam accuratis observationibus magnam posse utilitatem capi existimans, non parvo labore numeros in ambabus versionis Platonianae editionibus corruptos multis locis emendare conatus est\PrNote{8}{XXXVIII}{\Name{Edm. Halley}, \textit{Emendationes ac notae} \textit{in vetustas Albatenii Observationes Astronomicas,} \textit{cum restitutione tabularum lunisolarium eiusdem} \textit{Authoris}, in Philosophical Transactions [of the R. Society], London 1693, t. XVIII, nr. 204, p. 913-21. — Partem eius correctionum in notis p. 56-57 retuli. In radicibus medii motus Solis pro annis 881-901 Chr. restaurandis errorem 42″ tantum fecit; maiorem in radicibus motus longitudinis Lunae. Nam annis 881, 891, 901 numeri eius (p. 920) sunt 237° 29′, 117° 42′, 11° 4′ loco 237° 38′ 58″, 117° 51′ 27″, 11° 14′ 33″, id est errore inter −9′ 27″ et −10′ 33″ oscillanti. Nodi ascendentis motus exacte, omissis secundis.}, quamquam non semper \Nal{XXXIX}omni ex parte feliciter; de al-Battānī autem ita iudicavit (l. c. p. 913–14): « Author iste sane pro suo saeculo admirandi acuminis, ac in administrandis observationibus exercitatissimus, ut apparet ex eo quod Solis motum, captis Aequinoctiorum momentis, penitus instaurasse videretur, si longius Ptolemaei vestigiis abcedens, Excentricitatem Solis bisecandam esse vidisset.....\PrNote{1}{XXXIX}{[Excentricitatem bisecaverat Ptolemaeus in reliquis planetis (Luna et Mercurio exceptis), circulum quem seriores \textit{aequantem} vocaverunt adhibendo. — \Name{Schiaparelli}.]}. Observationes vero eius quas solas habemus, per tot saecula inter Ptolemaeum et Regiomontanum lapsa, iure conservari atque inter pretiosissima Uraniae \Gr{κειμήλια} reponi merentur. Praesertim cum usus eximios praebeant in demonstranda Temporis Annui inaequalitate; uti alia occasione probare satago ». Duobus post annis, monens quosdam Anglicos mercatores usque ar-Raqqah, ab iis Yarecca vocatam, pervenisse, scribebat\PrNote{2}{XXXIX}{\textit{Some account of the ancient state of the} \textit{city of Palmyra, with short remarks upon the} \textit{inscriptions found there}, in Philosophical Transactions, nr. 218, 1695, p. 174.}: « The Latitude thereof was observed by that \textit{Albatāni} with great accurateness, about eight hundred years since; and therefore I recommend it to all that are curious of such Matters, to endeavour to get some good Observation made at this Place, to determin the Height of the \textit{Pole} there, thereby to decide the Controversie, whether there hath really been any Change in the \textit{Axis} of the Earth, in so long an Interval ». Hortatur postea viatores vel mercatores illic incolentes ut accurate observent phases eclipsium lunarium in urbibus \textit{Baghdād, Aleppo} et \textit{Alexandria} et hoc modo longitudines ipsarum deprehendant, scientiae astronomicae non paucum inservientes; « for in and near these Places were made all the Observations whereby the Middle Motions of the \textit{Sun} and the \textit{Moon} are limited: And I could then pronounce in what Proportion the Moon’s Motion does Accelerate; which that it does, I think I can demonstrate, and shall (God willing) one day, make it appear to the Publick ». Haec suis verbis referre placuit, ne error semper hodie repetatur Halley ex Albatenii observationibus accelerationem saecularem motus lunaris deduxisse\PrNote{3}{XXXIX}{Rem ita perperam exponit \Name{J. C. Houzeau}, \textit{Vade Mecum de l’astronome}, Bruxelles 1882, p. 539: « \textit{Halley} ayant examiné, en 1693, les observations de la lune d’\textit{Albategnius}, crut qu’il serait nécessaire, pour les représenter, d’ajouter à l’expression de la longitude de l’astre, un terme dépendant du carré du temps (London, P Tr. 1693, 193 [sic, l. 913]; 1695, 174). Cette opinion fut confirmée par \textit{Dunthorne} (London, P Tr., 1747, 412 [sic!]), et bientôt ne laissa pas de doute ». Halley, in priore dissertatione, ne verbum quidem de acceleratione lunari dixerat. — Error iam erat apud \Name{La Lande}, \textit{Astronomie}, 1\textsuperscript{a} ed., Paris 1764, t. I, p. 583, § 1163.}. Eam quidem clarissimus Anglicus astronomus suspicatus erat, veteres eclipses considerans; at eius quantitatem in scriptis suis non definivit.

Observationes \textit{Albatenianas} in studio motus Lunae adhibuit \Name{Rich. Dunthorne}, \textit{A} \textit{Letter to the Rev. Mr. Richard Mason, concerning the Acceleration of the Lune} (Philosophical Transactions, nr. 492, 1749, p. 162–72). Ait enim p. 163: « Then I compared the four well-known Eclipses observed by \textit{Albategnius} with the Tables, and found the computed Places of the Moon in three of them considerably too forward: This, if I could have depended\Nal{XL} upon the Longitude of \textit{Aracla}, would very much have confirmed me in the Opinion, that the Moon’s mean motion must have been swifter, in some of the last Centuries than the Tables make it; though the Differences between these Observations, and the Tables, are not uniform enough to be taken for a certain Proof thereof »\PrNote{1}{XL}{Nec obliviscendum Halley non semper recte potuisse numeros versionis Platonis emendare.}. Eclipses postea Ptolemaei, Theonis (16 Iunii 364 Chr.), duasque ab Ibn Yūnus Kahirae observatas, comparando cum recentiorum tabulis, deduxit (p. 171) variationem 10″ in 100 annis esse eamque crescere proportionaliter ad quadratum saeculorum.

Posteriore etiam saeculi XVIII medietate, astronomi complures multis laudibus Albatenium celebraverunt, sed veris falsa saepius de eo commiscentes. \Name{La Lande}, in priore Astronomiae suae editione, Parisiis 1764, illius observationes affert ad probandum eclipticae obliquitatem constanter imminui (t. II, p. 1027, § 2179; cfr. 3\textsuperscript{am} ed., Paris 1792, t. III, p. 57–58, § 2743), et ad motum apogei solaris determinandum (t. I, 486, § 982; cfr. 3\textsuperscript{am} ed., II, 74, § 1313), atque praecessionis veram quantitatem (3\textsuperscript{a} ed., I, 314, § 917); sed in errore versatur cum affirmat illum praecessionis motum unius gradus 70 annis al-Battānī statuisse (t. I, 106, § 245; 3\textsuperscript{a} ed., I, 123, § 355), et diametrum apparentem stellarum primae magnitudinis, 45″ (t. II, 1052, § 2226). De Albatenio agit quoque \Name{Bailly}\PrNote{2}{XL}{\textit{Histoire de l’astronomie moderne depuis} \textit{la fondation de l’école d’Alexandrie jusqu’à l’époque de MDCCXXX}, Paris 1779, t. I, p. 228-32, 592-96.}; at, praeter errores in eius vita iam memoratos, de eius trigonometria p. 596 nonnisi falsissima dicit, e mendosissimis Regiomontani observationibus in XXVI caput\PrNote{3}{XL}{Cfr. quae dixi in adnot., p. 200-04; Regiomontani ineptas censuras in hoc caput Bailly ad totum opus Albatenianum refert.} hausta, et perperam narrat Albatenium motum \textit{proprium} apogei Solis, 4″ 32‴ quotannis, determinavisse\PrNote{4}{XL}{\Name{Bailly}, t. I, p. 229–30 et 593–94. — E calculis suppositis, quos Albatenius nunquam fecit, motum annuum proprium 21″ elicit \Name{R. Wolf}, \textit{Geschichte der Astronomie}, München 1877, p. 47; \textit{Handbuch der Astronomie}, Zürich 1890-93, t. I, p. 447, § 206.}. Quem errorem auget \Name{J. F. Montucla}, affirmans eum non solum motum proprium apogei Solis cognovisse, sed etiam motum apogeorum planetarum, a praecessione distinctum, suspicatum esse\PrNote{5}{XL}{\textit{Hist. des mathématiques}, nouv. éd., Paris, an VII-X, t. I, p. 364; de Albatenio I, 362–64 et 409.}. Omnes illi viri manifeste potius a Riccioli aliorumque scriptis quam ab ipso opere astronomico notitias suas mutuati sunt.

\Name{Delambre}, \textit{Histoire de l’astronomie au moyen âge}, Paris 1819, p. 16–62, e Platonis versione quantum fieri poterat doctrinas Albatenianas eruere conatus est; sed obscurus et imperitus interpres tantum virum saepe in graves induxit errores. Delambre autem, multa problemata potius ad suam quam auctoris mentem resolvens et formulas suas interdum Albatenianis commiscens, causa fuit cur postea \Name{Hankel}\PrNote{6}{XL}{\textit{Zur Geschichte der Mathematik im Altertum und Mittelalter}, Leipzig 1874, p. 281; \textit{Storia} \textit{delle matematiche presso gli Arabi}, in Bullettino di bibliografia e di storia delle scienze matematiche, t. V, 1872, p. 392.} et \Name{Cantor}\PrNote{7}{XL}{\textit{Vorlesungen über Geschichte der Mathematik}, t. I, p. 632-33 prioris edit. (1880), vel I, 694 alterius (1894).}, eius vestigia persequentes, de Albatenio falsa sentirent. Nam ex iis multis qui post Delambre historiam mathesis aut astronomiae scripserunt, solus \Name{von Braunmühl}, \textit{Vorlesungen über Geschichte der Trigonometrie}, Leipzig 1900 sq., t. I, p. 50–54, versionem Platonis iterum evolvere ausus est, de trigonometria Albateniana longe melius quam praecessores omnes disserens, ut nr. IV dicam.

\Nal{XLI}Quid autem falsi de Albatenio alii dixerint, rerum astronomicarum et mathematicarum ignari\PrNote{1}{XLI}{Ut \Name{G. Andres}, \textit{Dell’origine e progressi} \textit{d’ogni letteratura}, Parma 1782-1822, t. IV, p. 337; \Name{S. Assemani}, \textit{Globus caelestis Cufico-Arabicus} \textit{Musaei Borgiani illustratus}, Patavii 1790, p. xxv– –xxvi; \Name{G. de Rossi}, \textit{Dizionario storico degli} \textit{autori arabi più celebri}, Parma 1807, p. 46–47; etc.

— Quot absurda de nostro etiam astronomi affirmaverint, satis elucet ex \Name{J. H. von Mädler}, \textit{Geschichte} \textit{der Himmelskunde}, Braunschweig 1873, t. I, p. 92––93. \Name{W. Rouse Ball}, \textit{Breve compendio di storia} \textit{delle matematiche, versione dall’inglese}, Bologna 1903, t. I, p. 170, al-Battānī dicit « nato a Batan nella Mesopotamia nell’877 » (lactans igitur observationes astronomicas fecisset!).}, inutile est hic commemorare.

III. \textit{Nostra de opere astronomico sententia.} — Aliorum iudiciis breviter recensitis, videamus nunc quale appareat opus Albatenianum e textu Arabico completo.

Modeste auctor se \Name{Ptolemaei} vestigia persequi fatetur, quamquam nonnulla illius elementa ad fidem novarum observationum mutaverit (p. 5, l. 23–34), et voluisse explanare viam iis qui studiis astronomicis vacavissent (ibid., l. 36–38). \textit{Almagestum} ex Arabicis tantum versionibus\PrNote{2}{XLI}{E \textit{Syriaco}, ut videtur; cfr. t. II, animadv. in chronologica, geographica rosamque ventorum.} cognoverat (p. 66, l. 27–29, et cfr. p. 282, adn. \textit{a}), sed exemplaria interdum in numeris discrepantia diligenter contulerat (p. 126, l. 7, et adn. p. 297–98). Almagesti loca passim adducta cum textu Graeco optime concordant, licet e stellarum fixarum catalogo (t. II, p. 153, 154, 156) appareat non semper recte interpretes Graeca intellexisse; praeterea p. 40 (l. 29 sqq.), 96 (l. 3) et 126 (l. 35) al-Battānī quaedam non omnino rite Ptolemaeo tribuit, ut in adnotationibus meis monui\PrNote{3}{XLI}{Corruptelae in ventorum nominibus t. II, p. 92, iam erant in Graecis exemplaribus.}. \textit{Tetrabiblum}, cuius doctrinas tacite p. 129–30 exponit, memorat p. 134, l. 40–41, post eius rationem aphetarum dirigendorum enarratam; locus autem p. 149, quo idem liber laudatur, mihi spurius videtur. An \textit{Geographiam} prae manibus habuerit incertum est; cfr. p. 20, l. 11, measque animadversiones in tabulas geographicas t. II.

\Name{Theonis Alexandrini} \textit{Canones} seu \textit{Tabulas manuales} memorat p. 69, 82, 84, 105, e quibus tabulas parallaxium pro omnibus climatibus recepit t. II, p. 95–101; a Theone quoque haud dubio proveniunt quae in initio LII capitis (usque ad p. 127, l. 10) narrantur, et fortasse « ordines declinationis » p. 13, l. 22–26.

Pag. 19–20, et in inscriptione tabularum geographicarum t. II, p. 33–54, \textit{kitāb ṣūrat al--arḍ} « liber figurae Terrae » ignoti auctoris occurrit, de quo in animadversionibus t. II dicam. Praeter hunc librum, Ptolemaeum et Theonem, nullum auctoris nomen memorat. Tamen ex aliis quoque fontibus al-Battānī hausisse certum est. Nam p. 17–19 geographica narrat ad fidem « \textit{quorumdam veterum} », quos fuisse Syros geographiam Ptolemaicam sequentes in adnot. p. 165–77 demonstravi; nec illorum gravem errorem p. 17 emendat. Item p. 120–23 distantias et moles corporum caelestium exponit, sicut « \textit{a recentioribus sapientibus post} \textit{Ptolemaeum} » compertae sunt; novas res de anno sidereo Aegyptiorum et Babyloniorum veterum p. 40 narrat, et de astrologis qui trepidationem stellarum fixarum profitebantur (p. 127); stationes lunares, non sine erroribus, indicat quas \textit{Arabes} (eo loco tamen non memorati) in Caelo distinguebant (p. 125 et adnot. p. 295–97); libros astronomicos inter se discrepantes se vidisse p. 5 affirmat; imperitos viros aetatis suae, falsa prorsus de novilunio sentientes, memorat, et veterum (Hebraeorum et Indorum?) opiniones (p. 86, 88); gnomonem in 12 partes dividit « \textit{calculatorum} » exemplum sequens, p. 22; et de arcu apparitionis fixarum ea refert \Nal{XLII}quae nonnulli « dicunt » (p. 120, l. 2–7). Notitiae de calendariis ab alio, quam Ptolemaeo et Theone, fonte manant, ut alia quaedam de quibus infra mentio erit.

Correctiones quas \Name{Ptolemaeo} infert interdum memorat, sed absque ulla iactantia. Ita p. 12 in obliquitate eclipticae; 41–47 in quatuor anni temporum spatio, in motibus Solis et excentricitate eius orbitae; 55–59 et 60–61 in diametrorum angularium Solis, Lunae, umbrae supputatione, qua diametrum Solis variare comperit et eclipsibus annularibus occasionem praebere (p. 58); 54 in tabulis Lunae; 66 in motibus et apogeis planetarum; 10–11 in sinibus loco chordarum Ptolemaei sumptis. Pag. 127–28 Ptolemaeum excusat qui, ob pauciores vetustiorum observationes, motum praecessionis non bene statuisset.

At in aliis, nec parvis, rebus in quibus a Ptolemaeo recedit, silentio discrepantiam obruit, quasi timens ne paucae reverentiae erga summum astronomum Graecum obiurgetur. Ita in diversa aequationis temporis doctrina, p. 49; in parallaxe planetarum inferiorum, p. 77; in nova eaque elegantissima supputatione magnitudinum eclipsium lunarium, p. 99–100; in exactiore calculo parallaxis in coniunctionibus Solis et Lunae, p. 104–06; in correctione distantiae zenithalis Lunae et angulorum quibus parallaxes supputantur, p. 82; in opportuno nonagesimi delectu ad observationes quasdam instituendas, quas Ptolemaeus in meridiano faciebat, p. 85; in doctrina mathematica proiectionis astrologicae radiorum, p. 131; in arcubus apparitionum planetarum in aequatore potius quam ecliptica numerandis, p. 117; in ultima parte calculi directionum (cfr. adnot. p. 317); in constructione novi et commodissimi astronomici instrumenti, p. 138–43; in triquetri aptiore dispositione, p. 144. Gravissimum errorem Ptolemaicum de immobili apogeo solari tacite corrigit (cfr. adnot. 216–18), nec unquam memorat se nonnullas tabulas Almagesti, t. II, p. 93–94 et 138–39, melius supputavisse.

Mirum al-Battānī e contrario de \textit{astronomis Arabicis} omnino silere, quamvis nonnulla communia cum observatoribus khalifae al-Ma’mūn et cum Banū Mūsà ibn Shākir habeat: obliquitatem eclipticae, quantitatem praecessionis aequinoctiorum, apogeum Solis motu praecessionis affectum, apogeum et aequationem centri Veneris aequalia Solis (adnot. p. 242), motum latitudinis Lunae a nodo boreali supputatum (adnot. p. 250–52). Longitudinem gradus meridiani a traditione Graeco–Syria, non a celeberrima khalifae al-Ma’mūn dimensione repetit, p. 19; longitudines terrestres ab insulis Fortunatis, more Ptolemaico, numerat p. 19, 20 et in tabulis geographicis (cfr. adnot. ad t. II), non a meridiano littoris Africani occidentalis quo astronomi et geographi scholae Baghdādensis utebantur; liber \textit{figurae Terrae}, ex quo coordinatas geographicas sumit, licet eas haud certas esse doceat, non est ille quem Muḥammad ibn Mūsà al-Khuwārizmī iussu al-Ma’mūn conscripserat, sed compendium aut redactionem geographiae Ptolemaei, in Arabicum e Syriaca lingua versae, ad novas Arabum notiones partim, nec feliciter semper, accommodatam. — Voces technicas Persicae et Indicae originis, iam a Baghdādensibus astronomis receptas, sicut \textit{awǵ} « apogeum excentrici »\PrNote{1}{XLII}{Al-Battānī et Almagesti veteres versiones Arabicae, tam apogeum \textit{excentrici} quam \textit{epicycli} vocant « \textit{maximam distantiam} ». Non ita vero ceteri Arabes, quorum usum etiam nostrates aevi medii secuti sunt. Guido Bonatti, celeber astrologus Italicus qui posteriore XIII saec. medietate fuit, « putaverunt aliqui », ait, « quod aux [\textit{awǵ}] esset remotior locus epiciculi, non vim facientes in auge, sed forte aequivocantes in ea large loquendo Sed aux vera, est solummodo remotior locus ecentrici et non epiciculi. In epiciculo non considerantur nisi longitudo longior, et longitudo propior..... Prae-« terea quod aux non consideretur in epiciculo, patet per hoc quoniam epiciculus circuit totum ecentricum. Unde aliquando est in auge, scilicet in remotiori parte ecentrici, aliquando in opposito augis, scilicet in propinquiori parte ecentrici, aliquando inter haec loca » (\Name{Guidonis Bonati} Foroliviensis \textit{de astronomia tractatus X, universum quod ad iudiciariam rationem nativitatum,} \textit{aëris, tempestatum attinet, comprehendentes}, Basileae 1550, tract. III, pars II, cap. I, col. 127–28).}, \textit{ǵayb} « sinum\Nal{XLIII} »\PrNote{1}{XLIII}{Quem al-Battānī « chordam dimidiatam » vel « chordam » vocat.}, \textit{buht} « motum inaequalem septem planetarum in die »\PrNote{2}{XLIII}{Vox non ignota nostratibus; \textit{buth planetarum} in versione Tabularum \Name{Arzachelis} (Bullett. di bibl. delle sc. matem., XX, 1887, 591); in XXIV prop. Iohannis \Name{Santritter} in Tabulas Alphonsinas (cf. supra p. xxxvi, adn. 7): « \textit{Buth} Solis et Lunae et cuiuscumque planetarum, hoc est motum diversum aequatum ipsius planetae in uno die, per tabellam ad hoc factam invenire ». Pluralis Arabicus est \textit{abhāt}, occurrens in tabulis astronomicis ignoti auctoris, Lugduni Batavorum asservatis (\textit{Catal. codd.} \textit{oriental.}, t. III, p. 139, nr. 1156).}, al-Battānī omnino respuit, non quidem studio purioris Arabici sermonis, sed quia in Almagesti versionibus non reperiebantur\PrNote{3}{XLIII}{Ut patet ex indice praecipuarum vocum technicarum in Almagesti versionibus Arabicis, quem dedit \Name{Klamroth} in \textit{Zeitschr. d. deutsch. morgenl. Gesellsch.}, t. XLII, 1888. — \textit{Chorda, sagitta,} \textit{radix, caput} (Draconis), \textit{cauda}, quibus al-Battānī utitur, sunt quidem vocabulorum Indicorum versiones; sed iam erant in Almagesti translationibus.}. Bis contra e quibusdam Almagesti exemplaribus insulsa illa Graeca \textit{afīǵiyūn} et \textit{ferīǵiyūn} accepit, de quibus p. 282 (cfr. p. xxxvii, adn.) disserui, et Graeca ventorum nomina t. II, p. 92. Notum Persicum vocabulum \textit{ǵawzahar} p. 75, in titulo cap. XXXVII, occurrit, ubi tamen interpolatum videtur (deest in indice capitum p. 3 et in versione Platonis); spuria autem sunt ambo loca quibus \textit{haylaǵ} memoratur\PrNote{4}{XLIII}{Prior locus p. 134, l. ult.; ibi illa « hoc modo hilegia, ad vitas posita, diriguntur » interpolata mihi videntur a lectore, qui non intellexerat \textit{haylāǵ} idem esse quod \textit{adillā’} « significatores » statim antea memorati. Nec apud Platonem occurrunt, qui caput illud (LV) praecedentibus textus Arabici verbis concludit: « Horum autem scientia maxime in nativitatibus ad significatorum directiones in suis locis, de quibus Ptolemaeus mentionem habuit in libro 4, quem prognosticationem [sic] quam ex stellarum scientia sumpsit, assignavit, nobis necessarium ducimus ». — Alter locus p. 149, in adp. F, quae spuria videtur; cfr. adnot. p. 325-27.}.

Id al-Battānī quia astronomis suis aequalibus invideret fecisse, vix credibile puto; cum tantae modestiae fuisset vir ut merita sua non solum non praedicaret sed penitus fere absconderet, et sui loquendi occasiones fugeret. Censeo potius ob nimiam in Ptolemaeum reverentiam, qua, respectu illius, observatores aetatis suae memoratu dignos non iudicavisset. Nec fortasse Albatenio peculiaris deerat causa, qua Ptolemaeum praeter modum laudaret. Nam secundo, tertio ac quarto ab hegira saeculo, multi diversarum nationum Muslimi, ad supremam Arabum genuinorum auctoritatem in publicis rebus infirmandam, ceperant nationum veterum gloriam ad caelum laudibus extollere, eique barbariem Arabum errantium componere. \textit{Shu‘ūbī}, pl. \textit{shu‘ūbiyyah}, vocabantur\PrNote{5}{XLIII}{De iis disseruit \Name{I. Goldziher}, \textit{Muhammedanische Studien}, Leipzig 1888-90, t. I, p. 147–216.}. Qui Persica stirpe erant, Persarum scientias, litteras, instituta, mores, historiam longissime Arabicis iam antiquissimo tempore praestitisse demonstrabant; sermonem ipsum Arabicum omnimodis, iisque non raro insulsis argumentis obtrectare conabantur. Alii, Coptica natione nati, veterum Aegyptiorum monumenta iactanter celebrabant, fictisque fabulis mirabiles antiquorum regum fastos conficiebant\PrNote{6}{XLIII}{Pulcherrimum exemplum apud \Name{V. Rosen}, \textit{Notices sommaires des manuscrits du Musée Asiatique}, St.-Pétersbourg 1881, p. 169-73; liber, cuius auctor \Name{Ibn Waṣīf Shāh}, Gallice versus a \Name{Carra} \Name{de Vaux}, \textit{L’abrégé des merveilles}, Paris 1898.}; alii demum, in Mesopotamia praesertim nati et ad Aramaicum genus pertinentes, Chaldaeorum seu, ut etiam \Nal{XLIV}dicebant, Nabathaeorum fastigia libris pseudepigraphicis fraudulenter praedicabant. E quibus ille Abū Ṭālib Aḥmad ibn az-Zayyāt, \textit{non ignotus fortasse Albatenio}, quem supra p. xviii (et adn. 2) memoravi. Mirum non est etiam \textit{Ḥarrānensium} viros doctos, qui Graecorum scientias et philosophiam strenue a Christianis et Muslimicis doctrinis defenderant, iniuste homines novos contempsisse, ut horum contemptu melius Hellenismi gloria refulgeret\PrNote{1}{XLIV}{Cfr. \Name{Goldziher}, I, 157 et 159, qui nonnullos Ḥarrānenses memorat.}. Nec praetermittendum peculiares etiam de \textit{astrologia} traditiones apud Ḥarrānenses viguisse; nam in collectaneis astrologicis ignoti auctoris Byzantini, in quibus etiam Arabes \Gr{Ἀπομάσαρ} (Abū Ma‘shar) et \Gr{Μασάλα} [Mā shā’ Allāh] laudantur, breve caput CCCLXXXIII, ex Abū Ma‘shar excerptum, inscribitur: \Gr{περὶ τῆς μεθόδου τῶν Χαρανιτῶν ἤτοι ἐναλλαγῆς τοῦ κοσμικοῦ ἔτους} « de \textit{Harranensium} methodo, seu de revolutione anni mundi »\PrNote{2}{XLIV}{\textit{Catalogus codicum astrologorum Graecorum}, Brussellis 1898 sqq., t. I, p. 40, et t. II, p. 57; caput editum t. IV (1903), p. 124.}; et libris astrologis prohibitis, in Bibliotheca palatii imperialis Constantinopolitani asservatis, adnumeratur \Gr{καὶ ἡ βίβλος} \Gr{τοῦ Χαρανιώτ}[\Gr{ου}], \Gr{ἥτις εὑρίσκεται παρ’ Ἑβραίοις} « et liber \textit{Harranensis}, qui apud Hebraeos invenitur », fortasse, ut editor catalogi monet, idem \textit{ktābā d-ḥārānāyē} « liber Harranensium » qui a scriptoribus Syriacis memoratur\PrNote{3}{XLIV}{\textit{Catal. codd. astr.} I, 84.}.

Magnam inter Almagestum et opus Albatenianum differentiam esse nemo est qui illico non videat. Prius totam astronomiam veterum complecti studet, ne cupienti caelestia addiscere aliis libris opus sit; quod eveniret nisi multa obscure dicta et taediosissimae demonstrationes semper cum exemplis numeralibus valde inopportune commixtae lectorem potius deterrerent quam adiuvarent. Liber contra Albatenii, ut omnes qui ab Arabibus \textit{zīǵ} appellantur, non in usum tironum etiam scriptus est\PrNote{4}{XLIV}{Albatenii aetate tironibus inserviebant (ut libros dumtaxat adducam qui ad nos pervenerunt) compendium notissimum \Name{Alfragani} (al-Farghānī), et opusculum \Name{Thābit ibn Qurrah} quod \textit{tashīl al-maǵisṭī} « Almagesti explanatio » inscribitur, et, a Gherardo Cremonensi Latine versum, in multis codicibus exstat variis titulis insignitum (\textit{In expositione Almagesti, De iis quae indigent expositione} \textit{ante quam legatur Almagestum}, etc.).}, sed eorum qui iam elementa cosmographica bene cognoverint et observationibus calculisque caelestibus vacare cupiant. Plerumque igitur definitiones omittit; supputandi regulas ubique fere demonstrationibus destitutas praebet; saepe etiam quo modo tabulae construantur docere negligit, qua re libri capita ex magna parte nonnisi expositio usus tabularum sunt. Hoc suum propositum tamen al-Battānī aequali ratione persequi nescivit; unde factum est ut eius opus non omni parte expolitum et perfectum appareat. Iustis quidem causis talis inaequalitas interdum oritur; nam, ut nonnulla exempla praebeam, in XII et XXVI cap. idcirco probabiliter formulas supra morem geometrice demonstrat, quod ipse primus illas regulas invenerat; et XXVIII ac XXX cap. constructiones Ptolemaei fuse exponit ut quanam ratione numeros Ptolemaicos mutaverit ostendat. Sed alibi notiones viro iam rudimentis imbuto supervacaneas praebet; alibi autem, nimio brevitatis studio, res omittit quae non inutiles fuissent, ut quinque planetarum theoricam apud Ptolemaeum summopere perplexam. Regulae et tabulae Albatenianae sufficiunt quidem optime ad motus quinque planetarum supputandos; sed in motuum theoria exponenda deest concinna proportio ad Solis et Lunae doctrinam\PrNote{5}{XLIV}{Alia omissio p. 75, de qua adnot. 249-50.}.

In eo etiam ab \textit{Almagesto} recedit, quod, ut reliqui omnes Arabum astronomi, al-Battānī \Nal{XLV}etiam problemata astronomiae sphaericae ad astrologicas dumtaxat supputationes inservientia exponit, quae Ptolemaeus ac Theon semper omittunt; ita cap. XXXV de domibus caelestibus praefiniendis, et LIII–LV de supputandis annorum revolutionibus, radiationibus planetarum, ascensionibus inter paxillos. Quod sane Arabibus vitio non verterem; eo modo enim studium rerum mathematicarum caelestiumque fovebant, quod parvum admodum apud astrologos Graecos exstitisse videtur, licet hi multo magis fortasse quam Arabes ad certas philosophicas rationes artem vaticinandi constituissent.

Sermo Arabicus Albatenii, primo obtutu facillimus intellectu, non raro summopere obscurus et perplexus apparet cum propius consideratur. Sensus interdum aegre elicitur, ut plus semel in adnotationibus ostendi; verborum circuitus, vel periodus ut Graece aiunt, quibusdam locis nimis longa intricataque fit, quam obscuriorem etiam facit vocalium brevium ac interpunctionis defectus in codicibus Arabicis. Magnam praefationis partem et initium LV capitis hic memorare sufficiat. Multo perspicuior Ḥabash, Albatenio coaevus. Aliquid obscuritatis potest oriri e quibusdam terminis technicis non semper uno eodemque sensu adhibitis, ut de voce \textit{ikhtilāf} in doctrina Solis (adnot. p. 213) et de \textit{mora} in eclipsibus (adnot. p. 275) monui; quas voces ceterum iam Graeci saepe confuse usurpabant. Pag. 56, l. 9, distantia media vocatur \textit{al-bu‘d al-awsaṭ}, quod etiam apogeum medium epicycli designat. Si demonstratio XXVI capitis (interpolationibus demptis) exactiore esset dictione exposita, procul dubio a \Name{Regiomontano} et \Name{Delambre} tanquam falsa et mathematico viro prorsus indigna vituperata non esset.

Nec aliquot mendae reticeri possunt. Distantiam Ptolemaicam Solis a Terra non recte minuit, melioribus quam veterum observationibus nisus, sed Graecam supputandi rationem inopportune sequens (cap. XXX); Ptolemaei errorem in correctione angulorum quibus parallaxes determinantur, partim, non omnino, aufert, qui tamen eo tempore nullius ponderis erat (p. 82, et adnot. p. 259–62); pag. 104 (et 105, 110, adnot. p. 278) falsa quaedam a bonis praemissis concludit; non recte semper stationes lunares Arabum explicat (p. 125, adnot. p. 295––296); in incremento longitudinum fixarum supra catalogum Almagesti in parvum incidit lapsum, nullius sane momenti pro instituto suo (p. 124, adnot. p. 293–94); alia etiam non satis bene dicit p. 58, l. 16–18 (adn. p. 235), p. 78, l. 25–26 (adn. 254), et p. 145–46 (adn. 323). Potissimum piget nos praeclarum astronomum in iis quae perperam a veteribus Graeco–Syriis geographis prodita erant acquievisse, eorumque gravissimum geometriae errorem non refellisse p. 17 (adnot. 165–66).

At si capita quae tabulis praemittuntur talibus mendis non carent, Almagesto tamen longe sunt commodiora. Tabulas multo Ptolemaicis antecellere, in II tomo passim ostendam.

Observationibus caelestibus assiduam operam dedisse se auctor testatur, et cursus Solis, Lunae, quinque planetarum, nec non quarumdam fixarum loca summa diligentia per multos annos metitum esse\PrNote{1}{XLV}{Pag. 42, 43, 44, 52, 54, 56, 57, 65–66, 114, 124.}; nullumque cognovisse errorem quem non emendavisset (p. 66). Observationes fundamentales in urbe ar-Raqqah eum fecisse, p. xvii huius praefationis dixi. Instrumenta quibus usus est passim memorat. \textit{Astrolabium} p. 91, l. 4–5 et 40 occurrit in problemate mensuram exactissimam non requirenti; eadem p. 91 \textit{tuborum} usus commendatur. Ad observationes\Nal{XLVI} exactas inserviunt \textit{gnomon} praealtus, in duodecim partes divisus (p. 22–23); ingeniosissimus \textit{globus caelestis}, ab ipso Albatenio ut videtur excogitatus, quinque armillis praeditus (p. 138–42); \textit{triquetrum} seu \textit{regulae parallacticae}, tantae longitudinis ut mensurae illis peractae proveniant a circulo cuius diametrus 10 cubita seu fere 5 metra complectatur\PrNote{1}{XLVI}{P. 143-44, et p. 12, l. 17-19, p. 85, l. 2.}; \textit{quadrans muralis} cuius latus non minus metro\PrNote{2}{XLVI}{P. 142-43, et p. 12, l. 17-19, p. 85, l. 2.}; demum \textit{sciothericum} seu \textit{horologium solare} tam stratum quam erectum, ad horas temporales metiendas (p. 135–38). Aliis etiam instrumentis horas deprehendi monet, at non ita exacte ut sciotherico (p. 138, l. 31–32).

Qualia sint boni astronomi officia, qua ratione, diligentia et perseverantia observationes faciendae, al-Battānī p. 5, 127, 139 docet, optime monens in rebus caelestibus veritatem non attingi nisi assiduis multarum hominum aetatum laboribus. Ab iis igitur quae non satis certe constent affirmandis prudentissime semper abstinet; nec veteribus observationibus tantam fidem adiungit, ut ex earum cum recentioribus comparatione novas theoricas coniicere audeat. Obliquitatem eclipticae minorem Ptolemaica invenit, praecessionem annuam maiorem, et novis repertis valoribus utitur, sed nunquam affirmat variationes illas veritati esse respondentes et continuas; qua re ad discrepantias salvandas, quae ex inaccuratis veterum observationibus oriri potuerant, doctrinam trepidationis fixarum iure adhibere non vult. Melius putabat ignorantiam suam candide profiteri, quam ex incertis observationibus commenticium aliquid inferre. Disquisitiones philosophicas de systemate mundi, de natura sphaerarum caelestium et similibus plane omittit, quasi ad astronomiam pertinere eas non censeat. Quantum vero in observationibus exacte condendis al-Battānī Ptolemaeo praestiterit, certissime docent elementa ab eo constituta, ut eclipticae obliquitas, apogea Solis et quinque planetarum, anni tropici longitudo\PrNote{3}{XLVI}{Meliorem etiam invenisset si Hipparcho potius fretus esset quam observationibus fictis Ptolemaei.}, aequinoctiorum solstitiorumque et eclipsium dimensiones, ac alia summa laude digna nec fortasse hodiernis etiam astronomis inutilia. Item doctrina apparitionis Lunae novae, quam al--Battānī primus constituit, et sapientissimus adproximationum usus in quibusdam problematibus (licet primo obtutu a veritate mathematica dissidentium)\PrNote{4}{XLVI}{Exempla p. 58 (adnot. p. 234-35), 65 (adnot. 238), 94 (adnot. 273), 95 (adnot. 273-74), 137 (adnot. 318).}, virum operationum astronomicarum peritissimum ostendunt. Optime cognoscit auctor quantum perfectionis sit ab instrumentis exspectandum, quantum igitur fallaciae in nonnullis calculis arithmeticis exactissime ductis; qua re caelestes motus in tabulis usque ad minuta aut ad secundas tantum ponit, sicut observatoribus tunc temporis necessarium erat, nec in ridiculum errorem Ptolemaei incidit motus planetarum etiam in sextis praebendi. Calculos non raro praecisius duxisse, et numeros postea fecisse rotundos, patet ex tabularum inspectione et exemplo p. 234, adn. \textit{l}, allato.

IV. \textit{Trigonometria Albateniana.} — Quoniam nullus vetustiorum Albatenio scriptorum Arabum adhuc typis editus est qui problemata trigonometrica pertractet, iuvat quid noster huius scientiae compertum habuerit, ex ipsis formulis astronomiae sphaericae quantum fieri potest elicere et summatim exponere; praesertim cum tot falsa a scriptoribus historiae mathesis narrentur. Solus \Name{von Braunmühl}, ut antea p. xl dixi, antecessorum errores vitavit fere omnes, et crebrum usum proiectionis orthographicae in trigonometria Albateniana recte comperit; nonnulla alia addidisset si textum Arabicum cognovisset.

\Nal{XLVII}Functiones trigonometricae quibus al-Battānī utitur sunt \textit{sinus, sinus complementi} seu \textit{cosinus, sinus versus}\PrNote{1}{XLVII}{Indicae originis; p. 11 (adnot. p. 156) definitur: $\sin\operatorname{vers}a=R-\cos a.$}; Graeco more ad radium 60 partium, quem littera $R$ indicabo, referuntur. In his omnibus al-Battānī secutum esse Arabes vetustiores, qui Graecas et Indicas notiones in unum conflaverant, ostendi p. 154–56. Ut ipse p. 10, l. 33 sqq. fatetur, tabulam sinuum (t. II, p. 55–56) condidit chordas Ptolemaicas duplorum arcuum dimidiando.

\textit{Tangentes} et \textit{cotangentes} in usum dumtaxat gnomonicae adhibet, non tamquam veras functiones trigonometricas; qua re eas ad semidiametrum seu gnomonem 12 partium, Indico more, refert. Auctoris formulas (p. 22) collexi in adnot. p. 180–82; tabula umbrarum, seu cotangentium pro $R=12^{p}$, est t. II, p. 60.

Formulae Ptolemaicae a quibus sinuum proprietates illico deducuntur atque sinus summae aut differentiae duorum arcuum deprehendi possunt, p. 9–10 (adnot. 153–54) exposita sunt; formula ad supputandum sinum dimidii arcus etiam p. 10 (adnot. 157). Praeter has regulas auctor p. 11, l. 32–34 (cfr. ipsam tabulam sinuum et p. 78, adnot. p. 255) docet:
\LDisp{}{$\sin(180^{\circ}-a)=\sin a,$}

\noindent et, p. 11 (adn. p. 156):
\LDisp{}{$\cos a=\sqrt{R^2-\sin^2 a}.$}

Theorema: « in quolibet \textit{triangulo rectilineo} latera inter se eandem rationem habere quam sinus angulorum ipsis oppositorum », nescio an noster cognoverit. Ambabus tamen formulis p. 85 (adnot. p. 265) continetur; nam altera est\PrNote{2}{XLVII}{Maiusculis litteris angulos, minusculis latera illis opposita indico. In triangulis rectangulis est $b$ hypotenusa, $B$ angulus rectus.}
\LDisp{}{$c=a\dfrac{\sin(180^{\circ}-C)}{\sin A}=a\dfrac{\sin C}{\sin A}\qquad\text{i. e.}\qquad c:a=\sin C:\sin A;$}

\noindent altera similiter
\LDisp{}{$b=a\dfrac{\sin B}{\sin A}\qquad\text{i. e.}\qquad b:a=\sin B:\sin A.$}

\noindent Idemque deducitur a regula p. 22 (adnot. 180,\Gr{α}), quae ad triangulum rectangulum spectat.

Pro quolibet autem triangulo rectilineo formulam
\LDisp{}{$a=\dfrac{b\cos C}{R}+\sqrt{c^2-\dfrac{b^2\sin^2 C}{R^2}}$}

\noindent al-Battānī p. 78–79 (adnot. 255–56) a constructionibus geometricis Ptolemaei facile deduxit.

Pro \textit{triangulis sphaericis rectangulis}, ab ipsis taediosis Almagesti praeceptis, loco chordarum positis sinibus, derivavit:
\LDisp{}{$\cos b=\dfrac{\cos a\cos c}{R}\PrMark{3}\qquad\qquad\sin b=R\dfrac{\sin c}{\sin C}\PrMark{4}$}\PrText{3}{XLVII}{P. 20 (adn. 177–78), 21 (adn. 179,\Gr{α}).}\PrText{4}{XLVII}{P. 21 (adn. 178); et, absque Ptolemaei exemplo, p. 35 (adn. 196), 37 (adn. 199), 81 (adn. 258), 82 (adn. 259,\Gr{α}). Similiter $\sin a=\frac{\sin b\sin A}{R}$, p. 12 (adn. 162), 76 (adn. 251).}
\LDisp{}{$\sin a=R\dfrac{\sin c}{\cos c}\times\dfrac{\cos C}{\sin C}\PrMark{5}\qquad\qquad\cos A=R\dfrac{\sin c}{\cos c}\times\dfrac{\cos b}{\sin b}\PrMark{6}.$}\PrText{5}{XLVII}{P. 13–14 (adn. 163), 21–22 (adn. 180), 27 (adn. 188–89,\Gr{β}), 32 (adn. 195).}\PrText{6}{XLVII}{P. 21 (adn. 179,\Gr{β}), 79–80 (adn. 257), 81–82 (adn. 258–59).}

\Nal{XLVIII}Theorema « sinus laterum cuiuslibet trianguli sphaerici inter se esse ut sinus angulorum ipsis oppositorum » non ignotum Albatenio fuisse videtur, triangula \textit{sphaerica rectangula} quod attinet; cfr. quae in adnotationibus dixi p. 181, 194, 258, 259, et formulam \Gr{α} pag. 183, proiectione orthographica deductam, quae ante oculos, ut ita dicam, illud theorema ponit.

In resolvendis triangulis \textit{sphaericis obliquangulis} semel tantum, more Ptolemaico, theorema Menelai adhibuisse videtur, nempe in regula pag. 31–32 (adn. p. 192–93). In reliquis analemmate seu \textit{proiectione orthographica} utitur\PrNote{1}{XLVIII}{Cuius usum Arabes ab Indis praesertim didicisse ostendit \Name{von Braunmühl} I, 38-42.}, qua re opus non est ei triangula obliquangula in bina rectangula dividere. Proveniunt inde formulae pro ea aetate commodiores etiam quam quae trigonometria hodierna deducuntur; nam, ut exemplum praebeam, angulus horarius $t$ in XVI cap. (adnot. p. 189–91) supputatur:
\LDisp{}{$\operatorname{sin\,vers}t=\operatorname{sin\,vers}P-\dfrac{\sin h\operatorname{sin\,vers}P}{\operatorname{sin\,altit.\,merid.}},$}

\noindent ubi $P$ directe e tabulis Albatenianis potest elici\PrNote{2}{XLVIII}{Eadem in XXI cap., p. 33-34 (adn. p. 96,\Gr{β}). Problema contrarium, ad inveniendum $\sin h$, in XVII cap. et XXII (adnot. p. 192 et 196).}; cum nostra formula, $R=60^{p}$ sumpto, sit:
\LDisp{}{$\cos t=\dfrac{R^2\sin h-R\sin\varphi\sin\delta}{\cos\varphi\cos\delta}.$}

\noindent Item problema XI cap., p. 23 (adn. p. 183–85), proiectione orthographica resolutum, duas formulas requirit:
\LDisp{}{$\operatorname{sin\,diff.\,horiz.}=\dfrac{\sin h\sin\varphi}{\cos\varphi},\qquad\operatorname{cos\,azimuth}=R\dfrac{\operatorname{sin\,ampl.\,ort.}-\operatorname{sin\,diff.\,horiz.}}{\cos h},$}

\noindent quae nullo modo implicatiores sunt nostra:
\LDisp{}{$\operatorname{cos\,azimuth}=\dfrac{R^2\sin\delta-R\sin h\sin\varphi}{\cos h\cos\varphi}.$}

\noindent Ambas etiam apud \Name{Ḥabash}, nostro coaevum, occurrere et probabiliter ab Arabibus vetustioribus Albatenio inventas esse, iam in adnotationibus dixi; addatur quod \Name{von Braunmühl} p. 52–53 optime animadvertit, rationem scilicet prioris formulae (XVI cap.) deducendae non dissimilem esse ab ea qua auctor libri Indici \textit{Sūrya-Siddhānta} (cap. III, str. 37–39, vers. Burgess–Whitney, p. 261) regulam invenerat\PrNote{3}{XLVIII}{Similiter \textit{Sūrya-Siddhānta} III, 34-36, p. 259--260: $\sin h=\bigl\{(R\mathbin{\pm}\operatorname{sin\,diff.\,asc.})-\operatorname{sin\,vers}t\bigr\}\times$ $\times\frac{\operatorname{sin\,vers}P}{R}\times\frac{\cos\varphi}{R}.$}:
\LDisp{}{$\operatorname{sin\,vers}t=(R\mathbin{\pm}\operatorname{sin\,differ.\,ascens.})-R\dfrac{\sin h}{\cos\varphi}\times\dfrac{R}{\operatorname{sin\,vers}P},$}

\noindent ubi $R+\operatorname{sin\,differ.\,ascensionalis}=\operatorname{sin\,vers}P.$

\textit{Novas} etiam elegantesque solutiones al-Battānī auxilio proiectionis orthographicae invenit, ut XII capitis (p. 25–26, adn. p. 186–87), qua ex amplitudine ortiva et altitudine meridiana datis altitudinem Solis in primo circulo verticali elicit; quod problema aliter non poterat resolvi nisi longis adhibitis supputationibus.

Maximi vero ponderis sunt praecepta XXVI capitis, quibus auctor passim\PrNote{4}{XLVIII}{Cap. XXVI, p. 38–40 (adn. p. 200-04); cap. XLI, p. 87, l. 11–13; et cap. LIV, p. 131, l. 20–38 (cum adn. p. 307-09, ubi vera lectio restituitur).} utitur tanquam \textit{regula generali} ad resolvenda \textit{triangula sphaerica qualiacumque}, cum duo latera angulusque iisdem interceptus cognoscatur.

\Nal{XLIX}V. \textit{Operis astronomici versiones.} — Tres sunt; duae Latinae, tertia Hispanica.
\LCenter{\textit{a) Latina Roberti Retinensis.} — Notum est Ptolemaei Planisphaerium ad nos non}

\noindent pervenisse integrum nisi in versione Latina \Name{Rudolphi Brugensis}\PrNote{1}{XLIX}{Tolosae kalend. Iuniis 1143 absoluta. \Name{Jourdain}, duobus codicibus fretus, praefationem Rudolpho tribuit, versionem \Name{Hermanno Secundo} (seu \Name{Dalmatae}); sed \Name{Wüstenfeld} communem traditionem defendit. Cfr. etiam \Name{M. Steinschneider}, \textit{Die hebräischen Uebersetzungen des} \textit{Mittelalters}, Berlin 1893, p. 534-35, § 330.}, cui passim et sui et Arabis \Name{Maslem} (i. e. Maslamah al-Maǵrīṭī) observationes interpres interiecit.

In initio libri Ptolemaeus docet quo modo in plano aequatoris (ergo in proiectione stereographica) describendi sint meridianus, coluri, circuli tropici; quo modo postea ecliptica, quam, absque idonea demonstratione, etiam putat circulo repraesentari. Tunc Latinus interpres haec addit: « Metitur itaque (ait Ptolemaeus) descriptio nostra utrumque arcum \textit{NG}, et \textit{GH} partibus XXIII. punctis fere LI. ex eis quae CCCLX. totum \textit{ABGD} circulum metiuntur, quae par est distantia [sic] utriusque tropici a circulo aequinoctiali. Quem locum a Ptolemaeo minus diligenter perspectum cum \Name{Albatene} miratur et \Name{Alchoarismus:} quorum hunc quidem ope \textit{nostra} Latium habet, illius vero commodissima translatio \Name{Roberti} mei industria, Latinae orationis thesaurum accumulat: Nos discutiendi verbi rationem in libro nostro de circulis damus »\PrNote{2}{XLIX}{P. 234 editionis anni 1536, antea p. xxv, adn. 2 descriptae, qua Planisphaerium p. 227–274 continetur. Additamenta Maslem sunt p. 235, 238-39, 243, 262, 269, 270, 271; interpretis Latini p. 234 et 270. Locus adductus omittitur in editione: \Name{Ptolemaei} \textit{Planisphaerium.} \Name{Iordani} \textit{Planisphaerium.} \Name{Fed. Commandini} \textit{in Ptolemaei planisphaerium Commentarius}, Venetiis 1558.}.

\Name{Delambre}, \textit{Histoire de l’astronomie ancienne}, Paris 1817, t. II, p. 434, Latinum interpretem cum Maslem confundens, locum ita exponit: « Albategnius, dit le traducteur arabe Maslem, a remarqué que cette démonstration de Ptolémée laissait beaucoup à désirer: Alchoarism a été du même avis. Le traducteur latin partage ce sentiment; et pour compléter la démonstration, il renvoye à un ouvrage que nous n’avons pas ». Albatene esse al-Battānī etiam \Name{Steinschneider} ad \Name{Baldi} p. 452 (extr. p. 27) et \Name{Wüstenfeld}\PrNote{3}{XLIX}{\textit{Die Uebersetzungen arabischer Werke in} \textit{das Lateinische seit dem XI. Jahrhundert}, in Abhandlungen der k. Gesellschaft der Wissenschaften zu Gottingen, hist.-philol. Cl., t. XXII: 1877, p. 52.} in dubium non vocaverunt.

At nullo suorum librorum \Name{al-Battānī} occasionem habebat hanc constructionem planisphaerii memorandi, ne dicam obiurgandi. \Name{Al-Khuwārizmī} talem opportunitatem habuit in libro deperdito de construendo astrolabio, quem tamen Latinos aevi medii cognovisse et transtulisse ignoramus\PrNote{4}{XLIX}{Eius Latine reddita sunt \textit{Algebra, Liber de} \textit{supputandi ratione Indorum, Opus astronomicum.} Duo priora etiam typis expressa.}; in opere astronomico (\textit{zīǵ}) parum verisimile mihi videtur. At fortasse pro « \textit{miratur} » editionis impressae legendum est « \textit{miraretur} »; quasi Latinus interpres et glossator, ad eruditionem suam ostendendam, dixisset: Ambo praeclari illi astronomi errorem Ptolemaei haud dubio reprehendissent, si de hac re agendi occasio sibi fuisset.

Nomen \textit{Albatene} corruptum et alium quam al-Battānī virum designare non censeo. Robertus enim qui eum Latine transtulisse hic dicitur, manifeste est \Name{Robertus Cataneus}, in praefatione Rudolphi Brugensis in Planisphaerium (p. 232) memoratus, cui propositum erat libros Arabicos Latine reddendi. Plerumque \Name{Robertus Retinensis, Ketenensis, Cestrensis,\Nal{L} Castrensis} etc. nuncupatus; natione Anglus\PrNote{1}{L}{Sed cum \Name{Roberto Anglico} (saec. XIII) ne confundatur, de quo vide \textit{Le traité du quadrant} \textit{de maître} \Name{Robert Anglais} (\textit{Montpellier, XIII} \textit{siècle}), \textit{texte latin et ancienne traduction grecque} \textit{publiée par P. Tannery}, in Notices et extraits des mss. de la Bibliot. Nationale, t. XXXV, Paris 1896, p. 561-640.}; annis 1141 et 1143 vivus; mortuus Pamplonae in Hispania\PrNote{2}{L}{De eo \Name{Wüstenfeld}, op. cit., p. 44-47. Notitias de Qorani versione ab eo, rogatu Petri Cluniacensis, anno 1143 facta, praebet \Name{M. Devic}, \textit{Une} \textit{traduction inédite du Coran} [Dominici Germani a Silesia], in Journal Asiatique, ser. VIII, t. I, 1883, p. 368–75.}. Hunc ipsum Robertum canones astronomicos pro urbe Londinio iuxta tabulas Albatenianas condidisse, iam p. xxxiv–xxxv dixi; unde colligitur Robertum prae manibus habuisse totum Albatenii opus, capita ac tabulas, et comprobatur quod ex Rudolphi Brugensis verbis illatum erat. Versionis Roberti Retinensis nihil hodie superest, qua re nescimus utrum opus integrum an partem tantum ea esset complexa\PrNote{3}{L}{Nullo prorsus fundamento affirmat \Name{Wüstenfeld} p. 46 (cui \Name{Suter}, \textit{Die Mathematiker}, p. 46 subscribit) Robertum opus Albatenii transtulisse iuxta redactionem Maslamah al-Magrīṭī. Hic nonnisi tabulas Albatenianas aequationum luminarium et planetarum in compendium redegerat; Robertum e contrario etiam tabulas omnium mediorum motuum ad meridianum Londinii accommodasse scimus (aequationes ubique terrarum immutata exsistunt). Wüstenfeld procul dubio in errorem induxerunt observationes Maslamae in Planisphaerium, passim a Rudolpho Brugensi relatae.}.

\textit{b) Latina Platonis Tiburtini.} — Bis typis expressa. Editio prior inscribitur: \textit{Rudimenta astronomica} \Name{Alfragrani}. \textit{Item} \Name{Albategnius} \textit{astronomus peritissimus de motu} \textit{stellarum ex observationibus tum propriis, tum Ptolemaei, omnia cum demonstrationibus geometricis et additionibus} \Name{Ioannis de Regiomonte}, Norimbergae 1537. Alfraganus 26 folia, Albatenius 90 seorsum numerata complectitur. Huic alteri parti praemittitur \textit{Praefatio Platonis Tiburtini in Albategnium}, cuius initium: « Inter universa liberalium artium studia, quae Graecos, quaeque etiam prius invenisse constat Aegyptios, quae stellarum scientiam profitetur disciplina, et est et habetur iure princeps ». Versio f. 1,v. his incipit verbis: « In nomine Domini incipit liber Mahometi filii Gebir filii Crueni [leg. Cineni], qui vocatur Albategni, in numeris stellarum, et in locis motuum earum, experimenti ratione conceptorum, in quo LVII. capitula continuantur ». Sequitur capitum conspectus, quo absoluto, haec sunt (f. 3,v.): « Machometus Tinen filius Acharrani, qui et Albategni dictus, inquit: in cunctorum operum initiis omniumque rerum exordiis, principatus, et excellentia Dei laudi nomine, cuius exaltetur ac ipsius gloriae deputetur..... ». Fol. 90,r. explicit: « Simili quoque modo si necesse fuerit, ut per eas altitudo Lunae, vel aliarum stellarum accipiatur, cum longitudinis arcum a zenith capitis de 60 minueris, reliquum erit altitudinis arcus ».

Altera editio inscribitur \Name{Mahometis Albatenii} \textit{de scientia stellarum liber cum} \textit{aliquot additionibus} \Name{Ioannis Regiomontani}. \textit{Ex Bibliotheca Vaticana transcriptus}. Bononiae 1645, 228 paginas complectens, praeter 8 folia in initio non numerata. Editor Bernardinus Ugolottus, qui librum Ferdinando II Duci Hetruriae Magno dicat, et in praefatione haec habet: « Talem prorsus tibi amice Lector Albategnium exhibemus, qualem ex bibliotheca Vaticana iussu Lucae Valerii insignis Mathematici, et Romae olim publici professoris, transcriptum accepimus, hoc est tabulis ac paucis aliquot figuris destitutum et semibarbaro stylo a Platone Tiburtino, ex Arabico Idiomate in Latinum versum ». Putares ex his et e titulo editionis librum impressum esse ad fidem codicis manu scripti Vaticani. Minime; nam, ut iam \Nal{LI}\Name{Halley} animadverterat, a priore editione idcirco tantum differt quod illius erratis typographicis alia multa addit, et, in initio XXVII capitis, glossam marginis (a me p. 204 memoratam) verbis Platonis substituit. Exemplar igitur Bibliothecae Vaticanae non erat nisi ipsa editio Norimbergensis.

Codices manu exarati non desunt. Unus describitur a \Name{W. Schum}, \textit{Beschreibendes Verzeichniss der Amplonianischen Handschriften-Sammlung zu Erfurt}, Berlin 1887, p. 587, Quart nr. 350: \textit{Geber seu Albategni seu primum Almagesti de numeris et motibus stellarum}\PrNote{1}{LI}{Tituli scriptor Muḥammad ibn Ǵābir al--Battānī cum Ǵābir ibn Aflaḥ confundit; sed mirum in eundem lapsum esse errorem \Name{Schum}, in indice p. 873. De alio Pseudo-Ǵābir vide § 3, nr. VI, p. xxvii.}. Platonis praefatio antecedit; abrupte in LV capite desinit: « duos gradus per occasum loci celi in quo », quae sunt in ed. Norimb. f. 85,r., l. 24 = versionis meae p. 134, l. 15. — Alio codice eiusdem bibliothecae (\Name{Schum} p. 609, Quart nr. 364, I, f. 1,r.–v.) sunt « \textit{Tabule multiplicationis et divisionis et note ex libro Albategni extracte.} Iste due tabule extracte sunt de libro Albategni filii Gebir..... cuius titulus est de divisione circuli celestis ». Finis: « gradus exibunt si Deus voluerit ». Sunt igitur sumpta e II capite (de divisione circuli caelestis), i. e. f. 4,v.–5,v. ed. Norimb., p. 7–9 versionis meae\PrNote{2}{LI}{De codice eiusdem Bibliothecae false Albatenio tributo vide § 3, nr. V, p. xxv.}.

Aliud exemplar apud \Name{E. Narducci}, \textit{Catalogo dei manoscritti ora posseduti da} \textit{Don B. Boncompagni}, 2\textsuperscript{a} ed., Roma 1892, p. 70, nr. 107, 13º; ubi nunc, post Boncompagni mortuum, sit nescio.

Duobus etiam codicibus Bibliothecae Nationalis Parisiensis exstat; prior, membranaceus saeculi XIV, nr. 7266 insignitus, versionem Platonis f. 47,r.–112,v. complectitur, quam ab editionibus non differre nisi in minimis rebus iam affirmavit \Name{Sédillot} in introductione in textum \Name{Oloug Beg} p. xxxii. Cuius sententia mihi recta visa est, cum, anno 1897, obiter codicem evolvissem. Alterum autem, nr. 16657, f. 1,r.–82,r., inspicere inutile existimavi\PrNote{3}{LI}{De nr. 16658, cui Albatenii nomen perperam appositum, vide § 3, p. xxiii.}.

Exemplar Bibliothecae Ambrosianae Mediolanensis \Name{I. Schiaparelli} hoc modo mihi descripsit. Nota « \textit{H. 109. piano superiore} » insignitum; complures tractatus astronomicos complectens. Duabus diversis manibus exaratum, quarum prior, usque ad cap. XLVI absolutum, satis perspicua et elegans, altera vero, usque ad operis finem, difficillima lectu etiam iis qui in legendis chartis aevi medii versati sint. Figurae desunt, quibus tamen semper locus vacuus relinquitur. Codicem unde exemplar Ambrosianum fluxit iam imperfectum vel pessime exaratum fuisse testantur nonnulla spatia vacua. Prioribus LVI capitibus nonnisi parvae, nulliusque momenti, discrepantiae sunt ab editionibus impressis; sed LVII capite, libri ultimo, diversitas magna fit. Eius enim titulus « \textit{in perfectione operis} », ut in edd.; sed exordium toto caelo differt. Postea adpendix inscripta « \textit{De opere isto quod ad caeli similitudinem formatur} », de constructione globi caelestis agens, cuius prima verba: « Sphaeram aeneam ex omni parte tornatam in rotunditatem..... politae superficiei et in tornatorio instrumento ut ita dicam tornatam »; abrupte desinit: « qui per polos transiens duos..... ad duo aequalia..... et sibimet nostra [?] parare non ambigimus. Ex quatuor ». Post spatium vacuum ita pergit: « et uniuscuiusque similitudinem imprime. Cumque postmodum omnes stellas posueris, duos \Nal{LII}clavos ad duos polos » etc. — Sequitur altera adpendix \textit{De compositione lateris in aspiciendo}, quae est quadrantis descriptio, et in edd. prima pars capitis. Demum tertia inscriptio \textit{De compositione alhidadae per quam fiunt observationes}; sed deest expositio ei respondens, quae in editionibus exstat et libro finem facit.

Quae codex Ambrosianus imperfecte habet, longe melius sunt in duobus aliis exemplaribus, Marciano\PrNote{1}{LII}{Nota « \textit{Classe VIII, cod. XIV} » insignitum est; brevissime descriptum ab \Name{I. Valentinelli}, \textit{Bibliotheca manuscripta ad S. Marci Venetiarum,} \textit{codices mss. Latini}, Venetiis 1863–73, t. IV, p. 245––246. Membranaceum XIV saec., duabus columnis; ob multas abbreviaturas non facile lectu. Albatenius est f. 47,r.–85,v.; figurae, in margine inferiore delineandae, omnino desunt; tituli, qui singulis capitibus praemittuntur ut in textu Arabico, rubro atramento scripti sunt. Praefatio Platonis antecedit; at index capitum omissus.} et Vaticano\PrNote{2}{LII}{\textit{Cod. Vatic. Lat. n. 3098}; chartaceus. F. 1,r.– –108,v. est astronomia Leonis de Balneolis; f. 109 Expositio Magistri Campani de figura sectore; f. 110,r.–144,v. Albatenius, cum praefatione Platonis. Index capitum deest; tituli vero singulis capitibus praemittuntur.}. Nam ultimum caput ita in utroque inscribitur: \textit{Capitulum 57.}\textsuperscript{\textit{m}} \textit{in libri perfectione et in faciendo instrumentum ad celi similitudinem quod ovum} [M: \textit{omni}] \textit{appellatur nec non in constitutione duorum instrumentorum aspectus per que} [M omittit] \textit{fiunt observationes.} Incipit: « Quoddam ergo [V: igitur] eneum aut lapideum aut ligneum quadratum cuius quadratura..... ». Est descriptio quadrantis muralis, in editionibus quoque exstans, cui subsequitur alhidadae (seu triquetri); haec pars explicit: « çenit capitum de 90. minueris reliquum erit altitudinis arcus », quae sunt ultima verba in editionibus typis expressis. At ambo codices postea ita pergunt\PrNote{3}{LII}{M. fol. 83,r.,\textit{a}; V. f. 142,r.,\textit{a}. — Interpunctionis signa, in codicibus omissa, addo.}: « Rerum quidem occasiones originesque radicum numeri geometricalis demonstratorium inmitantes [sic], quas occasiones et origines in hoc libro scripsimus et monstravimus, semper invariabiliter permanebunt, si ullus [V: nullus] unquam in eis scrupulus remanebit. In eo autem quod observationibus et instrumentis deprehenditur, in augmento aut [V: vel] diminutione falsitas reperiri poterit [M: potest]. Illud quod quidem evenit [M: illud etiam quod evenerit] quia rei veritas sciri non potest, cum per longum tempus dimissum fuerit, si quid in illo [?] quod sentiri vel deprehendi possit apparuerit illud erit perparvum; si vero per brevis temporis spacium fuerit dimissum, licet sit paucillum, nil tum tamen videbitur. Ac vero falsitatis illud quod propter instrumenti divisionem seu propter situm aut tortuositatem contingit si per idem instrumentum..... ». Sunt considerationes generales quibus in codice Ambrosiano et in textu Arabico (versionis meae p. 138–39) iure ultimum caput orditur.

Iis absolutis, M f. 83,r,\textit{b}, V f. 142,r., haec sequuntur: « Ac postquam ad istud in hoc nostro libro Deo opitulante pervenimus et quidquid necessarium fuit secundum posse nostrum diximus, ut ei finem imponamus nobis visum est ydoneum ut, priusquam tabularum constitutiones incipiantur, opus instrumenti quod ad celi similitudinem formatur [M: formabitur] et ovum [M: omni] nuncupatur [M: nuncupabitur], nec non 2. instrumentorum opera que in Almagesto representantur, quorum alterum laterem alterum alhidadam nominamus, ostendemus; quibus plane monstratis tabulas Deo volente constituemus\PrNote{4}{LII}{Brevius textus Arabicus; cfr. versionem meam p. 139 et correctiones p. 321.}. — \textit{De opere instrumenti} \textit{quod ad celi similitudinem formatur} [M: \textit{informatur}] \textit{et ovum} [M: \textit{omni}] \textit{nuncupatur.} \Nal{LIII}Speram eneam ex omni parte in rotunditate fortiter verificatam, polite superficiei et [M omitt.] in tornatoris instrumento ut ita dicam intornatam, cuiuslibet quantitatis accipe; in quam 2. poli per oppositionem secundum dyametrum insignentur, spatiumque quod inter 2. polos extitit in 2. dividens equalia signabis, super quod punctum circulum qui speram per 2. equalia partiatur circinabis. Hunc autem in 4. equa diligenter dividens, quemlibet illorum 4. punctorum centrum constituas, supra quod circulum primo circulo equalem circumducito, qui per 2. spere polos transiens primum circulum secundum rectum angulum in 2. dividat equa. Post hec quemlibet primi circuli quadrantem in 90. partes dividens, ex eis secundum quantitatem declinationis que est 23. g. et 35. sume; et si volueris totum circulum in 360. partes ad circulum directum partire, ita ut sit circulus directus, de quibus cum circino secundum declinationis quantitatem accipiens, alterum circini pedem in altero 2. polorum pone, alterum vero ad secundum circulum vertens, locum circuli quem tetigerit puncto signabis. Similiter ad alterum polum faciens circulum imprime, positionis [?] contrarium vertens, et ita 2. circulos super 2. punctos se se in opposito secantes circumduces, quorum alter equinoctialis, alter vero signorum circulus nuncupatur ».

Hucusque omnia cum textu \textit{Arabico} et versione mea (usque ad p. 139, l. 37) quadrant; sed codices Marcianus et Vaticanus \textit{ita pergunt:} « Ac illa eius puncta 2. circuli signorum poli dicuntur. Quapropter signorum circulus a circulo directo secundum quantitatem inter 2. polos positam declinabit, eruntque in spera 4. poli, quorum bini et bini super spere dyametrum in opposito continentur. Erunt etiam in ea 2. circuli qui speram in 2. equalia et se se super 2. punctos sibimet oppositos secabunt; qui circuli sunt primus et secundus circulorum ». Semper ita crescit eorum discrepantia a textu Arabico \Name{Albatenii}, quo multo sunt longiores. \textit{Globi} descriptione absoluta (cfr. p. 140, l. 7 versionis meae), codices illi (M f. 83,v.,\textit{a}, sub finem) habent\PrNote{1}{LIII}{Sequentia nonnisi passim cum codice Vaticano contuli.}: « Hijs omnibus itaque peractis, eneum circulum plane superficiei, cuius latitudo sit unius digiti, grossitudo vero sit mediocris, ita tamen quod nusquam curvari aut alterari possit constituas; intra quem supradictam speram, ita quod spere superficies interiori circuli superficiei quasi adhereat et sine difficultate circumvolvatur eumque in omni parte contingat, adaptabis. Idem vero circulus ab exteriori parte cum circino rotundetur; cuius superficiem in 4. equales partes, et unamquamque quartarum in 90., partiaris, numerumque partium in tertia circuli parte interiori scribas; et intervallorum divisiones ad exteriora protrahens, in unaquaque quarta 18. intervalla reperies. Postea ex 4. punctis quartarum 2. sibimet opposita puncta polos constituas; a quibus numerare incipiens, numerorum litteras que sunt 5., 10., etc. in singulis intervallis inscribas... ». Haec prima armilla duobus clavis in polos eclipticae infigendis connectetur globo, ita ut circa clavos illos leviter volvi possit; manifeste est \textit{armilla coluri solstitiorum}, in qua latitudines fixarum numerantur.

Docent postea ambo codices (M f. 83,v.,\textit{b}; V f. 143,r.,\textit{a}) quo modo in globo stellae fixae signentur: « Si autem in spera stellarum fixarum loca, in signorum figuris stabilita alijsque ymaginibus in meridie ac septentrione locatis assignata, designare volueris, perfectum circulum eneum versus orientem vel occidentem circumvolvas, donec orientalis eiusdem circuli quarta, cui partitiones impresse sunt, signorum partem vel gradum, in qua vel in quo illo \Nal{LIV}in tempore quo spera designabitur stella fuerit, cadat. Dehinc latitudinem stelle diligenter observans, secundum eius latitudinis quantitatem in enei circuli parte a loco stelle versus latitudinis partem numera, et ubi numeris terminabitur in spera punctum signabis, quia ipsum erit eius stellae centrum. Circa quod parvum circulum circinabis; quem\PrNote{1}{LIV}{Aliquid fortasse excidit; cfr. versionem Hispanicam.} inter stellas 6. quantitatum, ut circuli stellarum qui sunt eiusdem quantitatis equales existant, constituas; quedam enim stellarum quibusdam alijs sunt maiores stellis. At si volueris stellas in \textit{hoc libro} scriptas ac in spera designare, sufficit; si autem omnes 1022. stellas, quibus omnes [V: 56] figure circuli signorum et que extra erunt representantur, in ea locare volueris, ipsarum loca ex libro \textit{almagesti} eo in tempore quo istud facere cupis quemadmodum per aspectum invenimus subtrahas, et uniuscuiusque figure similitudinem ut proprio nomini contingat imprime. Cumque positionem omnium stellarum perfeceris, 2. predictos clavos ad alios 2. polos transmutans super equinoctialis circuli polos, super quos spera volvitur, circumrotatos constituas, ipsosque 2. clavos firmiter affigens eos usque ad enei circuli planitiem abscindas; spereque circumrotatio suavis et sine ullo multo [V omitt.] labore, et super 2. polos existat ».

« Postea alium circulum eneum secundum alterius circuli quantitatem in interiori sui parte componens, ipsius latitudo alterius circuli latitudinem sesqui constituatur. Quandam etiam tabulam eneam cuius longitudo dyametro huius secundi circuli, cum eiusdem circuli latitudine, tripla sesquiseptima sit constituas, ipsiusque latitudo eiusdem spere dyametro fere sequialtera ponatur fieri [?] dicit, quia aliquantulum plus debet continere. Dehinc predicte tabule 2. extremitates vel capita in unum tenaci soliditate coniungens, eam veraciter rotundabis ut rotunde sedili assilientur [l. assimiletur?], et super ipsius sedili libra circulum adaptans et ei diligenter consolidans, eius circuli superiorem superficiem ad unguem lineabis [l. limabis] ». Huic secundae armillae quoque gradus inscribi iubent, et in quarta orientali australi ortus hiemales, in orientali boreali ortus aestivi etc. (cfr. p. 142). Est enim \textit{armilla} \textit{horizontis}, intra quam globus cum armilla priore versus boream et austrum volvitur. Quibus omnibus factis, ortus occasusque signorum, arcus diei etc. facile deprehendentur, sicut codices prolixe docent; haec descriptionis instrumenti pars his verbis concluditur: « illud vero quod ad circuli perfectionem restat, arcum noctis esse non dubites. Post hoc autem et alia multa que hic recitenda [l. reticenda] facere decrevimus in spera deprehendentur ».

Instrumentum igitur non \textit{ovum} \Name{Albatenii} sed \textit{sphaeram solidam} (\Gr{στερεὰ σφαῖρα}) \Name{Ptolemaei} (cfr. p. 320, adn. 2) esse liquidum est. Codices autem postea ita pergunt (M f. 84,v.,a): « Hanc autem eandem speram si aliter operari volueris ut per eam altitudines et horas aliaque quam plurima cognoscere valeas, super dictum circulum eneum quem per 2. polos transire diximus facies 2. foramina 2. polorum..... ». Permagno verborum circuitu quo modo \textit{aliae armillae} construantur globoque aptentur docent; unde aliquid oritur simile \textit{astrolabio} \textit{sphaerico} (\Gr{ὄργανον ἀστρολάβον}) \Name{Ptolemaei}, de quo p. 320, adn. 1. Descriptio e \textit{diversis fontibus} conflata videtur, nam, ubi de instrumento suspendendo agitur, haec sunt (M f. 85,r.,a; V f. 144,r.,a): « in huius autem una foraminis extremitate ex utraque parte quoddam signum imprimas. \textit{In alio libro} inveni: quandam abscisionem facias in qua quemdam perpendicularem\Nal{LV} anulum anulo abstrolapsus [l. astrolabii] similem adaptabis, cui alterum iterum anulum aliquantulum maiorem, ad eius similem a quo pendes abstrolapsus, concatenabis; perpendicularis autem anuli summitatem polique dimidium perforando cum quodam rotundo clavo, ipsum anulum eidem polo similiter alligabis, ut cum speram manu volveris ad similitudinem abstrolapsus ab ipso pendeat..... ». Ostendunt etiam quo modo gradus zodiaci orientes, occidentes, culminantes deprehendantur, quo modo horae diei elapsae, et azimuth (« cenit ») Solis, ortus et occasus. Haec pars de instrumenti usu explicit: « Istorum circulorum grossitudines eiusdem quantitatis esse necesse est, ut unus alium non excedat; spera quoque tam caute stabiliri debet ut, cum per suspendiculares anulos suspensa fuerit, nusquam declinet, sed perpendiculariter pendere dicatur ». Sequitur brevis figurae instrumenti descriptio: « Sit igitur ad spere similitudinem circulus \textit{m n}, cuius polus in plano centrum ipsius est punctus \textit{a}..... »; finis haec est: « Rotundus clavus qui perfecte [V: profunde] ingrediatur ut polus a suo loco non recedat infigatur. Et si volueris quoddam punctum alio in loco sub orizonte secundum libitum facias, hoc autem manifestum est quod perpendicularis loco [V: locus] cenit capitum designat, a quo circulus equinoctialis secundum poli septentrionalis elevationem ab orizonte versus meridiem elongabitur. et hec est figura subscripta ». Figura in ambobus codicibus deest; M addit: « Explicit liber Albateni. Deo gratias. Amen ».

Codicibus igitur ac editionibus inter se et cum textu Arabico comparatis, haec colliguntur: Plato Tiburtinus \textit{capita omnia vertit}\PrNote{1}{LV}{Consulto in primo capite professionem fidei Muslimicae versusque Qorani praetermisit, quae in versione mea sunt pag. 4, l. 38–p. 5, l. 6, et p. 5, l. 16–22.}, \textit{sed tabulas probabiliter et adpendices} quae fortasse tabulis commixtae erant (cfr. adnot. p. 322) \textit{omisit}. Prima pars ultimi capitis, qua considerationes generales exponuntur, a Platone versa est, et suo loco exstat in codice Ambrosiano; sed in codd. Marciano et Vaticano post descriptionem quadrantis ac triquetri transposita, in editionibus aliisque codicibus omissa. Descriptio autem sphaerae armillaris, difficilis intellectu et in exemplari Arabico Platonis iam multum fortasse corrupta, auxilio aliorum librorum\PrNote{2}{LV}{De globis caelestibus et sphaeris armillaribus iam ante Platonis aetatem multi Arabes peculiares libellos scripserant.} infelicissime restituta est, nec Albatenii menti respondens; omissa in nonnullis codicibus et in editionibus; in finem libri transposita in codd. Ambrosiano, Marciano, Vaticano. — In reliquis, codices et editiones Platonis Tiburtini optime inter se conveniunt, praeter parvos, at non infrequentes, amanuensium et typothetarum errores. Apogea tamen planetarum, quae p. 114, adn. 1, dixi in editionibus paucum opportune in fine XLVII cap. exponi, recte in codd. Marciano et Vaticano (ac fortasse in aliis) finem XLV, ut in textu Arabico, faciunt.

Manifeste \textit{aliis} quam \Name{Albatenii} tabulis usus est \Name{Plato} versioni libri \textit{Embadorum} \Name{Savasordae} (ed. Curtze, p. 182) ita subscribens: « Finit..... in latinum sermonem translatus anno Arabum DX mense saphar, die XV eiusdem mensis, hora tertia, Sole in XX gradu et XV minuto Leonis, Luna in XII gradu et XX minuto Piscium, Saturno in VIII gradu et LVII minuto Tauri, Iove in Arietis XXVI gradu [Curtze in versione Germanica 27°] et LII minuto, Marte in Libra XXVII . XV, Venere in Libra II . XXVIIII, Mercurio in Leone XIIII . XLV, Capite in Cancro 0 . I, Cauda in Capricorno 0 . I ».

Exemplar Albatenii ad cuius fidem Plato versionem suam fecit ex eodem archetypo ortum\Nal{LVI} esse e quo codex Arabicus Escurialensis infra, nr. VI, ostendam. Platonem recte \Name{Halley}, l. c., p. 913, iudicavit neque linguarum satis scientem, neque astronomica disciplina instructum; eius versio igitur, obscura semper et barbarico sermone scripta, multis locis nullum sensum praebet\PrNote{1}{LVI}{Praefationem suam ita concludit: « In quo opere si qua forte difficultas lectorem offenderit, ne hanc aestimet interpretis vicio accidisse, sed materiei gravitate. Est enim liber, etiam in Arabico gravissimus, tum quia scientia subtilissima est, et rationes perplexae, tum quia in plerisque locis geometricae demonstrationes ex industria subtrahuntur, tanquam negocio non rudibus, sed peritis instituto. Deum ergo scientiae autorem adiutorem invoco ».}. Quod sane etiam de omnibus fere aliis versionibus aevi medii dici potest. Exemplum praestantissimum in initio LV capitis.

Quo anno translationem suam absolverit ignoramus; procul dubio priore XII saeculi medietate, qua Plato in urbe Barcinone (hodie Barcellona) floruit. \Name{B. Boncompagni}\PrNote{2}{LVI}{\textit{Delle versioni fatte da Platone Tiburtino} \textit{traduttore del secolo duodecimo}, in Atti dell’Accademia Pontificia de’Nuovi Lincei, t. IV, 1851, p. 247–-286. Cuius plagium impudens est \Name{L. Béziat}, \textit{Notice sur Platon de Tivoli, traducteur du XII\textsuperscript{e} siècle}, in Nouvelles Annales de mathématiques, rédigé par Gerono et Bourget, II série, t. IX, Paris 1870, p. 145–-162 (cfr. \Name{Boncompagni} iisdem Nouvelles Annales p. 286-287).} eum dicit hos libros etiam Latine vertisse:

\Name{Theodosii} \textit{sphaerica}, ex Arabico; bis anno 1518 Venetiis impressa.

\textit{Propositiones} \Name{Almansoris}, seu \textit{Capitula stellarum oblata Regi magno Saracenorum} \textit{ab} \Name{Almansore} \textit{astrologo}, ex Arabico. Venetiis impressae annis 1492, 1493, 1501, 1519 etc. Hanc versionem dicit se « in civitate Barchinona [edd.: Bardonia] anno Arabum 530 [edd.: 1530!], 18. die mensis dullugida », absolvisse, i. e. 18 dhū ’l-ḥiǵǵah 530 heg. seu 15 Septembris 1136 iuxta usum astronomicum, 16 Sept. iuxta usum civilem Muslimorum.

\Name{Abualcasim filii Asaphar} \textit{liber in operibus Astrolabii}, ex Arabico. Auctor, Abū ’l-Qāsim Aḥmad Ibn aṣ-Ṣaffār, obiit 426 heg. (inc. 15 Nov. 1034); vide \Name{Suter}, \textit{Die Mathematiker} p. 86 (nr. 196) et 225; \textit{Nachträge} p. 169.

\Name{Savasordae} \textit{liber embadorum}, ex Hebraico. Editus et Germanice versus a \Name{M. Curtze}, \textit{Urkunden zur Geschichte der Mathematik im Mittelalter und der Renaissance}, t. I, Leipzig 1902, p. 10–183 (= Abhandlungen zur Geschichte der mathematischen Wissenschaften, t. XII). — Versio absoluta « anno Arabum DX mense saphar », i. e. 14 Iun.—12 Iul. 1116.

\Name{Alkasem filius Achasith} \textit{de nativitatum revolutionibus}, ex Arabico. Auctor, al--Ḥasan ibn al-Khaṣīb, X saec. Chr. fuit; \Name{Suter}, \textit{Die Mathematiker}, p. 32, nr. 62; \textit{Nachträge}, p. 162.

\Name{Ptolemaei} \textit{Quadripartitum} seu Tetrabiblus, ex Arabico. E comparatione aliquot codicum cum editionibus certissime colligo hanc esse versionem, barbarum sermonem redolentem, quae, sine translatoris nomine, persaepe typis expressa est; prior duarum quae commentario ‘Alī ibn Riḍwān (Haly Heben Rodan), Venetiis 1493 et 1519 impresso, praemittuntur. Manifeste ab editoribus addita; altera enim ex Hispanico fluxit ut Commentarius.

\Name{Abohaly} \textit{de revolutionibus nativitatum}, ex Arabico. Liber etiam a Iohanne Hispalensi translatus, cuius versio impressa exstat. Auctor Abū ‘Alī al-Khayyāṭ, saec. IX Chr.; de quo \Name{Suter}, \textit{Die Mathematiker}, p. 10, nr. 17.

Fortasse etiam \Name{Aeneas} \textit{de pulsibus et urinis}, e Graeco; \Name{Boncompagni} p. 285.

\Nal{LVII}Idcirco \Name{M. Steinschneider}\PrNote{1}{LVII}{\textit{Jusuf ben Ibrahim und Ahmed ben Jusuf}, in Bibliotheca Mathematica hrsg. von G. Eneström, 1888, p. 113.}, cui \Name{Suter}\PrNote{2}{LVII}{\textit{Die Mathematiker}, p. 43, nr. 78; \textit{Nachträge}, p. 163–64.} subscribit, putat Platoni Tiburtino esse etiam versionem \textit{commentarii} \Name{Aḥmad ibn Yūsuf} ibn ad-Dāyah in \textit{Centiloquium} (\Gr{Καρπός}) \textit{Pseudo-Ptolemaei}\PrNote{3}{LVII}{Impressa post Commentarium ‘Alī ibn Riḍwān in Quadripartitum, Venetiis 1493 et 1519.} tribuendam, quod in eius fine haec sunt: « Perfecta est huius libri translatio 17. die mensis martij. 12. die mensis gumedi secundi: anno arabum 530 », i. e. 12 ǵumādà II 530 seu 17 Martii 1136 iuxta astronomicum usum. Affirmat enim Steinschneider Iohannem Hispalensem, \textit{cui codices versionem illam tribuunt}, chronologia Arabica nunquam usum esse. At vehementer errat; nam, ut exemplum praebeam, versio Alfragani, quam certissime scimus a \Name{Iohanne} esse factam, in aliquot codicibus\PrNote{4}{LVII}{Duo apud \Name{W. Schum}, \textit{Beschreibendes} \textit{Verzeichniss der amplonianischen Sammlung}, Fol. nr. 378, et Quart nr. 351,28°.} absoluta fertur « XXIV die quinti mensis lunaris anno Arabum DXXIX existente XI die mensis Martii ere MCLXXIII », et re vera, iuxta astronomicum Muslimorum usum, 24 ǵumādà I 529 heg. est 11 Martii 1173 aerae Hispanicae seu 11 Martii 1135 Chr. Restituatur itaque \Name{Iohanni Hispalensi}, Platonis Tiburtini amico, haec Commentarii in Centiloquium versio.
\LCenter{\textit{c) Versio Hispanica.} Eam duobus codicibus exstitisse scimus. Alter, hodie deperditus,}

\noindent saeculo XVII pertinebat ad bibliothecam D. Juan Cortés; descriptus a \Name{Nicolao Antonio}\PrNote{5}{LVII}{\textit{Bibliotheca Hispana vetus autore} D. \Name{Nicolao Antonio Hispalensi}, \textit{curante Francisco Perezio Bayero}, t. II, Matriti 1788, p. 82, c. 2}, cuius verba refert \Name{Rico y Sinobas}\PrNote{6}{LVII}{\textit{Libros del saber de astronomia del Rey} D. \Name{Alfonso X} \textit{de Castilla}, t. V, pars 1\textsuperscript{a}, p. 19–20.}. Alter in Bibliotheca Arsenalis Parisiensi asservatur\PrNote{7}{LVII}{\Name{Eug. de Ochoa}, \textit{Catálogo razonado de} \textit{los manuscritos españoles existentes en la biblioteca real de Paris, seguido de un suplemento que} \textit{contiene los de las otras tres bibliotecas públicas} \textit{(del Arsenal, de Santa Genoveva y Mazarina)}. Paris 1844, p. 663–64, nr. 11 Bibliothecae Arsenalis. In Bibliothecae Catalogo ab \Name{H. Martin} confecto nr. 8322 gerit.}. Incipit: « \textit{Aquì se comienza el libro de los canones de Albateni que mandò escrevir} \textit{el muy noble Rey Don Alfonso, à quien Dios dé vida e salud por mucho tiempo} ». In codice Parisiensi (f. 1–3) sequitur index capitum, cuius nulla mentio Nicolaus Antonius facit. Postea in ambobus: « Capítulo I del prólogo de este libro. Dixo Mohamad [P: Mahomat] fijo de Geber Albateni [P: Albatheni], que la primera cosa en que debe home comenzar en cada libro, es de loar à Dios e alabarlo, que dió entendimiento all home con que se pueda [P: puede] allegar à estas sciencias preciosas. E [P: Et] yo Mahomad [P: Mahomat] el sobredicho, despues que estudié [P: studié] mucho en esta sciencia, \textit{que es la sciencia} [P omittit] de la astrología, y aturé de pensar en ella..... ». Multa igitur textus Arabici et Platonis omissa sunt, ad artem rhetoricam potius quam ad astronomiam spectantia. Liber explicit ut versio Platonis et textus Arabicus: « Et otrosí si ovieres mester de tommar con ellas su altura de la luna o de qual estrella quier en que mengües el cerco del arredramiento que es del zonte de la cabeza de XC. e lo que fincare serà ell arco de la altura »\PrNote{8}{LVII}{Iuxta P; alterius codicis finem Nicolaus Antonius non dedit.}.

Idcirco \Name{Rico y Sinobas} autumat huic versioni falso nomen regis Alphonsi apponi, quia in ambobus codicibus alia scripta exstant quae perperam tanquam iussu Alphonsi translata exhibeantur\PrNote{9}{LVII}{Sed cfr. adn. 2 et 3 paginae sequentis.}. Lubricissimo postea fundamento asserit opus non posse nisi ad XV saeculum \Nal{LVIII}pertinere\PrNote{1}{LVIII}{\textit{Libros del saber}, l. c., p. 20: « Pero sobre este primer tratado, por la redaccion castellana de las lineas anteriores, se puede asegurar casi con certeza que están escritas ó arregladas en el siglo XVI, no pudiéndolas conceder mas antigüedad que la del siglo XV, época de la cual hemos visto en la Biblioteca del Museo Británico, un Códice latino con el título de Cánones y tablas astronómicas de Albateni ».}, obliviscens codicem Parisiensem, ex Ochoa testimonio, XIV saeculi esse. Ambo figuris illustrati.

Cum operis descriptiones ab \Name{Antonio} et \Name{Ochoa} factae ad certum iudicium ferendum non sufficerent, Georgio \Name{Salmon} humanissime adiuvante non pauca codicis Parisiensis in usum meum exscribenda curavi. Unde patuit codicem \textit{mutilum} esse (desiderantur enim capita XXVI– –LIII omnia), scripturam Gothicam ad \textit{finem XIII saeculi} pertinere, sermonem Hispanicum optime cum \textit{Alphonsi X aetate} (1252–82) quadrare; nullam igitur causam esse cur iudicio \Name{Rico y Sinobas} subscribamus. Codex membranaceus in–folio, 142 foliorum, f. 1–27 \textit{Canones} \textit{de Albateni} (mutilos ut dixi) complectitur, f. 28–93 \textit{Tablas de Albatheni}, f. 94,r.–135,r. \textit{De} \textit{las Tablas de Zarquiel}\PrNote{2}{LVIII}{I. e. \Name{Arzachel, az-Zarqālī}. Prima tabularum est \textit{Tabla de las sennales de los annos} \textit{arauigos}. Nullo prorsus fundamento \Name{Rico y Sinobas}, l. c., p. 20, de codice a Nicolao Antonio descripto haec etiam addit: « Este contenia además unas tablas astronómicas, adicionadas con algunas dichas de Azarquiel, que por nuestra parte no las creemos Alfonsíes, sino copia de un Códice tabular y canonicio anónimo, redactado en el siglo XV ó tal vez á ultimos del XIV en Italia, con la ficcion de haber escrito á su cabeza el nombre respectado de aquel sábio astrolomiano de Toledo en el siglo XI, y de cuyos manuscritos apócrifos hemos vistos en Londres y París algunas copias antiguas ».}, f. 136–42 \textit{Libro del quadrante sennero}\PrNote{3}{LVIII}{Haud pauca falsa de hoc libello scripsit \Name{Rico y Sinobas}, l. c., p. 20–22 et 36–38; cfr. descriptionem in Catalogo \Name{Ochoa}, p. 663.}. Tabulae Albatenii ad amussim fere cum textu Arabico Escurialensi congruunt, ut melius t. II ostendam. Capita a codice eiusdem familiae cuius versio Platonis manare certum est; caput enim XXV ipsissimas corruptelas praebet quas textus Escurialensis et Plato; ultimum caput simul cum quadrante ac triquetro sphaeram armillarem describit qualem codices Platonis exhibere antea vidimus; adpendices codicis Escurialensis desunt.

Ultimum caput inscribitur \textit{De encerrar este libro y como se deue fazer ell estrumente} \textit{el que es en figura del cielo a que dizen la spera} [\textit{y}] \textit{los dos estrumentes para rectificar}; incipit: « Quanto auemos dicho en este libro de las causas y de las rayzes de los cuentos quanto fue dello por la carrera geometriana y la prueva. sepas que fincara todauia y non se mudara. Et quanto auemos dicho por los rectificamientos..... ». Sunt considerationes generales textus Arabici, quas in nonnullis etiam Platonis codicibus exstare vidimus. Iis absolutis, ita codex pergit (f. 23,r.): « De como deuen fazer la spera. Toma spera de arambre bien redonda y bien fecha y bien certa de qual tamano quisieres y faz en ella dos polos ell uno en so opposito dell otro sobre el diametro de la spera. Et parte lo que es entre estos dos polos en la sobrefaz de la spera por dos medios eguales y rebuelue sobre cada uno dellos una linna que taje la spera por dos medios. Et desi parte la por quatro quartos eguales y pon sennos puntos sobre cada quarto y faz ell un punto dellos centro y rebuelue sobrell un cerco que sea tamanno como el cerco primero y que passe sobre los dos polos de la spera y que taje el primero cerco por dos medios en dos logares oppositos sobre angulos derechos. Et parte un quarto del cerco primero por XC partes y toma dello tanto como toda la declinacion la que es XXIII grados y XXXV menudos. Et si quisieres parte \Nal{LIX}el cerco por CCC y LX partes que son del cielo derecho. Et toma dellas tanto como los grados de la declinacion con el compas y pon la una de sus piernas sobrell un polo y rebuelue la otra pierna sobrel segundo cerco y faz y sennal y pon y un punto et assi faraz con ell otro polo. Et que sea la buelta del compas al contrario de la parte primera la que es opposita con estos dos puntos. Et con esto auras sennalado dos cercos que se tajen sobre dos puntos oppositos y pon ell un cerco de los dos que sea cerco dell eguador del dia. Et ell otro cerco de los signos ».

Hucusque omnia et cum textu Arabico et cum versione Platonis congruunt; quae sequuntur ad amussim cum \Name{Platone} conveniunt (cfr. p. LIII): « Que sean estos dos puntos los dos polos de los signos\PrNote{1}{LIX}{Nonnulla exciderunt; cfr. versionem Platonis antea relatam.} del cerco del cielo derecho tanto como a entre los dos polos y auras fecho en la spera quatro polos. Cada dos polos ell uno en opposito dell otro sobrel diametro de la spera. Et auras fecho otrossi dos cercos que taje cada uno dellos la spera por dos medios y tajan se ellos mismos sobre dos puntos oppositarios los que son en el cerco primero y el segundo ». Globi descriptione absoluta, ita f. 23,v. pergit, semper cum Platonis codicibus conveniens: « Et desi toma una armella de arambre que aya quatro fazes y que aya en su anchura tanto como un dedo y que sea su gordura deguisa que non se ajetra y faz en la faz que es de dentro con un compas cerco que sea tamano como un cerco de los que ouiste fecho en la sobrefaz de la spera enguisa que se rebuelua la spera de dentro desta armella sin quexedumbre ninguna y que tanga la armella ala spera en cada parte. Et desi faz otro cerco de parte defuera y parte la una faz dellas por quatro partes eguales y desi parte cada un quarto dellos por XC partes y pon el cuento de las partes en la tercia parte de la altura de la armella, la que es faza de dentro y que passen los partimientos de los cuentos en los tercios que fincaro et caera en cada quarto XVIII logares por el cuento. Et pon dos puntos de los puntos de los quartos de los que son oppositos dos puntos de los polos. Et comiença de contar de cada uno dellos desde V fata XC y que vaya de V en V..... ».

Stellarum collocationem in globo ita f. 23,v. docet: « Et quando quisieres poner en la spera los logares de las estrellas fixas las que son en las figuras de los signos o de las otras figuras, quier las que son dellas en la parte septentrional o en la meridional, reuolueras la armella faza oriente o a occidente fata que caya el quarto oriental dell armella do son las partes sobrel grado del signo do es la estrella en aquel tiempo que tu fazes la spera. Et desi cata ala ladeza de la estrella y cuenta tanto como ella en la armella començando del logar de la estrella en ella faza la parte de la ladeza y do cayere en la spera faz y un punto et esse sera el centro de la estrella. rebuelue sobrell un cerco pequenno y esse sera la estrella y faz los cercos de las estrellas de VI medidas diuerssas y que sea el primero el mas menor. Et el segundo mayor que el primero. Et el tercero mayor que el segundo. y assi los faraz por orden fatal seseno deguisa que vengan las estrellas que son de una grandeza de un [tamanno] egual. Et que vengan en la spera assi como son enel cielo. Et si tu quisieres poner dellas en la spera las que nos auemos scriptas eneste libro o una pieça dellas o todas quantas que son escriptas en ell almageste faz como quisieres \Nal{LX}solamientre que las pongas en sos logares do an de seer en aquel tiempo en que tu fazes la spera. Et quando pusieres las estrellas que quisieres poner pon los dos clavos en los dos polos. Et desi ayunta los dos polos de la armella con los dos polos dell eguador del dia sobre los que se rebuelue la spera y aprieta bien los clauos et affirma los y lima lo que subere dellos sobre la faz de la spera y que sea el reboluimiento de la spera sobre los dos polos ligero sin quexedumbre ninguna ».

Aliam armillam postea describit (f. 24,r.): « Et desi faz una lamina de arambre que aya en su longura tres tanto del diametro desta segunda armella y la sesena parte demas. Et que aya en la anchura daquella lamina tanto como los dos tercios del diametro de la spera mas. Et desi lima las dos cabeças de la pieça y faz las redondas semeiante de sella redonda et pon la segunda armella sobre la cabeça de la siella y lima la faz dessuso et desi suelda la armella sobre la siella .... ». Descriptio huius armillae et usus instrumenti semper cum Platone congruit; explicit f. 24,v.: « y ell arco que finca a cumplimiento de CCC et LX grados esso sera ell arco de la noche. Et de lo que auemos dicho eneste capitulo podras entender por ti muchas maestrias enesta spera de que nos non auemos dicho ». Sequitur, f. 25,r., descriptio \textit{quadrantis muralis (de como se deue fazer el quadrante)}; omittitur igitur mentio alterius instrumenti armillaris, de quo supra p. LIV–LV dictum est.

His omnibus bene perpensis, summopere probabile censeo hanc Hispanicam versionem capitum \textit{ex Latina Platonis} fluxisse, cum qua omnia quadrant. Tabulae autem utrum ex Arabico exemplari an ex Latino (iuxta versionem Roberti Retinensis?) sumptae sint iudicare nequeo.

VI. \textit{Codices Arabici.} — Nullus hodie praeter Escurialensem cognoscitur, ad cuius fidem editionem meam paravi\PrNote{1}{LX}{Frustra non solum catalogos omnes codicum Arabicorum diligenter evolvi quibus \Name{Brockelmann} et \Name{Suter} usi sunt, sed etiam publicarum Bibliothecarum Tuneti et Damasci, atque codicum astronomicorum qui Beryti in Universitate S. Iosephi asservantur.}. Exemplar Bibliothecae Ambrosianae Mediolanensis, cuius incerta mentio apud \Name{Delambre}\PrNote{2}{LX}{\textit{Astronomie du moyen âge}, p. 10: « l’original n’existe plus, à moins qu’il ne se trouve à la Bibliothèque de l’Escurial (on croit qu’il en existe encore un exemplaire à la Bibliothèque Ambrosienne de Milan) ».}, non textum Arabicum sed versionem Platonis, ut vidimus, exhibet. \Name{Sédillot}, introd. in \Name{Oloug Beg} p. XXXII, affirmat: « Nous avons cependant de fortes raisons de croire que l’original existe dans la Bibliothèque du Vatican et même à l’Escurial »; at nihil, praeter versionem Platonis, in Vaticana reperitur. In errorem procul dubio Sédillot induxit falsa inscriptio editionis Platonis Bononiensis, supra p. L allata; errorem etiam postea auxit diligentissimus \Name{Houzeau}, \textit{Bibliographie générale de l’astronomie}, Bruxelles 1882–87, t. I, col. 467, distinguens textum operis astronomici (\textit{zīǵ}) in Bibliotheca Vaticana asservatum a « tabulis » codicis Escurialensis\PrNote{3}{LX}{\Name{Ed. Corn. Vandyck}, \textit{Iktifā’ al-qunū‘}, p. 244: « nec cessat hic liber asservari in palatio Vaticano Romae, autographus » \AR{ولا يزال هذا الكتاب محفوظا في سراي الفاتيكان في رومة بخط مؤلّفه}. De crassis erroribus Vandyck vide p. XVIII, adn. 3.}.

Partes tabularum Albatenii recte \Name{Steinschneider} ad \Name{Baldi} p. 454 (extr. p. 28) fuisse coniecit duos codices, quos G. B. \Name{Donado}\PrNote{4}{LX}{\textit{Della letteratura de’ Turchi. Osservationi} \textit{fatte da} \Name{Gio. Battista Donado}, Venetia 1688, p. 58 et 59.} memorat inter libros Arabicos, Persicos, \Nal{LXI}Turcicos pertinentes ad se, ad Petrum Duodo atque ad Timotheum Agnellini « vescovo di Mahardì\PrNote{1}{LXI}{I. e. Mārdīn in Mesopotamia. \Name{Agnellini}, Arabs natione, posteriore XVII saec. medietate, aliquot libros Arabice, Persice, Turcice typis Seminarii Patavini imprimenda curaverat; cfr. G. B. \Name{de Rossi}, \textit{Dizionario storico degli autori arabi e delle loro} \textit{opere}, Parma 1807, p. 191 (s. v. « Zafi »). Nomen Arabicum, litteris Arabicis et Syriacis in titulis librorum eius impressum, erat Ṭīmāṭāwus \Name{Ḍa‘fī} (\RtoL{\Wd{SY}{ܨ̇ܥܦܝ}}); De Rossi, punctum litterarum \AR{ض} et \RtoL{\Wd{SY}{ܨ̇}} fortasse non animadvertens, perperam Zafi scripsit, aut pronuntiationem Turcarum sequendam censuit.}, che ne tiene al presente gran parte ». Alter enim erat: \textit{Effemeridi del movimento del Sole, Luna e Pianeti; Autore Mehemet Ibim} [sic] \textit{Iabet Ibim Sinan Algiorgiami} [sic] \textit{Almaruff Bilaabeti}; ubi Algiorgiami seu al-Ǵorǵānī videtur corruptum ex al--Ḥarrānī (quod in scriptura Arabica longe facilius fit quam in nostra), reliqua autem restituenda \textit{al-ma‘rūf bi ’l-Battānī} « [nomine] al-Battānī notus ». Alter: \textit{Effemeridi et il modo} \textit{di calcolare, e cavare il millesimo degli anni Arabi dalli Greci, et al contrario, Autore} \textit{Mehemet Ibin} [sic] \textit{Iabir Ibin Sinan Algiorgiani} [sic]; i. e. tabulae t. II, p. 9–18. — Ubi nunc hi codices sint ignoro.

Exemplar Bibliothecae Escurialensis, olim nr. 903 (\Name{Casiri}, t. I, p. 342–43), hodie nr. 908 insignitum, est $26\frac{1}{2}$ cm altum, 19 cm latum; 245 folia\PrNote{2}{LXI}{A me in codice haematite numerata; inter 235 et 236 folium excidit. \Name{Casiri} 225 folia tantum indicaverat, numeratione quadam manus Europaeae fretus, quae ordinem nostrum sequitur et post 152 rursus 133 perperam ponit.} complectitur, singulisque paginis (praeter tabulas) 19 lineas; crassa charta bombycina; scriptura maghrebina seu Arabo–occidentali exaratum, magis ad naskhī quam ad kūficam tendenti; capitum inscriptiones atramento rubro. Litteris quae in textu numeros indicant aut partes figurae geometricae, lineolae superscriptae sunt. Nec titulus nec subscriptio; f. 244,v. et 245, alia manu exarata, sacras traditiones (\textit{ḥadīth}) praebent. E scriptura codex mihi videtur ad finem XI aut initium XII Chr. saeculi pertinere.

Vocales fere omnes desiderantur; interdum etiam, in vocibus frequentioribus, aliquot puncta diacritica; reliquorum signorum nonnisi \AR{اً} et \textit{hamzah} reperiuntur. Hamzah semper fere in medio et fine vocabuli scripta, raro in initio; tamen \AR{بدء} et \AR{جزء} semper \AR{بدو} et \AR{جزو} fiunt (in accusativo \AR{جزوءًا}), \AR{ابطأُ} semper \AR{ابطى}, sicut, radicali hamzah omissa, \AR{بدت} et \AR{تهى} loco \AR{بدأَتْ} et \AR{تَهَيَّأَ} constanter scribuntur, \AR{ماتين} pro \AR{مائتين}, atque \AR{اختفايه} pro \AR{اختفائه}, \AR{اختفاؤُه} et \AR{اختفاءَه}. Promiscue, ad amanuensis libitum, \AR{ي} et \AR{ى} occurrunt; \textit{yā’}, sensu \textit{alif maqṣūrah}, est \AR{ى} in praepositionibus, \AR{ا} in reliquis (perraro \AR{ى} cum \AR{ا} superposito). Interdum \AR{ى} pro \AR{ا} in fine vocabulorum scribitur, ut \AR{ابدى} pro \AR{ابداً}, et \AR{سوى} pro \AR{سواءً}. Ita \AR{تلقا} pro \AR{تَلْقَى} et \AR{تِلْقَاءَ} reperitur. Saepe, in verbis ultimae \AR{ي}, vocalis brevis finalis indicatur littera \textit{yā’}, ut \AR{سمى} pro \AR{سَمِّ}, \AR{تليه} pro \AR{تَلِهِ}; item semper \AR{ثواني} pro \AR{ثوان} etc. In imperfecto verborum ultimae \AR{و}, semper \AR{ا} redundans, more maghrebino, in fine additur. Desinentia pluralis masculini regularis in numeralibus semper, in reliquis saepe, \AR{ين} pro \AR{ون} est; sicut etiam desinentia dualis nominativi. Concordantia numeralium cum genere substantivorum saepissime mendosa.

Codex ab archetypo provenit passim corrupto et interpolato, cuius scriptor exemplar depravatum ante oculos habens, parvis suis viribus conatus erat lacunas explere locosque manifeste mendosos ad veram lectionem restituere. Felicissima fortuna vir erat disciplinarum mathematicarum valde imperitus, qua re eius emendationes et additamenta semper possunt a \Nal{LXII}vero textu Albateniano distingui. Corruptelae praecipuae, non ex sola amanuensium negligentia sed e temerariis quoque emendationibus ortae, sunt p. 26 (adnot. p. 186), 31 (adn. 192), 32 (adn. 194), totum fere XXV caput (adn. 197–99), 77 (adn. 251–52), 82 (adn. 259), 98–99 (adn. 275), 131 (adn. 307–08); interpolamenta aut falsae lacunarum restitutiones p. 53 (adn. 224––225), 65 (adn. 238), 80 et 81 (adn. 257), 106 (adn. 281–82), 122–23 (adn. 290–92), adpendicesque D et F (adn. 324–26). Alibi scriptor archetypi ad figuram male exaratam voluit textum demonstrationis geometricae accommodare, ut p. 50–51 (adn. 223–24), 64 (adn. 237–38), 91 (adn. 271–72). Lacunae fortasse non parvae p. 78 (adn. 254–55) et 85 (adn. 265). Haec omnia codici Escurialensi et Platoni Tiburtino communia sunt, adpendicibus D et F exceptis quae, utpote ad tabulas pertinentes, apud Platonem desunt; latissime igitur patet exemplar quo hic usus sit ac Escurialis codicem ex eodem archetypo fluxisse. Platonem etiam prae manibus ipsum exemplar Escurialense suspicatus essem, nisi aliquot pauca verba, in textu Escurialis perperam omissa, apud Platonem repperissem. Aliae mendae vero minoris momenti, praesertim in numeris, ab amanuensium incuria provenientes, longe crebriores in vetere Latina versione sunt\PrNote{1}{LXII}{Typothetae, non Platoni, tribuenda est creberrima in editionibus confusio numeri 2 cum 5.}, in qua multa etiam passim exciderunt non semper fortasse interpretis vitio. Interpolamenta archetypo communi seriora duo summum exsistere puto in codice Escurialensi, eaque minimi ponderis; videas supra p. XLIII et eiusdem adn. 4.

De corruptelis et interpolamentis in \textit{tabulis} erit in t. II dicendum.

Pauca (tabulas chronologicas regum et khalifarum, ut videtur) ex codice Escurialensi transcripsit D. Faustin Juan Nepomuceno de \Name{Borbon}, « vulgo \Name{Muscat} », in inedita sua \textit{Polygrafía Aràbigo Española}, Madrid 1790 sqq., t. IV, p. 164–66, sicut apparet e catalogo codicum Arabicorum Bibliothecae Regiae Berolinensis\PrNote{2}{LXII}{\Name{Ahlwardt}, \textit{Verzeichniss}, t. IX, p. 247, nr. 9734.}. Dimidiam partem, vel paulo amplius, VI capitis Arabice et Latine edidit \Name{Reinaud}; tabulas geographicas Arabice et Gallice \Name{Lelewel}, ut suis locis semper monui. Alios viros doctos codicem Escurialis diligenter inspexisse non constat.

VII. \textit{Qua ratione opus Albatenianum ediderim ac Latine verterim} restat ut breviter dicam.

In textu Arabico edendo graphiam maghrebinam codicis, ab auctoris (qui scriptura \textit{naskhī} certissime usus erat) non paucum recedentem, ad veros orthographiae canones reduxi; omnes usus igitur peculiares antea enumeratos abstuli. Vocales aliaque signa auxiliaria saepe addidi, ut facilior interpretatio evaderet; tacite etiam errores in concordantia numeralium cum genere substantivorum emendavi, quia nulla causa erat cur auctori ipsi tribuerentur. Reliqua omnia in quibus ab auctoritate codicis recedendum putavi semper in notis indicavi\PrNote{3}{LXII}{Post verbum \AR{بعد} vel adiectiva ab eo derivata, codex promiscue \AR{من} et \AR{عن} usurpat. Semper in editione \AR{عن} adhibui, ut est sermonis purioris usus.}. Notum est nonnullas litteras alium valorem numeralem habere in scriptura \textit{naskhī}, qua al-Battānī utebatur, alium in \textit{maghrebina} qua codex exaratus est. In textu capitum, in quo pauci numeri talibus litteris expressi occurrunt, semper rationem codicis mutavi iuxta auctoris usum; non ita vero in iis tabulis quas Arabice quoque typis exprimere volui (t. III, p. 228–79), nam, cum ipsarum numeros nonnisi in versione emendandos censuissem, si numeralem codicis rationem \Nal{LXIII}mutavissem nec imaginem fidelem manuscripti Escurialensis lector habuisset, nec facile corruptelarum causae apparuissent.

In versione mea, quantum fieri poterat ne nimia obscuritas exoriretur, textum Arabicum diligenter assecutus sum. Quae addenda censui, aut quia manifeste in codice excisa aut quia ad sensum explanandum opportuna, uncis quadratis [ ] semper inclusi. Interdum tamen, sed in \textit{formularum mathematicarum} expositione dumtaxat, ne nimio taedio lectorem afficerem, res breviore sermone narrandas arbitratus sum. Nam, ut exemplum locorum maxime contractorum praebeam, si ad verbum formulas illas etiam transtulissem, tres ultimae lineae pag. 13 et priores pag. 14 ita fuissent: « Si ascensiones cuiuslibet gradus signorum in sphaera recta scire vis, declinationem totam, scilicet 23°35′, sume, et eius sinum, nempe declinationis totius, cognosce; postea declinationem totam de 90° deme, et sinum eius quod relinquitur cognosce, qui erit sinus complementi declinationis totius. Postea [intervallum] ab initio Arietis ad gradum quem vis accipe, illiusque gradus declinationem cognosce; eius quod ea fuerit sinum deprehende, qui erit sinus declinationis gradus. Deinde declinationem gradus de 90 deme, eiusque quod relinquitur sinum cognosce, qui erit sinus complementi declinationis gradus. Postea multiplica sinum declinationis gradus in sinum complementi totius declinationis; quod provenerit divide per sinum totius declinationis, et quod exierit multiplica in dimidium diametri, scilicet in 60; quod provenerit divide per sinum complementi declinationis gradus. Quod exierit arcua; quod arcus fuerit erit quantitas eius quod ascendit in sphaera recta ab initio Arietis ad gradum quem volueras ».

Praeter quam rarissimis, iisque parvis locis, nullum adiumentum, ut dixi, poterat e versione Platonis impressa capi, quae textu Escurialensi est longe corruptior et ex eodem archetypo manat. Pigebat ergo manifestissimis erroribus tanquam apparatu critico versionem aut textum instruere. Numeros tamen Platonis semper retuli in notis, quia numeris illis usi erant \Name{Halley, Delambre} aliique in dissertationibus suis; nec unquam praetermisi locos quibus versio Platonis aliquid utilitatis afferre poterat.

In adnotationibus meis alia aliis supervacanea erunt. Abundare malui quam deficere, sciens huncce librum viris in diversissima inter se studia incumbentibus fortasse lectum iri, et res astronomo tritissimas iis qui litteris Arabicis vacent summopere arduas et intellectu difficiles esse. Ne autem mea cum auctoris confunderentur, formulas Albatenii semper Graecis litteris distinxi, excepta p. 219 qua spatium deficiebat.

Ut Arabica litteris nostris redderem hanc rationem secutus sum:

’ (\textit{hamzah}) in medio et fine vocabulorum asperam vocis interruptionem designat.

‘ (\AR{ع}) est gutturalis surda, nostris linguis ignota.

\LEnt \textit{dh} (\AR{ذ}) Anglica \textit{th} in \textit{the}, vel \Gr{δ} Graecorum aetatis nostrae\PrNote{1}{LXIII}{Haec et quinque sequentes a \Name{Suter}, \textit{Die} \textit{Mathematiker}, ita redduntur: ḏ, ǧ, ġ, ch, š, ṯ. Suter interdum \textit{e} pro \textit{a} scribit, \textit{o} loco \textit{u}, quia hae vocales breves utroque modo saepe efferuntur.}.

\LEnt \textit{ǵ} (\AR{ج}) semper palatalis, ut \textit{g} Italorum ante \textit{i} et \textit{e}, vel Anglorum in \textit{gentleman}.

\LEnt \textit{gh} (\AR{غ}) gutturalis sonora spirans, paulo asperior quam \Gr{γ} Graecorum aetatis nostrae.

\LEnt \textit{kh} (\AR{خ}) paulo asperior quam \textit{ch} Germanica in \textit{ach}, aut \textit{j} Hispanorum.

\LEnt \Nal{LXIV}\textit{sh} (\AR{ش}) ut apud Anglos.

\LEnt \textit{th} (\AR{ث}) ut Anglorum \textit{th} in \textit{thank}, \textit{z} Hispanica, \Gr{ϑ} Graecorum.

\LEnt \textit{w} (\AR{و}) ut apud Anglos.

\LEnt \textit{ḍ, ḥ, q, ṣ, ṭ, ẓ} emphaticae, ut vulgo dicunt, sunt simpliciorum \textit{d, h, k, s, t, z}.

Vocales longae lineola superposita indicantur (\textit{ā, ī, ū}). ⁂

Dulce nunc est officium exsequi publicas gratias agendi iis qui operi meo faverunt. Nempe Patribus \Name{Augustinianis}, Bibliothecae Escurialensi praepositis, qui autumno anni 1894 maxima liberalitate munus codicis partim exscribendi partim photographice depingendi mihi facilius reddiderunt; item Patri \Name{Iohanni Lazcano}, die 17 Decembris 1899 immatura morte correpto, qui libentissime semper denuo cum codice contulit omnia quae mihi, iam ab Escuriali discesso, in apographo meo dubia viderentur.

Sed potissimum toto pectore summas gratias iterum atque iterum agere debeo clarissimis fratribus \Name{Caelestino} et \Name{Iohanni Schiaparelli}. Prior enim, litterarum Arabicarum in Romana Universitate studiorum Professor, in quo viro rectitudo animi, summa modestia, amplissima doctrina egregie certant, me, sibi nonnisi per aliquot scripta notum, interpretem ac editorem operis Albateniani proponere voluit. Alter, Fratris desiderio libenter obtemperans, non solum humanissime subsidia paravit ut, impensis \textit{Speculae Mediolanensis}, cui praeerat, me in Hispaniam conferre librumque typis exprimere possem, sed etiam ad solvenda dubia in quibus in opere meo conscribendo haesissem semetipsum paratum exhibuit. Philologicis enim studiis imbutus opus illud aggredi non essem ausus, nisi auxilio tanti astronomi me frui posse cognovissem. Re vera et versionem meam et commentaria a me conscripta vir ille, Italiae decus, summa qua est benevolentia attente perlegit, et iis alia addidit, quae uncis crassis \textbf{[ ]} inclusa et eius nomine insignita, pulcherrimum ornamentum huius libri sunt. Tabulas etiam numerales, ut melius in t. II dicam, a me primo emendatas, taediosissimum munus iterum inspiciendi suscepit, licet multis iisque longe gravioribus negotiis ei esset vacandum. Si quid ergo utilitatis ex Albatenio rursus in lucem prolato viri docti capient, sciant id potissimum duobus illis praeclaris Fratribus deberi.

Dabam Panormi mense Ianuario 1903. CAROLUS ALPHONSUS NALLINO Linguae et litterarum Arabicarum in Regia Universitate Panormitana Professor.
\NHead{P25}{\Nal{LXV}CONSPECTUS LIBRORUM ORIENTALIUM AUT MANUSCRIPTORUM QUI NOTIS COMPENDIARIIS SEMPER IN HOC TOMO INDICANTUR}{CONSPECTUS LIBRORUM ORIENTALIUM AUT MANUSCRIPTORUM QUI NOTIS COMPENDIARIIS SEMPER IN HOC TOMO INDICANTUR}

\Name{Aboulféda} [Abū ’l-fidā’], \textit{La géographie, texte arabe publié par Reinaud et Mac Guckin de Slane}, Paris 1840. — \textit{La géographie, traduite par Reinaud [et Guyard]}, Paris 1848–83, 3 tomi. — Auctor mortuus 23 muḥarram 732 (26 Oct. 1331).

\Name{Aboul Hhassan}, \textit{Traité des instruments astronomiques des Arabes par — Ali de Maroc, traduit par J. J. Sédillot}, Paris 1834–35. — Auctor, cuius verum nomen Abū ‘Alī al-Ḥasan al-Marrākushī, circa medietatem VII saec. heg. (XIII Chr.) scribebat.

\Name{Barhebraeus}, \textit{Astronomia} = \textit{Le livre de l’ascension de l’esprit sur la forme du ciel} \textit{et de la terre, cours d’astronomie rédigé en 1279 par} \Name{Grégoire Aboulfarag}, \textit{dit} \Name{Bar-Hebraeus}, \textit{publié par F. Nau}. Première partie: texte syriaque, Paris 1899; Seconde partie: Traduction française, Paris 1900. — Efficiunt fasciculum 121\textsuperscript{um} operis Bibliothèque de l’École des Hautes Études.

\Name{Al-Bīrūnī}, \textit{Elementa astronomiae}. Libellus, sine titulo, nr. 2497 codicum Arabicorum Bibliothecae Nationalis Parisiensis, iuxta Catalogum impressum. Ex f. 28,v. patet anno 420 heg. (inc. 19 Ian. 1029) ab auctore ipso e Persico esse translatum. Breviter, per interrogationes et responsa, astronomiae ac astrologiae mathematicae rudimenta exponit, nec non praecipuos dies festos plurium nationum. In codice nonnullae lacunae; aliquot tabellarum spatia sunt vacua. — Auctor mortuus videtur mense raǵab 440 (Decembri 1048).

\Name{Al-Bīrūnī}, \textit{Chron.} = \textit{Chronologie orientalischer Völker von} \Name{Albêrûnî}, \textit{herausgegeben} \textit{von Ed. Sachau}, Leipzig 1876–78. — \textit{The Chronology of the oriental nations, an english version of the arabic text of the Âthâr-ul-Bâḳiya of} \Name{Albîrûnî}, \textit{translated} \textit{with notes by C. Edw. Sachau}, London 1879.

\Name{Al-Bīrūnī}, \textit{India} = \Name{Albêrûnî’s} \textit{India, an account of the religion, philosophy, literature, chronology, astronomy, customs, laws and astrology of India about A. D. 1030;} \textit{arabic text edited by Ed. Sachau}, London 1887. — \textit{An english edition with notes} \textit{and indices by Ed. C. Sachau}, London 1888, 2 tomi.

\Name{Al-Farghānī.} — Praeter editionem cum versione Golii (Amstelodami 1669), et versionem Iohannis Hispalensis (Norimbergae 1537), adhibui codicem Arabicum nr. 2504, III, Bibliothecae Nationalis Parisiensis. — Auctor, vulgo \Name{Alfraganus}, circa medietatem III saec. heg., IX Chr. scribebat.

\Name{Al-Ǵaghmīnī.} — \textit{Die Astronomie des Maḥmûd ibn Muḥammad ibn ‘Omar} \Name{al-Ǵaġmînî}, [\textit{übersetzt}] \textit{von G. Rudloff und Ad. Hochheim}, in Zeitschrift der deutschen morgenländischen Gesellschaft, t. XLVII, 1893, p. 213–275. — Omnia cum textu Arabico contuli, qui in Bibliotheca Nationali Neapoli asservatur, nr. 100, II in catalogo a L. Buonazia confecto (\textit{Catalogo dei codici orientali di alcune biblioteche d’Italia}, fasc. II. p. 240); commentario ignoti auctoris instructus, qui dicatur sulṭāno Mubārak–shāh filio Ibrāhīm, et incipit: \AR{اما بعد حمد الله المنير في ارضه وسمائه والصلاة على محمد خاتم انبيائه}. Scriptura naskhī \Nal{LXVI}pulcra, satisque correcta; sed numeri saepe mendosi. — Al-Ǵaghmīnī, ut \Name{Suter} ostendit, anno 745 heg. (inc. 14 Maii 1344) obiit.

\Name{Ḥabash}, opus astronomicum (\textit{zīǵ}), contentum codice Arabico Bibliothecae Regiae Berolinensis qui describitur ab \Name{Ahlwardt}, \textit{Verzeichniss}, t. V, p. 200–03, nr. 5750. Annis statim anno 300 heg. (inc. 17 Aug. 912) subsequentibus in urbe Baghdād ab auctore confectum; itaque perpaulo opere Albatenii serius. Ita emendandae notitiae apud \Name{Suter}, p. 12–13, nr. 22, et \Name{Brockelmann}, \textit{Gesch. der arab. Litteratur}, t. I, p. 221.

\Name{Ibn Hibintà}, \textit{al-mughnī fī ’n-nuǵūm} « sufficiens in [cognitione] stellarum », codex Arabicus Regiae Bibliothecae Monacensis (apud \Name{Aumer}, n. 852). Ex ipso opere elucet librum post annum 329 heg. (inc. 5 Oct. 940) esse conscriptum; annus 214 heg. qui vulgo fertur iuxta \textit{falsam} inscriptionem in primo codicis folio, reiiciendus est.

\Name{Ibn Khordādhbeh} = \textit{Kitâb al-Masâlik wa ’l-mamâlik auctore} \Name{Ibn Khordâdhbeh}. \textit{Accedunt excerpta e Kitâb al-Kharâdj auctore} \Name{Kodâmah ibn Dja‘far}. \textit{Una cum} \textit{versione Gallica ed. a M. J. de Goeje}, Lugduni Batavorum 1889 (Bibliotheca Geographorum Arabicorum, t. VI). — Conscriptus perpaulo ante 272 heg. (inc. 17 Iunii 885).

\Name{Ibn al-Qifṭī}, \textit{Ta’rīkh al-ḥukamā’} « sapientum historia ». Praeter excerpta a \Name{Casiri} et \Name{Sédillot}, adhibui codicem qui Romae in R. Academia Lyncaeorum asservatur (olim Michaelis Amari); cfr. etiam \textit{Addenda} ad praefationem.

\Name{Ibn Rosteh} = \textit{Kitâb al-A‘lâk an-Nafîsah VII auctore} \Name{Ibn Rosteh}, \textit{et Kitâb al-Boldân auctore} \Name{al-Ja‘kûbî}, \textit{ed. M. J. de Goeje}, Lugduni Batavorum 1892 (Bibl. Geogr. Arab. t. VII). — Perpaulo ante 301 heg. (inc. 6 Aug. 913) scribens.

\Name{Ibn Yūnus}, \textit{az-zīǵ al-ḥākimī} « Hakimiticum opus astronomicum ». Si « \textit{apud} \Name{Caussin} » additur, intelligitur \textit{Le livre de la Grande Table Hakémite observée par.....} Aboulhassan Ali..... \Name{ebn Iounis}, [\textit{publié et}] \textit{traduit par Caussin}, in Notices et extraits des manuscrits de la Bibliothèque Nationale, t. VII, 1804, p. 16–240. Liber Caussinii etiam seorsum editus; tunc paginarum singularum numeri semper 15 minores sunt meis; praeterea textus in disparibus, versio in paribus paginis exhibetur. — Quae inter excerpta a Caussin non sunt, ego e codice Leidensi nr. 1057 (Catal., t. III, p. 88), priora 22 capita complectenti, sumpsi (cuius diligentissimum apographum, eundem paginarum numerum servans, est Parisiensis nr. 2495), et ex codice Parisiensi nr. 2496, quo alia capita continentur. — Ibn Yūnus mortuus est mense shawwāl 399 (Iunio 1009).

\Name{Al-Kharaqī}, \textit{muntahà ’l-idrāk fī taqāsīm al-aflāk} « summum quod attingi potest in divisionibus sphaerarum caelestium ». Duobus utor codicibus: Parisiensi nr. 2499, et Bibliothecae Laurentianae (Florentiae), cod. orient.–palat. nr. 110 (in \textit{Catalogo} \Name{Assemani} nr. 290 fert, ac falso dicitur esse \textit{Nihāyat al-idrāk} a Quṭb ad-dīn ash-Shīrāzī conscripta). In cod. Laurentiano ultimum folium desideratur, quo erat finis XI \textit{bāb} tertii tractatus. — De reliquis auctoris nominibus maxima discrepantia. Nonnulli codices enim habent: Abū Muḥammad ‘Abd al-Ǵabbār ibn ‘Abd al-Ǵabbār ibn Muḥammad ath-Thābitī al-Kharaqī; confirmantur vetere auctoritate \Name{al-Būnī} (m. 622 heg.), \textit{Shams al-ma‘ārif al-kubrà}, [Kahirae] 1291 heg., t. I, p. 27, dicentis stellas Ursae Minoris « memorari, inter fixas, ab Abū Muḥammad ‘Abd al-Ǵabbār notus [nomine al-Kharaqī] in libro inscripto \textit{at-tabṣirah} »\PrNote{1}{LXVI}{Eiusdem auctoris liber, compendium fere operis \textit{al-muntahà}.} \AR{ذكرها ابو محمد عبد الجبار المعروف في كتابه المسمى بالبصرة} (sic) \AR{في الكواكب الثابتة}. Alii codices autem: Bihā’ ad-dīn Abū Bakr Muḥammad ibn Aḥmad ibn Abī Bishr al-Kharaqī; cum quibus consentit tardus \Name{Ḥāǵǵī Khalīfah} (t. II, p. 180, nr. 2379, ac t. VI, p. 170, nr. 13124), \Nal{LXVII}scribens Muḥammad ibn Aḥmad al-Ḥusaynī al-Khiraqī. Prioribus attendendum puto; reliquos confundisse astronomum cum celebriore Abū Bakr Muḥammad ibn Aḥmad ibn Abī Bishr al-Kharaqī, iuris ac theologiae dogmaticae peritissimo, anno 533 heg. (inc. 7 Septembris 1138) mortuo. — Liber circa 1132 Chr. confectus, nam in I tractatu longitudines et latitudines 83 stellarum fixarum (cod. Laurent. f. 36,r.–37,v.), atque loca apogeorum planetarum (f. 45,v.) pro anno 1444 Dhū ’l-qarnayn (inc. 1 Octobris 1132) exhibentur.

\Name{Al-Khāzinī}, \textit{az-zīǵ as-sanǵarī} « opus astronomicum Sanǵaricum », in codice Bibliothecae Vaticanae, cod. Vat. Arab. 761 signato. — Librum regnante khalifa al-Mustarshid bi ’llāh (16 rabī‘ II 512—mense dhū ’l-qa‘dah 529, seu 6 Aug. 1118—Aug. 1135) confectum esse colligitur e fol. 121,v.; longitudines et latitudines 43 fixarum pro anno 509 heg. (inc. 26 Maii 1115) exhibentur f. 191,v.–192,r. Tabulae ascensionum obliquarum (f. 160,v.– 161,r.), et aequationis temporis (f. 161,v.), ad latitudinem urbis Merw, 37°40′, supputatae sunt.

\Name{Leo de Balneolis}, \textit{Astronomia}, contenta f. 1,r.–108,v. codicis Vatic. Lat. 3098, qui versionem etiam Albatenii complectitur (cf. p. LII). Primitus Hebraice conscripta, et V tractatum operis \textit{Milḥamōt hash-shēm} « bella Dei » efficiens; utpote singularis et magnus liber seorsim exhibendus, in multis codicibus et in editionibus totius operis philosophico– –theologici praetermittitur. Tractatus in tres partes distinguitur, 136, 9 et 14 capita complectentes; eorum conspectus Hebraice et Latine apud \Name{Neubauer} in magno opere \textit{Histoire littéraire de la France}, t. XXXI, 1893, p. 624 sqq. Auctor complures suas observationes astronomicas refert. Hebraice scribens se \Name{Lēwī ben Gersōn} vocabat; Avinione mortuus anno 1344.

\Name{Al-Mas‘ūdī}, \textit{Prairies} = \Name{Maçoudi}, \textit{Les Prairies d’or, texte et traduction par C. Barbier de Meynard}, Paris 1861–77, 9 tomi. — Mortuus 346 heg. (inc. 3 Apr. 957).

\Name{Al-Mas‘ūdī}, \textit{Tanbīh} = \textit{Kitâb at-tanbîh wa ’l-ischrâf auctore} \Name{al-Masûdî}, \textit{edidit M. J.} \textit{de Goeje}, Lugduni Batavorum 1894 (Bibl. Geogr. Arab., t. VIII).

\Name{Al-Muqaddasī} = \textit{Descriptio imperii Moslemici auctore} \Name{al-Mokaddasi}, \textit{edidit M. J.} \textit{de Goeje}, Lugd. Batav. 1876–77 (Bibl. Geogr. Arab., t. III). — Intra annos 375–378 heg. seu 985–989 scribens.

\Name{Naṣīr ad-dīn aṭ-Ṭūsī}, \textit{at-tadhkirah fī ‘ilm al-hay’ah} « liber memorialis de astronomia ». Utor codice Vaticano Arab. nr. 319, cuius complectitur f. 1,v.–64,r. (in \textit{Catalogo} \Name{Assemani} p. 465: « Anonymi epitome scientiae de forma et figura caeli et terrae »); item commentario Qāḍī–zādeh, infra memorando. — Astronomus et mathematicus praeclarus mortuus est mense dhū ’l-ḥiǵǵah 672 (Iunio 1274). Libri duae editiones prodierunt\PrNote{1}{LXVII}{Eas memorat \textit{commentarius} \Name{Qāḍī–zādeh} (f. 39,v.) in locum p. 161-62 a me adductum, ubi Naṣīr ad-dīn octo casus exponit qui possent haberi si ecliptica aequatori appropinquaret: \AR{وهذه النسخة المشتملة على الاقسام الثمانية هي الجديدة المعوّل عليها التي غيّر اليها القديمة التي جعل فيها الاقسام اربعة بعد مدة مديدة}}; ambae anteriores maiore \textit{az-zīǵ al-īlkhānī}.

\Name{Naṣīr ad-dīn aṭ-Ṭūsī}, \textit{az-zīǵ al-īlkhānī}, Persice scriptum, cod. Laurentianae, orient.– palat. nr. 24 (in \textit{Catalogo} \Name{Assemani} nr. 269). — Pro rege Ābāqā khān confectum, qui summum imperium anno 664 heg. (inc. 12 Oct. 1265) obtinuit.

\Name{Oloug Beg} [Ulugh seu Ulūgh Beg] = \textit{Prolégomènes des tables astronomiques d’Oloug} \textit{Beg publiés [en persan] avec notes par L. P. E. A. Sédillot}, Paris 1847. — \textit{Prolégomènes\Nal{LXVIII} etc., traduction et commentaire par L. P. E. A. Sédillot}, Paris 1853\PrNote{1}{LXVIII}{Textus efficit etiam introductionem et p. 285-–450 tomi I operis \textit{Chrestomathie persane publiée} \textit{sous les auspices de M. le Ministre de l’Instruction} \textit{publique}; paginis a me indicatis oportet 284 adiicere ut numeratio Chrestomathiae exeat. Versio est ipse t. II eiusdem Chrestomathiae.}. — Mortuus anno 853 heg. (inc. 23 Febr. 1449).

\Name{Qāḍī–zādeh}, \textit{Commentarius (sharḥ) in at-tadhkirah Naṣīr ad-dīn}, cod. Bibliothecae Laurentianae, orient.–palat. nr. 271 (in Catalogo Assemani nr. 311). — Absolutus est liber in urbe Shīrāz die Martis 14 dhū ’l-ḥiǵǵah 811, seu 30 Aprilis 1409.

\Name{Qodāmah}, vide \Name{Ibn Khordādhbeh}; mortuus anno 337 heg. (inc. 10 Iulii 948).

\Name{Quṭb ad-dīn ash-Shīrāzī}, \textit{at-tuḥfah ash-shāhiyyah} « donum regium », cod. Bibliothecae Laurentianae, orient.–palat. 215 (in Catalogo Assemani nr. 306); exemplar acephalum, cui desunt priora 22 folia veteris numerationis Arabicae. Indico folia iuxta numerationem recentiorem Europaeam. — Mortuus mense ramaḍān 710 (Ian.–Febr. 1311).

\Name{Aṣ-Ṣūfī} = \textit{Description des étoiles fixes composée au milieu du dixième siècle de notre} \textit{ère par Abd-al-Rahman} \Name{al-Sûfi}; \textit{traduction littérale avec des notes par H. C. F.} \textit{C. Schjellerup}, St. Pétersbourg 1874. — Mense muḥarram 376 (inc. 12 Maii 986) mortuus.

\Name{Sūrya-Siddhānta} = \textit{Translation of the Sūrya-Siddhânta, a text-book of hindu astronomy with notes and an appendix by E. Burgess [and W. Whitney]}, in journal of the American Oriental Society, t. VI, New Haven 1860, p. 142–498. Opus etiam seorsum prodiit, cuius paginae reperiuntur demendo 144 a numeris quos ego refero.

\Name{Thābit ibn Qurrah}, \textit{De motu octavae sphaerae}. Libellus in duabus diversis Latinis versionibus exstat. Altera in Bibliotheca Vaticana (cod. Vatic. Lat. 4275, f. 83,v.,b–85,r.,a) inscribitur \textit{Liber thebit filii chore de motu spere octaue}, et incipit: « Ymaginabor speram equatoris diei et tres circulos in eo signatos, qui sunt circuli orizontis et circulus linee medii celi..... ». Altera (cod. Vatic. Lat. 4083, f. 56,v.–57,r.) ita exorditur: « Incipit \textit{liber tebit de motu 8. spere seu accessionis et recessionis}. Tractatus in quo continetur doctrina motus accessionis et designationis figure ipsius sicut est in celo. Speram equinoctialem tum et tres circulos in ea signatos. orizontis videlicet circulum. et meridiei circulum..... sola mentis intuitione concipe ». Postquam iam adnotationes omnes impressae erant, tres alios codices prioris versionis\PrNote{2}{LXVIII}{Quam memorat \Name{Albertus Magnus} in \textit{Speculo astron}, loco a me p. XXIV, adn. 2, indicato.}, quibus utor in « \textit{Addendis} », inspicere potui; sunt Bibliothecae Marcianae (Venetiis), cod. Lat. class. VIII, cod. LXIX, f. 22,r.–26,r., cui titulus \textit{Thebit de motu octavae sphaerae}; eiusdem Bibliothecae cod. Lat. class. XIV, cod. CLXV, f. 46,r.,b–49,v.,a (« \textit{Incipit liber tebith ben chorath de motu} \textit{8\textsuperscript{e} spere} »); demum Bibliothecae Laurentianae (Florentiae), S. Marco 194. Eos litteris \textit{A,} \textit{B, F} designabo. De errore eorum qui putant libellum typis expressum fuisse, dixi p. XXXVI, adn. 1. — Auctor obiit mense ṣafar 288 heg. (Febr. 901).

\Name{Yāqūt} = \Name{Jacut’s} \textit{Geographisches Wörterbuch herausgegeben von F. Wüstenfeld}, Leipzig 1866–73, 6 tomi in 11 partibus. — Mortuus 20 ramaḍān 626 (12 Aug. 1229).

Canonum seu tabularum manualium Theonis Alexandrini editione utor quam Halma curavit, ita inscripta: \textit{Commentaire de} \Name{Théon} \textit{d’Alexandrie sur les tables manuelles astronomiques de Ptolémée, [publiées et] traduites par Halma}; t. I: Les prolégomènes de Ptolémée; les commentaires [sic!] de Théon et les tables préliminaires, Paris 1822; t. II et III: Tables \Nal{LXIX}manuelles de Ptolémée [sic!] et de Théon, Paris 1823. Utinam alia editio exstaret minus confusa nec tot erroribus referta.

\Name{Delambre}, absque alio titulo libri, designat eius \textit{Histoire de l’astronomie du moyen} \textit{âge}, Paris 1819.

\Name{Suter}, aut \Name{Suter}, \textit{Die Mathematiker}, indicat optimum librum \textit{Die Mathematiker und} \textit{Astronomen der Araber und ihre Werke}, Leipzig 1900 (Abhandlungen zur Geschichte der mathematischen Wissenschaften, fasc. X); cui nunc auctor ipse adiecit: \textit{Nachträge und Berichtigungen zu « Die Mathematiker und Astronomen der Araber und ihre Werke »} in Abhandl. zur Gesch. der mathem. Wiss., fasc. XIV, 1902, p. 157–85.
\NHead{P27}{\Nal{LXX}ADDENDA ET EMENDANDA}{ADDENDA ET EMENDANDA}

Pag. VIII: Dimidia fere pars praefationis iam impressa erat, cum prodiit \Name{Ibn al-Qifṭī’s} \textit{Ta’rīḫ al-ḥukamā’ herausgegeben von J. Lippert}, Leipzig 1903; dolendum est quod saepe editor varias lectiones et additamenta codicum indicare negligat. In Albatenii vita, p. 280––281, post verba « [cognomine] al-Battānī notus » haec adduntur, procul dubio in perpaucis codicibus exstantia (cfr. \Name{Chwolsohn}, I, 611, adn. 1): « et in libro iudicis Ṣā‘id al-Andalusī est \textit{Abū Ǵa‘far} Muḥammad \textit{ibn Sinān ibn Ǵābir} al-Ḥarrānī, [cognomine] al-Battānī notus ». Post illa « eorum motibus investigandis adaequaverit » editio Lippert praebet etiam: « Studium praeterea in iudiciis astrorum collocaverat, quod eum impulit ad [libros] de hac re conscribendos; ex eius scriptis de [iudiciis] illis est liber ad explicandam Tetrabiblum Ptolemaei ». Editio Lippert demum lectionem libri \textit{al-Fihrist} sequitur quam p. VIII, adn. 8 memoravi.

Nomen Abū Ǵa‘far pro Abū ‘Abd Allāh etiam in vita Abū Ma‘shar (\Name{Ibn al-Qifṭī} ed. Lippert p. 153) occurrit, probabiliter ex eiusdem Ṣā‘id al-Andalusī (de quo p. IX, adn. 4, dixi) auctoritate. Ut videtur, false; nam Abū ‘Abd Allāh non solum reliqui biographi, sed etiam \Name{al-Mas‘ūdī}, \textit{Prairies}, IX, 49, et \Name{Ibn Yūnus}, introd. (apud \Name{Caussin}, p. 72), confirmant. Perperam etiam nomina Sinān et Ǵābir apud Ṣā‘id esse transposita, latissime e concorde tot Arabicorum scriptorum traditione apparet.

VIII, adn. 7: In edit. Lippert p. 155–56. Dicitur Ibn al-Muktafī mortuus esse die Martis 4 ṣafar 377; sed 4 ṣafar illius anni fuit die Dominica 5 Iunii 987 Chr., iuxta civilem usum.

XV, adn. 3: in nonnullis exemplaribus \textit{Subbī} et \AR{الصبَاء} pro \textit{Ṣubbī} et \AR{الصُّبَاء} impressum est.

XXIV–XXV: Non solum al-Battānī, sed etiam al-Bīrūnī in magno suo \textit{Canone} Almagestum in compendium redegisse affirmat \Name{Ibn al-Qifṭī} l. c. (ed. Lippert, p. 97).

XXVI, l. 5: edit. Lippert, p. 242.

XXXIII, adn. 1: edit. Lippert, p. 326.

Pag. 3, lin. 14, pro \textit{longiquitate} l. \textit{longinquitate}.

6,11, pro \textit{his causis antiqui diviserunt: quia.....} l. \textit{antiqui diviserunt, pluribus innitentes} \textit{causis: quia scilicet.....}

6,32–36, ita ad verbum reddendum: \textit{Significatio multiplicationis est quod sibi ipsi adiicias} \textit{alterum numerorum iuxta quantitatem unitatum alterius; intelligo multiplicationem} \textit{unitatum in unitates. Multiplicatio fractionum in unitates est quod sibi ipsi adiicias} \textit{fractiones iuxta quantitatem unitatum, vel quod dividas unitates iuxta quantitatem} \textit{fractionum ex uno. Multiplicatio fractionum in fractiones est quod dividas alteram} \textit{fractionum, quamcumque volueris, iuxta quantitatem alterius fractionis ex uno.}

Quod \textit{sibi ipsi adiicere} verti, Arabice est \textit{ḍā‘afa}, tum \textit{duplicare} significans, tum quantitatem datam \textit{pluries sumere} ut eius multiplum proveniat; cfr. lexicographorum Arabicorum definitiones apud \Name{Lane}, \textit{Arabic–english Lexicon}, s. v. Plato recte: \textit{coacervatio et aggregatio}. Sed alii Latini interpretes aevi medii semper \textit{duplicare} vertunt; ita \Nal{LXXI}\Name{Algoritmi} [i. e. al-Khuwārizmī] \textit{de numero Indorum}: « necesse est omni numero qui multiplicatur in aliquo quolibet numero, ut \textit{duplicetur} unus ex eis secundum unitates alterius » (\textit{Trattati d’aritmetica pubblicati da B. Boncompagni}, Roma 1857, p. 10). Similiter ex voce Arabica male versa factum est ut mathematici \Name{Iudaei} XII saeculi, sicut Abrāhām bar Ḥiyyā’ et Abrāhām Ibn ‘Ezrā, Hebraice « multiplicare » dicerent \textit{kāphal} (i. e. duplicare), et « multiplicationem » \textit{kephel} (i. e. duplicatio); exempla apud \Name{Steinschneider}, \textit{Abraham ibn Esra}, in periodico Abhandlungen zur Geschichte der Mathematik, t. III, 1880, p. 106 (adn. 179) et 113. Item usus vocis \textit{kephel} ad adverbia multiplicantia exprimenda (ut \textit{volta} apud Italos, \textit{mal} apud Germanos) non a verbo ipso \textit{kāphal} ducendus, ut Steinschneider\PrNote{1}{LXXI}{L. c., p. 106, et \textit{Intorno ad alcuni matematici del medio evo, lettere a B. Boncompagni}, Roma 1863–67, Lettera IV (Brani dell’aritmetica di Elia Misrachi) p. 54, adn. 1, et p 65, adn. 1.} putat, sed ab Arabico \textit{ḍi‘f} « duplum rei, aut quantitas alteri datae aequalis », quod eodem sensu usurpatur; cfr. apud \Name{al-Battānī} ipsum t. III, p. 88: \AR{وتَضَاعَفَ البُعْدُ اضعافًا كثيرة} et \AR{اعظم منه بأضعاف مُضْعَفَة}\PrNote{2}{LXXI}{Plerumque \AR{مرة} usurpat (t. III, p. 88-92, 182-–185); t. III, p. 183 etiam \AR{مَثَل}. pl. \AR{اَمْثال}. Locis parallelis, \Name{Ibn Rosteh} p. 18–21, et \Name{al-Farghānī} ed. Golii p. 81–82, promiscue \AR{مثل} et \AR{مرّة} habent.}.

6,ult., pro \textit{1165} l. \textit{1135}.

9,39, pro \textit{supplementaris} l. \textit{supplementaris alterius}.

11,3 a f., pro \textit{complementi} l. \textit{dupli complementi}.

13, adn. 2: « Ordines » Lunae a \Name{Vettio Valente} (de quo p. 309, adn. 5) in primo \textit{Astrologiae} libro, cap. \Gr{περὶ εὑρέσεως βαθμῶν καὶ ἀνέμων τῆς σελήνης} exhiberi, testis est \Name{Cl. Salmasius}, \textit{De annis climactericis et antiqua astrologia diatribae}, Lugduni Batavorum 1648, p. 61, qui non satis perspicue dicit: « \Gr{Βαθμοὶ} Lunae sunt qui per latitudinem Zodiaci numerantur, dum ea a septentrione ad meridiem meat aut a meridie rursus ad septentrionem ascendendo et descendendo, modo ad Austrum, modo ad Aquilonem ».— Etiam apud \Name{Iulianum Laodicensem} (\Gr{Ἰουλιανὸς Λαοδικεύς}), incertae inter IV et VI saec. Chr. aetatis, \Gr{βαθμοί} Solis, Lunae, quinque planetarum occurrunt; quanam ratione computati bene non liquet. Vide excerpta in \textit{Catal. codd. astrolog. Graecorum}, IV (1903), p. 106–108.

29,36, pro \textit{terrestri·um} l. \textit{terrestrium}.

41, adn. 2: Idem Albatenii error apud nonnullos etiam aetatis nostrae scriptores, e quibus R. \Name{Wolf}. \textit{Handbuch der Astronomie}, t. I, p. 443, § 202,e.

54,26, pro \textit{utemus} l. \textit{utemur}.

54,28, pro \textit{quantitas} l. \textit{argumentum}.

54, adn. 10, pro \textit{quantitate} l. \textit{argumento}.

68,23, pro \textit{qu} l. \textit{qui}.

71,4–5, emendetur iuxta quae dixi p. 322, adn. 2.

75, de voce \textit{ǵawzahar} in titulo cap. XXXVII, fortasse interpolata, vide p. XLIII praefationis.

80,38, pro \textit{octavam} l. \textit{decimam octavam}, ut Plato habet; cfr. p. 257–58, et XXXVIII, adn. 3.

80, adn. 4, pro \textit{sequenttnus} l. \textit{sequentibus}.

85,23–24, verba \textit{in semidiametrum multiplica, et productum} delenda sunt; cfr. p. 265.

96,6, pro \textit{horae}, quod cod. et Pl. habent, videtur \textit{gradus} legendum; cfr. p. 275, adn. 1.

107,10, pro \textit{consuemus} l. \textit{consuescimus}.

114,11, in minutis apogei Martis pro \textit{18′} l. \textit{58′}.

114, adn. 1: Transpositio nonnisi in editionibus Platonis; cfr. praefationem p. LV.

\Nal{LXXII}124,2, pro \textit{referta} l. \textit{relata}.

129, marg., numerus paginae textus, male impressus, est \textit{194}.

132,6, pro \textit{interiectos} l. \textit{interiectis}.

133,29, pro \textit{cognoscuntur. Idest} l. \textit{cognoscuntur; idest.}

133,31, pro \textit{deprehende; si} l. \textit{deprehendes. — Si.}

134,18, post \textit{consistit} haec inserantur: [\textit{distantiam multiplica in tempora horaria gradus} \textit{sequentis}]. Cfr. p. 316, adn. 3.

134,ult.: Verba \textit{hoc modo hilegia} etc., fortasse spuria; cfr. praefationem p. XLIII.

138–139, adn. 5: Additamenta quorumdam codicum Platonis legantur in praefatione p. LII–LV.

139,10, emendandum sicut p. 321 docui.

148,1, addatur in margine \textit{p. 223} textus Arabici.

149,21 et 26–27, emendandae sicut p. 326 exposui.

158,6 a f. (notis non supputatis) pro \textit{quos} l. \textit{quoque}.

158,5 a f. (notis non supputatis) pro \textit{tempore} l. \textit{partem}.

162–163: Mirae Theonis definitiones sunt etiam in inedita \Name{Vettii Valentis} \textit{Astrologia}, lib. II, cap. de ventis stellarum (\Gr{περὶ ἀνέμων τῶν ἀστέρων}). Nam, \Name{Salmasio} (\textit{de annis} \textit{climactericis} p. 421–22) teste, Valens, cum ceteris astrologis ponens Solem in 19° Arietis exaltari (\Gr{ὑψοῦσθαι}), indeque tetragonum considerans cuius vertices 19° Arietis, 19° Cancri, 19° Librae, 19° Capricorni, dicit a 19° Arietis ad totidem Cancri Solem \Gr{καταβαίνειν τὸν} \Gr{βοῤῥᾶν}, a 19° Cancri ad similem gradum Librae \Gr{καταβαίνειν τὸν νότον}, a 19° Librae ad 19° Capricorni \Gr{ἀναβαίνειν τὸν νότον}, a 19° Capricorni ad totidem Arietis \Gr{βοῤῥᾶν ἀναβαίνειν}. Et similia de reliquis planetis. Lunam iam dixerat lib. I, cap. \Gr{περὶ εὑρέσεως βαθμῶν καὶ ἀνέ}- \Gr{μων τῆς σελήνης} (teste \Name{Salmasio} p. 422) a Leone ad Libram \Gr{καταβαίνειν τὰ βόρεια}, a Scorpio ad Cancrum \Gr{καταβαίνειν τὰ νότια}, ab Aquario ad Arietem \Gr{ἀναβαίνειν τὰ νότια}, a Tauro ad Cancrum \Gr{ἀναβαίνειν τὰ βόρεια}; quae propterea Valentem dixisse arbitror, quod Luna, iuxta astrologos, in 3° Tauri exaltatur; tetragoni vertices sunt igitur Taurus, Leo, Scorpius, Aquarius. — Cum usu Albateniano consentit \Name{Iulianus Laodicensis}, loco antea (p. LXXI) memorato affirmans Solem, Venerem, Mercurium in 214°8′50″, 231°28′, 224°32′ longitudinis exstantes « in austrum descendere » (\Gr{κατέρχεται νότον}), Lunam et Saturnum, in 48°10′ et 24°28′, « in boream ascendere » (\Gr{ἀνέρχεται βοῤῥᾶν}). Librarii corruptelam inesse puto in Iove (154°12′) et Marte (137°35′), qui quoque dicuntur \Gr{ἀνέρχεται βοῤῥᾶν}.

163–164, adn. \textit{b}: Item \Name{al-Khāzinī} f. 151,r.–v., et \Name{Kūshiyār ibn Labbān} (loco quem p. 325 memoravi) tabulam ascensionum rectarum ab initio Capricorni supputatarum praebent. Unum problematum libri \textit{de saphaea}, cuius auctor \Name{az-Zarqālī}, est: longitudinem stellae cognoscere ex ascensione recta ab initio Capricorni supputata (i. e. ex gradu cum quo stella culminat) et declinatione; quae male vertit \Name{Steinschneider}, \textit{Études sur} \textit{Zarkali}, Bullett. di bibliografia, t. XVIII, 1885–86, p. 345 (= p. 57 libri seorsum editi). Ab initio Capricorni tabulas ascensionum rectarum pro singulis zodiaci minutis supputavit quoque \Name{Abū Bakr ibn al-Musharraf}, IX heg. saeculo (XV Chr.) ut videtur (\textit{Catal. Bibliothecae Kahirensis}, t. V, p. 238, mīqāt nr. 209). Et ab eodem Capricorni puncto ascensiones 112 stellarum fixarum, pro anno 1650 Chr. circiter, numeravit \Name{Muḥammad} \Name{al-Akhṣāṣī} Aegyptius in libello \textit{ad-durrah al-muḍī’ah fī ’l-a‘māl ash-shamsiyyah}, cuius duo exemplaria etiam in \textit{Catal. Kahirensi} V, 245, mīqāt nr. 60 et 81; vide tabulas editas ab \Name{Edw. Knobel}, \textit{On a catalogue of stars in the Calendarium of Mohammad} \textit{Al Achsasi Al Mouakket}, in Monthly Notices of the R. Astronomical Society, vol. LV, Nr. 8, 1895, p. 429.

\Nal{LXXIII}169,3 a f. (adnotationibus non supputatis), pro \textit{extensione} l. \textit{extensionis}.

171, adn. 3: Vide praeterea J. \Name{Canal}, \textit{Tiaret, monographie ancienne et moderne} (Bulletin trimestral de géographie et d’archéologie d’Oran, t. XX, 1900, p. 1–44).

175,13, numeri \textit{10} et \textit{9} inter se permutentur.

175, adn. 9, pro \AR{ولسلول} l. \AR{والسلول}.

181,1–4: Theorema proportionalitatis sinuum angulorum ad latera opposita in triangulo rectilineo, tamquam res omnibus nota iam ab \Name{al-Bīrūnī}, \textit{Chron.} p. 184 text., 166 vers., commemoratur.

191,16, pro \textit{ortographicam} l. \textit{orthographicam}.

194,26, lineola excidit in fractione $\frac{\cos L}{\cos\delta}$.

194, in paenultima formula pro « $\sin\omega$ » l. « $\sin\varepsilon$ ».

198,16–22 et adn. 1: Epistula illa non est Regiomontani ad Blanchinum, ut Delambre affirmat, sed \Name{Blanchini} ad Regiomontanum; nunc melius edita a \Name{M. Curtze}, \textit{Urkunden zur} \textit{Geschichte der Mathematik im Mittelalter und der Renaissance}, Leipzig 1902, t. I, p. 240–41: « Vidi, per aliquos auctores doctrinam dari ad inveniendum declinationem stellarum habentium latitudinem, quorum doctrina est, accipere latitudinem stelle atque declinationem gradus ecliptice, in quo videtur stella esse, et si ambo sunt in eadem parte, septentrionali scilicet aut meridionali, ipsas copulare, si vero una fuerit meridionalis, altera vero septentrionalis, demere minorem a maiori, et quod post copulationem aut subtractionem perveniat, elongationem stelle ab equinoctiali nominant, cuius dicunt accipiendum esse sinum. Nam prima fronte doctrina ipsa videtur falsa, quare arcus latitudinis et arcus declinationis quilibet procedit a suo polo, et sunt duo diversi arcus se secantes supra centrum stelle, nec ex ipsis solam sinus [sic] aut cordam accipi potest. Dicunt etiam, dictum sinum multiplicari debere per sinum aut cordam residui maxime declinationis, et productum dividere per sinum residui sciti complementi declinationis ecliptice, et hoc modo dicunt, declinationem veram stelle cum sua latitudine invenire. Certe nescio hanc demonstrationem lineare, nec invenio \Name{Albategni} ipsam demonstrasse, sed narrando regulam ipsam ultro concludit. Miror etiam de \Name{Ioanne Anglicano}\PrNote{1}{LXXIII}{Eum \Name{Curtze} monet esse \Name{Iohannem Ashenton}, anno 1348 vivum. Nomen desideratur in dissertationibus Steinschneiderianis de az-Zarqālī.} peritissimo et docto, qui in suo commento supra tabulas Toletanas per \Name{Arzachelem} constructas hoc affirmat absque demonstratione ».

199,12, adde: \textit{ut cap. XXXIX, p. 78–79.}

202, ter in formulis $\frac{\cos\beta}{2R}$ occurrit, quod emendandum $\frac{\cos\beta}{R}$.

204, adn. \textit{a}: Fractionem diei $\frac{1}{130}$ Platonem scripsisse, non $\frac{1}{131}$ ut editiones habent, elucet e consensu codicis Vaticani, Parisiensis, Veneti (alios de hac re non consului), et libri qui \textit{Almagesti parvum} inscribitur (de quo praefat. p. XXVI–XXVII). Hic, f. 10,r., affirmat: « Egiptiorum antiquissimi ex babilonia sicut per suas considerationes deprehenderunt ipsum [anni tempus] ex .CCCLXV. diebus et quarta diei et una parte ex .CXXX. diei partibus constare dixerunt ». In exemplari suo Arabico Plato \AR{قل} 130 loco \AR{قك} 120 invenisse videtur.

205, adn. 1, pro \textit{al-Mumti‘} et \textit{al-muqni‘} l. \textit{al-Mumta‘} et \textit{al-maqna‘}.

\Nal{LXXIV}215: E \Name{Snellii} auctoritate, narrat \Name{Montucla} (\textit{Hist. des mathématiques}, nouvelle édition, Paris, an VII–X, t. I, p. 366) az-Zarqālī, circa annos 1070–80 florentem, ad vitandam incertam solstitiorum observationem, in calculo longitudinis apogei solaris usum esse observationibus Solis in ambobus aequinoctiis ac tertio quolibet eclipticae puncto, vel etiam in tribus punctis quibuscumque. Est ratio igitur de qua al-Bīrūnī l. c. agit. Ex quo az--Zarqālī operum (quorum solus liber de saphaea, in versione Hispanica, typis excusus est) Snellius talia compererit nescio.

216: Priore II saec. Chr. medietate, \Name{Theon Smyrnaeus} (minime cum Alexandrino confundendus) annum sideralem, quem a tropico non distinguit, ponit $365\frac{1}{4}$ esse dierum; annum anomalisticum, quo Sol ad apogeum redit, $365\frac{1}{2}$. Motum igitur praecessionis negans, manifeste putat apogeum solare totum zodiacum percurrere 1461 annis, i. e. $27'\,6''\,\frac{1}{2}$ quotannis moveri! Unde haec absurda sumpserit nescimus; error in textu Graeco non potest coniici, nam, ut \Name{Martin} p. 110 animadvertit, auctor ipse addit Solem ad idem altitudinis punctum, id est ad eandem a Terra distantiam, eadem diei hora singulis \textit{bienniis} redire\PrNote{1}{LXXIV}{\Name{Theonis Smyrnaei} \textit{Liber de astronomia, textum edidit, Latine vertit,..... notis illustravit Th. H. Martin}, Parisiis 1849, p. 261; \Name{Theonis Smyrnaei} \textit{Expositio rerum mathematicarum ad legendum Platonem utilium, recensuit} \textit{Ed. Hiller}, Lipsiae 1878, p. 172–73.}. Recte igitur Martin l. c. iudicat: « Ecce vero Theon Smyrnaeus solaris apogei in zodiaco motum erga aequinoctia et erga stellas iam affirmaverat, et ita quidem iusto citiorem fecerat, ut satius fuerit eum ignorare aut negare, quam talem credere ».

218, adn. 1, pro \textit{Riccii} l. \textit{Ricii}.

226, adn. 2, pro \textit{1835} l. \textit{1836}.

237, adn. 1, pro \textit{al-mumaththil} l. \textit{al-mu‘addil}.

242, adn. 2: Nominis \textit{Dhū ’l-qarnayn} originem explicaveram ad fidem complurium peritissimorum virorum, praesertim cum \Name{Clemens Alexandrinus} valde queratur quod Alexander se ad imaginem Dei, cornibus praeditum, effingi iusserit. Veram nominis originem nunc illustrat \Name{Fr. Kampers}, \textit{Alexander der Grosse und die Idee des Weltimperiums in Prophetie und Sage}, Freiburg i. Br. 1901, p. 71–85 (= Studien und Darstellungen aus dem Gebiete der Geschichte hrsg. von H. Grauert, fasc. II–III). In fabulosis Alexandri narrationibus quae apud Orientales, praesertim Syros, circumferebantur primis saeculis aerae Christianae, Alexander tanquam novae aetatis instaurator mundique servator exhibetur, similis Messiae Hebraeorum; ei igitur duo cornua tributa sunt quae in scriptis Iudaicis insigne Messiae dicuntur. Omnia ex antiquissimis Babylonicis opinionibus profluunt, quae breviter exposita leguntur in libro \Name{E. Schrader}, \textit{Die Keilinschriften} \textit{und das Alte Testament, 3. Auflage neu bearbeitet von} \Name{H. Zimmern} \textit{und} \Name{H. Winckler}, Berlin 1902, p. 380–82; eadem causa, 25 saecula ante Alexandrum, Naram-Sin, Babyloniae rex, duobus cornibus praeditus effictus erat.

243: De origine nominum complurium mensium Copticorum optime disseruit \Name{A. Wiedemann}, \textit{Zu den ägyptischen Monatsnamen} in Orientalistische Litteratur-Zeitung, t. VI, 1903, col. 5–7.

246, adn. \textit{a}: Cfr. etiam Samps Pucharem, in animadvers. ad tabulas t. II, p. 72–77 adductum.

250, ad cap. XXXVII: Cfr. praefationem p. XLIII.

251,9: Falsum regulam non reperiri apud \Name{Ptolemaeum}; hic enim V, 7 (ed. Halma I, 315) ad supputandam tabulam latitudinis Lunae, « in hoc », ait, « eadem demonstratione (\Gr{δείξει}) usi sumus, qua iam supputavimus arcus circuli per polos aequatoris transeuntis, interceptos aequatore et ecliptica », scilicet declinationes Solis.

\Nal{LXXV}262, adn. \textit{s}: Discrepantias e diversa eclipticae obliquitate exorientes \Name{al-Battānī} abstulit, in tabulis (t. II, p. 95–101) singulis \Name{Theonis} climatibus aliam latitudinem, novae obliquitati quadrantem, assignans.

265, adn. 2: De nunciis Lunae Novae apud Hebraeos, qui testimonium mulierum, servorum et improborum non recipiebant, cfr. \Name{Maimonidis} librum \textit{de novilunio}, cap. II, col. 240––244 editionis laudatae in praefatione p. XXXIV, adn. 3.

266, adn. 1: Pulcherrimum incertae rei exemplum apud \Name{Aḥmad} ibn Khālid \Name{an-Nāṣirī as--Salāwī}, \textit{Al-istiqṣā’ li akhbār duwal al-Maghrib al-aqṣà}, Kahirae 1312 heg., t. IV, p. 245. Nocte inter 28 et 29 diem mensis ramaḍān 1292 (28–29 Oct. 1875), duodecim homines in urbe Rabāṭ imperii Maroccani dicunt se Lunam novam post occasum Solis certissime vidisse. Testimonium eorum recipit qāḍī urbis, statimque scribit ad sultanum Maroccanum prope urbem tunc commorantem. Ineunte 29 die omnes ieiunium desinunt. Astronomi (\textit{falakiyyūn}) aulici tamen asseverant illum diem nullo modo posse festum esse; dubitatio igitur inter homines exoritur. Re vera, post occasum 29 diei, frustra omnes Lunam novam in Caelo quaerunt, licet purissimus sit aer; denuo igitur ieiunium agunt usque ad noctem 30 diei (iuxta nostrum supputandi usum), qua Luna nova tandem cernitur. Illorum testium fraus inde elucet, qui in carcerem coniiciuntur.

272: Eodem libro V, 1, paulo ante locum adductum, \Name{Aristoteles} haec narrat: « Qui manu sibi obumbrat, aut per fistulam aspicit, differentias colorum nec magis nec minus distinguit, sed longinquius cernit. Item qui interdum e foveis ac puteis astra conspiciunt ». Sinarum instrumentum fortasse est cum sphaera armillari globoque caelesti \Name{Gerberti} comparandum, cuius polos transfigebat fistula ad constellationem Ursae Minoris directa; eam describit \Name{Günther}, l. c., p. 16–17.

Nescio an \textit{tubos} significare voluerit voce \textit{mir’āh} \Name{Abū ’l-‘Alā’ al-Ma‘arrī}, poeta celeberrimus anno 449 (inc. 9 Mart. 1057) mortuus, duobus locis quos \Name{von Kremer}, \textit{Culturgeschichte des Orients unter den Chalifen}, Wien 1875–77, t. II, p. 448 adducit. Alter est (= \textit{Luzūm mā lā yalzam}, Bombay 1303 heg., p. 155): \AR{خـذ المرآة واختبِرْ نجوماً} \AR{تُمِرُّ بمَطْعَم الأَرْي المَشُورِ تَدُلّ على الحِمام بلا ارتيابٍ} \AR{ولكـن لا تدُلّ على النُّشُورِ}

« mir’āh sume, ac sidera bene cognosce quae amarum faciunt saporem mellis ex alveari collecti, [nam] procul dubio mortem portendunt, non vero resurrectionem ». Altero loco ait \textit{mir’āh} astronomi, licet parvum sit, ei tamen universum ostendere. Vocabulum plerumque \textit{speculum} significat; qua re Kremer instrumentis astronomicis Arabum « Spiegel von polirtem Metall » adnumerat. Vix recte. His locis genuinus vocabuli sensus mihi restituendus videtur, scilicet \textit{instrumenti quo res cernuntur}.

281, adn. \textit{b}: Locus non ad \textit{Tabulas Alphonsinas} pertinet, sed ad canones in easdem a \Name{Santritter} conscriptos; cfr. meam praefationem p. XXXVI, adn. 7.

286–287: Eosdem Ibn Rosteh numeros invenio apud \Name{Thābit ibn Qorrah}, eius coaevum, in libello \textit{in expositione Almagesti}, qui Latine tantum ac ineditus exstat\PrNote{1}{LXXV}{Duobus codicibus Venetis utor, quos in praefatione p. LXVIII litteris A et B designavi. In A libellus f. 14,v.–21,v. codicis complectitur, distantiae et moles f. 20,r.–v.; in B libellus, cui titulus \textit{Thebith} \textit{ben chorath de hijs quae indigent expositione ante} \textit{quam legatur Almagester}, f. 49,v.,b–53,r.,b continetur, distantiae et moles f. 52,r.–v.}. Nam minimae distantiae sunt: Lunae 33 radiorum terrestrium, Mercurii 64, Veneris 167, Solis 1079, Martis 1260, Iovis 8820, Saturni 14187; sed maxima Saturni minimaque fixarum \Nal{LXXVI}17865 (pro 19880 et 20000 Ibn Rosteh). Moles autem: Solis 166, fixarum primae magnitudinis 94, Saturni et Iovis « quasi » 79, Martis « quasi » $1\,\tfrac{1}{2}$, Veneris « quasi » $\tfrac{1}{87}$, Lunae $\tfrac{1}{40}$ (A $\tfrac{1}{10}$), Mercurii $\tfrac{1}{29680}$ (A $\tfrac{1}{29683}$). Unde haec omnia sumpserit non dicit.

Eodem codice B, f. 54,v.,b–56,v.,a, alius etiam libellus inest: « \textit{Incipit liber Thebith} \textit{de quantitatibus stellarum et planetarum et proportio terre.} Ptholomeus et alij sapientes posuerunt corpus terre communem mensuram qua metiebantur stellarum corpora, et posuerunt medietatem diametri terre communem mensuram qua stellarum a centro terre longitudines mensurabant..... ». Breviter distantias Solis et Lunae a Ptolemaeo in eclipsibus repertas exponit; quo facto addit (f. 55,r.,a et b): « Dicit ergo \Name{Geber} ostensum est per hoc proportio [sic] cuiuscumque 2. diametrorum luminarium ad diametrum terre ». Sequuntur diametri corporum caelestium, eorum moles (« corpora »), nec non eorum distantiae a centro Terrae in radiis terrestribus et in milliaribus (gradu aequatoris $56\,\tfrac{2}{3}$ milliariorum sumpto). Calculi ratio a ratione quam Albatenius refert non discrepant, sed numeri cum al-Farghānī congruunt. — Demum latitudines septem climatum Terrae exponit ad al-Farghānī fidem (« Alfragano » f. 56,r.,a); ultima verba sunt: « Latitudo 7.\textsuperscript{i} climatis est trium graduum et 4.\textsuperscript{e} unius in celo, qui valent in terra 184. sed iste non est in terra, sed proximus ei maior scilicet ille 185. quia quoddam modicum remansit. Explicit tebith de quantitatibus stellarum ». Ob Alfragani et potissimum Gebri (Ǵābir ibn Aflaḥ) nomina, ac ob discrepantias a numeris alterius opusculi, vehementissima suspicio subit libellum spurium esse. Alios codices indicat \Name{Steinschneider}, \textit{Thabit ben Korra}, in Zeitschrift für Mathematik und Physik, XVIII, 1873, p. 337.

291,7 a f. (notis non supputatis): Alia exempla vocum \textit{al-kātib} et \textit{al-mukātib} pro Mercurio, \textit{al-muqātil} pro Saturno, passim occurrunt apud Maroccanum \Name{Muḥammad as-Sūsī} \Name{al-Marghitī}, \textit{al-Mumta‘ fī sharḥ al-maqna‘} et \textit{al-Maṭla‘ ‘alà masā’il al-maqna‘} (ambo eodem tomo impressi Fez 1313 heg.; cfr. p. 205, adn. 1).

291, adn. 3: Codice Parisiensi fretus, libellum tribueram \Name{az-Zarqālī}. At postea nonnulla ex eodem (olim cod. Sorb. 980) excerpta inveni apud \Name{Steinschneider}, \textit{Zum Speculum} \textit{astronomicum}, in Zeitschr. f. Mathem. XVI, 1871, p. 390, qui ostendit Arçachel esse corruptum ex \Name{Zahel}, i. e. \Name{Sahl ibn Bishr}\PrNote{1}{LXXVI}{De quo \Name{Suter}, \textit{Die Mathematiker}, p. 15, nr. 26; \Name{Steinschneider}, \textit{Die arabische Litteratur der Juden}, Frankfurt a. M. 1902, p. 23-32.}. In exemplar Parisiense nonnulla irrepserunt minime ad hoc opusculum pertinentia; qua re operae pretium duco notitias ex optimo codice Bibliothecae Laurentianae (Florentiae), nota « S. Marco 194 » insignito (f. 69,r.– –87,v.), Steinschneiderianis\PrNote{2}{LXXVI}{Numerum codicis Parisiensis 16208 recte praebet \Name{Steinschneider} ad \Name{Baldi} p. 510, at extr. p. 70 perperam 16008; unde error etiam in \textit{Études sur Zarkali}, Bullett. XX, 36 (= 108 libri seorsum editi) irrepsit.} addere. Initium est: « Incipit \textit{liber arçachelis introductorium ad librum iudiciorum arabum.} [Omnibus] planetis erraticis qui feruntur in signis. non quod sint in eis. sed quia feruntur sub eis. hoc est in directo eorum. altior et propior circulo signorum et cursu tardior est almicatil [\textit{al-muqātil}] .i. saturnus. Deinde almustaim [\textit{al-mushtarī}] .i. iupiter. Deinde almereg [\textit{al-mirrīkh}] .i. mars. Deinde semuz [\textit{ash-shams}] .i. sol. Deinde azara [\textit{az-zuharuh}] .i. venus. Deinde aiotarit [\textit{‘uṭārid}] .i. mercurius. quem sequitur alamar [\textit{al-qamar}] .i. luna. que est terre propior et cursu omnibus velocior. — Significantur etiam per caput et caudam draconis quod arabes dicunt ieuzahar [\textit{ǵawzahar}]..... ». Postea haec capita sunt: \textit{De domibus;} \textit{De gaudiis planetarum; De exaltationibus et casibus eorumdem; De distinctione} \Nal{LXXVII}\textit{signorum fixorum, mobilium et communium}\PrNote{1}{LXXVII}{Fortasse hoc caput est prima pars \textit{Introductorii de principijs iudiciorum} \Name{Zahelis Ismaelite} (seu \textit{de interrogationibus}), impressi cum Quadripartito Ptolemaei, Venetiis 1519, f. 111,v.,a. Haec editio enim incipit: « Scito quod signa sunt 12, ex eis 6 sunt masculina »; quibus verbis quoque ordiuntur tres codices Arabici \Name{Sahl ibn Bishr}, variis titulis insigniti: \textit{masā’il al-aḥkām fī ’t-tanǵīm} (Catal. Kahirensis, t. VII, p. 238, miscellan. 185, I), \textit{kitāb fī ’l-aḥkām fī ‘ilm al-mīqāt} (ibid. t. V, p. 268, mīqāt nr. 9), \textit{kitāb al-aḥkām ‘alà ’n-naṣabah} (?) \textit{al-falakiyyah} (Lipsiae, Rifā‘iyyah nr. 116).}; \textit{De faciebus signorum} (subiecta tabula); \textit{De signorum complexionibus; De ascensionibus} (cuius tabula vacua relicta est); \textit{De planetarum aspectibus; De planetarum fortitudine; De planetarum debilitate}\PrNote{2}{LXXVII}{Haec duo ultima capita fortasse sunt quae in edit. f. 113,v.,b exstant, iisdem inscriptionibus insignita.}.

Sequitur « \textit{De planetarum profectu:} Expositio quoque eorum que dicuntur de planetis qui habeant testimonium aut [?] partem seu dignitatem. Si fuerit planeta in domo sua..... ». Congruunt haec et sequentia cum editione impressa, f. 114,r.,b, usque ad finem capitis de gaudiis planetarum (« .....et eorum domorum »). Postea: « Explicit \textit{liber primus.} Incipit \textit{secundus} in quo distinguuntur 50 capitula. et de principalitate significationis lune ad ceteros planetas. \textit{Primum capitulum.} Scito quod significatrix .i. luna cuius circulus est omnium planetarum circulis propior terre..... ». Explicit secundus liber verbis « scito hoc totum »; omnino congruit cum editione f. 114,r.,b–115,v.,a, in qua haec pars inscribitur: \textit{Incipiunt precipua iudicia et sunt 50.}

Codex (f. 72,r.) ita pergit: « Explicit \textit{secundus.} Sequitur \textit{de planetarum obsidionibus.} Obsessus dicitur planeta cum fuerit .s. inter duos malos separatus ab uno eorum et vinctus alteri absque prohiectione radiorum..... ». Est caput de planetis obsessis in edit. f. 114,r.,a. Postea \textit{De planetarum significationibus; De expositionibus modorum;} \textit{De planetarum orbibus}, etc. usque ad finem f. 72,v.; quae capita omnia sunt in edit. f. 112,r.,b–113,v.,b, licet priorum inscriptiones interdum differant (edit.: \textit{de effectu et detrimento planetarum; expositio alicbel; scientia luminum vel orbium planetarum}).

His absolutis codex f. 73,r.–v. praebet \textit{significationes} cuiusque domus, et \textit{loca digniora circuli et laudabiliora}, quae in edit. f. 111,v.,b–112,r.,b exponuntur. Deinde duo capita: \textit{De 10 modis quibus luna impeditur}, et \textit{De lune alteratione ex aliorum planetarum coniunctione et separatione}, quae in edit. f. 114,r.,a, in unum conflata sunt, cui titulus: \textit{De vitijs lune et eius malo esse.} At desunt in edit. quae postea, f. 74,r.–v., codex habet: \textit{De dierum distinctione per lune et capitis draconis sive caude coniunctionem} (expl.: « cauda vero eius mala est naturaque illius est composita ex natura saturni et martis. significat deiectionem et casum atque paupertatem »), cui subsequitur tabella \textit{dierum fortunatorum, laudabilium} etc. iuxta Lunae aspectus cum reliquis sex planetis.

F. 75,r. codicis haec sunt: « \textit{Iudiciorum arabum liber} incipit et primum de modo questionis docet. Cum interrogatus fueris de aliqua interrogatione. incipies aspicere sicut predixi tibi ». Explicit f. 87,v.: « quod pertinet ad eamdem domum et omnes res illius ». Est igitur libri pars quae in edit. f. 115,v.,a–125,v.,a complectitur, ac titulum: « Sequitur \textit{de interrogationibus} » habet. Editio, ad complendum librum, parvum addit caput de significationibus horarum planetarum in interrogationibus.

E collatione locorum quos Arabice passim \Name{O. Loth} dedit in scripto \textit{Al-Kindî als} \textit{Astrolog} (Morgenländische Forschungen, Festschrift Herrn Prof. Fleischer gewidmet, \Nal{LXXVIII}Leipzig 1875, p. 263–309), iuxta codicem Lipsiensem inscriptum « Librum iudiciorum » (\textit{kitāb al-aḥkām}), patet editionem Latinam impressam omnino cum textu Arabico congruere; qua re non impossibile est initium codicun Laurentiani et Parisiensis, quo vox \textit{almicatil} occurrit, interpolatum esse a viris in Hispania degentibus. — Certum est hoc initium non reperiri in alio codice (apud \Name{Schum}, \textit{Amplonianische Handschriften-Sammlung zu Erfurt}, p. 775, Duodez nr. 18, III) falso quoque « \Name{Azarchelis} \textit{lib. introductorius} » inscripto, cuius prima verba: « Scito quod signa sunt 12 », sicut in editione Zahelis typis expressa.

292–293: Nescio unde notitiam sumpserit \Name{Gherardus a Sabloneta} (vide locum in mea praefat. p. XXXV–VI), Albatenium dixisse stellas fixas uno gradu in 60 annis et 4 mensibus moveri. Error etiam apud \Name{Baldi} p. 440 (extr. p. 20).

293, adn. 5, pro \textit{p. 97}, l. \textit{p. 25 (seu 97 libri seorsum editi)}.

297,18: Stationum lunarium in prognosticis astrologicis usum exponunt \Name{Albohazen Haly}, \textit{De iudiciis astrorum}, Basileae 1571, pars VII, cap. 101, p. 342–46 (« de electionibus secundum motum Lunae per mansiones »), et \Name{al-Būnī}, \textit{Shams al-ma‘ārif} (de scientiis magicis), [Kahirae] 1291 heg., t. I, p. 16–24, qui etiam (p. 23–24) excerpta praebet ex dictis veterum Arabum (\textit{asǵā‘ al-‘arab}) iuxta quemdam al-Kindī: \AR{قال بعضهم قرأت على شيخنا الكندي رحمه الله تعالى قال قرأت على ابي منصور الخوالة قال بلغني عن ابي محمد المناوي انه قال تقول العرب الخ}. — Peculiarem de electionibus iuxta stationes lunares libellum (\textit{al-ikhtiyārāt ‘alà manāzil al-qamar}) scripserat \Name{Abū Ma‘shar}.

297,\textit{e}: Duo exempla vocis \textit{mizāǵ} hoc sensu usurpatae, apud \Name{Steinschneider}, \textit{Zur Gesch.} \textit{der Uebersetzungen aus dem Indischen}, in Zeitschr. d. deutschen morgenländ. Gesellschaft, t. XXV, 1871, p. 400; qui praeterea \textit{mimsāk kōl kōkāb} « mixtionem cuiusque stellae », nempe situm, memorat in scriptis Hebraicis \Name{Abrāhām ibn ‘Ezrā} (m. Februario 1167) occurrere. Sed falso \textit{al-mumāzaǵāt} (titulum cuiusdam libri Abū Ma‘shar iuxta Ibn al-Qifṭī) et \textit{al-mumāzaǵāt bi ’l-ittiṣālāt} comparat; nam hae sunt « [planetarum] commixtiones ex applicationibus [exorientes] », seu \textit{aspectus} planetarum ad invicem (oppositio, quadratura, trinus, sextilis), de quibus \Name{al-Battānī} cap. LIV, p. 129 sqq. — In edit. Lippert p. 154, ex aliorum fortasse codicum auctoritate, titulus illius libri Abū Ma‘shar est \textit{al-mizāǵāt}, sicut apud \Name{an-Nadīm} p. 277, l. 17 (in vers. Suter p. 32: « Das Buch der Temperamente »). Si vera est haec lectio, \textit{mizāǵ} est eodem sensu quo \textit{mumāzaǵah}, i. e. tanquam nomen actionis III formae, accipiendus. — Prior caput (\textit{faṣl}) quinti tractatus ineditae Introductionis in iudicia (\textit{al-madkhal fī ’l-aḥkām}), cuius auctor \Name{aṣ-Ṣūfī}, est « de planetarum commixtionibus et de expositione rationum iudiciorum » (\textit{fī mumāzaǵāt al-kawākib wa dhikr ṭuruq al-aḥkām}).

301,16: Titulus libri Ptolemaei ab al-Bīrūnī memorati, congruit cum nr. 24 operum a \Name{Gherardo Cremonensi} ex Arabico translatorum, iuxta catalogum a Boncompagni\PrNote{1}{LXXVIII}{\textit{Della vita e delle opere di Gherardo Cremonese}, Roma 1851, p. 5 (ex t. IV Atti dell’Accademia Pontificia de’Nuovi Lincei).} editum: « \textit{Liber introductorius ptolomei ad artem spericam} ». Ex eodem Ptolemaei libro (\textit{al-madkhal ilà ’ṣ-ṣinā‘ah al-kurriyyah}) locum affert \Name{al-Mas‘ūdī}, \textit{Tanbīh}, p. 69–70.

301–302: Tribus aliis codicibus collatis, quos p. LXVIII recensui, meliores illius loci \Name{Thābit} \Name{ibn Qurrah} lectiones praebere possum; errores manifestos amanuensium negligo. Quantitatibus obliquitatis eclipticae iuxta Indos, Ptolemaeum et astronomos khalifae al-Ma’mūn relatis, auctor ita pergit: « Huic verò motui praedicto accidit ut inveniatur tardae diversitatis\Nal{LXXIX} et velocis diversitatis; et est illud quoniam quum caput Arietis fuerit super 90 gradus sui circuli parvi ab aequatore diei in duabus partibus septentrionis et meridiei, erit accessio tunc velocis motus. Et similiter invenerunt consideratores; et illud est quod..... ». Sequuntur quae impressa sunt p. 301–302. In iis p. 301, ult. l., pro « \textit{recepit} », A, B, F « \textit{reperit} »; p. 302, l. 1, pro « \textit{quatenus} » « \textit{quoniam} »; l. 2–3 pro « \textit{moventur} » « \textit{moverentur} ». Quae omisi loco punctis indicato sunt: « et excepit secundum [om. A, V] Abrachis in 300 fere annis fere diem unum in tempore anni ». L. 6 recte A, B « \textit{aequatori} »; l. 7-8, vera lectio « \textit{necessario igitur facta est} »; l. 9 melius A, B, F « \textit{non procedere secundum} », postea vera lectio « \textit{proportionem} »; l. 10 « \textit{si ergo fuerit} », et in fine lineae A, B, F recte « \textit{tunc} » pro « \textit{et} »; l. 13, A, B, F « \textit{operatio} », et lectionem « \textit{perfecisset} » confirmant.

305–306: \Name{Al-Būnī} I, 28, post moles septem planetarum indicatas, narrat: « Nostrorum sapientum quidam dixit corpus (\textit{ǵirm}) Solis 15 esse graduum ante totidemque retro, corpus Lunae 12 ante totidemque retro, Martis 8 ante totidemque retro, Veneris 7 ante totidemque retro, ac ita quoque Mercurii. Deus Altissimus melius haec scit ». Saturnus et Iupiter omissi videntur editoris incuria; sed manifeste al-Būnī suum fontem non intellexit, vim radiorum in applicationibus exponentem.

309, adn. 2: Titulum libri Hermetis esse \textit{al-‘arḍ} « librum latitudinis », ex eo patet quod \Name{an-Nadīm}, \textit{al-Fihrist} p. 267, Hermetis memorat \AR{كتاب عرض مفتاح النجوم الاول} « librum primum latitudinis clavis stellarum », et \AR{كتاب طول مفتاح النجوم الثاني} « librum secundum longitudinis clavis stellarum »\PrNote{1}{LXXIX}{In versione \Name{Suter} p. 19: « Ueber die Breite, erster Schlüssel der Gestirne; Ueber die Länge, zweiter Schlüssel der Gestirne ». Sed tunc oporteret voces \textit{‘arḍ} et \textit{ṭūl} articulo instruere.}. In titulo secundi libri apud \Name{Ibn al-Qifṭī} ed. Lippert p. 349, vox \AR{طول} « longitudinis » omittitur. — In versione commentarii ‘Alī ibn Riḍwān in Tetrabiblum, \textit{liber accidentium, l. accidentis, l. de accidentibus, l. latitudinis}; locos collegit \Name{Steinschneider} ad \Name{Baldi} p. 473 (minus bene in extr. p. 43).

309, adn. 5, pro \textit{Reiss} l. \textit{Riess}.

309–310: Rationem \Name{Valentis} in radiationibus a Ptolemaica non differre testantur \Name{az-Zarqālī} l. c.: « et por esta obra obraua Uuelius el egiptiano en los echamientos de los rayos. et es la oppinion de Ptolomeo », et \Name{Rabiçag} l. c.: « et segund esto obraua en echamiento de los rayos Vellix ell egipciano. que es opinion de Ptolomeo. Et esto es lo que dixo Abumassal [Abū Ma‘shar] et Abuzac Azarquiel [Abū Isḥāq az-Zarqālī] ». At in indice capitum libri \textit{al-bāri‘}, cuius auctor \Name{Abū Naṣr al-Qummī} (circa 360 heg., 971 Chr.), apud \Name{Ahlwardt}, \textit{Verzeichniss}, t. V, p. 148,b, nr. 5661, duo capita occurrunt, alterum « de proiectione radiorum iuxta rationem Ptolemaei », alterum « de proiectione radiorum iuxta Valentem ».

322, in fine adn. \textit{a}: Re vera in Hispanica versione (cui quoque hae adpendices desunt), f. 63,v., inter tabulas parallaxium Lunae in climatibus et tabulas mediorum motuum planetarum occurrit \textit{Capitulo de saber quando es la planeta endereçada y quando es estacionaria} \textit{y quando es retrograda} (probabiliter adp. D spuria codicis Arabici).

326: Apud Arabes Orientales verbum « \textit{denominare} » nonnisi in fractionibus usurpari videtur; ita in Algebra \Name{‘Omar al-Khayyāmī}\PrNote{2}{LXXIX}{\textit{L’Algèbre d’}\Name{Omar Alkhayyâmî} \textit{publiée, traduite et accompagnée d’extraits de manuscrits inédits par F. Woepcke}, Paris 1851.}, p. 42, l. 6 textus: \AR{فان جزء كل عدد هو الجزء المسمى لذلك العدد كالثُّلْث من الثلاثة} (p. 69 vers.: « la partie d’un nombre est la partie dénommée\Nal{LXXX} d’après ce nombre, comme le tiers d’après trois »); ibid. l. 8: \AR{وكذلك جزء المال هو الجزء المسمى لعدده} (« pareillement la partie du carré est la partie dénommée d’après le nombre égal à ce carré »).

In \Name{Iohannis Hispalensis} (saec. XII) \textit{Libro algorismi de pratica arismetrice} (Trattati d’aritmetica pubblicati da B. Boncompagni, Roma 1857, fasc. II), ex Arabicis scriptis hausto, p. 49: « Licet cuiuslibet numeri partium denominatio possit fieri infinitis modis, secundum infinitos numeros, placuit tamen Indis, denominationem suarum fractionum facere a sexaginta »; complura alia exempla p. 55–70.

De voce \textit{nisbah} « ratione » eodem quo \textit{tasmiyah} sensu adhibita, breviter p. 326–27 dixi. Similiter Hebraice, in arithmetica priore XII saec. medietate ab \Name{Abrāhām bar} \Name{Ḥiyyā} confecta, caput \textit{ḥălōq minyān ‘al minyān} « de divisione numeri [maioris] per numerum [minorem] » distinguitur a capite \textit{lĕ da‘at qeṣeb minyān mim-minyān} « de cognitione rationis numeri ad numerum » i. e. de dividendo minore per maiorem\PrNote{1}{LXXX}{Apud \Name{Steinschneider}, \textit{Abraham ibn} \textit{Esra}, in Abhandlungen zur Gesch. der Mathematik, t. III, 1880, p. 108, qui sensum vocis non intellexit.}. Eodem sensu \Name{Abrāhām ibn ‘Ezrā} (XII saec.) vocem \textit{‘ērek} « rationem » usurpat\PrNote{2}{LXXX}{Ibid. p. 101, adn. 157, et p. 108, adn. 184; falso « Proportion » a Steinschneider versa.}.

\clearpage\pagestyle{zij}\LCenter{\Nal{1}\textbf{AL-BATTĀNĪ {\fontsize{9.5}{11}\selectfont SIVE} ALBATENII}}
\LCenter{\textbf{OPUS ASTRONOMICUM}}
\LCenter{\Ar{1}In nomine Dei clementis et misericordis.}
\LCenter{\Ln{5}Propitius est Deus et salutem praestat Muḥammadi suo prophetae}
\LCenter{nobilique legato, nec non eius genti et sociis.}

Summa rerum quas \textit{Muḥammad ibn Ǵābir ibn Sinān al-Ḥarrānī}, \Name{al-Battānī} nomine notus, — ignoscat ei Deus, — de calculo siderum et locis eorum probatorum motuum \Ln{10}posuit. Sunt LVII capita, quorum haec est epitome:

I. Libri initium.

II. De circulo sphaerae caelestis dividendo, nec non de graduum multiplicatione, radicibus et divisione.

III. De chordarum dimensione quae gradibus circuli subtenduntur; de chordis dimidiatis \Ln{15}duplorum arcuum\PrNote{1}{1}{I. e. de sinibus.} in tabulis ponendis, ac de earum usu\PrNote{2}{1}{Textum uberiorem Plato Tiburtinus prae oculis habuisse videtur; scribit enim: « in cognitione quantitatum chordarum partium circuli et in positione medietatum cordarum duplicitatis arcus in tabulis, ut usu exercitentur in omnibus numerorum manerijs loco cordarum, et in his quae secuntur ad cordarum notitiam, nec non in scientia cordarum convenientium per arcus, et arcuum convenientium per cordas, cordarum quoque perfectarum per arcus et arcuum per cordas ».}.

IV. De obliquitate eclipticae respectu circuli aequinoctialis, quae est declinatio Solis a sphaera recta; de eius divisione, plaga in Caelo, ordinibusque in ascensu et descensu.

V. De quantitatibus circuli aequinoctialis, quae cum datis eclipticae arcubus [in locis Terrae] sub aequatore [positis] ascendunt, et secundum quas zodiaci signa per circulum meridianum\Ln{20} omnibus Terrae locis transeunt; qua re appellantur ascensiones signorum in sphaera recta,

VI. De proprietatibus linearum aequatori parallelarum et ab eo in septentriones versus declinantium; nec non de locis Terrae habitabilis, quorum longitudines et latitudines in \textit{Libro} \textit{figurae Terrae} describuntur.

\Nal{2}\Ar{2}VII. De amplitudine ortuum et occasuum hiemalium et aestivorum in horizontibus regionum Terrae; id est de arcubus circuli horizontalis inter aequatorem et eclipticam positis, qui azimuth ortuum et occasuum in circulo horizontis appellantur.

VIII. De cognoscenda poli borealis altitudine ex incremento longissimi diei, cum hoc datum\Ln{5} sit.

IX. De cognoscendo incremento diei longissimi, cum data sit poli altitudo.

X. De cognitione altitudinis per umbram et umbrae per altitudinem, sive extensa est umbra sive erecta.

XI. De azimuth altitudinis et umbrae in circulo horizontali quocumque loco et tempore \Ln{10}ad omnes eclipticae gradus; id est de parte circuli horizontalis a termino ortus et occasus, quam secat arcus per zenith et Solem transiens.

XII. De invenienda quolibet Terrae loco linea meridiana, azimuth\PrNote{1}{2}{Seu: directio.} meridiei etiam appellata, et de eo quod ex azimuth ortus aequinoctialis cum ea apparet\PrNote{2}{2}{Scilicet de directione orientis, quae, linea meridiana cognita, statim innotescit.}; idque variis modis.

XIII. De quantitate circuli aequinoctialis quae cum gradibus datis eclipticae ab horizonte \Ln{15}cuiuslibet regionis ascendit, et signorum ascensiones in regionibus\PrNote{3}{2}{I. e. ascensio obliqua.} appellatur; nec non de consequenti cognitione ascensionum cuiuslibet generis\PrNote{4}{2}{Pro \AR{وجه} exemplar Platonis \AR{درجة} habuisse videtur, quae bona lectio esse potest; vertit enim Plato: « et eorum quae sequuntur in cognitione ascensionum, cuiuslibet gradus in his ascensionibus, et in ascensionibus circuli directi ».}, obliquarum et rectarum. Item de cognoscendis per has ascensiones gradibus eclipticae, arcu diurno et nocturno, horis aequinoctialibus et horarum temporalium diei noctisque temporibus; denique de conversione horarum aequinoctialium in horas temporales, ac temporalium in aequinoctiales.

\Ln{20}XIV. De cognoscenda per observationes latitudine locorum terrestrium, quae est altitudo poli borealis super horizontem iis locis.

XV. De altitudine meridiana Solis quocumque die.

XVI. De cognoscendis horis diei elapsis et ascendente, per calculum Solis, altitudinis et umbrae erectae.

\Ln{25}XVII. De altitudine per horas diei transactas cognoscenda.

\Ar{3}XVIII. De stellarum fixarum et inerrantium declinatione, cum ab ecliptica in latitudine deflectant; et de gradibus eclipticae, cum quibus stellae culminant, cognoscendis per earum loca in longitudine et latitudine respectu eclipticae.

XIX. De arcu semidiurno\PrNote{5}{2}{Codex et Plato: diurno.} cuiuslibet stellae, qui est dimidia eius mora super Terram \Ln{30}et sub Terra; deque temporibus eius horariis super Terram et sub Terra.

XX. De cognitione gradus eclipticae cum qualibet stella ascendentis aut occidentis.

XXI. De cognitione horarum noctis praeteritarum per stellas.

XXII. De altitudine cuiuslibet stellae cognoscenda per horas noctis iam transactas.

XXIII. De cognoscendo azimuth cuiuslibet stellae per altitudinem sideris super horizontem.

\Ln{35}XXIV. De stellarum declinationibus et de gradibus eclipticae, cum quibus ipsae culminant, cognoscendis per azimuth loci circuli horizontalis in quo stellae oriuntur aut occidunt. Et per hoc [azimuth] etiam deprehenditur graduum eclipticae declinatio a circulo aequinoctiali\PrNote{6}{2}{Haec tituli pars non est anterioris mera repetitio; auctor enim Arabice declinationem stellae extra eclipticam positae (quam vocat distantiam a circulo aequinoctiali) semper distinguit a declinatione graduum eclipticae vel Solis (quam \textit{mayl} \AR{ميل} appellat).}.

\Nal{3}XXV. De gradu eclipticae quem stella occupat, ac de latitudine stellae cognoscendis per sideris declinationem et per gradum cum stella culminantem, si haec fuerint nota.

XXVI. De cognoscenda stellarum ab alteris distantia, iuxta ipsarum loca in sphaera caelesti in longitudine et latitudine.

\Ln{5}XXVII. De longitudine temporum anni solaris observationibus inventa, et de medio Solis motu in diebus, mensibus, annis, qui per illam cognoscitur.

XXVIII. De inaequali Solis motu; et de gradibus eclipticae a locis eius apogei cum eo apparentibus\PrNote{1}{3}{Textus, ut Plato, satis ambigue: « et de eo quod apparet cum eo ex (vel ab) locis distantiae Solis maximae ex (vel ab) gradibus signorum ». Auctor vult: quae fiat Solis longitudo, ab apogeo supputata, propter inaequalem motum Solis.}.

XXIX. De quantitate variationis nychthemerōn, cum inter se comparentur, et de alterius \Ln{10}in alterum conversione.

XXX. De sphaeris motibusque Lunae; de inaequalitate quae coniunctionum et oppositionum\Ar{4} solarium temporibus in ea apparet; nec non de altera, quae illi adiicitur, inaequalitate, ob [variam] distantiam Lunae a Sole. Item de causis eclipsium, de amborum luminarium a Terra longiquitate, et de accretione et deminutione luminis Lunae ob [variam] eius a Sole distantia.

\Ln{15}XXXI. De sphaeris et statibus planetarum.

XXXII. De aeris Arabum, Romanorum, Persarum, Coptorum; et quo modo alia in aliam convertatur.

XXXIII. De cognitione loci eclipticae in quo Sol apparet, per aeram Romanorum aut per aeram Arabum.

\Ln{20}XXXIV. De cognoscendis horis correctis quolibet Terrae loco; et sunt horae aequinoctiales mediae post meridiem in urbe ar-Raqqah, per quas motus [caelestes] quolibet tempore inveniuntur, unde locus medius datae stellae eo tempore cognoscitur. Item de his horis in horas aliarum regionum convertendis.

XXXV. De cognitione ascendentis et duodecim domorum per horas diei et noctis; item \Ln{25}de cognoscendis per ascendens horis.

XXXVI. De loco vero Lunae in ecliptica\PrNote{2}{3}{I. e. de vera Lunae longitudine.} quocumque die ac tempore.

XXXVII. De loco nodi borealis et nodi australis, id est de Capite et Cauda per quae Luna in suo latitudinis [motu] transit.

XXXVIII. De Lunae latitudine sive longinquitate ab ecliptica.

\Ln{30}XXXIX. De parallaxi Lunae in longitudine ac latitudine, de variis rationibus quibus eius quantitates in horizontis tractibus deprehenduntur, nec non de causa qua illa fit.

XL. De cognoscenda longinquitate Lunae a Terra per eius parallaxim in circulo altitudinis, qui est in regione inter zenith et horizontem et per locum Lunae in ecliptica transit.

XLI. De apparitione Lunae in initio et fine mensis; de azimuth loci quo Luna in Caelo \Ln{35}apparet; de altitudine Lunae super horizontem eo tempore; et de eius figura secundum lumen et secundum aequalitatem aut inclinationem binorum novae Lunae cornuum.

XLII. De cognoscendis mediis et veris coniunctionibus atque oppositionibus Solis et Lunae, ad aeram Romanorum et ad aeram Coptorum.

XLIII. De eclipsibus Lunae, earumque quantitatibus et temporibus quolibet Terrae loco; \Ln{40}de partibus disci lunaris in quibus obscuratio et emersio fiunt; denique de harum rerum figura et cognitione per calculum aut per tabulas.

\Ar{5}XLIV. De eclipsibus Solis, earumque quantitatibus et temporibus in qualibet regione; \Nal{4}de partibus disci solaris a quibus eclipsis incipit aut desinit; nec non de harum rerum figura et cognitione per calculum et per tabulas.

XLV. De quinque planetarum locis in ecliptica quolibet tempore.

XLVI. De stationibus et regressibus quinque planetarum.

\Ln{5}XLVII. De latitudinibus quinque planetarum, et latitudinum plagis in Caelo.

XLVIII. De apparitionibus et occultationibus quinque planetarum.

XLIX. De novem figuris, in quibus stellae fixae et nonnulli planetarum respectu Solis inveniri possunt.

L. De longinquitatibus planetarum a Terra, et de eorum diametrorum, corporum et sphaerarum\Ln{10} magnitudine.

LI. De motu reliquarum stellarum ex observationibus cognito, et de earum locis in tabulis describendis iuxta longitudines ac latitudines.

LII. De erroribus quibus scatet astrologorum sententia, sphaeram caelestem habere motum translationis prorsum et retrorsum.

\Ln{15}LIII. De temporibus revolutionum annorum, quae habentur cum Sol ad locum redierit a quo prius venerat.

LIV. De veris applicationum [astrologicarum] quantitatibus, quae iuxta latitudines stellarum super eclipticam radios proiicentium, eveniunt.

LV. De ascensionibus signorum in quadrantibus sphaerae.

\Ln{20}LVI. De conficienda et loco suo aptanda tabula marmorea, sive erecta sive extensa, qua horae temporales diei in qualibet urbe cognoscuntur; item de directione meridiei, et de cognitione azimuth qiblae, id est azimuth Meccae, per illam tabulam.

LVII. Finis libri: de conficiendo\PrNote{1}{4}{Pro \AR{ضعة} « conlocatione » codicis, legendum suspicor \AR{صنعة} « confectionem »; Plato: « faciendo ».} instrumento ad similitudinem sphaerae caelestis, quod \textit{al bayḍah} « ovum » appellatur; item de duobus instrumentis ad observationes faciendas inservientibus.\Ln{25}

Haec est explicatio divisionis libri, qui LVII capita complectitur; laus igitur Deo ob eius auxilium. Estque Deus Muḥammadi propitius.
\UnitHead{Caput I}{01}{\Ar{6}\Name{Libri initium.}}{}{Caput I. Libri initium.}

Dicit [auctor]: Rerum omnium, sermonum omnium exordium capiendum est a laude Dei, \Ln{35}cuius nomen excellit, et a gratiarum ob eius beneficia actione, nec non a precibus pro sigillo legatorum et prophetarum\PrNote{2}{4}{I. e. Muḥammad; cfr. Qorānum XXXIII, 40.}, super quos sunt salus et Dei misericordia atque benedictiones.

Laus Deo, qui potentia sua creaturas creat, et res ad libitum disponit atque sapienter confirmat; qui \textit{omnia suā scientiā amplectitur}\PrNote{3}{4}{Qor. LXV, 12.} \textit{ac numerat}\PrNote{4}{4}{Qor. LXXII, 28.}; \textit{quem ne quidem pondus\Ln{40} atomi in Caelis et Terra latet, nulla enim est vel minor vel maior res, quin libro} \textit{perspicuo}\PrNote{5}{4}{Quem apud Deum esse Muslimi putant.} \textit{contineatur}\PrNote{6}{4}{Qor. XXXIV, 3.}. Profiteor itaque nullum esse Deum praeter Deum unicum, cui \Nal{5}non sunt socii; profiteor Muḥammad eius servum ac legatum esse, \textit{quem Deus cum directione et religione vera misit, ut, nolentibus quidem polytheistis, eam super omnem} \textit{aliam religionem victricem ostenderet}\PrNote{1}{5}{Qor. IX, 33 et XLI, 9.}; per quem Deus recta via fideles duxit \textit{et usque} \textit{ad ultimum infidelium cecīdit}\PrNote{2}{5}{Cfr. Qor. VII, 70 et VIII, 7.}; quem denique Deus posuit argumentum evidens in saecula.\Ln{5} Propitius erit Deus Muḥammadi, optimae eius genti, sociis eius electis, et legis eius asseclis, usque ad extremi iudicii diem.

Inter scientias omnium nobilissimas, praestantissimas ac venustissimas, inter eas quae maxime cor allectant, animum exornant, mentem intuitumque acuunt, et intelligentiae fomiti, ingenio exercitio sunt, post res quas nulli homini ignorare licet ex religionis legibus atque \Ln{10}institutis, locum obtinet scientia stellarum. Idque ob maximam delectationem atque insignem utilitatem quae habentur in cognoscendis annorum mensiumque spatiis, horarum metiendarum arte, temporum partibus, diei noctisque incremento et decremento, Solis et Lunae locis eclipsibusque, siderum progressu regressu et mutabilibus figuris\PrNote{3}{5}{Sunt novem figurae in cap. XLIX explicatae.}, sphaerarum ordinibus, nec non ceteris rebus cognatis iis, ad quas homo, haec diligenter inspiciens ac diuturno studio meditans, \Ln{15}pervenit, demonstrationem scilicet unitatis Dei et cognitionem ingentis magnitudinis, summae sapientiae, maximae potentiae, mirabilis industriae Creatoris. Dicit enim Deus Optimus Maximus: \textit{In creatione Caelorum et Terrae, in alterna noctis et diei vice, sine dubio pro intelligentibus signa sunt}\PrNote{4}{5}{Qor. III, 187.}; — \textit{Benedictus qui zodiaci signa in Caelo posuit}\PrNote{5}{5}{Qor. XXV, 62.}; — \textit{Ille est qui} \textit{alterna vice noctem et diem posuit}\PrNote{6}{5}{Qor. XXV, 63.}; — \textit{Ille est qui Solis splendorem, Lunae nitorem} \Ln{20}\textit{et mansiones fecit, ut vos annorum numerum atque calculum cognosceretis}\PrNote{7}{5}{Qor. X, 5.}; — \textit{Sol} \Ar{7}\textit{et Luna secundum rationem certam sunt}\PrNote{8}{5}{Qor. LV, 4.}; nec non multa alia in libro Dei Optimi Maximi conscripta, quae nunc adducere et veluti testimonium adhibere longius est.

Cum diu me ad hanc scientiam convertissem et in eius studium incubuissem, discrepare vidi inter se libros de motibus stellarum confectos, et erravisse nonnullos auctores in operationibus\Ln{25} ac primis rudimentis instituendis; vidi etiam quid progressu temporis in motibus siderum collectum sit, cum novae observationes cum antiquis conferantur, et quid, ob imminutam eclipticae obliquitatem\PrNote{9}{5}{Minor enim ex al-Battānī observationibus apparuit, quam quae a Graecis indicabatur; cfr. cap. IV. Minime ex auctoris verbis inferendum Arabes illius aetatis continuam obliquitatis deminutionem cognovisse, quae tantum ex accuratis observationibus per saecula non intermissis coniici potuit.}, in calculi generibus, in annorum spatiis, in temporum anni commutationibus, in syzygiis quae per eclipsium tempora cognoscuntur, immutandum sit. Haec omnia, diuturno studio perpensa, ego emendare et firmare ea ratione suscepi, quam Ptolemaeus in libro \Ln{30}Almagesto inscripto exposuit, eius vestigiis ingrediens, eiusque praecepta sequens. Ille enim, cum haec diligentissime perscrutatus esset, et omnium rerum causas probationibus geometricis et arithmeticis nullo dubio scatentibus demonstrasset, alios etiam post se observare et investigare iussit, dicens non impossibile esse suis observationibus decursu temporis aliquid superaddi, sicut et ipse ad Hipparchi aliorumque considerationes nonnulla adiecisset\PrNote{10}{5}{Cfr. \textit{Almag.} III, 2 (ed. Halma t. I, p. 160).}. Nam tanta est huius\Ln{35} caelestis et amplae scientiae maiestas ut nemo eam possit ad unguem amplexari.

Librum itaque de his rebus composui, quo, difficilia explanans, obscura dilucidans, et abstrusa scientiae principia eorumque peculiarem usum explicans, facilem reddidi viam iis qui eum student et sequuntur. Motus et loca stellarum in ecliptica, secundum id quod observatione, \Nal{6}eclipsium calculo aliisque aptis operationibus inveni, correxi; alia necessaria adieci. Tabulas ad inveniendos motus stellarum secundum horam meridianam urbis ar-Raqqah descripsi, in qua factae sunt observationes ad haec omnia cognoscenda. Ita erit, Deo volente; tantum enim apud Deum auxilium invenimus.
\UnitHead{Caput II}{02}{\Ar{8}De divisione circuli caelestis, et de multiplicatione, radicibus, divisione [partium sexagesimarum].}{}{Caput II. De divisione circuli caelestis, et de multiplicatione, radicibus, divisione [partium sexagesimarum].}

Caelestis sphaerae circulum in 360 gradus his causis antiqui diviserunt: quia numerus horum graduum proximus est numero dierum anni, quem duo transitus Solis per idem immobile punctum sphaerae perficiunt; et quia huius numeri dimidia, tertia, quarta pars aliaeque integris numeris exprimi possunt.

\Ln{15}Posuerunt etiam Solem in quatuor punctis, quibus duo aequinoctia et duo solstitia efficiantur, et annus in quatuor partes, nempe ver, aestatem, autumnum, hiemem, dividatur; horum punctorum quodque secundum anni partem appellaverunt, in qua Sol per illud transit. Cum autem omnia quae longitudine sunt praedita, medium et duo extrema habeant, singulae illae partes in ternas alias dividuntur, qua re circulus sphaerae duodecim sectiones amplectitur.\Ln{20} Punctum vernale omnium praestantissimum existimaverunt, et dignissimum quod velut initium haberetur; hoc enim tempore, post aequinoctium, incipit dies augescere atque Sol in hemisphaerio boreali ascendere, et, propter commixtum cum aliquo calore humorem, quam maxime omnia virescunt vivuntque\PrNote{1}{6}{Similia de puncto vernali iam apud \Name{Abū} \Name{Ma‘shar} (obiit anno D. 885) leguntur: \textit{Introductorium in Astronomiam} \Name{Albumasaris Abalachi} \textit{octo continens libri partiales}, Venetiis 1506, lib. II, cap. 5. — Ab initio capitis hucusque eadem iisdem fere verbis habentur in libro anno D. 1165 ab Hebraeo-hispano Abhrāhām bar Ḥiyyā Hebraice conscripto (\textit{Sphaera mundi auctore Rabbi} \Name{Abrahamo} \Name{Hispano filio R. Haijae.} \textit{Osw. Schreckenfuchsius vertit in linguam Latinam, Seb. Munsterus} \textit{illustravit annotationibus.} Basileae 1546, cap. II, p. 18-19 versionis).}. Hinc itaque partes sphaerae numerare ceperunt.

Duodecim constellationes duodecim has partes, \textit{signa} appellatas, sequi invenere, qua re \Ln{25}signum quodque nomine constellationis ipsum sequentis vocaverunt, licet decursu temporis haec eadem sidera a locis homonymorum signorum recesserint. Est ergo prima pars Aries, quam Taurus, Gemini, Cancer, Leo, Virgo, Libra, Scorpius, Sagittarius, Capricornus, Aquarius, Pisces ordinatim subsequuntur. E 360 partibus quas circumferentia sphaerae amplectitur, et \textit{gradus} appellantur, tricenae singulis signis tribuuntur. Singuli gradus in 60 portiones dividuntur,\Ln{30} quae \textit{minuta} vocantur; minutum 60 \textit{secundas} complectitur, secunda 60 \textit{tertias}, quae eodem modo usque ad decimas et amplius dividuntur.

\Ar{9}Duorum numerorum multiplicatio, idem est ac alterum ipsi toties adiicere quot alterius unitates sunt, scilicet unitates in unitates multiplicare. Fractiones in unitates multiplicas, fractiones toties quot unitates sunt duplicando; quod idem est ac unitates per portionem unitatis \Ln{35}quam fractio continet dividere. Fractio in fractionem multiplicatur, cum altera per partem unitatis altera contentam dividatur.

Itaque si gradus in gradus multiplicas, exeunt gradus; in minuta, minuta; in secundas, secundae; idemque e tertiis, quartis ceterisque evenit, productum scilicet semper est ex ordine inferiore in quem gradus multiplicati sunt. Ordines infra gradus, ut minuta ceterique, in semetipsos\Ln{40} multiplicati efficiunt ordines inferiores a se tantum distantes, quantum et ipsi a gradu \Nal{7}distant. Minuta igitur in minuta multiplicata, secundas efficiunt; in secundas, tertias; similiter in tertias vel quartas multiplicata, ad hunc modum de suo ordine derogant. E secundis in semetipsas multiplicatis oriuntur quartae; e secundis in tertias, quintae; idemque derogandi modus in sequentibus observatur.

\Ln{5}Omnes horum ordinum numeri, sive multiplicatione sive additione collecti, cum 60 attigerint, per 60, ad quae est ratio omnium [harum] fractionum, dividantur; quod provenerit ad superiorem ordinem redibit. — Si de numero alium eiusdem ordinis at eo maiorem demere necesse est, de numero superioris ordinis unitatem detrahe, et, veluti 60 computatam, illi adde; de summa quod est demendum minue, et residuum simul ac residuum ordinis superioris\Ln{10} serva. — Gradus, additione caelestium motuum collecti, sunt cum circulo toto comparandi, qui 360 partes vel gradus complectitur; si eorum numerus circulum vel plures circulos excedit, circulus vel circuli superati detrahendi sunt, et residuum tantum servari debet. Si de graduum numero alium eo maiorem demere debes, illi circulum adde, de summa quod est detrahendum minue, et residuo utere.

\Ln{15}Si quemcumque graduum vel fractionum ordinem in alterum multiplicare vis, e tabula hic posita ordinem producti hoc modo cognosce: super alterutram linearum AB, areolam in qua ordo multiplicandus notatur quaere; ab ea perpendiculi modo proficiscens, ad lineam ordinis multiplicatoris perveni, et ordinem producti habebis. Ut exemplum praebeamus, si quartas in \Ar{10}tertias multiplicare cupis, in columna AB, chartae latitudinem sequenti, alterutrum ordinem accipe;\Ln{20} sitque is ordo tertiarum. Ad perpendiculum progredere usque ad lineam quartarum quae in altera columna AB, iuxta longitudinem chartae descripta, indicatur; areola ad quam pervenisti septimas continet, quae sunt igitur producti ordo. Si quartas in prima columna AB, tertias in altera AB accepisses, septimas pariter reperisses. Eodem modo, Deo volente, ob reliquos ordines operandum est.
\LMark{\Ln{25}}\LOldTable{{\fontsize{9.5}{11}\selectfont\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.7}
\makebox[114mm]{A\hfill B}\\[1mm]
\begin{tabular}{|*{11}{>{\centering\arraybackslash}m{10mm}|}}\hline
grad. & min. & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
min. & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 \\ \hline
2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 \\ \hline
3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 \\ \hline
4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 \\ \hline
5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 \\ \hline
6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 \\ \hline
8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 \\ \hline
9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 \\ \hline
10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 \\ \hline
\end{tabular}\\[1mm]
\makebox[114mm]{B\hfill}
}}

\Nal{8}Radix cuiuslibet numeri cuiuslibet generis est numerus, qui in semetipsum multiplicatus numerum datum efficit. Sed hoc modo illorum [sexagesimalium] ordinum radices non inveniuntur,\Ar{11} ob [ordinis] differentiam quam ex eorum in se vel in alios multiplicatione nuper evenire ostendimus; gradibus tantum exceptis, quorum radices gradus necessarie remanent, \Ln{5}nam gradus in semetipsos multiplicati gradus efficiunt. Reliquae fractiones [sexagesimae] ex ordinibus quorum numerus par est, velut secundae, quartae, sextae et similes, radicem ex eo ordine superiore habent, cuius numerus est sui medietas; radices igitur secundarum sunt minuta; quartarum, secundae. Fractiones ex ordinibus quorum numerus est impar, velut minuta, tertiae et similia, radice nota carent, nisi ad ordinem inferiorem, pari numero denominatum,\Ln{10} reducantur, ut regulam nuper memoratam sequi possint; minuta igitur in secundas, tertias in quartas converte.

Divisio numeri maioris per minorem est quoties primus alterum contineat deprehendere; divisio minoris per maiorem est quanta pars secundi primus sit cognoscere. Est igitur operatio contraria multiplicationi et extrahendis radicibus. — Gradus per gradus divisi gradus efficiunt.\Ln{15} In reliquis ordinibus, cum inferior per superiorem, sive contiguum sive non contiguum, dividatur, ordo quotientis numerum habet, qui, numero ordinis divisoris additus, numerum ordinis dividendi efficit; e secundis igitur per minuta divisis, minuta proveniunt; e sextis per quartas, secundae. — Ordo superior, per inferiorem dividendus, debet antea in inferiorem converti; e divisione proveniunt gradus. Itaque cum sint minuta per sextas dividenda, minuta \Ln{20}in sextas converte, et per sextas datas divide; exibunt gradus.
\LMark{\Ar{12}}\LOldTable{{\fontsize{9.5}{11}\selectfont\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.7}
\makebox[114mm]{A\hfill B}\\[1mm]
\begin{tabular}{|*{11}{>{\centering\arraybackslash}m{10mm}|}}\hline
grad. & min. & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
min. & grad. & min. & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 \\ \hline
2 & min. & grad. & min. & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
3 & 2 & min. & grad. & min. & 2 & 3 & 4 & 5 & 6 & 7 \\ \hline
4 & 3 & 2 & min. & grad. & min. & 2 & 3 & 4 & 5 & 6 \\ \hline
5 & 4 & 3 & 2 & min. & grad. & min. & 2 & 3 & 4 & 5 \\ \hline
6 & 5 & 4 & 3 & 2 & min. & grad. & min. & 2 & 3 & 4 \\ \hline
7 & 6 & 5 & 4 & 3 & 2 & min. & grad. & min. & 2 & 3 \\ \hline
8 & 7 & 6 & 5 & 4 & 3 & 2 & min. & grad. & min. & 2 \\ \hline
9 & 8 & 7 & 6 & 5 & 4 & 3 & 2 & min. & grad. & min. \\ \hline
10 & 9 & 8 & 7 & 6 & 5 & 4 & 3 & 2 & min. & grad. \\ \hline
\end{tabular}\\[1mm]
\makebox[114mm]{D\hfill}
}}

\Ln{45}Si e tabula hic descripta ordinem qui e divisione ordinis inferioris per superiorem provenit, cognoscere vis, in columna AB vel AD ordinem inferiorem dividendum quaere; deinde \Nal{9}ad perpendiculum usque ad lineam ordinis divisoris progrediens, ordinem quotientis invenies. Qui, per ordinem divisoris multiplicatus, rursum ordinem fractionis [sexagesimae] dividendae dabit. Si ordinem superiorem per inferiorem dividere vis, illum in istum converte; tunc eius numerum in quavis duarum columnarum inveni; ad perpendiculum usque ad lineam ordinis \ArRep{12}\Ln{5}divisoris progredere; gradus habebis. Similiter e divisione ordinis per ordinem aequalem semper gradus proveniunt, Deo Altissimo volente, apud quem auxilium invenimus.
\UnitHead{Caput III}{03}{\Ar{13}De chordarum dimensione quae gradibus circumferentiae respondent; de dimidiis chordis duplorum arcuum in tabulis ponendis, ac de earum usu.}{}{Caput III. De chordarum dimensione quae gradibus circumferentiae respondent; de dimidiis chordis duplorum arcuum in tabulis ponendis, ac de earum usu.}

Dixit [auctor]: Dissentierunt inter se veteres de diametri ad suam circumferentiam ratione, licet ad veritatem appropinquaverint. Dicebant alii circumferentiam $3\frac{1}{7}$ diametros continere, alii paulo amplius quam $3\frac{10}{71}$\PrNote{1}{9}{$3\frac{10}{71} < \pi < 3\frac{10}{70}$ est quantitas ab Archimede reperta.}; praeclarus autem Ptolemaeus et Astronomi quantitatem intermediam delegerunt, quae est $3\frac{1}{10}$ addita quarta parte unius sextae\PrNote{2}{9}{Id est $3\frac{1}{10}+\frac{1}{24}=3\frac{17}{120}$, aut, ut Ptolemaeus partibus sexagesimis utens scribit, $3^{p}\,8^{m}\,30^{s}$ (\textit{Almag.} VI, 7; edit. Halma, t. I, p. 421). — Male Plato habet: « triplam, decima parte unius tertiae, et quarta unius sextae eiusdem tertiae superadiectis ».}. Nobis veritatis \Ln{20}cognitio non est ad inveniendas chordas necessaria, quoniam nulla est inter arcus et chordas ad invicem proportio, et hoc\PrNote{3}{9}{Ratio scilicet chordae dati arcus ad chordam alterius.} tantum ex ipsis chordis deprehenditur. Nullum detrimentum igitur accipiemus, diametrum ad libitum ponentes; et quoniam Ptolemaeus, ut calculos faciliores redderet, eam 120 partes complecti proposuit, hanc rationem nos quoque in hoc libro sequimur.

\Ln{25}Probationibus geometricis demonstratur chordam sextae partis circumferentiae aequalem semidiametro esse. Et quoniam statuimus circumferentiam in 360 gradus dividi, sexta eius pars 60 graduum erit; chorda autem huius sextae partis 60 partes quoque complectetur, diametrum enim 120 partes continere statuimus.

Si quadratum chordae sextae partis circumferentiae de quadrato diametri dematur, radix \Ln{30}residui est chorda tertiae partis circuli.

Si quadratum chordae cuiuslibet arcus de quadrato diametri dematur, radix residui est chorda arcus supplementaris.

Chorda quartae partis circumferentiae est radix dupli quadrati semidiametri.

Si quadrato semidiametri quadratum quartae partis diametri addatur, et de radice huius \Ln{35}summae quarta pars diametri dematur, remanet chorda decimae partis circumferentiae.

\Ar{14}Quadratum chordae decimae partis si quadrato semidiametri addatur, summae radix est chorda quintae partis circumferentiae.

Chordam differentiae duorum arcuum, quorum chordae sunt notae, hoc modo invenies: Chordam eorum cuiusque in chordam arcus supplementaris multiplica; duorum productorum \Ln{40}differentiam per diametrum divide; exibit chorda differentiae arcuum datorum.

\Nal{10}Chordam dimidii arcus hoc modo cognosces: Chordam arcus supplementaris de diametro deme; semidifferentiam in diametrum multiplica; producti radix est chorda dimidii arcus.

Chordam summae duorum arcuum hoc modo deprehendes: Alterius chordam in chordam alterius multiplica; item chordam supplementi in chordam supplementi alterius; productorum \Ln{5}differentiam per diametrum divide; exibit chorda arcus qui summae datorum arcuum est supplementaris. Huius chordae quadratum de quadrato diametri deme; radix residui est chorda summae arcuum datorum. — Hoc modo omnes reliquae chordae in semicirculo, quae cognosci\PrNote{1}{10}{I. e. quae his regulis supputari possunt.} possunt, inveniuntur.

Chordae quae demonstrationibus geometricis cognosci nequeunt, ut chorda unius gradus \Ln{10}et quae ex ea per duplicationem oriuntur, ut duorum graduum, quatuor, octo etc., non supputantur per probationes geometricas. E geometria deprehenditur rationem chordae arcus minoris ad suum arcum, esse maiorem ratione chordae arcus maioris ad arcum suum. Chorda $1\frac{1}{2}$ gradus et chorda $\frac{1}{2}+\frac{1}{4}\,[=\frac{3}{4}]$ gradus e demonstratione geometrica certo modo notae sunt; $\frac{2}{3}$ autem chordae $1\frac{1}{2}$ gradus aequalis est chordae $\frac{3}{4}$ gradus, tertia parte auctae, earum \Ln{15}enim differentia haud est sensibilis, et calculo nullum detrimentum infert. Cum igitur chordae $\frac{3}{4}$ gradus tertia ipsius pars addatur, summa [scilicet $\frac{4}{3}$ chordae $\frac{3}{4}$ gradus] est chorda unius gradus; qua cognita, chordae omnium graduum semicircumferentiae tibi notae erunt (\Go{la-A03a}{\textit{a}}).

\Ar{15}Quia autem quod scire necesse est e quantitatibus arcuum se invicem in notos arcus dividentium, deprehenditur tantum per chordas duplorum arcuum\PrNote{2}{10}{\Sic{(1)}Locus satis obscurus; Plato: « et quia quod ex quantitatibus arcuum se invicem ignotis arcubus intersectantium scire necesse est per cordas duplicitatum arcuum notas depraehenditur ». \Name{Schiaparelli} duce, interpretandum est calculos omnes, qui compositiones plurium arcuum includant, per chordas ipsorum arcuum duplicatorum fieri.}; quia etiam duae rectae \Ln{20}se ad angulos rectos in centro circuli invicem secantes, circulum in quatuor aequales partes dividunt, sive in quatuor angulos quorum quisque 90 circumferentiae gradus amplectitur; quia denique duarum linearum a centro usque ad circumferentiam exeuntium quaeque semidiametrus est, et una linea recta, scilicet diametrus, duos angulos rectos, duobus quadrantibus suppositos, continet; manifestum est quamlibet illarum linearum unum angulum rectum \Ln{25}continentium, ad diametrum, qui duos angulos rectos complectitur, esse ut quadrantem ad semicircumferentiam. Cum autem chordas reliquorum arcuum semicirculi, ipsosque arcus, diametrus in duas partes aequales dividat, est quaelibet chorda ad diametrum ut dimidia chorda, sub dimidio arcu posita, ad semidiametrum, quae ipsa est dimidia chorda dupli arcus qui reperitur ab utraque parte diametri, cuius dimidium quadrantem complectitur. Hanc chordam \Ln{30}[dimidiatam] deligimus, eaque in variis nostris calculis utimur, ne nobis opus sit arcus duplicare in quantitatibus quas scire volumus, ut Ptolemaeus facere debuerat ad suas demonstrationes geometricas instituendas.

Nos dimidias chordas duplorum arcuum quadrantis sumpsimus et in tabulis cum arcubus iis respondentibus notavimus; omnes arcus intervallo dimidii gradus descripsimus \Ln{35}usque ad nonagesimum gradum, qui quadrantem perficit. Dimidiam chordam igitur unius gradus sub dimidio gradu invenies, dimidiam chordam 60° sub 30°, dimidiam chordam 120° sub 60°, dimidiam denique chordam 180°, qui semicircumferentiam perficiunt et quorum chorda diametrus est, sub 90°, qui sunt gradus totius quadrantis, cuius chorda est semidiametrus 60 partes [sexagesimas] complectens. Ad has diametri partes vel gradus refertur \Ln{40}ratio chordarum dimidiatarum quas in hoc libro descripsimus. Ne autem in sequentibus haec nobis iterare necesse sit, scito in hoc nostro libro nos \textit{chordarum} nomine has chordas dimidiatas\PrNote{1}{11}{In sequentibus vertendis, ne ambiguitas oriatur, chordas dimidiatas duplorum arcuum \textit{sinus} appellabo, ut noster est usus, dimidias chordas complementi \textit{cosinus}, et chordas versas \textit{sinus} \textit{versos}.}\Nal{11} designare; chordas enim reliquas, quibus perraro utimur\PrNote{2}{11}{In capitibus XXVI, L et LIV.}, \textit{chordas integras} appellamus (\Go{la-A03b}{\textit{b}}).

Cum sinum cuiuslibet gradus per tabulas scire cupis, in columna numerorum, intervallo dimidii gradus descriptorum, numerum tuum quaere; gradus, minuta secundaeque ei in columna\Ar{16}\Ln{5} sinuum respondentia, erunt sinus graduum quaesitorum. Si cum gradibus etiam minuta plus minusve quam 30′ sunt, gradus integros, vel gradus cum dimidia parte qui numero tuo quam maxime sint propinqui, sed eo minores, sume; quid iis in columna sinuum respondeat vide. Postea numerum in columna graduum inventum de numero tuo deme; minuta residua multiplica in differentiam quae est inter sinum inventum et sinum in tabula eo proxime\Ln{10} superiorem; productum per 30 minuta, quibus numeri arcuum inter se differunt, divide; minuta et secundas quae de divisione exibunt, sinui primo invento adde vel de eo minue, prout fuerit ille minor vel maior; quod provenerit erit sinus graduum et minutorum datorum.

— Aut, si mavis, quanta pars 30 minutorum minuta residua sint inveni; si dimidia, seu tertia pars, seu plus minusve sint, partem ei proportionalem ex sinuum differentia [tabulari] sume; \Ln{15}deinde, ut supra diximus operans, augendo aut minuendo, invenies arcus dati sinum.

Si per sinus cupis cognoscere arcus, in tabula sinum sinui dato aequalem vel eo proxime inferiorem quaere, et arcum respondentem inveni. Differentiam inter sinum datum et sinum in tabula repertum multiplica in 30 minuta; productum divide per differentiam inter sinum repertum et sinum in tabula eo proxime superiorem; minuta et secundas e divisione provenientia\Ln{20} arcui iam invento adde, et habebis arcum sinui dato respondentem. — Vel etiam minuta et secundae, quae tibi fuerint, vide quanta pars sint differentiae inter sinum inventum et sinum proxime superiorem; partem illi proportionalem e 30 minutis sume, et arcui iam invento adde. — Hoc \textit{arcuatio sinuum} appellatur.

Cum sinus versos ab arcubus discere cupis, si numerus datus minor quam 90 gradus \Ln{25}est, eum de 90° deme; residui sinum quaere et de $60^{p}$, qui sunt semidiametrus, detrahe; remanet sinus versus illius arcus. — At si numerus datus est quam 90° maior, sinum eius quod 90° excedit adde 60 partibus [sexagesimis]; summa est sinus versus arcus dati.

\Ar{17}Cum arcus per sinus versos scire cupis, sinum versum, si minor quam $60^{p}$ est, de $60^{p}$ deme; residuum, ut supra docuimus, arcua, et arcum de 90° detrahe; remanet arcus illius \Ln{30}sinus versi. — Si sinus versus $60^{p}$ superat, de eo $60^{p}$ deme; residuum in arcum converte et 90° gradibus adde; summa est arcus quaesitus.

Arcuum et sinuum cognitio, ultra eos quos descripsimus, non est tibi necessaria; sinus inter 1° et 90° sufficiunt, cum sint sinus arcuum a 90° usque ad 180° ut sinus arcuum a 90° usque ad 1°, scilicet inverso ordine. — Similiter in chordis integris tibi opus non est amplius \Ln{35}quam chordas semicirculi ab 1° ad 180° cognoscere; chordae enim alterius semicirculi sunt velut chordae a 180° ad 1°.

Si chordam integram cuiuslibet gradus scire vis, sinum dimidii illius gradus in tabula repertum duplica, et chordam integram habebis. — Si per tabulas cupis chordas integras in arcus convertere, dimidiae chordae arcum in tabula, ut docuimus, inventum duplica, et habebis\Ln{40} arcum chordae integrae datae respondentem.

Si quadratum sinus de quadrato semidiametri demis, radix residui est sinus complementi.

Si de semidiametro sinum detrahis, et residuum in $30^{p}$ multiplicas, radix producti, Deo volente, est sinus dimidii complementi (\Go{la-A03c}{\textit{c}}).
\UnitHead{Caput IV}{04}{\Nal{12}De obliquitate eclipticae respectu circuli aequinoctialis, quae est declinatio Solis a sphaera recta; nec non de ipsius divisione, plagis in Caelo et ordinibus in ascensu et descensu.}{}{Caput IV. De obliquitate eclipticae respectu circuli aequinoctialis, quae est declinatio Solis a sphaera recta; nec non de ipsius divisione, plagis in Caelo et ordinibus in ascensu et descensu.}

Dicit [auctor]: Terminos obliquitatis eclipticae describit Solis apparens ambitus, [deflectens] a circulo aequinoctiali, super quem circa binos suos polos maxima sphaera caelestis volvitur.\Ar{18} Obliquitas illa deprehenditur observando transitum Solis per ambo puncta solstitialia in circulo meridiano, qui est circulus medii Caeli, polos sphaerae aequatorialis, zenith et circulum\Ln{10} horizontis secans.

Dicit Hipparchus, ut Ptolemaeus in libro suo\PrNote{1}{12}{\textit{Almag.} I, 10 (edit. Halma, t. I, p. 49), $47^{\circ}\,\frac{2}{3}<2\varepsilon<47^{\circ}\,\frac{3}{4}$; in tabula I, 12 (Halma t. I, p. 59), est $\varepsilon=23^{\circ}\,51'\,20''$.} refert, arcum circuli meridiani positum inter duo puncta solstitialia, hiemale et aestivum, $47^{\circ}\,42'$ complecti, eiusque dimidiam partem, quae est obliquitas, $23^{\circ}\,51'$.

Nos autem id pluries, hoc nostro tempore, observavimus triquetro\PrNote{2}{12}{Triquetrum sive regula Ptolemaica describitur in cap. LVII; ab al-Battānī \textit{alhidada longa} vocatur.} et quadrante murali, \Ln{15}cuius constructio et usus in Almagesto\PrNote{3}{12}{I, 11 (edit. Halma, t. I, p. 47-49). — Cfr. cap. LVII.} describuntur, postquam instrumentum quam maxime divisimus et suo loco diligentissime aptavimus; et in urbe ar-Raqqah minimam Solis distantiam a zenith in circulo meridiano $12^{\circ}\,26'$ esse invenimus, maximam $59^{\circ}\,36'$. Unde manifestum est arcum inter duo solstitia $47^{\circ}\,10'$ amplecti, cuius dimidia pars $23^{\circ}\,35'$ est obliquitas eclipticae a circulo aequinoctiali, sive spatium inter polos binorum circulorum contentum (\Go{la-A04a}{\textit{a}}). \Ln{20}Qua quantitate in hoc nostro libro utimur; haec enim visu, altera contra auditu tantum deprehendimus. Invenimus etiam urbem ar-Raqqah a circulo aequinoctiali 36 gradibus\PrNote{4}{12}{Melius, ut iam \Name{Delambre}, p. 14, notavit, $36^{\circ}\,1'$; nam
\LDisp{}{$\dfrac{12^{\circ}\,26'+59^{\circ}\,36'}{2}=\dfrac{72^{\circ}\,2'}{2}=36^{\circ}\,1'.$}

\noindent Fortasse al-Battānī minutum omisit ut suarum tabularum usum faciliorem redderet, et eandem latitudinem haberet insulae Rhodi, ad quam complures tabulae Ptolemaei conditae sunt.} circuli meridiani distare, qui idem sunt ac altitudo poli borealis super horizontem ea in urbe, vel etiam longinquitas circuli aequinoctialis a zenith in meridiem versus.

Si declinationem supputare vis quae ad singulos [eclipticae] gradus pertinet [ab uno] usque\Ln{25} ad nonaginta, ubi obliquitas, scilicet $23^{\circ}\,35'$, perficitur, sinum unius gradus, vel duorum, vel amplius, usque ad finem 90 graduum, — qui sunt ab initio Arietis ad finem Geminorum, — sume; sinum gradus dati in sinum obliquitatis multiplica; productum per semidiametrum, id est per $60^{p}$ divide; quod exibit in arcum converte, et habebis declinationem illius gradus ab aequatore in circulo meridiano (\Go{la-A04b}{\textit{b}}).

\Ln{30}Si ad singulos gradus hoc in tabula describere vis, declinationem singulorum graduum usque ad 90° quaere et nota; quo facto, habebis declinationem omnium graduum eclipticae. Declinatio enim graduum a 90° ad 180° et a 270° ad finem 360° est ut nonaginta priorum ordine inverso; a 180° ad 270° ut priorum nonaginta eodem recto ordine servato. Gradus omnes \Ar{19}igitur in tabula in quatuor columnas distribuimus, quarum prima eclipticae gradus ab 1° ad \Ln{35}90° continet, secunda eos qui gradibus primae desunt ad perficiendos 180°, tertia gradus primae\Nal{13} columnae 180° gradibus auctos, quarta gradus qui oriuntur cum de 360° numeri ab 1 ad 90 detrahantur. Si numerus datus in primam vel secundam columnam incidit, declinatio est borealis; si in duas reliquas, australis.

Cum ergo declinationem Solis vel cuiuslibet gradus signorum cognoscere vis, intervallum \Ln{5}ab initio Arietis ad gradum datum sume; erit hoc \textit{argumentum declinationis}, cuius numerum in quatuor prioribus columnis tabulae quaere; gradus, minuta et secundae illi in quinta columna respondentia sunt dati gradus declinatio. Si cum gradibus, quorum declinationem scire vis, etiam minuta sunt, partem augmenti iis proportionalem sume, ut, de augmento sinuum loquentes, ostendimus\PrNote{1}{13}{Cap. III, p. 11.}; scilicet quanta pars sexaginta minutorum minuta tua sint \Ln{10}cognosce, et partem proportionalem sume e differentia inter declinationem tuorum integrorum graduum et declinationem gradus proxime superioris. Quod inveneris, declinationi gradus integri dati adde, si eo haec minor erit, at de ea deme, si ipsa erit maior; quod proveniet erit declinatio graduum et minutorum.

Declinatio graduum ab 1° ad 90° est crescens, Sol igitur tunc in ascensu boreali; a 90° \Ln{15}ad 180° declinatio est decrescens et Sol a septentrionibus descendens; a 180° ad 270° declinatio crescit et Sol in meridiem versus descendit; a 270° ad 360° declinatio decrescit et Sol in plaga australi ascendit (\Go{la-A04c}{\textit{c}}). Ad summam, si argumentum declinationis a 0° ad 180° est, declinatio borealis habetur; si a 180° ad 360°, declinatio australis. Hoc calculo Solis declinationem, plagam in sphaera caelesti, ascensum et descensum cognosces.

\Ln{20}[Quidam] etiam declinationem in sex ordines ascensus et descensus diviserunt; singulos enim quadrantes itineris Solis senos ordines ascensus aut descensus complecti statuerunt, quorum quisque 15° contineret. Solem igitur, cum in primis 15 gradibus cuiuslibet quadrantis sit, dicunt in primo ordine esse; cum in secundis 15°, in secundo ordine; et similiter usque ad sextum ordinem\PrNote{2}{13}{In \textit{Canone} \Name{Theonis Alexandrini} (edit. Halma, t. I, p. 54) legitur: « Dicitur etiam, ut astrologi (\Gr{ἀποτελεσματικοί}) faciunt, Sol in primo aut secundo ordine (\Gr{βαθμός}), usque ad sextum inclusum, esse; nam singuli quadrantes in sextantes qui 15° continent dividuntur, et primus sextans (\Gr{ἑκτημόριον}) primus ordo appellatur, secundus secundus ordo, et reliqui similiter ». — Horum ordinum tabulam praebet al-Battānī in fine tabulae declinationis Solis (fol. 178, r.).}.
\UnitHead{Caput V}{05}{\Ar{20}De ascensionibus signorum in sphaera recta.}{}{Caput V. De ascensionibus signorum in sphaera recta.}

Dicit [auctor]: Quantitas eius quod, ex 360 temporibus circuli aequinoctialis, una cum gradibus datis eclipticae ascendit, vocatur signorum ascensiones in loco lineae aequinoctialis; qui locus est latitudine carens, super quem sphaera aequinoctialis volvitur, et in quo totius anni dies noctesque semper sunt aequales. Transitus signorum in medio Caelo quocumque loco est \Ln{35}ut quantitas eorum ascensionum in hac linea; qua re ascensiones signorum in sphaera recta vocantur. Tertii cuiusque signi ascensiones rectae cum 90 temporibus lineae aequinoctialis perficiuntur.

Si ascensionem rectam cuiuslibet gradus signorum scire vis, obliquitatem eclipticae, scilicet $23^{\circ}\,35'$, de 90° deme, ut complementum obliquitatis cognoscas; postea declinationem graduum ab initio Arietis ad gradum datum supputa, eiusque sinum\PrNote{3}{13}{Male in codice: « cosinum ».} in cosinum obliquitatis\Nal{14} multiplica; productum per sinum obliquitatis divide, et in semidiametrum, scilicet $60^{p}$, multiplica; productum per cosinum declinationis gradus divide; quod provenerit in arcum converte, et arcus erit id lineae aequinoctialis quod ab initio Arietis ad gradum datum ascendit (\Go{la-A05a}{\textit{a}}).

Si computum ad 30 gradus feceris, habebis ascensiones totius Arietis; si ad 60°, ascensiones\Ln{5} Arietis et Tauri simul, de quibus ascensiones Arietis detrahens, ascensiones Tauri obtinebis; ascensiones autem Arietis et Tauri simul de 90° demendo, invenies ascensiones Geminorum. Quibus omnibus cognitis, etiam ascensiones reliquorum signorum innotescunt; nam Virginis, Piscium et Librae ascensiones ut Arietis sunt; Leonis, Aquarii, Scorpii, ut Tauri; Sagittarii, Capricorni, Cancri ut Geminorum. Ita ascensiones omnium graduum reperiuntur\Ar{21}\Ln{10} et in tabula describuntur. Initium a Capricorno sume, ut ab eo ascensiones signorum in medio Caelo cuiuslibet loci terrestris cognoscas, et unus idemque numerus quocumque loco gradum culminantem et gradum ascendentem exprimat (\Go{la-A05b}{\textit{b}}). Quo modo tabulae construantur, nos, ne verba nostra repetamus, in capite de ascensionibus signorum in climatibus docebimus\PrNote{1}{14}{Cap. XIII.}.
\UnitHead{Caput VI}{06}{\Ln{15}De proprietatibus linearum, quarum aliae sunt aliis et aequatori parallelae; de locis Terrae habitabilis, quorum longitudines et latitudi-\Ln{20}nes notae sunt, et de aliis rebus cum his connexis.}{}{Caput VI. De proprietatibus linearum, quarum aliae sunt aliis et aequatori parallelae; de locis Terrae habitabilis, quorum longitudines et latitudi-nes notae sunt, et de aliis rebus cum his connexis.}

Dicit [auctor]: Oportet nos a circulo aequinoctiali tractatum nostrum ordiri, et postea reliquos circulos ab eo versus septentriones declinantes, et loca terrestria quibus ii imminent describere.

\Ln{25}Dicimus igitur lineam, quae circulo aequinoctiali in Terra respondet, lineam aequatoris appellari, et latitudine carere; super eam, ab oriente in occidentem versus, circulum aequinoctialem revolvi, ita ut in ea dies noctesque toto anno, ut supra diximus, sint aequales. Tantum cum Sol per eam transit, dies et nox sensibili modo tota Terra coaequantur; tunc Sol super punctum circulo aequinoctiali et eclipticae commune incidit, quod est locus intersectionis\Ln{30} horum circulorum, scilicet [initium Arietis] et Librae. Tunc etiam solummodo Sol capitibus incolarum illius lineae tempore meridiano imminet, ita ut incolae illi erecti nullam umbram proiiciant; sed cum Solis cursus in parte boreali vel australi eclipticae sit, tempore meridiano aequatoris incolae versus meridiem vel septentriones umbras proiiciunt. Haec sola linea aequinoctialis partem australem totius Terrae habitabilis terminat, et sola ortum et occasum\Ln{35} stellarum omnium videt, nam eo loco uterque polus sphaerae in ipso horizontis circulo iacet, et sphaera ad similitudinem rotae aquariae [cuius ope agri rigantur]\PrNote{2}{14}{Cfr. \Name{al-Ǵaghmīnī}, p. 262: « Es erscheint dort [in linea aequinoctiali] die Rotation der Weltkugel wie die eines Schöpfrades, bei dem die am Rande befindlichen Schöpfgefässe in rechten Winkeln aus der Wasserfläche hervorkommen ». Item Syrus scriptor Severus bar Shakakō (qui et Iacobus Bartelensis vocatur atque anno D. 1241 obiit) hunc motum « motui quo machina aquas sublevans volvitur » comparat; v. \Name{Nau}, \textit{Notice sur le livre des} \textit{Trésors de Jacques de Bartela}, in \textit{Journal Asiatique}, ser. IX, t. VII, 1896, p. 293. — Instrumentum describitur apud \Name{Lane}, \textit{Manners and customs of} \textit{the modern Egyptians}, London 1890 (Minerva edition), p. 301.} vel rotae \Ar{22}putei\PrNote{3}{14}{Imago putei Arabici est apud \Name{Euting}, \textit{Tagbuch einer Reise in Inner-Arabien}, Leiden 1896, p. 89.} volvitur. An lineam illam animantes incolant nescimus; nullum enim hominem vidimus,\Nal{15} qui hoc nostro tempore illuc pervenisse censeatur, neque id evenisse Ptolemaeus in libro suo\PrNote{1}{15}{\textit{Almag.} II, 6 (ed. Halma, t. I, p. 78).} memorat. Sed intelligentibus notum est huius lineae aerem aequalem esse, nam Sol neque ab ea nimium recedit, neque, ob velocissimum suum transitum ad declinationem, in eius zenith nimium commoratur. Qua re ibi aestas et hiems aerem optime temperatum habent, cui similis\Ln{5} in regionibus ab aequatore non longinquis invenitur, ut in urbibus Ṣan‘ā’, ‘Aden aliisque e terra al-Yemen.

Reliquae lineae ab illa septentriones versus declives, sunt lineae sibi ipsis ad invicem et aequatori parallelae. Stellae omnes cuiusvis lineae, in circulum incidentes qui centrum in polo boreali aequatoris habet et altitudine poli super horizontem in ea linea circumscribitur, \Ln{10}nunquam in ea linea ad occasum vergunt. — Stellae extra hunc circulum, sed eo proximae, bis in nocte apparent, scilicet prima nocte et nocte provecta, et in intervallo occidunt. Quae ex iis in zenith sunt, de circulo per polos aequatoris transeunte arcum secant inter stellam et aequatorem qui aequalis est arcui inter lineam parallelam\PrNote{2}{15}{Scilicet parallelum terrestrem per locum observationis transeuntem; arcus igitur ille est latitudo geographica sive altitudo poli.} et lineam aequinoctialem [Terrae]. — Semper manent occultae stellae incidentes in circulum, cuius centrum est polus \Ln{15}australis aequatoris, et qui depressione eiusdem poli sub horizonte circumscribitur. — Reliquae stellae, quae huiusmodi non sunt, oriuntur et occidunt.

Qua re si observaveris stellam positam in circulo, qui centrum habet in polo boreali aequatoris et circumscribitur altitudine poli super horizontem; deinde illius stellae maximam altitudinem deprehenderis, quae habetur cum sidus per lineam medii Caeli super polum transit \Ln{20}ita ut sit inter zenith et polum; denique exspectaveris donec ad lineam medii Caeli sub polo inter polum et horizontem pervenerit, quae est minima altitudo; dimidiam differentiam duarum altitudinum altitudini minimae addendo, habebis altitudinem poli borealis super horizontem loci observationis. Similiter dimidia summa duarum altitudinum erit quoque altitudo poli, sive latitudo borealis illius loci.

\Ln{25}In iis lineis, quarum longinquitas a circulo aequinoctiali minor est declinatione eclipticae, Sol bis in anno per zenith transit; et e tabulis declinationis deprehenditur cum quo eclipticae gradu id eveniet, nempe in quo gradu Sol tunc erit. Sol enim si in initio Arietis vel Librae \Ar{23}fuerit, tempore meridiano per zenith lineae aequinoctialis transibit, ut supra diximus; quod semel\PrNote{3}{15}{Nam puncta aequinoctialia singillatim considerat. Plato « bis », sed fortasse ex sua coniectura, nam cod. \AR{مرة واحدة} habet.} tantum in anno contingit. Si a septentrionibus duorum illorum punctorum, perveniet\Ln{30} ad zenith hominum qui sub eius transitu in declinatione stant; eo loco tunc altitudo poli erit ut declinatio gradus Solis, si haec borealis exstiterit. Et notum est longinquitatem aequatoris a zenith eius loci esse tunc declinationi Solis aequalem, et tempore meridiano homines erectos nullam proiicere umbram. Sed cum Sol ab iis recesserit, eorum umbrae tempore meridiano meridiem versus erunt, donec Sol iterum ad zenith redierit, quo tempore rursus\Ln{35} umbrae desunt; recedente deinceps ab iis Sole, umbrae ad septentriones versus declinabunt.

In reliquis lineis quarum distantia a circulo aequinoctiali est declinatione eclipticae maior, Sol nunquam ad zenith pervenit, nec tempore meridiano umbrae in meridiem versus proiiciuntur; et semper crescit differentia inter dies noctesque usque ad lineam $66^{\circ}\,25'$ ab aequatore longinquam, quod est obliquitatis eclipticae complementum. In hac linea, cum Sol in puncto solstitii\Ln{40} aestivi, scilicet in initio Cancri, exstat, dies duodecim horis augescit, quapropter dies et nox unam diem continuam efficiunt. Idem nocti evenit, cum Sol in puncto solstitii hiemalis, \Nal{16}scilicet in initio Capricorni reperitur. Haec linea est prima earum in quibus umbrae rerum erectarum versus omnes horizontis plagas declinant; meridiei tempus enim, in locis qui ab eius septentrionibus sunt, indefinitum est. In hac sola linea, ecliptica est una eademque res ac horizon, cum ab eo punctum aequinoctii vernalis ascendit; nam Cancri initium tunc a puncto \Ln{5}boreali ascendit, et initium Arietis ab ascensione aequinoctii in horizonte orientali oritur. Qua re Sol, cum per punctum solstitii aestivi transit, non occidit die neque nocte, sed ad varias distantias circa horizontem ambit, donec ad punctum boreale redeat; dies illa igitur nocte caret.

Dicit [auctor]: In reliquis lineis ab hac in septentriones versus declivibus, umbrae rerum erectarum versus omnes horizontis plagas circumeunt, et diei longitudo potest e tabula declinationis\Ar{24}\Ln{10} deprehendi. Nam si a 90° dematur declinatio graduum quibus Sol in aliqua harum linearum a puncto solstitiali recedit, remanet illius lineae distantia ab aequatore, scilicet altitudo poli in ea linea. Gradus quos Sol ab utraque solstitii parte percurrit, aut semper apparent aut semper occultantur; longitudo igitur diei in quibusdam harum linearum est unius mensis, aut duorum, aut trium, aut plurium aut pauciorum; longitudo autem noctis contrario\Ln{15} modo: donec ad lineam pervenias, quae omnibus quadrantis gradibus ab aequatore distat, in qua scilicet altitudo poli 90° attingit. Eo loco longitudo diei est sex mensibus proxima, eodemque tempore ambitus orbicularis umbrae versus omnes horizontis plagas perficitur; nam pars borealis eclipticae, ab initio Arietis ad finem Virginis, nunquam sub Terra occultatur, et reliqua pars australis nunquam super Terram apparet. Est igitur annus totus unum nychthemerum, \Ln{20}cuius dimidia pars dies, dimidia nox est. Polus borealis cum zenith convenit; circulus aequinoctialis eadem res fit ac circulus horizontis, semperque apparet aut semper occultatur. Manifestum etiam est sphaeram eo loco ut molam\PrNote{1}{16}{Eadem comparatio apud \Name{al-Farghānī} in fine VII capitis (unde, ut me Schiaparelli docet, eam \Name{Dantes Alighieri} in \textit{Convivium} recepit); \Name{Ibn Rosteh}, p. 8; \Name{al-Mas‘ūdī}, \textit{Tanbīh}, p. 10, et \textit{Prairies} t. I, p. 191; \Name{al-Ǵaghmīnī}, p. 267.} rotare; ab aequatore contra usque ad illam lineam rotationes inter se differre, cum motum habeant medium inter rotae aquariae et molae, atque sphaeram eadem declinatione sive distantia ab aequatore declinare ac locum illud. Deus \Ln{25}haec melius scit.

Longitudinum diei in aliqua harum linearum exemplum praebeamus. Sit linea cuius longinquitas ab aequatore sive altitudo poli 69° 44′\PrNote{2}{16}{In \textit{Almag.} II, 6 (ed. Halma, t. I, p. 88) $69^{\circ}\frac12$, maiorem enim eclipticae obliquitatem habet.} complectitur; hoc de 90° detracto, remanent 20° 16′, et inveniemus Solem ad hanc declinationem borealem pervenire, cum a puncto solstitiali ex alterutra parte 30° distaverit. Ab initio igitur Geminorum, Sol, circa horizontem \Ln{30}se movens, semper super Terram apparebit donec ad initium Leonis pervenerit; ideoque in ea linea quamdiu in his 60° fuerit, qui ab utraque parte puncti solstitialis sunt, nunquam occultabitur, et dies durabit et umbrae rerum versus omnes horizontis plagas rotabunt usque eo quo Sol omnes illos 60° spatio circiter duorum mensium percurrerit. Si eadem quantitate a puncto solstitii hiemalis Sol distaverit, ab initio Sagittarii ad initium Aquarii nunquam super \Ar{25}\Ln{35}Terram apparebit, et nox duos fere menses durabit. — In linea quae ab aequatore 78° 23′\PrNote{3}{16}{Male Plato minuta 38′ habet. — In \textit{Almag.} II, 6 (ed. Halma, t. I, p. 89) $78^{\circ}\frac13$, ob diversam eclipticae obliquitatem.} distat, quamdiu Solis declinatio borealis complementum horum graduum saltem attigerit, Sol nunquam sub Terra occultabitur; et quamdiu declinatio australis eam quantitatem attigerit vel superaverit, Sol nunquam super Terram apparebit. Haec quantitas, 78°28′ complementum, est 11° 32′\PrNote{4}{16}{Male minuta apud Platonem 33′.}; ad eam Sol in initio Tauri et Virginis pervenit, quorum quodque 60° a \Ln{40}puncto solstitii aestivi distat. Spatium igitur quatuor mensium fere dies durabit et umbrae \Nal{17}brae rerum rotabunt; similiter quatuor circiter menses, quibus Sol ab initio Scorpii ad initium Piscium sub Terra pervenit, nox semper erit.

Loca Terrae nota regionesque habitatas in longitudine et latitudine descripsimus, rationem Ptolemaei secuti; cum quo alii etiam veterum consentierunt Terram rotundam esse, \Ln{5}centrum in medio sphaerae caelestis habere, aëre undique circumdari, et ob suam parvitatem veluti punctum respectu eclipticae censeri\PrNote{1}{17}{Quae usque ad finem capitis leguntur, iam edidit et Gallice vertit Reinaud: \textit{La Géographie} \textit{d’Aboulféda traduite par M. Reinaud}, t. I, Introduction générale, Paris 1848, p. CCLXXXIII--CCXC (vers.) et CDLXI-CDLXIV. — Prima pars etiam apud \Name{al-Mas‘ūdī} exstat iisdem verbis (\textit{Prairies} t. I, p. 179–181).}.

Terram habitabilem a sex insulis habitatis, quae in \textit{Oceano occidentali} sunt et \textit{Aeternae}\PrNote{2}{17}{Cod. hic et in fine capitis \AR{الخاليات} « vacuae, desertae » pro \AR{الخالدات}; sed vera lectio quam recepi confirmatur a Platonis « Alchalidec » et ab universo Arabicorum scriptorum consensu.} vocantur, usque ad extremas regiones cultas \textit{Sinarum} posuerunt; et hanc longitudinem duodecim horas efficere. Cognoverunt ergo Solem, cum in extrema \textit{Sinarum} terra \Ln{10}occidat, incipere super primam insularum, quas in \textit{Oceano occidentali} memoravimus, oriri; cum autem in his insulis occidat, super extremas terras \textit{Sinarum} oriri. Hoc spatium esse dimidiam circumferentiam Terrae et locorum habitatorum longitudinem; 13.500 milliaria (\Go{la-A06a}{\textit{a}}) complecti, e milliaribus quibus ad metiendam terram utuntur. — Latitudinem terrae habitatae a linea aequinoctiali in septentriones versus usque ad insulam \textit{Thulem}, quae est in \textit{Britannia}, pervenire invenerunt, quo loco longissimum diem 20 fere horarum esse.\Ln{15}

Dixerunt etiam lineam aequinoctialem Terrae inter ortum et occasum in insula secari, quae, inter \textit{Indos} et \textit{Aethiopes} ab aequatoris austro posita, septentriones a meridie ibi separet; lineam autem a septentrionibus in austrum versus procedentem et aequatorem secantem, medium locum inter insulas illas, quas in \textit{Oceano} esse diximus, et extremam \textit{Sinarum} terram\Ln{20} obtinere; locum abscissionis \textit{fornicem (cupolam) Terrae} appellari (\Go{la-A06b}{\textit{b}}). — Latitudinem a linea aequinoctiali ad insulam \textit{Thulem}, fere 60 graduum esse; sextam partem igitur circumferentiae\Ar{26} terrestris efficere. Si haec sexta pars in dimidiam, quae est longitudinis quantitas, multiplicetur, manifeste cognosci regiones habitatas in parte boreali duodecimam partem Terrae esse\PrNote{3}{17}{Hic desinit \Name{al-Mas‘ūdī}, l. l. — Quae sequuntur de descriptione marium, iisdem verbis sunt apud \Name{Ibn Rosteh}, p. 83–86; perpauca fragmenta apud \Name{Qodāmah}, p. 230 et 231.} (\Go{la-A06c}{\textit{c}}).

\Ln{25}\textit{Indorum} (\Go{la-A06d}{\textit{d}}) maris longitudinem ab occasu ad ortum versus, ab extrema \textit{Aethiopia} ad extremam \textit{Indiam}, 8000 milliariorum complecti statuerunt; latitudinem 2700, quorum 1900 ab \textit{aequatoris insula} in meridiem versus protendi\PrNote{4}{17}{\Name{Ibn Rosteh} et \Name{Qodāmah} « in meridiem versus » non habent. Iidem numeri apud \Name{al--Mas‘ūdī}, \textit{Prairies}, I, 231, \textit{Tanbīh}, p. 51; cfr. quoque \Name{al-Kharaqī}.}. Esse huic mari sinum in \textit{Aethiopia}, usque ad \textit{Barbaros (al-Barbar)} pervenientem, et \textit{Barbaricum} sinum appellatum, qui longitudinem 500 milliariorum habeat, latitudinem directo cursu 100\PrNote{5}{17}{Plato 700; sed \Name{Ibn Rosteh}, \Name{Qodāmah}, \Name{al-Mas‘ūdī}, \textit{Prairies}, I, 231, et \Name{al-Kharaqī} codicis lectionem confirmant.}. Alium sinum, mare \textit{al-Qolzum}\PrNote{6}{17}{Est Arabicus sinus veterum, hodie Mare Rubrum. Al-Qolzum est Clysma Graecorum, cuius ruinae prope Suez exstant; Aylah est \textit{ēlath} Hebraeorum, Aelana Romanorum, hodie al-‘Aqabah.} \Ln{30}vocatum, versus terram \textit{Aylah} exire; longitudinem eius 1400 milliaria complecti, et latitudinem recti itineris, quod \textit{Mare Viride} appelletur (\Go{la-A06e}{\textit{e}}), 200; sed latitudinem loco originis 700.

— Tertium sinum versus terram \textit{al-Baṣrah} pergere, et \textit{sinum Persicum} aut \textit{mare al-Baṣrah} vocari; in longitudinem 1400 milliaria patere, in latitudine loco originis 500, loco recti itineris\Nal{18} 150. — Inter hos duos sinus, \textit{Aylah} scilicet et \textit{Persicum}, qui intervallo 1500 milliariorum separentur, esse terras \textit{al-Ḥiǵāz} et \textit{al-Yemen}. — Quartum denique sinum, 1500 milliaria longum, prope maris terminum\PrNote{1}{18}{Parva unius litterae mutatione, pro \AR{تمامه} Plato legit nomen regionis Arabiae \AR{تهامة} \textit{Tihāmah}, et vertit: « ad extremiorem locum Indorum terrae, in quo est Thiema (!!), discurrit ».} versus extremam \textit{Indorum} terram exire et \textit{Sinum Viridem}\PrNote{2}{18}{Mihi esse videtur \Gr{ἡ Πρασώδης θάλασσα} « Mare [ob colorem] porro similis » \Name{Ptolemaei} (\textit{Geographia}, VII, 2, 1: \Gr{ἥτις ἀπὸ τῆς Μενουθιάδος νήσου} \Gr{διατείνει κατὰ παράλληλον γραμμὴν μέχρι τῶν ἀντικει}- \Gr{μένων τῷ Μεγάλῳ Κόλπῳ}).} appellari — Toto hoc mari, mari scilicet \textit{Indorum Sinarumque}, 1370\PrNote{3}{18}{Idem numerus apud \Name{Ibn Rosteh} 84, et \Name{al-Kharaqī}; male Plato 1360. \Name{Ptolemaeus} (\textit{Geogr.} VII, 4, 11) 1378.} insulas \Ln{5}sive habitatas sive desertas contineri; e quibus insulam \textit{Taprobanam} vel \textit{Sarandīb}, in estremo mari prope \textit{Sinarum} terram positam, et circuitum 3000 milliariorum habentem. \textit{Indiam} hanc insulam ex oriente prospicere; altos montes continere et multos amnes, e quibus rubini atque sapphiri\PrNote{4}{18}{Cfr. \Name{Ptolemaeum}, \textit{Geogr.} VII, 4, 1: \Gr{βή}- \Gr{ρυλλος, ὑάκινθος}.} proveniant. Circa eam 59\PrNote{5}{18}{Ita codex verbis, non litteris; et ita etiam Plato. Sed melius \Name{Iacobus Edessenus}, \Name{Ibn} \Name{Rosteh} et \Name{al-Kharaqī} scribunt 19, qui est numerus insularum a \Name{Ptolemaeo}, \textit{Geogr.} VII, 4, 11–13 memoratarum. Procul dubio in archetypo \AR{يط} 19 erat, quod al-Battānī \AR{نط} 59 legit.} insulas habitatas esse, quae urbibus et pagis abundent.

\textit{Oceani occidentalis}, qui et \textit{Mare Circumdans} vocetur, partem tantum, quae in occasu et \Ln{10}septentrionibus a terra \textit{Aethiopum}\PrNote{6}{18}{Aethiopum (\textit{al-Ḥabash}) terra est Africae tota pars australis.} usque ad \textit{Britanniam} pateat cognosci. Naves hoc mare non sulcare; in eo, \textit{Aethiopum} terram prospicientes, sex illas habitatas insulas reperiri, quae \textit{Beatorum} appellentur. Aliam insulam, \textit{Gadira} vocatam, esse ex adverso \textit{Hispaniae}, prope sinum, qui ab \textit{Oceano} usque ad \textit{Romanorum} mare inter \textit{Hispaniam} et \textit{Tingim} protendatur, \textit{Septa}\PrNote{7}{18}{Nomen multifariam apud Arabes corruptum primus de Goeje restituit ad \Name{Qodāmah} 231.} appelletur, et eo loco quo ab \textit{Oceano} exeat 7 milliariorum latitudinem habeat. \Ln{15}\textit{Oceanum} in parte boreali 12 insulas, \textit{Britanniam} vocatas, circumdare; a quibus cum discesserit quo tendat vel quid contineat ignorari.

\textit{Mare Romanorum et Aegypti} a sinu incipere, qui ab \textit{Oceano occidentali}, prope \textit{Gadira} \Ar{27}insulam ex adverso \textit{Hispaniae}, exeat; ad orientem versus usque \textit{Tyrum} et \textit{Sidonem} procedens, longitudinem 5000 milliariorum habere, latitudinem alio loco 600, alio 700, alio denique 800. \Ln{20}Esse etiam in eo sinum, qui, in septentriones versus prope urbem \textit{Romam} pergens, \textit{Adria} appelletur et 500 milliaria in longitudinem pateat. Alium sinum versus terram \textit{Narbonensem} exire; longitudinem 200\PrNote{8}{18}{Plato 500; sed \Name{Ibn Rosteh} 85, \Name{Qodāmah} 231 et \Name{al-Kharaqī} lectionem codicis confirmant.} milliariorum habere. Toto hoc \textit{Romanorum} mari esse 162\PrNote{9}{18}{Ita etiam \Name{Ibn Rosteh} et \Name{al-Kharaqī}; \Name{Qodāmah} habet 172; Plato 262.} insulas habitatas, quarum 5 magnas; scilicet insulam \textit{Cyrnum} 200 milliaria, \textit{Sardiniam} 300, \textit{Cyprum} 350\PrNote{10}{18}{\Name{Ibn Rosteh}, p. 85, habet 300.}, \textit{Siciliam} 500, et \textit{Cretam} 300 milliaria litoris habentes.

\Ln{25}\textit{Ponticum} mare a \textit{Lādhiqah}\PrNote{11}{18}{Est urbs vel regio Caucasicae provinciae; nomen scribitur \textit{Lādhiqah} \AR{لاذقة}, ut apud \Name{Ibn} \Name{Khordādhbeh} p. 123 (bāb Lādhiqah); \Name{al-Balādhurī}, \textit{Liber expugnationum regionum}, ed. de Goeje, p. 195 (bāb Lādhiqah); \Name{al-Mas‘ūdī}, \textit{Prairies}, I, 260; vel \textit{Lāziqah} \AR{لازقة}, ut apud \Name{Ibn} \Name{Rosteh}, p. 85; \Name{Qodāmah}, p. 231; \Name{al-Mas‘ūdī}, \textit{Tanbīh}, p. 66 et 157; \Name{Yāqūt} I, 222 et 439. Apud \Name{al-Kharaqī} corruptum \AR{لادقيه}.} usque ad \textit{Constantinopolim magnam} pervenire, longitudinem 1060\PrNote{12}{18}{Vera lectio 1300 videtur, ut habent \Name{Iacobus Edessenus}; \Name{Ibn Rosteh} p. 85; \Name{al--Mas‘ūdī}, \textit{Tanbīh}, p. 66; \Name{al-Edrīsī}, \textit{L’Italia} \textit{descritta nel libro di Re Ruggero, testo arabo con} \textit{versione e note di M. Amari e C. Schiaparelli}, Roma 1883, p. 13 vers.; et \Name{al-Kharaqī}. — \Name{Al-Mas‘ūdī}, \textit{Prairies}, I, 260, habet 1100.} milliariorium, latitudinem 300 habens. Effundi in hoc mare \textit{Tanaim} flumen, in \Nal{19}parte boreali respectu \textit{Maeotidis} decurrens, quam, etsi stagnum vocetur, mare magnum esse, 300 milliaria ab ortu ad occasum longum, 100 latum. A \textit{Ponto} prope \textit{Constantinopolim} sinum egredi, amni similem et in mare \textit{Aegypti} defluentem; prope \textit{Constantinopolim}, quam ipse lambiat, 3 milliariorum latitudinem obtinere.

\Ln{5}Mare \textit{Ǵorǵān}, sive mare [\textit{Caucasicae}] \textit{Portae}\PrNote{1}{19}{Est Caspium mare.}, in longitudinem ab occasu ad ortum 800\PrNote{2}{19}{Ita quoque \Name{al-Mas‘ūdī}, \textit{Prairies}, I, 263, \textit{Tanbīh}, p. 60; \Name{al-Kharaqī}; sed \Name{Ibn Rosteh}, p. 86, melius 1800, ut \Name{Iacobus Edessenus}.} milliaria patere, in latitudinem 600; ex adverso terrae \textit{Ǵorǵān} duas insulas continere, quae temporibus actis habitarentur\PrNote{3}{19}{Hic desinit \Name{Ibn Rosteh}.}. — Haec esse loca habitata maris; Deus haec melius scit.

In tres partes Terra dividitur, quarum prima a mare \textit{Viridi}\PrNote{4}{19}{Hoc loco procul dubio Oceanum Atlanticum indicat, ut non raro apud Arabes.}, a septentrionibus, et \Ln{10}a sinu qui e \textit{Ponto} exiens in mare \textit{Magnum}\PrNote{5}{19}{\Name{Reinaud}, p. CCLXXXVIII, notat Orosium nomine Mari Magno Mediterraneum designare.} profluit, nec non a terra quae est inter \textit{Maeotidem} et \textit{Pontum}, [incipit]; termini ab occasu et septentrionibus \textit{Oceanus occidentalis}, ab austro mare \textit{Aegypti et Romanorum}, ab oriente \textit{Tanais} et \textit{Maeotica} palus. Similis est insulae; \textit{Europa} appellatur.

Secunda pars ab austro maris \textit{Aegypti} usque ad \textit{Aethiopum} mare patet; termini sunt ab \Ln{15}occasu mare \textit{Viride}, a septentrionibus mare \textit{Aegypti Romanorumque}, ab oriente urbs \textit{al-‘Arīsh}, ab austro \textit{Aethiopum} mare. \textit{Libya} appellatur.

Tertia pars reliquam terram habitatam complectitur, cuius termini \textit{Tanais}, amnis\PrNote{6}{19}{Est sinus amni similis prope Constantinopolim, de quo parum supra.}, sinus\PrNote{7}{19}{Qui versus Tyrum et Sidonem protenditur; cfr. pag. 18.}, \textit{al-‘Arīsh} et \textit{Aylah} ab occasu; mare \textit{al-Yemen} et \textit{Indorum} a meridie; extrema terra orientalis \textit{Sinarum}, \textit{Sinaeque} ipsi ab oriente. \textit{Asia maior} vocatur.

\Ar{28}\Ln{20}Hae tres partes omnia climata, regiones et loca culta amplectuntur. Quod omnino ignoratur utrum cultum an desertum sit, $\frac{11}{12}$ Terrae efficit; duodecima pars, in qua sunt regiones cultae notae, a linea aequinoctiali incipit, et maria atque deserta etiam continet. Si quis quaerat an in illis undecim partibus plantae, animantes et loca culta habeantur, sciat nos de his rebus tantum ex coniectura disserere posse, quae in analogia nitatur; terra enim a nobis \Ln{25}habitata fines et terminos descriptos non superat, et quid ultra eos sit nemo nobis retulit. Ratio tamen et opinio, analogia nitentes, ad id perveniunt quod intelligentium nemo infitiari potest: cum Sol, Luna et sidera respectu nostrum moveantur, et eorum variis motibus aestas, hiems, plantae, animalia et loca culta omnibus nota gignantur; si Sol et stellae, ut respectu nostrum, super omnes etiam partes reliquas sphaerae terrestris oriuntur, possibile, immo necesse\Ln{30} est, plantas, animalia, maria et montes eo esse ut apud nos.

Unius gradus portio est 65\PrNote{8}{19}{Plato, procul dubio male, 85; sed fortasse in codice ipso 65 error pro 75 est; cfr. adnotationem (\Go{la-A06a}{\textit{a}}) huius capitis. Vox sexaginta \AR{ستين} in scriptura Arabica neglecta potest cum septuaginta \AR{سبعين} confundi.} circiter milliariorum, e milliaribus quae supra memoravimus; bidui iter fere. Deus haec melius scit.

Quod autem urbium longitudines et latitudines, iuxta id quod in \textit{Libro figurae Terrae}\PrNote{9}{19}{Confer quae in secunda parte ad tabulas geographicas adnotavi.} describitur, attinet, [dico:] Urbium locus in longitudine est spatium inter occasum et ortum; longitudinem enim ab insulis habitatis Oceani occidentalis incipere, orientemque versus procedere\Nal{20} faciunt, sicut eclipsium tempora, praesertim Lunae, in aliis regionibus prius quam in aliis evenire reperierunt. Ex iis patuit meridiem urbis meridiem alterius, versus occasum positae, ea temporis quantitate praecedere quae intervallo inter eclipsis tempora in illis urbibus respondet. — Quaedam etiam e viatorum notitiis, modo veritati proximo, deprehenderunt.

\Ln{5}Urbium latitudines ex observatione meridiana Solis singulis locis cognoverunt, distantiam zenithalem Solis ut supra descripsimus deprehendentes; potuerunt igitur urbium longinquitatem ab aequatore, idest spatium inter meridiem et septentriones, scire. Qua re sub omnibus urbibus distantiam ab insulis Aeternis sive longitudinem, et distantiam ab aequatore sive latitudinem, modo veritati proximo notare possibile fuit. Nos idem fecimus, ad fidem descriptionis\Ln{10} quam in noto libro \textit{Figurae Terrae}\PrNote{1}{20}{Plato, fortasse melius, habet: « in libro Figurae Terrae, qui vocatur Geographia ».} invenimus; item media loca provinciarum et regionum, quae 94 sunt, separatim notavimus, ut iam Ptolemaeus\PrNote{2}{20}{Ubi fecerit nescio. In \textit{Almag.} II, 12 (ed. Halma, t. I, p. 148) dicit se tabulas geographicas omisisse, cum in animo haberet eas in peculiari libro edere. In \textit{Geographia} longitudines et latitudines locorum mediorum regionum (\Gr{ἐπαρχίαι}) non invenio.} fecit. [Sed] in hoc libro [Figurae Terrae] errores longitudinum et latitudinum reperiuntur. In sequentibus nostri libri capitibus ea quae in his rebus lectori necessaria sunt iterabimus.
\UnitHead{Caput VII}{07}{\Ar{29}De cognoscenda [amplitudine] ortuum et occasuum hiemalium et aestivorum in horizontibus regionum, per incrementum longissimi diei \Ln{20}vel per altitudinem poli.}{}{Caput VII. De cognoscenda [amplitudine] ortuum et occasuum hiemalium et aestivorum in horizontibus regionum, per incrementum longissimi diei vel per altitudinem poli.}

Dicit [auctor]: Arcus horizontis cuiuslibet regionis, qui inter circulum aequinoctialem et eclipticam cadunt, scilicet azimuth ortus et occasus cuiusvis gradus eclipticae si cognoscere cupis, incrementum longissimi diei gradibus exprime, eius horas in 15° multiplicans; quod exibit\Ln{25} adde dimidiatum 90 gradibus et habebis arcum semidiurnum diei longissimi. Obliquitatem eclipticae, quae est initii Cancri declinatio, de 90° deme; sinus residui est cosinus declinationis Cancri, quem in sinum dimidii arcus diei longissimi multiplica; productum per semidiametrum divide; quod exibit in arcum converte et de 90° deme; residuum est arcus circuli horizontalis inter ortum occasumque initii Cancri et aequatorem intercedens, a septentrionibus \Ln{30}circuli aequinoctialis (\Go{la-A07a}{\textit{a}}).

Eodem modo fac si dimidium arcum diei brevissimi, qui est dies initii Capricorni, adhibere vis; hoc tantum animadvertens, ortum occasumque Capricorni ab austro aequatoris fieri, unde manifestum est azimuth [seu amplitudinem] initii Cancri in plaga boreali esse ut azimuth initii Capricorni in plaga australi. Ortus occasusque qui in plaga boreali fiunt, aestivi \Ln{35}appellantur; qui in australi, hiemales.

Si amplitudinem ortivam et occiduam alterius punti [eclipticae] quam istorum duorum scire vis, declinationem gradus dati de 90° deme, et residui sinum inveni. Deinde sinum arcus semidiurni\PrNote{3}{20}{Codex et Plato: « diurni ».} illius gradus in cosinum ipsius declinationis multiplica; productum per semidiametrum divide; quod exibit in arcum converte et de 90° deme. Remanet azimuth ortus \Ln{40}et occasus illius gradus, quod a septentrionibus aequatoris erit, si declinatio fuerit borealis, ab austro si australis (\Go{la-A07b}{\textit{b}}).

\Nal{21}\Ar{30}Ex latitudine nota loci terrestris si azimuth ortus et occasus cuiuslibet gradus scire vis, latitudinem de 90° minue; residuum est altitudo initii Arietis eo loco. Deinde sinum declinationis gradus dati in semidiametrum multiplica; productum per sinum altitudinis initii Arietis divide; quod exibit in arcum converte, et arcus erit distantia ortus et occasus illius gradus \Ln{5}ab ortu et occasu initii Arietis, in horizontis circulo ab eadem plaga in qua declinatio fuerit. Hoc, Deo volente, azimuth est (\Go{la-A07c}{\textit{c}}).
\UnitHead{Caput VIII}{08}{De cognoscenda altitudine poli per incrementum longissimi diei.}{}{Caput VIII. De cognoscenda altitudine poli per incrementum longissimi diei.}

Dicit [auctor]: Si altitudinem poli borealis aequatoris super horizontem, quae est loci terrestris latitudo, per incrementum diei longissimi super diem medium cognoscere vis, aut \Ln{15}per decrementum diei brevissimi, gradus dimidii augmenti maximi diei, qui est dies initii Cancri, adde 90 gradibus; habebis dimidium arcum diei longissimi. Aut de 90° deme; habebis dimidium arcum diei brevissimi. Horum quemcumque delegeris ad idem pervenies.

Cosinum obliquitatis eclipticae in sinum arcus semidiurni multiplica, et per semidiametrum divide; quod exibit in arcum converte; arcus est longinquitas ascensus initii Cancri a \Ln{20}puncto boreali, quam si de 90° dempseris, habebis distantiam ascensus initii Cancri a puncto ortus aequinoctii, ut in praecedenti capite explanavimus. Deinde sinum dimidii incrementi diei longissimi in sinum distantiae ascensus initii Cancri a puncto boreali multiplica; productum per sinum longinquitatis ascensus initii Cancri ab ascensu initii Arietis divide; quod exibit in semidiametrum multiplica et per sinum dimidii arcus diei longissimi divide; quod exibit in \Ln{25}arcum converte; arcus est altitudo poli illic ubi dies longissimus quantitate data diem medium superat\PrNote{1}{21}{Plato haec addit: « Si autem haec per aliquam stellarum fixarum circa polum positarum, et ipsae sunt, quae in ipsa regione nunquam occultantur, inspicere volueris, ipsius altitudines cum altius et inferius fuerit, quod contingit cum per circulum medii caeli semel supra polum et semel subtus polum transierit accipe, scilicet altitudines, aut eas in unum collige, et collecti dimidium accipe, quodque fuerit, erit altitudo poli in regione illa ». — Sed haec cum titulo capitis minime conveniunt, et iam explicata sunt in VI capite (p. 15).} (\Go{la-A08a}{\textit{a}}).
\UnitHead{Caput IX}{09}{\Ar{31}De cognoscendo incremento diei longissimi per altitudinem poli.}{}{Caput IX. De cognoscendo incremento diei longissimi per altitudinem poli.}

Dicit [auctor]: Si maximi diei incrementum, et diei brevissimi decrementum a die medio, per altitudinem datam poli scire vis, sinum atque cosinum latitudinis loci, nec non sinum \Ln{35}atque cosinum obliquitatis eclipticae deprehende. Postea sinum latitudinis in sinum obliquitatis multiplica; productum per cosinum obliquitatis divide et in semidiametrum multiplica; quod exibit per cosinum latitudinis divide; quod tunc invenies in arcum converte, et arcus erit dimidium incrementum longissimi diei. — Similiter dimidium decrementum diei brevissimi habebis; quod duplicatum simul augmentum diei maximi et decrementum diei brevissimi est.

Quindecim horum graduum horam aequinoctialem efficiunt; gradus igitur inventos hoc \Nal{22}modo in horas converte, quas si 12 horis diei medii addideris, horas longissimi diei habebis; si de 12 dempseris, horas diei brevissimi reperies.

Si augmentum diei in aliis quam his duobus eclipticae gradibus cognoscere vis, pro obliquitate declinationem gradus dati adhibe; habebis differentiam diei in eo gradu, scilicet \Ln{5}diei augmentum si declinatio gradus fuerit borealis, decrementum si australis (\Go{la-A09a}{\textit{a}}).
\UnitHead{Caput X}{10}{\Ln{10}De cognoscenda altitudine per umbram et umbra per altitudinem, sive calculis sive tabula.}{}{Caput X. De cognoscenda altitudine per umbram et umbra per altitudinem, sive calculis sive tabula.}

Dicit [auctor]: Si ex altitudine umbram cognoscere vis, sinum et cosinum altitudinis deprehende, et gnomonem in partes aequales ad libitum tuum divide. Postea cosinum altitudinis\Ar{32}\Ln{15} in partes gnomonis multiplica; quod exibit per sinum altitudinis divide, et habebis quantitatem extensionis umbrae super terram planam, iuxta numerum partium aequalium in quas gnomonem diviseras. — Calculatorum exemplum sequentes, in hoc nostro libro gnomonem in 12 partes divisum posuimus; sed licet eum in plures vel pauciores partes ad libitum dividere, nam umbrae partes nonnisi ad partes gnomonis referuntur. Umbrae longitudo igitur tot et \Ln{20}tot partium esse dicitur, iuxta rationem qua gnomon in tot et tot partes divisus est.

Si altitudinem per hanc umbram extensam scire vis, quadratum umbrae adde quadrato partium gnomonis, scilicet 144 partibus si gnomon in 12 dividitur; radix summae est hypotenusa trianguli umbrae. Deinde partes gnomonis in semidiametrum multiplica; productum, iuxta ea quae statuimus\PrNote{1}{22}{Gnomon $=12^p$, R $=60^p$.}, 720 erit. Hos 720 per hypotenusam trianguli umbrae divide; \Ln{25}quod exibit in arcum converte; arcus est quantitas altitudinis. Quam si aliter supputare vis, umbram in semidiametrum multiplica et per hypotenusam trianguli umbrae divide; quod exibit, in arcum conversum, erit distantia Solis vel alterius [eclipticae] gradus a zenith in circulo altitudinis. Hunc arcum de 90° deme et altitudinem habebis.

Umbra erecta sive stans est extensae contrarium; longissima enim est tempore meridiano,\Ln{30} brevissima oriente Sole. Hanc umbram si ex altitudine scire vis, sinum altitudinis in partes gnomonis multiplica; productum per cosinum altitudinis divide; exibit quantitas umbrae secundum partes in quas gnomon dividitur. — Si ex umbra erecta altitudinem scire cupis, quadratum umbrae quadrato partium gnomonis adde; summae radix est hypotenusa trianguli umbrae. Postea, si vis, gnomonis partes in semidiametrum multiplica et per hypotenusam trianguli\Ln{35} umbrae divide; quod exibit in arcum converte, qui est arcus circuli altitudinis inter gradum Solis et zenith [loci]; eum de 90° deme; residuum est altitudo. Aut, si mavis, umbram in semidiametrum multiplicatam per hypotenusam trianguli umbrae divide; quod exibit in arcum converte; arcus est altitudo quaesita (\Go{la-A10a}{\textit{a}}).

Si ex altitudine umbram extensam per tabulas\PrNote{2}{22}{Tabulae sunt in fol. 179,r.} cognoscere vis, in columna altitudinis\Ln{40} gradum datum quaere, et numeros ei in columna umbrarum respondentes sume; sunt \Ar{33}quantitas umbrae illius altitudinis. Si ex umbra altitudinem scire vis, in columna digitorum umbrae quantitatem datam quaere, et gradus ei in columna altitudinis respondentes accipe. Si cum gradibus altitudinis vel cum digitis umbrae minuta quoque sunt, eadem interpolatione utere quam in capite declinationis [cap. IV] explicavimus: id est, si cum altitudine minuta \Nal{23}exstant, quanta pars e 60 sint inveni, deinde partem proportionalem e differentia inter gradum integrum datum et gradum proxime superiorem sume, et de digitis integris umbrae deme; crescente enim altitudine, umbra decrescit. Residuum est altitudinis datae umbra. — Si cum umbra, cuius altitudinem quaeris, minuta sunt, quanta pars sint ex intervallo inter \Ln{5}umbram in tabula repertam et umbram tuam superiorem vide, atque partem proportionalem e 60 minutis quibus gradus altitudinis ab aliis in tabula distant sume; eam deme de altitudine quae umbrae in tabula repertae, et tua proxime inferiori, respondet. Residuum est altitudo quaesita.

Si umbram erectam sive stantem ex altitudine per tabulas scire vis, interpolatione quam \Ln{10}nuper docuimus inveni umbram complementi altitudinis datae; ea est umbra erecta. Si ex hac umbra altitudinem quaeris, accipe complementum altitudinis quae umbrae tuae in tabula respondet.

In hac tabula umbrae iuxta divisionem duodecimalem gnomonis descriptae sunt; umbris igitur uteris quae gnomoni 12 partes complectenti respondent.
\UnitHead{Caput XI}{11}{\Ln{20}De azimuth altitudinis et umbrae in circulo horizontis quocumque loco et tempore cognoscendo.}{}{Caput XI. De azimuth altitudinis et umbrae in circulo horizontis quocumque loco et tempore cognoscendo.}

Dicit [auctor]: Si azimuth altitudinis et umbrae ad singulos signorum gradus quolibet loco scire vis, ante omnia quaere sinum et cosinum declinationis illius gradus, declinationis \Ar{34}\Ln{25}plagam in Caelo, sinum et cosinum latitudinis loci, nec non sinum et cosinum altitudinis ea diei hora quam delegisti. Postea sinum declinationis illius gradus in semidiametrum multiplica; productum per cosinum latitudinis loci divide; exibit sinus amplitudinis ortivae, cuius plagam [respectu aequatoris], quae est plaga declinationis, deprehende. Quo facto, sinum altitudinis in sinum latitudinis loci multiplica; productum per cosinum latitudinis loci divide; \Ln{30}habebis sinum differentiae horizontis, quae semper est australis. Cum sinus amplitudinis ortivae et sinus differentiae horizontis in una eademque plaga Caeli sint, alterum alteri adde; cum in duabus diversis plagis, minorem de maiore deme; summam aut residuum in semidiametrum multiplica et per cosinum altitudinis divide; quod exibit in arcum converte; arcus est azimuth altitudinis; et umbra tunc in gradu ad quem calculus factus est reperitur. Si \Ln{35}gradus inter ascendens et medium Caelum habetur, azimuth est in circulo horizontis a puncto ascensus initii Arietis [et Librae] versus Caeli plagam [in qua utrique sinus vel eorum longior reperti sunt; at si gradus inter medium Caelum et occidentem exstat, azimuth habetur a puncto in quo occidunt initia Arietis et Librae, versus Caeli plagam]\PrNote{1}{23}{Verba uncis inclusa supplevi e versione Platonis.} quam invenisti (\Go{la-A11a}{\textit{a}}).

Alio modo etiam azimuth cognoscitur, scilicet angulis quibus ad parallaxim inveniendam \Ln{40}utimur; sed hoc infra explicabimus.
\UnitHead{Caput XII}{12}{\Nal{24}De linea meridiana sive azimuth meridiei.}{}{Caput XII. De linea meridiana sive azimuth meridiei.}

Dicit [auctor]: Si azimuth meridiei, scilicet lineam meridianam, quocumque loco et tempore \Ln{5}scire vis, et longitudinem Solis ignoras, te in locum cuius horizon pateat, et cuius superficies plana, aequalis, in neutram partem declinans sit, confer. Ibi circulum cuiusvis diametri describe, et in centro stilum ligneum, tenuem, acuminatum, sine curvaminibus, erige, cuius optima longitudo est quartae partis diametri circuli; postea longinquitatem extremi stili a circumferentia quatuor oppositis locis metire, ut procul dubio scias eum in centro veraciter esse \Ln{10}erectum. Eius umbram ineunte die observa; tunc longa erit nec decrescere cessabit eo usque \Ar{35}quo ad circumferentiam pervenerit et fere in circulum intraverit; in hoc circumferentiae loco punctum nota; erit signum extremitatis umbrae. Deinde umbram exspecta donec meridies transeat et ipsa augeri incipiat usque eo quo ad circumferentiam pervenerit et de ea fere exierit. Super hunc circumferentiae locum alterum signum pone; erit [signum extremitatis umbrae].

\Ln{15}Arcum inter haec duo signa positum, medium divide, et a puncto medietatis lineam rectam per centrum circuli transeuntem usque ad oppositam partem circumferentiae duc, et ad libitum tuum protrahe; quod feceris regulam ponens super punctum medii arcus et super centrum, atque lineam rectam per ea puncta ducens usque ad alteram circumferentiae partem. Haec linea est linea meridiana. Cum igitur umbra stili super eam inciderit, erit tempus meridiei, \Ln{20}sive longa fuerit umbra sive brevis; linea autem est directio ab austro ad septentriones.

Deinde alteram lineam per centrum ad rectos angulos ducens, circulum in quatuor partes aequales divide; haec linea est directio ab ortu ad occasum. Qua re super extremas lineas nota horizontis plagas, scilicet orientem, occidentem, septentriones et meridiem. Tempus quam maxime ad haec observanda aptum, illud est quo Sol ad alterutrum punctum solstitiale \Ln{25}appropinquat, tunc enim inter duas umbrae observationes Sol tardus in declinatione movetur. Manifestum etiam est tempus meridiei, ob festinum Solis transitum [in declinatione], in circulo meridiano praecise non posse determinari, sed tantum tempus meridianum vel tempus ei proximum deprehendi (\Go{la-A12a}{\textit{a}}).
\LFig{\begin{tikzpicture}[x=0.695mm,y=-0.695mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\draw (48.8,39.2) circle[radius=28.9];
\draw (19.9,38.9)--(77.7,39.2) (48.8,10.3)--(48.8,68.1) (28,59.2)--(69.2,59.5) (48.8,39.2)--(28,59.2) (48.8,39.2)--(69.2,59.5);
\node[anchor=center] at (49.2,7.6) {D};\node[anchor=center] at (17,39) {G};\node[anchor=center] at (80.6,39) {H};\node[anchor=center] at (46.4,36.3) {E};\node[anchor=center] at (51.8,56.8) {F};\node[anchor=center] at (25.4,61.8) {B};\node[anchor=center] at (70.8,61.4) {A};\node[anchor=center] at (48.4,71) {C};
\node[anchor=center] at (48.8,3.6) {\normalfont\scriptsize\itshape Meridies};\node[anchor=center] at (47.8,74.8) {\normalfont\scriptsize\itshape Septentriones};\node[anchor=east] at (14.6,39) {\normalfont\scriptsize\itshape Oriens};\node[anchor=west] at (83,39) {\normalfont\scriptsize\itshape Occidens};\node[anchor=south west,rotate=42,inner sep=.6pt] at (49.6,37.6) {\normalfont\scriptsize\itshape stilus};\node[anchor=south,rotate=43.9,inner sep=1pt] at (37.9,49.1) {\normalfont\tiny\itshape umbra crescens};\node[anchor=south,rotate=-44.9,inner sep=1pt] at (59.4,49.3) {\normalfont\tiny\itshape umbra decrescens};
\end{tikzpicture}}

Circuli quem descripsimus haec est, Deo volente, imago:

\Ln{30}Dicit [auctor]: Super centrum E, circulum describe, et eidem puncto E stilum fige; locum extremae umbrae antemeridianae A appella, pomeridianae B; arcum AB in C medium divide, \Ln{35}et lineam usque ad punctum D duc recta CED erit linea meridiana, punctum\Ar{36} D plaga australis, C plaga borealis. Arcum CAD in H medium divide, et per puncta H, E rectam usque \Ln{40}ad G protrahe; erit G plaga orientalis, H occidentalis; et quotiescumque umbra stili super rectam EC inciderit, erit tempus meridiei.

\Nal{25}Si autem Solis locum cognoscis, azimuth cuiuslibet altitudinis quovis diei tempore deprehende, et eo usque quo altitudo altitudinem datam aequaverit, observa; tunc umbrae locum, in media eius latitudine, super circumferentiam puncto signa. Quadrantem circuli, in quem punctum illud inciderit, in 90 gradus divide; et ab eodem puncto, versus partem oppositam \Ln{5}azimuth illius altitudinis procedens, gradus azimuth altitudinis numera; ubi finiverit numerus, ibi erit punctum orientis aut occidentis, prout fuerit altitudinis tempus antemeridianum vel pomeridianum. Ab hoc puncto rectam per centrum transeuntem duc, et alteram ad eam perpendicularem per centrum describens, circulum in quatuor quadrantes divide; in hac recta habebis lineam meridianam, et in antecedenti lineam ortus et occasus. Similiter si circulus \Ln{10}hic, oriente aut occidente Sole, horizontem patentem habuerit, erit punctum ortus aut occasus notum cognitione azimuth ortus vel occasus Solis in circulo horizontis, quem punctis ABCD designavimus.

Lineam inter ortum et occasum, per quam linea a septentrionibus ad austrum deprehenditur, aliter etiam invenire potes, scilicet per cognitionem altitudinis cuius azimuth nullam \Ln{15}ab ortu vel occasu aequinoctii declinationem habet\PrNote{1}{25}{Est altitudo quae in circulo verticali reperitur, per locum horizontis a quo initium Arietis ascendit transeunte. Ea al-Battānī utitur ad sciothericum construendum; vide cap. LVI. — Alii eam appellant altitudinem quae azimuth non habet.}; quae res tantum evenire potest cum Sol in signis borealibus, ab initio Arietis ad finem Virginis, sit. Huius altitudinis cognitionem hoc modo adipisceris: Solis locum in ecliptica et altitudinem meridianam die constituta deprehende; item altitudinis meridianae sinum et cosinum; denique azimuth ortus aut occasus Solis iuxta Solis locum in ecliptica tempore meridiano illius diei. Hoc azimuth semper boreale\Ln{20} est, ut supra diximus\PrNote{2}{25}{Cfr. cap. VII, pag. 20.}. Eius sinum in sinum altitudinis [meridianae] multiplica; productum per sinum azimuth una cum cosinu altitudinis collectum divide; quod exibit in arcum converte; arcus erit altitudo cuius azimuth declinatione caret\PrNote{3}{25}{Demonstratio geometrica parum infra reperitur.}. Hac altitudine cognita, Solem observa donec eius altitudo fiat ut altitudo reperta, et in media umbra stili super circumferentiam\Ar{37} punctum signa, quod erit punctum orientis aut occidentis, iuxta tempus quo altitudinem\Ln{25} metitus eris. Idemque erit aequinoctii ortus aut occasus. In hoc puncto, duabus rectis se in centro circuli ad angulos rectos secantibus, circulum in quatuor quadrantes divide, qui horizontis plagas indicabunt.

Rei exemplum e IV climate praebeamus, ubi altitudo poli 36° 22′, et Sol in initio Cancri sit; erit tunc altitudo meridiana Solis 77° 13′, altitudo autem tempore mediae noctis 30° 3′ \Ln{30}ab horizonte boreali, cum notum sit eam ut altitudinem gradus super Terram sibi oppositi in linea medii Caeli esse, quae est 30° 3′. Hoc aliter etiam deprehendimus: altitudinem initii Arietis in climate memorato duplicando, et de duplo altitudinem meridianam initii Cancri demendo. Manifestum est altitudinem meridianam initii Arietis in eo climate 53° 38′ esse; de cuius duplo 107° 16′ si 77° 13′ demantur, remanet eius altitudo in medio Caelo sub Terra \Ln{35}30° 3′. Et azimuth initii Cancri, cum in hoc climate oritur, videbimus in septentriones versus 30° 0′\PrNote{4}{25}{Plato ut recepi; codex 30° 3′. Cfr. finem capitis.} ab ortu Arietis esse.

Quae cum ita sint, circulum medii Caeli ABK, cuius centrum E, describamus; sit diametrus BK dimidia pars horizontis, et punctum A zenith. Punctum A cum E iungamus; arcus BA erit quadrans circuli inter zenith et horizontem, punctum E locus ascensus initii Arietis,\Ln{40} C locus ascensus initii Cancri, nam est EB dimidia pars australis horizontis, EK dimidia\Nal{26} pars borealis, et EA linea quadrantis circuli qui per zenith loci et punctum ascensionis initii Arietis transit. Punctum initii Cancri in circulo meridiano littera F signemus; arcus BF erit altitudo meridiana Solis, et arcus FA distantia zenithalis Solis, idest altitudinis complementum. Super altitudinem Solis tempore mediae noctis punctum H notemus; arcus HK erit \Ln{5}arcus altitudinis mediae noctis sub Terra. Rectam HF transeuntem per punctum C, cum quo initium Cancri ascendit, ducamus; punctum M, lineis HF et EA commune, est locus quo Sol, cum ad eum pervenerit, super azimuth E erit, a quo initium Arietis ascendit; Sol tunc ab azimuth ascensus aequinoctii non declinabit, nam linea a zenith loci ducta per locum M Solis et per punctum E horizontis transit.
\LFig{\begin{tikzpicture}[x=0.600mm,y=-0.600mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\draw (49.8,51.7) circle[radius=42.7];
\draw (49.8,9)--(49.8,94.4) (7.1,51.6)--(92.5,51.3) (26.9,16.2)--(86.3,73.8) (9,38.4)--(49.8,38.4) (9.3,38.4)--(9.3,51.6) (26.9,16.2)--(26.9,51.6);
\node[anchor=center] at (49.8,5.6) {A};\node[anchor=center] at (27.8,12) {F};\node[anchor=center] at (6.6,37.4) {D};\node[anchor=center] at (53.6,36.9) {M};\node[anchor=center] at (4.2,50.6) {B};\node[anchor=center] at (12.6,48.8) {L};\node[anchor=center] at (30.2,48.6) {G};\node[anchor=center] at (46.6,55) {E};\node[anchor=center] at (60.6,54.8) {C};\node[anchor=center] at (96.4,50.8) {K};\node[anchor=center] at (89.4,74.6) {H};
\end{tikzpicture}}

\Ar{38}\Ln{10}Manifestum est in hac figura lineam [E]C esse lineam azimuth ortus initii Cancri, scilicet sinum azimuth. A puncto F lineam FG perpendicularem ad EB et lineae EA parallelam ducamus; erit ipsa sinus altitudinis meridianae, quapropter remanebit GE sinus arcus FA, qui est complementum altitudinis.

Nunc quid sit linea EM, quae est sinus \Ln{15}altitudinis cuius azimuth declinatione caret, scire volumus. Linea EM est aequalis lineae perpendiculari DL, quam patet sinum esse arcus BD, scilicet altitudinis quaesitae; circulus enim ABK per zenith loci et punctum initii \Ln{20}Cancri transit. Cum triangulum rectangulum FGC latera nota habeat, et simile sit parvo triangulo MEC, — nam angulus MEC aequalis est FGE, angulus CME aequalis GFC, angulus denique GCF ambobus triangulis est communis,\Ln{25} — ratio lineae FG ad GC est sicut ME ad EC, et ratio EC ad CG ut EM ad GF atque ut CM ad CF\PrNote{1}{26}{Quae sequuntur usque ad « EM ad GF » desunt apud Platonem.}. Si de linea GF ratio CM ad CF\PrNote{2}{26}{Codex: « GC ad CM ».} dematur, remanet ratio EM ad GF; similiter de GF quantitas CE lineae CG sumatur, proveniet ratio EM ad GF (\Go{la-A12b}{\textit{b}}).

\Ln{30}Numeris haec ita indicamus: Lineam EC, quam $30^p$ esse patuit, in lineam GF, quae $58^p\thinspace31'$ complectitur et sinus est arcus BF, multiplica; exibunt $1755^p\thinspace30'$\PrNote{3}{26}{Partes in codice 1750.}. Linea GE, quae est cosinus altitudinis, $13^p\thinspace17'$ complectitur\PrNote{4}{26}{Plato addit: « eo quod est chorda arcus FA ».
\LCenter{(5) $\text{EM}=\frac{30^p\times58^p31'}{43^p17'}=\frac{1755^p30'}{43^p17'}=\frac{105330'}{2597'}$}
\LDisp{}{$=40^p33'29''.$}}; quamobrem summa linearum EC et EG, scilicet tota GC, $43^p\thinspace17'$ continet. Si igitur illos [$1755^p\thinspace30'$] per lineam GC diviserimus, exibunt $40^p\thinspace33'$ (5), quae est quantitas lineae EM quaesitae, lineae DL aequalis; arcus igitur \Ln{35}DB, qui est altitudo cuius azimuth declinatione caret, 42° 32′ complectitur. Quod, Deo volente, inveniendum erat.
\UnitHead{Caput XIII}{13}{\Nal{27}\Ar{39}De cognoscendis ascensionibus signorum quocumque loco per calculum et per tabulas; nec non de aliis operationibus quae per eas fiunt.}{}{Caput XIII. De cognoscendis ascensionibus signorum quocumque loco per calculum et per tabulas; nec non de aliis operationibus quae per eas fiunt.}

\Ln{5}Dicit [auctor]: Signorum ascensiones in circulo aequinoctiali iam supra memoravimus [cap. V]; illic signa per medium Caelum et per horizontem transeunt eadem temporum aequinoctialium quantitate, qua per medium Caelum omnibus locis Terrae pariter transeunt. Sed in locis a circulo aequinoctiali versus septentriones declivibus, ascensiones in variis horizontibus inter se differunt; nam in locis latitudine praeditis, scilicet ab aequatore declinantibus, \Ln{10}ascensiones signorum variant, et maiores aut minores ascensionibus in medio Caelo, idest in sphaera recta, fiunt. Si igitur aliquo loco signum maxima sua ascensione recta ascendit, nadir illius signi eodem loco minima ascensione recta ascendit; ita ut quocumque loco occasus signi fiat eadem quantitate qua eius nadir oritur.

Si arcum circuli aequinoctialis, cum datis eclipticae gradibus aliquo loco ascendentem, \Ln{15}scire vis, ascensiones rectas eclipticae ab initio Arietis ad gradum datum sume, earumque sinum in sinum dimidii incrementi longissimi diei eo loco multiplica; productum per semidiametrum divide, et quod exibit in arcum converte; arcus est argumentum diversitatis diei in quadrante, ab initio Arietis ad datum gradum. Hoc aliter etiam cognoscere potes: sinum latitudinis loci in sinum declinationis gradus multiplica; productum per cosinum latitudinis \Ln{20}loci divide, postea in semidiametrum multiplica et per cosinum declinationis gradus divide; quod exibit in arcum converte: arcus est diversitas diei in quadrante circuli (\Go{la-A13a}{\textit{a}}). — Hoc argumentum de temporibus rectarum ascensionum ab initio Arietis ad gradum datum deme, si declinatio gradus est borealis; vel temporibus illis adde, si declinatio est australis. Exibunt \Ar{40}ascensiones ab initio Arietis ad gradum datum, eo Terrae loco. — Scias autem ascensiones \Ln{25}Piscium ut Arietis esse, Virginis ut Librae, Aquarii ut Tauri, Capricorni ut Geminorum, Sagittarii ut Cancri, Leonis ut Scorpii; qua re ad ascensiones omnes cognoscendas, sufficit eas deprehendere quae sunt gradibus inter initium Arietis et initium Cancri, scilicet ab 1° ad 90°.

Si ascensiones graduum singulorum aut collectorum in tabula describere cupis, portionem diversitatis diei unius gradus, duorum, trium, quatuor et ceterorum usque ad 90° deprehende,\Ln{30} ita ut diversitatem totius quadrantis cognoscas; quo facto ascensiones rectas primi gradus Arietis sume et duobus locis scribe; deinde portionem [e diversitate] gradus de altero loco deme et alteri loco adde; numerus deminutus indicat ascensiones primi gradus Arietis, auctus ascensiones primi gradus Librae. Eum adde 180 gradibus, et habebis ascensiones ab initio Arietis ad initium Librae; aut de 180°\PrNote{1}{27}{Codex 360°.} deme, et habebis ascensiones ab initio Arietis ad \Ln{35}29° Virginis. Similiter ascensiones gradus Arietis de 360° deme; remanebunt ascensiones ab Arietis initio ad 29°\PrNote{2}{27}{Plato 59.} Piscium. Idem fac cum portione [diversitatis] duorum graduum, trium, quatuor et ceterorum usque ad 90°, ita ut, Deo volente, totum circulum dato graduum intervallo dividas.

Nos ascensiones signorum in urbe ar-Raqqah cum intervallo unius gradus descripsimus; \Ln{40}in reliquis climatibus ad decades graduum, ob parvam differentiam quae inter ascensiones eo intervallo descriptas habetur. In ascensionum tabulis, incrementa diei cum intervallo quartae \Nal{28}partis unius horae aequinoctialis posuimus, ut ascensiones quae nobis opus sunt melius et verius cognoscantur quam ex ascensionibus cum intervallo dimidiae horae descriptis\PrNote{1}{28}{Tabulae sunt in fol. 181,v. et seqq.}.

Si in tabulis ascensiones cuiuslibet gradus reperire vis, gradum illum in columna numerorum singulorum in tabula ascensionum dati climatis quaere, aut in tabula ascensionum rectarum;\Ln{5} quod ei respondet in columna temporum ascensionalium, indicat ascensiones ab initio Arietis ad gradum datum, si ascensiones climatis adhibuisti, aut ascensiones ab initio Capricorni ad eum gradum, si ascensionibus rectis usus es\PrNote{2}{28}{Ascensionum rectarum initium in primo puncto Capricorni auctor ponit; cfr. cap. V, pag. 14.}. Si una cum gradibus etiam minuta habes, quanta pars e 60 sint, si numeri cum intervallo unius gradus sunt descripti, vide; \Ar{41}partem proportionalem e differentia inter ascensiones illas et ascensiones in tabula proxime \Ln{10}superiores sume, et ascensionibus gradus integrorum adde. Si gradus autem per decades distributi sunt, quanta pars unius decadis sint gradus minutaque redundantia vide; partem proportionalem e differentia inter ascensiones decadum datarum et decadis statim superioris sume, atque ascensionibus decadum integrarum adde.

Si ab ascensionibus cupis gradus signorum cognoscere, — idque appellatur ascensionum \Ln{15}arcuatio et conversio ad gradus aequalitatis\PrNote{3}{28}{Si circulus declinationis eclipticam et aequatorem secat, gradus eclipticae ab aequinoctio ad circulum appellantur \textit{gradus aequalitatis} respectu arcus aequinoctialis inter initium Arietis et circulum declinationis, scilicet respectu ascensionis rectae. Vide \Name{al-Ǵaghmīnī}, p. 238; \Name{Aboul Hhassan}, cap. XXXII, p. 218. In Tabulis Alphonsinis vocantur \textit{gradus aequales}.}, qui sunt ipsi gradus signorum, — in tabula ascensionum rectarum aut obliquarum tempora ascensionalia data, vel tempora iis quam maxime proxima sed minora quaere, et gradus iis in columna numerorum respondentes sume. Postea tempora in tabula reperta de temporibus datis deme; residuum in 60 minuta multiplica, si numeri graduum cum intervallo unius gradus sunt descripti, aut in 600 minuta, si \Ln{20}numeri sunt ad decades; productum per differentiam inter ascensiones inventas et ascensiones in tabula eas statim sequentes divide; gradus et minuta quae exibunt gradibus iam inventis adde; et iuxta id per quod operatus eris habebis tunc quantitatem illius signi ascendentem aut culminantem. — Vel, si mavis, residuum inventum vide quanta pars ex differentia ascensionum sit; partem proportionalem ex intervallo numerorum sume, atque gradibus iam \Ln{25}repertis adde.

Si per tabulas scire vis arcum diurnum et nocturnum, scilicet quantitatem circuli aequinoctialis ab ortu ad occasum Solis vel ab occasu ad crastinum ortum ascendentem, die data gradum Solis inveni; tempora ascensionum ei respondentia sume in climate, quod latitudini tuae urbis aequale vel saltem quam maxime vicinum est; ea tempora de ascensionibus illius \Ln{30}climatis, gradui respondentibus qui gradui Solis oppositus est, deme; residuum est arcus diurnus. Si ascensiones gradus Solis maiores sunt ascensionibus gradus oppositi, 360° adde ascensionibus\Ar{42} nadir, et de summa ascensiones Solis deme; residuum erit arcus diurnus. Arcum nocturnum habebis de 360° arcum diurnum demendo.

Si aliter arcum diurnum cognoscere vis, tempora ascensionum obliquarum et ascensionum \Ln{35}rectarum gradus Solis accipe, postquam de iis 90 gradus detracti sunt, ut ab Arietis initio incipiant; differentiam inter ea inveni, quam, si tempora ascensionalia climatis maiora [ascensionibus rectis] sunt, de 90° deme, at si minora, 90 gradibus adde. Exibit arcus semidiurnus, qui duplicatus arcum diurnum efficit. Hanc differentiam ascensionalem scias portionem esse diversitatis diei quae ad gradum Solis pertinet; eam, si gradus Solis in signis borealibus est, \Nal{29}adde 90 gradibus; si in signis australibus, de 90° deme; exibit arcus semidiurnus, scilicet pars circuli aequinoctialis ab ortu ad culminationem Solis tempore meridiano. Eius duplum est arcus diurnus. Si numerum horarum aequinoctialium diei vel noctis scire vis, arcum diurnum vel arcum \Ln{5}nocturnum per 15 divide; exibunt horae arcus delecti. Quibus de 24 detractis, remanent horae alterius arcus. Si tempora horarum temporalium diei vel noctis scire cupis, quae semper 12 sunt et horae obliquae etiam appellantur, arcum diurnum vel nocturnum per 12 divide; exeunt tempora horarum. Si tempora horaria alterius arcus de 30° demis, invenis alterius tempora horaria;\Ln{10} nam haec 30 sunt tempora duarum horarum aequinoctialium, et quod e temporibus unius horae noctis vel diei deficit, alteri additur. Si tempora horaria aliter scire cupis, accipe sextam partem residui diversitatis diei, quod iam in hoc capite memoravimus; si Sol vel gradus datus in hemisphaerio boreali est, 15° adde sextae parti illi; si in hemisphaerio australi, eam partem de 15° deme. Exibunt tempora horaria\Ln{15} diei. \Ar{43}Si per tabulam tempora horarum diei scire vis, in tabulam ascensionum climatis tuae urbis, in columnam numerorum singulorum intra cum gradu Solis vel eclipticae, et horarum tempora ei respondentia in tabula illius signi in quo datus gradus habetur, sume; haec sunt tempora horaria diei. — Si tempora horaria noctis cupis, tempora quae nadir gradus Solis respondent \Ln{20}in tabula eodem modo sume, et habebis tempora horaria noctis. — Alia etiam ab aliis deprehendi possunt, nam alia e 30° detracta, alia efficiunt. Si a temporibus horariis arcum diurnum aut nocturnum discere vis, tempora illius quem vis in 6\PrNote{1}{29}{Plato: 60.} multiplica; habebis arcum semidiurnum aut seminocturnum, iuxta id per quod supputaveris. Arcum inventum duplicans, arcum totum diei aut noctis habebis. Si gradus\PrNote{2}{29}{Parva Arabicarum litterarum mutatione, pro \AR{اجزا} Plato legit \AR{احد} « unum ». Ambae lectiones bonae sunt.} \Ln{25}temporum in 12 multiplicas, exit arcus diurnus aut nocturnus gradus dati. Si horas aequinoctiales in temporales convertere vis, horas aequinoctiales in 15 multiplica et per tempora horaria diei aut noctis divide; exibunt horae temporales diei vel noctis, prout fuerint illae aequinoctiales diurnae aut nocturnae. Si vis horas temporales in aequinoctiales convertere, horas diurnas in tempora horaria diei, nocturnas in tempora horaria noctis multiplica;\Ln{30} productum per 15 divide; provenient horae aequinoctiales una cum fractionibus, si, Deo volente, fractiones remanserint.
\UnitHead{Caput XIV}{14}{De cognoscenda per observationes latitudine locorum terrestrium}{}{Caput XIV. De cognoscenda per observationes latitudine locorum terrestrium}

\noindent Dicit [auctor]: Si cuiuslibet loci latitudinem, quae idem est ac eius longinquitas ab aequatore vel etiam altitudo poli borealis eo loco, scire vis, altitudinem meridianam Solis, idest eo \Ln{40}tempore quo Sol per lineam meridianam transit, quadrante vel cognitione umbrae inveni, et declinationem gradus Solis eodem tempore deprehende, quam, si borealis est, de altitudine demes, \Ar{44}at si australis altitudini addes; exibit altitudo initii Arietis vel initii Librae eo loco. Eam de \Nal{30}90° deme, et habebis latitudinem loci (\Go{la-A14a}{\textit{a}}). — Latitudo loci quae e tabula latitudinum urbium\PrNote{1}{30}{Vide tabulas in fol. 172,v.–175,v.} deprehenditur, veritati tantum est propinqua, nec ita certa ut latitudo observationibus cognita\PrNote{2}{30}{Plato addit: « Est iterum alius modus id addiscendi per stellas scilicet fixas, quod veritati fere appropinquat, si Deus voluerit ». Sed forte est interpolatio.}.
\UnitHead{Caput XV}{15}{\Ln{5}De cognoscenda altitudine meridiana Solis quacumque die.}{}{Caput XV. De cognoscenda altitudine meridiana Solis quacumque die.}

Dicit [auctor]: Si qualibet die altitudinem meridianam Solis cognoscere vis, declinationem \Ln{10}gradus Solis, cum borealis sit, de latitudine loci deme, aut, si australis, latitudini adde; quod exibit de 90° detrahe, et residuum erit altitudo Solis tempore meridiano. Si autem declinatio maior est latitudine loci, Solem a septentrionibus zenith loci esse scias; qua re declinationem deme de latitudine 90 gradibus aucta; habebis altitudinem super horizontem borealem.

Aliter etiam altitudinem meridianam Solis cognoscere potes. Latitudinem loci de 90° deme \Ln{15}ut altitudinem initii Arietis habeas; postea declinationem, si borealis est, altitudini illi adde, vel, si australis, de ea deme; exibit altitudo meridiana Solis. Quae, si 90° superaverit de 180° dematur; residuum erit altitudo super horizontem borealem (\Go{la-A15a}{\textit{a}}).
\UnitHead{Caput XVI}{16}{De cognoscendis horis diei transactis per observationem Solis, et de inveniendo ascendente.}{}{Caput XVI. De cognoscendis horis diei transactis per observationem Solis, et de inveniendo ascendente.}

\Ln{25}Dicit [auctor]: Si dimetiendo Sole horas praeteritas diei scire cupis, Solis altitudinem meridianam\Ar{45} et arcum semidiurnum ea die cognosce; sinum versum huius arcus, ut in capite de chordis [cap. III] explicavimus, inveni; denique vel quadrante vel umbra altitudinem Solis metire. Sinum altitudinis Solis eo tempore in sinum versum arcus semidiurni multiplica, et quod exierit per sinum altitudinis meridianae divide: quod ex divisione prodibit, a sinu verso arcus \Ln{30}semidiurni deme; residui autem arcum versum, iuxta ea quae de sinibus versis arcuandis [cap. III] diximus, inveni. Si observatio horis antemeridianis facta est, hunc arcum versum de arcu semidiurno deme; si horis pomeridianis, arcui semidiurno adde; exibit arcus revolutionis sphaerae ab ortu Solis ad tempus observationis (\Go{la-A16a}{\textit{a}}). Quem si per tempora horaria diei, a gradu Solis cognoscenda, diviseris, habebis horas temporales diei praeteritas; si vero per 15° \Ln{35}diviseris, habebis horas aequinoctiales.

Si ascendens per id quod spherae [ab initio diei] revolutum est scire vis, arcum revolutionis adde temporibus ascensionum quae gradui Solis in eo climate respondent; ex hac summa, eo modo quem in anteriore libri parte [cap. XIII] docuimus, ascendens cognosces.

Si vis\PrNote{3}{30}{Scilicet horas temporales cognoscere.} potes arcum versum [supra] inventum, scilicet distantiam Solis a linea medii \Ln{40}Caeli, per tempora horaria diei dividere; quod exibit, de sex horis deme, si observatio ante meridiem fuerit, vel sex horis adde, si post meridiem; exibunt horae temporales transactae, quas in horas aequinoctiales convertere poteris.

\Nal{31}Si ascendens ex eo arcu verso cognoscere vis, arcum detrahe de ascensionibus rectis gradus Solis, si observatio ante meridiem fuit; vel ascensionibus adde, si post meridiem. Ex eo quod exierit ascendens et medium Caelum cognosces, ascensiones climatis et sphaerae rectae arcuando atque gradus signorum iis respondentes inveniendo, ut docuimus in capite de cognitione\Ln{5} graduum signorum per tempora ascensionum [cap. XIII].
\UnitHead{Caput XVII}{17}{\Ar{46}\Ln{10}De cognitione altitudinis per horas.}{}{Caput XVII. De cognitione altitudinis per horas.}

Dicit [auctor]: Si ex horis diei transactis altitudinem cognoscere vis, horas ab ortu Solis ad tempus datum, si aequinoctiales sunt, in 15° multiplica; si autem temporales in tempora horaria illius diei. Quod exibit, si minus arcu semidiurno erit, de arcu deme; at si maius, \Ln{15}de eo arcum detrahe. Habebis distantiam Solis a medio Caelo, cuius sinum versum de sinu verso arcus semidiurni deme; residuum multiplica in sinum altitudinis meridianae Solis ea die; productum per sinum versum arcus semidiurni divide, et quod exibit in arcum converte, sicut de inveniendis arcubus sinuum tibi praecepi [cap. III]; arcus est quantitas altitudinis ab horizonte hora data. Si hora antemeridiana fuerit, altitudo in plaga orientali erit; si pomeridiana,\Ln{20} in occidentali (\Go{la-A17a}{\textit{a}}).
\UnitHead{Caput XVIII}{18}{De stellarum declinatione et de gradibus signorum \Ln{25}qui cum iis culminant.}{}{Caput XVIII. De stellarum declinatione et de gradibus signorum qui cum iis culminant.}

Dicit [auctor]: Stellarum declinationem et signorum gradus tempore culminationis, ex earum locis in longitudine et latitudine sic deprehendere potes. Stellae omnes quae in ecliptica sunt, idest latitudine carent, moventur ut Sol in sua declinatione, sive distantia a circulo aequinoctiali,\Ar{47}\Ln{30} movetur. Stellae autem ab alterutra parte Caeli latitudine praeditae, declinationem habent minorem sua latitudine et declinatione gradus in quo ipsae sunt\PrNote{1}{31}{I. e. gradus eclipticae, qui eandem longitudinem ac stella habet.}, si ambae iungantur vel altera de altera, prout necesse fuerit, dematur (\Go{la-A18a}{\textit{a}}). Nam stellae latitudo in arcu per polos eclipticae et locum stellae transeunte numeratur, declinatio contra in arcu qui per polos aequatoris et locum stellae transit. Qua re stella latitudine praedita debet cum alio [eclipticae] \Ln{35}gradu quam eo in quo est culminare, nisi in suo itinere cum puncto initii Cancri vel Capricorni conveniat; tunc declinatio et latitudo in eodem arcu reperiuntur et aequales sunt, quapropter stella culminat cum eo horum punctorum in quo est. — Stellae latitudine praeditae atque inter initium Cancri et finem Sagittarii positae, si a septentrionibus eclipticae sunt, post culminationem gradus in quo sunt culminant; si vero australes ante hunc gradum. Stellae\Ln{40} boreales, ab initio Capricorni ad finem Geminorum, ante gradum in quo sunt culminant; australes post eum.

Si declinationem stellae latitudine praeditae et gradum eclipticae cum quo ea culminat scire vis, stellae latitudinem et plagam Caeli, nec non latitudinem gradus aequatoris sub eadem\Nal{32} longitudine positi\PrNote{1}{32}{Textus, ut Plato, habet: « declinationem gradus in quo stella est ». Sed procul dubio intelligitur \textit{declinatio secunda} Arabum, quam al-Battānī semper \textit{mayl} \AR{ميل} « declinationem » appellat ut declinationem primam.} deprehende. Si ambae latitudines ab eadem parte Caeli sunt, eas in unum collige; si a duabus diversis partibus, minorem de maiore deme; summa vel residuum est latitudo aequata, cuius plagam in Caelo deprehende. Aequatae latitudinis sinum multiplica in cosinum obliquitatis eclipticae; productum per cosinum latitudinis gradus aequatoris \Ln{5}divide; quod exibit in arcum converte; arcus est declinatio stellae ab eadem parte a qua est latitudo aequata\PrNote{2}{32}{Plato addit: « de hinc elongationem ab aequinoctiali circulo de 90 minue, et residui chordam addisce, et ipsa est chorda perfectionis elongationis stellae aequidiei circulo » (i. e. $\cos\delta$).} (\Go{la-A18b}{\textit{b}}).

Deinde longinquitatem gradus stellae ab initio Cancri aut Capricorni, prout gradus fuerit alterutri ante vel retro vicinior, hoc modo cognosce: tempora ascensionum rectarum gradui in quo stella est respondentia sume, et, si minora quam 90° fuerint, retine; at si maiora \Ar{48}\Ln{10}quam 270°, de 360° deme; exibit stellae longinquitas ab initio Capricorni. Si autem inter 90° et 180° fuerint, de 180° deme; si inter 180° et 270°, ab iis 180° detrahe; habebis distantiam gradus [stellae] ab initio Cancri.

Postea sinum latitudinis stellae in sinum obliquitatis eclipticae multiplica; productum per cosinum declinationis stellae divide, et quod exibit in sinum repertae distantiae gradus sideris \Ln{15}ab initio Cancri vel Capricorni in sphaera recta multiplica; productum per [cosinum declinationis eius eclipticae gradus quem stella occupat]\PrNote{3}{32}{Pro his, cod. et Plato habent: « semidiametrum ». Cfr. quoque adnotationem ad textum Arabicum.} divide; quod exibit in arcum converte; arcus est differentia transitus stellae per medium Caelum (\Go{la-A18c}{\textit{c}}). Si stella inter initium Cancri et finem Sagittarii posita atque latitudine boreali praedita est, differentiam eius transitus per medium Caelum adde temporibus ascensionum rectarum quae gradui in quo stella reperitur respondent;\Ln{20} si autem stella est australis, differentiam transitus de iis temporibus deme. Cum vero sidus inter initium Capricorni et finem Geminorum sit, atque boreale, differentiam transitus de iis temporibus deme; cum australe, differentiam temporibus adde. Gradus signorum ei quod exibit respondentes in ascensionibus rectis sume, et, Deo volente, gradum eclipticae qui cum stella culminat habebis.
\UnitHead{Caput XIX}{19}{De modo cognoscendi arcum diurnum cuiuscumque stellae et tempora horaria quolibet loco.}{}{Caput XIX. De modo cognoscendi arcum diurnum cuiuscumque stellae et tempora horaria quolibet loco.}

Dicit [auctor]: Si arcum diurnum alicuius stellae cognoscere vis, qui est mora sideris super Terram ab eius ortu ad occasum, scilicet pars circuli aequinoctialis ab ortu ad occasum \Ar{49}stellae ascendens, sinum latitudinis tui loci in sinum declinationis stellae multiplica; productum per cosinum latitudinis loci divide et quod exibit in semidiametrum multiplica; productum per \Ln{35}cosinum declinationis stellae divide; quod exibit in arcum converte; arcus erit differentia quadrantis circuli stellae. Si declinatio sideris borealis est, differentiam quadrantis eius circuli 90 gradibus adde; si australis, differentiam quadrantis de 90° deme; exibit arcus stellae semidiurnus, cuius sexta pars erunt eius tempora horaria super Terram (\Go{la-A19a}{\textit{a}}). Arcu semidiurno duplicando, habebis arcum diurnum stellae super Terram, quem de 360° deme ut arcum nocturnum\Ln{40} sub Terra invenias. Similiter si tempora horaria diurna de 30° demis, remanent tempora \Nal{33}horaria nocturna stellae, quae sub Terra sunt. Stellarum latitudine carentium arcus diurnus idem est ac arcus diurnus illius gradus [eclipticae] quem ipsae tenent; earum enim cursus ambitum Solis aequat.
\UnitHead{Caput XX}{20}{\Ln{5}De gradibus eclipticae cum quibus stellae singulis Terrae locis oriuntur vel occidunt.}{}{Caput XX. De gradibus eclipticae cum quibus stellae singulis Terrae locis oriuntur vel occidunt.}

\Ln{10}Dicit [auctor]: Si gradum eclipticae cum quo stella oritur vel occidit scire vis, differentiam inter arcum semidiurnum stellae et arcum semidiurnum gradus cum quo sidus culminat deprehende; ea enim est semidifferentia duorum dierum\PrNote{1}{33}{Codex: « diei ».}. Si arcus semidiurnus stellae arcum gradus cum ea culminantis superat, semidifferentiam duorum dierum de temporibus ascensionum deme, quae gradui cum stella in dato climate culminanti respondent; si autem arcus \Ln{15}stellae minor est, semidifferentiam duorum dierum temporibus ascensionum adde. Exibunt tempora ascensionalia gradus cum quo stella eo Terrae loco oritur; et gradus eclipticae iis temporibus in ascensionibus climatis respondens, erit gradus cum quo eo loco stella oritur, ex eo zodiaci signo in quod numerus temporum inciderit.

\Ar{50}Ut gradum cum quo stella occidit cognoscas, sume tempora respondentia nadir gradus \Ln{20}cum stella in eo climate culminantis; deinde, si arcus semidiurnus sideris maior est arcu semidiurno gradus culminantis, semidifferentiam duorum dierum temporibus illis adde; si minor, semidifferentiam duorum dierum de temporibus deme. Exibunt tempora ascensionalia nadir gradus cum quo stella occidit; et gradus signorum iis respondens in ascensionibus climatis, erit gradus gradui cum quo stella occidit oppositus. Eius nadir sume, nam est gradus eclipticae qui, \Ln{25}occidente stella, etiam occidit. Manifestum est culminationem sideris latitudine carentis [a culminatione eius longitudinis gradus] non differre, stellamque cum eodem gradu eclipticae in quo fuerit occidere et oriri. — Si autem totum arcum diurnum stellae addis temporibus ascensionum gradus cum quo ipsa in climate ascendit, habes ascensiones nadir gradus cum quo stella occidit; et quod iis respondet e circulo signorum, una cum nadir illius gradus occidit.

\Ln{30}Aliter etiam gradum cum stella orientem vel occidentem cognosces: temporibus ascensionum gradus cum stella in sphaera recta culminantis adde stellae arcum semidiurnum, aut arcum de iis deme. Quod ex additione provenerit, erunt ascensiones nadir gradus cum stella occidentis; quod e subductione, ascensiones gradus qui cum stella in climate ascendit. Eo modo igitur quem ostendimus, gradus signorum eis respondentes sume (\Go{la-A20a}{\textit{a}}).
\UnitHead{Caput XXI}{21}{De cognitione horarum noctis praeteritarum per quamlibet stellam, \Ln{40}et de cognitione ascendentis.}{}{Caput XXI. De cognitione horarum noctis praeteritarum per quamlibet stellam, et de cognitione ascendentis.}

Si per quamlibet stellam quot horae noctis praeterierint scire vis, gradum qui cum stella culminat, stellae arcum semidiurnum, gradum cum ea ascendentem, ut antea docuimus cognosce. Quo facto, altitudinem stellae in medio Caelo hoc modo inveni: Declinationem sideris \Nal{34}\Ar{51}deprehende, et, si borealis est, altitudini initii Arietis eo Terrae loco adde; si australis, de ea deme. Exibit altitudo stellae in medio Caelo; quam, si 90° superat, de 180° deme; habebis ita eius altitudinem in horizonte boreali, nam stella tunc erit a septentrionibus zenith.

Deinde sinum versum arcus semidiurni stellae in sinum altitudinis stellae tempore observationis\Ln{5} multiplica; productum per sinum altitudinis stellae in medio Caelo divide; quod exibit deme de sinu verso arcus semidiurni stellae, et residui arcum versum supputa. Si tempore observationis stella ab oriente medii Caeli erat, hunc arcum versum de arcu semidiurno sideris deme; si ab occidente, arcum versum arcui semidiurno adde; exibit arcus revolutionis sphaerae a stellae ortu ad tempus observationis. — Si gradus cum sidere ascendens inter gradum Solis \Ln{10}et nadir Solis reperitur, stella die ascendit; si inter nadir Solis et gradum Solis, stella noctu ascendit. Cum ascensio diurna sit, tempora ascensionum gradus cum sidere in dato climate orientis deme de temporibus ascensionum quibus in eo climate nadir Solis respondet; residuum de arcu revolutionis sphaerae ab ortu stellae detrahe, et habebis arcum revolutionis sphaerae ab occasu Solis ad horam observationis. Eum per tempora horaria noctis\PrNote{1}{34}{Plato addit: « cum nadahir gradus solis accepta », i. e. per nadir Solis cognita (cfr. cap. XIII).} divide; exibunt \Ln{15}horae temporales nocturnae iam praeteritae. — Si autem sidus noctu oritur, tempora ascensionalia quibus nadir Solis respondet, deme de temporibus ascensionum gradui qui cum stella in eo climate oritur respondentibus; residuum adde arcui revolutionis sphaerae ab ortu stellae; summa est arcus revolutionis a Solis occasu ad horam observationis. Eum per tempora horaria noctis, ut diximus, divide, et habebis horas temporales noctis iam transactas. — Si arcum revolutionis\Ln{20} sphaerae ab occasu Solis per 15° diviseris, horae aequinoctiales noctis iam praeteritae exibunt.

Si ex arcu revolutionis sphaerae ab ortu stellae vis ascendens cognoscere, arcum adde temporibus ascensionum gradui qui cum stella in climate oritur respondentibus; ex eo quod \Ar{52}invenies, ascendens et medium Caelum, eo modo quem docuimus, cognosces. — Aliter etiam \Ln{25}ascendens invenire potes: arcum versum iam repertum de temporibus ascensionum gradus cum stella culminantis deme, si stella in orientali plaga est; aut iisdem adde, si stella ab occasu reperitur. Ex eo quod exierit, ascendens et medium Caelum ut diximus cognosces.

Si, pro alio sidere, Lunam observaveris, eius parallaxim inveni, ut certus fiat tibi eius locus apparens, scilicet locus in quo Luna in longitudine et latitudine videtur; per eum cognosces\Ln{30} Lunae declinationem apparentem, gradum apparentem cum illa culminantem, arcum semidiurnum eius loci apparentis in ecliptica, arcum semidiurnum gradus apparentis qui cum ea culminat, denique gradum apparentem cum quo oritur. His omnibus cognitis, altitudinem Lunae invenies; qua utendum est postquam altitudinem Lunae in medio Caelo per eius declinationem apparentem cognovisti (\Go{la-A21a}{\textit{a}}).
\UnitHead{Caput XXII}{22}{De cognoscenda stellarum altitudine quocumque loco terrestri per horas noctis.}{}{Caput XXII. De cognoscenda stellarum altitudine quocumque loco terrestri per horas noctis.}

Dicit [auctor]: Si ex horis altitudinem alicuius stellae scire vis, gradum [eclipticae] tunc culminantem, gradum ascendentem et gradum occidentem accipe; deinde stellae datae longinquitatem a linea medii Caeli eo tempore cognosce, e cognitione temporum quae sunt inter gradum medii Caeli et gradum cum stella in sphaera recta culminantem. Nam si gradus qui \Nal{35}cum stella culminat ab oriente medii Caeli reperitur, tempora ascensionum medii Caeli demes de temporibus ascensionum gradus cum stella culminantis; si autem ab occidente, tempora ascensionalia illius gradus de temporibus ascensionum medii Caeli detrahes; proveniet distantia gradus cum stella culminantis a linea medii Caeli.

\Ln{5}Si hoc aliter scire vis, tempora quae gradui cum stella in climate ascendenti respondent, nec non tempora gradus cum stella occidentis inveni. Si gradus qui cum stella culminat ab \Ar{53}oriente est medii Caeli, tempora gradui qui cum sidere ascendit respondentia deme de temporibus gradus ascendentis; si autem ab occidente medii Caeli, tempora quae gradui ascendenti respondent de temporibus nadir gradus qui cum stella occidit deme; exibit eius distantia \Ln{10}ab horizonte.

Hanc distantiam de arcu semidiurno stellae detrahe: residuum est longinquitas stellae a linea medii Caeli. Eius sinum versum de sinu verso arcus semidiurni deme; quod remanet in sinum altitudinis stellae in medio Caelo multiplica; productum per sinum versum arcus semidiurni stellae divide; eius quod exierit arcum rectum sume; arcus erit altitudo sideris ea \Ln{15}hora (\Go{la-A22a}{\textit{a}}). Manifestum est quod, si gradus cum stella ascendens gradum eo tempore ascendentem sequitur, stella nondum ascendit; si vero gradum ascendentem praecedit, sidus iam ascendit et super Terram est. Similiter si gradus qui cum stella occidit gradum occidentem sequitur, stella nondum occidit et super Terram est; si vero gradum occidentem praecedit, stella iam occidit. Nam sidus non ascendit nisi etiam gradus cum quo oritur ascendat, neque occidit nisi \Ln{20}gradus cum quo occidit occidat. — Lunae autem altitudinem apparentem ex eius declinatione, Deo volente, cognosces.
\UnitHead{Caput XXIII}{23}{\Ln{25}De cognoscendo azimuth cuiuslibet stellae per altitudinem et locum sideris in ecliptica.}{}{Caput XXIII. De cognoscendo azimuth cuiuslibet stellae per altitudinem et locum sideris in ecliptica.}

Dicit [auctor]: Si azimuth alicuius stellae scire cupis, deprehende altitudinem et declinationem stellae, atque latitudinem loci; postea operare ut in capite de cognitione azimuth altitudinis\Ln{30} et umbrae [cap. XI] docuimus, hoc tamen excepto quod, pro declinatione gradus Solis, declinatio stellae est adhibenda. — Si azimuth Lunae quaeris, eius declinatione apparenti utere, \Ar{54}ut Lunae locum in circulo altitudinis cognoscas. Similiter, Deo volente, propter omnes stellas fac, quarum azimuth in circulo horizontis scire vis.
\UnitHead{Caput XXIV}{24}{\Ln{35}De inveniendis declinatione stellae et gradu cum ea culminanti, per cognitionem gradus eclipticae qui [cum ea] ascendit vel occidit, et \Ln{40}per azimuth ortus occasusque stellae in circulo horizontis.}{}{Caput XXIV. De inveniendis declinatione stellae et gradu cum ea culminanti, per cognitionem gradus eclipticae qui [cum ea] ascendit vel occidit, et per azimuth ortus occasusque stellae in circulo horizontis.}

Dicit [auctor]: Si gradum eclipticae cum stella culminantem et declinationem stellae scire vis per azimuth eius ortus occasusque\PrNote{1}{35}{I. e. per amplitudinem ortivam et occiduam.} et per gradum eclipticae qui cum ea ascendit vel occidit, cum ipse iam sit observationibus notus, sinum altitudinis initii Arietis eo loco in sinum\Nal{36} azimuth ortus vel occasus stellae multiplica; productum per semidiametrum divide, et quod exibit in arcum converte; arcus erit declinatio stellae a parte in qua est azimuth. Inde arcum semidiurnum cognosces, iuxta ea quae supra diximus de inveniendo per declinationem arcu semidiurno stellae [cap. XIX]; hunc arcum, si in horizonte orientali est, temporibus \Ln{5}ascensionum gradus cum stella in climate ascendentis adde; si autem in horizonte occidentali, de temporibus ascensionum gradus cum sidere occidentis deme; quod exibit in tabula ascensionum rectarum quaere, et gradum eclipticae ei respondentem sume; hic enim erit gradus qui cum stella culminat (\Go{la-A24a}{\textit{a}}).
\UnitHead{Caput XXV}{25}{De gradu [eclipticae] in quo stella est et de latitudine stellae cognoscendis per sideris declinationem et per gradum eclipticae cum eo culminantem.}{}{Caput XXV. De gradu [eclipticae] in quo stella est et de latitudine stellae cognoscendis per sideris declinationem et per gradum eclipticae cum eo culminantem.}

Dicit [auctor]: Gradum in quo stella est\PrNote{1}{36}{I. e. stellae longitudinem.} et stellae latitudinem cognoscere potes e sideris declinatione atque e gradu cum eo culminanti, sive id notum est observatione altitudinis \Ar{55}meridianae stellae et gradus cum ea culminantis, sive observatione eiusdem rei prope horizontem.\Ln{20} Nam si altitudo meridiana stellae deprehendatur, differentia inter eam et altitudinem initii Arietis eo loco est declinatio stellae in ea Caeli plaga in qua esse contingat; altitudo enim si altitudinem initii Arietis superat, declinatio est borealis, si contra minor exstat, australis.

— Gradus cum stella culminans deprehenditur per gradum eclipticae tunc culminantem, sive calculo alterius stellae cuius locus haud ignoretur, sive aliis calculis quibus gradus medii Caeli \Ln{25}cognoscatur. Id etiam deprehenditur ex ortu vel occasu stellae in circulo horizontis, et ex gradu qui cum ea ascendit vel occidit, sicut in praecedenti capite [cap. XXIV] ostendimus, ubi de cognitione gradus eclipticae ascendentis vel occidentis et de eius azimuth in horizonte locuti sumus.

Cum haec quolibet modo sciveris, declinationem gradus cum stella culminantis, et declinationem\Ln{30} eius\PrNote{2}{36}{I. e. stellae.} sume; si in eadem Caeli plaga fuerint, minorem de maiore deme; residuum est declinatio aequata. Cosinum obliquitatis eclipticae de $120^p$ [$=2R$] deme, et habebis sinum longissimum; cosinum declinationis gradus qui cum stella culminat de $120^p$ etiam deme, et habebis sinum crescentem. Deinde sinum obliquitatis eclipticae in semidiametrum multiplica; productum per cosinum declinationis gradus qui cum stella culminat divide; exibit sinus obliquitatis\Ln{35} aequatae, cuius plagam [respectu aequatoris] observa, et cuius cosinum deprehende. Postea sinum obliquitatis aequatae in sinum aequatae declinationis, quam supra in hoc capite memoravimus, multiplica; productum per cosinum declinationis aequatae divide; quod exibit in sinum crescentem multiplica et per sinum longissimum divide; quod proveniet in cosinum obliquitatis eclipticae multiplica et per cosinum aequatae obliquitatis divide; quod ita inveneris\Ln{40} multiplica in sinum distantiae gradus cum stella culminantis ab initio Cancri vel Capricorni, — prout fuerit alterutri ante vel retro propior, — per ascensiones rectas supputatae. \Ar{56}Quod exibit per semidiametrum divide; proventum in arcum converte; arcus erit variatio stellae.

Postea si gradus cum stella culminans inter initium Cancri et finem Sagittarii est, variationem stellae de temporibus ascensionum rectarum gradus cum stella culminantis deme, si \Nal{37}declinatio stellae est borealis; at illis adde, si declinatio est australis. Rem contrariam fac, si gradus cum stella culminans inter initium Capricorni et finem Geminorum est; scilicet variationem stellae iis temporibus adde, si declinatio sideris est borealis, at de iis deme si declinatio est australis. — Gradus eclipticae qui ei quod ita invenisti respondet in tabula ascensionum\Ln{5} rectarum, est, Deo volente, gradus signorum in quo stella reperitur.

Si autem declinatio stellae et declinatio gradus cum ea culminantis a duabus diversis [respectu aequatoris] plagis sunt, eas in unum collige, et habebis declinationem aequatam. Postea sinum obliquitatis eclipticae in sinum declinationis stellae multiplica, et per cosinum aequatae declinationis divide; quod exibit in cosinum declinationis gradus cum stella culminantis\Ln{10} multiplica; productum, per semidiametrum divisum, erit sinus obliquitatis aequatae. Eum, in sinum declinationis stellae multiplicatum, per cosinum declinationis stellae divide; quod exibit in sinum crescentem multiplica et per sinum longissimum divide; quod ita fuerit, \textit{divisum} appellabimus. Deinde cosinum obliquitatis aequatae in divisum multiplica, et per cosinum obliquitatis eclipticae divide; quod exibit multiplica in sinum distantiae gradus \Ln{15}cum stella culminantis ab initio Cancri vel Capricorni, prout fuerit alterutri ante vel retro in sphaera recta propior. Productum, per semidiametrum divisum, in arcum converte; arcus erit variatio stellae, qua, ut supra docuimus, utens, gradum eclipticae in quo stella est invenies (\Go{la-A25a}{\textit{a}}).

Si latitudinem stellae eiusque plagam [respectu eclipticae] scire vis, sinum declinationis \Ln{20}stellae multiplica in cosinum latitudinis gradus aequatorialis qui eandem longitudinem ac stella habet\PrNote{1}{37}{Textus, ut Plato, hic et infra semper habet « cosinum declinationis gradus in quo stellam invenisti »; auctor enim declinationem primam et secundam pariter \textit{mayl} tantum appellat.}; productum per cosinum obliquitatis eclipticae divide, et quod exibit in arcum converte.\Ar{57} Si arcus maior est latitudine gradus aequatoris, de eo hanc latitudinem deme; si minor, eum de hac latitudine detrahe; remanet latitudo stellae (\Go{la-A25b}{\textit{b}}). Si arcus ille maior est latitudine gradus aequatorialis, latitudo stellae in eadem Caeli plaga est in qua latitudo gradus reperitur;\Ln{25} si minor, in plaga opposita.
\UnitHead{Caput XXVI}{26}{\Ln{30}De distantiis stellarum ab alteris, iuxta earum loca in sphaera caelesti; et hoc modo, latitudine Lunae cognita, eius longinquitas a Sole veraciter deprehenditur.}{}{Caput XXVI. De distantiis stellarum ab alteris, iuxta earum loca in sphaera caelesti; et hoc modo, latitudine Lunae cognita, eius longinquitas a Sole veraciter deprehenditur.}

Dicit [auctor]: Explicare volumus quo modo deprehendantur quantitates longinquitatum \Ln{35}stellarum ab alteris in maximo ambitu, qui est inter polos eclipticae.

Demonstrationibus geometricis probatur quod, si latera opposita cuiuslibet quadrilateri in circulo inscripti inter se multiplicentur, duorum productorum summa est aequalis producto diagonalium\PrNote{2}{37}{Est notum \Name{theorema Ptolemaei}, \textit{Almag.} I, 9 (ed Halma, t. I, p. 29-30).}. — In quocumque quadrilatero [plano], in circulo inscripto\PrNote{3}{37}{Cod.: « qui incidit in sphaeram seu in superficiem planam »; Plato: « omnis vero quadrilaterae figurae sphaeralis seu superficialis, cuius duo latera » etc.}, si duo latera sibi sint parallela, duo reliqua erunt opposita et\PrNote{4}{37}{Haud bene cod. addit: « ob id quod antea memoratum est ».} aequalia, atque protracta in eundem locum\Nal{38} concurrent; item binae diagonales aequales erunt, earumque productum aequabit summam productorum laterum parallelorum et laterum oppositorum\PrNote{1}{38}{Consequitur ex \Name{Euclidis} \textit{Elementis} I, 5 et 4.}.

His praemissis, lineam quae portionem eclipticae repraesentet ducamus; ex eius extremis punctis A et B, duas lineas in punctum F concurrentes trahamus; sitque F unus polorum \Ln{5}eclipticae quilibet. Unaquaeque linearum AF et BF erit quarta pars circuli qui per polos eclipticae et per locum alterutrius sideris transit; stellarum enim alteram in puncto A eclipticae, alteram, ab ecliptica declivem, in puncto G ponumus, cui manifeste in ecliptica punctum\Ar{58} B respondet. Itaque erit arcus BG latitudo illius stellae, et linea AG distantia duarum stellarum. — Linea [recta] et arcus AG hoc modo cognoscuntur. E puncto G lineam [rectam]\Ln{10} GE parallelam lineae [rectae] AB, et e puncto F, quod est polus, lineam FC quae [rectam] AB mediam dividat, duc. Locum quo linea [recta] GE secatur, littera M nota. Proveniet quadrilaterum GBAE, cuius latera AB et GE parallela sunt, GB et EA opposita, aequalia, et si producantur, in F concurrentia. Manifestum est in [figura] sphaerali unumquemque arcuum FA, FB, FC esse quartam partem circuli; \textit{arcus igitur FG, FM, FE inter se aequales\Ln{15} erunt, et aequales etiam inter se arcus GB, MC, EA}\PrNote{2}{38}{Quae Italicis litteris imprimi feci, omnino falsa sunt; est enim GME arcus circuli maximi, non circuli minoris paralleli arcui BCA. Nec postea al--Battānī his aequalitatibus in calculo suo utitur; censendae sunt itaque ineptissima interpolatio scriptoris archetypi, ex quo codex Escurialensis et codex Platonis orti sunt.}. Ex iis quae supra diximus, patet etiam lineam [rectam] GM dimidiam partem esse lineae GE. Quoniam triangulum rectangulum BCF simile est parvo triangulo rectangulo GMF, quantitas lineae GM e linea BC, iam cognita, deprehendetur; erit enim GM ad BC ut FG ad FB atque ut FM ad FC. Cognita autem linea GM, etiam eius duplum, scilicet tota linea GE, notum erit. \Ln{20}Sit arcus AB, inter longitudines duarum stellarum, $60^\circ$ longus; eius pars dimidia, scilicet arcus BC, $30^\circ$ erit. Latitudo stellae, cuius longitudo puncto B designatur, idest arcus BG, sit $30^\circ$; \textit{ob ea quae diximus} \textit{etiam arcus MC $30^\circ$ erit; qua re arcus residuus MF $60^\circ$ complectetur, eiusque sinus, idest linea MF, $51^p\,57'\,42''$}\PrNote{3}{38}{Codex $57^p\,42'$; Plato secundas omittit.} \textit{fere}\PrNote{4}{38}{Inepta correctio et interpolatio, ut supra. Legendum: « arcus residuus GF $60^\circ$ complectetur, eiusque sinus, idest recta GF, $51^p\,57'\,42''$ ». — Codicis figuram servo; Plato pro rectis curvas in figura adhibet.}. Arcum \Ln{25}BC iam diximus $30^\circ$ esse; eius sinus, nempe linea BC, $30^p$ pariter erit.
\LFig{\begin{tikzpicture}[x=0.400mm,y=-0.400mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\coordinate (F) at (50.2,16);\coordinate (B) at (10.3,132.4);\coordinate (A) at (90.8,132);\coordinate (C) at (50.6,132.2);\coordinate (G) at (23.3,93);\coordinate (E) at (77.6,93);
\draw (F)--(B)--(A)--cycle (F)--(C) (G)--(E) (G)--(A) (E)--(B);
\node[above] at (50.2,16) {F};\node[below left] at (11.5,132.4) {B};\node[below right] at (89.6,132) {A};\node[below] at (50.6,132.2) {C};\node[above left] at (23.3,95) {G};\node[above right] at (77.6,95) {E};\node[above right] at (50.4,93) {M};
\end{tikzpicture}}

Totus arcus FC est quarta pars circuli; qua re eius sinus, \textit{scilicet linea} \textit{FC}\PrNote{5}{38}{Falsum in proiectione ortographica qua al--Battānī utitur. Tota periodus autem omnino inutilis.}, semidiametrus erit et $60^p$ complectetur. Ergo si de linea BC ratio lineae FM ad FC demitur, remanet ratio lineae GM ad BC\PrNote{6}{38}{Locus a quodam lectore corruptus, ut in capite XII, p. 26, adn. \textit{b}. Invenerat supra $\mathrm{GM:BC}=$ $\mathrm{FG:FB}=\mathrm{FM:FC}$; unde $\mathrm{GM}=\frac{\mathrm{BC}\times\mathrm{FG}}{\mathrm{FB}}=\frac{\mathrm{BC}\times\mathrm{FM}}{\mathrm{FC}}.$ Legendum itaque: « Si recta BC minuatur secundum rationem rectae FM ad FC [vel rectae FG ad FB], remanet recta GM ».}, quam explicare volebamus (\Go{la-A26a}{\textit{a}}).

\Ln{30}Dicit [auctor]: Numeris ita haec omnia supputantur. Multiplica FM\PrNote{7}{38}{Legendum est FG.} in BC; exeunt $1558^p\,51'$ circiter, quae, per lineam FC\PrNote{8}{38}{Legendum FB.} divisa, dant fere $25^p\,58'\,51''$. Haec est quantitas lineae GM; arcus igitur GM est $25^\circ\,39'\,\tfrac{1}{2}$\PrNote{9}{38}{Male Plato 8″ pro $\tfrac{1}{2}$.}, et totus arcus GE, eius duplum, $51^\circ\,19'$\PrNote{10}{38}{Codex 59′.}. \Nal{39}Ergo omnia latera quadrilateri BGEA nota sunt; ob ea quae diximus, etiam diagonalis GA \Ar{59}nota erit, ex cognitione chordarum integrarum quae ad ea latera pertinent (\Go{la-A26b}{\textit{b}}). Sinum GM vidimus $25^p\,58'\,51''$ esse; igitur linea GE, quae est chorda integra arcus GE et dupla lineae GM, erit $51^p\,57'\,42''$. Chorda integra arcus AB, quae est duplum sinus BC, $60^p$ complectetur; \Ln{5}chorda integra arcus GB erit $31^p\,3'\,30''$, nam est chorda triginta illorum graduum qui latitudinem stellae indicant; linea autem GB, quae est sinus $15^\circ$, cum duplicata sit, est ut illa, quia hi 15 gradus sunt dimidia pars arcus GB. Si latus AB in parallelum GE multiplicatur, proveniunt $3117^p\,42'$; si latus GB in suum aequale EA multiplicatur, exeunt fere $964^p\,37'$. Horum productorum summa aequalis est quadrato GA vel EB; ergo quadratum AG complectitur\Ln{10} $4082^p\,19'$\PrNote{1}{39}{Male gradus apud Platonem 4085.}, cuius radix, idest $63^p\,54'$ circiter, erit quantitas lineae AG; arcus autem AG, qui est arcus chordae integrae, $64^\circ\,19'$\PrNote{2}{39}{Male Plato $54^\circ\,19'$.} complectetur, eritque veraciter distantia inter duas stellas, quae in longitudine $60^\circ$ tantum differebant.
\LFig{\begin{tikzpicture}[x=0.420mm,y=-0.420mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\coordinate (F) at (50.6,10.5);\coordinate (B) at (12.2,118.5);\coordinate (A) at (87.5,118.7);\coordinate (D) at (35.2,53.7);\coordinate (K) at (65.5,54);\coordinate (G) at (24.8,82.5);\coordinate (E) at (74.8,82.7);
\draw (F)--(B)--(A)--cycle (D)--(K) (D)--(E) (G)--(E);
\draw[densely dotted] (D) .. controls (45,58.4) and (56,58.4) .. (K) (D) .. controls (44,69) and (60,80) .. (E) (G) .. controls (40,88.6) and (59,88.6) .. (E) (B) .. controls (36,127) and (64,127) .. (A);
\node[above] at (50.6,10.5) {F};\node[left] at (12.2,118.5) {B};\node[right] at (87.5,118.7) {A};\node[left] at (34.6,52.6) {D};\node[right] at (66,53) {K};\node[left] at (24.2,81) {G};\node[right] at (75.6,81.4) {E};
\end{tikzpicture}}

Item si utraque stellarum in longitudine punctum B occupaverit, earumque altera in latitudine punctum G, distantia inter eas erit quantitas ipsa latitudinis, scilicet arcus GB.

\Ln{15}Si earum altera in G, altera in E fuerit, sed ambae eandem latitudinem habuerint, distantia inter eas erit arcus GE.

Si altera\PrNote{3}{39}{Cod. nullam figuram habet; Plato quam parum infra praebeo. \Name{Schiaparelli} suadente, hic figuram in proiectione ortographica polari, cuius centrum F, describo; arcus omnes sunt circulorum maximorum.} in E, altera in D fuerit, distantia inter eas hoc modo cognoscetur: Lineam DK parallelam lineis BA et GE duc; ex iis quae supra diximus quantitas DK inveniri potest, nam in \Ln{20}quadrilatero DGEK latera nota fiunt, unde etiam linea ED, quae est diagonalis quadrilateri et distantia inter stellas, nota erit. Item longinquitas stellae, quae est in D, a stella quae est in A per quadrilaterum DBAK cognoscetur.
\LFig{\begin{tikzpicture}[x=0.420mm,y=-0.420mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\coordinate (F) at (46.8,12.3);\coordinate (B) at (4.9,111.2);\coordinate (A) at (90.9,111);\coordinate (C) at (47.8,118.6);\coordinate (D) at (23.2,49.8);\coordinate (K) at (72.6,49);\coordinate (G) at (12.6,75.7);\coordinate (E) at (83.3,75.5);\coordinate (X) at (46,99.2);
\draw (F) .. controls (24,33) and (8,80) .. (B) .. controls (30,121) and (66,121) .. (A) .. controls (86,72) and (66,33) .. (F);
\draw (F) .. controls (40.6,44) and (42.6,92) .. (C) (D) .. controls (38,52.8) and (57,53.6) .. (K) (D) .. controls (42,63.4) and (62,71.6) .. (E) (G) .. controls (34,82.2) and (62,81.8) .. (E);
\draw (G) .. controls (26,89) and (56,107.5) .. (A) (E) .. controls (62,94) and (32,107.6) .. (B);
\node[above] at (46.8,12.3) {F};\node[below left] at (7,111.2) {B};\node[below right] at (88.5,111) {A};\node[below] at (47.8,118.6) {C};\node[above left] at (23.6,50.8) {D};\node[above right] at (72.2,49.6) {K};\node[above left] at (12.8,77) {G};\node[above right] at (83,76.6) {E};\node[above left] at (43.8,80.4) {M};
\end{tikzpicture}}

Cum (\Go{la-A26c}{\textit{c}}) igitur distantiam inter duas stellas scire vis, quarum \Ln{25}una, ut Sol et stellae in ecliptica positae, latitudine careat, differentiam longitudinalem inter eas sume, quae erit primum latus\PrNote{4}{39}{Figuram quam Plato parum supra habebat hic pono.}; sinum eius dimidiae partis \Ar{60}in cosinum latitudinis stellae multiplica, et per semidiametrum divide; quod exibit in arcum converte; arcus duplicatus erit secundum latus. Deinde chordam integram latitudinis stellae accipe eo modo quem in anteriore\Ln{30} libri parte [cap. III] docuimus: scilicet sinum dimidiae latitudinis duplica. Inveni etiam chordas integras primi et secundi lateris; chorda autem quarti lateris est ut tertii, idest chorda integra latitudinis. Postea chordam integram primi lateris in chordam integram secundi multiplica; productum adde \Ln{35}quadrato chordae integrae latitudinis, quod idem est ac productum tertii lateris in quartum. Eius quod exibit radicem sume, eamque in arcum converte eo modo quo chordae integrae arcuantur, scilicet eius dimidium [per tabulam sinuum] arcuando et arcum inventum duplicando; arcus erit longinquitas\Ln{40} inter duas stellas.

\Nal{40}Si ambae stellae latitudinem habent, sed aequalem et in eadem Caeli plaga, arcum secundi lateris cognosce, quia ipse est quantitas inter eas habita.

Si latitudines in eadem plaga, sed inaequales sunt, minorem de maiore deme; residuum est tertium latus, quarto aequale. Postea cosinum latitudinis uniuscuiusque earum in sinum \Ln{5}dimidiae differentiae longitudinalis multiplica; duorum productorum unumquodque per semidiametrum divide; quod ex ambobus proveniet in arcum converte. Duos arcus ita inventos duplica; habebis quantitatem duorum laterum longitudinis, quorum maius erit primum latus, et minus secundum. Eorum chordas integras, quae sunt duplum eius quod e divisione provenit, sume, earumque alteram in alteram multiplica; productum adde quadrato chordae integrae \Ln{10}tertii lateris, et huius summae radicem accipe; dimidiam partem radicis in arcum converte; arcum duplica, et habebis longinquitatem inter duas stellas.

Si latitudines in duabus diversis [Caeli] plagis sunt, eas in unum collige, quod erit tertium latus, quarto aequale; deinde cosinum uniuscuiusque eorum in sinum dimidiae differentiae longitudinalis multiplica; ambo producta per semidiametrum divide; quod ex utroque proveniet \Ln{15}duplica, et habebis chordas integras primi et secundi lateris. Earum quamque in alteram multiplica; productum adde quadrato chordae integrae tertii lateris; huius summae dimidiam radicem in arcum converte; arcum duplica, et habebis longinquitatem inter duas stellas.

Si ambae stellae in eodem [longitudinis] gradu sunt, sed diversam latitudinem habent, manifeste distantia inter eas est differentia latitudinum. — Si neutra latitudinem habet, distantia\Ar{61}\Ln{20} est numerus graduum differentiae longitudinalis.

Hae res praesertim necessariae sunt ad supputandas profectiones [astrologicas] in nativitatibus.
\UnitHead{Caput XXVII}{27}{De longitudine temporum anni et de Solis motu in iis.}{}{Caput XXVII. De longitudine temporum anni et de Solis motu in iis.}

Dicit [auctor]: Dissentierunt inter se veteres de quantitate temporum anni; quidam enim Aegyptii et Babylonii annum ex $365\,\tfrac{1}{4}+\tfrac{1}{120}$ diebus\PrNote{1}{40}{I. e. $365^d\,6^h\,12^m$. — Plato, in editione Norimbergensi: « ex 365 diebus et quarta ultraque parte ex 131 diei partibus », quod $365\,\tfrac{1}{4}+\tfrac{1}{131}$ significare videtur, scilicet $365^d\,6^h\,10^m\,59^s{,}6$. Pro his ed. Bononiensis in textum recepit adnotationem, Regiomontani ut videtur, quae in margine editionis Norimbergensis legitur: « ex 365 diebus 15 minut. et 27 secun. et 30 ter. fere », i. e. $365^d\,6^h\,11^m$.} constare dicebant (\Go{la-A27a}{\textit{a}}). Sed Ptolemaeus\Ln{30} ait eos id computasse a separatione Solis ab aliqua stellarum fixarum usque eo quo Sol ad eandem revertisset; ob hoc eos quam maxime reprehendit, nam, ut ipse dicit, si talis opinio vera haberetur, affirmare etiam haud illicitum esset anni spatium a tempore quo Sol a Saturno vel alio planetarum se separat usque eo quo ad eundem revertitur supputare; quae est sententia manifeste falsissima. Tempus anni contra est quod inter separationem Solis ab \Ln{35}aliquo immobili puncto sphaerae et ipsius ad idem punctum reditum intercedit, ut ab alterutro puncto aequinoctiali vel solstitiali, cum in ecliptica nullum initium his punctis aptius sumi possit.

Hipparchus autem longitudinem anni ex 365 diebus et $\tfrac{1}{4}$ diei tantum constare fecit, licet eam hac quantitate minorem probasset, ut Ptolemaeus, Hipparchi opiniones colligens, refert; dicebat enim annum 365 dies et minus quam quartam diei partem veraciter continere\PrNote{2}{40}{Hipparchus enim invenerat $365^d\,\tfrac{1}{4}-\tfrac{1}{300}$ ($365^d\,5^h\,55^m\,12^s$); \textit{Alm.} III, 2 (ed. Halma, t. I, p. 64).},\Ln{40} cum ipse invenisset tempus solstitii aestivi praecedere tempus quartae integrae partis \Nal{41}diei quae 365 diebus addebatur. Qua re de motu Solis non dubitavit, ita ut Solem aliam sphaeram habere cuius centrum a centris duarum sphaerarum differret, supponeret (\Go{la-A27b}{\textit{b}}).

Veteres plerumque haec ex observationibus aestivis, quae fiunt cum Sol per punctum solstitiale aestivum transit, deprehenderunt; sed non ita verae videntur ut observationes factae \Ln{5}cum Sol per alterutrum punctum aequinoctiale transit, et praesertim per punctum aequinoctii \Ar{62}autumni; hoc enim tempore aer clarior et purior est quam tempore aequinoctii vernalis. Et quia Solis motus in declinatione, quando per punctum solstitiale transit, tardus est, at quando per puncta aequinoctialia iter facit, velocissimus, Ptolemaeus nonnisi observationibus autumnis confisus est, et iuxta eas calculos instituit. Una ex observationibus Hipparchi qua usus est et \Ln{10}de cuius veritate non dubitavit, ea est, qua, ut narrat\PrNote{1}{41}{\textit{Almag.} III, 2 (ed. Halma, t. I, p. 161).}, Solem per punctum aequinoctii autumni transiisse comperit anno 178 ab Alexandro mortuo, die tertia ex quinque diebus epagomenis, hora mediae noctis cuius crastinum fuit quarta epagomenorum dies, Alexandria in urbe\PrNote{2}{41}{Al-Battānī coniectura; minime Ptolemaeus dicit Hipparchum id Alexandriae observasse. Et re vera nunc certum habetur Hipparchum Rhodi tantum observationes suas perfecisse, quam perperam sub eodem meridiano quo Alexandria iacere putabat.}. Post hoc Ptolemaeus, 285 annis Aegyptiis transactis, iterum observavit, quam observationem ipse in libro suo accuratissimam fuisse dicit; et Solis transitum per punctum aequinoctii\Ln{15} autumni comperit anno tertio Antonini regis, id est anno 463\PrNote{3}{41}{Codex perperam 563.} ab Alexandro mortuo, die nona mensis Coptici Athyr, una hora circiter post Solis ortum, Alexandria in urbe. Intervallum inter duas observationes illas invenit esse veraciter 285 annorum Aegyptiorum, 70 dierum, et $\qfrac{1}{4}+\qfrac{1}{20}$ [$=\qfrac{3}{10}$] diei, pro 71 diebus $\qfrac{1}{4}$, qui ex quartis partibus integris in iis 285 annis colligi debebant. Ratio igitur huius unius diei minus $\qfrac{1}{20}$ diei, --- quo tempus observationis\Ln{20} praecessit tempus quartae partis diei 365 dies superantis, --- ad 285 annos inter duas illas observationes transactos, est ut ratio unius diei ad 300 annos; qua re tempus unius anni per has duas observationes inventum, complectitur 365 dies $\qfrac{1}{4}$, detracto $\qfrac{1}{300}$ diei, quod est una pars et quinta e 360 partibus\PrNote{4}{41}{$\dfrac{1+1/5}{360}=\dfrac{6/5}{360}=\dfrac{6}{1800}=\dfrac{1}{300}$.}.

Narrat etiam Ptolemaeus, se observationes antiquas aestivas, quae factae sint ante Hipparchum,\Ln{25} accepisse, e quibus observationem esse tempore Apseudis, regis [\Gr{ἄρχων}] Athenarum, factam, cum Sol per punctum solstitiale aestivum transivisset anno 108\PrNote{5}{41}{Codex perperam 168.} ante Alexandrum mortuum, matutino XXI diei mensis Coptici Pharmouthi\PrNote{6}{41}{Est observatio Metonis et Euctemonis (27 Iun. 432 ante Chr. n.); \textit{Almag.} III, 2 (ed. Halma, t. I, p. 162).}; deinde seipsum Solis transitum per punctum solstitii aestivi observasse anno 463\PrNote{7}{41}{Male Plato 36.} post Alexandrum mortuum, XI die mensis Coptici Mesori, duabus horis circiter post mediam noctem cuius crastinum dies XII fuit\PrNote{8}{41}{\textit{Almag.} l. l.}. \Ar{63}\Ln{30}Inter has duas observationes intercesserunt fere 571 anni Aegyptii, 140 dies et $\qfrac{1}{2}+\qfrac{1}{3}$ [$=\qfrac{5}{6}$] diei, pro 142 diebus $\qfrac{1}{2}+\qfrac{1}{4}$ [$=\qfrac{3}{4}$], qui ex quartis partibus in iis annis collecti essent si in annis quartae partes integrae fuissent. Invenit igitur tempus solstitii aestivi tempus quartae integrae partis diei uno die et $\qfrac{2}{3}+\qfrac{1}{4}$ [$=\qfrac{11}{12}$] praecessisse, quorum ratio ad 571 annos memoratos est ut ratio duorum integrorum dierum ad 600\PrNote{9}{41}{Plato perperam 60.} annos; idque cum eo \Ln{35}iuxta quod calculos fecit convenit, scilicet singulis 300 annis tempus observationis tempus quartae partis integrae diei uno die praecedere, licet ob causam memoratam hae observationes aestivae non adeo sint bonae ut autumnae. Manifestum est inter primam illam observationem \Nal{42}et observationem Hipparchi idem fere tempus intercessisse quod inter Hipparchi et Ptolemaei; fuit enim observatio 286\PrNote{1}{42}{Codex 280, Plato 186.} annis ante Hipparchum.

Nos ipsi in urbe ar-Raqqah observavimus; et una nostrarum observationum autumnarum, qua confidimus et de cuius veritate, ut ex instrumentis apparuit, haud dubitamus, est \Ln{5}observatio quae 743 annis fuit post observationem autumnam Ptolemaei iam memoratam. Ea invenimus Solem per punctum aequinoctii autumni transivisse, anno 1194 aerae Dhū ’l-qarnayn, idest 1206 post Alexandrum mortuum, ante Solis ortum diei XIX mensis Romani Aylūl\PrNote{2}{42}{I. e. ante Solis ortum diei 19 Sept. 882; nam al-Battānī prima die mensis Septembris annos huius aerae incipere vult, cfr. cap. XXXII. --- Hunc locum laudat \Name{Ibn Yūnus} apud \Name{Caussin}, \textit{Le livre de la grande table Hakémite} (Notices et extraits des mss. de la Bibl. Nation., t. VII, Paris 1804, p. 149).}, scilicet VIII diei mensis Coptici Pachōn, quatuor circiter horis et $\qfrac{1}{2}+\qfrac{1}{4}$ (\Go{la-A27c}{\textit{c}}). Et quia circulus meridianus Alexandriae circulum meridianum urbis ar-Raqqah $\qfrac{2}{3}$ horae aequinoctialis circiter \Ln{10}praecedit\PrNote{3}{42}{In suis tabulis geographicis, e communi Arabica traditione depromptis, al-Battānī urbi ar--Raqqah $73^\circ15'$ long. tribuit, Alexandriae, Ptolemaeum sequens, $60^\circ30'$. Hinc differentia longitudinalis $12^\circ45'$ sequeretur, non $10^\circ$.}, inter observationem nostram et observationem autumnam Ptolemaei 743 anni Aegyptii, 178 dies, et $\qfrac{1}{2}+\qfrac{1}{4}$ diei, detractis $\qfrac{2}{5}$ horae circiter\PrNote{4}{42}{I. e. 743 anni, $178^d\,17^h\,36^m$.}, intercesserunt, loco 185 dierum $\qfrac{1}{2}+\qfrac{1}{4}$ qui debuissent in his annis colligi si quartae partes diei integrae fuissent. Si hos 7 dies et $\qfrac{2}{5}$ horae, quibus tempus observationis tempus quartae partis diei 365 dies superantis praecessit, per 743 annos qui inter duas observationes illas fuerunt dividimus, invenimus \Ln{15}portionem unius anni esse $3^\circ24'$ ex iis $360^\circ$ qui revolutionem diei et noctis perficiunt. Quam portionem si de tempore quartae partis diei, scilicet de $90^\circ$ detrahimus, quantitas augmenti \Ar{64}super 365 dies integros remanet $86^\circ36'$; est igitur verum anni tempus $365^d14'26''$\PrNote{5}{42}{I. e. $365^d\,5^h\,46^m\,24^s$. --- \Name{Ptolemaeus}, \textit{Almag.} III, 2 (Halma t. I, p. 165), seu potius Hipparchus, invenerat $365^d14'48''=365^d\,5^h\,55^m\,12^s$; astronomi nostri temporis $365^d\,5^h\,48^m\,47^s{,}33$ ponunt.} fere.

Si $360^\circ$ circumferentiae caelestis sphaerae per tempus anni nuper inventum dividimus, motum medium Solis in nychthemero reperimus $0^\circ59'8''20'''46^{\mathrm{IV}}56^{\mathrm{V}}14^{\mathrm{VI}}$ esse, motum autem\Ln{20} in 30 diebus, qui mensem Aegyptium efficiunt, $29^\circ34'10''23'''28^{\mathrm{IV}}6^{\mathrm{V}}47^{\mathrm{VI}}$, et in 365 diebus anni Aegyptii $359^\circ45'46''25'''32^{\mathrm{IV}}2^{\mathrm{V}}31^{\mathrm{VI}}$\PrNote{6}{42}{Male quartae in cod. et Plat. $31^{\mathrm{IV}}$. Iam correxit Ed. \Name{Halley}, \textit{Emendationes ac notae in vetustas Albatênii observationes} (Philosophical Transactions of the Royal Society, 1693, vol. XVII, nr. 204, p. 916.} circiter (\Go{la-A27d}{\textit{d}}). Hos motus multiplicavimus et in tabulis ad annos collectos et singulos, et ad menses, dies, horas, iuxta aeram Arabum aeramque Romanorum descripsimus\PrNote{7}{42}{Vide tabulas in fol. 164,v.--166,v., et 186,v.- -189,r.}, ut facile quocumque harum aerarum tempore locus Solis, secundum eius motum medium qui \textit{medium Solis} appellatur, inveniri possit. Tempus \Ln{25}anni a nobis inventum patet $2^\circ\qfrac{1}{5}$ minus esse quam tempus a Ptolemaeo memorato\PrNote{8}{42}{Nam $8^m\,48^s\times15=528^s\times15=7920''=$ $2^\circ12'=2^\circ\qfrac{1}{5}$.}; qua re motus Solis, iuxta calculum nostrum, motum a Ptolemaeo inventum in die $0^\circ0'0''3'''$ $33^{\mathrm{IV}}43^{\mathrm{V}}43^{\mathrm{VI}}$\PrNote{9}{42}{Codex male $30^{\mathrm{IV}}$ et $42^{\mathrm{VI}}$; \Name{Ptolemaeus} III, 2 (ed. Halma, t. I, p. 166) enim habet $0^\circ59'8''17'''$ $13^{\mathrm{IV}}12^{\mathrm{V}}31^{\mathrm{VI}}$.} superat, et in anno Aegyptio, Deo volente, $0^\circ0'21''40'''10^{\mathrm{IV}}53^{\mathrm{V}}56^{\mathrm{VI}}$ fere\PrNote{10}{42}{Male quintae apud Platonem $55^{\mathrm{V}}$ et in codice $50^{\mathrm{V}}$; \Name{Ptolemaeus} $359^\circ45'24''45'''21^{\mathrm{IV}}8^{\mathrm{V}}35^{\mathrm{VI}}$.}.
\UnitHead{Caput XXVIII}{28}{\Nal{43}\Ln{5}De inaequalitate motus [sive anomalia] Solis et de eo quod ab eius apogei loco cum illa apparet\PrMark{1}.}{}{Caput XXVIII. De inaequalitate motus [sive anomalia] Solis et de eo quod ab eius apogei loco cum illa apparet.}\PrText{1}{43}{I. e. de supputanda anomalia ad singulos gradus medii motus Solis ab apogeo.}

Dicit [auctor]: Dissertatione de tempore anni et de motu medio Solis absoluta, ad explicandum pergamus quae et quanta sit inaequalitas in motu Solis, et qualis appareat [cum Sol \Ln{10}motu suo medio recesserit] a loco sui apogei in ecliptica.

Rationem qua Ptolemaeus in libro suo\PrNote{2}{43}{\textit{Almag.} III, 4 (ed. Halma t. I, p. 184--185.} usus est sequentes, nos quo modo Sol quadrantes eclipticae percurrat, per plurimas diligentissimas observationes multis subsequentibus annis factas studuimus, invenimusque Solem eclipticam a puncto aequinoctii autumni ad aequinoctii vernalis 178 diebus, 14 horis $\qfrac{1}{2}$ circiter percurrere; a puncto autem aequinoctii vernalis ad \Ar{65}\Ln{15}aequinoctii autumni tempus eo longius occupare, quod ex nostris diligentissimis observationibus patuit 186 dierum, 14 horarum aequinoctialium et $\qfrac{1}{4}+\qfrac{1}{2}$ horae circiter esse. Et ex iis quae memoravimus\PrNote{3}{43}{Sed antea, ut me \Name{Schiaparelli} monet, nihil de his rebus dixit. Forte aliquid excidit ubi demonstrabatur apogeum reperiendum esse in parte cui maius temporis intervallum respondet.} apparuit eius apogeum in hac dimidia parte haberi.

Deinde observavimus et invenimus Solem spatium ab initio Arietis ad initium Cancri, idest inter punctum aequinoctii vernalis et punctum solstitii aestivi, 93 diebus et 14 fere horis \Ln{20}aequinoctialibus percurrere (\Go{la-A28a}{\textit{a}}), quae parum ad deminutionem inclinant; unde manifestum est cursui Solis a puncto aequinoctii vernalis ad solstitii aestivi tempus longius necessarium esse quam a puncto solstitii aestivi ad aequinoctii autumni. Scimus igitur punctum apogei et centrum excentrici, super quem punctum apogei simul ac super eclipticam incidit, ea quarta parte contineri, quae tardioris temporis est quam reliquus quadrans. Motum medium Solis in iis \Ln{25}186 diebus, 14 horis et $\qfrac{1}{2}+\qfrac{1}{4}$ horae invenimus $183^\circ56'12''$ esse, et in iis 93 diebus et 14 horis $92^\circ14'10''$ fere\PrNote{4}{43}{Ita etiam in calculis infra, qua re corrigere non audeo; e tabulis $92^\circ14'26''$ deducuntur. Sed antea dixerat « 93 diebus et 14 horis aequinoctialibus, \textit{quae parum ad deminutionem inclinant} »; forte huic « parum minus » respondent hae 16 secundae, quae in auctoris calculo deficere videntur.}.

Quae cum ita sint, circulum eclipticae ABCD circa centrum E describamus. Duae diametri AC, BD se invicem ad angulos rectos abscindant, sitque A punctum aequinoctii vernalis; erit B punctum solstitii aestivi, C aequinoctii autumni, D solstitii hiemalis. In quadrante AB, \Ln{30}ob ea quae supra diximus, punctum F centrum ponamus, et, intra primum circulum, circulum KLMN sphaerae excentricae Solis describamus, cuius diametri KM, LN se invicem in centro F ad angulos rectos abscindant. Punctum lineis BD, KM commune littera S signemus; punctum quo diametrus AC circulum KLMN versus A secat, littera P; punctum quo diametrus BD circulum KLMN versus B abscindit, littera R. In arcu PK, perpendicularem a P ad \Ln{35}punctum Q diametri KM ducamus; item perpendicularem RG, et lineam EF quae per duo centra transit, eamque usque ad punctum H eclipticae ABCD protrahamus, littera T signantes locum quo ea circulum KLMN secat.

Manifestum est arcum AB esse $90^\circ$, ut arcum KL excentrici; punctum P excentrici esse \Ar{66}initium Arietis; R locum initii Cancri; denique arcum PKLRMY excentrici eam excentrici \Nal{44}partem quam Sol medio suo itinere ab initio Arietis ad initium Librae percurrit, scilicet, ut supra vidimus, $183^\circ56'12''$. Arcus KLRM, semicircumferentia excentrici, $180^\circ$ continet; quisque igitur arcuum PK, YM est dimidia pars eorum $3^\circ56'12''$, quibus Sol medio suo itinere $180^\circ$ superat, idest $1^\circ58'6''$. --- Manifestum etiam est arcum PKLR\PrNote{1}{44}{Male codex PKL.} excentrici id esse quod \Ln{5}Sol, medio suo itinere, ab initio Arietis ad initium Cancri percurrit; igitur $92^\circ14'10''$ erit; et quia arcus PKL, ob ea quae nuper diximus, $91^\circ58'6''$ complectitur, arcus LR $0^\circ16'4''$ continebit. Item manifestum est perpendicularem PQ sinum esse arcus PK, et perpendicularem RG sinum arcus LR; igitur PQ fere $2^p3'39''$, et RG fere $0^p16'45''$ erit. Quoniam linea KM parallela est lineae AC, erit linea ES aequalis PQ; et similiter, quia LN parallela \Ln{10}est lineae BD, erit FS aequalis RG. Est itaque etiam latus EF trianguli rectanguli ESF notum; quadratum lateris ES est fere $4^p14'48''$, quadratum lateris FS fere $0^p4'41''$, summa igitur $4^p19'29''$\PrNote{2}{44}{Male secundae apud Platonem $59''$.} efficit quadratum lateris EF, cuius radix $2^p4'\,\qfrac{3}{4}$ est quantitas lineae EF ambo centra coniungentis. Ea ratione autem, qua quadrans circuli triangulum rectangulum ESF circumdantis $90^\circ$ complectitur, et semidiametrus $60^p$, erit arcus EF circiter $1^\circ59'$\PrNote{3}{44}{Plato male $1^\circ58'$; \Name{Ibn Yūnus} (apud \Name{Caussin}, \textit{Le livre de la grande table Hakémite}, in Notices et extraits des mss. de la Bibl. Nation., t. VII, Paris 1804, p. 155) scribit: « al-Battānī aequationem totam Solis calculavit, invenitque $1^\circ59'10''$ esse ». \Name{Halley} p. 917, et \Name{Delambre}, \textit{Astr. moyen âge}, p. 36, qui hodiernis tabulis trigonometricis usi sunt, invenere quoque $1^\circ59'10''$. Codicis lectio igitur bona est; in tabulis aequationis Solis (fol. 191,r.) re vera maxima aequatio est $1^\circ59'10''$.}; et \Ln{15}haec est maxima anomalia motus Solis per has observationes manifesta (\Go{la-A28b}{\textit{b}}).
\LFig{\begin{tikzpicture}[x=0.640mm,y=-0.640mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\draw (47.7,48.1) circle[radius=44.8] (36.7,39.2) circle[radius=26.8];
\draw (47.7,3.3)--(47.7,92.9) (2.9,48)--(92.6,48.1) (36.6,12.4)--(36.6,66) (9.9,38.9)--(63.5,39.2) (13.1,19.7)--(47.7,48.1) (11.6,38.9)--(11.6,48) (36.6,14.7)--(47.7,14.7);
\node[anchor=center] at (50.2,6.8) {A};\node[anchor=center] at (50.8,12.3) {P};\node[anchor=center] at (36.8,9.6) {K};\node[anchor=center] at (34,15.2) {Q};\node[anchor=center] at (11.2,18) {H};\node[anchor=center] at (20.4,21.8) {T};\node[anchor=center] at (38.8,37) {F};\node[anchor=center] at (7.8,38) {L};\node[anchor=center] at (12.4,36.4) {G};\node[anchor=center] at (66.6,39) {N};\node[anchor=center] at (5.6,50.6) {B};\node[anchor=center] at (16.4,50.6) {R};\node[anchor=center] at (34,50.6) {S};\node[anchor=center] at (50.4,50.6) {E};\node[anchor=center] at (95.6,48.2) {D};\node[anchor=center] at (36.8,69) {M};\node[anchor=center] at (50.6,65.6) {Y};\node[anchor=center] at (50.4,90) {C};
\end{tikzpicture}}

Nunc in quantitatem arcus BH eclipticae inquiramus; qua cognita, etiam arcus HA reliquus\Ar{67} notus erit. Punctum T est locus apogei in circulo Solis excentrico; nam, si lineam EF, ambo centra coniungentem, usque ad eclipticam producimus, ipsa circulum KLMN in T, et circulum eclipticae in H secat. Necesse est ut rationem lineae EF ad semidiametrum EH cognoscamus,\Ln{20} nec non quantitatem arcus BH eclipticae. Iam vidimus lineam EF $2^p4'\,\qfrac{3}{4}$ complecti ea ratione qua semidiametrus $60^p$ continet; eadem ratione igitur linea EH, quae, ut EB, semidiametrus est, lineam EF 28 vicibus et $\qfrac{5}{6}$ fere continebit. Quoniam linea FS, ut diximus, [$0^p16'45''$] est, si linea EF $60^p$ ponatur, erit iuxta hanc rationem linea FS circiter $8^p4'$; hoc enim invenitur si $28\,\qfrac{5}{6}$ vicibus [$0^p16'45''$] \Ln{25}multiplicantur. --- Aut, si mavis, lineam FS in semidiametrum EH multiplica; invenies $16^p45'$, quae, per lineam EF scilicet per $2^p4'\,\qfrac{3}{4}$ divisa, dabunt $8^p4'$, quod est [sinus] anguli BEH; arcus igitur BH $7^\circ43'$ circiter continet. Itaque \Ln{30}manifestum est punctum T apogei in excentrico, a puncto solstitii aestivi versus partem anteriorem signorum $7^\circ43'$ distare, scilicet $82^\circ17'$ ab initio Arietis esse. Hoc invenire volebamus. Observatio iuxta quam hunc calculum fecimus, \Ln{35}anno 1194 aerae Dhū ’l-qarnayn\PrNote{4}{44}{Incipit, iuxta usum auctoris nostri, die 1 Septembris 882 post Chr. n.} fuit, quo iter Solis ab initio Arietis ad initium Cancri et ad initium Librae observavimus (\Go{la-A28c}{\textit{c}}).

Restat nunc nobis ut hanc anomaliam ad gradus eclipticae distribuamus, et portiones eius quae ad singulos gradus pertinent in tabulis \Nal{45}describamus, ut facile possit aequatio motus Solis inveniri. Ostendit Ptolemaeus\PrNote{1}{45}{\textit{Almag.} III, 3, 4 et 5 (ed. Halma, t. I, p. 170--183, 183--190, 190--199); quoad Solem tamen hypothesim excentrici commodiorem censet.} motus varios\Ar{68} duobus modis effingi posse; quorum alter est ut ponatur planetam habere circulum eclipticae concentricum, super quem alius circulus sit, cuius centrum circumferentiam primi percurrat. Hic secundus circulus est circulus minor, Terram non ambiens, cuius centrum circulus \Ln{5}maior rotare facit versus partem successionis signorum iuxta quantitatem motus longitudinalis planetae versus partem in quam signa succedunt. Sidus ipsum in epicyclo, qui est circulus minor, versus praecedentem aut versus subsequentem partem movetur; aut circulus minor planetam versus alterutram partem rotare facit. Hic est motus anomaliae quae ad planetam pertinet. --- Alter explicandi modus est ut ponatur sidus habere circulum concentricum eclipticae,\Ln{10} et alterum excentricum sed illi aequalem, qui eum duobus locis secet Planeta est in excentrico, sive hic eum movet, sive ipse in excentrico movetur. --- Utraque ratio anomaliam pariter explicat; nos a prima incipiemus.

Circulum ABCD eclipticae circa centrum E describamus; sit A, initio, centrum epicycli HF\PrNote{2}{45}{Cod. et Plato HFT; in eorum figura enim punctum T ponitur loco intersectionis epicycli et circuli magni, inter A et D. Sed ex iis quae sequuntur patet T esse punctum circuli magni indicans directionem apogei.}. Diametrum AC usque ad H producamus, quod est punctum apogei in epicyclo; sit F \Ln{15}locus Solis in epicyclo, et ab eo perpendicularem supra lineam AH usque ad punctum M ducamus; denique lineam AF signemus, lineae AH aequalem, nam ambae sunt semidiametri epicycli. Ob ea quae in hoc ipso capite iam diximus, patet eam $2^p4'\,\qfrac{3}{4}$ complecti, ut semidiametrum EF epicycli in figura praecedenti. Quo cognito, motum Solis in epicyclo versus partem contrariam successioni signorum observa, vel quantitatem qua epicyclus motu medio \Ln{20}diurno Solem versus illam partem movet, iuxta rationem qua circumferentia epicycli in $360^\circ$ dividitur. Motus medius Solis, qui observationibus invenitur, est motus centri epicycli versus \Ar{69}partem successionis signorum; et hic motus quoque ea ratione ponitur qua circulus ABCD $360^\circ$ complectitur.

Arcus HF, qui est arcus epicycli inter locum Solis et punctum apogei, $30^\circ$ contineat e \Ln{25}gradibus quorum epicyclus 360 continet. Lineam EF in hac figura ducamus; et in arcum lineae FM, qui est variatio motus Solis eo loco, inquiramus. Linea EA, semidiametrus circuli concentrici eclipticae, 60 partes habet ex iis quarum diametrus AC 120 continet; linea igitur EH, quae centrum circuli parecliptici\PrNote{3}{45}{Scilicet paralleli seu concentrici eclipticae. Cum nullum habeat nomen apud scriptores nostrates, ita verto Arabicum \textit{al-mumaththal bi falak} \textit{al-burūǵ} « similem factum eclipticae » seu \textit{al-mumaththal} tantum, qui apud Ptolemaeum interdum \Gr{ὁ ὁμόκεντρος τῷ κόσμῳ κύκλος} « circulus mundo concentricus » vel \Gr{ὁ ὁμόκεντρος τῷ διὰ μέσων τῶν ζωδίων κύκλος} « circulus concentricus circulo per medium signorum transeunti » (i. e. eclipticae) vocatur. In astronomia Syriaca Barhebraei vertenda, \Name{Nau} eum \textit{intersphère de la similitude} appellat; \Name{Golius}, in versione al-Farghānī, et \Name{Sédillot}, in versione Ulugh Beg, \textit{sphaeram} vel \textit{circulum homocentricum}. --- Est circulus concentricus eclipticae in cuius plano iacet; descriptus est in superficie sphaerae Solis vel planetarum, \textit{al-mumaththal} quoque vocata, quae est corpus solidum, concentricum eclipticae, duabus superficiebus parallelis contentum, quarum exterior superficiem exteriorem sphaerae circuli excentrici (deferentis) in puncto apogeo excentrici tangit; interior superficiem interiorem sphaerae excentrici in perigeo. --- Movetur ut signa zodiaci ob praecessionem moventur, ab ortu ad occasum.} cum apogeo epicycli coniungit, $62^p4'45''$ erit. Et quia triangulum FMA est rectangulum, quadratum lineae AF erit ut summa quadratorum \Ln{30}AM, FM; angulus autem MAF\PrNote{4}{45}{Cod. HEF.} notus est, ergo etiam linea FM est nota, a qua deinde cognoscitur\Nal{46} reliquum latus AM trianguli, quod est [cosinus] arcus FH et anguli FAH\PrNote{1}{46}{Cod.: « quod est quod angulo FAH et arcui FH deest ad quadrantem perficiendum ».}. Igitur est etiam linea EM nota. Cum triangulum FME rectangulum sit, eius hypotenusa EF cognoscitur, ex qua linea FM deprehenditur; arcus autem super FM est arcus anomaliae.

Si, ut posuimus, arcus FH $30^\circ$ complectitur, eius sinus erit 30 partium, e partibus quarum\Ln{5} semidiametrus AF 60 continet; sed ea ratione qua linea AF $2^p4'45''$ complectitur, erit linea FM $1^p2'22''\,\qfrac{1}{2}$\PrNote{2}{46}{Pro $22''$ Plato habet $55''$. Persaepe in Platonis editione pro 2 legitur 5, qui error codicibus Latinis vel editoris incuriae tribuendus est.}, reliqua igitur AM $1^p48'2''$, et linea EM\PrNote{3}{46}{Codex EF.} $61^p48'2''$\PrNote{4}{46}{Plato verba seqq. omittit et pro $2''$ habet $35''$.}; unde patet [lineam EF] $61^p48'35''$ circiter esse (\Go{la-A28d}{\textit{d}}). Sed ex partibus quarum linea EF 60 tantum habet, linea FM $1^p0'33''$\PrNote{5}{46}{Plato $1^\circ33'$.} continebit, et arcus super eam positus $0^\circ57'49''$ circiter; et haec est quantitas anomaliae motus Solis, scilicet arcus HF. Est igitur arcus TA eclipticae \Ln{10}$29^\circ2'11''$, qui antea $30^\circ$ erat; nam epicycli centrum a T ad A motum est ut Sol in epicyclo a H ad F.
\LFig{\begin{tikzpicture}[x=0.670mm,y=-0.670mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\draw (57.9,61.9) circle[radius=35.1] (57.6,26.7) circle[radius=15.6] (23.2,57.5) circle[radius=15.7];
\draw (57.6,11.1)--(58.1,97) (57.6,12.9)--(65,12.9) (57.6,26.7)--(65,12.9)--(57.9,61.9) (7.5,56)--(57.9,61.9)--(36.4,49.1)--(23.2,57.5) (36.4,49.1)--(34.9,59.2);
\draw[densely dashed] (33.8,87.3)--(82.3,36.6);
\node[anchor=center] at (57.6,8) {H};\node[anchor=center] at (66.4,9.8) {F};\node[anchor=center] at (54.4,15) {M};\node[anchor=center] at (55.4,29.6) {A};\node[anchor=center] at (85.3,35.2) {T};\node[anchor=center] at (27.8,39.8) {I};\node[anchor=center] at (37.6,46.4) {G};\node[anchor=center] at (4.9,56) {Q};\node[anchor=center] at (20.6,60.2) {B};\node[anchor=center] at (33.8,62) {K};\node[anchor=center] at (40.8,62.6) {P};\node[anchor=center] at (60.8,63.4) {E};\node[anchor=center] at (95.6,63.4) {D};\node[anchor=center] at (31.6,90) {N};\node[anchor=center] at (58.2,100.6) {C};
\end{tikzpicture}}

Nunc epicyclum GQP consideremus, cuius centrum est B; locum Solis G ponamus, sitque\Ar{70} arcus QG\PrNote{6}{46}{Cod. QM.}, quem Sol a puncto Q apogei percurrit, $150^\circ$\PrNote{7}{46}{Male Plato 120.}; remanent igitur $30^\circ$ arcui PG, qui a loco Solis ad punctum perigei porrigitur. Lineam EG et perpendicularem GK ducamus;\Ln{15} patet triangula BKG et GKE rectangula esse, et latera BG, BE haud ignota; nam BG est semidiametrus epicycli\PrNote{8}{46}{Cod.: eclipticae.}, et BE semidiametrus circuli eclipticae. Angulus et arcus GP dati sunt; perpendicularis GK et reliqua linea BK notae; [ergo etiam lineae KE et EG cognoscuntur]\PrNote{9}{46}{Addidi, Platonem sequens; sed additio non est necessaria.}. Cum arcus GP, ut posuimus, $30^\circ$ contineat, eius sinus quoque $30^p$ \Ln{20}erit; arcus autem complementaris, qui super KB est, sinum habebit $51^p57'41''$\PrNote{10}{46}{Partes apud Plat. $59^p$.}. --- At ex partibus quarum linea BG $2^p4'\,\qfrac{3}{4}$ habet, perpendicularis KG $1^p2'22''\,\qfrac{1}{2}$\PrNote{11}{46}{Deest $\qfrac{1}{2}$ in cod.; Plato pro $22''$ habet $55''$ (cfr. adnot. 2).} continebit; remanet linea KB $1^p48'2''$, qua \Ln{25}re EK fere $58^p11'58''$, et EG fere $58^p12'$ $34''$\PrNote{12}{46}{Plato $58^p7'34''$.} continebit (\Go{la-A28e}{\textit{e}}). Sed ex partibus quarum EG 60 habet, cathetus KG $1^p4'17''$\PrNote{13}{46}{Secundae apud Platonem $13''$.} complectetur, et arcus super eam positus $1^\circ1'24''$\PrNote{14}{46}{Plato $1^p4'54''$.}, iuxta rationem qua circulus \Ln{30}triangulum rectangulum BKG circumdans in $360^\circ$ dividitur. Et hic est arcus anomaliae, scilicet arcus PG. Qua re arcus NB\PrNote{15}{46}{Cod. IB (\AR{ى} I pro \AR{ن} N); Plato GB. In figura codicis et Platonis punctum N lineaque NT desunt; punctum T vero, ut supra notavi, perperam prope locum intersectionis epicycli HF et eclipticae collocatum.} eclipticae, quem cognoscere volebamus, $31^\circ$ $1'24''$\PrNote{16}{46}{Minuta in cod. $4'$; Plat. $1^\circ4'54''$.} complectetur.

\Nal{47}Dicit [auctor]: Nunc aliter haec explicabimus. Circa centrum E et diametrum AC, sit circulus eclipticae ABC; circa centrum H, excentricus FMG; et diametrus AC per ambo \Ar{71}centra transeat. Erit F punctum apogei in circulo parecliptico, G perigei. Initio locum Solis in excentrico in M esse ponamus, et arcum FM excentrici, quem Sol iam percurrit, $30^\circ$ complecti;\Ln{5} angulus FHM erit quoque $30^\circ$. Lineam EH, ambo centra coniungentem, iam vidimus $2^p4'\,\qfrac{3}{4}$ esse. Semidiametrum HM excentrici et lineam EM ducamus, HM usque ad punctum L quo cum perpendiculari LE convenit protrahentes. Triangulum HLE rectangulum est; eius angulus LHE aequat angulum datum FHM; arcus super EL, ex circulo triangulum HLE circumdanti, si circumferentia $360^\circ$ continet, $30^\circ$ complectetur, eiusque sinus $30^p$ quoque ex \Ln{10}partibus quarum linea HE inter ambo centra 60 habet. Remanebit linea LH, quadrantem perficiens, $51^p57'41''$, nam arcus complementaris LH $60^\circ$ continet. Sed ea ratione qua linea HE inter ambo centra $2^p4'\,\qfrac{3}{4}$ complectitur, linea EL $1^p2'22''\,\qfrac{1}{2}$\PrNote{1}{47}{Secundae apud Platonem $55''$.} erit, et linea LH, quadrantem perficiens, $1^p48'2''$; itaque linea tota LM $61^p48'2''$. Triangulum MLE rectangulum est; eius hypotenusam EM $61^p48'35''$ esse vidimus. Sed ratione qua lineae EM $60^p$ tribuuntur, \Ln{15}EL est $1^p33'$\PrNote{2}{47}{Cod. « unius partis et trium ac triginta secundarum ».}, et arcus super eam $0^\circ57'49''$, cum circulus triangulum HLE circumdans $360^\circ$ sit. Arcus igitur AB eclipticae $29^\circ2'11''$ fere remanebit.

Item Solem in puncto D excentrici esse ponamus, arcumque FD\PrNote{3}{47}{Cod. AD. Postea Plato 120.} $150^\circ$ complecti; reliquus arcus DG, inter locum Solis et perigeum, $30^\circ$ erit. Lineas EK et HD, quarum utraque est sui circuli semidiametrus, ducamus; item perpendicularem ES. Triangulum HSE rectangulum\Ln{20} est; latus EH, ambo centra coniungens, latus ES, angulus DHG\PrNote{4}{47}{Cod. HDG.} nota sunt; erunt ergo nota latus HS et angulus HES\PrNote{5}{47}{Cod. HS.}. Cognoscuntur igitur quoque linea DG et hypotenusa ED trianguli rectanguli ESD. Cum vero datus arcus DG et datus angulus GHD $30^\circ$ sint ut diximus, eorumque sinus $30^p$ pariter, arcus quoque ES circuli triangulum rectangulum ESH circumdantis complectetur $30^\circ$ ex partibus quarum totus ille circulus $360^\circ$ habet, et eius sinus, \Ar{72}\Ln{25}nempe cathetus ES, $30^p$ quoque e partibus quarum linea EH, semidiametrus huius circuli, $60^p$ complectitur. Sed ratione qua lineae EH $2^p4'\,\qfrac{3}{4}$ tribuuntur, cathetus ES erit $1^p2'22''\,\qfrac{1}{2}$\PrNote{6}{47}{Secundae apud Platonem $55''$.}; qua re latus SH $1^p48'2''$ remanebit. Semidiametrus HD excentrici $60^p$ continet, de quibus si SH dematur, remanent \Ln{30}lineae SD $58^p11'58''$; igitur hypotenusa ED trianguli rectanguli ESD erit circiter $58^p12'32''$\PrNote{7}{47}{Plato $58^p15'34''$. Cfr. adnot. \textit{e} huius capitis.}. Sed ex partibus quarum linea ED 60 habet, cathetus ES $1^p4'17''$ complectetur, et arcus super \Ln{35}eam, qui est quantitas anomaliae, $1^\circ1'$ $24''$\PrNote{8}{47}{Cod. $1^\circ4'24''$; Plato $1^\circ4'54''$.}: arcus igitur KC eclipticae, $31^\circ$ $1'24''$\PrNote{9}{47}{Cod. $1^\circ1'24''$; Plato $31^\circ4'54''$.} circiter erit. Haec de anomalia sufficiunt, quam explicare volebamus.
\LFig{\begin{tikzpicture}[x=0.740mm,y=-0.740mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\draw (40.7,35.7) circle[radius=32.8] (60.7,35.7) circle[radius=32.8];
\draw (7.9,35.8)--(93.5,35.5) (10,46.6)--(58.4,29.7)--(60.5,35.8)--(58.4,41.8) (10,46.6)--(60.5,35.8) (40.4,35.7)--(71.4,46.5) (60.5,35.8)--(84,58.2);
\node[anchor=center] at (5,35.8) {F};\node[anchor=center] at (25.2,33.4) {A};\node[anchor=center] at (39.6,33.2) {H};\node[anchor=center] at (58.6,26.8) {L};\node[anchor=center] at (62.6,33.4) {E};\node[anchor=center] at (75.6,33.2) {G};\node[anchor=center] at (96,35.6) {C};\node[anchor=center] at (13.4,48) {M};\node[anchor=center] at (26.8,45.4) {B};\node[anchor=center] at (57.2,44) {S};\node[anchor=center] at (74.2,45.4) {D};\node[anchor=center] at (87.2,59.4) {K};
\end{tikzpicture}}

Dicit [auctor]: Hunc motum ita ad \Ln{40}singulos gradus in tabulis a puncto apogei posuimus; similiter reperiuntur aequatio simplex \Nal{48}Lunae et aequatio media quinque planetarum, quae est semidiametrus eorum epicycli, cum eius sinus sumatur et eo modo dividatur.

Si id calculo reperire vis, gradus epicycli quos ab apogeo Sol, vel Luna, vel planeta percurrerit, scilicet anomaliam, observa; si gradus minus quam $180^\circ$ sunt, iis utere, sed si $180^\circ$ superant, eos de $360^\circ$ deme et residuum adhibe. Graduum alterutra via repertorum, si \Ln{5}minus quam $90^\circ$ sunt, sinum atque cosinum multiplica in semidiametrum epicycli sideris qui est totius aequationis sinus; ambo producta per semidiametrum divide, et quod ex divisione \Ar{73}cosinus provenerit adde $60^p$ scilicet semidiametro. Quadratum huius summae adde quadrato eius quod e divisione sinus exierit; huius summae radicem inveni. Deinde quod e divisione sinus provenerat, in semidiametrum multiplica, et productum per inventam radicem divide. --- \Ln{10}Si contra gradus adhibendi superant $90^\circ$, de iis $90^\circ$ deme; sinum et cosinum residui in semidiametrum epicycli multiplica et per semidiametrum divide; quod e sinu provenerit de $60^p$ deme; quadratum residui adde quadrato eius quod e cosinu exierit, et huius summae radicem inveni. Postea quod e divisione cosinus provenerat in semidiametrum multiplica, et productum per radicem inventam divide. --- Quod ex alterutra operatione tibi provenerit, in \Ln{15}arcum converte; arcus erit portio graduum ad anomaliam qua usus es pertinens, scilicet aequatio stellae (\Go{la-A28f}{\textit{f}}).

Semidiametrus epicycli Solis est $2^p4'45''$\PrNote{1}{48}{Cod. $5'$ pro $4'$.}; semidiametrus epicycli Lunae $5^p15'$\PrNote{2}{48}{Gradus in cod. $6^\circ$.}; Saturni $6^p29'50''$\PrNote{3}{48}{Secundae apud Plat. $7''$.}; Iovis $11^p30'0''$\PrNote{4}{48}{Secundae apud Plat. $5''$.}; Martis $39^p27'22''$\PrNote{5}{48}{Cod. $19^\circ25'22''$; minuta apud Plat. $55'$.}; Veneris $43^p9'0''$\PrNote{6}{48}{Plat. $44^\circ9'5''$.}; Mercurii $22^p30'30''$\PrNote{7}{48}{Gradus in cod. $29^\circ$.}. Hoc ex observationibus patuit et cum calculis congruit; idque, volente \Ln{20}Deo, est sinus aequationis mediae (\Go{la-A28g}{\textit{g}}).
\UnitHead{Caput XXIX}{29}{\Ln{25}De inaequalitate nychthemerōn et de aliorum in alia conversione.}{}{Caput XXIX. De inaequalitate nychthemer\81\115n et de aliorum in alia conversione.}

Dicit [auctor]: Plurimi homines et vulgus nychthemera existimant aequalia esse, et eorum quodque 24 horas amplecti; sed hoc haud verum est, nam nychthemerum medium est \Ar{74}ortus omnium 360 temporum aequatoris ab horizonte vel a circulo meridiano, eo addito quod \Ln{30}ex aequatoris temporibus ascendit cum 59 minutis quae Sol, motu suo medio, in nychthemero percurrit. Nychthemerum autem inaequale est ortus 360 temporum aequatoris, addito motu inaequali Solis in nychthemero, qui necessarie minor aut maior est quam $59'$.

Quoniam omni loco initium a circulo horizontis variat prout in illo variant ascensiones signorum, initium autem ab hora meridiana immobile est neque mutatur, ob aequalitatem \Ln{35}ascensionum signorum in circulo meridiano quolibet loco, in calculo stellarum earumque locorum initium diei non ponitur ab ortu vel occasu Solis, sed a tempore meridiei aut mediae noctis\PrNote{8}{48}{\textit{Almag.} III, 8 (ed. Halma, t. I, p. 208).} (\Go{la-A29a}{\textit{a}}).

Item quoniam omnes motus stellarum in tabulis nonnisi ad aequales dies supputantur, differentia inter nychthemera inaequalia et nychthemera media negligitur. In motu Solis et \Ln{40}reliquarum stellarum differentia tanta non est ut errorem sensibilem gignat; sed error manifestus\Nal{49} est in Luna, ob eius festinum cursum, ita ut fere dimidiae horae sit; nam interdum Lunae motus eo temporis spatio 18 minuta complectitur, cuius duplum est differentia inter maxima et minima nychthemera.

Haec differentia e duobus elementis constat, quorum alterum est inaequalitas motus Solis, \Ln{5}sive aequatio, alterum differentia transitus signorum per medium Caelum, quia non omnia illic eadem quantitate ascendunt. Quod maximi ex anomalia motus Solis provenit est fere $3^\circ\qfrac{1}{4}+$ $\qfrac{1}{10}$\PrNote{1}{49}{Male Plato $3^\circ\qfrac{1}{5}+\qfrac{1}{10}$, quod $3^\circ18'$ efficeret. --- In \textit{Almag.} III, 8 (ed. Halma t. I, 209) est $3^\circ\qfrac{2}{3}$; ibi enim excentricitas orbis solaris maior est quam apud al-Battānī.} [$=3^\circ21'$], quod e culminatione signorum $4^\circ\qfrac{1}{4}+\qfrac{1}{5}$\PrNote{2}{49}{\textit{Almag.} $4^\circ\qfrac{2}{3}$; differentia e diversa eclipticae obliquitate provenit.} [$=4^\circ27'$] circiter; summa igitur est $7^\circ48'$\PrNote{3}{49}{\textit{Almag.} $8^\circ\qfrac{1}{3}$ scilicet $\qfrac{1}{2}+\qfrac{1}{18}$ horae.}, quae $\qfrac{1}{2}+\qfrac{1}{50}$ horae aequinoctialis [$=0^h\,31^m\,12^s$] circiter efficiunt. Locus deminutionis fere a $\qfrac{2}{3}$\PrNote{4}{49}{\textit{Almag.} $\qfrac{1}{2}$.} Aquarii ad initium circiter Scorpionis porrigitur; locus augmenti \Ln{10}ab initio Scorpionis ad $\qfrac{2}{3}$\PrNote{5}{49}{\textit{Almag.} $\qfrac{1}{2}$.} fere Aquarii. --- In tabulis huius nostri libri nos motus medios descripsimus, ponentes locum Solis, iuxta eius motum medium, in $18^\circ19'$ [Aquarii], at secundum veracem motum apparentem in $20^\circ$ Aquarii. Et iuxta hoc nychthemerum reliqua nychthemera\Ar{75} anni in hoc libro supputa (\Go{la-A29b}{\textit{b}}).

Dicit [auctor]: Si vis dies inaequales convertere in dies medios, ad quos in tabulis sunt \Ln{15}motus medii descripti, sume gradus inter medium locum Solis datum et locum alterum ad quem Sol motu medio pervenerit (\Go{la-A29c}{\textit{c}}); item, per tempora ascensionum rectarum signorum, gradus inter primum locum verum et locum ad quem Sol motu vero pervenerit. Si numerus horum temporum numerum graduum motus medii superat, quanta pars unius horae aequinoctialis differentia sit, vide, et eam partem diebus inaequalibus datis adde. Si contra numerus \Ln{20}temporum minor est, eam partem de iis diebus deme. Exibunt dies medii, in quos dies inaequales dati convertendi erant, sive a meridie sive a media nocte calculus diei inchoatus est. --- Rem contrariam fac, si dies medios tabularum in dies inaequales convertere vis; idest partem illam diebus mediis adde vel de iis deme, prout numerus temporum minor vel maior fuerit. Invenies dies inaequales quaesitos.

\Ln{25}Iuxta hoc principium, in hoc nostro libro constitutum, numerus temporum semper minor erit a loco Solis dato usque ad terminum longi spatii temporis, in quo variatio apogei Solis, quod in ecliptica invenimus, crescet; qua re mutabitur quod ex inaequalitate motus Solis provenit. Et cum res ita sint ut diximus, loco medio Lunae in initio calculi 18\PrNote{6}{49}{Plato 58. --- Cur id fecerit explicatur in adnot. \textit{b} ad hoc caput.} minuta addidimus; portionem autem variationis nychthemerōn, quae ad singulos gradus signorum pertinet, \Ln{30}in tabulis ascensionum rectarum\PrNote{7}{49}{Fol. 179,r.--181,v.} descripsimus in columna quae ascensiones singulorum graduum sequitur. Si igitur quod vero gradui Solis respondet sumpserimus, et partem proportionalem unius horae aequinoctialis de diebus inaequalibus detraxerimus, remanebunt dies medii, ad quos in tabulis motus reperiuntur; si vero eam diebus mediis addiderimus, exibunt dies inaequales qui calculo deducuntur (\Go{la-A29d}{\textit{d}}).
\UnitHead{Caput XXX}{30}{\Nal{50}\Ar{76}\Ln{5}De sphaeris Lunae, de inaequalitate eius motus, de accretione et deminutione eius luminis, de causis eclipsium, atque de distantiis geocentricis, diametris et magnitudinibus amborum luminarium cum Terra comparatorum.}{}{Caput XXX. De sphaeris Lunae, de inaequalitate eius motus, de accretione et deminutione eius luminis, de causis eclipsium, atque de distantiis geocentricis, diametris et magnitudinibus amborum luminarium cum Terra comparatorum.}

\Ln{10}Dicit [auctor]: In motibus Lunae duae inaequalitates repertae sunt. Altera, per se simplex, temporibus syzygiarum, quae ob medium Solis et Lunae iter iuxta locum Lunae in epicyclo fiunt, apparet. Altera per elongationes Lunae a Sole deprehenditur, et primae inaequalitati ita adiungitur ut simul unam rem efficiant, sicut demonstrationibus geometricis cognoscitur.

Luna quatuor sphaeras [seu circulos] habere cogitetur; quorum primus concentricus et \Ln{15}similis sit eclipticae, eodemque motu sub ea absque ulla deviatione moveatur\PrNote{1}{50}{Eum infra \textit{pareclipticum} voco; cfr. p. 45, adn. 3.} --- Secundus ab eo in septentriones et meridiem versus deflectat, sed eandem magnitudinem idemque centrum ac ille habeat; maxima eius declinatio in utramque plagam versus sit fere $5^\circ$, quae est maxima distantia latitudinalis Lunae ab ecliptica. Motus huius circuli deflectentis [i. e. obliqui] quotidie sit 3 minutorum fere in partem contrariam successioni signorum; et hic est motus duorum \Ln{20}nodorum, quorum alter, a quo Luna in latitudine ad septentriones transit, \textit{Caput} vocatur, alter vero, a quo Luna ad meridiem transit, \textit{Cauda}. Hi nodi sunt loca ubi circulus deflectens circulum pareclipticum secat. --- Intra circulum deflectentem [seu obliquum] tertius reperiatur, qui excentricus sit, a deflectente pendat, eumque in puncto omnium altissimo, \textit{apogeo} appellato, contingat; ipse quotidie intra circulum deflectentem versus partem contrariam successioni \Ln{25}signorum $11^\circ12'$ circiter\PrNote{2}{50}{Nam motus apogei = duplus motus synodicus $-$ motus in latit. $+$ motus nodorum $=24^\circ$ $23'-13^\circ14'+0^\circ3'=11^\circ12'$.} moveatur. --- Quartus circulus sit epicyclus Lunae, cuius centrum in circumferentia excentrici quotidie $24^\circ23'$ fere\PrNote{3}{50}{Est duplus motus synodicus (vel relativus sive dupla elongatio.} ad successionem signorum moveatur,\Ar{77} ut sit initium motus a puncto apogei excentrici dato cum loco medio Solis. Centrum igitur epicycli bis in mense lunari in punctum apogei incidit; altera vice tempore mediae coniunctionis, altera tempore oppositionis; Luna autem quotidie in circumferentia epicycli \Ln{30}fere $13^\circ4'$\PrNote{4}{50}{Est motus diurnus anomaliae, quem \Name{Ptolemaeus} IV, 3 (ed. Halma t. I, p. 223) invenit esse $13^\circ3'53''56'''29^{\mathrm{IV}}38^{\mathrm{V}}38^{\mathrm{VI}}$.} versus partem contrariam successioni signorum movetur, incipiens a puncto apogei quod respectu centri excentrici consideratur. Et cum centrum epicycli super circumferentiam circuli deflectentis duobus memoratis temporibus incidat, nihil obstat quin epicycli centrum quotidie super circumferentiam deflectentis $13^\circ14'$ fere moveatur; et hic est motus Lunae in latitudine. Sed nodus eum versus partem contrariam successioni signorum minuit \Ln{35}tribus minutis memoratis, quae sunt motus circuli deflectentis; qua re motus Lunae in longitudine ad successionem signorum remanet $13^\circ11'$ fere in die. Motus in epicyclo est primus quem memoravimus.

Ex iis quae diximus patet motui Lunae nullam variationem ob excentricum his duobus temporibus contingere, nam in iis Luna a loco Solis medio vel huic opposito non recedit, et inaequalitas\Ln{40} simplex cum altera non commiscetur eo usque quo Luna a Sole non recesserit; et \Nal{51}in his distantiis ei altera tantum inaequalitas additur, quae ab excentrico iuxta Lunae a Sole elongationem oritur.
\LFig{\begin{tikzpicture}[x=0.680mm,y=-0.680mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\draw (50.6,57.2) circle[radius=43.9] (50.6,49.5) circle[radius=36.2] (50.6,13.3) circle[radius=9.4] (50.6,85.6) circle[radius=9.4] (25.6,75.4) circle[radius=9.4];
\draw (50.6,13.3)--(50.6,101.1) (39,1.8)--(50.6,57.6)--(24.9,92.4) (50.6,13.3)--(41.4,15.8) (50.6,49.4)--(25.6,75.4)--(17.2,79) (50.6,65)--(25.6,75.4)--(17.9,81) (25.6,75.4)--(54.3,54.4)--(50.6,49.4) (50.6,57.6)--(39.6,88.4) (50.6,85.6)--(41.8,82.4);
\node[anchor=center] at (50.8,10.4) {A};\node[anchor=center] at (39.4,17.8) {H};\node[anchor=center] at (53.6,24.8) {G};\node[anchor=center] at (53.4,47.4) {F};\node[anchor=center] at (56.8,53.2) {L};\node[anchor=center] at (53,58.8) {E};\node[anchor=center] at (53.8,64.6) {F$'$};\node[anchor=center] at (4.9,49.4) {B};\node[anchor=center] at (96.8,53.6) {D};\node[anchor=center] at (26,72) {M};\node[anchor=center] at (36,68.2) {R};\node[anchor=center] at (54,73.2) {G};\node[anchor=center] at (14.6,77.8) {H};\node[anchor=center] at (17,83) {G};\node[anchor=center] at (33.4,84.6) {K};\node[anchor=center] at (39.8,81) {H};\node[anchor=center] at (52.8,82.8) {P};\node[anchor=center] at (23.6,95.8) {N};\node[anchor=center] at (52.6,97.2) {S};\node[anchor=center] at (50.2,104.2) {C};
\end{tikzpicture}}

Haec est imago quatuor sphaerarum Lunae, ad demonstrationem geometricam inserviens.

Dicit [auctor]: Circa centrum E sit \Ln{5}circulus pareclipticus\PrNote{1}{51}{Vide supra pag. 50, adn. 1.} ABCD, qui eodem tempore sit etiam circulus deflectens [i. e. obliquus]; similiter sphaerae continget quae circa eius polos revolvitur. Diametrum AS ducamus, in cuius puncto F sit centrum excentrici\Ln{10} AMP, radio FA descripti. Arcus AM \Ar{78}sit motus epicycli a puncto A, apogeo et loco Solis, usque ad M, quod centrum epicycli GHRK ponamus. [Punctum F′ in diametro ita signetur ut sit EF′ = EF]. Lineas\Ln{15} EMG, F′MH\PrNote{2}{51}{Cod. et Plato: EMH, FMG.} ducamus; erit G\PrNote{3}{51}{Cod. et Plato H.} locus apogei in epicyclo, ut centro E Terrae et eclipticae apparet; H\PrNote{4}{51}{Cod. et Plato G.} locus veri apogei qui ex puncto F′\PrNote{5}{51}{Cod. et Plato: « ex centro F scilicet ex centro excentrici ». Punctum F′ apud eos deest.} conspicitur. Patet arcum HG esse differentiam [i. e. aequationem]\Ln{20} motus anomalistici Lunae in in epicyclo, quae in tertia columna tabularum aequationis Lunae\PrNote{6}{51}{Fol. 189,v. et sqq; sed est tertia columna tantum si columna aequationis Solis non computetur.} describitur. In epicyclo Luna a G ad H, postea ad R moveatur, denique ad K perveniat. Lineam [E]KN, epicyclum tangentem, ducamus; item MK [perpendicularem], quae erit semidiametrus epicycli [a Sole] declivis quantitate qua centrum epicycli a puncto A excentrici deflectit. Quoniam Luna est \Ln{25}in linea epicyclum tangente, haec semidiametrus epicycli [vel angulus MEK ab eadem subtensus] est summa inaequalitatis simplicis et alterius inaequalitatis, quae iuxta elongationem Lunae a puncto A Solis determinatur (\Go{la-A30a}{\textit{a}}). --- Ut ex hac figura patet, Luna stante in prima medietate GHR epicycli, locus verus Lunae in ecliptica, qui a centro E videtur, minor est loco medio eius in longitudine, qui est centrum epicycli; aequatio igitur de medio motu \Ln{30}Lunae demitur, si anomalia minor quam $180^\circ$ est. Cum autem Luna in altera medietate RKG sit, eius locus verus locum medium in ecliptica superat; qua re, anomalia $180^\circ$ excedente, aequatio, si Deus vult, motui medio Lunae est addenda.

Aequatio simplex, quae temporibus syzygiarum apparet et in hoc nostro libro in secunda columna tabularum aequationis\PrNote{7}{51}{Fol. 189,v. et seqq.; sed est secunda columna tantum si columna aequationis Solis vel columna numerorum non computetur.} describitur, iam diximus quo modo numeris supputetur, \Ln{35}eadem via quam secuti sumus in calculanda et in tabulis describenda aequatione Solis\PrNote{8}{51}{Cap. XXVIII.}. Maxima quantitas, quam haec simplex inaequalitas Lunae attingere potest, est $5^\circ1'$\PrNote{9}{51}{Sunt numeri Ptolemaei.}, cuius sinus, qui tunc erit semidiametrus epicycli, $5^p\qfrac{1}{4}$ fere complectitur; talis enim est ratio 60 partium semidiametrum efficientium ad $5^p\qfrac{1}{4}$. Id Ptolemaeus\PrNote{10}{51}{\textit{Almag.} IV, 5 (ed. Halma, t. I, pag. 244--260).} declaravit et probavit eclipsibus \Nal{52}lunaribus, in quibus necessarie locus verus Lunae loco vero Solis in ecliptica opponitur; qua \Ar{79}re elongatio inter locum Lunae iuxta eius motum medium, et gradum gradui vero Solis oppositum, erit inaequalitas simplex motus Lunae iuxta eius locum in epicyclo. --- Nos quoque multas eclipses lunares observavimus, earum tempora et medium diligentissime investigavimus, \Ln{5}et quantitatem huius simplicis inaequalitatis ut diximus reperimus (\Go{la-A30b}{\textit{b}}).

Maximam quantitatem alterius inaequalitatis, contingentis ob elongationem Lunae a Sole, fere $2^\circ\qfrac{2}{3}$ attingere invenerunt\PrNote{1}{52}{Ita \textit{Almag.} V, 3 (ed. Halma t. I, p. 293--206).}, quibus si $5^\circ1'$ simplicis inaequalitatis addantur, $7^\circ40'$ circiter proveniunt. Hoc evenit cum epicycli centrum sit in P, quod ab A quantitate [dimidii] excentrici distat\PrNote{2}{52}{Plato: « punctum P, quod est egressi circuli longitudinis propior », i. e. perigeum excentrici. Sensus cum verbis codicis optime convenit.}; tunc semidiametrus epicycli [a loco Solis] declivis, erit fere $8^p$, quae \Ln{10}sunt sinus iis $7^\circ\qfrac{2}{3}$ respondens.

Ex iis quae diximus consequitur lineam EF, ambo centra coniungentem, $10^p19'$\PrNote{3}{52}{Plato $10^\circ18'$; demonstratio et numeri sequentes reperiuntur in \textit{Almag.} V, 4 (ed. Halma, t. I, p. 296--297).} esse; idque hoc modo demonstratur. Circa centrum A, apogeum excentrici, epicyclum HG describamus; lineam tangentem EH, et lineam AH ducamus. Quoniam Luna in linea tangente est, inaequalitas simplex tota perficitur, quam $5^\circ1'$ esse vidimus e partibus quarum quatuor anguli\Ln{15} recti 360 continent; eius sinus igitur $5^p15'$\PrNote{4}{52}{Minuta in cod. $25'$.} iuxta rationem qua semidiametrus in 60 partes dividitur, ut semidiametrus circuli qui in hac figura excentricum repraesentat. --- Circa centrum P, perigeum excentrici, epicyclum HG describamus, et lineam tangentem EH atque lineam PH ducamus. Quoniam Luna in puncto H, scilicet in linea tangente, est, ambae inaequalitates perficiuntur, quarum summa $7^\circ40'$ complectitur, et sinus summae $8^p$ fere continebit, \Ln{20}iuxta rationem qua quatuor anguli recti $360^\circ$ efficiunt, et semidiametrus, idest EA, in 60 partes dividitur. --- Linea PH aequalis est lineae AH, quam $5^p\qfrac{1}{4}$ esse vidimus, si $60^p$ semidiametro EA tribuantur; sed quia centrum epicycli in locum venit quo, ob proximitatem puncti E, --- quod est centrum Terrae et locus veri aspectus, --- dimensio mutari debet, id quod ex observatione apparet fiet $8^p$ circiter secundum rationem qua EA $60^p$ complectitur; sed iuxta \Ar{80}\Ln{25}rationem qua $8^p$ in $60^p$ convertuntur, $5^p\qfrac{1}{4}$ fient $39^p22'$. Et haec est quantitas lineae EP, centrum Terrae cum perigeo excentrici coniungentis. Similiter ut $8^p$ in $5^p\qfrac{1}{4}$ convertuntur, $60^p$ fiunt $39^p22'$. Si linea EP, quam $39^p22'$ esse vidimus, lineae EA, $60^p$ complectenti, addatur, summa $99^p22'$ erit diametrus tota excentrici, cuius dimidia pars $49^p41'$ attinget. [Qua re excentricitas $10^p19'$ complectitur ex partibus quarum AE $60^p$ continet]\PrNote{5}{52}{Addidi, Platonem et Ptolemaeum sequens.}.

\Ln{30}Cognita semidiametro epicycli iuxta eius declivitatem\PrNote{6}{52}{I. e. iuxta elongationem centri epicycli a Solis loco.} respectu Solis, et cognita etiam excentricitate atque semidiametro excentrici, restat nobis ut arcum HG, in tertia\PrNote{7}{52}{Si columna numerorum singulorum, vel columna Solis non computetur.} columna descriptum, supputemus et exponamus quanta fiat summa aequationis simplicis et alterius in locis inter duas longinquitates, eo modo qui in tabulis descriptus est in quarta et quinta\PrNote{8}{52}{Quinta et sexta.} columna; et, quod ad quartam columnam attinet, cum hi $2^\circ40'$ fient $60'$ quae in quinta columna\Ln{35} notantur, videamus quantum ex iis coadunetur, et quae sit eius ratio ad 60\PrNote{9}{52}{\Name{Schiaparelli} duce, interpretandum videtur: « et quoad quartam columnam, exhibetur in ea pars proportionalis ad 60 sumenda de numeris qui in quinta columna notantur ».}. Haec omnia, ut nunc docebimus, cognoscuntur.

\Nal{53}Lineam ME\PrNote{1}{53}{Vide figuram pag. 51. --- Iisdem numeris demonstratio legitur in \textit{Almag.} V, 7 (= ed. Halma, t. I, p. 313--314).} usque ad L producamus, et L cum F coniungamus\PrNote{2}{53}{FL est perpendicularis ad KL.}; in triangulo MLF latera proportionalia\PrNote{3}{53}{Interpretandum videtur: « proportiones laterum sunt notae ».}, anguli noti sunt. Arcum AM, ut Ptolemaeus statuit, $120^\circ$ ponamus\PrNote{4}{53}{Non arcum AM, sed angulum AEM Ptolemaeus $120^\circ$ complecti statuit; arcus AM subtendit angulum AFM maiorem quam AEM (\Name{Schiaparelli}).}, quae est dupla elongatio Lunae a Sole. Quoniam rationem sinuum ad semidiametrum\PrNote{5}{53}{Plato addit: « et ad quadrantem circuli ».} referimus, angulus EFL\PrNote{6}{53}{Cod. et Plato, ut parum infra, AEM.} $30^\circ$, eiusque complementum FEL $60^\circ$ continebit, iuxta rationem qua \Ln{5}circulus triangulum FEL circumdans $360^\circ$ complectitur. Sinus anguli EFL\PrNote{7}{53}{Cod. et Plato, ut supra, AEM.} $30^p$ quoque erit, et sinus anguli FEL circiter $51^p58'$\PrNote{8}{53}{Codex $11^p18'$.} ex partibus quarum linea EF 60 continet; sed si huic lineae $10^p19'$ tantum\PrNote{9}{53}{Est excentricitas paulo antea reperta.} tribuantur, linea EL $5^p10'$, linea FL $9^p16'$\PrNote{10}{53}{Plato $18^p56'$.} circiter fiet. Cum in figura linea EKN epicyclum tetigerit, et locus Lunae in epicyclo fuerit punctum K, erit id maximum quod attingit summa primae inaequalitatis et secundae. Cum autem semidiametrus\Ln{10} MK epicycli et semidiametrus FM excentrici notae sint, ex ratione FM et FL ratio lineae ML deprehendetur, eritque tota ML $48^p53'$; de qua, linea EL scilicet $5^p10'$ demptis, \Ar{81}remanet linea EM a centro [Terrae sive zodiaci] progrediens $43^p43'$. Semidiametrum MK epicycli vidimus $5^p15'$ esse: sed si lineae EM a centro [Terrae vel zodiaci] progredienti $60^p$ tribuantur, semidiametrus MK epicycli declivis [ab apogeo excentrici] $7^p12'$ circiter fiet, \Ln{15}et arcus MK super eam insistens $6^\circ54'$\PrNote{11}{53}{Gradus in cod. $5^\circ$.} fere continebit. De quo, si tota simplex inaequalitas, idest $5^\circ1'$, dematur, altera inaequalitas ei adiecta remanebit $1^\circ53'$; et si illi $2^\circ\qfrac{2}{3}$\PrNote{12}{53}{Maximae secundae inaequalitatis, cf. supra p. 52.} fiant $60'$, hi $1^\circ53'$ in partes sexagesimas $0^\circ42'38''$\PrNote{13}{53}{Pro $42'$ Plato semper 45.} convertentur, quae sub numero 120 in quarta\PrNote{14}{53}{Vel potius quinta, cfr. supra p. 51, adn. 6 et 7; p. 52, adn. 7 et 8.} columna reperiuntur. \textit{Hoc secundum rationem minutorum ad gradum, quae} \textit{est ratio $0^\circ42'38''$ ad $60'$. Si haec $0^\circ42'38''$ usque ad $60'$ crescunt, ea $1^\circ53'$ fiunt} \Ln{20}\textit{$2^\circ39'$, quae in quinta}\PrNote{15}{53}{Vel potius sexta.} \textit{columna sub numero 120}\PrNote{16}{53}{Sed in tabulis sub numero 110 reperiuntur.} \textit{leguntur} (\Go{la-A30c}{\textit{c}}).
\LFig{\begin{tikzpicture}[x=0.580mm,y=-0.580mm,line width=.5pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt,font=\small\bfseries\itshape}]
\draw (57.6,46) circle[radius=38.5] (21.8,60) circle[radius=13.7];
\draw (57.4,7.6)--(58,84.4) (57.6,46)--(21.8,60)--(59.4,54.5)--cycle (8.1,58.7)--(57.8,63.5)--(55.9,55) (21.8,60)--(8.2,62.1) (21.8,60)--(13.9,71.2);
\node[anchor=center] at (57.6,4.4) {A};\node[anchor=center] at (60.8,44) {D};\node[anchor=center] at (55,51.8) {E};\node[anchor=center] at (62.4,52.8) {K};\node[anchor=center] at (53.8,58.6) {S};\node[anchor=center] at (60.8,62.2) {F};\node[anchor=center] at (23.6,56.4) {B};\node[anchor=center] at (5.6,56.6) {H};\node[anchor=center] at (5.2,62.8) {G};\node[anchor=center] at (12,74.4) {M};\node[anchor=center] at (57.8,87.6) {C};
\end{tikzpicture}}

Nunc differentiam inter apogeum verum et apogeum medium\PrNote{17}{53}{In tabulis \textit{aequatio anomaliae} appellatur.}, idest arcum HG, cognoscamus. Elongatio Lunae a Sole, iuxta motum medium duplicatum, sit $90^\circ30'$, ut Ptolemaeus\PrNote{18}{53}{\textit{Almag.} V, 6 (ed. Halma t. I, p. 308--311).} in figura \Ln{25}ex qua id deprehenditur posuit; et motus Lunae in epicyclo a puncto A sit $333^\circ12'$. Ad haec explicanda hunc circulum ponamus.

Dicit [auctor]: Circa centrum D diametrumque AC sit excentricus ABC; E ponamus centrum eclipticae,\Ln{30} B centrum epicycli MGH. Lineas BM, EBG ducamus, BE usque ad K protrahentes, et K cum D coniungamus, ita ut angulus KDE sit dimidius gradus qui $90^\circ$ excedit; et arcus EK dimidium gradum\Nal{54} complectatur ex gradibus quorum circumferentia triangulum DKE circumdans 360 habet; eius sinus 0\textsuperscript{\textit{p}} 31′ 25″\PrNote{1}{54}{Plato 30.55.} erit ex partibus quarum semidiametrus ED 60 continet. Remanent \Ar{82}igitur angulus KED 89° 30′, arcus KD 89° 30′\PrNote{2}{54}{Plato semper 88° 30′.}, eiusque sinus 60\textsuperscript{\textit{p}}\PrNote{3}{54}{In tabulis sinuum 59\textsuperscript{\textit{p}} 59′ 52″.} fere. Sed si linea ED excentricitatis 10\textsuperscript{\textit{p}} 19′ ponatur, linea EK quinque fere minutorum, et linea KD 10\textsuperscript{\textit{p}} 19′ circiter \Ln{5}fiet. Deinde lineam EF ut ED ponamus, ES ut EK, SF ut DK. Lineam DB, quae a centro excentrici ad eiusdem circumferentiam protenditur, iam vidimus 49\textsuperscript{\textit{p}} 41′ esse ea ratione qua semidiametrus MB epicycli 5\textsuperscript{\textit{p}} 15′ est; ob ea quae diximus tota BK 48\textsuperscript{\textit{p}} 36′ erit, de qua si EK, scilicet 5 minuta, demitur, remanet linea EB 48\textsuperscript{\textit{p}} 31′. Quoniam ES etiam 5 minuta complectitur, erit SB 48\textsuperscript{\textit{p}} 26′\PrNote{4}{54}{Plat. 48\textsuperscript{\textit{p}} 56′.}; et ex ratione linearum SF, SB ratio lineae BF deprehenditur, \Ln{10}quae igitur 49\textsuperscript{\textit{p}} 31′ fere complectetur si SF circiter 10\textsuperscript{\textit{p}} 19′\PrNote{5}{54}{Plat. 10\textsuperscript{\textit{p}} 18′.} fuerit. Excrescente autem linea BF usque ad 60\textsuperscript{\textit{p}}, fiet SF circiter 12\textsuperscript{\textit{p}} 32′\PrNote{6}{54}{Plat. 12\textsuperscript{\textit{p}} 30′.}, et arcus super eam positus, si angulus rectus 90° continet, 12° 1′ fere; et haec est quantitas arcus HG. — Motus verus Lunae in epicyclo, ut a centro eclipticae conspicitur, a puncto G erit igitur 345° 13′; qua re, si dupla elongatio minor est 180° gradibus, arcus HG additur anomaliae in tabulis repertae; si contra \Ln{15}180° superat, arcus HG de anomalia illa demitur. Initio enim centrum epicycli inter punctum A excentrici et P, qui M sequitur, erit; postea in alterum semicirculum PA, qui a parte puncti D reperitur\PrNote{7}{54}{Hae litterae ad figuram pag. 51, non pag. 53, referuntur.}, transibit. Haec 12° 1′ in tertia\PrNote{8}{54}{Vel potius quarta.} columna, sub numero 90° 30′ inveniuntur.

Dicit [auctor]: Motum longitudinis Lunae ut in libro Ptolemaei ponitur invenimus, postquam\Ln{20} ei addidimus id quod motui Solis adiecimus; et hoc modo eum in tabulis descripsimus. Motus anomalisticus omnino est ut apud Ptolemaeum; sed motum latitudinis invenimus 27 minutis redundantem in libro Ptolemaei, qua re haec minuta per tempus inter eum et nos transactum divisimus et de motu latitudinis dempsimus; quod remansit in tabulis posuimus. Columnas ad elongationem duplicatam Lunae a Sole designandam nobis componere necesse \Ln{25}non fuit; quocumque tempore enim elongationem Solis a Luna iuxta eorum medium motum \Ar{83}scimus, qua duplicata utemus pro eo quod ex tabulis provenit, sine augmento vel deminutione. — Latitudinem Lunae usque ad 5 gradus fere pervenire reperimus eaque in septima\PrNote{9}{54}{Ita quoque in tabulis.} columna tabularum aequationis describitur; sed cum eius quantitas\PrNote{10}{54}{Cod. « anomalia eius » (\AR{حاصته}) pro « eius quantitate » (\AR{حصته}).} hoc nostro tempore [ab aerae Dhū ’l–qarnayn initio] $\qfrac{3}{4}$ unius gradus [veritatem] excederet, hoc de motu eius detraximus,\Ln{30} et remansit quod, Deo altissimo volente, eo loco invenies (\Go{la-A30d}{\textit{d}}).

Eclipsis lunaris causa haec est: cum Sol maior Terra sit, Terra autem maior quam Luna, radii Solis Terram involvunt et ab altera parte in aerem progrediuntur ut arbor pini, — qua re umbra Terrae \textit{umbra pinea} appellatur, — et ultra sphaeram Mercurii desinit (\Go{la-A30e}{\textit{e}}). Cum Luna per alterutrum nodum suae sphaerae transit tempore quo Soli opponitur, [centrum \Ln{35}eius orbis] fit centrum ipsum eclipticae, qua re [Luna] in zodiacum incidit et Solem de diametro sphaerae caelestis prospicit\PrNote{11}{54}{Cod.: « tempore eius oppositionis contra Solem fit centrum eclipticae, qua re in zodiacum incidit »; Plato: « cumque per alterum nodorum sui caeli praeventionis hora Luna transgreditur, eius centrum est centrum circuli signorum, et ipsa tunc in ipso eodem signorum cingulo consistit ». Textus, pag. 83, l. 7 ita restituatur: \AR{صار مركزه مركز فلك البروج}.}; tunc Luna caret latitudine qua a Sole declinet, et directionem\Nal{55} Solis quaerit. Terra autem, inter ambo luminaria interiecta, Lunam tegit, quae igitur in umbram pineam Terrae incidit, lumen suum amittit, et plus minusve occultatur prout eius iter [i. e. longitudo] plus vel minus [punctum] zodiaci appropinquat, in quo centrum umbrae reperitur. Si Luna latitudine omnino caret et in ipso nodo exstat, tempore mediae eclipsis \Ln{5}per lineam centri umbrae transit; eclipsis igitur omnium perfectissima ac longissima est, et Luna totum suum lumen amittit. Nam tota lux profecto tum habetur cum Sol super totum hemisphaerium lunare eum prospiciens incidit, quod fieri non potest nisi\PrNote{1}{55}{Plato: « nam totum lumen non amittet, nisi cum super illam sui circuli partem qui in ipsius directo fuerit, ceciderit, quod esse non potest, nisi ..... ».} Luna in diametro Solis sit, ita ut a Sole dimidia circumferentia distet; tunc vero Luna, [cum res sint ut ita diximus], est sub umbra in medio eclipsis. Sed si a via Solis in septentriones aut meridiem \Ln{10}versus declinat, inter ambo luminaria distantia semicirculo minor habetur, neque oppositio iuxta diametrum rectam fit; qua re cum Luna opponitur Soli ab eius via in latitudine declinans, eclipsis fit iuxta quantitatem huius latitudinis, usque ad latitudinem maximam cuius circulus circulum umbrae tangere possit.

Ex his patet reliquos planetas in oppositione Solis occultari non posse, nam umbra ad \Ln{15}eorum centra non pervenit; Mercurius autem a Sole nunquam ita recedit ut ei opponatur (\Go{la-A30f}{\textit{f}}), qua re in umbram de oppositione non incidit. Sed Luna reliquos planetas occultat, quando in longitudine et latitudine eius viam apparentem occupant; tunc enim Luna in lineam ab oculis ad planetam progredientem incidit. Planetae interdum alios [planetas] occultant, cum inferior \Ar{84}eorum sub superiore transeat eadem longitudine et latitudine.

\Ln{20}Si Terra Solem magnitudine aequaret, latitudo umbrae sibi ipsi aequalis ubique maneret, neque in aere terminaretur, sed ad infinitum procederet; eclipsis lunaris\PrNote{2}{55}{Addendum est « perfecta »; sin minus haud verum est.} semper eadem quantitate sive in inferiore sive in superiore parte epicycli Lunae eveniret; planetae autem omnes\PrNote{3}{55}{Mercurio et Venere tamen exceptis, qui nunquam, ut supra auctor de Mercurio dixit, Soli opponuntur. Addendum ergo videtur « superiores ».} in oppositione Solis occultarentur. Si Sol minor quam Terra esset, summa umbra latior inferiore exstaret, et in Caelo ad infinitum procederet; quo magis latitudo umbrae \Ln{25}ascenderet, eo magis Luna et planetae occultarentur, atque diversis diebus deficerent iuxta suum iter ab itinere Solis.

Causa eclipsium solarium est Luna; haec enim, si contingit ut eius centrum tempore coniunctionis appareat in ecliptica, inter oculos adspicientium et Solem incidit, quia est in linea ab oculis ad Solem ducta. Eo tempore Luna est Terrae propior quam Sol, et similis rei parvae \Ln{30}quae semper videatur atque alteram maiorem occultet, si magis quam haec propinqua sit oculis. Quantitates eclipsis variant iuxta quantitatem latitudinis apparentis Lunae, donec [latitudo] talis fiat ut nihil Solis occultare queat. Eclipsis Solis diversam quantitatem habet in locis [Terrae] qui diversam ab alteris latitudinem habent; eclipsis contra Lunae ubique aequalis apparet.

\Ln{35}Ut cognosceret Solis et Lunae distantias diametrosque, et eorum corporum respectu Terrae magnitudines, Ptolemaeus\PrNote{4}{55}{\textit{Almag.} V, 14 (ed. Halma, t. I, p. 339-343). De iis cfr. \Name{Ginzel}, \textit{Spezieller Kanon der Sonnenund Mondfinsternisse,} Berlin 1899, V Abschnitt.} duabus eclipsibus Lunae usus est; supposuitque, ad calculos ducendos, Lunam totum Solem occultare posse, cum Luna suum apogeum tempore coniunctionis occupet et in ecliptica consistat; nec diametro Solis in apogeo et perigeo differentiam sensibilem respectu Lunae tribuit, immo diametrum semper aequalem esse posuit. Denique in \Nal{56}libro suo observationes eclipsium solarium non memoravit, neque iis usus est; quid eum ab hoc prohibuerit nescimus\PrNote{1}{56}{In textu (p. 84, l. 18) pro \AR{صنعه} codicis legendum est \AR{منعه}, sicut etiam ex « prohibuit » Platonis patet. — Ut iam \Name{Bailly} et \Name{Delambre} recte animadverterunt, Ptolemaeus eclipsibus Solis haud nisus est ob errorem permagnum qui ex theoria evectionis oriebatur in definienda Lunae distantia a Terra; parallaxis igitur et diametrus apparens Lunae haud parum a veritate remotae inveniebantur.}. In quantitatibus eclipsium solarium a nobis observatis, non invenimus id quod cogat discum Lunae tegere discum Solis hac proportione memorata; immo diametrum Solis manifeste respectu Lunae variare deprehendimus inter apogeum et perigeum, iuxta calculum\Ln{5} quem probationes geometricae demonstrant; licet ea variatio respectu sui parva et insensibilis sit.

Ut haec demonstremus, duas ex notis eclipsibus Solis, quas nostro tempore observavimus, \Ar{85}deligimus; quarum in altera Sol et Luna ambo a parte sui apogei erant, in altera autem Sol ab apogei parte et Luna circiter in media sua longinquitate. Medium primae eclipsis, ut \Ln{10}observationibus deprehendimus, fuit anno 1202 a Dhū ’l–qarnayn, sive 1214 ab Alexandro mortuo, octava die mensis āb\PrNote{2}{56}{I. e. 8 Aug. 891 p. Chr. n. — Numeros qui ad has observationes eclipsium spectant, iam verificavit \Name{Edm. Halley}, p. 917-918 suae dissertationis quae inscribitur \textit{Emendationes ac notae in vetustas Albatênii observationes astronomicas} (Philosophical Transactions, T. XVII, nr. 204, London 1693); sed quo modo correctiones suas invenerit haud satis explicat. Interdum tantum virum in coniecturis suis erravisse ex sequentibus patebit. — Quoad horam huius eclipsis, Halley scribit: « horà unà temporali post meridiem, hoc est (occidente Sole horà 6\textsuperscript{\textit{h}} 45′) 1\textsuperscript{\textit{h}} 7′ $\qfrac{1}{2}$ p. m. »; sed est tempus \textit{verum}, non \textit{medium} quod 0\textsuperscript{\textit{h}} 54\textsuperscript{\textit{m}} 26\textsuperscript{\textit{s}} erat. Cfr. adn \textbf{\textit{g}}.} in urbe ar–Raqqah, una hora temporali post meridiem. Occultatus est Sol amplius quam $\qfrac{2}{3}$, secundum visum; et iuxta calculos nostros Sol, medio itinere, in 20° 54′ Leonis tempore coniunctionis erat, itinere vero in 19° 14′ eiusdem; Luna autem, motu medio, in 17° 7′\PrNote{3}{56}{Cod. 14° 7′, Plato 17° 50′ (i. e. \AR{ن} pro \AR{ز}); Halley 17° 6′.} Leonis, sed motu vero necessarie in gradu Solis. Iter anomalisticum Lunae\Ln{15} in epicyclo a puncto apogei veri erat 333° 13′\PrNote{4}{56}{Cod. et Plato 332° 57′ (in minutis \AR{نز} pro \AR{يج}); Halley 333° 7′.}, motus medius latitudinis 174° 43′, et motus verus 176° 51′\PrNote{5}{56}{Male Plato 176° 11′.}. Coniunctio apparens, quae est medium eclipsis, $\qfrac{1}{8}$ horae circiter post tempus verae coniunctionis evenit; qua re motus Lunae in latitudine tempore medii eclipsis 176° 55′\PrNote{6}{56}{Male Plato 177° 11′.} fuit, latitudo apparens 0° 6′ in meridiem versus, latitudo vera 0° 16′ circiter ad septentriones versus. Sed iuxta Ptolemaei supputandi viam et secundum illam rationem\PrNote{7}{56}{Quae memoratur in fine pag. 55.}, \Ln{20}Sol amplius quam $\qfrac{3}{4}$ occultari, et medium eclipsis una hora fere tempus quo evenit praecedere debuisset (\Go{la-A30g}{\textit{g}}).

Medium alterius eclipsis, ut ex observatione Antiochia in urbe deprehendimus, fuit anno 1212\PrNote{8}{56}{Plato 1205, iam a Halley correctum.} aerae Dhū ’l–qarnayn, sive 1224\PrNote{9}{56}{Plato 1554.} ab Alexandro mortuo, 3 $\qfrac{2}{3}$ horis aequinoctialibus fere ante meridiem XXIII diei mensis kānūn posterioris\PrNote{10}{56}{Fuit igitur die 22 Ianuarii 901, 20\textsuperscript{\textit{h}} $\qfrac{1}{3}$ (temporis \textit{veri}) iuxta usum astronomicum, vel 23 Ian. 8\textsuperscript{\textit{h}} $\qfrac{1}{3}$ a. m. iuxta usum civilem.}; et occultatus est Sol, \Ln{25}secundum visum, paulo magis quam dimidia parte. In urbe ar–Raqqah, ut tempus ad eam referamus, medium eclipsis igitur minus quam 3 $\qfrac{1}{2}$\PrNote{11}{56}{Ponit igitur, ex suis observationibus, amplius quam 10\textsuperscript{\textit{m}} (= 2° $\qfrac{1}{2}$) inter Antiochiam et ar– –Raqqah. Parum infra, ubi de altera eclipsi lunari loquitur, differentiam fere $\qfrac{1}{4}$ horae (= 3° 45′) statuit.} horis aequinoctialibus ante meridiem fuit; Solis minus quam $\qfrac{2}{3}$ occultatae sunt, secundum visum. Iuxta nostros calculos, tempore \Nal{57}coniunctionis locus Solis per iter medium in 7° 9′ Aquarii erat, per iter verum in 8° 35′ eiusdem; Luna autem motu medio in 12° 49′ Aquarii, sed motu vero necessarie in gradu Solis; qua re eius motus anomalisticus a puncto veri apogei in epicyclo 126° 37′\PrNote{1}{57}{Cod. 126° 32′, Plato 156° 55′, Halley 126° 35′.}, motus medius latitudinis 173° 25′\PrNote{2}{57}{Male minuta apud Plat. 55′.}, motusque verus 169° 11′\PrNote{3}{57}{Cod. 199° 11′, Plato 169° 41′.} erat. Medium eclipsis, ut apparuit, fere \Ln{5}$\qfrac{1}{2}$ + $\qfrac{1}{3}$\PrNote{4}{57}{Plato $\qfrac{1}{2}$.} [= $\qfrac{5}{6}$ sive 50\textsuperscript{\textit{m}}] horae aequinoctialis tempus coniunctionis praecessit; eius [i. e. Lunae] latitudo apparens circiter 0° 10′, vera 0° 59′ fere attigit; motus latitudinis in medio \Ar{86}eclipsis 168° 45′\PrNote{5}{57}{Cod. 198° 45′.} fuit. At secundum calculos Ptolemaei eamque rationem, Sol totus deficere, et eclipsis medium 2 horis fere tardius evenire debuisset. Tales errores in calculis negligere non licet (\Go{la-A30h}{\textit{h}}).

\Ln{10}Duas eclipses Lunae, ex eclipsibus nostri temporis, etiam memorabimus, ad demonstrandum quod quaerimus bene inservientes. Harum eclipsium altera fuit anno 1194 a Dhū ’l–qarnayn, sive 1206 ab Alexandro mortuo, XXIII die mensis tammūz\PrNote{6}{57}{I. e. 23 Iulii 883 Christi. Plato 53 pro 23.}; medium eclipsis in urbe ar–Raqqah perpaulo magis quam 8 horis aequinoctialibus post meridiem fuit, et Luna paululo amplius $\qfrac{5}{6}$ diametri sui defecit. Secundum nostros calculos, Sol medio suo itinere 5° 21′\PrNote{7}{57}{Minuta apud Plat. 51′.} \Ln{15}Leonis occupabat, itinere vero 4° 2′\PrNote{8}{57}{Minuta apud Plat. 5′, Halley 1′.} eiusdem; locus medius Lunae erat in 8° 45′ Aquarii, locus verus necessarie in parte opposita gradui Solis; qua re anomalia a puncto medii apogei in epicyclo 113° 13′\PrNote{9}{57}{Cod. 113° 0′, Plat. 93° 0′, Halley 113° 8′.}, anomalia vera 114° 14′\PrNote{10}{57}{Cod. 114° 9′, Plat. 94° 10′, Halley 114° 10′.}, motus medius latitudinis 190° 49′, motus verus 186° 5′. Latitudo Lunae igitur tempore oppositionis 0° 32′ circiter in meridiem versus fuit. At secundum calculos Ptolemaei, diametri lunaris $\qfrac{1}{2}$ + $\qfrac{1}{3}$ + $\qfrac{1}{8}$ [= $\qfrac{23}{24}$] deficere, et \Ln{20}tempus medii eclipsis $\qfrac{3}{4}$ horae aequinoctialis tempus observatum praecedere debuisset (\Go{la-A30i}{\textit{i}}).

Altera eclipsis evenit anno 1212 a Dhū ’l–qarnayn, sive 1224 ab Alexandro mortuo. Medium eclipsis Antiochia in urbe fuit 15 $\qfrac{1}{3}$ horis aequinoctialibus fere post meridiem, II die mensis āb\PrNote{11}{57}{I. e. 2 Augusti 901, 15\textsuperscript{\textit{h}} $\qfrac{1}{3}$ (tempore \textit{vero}) iuxta astronomicum usum, vel 3 Augusti, 3\textsuperscript{\textit{h}} $\qfrac{1}{3}$ a. m iuxta usum civilem.}; in urbe autem ar–Raqqah 15 $\qfrac{1}{3}$ + $\qfrac{1}{4}$ [sive 15\textsuperscript{\textit{h}} 35\textsuperscript{\textit{m}}] horis aequinoctialibus fere post meridiem\PrNote{12}{57}{Cfr. p. 56, adn. 11.}; et hoc est tempus oppositionis. Luna perpaulo minus quam sua diametro\Ln{25} defecit; at secundum nostros calculos Sol medio suo itinere 16° 10′\PrNote{13}{57}{Cod. 14° 10′.} Leonis occupabat, itinere vero 14° 36′ eiusdem; locus Lunae medius in 19° 24′\PrNote{14}{57}{Minuta apud Plat. 54′.} erat Aquarii, locus verus necessarie loco opposito gradui Solis vero; eius anomalia igitur a puncto medii apogei in epicyclo 110° 11′\PrNote{15}{57}{Minuta in cod. 4′, apud Plat. 7′, Halley 7′.}, a puncto vero 111° 9′\PrNote{16}{57}{Cod. 111° 5′, Plat. 91° 5′, Halley 111° 5′.}; motus medius latitudinis 190° 10′\PrNote{17}{57}{Plat. 109° 10′. Rectius minuta 11′.}, verus 185° 21′\PrNote{18}{57}{Plat. 185° 51′. Rectius minuta 22′. — Hic desinunt correctiones Halleyanae.}; vera latitudo in medio eclipsis, quod est oppositionis tempus, 0° 28′ circiter.\Ar{87}\Ln{30} At secundum Ptolemaei calculos illasque proportiones, tantum $\qfrac{1}{2}$ + $\qfrac{1}{3}$ [= $\qfrac{5}{6}$] diametri lunaris deficere, atque tempus medii eclipsis tempus observatum $\qfrac{1}{2}$ + $\qfrac{1}{3}$ horae aequinoctialis praecedere debuisset (\Go{la-A30k}{\textit{k}}).

Eclipsium tempora quantitatesque, et amborum luminarium loca in omnibus memoratis observationibus igitur differebant; et similiter, plus minusve, invenimus in multis eclipsibus \Ln{35}Solis et Lunae, quarum tempora observavimus et quantitates summa adhibita cura deprehendimus.\Nal{58} Sed nobis sufficit has duas lunares eclipses memorare, in quibus Sol ad apogeum versus erat, Luna autem [in utraque] eundem locum occupabat partibus 1\textsuperscript{\textit{p}} $\qfrac{1}{2}$ circiter minorem quam distantiam mediam (\Go{la-A30l}{\textit{l}}); latitudo Lunae semper in eadem plaga reperiebatur, et inter primam ac alteram latitudinem 0° 3′ 50″ intercedebant. Diametro lunari differentia duarum eclipsium \Ln{5}8 $\qfrac{3}{4}$ vicibus continetur (\Go{la-A30m}{\textit{m}}), et si haec [8 $\qfrac{3}{4}$] in minuta differentiae inter ambas latitudines multiplicentur, proveniet diametrus tota Lunae in his duabus eclipsibus 0° 33′ 30″\PrNote{1}{58}{Male secundae apud Plat. 20″; nam 8 $\qfrac{3}{4}$ × 0° 3′ 50″ = 0° 33′ 30″ $\qfrac{5}{12}$.}. Si vero diametrus umbrae ad diametrum Lunae esset ut ratio a Ptolemaeo\PrNote{2}{58}{\textit{Almag.} V, 14 (ed. Halma, t. I, p. 343).} memorata, scilicet fere ut 2 $\qfrac{3}{5}$ ad 1, semidiametrus umbrae in transitu Lunae circiter 0° 43′ 30″ fuisset\PrNote{3}{58}{Nam 2 $\qfrac{3}{5}$ × $\dfrac{\text{0° 33′ 30″}}{\text{2}}$ = $\dfrac{\text{1° 27′ 6″}}{\text{2}}$ = 0° 43′ 33″.}. — Iuxta rationem qua Lunae motus horarius temporibus syzygiarum 0° 36′ 10″ attingit, quod est maximum\Ln{10} iter, et diametrus Lunae tunc 0° 35′ $\qfrac{1}{3}$ complectitur, si iisdem temporibus minimum iter horarium Lunae 0° 30′ 12″\PrNote{4}{58}{Male secundae apud Plat. 15″.} est, ut in apogeo evenit (\Go{la-A30n}{\textit{n}}), diametrus lunaris fieri debet in apogeo 0° 29′ $\qfrac{1}{2}$ circiter. Ptolemaeus contra 0° 31′ 20″\PrNote{5}{58}{\textit{Almag.} l. l. — Cod. male pro 20″ habet 33″, sed parum infra recte; Plato 50″.} posuit, et ad hunc numerum calculos duxit et distantias diametrosque reperit.

His, quae volebamus, explicatis, et diametro lunari iuxta Lunae transitum per apogeum \Ln{15}vel perigeum cognita, si diametrum umbrae ad diametrum Lunae ut diximus ponamus, reperiemus semidiametrum umbrae in longinquiore Lunae transitu 0° 38′ 30″\PrNote{6}{58}{Secundae apud Plat. male 20″.} fere, cum Sol apogeum teneat; cum vero Sol in apogeo, Luna in perigeo consistat, semidiametrum umbrae 0° 46′ 0″ circiter complecti (\Go{la-A30o}{\textit{o}}). Unde patet semidiametrum umbrae in longinquiore Lunae transitu 2 $\qfrac{1}{6}$ minutis\PrNote{7}{58}{Male Plato 2 $\qfrac{1}{3}$, nam 0° 40′ 40″ Ptolemaei — 0° 38′ 30″ al-Battānī = 0° 2′ 10″.} circiter minorem esse numero a Ptolemaeo constituto ob eius maiorem dimensionem\Ln{20} diametri lunaris. — Semidiametrus autem umbrae in transitu perigeo aequalis ex utraque supputatione apparet. Necesse est demum semidiametrum umbrae ab apogeo ad perigeum\Ar{88} Solis 0° 0′ 50″ circiter, iuxta observationes, variare, cum necessarie semidiametrus umbrae in perigeo Solis hac quantitate minor sit quam in apogeo.

In eclipsibus Solis Ptolemaeus ut diximus operatus est; diametrum Lunae apogeae statuit\Ln{25} arcui eclipticae subtendi qui 0° 31′ 20″ complectatur\PrNote{8}{58}{\textit{Almag.} V, 14 (ed. Halma, t. I, p. 343).}; tunc Lunam, si in ecliptica apparuerit, Solem totum occultare temporibus coniunctionum apparentium. Qua re diametrum Solis aequare diametrum Lunae posuit\PrNote{9}{58}{Cod. « non posuit ».}, et, licet multo maior sit, occultari; neque diametro solari cum lunari ab apogeo ad perigeum variationem tribuit, ut Lunae tribuerat. Sed nobis ex observationibus patuit diametrum Lunae in longinquiore transitu subtendi arcui eclipticae qui 29′ $\qfrac{1}{2}$ \Ln{30}complectitur, neque tunc Solem totum tegere posse, cum eo tempore diametrus Lunae minor sit diametro solari (\Go{la-A30p}{\textit{p}}), qui tunc arcui 0° 31′ 20″ subtenditur; id contingit cum Sol in apogeo sit et una hora 0° 2′ 23″ moveatur\PrNote{10}{58}{Male secundae apud Plat. 22″.}. Motus horarius Solis in perigeo est 0° 2′ 33″; ut igitur ea 0° 2′ 23″ fiunt 0° 31′ $\qfrac{1}{3}$, ita 0° 2′ 33″ fient 0° 33′ $\qfrac{2}{3}$ circiter; qua re diametrum Solis respectu Lunae ab apogeo ad perigeum 2 $\qfrac{1}{3}$ minutis variare invenimus. Hoc modo quantitates \Ln{35}eclipsium solarium nobis veraciter apparuerunt; similiter patuit semidiametrum umbrae in longinquiore Lunae transitu subtendi arcui sphaerae 0° 38′ 30″\PrNote{11}{58}{Plato, qui sequentia omittit, perperam: « fore chordam arcus 28 minutorum probatum est ».} complectenti, et in propiore Lunae transitu arcui 0° 46′ 0″ fere.
\LFig{\begin{tikzpicture}[x=0.9916pt,y=-0.9916pt,line cap=butt,every node/.style={font=\fontsize{11.5}{11.5}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (124.00,486.00);
\draw[line width=1.20pt] (66.48,58.24) circle[radius=52.73];  % the circle of the Sun
\draw[line width=1.21pt] (66.55,174.40) circle[radius=19.82];  % the circle of the Moon
\draw[line width=1.13pt] (66.55,248.76) circle[radius=29.21];  % the circle of the Earth
\draw[line width=1.07pt] (66.31,5.51) -- (66.48,484.33);  % the axis, from the top of the circle of the Sun to S
\draw[line width=1.07pt] (13.75,58.46) -- (119.20,57.96);  % the diameter CA of the Sun
\draw[line width=1.11pt] (13.02,58.46) -- (66.48,480.40);  % C to S, touching the Earth at K
\draw[line width=1.09pt] (119.71,57.96) -- (66.48,483.84);  % A to S, touching the Earth at M
\draw[line width=1.13pt] (66.40,249.49) -- (13.75,57.91);  % N to C, touching the Moon at E
\draw[line width=1.13pt] (66.40,248.47) -- (119.19,57.11);  % N to A, touching the Moon at G
\draw[line width=0.89pt] (46.73,174.50) -- (105.20,174.04);  % the diameter EG of the Moon, drawn on to T
\draw[line width=0.89pt] (37.34,248.58) -- (95.76,248.29);  % the diameter KM of the Earth
\draw[line width=0.89pt] (46.46,322.34) -- (86.72,321.91);  % IPQ, the diameter of the shadow
\draw[line width=1.04pt] (66.40,248.77) -- (86.65,322.51);  % N to Q (added by Nallino)
\node at (8.12,56.11) {C};
\node at (60.95,52.78) {D};
\node at (112.97,52.33) {A};
\node at (72.02,117.13) {B};
\node at (39.44,173.65) {E};
\node at (60.68,168.79) {H};
\node at (93.71,168.70) {G};
\node at (111.98,170.77) {T};
\node at (71.39,199.48) {F};
\node at (31.25,248.17) {K};
\node at (74.90,253.75) {N};
\node at (103.97,247.63) {M};
\node at (70.67,283.45) {L};
\node at (40.97,322.15) {I};
\node at (71.30,328.27) {P};
\node at (91.82,323.05) {Q};
\node at (73.37,478.57) {S};
\end{tikzpicture}}

\Nal{59}Pergamus nunc ad explicandam distantiam Solis atque id quod cum ea apparet; hoc facere non possumus iuxta opinionem Ptolemaei, nisi figuram et proportiones in eius libro positas\PrNote{1}{59}{\textit{Almag.} V, 15 (ed. Halma, t. I, p. 343-346).} iteremus. Sed postea eas, ut nostris observationibus \Ln{5}invenimus, exponemus, nam, si nostris observationibus utimur, proportiones et distantiae duplicatae\PrNote{2}{59}{Cfr. demonstrationem sequentem.} illae haud bonae videntur. Figuram Ptolemaei hic describemus et declarabimus; diagramma considera et quomodo calculi ab eo deducantur; ita, Deo volente, scopum attinges.

\Ln{10}Deo adiuvante incepi, et tres inaequales circulos descripsi, quorum centra in eadem linea recta sunt. Circulus eorum maximus est ABC, cuius centrum D; circulus mediae magnitudinis KLM, cuius centrum N, discum Terrae effingit; circulus minimus,\Ar{89} inter duos reliquos descriptus, scilicet EFG cum centro H, \Ln{15}discum Lunae repraesentat.

Duas lineas radiorum ab extremitatibus A et C diametri solaris duxi, ita ut discum Terrae in K et M tangant\PrNote{3}{59}{Extremitates diametrorum AC, KM, EG haud sunt puncta contactus tangentium; hae enim non possunt esse ad diametros perpendiculares. Re vera tamen differentia insensibilis fit ob parvitatem angulorum ENG, MSK. Accuratius ergo \Name{Ptolemaeus}, \textit{Almag.} V, 15 (ed. Halma, t. I, p. 344) dicit rectas per puncta contactus transeuntes « aequales diametris \textit{ad sensum} (\Gr{πρὸς αἴσϑησιν}) » esse.} atque ab altera parte in S concurrant; ergo triangulum ASC conum repraesentat, et medium a linea DS dividitur, ita ut duo triangula\Ln{20} rectangula proveniant. A centro N Terrae duas lineas duxi, discum Lunae in G et E tangentes\PrNote{4}{59}{Cfr. adn. 3.} et per puncta A et C disci solaris transeuntes; idque ob eclipses solares in quibus Luna totum Solem puncto N abscondit, factum est. Diametros AC et KM ducamus; itemque EG, quam usque ad T protrahemus.\Ln{25} Sit P locus apogeus Lunae in eclipsibus lunaribus\PrNote{5}{59}{Ptolemaei calculum nunc refert, qui Lunam in suo apogeo consistentem putabat Solem tegere. Sed aliter al-Battānī sentit, ut infra patebit.}, et sit HN aequalis lineae NP. Quoniam linea DS per omnia centra transit, in hac figura erunt DA semidiametrus Solis, HG semidiametrus Lunae, MN semidiametrus Terrae. Lineam IPQ ducamus, quae est umbrae diametrus; erit PQ umbrae semidiametrus.\Ln{30}

Ptolemaeus ad calculos suos ducendos, statuit \textit{AS 60 partes complecti quarum diametrus 120 continet, triangulum} \textit{ADS rectangulum esse; longinquitatem maximam haberi,} \textit{et lineam DS igitur 60\textsuperscript{p} fere complecti}; \textit{denique}\PrNote{6}{59}{Interpolatio ineptissima, licet apud Platonem quoque exstet. Falsum AS vel DS sexaginta partes complecti, ut ex sequentibus patet; supervacanea omnino observatio triangulum ADS rectangulum esse.} angulum\Ln{35} GNH\PrNote{7}{59}{Cod. GHN, Plato GNF; numerus sequens apud Plat. « 0,515 et 40 ».} 0° 15′ 40″, et angulum QNP\PrNote{8}{59}{Cod. QSP; Plato hoc incisum omittit. In figura lineam NQ addidi, quae in schemate codicis et Platonis deest.} 0° 40′ 40″ esse, \Nal{60}\textit{e gradibus quorum 360 quatuor angulos rectos circuli triangulum rectangulum ADS} \textit{circumdantis efficiunt}\PrNote{1}{60}{Ineptissima interpolatio, nisi forte QNP pro ADS codicis et Platonis est legendum.}. Linea HG igitur, sinus anguli GNH, 0\textsuperscript{\textit{p}} 16′ 24″\PrNote{2}{60}{Secundae apud Plat. 54″.} erit, et linea PQ, \Ar{90}sinus anguli QNP\PrNote{3}{60}{Cod. et Plato QSP.}, 0\textsuperscript{\textit{p}} 42′ 35″\PrNote{4}{60}{Minuta apud Plat. 45′.}, e partibus quarum 60 linea PN\PrNote{5}{60}{Cod. et Plato DS.} continentur. Sed si semidiametro MN Terrae 1\textsuperscript{\textit{p}} tribuatur, et lineae PN, quae est distantia geocentrica Lunae, \Ln{5}64\textsuperscript{\textit{p}} 10′, linea HG fiet 0\textsuperscript{\textit{p}} 17′ 33″\PrNote{6}{60}{Minuta in cod. 16′.}, et PQ 0\textsuperscript{\textit{p}} 45′ 38″; erit igitur PQ ad HG fere ut 2 $\qfrac{3}{5}$ ad 1. Cum autem HN aequalis sit lineae PN\PrNote{7}{60}{Cod. PL.}, summa linearum PQ, HT\PrNote{8}{60}{Cod. HN.} [duplum] lineae MN efficiet\PrNote{9}{60}{I. e. 2°.}. Lineam PQ vidimus 0\textsuperscript{\textit{p}} 45′ 38″ esse, lineam HG 0\textsuperscript{\textit{p}} 17′ 33″, earum summa igitur 1\textsuperscript{\textit{p}} 3′ 11″ erit, de qua cum linea MN, quae est unius partis, dematur, remanebit\PrNote{10}{60}{Hic cod. et Plato addunt: « linea HN 0\textsuperscript{\textit{p}} 3′ 11″ et ».} linea GT\PrNote{11}{60}{Cod. DL, Plato DH.}, quae duplicitatem perficit, 0\textsuperscript{\textit{p}} 56′ 49″. Item erit HN\PrNote{12}{60}{Cod. et Plato HG.} 0\textsuperscript{\textit{p}} 3′ 11″, et DH\PrNote{13}{60}{Cod. DA; pro his Plato: « cum linea DA erit unius partis ».} 0\textsuperscript{\textit{p}} 56′ \Ln{10}49″, si tota DN 1\textsuperscript{\textit{p}} ponatur\PrNote{14}{60}{Nam DN : DH = MN : GT.}; [ipsa] DN lineam HN 18 $\qfrac{4}{5}$ vicibus fere continebit, et iisdem 18 $\qfrac{4}{5}$ vicibus circiter DA\PrNote{15}{60}{Plat. DH.} lineam HG numerabit, quae est ratio DN\PrNote{16}{60}{Cod. HT, Plato NH.} ad HN\PrNote{17}{60}{Cod. HG, Plato DN.}.

Lineam HN vidimus 64\textsuperscript{\textit{p}} 10′ esse, cum [MN] 1\textsuperscript{\textit{p}} ponatur; qua re DN, scilicet distantia geocentrica Solis, semidiametrum MN Terrae fere 1210 vicibus\PrNote{18}{60}{Plato 121.} numerabit. Diametrus Solis 18 $\qfrac{4}{5}$ diametros lunares fere aequat; diametrus Terrae est fere 3 $\qfrac{2}{5}$ vicibus maior diametro \Ln{15}Lunae; qua re diametrus Solis 5 $\qfrac{1}{2}$ diametros Terrae complectetur. — Cubus, longitudine latitudine et altitudine praeditus, qui unitatem in se ipsam bis multiplicando invenitur, unitas est; et hic est cubus\PrNote{19}{60}{In \textit{Almag.} \Gr{τὸ στερεὸν μέγεϑος} « magnitudo solida, volumen ».} Terrae. Cubus qui ex multiplicatione 5 $\qfrac{1}{2}$ in se ipsum et deinde rursus in 5 $\qfrac{1}{2}$ oritur, est 166 $\qfrac{3}{8}$. Cubus 18 $\qfrac{4}{5}$ est 6644 $\qfrac{1}{2}$\PrNote{20}{60}{Plato 6655 $\qfrac{1}{2}$.}; cubus denique diametri lunaris, scilicet lineae EG, cubo unitatis 39 $\qfrac{1}{4}$ vicibus\PrNote{21}{60}{Cod. 49 $\qfrac{1}{4}$; Plato: « est una pars de 495 18 et quarta cubici unius ».} continetur. Ergo magnitudo Solis \Ar{91}\Ln{20}166 $\qfrac{3}{8}$ vicibus magnitudinem Terrae complectitur, et 6644 $\qfrac{1}{2}$ magnitudinem Lunae; Terra autem 39 $\qfrac{1}{4}$\PrNote{22}{60}{Plato 49 $\qfrac{1}{4}$.} vicibus Lunam.

Item si linea MN 1\textsuperscript{\textit{p}} ponatur, erit PQ 0\textsuperscript{\textit{p}} 45′ 38″ et PN 64\textsuperscript{\textit{p}} 10′; itaque si tota SN 1\textsuperscript{\textit{p}} sit, eius pars PS 0\textsuperscript{\textit{p}} 45′ 38″\PrNote{23}{60}{Partes apud Plat. 8\textsuperscript{\textit{p}}.} erit, et linea PN, quae ad complendum gradum restat, 0\textsuperscript{\textit{p}} 14′ 22″\PrNote{24}{60}{Secundae apud Plat. 55″. — Est SN : PS = MN : PQ.}; [et cum] linea PS [ad PN] sit ut ratio 0\textsuperscript{\textit{p}} 45′ 38″ ad 0\textsuperscript{\textit{p}} 14′ 22″, erit linea SP 203 $\qfrac{5}{6}$\PrNote{25}{60}{Plato 503 $\qfrac{5}{6}$.} \Ln{25}e partibus quarum 64\textsuperscript{\textit{p}} 10′ linea PN complectitur. Si lineae SP linea PN addatur, tota SN, extremam umbram cum centro Terrae coniungens, erit 268\PrNote{26}{60}{Plato 568.} fere vicibus ut semidiametrus Terrae; linea autem DS, centrum Solis\PrNote{27}{60}{Cod. « Terrae ».} cum extrema umbra coniungens, 1478 vicibus semidiametrum MN Terrae complectetur. Haec sunt quantitates quibus Ptolemaeus usus est.

Differentiam quae nobis in his rebus apparuit iam exposuimus, scilicet diametrum Lunae in \Ln{30}longinquiore transitu nonnisi 0° 29′ 30″ esse, semidiametrum umbrae in longinquiore Lunae\PrNote{28}{60}{Cod. « Solis ».} \Nal{61}transitu 0° 38′ 30″, et Solis diametrum 0° 31′ 20″; unde consequitur tunc diametrum lunarem 0° 1′ 50″ minorem esse diametro Solis, quae differentia est fere $\qfrac{47}{150}$\PrNote{1}{61}{Vel, ut auctor dicit, $\dfrac{1}{3} - \dfrac{1}{10 \times 5}$.} illorum 0° 5′ 50″ exprimentium variationem diametri lunaris ab apogeo ad perigeum. Si haec [ratio] sumatur ex iis 10\textsuperscript{\textit{p}} 20′ quae sunt diametrus totus epicycli et quibus variat distantia Lunae a Terra temporibus\Ln{5} coniunctionum et oppositionum, remanet quantitas illius [differentiae] 3\textsuperscript{\textit{p}} $\qfrac{1}{5}$ circiter. Quae si de 64\textsuperscript{\textit{p}} 10′, scilicet de maxima distantia Lunae, demantur, invenitur longinquitatem geocentricam Lunae fere 60 $\qfrac{29}{30}$\PrNote{2}{61}{Vel, ut auctor dicit, 60\textsuperscript{\textit{p}} $\dfrac{1}{2} + \dfrac{1}{3} + \dfrac{1}{10} + \dfrac{1}{10 \times 3}$; Plato male « 60 duasque unius tertias, ac quintam et fere decenam ».} vicibus [semidiametrum Terrae] complecti, cum Luna sit in loco quo eius diametrus 0° 31′ 20″ est, et Solem totum nobis occultat. Si diametrus Lunae 0° 31′ 20″ est, semidiametrus umbrae loco transitus Lunae fere 0° 40′ 40″ complectitur, quod \Ln{10}vicinum est quantitati a Ptolemaeo relatae. Si 18 $\qfrac{4}{5}$ in 60 $\qfrac{29}{30}$ multiplicemus, longinquitas \Ar{92}geocentrica Solis in apogeo proveniet fere 1146\PrNote{3}{61}{Plato 1156.} vicibus ut semidiametrus Terrae; quod cum per 4° $\qfrac{1}{2}$\PrNote{4}{61}{Plato « 402 et dimidium »; v. pag. 60, l. 15.}, quae circiter sunt inter diametrum Solis et diametrum Terrae, dividantur, patet centrum Terrae ab extrema umbra 254 $\qfrac{2}{3}$\PrNote{5}{61}{Plato 555 $\qfrac{2}{3}$.} semidiametris terrestribus distare. Et cum diametrus tota epicycli solaris, ut iam [in cap. XXVIII] vidimus, duplum excentricitatis sit, idest \Ln{15}4\textsuperscript{\textit{p}} $\qfrac{1}{6}$ fere complectatur, variatio distantiae geocentricae Solis fere ut 76 semidiametri Terrae erit, quorum dimidia pars, scilicet 38, ad longinquitatem mediam pertinent. Est igitur minima distantia geocentrica Solis ut 1070 semidiametri Terrae; media ut 1108; maxima ut 1146. Luna autem nobis Solem occultat, quando a Sole 1085 semidiametris Terrae distat\PrNote{6}{61}{Invenerat parum antea Solem apogeum tegi a Luna cum haec a nobis 60 $\qfrac{29}{30}$ semidiametros terrestres distet; invenit nunc maximam distantiam geocentricam Solis 1146 semidiametros terrestres complecti; ergo tunc distantia Solis a Luna 1146 — 60 $\qfrac{29}{30}$ = 1085 $\qfrac{1}{30}$.}. Haec est proportio quam per eclipses solares reperimus.

\Ln{20}Lux Lunae a Sole provenit; eius incrementum et decrementum igitur secundum distantias Lunae a Sole fiunt. Cuiusvis sphaerae dimidia pars tantum conspici potest, quae oculis opponitur; cum igitur, medio mense lunari, Luna lumine plena apparet, hemisphaerium eius ante nostros oculos stans idem est ac illud quod Solem prospectat. Sed cum, ut in fine mensis lunaris contingit, hemisphaeriorum alterum Terram, alterum Solem prospiciat, nullum in Luna \Ln{25}nitorem videmus. Inter haec duo extrema, lux apparet iuxta quantitatem hemisphaerii Solem prospicientis quae in hemisphaerium prae nostris oculis stans incidit; quo magis igitur ab extremo mense Sol progreditur, eo magis lumen lunare crescit, donec Sol Lunae fere diametraliter\PrNote{7}{61}{Cod. « e semidiametro »} opponatur, et lux plena ergo contingat; postea incipit decrescere usque ad finem mensis, quo tempore omnino deficit.
\LFig{
}

\Ln{30}Ut exemplum praebeamus, circa centrum I sit sphaera Lunae; eius diametrum FN usque ad punctum B producamus, quod sit centrum disci Solis cum diametro AC. Punctum I centrum quoque Terrae ponamus, igitur BI necessarie distantiam geocentricam Solis. Punctum N sphaerae lunaris deflectentis [seu inclinatae] sit centrum disci Lunae tempore coniunctionis, quo centrum Lunae est in linea centrum Solis et centrum Terrae coniungenti; postea centrum \Ar{93}\Ln{35}disci lunaris ab N motu unius diei vel quantitate maiore aut minore recedat, usque quo ad oppositionem, ubi centrum eius disci erit punctum F, perveniat. Littera D signemus centra \Nal{62}omnia discorum lunarium se se ab N ad F subsequentium. A duobus extremis punctis A et C diametri Solis ducamus lineas quae tangant bina puncta K et H in omnibus Lunae circumferentiis de diametro opposita (1); \Ln{5}omnes has diametros KH signemus. Postea rubro colore medietatem collustratam pingamus,\Ln{10} et nigris calami tractibus alteram medietatem Soli abditam. Similiter a centro \Ln{15}I Terrae ad omnes circumferentias disci lunaris binas lineas tangentes ducamus (2); loca \Ln{20}contactus in quoque circulo litteris M et L signemus, denique omnes diametros ML describamus.\Ln{25} Hoc modo hemisphaerium quod Terram sive oculos prospicit inveniemus; \Ln{30}et quo maior vel minor erit pars
\LRule

(1) Has tangentes in figura delineare omisi, quae \Ln{35}nimiam confusionem peperissent; puncta contactus H, K signavisse satis habui. In figura codicis et \Ln{40}Platonis litterae omnino desunt.

(2) Has quoque tangentes in figura delineare nolui, punctis\Ln{45} tamen M et L ubique rite designatis. \Nal{63}eius in hemisphaerium Solem prospectans incidens, eo maior vel minor lux in Luna apparebit. — Ex hac figura patet puncta M, L disci lunaris cum K, H congruere tempore quo lumen totum deficit; recedente vero Luna a Sole, aliquid eius hemisphaerii illuminati in hemisphaerium Terram prospiciens incidere. Quo magis Luna a Sole recesserit, eo magis haec quantitas \Ln{5}crescet, usque ad finem mensis, quo tempore dimidium hemisphaerii in Terram versus positi attinget; postea semper crescet usque ad oppositionem Solis, nam tunc [quantitas collustrata] erit hemisphaerium totum, Solem Terramque simul prospiciens, qua re puncta M, L denuo cum K, H congruent.

Hanc figuram descripsimus ita ut decem disci lunares conspiciantur, quorum centra inter se \Ln{10}20 gradibus orbis lunaris distent\PrNote{1}{63}{Minus perspicue codex: « distantia Lunae a Sole, in unoquoque novem discorum qui sunt post discum coniunctionis, erit 20 graduum e gradibus dimidiae orbitae »; cfr. finem capitis.— Plato: « hanc autem figuram in qua decem lunares circuli ceciderint, quorum a se invicem remotio 50 partium existit, iam figuravimus ».}; imago luminis igitur in disco Lunae erit [maior vel minor] iuxta has elongationes a positione loci B Solis. Qua re incrementum et decrementum luminis Lunae, ut in superficie plana discorum apparent, bene ex hac figura deprehenduntur. At in corporibus rotundis omnes partes fiunt duplae, nam eorum anguli sphaerales sunt, et non ut in hac figura; quod in sequentibus demonstrabimus\PrNote{2}{63}{Vult fortasse cap. XLIII.}, si Deus vult, apud quem auxilium \Ln{15}invenimus.

\Ar{94}Si discus Lunae, in quo lumen totum apparet, 15° ponatur, manifeste singulae 12 partes distantiae a Sole respondebunt uni parti usque ad 180°, qui omnes eos 15 perficiunt\PrNote{3}{63}{I. e. si in figura discum Lunae 15° orbitae lunaris complecti statuamus, semicircumferentia seu dimidia orbita in 12 partes erit divisa, quarum quaeque erit quantitas unius disci lunaris; si contra disco lunari 12° tribuantur orbitae, semicircumferentia in figura 15 discos complectetur. Verbis « distantia a Sole » vult distantiam angularem, in orbita lunari dimensam, a directione Solis, scilicet a linea quae centrum Terrae cum centro Solis coniungit; cfr. lin. 10-11.}; si contra discus Lunae 12 graduum constituatur, singulae 15 partes distantiae unam partem luminis\PrNote{4}{63}{Melius forte Plato pro \AR{الضو} « lumine » codicis legit \AR{الصور} « imagines »; vertit igitur: « unam partem ex figurarum partibus ».} efficient. Hac proportione duos circulos illos descripsimus et explicavimus, Deo Altissimo\Ln{20} volente.
\UnitHead{Caput XXXI}{31}{\Ar{95}\Ln{25}De sphaeris et statibus planetarum.}{}{Caput XXXI. De sphaeris et statibus planetarum.}

Sphaeras planetarum eorumque status, qui secundum variationem eorum motuum demonstrationibus geometricis cognoscuntur, nunc explicare volumus. Planetarum quisque habet quatuor sphaeras [seu circulos] lunaribus circulis similes; quorum primus eclipticam subtus \Ln{30}aequat, nam idem centrum, eandem amplitudinem eundemque motum ac ecliptica habet. — Secundus est circulus deflectens; centrum et amplitudinem circuli parecliptici\PrNote{5}{63}{Cfr. pag. 45, adn. 3.} habet, sed ab eo in septentriones et austrum versus ita declinat, ut maxima declinatio maximam latitudinem planetae aequet. — Intra hunc circulum excentricus est, qui deflectentem in puncto apogei tangit; et per excentricitatem invenitur aequatio anomaliae et centri omnium planetarum, ut \Ln{35}iam quoad Lunam [pag. 53–54] explicavimus. — Quartus circulus est epicyclus planetae, cuius \Nal{64}centrum in circumferentia excentrici a puncto apogei in partem successionis signorum medio motu diurno planetae in longitudine movetur; planeta autem in epicyclo a puncto apogei, ut e centro eclipticae conspicitur, ad successionem iterum signorum quotidie motu planetae contingenti\PrNote{1}{64}{Est anomalia.} movetur. Semidiametrus epicycli est ipsa quantitas mediae aequationis planetae\PrNote{2}{64}{Est aequatio centri.}, \Ln{5}et declivitatem\PrNote{3}{64}{Est elongatio eius centri ab apogeo excentr.} habet quae in inferiore parte circuli [excentrici] crescit et in parte superiore decrescit. Haec aequatio media describitur in sexta columna tabularum aequationis planetae\PrNote{4}{64}{Fol. 208,v.-223,r.}, quantitates decrementi in quinta, incrementi in septima. Quarta columna continentur minuta ad quorum proportionem augmentum et decrementum sumuntur, ut in Luna ad incrementum posui. Tertia columna aequatio anomaliae et centri continetur, quae ab excentricitate\Ln{10} provenit.
\LFig{\begin{tikzpicture}[x=0.9886pt,y=-0.9886pt,line cap=butt,every node/.style={font=\fontsize{10.5}{10.5}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (235.00,227.00);
\draw[line width=0.90pt] (123.95,113.70) circle[radius=90.07];  % the circle ABCD (parecliptic)
\draw[line width=0.91pt] (123.60,134.65) circle[radius=90.06];  % the circle GBFD (deflecting), centre E
\draw[line width=0.90pt] (123.81,113.62) circle[radius=69.03];  % the excentric GHKL, centre M
\draw[line width=0.90pt] (55.36,107.57) circle[radius=26.86];  % the epicycle PQS, centre H
\draw[line width=0.91pt] (191.00,127.67) circle[radius=26.89];  % the epicycle RVX, centre L
\draw[line width=0.71pt] (123.51,24.20) -- (124.04,225.08);  % the diameter AF through the centres
\draw[line width=0.72pt] (123.74,113.35) -- (28.59,105.31);  % M through H to Q
\draw[line width=0.80pt] (123.80,134.46) -- (30.21,98.13);  % E through H to P
\draw[line width=0.71pt] (13.29,134.90) -- (123.80,134.65);  % E through T to N
\draw[line width=0.70pt] (123.74,113.46) -- (217.67,133.10);  % M through L to R
\draw[line width=0.74pt] (123.80,134.21) -- (217.96,124.69);  % E through L to V
\draw[line width=0.74pt] (123.80,134.86) -- (229.17,168.22);  % E through X to Z
\node at (124.30,17.33) {A};
\node at (129.40,39.23) {G};
\node at (25.90,94.85) {P};
\node at (23.50,106.63) {Q};
\node at (63.70,102.24) {H};
\node at (129.70,107.22) {M};
\node at (184.70,95.93) {O};
\node at (186.48,119.80) {L};
\node at (205.82,119.07) {D};
\node at (221.39,125.69) {V};
\node at (221.48,134.64) {R};
\node at (28.65,126.46) {B};
\node at (80.97,126.01) {S};
\node at (128.71,127.55) {E};
\node at (13.07,141.86) {N};
\node at (53.25,140.47) {T};
\node at (183.27,159.79) {X};
\node at (231.70,175.13) {Z};
\node at (129.07,175.92) {K};
\node at (127.81,197.55) {C};
\node at (128.98,218.79) {F};
\end{tikzpicture}}

Haec sunt imagines sphaerarum quas delineare promisimus (\Go{la-A31a}{\textit{a}}).

\Ar{96}Dicit [auctor]: Circa centrum E sit circulus ABCD pareclipticus, et circulus GBFD [deflectentis]; sit M centrum excentrici\Ln{15} GHKL, punctum G apogeum, K perigeum ipsius excentrici. Excentrici puncto H centro epicycli PQS constituto, lineas MHQ et EHP ducamus; littera T locum planetae in epicyclo signemus, \Ln{20}lineam ETN postea describentes, iuxta quam motus planetae apparet in ecliptica. Diametrus AF manifeste per centra transit. — Similiter punctum L excentrici sit centrum epicycli RVX, et lineas MLR, \Ln{25}ELV ducamus; sit X locus planetae in epicyclo, ergo EXZ linea secundum quam in ecliptica planeta conspicitur. Punctum A directionem apogei in ecliptica indicat; cum igitur \textit{planeta, in puncto T epicycli, cuius centrum H,} fuerit \textit{et}\PrNote{5}{64}{Verba Italicis litteris impressa omnino sunt supervacanea, et interpolata videntur.} centrum epicycli \Ln{30}in G, linea ab E proveniens transibit per centrum M et puncta G, A; in ea reperiemus apogeum Q epicycli, nam tunc linea MHQ super EMA incidet, et locus Q in A, quod simul apogeum medium et verum erit, linea enim quoque EHP, secundum quam locus veri apogei apparet,\Ar{97} in linea EA reperietur. Cum vero centrum epicycli in H fuerit, inter puncta G et K excentrici posito et [a G] minus quam dimidia circumferentia [distanti], locus apogei veri in \Ln{35}epicyclo erit P, locus apogei medii Q, a quo motus planetae in epicyclo suo incipit, scilicet arcus QT; motus igitur in anomalia quantitate arcus QP, quae est inaequalitas, arcum QT superat. Ita locus quo centrum epicycli in ecliptica e puncto E apparet, quantitate arcus QP erit minor loco quo e centro M conspicitur; nam P ab M minus quam Q distat.

Similiter centrum epicycli ponamus in puncto L alterius semicircumferentiae; locus quo \Ln{40}in ecliptica e puncto E videtur, quantitate arcus VR superabit locum quo ex M conspicitur; et apogeum verum, e centro E visum, eadem quantitate VR minus erit quam apogeum medium e centro M conspectum. Planeta enim in puncto X epicycli est, et medio motu in epicyclo\Nal{65} suo ab R ad V, postea ad X movetur, motu vero autem a V; et arcus V[O]X epicycli minor est quam arcus RVX quantitate RV. Unde consequitur aequationem anomaliae et centri addendam esse centro\PrNote{1}{65}{Ita appellat anomaliam mediam in excentrico, ut est GMH cum centrum epicycli in H sit. At iuxta doctrinam Ptolemaei debet esse GE′H ut ex figura adnotationis \textbf{\textit{a}} patet (\Name{Schiaparelli}).} et ab anomalia minuendam, cum centrum epicycli inter apogeum et perigeum excentrici a parte puncti L moveatur; sed cum centrum epicycli in altera semicircumferentia\Ln{5} excentrici, in qua H reperitur, sit, aequationem anomaliae et centri, scilicet arcum RV\PrNote{2}{65}{Seu potius PQ.}, a centro demendam et anomaliae addendam esse. Qua re si locus verus centri in ecliptica notus est, ab eo etiam partes proportionales differentiae augmenti et decrementi, quam epicyclus iuxta suam declivitatem in excentrico\PrNote{3}{65}{Scilicet elongationem a loco apogei in excentrico.} obtinet, cognoscuntur.

Item, cum planeta in puncto T epicycli est, a puncto Q minus quam quantitate semicircumferentiae\Ln{10} epicycli distat; locus igitur eclipticae in quo apparet locum H eclipticae superat quantitate arcus qui super perpendicularem TH\PrNote{4}{65}{Plato: « katheto Q ». — Codicis lectio incerta. — Vult arcum dimetientem angulum HET\textsubscript{1} in figura adnotationis \textbf{\textit{a}}; scilicet arcum cuius sinus est perpendicularis T\textsubscript{1}H. In figura codicis T\textsubscript{1} cum T convenit, linea visualis enim est tangens ad epicyclum (\Name{Schiaparelli}).} est. Cum planeta X occupat, arcus V[O]X epicycli dimidiam circumferentiam excedit; locus igitur eclipticae in quo apparet est minor loco L quantitate arcus super perpendicularem LX\PrNote{5}{65}{Seu potius LX\textsubscript{1}; cfr. adnot. praecedentem.} positi. Qua re media aequatio planetae \Ar{98}iuxta epicycli declivitatem aequata, centro aequato additur, si anomalia aequata planetae minor\Ln{15} quam 180° est; de centro demitur, si anomalia 180° excedit. Provenit elongatio planetae in ecliptica a puncto apogei excentrici, cuius locus in ecliptica definitur.

Regressuum planetarum causa est, quod variatio aequationis planetae in augmento et decremento diurno, quibusdam epicycli locis maior est eius itinere medio, scilicet motu diurno centri epicycli super excentricum. Si locus verus planetae quodam die determinetur, et eius \Ln{20}motui medio iter alterius diei addatur; postea de summa dematur quod primam aequationem magis quam quantitate medii itineris illius diei superat, aut summae illi talis aequatio addatur quae minor aequatione prima sit quantitate maiore quam itinere medio planetae in die, erit locus planetae in ecliptica minor loco quo antea erat (\Go{la-A31b}{\textit{b}}). Et hoc non evenit nisi planeta in propiore sectione sui epicycli fuerit, quae necessario minor est sectione superiore; nam \Ln{25}arcus excentrici utramque sectionem terminat. Pars inferior est arcus XO, superior OVRX. Qua re planeta, cum ab apogeo in epicyclo ad O pervenerit, erit quasi stans et infixus in circulo; tunc enim in lineam epicyclum tangentem, atque ab E exeuntem, incidit, et decrementum et incrementum variationis diurnae eius aequationis sunt ut motus medius diurnus; qua re moveri haud apparebit eo usque quo punctum O superaverit et in sectionem inferiorem\Ln{30} inciderit. Motus autem in ecliptica semper in anteriorem partem signorum videbitur, donec ad X pervenerit et in alteram tangentem inciderit; tunc rursus stans infixusque erit in circulo. Sed cum de puncto X surrexerit, eius motus in tota sectione superiore epicycli apparebit ad successionem signorum (\Go{la-A31c}{\textit{c}}).

Licet re vera nullus regressus planetae contingat, id tamen evenire nobis videtur, ob \Ln{35}varia centra eius sphaerarum, atque ob varios eius status in epicyclo. Sol et Luna nunquam regredi videntur quia eorum iter diurnum multis vicibus maius est quam variatio diurna aequationis; et quamquam in propiore parte epicycli moventur, hic motus haud sensibilis est.

\Ar{99}Saepe motus planetarum observavimus variis epicyclorum locis, ut in horum maxima, media, minima distantia, nec non aliis locis in quibus centrum epicycli in excentrico ab apogeo\Nal{66} plus minusve distabat. Ex his observationibus augmentum mediorum motuum in longitudine super motus a Ptolemaeo positos cognovimus, variationem eorum motuum et loca apogeorum in excentricis deprehendimus, et haec omnia correximus descripsimusque in tabulis, postquam eorum itineri in longitudine adiecimus augmentum in singulis iis motibus repertum. \Ln{5}Aequationes et loca longinquitatum fere ut quae in libro Ptolemaei sunt, reperimus, et sicut erant descripsimus; sed apogeum Iovis, quod saepe ad Lunam metiti sumus, secundum locum apparentem Lunae temporibus observationum, apparuit nobis fere 8 gradibus minus quantitate [apud Ptolemaeum] posita (\Go{la-A31d}{\textit{d}}).

Motus trium planetarum superiorum in epicyclis [i. e. in anomalia] est quod ex motu \Ln{10}medio Solis remanet si de eo motus medius planetae in longitudine dematur. Cum autem medius Veneris et Mercurii motus aequalis sit motui medio Solis, eorum anomaliae e tabulis deprehenduntur. Anomaliam Veneris fere 4° $\qfrac{1}{2}$\PrNote{1}{66}{Plat. 4°.} maiorem anomalia apud Ptolemaeum posita invenimus; anomaliam Mercurii fere 1°\PrNote{2}{66}{Cod. 2° $\qfrac{1}{2}$, Plato 11° $\qfrac{1}{2}$.} maiorem; hoc igitur per tempus inter nos et Ptolemaeum transactum divisimus, et quod ita itineri diurno anomaliae utriusque planetae \Ln{15}contingebat, uni diei addidimus. Nos enim, quantum fieri poterat, nullum errorem cognovimus quin eum correximus, licet planetarum motus non ita veraciter ut amborum luminarium cognosci possint, nam observationes planetarum fiunt cum ipsi alicui stellae fixae coniuncti exstent. Quoniam apogea planetarum eodem motu ac sphaera fixorum siderum moventur, tabulas motuum anomaliae planetarum superiorum atque tabulas itineris duorum inferiorum omittere \Ln{20}potuimus, ut etiam comparationem eorum distantiarum cum Corde Leonis [= \Gr{α} Leonis]\PrNote{3}{66}{Talis comparatio est in \Name{Theonis} tabulis.} vel cum alia stellarum fixarum. Praetermisimus quoque mentionem observationum planetarum quas locis memoratis\PrNote{4}{66}{I. e. in apogeo, perigeo, media longinquitate, aliisque locis excentrici; cfr. parum supra.} fecimus, ne nimis longa fieret de his rebus tractatio.

Latitudines trium planetarum\PrNote{5}{66}{Cfr. cap. XLVII.} superiorum, scilicet Saturni, Iovis et Martis, concordantes fere invenimus cum eo quod in Ptolemaei libro positum est; atque ut ibi erant in tabulis \Ar{100}\Ln{25}descripsimus. Sed in Veneris et Mercurii latitudinibus magnam discrepantiam invenimus secundum nostros calculos, quos etiam alio modo, quam qui in libro Ptolemaei describitur, iteravimus, eo usque quo supputationem cum observationibus concordare vidimus. Fortasse quod falsitatis in libro Ptolemaei invenimus, tribuendum est homini qui librum e Graeca lingua transtulit, aut exemplari quo interpres usus est\PrNote{6}{66}{Res ita se habet ut auctor nunc dicit; tabula enim fol. 225,r., omnino cum \textit{Almag.} XIII, 6 (ed. Halma, t. II, p. 412-413) concordat.}. Deus haec melius scit.
\UnitHead{Caput XXXII}{32}{De Arabum, Romanorum, Coptorum et Persarum aeris \Ln{35}atque de alia in aliam convertenda.}{}{Caput XXXII. De Arabum, Romanorum, Coptorum et Persarum aeris atque de alia in aliam convertenda.}

Dicit [auctor]: Nomina mensium Arabum haec sunt: al–muḥarram, ṣafar, rabī‘ prior, rabī‘ posterior, ǵumādà prior, ǵumādà posterior, raǵab, sha‘bān, ramaḍān, shawwāl, dhū ’l-qa‘dah, dhū ’l-ḥiǵǵah. Hi menses aut 30 aut 29 dies complectuntur, dhū ’l–ḥiǵǵah tantum excepto, qui 29 $\qfrac{11}{30}$ dies habet\PrNote{7}{66}{\Sic{(6)}Muslimorum annus 354 $\qfrac{11}{30}$ dies complectitur; eius basis est mensis lunaris synodicus 29\textsuperscript{\textit{d}} 31′ 50″, iam antiquissimis Chaldaeis notus.}.

\Nal{67}Nomina mensium Romanorum, iuxta incipiendi usum qui apud Graecos et Aegyptios viget, sunt: aylūl [= September]\PrNote{1}{67}{Ceteri Arabum scriptores, ut al-Farghānī, Ḥabash, al-Mas‘ūdī, al-Bīrūnī, Kūshiyār al-Ǵīlī, Abū ’l–ḥasan al-Marrākushī, Ulugh Beg, etc., primum mensem anni Romani (i. e. Byzantini) tishrīn I, sive Octobrem, faciunt, ut mos communis apud Syros erat. Noster contra a I Septembris incipit, \textit{indictionum} usum sequens, ut in imperio Byzantino, praesertim Constantinopoli et Antiochiae, mos erat. Cfr. \Name{Abū ’l-faraǵ}, \textit{Historia dynastiarum}, ed. Ṣālḥānī, Beyrūt 1890, p. 98; et \Name{Ideler}, \textit{Handbuch der mathem. u. techn. Chronologie}, Berlin 1825-26, t. I, p. 434, 453-454; t. II, p. 359 sq.} cum 30 diebus, tishrīn prior cum 31, tishrīn posterior cum 30, kānūn prior cum 31, kānūn posterior cum 31, subāṭ cum 28 $\qfrac{1}{4}$, — quae quarta pars per tres se subsequentes annos collecta, quarta vice annum bisextilem efficit, ita ut subāṭ \Ln{5}29 dies tunc habeat, — ādhār cum 31, nīsān cum 30, ayyār cum 31, ḥazīrān cum 30, tammūz cum 21, āb [= Augustus] cum 31. Dies igitur anni Romani 365 $\qfrac{1}{4}$ sunt; anno autem bisextili, cuius subāṭ 29 dies integros habet, Deo volente 366.

Nomina mensium Persarum sunt: farwardīn–māh\PrNote{2}{67}{Vox \textit{māh} Persice « mensem » significat.}, cuius primus dies \textit{an–nayrūz}\PrNote{3}{67}{Corruptio Arabica vocis Persicae \textit{nawrōz} i. e. « novus dies », quo nomine Persae vetustissimi diem aequinoctii vernalis indicabant.} appellatur, ardibihisht–māh, khurdādh–māh, tīr–māh, murdādh–māh, shahrīwar–māh, mihr–māh, \Ln{10}ābān-māh — cuius vigesimus sextus dies \textit{al–farwardaǵān} appellatur, quo nomine vocantur decem dies, quorum quinque reliquam partem mensis ābān–māh usque ad 30 efficiunt, et quinque extra menses computantur; decimus\PrNote{4}{67}{Cod. « vicesimus ».} sextus dies autem mensis mihr–māh vocatur \textit{al–mihraǵān}; — ādhar–māh, day–māh, bahman–māh, isfandarmadh–māh. Singuli menses 30 \Ar{101}dies habent, et post ābān–māh 5 dies adduntur extra menses relicti. Dies igitur anni Persici, \Ln{15}Deo volente, 365 sine fractionibus sunt.

Nomina mensium Coptorum sunt: tūt [\Gr{ϑώϑ}], bābah [\Gr{φαωφί}], atūr [\Gr{ἀϑύρ}], kiyahk [\Gr{χοϊάκ}], ṭūbah [\Gr{τυβί}], amshīr [\Gr{μεχίρ}], barmahāt [\Gr{φαμενώϑ}], barmūdhah [\Gr{φαρμουϑί}], bashans [\Gr{παχώμ}], bawūnəh [\Gr{παϋνί}], abīb [\Gr{ἐπιφί}], misrī [\Gr{μεσορῆ}]. Singuli menses 30 dies habent, et post menses quinque dies adduntur, \textit{additicii} [\Gr{ἐπαγόμενα}] appellati. Annus Coptorum 365 $\qfrac{1}{4}$ dies habet, sed \Ln{20}quarto quoque\PrNote{5}{67}{Quinto quoque anno, iuxta veterum Romanorum loquendi usum; sed iam chronologici scriptores, ut Censorinus, Martianus Capella ceterique, sicut recepi scribunt.} anno 366. Aera Romanorum et Coptorum apud Aegyptios ab Alexandro Macedone incipit, apud Romanos ab annis Alexandri Dhū ’l–qarnayn [i. e. Bicornis]; inter haec duo initia 12 anni Aegyptii intercedunt (\Go{la-A32a}{\textit{a}}).

Si initium cuiuslibet mensis annorum hegirae scire vis, annos integros hegirae in 354 $\qfrac{11}{30}$ multiplica; quod exibit vide an fractionem habeat, quam, si dimidio die minor est, neglige, \Ln{25}at si maior, velut diem integrum supputa et diebus inventis adde. Provenient dies ab initio hegirae usque ad finem illius anni; hic numerus \textit{origo} vocatur. Quinque\PrNote{6}{67}{Nam primus dies aerae hegirae, iuxta astronomorum usum, quinta feria fuit; iuxta usum civilem contra feria sexta.} dies origini adde; de summa quoties potes septem deme; residuum, quod necessarie septem vel numerus minor septem erit, est signum anni sequentis; quo de die dominica dempto, remanet primus dies mensis al–muḥarram anni nondum perfecti in quo es. — Si alium mensem cupis, signo anni \Ln{30}dies adde pro mensibus integris iam transactis, duos dies propter mensem et unum diem propter mensem alterum alterne computans; scilicet tres dies pro altero quoque mense lunari, et duos pro mense qui solus remanet, sume. Quoties potes de hac summa septem deme; residuum, quod necessarie septem aut minus septem erit, de die dominica proiice\PrNote{7}{67}{I. e. supputa a die dominica incipiens.}; exibit primus\Nal{68} dies mensis quaesiti. Hoc calculo tabulae astronomicae et chronologicae supputantur\PrNote{1}{68}{Eadem regula apud \Name{al-Bīrūnī}, \textit{Chron.}, 196 (= 176 versionis). — Aliter \Name{Aboul Hhassan}, cap. VI, p. 85-87, et \Name{Oloug-Beg}, p. 11–12.}; alias vias ne deligas, quae numerum vero maiorem aut minorem dant.

Si initia mensium Romanorum ad aeram Dhū ’l–qarnayn, iuxta incipiendi usum Aegyptiorum, scire cupis, annis integris Dhū ’l–qarnayn quartam ipsorum partem\PrNote{2}{68}{Nam si dies huius anni, scilicet 365 $\qfrac{1}{4}$, per 7 dividantur, residuum 1 $\qfrac{1}{4}$ est.} adde, et si \Ln{5}cum summa fractionem invenis, fractionem, sive maior sive minor est dimidia parte, omnino neglige. Partem integram summae in 365 dies multiplica; de producto quoties potes septem deme; quod exibit, septem aut infra septem, erit signum anni. Illud de die dominica proiice, et habebis primum diem mensis aylūl anni incepti in quo es\PrNote{3}{68}{Ut supra vidimus, auctor aeram Seleucidarum a primo die mensis aylūl (Septembris) incipit. Initium igitur huius aerae (anno 312 a. Chr. n.) septima feria fuit, non secunda ut esse debet si a tishrīn priore (Octobre) annus inchoetur.}. Si fractio dimidiam partem \Ar{102}aequabat, hic annus bisextilis est; si dimidia parte maior aut minor, [nequaquam]. — Si alium \Ln{10}mensem quam aylūl cupis, signo anni binos vel ternos dies pro singulis mensibus transactis adde, prout mensis 30 aut 31 dies contineat; pro mense subāṭ autem nihil sume, nisi annus bisextilis sit, tunc enim pro subāṭ unus dies est accipiendus. De eo quod exibit quoties potes septem deme; postea, ut supra diximus operans, primum diem mensis quaesiti, Deo volente, invenies.

\Ln{15}Si initia mensium Persarum cognoscere vis, semper tres adde\PrNote{4}{68}{Nam aerae Yazdaǵird initium fuit feria tertia (16 Iunii 632 post Chr. n.).} annis integris Yazdaǵird filii Shahriyār filii Chosrois regis Persarum; summam in 365 multiplica; de producto quoties potes septem deme; residuum, quod septem vel minus septem erit, de die dominica proiice; numerus exiens erit primus dies mensis farwardīn–māh, scilicet dies an–nayrūz. — Si alium mensem vis, signo anni, cuius an–nayrūz cognovisti, pro singulis mensibus integris praeteritis \Ln{20}binos dies adde, mense ābān–māh excepto pro quo nihil est sumendum\PrNote{5}{68}{Nam post ābān-māh scriptores Muslimi quinque dies additicios sive epagomena ponunt; 2 + 5 = 7, qua re mensis sequens ādhar-māh eadem feria incipit ac ābān-māh.}; de summa quoties potes septem deme; residuum, ut iam docuimus, de die dominica proiice, et dies ad quem pervenies erit initium mensis quaesiti.

Scias Coptos (\Go{la-A32b}{\textit{b}}) tribus diebus in initio mensis aylūl Graecos Aegypti praecedere, qu contra illos una die quarto quoque anno in chronologia praecurrunt\PrNote{6}{68}{Eo igitur anno Copti tantum duobus diebus Graecos antecedunt.}. Si vis initia mensium \Ln{25}Coptorum cognoscere, annis integris Dhū ’l–qarnayn semper 6\PrNote{7}{68}{Nam primus dies aerae Dhū ’l-qarnayn fuit feria septima, primus aerae Coptorum feria sexta. — Codex 7 habet, Plato 5.} adde; summam in dies unius anni multiplica; de producto quoties potes septem deme; postea, ut supra diximus operans cum residuo\PrNote{8}{68}{Cum hoc conveniunt quae Plato habet: « quodque minus 7 remanserit a dominica die proiice ».}, numerus ad quem pervenies erit primus dies mensis aylūl, sive thōth, intrantis anni. Si alium mensem cupis, signo anni adde binos dies pro singulo mense integro iam transacto; de summa quoties potes septem deme, residuum a die dominica proiice, et exibit initium\Ln{30} mensis quaesiti. Si iam omnes menses praeterierint, post hoc quinque dies proiice, et habebis initium sequentis anni; nam quinque dies illi, Deo volente, sunt epagomena quae extra menses numerantur.

Si Romanorum aeram ab aera hegirae, quod conversio vocatur, discere cupis atque scire quo Romanorum die, mense et anno post Dhū ’l–qarnayn es, origini Arabicae, quam supra \Nal{69}explicavimus, 317\PrNote{1}{69}{Sunt dies qui ex anno 933 Dhū ’l-qarnayn vel Seleucidarum praeterierant cum dies hegirae fuit. Nam al-Battānī initium anni Romani 1 Sept. facit, et diem hegirae 15 Iulii.} adde, nec non dies anni Arabici vertentis iam transactos; hanc summam per 365 $\qfrac{1}{4}$ dies divide; provenient anni integri, quibus 932\PrNote{2}{69}{Male Plato 933; nam ante annum hegirae tantum 932 anni Seleucidarum iam perfecti erant.} semper adde, et habebis integros\Ar{103} annos Dhū ’l–qarnayn. De diebus, qui in divisione praeter annos perfectos remanserint, numerum dierum singulorum mensium, ab aylūl incipiens, deme; habebis ita menses integros; \Ln{5}dies autem qui mensem non perficiunt, sunt dies iam praeteriti ex mense in quo es. Fractiones residuae non supputantur; sed si fractio fuerit $\qfrac{1}{2}$, annus in quo es, scilicet annus sequens annos perfectos repertos, bisextilis erit; qua re eius mensi subāṭ 29 dies, volente Deo, tribue.

Si aeram Coptorum veraciter ab aera Romanorum discere vis, annos Dhū ’l–qarnayn simul ac annum in quo es, etiamsi unus tantum dies ex eo transierit, sume; de iis 287\PrNote{3}{69}{Plato male 387. — Sunt anni inter aeram Dhū ’l-qarnayn (vel Seleucidarum, iuxta al-Battānī 1 Sept. 312 ante Chr. n. incipientem) et aeram Coptorum (idest Augusti, cuius initium, iuxta al-Battānī, 29 Aug. 25 ante Chr. n.).} \Ln{10}deme; residui quartam partem accipe, cuius fractiones, si habeantur, neglige. Si nulla fractio exstat, annus tuus bisextilis est. Ergo, si nulla fractio habetur, de eo quod ex quartis partibus collectum tibi provenit, unum diem eo usque quo\PrNote{4}{69}{Pro \AR{الى} cod. \AR{الا} « hoc excepto quod » habet.} subāṭ transierit deme; subāṭ autem praeterito\PrNote{5}{69}{Cod. « si subāṭ non praeterierit ».}, iis quartis partibus illum diem adde. Ei quod exibit semper tres dies sunt adiicendi, quibus Copti Graecos praecedunt in initio mensis aylūl sive thōth. Huic summae etiam \Ln{15}dies ab initio aylūl ad tuum diem transactos adde; si hoc 365 superabit, de eo 365 deme, et annis Dhū ’l–qarnayn iam repertis unum annum integrum adde. Si annus est bisextilis, mensi subāṭ praeterito 29 dies tribue, et 366 dies de diebus antea repertis deme. Remanent dies transacti ex anno Coptico vertenti; igitur, a thōt incipiens, pro singulis mensibus 30 dies deme, ut menses perfectos habeas; quod infra 30 remanebit, erunt dies iam praeteriti e mense \Ln{20}Coptico in quo es. Ad hanc aeram in canone Theonis motus planetarum reperiuntur, cum iis annis 12\PrNote{6}{69}{Male Plato 15.} alii addantur, ut ab Alexandri Macedonis morte incipiant; primum mensem autem in [Theonis] tabulis descriptum, in numero mensium ne ponas\PrNote{7}{69}{In tabulis Theonis motus Solis, Lunae et quinque planetarum pro initio non pro fine mensium, dierum, horarum ponuntur; sub primo mense vel die vel hora igitur nulli sunt.}.

Si aeram Persarum per aeram hegirae vis, adde originem Arabicam ei quod ex anno praeteriit, mensibus alterne 30 et 29 dies tribuens; huic summae adde quoque dies praeteritos \Ln{25}ex mense Arabico in quo es, et habebis numerum dierum ab hegirae initio ad diem quaesitum. De quibus 3624\PrNote{8}{69}{Male Plato 3655.} dies, qui inter hegiram et aeram Yazdaǵird sunt, deme; residuum per 365 divide, et exibunt anni integri a Yazdaǵird mortuo\PrNote{9}{69}{Sic! Pro « a Yazdaǵird rege ». Error apud Arabes haud rarus.}. De eo quod infra 365 remanserit, dies singulorum mensium, a farwardīn–māh incipiens, deme, et dies ad quem pervenies \Ar{104}erit ultimus dies transactus mensis Persici vertentis. Si ābān–māh etiam numerare debes, ei \Ln{30}35 dies tribue, ob 5 dies additicios illos qui ei adduntur, id est post eum detrahuntur nec supputantur. Dies autem qui sequitur ultimum anni Persici diem, an–nayrūz est. Haec scito atque intellige, ut, volente Deo, veritatem invenias.

Si aeram hegirae per aeram Romanorum, secundum Aegyptiorum initium, scire vis, de annis perfectis Dhū ’l–qarnayn 932\PrNote{10}{69}{Plato 935.} deme; residuum in 365 $\qfrac{1}{4}$ dies multiplica, fractiones \Ln{35}quoque servans. De diebus repertis 317 deme, et residuo adde dies anni vertentis ab initio \Nal{70}aylūl praeteritos; summa est numerus dierum qui ab hegirae initio ad positum diem transiverunt. Eos per 354\PrNote{1}{70}{Plato 365.} $\qfrac{11}{30}$ divide; exibunt anni perfecti post hegirae initium. Si cum eo quod infra unum annum remanserit, sit fractio minor quam $\qfrac{1}{2}$, eam omnino neglige; si maior quam $\qfrac{1}{2}$, eam velut diem integrum supputa et reliquis diebus adde. Eos postea ab initio mensis\Ln{5} al–muḥarram proiice, singulis mensibus alterne 30 et 29 dies tribuens; exibunt menses integri praeteriti ex anno hegirae in quo es. Dies infra unum mensem residui, sunt dies transacti ex mense Arabico vertenti.

Si aeram hegirae per aeram Persarum quaeris, annos integros Yazdaǵird in 365 multiplica, et producto dies ab initio mensis farwardīn–māh ad diem constitutam praeteritos adde; \Ln{10}hanc summam et 3624\PrNote{2}{70}{Plato 3655.} in unum collige; provenient dies ab hegirae initio transacti, quos in annos Arabicos, ut docuimus, converte.

Si aeram Persarum ex aera Romanorum vis, de annis integris Dhū ’l–qarnayn deme 943\PrNote{3}{70}{Plato 953. — Sunt anni ab aera Seleucidarum ad aeram Yazdaǵird.}; remanent anni quaesiti, quorum quartam partem sume, fractiones, si fuerint, omnino negligens. Diebus illius quartae partis semper 77\PrNote{4}{70}{Sunt dies inter initium aerae Yazdaǵird (16 Iun.) et initium cuiusque anni Dhū ’l-qarnayn (iuxta al-Battānī 1 Sept.). — Tot dies quot sunt anni illius quartae partis addi debent, quia Romanorum annus 365 $\qfrac{1}{4}$ dies complectitur, Persarum 365 tantum.} nec non quod ab initio aylūl ad diem \Ln{15}datum transierit, adde; si summa 365 excedit, de ea 365 deme, et annis antea repertis alium annum adde; de diebus residuis dies singulorum mensium, a farwardīn–māh incipiens, iuxta ea quae diximus detrahe. Si fractio, quae cum quarta parte memorata annorum exit, $\qfrac{3}{4}$ sit, \Ar{105}annus erit bisextilis, qua re eius mensi subāṭ 29 dies tribues. — Si scire cupis in quem mensium Romanorum diem incidat an–nayrūz proximi anni, quartam partem illam cum 77 in \Ln{20}unum collectam deme de 366; de residuo, ab aylūl incipiens, dies singulorum Romanorum mensium detrahe; dies ad quem pervenies erit an–nayrūz sive initium anni Persici qui sequitur annum in quo es. Dies et menses Persarum post an–nayrūz, eo modo quem supra docuimus deprehendes (\Go{la-A32c}{\textit{c}}).

Si quid aerae Romanorum iam transierit supputare cupis per aeram Persarum, annos \Ln{25}integros Persarum in 365 dies multiplica; producto adde dies ab initio farwardīn–māh ad diem datum transactos; summam per 365 $\qfrac{1}{4}$ divide; exibunt anni perfecti, quibus 943\PrNote{5}{70}{Plato 953.} annos adde. Quod provenit sunt anni integri a Dhū ’l–qarnayn. De diebus residuis, dies singulorum mensium deme, ab aylūl incipiens et fractiones negligens; quod si nulla fractio exstat, annus est bisextilis, eiusque subāṭ 29 dies habet.

\Ln{30}Si aeram Romanorum per aeram Coptorum scire cupis, de Coptorum annis, qui sunt anni Aegyptii a Dhū ’l–qarnayn, 287\PrNote{6}{70}{Plato 387, ut supra.} deme; quartam partem residui de diebus transactis ex anno Coptico in quo es, ab initio thōth ad diem datum, detrahe; ex eo quod remanet deme 3\PrNote{7}{70}{Sunt dies quibus Copti in incipiendo anno Romanos praecedunt (29 Aug.—1 Sept.). Plato 30.} dies, et residuum de initio aylūl proiice. Invenies ultimum diem transactum mensis Romani in quo es. Si dies quartae partis superant dies ab initio thōth collectos, de annis Coptorum \Ln{35}deme annum, et diebus tuis adde 365; de hac summa dies quartae partis detrahe, et quod remanet ab initio aylūl, ut supra diximus, proiice. Si in quarta parte fractio habeatur, eam neglige.

Si 12\PrNote{8}{70}{Plato 15.} addis annis integris Coptorum habes annos ab Alexandro Macedone mortuo; quibus si 424\PrNote{9}{70}{Aera enim Philippi Aridaei (i. e. ab Alexandro Macedone mortuo) 424 annos Aegyptios (365 dierum) incepit post initium aerae Nabonassaris. — Plato 535.} annos Aegyptios adiicis, invenis annos ad quos in libro Ptolemaei reperiuntur \Nal{71}motus planetarum, scilicet annos Copticos ab initio regni Bukhtanaṣṣar primi\PrNote{1}{71}{Hoc nomine Arabes Nabonassarum appellant.}, usque ad annum in quo es, simul cum diebus vertentis anni. — Nos tabulas aerarum Arabicae et Romanae descripsimus\PrNote{2}{71}{Fol. 158,r. et seqq.}, quibus altera in alteram converti potest; tabulas quoque ad cognoscenda initia earum mensium posuimus; et harum tabularum omnium usum explicavimus, ut, \Ln{5}si Deus vult, quod necessarium est facile quolibet tempore deprehendi possit.
\UnitHead{Caput XXXIII}{33}{\Ar{106}\Ln{10}De cognoscendis locis mediis et veris Solis in ecliptica\PrMark{3}, ad aeram Romanorum et ad aeram Arabum.}{}{Caput XXXIII. De cognoscendis locis mediis et veris Solis in ecliptica, ad aeram Romanorum et ad aeram Arabum.}\PrText{3}{71}{I. e. de longitudine media et vera Solis.}

Dicit [auctor]: Si locum Solis in ecliptica ad aeram Romanorum scire cupis, annos integros Dhū ’l-qarnayn sume; annum autem in quo es cum iis non numera nisi meridies ultimi \Ln{15}diei subāṭ iam transierit (\Go{la-A33a}{\textit{a}}). In tabula annorum Romanorum collectorum\PrNote{4}{71}{Fol. 186,v.}, qui cum intervallo 20 descripti sunt, in columna numerorum tuos annos quaere; si numerum tuo aequalem non invenis, proxime inferiorem sume. Postea gradus, minuta et secundas ei in columna medii motus Solis respondentia accipe. Annos autem in tabulis repertos de annis qui tibi provenerant deme; residuum quaere in tabula annorum singulorum\PrNote{5}{71}{Fol. 187,r.}, et quod ei respondet e gradibus,\Ln{20} minutis et secundis motus medii Solis scribe sub gradibus, minutis et secundis antea inventis. Quo facto, in tabula mensium Romanorum\PrNote{6}{71}{Fol. 187,v.}, motum medium Solis respondentem ultimo mensi perfecto sume, et sub motibus antea notatis scribe; idemque, in tabula dierum\PrNote{7}{71}{Fol. 188,r.}, fac cum diebus transactis mensis Romani in quo es. Postea secundas, quas alias sub aliis scripsisti, in unum collige; de summa [quoties potes] 60 deme; residuum sunt secundae; vices \Ln{25}autem quibus numerum 60 detraxisti, velut minuta supputa et minutis adde. Quo facto, cum minutis ita proventis operare ut cum secundis fecisti; vices quibus 60 detrahere potes, ut gradus supputa et gradibus adde. Denique gradus iam scriptos et hos gradus e minutis ortos \Ar{107}simul collige; si tunc circulum unum vel plures — et circulus 360° complectitur — excedunt, de iis tot vicibus circulum [i. e. 360°] deme quot necesse sunt ut numerus minor quam 360 proveniat.\Ln{30} Summa graduum, minutorum et secundarum quae ex quatuor partibus ita collegisti, est locus Solis in ecliptica secundum eius motum medium ab initio Arietis. De gradibus quoties potes triginta gradus, qui signum perficiunt, deme; quod infra triginta remanet sunt gradus, minuta, secundae, quae Sol iam percurrit in signo nondum perfecto.

Si motum medium Solis ad aeram Arabum quaeris, annos hegirae simul cum anno in \Ln{35}quo es sume; numerum aequalem vel proxime inferiorem quaere in tabula motus medii Solis\PrNote{8}{71}{Fol. 164,v.}, in columna annorum Arabum collectorum, qui cum intervallo 30 descripti sunt; postea fac ut de annis mensibusque Romanis docuimus. Quod ex summa proveniet, post reiectionem circulorum\PrNote{9}{71}{Ut in Almagesto \Gr{κύκλος}, ita apud al-Battānī « circulus » indicat 360°. Vide supra l. 28 huius paginae.}, erit motus medius Solis ad aeram hegirae, sicut eum antea ad annos Romanos inveneras. Similiter motus medios ceteraque quae ad reliquos planetas pertinent cognosces.

\Nal{72}Si apogeum de medio Solis motu demitur, remanet anomalia Solis, quam sub motu medio scribe. Postea in columnis numerorum in tabulis aequationis Solis\PrNote{1}{72}{Fol. 189,v. et seqq.} eam quaere; gradus, minuta, secundas ei in columna aequationis Solis respondentia accipe et sub anomalia scribe. Si anomalia Solis, cuius aequationem sumpsisti, minor quam 180° est, aequationem de motu \Ln{5}medio deme; at si 180° superat, aequationem motui medio adde. Exibit locus verus Solis in ecliptica; quem si de initio Arietis proieceris, singulis signis 30° tribuens, invenies locum Solis in signo ad quod pervenisti.

Haec aequatio est ad horam meridianam urbis ar–Raqqah eo die quo calculus fit.

Si cum anomalia sunt etiam minuta, sume aequationem graduum integrorum; postea, ex \Ln{10}differentia inter hanc aequationem et aequationem numeri in tabula statim superioris, accipe partem eadem proportione qua minuta data ad 60 sunt. Proventum de servata aequatione graduum deme, si haec maior est, vel ei adde, si est minor; exibit aequatio respondens anomaliae datae. Similiter, Deo volente, fac, si cum anomalia Lunae et quinque planetarum minuta sint.

Apogeum Solis, primo die mensis ādhār anni 1191 a Dhū ’l–qarnayn\PrNote{2}{72}{1 Mart. 880 post Chr. n.}, erat circiter in \Ar{108}\Ln{15}22° 15′ Geminorum sive 82° 15′\PrNote{3}{72}{Plat. 85° 15′. — Cfr. adnot. \textbf{\textit{c}} ad cap. XXVII.} ab Arietis initio. Si locum verum Solis ante vel post hunc annum determinare cupis, intervallum annorum cognosce, et singulis 66 annis Romanis unum gradum tribue\PrNote{4}{72}{Praecessio annua igitur est 54″ 33‴; cfr. caput LI.}; gradus et minuta hoc modo inventa de 82° 15′\PrNote{5}{72}{Plat. 63° 15′.} deme, si tempus quaesitum eo anno est anterius, vel 82° 15′ adde si posterius; exibit apogeum Solis anno quaesito. Apogeum enim eodem motu quo sphaera stellarum fixarum volvitur, movetur, quem observationibus\Ln{20} invenimus unius gradus esse in 66 annis Romanis vel in 68 circiter annis lunaribus. — Si calculum ad aeram Arabum ducis, fac ut diximus.
\UnitHead{Caput XXXIV}{34}{De cognoscendis quolibet Terrae loco horis correctis, quae sunt horae aequinoctiales, et horae mediae etiam appellantur, post meridiem urbis ar-Raqqah.}{}{Caput XXXIV. De cognoscendis quolibet Terrae loco horis correctis, quae sunt horae aequinoctiales, et horae mediae etiam appellantur, post meridiem urbis ar-Raqqah.}

\Ln{30}Dicit [auctor]: Qualibet regione nunc scire cupis horas correctas, scilicet horas secundum quas in hoc libro motus stellarum reperiuntur, nam in eo stellae determinantur ad meridiem diei, quo calculus fit, in urbe ar–Raqqah. Hic est meridies crastini diei\PrNote{6}{72}{Nam, ut in cap. XXIX vidimus, al-Battānī diem a meridie incipit, non ab occasu Solis ut Muslimi (praeter astronomos) solent.}; qua re septima hora temporalis diurna est hora prima diei sequentis, et similiter usque ad occasum Solis, qui horam sextam diei efficit, aut usque ad sextam noctis quae est illius diei duodecima; et pariter\Ln{35} usque ad ortum Solis crastinum et ad novi diei meridiem, quo nychthemerum terminatur.

Cognito horarum numero a meridie ad horam datam diei vel noctis, multiplica horas diurnas in tempora horaria diei, quae ex gradu Solis in tuo climate deprehenduntur; horas nocturnas multiplica in tempora horaria noctis, quae per nadir gradus Solis habentur. De eo quod proveniet deme gradus et minuta quae in columna aequationis nychthemerōn, in tabulis \Ar{109}\Ln{40}ascensionum rectarum\PrNote{7}{72}{Fol. 179,v. et seqq.}, sub gradu Solis describuntur; residuum per 15 divide, et exibunt \Nal{73}horae aequinoctiales mediae pomeridianae, quae e diebus inaequalibus in dies aequales conversae sunt. Si calculum in urbe ar–Raqqah ducis, hae sunt horae correctae; si in alia urbe, differentiam longitudinis ex tabula longitudinum urbium\PrNote{1}{73}{Fol. 172,v. et seqq.} sume, et per 15 divide; horae et partes unius horae ita repertae sunt horae distantiae [longitudinalis]. Si urbis longitudo superat\Ln{5} longitudinem ar-Raqqah, quae 73° 15′\PrNote{2}{73}{Male Plato 75° 15′. Cfr. quoque cap. XLII.} est, horas distantiae de horis aequinoctialibus mediis ea in urbe post meridiem repertis deme, urbs enim erit ab oriente ar-Raqqah; at si longitudo urbis minor est, horas distantiae iis horis adde. Exibunt horae aequinoctiales pomeridianae in urbe ar–Raqqah, scilicet horae correctae. Has in columnis horarum quaere, et motus Solis, Lunae et quinque planetarum illis respondentes adde motibus mediis repertis ad \Ln{10}tempus meridianum diei quo calculus ducitur\PrNote{3}{73}{Praecepta similia ad horas aequinoctiales temporis medii Alexandriae supputandas leguntur in \Name{Theonis} \textit{Canone}, ed. Halma, t. I, p. 37-39.}.

Si horae datae sunt antemeridianae, de diebus praeteritis ab initio mensis ad diem calculi unum diem deme; horas pomeridianas diei qui tuum praecedit sume usque ad horam datam, et iis, ut diximus, utere.
\UnitHead{Caput XXXV}{35}{De supputatione ascendentis et duodecim domorum per horas, et de inveniendis horis per ascendens.}{}{Caput XXXV. De supputatione ascendentis et duodecim domorum per horas, et de inveniendis horis per ascendens.}

Dicit [auctor]: Si ascendens et reliquas e duodecim domibus per horas transactas diei vel noctis scire cupis, — licet haec iam summatim exposita sint in capite huius libri de cognoscendis horis ex altitudine [i. e. cap. XVI] — si tempus est diurnum horas ab ortu Solis, si nocturnum horas ab occasu ad horam datam sume. Si horae sunt aequinoctiales, eas in 15 \Ln{25}multiplica; si temporales diurnae, in tempora horaria diei; si temporales nocturnae, in tempora\Ar{110} horarum noctis. Productum horarum diei adde temporibus ascensionum climatis quae gradui Solis respondent; productum horarum noctis adde temporibus ascensionum climatis quae nadir gradus Solis respondent. Si summa maior circulo [i. e. 360°] est, de ea 360° deme; si minor, eam ut est serva. Deinde per eam ascendens et medium Caelum inveni via quam in \Ln{30}anteriore libri parte\PrNote{4}{73}{Cap. XIII et XVI.} docuimus: idest in tabulis ascensionum climatum quaere numerum repertum, et gradus signorum ei respondens erit gradus ascendentis in eo signo in quod incideris. Si autem numerum in tabulis ascensionum rectarum quaesieris, gradus signorum ei respondens erit gradus medii Caeli. — Ascendente cognito, etiam occidens, quod eius nadir est, notum fit; gradus autem quartae [domus] est nadir paxilli medii Caeli.

\Ln{35}Si ex horis pomeridianis discere cupis ascendens, horas a meridie ad tempus datum numera; si aequinoctiales sunt, eas in 15 multiplica; si temporales, horas diurnas in tempora horaria diei, nocturnas in tempora horaria noctis multiplica. Productum adde ascensionibus rectis gradus Solis, et per hanc summam, Deo volente, ascendens et medium Caelum ea via quam docuimus deprehendes.

\Ln{40}Si duodecim domorum reliquas determinare vis, tempora horaria gradus ascendentis in eo climate duplicata adde ascensionibus quibus ascendens et medium Caelum cognovisti, scilicet \Nal{74}temporibus ascensionum obliquarum gradus ascendentis\PrNote{1}{74}{Quae sunt ascensio recta medii Caeli, ut p. 73, l. 31-35, dixit; ascensiones rectas enim ab initio Capricorni numerat (cap. V, p. 14, l. 10-12, ibique adn. \textbf{\textit{b}}). Praeceptum ergo est: tempora horaria (i. e. longitudinem horae temporalis) ascendentis adde duplicata ascensioni rectae medii Caeli.}. Summam inter ascensiones rectas quaere; gradus zodiaci ei respondens erit initium undecimae domus in signo in quod numerus graduum inciderit. Eadem tempora quibus initium undecimae domus cognovisti adde temporibus duplicatis quoque gradus ascendentis\PrNote{2}{74}{I. e. ascensionem rectam quae initio undecimae domus respondet adde iisdem temporibus horariis duplicatis ascendentis.}; summam inter ascensiones rectas quaere, et gradum \Ln{5}zodiaci ei respondentem sume, nam est initium duodecimae domus in signo in quod numerus graduum incidit. — Eadem tempora duplicata adde etiam numero per quem initium duodecimae domus\PrNote{3}{74}{I. e. ascensioni rectae initii duodecimae domus.} cognovisti; summam inter ascensiones rectas quaere, et quod ei responderit erit gradui ascendentis veraciter aequale.

Eadem tempora duplicata de 60° deme; quod remanet, — et etiam est\PrNote{4}{74}{Scilicet appellatur.} duplorum temporum\Ln{10} residuum\PrNote{5}{74}{Est longitudo horae temporalis nocturnae.}, — adde numero quo gradum ascendentis in sphaera recta cognovisti, \textit{et} \Ar{111}\textit{quem te docui gradui ascendentis aequalem esse}\PrNote{6}{74}{Deest apud Platonem. Interpretandum: et quem vidimus ascensioni rectae ascendentis aequalem esse.}; summam inter ascensiones rectas quaere, et gradus zodiaci ei respondens erit initium II domus. Residuum duplorum temporum adde numero [ascensionis rectae] quo initium II domus cognovisti; gradus zodiaci qui in ascensionibus rectis huic summae respondet erit initium III domus. Similiter duplorum temporum \Ln{15}residuum adde numero [ascensionis rectae] quo initium III domus cognovisti; ad gradum IV [domus]\PrNote{7}{74}{Plato: « ad angulum Terrae ». Initium enim quartae domus apud Arabes « paxillus Terrae » (\Gr{ὑπό}- \Gr{γειον}) appellatur.} ita pervenies (\Go{la-A35a}{\textit{a}}).

Harum domorum initiis cognitis, omnia reliqua nota fiunt; initium enim V est nadir initii XI, initium VI nadir initii XII, [initium VII nadir initii I]\PrNote{8}{74}{Deest quoque apud Plat.}, initium VIII nadir initii II, et initium IX nadir initii III. Vox autem \textit{nadir}\PrNote{9}{74}{Arabice \textit{naẓīr}; vulgus in multis Arabicis regionibus litteram \textit{ẓ} ut \textit{ḍ} efferebat et effert.} significat gradum alteri de diametro oppositum,\Ln{20} id est 180° ab altero distantem. Si quae diximus feceris, gradus zodiaci in quos initia duodecim domorum omnium incidunt determinaveris.

Ad cognoscendas horas ex ascendente, ascendens datum observa; si inter gradum Solis et eius nadir reperitur ad successionem signorum, tempus est diurnum; si in spatio a nadir Solis ad gradum Solis, tempus est nocturnum. Cum diurnum sit, ascensiones gradus Solis deme \Ln{25}de ascensionibus gradus ascendentis in climate; remanet quod sphaerae caelestis revolutum est ab ortu Solis ad ortum ascendentis. Cum tempus sit nocturnum, tempora ascensionalia nadir gradus Solis deme de temporibus ascensionum gradus ascendentis; remanet id quod caelestis sphaerae revolutum est ab occasu Solis ad ascendentis ortum. — Si tempus est diurnum, arcum revolutum sphaerae per tempora horaria diei divide; quotiens horas integras indicabit, \Ln{30}residuum fractiones horae. Si tempus est nocturnum, arcum sphaerae revolutum divide per tempora horaria noctis; exibunt horae temporales nocturnae iam praeteritae. Si contra illum arcum per 15 diviseris, habebis horas aequinoctiales.
\UnitHead{Caput XXXVI}{36}{\Nal{75}De loco vero Lunae in ecliptica cognoscendo.}{}{Caput XXXVI. De loco vero Lunae in ecliptica cognoscendo.}

Dicit [auctor]: Si locum verum Lunae, ut in ecliptica apparet\PrNote{1}{75}{Scilicet longitudinem veram.}, quocumque tempore scire vis, motum medium et anomaliam Lunae die atque hora datis eo modo quem tibi ostendi\PrNote{2}{75}{Cap. XXXIII, pag. 71-72, ubi praecepta ad calculum Solis, Lunae et quinque planetarum inserviunt.} \Ar{112}ex quatuor partibus collige; item horas correctas\PrNote{3}{75}{Sunt horae aequinoctiales temporis medii ar-Raqqah; cfr. cap. XXXIV, p. 72-73.} et motum medium Solis ad idem tempus cognosce. Postea motum Solis medium de medio motu Lunae deme, et residuum duplica; habebis \Ln{10}duplam elongationem, de qua, si circulum [i. e. 360°] excedat, 360° deme. Residuum in columnis numerorum ex tabulis aequationis Lunae\PrNote{4}{75}{Fol. 189,v. et seqq.} quaere; quod ei respondet in tertia\PrNote{5}{75}{Columna numerorum aut columna aequationis Solis non computatur.} columna et ex minutis quartae columnae sume, atque suo loco pone; id est quod e tertia columna provenit, cum sit aequatio anomaliae, sub anomalia scribe; minuta autem quartae, quae sunt portiones inaequalitatis, seorsum pone. Si dupla elongatio, per quam cognovisti aequationem, \Ln{15}minor est 180 gradibus, aequationem anomaliae nunc inventam adde anomaliae; si autem 180° superat, aequationem de anomalia deme. Provenit anomalia Lunae aequata, cuius numerum in iisdem aequationis Lunae tabulis quaere; quod ei respondet in quinta columna, minima longinquitate inscripta, pone sub minutis quartae columnae. Postea etiam aequationem simplicem quae in secunda columna illi anomaliae aequatae respondet, seorsum scribe. Minuta \Ln{20}quartae columnae vide quae pars sint ex 60, scilicet utrum dimidia an quarta an tertia an alia, et ex eo quod in quinta columna reperisti partem proportionalem sume, eandemque semper adde aequationi simplici iam repertae. Exibit aequatio composita, quam medio motui Lunae adde, si anomalia aequata etiam uno minuto tantum 180° superat, vel de eo minue, si anomalia aequata minor 180 gradibus est. Proveniet locus verus Lunae, qui in ecliptica apparet.\Ln{25} Eum ab initio Arietis, ut iam diximus, proiice, et invenies gradus minutaque signi in quod, Deo volente, locus ille incidit\PrNote{6}{75}{Sunt praecepta \Name{Ptolemaei}, \textit{Almag.} V, 8 (ed. Halma, t. I, p. 318-319).}.

Si anomalia aequata Lunae minor est 180 gradibus, Luna in itinere crescit; si autem 180° superat, Luna in itinere decrescit. Cum Luna a 0° ad 95° vel a 265° ad 360° est, motum habet motu medio minorem; a 95° ad 180° et a 180° ad 265° motum motu medio maiorem.\Ln{30} Soli quoque idem contingit (\Go{la-A36a}{\textit{a}}).
\UnitHead{Caput XXXVII}{37}{\Ar{113}De cognoscendo loco nodi borealis, qui et caput \textit{al-ǵawzahar}\PrMark{7} \Ln{35}vocatur.}{}{Caput XXXVII. De cognoscendo loco nodi borealis, qui et caput al-\81\365awzahar vocatur.}\PrText{7}{75}{Vox e Persico \textit{gawzahr} \AR{ڭوزهر} corrupta; aeque orbem Lunae ac ambos eius nodos significat.}

Dicit [auctor]: Si locum nodi borealis, qui Caput appellatur, scire cupis, eius motum medium tempore constituto cognosce ea via qua motus medios deprehendi diximus\PrNote{8}{75}{Cap. XXXIII, p. 71-72.}, et de 360° \Nal{76}semper deme. Residuum est locus nodi borealis in ecliptica; eum ab Arietis initio, solito more, proiice, [ut habeas gradus minutaque signi in quod nodus incidit]. — Locus nodi australis, qui Cauda appellatur, de diametro opponitur loco nodi borealis, cuius nadir est (\Go{la-A37a}{\textit{a}}).
\UnitHead{Caput XXXVIII}{38}{De latitudine Lunae et de eius plaga respectu eclipticae.}{}{Caput XXXVIII. De latitudine Lunae et de eius plaga respectu eclipticae.}

\Ln{10}Dicit [auctor]: Si latitudinem Lunae, quae est distantia Lunae ab ecliptica, scire vis, locum correctum Capitis de loco vero correcto Lunae deme; remanet argumentum latitudinis. Vel, si mavis, loco vero Lunae adde motum medium Capitis; et si summa 360° superat, de ea deme 360°; exibit argumentum latitudinis. Hoc in columnis numerorum e tabulis aequationis Lunae\PrNote{1}{76}{Fol. 189,v. et seqq.} quaere; quod ei in sexta columna\PrNote{2}{76}{Nam columna numerorum aut aequationis Solis non computatur. Aliis locis contra binae numerorum series pro duabus columnis habentur.} respondet est latitudo Lunae eo tempore. \Ln{15}Id si calculo scire mavis, sinum argumenti latitudinis in 5\textsuperscript{\textit{p}} 13′\PrNote{3}{76}{Male Plato 5\textsuperscript{\textit{p}} 30′; nam in tabulis 5\textsuperscript{\textit{p}} 13′ 46″ est sinus 5° 0′, scilicet maximae latitudinis Lunae (cfr. initium cap. XXX, p. 50, et Ptolemaeum).}, quae sunt sinus totius latitudinis, multiplica; productum per semidiametrum divide; quod exibit in arcum converte; arcus erit latitudo Lunae (\Go{la-A38a}{\textit{a}}).

\Ar{114}Latitudine quocumque modo cognita, si argumentum latitudinis a 0° ad 180° est, latitudo habetur borealis; si a 180° ad 360°, latitudo fit australis. Et si cognoscere cupis utrum Luna \Ln{20}in plaga sua ascendat an descendat, argumentum latitudinis observa; nam si a 0° ad 90° fuerit, Luna in latitudinem crescet et ad septentriones versus ascendet; si a 90° ad 180°, Luna in latitudinem decrescet et a septentrionibus descendet; si a 180° ad 270°\PrNote{4}{76}{Plato 570°.}, Luna crescet in latitudinem et in meridiem versus\PrNote{5}{76}{Cod.: « de meridie ».} descendet; denique si a 270°\PrNote{6}{76}{Plato: « a 500 et septimo ».} ad 360°, Luna in latitudinem decrescet et de meridie ascendet. Id est, Luna, cum a Capite recesserit, erit borealis\Ln{25} usque quo ad Caudam pervenerit; cum Caudam superaverit, erit australis usque quo ad Caput redierit. Nam a nodo Capitis in septentriones versus, a nodo Caudae in meridiem, Deo volente, proficiscitur.
\UnitHead{Caput XXXIX}{39}{\Ln{30}De causa parallaxis Lunae et de eius cognitione per calculum et per tabulas.}{}{Caput XXXIX. De causa parallaxis Lunae et de eius cognitione per calculum et per tabulas.}

\Ln{35}Dicit [auctor]: Parallaxis Lunae est quantitas qua locus Lunae observationibus inventus differt a loco quo ipsa veraciter est, ut calculis determinatur. Cum Luna sit propior Terrae [quam cetera sidera], magnitudo Terrae respectu sphaerae lunaris maior est quam respectu sphaerarum reliquorum astrorum, donec ad eclipticam perveniatur, cuius respectu Terra quasi punctum apparet. Et quoniam centrum Terrae est etiam eclipticae centrum atque locus verae \Ln{40}visionis, visus variat secundum differentiam inter centrum et superficiem Terrae, quae est \Nal{77}locus unde oculi aspiciunt; haec differentia manifeste potest quantitatem semidiametri terrestris attingere. Itaque diversitas aspectus [i. e. parallaxis] Lunae maior et sensibilior est quam reliquorum siderum, duabusque causis oritur; quarum altera est variatio distantiae lunaris a Terra; altera variatio distantiae Lunae a zenith, quae supputatur in circulo altitudinis per \Ln{5}polum horizontis, qui zenith est, per Lunam et per\PrNote{1}{77}{Exspectandum potius erat « usque ad »; sed auctor semper ita scribit. Cfr. pag. 12, l. 12-13, atque cap. XLI, XLIII et XLIV.} horizontem transeunte. Si punctum in \Ar{115}quo hic circulus eclipticam secat, medium locum tenet inter gradum ascendentem et gradum occidentem, scilicet si ab ascendente 90 gradibus distat, — et hi 90 gradus unum e quatuor angulis rectis sphaerae perficiunt, — parallaxis nonnisi latitudinem habet, atque longitudine caret. Hoc autem in linea medii Caeli contingere nequit, nisi in duobus punctis eclipticae quae \Ln{10}solstitia vocantur, idest in initio Cancri et in initio Capricorni; nam si eorum quodque lineam medii Caeli occupat, punctorum aequinoctialium, quae sunt initium Arietis et initium Librae, alterum in horizonte orientali, alterum in occidentali in qualibet regione Terrae exstat; qua re eorum quatuor angulorum quisque rectus est et 90° complectitur. Reliqui autem eclipticae gradus, quando in lineam medii Caeli incidunt, ab horizonte haud pariter distant, sed magis \Ln{15}aut minus quam 90°; qua re anguli crescendo aut decrescendo variant. Si lineam medii Caeli occupat aliquis graduum eclipticae ab initio Cancri ad finem Sagittarii, locus medius inter gradum ascendentem et gradum occidentem eclipticae in ceteris\PrNote{2}{77}{Intelligendum videtur: « in nostris climatibus ».} climatibus apparet\PrNote{3}{77}{Ita (\AR{يظهر}) legendum puto pro \AR{يطلع} « ascendit » codicis. Plato: « erit ».} a linea medii Caeli in occidentem versus deflectens; ab initio autem Capricorni ad finem Geminorum, locus medius ille ad orientem versus deflectit: et in ambabus his deflexionibus parallaxis \Ln{20}in linea medii Caeli fit secundum longitudinem et latitudinem. Similiter in reliquis caelestis sphaerae plagis evenit, quando gradus datus plus vel minus 90 gradibus ab ascendente distat; tunc enim angulus minor recto habetur.

Ratio parallaxis latitudinis ad parallaxim longitudinis est ut ratio sinus anguli ad eius cosinum (\Go{la-A39a}{\textit{a}}); summa autem quadratorum ambarum parallaxium aequatur quadrato parallaxis \Ln{25}quae in circulo altitudinis est inter zenith et Lunam. Parallaxis semper in eam latitudinis plagam declinat in qua est gradus [eclipticae] quem circulus ille secat, cum is sit circulus medii Caeli a zenith (\Go{la-A39b}{\textit{b}}); deflexio autem in longitudinem fit ad horizontis plagam ad quam gradus Lunae tendit, scilicet in horizontem orientalem aut occidentalem versus prout Luna alterutri magis appropinquat.

\Ln{30}Ad cognoscendam hanc parallaxim praesertim eclipses Solis adstringunt; eas enim cognoscere non potes nisi quantitatem parallaxis in omnibus horizontis locis scias. In eclipsibus lunaribus\Ar{116} autem hoc necessarium non est, quia ob Lunam non eveniunt. Parallaxis etiam est in Venere et Mercurio sensibilis, sed magis in Mercurio ob eius proximitatem Lunae, praesertim in perigeo, quo tempore eius parallaxis aequat parallaxim Lunae in apogeo (\Go{la-A39c}{\textit{c}}). In Sole non \Ln{35}fit ut in his tribus planetis memoratis sensibilis; secundum Ptolemaeum\PrNote{4}{77}{\textit{Almag.} V, 17 (ed. Halma, t. I, p. 349), neglectis, utpote minimis, variationibus distantiae Solis a Terra, statuit distantiam geocentricam Solis 1210 semidiametros terrestres complecti; cum semidiametrus 60 partium sumatur, 60\textsuperscript{\textit{p}} per 1210 divisae efficiunt 0\textsuperscript{\textit{p}} 2′ 58″,51 quae sunt sinus parallaxis Solis. Parallaxis ipsa igitur 0\textsuperscript{\textit{p}} 2′ 51″, seu 3′ fere; quo numero Ptolemaeus, Theon et Arabes utuntur.} est ut ratio unius ad 1210 illos, quos posuit communem longinquitatem Solis a centro Terrae. Qua re locum apparentem Solis\PrNote{5}{77}{Cod. Lunae.} ut locum verum reperimus; nam parallaxis solaris iam tempore observationis\Nal{78} in calculum Solis ingressa est, cum terminus eclipticae eiusque declinatio tantum per observationes Solis cogniti sint\PrNote{1}{78}{I. e. cum parallaxis Solis negligatur in altitudinibus meridianis solstitialibus et in obliquitate eclipticae determinandis, licet, immo quasi necessarium est, parallaxim solarem quibusdam aliis occasionibus quoque negligere}.

Ex iis quae supra diximus patet locum apogeum excentrici Lunae 60 partibus a centro Terrae distare; si igitur semidiametrus Terrae 1\textsuperscript{\textit{p}} ponatur, Luna tunc a superficie Terrae 59\textsuperscript{\textit{p}} \Ln{5}aberit; et hac ratione illae 5\textsuperscript{\textit{p}} $\qfrac{1}{4}$ semidiametri epicycli fiunt 5\textsuperscript{\textit{p}} $\qfrac{1}{6}$, atque diametrus tota epicycli 10\textsuperscript{\textit{p}} $\qfrac{1}{3}$ complectitur. Si igitur centrum epicycli tenet apogeum excentrici, ut mediarum syzygiarum temporibus evenit, Luna autem apogeum epicycli occupat, maxima distantia Lunae a Terra 64\textsuperscript{\textit{p}} 10′ attingit, quae primus terminus habetur; exstante vero Luna in parte inferiore epicycli, distantia fit 53\textsuperscript{\textit{p}} 50′\PrNote{2}{78}{Cod. 33\textsuperscript{\textit{p}} 50′.}, quae sunt secundus terminus. Centrum epicycli, cum \Ln{10}perigeum excentrici occupat, vidimus a centro Terrae 39\textsuperscript{\textit{p}} 22′\PrNote{3}{78}{Cod. 59\textsuperscript{\textit{p}} 22′; Plato 39\textsuperscript{\textit{p}} 55′. — Cap. XXX, p. 52.} distare, quae, secundum illam rationem, 38\textsuperscript{\textit{p}} 43′\PrNote{4}{78}{Cod. 48\textsuperscript{\textit{p}} 43′.} fiunt; et hoc evenit in quadraturis mensis quae ab utroque plenilunii\PrNote{5}{78}{I. e. loci oppositionis.} latere sunt. Si eo tempore Luna supremam epicycli partem tenet, a Terra 43\textsuperscript{\textit{p}} 53′\PrNote{6}{78}{Cod. 53\textsuperscript{\textit{p}} 53′.} distat, quae sunt tertius terminus; si perigeum epicycli occupat, a Terra 33\textsuperscript{\textit{p}} 33′\PrNote{7}{78}{Cod. 58\textsuperscript{\textit{p}} 53′. — Omnes in terminorum calculi ut in \textit{Almag.} V, 17 (ed. Halma, t. I, p. 349).} abest, quae sunt quartus terminus. Inter hos quatuor terminos distantiae variant.

\Ln{15}Si longinquitatem Lunae a Terra scire vis, anomaliam aequatam Lunae accipe; si minor quam 180° est, eam tene; si 180° superat, eam de 360° deme, et residuo utere. Si numerus anomaliae, quem retinendum praecepi, est minor 90 gradibus, eius sinum eiusque cosinum \Ar{117}in 5\textsuperscript{\textit{p}} 15′, quae sunt semidiametrus epicycli, multiplica; postea ambo producta per semidiametrum divide. Ei quod e cosinu provenit, 60\textsuperscript{\textit{p}} adde; quadrato huius summae adiice quadratum \Ln{20}eius quod e sinu exit; denique radicem huius numeri sume. — Si autem numerus anomaliae, quem retinendum praecepi, 90° excedit, de eo 90° deme; sinum et cosinum residui multiplica in 5\textsuperscript{\textit{p}} 15′, et ambo producta per semidiametrum divide; quod e sinu provenit de 60\textsuperscript{\textit{p}} deme, et quadratum residui adde quadrato eius quod e cosinu provenit; denique radicem huius summae accipe. — Radix alterutro modo reperta est hypotenusa Lunae, scilicet distantia Lunae \Ln{25}a centro Terrae, tempore mediarum syzygiarum; de singulis huius distantiae gradibus minutum deme, et residuum erit distantia Lunae a [superficie] Terrae (\Go{la-A39d}{\textit{d}}).

Si autem Luna ab alterutra parte inter coniunctionem et oppositionem reperitur, sume productum minutorum quartae columnae in quintam columnam tabularum aequationis Lunae; hoc est quod te iussi aequationi simplici Lunae addere tempore correctionis\PrNote{8}{78}{I. e. ad locum verum reperiendum; cfr. cap. XXXVI, p. 75.} (\Go{la-A39e}{\textit{e}}); ei semper \Ln{30}adde 5° 1′, quae sunt maxima aequatio simplex. Sinus huius summae est semidiametrus epicycli declivis\PrNote{9}{78}{I. e. epicycli, cuius centrum non est in apogeo excentrici; cfr. cap. XXX, p. 51, et passim.}; \textit{eo utere ut supra iis 5\textsuperscript{p} $\qfrac{1}{4}$; invenies hypotenusam Lunae aequatam ad} \textit{declivitatem epicycli} (\Go{la-A39f}{\textit{f}}). Postea sume duplam elongationem, quae inter Solem et Lunam iuxta eorum motus medios evenit; si a 0° ad 180° est, eam tene, si a 180° ad 360° eam de 360° deme, et residuum serva. Si numerus quem servare praecipio est minor 90 gradibus, eum \Ln{35}de 90° deme, at si maior de eo 90° detrahe; sinum residui voca sinum primum, et sinum eius complementi sinum secundum. Semidiametrum excentrici, quam 49\textsuperscript{\textit{p}} 41′ esse vidimus, in se ipsam multiplica; 2468\textsuperscript{\textit{p}} 26′\PrNote{10}{78}{Male Plato 56′ pro 26′, ut etiam infra.} invenies. Secundum sinum multiplica in 10\textsuperscript{\textit{p}} 19′\PrNote{11}{78}{Cod. 5\textsuperscript{\textit{p}} 14′.}, quae sunt \Nal{79}quantitas excentricitatis; productum per semidiametrum divide, et quadratum quotientis de 2468\textsuperscript{\textit{p}} 26′ deme; radix residui est latus aequatum. Postea primum sinum quoque in 10\textsuperscript{\textit{p}} 19′ multiplica, et per semidiametrum divide; quod exibit, si numerus [duplae elongationis vel eius \Ar{118}differentiae a 360°] quo operatus es minor est 90 gradibus, lateri aequato adde, at contra de \Ln{5}latere aequato deme si numerus ille 90° excedit. Quod alterutra operatione tibi exit, semper de 60\textsuperscript{\textit{p}} detrahe, et habebis portionem duplae excentricitatis. Id de hypotenusa lunari ad declivitatem epicycli aequata deme; de singulis gradibus residui minutum detrahe (\Go{la-A39g}{\textit{g}}), remanet distantia Lunae a [superficie] Terrae.

Primo modo in hoc capite descripto\PrNote{1}{79}{Est regula adhibenda cum centrum epicycli sit in apogeo excentrici; pag. 78, l. 15-26.} cognoscitur distantia Solis a Terra, si 2\textsuperscript{\textit{p}} 4′ $\qfrac{3}{4}$, \Ln{10}quae sunt excentricitas Solis, pro 5\textsuperscript{\textit{p}} $\qfrac{1}{4}$ semidiametri epicycli lunaris ponantur. Longinquitatem Solis a Terra ita repertam multiplica in 38\textsuperscript{\textit{p}} 46′ 24″\PrNote{2}{79}{Ita perperam codex; Plato 18\textsuperscript{\textit{p}} 46′ 50″.}; exibit distantia Solis a Terra iuxta illius locum notum calculo in figura pinea\PrNote{3}{79}{Cap. XXX, pag. 54 et 59-61.} memorato (\Go{la-A39h}{\textit{h}}).

Si parallaxim Lunae in circulo altitudinis scire vis, altitudinem Lunae\PrNote{4}{79}{Hoc loco altitudo Lunae est quae e centro Terrae conspicitur, non quae instrumentis reperitur (\Name{Schiaparelli}).} tempore dato sume, et eius complementum, quod est distantia zenithalis Lunae; sinum utriusque accipe, et \Ln{15}in unum minutum multiplica, ut partes fiant minuta, et ad semidiametrum Terrae, quam unius partis facimus, referantur. Minuta sinus altitudinis, ita reperta, de longinquitate Lunae a Terra deme, et habebis longinquitatem aequatam; postea minuta sinus distantiae zenithalis Lunae in 60 multiplica, et productum per longinquitatem aequatam divide. Exibunt minuta, quae in arcum converte; arcus erit parallaxis Lunae in circulo altitudinis, qui per zenith et \Ln{20}per Lunam transit. Hanc parallaxim Ptolemaeus\PrNote{5}{79}{\textit{Almag.} V, 18 (ed. Halma, t. I, p. 358-359).} in tabulis ad quatuor terminos Lunae assignatos descripsit; parallaxim autem Solis secundum unam tantum distantiam notavit\PrNote{6}{79}{\textit{Almag.} V, 17 (ed. Halma, t. I, p. 348-349).}.

Si vis parallaxes lunares in circulo altitudinis cognoscere e tabulis similiter in hoc nostro libro descriptis\PrNote{7}{79}{Fol. 197,v.-198,r.}, ut locum eclipticae ubi Luna in longitudine et latitudine apparet per angulos et arcus ecliptica et circulo altitudinis interceptos deprehendas, inveni gradum tunc medium \Ln{25}Caelum obtinentem et gradum in horizonte orientali, scilicet gradum eclipticae ascendentem dum Luna super Terram in dato climate exstat. Similiter gradus eclipticae ab ascendente ad medium Caelum, atque a gradu Lunae ad gradum ascendentem cognosce. Altitudinem gradus \Ar{119}culminantis eo modo deprehende quem nunc te docebo, licet in anteriore libri parte [cap. XV] iam descriptus sit. Hoc est, si declinatio gradus medii Caeli est borealis, eam de latitudine \Ln{30}climatis deme; si australis, eam latitudini adde; quod provenit de 90° detrahe; remanet altitudo gradus medii Caeli. Si declinatio gradus medii Caeli est borealis et maior latitudine regionis, earum differentiam de 90° deme; remanet altitudo gradus medii Caeli super horizontem borealem. Ita calculus inversus est.

His omnibus cognitis, sinum distantiae dati gradus [Lunae] ab ascendente multiplica in \Ln{35}semidiametrum, et per sinum distantiae ascendentis a gradu medii Caeli divide; quod exibit in sinum altitudinis gradus medii Caeli multiplica; productum per semidiametrum divide, et quod proveniet in arcum converte; arcus erit altitudo dati gradus eo tempore in horizonte orientali aut occidentali. Postea hanc altitudinem de 90° deme; remanet distantia gradus dati a zenith, per quam, tabulis utens, invenies magnitudinem parallaxis in circulo altitudinis (\Go{la-A39i}{\textit{i}}).

\Ln{40}Si datus gradus ab ascendente 90° distat, angulus rectus est; parallaxis tunc in latitudine \Nal{80}tantum, non in longitudine fit, et parallaxis altitudinis est ipsa parallaxis in latitudine. Si distantia dati gradus ab ascendente est minor 90 gradibus, eam de 90° deme; si maior, de ea 90° detrahe; postea ut nunc dicam fac: Sinum alterutrius residui multiplica in sinum altitudinis dati gradus eo tempore; productum per sinum distantiae gradus dati ab ascendente divide;\Ln{5} quod exibit in semidiametrum multiplica, et novum productum divide per sinum distantiae zenithalis dati gradus; quod proveniet in arcum converte, et arcus erit quantitas anguli longitudinis, cuius complementum est angulus latitudinis (\Go{la-A39k}{\textit{k}}). At si altitudo est super horizontem borealem, \textit{res invertitur; nam arcus tibi e tabulis proveniens est tunc angulus latitudinis} (\Go{la-A39l}{\textit{l}}), cuius complementum angulus longitudinis. Sed hoc non evenit in ceteris regionibus, \Ln{10}quarum latitudo maior est summa declinationis [Solis] et latitudinis borealis Lunae\PrNote{1}{80}{Cfr. infra, pag. 81, l. 17-18.}.

Postea distantiam zenithalem dati gradus in quo Luna est, in columna numerorum, cum intervallo duorum graduum descriptorum, in tabulis parallaxium Lunae in circulo altitudinis\PrNote{2}{80}{Fol. 197,v.-198,r.} \Ar{120}quaere; et quod ei respondet in quatuor columnis parallaxium lunarium, scilicet tertia, quarta, quinta sextaque, accipe et separatim scribe. Anomaliam aequatam Lunae sume; si minor 180 \Ln{15}gradibus est, eius dimidiam partem serva; si maior, eam de 360 deme et dimidia residui parte utere. Quod exibit in columna numerorum in his tabulis quaere, et minuta ei respondentia in septima et octava columna, epicyclo assignatis, nota; minuta septimae columnae in minuta ex quarta iam sumpta multiplica; minuta autem octavae in minuta iam e sexta recepta; ambo producta per 60 divide. Postea productum e septima columna proveniens adde ei quod e tertia \Ln{20}transcripseras; minuta denique e multiplicatione octavae orta adiice numeris quintae. — Aut, si mavis, quanta pars ex 60 sint minuta in septima columna reperta vide; partem proportionalem sume ex eo quod in quarta inveneras, eamque numeris a tertia columna provenientibus adde. Postea quanta pars ex 60 sint minuta octavae columnae vide, et ex eo quod in sexta inveneras sume partem proportionalem, quam numeri quintae adiicies. — Quamcumque viam \Ln{25}delegeris ad idem pervenies. — Numeri qui e tertia et quinta columna post operationes praescriptas exeunt, sunt parallaxes Lunae in circulo altitudinis in duobus terminis apogei et perigei epicycli; eas serva, earumque differentiam cognosce, nam est parallaxis simul et Lunae et Solis.

Postea elongationem Lunae a Sole, iuxta eorum motus medios, accipe, a gradu medio \Ln{30}Solis vel a gradu ei opposito numerans, prout Luna fuerit alterutri ante vel retro propior, ita ut maxima elongatio nunquam 90° excedat. Quod invenies quaere in columna numerorum earundem tabularum, et minuta in nona columna, excentrico assignata, respondentia serva; quanta pars e 60 sint vide, et sume partem proportionalem e differentia inter numeros aequatos tertiae et quintae columnae, quos servare praecepi. Minuta exeuntia semper adde tertiae columnae\Ln{35} aequatae quam servasti; summa est parallaxis simul et Solis et Lunae in circulo altitudinis,\Ar{121} iuxta Lunae locum et distantiam a Terra. Eam serva. Postea parallaxim Solis quae in secunda columna respondet distantiae zenithali dati gradus accipe; minutis et secundis ita repertis semper adde ipsorum octavam partem\PrNote{3}{80}{Plato: « decimae octavae partis quantitatem ».}, ob diversitatem quae distantiae Solis a Terra contigit (\Go{la-A39m}{\textit{m}}); quod exibit serva. Postea anomaliam Solis in tabula correctionis quaere, et minuta\Ln{40} portionum quae ei in tertia columna\PrNote{4}{80}{Fol. 195,r.; sed est tertia columna si numerorum series duae columnae computentur, ut etiam fit in sequenttnus et in pag. 64. Aliter vero in pag. 51--54 et 75-76.} respondent vide quanta pars sint e 60; partem proportionalem e 13 secundis quibus parallaxis Solis ab apogeo ad perigeum differt sume, et \Nal{81}ei quod servasti adde; summa est parallaxis solaris in circulo altitudinis iuxta longinquitatem Solis a Terra. Eam de parallaxi Solis Lunaeque in circulo altitudinis, paulo ante reperta, deme; remanet parallaxis lunaris in circulo altitudinis, quae in Luna respectu veri loci Solis apparet. In hanc parallaxim multiplica sinum anguli longitudinis; productum per 60\textsuperscript{\textit{p}}\PrNote{1}{81}{Est semidiametrus.} divide; \Ln{5}proveniet parallaxis gradus Lunae in longitudine. Sinum etiam anguli latitudinis in illam parallaxim altitudinis multiplica, et per 60\textsuperscript{\textit{p}} divide; exibit parallaxis latitudinis (\Go{la-A39n}{\textit{n}}). — Si id aliter scire vis, ex 60\textsuperscript{\textit{p}}, quae semidiametrum efficiunt, vide quanta pars sint sinus anguli longitudinis et sinus anguli latitudinis, atque partes proportionales e parallaxi Lunae in circulo altitudinis sume; ex angulo longitudinis proveniet parallaxis in longitudine, ex angulo latitudinis parallaxis\Ln{10} in latitudine.

His rebus cognitis, parallaxim longitudinis adde loco vero Lunae in ecliptica, si gradus [longitudinis] Lunae minus quam 90° ab ascendente distat; tunc enim Luna propior est horizonti orientali. Sed parallaxim de loco vero deme, si gradus ille magis quam 90° ab ascendente reperitur, tunc enim Luna est horizonti occidentali propior. Quod invenies, erit locus \Ln{15}eclipticae ubi Luna in itinere longitudinis apparet. — Parallaxis autem latitudinis est australis, \Ar{122}si, culminante Luna, locus Lunae a meridie zenith exstat; borealis, si locus Lunae a septentrionibus zenith se habet. Est denique semper australis in urbibus quarum latitudo fere summam declinationis Solis et latitudinis borealis Lunae superat\PrNote{2}{81}{Praeceptum veritati proximum (\Name{Schiapa}- \Name{relli}).}. Si latitudo vera Lunae et parallaxis latitudinis ab eadem parte sunt, ambas in unum collige; si a duabus diversis partibus,\Ln{20} minorem de maiore deme, signum residui observans; quod de summa vel de subductione provenit est latitudo Lunae quae ex observationibus apparet\PrNote{3}{81}{Cfr. \textit{Almag.} V, 19 (ed. Halma, t. I, p. 363).}.

Si gradus datus Lunae in alterutrum e duobus horizontibus incidit, manifeste 90 gradibus a zenith in circulo altitudinis distat. Si eius angulum in horizonte orientali scire cupis, declinationem gradus tunc culminantis, si est borealis, de climatis latitudine deme; at si australis,\Ln{25} latitudini adde; provenit climatis latitudo aequata, cuius cosinum in semidiametrum multiplica. Productum per sinum arcus eclipticae inter gradum medii Caeli et gradum ascendentem, — qui tunc est gradus Lunae datus, si hic in horizonte orientali reperitur, — divide; quod proveniet in arcum converte, et arcus erit angulus longitudinis. Eum de 90° deme, et habebis angulum latitudinis. Eorum quisque est [angulus] gradus dati in horizonte orientali, \Ln{30}quo [nomine] ascendens intelligo. — Si latitudo climatis est minor declinatione gradus medii Caeli, haec autem declinatio borealis, \textit{sinum earum differentiae multiplica in semidiametrum, et per sinum distantiae ascendentis a medio Caelo divide; quotientem in arcum} \textit{converte, et habebis angulum latitudinis} (\Go{la-A39o}{\textit{o}}). Haec iam explicavimus in iis quae de cognitione angulorum praemisimus cum declinatio latitudinem climatis excedat. — Si datus gradus \Ln{35}[Lunae] in horizonte occidentali reperitur, angulum eius nadir, quod tunc est gradus ascendentis, cognosce eodem modo quo angulus gradus in horizonte orientali deprehenditur; habebis angulum gradus in horizonte occidentali.

Si datus gradus [longitudinis Lunae] lineam medii Caeli occupat, a zenith distat complemento\Ar{123} altitudinis meridianae; eius angulus tota Terra semper est aequalis, et invenitur ut in \Ln{40}anteriore huius capitis parte docuimus\PrNote{4}{81}{Vide pag. 79.}. Si eum aliter scire vis, sume distantiam gradus dati ab initio Arietis vel Librae, prout alterutri fuerit ante vel retro propior, ne 90° excedat; postea sinum declinationis gradus dati multiplica in cosinum distantiae; productum per cosinum \Nal{82}declinationis divide, et rursus in semidiametrum multiplica. Quod exibit divide per sinum distantiae; quotientem converte in arcum, et arcus erit angulus longitudinis. Eum de 90° deme. et habebis angulum latitudinis in medio Caelo, qui est etiam angulus latitudinis prope horizontem in linea aequinoctiali (\Go{la-A39p}{\textit{p}}).

\Ln{5}Isti anguli memorati sunt directio gradus dati in horizonte, si directionem computare incipias a gradu ascendente vel occidente, — iuxta locum dati gradus, — in medium Caelum versus; nam arcus horizontis inter ortum gradus ascendentis et directionem gradus dati in horizonte est ut quantitas anguli latitudinis (\Go{la-A39q}{\textit{q}}). Parallaxis memorata iis modis veraciter tantum deprehenditur, cum Luna in ecliptica sit; nam, deflectente Luna a zodiaco in latitudinem, \Ln{10}anguli et arcus variant, et hac de causa maxima parallaxis variatio potest tunc 6 minuta fere attingere. In eclipsibus autem Solis, maxima ob hoc eveniens variatio, et in locis maxime ab aequinoctiali circulo distantibus, 1′ $\qfrac{1}{2}$ complectitur\PrNote{1}{82}{Iidem numeri qui leguntur in \textit{Almag.} V, 19 (ed. Halma, t. I, p. 369).}.

Hoc si determinare cupis ut nullus error prodeat, sume longinquitatem zenithalem gradus [longitudinis] in quo est Luna, angulum latitudinis et angulum longitudinis illius gradus; item \Ln{15}veram Lunae latitudinem cognosce. Huius sinum in sinum anguli latitudinis et in sinum anguli longitudinis multiplica; ambo producta per semidiametrum divide. Quod ex angulo latitudinis provenit converte in arcum; et arcum deme de longinquitate zenithali gradus Lunae, si Luna versus zenith est respectu eclipticae, aut adde longinquitati zenithali, si ecliptica magis quam Luna zenith appropinquat. Sinum eius quod invenies quadratum fac, cui adde quadratum\Ln{20} eius quod e divisione anguli longitudinis provenerat. Radicem huius summae in arcum \Ar{124}converte; habebis arcum aequatum distantiae zenithalis Lunae, quo, pro primo arcu longinquitatis zenithalis, utere. Postea quod e divisione anguli longitudinis provenerat rursus sume et\PrNote{2}{82}{Fortasse aliquid addendum; vide adn. \textbf{\textit{r}}.} in arcum converte; exibit variatio anguli. Si arcus aequatus minor primo arcu est, variationem illam deme de angulo latitudinis et adde angulo longitudinis; sed si arcus aequatus \Ln{25}primum arcum superat, variationem adde angulo latitudinis et deme de angulo longitudinis. Habebis duos angulos aequatos, iisque, pro duobus primis angulis, utere (\Go{la-A39r}{\textit{r}}).

Parallaxes lunares e tabulis quas Theon\PrNote{3}{82}{\textit{Commentaire de} \Name{Théon} \textit{et Tables manuelles, publiées et traduites par Halma}, Paris 1822-23, t. II, p. 98–111; de tabularum usu t. I, p. 67-69.}, astronomus Alexandrinus, confecit et nos, eum sequentes, in hoc nostro libro\PrNote{4}{82}{Fol. 198,v. et seqq.} descripsimus, cognoscere potes. Posuit enim Theon parallaxes longitudinis et latitudinis ad septem climata, quorum maximi dies dimidia hora inter \Ln{30}se differunt; easque descripsit ac si, dempta parallaxi Solis de parallaxi Lunae ut in Ptolemaei libro praecipitur, Luna esset in initio signorum secundum declinationem qua operatus est\PrNote{5}{82}{Obliquitas eclipticae est apud Theonem ut apud Ptolemaeum, scilicet 23° 51′; cfr. tabulam declinationum Solis in \Name{Theone}, ed. Halma, t. I, p. 144.}. In his tabulis adhibuit horas aequinoctiales pertinentes ad gradum Lunae in sua discessione a circulo meridiano. Parallaxes igitur quae his tabulis deprehenduntur, aliter sumuntur in spatiis proximis [circulo] meridiei\PrNote{6}{82}{Cfr. praecepta quae sequuntur.}, quae est linea medii Caeli die et nocte; nec hae quantitates\Ln{35} sunt\PrNote{7}{82}{Plato addit: « ita verae ».} ut quae per angulos et arcus deprehenduntur, ob varias causas in iis accidentes, licet facilius quam illae sumantur (\Go{la-A39s}{\textit{s}}).

Quo modo his tabulis uti debeas, nunc tibi dicam. Distantiam gradus Lunae a linea medii Caeli nocte vel die cognosce, unde scias quot horas aequinoctiales complectatur distantia gradus Lunae a meridie vel media nocte versus plagam orientis aut occidentis in qua sit Luna. Idque \Nal{83}hoc modo deprehenditur: Tempora ascensionum rectarum respondentia gradui medii Caeli deme de temporibus ascensionum rectarum gradus Lunae, si Luna ab oriente lineae meridianae se habet; at si ab occidente huius lineae reperitur, tempora ascensionum gradus Lunae de temporibus ascensionalibus medii Caeli deme. Quod invenies per 15 divide; exibunt horae aequinoctiales\Ln{5} distantiae Lunae a linea medii Caeli, in eam partem versus in qua Luna reperitur. Vide postea utrum Luna super Terram an sub Terra sit; idque [facile cognoscitur,] nam \Ar{125}Luna, si inter gradum occidentem et gradum ascendentem a parte medii Caeli exstat, super Terram reperitur; si autem a parte contraria, sub Terra. Si eam super Terram invenies, horas distantiae Lunae a medio Caelo quaere in tabula parallaxium tui climatis, in columna horarum\Ln{10} illius signi cum quo Luna in horizonte est; et si Luna ab occidente lineae meridianae reperitur, horas pomeridianas delige; si ab oriente, horas ante meridiem. Horae tuae erunt minores horis in tabulis descriptis; maiores nequeunt esse, nisi gradus Lunae sub Terra sit. Quod horis tuis in columna signi in quo Luna est et in columna signi sequentis respondet sume, minuta longitudinis et latitudinis interpolatione accipiens. Scilicet, exstante fractione \Ln{15}cum hora tua, vide quanta pars unius horae sit haec fractio, et sume partem proportionalem e differentia minutorum quae in tabula respondent horae integrae tuae et horae proxime superiori; eam partem adde ei quod ad horam integram inveneras, si hoc minus est [quam quod ad horam superiorem pertinet], vel de eo deme, si hoc est maius. Vide postea quanta pars e 30 gradibus signi sint gradus quos Luna in signo percurrerit, et sume partem proportionalem \Ln{20}e differentia inter minuta longitudinis et latitudinis ad signum Lunae pertinentia, et minuta ad signum sequens posita; partem illam adde minutis longitudinis et latitudinis, si minora sunt, vel de iis deme, si maiora. Habebis ita minuta quae respondent gradui Lunae; eaque serva.

Postea anomaliam Lunae aequatam eo tempore quaere in columnis numerorum, qui cum intervallo 6 graduum in tabula correctionis\PrNote{1}{83}{Fol. 195,r. Duplex numerorum ordo veluti duae columnae supputatur.} descripti sunt; minuta in quarta columna respondentia\Ln{25} vide quae pars sint ex 60; partem proportionalem ex minutis longitudinis et latitudinis separatim sume, eamque minutis ipsis adde; exibunt minuta ad quartam columnam correcta, eaque serva. — Postea duplam elongationem Solis a Luna iuxta eorum motus medios, et haec est dupla elongatio quam in [capite de] correctione Lunae [i. e. cap. XXXVI] \Ar{126}memoravimus, quaere in duabus columnis numerorum eiusdem tabulae correctionis; minuta \Ln{30}respondentia in quinta columna, [quae excentricus inscribitur]\PrNote{2}{83}{Addidi, Platonem sequens: « qui circulus egressus intitulatur ».}, vide quanta pars sint ex 60; partem proportionalem sume e servatis minutis longitudinis et latitudinis ad quartam columnam correctis; et utramque partem proportionalem suis minutis\PrNote{3}{83}{Sunt minuta duarum parallaxium in tabulis f. 198,v.-205,r. descripta.} adde, ut antea iam fecisti. Exibunt minuta ad quartam et quintam simul columnam correcta; quae sunt parallaxis Lunae in longitudine et latitudine, iuxta distantiam Lunae a Terra. Hac parallaxi utere.

\Ln{35}Postea veram latitudinem Lunae et plagam latitudinis deprehende ea via quam in capite de cognoscenda latitudine Lunae\PrNote{4}{83}{Cap. XXXVIII, pag. 76.} ostendimus; item vide in quam plagam parallaxis latitudinis incidat, ex eo quod in columna latitudinis indicatum est. Si latitudo Lunae et parallaxis lunaris in latitudine in eadem plaga sunt, ambas in unum collige; si in duabus diversis plagis, minorem de maiore deme, et plagam in quam residuum incidit cognosce. Proveniet \Ln{40}latitudo apparens Lunae in plaga Caeli quae tibi exiit. Denique parallaxim longitudinis adde loco vero Lunae, si Luna ab ascendente minus 90 gradibus distat; sed ab eo deme si amplius \Nal{84}abest; locus verus qui ita Lunae in longitudine et latitudine contingit, est locus eclipticae in quo Luna apparet.

Fieri potest ut Luna, prope medium Caelum existens, iuxta observationes una hora, vel infra, vel amplius usque ad horam cum fractione, sit ab occidente medii Caeli, sed in orientem\Ln{5} versus inclinet in distantia ab ascendente; aut eadem illa quantitate ab oriente medii Caeli sit, sed in occidentem [ob distantiam ab ascendente] inclinet. Tunc igitur parallaxim longitudinis tantum, sine latitudine, quaere, — si his tabulis uteris, — in spatiis [utrinque] proximis medio Caelo, ab ea parte a qua parallaxis longitudinis una hora ante vel post meridiem fit minor parallaxi tempore meridiano, aut secunda hora ante vel post meridiem minor parallaxi\Ln{10} primae horae ab alterutra parte proximae meridiei; ita ut scias quo loco parallaxis Lunae in longitudine nulla fiat. Hoc tantum evenit cum gradus Lunae in nonagesimum gradum ab ascendente incidat. — Quod cum eveniat, et horae distantiae sint ab ea parte in quam minuta longitudinis desinunt atque prope medium Caelum, minuta longitudinis pertinentia ad tempus meridianum et ad horam sequentem, aut ad hanc horam et ad horam eam subsequentem, — \Ar{127}\Ln{15}iuxta fractionem horae quae tibi est, — in unum collige; differentia inter numerum ita repertum et longitudinem primam quae horae integrae respondebat, erit parallaxis iuxta signum in quo Luna reperitur, aut secundum zodiaci signum sequens, prout in alterutrum aut in ambo simul operatio descripta desierit (\Go{la-A39t}{\textit{t}}).

Postea differentiam inter longitudinem ad signum Lunae pertinentem et longitudinem signi \Ln{20}sequentis multiplica in gradus quos Luna in signo suo percurrerit; productum per 30° divide, et quod exibit adde minutis signi Lunae, si haec eo minora sunt, aut de iis deme, si haec sunt maiora. Quod invenies corrige ad quartam et quintam columnam tabulae correctionis; postea in additione aut subductione de loco vero Lunae fac ut iam supra ostendimus.

Fit interdum ut quod signo Lunae contingit contrarium sit ei quod sequenti signo provenit,\Ln{25} in inclinatione ad alterutrum horizontem versus. Tunc minuta amborum signorum in unum collige, et ex hac summa accipe portionem proportionalem ad partem quae ex 30° sunt gradus quos Luna in signo suo iam percurrit. Differentiam inter id quod invenies et parallaxim signi Lunae accipe, et ad quartam quintamque columnam, ut supra docuimus, corrige. Habebis parallaxim Lunae, in sua [Caeli] plaga, in longitudine et latitudine; idque, Deo volente,\Ln{30} propius erit veritati si Luna in ecliptica exstiterit.
\UnitHead{Caput XL}{40}{\Ln{35}De cognoscenda distantia Lunae a Terra per parallaxim lunarem in circulo altitudinis.}{}{Caput XL. De cognoscenda distantia Lunae a Terra per parallaxim lunarem in circulo altitudinis.}

Dicit [auctor]: Si distantiam Lunae a Terra per eius parallaxim in circulo altitudinis, sive observatione sive tabulis, scire cupis, parallaxi lunari correctae in longitudine et latitudine \Ln{40}adde, si eam e tabulis Theonis accipis, $\qfrac{1}{18}$ ipsius\PrNote{1}{84}{Cod. $\qfrac{1}{38}$.} (\Go{la-A40a}{\textit{a}}); ambarum parallaxium ita provenientium quadrata in unum collige; radix summae est parallaxis Lunae cum Sole in circulo altitudinis\PrNote{2}{84}{Cfr. p. 77, l. 24-25.}. Si contra eam e tabulis parallaxium in circulo altitudinis sumis, de ea parallaxim solarem ne demas; ita servabis parallaxim Lunae simul ac parallaxim Solis in circulo altitudinis.

\Nal{85}\Ar{128}Si parallaxim cognoscere observationibus mavis, ut nunc dicam fac: Altitudinem Lunae in nonagesimo gradu ab ascendente observa quadrante magno vel etiam triquetro, cuius constructio in libro Ptolemaei\PrNote{1}{85}{\textit{Almag.} V, 12 (ed. Halma I, 328-332). Describitur quoque in cap. LVII.} memoratur, ut certius et accuratius altitudinem cognoscas. Eam serva. Postea locum verum Lunae in ecliptica in longitudine et latitudine deprehende, \Ln{5}a quo etiam declinationem Lunae cognosces via quam in anteriore parte libri [cap. XVIII] docuimus. Declinationem, si borealis est, de latitudine urbis per observationes inventa deme; si australis, latitudini urbis adde; quod exibit de 90° deme, et habebis altitudinem Lunae in medio Caelo; postea ab altitudine meridiana cognosces quae debeat altitudo esse cum Luna 90° ab ascendente distet, sicut in altitudine gradus Lunae\PrNote{2}{85}{Cap. XXXIX, p. 79 et 81-82.} explicavimus. Eam compara cum \Ln{10}altitudine Lunae in nonagesimo gradu ab ascendente quam observationibus inveneras; id quo altitudo observata minor est altitudine calculis reperta, est parallaxis Lunae cum Sole in circulo altitudinis. Haec differentia crescit cum crescit distantia Lunae a zenith; maxima fit igitur in signis australibus et praesertim in initio Capricorni; nam tunc Luna, latitudine australi praedita, habet declinationem cuius quantitas est summa totius obliquitatis eclipticae cum latitudine\Ln{15} Lunae. Si autem latitudo est borealis, declinatio est differentia inter obliquitatem maximam et latitudinem lunarem; nam tunc obliquitas et latitudo ab eodem arcu proveniunt\PrNote{3}{85}{I. e. in eodem arcu circuli maximi sunt.}. In initio Cancri igitur, quod a parte contraria initio Capricorni reperitur, ob proximitatem Lunae ad zenith, parallaxis parva est.

Parallaxi Lunae et Solis in circulo altitudinis cognita, sume Lunae distantiam apparentem \Ln{20}a zenith, quae est complementum altitudinis apparentis; postea sinum distantiae in semidiametrum multiplica, et productum divide per sinum parallaxis lunaris, postquam hunc totum in minuta converteris, si gradum superaverit; [quod proveniet erit distantia Lunae a Terra. — Vel, si mavis, sume Lunae distantiam veram a zenith; postea sinum distantiae in semidiametrum multiplica, et productum divide per sinum parallaxis lunaris, postquam hunc totum in \Ln{25}minuta converteris, si gradum superaverit]\PrNote{4}{85}{Periodus tota, praecedenti similis, in codice et apud Platonem deest.}; exibunt partes [sexagesimae], quibus tot minuta adde quot sunt gradus sinus altitudinis; quod ita proveniet erit distantia Lunae a Terra, iuxta rationem qua semidiametrus Terrae ponitur unius partis (\Go{la-A40b}{\textit{b}}).
\UnitHead{Caput XLI}{41}{\Ar{129}\Ln{30}De apparitione Lunae novae in initio et fine mensis; de azimuth loci ubi Luna in altitudine et depressione apparet; deque figura Lunae iuxta eius lumen et iuxta duorum cornuum aequalitatem aut defle-\Ln{35}xionem ab ecliptica.}{}{Caput XLI. De apparitione Lunae novae in initio et fine mensis; de azimuth loci ubi Luna in altitudine et depressione apparet; deque figura Lunae iuxta eius lumen et iuxta duorum cornuum aequalitatem aut defle-xionem ab ecliptica.}

Dicit [auctor]: Inter cognitiones summopere necessarias est scientia apparitionis novae Lunae in initio et fine mensis; apud Arabes enim chronologia et initia mensium ad visionem novae Lunae accommodantur (\Go{la-A41a}{\textit{a}}). Sed eam veraciter deprehendere difficile est plurimis causis, \Ln{40}quibus hae praesertim adnumerandae sunt: Lunae perielium et aphelium, perigeum et apogeum, varia latitudo Lunae borealis et australis, parallaxis quacumque urbe apparens in longitudine\Nal{86} et latitudine Lunae, brevitas aut longitudo ascensionum et occasuum signorum in climatibus, denique luminis lunaris abundantia aut paucitas.

Multi viri igitur aetatis nostrae, qui scientiam apparitionis Lunae novae adipisci voluerant, in plurimos errores lapsi sunt, nec ad veritatem pervenerunt. Existimabant enim declinationem \Ln{5}et latitudinem stellae ab uno eodemque arcu provenire\PrNote{1}{86}{I. e. in eodem arcu circuli maximi numerari. — Idem loquendi modus in cap. XL, p. 85.}; et operabantur ac si parallaxis Lunae non ob variationem in circulo altitudinis, sed e gradibus eclipticae quibus Luna a medio Caelo distat, oriretur; arcus denique in sinus multiplicabant, principiis utentes quae nec observatione nec demonstrationibus geometricis probari possunt (\Go{la-A41b}{\textit{b}}). — Veteres autem apparitione Lunae novae cognoscenda non eguerunt, nam calendarium et calculos annis solaribus accommodabant,\Ln{10} et initia mensium lunarium sciebant per coniunctionum tempora, quae calculo bene reperiuntur. Qua re, licet, ut vidimus, multa in hoc argumento consideranda sint, tamen nonnisi generaliter dixerunt Lunam novam non posse [post coniunctionem] spatio minore quam nychthemero conspici. Sed si causae apparitionis investigentur, invenitur hoc esse radicem tantum super quam operandum est; nam, licet quantitas apparitionis observationibus reperta \Ln{15}sit proxima illi quae hac via memorata deprehenditur, si quis eam accurate perscrutetur videbit eam non praecise sed modo veritati proximo cognosci posse.

\Ar{130}Apparitio novae Lunae, observationibus reperta, bene cognoscitur per quantitates arcuum aequatoris inter Solem et Lunam, cum Sol oritur vel occidit, si arcus isti in uno climatum observentur; scientia ergo huius quantitatis in uno climatum, — et si in uno climate cognoscitur\Ln{20} etiam in reliquis nota fit, — est argumentum in quo opiniones hominum versantur circa quantitatem arcus apparitionis; quam nos observando invenimus fere 12° ex temporibus aequatoris esse. Iam patuit motum Lunae, cum a Sole discesserit, in nychthemero 12° 11′ esse\PrNote{2}{86}{Est motus synodicus Lunae; cfr. cap. XXX.}, medio Solis motu diurno detracto; haec est quantitas elongationis inter Solem et Lunam iuxta signorum gradus, quae fere cum quantitate graduum aequatoris per observationes \Ln{25}reperta congruit. Manifeste quantitas horum temporum est circiter $\qfrac{4}{5}$ horae; in hac portione igitur unius horae aequinoctialis invenimus Lunam fere $\qfrac{2}{5}$ gradus Solem praecedere. Ergo, occidente Sole, atque inter eum et Lunam fere 11° $\qfrac{3}{4}$ temporum aequinoctialium exstantibus, Luna non occidet nisi ea 12° 11′\PrNote{3}{86}{Plato 15° 11′.} perfecerit; et hac ratione arcus medius apparitionis erit 11° $\qfrac{3}{4}$ ex aequatoris temporibus, quae sunt ascensiones occasusque signorum in regionibus. Et \Ln{30}si discus totus Lunae 12 gradus complecti ponatur, cum Luna a Sole illis eclipticae gradibus distaverit erit pars nitens disci lunaris $\qfrac{4}{5}$ gradus fere. Amplius et minus quantitate nuper memorata recedit Luna a Sole temporibus apparitionis; eius lumen igitur crescit et decrescit secundum distantiam, et Luna ipsa apparet post arcum maiorem aut minorem. Iisdem temporibus Luna, ob varium locum quem in epicyclo tenet, ad Terram appropinquat vel ab ea recedit,\Ln{35} unde in quantitatibus illis augmentum aut decrementum oriuntur; quapropter non ad unum arcum tantum, sed iuxta arcus differentes Luna nova apparet.

Si hoc modo scire vis utrum Luna nova conspiciatur an non, determina locum verum Solis et Lunae tempore occasus Solis, secunda die post coniunctionem, scilicet [post] nonam et vicesimam diem mensis Arabici; amborum luminarium locum verum in ecliptica qua vis urbe \Ln{40}cognosce, item veram Lunae latitudinem. Postea parallaxim Lunae in longitudine et latitudine tempore quo Sol occidit deprehende, ut ex ea scias veraciter locum apparentem Lunae respectu eclipticae in longitudine et latitudine, et plagam latitudinis. His cognitis, declinationem apparentem\Ar{131} Lunae et gradum cum Luna culminantem inveni; e quibus arcum semidiurnum Lunae,\Nal{87} scilicet Lunae dimidiam moram super Terram, deprehende ut in anteriore parte libri explicavimus, in capite de cognitione declinationis stellae et gradus cum ea culminantis per latitudinem stellae et declinationem gradus eclipticae in quo sidus est [cap. XVIII], nec non in capite de supputando arcu semidiurno stellae per stellae declinationem [cap. XIX].

\Ln{5}Arcum semidiurnum Lunae adde temporibus ascensionum rectarum gradus cum ea culminantis; exibunt tempora ascensionum nadir gradus cum quo Luna\PrNote{1}{87}{Cod. « Sol ».} in eo climate occidit. De his deme tempora ascensionum gradus gradui Solis oppositi in eo climate; remanet distantia inter Solem et Lunam, expressa gradibus occasuum. Eam serva. Postea gradum verum [longitudinis] in quo Luna est, eiusque latitudinem veram cognosce; quadratum differentiae inter \Ln{10}gradus veros Solis et Lunae [in longitudine] adde quadrato latitudinis Lunae; radix huius summae est fere distantia Lunae a Sole. Sed si eam cognoscere malueris per praecepta in anteriore parte libri exposita in capite de distantiis inter stellas secundum earum positione in sphaera caelesti [cap. XXVI], quod invenies certius et verius erit.

Si Luna amplius vel minus quam 12° 11′ a Sole distat, differentiam sume et vide quanta \Ln{15}pars sit ex iis 12° 11′, quae sunt quantitas luminis Lunae ad apparitionem; partem proportionalem ex differentia sume, eamque \textit{portionem} appella, ut id habeas quo arcus apparitionis crescit vel decrescit. Postea anomaliam Lunae aequatam quaere in tabula correctionis\PrNote{2}{87}{Fol. 195,r. — Binae series numerorum, qui sunt tabulae argumenta, pro duabus columnis supputantur,}, et minuta respondentia in tertia columna, qua partes longinquitatum Lunae continentur, sume. Si haec minuta sunt 30, Luna est in media sua distantia a Terra; tunc, si portio illa\PrNote{3}{87}{I. e. portio nuper inventa, qua arcus apparitionis crescit vel decrescit.} decrescens\Ln{20} est, ipsam adde 11° 45′, quae sunt quantitas arcus apparitionis; si autem portio illa est crescens, ipsam de 11° 45′\PrNote{4}{87}{Cod. hic et infra: 41° 45′ (\AR{ما} 41 pro \AR{ٮا} vel \AR{يا} 11).} deme. Si contra minutorum numerus maior aut minor est quam 30, differentia a 30 vide quanta pars ex 30 sit, et partem proportionalem sume ex portione illa; eius quod invenies $\qfrac{1}{12}$ accipe, sicut diametrus Lunae respectu diametri mediae fere duodecima parte mediae diametri crescit et decrescit. Illam duodecimam partem adde portioni illi, si portio \Ar{132}\Ln{25}est crescens et minuta tertiae columnae 30 superant; si minutorum numerus minor est quam 30, duodecimam partem illam de portione deme. Si autem portio est decrescens et minuta 30 superant, $\qfrac{1}{12}$ inventam de portione illa deme; at si minutorum numerus est minor quam 30, eam duodecimam partem portioni adde. Portionem ex augmento aut deminutione provenientem, si super 12° 11′ crescit, de 11° 45′ deme; si decrescit adde iis 11° 45′. Exibit quantitas \Ln{30}arcus apparitionis aequata ad augmentum aut decrementum luminis lunaris, iuxta longinquitatem tunc inter Lunam et Terram intercedentem. — Si gradus occasuum inter Solem et Lunam, quos servare praecepi, sunt ut arcus aequatus apparitionis vel eo maiores, Luna nova visibilis est; sed si arcu superantur, ea in urbe non conspicitur.

Aer clarus et purus visionem Lunae novae iuvat, quam contra aer crassus et nubilus \Ln{35}impedit; nec omittenda est varia oculorum acies. Primo crepusculo vespertino aer crassus est, sed postea rarescit ante quam Luna ab horizonte evanescat terminumque sui occasus attingat; ergo tunc Luna nova videbitur post tempus apparitionis calculis repertum. Qua re de Luna videnda in apparitionis loco non est desperandum, nisi Lunam occidisse et de horizonte aufugisse iam certe sciatur. Ob eas causas fieri potest ut uno loco et non in alio Luna appareat; \Ln{40}idque etiam evenit propter variam longitudinem vel brevitatem ascensionum occasuumque signorum in diversis Terrae regionibus (\Go{la-A41c}{\textit{c}}).

\Nal{88}Ut nunc ad opinionem revertamur, de cuius veritate non dubitatur secundum ea quae veteres de apparitione Lunae novae affirmabant, eam scilicet conspici non posse nisi saltem nychthemerum elapsum sit, si distantiam Lunae a Sole accipimus cum Luna suo minimo motu et Sol suo maximo moventur, idest cum Luna apogeum epicycli, Sol perigeum occupat, invenimus\Ln{5} longinquitatem Lunae a Sole in nychthemero 10° $\qfrac{5}{6}$ complecti, quae sunt quantitas arcus aequatorialis apparitionis iuxta eam rationem. At si Luna maximo suo motu et Sol minimo suo moventur, scilicet occupante Luna perigeum et Sole apogeum epicycli, invenimus elongationem\Ar{133} in nychthemero 13° $\qfrac{2}{3}$\PrNote{1}{88}{Plato 13° 30′.} circiter esse. Hac igitur eclipticae quantitate utemur in lumine Lunae tempore apparitionis; et dicemus, intercedentibus inter Solem et Lunam 10° $\qfrac{5}{6}$ e \Ln{10}temporibus aequatoris, et elongatione Lunae a Sole 13° $\qfrac{2}{3}$\PrNote{2}{88}{Plato 13° 30′.} graduum eclipticae complectente, Lunam procul dubio in loco apparitionis esse, nisi aeris status, ut antea diximus, id impediat. Et quia Luna potest plus minusve quam his eclipticae gradibus memoratis a Sole recedere, atque in epicyclo ab apogeo ad perigeum tendere, quantitas apparitionis potest, ut supra diximus, variare.

\Ln{15}Si hac via cupis apparitionem veram cognoscere, Solem et Lunam ad tempus memoratum iis modis quos ostendimus corrige, ut distantiam Lunae a Sole in gradibus occasuum regionis cognoscas; postea elongationem Lunae a Sole in gradibus eclipticae iuxta Lunae latitudinem eo modo inveni, et si maior aut minor est quam 13° 40′, differentiam sume et vide quanta pars sit ex 13° 40′; [de illis 10° 50′] partem proportionalem ipsi differentiae accipe; et haec erit \Ln{20}\textit{portio}. Si Luna est in apogeo [epicycli], in quo erat tempore quantitatis dati arcus apparitionis, — id vero evenit cum anomalia Lunae fere 360° complectitur, — non est [arcus] maior nec minor [arcu dato] nisi quantitate prorsus insensibili. Portionem illam de 10° 50′\PrNote{3}{88}{Cod. hic et infra semper 64° 50′.} deme, si est crescens; iis 10° 50′ adde, si decrescens; exibit arcus aequatus apparitionis. Cum Luna iam ab apogeo suo recesserit, eius anomaliam aequatam in tabula correctionis\PrNote{4}{88}{Fol. 195,r.; series numerorum anomaliae sunt, ut saepe monui, duae columnae supputandae.} quaere; \Ln{25}minuta in tertia columna respondentia vide quae pars sint ex 60, et partem proportionalem e portione sume; postea $\qfrac{1}{5}$ huius partis proportionalis sumptae accipe, quia $\qfrac{1}{5}$ minimae diametri lunaris\PrNote{5}{88}{Cod. « Solis ».} est quantitas qua Lunae maxima diametrus minimam excedit; denique eam quintam partem de portione deme, si portio est ad modum deminutionis, at portioni adde si portio est ad modum augmenti. Quod provenit converte in aequatoris tempora, et adde 10° 50′, \Ln{30}si portio a 13° 40′ decrescens erat, sed de iis deme, si portio crescens. Proveniet quantitas aequata arcus apparitionis. Si haec est aequalis longinquitati Lunae a Sole per occasuum tempora, vel ea minor, scias Lunam procul dubio esse in loco apparitionis, sive quoddam impedimentorum memoratorum visum prohibet, sive non. At si arcus aequatus tempora occasuum excedit, scias ea in urbe Lunam novam haud visibilem esse (\Go{la-A41d}{\textit{d}}).

\Ar{134}\Ln{35}Quod autem e portione illa provenit hoc modo in tempora aequinoctialia convertes: tempora, quae diximus esse tempora ascensionalia nadir gradus Lunae in climate, quaere in tabulis; gradus signorum iis respondens est nadir gradus cum quo Luna occidit; eum adde illi quod e portione provenit, si portio ad modum augmenti est; aut de eo quod e portione exit deme, si portio est ad modum deminutionis. Ei quod alterutra operatione invenisti vide quae \Ln{40}tempora ascensionalia respondeant, et differentiam inter haec et ea tempora priora, — quae sunt tempora ascensionalia nadir gradus Lunae, — cognosce; differentia enim est quantitas portionis, temporibus aequinoctialibus expressa. Id ab arcu apparitionis deme, aut ei adde, prout, Deo volente, opportunum est.

\Nal{89}Matutinam apparitionem Lunae in fine mensium eodem modo deprehendes, hoc tamen excepto quod adhibenda sunt tempora ascensionalia ipsius gradus Solis et ipsius gradus Lunae, [non, ut antea, tempora nadir horum graduum]. Tempora ascensionum gradus Lunae cognosces, arcu semidiurno Lunae de temporibus ascensionum rectarum gradus cum Luna culminantis\Ln{5} demendo; residuum enim sunt tempora ascensionalia gradus cum quo Luna in climate ascendit. De quibus deme tempora ascensionalia gradus Solis; exibunt tempora ascensionum quae sunt inter Solem et Lunam, si Luna ab orientis parte reperitur. Si arcus apparitionis tibi proveniens aequatur arcui temporum ascensionalium inter Solem et Lunam intercedentium, vel eo minor, Luna matutino tempore ante ortum Solis apparet; si autem eo maior est, Luna \Ln{10}occultatur radiis nec aspicitur. Debes etiam correctionem Solis et Lunae ponere ad tempus ortus Solis vicesimo octavo\PrNote{1}{89}{Plato 18.} die mensis Arabici, qui uno die coniunctionem praecedit.

Si imaginem Lunae novae, ut apparet, scilicet iuxta cornuum aequalitatem aut inclinationem, et iuxta luminis quantitatem, effingere vis, gradus eclipticae qui, secundum latitudinem Lunae, inter Solem et Lunam sunt, divide per 15°, ut proveniant duodecimae\PrNote{2}{89}{Plato 15. — Hemisphaerium visibile Lunae, tempore plenilunii omnino collustratum, ponit 12 digitos complecti, quorum quisque est 15 graduum semicircumferentiae disci lunaris.} partes disci \Ln{15}lunaris; quae exeunt sunt digiti luminis. Postea, qua vis semidiametro, circulum describe, et duabus lineis, se in centro ad angulos rectos mutuo secantibus, in quatuor quadrantes divide. Super extremas lineas cardines horizontis nota; singulos quadrantes in 90° divide; et iuxta veram Lunae latitudinem, a puncto orientis et occidentis in plagam latitudinis Lunae procedens duo signa [in circumferentia] pone, ut uterque arcus quantitatem latitudinis Lunae \Ar{135}\Ln{20}aequet. Deinde latus regulae super duo signa ponens, per ea lineam rectam duc, diametro circuli parallelam, et extra circumferentiam in orientem versus protrahe quantitate semidiametri circuli. In hac linea erit Lunae transitus in longitudine eo tempore et reliquis temporibus, iuxta Lunae latitudinem, ab hora apparitionis ad horam medii luminis. Tunc centrum circuli incidit in locum circumferentiae et lineae communem; sed ab hora medii luminis ad \Ln{25}horam pleni luminis, centrum percurret eam lineam a circumferentia in orientem versus exeuntem, usque quo ad extremitatem lineae pervenerit, quae est inter eius circulum et circulum Solis. Primus ille circulus, qui pro Sole descriptus erat, fit igitur circulus Lunae tempore pleni luminis. Postea in circumferentia a puncto septentrionum versus locum orientis computa eundem numerum qui est inter Solem et Lunam; similiter etiam a meridie in orientem versus \Ln{30}numera. Puncta ad quae ita pervenisti, linea recta coniunge; locus quo duae lineae se invicem secant est centrum disci lunaris. Circa istud circulum priori aequalem describe; spatium inter duos arcus est Lunae novae imago (\Go{la-A41e}{\textit{e}}). Puncta intersectionis circulorum coniunge linea recta, quae secunda diametrus circuli erit; lineam rectam quoque duc transeuntem per centrum utriusque circuli et per duos arcus, ita ut Lunam novam in duas partes aequales dividat.\Ln{35} Per gradus in quos circumferentiam divisisti cognosces etiam quantum utrumque cornu Lunae ab ecliptica declinet; nam tunc terminus eclipticae in horizonte cognoscitur per azimuth arcus horizontis qui eo tempore cum eo ascendit et occidit.
\LFig{\begin{tikzpicture}[x=0.9894pt,y=-0.9894pt,line cap=butt,every node/.style={font=\fontsize{11.5}{11.5}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (296.00,212.00);
\draw[line width=1.11pt] (165.48,113.31) circle[radius=77.05];  % the disc of the Sun ABCD, centre E
\draw[line width=1.11pt] (141.98,125.79) circle[radius=77.06];  % the disc of the Moon, centre F (equal to the disc of the Sun)
\draw[line width=0.89pt] (165.02,36.26) -- (165.56,190.36);  % the diameter AC through E
\draw[line width=0.89pt] (88.43,113.38) -- (242.53,113.33);  % the diameter BD through E (the line of the ecliptic)
\draw[line width=0.89pt] (140.90,40.29) -- (142.70,186.92);  % the line MS (the arcs AM and CS equal to the distance of Sun and Moon)
\draw[line width=0.89pt] (10.27,126.14) -- (241.59,125.28);  % the line HK produced to L (KL equal to EB)
\draw[line width=1.06pt] (73.00,160.16) -- (234.64,79.35);  % the line through F and E to T (G where it leaves the disc of the Moon)
\draw[line width=1.06pt] (118.50,52.24) -- (189.11,186.65);  % the line PQ through the intersections of the two discs
\node at (142.34,33.10) {M};
\node at (164.46,30.04) {A};
\node at (119.11,45.19) {P};
\node at (240.72,72.77) {T};
\node at (213.06,82.74) {G};
\node at (170.81,104.68) {E};
\node at (82.65,112.89) {B};
\node at (248.73,112.18) {D};
\node at (247.86,124.74) {H};
\node at (13.22,133.03) {L};
\node at (83.09,131.77) {K};
\node at (137.29,132.55) {F};
\node at (141.92,193.08) {S};
\node at (161.96,195.54) {C};
\node at (191.63,192.57) {Q};
\node at (164.52,18.31) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{31.25pt}{5.16pt}{MERIDIES}};
\node at (63.41,114.40) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{25.82pt}{5.70pt}{ORIENS}};
\node at (274.78,114.44) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{36.86pt}{5.79pt}{OCCIDENS}};
\node at (163.88,207.86) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{62.51pt}{5.52pt}{SEPTE\reflectbox{N}TRIONES}};
\end{tikzpicture}}

Circa centrum E et diametros AC, BD, sit discus Solis ABCD; punctum A ponamus directionem meridiei, C septentrionum, B orientis, D occidentis. Lunae latitudo borealis 5° complectatur;\Ln{40} eius vera elongatio a Sole 12°\PrNote{3}{89}{Plato 15.}. A punctis B et D versus locum C septentrionum procedentes, de circulo portionem aequalem latitudini Lunae abscindamus, cuius extremitates sint H et K; postea lineam rectam HK signemus et usque ad L ita producamus, ut sit KL \Nal{90}aequalis EB. Item a punctis A et C, versus B progredientes, secemus duos arcus, quorum quisque spatium\Ln{5} inter Solem et Lunam aequet; eorum puncta extrema M et S vocemus, et rectam MS ducamus, quae lineam HK in F secabit. \Ln{10}Circa hoc centrum discum \Ar{136}Lunae, priori circulo aequalem, describamus; loca intersectionis circulorum sint P et Q. Lineam EF \Ln{15}ducamus et protrahamus usque ad punctum T primi circuli, quod in medium arcum PQ incidit; locum quo linea FET circumferentiam disci lunaris secat, littera G notemus. Linea TG erit igitur locus medius arcus Lunae novae et locus medius luminis Lunae, idest quantitas digitorum lucis lunaris. Puncta P et Q erunt extremitates cornuum\Ln{20} Lunae novae; eorum inclinatio respectu lineae aequalitatis super eclipticam erectae innotescet ex arcubus AP, CQ. Nam tunc D\PrNote{1}{90}{Cod. et Plato A; in textu, p. 136, l. 5, corr. \AR{د}.} erit in directione gradus occidentis, B in directione gradus orientis e circulo horizontali; itaque BD erit linea dimidiae eclipticae. Hac figura\PrNote{2}{90}{In figura codicis arcus quadrantis BC in gradus dividitur, qua re sub schemate legitur: « ad similitudinem huius quadrantis tota circumferentia dividenda est ».} quovis mensis tempore cognosces imaginem luminis Lunae novae iuxta elongationem Lunae a Sole et iuxta quantitatem latitudinis Lunae; exstante Luna in perigeo, cornua acutiora\PrNote{3}{90}{Plato: « erunt summitates minus acutae ».} \Ln{25}erunt, ob disci Lunae magnitudinem, quae tunc magnitudinem disci solaris superat. Haec, Deo volente, explicanda erant.

Si locum sphaerae caelestis in quo Luna, iuxta suam altitudinem super horizontem occidentalem, in initiis mensium apparet scire cupis, atque azimuth loci Lunae in circulo altitudinis, — qui est circulus per zenith, per Lunam et per horizontem\PrNote{4}{90}{Cfr. adn. 1, pag. 77.} transiens, — cognoscere \Ln{30}per notam, cuius directionem sequens linea visus ad locum novae Lunae pervenit, haec sunt facienda. Gradui cum Luna culminanti quatuor minuta adde, ut habeas gradum cum ea tempore apparitionis culminantem; nam radii Solis, post occasum, visionem Lunae impediunt usque \Ar{137}quo octantem circiter horae Sol sub horizonte descendat\PrNote{5}{90}{Motus medius Lunae una hora aequinoctiali est 0° 32′ 56″ (vide tab. fol. 188,v.); in octante igitur horae 0° 4′ 7″.}. Postea altitudinem apparentem Lunae octante horae aequinoctialis post occasum Solis cognosce; et azimuth Lunae eo tempore\Ln{35} deprehende iis modis quos docuimus. Deinde locum patentis et liberi horizontis deligens, columnam vel aliquid columnae simile erige, cuius altitudo super horizontem non excedat altitudinem humani corporis, ut observator possit ab ea aspicere Lunam; sit eius superficies plana, perpendiculo aequata, et plano horizontis parallela. Circa centrum in ea sumptum describe circumferentiam cuiusvis diametri; directiones orientis, occidentis, meridiei et septentrionum \Ln{40}nota, ut in capite de linea meridiana invenienda docuimus [cap. XII], et quadrantem circuli \Nal{91}a parte Lunae novae in 90 gradus divide. Quo facto, regulam rectam vel cannam perforatam sume, et latus regulae vel medium locum crassitudinis cannae super centrum circuli pone, ad directionem novae Lunae respectu puncti orientis vel occidentis, prout nova Luna ab alterutra parte sit; deinde astrolabium tuae manui suspendens, extremam alhidadam ut altitudinem apparentem\Ln{5} Lunae quam invenisti pone; et regulae vel cannae extremitatem, quae versus Lunam novam est, a superficie circuli, aliquid ei supponendo, eleva, ita tamen ut a directione Lunae et a centro circuli nullo modo deflectat, sed extremitatum altera in Lunam versus assurgat, altera ad oculos deprimatur; qua re visus per utrumque alhidadae foramen et per latus regulae vel interiorem cannae partem transeat, atque a loco oculorum ad locum Lunae \Ln{10}lineā rectā protendatur. Cum observator igitur tempore apparitionis inspexerit, videbit Lunam novam ad directionem lateris regulae vel cannae. Haec, si Deus vult, est figura quam descripsimus (\Go{la-A41f}{\textit{f}}).
\LFig{\begin{tikzpicture}[x=0.9915pt,y=-0.9915pt,line cap=butt,every node/.style={font=\fontsize{11.5}{11.5}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (325.00,200.00);
\draw[line width=1.11pt] (199.85,96.30) circle[radius=77.50];  % the horizon ABCD, centre E
\draw[line width=1.25pt] (63.26,149.86) circle[radius=41.52];  % the astrolabe, with its diameters TS and MK
\draw[line width=0.89pt] (199.62,18.80) -- (199.76,173.80);  % the line AC (south to north) through E
\draw[line width=0.71pt] (122.35,95.84) -- (277.35,95.91);  % the line BD (east to west) through E
\draw[line width=1.07pt] (47.96,111.27) -- (78.81,188.36);  % the diameter TS of the astrolabe
\draw[line width=1.04pt] (24.57,164.94) -- (271.84,67.61);  % the line from M through K, E and F to G (the side of the rule or the inside of the tube)
\draw[line width=0.87pt] (122.48,95.88) arc[start angle=201.40,end angle=338.72,radius=82.96];
\node at (199.76,12.99) {A};
\node at (194.31,48.79) {L};
\node at (264.36,64.59) {F};
\node at (276.86,64.59) {G};
\node at (259.21,78.74) {H};
\node at (117.27,95.46) {B};
\node at (282.43,95.55) {D};
\node at (193.99,103.66) {E};
\node at (48.77,105.36) {T};
\node at (104.61,126.57) {K};
\node at (16.61,165.77) {M};
\node at (79.24,194.27) {S};
\node at (199.19,180.55) {C};
\node at (224.25,14.60) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{34.00pt}{5.35pt}{MERIDIES}};
\node at (98.43,96.73) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{26.06pt}{5.62pt}{ORIENS}};
\node at (305.63,96.60) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{34.18pt}{5.18pt}{OCCIDENS}};
\node at (197.66,191.38) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{62.11pt}{5.09pt}{SEPTENTRIONES}};
\end{tikzpicture}}

Dicit [auctor]: Circa centrum E circumferentiam\Ln{15} ABCD describamus; sit E centrum circuli horizontis in superficie plana, scilicet [proiectio]\Ln{20} zenith; sit A punctum meridiei, B orientis, C septentrionum, D occidentis. Rectas AC, BD ducamus,\Ln{25} ponentes Lunam\Ar{138} a parte occidentali, idest in quadrante AD. Sit punctum B in ecliptica initium Arietis; erit igitur D initium Librae, et ita habebimus ascendens et occidens\Ln{30} eclipticae. Sit arcus DLB hemisphaerium australe eclipticae; patet lineam CL esse locum initii Capricorni, quod in linea medii Caeli reperitur\PrNote{1}{91}{L est Capricorni initium.}. Gradus cum Luna culminans sit punctum H eclipticae, \textit{scilicet initium Scorpionis}\PrNote{2}{91}{Quae Italicis litteris sunt impressa, quamquam in codice et Platone exstant, procul dubio deleri debent; cfr. adn. \textbf{\textit{f}}.}; locus Lunae iuxta eius latitudinem australem, F. Ponamus denique lineam KEFG\PrNote{3}{91}{Cod. et Plato KEHFG.} locum lateris regulae vel interioris partis cannae, quae per centrum circuli, et locum Lunae \textit{et gradum cum Luna culminantem} \Ln{35}transit. Nunc arcum DG horizontis inveniamus. Manifeste est \textit{arcus HG altitudo gradus} \textit{cum quo Luna culminat, super horizontem; et} arcus FG altitudo Lunae. Item arcus AL est altitudo initii Capricorni in medio Caelo; \textit{arcus DH arcum eclipticae inter initium Librae et gradum cum Luna culminantem;} punctum G directio Lunae. Itaque arcus DG horizontis est elongatio directionis Lunae a puncto occidentis\PrNote{4}{91}{I. e. azimuth Lunae.} aequinoctialis; et si linea \Ln{40}KG a punctis E et G in aerem elevetur quantitate altitudinis Lunae in astrolabio signata, locus K versus Terram depressus fiet; visus autem per ambo alhidadae foramina, quae sunt \Nal{92}M et K, transibit; MG fiet una linea recta; et observator a loco M vel K Lunam novam per illam notam in directione lineae KG procul dubio videbit, si aer clarus et purus fuerit. Aer autem mutabilis turbidusque visionem Lunae in ea regione impediet, et Luna fortasse in aliis locis eiusdem latitudinis apparebit, cum necesse non sit ubicumque aerem turbidum esse. \Ln{5}Qua re etiam fieri potest ut Luna nova, in urbe invisibilis, in pagis prope urbem conspici possit.
\UnitHead{Caput XLII}{42}{\Ln{10}De syzygiarum calculo quolibet Terrae loco ad aeram Romanorum et aeram Coptorum.}{}{Caput XLII. De syzygiarum calculo quolibet Terrae loco ad aeram Romanorum et aeram Coptorum.}

Dicit [auctor]: Si coniunctiones et oppositiones quolibet mense Romano supputare vis, annos a Dhū ’l–qarnayn sume, annum in quo es non numerans nisi subāṭ [i. e. Februarius] \Ar{139}\Ln{15}praeterierit\PrNote{1}{92}{Ad incommodum vitandum quod distinctio annorum communium et bisextilium calculis infert, epochae motuum Solis, Lunae et planetarum ad annum fictum referuntur, qui die I ādhār (Martii) praecedentis mensem aylūl (Septembrem) anni dati incipit. Vide adn. \textbf{\textit{a}} ad cap. XXXIII.}; numerum inventum in columna annorum collectorum [ab aera], in tabulis coniunctionum aut oppositionum\PrNote{2}{92}{Fol. 192,v. et seqq.}, prout alterutram vis, quaere; et si numerus tuo aequalis ibi non reperiatur, numerum statim in tabula inferiorem sume. Postea quod respondet in quatuor columnis dierum, motus medii Solis Lunaeque, anomaliae Lunae, et motus latitudinis, nota. Quo facto, si tibi remanent anni, praeter eos quos in tabula reperisti, eos in columna \Ln{20}annorum singulorum quaere; et quod in quatuor reliquis columnis respondet, ordinatim sub numeris similibus antea inventis scribe. Deinde e diebus mensis lunaris, qui in prima quatuor columnarum [in tabula mensium] descripti sunt, id accipe quod respondet mensi integro praecedenti mensem in quo calculus ducitur; idque adde diebus qui ex annis collectis et singulis iam provenerant. Si summa excedit dies mensium Romanorum sub eo integro mense descriptos,\Ln{25} sed minor est quam dies indicati sub mense in quo calculus ducitur, sume dies mensi integro [mensem tuum praecedenti] respondentes, et quod sub iis in tribus reliquis columnis invenitur nota. Si autem dierum summa excedit dies Romanos sub mense in quo calculum ducis notatos, sume dies mensis qui mensem integrum praecedit, et quod in tribus residuis columnis respondet, ordinatim scribe sub numeris qui e tabulis annorum singulorum et collectorum\Ln{30} provenerant. Numeros repertos in quatuor summas, pro quatuor columnis, collige. Postea dies Romanos respondentes mensi integro qui mensem calculi praecedit, deme de summa dierum provenientium e tribus tabulis annorum collectorum, annorum singulorum, et mensium; dies et minuta residua sunt dies elapsi e mense in quo calculum ducis, et horae aequinoctiales post meridiem diei praeteriti usque ad tempus coniunctionis aut oppositionis, iuxta \Ln{35}motus medios Solis et Lunae. [Ex tribus reliquis columnis autem proveniunt locus Solis et Lunae, iuxta ipsorum motus medios]\PrNote{3}{92}{Addidi, Platonem sequens. Quae statim infra supplevi, Plato quoque non habet.}, anomalia Lunae, et motus in latitudine. [Lunae motus medius] idem est ac motus medius Solis tempore [coniunctionis; tempore autem] oppositionis necessarie Lunae motus medius erit motui [i. e. loco] medio Solis oppositus.

Si coniunctiones et oppositiones vis ad aeram Coptorum\PrNote{4}{92}{Est aera Augusti vel Alexandrina, quam al-Battānī incipit a 29 Aug. anni 25 ante Chr. n.; cfr. adn. \textbf{\textit{b}} ad cap. XXXII, et pag. 69 (adn. 3).} supputare, annos a Dhū ’l–qarnayn\Nal{93} sume cum anno in quo es, licet unus dies tantum mensis aylūl [i. e. Septembris] praeterierit;\Ar{140} de annis detrahe 287\PrNote{1}{93}{Plato perperam 587; cfr. idem cap. XXXII, pag. 69 (adn. 3) et 70.}, et residui quartam partem accipe, quam dies quartae partis vocamus. Fractiones neglige; si autem nulla fractio exstet, annus bisextilis erit, qua re de diebus quartae partis unum diem demes, si subāṭ, tunc 29\PrNote{2}{93}{Plato 59.} dies complectens, nondum praeterierit,\Ln{5} at diem demptum restitues diebus quartae partis si subāṭ totus iam elapsus erit. Diebus quartae partis semper tres dies adiice, quibus Copti in initio mensis thōth praecedunt Graecos; quo facto, diebus ita repertis adde dies ab initio aylūl ad finem mensis Romani qui mensem tantum inceptum praecedit. Si summa excedit 365 dies, ab ea 365 deme, et annis post Dhū ’l–qarnayn annum adde; at si annus bisextilis est, atque iam subāṭ praeteriit, 366 dies \Ln{10}pro eo anno computandi sunt. Dies praeter annos integros nunc residui, seorsum scribantur. Annos a Dhū ’l–qarnayn, eo anno, si necesse erat, auctos, in columna annorum Aegyptiorum qui [ab aera] collecti sunt et cum intervallo 25\PrNote{3}{93}{Plato 50. — Tabulae fol. 170,v.-172,r.} descripti, in tabula coniunctionis aut oppositionis, prout alterutram vis, quaere; si numerum tuo aequalem non invenis, numerum statim inferiorem sume. Quod ei in quatuor columnis respondet, ut supra diximus nota. Annos \Ln{15}residuos in columna annorum singulorum quaere et quod iis respondet in quatuor columnis similiter sume. Postea quoties potes 30 de diebus deme; numerus vicium indicat menses integros, quos in tabula mensium Coptorum quaeres; quod in dierum columna respondet, adde diebus quos in tabulis annorum collectorum et singulorum reperisti; deinde, si summa aequat numerum dierum Copticorum, aut eum superat minus quam spatio mensis lunaris, eos dies \Ln{20}serva, nec non quod sub iis in tribus reliquis columnis indicatur. At si summa excedit dies Copticos magis quam mense lunari, de numero mensium Coptorum integrorum, quos in tabula quaesieras, unum mensem deme; quod residuo respondet in quatuor columnis, scribe, et, ut supra diximus, summas confice. De diebus ita collectis deme dies Copticos; dies et minuta residua erunt dies et horae coniunctionis et oppositionis praeteriti ex mense in quo calculum \Ln{25}duxisti. E tribus reliquis columnis autem provenient motus medius Solis Lunaeque, anomalia Lunae, et motus latitudinis.

\Ar{141}His omnibus quavis aera cognitis, minuta cum diebus collecta observa; singula 2 $\qfrac{1}{2}$ minuta ut unam horam aequinoctialem computa; quod 2 $\qfrac{1}{2}$ minuta non perficit, indicat partes horae. Dies et horae hoc modo provenientes, sunt dies coniunctionis aut oppositionis mediae, \Ln{30}atque horae pomeridianae in urbe ar–Raqqah. Idque serva. — Postea medium motum Solis [et Lunae] alio loco scribe, alterum locum Soli, alterum Lunae tribuens; Solem et Lunam ut consuemus corrige, sed in Luna tantum aequatione simplici utere, nam Luna a Sole tantum non distat ut e neglecta secunda aequatione error sensibilis proveniat. Si eodem minuto aequales Sol et Luna reperiuntur, hoc est tempus verae coniunctionis aut oppositionis; igitur propter \Ln{35}motum latitudinis fac ut pro medio motu Lunae, scilicet aequationem simplicem adde motui latitudinis si eam iam motui medio Lunae addideris, aut de eo deme, si eam de medio motu Lunae dempseris.

Si autem locus Solis a loco Lunae differt, $\qfrac{1}{6}$ + $\qfrac{1}{8}$ [= $\qfrac{7}{24}$] differentiae\PrNote{4}{93}{Cur ita operandum sit auctor p. 95 explicat.} adde anomaliae lunari, si gradus loci Solis superant gradus loci Lunae; sed de anomalia deme, si locus \Ln{40}Solis minor est loco Lunae. Proveniet anomalia aequata, quam in columna numerorum in tabulis aequationis Lunae\PrNote{5}{93}{Fol. 189,v. et seqq. — Duplex numerorum anomaliae series in numero columnarum non computatur. Cfr. p. 80, adn. 4.} quaere, et aequationem simplicem ei respondentem in secunda \Nal{94}columna sume. Si anomalia aequata est minor 180 gradibus, aequationem de motu medio Lunae et de motu latitudinis deme; si anomalia 180° superat, aequationem adde motui medio Lunae et motui latitudinis. Motus ita repertus est locus verus Lunae.

Postea spatium inter Solem et Lunam cognosce; denique motum horarium Solis et Lunae\Ln{5} hoc modo inveni: Anomaliam aequatam Lunae, qua usus es ad aequationem lunarem sumendam, item anomaliam Solis, per quam aequationem solarem deprehendisti, quaere in tabula motuum inaequalium Solis et Lunae\PrNote{1}{94}{Fol. 194,v.}, in columna numerorum qui cum intervallo sex unitatum sunt descripti; quod sub iis in columna motus Solis et in columna motus Lunae respondet sume, interpolatione utens, post additas motui Lunae aut ab eo detractas secundas, \Ln{10}quas sub differentia inter Solem et Lunam eo modo inveneris ut in illo capite prope illas tabulas\PrNote{2}{94}{Vide caput H (in fine capitum) atque tabulam fol. 194,v.} docuimus (\Go{la-A42a}{\textit{a}}). Postea motum Solis de motu Lunae deme; remanet praecessio inaequalis horaria Lunae respectu Solis\PrNote{3}{94}{I. e. motus synodicus vel relativus Lunae.}. Spatium inter Solem et Lunam divide per hanc praecessionem lunarem; exibunt horae differentiae. Si differentia ob maiorem Solis longitudinem \Ar{142}evenit, horas differentiae adde horis mediae coniunctionis in tabula repertis; si autem differentia\Ln{15} ob maiorem Lunae locum accidit, eas de horis mediae coniunctionis deme. Exibunt horae adproximatae coniunctionis verae; de quibus, si 24\PrNote{4}{94}{Plato hic et infra: 54.} excedunt, 24 deme, et diem adde diebus praeteritis. — Cum ab horis mediae coniunctionis debeas horas differentiae demere, hae autem maiores sint horis coniunctionis, de diebus mensis praeteritis diem deme, eumque 24 horas computa quas horis coniunctionis addes; a summa detrahe horas differentiae, et exibunt horae \Ln{20}aequinoctiales in urbe ar–Raqqah transactae post meridiem diei qui tibi ex diebus mensis elapsis provenerat. — Horas differentiae multiplica in motum horarium Solis et in motum horarium Lunae. Si differentia ob maiorem Solis longitudinem orta erat, productum motus Solis adde loco Solis, productum motus Lunae loco Lunae et motui latitudinis; item iis adiice motum nodi borealis in illarum horarum spatio. Si vero differentia ob maiorem Lunae longitudinem\Ln{25} exstiterat, pro additione subductione utere, ut Solis et Lunae locum veraciter scias.

Si alio modo, veritati propinquo, facere mavis, duodecimam partem differentiae [longitudinalis] inter Solem et Lunam cognosce\PrNote{5}{94}{Haec duodecima pars e motu Solis oritur.}. Si ob maiorem Solis longitudinem differentia orta est, duodecimam partem illam Soli adde; et differentiam totam, cum duodecima parte, adiice Lunae et motui latitudinis. Exstante contra differentia ob maiorem longitudinem Lunae, duodecimam\Ln{30} partem de Sole, et differentiam totam cum duodecima parte de Luna [atque de motu latitudinis]\PrNote{6}{94}{Addidi, Platonem sequens.} deme. Sol et Luna in eodem minuto aequales fient. Postea [differentiam totam]\PrNote{7}{94}{Addidi, Plat. sequens.} et duodecimam partem per motum horarium inaequalem Lunae divide; exibunt horae differentiae, quas de horis mediae coniunctionis demes, aut iis addes, prout ob maiorem Lunae aut Solis longitudinem differentia exstiterit\PrNote{8}{94}{Est methodus descripta in \textit{Almag.} VI, 4 (ed. Halma, t. I, p. 386).}. — Sed prior methodus verior est.

\Ln{35}Anomalia quoque Lunae tempore [coniunctionis et oppositionis] est cognoscenda. Horas differentiae quaere in tabula horarum, ibique iter anomaliae Lunae sume, quod anomaliae lunari aequatae addes vel ab ea demes, prout ex maiore Solis aut Lunae longitudine differentia provenerit; exibit anomalia aequata Lunae tempore coniunctionis, si coniunctionem supputas, aut anomalia lunaris aequata\PrNote{9}{94}{Cod. et Plato addunt: « et motus latitudinis ».} tempore oppositionis, si oppositionem consideras. Postea \Nal{95}\Ar{143}loco Lunae, quem fecisti ut motum medium\PrNote{1}{95}{I. e. quem ut longitudinem mediam Solis invenisti.} Solis, adde 180°; habebis locum verum Lunae, in quo ipsa, a parte loco Solis contraria, apparet.

Cum horas aequinoctiales adproximatas coniunctionis, quae mediae sunt, cognoveris, eas in horas dierum inaequalium hoc modo converte: Gradum Solis in tabulis sphaerae rectae\PrNote{2}{95}{Fol. 179,v. et seqq.} \Ln{5}quaere; gradus minutaque in columna aequationis nychthemerōn respondentia divide per 15; quotiens horas indicat, residuum fractiones horae. Id semper horis mediis verae coniunctionis\PrNote{3}{95}{Cod.: « horis verae mediae coniunctionis ».} adde; habebis horas aequinoctiales verae coniunctionis, conversas ad nychthemera inaequalia, post meridiem in urbe ar–Raqqah. Eas denique poteris in horas cuiusvis loci convertere: idest differentiam longitudinis inter urbem tuam et ar–Raqqah, cuius longitudo 73° 15′ \Ln{10}complectitur, per 15 divide; exibunt horae vel partes horae, quas horis veris coniunctionis iam repertis addes, aut ab iis demes, prout longitudo tui loci maior aut minor longitudine ar– –Raqqah fuerit. Exibunt horae aequinoctiales verae post meridiem tui loci.

Si ascendens [tempore] coniunctionis scire vis, has horas omnes in 15° multiplica; productum adde ascensionibus rectis gradus Solis, et hac summa, ut alibi docuimus [cap. XVI \Ln{15}et XXXV], ascendens et medium Caelum invenies.

Si horas aequinoctiales memoratas in temporales convertere vis, eas in 15° multiplica, et productum serva. Postea horas noctis et diei in eo climate per gradum Solis deprehende. De producto servato deme tempora horaria diei usque ad sex horarum finem; si minus sex horis [productum illud] est, ei sex horas temporales quae sunt ab ortu Solis ad meridiem, adde. \Ln{20}Exibunt horae temporariae diei ab ortu Solis ad tempus coniunctionis. Si, post sex horas integras detractas, residuum habes, ab eo tempora horaria noctis, usque ad finem 12\PrNote{4}{95}{Plato 15, ut semper quoque infra.} horarum detrahe; et si iterum aliquid superest, tempora horaria diei denuo deme; quod exibit erunt horae elapsae post crastinum ortum Solis. His horis ascendens, ut docuimus, inveni. Manifeste si horae coniunctionis superant dimidiam partem horarum diurnarum aequinoctialium \Ar{144}\Ln{25}illius nychthemeri, atque eas de 12 horis demis si minores quam 12 exstent, remanent horae aequinoctiales quibus coniunctio praecedit tempus mediae noctis. Si contra horae superent 12 usque ad finem dimidiae partis horarum aequinoctialium illius noctis, et ab iis 12 demas, remanebunt horae aequinoctiales quibus coniunctio tempus mediae noctis sequitur. Excedentibus denique 12 horas simul cum dimidia parte addita horarum noctis, si ab iis 24\PrNote{5}{95}{Plato 54.} demis, exeunt \Ln{30}horae aequinoctiales quibus coniunctio tempus crastinae mediae noctis praecedit. — Iuxta ea quae diximus, tempus coniunctionis et oppositionis, loca Solis et Lunae, anomaliam Lunae et motum latitudinis iis temporibus scire potes.

Causam qua anomalia Lunae per $\qfrac{1}{6}$ + $\qfrac{1}{8}$ [= $\qfrac{7}{24}$] partem differentiae aequanda est, nunc explicabimus. Non semper accidit, nec necessarium est, ut tempus mediae coniunctionis \Ln{35}sit quoque tempus coniunctionis verae; si igitur id quod anomaliae ob duplam elongationem Lunae a Sole contingit negligimus, tempore coniunctionis vel oppositionis differentia haberi potest, cuius maxima quantitas quadrantem horae attingit. Nam, cum aequatio Solis 2° sit, aequatio Lunae 3°, si harum aequationum altera a medio itinere crescat, altera ab eo decrescat, simul efficient 5°, quorum duplum 10° est dupla elongatio. Tunc invenies aequationem anomaliae\Ln{40} vel in augmento vel in decremento fere 1° $\qfrac{1}{2}$ attingere, quod circiter $\qfrac{7}{24}$ differentiae est. Exstante Luna eo epicycli loco, quo eius aequatio correcta debet 3° esse, portio pertinens\Nal{96} ad illum 1° $\qfrac{1}{2}$ erit circiter $\qfrac{1}{8}$ gradus, ob praecessionem\PrNote{1}{96}{I. e. motum synodicum.} Lunae [tunc] fere quartam partem horae attingentem (\Go{la-A42b}{\textit{b}}).

In hoc Ptolemaeus\PrNote{2}{96}{\textit{Almag.} VI, 5 (Halma, t. I, p. 394); ponit ibi 5° 1′, postea ergo {⊙} — {☾} = 7° 24′.} maximas aequationes consideravit, ita ut Lunae 5° et Soli 2° 23′ tribuerit, iuxta mensuram qua usus est; tunc igitur differentia inter Solem et Lunam 7° 23′\PrNote{3}{96}{Plato 7° 53′.} \Ln{5}esset, eiusque duplum 14° 46′ fere. Res cum ita sint, non potest [tamen] aliquid amplius quam $\qfrac{1}{8}$ horae inveniri ut memoravimus; sed cum aequatio Lunae 5° est, portio unius gradus vel duorum quae anomaliae additur vel ab ea demitur, fit quantitas permodica et insensibilis, quae maior est cum [anomalia correcta Lunae] 3° complectatur, quam cum [eadem anomalia] sit horum 5 graduum\PrNote{4}{96}{Textus, ut Plato, satis obscure: « ut ea ad 3° maioris est differentiae quam ad eos 5° ».}. In hoc ergo res nonnisi ut diximus esse potest (\Go{la-A42c}{\textit{c}}).

\Ar{145}\Ln{10}Manifeste si differentiam [longitudinis] inter Solem et Lunam diviserimus per praecessionem Lunae, quae ex anomalia inter mediam et veram coniunctionem deprehenditur, id certius et verius cognoscemus. Haec anomalia autem ita reperitur: semidifferentiae inter Solem et Lunam adde ipsius duodecimam partem\PrNote{5}{96}{Duodecima fere pars elongationis oritur e motu Solis.}; summam ab anomalia aequata deme, vel anomaliae adde, prout differentia ob maiorem Lunae vel Solis longitudinem contingit; veraciter ita cognosces\Ln{15} anomaliam Lunae iuxta eius motum medium inter veram et mediam coniunctionem. Per eam deprehendes motum horarium Lunae; de quo motum horarium Solis deme; et praecessione Lunae tunc residua utere in divisione differentiae [longitudinis].

Si vis computare tempora methodo qua nychthemerum 60 minutorum esse ponitur, horas aequinoctiales coniunctionis, quae in tua urbe post meridiem sint, multiplica in 2 $\qfrac{1}{2}$ minuta; \Ln{20}si productum est 30 minutorum, coniunctio media nocte evenit; si minus quam 30, ante mediam noctem; si maius, post mediam noctem. Minuta inventa gradus considera, pro minutis gradus\PrNote{6}{96}{Cod. hic et infra: « signa (zodiaci) ».}, pro secundis minuta ponens; deinde tempora horaria diei et noctis inveni. Si gradus illi minores sunt temporibus horariis diurnis, coniunctio est diurna; ipsi autem per sextam partem temporum horariorum diei divisi, dant horas temporales pomeridianas. Si contra gradus \Ln{25}superant tempora horaria diei usque ad finem 30 graduum, de iis tempora horaria diurna deme, et residuum per sextam partem temporum horarum noctis divide; exibunt horae temporales post initium noctis versus mediam noctem elapsae. Gradibus denique 30 superantibus, ab iis 30 deme; residuum, si minus est temporibus horariis noctis, divide per sextam partem temporum horarum noctis, ut horas temporales post mediam noctem habeas. Et si gradus tempora horaria\Ln{30} noctis superant, de iis tempora horaria nocturna deme; residuum divide per tempora horaria diei; exibunt, Deo volente, horae temporales post ortum Solis crastini diei elapsae.
\UnitHead{Caput XLIII}{43}{\Ar{146}\Ln{35}De cognitione eclipsium Lunae calculis et tabulis; de earum quantitatibus et temporibus; denique de plaga in qua obscuratio et emersio fiunt in circulis horizontum qui pro diversis Terrae locis variant.}{}{Caput XLIII. De cognitione eclipsium Lunae calculis et tabulis; de earum quantitatibus et temporibus; denique de plaga in qua obscuratio et emersio fiunt in circulis horizontum qui pro diversis Terrae locis variant.}

Dicit [auctor]: Cum eclipses Lunae scire vis, motum medium latitudinis in oppositionibus \Ln{40}observa, nam si inter terminos eclipsium, in pagina mensium syzygiarum descriptos\PrNote{7}{96}{Cod. ponit terminos eclipticos in pagina annorum singulorum Aegyptiorum (fol. 172,r.), et in pagina motuum horariorum (fol. 194,v.).}, est, \Nal{97}Luna deficere potest; sed si terminis illis maior aut minor reperitur, Luna deficere nequit. Si eclipsis fieri potest, observa motum latitudinis aequatum ad tempus oppositionis; si 360° complectitur, Luna est in nodo Capitis; si 180°, Luna est in nodo Caudae; si alterutro numero maior aut minor reperitur, pro ratione augmenti aut deminutionis Luna est nodo vicina aut \Ln{5}remota. Exstante Luna in nodis, eclipsis maxima fit; si ab alterutro nodo ante vel retro magis quam 12 gradibus distat, Luna non deficit; si a nodo distat sed minus quam 12 gradibus, deficit iuxta quantitatem suae distantiae a nodo. Si oppositio noctu aut prope ortum vel occasum Solis evenit, eclipsis tota aut eius pars tantum apparet, iuxta temporis quantitatem.

Cum Lunam defecturam et eclipsim omnino aut partim apparituram esse scias, motum \Ln{10}latitudinis correctum ad tempus coniunctionis quaere in tabula aequationis\PrNote{1}{97}{Fol. 189,v. et seqq.}, ut Lunae latitudinem accipias atque eius plagam in Caelo deprehendas. Aut, si mavis, latitudinem inveni per distantiam Lunae a nodo. Exibit Lunae latitudo [vera ad medium eclipsis]\PrNote{2}{97}{Addidi, Platonem sequens.}. Anomaliam Lunae tempore oppositionis quaere in tabulis correctionis\PrNote{3}{97}{Fol. 195,r., ubi duae series numerorum argumenti pro duabus columnis supputantur.}; minuta quae ei in tertia columna, portiones longinquitatis indicante, respondent vide quota pars ex 60 sint, et partem proportionalem\Ln{15} sume ex iis 5 $\qfrac{3}{4}$\PrNote{4}{97}{Ita cod. et Plato (5 $\qfrac{1}{2}$ + $\qfrac{1}{4}$); sed deberent esse 5 $\qfrac{1}{2}$ + $\qfrac{1}{4}$ + $\qfrac{1}{12}$ (= 5 $\qfrac{5}{6}$). Cfr. cap. XXX, ubi diametrus lunaris in apogeo statuitur 29′ 30″, in perigeo 35′ 20″.} minutis quibus diametrus Lunae variat; eam partem semper \Ar{147}adde 0° 29′ 30″\PrNote{5}{97}{Secundae in cod. 40″.} quae sunt diametrus Lunae in maxima distantia; remanet diametrus aequata Lunae. Similiter ex 7 $\qfrac{1}{2}$ minutis quibus semidiametrus umbrae variat, sume partem proportionalem ad minuta tertiae columnae; eam adde 38 $\qfrac{1}{2}$ minutis quae continentur semidiametro umbrae in maxima distantia [geocentrica] Lunae; exibit semidiametrus\PrNote{6}{97}{Cod. « diametrus ».} aequata \Ln{20}umbrae.

Si eadem calculo aliter scire vis, motum horarium inaequalem Lunae multiplica in 6 minus $\qfrac{1}{8}$ [i. e. in 5 $\qfrac{7}{8}$]\PrNote{7}{97}{Sunt circiter variatio diametri lunaris ab apogeo ad perigeum; cfr. quae parum supra in adn. 4 huius paginae, dixi. Rectius pag. 61, l. 2, auctor 5′ 50″ (i. e. 5′ $\qfrac{5}{6}$) scripserat.}; exibunt minuta quorum sexta pars erit diametrus aequata Lunae. Si semidiametrum aequatam umbrae scire vis, dimidiam diametrum [aequatam] Lunae multiplica in 2 $\qfrac{3}{5}$\PrNote{8}{97}{Est media ratio diametri lunaris ad diametrum umbrae; e cap. XXX, p. 58 et 60-61, elicitur, in minima distantia Lunae,
\LCenter{diam. Lunae : diam. umbrae = 35 $\qfrac{1}{3}$ : 92 = 2 $\qfrac{3}{5}$;}

\noindent in maxima distantia autem
\LCenter{diam. Lunae : diam. umbrae = 29 $\qfrac{1}{2}$ : 77 = 2 $\qfrac{36}{58}$.}}; productum erit semidiametrus aequata umbrae.

\Ln{25}Diametro Lunae et semidiametro umbrae alterutro modo cognitis, semidiametrum aequatam Lunae adde semidiametro aequatae umbrae; summa est dimidia pars duarum diametrorum. Si haec aequalis est latitudini verae Lunae, Luna extremam umbrae lineam tantum tanget et nullo modo deficiet. Si latitudo minor est semisumma diametrorum, latitudinem de hac dimidia summa deme; si residuum diametrum lunarem aequat, Luna deficiet tota, sed [in umbra]\Ln{30} non morabitur; si contra residuum superat diametrum, Luna deficiet tota cum mora [in umbra]. Si denique residuum diametro lunari minus reperitur, Luna non deficiet tota; minuta igitur residui in 12\PrNote{9}{97}{Plato hic et infra semper 15, quod recte inusitatum censebat \Name{Delambre}, p. 49.} multiplica et productum per diametrum aequatam Lunae divide, ut cognoscas quod diametri lunaris deficit, iuxta rationem qua diametrus Lunae 12 partes complectitur, digitos eclipsis appellatas. Si Luna moram habet, diametrum lunarem aequatam \Ln{35}ab iis minutis residuis deme; remanent minuta morae (\Go{la-A43a}{\textit{a}}). Haec etiam in 12 multiplica; productum\Nal{98} per diametrum Lunae divide; digitos quotientis adde duodecim digitis qui totam diametrum Lunae perficiunt; habebis digitos eclipsis ab initio ad medium eclipsis.

Aut, si mavis, minuta illa, e dimidia diametrorum parte residua, sive maiora sunt sive minora diametro Lunae, multiplica in 12; productum per diametrum Lunae divide, et exibunt \Ln{5}digiti eclipsis. Postea de quadrato dimidiae summae duarum diametrorum deme quadratum latitudinis Lunae; radix residui indicat minuta immersionis et morae simul, si Luna moram facit, vel minuta immersionis tantum, si Luna non moratur. Minuta per praecessionem Lunae\PrNote{1}{98}{Praecessio Lunae respectu Solis est motus synodicus horarius.} \Ar{148}divide; exibunt horae immersionis aut horae immersionis et morae simul, ut [antea cum minutis] evenerat; eas deme ab horis oppositionis, quae sunt horae medii eclipsis, et remanent \Ln{10}horae initii eclipsis; aut horis medii adde, et proveniunt horae aequinoctiales finis emersionis. Si Luna moram facit, diametrum aequatam Lunae de semisumma diametrorum deme; remanent minuta totius morae\PrNote{2}{98}{Moram totam appellat maximam quantitatem morae quae eclipsi centrali respondet; idem est ac differentia semidiametrorum umbrae et Lunae.}. Ab eorum quadrato deme quadratum latitudinis Lunae; radicem residui divide per praecessionem Lunae; habebis horas morae. Has si de horis medii eclipsis demis, habes horas initii morae; si horis medii addis, horas initii emersionis cognoscis.

\Ln{15}Cum Luna non deficit tota, aut tota deficit sed absque mora, tria tempora in eclipsi habentur; deficiente vero Luna tota cum mora [in umbra], eclipsis quinque tempora habet; quae tamen modo tantum generali designantur, sed calculo non possunt certissime definiri. Nam latitudo Lunae ab initio ad medium eclipsis, et a medio ad finem emersionis variat; variant igitur etiam quantitates temporum quae ab utraque parte medii sunt; medium solum non variat.\Ln{20} Si id ita accurate scire vis ut ob eius causam errores in calculo non fiant, minutis immersionis et morae, aut minutis immersionis, prout evenit, — et haec sunt eadem minuta quae per praecessionem Lunae dividere te supra iussi, — adde duodecimam ipsorum partem; summam deme de motu latitudinis correcto ad tempus oppositionis; habebis motum latitudinis in initio eclipsis adproximato. Postea minuta illa adde, cum ipsorum duodecima parte, motui \Ln{25}latitudinis correcto ad tempus oppositionis; exibit generaliter motus latitudinis in fine emersionis. Latitudinem Lunae in his duobus temporibus cognosce per motum latitudinis in iisdem; postea quadratum latitudinis lunaris in initio eclipsis deme de quadrato dimidiae summae duarum diametrorum; residuo adde quadratum differentiae inter latitudines Lunae in initio et in medio eclipsis; radix summae indicat minuta immersionis ab initio ad medium eclipsis. Ea per \Ln{30}praecessionem Lunae\PrNote{3}{98}{I. e. per Lunae motum synodicum horarium.} divide; exibunt horae, quas de horis oppositionis demes ut horae veri initii eclipsis remaneant. Postea quadratum latitudinis Lunae in fine emersionis deme de quadrato dimidiae partis duarum diametrorum; residuo adde quadratum differentiae inter latitudines Lunae in medio eclipsis et in fine emersionis; radix summae dat minuta immersionis et morae, quae per praecessionem Lunae divides; quod exibit adde horis oppositionis, et habebis \Ln{35}certo modo horas finis emersionis.

Similiter si vis tempus initii morae et tempus initii emersionis definire, eadem morae minuta,\Ar{149} quae per praecessionem [Lunae] dividere te supra iussi, cum ipsorum duodecima parte deme de motu latitudinis tempore oppositionis, et etiam eidem motui adde, ut motum latitudinis utroque [eclipsis] tempore cognoscas. Ab hoc motu, ut vidimus, latitudinem Lunae ambobus\Ln{40} temporibus disce, \textit{eamque de semisumma duarum diametrorum deme; quadratum} \textit{quantitatis, qua residuum superat diametrum lunarem, deme de quadrato minutorum} \textit{totius morae; quod remanet serva. Postea ei adde differentiam} inter latitudines Lunae \Nal{99}in medio eclipsis et eo tempore; radicem huius summae divide per praecessionem Lunae. Quod e tempore initii provenit deme ab horis oppositionis; quod ad tempus emersionis est, adde horis oppositionis; habebis horas initii morae et horas initii emersionis (\Go{la-A43b}{\textit{b}}).

Si Luna non deficit tota, atque vis digitos eclipsis computare ut aream disci lunaris in \Ln{5}circulum umbrae incidentem cognoscas, ea ratione qua discus Lunae in 12 partes seu digitos dividitur, de semidiametro aequata Lunae deme 0° 14′ 50″, quae sunt semidiametrus Lunae in apogeo; residuum in sex multiplica et per semidiametrum lunarem in apogeo divide; digitos vel partes digiti provenientes adde sex digitis qui semidiametrum apogeam Lunae, digitis expressam, perficiunt; quod invenies indicabit digitos semidiametri aequatae Lunae. Hos digitos \Ln{10}duplicatos, idest totam diametrum Lunae perficientes, multiplica in 3° 8′ $\qfrac{1}{2}$\PrNote{1}{99}{I. e. 3 $\qfrac{17}{120}$; cfr. cap. III, p. 9, et \textit{Almag.} VI, 7 (ed. Halma, t. I, p. 421).}, quae sunt ratio circumferentiae ad diametrum; productum indicat circumferentiam disci lunaris. Eius dimidiam partem in digitos semidiametri Lunae multiplica; exibit superficies disci lunaris. Postea id quo semidiametrus aequata umbrae excedit 0° 38′ 30″\PrNote{2}{99}{Cod. 0° 18′ 39″; est semidiametrus umbrae in apogeo.}, duplicatum multiplica in 12, et per 0° 77′, quae sunt diametrus apogea umbrae, divide; exibunt digiti, quos adde 31 $\qfrac{1}{5}$ \Ln{15}digitis, qui minorem diametrum umbrae in maxima distantia Lunae perficiunt; summa dat digitos diametri umbrae. Eos multiplica in 3° 8′ $\qfrac{1}{2}$; habebis circumferentiam umbrae, cuius dimidiam partem in digitos semidiametri umbrae multiplica ut superficiem circuli umbrae invenias. Postea digitos diametri umbrae et diametri Lunae in unum collige; exeunt digiti duarum\Ar{150} diametrorum, quos serva. Digitos eclipsis multiplica in digitos diametri Lunae, et productum\Ln{20} per 12 divide; exeunt digiti correcti eclipsis, quos duplicatos deme a digitis duarum diametrorum; remanet dupla duorum centrorum distantia.

Postea digitos correctos eclipsis detrahe a digitis diametri lunaris; residuum in digitos correctos eclipsis multiplica, et productum per duplam centrorum distantiam divide; remanet sagitta circuli umbrae. Eam de digitis correctis eclipsis deme; residuum erit sagitta disci lunaris.\Ln{25} Hanc de digitis diametri Lunae deme; quod remanet multiplica in sagittam disci lunaris; radix producti erit dimidius sinus communis. — Digitos correctos eclipsis, si minores sunt digitis semidiametri lunaris, de digitis semidiametri Lunae deme; si maiores, ab iis detrahe digitos semidiametri Lunae. Quod a decrescentia provenit, adde sagittae umbrae\PrNote{3}{99}{Cod. et Plato: « disci lunaris ».}; quod contra ab excrescentia oritur, cum sagitta umbrae\PrNote{4}{99}{Cod. et Plato: « disci lunaris ».} compara, et differentiam sume. Quae alterutra via \Ln{30}proveniunt multiplica in dimidium sinum communem; productum erit area trianguli Lunae. — Item a digitis semidiametri umbrae sagittam umbrae\PrNote{5}{99}{Cod. et Plato: « disci lunaris ».} deme; residuum multiplica in dimidium sinum communem; remanet area trianguli umbrae. — Postea dimidium sinum communem in 6 multiplica, et productum per digitos semidiametri Lunae divide; quod exibit multiplica in 10 partes, ut eius portionem e semidiametro habeas\PrNote{6}{99}{Nam R = 60\textsuperscript{\textit{p}}.}, et quae erit in arcum per \Ln{35}tabulam sinuum\PrNote{7}{99}{Fol. 176,v.} converte. Arcum inventum multiplica in digitos quadrantis circumferentiae lunaris: habebis portionem arcus, quae, per 90\PrNote{8}{99}{Plato 40.} divisa, dabit arcum Lunae. Hunc multiplica in digitos semidiametri lunaris, et habebis aream arcus Lunae. — Postea dimidium sinum communem multiplica in 15 $\qfrac{3}{5}$, qui sunt digiti semidiametri minoris umbrae; productum divide per digitos semidiametri umbrae, et quod provenit multiplica in 3\textsuperscript{\textit{p}} 50′ $\qfrac{1}{2}$ + $\qfrac{1}{4}$ + \Nal{100}+ $\qfrac{1}{5\times 10}$\PrNote{1}{100}{Plato tantum $\qfrac{1}{2}$ + $\qfrac{1}{4}$ habet; cod.: « dimidiam partem et quadrantem minuti atque ..... decimae partis minuti ». Verbum tineis corrosum, e tenuis vestigiis patet $\qfrac{1}{5}$ vel $\qfrac{1}{6}$ fuisse. Primam fractionem delegi, nam 60\textsuperscript{\textit{p}} : 15 $\qfrac{3}{5}$ = 3\textsuperscript{\textit{p}} 50′ $\qfrac{120}{156}$ = 3\textsuperscript{\textit{p}} 50′ $\qfrac{1}{2}$ + $\qfrac{1}{4}$ + $\qfrac{1}{52}$.}, ut fiat ad semidiametrum proportionalis. Productum in arcum converte, tabula sinuum utens; arcum multiplica in quartam partem circumferentiae umbrae, et per 90 divide; quotiens erit arcus umbrae, qui, in digitos semidiametri umbrae multiplicatus, aream arcus umbrae efficit. Hanc adde areae arcus Lunae; de summa deme superficiem trianguli umbrae \Ln{5}simul cum superficie trianguli Lunae collectam; remanet superficies partis occultatae e disco lunari. Eam in 12 multiplica, et productum per aream disci lunaris antea servatam divide; digiti exeuntes indicant partem disci Lunae occultatam, iuxta rationem qua tota superficies disci in 12 digitos dividitur (\Go{la-A43c}{\textit{c}}).

\Ar{151}Si azimuth\PrNote{2}{100}{Sive amplitudines; Arabes enim azimuth supputant a linea E-W incipientes.} regionis horizontis in qua immersio vel emersio fiunt, et figuram eclipsis \Ln{10}cognoscere vis, ascendens singulis eclipsis temporibus supputa, et azimuth ascendentium, ut in anteriore parte libri docuimus [cap. VII], inveni. Latitudines Lunae tempore initii eclipsis et finis emersionis accipe, si Luna non deficit tota; si enim Luna tota deficit et cum mora [in umbra], etiam latitudines in initio morae et in initio emersionis sumere debes. Singulas latitudines in semidiametrum multiplica; quae ex initio morae et emersionis proveniunt divide \Ln{15}per minuta totius morae\PrNote{3}{100}{Cfr. pag. 98, adn. 2.}; quae ex initio immersionis et fine emersionis exeunt, divide per dimidiam duarum diametrorum summam; invenies gradus, quos per tabulam sinuum in arcus converte; arcus singulis temporibus contingens est quantitas inclinationis obscuritatis eclipsis eo tempore. Eam et plagam Caeli in qua est, serva. — Nam si in aliquo eorum temporum centrum verum Lunae in ecliptica est, scilicet latitudine caret, cum id eveniat in initio \Ln{20}eclipsis et in initio emersionis, initium obscuritatis et initium emersionis erunt utroque tempore a parte azimuth ascendentis; cum autem id in initio morae et in fine emersionis contingat, ambo a parte azimuth gradus iis temporibus occidentis erunt. — Si Luna non est in linea zodiaci, scilicet ab alterutra eclipticae parte latitudinem habet, hoc modo inclinationem eclipsis in initio immersionis et fine\PrNote{4}{100}{Cod. « initio »; Plato nihil habet.} emersionis deprehendes: tempore initii immersionis ab \Ln{25}azimuth ascendentis in initio eclipsis ad plagam contrariam latitudini Lunae [procedens]; tempore finis emersionis ab azimuth eius gradus occidentis ad plagam oppositam latitudini Lunae. In initio emersionis et initio morae, ad inveniendam inclinationem obscuritatis eclipsis ita [procede]: tempore initii emersionis ab azimuth gradus tunc ascendentis in eandem plagam latitudinis Lunae; tempore initii morae ab azimuth gradus tunc occidentis in plagam latitudinis \Ln{30}lunaris. Gradus amplitudinis ad quem in circulo horizontis numerando iis temporibus pervenies, indicabit inclinationem obscuritatis et emersionis disci lunaris.

Si Luna non deficit tota, inclinatio obscuritatis in medio eclipsis semper ad angulos rectos super eclipticam incidit; idque evenit in loco, quem definit arcus per polos eclipticae, locum Lunae et circulum horizontis transiens\PrNote{5}{100}{Idem loquendi modus alibi quoque invenitur; cfr. pag. 77, adn. 1.}. Ut id cognoscas, angulum longitudinis, qui invenitur \Ar{152}\Ln{35}ad tempus mediae eclipsis ut ad cognoscendam parallaxim Lunae docuimus [cap. XXXIX], accipe, [eum numerans] a termino azimuth ascendentis [tempore] mediae eclipsis versus partem contrariam latitudini Lunae, si Luna ab oriente est; Luna contra in parte occidentali exstante, angulum illum collige ab extremitate azimuth gradus occidentis [tempore] medii eclipsis\Nal{101} in partem contrariam latitudini lunari. Locus horizontis ad quem numerando pervenis, est gradus inclinationis obscuritatis in eclipsis medio. Ita fit si latitudo Lunae est borealis; cum autem sit australis et ab oriente, angulum ab azimuth occidentis, sed si ab occidente, angulum ab azimuth gradus ascendentis numera in plagam contrariam latitudini Lunae.

\Ln{5}Si modo veritati adproximato vis eclipses Lunae per tabulas cognoscere, latitudinem veram Lunae tempore oppositionis quaere in duabus eclipsium lunarium tabellis\PrNote{1}{101}{Fol. 195,v.}, quarum altera distantiae apogeae altera perigeae assignata est. Si eam tantum in tabella minimae distantiae invenis, ex digitis [diametri lunaris] minutisque incidentiae quae latitudini illi respondent, sume partem proportionalem ad partem, quae ex 60 minutis sunt minuta portionum \Ln{10}distantiae, descripta in tertia columna tabulae correctionis\PrNote{2}{101}{Fol. 195,r.; numeri anomaliae (qui sunt argumentum tabulae) duas columnas efficiunt.} prope anomaliam Lunae ad tempus oppositionis aequatam. Quod ex digitis minutisque provenit est quantitas digitorum eclipsis\PrNote{3}{101}{I. e. digitorum diametri lunaris qui occultantur.} et quantitas incidentiae\PrNote{4}{101}{I. e. arcus quem Luna describit dum obscuratio augetur.}. — Si latitudinem Lunae in utraque tabella invenis, ex utraque sume digitos, incidentiam, moram; differentias inter numeros ambarum tabellarum inveni, et ex his differentiis sume partem proportionalem ad partem, quae ex 60 sunt minuta \Ln{15}tertiae columnae in tabula correctionis prope anomaliam Lunae descripta. Numeros ita exeuntes adde semper numeris similibus antea e prima tabella maximae distantiae sumptis; habebis digitos diametri lunaris occultatos, quantitatem incidentiae et quantitatem morae, si Luna moram [in umbra] facit. Digitis minus quam 12 exstantibus, Luna non deficit tota nec moratur [in umbra]. Si digiti superant 12, Luna deficit tota, moramque habet iuxta quantitatem qua \Ln{20}in umbram intrat; si denique numerus digitorum 12 est, Luna deficit tota sed sine mora.

Postea minuta incidentiae per praecessionem Lunae\PrNote{5}{101}{I. e. motum synodicum (vel relativum) horarium Lunae.} divide; itemque divide minuta morae, si Luna moratur; exibunt horae incidentiae et horae morae. Si Luna moram non ducit, \Ar{153}horas incidentiae deme de horis oppositionis, ut habeas horas initii immersionis; aut adde horis oppositionis ut horas finis emersionis invenias. — Horae oppositionis sunt horae medii eclipsis. \Ln{25}— Si contra Luna moratur [in umbra], horas incidentiae et morae in unum collectas deme de horis oppositionis, ut exeant horae initii immersionis; aut horis oppositionis adde, ut horae finis emersionis proveniant. Si horas morae tantum de horis oppositionis demis, habes horas initii morae; aut si horis oppositionis addis, exeunt circiter horae initii emersionis. — Si digiti occultati sunt minores quam 12, eos in columna numerorum in tabula quantitatum eclipsium\PrNote{6}{101}{F. 195,r.} \Ln{30}quaere; quod iis respondet in secunda columna, quantitatibus eclipsium lunarium assignata, est pars disci lunaris deficiens, iuxta rationem qua disci superficies in 12 partes dividitur.

Si a qua parte obscuratio eclipsis incipiat et a qua parte emersio desinat scire cupis, digitos occultatos diametri lunaris quaere in columna complectente numeros digitorum, in tabula inclinationis obscuritatis\PrNote{7}{101}{F. 195,r.}; atque sume quod iis respondet in tertia columna, et etiam, \Ln{35}si Luna moram agit, in quarta. A tertia columna provenit inclinatio in initio immersionis et fine emersionis; a quarta inclinatio in initio morae et initio emersionis. Considera postea azimuthorum imaginem\PrNote{8}{101}{F. 196,v. — Sunt azimuth, quae amplitudines etiam vocari possunt, nam a linea E-W, ut mos est Arabum, incipiunt.}, in qua septem circulos ad septem climata descripsimus; ibi sume azimuth notatum sub signo zodiacali ascendenti et occidenti in tuo climate, nec non azimuth \Nal{102}sub signo sequenti signatum. Differentiam inter duo azimuth illa multiplica in gradus ascendentis; productum divide per 30°; quod exibit adde azimuth signi ascendentis, si hoc minus est, aut de eo deme, si hoc azimuth est maius; habebis azimuth gradus ascendentis et gradus occidentis quocumque tempore. Nam azimuth occidentis est ut azimuth ascendentis, sed in plaga \Ln{5}contraria; scilicet, si azimuth ascendentis boreale est, azimuth occidentis est australe; altero igitur cognito, alterum quoque innotescit. Plaga in qua azimuth exstant, in figura circuli cognoscitur ex inscriptis ortibus occasibusque aestivis et hiemalibus; aestivi enim boreales, hiemales australes sunt\PrNote{1}{102}{Cfr. cap. VII, pag. 20.}.

His cognitis, gradus\PrNote{2}{102}{Cod. hic et infra: « finem » (\AR{اخر} pro \AR{اجزا}).} tertiae columnae numera a termino azimuth ascendentis [tempore] \Ln{10}initii immersionis in plagam latitudini Lunae contrariam, atque a termino azimuth occidentis \Ar{154}[tempore] finis emersionis in plagam oppositam latitudini lunari. Si Luna [in umbra] moratur, gradus quartae columnae a termino azimuth occidentis in initio morae, et a termino azimuth ascendentis in initio emersionis ad plagam latitudinis Lunae sume. Locus circuli horizontalis ad quem numerando pervenis, est terminus azimuth obscuritatis et emersionis, quod in disco \Ln{15}Lunae accidit.
\LFig{\begin{tikzpicture}[x=0.9942pt,y=-0.9942pt,line cap=butt,every node/.style={font=\fontsize{11.5}{11.5}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (270.00,276.00);
\draw[line width=1.22pt] (136.64,137.18) circle[radius=110.99];  % the horizon ABCD, centre F
\draw[line width=1.12pt] (136.83,137.32) circle[radius=72.18];  % the circle of the half sum of the two diameters, through P
\draw[line width=1.02pt] (136.79,137.24) circle[radius=49.47];  % the circle of the shadow
\draw[line width=0.97pt] (71.96,106.97) circle[radius=22.10];  % the Moon at the beginning of the immersion, centre M
\draw[line width=0.96pt] (137.06,114.97) circle[radius=22.22];  % the Moon at the middle of the eclipse
\draw[line width=0.97pt] (206.77,122.04) circle[radius=22.19];  % the Moon at the end of the emersion, centre K
\draw[line width=0.89pt] (136.61,26.20) -- (137.16,248.17);  % the line AC (south to north)
\draw[line width=0.89pt] (25.66,137.38) -- (247.63,137.25);  % the line BD (east to west)
\draw[line width=0.89pt] (70.92,107.11) -- (136.81,106.44);  % the line ML
\draw[line width=0.93pt] (71.19,106.66) -- (208.19,122.18);  % the line MK
\draw[line width=1.05pt] (71.25,106.66) -- (136.88,137.08);  % the line MF
\draw[line width=0.89pt] (136.85,122.34) -- (207.91,121.94);  % the line HK
\draw[line width=1.05pt] (136.88,137.01) -- (207.82,121.85);  % the line FK
\draw[line width=0.95pt] (136.88,136.65) -- (27.80,158.91);  % the line FQ
\draw[line width=0.67pt] (136.88,137.09) -- (237.40,183.71);  % the line FT
\node at (135.74,19.74) {A};
\node at (141.82,59.14) {P};
\node at (67.20,103.75) {M};
\node at (141.59,103.04) {L};
\node at (140.54,110.59) {E};
\node at (93.70,124.09) {G};
\node at (141.74,126.19) {H};
\node at (213.09,118.83) {K};
\node at (181.72,132.01) {S};
\node at (20.32,136.72) {B};
\node at (253.40,134.17) {D};
\node at (140.79,145.64) {F};
\node at (34.99,164.62) {Q};
\node at (243.96,183.75) {T};
\node at (137.19,254.66) {C};
\node at (135.62,9.97) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{34.90pt}{5.19pt}{MERIDIES}};
\node at (134.88,264.67) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{68.18pt}{5.91pt}{SEPTENTRIONES}};
\node[rotate=-90] at (10.13,136.93) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{29.89pt}{5.55pt}{ORIENS}};
\node[rotate=90] at (262.77,137.75) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{41.61pt}{5.10pt}{OCCIDENS}};
\end{tikzpicture}}

Haec, si Deus vult, est imago eclipsis, iuxta plagas in quibus immersio, obscuratio, et emersio fiunt.

Dicit [auctor]: Dei auxilio incipiens, lineam rectam duc et \Ln{20}in partes aequales ad libitum divide, postquam eam feceris aequalem semisummae duarum diametrorum, aut maiorem. Huius lineae, si ita est, portionem aequalem\Ln{25} semisummae duarum diametrorum sume, eaque describe circulum, qui erit circulus semisummae duarum diametrorum. In eum incidit centrum Lunae, \Ln{30}tempore initii immersionis et finis emersionis. Postea ex eadem linea aliam portionem accipe aequalem semidiametro umbrae; hoc radio circulum umbrae describe, primo \Ln{35}circulo minorem at ei concentricum. Ambos circulos in quadrantes divide, et super extremas lineas nota horizontis plagas, nempe orientem, occidentem, septentriones, meridiem. Ab eadem linea, iam antea divisa, quantitatem latitudinis Lunae in medio eclipsis circino sume, \Ln{40}et alteram circini extremitatem in centro communi circulorum ponens, altera extremitate in linea septentrionum vel meridiei signa punctum, quod erit centrum Lunae in medio eclipsis. Ex eadem linea quoque sume latitudinem Lunae in initio eclipsis et ut supra fac; centrum lunare nota in plaga latitudinis Lunae. Similiter denique nota centrum Lunae in fine emersionis.\Ar{155} A duobus punctis latitudinis Lunae in initio immersionis et fine emersionis, duas lineas \Nal{103}parallelas lineae orientis et occidentis duc; quae [a loco latitudinis] in initio immersionis exit protrahatur ad occidentem versus, altera finis emersionis ad orientem. Loca, ubi hae lineae circumferentiam dimidiae summae diametrorum secant, linea recta coniunge, quae per centrum Lunae in medio eclipsis transibit; ad hanc lineam fiet motus Lunae ab initio immersionis ad \Ln{5}finem emersionis. Linea a portione occidentali circumferentiae ad punctum latitudinis Lunae in medio eclipsis ducta, erit quantitas minutorum incidentiae et morae ab initio immersionis ad eclipsis medium; altera linea ab eodem medii eclipsis puncto ad circumferentiam orientalem ducta, erit quantitas minutorum incidentiae et morae a medio eclipsis ad emersionis finem; et necessario harum linearum altera ab altera in magnitudine differt. Postea ex linea divisa \Ln{10}etiam quantitatem semidiametri lunaris accipe, et hac semidiametro tres circulos describe, quorum unus centrum habeat in puncto occidentali circumferentiae semisummae diametrorum a parallela definito; secundus in puncto orientali eiusdem circumferentiae. Ambo circulum umbrae necessario tangunt; occidentalis est discus Lunae in initio eclipsis, orientalis discus Lunae in fine emersionis. Tertius circulus denique centrum habeat locum latitudinis Lunae \Ln{15}in media eclipsi; si totus intra circulum umbræ incidit, Luna deficit tota, atque in umbra iuxta spatium inter discum suum et circulum umbrae intercedens moratur. Si discus Lunae intra circulum umbrae incidit sed eum tangit, Luna omnino deficit at sine mora [in umbra]. Denique si discus non incidit totus in circulum umbrae, e Luna pars tantum deficit quae intra hunc circulum reperitur. Eius diametrus et superficies notae sunt.

\Ln{20}Circa centrum F sint circulus KM [semisummae] duarum diametrorum, et circulus internus SG umbrae; explicare volumus azimuth inclinationis obscuritatis et emersionis. Circa centrum F sit quoque circulus maximus ABCD, reliquos duos complectens et horizontem effingens; tres circulos omnes in quadrantes dividamus duabus diametris AC, BD, se ad angulos rectos in centro F mutuo secantibus. Sit A punctum meridiei, C septentrionum, B orientis, \Ln{25}D occidentis. Latitudo Lunae in meridiem versus ponatur; sit H latitudo in initio immersionis, E in medio eclipsis, L in fine emersionis. Lineas HK, LM, parallelas diametro BD, ducamus; \Ar{156}postea K cum M linea recta per E transeunte iungamus; K erit centrum disci lunaris in initio eclipsis, M centrum in fine emersionis; Luna autem lineam KEM, per tria centra transeuntem, percurret ab immersionis initio ad finem emersionis. Iam vidimus circulum, cuius \Ln{30}centrum est K, tangere in S circulum umbrae; et circulum cuius centrum est M attingere eundem umbrae circulum in G. Lineae MGFT et KSFQ ducantur; erit KSFQ terminus azimuth initii immersionis in circulo ABCD, scilicet terminus arcus BQ; linea vero MGFT determinabit arcum DT eiusdem circuli horizontis, scilicet azimuth finis emersionis. Iam notum est D esse directionem gradus occidentis, B directionem gradus ascendentis quocumque tempore. \Ln{35}Quoniam triangula FHK, FLM rectangula sunt, et lineae FK, FM, aequales dimidiae parti duarum diametrorum, notae sunt, ut etiam sunt notae FH, FL, ambae triangulorum lineae reliquae cognoscentur. Similiter, quoniam anguli MLE, KHE sunt recti, et lineae LE, HE notae, erunt quoque notae lineae KE, EM, quarum prima est quantitas incidentiae et morae ab initio ad medium eclipsis, altera quantitas incidentiae et morae ab eclipsis medio ad finem emersionis.\Ln{40} Manifeste in hac figura, KE lineam EM superat, ut antea iam diximus. Et hoc probare volebamus.

Patet quoque discum lunarem, circa centrum E ad medium eclipsis descriptum, cum intra circulum umbrae sit eumque non tangat, omnino deficere et in umbra tantum morari quantum sit spatii inter utrosque circulos. Directio obscuritatis in medio eclipsis semper linea FP indicatur,\Ln{45} quae ad angulos rectos super eclipticam incidit; nam linea BD semper est linea dimidiae eclipticae, cum B locus orientis quo ascendens oritur sit, D vero locus occidentis, a quo cognoscitur\Nal{104} gradus in circulo horizontali occidens. Et locus horizontis in quem [linea FP], in sua a puncto orientis aut occidentis distantia, incidit, est locus ad quem directio [seu azimuth] obscuritatis in medio eclipsis tendit.
\UnitHead{Caput XLIV}{44}{\Ar{157}\Ln{5}De eclipsibus Solis; et de cognoscendis per calculum et per tabulas earum quantitatibus temporibusque quolibet Terrae loco, nec non \Ln{10}plagis Caeli a quibus obscuratio et emersio fiunt.}{}{Caput XLIV. De eclipsibus Solis; et de cognoscendis per calculum et per tabulas earum quantitatibus temporibusque quolibet Terrae loco, nec non plagis Caeli a quibus obscuratio et emersio fiunt.}

Dicit [auctor]: Si eclipsim Solis cognoscere vis, observa coniunctiones Solis et Lunae; si in iis motus medius latitudinis intra terminos eclipsium solarium est, quos in pagina mensium syzygiarum descripsimus\PrNote{1}{104}{In cod. leguntur in fol. 172,r. et 194,v.}, Sol deficere potest, alioquin in nullo climate occultatur. Cum \Ln{15}Solem posse deficere scias, tempus coniunctionis vide utrum die an prope Solis ortum an prope occasum eveniat, ut, si qua eclipsis fiat, scias an Sol omnino vel partim deficere possit. Cum Solis aliquid saltem occultari cognoscas, horas aequinoctiales veras coniunctionis, quae post meridiem in tua urbe sint, deprehende; ascendens et medium Caelum eo tempore determina, et Lunae parallaxim tantum in longitudine deprehende, calculo angulorum et arcuum distantiae \Ln{20}zenithalis in circulo altitudinis, ut in anteriore parte libri [cap. XXXIX] de parallaxe in circulo altitudinis, parallaxe Solis detracta, explicavimus\PrNote{2}{104}{Quae sequuntur usque ad pag. 106, l. 22, auctor clarius et brevius pag. 110, l. 11, usque ad pag. 111, l. 6, rursus exponit, cum calculus eclipsium per tabulas docet.}. Parallaxim inventam divide per motum horarium inaequalem Lunae; exibunt horae primae parallaxis. Postea, si gradus coniunctionis minus quam 90° ab ascendente distant et Luna igitur in quadrante orientali sphaerae caelestis reperitur, horas primae parallaxis deme de horis coniunctionis, et minuta parallaxis \Ln{25}de loco [i. e. longitudine] et anomalia Lunae tempore coniunctionis. At si gradus coniunctionis ab ascendente magis quam 90° distant, horas primae parallaxis adde horis coniunctionis, et minuta parallaxis loco atque anomaliae Lunae. Per id quod alterutra via proveniet, iterum ascendens cognosce; postea etiam parallaxim Lunae in longitudine rursus, ut docuimus, per secundum locum et anomaliam Lunae, deprehende. Hanc secundam parallaxim per praecessionem\Ln{30} Lunae respectu Solis\PrNote{3}{104}{Motum synodicum vel relativum Lunae.} ea hora divide; horae aut partes horae provenientes erunt horae secundae parallaxis. Eas, si a secundo ascendente Luna minus 90° gradibus distat, deme \Ar{158}ab horis verae coniunctionis, et minuta secundae parallaxis de loco et anomalia Lunae; si contra Luna magis quam 90° a secundo ascendente distat, horas secundae parallaxis adde horis verae coniunctionis, et minuta loco et anomaliae Lunae.

\Ln{35}Nunc nomine loci et anomaliae Lunae significamus locum Lunae tempore verae coniunctionis; dele igitur quod e prima parallaxe inveneras. Ab horis secundae coniunctionis, scilicet ultimis his horis, deprehende, ut semper, ascendens et medium Caelum; per quae et per locum atque anomaliam Lunae, ut antea fecisti tertiam parallaxim longitudinis inveni. Si haec tertia parallaxis est aequalis secundae, horae coniunctionis, e secunda parallaxe antea repertae, sunt \Ln{40}horae medii eclipsis; nam parallaxis longitudinis aequabitur minutis tunc inter Solem et Lunam positis, absque augmento vel deminutione. — \textit{Si autem tertia parallaxis secundam superat,} \textit{parallaxis tunc minuta inter Solem et Lunam posita tanto excedit quanto tertia parallaxis\Nal{105} super secundam crescit.} — \textit{Si tertia parallaxis est secunda minor, parallaxis tunc} \textit{est minor quam minuta inter Solem et Lunam posita, quantitate qua tertia parallaxis} \textit{a secunda superatur.} — Oportet igitur cognoscere tempus, in quo spatium inter Solem et Lunam debet ut parallaxis lunaris longitudinis esse; id tempus enim est medium eclipsis. Hanc \Ln{5}cognitionem ut nunc dicam adipisceris.

Si parallaxis secundam parallaxim superat, de iis horis repertis deme quantitatem cum qua ex hora integra non exeas\PrNote{1}{105}{I. e. horas integras repertas debes intactas servare; fractiones tantum quae cum horis integris repertae sint possunt demi.}. Hoc est, si cum iis horis, quibus tertiam parallaxim supputasti, etiam fractio maior sextante horae sit, ab iis deme sextam partem horae; si fractio minor est sexta parte, ab iis deme octavam vel decimam [vel aliam] partem horae, prout \Ln{10}fieri potest ne horas integras tangere opus sit. Hac deminutione utere si Luna tunc minus 90 gradibus ab ascendente distat; si magis quam 90° abest, pro deminutione additionem eodem modo adhibe. Scilicet iis horis nunquam quantitatem adde quae [fractioni addita] horam integram perficiat; si fractio est minor quam $\qfrac{1}{2}$ + $\qfrac{1}{3}$ [= $\qfrac{5}{6}$], ei sextam partem horae adde; \Ar{159}si autem $\qfrac{1}{2}$ + $\qfrac{1}{3}$ superat, ei octantem horae adiice, ne hora integra perficiatur. Haec facere \Ln{15}te iubeo, cum parallaxim e tabulis Theonis\PrNote{2}{105}{Fol. 198,v. et seqq.}, ad climata dispositis, deprehenderis, ne parallaxis [nova] exeat ab hora illa [in tabulis quaesita]. Si autem arcubus angulisque uteris, sextantem horae tantum adde vel deme; postea parallaxim longitudinis per horas eo modo auctas vel deminutas cognosce; haec parallaxis ad tempus adhibitum reperta vide quanto superet tertiam parallaxim, et partem excedentem in 6 multiplica. Idem fac, si Theonis tabulis \Ln{20}uteris cum additione aut deminutione sextantis horae; at si octantem horae adhibes, partem excedentem in 8 multiplica, et si decimam partem, in 10, ut quod ex illa parallaxe colligitur sit ad quantitatem horae aequinoctialis.

Quod, ita operans, invenies deme de praecessione Lunae respectu Solis\PrNote{3}{105}{I. e. de motu synodico (vel relativo) horario Lunae.} in ea hora; remanet motus aequatus, per quem divide \textit{partem tertiae parallaxis quae secundam parallaxim\Ln{25} superat.} Exibit pars horae, quam adde horis parallaxis ad praecessionem Lunae cognitis; summa indicat horas aequatas secundae parallaxis, quas serva.

Si tertia parallaxis est secunda minor, inverso modo quo antea operatus es, fac; scilicet iis horis repertis adde sextantem horae, si Luna minus 90 gradibus ab ascendente distat; sed ab iis sextantem horae deme, si Luna amplius quam 90° abest. Ex horis ita provenientibus \Ln{30}deprehende, ut diximus, parallaxim lunarem longitudinis eo duorum temporum quod tibi est; deinde id quo ea superatur tertia parallaxe, multiplica in 6; at si quantitate minore sextante usus es, ut octava vel decima parte, multiplica in 8 vel 10 vel alium numerum, ut ad horam integram fiat. Productum adde praecessioni Lunae respectu Solis eo tempore; summa erit motus aequatus, per quem divide \textit{id, quo tertia parallaxis est secunda minor}; exibit pars horae, \Ln{35}quam de horis secundae parallaxis deme. Et scias hoc non evenire, nisi Luna prope horizontem exstet; quo tempore duarum parallaxium differentia parva est. Quod remanet sunt horae aequatae secundae parallaxis.

Horas secundae parallaxis aequatas multiplica separatim in motum horarium inaequalem Lunae et in motum horarium inaequalem Solis; ambo producta serva. Postea, si Luna ab \Ar{160}\Ln{40}ascendente minus 90 gradibus distat, horas aequatas secundae parallaxis deme de horis verae coniunctionis; quo facto, productum motus Lunae detrahe de loco Lunae tempore verae coniunctionis, de anomalia Lunae, et de motu latitudinis; sed de motu latitudinis deme etiam cum \Nal{106}eo motum nodi borealis in horis aequatis secundae parallaxis. Productum autem Solis de loco [sive longitudine] Solis detrahe; et manifeste locus Solis et Lunae est locus coniunctionis. — Si Luna ab ascendente magis quam 90° distat, in omnibus nuper descriptis operationibus additionem pro subductione adhibe. — Ex horis verae coniunctionis, post augmentum aut deminutionem,\Ln{5} provenient horae medii eclipsis apparentis, loca [seu longitudines] Solis et Lunae, anomalia Lunae, et motus latitudinis, tempore medii eclipsis (\Go{la-A44a}{\textit{a}}).

Item, si tertia parallaxis est secundae aequalis, horas secundae parallaxis, quae tunc ipsae aequatae fiunt, in motus horarios Lunae, Solis, et nodi borealis multiplica; producta adde loco Solis et Lunae, anomaliae Lunae et motui latitudinis, si horas addideras horis coniunctionis; \Ln{10}at eadem producta de iis locis deme, si horas illas dempseras de horis coniunctionis. Motu nodi utere tantum in motu latitudinis, ut amborum loca veraciter cognoscas. Quantitas [minutorum], quae tibi ex parallaxe longitudinis eo tempore proveniet, necessario erit intervallum inter Solem et Lunam. — Manifeste si Luna tempore verae coniunctionis ab ascendente 90° distat, horae verae coniunctionis sunt etiam horae medii eclipsis absque ulla differentia, et \Ln{15}locus coniunctionis est simul locus apparens Lunae locusque Solis.

Postea ascendens tempore medii eclipsis determina; per illud et per locum Lunae cognosce parallaxim lunarem latitudinis ea via quam docuimus. Deinde ex motu latitudinis correcto ad medium eclipsis, per tabulas aut per calculum cognosce latitudinem veram Lunae, plagam Caeli in qua latitudo est, et plagam in qua parallaxis latitudinis evenit. Si latitudo vera Lunae \Ln{20}et parallaxis lunaris latitudinis in eadem plaga sunt, ambas in unum collige; si in duabus diversis plagis, minorem de maiore deme, et plagam residui cognosce. Summa vel differentia est latitudo apparens Lunae tempore medii eclipsis; si 0° 34′ 30″\PrNote{1}{106}{Cod. 0° 36′ 39″, Plato 0° 54′ 30″.} excedit, Sol non deficit; si minor, Sol interdum deficit, interdum non, usque quo ad 0° 30′ 25″\PrNote{2}{106}{Cod. 0° 34′ 36″, Plato 0° 30′ 35″.} perveniat; nam si \Ar{161}latitudo est hoc numero minor, eclipsis procul dubio evenit. Inter 0° 34′ 30″\PrNote{3}{106}{Cod. 0° 36′ 39″, Plato 0° 54′ 53″.} et 0° 30′ 25″\PrNote{4}{106}{Cod. 0° 34′ 36″, Plato 0° 30′ 35″.} \Ln{25}dubitatio exstat, ob id quod ex duabus semidiametris Solis et Lunae in eorum distantia a centro Terrae colligi potest (\Go{la-A44b}{\textit{b}}).

Cum scias Solem deficere vel saltem deficere posse, anomaliam Lunae\PrNote{5}{106}{Plato: « aequatam Lunae portionem » [= anomaliam]; cod. « anomaliam Solis ». Cfr. locum parallelum pag. 111, l. 9, et \textit{Almag.} VI, 10 (ed. Halma, t. I, 438-439); corrigatur ergo in textu Arabico, pag. 161, l. 3, \AR{القمر} pro \AR{الشمس}.} tempore medii eclipsis quaere in columnis numerorum tabulae correctionis\PrNote{6}{106}{Fol. 195,r.; est tertia columna, si duplex numerorum argumenti series pro duabus columnis supputetur, ut haud raro auctor facit. Cfr. praesertim pag. 80, adn. 4.}; minuta in tertia columna respondentia vide quota pars sint ex 60, et partem proportionalem sume ex 2 $\qfrac{1}{3}$\PrNote{7}{106}{Cod. et Plato 2 $\qfrac{1}{4}$; sed in cap. XXX, p. 58, diametrus Solis in apogeo 0° 31′ 20″, in perigeo 0° 33′ 40″ ponitur, differentia igitur 2 $\qfrac{1}{3}$, ut recte pag. 58, l. 34, legimus.} minutis quibus\Ln{30} diametrus Solis inter apogeum et perigeum variat respectu Lunae; eam adde 0° 31′ 20″\PrNote{8}{106}{Cod. 31′ 28″; Plato 3′ 58″.}, quae sunt diametrus Solis in apogeo, et habebis diametrum aequatam Solis. — \textit{Si hoc deprehendere calculo mavis, arcus distantiae zenithalis Lunae et angulos aequa latitudine} \textit{lunari, ut docuimus} [cap. XXXIX]; \textit{ita calculus verior fit} (\Go{la-A44c}{\textit{c}}). Diametro Solis alterutro modo cognita, deprehende diametrum Lunae ut in capite de eclipsibus lunaribus [cap. XLIII] \Ln{35}docuimus; semidiametrum aequatam Solis et semidiametrum aequatam Lunae in unum collige; habebis semisummam duarum diametrorum. Si latitudo Lunae apparens est aequalis huic semisummae, aut ea maior, Sol non deficit; at si latitudo minor est, Sol deficit. Cum Solem procul \Nal{107}dubio occultari scias, latitudinem apparentem Lunae de semisumma diametrorum deme; remanet pars diametri Solis deficiens. Eam in 12\PrNote{1}{107}{Plato hic et semper 15.} multiplica; productum per aequatam diametrum Solis divide; exeunt digiti Solis defecturi, iuxta rationem qua diametrus solaris 12 partes, digitos appellatas, complectitur.

\Ln{5}Postea quadratum latitudinis apparentis Lunae de semisumma duarum diametrorum deme; radix residui indicat minuta adproximata incidentiae, quae per praecessionem\PrNote{2}{107}{\Sic{(3)}I. e. per motum synodicum vel relativum Lunae.} horariam Lunae divide, ut horas incidentiae habeas. Eas deme de horis medii eclipsis, et exibunt horae initii adproximati immersionis; aut horis medii adde, et provenient horae finis adproximatae emersionis. — Deinde motum Solis et Lunae in horis incidentiae, ita cognosce: Horas incidentiae, \Ln{10}ut consuemus, separatim multiplica in motum horarium Solis et motum horarium Lunae; productum Solis deme de loco [seu longitudine] vero Solis tempore medii eclipsis; productum Lunae de loco vero Lunae in medio eclipsis, nec non de anomalia Lunae et de latitudinis motu. Similiter\Ar{162} id adde his locis memoratis tempore medii eclipsís. In motu latitudinis autem id nonnisi cum adductione et subductione motus nodi in horis incidentiae facere debes. Loca deminuta \Ln{15}sunt loca in initio adproximato immersionis; loca aucta loca in fine adproximata emersionis.

Postea latitudinem veram Lunae utroque tempore per motum latitudinis cognosce, atque plagam latitudinis; ascendens etiam, et parallaxim lunarem longitudinis atque latitudinis utroque tempore deprehende, ut veraciter locum apparentem Lunae in longitudine et latitudine cognoscas, eo modo quo operari soles. Quadratum apparentis latitudinis Lunae utroque tempore, \Ln{20}deme de quadrato semisummae duarum diametrorum; radix residui indicat minuta incidentiae utroque tempore. Haec minuta separatim scribe; postea intervallum inter Solem et Lunam, iuxta locum apparentem Lunae [in longitudine] et locum verum Solis, cognosce. Si minuta incidentiae tempore adproximati initii aequalia sunt minutis intervalli eodem tempore, tempus initii adproximati idem est ac tempus initii apparentis; similiter si minuta incidentiae in emersione\Ln{25} adproximata sunt ut minuta intervalli eodem tempore, emersio adproximata est quoque emersio apparens. Sed si minuta alterutro aut utroque tempore diversa sunt, nec tempus apparentis verique initii est ut tempus initii adproximati, nec tempus apparentis emersionis ut emersionis adproximatae.

Id ob variationem parallaxis lunaris longitudinis iis temporibus evenit; quae calculo veraciter\Ln{30} deprehenditur, ut nunc dicemus. Initium adproximatum et adproximatam emersionem, quae iam cognovisti, considera, et loca Lunae in iis per parallaxim Lunae longitudinis correcta, scilicet loca apparentia [in longitudine]; denique parallaxim lunarem longitudinis utroque tempore separatim scribe. Tempus initii adproximati observa; si tunc minuta intervalli inter Solem et Lunam minora sunt quam minuta\PrNote{3}{107}{Plato: « minus 5 minutis ».} incidentiae in initio adproximato, scias Lunam \Ln{35}occultare Solem\PrNote{4}{107}{Perperam codex addit « sextante horae ».} ante tempus initii adproximati. Tunc\PrNote{5}{107}{Cod.: « nam ».} ab horis initii adproximati sextam partem horae deme; postea ascendens cognosce et parallaxim lunarem longitudinis, ut docuimus, inveni; si haec parallaxis superat parallaxim initii adproximati, earum differentiam multiplica in 6, ut fiat hora integra; idque de praecessione Lunae [respectu Solis] deme. Si autem \Ar{163}parallaxis illa minor est parallaxe initii adproximati, differentiam in 6 multiplica, et productum\Ln{40} praecessioni Lunae adde. E subductione vel additione provenit motus aequatus, per quem divide differentiam inter minuta intervalli Solis et Lunae tempore initii adproximati, et minuta incidentiae eodem tempore. Invenies partem horae, quam de horis initii adproximati deme. — \Nal{108}Si minuta inter Solem et Lunam superant minuta incidentiae, Luna nondum pervenit ad locum, quo Solis aliquid tegere potest; sextantem igitur horae adde horis initii adproximati. Postea parallaxim lunarem longitudinis cognosce; si parallaxim initii adproximati excedit, differentiam in 6 multiplica, et productum adde praecessioni Lunae [respectu Solis]\PrNote{1}{108}{I. e. motui synodico Lunae.}; si contra minor \Ln{5}est, differentiam in 6 multiplicatam de praecessione Lunae deme. Ex additione aut subductione exit motus aequatus, per quem divide differentiam inter minuta intervalli Solis et Lunae, et minuta incidentiae. Habebis partem horae, quam adde horis initii adproximati. — Utraque via proveniunt horae initii apparentis [immersionis].

Tempore autem emersionis adproximatae, si minuta inter Solem et Lunam superant minuta\Ln{10} incidentiae, scias Lunam iam transivisse per locum, quo Solem occultat. Ab horis emersionis adproximatae igitur sextantem horae deme; postea parallaxim lunarem longitudinis solito modo cognosce. Quae si est maior parallaxe temporis emersionis adproximatae, differentiam in 6 multiplicatam adde praecessioni Lunae [respectu Solis]; si contra minor est, differentiam in 6 multiplica, et productum de praecessione deme. Provenit motus aequatus, per quem divide differentiam\Ln{15} inter minuta incidentiae tempore emersionis adproximatae, et minuta quae sunt inter Solem et Lunam. Exibit pars horae, quam de horis emersionis adproximatae deme. — Si minuta inter Solem et Lunam sunt minus quam minuta incidentiae, scias Lunam nondum pervenisse ad locum, quo a Sole separatur, et non posse Solem tegere. Tunc sextantem horae adde horis emersionis adproximatae, et per summam deprehende parallaxim Lunae in longitudine.\Ln{20} Si haec parallaxis maior est parallaxe tempore emersionis adproximatae, differentiam in sex multiplicatam deme de praecessione Lunae [respectu Solis]; si contra est minor, differentiam in 6 multiplica, et productum adde praecessioni lunari. Exibit motus aequatus, per quem divide differentiam inter minuta incidentiae et minuta quae sunt inter Solem et Lunam. \Ar{164}Invenies partem horae, quam horis emersionis adproximatae adde. — E subductione vel additione\Ln{25} proveniunt horae emersionis apparentis, verae.

Temporibus apparentibus immersionis et emersionis cognitis, partem horae quam ad tempus initii aequati [immersionis] inveneras multiplica in motum horarium inaequalem Lunae; productum adde loco [seu longitudini] Lunae in initio adproximato, aut ab eo deme, prout tempus initii apparentis sequitur aut praecedit tempus adproximati initii. Similiter quoad motum\Ln{30} latitudinis operare. — Item partem horae ad tempus emersionis repertam multiplica in motum Lunae; productum adde loco Lunae et motui latitudinis tempore emersionis adproximatae, aut ab iis deme, prout tempus emersionis apparentis fuerit post vel ante tempus adproximatae emersionis. — Habebis locum Lunae et motum latitudinis alterutro tempore. Ascendens igitur determina; inde parallaxim lunarem in latitudine, ut docuimus, cognosce; denique latitudinem\Ln{35} Lunae eiusque plagam utroque tempore deprehende, ut ita scias latitudinem apparentem Lunae utroque tempore. Eam serva.

Si digitos eclipsis aequare vis, ut quantitatem apparentem quae e disco solari occultatur scias, — et superficies tota disci 12 digitos complectitur, — diametrum Solis, sive minor sive maior est, semper 12 digitorum sume. Eos in 3° 8′ $\qfrac{1}{2}$ [= \Gr{π}] multiplica, et habebis circumferentiam\Ln{40} disci Solis, nempe 37\textsuperscript{dig.} 42′\PrNote{2}{108}{Cod. 37\textsuperscript{dig.} 22′; Plato 37\textsuperscript{dig} 45′.}. Eius dimidiam partem, scilicet 18\textsuperscript{dig.} 51′\PrNote{3}{108}{Minuta in cod. 11′.}, multiplica in 6, quae semidiametrum Solis perficiunt; superficies igitur disci Solis est 113\textsuperscript{dig.} 6′\PrNote{4}{108}{Plato 93\textsuperscript{dig.} 6′.}. Postea semidiametrum aequatam Lunae in 6 multiplica; productum per semidiametrum aequatam Solis divide; exibunt digiti semidiametri Lunae, quos serva. Eosdem duplica, ut habeas digitos \Nal{109}totius diametri, et duplicatos in 3° 8′ $\qfrac{1}{2}$ multiplica. Proveniet circumferentia disci Lunae. Postea digitis semidiametri lunaris adde sex digitos qui sunt semidiametrus Solis; de summa deme digitos eclipsis, et remanebit distantia duorum centrorum ab altero.

Digitos eclipsis de 12 deme; residuum in digitos eclipsis multiplica; productum per distantiam\Ln{5} duorum centrorum duplicatam divide; habebis sagittam disci lunaris. Eam de digitis eclipsis deme; remanet sagitta disci Solis. Hanc de duodecim digitis deme; residuum multiplica \Ar{165}in sagittam disci Solis; radix producti est dimidius sinus communis. — Si digiti eclipsis sunt minus quam 6, eos de 6 deme; si magis, ab iis 6 detrahe; quod e prima subductione remanet adde sagittae disci lunaris; quod contra ex altera provenit deme de sagitta disci Lunae. Quod \Ln{10}alterutra via reperis, multiplica in dimidium sinum communem; habebis superficiem trianguli Solis. Postea dimidium sinum communem in 10\PrNote{1}{109}{Cod. 6.} multiplica, ut fiat proportionalis ad semidiametrum\PrNote{2}{109}{Nam R = 60\textsuperscript{\textit{p}} = 6\textsuperscript{dig.}.}. Quod ita invenis, per tabulam sinuum in arcum converte; arcum in quadrantem circumferentiae disci solaris, scilicet in 9\textsuperscript{dig.} 25′ 30″\PrNote{3}{109}{Cod. 29. 26. 34; Plato: « 8 graduum, 54 minutorum, ac 30 secundarum ».}, multiplica; productum per 90 divide; quod exit est arcus Solis. Eum in 6 digitos multiplica, et habebis superficiem arcus Solis. — \Ln{15}Sagittam disci lunaris, quae tibi provenerat post additam vel demptam differentiam inter digitos eclipsis et sex, deme de centrorum distantia antea reperta; residuum multiplica in dimidium sinum communem, et superficiem trianguli Lunae habebis. Postea dimidium sinum communem in 6 multiplica; productum per digitos semidiametri Lunae divide, et quotientem in 10\textsuperscript{\textit{p}} multiplica; quod exibit converte in arcum. Arcum in quadrantem circumferentiae disci lunaris \Ln{20}multiplica et per 90 divide; provenit arcus Lunae, qui, in digitos semidiametri lunaris multiplicatus, superficiem arcus Lunae efficiet. Eam adde superficiei arcus Solis; de summa deme superficies trianguli Solis et trianguli Lunae in unum collectas; remanet superficies partis disci solaris quae occultatur. Eam in 12 multiplica, et per 113\textsuperscript{dig.} 6′\PrNote{4}{109}{Plato 93. 6.}, quae vidimus esse superficiem disci solaris, divide; exibit superficies partis disci occultatae, iuxta rationem qua tota \Ln{25}disci superficies 12 digitos complectitur.

Si horizontis loca in quibus obscuratio eclipsis et emersio fiunt scire vis, cum centrum apparens Lunae quocumque eclipsis tempore in ecliptica sit, scias initium immersionis esse a parte gradus eclipticae tunc occidentis, finem vero emersionis a parte gradus tunc ascendentis; medium denique eclipsis a neutra parte, cum umbra totum Solis discum [aequabiliter] circumdet.\Ln{30} — Si centrum apparens Lunae in ecliptica non est, latitudinem apparentem Lunae cognosce in apparenti initio et apparenti emersione. Ambas in 60 multiplica, et per semisummam \Ar{166}diametrorum divide; exibunt gradus, quos, per tabulam sinuum, in arcus converte. Arcus erunt quantitas inclinationis obscuritatis aut emersionis suo tempore. Inclinationem obscuritatis in initio immersionis numera a termino azimuth gradus tunc occidentis in partem latitudinis apparentis\Ln{35} Lunae; in fine emersionis, a termino azimuth gradus tunc ascendentis ad plagam latitudinis apparentis Lunae tempore emersionis. In medio eclipsis obscuratio incidit ad angulos rectos in eclipticam, et eius azimuth terminatur arcu qui per polos eclipticae, centrum Lunae et horizontem\PrNote{5}{109}{De hoc loquendi modo cfr. quae pag. 77, adn. 1, scripsi; reperitur quoque in pag. 12, l. 12-13; pag. 90, l. 29; pag. 100, l. 34.} transit, iuxta declinationem Solis et Lunae. — Si partem [horizontis] a qua obscuratio in medio eclipsis est scire cupis, angulum longitudinis in eo, sicut de parallaxi \Ln{40}lunari loquentes [cap. XXXIX] docuimus, cognosce; eum a termino azimuth ascendentis aut occidentis tempore mediae eclipsis, prout locus eclipsis in alterutro horizonte est, ad partem \Nal{110}latitudinis Lunae numera; ad gradum horizontis ad quem ita pervenies, obscuritas tendet. Scilicet, exstante Sole ab occidente, numerare incipies ab azimuth gradus occidentis; exstante vero Sole in parte orientali, ab azimuth gradus ascendentis inchoabis.

Si per tabulas, modo veritati propinquo, eclipses Solis cognoscere vis, cum Solem deficere \Ln{5}scias aut saltem deficere posse, quantum in tua urbe horae aequinoctiales verae coniunctionis a tempore meridiano distent hoc modo deprehende. Horas coniunctionis in horas tui loci converte; eas de 24 horis deme, si coniunctio est antemeridiana, aut eas serva, si coniunctio post meridiem evenit usque ad occasum Solis. Habebis distantiam horarum coniunctionis a linea meridiana. Per eam in tabulis parallaxium Lunae in climatibus\PrNote{1}{110}{Fol. 198,v. et seqq.} cognosce parallaxim lunarem \Ln{10}longitudinis, ut postea scias parallaxim correctam ad gradum in quo Luna reperitur per quartam\PrNote{2}{110}{Ita cod. et Plato, sed addendum « et quintam » ut ex regulis cap. XXXIX, pag. 83 patet.} columnam tabulae correctionis\PrNote{3}{110}{Fol. 195,r. — Quae usque ad pag. 111, l. 6, sequuntur sunt iam uberius in pag. 104, l. 21—p. 106, l. 22 exposita. Sed auctor nunc vult tabularum usum explicare.}. Parallaxim correctam divide per motum horarium Lunae; exibunt horae primae parallaxis, quas ab horis verae coniunctionis deme vel iis adde, prout Luna minus vel magis quam 90° ab ascendente distat. — Earum distantiam a meridie iterum sume; per eam deprehende parallaxim Lunae in longitudine, correctam quarta\PrNote{4}{110}{Adde, ut supra dixi, « et quinta ».} columna\Ar{167}\Ln{15} tabulae correctionis; haec erit secunda parallaxis, quam per praecessionem Lunae [respectu Solis] divide, ut horas secundae parallaxis habeas. Eas ab horis verae coniunctionis deme, aut iis adde, prout distantia coniunctionis scilicet gradus Lunae ab ascendente minor aut maior quam 90° est. — Earum distantiam a meridie tertia vice sume; per eam cognosce parallaxim correctam gradus Lunae in longitudine; quae si ut secunda parallaxis est, horae \Ln{20}verae coniunctionis, post additas vel demptas horas secundae parallaxis, sunt horae medii eclipsis. — At si tertia parallaxis secundam superat, earum differentiam observa. Postea sextantem horae adde horis distantiae coniunctionis a meridie, quas per secundam parallaxim inveneras; hac summa cognita, inveni, ut soles, parallaxim longitudinis correctam gradus Lunae. Quantitatem qua haec superat secundam parallaxim, multiplica in sex, et productum de praecessione \Ln{25}horaria Lunae [respectu Solis]\PrNote{5}{110}{I. e. de motu synodico (vel relativo) horario Lunae.} deme; remanet motus aequatus, per quem divide \textit{differentiam inter tertiam et secundam parallaxim, quam te servare iussi}\PrNote{6}{110}{Vide quae de locis parallelis pag. 105, l. 24 et 34, disseritur in adnot. \textbf{\textit{a}}.}. Exibit pars horae; eam adde horis secundae parallaxis, et habebis horas praecisas\PrNote{7}{110}{Vel aequatas, ut in loco parallelo pag. 105, l. 37 sqq., legitur.}. — Denique si tertia parallaxis est secunda minor, earum differentiam in 6 multiplicatam adde praecessioni Lunae; habebis motum aequatum, per quem divide differentiam duarum parallaxium. Exibit pars horae, quam \Ln{30}ab horis secundae parallaxis deme, ut horas praecisas habeas.

Horas praecisas parallaxis separatim multiplica in motum inaequalem Lunae et motum inaequalem Solis in ea hora; ambo producta serva. Si tunc Luna ab ascendente minus quam 90° distat, horas praecisas secundae parallaxis deme de horis verae coniunctionis, motum Solis eo [temporis] spatio de loco coniunctionis, denique motum Lunae de loco coniunctionis, de \Ln{35}anomalia Lunae et de motu latitudinis; at de motu latitudinis eum cum motu nodi [borealis] in horis secundae parallaxis detrahe. Si contra Luna ab ascendente magis quam 90° distat, additionem pro subductione adhibe. — Habebis horas medii eclipsis, locum Solis, locum Lunae, anomaliam Lunae et motum latitudinis, omnia correcta ad medium eclipsis.

\Nal{111}Per motum latitudinis in medio eclipsis cognosce latitudinem Lunae. Distantiam horarum medii eclipsis a meridie sume; ex qua, ut docuimus, parallaxim lunarem latitudinis cognosces, \Ar{168}postquam eam per quartam\PrNote{1}{111}{Addendum « et quintam »; cfr. pag. 110.} columnam tabulae correctionis correxeris; denique huius parallaxis plagam inveni. Si latitudo Lunae et parallaxis latitudinis in eadem plaga sunt, eas in \Ln{5}unum collige; si in duabus diversis plagis, minorem de maiore deme, et residui plagam quaere. Ex additione aut subductione provenit latitudo apparens Lunae in medio eclipsis. Eam in columna latitudinis Lunae in duabus eclipsium solarium tabellis quaere; si eam tantum invenis in tabella minimae distantiae, quod ei respondet e digitis [diametri] et ex minutis incidentiae sume. Postea anomaliam Lunae in tabula correctionis quaere, et minuta ei in tertia columna\PrNote{2}{111}{Numerorum columna pro duabus supputatur.} \Ln{10}respondentia vide quota pars ex 60 sint; partem proportionalem sume ex illis digitis et ex illis minutis incidentiae; habebis digitos occultatos diametri solaris, et minuta incidentiae ab initio [immersionis] ad centrum eclipsis. — Si autem in utraque tabella latitudinem Lunae invenis, in ambabus accipe digitos [diametri solaris] et minuta incidentiae; differentiam inter duas tabellas inveni, et ex digitis atque ex minutis [differentiae] sume partem proportionalem ad \Ln{15}partem quae ex 60 sunt minuta, in tertia columna tabulae correctionis respondentia anomaliae Lunae. Quod ex digitis provenit adde digitis in prima tabella maximae distantiae repertis; quod ex minutis incidentiae provenit, similiter adde minutis antea in tabella maximae distantiae repertis; habebis digitos eclipsis et minuta incidentiae. — Notum autem est Solem non deficere, si in neutra tabella latitudo Lunae reperiatur. — Postea minuta incidentiae divide \Ln{20}per praecessionem Lunae [respectu Solis]; exibunt horae incidentiae. Eas ab horis medii eclipsis deme, et habebis horas initii [immersionis] adproximati; aut horis medii eclipsis adde, et horas emersionis adproximatae invenies.

Si quae in priore capitis parte descripsi nunc imitari vis ad tempus apparens immersionis aut emersionis sciendum, idque adproximate cognoscere vis, horas distantiae uniuscuiusque\Ln{25} istorum trium temporum a meridie, quaere in tabulis parallaxium climatis; parallaxes longitudinis iis respondentes in signo zodiaci in quo Luna est, et in signo sequenti sume, ut docuimus, ut parallaxim gradus Lunae in longitudine cognoscas, absque eo quod ipsam \Ar{169}quarta\PrNote{3}{111}{Addendum « et quinta »; cfr. adn. 1.} columna tabulae correctionis corrigas. Ita erit calculus facilior. Differentiam inter parallaxim temporis medii et parallaxim uniuscuiusque duorum reliquorum temporum cognosce; \Ln{30}eam per praecessionem Lunae [respectu Solis] divide; exibit pars horae. Horas incidentiae superius inventas scribe duobus locis; altero loco adde unum e duobus quotientibus parallaxium, altero adde alterum quotientem. Postea summam maiorem ab horis medii eclipsis deme, et minorem horis medii adde, si eclipsis respectu medii Caeli in occidentalem partem declinat inter ascendens et gradum occidentem, scilicet si medium eclipsis magis quam 90° ab \Ln{35}ascendente distat. At si eclipsis medium in orientem versus est, scilicet ab ascendente minus quam 90° abest, summam minorem deme de horis medii eclipsis, et maiorem horis illis adde. Nam duorum temporum quod longius est semper prope medium locum sphaerae incidit, qui est medius locus inter gradum ascendentem et gradum occidentem; ita ut tempus declinans versus medium sphaerae locum altero longius sit. E subductione proveniunt horae initii immersionis;\Ln{40} ex additione, horae finis emersionis.

Si digitos eclipsis tabula aequare vis, digitos inventos quaere in columna numerorum in tabula quantitatum eclipsium\PrNote{4}{111}{Fol. 195,r.}, et quod ei respondet in secunda columna, quantitatibus disci \Nal{112}solaris assignata, est quantitas apparens eclipsis. — Item si regiones obscurationis in circulo eclipsis scire vis, digitos eclipsis nondum aequatos in tabula inclinationum obscurationis\PrNote{1}{112}{In eodem fol. 195,r.} quaere; numeri respondentes in secunda columna, initio immersionis Solis et fini emersionis assignata, sunt gradus inclinationis. Postea azimuth ascendentis et azimuth gradus occidentis \Ln{5}tempore immersionis et emersionis deprehende ex circulis climatum\PrNote{2}{112}{Fol. 196,v. Eorum usum explicat p. 196–7.}, ut in capite de eclipsibus Lunae docuimus; gradus inclinationis numera a termino azimuth ascendentis in fine emersionis et a termino azimuth gradus occidentis in initio immersionis, semper versus partem latitudinis Lunae procedens; loca circuli horizontis ad quae pervenies, erunt azimuth [seu directio] obscurationis et azimuth emersionis.

\Ar{170}\Ln{10}Si imaginem eclipsis Solis, ut antea eclipsis Lunae, effingere vis, ex linea divisa\PrNote{3}{112}{Cfr. cap. XLIII, pag. 102.} quantitatem semisummae duarum diametrorum sume, et hoc radio circulum describe, quem in quatuor quadrantes divides duabus lineis se in centro ad angulos rectos mutuo secantibus. Ex eadem linea quantitatem semidiametri solaris accipe, qua secundum circulum, primo concentricum, sed eo necessarie minorem, describe; et in extremis lineis circuli maioris quatuor \Ln{15}horizontis cardines nota. Postea ex eadem linea divisa etiam quantitatem latitudinis apparentis Lunae in initio immersionis circino sume; deinde alteram circini extremitatem in centro communi duorum circulorum ponens, alteram versus partem latitudinis apparentis Lunae verte; ubi haec in lineam incidet, pone signum initii immersionis. Similiter fac cum quantitatibus latitudinis Lunae in medio eclipsis et in fine emersionis; tria signa ita notaveris. A latitudinis \Ln{20}puncto in initio immersionis lineam diametro parallelam in occidentem versus duc, et a puncto latitudinis in fine emersionis alteram lineam diametro parallelam versus orientem; loca extrema linearum in circumferentia maiore nota. Deinde ex linea divisa etiam quantitatem semidiametri Lunae sume, qua circulum circa punctum latitudinis lunaris in medio eclipsis describe; pars disci Solis in hunc \Ln{25}circulum incidens est pars Solis occultata. Alium circulum etiam circa punctum in occidentali circumferentia signatum describe; discum Solis \Ln{30}tanget eritque circulus initii immersionis. Similiter circa punctum orientale circumferentiae tertium circulum describe, qui erit circulus finis \Ln{35}emersionis.
\LFig{\begin{tikzpicture}[x=0.9851pt,y=-0.9851pt,line cap=butt,every node/.style={font=\fontsize{11.5}{11.5}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (285.00,275.00);
\draw[line width=1.03pt] (132.61,146.27) circle[radius=107.07];  % the circle ABCD of the half sum of the two diameters, centre E
\draw[line width=1.00pt] (132.50,146.42) circle[radius=65.40];  % the disc of the Sun FKRL, centre E
\draw[line width=0.94pt] (132.74,199.84) circle[radius=41.89];  % the disc of the Moon at the middle of the eclipse, centre G
\draw[line width=0.95pt] (237.84,165.32) circle[radius=42.13];  % the disc of the Moon at the end of the emersion, centre Q
\draw[line width=0.96pt] (56.01,221.38) circle[radius=41.53];  % the disc of the Moon at the beginning of the immersion, centre S
\draw[line width=0.89pt] (25.55,147.03) -- (239.67,145.83);  % the diameter CA (east to west)
\draw[line width=0.71pt] (131.96,39.20) -- (132.70,253.33);  % the diameter BD (south to north)
\draw[line width=0.77pt] (132.33,145.90) -- (237.74,165.56);  % the line EHQ
\draw[line width=0.71pt] (132.39,165.95) -- (237.63,165.76);  % the line PQ
\draw[line width=0.89pt] (54.76,221.51) -- (132.58,220.52);  % the line SM
\draw[line width=0.94pt] (132.33,146.23) -- (55.79,221.75);  % the line ENS
\draw[line width=0.10pt] (131.96,200.14) circle[radius=0.01];
\fill (131.96,200.14) circle[radius=1.25];
\node at (132.71,22.78) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{34.93pt}{4.37pt}{MERIDIES}};
\node at (130.27,269.11) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{66.32pt}{5.14pt}{SEPTENTRIONES}};
\node[rotate=-90] at (13.20,146.77) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{27.66pt}{4.85pt}{ORIENS}};
\node[rotate=90] at (253.86,148.33) {\normalfont\fontsize{8.5}{8.5}\sffamily\bfseries\selectfont \resizebox{38.90pt}{5.08pt}{OCCIDENS}};
\node at (131.68,32.84) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{7.54pt}{8.04pt}{B}};
\node at (136.32,75.12) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{5.99pt}{7.21pt}{F}};
\node at (137.15,139.76) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.65pt}{7.57pt}{E}};
\node at (20.80,147.34) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.11pt}{8.16pt}{C}};
\node at (243.93,145.46) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.53pt}{7.92pt}{A}};
\node at (202.03,153.20) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{8.01pt}{6.86pt}{H}};
\node at (242.83,165.86) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.29pt}{7.54pt}{Q}};
\node at (136.34,171.34) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.14pt}{7.45pt}{P}};
\node at (86.28,183.66) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{7.14pt}{7.33pt}{N}};
\node at (95.87,193.78) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{7.78pt}{7.45pt}{K}};
\node at (137.88,198.16) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.02pt}{8.27pt}{G}};
\node at (136.31,207.02) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.10pt}{6.97pt}{R}};
\node at (179.43,198.30) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.59pt}{7.33pt}{L}};
\node at (50.37,226.12) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.54pt}{8.51pt}{S}};
\node at (138.32,220.52) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{8.43pt}{7.57pt}{M}};
\node at (131.89,259.88) {\normalfont\fontsize{11.5}{11.5}\bfseries\itshape\selectfont \resizebox{6.82pt}{7.33pt}{D}};
\end{tikzpicture}}

Circa centrum E sit ABCD circulus semisummae duarum diametrorum; sint A punctum occidentis, B meridiei, \Ln{40}C orientis, D septentrionum. Diametros AC, BD ducamus et circa centrum E circulum Solis FKRL. Latitudo apparens\Nal{113} Lunae sit borealis; punctum P\PrNote{1}{113}{Cod. M.} latitudinem in initio immersionis designet, G latitudinem in medio eclipsis, M\PrNote{2}{113}{Cod. P.} latitudinem in emersionis fine. Lineas MS, PQ parallelas diametro ducamus; describamus circa Q discum Lunae in initio immersionis, qui in H discum Solis tangat; item circa S circulum finis emersionis, in N tangentem discum Solis; denique circa G \Ln{5}discum medii eclipsis, in quem portio KRL disci Solis incidet. Lineas EQ, ES ducamus, quae erunt directiones obscurationis et emersionis. Patet eclipsim a puncto H, quod est in directione \Ar{171}arcus horizontis AQ, incipere, et emersionem in N, quod est in linea azimuth SC, desinere. Ut notum est, A directio gradus occidentis in horizonte, C directio gradus ascendentis sunt. Item directio medii eclipsis erit ad angulos rectos in puncto in quo linea ED horizontem secat, \Ln{10}prout a medio sphaerae recedit et ad horizontem appropinquat, quemadmodum de Luna\PrNote{3}{113}{Cod. et Plato: « de Luna et Sole ».} explicavimus. Haec sufficiunt; haec, volente Deo, explicare volebamus.
\UnitHead{Caput XLV}{45}{De cognoscendis locis eclipticae in quibus planetae sunt, ad aeram Arabum et aeram Romanorum.}{}{Caput XLV. De cognoscendis locis eclipticae in quibus planetae sunt, ad aeram Arabum et aeram Romanorum.}

Dicit [auctor]: Si locum [i. e. longitudinem] cuiusvis planetarum scire cupis, eadem via, \Ln{20}quam ad inveniendum motum medium Solis [cap. XXXIII] docui, motum medium [scilicet longitudinem mediam] planetae die data et hora data, secundum horas urbis ar–Raqqah, per quamlibet aeram cognosce; item motum medium Solis eo tempore deprehende. Si Saturnum, vel Iovem, vel Martem delegisti, eius motum medium de motu medio Solis deme; remanet anomalia planetae. Si autem Venerem vel Mercurium delegisti, quod in tabulis invenis ipsum \Ar{172}\Ln{25}est anomalia planetae; pro utriusque motu medio motus medius Solis adhibetur, hic enim id est quo utriusque planetae locus progreditur.

Motu medio et anomalia planetae cognitis, apogeum de motu medio deme; remanet centrum, quod in binis columnis numerorum in tabulis aequationis planetae\PrNote{4}{113}{Fol. 208,v.-223,r.} quaere; quod ei respondet in tertia columna aequationi anomaliae et centri assignata, scribe sub anomalia et sub \Ln{30}centro. Si centrum minus est 180 gradibus, aequationem de centro deme et anomaliae adde; si maius quam 180°, aequationem adde centro et deme de anomalia. Exeunt centrum aequatum et anomalia aequata. Centrum aequatum in binis numerorum columnis quaere; minuta differentiae duarum longinquitatum, ei in quarta columna respondentia, sume, et vide utrum crescant aut decrescant. Id sive ex inscriptione in capite columnae posita, sive ex numerorum \Ln{35}successione deprehenditur; excepto tamen Mercurio, cuius incrementum et decrementum ex inscriptione tantum cognosci possunt, nam ille ob velocem suum in epicyclo cursum bis in signorum ambitu ad perigeum pervenit\PrNote{5}{113}{\textit{Almag.} IX, 8 (Halma, t. II, p. 172–176).}. — Si haec minuta decrescunt, anomaliam aequatam planetae in binis numerorum columnis in tabula aequationis planetae quaere; quod ei respondet in quinta columna, maximae distantiae assignata, et in sexta mediae longinquitatis, \Ln{40}sume. Si contra minuta crescunt, accipe quod respondet anomaliae aequatae in sexta columna et in septima, minimae distantiae assignata. Quod e quinta columna provenit multiplica in minuta in quarta inventa; productum per 60 divide; quotientem de eo quod e sexta columna sumpseras \Nal{114}deme. Quod autem in septima columna invenisti multiplica in minuta quartae et per 60 divide; quotientem adde numeris sextae. Quod fiant numeri sextae columnae post subductionem aut additionem, deme de centro ad tertiam columnam aequato, si anomalia aequata 180° superat, aut centro illi adde, si anomalia aequata est minor 180 gradibus. Invenies planetae locum ab \Ln{5}apogeo; ei adde apogeum planetae, quod de motu medio in initio calculi dempseras, et habebis correctionem planetae. Correctionem ab initio Arietis proiice, singulis signis 30° tribuens; quo pervenies erit locus [i. e. longitudo vera] planetae in ecliptica. — Si cum centro vel cum anomalia minuta sunt, partem proportionalem sume ex differentia aequationis, ut in anteriore parte libri ob aequationem Solis et Lunae docuimus.

\Ln{10}Maximae distantiae\PrNote{1}{114}{Quae sequuntur Plato haud bene ponit in fine capitis XLVII.} planetarum in epicyclo\PrNote{2}{114}{Ita cod. et Plato; sed procul dubio vult apogea planetarum in excentrico. Apogeum planetae in epicyclo contingit quotiescumque anomalia nulla fit; idque potest quovis eclipticae loco evenire. Interpretandum ergo maxima distantia apogei in epicyclo, i. e. longitudo illius apogei epicycli quod habetur cum epicycli centrum teneat apogeum excentrici.}, anno 1191 Alexandri Dhū ’l–qarnayn \Ar{173}[i. e. Bicornis] filii Philippi\PrNote{3}{114}{Incipit, iuxta auctoris morem, die I Sept. 879 p. Chr. n. — Plato 1161.}, hae erant: Saturni 244° 28′, Iovis 164° 28′, Martis 126° 18′, Veneris 82° 14′, Solis ut Veneris, Mercurii 201° 28′\PrNote{4}{114}{Eadem in tabulis aequationum planetarum; sed minuta Martis correxi (58 \AR{نح} pro 18 \AR{يح} textus). Plato habet: {♄} 114° 58′, {♃} 164° 58′, {♂} 156° 18′, {♀} 85° 14′, {☿} 501° 58′. — Cfr. adnot. \textbf{\textit{d}} ad cap. XXXI.}. Ea accurate deprehendimus et scripsimus in initio tabularum aequationis singuli planetae. Horum apogeorum [longitudines] motu sphaerae stellarum fixarum moventur, scilicet uno gradu in 66 annis solaribus, aut in 68 annis\Ln{15} lunaribus. Quantitatem motus igitur ab anno illo ad annum datum sume, eamque iis apogeis adde, si annus datus post 1191 est, aut de iis deme, si ante 1191 exstat.
\UnitHead{Caput XLVI}{46}{\Ln{20}De planetarum regressibus.}{}{Caput XLVI. De planetarum regressibus.}

Dicit [auctor]: Si regressus et praegressiones planetae scire vis, centrum aequatum ad \Ln{25}tertiam columnam quaere in binis columnis numerorum, qui in tabulis regressuum\PrNote{5}{114}{Fol. 223,v. et seq.} cum intervallo sex unitatum descripti sunt; ambas stationes in columnis tui planetae respondentes sume. Si aequata anomalia planetae est minor secunda statione et maior prima, planeta retrogradus est; si contra maior secunda statione et minor prima, directus. — Cum retrogradus sit, et quot tempus iam regrediatur scire velis, primam stationem deme de anomalia aequata, \Ln{30}et residuum per motum diurnum anomaliae planetae divide, qui est Saturno 0° 57′, Iovi 0° 54′, Marti 0° 28′, Veneri 0° 37′\PrNote{6}{114}{Cod. 0° 36′, sed cfr. tabulam fol. 207,v. — Iidem numeri in \textit{Almag.} IX, 3 (ed. Halma, t. II, p. 123).}, Mercurio 3° 6′. Exibunt dies quos iam regreditur. — Si quousque dierum directus remaneat scire vis, anomaliam aequatam deme de secunda statione, et residuo ut supra diximus utere. — Similiter si directus est, et quo tempore regredi incipiat scire vis, anomaliam aequatam de prima statione deme, et residuo, ut diximus, utere.
\UnitHead{Caput XLVII}{47}{\Nal{115}\Ar{174}\Ln{5}De latitudine quinque planetarum.}{}{Caput XLVII. De latitudine quinque planetarum.}

Dicit [auctor]: Si latitudines quinque planetarum, et plagas Caeli in quibus latitudines sunt, cognoscere vis, si Saturnum aut Iovem aut Martem consideras, eorum centra, ad tertiam columnam aequata\PrNote{1}{115}{Cfr. cap. XLV, p. 113.}, sume, sed cum additione 50°\PrNote{2}{115}{Plato 20.} in Saturno, cum subductione 20° in \Ln{10}Iove, absque additione aut subductione in Marte. Haec centra in binis columnis numerorum quaere, qui cum intervallo sex unitatum in tabulis latitudinum planetarum descripti sunt; minuta portionum, quae omnibus planetis sunt communia, respondentia in ultima, scilicet nona columna\PrNote{3}{115}{Ita cod. et Plato, ut bis quoque infra. Fortasse auctor eam posuerat in tabula trium planetarum superiorum (f. 224,v.), ubi nona esset; sed nunc legitur in f. 225,r., et septima est.}, scribe. Si numerus quem quaesivisti in superiorem tabulae medietatem, scilicet a 0° ad 90° vel a 270° ad 360°\PrNote{4}{115}{Plato 40° pro 90°, et 370° pro 270°.}, incidebat, anomaliam aequatam planetae in numerorum \Ln{15}columnis eiusdem tabulae quaere; et ex eo quod in columna latitudinis borealis, \textit{afīǵiyūn} [\Gr{ἀπόγειον}] septentrionum appellata, respondet sume partem proportionalem ad partem quae ex 60 sunt minuta portionum. Si contra in medietatem inferiorem, scilicet a 90° ad 180° et a 180° ad 360°, incidebat, ex eo quod respondet anomaliae aequatae in columna latitudinis australis, \textit{ferīǵiyūn} [\Gr{περίγειον}] Austri appellata (\Go{la-A47a}{\textit{a}}), sume partem proportionalem ad partem quae ex 60\PrNote{5}{115}{Plato 80.} \Ln{20}sunt minuta portionum. Quod invenies erit latitudo planetae in ea Caeli plaga in qua eum reperisti.

Si autem Venerem aut Mercurium consideras, eorum anomaliam aequatam in iisdem tabulis quaere; quod in columna inclinationis\PrNote{6}{115}{Ptolemaei \Gr{ἔγκλισις}.} et in columna obliquitatis\PrNote{7}{115}{Ptolemaei \Gr{λόξωσις}.} respondet separatim scribe. Si Venerem consideras, hoc ut invenisti serva. Si Mercurium studes, de sola obliquitate\Ln{25} ipsius decimam partem deme, aut soli obliquitati ipsius decimam partem adde, prout centrum Mercurii ad tertiam columnam aequatum incidit in superiorem aut in inferiorem medietatem memoratam tabulae; quod post additionem aut subductionem provenit est obliquitas \Ar{175}Mercurii aequata. Ea pro prius inventa utere. — Postea centro Veneris ad tertiam columnam aequato adde 90°\PrNote{8}{115}{Plato 60°.}; centro Mercurii 270°; quod exibit, detracta circumferentia [i. e. 360°] \Ln{30}si 360° superat, quaere in eadem tabula, et minuta respondentia in nona\PrNote{9}{115}{Cfr. quae in adn. 3 dixi.} columna, qua portiones latitudinis omnibus planetis communes continentur, vide quae pars sint ex 60; partem proportionalem sume ex inclinatione reperta, et habebis primam latitudinem. Si numerus centri aequati et aucti, quo minuta nonae columnae sumpsisti, et anomalia aequata in eandem [tabulae] medietatem incidunt, latitudo illa est australis; si in duas diversas medietates latitudo\Ln{35} illa est borealis.

Postea centrum ad tertiam\PrNote{10}{115}{Cod. « sextam ».} columnam aequatum, in Venere ut est, in Mercurio cum additione 180° sume; quod erit, post circumferentiam [i. e. 360°] detractam si 360° superat, in eadem tabula etiam quaere, et duobus locis scribe minuta portionum in nona columna \Nal{116}respondentia. Quota pars ex 60 alter locus sit vide, et partem proportionalem ex obliquitate sume; habebis secundam latitudinem. Si numerus, ad quem minuta reperisti, in superiorem [tabulae] medietatem incidit, et anomalia aequata minor 180 gradibus est; secunda latitudo est borealis\PrNote{1}{116}{Cod. « australis »; cfr. \textit{Almag.} XIII, 6 (ed. Halma, t. II, p. 415-416).}; si anomalia 180° superat, latitudo est australis\PrNote{2}{116}{Cod. « borealis ».}. Si autem numerus in inferiorem\Ln{5} medietatem incidit, et anomalia aequata minor 180° est, latitudinem australem\PrNote{3}{116}{Cod. « borealem ».} habes; si vero anomalia superat 180°, latitudo secunda est borealis\PrNote{4}{116}{Cod. « australis ».}. — Postea ex minutis altero loco scriptis, si Venerem consideras, ipsorum sextam partem sume, quae semper erit borealis; si Mercurium consideras, $\qfrac{1}{2}$ + $\qfrac{1}{4}$ [= $\qfrac{3}{4}$] accipe, quae semper erit australis. Has tres latitudines, si in eadem plaga sunt, in unum collige; si in duabus diversis plagis, minorem \Ln{10}de maiore deme, et plagam residui cognosce, ipsum enim est latitudo planetae\PrNote{5}{116}{Omnia haec praecepta de tabularum usu sunt in \textit{Almag.} XIII, 6 (ed. Halma, t. II, p. 414-416).}.

Scias autem Ptolemaeum\PrNote{6}{116}{Latitudines trium planetarum superiorum vide in tabula \textit{Almag.} XIII, 5 (ed. Halma, t. I, p. 412--413).} maximam latitudinem Saturni in septentriones versus 3° 2′\PrNote{7}{116}{Cod. 8° 2′.} et in meridiem 3° 5′\PrNote{8}{116}{Cod. 33° 5′. In tabula f. 224,v., 3° 5′ ut in \textit{Almag.} Latino (ex Arabico) a Liechtenstein edito Venetiis 1515; ed. Halma 3° 4′ habet (in versione Gallica perperam 2° 4′). In \textit{Canone} \Name{Theonis}, ed. Halma, t. I, p. 59 et III, 2 legitur 3° 6′.} invenisse; Iovis in septentriones versus 2° 4′\PrNote{9}{116}{Plato 2° 8′.} et in meridiem 2° 8′; Martis in septentriones 4° 21′\PrNote{10}{116}{Cod. 6°, Plato 4°.} et in meridiem 7° 7′\PrNote{11}{116}{Cod. et Plato 6°.}; Veneris ab utraque parte 8° 56′\PrNote{12}{116}{Cod. sine punctis; Plato 8° 26′; \Name{Theon}, t. I, p. 59, ut recepi.}; Mercurii ab utraque parte 4° 18′\PrNote{13}{116}{Cod. sine punctis ergo incertum utrum \AR{يج} 13′ an \AR{يح} 18′; Plato et \Name{Theon} l. l., ut recepi.}.

\Ln{15}Utrum planeta in plaga sua ascendat an descendat si cognoscere vis, eius latitudinem post \Ar{176}decem dies corrige. Si latitudo est borealis, eamque crescere vides, planeta est ascendens; si latitudinem decrescere invenis, planeta est descendens. Si latitudo est australis et crescens, planeta descendit; si decrescens, planeta ascendit. Si in plaga boreali exstat, eumque ad meridiem tendere invenis, cognosces eum in descensu septentrionum esse; si contra in plaga australi \Ln{20}est, et ad septentriones tendit, scias eum in ascensu Austri esse\PrNote{14}{116}{Similia in \textit{Canone} \Name{Theonis}, t. I, pag. 58 (\Gr{βοῤῥᾶν ἀνιέναι} et \Gr{βοῤῥᾶν καταβαίνειν}; \Gr{νότον κατιέναι} et \Gr{νότον ἀνιέναι}). Cfr. \Name{Oloug Beg}, p. 155 vers.}.

In Saturno, Iove et Marte hoc aliter etiam cognoscitur. Si eorum latitudo est borealis, et anomalia minor 180 gradibns, sunt ascendentes; si anomalia 180° superat, descendentes. In latitudine australi, si anomalia est 180 gradibus minor, descendunt; si anomalia 180° excedit, ascendunt. — In Venere et Mercurio, ob eorum velocem circa (\Go{la-A47b}{\textit{b}}) Solem cursum, quamquam \Ln{25}eorum latitudo maior est cum Soli coniunguntur\PrNote{15}{116}{Intelligendum « inferius coniunguntur »; maximae Veneris et Mercurii latitudines in coniunctionibus inferioribus, scilicet sub Sole, contingunt (\Name{Schiaparelli}).}, difficile est eorum statum deprehendere nisi via quam supra indicavimus\PrNote{16}{116}{Hic ponit Plato quae de apogeis planetarum recte codex habet in fine cap. XLV.}.
\UnitHead{Caput XLVIII}{48}{\Nal{117}\Ln{5}De ortu et occasu, scilicet de apparitione et occultatione quinque planetarum.}{}{Caput XLVIII. De ortu et occasu, scilicet de apparitione et occultatione quinque planetarum.}

Dicit [auctor]: Si planetarum ortum et occasum, scilicet apparitionem et occultationem scire cupis, in Saturno, Iove et Marte anomaliam [aequatam] observa; nam si a 0° ad 180° \Ln{10}est, ortum matutinum habent; si a 180° ad 360°, occasum vespertinum. Venus et Mercurius autem, eo quod circa\PrNote{1}{117}{Cfr. adn. \textbf{\textit{b}} ad cap. XLVII.} Solem tunc veloci tunc tardo cursu moventur, respectu Solis quatuor figuras habent. — Venus, eius anomalia aequata a 0° ad 137°\PrNote{2}{117}{Cod. 136°.} exstante, in ortu vespertino reperitur, idque evenit cum in horizonte occidentali apparet; velocior tunc Sole movetur. A 137° ad 180° anomaliae, est in occasu vespertino; tunc tarde movetur et regreditur ita ut eam \Ln{15}Sol consequatur. A 180° ad 223° anomaliae, ortum matutinum habet, et Sole tardior est; demum a 223° ad 360° mane occidit, usque quo Solem consequatur et sub eius radiis occultetur, nam est tunc Sole velocior. — Mercurius, anomalia aequata a 0° ad 112° exstante, vespere \Ar{177}oritur; a 112° ad 180° anomaliae, vespere occidit; a 180° ad 248° mane oritur, et a 248° ad 360° mane occidit. Mercurii motus tarditas et velocitas fiunt ut in Venere vidimus.

\Ln{20}Si apparitionem matutinam Saturni, Iovis et Martis in oriente scire vis, quae est initium eorum exitus de radiis usque ad apparitionem, cum Sol eos iam praetergressus sit, supputa eorum anomaliam aequatam; nam si est prope 20°\PrNote{3}{117}{Cod. 26°. — Numeri anomaliae aequatae ad apparitiones et occultationes, leguntur ut recepi apud Platonem et in \textit{Canone} \Name{Theonis}, ed. Halma, t. I, p. 62-63.}, planeta apparet. Occasus vespertinus, qui evenit cum Sol planetas illos consecutus sit et suis radiis occultet, habetur si anomalia aequata circiter 340°\PrNote{4}{117}{Cod. 348°.} sit. — In Venere et Mercurio, initium apparitionis vespertinae ab \Ln{25}occidente fit si anomalia [aequata] prope 20°\PrNote{5}{117}{Cod. 26°.} est; si prope 340°\PrNote{6}{117}{Cod. 348°.} exstat, habetur initium occultationis matutinae ab oriente; si fere 160°\PrNote{7}{117}{Plato 360°.}, est initium occultationis vespertinae ab occidente; si denique fere 200°\PrNote{8}{117}{Cod. 170°.}, est initium matutinae apparitionis ab oriente.

Si initium ortus et occultationis planetarum calculo scire vis, arcum aequinoctialem apparitionis (\Go{la-A48a}{\textit{a}}) quem unusquisque eorum habet, cognosce; hic arcus Saturno est 14°\PrNote{9}{117}{Cod. 16°. — Sunt numeri \textit{Almag.} XIII, 7 (ed. Halma, t. II, p. 419).}, Iovi 12° \Ln{30}45′\PrNote{10}{117}{Plato 12° 40′.}, Marti 14° 30′\PrNote{11}{117}{Cod. 16° 30′.}, Veneri 5° 40′\PrNote{12}{117}{Cod. 6° 40′; Plato 2° 40′.}, Mercurio 11° 30′. Postea declinationem planetae et gradum [eclipticae] cum eo culminantem, iuxta latitudinem ipsius planetae, deprehende; ex his cognosce eius arcum semidiurnum, qui est eius dimidia mora super Terram; denique tempora ascensionalia gradus qui cum eo ascendit vel occidit, ut docuimus inveni. Si gradus ascensionum vel occasuum inter planetam et Solem sunt aequales arcui apparitionis, eo die planeta \Ln{35}apparebit aut occultabitur. Si apparitionem ex radiis supputas, et intervallum inter planetam et Solem minus est arcu apparitionis, planeta nondum apparuit; si arcum superat, apparitio iam evenit. Si occultationem consideras, et tempora occasuum vel ascensionum, — prout [planeta] in alterutra horizontis plaga est, — inter planetam et Solem minora sunt arcu apparitionis, \Nal{118}planeta iam occultatus est; si minora, nondum occidit. Necesse autem est verum planetae locum ad ortum vel occasum Solis determinare, eo tempore quo anomalia aequata ut diximus est.

Si cognoscere vis quantum iam ascenderit vel quousque temporis ascendet, aut quantum \Ln{5}temporis iam occultatus sit et quousque occultabitur, differentiam inter arcum apparitionis et distantiam planetae a Sole cognosce; eamque per motum verum aequatum planetae divide. — Hunc ut dicam deprehendes: Verum planetae locum determina uno die post vel ante constitutam diem, prout necessarium est; gradus inter duo loca sunt motus verus planetae. Eum de \Ar{178}vero motu diurno Solis deme; remanet motus verus aequatus. Ita in tribus planetis superioribus. \Ln{10}In Venere et Mercurio, eorum motum adde motui Solis, si retrogradi sunt, aut differentiam motuum sume, si directi; quod invenis est motus aequatus. — Ex divisione provenit numerus dierum et horarum usque ad quos planeta ascendet vel occidet, aut in quibus iam ascendit vel occidit.

Quantitates apparitionis gradibus signorum [expressas] in singulis climatibus posui iuxta \Ln{15}planetae apparitionem in unoquoque signo observatam; idque in signorum initiis descriptum est, licet hoc, ob variam planetae latitudinem, certum non sit. Qua re has quantitates ad unum clima tantum notavimus, ut ex hac tabula\PrNote{1}{118}{Fol. 225,v. et 226,r.} eas modo veritati propinquo facile cognoscas; quartum clima delegimus. Si vis igitur apparitionem et occultationem planetae cognoscere, quantitates apparitionis et occultationis sume in columnis ortuum matutinorum et occasuum \Ln{20}vesperis trium planetarum superiorum, sub signo in quo planeta reperitur; item quantitates sub signo sequenti notatas. Differentiam inter utrumque signum multiplica in gradus [longitudinis] planetae ex signo in quo est; productum per 30° divide; quod exibit adde quantitati apparitionis aut occultationis, prout alterutram supputas, descriptae sub signo in quo est planeta, si haec minor existit; aut de quantitate illa deme, si haec est maior. Exibit arcus apparitionis\Ln{25} eo loco ex gradibus eclipticae, aut arcus occultationis. Si is aequat gradus eclipticae inter Solem et planetam, planeta eo die ascendet aut occidet; si ab iis differt, fac ut in hoc capite descripsi et explicavi. Scias tamen apparitionem melius et certius cognosci calculo quem supra docui quam his tabulis. — In Venere et Mercurio quatuor figuras memoratas sume ut in planetis superioribus ostendimus.
\UnitHead{Caput XLIX}{49}{\Ar{179}De novem figuris quas stellae fixae et nonnulli planetarum \Ln{35}respectu Solis efficiunt.}{}{Caput XLIX. De novem figuris quas stellae fixae et nonnulli planetarum respectu Solis efficiunt.}

Dicit [auctor]: Quoniam revolutio stellarum fixarum et planetarum, — quorum motus in longitudine et latitudine iam cognovimus, — circa polos eclipticae fit, sphaera recta autem circa polos aequatoris movetur, ortus et occasus ab utroque lineae meridianae latere semper \Ln{40}fiunt eadem quantitate in loco circuli aequinoctialis, nec in eorum motu ulla variatio deprehenditur. Sed in circulis ab aequatore declivibus, ortus et occasus a duobus lineae meridianae lateribus inaequales sunt; atque stellae australes sequuntur boreales in ascensu, praecedunt in occasu. Stellae igitur extra eclipticam positae non oriuntur aut occidunt aut culminant cum uno eodemque gradu signorum, sed diversis gradibus: qua re earum figurae, ut figurae quorundam\Nal{119} planetarum, in regionibus eclipticae et locis horizontis respectu Solis et respectu Lunae etiam variant. Praesertim conspicuae sunt quae cum Sole eveniunt; idque novem modis fieri potest.

Prima species est ortus anterior antelucanus, cum stella simul cum Sole horizontem orientalem\Ln{5} tenet. Duobus modis id evenit, quorum alter matutinus appellatur, cum stella nondum in oriente appareat et post Solis ortum ascendat; alter matutinus orientalis, cum, in oriente, stella eodem tempore quo Sol ascendat. Dicitur autem ortus anterior cum stella Solem in ortu praecedat.

Secunda species, culminatio ortus anterioris appellata, habetur cum stella, oriente Sole, \Ln{10}medium Caelum super Terram vel sub Terra occupet. Duobus modis evenit, quorum alter matutinus dicitur, si stella post Solis ortum culminet; alter matutinus medius, si stella culminet oriente Sole.

Tertia species est occasus anterior matutinus; oriente Sole, stella in horizonte occidentali \Ar{180}consistit. Id quoque variis modis evenit; cum stella, oriente Sole, in regione occidentali sit, \Ln{15}sed post Solem ortum occidat, quod matutinus in occasu anteriore vocatur; aut cum stella eodem tempore quo Sol oritur occidat; aut cum stella ante ortum Solis occidat.

Quarta species est ortus anterior australis; Sol enim lineam meridianam occupat dum stella in regione orientali reperitur. Variis modis id evenit: Sol potest die culminare, [qua re stella tunc non apparet]\PrNote{1}{119}{Addidi, Platonem sequens.}; aut nocte Sol paxillum Terrae occupat\PrNote{2}{119}{I. e. sub Terra culminat.}, et sidus in horizonte\Ln{20} orientali, ut diximus, apparet, sive Solem praecedit, sive cum eo pariter comitatur, sive eum sequitur; quod si fuerit, sidus post culminationem Solis apparebit.

Quinta species est culminatio australis; Sol et stella medium Caelum tenent. Id duobus modis fit: alter cum Sol die super Terram consistat, ita ut stella conspici non possit, vel noctu Sol cum ea in paxillo Terrae sit, et stella igitur tunc quoque non appareat. Alter cum, occupante\Ln{25} Sole paxillum Terrae, stella in medio Caelo super Terram consistat, qua re, ut diximus, appareat, Solem praecedens vel comitans vel sequens.

Sexta species est occasus australis; Sol culminat, stella autem in regione occidentali reperitur. Fieri potest ut Sol die culminet, qua re stella non appareat; aut Sol noctu paxillum Terrae occupet, qua re stella appareat Solem praecedens, vel comitans, vel sequens.

\Ln{30}Septima species est ortus vespertinus; Sol est in horizonte occidentali, stella in orientali. Fieri potest ut, occidente Sole, stella in oriente [non] appareat, quia ante occasum Solis ascendit; aut eodem tempore oriatur quo Sol occidit, idque vespertinum appellatur; aut stella post occasum Solis oriatur et appareat.

Octava species est culminatio vespertina; consistente Sole in horizonte occidentali, stella \Ln{35}medium Caelum tenet super Terram aut sub Terra. Evenit ut sidus, occidente Sole, appareat aut non appareat, prout super Terram aut sub Terra sit; et in culminatione sua interdum Solem praecedat, interdum ei comitetur interdum eum sequatur.

Nona species est occasus anterior vespertinus; stella et Sol horizontem occidentalem tenent. Interdum stella in regione occidentali apparet antequam in radios Solis intret, et post Solem \Ln{40}igitur occidit; interdum stella et Sol eodem tempore occidunt; interdum quoque stella in occasu Solem praecedit, ita ut postea ante Solem oriatur (\Go{la-A49a}{\textit{a}}).

\Ar{181}Distantias stellarum ab alteris iuxta earum loca in sphaera caelesti, et gradus eclipticae qui cum illis ascendunt, culminant, occidunt, iam in hoc libro explicavimus\PrNote{3}{119}{Cap. XVIII, XX et XXVI.}.

\Nal{120}Quantitas necessaria ad apparitionem et occultationem stellarum fixarum deprehenditur ex eo sex magnitudinis ordinum in quem ipsae incidunt. Dicunt enim arcum apparitionis et occultationis stellarum primae magnitudinis, ut sunt ash–Shi‘rà al–yamāniyyah\PrNote{1}{120}{Sirius, \Gr{α} Canis maioris.}, ash– –Shi‘rà ash–sha’miyyah\PrNote{2}{120}{\Gr{α} Canis minoris.}, Cor Leonis\PrNote{3}{120}{\Gr{α} Leonis.}, ambo Simāk\PrNote{4}{120}{\Gr{α} Virginis et \Gr{α} Bootis.}, ultima Fluvii\PrNote{5}{120}{\Gr{α} Eridani.} aliaeque, complecti\Ln{5} 15 gradus\PrNote{6}{120}{Plato 12°.}; et hi sunt gradus temporis aequatoris. Reliquos magnitudinum ordines habere arcus ordinatim super 15° crescentes, usque ad minimam magnitudinem, quae arcu fere unius signi appareat et occultetur (\Go{la-A49b}{\textit{b}}).
\UnitHead{Caput L}{50}{\Ln{10}De planetarum distantiis et diametris, de magnitudine eorum corporum et sphaerarum, ut traduntur iuxta ea quae veteres narraverunt.}{}{Caput L. De planetarum distantiis et diametris, de magnitudine eorum corporum et sphaerarum, ut traduntur iuxta ea quae veteres narraverunt.}

\Ln{15}Dicit [auctor]: Solis atque Lunae distantias, diametros et magnitudines iam exposuimus ad fidem Almagesti et secundum id quod observatione eclipsium reperimus\PrNote{7}{120}{Cap. XXX.}; nunc igitur reliquas sphaeras, usque ad sphaeram Saturni et sphaeram stellarum fixarum, describere incipiamus, iuxta ea quae recentiores sapientes post\PrNote{8}{120}{Cod.: « ante »; Plato: « sicut quam plurimum sapientes post Ptolemaei tempus facere voluerunt ».} Ptolemaeum longo labore statuerunt (\Go{la-A50a}{\textit{a}}). Dixerunt enim distantiam apogeam Lunae, si Terrae semidiametrus 1\textsuperscript{\textit{p}} ponatur, 64\textsuperscript{\textit{p}} 10′ complecti,\Ln{20} et hanc esse distantiam perigeam Mercurii; ambas sphaeras autem Mercurii et Veneris inter longinquitatem maximam Lunae et minimam Solis contineri; terminum denique aeris et ignis esse distantiam perigeam Lunae, evenientem cum Luna ab alterutra oppositionis parte, \Ar{182}scilicet in quadratura media respectu Solis sit; tunc Lunam a Terra manifeste 33\textsuperscript{\textit{p}} 33′\PrNote{9}{120}{Cod. 38\textsuperscript{\textit{p}} 33′; Plato 18\textsuperscript{\textit{p}} 38′. Cfr. cap. XXXIX, p. 78.} abesse. Ultra hunc locum, ut auctores illi scribunt, aethera (\Gr{αἰϑήρ}) protendi, in quo stellae \Ln{25}moveantur. Duo reliqua elementa, terram scilicet et aquam, quantitatem semidiametri Terrae non excedere. Haec quatuor elementa, terram, aquam, aera, ignem, rerum naturalium terrestrium originem esse, atque vitae et corruptionis causam; cum ipsa varient, res mutari prout magis vel minus a Sole, Luna stellisque absint; et quia elementa intra spatium a perigeo Lunae definito mutentur, etiam cuncta animalia et plantas variationibus affici. Spatium hoc, \Ln{30}quod a centro Terrae ad aethera protendatur, 33\textsuperscript{\textit{p}} 33′\PrNote{10}{120}{Cod. 38\textsuperscript{\textit{p}} 33′; Plato 18\textsuperscript{\textit{p}} 38′.} a centro Terrae, ut diximus, porrigi, secundum rationem qua semidiametrus Terrae 1\textsuperscript{\textit{p}} ponatur; ibi terram, aera, aquam, ignem desinere. Ultra hunc terminum quintam naturam existere, de qua nihil certi dici possit, quia sensibus nostris haud percipiatur, talemque essentiam habeat quam mens comprehendere nequeat. In ea, supra sphaeram Lunae, sphaeram Mercurii volvi, cuius magnitudinem dicuntur \Ln{35}in locis apogei et perigei metiti esse, eamque variare invenisse ut a 2 $\qfrac{1}{3}$ + $\qfrac{1}{4}$ [= 2 $\qfrac{7}{12}$] ad 1. Cum igitur distantia perigea Mercurii ut apogea Lunae sit, idest 64\textsuperscript{\textit{p}} 10′, maximam distantiam fere 166 semidiametros Terrae complecti; et si longinquitati perigeae addatur semidifferentia harum duarum longinquitatum, mediam distantiam Mercurii 115\textsuperscript{\textit{p}}\PrNote{11}{120}{Plato 112.} inveniri. Postea eius magnitudinem in media distantia cum magnitudine Solis in media longinquitate comparaverunt;\Nal{121} inveneruntque diametrum Mercurii $\qfrac{1}{15}$\PrNote{1}{121}{Plato hic et infra $\qfrac{1}{12}$.} diametri Solis esse. Cum 115\PrNote{2}{121}{Plato 112.} per 15 dividantur, exeunt 7\textsuperscript{\textit{p}} $\qfrac{2}{3}$. Quoniam diametrus Solis 5 $\qfrac{1}{2}$ diametros terrestres complectitur, si diametrus media Solis, ut calculo ostendimus, 1108\PrNote{3}{121}{Cod. 248.} ponatur, hac ratione diametrus Terrae 201 $\qfrac{1}{2}$\PrNote{4}{121}{Melius 201 $\qfrac{5}{11}$. Perperam \Name{Delambre}, p. 51, invenit 201 $\qfrac{11}{16}$.} erit; et si illos 7 $\qfrac{2}{3}$ cum his 201 $\qfrac{1}{2}$ comparentur, invenientur esse ut 1 ad 26 $\qfrac{1}{4}$\PrNote{5}{121}{Plato: « erit unius partis et 36 minutorum ac quartae fere ».}. \Ln{5}Cum autem diametrus Terrae, [scilicet 2\textsuperscript{\textit{p}}], subtendatur arcui sphaerae caelestis 1° 57′\PrNote{6}{121}{Cod. 1° 47′; Plato 1° 17′.} complectenti, diametrus Mercurii erit chorda arcus 0° 4′ $\qfrac{1}{2}$ + $\qfrac{1}{6}$ [= 0° 4′ $\qfrac{2}{3}$]. Hoc in longitudinem, latitudinem et altitudinem multiplicetur; invenietur magnitudinem corporis Mercurii esse $\qfrac{1}{18087}$\PrNote{7}{121}{Nam (26 $\qfrac{1}{4}$)³ = 18087,890625. — Cod. $\qfrac{1}{17}$; Plato $\qfrac{1}{19000}$.} circiter corporis Terrae.

Deinde Venerem consideraverunt, inveneruntque eius magnitudinem a distantia apogea ad \Ar{183}\Ln{10}perigeam $\qfrac{2}{13}$\PrNote{8}{121}{Cod. $\qfrac{2}{16}$.} variare; et si 166\PrNote{9}{121}{Cod. 177.} illas, quae sunt maxima distantia Mercurii et minima Terrae, multiplicas in eos 6 $\qfrac{1}{2}$ qui sunt quantitas variationis magnitudinis Veneris, ad unitatem relata, invenis distantiam apogeam Veneris esse 1070\PrNote{10}{121}{Melius 1079; sed nihil immutandum est, nam media distantia ab auctore ponitur 618 = $\dfrac{\text{166 + 1070}}{\text{2}}$. Etiam in cap. XXX, p. 61, l. 17, minima Solis longinquitas dicitur 1070 esse.}, ut perigeam Solis; media longinquitas igitur 618 erit. Diametrum Veneris cum diametro Solis in longinquitate media comparaverunt, inveneruntque eam esse $\qfrac{1}{10}$ diametri solaris; decima pars autem ex 618 est 61 $\qfrac{4}{5}$; \Ln{15}quod, per 201 $\qfrac{1}{2}$ divisum, efficit $\qfrac{1}{4}$ + $\qfrac{1}{10\times 2}$ [= $\qfrac{3}{10}$] diametri terrestris, praeter modicam quantitatem haud computandam\PrNote{11}{121}{Nam 61 $\qfrac{4}{5}$ : 201 $\qfrac{1}{2}$ = $\qfrac{307}{1000}$.}. Itaque diametrus Veneris subtendet arcum 0° 32′ 27″ sphaerae caelestis; et si hoc in longitudinem, latitudinem et altitudinem multiplicaveris, invenies magnitudinem Veneris esse $\qfrac{1}{36}$ Terrae.

Centra epicyclorum Mercurii et Veneris in excentrico moventur ut centrum epicycli Solis; \Ln{20}eorum epicyclorum diametri autem cognoscuntur ex intervallo inter apogeum et primam stationem, quod est tota digressio versus partem progressionis signorum. Mercurii digressio est 26°, cum Sol opponitur centro epicycli in apogeo excentrici sito; Mercurius altera vice ante Solem, altera post Solem erit. Veneris digressio 46°\PrNote{12}{121}{Plat. 16°. — Iidem numeri apud \Name{Ptolemaeum} leguntur.} complectitur, cum Sol opponitur centro epicycli in apogeo excentrici sito; Venus erit altera vice ante Solem, altera in conspectu Solis, \Ln{25}altera demum post Solem. Minima Veneris elongatio fit a prima ad secundam stationem, et 41° complectitur; minima elongatio Mercurii est elongatio inter duas stationes illas, scilicet 21°. Patet igitur diametrum epicycli Mercurii subtendi arcui 47°\PrNote{13}{121}{Plato 17°.}, et diametrum epicycli Veneris arcui 87°.

Magnitudinem Martis in perigeo septies magnitudinem suam in apogeo complecti invenerunt.\Ln{30} Martis autem distantia perigea est ut apogea Solis, quam 1146\PrNote{14}{121}{Cod. 146; Plato 1176.} esse calculis invenimus; hoc, in 7 multiplicatum, efficit 8022, qua re media Martis longinquitas 4584\PrNote{15}{121}{Plato 4284.} erit. \Ar{184}Eum etiam in media distantia metiti sunt, eiusque diametrum invenerunt $\qfrac{1}{20}$ diametri Solis esse; media distantia igitur, per 20 divisa, 229 $\qfrac{1}{5}$\PrNote{16}{121}{Cod. 129 $\qfrac{1}{5}$.} vices efficiet. Hoc autem per 201 $\qfrac{1}{2}$, quae sunt Terrae diametrus, dividatur; diametrus Martis perpaulo minor erit quam 1 $\qfrac{1}{7}$\PrNote{17}{121}{Plato 1 $\qfrac{1}{9}$.} \Nal{122}diametri Terrae; itaque, in sphaera caelesti, subtendetur arcui 2° 1′ 37″ fere. Hoc in longitudinem, latitudinem et altitudinem multiplicetur; invenietur magnitudo Martis 1 $\qfrac{1}{3}$ esse magnitudinis Terrae, excepta modica quantitate haud computanda. — Amplitudo eius epicycli a motu planetae inter primam et secundam stationem cognoscitur. Epicyclus quotidie 0° 31′ percurrit;\Ln{5} Mars autem in epicyclo 0° 28′ quotidie regreditur; illius motus igitur 0° 3′ remanet. Unde deprehenditur eum quandoque 5 menses, quandoque 6 in signo aliquo morari, ob variationem eius motus apparentis; at re vera neque eius neque ceterorum planetarum motus crescit vel decrescit, immo semper unus et idem remanet. Diametrus autem epicycli Martis subtendit arcum 82° 21′\PrNote{1}{122}{Cod. 82° 28′, Plato 62° 28′.}.

\Ln{10}Magnitudinem Iovis perigei respectu ipsius magnitudinis in distantia apogea invenerunt ut 37\PrNote{2}{122}{Cod. 89.} ad 23\PrNote{3}{122}{Cod. 26.} esse, scilicet 1 $\qfrac{1}{2}$ + $\qfrac{1}{9}$ [1 $\qfrac{11}{18}$]; quod, in maximam Martis distantiam idest in 8022 multiplicatum, efficit Iovis longinquitatem apogeam 12924\PrNote{4}{122}{Plato 1292.} fere; qua re longinquitas media 10473\PrNote{5}{122}{Plato 10423.} erit. Diametrum Iovis in distantia media invenerunt esse $\qfrac{1}{12}$ diametri Solis; si igitur distantia media per 12 dividatur, diametrus Iovis fere 872 $\qfrac{1}{2}$ + $\qfrac{1}{4}$ \Ln{15}[= 872 $\qfrac{3}{4}$] proveniet, quod, si cum 201 $\qfrac{1}{2}$ comparetur, cognoscitur perpaulo minus quam 4 $\qfrac{1}{3}$ vicibus diametrum Terrae complecti. Hoc in longitudinem, latitudinem et altitudinem multiplicetur; Iovis magnitudo erit 81 fere vicibus ut magnitudo Terrae, et eius diametrus subtendetur arcui 8° 18′\PrNote{6}{122}{Cod. 100° 63′; Plato 9° 18′. Melius 8° 17′.} sphaerae caelestis. Ab intervallo inter primam et alteram stationem, et a motu epicycli, qui 0° 5′\PrNote{7}{122}{Plato 0° 3′.} quotidie ad successionem signorum percurrit, — cum \Ln{20}eius motus diurnus apparens in inferiore epicycli parte 0° 54′\PrNote{8}{122}{Hic est anomaliae motus. — Cod. 0° 44′; Plato 0° 27′.} ad occidentem versus sit, — manifeste cognoscitur diametrum epicycli Iovis arcum 22°\PrNote{9}{122}{Melius est 22° 6′.} subtendere.

Variationem apparentem Saturni a minima ad maximam longinquitatem invenerunt esse ut 1 $\qfrac{2}{5}$ ad 1, scilicet 7 ad 5\PrNote{10}{122}{Plato 2.}; e multiplicatione $\qfrac{7}{5}$ in distantiam apogeam Iovis proveniet \Ar{185}igitur distantia apogea Saturni 18094\PrNote{11}{122}{Cod. 18074.}. Longinquitas media erit 15509\PrNote{12}{122}{Cod. 15507; Plato 12209.}. Diametrum Saturni\Ln{25} in media longinquitate invenerunt $\qfrac{1}{18}$ diametri Solis esse; e media distantia, per 18 divisa, proveniet diametrus Saturni 861 $\qfrac{1}{2}$ + $\qfrac{1}{8}$\PrNote{13}{122}{I. e. 861 $\qfrac{5}{8}$; sed melius 861 $\qfrac{1}{2}$ + $\qfrac{1}{9}$ = 861 $\qfrac{11}{18}$.} circiter, quod si cum 201 $\qfrac{1}{2}$ diametri terrestris comparetur, diametrus Saturni erit fere 4 $\qfrac{1}{6}$ + $\qfrac{1}{8}$ [= 4 $\qfrac{7}{24}$] vicibus ut diametrus Terrae. Hoc in longitudinem, latitudinem et altitudinem multiplicetur; invenietur magnitudinem Saturni fere 79\PrNote{14}{122}{Cod. 99.} vicibus magnitudinem Terrae complecti. Diametrus Saturni autem subtendit \Ln{30}arcum 8° 12′\PrNote{15}{122}{Cod. 6° 39′; Plato 7° 39′.} sphaerae caelestis. Amplitudo eius epicycli ab intervallo inter primam et alteram stationem cognoscitur; epicyclus 0° 2′\PrNote{16}{122}{Plato 0° 27′.} quotidie movetur, planeta in inferiore parte epicycli 0° 57′\PrNote{17}{122}{Cod. 0° 40′; Plato nihil habet.} ad occidentem versus percurrere videtur; diametrus epicycli igitur subtendit arcum 12° 26′\PrNote{18}{122}{Ita quoque Plato; cod. 32° 26′.} (\Go{la-A50b}{\textit{b}}). \textit{Diametrus Solis subtendit arcum 39° 48′}\PrNote{19}{122}{Plato 49° 48′; sed ambae lectiones error videntur.} (\Go{la-A50c}{\textit{c}}).

E stellis fixis 15\PrNote{20}{122}{Plato 12.} dixerunt primae magnitudinis esse; earum distantiam fere 19.000 \Nal{123}semidiametros Terrae complecti, earumque magnitudinem $\qfrac{1}{20}$ magnitudinis Solis esse. Ipsarum distantia igitur, per 20 divisa, efficiet diametrum eorum siderum 950\PrNote{1}{123}{Plato 920.}; quae, cum diametro terrestri comparata, dabit 4 $\qfrac{2}{3}$ + $\qfrac{1}{20}$ [= 4 $\qfrac{43}{60}$] diametros Terrae circiter. Hoc in longitudinem, latitudinem et altitudinem multiplicetur; magnitudo harum quindecim stellarum erit \Ln{5}fere 105\PrNote{2}{123}{Plato 102.} vicibus ut magnitudo Terrae.

Stellas fixas, quae in constellationibus reperiuntur, ad sex magnitudinis ordines posuimus, ab ordine quindecim\PrNote{3}{123}{Plato 12.} stellarum memoratarum decrescentes usque ad sextum ordinem, cuius stellae 16 vicibus maiores sunt quam Terra. Omnium corporum maximum est Sol; post quem secundum locum obtinent quindecim stellae fixae primae magnitudinis; tertium Iupiter; quartum\Ln{10} Saturnus; quintum reliquae stellae fixae secundae magnitudinis [usque ad sextam]; sextum Mars; septimum Terra; octavum Luna; nonum Venus; decimum Mercurius, quod omnium caelestium corporum minimum est.

Si quis has diametros iterum metiri cupit, alhidadam sumat, cui duas pinnulas perforatas aptet; foramen pinnulae ocularis parvum sit, alterius contra tale ut corpus totum sideris, nec \Ar{186}\Ln{15}plus nec minus capiat. Quo facto, altera alhidada eiusdem magnitudinis Solem metiatur, et diametrum foraminis quo Solem metitus erit comparet cum diametro foraminis ad mensuram stellae adhibiti. Necesse est comparationem eodem horizontis loco facere.

Restat ut de quantitatibus stellarum loquamur, scilicet de arcubus sphaerae caelestis quos stellarum diametri in media distantia [a Terra] subtendunt, et exponamus quoque arcus \Ln{20}qui, iuxta mensuram factam, respondent distantiis apogeis et perigeis (\Go{la-A50d}{\textit{d}}). — Solis diametrum iam invenimus 39° 48′\PrNote{4}{123}{Error ut in p. 122, l. 33; Plato 9° 48′. — Codicis numeros usque ad capitis finem servo, quos corrigere nequeo. Cfr. adnot. \textbf{\textit{d}}.} esse; eamque dicimus in omnibus distantiis ita se habere, nam quantitate sensibili non variat. — Saturni diametrus in distantia apogea subtendit arcum 16° 22′\PrNote{5}{123}{Plato 6° 22′.}, in media distantia arcum 36° 39′\PrNote{6}{123}{Plato 7° 48′.}, in minima arcum 33° 36′\PrNote{7}{123}{Plato 8° 26′.}. — Iovis diametrus in distantia apogea subtendit arcum 35° 36′\PrNote{8}{123}{Plato 6° 0′.}, in media arcum 14° 45′\PrNote{9}{123}{Plato 248.}, in perigea arcum \Ln{25}29° 36′\PrNote{10}{123}{Plato 9° 34′.}. — Martis diametrus in longinquitate apogea subtendit arcum 36° 10′\PrNote{11}{123}{Plato 2° 38′.}, in media arcum 16° 14′\PrNote{12}{123}{Plato ..... 22′.}, in perigea arcum 33° 36′\PrNote{13}{123}{Plato 8° 30′.}. — Veneris diametrus subtendit arcum 0° 10′ in distantia apogea; arcum 0° 39′\PrNote{14}{123}{Plato 0° 32′ $\qfrac{1}{2}$.} in media distantia; arcum 0° 36′\PrNote{15}{123}{Plato 0° 22′.} in perigea. — Mercurii diametrus subtendit arcum 0° 33′ in longinquitate apogea, arcum 0° 6′ in media, arcum 0° 14′\PrNote{16}{123}{In cod. incertum utrum 14′ an 16′. — Plato Mercurium omittit.} in perigea. — Lunae diametrum vidimus\PrNote{17}{123}{Sed in cap. XXX, p. 58, alii numeri leguntur.} in apogea longinquitate subtendi arcui \Ln{30}0° 29′ 40″\PrNote{18}{123}{Plato 0° 29′ 30″.}, in media arcui 0° 39′ 36″\PrNote{19}{123}{Plato nihil habet.}, in perigea arcui 0° 36′ 22″\PrNote{20}{123}{Plato 0° 23′ $\qfrac{1}{2}$.}.

Inter has distantias memoratas, hae planetarum quantitates variant prout planetae amplius vel minus [a Terra] absunt; idque aequationibus planetarum deprehenditur. Distantia sideris ab apogeo vel perigeo epicycli cognoscitur ab aequatione media aequata ad quintam [i. e. apogei] vel septimam [i. e. distantiae perigeae] columnam; distantia autem centri epicycli ab apogeo\Nal{124} excentrici ex aequatione anomaliae deprehenditur. Per ambas has aequationes invenitur longinquitas planetae a Terra, referta ad 60\textsuperscript{\textit{p}} quae semidiametrum efficiunt, sicut in capite de distantiis Lunae cognoscendis a variatione eius motus [cap. XXXIX] docuimus.
\UnitHead{Caput LI}{51}{\Ar{187}\Ln{5}De reperto motu stellarum fixarum, sive ipsae in sphaera moventur, sive sphaera cum iis movetur; et de cognitione locorum stellarum \LDisp{}{per tabulas.}}{}{Caput LI. De reperto motu stellarum fixarum, sive ipsae in sphaera moventur, sive sphaera cum iis movetur; et de cognitione locorum stellarum per tabulas.}

Dicit [auctor]: Status stellarum fixarum in earum ortibus, occasibus, culminationibus, moris super Terram et sub Terra, nec non earum a polo remotiones qualibet regione iam in hoc libro memoravimus. A tempore quo earum motus repertus est, hae stellae sine ulla variatione circa polos eclipticae moventur, sed latitudinem suam semper servant; qua re distantia\Ln{15} alterius ab altera post tempus primae observationis nunquam variavit. Hac de causa stellae fixae appellatae sunt, fixae scilicet in distantia ab aliis; nam omnes unum eundemque motum habent, sive in eadem sphaera simul moventur, sive sphaera ipsa communis ab occidente ad orientem, eas, ut sunt reliqui septem planetarum motus, motu suo transfert.

Loca stellarum in longitudine et latitudine in libro Ptolemaei invenimus ad primum annum\Ln{20} Antonini regis, qui est annus 886\PrNote{1}{124}{Ita cod., Plato, et \Name{aṣ-Ṣūfī}; at deberet esse 885.} a Bukhtanaṣṣar primo [i. e. Nabonassar] rege. Una ex observationibus stellarum qua Ptolemaeus\PrNote{2}{124}{\textit{Almag.} VII, 3 (ed. Halma, t. II, p. 27).} usus est, fuit observatio Menelai anno 845\PrNote{3}{124}{Plato 842.} Nabonassaris. Invenit tunc stellam borealem inter oculos Scorpii, quam sphaera armillari per Lunam metitus est, in 5° 55′\PrNote{4}{124}{Plato 2° 22′.} Scorpii esse; et iuxta ea quae Ptolemaeus in libro suo explicat, eodem anno Cor Leonis in 2° 40′ Leonis, Sirius in 17° Geminorum esse debebant.

\Ln{25}Nos has stellas fixas memoratas et alias quoque subsequentibus annis pluries observavimus; et una ex observationibus quibus multum confidimus, anno 1191 a Dhū ’l–qarnayn\PrNote{5}{124}{Incipit die 1 Sept. 879 post Chr. natum.} \Ar{188}fuit; Lunam et culminationes stellarum observantes, declinationes et gradus signorum cum quibus culminant invenimus, unde etiam earum loca respectu eclipticae cognovimus. Patuit igitur stellam borealem ex iis quae sunt inter oculos Scorpii occupare 17° 45′\PrNote{6}{124}{Ita codex, ut videtur, bene; nam 5° 55′ Menelai + 11° 50′ (cfr. infra, l. 31) = 17° 45′. Plato habet 17° 20′, quod \Name{Halley}, \textit{Emendationes ac notae} etc. p. 920, emendare voluit 17° 50′. — Catalogus nostri auctoris, fol. 232,r., praebet 17° 40′.} Scorpii, Sirium\Ln{30} 28° 50′ Geminorum, et Cor Leonis 14° Leonis. Annus observationis nostrae fuit annus 1627 Nabonassaris regis; cum igitur ea 11° 50′ differentiae inter prima loca et loca nostri temporis dividantur per 782\PrNote{7}{124}{Plato 783.} annos intervalli inter utramque observationem, inveniemus stellarum motum sex et sexaginta annis solaribus 1° attingere\PrNote{8}{124}{I. e. quotannis 54″ 33‴; vide tabulam praecessionis, in fol. 208,r. — Sed $\dfrac{\text{11° 50′}}{\text{782}}$ = 54″,4757 = 54″ 28‴.} (\Go{la-A51a}{\textit{a}}); et hoc modo tabulam motus stellarum fixarum in annis collectis et singulis atque in mensibus descripsimus. Locis itaque in \Ln{35}libro Ptolemaei signatis nos 11° 10′\PrNote{9}{124}{Cod. et Plato 11° $\qfrac{1}{2}$ + $\qfrac{1}{3}$ pro 11° $\dfrac{\text{1}}{\text{2}\times\text{3}}$.} addidimus (\Go{la-A51b}{\textit{b}}), ut stellas fixas ad annum 1191 post Dhū ’l–qarnayn describeremus; nullam contra differentiam sensibilem latitudinis invenimus in multis stellis quas observavimus. Tabulas igitur confecimus\PrNote{10}{124}{Fol. 226,v. et seqq.}, quibus longitudines, latitudines, plagas\Nal{125} Caeli, et magnitudines stellarum fixarum continentur, ita ut earum loca post vel ante annum 1191 ex ipsarum motu in tabula descripto cognoscantur.

Stellae, quas Ptolemaeus in Almagesto memorat, sunt 1022, praeter \textit{adh–dhu’ābah}\PrNote{1}{125}{I. e. Coma. — In \textit{Almag.} post finem catalogi (ed. Halma, t. II, p. 83), stellae dicuntur esse 1022, iisque addendam esse \Gr{ἡ πλόκαμος} « Comam » (tres stellas complectentem).}, \textit{al–fard}\PrNote{2}{125}{Ita Arabes appellant \Gr{α} Hydrae.} et \textit{al–mirzam}\PrNote{3}{125}{Variae stellae ita appellantur; v. \Name{aṣ-Ṣūfī}, p. 38, 95, 143, 221, 224.} (\Go{la-A51c}{\textit{c}}). Earum magnitudines in sex ordines distributae sunt, quorum \Ln{5}primus est maximus, sextus minimus. Dicit quoque Ptolemaeus hasce stellas 48\PrNote{4}{125}{Cod. 45; Plato 12.} constellationes conficere, quarum 15\PrNote{5}{125}{Plato 12.} ab austro zodiaci, 6 e figuris australibus zodiaci, — scilicet Libram, Scorpium, Sagittarium, Capricornum, Aquarium, Pisces, — 21\PrNote{6}{125}{Cod. et Plato 18; sed catalogus 21 ut apud Ptolemaeum.} a septentrionibus zodiaci, 6 demum e figuris zodiaci borealibus. Loca constellationum zodiacalium variabunt progressu temporis quoad plagam Caeli, nam boreales fient australes, et australes boreales. \Ln{10}Stellae boreales zodiaci haec sunt: 13 Arietis e quibus \textit{ash–sharaṭāni} [i. e. duo \textit{sharaṭ}] in cornubus\PrNote{7}{125}{I. e. \Gr{β} et \Gr{γ} Arietis. Auctor in sequentibus stationes lunares Arabum describit, sed non semper recte, ut ex observationibus \Name{aṣ-Ṣūfī} p. 37-38 (quas in adn. \textbf{\textit{d}} refero) patet. Hodierna nomina stellarum quae has stationes constituunt dedi ut sunt in indice \Name{Schjellerup} ad \Name{aṣ-Ṣūfī}; discrepantiae ab \Name{Ideler}, \textit{Untersuchungen über den Ursprung und die} \textit{Bedeutung der Sternnamen}, Berlin 1809, suis locis indicantur.} et \textit{al–buṭayn}\PrNote{8}{125}{\Gr{ε, δ, ρ} Arietis; \Name{Ideler} \Gr{ε, δ, π} Arietis.} in cauda; — 33 stellae Tauri, e quibus \textit{Pleiades} in cornu, et \textit{ad–dabarān} in dorso; — 18 stellae Geminorum, e quibus \textit{muqaddam adh–dhirā‘ayn} « anterior\Ar{189} brachiorum »\PrNote{9}{125}{\Gr{α} Geminorum.}, \textit{al–haq‘ah}\PrNote{10}{125}{\Gr{λ} Orionis; \Name{Ideler} \Gr{λ, φ}′, \Gr{φ}″ Orionis.}, et \textit{al–han‘ah}\PrNote{11}{125}{\Gr{γ} et \Gr{ξ} Geminorum.}; — 9 Cancri, e quibus \textit{an–nathrah}\PrNote{12}{125}{\Gr{ε} Cancri.}; — 27 Leonis, e quibus \textit{adh–dhu’ābah}\PrNote{13}{125}{Coma, \Gr{πλόκαμος}. E stationibus non est.}, \textit{aṭ–ṭarf}\PrNote{14}{125}{\Gr{κ} Cancri et \Gr{λ} Leonis.}, \textit{al–ǵabhah}\PrNote{15}{125}{\Gr{ζ, γ, η} et \Gr{α} Leonis.} quae est \Ln{15}\textit{Cor Leonis}\PrNote{16}{125}{Regulus (\Gr{βασιλίσκος}), \Gr{α} Leonis. E stationibus non est.}, \textit{az–zubrah}\PrNote{17}{125}{\Gr{δ} et \Gr{ϑ} Leonis.} et \textit{aṣ–ṣarfah}\PrNote{18}{125}{\Gr{β} Leonis.}; demum 26 stellae Virginis e quibus sunt \textit{al–‘awwā’}\PrNote{19}{125}{\Gr{β, η, γ, δ} et \Gr{ε} Virginis.} et \textit{as–simāk al–a‘zal}\PrNote{20}{125}{\Gr{α} Virginis.}.

In constellationibus australibus zodiaci sunt: 8\PrNote{21}{125}{Cod. et Plato 18.} stellae Librae, e quibus \textit{al–ghafr}\PrNote{22}{125}{\Gr{ι, κ, λ} Virginis.}; 21 stellae Scorpii, e quibus \textit{az–zubānayāni}\PrNote{23}{125}{\Gr{α} et \Gr{β} Librae.}, \textit{al–iklīl}\PrNote{24}{125}{\Gr{β, δ} et \Gr{π} Scorpii.}, \textit{al–qalb}\PrNote{25}{125}{\Gr{α} Scorpii.}, \textit{ash–shawlah}\PrNote{26}{125}{\Gr{λ} et \Gr{υ} Scorpii.}; — 31\PrNote{27}{125}{Plato 11.} Sagittarii, e quibus \textit{an–na‘ā’im}\PrNote{28}{125}{Caeli spatium inter \Gr{σ, φ, τ, ζ} Sagittarii et \Gr{γ, δ, ε, η} eiusdem.} et \textit{al–baldah}\PrNote{29}{125}{Regiuncula Caeli stellis destituta, sub \Gr{ξ}, \Gr{ο, π}, \textit{d}, \Gr{ρ, υ} Sagittarii.}; — 28 Capricorni, e quibus \Ln{20}\textit{sa‘d adh–dhābiḥ}\PrNote{30}{125}{\Gr{α} et \Gr{β} Capricorni.} et \textit{sa‘d bula‘}\PrNote{31}{125}{Fl. 7, \Gr{μ} et \Gr{ε} Aquarii; \Name{Ideler} \Gr{μ, ν, ε} eiusd.}; 42 stellae Aquarii, e quibus \textit{sa‘d as–su‘ūd}\PrNote{32}{125}{\Gr{β} et \Gr{ξ} Aquarii, et \textit{c} Capricorni; \Name{Ideler} \Gr{β} et \Gr{ξ} Aquarii.} et \textit{sa‘d al–akhbiyah}\PrNote{33}{125}{\Gr{γ, π, ζ, η} Aquarii.}; — demum 34 stellae Piscium, e quibus \textit{al–fargh al–muqaddam}\PrNote{34}{125}{\Gr{α} et \Gr{β} Pegasi.}, \textit{al–fargh al–mu’akhkhar}\PrNote{35}{125}{\Gr{γ} et \Gr{δ} Pegasi; \Name{Ideler} \Gr{γ} Pegasi et \Gr{α} Andromedae.} et \textit{ar–rishā’}\PrNote{36}{125}{\Gr{β} Andromedae.} (\Go{la-A51d}{\textit{d}}).

\Nal{126}Stellae igitur constellationum zodiacalium sunt 346\PrNote{1}{126}{In enumeratione praecedenti sunt tantum 290, quia stellae extra figuras non computantur.}; stellae 21\PrNote{2}{126}{Cod. 18 ut supra; Plato 8.} constellationum borealium, quae in catalogis memorantur, sunt 360; quae demum in 15\PrNote{3}{126}{Plato 12, ut statim infra.} constellationibus australibus reperiuntur, 316\PrNote{4}{126}{Cod. 312.}; stellae omnes enumeratae igitur 1022, quarum 15 primae magnitudinis, 45\PrNote{5}{126}{Plato 42.} secundae, 208 tertiae, 474\PrNote{6}{126}{Cod. 174, Plato 414.} quartae, 217\PrNote{7}{126}{Cod. 214.} quintae, 49\PrNote{8}{126}{Cod. 349.} sextae, \Ln{5}5 nebulosae et 9\PrNote{9}{126}{Cod. 8.} obscurae; quibus omnibus addendae sunt \textit{adh–dhu’ābah} « Coma », \textit{al–} \textit{–fard} et \textit{al–mirzam}\PrNote{10}{126}{Cfr. notam 1 paginae praecedentis.}. — E constellationibus extra zodiacum positis, stellas notavimus quibus notas qualitates in libro Ptolemaei invenimus (\Go{la-A51e}{\textit{e}}); praesertim magnas ex iis et ex stellis constellationum zodiaci. Earum status memoravimus, earumque vim cum vi Solis et Lunae comparatam.

\Ln{10}Postea, propter stellas primae et secundae magnitudinis atque nonnullas tertiae, peculiares tabulas\PrNote{11}{126}{Fol. 237,v. et seqq.} posuimus, in quibus stellarum declinationes, dimidias moras super Terram, altitudines meridianas, et gradus signorum cum quibus oriuntur, culminant et occidunt descripsimus, altitudine poli borealis super horizontem 36° sumpta, quae est latitudo urbis ar–Raqqah. Hi status stellarum ad annum 1211\PrNote{12}{126}{Incipit, iuxta auctoris morem, die I Septembris 899 post Chr. n. — Cod. 1251; Plato 1191; v., in secunda huius operis parte, adnotationes ad tabulas foliorum 237,v. et seqq.} aerae Dhū ’l–qarnayn referuntur.

\Ln{15}In tabulis autem quae has praecedunt, longitudines stellarum ab initio Arietis supputavimus. Si locum [i. e. longitudinem] cuiusvis stellae fixae in catalogo descriptae scire cupis, eius motum in annis post 1191 aerae Dhū ’l–qarnayn praeteritis adde longitudini catalogi; summam ab initio Arietis proiice, et quo numerando pervenies, ibi erit locus [i. e. longitudo] \Ar{190}stellae in signo quod consecutus es. Latitudo autem, eius plaga, stellae magnitudo, manent ut in \Ln{20}catalogo describuntur. — Similiter e tabulis sequentibus gradus signorum qui cum stellis ascendunt, culminant, occidunt cognosces, si quod in tribus columnis reperitur proieceris ab Arietis initio, et post annum ad quem hi status stellarum referuntur addideris quantitatem convenientem numeris tabulae, nam magna est variatio quae omni tempore supputari debet. Hae res ad nostrum tempus descripsimus, ut modo veritati propinquo cognoscerentur; sed quo modo \Ln{25}observationibus deprehendantur iam in hoc libro docuimus. His tabulis quoque hoc nostro tempore cognoscuntur novem figurae memoratae\PrNote{13}{126}{Cap. XLIX, p. 118–120.}, quas stellae, praesertim maiores et in tabulis descriptae, cum Sole efficiunt.
\UnitHead{Caput LII}{52}{De cognoscendo id quod astrologi dicunt, nempe sphaeram caelestem habere motum translationis prorsum et retrorsum; ac de manifesto errore huius sententiae.}{}{Caput LII. De cognoscendo id quod astrologi dicunt, nempe sphaeram caelestem habere motum translationis prorsum et retrorsum; ac de manifesto errore huius sententiae.}

\Ln{35}Dicit [auctor]: Narrat Ptolemaeus (\Go{la-A52a}{\textit{a}}) in libro suo, astrologos\PrNote{14}{126}{\textit{Aṣḥāb aṭ-ṭilsamāt}, \Gr{ἀποτελεσματικοί}.} tardum translationis motum, octogesimo quoque anno unum gradum attingentem, caelesti sphaerae tribuisse, et dixisse hunc motum usque ad 8 gradus directum et postea retrogradum esse. Significare illi \Nal{127}volebant eclipticam ab occasu ad ortum, ut motus est stellarum fixarum, octo gradus percurrere; postea, in partem priori motui contrariam, scilicet ab oriente ad occidentem, rursus octo gradus perficere. Si res ita sunt, necessario primus translationis motus ab occasu ad ortum debet motu stellarum fixarum procedere; id autem fieri nequit nisi ab alia re impellatur, \Ln{5}aut stellae fixae ipsae in eo moveantur, nam idem corpus non potest duos motus in duas contrarias partes simul habere. Dixerunt quoque progressionem desiisse 128 annos Aegyptios ante Augustum regem, scilicet anno 166\PrNote{1}{127}{Plato 666. — Aera Alexandri Macedonis vel ab Alexandro mortuo est aera Philippi Aridaei, quam auctor noster incipit die 29 Aug. 324 ante Chr. natum (cfr. adn. \textbf{\textit{a}} ad cap. XXXII).} Alexandri Macedonis; qua re, post eum annum, singulis 80\PrNote{2}{127}{Plato 84.} annis perfectis, unus gradus demendus esset usque ad octo graduum finem; tunc \Ar{191}residuum addendum esset motui directo stellarum. Octo gradibus [iterum] perfectis, quod octo \Ln{10}superat addendum esset longitudini stellarum usque ad finem 8. graduum; tunc ad primum modum redire deberetur.

Anni spatium quo huius opinionis asseclae usi sunt, quantitate quintae horae partis, vel quintae fere\PrNote{3}{127}{In textu Arabico pag. 191, l. 3, pro \AR{ونحوه} codicis, qui procul dubio error est, \AR{او نحوه} lego. Plato \AR{نحوه} tantum habuisse videtur, vertit enim: « quantitate quintae fere partis unius horae ».}, 365 $\qfrac{1}{4}$ dies superabat\PrNote{4}{127}{Ergo 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}}, vel haec quantitas fere.} (\Go{la-A52b}{\textit{b}}); motus medius Solis igitur in anno Aegyptio 359° 44′ 43″\PrNote{5}{127}{Secundae in cod. et Platone 48″.} esset. — Hipparchus, qui post eos vixit, anni spatium 365 $\qfrac{1}{4}$ dierum posuit, \Ln{15}qua re motus Solis in anno Aegyptio esset 359° 45′ 13″\PrNote{6}{127}{Cod. 359° 41′ 53″; Plato 329° 42′ 33″.}; tamen putabat [fractionem anni quae 365 dies excedit] esse minorem quam illam quartam diei partem. — Ptolemaeus\PrNote{7}{127}{\textit{Almag.} III, 2 (ed. Halma, t. I, p. 165).}, 285\PrNote{8}{127}{Plato 282.} annis post Hipparchum observans, invenit spatium anni esse 365 $\qfrac{1}{4}$ dierum, detracto $\qfrac{1}{300}$ diei [i. e. 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 55\textsuperscript{\textit{m}} 12\textsuperscript{\textit{s}}]; motus Solis igitur in anno Aegyptio 359° 45′ 25″\PrNote{9}{127}{Minuta in cod. 44′; Plato 329° 42′ 22″.} esse deberet. — Nos autem 743\PrNote{10}{127}{Cod. 943.} annis post Ptolemaeum observavimus, et anni spatium invenimus 365 $\qfrac{1}{4}$ \Ln{20}— $\dfrac{\text{3 $\qfrac{2}{5}$}}{\text{360}}$ [i. e. 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}}] dies complecti, qua re motum Solis in anno Aegyptio 359° 45′ 46″\PrNote{11}{127}{Plato 329° 12′ 16″.} esse comperimus. Hi motus omnes a tempore Nabonassaris crescunt; irritum ergo fit quod illi sentiebant de quantitate graduum, de amplitudine motus, de incremento et decremento. Sed nos hoc incrementum nullam rationem sequi videmus in retardando aut festinando; Ptolemaeus enim, 300 fere annis, unum diem circiter Hipparcho addidit; nos autem, 750\PrNote{12}{127}{Plato 724.} \Ln{25}fere annis, Ptolemaeo fere 4 $\qfrac{1}{2}$ dies addidimus, praeter diem quem ipse Hipparcho adiecerat. Si hoc ob errores evenit, qui in instrumenta haud bene divisa aut progressu temporis vitiata irrepserint, necessarie etiam in observationes nostras post longum temporis spatium errores incident, nam quae metiti sumus in observationibus nostris ad observationes illas referuntur. Si contra hoc ob aliquem sphaerae motum, quem nos et maiores nostri neque cognoscimus \Ln{30}neque an existat scimus, accidit, investigatio veri requirit ut omni tempore observationes fiant, et iuxta quod novi reperitur priores corrigantur, sicut qui antea fuerunt maiores suos emendavere.

Quod autem, ex observationibus factis, recte opinari possumus hoc est: cum augmentum illud in omnibus stellarum motibus appareat, hoc ob motum sphaerae stellarum fixarum evenire\Ar{192}\Ln{35} cogitandum est; Ptolemaeus enim, iuxta id quod suis observationibus invenit et secundum id quod iam ante eum factum est, dicit hunc motum unum gradum in 100 annis attingere; \Nal{128}sed inter observationes suas et antecessorum nimis breve spatium, 200\PrNote{1}{128}{Ita cod. et Plato; sed fortasse 280 legendum, quod est intervallum inter Hipparchum et Ptolemaeum.} annorum scilicet, praeterierat ut in hoc motu variatio manifesta reperiri potuisset. Inter Ptolemaeum autem et observationes nostras longum temporis spatium intercessit, et eum motum maiorem esse invenimus, ita ut 66 annis solaribus unum gradum perficiat\PrNote{2}{128}{V. cap. LI, pag. 124, l. 33.}. Ex horum motuum differentia \Ln{5}illud augmenti provenit quod in omnes incidit.
\UnitHead{Caput LIII}{53}{De temporibus revolutionum annorum eorumque ascendentibus, et de locis \Ln{10}planetarum cum ad gradum quem initio occupabant revertuntur.}{}{Caput LIII. De temporibus revolutionum annorum eorumque ascendentibus, et de locis planetarum cum ad gradum quem initio occupabant revertuntur.}

Dicit [auctor]: Si cognoscere vis revolutionem (\Go{la-A53a}{\textit{a}}) cuiuslibet anni nativitatum vel aliarum rerum exordium habentium, ad initium fixum, — et hoc est tempus quo Soli opus est ut ad eundem gradum redeat quem, in illius rei initio, tenebat, — sume annum initii et annum aerae \Ln{15}Dhū ’l–qarnayn in quo vis revolutionem cognoscere. Minorem de maiore deme; remanet numerus annorum perfectorum, qui ab initio constitutae rei vel a nativitate elapsi sunt usque ad eundem diem mensis Romani in quo nativitas vel initium contigerant. Hos annos integros multiplica in 86° 36′, quibus spatium anni dies perfectos excedit\PrNote{3}{128}{Auctor annum tropicum 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}} esse invenit; multiplicentur igitur 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}} in 15°, qui horam aequinoctialem perficiunt; exibunt 86° 36′.}; de producto quot circulos [i. e. 360°] potes deme; residuum per 15\PrNote{4}{128}{Plato 12,} divide; exibunt horae aequinoctiales. Eas adde \Ln{20}horis correctis originis; si summa minor est quam 24, eam cum die praeterito mensis serva; at si 24 excedit, de ea 24 deme et diebus praeteritis diem adde. Dies et horas ita inventos serva. Si annus bisextilis est, atque iam mensis subāṭ praeteriit, de diebus elapsis diem deme, \Ar{193}et habebis dies correctionis; si autem annus non est bisextilis, dies ut invenisti serva, ipsi enim erunt dies et horae correctionis. Per eos, ut docuimus, motum medium Solis anno dato \Ln{25}cognosce; motus medius [i. e. longitudo media] Solis erit ut motus medius tempore originis.

Aut, si mavis, annos repertos multiplica in 3° 24′, quae desunt ad complendam quartam diei partem excedentem 365 dies\PrNote{5}{128}{Annus tropicus auctoris nostri 365 $\qfrac{1}{4}$ — $\dfrac{\text{3 $\qfrac{2}{5}$}}{\text{360}}$ complectitur; ad perficiendam quartam partem diei desunt igitur 3° $\qfrac{2}{5}$ i. e. 3° 24′.}; de producto quoties potes 4 deme; si unus remanet, eum 90°\PrNote{6}{128}{Plato 60°.} computa, si duo 180°\PrNote{7}{128}{Plato 184.}, si tres 270°\PrNote{8}{128}{Plato 274.}, si quatuor 360°\PrNote{9}{128}{Plato 364.}. Ex eo quod fuerit id quod servavisti deme; singulos quindecim gradus residui unam horam supputa, et horas \Ln{30}provenientes adde, ut supra diximus, horis correctionis.

Quod alterutra via invenis, idem est, scilicet aera; ad eam motum medium [i. e. longitudinem mediam] Solis modo antea explicato, ut soles, determina; quod provenit corrige, et si locus verus Solis ut primus exit, est tunc tempus revolutionis. Si autem locum verum originis superat, ex motu horario Solis partem proportionalem ad portionem excedentem sume, \Ln{35}et de horis correctionis deme; si contra minor est, partem proportionalem motus horarii adde horis correctionis; veraciter ita cognosces horas correctionis quibus numeras Solem usque ad locum verum quem in origine tenebat.

Per eas etiam locum Lunae et reliquorum planetarum corrige, easque in horas nychthemerōn\Nal{129} inaequalium hoc modo converte\PrNote{1}{129}{I. e. tempus medium in verum converte.}: aequationem dierum quae in tabulis ascensionum rectarum respondet gradui Solis, [de iis] deme, postquam cognoveris quota pars sint ex horis aequinoctialibus; provenient horae aequinoctiales pomeridianae, per quas, ut soles, ascendens et paxillos deprehende. Haec variatio in loco vero Solis accidit ob motum eius apogei ab anno \Ln{5}originis ad annum revolutionis; cum Sol prope apogeum aut perigeum consistit, variatio permodica et insensibilis est; sed quo magis ab aliquo horum punctorum recedit, eo magis differentia crescit. — Patet quoque tempora revolutionum, 106 annis perfectis, diem originis una die antecedere\PrNote{2}{129}{Nam annus Romanus 365 $\qfrac{1}{4}$ dies complectitur, annus tropicus auctoris nostri 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}}; et si differentia 13\textsuperscript{\textit{m}} 36\textsuperscript{\textit{s}} in 106 annos multiplicatur, proveniunt 24\textsuperscript{\textit{h}} 1\textsuperscript{\textit{m}} 36\textsuperscript{\textit{s}}.}.

Ad tempora mediarum revolutionum annorum atque ad motum medium planetarum in \Ln{10}iis, tabulas confecimus\PrNote{3}{129}{Fol. 239,v.-240,r.}, quarum usum in ultimo capitum post finem libri explicavimus\PrNote{4}{129}{Cap. E.}, ut facile adhiberi possint quotiescumque iis uti necesse est.
\UnitHead{Caput LIV}{54}{\Ar{194}\Ln{15}De veris quantitatibus applicationum [astrologicarum], quae secundum stellarum latitudines eveniunt.}{}{Caput LIV. De veris quantitatibus applicationum [astrologicarum], quae secundum stellarum latitudines eveniunt.}

Dicit [auctor]: Cum ecliptica in duodecim signa dividatur, duodecim autem nullum numerum integrum multipliciter contineat praeter bis sex, ter quatuor, quater tres, et sexies \Ln{20}duo, hae quantitates tantum adhibentur, quae quatuor \textit{aspectus}\PrNote{5}{129}{Apud Graecos \Gr{σχήματα, σχηματισμοί, συσχη}- \Gr{ματισμοί} i. e. configurationes; sed interdum quoque \Gr{ὄψεις} i. e. aspectus.}, praeter coniunctionem, efficiunt. Ex his aspectibus \textit{oppositio}\PrNote{6}{129}{Graece \Gr{διάμετρος}.} est, quae 6 signa, videlicet duos angulos rectos seu 180° complectitur; eius fortitudinis causa per se ipsam manifesta est. Secundus aspectus \textit{quadratura}\PrNote{7}{129}{\Gr{Τετράγωνον}; apud Latinos veteres \textit{quadratum}.} vocatur, et est dimidia pars oppositionis; tria signa, videlicet unum angulum rectum seu 90° complectitur. Postea aspectus \textit{trinus}\PrNote{8}{129}{\Gr{Τρίγωνον}; Latine \textit{trigonum, triangulum,} \textit{triquetrum}.}, quatuor signa, videlicet 1 $\qfrac{1}{3}$ angulum \Ln{25}rectum seu 120° complectens; demum aspectus \textit{sextilis}\PrNote{9}{129}{\Gr{Ἑξάγωνον}, \textit{hexagonum, sexangulum}.}, trini dimidia pars, quo duo signa, videlicet $\qfrac{2}{3}$ anguli recti seu 60° continentur. \textit{Coniunctionis} casui autem nulla est figura\PrNote{10}{129}{Coniunctio aspectibus non adnumeratur; cfr. parum supra l. 22, et A. \Name{Bouché-Leclercq}, \textit{L'astrologie grecque}, Paris 1899, p. 165-166.}. Illi gradus eclipticae nonnisi in aspectibus coniunguntur; signa quae tunc consociantur \textit{cognata}\PrNote{11}{129}{Arabice « colligata ».} dicuntur; reliqua vero signa, nunquam in aspectibus inter se colligata, sunt quae inter se uno signo, aut quinque\PrNote{12}{129}{Plato 2.} aut septem signis\PrNote{13}{129}{Plato addit 11. — Hucusque cfr. \Name{Ptolemaei} \textit{Tetrabiblum} seu \textit{Quadripartitum}, lib. I, cap. 14 vulgatarum editionum (= I, 11 versionis Francofurti impressae anno 1622).} distant.

\Ln{30}Radii stellarum, quae in aliquo quatuor aspectuum consociatae sunt, in centrum Terrae conveniunt; qua re latitudines stellarum notare tunc supervacaneum est. Oportet contra latitudines in coniunctione observare\PrNote{14}{129}{Cfr. \textit{Tetrab.} I, 24 (Francof. I, 21).}; nam, si duae stellae, latitudines inaequales et in duabus oppositis plagis habentes, corporaliter congrediantur, coniunctio non est vera, nec inferior stellarum superiorem occultat. Vera coniunctio, quam memoravimus, in longitudine et latitudine \Nal{130}fit; cum igitur duae stellae in eadem plaga non sint vel [ab ecliptica] inaequaliter distent, coniunctio in longitudine tantum, non in latitudine evenit, nec \textit{congressus corporeus}\PrNote{1}{130}{\Gr{Ἡ τῶν σωμάτων συναφή, σωματικῶς συνάπτειν} (\textit{Tetrab.}).} recte appellari potest; praesertim si stellae duas contrarias plagas occupent, ita ut nequaquam simul conveniant. Si congressus corporeus in eadem longitudine, latitudine et plaga Caeli fit, stellae \Ln{5}remanent coniunctae eo usque quo altera ab altera dimidio amborum corporum spatio recedat (\Go{la-A54a}{\textit{a}}).

\Ar{195}Stellae quae ad sextilem, aut quadraturam, aut trinum, aut oppositionem aliarum progrediuntur, illis \textit{applicaturae}\PrNote{2}{130}{\Gr{Συνάπτειν}; \Gr{συναφή}, \textit{applicatio, coniunctio,} \textit{contactus, glutinatio}. \Name{Bouché-Lecl.}, p. 245-247.} vocantur; et cum numerum [graduum aspectuum] consecutae sint, applicatio perficitur. Stellae leves, quae iam graves transgressae sunt, a gravibus \textit{defluentes}\PrNote{3}{130}{\Gr{Ἀποῤῥέοντες}; Arabice « discedentes ».} appellantur usque quo se aliis stellis rursus applicent; si aliis se applicaturae non sint, \Ln{10}\textit{defluentes} vocantur\PrNote{4}{130}{\textit{Tetrabibl.} I, 24 (Francof. I, 21).}.

Quod vim\PrNote{5}{130}{\Gr{Ἐνέργεια}; cfr. \textit{Tetrab.} III, 10 (Francof. III, 14).} luminis stellarum attinet, in applicationibus dicitur vis Solis ante et retro usque ad 15\PrNote{6}{130}{Plato 12.} gradus pervenire, vis Lunae ante et retro usque ad 12°, vis Iovis ut Lunae 12°, Veneris 8°, Martis et Mercurii et Saturni 7° (\Go{la-A54b}{\textit{b}}).

Iam satis in iis quae praecedunt exposuimus vim fortiorum quantitatum, scilicet quantitatum\Ln{15} memoratarum in capite de corporum magnitudinibus, nec non arcus sphaerae caelestis quibus earum diametri subtenduntur\PrNote{7}{130}{Cap. L, pag. 120-123.}; item gradus qui ab alterutro puncto solstitiali, idest ab initio Cancri vel Capricorni, in anteriorem et posteriorem partem versus pariter distant, iam diximus se mutuo \textit{intueri} idemque \textit{valere}\PrNote{8}{130}{\Gr{Ἄλληλα βλέποντα καὶ ἰσοδυναμοῦντα μέρη}, \textit{Tetrabibl.} I, 16 (Francof. I, 13); cfr. \Name{Bouché-Leclercq}, p. 159 et 161.}, dies enim cuiusque eorum graduum diei alterius aequalis est. Decimo gradui igitur Cancri eadem vis tribuitur ac vicesimo Geminorum, \Ln{20}quia ab initio Cancri pariter distant, et diem eiusdem longitudinis habent; qua re gradus aequales in vi appellantur. Similiter idem valent quintus Sagittarii gradus et vicesimus quintus Capricorni, a Capricorni initio aeque distantes.

Gradus qui ante et retro ab eodem puncto aequinoctiali aeque distant, \textit{imperantes} et \textit{obedientes}\PrNote{9}{130}{\Gr{Προστάσσοντα καὶ ἀκούοντα μέρη}, \textit{Tetrabibl.} I, 15 (Francof. I, 12); \Name{Bouché-Leclercq}, p. 163.}, vel \textit{sublimes} et \textit{humiles} vocantur. Humiles sunt gradus hemisphaerii australis, \Ln{25}scilicet ab initio Librae ad finem Piscium; sublimes gradus hemisphaerii borealis, ab initio Arietis ad finem Virginis; gradibus enim ab eodem puncto aequinoctiali aeque distantibus, dies gradus \Ar{196}borealis tanto longior est quanto brevior dies gradus australis. Vicesimus Piscium igitur decimo gradui Arietis obedit; nam dies in decimo Arietis ita crescit ut in vicesimo Piscium decrescit.

Quantitates memoratae possunt eodem tempore in his duobus generibus reperiri et aliquem \Ln{30}aspectuum efficere; accidit enim ut initium Sagittarii se applicet initio Aquarii, et cum eo per sextilem aspectum consocietur; sed cum utraque a Capricorni initio pariter distent, ambo phaenomena simul habentur. Item initium Piscium potest e sextili aspectu cum initio Tauri consociari; sed initium Piscium initio Tauri obedit; ergo ambo phaenomena coniunguntur. Similia evenire possunt e trino aspectu, vel quadratura, vel oppositione; ut si medium Tauri cum medio\Ln{35} Leonis in quadratura sit, medium Aquarii in quadratura cum medio Tauri, initium Tauri in trino aspectu cum initio Virginis, initium Capricorni in trino cum initio Tauri, initium Cancri in oppositione cum initio Capricorni; nam hi gradus a puncto solstitiali et a puncto aequinoctiali pariter distant. Similiter initium Arietis initio Librae opponitur.

Planetae se stellis fixis applicant, cum inter eos distantia sextilis aspectus, trini, quadraturae,\Nal{131} oppositionis intercedat; itemque planetae et stellae fixae radios super eclipticam proiiciunt diversis quantitatibus, quae maiores aut minores sunt prout latitudines differunt; nota igitur distantia inter duas stellas, cognoscitur an in aliquo applicationum aspectu sint. Stellae fixae, ob tardum suum motum, nec per applicationem planetis nec per proiectionem radiorum \Ln{5}super eclipticam, — cum ab ea ex aliquo aspectu distent, — ad operationes [astrologicas] adhibentur; sed earum aspectus in paxillis cum planetis, et corporeus congressus, praesertim cum Sole, considerantur. In planetis necesse est cognoscere quantum ab alteris distent, et quousque super eclipticam, iuxta suas latitudines, in nativitatibus et in directione [astrologica] ab altero ad alterum, radios proiiciant.

\Ln{10}Manifeste oppositio perfici nequit, nisi ambae stellae in ecliptica sint, aut eandem latitudinem in duabus contrariis Caeli plagis habeant. Si altera stellarum in ecliptica consistit, altera vero ab ecliptica in latitudine deflectat, distantia inter eas tanto minor distantia oppositionis reperitur, quanta est stellae latitudo. Si ambae eandem latitudinem ab eadem parte habent, distantia inter eas tanto minor est longinquitate oppositionis, quanta est ambarum latitudinum \Ln{15}summa. — Quadratura quae omnibus stellis in ecliptica contingit, semper eadem est, nec a 90° unquam differt, sive magna sive parva est latitudo; idque in globo super cuius polos circuli incidunt manifeste cognoscitur. In aspectu sextili, stella, si latitudinem habet, suos radios\Ar{197} super eclipticam minus quam 60° a gradu quem ipsa occupat proiicit; in trino aspectu autem longius quam 120° eadem quantitate quae in sextili deest (\Go{la-A54c}{\textit{c}}).

\Ln{20}Si usque ad quem eclipticae gradum stella, latitudine praedita, e sextili vel trino aspectu radios suos proiiciat scire vis, in tabulis sinuum inveni cosinum latitudinis, nam hic semper est chorda integra secundi lateris, quod tantum in capite de diagonalibus quadrilaterorum [cap. XXVI] et in hoc capite ipso, in quo sumus, memoravimus. Hanc secundi lateris chordam serva. Inveni postea chordam latitudinis, quae est sinus duplicatus dimidiae latitudinis; \Ln{25}chordam servatam secundi lateris in 60 multiplica; producto adde quadratum chordae latitudinis, et radicem huius summae extrahe. Quadratum quantitatis qua radix ista 60 superat, divide per chordam secundi lateris; quod provenit de 60 deme; restat chorda aequata. Quadratum quantitatis qua illa radix 60 superat denuo sumens, in chordam secundi lateris multiplica; productum per chordam aequatam divide; habebis argumentum correctionis. Postea \Ln{30}quadratum chordae latitudinis deme de 3600, idest de quadrato chordae aspectus sextilis; radicem residui inveni et ab ea deme argumentum correctionis; remanebit secundum latus aequatum. Quadratum chordae latitudinis iterum de 3600 deme; residuum divide per secundum latus aequatum; exibit chorda quaesita, quam in arcum converte, ut chordae integrae arcuantur, scilicet dimidiam eius partem inter sinus quaerendo, et arcum ei respondentem \Ln{35}duplicando. Arcus est quantitas aspectus sextilis stellae, a qualibet Caeli parte eius latitudo sit; arcum illum de 180° deme, et habebis quantitatem trini. Quam harum quantitatum vis de gradu [longitudinis] stellae deme eidemque adde; si Deus vult, differentia est primus locus, summa alter locus sextilis aut trini in ecliptica (\Go{la-A54d}{\textit{d}}).
\UnitHead{Caput LV}{55}{\Ar{198}\Ln{40}De ascensionibus signorum in quadrantibus sphaerae qui paxillis intercipiuntur.}{}{Caput LV. De ascensionibus signorum in quadrantibus sphaerae qui paxillis intercipiuntur.}

\Ln{45}Dicit [auctor]: Quoniam id quod [nunc] res expositas de quantitate radiorum super eclipticam [proiectorum] sequi oportet est cognitio ascensionum signorum in spatiis inter paxillos \Nal{132}— cum [hucusque] tantum cognoscantur eorum ascensiones in sphaera recta\PrNote{1}{132}{De quibus in V capite disseritur.}, quae sunt eorum ascensiones in paxillo medii Caeli et in paxillo Terrae\PrNote{2}{132}{Signa enim per circulum meridianum cuiusque Terrae loci transeunt cum eadem circuli aequinoctialis quantitate quae est eorum ascensio recta; v. pag. 13, l. 36-37, et pag. 27, l. 9-10.}; [itemque cognoscantur ascensiones]\PrNote{3}{132}{In textu Arabico, qui haud parum est obscurus, p. 198, l. 5 pro \AR{في الاقاليم} codicis legatur \AR{وفي الاقاليم}. Platonis versio nullum sensum praebet. — De ascensionibus obliquis iam disseruit auctor in XIII capite, pag. 27-29.} in climatibus, quae sunt signorum ascensiones occasusque in duobus horizontibus circuli horizontalis omnis urbis, qui sunt paxillus ascendentis et paxillus occidentis, et rerum\PrNote{4}{132}{I. e. ascensionum obliquarum.} \Ln{5}quae descripsimus quantitates variant, — id quod [nunc] ex ascensionum genere restat est cognoscere ascensiones signorum in spatiis inter hos paxillos interiectos in [singulis] regionibus sphaerae caelestis, ut scias quanto tempore aequinoctiali fiat ortus cuiusvis signi quolibet sphaerae loco, et ex eo cognoscas quantitatem temporum aequinoctialium, qui sunt inter gradum eclipticae anteriorem et gradum sequentem, per tempora transitus gradus anterioris eo loco (\Go{la-A55a}{\textit{a}}).

\Ln{10}Rei exemplum praebebimus: totum Arietis signum in paxillo medii Caeli cum 27° 53′\PrNote{5}{132}{Plato 27° 23′.} temporum aequinoctialium ascendit, et eadem cum quantitate transit per paxillum Terrae; in quarto climate cum 19° 12′ temporum aequinoctialium ascendit, et cum quantitate ortus Librae, scilicet cum 36° 34′ occidit. Inter unumquemque horum paxillorum et paxillum sequentem 6 horae temporales, scilicet horae unius ex quartis partibus diei et noctis habentur; quae, \Ln{15}si in duabus quartis partibus super Terram sunt, diurnae esse debent, at si in reliquis quartis sub Terra, nocturnae. Declinante Ariete ab aliquo horum paxillorum, quantitates eius ascensionum variant, nam crescunt aut decrescunt ad numerum horarum temporalium quibus initium Arietis a paxillo dato distat. Ponamus primo initium Arietis a medio Caelo in orientem versus duabus horis temporalibus abesse; tunc ascensiones Arietis erunt minores quam ascensiones\Ln{20} in medio Caeli quantitate 2° 54′\PrNote{6}{132}{Plato 2° 24′.}, quae sunt tertia pars differentiae inter ascensiones Arietis in medio Caelo et ascensiones eius in climate in horizonte orientali, sicut duae horae, quibus a medio Caelo distat, sunt tertia pars sex horarum inter medium Caelum et ascendens intercedentium. — Si Arietis initium a medio Caelo in eandem partem versus tribus horis \Ar{199}temporalibus distaret, eius ortus tunc minor ortu in sphaera recta esset quantitate 4° 20′, quae \Ln{25}sunt dimidia longinquitas ascensionis rectae ab ascensione in horizonte climatis. — Cum autem ad ascendens pervenerit, ascensio Arietis tunc minor quam ascensio recta erit 8° 41′\PrNote{7}{132}{Plato 8° 11′.}, quae est differentia tota inter ea.

Ponamus quoque initium Arietis a medio Caelo in occidentem versus duabus horis temporalibus distare; cum occasus eius in hemisphaerio occidentali sint ut ascensiones Librae, \Ln{30}occasus eius tunc superabunt ascensiones rectas tertia parte huius differentiae, scilicet 2° 54′\PrNote{8}{132}{Plato 2° 24′.}. Si in eandem partem versus initium Arietis tribus horis distat, eius transitus illac est dimidia parte totius differentiae, 4° 20′ scilicet, maior quam transitus per sphaeram rectam. Si demum ad horizontem occidentalem pervenit, eius occasus superat eius ortum in sphaera recta differentia tota, idest 8° 41′\PrNote{9}{132}{Plato 8° 11′.}. — Similiter si a paxillo Terrae in ascendens versus distat, res se \Ln{35}habet ut inter medium Caelum et ascendens; si autem a paxillo Terrae in occidentem versus abest, ut inter medium Caelum et occasum res evenit.

Si igitur ascensiones cuiuslibet gradus quacumque sphaerae regione scire vis, ante omnia distantiam gradus vel sideris dati ab aliquo paxillorum deprehende ut nunc dicam: stella latitudine\Nal{133} carens se ut gradus eclipticae quem occupat gerit; qua re tempora horarum diurnarum et nocturnarum illius gradus cognosce. Sed si stella latitudinem habet, gradum cum ea culminantem, et tempora horaria gradus super Terram et sub Terra deprehende; sextam partem dimidiae morae super Terram sumendo, ut horas super Terram habeas, eundemque \Ln{5}sextantem de 30 demendo, ut exeant horae sub Terra\PrNote{1}{133}{Cod.: « super Terram et sub Terra ».} [i. e. nocturnae], sicut in anteriore parte libri\PrNote{2}{133}{Cap. XIX, pag. 32.} iam exposuimus. Pro gradu [longitudinis] quem stella occupat, utere gradu cum stella culminanti, [si stella latitudinem habet;] si vero latitudine caret, [adhibe gradum longitudinis stellae,] et similiter pro temporibus horariis gradus cum ea culminantis\PrNote{3}{133}{Cod.: « gradus in quo ipsa est ». Totum locum in cod. corruptum restitui Platone duce.} tempora horaria stellae delige. Si gradus [longitudinis] adhibendus consistit super Terram, sume \Ln{10}eius distantiam a medio Caelo, in ascensionibus rectis; si autem sub Terra est, accipe eius distantiam a paxillo Terrae, per ascensiones rectas quoque; idest ascensiones gradus medii \Ar{200}Caeli de ascensionibus gradus quo uteris deme, si hic ab oriente medii Caeli consistit; aut ab ascensionibus gradus medii Caeli detrahe ascensiones gradus adhibendi, si hic ab occidente reperitur; et similiter cum gradu paxilli Terrae operare. Tempora distantiae provenientia divide \Ln{15}per tempora horaria diei, si gradus adhibitus super Terram est, aut per tempora horaria noctis, si gradus tuus est sub Terra; exibit stellae vel gradus distantia a paxillo medii Caeli vel a paxillo Terrae.

Utrum gradus vel stella super Terram an sub ea reperiantur, ut nunc dicam cognoscitur: si gradus quo uti debes est inter ascendens et gradum occidentem ad successionem signorum,\Ln{20} gradus ille sub Terra consistit; si autem inter gradum occidentem et ascendens, ad successionem signorum, reperitur, super Terram est. Id aliter quoque deprehenditur: si dimidia stellae mora super Terram est maior temporibus inter gradum medii Caeli et gradum cum stella in sphaera recta culminantem intercedentibus, stella super Terram consistit; si minor, sub Terra.

Horis temporalibus cognitis, quibus stella vel gradus a medio Caelo vel a paxillo Terrae \Ln{25}distat, si vis eius distantiam ab ascendente vel ab occidente cognoscere, horas illas de 6 deme; residuum est longinquitas a paxillo ascendentis aut occidentis. Qua re si ascensiones cuiuslibet gradus in loco sphaerae quem tenet scire cupis, ob res expositas tempora aequatoris inter gradum eclipticae anteriorem et gradum sequentem intercedentia manifeste possunt deprehendi eodem modo quo ascensiones obliquae et rectae inter duos gradus cognoscuntur. Idest quantum\Ln{30} aequatoris tempus necessarium sit ut gradus sequens eclipticae perveniat ad locum quem gradus anterior occupabat, deprehende; si gradus anterior datus inter medium Caelum et paxillum Terrae ad orientem versus consistit, in hemisphaerio orientali est; si vero inter medium Caelum et paxillum Terrae ad occasum, in hemisphaerio occidentali suum locum tenet. \Ar{201}Cum eum in hemisphaerio orientali scias, horas temporales quibus distat a medio Caelo, vel \Ln{35}a paxillo Terrae, vel ab ascendente, prout mavis, cognosce; postea, si etiam gradus sequens hemisphaerium orientale tenet, quaere ascensiones rectas et ascensiones obliquas inter duos gradus illos. Si duo numeri aequales proveniunt, ipsi sunt tempora aequatoris inter utrosque gradus intercedentia; si diversi, minorem de maiore deme, et sextam partem residui, quae est pars ex ea differentia proportionalis ad unam horam, multiplica in horas distantiae gradus \Ln{40}praecedentis a paxillo antea constituto. Si horis distantiae a medio Caelo vel paxillo Terrae usus es, productum adde temporibus ascensionum rectarum inter utrosque gradus repertis, cum haec tempora minora sint temporibus ascensionum obliquarum; sed ab iis deme, cum maiora sint. Si autem horas distantiae ab ascendente delegisti, productum adde temporibus \Nal{134}ascensionum obliquarum, si haec minora sunt, aut ab iis deme si maiora. Habebis longinquitatem alterius gradus ab altero, per ascensiones loci gradus anterioris quem stella occupat in hemisphaerio orientali.

Si autem gradus anterior datus reperitur cum gradu sequenti in hemisphaerio occidentali, \Ln{5}sume tempora ascensionum rectarum inter utrosque posita, nec non tempora ascensionum illius climatis inter duos gradus oppositos intercedentia, quae sunt tempora occasuum climatis quibus duo gradus dati inter se differunt. Sextam partem differentiae inter utrosque numeros inventos multiplica in horas distantiae gradus a paxillo Terrae, vel occidentis, vel medii Caeli, prout mavis; productum adde temporibus ascensionum aut occasuum e paxillo delecto provenientibus,\Ln{10} si haec minora sunt, sed de temporibus deme si haec maiora exstant, ut supra docuimus. Idest, si paxillum occidentis delegisti, productum adde occasibus inter utrosque gradus in climate intercedentibus, si haec sunt ascensionibus rectis minora; at de iis deme, si maiora; — cum autem paxillo Terrae vel medii Caeli usus sis, productum adde temporibus ascensionum rectarum, si haec minora sunt, aut ab iis deme, si maiora. Habebis distantiam inter utrosque \Ln{15}gradus expressa occasibus loci sphaerae quem gradus anterior tenebat.

Si duo gradus illi in duobus diversis hemisphaeriis sunt, ut docui cognosce distantiam \Ar{202}gradus anterioris a medio Caelo, si est in hemisphaerio occidentali, aut a paxillo Terrae, si in orientali hemisphaerio consistit; ei quod inveneris adde ascensiones rectas inter gradum sequentem et medium Caelum aut paxillum Terrae; summa est longinquitas quaesita inter \Ln{20}duos gradus illos.

Haec aliter quoque scire potes. Ut iam docui, horas quibus gradus anterior a paxillo distat cognosce; postea, si gradus anterior cum sequenti inter medium Caelum et ascendens sit, aut anterior illic, sequens autem inter ascendens et paxillum Terrae consistat, idest si ambo in hemisphaerio orientali sint, tempora horaria diurna gradus sequentis, quae sunt tempora \Ln{25}horaria ipsius gradus, multiplica in horas distantiae gradus anterioris a medio Caelo; et productum deme de temporibus ascensionum rectarum inter medium Caelum et gradum sequentem.

Si ambo gradus in hemisphaerio occidentali sunt, quod a paxillo Terrae ad medium Caelum in occasum versus protenditur, horas distantiae gradus anterioris a paxillo Terrae multiplica [in tempora horaria nocturna gradus sequentis]; et productum deme de temporibus \Ln{30}ascensionum rectarum inter paxillum Terrae et gradum sequentem.

Si gradus in duobus diversis hemisphaeriis sunt, cum anterior inter ascendens et paxillum Terrae reperiatur, sequens vero inter paxillum Terrae et occidentis, tempora horaria nocturna gradus sequentis, quae per eius nadir cognoscuntur, multiplica in horas distantiae gradus anterioris a paxillo ascendentis; et productum de temporibus ascensionum climatis inter \Ln{35}ascendens et gradum sequentem deme.

Cum demum, exstantibus gradibus in duobus diversis hemisphaeriis, anterior inter occidentem et medium Caelum, sequens inter medium Caelum et ascendens sit, tempora horaria diurna gradus sequentis multiplica in horas quibus gradus anterior a paxillo occidentis distat; productum de temporibus ascensionum obliquarum inter nadir gradus occidentis et nadir gradus\Ln{40} sequentis deme. Remanet distantia alterius gradus dati ab altero, expressa temporibus ascensionum aut occasuum primi gradus. — Similiter, inversa via, ab ascensionibus loci gradus sequentis cognosci potest abhinc quantum aequatoris tempus gradus anterior a loco gradus sequentis in ecliptica discesserit.

\Ar{203}Has quantitates praesertim cognoscere oportet in nativitatibus, ut significatores dirigantur \Ln{45}ad sua loca; et hoc est quod Ptolemaeus in Tetrabiblo memorat, quo libro res futuras per cognitionem stellarum vaticinari docet. Hoc modo hilegia, ad vitas posita, diriguntur (\Go{la-A55b}{\textit{b}}).
\UnitHead{Caput LVI}{56}{\Nal{135}De conficiendo sive strato sive erecto instrumento, \textit{ar-rukhāmah} “ mar-\Ln{5}more „ appellato, quo horae temporales diei quolibet loco cogno\LDisp{}{scuntur.}}{}{Caput LVI. De conficiendo sive strato sive erecto instrumento, ar-rukh\81\001mah \9040\034 mar-more \9040\036 appellato, quo horae temporales diei quolibet loco cognoscuntur.}

Dicit [auctor]: Si horas temporales diei ab ortu ad occasum Solis e superficie umbrae solaris in instrumento [ad terram] strato cognoscere vis, tabulam marmoream aut cupream, \Ln{10}aequalis et laevigatae superficiei, cuiuslibet magnitudinis sume; optima proportio habetur cum latitudo sit $\qfrac{2}{3}$ longitudinis. In linea dimidiae longitudinis, ad $\qfrac{2}{3}$ latitudinis, punctum nota, et circa id quavis semidiametro circulum describe; circulum autem duabus lineis rectis se in centro ad angulos rectos mutuo secantibus in quatuor partes aequales divide; et in singulis quadrantibus 90 gradus signa cum intervallo unius gradus vel amplius, prout magnitudo vel angustia \Ln{15}circuli concedit. Postea umbram initii Cancri et initii Capricorni ad unam, duas, tres, quatuor, quinque et sex horas temporarias, nec non directionem umbrae cuiusque harum horarum in circulo horizontis cognosce, iis modis quos in anteriore parte libri, in capite de cognitione azimuth umbrae et altitudinis ad singulos gradus eclipticae quocumque loco [cap. XI], tibi ostendimus. Idest altitudines omnium horarum cognosce, et ex iis umbras atque azimuth modo \Ln{20}memorato deprehende\PrNote{1}{135}{Longitudines et azimuth harum umbrarum ad latitudinem urbis ar-Raqqah iam supputata, exhibentur in tabula fol. 240,r. — In fine capitis Plato habet: « Tabulam etiam ad zenith [i. e. azimuth] horarum Capricorni et Cancri, et ad earum umbras in latitudine triginta sex graduum facimus »; sequuntur duae tabellae ad latitudinem 36° et ad latitudinem 38°, quae ab aliquo Platonis lectore supputata esse videntur, et cum tabula al-Battānī minime conveniunt.}; postea regulam rectam sume, cuius superficies in partes aequales divisa sit ita ut partes superent aut saltem aequent numerum umbrae initii Capricorni. Punctum a quo divisio regulae incipit in centro circuli pone, et latus regulae in directione umbrae unius horae Capricorni, versus ampliorem marmoris partem; gradus azimuth in circumferentia\Ar{204} a puncto orientis incipiens numera, et gradus regulae a centro iuxta longitudinem \Ln{25}umbrae unius horae; quo pervenies, ibi punctum nota, quod erit signum umbrae primae horae. Similiter signa umbrarum et azimuth ad reliquas quinque horas pone; et umbrae locum in marmore nota in linea septentrionum et austri ad partem ampliorem tabulae versus, scilicet in linea meridiana. Quo facto, regulam ad alterum quadrantem prope lineam meridianam verte; in eo ut nuper fecisti operare, et hoc modo umbras quinque horarum initii \Ln{30}Capricorni signaveris ab utraque parte lineae meridianae, nempe ad ortum et occasum versus, in portione ampliore tabulae.

Eodem modo directiones horarum Cancri, in angustiore parte tabulae, ab utroque lineae meridianae latere signa, ita ut finis sextae horae in lineam meridianam incidat. Manifeste directio erit in parte angustiore tabulae, respectu lineae ortus et occasus, cum fuerit borealis; \Ln{35}at in parte ampliore, cum fuerit australis. Puncta horarum Cancri cum punctis respondentibus horarum Capricorni coniunge lineis rectis, scilicet primam horam Cancri cum prima Capricorni, secundam cum secunda etc. Item puncta horarum Cancri cum alteris Cancri, et puncta horarum Capricorni cum aliis Capricorni coniunge lineis in tabula signatis, quae, ab utraque parte, a puncto primae horae ad horam sextam, in linea meridiana signatam, perveniant, et \Ln{40}definiant locum marmoris quam umbra nunquam praetergreditur.

\Nal{136}In centro circuli stilum cupreum vel ferreum, rotundum, tornatum et acuminatum fige; quod eius super tabulae superficiem prominet, complectatur duodecim e partibus regulae qua dimensiones umbrarum sumpsisti. Hunc stilum versus omnes circuli partes diligentissime circino metire, ut eum scias veraciter in centro ad perpendiculum esse; foramen usque ad alteram\Ln{5} tabulae superficiem protende, ut extremus stilus in foramen penetrans firmiter sit infixus, nec moveri aut declinare possit. Ampliorem partem tabulae ad septentriones, angustiorem ad \Ar{205}austrum versus pone; ita, in linea meridiana, punctum boreale in loco ampliore, punctum australe in angustiore erit, et loca ortus atque occasus incident in lineam quae lineam meridianam ad angulos rectos secat. Ab occasu incipiens, in ampliore parte tabulae, numeros horarum\Ln{10} sub punctis horarum Capricorni usque ad finem undecimae horae scribe; nam e sciotherico horae tantum diei ab 1 ad 11 deprehendi possunt, ob nimiam umbrae extensionem in duabus diei extremitatibus, quae instrumento capi nequit et sciothericum maius requirit. Si vis dimidias quoque horarum partes, et tertias et amplius, signa azimuth et umbram cuiusvis partis horarum; id enim difficile non est.

\Ln{15}Sciotherico perfecto, locum qui post primam diei horam usque ad finem undecimae in horizonte pateat, delige; ibi circulum describe, cuius lineam meridianam, ut in anteriore parte libri docuimus [cap. XII], inveni. Lineam meridianam sciotherici super lineam meridianam circuli diligentissime pone, ut ab ea nullo modo declinet; directio australis partis angustioris sciotherici austrum prospiciat, atque directio borealis in parte ampliore versus septentriones \Ln{20}sit. Superficiem superiorem tabulae parallelam ad planitiem horizontis perpendiculo constitue, ita ut nusquam declinet; hoc modo, a casu extremae umbrae stili in lineas horarum poteris horas temporales diei cognoscere quolibet loco, cuius latitudo sit aequalis latitudini ad quam sciothericum confecisti.

Alio quoque modo sciothericum collocari potest. Altitudinem cuius azimuth declinatione \Ln{25}caret\PrNote{1}{136}{Est altitudo in primo circulo verticali, per lineam E-W transeunti; eius azimuth tunc 0° est, nam a loco a quo omnia azimuth numerantur non declinat. — \Name{Delambre}, p. 57, perperam explicat « c'est-à-dire sans doute l'ombre méridienne ».}, ut in anteriore parte libri [cap. XII] docui, cognosce; postea altitudinem observa eo usque quo aequalis altitudini illi fiat; sciothericum tunc verte ita ut umbra stili in lineam ortus et occasus incidat; quod cum fuerit, sciothericum, cuius superficies parallela ad horizontem sit, optime suo loco aptatum erit. — Aut, si mavis, calculo altitudinem unius horae, vel duarum, vel trium supputa; postea umbram observa eo usque quo altitudinem illam attigerit;\Ln{30} sciothericum tunc verte usque quo umbra stili incidat in lineam horae cuius altitudinem cognoveras. — Fieri etiam potest ut azimuth illius altitudinis datae iam cognoscas; altitudinem igitur observa, et quando aequaverit altitudinem cuius azimuth cognoveras, sciothericum \Ar{206}ita verte ut umbra stili in directionem illius altitudinis in circulo descripto incidat. Si umbra circumferentiam non attingit, basi stili tenuissimum filum liga, ipsumque tende ad directionis \Ln{35}locum tempore observationis; sciothericum postea verte usque quo centrum umbrae stili in filum incidat; sciothericum tunc bene collocatum erit, et linea horae sextae, si Deus vult, ex adverso lineae meridianae remanebit.

Si directionem urbis Mekkah, idest azimuth qiblae\PrNote{2}{136}{\textit{Qiblah} est « tractus horizontis prae oculis stans », inde « locus horizontis in cuius directione est templum Mekkanum »; nam in hunc locum versus Muslimi orantes vultus convertere debent (\textit{Qoran.} II, 139-145).} ad orandum, ita cognoscere vis ut e centro circuli lineam ducas quae in urbe tua directionem qiblae indicet, latitudinem tui loci \Ln{40}et latitudinem Mekkah deprehende, atque utrum Mekkah borealis an australis sit respectu tui loci vide. Postea longitudines amborum locorum cognosce; minorem de maiore deme ut \Nal{137}quanto differant et utrum ab ortu an occasu tui loci sit Mekkah scias; nam si longitudo Mekkah est maior longitudine tui loci in tabulis descripta, Mekkah orientalis esse debet, si minor, occidentalis. His cognitis, a linea orientis incipiens in partem versus latitudinis Mekkah, et similiter a linea occidentis ad eandem partem in circumferentia progrediens, latus regulae pone \Ln{5}super numerum qui differentiam duarum latitudinum exprimit, et a puncto occidentali ad orientale, quae ita reperisti, lineam rectam duc. Quo facto, differentiam longitudinum numera in circumferentia a linea meridiana in boream et in austrum versus, ab ea parte a qua est longitudo Mekkah respectu tui loci; duo puncta ita reperta linea recta coniunge. Locus intersectionis duarum linearum est locus directionis Mekkah respectu urbis tuae; a centro igitur \Ln{10}circuli ad locum intersectionis lineam rectam duc et usque ad circumferentiam protrahe; haec linea definiet azimuth qiblae ea in urbe.

Si azimuth qiblae calculo scire vis, sinum quadratum differentiae longitudinum adde sinui quadrato differentiae latitudinum; radix summae est hypotenusa trianguli rectanguli, scilicet distantia centri circuli a loco intersectionis linearum longitudinis et latitudinis in circumferentia. \Ln{15}Sinum differentiae latitudinum in semidiametrum multiplica; productum per hypotenusam illam divide; quod exibit in arcum converte, et arcus erit azimuth Mekkah. Hanc quantitatem in \Ar{207}circumferentia numera, a loco ortus aut occasus, iuxta locum longitudinis Mekkah respectu tuae urbis, in partem latitudinis Mekkah procedens; punctum circumferentiae quo perveneris, cum centro circuli coniunge; haec linea igitur definiet azimuth Mekkah ea in urbe (\Go{la-A56a}{\textit{a}}).
\LCenter{\Ln{20}\textbf{Haec est sciotherici imago (}\textbf{\textit{b}}\textbf{).}}
\LFig{
}
\LCenter{Ad similitudinem divisionis horum duorum quadrantum duos quadrantes reliquos, Deo volente, divides.}

\Nal{138}Dicit [auctor]: Amplam tabulam marmoream, quadrilateram et oblongam ABCD sume; ad $\qfrac{2}{3}$ eius latitudinis, et in longitudinis medio loco pone centrum E, circa quod circulum describe; postea circulum duabus lineis, se ad angulos rectos in centro mutuo secantibus, et usque ad latera tabulae productis, in quatuor quadrantes divide. Linea longior, ad longitudinem\Ar{208}\Ln{5} tabulae ducta, erit linea ortus et occasus; brevior, ad latitudinem tabulae descripta, lineam meridianam indicabit. Prope extremas lineas cardines horizontis nota. In circumferentia a punctis ortus et occasus lineae longioris incipe azimuthorum supputationem; azimuth australia ad boream versus numera, borealia in austrum versus, postquam singulos quadrantes in 90 gradus dividisti nigro vel rubro atramento, ut divisionis vestigia deleri possint. Et circulum similiter.\Ln{10} Sed ambas circuli diametros, quae sunt duae lineae memoratae, marmori incide, ut earum vestigia remaneant. Supra omnes directiones horarum Cancri litteram M scribe, supra directiones horarum Capricorni litteram L; numeros horarum locis in quae umbrae incidunt nota, ab occasu incipiens; demum in longitudine et latitudine tabulae duc lineas inter puncta horarum et umbrarum. Urbem Mekkah in tractu orientali et australi pone; arcum latitudinis inter \Ln{15}utrasque urbes contentum MK appella; eandem quantitatem in tractu occidentali sume, et per utrumque punctum K\PrNote{1}{138}{Cod. K, M.} lineam parallelam ad lineam ortus et occasus describe. [Deinde sume arcum longitudinis qui inter duas urbes intercedit, eumque a binis punctis meridiei ad orientem versus signa, et NH appella; per duo puncta N duc lineam lineae meridianae parallelam;]\PrNote{2}{138}{Pro his verbis quae uncis inclusi, codex et Plato tantum habent: « super arcum qui inter eas est NH signa, et super .... ».} locum intersectionis duarum linearum T [appella]. Linea ETP est directio Mekkah. Sit autem \Ln{20}ES longitudo stili, quem pones erectum in centro E. Haec explicanda erant. — Tabulas etiam confecimus, in quibus directiones, umbras et altitudines horarum Capricorni et Cancri ad latitudinem 36° 0′ describuntur\PrNote{3}{138}{Fol. 240,r. — Cfr. pag. 135, adn. 1.}.

Sciothericum erectum, cuius erecta superficies meridiem prospicit, eodem modo quoad directiones construitur; nam umbrae tantum variant, ut in capite de cognitione umbrae erectae\PrNote{4}{138}{Cap. X, p. 22-23.}\Ln{25} diximus. Sciotherico igitur ad quantitates umbrae stantis confecto, et eius superficie erecta in linea ortus et occasus posita, necessarie superficies tabulae meridiem prospiciet, se ab ortu ad occasum protendens; pars amplior versus terram, angustior versus caelum erit. Notum est in hoc sciotherico umbram omnium longissimam in initio Cancri haberi, brevissimam in initio Capricorni. Stilus complectatur 12 e partibus regulae qua umbram metitus es; \Ln{30}ita poteris e loco incidentiae extremitatis umbrae super lineas horarum cognoscere horas temporales transactas diei. — Plurimis modis variisque instrumentis horae deprehenduntur; sed haec duo instrumenta, si Deus vult, omnium quibus usus sum certissima et commodissima sunt.
\UnitHead{Caput LVII}{57}{\Ar{209}Libri conclusio: de constructione globi caelestis, quadrantis muralis et triquetri, quae ad perficiendas observationes inserviunt\PrMark{5}.}{}{Caput LVII. Libri conclusio: de constructione globi caelestis, quadrantis muralis et triquetri, quae ad perficiendas observationes inserviunt.}\PrText{5}{138}{Platonis versio, ut typis impressa et in codice Parisiensi 7266 exstat, omnia omittit quae descriptionem quadrantis (p. 142) praecedunt; titulus capitis est: « Cap. LVII et ultimum huius libri, De compositione duorum instrumentorum, videlicet quadrati, et alhidadae sive regularum etc. pro observationibus etc. utilium ». Sed Platonis codex Mediolanensis, ubi hoc caput alia eademque pessima ac vix legibili manu exaratum est, considerationes generales et descriptionem globi caelestis praebet, sed multis, ut videtur, lacunis; capitis titulus est « In perfectione libri ».}

Dicit [auctor]: Causae rerum, et fundamenta calculi geometricis rationibus probata, quae \Ln{40}in libro nostro memoravimus et descripsimus, semper manent immutata, nec eorum status unquam in dubium vocari potest; sed in iis rebus metiendis et observandis possibile est aliquid \Nal{139}inveniri, quod maius aut minus vero sit. Si haec quantitas, sensibili modo veram excedens vel ab ea decrescens, dividatur per longum temporis spatium, error fiet minor; at per tempus breve, error, licet parvus sit, crescet\PrNote{1}{139}{Cfr. \textit{Almag.} III, 2 (ed. Halma, t. I, p. 159).}. Si error e divisione et collocatione instrumenti oritur, eodem instrumento eodem modo posito rursus observans, iterum eundem errorem invenies; \Ln{5}si autem e divisione tantum provenit, collocatio instrumenti mutata potest optima esse, at divisionis error ut antea manere, qua re, altero instrumento adhibito, differentia appareat.

Fit quoque interdum ut progressu temporis instrumentum in amplitudine, iuncturis, curvaturis et similibus aliquid variationis accipiat; error tunc maior vel minor erit, prout maiores vel minores fuerint perturbationes illae\PrNote{2}{139}{Cfr. \textit{Almag.} l. l. (ed. Halma, t. I, p. 155).}. Post hoc, si quis optima et indubia dimensione \Ln{10}[caelestia] metiatur, in intervallo inter utrasque observationes nonnisi primum errorem faciet, si ut antea operatus erit. Res igitur quae hac via deprehenduntur sunt verae, cum earum dimensio fiat duobus optimis et bene aptatis instrumentis, aut uno optimo instrumento quod a pristino statu nequaquam mutatum sit. Licet infirma hominum natura veritatem rerum ita non attingat ut virtualiter potest, error tamen parvus ac insensibilis fit si diligentia et circumspectio\Ln{15} praesertim in longis temporis spatiis adhibeantur; opem auxiliumque ferunt bona indoles, sedulus animus, acuti oculi, attenta mens, maxima constantia in rebus, etsi haec omnia attingere difficile est. Id contra impediunt parva patientia, cupido gloriae, amor gratiarum regum; tunc \Ar{210}enim homo ea vult statim consequi quae brevi tempore cognoscere impossibile est, aut ea quae, ob earum naturam ipsam, nulli homini addiscere unquam datum erit.

\Ln{20}Quoniam ad hunc nostri libri locum pervenimus, explicabimus, Deo volente, instrumentum ad similitudinem sphaerae celestis confectum, et \textit{bayḍah} « ovum » appellatum, nec non duo alia instrumenta ad observationes faciendas.

\textbf{Constructio instrumenti ad similitudinem sphaerae caelestis, in quo stellae} \textbf{aetheris signantur; ipsum \Name{bayḍah} « ovum » appellatur.} — Dicit [auctor]: Globum \Ln{25}cupreum bene rotundum, expolitae superficiei, tornatum et cuiusvis magnitudinis sume; in eo duos polos, per diametrum oppositos, incide, inter quos superficiem globi in duo hemisphaeria divide, et lineam quae hemisphaeria separat in quatuor partes; singulos quadrantes puncto nota. Punctorum quodvis centrum pone, ut circulum primo aequalem describas, qui per primos polos globi transeat et primum circulum in duas dimidias partes dividat; unum e quadrantibus\Ln{30} primi circuli in 90 gradus divide, et ex eo quantitatem obliquitatis eclipticae, idest 23° 35′, sume. Deinde hos gradus e gradibus quadrantis circino accipe; et alteram extremitatem in alterutro polo ponens, alteram extremitatem verte ad secundum circulum, cuius polus est quoddam punctorum; loco intersectionis punctum signa. Idem fac in altero polo, sed in partem contrariam procedens, ut duorum punctorum alterum alteri de diametro opponatur.\Ln{35} Horum quodvis sume tanquam polum, circa quem, per medium inter haec puncta locum, circulum describe; provenient duae circumferentiae, se in duobus oppositis punctis mutuo secantes, quarum altera aequatorem, altera eclipticam effinget. Manifeste polus eclipticae sub aequatoris polo in septentriones versus consistit; circulus qui per polos [omnes] transit erit circulus Cancri et Capricorni; punctum eclipticae supra aequatorem erit initium \Ln{40}Cancri, sub aequatore initium Capricorni; denique duorum punctorum, in quibus ecliptica \Nal{140}et aequator mutuo se secant, alterum initium Arietis, alterum initium Librae. Signa zodiaci ad eorum successionis ordinem nota, singuli quadranti terna signa eiusdem magnitudinis tribuens; singula signa senas areolas, singulae areolae quinos gradus complectantur, qua re signum in 30 gradus divisum appareat, quorum numeri litteris alphabeti\PrNote{1}{140}{Quae apud Arabes etiam valorem numeralem habent.} in areolis signentur.\Ln{5} Postea comple divisionem circuli aequinoctialis in 360 gradus, in 72 areolas distributos; in quaque areola summam graduum scribe usque ad finem 360, a puncto initii Arietis numerationem\Ar{211} incipiens, ut haec apud idem punctum desinat, quod est finis duodecim signorum.

Loca stellarum fixarum, ad constellationes pertinentium, omnia vel partim, ut mavis, describe eo modo quem nunc docebo. Quantitatem latitudinis stellae circino sume ex aequatore; \Ln{10}extremitatum alteram in gradu [eclipticae] quem stella occupat pone, alteram versus partem latitudinis, et lineam levem describe, cuius vestigia in globo non imprimantur. Postea extremitates alterius circini aperi ita ut quadrantem circumferentiae globi complectantur; alteram in quadratura scilicet 90° gradibus a gradu [longitudinis] stellae in ecliptica ponens, cum altera necessarie in gradum [longitudinis] stellae incides; hanc extremitatem versus lineam iam ob \Ln{15}latitudinem descriptam circina; locus intersectionis linearum erit centrum stellae, quam ibi nota. Similiter omnes stellas quas cupis in longitudine et latitudine indica. Ad singula signa circulum per polos eclipticae transeuntem describe, si vis, ut magis perspicua appareat divisio signorum; habebis ita duodecim circulos in superficie globi, qui per polos eclipticae transibunt et signa ab aliis separabunt.

\Ln{20}Postea duas armillas aequales, cupreas sume, quae habeant superficies ad angulos rectos, incurvationem et latera optime confecta, crassitudinem pollicis, latitudinem necessariam ne abrumpantur; earum amplitudo diametrum globi aequet, ut globus in iis ad unguem volvatur. Postea duas alias armillas sume, quarum altera crassitudinem ut $\qfrac{1}{3}$ priorum, altera vero ut $\qfrac{2}{3}$ habeat; ut, si minor intra maiorem ponatur, una armilla appareant. Itaque partem internam\Ln{25} minoris circino fac ut internam armillarum priorum, externam ut oportet; maioris autem partem internam ut externam minoris, et externam ut externam duarum priorum.

Quintam armillam etiam sume, cuius pars interna aequet externam duarum priorum, externa autem ut oportet sit; intra eam igitur duae priores armillae ad unguem volvantur, absque vacillatione aut perturbatione. Earum superficies autem aequales sint. Una duarum \Ln{30}armillarum priorum horizontem effingat; eam, reliquasque armillas, divide in quatuor partes \Ar{212}aequales, et singulos quadrantes in 18 areolas quinos gradus complectentes, ita ut in quadrantem 90 gradus incidant. In areolis numerum graduum litteris alphabeti scribe, numerationem ab uno quadrantum incipiens et in utrumque latus versus usque ad finem 90 perficiens; similiter in quadrante opposito fac, ut nonagesimos gradus, qui quater in armilla scribi deberent, in \Ln{35}duo loca tantum armillae incidere facias apud extremitatem cuiusque quadrantis. In altero locorum ubi 90° habentur, punctum boreale nota; in altero opposito, punctum australe.

In quovis quadrante armillae minoris punctum statue polum borealem esse, et eius oppositum polum australem; his duobus locis armillam in medio eius latitudinis et crassitudinis perfora, similiterque perfora ambos aequatoris polos in globo. Tunc in ea minore armilla globum\Ln{40} fige, illis duobus locis ponens duos clavos limatos ad externam armillae superficiem, ut globus circa polos aequatoris volvatur. — Alteram armillam, qua minor continetur, in 360 gradus in 72 areolas distributos divide, atque, ut supra fecimus, litteris alphabeti numeros signa; ex iis quae in areolas incidunt magnae sint ut oram armillae tangant, quae vero in circulum horizontis cadunt sint $\qfrac{2}{3}$ huius magnitudinis. Numerationem ut supra fac, qua re \Nal{141}nonagesimus gradus duobus locis oppositis, bis in singulo loco habeatur. A loco unde numerare incepisti versus partem inferiorem armillae procedens, duc incisionem quae in armillam ipsam dimidia crassitudine penetret, et lata sit ut armilla horizontis. Haec incisio sit in parte externa armillae; incisionem similem in loco opposito fac. Postea in latere interno armillae \Ln{5}horizontis incisuram duc profundam ut est incisio alterius armillae atque armilla minor; eam ab utraque parte lineae boreae et austri protrahe, latitudine armillae quae prima incisa est. Supra globum postea armillarum alteram alteri apta; ita superficies circuli horizontis hemisphaerium superius globi terminabit, latitudo armillae versus hemisphaerium inferius erit, et ubicumque a superficie armillae horizontis ad caput fornicis\PrNote{1}{141}{\textit{Qubbat al-arḍ} « fornix Terrae » vel tantum \textit{al-qubbah} « fornix » (Italice \textit{cupola}) est locus quo circulus aequinoctialis secatur circulo meridiano per medium hemisphaerium terrestre habitabile transeunte. Cfr. caput VI, p. 17, l. 22 (ibique adn. \textbf{\textit{b}}).} exstabunt 90 gradus.

\Ln{10}Externae parti armillae horizontis, ab utroque latere lineae ortus occasusque, duas incisiones aequales et oppositas fac, quantitate dimidiae crassitudinis armillae; in parte interna alterius armillae adhuc restantis, aliam aequalem incisuram fac in duobus oppositis quadrantibus;\Ar{213} armillam demum pone super armillam horizontis, postquam in externa superficie armillae medii Caeli, ab utroque latere lineae fornicis et paxilli Terrae — qui fornici opponitur\Ln{15} — incisionem ut dimidiam crassitudinem superioris armillae fecisti, et in parte huius armillae interna, ab utroque latere duorum reliquorum quadrantum, incisuram ut illam atque ut crassitudinem armillae minoris in qua ambo poli sunt. His rebus perfectis, armilla perpendicularis ad armillam horizontis, per boream et austrum transiens, fiet armilla medii Caeli, et locus medius eius latitudinis erit linea medii Caeli; item altera armilla, quae secat omnem \Ln{20}regionem ab ortu ad occasum, terminabit partem sphaerae inter septentriones et meridiem positam, et in medio loco eius latitudinis erit linea ortus et occasus.

Quadrantes armillae maioris, intra quam reliquae armillae volvuntur, in 90 gradus in 18 areolas distributos divide; litteris alphabeti, ut supra fecimus, numerum graduum usque ad omnes 90° in areolis nota. In medio loco latitudinis foramen fac, quod a duobus lateribus \Ln{25}lineae quadrantis unde divisio incepta est progrediatur; super id, in sectione superiore armillae, ab utroque lineae latere incisuram fac longam ut quadrantem armillae. Fragmentum quadrilaterum cupri, magnitudine latitudinis armillae et latitudinis incisurae sume; in eius medio lineam rectam incide, ipsum in duas partes aequales dividentem; ipsum postea ab utroque lineae latere lima, inferiorem fragmenti partem rotundam et acuminatam faciens veluti clavum; \Ln{30}longum ita sit ut armillam pertranseat et extremitate inferiore acuminata superficiem globi tangat. In parte reliqua quadrilateri incide iuxta quantitatem profunditatis incisurae; quod autem super armillam eminet sit quantitate pollicis vel sicut oportet ut haec pars apparens altitudinem et radios indicet. Quando vis, hoc suo loco apta; postea hanc armillam colloca inter duo ligna, quae virga ferrea coniungenda sunt ad similitudinem poli astrolabii; habeat duas \Ln{35}extremitates acuminatas, ad quas fora, in medio latitudinis, armillam medii Caeli et armillam lineae ortus occasusque. Armilla igitur in sustentaculis horum duorum polorum, quae equulo in polo astrolabii (\Go{la-A57a}{\textit{a}}) infixo respondent, ad boream et austrum versus movebitur; sustentaculum superius fac ad similitudinem ansae vel annuli, cui globus, quasi astrolabium, suspendi possit. Ambas polorum extremitates cura ut in duobus iis foraminibus fortiter sint infixae; armilla \Ln{40}itaque suo loco firma maneat et circa polos ad ortum et occasum volvatur. In armilla maiore incisuram longam ut extremitatem poli fac, qui in foramen intrat; cum igitur bene suo loco aptata sit, fragmento cupri, locum implenti, eam firma ne, Deo volente, a loco suo declinet (\Go{la-A57b}{\textit{b}}).

\Nal{142}Si quolibet Terrae loco vis altitudinem cognoscere, polum borealem aequatoris, in minore armilla signatum, supra horizontem borealem tantum extolle quanta est latitudo loci; eum tunc firma in hac positione. Indicem radiorum et altitudinis suo loco apta, et globum tuis manibus, quasi esset astrolabium suspende; indicem verte ad Solem in quadrante horizontis \Ln{5}quem Sol occupat, et armillam ad boream et austrum volve usque quo index sibi ipsi obumbret,\Ar{214} quod fieri nequit nisi index sit in directione Solis. Gradum signorum quem Sol occupat deprehende; hunc gradum versus quadrantem Solis volve, et armillam tunc firma; gradus quadrantis supra circulum horizontis exstantes erunt quantitas altitudinis. Cum armillam versus gradum [longitudinis] Solis movemus, eam et gradum Solis movere non desinamus usque quo \Ln{10}extremitas acuta indicis, quae globum tangit, in gradum Solis in ecliptica signatum incidat; quod, ut diximus, non evenit nisi in loco sphaerae ubi Sol tunc est iuxta suam altitudinem supra horizontem. Quod cum contingit, sphaera nobis apparet secundum suum verum statum; arcus eclipticae quem armilla horizontis in oriente secat indicat gradum eo tempore ascendentem, quod autem eclipticae in occidente resecatur est gradus occidens. Locus eclipticae media \Ln{15}latitudine armillae medii Caeli sectus, est gradus culminans; eius nadir paxillus Terrae.

Si horas diurnas elapsas scire vis, deprehende arcum circuli aequinoctialis quem armilla percurrerit ab ascensione gradus Solis in globo ad ascensionem gradus tempore constituto ascendentis; hic arcus est pars sphaerae revoluta ab ortu Solis ad horam datam, et quindecim eius gradus unam horam aequinoctialem efficiunt. Hoc si per tempora horaria gradus Solis \Ln{20}dividis, horas temporales invenis.
\LFig{\begin{tikzpicture}[x=0.9931pt,y=-0.9931pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (245.00,229.00);
\draw[line width=1.07pt] (16.34,10.28) -- (227.48,9.15);  % the side BA of the plate
\draw[line width=0.95pt] (16.30,221.97) -- (228.47,220.95);  % the side DC of the plate
\draw[line width=0.95pt] (16.34,10.28) -- (16.30,221.97);  % the side BD of the plate
\draw[line width=0.83pt] (227.48,9.15) -- (228.47,220.95);  % the side AC of the plate
\draw[line width=0.87pt] (227.48,9.15) -- (94.28,143.07);  % the line from A through the arc at 45 degrees
\draw[line width=1.04pt] (74.09,150.36) -- (67.24,157.42);  % the sighting block, the side from the arc to its outer corner
\draw[line width=0.96pt] (67.24,157.42) -- (80.37,170.97);  % the sighting block, its outer side
\draw[line width=0.96pt] (80.37,170.97) -- (87.41,163.48);  % the sighting block, the side from its outer corner to the arc
\draw[line width=0.87pt] (80.44,156.90) -- (73.48,163.86);  % the line from A inside the sighting block
\draw[line width=3.23pt] (42.29,10.14) arc[start angle=178.92,end angle=90.70,radius=187.35];
\draw[line width=0.79pt] (37.95,10.16) arc[start angle=179.24,end angle=90.15,radius=190.93];
\draw[line width=0.96pt] (23.27,10.24) arc[start angle=179.24,end angle=89.94,radius=204.98];
\draw[line width=0.50pt] (17.73,10.27) arc[start angle=179.05,end angle=90.06,radius=210.98];
\draw[line width=0.70pt] (224.70,211.72)--(224.58,217.72) (221.23,211.62)--(221.01,217.62) (217.27,211.44)--(216.93,217.43) (213.78,211.22)--(213.35,217.20) (210.34,210.94)--(209.81,216.91) (207.22,210.63)--(206.59,216.60) (203.62,210.22)--(202.88,216.18) (199.70,209.70)--(198.85,215.64);
\draw[line width=0.70pt] (196.20,209.17)--(195.25,215.09) (192.86,208.61)--(191.81,214.51) (189.23,207.93)--(188.08,213.82) (185.86,207.24)--(184.60,213.10) (182.32,206.45)--(180.96,212.29) (178.98,205.64)--(177.53,211.47) (175.80,204.82)--(174.25,210.62) (172.51,203.91)--(170.87,209.68);
\draw[line width=0.70pt] (168.84,202.83)--(167.08,208.57) (165.38,201.74)--(163.52,207.45) (161.89,200.57)--(159.94,206.25) (158.62,199.41)--(156.57,205.05) (155.67,198.32)--(153.54,203.92) (152.33,197.01)--(150.10,202.58) (148.73,195.53)--(146.39,201.05) (145.50,194.13)--(143.07,199.61);
\draw[line width=0.70pt] (142.47,192.75)--(139.94,198.19) (139.52,191.35)--(136.91,196.76) (136.43,189.83)--(133.73,195.18) (132.90,188.01)--(130.10,193.31) (129.94,186.41)--(127.05,191.67) (124.01,183.02)--(120.94,188.18) (120.86,181.11)--(117.70,186.22) (117.59,179.05)--(114.34,184.09);
\draw[line width=0.70pt] (114.34,176.91)--(110.99,181.89) (111.76,175.14)--(108.33,180.07) (108.93,173.14)--(105.42,178.01) (106.21,171.15)--(102.62,175.96) (103.05,168.75)--(99.37,173.49) (100.27,166.55)--(96.51,171.23) (97.86,164.59)--(94.03,169.21) (95.13,162.28)--(91.22,166.84);
\draw[line width=0.70pt] (92.36,159.86)--(88.37,164.34) (89.59,157.35)--(85.52,161.76) (87.09,155.00)--(82.95,159.34) (84.92,152.90)--(80.72,157.18) (82.19,150.16)--(77.90,154.36) (79.55,147.42)--(75.19,151.53) (77.20,144.88)--(72.77,148.92) (75.01,142.44)--(70.52,146.41);
\draw[line width=0.70pt] (72.54,139.58)--(67.97,143.47) (70.33,136.94)--(65.69,140.75) (68.18,134.28)--(63.48,138.01) (65.63,131.00)--(60.85,134.64) (63.73,128.47)--(58.90,132.03) (61.73,125.71)--(56.85,129.20) (59.86,123.03)--(54.91,126.44) (57.83,120.03)--(52.82,123.34);
\draw[line width=0.70pt] (55.78,116.88)--(50.72,120.10) (53.89,113.86)--(48.77,116.99) (52.15,110.95)--(46.98,114.00) (50.34,107.84)--(45.12,110.79) (48.70,104.88)--(43.43,107.75) (46.92,101.54)--(41.60,104.32) (45.37,98.51)--(40.00,101.19) (43.94,95.60)--(38.53,98.20);
\draw[line width=0.70pt] (42.44,92.40)--(36.99,94.91) (41.00,89.20)--(35.51,91.61) (39.47,85.61)--(33.93,87.92) (38.11,82.28)--(32.53,84.49) (36.99,79.39)--(31.38,81.52) (35.80,76.17)--(30.16,78.21) (34.58,72.66)--(28.89,74.59) (33.47,69.32)--(27.76,71.15);
\draw[line width=0.70pt] (32.52,66.27)--(26.78,68.01) (31.45,62.63)--(25.68,64.26) (30.58,59.44)--(24.78,60.98) (29.69,55.99)--(23.87,57.43) (28.80,52.23)--(22.95,53.56) (28.03,48.71)--(22.16,49.94) (27.38,45.44)--(21.49,46.57) (26.79,42.22)--(20.88,43.25);
\draw[line width=0.70pt] (26.19,38.64)--(20.26,39.58) (25.65,34.99)--(19.71,35.82) (25.22,31.70)--(19.26,32.43) (24.82,28.22)--(18.86,28.85) (24.51,25.02)--(18.54,25.55) (24.22,21.38)--(18.24,21.81) (23.99,17.63)--(18.00,17.95) (23.84,14.24)--(17.84,14.46);
\draw[line width=0.74pt] (211.44,197.73)--(210.18,211.72) (195.17,195.56)--(192.72,209.39) (179.16,192.00)--(175.52,205.57) (163.05,186.91)--(158.23,200.11) (148.02,180.68)--(142.09,193.42) (133.23,173.00)--(126.21,185.18) (119.28,164.14)--(111.24,175.66) (106.28,154.21)--(97.28,165.01);
\draw[line width=0.74pt] (94.29,143.33)--(84.41,153.32) (82.71,130.80)--(71.98,139.86) (72.69,117.84)--(61.22,125.96) (63.80,104.07)--(51.68,111.17) (56.16,89.63)--(43.47,95.67) (49.74,74.52)--(36.59,79.45) (44.63,58.85)--(31.10,62.62) (40.90,42.82)--(27.09,45.41);
\draw[line width=0.74pt] (38.58,26.71)--(24.60,28.12);
\node[rotate=-266.7] at (30.99,17.86) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{9.12pt}{6.62pt}{5}};
\node[rotate=-261.8] at (32.40,35.76) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{8.27pt}{6.62pt}{10}};
\node[rotate=-256.9] at (35.93,52.93) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{8.45pt}{6.62pt}{15}};
\node[rotate=-251.9] at (40.52,69.00) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.41pt}{6.62pt}{20}};
\node[rotate=-247.0] at (46.33,84.86) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.95pt}{6.62pt}{25}};
\node[rotate=-242.1] at (53.59,100.25) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.21pt}{6.62pt}{30}};
\node[rotate=-237.2] at (62.13,114.69) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.73pt}{6.62pt}{35}};
\node[rotate=-232.3] at (71.83,128.28) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{9.30pt}{6.62pt}{40}};
\node[rotate=-227.2] at (82.81,141.08) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.68pt}{6.62pt}{45}};
\node[rotate=-222.2] at (95.50,153.61) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{9.96pt}{6.62pt}{50}};
\node[rotate=-217.4] at (108.66,164.86) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.95pt}{6.62pt}{55}};
\node[rotate=-212.4] at (122.71,174.71) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.38pt}{6.62pt}{60}};
\node[rotate=-207.4] at (137.48,183.06) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.38pt}{6.62pt}{65}};
\node[rotate=-202.5] at (153.85,190.80) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.64pt}{6.62pt}{70}};
\node[rotate=-197.5] at (169.78,196.33) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{11.33pt}{6.62pt}{75}};
\node[rotate=-192.5] at (185.46,200.44) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.28pt}{6.62pt}{80}};
\node[rotate=-187.6] at (202.54,203.37) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.63pt}{6.62pt}{85}};
\node[rotate=-182.6] at (219.81,204.79) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{10.00pt}{6.62pt}{90}};
\node at (4.19,5.64) {\normalfont\fontsize{11}{11}\selectfont \resizebox{6.58pt}{7.39pt}{B}};
\node at (239.81,5.46) {\normalfont\fontsize{11}{11}\selectfont \resizebox{6.03pt}{7.51pt}{A}};
\node at (4.24,223.18) {\normalfont\fontsize{11}{11}\selectfont \resizebox{6.62pt}{7.51pt}{D}};
\node at (240.37,222.94) {\normalfont\fontsize{11}{11}\selectfont \resizebox{6.84pt}{7.75pt}{C}};
\node at (31.45,100.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.21pt}{8.10pt}{G}};
\node at (136.70,205.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.40pt}{7.27pt}{K}};
\node at (65.59,167.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.52pt}{7.63pt}{H}};
\node at (73.19,156.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.34pt}{6.08pt}{L}};
\end{tikzpicture}}

Quotiescumque polum elevaveris, usque quo ad 90 gradus altitudinis perveneris, apparebunt tibi ambitus signorum et incrementa diei; item ascensiones signorum in omnibus regionibus nec non aliae res. In armilla horizontis, in eius triente\PrNote{1}{142}{Error pro « quadrante » videtur.} ad septentriones versus residuo, scribe \textit{ortus aestivos}, et in austrum versus, a parte lineae orientis, \textit{ortus hiemales}; similiter \Ln{25}a parte lineae occidentis, ad boream \textit{occasus aestivos} et ad austrum \textit{occasus hiemales}; hoc \Ar{215}modo necessarias directiones ascensionum et occasuum cognosces. — Si gradum Solis volvis, index autem in sua positione manens Solem prospicit, \Ln{30}etiam armilla medii Caeli lineam meridianam prospiciet. \textbf{Haec est imago quadrantis muralis de quo nunc est dicen-}
\LDisp{}{\textbf{dum}\PrMark{2}.}\PrText{2}{142}{Est \Gr{τεταρτημόριον} \Name{Ptolemaei}, \textit{Almag.} I, 11 (ed. Halma, t. I, p. 47-49).}

\Ln{35}Dicit [auctor]; Tabulam cupream vel lapideam vel ligneam, quae formam quadratam habeat, et cuius latus duos cubitos\PrNote{3}{142}{V. adn. 3, pag. 144.} complectatur, sume; quo maior eo exactior erit. Sit igitur tabula\Ln{40} ABCD; eius punctum A centrum ponens, quantitate AB, AC\PrNote{4}{142}{Pro AB, AC, cod. ABC.} arcum BC quadrantis describe, quem, lineis \Nal{143}per centrum transeuntibus, in 90 gradus divide; in intervallo unius gradus quot minuta putes nota. Superficies quadrati sit expolita, plana, nusquam declinans sive vacillans, ut divisiones bene fieri possint. Deinde duos stilos cupreos, eiusdem magnitudinis, rotunde tornatos, et acutos sume; quorum alterum in A, alterum in C\PrNote{1}{143}{Cod. B; similiter in linea sequenti.} fige. Item, prius quam lineam meridianam\PrNote{2}{143}{Cod., in cuius figura prope B littera E, prope D littera F legitur, perperam, ut Plato, addit: « quae est linea EF ». Linea meridiana nonnisi AB esse potest, ut infra auctor ipse dicit.} \Ln{5}invenias, filum perpendiculi ab extremo stilo A mitte usque ad extremum stilum C, ut procul dubio scias superficiem et collocationem tabulae nusquam declinare. Superficies in qua lineae et divisiones notatae sunt, ortum prospiciat; latus AB sit austri\PrNote{3}{143}{Cod. « qiblae ». AB est linea a borea ad austrum.} directio. Umbram tempore meridiano observa, et locum ex divisionibus quadrantis in quem umbra stili A singulo quoque die incidit nota. Postea fragmentum cupreum H, cuius curvatura arcui BC conveniat, \Ln{10}sume; per medium eius locum H lineam describe, atque fragmentum ipsum sub umbrae loco ita pone ut certissime indicet locum umbrae, et linea H sit in centro latitudinis umbrae stili. Hoc modo gradus et minuta incidentiae umbrae nota; item maximam distantiam zenithalem Solis aestate et hieme. Sit G terminus aestivus, K terminus hiemalis; arcus KG erit arcus inter duo solstitia, cuius locus medius est L; Sole igitur per punctum aequinoctii vernalis \Ar{216}\Ln{15}aut autumni transeunte, umbra stili A in punctum L arcus BC incidet. Hoc modo, si Deus vult, distantia zenithalis et altitudo Solis super horizontem deprehenditur quotidie; apud Deum auxilium reperitur. Necesse etiam est latera tabulae, Deo volente, aequalia et ad angulos rectos esse.
\LCenter{\textbf{Haec est imago triquetri}\PrNote{4}{143}{Triquetrum seu regula parallactica ab Al--Battānī semper « alhidada longa » appellatur. Est \Gr{ὄργανον παραλλακτικόν} \Name{Ptolemaei} \textit{Almag.} V, 12 (ed. Halma, t. I, 328-332).}.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (223.50,248.00);
\draw[line width=1.40pt] (45.13,40.23) circle[radius=3.30];  % the ring at F
\draw[line width=1.36pt] (46.20,168.57) circle[radius=3.15];  % the ring at H
\draw[line width=1.07pt] (44.73,11.28) -- (46.79,223.20);  % the upright FG
\draw[line width=2.18pt] (44.96,223.20) -- (48.86,223.20);  % the foot of the upright at G
\draw[line width=1.16pt] (49.51,168.37) -- (216.75,100.94);  % the rule HM
\draw[line width=1.04pt] (217.50,104.29) -- (214.88,97.80);  % the bar at the end M
\draw[line width=0.99pt] (167.57,124.19) -- (165.25,118.44);  % the cross at 30 (K)
\draw[line width=1.06pt] (27.73,21.79) -- (132.53,134.89);  % the rule FL and its prolongation FN
\draw[line width=1.32pt] (27.69,213.89) -- (65.65,213.25);  % the base, side AD
\draw[line width=1.32pt] (28.11,233.56) -- (66.27,232.74);  % the base, side BC
\draw[line width=1.32pt] (27.69,213.89) -- (28.11,233.56);  % the base, side AB
\draw[line width=1.43pt] (65.65,213.25) -- (66.27,232.74);  % the base, side DC
\fill plot[smooth cycle,tension=0.5] coordinates {(65.06,62.07) (63.56,60.45) (63.70,60.35) (63.85,60.22) (64.00,60.08) (64.17,60.02) (64.34,59.94) (64.44,59.78) (64.54,59.62) (64.60,59.44) (64.74,59.30) (64.88,59.17) (65.02,59.03) (65.16,58.88) (65.28,58.73) (65.37,58.58) (65.53,58.50) (65.72,58.44) (65.86,58.31) (65.99,58.16) (66.06,57.99) (66.24,57.92) (66.41,57.85) (66.57,57.74) (66.73,57.66) (66.92,57.62) (67.12,57.62) (67.32,57.62) (67.48,57.52) (67.64,57.62) (67.84,57.62) (67.99,57.75) (68.05,57.93) (68.18,58.07) (68.28,58.23) (68.39,58.39) (68.40,58.58) (68.40,58.78) (68.40,58.98) (68.35,59.17) (68.21,59.30) (68.07,59.44) (68.02,59.63) (67.88,59.77) (67.73,59.89) (67.56,59.97) (67.42,60.11) (67.28,60.25) (67.14,60.38) (66.99,60.52) (66.94,60.70) (66.84,60.86) (66.72,60.98) (66.56,61.08) (66.36,61.10) (66.16,61.10) (65.99,61.03) (65.85,60.88) (65.82,60.74) (65.89,60.57) (66.00,60.41) (66.08,60.25) (66.14,60.06) (66.28,59.92) (66.46,59.86) (66.59,59.72) (66.60,59.52) (66.60,59.32) (66.50,59.18) (66.30,59.18) (66.12,59.24) (65.94,59.31) (65.80,59.44) (65.66,59.57) (65.52,59.72) (65.40,59.87) (65.39,60.07) (65.27,60.22) (65.13,60.36) (65.04,60.52) (64.93,60.67) (64.92,60.87) (65.03,61.03) (65.17,61.17) (65.35,61.23) (65.41,61.41) (65.52,61.56) (65.39,61.71) (65.25,61.85) (65.10,61.99)};  % a sight on FL, its printed outline
\fill plot[smooth cycle,tension=0.5] coordinates {(116.50,115.08) (116.30,115.10) (116.14,115.00) (116.05,114.84) (116.05,114.64) (116.05,114.44) (116.11,114.26) (116.18,114.09) (116.30,113.94) (116.44,113.80) (116.63,113.75) (116.77,113.61) (116.90,113.46) (117.04,113.32) (117.13,113.16) (117.24,113.01) (117.38,112.87) (117.56,112.81) (117.71,112.67) (117.87,112.58) (118.02,112.47) (118.22,112.46) (118.42,112.46) (118.59,112.54) (118.78,112.58) (118.94,112.66) (119.13,112.72) (119.27,112.85) (119.40,113.00) (119.46,113.18) (119.61,113.31) (119.65,113.50) (119.65,113.70) (119.65,113.90) (119.64,114.10) (119.45,114.16) (119.31,114.29) (119.17,114.43) (119.00,114.51) (118.85,114.62) (118.68,114.70) (118.49,114.75) (118.34,114.82) (118.33,114.62) (118.33,114.42) (118.33,114.22) (118.33,114.02) (118.31,113.82) (118.18,113.68) (118.03,113.78) (117.87,113.90) (117.71,113.99) (117.57,114.12) (117.38,114.18) (117.26,114.33) (117.19,114.50) (117.04,114.64) (116.90,114.78) (116.77,114.92) (116.59,114.99)};  % a sight on FL, its printed outline
\fill plot[smooth cycle,tension=0.5] coordinates {(116.86,117.00) (116.71,117.13) (116.56,117.27) (116.42,117.40) (116.28,117.35) (114.75,115.63) (114.90,115.50) (115.04,115.36) (115.19,115.23) (115.39,115.22) (115.59,115.22) (115.78,115.25) (115.92,115.39) (116.05,115.54) (116.12,115.71) (116.17,115.89) (116.17,116.09) (116.29,116.24) (116.47,116.30) (116.65,116.24) (116.77,116.09) (116.78,115.89) (116.89,115.74) (116.97,115.57) (117.11,115.43) (117.27,115.34) (117.47,115.34) (117.63,115.25) (117.82,115.22) (117.97,115.31) (117.97,115.51) (117.97,115.71) (117.95,115.91) (117.81,116.05) (117.66,116.18) (117.51,116.30) (117.35,116.39) (117.16,116.42) (116.99,116.51) (116.89,116.66) (116.89,116.86)};  % a sight on FL, its printed outline
\draw[line width=0.89pt] (146.75,128.59)--(145.75,126.39) (154.16,125.60)--(153.63,124.14) (174.20,117.52)--(173.53,116.14) (182.31,114.25)--(181.54,112.77) (186.23,112.67)--(184.98,110.51) (193.69,109.67)--(192.99,108.22) (198.18,107.86)--(197.56,106.46);
\draw[line width=0.94pt] (130.21,135.26)--(129.55,133.83) (134.52,133.52)--(133.60,132.08) (189.95,111.17)--(189.34,109.80) (205.87,104.76)--(204.82,102.39) (213.84,101.54)--(213.22,100.15);
\draw[line width=0.99pt] (118.58,139.95)--(117.89,138.64) (138.66,131.85)--(137.95,130.36) (142.96,130.12)--(142.23,128.82) (162.02,122.44)--(161.30,120.93) (178.22,115.90)--(177.63,114.49) (201.98,106.32)--(201.49,104.82) (209.81,103.17)--(209.16,101.84);
\draw[line width=1.04pt] (126.34,136.82)--(125.04,134.50) (150.26,127.18)--(149.66,125.77) (158.28,123.94)--(157.49,122.53);
\draw[line width=1.14pt] (54.23,165.89)--(53.66,164.54) (70.25,159.43)--(69.52,158.16) (102.68,146.36)--(102.23,144.94) (106.71,144.74)--(105.60,142.26) (122.39,138.41)--(121.84,136.98) (170.09,119.18)--(169.41,117.98);
\draw[line width=1.19pt] (114.09,141.76)--(113.70,140.29);
\draw[line width=1.24pt] (66.34,161.01)--(65.30,158.41);
\draw[line width=1.29pt] (58.18,164.30)--(57.63,162.92) (86.71,152.80)--(85.57,150.42) (90.66,151.20)--(89.89,149.79) (94.62,149.61)--(93.97,148.17) (110.24,143.31)--(109.58,141.98);
\draw[line width=1.34pt] (62.47,162.57)--(61.81,161.14) (98.91,147.88)--(98.11,146.46);
\draw[line width=1.39pt] (82.54,154.48)--(82.01,152.95);
\draw[line width=1.44pt] (78.41,156.14)--(78.05,154.71);
\draw[line width=1.54pt] (74.11,157.88)--(73.69,156.34);
\node at (21.62,21.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.74pt}{7.51pt}{N}};
\node at (51.11,32.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.77pt}{7.74pt}{F}};
\node at (53.22,174.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.63pt}{7.62pt}{H}};
\node at (53.30,223.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.58pt}{8.70pt}{G}};
\node at (22.49,209.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{7.86pt}{A}};
\node at (70.50,208.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.99pt}{7.74pt}{D}};
\node at (24.56,239.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.63pt}{7.51pt}{B}};
\node at (68.87,237.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{8.10pt}{C}};
\node at (167.58,129.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{7.98pt}{K}};
\node at (132.55,141.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.29pt}{7.62pt}{L}};
\node at (216.15,109.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.41pt}{7.51pt}{M}};
\node at (64.99,154.93) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.32pt}{6.67pt}{5}};
\node at (83.02,147.80) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{3.42pt}{5.60pt}{1}};
\node at (86.20,146.48) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.64pt}{6.08pt}{0}};
\node at (103.17,139.52) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{2.93pt}{5.84pt}{1}};
\node at (106.34,138.32) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.78pt}{6.79pt}{5}};
\node at (120.97,132.57) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.58pt}{6.31pt}{2}};
\node at (124.54,130.83) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{3.92pt}{5.72pt}{0}};
\node at (142.43,123.58) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{5.47pt}{6.08pt}{2}};
\node at (146.79,121.66) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.78pt}{6.31pt}{5}};
\node at (162.18,115.55) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.78pt}{6.55pt}{3}};
\node at (166.07,113.57) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.21pt}{6.20pt}{0}};
\node at (181.75,107.34) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.48pt}{6.20pt}{3}};
\node at (186.14,105.36) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.48pt}{6.79pt}{5}};
\node at (202.41,98.28) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.59pt}{5.48pt}{4}};
\node at (206.69,97.02) {\normalfont\fontsize{8}{8}\sffamily\selectfont \resizebox{4.35pt}{6.08pt}{0}};
\end{tikzpicture}}

\Ln{20}Dicit [auctor]: Tres regulas ligneas et planas, superficies quadrilateras habentes, sume; per medium locum cuiusque regulae lineam duc longam ut totam superficiem. Ad repraesentandas lineas quae per media \Ln{25}loca regularum FG, FL, HM transeunt, hanc figuram pone. Punctum H sit in linea regulae FG; linea FH longitudinem quinque cubitorum habeat; reliqua linea HG regulae lapidi vel columnae firmissime sit infixa, ut \Ln{30}nusquam moveatur et vacillet. — Secundam regulam, omnium minimam, sume, cuius linea FL lineam FH aequet; super eam, in eius latitudine quae per superficiem regulae FG transit, pone et superficiei regulae\Ln{35} firmissime apta duas pinnulas cupreas aequales et in medio loco perforatas, ut sunt pinnulae astrolabii\PrNote{5}{143}{Pinnulae scilicet quae sunt pars alhidadae (dioptrae) in astrolabio.}. Earum alteram prope F, alteram prope L constitue. Postea has duas regulas\PrNote{6}{143}{Cod. « pinnulas ».} in F fora et coniunge inter \Nal{144}se polo\PrNote{1}{144}{I. e. axe. Cfr. adn. \textbf{\textit{a}} huius capitis.}, firmato quasi esset polus astrolabii, ut regulam FL ad libitum tuum in boream et austrum versus sine perturbatione movere possis.

Deinde lineam HK, regulae HM, aequalem fac lineae FH et lineae FL; eam in 30 partes, partes in quot minuta potes divide; similiter lineam residuam KM partire usque ad finem \Ar{217}\Ln{5}sinus arcus 45°, qua re partes totius lineae HM non excedent 42\textsuperscript{\textit{p}} $\qfrac{1}{2}$ circiter; reliquum regulae abscinde. Regulas FM et HM in puncto H duobus rotundis foraminibus, ad similitudinem duorum priorum, perfora, et eas inter se coniunge polo, firmato quasi esset polus astrolabii, ut regula HM ad libitum versus boream et austrum sine ulla perturbatione verti possit. In linea HM, hoc est in medio latitudinis loco regulae HM, in superficie superiore externa, incisionem\Ln{10} ut dimidiam regulae latitudinem per totam longitudinem duc; similiter in extremitate regulae FL incisuram ut dimidiam latitudinem regulae HM fac; postea extremitates quadraturae regulae FL paulatim in utraque parte retunde, ut facile et leviter possit supra lineam HM moveri ac volvi. Ob incisionem, facies duarum regularum una fient, nam altera super alteram non elevabitur, nec prominebit. Deinde columnam ABCD, in qua regula FHG est infixa, \Ln{15}verte usque quo linea BC eius perimetri quadratae in lineam meridianam incidat; a puncto autem F ad H versus perpendiculum ponatur, ut regula erecta ad angulos rectos appareat, et superficies regulae sit perpendicularis ad lineam meridianam atque prospiciat orientem. Ambae pinnulae in secunda regula positae, et divisiones regulae HM ortum quoque prospiciant; hae divisiones autem in longitudine dimidiae partis regulae, in cuius altera medietate \Ln{20}est incisio, notentur.

Cum Sol per lineam meridianam transit, regulam pinnulis praeditam verte ad septentriones et austrum, ut pinnula superior [inferiori] toti obumbret, et radii Solis, per foramen pinnulae superioris transeuntes, foramen inferioris intrent. Eodem tempore regulam HM porrige atque versus boream et austrum volve usque quo linea HM, in medio regulae incisa, cum \Ln{25}puncto L regulae FL cohaereat per duas incisiones quas fecisti. Numerum divisionum regulae HM, in quem punctum L incidit, quaere in tabula sinuum et in arcum converte; arcus duplicatus indicabit distantiam zenithalem Solis, si numeratio regulae inceperit a puncto H. Similiter si lineam HK in 60 partes, quae semidiametrum efficiunt, diviseris, et lineam KM [a 60\textsuperscript{\textit{p}}] ad finem 85\textsuperscript{\textit{p}}\PrNote{2}{144}{Plato 35\textsuperscript{\textit{p}}.} partitus eris, postea dimidium numerum incidentiae puncti L converteris in \Ln{30}arcum, arcus duplicatus erit praecedenti aequalis (\Go{la-A57c}{\textit{c}}).

\Ar{218}Observationes quae his regulis fiunt optimae sunt; proveniunt enim e circulo cuius diametrus 10 cubitos\PrNote{3}{144}{Cubiti varii sunt; ab astronomis adhibetur cubitus legalis (\textit{dhirā‘ shar‘iyyah}) vel communis (\textit{dhirā‘ al-‘āmmah}) vel iustae manus (\textit{dhirā‘ al--yad al-‘ādilah}) vel niger (\textit{dhirā‘ sawdā’}), 24 digitos complectens. Eius longitudo 0,493 metrorum; v. quae scripsi in \textit{Il valore metrico del grado di meridiano} \textit{secondo i geografi arabi}, Torino 1893, pag. 23-39 (= \textit{Cosmos di G. Cora}, ser. II, t. XI, p. 105-121).} complectitur. Item si longitudinem regulae FL duplam aut minorem duplo usque ad punctum N feceris, et pinnulam quae est prope F prope N posueris, distantia inter duas pinnulas maior fiet, et observatio certior. — His regulis altitudinem quocumque tempore \Ln{35}deprehendes, regulam FG firmiter columnae ABCD infigendo, ut ad omnes horizontis regiones in quibus Sol consistat verti possit. Item, si necessarium est, altitudinem Lunae vel alterius sideris cognosces, arcum distantiae zenithalis a 90°\PrNote{4}{144}{Plato 60°.} demendo; nam, si Deus vult, altitudo est complementum distantiae zenithalis\PrNote{5}{144}{Hic desinit versio Platonis tam in editionibus typis excusis quam in codicibus Parisiensibus; codicis Mediolanensis finem iam antea fecit titulus: « De compositione alhidadae per quam fiunt observationes », quem nihil sequitur.}.
\UnitHead{Caput A}{57A}{\Nal{145}\Ln{5}Caput de inveniendis per tabulas initiis annorum et mensium Arabum, quae ad chronologiam statuendam necessaria sunt {(\Go{la-AAa}{\textit{a}})}.\PrMark{1}}{}{Caput A. Caput de inveniendis per tabulas initiis annorum et mensium Arabum, quae ad chronologiam statuendam necessaria sunt (a).}\PrText{1}{145}{His litteris parva capita sequentia, quae tantum in textu Arabico Escurialensi leguntur et nullum numerum habent, distinxi.}

Dicit [auctor]: Signum anni aerae Arabicae, id est hegirae, in quo es, si deprehendere cupis, numero annorum hegirae, si 210 excedat, quoties potes 210 deme, et residuo tantum\Ln{10} utere; nam, singulis 210 annis [perfectis], annorum signa ad pristinum ordinem semper reveniunt\PrNote{2}{145}{Cfr. tabulam fol. 157,v.}. Annos ita repertos, addito anno in quo es si eius primus dies iam inceperit, quaere in columna annorum [ab hegira] collectorum, et signum eis respondens sume. Si numerum tuum in ea tabula non reperis, accipe signum numeri proxime inferioris in tabula notati; annos residuos quaere in tabula annorum singulorum, eorumque signum adde signo \Ln{15}antea reperto. Si summa numerum septem excedit, de ea 7 deme; remanebit signum anni quaesiti. Si contra tabula annorum singulorum uti necesse tibi non fuit, numero reperto sub annis [ab hegira] collectis semper unum adde; aut, si mavis, in tabula annorum collectorum annos praeter triginta quaere, in tabula annorum singulorum triginta, et quod ex utraque \Ar{219}tabula inveneris in unum collige. Ambae viae ad reperiendum signum tui anni ducunt. Numerum\Ln{20} repertum a die dominica proiice; exibit dies quo annus incipit, idest initium mensis al–muḥarram (\Go{la-AAb}{\textit{b}}).

Si initium alterius mensis scire cupis, huius mensis signum in tabula mensium quaere, ipsumque signo anni adde; excedente summa numerum septem, de ea 7 deme, et residuum a die dominica proiice; habebis initium mensis quaesiti. Hoc calculo utendum est ad inveniendos\Ln{25} motus stellarum in tabulis ad aeram Arabum descriptis; aliam rationem calculi ne adhibeas, si quid magis vel minus quam haec praebeat.

Si vis annos bisextiles Arabum cognoscere, annos hegirae divide per 30; si residuum divisionis 2, 5, 7\PrNote{3}{145}{Cod. 8.}, 10, 13, 16, 18\PrNote{4}{145}{Cod. 19.}, 21, 24, 26\PrNote{5}{145}{Cod. 27.}, 29 est, annus bisextilis habetur; alioquin non. Id, si Deus vult, in tabula ad invenienda signa singulorum annorum ostendam. Apud \Ln{30}Deum solum auxilium invenimus.
\UnitHead{Caput B}{57B}{\Ln{35}Caput de cognoscendis initiis mensium Romanorum ad aeram Dhū ’l-qarnayn, quae est per 28 dividenda, cum additione anni.}{}{Caput B. Caput de cognoscendis initiis mensium Romanorum ad aeram Dh\81\153 \9040\031l-qarnayn, quae est per 28 dividenda, cum additione anni.}

Dicit [auctor]: Si diem hebdomadae in quem initium cuiuslibet mensis Romani incidit \Ln{40}scire vis, annos aerae Dhū ’l–qarnayn, simul cum anno in quo ipse es licet unus dies tantum mensis aylūl inceperit, sume, iisque semper annum adde quasi radicem praeteritam\PrNote{6}{145}{Haec verba in codice corrupta; pro \AR{ماصلا}, quod nullum sensum praebet, lego \AR{ماضيا} « praeteritam ». Ita quoque pag. 146, adn. 5.}. De \Nal{146}summa quoties potes 28 deme\PrNote{1}{146}{In hac aera 28 annis perfectis, signa mensium eodem ordine reveniunt.}, ita ut residuum sit 28 aut minus quam 28; residuum in tabula annorum Romanorum singulorum quaere, et numerus ei in columna mensis quaesiti respondens erit signum illius mensis Romani. Hoc signum a die dominica proiice; numerus ita proveniens erit nomen primi diei mensis\PrNote{2}{146}{Cfr. tabulam fol. 158,r.}. — Primus dies aylūl\PrNote{3}{146}{I. e. Septembris; cfr. cap. XXXII, p. 67, adn. 1.} est initium anni. — \Ln{5}Annus bisextilis cognoscitur e nota quam a latere mensis subāṭ posita est; volente Deo, quartus quisque annus bisextilis est (\Go{la-ABa}{\textit{a}}).
\UnitHead{Caput C}{57C}{\Ar{220}\Ln{10}Caput de inveniendis per has tabulas aeris Arabum et Romanorum altera ex altera.}{}{Caput C. Caput de inveniendis per has tabulas aeris Arabum et Romanorum altera ex altera.}

Dicit [auctor]: Si ab aera hegirae aeram Romanorum cognoscere vis, tuos annos Arabicos quaere in prima columna annorum hegirae, et sume quod iis respondet ex annis, mensibus \Ln{15}et diebus Romanis in columna quae « anni Dhū ’l–qarnayn » inscribitur\PrNote{4}{146}{F. 158,v. et seqq.}; habebis annos, menses et dies aerae Dhū ’l–qarnayn transactos usque ad primum diem mensis al–muḥarram anni Arabici in quo es. [Hoc anni initium] in quem hebdomadae diem incidat ita cognosce: Numerum dierum hebdomadae qui, in columna « initio al–muḥarram » inscripta, respondet numero tui anni hegirae sume; ipse erit dies transactus mensis Romani iam in tabula reperti, et cum \Ln{20}chronologia in initio libri descripta conveniet.

Si alium mensem Romanum vis, initium tui mensis Arabici vide in quem hebdomadae diem incidat: scilicet numero dierum per quos initium al–muḥarram cognovisti, adde signum mensis Arabici dati, quod in tabula signorum mensium Arabum invenitur; summa numerum 7 excedente, 7 de ea deme; residuum a die dominica proiice, et habebis primum diem mensis \Ln{25}Arabici dati. Huius mensis dies elapsos cognosce; postea ab initio al-muḥarram usque ad diem datam procedens, numera dies mensium praeteritorum, alteri mensi 30 dies, alteri 29 tribuens; de horum dierum summa, una cum diebus mensis tantum incepti collecta, diem deme; residuo adde dies quos in tabula iam e mense Romano elapsisse inveneras. Hanc summam ab initio illius mensis Romani proiice, singulis mensibus dies ipsorum tribuens; dies mensis \Ln{30}ad quem pervenies erit dies in quo es e mense Romano anni Dhū ’l–qarnayn in tabula reperti;\Ar{221} sed si aylūl iam incepisse invenis, annis Dhū ’l–qarnayn in tabula repertis annum adde. Si annus est bisextilis, mensi subāṭ 29 dies tribue; annus bisextilis autem a notis positis in tabula signorum mensium Romanorum cognoscitur.

Similiter ab aera Romana deprehendes diem mensis et anni Arabici in quo es. In hac \Ln{35}tabula, e columna annorum Dhū ’l–qarnayn cognosce quot dies mensis Romani transierint, nam in ultimum diem elapsum incidet initium al–muḥarram tui anni hegirae. Postea dies residuos illius mensis Romani accipe, et iis adde dies elapsos post eum mensem usque ad diem datam; huic summae diem semper tanquam radicem praeteritam\PrNote{5}{146}{Cfr. pag. 145, adn. 6.} adde. Quod ita provenit, ab initio al–muḥarram proiice, singulis hegirae mensibus dies ipsorum tribuens; et dies ad \Ln{40}quem pervenies erit dies quaesitus ex anno Arabico in tabula invento; sed si numerando mensem al-muḥarram iam uno saltem die incepisse invenis, annis hegirae e tabula depromptis annum adde. Hoc calculo, si Deus vult, utendum est.
\UnitHead{Caput D}{57D}{\Nal{147}\Ln{5}Caput de praegressionibus, stationibus et regressibus planetarum, atque de eorum cursu in epicyclis.}{}{Caput D. Caput de praegressionibus, stationibus et regressibus planetarum, atque de eorum cursu in epicyclis.}

Dicit [auctor]: Saturnus a superiore parte epicycli 118 $\qfrac{1}{2}$ dies directus movetur; postea 2 $\qfrac{1}{2}$ + $\qfrac{1}{4}$ + $\qfrac{1}{8}$ [= 2 $\qfrac{7}{8}$] dies moratur, demum in suo itinere 135 $\qfrac{1}{3}$ + $\qfrac{1}{4}$ dies regreditur; \Ln{10}quo facto, ut antea moratur et progreditur usque quo ad superiorem epicycli partem redierit. Dies omnes quibus epicyclum totum percurrit sunt fere 378 dies et 2 horae. — Si eius anomalia aequata est a 0° ad 112° 45′\PrNote{1}{147}{Cod. 112° 44′. — Cfr. tabulas stationum fol. 223,v. et 224,r.; at de omnibus numeris huius capitis, quod spurium videtur, v. adn. \textbf{\textit{a}}.} ipse progreditur; deinde usque ad finem 115° 29′ moratur, postea ad finem 244° 31′ regreditur, usque ad finem 247° 15′\PrNote{2}{147}{Cod. 247° 14′.} rursus moratur, demum, si Deus vult, usque ad finem circumferentiae directus est.

\Ar{222}\Ln{15}Iupiter a puncto superiore epicycli 137 $\qfrac{1}{2}$ dies directus est, postea 3 $\qfrac{1}{4}$ + $\qfrac{1}{5}$ dies morans, et 117\PrNote{3}{147}{Cod. 116.} dies regrediens; deinde ut antea moratur et praegreditur, qua re 399\PrNote{4}{147}{Cod. 369.} diebus, detractis 2 horis, circiter epicyclum totum percurrit. — Eius anomalia aequata a 0° ad 124° 5′ exstante, ipse directus est; usque ad finem 127° 11′, morans; ad finem 232° 49′, retrogradus; ad finem 235° 55′\PrNote{5}{147}{Cod. 235° 0′.}, morans denuo; et ad finem circumferentiae rursus directus.

\Ln{20}Mars a puncto superiore epicycli 341 $\qfrac{1}{5}$ dies directus procedit, postea 25 $\qfrac{1}{3}$\PrNote{6}{147}{Cod. 24 $\qfrac{1}{3}$.} dies moratur, et 46 $\qfrac{2}{3}$ regreditur; denique ut antea moratur et praegreditur; itaque fere 780 — $\qfrac{1}{10}$\PrNote{7}{147}{Pro 780 codex verbis, non litteris, 700 habet; sed recte 780 litteris numeralibus superscribitur.} diebus epicyclum totum percurrit. — Eius anomalia aequata a 0° ad 157° 33′\PrNote{8}{147}{Cod. 167° 32′.} exstante, ipse directus est; usque ad finem 169° 14′, stans; usque ad finem 190° 46′, retrogradus, usque ad finem 202° 27′\PrNote{9}{147}{Minuta in cod. 26′.}, stans, demum usque ad circumferentiae finem directus.

\Ln{25}Venus a puncto superiore epicycli 269 $\qfrac{1}{6\times 2}$ dies praegreditur, 4\PrNote{10}{147}{Cod., verbis, 3.} dies moratur, 37 $\qfrac{4}{5}$ dies retrogradus manet; postea ut antea moratur et praegreditur, qua re epicyclum totum 583 $\qfrac{2}{3}$ + $\qfrac{1}{4}$\PrNote{11}{147}{Pro 583 cod., verbis, 483.} diebus percurrit. — Eius anomalia aequata a 0° ad 165° 53′ exstante, planeta directus est; ad finem 168° 21′, stans; ad finem 191° 39′, retrogradus; ad finem 194° 7′, rursus stans; denique ad finem circumferentiae, directus.

\Ln{30}Mercurius a puncto superiore epicycli 46 $\qfrac{1}{3}$ + $\qfrac{1}{4}$ dies praegreditur, 20 fere horas moratur, 21 $\qfrac{1}{10}$ dies retrogradus est, demum rursus ut antea moratur et praegreditur. Epicyclum igitur 115 $\qfrac{1}{2}$ + $\qfrac{1}{4}$ + $\qfrac{1}{8}$ [= 115 $\qfrac{7}{8}$] fere diebus percurrit. — Eius anomalia aequata a 0° ad 144° 40′ exstante, ipse directus est; ad finem 147° 13′, stans; ad finem 212° 47′, retrogradus; postea ad finem 215° 20′\PrNote{12}{147}{Minuta in cod. desunt.}, stans; et ad finem circumferentiae, directus. — Deus \Ln{35}haec melius scit (\Go{la-ADa}{\textit{a}}).
\UnitHead{Caput E}{57E}{\Nal{148}\Ar{223}\Ln{5}Caput de cognoscendis per tabulas, quas in fine libri posuimus, temporibus revolutionum annorum, eorumque ascendentibus, atque de incremento mediorum motuum planetarum in iis annis super pristinos \LDisp{}{motus medios.}}{}{Caput E. Caput de cognoscendis per tabulas, quas in fine libri posuimus, temporibus revolutionum annorum, eorumque ascendentibus, atque de incremento mediorum motuum planetarum in iis annis super pristinos motus medios.}

\Ln{10}Dicit [auctor]: Si momenta et ascendentia revolutionum annorum, eorumque incrementum in motibus mediis super pristinos motus medios scire vis, accipe annos integros\PrNote{1}{148}{Intelliguntur anni tropici, quorum quisque, iuxta al-Battānī, 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}} complectitur.} qui nativitati transierunt ab anno originis ad annum revolutionis; item locum medium et locum verum\PrNote{2}{148}{Seu longitudinem mediam et longitudinem veram, tempore originis.} Solis in origine cognosce. Numerum hunc annorum in columna, qua anni Romani [ab aera] collecti continentur, quaere\PrNote{3}{148}{Vide tabulam fol. 240,r.}; tempora ascensionalia ei, vel numero proxime in \Ln{15}tabula inferiori respondentia sume. Reliquos annos in tabula annorum singulorum quaere; tempora ascensionalia iis respondentia sume atque temporibus antea inventis adde. De summa, si 360° excedit, circumferentiam [i. e. 360°] deme; residuum per 15 divide ut horas aequinoctiales habeas, quas adde horis correctionis in origine. Si provenit summa 24 excedens, ab ea 24 deme, et diebus transactis mensis originis diem adde; si autem horarum summa est minor\Ln{20} quam 24, eam serva. Anno bisextili exstante et mense subāṭ iam elapso, de diebus transactis mensis deme diem; si contra annus non est bisextilis, nihil demi debet.

Postea Solem determina eo die illius anni; motus medius tunc erit ut pristinus motus medius tempore originis; eum aequatione corrige iuxta locum apogei solaris anno revolutionis; et si locus verus provenit ut primus, eum serva; si ab eo diversus, differentiam divide per \Ln{25}motum horarium inaequalem Solis, et horas exeuntes adde horis correctionis, si secundus locus est primo minor, aut ab iis deme, si maior. Horas correctionis ita repertas, in horas nychthemerōn inaequalium ut nunc dicam converte: Aequationem dierum in [tabula] sphaerae rectae descriptam\PrNote{4}{148}{Fol. 179,v. et seqq.} et longitudini Solis respondentem quaere; eam in horas aequinoctiales converte, quas horis correctionis adde; proveniunt horae momenti revolutionis. Iis, per quindecim divisis \Ln{30}adde ascensiones rectas gradus Solis; postea, ut soles, ascendens et medium Caelum cognosce.

Deinde quid numero annorum integrorum [tropicorum] respondeat in columnis motuum \Ar{224}Lunae et planetarum\PrNote{5}{148}{Fol. 239,v.} in annis revolutionis vide; incrementum Lunae, anomaliae Lunae et nodi adde ipsorum motibus mediis originis tempore; incrementum trium planetarum superiorum adde motibus mediis in origine, et deme de ipsorum anomalia pristina; incrementum Veneris \Ln{35}et Mercurii adde anomaliae originis. Motus medius Veneris et Mercurii est ut motus medius Solis. Si hoc feceris, ea, ut soles, corrige\PrNote{6}{148}{I. e. loca vera determina.}. Scias momenta revolutionum unum diem amittere centesimo sexto\PrNote{7}{148}{Cod. hic et infra 166; sed recte 106 legitur in cap. LIII, pag. 129.} quoque anno; quotiescumque igitur 106 anni praeterierint, de diebus mensis originis elapsis semper, si Deus vult, diem demes. Hoc autem in nativitatibus non evenit, sed tantum in vitis civitatum, dynastiarum et gentium, quarum revolutiones, Deo volente, \Ln{40}interdum opus est scire (\Go{la-AEa}{\textit{a}}).
\UnitHead{Caput F}{57F}{\Nal{149}\Ln{5}Caput de dirigendis, modo veritati proximo, gradibus a quolibet loco ad alterum quemlibet; et scias hanc esse directionem quam Ptolemaeus {\PrMark{1}} in profectione hilegii explicat, ascensiones in ea \textit{ǵuwīrāst} appellans; qua re dicit \textit{ǵuwīrāst} Capricorni i. e. ascensiones rectas, \Ln{10}et \textit{ǵuwīrāst} regionis i. e. ascensiones loci [obliquas]. Si Deus Optimus Maximus vult, [haec directio] est aequatio distantiae eorum \LDisp{}{[graduum] a paxillis.}}{}{Caput F. Caput de dirigendis, modo veritati proximo, gradibus a quolibet loco ad alterum quemlibet; et scias hanc esse directionem quam Ptolemaeus in profectione hilegii explicat, ascensiones in ea \81\365uw\81\053r\81\001st appellans; qua re dicit \81\365uw\81\053r\81\001st Capricorni i. e. ascensiones rectas, et \81\365uw\81\053r\81\001st regionis i. e. ascensiones loci [obliquas]. Si Deus Optimus Maximus vult, [haec directio] est aequatio distantiae eorum [graduum] a paxillis.}\PrText{1}{149}{Ut videtur, in \textit{Tetrabiblo} sive \textit{Quadripartito} III, 10 (III, 10-14 versionis Latinae Francofurti anno 1622 impressae).}

Dicit [auctor]: Si directionem gradus cuiuslibet ad quemcumque locum scire vis, ascensiones\Ln{15} rectas primi gradus a quo directionem incipere statuisti, deme de ascensionibus rectis secundi gradus ad quem directionem pervenire iubes; quod remanet \textit{primum residuum} appella. Postea ascensiones obliquas primi gradus de ascensionibus secundi in eodem climate deme; quod remanet \textit{secundum residuum} voca. Residuorum differentiam inveni, et utrum ad primum an ad secundum residuum pertineat cognosce; idque clare nota. Postea distantiam primi \Ln{20}gradus a paxillo qui est ante eum sume; si paxillus hic est decimus [i. e. paxillus medii Caeli], distantiam appella ab arcu semidiurno, eamque de residuorum differentia deme; quod remanet \textit{proventum} voca. Si differentia residuorum ad primum residuum pertinet, proventum de primo residuo deme; si ad secundum, eidem primo residuo proventum adde. Quod alterutra operatione\Ar{225} invenis est, si Deus vult, numerus graduum directionis.

\Ln{25}Si paxillus qui primum gradum praecedit est quartus [i. e. paxillus Terrae, \Gr{ὑπόγειον}], distantiam primi gradus ab eo ab arcu seminocturno appella; eam de residuorum differentia deme; quod remanet est \textit{proventum}. Hoc de primo residuo deme, si differentia ad primum residuum pertinet; si ad secundum, eidem primo residuo proventum adde; exeunt gradus directionis.

\Ln{30}Si paxillus qui primum gradum praecedit est ascendens, distantiam primi gradus ab eo compara arcui seminocturno\PrNote{2}{149}{Cod. « duplo arcui nocturno ».}, et secundum hanc proportionem sume quantitatem ex differentia residuorum; quod erit appella « \textit{proventum} ». Si secundum residuum est primo maius, proventum de secundo deme; si minus, secundo residuo adde proventum; habebis gradus directionis.

\Ln{35}Demum si paxillus primum gradum praecedens est septimus [i. e. paxillus occidentis, \Gr{δύσις}], distantiam primi gradus ab eo compara dimidio\PrNote{3}{149}{Cod. « duplo ».} arcui diurno, et hac ratione quantitatem sume ex differentia residuorum; habebis \textit{proventum}. Si secundum residuum est primo maius, de secundo proventum deme; si minus, ei proventum adde; exibit numerus graduum directionis, qui sunt gradus aequati, commixti ex ascensionibus rectis et ascensionibus obliquis (\Go{la-AFa}{\textit{a}}).
\UnitHead{Caput G}{57G}{\Nal{150}\Ln{5}Caput de cognoscendis ascensionibus rectis decadum graduum eclipticae, et de sinibus harum ascensionum, ut qualibet regione ascensiones signorum facile deprehendantur.}{}{Caput G. Caput de cognoscendis ascensionibus rectis decadum graduum eclipticae, et de sinibus harum ascensionum, ut qualibet regione ascensiones signorum facile deprehendantur.}

Ascensiones rectas decimi cuiusque gradus, cum praecedentibus in unum collecti, usque \Ln{10}ad finem 90° descripsimus, et apud eas notavimus sinus ascensionum\PrNote{1}{150}{Fol. 178,r.}. Cum ascensiones cognoscere velis, ut in parte anteriore libri [cap. XIII] ostendimus operare: sinum dimidii incrementi diei longissimi in ea urbe cognosce, eumque multiplica in sinus harum decadum \Ar{226}apud ipsas descriptos; productum in arcum converte; arcus erit argumentum diversitatis diei quod ad decades collectas pertinet. — Id in tabula posuimus ad omnia signa cum intervallo \Ln{15}decem graduum; nam hoc sufficit ad necessariam cognitionem ascensionum in ea urbe et in regionibus eiusdem latitudinis. Hoc deprehenditur e parva tabella posita sub quadrato ordinum declinationis signorum.
\UnitHead{Caput H}{57H}{\Ln{20}Caput [de motu synodico Lunae].}{}{Caput H. Caput [de motu synodico Lunae].}

Si vis motum horarium inaequalem Lunae ad supputandas syzygias cognoscere, praecisam\PrNote{2}{150}{Cfr. pag. 110, adn. 7.}\Ln{25} differentiam [longitudinis] inter Solem et Lunam accipe, et inveni quod ei respondet ex motu horario Lunae in columnis incrementi et decrementi\PrNote{3}{150}{Fol. 194,v.}; ipsum ad singulos gradus describitur. Minuta de motu horario inaequali Lunae deme, si anomalia aequata Lunae, cuius iter horarium cognovisti, a 0° ad 95° vel a 265° ad 360° est; sed minuta adde motui illi, cum anomalia aequata a 95° ad 265° sit. Exibit iter definitum, de quo motum horarium Solis deme; \Ln{30}remanet praecessio Lunae [respectu Solis]\PrNote{4}{150}{I. e. motus synodicus Lunae.} (\Go{la-AHa}{\textit{a}}).

\clearpage\pagestyle{nal}\NalPart{com}{Adnotationes ad versionem}{Adnotationes ad versionem}\ComHead{Ad caput III}{A03}{\NalOnly{151}\Nal{153}}{Ad caput III.}
\ComPar{A03a}{a}{\Go{la-n9}{Pag. 9–10}.}{}

Propositiones omnes quas auctor de \textit{chordis} habet, in \textit{Almagesto} I, 9 (ed. Halma t. I, p. 26–37) demonstrantur. Si littera R semidiametrum indicemus, nostra scriptura algebrica hoc modo exprimuntur:
\LDisp{\textbf{(\Gr{α})}}{chorda $\dfrac{\text{360°}}{\text{6}}$ seu chorda 60° $= R$}
\LDisp{\textbf{(\Gr{β})}}{chorda $\dfrac{\text{360°}}{\text{3}}$ seu chorda 120° $= \sqrt{4\,R^2 - \text{chorda}^2\,\dfrac{\text{360°}}{\text{6}}}$}
\LDisp{\textbf{(\Gr{γ})}}{chorda $(\text{180°} - a) = \sqrt{4\,R^2 - \text{chorda}^2\,a}$}
\LDisp{\textbf{(\Gr{δ})}}{chorda $\dfrac{\text{360°}}{\text{4}}$ seu chorda 90° $= \sqrt{2\,R^2}$}
\LDisp{\textbf{(\Gr{ε})}}{chorda $\dfrac{\text{360°}}{\text{10}}$ seu chorda 36° $= \sqrt{R^2 + \dfrac{2\,R}{4}} - \dfrac{2\,R}{4}$}
\LDisp{\textbf{(\Gr{ζ})}}{chorda $\dfrac{\text{360°}}{\text{5}}$ seu chorda 72° $= \sqrt{\text{chorda}^2\,\dfrac{\text{360°}}{\text{10}} + R^2}$}
\LDisp{\textbf{(\Gr{η})}}{chorda $(a - b) = \dfrac{\text{chorda } a \text{ chorda } (\text{180°} - b) - \text{chorda } b \text{ chorda } (\text{180°} - a)}{2\,R}$}
\LDisp{\textbf{(\Gr{ϑ})}}{chorda $\dfrac{a}{2} = \sqrt{\dfrac{2\,R - \text{chorda } (\text{180°} - a)}{2} \times 2\,R}$}

Ad inveniendam chordam summae duorum arcuum, \Name{Ptolemaeus} (ed. Halma, t. I. p. 32–33), quem noster sequitur, aliquid simile regulae (\Gr{η}) non habet, sed per chordam supplementi transit\PrNote{1}{153}{Errat \Name{Delambre}, \textit{Astron. ancienne}, t. II, p. 39 (ut me \Name{Schiaparelli} monet), qui \Name{Ptolemaeo} regulam tribuit:
\LCenter{crd $(p + q) =$}
\LDisp{}{$= \dfrac{\text{crd } p \text{ crd } (\text{180°} - q) - \text{crd } q \text{ crd } (\text{180°} - p)}{2\,R}$.}}; ergo
\LDisp{(\Gr{ι})}{chorda $(\text{180°} - [a + b]) = \dfrac{\text{chorda } a \text{ chorda } b - \text{chorda } (\text{180°} - a) \text{ chorda } (\text{180°} - b)}{2\,R}$}
\LDisp{(\Gr{κ})}{chorda $(a + b) = \sqrt{4R^2 - \text{chorda}^2\,(\text{180°} - [a + b])}$}

\Nal{154}Viam qua Ptolemaeus ad calculum chordae 1° pervenit omnes fere historiae mathesis scriptores exponunt; e recentissimis consulantur M. \Name{Cantor}, \textit{Vorlesungen über Geschichte der} \textit{Mathematik,} Leipzig 1880 sqq., t. I, pag. 353–355 (vel 390–392 alterius editionis anni 1894); R. \Name{Wolf}, \textit{Handbuch der Astronomie, ihrer Geschichte und Litteratur,} Zürich 1890–93, t. I, p. 164–165, § 61,\textit{b}; A. \Name{von Braunmühl}, \textit{Vorlesungen über Geschichte der Trigonometrie,} Leipzig 1900 sqq., t. I, p. 21. Error, quem F. \Name{Woepcke}, \textit{Discussion de deux} \textit{méthodes arabes pour déterminer une valeur rapprochée de sin 1°} (Journal de Mathématiques pures et appliquées publié par J. Liouville, t. XIX, 1854, p. 165) per Lagrangii interpolationis formulam investigavit, est 0,000\,000\,09, scilicet minorem quam $\qfrac{1}{10\,000\,000}$; sensibilis igitur in tertiis tantum fit, quas Ptolemaeus in tabula chordarum omittit. — Quantitatem sinus 1° veritati propiorem, \Name{Abū ’l–Wefā’} (940–998 Chr.) invenit, quae in quintis tantum, seu in nona figura decimali, errorem praebet (sin 30′ = 0\textsuperscript{\textit{p}} 31′ 24″ 55‴ 54\textsuperscript{IV} 55\textsuperscript{V} pro 54\textsuperscript{V} 47\textsuperscript{VI} 16\textsuperscript{VII}); cfr. \Name{Woepcke}, \textit{Recherches sur l’histoire des sciences mathématiques chez les Orientaux,} in Journal Asiatique, V série, t. XV, 1860, p. 286–303; \Name{Cantor}, I, 641–642 (= 703 alterius editionis); \Name{von Braunmühl}, I, 56–57. — Iuxta ea quae nobis tradidit \Name{Mīram Čelebī} (ob. anno 931 heg. = 1524–25 Chr.) in commentario suo ad Ulugh Beg (in versione Gallica \Name{Sédillot}, p. 69–77, adnot.), alii iique veteres Arabes, ignoti nominis, methodum Ptolemaicam absolvendo, quantitatem sinus 1° invenerunt quae veritatem excedit fractione minore quam $\qfrac{1}{100\,000\,000}$; error enim est $\qfrac{37}{416}$ (vel fere $\qfrac{1}{11}$) erroris Ptolemaei, cum sin 1° = 1\textsuperscript{\textit{p}} 2′ 49″ 43‴ 13\textsuperscript{IV} 5\textsuperscript{V} 30\textsuperscript{VI} pro 11\textsuperscript{IV} 14\textsuperscript{V} 44\textsuperscript{VI} faciant. Sed nisi de industria in calculis parvas fractiones quasdam neglexissent, potuissent numerum longe meliorem invenire, cuius error fuisset $\qfrac{1}{64}$ erroris Ptolemaici. Cfr. \Name{Woepcke}, \textit{Discussion de deux méthodes} etc., p. 155–157, 159–167. — Elegantissime demum, aequationem trisectionis anguli proxime solvendo, id est aequationem tertii gradus in seriem evolvendo, sin 1° = 1\textsuperscript{\textit{p}} 2′ 49″ 43‴ 11\textsuperscript{IV} recte supputavit \Name{Ghiyāth ad–dīn}\PrNote{1}{154}{Male quidem ‘Atāb ad-dīn efferunt, \AR{عتاب} ‘Atāb pro \AR{غياث} Ghiyāth legentes. Anno circiter 840 heg., 1436-37 Chr., obiit, ut recte H. \Name{Suter}, \textit{Die} \textit{Mathematiker und Astronomen der Araber}, Leipzig 1900, p. 173-4, nr. 429, statuit; cuius argumentis addatur quod opusculum de inveniendo sinu 1° (in Bibliotheca Kahirensi adhuc exstans) iam a Qāḍīzādeh ar-Rūmī, intra annos 840-850 heg. mortuo, laudibus extollitur, ut Mīram Čelebī narrat.} \Name{Ǵamshīd al–Kāshī}, cui probabiliter alii Arabes in hoc praeiverunt; eius methodum, nobis a \Name{Mīram Čelebī}, l. c. pag. 77–83, traditam, exposuit \Name{Woepcke}, \textit{Discussion}, p. 167–176, 301–303. Cfr. quoque H. \Name{Hankel}, \textit{Zur Geschichte der Mathematik im Alterthum und} \textit{Mittelalter,} Leipzig 1874, p. 290–293; \Name{Cantor}, I, 671-672 (= 737 alt. edit.); \Name{von Braunmühl}, I, 73–75.
\ComPar{A03b}{b}{\Go{la-n10}{Pag. 10–11}.}{}

Vocem technicam \textit{ǵayb}, qua Arabes sinum indicant, al–Battānī nunquam memorat, licet iam ineunte IX saeculo Christi pervulgata esset, ut ex inedita versione Latina operis astronomici \Name{Muḥammad ibn Mūsà al–Khuwārizmī}, ab \Name{Adelardo Bathoniensi} saeculo XII confecta, patet. Ibi enim nomen Arabicum \textit{elgeib} (praemisso scilicet articulo Arabico \textit{al} sive \Nal{155}\textit{el}) servatur, et memorantur « \textit{elgeib elmustewi} seu planum » [\textit{al–ǵayb al–mustawī}] i. e. sinus rectus atque « \textit{elgeib elmacus} seu diminutum »\PrNote{1}{155}{Adelardi error; \textit{ma‘kūs} = versus, inversus. Locum adduxit \Name{Chasles}, \textit{Recherches sur l’astronomie ancienne}, in Comptes-rendus de l’Académie des Sciences, t. XXIII, séance du 2 nov. 1846, pag. 850.} i. e. sinus versus. Item \Name{Ḥabash}, al–Battānī aequalis, semper voce \textit{ǵayb} utitur. Sed noster vocabulum, peregrinae originis et a Graecorum usu prorsus alienum, recipere noluit. Errant igitur haud pauci iidemque optimi scriptores historiae mathesis qui usum vocis \textit{ǵayb} auctori nostro tribuunt, et vocabulum \textit{sinum} Platonem Tiburtinum Europae attulisse versionibus suis putant; e recentioribus adducam tantum \Name{Hankel}, p. 280; \Name{Wolf}, \textit{Handb. der Astron.}, I, 166, § 62,\textit{a}; \Name{Cantor}, I, 632 (= 693 alterius edit.), II, 101 et 249. Errorem tamen iam vetus \Name{Kaestner}, \textit{Geschichte der Mathematik,} Göttingen 1796, t. I, p. 522, correxerat; conferantur nunc M. \Name{Koppe}, \textit{Die Behandlung der Logarithmen und der Sinus,} Programm des Andreas–Realgymnasium, Berlin 1893, p. 32; \Name{von Braunmühl} I, 50. — Semel tantum in versione Platonis Tiburtini vox \textit{sinus} reperitur: « si autem per has cordas [sic] versas arcus scire desideras, si chorda quam habueris minus 60 fuerit, eam de 60 minue, et residui arcum scito, quem de 90 minues, et quod remanserit, erit arcus \textit{sinus} versi » (fol. 7,v. editionis Norimbergensis, qui locus respondet pag. 11, l. 28–30 versionis meae). Sed, ut recte \Name{von Braunmühl}, I, 50, adn. 3, censet, vox est glossa Regiomontani habenda, quae in textum perperam irrepserit.

Cum in calculis trigonometricis nunquam fere chordae adhibeantur, haud mirum est al– –Battānī chordarum nomine dimidias chordas duplorum arcuum designavisse; similis usus iam IV Chr. saeculo apud Indos invenitur, de quibus haec in adnotationibus \Name{Burgess} et \Name{Whitney} ad librum Sūrya–Siddhānta inscriptum leguntur: « In this passage, the sine is called \textit{jyārdha}, ‘ half–chord ’; hereafter, however, that term does not once occur, but \textit{jyā} ‘ chord ’ (literally ‘ bowstring ’) is itself employed, as are also its synonims \textit{jīvā}, \textit{māurvikā}, to denote the sine. The usage of Albategnius is the same » (\textit{Translation of the Sūrya–Siddhānta,} \textit{a text-book of Hindu astronomy, by} E. \Name{Burgess}, adn. ad cap. II, vers. 28, in Journal of the American Oriental Society, t. VI, New Haven 1860, p. 201). — Nec praetermittendum est \textit{chordae} integrae nomen apud Arabes originem ab usu Indorum trahere, ut e loco nuper adducto patet; apud Graecos chorda appellabatur \Gr{ὑποτείνουσα} « subtensa », \Gr{ἡ ἐν τῷ κύκλῳ εὐ}- \Gr{ϑεῖα} « recta in circulo », \Gr{εὐϑεῖα ἐν κύκλῳ μὴ διὰ τοῦ κέντρου οὖσα} « recta in circulo per centrum non transiens », \Gr{εὐϑεῖα ἐλάττων τοῦ διαμέτρου} « recta minor diametro ».

Vocis technicae \textit{ǵayb} originem satis explanavit \Name{Munk}, quem secuti sunt F. \Name{Woepcke}, \textit{Essai sur la propagation des chiffres indiens,} in Journal Asiatique, ser. VI, t. I, 1863, p. 478, adn., et omnes fere recentiores. E voce Indica \textit{jīvā} = chorda et sinu, quam parum supra memoravi, Arabes, littera \textit{v} carentes, \textit{ǵīb} \AR{جيب} fecerunt; Sanskritica \textit{j} enim ut Arabica \textit{ǵ} pronuntiatur. Sed cum \textit{ǵīb} Arabice nullum habeat sensum, signa autem \AR{جيب} absque scripturae mutationibus possint \textit{ǵayb} quoque legi (nam in communi scriptura parvae notae quae veram vocalium pronuntiationem indicant semper fere omittuntur), Arabes hanc nominis formam maluerunt, quae eorum lingua non solum « caesuram rotundam vestis ex qua collum et caput hominis exeunt », sed etiam « sinum vel plicaturam in veste factam, ad parvas res secum ferendas », indicat; hominis sinum ipsum interdum quoque significat, sed raro. \Name{Adelardum} \Name{Bathoniensem} iam vidimus in versionibus suis nomen Arabicum \textit{elgeib} servasse; sed eius aequalis \Name{Gerardus Cremonensis} (1114–1187 Chr.), in astronomia a Ǵābir ibn Aflaḥ conscripta vertenda, voce \textit{sinu} usus est, quae hac via nostris linguis est allata, ut recte \Name{Koppe}, \Nal{156}l. c., animadvertit\PrNote{1}{156}{Sed ex eo quod non Plato Tiburtinus, sed Gerardus Cremonensis usum huius vocis apud nos vulgavit, nescio quo modo \Name{Koppe} in dubium vocare possit originem Arabici \textit{ǵayb} a Munk explanatam.}. J. \Name{Ruska}, \textit{Zur Geschichte des} « \textit{Sinus} » (in Zeitschrift für Mathematik und Physik, t. XL, Leipzig 1895, historisch–literarische Abtheilung, p. 128) duos scriptores Syros saeculi XIII Chr.\PrNote{2}{156}{Pertinent igitur ad seriorem non solum Syriasmi sed etiam Arabismi aetatem, non, ut \Name{von} \Name{Braunmühl}, I, 50, adn. 1, scribit, « in den ersten Zeiten des Mittelalters ».} adducit, apud quos vox technica \textit{ǵayb} semper Syriaca \textit{‘ūbā} \RtoL{\Wd{SY}{ܥܘܒ݁ܐ}} vertitur, sinum hominis significante; sed errat cum scribit: « Die Uebersetzung durch \textit{sinus} ist demnach als richtig durch die syrische Belege gesichert. Die verständigere Uebersetzung aber, welche einen Mann voraussetzt, dem der mathematische Inhalt und dessen klarer Ausdruck wichtiger ist als pedantische Wörtlichkeit, lautet natürlich \textit{chorda} . . . . . Beide Uebersetzungen finden sich vor: die zweite, wie \Name{Koppe} nachgewiesen hat, bei \Name{Plato von Tivoli} ». Plato Tiburtinus enim \textit{chordam} scribit non ob rationalioris versionis studium (quod quantum ab eo ceterisque illius aetatis interpretibus alienum fuerit, satis eorum versiones ubique ostendunt), sed quia hac ipsa voce \Name{al-Battānī} utitur.

Vocabula, Graecis ignota, chordam, sinum, sinum rectum (Sanskritice \textit{kramajyā}), sinum versum (Sanskr. \textit{utkramajyā}), sagittam (Sanskr. \textit{śara} vel \textit{ishu}) ab Indis mathematicos Arabes didicisse vix dubitari potest. Addantur quae Arabum scriptores de libro Indico \textit{as–Sindhind} inscripto (i. e. Sanskr. \textit{Brahma–sphuṭa–siddhānta}) et anno 156 heg., 773 Chr., khalifae Baghdādensi allato, narrant. His omnibus perpensis, historia functionum trigonometricarum sequenti modo repraesentari potest. Indi, praesertim usu proiectionum orthogonalium moti (\Name{von} \Name{Braunmühl}, I, 31–32), pro chordis Graecorum sinus rectos et versos adhibuerunt; eos pro vicesimis quartis partibus quadrantis, scilicet pro singulis 3° 45′, calculaverunt, radio 3438 minutorum sumpto. Prima sinuum notione ab Indis recepta, et eodem fere tempore Ptolemaei libris cognitis, recte Arabes intellexerunt commodius et exactius esse novos sinus construere, chordas Ptolemaei (pro singulis dimidiis gradibus et radio sexaginta partium calculatas) dimidiando. Quod iam ante al–Battānī fecerunt.
\ComPar{A03c}{c}{\Go{la-n11}{Pag. 11}.}{}

\textit{Interpolatio} ad inveniendos sinus arcuum qui inter duos se subsequentes tabulae arcus comprehenduntur, eadem est ac quae apud \Name{Ptolemaeum} legitur ad supputandas chordas; variatio sinuum et chordarum censetur proportionalis esse ad variationem arcuum intra intervallum tabulare dimidii gradus. Quae \Name{Cantor}, I, 355 (= 392 alterius edit.) de Ptolemaeo scribit, « ein Beweis für diese angenommene Proportionalität in engem Bereiche ist dagegen nicht vorhanden », recte possunt quoque de \Name{al–Battānī}, \Name{Ḥabash} (fol. 18,v.) ceterisque Arabibus dici. Interpolationes exactiores in construendis tabulis tantum adhibebant. — Tabulae sinuum ad singula minuta quadrantis ab \Name{Ibn Yūnus} supputatae exstant in codice Arabico 5752 Bibliothecae Regiae Berolinensis; alias quoque \Name{Ulugh Beg} calculavit.

\textit{Sinus versos,} quorum usum \Name{Indi} iam ante Arabes cognoverunt, auctor definit:
\LCenter{sin vers $a = R - \cos a$.}

\noindent Supervacaneum duxit eorum tabulam construere, quam contra apud \Name{Ḥabash} invenimus. In fine paginae duae formulae leguntur; altera est
\LDisp{(\Gr{α})}{$\cos a = \sqrt{R^2 - \sin^2 a}$,}

\noindent quae e Pythagorae theoremate consequitur, et, posito $R = 1$, respondet tritae regulae nostrae $\cos a = \sqrt{1 - \sin^2 a}$.

\Nal{157}Altera vero
\LDisp{(\Gr{β})}{$\sin \dfrac{\text{90°} - a}{2} = \sqrt{30^{p}\,(R - \sin a)}$}

\noindent ex \Name{al–Battānī} et \Name{Ptolemaei} regula, in adn. \textbf{\textit{a}} (pag. 153) memorata
\LCenter{chorda $\dfrac{a}{2} = \sqrt{\dfrac{2R - \text{chorda}\,(\text{180°} - a)}{2} \times 2R}$,}

\noindent oritur, quae, sinibus pro chordis positis et $R = 60^{p}$ sumpto, fit
\LCenter{sin $\dfrac{a}{2} = \sqrt{30^{p}\,(R - \cos a)}$.}

\noindent Cur \Name{al–Battānī} pro \textit{a} eius complementum susceperit nescio.
\ComHead{Ad caput IV}{A04}{}{Ad caput IV.}
\ComPar{A04a}{a}{\Go{la-n12}{Pag. 12}.}{}

De Arabibus qui ante annum 1000 Chr. \textit{obliquitatem eclipticae} dimensi sunt, haec \Name{Ibn} \Name{Yūnus} in XI capite operis sui\PrNote{1}{157}{Pag. 222 codicis Leidensis (cuius diligentissimum apographum, eadem paginarum divisione servata, est codex Parisiensis nr. 2495). Locum contuli cum codice Parisiensi 2496 (capita selecta ex Ibn Yūnus opere praebente, et neglegentius exarato), fol. 25,r.} narrat: « Inter \Name{Ptolemaeum} et auctores \textit{Tabulae} \textit{Probatae} (\textit{al–mumtaḥan}) observationes obliquitatis haud cognosco praeter observationem paulo post annum 160 hegirae [inc. 18 Oct. 776] factam\PrNote{2}{157}{Quod « paulo post » verti, Arabice est \AR{نيف} i. e. « plures duobus sed pauciores decem ».}, cuius auctor obliquitatem 23° 31′ memorat. Quod vero quantitatem attinet ab auctoribus \textit{Tabulae probatae}\PrNote{3}{157}{Est opus astronomicum quod, Yaḥyà ibn Abī Manṣūr duce, iuxta suas observationes astronomi khalifae al-Ma’mūn (regn. 813-833 Chr.) condiderunt.} in observationibus aetati nostrae vicinis repertam, \Name{Yaḥyà ibn Abī Manṣūr}, \Name{Sanad ibn ‘Alī}, \Name{al-‘Abbās ibn Sa‘īd al-Ǵawharī} et coetus virorum doctorum ac insignium (\AR{وطايفة من اهل العلم والفضل}) in [regione] ash–Shammāsiyyah [vocata] urbis Baghdād, tempore [khalifae] al–Ma’mūn, de ea inquisiverunt, inveneruntque 23° 33′, ut, secundum eos, narrant Muḥammad ibn Mūsà \Name{al–Khuwārizmī} in opere suo astronomico (\AR{في زيجه}), et Muḥammad ibn Kathīr \Name{al–Farghānī} in libro suo de astrolabio conficiendo; et res nota est\PrNote{4}{157}{Idque confirmat ipse \Name{Ibn Yūnus} in introductione operis sui (apud \Name{Caussin}, pag. 56), dicens anno 214 heg. (inc. 10 Mart. 829), 198 Iezdegerdis (inc. 28 Apr. 829), Yaḥyà b. Abī Manṣūr, al-‘Abbās ibn Sa‘īd al-Ǵawharī, Sanad ibn ‘Alī aliosque in urbe Baghdād 23° 33′ invenisse. — \Name{Az-Zarqālī}, in versione Latina inedita \textit{Canonum} seu \textit{Tabularum Toletanarum}, et Iudaeus \Name{Abrāhām ben ‘Ezrā} (in secunda saeculi XII Chr. medietate) dicunt Yaḥyà ibn Abī Manṣūr 23° 33′ 30″ invenisse; cfr. \Name{Delambre}, p. 177 (cuius codex Tabularum Toletanarum nomen corruptum praebebat « Almeon fils d’Albumazar »), et M. \Name{Steinschneider}, \textit{Études sur Zarkali} in Bullettino di bibliografia e di storia delle scienze matematiche e fisiche, t. XX, 1887-88, p. 87 (ubi codex Tabularum indicatur, nomen « Jahiben filius Albumasaris » exhibens).}. Qui Damasci, post Yaḥyà ibn Abī Manṣūr mortuum, observaverunt instrumento quod al–Ma’mūn sumere iusserat cum ad Romanorum terram versus profectus erat (\AR{بالالة التي امر باتخاذها المامون حين توجــه الى بــلاد الروم}), et sunt \Name{Khālid ibn ‘Abd al–Malik al–Marwarrūdhī}, \Name{Abū ’ṭ–ṭayyib Sanad ibn ‘Alī}, \Name{‘Alī} ibn Mūsà \Name{al–Asṭurlābī} aliique, narrant se invenisse maximam declinationem eclipticae 23° 33′ 52″; et fuit dimensio, per hoc instrumentum facta, anno 201 ab Yazdaǵird » [inc. 27 Apr. 832]\PrNote{5}{157}{Eadem narrat in introductione (\Name{Caussin}, 56); annus ibi est 217 heg. (inc. 7 Febr. 832), 201 Iezdegerdis.}.

\Nal{158}« Dicit Abū ’l–ḥasan \Name{Thābit ibn Qorrah}: Operationes antiquas ante Ptolemaeum inveni, quae ostendunt (\AR{تدل}) maximam declinationem 23° 35′ esse\PrNote{1}{158}{Sed in operibus suis \Name{Thābit} 23° 33′ delegit, ut ex \Name{Ḥabash}, fol. 90,v., et \Name{Delambre}, p. 73, patet.}. Narrat Muḥammad ibn Ǵābir ibn Sinān \Name{al–Battānī} se, suis observationibus, 23° 35′ invenisse. Nobilis praeclarusque Abū ’l–Qāsim ‘Alī ibn al–Ḥusayn ibn Muḥammad ibn ‘Īsà, notus nomine \Name{Ibn al–A‘lam}, vir doctrina praestantique intellectu praeditus, dicit se maximam declinationem metitum esse, et, in mensura summa adhibita diligentia, 23° 34′ 2″ reperisse. Abū ’l–ḥasan \Name{aṣ–Ṣūfī ‘Abd} \Name{ar–Raḥmān} ibn ‘Omar narrat se maximam declinationem metitum esse et, dimensione accuratissime peracta, 23° 33′ 45″\PrNote{2}{158}{Cod. Parisiensis 2496 perperam 23. 35. 45. 38 scribit.} invenisse; vir ille locum insignem occupabat in scientia demonstrationum geometricarum. A Deo autem auxilium provenit ».

\Name{Ibn Yūnus}, cap. IV (apud \Name{Caussin} pag. 120), dicit in \textit{Tabula Probata} quantitatem 23° 35′ delectam esse; idemque \Name{al–Farghānī} in cap. V (pag. 20 editionis Golii, fol. 121,r. codicis Parisiensis 2504) refert. Sed \Name{Ibn Rosteh}, qui totum hoc caput aequalis sui al–Farghānī transcribit, 23° 33′ pro 23° 35′ habet\PrNote{3}{158}{\Name{Ibn Rosteh}, \textit{Kitâb al-A‘lâk an-Nafîsa} \textit{VII, edidit M. J. de Goeje,} Lugduni Batavorum 1889, p. 16 [= Bibliotheca Geographorum Arabicorum, t. VII].}; et 23° 33′ quoque legitur in al–Farghānī versione latina a \Name{Iohanne Hispalensi} facta et anno 1537 Norimbergae impressa (fol. 5,r.). Quod probabilius videtur si conferantur quae ipse Ibn Yūnus narrat de dimensione ab auctoribus \textit{Tabulae Probatae} facta, et quae \Name{Rabiçag de Toledo} in suo \textit{Libro de las armellas}\PrNote{4}{158}{Lib. l, cap. IV = \textit{Libros del saber de astronomia del Rey D. Alfonso X de Castilla, copilados,} \textit{anotados y comentados por D. Manuel Rico y Sinobas,} Madrid 1863-67, t. II, p. 6. Pertinet ad secundam medietatem XIII saec. Chr.}, Arabicis fontibus omnino hausto, scribit: « Et sabet que en este nuestro tiempo segund el nostro rectificar. bien se paresció por los rectificamentos antigos et los nuevos. que lo que ha entre ellos [intervallum scilicet inter polum eclipticae et polum aequatoris] non es uno todauia. Et esto es porque Abrachis [= Hipparchus] falló la declinacion que era .XXIII. grados et .LI. menudos. et falláronla los rectificadores [auctores scilicet Tabulae Probatae] en el tiempo de Memun Abdalla. fiio de Haron Arraxit .XXIII. grados et XXXIII. menudos. Et fallóla Mohamat. fiio de Aben el Bateni [= Muḥammad ibn Sinān al–Battānī] .XXIII. grados et .XXXV. menudos ». — Nec aliter \Name{Thābit ibn Qorrah} in libro \textit{de} \textit{motu octavae sphaerae seu accessionis et recessionis,} qui in duabus diversis Latinis versionibus in Bibliotheca Vaticana exstat; altera (cod. Lat. 4275, f. 84,v., col. I) dicit: « Et eius [i. e. totius obliquitatis] summa est 24 graduum secundum quod translatum est ab Indis, et similiter reperit Ptholomeus 23 g. et 51 minut., et consideratores [i. e. \AR{اصحاب الممتحن} auctores Tabulae Probatae] invenerunt in tempore Maymonis 23 g. et 33 m. »; altera (cod. Lat. 4083, f. 56,v., col. II): « pervenit talis declinatio ad 24 gradus secundum quod ab Indis traditum fuit. Ptolomeus quos ..... (?) invenit eam 23 graduum et 51 mt. Alii autem inspectores post Ptolomeum in tempore Mamonis eam 23 graduum 33 minutorum invenerunt ». — Nec demum praetermittendum est \Name{Thābit ibn Qorrah}, ut in adn. 1 vidimus, 23° 33′ delegisse; et similiter \Name{Qosṭā ibn Lūqā}, anno circiter 910 vel 912 Chr. mortuum, in libro suo de constructione et usu globi caelestis\PrNote{5}{158}{Cap. XXXIV versionis Hispanicae (\textit{Libros} \textit{del saber de astronomia,} t. l, p. 187), XXX vers. Hebraicae ineditae (apud \Name{Baldi}, \textit{Vite di matematici arabi con note di} M. \Name{Steinschneider}, Roma 1874, p. 70, adn.).}. — Vix 23° 33′ delegissent nisi hanc quantitatem in \textit{Tabula Probata} invenissent.

\Nal{159}Ex iis qui post auctores \textit{Tabulae Probatae} floruerunt usque ad ultimam al–Battānī aetatem scimus obliquitatem 23° 35′ observationibus invenisse familiam \Name{Banū Mūsà}\PrNote{1}{159}{\Name{Ibn Yūnus}, cap. V, apud \Name{Caussin}, p. 152. — Ex his Banū Mūsà unus obiit mense rabī‘ priore 259 heg. = Ian. 873 Chr.; de iis v. \Name{Suter}, \textit{Die Mathematiker und Astronomen der Araber} \textit{und ihre Werke,} Leipzig 1900, pag. 20-21, nr. 43 (= Abhandlungen zur Geschichte der mathematischen Wissenschaften, fasc. X; Supplem. zum 45. Jahrgang der Zeitschrift für Mathematik und Physik).}, \Name{an–} \Name{–Nayrīzī}\PrNote{2}{159}{\Name{Ibn Yūnus}, cap. IV, apud \Name{Caussin}, p. 120. — Obiit anno circiter 310 heg. (922-23 Chr.); v. \Name{Suter}, p. 45, nr. 88.}, familiamque \Name{Banū Amāǵūr}\PrNote{3}{159}{\Name{Ibn Yūnus}, cap. V, apud \Name{Caussin}, p. 152. — Observaverunt annis 272-321 heg., (885-–933 Chr.); v. \Name{Suter}, p. 49-50, n. 99.}. Item, e serioribus, \Name{Abū ’l–Wefā’}, Baghdād in urbe, anno 987 Chr. (teste Delambre, p. 156), et \Name{Ibn Yūnus} anno 391 heg. (inc. 30 Nov. 1000 Chr.; cap. XI, apud Caussin, p. 238; exactius 23° 34′ 52″ invenerat). — Alii multi hanc obliquitatem 23° 35′ in tabulis suis receperunt, ut \Name{Ḥabash} (aequalis al–Battānī), \Name{al–Kharaqī} in suo \textit{Muntahà al–idrāk}\PrNote{4}{159}{Cod. Laurentianus (Orient.-Palat. 110), f. 40,r. (I maqālah, XIV bāb, I faṣl).}, Hebraeo–Hispanus \Name{Abrāhām bar Ḥiyyā} anno 1135 Chr. scribens\PrNote{5}{159}{\textit{Sphaera mundi auctore Rabbi} \Name{Abrahamo Hispano filio R. Haijae}. \textit{Osw. Schreckenfuchsius vertit in linguam Latinam, Seb. Munsterus illustravit annotationibus.} Basileae 1546, cap. X.}, et eius aequalis ‘Abd ar–Raḥmān \Name{al–Khāzinī}\PrNote{6}{159}{Cod. Vaticanus Arab. 761, f. 10,v. et passim.}; item \Name{Naṣīr ad–dīn} \Name{aṭ-Ṭūsī} in libris ante \textit{Tabulas īlkhānicas} confectis\PrNote{7}{159}{Ut in \textit{Tadhkirah}, cod. Laurentianus (Palat.- -Orient. 271), f. 38,v. (II bāb, IV faṣl).}, Graecus \Name{Chrysococces} in suis \textit{Tabulis Persicis}\PrNote{8}{159}{In \Name{Ismaelis Bullialdi} \textit{Astronomia Philolaica}, Parisiis 1545, II pars, p. 224. — \Name{Bullialdus} eum censet in prima medietate XIII saec. Chr. floruisse (l. l., p. 213); sed \Name{Krumbacher}, \textit{Geschichte} \textit{der Byzantinischen Litteratur}, 2. Aufl., München 1897, dicit eum circa annum 1346 Chr. vixisse.}, demum, saeculo XIV Chr. ineunte, \Name{al–Ǵaghmīnī} (ut e p. 264 et 265 patet). \Name{Barhebraeus} seu \Name{Abū ’l–faraǵ}, in Astronomia sua Syriaca anno 1279 Chr. conscripta, numeris rotundis utitur, qua re passim obliquitati 24° tribuit\PrNote{9}{159}{Est quantitas nota Graecis ante Eratosthenem; ea semper Indi utebantur. — Cfr. quoque infra, p. 161, adn. 3.}; sed ubi numeros exactiores cupit eam 23° 35′ sumit, ut facile deduci potest e calculis ascensionum rectarum et obliquarum (pag. 165–167 textus Syriaci).

\Name{Abū ‘Alī al–Ḥasan} (i. e. \Name{Aboul Hhassan}), cap. XXIII, p. 175 et 176, ait obliquitatem intra limites 23° 33′ et 23° 53′ variare; sed cap. XXIV, p. 180–187, et in tabulis 23° 35′ recepit.

Animadvertendum est errorem duorum minutorum in obliquitate statuenda, parvi momenti fieri in calculis qui per eam ducantur; in ascensionibus rectis enim discrepantiam tantum in secundis arcus gignere potest\PrNote{10}{159}{[Maxima differentia est in octantibus, scilicet in ascensionibus rectis 45°, 135°, 225°, 315°, ubi error unius minuti in obliquitate statuenda errorem 0′.217 (vel 13″ praecise fere) in ascensione recta gignit. — \textsc{Schiaparelli}]}; in ascensionibus obliquis maxima differentia tria minuta arcus nunquam attingit (praesertim cum latitudines quibus Arabes uti debebant semper essent quam 45° minores); demum in calculo maximi arcus semidiurni Solis in terris Arabibus subiectis differentia nunquam potest decem secundas horae superare. Tales differentiae iis temporibus neglegendae erant.

Ut iudicari possit quanta diligentia Arabes maximam declinationem eclipticae observaverint, praecipuarum observationum tabellam confeci, formula Besseliana in calculis meis adhibita, quae, pro \textit{t} annis ante 1750 Chr., est
\LDisp{}{$\varepsilon = \text{23° 28′ 18″. 0} + \text{0″.48368}{\cdot}t - \text{0″.000\,002\,72295}{\cdot}t^{2}$.}

\noindent \Nal{160}Stellula * indico annos observationum certos; ubi annus ignoratur, eum posui qui est auctoris tabularum epocha vel qui circiter praesumi potest. Errores usque ad secundas notavi; sed nemo ignorat hos numeros absolute non semper recipi posse, cum interdum annus observationis haud certe cognoscatur, aut observator Arabicus de industria secundas neglexerit\PrNote{1}{160}{In tabellis quae, post \Name{Lalande} (ut puto), apud scriptores nostrates circumferuntur (diligentissimis \Name{Houzeau} et \Name{Wolf} non exceptis) errores insunt, quorum originem nescio; Eratostheni enim 23° 45′ 7″ tribuunt, al-Battānī 23° 35′ 41″, Ibn Yūnus 23° 34′ 26″, Ulugh Beg 23° 31′ 48″, Abū ‘Alī al-Ḥasan (Aboul Hhassan) 23° 33′ 45″ !.}.
\begin{LBlock}{0.4mm}{0.0mm}
\par\noindent\hspace*{2.38mm}\rule{184.06mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{2.38mm}\rule{184.06mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][17.41mm][c]{54.95mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{10.21}{13.8}\selectfont \textsc{Observatores}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][17.41mm][c]{20.76mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\textsc{locus}\\\textsc{observationis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][17.41mm][c]{20.81mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\textsc{annus}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][17.41mm][c]{20.76mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\textsc{obliquitas}\\\textsc{observata}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][17.41mm][c]{26.40mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\textsc{obliquitas}\\\textsc{vera (media)}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][17.41mm][c]{20.27mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\textsc{error}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{17.41mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{17.41mm}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{184.06mm}{1.2pt}\par\nointerlineskip
\par\fontsize{8.28}{12}\selectfont
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{3.90mm}\hspace{1.2pt}\rule{.4pt}{3.90mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{3.90mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{3.90mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{3.90mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{3.90mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{3.90mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{3.90mm}\hspace{1.2pt}\rule{.4pt}{3.90mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Eratosthenes}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Alexandria}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}230 a. Chr.}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{23\rlap{°}}\makebox[5.70mm][r]{51\rlap{′}}\makebox[5.66mm][r]{20\rlap{″}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{23\rlap{°}}\makebox[5.75mm][r]{43\rlap{′}}\makebox[6.46mm][r]{45.\rlap{″}}\makebox[6.86mm][r]{\smash{01}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{+}}\makebox[3.39mm][r]{7\rlap{′}}\makebox[5.79mm][r]{35\rlap{″}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Hipparchus\PrMark{2}}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Rhodus}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}130 a. Chr.}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{51}}\makebox[5.66mm][r]{\smash{20}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{42}}\makebox[6.46mm][r]{\smash{56.}}\makebox[6.86mm][r]{\smash{62}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{+}}\makebox[3.39mm][r]{\smash{8}}\makebox[5.79mm][r]{\smash{23}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Auctores Tabulae Probatae\PrMark{3}}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Baghdād}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{*}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}829 Chr.}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{33}}\makebox[5.66mm][r]{\smash{}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{35}}\makebox[6.46mm][r]{\smash{41.}}\makebox[6.86mm][r]{\smash{16}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{2}}\makebox[5.79mm][r]{\smash{41}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Alii astronomi khalīfae al-Ma-}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{}}\makebox[5.70mm][r]{\smash{}}\makebox[5.66mm][r]{\smash{}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{}}\makebox[5.75mm][r]{\smash{}}\makebox[6.46mm][r]{\smash{}}\makebox[6.86mm][r]{\smash{}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{}}\makebox[3.39mm][r]{\smash{}}\makebox[5.79mm][r]{\smash{}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{0.25mm}\hspace{1.2pt}\rule{.4pt}{0.25mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{0.25mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{0.25mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{0.25mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{0.25mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{0.25mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{0.25mm}\hspace{1.2pt}\rule{.4pt}{0.25mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}\hspace*{3.84mm}’mūn}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Damascus}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{*}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}832 Chr.}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{33}}\makebox[5.66mm][r]{\smash{52}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{35}}\makebox[6.46mm][r]{\smash{39.}}\makebox[6.86mm][r]{\smash{71}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{1}}\makebox[5.79mm][r]{\smash{48}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Banū Mūsà}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Baghdād}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}860}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{35}}\makebox[5.66mm][r]{\smash{}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{35}}\makebox[6.46mm][r]{\smash{26.}}\makebox[6.86mm][r]{\smash{32}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{26}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}al–Battānī}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{ar–Raqqah}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}880}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{35}}\makebox[5.66mm][r]{\smash{}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{35}}\makebox[6.46mm][r]{\smash{16.}}\makebox[6.86mm][r]{\smash{74}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{17}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Ibn al-A‘lam}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Baghdād ?}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}960}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{34}}\makebox[5.66mm][r]{\smash{2}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{34}}\makebox[6.46mm][r]{\smash{37.}}\makebox[6.86mm][r]{\smash{92}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{36}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}‘Abd ar-Raḥmān aṣ–Ṣūfī}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Baghdād ?}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}965}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{33}}\makebox[5.66mm][r]{\smash{45}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{34}}\makebox[6.46mm][r]{\smash{35.}}\makebox[6.86mm][r]{\smash{50}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{50}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Abū ’l-Wefā’}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Baghdād}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{*}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}987}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{35}}\makebox[5.66mm][r]{\smash{}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{34}}\makebox[6.46mm][r]{\smash{25.}}\makebox[6.86mm][r]{\smash{46}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{+}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{35}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Wīgan ibn Rustam al-Kūhī\PrMark{4}}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Baghdād}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{*}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}988}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{51}}\makebox[5.66mm][r]{\smash{1}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{34}}\makebox[6.46mm][r]{\smash{24.}}\makebox[6.86mm][r]{\smash{98}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{+}}\makebox[3.39mm][r]{\smash{16}}\makebox[5.79mm][r]{\smash{36}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Ibn Yūnus}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Kahira}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{*}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}1001}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{34}}\makebox[5.66mm][r]{\smash{52}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{34}}\makebox[6.46mm][r]{\smash{18.}}\makebox[6.86mm][r]{\smash{74}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{+}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{33}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Tabulae Alphonsinae\PrMark{5}}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Toletum}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}1250}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{32}}\makebox[5.66mm][r]{\smash{29}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{32}}\makebox[6.46mm][r]{\smash{19.}}\makebox[6.86mm][r]{\smash{16}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{+}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{10}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Naṣīr ad–dīn aṭ–Ṭūsī\PrMark{6}}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Marāghah}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}1270}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{30}}\makebox[5.66mm][r]{\smash{}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{32}}\makebox[6.46mm][r]{\smash{9.}}\makebox[6.86mm][r]{\smash{49}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{2}}\makebox[5.79mm][r]{\smash{9}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Ibn ash–Shāṭir}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Damascus}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}1363}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{31}}\makebox[5.66mm][r]{\smash{}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{31}}\makebox[6.46mm][r]{\smash{24.}}\makebox[6.86mm][r]{\smash{78}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{24}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\DL{\hspace*{2.38mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[54.95mm][l]{\smash{\hspace*{3.47mm}Ulugh Beg}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[20.76mm][c]{\smash{Samarqand}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[0.80mm][r]{\smash{}}\makebox[20.01mm][l]{\smash{\hspace*{1.07mm}1437}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.46mm][r]{\smash{23}}\makebox[5.70mm][r]{\smash{30}}\makebox[5.66mm][r]{\smash{17}}\makebox[2.94mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[6.41mm][r]{\smash{23}}\makebox[5.75mm][r]{\smash{30}}\makebox[6.46mm][r]{\smash{49.}}\makebox[6.86mm][r]{\smash{13}}\makebox[0.92mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.6mm}\makebox[8.55mm][c]{\smash{—}}\makebox[3.39mm][r]{\smash{0}}\makebox[5.79mm][r]{\smash{32}}\makebox[2.54mm][l]{\smash{}}\hspace{2.4mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{1.026mm}\hspace{1.2pt}\rule{.4pt}{1.026mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{.4pt}{2.82mm}\hspace{1.2pt}\rule{.4pt}{2.82mm}\hspace{0.6mm}\hspace{54.95mm}\hspace{2.4mm}\rule{.4pt}{2.82mm}\hspace{0.6mm}\hspace{20.76mm}\hspace{2.4mm}\rule{.4pt}{2.82mm}\hspace{0.6mm}\hspace{0.8mm}\hspace{20.01mm}\hspace{2.4mm}\rule{.4pt}{2.82mm}\hspace{0.6mm}\hspace{6.46mm}\hspace{5.7mm}\hspace{5.66mm}\hspace{2.94mm}\hspace{2.4mm}\rule{.4pt}{2.82mm}\hspace{0.6mm}\hspace{6.41mm}\hspace{5.75mm}\hspace{6.46mm}\hspace{6.86mm}\hspace{0.92mm}\hspace{2.4mm}\rule{.4pt}{2.82mm}\hspace{0.6mm}\hspace{8.55mm}\hspace{3.39mm}\hspace{5.79mm}\hspace{2.54mm}\hspace{2.4mm}\rule{.4pt}{2.82mm}\hspace{1.2pt}\rule{.4pt}{2.82mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{2.38mm}\rule{184.06mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{2.38mm}\rule{184.06mm}{.6pt}\par
\end{LBlock}\PrText{2}{160}{\Name{Ptolemaeus}, anno 140 Chr., eandem quantitatem servat; error igitur + 10′ 10″ fit. Error \Name{Theonis}, qui anno fere 360 Chr. scripsit, est + 12′ 1″.}\PrText{3}{160}{Si 23° 33′ 30″ admittantur, ut quidam dicunt (cfr. p. 6, adn. 3), error — 2′ 11″ fit.}\PrText{4}{160}{Iuxta locum \Name{Ibn al-Qifṭī} quem \Name{Casiri}, \textit{Bibliotheca Arabico-hispana Escurialensis,} Matriti 1760-70, t. I, p. 441, et \Name{Sédillot} in praefatione ad textum \Name{Oloug Beg}, p. LII-LIII, adducunt. Eandem lectionem praebet codex Ibn al-Qifṭī qui Romae in Bibliotheca Academiae Lyncaeorum asservatur.}\PrText{5}{160}{Ita passim in \textit{Libro de las taulas alfonsies} (\textit{Libros del saber de astronomia,} t. IV) et in \textit{Libro} \textit{del quadrante para rectificar} (ibid. t. III, p. 296-297).}\PrText{6}{160}{Iuxta adnotationem \Name{Sédillot} ad textum \Name{Oloug Beg}, p. 63; locus ibi adductus reperitur in f. 105,r. codicis Florentini earumdem \textit{Tabularum} \textit{īlkhānicarum}. Iuxta hanc quantitatem supputantur declinationes primae (f. 120,r.-121,r.) et secundae (f. 121,v.-122,v.).}

Auctoris verba, pag. 12, l. 14–24, omnino confirmant quae iam in adn. 9, pag. 5, dixeram, al–Battānī scilicet ab incertis Graecorum observationibus minime \textit{continuam} deminutionem \Nal{161}obliquitatis eclipticae deducere potuisse. Quo modo id argumentatus esset, cum ab Eratosthene ad Theonem, nempe intervallo 600 annorum fere, Graeci omnes se 23° 51′ 20″ invenisse semper dicant?

Arabibus serioribus, qui multas easdemque bonas observationes inter se comparare poterant, hypothesis continuae deminutionis haud ignota fuit, licet parvae discrepantiae erroribus observatorum et instrumentorum imputari potuissent. Haec reapse legimus in libro de astronomia, Sanǵarico inscripto (\textit{az–zīǵ as–sanǵarī}), ab Abū Manṣūr ‘Abd ar–raḥmān \Name{al–Khāzinī} anno fere hegirae 520 (1126 Chr.) confecto\PrNote{1}{161}{Cod. Vatic. Arab. nr. 761, in tertio capite (\textit{bāb}) praefationis, f. 10,v.}: « In [statuenda] eclipticae obliquitate multae sunt discrepantiae, de quarum causa variae sunt opiniones. Omnium praestantissima est id nonnisi ob refractionem radiorum fieri (\AR{وغالب الظنّ ان سببه انعطاف الشعاع دون سايره}), qua re, cum latitudo duorum observatorum una eademque sit, eadem obliquitas ambobus appareat. Maxima apud Indos declinatio 24° 0′ est, apud Ptolemaeum et Hipparchum 23° 51′, apud auctores [Tabulae] Probatae et al–Battānī 23° 35′, apud recentiores quosdam (\AR{بعض المحدثين}) 23° 33′. Ob has discrepantias et ob diversitatem in motu stellarum fixarum, quibusdam visum est (\AR{ظهر لبعضهم}) motum statuere in spatio inter duas sphaeras universi et fixarum, qui singulis 1285 (\AR{١٢٨٥}) annis solaribus circumferentiam totam perficeret, et cuius poli, ut poli quoque fixarum, in axe universi non essent; qua re signorum zodiacalium poli ad aequatores appropinquarent aut ab iis recederent, et motus fixarum acceleraretur aut retardaretur, iuxta modum quem nunc memorare longius est. Sed quoniam obliquitas apud plerosque [auctores] 23° 35′ est, nos hac quantitate, utpote iure recepta, in considerationibus nostris utemur (\AR{استعملناه في الاعتبار مُسلما}) ». — \Name{Naṣīr ad–dīn aṭ–Ṭūsī} autem, in suo Libello de iis quae praecipue memoranda sunt in astronomia\PrNote{2}{161}{\textit{At-tadhkirah fī ‘ilm al-hay’ah,} in IV capite (\textit{faṣl}) secundae sectionis (\textit{bāb}), f. 38,r.-39,r. codicis Bibliothecae Laurentianae, commentaria \Name{Qāḍī-–zādeh} quoque continentis.— Locus, Gallice in compendium redactus, est apud \Name{Carra de Vaux}, \textit{Les} \textit{sphères célestes selon Nasîr-eddîn Attûsî,} in calce operis P. \Name{Tannery}, \textit{Recherches sur l’histoire de} \textit{l’astronomie ancienne,} Paris 1893, p. 346.}, haec narrat: « Declinatio tota, antiquis et recentioribus observationibus comperta, non una eademque est; sed quantitas a veteribus inventa maior est ea quam recentiores metiti sunt. Quod aliquis recentior invenit ducitur interdum minus esse quam quod antiquior reperit, cum maxima quantitas comperta 24° non attingat\PrNote{3}{161}{Indici astronomi semper 24° habent. — \Name{Qāḍī-zādeh} ad hunc locum monet: « Putant quidam id [i. e. 24°] sapientes Indorum invenisse, eandemque quantitatem notissimam Euclidis tempore fuisse, quare in libro suo [Euclidem], post latus hexagoni in circulo inscripti supputatum, latus pentedecagoni in circulo inscripti deduxisse, cum essent 24 quintadecima pars circumferentiae ». — Nec aliter Quṭb ad-dīn \Name{Maḥmūd ash–Shīrāzī}, \textit{at--tuḥfah ash-shāhiyyah,} f. 5,v.: « Putant quidam Indos omnes in hac quantitate [i. e. 24°] consentire, et 24° fuisse obliquitatem tempore Euclidis; qua re eum in libro suo deduxisse latus pentedecagoni, cum essent 24 quintadecima circumferentiae pars ». — Mirum satis in XV et XVI propositionibus quarti libri \Name{Euclidis}, de inscribendis in circulo hexagonis et pentedecagonis regularibus, quosdam obliquitatem eclipticae adumbratam vidisse!}, minima autem a 23° $\qfrac{1}{2}$ + $\qfrac{1}{2\times 10}$ [= 23° 33′] non decrescat\PrNote{4}{161}{\Name{Qāḍī-zādeh}: « Ita tempore quo hic liber scriptus est; sed postea auctor ipse, novis observationibus quas Marāghah [in urbe] instituit, 23° 30′ invenit, quae est minima quantitas adhuc reperta ». Et re vera \Name{Naṣīr ad-dīn}, in tabulis suis \textit{īlkhānicis}, obliquitatem 23° 30′ recepit.}. Plerique (\AR{الجمهور}) eam 23° $\qfrac{1}{4}$ + $\qfrac{1}{3}$ [= 23° 35′] statuunt. Ob has discrepantias putaverunt quidam eclipticam in latitudine moveri et circulo aequinoctiali appropinquare; quod si verum esset, alia sphaera statui deberet talem motum zodiaco deferens. Si ecliptica moveretur, posset circumferentiam perficere; aut non perficere, sed ad limitem quemdam pervenire unde postea rediret. Limes quisque autem exsistere posset \Nal{162}aut post binos eclipticae in aequatorem casus, aut tempore secundi casus, aut inter duos casus; hoc vero [triplici modo, scilicet] post dimidium circulum peractum, aut tempore dimidii circuli exacte, aut ante semicirculum perfectum. Posset demum quoque ecliptica ad spatium inter duos casus non pervenire, cum ea redire cogiteretur aut tempore primi sui in aequatorem casus aut ante eum. Sunt ergo hypotheses octo; iuxta priores quinque binae zodiaci medietates, borealis nempe et australis, inter se permutarentur simul cum proprietatibus suis; et iuxta tres ex iis [quinque] singulae zodiaci medietates in singulas aequatoris medietates [interdum] inciderent. Iuxta priores septem hypotheses dimidia eclipticae pars cum dimidia aequatoris sibi proxima conveniret; quotiescumque hoc fieret, dies noctesque omnibus Terrae locis inter se aequarentur, et variae anni partes deficerent. Iuxta autem hypothesim ultimam [seu octavam]\PrNote{1}{162}{Qua cum aequatore ecliptica nunquam convenire censetur.} nonnisi incrementum aut decrementum consequeretur in altitudinibus [Solis] et in longitudinibus dierum noctiumque ».

\Name{Quṭb ad–dīn Maḥmūd ash–Shīrāzī}, qui mense ramaḍān 710 (Febr. 1311 Chr.) obiit, in sua \textit{at–tuḥfah ash–shāhiyyah} (f. 5,v.–6,r.) dicit nullam certam decrementi proportionem inveniri inter diversas obliquitatis quantitates diversis temporibus dimensas.

Qui historiam astronomiae scripserunt dicunt in secunda saeculi XVI Chr. medietate quosdam primo continuam obliquitatis deminutionem agnovisse, ut \Name{Ignatium Danti} in suo \textit{Trattato dell’Astrolabio,} Firenze 1569, licet alii multi illius aetatis eam in dubium vocavissent; \Name{Tychonem Brahe} (1546–1601) eandem e mutatis latitudinibus stellarum argumentatum esse; \Name{Eulerum} (1707–1783) demum legibus mechanicae caelestis demonstravisse.
\ComPar{A04b}{b}{\Go{la-n12}{Pag. 12, l. 27–32}.}{}

Regula ad inveniendam \textit{Solis} vel cuiuscumque gradus eclipticae \textbf{\textit{declinationem}} e constructione \Name{Ptolemaei}, \textit{Almag.} I, 12 (ed. Halma, t. I, p. 56–58) consequitur. Sit \Gr{ε} obliquitas eclipticae, \Gr{δ} declinatio dati gradus, L longitudo Solis vel dati gradus; Ptolemaeus per notum theorema Menelai demonstrat
\LDisp{}{$\dfrac{\text{chorda 180°}}{\text{chorda } 2\text{\Gr{ε}}} = \dfrac{\text{chorda 180°}}{\text{chorda } 2\text{\Gr{δ}}} \times \dfrac{\text{chorda } 2L}{\text{chorda 180°}}$.}

\noindent Cum chorda 180° = diametro sit (2R), si pro chordis sinus adhibeantur exit
\LDisp{}{$\dfrac{2R}{2 \sin \text{\Gr{ε}}} = \dfrac{2R}{2 \sin \text{\Gr{δ}}} \times \dfrac{2 \sin L}{2R}$,}

\noindent unde formula \Name{al–Battānī}
\LDisp{}{$\sin \text{\Gr{δ}} = \dfrac{\sin L \sin \text{\Gr{ε}}}{R}$\PrMark{2}.}\PrText{2}{162}{Radius apud Ptolemaeum et al–Battānī est sexaginta partium; in formulis nostris trigonometricis sumitur contra $R = 1$, qua re iuxta nostrum usum regula auctoris fit $\sin \text{\Gr{δ}} = \sin L \sin \text{\Gr{ε}}$.}
\ComPar{A04c}{c}{\Go{la-n13}{Pag. 13, l. 15–18}.}{}

Similia apud \Name{Ptolemaeum} non leguntur, sed exstant in \textit{Canone} \Name{Theonis}, ed. Halma, t. I, p. 54: « Nam cum fuerit Sol inter 1° et 90° dicemus eum in Boream versus descendere [sic, \Gr{βοῤῥᾶν κατιέναι}]; cum inter 91° et 180° ad Austrum descendere; inter 181° et 270° in Austrum versus ascendere [sic, \Gr{νότον ἀνιέναι}]; inter 271° et 360° ad Boream ascendere ». \Nal{163}Item in tabulis declinationum Solis, sub columnis graduum eclipticae, \Name{Theon}, I, 144 scribit:
\LDisp{}{A 0° ad 90°: \Gr{Βοῤῥαῖος καταβαϑμός}, descensus borealis.}
\LDisp{}{A 90° ad 180°: \Gr{Νότιος καταβαϑμός}, descensus australis.}
\LDisp{}{A 180° ad 270°: \Gr{Νότιος ἀναβαϑμός}, ascensus australis.}
\LDisp{}{A 270° ad 360°: \Gr{Βοῤῥαῖος ἀναβαϑμός}, ascensus borealis.}

Ut apud al–Battānī legimus in \textit{Libro de las taulas alfonsies,} cap. XX (\textit{Libros del saber} \textit{de astronomia,} t. IV, p. 136): « et si el logar fuer de un grado fata tres signos. el sol es suuiente en septentrion. et si fuer de tres signos fata .VI. es decendiente en septentrion. et si fuer de .VI. signos fata .IX. es decendiente en mediodía. et si fuer de .IX. signos fata .XII. es suuiente en mediodía ».
\ComHead{Ad caput V}{A05}{}{Ad caput V.}
\ComPar{A05a}{a}{\Go{la-n13}{Pag. 13–14}.}{}

Calculus \textit{ascensionis rectae}: Sit \Gr{δ} declinatio dati gradus eclipticae, \textit{\Gr{α}} ascensio recta eiusdem, \Gr{ε} obliquitas eclipticae; \Name{Ptolemaeus}, \textit{Almag.} I, 13 (ed. Halma, t. I, p. 60–61) per theorema Menelai demonstrat
\LDisp{}{$\dfrac{\text{chorda } 2\alpha}{\text{chorda 180°}} = \dfrac{\text{chorda } 2\text{\Gr{δ}}}{\text{chorda } (\text{180°} - 2\text{\Gr{δ}})} \times \dfrac{\text{chorda } (\text{180°} - 2\text{\Gr{ε}})}{\text{chorda } 2\text{\Gr{ε}}}$.}

\noindent Sinibus pro chordis adhibitis, deducitur
\LDisp{}{$\dfrac{2 \sin \alpha}{2R} = \dfrac{2 \sin \text{\Gr{δ}}}{2 \cos \text{\Gr{δ}}} \times \dfrac{2 \cos \text{\Gr{ε}}}{2 \sin \text{\Gr{ε}}}$,}

\noindent unde formula \Name{al–Battānī}
\LDisp{}{$\sin \alpha = R\,\dfrac{\sin \text{\Gr{δ}} \cos \text{\Gr{ε}}}{\cos \text{\Gr{δ}} \sin \text{\Gr{ε}}}$.}

\Name{Ḥabash}, qui eadem aetate qua al–Battānī vixit, cum tabulas tangentium et cotangentium (radio 60 partium sumpto) construxisset, in suo opere (fol. 88,r.) brevius potuit
\LDisp{}{$\sin \alpha = R\,\mathrm{tg}\,\text{\Gr{δ}}\,\mathrm{cotg}\,\text{\Gr{ε}}$}

\noindent docere.
\ComPar{A05b}{b}{\Go{la-n14}{Pag. 14, l. 10–12}.}{}
\LFig{\begin{tikzpicture}[x=0.9935pt,y=-0.9935pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (133.00,131.00);
\draw[line width=1.33pt] (73.18,73.82) circle[radius=55.19];  % the horizon FENO
\draw[line width=1.43pt] (73.48,18.63) -- (72.91,129.02);  % the meridian PN
\draw[line width=1.32pt] (17.99,74.26) arc[start angle=-133.17,end angle=-46.98,radius=80.78];
\draw[line width=1.45pt] (26.84,103.81) arc[start angle=174.32,end angle=287.76,radius=65.65];
\draw[line width=1.29pt] (73.03,105.86) arc[start angle=51.05,end angle=-37.72,radius=62.13];
\fill plot[smooth cycle,tension=0.5] coordinates {(74.06,73.44) (73.77,74.15) (73.06,74.44) (72.35,74.15) (72.06,73.44) (72.35,72.73) (73.06,72.44) (73.77,72.73)};  % the dot of the zenith Z on the meridian
\fill plot[smooth cycle,tension=0.5] coordinates {(68.91,109.18) (68.72,109.62) (68.28,109.81) (67.84,109.62) (67.65,109.18) (67.84,108.74) (68.28,108.55) (68.72,108.74)};  % the full stop after P
\node at (73.25,12.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.64pt}{7.99pt}{N}};
\node at (68.28,30.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.46pt}{7.51pt}{X}};
\node at (85.19,37.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.93pt}{8.46pt}{C}};
\node at (67.08,47.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.36pt}{7.39pt}{M}};
\node at (90.62,60.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.36pt}{7.63pt}{R}};
\node at (42.68,66.44) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.72pt}{9.66pt}{♈}};
\node at (9.77,73.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.42pt}{7.75pt}{E}};
\node at (66.32,73.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.95pt}{7.39pt}{Z}};
\node at (133.14,75.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{7.15pt}{O}};
\node at (18.20,106.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.50pt}{7.99pt}{F}};
\node at (65.47,107.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.84pt}{7.87pt}{P}};
\end{tikzpicture}}

[Calculo ascensionum rectarum cuiuscumque puncti eclipticae cognito, auctor nunc vult ostendere quo modo tempus culminationis eorum punctorum deprehendatur, scilicet gradus aequatoris caelestis qui, culminationis tempore, ab horizonte datae urbis ascendit.

Sphaera caelestis proiiciatur in planum horizontis FENO datae urbis; sit P polus, PN meridianus, EMO circulus aequinoctialis, {♈} initium Arietis, F{♈}C ecliptica, F ascendens, C initium Capricorni, PC colurus solstitialis. Necessario {♈}R, scilicet arcus aequatoris caelestis inter punctum {♈} aequinoctii vernalis et R coluri solstitialis interceptus, est 90 graduum; item 90° debet semper esse arcus EM, horizonte et meridiano interceptus. Manifeste erit igitur quocumque tempore E{♈} = MR. — Sit X punctum eclipticae cuius culminatio quando eveniat scire volumus; erit XC eius longitudo ab initio Capricorni supputata,\Nal{164} MR eius ascensio recta a coluro solstitiali hiemali. Quoniam vidimus MR aequari E{♈} (quae est ascensio obliqua respondens arcui {♈}F eclipticae), numerus graduum arcu MR contentus aequabitur gradui aequatoris tunc ab horizonte ascendenti; idque omnibus Terrae locis.

Calculus arcus MR, cum XC datus sit, facillime reducitur ad supputationem arcus M{♈} cum X{♈} sit datus, quod est problema ab al–Battānī parum antea resolutum. Ergo « unus idemque numerus » auctoris significat quocumque tempore quolibet Terrae loco haberi relationem
\LCenter{asc. recta gradus eclipticae X culminantis, a coluro Capricorni supputata =}
\LCenter{asc. obliqua gradus eclipticae F ascendentis,}

\noindent id est
\LCenter{90° + asc. recta gradus culminantis, ab initio Arietis supputata =}
\LCenter{asc. obliqua gradus ascendentis.}

Tabulae ergo Albatenianae ascensionum rectarum, fol. 179,v.–181,r., ascensiones a coluro Capricorni supputant, non, ut communis Graecorum et noster est usus, ab initio Arietis. Hoc modo, ut exemplum praebeam, e tabulis statim cognoscitur finem decimi gradus Piscium (i. e. 340° ab initio Arietis) culminare eodem tempore quo ascendit punctum circuli aequinoctialis ab aequinoctio vernali 71° 34′ distans. — \textsc{Schiaparelli}.]

\Name{Ḥabash} ascensiones rectas semper ab initio Arietis supputat, ut ceteri Arabici astronomi hucusque editi facere solent; Abū ‘Alī al–Ḥasan tamen (\Name{Aboul Hhassan}, cap. XXXII, p. 218–227 et in tabulis) usum Albatenianum sequitur. \Name{Ibn Yūnus} (teste \Name{Delambre}, p. 122) duplicem tabulam ascensionum rectarum condidit, id est tam ab initio Arietis quam a coluro solstitiali Capricorni eas supputans; idemque fecit Ulugh Beg (\Name{Oloug Beg}, p. 67 textus, 93 vers., in VII cap. secundae partis), qui postea ascensionibus a coluro solstitiali hiemali supputatis utitur in calculis astrologicis directionis significatoris (p. 161 textus, 214 vers.) et proiectionis radiorum (p. 158 textus, 210 vers.), in quibus commodius est distantias a coluro solstitiali quam a coluro aequinoctiali sumere. Tabulas ascensionum rectarum a coluro solstitiali hiemali incipiendo construxit etiam, pro singulis eclipticae minutis, \Name{‘Abd al–Qādir ibn} \Name{Muḥammad al–Fayyūmī}, anno 1022 heg. (1613–14 Chr.) mortuus, quae in Bibliotheca Kahirensi asservantur; cfr. \Name{Suter}, \textit{Die Mathematiker und Astronomen der Araber,} p. 193, nr. 479.

Ascensiones obliquae autem semper ab Arietis initio supputantur.
\ComHead{Ad caput VI}{A06}{}{Ad caput VI.}
\ComPar{A06a}{a}{\Go{la-n17}{Pag. 17, l. 10–11}.}{}

Male Plato 3500. — Veteres illi igitur gradum circumferentiae terrestris censebant 75 milliariorum esse; quae 65 (apud Platonem 85) in fine capitis leguntur error videntur, ut in pag. 19, adn. 8, dixi. Talis gradus origo Graeco–syria est. Milliarium Romanum (1479, 5 metrorum) septem complectitur stadia \textit{philetaeria} (213,048 m.) in Aegypto et Syria, Romano imperio declinante, quam maxime pervulgata. Stadia quorum 180 000 \Name{Ptolemaeus} circumferentiae terrestri tribuit, scriptores Graeco–syrii philetaeria esse crediderunt; statuerunt igitur aequatorem Terrae 27 000 milliariorum, gradum 75 milliaria complecti. Arabes quidam autem, milliaria Romana cum Arabicis (1973 m.) confundentes, scriptorum Syrorum numeros absque mutatione receperunt. Conferantur quae disserui in \textit{Il valore metrico del grado di meridiano\Nal{165} secondo i geografi arabi,} in \textit{Cosmos} di \Name{Guido Cora}, t. XI, Torino 1892, p. 50–53 (= p. 9–11 opusculi seorsum editi); addatur quod \Name{Iacobus Edessenus}, anno 708 vel 710 Chr. mortuus, in \textit{Hexemerone} suo Syriaco scribit, quosdam gradum 90 milliariorum, alios vero 75 facere (A. \Name{Hjelt}, \textit{Études sur l’Hexaméron de Jacques d’Édesse,} Helsingfors 1892, p. 20).

Dimensionem gradus meridiani quam, al–Ma’mūn regnante (813–833 Chr.), astronomi Arabici inter urbes Palmyram (Tadmur) et ar–Raqqah, atque in planitie Sinǵār (Mesopotamiae) perfecerunt, al–Battānī non memorat. Invenerant illi, inter 35° et 36° circiter latitudinis, gradum 56 $\qfrac{2}{3}$ milliariorum Arabicorum esse, hoc est 111 814,67 m.; errore igitur 877 metrorum tantum lapsi erant. Cfr. quae scripsi \textit{l. c.} p. 53–63, 195-121 (= p. 12–39 opusculi seorsum editi).
\ComPar{A06b}{b}{\Go{la-n17}{Pag. 17, l. 22}.}{}

Indi insulam \textit{Laṅkā} (Taprobanem, hodie Ceylan), in aequatore posita, medium longitudinis Terrae locum obtinere censebant; Arabes, traditionem Indicam haud recte intelligentes, meridianum centralem Terrae per insulam, nullo nomine notam et in aequatore inter Indiam Aethiopiamque sitam, transire statuerunt. Locum abscissionis meridiani centralis et aequatoris appellaverunt \textit{qubbat al–arḍ} « fornicem Terrae », ut auctor dicit, vel tantum \textit{al–qubbah} « fornicem, cupolam », unde vox corrupta \textit{Catha} in vetere astrologiae \Name{‘Alī ibn Abī ’r–riǵāl} versione Latina\PrNote{1}{165}{\Name{Albohazen Haly filii Abenragel,} \textit{De} \textit{iudiciis astrorum libri octo, doctorum aliquot virorum opera in Latinum sermonem conversi, postremo a barbarie vindicati et puritati linguae} \textit{donati, per Antonium Stupam.} Basileae 1571, lib.VIII, cap. 8, p. 374.}.

Nomine quoque \textit{qubbat Uzayn} (vel \textit{Azīn} \AR{ازين}) innotuit; primum meridianum enim insulae Laṅkā censebant Indi per celeberrimam apud eos urbem \textit{Ujjayinī} (\Gr{Ὀζήνη} Ptolemaei, hodie Uǵayn \AR{اجين} in provincia Mālwa Indiae centralis, 75° 51′ 45″ E Gr., 23° 11′ 10″ lat. N) transire, commerciis florentissimam primis tribus saeculis aerae Christianae, et fortasse praecipuam studiorum astronomicorum in India sedem. Arabes plerumque \textit{Uzayn} vel \textit{Azīn} (nam, vocalium notis ut mos est omissis, \AR{ازين} utroque modo legi potest) cum ipsa insula Laṅkā confuderunt, et in aequatore posuerunt; seriores, puncto in scriptura omisso, \textit{Arīn} (\AR{ارين}) pronuntiaverunt, unde \textit{Arin}, \textit{Arim, Arym} apud nostrates aevi medii. Legantur quae optime disseruit \Name{Reinaud}, \textit{Introduction générale à la Géographie} d’\Name{Aboulféda}, Paris 1848, pag. CCXXXVI–CCLIV; ex Arabibus est praesertim \Name{al-Bīrūnī} (\textit{India,} p. 158–159 textus, I, p. 306–308 versionis Anglicae) consulendus.
\ComPar{A06c}{c}{\Go{la-n17}{Pag. 17, l. 22–27}.}{}

Iam in versione notavi lineas 7–25 iisdem verbis apud \Name{al–Mas‘ūdī}, \textit{Prairies,} t. I, p. 179–181, legi, qui ea « sapientibus » (\textit{al–ḥukamā’}) tribuit; al–Battānī autem anonymis « veteribus » (cfr. l. 3). Videbimus in adnotatione \textbf{\textit{d}} primam huius VI capitis fontem esse Graeco–syriam. Auctor noster relata refert, nec probans nec improbans, ut in cap. L (p. 120––123) de distantiis et magnitudinibus sphaerarum et corporum caelestium; mirum tamen eum duos crassos errores harum linearum non reiecisse. [Superficies enim quadrilateri sphaerici duobus parallelis duobusque meridianis definiti non invenitur amplitudinem angularem latitudinis\Nal{166} in amplitudinem angularem longitudinis multiplicando, cum gradus alterius paralleli in mensuris linearibus necessario differant a gradibus alterius. Sed etiamsi areas ut auctor dicit supputare liceret, calculus falsus esset; dimidium circumferentiae non in sextam partem omnium 360°, sed in tertiam eorum 180° quos latitudo a polo ad polum complectitur multiplicari deberet, qua re superficies non $\qfrac{1}{12}$ sed $\qfrac{1}{6}$ Terrae inveniretur\PrNote{1}{166}{Error denuo pag. 19, l. 21, legitur.}. — Area zonae sphaericae aequatore et parallelo 60 graduum interceptae est ad sphaeram totam ut sinus 60° est ad diametrum; ergo dimidium illius zonae erit ad sphaeram totam ut sinus 60° (i. e. $\qfrac{1}{2}$$\smash{\sqrt{3}}$ vel 0,8660) ad duplam diametrum (i. e. 4, cum radius = 1 sumptus sit). Pro 0,8660 : 4 seu 0,2165 : 1 veteres illi 1 : 12 seu 0,0833 : 1 invenerunt, quod est ter fere minus veritate. — \textsc{Schiaparelli}.]
\ComPar{A06d}{d}{\Go{la-n17}{Pag. 17–19}.}{}

\textit{Marium terrarumque descriptio.} — In versione iam suis locis indicavi auctores Arabicos qui ex eodem ignoto fonte hauserunt a quo al–Battānī notitias suas derivavit; dixique auctoris nostri locum iam a \Name{Reinaud} editum et Gallice versum esse. Restat ut quis sit hic fons communis investigemus.

Antiquissimi omnium Arabicorum scriptorum qui in libris suis, hodie quoque exstantihus, talia de maribus narrent sunt \Name{Ibn Rosteh}, qui inter annos 285 et 300 heg. (898–913 Chr.) scripsit, et \Name{Qodāmah ibn Ǵa‘far}, anno 337 heg. (inc. 10 Iulii 948) mortuus; al–Kharaqī autem, ut infra videbimus, notitias suas ab \Name{al-Ǵayhānī} (qui paulo post 301 heg., 913–14 Chr. scripsit) « aliisque sapientibus » se mutuatum esse dicit. Omnes ergo pertinent ad aetatem nostri. Sed maiorem lucem nobis locus \Name{al–Mas‘ūdī}, \textit{Tanbīh,} p. 51, affert; de mari Indico haec enim narrat: « Iuxta eos qui operam dederunt metiendae et effingendae Terrae secundum eius loca in longitudinibus et latitudinibus astronomicis, longitudo huius maris ab ortu ad occasum 8000 milliariorum complectitur; latitudo in septentriones 2700, et dicitur [etiam] 1900. Talia referunt \Name{Ptolemaeus} atque alii qui ante et post eum vixerunt; ultimus qui haec in islāmismo assecutus sit, est \Name{Ya‘qūb ibn Isḥāq al–Kindī} in epistula sua de maribus eorumque accessu et recessu, et eius discipulus \Name{Aḥmad ibn aṭ-Ṭayyib} in epistula de utilitatibus marium, montium et fluviorum ». Eosdem \Name{al–Mas‘ūdī}, \textit{Prairies,} t. I, p. 276, memorat, ubi de latitudine maris Romani loquitur\PrNote{2}{166}{Alibi (\textit{Prairies,} I, p. 256), de Romanorum mari iterum loquens, al-Battānī laudat: « Multi tabularum astronomicarum auctores, inter quos sunt Muḥammad ibn Ǵābir \Name{al-Battānī} aliique, dicunt in operibus astronomicis suis eius longitudinem 5000 milliariorum esse, eiusque latitudinem variare ab 800 ad 700 et 600 milliaria ».}. Attingimus hoc modo tempus aetatem al–Battānī praecedens; nam al–Kindī, qui pro se versionem Geographiae Ptolemaei facere mandaverat\PrNote{3}{166}{Cfr. meum \textit{al-Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo,} pag. 6, adn. 10 (Memorie della R. Accademia dei Lincei, Classe di scienze morali, ser. V, t. II, 1894).}, anno circiter 260 heg. (inc. 26 Octob. 873) obiit; eius discipulus Aḥmad ibn aṭ-–Ṭayyib as–Sarakhsī anno 286 (inc. 16 Ian. 899).

Consideretur nunc gradum 75 milliariorum a scriptoribus Graeco–syriis originem ducere, ut in adn. \textbf{\textit{a}} ostendi; addatur quod in secunda huius operis parte demonstrabo\PrNote{4}{166}{Id iam exposui in opusculo meo \textit{Le tabelle} \textit{geografiche d’al-Battânî tradotte ed annotate,} Torino 1898, p. 3 (= Cosmos di Guido Cora, ser. II, t. XII, p. 163).}, in tabulis nempe Albatenianis longitudinum et latitudinum urbium vestigia Syriaca haud dubia agnosci; coniectura non erit temeraria Arabes veteres a \Name{Syris} notitias illas geographicas illasque \Nal{167}mensuras marium accepisse. Coniectura autem certissima fit, cum re vera omnes hae mensurae iam apud celebrem scriptorem Syrum \Name{Iacobum Edessenum}\PrNote{1}{167}{Natus est anno 633 Chr. circiter, obiit 708 vel 710. Pars geographica Syriace et Latine legitur apud A. \Name{Hjelt}, \textit{Études sur l’Hexaméron de} \Name{Jacques} d’\Name{Édesse}, \textit{notamment sur ses notions géographiques contenues dans le 3\textsuperscript{me} Traité,} Helsingfors 1892.} reperiantur.

Si nunc quaeramus unde Graeco–Syrii haec omnia collexerint, non possumus nisi verbis supra adductis \Name{al-Mas‘ūdī} adsentiri, ea nempe a \textit{Geographia} \Name{Ptolemaei} primam originem trahere. Milliaria in gradus convertantur, gradu 75 milliariorum sumpto, nulloque discrimine facto inter gradum meridiani et gradus parallelorum (quem errorem vidimus in adn. \textbf{\textit{c}} auctores illos iam fecisse); invenietur omnia perfecte cum mappa \Name{Ptolemaei} convenire. Quod mirum est \Name{Reinaud}\PrNote{2}{167}{In libro quem p. 17, adn. 1, indicavi.} et \Name{Lelewel}\PrNote{3}{167}{J. \Name{Lelewel}, \textit{Géographie du moyen âge,} Breslau 1852, t. I: Cartes de géographes, p. 36-38.} non solum non agnovisse, sed interdum negasse; prior enim, lectionem codicis quae mari Indico 1900 (pro 900) milliaria latitudinis ultra aequatorem tribuit considerans, scribit, p. CCLXXXIV: « Mille et neuf cents milles, à raison de soixante et quinze milles par degré, donnaient un peu plus de vingt–cinq degrés. Voilà un des motifs qui me font croire qu’Albateny n’a pas admis le système de Ptolémée, relativement à la prolongation du continent africain du côté de l’est ». Qua re in delineanda imagine mundi ad mentem al-Battānī (vel potius veterum Graecorum et \Name{Syrorum} quos al–Battānī transcripsit) ponit littus Africanum, statim ab austro aequatoris, ab extrema Ṣomālorum peninsula in occidentem linea fere recta verti et cum littore Oceani Atlantici coniungi. \Name{Lelewel}, t. I, p. 37, adn. 86, haec oppugnat, inter alias considerationes iure observans quod latitudinem Oceani Indici determinare idem est ac terram ab eius austro ponere; sed postea addit: « Mais nourrir l’idée d’une mer interne Hind, n’est pas suivre le système de Ptolémée ou copier sa carte, et je désire disculper Albateni d’une semblable accusation ». Et p. 37, adnot. 83, aliquot mensuris Albatenianis marium relatis, perperam omnino observat: « Comptant 75 milles au degré, ces nombres paraissent trop forts même pour le système de Ptolémée. La longueur des deux mers intérieurs [Romanorum nempe et Indici], 5000 et 8000, ferait évaluer la longueur de l’habitable sur le grand cercle à 185 $\qfrac{1}{3}$ degrés [sic, sed 13000 : 75 = 173 $\qfrac{1}{3}$], à quoi il faudrait ajouter quelques degrés de plus. Pour adapter ces nombres à la carte ptoléméenne, il faudrait compter au moins 80 milles au degré du grand cercle ». Error igitur arithmeticae divisionis fortasse fuit praecipua causa qua Lelewel originem Ptolemaicam huius capitis al–Battānī negaverit; alia causa minor fuit quod eo tempore scriptores Arabici et Syrii easdem mensuras indicantes ignorabantur.

Ut melius omnia quae dixi de communi, eaque \Name{Ptolemaica}, origine descriptionum marium ostendam, atque numeros auctoris nostri passim corrigere liceat, conspectum nunc praebebo mensurarum ab al–Battānī (cum quo Ibn Rosteh convenit), al-Ǵayhānī (iuxta al–Kharaqī) et Iacobo Edesseno relatarum, ceteris Arabicis scriptoribus quoque collatis\PrNote{4}{167}{Fragmenta quae apud \Name{Qodāmah} p. 230–-231 leguntur, respondent p. 17, l. 29-33 (usque ad numerum 200), p. 18, l. 9-16, 20-24 (milliaribus circuitus insularum omissis), et p. 19, l. 2-4, versionis meae al-Battānī.}.
\begin{LBlock}{53.2mm}{35.7mm}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{al-Battānī}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{al-Ǵayhānī}}}\rlap{\hspace*{132.72mm}\smash{\raisebox{-.55\baselineskip}{\makebox[0pt][c]{Iacobus Edessenus}}}}}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{et Ibn Rosteh}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{apud al-Kharaqī}}}}
\end{LBlock}

\noindent \Name{Terra habitabilis:}
\begin{LBlock}{6.3mm}{39.2mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{13.500}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 180°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{13.500}}}\rlap{\hspace*{130.25mm}\smash{\llap{13.500}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{. . . .}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 60°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{. . . .}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}\rlap{\hspace*{132.29mm}\smash{\rlap{[= 60°]}}}}
\end{LBlock}
\LMark{\Nal{168}}
\begin{LBlock}{53.2mm}{35.7mm}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{al-Battānī}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{al-Ǵayhānī}}}\rlap{\hspace*{132.72mm}\smash{\raisebox{-.55\baselineskip}{\makebox[0pt][c]{Iacobus Edessenus}}}}}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{et Ibn Rosteh}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{apud al-Kharaqī}}}}
\end{LBlock}

\noindent \Name{Mare Indorum}\PrNote{1}{168}{\Name{Ibn Rosteh}, \Name{Qodāmah}, \Name{al-Mas‘ūdī}, ut p. 17, adn. 4, dixi, numeros al-Battānī confirmant; 1700 apud \Name{al-Kharaqī} est amanuensis error (\AR{سبع} 7 pro \AR{تسع} 9) in codicibus Arabicis perfrequens. Fons Arabicus (al-Kindī?) ergo iam 1900 habebat; sed vera lectio antiquissima est 900 ut ex mappa \Name{Ptolemaei} et \Name{Iacobo Edesseno} patet (« in latitudinem circa 900 milliaria a loco aequinoctiali meridiem versus irrumpit usque ad terram a terminis eius australibus versus meridiem sitam, quae ab hominibus incognita appellatur et prorsus inhabitabilis est », \Name{Hjelt}, \textit{L’Examéron,} p. LXVI). Cfr. locum \Name{al-Mas‘ūdī}, \textit{Tanbīh,} p. 51, supra (p. 166) adductum.}:
\begin{LBlock}{6.3mm}{39.2mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{8000}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 106° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{8000}}}\rlap{\hspace*{130.25mm}\smash{\llap{8000}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo tota,}}}\rlap{\hspace*{63.41mm}\smash{\llap{2700}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 36°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{2700}}}\rlap{\hspace*{130.25mm}\smash{\llap{2700}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{cuius ab aequatoris austro}}}\rlap{\hspace*{63.41mm}\smash{\llap{1900}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 25° $\qfrac{1}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{1700}}}\rlap{\hspace*{130.25mm}\smash{\llap{900}}}\rlap{\hspace*{132.29mm}\smash{\rlap{[= 12°]}}}}
\end{LBlock}

\noindent \Name{Sinus Barbaricus}\PrNote{2}{168}{Est \Name{Ptolemaei} \Gr{Βαρβαρικὸν πέλαγος}, sed apud hos Arabes sinum ‘Aden designare videtur. \Name{Ptolemaeus} \Gr{Βαρβαρία} appellat littora quae a promontorio Guardafui ad insulam Zanzibar protenduntur. — Iidem numeri apud \Name{al-Mas‘ūdī}, \textit{Prairies,} I, 231, et \Name{Barhebraeum}, p. 135 textus.}:
\begin{LBlock}{6.3mm}{55.8mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{500}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 6° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{500}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{100}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 1° $\qfrac{1}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{100}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}}
\end{LBlock}

\noindent \Name{Mare al–Qolzum}\PrNote{3}{168}{Latitudo 700 milliariorum est quoque apud \Name{Ibn Rosteh} et \Name{al-Mas‘ūdī}, \textit{Prairies,} I, 237; est ergo lectio antiqui fontis Arabici. Sed rectius \Name{Iacobus Edessenus} et Barhebraeus (l. l.) 400. — De hoc mari cfr. adn. \textit{e}.}:
\begin{LBlock}{6.3mm}{33.0mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{1400}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 18° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{1400}}}\rlap{\hspace*{130.25mm}\smash{\llap{1400}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo in extremitate}}}\rlap{\hspace*{63.41mm}\smash{\llap{200}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 2° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{200}}}\rlap{\hspace*{130.25mm}\smash{\llap{200}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo in originis loco}}}\rlap{\hspace*{63.41mm}\smash{\llap{700}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 9° $\qfrac{1}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{700}}}\rlap{\hspace*{130.25mm}\smash{\llap{400}}}\rlap{\hspace*{132.29mm}\smash{\rlap{[= 5° $\qfrac{1}{3}$]}}}}
\end{LBlock}

\noindent \Name{Mare al–Baṣrah}\PrNote{4}{168}{\Name{Ibn Rosteh} eosdem habet numeros; itemque \Name{al-Mas‘ūdī}, \textit{Prairies,} I, 238, scribit: « huius sinus longitudo est 1400 milliariorum; latitudo in originis loco 500, sed interdum latitudo eius duarum extremitatum fit 150 milliariorum ». Sed « eius duarum extremitatum » (\AR{طرفيه}) manifeste error scripturae est pro pristino « recto itinere eius » (\AR{طريقه}) quod apud al-Battānī legitur. Idem error in alio al-Mas‘ūdī loco; v. adn. \textit{e}.}:
\begin{LBlock}{6.3mm}{33.0mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{1400}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 18° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{1400}}}\rlap{\hspace*{130.25mm}\smash{\llap{1400}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo in originis loco}}}\rlap{\hspace*{63.41mm}\smash{\llap{500}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 6° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{500}}}\rlap{\hspace*{106.30mm}\smash{\rlap{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{130.25mm}\smash{\raisebox{-.55\baselineskip}{\llap{700}}}}\rlap{\hspace*{132.29mm}\smash{\raisebox{-.55\baselineskip}{\rlap{[= 9° $\qfrac{1}{3}$]}}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo recto itinere}}}\rlap{\hspace*{63.41mm}\smash{\llap{150}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 2°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{150}}}}
\end{LBlock}

\noindent \Name{Terra inter mare al–Qolzum et sinum Persicum:}
\begin{LBlock}{6.3mm}{55.8mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{1500}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 20°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{1500}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}}
\end{LBlock}

\noindent \Name{Sinus viridis:}
\begin{LBlock}{6.3mm}{55.8mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{1500}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 20°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{1500}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}}
\end{LBlock}

\noindent \Name{Mare Romanorum et Aegypti}\PrNote{5}{168}{Iidem numeri apud \Name{Ibn Rosteh}; \Name{al-Mas‘ūdī}, \textit{Tanbīh,} p. 56-57; \Name{Barhebraeum}, p. 135 textus. In \textit{Prairies,} I, 256 legimus: « Multi tabularum astronomicarum auctores, e quibus Muḥammad ibn Ǵābir al-Battānī aliique, in libris suis de stellis dicunt eius longitudinem 5000 milliariorum esse, latitudinem variare a 800 ad 700 et 600 ». Eosdem numeros contra \Name{Iacobi Edesseni} refert, ex auctoritate al-Kindī et Aḥmad ibn aṭ-Ṭayyib as-Sarakhsī, ipse \Name{al-Mas‘ūdī}, \textit{Prairies,} I, 276 (cfr. \textit{Tanbīh,} p. 56).}:
\begin{LBlock}{6.3mm}{33.0mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{5000}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 66° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{5000}}}\rlap{\hspace*{130.25mm}\smash{\llap{5000}}}}
\DL{\mbox{}\rlap{\hspace*{63.41mm}\smash{\llap{600}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 8°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{600}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo}}}\rlap{\hspace*{53.50mm}\smash{\rlap{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,0) -- (0,37.6pt);}}}}}\rlap{\hspace*{63.41mm}\smash{\llap{700}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 9° $\qfrac{1}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{700}}}\rlap{\hspace*{106.30mm}\smash{\rlap{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,37.6pt) -- (0,0);}}}}}\rlap{\hspace*{130.25mm}\smash{\llap{400}}}\rlap{\hspace*{132.29mm}\smash{\rlap{[= 5° $\qfrac{1}{3}$]}}}}
\DL{\mbox{}\rlap{\hspace*{63.41mm}\smash{\llap{800}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 10° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{800}}}}
\end{LBlock}
\LMark{\Nal{169}}
\begin{LBlock}{53.2mm}{35.7mm}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{al-Battānī}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{al-Ǵayhānī}}}\rlap{\hspace*{132.72mm}\smash{\raisebox{-.55\baselineskip}{\makebox[0pt][c]{Iacobus Edessenus}}}}}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{et Ibn Rosteh}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{apud al-Kharaqī}}}}
\end{LBlock}

\noindent \Name{Sinus Adrias:}
\begin{LBlock}{6.3mm}{55.8mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{500}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 6° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{500}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}}
\end{LBlock}

\noindent \Name{Sinus Narbonensis:}
\begin{LBlock}{6.3mm}{55.8mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{200}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 2° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{200}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}}
\end{LBlock}

\noindent \Name{Pontus}\PrNote{1}{169}{Longitudo 1060 error est; \Name{Ibn Rosteh}, \Name{al–Mas‘ūdī} (\textit{Tanbīh,} p. 66), \Name{Barhebraeus} (p. 137 textus) habent 1300, ut \Name{al–Kharaqī} et \Name{Iacobus}. Apud \Name{al-Mas‘ūdī}, \textit{Prairies,} I, 260, longitudo 1100 evidens scripturae error est pro 1300. — Cf. p. 18, adn. 12.}:
\begin{LBlock}{6.3mm}{30.9mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{1060}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 14° $\qfrac{2}{15}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{1300}}}\rlap{\hspace*{130.25mm}\smash{\llap{1300}}}\rlap{\hspace*{132.29mm}\smash{\rlap{[= 17° $\qfrac{1}{3}$]}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{300}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 4°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{300}}}\rlap{\hspace*{130.25mm}\smash{\llap{300}}}}
\end{LBlock}

\noindent \Name{Palus Maeotica}\PrNote{2}{169}{Iidem numeri \Name{al-Mas‘ūdī}, \textit{Tanbīh,} p. 67.}:
\begin{LBlock}{6.3mm}{32.6mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{300}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 4°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{300}}}\rlap{\hspace*{106.30mm}\smash{\rlap{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{116.10mm}\smash{\raisebox{-.55\baselineskip}{\rlap{paulo minor Ponto.}}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{100}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 1° $\qfrac{1}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{100}}}}
\end{LBlock}

\noindent \Name{Amnis Constantinopolis:}
\begin{LBlock}{6.3mm}{55.8mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{3}}}\rlap{\hspace*{105.09mm}\smash{\llap{3}}}\rlap{\hspace*{130.25mm}\smash{\llap{. . . .}}}}
\end{LBlock}

\noindent \Name{Mare Ǵorǵān}\PrNote{3}{169}{Iidem numeri apud \Name{al-Mas‘ūdī}, \textit{Prairies;} I, 263 et \textit{Tanbīh,} p. 60.}:
\begin{LBlock}{6.3mm}{39.2mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{longitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{800}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 10° $\qfrac{2}{3}$]}}}\rlap{\hspace*{105.09mm}\smash{\llap{800}}}\rlap{\hspace*{130.25mm}\smash{\llap{1800}}}\rlap{\hspace*{132.29mm}\smash{\rlap{[= 24°]}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{latitudo}}}\rlap{\hspace*{63.41mm}\smash{\llap{600}}}\rlap{\hspace*{65.51mm}\smash{\rlap{[= 8°]}}}\rlap{\hspace*{105.09mm}\smash{\llap{600}}}\rlap{\hspace*{130.25mm}\smash{\llap{600}}}}
\end{LBlock}

De duabus insulis maris Ǵorǵān (Caspii), Ptolemaeo ignotis, \Name{Iacobus Edessenus}, pag. LXV, haec habet: « Quo in mari, quia identidem multitudine aquarum, quae perpetuo infunduntur, nimis augetur, fieri non potuit ut insulae exstiterint. Vix enim ab antiquissimis temporibus usque ad hoc tempus duae solae insulae parvae ibi conspectae sunt, quae ad habitandum parum sunt aptae ». Cfr. quae de insulis vulcanicis in hoc mari narrant \Name{al-–Mas‘ūdī}, \textit{Prairies,} II, 26; \textit{Tanbīh,} p. 60; \Name{Aboulféda}, p. 47 sq. (textus), cet.
\begin{LBlock}{53.2mm}{35.7mm}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{al-Battānī}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{al-Ǵayhānī}}}\rlap{\hspace*{132.72mm}\smash{\raisebox{-.55\baselineskip}{\makebox[0pt][c]{Iacobus Edessenus}}}}}
\DL{\mbox{}\rlap{\hspace*{68.65mm}\smash{\makebox[0pt][c]{et Ibn Rosteh}}}\rlap{\hspace*{100.26mm}\smash{\makebox[0pt][c]{apud al-Kharaqī}}}}
\end{LBlock}

\noindent In \Name{mari Indico} sunt
\begin{LBlock}{0.0mm}{55.8mm}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{insulae\PrMark{4}}}}\rlap{\hspace*{63.41mm}\smash{\llap{1370}}}\rlap{\hspace*{105.09mm}\smash{\llap{1370}}}\rlap{\hspace*{130.25mm}\smash{\llap{1378}}}}
\DL{\mbox{}\rlap{\hspace*{8.29mm}\smash{\rlap{quarum circa Taprobanam}}}\rlap{\hspace*{63.41mm}\smash{\llap{59\PrMark{5}}}}\rlap{\hspace*{105.09mm}\smash{\llap{19}}}\rlap{\hspace*{130.25mm}\smash{\llap{19}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Circuitus \Name{Taprobanes}}}}\rlap{\hspace*{63.41mm}\smash{\llap{3000}}}\rlap{\hspace*{64.40mm}\smash{\rlap{mill.}}}\rlap{\hspace*{105.09mm}\smash{\llap{3000}}}\rlap{\hspace*{130.25mm}\smash{\llap{4000}}}}
\end{LBlock}\PrText{4}{169}{\Name{Ibn Rosteh} et \Name{Barhebraeus} (p. 136 textus) habent quoque 1370; sed 1378 \Name{Iacobi} \Name{Edesseni} est numerus \Name{Ptolemaei} (\textit{Geographia,} VII, 4, 11).}\PrText{5}{169}{Vera lectio 19, ut pag. 18, adn. 5, dixi.}

Circuitus insularum Cyrni, Sardiniae, Cypri, Siciliae et Cretae ut apud al-Battānī leguntur in Astronomia \Name{Barhebraei}, p. 135 textus, hoc tantum excepto quod 350 milliaria Cypri perperam tribuuntur Cyrno, et 200 Cyrni Cypro.

Dabo nunc totum ineditum \Name{al-Kharaqī} locum, qui maria describit\PrNote{6}{169}{Est II caput (\textit{bāb}) secundi tractatus (\textit{maqālah}); cod. Paris. f. 74,r.-76,r., cod. Laurent. f. 57,v.- -58,v. — Auctor anno 533 heg. (inc. 7 Sept. 1138) in urbe Merw obiit.}:

« Caput II: de marium descriptione eorumque in terris habitatis situ. Narrant \Name{al-Ǵayhānī} aliique sapientes in cognitione situs et extensione marium, quinque esse maria nota; quorum primum \textit{mare Indorum, mare Sinarum} quoque appellatum; secundum \textit{mare Occidentis (baḥr al-maghrib)}; tertium \textit{mare Syriae, Romanorum et Aegypti}; quartum \Nal{170}\textit{Pontus} (\textit{bunṭus}); quintum \textit{mare Ǵorǵān} (i. e. \textit{Caspium}). — \textit{Indorum maris} longitudinem ab occasu ad ortum, ab extrema \textit{Aethiopia} (\textit{arḍ al–ḥabashah}) ad extremam \textit{Indorum} et \textit{Sinensium} terram protendi, et 8000 milliariorum complecti; latitudinem 2700 milliariorum esse, et 1700 milliaria lineam aequatoris transgredi. Exire ab eo sinum prope \textit{Aethiopiam,} et in \textit{al–Barbar} versus porrigi; \textit{sinum Barbaricum} appellari; eius longitudinem 500 milliariorum esse, latitudinem eius extremitatis\PrNote{1}{170}{Codd. \AR{طرفه}, sed procul dubio legendum \AR{طريقه} « eius recti itineris » ut apud \Name{al-Battānī}.} 100. — Ex eo [Indorum mari] alium quoque sinum versus \textit{Aylah} exire, scilicet \textit{mare al–Qolzum,} cuius longitudinem 1400 milliaria complecti, latitudinem in origine 700, et eius finem versus extremitatem proximam, quae \textit{mare Viride} appelletur, 200\PrNote{2}{170}{De hoc loco cfr. adn. \textit{e}, p. 175-177.}; in eius extremitate fere acuta [urbem] \textit{al–Qolzum} esse, unde nomen mare accepisse; ex oriente eius terram \textit{al–Yemen} et \textit{‘Aden} esse, ab austro \textit{Aetkiopiam.} — Exire quoque ab eo [Indico mari] sinum ad terram \textit{Persidis (fāris)} versus, \textit{sinum Persicum} appellatum, seu \textit{mare al–Baṣrah et Persidis,} in cuius [littore] orientali sint \textit{Tīz} et [provincia] \textit{Mukrān,} in occidentali .....\PrNote{3}{170}{Codicum verba corrupta corrigere nescio.} \textit{‘Omān}; eius longitudinem 1400 milliariorum esse, latitudinem in origine 500, loco recti itineris 150. Inter hos duos sinus, \textit{Aylah} scilicet et \textit{Persidis,} terram \textit{al–Ḥiǵāz, al–Yemen} et reliquas \textit{Arabum} regiones esse, amplitudine 1500 milliariorum. — Alium quoque sinum in extremas \textit{Indorum} terras versus exire, prope suum terminum \textit{Sinum Rubrum}\PrNote{4}{170}{Ita codices, cum quo posset nomen Oceani Indici apud Graecos (\Gr{Ἐρυϑρὰ ϑάλασσα}, mare Rubrum) conferri; sed cur sinus parvus nomen totius maris receperit haud intelligitur. Collatis \Name{al-Battānī} (p. 18, l. 4 et adn. 2) atque \Name{Ibn Rosteh}, vix dubitandum est \AR{الاحمر} « rubrum » esse codicum aut ipsius auctoris errorem pro \AR{الاخضر} « viridi ».} appellatum, cuius longitudinem 1500 milliariorum. — In hoc \textit{Indorum mari} 1370 insulas, sive habitatas, sive desertas, esse, e quibus insulam magnam in extremo mari, terrae \textit{Indorum} obiectam ab oriente prope \textit{Sinarum} regionem, et \textit{Taprobanam} vel \textit{Sarandīb} appellatam; circuitum 3000 milliariorum habere; esse in ea altos montes et multos amnes; provenire ab ea\PrNote{5}{170}{Ita codd. \AR{ومنها يخرج} recte; \Name{al-Battānī} \AR{و} omittit, qua re pronomen ad montes et amnes referri debet.} rubinos et sapphiros. Circa eam 19 insulas habitatas esse, quae urbibus et pagis abundent; ex insulis huius maris insulas \textit{az–Zābiǵ}\PrNote{6}{170}{Est insula quam nos \textit{Giava} appellamus (lingua Malesica \textit{Ǵāwa} \AR{جاو}, apud Arabes XIII saeculi \textit{Ǵāwah}); cfr. quae disseruit \Name{Van der Lith} in opere \textit{Le livre des merveilles de l’Inde par le capitaine} \Name{Bozorg fils des Chahriyâr,} \textit{texte} \textit{arabe et traduction française par P. A. Van der} \textit{Lith et M. Devic,} Leide 1883, p. 231–33.}, insulas \textit{ad–Dībaḥāt}\PrNote{7}{170}{Codd. sine punctis; alii legunt \textit{ad-Dībaǵāt} (\AR{ج} ǵ pro \AR{ح} ḥ). Nomen ex Indico \textit{dvīpa,} i. e. insula, ortum; designat insulas quas hodie \textit{Laccadivas} et \textit{Maldivas} (\textit{Dībat al-mahal} apud Arabes XIV saec.) vocamus; v. \Name{Van der Lith}, 216-17.} et \textit{Qumayr}\PrNote{8}{170}{Lectionem cod. L (\AR{قمير}) servo; P \AR{قمر} habet. Nomen etiam apud \Name{al-Bīrūnī}, \textit{India,} p. 103 text. (= I, 210 vers.) scriptum invenitur, ubi procul dubio eandem regionem indicat quam ceteri Arabes \AR{قمار} \textit{Qumār} (i. e. \textit{Cambodge,} cuius veteres incolae \textit{Khmēr} erant) vocant. Locum al-Bīrūnī haud omnino recte a Sachau intellectum, melius interpretatus est \Name{de Goeje}, in versione \Name{Ibn Khordādhbeh}, p. 50, adn. 1.}, insulam \textit{Kalah}\PrNote{9}{170}{Est portus hodie \textit{Kēdā} (\textit{Quedah}) vocatus, in peninsula Malacca (Malāka \AR{ملاك}), ut demonstravit \Name{Van der Lith}, p. 255-264; cfr. quoque \Name{Ibn Rosteh} p. 88, al-Mas‘ūdī, \textit{Tanbīh,} p. 61.} a qua stamnum (\AR{الرصاص القلعي}) importetur, insulamque \textit{Sarbozah}\PrNote{10}{170}{Erat pagus vel regio in insula Sumatra, ad ripas \textit{Mūsī} fluminis, prope locum ubi nunc urbs \textit{Palembang} (\AR{ڤلمبڠ}) est; in annalibus Sinensibus \textit{Sam--bo–tsai} appellatur. V. \Name{Van der Lith}, p. 247-253 (et 102, 105, 111, 124, 158-160, 165, 176, 190); \Name{al–} \Name{–Mas‘ūdī}, \textit{Tanbīh,} p. 61; \textit{Prairies,} I, 243 (ubi nomen corruptum \textit{Serīrah} \AR{سريرة} pro \AR{سربزة}); \Name{Yāqūt} I, 61, III, 68 et 354; \Name{Aboulféda}, p. 22, 368, 375 (= II, 26, III, 126 et 132 vers.), ubi semper \textit{Serīrah}; \Name{ad–Dimashqī}, p. 22, 199, 204 (\textit{Serīrah}), cet.} a qua camphora proveniat, esse.

\Nal{171}« \textit{Mare Occidentis,} quod \textit{mare Circumdans} et a Graecis \textit{Oceanus} quoque vocetur, coniunctum esse \textit{mari Indorum,} nec eius aliquid cognosci nisi partem quae, in occasu et septentrionibus sita, terram \textit{Russorum} (\textit{ar–rūs}) et \textit{Slavorum} (\textit{aṣ–ṣaqālibah})\PrNote{1}{171}{Arabici scriptores hoc nomine Slavos et multas stirpes Germanicas designant; cfr. G. \Name{Jacob}, \textit{Studien in arabischen Geographen,} Berlin 1891-92, fasc. I, p. 17.} prospiciat. Ab ultimo termino in austro incipiens, \textit{Nigritiam} (\textit{arḍ as–sūdān}) prospectare et per fines \textit{Ultimae as–Sūs}\PrNote{2}{171}{\textit{Ultima as–Sūs} est provincia meridionalis imperii Maroccani cuius praecipua urbs hodie \textit{Tārūdānt.}}, \textit{Tingis} (\textit{Ṭanǵah}), \textit{Tāhart}\PrNote{3}{171}{Nomen erat duarum magnarum urbium a se quinque milliaria Arabica (decem fere Km.) distantes, quarum altera vetus (\textit{al-qadīmah}) cognomen habebat, altera nova (\textit{ḥadīthah}). Prior in nostris mappis \textit{Tiharet} (\textit{Tiyāret}) vocatur, altera \textit{Tāqdemt}; ambae in Algeria occidentali. Legantur quae \Name{de} \Name{Goeje} disseruit, \textit{Specimen e litteris orientalibus} \textit{exhibens descriptionem al-Magribi sumtam e Libro} \textit{Regionum} \Name{al-Ja’qubii}, Lugduni Batav. 1860, p. 103 seqq., et postea in \textit{Description de l’Afrique et de} \textit{l’Espagne par} \Name{Edrisi}, Leyde 1866, p. 100; cfr. quoque R. \Name{Basset}, \textit{Documents géographiques sur} \textit{l’Afrique septentrionale} traduits de l’arabe, Paris 1898, p. 23.}, \textit{Hispaniae, al–Ǵalāliqah}\PrNote{4}{171}{Sunt \textit{Callaeci} Romanorum, \textit{Gallaeci} aevi medii, cuius nomen in provincia hodierna \textit{Galicia} (Hispaniae borealis) exstat.} atque \textit{Slavorum}\PrNote{5}{171}{Cfr. adn. 1.} usque ad \textit{Britanniam} (\textit{al–Berṭāniyah}) transire; postea illinc protendi, ultra montes inaccessos terrasque non habitatas, in \textit{mare Orientis} versus. Hoc mare, \textit{Oceanum} scilicet, navibus non sulcari et prope littora tantum navigari; esse in eo sex insulas, \textit{Aethiopum} terram prospicientes, quae \textit{Aeternae} (\textit{al–khālidāt}) vel \textit{Beatorum} (\textit{as–su‘adā’}) appellentur. Aliam insulam, \textit{Gadira} appellatam, esse ex adverso \textit{Hispaniae,} prope \textit{sinum} qui ab hoc mari exeat, latitudinem 7 milliariorum in loco exitus habeat, inter \textit{Hispaniam} et \textit{Tingim} sit, et [antiquitus] \textit{vadus Herculis} (\textit{ma‘barat Hiraqlas}) vocatus sit, hodie \textit{az–Zoqāq} [i. e. angiportus] appelletur; hunc sinum in \textit{mare Romanorum et Syriae} influere. In tractu boreali \textit{Oceani} esse 12 insulas \textit{Britanniae.} Ex eo quoque, in septentrionibus \textit{Slavorum,} oriri sinum magnum, qui et \textit{mare Varengorum} (\textit{warank}) a gente eius littora habitante vocetur\PrNote{6}{171}{Est mare Balticum, cuius littora orientalia, IX Christi saeculo, incolebant \textit{Varengi} (Germanice \textit{Wäringer} seu \textit{Waräger}), Normannorum gens. Nomen apud Arabicos scriptores infrequens; \Name{Aboulféda}, p. 35 (= II, 42 vers.), se id tantum apud al--Bīrūnī et in \textit{Tadhkirah} Naṣīr ad-dīn scriptum invenisse testatur. — Quae autem apud \Name{al-Kharaqī} sequuntur miro modo, ut quoque infra videbimus, Balticum mare confundunt cum Palude Maeotica (Mare Azov), prope quam Bulgari muslimici incolebant, et ad quam procul dubio pertinent dimensiones hoc loco relatae.}; protendi ad terram \textit{Bulgarorum} (\textit{bulghār}) muslimorum, et in longitudinem ab ortu ad occasum 300 milliaria, in latitudinem 100 patere.

« \textit{Mare Romanorum, Africae, Aegypti et Syriae,} a sinu qui ex \textit{mari Occidentis} exeat procedens in orientem usque ad \textit{Tyrum} et \textit{Sidonem,} longitudinem 5000 milliariorum habere, latitudinem alio loco 600, alio 700, alio demum 800. Exire ab eo sinum, qui, in septentriones versus prope \textit{Romam} pergens, 500 milliaria in longitudinem pateat et \textit{Adrias}\PrNote{7}{171}{Apud Syros \textit{Adrias} (\RtoL{\Wd{SY}{ܐܕܪܝܘܣ}} \textit{adryūs}) est Mare Mediterraneum; v. F. \Name{Nau}, \textit{Notice sur le livre des Trésors de Jacques de Bartela,} in Journal Asiatique, ser. IX, t. VII, 1896, p. 309-312 (= 26-29 opusculi seorsum editi).} appelletur. Alium sinum ad terram \textit{Narbonensem} versus exire; longitudinem 200 milliariorum habere. Hoc mari esse 162 insulas habitatas, quarum 5\PrNote{8}{171}{Cod P \AR{خمسون} 50; at sensus et constructio grammaticalis (nam postea \AR{جزائر عظام} legitur) reposcunt \AR{خمس} 5, ut cod. L, \Name{al-Battānī} et \Name{Ibn Rosteh} habent.} magnas, scilicet \textit{Rhodum,} \textit{Cyprum, Samum, Siciliam} et \textit{Cretam.}

\Nal{172}« \textit{Pontum mare} terrestre (i. e. internum) appellari [quoque] \textit{mare Trapezuntis} a portu quodam in eius littore; a \textit{Lādhiqah} ultra \textit{Constantinopolim} protendi, in terram \textit{Russorum} et \textit{Slavorum}; longitudinem 1300 milliariorum, latitudinem 300 habere. Effundi in hoc mare flumen \textit{Tanaim} appellatum, a parte boreali respectu \textit{maris Maeotidis,} quod est \textit{mare Varengorum} (\textit{warank}), decurrens\PrNote{1}{172}{Mare Balticum cum Palude Maeotica confundit, ut dixi p. 171, adn. 6.}. A \textit{Ponto} prope moenia \textit{Constantinopolis} sinum egredi, amni similem\PrNote{2}{172}{Codd. corrupte \AR{ٮحرى ڡيه مايه نهر}, quod cum \Name{al-Battānī} et \Name{Ibn Rosteh} restituo \AR{يجري كانه نهر}.} et in \textit{mare Aegypti} defluentem; prope \textit{Constantinopolim,} quae sit in eius littore occidentali, 3 milliariorum latitudinem obtinere, semperque angustiorem fieri usque quo in \textit{mare Syriae et Aegypti} influat. In littore australi huius mari [\textit{Aegypti et Romanorum}] esse terras \textit{al–Maghrib}\PrNote{3}{172}{\textit{Mauritania} veterum; hodie Maroccanum imperium, Algeria et provincia Tunetana.} et \textit{Africae} usque ad \textit{Alexandriam Aegyptumque}; ex adverso, in plaga boreali, exstare terras \textit{Hispaniae, Romanorum} et \textit{Francorum} (\textit{faranǵah}) usque \textit{Antiochiam,} quam \textit{Syria} et \textit{Palaestina} subsequantur.

« \textit{Mare Ǵorǵān} sive [\textit{Caucasicae}] \textit{Portae} in longitudinem ab occasu ad ortum 800 milliaria patere, in latitudinem 600; duas insulas continere, quae temporibus actis habitarentur. Appellari quoque hoc mare \textit{mare Ābaskūn} a quodam portu eius\PrNote{4}{172}{Abuskūn, Abiskūn vel Aboskūn erat magnum emporium maritimum regionis et urbis Ǵorǵān (cuius ruinae prope Pisarak \AR{پسرك} exstant). De situ loci duae sunt sententiae; B. \Name{Dorn}, \textit{Caspia, Ueber die Einfälle der alten Russen in Tabaristan,} St. Petersburg 1875, p. 5, 6, 7, eum collocat ad hostium fluvii Gurgān \AR{ڭرڭان}, haud longe a vico \textit{Gümüshtepeh} \AR{ڭومش تپه}, ubi Mouravieff (primo saec. XIX quadrante) multas ruinas invenit; \Name{Melgunof}, \textit{Das} \textit{südliche Ufer des kaspischen Meeres,} Leipzig 1868, p. 62, 63, 112, 119-120, eum circa hodiernum mausoleum (imām-zādeh) \textit{Kharāb-i-shehr} appellatum, 10 km. a littore, 6 ab ortu urbis Ǵez \AR{جـز} (in regione Anezān provinciae Asterābād). Sed semper est prope locum quo maris littus orientale in occidentem versus se flectit.}; porrigi postea usque ad [provincias] \textit{Ṭabaristān, ad–Daylam, Shirwān,} [urbemque] \textit{Bāb al–Abwāb}\PrNote{5}{172}{Hodie \textit{Derbend.}}, et plagam \textit{Alanorum} (\textit{al–Lān})\PrNote{6}{172}{Sunt qui hodie \textit{Ossethi} vocantur.}; deinde ad \textit{Chazaros} (\textit{al–khazar}) et ostium fluminis \textit{Itil}\PrNote{7}{172}{Quod veteres \textit{Rha,} nos \textit{Volga} appellamus.}, demum ad regiones \textit{Persarum,} usque quo rursus \textit{Ābaskūn} assequatur. Nomine cuiusque regionis quam lambiat vocari; antiquitus \textit{mare Ǵorǵān} appellatum esse, hodie \textit{mare Ābaskūn} et \textit{mare Chazarorum} dici; in aliud mare non influere.

« Haec esse maria magna; reliqua esse lacus paludesque, ut lacum \textit{Khuwārizm} (i. e. \textit{Chorasmiae,} hodie \textit{Aral}), lacum \textit{Tiberiadis} in \textit{Syria,} et \textit{Īssik-kūl} prope \textit{Barsukhān}\PrNote{8}{172}{Nomina in codd. depravata. Urbs vetustioribus Arabicis geographis, ut \Name{Qodāmah}, p. 203 (ubi corrupte \AR{نوشجان} Nūshaǵān pro \AR{برسخان}), et \Name{al–} \Name{-Muqaddasī}, p. 48, 263, 275, 340, nota; lacus contra ignotus, si \Name{Qodāmah} excipiatur qui eum sine nomine l. l. memorat. Lacum tamen, in Turkestān orientali positum, iam \textit{Īssik-kūl} (\AR{ايسكول} vel corrupte \AR{السكول}) appellat liber Persicus ignoti auctoris anno 372 heg. (inc. 26 Iunii 982 Chr.) confectus et \textit{ḥudūd al-‘ālam} « Fines mundi » inscriptus; v. V. \Name{Barthold}, \textit{Otčet pojezdkije v srednjuju} \textit{Aziju s naučnoju cjelju, 1893-94} (Commentarius de itinere annis 1893-94 in Asia centrali scientiarum causa suscepto), St. Peterburg 1897, p. 31-32 (= Mémoires de l’Académie Impér. des Sciences de St.-Pétersbourg, VIII\textsuperscript{e} série, Classe historico-philologique, vol. I, nr. 4). Nomen Turcicum « lacum calidum » significat; scribendi rationes variae sunt: \textit{īssīq, issīq, īssīgh, issīgh.} Urbem Barsukhān et lacum (\textit{īssigh-kūl}) anno fere 1050 Chr. copiose describit Abū Sa‘īd ‘Abd al-Ḥayy \Name{Gardīzī} (\AR{ڭرديزي}) in suo libro \textit{zayn al–akhbār}; verba eius Persice apud \Name{Barthold}, p. 89-90, referuntur, et, Rossice versa, p. 113-114. Nomen \textit{īssīgh-kūl} scribit \Name{Muḥammad} \Name{Ḥaydar} in Persica sua « Historia Rashīdica » (\textit{ta’rīkh i rashīdī}), XVI saec. Chr.; cfr. \Name{Barthold}, p. 50.}.

\Nal{173}« Narrat \Name{Aristoteles}\PrNote{1}{173}{Totum hunc Aristotelis locum praebet quoque \Name{Quṭb ad-dīn Maḥmūd ash-Shīrāzī}, \textit{at–tuḥfah ash-shāhiyyah,} f. 158,r.} \textit{Oceanum,} quasi coronam, terram [totam] circumdare; ex eo oriri sinum in plaga occidentali, loco \textit{Vado Herculis}\PrNote{2}{173}{Cfr. supra, p. 171, lin. 12, atque infra ad textum Arabicum, p. 174 et 175. } appellato, qui, terram habitabilem ingrediens, ad orientem procedat et sit \textit{mare Aegypti, Romanorum, Africae et Syriae.} In plaga autem orientali ab eo [\textit{Oceano}] alium sinum provenire, terram habitabilem ingredientem, qui in occidentem porrigatur et sit \textit{mare Sinarum, Indorum, Persidis, al–Qolzum,} \textit{Barbarorum} (\textit{al–Barbar}). Haec sunt quae de maribus scimus ».

Textum Arabicum totius \Name{al–Kharaqī} loci praebeo iuxta codices Parisiensem (P) et Laurentianum (L):
\LArab{﴿الباب الثاني﴾ في ذكر البحور وكيفيّة وَضْعها من المساكن. قد حكى الجَيْهانيُّ\LR{\textsuperscript{1}} وغيره من العلماء بمواقع البحور وامتداداتها ان البحور المعروفة خمسة احدها بحر الهند وهو الذي يقال له ايضًا بحـــر الصين والثاني بحر المغرب والثالث بحر الشام والروم ومصر والرابع بحر بنطس\LR{\textsuperscript{2}} والخامس بحر جرجان فاما بحر الهند فانه يمتــدّ طوله من المغرب الى المشرق من اقصى ارض الحبشة الى اقصى ارض الهند والصين يكون مقدار ذلك ثمانية آلاف ميل وعرضه الفان وسبعمائة ميـــل ويجاوز خطّ الاستواء الف وسبعمائة ميل يخرج منه خليج عند ارض الحبشة ويمتدّ الى ناحيــة البربر يُسمَّي ذلك الخليـج البربريّ يكون طوله مقدار خمسمائة ميل وعرض طرفه مائة ميل ويخرج منه ايضًا خليج آخَرُ نحو أيْلةَ وهو بحر القلزم طوله الف واربعمائة ميل وعرضه في الاصل سبعمائة ميل ومنتهاه الى طرف\LR{\textsuperscript{3}} الأدْنَى الذي يُسمَّى البحر الاخضر مقدار مائتَيْ ميل وعلى طرفه المستدقّ القلزم فلذلك سُمِّيَ بـــه على شرقيّه ارض اليمـــن وعدن وعلى جنوبيّه ارض الحبشة ويخرج منه خليـج آخَرُ نحـــو ارض فارس يُسمَّى الخليـج الفارسيّ وهو بحـــر البصرة وفارس الذي على شرقيّه تِــيز ومُكران وعلى غربيّه \LR{\textsuperscript{*}}وٮحٮاله ڡى حٮٮه\LR{\textsuperscript{4}} عمان طوله الف واربعمائة ميل وعرضه في الاصل خمسمائة ميل وعرض طريقه مائة وخمسون ميـــلًا وبين هذَيْن الخليجَيْن اعني خليج ايلة وخليـج فارس ارض الحجاز واليمن وسائر بــلاد العرب فيما بين مسافة الف وخمسمائة ميل ويخرج منه خليج آخَرُ الى اقصى ارض الهند عند تمامــه يُسمَّى الخليـج الاحمر وطوله الف وخمسمائة ميل وفي بحر الهند هذا من الجزائر العامرة وغــير العامرة الف وثلثمائة وسبعون جزيرة}
\LRule

1) P \AR{الجبهانى}, L \AR{الجهيانى} — 2) P \AR{نبطس} — 3) Sic codd. pro \AR{طرفه} vel \AR{الطرف} — 4) Sic P; L \AR{وٮحٮالهِ ڡى خنبه}
\LArab{منها جزيرة ضَخْمة في اقصى البحر مقابل ارض الهند في ناحية المشرق عند بلد الصين تُسمَّى طبروباني\LR{\textsuperscript{1}} وهي سَرَنْدِيب يحيط بها ثلثة آلاف ميل فيها جِبال عظيمة وانهار كثيرة ومنهـا يخرج الياقوت الاحمر ولون السماء وحَوْلَ هذه الجزيرة تسع عشرة جزيرة عامرة فيهـا مدائن وقُرًى كثيرة ومن جزائر هـــذا البحر جزائر الزابِج وجزائر الدِّيبَجَات وقُمَيْر\LR{\textsuperscript{2}} ومنها جزيرة كَلَه التي يُجْلَب منها الرَّصَاص القَلْعِيّ وجزيرة سَرْبُزَة\LR{\textsuperscript{3}} التي يُجْلَب منها الكافور واما بحر المغرب فهو الذي يُسمَّى المحيط وتُسَمِّيه اليونانيّون اوقيانوس ويتَّصِل به بحر الهند ولا يُعْرَف منه إِلّا في ناحية المغرب والشمال عند مُحاذاة ارض الروس والصقالبة فيأخذ من اقصى المُنْتهَى في الجنوب محاذيًا لارض السودان مارًّا على حدود السوس الأَقْصَى وطنجة وتاهَرْت\LR{\textsuperscript{4}} ثمّ الاندلس والجلالقة والصقالبة الى البرطانية ثمّ يمتـــدّ من هناك وراء الجبـال\LR{\textsuperscript{5}} المسلوكة والاراضي غير المسكونة نحو بحر المشرق وهذا البحر اعني اوقيانوس لا يجري فيه السُّفُن وانّمـا يُسْلَك بالقُرْب من ساحله وفيه ستّ جزائر مقابـل ارض الحبشة تُسمَّى جزائر الخالدات وتُسمَّى ايضًا جزائر السُّعَدَاء وجزيرة اخرى تُسمَّى غديرة\LR{\textsuperscript{6}} مقابل الاندلس عند خليج يخرج من هذا البحر وعرضه حيث يخرج سبعة اميال وهـــو بين الاندلس وطنجة كان يُعْرَف بمَعْبَرَة هِرَقْلَس\LR{\textsuperscript{7}} والآن يُعْرَف بالزُّقاق وهذا الخليج ينصبّ في بحر الروم والشام وفيه اعني بحر اوقيانوس من ناحية الشمال جزائر برطانية وهي اثنتا عشرة جزيرة ويخرج منه ايضًا خليج عظيم في شمال الصقالبة يُسَمَّى ايضًا بحر وَرَنْك\LR{\textsuperscript{8}} وهم امّـــة على ساحله ويمتدّ هـــذا الخليج الى ارض بلغـــار المسلمين طوله من المشرق الى المغرب ثلثمائة ميـــل وعرضه مائة ميل وامـــا بحر الروم وافريقية ومصر والشام طوله من عنـــد الخليج الذي يخرج من بحر المغرب الى ناحية المشرق ويمتدّ الى صور وصَيْداء يكون ذلك مقدار خمسة الاف ميل وعرضه في مكان ستّمائة ميل وفي مكان سبعمائة ميل وفي مكان ثمانمائة ميل ويخرج منه خليج الى ناحية الشمال قريب من الرومية يكون طوله خمسمائة ميل يُسمَّى اذريس\LR{\textsuperscript{9}} ويخرج منه خليج آخَرُ الى ارض نرْبُونة\LR{\textsuperscript{10}} يكون طوله مائتَيْ ميل وفي هذا البحر مائة واثنتان وستّون جزيرةً عامرةً منها خمس\LR{\textsuperscript{11}} جزائر عظام وهي جزيرة}
\LRule

\Nal{174}1) P \AR{طروٮاٮى}, L \AR{طرفاٮى} — 2) P \AR{ڡمر}, L \AR{ڡمير} — 3) P \AR{سريره}, L \AR{سرٮره} — 4) P \AR{وماهرت}, L \AR{وباهرت} — 5) Sic codd., sed procul dubio addendum \AR{غير} — 6) P \AR{عديره}, L \AR{عدٮره} — 7) P \AR{بمغره مرقلس}, L \AR{بمعره هرقلس} Cfr. quoque p. 175, adn. 11; \Name{Yāqūt}, I, 61, l. 19, \AR{معبرة هِيرَقْلَس}; \Name{Qāḍī–zādeh}, in commentario ad primum caput tertiae sectionis operis \textit{at–tadhkirah,} f. 120,v., \AR{معٮره هرقل}; \Name{Quṭb ad–dīn Maḥmūd ash–} \Name{–Shīrāzī}, \textit{at–tuḥfah ash–shāhiyyah,} f. 158,r., \AR{معبره هرقلس} — 8) P \AR{ورٮله}, L \AR{ورٮك} — 9) Codd. \AR{ادرس} — 10) P \AR{برٮريه}, L \AR{ٮرٮرٮه} — 11) P \AR{خمسون}, sed postea \AR{جزاير}
\LArab{رودص وقبرس وسامس وسقلية واقريطش وامّا بحر بنطس الارضيّ فإِنّه يُسمَّى طرابزند\LR{\textsuperscript{1}} لأنّها فُرْضة عليه ويمتدّ من لاذقة\LR{\textsuperscript{2}} الى خَلْفِ قسـطنطينيّة في ارض الروس والصقالبة طوله مقدار الف وثلثمائة ميل وعرضه ثَلثمائة ميل ويدخل فيه النهر الذي يُسمَّي طانيس وهو يجري من ناحية الشمال من البحر الذي يُسمَّى مايطس وهو بحر وَرَنْك وينفجر من بحر بنطس عند سُوَر قسطنطينيّة خليج يجري فيه مائـة\LR{\textsuperscript{3}} نهر وينصبّ في بحر مصر وعرضه عند قسطنطينيّة قدر ثلثـة اميال وقسطنطينيّة هي على شاطئه الغربيّ ولا يزال يتضايق حتّى يقع في بحر الشام ومصر الذي على جنوبيّهِ بلادُ المغرب وافريقيّة الى الاسكندريّة ومصر وبحِذائه في الشمال ارض الاندلس والروم وفَرَنْجَة\LR{\textsuperscript{4}} الى انطاكِيَة ويليها بلاد الشام وفِلَسْطِين وامّا بحر جُرْجان وهو بحر الباب\LR{\textsuperscript{5}} طوله من المغرب الى المشرق ثمانمائة ميل وعرضه ستّمائة ميل وفيـه جزيرتان كانتا عامرتَيْن فيما مضى من الزمان ويُعْرَف هـذا البحر ببحر آبَسْكُون\LR{\textsuperscript{6}} لأنّها على فُرْضته ثمّ يمتدّ الى طبرستان والدَّيْلَم وشِرْوان وباب الابواب وناحية اللّان ثمّ الخزر على مَصَبّ نهر إِتِل ثمّ ديار الفُرْس الى ان يعود الى آبسكون\LR{\textsuperscript{7}} ويُسمَّى باسم كلّ بُقْعة حاذاها كان في القديم يُعْرَف ببحر جرجان والآن ببحر آبَسْكُون\LR{\textsuperscript{8}} وببحر الخزر وليس يتَّصِل ببحر آخَرَ وهذه هي البحور العظام فامّا غيرها بُحَيْرات وبطائح كبُحَيْرة خوارزم وبحيرة طَبَرِيَّـةَ بأرض الشام وإِيسِّـكّول\LR{\textsuperscript{10}} بالقرب من بَرْسُخَان\LR{\textsuperscript{9}} وقـد حكى ارسطاطاليس انّ بحر اوقيانوس محيط الارض بمَنْزِلة إِكْليل لها وانّه ينفتح منـه خليج في ناحيـة المغرب من الموضع المسمَّى بمَعْبَرَة هِرَقْلَس\LR{\textsuperscript{11}} فيدخل الى المعمورة مارًّا نحو المشرق وهو بحر مصر والروم وافريقيّة والشام وينفتح منه ايضًا في ناحية المشرق خليج فيدخل الى المعمورة مارًّا نحو المغرب وهــو بحر الصين والهند وفارس والقلزم والبربر فهذا ما عرفناه من امر البحور}
\ComPar{A06e}{e}{\Go{la-n17}{Pag. 17, l. 33}.}{\Nal{175}}

De hoc \textit{mari Viridi} alii aliter sentierunt. \Name{Reinaud}, l. c., p. CCLXXXV, adn. 2, scribit: « En grec, mer \Gr{πρασώδης}, du mot \Gr{πράσον}, signifiant \textit{poireau} »; manifeste igitur id esse \textit{Oceanum Indicum} putabat, cuius pars, littora Africae ab insula Menuthiadis (Zanzibar?) usque ad extremum orientem lambiens, appellatur \Gr{ἡ Πρασώδης ϑάλασσα} a \Name{Ptolemaeo} (cfr. pag. 18, adn. 2). Sed « rectum iter, mare Viride appellatum » non potest extra mare ipsum al–Qolzum esse; praeterea partem maris al–Qolzum Oceano Indico contiguam auctor postea designat
\LRule

1) P \AR{طراٮوند}, L \AR{طراٮوٮذ} — 2) P \AR{لادقيه}, L \AR{لاذقيه} — 3) Sic codd.; sed cfr. p. 172, adn. 2. — 4) P \AR{فرٮحه}, L \AR{ڡرٮحه} — 5) Codd. \AR{الراب} — 6) P \AR{السلون}, L \AR{انسكون} — 7) P \AR{السكون} — 8) P \AR{السلون} — 9) Codd. \AR{ولسلول} — 10) P \AR{برسحان}, L \AR{ٮرشنجان} — 11) P \AR{ٮمعره مرڡلس}, L \AR{بمعره هوقلس}; cfr. supra p. 174, adn. 7. \Nal{176}verbis « loco originis », cui, Ptolemaeum sequens, enormem latitudinem 700 milliariorum\PrNote{1}{176}{Seu potius 400; cfr. p. 168, adn. 3.} tribuit.

Locus parallelus apud \Name{Ibn Rosteh}, p. 84, est: « et latitudinem prope eius extremitatem in occidente, nempe in eius extremo proximo, quod \textit{mare Ultimum} appelletur, 200 » (\AR{وعند منتهاه في المغرب اعني طرفه الادنى الذي يسمى بالبحر الاخير مائتا ميل}). Parva litterarum mutatione « eius extremo » (\AR{طرفه}) respondet « eius recto itinere » (\AR{طريقه}) quod \Name{al–Battānī} habet; similiter in scriptura Arabica \AR{الاخير} « Ultimum » haud multum differt a \AR{الاخضر} « Viride ».

\Name{Qodāmah}, p. 230, scribit: « et latitudinem prope eius extremitatem in occidente, et loco contiguo (vel: coniuncto) mari Viridi 200 » (\AR{وعند منتهاه في المغرب والموضع المتصل بالبحر الاخضر مائتا ميل}). In versione Gallica libri \Name{Qodāmah}, p. 174, adn. 2, \Name{de Goeje} haec explicat: « Reinaud, Aboulféda, p. 211 (comp. aussi Ibn Khaldoun \textit{Prolég.} I, 96) dit que ce nom appartient à l’Océan Indien. Mais on l’emploie souvent aussi pour désigner l’Atlantique, et même la Méditerranée porte parfois ce nom. On pourrait croire que Kodâma a supposé avec Bâtiny [sic, pro al–Battānī] que l’Afrique, au sud de l’Abyssinie, tournait à l’ouest et se dirigeait vers l’océan Atlantique (comp. Reinaud, Introd., p. CCLXXXVI, note 2)\PrNote{2}{176}{Sed hanc coniecturam \Name{Reinaud} iam vidimus (adn. \textbf{\textit{d}}, p. 167) omnino falsam esse.}, mais la comparaison du texte avec celui d’Ibn Rosteh prouve que Kodâma n’a pas compris sa source et que c’est en réalité à l’Atlantique que le nom de mer Verte appartient ici ».

Sed quo modo Oceanus Atlanticus potest dici coniunctus vel contiguus mari al–Qolzum, quod nos hodie Rubrum mare vocamus? Nemo est qui non videat sententiam quoque \Name{de} \Name{Goeje} omnino esse reiiciendam.

Consideremus nunc locos similes apud alios scriptores. \Name{Al–Mas‘ūdī}, \textit{Prairies,} I, 237, haec habet: « eius longitudo est 1400 milliariorum; latitudo eius duarum extremitatum, et est locus omnium proximus in eius latitudine, 200; latitudo demum in medio loco 700, quae est maxima eius latitudo » (\AR{طوله الف واربعمائة ميل وعرض طرفيه مائتا ميل وهو اقرب المواضع في عرضه وعرضه في الوسط سبعمائة ميل وهو اكـــــبر العرض فيه}). Verba « eius duarum extremitatum » (\AR{طرفيه}) sunt parvus scripturae error\PrNote{3}{176}{Idem error in descriptione maris al-Baṣrah, cfr. adn. \textbf{\textit{d}}, pag. 168, adn. 4. } pro \AR{طريقه} « eius recti itineris »; verba igitur al–Mas‘ūdī cum al–Battānī concordant. — \Name{Al–Kharaqī}, fol. 74,v. cod P = 57,v. cod. L: « eius finem, versus extremitatem proximam quae \textit{mare Viride} appelletur, 200 milliariorum esse » (\AR{ومنتهاه الى طرفه )طرف \LR{codd.}( الادنى الذي يسمّى البحر الاخضر مقدار مائتي ميل}).

\Name{Quṭb ad–dīn Maḥmūd ash–Shīrāzī}, \textit{at–tuḥfah ash–shāhiyyah,} f. 155,v.: « Ducentae parasangae [= 600 milliaria] sunt latitudo originis secundi sinus, qui Sinus Ruber appellatur, et cuius extremitas Mare Viride dicitur; eius longitudo in septentriones versus est 460 parasangarum [= 1380 milliaria]; ubi angustior fit, et est eius finis, 60 parasangas [= 180 milliaria] complectitur » \AR{وهي عرض اصل الخليج الثاني ويُسمَّى الخليج الاحمر وطَرَفه ]يُعْرَف \LR{add.}[ بالبحر الاخضر وطوله في الشمال اربعمائة وستّون فرسخًا وحيث يستدقّ وهو منتهاه ستّون فرسخًا}.

\Name{Qāḍī–zādeh}, in commentario ad I caput (\textit{faṣl}) tertiae sectionis (\textit{bāb}) libri \textit{at–tadhkirah,} f. 120,v., ait Sinum Rubrum 200 parasangas [= 600 mill.] prope originem suam (\AR{عنــد اصله}) complecti; « postea angustior fit eo usque quo finis eius 60 parasangarum [= 180 mill.] evadit » \AR{ثمّ انّه يستدقّ الى أن يصير منتهاه ستّين فرسخًا}.

« Proxima extremitas », « proximum rectum iter », cet., omnium fere Arabicorum scriptorum non possunt nisi « proximum nobis » explicari; et quoniam tam auctores Arabici quam Syrii (a quibus Arabes notiones illas de maribus acceperunt) in Syria et in Mesopotamia vivebant, \Nal{177}manifeste pars maris al–Qolzum iis proxima debet borealis esse. Nec aliter potest « finis » intelligi, quae opponitur origini, scilicet freto quod nos Bāb el–Mandeb appellamus. \Name{Iacobus} \Name{Edessenus} id certissime confirmat; scribit enim in \textit{Hexemerone} (p. LXVI vers. \textit{Hjelt}): « in latitudinem extrema parte australi 400 fere milliaria, septentrionali vero ad ducenta aut fortasse minus patet ». Res cum ita sint, posset aliquis arbitrari veram lectionem esse quam \Name{Qodāmah} praebet, et hoc loco nomen \textit{Mare Viride} ad Mediterraneum pertinere (ut interdum, sed raro, Arabes aiunt), quod iure potest extremitati boreali maris al–Qolzum contiguum dici. Difficultates tamen non desunt; parum probabile videtur Qodāmah tantum bonam lectionem servasse, et alios omnes, etiam qui vetustiores essent Qodāmah, textum corrupisse; nec explicari posset cur in harum descriptionum locis in quibus de Mediterraneo agitur nomen \textit{Mare Viride} nunquam memoretur.

Vera interpretatio mihi videtur e loco astronomiae Syriacae \Name{Barhebraei}, nuperrime a \Name{Nau} editae, elici posse. Auctor, qui anno 1279 Chr. scripsit, ad maria, lacus, flumina describenda vetustissimis auctoribus Syriis atque scriptoribus Arabicis pariter usus est; de mari Rubro (\textit{yamā sūmāqā}) haec habet (p. 135 textus): « Secundus [sinus qui ex Oceano Indico oritur] est mare Rubrum, quod parvum est, et in longitudinem 400 milliaria patet; latitudo eius extremitatis, quae \textit{yamā dh–sūph} est, 200 milliaria complectitur ». Hoc \textit{yamā dhsūph} \RtoL{\Wd{SY}{ܝܡܐ} \Wd{SY}{ܕܣܘܦ}}, quod iam in vetustissimis versionibus Syriacis Veteris et Novi Testamenti legitur, est nomen Hebraicum \textit{yam sūph,} indoli linguae Syriacae aptato; significat « mare algarum » et indicat tractum maris Rubri in quo Pharao, Israelitas persequens, miserrime cum suis interiit. Primus Syrus qui e Geographia Ptolemaei illam descriptionem marium congessit, nomen sacris traditionibus celeberrimum omittere noluit; Arabs autem qui Syriaca vertit, haud bene sciens qualis planta voci \textit{sūph} responderet, iure ad sensum « \textit{mare Viride} » transtulit. — Ergo lectio \Name{al–Battānī} optima est; \AR{المتصل} « coniunctum, contiguum » \Name{Qodāmae} est error vel falsa correctio pro \AR{المسمى} « appellatum ».
\ComHead{Ad caput VII}{A07}{}{Ad caput VII.}
\ComPar{A07a}{a}{\Go{la-n20}{Pag. 20, l. 22–30}.}{}
\LFig{\begin{tikzpicture}[x=0.9932pt,y=-0.9932pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (119.00,126.00);
\draw[line width=1.10pt] (62.27,69.88) circle[radius=50.97];  % the meridian ABGD
\draw[line width=1.12pt] (17.50,45.51) arc[start angle=125.09,end angle=106.30,radius=311.82];
\draw[line width=1.07pt] (11.38,66.96) arc[start angle=99.07,end angle=83.21,radius=369.23];
\draw[line width=1.11pt] (86.00,24.77) arc[start angle=252.98,end angle=160.03,radius=70.28];
\draw[line width=1.23pt,line cap=round] (84.05,28.61)--(82.69,30.91) (81.84,32.67)--(80.61,34.58) (79.56,36.87)--(78.33,38.78) (77.37,41.03)--(76.50,42.39) (75.72,44.66)--(74.65,46.36) (73.49,48.94)--(72.48,50.70) (71.29,53.18)--(70.32,54.71) (69.53,56.45)--(68.57,58.22);
\draw[line width=1.23pt,line cap=round] (67.56,60.42)--(66.62,62.20) (65.62,64.50)--(64.65,66.10) (63.73,68.21)--(62.74,70.08) (57.88,80.32)--(56.91,82.14) (55.87,84.32)--(54.87,86.04) (54.00,87.99)--(52.77,89.90) (51.90,91.94)--(50.84,93.45) (49.99,95.48)--(48.99,97.20);
\draw[line width=1.23pt,line cap=round] (48.19,98.96)--(47.19,100.68) (46.45,102.29)--(45.46,104.16) (44.72,106.02)--(43.63,107.85) (42.69,109.98)--(42.09,110.99) (85.33,25.36)--(84.45,27.11) (61.66,72.29)--(60.81,73.97) (41.22,112.80)--(40.29,114.65);
\node at (89.61,18.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.49pt}{7.51pt}{P}};
\node at (8.66,44.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.92pt}{7.39pt}{A}};
\node at (41.52,53.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.88pt}{7.15pt}{T}};
\node at (3.08,66.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.48pt}{7.63pt}{B}};
\node at (31.38,75.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.42pt}{7.27pt}{H}};
\node at (62.43,79.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.19pt}{7.39pt}{E}};
\node at (119.70,68.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.99pt}{7.39pt}{D}};
\node at (114.75,89.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{7.75pt}{G}};
\node at (35.91,120.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{7.51pt}{Z}};
\end{tikzpicture}}

\textit{Amplitudinem solstitialem}\PrNote{1}{177}{Est arcus horizontis inter punctum orientis aut occidentis et locum horizontis a quo punctum solstitiale eclipticae ascendit; si a puncto orientis supputatur dicitur \textit{amplitudo ortiva} (\textit{sa‘at al-mashriq}), si a puncto occidentis \textit{amplitudo occidua} (\textit{sa‘at al-maghrib}). Amplitudines auctor potest quoque \textit{azimuth} appellare, cum apud Arabes azimuthorum initium a puncto orientis aut occidentis capiatur, non, ut apud nos semper, a puncto boreali aut australi. } supputare, datis arcu semidiurno maximo (P) et obliquitate eclipticae (\Gr{ε}).

Sit ABGD circulus meridianus, AEG circulus aequinoctialis (cuius poli P et Z), BED horizon, H punctum solstitiale eclipticae; erunt TH = \Gr{ε}, AT = P, HE = amplitudini solstitiali. Per hanc constructionem \Name{Ptolemaeus}, \textit{Almag.} II, 2 (ed. Halma, t. I, p. 67–69) demonstrat
\LDisp{}{$\dfrac{\text{chorda } 2\,AT}{\text{chorda } 2\,AE} = \dfrac{\text{chorda } 2\,TZ}{\text{chorda } 2\,ZH} \times \dfrac{\text{chorda } 2\,HB}{\text{chorda } 2\,BE}$}

\noindent id est
\LDisp{}{$\dfrac{\text{chorda } 2P}{\text{chorda 180°}} = \dfrac{\text{chorda 180°}}{\text{chorda } (\text{180°} - 2\text{\Gr{ε}})} \times \dfrac{\text{chorda } (\text{180°} - 2\text{ ampl. solst.})}{\text{chorda 180°}}$.}

\noindent \Nal{178}Adhibitis sinibus pro chordis, invenitur
\LDisp{}{$\dfrac{\sin P}{R} = \dfrac{R\,\text{cos. ampl. solst.}}{\cos\text{\Gr{ε}} \times R}$,}

\noindent unde oritur formula \Name{al–Battānī}:
\LDisp{(\Gr{α})}{$\text{cos ampl. solst.} = \dfrac{\cos\text{\Gr{ε}}\ \sin P}{R}$.}
\ComPar{A07b}{b}{\Go{la-n20}{Pag. 20, l. 34–41}.}{}

\textit{Amplitudinem} cuiuscumque eclipticae puncti, quod solstitiale non sit, supputare, datis arcu semidiurno illius puncti et obliquitate eclipticae.

In formula problematis praecedentis sufficit P appellare arcum semidiurnum puncti dati eclipticae, et pro obliquitate tota adhibere \Gr{δ} scilicet declinationem eiusdem puncti dati. Oritur statim formula \Name{al–Battānī}:
\LDisp{(\Gr{α})}{$\text{cos ampl.} = \dfrac{\cos\text{\Gr{δ}}\ \sin P}{R}$.}
\ComPar{A07c}{c}{\Go{la-n21}{Pag. 21, l. 1–6}.}{}

Latitudine \Gr{φ} urbis et declinatione \Gr{δ} puncti propositi eclipticae datis, \textit{amplitudinem} supputare.

In figura praecedenti manifeste BZ est altitudo poli supra horizontem datae urbis, scilicet latitudo \Gr{φ}. \Name{Ptolemaeus}, \textit{Almag.,} II, 3 (ed. Halma, t. I, p. 71–72) geometrice demonstrat
\LDisp{}{$\dfrac{\text{chorda } 2\,ZA}{\text{chorda } 2\,AB} = \dfrac{\text{chorda } 2\,ZT}{\text{chorda } 2\,TH} \times \dfrac{\text{chorda } 2\,HE}{\text{chorda } 2\,EB}$,}

\noindent id est
\LDisp{}{$\dfrac{\text{chorda 180°}}{\text{chorda } (\text{180°} - 2\text{\Gr{φ}})} = \dfrac{\text{chorda 180°}}{\text{chorda } 2\text{\Gr{ε}}} \times \dfrac{\text{chorda ampl. solstit.}}{\text{chorda 180°}}$.}

\noindent Sinibus pro chordis positis, amplitudine puncti cuiuscumque eclipticae pro puncti solstitialis, declinatione ergo \Gr{δ} puncti dati pro tota obliquitate \Gr{ε}, invenitur
\LDisp{}{$\dfrac{R}{\cos\text{\Gr{φ}}} = \dfrac{\text{sin amplit.}}{\sin\text{\Gr{δ}}}$,}

\noindent unde statim formula \Name{al–Battānī}:
\LDisp{(\Gr{α})}{$\text{sin amplit.} = R\,\dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}}}$.}

\Name{Ḥabash}, coaevus al–Battānī, fol. 92,r., praeter hanc formulam tres alias habet; prima (quoniam cosec $x = \dfrac{R^2}{\sin x}$, et Ḥabash, f. 85,r.–87,v., tabulam cosecantium per \textit{R} divisarum, hoc est $\dfrac{\text{cosec}}{R} = \dfrac{R}{\text{sin}}$, praebet) est
\LDisp{}{$\text{sin ampl.} = \dfrac{\text{cosec } (\text{90°} - \text{\Gr{φ}})}{R} \sin\text{\Gr{δ}}$.}

\noindent Secunda, quoniam $\sin\text{\Gr{δ}} = \dfrac{\sin\text{\Gr{ε}} \sin L}{R}$ (ubi L est longitudo puncti eclipticae),
\LDisp{}{$\text{sin ampl.} = \dfrac{\sin\text{\Gr{ε}} \sin L}{\cos\text{\Gr{φ}}}$.}

\noindent Tertia manifeste per proiectionem orthographicam inventa est:
\LDisp{}{$\text{sin ampl.} = \sqrt{(\text{tg}\,\text{\Gr{φ}} \sin\text{\Gr{δ}})^2 + \sin^2\text{\Gr{δ}}}$.}
\ComHead{Ad caput VIII}{A08}{\Nal{179}}{Ad caput VIII.}
\ComPar{A08a}{a}{\Go{la-n21}{Pag. 21}.}{}

\textit{Altitudinem} \Gr{φ} \textit{poli} supputare, data differentia inter diem aequinoctialem (12 horarum) et diem longissimum, i. e. data differentia inter arcum semidiurnum aequinoctialem (90 graduum) et arcum semidiurnum maximum.

Primo \Name{al-Battānī} docet quo modo inveniatur « longinquitas ascensus initii Cancri a puncto boreali », quae manifeste, in figura sequenti, repraesentatur arcu HD, qui idem est ac arcus HE (scilicet amplitudo solstitialis) nonaginta gradibus auctus; ergo sinus illius distantiae est cosinus amplitudinis solstitialis, et ex formula adnotationis \textbf{\textit{a}} ad cap. VII statim provenit praeceptum \Name{al–Battānī}:
\LDisp{(\Gr{α})}{$\text{sin longinq. asc. 0° Cancri a puncto boreali} = \dfrac{\cos\text{\Gr{ε}} \sin P}{R}$.}

Arcus EH est quod nunc auctor « distantiam ascensus initii Cancri a puncto ortus aequinoctii » appellat, scilicet quod in capite praecedenti « amplitudinem solstitialem » vocaverat.

His praemissis, \Name{al-Battānī} formulam praebet:
\LDisp{(\Gr{β})}{$\sin\text{\Gr{φ}} = \dfrac{\sin (P - \text{90°}) \times \text{sin dist. asc. 0° Cancri a puncto boreali}}{\text{sin dist. asc. Cancri ab ortu aequinoctiali}} \times \dfrac{R}{\sin P}$,}

\noindent quam, cum sit $\sin (P - \text{90°}) = - \cos P$, scribere licet
\LDisp{}{$\sin\text{\Gr{φ}} = - \dfrac{\cos P}{\sin P} \times \dfrac{\text{cos amplit. solstit.}}{\text{sin amplit. solstit.}} \times R$\PrMark{1}.}\PrText{1}{179}{Ad nostrum $\text{tg}\,\text{\Gr{φ}} = - \cos P\,\text{cotg}\,\text{\Gr{ε}}$ facile reducitur si $\dfrac{\cos\text{\Gr{ε}} \sin P}{R}$ pro cos ampl. solst. ponatur, et $R\,\dfrac{\sin\text{\Gr{ε}}}{\cos\text{\Gr{φ}}}$ pro sin ampl. solst.; ut in VII capite auctor docuit. }
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (128.50,118.00);
\draw[line width=1.17pt] (67.46,62.23) circle[radius=50.82];  % the meridian ABGD
\draw[line width=1.20pt] (22.56,38.44) arc[start angle=124.41,end angle=105.51,radius=309.20];
\draw[line width=1.14pt] (16.70,59.78) arc[start angle=98.60,end angle=82.51,radius=362.92];
\draw[line width=1.19pt] (90.62,16.99) arc[start angle=252.39,end angle=159.47,radius=70.10];
\draw[line width=1.41pt,line cap=round] (88.52,20.69)--(87.33,23.18) (86.59,24.86)--(85.24,27.34) (84.44,29.16)--(83.33,31.06) (82.40,33.36)--(81.29,35.26) (80.59,36.93)--(79.35,39.13) (78.54,41.08)--(77.44,43.14) (76.41,45.21)--(75.34,47.17) (74.78,48.75)--(73.64,50.80);
\draw[line width=1.41pt,line cap=round] (72.91,52.53)--(71.67,54.73) (70.93,56.61)--(70.01,58.45) (69.10,60.69)--(68.37,62.09) (63.16,72.62)--(62.13,74.71) (61.16,76.86)--(60.19,78.51) (59.34,80.44)--(58.24,82.50) (57.43,84.24)--(56.56,86.17) (55.64,88.02)--(54.67,89.67);
\draw[line width=1.41pt,line cap=round] (53.83,91.44)--(52.96,93.37) (52.15,94.99)--(51.19,96.87) (50.37,98.61)--(49.30,100.57) (48.40,102.50)--(47.88,103.58) (89.95,17.72)--(89.14,19.38) (66.97,64.68)--(66.14,66.38) (47.04,105.41)--(46.35,106.83);
\node at (94.06,10.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.16pt}{7.51pt}{P}};
\node at (13.79,37.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{7.39pt}{A}};
\node at (46.54,46.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.27pt}{T}};
\node at (8.62,59.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.72pt}{7.74pt}{B}};
\node at (36.90,67.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.63pt}{7.27pt}{H}};
\node at (67.80,71.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.30pt}{7.39pt}{E}};
\node at (124.67,59.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.27pt}{D}};
\node at (119.82,80.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.82pt}{7.62pt}{G}};
\node at (41.54,113.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.94pt}{7.15pt}{Z}};
\end{tikzpicture}}

Formula oritur e constructione \Name{Ptolemaei}, \textit{Almag.} II, 3 (ed. Halma, t. I, p. 69-70). Sit figura ut in adnotationibus ad caput praecedens; Ptolemaeus demonstrat:
\LDisp{}{$\dfrac{\text{chorda } 2\,ET}{\text{chorda } 2\,AT} = \dfrac{\text{chorda } 2\,EH}{\text{chorda } 2\,HB} \times \dfrac{\text{chorda } 2\,BZ}{\text{chorda } 2\,ZA}$,}

\noindent id est
\LDisp{}{$\dfrac{\text{chorda}\,(\text{180°}{-}2P)}{\text{chorda } 2P} = \dfrac{\text{chorda 2 ampl. solst.}}{\text{chorda}\,(\text{180°}{-}2\text{ampl.solst.})} \times \dfrac{\text{chorda } 2\text{\Gr{φ}}}{\text{chorda 180°}}$.}

\noindent Sinibus pro chordis positis,
\LDisp{}{$\dfrac{\cos P}{\sin P} = \dfrac{\text{sin ampl. solst.}}{\text{cos ampl. solst.}} \times \dfrac{\sin\text{\Gr{φ}}}{R}$,}

\noindent unde
\LDisp{}{$\sin\text{\Gr{φ}} = \dfrac{\cos P}{\sin P} \times \dfrac{\text{cos ampl. solst.}}{\text{sin ampl. solst.}} \times R$,}

\noindent ubi cos P positivus est quia Ptolemaeus differentiam inter arcum semidiurnum minimum et arcum semidiurnum aequinoctialem, nempe 90° − P pro P − 90°, consideravit.
\ComHead{Ad caput IX}{A09}{\Nal{180}}{Ad caput IX.}
\ComPar{A09a}{a}{\Go{la-n21}{Pag. 21-22}.}{}

Altitudine \Gr{φ} poli data, \textit{arcum maximum} vel \textit{minimum semidiurnum Solis} invenire.

Figura praecedenti \Name{Ptolemaeus}, \textit{Almag.} II, 3 (ed. Halma, t. I, p. 70–71) demonstrat:
\LDisp{}{$\dfrac{\text{chorda } 2\,ZB}{\text{chorda } 2\,BA} = \dfrac{\text{chorda } 2\,ZH}{\text{chorda } 2\,HT} \times \dfrac{\text{chorda } 2\,TE}{\text{chorda } 2\,EA}$,}

\noindent id est
\LDisp{}{$\dfrac{\text{chorda } 2\text{\Gr{φ}}}{\text{chorda } (\text{180°} - 2\text{\Gr{φ}})} = \dfrac{\text{chorda } (\text{180°} - 2\text{\Gr{ε}})}{\text{chorda } 2\text{\Gr{ε}}} \times \dfrac{\text{chorda } (\text{180°} - 2P)}{\text{chorda 180°}}$.}

\noindent Sinibus pro chordis positis,
\LDisp{}{$\dfrac{\sin\text{\Gr{φ}}}{\cos\text{\Gr{φ}}} = \dfrac{\cos\text{\Gr{ε}}\ \sin (\text{90°} - P)}{\sin\text{\Gr{ε}} \times R}$,}

\noindent unde
\LDisp{}{$\sin (\text{90°} - P) = R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{ε}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{ε}}}$.}

\Name{Ptolemaeus} decrementum minimi diei respectu diei aequinoctialis consideraverat, nempe 90° − \textit{P}; \Name{al–Battānī} autem excessum maximi diei, scilicet \textit{P} − 90°, qua re eius formula est
\LDisp{(\Gr{α})}{$\sin (P - \text{90°}) = - \cos P = R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{ε}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{ε}}}$.}

Si pro maximo arcu semidiurno quaeratur arcus alius, loco obliquitatis \Gr{ε} ponatur declinatio (\Gr{δ}) puncti eclipticae quod Sol occupat data die; formula \Name{al–Battānī} fit
\LDisp{(\Gr{β})}{$- \cos P = R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$\PrMark{1}.}\PrText{1}{180}{Nos, tangentibus utentes et radium R = 1 sumentes, brevius scribimus $- \cos P = \text{tg}\,\text{\Gr{φ}}\ \text{tg}\,\text{\Gr{δ}}$. }
\ComHead{Ad caput X}{A10}{}{Ad caput X.}
\ComPar{A10a}{a}{\Go{la-n22}{Pag. 22}.}{}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (143.00,146.00);
\draw[line width=0.95pt] (134.79,21.01) -- (134.80,72.56);  % the gnomon AB
\draw[line width=0.87pt] (58.77,72.94) -- (134.80,72.56);  % the shadow CB
\draw[line width=0.96pt] (134.79,21.01) -- (58.77,72.94);  % the ray AC
\draw[line width=0.65pt] (123.54,28.37) arc[start angle=145.47,end angle=180.00,radius=13.66];
\draw[line width=0.74pt] (69.98,65.23) arc[start angle=-34.53,end angle=0.00,radius=13.61];
\draw[line width=0.89pt,line cap=round] (115.88,20.86)--(118.09,20.92) (125.77,20.81)--(128.46,20.79) (130.68,20.90)--(132.32,20.72) (15.39,20.98)--(17.36,21.02) (20.32,21.04)--(22.77,20.99) (48.76,21.04)--(51.21,20.99) (75.63,21.03)--(78.44,20.98) (81.60,20.96)--(83.80,20.96);
\draw[line width=0.89pt,line cap=round] (86.40,20.97)--(88.61,20.90) (91.12,20.94)--(93.57,21.02) (96.49,21.01)--(98.58,20.97) (101.23,20.94)--(103.55,20.96) (25.36,21.04)--(27.93,20.99) (31.12,21.01)--(34.29,21.01) (34.29,21.01)--(34.29,23.30) (36.89,21.08)--(39.21,21.05);
\draw[line width=0.89pt,line cap=round] (42.20,21.01)--(45.36,21.02) (53.94,21.06)--(57.23,21.10) (59.69,21.06)--(62.49,21.05) (65.81,21.03)--(68.38,21.06) (70.61,21.03)--(73.18,21.06) (106.25,20.98)--(108.21,21.00) (111.17,21.02)--(113.15,20.95) (134.77,80.00)--(134.70,82.46);
\draw[line width=0.89pt,line cap=round] (134.68,84.70)--(134.76,87.75) (134.72,90.08)--(134.76,93.13) (134.77,95.69)--(134.78,98.37) (134.77,100.49)--(134.78,103.17) (134.84,105.78)--(134.78,108.00) (134.84,110.51)--(134.79,112.60) (134.76,115.14)--(134.86,117.36) (134.83,119.69)--(134.89,122.49);
\draw[line width=0.89pt,line cap=round] (135.05,124.81)--(134.94,127.26) (134.91,129.69)--(134.77,132.63) (134.86,135.06)--(134.86,137.26) (134.89,139.45)--(134.94,141.18) (34.19,29.64)--(34.24,31.96) (34.28,34.39)--(34.24,36.96) (34.24,39.22)--(34.23,41.07) (34.14,43.66)--(34.29,45.28);
\draw[line width=0.89pt,line cap=round] (34.33,48.26)--(34.24,50.35) (34.28,53.13)--(34.30,56.29) (34.28,59.26)--(34.28,61.70) (34.28,64.41)--(34.41,66.72) (34.28,69.34)--(34.28,71.78) (34.29,74.87)--(34.35,77.44) (34.30,79.43)--(34.35,81.76) (34.37,83.42)--(34.40,85.15);
\draw[line width=0.89pt,line cap=round] (57.50,73.76)--(55.76,74.87) (53.37,76.60)--(51.63,77.72) (49.81,79.00)--(47.89,80.39) (45.55,82.05)--(44.06,83.12) (42.33,84.28)--(40.59,85.40) (38.83,86.76)--(37.36,87.69) (34.25,87.33)--(34.75,90.64) (12.62,21.01)--(13.68,21.01);
\draw[line width=0.89pt,line cap=round] (12.62,21.01)--(12.87,24.02) (12.68,26.43)--(12.79,28.41) (12.94,31.07)--(13.15,33.31) (13.47,35.51)--(13.68,38.46) (14.23,41.32)--(14.74,44.06) (15.18,46.47)--(15.72,48.65) (16.33,51.13)--(17.43,55.10) (18.22,57.75)--(19.29,60.93);
\draw[line width=0.89pt,line cap=round] (20.12,63.43)--(21.09,65.57) (22.20,68.46)--(23.04,70.18) (24.19,72.67)--(25.08,74.62) (26.28,76.86)--(27.12,78.58) (28.38,80.68)--(29.40,82.45) (30.82,84.69)--(32.02,86.55) (36.14,92.42)--(37.57,94.28) (39.14,96.26)--(40.57,98.12);
\draw[line width=0.89pt,line cap=round] (42.07,100.04)--(44.32,102.38) (45.71,103.94)--(47.46,105.71) (49.35,107.59)--(50.91,109.07) (52.59,110.63)--(54.31,112.10) (55.73,113.43)--(58.00,115.27) (60.02,116.80)--(62.46,118.61) (64.43,120.06)--(66.68,121.43) (68.77,123.02)--(71.03,124.25);
\draw[line width=0.89pt,line cap=round] (73.56,125.74)--(75.58,126.84) (77.87,128.12)--(80.10,129.25) (81.63,130.00)--(84.32,131.31) (86.51,132.29)--(88.72,133.21) (91.06,134.09)--(93.14,134.89) (95.96,135.82)--(98.42,136.68) (100.45,137.22)--(102.06,137.69) (104.69,138.36)--(106.35,138.85);
\draw[line width=0.89pt,line cap=round] (108.32,139.33)--(110.54,139.72) (113.26,140.31)--(114.75,140.54) (117.20,140.92)--(119.42,141.27) (121.60,141.44)--(123.95,141.70) (126.59,141.92)--(128.70,142.07) (131.06,142.15)--(133.87,142.22);
\draw[decorate,decoration={brace,amplitude=6.35pt},line width=0.74pt] (53.50,19.54) -- (113.90,19.54);  % the brace of cos h
\draw[decorate,decoration={brace,amplitude=4.37pt},line width=0.74pt] (35.00,25.24) -- (35.00,78.84);  % the brace of sin h
\draw[decorate,decoration={brace,amplitude=4.67pt},line width=0.74pt] (136.20,29.44) -- (136.20,63.64);  % the brace of p
\node at (5.46,21.58) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.38pt}{7.51pt}{D}};
\node at (33.96,15.32) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.74pt}{7.74pt}{G}};
\node at (138.20,73.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{8.26pt}{8.82pt}{B}};
\node at (58.00,78.68) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.20pt}{7.74pt}{C}};
\node at (26.28,90.64) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.24pt}{7.86pt}{F}};
\node at (140.59,140.84) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.86pt}{7.51pt}{E}};
\node at (145.11,47.52) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.41pt}{7.27pt}{p}};
\node at (80.99,9.96) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{24.14pt}{7.27pt}{cos h}};
\node at (51.76,50.68) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{22.63pt}{8.82pt}{sin h}};
\node at (99.60,77.58) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{68.00pt}{7.62pt}{umbra cxtensa}};
\node at (139.85,19.44) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.91pt}{7.98pt}{A}};
\node at (114.83,26.08) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.20pt}{7.15pt}{h}};
\node at (76.55,67.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.77pt}{7.03pt}{h}};
\end{tikzpicture}}

\textit{Altitudinem h Solis} vel \textit{distantiam zenithalem} \Gr{ζ} (= 90° − \textit{h}) supputare per umbram gnomonis, in 12 partes divisi.

I. Per \textit{umbram extensam.} Partes gnomonis (seu lateris AB) \textit{p} appellentur; auctor docet, l. 13–15, esse
\LDisp{(\Gr{α})}{$\text{umbra extensa} = p\,\dfrac{\cos h}{\sin h}$.}

Propositio facile potest hoc modo deduci: radio AD sexaginta partium (ad quem auctor functiones trigonometricas refert) quadrans circuli EFD describatur; e similitudine triangulorum rectangulorum ABC, AGF statim colligitur
\LCenter{CB : AB = GA : FG,}
\LCenter{umbra extensa : \textit{p} = cos \textit{h} : sin \textit{h}.}

\Nal{181}Facilius poterat e theoremate deduci: in quolibet triangulo plano latera inter se eandem rationem habent quam sinus angulorum ipsis oppositorum. Sed haec propositio ignota videtur fuisse Arabibus illius aetatis\PrNote{1}{181}{Propositio autem « in quocumque triangulo sphaerico sinus angulorum directe sunt sinibus oppositorum laterum proportionales », triangula rectangula quod attinet, e loco quodam libri de quadrilatero a Naṣīr ad–dīn aṭ-Ṭūsī confecti videtur iam ante al-Battānī nota fuisse mathematico \Name{Thābit} \Name{ibn Qorrah}, qui mense ṣafar 288 heg. (Febr. 901 Chr.) obiit; cfr. H. \Name{Suter}, \textit{Zur Geschichte der Trigonometrie,} in Bibliotheca Mathematica herausgegeben von G. Eneström, Neue Folge, t. VII, Stockholm 1893, p. 7.}; serius apud \Name{Naṣīr ad–dīn aṭ–Ṭūsī}, qui mense Iulio 1274 Chr. obiit, legitur, ut recte ait \Name{von Braunmühl}, I, p. 66–67.

Docet auctor postea « hypotenusam\PrNote{2}{181}{Vel « diametrum »; Arabice \textit{quṭr} ambas res significat, nam hypotenusa semper est diametrus circuli triangulo rectangulo circumscripti. } trianguli umbrae », i. e. latus AC cognoscere; manifeste est
\LDisp{(\Gr{β})}{$\text{hypoten. triang. umbrae} = \sqrt{\text{umbra extensa}^2 + p^2}$.}

Et quoniam $\sin h = R\,\dfrac{AB}{AC}$, erit quoque
\LDisp{(\Gr{γ})}{$\sin h = \dfrac{Rp}{\sqrt{\text{umbra extensa}^2 + p^2}}$}

II. Per \textit{umbram erectam.} Eam auctor, l. 30–32, statuit
\LDisp{(\Gr{δ})}{$\text{umbra erecta} = p\,\dfrac{\sin h}{\cos h}$;}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (88.00,123.80);
\draw[line width=1.10pt] (12.73,10.42) -- (72.56,10.75);  % the gnomon BA
\draw[line width=1.03pt] (12.73,10.42) -- (11.85,111.25);  % the umbra erecta BC
\draw[line width=0.79pt] (66.43,20.89) arc[start angle=121.14,end angle=180.00,radius=11.85];
\draw[line width=0.69pt] (11.85,92.02) arc[start angle=-90.00,end angle=-58.86,radius=19.23];
\draw[line width=1.10pt,line cap=round] (69.88,14.94)--(68.90,16.72) (65.62,22.33)--(64.13,24.59) (63.00,26.24)--(61.70,28.87) (60.58,30.54)--(59.49,32.38) (58.31,34.13)--(56.88,36.76) (55.82,38.46)--(54.68,40.48) (53.36,42.46)--(52.31,44.56) (50.90,46.38)--(49.76,48.40);
\draw[line width=1.10pt,line cap=round] (48.63,50.13)--(47.84,51.88) (46.42,54.00)--(45.38,55.99) (44.32,57.66)--(43.34,59.44) (42.15,61.18)--(40.89,63.49) (39.54,65.37)--(38.74,66.93) (37.47,68.99)--(36.07,71.23) (34.91,72.96)--(33.90,74.78) (32.67,76.79)--(31.34,79.11);
\draw[line width=1.10pt,line cap=round] (30.01,81.12)--(29.00,83.01) (27.58,85.24)--(26.44,87.18) (25.02,89.32)--(24.42,90.57) (23.10,92.62)--(22.07,94.19) (20.66,96.60)--(19.69,98.16) (18.38,100.44)--(17.41,102.00) (15.97,104.17)--(15.17,105.56) (71.97,11.73)--(70.85,13.59);
\draw[line width=1.10pt,line cap=round] (67.94,18.40)--(66.96,20.03) (14.02,107.66)--(12.98,109.38);
\node at (7.32,9.32) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.56pt}{7.24pt}{B}};
\node at (78.93,10.64) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.95pt}{7.72pt}{A}};
\node at (9.64,116.64) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.82pt}{8.33pt}{C}};
\node at (56.35,18.22) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.35pt}{7.16pt}{h}};
\node at (38.11,5.80) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{34.60pt}{4.64pt}{gnomon}};
\node[rotate=90.0] at (6.28,63.25) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{60.61pt}{7.40pt}{umbra crecta}};
\node[rotate=74.6] at (20.21,79.32) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{22.22pt}{7.78pt}{90°−h}};
\end{tikzpicture}}

\noindent postea duas formulas praebet:
\LDisp{(\Gr{ε})}{$\sin\text{\Gr{ζ}} = \cos h = \dfrac{Rp}{\sqrt{\text{umbra erecta}^2 + p^2}}$,}

\noindent quae facillime ut (\Gr{γ}) deducitur;
\LDisp{(\Gr{ζ})}{$\sin h = \dfrac{R\ \text{umbra erecta}}{\sqrt{\text{umbra erecta}^2 + p^2}}$,}

\noindent quae nonnisi notam definitionem $\sin h = R\,\dfrac{BC}{AC}$ repraesentat.

Si auctor gnomonem in 60 partes divisisset (sicut iam 60 partium sumpserat semidiametrum ad quam sinus, sinus versus et cosinus refert), manifeste hae umbrae factae essent verae functiones trigonometricae, et formulae nuper inventae scribi potuissent
\LDisp{(\Gr{α}′)}{$\text{cotg}\,h = R\,\dfrac{\cos h}{\sin h}$\qquad (\Gr{β}′)\qquad $\text{cosec}\,h = \sqrt{R^2 + \text{cotg}^2 h}$}
\LDisp{(\Gr{γ}′)}{$\sin h = \dfrac{R^2}{\text{cosec}\,h}$\qquad (\Gr{δ}′)\qquad $\text{tg}\,h = R\,\dfrac{\sin h}{\cos h}$}
\LDisp{(\Gr{ε}′)}{$\cos h = \dfrac{R^2}{\sec h}$\qquad (\Gr{ζ}′)\qquad $\sin h = R\,\dfrac{\text{tg}\,h}{\sec h}$;}

\noindent quae, cum $R = 1$ ut mos est hodiernus sumatur, omnino formulis nostris trigonometricis respondent. Iuvat nunc verba \Name{Delambre}, p. 16–17, referre: « Les Arabes avaient donc, au tems d’Albategni, des tables des quantités, $\text{ombre} = \text{\Gr{σ}} = \text{\Gr{ν}}\,\dfrac{\cos h}{\sin h} = 12 \cot h = 12\,\text{tang}\,N$, et par conséquent des tables de tangentes, mais calculées pour le rayon 12, tandis que les sinus étaient calculés pour le rayon 60; mais en multipliant ces tangentes par 5, ou $\qfrac{10}{2}$, on aurait eu les tangentes pour le rayon 60. ..... Voilà bien la première idée des tangentes;\Nal{182} voilà des tables qui donnent les tangentes de tous les arcs, et par lesquelles tout arc peut être connu d’après sa tangente. Le malheur est ce choix du rayon de douze parties, qui étaient encore une imitation d’une pratique grecque\PrNote{1}{182}{Rectius \Name{von Braunmühl}, I, p. 51: « Unzweifelhaft folgt er hierin indischen Vorbildern, denn, wie wir schon sahen (S. 39), teilten auch die Inder das Gnomon in 12 Finger, während Ptolemaeus die Einteilung in 60\textsuperscript{\textit{p}} hat [\textit{Almag.} II, 5, ed. Halma, t. I, p. 75] ».}. Albategni ne sentit pas l’utilité de ces tangentes pour les calculs trigonometriques, et la preuve, c’est qu’il n’a pas changé le rayon ».

Nostrates qui historiam mathesis scripserunt uno ore fatentur primum \Name{Abū ’l–Wefā’} (mense raǵab 388 = Iulio 998 Chr. mortuum) umbras tanquam functiones trigonometricas adhibuisse atque tabulas cotangentium pro radio 1 et pro radio 60\textsuperscript{\textit{p}} confecisse. Haec tamen universalis opinio haud recta mihi videtur, cum iam in opere astronomico \Name{Ḥabash}, al–Battānī coaevi, umbrae ad radium 60\textsuperscript{\textit{p}}, ut sinus, referantur (fol. 97,r.–v.); immo, f. 85,r.–87,v., tabulae praebentur, quibus, radio 60\textsuperscript{\textit{p}} sumpto, ad singulos quadrantis gradus continentur tangentes (\textit{ẓill ma‘kūs} umbra versa), cotangentes (\textit{ẓill mustawī} umbra recta)\PrNote{2}{182}{Errat M. \Name{Curtze} (in \textit{Bibliotheca Mathematica herausgegeben von} G. \Name{Eneström}, Neue Folge, t X, 1896, p. 71) cum de vocibus umbra recta et umbra versa ait: « vor Abû ’l-Wafâ, der 998 starb, waren sie überhaupt als \textit{termini technici} nicht bekannt ».}, tangentes in 0\textsuperscript{\textit{p}} 26′ 11″ 34‴ multiplicatae, demum cosecantes (\textit{quṭr az-ẓill} hypotenusa umbrae) per semidiametrum divisae, scilicet $\dfrac{\text{cosec}}{R} = \dfrac{R}{\text{sin}}$. Atque his functionibus trigonometricis, usque ad secundas supputatis, passim utitur in formulis suis.

Quod al–Battānī \textit{ẓill mabsūṭ} « umbram extensam seu expansam » appellat, alii Arabes \textit{ẓill thānī} « umbram secundam » aut \textit{ẓill mustawī} « umbram rectam » dicunt. Tangentem autem, quam al–Battānī \textit{ẓill qā’im} « umbram stantem » vel \textit{ẓill muntaṣab} « umbram erectam » vocat, alii plerumque \textit{ẓill awwal} « umbram primam » vel \textit{ẓill ma‘kūs} « umbram versam » appellant.

Apud Arabes triplex gnomonis divisio invenitur. Prima est ea quam Indi semper adhibent et quam al–Battānī recepit utpote a calculatoribus omnium usitatissimam; 12 partes complectitur, digitos (\textit{aṣābi‘}) appellatas, et in usum gnomonicae tantum adhiberi potest. Alia, in usum gnomonicae quoque constituta sed prima rarior\PrNote{3}{182}{Et tardior, nam, quod Arabicis scriptoribus editis attinet, ante XIII saec. Chr. haud reperitur; cfr. \Name{Aboul Hhassan}, cap. XV, p. 152 (ubi 6 $\qfrac{2}{3}$); \Name{Barhebraeus}, p. 178 textus (ubi 7); \Name{al-Ǵaghmīnī}, p. 270 (ubi 7 et 6 $\qfrac{1}{2}$); \Name{Oloug Beg}, p. 61 textus, 85 vers. (ubi 7).}, 7 vel 6 $\qfrac{2}{3}$ vel 6 $\qfrac{1}{2}$ partes numerat, pedes (\textit{aqdām}) appellatas. Tertia demum, quae gnomonicae et trigonometriae simul inservit, divisionem in partes sexagesimas (\textit{aǵzā’}) praebet. — \Name{Oloug Beg}, p. 61 textus, 85 vers., ait umbram primam (tangentem) semper ad gnomonem 60 partium a calculatoribus referri, umbram secundam (cotangentem) indifferenter ad gnomonem 60 vel 12 vel 7 partium.

Gnomon indicat umbram limbi superioris disci solaris, non centri Solis, qua re altitudo gnomone comperta altitudinem veram 16 fere minutis excedit. Hoc nec Graeci nec al–Battānī animadvertisse videntur; serius tantum \Name{Ibn Yūnus}, cap. XI, ut \Name{Delambre}, p. 102, refert, « dans un discours sur l’ombre, il démontre géometriquement que l’ombre du gnomon est celle du bord supérieur; il ne dit rien de la pénombre ».
\ComHead{Ad caput XI}{A11}{\Nal{183}}{Ad caput XI.}
\ComPar{A11a}{a}{\Go{la-n23}{Pag. 23}.}{}

\textit{Azimuth altitudinis} cognoscere, i. e. ex altitudine \textit{h} data Solis deprehendere \textit{azimuth} \textit{huius circuli altitudinis} (scilicet \textit{azimuth Solis}) in horizonte loci terrestris notae latitudinis \Gr{φ}.

Demonstrationibus omissis, auctor formulas docet:
\LDisp{(\Gr{α})}{$\text{sinus differentiae horizontis} = \dfrac{\sin h \sin\text{\Gr{φ}}}{\cos\text{\Gr{φ}}}$}
\LDisp{(\Gr{β})}{$\text{sin azimuth} = R\,\dfrac{\text{sin amplit. ortivae} \pm \text{sin diff. horiz.}}{\cos h}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (145.00,136.00);
\draw[line width=1.30pt] (73.83,75.32) circle[radius=57.92];  % the meridian AOBD
\draw[line width=1.12pt] (15.90,75.77) -- (131.75,75.08);  % the horizon AB
\draw[line width=1.15pt] (73.66,17.40) -- (73.76,75.42);  % the vertical OC
\draw[line width=1.06pt] (34.59,32.71) -- (112.58,118.37);  % the equator ED
\draw[line width=1.06pt] (52.67,21.40) -- (125.59,101.32);  % the parallel FI
\draw[line width=1.04pt] (73.76,75.42) -- (117.12,36.84);  % the axis CP
\draw[line width=1.29pt,line cap=round] (34.73,37.07)--(34.73,39.35) (34.73,40.67)--(34.73,43.19) (34.73,44.99)--(34.73,47.51) (34.73,49.07)--(34.73,51.47) (34.73,53.03)--(34.73,55.67) (34.73,57.47)--(34.73,60.11) (34.73,61.55)--(34.73,63.83) (34.73,65.99)--(34.73,68.63);
\draw[line width=1.29pt,line cap=round] (34.73,70.43)--(34.73,72.47) (34.73,34.27)--(34.73,35.97) (34.73,73.93)--(34.73,74.61) (84.71,60.59)--(84.71,62.75) (84.71,69.23)--(84.71,71.63) (84.71,57.31)--(84.71,59.37) (84.71,64.69)--(84.71,64.89) (84.71,66.61)--(84.71,67.17);
\draw[line width=1.29pt,line cap=round] (84.71,73.33)--(84.71,74.31);
\node at (73.96,11.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.86pt}{7.51pt}{O}};
\node at (51.61,16.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.25pt}{7.51pt}{F}};
\node at (31.71,24.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.27pt}{7.98pt}{E}};
\node at (122.13,32.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.84pt}{7.03pt}{P}};
\node at (86.66,49.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.40pt}{7.51pt}{H}};
\node at (103.45,69.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.39pt}{G}};
\node at (9.67,75.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.51pt}{A}};
\node at (34.01,82.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{7.62pt}{Z}};
\node at (69.44,81.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.18pt}{7.74pt}{C}};
\node at (86.71,80.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.95pt}{7.39pt}{K}};
\node at (137.19,75.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.79pt}{7.27pt}{B}};
\node at (128.82,102.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.45pt}{7.62pt}{I}};
\node at (115.32,122.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{7.39pt}{D}};
\end{tikzpicture}}

Ambae manifeste per proiectionem orthographicam sphaerae deductae sunt. Nomen \textit{sinus} \textit{differentiae} (aut \textit{variationis}) \textit{horizontis,} cum formula Albateniana (\Gr{α}), apud \Name{Iḅn Yūnus}, cap. XIX (ap. \Name{Delambre}, p. 114), quoque legitur; appellatur autem argumentum azimuth (\textit{ḥiṣṣat as–samt}) ab \Name{Abū ’l–Wefā’}\PrNote{1}{183}{\Name{Carra de Vaux}, \textit{L’Almageste d’Aboû ’l-Wéfa al-Bûzdjâni,} in Journal Asiatique, ser. VIII, t. 19, 1892, p. 429. }, \Name{Aboul Hhassan}, cap. LXII, p. 308, et \Name{Oloug} \Name{Beg}, p. 78 textus, 106–107 vers. Geometrice, ut \Name{Abū ’l–Wefā’} et \Name{Mīram Čelebī} (in commentario ad Ulugh Beg) aiunt, est linea quae pedem perpendicularis ab astro ad planum horizontis ductae, hoc est pedem sinus altitudinis coniungit cum linea intersectionis horizontis atque paralleli astri.

In planum circuli meridiani AOBD orthogonaliter proiiciantur horizon ACB, aequator caelestis ECD, circulus parallelus FI a Sole motu suo diurno descriptus. Sol ad H pervenisse ponatur; erit ergo HK proiectio altitudinis \textit{h.} Ducatur EZ perpendicularis ad AB, et parallela igitur rectae HK; cum P sit polus aequatoris, erit KG = sinus differentiae horizontis BP = EO = \Gr{φ}
\LDisp{}{ZC = sin \Gr{φ}\qquad HK = sin \textit{h}.}

\noindent EZ = cos \Gr{φ}

E similitudine triangulorum rectangulorum EZC, HKG statim deducitur
\LDisp{}{EZ : HK = ZC : KG\qquad i. e. cos \Gr{φ} : sin \textit{h} = sin \Gr{φ} : sin diff. horiz.}

\noindent unde regula \Name{al–Battānī}
\LDisp{(\Gr{α})}{$\text{sin diff. horiz.} = \dfrac{\sin h \sin\text{\Gr{φ}}}{\cos\text{\Gr{φ}}}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (176.00,103.00);
\draw[line width=1.15pt] (13.40,91.16) -- (164.27,91.16);  % the horizon AB
\draw[line width=1.12pt] (89.10,17.06) -- (89.33,91.16);  % the vertical OC
\draw[line width=1.09pt] (34.18,40.50) -- (89.33,91.16);  % the equator EC
\draw[line width=1.15pt] (78.68,17.74) -- (155.90,91.03);  % the parallel FG
\draw[line width=1.15pt] (17.43,68.14) -- (160.20,68.02);  % the line DL
\draw[line width=1.37pt] (13.39,91.16) arc[start angle=181.02,end angle=358.98,radius=75.45];
\draw[line width=1.05pt] (89.10,17.85) arc[start angle=-63.80,end angle=-0.15,radius=81.85];
\draw[line width=1.19pt,line cap=round] (131.47,74.23)--(131.47,76.51) (131.47,78.79)--(131.47,80.95) (131.47,83.71)--(131.47,86.11) (131.47,88.27)--(131.47,89.95) (131.47,69.93)--(131.47,72.53);
\node at (74.84,13.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.04pt}{7.61pt}{F}};
\node at (88.63,11.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.73pt}{7.37pt}{O}};
\node at (28.71,37.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.61pt}{7.74pt}{E}};
\node at (94.59,62.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.60pt}{7.56pt}{R}};
\node at (137.92,62.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.63pt}{7.26pt}{H}};
\node at (165.88,67.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.03pt}{7.61pt}{L}};
\node at (11.10,68.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.82pt}{7.98pt}{D}};
\node at (7.75,89.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.96pt}{A}};
\node at (169.50,90.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.99pt}{7.48pt}{B}};
\node at (126.87,97.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.51pt}{7.96pt}{K}};
\node at (137.97,96.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.51pt}{7.13pt}{W}};
\node at (154.66,96.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.71pt}{8.21pt}{G}};
\node at (87.67,97.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.75pt}{C}};
\node at (52.34,97.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{35.34pt}{7.81pt}{horizon}};
\node[rotate=-42.62708319125238] at (54.59,51.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{39.45pt}{6.69pt}{aequator}};
\end{tikzpicture}}

Restat nunc ut (\Gr{β}) demonstremus, eadem via quam al–Battānī probabiliter secutus est. Figura hic descripta sit proiectio orthographica seu orthogonalis sphaerae caelestis, ut a puncto orientis conspicitur; sit AOB meridianus, ACB horizon, OC circulus verticalis qui ad meridianum perpendicularis est, EC aequator caelestis, FG parallelus descriptus a Sole, quem ponumus in H. Per H ducantur circulus\Nal{184} OHW altitudinis, et circulus DRL parallelus horizonti. Demum recta HK ducatur perpendicularis ad planum horizontis.

Arcus CW et RH, iisdem circulis verticalibus OC et OW intercepti, eundem graduum numerum amplectentur; eorum sinus igitur, qui in figura lineis rectis CW, RH repraesentantur, erunt proportionales ad radios CB, RL, quibus arcus illi descripti sunt. Quoniam LB = HW est altitudo \textit{h} Solis, eiusque sinus est HK = RC, arcus autem OH = OL est altitudinis complementum et sinum habet RL, manifeste ob supra dicta erit
\LCenter{CB : RL = CW : RH}

\noindent id est
\LDisp{}{$R : \cos h = \text{sin azimuth} : RH$,}

\noindent unde
\LDisp{}{$\text{sin azimuth} = R\,\dfrac{RH}{\cos h}$.}

Ob constructiones factas est RH = CK = CG − KG. Sed CG manifeste est sinus amplitudinis ortivae, scilicet sinus arcus horizontis inter punctum orientis C et punctum a quo Sol data die oritur; KG est quod auctor sinum differentiae horizontis appellat; ergo formula \Name{al–} \Name{–Battānī}:
\LDisp{(\Gr{β})}{$\text{sin azimuth} = R\,\dfrac{\text{sin amplit. ortivae} - \text{sin differ. horiz.}}{\cos h}$,}

\noindent quae valet cum azimuth, amplitudo et declinatio positive numerentur in septentriones versus. Si differentia, quae est fractionis numerator, negativa fuerit\PrNote{1}{184}{Cum sinus differ. horizontis maior sit sinu ampl. ortivae. — Quando Sol est in plaga australi respectu aequatoris, non differentia sed summa sinuum est adhibenda. }, azimuth in austrum versus erit.

Eadem formula (\Gr{β}) apud \Name{Ibn Yūnus}, cap. XX (\Name{Delambre}, p. 116), \Name{Aboul Hhassan}, cap. LXII, p. 308, \Name{Oloug Beg}, p. 78 textus, 106–107 vers., exstat. \Name{Ḥabash}, f. 92,v., pro sin differ. horiz. ponit eius quantitatem iuxta regulam (\Gr{α}); scribit itaque:
\LDisp{}{$\text{sin azimuth} = \dfrac{R}{\cos h} \left(\dfrac{\sin\text{\Gr{φ}}}{\cos\text{\Gr{φ}}} \sin h - \text{sin amplit. ortivae}\right)$.}

In formulam (\Gr{β}) introducamus valorem sinus differ. horiz. antea repertum (i. e. $\dfrac{\sin h \sin\text{\Gr{φ}}}{\cos\text{\Gr{φ}}}$), et valorem sinus amplit. ortivae in VII capite inventum (i. e. $R\,\dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}}}$); proveniet
\LDisp{}{$\text{sin azimuth} = R\,\dfrac{R \sin\text{\Gr{δ}} - \sin h \sin\text{\Gr{φ}}}{\cos h \cos\text{\Gr{φ}}}$.}

Cum autem al–Battānī, ut Arabes fere omnes, azimuth a linea ortus et occasus computet, nos contra a puncto septentrionum in orientem versus procedentes, sin azimuth Arabum fit apud nos $\sin (\text{90°} - \text{azimuth}) = \text{cos azimuth}$. Radio demum unius partis, ut noster est mos, sumpto, invenimus statim formulam hodiernam
\LDisp{}{$\text{cos azimuth} = \dfrac{\sin\text{\Gr{δ}} - \sin h \sin\text{\Gr{φ}}}{\cos h \cos\text{\Gr{φ}}}$,}

\noindent quae est proxima consequentia regulae fundamentalis trigonometriae sphaericae (a Germanis \textit{Cosinussatz} appellatae)
\LDisp{}{$\cos a = \cos b \cos c + \sin b \sin c \cos A$}

\noindent si ponatur $a = \text{90°} - \text{\Gr{δ}}$, $b = \text{90°} - h$, $c = \text{90°} - \text{\Gr{φ}}$, $A = \text{azimuth}$.

Quae \Name{Delambre}, p. 17, scribit, explicationes suas algebricas cum regulis Albatenianis commiscens, haud recte interpretati sunt \Name{Hankel}, \textit{Zur Gesch. der Mathem.,} p. 281, \Name{Cantor}, I, 633 (= 694 alt. editionis), et \Name{Suter}, \textit{Zur\Nal{185} Geschichte der Trigonometrie} (in Bibliotheca Mathematica hrsg. von G. Eneström, Neue Folge, t. VII, Stockholm 1893, p. 6 et 8), qui al–Battānī dicunt cognovisse propositionem $\cos a = \cos b \cos c + \sin b \sin c \cos A$. Eam equidem facile possumus ex (\Gr{β}) deducere; sed auctor talem reductionem nec fecit nec facere voluit, immo ex ipsa regulae (\Gr{β}) forma patet al–Battānī minime eam tanquam propositionem generalem ad solvendos triangulos sphaericos consideravisse. Melius, sed haud satis absolute iudicavit \Name{von Braunmühl}, I, p. 53.

\Name{Regiomontanus} in longa adnotatione ad hoc caput, quam editiones impressae perperam in medio capitis XII praebent, viam quam al–Battānī (vel Arabes ante eum) probabiliter secutus est ad suas duas formulas inveniendas recte coniecit\PrNote{1}{185}{Ob regulae formam et ob ea quae alibi al-–Battānī geometrice demonstrat, coniectura haud ni mis difficilis erat Regiomontano, qui tam assidue Albatenianum opus meditatus erat. Qua re non probandum arbitror \Name{von Braunmühl}, I, 52, adn. 1, scribentem: « Es scheint demnach, das Regiomontanus die Beweise des Albategnius, die in der Druckausgabe nich angeführt sind, kannte ». }. Scribit enim: « Albategnius in demonstrationibus suis multis ad lineas rectas refugit, et ex similitudine triangulorum multa conclusit. Modus iste intellectui facilis videretur, nisi sectiones superficierum obscuritatem afferrent ». Addit demonstrationem quae parum a mea differt, sed fortasse obscurior est.
\ComHead{Ad caput XII}{A12}{}{Ad caput XII.}
\ComPar{A12a}{a}{\Go{la-n24}{Pag. 24, l. 26–31}.}{}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (140.00,152.00);
\draw[line width=0.95pt] (71.53,79.09) ellipse[x radius=61.22,y radius=59.82];  % the horizon
\draw[line width=1.13pt] (69.90,19.29) -- (74.11,138.85);  % the meridian MN
\draw[line width=0.78pt] (24.94,40.27) arc[start angle=250.77,end angle=285.87,radius=150.44];
\draw[line width=0.86pt] (15.84,54.24) arc[start angle=245.41,end angle=291.27,radius=140.92];
\fill plot[smooth cycle,tension=0.5] coordinates {(73.74,100.02) (73.45,100.73) (72.74,101.02) (72.04,100.73) (71.74,100.02) (72.04,99.31) (72.74,99.02) (73.45,99.31)};  % the dot P on the meridian
\draw[line width=1.14pt,line cap=round] (78.13,24.51)--(77.88,26.73) (77.10,34.57)--(76.77,37.39) (28.38,42.08)--(30.38,43.81) (76.01,45.35)--(75.67,48.26) (36.59,49.14)--(38.82,51.06) (75.44,50.99)--(75.08,54.04) (121.19,53.41)--(119.78,54.15) (41.51,53.45)--(43.78,55.41);
\draw[line width=1.14pt,line cap=round] (118.16,54.99)--(116.56,55.83) (74.79,56.45)--(74.38,60.03) (114.48,56.84)--(112.50,57.88) (46.21,57.59)--(48.69,59.73) (110.58,58.96)--(108.18,60.23) (106.03,61.32)--(103.28,62.77) (51.01,61.67)--(53.49,63.81) (74.14,62.72)--(73.80,65.66);
\draw[line width=1.14pt,line cap=round] (101.78,63.58)--(99.08,65.00) (55.08,65.02)--(57.64,67.22) (96.92,66.15)--(94.74,67.30) (73.44,68.39)--(73.11,71.25) (92.28,68.62)--(90.42,69.60) (59.77,68.88)--(61.69,70.54) (87.96,70.90)--(86.17,71.85) (63.48,71.97)--(65.99,74.13);
\draw[line width=1.14pt,line cap=round] (83.79,72.96)--(81.19,74.33) (79.34,75.37)--(76.87,76.67) (67.98,75.68)--(69.98,77.41) (70.19,80.20)--(68.11,81.30) (75.55,82.07)--(78.47,84.59) (65.56,82.67)--(63.18,83.93) (60.79,85.16)--(58.42,86.41) (80.26,86.47)--(82.40,88.31);
\draw[line width=1.14pt,line cap=round] (55.37,88.03)--(53.19,89.18) (70.97,89.52)--(70.72,91.67) (84.63,90.53)--(87.03,92.60) (44.94,93.74)--(44.05,94.21) (70.35,94.45)--(69.96,97.75) (89.29,94.45)--(91.24,96.13) (41.00,95.70)--(39.21,96.64) (93.03,97.61)--(95.43,99.68);
\draw[line width=1.14pt,line cap=round] (36.04,98.27)--(33.66,99.53) (69.66,99.90)--(69.30,102.98) (31.16,100.79)--(28.99,101.93) (97.07,101.10)--(99.30,103.02) (26.21,103.39)--(24.12,104.49) (101.13,104.65)--(102.96,106.23) (21.69,105.63)--(18.85,107.13) (68.95,105.69)--(68.64,108.39);
\draw[line width=1.14pt,line cap=round] (105.02,108.13)--(106.58,109.47) (108.42,111.13)--(109.47,112.03) (68.28,111.20)--(67.99,113.67) (111.89,114.04)--(113.39,115.33) (115.12,116.80)--(116.56,118.03) (67.56,117.25)--(67.38,118.78) (66.95,122.30)--(66.78,123.83) (66.41,127.11)--(66.24,128.53);
\draw[line width=1.14pt,line cap=round] (65.82,131.87)--(65.63,133.45) (26.50,40.36)--(27.30,41.05) (31.66,44.80)--(33.82,46.67) (72.60,80.07)--(74.00,81.27) (124.59,51.57)--(122.83,52.50) (75.06,77.67)--(72.79,78.86) (78.86,20.68)--(78.73,21.81) (77.87,29.17)--(77.65,31.07);
\draw[line width=1.14pt,line cap=round] (76.64,39.73)--(76.54,40.59) (76.33,42.38)--(76.27,42.89) (72.73,73.32)--(72.34,76.65) (71.43,84.51)--(71.09,87.39) (65.45,135.86)--(65.24,137.61);
\node at (64.27,13.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.26pt}{7.39pt}{M}};
\node at (84.77,14.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.24pt}{7.39pt}{M′}};
\node at (119.96,35.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{6.79pt}{σ}};
\node at (18.83,38.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.22pt}{6.91pt}{S′}};
\node at (131.50,51.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.95pt}{7.15pt}{S}};
\node at (11.14,52.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.07pt}{7.51pt}{σ′}};
\node at (76.66,71.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{6.79pt}{Z}};
\node at (76.40,99.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.47pt}{7.62pt}{P}};
\node at (11.40,111.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.95pt}{7.03pt}{V′}};
\node at (121.14,122.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{7.27pt}{V}};
\node at (67.02,145.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.42pt}{7.86pt}{N′}};
\node at (79.61,145.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.08pt}{7.51pt}{N}};
\end{tikzpicture}}

[« \textit{Sol tardus in declinatione movetur} ». Nam prope solstitia declinatio Solis in die parum mutatur, qua re tunc Sol verum parallelum percurrere magna adproximatione dici potest; quod contra prope aequinoctia falsum esset, nam Sol ab ortu ad occasum potest amplius 11 minutis in declinatione variare.

In iis quae sequuntur textus Arabicus ad litteram verti deberet: « Manifestum etiam est tempus meridiei non posse veraciter determinari, ob festinum Solis transitum per (vel in) circulum meridianum ..... ». Plato: « Manifestum etenim est quod medii diei hora propter festinum Solis motum in medii diei circulo veraciter non terminatur, quae tamen vel ei propior apprehenditur ». — Sed interpretatio a nobis recepta verisimilior videtur et his considerationibus nititur: Quando Sol in puncto S′ horizontis oritur, si eius declinatio constans esset occasus deberet in puncto \Gr{σ} eiusdem paralleli caelestis fieri. Sed ob motum diurnum in declinatione, ab eo parallelo Sol paulatim ad alium \Gr{σ}′ S pervenit et in S occidit. Tempore ortus iacit umbram iuxta directionem ZV, tempore occasus iuxta ZV′, quae cum linea meridiana MN angulum facit diversum ab angulo contento ipsa meridiana et umbra ZV. Angulum ergo V′ZV dimidiando, non linea meridiana MN sed linea M′N′ invenitur; unde patet in momento temporis quod aeque tam ob ortu quam ab occasu distat (« in medii diei tempore ») Solem non esse in circulo meridiano, sed in plano verticali quod bisecat angulum V′ZV. In Arabum autem\Nal{186} regionibus ab aequatore usque ad parallelum 45° parvus angulus MZM′ usque ad 8′ vel 9′ assurgere potest; unde intelligimus, cur Albatenius hanc lineae meridianae descriptionem circa solstitiorum tempora suscipiendam affirmet. — \textsc{Schiaparelli}.]
\ComPar{A12b}{b}{\Go{la-n25}{Pag. 25, l. 16–22, et pag. 25, l. 37 - pag. 26}.}{}

Amplitudine ortiva et altitudine meridiana notis, \textit{altitudinem Solis quae azimuth caret} scilicet \textit{altitudinem in primo circulo verticali} (per loca Est- West transeunte, a quibus azimuth Arabum numerantur) supputare.

Hucusque auctor formulas suas absque demonstrationibus enuntiaverat; nunc contra quo modo regula inveniatur geometrice ostendit. Cur id fecerit haud certe constat; mihi probabile videtur anteriores demonstrationes eum omisisse utpote iam, ex aliis auctoribus notas, hanc contra problematis solutionem novam esse et hac de causa al-Battānī eam demonstrare voluisse. Vidimus enimvero propositiones astronomiae sphaericae prioribus capitibus contentas aut facile posse e constructionibus Ptolemaicis deduci (sinibus pro chordis positis) aut apud Ḥabash\PrNote{1}{186}{Qui tamen demonstrationes semper omittit.}, auctoris nostri coaevum, etiam legi; problema autem huius capitis nonnisi apud seriores hoc modo resolutum invenio. Item in capite XXVI alterius formulae trigonometricae demonstratio legitur, quam ab \Name{al–Battānī} primum inventam fuisse minime dubitandum est.

Demonstratio Albateniana analemmate seu proiectione orthographica sphaerae nititur, cuius usus frequens apud Indos, frequentior apud Arabes est\PrNote{2}{186}{Quod recte intellexit \Name{von Braunmühl}, I, p. 38 (de Indis) et passim.}. — Ultima demonstrationis verba (p. 26, l. 27–29), quae Plato omittit, ab imperito quodam lectore vitiatae sunt, qui eodem modo textum in XXVI capite (pag. 38, l. 27–28) deturpavit. [Al–Battānī volebat: ergo si linea GF secundum rationem CM ad CF minuatur, remanet linea EM; similiter, si GF secundum rationem EC ad CG minuatur, restat linea EM. Hoc est, cum sit $EC : CG = EM :$ $GF = CM : CF$, manifeste $EM = \dfrac{GF \times CM}{CF} = \dfrac{GF \times EC}{CG}$. — \textsc{Schiaparelli}.]

Cum sit $EC$ = sin amplitudinis ortivae Solis data die, $GF$ = sin altitudinis meridianae Solis, $CG = EC + EG$ = sin amplit. ortivae + cos altit. meridianae, statim colligitur formula \Name{al–Battānī}:
\LDisp{(\Gr{α})}{$\text{sin altit. sine azimuth} = \dfrac{\text{sin amplit. ort.} \times \text{sin altit. merid.}}{\text{sin amplit. ort.} + \text{cos altit. merid.}}$,}

\noindent quae postea, simul cum aliis, legitur apud \Name{Ibn Yūnus}, cap. XVIII (\Name{Delambre}, p. 114).

Inutile, nec menti auctoris respondens, est hanc formulam evolvere, ut \Name{Delambre}, p. 19, facit, pro sin ampl. ortivae eius valorem $R\,\dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}}}$ in VII capite inventum ponendo, pro sin altit. merid. valorem $\cos (\text{\Gr{φ}} - \text{\Gr{δ}})$ qui e XV cap. consequitur, demum $\sin (\text{\Gr{φ}} - \text{\Gr{δ}})$ pro cos altit. merid. Colligitur tunc\PrNote{3}{186}{\Name{Delambre} ponit $\sin (\text{\Gr{φ}} - \text{\Gr{δ}})$ in numeratore, $\cos (\text{\Gr{φ}} - \text{\Gr{δ}})$ in denominatore fractionis; sed est merus lapsus calami. }
\LDisp{}{$\text{sin alt. sine azimuth} = R\,\dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}}} \Biggl(\dfrac{\displaystyle\cos (\text{\Gr{φ}} - \text{\Gr{δ}})}{\displaystyle\sin (\text{\Gr{φ}} - \text{\Gr{δ}}) + R\,{\textstyle\dfrac{\displaystyle\sin\text{\Gr{δ}}}{\displaystyle\cos\text{\Gr{φ}}}}}\Biggr) = \dfrac{R \sin\text{\Gr{δ}} \cos (\text{\Gr{φ}} - \text{\Gr{δ}})}{\cos\text{\Gr{φ}} \sin (\text{\Gr{φ}} - \text{\Gr{δ}}) + R \sin\text{\Gr{δ}}}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (170.00,138.00);
\draw[line width=1.10pt] (9.72,88.56) -- (155.27,87.96);  % the horizon BK
\draw[line width=1.10pt] (81.73,15.23) -- (82.43,88.26);  % the vertical AE
\draw[line width=1.12pt] (23.38,45.57) -- (141.15,131.08);  % the equator YE, produced to the circle
\draw[line width=1.08pt] (43.91,26.30) -- (153.14,105.46);  % the parallel FC, produced to the circle
\draw[line width=1.22pt] (9.73,88.56) arc[start angle=-180.43,end angle=36.29,radius=72.77];
\draw[line width=0.79pt] (87.79,58.10) arc[start angle=35.93,end angle=89.25,radius=6.85];
\draw[line width=0.79pt] (89.28,59.19) arc[start angle=35.93,end angle=89.25,radius=8.70];
\draw[line width=0.79pt] (75.62,88.29) arc[start angle=-180.24,end angle=-144.02,radius=7.07];
\draw[line width=0.79pt] (73.78,88.30) arc[start angle=-180.24,end angle=-144.02,radius=8.91];
\draw[line width=1.19pt,line cap=round] (27.78,45.61)--(33.58,45.54) (35.85,45.59)--(38.78,45.64) (41.60,45.61)--(44.16,45.57) (46.79,45.54)--(49.23,45.44) (51.74,45.49)--(54.07,45.53) (56.89,45.45)--(58.98,45.53) (61.66,45.55)--(63.41,45.49) (75.26,45.37)--(77.59,45.41);
\draw[line width=1.19pt,line cap=round] (24.95,45.63)--(25.99,45.63) (65.93,45.46)--(68.11,45.45) (71.39,45.44)--(73.03,45.43) (79.97,45.40)--(81.01,45.40) (23.56,50.94)--(23.65,53.28) (23.61,55.61)--(23.64,57.46) (23.69,59.94)--(23.75,62.28) (23.76,64.76)--(23.82,67.45);
\draw[line width=1.19pt,line cap=round] (23.87,70.03)--(23.91,73.31) (23.87,75.62)--(23.97,79.02) (23.89,80.87)--(24.06,84.05) (23.53,47.13)--(23.56,49.13) (24.04,85.94)--(24.06,87.36) (86.06,83.81)--(86.65,83.04) (88.12,80.95)--(89.33,79.11) (91.13,76.76)--(92.08,75.30);
\draw[line width=1.19pt,line cap=round] (93.67,72.98)--(95.01,71.14) (96.25,69.27)--(97.58,67.45) (101.02,62.29)--(102.48,60.21) (103.41,58.84)--(104.83,56.70) (106.11,54.82)--(107.98,52.21) (108.92,50.73)--(110.65,48.35) (111.86,46.38)--(113.17,44.64) (114.34,42.79)--(116.43,39.96);
\draw[line width=1.19pt,line cap=round] (117.45,38.44)--(118.87,36.30) (119.96,34.63)--(121.50,32.40) (83.85,87.23)--(84.83,85.81) (99.14,64.99)--(99.94,63.83) (122.58,30.91)--(123.63,29.39);
\draw[line width=0.79pt,line cap=round,line join=round] (27.13,37.63) -- (26.83,36.74) -- (26.58,35.90) -- (26.44,35.14) -- (26.44,34.51) -- (26.60,34.02) -- (26.91,33.68) -- (27.23,33.35) -- (27.56,33.02) -- (27.89,32.70) -- (28.22,32.37) -- (28.55,32.05) -- (28.88,31.73) -- (29.22,31.41) -- (29.56,31.10) -- (29.90,30.79) -- (30.24,30.47) -- (30.58,30.16) -- (30.92,29.86) -- (31.27,29.55) -- (31.62,29.25) -- (31.97,28.95) -- (32.32,28.65) -- (32.67,28.35) -- (33.03,28.05) -- (33.39,27.76) -- (33.75,27.47) -- (34.11,27.18) -- (34.47,26.89) -- (34.83,26.61) -- (35.20,26.33) -- (35.57,26.05) -- (35.94,25.77) -- (36.31,25.49) -- (36.68,25.22) -- (37.05,24.95) -- (37.43,24.68) -- (37.81,24.41) -- (38.19,24.15) -- (38.57,23.89) -- (38.95,23.63) -- (39.33,23.37) -- (39.72,23.11) -- (40.10,22.86) -- (40.49,22.61) -- (40.88,22.36) -- (41.27,22.12) -- (41.66,21.87) -- (42.06,21.63) -- (42.45,21.39) -- (42.85,21.15) -- (43.25,20.92) -- (43.65,20.69) -- (44.05,20.46) -- (44.45,20.23) -- (44.84,19.99) -- (45.15,19.58) -- (45.35,18.97) -- (45.47,18.20) -- (45.53,17.32) -- (45.58,16.36) -- (46.38,16.88) -- (47.14,17.34) -- (47.83,17.69) -- (48.44,17.88) -- (48.95,17.87) -- (49.38,17.69) -- (49.80,17.49) -- (50.22,17.30) -- (50.64,17.11) -- (51.06,16.92) -- (51.48,16.74) -- (51.91,16.55) -- (52.33,16.37) -- (52.76,16.20) -- (53.19,16.02) -- (53.61,15.85) -- (54.04,15.68) -- (54.47,15.51) -- (54.91,15.34) -- (55.34,15.18) -- (55.77,15.02) -- (56.21,14.86) -- (56.64,14.71) -- (57.08,14.56) -- (57.51,14.41) -- (57.95,14.26) -- (58.39,14.11) -- (58.83,13.97) -- (59.27,13.83) -- (59.71,13.70) -- (60.15,13.56) -- (60.60,13.43) -- (61.04,13.30) -- (61.49,13.17) -- (61.93,13.05) -- (62.38,12.93) -- (62.82,12.81) -- (63.27,12.70) -- (63.72,12.58) -- (64.17,12.47) -- (64.62,12.37) -- (65.07,12.26) -- (65.52,12.16) -- (65.97,12.06) -- (66.42,11.96) -- (66.87,11.87) -- (67.33,11.78) -- (67.78,11.69) -- (68.23,11.60) -- (68.69,11.52) -- (69.14,11.44) -- (69.60,11.36) -- (70.05,11.28) -- (70.51,11.21) -- (70.97,11.16) -- (71.46,11.30) -- (71.97,11.67) -- (72.51,12.23) -- (73.05,12.92) -- (73.60,13.68);  % a brace φ along the arc
\draw[line width=0.79pt,line cap=round,line join=round] (131.44,31.45) -- (132.26,31.23) -- (133.04,31.07) -- (133.74,31.01) -- (134.32,31.09) -- (134.77,31.32) -- (135.12,31.65) -- (135.48,31.98) -- (135.83,32.31) -- (136.18,32.65) -- (136.53,32.99) -- (136.87,33.33) -- (137.21,33.67) -- (137.56,34.02) -- (137.89,34.37) -- (138.23,34.72) -- (138.56,35.07) -- (138.90,35.42) -- (139.23,35.78) -- (139.55,36.14) -- (139.88,36.50) -- (140.20,36.86) -- (140.52,37.23) -- (140.84,37.59) -- (141.16,37.96) -- (141.47,38.33) -- (141.78,38.70) -- (142.09,39.08) -- (142.40,39.45) -- (142.71,39.83) -- (143.01,40.21) -- (143.31,40.59) -- (143.60,40.98) -- (143.90,41.36) -- (144.19,41.75) -- (144.48,42.14) -- (144.77,42.53) -- (145.06,42.92) -- (145.34,43.32) -- (145.62,43.71) -- (145.90,44.11) -- (146.17,44.51) -- (146.44,44.91) -- (146.71,45.32) -- (146.98,45.72) -- (147.25,46.13) -- (147.51,46.54) -- (147.77,46.95) -- (148.03,47.36) -- (148.28,47.77) -- (148.53,48.19) -- (148.78,48.61) -- (149.03,49.02) -- (149.27,49.44) -- (149.51,49.86) -- (149.75,50.29) -- (150.10,50.65) -- (150.63,50.91) -- (151.32,51.10) -- (152.11,51.24) -- (152.96,51.35) -- (152.57,52.12) -- (152.22,52.85) -- (151.99,53.51) -- (151.90,54.10) -- (151.99,54.59) -- (152.20,55.03) -- (152.41,55.47) -- (152.61,55.91) -- (152.81,56.35) -- (153.01,56.80) -- (153.21,57.24) -- (153.40,57.69) -- (153.59,58.13) -- (153.77,58.58) -- (153.96,59.03) -- (154.14,59.48) -- (154.32,59.93) -- (154.49,60.39) -- (154.66,60.84) -- (154.83,61.30) -- (155.00,61.75) -- (155.17,62.21) -- (155.33,62.67) -- (155.48,63.13) -- (155.64,63.59) -- (155.79,64.05) -- (155.94,64.51) -- (156.09,64.97) -- (156.23,65.44) -- (156.37,65.90) -- (156.51,66.37) -- (156.64,66.83) -- (156.78,67.30) -- (156.91,67.77) -- (157.03,68.24) -- (157.15,68.71) -- (157.27,69.18) -- (157.39,69.65) -- (157.51,70.12) -- (157.62,70.59) -- (157.73,71.07) -- (157.83,71.54) -- (157.93,72.01) -- (158.03,72.49) -- (158.13,72.96) -- (158.22,73.44) -- (158.31,73.92) -- (158.40,74.40) -- (158.48,74.87) -- (158.56,75.35) -- (158.64,75.83) -- (158.72,76.31) -- (158.79,76.79) -- (158.86,77.27) -- (158.92,77.75) -- (158.86,78.25) -- (158.58,78.77) -- (158.13,79.31) -- (157.55,79.86) -- (156.90,80.40);  % a brace φ along the arc
\draw[decorate,decoration={brace,amplitude=5.06pt},line width=0.79pt] (66.74,90.49) -- (22.78,90.49);  % the brace sin φ
\node at (45.89,9.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.06pt}{5.60pt}{φ}};
\node at (81.02,9.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.85pt}{6.65pt}{A}};
\node at (137.52,22.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{23.47pt}{7.85pt}{Polus}};
\node at (41.86,34.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.73pt}{F}};
\node at (86.73,44.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.56pt}{7.85pt}{X}};
\node at (16.09,46.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.44pt}{8.09pt}{Y}};
\node at (158.23,51.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.53pt}{5.52pt}{φ}};
\node at (75.66,58.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.64pt}{7.49pt}{M}};
\node[rotate=90.0] at (30.52,71.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{24.05pt}{5.76pt}{cos φ}};
\node at (130.86,81.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.44pt}{7.86pt}{C}};
\node at (160.82,88.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.29pt}{7.84pt}{K}};
\node at (4.78,93.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.08pt}{8.31pt}{B}};
\node at (77.88,93.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.39pt}{8.22pt}{E}};
\node at (113.20,94.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{40.04pt}{6.96pt}{sin ampl.}};
\node at (45.84,101.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{24.70pt}{7.02pt}{sin φ}};
\node[rotate=-35.98] at (111.06,122.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{35.37pt}{5.25pt}{aequator}};
\end{tikzpicture}}

Animadvertendum potius est pro formula Albateniana tres alias apud \Name{Ḥabash}, f. 93,r., reperiri:
\LDisp{I.}{$\text{sin alt. sine azimuth} = \dfrac{\text{sin ampl. ort.} \times \cos\text{\Gr{φ}}}{\sin\text{\Gr{φ}}}$,}

\noindent \Nal{187}per proiectionem orthographicam quoque probabiliter repertam; nam e similitudine triangulorum MEC, YXE facile proportio colligitur
\LDisp{}{$EM : EC = EX : XY$}

sin alt. sine azim. : sin ampl. ort. = cos \Gr{φ} : sin \Gr{φ}.
\LDisp{II.}{$\text{sin alt. sine azimuth} = \dfrac{\text{sin amplit. ort.}}{\dfrac{\sin\text{\Gr{φ}}}{\cos\text{\Gr{φ}}}}$,}

\noindent quae nonnisi alius modus formulae I scribendae est.
\LDisp{III.}{$\text{sin alt. sine azimuth} = R\,\dfrac{\sin\text{\Gr{δ}}}{\sin\text{\Gr{φ}}}$,}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (150.00,88.00);
\draw[line width=0.99pt] (7.96,76.83) -- (135.65,74.46);  % the horizon
\draw[line width=0.92pt] (70.67,11.19) -- (72.09,75.64);  % the vertical
\draw[line width=0.96pt] (26.89,29.64) -- (72.09,75.64);  % the equator
\draw[line width=1.01pt] (50.26,14.92) -- (109.57,74.94);  % the parallel through M and Q
\draw[line width=1.18pt] (7.97,76.84) arc[start angle=-181.61,end angle=-0.52,radius=63.86];
\draw[line width=1.19pt,line cap=round] (73.26,74.39)--(74.71,72.93) (76.12,71.55)--(77.55,70.18) (79.11,68.72)--(80.87,66.97) (82.16,66.75)--(83.80,63.82) (85.44,62.45)--(87.09,60.93) (92.58,55.55)--(94.79,53.42) (96.46,51.89)--(98.33,50.01) (99.85,48.56)--(101.89,46.49);
\draw[line width=1.19pt,line cap=round] (103.42,45.00)--(105.76,42.75) (107.16,41.33)--(109.70,38.79) (111.52,37.04)--(113.12,35.48) (115.24,33.16)--(117.95,32.83) (88.55,59.55)--(90.73,57.44) (117.95,32.83)--(115.24,33.16) (117.62,35.85)--(117.56,38.17) (117.66,40.63)--(117.77,42.97);
\draw[line width=1.19pt,line cap=round] (117.71,44.48)--(117.83,46.57) (117.85,49.36)--(117.98,51.47) (117.99,53.26)--(118.13,55.73) (118.11,58.24)--(118.34,60.73) (118.30,62.68)--(118.60,65.01) (118.59,67.38)--(118.66,69.60) (118.82,71.34)--(118.92,73.72);
\draw[line width=0.79pt,line cap=round,line join=round] (27.26,26.45) -- (27.27,26.15) -- (27.28,25.84) -- (27.30,25.55) -- (27.32,25.26) -- (27.36,24.98) -- (27.41,24.71) -- (27.48,24.47) -- (27.57,24.24) -- (27.68,24.03) -- (27.80,23.85) -- (27.95,23.69) -- (28.11,23.55) -- (28.28,23.41) -- (28.44,23.27) -- (28.61,23.13) -- (28.77,22.99) -- (28.94,22.86) -- (29.11,22.72) -- (29.27,22.58) -- (29.44,22.45) -- (29.61,22.31) -- (29.78,22.18) -- (29.95,22.04) -- (30.12,21.91) -- (30.29,21.78) -- (30.46,21.64) -- (30.63,21.51) -- (30.80,21.38) -- (30.97,21.25) -- (31.14,21.12) -- (31.32,20.99) -- (31.49,20.86) -- (31.66,20.73) -- (31.84,20.61) -- (32.01,20.48) -- (32.18,20.35) -- (32.36,20.22) -- (32.53,20.10) -- (32.71,19.97) -- (32.89,19.85) -- (33.06,19.73) -- (33.24,19.60) -- (33.42,19.48) -- (33.59,19.36) -- (33.77,19.23) -- (33.95,19.11) -- (34.13,18.99) -- (34.31,18.87) -- (34.49,18.75) -- (34.65,18.61) -- (34.80,18.44) -- (34.94,18.25) -- (35.06,18.04) -- (35.16,17.80) -- (35.26,17.55) -- (35.35,17.28) -- (35.43,17.00) -- (35.50,16.70) -- (35.57,16.40) -- (35.64,16.10) -- (35.95,16.17) -- (36.25,16.24) -- (36.55,16.31) -- (36.83,16.37) -- (37.11,16.41) -- (37.38,16.44) -- (37.64,16.45) -- (37.89,16.44) -- (38.12,16.41) -- (38.33,16.35) -- (38.53,16.27) -- (38.72,16.17) -- (38.91,16.06) -- (39.10,15.96) -- (39.29,15.85) -- (39.48,15.75) -- (39.67,15.64) -- (39.86,15.54) -- (40.05,15.44) -- (40.24,15.34) -- (40.43,15.24) -- (40.62,15.14) -- (40.81,15.04) -- (41.00,14.94) -- (41.20,14.84) -- (41.39,14.75) -- (41.58,14.65) -- (41.78,14.55) -- (41.97,14.46) -- (42.16,14.36) -- (42.36,14.27) -- (42.55,14.17) -- (42.75,14.08) -- (42.94,13.99) -- (43.14,13.90) -- (43.33,13.80) -- (43.53,13.71) -- (43.72,13.62) -- (43.92,13.53) -- (44.12,13.45) -- (44.31,13.36) -- (44.51,13.27) -- (44.71,13.18) -- (44.91,13.10) -- (45.10,13.01) -- (45.30,12.93) -- (45.50,12.84) -- (45.70,12.76) -- (45.90,12.68) -- (46.11,12.62) -- (46.33,12.59) -- (46.56,12.59) -- (46.81,12.62) -- (47.06,12.67) -- (47.31,12.74) -- (47.58,12.83) -- (47.85,12.94) -- (48.12,13.06) -- (48.40,13.19) -- (48.67,13.32);  % the brace δ
\draw[line width=0.79pt,line cap=round,line join=round] (123.38,34.55) -- (123.80,34.61) -- (124.21,34.67) -- (124.61,34.74) -- (124.98,34.84) -- (125.31,34.97) -- (125.61,35.13) -- (125.86,35.32) -- (126.07,35.55) -- (126.25,35.80) -- (126.43,36.05) -- (126.60,36.30) -- (126.78,36.55) -- (126.95,36.80) -- (127.13,37.05) -- (127.30,37.30) -- (127.47,37.55) -- (127.64,37.81) -- (127.81,38.06) -- (127.98,38.32) -- (128.14,38.57) -- (128.31,38.83) -- (128.47,39.09) -- (128.64,39.35) -- (128.80,39.61) -- (128.96,39.87) -- (129.12,40.13) -- (129.28,40.39) -- (129.43,40.65) -- (129.59,40.91) -- (129.75,41.18) -- (129.90,41.44) -- (130.05,41.71) -- (130.20,41.97) -- (130.35,42.24) -- (130.50,42.50) -- (130.65,42.77) -- (130.80,43.04) -- (130.94,43.31) -- (131.08,43.58) -- (131.23,43.85) -- (131.37,44.12) -- (131.51,44.39) -- (131.65,44.66) -- (131.79,44.94) -- (131.92,45.21) -- (132.06,45.48) -- (132.19,45.76) -- (132.32,46.03) -- (132.45,46.31) -- (132.59,46.59) -- (132.71,46.86) -- (132.84,47.14) -- (133.00,47.41) -- (133.20,47.65) -- (133.46,47.87) -- (133.76,48.08) -- (134.10,48.27) -- (134.46,48.45) -- (134.85,48.62) -- (135.25,48.79) -- (135.09,49.20) -- (134.94,49.59) -- (134.80,49.98) -- (134.70,50.35) -- (134.63,50.71) -- (134.61,51.04) -- (134.63,51.36) -- (134.71,51.66) -- (134.82,51.95) -- (134.92,52.23) -- (135.02,52.52) -- (135.13,52.81) -- (135.23,53.10) -- (135.33,53.39) -- (135.42,53.68) -- (135.52,53.97) -- (135.62,54.26) -- (135.71,54.55) -- (135.80,54.84) -- (135.89,55.13) -- (135.98,55.42) -- (136.07,55.71) -- (136.16,56.01) -- (136.25,56.30) -- (136.33,56.59) -- (136.41,56.89) -- (136.50,57.18) -- (136.58,57.48) -- (136.66,57.77) -- (136.73,58.07) -- (136.81,58.36) -- (136.89,58.66) -- (136.96,58.96) -- (137.03,59.25) -- (137.10,59.55) -- (137.17,59.85) -- (137.24,60.15) -- (137.31,60.44) -- (137.37,60.74) -- (137.44,61.04) -- (137.50,61.34) -- (137.56,61.64) -- (137.62,61.94) -- (137.68,62.24) -- (137.74,62.54) -- (137.80,62.84) -- (137.85,63.14) -- (137.91,63.44) -- (137.96,63.74) -- (138.01,64.04) -- (138.06,64.35) -- (138.11,64.65) -- (138.12,64.95) -- (138.08,65.27) -- (137.98,65.59) -- (137.83,65.92) -- (137.64,66.25) -- (137.42,66.59) -- (137.17,66.92) -- (136.91,67.25);  % the brace φ
\node at (32.52,11.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.72pt}{7.26pt}{δ}};
\node at (64.53,39.69) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.98pt}{7.49pt}{M}};
\node at (121.32,26.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.38pt}{8.03pt}{P}};
\node at (90.87,48.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.73pt}{6.26pt}{Q}};
\node at (139.49,47.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.53pt}{5.91pt}{φ}};
\node[rotate=-45.43] at (40.64,53.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{38.82pt}{6.54pt}{aequator}};
\node[rotate=44.08] at (84.21,68.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{14.35pt}{7.64pt}{sin δ}};
\node[rotate=90.0] at (112.38,58.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{21.31pt}{6.24pt}{sin φ}};
\node at (37.13,81.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{32.53pt}{7.23pt}{horizon}};
\node at (70.57,81.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.27pt}{7.74pt}{E}};
\node at (119.12,80.49) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.73pt}{7.15pt}{Z}};
\end{tikzpicture}}

\noindent quae potest algebrice deduci e I, cum pro sin amplit. ortivae eius valor $R\,\dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}}}$ ponatur; sed directe quoque in proiectione orthographica e similitudine triangulorum MEQ, EPZ concluditur
\LDisp{}{$EM : EQ = EP : PZ$}
\LCenter{sin alt. sine azim. : sin \Gr{δ} = $R$ : sin \Gr{φ}.}

Formula III est quoque apud \Name{Aboul Hhassan}, cap. LXI, pag. 306.
\ComHead{Ad caput XIII}{A13}{}{Ad caput XIII.}
\ComPar{A13a}{a}{\Go{la-n27}{Pag. 27, l. 17–24}.}{}

Ex ascensione recta cuiuscumque gradus eclipticae et e maxima diei longitudine in urbe data, \textit{ascensionem obliquam} illius gradus eclipticae in ea urbe cognoscere.
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (124.00,110.00);
\draw[line width=1.24pt] (62.57,57.48) ellipse[x radius=48.19,y radius=47.34];  % the meridian
\draw[line width=1.19pt] (24.50,28.46) -- (101.13,85.87);  % the equator AG
\draw[line width=1.19pt] (14.41,59.11) -- (110.72,55.62);  % the horizon BD
\draw[line width=1.13pt] (16.98,72.80) arc[start angle=-137.32,end angle=-92.27,radius=124.62];
\draw[line width=1.14pt,line cap=round] (88.01,25.21)--(87.36,25.93) (85.20,28.67)--(84.14,30.05) (74.33,42.28)--(72.74,44.52) (70.60,47.22)--(69.45,48.91) (67.75,51.24)--(66.12,53.35) (91.75,26.08)--(91.82,27.69) (91.38,36.07)--(91.26,37.59) (90.92,40.73)--(90.36,42.72);
\draw[line width=1.14pt,line cap=round] (89.82,45.23)--(89.27,47.25) (88.60,49.69)--(87.93,51.61) (84.58,59.31)--(84.07,60.47) (82.31,63.19)--(81.17,64.96) (91.26,20.91)--(90.11,22.38) (82.21,32.50)--(80.15,35.16) (78.15,37.71)--(76.17,40.25) (64.23,55.56)--(63.62,56.34);
\draw[line width=1.14pt,line cap=round] (91.13,20.04)--(91.53,23.41) (91.79,30.51)--(91.71,32.93) (86.91,54.17)--(86.24,55.73) (79.92,66.92)--(79.05,68.13);
\node at (95.68,14.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.40pt}{7.49pt}{P}};
\node at (16.01,25.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.58pt}{7.72pt}{A}};
\node at (109.19,30.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{6.90pt}{T}};
\node at (49.76,39.52) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.06pt}{7.86pt}{♈}};
\node at (116.77,55.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.27pt}{D}};
\node at (8.42,59.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.01pt}{B}};
\node at (88.73,61.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.29pt}{7.26pt}{L}};
\node at (58.93,62.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.62pt}{E}};
\node at (71.25,72.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.41pt}{7.25pt}{M}};
\node at (10.00,73.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{7.27pt}{Z}};
\node at (106.91,87.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.86pt}{G}};
\end{tikzpicture}}

\textit{Ascensio obliqua,} quam Arabes vocant \textit{ascensiones climatis} vel \textit{in climate,} est arcus circuli aequinoctialis inter initium Arietis et punctum circuli aequinoctialis quod in circulo horizontis eodem tempore quo datum sidus vel gradus eclipticae reperitur. Sit P polus aequatoris, AEG circulus aequinoctialis, {♈} initium Arietis, Z{♈}T ecliptica, BED horizon dati loci Terrae, L sidus datum quod ab horizonte oritur, PM circulus declinationis per sidus L transiens; erit totus arcus {♈}M ascensio recta sideris, {♈}E ascensio obliqua, differentia EM differentia ascensionalis.

Manifeste problema reducitur ad inveniendam differentiam ascensionalem EM, quam al–Battānī vocat \textit{argumentum diversitatis diei in quadrante}\PrNote{1}{187}{Nomen manifeste ex hoc provenit quod auctor ascensionem dati gradus eclipticae considerat; qua re, ut e cap. XIX patet, arcus semidiurnus illius gradus, i. e. dimidia diei longitudo cum Sol ad eum gradum pervenerit, est 90° ± differentia ascensionalis. }. Auctor duas formulas praebet.

I. Auctor considerat ascensionem obliquam dati gradus eclipticae, non sideris cuiuscumque. Sit \textit{m} differentia ascensionalis; P maximus arcus semidiurnus seu maxima longitudo dimidii diei, gradibus aequatoris computata, in data urbe, unde \Nal{188}P − 90° dimidium incrementum diei longissimi supra diem aequinoctialem (= 2 × 90°= 12\textsuperscript{h}); \Gr{α} ascensio recta dati gradus eclipticae; formula auctoris est
\LDisp{(\Gr{α})}{$\sin m = \dfrac{\sin\text{\Gr{α}} \sin (P - \text{90°})}{R}$,}

\noindent quam scribere possumus
\LDisp{}{$\sin m = - \dfrac{\sin\text{\Gr{α}} \cos P}{R}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (122.00,116.00);
\draw[line width=1.15pt] (62.75,64.18) circle[radius=50.77];  % the meridian ABGD
\draw[line width=0.90pt] (12.11,60.42) arc[start angle=98.92,end angle=80.29,radius=312.69];
\draw[line width=1.02pt] (23.40,32.09) arc[start angle=134.85,end angle=116.65,radius=320.45];
\draw[line width=1.00pt] (34.39,106.00) arc[start angle=151.05,end angle=208.53,radius=66.22];
\draw[line width=1.00pt] (46.97,53.34) arc[start angle=-148.87,end angle=-184.26,radius=89.05];
\draw[line width=1.19pt,line cap=round] (89.97,25.97)--(88.50,27.65) (87.38,29.18)--(85.91,31.45) (84.92,32.77)--(83.31,35.00) (82.07,36.54)--(80.68,38.74) (79.79,39.85)--(78.45,41.69) (77.08,43.48)--(74.99,46.43) (73.73,48.17)--(72.38,50.12) (70.44,52.62)--(68.91,54.73);
\draw[line width=1.19pt,line cap=round] (67.59,56.55)--(65.86,58.81) (59.21,68.12)--(57.09,71.28) (56.55,72.27)--(55.24,74.01) (53.93,76.01)--(52.58,77.96) (51.37,79.63)--(50.02,81.34) (48.35,83.83)--(47.48,84.93) (45.95,87.13)--(45.33,87.89) (43.94,89.87)--(42.88,91.65);
\draw[line width=1.19pt,line cap=round] (41.63,93.25)--(40.29,95.09) (39.61,96.07)--(38.26,97.78) (37.28,99.26)--(36.28,100.88) (91.30,23.70)--(90.56,24.73) (65.18,60.21)--(63.10,63.12) (61.22,65.74)--(59.90,67.60) (35.35,101.91)--(34.90,102.54);
\node at (17.92,28.51) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.99pt}{7.38pt}{A}};
\node at (35.50,38.21) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.74pt}{7.36pt}{T}};
\node at (49.84,49.61) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.10pt}{7.36pt}{L}};
\node at (6.64,56.89) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.12pt}{7.74pt}{B}};
\node at (32.82,57.29) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.07pt}{7.13pt}{H}};
\node at (118.00,56.03) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.32pt}{7.03pt}{D}};
\node at (44.27,70.43) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.93pt}{7.01pt}{K}};
\node at (62.96,71.99) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.30pt}{7.74pt}{E}};
\node at (112.76,88.23) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.49pt}{7.51pt}{G}};
\node at (29.81,109.09) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.27pt}{7.03pt}{Z}};
\node at (90.15,56.95) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{25.28pt}{7.03pt}{horizon}};
\node[rotate=-27.5] at (85.22,76.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{31.32pt}{6.80pt}{aequator}};
\end{tikzpicture}}

Implicite continetur demonstratione \Name{Ptolemaei}, \textit{Almag.} II, 7 (ed. Halma, t. I, p. 97–98). Sit ABGD circulus meridianus; AEG aequator, cuius polus australis Z; BED horizon; ZHT et LKZ duo arcus circulorum declinationis; H punctum commune horizonti et parallelo qui transit per punctum solstitiale hiemale; K punctum commune horizonti et parallelo qui per datum eclipticae locum transit. Manifeste TEG est maximus arcus semidiurnus eo Terrae loco cui respondet horizon caelestis BED. Ptolemaeus invenit:
\LDisp{}{$\dfrac{\text{chorda } 2\,TH}{\text{chorda } 2\,ZH} = \dfrac{\text{chorda } 2\,TE}{\text{chorda } 2\,EL} \times \dfrac{\text{chorda } 2\,KL}{\text{chorda } 2\,KZ}$,}

\noindent id est
\LDisp{}{$\dfrac{\text{chorda } 2\text{\Gr{ε}}}{\text{chorda } (\text{180°} - 2\text{\Gr{ε}})} = \dfrac{\text{chorda } (2P - \text{180°})}{\text{chorda 2 differ. ascens.}} \times \dfrac{\text{chorda } 2\text{\Gr{δ}}}{\text{chorda } (\text{180°} - 2\text{\Gr{δ}})}$,}

\noindent et, sinibus pro chordis positis,
\LDisp{}{$\dfrac{\sin\text{\Gr{ε}}}{\cos\text{\Gr{ε}}} = \dfrac{\sin (P - \text{90°})}{\text{sin diff. ascens.}} \times \dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{δ}}}$,}

\noindent unde
\LDisp{}{$\text{sin differ. ascens.} = - \cos P\,\dfrac{\sin\text{\Gr{δ}} \cos\text{\Gr{ε}}}{\cos\text{\Gr{δ}} \sin\text{\Gr{ε}}}$.}

Al–Battānī autem in V capite docuerat $\sin\text{\Gr{α}} = R\,\dfrac{\sin\text{\Gr{δ}} \cos\text{\Gr{ε}}}{\cos\text{\Gr{δ}} \sin\text{\Gr{ε}}}$, qua re
\LDisp{}{$\sin m = - \dfrac{\cos P \sin\text{\Gr{α}}}{R}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (129.00,124.00);
\draw[line width=1.04pt] (62.90,69.60) circle[radius=53.37];  % the meridian ABGD
\draw[line width=1.02pt] (9.64,66.12) arc[start angle=96.89,end angle=83.27,radius=449.27];
\draw[line width=0.96pt] (19.60,38.38) arc[start angle=129.98,end angle=114.08,radius=384.97];
\draw[line width=1.00pt] (12.76,51.28) arc[start angle=-83.78,end angle=-67.22,radius=369.04];
\draw[line width=0.90pt] (90.21,23.74) arc[start angle=-21.76,end angle=33.45,radius=63.44];
\draw[line width=1.11pt,line cap=round] (88.61,28.24)--(87.26,29.95) (86.02,32.21)--(84.77,34.34) (83.23,36.70)--(81.70,39.28) (80.00,42.05)--(78.79,43.97) (77.20,46.48)--(75.59,49.05) (74.23,51.12)--(72.74,53.72) (71.46,55.65)--(70.00,57.73) (65.49,65.30)--(64.14,67.25);
\draw[line width=1.11pt,line cap=round] (59.45,74.74)--(58.57,76.09) (56.91,78.70)--(55.67,80.84) (54.20,83.21)--(52.99,85.13) (51.82,86.96)--(50.58,88.94) (49.59,90.57)--(48.47,92.31) (47.23,94.32)--(46.20,95.93) (45.22,97.58)--(44.25,99.14) (42.68,101.70)--(41.93,102.81);
\draw[line width=1.11pt,line cap=round] (40.92,104.51)--(39.92,106.13) (38.67,108.22)--(37.53,110.06) (36.44,111.79)--(35.51,113.34) (90.11,25.71)--(89.92,26.02) (62.05,70.65)--(61.22,71.99);
\node at (95.78,19.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{7.24pt}{K}};
\node at (13.33,36.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.84pt}{A}};
\node at (39.48,46.22) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.58pt}{9.15pt}{♈}};
\node at (5.31,50.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.05pt}{7.27pt}{Z}};
\node at (86.38,61.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.42pt}{7.26pt}{L}};
\node at (123.30,66.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{7.15pt}{D}};
\node at (4.05,66.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.79pt}{7.13pt}{B}};
\node at (62.94,77.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{7.51pt}{E}};
\node at (121.68,78.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.00pt}{7.61pt}{T}};
\node at (81.89,88.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.29pt}{7.14pt}{M}};
\node at (115.66,95.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.33pt}{7.39pt}{G}};
\end{tikzpicture}}

II. Altera formula directe e demonstratione \Name{Ptolemaei}, \textit{Almag.} II, 7 (ed. Halma, t. I, p. 92–94) deducitur. Sit ABGD circulus meridianus; BED horizon; AEG aequator caelestis; Z{♈}T ecliptica, cuius punctum {♈} initium Arietis; K polus borealis aequatoris; KM arcus circuli declinationis. Erunt {♈}E ascensio obliqua dati puncti L eclipticae, {♈}M ascensio recta eiusdem, EM differentia ascensionalis. Ptolemaeus demonstrat:
\LDisp{}{$\dfrac{\text{chorda } 2\,KD}{\text{chorda } 2\,DG} = \dfrac{\text{chorda } 2\,KL}{\text{chorda } 2\,LM} \times \dfrac{\text{chorda } 2\,ME}{\text{chorda } 2\,EG}$,}

\noindent hoc est
\LDisp{}{$\dfrac{\text{chorda } 2\text{\Gr{φ}}}{\text{chorda } (\text{180°} - 2\text{\Gr{φ}})} = \dfrac{\text{chorda } (\text{180°} - 2\text{\Gr{δ}})}{\text{chorda } 2\text{\Gr{δ}}} \times \dfrac{\text{chorda } 2m}{\text{chorda 180°}}$.}

\noindent Sinibus pro chordis positis, colligitur
\LDisp{}{$\dfrac{\sin\text{\Gr{φ}}}{\cos\text{\Gr{φ}}} = \dfrac{\cos\text{\Gr{δ}}}{\sin\text{\Gr{δ}}} \times \dfrac{\sin m}{R}$,}

\noindent unde formula \Name{al-Battānī}
\LDisp{(\Gr{β})}{$\sin m = R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$,}

\noindent \Nal{189}quam \Name{Ḥabash}, f. 104,r., tangentibus trigonometricis utens, brevius scribit
\LDisp{}{$\sin m = R\,\text{tg}\,\text{\Gr{φ}}\ \text{tg}\,\text{\Gr{δ}}$,}

\noindent ubi \Gr{φ} est latitudo geographica datae urbis.
\ComHead{Ad caput XIV}{A14}{}{Ad caput XIV.}
\ComPar{A14a}{a}{\Go{la-n29}{Pag. 29–30}.}{}

\textit{Latitudinem geographicam} \Gr{φ} dati loci terrestris ex altitudine meridiana Solis cognoscere.

Regulae tritissimae sunt; cum Sol ({⊙}) borealis est respectu aequatoris caelestis
\LDisp{(\Gr{α})}{$\text{\Gr{φ}} = \text{90°} - (\text{altit. merid. {⊙}} - \text{declinat. {⊙}})$;}

\noindent cum Sol in signis australibus zodiaci exstat
\LDisp{(\Gr{β})}{$\text{\Gr{φ}} = \text{90°} - (\text{altit. merid. {⊙}} + \text{declinat. {⊙}})$.}

\noindent Quas nos breviter scribimus
\LDisp{}{$\text{\Gr{φ}} = \text{complem. altit. merid.} \pm \text{declinat.}$}
\ComHead{Ad caput XV}{A15}{}{Ad caput XV.}
\ComPar{A15a}{a}{\Go{la-n30}{Pag. 30}.}{}

\textit{Altitudinem meridianam} Solis e latitudine geographica datae urbis et declinatione Solis cognoscere.

Formulas notissimas \Name{al–Battānī} duplici modo praebet; cum Sol in signis zodiaci borealibus sit
\LDisp{(\Gr{α})}{$\text{altit. merid.} = \text{90°} - (\text{latit.} - \text{declinat.})$}
\LDisp{(\Gr{α}′)}{$\text{altit. merid.} = \text{complem. latit.} + \text{declinat.}$;}

\noindent cum Sol in signis australibus existat
\LDisp{(\Gr{β})}{$\text{altit. merid.} = \text{90°} - (\text{latit.} + \text{declinat.})$}
\LDisp{(\Gr{β}′)}{$\text{altit. merid.} = \text{complem. latit.} - \text{declinat.}$}
\ComHead{Ad caput XVI}{A16}{}{Ad caput XVI.}
\ComPar{A16a}{a}{\Go{la-n30}{Pag. 30}.}{}

\textit{Horas} dato temporis momento \textit{ab ortu Solis elapsas} cognoscere ex altitudine Solis.

Problema reducitur ad cognoscendum angulum horarium \textit{t} (scilicet angulum meridiano et circulo declinationis per Solem transeunte interceptum); qui additur arcui semidiurno si tempus datum post meridiem est, aut subtrahitur si tempus est ante meridiem. Summa aut residuum erunt arcus revolutus sphaerae, cuius gradus facile in horas aequinoctiales aut temporales convertentur.

Sit \textit{P} arcus semidiurnus, \textit{h} altitudo Solis tempore dato, formula \Name{al–Battānī} est
\LDisp{(\Gr{α})}{$\text{sin vers}\,t = \text{sin vers}\,P - \dfrac{\sin h\ \text{sin vers}\,P}{\text{sin altit. merid.}}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (147.00,94.00);
\draw[line width=0.93pt] (14.31,79.27) -- (135.80,81.75);  % the horizon AB
\draw[line width=0.96pt] (21.84,50.92) -- (75.84,80.53);  % the equator EC
\draw[line width=0.88pt] (32.99,36.40) -- (109.79,81.22);  % the parallel FG
\draw[line width=1.11pt] (14.31,79.28) arc[start angle=180.90,end angle=361.44,radius=60.76];
\draw[line width=1.11pt,line cap=round] (33.06,41.04)--(32.92,42.18) (32.87,45.20)--(32.87,46.44) (32.74,49.30)--(32.57,51.41) (32.47,59.40)--(32.26,61.63) (32.15,64.38)--(32.16,66.82) (31.96,69.31)--(31.98,71.51) (31.89,73.57)--(31.81,75.31) (33.13,37.85)--(33.10,38.53);
\draw[line width=1.11pt,line cap=round] (32.55,54.34)--(32.50,55.79) (31.71,78.22)--(31.71,78.44) (52.54,54.12)--(52.53,55.84) (52.45,58.96)--(52.40,60.45) (52.29,63.13)--(52.26,64.62) (52.04,71.73)--(51.96,72.64) (51.81,75.22)--(51.80,76.34) (52.77,49.08)--(52.69,51.49);
\draw[line width=1.11pt,line cap=round] (52.09,68.70)--(52.08,69.14) (51.76,78.22)--(51.74,78.86) (103.64,30.02)--(102.69,31.48) (101.78,33.31)--(100.44,35.64) (99.34,37.72)--(97.94,40.09) (96.61,42.60)--(95.55,44.34) (94.16,46.73)--(93.31,48.45) (91.78,51.16)--(90.66,52.79);
\draw[line width=1.11pt,line cap=round] (89.41,55.15)--(88.61,56.43) (87.13,59.16)--(86.29,60.77) (84.65,63.52)--(83.99,64.68) (80.65,70.56)--(79.59,72.30) (78.23,74.75)--(77.79,75.59) (76.17,78.44)--(75.86,78.95) (82.79,66.79)--(81.87,68.41);
\node at (117.91,22.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{22.51pt}{8.32pt}{Polus}};
\node at (28.54,34.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.49pt}{F}};
\node at (53.25,41.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.29pt}{7.26pt}{H}};
\node at (15.67,49.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.51pt}{E}};
\node at (80.33,56.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.88pt}{7.61pt}{X}};
\node at (6.51,78.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.07pt}{7.72pt}{A}};
\node at (141.19,81.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{7.36pt}{B}};
\node at (30.63,85.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{7.38pt}{L}};
\node at (50.51,85.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.51pt}{7.36pt}{K}};
\node at (73.01,85.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.39pt}{C}};
\node at (108.56,87.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.33pt}{7.28pt}{G}};
\end{tikzpicture}}

\Nal{190}Manifeste haec formula deducta est per proiectionem orthographicam sphaerae. In planum circuli meridiani AFPB proiiciantur orthographice horizon ACB, aequator caelestis EC, parallelus FG descriptus a Sole qui in H pervenisse putetur; perpendicularis FL erit sinus altitudinis meridianae, HK sinus altitudinis tempore dato. In triangulo FLG, quoniam HK parallela est lateri FL, habetur proportio
\LDisp{}{$FG : HG = FL : HK$}
\LDisp{}{$FG : HG = \text{sin alt. merid.} : \sin h$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (152.00,166.00);
\draw[line width=1.26pt] (73.00,85.08) circle[radius=65.78];  % the equator
\draw[line width=1.24pt] (73.05,85.05) circle[radius=35.92];  % the parallel of the Sun
\draw[line width=1.11pt] (73.40,19.30) -- (73.09,150.86);  % the meridian fQ
\draw[line width=0.78pt] (73.35,85.48) -- (34.81,31.52);  % the radius Xh'
\draw[line width=0.96pt] (73.35,85.48) -- (11.15,107.50);  % the radius Xg'
\draw[line width=0.76pt] (69.21,79.69) arc[start angle=-125.53,end angle=-90.00,radius=7.12];
\draw[line width=1.12pt,line cap=round] (40.32,31.80)--(42.28,31.87) (44.88,31.86)--(46.73,31.81) (49.34,31.85)--(52.62,31.89) (54.57,31.94)--(57.37,31.94) (58.91,31.98)--(61.01,31.88) (63.17,31.99)--(65.61,32.00) (67.55,31.98)--(69.39,31.96) (36.45,31.80)--(37.91,31.80);
\draw[line width=1.12pt,line cap=round] (71.13,32.01)--(72.11,32.01) (57.22,55.83)--(59.31,55.82) (61.22,55.84)--(63.54,55.83) (65.10,55.77)--(66.82,55.80) (69.30,55.76)--(71.14,55.81) (53.85,55.85)--(54.95,55.84) (45.16,97.61)--(47.60,97.66) (49.97,97.72)--(52.42,97.68);
\draw[line width=1.12pt,line cap=round] (54.79,97.71)--(57.72,97.76) (59.76,97.77)--(62.57,97.83) (64.51,97.79)--(67.08,97.78) (68.83,97.91)--(71.16,97.82) (41.25,97.60)--(43.67,97.63) (18.12,107.99)--(20.68,107.95) (22.95,107.96)--(25.87,107.96) (28.47,108.01)--(31.64,108.07);
\draw[line width=1.12pt,line cap=round] (34.01,108.07)--(36.45,108.08) (39.24,108.12)--(41.20,108.19) (48.80,108.20)--(51.13,108.33) (53.11,108.29)--(56.40,108.44) (58.93,108.35)--(61.73,108.34) (63.81,108.26)--(66.61,108.26) (68.37,108.24)--(69.74,108.33) (12.81,107.92)--(15.35,107.94);
\draw[line width=1.12pt,line cap=round] (43.53,108.16)--(44.21,108.17) (71.61,108.38)--(71.93,108.39);
\node at (74.40,11.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.31pt}{7.11pt}{f}};
\node at (30.57,27.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.44pt}{7.63pt}{h′}};
\node at (78.28,29.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.14pt}{7.63pt}{h}};
\node at (77.17,43.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.51pt}{8.09pt}{F}};
\node at (44.02,55.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.50pt}{7.85pt}{H′}};
\node at (77.57,56.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.85pt}{7.38pt}{H}};
\node at (69.60,74.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.80pt}{6.67pt}{t}};
\node at (77.40,85.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.71pt}{7.73pt}{X}};
\node at (91.53,85.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.80pt}{8.43pt}{(C)}};
\node at (32.50,94.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.76pt}{7.75pt}{G′}};
\node at (77.71,97.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.20pt}{7.86pt}{G}};
\node at (6.18,108.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{5.60pt}{g′}};
\node at (76.71,108.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.76pt}{4.66pt}{g}};
\node at (72.12,158.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.86pt}{6.44pt}{Q}};
\node[rotate=89.93] at (78.05,135.65) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{27.01pt}{6.70pt}{merid}};
\node[rotate=55.82,anchor=base] at (109.56,109.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.35pt}{4.87pt}{p}};
\node[rotate=63.47,anchor=base] at (112.54,104.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.38pt}{4.63pt}{a}};
\node[rotate=70.46,anchor=base] at (114.65,99.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.43pt}{4.52pt}{r}};
\node[rotate=77.45,anchor=base] at (116.13,94.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.38pt}{4.63pt}{a}};
\node[rotate=83.6,anchor=base] at (116.91,89.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.25pt}{7.24pt}{l}};
\node[rotate=88.23,anchor=base] at (117.17,86.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.25pt}{7.24pt}{l}};
\node[rotate=93.92,anchor=base] at (117.08,82.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.72pt}{4.60pt}{e}};
\node[rotate=99.6,anchor=base] at (116.57,77.69) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.25pt}{7.24pt}{l}};
\node[rotate=105.9,anchor=base] at (115.50,72.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.59pt}{4.60pt}{u}};
\node[rotate=112.85,anchor=base] at (113.72,67.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.16pt}{4.60pt}{s}};
\node[rotate=73.95,anchor=base] at (144.58,105.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.28pt}{5.30pt}{a}};
\node[rotate=77.97,anchor=base] at (145.85,100.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.63pt}{5.26pt}{e}};
\node[rotate=82.12,anchor=base] at (146.78,95.29) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.59pt}{5.43pt}{q}};
\node[rotate=86.62,anchor=base] at (147.36,89.47) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.48pt}{5.26pt}{u}};
\node[rotate=90.99,anchor=base] at (147.48,83.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.28pt}{5.30pt}{a}};
\node[rotate=94.59,anchor=base] at (147.25,79.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.59pt}{6.79pt}{t}};
\node[rotate=98.05,anchor=base] at (146.75,74.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.96pt}{5.26pt}{o}};
\node[rotate=101.83,anchor=base] at (145.91,69.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.34pt}{5.17pt}{r}};
\end{tikzpicture}}

Nunc ut quid sint FG, HG, sciamus, imaginemur proiectionem orthographicam figurae, circulo horizontis omisso, in planum circuli aequinoctialis; erit FXQ meridianus, angulus \textit{f} X \textit{h′} = \textit{t}, angulus \textit{f} X \textit{g′} = P, \textit{h} X = cos \textit{t}, X \textit{g} = cos \textit{P}. E similitudine triangulorum \textit{h′ h} X, H′ H X, colligitur
\LDisp{}{$FH : f\,h = H'X : h'\,X$,}
\LDisp{id est}{$FH : f\,h = FX : R$;}
\LDisp{sed}{$f\,h = f\,X - h\,X = R - \cos t = \text{sin vers}\,t$, ergo}
\LDisp{}{$FH = \text{sin vers}\,t\,\dfrac{FX}{R}$.}

\noindent Similiter proportio deducitur
\LDisp{}{$FG : f\,g = G'X : g'X$}
\LDisp{vel}{$FG : f\,g = FX : R$;}

\noindent sed, quoniam in figura $P > \text{90°}$, est
\LDisp{}{$f\,g = f\,X + X\,g = R + \cos P = \text{sin vers}\,P$,}
\LDisp{ergo}{$FG = \text{sin vers}\,P\,\dfrac{FX}{R}$.}
\LDisp{Demum}{$HG = FG - FH = \dfrac{FX}{R}\,(\text{sin vers}\,P - \text{sin vers}\,t)$.}

\noindent Prima proportio inventa fit igitur
\LDisp{}{$\dfrac{FX}{R}\,\text{sin vers}\,P : \dfrac{FX}{R}\,(\text{sin vers}\,P - \text{sin vers}\,t) = \text{sin alt. merid.} : \sin h$,}
\LDisp{unde}{$\text{sin vers}\,P - \text{sin vers}\,t = \dfrac{\sin h\ \text{sin vers}\,P}{\text{sin altit. merid.}}$,}

\noindent et tandem formula \Name{al–Battānī}:
\LDisp{(\Gr{α})}{$\text{sin vers}\,t = \text{sin vers}\,P - \dfrac{\sin h\ \text{sin vers}\,P}{\text{sin alt. merid.}}$.}

\noindent Eadem apud \Name{Ḥabash}, f. 99,v., legitur (qui sin vers \textit{P} appellat \textit{ǵayb an–nahār} « sinum diei »), \Name{Aboul Hhassan}, cap. XLI, p. 261, et \Name{Oloug Beg}, p. 95 textus, 122 vers.

Algebrice haud difficile est hanc formulam ulterius evolvere. Ob regulam IX capitis
\LDisp{}{$\text{sin vers}\,P = R - \cos P = R + R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$;}

\noindent e XV capite colligitur
\LDisp{}{$\text{sin alt. merid.} = \sin (\text{complem.}\ \text{\Gr{φ}} \pm \text{\Gr{δ}}) = \dfrac{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}} \pm \sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{R}$,}
\LDisp{}{$\text{sin alt. merid.} = \cos (\text{\Gr{φ}} \mp \text{\Gr{δ}})$;}

\noindent qua re formula (\Gr{α}) scribi potest
\LDisp{}{$\text{sin vers}\,t = \biggl(R + R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}\biggr) - \dfrac{\sin h\,\biggl(R + R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}\biggr)}{\cos (\text{\Gr{φ}} \mp \text{\Gr{δ}})}$}
\LDisp{}{$= \dfrac{R\,(\cos\text{\Gr{φ}} \cos\text{\Gr{δ}} + \sin\text{\Gr{φ}} \sin\text{\Gr{δ}})}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}} - \dfrac{R \sin h\,(\cos\text{\Gr{φ}} \cos\text{\Gr{δ}} + \sin\text{\Gr{φ}} \sin\text{\Gr{δ}})}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}} \cos (\text{\Gr{φ}} \mp \text{\Gr{δ}})}$.}
\LDisp{Sed (ut e III capite patet)}{$\cos\text{\Gr{φ}} \cos\text{\Gr{δ}} + \sin\text{\Gr{φ}} \sin\text{\Gr{δ}} = R \cos (\text{\Gr{φ}} - \text{\Gr{δ}})$,\qquad ergo}
\LDisp{}{$\text{sin vers}\,t = R^2\,\dfrac{\cos (\text{\Gr{φ}} - \text{\Gr{δ}})}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}} - R^2\,\dfrac{\sin h \cos (\text{\Gr{φ}} - \text{\Gr{δ}})}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}} \cos (\text{\Gr{φ}} \mp \text{\Gr{δ}})}$,}

\noindent \Nal{191}et tandem
\LDisp{(I)}{$\text{sin vers}\,t = R^2\,\dfrac{\cos (\text{\Gr{φ}} - \text{\Gr{δ}}) - \sin h}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$,}

\noindent quam formulam ($R^2$ omisso, quoniam lineas trigonometricas nos ad $R = 1$ referimus) \Name{Delambre}, p. 20, perperam Albatenio ipsi tribuit. Et quoniam nos angulum horarium \textit{t} directe
\LDisp{a nota relatione}{$\sin h = \sin\text{\Gr{φ}} \sin\text{\Gr{δ}} + \cos\text{\Gr{φ}} \cos\text{\Gr{δ}} \cos t$\qquad derivamus, scilicet}
\LDisp{}{$\cos t = \dfrac{\sin h - \sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$,}

\noindent ubi duae multiplicationes sunt faciendae pro unica ($R^2$ omisso) quae in (I) reperitur, ipse \Name{Delambre}, p. 164, formulam (I) postea adducit quasi primum antiquissimum exemplum \textit{prosthapheresis,} seu processus quo mathematici nostri, ante logarithmos repertos, additiones et subductiones pro multiplicationibus et divisionibus ponere studebant. Idemque repetunt \Name{Hankel}, p. 281, et \Name{Cantor}, I, p. 633 (= 694 alterius edit.); sed minime recte, nam al-Battānī nunquam formulam (\Gr{α}), per proiectionem ortographicam obtentam, in (I) convertit, sicut optime \Name{von Braunmühl}, I, 53, adn. 2, sensit.

Formula (I), scripta
\LDisp{}{$\text{sin vers}\,t = R^2\,\dfrac{\text{sin altit. merid.} - \sin h}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$,}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (118.00,72.00);
\draw[line width=0.97pt] (7.83,62.24) -- (105.38,62.64);  % the horizon
\draw[line width=1.07pt] (22.64,27.44) -- (23.00,62.30);  % FL
\draw[line width=1.06pt] (41.52,38.70) -- (41.49,62.38);  % HK
\draw[line width=1.07pt] (22.64,27.44) -- (81.97,62.54);  % the parallel FG
\draw[line width=0.99pt] (56.52,62.44) -- (82.22,20.93);  % the axis from C to the pole
\draw[line width=1.17pt] (7.84,62.24) arc[start angle=180.24,end angle=360.23,radius=48.77];
\draw[line width=1.08pt,line cap=round] (27.18,39.01)--(29.03,38.96) (31.63,38.98)--(33.00,38.94) (34.98,39.01)--(36.83,38.96) (24.09,38.98)--(24.89,38.98) (38.91,38.98)--(40.25,38.98);
\draw[line width=0.79pt,line cap=round,line join=round] (95.11,28.55) -- (95.38,28.60) -- (95.66,28.65) -- (95.93,28.71) -- (96.19,28.78) -- (96.44,28.85) -- (96.67,28.94) -- (96.90,29.05) -- (97.11,29.16) -- (97.29,29.30) -- (97.46,29.45) -- (97.61,29.61) -- (97.75,29.79) -- (97.89,29.96) -- (98.03,30.14) -- (98.17,30.32) -- (98.30,30.49) -- (98.44,30.67) -- (98.57,30.85) -- (98.71,31.03) -- (98.84,31.21) -- (98.97,31.39) -- (99.10,31.57) -- (99.23,31.75) -- (99.37,31.93) -- (99.49,32.11) -- (99.62,32.29) -- (99.75,32.48) -- (99.88,32.66) -- (100.00,32.85) -- (100.13,33.03) -- (100.25,33.22) -- (100.38,33.40) -- (100.50,33.59) -- (100.62,33.77) -- (100.75,33.96) -- (100.87,34.15) -- (100.99,34.34) -- (101.10,34.53) -- (101.22,34.72) -- (101.34,34.91) -- (101.46,35.10) -- (101.57,35.29) -- (101.69,35.48) -- (101.80,35.67) -- (101.92,35.86) -- (102.03,36.06) -- (102.14,36.25) -- (102.25,36.44) -- (102.36,36.64) -- (102.48,36.83) -- (102.62,37.00) -- (102.78,37.17) -- (102.97,37.33) -- (103.17,37.48) -- (103.38,37.61) -- (103.61,37.75) -- (103.85,37.88) -- (104.10,38.00) -- (104.36,38.13) -- (104.62,38.25) -- (104.57,38.53) -- (104.51,38.81) -- (104.46,39.09) -- (104.42,39.36) -- (104.39,39.63) -- (104.38,39.88) -- (104.38,40.13) -- (104.40,40.37) -- (104.43,40.60) -- (104.49,40.82) -- (104.57,41.03) -- (104.66,41.23) -- (104.75,41.43) -- (104.84,41.64) -- (104.93,41.85) -- (105.02,42.05) -- (105.10,42.26) -- (105.19,42.46) -- (105.27,42.67) -- (105.36,42.88) -- (105.44,43.08) -- (105.52,43.29) -- (105.60,43.50) -- (105.68,43.71) -- (105.76,43.92) -- (105.84,44.13) -- (105.92,44.34) -- (105.99,44.55) -- (106.07,44.76) -- (106.14,44.97) -- (106.22,45.18) -- (106.29,45.39) -- (106.36,45.60) -- (106.43,45.81) -- (106.50,46.02) -- (106.57,46.24) -- (106.64,46.45) -- (106.71,46.66) -- (106.78,46.88) -- (106.84,47.09) -- (106.91,47.30) -- (106.97,47.52) -- (107.03,47.73) -- (107.10,47.95) -- (107.16,48.16) -- (107.22,48.38) -- (107.28,48.59) -- (107.33,48.81) -- (107.39,49.02) -- (107.44,49.24) -- (107.46,49.47) -- (107.45,49.70) -- (107.42,49.94) -- (107.37,50.18) -- (107.30,50.42) -- (107.22,50.67) -- (107.12,50.92) -- (107.00,51.17) -- (106.88,51.42) -- (106.76,51.67);  % the brace φ along the arc
\node at (92.73,15.07) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{22.63pt}{8.43pt}{Polus}};
\node at (19.88,22.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.85pt}{F}};
\node at (18.27,40.35) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.03pt}{Z}};
\node at (46.86,35.09) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.18pt}{7.61pt}{H}};
\node at (61.50,44.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.30pt}{7.67pt}{X}};
\node at (108.94,37.79) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{5.37pt}{φ}};
\node at (22.21,67.79) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.77pt}{7.73pt}{L}};
\node at (40.20,68.03) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{7.48pt}{K}};
\node at (54.68,67.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.51pt}{C}};
\node at (80.67,68.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.16pt}{G}};
\end{tikzpicture}}

\noindent est apud \Name{Oloug Beg}, p. 96 textus, 124 vers.; qui eam tamen non algebrice ab (\Gr{α}), sed directe a proiectione orthographica procul dubio deduxit. In figura prima huius adnotationis perpendicularis HZ ducatur; unde ZL = HK = sin \textit{h}, et FZ = sin altit. merid. − sin \textit{h}. Angulus XCG est altitudo poli supra horizontem, scilicet \Gr{φ}; ergo ang. FHZ = ang. XGC = 90° − \Gr{φ}. Manifeste quoque CX = sin \Gr{δ}, FX = cos \Gr{δ}. Quoniam latera cuiuscumque trianguli inter se sicut sinus angulorum oppositorum sunt\PrNote{1}{191}{Propositionem \Name{Ulugh Beg} haud ignorabat; cfr. pag. 181, adn. 1. },
\LDisp{}{$FZ : FH$ $= \text{sin ang.}\ H : \text{sin ang.}\ Z$}
\LDisp{}{$= \cos\text{\Gr{φ}} : \sin \text{90°} = \cos\text{\Gr{φ}} : R$;}

\noindent ergo $FZ = FH\,\dfrac{\cos\text{\Gr{φ}}}{R}$. Vidimus supra $FH = \text{sin vers}\,t\,\dfrac{FX}{R} = \text{sin vers}\,t\,\dfrac{\cos\text{\Gr{δ}}}{R}$; itaque
\LDisp{}{$FZ = \dfrac{\text{sin vers}\,t \cos\text{\Gr{δ}}}{R} \times \dfrac{\cos\text{\Gr{φ}}}{R} = \dfrac{1}{R^2}\,\text{sin vers}\,t \cos\text{\Gr{δ}} \cos\text{\Gr{φ}}$.}

\noindent Sed $FZ = \text{sin altit. merid.} - \sin h$; ergo
\LDisp{}{$\text{sin altit. merid.} - \sin h = \dfrac{1}{R^2}\,\text{sin vers}\,t \cos\text{\Gr{δ}} \cos\text{\Gr{φ}}$,}

\noindent unde
\LDisp{}{$\text{sin vers}\,t = R^2\,\dfrac{\text{sin altit. merid.} - \sin h}{\cos\text{\Gr{δ}} \cos\text{\Gr{φ}}}$,}

\noindent ut erat demonstrandum.
\ComHead{Ad caput XVII}{A17}{\Nal{192}}{Ad caput XVII.}
\ComPar{A17a}{a}{\Go{la-n31}{Pag. 31}.}{}

\textit{Altitudinem Solis} ex horis diei elapsis ab eius ortu cognoscere.

Problema est praecedenti contrarium; \Name{al–Battānī} igitur, praecedentis capitis formulam invertens, docet
\LDisp{(\Gr{α})}{$\sin h = \dfrac{(\text{sin vers}\,P - \text{sin vers}\,t)\ \text{sin altit. merid.}}{\text{sin vers}\,P}$,}

\noindent ut quoque apud \Name{Ḥabash}, f. 100,r., et \Name{Aboul Hhassan}, cap. XLIV, p. 266, legimus.
\ComHead{Ad caput XVIII}{A18}{}{Ad caput XVIII.}
\ComPar{A18a}{a}{\Go{la-n31}{Pag. 31, l. 30–32}.}{}

[« \textit{Stellae autem ab alterutra parte} » etc. — Tota periodus perobscura. Declinatio vario modo maior vel minor est quam latitudo in diversis Caeli plagis, nec intelligitur quo modo utile sit ducere summam aut differentiam duarum quantitatum, quae, ut auctor ipse statim infra dicit, in duobus diversis circulis computantur. Aut est glossa valde imperiti lectoris, aut fragmentum loci amplioris quem restituere nunc impossibile est. Fortasse hoc loco arcus definiebatur quem in sequentibus \Gr{β}′ appellabimus; sed mera est coniectura. — \textsc{Schiaparelli}.]
\ComPar{A18b}{b}{\Go{la-n31}{Pag. 31-32}.}{}

\textit{Declinationem} \Gr{δ} sideris calculare, cuius notae sint longitudo L et latitudo \Gr{β}.

Sit \Gr{β}′ latitudo puncti aequatoris caelestis quod eandem longitudinem ac sidus habet\PrNote{1}{192}{Quantitatem \Gr{β}′ al-Battānī appellat « declinationem », scilicet declinationem secundam, ut in versione p. 32, adn. 1, iam dixi.}; regula \Name{al–Battānī} est
\LDisp{(\Gr{α})}{$\sin\text{\Gr{δ}} = \dfrac{\sin (\text{\Gr{β}} \pm \text{\Gr{β}}') \cos\text{\Gr{ε}}}{\cos\text{\Gr{β}}'}$,}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (106.00,100.00);
\draw[line width=1.16pt] (11.72,53.31) arc[start angle=-135.08,end angle=-58.53,radius=67.15];
\draw[line width=1.20pt] (84.34,18.91) arc[start angle=-94.23,end angle=-162.21,radius=65.82];
\draw[line width=1.11pt] (84.33,18.91) arc[start angle=-34.10,end angle=24.91,radius=63.94];
\draw[line width=1.19pt,line cap=round] (14.46,55.65)--(16.33,57.19) (17.68,58.31)--(19.87,59.91) (21.64,61.19)--(23.83,62.79) (29.50,66.37)--(32.01,67.69) (33.90,68.68)--(36.52,70.11) (38.18,70.83)--(40.66,71.95) (42.79,72.83)--(45.63,74.08) (47.91,74.92)--(50.47,75.81);
\draw[line width=1.19pt,line cap=round] (52.05,76.29)--(54.16,76.95) (56.12,77.70)--(58.51,78.20) (60.47,78.76)--(63.45,79.45) (65.31,79.78)--(68.10,80.32) (70.03,80.57)--(73.71,81.04) (75.66,81.26)--(78.12,81.45) (81.20,81.58)--(83.41,81.62) (90.84,81.71)--(92.69,81.60);
\draw[line width=1.19pt,line cap=round] (95.66,81.31)--(96.58,81.20) (88.44,81.71)--(85.61,81.73) (28.59,65.72)--(27.37,64.97) (25.69,63.91)--(25.14,63.56);
\node at (85.25,12.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.07pt}{7.60pt}{A}};
\node at (43.14,27.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.46pt}{7.63pt}{C}};
\node at (99.98,43.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.08pt}{7.36pt}{B}};
\node at (4.40,52.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{5.69pt}{α}};
\node at (22.90,71.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.80pt}{7.41pt}{β}};
\node at (86.28,88.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.56pt}{4.94pt}{γ}};
\end{tikzpicture}}

\noindent quam posterius quoque praebent \Name{Aboul Hhassan}, cap. XXV, p. 189, et, simul cum aliis formulis, \Name{Ibn Yūnus}, cap. XXXIX (apud \Name{Delambre}, p. 141), atque \Name{Oloug Beg}, p. 64 textus, 90 vers.

[Probabiliter haec propositio deducta est auxilio \textit{theorematis} \textit{Menelai}\PrNote{2}{192}{\Name{Menelai} \textit{Sphaerica} III, 2; appellatur etiam \textit{regula sex quantitatum.} Eius figuram Arabes \Name{ash-shakl al-qaṭṭā‘} dixerunt, quod Latini aevi medii \textit{figuram sectorem} verterunt, aut, Arabico nomine servato, \textit{figuram alkata}; Germani hodierni \textit{Transversalenfigur,} et propositionem \textit{Transversalensatz.} }, quo semper Ptolemaeus utitur ad triangula sphaerica solvenda, et quod hoc modo enuntiari potest: Sit ABC triangulum sphaericum, cuius latera sint arcus circulorum maximorum; circulus maximus \Gr{αβγ} secet tria latera trianguli quanto oportet protracta; inter sex fragmenta quae cogitari possunt inter verticem quemque trianguli et arcum secantem \Gr{αβγ}, exstat relatio quae, pro chordis \Nal{193}duplorum arcuum Menelai sinus ponendo et notationem algebricam hodiernam adhibendo, hoc modo exprimitur
\LDisp{}{$\sin A\text{\Gr{β}} \mathbin{.} \sin C\text{\Gr{α}} \mathbin{.} \sin B\text{\Gr{γ}} = \sin C\text{\Gr{β}} \mathbin{.} \sin A\text{\Gr{γ}} \mathbin{.} \sin B\text{\Gr{α}}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (120.00,104.00);
\draw[line width=1.01pt] (6.81,70.65) -- (109.94,68.68);  % the equator
\draw[line width=1.10pt] (12.67,93.37) -- (104.27,45.93);  % the ecliptic
\draw[line width=1.41pt] (12.67,93.37) arc[start angle=152.38,end angle=359.14,radius=51.58];
\draw[line width=1.35pt] (33.29,24.39) arc[start angle=-97.24,end angle=-27.45,radius=55.21];
\draw[line width=1.36pt] (56.26,17.93) arc[start angle=-45.54,end angle=-0.37,radius=72.63];
\draw[line width=1.19pt,line cap=round] (35.53,25.35)--(36.66,27.47) (37.46,29.19)--(38.64,31.46) (39.47,33.24)--(41.09,35.85) (41.90,37.71)--(43.08,39.98) (43.97,41.77)--(45.34,44.09) (46.23,46.00)--(47.19,47.91) (47.88,49.32)--(49.00,51.27) (49.81,53.01)--(51.31,55.56);
\draw[line width=1.19pt,line cap=round] (52.15,57.32)--(53.05,58.91) (53.86,60.80)--(54.80,62.30) (55.70,64.23)--(56.23,65.27) (57.13,21.32)--(57.21,23.17) (57.40,29.39)--(57.49,32.20) (57.53,34.10)--(57.59,36.80) (57.50,38.64)--(57.66,41.01) (57.75,42.99)--(57.77,45.79);
\draw[line width=1.19pt,line cap=round] (57.89,47.96)--(57.84,50.05) (58.01,51.44)--(57.96,53.53) (58.02,54.92)--(58.28,57.18) (58.23,59.14)--(58.44,61.49) (58.46,63.45)--(58.52,65.54) (89.79,55.19)--(90.33,55.45) (91.08,57.47)--(91.48,58.84) (92.30,60.81)--(92.88,62.36);
\draw[line width=1.19pt,line cap=round] (93.50,64.59)--(93.74,65.52);
\node at (58.54,11.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.38pt}{7.73pt}{P}};
\node at (27.32,18.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.11pt}{6.70pt}{Q}};
\node at (70.42,26.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.46pt}{7.39pt}{S}};
\node at (91.58,45.93) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.85pt}{T}};
\node at (110.76,45.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.98pt}{8.09pt}{X}};
\node at (59.22,75.21) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{7.49pt}{O}};
\node at (76.48,74.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.02pt}{7.13pt}{V}};
\node at (93.60,74.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{7.74pt}{Z}};
\node at (112.29,73.73) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.32pt}{8.56pt}{Y}};
\node at (30.12,63.95) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{39.02pt}{4.94pt}{aequator}};
\node[rotate=27.38] at (35.72,88.75) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{38.10pt}{7.58pt}{ecliptica}};
\end{tikzpicture}}

Nunc sit S data stella, P polus aequatoris, Q polus eclipticae; latera protracta trianguli QPS secentur aequatore OY; erit
\LDisp{}{$\sin QZ \mathbin{.} \sin SV \mathbin{.} \sin PY = \sin SZ \mathbin{.} \sin QY \mathbin{.} \sin PV$.}
\LDisp{Sed}{$QZ = QT + TZ = \text{90°} + \text{\Gr{β}}'$\qquad $QY = QX + XY = \text{90°} + \text{\Gr{ε}}$}

\noindent $SV = \text{\Gr{δ}}$\EndVal{$SZ = ST + TZ = \text{\Gr{β}} + \text{\Gr{β}}'$} $PY = \text{90°}$\EndVal{$PV = \text{90°}$}

Ergo aequatio antea reperta fit
\LDisp{}{$\cos\text{\Gr{β}}' \sin\text{\Gr{δ}} \times R = \sin (\text{\Gr{β}} + \text{\Gr{β}}') \cos\text{\Gr{ε}} \times R$,}

\noindent unde regula \Name{al-Battānī}. — \textsc{Schiaparelli}.]

Sed \Name{al–Battānī} quo modo \Gr{β}′ supputetur nunquam docet; quod recte mirum est nisi lacuna in archetypo codicis Escurialensis et versionis Platonis supponatur; cfr. adn. \textbf{\textit{a}} ad hoc ipsum caput (p. 192). Quantitas \Gr{β}′ apud \Name{Ibn Yūnus}, cap. XXXIX (\Name{Delambre}, p. 141), \Name{Aboul Hhassan}, cap. XXIV, p. 181, \Name{Oloug Beg}, p. 63–64 textus, 88 vers., duplici
\LDisp{modo invenitur:}{$\sin\text{\Gr{β}}' = \dfrac{\sin\text{\Gr{δ}}'}{\sin d'}$,\qquad $\cos\text{\Gr{β}}' = \dfrac{\cos\text{\Gr{ε}}}{\cos d'}$,}

\noindent ubi \Gr{δ}′ est declinatio puncti \textit{T} eclipticae (quod est longitudo stellae), \textit{d′} declinatio puncti eclipticae cuius longitudo aequalis sit arcui eclipticae inter punctum \textit{T} et proximum punctum solstitiale. — Sed \Gr{β}′ potest quoque e tabulis deduci. Longitudo \textit{L} = \textit{OT} tanquam ascensio recta consideretur; 90° gradibus augeatur, quoniam auctor ascensiones rectas ab initio Capricorni, non Arietis, numerat, et summa quaeratur in columna graduum ascensionum in tabula ascensionum rectarum (f. 179,v., et seqq.); numerus ei respondens in columna graduum eclipticae erit, nonaginta gradibus demptis, arcus \textit{OZ} aequatoris, quem nos nunc veluti arcum eclipticae considerabimus. In tabula declinationis Solis (f. 177,v., et seq.) sumamus declinationem respondentem ficto arcui eclipticae \textit{OZ}; ficta declinatio reperta erit manifeste arcus \textit{TZ,} scilicet \Gr{β}′.

In triangulo sphaerico \textit{OTZ}, rectangulo in \textit{T}, manifeste (quoniam ang. \textit{XOY} = \textit{TOZ} = \Gr{ε}) est $\text{sin ang.}\ Z = \dfrac{\cos\text{\Gr{ε}}}{\cos\text{\Gr{β}}'}$; formula Albateniana potest igitur scribi
\LDisp{}{$\sin\text{\Gr{δ}} = \sin (\text{\Gr{β}} + \text{\Gr{β}}') \sin Z$.}

\noindent Hoc in mente habuisse mihi videtur \Name{Delambre}, p. 289 et 290, cum ait \Name{Regiomontanum} in \textit{Tabulis Directionum} (anni 1475) ab idea \Name{al–Battānī} profectum esse in construenda tabula qua, pro omnibus longitudinibus caelestibus, \textit{radix ascensionum} (id est arcus \textit{OZ}), \textit{arcus} (id est \Gr{β}′ seu declinatio secunda), sin \textit{Z} et cotg \textit{Z} praebentur. Ita facile poterant coordinatae eclipticae (longitudo et latitudo) in aequatoriales (declinationem et ascensionem rectam) converti, formulis utendo
\LDisp{}{$\sin\text{\Gr{δ}} = \sin (\text{\Gr{β}} + \text{\Gr{β}}') \sin Z$}
\LDisp{}{$\sin (OZ - \text{asc. recta}) = \text{tg}\,\text{\Gr{δ}}\ \text{cotg}\,C$.}

Nec obliviscendum est Arabes declinatione secunda pluries uti, immo talis declinationis tabulas pro singulis eclipticae gradibus construxisse.
\ComPar{A18c}{c}{\Go{la-n32}{Pag. 32, l. 13–17}.}{}

\textit{Gradum eclipticae qui cum stella culminat} e stellae latitudine \Gr{β}, longitudine \textit{L}, declinatione \Gr{δ} notis deducere.

\Nal{194}Auctor id supputat quod « differentiam (seu variationem) transitus stellae per medium Caelum » (\textit{ikhtilāf maǵāz al–kawkab fī wasaṭ as–samā’}) appellat; haec quantitas ascensioni rectae gradus longitudinis stellae addetur aut ab ea, pro opportunitate, demetur; summa aut residuum erit ascensio recta gradus cum stella culminantis. E tabulis ascensionum rectarum longitudo illius gradus elicietur.

[Si codicis et Platonis lectio esset bona, regula auctoris hoc modo exprimi deberet:
\LDisp{}{$\text{sin differ. transitus} = \dfrac{\sin\text{\Gr{β}} \sin\text{\Gr{ε}} \cos L}{R \cos\text{\Gr{δ}}}$.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (132.00,120.00);
\draw[line width=0.84pt] (6.01,76.74) -- (125.91,76.99);  % the equator
\draw[line width=0.91pt] (20.17,115.36) -- (112.01,38.28);  % the ecliptic
\draw[line width=1.04pt] (20.17,115.36) arc[start angle=139.81,end angle=360.31,radius=59.95];
\draw[line width=1.00pt] (27.09,31.04) arc[start angle=-98.75,end angle=-19.57,radius=70.26];
\draw[line width=1.00pt] (66.76,16.72) arc[start angle=-20.53,end angle=-1.27,radius=183.20];
\draw[line width=0.99pt] (66.45,16.71) arc[start angle=-51.02,end angle=1.17,radius=75.47];
\node at (68.44,9.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.70pt}{7.49pt}{P}};
\node at (19.68,29.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.60pt}{6.44pt}{Q}};
\node at (118.62,36.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.93pt}{7.14pt}{X}};
\node at (69.77,44.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.07pt}{7.48pt}{A}};
\node at (99.06,55.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.18pt}{7.49pt}{H}};
\node at (70.16,62.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.40pt}{7.72pt}{K}};
\node at (68.42,84.26) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.45pt}{8.56pt}{♈}};
\node at (78.54,82.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.99pt}{7.48pt}{B}};
\node at (91.45,82.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.56pt}{7.60pt}{I}};
\node at (103.28,83.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.75pt}{C}};
\node at (123.61,82.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.19pt}{7.03pt}{Z}};
\node at (34.94,71.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{38.79pt}{6.11pt}{aequator}};
\node[rotate=40.0] at (35.11,94.94) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{37.79pt}{7.56pt}{ecliptica}};
\end{tikzpicture}}

Nunc quid sit haec differentia transitus seu differentia culminationis statuamus. Sit P polus aequatoris, Q polus eclipticae; per stellam datam A ducantur circulus declinationis PAB, et circulus latitudinis QAC; per punctum H eclipticae, quod est gradus longitudinis stellae, circulus PHI declinationis describatur. Manifeste arcus BI aequatoris est intervallum inter transitum stellae A per meridianum et transitum puncti H eclipticae quod est gradus stellae, vel differentia inter ascensionem rectam ({♈} I) gradus stellae et ascensionem rectam ({♈} B) stellae.

Cum PB = PI = 90° sit ob constructiones factas, arcus BI (scilicet differentia transitus quaesita) erit mensura anguli APH. Si D appellemus declinationem puncti H, scilicet arcum HI, habemus
\LDisp{}{$AH = \text{\Gr{β}}$\qquad $PH = \text{90°} - D$\qquad $PA = \text{90°} - \text{\Gr{δ}}$\qquad $QA = \text{90°} - \text{\Gr{β}}$\qquad $QP = XZ = \text{\Gr{ε}}$.}

\noindent Et quoniam \textit{QH} = \textit{QX} = 90°, arcus \textit{HX} (i. e. 90° − \textit{L}) erit mensura anguli \textit{PQA}.

Ob proportionalitatem sinuum angulorum ad sinus laterum oppositorum, in triangulo AHP est
\LDisp{}{$\text{sin diff. trans.} = \sin\text{\Gr{β}}\,\dfrac{\sin PAQ}{\cos D}$;}

\noindent item in triangulo AQP
\LDisp{}{$\sin PAQ = \sin\text{\Gr{ε}}\,\dfrac{\cos L}{\cos\text{\Gr{δ}}}$;}

\noindent ergo
\LDisp{(\Gr{α})}{$\text{sin diff. trans.} = \dfrac{\sin\text{\Gr{β}} \sin\text{\Gr{ε}} \cos L}{\cos D \cos\text{\Gr{δ}}}$.}

Necessarium ergo est $\cos D$ pro \textit{R}, quem habent codex Escurialensis et Plato, ponere; secus regula falsa est. Ut ad p. 48 textus Arabici adnotatum fuit, verba « chordam eius quod restat ad declinationem gradus in quo stella est complendam usque ad nonaginta » (i. e. cos \textit{D}), lineam fortasse implentia, perperam a librario in archetypo omissa videntur; locum ita corruptum (« productum divide per et quod exibit arcua ») imperitus lector, qui alia quoque vitiavit, restituere arbitratus est post « per » addendo « dimidium diametri ».

\Name{Delambre}, p. 21–22, nullum errorem in regula al–Battānī animadvertit, sed eam false interpretatus est. Notatione nostra adhibita (nam Delambre \textit{B}, \textit{D}, \Gr{ω, λ, λ}′ pro nostris \textit{H}, \textit{B}, \Gr{ε, β, β}′ scribit), haec sunt eius verba: « Cherchez cos \textit{AC} et cos {♈}\textit{H}, vous aurez cos \textit{AB} $\cos CB = \cos AC$, ou $\cos CB = \dfrac{\cos AC}{\cos AB}$, puis $A\kern-0.22em R = \text{{♈}}B = \text{{♈}}C - CB$; nous ferions tang $CB = \text{tang}\,AC \cos C$, ou
\LDisp{}{$\dfrac{\sin CB}{\cos CB} = \biggl(\dfrac{\sin AC}{\cos AC}\biggr) \cos C = \dfrac{\sin AC}{\cos AB \cos CB} \sin\text{\Gr{ω}} \cos \text{{♈}}H$,}
\LDisp{« et}{$\sin CB = \dfrac{\sin AC \sin\text{\Gr{ε}} \cos \text{{♈}}H}{\cos AB} = \dfrac{\sin (\text{\Gr{β}} + \text{\Gr{β}}') \sin\text{\Gr{ε}} \cos L}{\cos\text{\Gr{δ}}}$.}

\noindent \Nal{195}« ..... On voit que les Arabes connaissaient les formules sin arc perp. = sin hypoténuse . sin angle à la base; cos hypoténuse = cos base . cos côté perpendiculaire ». Sed in his omnibus Delambre pro sinu \textit{latitudinis stellae} (sin \Gr{β}) arbitrio suo ponit sinum \textit{latitudinis aequatae} (sin [\Gr{β} ± \Gr{β}′]) problematis praecedentis; et quod al–Battānī \textit{differentiam transitus stellae per} \textit{medium Caelum} appellat existimat esse arcum BC. Falso equidem; nec rei tunc potest nomen convenire, nec talis interpretatio cum sequenti praecepto conciliari: « differentiam eius transitum per medium Caelum adde (vel deme) temporibus \textit{ascensionum rectarum quae} \textit{gradui in quo stella reperitur respondent} », ubi manifeste punctum I intelligitur, non punctum C quod nullo modo indicat ascensionem rectam gradus longitudinis stellae. Praeterea interpretatio Delambre iam notum ponit arcum {♈}C, quem contra al–Battānī supputare non docet. In interpretatione mea quantitas D (seu arcus IH) statim elicitur e tabula declinationum Solis (f. 177,v.–178,r.) aut regulis IV capitis. — \textsc{Schiaparelli}.]
\ComHead{Ad caput XIX}{A19}{}{Ad caput XIX.}
\ComPar{A19a}{a}{\Go{la-n32}{Pag. 32}.}{}

\textit{Arcum semidiurnum} P stellae notae declinationis \Gr{δ} supputare.

Arcus \textit{P} = 90° + differentia ascensionalis, si declinatio est borealis; \textit{P} = 90° − differ. ascens., si declinatio est australis.

Differentiam ascensionalem nunc auctor vocat \textit{differentiam} (seu \textit{variationem}) \textit{quadrantis circuli stellae}; hac enim quantitate quadrans (90°) augi vel minui debet ut exeat arcus semidiurnus, scilicet arcus paralleli quem stella ab ortu ad transitum per meridianum data die percurrit. In XIII capite, ubi non stellam quamlibet sed puncta tantum eclipticae consideraverat, differentiam ascensionalem \textit{argumentum diversitatis diei in quadrante} dixerat.

Formulam (\Gr{β}) capitis XIII, quae omnibus inservit stellis, repetit:
\LDisp{(\Gr{α})}{$\text{sin differ. ascens.} = R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$.}

Ceterum calculum arcus semidiurni Solis iam docuerat in IX capite, cuius formula (\Gr{β}) est generalis et cuilibet sideri accommodatur.
\ComHead{Ad caput XX}{A20}{}{Ad caput XX.}
\ComPar{A20a}{a}{\Go{la-n33}{Pag. 33}.}{}

Praecepta facillima sunt; uberius apud \Name{Ptolemaeum}, \textit{Almag.}, II, 7 (ed. Halma, t. I, p. 90–108), exponuntur. In astronomia hodierna, quae ascensionibus obliquis non utitur, inutilia sunt.
\ComHead{Ad caput XXI}{A21}{}{Ad caput XXI.}
\ComPar{A21a}{a}{\Go{la-n33}{Pag. 33–34}.}{}

Per quamcumque stellam \textit{horas noctis elapsas} supputare.
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (130.00,150.00);
\draw[line width=1.22pt] (60.04,94.61) circle[radius=51.56];  % the meridian
\draw[line width=0.96pt] (8.49,95.62) -- (111.58,93.49);  % the horizon
\draw[line width=1.03pt] (21.88,129.28) -- (98.07,59.80);  % the equator
\draw[line width=0.79pt] (58.90,43.05) -- (58.90,41.47);  % the mark of the zenith
\draw[line width=0.60pt] (65.94,89.09) arc[start angle=-42.36,end angle=-1.18,radius=8.10];
\draw[line width=0.60pt] (66.93,88.19) arc[start angle=-42.36,end angle=-1.18,radius=9.44];
\draw[line width=0.60pt] (54.47,99.54) arc[start angle=137.64,end angle=178.82,radius=7.41];
\draw[line width=0.60pt] (53.37,100.55) arc[start angle=137.64,end angle=178.82,radius=8.91];
\draw[line width=1.10pt,line cap=round] (27.34,57.81)--(29.28,59.87) (30.43,61.21)--(32.37,63.15) (33.89,64.84)--(35.81,66.79) (37.23,68.40)--(39.06,70.45) (40.52,72.03)--(42.00,73.72) (43.74,75.73)--(45.46,77.87) (46.98,79.62)--(49.06,82.11) (50.63,83.76)--(52.55,85.83);
\draw[line width=1.10pt,line cap=round] (54.13,87.64)--(55.94,89.46) (57.59,91.47)--(59.14,93.06);
\draw[line width=0.79pt,line cap=round,line join=round] (7.68,87.21) -- (7.50,86.94) -- (7.32,86.67) -- (7.15,86.40) -- (7.00,86.12) -- (6.88,85.85) -- (6.78,85.59) -- (6.71,85.32) -- (6.67,85.06) -- (6.67,84.81) -- (6.70,84.56) -- (6.74,84.32) -- (6.79,84.08) -- (6.84,83.83) -- (6.89,83.59) -- (6.94,83.35) -- (6.99,83.10) -- (7.05,82.86) -- (7.10,82.62) -- (7.16,82.37) -- (7.21,82.13) -- (7.27,81.89) -- (7.33,81.65) -- (7.39,81.41) -- (7.45,81.17) -- (7.51,80.93) -- (7.58,80.68) -- (7.64,80.44) -- (7.71,80.20) -- (7.77,79.97) -- (7.84,79.73) -- (7.91,79.49) -- (7.98,79.25) -- (8.05,79.01) -- (8.12,78.77) -- (8.20,78.53) -- (8.27,78.30) -- (8.34,78.06) -- (8.42,77.82) -- (8.50,77.59) -- (8.58,77.35) -- (8.66,77.12) -- (8.74,76.88) -- (8.82,76.65) -- (8.90,76.41) -- (8.99,76.18) -- (9.07,75.94) -- (9.16,75.71) -- (9.24,75.48) -- (9.33,75.24) -- (9.42,75.01) -- (9.50,74.77) -- (9.54,74.53) -- (9.56,74.26) -- (9.55,73.99) -- (9.51,73.70) -- (9.45,73.41) -- (9.38,73.10) -- (9.29,72.79) -- (9.19,72.47) -- (9.09,72.15) -- (9.40,72.01) -- (9.70,71.86) -- (9.99,71.72) -- (10.26,71.57) -- (10.52,71.41) -- (10.76,71.25) -- (10.97,71.07) -- (11.15,70.88) -- (11.30,70.68) -- (11.43,70.46) -- (11.54,70.24) -- (11.65,70.02) -- (11.76,69.80) -- (11.88,69.58) -- (11.99,69.36) -- (12.11,69.14) -- (12.23,68.92) -- (12.34,68.70) -- (12.46,68.48) -- (12.58,68.26) -- (12.71,68.04) -- (12.83,67.83) -- (12.95,67.61) -- (13.07,67.40) -- (13.20,67.18) -- (13.33,66.97) -- (13.45,66.75) -- (13.58,66.54) -- (13.71,66.33) -- (13.84,66.12) -- (13.97,65.90) -- (14.10,65.69) -- (14.24,65.48) -- (14.37,65.27) -- (14.51,65.06) -- (14.64,64.86) -- (14.78,64.65) -- (14.92,64.44) -- (15.05,64.24) -- (15.19,64.03) -- (15.33,63.82) -- (15.48,63.62) -- (15.62,63.42) -- (15.76,63.21) -- (15.91,63.01) -- (16.05,62.81) -- (16.20,62.61) -- (16.34,62.41) -- (16.49,62.21) -- (16.64,62.01) -- (16.80,61.82) -- (16.99,61.65) -- (17.21,61.50) -- (17.45,61.38) -- (17.72,61.27) -- (18.00,61.18) -- (18.30,61.11) -- (18.61,61.05) -- (18.94,60.99) -- (19.26,60.95);  % the brace phi along the circle
\draw[line width=0.79pt,line cap=round,line join=round] (102.59,62.66) -- (102.88,62.74) -- (103.16,62.82) -- (103.43,62.91) -- (103.70,63.01) -- (103.95,63.12) -- (104.18,63.24) -- (104.40,63.38) -- (104.60,63.53) -- (104.78,63.69) -- (104.93,63.88) -- (105.07,64.07) -- (105.20,64.27) -- (105.33,64.47) -- (105.46,64.66) -- (105.59,64.86) -- (105.72,65.06) -- (105.85,65.26) -- (105.98,65.46) -- (106.11,65.66) -- (106.23,65.87) -- (106.36,66.07) -- (106.48,66.27) -- (106.60,66.47) -- (106.73,66.68) -- (106.85,66.88) -- (106.97,67.09) -- (107.09,67.29) -- (107.21,67.50) -- (107.33,67.70) -- (107.44,67.91) -- (107.56,68.12) -- (107.67,68.33) -- (107.79,68.53) -- (107.90,68.74) -- (108.01,68.95) -- (108.13,69.16) -- (108.24,69.37) -- (108.35,69.58) -- (108.46,69.79) -- (108.56,70.01) -- (108.67,70.22) -- (108.78,70.43) -- (108.88,70.64) -- (108.99,70.86) -- (109.09,71.07) -- (109.19,71.29) -- (109.29,71.50) -- (109.39,71.72) -- (109.49,71.93) -- (109.59,72.15) -- (109.71,72.36) -- (109.85,72.55) -- (110.02,72.74) -- (110.21,72.92) -- (110.41,73.09) -- (110.64,73.26) -- (110.87,73.42) -- (111.12,73.58) -- (111.38,73.73) -- (111.63,73.89) -- (111.56,74.18) -- (111.48,74.47) -- (111.41,74.76) -- (111.35,75.04) -- (111.30,75.31) -- (111.27,75.58) -- (111.26,75.84) -- (111.27,76.09) -- (111.31,76.33) -- (111.36,76.56) -- (111.44,76.78) -- (111.52,77.01) -- (111.60,77.23) -- (111.67,77.46) -- (111.75,77.69) -- (111.82,77.91) -- (111.89,78.14) -- (111.96,78.36) -- (112.03,78.59) -- (112.10,78.82) -- (112.17,79.05) -- (112.24,79.27) -- (112.31,79.50) -- (112.37,79.73) -- (112.44,79.96) -- (112.50,80.19) -- (112.56,80.42) -- (112.62,80.65) -- (112.68,80.88) -- (112.74,81.11) -- (112.80,81.34) -- (112.86,81.57) -- (112.92,81.80) -- (112.97,82.03) -- (113.03,82.26) -- (113.08,82.49) -- (113.13,82.73) -- (113.18,82.96) -- (113.23,83.19) -- (113.28,83.42) -- (113.33,83.66) -- (113.38,83.89) -- (113.42,84.12) -- (113.47,84.35) -- (113.51,84.59) -- (113.56,84.82) -- (113.60,85.06) -- (113.64,85.29) -- (113.68,85.52) -- (113.72,85.76) -- (113.73,86.00) -- (113.72,86.24) -- (113.68,86.49) -- (113.62,86.73) -- (113.53,86.99) -- (113.43,87.24) -- (113.30,87.49) -- (113.17,87.75) -- (113.02,88.00) -- (112.87,88.25);  % the brace altmerid along the circle
\node[rotate=90.0] at (59.06,26.09) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{29.31pt}{7.52pt}{Zenith}};
\node[rotate=-47.31] at (16.29,43.49) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{24.80pt}{8.37pt}{Polus}};
\node at (3.57,72.23) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{8.36pt}{6.53pt}{φ}};
\node at (99.06,54.31) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.15pt}{6.80pt}{♈}};
\node at (83.51,99.57) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{34.48pt}{7.73pt}{horizon}};
\node[rotate=42.36] at (33.39,111.70) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{39.05pt}{6.19pt}{aequator}};
\node[rotate=-49.46,anchor=base] at (103.66,57.30) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.05pt}{5.03pt}{a}};
\node[rotate=-53.86,anchor=base] at (106.39,60.76) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.31pt}{8.00pt}{l}};
\node[rotate=-57.21,anchor=base] at (108.29,63.52) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.82pt}{6.43pt}{t}};
\node[rotate=-60.28,anchor=base] at (109.88,66.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.72pt}{1.09pt}{.}};
\node[rotate=-69.06,anchor=base] at (113.64,74.10) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{9.74pt}{5.03pt}{m}};
\node[rotate=-75.98,anchor=base] at (115.72,80.71) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.99pt}{5.03pt}{e}};
\node[rotate=-80.41,anchor=base] at (116.63,85.05) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.44pt}{5.03pt}{r}};
\node[rotate=-84.11,anchor=base] at (117.13,88.72) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.43pt}{7.08pt}{i}};
\node[rotate=-88.58,anchor=base] at (117.42,93.19) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.08pt}{8.00pt}{d}};
\node[rotate=-92.72,anchor=base] at (117.37,97.33) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.72pt}{1.09pt}{.}};
\node[rotate=-4.03,anchor=base] at (56.50,144.88) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{8.80pt}{4.96pt}{m}};
\node[rotate=4.25,anchor=base] at (63.77,144.87) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.51pt}{4.96pt}{e}};
\node[rotate=9.54,anchor=base] at (68.39,144.31) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.01pt}{4.96pt}{r}};
\node[rotate=13.97,anchor=base] at (72.20,143.52) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.10pt}{6.98pt}{i}};
\node[rotate=19.31,anchor=base] at (76.70,142.17) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.50pt}{7.89pt}{d}};
\node[rotate=24.66,anchor=base] at (81.06,140.41) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.10pt}{6.98pt}{i}};
\node[rotate=29.99,anchor=base] at (85.22,138.26) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.46pt}{4.96pt}{a}};
\node[rotate=37.0,anchor=base] at (90.37,134.86) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.82pt}{4.96pt}{n}};
\node[rotate=44.26,anchor=base] at (95.21,130.70) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.86pt}{4.96pt}{u}};
\node[rotate=50.37,anchor=base] at (98.85,126.75) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.97pt}{4.96pt}{s}};
\end{tikzpicture}}

Inveniatur primum altitudo stellae in circulo meridiano, altitudini [meridianae] initii Arietis addendo aut, pro opportunitate, subtrahendo declinationem \Gr{δ} stellae. Hoc praeceptum auctoris idem est ac regula in cap. XV exposita ad calculandam altitudinem meridianam Solis:
\LDisp{(\Gr{α})}{altit. merid. = complem. latitudinis ± declinat.;}

\noindent \Nal{196}nam, ut e figura statim apparet, altitudo meridiana initii Arietis (et cuiuscumque alterius puncti circuli aequinoctialis) semper est complementum latitudinis \Gr{φ} datae urbis, scilicet complementum altitudinis poli aequatoris supra horizontem urbis\PrNote{1}{196}{Cfr. cap. VII (pag. 20, l. 1-2), XIV (p. 29, ult.), XV (p. 30, l. 15). }.

Quo facto \Name{al–Battānī} repetit regulam XVI capitis:
\LDisp{(\Gr{β})}{$\text{sin vers}\,t = \text{sin vers}\,P - \dfrac{\sin h\ \text{sin vers}\,P}{\text{sin alt. merid.}}$.}

Arcum \textit{t} addendo aut subtrahendo arcui semidiurno stellae, prout stella ab occidente aut ab oriente circuli meridiani erit, invenietur arcus revolutus sphaerae a stellae ortu. Hic arcus augeatur aut (si stella ante occasum Solis ab horizonte oritur) minuatur differentia inter ascensionem obliquam stellae et obliquam descensionem (vel ascensionem nadir) Solis; proveniet arcus sphaerae caelestis post occasum Solis revolutus, cuius gradus facillime in horas temporales aut aequinoctiales convertentur.

Si calculus fit per Lunam, cuius parallaxis sensibilis est, non eius coordinatae verae, sed coordinatae apparentes adhibendae sunt.
\ComHead{Ad caput XXII}{A22}{}{Ad caput XXII.}
\ComPar{A22a}{a}{\Go{la-n35}{Pag. 35}.}{}

\textit{Altitudinem h} stellae ex horis noctis elapsis cognoscere.

Problema contrarium praecedentis, cuius formula ita invertenda:
\LDisp{(\Gr{α})}{$\sin h = \dfrac{\text{sin altit. merid.}\ (\text{sin vers}\,P - \text{sin vers}\,t)}{\text{sin vers}\,P}$.}
\ComHead{Ad caput XXIV}{A24}{}{Ad caput XXIV.}
\ComPar{A24a}{a}{\Go{la-n35}{Pag. 35–36}.}{}

\textit{Declinationem} \Gr{δ} stellae, et \textit{gradum eclipticae eodem tempore quo ea per circulum} \textit{meridianum transeuntem} supputare, cum gradus eclipticae eodem tempore quo stella ascendens et amplitudo ortiva vel occidua stellae cognoscantur.

Prima regula est
\LDisp{(\Gr{α})}{$\sin\text{\Gr{δ}} = \dfrac{\text{sin altit. initii Arietis} \times \text{sin amplit.}}{R}$.}

Sed altitudo [meridiana] initii Arietis, ut auctor passim dixit (cfr. adn. 1 huius paginae), est complementum latitudinis geographicae datae urbis; formula ergo scribi potest: $\sin\text{\Gr{δ}} = \dfrac{\cos\text{\Gr{φ}}\ \text{sin amplit.}}{R}$, quae statim ab altera VII capitis $\text{sin amplit.} = R\,\dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}}}$ provenit.

Declinatione nota, arcus stellae semidiurnus P supputetur per regulas XIX capitis:
\LDisp{}{$P = \text{90°} \pm \text{differ. ascens.}$, $\text{sin differ. ascens.} = R\,\dfrac{\sin\text{\Gr{φ}} \sin\text{\Gr{δ}}}{\cos\text{\Gr{φ}} \cos\text{\Gr{δ}}}$.}

\Nal{197}Quo facto, al–Battānī docet ascensionem rectam gradus cum stella culminantis reperire, quae est
\LDisp{}{asc. obl. gradus cum stella ascendentis $+$ arcus semidiurnus stellae,}
\LDisp{vel}{asc. obl. gradus cum stella occidentis $-$ arcus semidiurnus stellae;}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (112.00,120.00);
\draw[line width=1.20pt] (57.31,66.46) circle[radius=48.73];  % the meridian
\draw[line width=1.07pt] (8.58,66.63) -- (106.05,66.66);  % the horizon
\draw[line width=1.05pt] (31.05,25.41) -- (84.14,107.15);  % the equator EE'
\draw[line width=0.99pt] (58.29,66.65) -- (98.49,40.39);  % the axis from the centre to the pole P
\draw[line width=1.04pt] (15.73,41.06) arc[start angle=-75.23,end angle=-43.44,radius=177.89];
\draw[line width=0.98pt] (98.56,40.51) arc[start angle=6.79,end angle=57.88,radius=61.73];
\node at (39.47,15.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.03pt}{E}};
\node at (104.54,35.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{7.02pt}{P}};
\node at (44.10,58.68) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.45pt}{8.80pt}{♈}};
\node at (95.04,62.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.97pt}{7.16pt}{S}};
\node at (54.50,72.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.60pt}{7.61pt}{O}};
\node at (67.77,72.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.90pt}{7.60pt}{K}};
\node at (81.67,81.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.15pt}{6.77pt}{I}};
\node at (62.63,85.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.13pt}{A}};
\node at (103.79,91.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.39pt}{7.44pt}{R}};
\node at (88.27,111.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.55pt}{9.77pt}{E′}};
\end{tikzpicture}}

\noindent ubi ascensio recta gradus cum stella culminantis (quae etiam est ascensio recta stellae) ab \textbf{\textit{initio Capricorni}} sumenda intelligitur, sicuti rem propius inquirenti e figura hic descripta patebit. Est enim EE′ aequator, S locus unde stella oritur, {♈} aequinoctium vernale tunc temporis, {♈}R ecliptica, K gradus eclipticae eodem quo stella tempore oriens, I gradus cum stella culminans; erunt ergo {♈}A ascensio recta, ab Arietis initio supputata, gradus I cum stella culminantis, vel ascensio recta ipsius stellae; EA arcus stellae semidiurnus in aequatore; {♈}O ascensio obliqua gradus K qui cum stella ascendit, vel ascensio obliqua ipsius stellae S. Manifeste $\text{{♈}A} = \text{{♈}O} + \text{OA}$; et quoniam
\LDisp{}{$OA = EA - \text{90°}$,}
\LDisp{}{erit $\text{{♈}}A = \text{{♈}}O + EA - \text{90°}$,\qquad scilicet $\text{90°} + \text{{♈}}A = \text{{♈}}O + EA$.}

Tabulae ascensionum rectarum dabunt postea gradum eclipticae respondentem ascensioni rectae ita repertae.
\ComHead{Ad caput XXV}{A25}{}{Ad caput XXV.}
\ComPar{A25a}{a}{\Go{la-n36}{Pag. 36–37}.}{}

\textit{Longitudinem stellae} supputare, datis declinatione stellae et gradu eclipticae eodem tempore quo sidus per circulum meridianum transeunti.

Est problema contrarium problemati XVIII capitis, cuius regulas invertere sufficiebat. Auctor contra novam solutionem quaerit, infelicissime quidem ut infra patebit. Sit \Gr{δ} declinatio stellae datae, \Gr{δ}′ declinatio gradus cum ea culminantis, \Gr{ε} obliquitas eclipticae; regulae haec sunt:

\textbf{I.} Cum \Gr{δ} et \Gr{δ}′ in eadem plaga sint:
\LDisp{}{$\text{\Gr{δ}} - \text{\Gr{δ}}'\ (\text{vel}\ \text{\Gr{δ}}' - \text{\Gr{δ}}) = \text{declinatio aequata}$.}
\LDisp{}{$2R - \cos\text{\Gr{ε}} = \text{sinus longissimus}$.}
\LDisp{}{$2R - \cos\text{\Gr{δ}}' = \text{sinus crescens}$.}
\LDisp{}{$R\,\dfrac{\sin\text{\Gr{ε}}}{\cos\text{\Gr{δ}}'}$ $= \text{sinus obliquitatis aequatae}$.}
\LDisp{}{$\dfrac{\text{sin obliq. aeq.} \times \text{sin decl. aeq.}}{\text{cos decl. aeq.}} \times \dfrac{\text{sin cresc.}}{\text{sin long.}} \times \dfrac{\cos\text{\Gr{ε}}}{\text{cos obl. aeq.}} \times \dfrac{\text{sin dist. solst. gradus culm.}}{R} =$}
\LDisp{}{$=$ sin variationis stellae.}

Animadvertendum est distantiam solstitialem gradus cum stella culminantis esse ascensionibus rectis supputatam.

Si gradus cum stella culminans pertinet ad signa zodiacalia descendentia (ab initio Cancri ad finem Sagittarii), arcus variationis stellae subtrahetur aut addetur ascensioni rectae gradus cum stella culminantis, prout \Gr{δ} borealis aut australis fuerit.

Si gradus culminans est in signis ascendentibus (ab initio Capricorni ad Geminorum finem), additio adhibebitur cum \Gr{δ} borealis, subductio cum \Gr{δ} australis fuerit.

Summa vel differentia reperta quaeratur in ascensionibus rectis; gradus eclipticae ei respondens erit longitudo stellae.

\Nal{198}\textbf{II.} Cum \Gr{δ} et \Gr{δ}′ in duabus contrariis plagis sint:
\LDisp{}{$\text{\Gr{δ}} + \text{\Gr{δ}}' = \text{declinatio aequata}$.}
\LDisp{}{$2R - \cos\text{\Gr{ε}} = \text{sinus longissimus}$.}
\LDisp{}{$2R - \cos\text{\Gr{δ}}' = \text{sinus crescens}$.}
\LDisp{}{$\dfrac{\sin\text{\Gr{ε}} \sin\text{\Gr{δ}}}{\text{cos decl. aeq.}} \times \dfrac{\cos\text{\Gr{δ}}'}{R}$\qquad $=$ sinus obliquitatis aequatae.}
\LDisp{}{$\text{sin obl. aeq.}$ $\times$ $\dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{δ}}}$\qquad $\times$ $\dfrac{\text{sin cresc.}}{\text{sin long.}}$ $=$ divisum.}
\LDisp{}{$\text{cos obl. aeq.} \times \dfrac{\text{divisum}}{\cos\text{\Gr{ε}}} \times \dfrac{\text{sin dist. solst. gradus culmin.}}{R} =$ sin variationis stellae,}

\noindent vel, valorem \textit{divisi} introducendo,
\LDisp{}{$\dfrac{\text{cos obl. aeq.} \times \text{sin obl. aeq.}}{\cos\text{\Gr{ε}}} \times \dfrac{\sin\text{\Gr{δ}}}{\cos\text{\Gr{δ}}} \times \dfrac{\text{sin cresc.}}{\text{sin long.}} \times \dfrac{\text{sin dist. solst. gradus culm.}}{R} =$}
\LDisp{}{$=$ sinus variationis stellae.}

Variatione stellae, ut supra dictum est, uteris.

Hucusque codex Escurialensis, cum quo versio Platonis concordat, paucis verbis exceptis, quae manifeste ob librariorum incuriam apud Platonem desiderantur. Sed regulae omnino falsae sunt, immo vera monstra appellari possunt. \Name{Delambre}, p. 22–31, octo paginas dedit ad sensum quemcumque ex auctoris praecepto eruendum; sed tantus labor inutilis prorsus evasit. Nec felicior antea \Name{Regiomontanus} fuisse videtur; nam, ut \Name{Delambre} alibi (p. 353) de eo narrat, in epistula quadam ad Bianchini, « parle assez brièvement de la méthode d’Albategni (chap. XXV), et c’est pour la trouver défectueuse. Il ajoute pourtant qu’elle ne serait admissible que pour le colure des solstices où la déclinaison et la latitude sont dans un même plan. Alors en effet $\dfrac{2 - \cos A\kern-0.22em R}{2 - \cos L'} = \dfrac{2}{2} = 1$; cependant, à la manière dont il s’exprime, on serait tenté de croire que son manuscrit d’Albategni ne ressemblait guère aux éditions qu’on en a données »\PrNote{1}{198}{Hanc epistulam mihi legere non licuit; sed vix credibile puto Regiomontanum alium prae oculis habuisse textum quam postea impressum. Editio Norimbergensis secundum manuscriptum cui ipse Regiomontanus sua manu passim adnotationes adiecerat, facta videtur; et in hoc capite a textu Arabico non differt nisi parvis lacunis quae sunt manifestae librariorum mendae. Differentiae quas Delambre notavit probabiliter sunt diversae Regiomontani interpretationes, ex incredibili fere Platonis obscuritate et ambiguitate verborum ortae, vel Regiomontani coniecturae. }.

[Formulae illae non solum ridiculo modo difficiles sunt, sed manifesto falsae. Hoc iam quodammodo \Name{Delambre} demonstravit; clarius patebit e sequentibus considerationibus: 1°. formulae in duobus casibus expositis diversae sunt, cum contra aequales esse debuissent, in secunda $\text{\Gr{δ}} + \text{\Gr{δ}}'$ pro $\text{\Gr{δ}} - \text{\Gr{δ}}'$ (vel $\text{\Gr{δ}}' - \text{\Gr{δ}}$) posito. Id non intellexisse talem in formularum auctore imperitiam ostendit, qualem nullo modo al–Battānī imputare licet, iis perpensis quae ipse in similibus occasionibus facit. — 2°. Formulae ex hoc ipso absurdae apparent, quod non possunt omnibus valoribus quantitatum in iis indicatarum convenire. In posteriore regula sinus et cosinus \textit{obliquitatis aequatae} occurrunt; sinus autem huius obliquitatis definitur formula $\dfrac{\sin\text{\Gr{ε}} \sin\text{\Gr{δ}}}{\text{cos decl. aeq.}} \times \dfrac{\cos\text{\Gr{δ}}'}{R}$, quod in absurdum ducere potest, quotiescumque declinatio aequata (sive $\text{\Gr{δ}} + \text{\Gr{δ}}'$) gradibus 90° fiat aequalis: hoc autem evenire posse nemo negabit. Tunc erit cos $(\text{\Gr{δ}} + \text{\Gr{δ}}') =$ nihilo, et sinus obliquitatis aequatae frustra in tabulis quaeretur, utpote infinite magnus.

Inepta praeterea sunt nomina \textit{sinus longissimus} et \textit{sinus crescens}, duabus quantitatibus \Nal{199}imposita quae semper $R$ excedunt, et quibus in sphaera nulla possibilis repraesentatio geometrica respondet; ita ut vehementer dubitandum sit eas unquam posse in similia problemata solvenda adhiberi. Factor qui earum mutua ratione determinatur, a \Name{Delambre}, p. 27, « assez étrange » dicitur, et insuetam vere faciem prae se fert.

Valde quoque mirum est al–Battānī in hoc capite formulas iam inventas ad solvendum contrarium problema XVIII capitis non invertisse, sicut alias fecerat, nec vidisse quod latitudinem et longitudinem ex ascensione recta et declinatione elicere idem est ac altitudinem et azimuth a declinatione et angulo horario cognoscere, cum sufficiat in hoc ultimo problemate distantiam inter zenith et polum $= \text{\Gr{ε}}$, scilicet latitudinem $= \text{90°} - \text{\Gr{ε}}$ ponere.

Ab usu Albateniano demum abhorrens videtur calculi divisio in multas easque parvas partes, peculiaribus nominibus designatas; id al–Battānī in reliquis capitibus perraro facit, ac tantum patentibus commodi causis motus.

His omnibus perpensis, ea quae calculum \textit{variationis stellae} seu longitudinis docent arbitror ab al–Battānī non provenire et stultissimam esse interpolationem. Facilis est coniectura in exemplari a quo postea codex Escurialensis et codex Platonis derivati sunt, folium interiisse quo vera al–Battānī praecepta continerentur; eius possessorem igitur, bono animo magis quam scientia astronomica praeditum, lacunam explere pro suis (eheu quam parvis!) viribus studuisse. — \textsc{Schiaparelli}.]
\ComPar{A25b}{b}{\Go{la-n37}{Pag. 37, l. 21–25}.}{}

\textit{Latitudinem} \Gr{β} stellae supputare, cum declinatio et longitudo notae sint.

Solutio problematis a cognitione arcus pendet, quem auctor ita definit
\LDisp{(\Gr{α})}{$\text{sin arcus} = \dfrac{\sin\text{\Gr{δ}} \cos\text{\Gr{β}}'}{\cos\text{\Gr{ε}}}$,}

\noindent ubi \Gr{β}′ est quod al–Battānī « declinationem gradus in quo stellam invenisti » appellat, scilicet procul dubio declinatio \textit{secunda} gradus longitudinis stellae, quae est latitudo gradus aequatoris eandem longitudinem quam stella habentis. Erit postea
\LDisp{(\Gr{β})}{$\text{\Gr{β}} = \text{\Gr{β}}' - \text{arcus}, \qquad \text{vel} \qquad \text{\Gr{β}} = \text{arcus} - \text{\Gr{β}}'$,}

\noindent prout \Gr{β}′ maior aut minor arcu erit.
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (132.00,134.00);
\draw[line width=1.16pt] (66.62,67.75) ellipse[x radius=53.42,y radius=52.21];  % the meridian
\draw[line width=1.10pt] (13.21,66.69) -- (120.04,68.24);  % the equator
\draw[line width=0.94pt] (16.79,86.57) -- (115.95,47.71);  % the ecliptic
\draw[line width=1.14pt] (68.24,15.56) arc[start angle=-24.62,end angle=27.08,radius=119.74];
\draw[line width=1.10pt] (46.09,19.54) arc[start angle=-81.07,end angle=36.44,radius=61.26];
\draw[line width=1.19pt,line cap=round] (67.61,20.29)--(67.62,21.65) (67.56,23.87)--(67.58,25.23) (67.58,30.84)--(67.40,32.48) (67.43,34.17)--(67.38,36.50) (67.41,38.09)--(67.33,39.83) (67.35,42.19)--(67.33,44.03) (67.09,46.49)--(67.12,48.34) (67.07,50.46)--(67.00,51.96);
\draw[line width=1.19pt,line cap=round] (66.89,54.15)--(66.93,56.11) (66.84,58.11)--(66.73,60.34) (66.71,62.38)--(66.72,64.82) (66.54,72.00)--(66.48,73.48) (66.45,75.76)--(66.44,77.00) (66.35,79.65)--(66.29,81.03) (66.15,83.67)--(66.27,85.76) (66.13,88.27)--(66.04,91.08);
\draw[line width=1.19pt,line cap=round] (66.00,93.30)--(65.97,96.10) (65.76,98.62)--(65.69,101.42) (65.63,103.76)--(65.65,105.84) (65.62,108.13)--(65.61,110.21) (65.62,112.43)--(65.47,113.83);
\draw[line width=1.19pt,line cap=round] (48.42,22.85)--(49.48,25.06) (50.20,26.90)--(51.25,29.61) (52.02,31.49)--(52.98,33.92) (53.81,35.95)--(54.73,38.11) (55.61,40.27)--(56.53,42.43) (57.29,44.59)--(58.21,46.75) (58.86,48.65)--(59.92,50.86) (60.79,53.11)--(61.62,54.95);
\draw[line width=1.19pt,line cap=round] (62.59,57.61)--(63.43,59.82) (64.34,62.11)--(65.14,63.85) (71.01,78.86)--(72.23,81.29) (72.91,83.29)--(73.75,85.50) (78.40,96.86)--(79.10,98.65) (80.12,100.93)--(80.92,102.80) (81.74,104.83)--(82.28,105.99) (82.96,107.95)--(83.67,109.67);
\draw[line width=1.19pt,line cap=round] (84.40,111.99)--(85.08,113.02);
\draw[line width=0.79pt,line cap=round,line join=round] (47.46,17.61) -- (47.57,17.48) -- (47.67,17.35) -- (47.78,17.22) -- (47.88,17.09) -- (47.99,16.97) -- (48.10,16.85) -- (48.22,16.74) -- (48.33,16.63) -- (48.45,16.52) -- (48.57,16.43) -- (48.69,16.33) -- (48.81,16.25) -- (48.94,16.17) -- (49.07,16.10) -- (49.20,16.04) -- (49.34,15.98) -- (49.48,15.93) -- (49.62,15.89) -- (49.76,15.84) -- (49.89,15.80) -- (50.03,15.75) -- (50.17,15.71) -- (50.31,15.66) -- (50.45,15.62) -- (50.59,15.58) -- (50.73,15.53) -- (50.87,15.49) -- (51.01,15.45) -- (51.15,15.41) -- (51.29,15.37) -- (51.43,15.33) -- (51.57,15.29) -- (51.71,15.25) -- (51.85,15.21) -- (51.99,15.17) -- (52.13,15.13) -- (52.27,15.09) -- (52.41,15.05) -- (52.56,15.01) -- (52.70,14.98) -- (52.84,14.94) -- (52.98,14.90) -- (53.12,14.87) -- (53.26,14.83) -- (53.40,14.78) -- (53.54,14.73) -- (53.67,14.67) -- (53.81,14.61) -- (53.94,14.53) -- (54.07,14.45) -- (54.20,14.37) -- (54.33,14.28) -- (54.46,14.18) -- (54.59,14.08) -- (54.72,13.98) -- (54.85,13.87) -- (54.97,13.76) -- (55.10,13.65) -- (55.23,13.54) -- (55.36,13.43) -- (55.52,13.48) -- (55.68,13.53) -- (55.84,13.58) -- (56.00,13.63) -- (56.16,13.68) -- (56.32,13.72) -- (56.48,13.77) -- (56.63,13.80) -- (56.79,13.83) -- (56.94,13.86) -- (57.09,13.88) -- (57.24,13.89) -- (57.39,13.90) -- (57.54,13.90) -- (57.69,13.89) -- (57.83,13.88) -- (57.98,13.86) -- (58.12,13.84) -- (58.27,13.81) -- (58.41,13.79) -- (58.56,13.77) -- (58.70,13.75) -- (58.84,13.73) -- (58.99,13.71) -- (59.13,13.69) -- (59.28,13.67) -- (59.42,13.65) -- (59.57,13.63) -- (59.71,13.61) -- (59.86,13.59) -- (60.00,13.57) -- (60.15,13.56) -- (60.29,13.54) -- (60.44,13.52) -- (60.58,13.50) -- (60.73,13.49) -- (60.87,13.47) -- (61.02,13.46) -- (61.16,13.44) -- (61.31,13.43) -- (61.45,13.42) -- (61.60,13.40) -- (61.74,13.39) -- (61.89,13.38) -- (62.04,13.37) -- (62.18,13.38) -- (62.33,13.39) -- (62.48,13.41) -- (62.63,13.44) -- (62.78,13.48) -- (62.92,13.52) -- (63.07,13.57) -- (63.22,13.63) -- (63.37,13.69) -- (63.52,13.75) -- (63.67,13.82) -- (63.82,13.89) -- (63.96,13.97) -- (64.11,14.04) -- (64.26,14.12);  % the brace eps_top
\draw[line width=0.79pt,line cap=round,line join=round] (14.81,85.46) -- (14.66,85.36) -- (14.50,85.27) -- (14.35,85.17) -- (14.20,85.08) -- (14.05,84.98) -- (13.91,84.88) -- (13.78,84.77) -- (13.65,84.67) -- (13.52,84.56) -- (13.41,84.45) -- (13.30,84.34) -- (13.20,84.22) -- (13.11,84.10) -- (13.03,83.97) -- (12.96,83.85) -- (12.90,83.72) -- (12.85,83.59) -- (12.81,83.45) -- (12.77,83.31) -- (12.73,83.18) -- (12.70,83.04) -- (12.66,82.91) -- (12.62,82.77) -- (12.58,82.63) -- (12.54,82.50) -- (12.51,82.36) -- (12.47,82.22) -- (12.43,82.09) -- (12.40,81.95) -- (12.36,81.81) -- (12.33,81.68) -- (12.29,81.54) -- (12.26,81.40) -- (12.22,81.26) -- (12.19,81.13) -- (12.16,80.99) -- (12.12,80.85) -- (12.09,80.71) -- (12.06,80.58) -- (12.02,80.44) -- (11.99,80.30) -- (11.96,80.16) -- (11.93,80.02) -- (11.89,79.89) -- (11.84,79.75) -- (11.78,79.62) -- (11.71,79.49) -- (11.63,79.36) -- (11.55,79.24) -- (11.45,79.11) -- (11.35,78.99) -- (11.24,78.86) -- (11.12,78.74) -- (10.99,78.62) -- (10.87,78.50) -- (10.73,78.38) -- (10.60,78.26) -- (10.46,78.14) -- (10.32,78.02) -- (10.17,77.90) -- (10.26,77.73) -- (10.35,77.57) -- (10.44,77.41) -- (10.53,77.25) -- (10.61,77.09) -- (10.69,76.93) -- (10.76,76.77) -- (10.83,76.62) -- (10.89,76.46) -- (10.95,76.31) -- (10.99,76.16) -- (11.03,76.01) -- (11.06,75.86) -- (11.08,75.72) -- (11.09,75.57) -- (11.09,75.43) -- (11.08,75.29) -- (11.06,75.15) -- (11.04,75.01) -- (11.02,74.87) -- (11.01,74.73) -- (10.99,74.59) -- (10.97,74.45) -- (10.95,74.31) -- (10.94,74.17) -- (10.92,74.03) -- (10.91,73.89) -- (10.89,73.74) -- (10.88,73.60) -- (10.86,73.46) -- (10.85,73.32) -- (10.83,73.18) -- (10.82,73.04) -- (10.81,72.90) -- (10.79,72.76) -- (10.78,72.62) -- (10.77,72.48) -- (10.76,72.34) -- (10.75,72.19) -- (10.74,72.05) -- (10.72,71.91) -- (10.71,71.77) -- (10.71,71.63) -- (10.70,71.49) -- (10.72,71.35) -- (10.74,71.20) -- (10.77,71.06) -- (10.81,70.92) -- (10.86,70.77) -- (10.92,70.63) -- (10.99,70.48) -- (11.07,70.34) -- (11.15,70.19) -- (11.25,70.05) -- (11.34,69.91) -- (11.45,69.76) -- (11.55,69.62) -- (11.66,69.48) -- (11.78,69.33) -- (11.89,69.19);  % the brace eps_left
\draw[line width=0.79pt,line cap=round,line join=round] (121.56,51.69) -- (121.61,51.78) -- (121.66,51.86) -- (121.71,51.95) -- (121.76,52.03) -- (121.81,52.12) -- (121.86,52.20) -- (121.91,52.29) -- (121.95,52.37) -- (122.00,52.46) -- (122.05,52.55) -- (122.09,52.63) -- (122.13,52.72) -- (122.17,52.81) -- (122.22,52.90) -- (122.26,52.98) -- (122.29,53.07) -- (122.33,53.16) -- (122.37,53.25) -- (122.40,53.34) -- (122.43,53.43) -- (122.46,53.52) -- (122.49,53.61) -- (122.52,53.71) -- (122.54,53.80) -- (122.57,53.89) -- (122.59,53.98) -- (122.61,54.08) -- (122.64,54.17) -- (122.66,54.26) -- (122.68,54.36) -- (122.70,54.45) -- (122.73,54.54) -- (122.75,54.63) -- (122.77,54.73) -- (122.79,54.82) -- (122.81,54.91) -- (122.84,55.01) -- (122.86,55.10) -- (122.89,55.19) -- (122.92,55.28) -- (122.95,55.37) -- (122.98,55.47) -- (123.01,55.56) -- (123.04,55.65) -- (123.08,55.74) -- (123.11,55.83) -- (123.15,55.92) -- (123.18,56.01) -- (123.22,56.10) -- (123.26,56.19) -- (123.30,56.28) -- (123.34,56.37) -- (123.38,56.46) -- (123.42,56.55) -- (123.46,56.64) -- (123.50,56.73) -- (123.55,56.82) -- (123.59,56.91) -- (123.63,57.00) -- (123.67,57.09) -- (123.67,57.19) -- (123.66,57.29) -- (123.65,57.39) -- (123.64,57.48) -- (123.64,57.58) -- (123.63,57.68) -- (123.63,57.78) -- (123.62,57.88) -- (123.62,57.98) -- (123.61,58.08) -- (123.61,58.17) -- (123.61,58.27) -- (123.60,58.37) -- (123.60,58.47) -- (123.60,58.56) -- (123.60,58.66) -- (123.61,58.76) -- (123.61,58.85) -- (123.61,58.95) -- (123.62,59.04) -- (123.63,59.14) -- (123.64,59.24) -- (123.65,59.33) -- (123.66,59.43) -- (123.67,59.52) -- (123.68,59.62) -- (123.70,59.71) -- (123.71,59.81) -- (123.72,59.90) -- (123.74,59.99) -- (123.75,60.09) -- (123.76,60.18) -- (123.77,60.28) -- (123.79,60.37) -- (123.80,60.47) -- (123.81,60.56) -- (123.82,60.66) -- (123.83,60.75) -- (123.83,60.85) -- (123.84,60.95) -- (123.84,61.04) -- (123.84,61.14) -- (123.84,61.23) -- (123.84,61.33) -- (123.83,61.43) -- (123.83,61.52) -- (123.82,61.62) -- (123.81,61.72) -- (123.81,61.81) -- (123.80,61.91) -- (123.78,62.01) -- (123.77,62.11) -- (123.76,62.20) -- (123.75,62.30) -- (123.73,62.40) -- (123.72,62.49) -- (123.70,62.59) -- (123.69,62.69) -- (123.67,62.78) -- (123.65,62.88);  % the brace eps_right
\draw[line width=0.79pt,line cap=round,line join=round] (80.46,34.41) -- (80.60,34.49) -- (80.74,34.57) -- (80.88,34.65) -- (81.01,34.73) -- (81.15,34.81) -- (81.28,34.89) -- (81.41,34.98) -- (81.54,35.07) -- (81.67,35.16) -- (81.79,35.25) -- (81.92,35.35) -- (82.04,35.44) -- (82.15,35.55) -- (82.27,35.65) -- (82.38,35.76) -- (82.48,35.87) -- (82.59,35.98) -- (82.70,36.09) -- (82.80,36.20) -- (82.91,36.31) -- (83.02,36.43) -- (83.12,36.54) -- (83.23,36.65) -- (83.33,36.76) -- (83.44,36.88) -- (83.54,36.99) -- (83.64,37.10) -- (83.75,37.22) -- (83.85,37.33) -- (83.96,37.45) -- (84.06,37.56) -- (84.16,37.68) -- (84.26,37.79) -- (84.37,37.91) -- (84.47,38.02) -- (84.57,38.14) -- (84.67,38.26) -- (84.77,38.37) -- (84.87,38.49) -- (84.97,38.61) -- (85.07,38.72) -- (85.17,38.84) -- (85.27,38.96) -- (85.37,39.08) -- (85.47,39.19) -- (85.57,39.31) -- (85.68,39.42) -- (85.79,39.53) -- (85.90,39.64) -- (86.01,39.75) -- (86.13,39.86) -- (86.24,39.96) -- (86.36,40.06) -- (86.48,40.16) -- (86.61,40.26) -- (86.73,40.36) -- (86.86,40.46) -- (86.98,40.56) -- (87.11,40.65) -- (87.24,40.75) -- (87.30,40.90) -- (87.36,41.05) -- (87.43,41.19) -- (87.49,41.34) -- (87.56,41.48) -- (87.62,41.63) -- (87.69,41.77) -- (87.76,41.91) -- (87.83,42.05) -- (87.90,42.19) -- (87.98,42.33) -- (88.06,42.46) -- (88.14,42.59) -- (88.22,42.72) -- (88.31,42.85) -- (88.40,42.97) -- (88.49,43.10) -- (88.58,43.23) -- (88.66,43.35) -- (88.75,43.48) -- (88.84,43.60) -- (88.93,43.73) -- (89.02,43.86) -- (89.10,43.99) -- (89.19,44.11) -- (89.28,44.24) -- (89.37,44.37) -- (89.45,44.50) -- (89.54,44.62) -- (89.62,44.75) -- (89.71,44.88) -- (89.79,45.01) -- (89.88,45.14) -- (89.96,45.27) -- (90.05,45.40) -- (90.13,45.53) -- (90.21,45.66) -- (90.30,45.79) -- (90.38,45.92) -- (90.46,46.05) -- (90.54,46.18) -- (90.63,46.31) -- (90.71,46.44) -- (90.79,46.57) -- (90.87,46.70) -- (90.95,46.83) -- (91.02,46.97) -- (91.09,47.11) -- (91.15,47.25) -- (91.22,47.39) -- (91.27,47.54) -- (91.33,47.68) -- (91.38,47.83) -- (91.43,47.98) -- (91.48,48.13) -- (91.53,48.28) -- (91.57,48.43) -- (91.61,48.58) -- (91.66,48.74) -- (91.70,48.89);  % the brace beta
\draw[line width=0.79pt,line cap=round,line join=round] (94.69,57.30) -- (94.75,57.35) -- (94.82,57.41) -- (94.88,57.47) -- (94.94,57.52) -- (95.01,57.58) -- (95.07,57.64) -- (95.13,57.70) -- (95.19,57.76) -- (95.25,57.82) -- (95.30,57.88) -- (95.36,57.94) -- (95.41,58.00) -- (95.47,58.06) -- (95.52,58.12) -- (95.57,58.18) -- (95.62,58.25) -- (95.66,58.31) -- (95.71,58.37) -- (95.75,58.44) -- (95.79,58.51) -- (95.83,58.57) -- (95.87,58.64) -- (95.90,58.71) -- (95.93,58.78) -- (95.96,58.85) -- (95.99,58.92) -- (96.02,58.99) -- (96.04,59.07) -- (96.07,59.14) -- (96.09,59.21) -- (96.12,59.28) -- (96.14,59.35) -- (96.17,59.43) -- (96.19,59.50) -- (96.22,59.57) -- (96.25,59.64) -- (96.28,59.71) -- (96.31,59.78) -- (96.35,59.85) -- (96.39,59.92) -- (96.42,59.99) -- (96.47,60.05) -- (96.51,60.12) -- (96.55,60.18) -- (96.60,60.25) -- (96.65,60.31) -- (96.70,60.38) -- (96.75,60.44) -- (96.80,60.51) -- (96.85,60.57) -- (96.91,60.63) -- (96.96,60.70) -- (97.02,60.76) -- (97.08,60.82) -- (97.14,60.88) -- (97.19,60.95) -- (97.25,61.01) -- (97.31,61.07) -- (97.37,61.13) -- (97.43,61.19) -- (97.42,61.28) -- (97.40,61.36) -- (97.39,61.45) -- (97.38,61.53) -- (97.36,61.62) -- (97.35,61.70) -- (97.34,61.79) -- (97.33,61.87) -- (97.32,61.95) -- (97.31,62.04) -- (97.30,62.12) -- (97.29,62.20) -- (97.29,62.28) -- (97.28,62.36) -- (97.28,62.44) -- (97.28,62.52) -- (97.28,62.60) -- (97.28,62.68) -- (97.29,62.76) -- (97.29,62.84) -- (97.30,62.92) -- (97.31,62.99) -- (97.32,63.07) -- (97.34,63.14) -- (97.35,63.22) -- (97.37,63.29) -- (97.39,63.37) -- (97.41,63.44) -- (97.43,63.51) -- (97.45,63.59) -- (97.47,63.66) -- (97.49,63.73) -- (97.51,63.81) -- (97.53,63.88) -- (97.55,63.96) -- (97.56,64.03) -- (97.58,64.11) -- (97.59,64.18) -- (97.59,64.26) -- (97.60,64.34) -- (97.60,64.42) -- (97.61,64.49) -- (97.61,64.57) -- (97.60,64.65) -- (97.60,64.73) -- (97.59,64.81) -- (97.59,64.89) -- (97.58,64.97) -- (97.57,65.05) -- (97.55,65.13) -- (97.54,65.22) -- (97.53,65.30) -- (97.51,65.38) -- (97.49,65.46) -- (97.47,65.54) -- (97.46,65.63) -- (97.44,65.71) -- (97.42,65.79) -- (97.40,65.87) -- (97.38,65.96);  % the brace beta'
\draw[line width=0.79pt,line cap=round,line join=round] (95.28,78.73) -- (94.97,78.99) -- (94.66,79.25) -- (94.37,79.50) -- (94.11,79.75) -- (93.88,80.00) -- (93.68,80.25) -- (93.53,80.50) -- (93.43,80.74) -- (93.37,80.99) -- (93.36,81.23) -- (93.36,81.48) -- (93.35,81.73) -- (93.34,81.97) -- (93.33,82.22) -- (93.32,82.46) -- (93.31,82.71) -- (93.30,82.96) -- (93.29,83.20) -- (93.27,83.45) -- (93.26,83.69) -- (93.24,83.94) -- (93.22,84.19) -- (93.21,84.43) -- (93.19,84.68) -- (93.17,84.92) -- (93.14,85.17) -- (93.12,85.41) -- (93.10,85.66) -- (93.07,85.90) -- (93.05,86.15) -- (93.02,86.39) -- (92.99,86.64) -- (92.96,86.88) -- (92.93,87.13) -- (92.90,87.37) -- (92.87,87.61) -- (92.84,87.86) -- (92.80,88.10) -- (92.77,88.35) -- (92.73,88.59) -- (92.69,88.83) -- (92.65,89.08) -- (92.62,89.32) -- (92.57,89.56) -- (92.53,89.80) -- (92.49,90.05) -- (92.45,90.29) -- (92.40,90.53) -- (92.36,90.77) -- (92.31,91.01) -- (92.26,91.26) -- (92.16,91.49) -- (92.01,91.71) -- (91.81,91.92) -- (91.57,92.11) -- (91.29,92.30) -- (90.97,92.48) -- (90.63,92.65) -- (90.28,92.81) -- (89.91,92.97) -- (90.16,93.27) -- (90.41,93.58) -- (90.63,93.89) -- (90.83,94.19) -- (91.00,94.48) -- (91.12,94.77) -- (91.20,95.05) -- (91.23,95.31) -- (91.21,95.56) -- (91.15,95.80) -- (91.08,96.04) -- (91.01,96.27) -- (90.94,96.51) -- (90.87,96.74) -- (90.80,96.98) -- (90.72,97.21) -- (90.65,97.45) -- (90.57,97.68) -- (90.49,97.92) -- (90.42,98.15) -- (90.34,98.38) -- (90.26,98.62) -- (90.18,98.85) -- (90.10,99.08) -- (90.01,99.31) -- (89.93,99.54) -- (89.84,99.78) -- (89.76,100.01) -- (89.67,100.24) -- (89.58,100.47) -- (89.49,100.70) -- (89.40,100.93) -- (89.31,101.15) -- (89.22,101.38) -- (89.13,101.61) -- (89.03,101.84) -- (88.94,102.07) -- (88.84,102.29) -- (88.75,102.52) -- (88.65,102.74) -- (88.55,102.97) -- (88.45,103.20) -- (88.35,103.42) -- (88.25,103.64) -- (88.14,103.87) -- (88.04,104.09) -- (87.94,104.31) -- (87.83,104.54) -- (87.72,104.76) -- (87.62,104.98) -- (87.51,105.20) -- (87.45,105.45) -- (87.43,105.71) -- (87.45,106.00) -- (87.51,106.31) -- (87.60,106.64) -- (87.72,106.98) -- (87.86,107.34) -- (88.02,107.71) -- (88.18,108.09);  % the brace 90-beta'
\draw[line width=0.79pt,line cap=round,line join=round] (120.21,79.76) -- (120.58,80.22) -- (120.92,80.69) -- (121.20,81.14) -- (121.40,81.58) -- (121.52,82.01) -- (121.53,82.40) -- (121.44,82.78) -- (121.34,83.14) -- (121.24,83.51) -- (121.13,83.88) -- (121.02,84.24) -- (120.91,84.61) -- (120.79,84.97) -- (120.68,85.34) -- (120.56,85.70) -- (120.43,86.06) -- (120.31,86.42) -- (120.18,86.79) -- (120.05,87.15) -- (119.92,87.50) -- (119.79,87.86) -- (119.65,88.22) -- (119.51,88.58) -- (119.37,88.93) -- (119.23,89.28) -- (119.08,89.64) -- (118.93,89.99) -- (118.78,90.34) -- (118.63,90.69) -- (118.47,91.04) -- (118.32,91.39) -- (118.16,91.74) -- (117.99,92.08) -- (117.83,92.43) -- (117.66,92.77) -- (117.49,93.11) -- (117.32,93.45) -- (117.15,93.80) -- (116.97,94.13) -- (116.79,94.47) -- (116.61,94.81) -- (116.43,95.14) -- (116.24,95.48) -- (116.06,95.81) -- (115.87,96.14) -- (115.67,96.47) -- (115.48,96.80) -- (115.28,97.13) -- (115.08,97.46) -- (114.88,97.78) -- (114.68,98.11) -- (114.48,98.43) -- (114.27,98.75) -- (114.07,99.08) -- (113.95,99.46) -- (113.91,99.90) -- (113.95,100.39) -- (114.04,100.92) -- (114.17,101.49) -- (114.32,102.08) -- (113.72,102.13) -- (113.13,102.19) -- (112.60,102.27) -- (112.12,102.39) -- (111.71,102.57) -- (111.39,102.80) -- (111.14,103.09) -- (110.90,103.39) -- (110.66,103.69) -- (110.42,103.98) -- (110.18,104.28) -- (109.93,104.57) -- (109.68,104.86) -- (109.43,105.15) -- (109.18,105.43) -- (108.92,105.72) -- (108.67,106.00) -- (108.41,106.29) -- (108.15,106.57) -- (107.89,106.84) -- (107.62,107.12) -- (107.36,107.39) -- (107.09,107.67) -- (106.82,107.94) -- (106.55,108.21) -- (106.28,108.48) -- (106.00,108.74) -- (105.73,109.01) -- (105.45,109.27) -- (105.17,109.53) -- (104.89,109.79) -- (104.60,110.04) -- (104.32,110.30) -- (104.03,110.55) -- (103.74,110.80) -- (103.45,111.05) -- (103.16,111.30) -- (102.87,111.54) -- (102.57,111.78) -- (102.27,112.02) -- (101.98,112.26) -- (101.68,112.50) -- (101.37,112.73) -- (101.07,112.97) -- (100.77,113.20) -- (100.46,113.43) -- (100.15,113.65) -- (99.84,113.88) -- (99.53,114.10) -- (99.22,114.32) -- (98.90,114.54) -- (98.59,114.75) -- (98.27,114.97) -- (97.95,115.17) -- (97.57,115.28) -- (97.13,115.31) -- (96.65,115.25) -- (96.12,115.13) -- (95.58,114.96) -- (95.02,114.76);  % the brace 90-eps
\node at (38.00,14.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.11pt}{4.92pt}{Q}};
\node at (53.35,7.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.18pt}{6.84pt}{ε}};
\node at (70.43,9.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.29pt}{7.02pt}{P}};
\node at (78.51,27.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.55pt}{7.48pt}{A}};
\node at (92.56,39.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.66pt}{8.49pt}{β}};
\node at (96.58,48.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{7.14pt}{H}};
\node at (120.61,43.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.61pt}{7.51pt}{E}};
\node at (101.06,60.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{8.58pt}{β′}};
\node at (126.60,56.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.92pt}{6.84pt}{ε}};
\node at (125.60,70.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.82pt}{7.51pt}{D}};
\node at (60.96,74.50) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.54pt}{9.03pt}{♈}};
\node at (72.92,73.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.44pt}{7.96pt}{B}};
\node at (91.87,73.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.86pt}{C}};
\node at (5.55,79.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.06pt}{6.73pt}{ε}};
\node at (66.39,126.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.96pt}{7.14pt}{P′}};
\node at (88.08,122.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.95pt}{6.89pt}{Q′}};
\node[rotate=0.58] at (37.29,61.14) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{39.87pt}{5.57pt}{aequator}};
\node[rotate=23.47] at (38.60,84.85) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{38.02pt}{7.37pt}{ecliptica}};
\node[rotate=-101.54] at (84.77,90.13) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{24.02pt}{7.99pt}{90°−β′}};
\node[rotate=-120.38] at (119.33,105.37) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{23.20pt}{8.65pt}{90°−ε}};
\end{tikzpicture}}

Via qua auctor ad formulas suas pervenit haec probabiliter est: Sit QPEDP′ circulus meridianus, {♈}E ecliptica, {♈}D aequator, PAB circulus declinationis per stellam A transiens, QACQ′ circulus latitudinis eiusdem stellae A. Itaque $\text{AB} = \text{\Gr{δ}}$, $\text{AH} = \text{\Gr{β}}$, $\text{HC} = \text{\Gr{β}}'$, AC arcus quaesitus. E triangulo ABC, rectangulo in B, deducitur
\LDisp{}{$\sin AC = R\,\dfrac{\sin AB}{\text{sin ang.}\ C} = R\,\dfrac{\sin\text{\Gr{δ}}}{\text{sin ang.}\ C}$.}

\noindent Triangulum CDQ′, rectangulum in D, praebet
\LDisp{}{$\text{sin ang.}\ C = R\,\dfrac{\sin DQ'}{\sin CQ'} = R\,\dfrac{\cos\text{\Gr{ε}}}{\cos\text{\Gr{β}}'}$,}

\noindent unde
\LDisp{(\Gr{α})}{$\sin AC = \dfrac{R \sin\text{\Gr{δ}}}{R\,\dfrac{\cos\text{\Gr{ε}}}{\cos\text{\Gr{β}}'}} = \dfrac{\sin\text{\Gr{δ}} \cos\text{\Gr{β}}'}{\cos\text{\Gr{ε}}}$.}

Sed neque hic, neque antea in XVIII capite (cfr. pag. 193), quo modo necessaria quantitas \Gr{β}′ supputetur auctor docet. Potest e tabulis elici; arcus eclipticae 90° + {♈}H fingatur esse \Nal{200}aequatoris arcus, scilicet ascensio recta\PrNote{1}{200}{Nonaginta gradus illi debent arcui {♈}H addi, quia ascensiones rectas auctor a coluro solstitii hiemalis (initii Capricorni), non ab initio {♈} Arietis numerat. Cfr. p. 164. } puncti C; tabulae dabunt arcum respondentem (90° $+$ {♈}C) fictae eclipticae. Reiectis 90°, et cum arcu {♈}C in tabulas declinationis Solis (f. 177,v.– –178,r.) intrando, ficta declinatio \Gr{β}′ invenietur.
\ComHead{Ad caput XXVI}{A26}{}{Ad caput XXVI.}
\ComPar{A26a}{a}{\Go{la-n38}{Pag. 38}.}{}

\textit{Distantiam inter duas stellas intercedentem} supputare in circulo maximo qui per ambas transit.

Regulis suis, in pag. 39–40 expositis, auctor demonstrationem geometricam praemittit, ut iam in XII capite fecerat; demonstrationi autem exemplum quoque in numeris addit, sicut postea in XXX capite, p. 59–61. Iam in adnot. \textbf{\textit{b}} ad XII caput (p. 186) monui probabilem coniecturam esse has formulas \Name{al–Battānī} primum constituisse, qua de causa necessarium arbitratum esse earum veritatem geometrice probare.

\Name{Regiomontanus} constructionem auctoris valde improbat; « verum esset », ait, « si arcus GE esset circuli magni, et ipse primo bene inventus. Sed dico tibi ille processus intricatus est, et modicae reputationis. Utitur enim lineis curvis tanquam rectis, quod tametsi Ptolemaeum fecisse constet, ipse tamen arcus breves loco linearum rectarum accepit, noster vero indifferenter quantoscumque ». Demonstrat postea quadrilaterum ex quatuor chordis AB, BG, GE, EA, symmetricum esse, et hac de causa inscribi posse circulo; demum probat chordam $GE = R\,\dfrac{\text{chorda arcus}\ AB}{\text{sin arcus}\ FG}$, ubi GE est arcus circuli minoris.

Nec minus acriter iudicat \Name{Delambre}, p. 33–34, solutionem auctoris esse « décidément mauvaise, sans aucune ambiguité »; exemplum numeris expressum, tabulis logarithmicis resolvit, et invenit $\cos AG = \cos \text{64° 20′ 27″}$; « Albategni la trouve de 54° 19′, trop faible de 10° 1′ 27″ »; concludit ergo: « Albategni, en terminant ce chapitre, dit qu’il sert, comme le précédent, pour les nativités..... Pour la gloire d’Albategni, il faut croire ces deux derniers chapitres interpolés par quelque astrologue ignorant et charlatan ».

At si Delambre numeros calculi Albateniani attente consideravisset, invenisset 54° 19′, quae Plato habet, lapsum calami vel typothetae pro 64° 19′ esse; neglectis igitur secundis, quas auctor omittit, error tantum unius minuti est, et e differentia in interpolatione tabularum sinuum manifeste provenit. Item, si regulae p. 39–40 iuxta hodiernum usum trigonometricum scribantur, inveniuntur regulae fundamentales quibus nos triangula sphaerica resolvemus. Impossibile igitur est falsas esse constructiones geometricas, e quibus calculus verus certaeque regulae deducuntur.
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (150.00,146.00);
\draw[line width=0.98pt] (75.91,71.31) ellipse[x radius=63.17,y radius=62.61];  % the ecliptic AHDB
\draw[line width=0.89pt] (76.09,71.09) -- (34.11,118.26);  % FB
\draw[line width=0.90pt] (76.09,71.09) -- (117.78,118.20);  % FA
\draw[line width=0.92pt] (76.09,71.09) -- (75.78,133.93);  % FC' through M, M' and C
\draw[line width=0.85pt] (34.22,118.15) -- (117.90,118.33);  % the chord BA
\draw[line width=0.54pt] (55.03,94.76) -- (97.04,94.77);  % the chord GE
\draw[line width=0.83pt] (54.93,94.88) -- (117.86,118.29);  % the chord GA
\draw[line width=0.88pt] (139.08,71.63) arc[start angle=45.47,end angle=134.59,radius=90.03];
\draw[line width=0.92pt] (118.41,118.91) arc[start angle=100.97,end angle=120.04,radius=205.18];
\node at (6.22,68.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.58pt}{7.62pt}{D}};
\node at (144.63,71.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.84pt}{7.02pt}{H}};
\node at (77.63,65.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.56pt}{7.26pt}{F}};
\node at (52.07,88.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.28pt}{G}};
\node at (81.69,90.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.80pt}{7.25pt}{M}};
\node at (99.61,88.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.02pt}{7.15pt}{E}};
\node at (83.14,101.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.00pt}{7.03pt}{M′}};
\node at (26.28,118.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.24pt}{7.36pt}{B}};
\node at (69.98,123.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.80pt}{8.10pt}{C}};
\node at (122.84,118.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.85pt}{7.13pt}{A}};
\node at (72.82,140.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.37pt}{7.52pt}{C′}};
\node[rotate=33.79,anchor=base] at (45.68,26.14) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.18pt}{4.10pt}{e}};
\node[rotate=28.68,anchor=base] at (49.82,23.63) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.03pt}{4.10pt}{c}};
\node[rotate=24.44,anchor=base] at (53.42,21.83) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.44pt}{6.52pt}{l}};
\node[rotate=20.94,anchor=base] at (56.49,20.55) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.57pt}{5.77pt}{i}};
\node[rotate=15.99,anchor=base] at (60.94,19.06) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.32pt}{4.58pt}{p}};
\node[rotate=10.84,anchor=base] at (65.69,17.93) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.97pt}{5.24pt}{t}};
\node[rotate=7.06,anchor=base] at (69.22,17.38) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.57pt}{5.77pt}{i}};
\node[rotate=2.76,anchor=base] at (73.29,17.03) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.03pt}{4.10pt}{c}};
\node[rotate=-2.9,anchor=base] at (78.66,17.03) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.28pt}{4.10pt}{a}};
\end{tikzpicture}}

Ex exemplo numerali clarissime patet nomine « linea \textit{x} » ab auctore non arcus \textit{x} aut chorda arcus \textit{x} designari, sed recta quae sub arcu \textit{x} reperitur scilicet sinus talis arcus. Eadem locutio in XXVIII capite pluries occurrit. Nec obliviscendum est figuram pag. 38, quam Platonis versio lineis curvis exhibet, in codice Escurialensi lineis rectis descriptam, ut imprimi curavi, exstare. Unde certum fit \Name{al–Battānī} proiectionem orthographicam sphaerae, qua iam alias usus erat (ut in adnotationibus ad capita XI, XII, XVI ostendi), imaginatum esse, et ex \Nal{201}ea regulas deduxisse. Ambiguitates facile vitarentur figuram Albatenianam parum aliter describendo, ita ut punctum M chordae statim ab M arcus, et C chordae a C arcus diversa appareant; \Name{Schiaparelli} diagramma mihi proposuit quod hoc loco impressum exstat. Proiiciatur sphaera in planum eclipticae orthogonaliter; erit AHDB ecliptica, cuius polus F; FG, FE, FB, FA uno eodemque tempore erunt complementa latitudinis et horum complementorum sinus. Per duo puncta G, E, eiusdem latitudinis, \textit{circulus maximus}\PrNote{1}{201}{Non circulus minor seu parallelus circulo maximo BA, ut \Name{Regiomontanus} et \Name{Delambre} interpretati sunt.} DH describatur, cuius arcus GE erit distantia inter G et E; rectae GE, BA ducantur, bifariam sectae a recta FC; demum arcus AG \textit{circuli maximi} et eius chorda signentur. Litteris M et C puncta media chordarum, litteris M′ et C′ loca media arcuum distinguantur.

Quo facto, manifesta est in triangulo plano FBC proportio $\text{GM} : \text{BC} = \text{FG} : \text{FB}$\PrNote{2}{201}{Codex et Plato addunt « = FM : FC », quod, licet verum sit, inutile prorsus apparet, nam harum rectarum cognitio nec requiritur, nec docetur. Interpolatio ergo censenda, ex hoc orta quod scriptor archetypi unde codex Escurialensis et codex Platonis proveniunt, in lineis 23, 24, 30 et 31 perperam FM \AR{ف م} pro FG \AR{ف ط}, et FC \AR{ف ج} pro FB \AR{ف ب} posuit. Inde quoque corruptela provenit, pag. 38, adn. 6, indicata. }, scilicet, si L et L′ longitudines stellarum, \Gr{β} latitudo vocentur,
\LDisp{}{$\text{sin arc}\,\dfrac{GE}{2} : \text{sin arc}\,\dfrac{L - L'}{2} = \text{sin arc}\,(\text{90°} - \text{\Gr{β}}) : \text{sin arc}\ \text{90°}$.}

\noindent At $\sin \text{90°} = R$, arcus $\dfrac{GE}{2}$ est dimidia distantia quaesita, ergo
\LDisp{}{$\sin\dfrac{GE}{2} = \sin\dfrac{L - L'}{2} \times \dfrac{\cos\text{\Gr{β}}}{R}$,}

\noindent quae est regula al–Battānī, in pag. 40, l. 1–2 (et 39, l. 26–28) enuntiata.

Nonnullae corruptelae aut interpolationes quoque in textu sunt, in versione mea suis locis indicatae; quas \Name{Albatenio} ipsi tribuere non licet, cum stultissimae, supervacaneae omnino et nullius consequentiae sint in calculo numerali auctoris aut in regulis paginarum 39–40. Manus imperiti lectoris apparet, cuius vestigia manifesta alibi quoque invenimus.

Iuxta finem capitis, haec praecepta quam maxime utilia sunt ad supputandas profectiones in nativitatibus; sed ea etiam quaestionibus non astrologicis inservire apparet ex ipsius \Name{al–} \Name{–Battānī} verbis, ubi distantiam Lunae a Sole certo absolutoque modo supputare docet (cap. XLI, p. 87, l. 11–13).
\ComPar{A26b}{b}{\Go{la-n39}{Pag. 39, l. 1–12}.}{}

Cognita distantia puncti G ab E in circulo maximo per formulam
\LDisp{}{$\sin\dfrac{1}{2}\,\text{distantiae} = \sin\dfrac{L - L'}{2} \times \dfrac{\cos\text{\Gr{β}}}{R}$,}

\noindent quaerit auctor distantiam puncti G ab A in circulo maximo quoque. Observat igitur in quadrilatero \textit{rectilineo} GEBA (quod symmetricum est, ergo circulo inscribi potest) verum esse theorema Ptolemaei in initio capitis (p. 37, l. 38–40) enuntiatum; haberi itaque
\LDisp{}{$\overline{GA}^2 = 2\,\overline{GB}^2 + GE \times BA$,}

\noindent \Nal{202}ubi latera GB, BA sunt chordae notorum arcuum, et GE nuper determinatum est. Ergo recta diagonalis GA innotescet, quae est chorda arcus circuli \textit{maximi} GA, seu distantiae quaesitae.

Solutio iure elegans appellari potest.
\ComPar{A26c}{c}{\Go{la-n39}{Pag. 39–40}.}{}

Nunc regulas generales ad supputandas \textit{distantias} (in arcubus circulorum maximorum) \textit{inter duas stellas} enuntiat.

In quadrilateribus sphaericis, duorum laterum quae chordas parallelas habent appellat \textit{primum latus} quod propius est eclipticae (vel eclipticam ipsam), \textit{secundum latus} quod est polo propius. Reliqua duo latera aequalia, quorum chordae non sunt parallelae, vocat \textit{tertium} et \textit{quartum latus.}

Quatuor casus distinguit:

I. — Cum stellarum altera in ecliptica sit, altera latitudinem \Gr{β} habeat. — Solutio est quae iam in adn. \textbf{\textit{b}} exposui secundum \Name{al–Battānī} ipsum; ponit $L - L'$ (seu differentiam longitudinum) $=$ primum latus, $2\,\text{arc}\left[\sin\left(\dfrac{L - L'}{2}\right) \times \dfrac{\cos\text{\Gr{β}}}{R}\right] =$ secundum latus (scilicet arcum GE, de quo adn. \textbf{\textit{a}}), demum chordam $\text{\Gr{β}} =$ tertium vel quartum latus. Regulam igitur enuntiat:
\LDisp{(\Gr{α})}{$\text{crd distantiae} = \sqrt{\text{crd primi later.} \times \text{crd secundi later.} + \text{quadr. tertii later.}}$}

Ex hac formula Albateniana haud difficile est nostram $\text{cos dist.} = \cos\text{\Gr{β}} \cos (L - L')$ deducere. Quoniam $\text{chorda}\ x = 2 \sin\dfrac{x}{2}$, si sinus pro chordis ponamus et ambo aequationis (\Gr{α}) membra quadrata faciamus, proveniet
\LDisp{}{$4 \sin^2\dfrac{\text{distantiae}}{2}$ $= 2 \sin\left(\dfrac{L - L'}{2}\right) 2 \sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}}{2R} + 4 \sin^2\dfrac{\text{\Gr{β}}}{2} =$}
\LDisp{}{$= 4 \sin^2\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}}{2R} + 4 \sin^2\dfrac{\text{\Gr{β}}}{2}$.}

\noindent Sed $\sin^2\dfrac{x}{2} = \dfrac{R^2 - R \cos x}{2}$; ergo, omnia per 4 dividendo,
\LDisp{}{$\dfrac{R^2 - R \cos \text{dist.}}{2} = \dfrac{R^2 - R \cos (L - L')}{2} \times \dfrac{\cos\text{\Gr{β}}}{2R} + \dfrac{R^2 - R \cos\text{\Gr{β}}}{2}$,}

\noindent unde, in 2 multiplicando, et per \textit{R} dividendo,
\LDisp{}{$R - \text{cos dist.} = \cos\text{\Gr{β}} - \dfrac{\cos\text{\Gr{β}} \cos (L - L')}{R} + R - \cos\text{\Gr{β}}$,}
\LDisp{demum}{$\text{cos distantiae} = \dfrac{\cos\text{\Gr{β}} \cos (L - L')}{R}$.}

II. — Cum stellae eandem latitudinem habeant. — Chorda distantiae tunc est ipsum secundum latus, seu, ut antea docuit et ex constructione geometrica pag. 38 (de qua adn. \textbf{\textit{a}}) deducitur:
\LDisp{(\Gr{β})}{$\text{chorda distantiae} = 2 \sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}}{R}$,}
\LDisp{vel}{$\sin\dfrac{\text{dist.}}{2} = \sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}}{R}$.}

III. — Cum latitudines \Gr{β} et \Gr{β}′ stellarum diversae sint, sed in eadem Caeli plaga respectu eclipticae.

\Nal{203}Statuit tunc \Name{al–Battānī}:
\LDisp{}{primum latus $= L - L'$, secundum latus $= \text{duplus arcus}\ \left[\sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos(\text{\Gr{β}} - \text{\Gr{β}}')}{R}\right]$,}
\LDisp{}{tertium latus $=$ quartum latus $= \text{\Gr{β}} - \text{\Gr{β}}'$,}
\LDisp{}{primum longitudinis latus $= \text{duplus arcus}\ \left[\sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}}{R}\right]$,}
\LDisp{}{secundum longitudinis latus $= \text{duplus arcus}\ \left[\sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}'}{R}\right]$.}

\Name{Al–Battānī} praeceptum est:
\LDisp{(\Gr{γ})}{$\text{chorda distantiae} = \sqrt{\text{crd I longit. lateris} \times \text{crd II longit. lateris} + \text{crd}^2\ \text{III lateris}}$,}

\noindent quod geometrice eodem modo quo regula (\Gr{α}) manifeste demonstratur (cfr. adn. \textbf{\textit{b}}).

Implicite formula fundamentalis nostrae trigonometriae sphaericae continetur. Nam ambo membra aequationis quadrata faciendo, et sinibus introducendo, reperitur
\LDisp{}{$4 \sin^2\left(\dfrac{\text{distantiae}}{2}\right) = 2 \sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}}{R} \times 2 \sin\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}}'}{R} + 4 \sin^2\left(\dfrac{\text{\Gr{β}} - \text{\Gr{β}}'}{2}\right)$.}

\noindent Omnia per 4 dividendo, et considerando esse $\sin^2\dfrac{x}{2} = \dfrac{R^2 - R \cos x}{2}$,
\LDisp{}{$\dfrac{R^2 - R\,\text{cos distantiae}}{2} = \sin^2\left(\dfrac{L - L'}{2}\right) \dfrac{\cos\text{\Gr{β}} \cos\text{\Gr{β}}'}{R^2} + \dfrac{R^2 - R \cos(\text{\Gr{β}} - \text{\Gr{β}}')}{2} =$}
\LDisp{}{$= \dfrac{R^2 - R \cos(L - L')}{2} \times \dfrac{\cos\text{\Gr{β}} \cos\text{\Gr{β}}'}{R^2} + \dfrac{R^2 - R \cos(\text{\Gr{β}} - \text{\Gr{β}}')}{2}$.}

\noindent Omnia in 2 multiplicentur et per \textit{R} dividantur; proveniet
\LDisp{}{$R - \text{cos distantiae} = \dfrac{\cos\text{\Gr{β}} \cos\text{\Gr{β}}'}{R} - \dfrac{\cos\text{\Gr{β}} \cos\text{\Gr{β}}' \cos(L - L')}{R^2} + R - \cos(\text{\Gr{β}} - \text{\Gr{β}}')$.}

\noindent Sed $\cos(\text{\Gr{β}} - \text{\Gr{β}}') = \dfrac{\sin\text{\Gr{β}} \sin\text{\Gr{β}}' + \cos\text{\Gr{β}} \cos\text{\Gr{β}}'}{R}$; qua re, terminis aequalibus sed contrarii signi demptis,
\LDisp{}{$\text{cos distantiae} = \dfrac{\sin\text{\Gr{β}} \sin\text{\Gr{β}}'}{R} + \dfrac{\cos\text{\Gr{β}} \cos\text{\Gr{β}}' \cos(L - L')}{R^2}$,}

\noindent quam nos, $R = 1$ sumentes, nunc scribimus:
\LDisp{}{$\text{cos dist.} = \sin\text{\Gr{β}} \sin\text{\Gr{β}}' + \cos\text{\Gr{β}} \cos\text{\Gr{β}}' \cos(L - L')$.}

\noindent Si pro \Gr{β} et \Gr{β}′ eorum complementa sumantur \Gr{Δ} et \Gr{Δ}′, scilicet distantias a polo eclipticae, formula fit
\LDisp{}{$\text{cos dist.} = \cos\text{\Gr{Δ}} \cos\text{\Gr{Δ}}' + \sin\text{\Gr{Δ}} \sin\text{\Gr{Δ}}' \cos(L - L')$,}

\noindent e consideratione trianguli sphaerici FDE, in quo angulus $\text{DFE} = \text{L} - \text{L}'$, statim deducta, et hodie semper in hoc problemate adhibita.

IV. — Cum latitudines \Gr{β} et \Gr{β}′ diversae et in duabus diversis plagis sint.

A III casu in hoc tantum differt quod pro $\text{\Gr{β}} - \text{\Gr{β}}'$ tertii lateris oportet $\text{\Gr{β}} + \text{\Gr{β}}'$ sumere. Ergo $\cos(\text{\Gr{β}} + \text{\Gr{β}}') = \dfrac{\cos\text{\Gr{β}} \cos\text{\Gr{β}}' - \sin\text{\Gr{β}} \sin\text{\Gr{β}}'}{R}$, qua re formula fit:
\LDisp{}{$\text{cos dist.} = -\dfrac{\sin\text{\Gr{β}} \sin\text{\Gr{β}}'}{R} + \dfrac{\cos\text{\Gr{β}} \cos\text{\Gr{β}}' \cos(L - L')}{R^2}$.}

Solutio \Name{al–Battānī} elegantissima est, et eo magis memoranda quod, post S. \Name{Günther}. \textit{Studien zur Geschichte der mathematischen und physikalischen Geographie,} Halle 1877––79, fasc. V, p. 306–308, primus dicitur \Name{Georgius Amirucius} hoc problema resolvisse sine divisione figurae in duo triangula sphaerica rectangula\PrNote{1}{203}{R. \Name{Wolf}, \textit{Handbuch der Astronomie, ihrer} \textit{Geschichte und Litteratur,} Zürich 1890–93, t. II, p. 208, § 429, adn. \textbf{\textit{a}}; \Name{Cantor}, t. II, p. 416-417; \Name{von} \Name{Braunmühl}, t. I, p. 134. — Amirucius, natione Graecus, Trapezunte natus, post annum 1461 islamiticam religionem amplexus, munus quoddam publicum Constantinopoli apud Turcas obtinuit; anno circiter 1490 obiit.}. Amirucius distantiam geographicam\Nal{204} duorum locorum terrestrium considerat; chordis utitur, sed viam ab Albateniana diversam sequitur. Methodus tamen auctoris nostri, tanto antiquior, facilior quoque et elegantior methodo Amiruciana mihi videtur. Hoc igitur XXVI caput, quod Regiomontanus et Delambre tam acerbe obiurgavere, si nonnullae librariorum mendae purgentur et quaedam fortasse obscuriores locutiones recte intelligantur, e praecipuis operis partibus esse apparet.
\ComHead{Ad caput XXVII}{A27}{}{Ad caput XXVII.}
\ComPar{A27a}{a}{\Go{la-n40}{Pag. 40, l. 28–29}.}{}

Talem \textit{Aegyptiorum et Babyloniorum annum sidereum} unus tantum, praeter \Name{al–Bat} \Name{tānī}, auctor notus memorat; nam, ut in adn. \textbf{\textit{b}} dicam, Ptolemaeus ipse, quem al–Battānī postea affert, eum ignorat.

Textus Arabici lectio 365 $\qfrac{1}{4}$ $+$ $\qfrac{1}{120}$ (i. e. 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}}) a versione Platonis impressa discrepat: « ex 365 diebus et quarta ultraque parte ex 131 diei partibus », quod nonnisi 365 $\qfrac{1}{4}$ $+$ $\qfrac{1}{131}$ (i. e. 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 10\textsuperscript{\textit{m}} 59\textsuperscript{\textit{s}}.6) significare potest. Hoc modo quoque interpretatus est glossator quidam (fortasse Regiomontanus), cuius haec sunt verba in margine editionis Norimbergensis: « ex 365 diebus, 15 minut. et 27 secund. et 30 ter. fere », i. e. 360\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 11\textsuperscript{\textit{m}}; hanc glossam marginalem autem editio Bononiensis in textum recepit pro veris Platonis verbis. Nec demum reticendum codicem Vaticanum Platonis habere: « ex 365 dierum [sic] et quarta unaque parte ex 130 diei partibus », i. e. 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 11\textsuperscript{\textit{m}} 4\textsuperscript{\textit{s}}.6.

Haud facile est iudicare quae sit genuina lectio. In LII capite (p. 127) astrologis (Graecis?) qui stellarum fixarum trepidationem supponebant, annus (tropicus?) tribuitur « quantitate quintae horae partis, vel quintae fere, 365 $\qfrac{1}{4}$ dies superans », i. e. 365 dierum, 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}}, vel huius longitudinis fere. Haud impossibile est astrologos illos eosdem esse ac veteres Aegyptios et Babylonios huius capitis; sed etiamsi id certum esset, nullum haberemus criterium ad veram lectionem statuendam. Nam « quantitate quintae horae partis » exacte cum 12 minutis codicis Escurialensis congruit; « vel quintae fere » autem cum 10\textsuperscript{\textit{m}} 59\textsuperscript{\textit{s}}.6 (seu potius 11\textsuperscript{\textit{m}} 4\textsuperscript{\textit{s}}.6 ut in cod. Vatic.) Platonis haud male convenire potest.

Lectio tamen codicis Arabici probabilior mihi videtur; non solum e comparationibus quas infra instituam deducitur annus apud Indos et Persas 365 dierum, 6 horarum, 12 minutorum aut paucarum secundarum \textit{amplius} (non minus), sed apud tardum Arabicum scriptorem invenio locum qui cum codice Escurialensi egregie convenit. \Name{Saḥnūn} ibn ‘Othmān al–Maydawī \Name{al–Wānsharīshī}, qui carmen astronomicum ab \Name{‘Abd ar–raḥmān al–Akhḍarī}, mense dhū 'l–qa‘dah 939 heg. (Iunio 1533 Chr.) ad finem perductum, commentariis illustravit, haec habet: « Quod [al–Akhḍarī] de anno non Arabico\PrNote{1}{204}{\textit{Sanah ‘aǵamiyyah} i. e. annus barbaricus, eodem sensu quo Graeci peregrinos omnes Barbaros vocabant. Ex iis quae sequuntur in carminis textu patet esse annum Romanum. } narrat [i. e. 365 $\qfrac{1}{4}$ dies complecti] id est quod vulgo exponitur. Dicitur [ab aliis hic annus complecti] quoque partem e 120 partibus diei; talis est Aegyptiorum et Babyloniorum sententia (\textit{qawl ahl miṣr wa bābil}), qui in hoc usi sunt coniunctione Solis cum aliquo inerrantium vagantiumque siderum usque ad tempus quo Sol ad idem redivisset. Quae sententia manifesto summopere falsa est. < Veritas\Nal{205} enim est tempus anni [supputari] a coniunctione Solis cum aliquo immobili puncto sphaerae usque ad eius ad idem punctum reditum, scilicet aliquod punctorum aequinoctialium aut solstitialium.> Haec narrat \Name{al–Ǵādirī} »\PrNote{1}{205}{\Name{Saḥnūn al-Wānsharīshī}, \textit{Mufīd} \textit{al-muḥtāǵ ‘alà ’l-manẓūmah al-musammāh bi} \textit{’s-sirāǵ li ’l–Akhḍarī,} Kahirae 1314 eg. (1896-97 Chr.), pag. 33. — ‘Abd ar-Raḥmān \Name{al-Ǵādirī} (nomen quoque scribitur \AR{الكادري}) carmen astronomicum quoddam scripsit anno 794 heg. (1391-92 Chr.); \Name{Suter}, \textit{Die Mathematiker und Astronomen der Araber,} p. 172. — Verba < > inclusa laudantur quoque, tanquam ex al-Ǵādirī sumpta, a \Name{Muḥammad} ibn Sa‘īd \Name{al-Marghītī as-Sūsī} (obiit exeunte anno 1089 heg., parum ante 1679 Chr. inceptum), \textit{al-Mumti‘ fī sharḥ al-muqni‘,} Fez 1313 heg. (1895-96 Chr.), p. 3 tertii fasciculi.}. Si cum his conferatur totus \Name{al–Battānī} locus p. 40, l. 28–36, apparebit aut al–Battānī et tardum al–Ǵādirī ex eodem fonte hausisse, aut al–Battānī ipsum esse primum al–Ǵādirī fontem.

Sed nunc talis siderei anni originem quaeramus. Auctoritate Albatenii nitentes, et lectionem editionis Bononiensis sequentes, annum sidereum 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 11\textsuperscript{\textit{m}} (quod parum a quantitate hodie recepta 365\textsuperscript{\textit{d}},256374 $=$ 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 9\textsuperscript{\textit{m}} 10\textsuperscript{\textit{s}}.75 differt) Aegyptiis et Chaldaeis tribuit \Name{Fréret} (\textit{Mémoires de l’Académie des Inscriptions,} anc. série, t. XVI, p. 214–215), Chaldaeis tantum \Name{Montucla} (\textit{Histoire des Mathématiques,} 2. éd., Paris 1799–1802, t. I, p. 59), \Name{Bailly} (\textit{Histoire de l’Astronomie ancienne,} Paris 1775, p. 149, 165–166, 392, 403), \Name{Lepsius} (\textit{Die} \textit{Chronologie der Aegypter,} Berlin 1849, t. I, p. 197), ceterique inter quos recentissimus P. \Name{Tannery} (\textit{Recherches sur l’histoire de l’astronomie ancienne,} Paris 1893, p. 306). Hic annus sidereus bene inserviebat ad probandum Chaldaeos multo ante Hipparchum praecessionem annuam aequinoctialium punctorum cognovisse\PrNote{2}{205}{Chaldaei enim habebant annum civilem 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} (365 $\qfrac{1}{4}$), quem veteres quidam tropicum fuisse aiunt. Si ergo annum quoque sidereum 11 vel 12 minutis quam illum maiorem cognovissent, praecessionis cognitio iure iis tribui potuisset. — Sed praecessionem ante Hipparchum ignotam fuisse satis demonstraverunt G. \Name{Schiaparelli}, \textit{Le sfere omocentriche di Eudosso, di Callippo e di Aristotele,} Milano 1875, p. 20-23 (= Pubblicazioni del R. Osservatorio di Brera, Nr. IX), et \Name{Th.–H. Martin} in dissertatione quam infra indicabo.}.

\Name{Letronne} in suis \textit{Nouvelles recherches sur le calendrier égyptien,} mémoire II, § 4, nr. 2, p. 103 sqq. (Mémoires de l’Académie des Inscriptions, t. XXIV, 2\textsuperscript{me} partie, 1864), quamquam numerum 11 minutorum editionis Bononiensis servat, Aegyptios Babyloniosque illos Albatenii putat ipsos esse astrologos LII capitis. Postea, p. 110, scribit: « Maintenant il est clair que la rétrogradation de 1 degré en 80 ans\PrNote{3}{205}{Est praecessio annua iuxta astrologos de quibus in LII capite \Name{al-Battānī} loquitur. } donne un arc annuel de 40″, parcouru en 16\textsuperscript{\textit{m}} 19\textsuperscript{\textit{s}} de temps. Si nous ajoutons 16\textsuperscript{\textit{m}} à l’année tropique qu’Hipparque et Ptolémée ont conclu de leurs observations $=$ 365 jours 5 heures 55\textsuperscript{\textit{m}}, nous avons la fameuse année sidérale d’Albatégni, de 365 jours 6 heures 11\textsuperscript{\textit{m}}. Il est à remarquer que c’est la même opération qui avait donné à Regiomontanus et à Purbach leur année sidérale si exacte de 365 jours, 6 heures 9\textsuperscript{\textit{m}} 12\textsuperscript{\textit{s}}. Ils l’ont obtenue, disent–ils, dans l’hypothèse de la trépidation de l’astronome arabe Thebit..... Les anciens Égyptiens, comme les Chaldéens, sont tout à fait désintéressés dans la question. Nous n’avons ici qu’une rêverie astrologique postérieure à l’un des deux astronomes grecs, sinon à tous les deux ».

Nec aliter sentit \Name{Th.–H. Martin}, \textit{Mémoire sur cette question: La précession des} \textit{équinoxes a–t–elle été connue des Égyptiens ou de quelque autre peuple avant Hipparque?} (Mémoires présentés par divers savants à l’Académie des Inscriptions, 1\textsuperscript{ere} série: sujets divers, t. VIII, 1\textsuperscript{ere} partie, 1869); nam, in cap. II, § 3, p. 369–372, omnia quae Letronne scripsit vera putat, et, p. 372, annum sidereum illum astrologis Alexandrinis tribuit, qui inter Hipparchum et Ptolemaeum vixissent atque trepidationem fixarum professi essent.

\Nal{206}Ratiocinatio tamen \Name{Letronniana} tota ab errore calculi pendet, quem \Name{Martin} non animadvertit\PrNote{1}{206}{\Name{Martin} autem al-Battānī tantum ex iis quae \Name{Letronne} refert cognovit; ambo, ut in adnotationibus ad LII caput videbimus, Albatenio quaedam tribuunt quae ille nunquam dixit.}. Nam 1° (seu 3600″) per 80 annos divisus arcum annuum efficit 45 secundarum, non 40″. Solis motus diurnus apud Ptolemaeum est 0° 59′ 8″ seu 3548″; quae, per 45″ divisa, indicant arcum 45″ percurri fractione diei 78,844..... Minuta temporis quae dies complectitur, scilicet 1440\textsuperscript{\textit{m}}, per 78,84 dividantur; provenient 18\textsuperscript{\textit{m}},264..... vel 18\textsuperscript{\textit{m}} 16\textsuperscript{\textit{s}} fere, non 16\textsuperscript{\textit{m}} 19\textsuperscript{\textit{s}} ut Letronne habet. Hoc temporis spatium addatur anno tropico Ptolemaei; invenietur 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 55\textsuperscript{\textit{m}} $+$ 18\textsuperscript{\textit{m}} 16\textsuperscript{\textit{s}} $=$ 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 13\textsuperscript{\textit{m}} 16\textsuperscript{\textit{s}}, quod ab anno sidereo apud al–Battānī memorato (qualiscumque lectio, 12\textsuperscript{\textit{m}} codicis vel 11\textsuperscript{\textit{m}} fere Platonis, pro bona recipiatur) differt.

Omnia itaque quae \Name{Letronne} et \Name{Martin} de talis anni origine scribunt reiicienda esse puto. Restat ut inquiramus an longitudo anni solaris quam al–Battānī et al–Wānsharīshī (secundum al–Ǵādirī) Aegyptiis Babyloniisque tribuunt (al–Battānī quoque astrologis theoriae trepidationis asseclis), alibi etiam memoretur.

Astronomi Indici annum sidereum cognoscunt, qui ab antea memorato tantum ob secundas temporis additas differt. Habent enim cyclos, quos \textit{yuga} vocant, aliquot annorum millia complectentes, et quibus certum dierum numerum tribuunt; annos unius \textit{yuga} per dierum numerum dividendo, longitudo anni facile deducitur. Indicorum annorum tabulam sumo e J. \Name{Burgess}, \textit{Notes on Hindu Astronomy and the history of our knowledge of it} (in Journal of the R. Asiatic Society of Great Britain, New Series, t. XXV, 1893, p. 722); aetatem librorum secundum G. \Name{Thibaut}, \textit{Astronomie, Astrologie und Mathematik} [\textit{der Inder}], Strassburg 1899 (= Grundriss der indo–arischen Philologie, begründet von G. Bühler, fortgesetzt von F. Kielhorn, t. III, fasc. 9) indico:
\begin{LBlock}{13.7mm}{54.4mm}
\par\noindent\hspace*{15.69mm}\rule{115.89mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{15.69mm}\rule{115.89mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-1mm]{.4pt}{13.78mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.78mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.78mm][c]{42.21mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Nomen libri}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.78mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.78mm][c]{34.15mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Aetas post christum}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.78mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.78mm][c]{28.84mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Anni longitudo}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.78mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.78mm}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{115.89mm}{0.8pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{3.74mm}\hspace{1.2pt}\rule{.4pt}{3.74mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{1.5mm}\rule{.4pt}{3.74mm}\hspace{1.5mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{3.74mm}\hspace{1.5mm}\hspace{28.84mm}\hspace{1.5mm}\rule{.4pt}{3.74mm}\hspace{1.2pt}\rule{.4pt}{3.74mm}\par\nointerlineskip
\par\fontsize{8.28}{12}\selectfont
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Sūrya-Siddhānta\PrMark{2}}}\makebox[3.14mm][l]{\smash{\hspace*{1.50mm}\smash{\raisebox{-46.50pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,52.4pt) -- (0,0);}}}}\makebox[34.15mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{365\rlap{\textsuperscript{\textit{d}}}}\makebox[4.50mm][r]{6\rlap{\textsuperscript{\textit{h}}}}\makebox[6.04mm][r]{12\rlap{\textsuperscript{\textit{m}}}}\makebox[5.45mm][r]{36\rlap{\textsuperscript{\textit{s}}.}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}56}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{3.14mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Parāśara-Siddhānta}}\makebox[3.14mm][l]{\smash{\hspace*{1.50mm}}}\makebox[34.15mm][c]{\smash{\raisebox{-7.43pt}{ante V vel VI saeculum}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{\smash{365}}\makebox[4.50mm][r]{\smash{6}}\makebox[6.04mm][r]{\smash{12}}\makebox[5.45mm][r]{31\rlap{.}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}50}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{3.14mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Pauliśa-Siddhānta}}\makebox[3.14mm][l]{\smash{\hspace*{1.50mm}}}\makebox[34.15mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{\smash{365}}\makebox[4.50mm][r]{\smash{6}}\makebox[6.04mm][r]{\smash{12}}\makebox[5.45mm][r]{\smash{36}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{3.14mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Romaka-Siddhānta}}\makebox[3.14mm][l]{\smash{\hspace*{1.50mm}}}\makebox[34.15mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{\smash{365}}\makebox[4.50mm][r]{\smash{5}}\makebox[6.04mm][r]{\smash{55}}\makebox[5.45mm][r]{\smash{12}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{3.14mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Prior Ārya-Siddhānta}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[34.15mm][c]{\smash{499}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{\smash{365}}\makebox[4.50mm][r]{\smash{6}}\makebox[6.04mm][r]{\smash{12}}\makebox[5.45mm][r]{\smash{30}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Brahma Siddhānta}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[34.15mm][c]{\smash{628}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{\smash{365}}\makebox[4.50mm][r]{\smash{6}}\makebox[6.04mm][r]{\smash{12}}\makebox[5.45mm][r]{\smash{9}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Posterior Ārya-Siddhānta}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[34.15mm][c]{\smash{650-1150}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{\smash{365}}\makebox[4.50mm][r]{\smash{6}}\makebox[6.04mm][r]{\smash{12}}\makebox[5.45mm][r]{36\rlap{.}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}84}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{15.69mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[42.21mm][l]{\smash{\hspace*{1.46mm}Siddhānta-Śiromaṇi}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[34.15mm][c]{\smash{1150}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.29mm][r]{\smash{365}}\makebox[4.50mm][r]{\smash{6}}\makebox[6.04mm][r]{\smash{12}}\makebox[5.45mm][r]{\smash{9}}\makebox[6.56mm][l]{\smash{\hspace*{2.09mm}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{.4pt}{2.0mm}\hspace{1.2pt}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{42.21mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{34.15mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{6.29mm}\hspace{4.5mm}\hspace{6.04mm}\hspace{5.45mm}\hspace{6.56mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.2pt}\rule{.4pt}{2.0mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{15.69mm}\rule{115.89mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{15.69mm}\rule{115.89mm}{.6pt}\par
\end{LBlock}\PrText{2}{206}{In vetustiore libri redactione annus 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} 36\textsuperscript{\textit{s}} exacte fuisse videtur, ut apparet e libro \textit{The Pañchasiddhāntikā, the astronomical work} \textit{of} \Name{Varāha Mihira}, edited with an original commentary in sanskrit and an english translation and introduction by G. \Name{Thibaut} and \Name{Sudhākara} \Name{Dvivedī}, Benares 1889, pag. 5 vers., cap. I, stropha 14. }

Excepto igitur \textit{Romaka–Siddhānta}, qui annum tropicum Ptolemaei praebet, anni omnes Indici (siderei), si secundae negligantur, eandem habent longitudinem quam codex Escurialensis \Nal{207}in hoc capite, codex Escurialensis et Plato in capite LII memorant. Nec obliviscendum est \Name{Varāhamihira}. qui anno 587 Chr. obiit, in suo \textit{Pañcasiddhāntikā} tradidisse calculum mediae et verae longitudinis Solis iuxta vetustam libri \textit{Pauliśa–Siddhānta} redactionem, e quo annus deducitur 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} exacte complectens\PrNote{1}{207}{\textit{Pañchasiddhāntikā,} pag. 14 vers., cap. III, str. 1-3. Alter huius libri locus (p. 5, cap. I, str. 11--13), ubi de anno eiusdem \textit{Pauliśa-Siddhānta} disseritur, tam obscurus est ut interpres Anglicus nullam versionem praebere ausus sit.}.

Arabs \Name{al–Bīrūnī}, \textit{India,} p. 177, 178, 185, 222 textus (= I, 350, 353, 368 et II, 39 vers.), annum Indicum 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} 9\textsuperscript{\textit{s}}, auctoritate libri \textit{Brahma–Siddhānta} inscripti memorat. Notum autem est hunc \textit{Brahma–Siddhānta}, a \Name{Brahmagupta} confectum, iussu khalīfae al– –Manṣūr (754–775 Chr.) Arabice versum seu potius retractatum fuisse, et apud Arabes nomine \textit{as–Sindhind} (ex Indico corrupto) innotuisse; de eo \Name{al–Mas‘ūdī}, \textit{Tanbīh,} p. 221, narrat « annum solarem, secundum Indicum \textit{as–Sindhind,} 365 diebus, quadrante diei, quintaque parte horae, addita $\qfrac{1}{400}$ horae, constare », hoc est 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} 9\textsuperscript{\textit{s}}. Idem patet ex Arabico scriptore (apud \Name{al–Bīrūnī}, \textit{Chron.,} p. 51 text., 60–61 vers.) qui anno Romano 729\textsuperscript{\textit{s}} addebat.

Annus 365\textsuperscript{\textit{g}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} veteribus Persis quoque notus videtur. Omnes fere Arabici scriptores qui de vetusta Persarum chronologia disserunt, narrant Persas annum 365 dierum tantum habuisse; sed quovis 120 anno unum mensem triginta dierum intercalavisse, ut 120 anni illi essent aequales 120 annis 365 $\qfrac{1}{4}$ dierum, nam 120 : 4 $=$ 30; idque usque ad institutum in Persia imperium Arabicum (circiter 650 Chr.); postea vero intercalationem nunquam adhibuisse Quam Arabicam traditionem, viri docti aetatis nostrae alii aliter interpretati sunt; conferantur L. \Name{Ideler}, \textit{Handbuch der mathematischen und technischen Chronologie,} Berlin 1825–26, t. II, p. 540–550; Th. \Name{Benfey} und M. A. \Name{Stern}, \textit{Ueber die Monatsnamen einiger alter Völker, insbesondere der Perser, Cappadocier, Juden und Syrer,} Berlin 1836, p. 140–156; von \Name{Gutschmid}, \textit{Ueber das iranische Jahr} (in Berichte über die Verhandlungen der k. sächsischen Gesellschaft der Wissenschaften zu Leipzig, phil.–hist. Cl., XIV, 1862, p. 1–9); demum, ut me \Name{Schiaparelli} monet, E. W. \Name{West}, \textit{Pahlavi texts translated,} t. V, Oxford 1897 (= Sacred Books of the East, t. XLVII), pag. XLIV–XLVI introductionis, qui originem talis Persici calendarii tempore Darii Hystaspis (circiter 505 ante Chr. n.), solidis argumentis nisus, collocat.

Sed alius quoque Persicus annus, quem docti nuper adducti ignorare videntur, memoratur ab \Name{al–Bīrūnī}, \textit{Chron.,} p. 11 textus, 12-13 vers.: « Persae annum 365 dierum, sine fractionibus, ponebant, eo usque quo, 120 annis elapsis, e quartis diei partibus mensis integer [30 dierum], et ex quintis horae partibus quae quadrantem diei apud eos sequuntur dies integer collectus esset. Qua re anno adiiciebant mensem integrum, omnibus 116 annis perfectis. Hunc Persarum usum sequebantur antiqui incolae [terrarum] Khuwārizm\PrNote{2}{207}{Est regio ab austro lacus Aral, cuius caput nunc Khīva appellatur. In ea natus erat al–Bīrūnī, qui patriae suae instituta libenter memorat.} et Sogdianae, atque omnes qui religionem Persicam profitebantur »\PrNote{3}{207}{Addit postea id non evenisse regnante dynastia Pēshdādica, Persicarum omnium antiquissima. Totus hic locus iisdem verbis, sed nomine al-Bīrūnī omisso, legitur in descriptione Aegypti ab al-Maqrīzī (ob. 27 ramaḍān 845 $=$ 9 Febr. 1442) confecta: \Name{al-Maqrīzī}, \textit{Kitāb al-mawā‘iẓ wa ’l-i‘tibār fī} \textit{dhikr al-khiṭaṭ wa ’l-āthār,} Būlāq 1270 heg., t. I, p. 261. — Alibi \Name{al-Bīrūnī} (\textit{Chron.} p. 43-44 textus, 53-55 vers., et passim) simplicem intercalationem mensis post 120 annos, quae ab anno 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} pendet, memorat.}. Est igitur annus 365 $\qfrac{1}{4}$ dierum $+$ $\qfrac{1}{5}$ horae ($=$ 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}}) quem al–Battānī eadem forma numerali in LII cap. indicat.

Idem \Name{al–Bīrūnī}, \textit{Chron.,} p. 52 textus, 61–62 vers., haec narrat: « Similia\PrNote{4}{207}{De anno Indico antea locutus erat. } exposuit \Nal{208}\Name{Ḥamzah} ibn al–Ḥasan \Name{al–Iṣfahānī}\PrNote{1}{208}{Floruit Baghdād in urbe, in prima dimidia parte IV saec. heg. (X Chr.); e secta virorum \textit{shu‘ūbiyyah} appellatorum fuit, qui in suis historicis et philologicis scriptis demonstrare studebant Persarum genus antiquitate, nobilitate, lingua, moribus et institutis longe Arabicae stirpi praestare. Cfr. I. \Name{Goldziher}, \textit{Muhammedanische Studien,} Halle a. S. 1889––90, t. I, p. 209-212.} in epistula sua de [die] \textit{an–nayrūz}\PrNote{2}{208}{Forma Arabica nominis Persici \textit{nawrōz} « dies novus », quo primus anni dies, in aequinoctio vernali, a Persis vocabatur.}, cum Persis patrocinatur quoad eorum usum anni solaris 365 dierum $+$ 6 horarum $+$ $\qfrac{1}{5}$ $+$ $\qfrac{1}{400}$ horae [$=$ 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} 9\textsuperscript{\textit{s}}] sumendi, cum contra Romani (\textit{ar–Rūm}) fractionem quae sex horas sequitur omittant. Hoc argumento ille nititur quod \Name{Muḥammad ibn Mūsà ibn Shākir} astronomus\PrNote{3}{208}{Obiit mense rabī‘ priore 259 heg. (Ianuario 873 Chr.).} id explicaverit et diligenter investigaverit in quoddam libro suo de anno solari, demonstrationes geometricas exhibens et errores quorumdam antiquorum ostendens. — Sed nos observationes \Name{Muḥammad ibn Mūsà} eiusque fratris \Name{Aḥmad} inspeximus, [invenimusque] eas nonnisi has fractiones minores esse sex horis ostendere. Liber quem [\Name{Ḥamzah}] adducit ille est qui \Name{Thābit ibn Qurrah} tribuitur; \Name{Thābit} enim alumnus fuit huius gentis, et ab ea et ab iis qui ei [genti] ipsius scientiarum [libros] expoliebant, collexit quod in hoc libro legitur\PrNote{4}{208}{Textus al-Bīrūnī mihi parum corruptus nec a \Name{Sachau} in versione bene interpretatus videtur; lego: \AR{اذ كان صنيعــة هولاءِ القـوم ومِن بينهم وممن )ومن \LR{pro}( كان يُهذِّب لهم علومَهم جَمَلَ )وجَمَلَ \LR{pro}( مــا في هذا الكتاب}. — « Gens » est familia filiorum Mūsà ibn Shākir, e quibus Muḥammad et Aḥmad supra memorati; mathematicarum scientiarum peritissimi, multorumque librorum auctores, summam et diligentiam et liberalitatem disciplinis promovendis impenderunt. Multum faverunt Thābit ibn Qurrah, qui mense ṣafar 288 (Februario 901) obiit. Cf. \Name{Suter}, \textit{Die Mathematiker}, nr. 43 (p. 20-21) et 66 (p. 34–38).}. Cuius [libelli] argumentum est demonstrare inaequalitatem et differentiam annorum solarium, cum apogeum [Solis] mobile [ob praecessionem aequinoctiorum] sit; qua re, ad eruendum medium Solis iter in iis, ei opus fuissent revolutiones aequales et motus suis temporibus proportionales; sed tantum ei aequales apparuerunt revolutiones in excentrico, ab excentrici puncto dato ad restitutionem ad idem punctum. Haec revolutio quaesita fractiones [diei] excedentes sex horas complectitur, ut \Name{Ḥamzah} ait; sed annus solaris non appellatur, quoniam annus Solis, ut iam determinavimus, ille est in quo naturae status vel condiciones ad vitam et mortem [rerum omnium] gignendas denuo ut antea erant fiunt ».

Ex iis quae hucusque diximus patet ante Arabum imperium Indos et Persas cognovisse, immo adhibuisse annum sidereum 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} 9\textsuperscript{\textit{s}}, vel 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 12\textsuperscript{\textit{m}} tantum, quae est quantitas ab \Name{al–Battānī} in hoc capite (lectione codicis et \Name{al–Wānsharīshī} vel potius \Name{al–Ǵādirī} recepta) Aegyptiis Babyloniisque tributa, in LII autem capite astrologis quibusdam qui ante Ptolemaeum floruissent.

Si in tam obscuris quaestionibus coniecturam proponere licet, notitiam \Name{al–Battānī} veram suspicor. \Name{Babylonii} illi (a quibus probabiliter \Name{astrologi} LII capitis non differunt) tunc essent Chaldaei, Hipparcho aequales vel parum posteriores, qui ex observationibus per tot saecula diligenter factis, talem annum sidereum deducere potuissent. Recentissimae investigationes satis demonstrant Chaldaeorum scientiam astronomicam et astrologicam etiam Hellenismi temporibus viguisse et vetustas observationes non praetermisisse; qua re praeter Graecam astronomiam nobis a Ptolemaeo traditam, aliam eodem tempore exstitisse in Mesopotamia, cuius fragmenta laterculi inscriptionibus cuneatis praediti servant\PrNote{5}{208}{Cfr. quae e laterculis, Hipparcho non posterioribus, deducere potuit F. X. \Name{Kugler}, \textit{Die} \textit{babylonische Mondrechnung. Zwei Systeme der} \textit{Chaldäer über den Lauf des Mondes und der Sonne.} Freiburg i. Br. 1900. }. Babylonius equidem, ut \Nal{209}me \Name{Schiaparelli} monet, erat \Name{Seleucus} ille, qui, \Name{Pseudo–Plutarcho} teste (\textit{De placitis philosophorum,} II, 1), post Aristarchum ausus est systema heliocentricum et infinitatem mundi docere\PrNote{1}{209}{Cfr. G. \Name{Schiaparelli}, \textit{I precursori di} \textit{Copernico nell’antichità,} Milano 1873, pag. 35-36 et 51 (= Pubblicazioni del R. Osservatorio di Brera, Nr. III). Seleucus ante Hipparchum fuit.}. A scientia Chaldaeo–hellenistica provenire videntur multa, praesertim observationis data, quae apud Indicos astronomos leguntur et cum doctrinis Almagesti non congruunt. Qua re haud mirum esset Chaldaeos initio aerae Christianae annum sidereum illum docuisse Indos et Persas, qui parum observationibus caelestibus exactis incubuisse videntur\PrNote{2}{209}{Duae tantum observationes Persicae, inter Ptolemaeum et hegiram, mihi notae sunt, quas \Name{Ibn} \Name{Yūnus}, cap. VIII (apud \Name{Caussin}, p. 234) refert; altera anno fere 470 Chr., altera 630 circiter, ad longitudinem apogei solaris determinandam. An verae fuerint observationes incertum habeo.}. Et re vera Babyloniis, IV et III saec. ante Chr., annum sidereum 365\textsuperscript{\textit{d}}, 25953 $=$ 365\textsuperscript{\textit{d}} 6\textsuperscript{\textit{h}} 13\textsuperscript{\textit{m}} 43\textsuperscript{\textit{s}}, 4 notum fuisse ostendit \Name{Kugler} p. 91 (apud quem nunc corrigantur quae de Albatenio p. 92 ait).
\ComPar{A27b}{b}{\Go{la-n40}{Pag. 40, l. 29—pag. 41, l. 2}.}{}

« \textit{Sed Ptolemaeus ait eos} » etc. — \Name{Ptolemaeus} nullo loco annum illum Aegyptiorum et Babyloniorum memorat; sed in \textit{Almag.} III, 2 (ed. Halma, t. I, p. 151–152) considerationes, quas \Name{al–Battānī} refert, de anno solari qui e restitutionibus Solis ad eandem stellam fixam aut inerrantem deduci non potest, leguntur.

Verba « \textit{qua re de motu Solis non dubitavit} » etc., significare mihi videntur Hipparchum tamen tales in motu Solis inaequalitates non invenisse, ut necessarium putaret, ad eas repraesentandas, Soli tertium circulum praeter eclipticam et excentricum (aut epicyclum) tribuere. \Name{Al–Battānī} puto hunc \textit{Almagesti} locum, ubi de praecessione fixarum ab Hipparcho observata disseritur, in animo habuisse: « Hoc eum [Hipparchum scilicet] maxime in dubitationem illam impellit, e restitutionibus Solis ad puncta solstitialia et aequinoctialia deduci tempus anni minus 365 $\qfrac{1}{4}$ diebus, at e restitutionibus ad stellas fixas maius. Unde coniicit sphaeram quoque stellarum fixarum ad sequentia signa [i. e. in orientem versus] tardissime progredi, sicut et planetae moventur in partem primo motui [Caeli] contrariam, perpendiculariter ad circulum qui per utrosque aequatoris et eclipticae polos transit » (\textit{Almag.} III, 2, ed. Halma t. I, p. 151).
\ComPar{A27c}{c}{\Go{la-n42}{Pag. 42, l. 6–8}.}{}

\textit{Observatio aequinoctii autumni.} — Quoniam \Name{al–Battānī} usum indictionum Byzantinarum sequitur, initium anni Romani primo die Septembris ponendo, dies XIX aylūl 1194 post Dhū ’l–qarnayn erit dies XIX Septembris anni 882 Chr., non anni 883. Cum hoc convenit dies VIII Pachōn, si ad annos vagos (sine intercalatione) aerae Nabonassaris referatur\PrNote{3}{209}{Non ad annos fixos (365 dierum, cum intercalatione Iuliana) aerae Aegyptio-copticae in XXXII capite aliasque memoratae, aut aerae Diocletiani vel Martyrum; ambae XXIX die Augusti incipiunt, qua re VIII dies Pachōn fit III Maii. Aeram Nabonassaris al-Battānī voluisse ex hoc ipso patet, quod in textu Arabico mensem \textit{bākhūn} appellat, iuxta Graecum \Gr{παχώμ}, non iuxta Arabicum \textit{bashans}. Al-Battānī ceterique Arabes menses Coptorum ad formam Graecam (e Copto Memphitico ortam) indicant quando aera Nabonassaris utuntur, ad formam Arabicam (e Copto Thebano) quando aeras Augusti aut Diocletiani adhibent. Similiter parum antea, ubi observationes Ptolemaicas aequinoctiorum refert, \textit{atūr} (\Gr{ἀϑύρ}) et \textit{fārmūth} (\Gr{φαρμουϑί}) pro \textit{hatūr} et \textit{barmūdhah}, quae in XXXII capite (p. 67) leguntur. }. Ab epocha aerae Nabonassaris (26 Febr. 748 ante Chr. nat.) usque ad initium anni 882 Christi, 748 $+$ 881 $=$ 1629 anni Iuliani vel Romani elapsi sunt, seu 1629 anni vagi $+$ $\dfrac{1629}{4}$ dies $=$ \Nal{210}$=$ 1630 anni vagi $+$ 42 dies. Primus dies mensis thōt regressus est ergo 42 diebus (praeter annum vagum integrum) respectu 26 Februarii; qua re 1 thōth 1631 Nabonassaris $=$ 15 Ianuarii 882, et 8 pachōn (qui est CCXLVIII dies anni Aegyptii) $=$ 19 Septembris 882.

Restat ut inquiramus quo modo intelligenda sint verba « 4 $\qfrac{3}{4}$ horis ante Solis ortum diei XIX aylūl », quae, iuxta astronomicam diei supputandi rationem (a meridie scilicet), 19 Sept., 13\textsuperscript{\textit{h}} 15\textsuperscript{\textit{m}} indicarent. Si al–Battānī hoc loco diem astronomicum voluisset, horam ad meridiem, non ad ortum Solis retulisset; verisimile est igitur diem civilem Moslimicum, qui a Solis occasu incipit, auctorem in animo habuisse. Observatio ergo fuit horis antemeridianis diei civilis XIX, a cuius meridie tantum dies XIX astronomicus incipit; et quoniam aequinoctii tempore dies noctesque coaequantur, tempus datum erit 18 Sept. 882, 13\textsuperscript{\textit{h}} 15\textsuperscript{\textit{m}} medii temporis ar–Raqqah, iuxta astronomicum usum. — Haec interpretatio certissima fit ex intervallo 743 annorum vagorum, 178 dierum, 17\textsuperscript{\textit{h}} 36\textsuperscript{\textit{m}} fere quod al–Battānī statuit elapsum esse inter suam et Ptolemaei observationem, distantia longitudinali horaria inter Alexandriam et ar–Raqqah $\qfrac{2}{3}$ horae constituta. Fuit enim observatio
\LDisp{}{Ptolemaei: 25 Sept. 139, 19\textsuperscript{\textit{h}} medii temp. Alexandriae $=$ 19\textsuperscript{\textit{h}} 40\textsuperscript{\textit{m}} ar–Raqqah}
\LDisp{}{al–Battānī: 18 Sept. 882,\qquad 13\textsuperscript{\textit{h}} 15\textsuperscript{\textit{m}} ar–Raqqah;}

\noindent intervallum ergo: (882–139) anni Iuliani $-$ (25–18) dies $-$ (19\textsuperscript{\textit{h}} 40\textsuperscript{\textit{m}} $-$ 13\textsuperscript{\textit{h}} 15\textsuperscript{\textit{m}}) horae $=$
\LCenter{$=$ 743 anni Iuliani $-$ 7 dies $-$ 6\textsuperscript{\textit{h}} 25\textsuperscript{\textit{m}} $=$ 742 anni Iuliani $+$ 358 dies $-$ 6\textsuperscript{\textit{h}} 25\textsuperscript{\textit{m}}.}

Ab anno 139 ad 882 Chr., 186 anni bisextiles fuerunt; intervallum igitur:
\LCenter{742 anni vagi $+$ (358 $+$ 186) dies $-$ 6\textsuperscript{\textit{h}} 25\textsuperscript{\textit{m}} $=$ 743 anni vagi $+$ 179 dies $-$ 6\textsuperscript{\textit{h}} 25\textsuperscript{\textit{m}} $=$}
\LCenter{$=$ 743 anni vagi $+$ 178 dies $+$ 17\textsuperscript{\textit{h}} 35\textsuperscript{\textit{m}},}

\noindent ut al–Battānī habet.

Observatio Albateniana fuit igitur 882 Sept. 18, 13\textsuperscript{\textit{h}} 15\textsuperscript{\textit{m}} medii temporis ar–Raqqah.

E tabulis R. \Name{Schram} (\textit{Hilfstafeln für Chronologie,} in Denkschriften d. k. k. Akademie der Wissenschaften zu Wien, mathem. Classe, 1882, t. XLV) cognoscitur anno 882 Chr. aequinoctium autumnum evenisse die 18 Septembris, 11\textsuperscript{\textit{h}} 49\textsuperscript{\textit{m}} medii temporis urbis Greenwich. Iuxta observationes astronomicas a \Name{Chesney} anno 1835 institutas, longitudo ar–Raqqah est 39° 3′ 57″ E. Gr., in tempore 2\textsuperscript{\textit{h}} 36\textsuperscript{\textit{m}}; itaque hora Albateniana observationis respondet 13\textsuperscript{\textit{h}} 15\textsuperscript{\textit{m}} $-$ 2\textsuperscript{\textit{h}} 36\textsuperscript{\textit{m}} $=$ 10\textsuperscript{\textit{h}} 39\textsuperscript{\textit{m}} medii temporis Grenovicensis. Al–Battānī igitur aequinoctium observavit 1\textsuperscript{\textit{h}} 10\textsuperscript{\textit{m}} ante verum temporis momentum quod e tabulis Schram deducitur.

[Optima, si instrumenta astronomica illius aetatis consideremus, est observatio Albateniana censenda. Triquetro, aut quadrante murali, quae in ultimo libri capitis describuntur, aut fortasse praealto gnomone accuratissime constructo, procul dubio al–Battānī usus est ad altitudinem meridianam Solis die ante et post aequinoctium metiendam; proportione inter duas mensuras facta, supputare potuit temporis momentum inter duos meridies illos, in quo altitudo meridiana Solis aequata esset altitudini aequatoris caelestis (seu, ut passim al–Battānī dicit, altitudini initii Arietis) in urbe ar–Raqqah ($=$ 90° $-$ latit. urbis). Similiter hodierni quoque astronomi operantur. — \textsc{Schiaparelli}.]
\ComPar{A27d}{d}{\Go{la-n42}{Pag. 42, l. 9–21}.}{}

\textit{Longitudinem anni} plerumque astronomi Arabici determinaverunt suas observationes cum Ptolemaei comparando. \Name{Ibn Yūnus}, cap. V (apud \Name{Caussin}, p. 158) tamen dicit melius esse differentiam aequinoctiorum repertam per intervallum post observationes Hipparchi dividere.

\Name{Ibn Yūnus}, in introductione et V capite (apud \Name{Caussin}, p. 56 et p. 150 sqq.), motum \Nal{211}medium Solis in 365 diebus iuxta astronomos Arabicos, Albatenio vetustiores aut eiusdem aetatis, hoc modo refert:

\LHang \Name{Aḥmad an–Nahāwandī} al–ḥāsib, in urbe Susianae Ǵundīsābūr (hodie Shāhābād), observationibus ineunte IX Christi saeculo factis, et intervallum temporis post Hipparchum dividendo (cap. V, \Name{Caussin} 156–158)\EndVal{359° 45′ 40″ 40‴.}

\LHang \Name{Astronomi khalīfae al–Ma’mūn} (Yaḥyà ibn Abī Manṣūr, al–‘Abbās ibn Sa‘īd al–Ǵawharī, Sanad ibn ‘Alī aliique), in specula ash–Shammāsiyyah\PrNote{1}{211}{Nomen portae et regionis urbanae prope Tigridis sinistram ripam, in extrema parte boreali urbis; M. \Name{Streck}, \textit{Die alte Landschaft Babylonien nach den Arabischen Geographen,} Leiden 1900 seqq., p. 133-35; G. \Name{Le Strange}, \textit{Baghdad during} \textit{the Abbasid Caliphat,} Oxford 1900, p. 169-176.}, in urbe Baghdād, anno 214 heg. (10 Mart. 829—26 Febr. 830), 198 Iezdegerdis (inc. 28 Apr. 829), intervallum post Ptolemaeum dividendo\PrNote{2}{211}{In introductionis loco quodam (p. 56 \Name{Caussin}) secundae sunt 44″ \AR{مد}, sed alibi (p. 74 et 232) 45″ \AR{مه}. },\EndVal{359° 45′ 45″ 14‴ 24\textsuperscript{IV},}

\LHang \Name{Astronomi eiusdem khalīfae} (Sanad ibn ‘Alī, Khālid ibn ‘Abd al–Malik al–Marwarrūdhī, ‘Alī ibn ‘Īsà aliique), Damasci in urbe, anno 217 heg. (6 Febr. 832—25 Ian. 833), 201 Iezdegerdis (inc. 27 Apr. 832)\EndVal{359° 45′ 46″ 33‴ 50\textsuperscript{IV} 43\textsuperscript{V}.}

\LHang Filii \Name{Mūsà ibn Shākir}, priore dimidia parte IX Chr. saeculi (cap. V, \Name{Caussin} p. 150)\EndVal{359° 45′ 39″ 58‴ 2\textsuperscript{IV}.}

\LHang \Name{Aḥmad} filius \Name{Mūsà ibn Shākir}, in tabulis anni 220 Iezdegerdis (inc. 23 Apr. 851)\EndVal{359° 45′ 40″.}

\LHang \Name{Muḥammad ibn Aḥmad as–Samarqandī}, anno 234 Iezdegerdis (inc. 19 Apr. 865), in urbe Samarqand (Maracandae)\EndVal{359° 45′ 39″ 58‴ (var. 48‴).}

\LHang \Name{Banū Amāǵūr}, qui eadem floruerunt qua al-Battānī aetate (cap. V, \Name{Caussin}, p. 152)\EndVal{359° 45′ 39″ 45‴.}

\Name{Ḥabash} in suo astronomiae libro (fol. 157,r.) narrat partem excedentem revolutionis (\textit{faḍl ad–dawr}), scilicet quantitatem (gradibus expressam) qua Solis totus ambitus 365 dies excedit, inventam esse ab astronomis khalīfae al–Ma’mūn:
\LTab{@{}l@{\hskip .75em}l@{\hskip .75em}r@{}}{in specula ash–Shammāsiyyah & 86° 43′ 39″ 36‴ & 47\textsuperscript{IV} \\
Damasci in urbe & 86° 41′ 25″ 14‴ & 9\textsuperscript{IV} \\}
\LDisp{}{a \Name{Yaḥyà ibn Abī Manṣūr}\qquad 86° 35′ 13″ 46‴}

In tabulis suis \Name{Ḥabash} primam quantitatem recepit, rotunde scribens 86° 43′ 39″ 37‴, vel, gradibus in tempus conversis, 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 54\textsuperscript{\textit{s}} 36\textsuperscript{\textit{t}}. Si partes excedentes revolutionis in horas convertantur et 365 diebus addantur, longitudo anni tropici colligitur, iuxta
\LTab{@{}l@{\hskip .75em}l@{\hskip .75em}l@{\hskip .75em}l@{\hskip .75em}l@{}}{observationem ash–Shammāsiyyah & 365\textsuperscript{\textit{d}} & 5\textsuperscript{\textit{h}} & 46\textsuperscript{\textit{m}} & 54\textsuperscript{\textit{s}}.640870 \\
observationem Damascenam & 365 & 5 & 46 & 45.682388 \\
\Name{Yaḥyà ibn Abī Manṣūr} & 365 & 5 & 46 & 20.917777 \\
tabulas \Name{Ḥabash} & 365 & 5 & 46 & 54.6 \\}

Motus medius in 365 diebus, iuxta tabulas \Name{Ḥabash} (fol. 29,v.), 359° 45′ 45″ 15‴ 27\textsuperscript{IV} 5\textsuperscript{V}; in die 0° 59′ 8″ 20‴ 35\textsuperscript{IV} 25\textsuperscript{V} 0\textsuperscript{VI}.

Astronomi hodierni longitudinem anni tropici Solis 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 48\textsuperscript{\textit{m}} 47\textsuperscript{\textit{s}},5 (= 365,2422166) faciunt; motum medium in 365 diebus 359° 45′ 40″,523, in die 0° 59′ 8″,3302.
\ComHead{Ad caput XXVIII}{A28}{\Nal{212}}{Ad caput XXVIII.}
\ComPar{A28a}{a}{\Go{la-n43}{Pag. 43, l. 11-20}.}{}

\textit{Temporis intervalla inter aequinoctia et solstitia.} E multis suis observationibus deduxit:
\begin{LBlock}{11.8mm}{33.0mm}
\DL{\mbox{}\rlap{\hspace*{13.82mm}\smash{\rlap{ab aequin. vernali ad solstitium aestivum: parum minus quam}}}\rlap{\hspace*{117.14mm}\smash{\rlap{93\textsuperscript{\textit{d}}}}}\rlap{\hspace*{123.34mm}\smash{\rlap{14\textsuperscript{\textit{h}}\PrMark{1}}}}}
\DL{\mbox{}\rlap{\hspace*{13.82mm}\smash{\rlap{ab aequin. autumno ad aequin. vernale:}}}\rlap{\hspace*{96.47mm}\smash{\rlap{fere}}}\rlap{\hspace*{115.12mm}\smash{\rlap{178}}}\rlap{\hspace*{122.88mm}\smash{\rlap{14 $\qfrac{1}{2}$}}}}
\DL{\mbox{}\rlap{\hspace*{13.82mm}\smash{\rlap{ab aequin. vernali ad aequin. autumnum:}}}\rlap{\hspace*{96.47mm}\smash{\rlap{fere}}}\rlap{\hspace*{115.05mm}\smash{\rlap{186}}}\rlap{\hspace*{122.95mm}\smash{\rlap{14 $\qfrac{1}{2}$ $+$ $\qfrac{1}{4}$}}}}
\par\vspace{2.15mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{114.75mm}\rule{32.56mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.80mm}
\DL{\mbox{}\rlap{\hspace*{84.37mm}\smash{\rlap{quorum summa:}}}\rlap{\hspace*{114.11mm}\smash{\rlap{365\textsuperscript{\textit{d}}}}}\rlap{\hspace*{124.00mm}\smash{\rlap{5\textsuperscript{\textit{h}} $\qfrac{1}{4}$ fere.}}}}
\end{LBlock}\PrText{1}{212}{In supputatione pag. 44, l. 5, manifeste 93\textsuperscript{\textit{d}} 13\textsuperscript{\textit{h}} 53\textsuperscript{\textit{m}},5 delegit; nam eo temporis intervallo statuit Solem percurrisse 92° 14′ 10″, pro 92° 14′ 26″, quae, iuxta tabulas Albatenianas, respondent 93\textsuperscript{\textit{d}} 14\textsuperscript{\textit{m}}.}

Annum tropicum, in XXVII cap., pag. 42, statuerat complecti 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}}; ergo differentia 31\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}} fere.

[Mirum est tam parvam differentiam \Name{al–Battānī} invenisse in summa duorum intervallorum, quorum quodque determinatur observando duo tempora aequinoctialia; nam in his observationibus incertitudo plurium horarum facillima erat. Multo quidem difficilior observatio solstitii, in qua error dimidii diei haud nimius censendus fuisset temporibus al–Battānī. In supputatione sua igitur felicissima fortuna adiutus est, aut potius multis iisque optimis sui et aliorum observationibus uti ei licuit. Prope solstitia paucis tantum secundis arcus declinatio Solis in die mutatur; et quoniam observationibus determinandum est temporis momentum quo declinatio maxima evadit, facile intelligitur quam arduum hoc opus esset veteribus astronomis, etsi umbris longorum gnomonum uterentur. Duodecim horis ante et post solstitium declinatio Solis nonnisi 3 $\qfrac{1}{2}$ secundis minor est quam tempore solstitii; qua re haud raro \Name{Graeci} die integro vel amplius erraverunt in his temporibus solstitialibus determinandis. — Ceterum animadvertendum est errorem 31 minutorum, qui in calculo Albateniano apparuit, minimi esse momenti in hoc problemate; Sol enim, eo temporis spatio, paulo amplius 1′ in ecliptica percurrit, quod tunc erat limes quantitatum negligendarum. — \textsc{Schiaparelli}.]

Ut diligentia observationum appareat dabo nunc vera intervalla pro annis 882\PrNote{2}{212}{Quo anno, ut ipse cap. XXVII, p. 42, narrat, aequinoctium autumnum observavit. } et 883 Chr. supputata ad tempus medium Grenovicense, auxilio tabularum R. \Name{Schram}, \textit{Hilfstafeln} \textit{für Chronologie} (Denkschriften der kais. Akademie der Wissenschaften zu Wien, mathem. Cl., 1882, t. XLV):
\begin{LBlock}{9.8mm}{40.2mm}
\par\noindent\hspace*{11.85mm}\rule{124.95mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{11.85mm}\rule{124.95mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{11.85mm}\rule[-1mm]{.4pt}{13.16mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.16mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][13.16mm][c]{23.28mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{13.16mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][13.16mm][c]{49.82mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Anno 882}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{13.16mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][13.16mm][c]{50.16mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Anno 883}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{13.16mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.16mm}}
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{124.95mm}{0.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{.4pt}{3.67mm}\hspace{1.2pt}\rule{.4pt}{3.67mm}\hspace{0.0mm}\hspace{23.28mm}\hspace{0.0mm}\rule{.4pt}{3.67mm}\hspace{0.0mm}\hspace{49.82mm}\hspace{0.0mm}\rule{.4pt}{3.67mm}\hspace{0.0mm}\hspace{50.16mm}\hspace{0.0mm}\rule{.4pt}{3.67mm}\hspace{1.2pt}\rule{.4pt}{3.67mm}\par\nointerlineskip
\par\fontsize{8.28}{12}\selectfont
\DL{\hspace*{11.85mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[23.28mm][l]{\smash{\hspace*{2.90mm}aeq. vern.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.88mm][r]{\smash{74\textsuperscript{\textit{d}},9046}}\makebox[4.81mm][c]{\smash{$=$}}\makebox[3.28mm][r]{\smash{15}}\makebox[9.63mm][l]{\smash{\hspace*{1.43mm}Mart.}}\makebox[3.66mm][r]{21\rlap{\textsuperscript{\textit{h}}}}\makebox[5.34mm][r]{42\rlap{\textsuperscript{\textit{m}},}}\makebox[7.22mm][l]{\smash{\hspace*{2.69mm}6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[16.48mm][r]{\smash{75\textsuperscript{\textit{d}},1470}}\makebox[4.85mm][c]{\smash{$=$}}\makebox[3.17mm][r]{\smash{16}}\makebox[9.73mm][l]{\smash{\hspace*{1.54mm}Mart.}}\makebox[3.45mm][r]{3\rlap{\textsuperscript{\textit{h}}}}\makebox[5.02mm][r]{31\rlap{\textsuperscript{\textit{m}},}}\makebox[7.44mm][l]{\smash{\hspace*{3.07mm}7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{23.28mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{15.88mm}\hspace{4.81mm}\hspace{3.28mm}\hspace{9.63mm}\hspace{3.66mm}\hspace{5.34mm}\hspace{7.22mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{16.48mm}\hspace{4.85mm}\hspace{3.17mm}\hspace{9.73mm}\hspace{3.45mm}\hspace{5.02mm}\hspace{7.44mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\par\nointerlineskip
\DL{\hspace*{11.85mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[23.28mm][l]{\smash{\hspace*{2.90mm}solst. aest.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.88mm][r]{\smash{168, 4195}}\makebox[4.81mm][c]{\smash{$=$}}\makebox[3.28mm][r]{\smash{17}}\makebox[9.63mm][l]{\smash{\hspace*{1.43mm}Iun.}}\makebox[3.66mm][r]{\smash{10}}\makebox[5.34mm][r]{4\rlap{,}}\makebox[7.22mm][l]{\smash{\hspace*{2.69mm}1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[16.48mm][r]{\smash{168, 6580}}\makebox[4.85mm][c]{\smash{$=$}}\makebox[3.17mm][r]{\smash{17}}\makebox[9.73mm][l]{\smash{\hspace*{1.54mm}Iun.}}\makebox[3.45mm][r]{\smash{15}}\makebox[5.02mm][r]{\smash{46}}\makebox[7.44mm][l]{\smash{\hspace*{3.07mm}5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{23.28mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{15.88mm}\hspace{4.81mm}\hspace{3.28mm}\hspace{9.63mm}\hspace{3.66mm}\hspace{5.34mm}\hspace{7.22mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{16.48mm}\hspace{4.85mm}\hspace{3.17mm}\hspace{9.73mm}\hspace{3.45mm}\hspace{5.02mm}\hspace{7.44mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\par\nointerlineskip
\DL{\hspace*{11.85mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[23.28mm][l]{\smash{\hspace*{2.90mm}aeq. aut.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.88mm][r]{\smash{261, 4923}}\makebox[4.81mm][c]{\smash{$=$}}\makebox[3.28mm][r]{\smash{18}}\makebox[9.63mm][l]{\smash{\hspace*{1.43mm}Sept.}}\makebox[3.66mm][r]{\smash{11}}\makebox[5.34mm][r]{48\rlap{,}}\makebox[7.22mm][l]{\smash{\hspace*{2.69mm}9}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[16.48mm][r]{\smash{261, 7360}}\makebox[4.85mm][c]{\smash{$=$}}\makebox[3.17mm][r]{\smash{18}}\makebox[9.73mm][l]{\smash{\hspace*{1.54mm}Sept.}}\makebox[3.45mm][r]{\smash{17}}\makebox[5.02mm][r]{39\rlap{,}}\makebox[7.44mm][l]{\smash{\hspace*{3.07mm}8}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{23.28mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{15.88mm}\hspace{4.81mm}\hspace{3.28mm}\hspace{9.63mm}\hspace{3.66mm}\hspace{5.34mm}\hspace{7.22mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{16.48mm}\hspace{4.85mm}\hspace{3.17mm}\hspace{9.73mm}\hspace{3.45mm}\hspace{5.02mm}\hspace{7.44mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\par\nointerlineskip
\DL{\hspace*{11.85mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[23.28mm][l]{\smash{\hspace*{2.90mm}solst. hiem.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.88mm][r]{\smash{350, 6147}}\makebox[4.81mm][c]{\smash{$=$}}\makebox[3.28mm][r]{\smash{16}}\makebox[9.63mm][l]{\smash{\hspace*{1.43mm}Dec.}}\makebox[3.66mm][r]{\smash{14}}\makebox[5.34mm][r]{45\rlap{,}}\makebox[7.22mm][l]{\smash{\hspace*{2.69mm}2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[16.48mm][r]{\smash{350, 8579}}\makebox[4.85mm][c]{\smash{$=$}}\makebox[3.17mm][r]{\smash{16}}\makebox[9.73mm][l]{\smash{\hspace*{1.54mm}Dec.}}\makebox[3.45mm][r]{\smash{20}}\makebox[5.02mm][r]{35\rlap{,}}\makebox[7.44mm][l]{\smash{\hspace*{3.07mm}4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{23.28mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{15.88mm}\hspace{4.81mm}\hspace{3.28mm}\hspace{9.63mm}\hspace{3.66mm}\hspace{5.34mm}\hspace{7.22mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{0.0mm}\hspace{16.48mm}\hspace{4.85mm}\hspace{3.17mm}\hspace{9.73mm}\hspace{3.45mm}\hspace{5.02mm}\hspace{7.44mm}\hspace{0.0mm}\rule{.4pt}{0.98mm}\hspace{1.2pt}\rule{.4pt}{0.98mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{.4pt}{2.00mm}\hspace{1.2pt}\rule{.4pt}{2.00mm}\hspace{0.0mm}\hspace{23.28mm}\hspace{0.0mm}\rule{.4pt}{2.00mm}\hspace{0.0mm}\hspace{15.88mm}\hspace{4.81mm}\hspace{3.28mm}\hspace{9.63mm}\hspace{3.66mm}\hspace{5.34mm}\hspace{7.22mm}\hspace{0.0mm}\rule{.4pt}{2.00mm}\hspace{0.0mm}\hspace{16.48mm}\hspace{4.85mm}\hspace{3.17mm}\hspace{9.73mm}\hspace{3.45mm}\hspace{5.02mm}\hspace{7.44mm}\hspace{0.0mm}\rule{.4pt}{2.00mm}\hspace{1.2pt}\rule{.4pt}{2.00mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{11.85mm}\rule{124.93mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{11.85mm}\rule{124.93mm}{.6pt}\par
\end{LBlock}
\LMark{\Nal{213}}
\begin{LBlock}{18.9mm}{59.1mm}
\DL{\mbox{}\rlap{\hspace*{85.62mm}\smash{\makebox[0pt][c]{\textsc{{\fontsize{8.74}{11}\selectfont Anno 882}}}}}\rlap{\hspace*{115.40mm}\smash{\makebox[0pt][c]{\textsc{{\fontsize{8.74}{11}\selectfont Anno 883}}}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{75.57mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{21.32mm}}$}}}\rlap{\hspace*{104.43mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{22.15mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.16mm}
\DL{\mbox{}\rlap{\hspace*{20.86mm}\smash{\rlap{Ab aequin. vern. ad solst. aest.}}}\rlap{\hspace*{80.53mm}\smash{\llap{93}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{86.39mm}\smash{\llap{12}\rlap{\textsuperscript{\textit{h}}}}}\rlap{\hspace*{92.25mm}\smash{\llap{21}\rlap{\textsuperscript{\textit{m}},}}}\rlap{\hspace*{95.43mm}\smash{\rlap{5}}}\rlap{\hspace*{109.97mm}\smash{\llap{93}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{115.83mm}\smash{\llap{12}\rlap{\textsuperscript{\textit{h}}}}}\rlap{\hspace*{122.01mm}\smash{\llap{15}\rlap{\textsuperscript{\textit{m}},}}}\rlap{\hspace*{124.87mm}\smash{\rlap{8}}}}
\DL{\mbox{}\rlap{\hspace*{20.86mm}\smash{\rlap{Ab aequin. vern. ad aeq. aut.}}}\rlap{\hspace*{80.53mm}\smash{\llap{186}}}\rlap{\hspace*{86.39mm}\smash{\llap{14}}}\rlap{\hspace*{92.25mm}\smash{\llap{6}\rlap{,}}}\rlap{\hspace*{95.43mm}\smash{\rlap{3}}}\rlap{\hspace*{109.97mm}\smash{\llap{186}}}\rlap{\hspace*{115.83mm}\smash{\llap{14}}}\rlap{\hspace*{122.01mm}\smash{\llap{8}\rlap{,}}}\rlap{\hspace*{124.87mm}\smash{\rlap{0}}}}
\DL{\mbox{}\rlap{\hspace*{20.86mm}\smash{\rlap{Ab aequin. aut. ad aeq. vern.}}}\rlap{\hspace*{80.53mm}\smash{\llap{178}}}\rlap{\hspace*{86.39mm}\smash{\llap{15}}}\rlap{\hspace*{92.25mm}\smash{\llap{42}\rlap{,}}}\rlap{\hspace*{95.43mm}\smash{\rlap{5}}}\rlap{\hspace*{109.97mm}\smash{\llap{178}}}\rlap{\hspace*{115.83mm}\smash{\llap{15}}}\rlap{\hspace*{122.01mm}\smash{\llap{40}\rlap{,}}}\rlap{\hspace*{124.87mm}\smash{\rlap{6}}}}
\end{LBlock}

Alias Arabum observationes aequinoctiales et solstitiales, intra annos 830 et 851 Chr. Damasci et Baghdād factas, nobis tradidit \Name{Ibn Yūnus}, cap. IV, apud \Name{Caussin} p. 146–148, et \Name{Delambre} p. 85–86 (ubi, p. 86, l. 1, pro 831 est 851 legendum).
\ComPar{A28b}{b}{\Go{la-n44}{Pag. 44, l. 15}.}{}

\textit{Anomalia,} \Gr{ἀνωμαλία} (\textit{ikhtilāf al–ḥarakah} « variatio, inaequalitas motus ») proprie vocabatur differentia inter longitudinem veram et longitudinem mediam Solis vel planetae. Geometrice, in hypothesi excentrici, erat angulus contentus duabus rectis a centro Solis ad centrum eclipticae seu mundi et centrum excentrici productis; in hypothesi epicycli, angulus effectus duabus rectis ab eclipticae centro ad centrum epicycli et centrum Solis ductis.

Persaepe tamen al–Battānī (ut iam in sequentibus) ceterique Arabes hunc angulum seu hanc differentiam vocant \textit{ta‘dīl} « aequationem »\PrNote{1}{213}{Quam vocem Rudloff et Hochheim, \Name{al-Gaghmīnī} p. 238, 240, 248 et passim, « Rectification » vertunt.}, unde nomen hodiernum astronomicum aequatio centri. Nomine contra anomalia\PrNote{2}{213}{Sed cum de Luna reliquisque planetis agitur, al-Battānī semper fere voce \AR{الحاصّة} \textit{al-ḥāṣṣah} « [motu] contingenti [planetae] » utitur, ut quoque \Name{al-Bīrūnī}, \textit{India} (cfr. adn. Sachau in vers. II, 363); alii voce \AR{الخاصّة} \textit{al-khāṣṣah} « [motu] proprio seu peculiari ».}, ut Graeci saepe et hodierni semper, designant quod rectius \textit{argumentum anomaliae} vel \textit{motum anomalisticum} appellandum esset; scilicet excentrici vel epicycli arcum quem Sol aut planeta ab apogeo usque ad momentum temporis datum percurrerit\PrNote{3}{213}{In hodierna astronomia appellatur \textit{anomalia vera} angulus quem radius vector cum axe maiore orbitae ellipticae efficit.}.

Maximam anomaliam seu maximam aequationem centri Solis \Name{al–Battānī} 1° 59′ 10″ invenit\PrNote{4}{213}{Numerus 1° 58′ qui vulgo fertur (\Name{Delambre} p. 36, R. \Name{Wolf}, \textit{Handbuch,} I, 447, § 206) est error versionis Platonis impressae; cfr. p. 44, adn. 3.}; excentricitatem 2\textsuperscript{\textit{p}} 4′ $\qfrac{3}{4}$, radio excentrici 60 partium sumpto\PrNote{5}{213}{Si radius unius partis sumitur, invenitur
\LDisp{}{$\dfrac{2^{p}\,4'\,45''}{60^{p}}$ $=$ 0.034652766....}

\noindent Ptolemaeus
\LDisp{}{$\dfrac{2^{p}\,29'\,30''}{60^{p}}$ $=$ 0.0415277....}

\noindent repererat; sed, ut calculum commodiorem redderet, fractionem $\qfrac{1}{24}$ $=$ 0.04166.... delegit. Animadvertendum est excentricitatem in hypothesi excentrici idem fere esse quod \textit{duplum} excentricitatis in ellipse Kepleriana; si igitur numeri veterum cum hodiernis comparentur, oportet eos dimidiare, et Albatenio excentricitatem 0.017326, Ptolemaeo 0.0207638... (vel 0.02083....) tribuere. Veteribus excentricitas erat sinus maximae aequationis centri. }. Iuxta Leverrier, qui pro initio anni 1850 maximam centri aequationem 1° 55′ 18″,31 et excentricitatem orbitae solaris (vel potius terrestris) 0,016 771 063 statuit, anno 880 Chr. aequatio 1° 58′ 2″,85, excentricitas 0,017 182 700 esse debebat. — Aliae aequationis quantitates ab auctoribus Albatenio vetustioribus aut coaevis receptae, haec sunt:

\LHang \Name{Hipparchus} et \Name{Ptolemaeus} (\textit{Almag.} III, 4, ed. Halma t. I, p. 188–190)\EndVal{2° 23′}

\noindent Liber Indicus \textit{Sūrya–siddhānta} inscriptus, vers. Burgess et Whitney, p. 220 adnot. (ante V vel VI saec. Chr.)\EndVal{2° 10′ 31″}

\noindent \Nal{214}Astronomi \Name{Khalīfae al–Ma’mūn}, in urbe Baghdād, anno 829 Chr. (\Name{Ibn Yūnus}, introd., apud \Name{Caussin} p. 56)\PrNote{1}{214}{Haec quantitas recepta est in \textit{Tabula Probata.} Perperam alibi \Name{Ibn Yūnus} (cap. VI, apud \Name{Caussin} p. 232 et \Name{Delambre} p. 93) hanc observationem collocat anno sequenti, i. e. 199 Iezdegerdis (inc. 28 Apr. 830), 215 heg. (inc. 27 Febr. 830).}\EndVal{1° 59′}

\LHang Iidem anno 832 Chr., Damasci (\Name{Ibn Yūnus}, l. c.)\EndVal{1° 59′ 51″}

\noindent Tres fratres \Name{Banū Mūsà ibn Shākir} (\Name{Ibn Yūnus}, cap. V, ap. \Name{Caussin}
\begin{LBlock}{5.5mm}{40.3mm}
\DL{\mbox{}\rlap{\hspace*{7.47mm}\smash{\rlap{p. 150 et 152)}}}\rlap{\hspace*{134.47mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{140.08mm}\smash{\llap{0}\rlap{′}}}\rlap{\hspace*{145.70mm}\smash{\llap{50}\rlap{″}}}}
\end{LBlock}

\noindent \Name{Aḥmad}, unus ex iis tribus, pro anno 220 Iezdegerdis, inc. 23 Aprilis 851 Chr. (\Name{Ibn Yūnus}, l. c.)\EndVal{2° 0′ 8″}

\LHang \Name{Ḥabash}, cod. Berolinensis f. 30,r.–32,r.\EndVal{1° 59′ 0″}

\LHang Familia \Name{Banū Amāǵūr} (\Name{Ibn Yūnus}, cap. V, ap. \Name{Caussin} p. 152)\EndVal{2° 0′ 50″}

Posteriore XI saec. Chr. medietate, \Name{az–Zarqālī} seu \Name{Arzachel} primus, ut videtur, ausus est saecularem excentricitatis et aequationis centri variationem profiteri; quem in Europa \Name{Purbachius} (1423–1461) secutus est. Astronomis XVI et XVII saec. deminutionem haud certe constabat; negabant eam \Name{Keplerus}, \Name{Longomontanus}, \Name{Bullialdus}, \Name{Riccioli}; affirmabant \Name{Magini}, \Name{Tycho Brahe}, \Name{Snellius}, \Name{Lansbergius}. Conferatur I. B. \Name{Riccioli}, \textit{Almagestum novum, astronomiam veterem novamque complectens,} Bononiae 1651, t. I, p. 158–159.
\ComPar{A28c}{c}{\Go{la-n44}{Pag. 44, l. 29–37}.}{}

I. — \textit{Observatio apogei Solis} anno 1194 a Dhū ’l–qarnayn (inc. 1 Sept. 882 Chr.).

Narrat se longitudinem apogei 82° 17′ invenisse. In calculo ponit sinui 8\textsuperscript{\textit{p}} 4′ respondere arcum 7° 43′; ergo 90° $-$ 7° 43′ $=$ 82° 17′. Sed in tabulis Albatenianis, f. 176,v.–177,r., sinui 8\textsuperscript{\textit{p}} 4′ arcus fere 7° 44′ respondet, qua re apogei longitudo 82° 16′ fieret. Quoniam auctor, ut alibi videbimus, apogeis omnibus motum praecessionis aequinoctiorum seu fixarum tribuit, i. e. 54″ 33‴ quotannis, anno 1191, ad quem plerumque tabulae Albatenianae referuntur, duo illa apogea erunt 82° 15′ 16″ et 82° 14′ 16″.

Dubium dirimere nequeo. Numerum 82° 15′ confirmat locus XXXIII cap., p. 72: « primo die mensis ādhār anni 1191 a Dhū ’l–qarnayn [$=$ 1 Mart. 880 Chr.] apogeum Solis erat circiter in 22° 15′ Geminorum sive 82° 15′ ab Arietis initio »; et in lineis sequentibus idem numerus bis repetitur, qui, ut in adn. \textbf{\textit{d}} ad XXXI cap. ostendam, elicitur quoque ex \Name{Ibn} \Name{as–Samḥ} et \Name{al–Ǵaghmīnī}. Sed in fine XLV cap., p. 114, narrat eodem 1191 anno apogeum Veneris fuisse « in 82° 14′, apogeum Solis ut Veneris »; et hanc longitudinem 82° 14′ tribuit quoque apogeo Veneris in tabulis, f. 217,v. Similiter \Name{Ibn Yūnus} (V cap., \Name{Caussin} p. 155) testatur al–Battānī apogeum Solis invenisse in 22° 14′ Geminorum (82° 14′ ab Arietis initio); et idem numerus, Venerem quod attinet, ex \Name{al–Bīrūnī} deducitur, ut in adn. \textbf{\textit{d}} ad XXXI cap. ostendam. — Sed in hoc calculo differentia 1 minuti minimi momenti erat temporibus illis\PrNote{2}{214}{Nullius quoque momenti in eclipsium calculo, in quibus veram Solis longitudinem cognoscere oportet. Vera longitudo $=$ longitudo media $\pm$ aequatio centri; aequatio centri autem colligitur in tabulas cum anomalia media intrando, quae est differentia inter apogei locum et longitudinem mediam. Variatio 1 minuti in apogeo (et hinc in anomalia media) infert aequationi centri Albatenianae variationem quae summum est 2″ secundarum (cum anomalia media circa 1° vel 360° sit), et quae 0″ fit cum anomalia media 110° aut 250° complectatur. }.

\Nal{215}[Observatio \Name{Albateniana} optima est censenda, cum problema tunc temporis valde difficillimum esset. Iuxta formulam \Gr{ω} $=$ 280° 21′ 21″,5 $-$ 61″,6995·\textit{t} $+$ 0″,0001823·\textit{t}\textsuperscript{2}, qua Leverrier longitudinem \Gr{ω} \textit{perigei} pro \textit{t} annis Iulianis ante 1850 determinat\PrNote{1}{215}{Sed in eius formula centesimae partes secundarum non sunt absolute certae.}, longitudo \textit{apogei} Solis anno 884 Chr. debebat 83° 50′ 51″ esse; al–Battānī 82° 17′, scilicet numerum 1° $\qfrac{1}{2}$ minorem vero invenit. Sed cum problema ab elementis valde incertis pendeat, maiorem apud antiquos astronomos in his rebus subtilitatem requirere iniustum foret. — \textsc{Schiaparelli}.]

II. — \textit{Ratio supputandae longitudinis apogei Solis.}

Ut ipse p. 43, l. 11 fatetur, \Name{al–Battānī} rationem \Name{Ptolemaei} sequitur, quae a cognitione aequinoctiorum et solstitii aestivi pendet, nec non longitudinis anni tropici unde motus medius Solis diurnus deducitur. Motus medius Solis in vere dati anni sit \textit{v}, in aestate subsequenti \textit{a}; excentricitas orbitae Solis vel maxima anomalia est $FE = \sqrt{\overline{FS}^2 + \overline{ES}^2}$; ubi ex Albatenii demonstratione, radio excentrici $=$ 60\textsuperscript{\textit{p}} $=$ \textit{R} sumpto, patet
\LDisp{}{$FS = \sin\biggl[v - \biggl(\text{90°} + \dfrac{(v + a) - \text{180°}}{2}\biggr)\biggr] = \sin\dfrac{v - a}{2}$,}
\LDisp{}{$ES = \sin\dfrac{(v + a) - \text{180°}}{2} = -\cos\dfrac{v + a}{2}$.}

\noindent Nos ergo scribere possumus:
\LCenter{excentricitas $= FE = \sqrt{\sin^2\dfrac{v - a}{2} + \cos^2\dfrac{v + a}{2}}$.}

Longitudo apogei T est arcus AH, cuius complementum arcus HB seu angulus FES. At manifeste
\LDisp{}{$\sin\,(\text{90°} - \text{long. apogei}) = \sin FES = R\,\dfrac{ES}{FE}$,}

\noindent ubi quantitates ES, FE paulum antea supputatae sunt.

Hanc Ptolemaei methodum late exponit quoque \Name{al–Bīrūnī}, \textit{Chron.,} p. 183–85 text., 164–67 vers.; postea addit: « Cum vero \textit{recentiores}\PrNote{2}{215}{\textit{Al-muḥdathūn,} nempe astronomi qui aetate al-Ma’mūn (813-833 Chr.) et posterius floruerunt.} cognovissent perdifficile et impossibile fere tempora solstitiorum exacte deprehendere, maluerunt in observationibus suis puncta quae medietates quatuor temporum anni indicant, scilicet medietates signorum firmorum [i. e. 15° Tauri, 15° Leonis, 15° Scorpii, 15° Aquarii]. Methodus tamen quam magister meus \Name{Abū Naṣr Manṣūr Ibn ‘Irāq}\PrNote{3}{215}{De eo \Name{Suter}, \textit{Die Mathematiker,} p. 81-2, nr. 186. — Valde probabile censeo primam huius novae solutionis partem contineri opusculo cui titulus est: « \textit{Supputatio excentricitatis, ex Almagesto regio} \Name{Abū Naṣr Ibn ‘Irāq} », et quod Londinii in Bibliotheca « Library of the India Office » vocata asservatur.} khalifae libertus, invenit ad hoc problema solvendum, nititur cognitione trium punctorum quorumlibet eclipticae, et cognitione exacta longitudinis anni solaris. In meo libro qui \textit{Testimonii rogatio de discrepantiis in observationibus} inscribitur, hanc methodum tanto meliorem esse methodo astronomorum recentiorum quanto hic melior est methodo veterum ostendi »\PrNote{4}{215}{Totus hic al-Bīrūnī locus de apogeo editus, versus et illustratus quoque reperitur apud \Name{Sachau} und \Name{Holetschek}, \textit{Eine Berechnung der} \textit{Entfernung des Sonnen-Apogäums von dem Frühlingspunkte bei Albîrûnî} (Sitzungsberichte der philos.-histor. Classe der k. k. Akad. der Wissenschaften zu Wien, 1876, t. LXXXII, p. 243-266). }. Et re vera hoc modo puncta eclipticae deligi possunt quorum cognitio facilior sit cognitione solstitiorum; eadem videtur esse solutio quam \Name{Delambre}, \textit{Hist. de l’astron. ancienne,} t. II, p. 121–133, proposuit. — De difficultate tempus solstitii metiendi iam dictum est pag. 212.

\Nal{216}III. — \textit{Motus apogei Solis.}

Iure \Name{Delambre}, p. 36, negat \Name{al–Battānī} motum \textit{proprium} apogei solaris cognovisse, ut perperam aiunt \Name{Bailly} aliique multi; re vera in fine XXXIII et XLIV capitum apogeo Solis nonnisi motum reliquorum apogeorum et stellarum fixarum tribuit, scilicet motum praecessionis.

Haud recte tamen \Name{Delambre} miratur al–Battānī suum apogeum solare cum Hipparchi et Ptolemaei (qui 65° 30′ habent) non comparavisse, et hoc modo motum annuum peculiarem apogei non deduxisse 25 secundarum (comparatione cum apogeo Ptolemaei instituta) aut 21 (cum apogeo Hipparchi). Al–Battānī optime intellexit nullius utilitatis esse longitudinem Graecam apogei solaris; \Name{Ptolemaeus}\PrNote{1}{216}{\textit{Almag.} III, 4 (ed. Halma t. I, p. 184); item in \textit{Hypothesibus} ed. Halma, Paris 1820, p. 44-45.— \Name{Proclus}, \textit{Hypotyposes,} ed. Halma, p. 89-90 et 120, astronomos dicit immobiles invenisse apsides Solis, apogeum scilicet in 5° $\qfrac{1}{2}$ Gemin. (65° 30′) et perigeum in 5° $\qfrac{1}{2}$ Sagitt. (245° 30′). Sed Proclus (V saec. Chr.) etiam negat praecessionem aequinoctiorum.} enim, licet motum praecessionis tribuat stellis fixis et planetarum apogeis, apogeum Solis immobile existimat, affirmans se, anno 463 ab Alexandro mortuo (139 Chr.), illud invenisse in eadem longitudine 65° 30′, in qua, 265 fere annis ante, \Name{Hipparchus} invenerat! Ipse \Name{Theon} (\textit{Tables manuelles,} ed. Halma, t. I, p. 54) demum, IV Chr. saeculo, apogeum Solis semper in 65° 30′ ponit.

Quo modo itaque e Graecorum dictis poterat al–Battānī parvum motum proprium apogei Solis deducere, qui quotannis est 11″,46 et in intervallo 745 annorum a Ptolemaeo ad al– –Battānī nonnisi 2° 22′ 18″ attingit? Iam maximi momenti est Arabes falsam declarasse Graecorum sententiam de immobilitate apogei solaris, et agnovisse illud particeps esse motus praecessionis aequinoctiorum, quo longitudines stellarum fixarum augentur. Scribit \Name{al–Mas‘ūdī}, \textit{at–Tanbīh,} p. 222: « Astrologi et astronomi aetatis nostrae a sapientibus Indorum, Chaldaeorum, Aegyptiorum, Graecorum, Romanorum aliorumque non dissentiunt in ponendo apogeum Solis in signo Geminorum; discrepantia inter eos nonnisi circa eius immobilitatem et motum, ut diximus, exstat. \Name{Thābit ibn Qurrah} aṣ–Ṣābi’ al–Ḥarrānī\PrNote{2}{216}{Obiit mense ṣafar 288 heg. (Febr. 901 Chr.); \Name{Suter}, \textit{Die Mathematiker und Astronomen der} \textit{Araber,} nr. 66, p. 34-38; M. \Name{Steinschneider}, \textit{Thabit ben Korra, bibliographische Notiz} (in Zeitschrift für Mathematik und Physik, t. XVIII, 1873, p. 331-338).} epistulam scripsit ut Hipparchi sententiam, apogeum Solis moveri, defenderet contra quae dixerat Ptolemaeus »\PrNote{3}{216}{Cfr. quoque locum \Name{al–Bīrūnī} quem p. 208, l. 11 sqq. attuli.}. — \Name{Caussin}, p. 234, haec iuxta \Name{Ibn Yūnus} narrat: « Dans ce même chap. VIII, Ebn Iounis rapporte deux observations faites par les Perses, postérieurement à Ptolémée, qui ont servi à reconnoître le mouvement de l’apogée du soleil que Ptolémée croyoit immobile. Par la première de ces observations, qui remonte à l’an 470 environ, ère vulgaire, l’apogée du Soleil fût trouvé dans 17° 55′ des gémeaux; et par la seconde, 160 ans environ après, 630 ère vulgaire, dans 20° des gémeaux ». — \Name{Ibn ‘Ezrā}\PrNote{4}{216}{Locus Hebraice et Germanice est apud \Name{Steinschneider}, \textit{Zur Geschichte der Uebersetzungen aus dem Indischen ins Arabische} (in Zeitschr. der deutsch. morgenländischen Gesellschaft, t. XXIV, 1870, p. 356); sed ibi Hebraicum \textit{gabhūt} perperam vertitur « Höhe » pro « Apogäum ».}, qui in posteriore medietate XII saec. Chr. obiit, in praefatione sua ad versionem Hebraicam \textit{Fundamentorum} \textit{tabularum al–Khuwārizmī} a quodam Ibn al–Muthannà conscriptorum, ait Ptolemaeum per peram immobile credidisse apogeum Solis, cuius motum aequalem motui stellarum fixarum « docti Ismaelis » i. e. Arabes primi agnovissent\PrNote{5}{216}{Cfr. etiam \textit{Astronomiam} \Name{Barhebraei}, p. 25-26 textus. }.

\Nal{217}\Name{Al–Mas‘ūdī}, l. c., narrat « Indos aliosque arbitratos esse apogeum Solis moveri 1° singulis 100 annis, ergo in quoque zodiaci signo 3000 annos morari, et eclipticam annis 36000 ambire »\PrNote{1}{217}{\Name{Al-Bīrūnī}, \textit{Chron.,} p. 9 textus, 11 vers.: « Hae restitutiones [Solis ad punctum quoddam eclipticae] iuxta Ptolemaeum aequales sunt, quia nullum invenit motum in Solis apogeo. Sed, iuxta auctores [libri Indici] \textit{as-Sindhind} [$=$ \textit{siddhānta}] et alios hodiernos, inaequales sunt, nam eorum observationes ostendunt apogeo motum inesse ». Qualem motum Indi apogeo tribuerint videbimus parum infra.}. Sed vehementer errat al-Mas‘ūdī, cum dicat Indos quoque hunc motum 1 gradus in 100 annis, seu 36″ quotannis (et est praecessionis motus iuxta Ptolemaeum) apogeo Solis tribuere. Indi enim apogea Solis et planetarum statuunt quidem moveri, sed lentissime. In libro \textit{Sūrya–siddhānta,} vers. \Name{Burgess} cap. I, str. 41–44, p. 170–172, apogeum Solis dicitur revolutionem suam 11 162 790,7 annis perficere, scilicet 516,8 annis 1 minutum percurrere; \Name{Brahmagupta} autem et Arabes qui eius \textit{Brahmasphuṭa–siddhānta} VIII Chr. saeculo verterunt, revolutionem 9 000 000 annis compleri, ergo 416,66... annis 1′ percurri dicunt\PrNote{2}{217}{\Name{Al-Bīrūnī}, \textit{India,} cap. L, p. 209 (vers. t. II, p. 16).}. Quo tempore haec imaginati sint non liquet\PrNote{3}{217}{\Name{Thibaut} in praefatione ad librum \textit{The} \textit{Pañchasiddhântikâ, the astronomical work of} \Name{Varâha Mihira}, edited with an english translation and introduction by G. \Name{Thibaut} and M. \Name{Sudhâkara Dvivedî}, Benares 1889, p. XVIII ait: « The Pañchasiddhântikâ says nothing about the revolutions of the apogees of the sun and planets, and it hence is possible that the old Sûrya Siddhânta was not yet acquainted with the theory held, on entirely insufficient grounds, by the modern treatise, and modern Hindû astronomers in general, that the apogees of the sun and the planets perform a certain number of revolutions within a mahâyuga or kalpa. On the other hand it might be supposed that Varâha Mihira, although acquainted with that doctrine, yet confined himself to stating the places which the apogees occupied at his time, since so much is sufficient for the purposes of a karaṇa-writer ». — Ex iis quae narrat \textit{India,} cap. L, p. 211-212 (vers. II, 18-19), \Name{al-Bīrūnī} similiter videtur nullum apogeorum Solis et planetarum (Luna excepta) motum invenisse in libro Indico \textit{Pulisa-siddhānta,} ante V Chr. saec. conscripto, et in opere Arabico quod \Name{Abū ’l-ḥasan al-Ahwāzī} ex Indicis fontibus hausit.}; sed procul dubio somnia sunt, quibus nullum praebuerunt fundamentum observationes astronomicae, ut recte agnovere \Name{Burgess} (et \Name{Whitney}) l. c., et \Name{Thibaut}, \textit{Astronomie, Astrologie und Mathematik} [\textit{der} \textit{Inder}], Strassburg 1899, p. 33 (= Grundriss der indo–arischen Philologie, t. III, fasc. 9)\PrNote{4}{217}{[Has revolutiones tardissimas posuerunt, ut longitudines caelestes omnes $=$ 0° fingere possent in remotissima epocha, quam initium omnium temporum sumebant. — \textsc{Schiaparelli}.]}. — Arabes ergo \textit{primi} statuerunt \textit{motum praecessionis contingere quoque apogeo Solis.}

Motus autem apogei \textit{proprius,} utpote minimus, nonnisi ex observationibus per longissimum temporis spatium et optimorum instrumentorum auxilio perductis elici potest. Qua re mirum non est Arabes eum plerumque ignoravisse; discrepantias enim iis in motu longitudinis apogei respectu motus praecessionis apparentes, easque minimas, necessarie observationibus vitio tribuebant, scientes perdifficile esse locum apogei solaris metiri. \Name{Az–Zarqālī}\PrNote{5}{217}{\Name{Arzachel} scriptorum Latinorum aetatis mediae; fuit X Chr. saeculo (\Name{Suter}, \textit{Die Mathematiker und Astronomen der Araber,} nr. 255, p. 109-111). Mirum est tam notabilem locum Aboul Hhassan (qui motum proprium apogei ex az-Zarqālī recepit) fugisse eos qui historiam astronomiae scripserunt. } tamen, teste \Name{Aboul Hhassan}, cap. XII, p. 132, observationibus Ptolemaei cum Albatenii et suis comparatis, statuit apogeum Solis 1° perficere singulis 299 annis Romanis, i. e. 11″ $\dfrac{12}{299}$ quotannis, quod mirabiliter cum quantitate 11″,46 hodie recepta congruit; sed hunc motum posuit antrorsum et retrorsum alternatim fieri in circumferentia circelli, eo quod, ut patet ex eius \textit{Tabulis Toletanis,} a Ptolemaeo ad al–Battānī annis 740 apogeum progressum videretur 16° 47′, \Nal{218}ab al–Battānī autem ad az–Zarqālī annis 193 regressum 4° 27′. — Iudaeus \Name{Levi ben Gerson} sive \Name{Leo de Balneolis} (1288–1370 Chr.), in astronomia sua Hebraice confecta, motum apogei Solis, observationibus suis cum vetustioribus diligenter comparatis, deduxit 1° annis 43 $\qfrac{2}{3}$ esse, i. e. 1′ 19″ 39‴ 53\textsuperscript{IV},6 quotannis\PrNote{1}{218}{Teste \Name{Aug. Riccii} \textit{De motu octavae} \textit{sphaerae,} in Civitate Casalis Sancti Evasii 1513; cfr. quoque \Name{Delambre} 381. — Anni 43 $\qfrac{2}{3}$ sunt 43 anni, 243\textsuperscript{\textit{d}} 8\textsuperscript{\textit{h}}; praecisius in astronomia Latine conscripta (aut versa?) eiusdem \Name{Leonis de Balneolis}, tract. I, cap. 58 (fol. 46,v., col. \textit{a} codicis Vaticani Latini 3098): « Nos vero invenimus eam [i. e. augem seu apogeum Solis] moveri per 1 g. 43 annis, 232 diebus, 6 horis et circa 46 minutis ».}. Et quoniam praecessionem annuam Albatenianam 54″ 33‴ acceperat, motum \textit{proprium} apogei Solis 25″ 3‴ ponebat. — Ex astronomis Europaeis primi \Name{Keplerus} et \Name{Longomontanus} motum apogei Solis a motu stellarum fixarum seu praecessionis distinxerunt; cfr. I. B. \Name{Riccioli}, \textit{Almagestum novum astronomiam veterem novamque complectens,} Bononiae 1651, t. I, p. 157–58.

IV. — \textit{Longitudo apogei Solis} secundum astronomos Albatenio vetustiores aut coaevos:

\LHang \Name{Babylonii} tertio saeculo ante Chr.\PrNote{2}{218}{Iuxta F. X. \Name{Kugler}, \textit{Die babylonische} \textit{Mondrechnung,} Freiburg i. B. 1900, p. 90. Numeri reducti sunt ad eclipticam mobilem nostram; in ecliptica fixa Babyloniorum 79° 49′ erant.}\EndVal{76° 35′}

\noindent \Name{Graeci} omnes ab Hipparcho (125 circiter ante Chr.) ad Theonem (IV Chr. saec.) et Proclum (V Chr. saec.)\EndVal{65° 30′}

\noindent Prima libri \textit{Sūrya–siddhānta} redactio, ante V Chr. saec., iuxta \textit{Pañcasiddhāntikā,} vers. \Name{Thibaut}, cap. IX, str. 7, p. 57\EndVal{80°}

\LHang Posterior \textit{Sūrya–siddhānta}, vers. \Name{Burgess} et \Name{Whitney}, adn. p. 171 et 487\EndVal{77° 15′}

\noindent Liber \textit{Romaka–siddhānta,} ante V Chr. saec., apud \textit{Pañcasiddhāntikā}, cap. VIII, str. 2, p. 48 vers.\EndVal{75°}

\noindent \Name{Āryabhaṭa}, anno 499 Chr. scribens, iuxta praefationem \Name{Thibaut} ad \textit{Pañcasiddhāntikā,} p. XVIII\EndVal{78°}

\LHang Liber Arabicus \textit{as–Sindhind}\PrNote{3}{218}{Erat versio, VIII Chr. saec. facta, operis quod Indicus \Name{Brahmagupta} anno 628 Chr. scripserat et \textit{Brahma–sphuṭa-siddhānta} vocaverat. Apogei longitudo ut in posteriore Sūrya-siddhānta. — \Name{Al-Mas‘ūdī}, \textit{at-Tanbīh} p. 221-222, ait eos qui methodum as-Sindhind sequerentur ponere apogeum Solis, primo hegirae anno, in 77° 55′ 14″.}, teste \Name{Ibn Hibintà}, f. 1,v. et 2,r.\EndVal{77° 15′}

\noindent \textit{Tabulae as–Shāh}\PrNote{4}{218}{Earum quoque meminit \Name{Ibn Rosteh}, p. 162, l. 3-17, unde patet eam, saltem in redactione Arabica, motus caelestes ad primum Iezdegerdis annum (16 Iun. 632) retulisse. Procul dubio sunt quae ab aliis Arabibus \textit{tabulae ash-shahriyār} vocantur, nam \textit{shāh} et \textit{shahriyār} Persice « regem » significant; exeunte VIII Chr. saeculo, vel IX ineunte, eas e lingua Persica verterat Abū ’l-ḥasan ‘Alī ibn Ziyād \Name{at-Tamīmī}, cfr. \textit{Kitāb al-Fihrist,} p. 241, l. 5, et 244, l. 29; \Name{Hamzae Ispahanensis} \textit{Annalium libri X,} edidit J. M. E. Gottwaldt, Petropoli-Lipsiae 1844-1848, t. I, p. 200 et 201; \Name{Haji} \Name{Khalfa}, \textit{Lexicon bibliographicum et encyclopaedicum,} edidit et vertit G. Flügel, Leipzig-London 1835-58, t. III, p. 566, nr. 6952. Apud \Name{al–Bīrūnī}, \textit{Chron.,} p. 6 text. et vers., nomen est \textit{Tabulae} \textit{shahriyārān ash-shāh.} Tempore quo Abū Ma‘shar (m. 886 Chr.) scribebat vulgatissimae apud Arabes, ut ex \Name{Ibn Rosteh}, l. c., patet; iis nitebatur Mā-shā’-allāh astrologus (m. 815 Chr. circiter), teste \Name{Ibn Hibintà}, f. 224,r. [Fortasse versio Arabica libri Pehlevici « Tabulae Shatro-ayār » quorum meminit \Name{Mānūskihar} in secunda sua epistula (880 Chr. circiter), apud E. W. \Name{West}, \textit{Pahlavi texts} \textit{translated,} t. IV, Oxford 1892, p. XLVII $=$ The sacred books of the East, t. XXXVII. — \textsc{Schiaparelli}.]} dictae, testibus \Name{Ibn Hibintà}, f. 2,r., et \Name{al–Mas‘ūdī}, \textit{at–} \textit{–Tanbīh,} p. 222\EndVal{80°}

\noindent Astronomi \Name{al–Ma’mūn}, Baghdād in urbe, anno 198 Iezdegerdis, 214 heg. (829 Chr.), teste \Name{Ibn Yūnus}, introd., ap. \Name{Caussin} p. 56\PrNote{5}{218}{Ergo pro hegirae anno (inc. 15 Iul. 622), cum praecessionem 3° 9′ 1″ in 214 Arabicis annis supputassent, longitudinem apogei 79° 30′ ponebant. Est quantitas recepta in eorum \textit{Tabula Probata} et ab \Name{Ḥabash}, f. 28,r. — Perperam \Name{al-Mas‘ūdī}, \textit{at-Tanbīh} p. 222, hanc observationem anno 217 heg. fuisse scribit.}\EndVal{82° 39′}

\LHang \Nal{219}Iidem, Damasci, anno 201 Iezdegerdis, 217 heg. (832 Chr.), teste \Name{Ibn Yūnus} l. c.\EndVal{82° 1′ 37″}

\noindent Tres fratres \Name{Banū Mūsà ibn Shākir} supputabant apogeum primo Iezdegerdis anno (inc. 16 Iun. 632) fuisse, ut \Name{Ibn Yūnus} cap. V, \Name{Caussin} 150, narrat\EndVal{80° 44′ 19″}

\noindent \Name{Aḥmad}, unus eorum trium, anno 220 Iezdegerdis (inc. 23 Apr. 851 Chr.), teste \Name{Ibn Yūnus}, l. c., et cap. VIII (ap. \Name{Delambre}, p. 99)\EndVal{84° 33′}

\LHang Familia \Name{Banū Amāǵūr} (\Name{Ibn Yūnus} cap. V, \Name{Caussin} p. 152)\EndVal{83° 35′}

\LHang \Name{Mufliḥ ibn Yūsuf}, libertus illius familiae (\Name{Ibn Yūnus} l. c.)\EndVal{84° 5′}

Addantur duae illae \Name{Persicae} observationes (?) quas, ex opere Ibn Yūnus sumptas, retuli p. 209, adn. 2; posterior, anni 630 Chr. circiter, 80° praebuit ut tabulae \textit{ash–Shāh} (e Pehlevico seu Persico aevi medii in Arabicum translatae) et prior \textit{Sūrya–siddhānta.}
\ComPar{A28d}{d}{\Go{la-n46}{Pag. 46, l. 7}.}{}

Longitudinem lineae EF servavi ut est in cod. Escurialensi et in versione Platonis, nempe 61\textsuperscript{\textit{p}} 48′ 35″. Exactius erat:
\LDisp{}{$EF = \sqrt{EM^2 + FM^2} = \sqrt{(61^{p}\,48'\,2'')^2 + (1^{p}\,2'\,22''\,\qfrac{1}{2})^2} =$}
\LDisp{}{$= \sqrt{(222482'')^2 + (3472'',5)^2} = \sqrt{49\;498\;240\;324^{\text{IV}},00 + 14\;006\;306^{\text{IV}},25} =$}
\LDisp{}{$= \sqrt{49\;512\;246\;630^{\text{IV}},25} = 222\;513'',47... = 61^{p}\,48'\,33'',47.$}
\ComPar{A28e}{e}{\Go{la-n46}{Pag. 46, l. 25–26}.}{}

Longitudo lineae EG ut in cod. et apud Platonem, nempe 58\textsuperscript{\textit{p}} 12′ 34″; sed p. 47, l. 32, cod. rectius secundas 32″ habet. Nam
\LDisp{}{$EG = \sqrt{KG^2 + EK^2} = \sqrt{(1^{p}\,2'\,22''\,\qfrac{1}{2})^2 + (58^{p}\,11'\,58'')^2} =$}
\LDisp{}{$= \sqrt{(3742'',5)^2 + (209\;518'')^2} = \sqrt{14\;006\;306^{\text{IV}},25 + 43\;897\;792\;324^{\text{IV}}} =$}
\LDisp{}{$= \sqrt{43\;911\;798\;625^{\text{IV}},25} = 209\;551'',4... = 58^{p}\,12'\,31'',4.$}
\ComPar{A28f}{f}{\Go{la-n48}{Pag. 48, l. 2-16}.}{}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (212.00,210.00);
\draw[line width=0.83pt] (127.48,121.79) circle[radius=73.67];  % the circle ABC about E
\draw[line width=0.84pt] (127.39,47.68) circle[radius=32.77];  % the epicycle about A
\draw[line width=0.90pt] (54.69,112.59) circle[radius=32.89];  % the epicycle about B
\draw[line width=0.77pt] (127.40,14.92) -- (127.57,195.46);  % HC through M, A and E
\draw[line width=0.74pt] (127.40,18.98) -- (142.70,18.71);  % MF
\draw[line width=0.64pt] (142.70,18.71) -- (127.42,48.09);  % FA
\draw[line width=0.71pt] (142.70,18.71) -- (127.65,121.91);  % FE
\draw[line width=0.84pt] (22.02,108.79) -- (127.65,121.91);  % QE through B, K and P
\draw[line width=0.73pt] (54.53,112.70) -- (82.47,94.98);  % BG
\draw[line width=0.70pt] (82.47,94.98) -- (79.30,115.90);  % GK
\draw[line width=0.75pt] (82.47,94.98) -- (127.65,121.91);  % GE
\draw[line width=0.91pt,line cap=round] (78.33,173.45)--(79.91,171.87) (81.19,170.67)--(82.31,169.34) (83.63,168.13)--(85.11,166.45) (86.62,164.82)--(87.91,163.43) (89.47,161.85)--(90.30,160.97) (91.79,159.46)--(93.02,158.13) (94.41,156.67)--(95.74,155.33) (97.01,153.96)--(98.25,152.65);
\draw[line width=0.91pt,line cap=round] (99.51,151.41)--(100.73,150.08) (102.14,148.54)--(103.50,147.11) (104.86,145.79)--(106.58,143.99) (107.89,142.62)--(109.36,141.05) (110.72,139.64)--(112.01,138.25) (113.31,136.93)--(114.89,135.23) (116.19,133.93)--(117.77,132.23) (119.00,130.93)--(120.42,129.44);
\draw[line width=0.91pt,line cap=round] (121.73,128.17)--(122.97,126.85) (124.11,125.62)--(125.26,124.57) (129.42,119.91)--(130.56,118.73) (131.82,117.46)--(133.44,115.92) (134.45,114.82)--(135.22,114.00) (136.46,112.71)--(137.55,111.49) (138.64,110.38)--(139.96,109.02) (141.19,107.79)--(142.37,106.39);
\draw[line width=0.91pt,line cap=round] (143.59,105.27)--(144.77,103.87) (145.94,102.70)--(147.30,101.27) (148.52,99.99)--(149.71,98.74) (150.98,97.46)--(152.12,96.29) (153.38,94.90)--(154.74,93.47) (156.14,92.02)--(157.50,90.59) (158.80,89.22)--(160.41,87.55) (161.79,86.12)--(163.15,84.68);
\draw[line width=0.91pt,line cap=round] (164.32,83.46)--(165.93,81.79) (167.10,80.65)--(168.24,79.33) (169.51,77.96)--(171.11,76.40) (172.50,75.01)--(174.03,73.39) (175.03,72.34)--(176.44,70.82);
\node at (126.84,8.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{7.14pt}{H}};
\node at (144.38,12.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.49pt}{F}};
\node at (120.93,23.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.38pt}{7.14pt}{M}};
\node at (122.39,53.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.48pt}{A}};
\node at (185.13,65.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.07pt}{7.61pt}{T}};
\node at (64.38,75.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.45pt}{7.01pt}{I}};
\node at (84.95,88.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{8.21pt}{G}};
\node at (15.88,109.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{7.42pt}{Q}};
\node at (49.45,117.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{7.60pt}{B}};
\node at (76.83,121.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.62pt}{7.48pt}{K}};
\node at (91.07,122.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.64pt}{7.38pt}{P}};
\node at (133.08,124.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.48pt}{7.15pt}{E}};
\node at (206.44,124.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.40pt}{7.27pt}{D}};
\node at (71.92,181.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.53pt}{6.90pt}{N}};
\node at (127.15,203.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.51pt}{C}};
\end{tikzpicture}}

\textit{Aequationem centri} supputare.

Constructiones geometricae p. 46–47 ex \textit{Almag.} III, 5 (ed. Halma t. I, p. 190–199) sumptae sunt; deest contra apud Ptolemaeum formula \Name{al–Battānī}:
\LDisp{}{sin aeq. centri $= \dfrac{R\,\dfrac{e \sin m}{R}}{\sqrt{\Bigl(\dfrac{e \sin m}{R}\Bigr)^{2} + \Bigl(\dfrac{e \cos m}{R} + 60^{p}\Bigr)^{2}}}$\,,}

\noindent ubi \textit{e} est excentricitas vel, in hypothesi epicycli, radius epicycli\PrNote{1}{219}{In partibus radii excentrici vel orbitae ($=$60\textsuperscript{\textit{p}}). }; \textit{m} arcus anomaliae, scilicet arcus excentrici vel epicycli quem sidus ab apogeo usque ad datum temporis momentum percurrerit. Facillime regula deducitur e \Nal{220}constructionibus Ptolemaicis et Albatenianis; in hypothesi epicycli, ubi aequatio centri $=$ ang. HEF,
\LDisp{}{$\sin HEF : MF = \sin FME : EF$,\hspace{3.5mm}id est\hspace{3.5mm}sin aeq. centri $: MF = \sin 90° : EF$,}

\noindent et quoniam sin 90° $=$ \textit{R}, erit
\LCenter{sin aeq. centri $= R\,\dfrac{MF}{EF}$.}
\LDisp{1)}{$EF = \sqrt{\overline{MF}^2 + (AE + AM)^2} = \sqrt{\overline{MF}^2 + (60^{p} + AM)^2}$.}
\LDisp{}{$AM : AF = \sin AFM : \sin AMF = \cos HAF : R$}
\LDisp{unde}{$AM = \dfrac{AF \times \cos HAF}{R} = \dfrac{e \cos m}{R}$.}
\LDisp{}{$MF : AF = \sin HAF : \sin AMF$}
\LDisp{unde}{$MF = \dfrac{AF \times \sin HAF}{R} = \dfrac{e \sin m}{R}$.}

Valores isti linearum AM, MF introducantur in 1), proveniet
\LDisp{}{$EF = \sqrt{\Bigl(\dfrac{e \sin m}{R}\Bigr)^2 + \Bigl(\dfrac{e \cos m}{R} + 60^{p}\Bigr)^2}$}

\noindent quod est denominator formulae Albatenianae.
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (228.00,167.30);
\draw[line width=1.10pt] (92.27,88.85) circle[radius=77.08];  % the eccentric about H
\draw[line width=1.05pt] (139.34,89.32) circle[radius=77.11];  % the concentric about E
\draw[line width=0.99pt] (15.19,88.85) -- (216.46,89.25);  % FC through A, H, E and G
\draw[line width=0.97pt] (19.51,114.30) -- (133.89,74.96);  % ML through H
\draw[line width=0.95pt] (19.51,114.30) -- (139.11,89.14);  % ME through B
\draw[line width=0.80pt] (133.89,74.96) -- (139.11,89.14);  % LE
\draw[line width=0.84pt] (92.37,89.00) -- (164.83,114.52);  % HD through S
\draw[line width=0.78pt] (139.11,89.14) -- (134.01,103.70);  % ES
\draw[line width=0.91pt] (139.11,89.14) -- (194.31,143.40);  % EK through D
\node at (133.60,68.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.90pt}{8.09pt}{L}};
\node at (55.98,82.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.16pt}{7.84pt}{A}};
\node at (89.44,83.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.97pt}{7.61pt}{H}};
\node at (174.35,83.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.20pt}{8.21pt}{G}};
\node at (143.07,83.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.93pt}{7.74pt}{E}};
\node at (222.56,89.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.54pt}{7.98pt}{C}};
\node at (8.57,89.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.25pt}{7.85pt}{F}};
\node at (131.11,110.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.08pt}{7.86pt}{S}};
\node at (170.46,112.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.63pt}{7.51pt}{D}};
\node at (28.22,117.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.75pt}{7.84pt}{M}};
\node at (200.87,145.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.95pt}{7.84pt}{K}};
\node at (59.60,111.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.36pt}{8.20pt}{B}};
\end{tikzpicture}}

Similiter in hypothesi excentrici:
\LDisp{}{sin aequat. centri $= \sin LME = R\,\dfrac{LE}{ME}$}
\LDisp{}{$LE = HE\dfrac{\sin LHE}{R} = HE\dfrac{\sin FHM}{R} = \dfrac{e \sin m}{R}$}
\LDisp{}{$LH = HE\dfrac{\cos LHE}{R} = HE\dfrac{\cos FHM}{R} = \dfrac{e \cos m}{R}$}
\LDisp{}{$ME = \sqrt{\overline{LE}^2 + (HL + 60^{p})^2}$ etc.}

Si tangentium cognovisset usum, simplicius invenisset in hypothesi epicycli
\LDisp{}{tang aequat. $=$ tang $HEF = R\,\dfrac{MF}{60^{p} + AM} =$}
\LDisp{}{$= R\,\dfrac{e \sin m}{60^{p} R + e \cos m}$,}

\noindent et in hypothesi excentrici
\LCenter{tang aequat. $=$ tang $LME = R\,\dfrac{LE}{60^{p} + HL} = R\,\dfrac{e \sin m}{60^{p} R + e \cos m}$.}

In omnibus his formulis excentricitas vel radius epicycli, scilicet \textit{e}, est in partibus \textit{sexagesimis} radii excentrici vel orbitae, qui 60\textsuperscript{\textit{p}} complecti ponitur. At radio excentrici vel orbitae 1\textsuperscript{\textit{p}} sumpto, et \textit{e} in eius partibus \textit{decimalibus,} ut noster est mos, expressa (seu posita $\frac{e}{60}$ pro \textit{e} Graecorum et Albatenii) manifeste pro 60\textsuperscript{\textit{p}} ubique erit 1 scribendum.
\ComPar{A28g}{g}{\Go{la-n48}{Pag. 48, l. 17-20}.}{}

\textit{Radii epicyclorum} Lunae et quinque planetarum.

Correctio numerorum facilis est, nam hi radii sunt sinus maximae aequationis centri (in media distantia a Terra, si de quinque planetis agitur). Aequationes maximae (mediae in planetis) et earum sinus e tabulis al–Battānī sumantur; proveniet:
\LMark{\Nal{221}}
\begin{LBlock}{2.6mm}{9.1mm}
\par\noindent\hspace*{4.56mm}\rule{137.36mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{4.56mm}\rule{137.36mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{4.56mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{12.98mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.98mm][c]{20.47mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Planeta}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.98mm][c]{20.64mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Maxima}}\\\textsc{{\fontsize{8.74}{11}\selectfont aequatio}}\\{\fontsize{6.072}{8}\selectfont (media planetarum)}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.98mm][c]{20.56mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Eius sinus}}\\(epicycli radius)}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.98mm][c]{18.42mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Errores}}\\\textsc{{\fontsize{8.74}{11}\selectfont codicis}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.98mm][c]{18.30mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Errores}}\\\textsc{{\fontsize{8.74}{11}\selectfont Platonis}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.98mm][c]{18.59mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont Ptolemaeus}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.98mm][c]{18.13mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textsc{{\fontsize{8.74}{11}\selectfont al-Farghānī}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.98mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{12.98mm}}
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{137.36mm}{0.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{3.74mm}\hspace{1.2pt}\rule{.4pt}{3.74mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{3.74mm}\hspace{0.0mm}\hspace{20.64mm}\hspace{0.0mm}\rule{.4pt}{3.74mm}\hspace{0.0mm}\hspace{20.56mm}\hspace{0.0mm}\rule{.4pt}{3.74mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{3.74mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{3.74mm}\hspace{0.0mm}\hspace{18.59mm}\hspace{0.0mm}\rule{.4pt}{3.74mm}\hspace{0.0mm}\hspace{18.13mm}\hspace{0.0mm}\rule{.4pt}{3.74mm}\hspace{1.2pt}\rule{.4pt}{3.74mm}\par\nointerlineskip
\par\fontsize{8.28}{12}\selectfont
\DL{\hspace*{4.56mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[20.47mm][l]{\smash{\hspace*{2.97mm}\textbf{Luna}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.45mm][r]{5\rlap{°}}\makebox[5.06mm][r]{1\rlap{′}}\makebox[3.00mm][r]{0\rlap{″}}\makebox[5.13mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.36mm][r]{5\rlap{\textsuperscript{\textit{p}}}}\makebox[5.37mm][r]{15\rlap{′}}\makebox[4.54mm][r]{\smash{}}\makebox[3.29mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.42mm][c]{\smash{6\textsuperscript{\textit{p}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.30mm][c]{\smash{—}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.51mm][r]{5\rlap{\textsuperscript{\textit{p}}}}\makebox[5.41mm][r]{15\rlap{′}}\makebox[5.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.33mm][r]{6\rlap{\textsuperscript{\textit{p}}}}\makebox[9.80mm][l]{\smash{\hspace*{1.64mm}$\qfrac{1}{3}$}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.45mm}\hspace{5.06mm}\hspace{3.0mm}\hspace{5.13mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.36mm}\hspace{5.37mm}\hspace{4.54mm}\hspace{3.29mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.51mm}\hspace{5.41mm}\hspace{5.67mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.33mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{4.56mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[20.47mm][l]{\smash{\hspace*{2.97mm}\textbf{Saturnus}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.45mm][r]{6\rlap{°}}\makebox[5.06mm][r]{13\rlap{′}}\makebox[3.00mm][r]{\smash{}}\makebox[5.13mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.36mm][r]{6\rlap{\textsuperscript{\textit{p}}}}\makebox[5.37mm][r]{29\rlap{′}}\makebox[4.54mm][r]{50\rlap{″}}\makebox[3.29mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.42mm][c]{\smash{—}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.30mm][c]{\smash{7″}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.51mm][r]{6\rlap{\textsuperscript{\textit{p}}}}\makebox[5.41mm][r]{30\rlap{′}}\makebox[5.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.33mm][r]{6\rlap{\textsuperscript{\textit{p}}}}\makebox[9.80mm][l]{\smash{\hspace*{1.64mm}$\qfrac{1}{2}$}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.45mm}\hspace{5.06mm}\hspace{3.0mm}\hspace{5.13mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.36mm}\hspace{5.37mm}\hspace{4.54mm}\hspace{3.29mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.51mm}\hspace{5.41mm}\hspace{5.67mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.33mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{4.56mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[20.47mm][l]{\smash{\hspace*{2.97mm}\textbf{Iupiter}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.45mm][r]{11\rlap{°}}\makebox[5.06mm][r]{3\rlap{′}}\makebox[3.00mm][r]{\smash{}}\makebox[5.13mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.36mm][r]{11\rlap{\textsuperscript{\textit{p}}}}\makebox[5.37mm][r]{30\rlap{′}}\makebox[4.54mm][r]{\smash{}}\makebox[3.29mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.42mm][c]{\smash{—}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.30mm][c]{\smash{add. 5″}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.51mm][r]{11\rlap{\textsuperscript{\textit{p}}}}\makebox[5.41mm][r]{30\rlap{′}}\makebox[5.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.33mm][r]{11\rlap{\textsuperscript{\textit{p}}}}\makebox[9.80mm][l]{\smash{\hspace*{1.64mm}$\qfrac{1}{2}$}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.45mm}\hspace{5.06mm}\hspace{3.0mm}\hspace{5.13mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.36mm}\hspace{5.37mm}\hspace{4.54mm}\hspace{3.29mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.51mm}\hspace{5.41mm}\hspace{5.67mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.33mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{4.56mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[20.47mm][l]{\smash{\hspace*{2.97mm}\textbf{Mars}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.45mm][r]{41\rlap{°}}\makebox[5.06mm][r]{9\rlap{′}}\makebox[3.00mm][r]{\smash{}}\makebox[5.13mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.36mm][r]{39\rlap{\textsuperscript{\textit{p}}}}\makebox[5.37mm][r]{27\rlap{′}}\makebox[4.54mm][r]{22\rlap{″}}\makebox[3.29mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.42mm][c]{\smash{19\textsuperscript{\textit{p}} 25′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.30mm][c]{\smash{55′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.51mm][r]{39\rlap{\textsuperscript{\textit{p}}}}\makebox[5.41mm][r]{30\rlap{′}}\makebox[5.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.33mm][r]{39\rlap{\textsuperscript{\textit{p}}}}\makebox[9.80mm][l]{\smash{\hspace*{1.64mm}$\qfrac{1}{2}$}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.45mm}\hspace{5.06mm}\hspace{3.0mm}\hspace{5.13mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.36mm}\hspace{5.37mm}\hspace{4.54mm}\hspace{3.29mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.51mm}\hspace{5.41mm}\hspace{5.67mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.33mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{4.56mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[20.47mm][l]{\smash{\hspace*{2.97mm}\textbf{Venus}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.45mm][r]{45\rlap{°}}\makebox[5.06mm][r]{59\rlap{′}}\makebox[3.00mm][r]{\smash{}}\makebox[5.13mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.36mm][r]{43\rlap{\textsuperscript{\textit{p}}}}\makebox[5.37mm][r]{9\rlap{′}}\makebox[4.54mm][r]{\smash{}}\makebox[3.29mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.42mm][c]{\smash{—}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.30mm][c]{\smash{44\textsuperscript{\textit{p}} 9′ 5″}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.51mm][r]{43\rlap{\textsuperscript{\textit{p}}}}\makebox[5.41mm][r]{10\rlap{′}}\makebox[5.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.33mm][r]{43\rlap{\textsuperscript{\textit{p}}}}\makebox[9.80mm][l]{\smash{\hspace*{1.64mm}$\qfrac{1}{6}$}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.45mm}\hspace{5.06mm}\hspace{3.0mm}\hspace{5.13mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.36mm}\hspace{5.37mm}\hspace{4.54mm}\hspace{3.29mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.51mm}\hspace{5.41mm}\hspace{5.67mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.33mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{4.56mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[20.47mm][l]{\smash{\hspace*{2.97mm}\textbf{Mercurius}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.45mm][r]{22\rlap{°}}\makebox[5.06mm][r]{2\rlap{′}}\makebox[3.00mm][r]{\smash{}}\makebox[5.13mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.36mm][r]{22\rlap{\textsuperscript{\textit{p}}}}\makebox[5.37mm][r]{30\rlap{′}}\makebox[4.54mm][r]{30\rlap{″}}\makebox[3.29mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.42mm][c]{\smash{29\textsuperscript{\textit{p}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.30mm][c]{\smash{—}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.51mm][r]{22\rlap{\textsuperscript{\textit{p}}}}\makebox[5.41mm][r]{30\rlap{′}}\makebox[5.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.33mm][r]{22\rlap{\textsuperscript{\textit{p}}}}\makebox[9.80mm][l]{\smash{\hspace*{1.64mm}$\qfrac{1}{2}$}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.45mm}\hspace{5.06mm}\hspace{3.0mm}\hspace{5.13mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.36mm}\hspace{5.37mm}\hspace{4.54mm}\hspace{3.29mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{7.51mm}\hspace{5.41mm}\hspace{5.67mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.33mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{.4pt}{3.10mm}\hspace{1.2pt}\rule{.4pt}{3.10mm}\hspace{0.0mm}\hspace{20.47mm}\hspace{0.0mm}\rule{.4pt}{3.10mm}\hspace{0.0mm}\hspace{7.45mm}\hspace{5.06mm}\hspace{3.0mm}\hspace{5.13mm}\hspace{0.0mm}\rule{.4pt}{3.10mm}\hspace{0.0mm}\hspace{7.36mm}\hspace{5.37mm}\hspace{4.54mm}\hspace{3.29mm}\hspace{0.0mm}\rule{.4pt}{3.10mm}\hspace{0.0mm}\hspace{18.42mm}\hspace{0.0mm}\rule{.4pt}{3.10mm}\hspace{0.0mm}\hspace{18.3mm}\hspace{0.0mm}\rule{.4pt}{3.10mm}\hspace{0.0mm}\hspace{7.51mm}\hspace{5.41mm}\hspace{5.67mm}\hspace{0.0mm}\rule{.4pt}{3.10mm}\hspace{0.0mm}\hspace{8.33mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{3.10mm}\hspace{1.2pt}\rule{.4pt}{3.10mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.56mm}\rule{137.36mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{4.56mm}\rule{137.36mm}{.6pt}\par
\end{LBlock}

E lectione codicis et Platonis videtur \Name{al–Battānī} radium epicycli Martis male 39\textsuperscript{\textit{p}} 25′ 22″ pro 39\textsuperscript{\textit{p}} 27′ 22″ scripsisse; aut fortasse est \AR{كه} 25 amanuensium error pro \AR{كز} 27. — In reliquis planetis numeros \Name{Ptolemaei} servavit\PrNote{1}{221}{Apud \Name{al–Farghānī} radius epicycli lunaris est 6\textsuperscript{\textit{p}} $\qfrac{1}{3}$ tam in edit. Golii (cap. XVI, p. 65) quam in versione Latina Norimbergae impressa (1537, fol. 16,v.). Hanc editionem secutus sum in radio epicycli Martis statuendo; edit. Golii 39\textsuperscript{\textit{p}} $\qfrac{1}{6}$ praebet. }.

\Name{Astronomi khalifae al–Ma’mūn} in \textit{Tabula Probata} (teste \Name{Ibn Yūnus}, cap. VI, \Name{Caussin} p. 234–236), et \Name{Ḥabash}, f. 35,r. et seqq., aequationes medias planetarum ut al–Battānī habent; maximam Lunae aequationem 5°, omisso minuto. \Name{Ibn Yūnus}, l. c., paulum tantum immutavit mediam aequationem Veneris (46° 25′) et Mercurii (22° 24′).
\ComHead{Ad caput XXIX}{A29}{}{Ad caput XXIX.}
\ComPar{A29a}{a}{\Go{la-n48}{Pag. 48, l. 33-37}.}{}

Ut \Name{Ptolemaeus}, ita omnes mihi noti \Name{Arabici} astronomi diem a meridie supputant. \Name{Sédillot} tamen (ex I aut III inedito cap. \Name{Ibn Yūnus}?), p. 228 versionis \Name{Oloug Beg}, ait \Name{Yaḥyà ibn Abī Manṣūr}, praecipuum \textit{Tabulae Probatae} auctorem, a media nocte diem ut \Name{Hipparchum} incipere; idem, teste \Name{al–Bīrūnī}, \textit{Chron.} p. 6 text. et vers., fecit auctor Tabulae \textit{shahriyārān ash–shāh,} de qua iam p. 218, adn. 4 dixi.
\ComPar{A29b}{b}{\Go{la-n49}{Pag. 49, l. 8-13}.}{}

[\textit{Temporis aequatio.} — In theoria \Name{Albateniana} huius aequationis quaedam sunt notatu digna. Iis temporibus (et hodie quoque fere) maxima Solis retardatio respectu sui motus medii eveniebat circa 20° Aquarii; antecessio maxima paulo post initium Scorpii. Quod al– –Battānī significare vult verbis « \textit{locus deminutionis fere a $\qfrac{2}{3}$ Aquarii} » etc. Astronomi hodierni tempus medium ita definiverunt ut medium locum obtineret inter oscillationes motus solaris, atque ut correctio adhibenda tempori vero ob medium inveniendum (scilicet aequatio temporis) interdum additiva interdum subtractiva esset.

Aliter \Name{Ptolemaeus}, qui, ut postea in \textit{Tabulis manualibus} \Name{Theon} (cfr. \Name{Delambre}, \textbf{\textit{Histoire de l’astronomie ancienne,}} Paris 1817, t. II, p. 630–632), cursum temporis medii \Nal{222}ita determinavit ut tum cum tempore vero congrueret, cum tempus verum magis quam in omnibus reliquis anni partibus progressus esset, id est in initio Scorpii. Tunc ambo tempora congruent; in reliquis omnibus anni partibus tempus verum retardabit respectu medii, et correctio huic adhibenda ad verum tempus reperiendum, seu \textit{aequatio temporis,} semper erit additiva. Eius maxima quantitas igitur in 20° Aquarii contingebat, ut e tabula huius aequationis colligitur, quam \Name{Delambre}, \textit{Astr. anc.,} II, 632, iuxta \Name{Ptolemaeum} et \Name{Theonem} praebet.

\Name{Al–Battānī} contra, qua causa motus haud bene scio, tempus medium et verum tum supponit congruere, cum tempus verum in maxima sua retardatione exsistat, scilicet in 20° Aquarii; hoc enim significant verba « \textit{iuxta hoc nychthemerum} [20° Aquarii] \textit{reliqua nychthemera anni in hoc libro supputa} ». Manifeste igitur in omnibus reliquis anni partibus tempus verum \textit{antecedet} medium; correctio vel aequatio semper erit subtractiva, et maximam attinget quantitatem prope Scorpii initium, ut e tabula t. II, p. 64 patet.

Ambae viae ad eadem ducunt; sed tempus medium Ptolemaei tempus medium al–Battānī \textit{antecedit} tota aequatione maxima, quam Ptolemaeus 33\textsuperscript{\textit{m}} 30\textsuperscript{\textit{s}}, al–Battānī 31\textsuperscript{\textit{m}} 12\textsuperscript{\textit{s}} facit. Nam tempus medium Ptolemaei cum vero congruit quando hoc est in maxima sua antecessione; Albatenii contra quando verum est in maxima retardatione. Qua re al–Battānī, ut tabulas suas astronomicas cum Ptolemaei comparabiles redderet si in eas eodem temporis argumento intretur, omnes suas epochas motuum caelestium tanto augere debuit quanto istis motibus contingit in intervallo 31\textsuperscript{\textit{m}} 12\textsuperscript{\textit{s}}. Talis correctio negligenda est in omnibus planetarum motibus; in Sole paulo maior 1′; in Luna autem 18′ attingit. Hoc saltem pacto quodammodo intelligi potest, cur infra (l. 28–29) dicat \textit{se mediae longitudini Lunae in suis tabulis 18′ addidisse.} Ubi tempus medium Albatenii 0\textsuperscript{\textit{h}} 0\textsuperscript{\textit{m}} 0\textsuperscript{\textit{s}} est, Ptolemaei 0\textsuperscript{\textit{h}} 32\textsuperscript{\textit{m}} 12\textsuperscript{\textit{s}} attingit.

Consequitur etiam tabulas \Name{Ptolemaei} et \Name{al–Battānī}, aequationem temporis quod attinet, non posse inter se directe comparari. In altera enim aequatio nulla est cum maxima in altera. Si al–Battānī tabulam suam condidisset elementis quibus Ptolemaeus usus erat, summa aequationum amborum semper 33\textsuperscript{\textit{m}} 30\textsuperscript{\textit{s}} esset; sed haec summa semper paululum diversa est quoniam aequatio Albateniana elementis nonnihilo diversis (alia obliquitate eclipticae, alia orbitae solaris excentricitate, alia anni tropici longitudine) nititur. — \textsc{Schiaparelli}.]

Iuvat nunc referre quae, ex III cap. \Name{Ibn Yūnus}, narrat \Name{Delambre} p. 98: « Il [Ibn Yūnus] compte cinq méthodes différentes pour calculer l’équation du tems. La première est celle de Ptolémée. Théon nous l’a expliquée de façon à ne rien laisser à désirer. La seconde est celle des auteurs des Tables qui commencent par le point de l’écliptique où l’équation est nulle. Suivant la troisième, on commence par le point où l’équation est soustractive (et sans doute la plus grande); dans la quatrième, on commence la Table au point où l’équation est additive; enfin, dans la cinquième, on commence au point équinoxial du printemps. Toutes ces méthodes au fond n’en sont qu’une ».

\Name{Ḥabash}, f. 16,v., usum Ptolemaei sequitur.
\ComPar{A29c}{c}{\Go{la-n49}{Pag. 49, l. 15 sqq}.}{}

[« \textit{Medium locum Solis datum} » hic locum medium initialem significat; « \textit{locum medium alterum} » locum medium ad quem Sol tunc temporis pervenerit. Manifeste, ut in \textit{Almagesto,} problema est: datum intervallum temporis veri corrigere ut cognoscatur intervallum temporis medii ei respondens. — \textsc{Schiaparelli}.]

Praecepta et a \Name{Ptolemaeo}, \textit{Almag.} III, 8 (ed. Halma t. I, p. 207–210) et ab \Name{al–Battānī} haud multum perspicue exponuntur. Longe melius in commentario \Name{Theonis}, quem De\Name{lambre}\Nal{223} in adnotationibus ad illum Almagesti locum (ed. Halma, t. I, p. 28 adnotationum) refert. Hoc modo summatim describi possunt: datum veri temporis intervallum inter \textit{t} et \textit{t′} sit in intervallum temporis medii convertendum. Pro quoque \textit{t} et \textit{t′} tempore e tabulis Solis deducantur longitudines mediae et verae; differentia inter duas medias erit arcus eclipticae medio motu peractus, differentia inter duas veras arcus vero motu descriptus. Ascensionum rectarum intervalla quae duobus iis eclipticae arcubus respondent sumantur; exibunt arcus aequatoris qui tempus medium et tempus verum inter \textit{t} et \textit{t′} metiuntur. Differentia horum duorum aequatoris arcuum, in partes horae aequinoctialis conversa, erit correctio temporis veri qua medium invenitur, id est aequatio temporis; addetur tempori inaequali seu vero cum huius arcus aequatorialis brevior fuerit medio, aut de tempore inaequali demetur, cum arcus huius longior medio exstiterit. Exibit intervallum datum expressum nychthemeris mediis seu aequinoctialibus. « Suivant les modernes », inquit \Name{Delambre} l. c., « l’\textit{équation} du temps est l’excès de la longitude moyenne sur \textit{l’ascension droite vraie,} et cet excès converti en temps à raison de 15\textsuperscript{\textit{d}} par heure, est l’\textit{équation} du temps, qui sert à convertir le temps vrai en temps moyen. Ce procédé est au fond le même que celui de Ptolémée, à la réserve que le précepte de Ptolémée donne la différence de deux \textit{équations} du temps, au lieu que la règle moderne ne donne qu’une seule \textit{équation.} Avec nos tables d’\textit{équation du temps} nous corrigerions séparément les deux temps donnés, et nous prendrions la différence des deux temps corrigés, qui seroit l’intervalle exprimé en temps moyens ».

\Name{Tannery}, \textit{Recherches sur l’astronomie ancienne,} Paris 1893, p. 178, ait methodum Ptolemaicam usque ad \Name{Tychonem Brahe} viguisse. Cfr. \Name{Riccioli}, \textit{Alm. novum,} I, 177-78.
\ComPar{A29d}{d}{\Go{la-n49}{Pag. 49, l. 25-34}.}{}

[Dictio huius loci perobscura. Primum vult \textit{tempus medium, in methodo qua ipse usus} \textit{sit, semper minus futurum esse tempore quod locus Solis indicet,} id est tempore vero; haec patent ex iis quae in adn. \textbf{\textit{b}}, p. 221–22 dixi. — Addit postea \textit{id futurum esse per longissimum tempus,} eo usque quo \textit{motus apogei solaris} e praecessione oriens \textit{mutaverit} sensibili modo \textit{processum illius aequationis partis quae ex anomalia motus solaris provenit.} — Deinde loquitur de 18 minutis quibus longitudinem Lunae in epocha tabularum auxit; quorum causam in adn. \textbf{\textit{b}}, p. 222, exposui. — Demum, quae praecedunt confirmans, indicat aequationem suae tabulae \textit{subtrahendam semper} esse tempori vero ut medium exeat, et medio \textit{addendam} ut verum tempus inveniatur.

Verba « \textit{ad terminum longi spatii temporis, in quo variatio apogei Solis, quod in} \textit{ecliptica invenimus, crescet; qua re mutabitur quod ex inaequalitate motus Solis provenit} » duo magni momenti inventa indicant. Alterum, quod iam dixi, \textit{aequationem temporis} \textit{in annos lente cum motu saeculari apogei mutari;} alterum, de quo in adn. \textbf{\textit{c}} ad XXVIII cap. (pag. 216–219) dissertum est, \textit{falsam esse Ptolemaei sententiam de immutabili apogei} \textit{solaris distantia ab aequinoctio.} — \textsc{Schiaparelli}.]
\ComHead{Ad caput XXX}{A30}{}{Ad caput XXX.}
\ComPar{A30a}{a}{\Go{la-n50}{Pag. 50—pag. 51, l. 27}.}{}
\LFig{\begin{tikzpicture}[x=0.9878pt,y=-0.9878pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (203.00,213.86);
\draw[line width=1.42pt] (110.08,104.11) circle[radius=83.11];  % the circle about F through B and D
\draw[line width=1.39pt] (110.02,121.26) circle[radius=83.11];  % the circle about E
\draw[line width=1.36pt] (110.06,104.36) circle[radius=65.51];  % the eccentric about F
\draw[line width=1.33pt] (110.18,37.88) circle[radius=32.01];  % the epicycle about A
\draw[line width=1.44pt] (44.86,100.15) circle[radius=31.83];  % the epicycle about M
\draw[line width=1.31pt] (110.45,169.81) circle[radius=31.85];  % the epicycle about P
\draw[line width=1.34pt] (109.74,5.88) -- (110.38,204.37);  % the vertical line from the top of the upper epicycle to C
\draw[line width=1.42pt] (65.46,15.89) -- (110.17,121.38);  % from above H to E
\draw[line width=1.28pt] (110.01,38.24) -- (80.06,50.59);  % AH
\draw[line width=1.46pt] (14.80,89.68) -- (110.17,121.38);  % HME
\draw[line width=1.45pt] (13.15,97.35) -- (110.06,104.62);  % GMRF
\draw[line width=1.50pt] (5.57,139.34) -- (117.03,120.58);  % NKEL
\draw[line width=1.12pt] (44.66,99.81) -- (50.93,131.71);  % MK
\draw[line width=1.41pt] (37.71,205.65) -- (110.17,121.38);  % from below H to E
\draw[line width=1.29pt] (86.05,148.35) -- (110.36,169.87);  % HP
\draw[line width=1.30pt] (110.06,104.62) -- (117.03,120.58);  % FL
\node at (114.54,32.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.58pt}{7.68pt}{A}};
\node at (75.52,55.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.91pt}{6.98pt}{H}};
\node at (115.00,74.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.04pt}{6.77pt}{G}};
\node at (8.95,85.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.03pt}{7.34pt}{H}};
\node at (51.00,93.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.99pt}{6.98pt}{M}};
\node at (80.70,94.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.42pt}{6.93pt}{R}};
\node at (6.99,102.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{6.66pt}{G}};
\node at (114.19,100.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.73pt}{7.69pt}{F}};
\node at (31.54,111.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.82pt}{7.33pt}{B}};
\node at (198.41,110.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{6.88pt}{D}};
\node at (121.77,119.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{6.63pt}{L}};
\node at (114.89,125.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.11pt}{6.40pt}{E}};
\node at (47.15,138.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.46pt}{7.68pt}{K}};
\node at (114.49,142.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{6.19pt}{G}};
\node at (12.47,143.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.49pt}{7.33pt}{N}};
\node at (79.90,145.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.14pt}{6.75pt}{H}};
\node at (114.30,174.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.37pt}{6.98pt}{P}};
\node at (113.92,197.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.43pt}{6.60pt}{S}};
\node at (110.52,210.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.12pt}{5.72pt}{C}};
\end{tikzpicture}}

Hucusque omnia ex \textit{Almag.} V, 2 (ed. Halma t. I, p. 288–292) sumpta sunt. Figuram tamen et demonstrationem pag. 51, in codice et apud Platonem corruptas, facile in versione minimis mutationibus sanavi, \Name{Schiaparelli} duce. Figura codicis et Platonis haec est:

\Nal{224}[Dum quae in pag. 52–54 scripta leguntur satis bene congruunt cum \textit{Almagesti} doctrina, figura et demonstratio p. 51 (quales codex et Plato habent) falsae sunt et contrariae iis quae postea exponuntur et figurae p. 53. Manifeste scriptor archetypi unde codex Escurialensis et codex Platonis orti sunt, cum neglegenter figuram exarasset, stulte ei voluit demonstrationem accommodare. — Quid circulus sit qui, centrum in F habens, per B et D transit, intelligi non potest; inutilis prorsus. Deest autem punctum maximi momenti in theoria Ptolemaei, quod in figura correcta designatur littera F′; a Terra E distat quanto, ex opposita parte, centrum F excentrici, et indicat directionem veram apogei H epicycli, unde deducitur calculus arcus GH. Pro F′ consideratur ipsum centrum excentrici, et duabus rectis FM, EM definitur arcus quidam GH, qui falso ponitur esse arcus GH figurae pag. 53. Similis error in demonstratione. Parvis correctionibus p. 51, l. 13–18 factis, textus \Name{al–Battānī} bene restituitur. — \textsc{Schiaparelli}.]
\ComPar{A30b}{b}{\Go{la-n51}{Pag. 51, l. 36—pag. 52, l. 10}.}{}

Numeri omnes ex \textit{Almagesto} sumpti, ut suo loco notavi. Pro 5° 1′ inaequalitatis simplicis auctores \textit{Tabulae Probatae} (cfr. \Name{Ibn Yūnus} cap. VI, \Name{Caussin} p. 232) et \Name{Ḥabash} f. 35,r. et seqq., 5° tantum receperunt.

[Inaequalitas simplex in maxima sua quantitate (5° 1′) est \textit{minimus} valor aequationis maximae in epicyclo; maximus, iuxta Ptolemaeum, 7° 40′. Medius 6° 20′ $\qfrac{1}{2}$ provenit; talis esset maxima aequatio centri Lunae, nisi secunda inaequalitas, quam nos \textit{evectionem} vocamus, exstaret. Hodie valorem medium 6° 18′ ponunt; secundam inaequalitatem $\pm$ 1° 16′; ergo iuxta Ptolemaeum 5° 1′, 6° 20′ $\qfrac{1}{2}$, 7° 40′; iuxta recentiores 5° 2′, 6° 18′, 7° 34′. — \textsc{Schiaparelli}.]

Tertia inaequalitas, quam \textit{variationem} vocamus, ignota fuit ante \Name{Tychonem Brahe}; perperam eam quidam dixerunt \Name{Abū ’l–Wefā’} (m. 388 heg., inc. 2 Ian. 998 Chr.) iam invenisse, ut satis demonstravit \Name{Carra de Vaux}, \textit{L’Almageste d’Aboû ’l–Wéfa al–Bûzdjâni,} p. 434–471 (in Journal Asiatique, ser. VIII, t. 19, 1892). Sed in tabulis Ptolemaei (et Arabum), ut primus \Name{Tannery}, \textit{Rech. sur l’astr. ancienne,} p. 214 animadvertit, praeter terminum 1° 19′ 30″ sin (2 [{☾} $-$ {⊙}] $-$ \textit{m}), id est praeter evectionem\PrNote{1}{224}{Signo {☾} indico mediam Lunae longitudinem, {⊙} mediam longitudinem Solis, \textit{m} mediam anomaliam Lunae. }, terminus quoque 18′ sin 2 ({☾} $-$ {⊙}) reperitur qui est dimidia fere pars variationis. Cfr. etiam \Name{Carra de Vaux}, p. 470.
\ComPar{A30c}{c}{\Go{la-n53}{Pag. 53, l. 18–20}.}{}

[Verba Italicis litteris impressa, interpolata mihi videntur. Instituerat \Name{al–Battānī} antea calculum 42′ 38″ $= 60'\,\dfrac{1°\,53'}{2°\,40'}$; nunc, quasi res nova et miranda esset, docemur 2° 40′ $=$ 1° 53′ \Nal{225}$\dfrac{60'}{42'\,38''}$. Hoc calculo facto (qui 2° 39′ pro 2° 40′ praebet), interpolator noster, ignorans quid hic numerus sit, eum quaerit in VI columna tabulae et invenit sub argumento 110° quod nihil huius problematis interest; suo ipso errore implicatus, 110° in 120° mutat, ut redeat ad Ptolemaei numerum qui angulum AEM scilicet anomaliam mediam excentrici metitur. At in tabula numero 120° res prorsus diversa respondet. Manifeste auctor harum linearum nihil huius calculi intelligebat, et al–Battānī esse omnino nequit. — \textsc{Schiaparelli}.]
\ComPar{A30d}{d}{\Go{la-n54}{Pag. 54, l. 19–30}.}{}

[\textit{Tabulae lunares.} — Tabulis \Name{al–Battānī} cum \Name{Ptolemaei} comparatis, quae auctor narrat vera apparent. Motui Lunae in longitudine addidit correctionem iam antea (cap. XXVII, p. 42) motui Solis illatam, qua re elongatio media ({☾} $-$ {⊙}) restat ut apud Ptolemaeum. Motus anomalisticus quoque immutatus.

Motum Ptolemaicum nodi vel latitudinis\PrNote{1}{225}{Motus latitudinis apud al–Battānī est summa motus longitudinis et motus nodi.} ait se 27′ imminutum reperisse in intervallo 750 fere annorum quod est inter eum et Ptolemaeum. Amborum tabulis inter se comparatis, invenio motum Albatenianum latitudinis minorem quidem Ptolemaico, sed non exacte ea quantitate; certissime colligitur al–Battānī motum latitudinis tribus minutis in saeculo praecise minuisse, quod, in 750 annis, 22′ $\qfrac{1}{2}$ pro 27′ efficit. — Numerus tamen 27′ codicis et Platonis certus est, nam confirmatur iis quae in lineis 28–30 narrantur. Si in 750 annis correctio 27′ apparuerit, in 1200 annis circiter qui ab aera Dhū ’l–qarnayn elapsi sunt correctio 27′ $\dfrac{1200}{750}$ $=$ 43′,2 erit. Haec sunt $\qfrac{3}{4}$ gradus quibus motus latitudinis ab epocha aerae ad « \textit{hoc nostrum tempus} », ut al–Battānī ait, minuendus erat, ante quam epochae illius motus, notatae in ultima columna t. II, p. 72, supputarentur.

Mirum quibusdam videri potest \Name{al–Battānī} correctionem motus latitudinis (vel motus nodi) 27′ minutorum tantum (22′ $\qfrac{1}{2}$ in tabulis) in 750 annis invenisse, cum hoc temporis spatio correctio motus longitudinis haud minor 4° 31′ evasisset. Res ita explicatur: Veteres astronomi motum longitudinis Lunae ad motum Solis referebant, utentes epochis eclipsium observatarum; quanto igitur motus Solis errore afficiebatur, tanto motus Lunae in eodem intervallo temporis. Sed motus Solis (vel longitudo anni) ab observationibus pendebat aequinoctiorum, quorum quaeque erratum \textit{plurium horarum,} immo \textit{dierum,} praebere poterat. — Motus contra nodorum Lunae inveniebatur per Lunae situm respectu nodorum in iisdem eclipsibus; hic situs autem intra \textit{pauca minuta arcus} facile determinari poterat per magnitudinem eclipsium observatarum.

Addo comparationem tabularum lunarium \Name{Ptolemaei}, \Name{Albatenii} et \Name{Hansen}\PrNote{2}{225}{[Cuius numeri ex \textit{Monthly Notices of the} \textit{Royal Astronomical Society,} t. XV, p. 7, relata sunt. — \textsc{Schiaparelli}.] }:
\begin{LBlock}{11.9mm}{10.9mm}
\par\noindent\hspace*{13.95mm}\rule{161.11mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{13.95mm}\rule{161.11mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{13.95mm}\rule[-1mm]{.4pt}{12.43mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{12.43mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.43mm][c]{30.64mm}{\centering\fontsize{6.9}{7}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.43mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.43mm][c]{32.33mm}{\centering\fontsize{6.9}{7}\selectfont\leavevmode \textbf{Inclinatio orbitae\\lunaris.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.43mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.43mm][c]{32.09mm}{\centering\fontsize{6.9}{7}\selectfont\leavevmode \textbf{Motus medius\\longitudinis\\in 100 annis Romanis.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.43mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.43mm][c]{32.02mm}{\centering\fontsize{6.9}{7}\selectfont\leavevmode \textbf{Motus medius\\anomaliae\\in 100 annis Romanis.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.43mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.43mm][c]{32.06mm}{\centering\fontsize{6.9}{7}\selectfont\leavevmode \textbf{Motus medius\\latitudinis\\in 100 annis Romanis.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.43mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{12.43mm}}
\par\nointerlineskip\noindent\hspace*{13.95mm}\rule{161.11mm}{0.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{13.95mm}\rule{.4pt}{4.13mm}\hspace{1.2pt}\rule{.4pt}{4.13mm}\hspace{0.0mm}\hspace{30.64mm}\hspace{0.0mm}\rule{.4pt}{4.13mm}\hspace{0.0mm}\hspace{32.33mm}\hspace{0.0mm}\rule{.4pt}{4.13mm}\hspace{0.0mm}\hspace{32.09mm}\hspace{0.0mm}\rule{.4pt}{4.13mm}\hspace{0.0mm}\hspace{32.02mm}\hspace{0.0mm}\rule{.4pt}{4.13mm}\hspace{0.0mm}\hspace{32.06mm}\hspace{0.0mm}\rule{.4pt}{4.13mm}\hspace{1.2pt}\rule{.4pt}{4.13mm}\par\nointerlineskip
\par\fontsize{8.28}{12}\selectfont
\DL{\hspace*{13.95mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[30.64mm][l]{\smash{\hspace*{4.20mm}\textbf{Ptolemaeus}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.41mm][r]{5\rlap{°}}\makebox[3.78mm][r]{0\rlap{′}}\makebox[14.14mm][l]{\smash{\hspace*{0.75mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.02mm][r]{307\rlap{°}}\makebox[5.72mm][r]{21\rlap{′}}\makebox[5.68mm][r]{37\rlap{″}}\makebox[8.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.26mm][r]{198\rlap{°}}\makebox[5.73mm][r]{29\rlap{′}}\makebox[5.63mm][r]{56\rlap{″}}\makebox[8.40mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.38mm][r]{82\rlap{°}}\makebox[5.77mm][r]{2\rlap{′}}\makebox[5.76mm][r]{43\rlap{″}}\makebox[9.15mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{13.95mm}\rule{.4pt}{1.02mm}\hspace{1.2pt}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{30.64mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{14.41mm}\hspace{3.78mm}\hspace{14.14mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{12.02mm}\hspace{5.72mm}\hspace{5.68mm}\hspace{8.67mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{12.26mm}\hspace{5.73mm}\hspace{5.63mm}\hspace{8.4mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{11.38mm}\hspace{5.77mm}\hspace{5.76mm}\hspace{9.15mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{1.2pt}\rule{.4pt}{1.02mm}\par\nointerlineskip
\DL{\hspace*{13.95mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[30.64mm][l]{\smash{\hspace*{4.20mm}\textbf{Al-Battānī}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.41mm][r]{\smash{5}}\makebox[3.78mm][r]{\smash{0}}\makebox[14.14mm][l]{\smash{\hspace*{0.75mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.02mm][r]{\smash{307}}\makebox[5.72mm][r]{\smash{57}}\makebox[5.68mm][r]{\smash{46}}\makebox[8.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.26mm][r]{\smash{198}}\makebox[5.73mm][r]{\smash{29}}\makebox[5.63mm][r]{\smash{56}}\makebox[8.40mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.38mm][r]{\smash{81}}\makebox[5.77mm][r]{\smash{59}}\makebox[5.76mm][r]{\smash{43}}\makebox[9.15mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{13.95mm}\rule{.4pt}{1.02mm}\hspace{1.2pt}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{30.64mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{14.41mm}\hspace{3.78mm}\hspace{14.14mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{12.02mm}\hspace{5.72mm}\hspace{5.68mm}\hspace{8.67mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{12.26mm}\hspace{5.73mm}\hspace{5.63mm}\hspace{8.4mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{11.38mm}\hspace{5.77mm}\hspace{5.76mm}\hspace{9.15mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{1.2pt}\rule{.4pt}{1.02mm}\par\nointerlineskip
\DL{\hspace*{13.95mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[30.64mm][l]{\smash{\hspace*{4.20mm}\textbf{Hansen}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.41mm][r]{\smash{5}}\makebox[3.78mm][r]{\smash{8}}\makebox[14.14mm][l]{\smash{\hspace*{0.75mm}$\qfrac{2}{3}$}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.02mm][r]{\smash{307}}\makebox[5.72mm][r]{\smash{53}}\makebox[5.68mm][r]{\smash{40}}\makebox[8.67mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.26mm][r]{\smash{198}}\makebox[5.73mm][r]{\smash{50}}\makebox[5.63mm][r]{\smash{38}}\makebox[8.40mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.38mm][r]{\smash{82}}\makebox[5.77mm][r]{\smash{2}}\makebox[5.76mm][r]{\smash{40}}\makebox[9.15mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{13.95mm}\rule{.4pt}{1.02mm}\hspace{1.2pt}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{30.64mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{14.41mm}\hspace{3.78mm}\hspace{14.14mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{12.02mm}\hspace{5.72mm}\hspace{5.68mm}\hspace{8.67mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{12.26mm}\hspace{5.73mm}\hspace{5.63mm}\hspace{8.4mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{0.0mm}\hspace{11.38mm}\hspace{5.77mm}\hspace{5.76mm}\hspace{9.15mm}\hspace{0.0mm}\rule{.4pt}{1.02mm}\hspace{1.2pt}\rule{.4pt}{1.02mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{13.95mm}\rule{.4pt}{2.83mm}\hspace{1.2pt}\rule{.4pt}{2.83mm}\hspace{0.0mm}\hspace{30.64mm}\hspace{0.0mm}\rule{.4pt}{2.83mm}\hspace{0.0mm}\hspace{14.41mm}\hspace{3.78mm}\hspace{14.14mm}\hspace{0.0mm}\rule{.4pt}{2.83mm}\hspace{0.0mm}\hspace{12.02mm}\hspace{5.72mm}\hspace{5.68mm}\hspace{8.67mm}\hspace{0.0mm}\rule{.4pt}{2.83mm}\hspace{0.0mm}\hspace{12.26mm}\hspace{5.73mm}\hspace{5.63mm}\hspace{8.4mm}\hspace{0.0mm}\rule{.4pt}{2.83mm}\hspace{0.0mm}\hspace{11.38mm}\hspace{5.77mm}\hspace{5.76mm}\hspace{9.15mm}\hspace{0.0mm}\rule{.4pt}{2.83mm}\hspace{1.2pt}\rule{.4pt}{2.83mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{13.95mm}\rule{161.11mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{13.95mm}\rule{161.11mm}{.6pt}\par
\end{LBlock}

\Nal{226}\Name{Al–Battānī} ergo motum longitudinis multo melius quam \Name{Ptolemaeus} determinavit; inclinationem orbitae et motum anomaliae immutatos servavit; motum latitudinis minus bene correxit. Sed in hoc motu numerus Hansenii non est adeo certus, ut comparatio tuta fieri possit. — \textsc{Schiaparelli}.]

\Name{Astronomi khalifae al–Ma’mūn} in \textit{Tabula Probata} (cfr. \Name{Ibn Yūnus} cap. VI, \Name{Caussin} p. 232) motum longitudinis meliorem Ptolemaico iam invenerant, sed motum nodi nimis parvum statuerant. Motus lunares in anno Persico 365 dierum (sine intercalatione) ita sunt:
\begin{LBlock}{0.0mm}{0.0mm}
\par\noindent\hspace*{0.00mm}\rule{187.90mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{187.90mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{12.36mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{12.36mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.36mm][c]{30.98mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.36mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.36mm][c]{52.32mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{Motus medius longitudinis.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.36mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.36mm][c]{52.16mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{Motus medius anomaliae.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.36mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][12.36mm][c]{50.61mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{Motus medius nodi.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{12.36mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{12.36mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{187.90mm}{0.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.91mm}\hspace{1.2pt}\rule{.4pt}{4.91mm}\hspace{0.0mm}\hspace{30.98mm}\hspace{0.0mm}\rule{.4pt}{4.91mm}\hspace{0.0mm}\hspace{52.32mm}\hspace{0.0mm}\rule{.4pt}{4.91mm}\hspace{0.0mm}\hspace{52.16mm}\hspace{0.0mm}\rule{.4pt}{4.91mm}\hspace{0.0mm}\hspace{50.61mm}\hspace{0.0mm}\rule{.4pt}{4.91mm}\hspace{1.2pt}\rule{.4pt}{4.91mm}\par\nointerlineskip
\par\fontsize{8.28}{12}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[30.98mm][l]{\smash{\hspace*{2.36mm}\Name{Ptolemaeus}\PrMark{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.32mm][r]{129\rlap{°}}\makebox[5.70mm][r]{22\rlap{′}}\makebox[5.68mm][r]{46\rlap{″}}\makebox[6.39mm][r]{13\rlap{‴}}\makebox[7.59mm][r]{50\rlap{\textsuperscript{IV}}}\makebox[7.28mm][r]{32\rlap{\textsuperscript{V}}}\makebox[6.53mm][r]{30\rlap{\textsuperscript{VI}}}\makebox[4.83mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.03mm][r]{88\rlap{°}}\makebox[5.81mm][r]{43\rlap{′}}\makebox[5.59mm][r]{7\rlap{″}}\makebox[6.71mm][r]{28\rlap{‴}}\makebox[7.27mm][r]{41\rlap{\textsuperscript{IV}}}\makebox[7.95mm][r]{13\rlap{\textsuperscript{V}}}\makebox[6.25mm][r]{55\rlap{\textsuperscript{VI}}}\makebox[4.55mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.05mm][r]{19\rlap{°}}\makebox[5.73mm][r]{20\rlap{′}}\makebox[5.77mm][r]{0\rlap{″}}\makebox[6.56mm][r]{58\rlap{‴}}\makebox[7.46mm][r]{53\rlap{\textsuperscript{IV}}}\makebox[6.48mm][r]{52\rlap{\textsuperscript{V}}}\makebox[6.03mm][r]{25\rlap{\textsuperscript{VI}}}\makebox[4.53mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{30.98mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.32mm}\hspace{5.7mm}\hspace{5.68mm}\hspace{6.39mm}\hspace{7.59mm}\hspace{7.28mm}\hspace{6.53mm}\hspace{4.83mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.03mm}\hspace{5.81mm}\hspace{5.59mm}\hspace{6.71mm}\hspace{7.27mm}\hspace{7.95mm}\hspace{6.25mm}\hspace{4.55mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.05mm}\hspace{5.73mm}\hspace{5.77mm}\hspace{6.56mm}\hspace{7.46mm}\hspace{6.48mm}\hspace{6.03mm}\hspace{4.53mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[30.98mm][l]{\smash{\hspace*{2.36mm}\textit{Tabula probata}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.32mm][r]{\smash{129}}\makebox[5.70mm][r]{\smash{23}}\makebox[5.68mm][r]{\smash{5}}\makebox[6.39mm][r]{\smash{51}}\makebox[7.59mm][r]{\smash{}}\makebox[7.28mm][r]{\smash{}}\makebox[6.53mm][r]{\smash{}}\makebox[4.83mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.03mm][r]{\smash{88}}\makebox[5.81mm][r]{\smash{43}}\makebox[5.59mm][r]{\smash{7}}\makebox[6.71mm][r]{\smash{28}}\makebox[7.27mm][r]{\smash{41}}\makebox[7.95mm][r]{\smash{}}\makebox[6.25mm][r]{\smash{}}\makebox[4.55mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.05mm][r]{\smash{19}}\makebox[5.73mm][r]{\smash{19}}\makebox[5.77mm][r]{\smash{33}}\makebox[6.56mm][r]{\smash{40}}\makebox[7.46mm][r]{\smash{}}\makebox[6.48mm][r]{\smash{}}\makebox[6.03mm][r]{\smash{}}\makebox[4.53mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{30.98mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.32mm}\hspace{5.7mm}\hspace{5.68mm}\hspace{6.39mm}\hspace{7.59mm}\hspace{7.28mm}\hspace{6.53mm}\hspace{4.83mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.03mm}\hspace{5.81mm}\hspace{5.59mm}\hspace{6.71mm}\hspace{7.27mm}\hspace{7.95mm}\hspace{6.25mm}\hspace{4.55mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.05mm}\hspace{5.73mm}\hspace{5.77mm}\hspace{6.56mm}\hspace{7.46mm}\hspace{6.48mm}\hspace{6.03mm}\hspace{4.53mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[30.98mm][l]{\smash{\hspace*{2.36mm}\Name{Ḥabash}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.32mm][r]{\smash{129}}\makebox[5.70mm][r]{\smash{23}}\makebox[5.68mm][r]{\smash{6}}\makebox[6.39mm][r]{\smash{}}\makebox[7.59mm][r]{\smash{}}\makebox[7.28mm][r]{\smash{}}\makebox[6.53mm][r]{\smash{}}\makebox[4.83mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.03mm][r]{\smash{88}}\makebox[5.81mm][r]{\smash{43}}\makebox[5.59mm][r]{\smash{7}}\makebox[6.71mm][r]{\smash{}}\makebox[7.27mm][r]{\smash{}}\makebox[7.95mm][r]{\smash{}}\makebox[6.25mm][r]{\smash{}}\makebox[4.55mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.05mm][r]{\smash{19}}\makebox[5.73mm][r]{\smash{19}}\makebox[5.77mm][r]{\smash{39}}\makebox[6.56mm][r]{\smash{}}\makebox[7.46mm][r]{\smash{}}\makebox[6.48mm][r]{\smash{}}\makebox[6.03mm][r]{\smash{}}\makebox[4.53mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{30.98mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.32mm}\hspace{5.7mm}\hspace{5.68mm}\hspace{6.39mm}\hspace{7.59mm}\hspace{7.28mm}\hspace{6.53mm}\hspace{4.83mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.03mm}\hspace{5.81mm}\hspace{5.59mm}\hspace{6.71mm}\hspace{7.27mm}\hspace{7.95mm}\hspace{6.25mm}\hspace{4.55mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.05mm}\hspace{5.73mm}\hspace{5.77mm}\hspace{6.56mm}\hspace{7.46mm}\hspace{6.48mm}\hspace{6.03mm}\hspace{4.53mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[30.98mm][l]{\smash{\hspace*{2.36mm}\Name{al–Battānī}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.32mm][r]{\smash{129}}\makebox[5.70mm][r]{\smash{23}}\makebox[5.68mm][r]{\smash{8}}\makebox[6.39mm][r]{\smash{}}\makebox[7.59mm][r]{\smash{}}\makebox[7.28mm][r]{\smash{}}\makebox[6.53mm][r]{\smash{}}\makebox[4.83mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.03mm][r]{\smash{88}}\makebox[5.81mm][r]{\smash{43}}\makebox[5.59mm][r]{\smash{7}}\makebox[6.71mm][r]{\smash{}}\makebox[7.27mm][r]{\smash{}}\makebox[7.95mm][r]{\smash{}}\makebox[6.25mm][r]{\smash{}}\makebox[4.55mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.05mm][r]{\smash{19}}\makebox[5.73mm][r]{\smash{20}}\makebox[5.77mm][r]{\smash{37}}\makebox[6.56mm][r]{\smash{}}\makebox[7.46mm][r]{\smash{}}\makebox[6.48mm][r]{\smash{}}\makebox[6.03mm][r]{\smash{}}\makebox[4.53mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{30.98mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.32mm}\hspace{5.7mm}\hspace{5.68mm}\hspace{6.39mm}\hspace{7.59mm}\hspace{7.28mm}\hspace{6.53mm}\hspace{4.83mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.03mm}\hspace{5.81mm}\hspace{5.59mm}\hspace{6.71mm}\hspace{7.27mm}\hspace{7.95mm}\hspace{6.25mm}\hspace{4.55mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{0.0mm}\hspace{8.05mm}\hspace{5.73mm}\hspace{5.77mm}\hspace{6.56mm}\hspace{7.46mm}\hspace{6.48mm}\hspace{6.03mm}\hspace{4.53mm}\hspace{0.0mm}\rule{.4pt}{0.99mm}\hspace{1.2pt}\rule{.4pt}{0.99mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.53mm}\hspace{1.2pt}\rule{.4pt}{3.53mm}\hspace{0.0mm}\hspace{30.98mm}\hspace{0.0mm}\rule{.4pt}{3.53mm}\hspace{0.0mm}\hspace{8.32mm}\hspace{5.7mm}\hspace{5.68mm}\hspace{6.39mm}\hspace{7.59mm}\hspace{7.28mm}\hspace{6.53mm}\hspace{4.83mm}\hspace{0.0mm}\rule{.4pt}{3.53mm}\hspace{0.0mm}\hspace{8.03mm}\hspace{5.81mm}\hspace{5.59mm}\hspace{6.71mm}\hspace{7.27mm}\hspace{7.95mm}\hspace{6.25mm}\hspace{4.55mm}\hspace{0.0mm}\rule{.4pt}{3.53mm}\hspace{0.0mm}\hspace{8.05mm}\hspace{5.73mm}\hspace{5.77mm}\hspace{6.56mm}\hspace{7.46mm}\hspace{6.48mm}\hspace{6.03mm}\hspace{4.53mm}\hspace{0.0mm}\rule{.4pt}{3.53mm}\hspace{1.2pt}\rule{.4pt}{3.53mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{187.90mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{187.90mm}{.6pt}\par
\end{LBlock}\PrText{1}{226}{Hi numeri, usque ad sextas supputati, sunt in \textit{Almag.} IV, 3 (ed. Halma t. I, p. 222-25, et tabulae p. 226-237). Motus nodi ibi non indicatur, sed statim elicitur motum medium longitudinis de motu medio latitudinis demendo.}
\ComPar{A30e}{e}{\Go{la-n54}{Pag. 54, l. 33}.}{}

« \textit{Et ultra sphaeram Mercurii desinit} ». — In hoc ipso capite, p. 61, supputat umbram Terrae, cum Sol in maxima distantia geocentrica sit, 254 $\qfrac{2}{3}$ radios terrestres protendi ultra centrum Terrae. In L capite, p. 120–121, invenit
\begin{LBlock}{0.0mm}{0.0mm}
\DL{\mbox{}\rlap{\hspace*{28.89mm}\smash{\rlap{distantiam perigeam Mercurii}}}\rlap{\hspace*{106.20mm}\smash{\llap{64}}}\rlap{\hspace*{108.33mm}\smash{\rlap{$\qfrac{1}{6}$}}}\rlap{\hspace*{115.34mm}\smash{\rlap{radiorum terrestrium}}}}
\DL{\mbox{}\rlap{\hspace*{28.89mm}\smash{\rlap{distantiam apogeam Mercurii}}}\rlap{\hspace*{91.24mm}\smash{\rlap{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{106.20mm}\smash{\raisebox{-.55\baselineskip}{\llap{166}}}}\rlap{\hspace*{122.75mm}\smash{\raisebox{-.55\baselineskip}{\makebox[0pt][c]{»}}}}\rlap{\hspace*{144.59mm}\smash{\raisebox{-.55\baselineskip}{\makebox[0pt][c]{»}}}}}
\DL{\mbox{}\rlap{\hspace*{28.89mm}\smash{\rlap{distantiam perigeam Veneris}}}}
\DL{\mbox{}\rlap{\hspace*{28.89mm}\smash{\rlap{distantiam apogeam Veneris}}}\rlap{\hspace*{106.55mm}\smash{\llap{1070}}}\rlap{\hspace*{122.75mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{144.59mm}\smash{\makebox[0pt][c]{»}}}}
\end{LBlock}

\noindent Unde consequitur in systemate caelesti Albateniano umbram Terrae sphaeram Mercurii transgredi et in ipsam Veneris sphaeram ingredi.
\ComPar{A30f}{f}{\Go{la-n55}{Pag. 55, l. 15}.}{}

[Mercurius et Venus nunquam contra Solem oppositi cernuntur; hinc statim intelligitur cur neuter planeta in umbram Terrae incidere queat. — \textsc{Schiaparelli}.]
\ComPar{A30g}{g}{\Go{la-n56}{Pag. 56, l. 9–21}.}{}

\textit{Prima eclipsis} (Solis), die 8 āb (Augusti) 1202 a Dhū ’l–qarnayn, 891 Chr., hora 1\textsuperscript{\textit{h}} 7\textsuperscript{\textit{m}} $\qfrac{1}{2}$ in urbe ar–Raqqah\PrNote{2}{226}{Observationibus astronomicis anno 1835 factis \Name{Chesney} urbis longitudinem 39° 3′ 57″ E Gr. statuit, latitudinem 35° 55′ 35″ N; locus observationis fuit angulus N–W ruinarum palatii olim a khalifa Hārūn ar–Rashīd exstructi. } observata. Numerum 4995 fert apud \Name{Oppolzer}, \textit{Canon der Finsternisse} (Denkschriften der k. Akad. der Wissenschaften zu Wien, Mathem. Cl., t. LII, 1887).

\Nal{227}\Name{Halley} in dissertatione p. 56, adn. 2 indicata, elementa omnium harum eclipsium innumeris erroribus editionum Platonis purgare conatus est, cum radices mediorum motuum, quantum fieri poterat emendatas, e capitibus XXVII, XXVIII, XXX collexisset. Multa feliciter restituit. Sed emendationes tantum indicavit, calculis quibus eas invenerat omissis.

[Ad numeros codicis et Platonis rite corrigendos, auctoris supputationes ex eiusdem tabulis et hypothesibus repetendae erunt. Ac primum ait al–Battānī tempus coniunctionis verae octava parte circiter unius horae coniunctionem apparentem seu medium eclipsis antecessisse (vide p. 56, l. 16–17); unde sequitur tempus coniunctionis verae 1\textsuperscript{\textit{h}} 0\textsuperscript{\textit{m}} post meridiem. Praeterea dubium non est Albatenii tempus, horis temporariis in observando designatum, \textit{verum} esse, non \textit{medium}. Sole 19° Leonis gradum occupante, ex tabula Albateniana (t. II, p. 63) prodit aequatio nychthemerōn 3° 16′ $=$ 13\textsuperscript{\textit{m}} 4\textsuperscript{\textit{s}}, nempe subtrahenda; hinc tempus medium coniunctionis verae sive geocentricae 0\textsuperscript{\textit{h}} 47\textsuperscript{\textit{m}} post meridiem, missis aliquot temporis secundis, in hac re prorsus contemnendis. Calculus itaque, e tabularum tomo p. 72–83 petitus, ita se habet:
\begin{LBlock}{0.0mm}{8.2mm}
\DL{\mbox{}\rlap{\hspace*{26.51mm}\smash{\makebox[0pt][c]{Motus medii}}}\rlap{\hspace*{64.50mm}\smash{\makebox[0pt][c]{Long.{⊙} media}}}\rlap{\hspace*{98.12mm}\smash{\makebox[0pt][c]{Long.{☾} media}}}\rlap{\hspace*{131.90mm}\smash{\makebox[0pt][c]{Anom.{☾} med.}}}\rlap{\hspace*{165.34mm}\smash{\makebox[0pt][c]{Nodus asc. {☾}}}}}
\par\vspace{-0.61mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{9.83mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{33.87mm}}$}}}\rlap{\hspace*{53.46mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.63mm}}$}}}\rlap{\hspace*{86.62mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.07mm}}$}}}\rlap{\hspace*{120.04mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.02mm}}$}}}\rlap{\hspace*{153.42mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{26.33mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{0.34mm}
\DL{\mbox{}\rlap{\hspace*{9.80mm}\smash{\rlap{Dhū ’l–qar. 1191}}}\rlap{\hspace*{60.33mm}\smash{\llap{342}\rlap{°}}}\rlap{\hspace*{67.73mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{74.87mm}\smash{\llap{50}\rlap{″}}}\rlap{\hspace*{93.89mm}\smash{\llap{165}\rlap{°}}}\rlap{\hspace*{101.38mm}\smash{\llap{40}\rlap{′}}}\rlap{\hspace*{108.51mm}\smash{\llap{17}\rlap{″}}}\rlap{\hspace*{127.49mm}\smash{\llap{108}\rlap{°}}}\rlap{\hspace*{134.84mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{142.02mm}\smash{\llap{0}\rlap{″}}}\rlap{\hspace*{160.91mm}\smash{\llap{176}\rlap{°}}}\rlap{\hspace*{168.36mm}\smash{\llap{23}\rlap{′}}}\rlap{\hspace*{175.53mm}\smash{\llap{0}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{9.75mm}\smash{\rlap{$+$}}}\rlap{\hspace*{16.85mm}\smash{\rlap{11 annis}}}\rlap{\hspace*{60.33mm}\smash{\llap{359}}}\rlap{\hspace*{67.73mm}\smash{\llap{21}}}\rlap{\hspace*{74.87mm}\smash{\llap{47}}}\rlap{\hspace*{93.89mm}\smash{\llap{9}}}\rlap{\hspace*{101.38mm}\smash{\llap{35}}}\rlap{\hspace*{108.51mm}\smash{\llap{37}}}\rlap{\hspace*{127.49mm}\smash{\llap{282}}}\rlap{\hspace*{134.84mm}\smash{\llap{2}}}\rlap{\hspace*{142.02mm}\smash{\llap{11}}}\rlap{\hspace*{160.91mm}\smash{\llap{212}}}\rlap{\hspace*{168.36mm}\smash{\llap{42}}}\rlap{\hspace*{175.53mm}\smash{\llap{13}}}}
\DL{\mbox{}\rlap{\hspace*{9.80mm}\smash{\rlap{Tammūz (Iulio)}}}\rlap{\hspace*{60.33mm}\smash{\llap{150}}}\rlap{\hspace*{67.73mm}\smash{\llap{48}}}\rlap{\hspace*{74.87mm}\smash{\llap{17}}}\rlap{\hspace*{93.89mm}\smash{\llap{215}}}\rlap{\hspace*{101.38mm}\smash{\llap{59}}}\rlap{\hspace*{108.51mm}\smash{\llap{20}}}\rlap{\hspace*{127.49mm}\smash{\llap{198}}}\rlap{\hspace*{134.84mm}\smash{\llap{56}}}\rlap{\hspace*{142.02mm}\smash{\llap{33}}}\rlap{\hspace*{160.91mm}\smash{\llap{8}}}\rlap{\hspace*{168.36mm}\smash{\llap{6}}}\rlap{\hspace*{175.53mm}\smash{\llap{6}}}}
\DL{\mbox{}\rlap{\hspace*{9.75mm}\smash{\rlap{$+$}}}\rlap{\hspace*{16.85mm}\smash{\rlap{8 diebus}}}\rlap{\hspace*{60.33mm}\smash{\llap{7}}}\rlap{\hspace*{67.73mm}\smash{\llap{53}}}\rlap{\hspace*{74.87mm}\smash{\llap{7}}}\rlap{\hspace*{93.89mm}\smash{\llap{105}}}\rlap{\hspace*{101.38mm}\smash{\llap{24}}}\rlap{\hspace*{108.51mm}\smash{\llap{40}}}\rlap{\hspace*{127.49mm}\smash{\llap{104}}}\rlap{\hspace*{134.84mm}\smash{\llap{31}}}\rlap{\hspace*{142.02mm}\smash{\llap{12}}}\rlap{\hspace*{160.91mm}\smash{\llap{0}}}\rlap{\hspace*{168.36mm}\smash{\llap{25}}}\rlap{\hspace*{175.53mm}\smash{\llap{25}}}}
\DL{\mbox{}\rlap{\hspace*{9.75mm}\smash{\rlap{$+$}}}\rlap{\hspace*{16.85mm}\smash{\rlap{30 minutis}}}\rlap{\hspace*{60.33mm}\smash{\llap{0}}}\rlap{\hspace*{67.73mm}\smash{\llap{1}}}\rlap{\hspace*{74.87mm}\smash{\llap{14}}}\rlap{\hspace*{93.89mm}\smash{\llap{0}}}\rlap{\hspace*{101.38mm}\smash{\llap{16}}}\rlap{\hspace*{108.51mm}\smash{\llap{28}}}\rlap{\hspace*{127.49mm}\smash{\llap{0}}}\rlap{\hspace*{134.84mm}\smash{\llap{16}}}\rlap{\hspace*{142.02mm}\smash{\llap{20}}}\rlap{\hspace*{160.91mm}\smash{\llap{0}}}\rlap{\hspace*{168.36mm}\smash{\llap{0}}}\rlap{\hspace*{175.53mm}\smash{\llap{4}}}}
\DL{\mbox{}\rlap{\hspace*{9.75mm}\smash{\rlap{$+$}}}\rlap{\hspace*{16.85mm}\smash{\rlap{15 minutis}}}\rlap{\hspace*{60.33mm}\smash{\llap{0}}}\rlap{\hspace*{67.73mm}\smash{\llap{0}}}\rlap{\hspace*{74.87mm}\smash{\llap{37}}}\rlap{\hspace*{93.89mm}\smash{\llap{0}}}\rlap{\hspace*{101.38mm}\smash{\llap{8}}}\rlap{\hspace*{108.51mm}\smash{\llap{14}}}\rlap{\hspace*{127.49mm}\smash{\llap{0}}}\rlap{\hspace*{134.84mm}\smash{\llap{8}}}\rlap{\hspace*{142.02mm}\smash{\llap{10}}}\rlap{\hspace*{160.91mm}\smash{\llap{0}}}\rlap{\hspace*{168.36mm}\smash{\llap{0}}}\rlap{\hspace*{175.53mm}\smash{\llap{2}}}}
\DL{\mbox{}\rlap{\hspace*{9.75mm}\smash{\rlap{$+$}}}\rlap{\hspace*{16.85mm}\smash{\rlap{2 minutis}}}\rlap{\hspace*{60.33mm}\smash{\llap{0}}}\rlap{\hspace*{67.73mm}\smash{\llap{0}}}\rlap{\hspace*{74.87mm}\smash{\llap{5}}}\rlap{\hspace*{93.89mm}\smash{\llap{0}}}\rlap{\hspace*{101.38mm}\smash{\llap{1}}}\rlap{\hspace*{108.51mm}\smash{\llap{6}}}\rlap{\hspace*{127.49mm}\smash{\llap{0}}}\rlap{\hspace*{134.84mm}\smash{\llap{1}}}\rlap{\hspace*{142.02mm}\smash{\llap{5}}}\rlap{\hspace*{160.91mm}\smash{\llap{0}}}\rlap{\hspace*{168.36mm}\smash{\llap{0}}}\rlap{\hspace*{175.53mm}\smash{\llap{0}}}}
\par\vspace{0.50mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{53.20mm}\rule{23.84mm}{.4pt}}\rlap{\hspace*{86.48mm}\rule{23.93mm}{.4pt}}\rlap{\hspace*{120.04mm}\rule{23.85mm}{.4pt}}\rlap{\hspace*{153.37mm}\rule{23.80mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{-0.01mm}
\DL{\mbox{}\rlap{\hspace*{60.95mm}\smash{\llap{140}\rlap{°}}}\rlap{\hspace*{67.98mm}\smash{\llap{53}\rlap{′}}}\rlap{\hspace*{74.91mm}\smash{\llap{57}\rlap{″}}}\rlap{\hspace*{94.55mm}\smash{\llap{137}\rlap{°}}}\rlap{\hspace*{101.47mm}\smash{\llap{5}\rlap{′}}}\rlap{\hspace*{108.51mm}\smash{\llap{42}\rlap{″}}}\rlap{\hspace*{127.97mm}\smash{\llap{334}\rlap{°}}}\rlap{\hspace*{134.89mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{142.20mm}\smash{\llap{31}\rlap{″}}}\rlap{\hspace*{161.48mm}\smash{\llap{37}\rlap{°}}}\rlap{\hspace*{168.17mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{175.23mm}\smash{\llap{50}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{161.35mm}\smash{\llap{137}\rlap{°}}}\rlap{\hspace*{168.40mm}\smash{\llap{5}\rlap{′}}}\rlap{\hspace*{175.58mm}\smash{\llap{42}\rlap{″}}}}
\par\vspace{0.59mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{153.68mm}\rule{23.85mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.13mm}
\DL{\mbox{}\rlap{\hspace*{102.00mm}\smash{\rlap{motus medius {☾} in latit.}}}\rlap{\hspace*{161.57mm}\smash{\llap{174}\rlap{°}}}\rlap{\hspace*{168.44mm}\smash{\llap{42}\rlap{′}}}\rlap{\hspace*{175.71mm}\smash{\llap{32}\rlap{″}}}}
\par\vspace{3.51mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{\textit{a}) \textbf{\textit{Solis}}\PrMark{1}:}}}\rlap{\hspace*{26.60mm}\smash{\rlap{long. media}}}\rlap{\hspace*{75.44mm}\smash{\llap{140}\rlap{°}}}\rlap{\hspace*{82.94mm}\smash{\llap{53}\rlap{′}}}\rlap{\hspace*{90.03mm}\smash{\llap{57}\rlap{″}}}\rlap{\hspace*{101.78mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{148.41mm}\smash{\llap{140}\rlap{°}}}\rlap{\hspace*{155.77mm}\smash{\llap{53}\rlap{′}}}\rlap{\hspace*{162.82mm}\smash{\llap{57}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{apogeum 1202}}}\rlap{\hspace*{75.44mm}\smash{\llap{82}}}\rlap{\hspace*{82.94mm}\smash{\llap{25}}}\rlap{\hspace*{90.03mm}\smash{\llap{0}}}\rlap{\hspace*{101.78mm}\smash{\rlap{aequatio {⊙}}}}\rlap{\hspace*{139.11mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{148.41mm}\smash{\llap{1}}}\rlap{\hspace*{155.77mm}\smash{\llap{39}}}\rlap{\hspace*{162.82mm}\smash{\llap{37}}}}
\par\vspace{0.54mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.66mm}\rule{23.94mm}{.4pt}}\rlap{\hspace*{141.32mm}\rule{23.75mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.14mm}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{anomalia media {⊙}}}}\rlap{\hspace*{75.44mm}\smash{\llap{58}\rlap{°}}}\rlap{\hspace*{82.94mm}\smash{\llap{28}\rlap{′}}}\rlap{\hspace*{90.03mm}\smash{\llap{57}\rlap{″}}}\rlap{\hspace*{101.78mm}\smash{\rlap{long. vera {⊙}}}}\rlap{\hspace*{148.41mm}\smash{\llap{139}\rlap{°}}}\rlap{\hspace*{155.77mm}\smash{\llap{14}\rlap{′}}}\rlap{\hspace*{162.82mm}\smash{\llap{20}\rlap{″}}}}
\par\vspace{3.42mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{\textit{b}) \textbf{\textit{Lunae}}:}}}\rlap{\hspace*{26.60mm}\smash{\rlap{long. media}}}\rlap{\hspace*{75.44mm}\smash{\llap{137}\rlap{°}}}\rlap{\hspace*{82.94mm}\smash{\llap{5}\rlap{′}}}\rlap{\hspace*{90.03mm}\smash{\llap{42}\rlap{″}}}\rlap{\hspace*{101.78mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{148.41mm}\smash{\llap{137}\rlap{°}}}\rlap{\hspace*{155.77mm}\smash{\llap{5}\rlap{′}}}\rlap{\hspace*{162.82mm}\smash{\llap{42}\rlap{″}}}}
\par\vspace{-0.17mm}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{75.44mm}\smash{\llap{140}}}\rlap{\hspace*{82.94mm}\smash{\llap{53}}}\rlap{\hspace*{90.03mm}\smash{\llap{57}}}\rlap{\hspace*{101.78mm}\smash{\rlap{aequatio simplex}}}\rlap{\hspace*{139.01mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{148.41mm}\smash{\llap{2}}}\rlap{\hspace*{155.77mm}\smash{\llap{5}}}\rlap{\hspace*{162.82mm}\smash{\llap{48}}}}
\par\vspace{0.57mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{69.20mm}\rule{23.76mm}{.4pt}}\rlap{\hspace*{141.63mm}\rule{23.67mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.22mm}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{elongatio {☾}$-${⊙}}}}\rlap{\hspace*{75.44mm}\smash{\llap{3}}}\rlap{\hspace*{82.94mm}\smash{\llap{48}}}\rlap{\hspace*{90.03mm}\smash{\llap{15}}}\rlap{\hspace*{101.78mm}\smash{\rlap{long. vera {☾}}}}\rlap{\hspace*{148.41mm}\smash{\llap{139}\rlap{°}}}\rlap{\hspace*{155.77mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{162.82mm}\smash{\llap{30}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{dupla elong.: 2 ({☾}$-${⊙})}}}\rlap{\hspace*{75.44mm}\smash{\llap{7}\rlap{°}}}\rlap{\hspace*{82.94mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{90.03mm}\smash{\llap{30}\rlap{″}}}}
\par\vspace{3.30mm}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{anomalia media {☾}}}}\rlap{\hspace*{75.44mm}\smash{\llap{334}\rlap{°}}}\rlap{\hspace*{82.94mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{90.03mm}\smash{\llap{31}\rlap{″}}}\rlap{\hspace*{101.78mm}\smash{\rlap{med. mot. lat. {☾}}}}\rlap{\hspace*{148.41mm}\smash{\llap{174}\rlap{°}}}\rlap{\hspace*{155.77mm}\smash{\llap{42}\rlap{′}}}\rlap{\hspace*{162.82mm}\smash{\llap{32}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{aequatio anomaliae}}}\rlap{\hspace*{69.55mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{75.44mm}\smash{\llap{1}}}\rlap{\hspace*{82.94mm}\smash{\llap{5}}}\rlap{\hspace*{90.03mm}\smash{\llap{24}}}\rlap{\hspace*{101.78mm}\smash{\rlap{aequatio simplex}}}\rlap{\hspace*{139.48mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{148.41mm}\smash{\llap{2}}}\rlap{\hspace*{155.77mm}\smash{\llap{5}}}\rlap{\hspace*{162.82mm}\smash{\llap{48}}}}
\par\vspace{0.60mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{69.20mm}\rule{23.89mm}{.4pt}}\rlap{\hspace*{141.49mm}\rule{23.90mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{-0.05mm}
\DL{\mbox{}\rlap{\hspace*{26.60mm}\smash{\rlap{anomalia vera {☾}}}}\rlap{\hspace*{75.44mm}\smash{\llap{333}\rlap{°}}}\rlap{\hspace*{82.94mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{90.03mm}\smash{\llap{7}\rlap{″}}}\rlap{\hspace*{101.78mm}\smash{\rlap{motus verus lat.}}}\rlap{\hspace*{148.41mm}\smash{\llap{176}\rlap{°}}}\rlap{\hspace*{155.77mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{162.82mm}\smash{\llap{20}\rlap{″}}}}
\par\vspace{1.81mm}
\DL{\mbox{}\rlap{\hspace*{102.53mm}\smash{\rlap{dist. {☾} a nodo}}}\rlap{\hspace*{148.85mm}\smash{\llap{3}\rlap{°}}}\rlap{\hspace*{156.61mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{163.48mm}\smash{\llap{40}\rlap{″in coni.vera}}}}
\par\vspace{-0.07mm}
\DL{\mbox{}\rlap{\hspace*{102.53mm}\smash{\rlap{subtr. ob $\qfrac{1}{8}$ horae}}}\rlap{\hspace*{156.61mm}\smash{\llap{4}}}\rlap{\hspace*{163.48mm}\smash{\llap{8}}}}
\par\vspace{0.58mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{141.94mm}\rule{24.11mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{102.53mm}\smash{\rlap{dist. {☾} a nodo}}}\rlap{\hspace*{148.85mm}\smash{\llap{3}\rlap{°}}}\rlap{\hspace*{156.61mm}\smash{\llap{7}\rlap{′}}}\rlap{\hspace*{163.48mm}\smash{\llap{32}\rlap{″in coni app.}}}}
\par\vspace{0.14mm}
\DL{\mbox{}\rlap{\hspace*{102.53mm}\smash{\rlap{lat. vera {☾}}}}\rlap{\hspace*{140.43mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{148.85mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{156.61mm}\smash{\llap{16}\rlap{′}}}\rlap{\hspace*{163.48mm}\smash{\llap{18}\rlap{″in coni.app.}}}}
\end{LBlock}\PrText{1}{227}{Apogei longitudine, anno 1191 Dhū ’l–qarnayn, 82° 15′ supputata; cfr. adn. \textbf{\textit{c}} ad XXVIII cap. (p. 214). }

\Nal{228}Elementa eclipsis hoc modo deducta in I columna tabellae hic infra appositae collexi; at iisdem uti non licuit pro instituto nostro. Nam al–Battānī longitudinem Lunae e tabulis suis non sumpsit; immo posuit, quod ex observatione certum erat, longitudines veras Solis et Lunae aequales esse. Itaque pro Luna 139° 14′ accepit loco 139° 11′ 30″ quae tabulae dabant.

Sequentis tabellae columna II exhibet numeros quos al–Battānī ex hac sua hypothesi invenire debuit; quos cum codicis et Platonis numeris, in columnis III et IV expositis, comparare nunc fas erit. Adiectae sunt quoque, in columna V, Halleyi emendationes, quarum supra mentio facta est.
\begin{LBlock}{0.0mm}{0.0mm}
\DL{\mbox{}\rlap{\hspace*{86.12mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Col. I.}}}}}\rlap{\hspace*{114.70mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Col. II.}}}}}\rlap{\hspace*{139.42mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Cod. Esc.}}}}}\rlap{\hspace*{159.88mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Plato}}}}}\rlap{\hspace*{179.52mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Corr. Hal.}}}}}}
\par\vspace{-0.78mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{73.95mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.95mm}}$}}}\rlap{\hspace*{102.73mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.94mm}}$}}}\rlap{\hspace*{131.46mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.78mm}}$}}}\rlap{\hspace*{151.59mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{16.45mm}}$}}}\rlap{\hspace*{173.54mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{13.38mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{0.56mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo media Solis}}}\rlap{\hspace*{80.96mm}\smash{\llap{140}\rlap{°}}}\rlap{\hspace*{88.27mm}\smash{\llap{53}\rlap{′}}}\rlap{\hspace*{95.55mm}\smash{\llap{57}\rlap{″}}}\rlap{\hspace*{109.78mm}\smash{\llap{140}\rlap{°}}}\rlap{\hspace*{117.32mm}\smash{\llap{53}\rlap{′}}}\rlap{\hspace*{124.63mm}\smash{\llap{57}\rlap{″}}}\rlap{\hspace*{138.86mm}\smash{\llap{140}\rlap{°}}}\rlap{\hspace*{146.18mm}\smash{\llap{54}\rlap{′}}}\rlap{\hspace*{159.44mm}\smash{\llap{140}\rlap{°}}}\rlap{\hspace*{166.97mm}\smash{\llap{54}\rlap{′}}}\rlap{\hspace*{173.54mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.64mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.96mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{183.42mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{186.88mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo vera Solis}}}\rlap{\hspace*{80.96mm}\smash{\llap{139}}}\rlap{\hspace*{88.27mm}\smash{\llap{14}}}\rlap{\hspace*{95.55mm}\smash{\llap{20}}}\rlap{\hspace*{109.78mm}\smash{\llap{139}}}\rlap{\hspace*{117.32mm}\smash{\llap{14}}}\rlap{\hspace*{124.63mm}\smash{\llap{20}}}\rlap{\hspace*{138.86mm}\smash{\llap{139}}}\rlap{\hspace*{146.18mm}\smash{\llap{14}}}\rlap{\hspace*{159.44mm}\smash{\llap{139}}}\rlap{\hspace*{166.97mm}\smash{\llap{14}}}\rlap{\hspace*{173.54mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.64mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.96mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{183.42mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{186.88mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo media Lunae}}}\rlap{\hspace*{80.96mm}\smash{\llap{137}}}\rlap{\hspace*{88.27mm}\smash{\llap{5}}}\rlap{\hspace*{95.55mm}\smash{\llap{42}}}\rlap{\hspace*{109.78mm}\smash{\llap{137}}}\rlap{\hspace*{117.32mm}\smash{\llap{8}}}\rlap{\hspace*{124.63mm}\smash{\llap{32}}}\rlap{\hspace*{138.86mm}\smash{\llap{\textit{134}}}}\rlap{\hspace*{146.18mm}\smash{\llap{7}}}\rlap{\hspace*{159.44mm}\smash{\llap{137}}}\rlap{\hspace*{166.97mm}\smash{\llap{\textit{50}}}}\rlap{\hspace*{179.39mm}\smash{\llap{137}\rlap{°}}}\rlap{\hspace*{186.61mm}\smash{\llap{6}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo vera Lunae}}}\rlap{\hspace*{80.96mm}\smash{\llap{139}}}\rlap{\hspace*{88.27mm}\smash{\llap{11}}}\rlap{\hspace*{95.55mm}\smash{\llap{30}}}\rlap{\hspace*{109.78mm}\smash{\llap{139}}}\rlap{\hspace*{117.32mm}\smash{\llap{14}}}\rlap{\hspace*{124.63mm}\smash{\llap{20}}}\rlap{\hspace*{138.86mm}\smash{\llap{139}}}\rlap{\hspace*{146.18mm}\smash{\llap{14}}}\rlap{\hspace*{159.44mm}\smash{\llap{139}}}\rlap{\hspace*{166.97mm}\smash{\llap{14}}}\rlap{\hspace*{173.54mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.64mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.96mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{183.42mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{186.88mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Anomalia vera Lunae}}}\rlap{\hspace*{80.96mm}\smash{\llap{333}}}\rlap{\hspace*{88.27mm}\smash{\llap{10}}}\rlap{\hspace*{95.55mm}\smash{\llap{7}}}\rlap{\hspace*{109.78mm}\smash{\llap{333}}}\rlap{\hspace*{117.32mm}\smash{\llap{12}}}\rlap{\hspace*{124.63mm}\smash{\llap{57}}}\rlap{\hspace*{138.86mm}\smash{\llap{\textit{332}}}}\rlap{\hspace*{146.18mm}\smash{\llap{\textit{57}}}}\rlap{\hspace*{159.44mm}\smash{\llap{\textit{332}}}}\rlap{\hspace*{166.97mm}\smash{\llap{\textit{57}}}}\rlap{\hspace*{179.39mm}\smash{\llap{333}}}\rlap{\hspace*{186.61mm}\smash{\llap{7}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Motus med. lat. Lunae}}}\rlap{\hspace*{80.96mm}\smash{\llap{174}}}\rlap{\hspace*{88.27mm}\smash{\llap{42}}}\rlap{\hspace*{95.55mm}\smash{\llap{32}}}\rlap{\hspace*{109.78mm}\smash{\llap{174}}}\rlap{\hspace*{117.32mm}\smash{\llap{45}}}\rlap{\hspace*{124.63mm}\smash{\llap{22}}}\rlap{\hspace*{138.86mm}\smash{\llap{174}}}\rlap{\hspace*{146.18mm}\smash{\llap{43}}}\rlap{\hspace*{159.44mm}\smash{\llap{174}}}\rlap{\hspace*{166.97mm}\smash{\llap{43}}}\rlap{\hspace*{173.54mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.64mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.96mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{183.42mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{186.88mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Motus verus lat. Lunae}}}\rlap{\hspace*{80.96mm}\smash{\llap{176}}}\rlap{\hspace*{88.27mm}\smash{\llap{48}}}\rlap{\hspace*{95.55mm}\smash{\llap{20}}}\rlap{\hspace*{109.78mm}\smash{\llap{176}}}\rlap{\hspace*{117.32mm}\smash{\llap{51}}}\rlap{\hspace*{124.63mm}\smash{\llap{10}}}\rlap{\hspace*{138.86mm}\smash{\llap{176}}}\rlap{\hspace*{146.18mm}\smash{\llap{51}}}\rlap{\hspace*{159.44mm}\smash{\llap{176}}}\rlap{\hspace*{166.97mm}\smash{\llap{\textit{11}}}}\rlap{\hspace*{179.39mm}\smash{\llap{176}}}\rlap{\hspace*{186.61mm}\smash{\llap{51}}}}
\par\vspace{-0.07mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Latitudo vera {☾} in medio eclipsis}}}\rlap{\hspace*{80.96mm}\smash{\llap{0}}}\rlap{\hspace*{88.27mm}\smash{\llap{16}}}\rlap{\hspace*{95.55mm}\smash{\llap{18}}}\rlap{\hspace*{109.78mm}\smash{\llap{0}}}\rlap{\hspace*{117.32mm}\smash{\llap{16}}}\rlap{\hspace*{124.63mm}\smash{\llap{12}}}\rlap{\hspace*{138.86mm}\smash{\llap{0}}}\rlap{\hspace*{146.18mm}\smash{\llap{16}}}\rlap{\hspace*{159.44mm}\smash{\llap{0}}}\rlap{\hspace*{166.97mm}\smash{\llap{16}}}\rlap{\hspace*{173.54mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.64mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.96mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{183.42mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{186.88mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Motus verus lat. {☾} in medio eclipsis}}}\rlap{\hspace*{80.96mm}\smash{\llap{176}}}\rlap{\hspace*{88.27mm}\smash{\llap{52}}}\rlap{\hspace*{95.55mm}\smash{\llap{25}}}\rlap{\hspace*{109.78mm}\smash{\llap{176}}}\rlap{\hspace*{117.32mm}\smash{\llap{55}}}\rlap{\hspace*{124.63mm}\smash{\llap{15}}}\rlap{\hspace*{138.86mm}\smash{\llap{176}}}\rlap{\hspace*{146.18mm}\smash{\llap{55}}}\rlap{\hspace*{159.44mm}\smash{\llap{\textit{177}}}}\rlap{\hspace*{166.97mm}\smash{\llap{\textit{11}}}}\rlap{\hspace*{179.39mm}\smash{\llap{176}}}\rlap{\hspace*{186.61mm}\smash{\llap{55}}}}
\end{LBlock}

Missis parvis differentiis unius duorumve minutorum, comparatio columnae II cum numeris codicis Escurialensis citra omnem dubitationem probat duas correctiones esse afferendas codici, scilicet \AR{قلز} 137° pro \AR{قلد} 134° in longitudine media Lunae, et \AR{سلج يج} 333° 13′ pro \AR{سلب نز} 332° 57′ in Lunae anomalia vera. — Numeri corrupti codicis et Platonis notis Italicis seu inclinatis impressi sunt. — \textsc{Schiaparelli}.]
\ComPar{A30h}{h}{\Go{la-n56}{Pag. 56, l. 22—pag. 57, l. 9}.}{}

\textit{Secunda eclipsis} (Solis) die 22 kānūn posterioris 1212 Dhū ’l–qarnayn, i. e. 22 Ianuarii 901 Chr., 20\textsuperscript{\textit{h}} $\qfrac{1}{3}$ fere in urbe Antiochia\PrNote{1}{228}{Iuxta mappam M. \Name{Hartmann}, \textit{Karte} \textit{des Liwa Haleb,} 1 : 220 000 (in Zeitschrift der Gesellschaft für Erdkunde zu Berlin, t. XXIV, 1894), urbis longitudo 36° 8′ $\qfrac{2}{3}$ E Gr., latitudo 36° 11′ 52″ N.} observata. — In canone \Name{Oppolzer} numerum 5016 fert.

[Meridies, de qua al–Battānī loquitur, certe meridies \textit{vera} est seu culminatio Solis\PrNote{2}{228}{[Veteribus astronomis una tantum \textit{meridies} nota fuit, idest quae diem naturalem in \textit{medio} dividit, ideoque \Gr{μεσημβρία} appellata est vel \textit{media dies.} — \textsc{Schiaparelli}.] }. Antiochiae igitur 20\textsuperscript{\textit{h}} 20\textsuperscript{\textit{m}} fuit tempus \textit{verum} observationis, in urbe ar–Raqqah 20\textsuperscript{\textit{h}} 30\textsuperscript{\textit{m}}, vel paulo plus, ut al–Battānī vult. Hinc eruitur tempus \textit{medium} ar–Raqqah 20\textsuperscript{\textit{h}} 29\textsuperscript{\textit{m}}, cum aequatio nychthemerōn pro octavo Aquarii gradu 15′ $=$ 1\textsuperscript{\textit{m}} inveniatur (vide tabulas in t. II, p. 61). Ait autem coniunctionem veram 50\textsuperscript{\textit{m}} posterius evenisse; eius coniunctionis tempus medium igitur fuit 21\textsuperscript{\textit{h}} 19\textsuperscript{\textit{m}} pro meridiano ar–Raqqah vel paulo plus. Qua re pro 21\textsuperscript{\textit{h}} 20\textsuperscript{\textit{m}} calculis ducere oportebit.
\begin{LBlock}{7.4mm}{7.9mm}
\DL{\mbox{}\rlap{\hspace*{26.47mm}\smash{\makebox[0pt][c]{Motus medii}}}\rlap{\hspace*{65.31mm}\smash{\makebox[0pt][c]{Long.{⊙} media}}}\rlap{\hspace*{99.14mm}\smash{\makebox[0pt][c]{Long.{☾} media}}}\rlap{\hspace*{132.61mm}\smash{\makebox[0pt][c]{Anom.{☾} med.}}}\rlap{\hspace*{165.69mm}\smash{\makebox[0pt][c]{Nodus asc. {☾}}}}}
\par\vspace{-0.77mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{9.84mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{33.88mm}}$}}}\rlap{\hspace*{53.34mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.98mm}}$}}}\rlap{\hspace*{87.03mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.81mm}}$}}}\rlap{\hspace*{120.64mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.99mm}}$}}}\rlap{\hspace*{154.16mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.99mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{0.55mm}
\DL{\mbox{}\rlap{\hspace*{9.89mm}\smash{\rlap{Dhū ’l-qar. 1211}}}\rlap{\hspace*{59.72mm}\smash{\llap{343}\rlap{°}}}\rlap{\hspace*{67.57mm}\smash{\llap{0}\rlap{′}}}\rlap{\hspace*{74.89mm}\smash{\llap{0}\rlap{″}}}\rlap{\hspace*{93.77mm}\smash{\llap{299}\rlap{°}}}\rlap{\hspace*{101.42mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{108.00mm}\smash{\llap{30}\rlap{″}}}\rlap{\hspace*{127.47mm}\smash{\llap{148}\rlap{°}}}\rlap{\hspace*{135.07mm}\smash{\llap{1}\rlap{′}}}\rlap{\hspace*{142.23mm}\smash{\llap{59}\rlap{″}}}\rlap{\hspace*{161.21mm}\smash{\llap{203}\rlap{°}}}\rlap{\hspace*{168.75mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{175.93mm}\smash{\llap{23}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{9.80mm}\smash{\rlap{Kānūn priore}}}\rlap{\hspace*{59.72mm}\smash{\llap{301}}}\rlap{\hspace*{67.57mm}\smash{\llap{36}}}\rlap{\hspace*{74.89mm}\smash{\llap{34}}}\rlap{\hspace*{93.77mm}\smash{\llap{71}}}\rlap{\hspace*{101.42mm}\smash{\llap{58}}}\rlap{\hspace*{108.00mm}\smash{\llap{41}}}\rlap{\hspace*{127.47mm}\smash{\llap{37}}}\rlap{\hspace*{135.07mm}\smash{\llap{53}}}\rlap{\hspace*{142.23mm}\smash{\llap{5}}}\rlap{\hspace*{161.21mm}\smash{\llap{16}}}\rlap{\hspace*{168.75mm}\smash{\llap{12}}}\rlap{\hspace*{175.93mm}\smash{\llap{10}}}}
\DL{\mbox{}\rlap{\hspace*{9.36mm}\smash{\rlap{$+$}}}\rlap{\hspace*{15.47mm}\smash{\rlap{22 diebus}}}\rlap{\hspace*{59.72mm}\smash{\llap{21}}}\rlap{\hspace*{67.57mm}\smash{\llap{41}}}\rlap{\hspace*{74.89mm}\smash{\llap{3}}}\rlap{\hspace*{93.77mm}\smash{\llap{289}}}\rlap{\hspace*{101.42mm}\smash{\llap{52}}}\rlap{\hspace*{108.00mm}\smash{\llap{51}}}\rlap{\hspace*{127.47mm}\smash{\llap{287}}}\rlap{\hspace*{135.07mm}\smash{\llap{25}}}\rlap{\hspace*{142.23mm}\smash{\llap{47}}}\rlap{\hspace*{161.21mm}\smash{\llap{1}}}\rlap{\hspace*{168.75mm}\smash{\llap{9}}}\rlap{\hspace*{175.93mm}\smash{\llap{55}}}}
\end{LBlock}
\LMark{\Nal{229}}
\begin{LBlock}{0.0mm}{7.1mm}
\DL{\mbox{}\rlap{\hspace*{25.92mm}\smash{\makebox[0pt][c]{Motus medii}}}\rlap{\hspace*{65.22mm}\smash{\makebox[0pt][c]{Long.{⊙} media}}}\rlap{\hspace*{98.71mm}\smash{\makebox[0pt][c]{Long.{☾} media}}}\rlap{\hspace*{132.50mm}\smash{\makebox[0pt][c]{Anom.{☾} med.}}}\rlap{\hspace*{165.61mm}\smash{\makebox[0pt][c]{Nodus asc. {☾}}}}}
\par\vspace{-0.82mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{10.58mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{33.95mm}}$}}}\rlap{\hspace*{53.91mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.99mm}}$}}}\rlap{\hspace*{87.47mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.94mm}}$}}}\rlap{\hspace*{120.27mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.61mm}}$}}}\rlap{\hspace*{154.35mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.81mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{0.59mm}
\DL{\mbox{}\rlap{\hspace*{9.87mm}\smash{\rlap{$+$}}}\rlap{\hspace*{20.58mm}\smash{\llap{20}}}\rlap{\hspace*{23.02mm}\smash{\rlap{horis}}}\rlap{\hspace*{60.46mm}\smash{\llap{0}}}\rlap{\hspace*{68.08mm}\smash{\llap{49}}}\rlap{\hspace*{75.12mm}\smash{\llap{17}}}\rlap{\hspace*{94.02mm}\smash{\llap{10}}}\rlap{\hspace*{101.54mm}\smash{\llap{58}}}\rlap{\hspace*{108.58mm}\smash{\llap{49}}}\rlap{\hspace*{127.57mm}\smash{\llap{10}}}\rlap{\hspace*{135.05mm}\smash{\llap{53}}}\rlap{\hspace*{142.13mm}\smash{\llap{15}}}\rlap{\hspace*{160.94mm}\smash{\llap{0}}}\rlap{\hspace*{168.42mm}\smash{\llap{2}}}\rlap{\hspace*{175.55mm}\smash{\llap{39}}}}
\DL{\mbox{}\rlap{\hspace*{9.87mm}\smash{\rlap{$+$}}}\rlap{\hspace*{20.58mm}\smash{\llap{1}}}\rlap{\hspace*{23.02mm}\smash{\rlap{hora}}}\rlap{\hspace*{60.46mm}\smash{\llap{0}}}\rlap{\hspace*{68.08mm}\smash{\llap{2}}}\rlap{\hspace*{75.12mm}\smash{\llap{28}}}\rlap{\hspace*{94.02mm}\smash{\llap{0}}}\rlap{\hspace*{101.54mm}\smash{\llap{32}}}\rlap{\hspace*{108.58mm}\smash{\llap{56}}}\rlap{\hspace*{127.57mm}\smash{\llap{0}}}\rlap{\hspace*{135.05mm}\smash{\llap{32}}}\rlap{\hspace*{142.13mm}\smash{\llap{40}}}\rlap{\hspace*{160.94mm}\smash{\llap{0}}}\rlap{\hspace*{168.42mm}\smash{\llap{0}}}\rlap{\hspace*{175.55mm}\smash{\llap{8}}}}
\DL{\mbox{}\rlap{\hspace*{9.87mm}\smash{\rlap{$+$}}}\rlap{\hspace*{20.58mm}\smash{\llap{$\qfrac{1}{3}$}}}\rlap{\hspace*{23.02mm}\smash{\rlap{horae}}}\rlap{\hspace*{60.46mm}\smash{\llap{0}}}\rlap{\hspace*{68.08mm}\smash{\llap{0}}}\rlap{\hspace*{75.12mm}\smash{\llap{49}}}\rlap{\hspace*{94.02mm}\smash{\llap{0}}}\rlap{\hspace*{101.54mm}\smash{\llap{10}}}\rlap{\hspace*{108.58mm}\smash{\llap{59}}}\rlap{\hspace*{127.57mm}\smash{\llap{0}}}\rlap{\hspace*{135.05mm}\smash{\llap{10}}}\rlap{\hspace*{142.13mm}\smash{\llap{53}}}\rlap{\hspace*{160.94mm}\smash{\llap{0}}}\rlap{\hspace*{168.42mm}\smash{\llap{0}}}\rlap{\hspace*{175.55mm}\smash{\llap{3}}}}
\par\vspace{0.57mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{53.83mm}\rule{23.50mm}{.4pt}}\rlap{\hspace*{87.51mm}\rule{23.90mm}{.4pt}}\rlap{\hspace*{121.15mm}\rule{23.86mm}{.4pt}}\rlap{\hspace*{154.66mm}\rule{23.81mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.14mm}
\DL{\mbox{}\rlap{\hspace*{60.46mm}\smash{\llap{307}\rlap{°}}}\rlap{\hspace*{68.08mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{75.12mm}\smash{\llap{11}\rlap{″}}}\rlap{\hspace*{94.02mm}\smash{\llap{312}\rlap{°}}}\rlap{\hspace*{101.54mm}\smash{\llap{50}\rlap{′}}}\rlap{\hspace*{108.58mm}\smash{\llap{6}\rlap{″}}}\rlap{\hspace*{127.57mm}\smash{\llap{124}\rlap{°}}}\rlap{\hspace*{135.05mm}\smash{\llap{57}\rlap{′}}}\rlap{\hspace*{142.13mm}\smash{\llap{39}\rlap{″}}}\rlap{\hspace*{160.94mm}\smash{\llap{220}\rlap{°}}}\rlap{\hspace*{168.42mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{175.55mm}\smash{\llap{10}\rlap{″}}}}
\par\vspace{0.08mm}
\DL{\mbox{}\rlap{\hspace*{160.94mm}\smash{\llap{312}}}\rlap{\hspace*{168.42mm}\smash{\llap{50}}}\rlap{\hspace*{175.55mm}\smash{\llap{6}}}}
\par\vspace{0.64mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{154.35mm}\rule{24.57mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{-0.07mm}
\DL{\mbox{}\rlap{\hspace*{108.85mm}\smash{\rlap{Motus medius latit. {☾}}}}\rlap{\hspace*{161.70mm}\smash{\llap{173}\rlap{°}}}\rlap{\hspace*{168.60mm}\smash{\llap{26}\rlap{′}}}\rlap{\hspace*{176.21mm}\smash{\llap{24}\rlap{″}}}}
\par\vspace{1.93mm}
\DL{\mbox{}\rlap{\hspace*{0.58mm}\smash{\rlap{\textit{a}) \textbf{\textit{Solis}}:}}}\rlap{\hspace*{24.30mm}\smash{\rlap{long. media}}}\rlap{\hspace*{75.03mm}\smash{\llap{307}\rlap{°}}}\rlap{\hspace*{82.38mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{89.63mm}\smash{\llap{11}\rlap{″}}}\rlap{\hspace*{101.67mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{148.68mm}\smash{\llap{307}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{11}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.30mm}\smash{\rlap{apogeum}}}\rlap{\hspace*{75.03mm}\smash{\llap{82}}}\rlap{\hspace*{82.38mm}\smash{\llap{34}}}\rlap{\hspace*{89.63mm}\smash{\llap{0}}}\rlap{\hspace*{101.67mm}\smash{\rlap{aequatio {⊙}}}}\rlap{\hspace*{138.50mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{148.68mm}\smash{\llap{1}}}\rlap{\hspace*{155.59mm}\smash{\llap{25}}}\rlap{\hspace*{162.76mm}\smash{\llap{40}}}}
\par\vspace{0.55mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.21mm}\rule{23.68mm}{.4pt}}\rlap{\hspace*{141.03mm}\rule{23.85mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.12mm}
\DL{\mbox{}\rlap{\hspace*{24.30mm}\smash{\rlap{anom. media {⊙}}}}\rlap{\hspace*{75.03mm}\smash{\llap{224}\rlap{°}}}\rlap{\hspace*{82.38mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{89.63mm}\smash{\llap{11}\rlap{″}}}\rlap{\hspace*{101.67mm}\smash{\rlap{long. vera {⊙}}}}\rlap{\hspace*{148.68mm}\smash{\llap{308}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{35}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{51}\rlap{″}}}}
\par\vspace{1.84mm}
\DL{\mbox{}\rlap{\hspace*{0.58mm}\smash{\rlap{\textit{b}) \textbf{\textit{Lunae}}:}}}\rlap{\hspace*{24.30mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{75.03mm}\smash{\llap{312}\rlap{°}}}\rlap{\hspace*{82.38mm}\smash{\llap{50}\rlap{′}}}\rlap{\hspace*{89.63mm}\smash{\llap{6}\rlap{″}}}\rlap{\hspace*{101.67mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{148.68mm}\smash{\llap{312}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{50}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{6}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.30mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{75.03mm}\smash{\llap{307}}}\rlap{\hspace*{82.38mm}\smash{\llap{10}}}\rlap{\hspace*{89.63mm}\smash{\llap{11}}}\rlap{\hspace*{101.67mm}\smash{\rlap{aequatio simplex}}}\rlap{\hspace*{138.50mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{148.68mm}\smash{\llap{4}}}\rlap{\hspace*{155.59mm}\smash{\llap{14}}}\rlap{\hspace*{162.76mm}\smash{\llap{0}}}}
\par\vspace{0.54mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.30mm}\rule{23.59mm}{.4pt}}\rlap{\hspace*{141.16mm}\rule{23.94mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.05mm}
\DL{\mbox{}\rlap{\hspace*{24.30mm}\smash{\rlap{elongatio {☾}$-${⊙}}}}\rlap{\hspace*{75.03mm}\smash{\llap{5}}}\rlap{\hspace*{82.38mm}\smash{\llap{39}}}\rlap{\hspace*{89.63mm}\smash{\llap{55}}}\rlap{\hspace*{101.67mm}\smash{\rlap{long. vera {☾}}}}\rlap{\hspace*{148.68mm}\smash{\llap{308}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{6}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.30mm}\smash{\rlap{dupla elongatio}}}\rlap{\hspace*{75.03mm}\smash{\llap{11}\rlap{°}}}\rlap{\hspace*{82.38mm}\smash{\llap{19}\rlap{′}}}\rlap{\hspace*{89.63mm}\smash{\llap{50}\rlap{″}}}}
\par\vspace{1.80mm}
\DL{\mbox{}\rlap{\hspace*{24.30mm}\smash{\rlap{anomalia med. {☾}}}}\rlap{\hspace*{75.03mm}\smash{\llap{124}\rlap{°}}}\rlap{\hspace*{82.38mm}\smash{\llap{57}\rlap{′}}}\rlap{\hspace*{89.63mm}\smash{\llap{39}\rlap{″}}}\rlap{\hspace*{101.67mm}\smash{\rlap{med. mot. lat. {☾}}}}\rlap{\hspace*{148.68mm}\smash{\llap{173}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{26}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{24}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.30mm}\smash{\rlap{aequatio anomaliae}}}\rlap{\hspace*{65.33mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{75.03mm}\smash{\llap{1}}}\rlap{\hspace*{82.38mm}\smash{\llap{41}}}\rlap{\hspace*{89.63mm}\smash{\llap{0}}}\rlap{\hspace*{101.67mm}\smash{\rlap{aequatio simplex}}}\rlap{\hspace*{138.50mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{148.68mm}\smash{\llap{4}}}\rlap{\hspace*{155.59mm}\smash{\llap{14}}}\rlap{\hspace*{162.76mm}\smash{\llap{0}}}}
\par\vspace{0.63mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.08mm}\rule{23.86mm}{.4pt}}\rlap{\hspace*{141.11mm}\rule{23.55mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.08mm}
\DL{\mbox{}\rlap{\hspace*{75.03mm}\smash{\llap{126}\rlap{°}}}\rlap{\hspace*{82.38mm}\smash{\llap{38}\rlap{′}}}\rlap{\hspace*{89.63mm}\smash{\llap{39}\rlap{″}}}\rlap{\hspace*{101.67mm}\smash{\rlap{motus verus lat. {☾}}}}\rlap{\hspace*{148.68mm}\smash{\llap{169}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{12}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{24}\rlap{″}}}}
\par\vspace{1.84mm}
\DL{\mbox{}\rlap{\hspace*{101.67mm}\smash{\rlap{dist. {☾} a nodo}}}\rlap{\hspace*{148.68mm}\smash{\llap{10}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{47}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{36}\rlap{″ in coni.vera}}}}
\DL{\mbox{}\rlap{\hspace*{101.67mm}\smash{\rlap{add. ob 50\textsuperscript{\textit{m}}}}}\rlap{\hspace*{155.59mm}\smash{\llap{27}}}\rlap{\hspace*{162.76mm}\smash{\llap{33}}}}
\par\vspace{0.57mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{141.82mm}\rule{23.73mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.12mm}
\DL{\mbox{}\rlap{\hspace*{101.67mm}\smash{\rlap{dist. {☾} a nodo}}}\rlap{\hspace*{148.68mm}\smash{\llap{11}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{9}\rlap{″ in coni. app.}}}}
\DL{\mbox{}\rlap{\hspace*{101.67mm}\smash{\rlap{latit. vera {☾}}}}\rlap{\hspace*{148.68mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{155.59mm}\smash{\llap{58}\rlap{′}}}\rlap{\hspace*{162.76mm}\smash{\llap{25}\rlap{″in coni. app.}}}}
\end{LBlock}

Momenta eclipsis hoc calculo reperta in columna I sequentis tabellae inscripta sunt. Longitudines verae Solis et Lunae paucis tantum secundis inter se differunt; unde patet tempus coniunctionis verae ex observatione derivatum optime cum tabulis Albatenianis consentire. Al–Battānī tamen utriusque sideris longitudinem veram 308° 35′ sive uno fere minuto minorem posuit; qua hypothesi accepta, eius computationes in columna II restituere conatus sum. Demum in tribus columnis sequentibus numeros codicis, Platonis et Halleyi ad comparationem instituendam adieci.
\begin{LBlock}{0.0mm}{0.0mm}
\DL{\mbox{}\rlap{\hspace*{67.44mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Col I}}}}}\rlap{\hspace*{100.74mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Col. II}}}}}\rlap{\hspace*{130.11mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Cod. Esc.}}}}}\rlap{\hspace*{155.01mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Plato}}}}}\rlap{\hspace*{180.46mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Halley}}}}}}
\par\vspace{-0.60mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{55.46mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.91mm}}$}}}\rlap{\hspace*{88.88mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.86mm}}$}}}\rlap{\hspace*{122.39mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.40mm}}$}}}\rlap{\hspace*{147.09mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.58mm}}$}}}\rlap{\hspace*{172.41mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.18mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{0.60mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo media Solis}}}\rlap{\hspace*{62.63mm}\smash{\llap{307}\rlap{°}}}\rlap{\hspace*{70.03mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{77.11mm}\smash{\llap{11}\rlap{″}}}\rlap{\hspace*{96.19mm}\smash{\llap{307}\rlap{°}}}\rlap{\hspace*{103.53mm}\smash{\llap{9}\rlap{′}}}\rlap{\hspace*{110.70mm}\smash{\llap{20}\rlap{″}}}\rlap{\hspace*{129.43mm}\smash{\llap{307}\rlap{°}}}\rlap{\hspace*{136.64mm}\smash{\llap{9}\rlap{′}}}\rlap{\hspace*{154.53mm}\smash{\llap{307}\rlap{°}}}\rlap{\hspace*{161.70mm}\smash{\llap{9}\rlap{′}}}\rlap{\hspace*{173.21mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.04mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.00mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{182.01mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{185.16mm}\smash{\makebox[0pt][c]{.}}}}
\par\vspace{-0.09mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo media Lunae}}}\rlap{\hspace*{62.63mm}\smash{\llap{312}}}\rlap{\hspace*{70.03mm}\smash{\llap{50}}}\rlap{\hspace*{77.11mm}\smash{\llap{6}}}\rlap{\hspace*{96.19mm}\smash{\llap{312}}}\rlap{\hspace*{103.53mm}\smash{\llap{49}}}\rlap{\hspace*{110.70mm}\smash{\llap{0}}}\rlap{\hspace*{129.43mm}\smash{\llap{312}}}\rlap{\hspace*{136.64mm}\smash{\llap{49}}}\rlap{\hspace*{154.53mm}\smash{\llap{312}}}\rlap{\hspace*{161.70mm}\smash{\llap{49}}}\rlap{\hspace*{173.21mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.04mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.00mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{182.01mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{185.16mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo vera Solis}}}\rlap{\hspace*{62.63mm}\smash{\llap{308}}}\rlap{\hspace*{70.03mm}\smash{\llap{35}}}\rlap{\hspace*{77.11mm}\smash{\llap{51}}}\rlap{\hspace*{96.19mm}\smash{\llap{308}}}\rlap{\hspace*{103.53mm}\smash{\llap{35}}}\rlap{\hspace*{110.70mm}\smash{\llap{0}}}\rlap{\hspace*{129.43mm}\smash{\llap{308}}}\rlap{\hspace*{136.64mm}\smash{\llap{35}}}\rlap{\hspace*{154.53mm}\smash{\llap{308}}}\rlap{\hspace*{161.70mm}\smash{\llap{35}}}\rlap{\hspace*{173.21mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.04mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.00mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{182.01mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{185.16mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Longitudo vera Lunae}}}\rlap{\hspace*{62.63mm}\smash{\llap{308}}}\rlap{\hspace*{70.03mm}\smash{\llap{36}}}\rlap{\hspace*{77.11mm}\smash{\llap{6}}}\rlap{\hspace*{96.19mm}\smash{\llap{308}}}\rlap{\hspace*{103.53mm}\smash{\llap{35}}}\rlap{\hspace*{110.70mm}\smash{\llap{0}}}\rlap{\hspace*{129.43mm}\smash{\llap{308}}}\rlap{\hspace*{136.64mm}\smash{\llap{35}}}\rlap{\hspace*{154.53mm}\smash{\llap{308}}}\rlap{\hspace*{161.70mm}\smash{\llap{35}}}\rlap{\hspace*{173.21mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.04mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.00mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{182.01mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{185.16mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Anomalia vera Lunae}}}\rlap{\hspace*{62.63mm}\smash{\llap{126}}}\rlap{\hspace*{70.03mm}\smash{\llap{38}}}\rlap{\hspace*{77.11mm}\smash{\llap{39}}}\rlap{\hspace*{96.19mm}\smash{\llap{126}}}\rlap{\hspace*{103.53mm}\smash{\llap{37}}}\rlap{\hspace*{110.70mm}\smash{\llap{33}}}\rlap{\hspace*{129.43mm}\smash{\llap{126}}}\rlap{\hspace*{136.64mm}\smash{\llap{\textit{32}}}}\rlap{\hspace*{154.53mm}\smash{\llap{\textit{156}}}}\rlap{\hspace*{161.70mm}\smash{\llap{\textit{55}}}}\rlap{\hspace*{179.58mm}\smash{\llap{126}\rlap{°}}}\rlap{\hspace*{186.48mm}\smash{\llap{35}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Mot. med. latit. Lunae}}}\rlap{\hspace*{62.63mm}\smash{\llap{173}}}\rlap{\hspace*{70.03mm}\smash{\llap{26}}}\rlap{\hspace*{77.11mm}\smash{\llap{24}}}\rlap{\hspace*{96.19mm}\smash{\llap{173}}}\rlap{\hspace*{103.53mm}\smash{\llap{25}}}\rlap{\hspace*{110.70mm}\smash{\llap{18}}}\rlap{\hspace*{129.43mm}\smash{\llap{173}}}\rlap{\hspace*{136.64mm}\smash{\llap{25}}}\rlap{\hspace*{154.53mm}\smash{\llap{173}}}\rlap{\hspace*{161.70mm}\smash{\llap{\textit{55}}}}\rlap{\hspace*{179.58mm}\smash{\llap{173}}}\rlap{\hspace*{186.48mm}\smash{\llap{25}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Mot. verus latit. Lunae}}}\rlap{\hspace*{62.63mm}\smash{\llap{169}}}\rlap{\hspace*{70.03mm}\smash{\llap{12}}}\rlap{\hspace*{77.11mm}\smash{\llap{24}}}\rlap{\hspace*{96.19mm}\smash{\llap{169}}}\rlap{\hspace*{103.53mm}\smash{\llap{11}}}\rlap{\hspace*{110.70mm}\smash{\llap{18}}}\rlap{\hspace*{129.43mm}\smash{\llap{\textit{199}}}}\rlap{\hspace*{136.64mm}\smash{\llap{11}}}\rlap{\hspace*{154.53mm}\smash{\llap{169}}}\rlap{\hspace*{161.70mm}\smash{\llap{\textit{41}}}}\rlap{\hspace*{179.58mm}\smash{\llap{169}}}\rlap{\hspace*{186.48mm}\smash{\llap{11}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{id. in medio eclipsis}}}\rlap{\hspace*{62.63mm}\smash{\llap{168}}}\rlap{\hspace*{70.03mm}\smash{\llap{44}}}\rlap{\hspace*{77.11mm}\smash{\llap{51}}}\rlap{\hspace*{96.19mm}\smash{\llap{168}}}\rlap{\hspace*{103.53mm}\smash{\llap{43}}}\rlap{\hspace*{110.70mm}\smash{\llap{45}}}\rlap{\hspace*{129.43mm}\smash{\llap{\textit{198}}}}\rlap{\hspace*{136.64mm}\smash{\llap{45}}}\rlap{\hspace*{154.53mm}\smash{\llap{168}}}\rlap{\hspace*{161.70mm}\smash{\llap{45}}}\rlap{\hspace*{173.21mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.04mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.00mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{182.01mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{185.16mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\rlap{Vera latitudo Lunae}}}\rlap{\hspace*{62.63mm}\smash{\llap{0}}}\rlap{\hspace*{70.03mm}\smash{\llap{58}}}\rlap{\hspace*{77.11mm}\smash{\llap{25}}}\rlap{\hspace*{96.19mm}\smash{\llap{0}}}\rlap{\hspace*{103.53mm}\smash{\llap{58}}}\rlap{\hspace*{110.70mm}\smash{\llap{29}}}\rlap{\hspace*{129.43mm}\smash{\llap{0}}}\rlap{\hspace*{136.64mm}\smash{\llap{59}}}\rlap{\hspace*{154.53mm}\smash{\llap{0}}}\rlap{\hspace*{161.70mm}\smash{\llap{59}}}\rlap{\hspace*{173.21mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{176.04mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{179.00mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{182.01mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{185.16mm}\smash{\makebox[0pt][c]{.}}}}
\end{LBlock}

Codicis errores igitur sunt: in anomalia Lunae \AR{لب} 32′ pro \AR{لز} 37′; in motu vero latit. {☾} \AR{قضط} 199° pro \AR{قصط} 169°; in motu vero lat. {☾} in medio eclipsis \AR{قضح} 198° pro \AR{قصح} 168°. — \textsc{Schiaparelli}.]
\ComPar{A30i}{i}{\Go{la-n57}{Pag. 57, l. 10-20}.}{\Nal{230}}

\textit{Tertia eclipsis} (Lunae), die 23 Tammūz 1194 a Dhū ’l–qarnayn, i. e. 23 Iulii 883 Chr., perpaulo magis quam 8 horis aequinoctialibus post meridiem observata in urbe ar–Raqqah. Numerum 3232 in canone \Name{Oppolzer} fert.

[Sole Leonis gradus 4° 2′ occupante, aequatio nychthemerōn 3° 4′ sive 12\textsuperscript{\textit{m}} 16\textsuperscript{\textit{s}} subtrahenda invenitur; unde tempus verum mediae eclipsis, idemque oppositionis verae perpaulo magis quam 7\textsuperscript{\textit{h}} 48\textsuperscript{\textit{m}}. Cuius temporis ope in Albatenianas tabulas ingressus, numeros ubique Albatenianis minores nactus sum. Re autem attentius perpensa, vidi vocabulum \textit{perpaulo} ita posse interpretari, ut loco 7\textsuperscript{\textit{h}} 48\textsuperscript{\textit{m}} libentius 7\textsuperscript{\textit{h}} 55\textsuperscript{\textit{m}} assumantur.
\begin{LBlock}{0.0mm}{7.4mm}
\DL{\mbox{}\rlap{\hspace*{26.31mm}\smash{\makebox[0pt][c]{Motus medii}}}\rlap{\hspace*{65.04mm}\smash{\makebox[0pt][c]{Long.{⊙} media}}}\rlap{\hspace*{99.13mm}\smash{\makebox[0pt][c]{Long.{☾} media}}}\rlap{\hspace*{132.44mm}\smash{\makebox[0pt][c]{Anom.{☾} media}}}\rlap{\hspace*{166.15mm}\smash{\makebox[0pt][c]{Nodus asc. {☾}}}}}
\par\vspace{-0.74mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{9.56mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{33.10mm}}$}}}\rlap{\hspace*{53.11mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.04mm}}$}}}\rlap{\hspace*{87.60mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{22.97mm}}$}}}\rlap{\hspace*{120.66mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.91mm}}$}}}\rlap{\hspace*{154.26mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.22mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{0.46mm}
\DL{\mbox{}\rlap{\hspace*{9.33mm}\smash{\rlap{Dhū ’l–qar. 1191}}}\rlap{\hspace*{59.95mm}\smash{\llap{342}\rlap{°}}}\rlap{\hspace*{67.55mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{74.62mm}\smash{\llap{50}\rlap{″}}}\rlap{\hspace*{93.77mm}\smash{\llap{165}\rlap{°}}}\rlap{\hspace*{101.33mm}\smash{\llap{40}\rlap{′}}}\rlap{\hspace*{108.31mm}\smash{\llap{17}\rlap{″}}}\rlap{\hspace*{127.50mm}\smash{\llap{108}\rlap{°}}}\rlap{\hspace*{135.06mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{142.21mm}\smash{\llap{0}\rlap{″}}}\rlap{\hspace*{161.15mm}\smash{\llap{176}\rlap{°}}}\rlap{\hspace*{168.75mm}\smash{\llap{23}\rlap{′}}}\rlap{\hspace*{175.99mm}\smash{\llap{0}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{9.29mm}\smash{\rlap{$+$}}}\rlap{\hspace*{17.47mm}\smash{\llap{3}}}\rlap{\hspace*{19.73mm}\smash{\rlap{annis}}}\rlap{\hspace*{59.95mm}\smash{\llap{359}}}\rlap{\hspace*{67.55mm}\smash{\llap{17}}}\rlap{\hspace*{74.62mm}\smash{\llap{19}}}\rlap{\hspace*{93.77mm}\smash{\llap{28}}}\rlap{\hspace*{101.33mm}\smash{\llap{9}}}\rlap{\hspace*{108.31mm}\smash{\llap{24}}}\rlap{\hspace*{127.50mm}\smash{\llap{266}}}\rlap{\hspace*{135.06mm}\smash{\llap{9}}}\rlap{\hspace*{142.21mm}\smash{\llap{22}}}\rlap{\hspace*{161.15mm}\smash{\llap{57}}}\rlap{\hspace*{168.75mm}\smash{\llap{58}}}\rlap{\hspace*{175.99mm}\smash{\llap{53}}}}
\DL{\mbox{}\rlap{\hspace*{9.73mm}\smash{\rlap{Ḥazīrān (Iun.)}}}\rlap{\hspace*{59.95mm}\smash{\llap{120}}}\rlap{\hspace*{67.55mm}\smash{\llap{14}}}\rlap{\hspace*{74.62mm}\smash{\llap{58}}}\rlap{\hspace*{93.77mm}\smash{\llap{167}}}\rlap{\hspace*{101.33mm}\smash{\llap{31}}}\rlap{\hspace*{108.31mm}\smash{\llap{14}}}\rlap{\hspace*{127.50mm}\smash{\llap{153}}}\rlap{\hspace*{135.06mm}\smash{\llap{55}}}\rlap{\hspace*{142.21mm}\smash{\llap{40}}}\rlap{\hspace*{161.15mm}\smash{\llap{6}}}\rlap{\hspace*{168.75mm}\smash{\llap{27}}}\rlap{\hspace*{175.99mm}\smash{\llap{37}}}}
\DL{\mbox{}\rlap{\hspace*{9.51mm}\smash{\rlap{$+$}}}\rlap{\hspace*{20.04mm}\smash{\llap{23}}}\rlap{\hspace*{22.53mm}\smash{\rlap{diebus}}}\rlap{\hspace*{59.95mm}\smash{\llap{22}}}\rlap{\hspace*{67.55mm}\smash{\llap{40}}}\rlap{\hspace*{74.62mm}\smash{\llap{11}}}\rlap{\hspace*{93.77mm}\smash{\llap{303}}}\rlap{\hspace*{101.33mm}\smash{\llap{3}}}\rlap{\hspace*{108.31mm}\smash{\llap{26}}}\rlap{\hspace*{127.50mm}\smash{\llap{300}}}\rlap{\hspace*{135.06mm}\smash{\llap{29}}}\rlap{\hspace*{142.21mm}\smash{\llap{41}}}\rlap{\hspace*{161.15mm}\smash{\llap{1}}}\rlap{\hspace*{168.75mm}\smash{\llap{13}}}\rlap{\hspace*{175.99mm}\smash{\llap{5}}}}
\DL{\mbox{}\rlap{\hspace*{9.51mm}\smash{\rlap{$+$}}}\rlap{\hspace*{20.04mm}\smash{\llap{7}}}\rlap{\hspace*{22.53mm}\smash{\rlap{horis}}}\rlap{\hspace*{59.95mm}\smash{\llap{0}}}\rlap{\hspace*{67.55mm}\smash{\llap{17}}}\rlap{\hspace*{74.62mm}\smash{\llap{15}}}\rlap{\hspace*{93.77mm}\smash{\llap{3}}}\rlap{\hspace*{101.33mm}\smash{\llap{50}}}\rlap{\hspace*{108.31mm}\smash{\llap{35}}}\rlap{\hspace*{127.50mm}\smash{\llap{3}}}\rlap{\hspace*{135.06mm}\smash{\llap{48}}}\rlap{\hspace*{142.21mm}\smash{\llap{38}}}\rlap{\hspace*{161.15mm}\smash{\llap{0}}}\rlap{\hspace*{168.75mm}\smash{\llap{0}}}\rlap{\hspace*{175.99mm}\smash{\llap{56}}}}
\DL{\mbox{}\rlap{\hspace*{9.51mm}\smash{\rlap{$+$}}}\rlap{\hspace*{20.27mm}\smash{\llap{55}}}\rlap{\hspace*{22.80mm}\smash{\rlap{minutis}}}\rlap{\hspace*{59.95mm}\smash{\llap{0}}}\rlap{\hspace*{67.55mm}\smash{\llap{2}}}\rlap{\hspace*{74.62mm}\smash{\llap{16}}}\rlap{\hspace*{93.77mm}\smash{\llap{0}}}\rlap{\hspace*{101.33mm}\smash{\llap{30}}}\rlap{\hspace*{108.31mm}\smash{\llap{11}}}\rlap{\hspace*{127.50mm}\smash{\llap{0}}}\rlap{\hspace*{135.06mm}\smash{\llap{30}}}\rlap{\hspace*{142.21mm}\smash{\llap{0}}}\rlap{\hspace*{161.15mm}\smash{\llap{0}}}\rlap{\hspace*{168.75mm}\smash{\llap{0}}}\rlap{\hspace*{175.99mm}\smash{\llap{7}}}}
\par\vspace{0.53mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{53.15mm}\rule{24.09mm}{.4pt}}\rlap{\hspace*{87.20mm}\rule{23.99mm}{.4pt}}\rlap{\hspace*{120.53mm}\rule{24.13mm}{.4pt}}\rlap{\hspace*{154.44mm}\rule{23.95mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.01mm}
\DL{\mbox{}\rlap{\hspace*{59.95mm}\smash{\llap{125}\rlap{°}}}\rlap{\hspace*{67.55mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{74.62mm}\smash{\llap{49}\rlap{″}}}\rlap{\hspace*{93.77mm}\smash{\llap{308}\rlap{°}}}\rlap{\hspace*{101.33mm}\smash{\llap{45}\rlap{′}}}\rlap{\hspace*{108.31mm}\smash{\llap{7}\rlap{″}}}\rlap{\hspace*{127.50mm}\smash{\llap{113}\rlap{°}}}\rlap{\hspace*{135.06mm}\smash{\llap{13}\rlap{′}}}\rlap{\hspace*{142.21mm}\smash{\llap{21}\rlap{″}}}\rlap{\hspace*{161.15mm}\smash{\llap{242}\rlap{°}}}\rlap{\hspace*{168.75mm}\smash{\llap{3}\rlap{′}}}\rlap{\hspace*{175.99mm}\smash{\llap{38}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{117.19mm}\smash{\rlap{longit. media {☾}}}}\rlap{\hspace*{161.64mm}\smash{\llap{308}\rlap{°}}}\rlap{\hspace*{168.88mm}\smash{\llap{45}\rlap{′}}}\rlap{\hspace*{175.86mm}\smash{\llap{7}\rlap{″}}}}
\par\vspace{0.80mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{154.21mm}\rule{24.00mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{-0.06mm}
\DL{\mbox{}\rlap{\hspace*{117.42mm}\smash{\rlap{motus med. lat. {☾}}}}\rlap{\hspace*{162.08mm}\smash{\llap{190}\rlap{°}}}\rlap{\hspace*{169.19mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{176.30mm}\smash{\llap{45}\rlap{″}}}}
\par\vspace{3.08mm}
\DL{\mbox{}\rlap{\hspace*{0.53mm}\smash{\rlap{\textit{a}) \textit{Solis}:}}}\rlap{\hspace*{24.04mm}\smash{\rlap{long. media}}}\rlap{\hspace*{75.95mm}\smash{\llap{125}\rlap{°}}}\rlap{\hspace*{83.37mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{90.53mm}\smash{\llap{49}\rlap{″}}}\rlap{\hspace*{101.77mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{149.46mm}\smash{\llap{125}\rlap{°}}}\rlap{\hspace*{156.30mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{163.64mm}\smash{\llap{49}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{apogeum}}}\rlap{\hspace*{75.95mm}\smash{\llap{82}}}\rlap{\hspace*{83.37mm}\smash{\llap{17}}}\rlap{\hspace*{90.53mm}\smash{\llap{42}}}\rlap{\hspace*{101.99mm}\smash{\rlap{aequatio}}}\rlap{\hspace*{139.37mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{149.46mm}\smash{\llap{1}}}\rlap{\hspace*{156.30mm}\smash{\llap{19}}}\rlap{\hspace*{163.64mm}\smash{\llap{17}}}}
\par\vspace{0.52mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.62mm}\rule{23.91mm}{.4pt}}\rlap{\hspace*{141.95mm}\rule{23.91mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.05mm}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{anom. media}}}\rlap{\hspace*{75.95mm}\smash{\llap{43}\rlap{°}}}\rlap{\hspace*{83.37mm}\smash{\llap{3}\rlap{′}}}\rlap{\hspace*{90.53mm}\smash{\llap{7}\rlap{″}}}\rlap{\hspace*{102.35mm}\smash{\rlap{long. vera {⊙}}}}\rlap{\hspace*{149.46mm}\smash{\llap{124}\rlap{°}}}\rlap{\hspace*{156.30mm}\smash{\llap{1}\rlap{′}}}\rlap{\hspace*{163.64mm}\smash{\llap{32}\rlap{″}}}}
\par\vspace{3.00mm}
\DL{\mbox{}\rlap{\hspace*{0.76mm}\smash{\rlap{\textit{b}) \textit{Lunae}:}}}\rlap{\hspace*{25.29mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{75.95mm}\smash{\llap{308}\rlap{°}}}\rlap{\hspace*{83.37mm}\smash{\llap{45}\rlap{′}}}\rlap{\hspace*{90.53mm}\smash{\llap{7}\rlap{″}}}\rlap{\hspace*{102.84mm}\smash{\rlap{longit. media {☾}}}}\rlap{\hspace*{149.46mm}\smash{\llap{308}\rlap{°}}}\rlap{\hspace*{156.30mm}\smash{\llap{45}\rlap{′}}}\rlap{\hspace*{163.64mm}\smash{\llap{7}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{75.95mm}\smash{\llap{125}}}\rlap{\hspace*{83.37mm}\smash{\llap{20}}}\rlap{\hspace*{90.53mm}\smash{\llap{49}}}\rlap{\hspace*{102.31mm}\smash{\rlap{aequat. simplex}}}\rlap{\hspace*{139.46mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{149.46mm}\smash{\llap{4}}}\rlap{\hspace*{156.30mm}\smash{\llap{43}}}\rlap{\hspace*{163.64mm}\smash{\llap{43}}}}
\par\vspace{0.55mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{69.06mm}\rule{23.87mm}{.4pt}}\rlap{\hspace*{142.39mm}\rule{23.73mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.02mm}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{elongatio {☾}$-${⊙}}}}\rlap{\hspace*{75.95mm}\smash{\llap{183}}}\rlap{\hspace*{83.37mm}\smash{\llap{24}}}\rlap{\hspace*{90.53mm}\smash{\llap{18}}}\rlap{\hspace*{149.46mm}\smash{\llap{304}}}\rlap{\hspace*{156.30mm}\smash{\llap{1}}}\rlap{\hspace*{163.64mm}\smash{\llap{24}}}}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{dupla elongatio}}}\rlap{\hspace*{75.95mm}\smash{\llap{6}\rlap{°}}}\rlap{\hspace*{83.37mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{90.53mm}\smash{\llap{36}\rlap{″}}}\rlap{\hspace*{149.46mm}\smash{\llap{180}}}}
\par\vspace{0.67mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{142.39mm}\rule{24.05mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.05mm}
\DL{\mbox{}\rlap{\hspace*{103.02mm}\smash{\rlap{long. vera \textit{umbrae}}}}\rlap{\hspace*{149.99mm}\smash{\llap{124}\rlap{°}}}\rlap{\hspace*{156.88mm}\smash{\llap{1}\rlap{′}}}\rlap{\hspace*{164.21mm}\smash{\llap{24}\rlap{″}}}}
\par\vspace{2.93mm}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{anom. media {☾}}}}\rlap{\hspace*{75.95mm}\smash{\llap{113}\rlap{°}}}\rlap{\hspace*{83.37mm}\smash{\llap{13}\rlap{′}}}\rlap{\hspace*{90.53mm}\smash{\llap{21}\rlap{″}}}\rlap{\hspace*{103.06mm}\smash{\rlap{med. mot. lat. {☾}}}}\rlap{\hspace*{149.99mm}\smash{\llap{190}\rlap{°}}}\rlap{\hspace*{156.88mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{164.21mm}\smash{\llap{45}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{aequat. anom.}}}\rlap{\hspace*{66.62mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{75.95mm}\smash{\llap{1}}}\rlap{\hspace*{83.37mm}\smash{\llap{0}}}\rlap{\hspace*{90.53mm}\smash{\llap{17}}}\rlap{\hspace*{102.62mm}\smash{\rlap{aequatio simplex}}}\rlap{\hspace*{139.86mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{149.99mm}\smash{\llap{4}}}\rlap{\hspace*{156.88mm}\smash{\llap{43}}}\rlap{\hspace*{164.21mm}\smash{\llap{43}}}}
\par\vspace{0.66mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{69.06mm}\rule{23.02mm}{.4pt}}\rlap{\hspace*{142.17mm}\rule{24.04mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.06mm}
\DL{\mbox{}\rlap{\hspace*{24.04mm}\smash{\rlap{anom. vera {☾}}}}\rlap{\hspace*{75.95mm}\smash{\llap{114}\rlap{°}}}\rlap{\hspace*{83.37mm}\smash{\llap{13}\rlap{′}}}\rlap{\hspace*{90.53mm}\smash{\llap{38}\rlap{″}}}\rlap{\hspace*{103.19mm}\smash{\rlap{verus mot. lat. {☾}}}}\rlap{\hspace*{149.99mm}\smash{\llap{186}\rlap{°}}}\rlap{\hspace*{156.88mm}\smash{\llap{5}\rlap{′}}}\rlap{\hspace*{164.21mm}\smash{\llap{2}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{103.46mm}\smash{\rlap{latitudo {☾}}}}\rlap{\hspace*{140.48mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{149.99mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{156.88mm}\smash{\llap{31}\rlap{′}}}\rlap{\hspace*{164.21mm}\smash{\llap{52}\rlap{″}}}}
\end{LBlock}

Hinc calculus primae columnae tabellae sequentis derivatur; sequuntur numeri codicis, Platonis et Halleyi:
\begin{LBlock}{16.7mm}{9.9mm}
\DL{\mbox{}\rlap{\hspace*{85.40mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Col. I}}}}}\rlap{\hspace*{114.90mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Cod. Esc.}}}}}\rlap{\hspace*{140.24mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Plato}}}}}\rlap{\hspace*{165.79mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Halley}}}}}}
\par\vspace{-0.71mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{73.51mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.13mm}}$}}}\rlap{\hspace*{107.33mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.29mm}}$}}}\rlap{\hspace*{132.44mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.37mm}}$}}}\rlap{\hspace*{157.59mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.73mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{0.51mm}
\DL{\mbox{}\rlap{\hspace*{18.67mm}\smash{\rlap{Longitudo media Solis}}}\rlap{\hspace*{80.22mm}\smash{\llap{125}\rlap{°}}}\rlap{\hspace*{87.77mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{94.93mm}\smash{\llap{49}\rlap{″}}}\rlap{\hspace*{113.73mm}\smash{\llap{125}\rlap{°}}}\rlap{\hspace*{121.19mm}\smash{\llap{21}\rlap{′}}}\rlap{\hspace*{139.33mm}\smash{\llap{125}\rlap{°}}}\rlap{\hspace*{146.79mm}\smash{\llap{\textit{51}}\rlap{′}}}\rlap{\hspace*{164.48mm}\smash{\llap{125}\rlap{°}}}\rlap{\hspace*{171.68mm}\smash{\llap{21}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{18.67mm}\smash{\rlap{Longitudo vera Solis}}}\rlap{\hspace*{80.22mm}\smash{\llap{124}}}\rlap{\hspace*{87.77mm}\smash{\llap{1}}}\rlap{\hspace*{94.93mm}\smash{\llap{32}}}\rlap{\hspace*{113.73mm}\smash{\llap{124}}}\rlap{\hspace*{121.19mm}\smash{\llap{2}}}\rlap{\hspace*{139.33mm}\smash{\llap{124}\rlap{°}}}\rlap{\hspace*{146.79mm}\smash{\llap{\textit{5}}}}\rlap{\hspace*{164.48mm}\smash{\llap{124}}}\rlap{\hspace*{171.68mm}\smash{\llap{1}}}}
\DL{\mbox{}\rlap{\hspace*{18.67mm}\smash{\rlap{Longitudo media Lunae}}}\rlap{\hspace*{80.22mm}\smash{\llap{308}}}\rlap{\hspace*{87.77mm}\smash{\llap{45}}}\rlap{\hspace*{94.93mm}\smash{\llap{7}}}\rlap{\hspace*{113.73mm}\smash{\llap{308}}}\rlap{\hspace*{121.19mm}\smash{\llap{45}}}\rlap{\hspace*{139.33mm}\smash{\llap{308}}}\rlap{\hspace*{146.79mm}\smash{\llap{45}}}\rlap{\hspace*{158.39mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{161.64mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{165.15mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{168.88mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{172.61mm}\smash{\makebox[0pt][c]{.}}}}
\par\vspace{-0.08mm}
\DL{\mbox{}\rlap{\hspace*{18.67mm}\smash{\rlap{Longitudo vera \textit{umbrae}}}}\rlap{\hspace*{80.22mm}\smash{\llap{124}}}\rlap{\hspace*{87.77mm}\smash{\llap{1}}}\rlap{\hspace*{94.93mm}\smash{\llap{24}}}\rlap{\hspace*{113.73mm}\smash{\llap{124}}}\rlap{\hspace*{121.19mm}\smash{\llap{2}}}\rlap{\hspace*{139.33mm}\smash{\llap{124}}}\rlap{\hspace*{146.79mm}\smash{\llap{\textit{5}}}}\rlap{\hspace*{158.39mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{161.64mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{165.15mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{168.88mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{172.61mm}\smash{\makebox[0pt][c]{.}}}}
\end{LBlock}
\LMark{\Nal{231}}
\begin{LBlock}{15.0mm}{12.2mm}
\DL{\mbox{}\rlap{\hspace*{83.66mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Col. I}}}}}\rlap{\hspace*{113.13mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Cod. Esc.}}}}}\rlap{\hspace*{138.28mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Plato}}}}}\rlap{\hspace*{163.44mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Halley}}}}}}
\par\vspace{0.38mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{74.46mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{20.53mm}}$}}}\rlap{\hspace*{105.37mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.34mm}}$}}}\rlap{\hspace*{130.34mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.48mm}}$}}}\rlap{\hspace*{155.48mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.26mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.61mm}
\DL{\mbox{}\rlap{\hspace*{16.99mm}\smash{\rlap{Anomalia media Lunae}}}\rlap{\hspace*{79.03mm}\smash{\llap{113}}}\rlap{\hspace*{86.61mm}\smash{\llap{13}}}\rlap{\hspace*{93.57mm}\smash{\llap{21}}}\rlap{\hspace*{112.60mm}\smash{\llap{113}}}\rlap{\hspace*{120.14mm}\smash{\llap{\textit{0}}}}\rlap{\hspace*{137.88mm}\smash{\llap{\textit{93}}}}\rlap{\hspace*{145.42mm}\smash{\llap{\textit{0}}}}\rlap{\hspace*{162.98mm}\smash{\llap{113}}}\rlap{\hspace*{170.56mm}\smash{\llap{8}}}\rlap{\hspace*{172.40mm}\smash{\makebox[0pt][c]{·}}}}
\DL{\mbox{}\rlap{\hspace*{16.99mm}\smash{\rlap{Anomalia vera Lunae}}}\rlap{\hspace*{79.03mm}\smash{\llap{114}}}\rlap{\hspace*{86.61mm}\smash{\llap{13}}}\rlap{\hspace*{93.57mm}\smash{\llap{38}}}\rlap{\hspace*{112.60mm}\smash{\llap{114}}}\rlap{\hspace*{120.14mm}\smash{\llap{\textit{9}}}}\rlap{\hspace*{137.88mm}\smash{\llap{\textit{94}}}}\rlap{\hspace*{145.42mm}\smash{\llap{\textit{10}}}}\rlap{\hspace*{162.98mm}\smash{\llap{114}}}\rlap{\hspace*{170.56mm}\smash{\llap{10}}}}
\par\vspace{-0.09mm}
\DL{\mbox{}\rlap{\hspace*{16.99mm}\smash{\rlap{Motus med. lat. Lunae}}}\rlap{\hspace*{79.03mm}\smash{\llap{190}}}\rlap{\hspace*{86.61mm}\smash{\llap{48}}}\rlap{\hspace*{93.57mm}\smash{\llap{45}}}\rlap{\hspace*{112.60mm}\smash{\llap{190}}}\rlap{\hspace*{120.14mm}\smash{\llap{49}}}\rlap{\hspace*{137.88mm}\smash{\llap{190}}}\rlap{\hspace*{145.42mm}\smash{\llap{49}}}\rlap{\hspace*{157.01mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{160.56mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{164.13mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{167.61mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{171.34mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{16.99mm}\smash{\rlap{Motus verus lat. Lunae}}}\rlap{\hspace*{79.03mm}\smash{\llap{186}}}\rlap{\hspace*{86.61mm}\smash{\llap{5}}}\rlap{\hspace*{93.57mm}\smash{\llap{2}}}\rlap{\hspace*{112.60mm}\smash{\llap{186}}}\rlap{\hspace*{120.14mm}\smash{\llap{5}}}\rlap{\hspace*{137.88mm}\smash{\llap{186}}}\rlap{\hspace*{145.42mm}\smash{\llap{5}}}\rlap{\hspace*{156.70mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{160.29mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{163.89mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{167.41mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{171.34mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{16.99mm}\smash{\rlap{Latit. Lunae australis}}}\rlap{\hspace*{79.03mm}\smash{\llap{0}}}\rlap{\hspace*{86.61mm}\smash{\llap{31}}}\rlap{\hspace*{93.57mm}\smash{\llap{52}}}\rlap{\hspace*{112.60mm}\smash{\llap{0}}}\rlap{\hspace*{120.14mm}\smash{\llap{32}}}\rlap{\hspace*{137.88mm}\smash{\llap{0}}}\rlap{\hspace*{145.42mm}\smash{\llap{32}}}\rlap{\hspace*{156.57mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{160.14mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{163.75mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{167.30mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{171.49mm}\smash{\makebox[0pt][c]{.}}}}
\end{LBlock}

In anomalia media Lunae minuta excidisse puto, nam pro \AbjadZero{} 0′ legendum est \AR{يج} 13′. In anomalia vera loco \AR{قيد ط} 114° 9′ legendum est \AR{قيد يج} 114° 13′ vel \AR{قيد يد} 114° 14′. — \textsc{Schiaparelli}.]
\ComPar{A30k}{k}{\Go{la-n57}{Pag. 57, l. 21–32}.}{}

I. — \textit{Quarta eclipsis} (Lunae) die 2 mensis āb 1212 Dh., idest 2 Aug. 901 Chr., 15\textsuperscript{\textit{h}} $\qfrac{1}{3}$ Antiochiae observata post meridiem (tempore vero), sive 15\textsuperscript{\textit{h}} $\qfrac{1}{3}$ $+$ $\qfrac{1}{4}$ si tempus ad meridianum urbis ar–Raqqah reducatur. Est numerus 3261 in canone \Name{Oppolzer}.

[Sole in gradu Leonis 14° 36′ collocato, aequatio nychthemerōn fit 3° 10′ subtrahenda, seu 13\textsuperscript{\textit{m}}. Hinc tempus medium ar–Raqqah in urbe sequitur, scilicet 15\textsuperscript{\textit{h}} 22\textsuperscript{\textit{m}}; pro quo temporis momento calculos ducere licebit.
\begin{LBlock}{0.0mm}{0.0mm}
\DL{\mbox{}\rlap{\hspace*{27.50mm}\smash{\makebox[0pt][c]{Motus medii}}}\rlap{\hspace*{65.75mm}\smash{\makebox[0pt][c]{Long.{⊙} media}}}\rlap{\hspace*{99.25mm}\smash{\makebox[0pt][c]{Long.{☾} media}}}\rlap{\hspace*{132.67mm}\smash{\makebox[0pt][c]{Anom.{☾} med.}}}\rlap{\hspace*{166.02mm}\smash{\makebox[0pt][c]{Nodus asc. {☾}}}}}
\par\vspace{0.41mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{10.29mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{34.06mm}}$}}}\rlap{\hspace*{53.84mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.12mm}}$}}}\rlap{\hspace*{87.37mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.90mm}}$}}}\rlap{\hspace*{121.16mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{23.77mm}}$}}}\rlap{\hspace*{154.51mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{24.03mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.68mm}
\DL{\mbox{}\rlap{\hspace*{10.33mm}\smash{\rlap{Dhū ’l–qar. 1211}}}\rlap{\hspace*{61.02mm}\smash{\llap{343}\rlap{°}}}\rlap{\hspace*{68.47mm}\smash{\llap{0}\rlap{′}}}\rlap{\hspace*{75.46mm}\smash{\llap{0}\rlap{″}}}\rlap{\hspace*{94.46mm}\smash{\llap{299}\rlap{°}}}\rlap{\hspace*{101.98mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{109.01mm}\smash{\llap{50}\rlap{″}}}\rlap{\hspace*{127.90mm}\smash{\llap{148}\rlap{°}}}\rlap{\hspace*{135.35mm}\smash{\llap{1}\rlap{′}}}\rlap{\hspace*{142.49mm}\smash{\llap{59}\rlap{″}}}\rlap{\hspace*{161.38mm}\smash{\llap{203}\rlap{°}}}\rlap{\hspace*{168.92mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{176.06mm}\smash{\llap{23}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{12.64mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{16.28mm}\smash{\rlap{1}}}\rlap{\hspace*{20.93mm}\smash{\rlap{anno}}}\rlap{\hspace*{61.02mm}\smash{\llap{359}}}\rlap{\hspace*{68.47mm}\smash{\llap{45}}}\rlap{\hspace*{75.46mm}\smash{\llap{46}}}\rlap{\hspace*{94.46mm}\smash{\llap{129}}}\rlap{\hspace*{101.98mm}\smash{\llap{23}}}\rlap{\hspace*{109.01mm}\smash{\llap{8}}}\rlap{\hspace*{127.90mm}\smash{\llap{88}}}\rlap{\hspace*{135.35mm}\smash{\llap{43}}}\rlap{\hspace*{142.49mm}\smash{\llap{7}}}\rlap{\hspace*{161.38mm}\smash{\llap{19}}}\rlap{\hspace*{168.92mm}\smash{\llap{19}}}\rlap{\hspace*{176.06mm}\smash{\llap{38}}}}
\DL{\mbox{}\rlap{\hspace*{10.33mm}\smash{\rlap{Tammūz (Iul.)}}}\rlap{\hspace*{61.02mm}\smash{\llap{150}}}\rlap{\hspace*{68.47mm}\smash{\llap{48}}}\rlap{\hspace*{75.46mm}\smash{\llap{17}}}\rlap{\hspace*{94.46mm}\smash{\llap{215}}}\rlap{\hspace*{101.98mm}\smash{\llap{59}}}\rlap{\hspace*{109.01mm}\smash{\llap{20}}}\rlap{\hspace*{127.90mm}\smash{\llap{198}}}\rlap{\hspace*{135.35mm}\smash{\llap{56}}}\rlap{\hspace*{142.49mm}\smash{\llap{33}}}\rlap{\hspace*{161.38mm}\smash{\llap{8}}}\rlap{\hspace*{168.92mm}\smash{\llap{6}}}\rlap{\hspace*{176.06mm}\smash{\llap{6}}}}
\par\vspace{-0.11mm}
\DL{\mbox{}\rlap{\hspace*{12.64mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{16.28mm}\smash{\rlap{2}}}\rlap{\hspace*{20.93mm}\smash{\rlap{diebus}}}\rlap{\hspace*{61.02mm}\smash{\llap{1}}}\rlap{\hspace*{68.47mm}\smash{\llap{58}}}\rlap{\hspace*{75.46mm}\smash{\llap{17}}}\rlap{\hspace*{94.46mm}\smash{\llap{26}}}\rlap{\hspace*{101.98mm}\smash{\llap{21}}}\rlap{\hspace*{109.01mm}\smash{\llap{10}}}\rlap{\hspace*{127.90mm}\smash{\llap{26}}}\rlap{\hspace*{135.35mm}\smash{\llap{7}}}\rlap{\hspace*{142.49mm}\smash{\llap{48}}}\rlap{\hspace*{161.38mm}\smash{\llap{0}}}\rlap{\hspace*{168.92mm}\smash{\llap{6}}}\rlap{\hspace*{176.06mm}\smash{\llap{21}}}}
\DL{\mbox{}\rlap{\hspace*{12.64mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{16.28mm}\smash{\rlap{15}}}\rlap{\hspace*{23.46mm}\smash{\rlap{horis}}}\rlap{\hspace*{61.02mm}\smash{\llap{0}}}\rlap{\hspace*{68.47mm}\smash{\llap{36}}}\rlap{\hspace*{75.46mm}\smash{\llap{58}}}\rlap{\hspace*{94.46mm}\smash{\llap{8}}}\rlap{\hspace*{101.98mm}\smash{\llap{14}}}\rlap{\hspace*{109.01mm}\smash{\llap{7}}}\rlap{\hspace*{127.90mm}\smash{\llap{8}}}\rlap{\hspace*{135.35mm}\smash{\llap{9}}}\rlap{\hspace*{142.49mm}\smash{\llap{56}}}\rlap{\hspace*{161.38mm}\smash{\llap{0}}}\rlap{\hspace*{168.92mm}\smash{\llap{1}}}\rlap{\hspace*{176.06mm}\smash{\llap{59}}}}
\DL{\mbox{}\rlap{\hspace*{12.64mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{16.28mm}\smash{\rlap{22}}}\rlap{\hspace*{23.46mm}\smash{\rlap{minutis}}}\rlap{\hspace*{61.02mm}\smash{\llap{0}}}\rlap{\hspace*{68.47mm}\smash{\llap{0}}}\rlap{\hspace*{75.46mm}\smash{\llap{54}}}\rlap{\hspace*{94.46mm}\smash{\llap{0}}}\rlap{\hspace*{101.98mm}\smash{\llap{12}}}\rlap{\hspace*{109.01mm}\smash{\llap{5}}}\rlap{\hspace*{127.90mm}\smash{\llap{0}}}\rlap{\hspace*{135.35mm}\smash{\llap{11}}}\rlap{\hspace*{142.49mm}\smash{\llap{59}}}\rlap{\hspace*{161.38mm}\smash{\llap{0}}}\rlap{\hspace*{168.92mm}\smash{\llap{0}}}\rlap{\hspace*{176.06mm}\smash{\llap{3}}}}
\par\vspace{0.61mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{53.75mm}\rule{23.95mm}{.4pt}}\rlap{\hspace*{87.37mm}\rule{23.85mm}{.4pt}}\rlap{\hspace*{120.89mm}\rule{23.68mm}{.4pt}}\rlap{\hspace*{154.46mm}\rule{23.82mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.02mm}
\DL{\mbox{}\rlap{\hspace*{61.02mm}\smash{\llap{136}\rlap{°}}}\rlap{\hspace*{68.47mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{75.46mm}\smash{\llap{12}\rlap{″}}}\rlap{\hspace*{94.46mm}\smash{\llap{319}\rlap{°}}}\rlap{\hspace*{101.98mm}\smash{\llap{25}\rlap{′}}}\rlap{\hspace*{109.01mm}\smash{\llap{40}\rlap{″}}}\rlap{\hspace*{127.90mm}\smash{\llap{110}\rlap{°}}}\rlap{\hspace*{135.35mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{142.49mm}\smash{\llap{22}\rlap{″}}}\rlap{\hspace*{161.38mm}\smash{\llap{230}\rlap{°}}}\rlap{\hspace*{168.92mm}\smash{\llap{45}\rlap{′}}}\rlap{\hspace*{176.06mm}\smash{\llap{30}\rlap{″}}}}
\par\vspace{-0.14mm}
\DL{\mbox{}\rlap{\hspace*{161.60mm}\smash{\llap{319}}}\rlap{\hspace*{169.10mm}\smash{\llap{25}}}\rlap{\hspace*{176.28mm}\smash{\llap{40}}}}
\par\vspace{0.58mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{154.29mm}\rule{23.99mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.12mm}
\DL{\mbox{}\rlap{\hspace*{116.37mm}\smash{\rlap{motus med. lat. {☾}}}}\rlap{\hspace*{161.51mm}\smash{\llap{190}\rlap{°}}}\rlap{\hspace*{168.96mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{176.15mm}\smash{\llap{10}\rlap{″}}}}
\par\vspace{2.99mm}
\DL{\mbox{}\rlap{\hspace*{-0.22mm}\smash{\rlap{\textbf{\textit{a}}) \textbf{\textit{Solis}}:}}}\rlap{\hspace*{23.90mm}\smash{\rlap{long. media}}}\rlap{\hspace*{75.75mm}\smash{\llap{136}\rlap{°}}}\rlap{\hspace*{83.42mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{90.56mm}\smash{\llap{12}\rlap{″}}}\rlap{\hspace*{102.40mm}\smash{\rlap{long. media}}}\rlap{\hspace*{148.65mm}\smash{\llap{136}\rlap{°}}}\rlap{\hspace*{156.19mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{163.20mm}\smash{\llap{12}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.44mm}\smash{\rlap{apogeum}}}\rlap{\hspace*{75.75mm}\smash{\llap{82}}}\rlap{\hspace*{83.42mm}\smash{\llap{33}}}\rlap{\hspace*{90.56mm}\smash{\llap{12}}}\rlap{\hspace*{102.40mm}\smash{\rlap{aequatio}}}\rlap{\hspace*{139.41mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{148.65mm}\smash{\llap{1}}}\rlap{\hspace*{156.19mm}\smash{\llap{33}}}\rlap{\hspace*{163.20mm}\smash{\llap{59}}}}
\par\vspace{0.51mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.74mm}\rule{23.90mm}{.4pt}}\rlap{\hspace*{141.56mm}\rule{23.86mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.13mm}
\DL{\mbox{}\rlap{\hspace*{24.21mm}\smash{\rlap{anom. med.}}}\rlap{\hspace*{75.75mm}\smash{\llap{53}\rlap{°}}}\rlap{\hspace*{83.42mm}\smash{\llap{37}\rlap{′}}}\rlap{\hspace*{90.56mm}\smash{\llap{0}\rlap{″}}}\rlap{\hspace*{102.27mm}\smash{\rlap{long. vera}}}\rlap{\hspace*{148.65mm}\smash{\llap{134}\rlap{°}}}\rlap{\hspace*{156.19mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{163.20mm}\smash{\llap{13}\rlap{″}}}}
\par\vspace{2.90mm}
\DL{\mbox{}\rlap{\hspace*{-0.53mm}\smash{\rlap{\textbf{\textit{b}}) \textbf{\textit{Lunae}}:}}}\rlap{\hspace*{24.52mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{75.75mm}\smash{\llap{319}\rlap{°}}}\rlap{\hspace*{83.42mm}\smash{\llap{25}\rlap{′}}}\rlap{\hspace*{90.56mm}\smash{\llap{40}\rlap{″}}}\rlap{\hspace*{102.58mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{148.65mm}\smash{\llap{319}\rlap{°}}}\rlap{\hspace*{156.19mm}\smash{\llap{25}\rlap{′}}}\rlap{\hspace*{163.20mm}\smash{\llap{40}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.39mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{75.75mm}\smash{\llap{136}}}\rlap{\hspace*{83.42mm}\smash{\llap{10}}}\rlap{\hspace*{90.56mm}\smash{\llap{12}}}\rlap{\hspace*{102.22mm}\smash{\rlap{aequatio simplex}}}\rlap{\hspace*{139.27mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{148.65mm}\smash{\llap{4}}}\rlap{\hspace*{156.19mm}\smash{\llap{48}}}\rlap{\hspace*{163.20mm}\smash{\llap{57}}}}
\par\vspace{0.53mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.87mm}\rule{23.77mm}{.4pt}}\rlap{\hspace*{141.65mm}\rule{23.77mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.13mm}
\DL{\mbox{}\rlap{\hspace*{24.66mm}\smash{\rlap{elongatio}}}\rlap{\hspace*{75.75mm}\smash{\llap{183}}}\rlap{\hspace*{83.42mm}\smash{\llap{15}}}\rlap{\hspace*{90.56mm}\smash{\llap{28}}}\rlap{\hspace*{102.40mm}\smash{\rlap{longit. vera {☾}}}}\rlap{\hspace*{148.65mm}\smash{\llap{314}\rlap{°}}}\rlap{\hspace*{156.19mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{163.20mm}\smash{\llap{43}\rlap{″}}}}
\par\vspace{-0.08mm}
\DL{\mbox{}\rlap{\hspace*{24.52mm}\smash{\rlap{dupla elongatio}}}\rlap{\hspace*{75.75mm}\smash{\llap{6}\rlap{°}}}\rlap{\hspace*{83.42mm}\smash{\llap{30}\rlap{′}}}\rlap{\hspace*{90.56mm}\smash{\llap{56}\rlap{″}}}}
\par\vspace{2.93mm}
\DL{\mbox{}\rlap{\hspace*{24.44mm}\smash{\rlap{anomal. med. {☾}}}}\rlap{\hspace*{75.75mm}\smash{\llap{110}\rlap{°}}}\rlap{\hspace*{83.42mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{90.56mm}\smash{\llap{22}\rlap{″}}}\rlap{\hspace*{102.66mm}\smash{\rlap{motus med. lat. {☾}}}}\rlap{\hspace*{148.65mm}\smash{\llap{190}\rlap{°}}}\rlap{\hspace*{156.19mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{163.20mm}\smash{\llap{10}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{24.44mm}\smash{\rlap{aequat. anomaliae}}}\rlap{\hspace*{66.61mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{75.75mm}\smash{\llap{0}}}\rlap{\hspace*{83.42mm}\smash{\llap{57}}}\rlap{\hspace*{90.56mm}\smash{\llap{39}}}\rlap{\hspace*{102.58mm}\smash{\rlap{aequatio simplex}}}\rlap{\hspace*{139.36mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{148.65mm}\smash{\llap{4}}}\rlap{\hspace*{156.19mm}\smash{\llap{48}}}\rlap{\hspace*{163.20mm}\smash{\llap{57}}}}
\par\vspace{0.59mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.92mm}\rule{23.59mm}{.4pt}}\rlap{\hspace*{141.65mm}\rule{23.59mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{-0.03mm}
\DL{\mbox{}\rlap{\hspace*{24.48mm}\smash{\rlap{anomal. vera {☾}}}}\rlap{\hspace*{75.75mm}\smash{\llap{111}\rlap{°}}}\rlap{\hspace*{83.42mm}\smash{\llap{9}\rlap{′}}}\rlap{\hspace*{90.56mm}\smash{\llap{1}\rlap{″}}}\rlap{\hspace*{102.62mm}\smash{\rlap{motus verus lat.}}}\rlap{\hspace*{148.65mm}\smash{\llap{185}\rlap{°}}}\rlap{\hspace*{156.19mm}\smash{\llap{22}\rlap{′}}}\rlap{\hspace*{163.20mm}\smash{\llap{13}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{102.89mm}\smash{\rlap{latit. {☾}}}}\rlap{\hspace*{139.50mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{148.65mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{156.19mm}\smash{\llap{28}\rlap{′}}}\rlap{\hspace*{163.20mm}\smash{\llap{9}\rlap{″}}}}
\end{LBlock}

Calculus hic cum numeris Albatenianis satis bene convenit, ut e tabella sequenti apparet:
\LMark{\Nal{232}}
\begin{LBlock}{11.7mm}{17.6mm}
\DL{\mbox{}\rlap{\hspace*{78.36mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Col. I}}}}}\rlap{\hspace*{107.80mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Cod. Esc.}}}}}\rlap{\hspace*{132.74mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Plato}}}}}\rlap{\hspace*{158.04mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Halley}}}}}}
\par\vspace{0.47mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{68.43mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{22.11mm}}$}}}\rlap{\hspace*{100.10mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.52mm}}$}}}\rlap{\hspace*{125.22mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.35mm}}$}}}\rlap{\hspace*{150.35mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.44mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.59mm}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Longitudo media Solis}}}\rlap{\hspace*{73.52mm}\smash{\llap{136}\rlap{°}}}\rlap{\hspace*{80.99mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{88.11mm}\smash{\llap{12}\rlap{″}}}\rlap{\hspace*{107.04mm}\smash{\llap{\textit{134}}\rlap{°}}}\rlap{\hspace*{114.52mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{132.30mm}\smash{\llap{136}\rlap{°}}}\rlap{\hspace*{139.78mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{150.99mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{154.59mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{158.15mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{161.87mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{165.74mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Longitudo vera Solis}}}\rlap{\hspace*{73.52mm}\smash{\llap{134}}}\rlap{\hspace*{80.99mm}\smash{\llap{36}}}\rlap{\hspace*{88.11mm}\smash{\llap{13}}}\rlap{\hspace*{107.04mm}\smash{\llap{134}}}\rlap{\hspace*{114.52mm}\smash{\llap{36}}}\rlap{\hspace*{132.30mm}\smash{\llap{134}}}\rlap{\hspace*{139.78mm}\smash{\llap{36}}}\rlap{\hspace*{151.21mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{154.82mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{158.29mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{161.94mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{165.87mm}\smash{\makebox[0pt][c]{.}}}}
\par\vspace{-0.10mm}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Longitudo media Lunae}}}\rlap{\hspace*{73.52mm}\smash{\llap{319}}}\rlap{\hspace*{80.99mm}\smash{\llap{25}}}\rlap{\hspace*{88.11mm}\smash{\llap{40}}}\rlap{\hspace*{107.04mm}\smash{\llap{319}}}\rlap{\hspace*{114.52mm}\smash{\llap{24}}}\rlap{\hspace*{132.30mm}\smash{\llap{319}}}\rlap{\hspace*{139.78mm}\smash{\llap{\textit{54}}}}\rlap{\hspace*{157.56mm}\smash{\llap{319}\rlap{°}}}\rlap{\hspace*{165.08mm}\smash{\llap{24}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Longitudo vera Lunae}}}\rlap{\hspace*{73.52mm}\smash{\llap{314}}}\rlap{\hspace*{80.99mm}\smash{\llap{36}}}\rlap{\hspace*{88.11mm}\smash{\llap{43}}}\rlap{\hspace*{107.04mm}\smash{\llap{314}}}\rlap{\hspace*{114.52mm}\smash{\llap{36}}}\rlap{\hspace*{132.30mm}\smash{\llap{314}}}\rlap{\hspace*{139.78mm}\smash{\llap{36}}}\rlap{\hspace*{151.12mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{154.66mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{158.20mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{161.83mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{165.70mm}\smash{\makebox[0pt][c]{.}}}}
\par\vspace{0.11mm}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Anomalia media Lunae}}}\rlap{\hspace*{73.52mm}\smash{\llap{110}}}\rlap{\hspace*{80.99mm}\smash{\llap{11}}}\rlap{\hspace*{88.11mm}\smash{\llap{22}}}\rlap{\hspace*{107.04mm}\smash{\llap{110}}}\rlap{\hspace*{114.52mm}\smash{\llap{\textit{4}}}}\rlap{\hspace*{132.30mm}\smash{\llap{110}}}\rlap{\hspace*{139.78mm}\smash{\llap{7}}}\rlap{\hspace*{151.08mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{154.62mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{158.20mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{161.76mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{165.74mm}\smash{\makebox[0pt][c]{.}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Anomalia vera Lunae}}}\rlap{\hspace*{73.52mm}\smash{\llap{111}}}\rlap{\hspace*{80.99mm}\smash{\llap{9}}}\rlap{\hspace*{88.11mm}\smash{\llap{1}}}\rlap{\hspace*{107.04mm}\smash{\llap{111}}}\rlap{\hspace*{114.52mm}\smash{\llap{\textit{5}}}}\rlap{\hspace*{132.30mm}\smash{\llap{\textit{91}}}}\rlap{\hspace*{139.78mm}\smash{\llap{\textit{5}}}}\rlap{\hspace*{157.56mm}\smash{\llap{111}}}\rlap{\hspace*{165.08mm}\smash{\llap{5}}}}
\par\vspace{-0.10mm}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Motus med. latit. Lunae}}}\rlap{\hspace*{73.52mm}\smash{\llap{190}}}\rlap{\hspace*{80.99mm}\smash{\llap{11}}}\rlap{\hspace*{88.11mm}\smash{\llap{10}}}\rlap{\hspace*{107.04mm}\smash{\llap{190}}}\rlap{\hspace*{114.52mm}\smash{\llap{10}}}\rlap{\hspace*{132.30mm}\smash{\llap{\textit{109}}}}\rlap{\hspace*{139.78mm}\smash{\llap{10}}}\rlap{\hspace*{157.56mm}\smash{\llap{190}}}\rlap{\hspace*{165.08mm}\smash{\llap{10}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Motus verus latit. Lunae}}}\rlap{\hspace*{73.52mm}\smash{\llap{185}}}\rlap{\hspace*{80.99mm}\smash{\llap{22}}}\rlap{\hspace*{88.11mm}\smash{\llap{13}}}\rlap{\hspace*{107.04mm}\smash{\llap{185}}}\rlap{\hspace*{114.52mm}\smash{\llap{21}}}\rlap{\hspace*{132.30mm}\smash{\llap{185}}}\rlap{\hspace*{139.78mm}\smash{\llap{\textit{51}}}}\rlap{\hspace*{157.56mm}\smash{\llap{185}}}\rlap{\hspace*{165.08mm}\smash{\llap{21}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Latit. vera Lunae austr.}}}\rlap{\hspace*{73.52mm}\smash{\llap{0}}}\rlap{\hspace*{80.99mm}\smash{\llap{28}}}\rlap{\hspace*{88.11mm}\smash{\llap{9}}}\rlap{\hspace*{107.04mm}\smash{\llap{0}}}\rlap{\hspace*{114.52mm}\smash{\llap{28}}}\rlap{\hspace*{132.30mm}\smash{\llap{0}}}\rlap{\hspace*{139.78mm}\smash{\llap{28}}}\rlap{\hspace*{151.30mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{154.79mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{158.40mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{161.91mm}\smash{\makebox[0pt][c]{.}}}\rlap{\hspace*{165.92mm}\smash{\makebox[0pt][c]{.}}}}
\end{LBlock}

In codice Escurialensi ergo sunt gradus longitudinis mediae Solis (\AR{قلو} 136° pro \AR{قلد} 134°), minuta anomaliae mediae (\AR{يا} 11′ pro \AR{د} 4′) et minuta anomaliae verae (\AR{ط} 9′ pro \AR{ه} 5′, error in scriptura maghrebina facilis) corrigenda. — \textsc{Schiaparelli}.]

II. — \textit{Animadversiones generales ad has quatuor eclipses.}

[De his quatuor eclipsibus ab Albatenio observatis et in calculum relatis, pauca adiicere opportunum est; ac primum de earum cum tabulis Albatenianis optimo consensu. Tabella sequens exhibet primo loco pro unaquaque eclipsi tempus medium coniunctionis verae ex observatione, ad meridianum urbis ar–Raqqah. Secundo et tertio loco longitudines veras Solis et Lunae secundum tabulas, pro eodem momento coniunctionis (aut oppositionis) verae; quae longitudines sane aequales esse deberent (aut 180° gradibus inter se differre), si nullus error in observationem et in tabulas irrepsisset. Quarto loco exhibet differentiam {☾}$-${⊙}, quae dat errorem elongationis {☾} e tabulis procedentem. Demum differentiam inter tempus coniunctionis (aut oppositionis) verae ex observatione petitum (quod littera O designo) et tempus coniunctionis (aut oppositionis) verae e tabulis derivatum (quod littera T noto).
\begin{LBlock}{14.5mm}{14.0mm}
\par\noindent\hspace*{16.54mm}\rule{155.47mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{16.54mm}\rule{155.47mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{16.54mm}\rule[-1mm]{.4pt}{7.06mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{7.06mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][7.06mm][c]{35.80mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{17.34pt}\leavevmode {\fontsize{10.21}{13.8}\selectfont \textbf{\textsc{Eclipses}}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{7.06mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][7.06mm][c]{23.53mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{16.54pt}\leavevmode \textbf{Tempus med.\\ex observat.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{7.06mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][7.06mm][c]{47.19mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode {\fontsize{8.74}{11}\selectfont Ex tabulis long. vera}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{7.06mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][7.06mm][c]{23.55mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{15.74pt}\leavevmode \textbf{Differ. in elong.}\\{\fontsize{10.21}{13.8}\selectfont {☾}$-${⊙}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{7.06mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][7.06mm][c]{23.43mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{13.54pt}\leavevmode \textbf{Diff. temporis\\in syzygia vera\\O–T}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{7.06mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{7.06mm}}
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{.4pt}{0.60mm}\hspace{1.2pt}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{35.80mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{23.53mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\makebox[47.19mm][l]{\hspace*{-0.00mm}\rule[0.30mm]{47.19mm}{.4pt}}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{23.55mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{23.43mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{1.2pt}\rule{.4pt}{0.60mm}\par\nointerlineskip
\DL{\hspace*{16.54mm}\rule[-1mm]{.4pt}{4.44mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{4.44mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][4.44mm][c]{35.80mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{4.44mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][4.44mm][c]{23.53mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{4.44mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][4.44mm][c]{23.48mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode \textbf{Solis}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{4.44mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][4.44mm][c]{23.57mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode {\fontsize{10.21}{13.8}\selectfont {☾}} \textbf{vel umbrae}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{4.44mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][4.44mm][c]{23.55mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{4.44mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][4.44mm][c]{23.43mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{4.44mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{4.44mm}}
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{155.47mm}{0.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{.4pt}{4.35mm}\hspace{1.2pt}\rule{.4pt}{4.35mm}\hspace{0.0mm}\hspace{35.8mm}\hspace{0.0mm}\rule{.4pt}{4.35mm}\hspace{0.0mm}\hspace{23.53mm}\hspace{0.0mm}\rule{.4pt}{4.35mm}\hspace{0.0mm}\hspace{23.48mm}\hspace{0.0mm}\rule{.4pt}{4.35mm}\hspace{0.0mm}\hspace{23.57mm}\hspace{0.0mm}\rule{.4pt}{4.35mm}\hspace{0.0mm}\hspace{23.55mm}\hspace{0.0mm}\rule{.4pt}{4.35mm}\hspace{0.0mm}\hspace{23.43mm}\hspace{0.0mm}\rule{.4pt}{4.35mm}\hspace{1.2pt}\rule{.4pt}{4.35mm}\par\nointerlineskip
\DL{\hspace*{16.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.71mm][l]{\smash{\hspace*{4.25mm}I.}}\makebox[6.04mm][l]{\smash{891,}}\makebox[6.34mm][r]{\smash{7}}\makebox[12.71mm][l]{\smash{\hspace*{1.95mm}Aug.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.82mm][r]{0\rlap{\textsuperscript{\textit{h}}}}\makebox[5.66mm][r]{47\rlap{\textsuperscript{\textit{m}}}}\makebox[7.05mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.86mm][r]{139\rlap{°}}\makebox[5.82mm][r]{14\rlap{′}}\makebox[5.41mm][r]{20\rlap{″}}\makebox[3.39mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.74mm][r]{139\rlap{°}}\makebox[5.70mm][r]{11\rlap{′}}\makebox[5.70mm][r]{30\rlap{″}}\makebox[3.43mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.69mm][l]{\smash{}}\makebox[4.72mm][c]{\smash{$-$}}\makebox[3.30mm][r]{2\rlap{′}}\makebox[5.73mm][r]{50\rlap{″}}\makebox[5.11mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.32mm][l]{\smash{}}\makebox[5.40mm][c]{\smash{$-$}}\makebox[3.10mm][r]{5\rlap{\textsuperscript{\textit{m}},}}\makebox[5.17mm][r]{\smash{7}}\makebox[5.44mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.71mm}\hspace{6.04mm}\hspace{6.34mm}\hspace{12.71mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.82mm}\hspace{5.66mm}\hspace{7.05mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.86mm}\hspace{5.82mm}\hspace{5.41mm}\hspace{3.39mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.74mm}\hspace{5.7mm}\hspace{5.7mm}\hspace{3.43mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.69mm}\hspace{4.72mm}\hspace{3.3mm}\hspace{5.73mm}\hspace{5.11mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.32mm}\hspace{5.4mm}\hspace{3.1mm}\hspace{5.17mm}\hspace{5.44mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\par\nointerlineskip
\DL{\hspace*{16.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.71mm][l]{\smash{\hspace*{4.25mm}II.}}\makebox[6.04mm][l]{\smash{901,}}\makebox[6.34mm][r]{\smash{22}}\makebox[12.71mm][l]{\smash{\hspace*{1.95mm}Ian.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.82mm][r]{\smash{21}}\makebox[5.66mm][r]{\smash{20}}\makebox[7.05mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.86mm][r]{\smash{308}}\makebox[5.82mm][r]{\smash{35}}\makebox[5.41mm][r]{\smash{51}}\makebox[3.39mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.74mm][r]{\smash{308}}\makebox[5.70mm][r]{\smash{36}}\makebox[5.70mm][r]{\smash{6}}\makebox[3.43mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.69mm][l]{\smash{}}\makebox[4.72mm][c]{\smash{$+$}}\makebox[3.30mm][r]{\smash{0}}\makebox[5.73mm][r]{\smash{15}}\makebox[5.11mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.32mm][l]{\smash{}}\makebox[5.40mm][c]{\smash{$+$}}\makebox[3.10mm][r]{0\rlap{,}}\makebox[5.17mm][r]{\smash{5}}\makebox[5.44mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.71mm}\hspace{6.04mm}\hspace{6.34mm}\hspace{12.71mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.82mm}\hspace{5.66mm}\hspace{7.05mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.86mm}\hspace{5.82mm}\hspace{5.41mm}\hspace{3.39mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.74mm}\hspace{5.7mm}\hspace{5.7mm}\hspace{3.43mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.69mm}\hspace{4.72mm}\hspace{3.3mm}\hspace{5.73mm}\hspace{5.11mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.32mm}\hspace{5.4mm}\hspace{3.1mm}\hspace{5.17mm}\hspace{5.44mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\par\nointerlineskip
\DL{\hspace*{16.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.71mm][l]{\smash{\hspace*{4.25mm}III.}}\makebox[6.04mm][l]{\smash{883,}}\makebox[6.34mm][r]{\smash{23}}\makebox[12.71mm][l]{\smash{\hspace*{1.95mm}Iul.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.82mm][r]{\smash{7}}\makebox[5.66mm][r]{\smash{48}}\makebox[7.05mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.86mm][r]{\smash{124}}\makebox[5.82mm][r]{\smash{1}}\makebox[5.41mm][r]{\smash{14}}\makebox[3.39mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.74mm][r]{\smash{123}}\makebox[5.70mm][r]{\smash{57}}\makebox[5.70mm][r]{\smash{34}}\makebox[3.43mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.69mm][l]{\smash{}}\makebox[4.72mm][c]{\smash{$-$}}\makebox[3.30mm][r]{\smash{3}}\makebox[5.73mm][r]{\smash{40}}\makebox[5.11mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.32mm][l]{\smash{}}\makebox[5.40mm][c]{\smash{$-$}}\makebox[3.10mm][r]{7\rlap{,}}\makebox[5.17mm][r]{\smash{3}}\makebox[5.44mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.71mm}\hspace{6.04mm}\hspace{6.34mm}\hspace{12.71mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.82mm}\hspace{5.66mm}\hspace{7.05mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.86mm}\hspace{5.82mm}\hspace{5.41mm}\hspace{3.39mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.74mm}\hspace{5.7mm}\hspace{5.7mm}\hspace{3.43mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.69mm}\hspace{4.72mm}\hspace{3.3mm}\hspace{5.73mm}\hspace{5.11mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.32mm}\hspace{5.4mm}\hspace{3.1mm}\hspace{5.17mm}\hspace{5.44mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\par\nointerlineskip
\DL{\hspace*{16.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.71mm][l]{\smash{\hspace*{4.25mm}IV.}}\makebox[6.04mm][l]{\smash{901,}}\makebox[6.34mm][r]{\smash{2}}\makebox[12.71mm][l]{\smash{\hspace*{1.95mm}Aug.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.82mm][r]{\smash{15}}\makebox[5.66mm][r]{\smash{22}}\makebox[7.05mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.86mm][r]{\smash{134}}\makebox[5.82mm][r]{\smash{36}}\makebox[5.41mm][r]{\smash{13}}\makebox[3.39mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.74mm][r]{\smash{134}}\makebox[5.70mm][r]{\smash{36}}\makebox[5.70mm][r]{\smash{43}}\makebox[3.43mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.69mm][l]{\smash{}}\makebox[4.72mm][c]{\smash{$+$}}\makebox[3.30mm][r]{\smash{0}}\makebox[5.73mm][r]{\smash{30}}\makebox[5.11mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[4.32mm][l]{\smash{}}\makebox[5.40mm][c]{\smash{$+$}}\makebox[3.10mm][r]{0\rlap{,}}\makebox[5.17mm][r]{\smash{1}}\makebox[5.44mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.71mm}\hspace{6.04mm}\hspace{6.34mm}\hspace{12.71mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{10.82mm}\hspace{5.66mm}\hspace{7.05mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.86mm}\hspace{5.82mm}\hspace{5.41mm}\hspace{3.39mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{8.74mm}\hspace{5.7mm}\hspace{5.7mm}\hspace{3.43mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.69mm}\hspace{4.72mm}\hspace{3.3mm}\hspace{5.73mm}\hspace{5.11mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{0.0mm}\hspace{4.32mm}\hspace{5.4mm}\hspace{3.1mm}\hspace{5.17mm}\hspace{5.44mm}\hspace{0.0mm}\rule{.4pt}{0.35mm}\hspace{1.2pt}\rule{.4pt}{0.35mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{.4pt}{4.27mm}\hspace{1.2pt}\rule{.4pt}{4.27mm}\hspace{0.0mm}\hspace{10.71mm}\hspace{6.04mm}\hspace{6.34mm}\hspace{12.71mm}\hspace{0.0mm}\rule{.4pt}{4.27mm}\hspace{0.0mm}\hspace{10.82mm}\hspace{5.66mm}\hspace{7.05mm}\hspace{0.0mm}\rule{.4pt}{4.27mm}\hspace{0.0mm}\hspace{8.86mm}\hspace{5.82mm}\hspace{5.41mm}\hspace{3.39mm}\hspace{0.0mm}\rule{.4pt}{4.27mm}\hspace{0.0mm}\hspace{8.74mm}\hspace{5.7mm}\hspace{5.7mm}\hspace{3.43mm}\hspace{0.0mm}\rule{.4pt}{4.27mm}\hspace{0.0mm}\hspace{4.69mm}\hspace{4.72mm}\hspace{3.3mm}\hspace{5.73mm}\hspace{5.11mm}\hspace{0.0mm}\rule{.4pt}{4.27mm}\hspace{0.0mm}\hspace{4.32mm}\hspace{5.4mm}\hspace{3.1mm}\hspace{5.17mm}\hspace{5.44mm}\hspace{0.0mm}\rule{.4pt}{4.27mm}\hspace{1.2pt}\rule{.4pt}{4.27mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{16.54mm}\rule{155.47mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{16.54mm}\rule{155.47mm}{.6pt}\par
\end{LBlock}

Errores {☾}$-${⊙} et O$-$T profecto sunt pro minimis habendi; immo multo minores videntur quam exspectandum esset in observationibus sine telescopio habitis, subsidiis etiam ad accuratam temporis definitionem tunc deficientibus. Qua re suspicio subit al–Battānī ad harum eclipsium normam proprias tabulas emendasse.

Res aliter se habet si quatuor eclipses cum tabulis recentioribus Lunae comparemus. Theoria Lunae, astronomorum nostri aevi maximis laboribus quamvis exculta, eo tamen certitudinis nondum pervenit ut ad eius rationem veteres Babyloniorum, Graecorum et Arabum observationes tuto diiudicare liceat. Quin immo, ex observationibus illis theoriae quodammodo opem ferre paucis abhinc annis vir omni laude maior, Theodorus \Name{Oppolzer}, in tabulis suis syzygiarum, praesertim vero in magno \textit{Canone eclipsium} strenua opera conatus est. Eandem\Nal{233} viam postea ingressus est F. K. \Name{Ginzel}, qui, antiquis eclipsium totalium Solis usus observationibus, novas Canonis Oppolzeriani correctiones enucleare diligentissime studuit\PrNote{1}{233}{\textit{Astronomische Untersuchungen über Finsternisse}, in Sitzungsberichte der mathem.-naturwissenschaftliche Classe der k. Akad. der WW. zu Wien, tom. LXXXV, sectio II, 1882, pag. 663-747; t. LXXXVIII, s. II, 1883, p. 629-755; t. LXXXIX, s. II, 1884;. p. 491-559.}; quas demum tabellis optime ad usum astronomorum accommodatis expressit R. \Name{Schram}\PrNote{2}{233}{\textit{Reductionstafeln für den Oppolzer‘sche} \textit{Finsterniss-Canon, zum Uebergang auf die Ginzel’schen empirischen Correctionen}, in Denkschriften der k. Akad. der WW. zu Wien, mathem. Classe, t. LVI, 1889. }. Sic coniunctis trium astronomorum laboribus tabulae exstiterunt, partim theoretico, partim empirico fundamento innixae, quae inter omnes accuratissime cursum Lunae pro antiquis temporibus exhibere censendae sunt.

Ad comparationem nostrarum eclipsium cum his tabulis recte instituendam primum meminisse oportet, tempus medium Albatenii non idem esse ac tempus medium nobis usitatum. Iam antea, in adn. \textbf{\textit{b}} ad XXIX caput (p. 221–22), demonstratum est Albatenio aequationem nychthemerōn semper esse subtractivam, Ptolemaeo additivam, ita ut tempori medio Albatenii circiter 32\textsuperscript{\textit{m}} addenda sint, ut ad Ptolemaei usum reducatur. Modus vero, quo nostrates aequationem illam computare solent, ita est comparatus ut inter Albatenianam et Ptolemaicam methodum quam proxime medium teneat. Quare, ne nimis perplexis iisdemque non necessariis calculis involvamur, pro instituto nostro sat erit tempori medio Albatenii dimidium intervalli nuper dicti, scilicet 16\textsuperscript{\textit{m}} addere, ut numeri auctoris ad usum nostrum revocentur, quem Canonis Oppolzeriani auctores quoque secuti sunt.

Altera reductio est reductio longitudinis, a meridianis urbium Antiochiae et ar–Raqqah, in quibus observatum est, ad meridianum Grenovicensem, quo usi sunt Oppolzer eiusque socii. Longitudinem orientalem a Grenovico pro Antiochia (ubi II et IV eclipsis observatae sunt) sumpsi 36° 9′ $=$ 2\textsuperscript{\textit{h}} 24\textsuperscript{\textit{m}} 36\textsuperscript{\textit{s}} e Hartmanni auctoritate; pro ar–Raqqah (ubi I et III eclipsis observatae) 39° 4′ $=$ 2\textsuperscript{\textit{h}} 36\textsuperscript{\textit{m}} 16\textsuperscript{\textit{s}} iuxta observationes Chesney.

Hisce perpensis, in sequenti tabella elementa comparationis collexi.
\begin{LBlock}{3.5mm}{2.4mm}
\par\noindent\hspace*{5.54mm}\rule{178.10mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{5.54mm}\rule{178.10mm}{.6pt}\par\nointerlineskip
\DL{\hspace*{5.54mm}\rule[-1mm]{.4pt}{10.86mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.86mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][10.86mm][c]{34.99mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{18.76pt}\leavevmode {\fontsize{10.21}{13.8}\selectfont \textbf{\textsc{Eclipses}}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{10.86mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][10.86mm][c]{23.69mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{16.36pt}\leavevmode \textbf{Tempus verum\\syzygiae geoc.\\ex Albatenio}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{10.86mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][10.86mm][c]{23.33mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{17.76pt}\leavevmode \textbf{Aequatio\\nychthemeron\\$+$ 16\textsuperscript{m}}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{10.86mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][10.86mm][c]{23.54mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{16.36pt}\leavevmode \textbf{Differentia\\longitudinum\\a Grenovico}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{10.86mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][10.86mm][c]{47.10mm}{\centering\fontsize{6.9}{8.4}\selectfont\leavevmode {\fontsize{8.74}{11}\selectfont Syzygiae geocentricae\\tempus med. ad merid.\\Grenovic.}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{10.86mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][10.86mm][c]{23.34mm}{\centering\fontsize{6.9}{6.3}\selectfont\vspace*{16.36pt}\leavevmode \textbf{Differentia inter\\Albatenium et\\Ginzel}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{10.86mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.86mm}}
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{.4pt}{0.60mm}\hspace{1.2pt}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{34.99mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{23.69mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{23.33mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{23.54mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\makebox[47.10mm][l]{\hspace*{-0.00mm}\rule[0.30mm]{47.10mm}{.4pt}}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{0.0mm}\hspace{23.34mm}\hspace{0.0mm}\rule{.4pt}{0.60mm}\hspace{1.2pt}\rule{.4pt}{0.60mm}\par\nointerlineskip
\DL{\hspace*{5.54mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{5.15mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][5.15mm][c]{34.99mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][5.15mm][c]{23.69mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][5.15mm][c]{23.33mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][5.15mm][c]{23.54mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][5.15mm][c]{23.38mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode \textbf{Albatenio}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][5.15mm][c]{23.58mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode \textbf{Oppol.–Ginzel}}}\hspace{0.0mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{0.0mm}\raisebox{-1mm}{\parbox[b][5.15mm][c]{23.34mm}{\centering\fontsize{6.9}{6.3}\selectfont\leavevmode }}\hspace{0.0mm}\rule[-1mm]{.4pt}{5.15mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{5.15mm}}
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{178.10mm}{0.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{.4pt}{4.39mm}\hspace{1.2pt}\rule{.4pt}{4.39mm}\hspace{0.0mm}\hspace{34.99mm}\hspace{0.0mm}\rule{.4pt}{4.39mm}\hspace{0.0mm}\hspace{23.69mm}\hspace{0.0mm}\rule{.4pt}{4.39mm}\hspace{0.0mm}\hspace{23.33mm}\hspace{0.0mm}\rule{.4pt}{4.39mm}\hspace{0.0mm}\hspace{23.54mm}\hspace{0.0mm}\rule{.4pt}{4.39mm}\hspace{0.0mm}\hspace{23.38mm}\hspace{0.0mm}\rule{.4pt}{4.39mm}\hspace{0.0mm}\hspace{23.58mm}\hspace{0.0mm}\rule{.4pt}{4.39mm}\hspace{0.0mm}\hspace{23.34mm}\hspace{0.0mm}\rule{.4pt}{4.39mm}\hspace{1.2pt}\rule{.4pt}{4.39mm}\par\nointerlineskip
\DL{\hspace*{5.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.98mm][l]{\smash{\hspace*{4.43mm}I.}}\makebox[6.77mm][l]{\smash{891,}}\makebox[7.05mm][r]{\smash{7/8}}\makebox[10.19mm][l]{\smash{\hspace*{1.99mm}Aug.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.17mm][r]{1\rlap{\textsuperscript{\textit{h}}}}\makebox[5.80mm][r]{0\rlap{\textsuperscript{\textit{m}}}}\makebox[6.60mm][r]{0\rlap{\textsuperscript{\textit{s}}}}\makebox[4.12mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.03mm][l]{\smash{}}\makebox[6.26mm][c]{\smash{$+$}}\makebox[4.46mm][r]{2\rlap{\textsuperscript{\textit{m}}}}\makebox[7.51mm][r]{56\rlap{\textsuperscript{\textit{s}}}}\makebox[4.07mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.13mm][r]{2\rlap{\textsuperscript{\textit{h}}}}\makebox[5.65mm][r]{36\rlap{\textsuperscript{\textit{m}}}}\makebox[7.58mm][r]{16\rlap{\textsuperscript{\textit{s}}}}\makebox[4.18mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.04mm][r]{22\rlap{\textsuperscript{\textit{h}}}}\makebox[5.65mm][r]{26\rlap{\textsuperscript{\textit{m}}}}\makebox[7.46mm][r]{40\rlap{\textsuperscript{\textit{s}}}}\makebox[4.23mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.15mm][r]{22\rlap{\textsuperscript{\textit{h}}}}\makebox[5.61mm][r]{13\rlap{\textsuperscript{\textit{m}}}}\makebox[7.53mm][r]{12\rlap{\textsuperscript{\textit{s}}}}\makebox[4.29mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.02mm][l]{\smash{}}\makebox[6.28mm][c]{\smash{$+$}}\makebox[4.39mm][r]{13\rlap{\textsuperscript{\textit{m}}}}\makebox[7.55mm][r]{28\rlap{\textsuperscript{\textit{s}}}}\makebox[4.10mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{10.98mm}\hspace{6.77mm}\hspace{7.05mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{7.17mm}\hspace{5.8mm}\hspace{6.6mm}\hspace{4.12mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.03mm}\hspace{6.26mm}\hspace{4.46mm}\hspace{7.51mm}\hspace{4.07mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.13mm}\hspace{5.65mm}\hspace{7.58mm}\hspace{4.18mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.04mm}\hspace{5.65mm}\hspace{7.46mm}\hspace{4.23mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.15mm}\hspace{5.61mm}\hspace{7.53mm}\hspace{4.29mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.02mm}\hspace{6.28mm}\hspace{4.39mm}\hspace{7.55mm}\hspace{4.1mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\par\nointerlineskip
\DL{\hspace*{5.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.98mm][l]{\smash{\hspace*{4.43mm}II.}}\makebox[6.77mm][l]{\smash{901,}}\makebox[5.72mm][r]{\smash{22}}\makebox[11.52mm][l]{\smash{\hspace*{2.08mm}Ian.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.17mm][r]{\smash{21}}\makebox[5.80mm][r]{\smash{10}}\makebox[6.60mm][r]{\smash{0}}\makebox[4.12mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.03mm][l]{\smash{}}\makebox[6.26mm][c]{\smash{$+$}}\makebox[4.46mm][r]{\smash{15}}\makebox[7.51mm][r]{\smash{0}}\makebox[4.07mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.13mm][r]{\smash{2}}\makebox[5.65mm][r]{\smash{24}}\makebox[7.58mm][r]{\smash{36}}\makebox[4.18mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.04mm][r]{\smash{19}}\makebox[5.65mm][r]{\smash{0}}\makebox[7.46mm][r]{\smash{24}}\makebox[4.23mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.15mm][r]{\smash{18}}\makebox[5.61mm][r]{\smash{46}}\makebox[7.53mm][r]{\smash{42}}\makebox[4.29mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.02mm][l]{\smash{}}\makebox[6.28mm][c]{\smash{$+$}}\makebox[4.39mm][r]{\smash{13}}\makebox[7.55mm][r]{\smash{42}}\makebox[4.10mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{10.98mm}\hspace{6.77mm}\hspace{5.72mm}\hspace{11.52mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{7.17mm}\hspace{5.8mm}\hspace{6.6mm}\hspace{4.12mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.03mm}\hspace{6.26mm}\hspace{4.46mm}\hspace{7.51mm}\hspace{4.07mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.13mm}\hspace{5.65mm}\hspace{7.58mm}\hspace{4.18mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.04mm}\hspace{5.65mm}\hspace{7.46mm}\hspace{4.23mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.15mm}\hspace{5.61mm}\hspace{7.53mm}\hspace{4.29mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.02mm}\hspace{6.28mm}\hspace{4.39mm}\hspace{7.55mm}\hspace{4.1mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\par\nointerlineskip
\DL{\hspace*{5.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.98mm][l]{\smash{\hspace*{4.43mm}III.}}\makebox[6.77mm][l]{\smash{883,}}\makebox[5.72mm][r]{\smash{23}}\makebox[11.52mm][l]{\smash{\hspace*{2.08mm}Iul.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.17mm][r]{\smash{8}}\makebox[5.80mm][r]{\smash{0}}\makebox[6.60mm][r]{\smash{0}}\makebox[4.12mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.03mm][l]{\smash{}}\makebox[6.26mm][c]{\smash{$+$}}\makebox[4.46mm][r]{\smash{3}}\makebox[7.51mm][r]{\smash{44}}\makebox[4.07mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.13mm][r]{\smash{2}}\makebox[5.65mm][r]{\smash{36}}\makebox[7.58mm][r]{\smash{16}}\makebox[4.18mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.04mm][r]{\smash{5}}\makebox[5.65mm][r]{\smash{27}}\makebox[7.46mm][r]{\smash{28}}\makebox[4.23mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.15mm][r]{\smash{5}}\makebox[5.61mm][r]{\smash{9}}\makebox[7.53mm][r]{\smash{24}}\makebox[4.29mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.02mm][l]{\smash{}}\makebox[6.28mm][c]{\smash{$+$}}\makebox[4.39mm][r]{\smash{18}}\makebox[7.55mm][r]{\smash{4}}\makebox[4.10mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{10.98mm}\hspace{6.77mm}\hspace{5.72mm}\hspace{11.52mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{7.17mm}\hspace{5.8mm}\hspace{6.6mm}\hspace{4.12mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.03mm}\hspace{6.26mm}\hspace{4.46mm}\hspace{7.51mm}\hspace{4.07mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.13mm}\hspace{5.65mm}\hspace{7.58mm}\hspace{4.18mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.04mm}\hspace{5.65mm}\hspace{7.46mm}\hspace{4.23mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.15mm}\hspace{5.61mm}\hspace{7.53mm}\hspace{4.29mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.02mm}\hspace{6.28mm}\hspace{4.39mm}\hspace{7.55mm}\hspace{4.1mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\par\nointerlineskip
\DL{\hspace*{5.54mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.98mm][l]{\smash{\hspace*{4.43mm}IV.}}\makebox[6.77mm][l]{\smash{901,}}\makebox[5.72mm][r]{\smash{2}}\makebox[11.52mm][l]{\smash{\hspace*{2.08mm}Aug.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.17mm][r]{\smash{15}}\makebox[5.80mm][r]{\smash{20}}\makebox[6.60mm][r]{\smash{0}}\makebox[4.12mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.03mm][l]{\smash{}}\makebox[6.26mm][c]{\smash{$+$}}\makebox[4.46mm][r]{\smash{3}}\makebox[7.51mm][r]{\smash{20}}\makebox[4.07mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.13mm][r]{\smash{2}}\makebox[5.65mm][r]{\smash{24}}\makebox[7.58mm][r]{\smash{36}}\makebox[4.18mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.04mm][r]{\smash{12}}\makebox[5.65mm][r]{\smash{58}}\makebox[7.46mm][r]{\smash{44}}\makebox[4.23mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.15mm][r]{\smash{12}}\makebox[5.61mm][r]{\smash{31}}\makebox[7.53mm][r]{\smash{18}}\makebox[4.29mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[1.02mm][l]{\smash{}}\makebox[6.28mm][c]{\smash{$+$}}\makebox[4.39mm][r]{\smash{17}}\makebox[7.55mm][r]{\smash{26}}\makebox[4.10mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{10.98mm}\hspace{6.77mm}\hspace{5.72mm}\hspace{11.52mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{7.17mm}\hspace{5.8mm}\hspace{6.6mm}\hspace{4.12mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.03mm}\hspace{6.26mm}\hspace{4.46mm}\hspace{7.51mm}\hspace{4.07mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.13mm}\hspace{5.65mm}\hspace{7.58mm}\hspace{4.18mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.04mm}\hspace{5.65mm}\hspace{7.46mm}\hspace{4.23mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{6.15mm}\hspace{5.61mm}\hspace{7.53mm}\hspace{4.29mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{0.0mm}\hspace{1.02mm}\hspace{6.28mm}\hspace{4.39mm}\hspace{7.55mm}\hspace{4.1mm}\hspace{0.0mm}\rule{.4pt}{0.38mm}\hspace{1.2pt}\rule{.4pt}{0.38mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{.4pt}{4.15mm}\hspace{1.2pt}\rule{.4pt}{4.15mm}\hspace{0.0mm}\hspace{10.98mm}\hspace{6.77mm}\hspace{5.72mm}\hspace{11.52mm}\hspace{0.0mm}\rule{.4pt}{4.15mm}\hspace{0.0mm}\hspace{7.17mm}\hspace{5.8mm}\hspace{6.6mm}\hspace{4.12mm}\hspace{0.0mm}\rule{.4pt}{4.15mm}\hspace{0.0mm}\hspace{1.03mm}\hspace{6.26mm}\hspace{4.46mm}\hspace{7.51mm}\hspace{4.07mm}\hspace{0.0mm}\rule{.4pt}{4.15mm}\hspace{0.0mm}\hspace{6.13mm}\hspace{5.65mm}\hspace{7.58mm}\hspace{4.18mm}\hspace{0.0mm}\rule{.4pt}{4.15mm}\hspace{0.0mm}\hspace{6.04mm}\hspace{5.65mm}\hspace{7.46mm}\hspace{4.23mm}\hspace{0.0mm}\rule{.4pt}{4.15mm}\hspace{0.0mm}\hspace{6.15mm}\hspace{5.61mm}\hspace{7.53mm}\hspace{4.29mm}\hspace{0.0mm}\rule{.4pt}{4.15mm}\hspace{0.0mm}\hspace{1.02mm}\hspace{6.28mm}\hspace{4.39mm}\hspace{7.55mm}\hspace{4.1mm}\hspace{0.0mm}\rule{.4pt}{4.15mm}\hspace{1.2pt}\rule{.4pt}{4.15mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{5.54mm}\rule{178.10mm}{.6pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{5.54mm}\rule{178.10mm}{.6pt}\par
\end{LBlock}

Statim colligitur in omnibus eclipsibus syzygiam ex observatione quadrante circiter horae serius poni, quam tabulae ferant. Huius differentiae partem aliquam observationibus ipsis esse tribuendam non dubito. Initium enim obscurationis oculo nudo percipi non potest, nisi aliquot minuta temporis a geometrico contactu sint elapsa. Id autem praesertim evenire debuit antiquis astronomis, quibus initium eclipsis e tabulis satis accurate praedici non poterat. Haec incertitudo in notando obscurationis fine locum non habuit; qua re in aestimando medio eclipsis\Nal{234} nonnihil retardari necesse fuit. An vero totus error integri horae quadrantis huic causae sit adscribendus, affirmare non audeo; ipse enim al–Battānī, rudiori modo, tempora sua non accuratius quam per denorum minutorum intervalla adnotasse videtur.

Demum \textit{magnitudines} eclipsium lunarium ab al–Battānī observatarum cum Oppolzeri supputationibus comparare iuvabit. Magnitudo eclipsis III, quam al–Battānī 10 digitorum aestimavit, fuit iuxta Oppolzer 11,2 digitorum. Magnitudo eclipsis IV, quam al–Battānī 12 digitorum vel paulo minorem fuisse vidit, e calculis Oppolzer nonnihilo maior, seu 12,6 digitorum invenitur. — Magnitudines duarum eclipsium Solis, I et II, al–Battānī non tradidit. — \textsc{Schiaparelli}.]
\ComPar{A30l}{l}{\Go{la-n58}{Pag. 58, l. 1–4}.}{}
\LFig{\begin{tikzpicture}[x=0.9914pt,y=-0.9914pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (62.00,249.20);
\draw[line width=1.26pt] (27.70,43.71) circle[radius=24.79];  % the epicycle about A
\draw[line width=1.15pt] (27.53,18.92) -- (30.07,239.30);  % QE, through A
\draw[line width=1.41pt] (27.79,42.97) -- (51.21,52.33);  % AL
\draw[line width=1.26pt] (51.21,52.33) -- (30.07,239.30);  % LE
\node at (27.35,11.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.30pt}{6.16pt}{Q}};
\node at (20.66,40.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.33pt}{6.40pt}{A}};
\node at (57.44,53.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.20pt}{5.94pt}{L}};
\node at (29.88,244.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.33pt}{6.54pt}{E}};
\end{tikzpicture}}

[« \textit{Sol ad apogeum versus erat} ». — Nam in III eclipsi anomalia {⊙} 42° erat, in IV 52°.

« \textit{Luna eundem locum occupabat partibus 1\textsuperscript{p} $\qfrac{1}{2}$ circiter minorem} \textit{quam distantiam mediam} ». — I. e. 1\textsuperscript{\textit{p}} $\qfrac{1}{2}$ circiter ex 60 partes in quas media distantia (AE in figura pag. 51) Lunae coniunctae et oppositae Soli dividi statuitur. Re vera in III eclipsi anomalia vera Lunae in epicyclo 114° 16′ erat, in IV 111° 4′; et hae sunt quantitates anguli QAL in figura hoc loco descripta, ubi E terra est, A centrum epicycli, AE $=$ 60\textsuperscript{\textit{p}}, AL $=$ 5\textsuperscript{\textit{p}},247. Calculus trianguli AEL, secundum III eclipsim, EL $=$58\textsuperscript{\textit{p}},04 praebet; secundum IV, EL $=$ 58\textsuperscript{\textit{p}},32. Quod ergo « 1\textsuperscript{\textit{p}} $\qfrac{1}{2}$ circiter » \Name{al–Battānī} dicit erat exacte 1\textsuperscript{\textit{p}},96 et 1\textsuperscript{\textit{p}},68; manifeste calculum adproximate instituit.

« \textit{Inter primam ac alteram latitudinem 0° 3′ 50″ intercedebant} ». — Iuxta numeros Albatenianos prima latitudo (III ecl.) « 0° 32′ circiter in meridiem versus fuit »; altera (IV ecl.) « 0° 28′ circiter » (plagam indicare omisit, sed ex motu latitudinis 185° 21′ patet australem quoque fuisse). Differentia ergo 4′ pro 3′ 50″. Sed supputatio exactior a me instituta, pro duabus illis latitudinibus 0° 31′ 52″ et 0° 28′ 3″ praebuit; differentia 3′ 49″, bene cum Albatenianis 3′ 50″ congruens. Manifeste \Name{al–Battānī} eclipsium calculos praecisius duxerat; postea in libro numeros rotundos reddidit. — \textsc{Schiaparelli}.]
\ComPar{A30m}{m}{\Go{la-n58}{Pag. 58, l. 4–5}.}{}

« \textit{Diametro lunari differentia duarum eclipsium} 8 $\qfrac{3}{4}$ \textit{vicibus continetur} ». — Cum observationibus auctoris non concordat. In III eclipsi pars obscurata $\qfrac{5}{6}$ diametri fuit; in IV Luna fere tota. Differentia 1 $-$ $\qfrac{5}{6}$ $=$ $\qfrac{1}{6}$. Ergo pro 8 $\qfrac{3}{4}$ debebat 6 scribere.

[Puto \Name{al–Battānī}, ne ad absurdam diametrum lunarem vix 23 minuta attingentem (ut e factore 6 necessarie oriebatur) duceretur, quodam modo ad numericam rationem revocare voluisse illa « paululo amplius $\qfrac{5}{6}$ » tertiae eclipsis, et « perpaulo minus quam sua diametro » quartae. Cum vero haec numeris indicare difficile esset, factorem 8 $\qfrac{3}{4}$ delegisse, diametrum lunarem 33′ $\qfrac{1}{2}$ aestimando. Solummodo Albatenius (parum perspicue, ut videtur) ostendere voluit, Lunae diametrum a se propositam cum his duabus eclipsibus satis posse conciliari.

Ergo quae \Name{al–Battānī} dicit non debent vera diametri lunaris determinatio censeri, sed probatio tantum non repugnare observationes contra diametrum quam receperat. — \textsc{Schiaparelli}.]
\ComPar{A30n}{n}{\Go{la-n58}{Pag. 58, l. 9–11}.}{}

[« \textit{Lunae motus horarius temporibus syzygiarum} ..... ». — Hi motus horarii, maximus 36′ 10″ et minimus 30′ 12″ (Plato 15″, nam saepissime apud eum 2 fit 5), cum tabula \Nal{235}t. II, p. 88 non conveniunt, e qua 36′ 4″ et 30′ 18″ deducuntur. Causam differentiae nescio; fortasse supputatio Albateniana adproximate tantum ducta est. — In sequentibus calculis ponit maximam diametrum esse ad minimam ut maximus motus horarius ad minimum. Verum esset si motus horarius \textit{anomaliae} aequaretur motui \textit{longitudinis}, ut in Sole evenit; error tamen etiam in Lunae diametro videtur negligendus. — \textsc{Schiaparelli}.]
\ComPar{A30o}{o}{\Go{la-n58}{Pag. 58, l. 16–18}.}{}

\textit{Semidiametrum umbrae}, cum Luna apogea sit, 0° 38′ $\qfrac{1}{2}$ fere statuit; cum Luna perigea exstet, 0° 46′ circiter; differentia ergo 0° 7′ $\qfrac{1}{2}$ circiter.

\Name{Ibn Yūnus} (introd., \Name{Caussin} p. 70–72) haec observat: « Errant quoque Abū ’l–‘Abbās al–Faḍl ibn Ḥātim \Name{an–Nayrīzī}\PrNote{1}{235}{Anaritius apud Latinos aevi medii scriptores. Obiit anno circiter 922 Chr.; \Name{Suter}, \textit{Die Mathematiker und Astronomen}, p. 45, nr. 88.} et Muḥammad ibn Ǵābir \Name{al–Battānī} cum ponunt semidiametrum umbrae inter maximam et minimam [Lunae] distantiam variare 7′ 12″. Quicumque minus quam duo viri illi in studiis geometriae versatus agnoscet eam sententiam falsam esse, si consideraverit demonstrationem \Name{Ptolemaei} [\textit{Almag.} V, 15] de distantia Solis a centro Terrae. Impossibile est variationem semidiametri umbrae inter distantiam apogeam Lunae et distantiam perigeam tanti esse quanti illi faciunt, neque 8′ vel 9′ minutorum; multo maior evadere debet si in hoc statuendo viam demonstrationis geometricae sequeris. Olim calculum ego institueram, et inveneram 0° 10′ 17″ ponens Solem et Lunam\PrNote{2}{235}{[Melius: Solem apogeum, Lunam in apogeo excentrici. — \textsc{Schiaparelli}.]} in maxima distantia a Terra. Variatio quae semidiametrum umbrae afficit ob proximitatem Solis Terrae, non potest 1 minutum excedere »\PrNote{3}{235}{Al-Battānī 0′ 50″ circiter. }.
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (90.00,218.80);
\draw[line width=1.31pt] (50.66,35.97) circle[radius=31.59];  % the Earth about M
\draw[line width=1.36pt] (13.67,13.92) -- (51.11,208.57);  % the left side of the cone
\draw[line width=1.38pt] (87.62,11.44) -- (51.11,208.57);  % the right side of the cone
\draw[line width=1.55pt] (18.00,36.18) -- (83.13,35.47);  % the diameter KM
\draw[line width=1.37pt] (50.63,35.82) -- (51.11,208.57);  % the axis MV
\draw[line width=1.11pt] (50.63,35.82) -- (33.41,115.30);  % MR
\draw[line width=1.24pt] (50.63,35.82) -- (38.26,140.20);  % MR'
\draw[line width=1.23pt] (85.55,108.93) arc[start angle=64.38,end angle=116.66,radius=82.10];
\draw[line width=1.23pt] (85.31,134.85) arc[start angle=70.59,end angle=110.11,radius=105.89];
\node at (11.67,39.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.62pt}{7.72pt}{K}};
\node at (49.38,30.01) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{7.49pt}{M}};
\node at (27.90,119.57) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{7.56pt}{R}};
\node at (55.50,120.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.63pt}{7.08pt}{N}};
\node at (32.20,145.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.01pt}{8.03pt}{R′}};
\node at (55.62,145.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.11pt}{7.96pt}{N′}};
\node at (50.09,213.71) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.43pt}{7.84pt}{V}};
\node at (50.57,15.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{25.14pt}{4.93pt}{Terra}};
\node at (48.60,77.09) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{30.60pt}{8.19pt}{Conus}};
\node at (55.49,91.73) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{31.34pt}{8.84pt}{umbrae}};
\end{tikzpicture}}

[Quae \Name{Ibn Yūnus} dicit hoc modo demonstrantur. Sit RN radius umbrae in minima distantia, quem angulus RMN in minutis et secundis metitur; R′N′ radius umbrae in maxima distantia, eiusque mensura angulus R′MN′. Est KRM maxima Lunae parallaxis, iuxta al–Battānī in syzygiis 64′ 51″ complectens; KR′M minima parallaxis, iuxta al–Battānī 53′ 34″. Sit $\varphi$ angulus KVM in vertice coni umbrae. In triangulo
\begin{LBlock}{0.0mm}{55.0mm}
\DL{\mbox{}\rlap{\hspace*{0.75mm}\smash{\rlap{MRV sunt}}}\rlap{\hspace*{41.11mm}\smash{\rlap{$KRM$}}}\rlap{\hspace*{56.97mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{60.21mm}\smash{\rlap{64′ 51″}}}\rlap{\hspace*{78.45mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{83.23mm}\smash{\makebox[0pt][c]{$\varphi$}}}\rlap{\hspace*{88.00mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{91.64mm}\smash{\rlap{$RMV$}}}}
\par\vspace{0.17mm}
\DL{\mbox{}\rlap{\hspace*{41.78mm}\smash{\rlap{$KR'M$}}}\rlap{\hspace*{57.56mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{60.65mm}\smash{\rlap{53′ 34″}}}\rlap{\hspace*{79.03mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{83.61mm}\smash{\makebox[0pt][c]{$\varphi$}}}\rlap{\hspace*{88.31mm}\smash{\makebox[0pt][c]{$+$}}}\rlap{\hspace*{92.00mm}\smash{\rlap{$R'MV$}}}}
\par\vspace{1.66mm}
\DL{\mbox{}\rlap{\hspace*{37.52mm}\smash{\rlap{differentia}}}\rlap{\hspace*{61.45mm}\smash{\rlap{$\overline{\text{10′ 17″}}$}}}\rlap{\hspace*{79.56mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{83.12mm}\smash{\rlap{$RMV$}}}\rlap{\hspace*{97.59mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{101.28mm}\smash{\rlap{$R'MV$}}}\rlap{\hspace*{116.93mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{120.64mm}\smash{\rlap{$RMR'$,}}}}
\end{LBlock}

\noindent qui RMR′ est, in angulo, differentia inter maximam et minimam umbram. Manifeste angulus 10′ 17″ semper idem est, licet distantia Solis et angulus coni umbrae varient. — \textsc{Schiaparelli}.]

Numeros suos manifeste \Name{al–Battānī} hoc modo invenit. Putavit (cfr. p. 58, l. 7–8) rationem diametri umbrae ad diametrum Lunae esse quam \Name{Ptolemaeus}, \textit{Almag.} V, 14 (ed. Halma t. I, p. 343) habet, scilicet ut 2 $\qfrac{3}{5}$ ad 1; hac ratione e diametris Albatenianis maxima et minima Lunae (35′ $\qfrac{1}{3}$ et 29′ $\qfrac{1}{2}$) deducuntur diametri umbrae 91′,858 et 76′,7, semidiametri itaque 45′ 54″ et 38′ 42″. Differentia 7′ 12″, quam \Name{Ibn Yūnus} memorat; \Name{al–Battānī} 7′ $\qfrac{1}{2}$ fere scribit, quoniam semidiametros rotunde 46′ et 38′ $\qfrac{1}{2}$ ponit.
\ComPar{A30p}{p}{\Go{la-n58}{Pag. 58, l. 27–31}.}{\Nal{236}}

Ex observationibus eclipsium \Name{al–Battānī} \textit{diametros angulares Lunae} et \textit{Solis} melius quam \Name{Ptolemaeus} determinavit.

Diametrus \textit{Solis} 31′ 20″ semper apud Graecum auctorem erat, qui eam variare ignorabat. Noster variationem diametri agnovit, et pro diversis distantiis a Terra invenit:
\begin{LBlock}{12.7mm}{47.1mm}
\DL{\mbox{}\rlap{\hspace*{14.73mm}\smash{\rlap{31′ 20″ in maxima dist.,}}}\rlap{\hspace*{65.86mm}\smash{\rlap{32′ 30″ in media,}}}\rlap{\hspace*{101.56mm}\smash{\rlap{33′ 40″ in minima.}}}}
\end{LBlock}

Astronomi aevi nostri\PrNote{1}{236}{Eos sequor qui in specula Parisiensi celeberrimas ephemerides \textit{La Connaissance des Temps} et \textit{Annuaire du Bureau des Longitudes} edunt.} statuerunt:
\begin{LBlock}{12.4mm}{30.2mm}
\DL{\mbox{}\rlap{\hspace*{14.42mm}\smash{\rlap{31′ 31″,98 in maxima dist.,}}}\rlap{\hspace*{71.52mm}\smash{\rlap{32′ 3″,64 in media,}}}\rlap{\hspace*{112.31mm}\smash{\rlap{32′ 36″,48 in minima.}}}}
\end{LBlock}

Diametrus \textit{Lunae} iuxta
\begin{LBlock}{0.0mm}{27.8mm}
\DL{\mbox{}\rlap{\hspace*{0.40mm}\smash{\rlap{\Name{Ptolemaeum}:}}}\rlap{\hspace*{32.51mm}\smash{\rlap{31′ 20″ in maxima dist.,}}}\rlap{\hspace*{83.64mm}\smash{\rlap{33′ 20″ in media,}}}\rlap{\hspace*{120.89mm}\smash{\rlap{35′ 20″ in minima;}}}}
\DL{\mbox{}\rlap{\hspace*{0.18mm}\smash{\rlap{\Name{al–Battānī}:}}}\rlap{\hspace*{33.26mm}\smash{\rlap{29′ 30″}}}\rlap{\hspace*{84.62mm}\smash{\rlap{32′ 25″}}}\rlap{\hspace*{121.46mm}\smash{\rlap{35′ 20″}}}}
\par\vspace{0.08mm}
\DL{\mbox{}\rlap{\hspace*{0.35mm}\smash{\rlap{nostrates\PrMark{2}:}}}\rlap{\hspace*{33.13mm}\smash{\rlap{29′ 26″}}}\rlap{\hspace*{84.35mm}\smash{\rlap{31′}}}\rlap{\hspace*{93.95mm}\smash{\rlap{8″}}}\rlap{\hspace*{121.42mm}\smash{\rlap{33′ 34″}}}}
\end{LBlock}\PrText{2}{236}{Iuxta \Name{Babylonios} IV et III saec. ante Chr. 29′ 26″,9, 31′ 51″,5, 34′ 16″,2, quae sunt meliores etiam quantitatibus Ptolemaicis et Albatenianis. Cfr. \Name{Kugler}, \textit{Die babylonische Mondrechnung}, Freiburg i. Br. 1900, p. 126.}

Res haud parvi momenti est, nam ex suis mensuris \Name{al–Battānī} (ut iam \Name{Delambre} p. 39 animadvertit) in l. 29–30 deducit \textit{eclipses annulares Solis interdum evenire}; quae contra fieri non potuissent iuxta mensuras \Name{Ptolemaei}, diametrum Solis aequalem diametro Lunae apogeae statuentes; cfr. \Name{Delambre}, \textit{Histoire de l’astronomie ancienne}, Paris 1817, t. II, p. 234–235, et P. \Name{Tannery}, \textit{Recherches sur l’astronomie ancienne}, Paris 1893, p. 224 et 233. Inter Graecos tamen, I saec. ante Chr. n., \Name{Sosigenes} philosophus Peripateticus variationem diametri solaris iam cognoverat, et, Proclo Diadocho teste\PrNote{3}{236}{\textit{Hypothèses et époques des planètes de} C. \Name{Ptolémée}, \textit{et Hypotyposes de} \Name{Proclus Diadochus} \textit{publiées et traduites par} \Name{Halma}, Paris 1820, p. 111. — Cfr. quoque \Name{Delambre}, \textit{Hist.} \textit{de l’astr. anc.}, t. I, p. 314.}, dixerat Solem in eclipsibus perigeis « non apparere totum occultatum, sed limbo suae circumferentiae discum lunarem excedere et sine impedimento lucem praebere » \Gr{ὁρᾶσθαι μὴ ὅλον ἐπιπροσϑούμενον, ἀλλὰ τοῖς} \Gr{ἄκροις τῆς ἑαυτοῦ περιφερείας ὑπερβάλλειν τὸν κύκλον τῆς σελήνης καὶ φωτίζειν οὐκ ἐμποδιζόμενον}. \Name{Proclus} hanc sententiam falsam demonstrare vult per mensuras Ptolemaicas, dicens si ea vera esset consequi diametrum apparentem Lunae in punctis apogeis differre a diametro Solis; hoc autem doctrinae Ptolemaei contrarium esse.

Arabes post \Name{al–Battānī} eclipses annulares Solis in dubium non vocaverunt; anno 1279 Chr., in astronomia Syriace scripta, \Name{Barhebraeus} p. 88 text. narrat: « Diametrum Solis ab apogeo ad perigeum invenerunt variare a 31′ ad 34′\PrNote{4}{236}{Barhebraeus numeris rotundis semper fere utitur; si gradibus data quantitas constat, minuta omittit; si minutis, secundas. }; diametrum Lunae a 29′ ad 36′. Cum ambae diametri apparentes aequales sint, Sol totus deficit absque eo quod umbra excedens reperiatur; cum diametrus Solis maior sit lunari, non solum nulla umbra excedens habetur, sed in Sole corona luminosa circa Lunam quae eum occultat cernitur ».

Etiam XVII Christi saeculo ineunte dubitabant Europaei quidam eclipsem totalem Solis fieri posse; cfr. G. \Name{Schiaparelli}, \textit{Le sfere omocentriche di Eudosso, di Callippo e di} \textit{Aristotele}, Milano 1875, pag. 62, adn. 31 ($=$ Pubblicazioni del R. Osservatorio di Brera, Nr. IX).

[Ipsa prima eclipsi 8 Augusti 891 fortasse potuit \Name{al–Battānī} in sententia sua interdum \Nal{237}eclipses \textit{annulares} fieri confirmari; nam iuxta \textit{Canonem} \Name{Oppolzer} annularis fuit in linea obliqua Asiam Minorem, Ciliciam et Mesopotamiam transeunte. Ei in ar–Raqqah observanti poterat nuntium pervenisse mirabilis spectaculi quod locis haud multum remotis apparuerat. — Aliae duae eclipses annulares parum longe ab ar–Raqqah evenerunt 26 Aprilis 906 et 5 Aprilis 916, ut apparet e \textit{Canone} \Name{Oppolzer}, nr. 101 tabulae geographicae.— \textsc{Schiaparelli}.]
\ComHead{Ad caput XXXI}{A31}{}{Ad caput XXXI.}
\ComPar{A31a}{a}{\Go{la-n64}{Pag. 64, l. 11 et seqq}.}{}

[\textit{Sphaerae vel circuli planetarum.} — Figura pessime descripta et demonstratio ab imperita manu vitiata. Circulus ABCD concentricus Terrae et in plano eclipticae situs, non potest in eodem iacere plano quo circulus GBFD concentricus quidem Terrae sed parvo angulo inclinatus respectu eclipticae. Ergo si GBFD cum reliqua figura describatur in plano folii, circulus ABCD, extra folium incidens, non poterit circulo cuius centrum E repraesentari. — Ponit quoque figura nodos B, D horum circulorum 90 gradibus distare a linea GK, absides excentrici determinante; quod in nullo planeta contingit, nec poterat \Name{al–Battānī} verum videri. — Rectae ETN, EXZ non debent esse epicyclo tangentes, nam planeta quemlibet epicycli locum occupare censendus est. Ipsae autem in \textit{ecliptica} non sunt, sed in plano \textit{deflectentis} GBFD et excentrici GHKL; quod tamen solummodo verum est cum \textit{false} epicyclus putetur in plano excentrici iacere.
\LFig{\begin{tikzpicture}[x=0.9942pt,y=-0.9942pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (210.70,217.40);
\draw[line width=1.15pt] (116.63,116.21) circle[radius=90.23];  % the deflectent GBFD about E
\draw[line width=1.10pt] (116.50,96.68) circle[radius=70.11];  % the eccentric GHKL about M
\draw[line width=1.37pt] (57.15,133.94) circle[radius=19.32];  % the epicycle about H
\draw[line width=1.24pt] (154.09,154.91) circle[radius=19.33];  % the epicycle about L
\draw[line width=0.99pt] (115.51,25.99) -- (117.25,206.43);  % the axis from G through E', M, E, K and C to F
\draw[line width=0.99pt] (115.43,17.72) -- (115.45,20.48);  % a dash of the axis between A and G
\draw[line width=0.99pt] (115.47,21.80) -- (115.49,24.32);  % a dash of the axis between A and G
\draw[line width=0.91pt] (116.18,95.90) -- (41.03,144.59);  % MHQ
\draw[line width=1.02pt] (116.38,115.85) -- (38.77,139.88);  % EHP
\draw[line width=0.99pt] (116.38,115.85) -- (37.57,159.67);  % ETN
\draw[line width=1.40pt] (57.08,134.06) -- (51.92,152.53);  % the radius HT
\draw[line width=0.96pt] (116.18,95.90) -- (165.52,170.50);  % MLR
\draw[line width=0.97pt] (116.38,115.85) -- (168.20,168.12);  % ELV
\draw[line width=0.99pt] (116.38,115.85) -- (163.36,193.39);  % EXZ
\draw[line width=0.90pt] (154.56,154.80) -- (135.60,149.28);  % the radius LX
\draw[line width=1.01pt] (17.13,104.06) arc[start angle=-178.42,end angle=-178.02,radius=90.40];
\draw[line width=1.01pt] (17.19,102.42) arc[start angle=-177.38,end angle=-175.35,radius=90.40];
\draw[line width=1.01pt] (17.59,97.13) arc[start angle=-174.02,end angle=-171.90,radius=90.40];
\draw[line width=1.01pt] (18.50,90.68) arc[start angle=-169.89,end angle=-168.43,radius=90.40];
\draw[line width=1.01pt] (19.28,86.80) arc[start angle=-167.38,end angle=-165.53,radius=90.40];
\draw[line width=1.01pt] (20.43,82.22) arc[start angle=-164.39,end angle=-162.06,radius=90.40];
\draw[line width=1.01pt] (22.20,76.61) arc[start angle=-160.66,end angle=-158.42,radius=90.40];
\draw[line width=1.01pt] (24.79,70.06) arc[start angle=-156.19,end angle=-154.26,radius=90.40];
\draw[line width=1.01pt] (27.03,65.35) arc[start angle=-152.89,end angle=-149.84,radius=90.40];
\draw[line width=1.01pt] (30.33,59.46) arc[start angle=-148.61,end angle=-146.03,radius=90.40];
\draw[line width=1.01pt] (33.80,54.20) arc[start angle=-144.61,end angle=-143.00,radius=90.40];
\draw[line width=1.01pt] (36.88,50.11) arc[start angle=-141.37,end angle=-139.59,radius=90.40];
\draw[line width=1.01pt] (40.12,46.28) arc[start angle=-138.19,end angle=-135.88,radius=90.40];
\draw[line width=1.01pt] (43.61,42.59) arc[start angle=-134.97,end angle=-132.17,radius=90.40];
\draw[line width=1.01pt] (49.04,37.59) arc[start angle=-130.29,end angle=-127.84,radius=90.40];
\draw[line width=1.01pt] (54.25,33.50) arc[start angle=-126.09,end angle=-124.16,radius=90.40];
\draw[line width=1.01pt] (58.28,30.73) arc[start angle=-122.99,end angle=-120.61,radius=90.40];
\draw[line width=1.01pt] (63.26,27.71) arc[start angle=-119.30,end angle=-116.29,radius=90.40];
\draw[line width=1.01pt] (68.70,24.90) arc[start angle=-115.42,end angle=-113.43,radius=90.40];
\draw[line width=1.01pt] (73.72,22.70) arc[start angle=-111.94,end angle=-110.05,radius=90.40];
\draw[line width=1.01pt] (78.70,20.86) arc[start angle=-108.58,end angle=-106.83,radius=90.40];
\draw[line width=1.01pt] (83.37,19.43) arc[start angle=-105.48,end angle=-103.99,radius=90.40];
\draw[line width=1.01pt] (88.52,18.17) arc[start angle=-102.12,end angle=-100.27,radius=90.40];
\draw[line width=1.01pt] (93.89,17.18) arc[start angle=-98.66,end angle=-96.13,radius=90.40];
\draw[line width=1.01pt] (100.05,16.46) arc[start angle=-94.73,end angle=-92.62,radius=90.40];
\draw[line width=1.01pt] (105.34,16.18) arc[start angle=-91.37,end angle=-89.95,radius=90.40];
\draw[line width=1.01pt] (109.79,16.18) arc[start angle=-88.55,end angle=-86.90,radius=90.40];
\draw[line width=1.01pt] (113.40,16.34) arc[start angle=-86.26,end angle=-84.77,radius=90.40];
\draw[line width=1.01pt] (117.34,16.69) arc[start angle=-83.75,end angle=-81.69,radius=90.40];
\draw[line width=1.01pt] (122.37,17.38) arc[start angle=-80.53,end angle=-78.67,radius=90.40];
\draw[line width=1.01pt] (126.84,18.24) arc[start angle=-77.65,end angle=-75.89,radius=90.40];
\draw[line width=1.01pt] (132.48,19.67) arc[start angle=-73.96,end angle=-72.18,radius=90.40];
\draw[line width=1.01pt] (137.01,21.10) arc[start angle=-70.95,end angle=-69.12,radius=90.40];
\draw[line width=1.01pt] (141.93,22.97) arc[start angle=-67.61,end angle=-65.82,radius=90.40];
\draw[line width=1.01pt] (146.79,25.13) arc[start angle=-64.24,end angle=-61.80,radius=90.40];
\draw[line width=1.01pt] (152.29,28.03) arc[start angle=-60.30,end angle=-58.09,radius=90.40];
\draw[line width=1.01pt] (156.96,30.88) arc[start angle=-56.83,end angle=-55.05,radius=90.40];
\draw[line width=1.01pt] (161.32,33.92) arc[start angle=-53.46,end angle=-51.35,radius=90.40];
\draw[line width=1.01pt] (165.54,37.24) arc[start angle=-50.06,end angle=-48.11,radius=90.40];
\draw[line width=1.01pt] (169.05,40.34) arc[start angle=-47.09,end angle=-44.72,radius=90.40];
\draw[line width=1.01pt] (172.09,43.30) arc[start angle=-44.40,end angle=-41.80,radius=90.40];
\draw[line width=1.01pt] (181.19,54.18) arc[start angle=-35.40,end angle=-33.30,radius=90.40];
\draw[line width=1.01pt] (184.60,59.36) arc[start angle=-31.47,end angle=-29.60,radius=90.40];
\draw[line width=1.01pt] (187.95,65.31) arc[start angle=-27.14,end angle=-25.05,radius=90.40];
\draw[line width=1.01pt] (190.60,70.97) arc[start angle=-23.18,end angle=-21.44,radius=90.40];
\draw[line width=1.01pt] (192.87,76.82) arc[start angle=-19.20,end angle=-17.28,radius=90.40];
\draw[line width=1.01pt] (194.74,82.86) arc[start angle=-15.19,end angle=-11.16,radius=90.40];
\draw[line width=1.01pt] (196.73,92.07) arc[start angle=-9.22,end angle=-6.66,radius=90.40];
\draw[line width=1.01pt] (197.54,98.51) arc[start angle=-5.10,end angle=-2.92,radius=90.40];
\draw[line width=1.01pt] (197.87,104.28) arc[start angle=-1.44,end angle=0.42,radius=90.40];
\draw[line width=1.01pt] (197.82,110.26) arc[start angle=2.35,end angle=4.82,radius=90.40];
\draw[line width=1.01pt] (197.30,116.94) arc[start angle=6.60,end angle=9.21,radius=90.40];
\draw[line width=1.01pt] (195.99,125.02) arc[start angle=11.79,end angle=13.72,radius=90.40];
\draw[line width=1.01pt] (194.70,130.40) arc[start angle=15.30,end angle=17.48,radius=90.40];
\draw[line width=1.01pt] (192.87,136.29) arc[start angle=19.21,end angle=20.85,radius=90.40];
\draw[line width=1.01pt] (190.61,142.12) arc[start angle=23.17,end angle=25.00,radius=90.40];
\draw[line width=1.01pt] (187.59,148.47) arc[start angle=27.63,end angle=30.27,radius=90.40];
\draw[line width=1.01pt] (183.88,154.91) arc[start angle=32.34,end angle=34.63,radius=90.40];
\draw[line width=1.01pt] (179.82,160.79) arc[start angle=36.87,end angle=39.57,radius=90.40];
\draw[line width=1.01pt] (159.74,180.33) arc[start angle=54.70,end angle=56.60,radius=90.40];
\draw[line width=1.01pt] (152.90,184.72) arc[start angle=59.85,end angle=61.84,radius=90.40];
\draw[line width=1.01pt] (147.02,187.86) arc[start angle=64.08,end angle=66.44,radius=90.40];
\draw[line width=1.01pt] (139.98,190.91) arc[start angle=68.94,end angle=70.89,radius=90.40];
\draw[line width=1.01pt] (132.48,193.43) arc[start angle=73.96,end angle=76.08,radius=90.40];
\draw[line width=1.01pt] (124.56,195.33) arc[start angle=79.12,end angle=81.15,radius=90.40];
\draw[line width=1.01pt] (116.48,196.50) arc[start angle=84.30,end angle=86.60,radius=90.40];
\draw[line width=1.01pt] (108.54,196.94) arc[start angle=89.34,end angle=90.76,radius=90.40];
\draw[line width=1.01pt] (101.32,196.74) arc[start angle=93.92,end angle=95.87,radius=90.40];
\draw[line width=1.01pt] (94.03,195.94) arc[start angle=98.57,end angle=99.96,radius=90.40];
\draw[line width=1.01pt] (87.03,194.60) arc[start angle=103.09,end angle=104.21,radius=90.40];
\draw[line width=1.01pt] (81.57,193.15) arc[start angle=106.67,end angle=108.79,radius=90.40];
\draw[line width=1.01pt] (75.32,191.03) arc[start angle=110.85,end angle=111.24,radius=90.40];
\draw[line width=1.01pt] (72.08,189.72) arc[start angle=113.07,end angle=115.23,radius=90.40];
\draw[line width=1.01pt] (66.73,187.23) arc[start angle=116.81,end angle=118.33,radius=90.40];
\draw[line width=1.01pt] (61.97,184.65) arc[start angle=120.24,end angle=122.21,radius=90.40];
\draw[line width=1.01pt] (56.17,180.96) arc[start angle=124.60,end angle=126.90,radius=90.40];
\draw[line width=1.01pt] (51.35,177.40) arc[start angle=128.40,end angle=130.20,radius=90.40];
\draw[line width=1.01pt] (45.50,172.34) arc[start angle=133.30,end angle=134.00,radius=90.40];
\draw[line width=1.01pt] (43.35,170.25) arc[start angle=135.20,end angle=137.50,radius=90.40];
\draw[line width=1.01pt] (39.47,166.08) arc[start angle=138.81,end angle=141.46,radius=90.40];
\draw[line width=1.01pt] (33.45,158.40) arc[start angle=145.00,end angle=149.30,radius=90.40];
\draw[line width=1.01pt] (29.42,152.10) arc[start angle=149.74,end angle=150.98,radius=90.40];
\draw[line width=1.01pt] (27.05,147.77) arc[start angle=152.87,end angle=154.69,radius=90.40];
\draw[line width=1.01pt] (25.18,143.91) arc[start angle=155.59,end angle=157.69,radius=90.40];
\draw[line width=1.01pt] (22.84,138.25) arc[start angle=159.47,end angle=161.49,radius=90.40];
\draw[line width=1.01pt] (21.39,134.06) arc[start angle=162.28,end angle=164.76,radius=90.40];
\draw[line width=1.01pt] (19.70,128.07) arc[start angle=166.23,end angle=168.60,radius=90.40];
\draw[line width=1.01pt] (18.26,121.00) arc[start angle=170.80,end angle=172.54,radius=90.40];
\draw[line width=1.01pt] (17.56,115.65) arc[start angle=174.22,end angle=176.50,radius=90.40];
\draw[line width=1.01pt] (17.13,108.77) arc[start angle=178.59,end angle=180.61,radius=90.40];
\node at (118.77,10.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.44pt}{8.33pt}{A}};
\node at (119.34,31.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.08pt}{7.40pt}{G}};
\node at (182.19,46.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.65pt}{8.59pt}{D}};
\node at (122.30,73.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.12pt}{9.07pt}{E′}};
\node at (121.43,93.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.96pt}{7.50pt}{M}};
\node at (111.93,111.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.24pt}{7.04pt}{E}};
\node at (72.96,117.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.69pt}{6.58pt}{S}};
\node at (57.67,128.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.39pt}{6.67pt}{H}};
\node at (33.88,138.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.11pt}{7.27pt}{P}};
\node at (38.37,147.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.09pt}{5.91pt}{Q}};
\node at (49.90,157.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.64pt}{6.79pt}{T}};
\node at (63.31,151.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.00pt}{7.36pt}{T₁}};
\node at (31.00,162.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.76pt}{7.38pt}{N}};
\node at (45.71,180.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.04pt}{7.02pt}{B}};
\node at (111.76,161.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.72pt}{7.02pt}{K}};
\node at (112.35,190.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.62pt}{7.76pt}{C}};
\node at (114.03,211.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.27pt}{7.62pt}{F}};
\node at (130.54,149.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.08pt}{5.96pt}{X}};
\node at (155.72,148.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.09pt}{6.31pt}{L}};
\node at (169.28,135.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.18pt}{6.44pt}{O}};
\node at (151.06,165.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.94pt}{6.41pt}{X₁}};
\node at (172.59,168.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.03pt}{5.97pt}{V}};
\node at (166.35,174.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.33pt}{7.09pt}{R}};
\node at (166.25,195.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.54pt}{5.43pt}{Z}};
\end{tikzpicture}}

Figuram restaurare conatus sum quam probabiliter \Name{al–Battānī} voluerat; quae, ad fidem codicis et Platonis, p. 64 impressa est vitio verti debet imperito scriptori archetypi, qui, ut iam alibi vidimus, ad figuram male descriptam textum postea accommodare studuit. Punctum A repraesentavit quasi esset in plano GBFD; falso quoque imaginatus est M, excentrici centrum, esse punctum circa quod motus uniformis centri epicycli fit, cum contra hic motus circa punctum E′ eveniat, quod igitur centrum est circuli a Ptolemaei asseclis \textit{aequantis} vocati\PrNote{1}{237}{Apud Arabes, ut \Name{al-Farghānī} cap. XIV, \Name{al-Ǵaghmīnī} 249-250, cet., \textit{al-falak al-mumaththil li ’l-masīr} « sphaera (vel circulus) exaequans motum », }. Punctum E′ ita est ut sit ME′$=$ME; cfr. \Name{Delambre}, \textit{Hist. de l’astr.} \textit{anc.}, t. II, p. 316.

Non improbabile censeo in vera Albatenii figura exstitisse, circa centrum E′ descriptum, circulum \textit{aequantem} (in quo epicycli centrum temporibus aequalibus aequalia angula percurrit); postea a lectore quodam in circulum concentricum Terrae et eclipticae conversum esse, unde omnia perturbata evasisse. Tunc perspicuum foret, cur talis circuli centrum in linea GF, et cur nodos in recta perpendiculari ad GF, scilicet in B et D locaverit.

\Nal{238}Demonstratio tota falsa est in hoc quod, contra hypothesim Ptolemaei, ponit M centrum motus uniformis epicycli H in excentrico; pro M erat E′ considerandum. Parvae aliae correctiones iam suis locis p. 64–65 indicatae sunt, quibus fortasse vera \Name{al–Battānī} demonstratio restituitur. — \textsc{Schiaparelli}.]
\ComPar{A31b}{b}{\Go{la-n65}{Pag. 65, l. 17–23}.}{}

[« \textit{Regressuum planetarum causa est.....} ». — Data die sit $\Delta l$ motus planetae in longitudine in ecliptica, $\Delta m$ motus medius diurnus, $\Delta\text{\Gr{ε}}$ variatio aequationis; \Name{al–Battānī} ait, quoniam $\Delta l = \Delta m + \Delta\text{\Gr{ε}}$, si $\Delta\text{\Gr{ε}}$ negativa et maior quam $\Delta m$ sit, $\Delta l$ quoque negativam esse et planetam retrogradum. Hoc sensus linearum 17–19. — Quae postea leguntur; « si locus verus planetae » usque ad l. 24, sunt obscurissima repetitio eiusdem rei; sed quo modo locus sanandus nescio. Sit $l$ longitudo vera hodie, $l + \Delta l$ cras, $m$ motus medius hodie, $m + \Delta m$ cras, $\text{\Gr{ε}}$ aequatio hodierna, $\text{\Gr{ε}} + \Delta\text{\Gr{ε}}$ crastina; procul dubio erit
\begin{LBlock}{26.4mm}{34.6mm}
\DL{\mbox{}\rlap{\hspace*{28.40mm}\smash{\rlap{$l = m + \text{\Gr{ε}}$,}}}\rlap{\hspace*{60.40mm}\smash{\rlap{$\Delta l = \Delta m + \Delta\text{\Gr{ε}}$,}}}\rlap{\hspace*{101.68mm}\smash{\rlap{$l + \Delta l = m + \Delta m + \text{\Gr{ε}} + \Delta\text{\Gr{ε}}$.}}}}
\end{LBlock}

Qualis harum aequalitatum in textu indicetur non intelligo. — \textsc{Schiaparelli}.]
\ComPar{A31c}{c}{\Go{la-n65}{Pag. 65, l. 23–34}.}{}

Iure \Name{Delambre} p. 40 scribit: « Les rétrogradations arrivent lorsque le mouvement sur l’épicycle est égal ou contraire au mouvement du centre de l’épicycle; ce qui a lieu, dit–il [i. e. \Name{al–Battānī}], quand la planète est dans le rayon visuel tangent à l’épicycle, ce qui n’est pas exact, car alors le mouvement dans l’épicycle est nul, et il reste le mouvement du centre sans aucune compensation\PrNote{1}{238}{I. e. eo loco planeta motum epicycli in excentrico participat. }; c’est une inadvertance ». — Idem \Name{Delambre} p. 99, ubi de IX cap. \Name{Ibn Yūnus} loquitur, haec habet: « Il énonce, comme Albatégni, que la rétrogradation commence lorsque la planète se meut suivant la tangente à l’orbite. Si ce n’est pas une erreur positive, c’est au moins une expression bien impropre. Ptolémée s’était exprimé avec beaucoup plus de justesse ».

Patet ex hoc \Name{al–Battānī} et \Name{Ibn Yūnus} adproximate tantum loca regressuum planetarum indicare voluisse. — Sed alius quoque error apud nostrum invenitur, cum ponit puncta contactus tangentium (X et T) esse eadem loca in quibus epicyclus excentricum secat; ex ipsa codicis et Platonis figura (pag. 64) id impossibile apparet.

Procul dubio multa huius capitis quae ad explicandam theoriam planetarum inserviunt ab \Name{al–Battānī} non proveniunt. Auctor hoc caput praesertim scripsit ut declararet qua ratione tabulas planetarum Ptolemaicas correxisset (p. 65–66); elementa cosmographica lectoribus suis iam nota censebat (ut in reliquis libri partibus), qua re summatim tantum fortasse sphaeras vel circulos planetarum memoraverat, auxilio figurae. Brevem theoriae expositionem, ut puto, solitus indoctus lector pro parvis suis viribus conatus est uberiorem reddere, et hoc modo textum Albatenianum deturpavit.
\ComPar{A31d}{d}{\Go{la-n66}{Pag. 66, l. 1–8, 12–15}.}{\Nal{239}}

I. — \textit{Motus longitudinis planetarum superiorum} dicit (l. 1–2) se maiores quam quos Ptolemaeus statuerat invenisse. Re vera e tabulis ita motus medii in intervallo 20 annorum Iulianorum\PrNote{1}{239}{Hoc intervallum deligo quoniam pro eo tantum tabulae Albatenianae, t. II, p. 103, tertias praebent. In numeris Ptolemaei quartas, quintas et sextas omitto.}, vel 20 Aegyptiorum (sine intercalatione) $+$ 5 dierum, colliguntur:
\begin{LBlock}{15.8mm}{14.9mm}
\DL{\mbox{}\rlap{\hspace*{69.56mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Saturnus}}}}}\rlap{\hspace*{111.97mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Iupiter}}}}}\rlap{\hspace*{154.25mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Mars}}}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{52.29mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{33.87mm}}$}}}\rlap{\hspace*{94.88mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{33.74mm}}$}}}\rlap{\hspace*{137.38mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{33.74mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.18mm}
\DL{\mbox{}\rlap{\hspace*{17.80mm}\smash{\rlap{\Name{al–Battānī}}}}\rlap{\hspace*{59.02mm}\smash{\llap{244}\rlap{°}}}\rlap{\hspace*{66.54mm}\smash{\llap{42}\rlap{′}}}\rlap{\hspace*{73.32mm}\smash{\llap{44}\rlap{″}}}\rlap{\hspace*{81.91mm}\smash{\llap{20}\rlap{‴}}}\rlap{\hspace*{101.88mm}\smash{\llap{247}\rlap{°}}}\rlap{\hspace*{109.49mm}\smash{\llap{17}\rlap{′}}}\rlap{\hspace*{116.58mm}\smash{\llap{34}\rlap{″}}}\rlap{\hspace*{124.85mm}\smash{\llap{26}\rlap{‴}}}\rlap{\hspace*{144.82mm}\smash{\llap{228}\rlap{°}}}\rlap{\hspace*{152.44mm}\smash{\llap{22}\rlap{′}}}\rlap{\hspace*{159.43mm}\smash{\llap{10}\rlap{″}}}\rlap{\hspace*{167.49mm}\smash{\llap{49}\rlap{‴}}}}
\DL{\mbox{}\rlap{\hspace*{17.89mm}\smash{\rlap{\Name{Ptolemaeus}}}}\rlap{\hspace*{59.02mm}\smash{\llap{244}}}\rlap{\hspace*{66.54mm}\smash{\llap{38}}}\rlap{\hspace*{73.32mm}\smash{\llap{1}}}\rlap{\hspace*{81.91mm}\smash{\llap{38}}}\rlap{\hspace*{101.88mm}\smash{\llap{247}}}\rlap{\hspace*{109.49mm}\smash{\llap{12}}}\rlap{\hspace*{116.58mm}\smash{\llap{33}}}\rlap{\hspace*{124.85mm}\smash{\llap{49}}}\rlap{\hspace*{144.82mm}\smash{\llap{228}}}\rlap{\hspace*{152.44mm}\smash{\llap{15}}}\rlap{\hspace*{159.43mm}\smash{\llap{22}}}\rlap{\hspace*{167.49mm}\smash{\llap{17}}}}
\par\vspace{0.67mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{52.38mm}\rule{33.82mm}{.4pt}}\rlap{\hspace*{94.88mm}\rule{33.74mm}{.4pt}}\rlap{\hspace*{137.30mm}\rule{33.78mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.05mm}
\DL{\mbox{}\rlap{\hspace*{38.25mm}\smash{\rlap{differ.}}}\rlap{\hspace*{59.02mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{66.54mm}\smash{\llap{4}\rlap{′}}}\rlap{\hspace*{73.32mm}\smash{\llap{42}\rlap{″}}}\rlap{\hspace*{81.91mm}\smash{\llap{42}\rlap{‴}}}\rlap{\hspace*{101.88mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{109.49mm}\smash{\llap{5}\rlap{′}}}\rlap{\hspace*{116.58mm}\smash{\llap{0}\rlap{″}}}\rlap{\hspace*{124.85mm}\smash{\llap{37}\rlap{‴}}}\rlap{\hspace*{144.82mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{152.44mm}\smash{\llap{6}\rlap{′}}}\rlap{\hspace*{159.43mm}\smash{\llap{48}\rlap{″}}}\rlap{\hspace*{167.49mm}\smash{\llap{32}\rlap{‴}}}}
\end{LBlock}

Itaque in 740 circiter annis Iulianis intercedentibus inter epocham tabularum Ptolemaei (137 Chr.) et epocham tabularum al–Battānī (880 Chr.) differentiae fuerunt {♄} 2° 54′ 19″ 54‴, {♃} 3° 5′ 22″ 49‴, {♂} 4° 11′ 55″ 45‴.
\begin{LBlock}{0.0mm}{33.6mm}
\DL{\mbox{}\rlap{\hspace*{1.33mm}\smash{\rlap{\textit{Tabula Probata}}}}\rlap{\hspace*{39.94mm}\smash{\rlap{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{53.13mm}\smash{\raisebox{-.55\baselineskip}{\llap{244}\rlap{°}}}}\rlap{\hspace*{60.88mm}\smash{\raisebox{-.55\baselineskip}{\llap{43}\rlap{′}}}}\rlap{\hspace*{67.96mm}\smash{\raisebox{-.55\baselineskip}{\llap{14}\rlap{″}}}}\rlap{\hspace*{86.42mm}\smash{\raisebox{-.55\baselineskip}{\llap{247}\rlap{°}}}}\rlap{\hspace*{94.26mm}\smash{\raisebox{-.55\baselineskip}{\llap{17}\rlap{′}}}}\rlap{\hspace*{101.03mm}\smash{\raisebox{-.55\baselineskip}{\llap{46}\rlap{″}}}}\rlap{\hspace*{109.27mm}\smash{\raisebox{-.55\baselineskip}{\llap{20}\rlap{‴}}}}\rlap{\hspace*{129.64mm}\smash{\raisebox{-.55\baselineskip}{\llap{228}\rlap{°}}}}\rlap{\hspace*{137.16mm}\smash{\raisebox{-.55\baselineskip}{\llap{23}\rlap{′}}}}\rlap{\hspace*{144.07mm}\smash{\raisebox{-.55\baselineskip}{\llap{2}\rlap{″}}}}\rlap{\hspace*{152.44mm}\smash{\raisebox{-.55\baselineskip}{\llap{20}\rlap{‴}}}}}
\DL{\mbox{}\rlap{\hspace*{1.06mm}\smash{\rlap{\Name{Ḥabash}\PrMark{2}}}}}
\DL{\mbox{}\rlap{\hspace*{0.93mm}\smash{\rlap{Astron. hodierni}}}\rlap{\hspace*{53.13mm}\smash{\llap{244}}}\rlap{\hspace*{60.88mm}\smash{\llap{42}}}\rlap{\hspace*{67.96mm}\smash{\llap{5}}}\rlap{\hspace*{86.42mm}\smash{\llap{247}}}\rlap{\hspace*{94.26mm}\smash{\llap{15}}}\rlap{\hspace*{101.03mm}\smash{\llap{31}}}\rlap{\hspace*{129.64mm}\smash{\llap{228}}}\rlap{\hspace*{137.16mm}\smash{\llap{20}}}\rlap{\hspace*{144.07mm}\smash{\llap{14}}}}
\end{LBlock}\PrText{2}{239}{Fol. 41,r.-49,v. — Elementa \textit{Tabulae Probatae}, i. e. motus medii in anno Aegyptio vel Persico 365 dierum, sunt apud \Name{Ibn Yūnus}, cap. VI (\Name{Caussin} p. 234 seqq.). }

Patet numeros meliores Ptolemaicis \Name{al-Battānī} invenisse, et procul fere dubio observationibus quoque astronomorum khalīfae al–Ma’mūn usum esse.

II. — \textit{Apogea planetarum} narrat se invenisse iisdem fere locis in quibus (praecessione aequinoctiorum in intervallo temporis addita) iuxta tabulas Ptolemaei esse debebant, excepta tamen longitudine apogei Iovis 8° fere minore quam longitudine Ptolemaica.

Apogeorum longitudines pro anno 1191 Dhū ’l–qarnayn (inc. 1 Sept. 879 Chr.) indicantur in fine XLV capitis (p. 114) et in titulis tabularum aequationum planetae; a \Name{Ptolemaeo}, \textit{Almag.} IX, 3 (ed. Halma t. II, p. 128 seqq.), pro anno 137. Sed ante quam eas inter se comparemus, necesse est ut inquiramus an numeri codicis recte scripti sint.

\Name{Al–Bīrūnī}, in libello inedito de elementis astronomiae, f. 28,r. et v., scribit: « Apogeorum loca hoc nostro tempore, anno scilicet 420 hegirae [inc. 19 Ian. 1029], iuxta quae Muḥammad ibn Ǵābir \Name{al–Battānī} invenit debent esse: apogeum {⊙} 24° 32′ Gemin., {♄} 6° 48′ Sagitt., {♃} 16° 43′ Virg., {♂} 8° 30′ Leonis, {♀} 24° 39′ Gemin., {☿} 23° 43′ Librae ». In intervallo 149 annorum solarium praecessio iuxta al–Battanī et al–Bīrūnī fuit 2° 15′; haec igitur differentia in omnibus planetis reperiri debet. Tabella comparationis praebet:
\begin{LBlock}{17.7mm}{18.5mm}
\DL{\mbox{}\rlap{\hspace*{19.70mm}\smash{\rlap{\Name{al–Bīrūnī}:}}}\rlap{\hspace*{48.13mm}\smash{\rlap{{♄}}}}\rlap{\hspace*{73.19mm}\smash{\rlap{{♃}}}}\rlap{\hspace*{99.31mm}\smash{\rlap{{♂}}}}\rlap{\hspace*{124.90mm}\smash{\rlap{{♀}}}}\rlap{\hspace*{147.57mm}\smash{\rlap{{☿}}}}\rlap{\hspace*{59.86mm}\smash{\llap{246}\rlap{°}}}\rlap{\hspace*{67.34mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{86.29mm}\smash{\llap{166}\rlap{°}}}\rlap{\hspace*{93.77mm}\smash{\llap{43}\rlap{′}}}\rlap{\hspace*{111.39mm}\smash{\llap{128}\rlap{°}}}\rlap{\hspace*{118.88mm}\smash{\llap{30}\rlap{′}}}\rlap{\hspace*{134.24mm}\smash{\llap{84}\rlap{°}}}\rlap{\hspace*{141.55mm}\smash{\llap{39}\rlap{′}}}\rlap{\hspace*{158.95mm}\smash{\llap{203}\rlap{°}}}\rlap{\hspace*{166.78mm}\smash{\llap{43}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{20.01mm}\smash{\rlap{\Name{al-Battānī}}}}\rlap{\hspace*{59.86mm}\smash{\llap{244}}}\rlap{\hspace*{67.34mm}\smash{\llap{28}}}\rlap{\hspace*{86.29mm}\smash{\llap{164}}}\rlap{\hspace*{93.77mm}\smash{\llap{28}}}\rlap{\hspace*{111.39mm}\smash{\llap{126}}}\rlap{\hspace*{118.88mm}\smash{\llap{18}}}\rlap{\hspace*{134.24mm}\smash{\llap{82}}}\rlap{\hspace*{141.55mm}\smash{\llap{14}}}\rlap{\hspace*{158.95mm}\smash{\llap{201}}}\rlap{\hspace*{166.78mm}\smash{\llap{28}}}}
\par\vspace{0.49mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{52.73mm}\rule{15.32mm}{.4pt}}\rlap{\hspace*{79.16mm}\rule{15.19mm}{.4pt}}\rlap{\hspace*{104.05mm}\rule{15.36mm}{.4pt}}\rlap{\hspace*{127.42mm}\rule{13.77mm}{.4pt}}\rlap{\hspace*{152.26mm}\rule{15.28mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.03mm}
\DL{\mbox{}\rlap{\hspace*{36.75mm}\smash{\rlap{differ.}}}\rlap{\hspace*{59.86mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{67.34mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{86.29mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{93.77mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{111.39mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{118.88mm}\smash{\llap{12}\rlap{′}}}\rlap{\hspace*{134.24mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{141.55mm}\smash{\llap{25}\rlap{′}}}\rlap{\hspace*{158.95mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{166.78mm}\smash{\llap{15}\rlap{′}}}}
\end{LBlock}

Si apud al–Bīrūnī minuta Saturni \AR{مج} 43′ pro \AR{مح} 48′, et Veneris \AR{كط} 29′ pro \AR{نط} 39′ corrigantur, differentia 2° 15′ ubique apparet, \textit{Marte} tantum excepto ubi emendatio difficilis. Numeri ergo Albateniani, praeter quam in Marte, recti videntur.

\Nal{240}In \textit{Libro de las láminas de las VII planetas,} cuius prima pars (16 complectens capita) est versio Hispanica operis Arabici ab \Name{Abulcacim Abnaçahm} i e. Abū ’l–qāsim Aṣbagh \Name{Ibn as–Samḥ}\PrNote{1}{240}{Granatae in urbe obiit die 18 raǵab 426 heg. (29 Maii 1035 Chr.); cfr. \Name{Suter}, p. 85, nr. 194. Annum mortis male quidam 476 fuisse dicunt.} confecti, parte I, cap. XIII\PrNote{2}{240}{\textit{Libros del saber de astronomia del Rey} D. \Name{Alfonso X de Castilla}, \textit{copilados, anotados y comentados por} D. \Name{Manuel Rico y Sinobas}, Madrid 1863–67, t. III, p. 262.}, praecessione [Albateniana] unius gradus in 68 annis lunaribus sumpta, apogea planetarum pro anno 416 heg. (inc. 3 Mart. 1025) praebet, quae manifeste ab Albatenianis proveniunt. Numeri ita sunt: {♄} 246° 40′, {♃} 166° 40′, {♂} 129° 10′, {⊙} 84° 27′, {♀} $=$ {⊙} (« tal cuemo ell auxe del sol »), {☿} 203° 40′. Intervallum inter al–Battānī et Ibn as–Samḥ est 145 annorum Iulianorum; praecessio igitur 2° 12′. Haec quantitas de longitudinibus illis dematur; proveniunt apogea pro epocha tabularum Albatenianarum:
\begin{LBlock}{16.0mm}{13.1mm}
\DL{\mbox{}\rlap{\hspace*{18.02mm}\smash{\rlap{{♄} 244° 28′}}}\rlap{\hspace*{48.09mm}\smash{\rlap{{♃} 164° 28′}}}\rlap{\hspace*{78.87mm}\smash{\rlap{{♂} 126° 58′}}}\rlap{\hspace*{109.52mm}\smash{\rlap{{⊙} et {♀} 82° 15′}}}\rlap{\hspace*{150.08mm}\smash{\rlap{{☿} 201° 28′,}}}}
\end{LBlock}

\noindent quae cum numeris al–Battānī omnino congruunt, excepto apogeo Martis ubi minuta codicis Escurialensis \AR{يح} 18′ in \AR{نح} 58′ mutanda videntur\PrNote{3}{240}{Eadem correctio necessaria patet ex iis quae infra dicam et ex \Name{al-Kharaqī}, lib. I, cap. XV, faṣl V (cod. Laurent., f. 45,v.), qui apogea dat pro initio anni 1444 Dhū ’l-qarn. i. e. pro 1 Oct. 1132 Chr., manifeste longitudines Albatenianas ad tempus suum reducens.}.

In secunda parte eiusdem libri \textit{de las láminas de las VII planetas,} quae est versio opusculi astronomi Arabici \Name{Abuizac el Zarquiel} i. e. Abū Isḥāq \Name{az–Zarqālī}, cap. II (\textit{Libros} \textit{del saber de astronomia,} t. III, p. 272–273), auctor dicit apogea el \Name{Bateni} (i. e. Albatenii) se ad annum hegirae 473 (vel 468?) reduxisse; sed numeri Romani tantis mendis scatent ut nullo modo restitui possint.

Auxilium quoque nobis \Name{al-Ǵaghmīnī} p. 253 praebet, qui praecessionem Albatenianam sumit. Eius apogea haec sunt:
\begin{LBlock}{1.8mm}{0.7mm}
\DL{\mbox{}\rlap{\hspace*{3.81mm}\smash{\rlap{{⊙} 87° 10′ 33″}}}\rlap{\hspace*{41.85mm}\smash{\rlap{{♄} 249° 23′ 33″}}}\rlap{\hspace*{80.24mm}\smash{\rlap{{♃} 169° 23′ 33″}}}\rlap{\hspace*{119.44mm}\smash{\rlap{{♂} 131° 53′ 46″}}}\rlap{\hspace*{158.41mm}\smash{\rlap{{♀} 87° 10′ 33″}}}}
\par\vspace{-0.09mm}
\DL{\mbox{}\rlap{\hspace*{76.08mm}\smash{\rlap{{☿} 206° 23′ 33″\PrMark{4}.}}}}
\end{LBlock}\PrText{4}{240}{\Name{Rudloff} et \Name{Hochheim} hoc loco perperam \AR{لح} 38″ pro \AR{لج} 33″.}

Omnia exacte ab Albatenianis differunt quantitate 4° 55′ 33″, \textit{Marte} excepto ubi differentia 5° 35′ 46″. At si minuta Albateniana \AR{يح} 18′ in \AR{نح} 58′ corrigantur ut \Name{Ibn as–Samḥ}, \Name{al–Kharaqī}, et \Name{Ptolemaeus} quoque postulant, differentia rursus fit 4° 55′ 46″, secundis tantum discrepantibus. — Differentia praecessionalis 4° 55′ 33″ respondet intervallo 325 annorum Iulianorum et 30 dierum; apogea al–Battānī sunt pro anno 1191 Dhū ’l–qarnayn, iuxta Albatenianum usum die 1 \textit{Sept.} 879 Chr. incipiente; ergo \Name{al–Ǵaghmīnī} ea ad annum 1516 reduxit, iuxta communem usum die 1 \textit{Octobris} 1204 Chr. incipientis\PrNote{5}{240}{\Name{Rudloff} et \Name{Hochheim} perperam verterunt apogea illa esse « pro primo anno Alexandri [Dhū ’l-qarnayn] »! — Codex qui in Bibliotheca Nationali Neapolis asservatur, pulcra scriptura exaratus sed erroribus in numeris refertus, habet \AR{لاول سنة عشر لذي القرنين} « ad initium anni 1307 Dhū ’l-qarnayn ». Sed \AR{عشر} manifestus est calami lapsus pro \AR{غثيو} 1516. }.

De apogeo \textit{Veneris}, quod \Name{al–Battānī} aequale apogeo Solis ponit, et cuius minuta incerta sunt inter 14′ et 15′, cfr. adn. \textbf{\textit{c}} ad XXVIII cap. (pag. 214).

Correctis in 58′ minuta \textit{Martis}, comparatio al–Battānī cum Ptolemaeo haec est:
\LMark{\Nal{241}}
\begin{LBlock}{15.3mm}{11.2mm}
\DL{\mbox{}\rlap{\hspace*{63.12mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Saturnus}}}}}\rlap{\hspace*{88.59mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Iupiter}}}}}\rlap{\hspace*{113.68mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Mars}}}}}\rlap{\hspace*{137.05mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Venus}}}}}\rlap{\hspace*{161.32mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Mercurius}}}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{55.46mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.59mm}}$}}}\rlap{\hspace*{80.44mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.50mm}}$}}}\rlap{\hspace*{105.33mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.46mm}}$}}}\rlap{\hspace*{130.32mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{14.04mm}}$}}}\rlap{\hspace*{153.71mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.41mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.20mm}
\DL{\mbox{}\rlap{\hspace*{17.32mm}\smash{\rlap{\Name{al–Battānī}}}}\rlap{\hspace*{62.46mm}\smash{\llap{244}\rlap{°}}}\rlap{\hspace*{70.08mm}\smash{\llap{28}\rlap{′}}}\rlap{\hspace*{87.71mm}\smash{\llap{164}\rlap{°}}}\rlap{\hspace*{95.28mm}\smash{\llap{28}\rlap{′}}}\rlap{\hspace*{112.86mm}\smash{\llap{126}\rlap{°}}}\rlap{\hspace*{120.35mm}\smash{\llap{58}\rlap{′}}}\rlap{\hspace*{135.68mm}\smash{\llap{82}\rlap{°}}}\rlap{\hspace*{143.12mm}\smash{\llap{14}\rlap{′}}}\rlap{\hspace*{160.31mm}\smash{\llap{201}\rlap{°}}}\rlap{\hspace*{168.46mm}\smash{\llap{28}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{17.36mm}\smash{\rlap{\Name{Ptolemaeus}}}}\rlap{\hspace*{62.46mm}\smash{\llap{224}}}\rlap{\hspace*{70.08mm}\smash{\llap{10}}}\rlap{\hspace*{87.71mm}\smash{\llap{152}}}\rlap{\hspace*{95.28mm}\smash{\llap{9}}}\rlap{\hspace*{112.86mm}\smash{\llap{106}}}\rlap{\hspace*{120.35mm}\smash{\llap{40}}}\rlap{\hspace*{135.68mm}\smash{\llap{46}}}\rlap{\hspace*{143.12mm}\smash{\llap{10}}}\rlap{\hspace*{160.31mm}\smash{\llap{181}}}\rlap{\hspace*{168.46mm}\smash{\llap{10}}}}
\par\vspace{0.63mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{55.68mm}\rule{15.59mm}{.4pt}}\rlap{\hspace*{80.79mm}\rule{15.33mm}{.4pt}}\rlap{\hspace*{105.64mm}\rule{15.55mm}{.4pt}}\rlap{\hspace*{130.54mm}\rule{14.13mm}{.4pt}}\rlap{\hspace*{154.02mm}\rule{15.45mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.07mm}
\DL{\mbox{}\rlap{\hspace*{39.87mm}\smash{\rlap{differ.}}}\rlap{\hspace*{62.46mm}\smash{\llap{20}\rlap{°}}}\rlap{\hspace*{70.08mm}\smash{\llap{18}\rlap{′}}}\rlap{\hspace*{87.71mm}\smash{\llap{12}\rlap{°}}}\rlap{\hspace*{95.28mm}\smash{\llap{19}\rlap{′}}}\rlap{\hspace*{112.86mm}\smash{\llap{20}\rlap{°}}}\rlap{\hspace*{120.35mm}\smash{\llap{18}\rlap{′}}}\rlap{\hspace*{135.68mm}\smash{\llap{36}\rlap{°}}}\rlap{\hspace*{143.12mm}\smash{\llap{4}\rlap{′}}}\rlap{\hspace*{160.31mm}\smash{\llap{20}\rlap{°}}}\rlap{\hspace*{168.46mm}\smash{\llap{18}\rlap{′}}}}
\end{LBlock}

\noindent Ergo re vera discrepantia 8° graduum in Iove reperitur, quam al–Battānī indicaverat; magna differentia in Venere ex hoc provenit quod al–Battānī, contra Ptolemaei opinionem, eius apogeum cum apogeo Solis in longitudine congruere statuit.

Differentia tamen 20° 18′ (ob praecessionem) respondet intervallo 1340 annorum Iulianorum, non 742 aut 743 qui sunt inter epocham Ptolemaei et epocham al–Battānī. In catalogo stellarum fixarum (et cfr. quoque LI cap., p. 124) longitudines Ptolemaicas 11° 10′ auxerat; cur in apogeis planetarum augmento 20° 18′ usus sit nescio. Manifeste suis observationibus nisus; sed mirum de his 20° 18′ $-$ 11° 10′ $=$ 9° 8′ praecessioni additis eum locutum non esse. Animadvertendum est etiam auctores \textit{Tabulae Probatae}, qui apogea anno 199 Iezdegerdis (inc. 28 Apr. 830), 215 hegirae (inc. 27 Febr. 830 Chr.) determinaverunt, longitudines Ptolemaicis multo maiores invenisse quam quae e praecessione sola oriri debuissent. Sunt enim\PrNote{1}{241}{Numeri \textit{Tabulae Probatae} sunt apud \Name{Ibn} \Name{Yūnus} cap. VI (\Name{Caussin} p. 234-236, \Name{Delambre} p. 93); sed non sine mendis. Auxilio operis \Name{Ḥabash} (qui apogea illa servat) f. 28,r. (collato cum 17,v.) correxi in Saturno 8\textsuperscript{\textit{s}} 2° 50′ \AR{ح ب ن} pro 8\textsuperscript{\textit{s}} 4° 30′ \AR{ح د ل} Ibn Yūnus, et in Marte 4\textsuperscript{\textit{s}} 4° 33′ \AR{د د لج} pro 3\textsuperscript{\textit{s}} 3° 33′ \AR{ج ج لج}.}:
\begin{LBlock}{13.4mm}{7.4mm}
\DL{\mbox{}\rlap{\hspace*{66.31mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Saturnus}}}}}\rlap{\hspace*{90.63mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Iupiter}}}}}\rlap{\hspace*{115.63mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Mars}}}}}\rlap{\hspace*{139.97mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Venus}}}}}\rlap{\hspace*{165.09mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Mercurius}}}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{58.82mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.29mm}}$}}}\rlap{\hspace*{83.67mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.37mm}}$}}}\rlap{\hspace*{108.75mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.23mm}}$}}}\rlap{\hspace*{133.51mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{14.13mm}}$}}}\rlap{\hspace*{157.12mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.32mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.24mm}
\DL{\mbox{}\rlap{\hspace*{15.81mm}\smash{\rlap{\textit{Tabula Probata}}}}\rlap{\hspace*{65.73mm}\smash{\llap{242}\rlap{°}}}\rlap{\hspace*{73.18mm}\smash{\llap{50}\rlap{′}}}\rlap{\hspace*{90.89mm}\smash{\llap{172}\rlap{°}}}\rlap{\hspace*{98.07mm}\smash{\llap{32}\rlap{′}}}\rlap{\hspace*{115.92mm}\smash{\llap{124}\rlap{°}}}\rlap{\hspace*{123.27mm}\smash{\llap{33}\rlap{′}}}\rlap{\hspace*{138.69mm}\smash{\llap{82}\rlap{°}}}\rlap{\hspace*{146.13mm}\smash{\llap{39}\rlap{′}}}\rlap{\hspace*{163.67mm}\smash{\llap{201}\rlap{°}}}\rlap{\hspace*{171.25mm}\smash{\llap{0}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{15.41mm}\smash{\rlap{\Name{Ptolemaeus}}}}\rlap{\hspace*{65.73mm}\smash{\llap{224}}}\rlap{\hspace*{73.18mm}\smash{\llap{10}}}\rlap{\hspace*{90.89mm}\smash{\llap{152}}}\rlap{\hspace*{98.07mm}\smash{\llap{9}}}\rlap{\hspace*{115.92mm}\smash{\llap{106}\rlap{°}}}\rlap{\hspace*{123.27mm}\smash{\llap{40}}}\rlap{\hspace*{138.69mm}\smash{\llap{46}}}\rlap{\hspace*{146.13mm}\smash{\llap{10}}}\rlap{\hspace*{163.67mm}\smash{\llap{181}}}\rlap{\hspace*{171.25mm}\smash{\llap{10}}}}
\par\vspace{0.73mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{58.87mm}\rule{15.46mm}{.4pt}}\rlap{\hspace*{83.85mm}\rule{15.50mm}{.4pt}}\rlap{\hspace*{108.75mm}\rule{15.45mm}{.4pt}}\rlap{\hspace*{133.60mm}\rule{14.04mm}{.4pt}}\rlap{\hspace*{156.98mm}\rule{15.55mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{-0.07mm}
\DL{\mbox{}\rlap{\hspace*{42.61mm}\smash{\rlap{differ.}}}\rlap{\hspace*{65.73mm}\smash{\llap{18}\rlap{°}}}\rlap{\hspace*{73.18mm}\smash{\llap{40}\rlap{′}}}\rlap{\hspace*{90.89mm}\smash{\llap{20}\rlap{°}}}\rlap{\hspace*{98.07mm}\smash{\llap{23}\rlap{′}}}\rlap{\hspace*{115.92mm}\smash{\llap{17}\rlap{°}}}\rlap{\hspace*{123.27mm}\smash{\llap{53}\rlap{′}}}\rlap{\hspace*{138.69mm}\smash{\llap{36}\rlap{°}}}\rlap{\hspace*{146.13mm}\smash{\llap{29}\rlap{′}}}\rlap{\hspace*{163.67mm}\smash{\llap{19}\rlap{°}}}\rlap{\hspace*{171.25mm}\smash{\llap{50}\rlap{′}}}}
\end{LBlock}

Longitudinem apogei Solis eandem esse quam Veneris \textit{Tabula Probata} iam statuebat. Similiter Arabes seriores fere omnes\PrNote{2}{241}{Item, apud nostrates, \textit{Tabulae Alphonsinae} et \Name{Purbachius}; cfr. J. B. \Name{Riccioli}, \textit{Almagestum Novum astronomiam veterem novamque complectens}, Bononiae 1651, t. I, p. 563.}.

[Comparatio longitudinum apogeorum planetarum superiorum quas \Name{Ptolemaeus} et \Name{al–Battānī} invenerant, cum longitudinibus iuxta elementa a \Name{Leverrier}\PrNote{3}{241}{[Eius elementa pro 1 Ianuario 1850 haec sunt: {♄} long. apog. 270° 7′, variatio annua $+$ 70″,403; {♃} ap. 191° 55′, var. $+$ 57″,910; {♂} ap. 153° 18′, var. $+$ 66″,242. — \textsc{Schiaparelli}.] } collecta supputatis, haec est:
\begin{LBlock}{4.6mm}{4.2mm}
\DL{\mbox{}\rlap{\hspace*{41.55mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont 140 Chr.}}}}\rlap{\hspace*{66.00mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Ptolemaeus}}}}\rlap{\hspace*{93.33mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont error}}}}\rlap{\hspace*{108.20mm}\smash{\rlap{\smash{\rule[-47.20pt]{.4pt}{53.3pt}}}}}\rlap{\hspace*{120.75mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont 880 Chr.}}}}\rlap{\hspace*{146.22mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont al–Battānī}}}}\rlap{\hspace*{173.28mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont error}}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{33.22mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.46mm}}$}}}\rlap{\hspace*{58.12mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.37mm}}$}}}\rlap{\hspace*{83.50mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{19.66mm}}$}}}\rlap{\hspace*{113.75mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.42mm}}$}}}\rlap{\hspace*{138.78mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{15.10mm}}$}}}\rlap{\hspace*{163.80mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{19.63mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.20mm}
\DL{\mbox{}\rlap{\hspace*{6.69mm}\smash{\rlap{Saturnus}}}\rlap{\hspace*{86.29mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{166.11mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{40.49mm}\smash{\llap{236}\rlap{°}}}\rlap{\hspace*{48.06mm}\smash{\llap{41}\rlap{′}}}\rlap{\hspace*{65.60mm}\smash{\llap{224}\rlap{°}}}\rlap{\hspace*{73.09mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{94.48mm}\smash{\llap{12}\rlap{°}}}\rlap{\hspace*{101.84mm}\smash{\llap{31}\rlap{′}}}\rlap{\hspace*{120.35mm}\smash{\llap{251}\rlap{°}}}\rlap{\hspace*{127.84mm}\smash{\llap{9}\rlap{′}}}\rlap{\hspace*{145.55mm}\smash{\llap{244}\rlap{°}}}\rlap{\hspace*{153.13mm}\smash{\llap{28}\rlap{′}}}\rlap{\hspace*{174.17mm}\smash{\llap{6}\rlap{°}}}\rlap{\hspace*{181.79mm}\smash{\llap{41}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{6.60mm}\smash{\rlap{Iupiter}}}\rlap{\hspace*{86.29mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{166.11mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{40.49mm}\smash{\llap{164}}}\rlap{\hspace*{48.06mm}\smash{\llap{25}}}\rlap{\hspace*{65.60mm}\smash{\llap{152}}}\rlap{\hspace*{73.09mm}\smash{\llap{9}}}\rlap{\hspace*{94.48mm}\smash{\llap{12}}}\rlap{\hspace*{101.84mm}\smash{\llap{16}}}\rlap{\hspace*{120.35mm}\smash{\llap{176}}}\rlap{\hspace*{127.84mm}\smash{\llap{19}}}\rlap{\hspace*{145.55mm}\smash{\llap{164}}}\rlap{\hspace*{153.13mm}\smash{\llap{28}}}\rlap{\hspace*{174.17mm}\smash{\llap{11}}}\rlap{\hspace*{181.79mm}\smash{\llap{51}}}}
\DL{\mbox{}\rlap{\hspace*{6.95mm}\smash{\rlap{Mars}}}\rlap{\hspace*{86.29mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{166.11mm}\smash{\makebox[0pt][c]{$-$}}}\rlap{\hspace*{40.49mm}\smash{\llap{121}}}\rlap{\hspace*{48.06mm}\smash{\llap{50}}}\rlap{\hspace*{65.60mm}\smash{\llap{106}}}\rlap{\hspace*{73.09mm}\smash{\llap{40}}}\rlap{\hspace*{94.48mm}\smash{\llap{15}}}\rlap{\hspace*{101.84mm}\smash{\llap{10}}}\rlap{\hspace*{120.35mm}\smash{\llap{135}}}\rlap{\hspace*{127.84mm}\smash{\llap{27}}}\rlap{\hspace*{145.55mm}\smash{\llap{126}}}\rlap{\hspace*{153.13mm}\smash{\llap{58}}}\rlap{\hspace*{174.17mm}\smash{\llap{8}}}\rlap{\hspace*{181.79mm}\smash{\llap{29}}}}
\end{LBlock}

De his differentiis iudicium reddere difficile est, nam excentricus hypothesis Ptolemaicae non respondet exacte ellipsi Keplerianae. Motus circularis et uniformis planetae in epicyclo motum ellipticum et inaequalem Terrae circa Solem proxime tantum, non praecise, repraesentat. Antiqui igitur et Arabes, ad observationes recte exprimendas, effectum excentricitatis et inaequalitatis motus Terrae transtulerunt in excentricum; unde consequitur excentricitates et apogea Ptolemaei et Arabum nonnisi esse compositiones excentricitatis et apogei planetae cum excentricitate et apogeo axis terrestris. Si quis iudicare vellet quantum perfectionis observationes\Nal{242} illae attigerint, pro quoque planeta longam analysim suscipere deberet. Certum est columnas quas \textit{errores} inscripsi partim re vera ex imperfecta theoria consequi, partim ex eo quod veterum data non possint directe cum hodiernis comparari.

\textit{Venerem} quod attinet, cuius apogeum apud al-Battānī et Arabes fere omnes ab apogeo Solis non differt, animadvertendum est minimam esse excentricitatem orbitae ellipticae quam Venus circa Solem ambit, qua re hanc orbitam considerari posse epicyclum exacte circularem; tunc deferentem ipsam fieri orbitam Solis, circa quem nos hodie scimus planetam volvi. Licet \Name{al–Battānī} et auctores \textit{Tabulae Probatae} hanc ultimam rem ignorarent, tamen intellexerunt bene posse motum Veneris repraesentari cum eius \textit{excentrico deferenti} tribuatur \textit{eadem excentricitas idemque apogeum} quae orbita Solis habet. Ergo non solum eadem apogei longitudo, sed eadem quoque excentricitas et aequatio centri, ut e tabulis Albatenianis patet. \Name{Ptolemaeus} contra eadem excentricitate et aequatione centri usus est (\textit{Almag.} III, 5 et XI, 11, ed. Halma t. I, p. 201, et II, 307), sed apogeum Veneris 20° fere ab apogeo Solis distare posuit\PrNote{1}{242}{Praeterea apogeum Solis immobile semper facit (cfr. adn. \textbf{\textit{c}} ad XXVIII cap., p. 216-18), apogeis vero planetarum motum praecessionis tribuit.}. — Quis rectius senserit iudicari nequit, nisi antea improbo labore bene statuatur quo modo excentricus Veneris compositionem orbitarum ellipticarum Terrae et Veneris repraesentet. — \textsc{Schiaparelli}.]

III. — \textit{Anomaliae Veneris et Mercurii,} quas dicit (l. 12–15) se invenisse Ptolemaicis maiores. — Inter epocham tabularum Almagesti (137 Chr.) et epocham al–Battānī (879–880 Chr.) 740 anni Iuliani circiter fuerunt. Hoc temporis intervallo anomaliae motus fuerunt iuxta
\begin{LBlock}{26.8mm}{27.2mm}
\DL{\mbox{}\rlap{\hspace*{28.79mm}\smash{\rlap{\Name{al–Battānī}}}}\rlap{\hspace*{69.10mm}\smash{\rlap{{♀}}}}\rlap{\hspace*{82.39mm}\smash{\llap{317}\rlap{°}}}\rlap{\hspace*{90.01mm}\smash{\llap{32}\rlap{′}}}\rlap{\hspace*{97.05mm}\smash{\llap{14}\rlap{″}}}\rlap{\hspace*{119.11mm}\smash{\rlap{{☿}}}}\rlap{\hspace*{132.93mm}\smash{\llap{175}\rlap{°}}}\rlap{\hspace*{140.59mm}\smash{\llap{5}\rlap{′}}}\rlap{\hspace*{147.68mm}\smash{\llap{43}\rlap{″}}}\rlap{\hspace*{156.05mm}\smash{\llap{20}\rlap{‴}}}}
\DL{\mbox{}\rlap{\hspace*{29.01mm}\smash{\rlap{\Name{Ptolemaeum}}}}\rlap{\hspace*{82.39mm}\smash{\llap{313}}}\rlap{\hspace*{90.01mm}\smash{\llap{3}}}\rlap{\hspace*{97.05mm}\smash{\llap{47}}}\rlap{\hspace*{105.02mm}\smash{\llap{16}\rlap{‴}}}\rlap{\hspace*{132.93mm}\smash{\llap{174}}}\rlap{\hspace*{140.59mm}\smash{\llap{9}}}\rlap{\hspace*{147.68mm}\smash{\llap{3}}}\rlap{\hspace*{156.05mm}\smash{\llap{0}}}}
\par\vspace{0.76mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{69.54mm}\rule{39.60mm}{.4pt}}\rlap{\hspace*{119.33mm}\rule{39.42mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\par\vspace{0.02mm}
\DL{\mbox{}\rlap{\hspace*{54.00mm}\smash{\rlap{differ.}}}\rlap{\hspace*{82.39mm}\smash{\llap{4}\rlap{°}}}\rlap{\hspace*{90.01mm}\smash{\llap{28}\rlap{′}}}\rlap{\hspace*{97.05mm}\smash{\llap{26}\rlap{″}}}\rlap{\hspace*{105.02mm}\smash{\llap{44}\rlap{‴}}}\rlap{\hspace*{132.93mm}\smash{\llap{0}\rlap{°}}}\rlap{\hspace*{140.59mm}\smash{\llap{56}\rlap{′}}}\rlap{\hspace*{147.68mm}\smash{\llap{40}\rlap{″}}}\rlap{\hspace*{156.05mm}\smash{\llap{20}\rlap{‴}}}}
\end{LBlock}

In Mercurio itaque 1° posui, pro 2° $\qfrac{1}{2}$ codicis et 11° $\qfrac{1}{2}$ Platonis.

Iam auctores \textit{Tabulae Probatae} (ap. \Name{Ibn Yūnus}, cap. VI, \Name{Caussin} 236) motum anomaliae Veneris paulo maiorem quam Ptolemaicum invenerant; in 365 diebus 225° 2′ 0″ 2‴ statuerant; \Name{Ptolemaeus} 225° 1′ 32″ 28‴ 34\textsuperscript{IV}; \Name{Ḥabash} (f. 53,r.) 225° 1′ 51″ 30‴ 53\textsuperscript{IV}.
\ComHead{Ad caput XXXII}{A32}{}{Ad caput XXXII.}
\ComPar{A32a}{a}{\Go{la-n67}{Pag. 67, l. 16–22}.}{}

\textit{\Name{Aera Alexandri Dhū ’l–qarnayn}}\PrNote{2}{242}{I. e. Bicornis. Nomen est in \textit{Qorāno} XVIII, 82 sqq.; ortum ex imaginibus in quibus Alexander Magnus, utpote filius Iovis Ammonis, duobus cornubus praeditus effingebatur. } est \textit{Seleucidarum aera}, cuius epocha communiter feria secunda (Lunae dies) 1 Octobris 312 ante Chr. n.; sed apud \Name{al–Battānī}, ut satis p. 67, adn. 1 monui, \textit{feria septima} (\textit{Sabbatum}) \textit{1 Septembris 312.} — Cfr. quoque \Name{Barhebraei} \textit{Astronomiam Syriacam}, p. 191 text.: « Graeci, tempore paganismi, annum a teshrī priore [Octobri] incipiebant; post christianitatem susceptam a mense ēlūl ($=$ Septembri) ».

\textit{\Name{Aera Alexandri Macedonis},} quam plerumque \Name{al–Battānī} \textit{aeram ab Alexandro mortuo} vocat, ea est ad quam conditae sunt \textit{Tabulae Manuales} (\Gr{κανόνες πρόχειροι}) \Name{Ptolemaei} et \Name{Theonis}, motus medios caelestes « a primo anno Philippi, filii Alexandri urbis [Alexandriae]\Nal{243} conditoris » supputantes\PrNote{1}{243}{\Gr{Ἀπὸ τοῦ πρώτου ἔτους Φιλίππου τοῦ μετ’ Ἀλέ}- \Gr{ξανδρον τὸν κτίστην}; \textit{Commentaires de} \Name{Théon d’Aléxandrie} \textit{sur les tables manuelles astronomiques de} \Name{Ptolémée}, publiés et traduits par \Name{Halma}, Paris 1822, t. I, p. 2 (Ptol.) et 27 (Theon.)}. Est \textit{aera Philippi Aridaei} (vel Arrhidaei), successoris, ut dicunt, Alexandri Magni, cuius erat frater uterinus; qua re plerumque Arabes eam \textit{aeram} \textit{Philippi} vocant. — Anni huius aerae interdum memorantur in \textit{Almagesto}, ubi de observationibus Hipparchi agitur; sunt ibi anni \textit{vagi} (i. e. 365 dierum, sine intercalatione Iuliana) « a morte Alexandri » \Gr{ἀπὸ τῆς Ἀλεξάνδρου τελευτῆς} supputati, et eorum epocha est feria prima (dies Dominica) 1 thōth 425 Nabonassaris, i. e. 12 Novembris 324 ante Christum natum. Eandem epocham, et cum annis \textit{vagis} (seu Persicis seu Aegyptiis), servant \Name{al–Farghānī}, \Name{Ḥabash}, \Name{al–Mas‘ūdī}, \Name{al–Bīrūnī}, \Name{Ibn Yūnus}, \Name{Kūshiyār al–Ǵīlī}, ceterique; qua re inter aeram Seleucidarum et aeram Philippi intervallum ponunt 4341 dierum, i. e. 11 annorum vagorum, 10 mensium et 26 dierum\PrNote{2}{243}{Apud \Name{al-Mas‘ūdī}, \textit{Tanbīh} 198, perperam 12 ann., 10 mens., 20 dierum.}. — Sed in \textit{Tabulis Manualibus} \Name{Theonis}, iuxta usum Alexandrinum I saec. Chr. ortum, anni sunt \textit{Iuliani}, et \textit{epocha aerae 29 Augusti 324} ante Chr. natum; \Name{al–Battānī} (cfr. p. 69, l. 20–22) Theonem sequitur, qua re inter aeram Dhū ’l–qarnayn (a 1 Septembris, non 1 Octobris supputatam) et aeram Alexandri Macedonis intervallum 12 annorum Iulianorum, 3 diebus demptis, ponit.

In opere Persico \textit{Āyīn–i–Akbarī}, quod anno 1594 Chr. \Name{Abū ’l–faẓl ‘Allāmī} composuit iussu Akbar, Indiae imperatoris, de aera Romana (\textit{ta’rīkh i rūmī}) i. e. Dhū ’l–qarnayn haec scripta leguntur: « \Name{Al–Battānī} hanc aeram a Philippo patre Alexandri Dhū ’l–qarnayn [esse] dicit, sed ab eius filii nomine, celebritatis causa, vocat. In tabulis suis radices mediorum motuum ad hanc aeram ponit »\PrNote{3}{243}{\textit{The Áin i Akbari of} \Name{Abul Fazl i Mubárak i ’Allámí}, \textit{edited by} H. \Name{Blochmann}, Calcutta 1867-77, t. I, p. 275 ($=$ \textit{translated by} H. \Name{Blochmann} \textit{and} H. S. \Name{Jarrett}, Calcutta 1873-94, t. II, p. 25; sed hoc loco versio minus bona est).}.

De \textit{nominibus mensium Coptorum} apud Arabes iam dixi pag. 209, adn. 3; nunc eorum conspectum addo:
\begin{LBlock}{21.7mm}{20.9mm}
\DL{\mbox{}\rlap{\hspace*{37.94mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Memphitica}}}}\rlap{\hspace*{65.55mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Graeca}}}}\rlap{\hspace*{91.70mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Arabica\PrMark{4}}}}}\rlap{\hspace*{118.93mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Thebana}}}}\rlap{\hspace*{150.60mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Arabica\PrMark{5}}}}}}
\par\vspace{0.39mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲑⲱⲟⲩⲧ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{ϑώϑ}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{tūt}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲑⲟⲟⲩⲧ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{tūt}}}}}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲡⲁⲟⲡⲓ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{φαωφί}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{bawūfī}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲡⲁⲟⲡⲉ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{bābah}}}}}
\par\vspace{-0.15mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲁⲑⲱⲣ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{ἀϑύρ}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{atūr}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ϩⲁⲑⲱⲣ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{hatūr}}}}}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲭⲟⲓⲁⲕ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{χοϊάκ}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{shuwāq}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲭⲟⲓⲁϩⲕ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{kiyahk}}}}}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲧⲱⲃⲓ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{τυβί}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{ṭūbī}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲧⲱⲃⲉ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{ṭūbah}}}}}
\par\vspace{0.26mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲙⲉⲭⲓⲣ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{μεχίρ}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{mākīr}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲙ̄ϣⲓⲣ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{amshīr}}}}}
\par\vspace{-0.12mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲫⲁⲙⲉⲛⲱⲑ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{φαμενώϑ}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{fāmīnūth}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲡⲁⲣⲙϩⲁⲧ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{barmahāt}}}}}
\par\vspace{-0.12mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲫⲁⲣⲙⲟⲩⲑⲓ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{φαρμουϑί}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{fārmūthī}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲡⲁⲣⲙⲟⲩⲧⲉ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{barmūdhah}}}}}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲡⲁϣⲱⲛⲥ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{παχώμ}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{bākhūn}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲡⲁϣⲱⲛⲥ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{bashans}}}}}
\par\vspace{0.15mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲡⲁⲱⲛⲓ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{παϋνί}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{bāwūnī}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲡⲁⲱⲛⲉ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{bawūnah}}}}}
\par\vspace{-0.18mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲉⲡⲏⲡⲓ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{ἐπιφί}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{efīfī}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲉⲡⲏⲡ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{abīb}}}}}
\par\vspace{0.14mm}
\DL{\mbox{}\rlap{\hspace*{23.70mm}\smash{\rlap{{\Wd{CO}{ⲙⲉⲥⲱⲣⲏ}}}}}\rlap{\hspace*{57.69mm}\smash{\rlap{\Gr{μεσορῆ}}}}\rlap{\hspace*{80.55mm}\smash{\rlap{\textit{māsūrī}}}}\rlap{\hspace*{105.27mm}\smash{\rlap{{\Wd{CO}{ⲙⲉⲥⲱⲣⲏ}}}}}\rlap{\hspace*{139.26mm}\smash{\rlap{\textit{misrī}}}}}
\end{LBlock}\PrText{4}{243}{Cum de annis vagis Nabonassaris agitur.}\PrText{5}{243}{Cum ad aeram Nabonassaris non referantur; adhuc in Aegypto vigent. }
\ComPar{A32b}{b}{\Go{la-n68}{Pag. 68, l. 23 et seqq}.}{\Nal{244}}

\textit{Aera Coptorum.} — Apud reliquos mihi notos Arabicos scriptores hoc nomine tres aerae indicantur: 1) aera Nabonassaris, 2) aera Philippi Aridaei, 3) aera Diocletiani vel Martyrum\PrNote{1}{244}{Est aera Nabonassaris et aera Philippi apud \Name{al-Farghānī}, ed. Golii, cap. I, p. 6; Diocletiani apud \Name{Ḥabash} f. 4,v., \Name{Ibn Yūnus} (\Name{Delambre} 96), \Name{al-Maqrīzī} (\textit{al-Mawā‘iẓ wa ’l-i‘tibār fī} \textit{dhikr al-khiṭaṭ wa ’l–āthār}, Būlāq 1270 heg., t. I, p 261–262); aera Nabonassaris apud \Name{al-Mas‘ūdī}, \textit{Prairies} t. III, p. 400; Nabonassaris, Philippi et Diocletiani apud \Name{al-Mas‘ūdī}, \textit{Tanbīh} p. 198. — \Name{Abū ’l-Faẓl ‘Allāmī} eam esse antiquam tantum dicit (t. I, p. 274 $=$ vers. II, 23).}.

Sed harum nullam vult \Name{al–Battānī}. Ex iis quae postea in hoc capite et in cap. XLII narrat, patet eam esse aeram, annis \textit{Iulianis} praeditam, cuius epocha est feria sexta (dies Veneris) 29 Augusti 25 ante Chr. natum, nam ab aera Dhū ’l–qarnayn distat 287 annis Iulianis minus 3 diebus.

Est ergo forma quaedam \textit{aerae Augusti} vel \textit{Actiacae.} Huius aerae fortuito meminit \Name{Ptolemaeus}, \textit{Almag.} III, 6 (ed. Halma t. I, p. 204), e quo loco \Name{Ideler}, \textit{Handbuch der mathematischen und technischen Chronologie,} Berlin 1825–26, t. I, p. 116, deduxit eius epocham fuisse 1 thōth 719 Nabonassaris, i. e. diem dominicam 31 Augusti 30 ante Chr. natum, eiusque annos annos \textit{vagos} Aegyptios\PrNote{2}{244}{\Name{Petavius} et liber \textit{L’art de vérifier les} \textit{dates} habent 29 Aug. 30 ante Chr., quoniam male putant annos aerae iam ab initio annos Iulianos fuisse. — Ad primum Augusti annum \Name{Ptolemaeus} media loca Solis, Lunae et planetarum refert in \textit{Inscriptione Canopi}, quae Hypotheses sequitur (\textit{Hypothèses de} C. \Name{Ptolémée}, \textit{publiées et traduites} \textit{par} \Name{Halma}, Paris 1820, p. 59).}.

Differentia quam in epocha aerae \Name{al–Battānī} habet, hoc modo mihi explicanda videtur. Narrat \Name{Theon} in \textit{Tabulis Manualibus} (ed. Halma, t. I, p. 30–32; cfr. \Name{Ideler} I, 158 sqq.) primum diem mensis thōth anni vagi Aegyptii rursus cum primo die thōth anni fixi Alexandrini (vel Iuliani) congruere post periodum 1460 annorum fixorum, vel 1461 annorum vagorum; hoc evenisse « \textit{quinto Augusti anno} » (ita p. 30) aut « \textit{quinque annis post initium} \textit{regni Augusti} » (ita p. 32). Qua re, addit Theon, ab hoc quinto anno initium sumitur cum dies anni vagi converti debent in dies anni fixi Alexandrini.

\Name{Theonis} locus duas inter se discrepantes notitias praebet. Nam si periodus illa quinto Augusti anno absoluta est, epocha aerae Theonis fit \textit{sexta feria (dies Veneris) 30 Augusti} \textit{26} ante Christum natum; et ita fuisse cogitant, multis historicis argumentis nisi, \Name{Mommsen}, \Name{Lepsius} et \Name{Th. H. Martin}\PrNote{3}{244}{Qui quaestionem fuse egit in suo \textit{Sur la} \textit{date historique d’un renouvellement de la période} \textit{sothiaque}, p. 239-244 et 293-294 (in Mémoires présentés par divers savants à l’Académie des Inscriptions, 1\textsuperscript{e} série, t. VIII, 1\textsuperscript{e} partie, 1869). Implicite hanc opinionem sequitur R. \Name{Schram}, \textit{Hilfstafeln für} \textit{Chronologie} (in Denkschriften der kais. Akad. der Wissenschaften zu Wien, mathem. Cl., t. XLV, 1892). }. Si autem periodus absoluta est 5 annis post initium regni Augusti, epocha aerae fit \textit{sexta feria 29 Aug. 25} ante Chr. natum; et hoc modo, sed non bene, intellexerunt \Name{Halma}, \Name{Biot}, \Name{Letronne} e recentioribus, \Name{al–Battānī} e veteribus. Anni huius aerae Iuliani sunt.

Copti igitur qui hac utebantur aera (\textit{Alexandrina} potius quam \textit{Augusti} vocanda), annum die 29 Augusti incipientes, tribus diebus, ut \Name{al–Battānī} ait, Graecos–Aegyptios praecedebant, quorum primus anni dies erat 1 Septembris.

Addit \Name{al–Battānī} quarto quoque anno differentiam non \textit{trium} sed \textit{duorum} tantum exstare dierum: « qui [i. e. Graeci–Aegyptii] contra illos [i. e. Coptos] quarto quoque anno una die praecurrunt ». Huius rei explicationem invenio in fragmento chronologico \Name{Heraclii} \Nal{245}imperatoris quod edidit Halma (\textit{Commentaires de} \Name{Théon} \textit{sur les tables manuelles,} t. III, p. 106). Narrat enim « Alexandrinos diem intercalarem in fine anni qui bisextilem Romanum praecedat ponere; tunc ergo suum annum incipere non tertio sed secundo die tantum ante Septembrem ». \Name{Al–Battānī} hunc usum manifeste vult, qui fusius ab \Name{al–Bīrūnī}, \textit{Chron.}, p. 141 et 196 text. (137 et 176 vers.) exponitur, et hodie etiam apud Coptos viget, qua re post annum intercalarem Copticum usque ad Februarii finem anni bisextilis Gregoriani, concordantia mensium una die mutatur\PrNote{1}{245}{Numeri sequentes a 1 Mart. 1900 ad 28 Februar. 2100 inserviunt, quo temporis intervallo calendarium Gregorianum 13 diebus Iulianum praecedit. — Copti hodierni aera Diocletiani vel Martyrum utuntur, cuius epocha feria sexta 29 Aug. 284 Chr.}:
\begin{LBlock}{35.6mm}{36.5mm}
\DL{\mbox{}\rlap{\hspace*{37.60mm}\smash{\rlap{1}}}\rlap{\hspace*{42.19mm}\smash{\rlap{tūt}}}\rlap{\hspace*{59.11mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{67.22mm}\smash{\llap{11}}}\rlap{\hspace*{69.89mm}\smash{\rlap{Sept.;}}}\rlap{\hspace*{83.26mm}\smash{\rlap{in}}}\rlap{\hspace*{89.05mm}\smash{\rlap{annis}}}\rlap{\hspace*{101.26mm}\smash{\rlap{intercalaribus:}}}\rlap{\hspace*{136.58mm}\smash{\llap{12}}}\rlap{\hspace*{139.12mm}\smash{\rlap{Sept.}}}}
\DL{\mbox{}\rlap{\hspace*{37.60mm}\smash{\rlap{1}}}\rlap{\hspace*{42.19mm}\smash{\rlap{bābeh}}}\rlap{\hspace*{59.11mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{67.22mm}\smash{\llap{11}}}\rlap{\hspace*{69.89mm}\smash{\rlap{Oct.}}}\rlap{\hspace*{85.00mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{93.55mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{114.75mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{136.58mm}\smash{\llap{12}}}\rlap{\hspace*{139.12mm}\smash{\rlap{Oct.}}}}
\DL{\mbox{}\rlap{\hspace*{37.60mm}\smash{\rlap{1}}}\rlap{\hspace*{42.19mm}\smash{\rlap{hatūr}}}\rlap{\hspace*{59.11mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{67.22mm}\smash{\llap{10}}}\rlap{\hspace*{69.89mm}\smash{\rlap{Nov.}}}\rlap{\hspace*{85.00mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{93.55mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{114.75mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{136.58mm}\smash{\llap{11}}}\rlap{\hspace*{139.12mm}\smash{\rlap{Nov.}}}}
\DL{\mbox{}\rlap{\hspace*{37.60mm}\smash{\rlap{1}}}\rlap{\hspace*{42.19mm}\smash{\rlap{kiyahk}}}\rlap{\hspace*{59.11mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{67.22mm}\smash{\llap{10}}}\rlap{\hspace*{69.89mm}\smash{\rlap{Dec.}}}\rlap{\hspace*{85.00mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{93.55mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{114.75mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{136.58mm}\smash{\llap{11}}}\rlap{\hspace*{139.12mm}\smash{\rlap{Dec.}}}}
\DL{\mbox{}\rlap{\hspace*{37.60mm}\smash{\rlap{1}}}\rlap{\hspace*{42.19mm}\smash{\rlap{ṭūbah}}}\rlap{\hspace*{59.11mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{67.22mm}\smash{\llap{9}}}\rlap{\hspace*{69.89mm}\smash{\rlap{Ian.}}}\rlap{\hspace*{85.00mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{93.55mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{114.75mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{136.58mm}\smash{\llap{10}}}\rlap{\hspace*{139.12mm}\smash{\rlap{Ian.}}}}
\DL{\mbox{}\rlap{\hspace*{37.60mm}\smash{\rlap{1}}}\rlap{\hspace*{42.19mm}\smash{\rlap{amshīr}}}\rlap{\hspace*{59.11mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{67.22mm}\smash{\llap{8}}}\rlap{\hspace*{69.89mm}\smash{\rlap{Febr.}}}\rlap{\hspace*{85.00mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{93.55mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{114.75mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{136.58mm}\smash{\llap{9}}}\rlap{\hspace*{139.12mm}\smash{\rlap{Febr.}}}}
\DL{\mbox{}\rlap{\hspace*{70.34mm}\smash{\rlap{1}}}\rlap{\hspace*{74.97mm}\smash{\rlap{barmahāt}}}\rlap{\hspace*{96.80mm}\smash{\makebox[0pt][c]{$=$}}}\rlap{\hspace*{105.00mm}\smash{\llap{10}}}\rlap{\hspace*{107.49mm}\smash{\rlap{Mart.}}}}
\end{LBlock}

\Name{Martin}, l. c., p. 282–283, usus Alexandrini originem hoc modo explicat: probabile est tetraëteridem seu quadriennium Alexandrinum imitari quadriennium Sothiacum quod fortasse quartum annum bisextilem haberet; tempore autem quo annus fixus Alexandrinus constitutus sit, bisextilem annum Sothiacum fuisse tertium annum quadriennii Iuliani.

Aera Augusti cuiuslibet speciei, tam Ptolemaicae quam Theonianae, haud longo tempore in ipso Aegypto viguit. Itaque raro ab Orientalibus scriptoribus memoratur, nec semper, ut videtur, recte. Ex iis quae \Name{Ḥabash}, f. 3,r. et 5,r., atque \Name{al–Bīrūnī}, \textit{Chron.}, p. 29, 137, 141 et 196 text. (33, 133, 137, 176 vers.), de aera Augusti (\textit{ta’rīkh Oghusṭos}) dicunt, patet eos locum Theonis eodem quo al–Battānī modo interpretatos esse, et epocham aerae die 29 Aug. 25 ante Chr. n. posuisse. Sed \Name{Kūshiyār al–Ǵīlī}\PrNote{2}{245}{Apud \Name{Ideler}, \textit{Handb. d. mathem. Chron.}, II, 628, 632-633. — Scripsit anno circiter 400 heg. (1009-1010 Chr.); v. \Name{Suter}, \textit{Die Mathem.}, p. 83-84, nr. 192.}, \Name{Ibn Yūnus}\PrNote{3}{245}{In I cap., apud \Name{Delambre} p. 96, ubi, in lin. 5 a fine pag, 241287 est error typothetae pro 241281. }, \Name{al–Khāzinī} (\textit{az–} \textit{–zīǵ as-sanǵarī}, lib. I, sect. I, cap. II, fol. 22,v.), et \Name{al–Kharaqī} (tract. III, cap. VI, cod. Paris. f. 118,v.) aeram Augusti ita supputant ut eius epocham deducatur esse procul dubio feriam quintam (diem Iovis) 13 Novembris 30 ante Chr. n.; ne quidem igitur cum Ptolemaei feria prima (die dominica) 31 Aug. 30 ante Chr. convenit. Causam huius differentiae nescio. \Name{Abū ’l–faẓl ‘Allāmī} (\textit{Āyīn–i–Akbarī,} t. I, p. 275 $=$ II, 25 vers) tantum ait aeram Augusti ab initio regni (i. e. anno 30 ante Chr. n.) incipere, et eius annos esse Iulianos, menses vero Copticos.
\ComPar{A32c}{c}{\Go{la-n70}{Pag. 70, l. 18–23}.}{}

\textit{Primum diem dati anni Persici} (iuxta aeram Iezdegerdis) supputare in quem diem anni Romani aerae Dhū ’l–qarnayn (vel Seleucidarum) incidat. — De 366 demantur, ait \Name{al–} \Name{–Battānī}, 77 dies $+$ tot dies quot annos Romanos complectitur quarta pars annorum aerae Dhū ’l–qarnayn post epocham Iezdegerdis elapsorum; quod e subductione restat, incipiendo a primo die aylūl (Septembris) supputetur; exibit primus anni Persici dies.

\Nal{246}Regula inserviet usque quo residuum 0 inveniatur, id est usque quo oriatur aequatio 366 $=$ 77 $+$ $\smash{\dfrac{x}{\text{4}}}$, unde deducitur $\smash{\dfrac{x}{\text{4}}}$ $=$ 366 $-$ 77 $=$ 289, et $x$ $=$ 289 $\times$ 4 $=$ 1156 annis Iulianis. Itaque regula adhiberi potest usque ad primum diem anni Iuliani 1156 Iezdegerdis $=$ 1788 Chr., quod Albatenii lectoribus optime sufficiebat.

Iam 1156 annis Romanis post Iezdegerdem elapsis, scilicet residuo 366 $-$ $\smash{\left(\text{77} + \dfrac{x}{\text{4}}\right)}$ negativo exstante, cum hoc residuo a 1 aylūl (Septembri) non procedendum sed regrediendum erit.
\ComHead{Ad caput XXXIII}{A33}{}{Ad caput XXXIII.}
\ComPar{A33a}{a}{\Go{la-n71}{Pag. 71, l. 14–15}.}{}

[« \textit{Annum autem in quo es cum iis non numera nisi meridies ultimi diei subāṭ} [Februarii] \textit{iam transierit} ».

Ut incommodum vitaret qui oritur e die intercalari in medio anni posito, \Name{al–Battānī} epochas tabularum constituit ad annum fictum, cuius initium non est 1 aylūl (Septembris) sed 1 ādhār (Martii) praecedentis; primum mensem igitur in tabulis menstruorum motuum (t. II, p. 74, 87, 104, 107) semper ādhār, non aylūl posuit. Hoc modo in eius anno ficto dies intercalaris est ultimus anni; numeri qui in tabulis respondent singulis mensibus immutati manent tam in bisextilibus quam in communibus annis, subāṭ excepto quem tamen adhibere nunquam necesse est, nam, subāṭ perfecto, annus quoque perficitur.

Epochae igitur mediorum motuum ad singulos annos in t. II, p. 72 tabularum, non ad initium aylūl illius anni sunt, sed ad meridiem primi diei ādhār (Martii) praecedentis. Quod melius patebit si consideretur pro anno 1191 Dhū ’l–qarnayn longitudinem Solis 342° 48′ 50″ indicari, quod nunquam evenire potest primo die Septembris in supputatione Iuliana, nisi tempora longe remotissima ab \Name{al–Battānī} et a nobis cogitari velint.

Animadvertendum est quoque in t. II, p. 72 longitudinem mediam Solis anno 1211 Dhū ’l–qarnayn constare numero integro graduum, sine minutis et secundis; qua re puto \Name{al–Battānī}, in tabula sua condenda, ab \textit{anno 1211} Dhū ’l–qarnayn, tamquam ab epocha fundamentali, profectum esse, et ex ea reliquas epochas auxilio mediorum motuum deduxisse. — Pro anomalia Lunae et motu nodi videtur contra epocham fundamentalem \textit{annum 1191} statuisse, nam sub hoc anno numeri rotundi sunt. — \textsc{Schiaparelli}.]
\ComHead{Ad caput XXXV}{A35}{}{Ad caput XXXV.}
\ComPar{A35a}{a}{\Go{la-n73}{Pag. 73–74}.}{}

\textit{Supputatio duodecim domorum astrologicarum.}

Quae \Name{Delambre} p. 45–48 habet, ad hoc caput explicandum non inserviunt, nam domorum divisio a \Name{Delambre} delecta non est ea quam \Name{al–Battānī} vult. Quid hae domus sint breviter antea exponam, praesertim duce V. \Name{Nabod}, \textit{Enarratio elementorum astrologiae,} \textit{in qua praeter} \Name{Alcabicii}, \textit{qui Arabum doctrinam in compendio prodidit, expositionem} \textit{atque cum Ptolemaei principiis collationem, de verae artis praeceptorum origine et usu} \textit{satis disseritur,} Coloniae 1560, p. 116–122\PrNote{1}{246}{Est longus commentarius, sed mathematicis demonstrationibus destitutus, ad notissimum libellum \Name{Alcabitii} (‘Abd al-‘Azīz \Name{al-Qabīṣī}), qui saeculo X Chr. floruit; \Name{Suter}, p. 60-61, nr. 132. }.

\Nal{247}Diversae sunt apud astrologos rationes, quibus universum Caelum in duodecim partes, \textit{domos}\PrNote{1}{247}{Vel \textit{domicilia}; Graece \Gr{τόποι} « loca »; apud \Name{Firmicum} \textit{loca}; apud Arabes \textit{bayt} (pl. \textit{buyūt}) « domus », perraro \textit{makān} (pl. \textit{amkinah}) « loca ».} appellatas, varie dividatur; omnes tamen conveniunt in hoc quod sex circulos maximos in duobus oppositis locis se mutuo secantes, et quorum communis diametrus ab austro ad septentriones tendat, cogitantur universum Caelum in duodecim partes distinguere. Sed extremitates diametri, in quibus sex illi circuli se mutuo secant, alii astrologi aliter constituunt.

\Name{Alcabitius} et qui ante \Name{Campanum} (XIII Chr. saec.) de domiciliis caelestibus partiendis scripserunt (ut \Name{Nabod} narrat), haec duo puncta esse aequatoris polos existimaverunt. Duo circuli maximi sint, quorum alter meridianus, alter qui per punctum eclipticae in horizonte situm transit et aequatorem ad angulos rectos secat. \textit{Circulus aequinoctialis} hoc modo in quatuor partes divisus apparet, quarum binae, sibi invicem oppositae, aequales. Omnes hae quatuor partes trifariam aequaliterque secentur, et per puncta sectionum et polos aequatoris ducantur quatuor circuli (ergo quatuor \textit{declinationis circuli}) qui cum duobus prioribus duodecim domus conficient\PrNote{2}{247}{Male \Name{Delambre}, p. 501, putare videtur \Name{Alcabitium} circulis positionis usum esse.}. Ita ecliptica in duodecim partes dividitur, quarum nonnisi oppositae sunt aequales; semel tantum in die ecliptica in quatuor aequales partes divisa apparebit, nimirum temporis momento quo initia Arietis et Librae in horizontem inciderint.

Alii extremitates diametri communis posuerunt esse puncta intersectionis horizontis et meridiani; reliqui quatuor circuli maximi sunt igitur qui \textit{circuli positionis} vocantur. Sed de ratione hos circulos describendi, ut \Name{Nabod} narrat, certant\PrNote{3}{247}{Priores tres rationes fuse exponit \Name{Regiomontanus} (\Name{Iohannis de Monteregio} \textit{Tabulae directionum profectionumque,} Venetiis 1485, probl. XIV-XVI).}:

\textit{a}) \Name{Campanus} et \Name{Gazulus}\PrNote{4}{247}{Iohannes Gazulus, Ragusinus, fuit ineunte XV saec.} circulum \textit{verticalem} sumunt qui per puncta ortus et occasus transit atque a meridiano et horizonte in quatuor aequales quadrantes dividitur; singulos quadrantes verticalis in ternas sectiones aequales partiuntur, et per sectionum puncta \textit{circulos positionis} ducunt. Ita duodecim domus sunt duodecim fusi aequales.

\textit{b}) \Name{Regiomontanus}, in XIV problemate \textit{Tabularum directionum,} ponit circulum \textit{aequinoctialem} in aequales quadrantes dividi circulo meridiano et horizonte obliquo; quadrantes postea in ternas partes aequales, 30 graduum, secari, et per sectionum puncta \textit{circulos} \textit{positionis} duci.

Alii demum, ut \Name{Iohannes Schöner}\PrNote{5}{247}{Natus 1477, mortuus 1547. De domiciliis caelestibus dissertatio est in fine etiam eius operis quod \textit{Tabulae resolutae astronomicae} I. \Name{Schoneri}, Witenbergae 1587, inscribitur.}, \textit{eclipticam} in quatuor quadrantes dividi existimant horizonte et circulo maximo per ambos eclipticae polos et per zenith transeunte; quadrantes in ternas partes aequales secari; per puncta sectionum et eclipticae polos quatuor \textit{circulos} alios \textit{latitudinis} duci; ita eclipticam et sphaeram caelestem in duodenas domus aequales dividi. « Ad quas omnes astrologos sua iudicia accommodasse », ait \Name{Nabod}, « a multis proditum est. Id quod verum esse negari non potest, si de \Name{Firmico}, \Name{Albohali}\PrNote{6}{247}{I. e. Abū ‘Alī Yaḥyà \Name{al-Khayyāṭ}, exeunte VIII et ineunte IX Chr saeculo floruit; \Name{Suter} p. 9-10, nr. 17.}, \Name{Albumasare}\PrNote{7}{247}{\Name{Abū Ma‘shar}, m. 28 ramaḍān 272 heg. (8 Mart. 886); \Name{Suter} p. 28-30, nr. 53.}, \Name{Albubatere}\PrNote{8}{247}{Al-Ḥasan \Name{ibn al-Khaṣīb}, IX Chr. saec.; \Name{Suter} p. 32-33, nr. 62.}, \Name{Bonato}\PrNote{9}{247}{\Name{Guido Bonatti} vixit annis circiter 1230-1300. } et similibus intelligatur ». Sed \Name{Ptolemaeum} \textit{aequatorem} in 12 partes aequales (30 graduum, scilicet binarum horarum aequinoctialium) \Nal{248}divisisse, \Name{Nabod} e diversis Tetrabibli locis contra aliorum auctorum opinionem deducere conatur.

Haec duodecim \textit{eclipticae} puncta, quacumque ratione constituta, \textit{cuspides} aut \textit{initia domorum} appellant. Ex iis quatuor praesertim maximi momenti, quibus nomen \Gr{κέντρα, γωνίαι}, \textit{cardines geniturae, anguli,} et, Arabice, \textit{paxilli} (\textit{watad} pl. \textit{awtād}); sunt 1) \textit{ascendens, pars} \textit{horoscopans} (\Gr{ἀνατολή, ἀνατέλλων, μοῖρα ὡροσκοποῦσα, ὡροσκόπος}, \textit{ṭāli‘}), scilicet punctum eclipticae in horizonte orientali, dato temporis momento; 2) \textit{imum Caelum} (\Gr{ὑπόγειον, ἀντιμεσου}- \Gr{ράνημα, ἀντιμεσουρανῶν, ὑποχϑόνιον κέντρον}, \textit{watad al–arḍ} « paxillus Terrae », \textit{ar–rābi‘} « quartus »), nimirum eclipticae punctum in meridiano inferiore; 3) \textit{occasus} (\Gr{δύσις, δύνων}, \textit{al–ghārib} « occidens »), seu eclipticae punctum in horizonte occidentali; 4) \textit{medium Caelum} (\Gr{μεσουρά}- \Gr{νημα, μεσουρανῶν}, \textit{watad wasaṭ as–samā’} « paxillus medii Caeli », \textit{al–‘āshir} « decimus »), quod est locus intersectionis eclipticae et meridiani superioris. In quacumque divisione ordo paxillorum et domorum semper idem est, scilicet ad successionem signorum.

De cuiusque domus virtutibus libri astrologiae consulantur.
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (181.00,158.00);
\draw[line width=1.10pt] (90.42,82.12) circle[radius=74.40];  % the meridian PSP'N
\draw[line width=1.41pt] (16.02,81.10) -- (164.82,82.49);  % the horizon NES
\draw[line width=1.23pt] (37.60,134.50) arc[start angle=53.77,end angle=18.37,radius=241.55];
\draw[line width=1.19pt] (21.27,109.56) arc[start angle=-131.93,end angle=-94.56,radius=232.15];
\draw[line width=1.16pt] (30.04,39.03) arc[start angle=-115.28,end angle=7.70,radius=84.41];
\draw[line width=1.18pt] (30.03,38.69) arc[start angle=-73.49,end angle=-34.01,radius=220.18];
\draw[line width=1.14pt] (30.04,38.89) arc[start angle=154.72,end angle=97.62,radius=155.35];
\draw[line width=1.19pt] (29.56,38.91) arc[start angle=178.39,end angle=74.02,radius=94.47];
\draw[line width=1.17pt] (30.28,39.01) arc[start angle=-160.50,end angle=-307.06,radius=77.29];
\fill (123.94,16.42) circle[radius=1.40];  % the dot of B'
\fill (112.30,44.93) circle[radius=1.45];  % the dot of 11
\fill (96.90,71.76) circle[radius=1.39];  % the dot of 12
\fill (77.46,97.47) circle[radius=1.43];  % the dot of a
\fill (65.26,110.23) circle[radius=1.48];  % the dot of 2
\fill (51.91,122.67) circle[radius=1.44];  % the dot of 3
\fill (37.50,134.52) circle[radius=1.34];  % the dot of B
\fill (157.62,51.07) circle[radius=1.10];  % the dot of X
\fill (125.87,55.69) circle[radius=1.32];  % the dot of XI
\fill (90.04,66.80) circle[radius=1.32];  % the dot of XII
\fill (59.67,81.69) circle[radius=1.32];  % the dot of A
\fill (46.28,89.75) circle[radius=1.34];  % the dot of II
\fill (33.97,98.75) circle[radius=1.32];  % the dot of III
\fill (21.58,109.23) circle[radius=1.06];  % the dot of IV
\node[rotate=-15.4] at (90.02,17.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.04pt}{7.47pt}{X}};
\node[rotate=-26.17] at (107.14,24.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.10pt}{9.69pt}{d}};
\node[rotate=-31.23] at (113.82,30.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{4.12pt}{o}};
\node[rotate=-38.24] at (123.70,36.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.89pt}{4.49pt}{m}};
\node[rotate=-46.42] at (134.61,45.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.72pt}{4.51pt}{u}};
\node[rotate=-53.81] at (142.23,55.33) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.93pt}{6.04pt}{s}};
\node[rotate=-24.99] at (78.00,41.25) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.88pt}{8.10pt}{XI}};
\node[rotate=-25.76] at (97.19,47.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.90pt}{7.31pt}{d}};
\node[rotate=-31.41] at (103.42,52.35) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{4.14pt}{o}};
\node[rotate=-40.53] at (112.22,59.75) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.43pt}{4.23pt}{m}};
\node[rotate=-51.01] at (121.96,68.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.85pt}{4.22pt}{u}};
\node[rotate=-56.69] at (127.23,74.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.84pt}{5.65pt}{s}};
\node[rotate=-37.34] at (58.70,63.59) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{14.39pt}{7.38pt}{XII}};
\node[rotate=-37.72] at (71.28,73.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{7.25pt}{d}};
\node[rotate=-39.24] at (75.43,78.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.84pt}{3.53pt}{o}};
\node[rotate=-42.02] at (83.89,86.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.26pt}{3.91pt}{m}};
\node[rotate=-44.65] at (92.27,93.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.98pt}{4.00pt}{u}};
\node[rotate=-46.47] at (99.16,98.47) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.87pt}{5.54pt}{s}};
\node[rotate=-40.29] at (65.51,95.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.55pt}{5.53pt}{I}};
\node[rotate=-38.58] at (70.45,99.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.80pt}{5.96pt}{d}};
\node[rotate=-36.76] at (75.14,104.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.27pt}{3.45pt}{o}};
\node[rotate=-34.84] at (80.63,108.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.61pt}{3.43pt}{m}};
\node[rotate=-32.22] at (88.62,113.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.36pt}{3.36pt}{u}};
\node[rotate=-30.57] at (94.18,116.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.18pt}{4.51pt}{s}};
\node[rotate=-40.78] at (50.94,107.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.04pt}{6.91pt}{II}};
\node[rotate=-37.48] at (57.85,113.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.13pt}{7.08pt}{d}};
\node[rotate=-34.26] at (64.21,119.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{3.90pt}{o}};
\node[rotate=-30.83] at (71.90,124.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.77pt}{3.81pt}{m}};
\node[rotate=-27.11] at (80.91,129.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{3.91pt}{u}};
\node[rotate=-24.86] at (86.55,131.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.94pt}{5.09pt}{s}};
\node[rotate=-50.97] at (37.11,117.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.30pt}{8.10pt}{III}};
\node[rotate=-37.24] at (50.04,130.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.24pt}{6.89pt}{d}};
\node[rotate=-34.35] at (54.41,135.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.69pt}{4.00pt}{o}};
\node[rotate=-29.7] at (62.41,140.65) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.47pt}{3.91pt}{m}};
\node[rotate=-24.87] at (71.56,145.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.88pt}{4.05pt}{u}};
\node[rotate=-21.52] at (78.11,147.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.09pt}{4.56pt}{s}};
\node at (128.40,8.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.49pt}{8.79pt}{B′}};
\node at (19.19,34.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.70pt}{9.99pt}{P}};
\node at (163.33,48.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.35pt}{6.19pt}{X}};
\node at (6.84,80.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.08pt}{7.84pt}{N}};
\node at (172.27,82.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.50pt}{9.86pt}{S}};
\node at (15.29,111.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.84pt}{IV}};
\node at (31.12,139.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{8.43pt}{B}};
\node at (159.29,127.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.39pt}{11.18pt}{P′}};
\node at (60.08,76.05) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.24pt}{6.95pt}{A}};
\node at (92.76,86.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.48pt}{7.15pt}{E}};
\node at (99.60,59.33) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{10.48pt}{6.04pt}{♈}};
\node at (128.74,51.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.55pt}{5.94pt}{XI}};
\node at (78.80,65.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.97pt}{5.23pt}{XII}};
\node at (52.08,90.57) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.37pt}{6.12pt}{II}};
\node at (39.17,99.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{6.18pt}{III}};
\node[rotate=-25.02] at (126.59,21.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.52pt}{5.62pt}{10}};
\node[rotate=-24.39] at (117.46,42.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.29pt}{6.44pt}{11}};
\node[rotate=-30.5] at (102.38,70.33) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{5.93pt}{12}};
\node at (82.15,96.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{4.89pt}{a}};
\node[rotate=16.8] at (69.89,109.79) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{6.35pt}{2}};
\node[rotate=-9.95] at (56.99,122.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.83pt}{5.90pt}{3}};
\node at (41.70,134.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.80pt}{5.94pt}{4}};
\end{tikzpicture}}

Ut ex ipsis supputationis praeceptis apparet, divisio domorum \Name{Albateniana} procul dubio ea est quam \Name{Alcabitius} et Iudaeus \Name{Ibn ‘Ezrā} (Avenezra, apud \Name{Nabod} l. c.) docent; eandem invenio apud \Name{Ḥabash} f. 102,r. et 108,v., \Name{Abū ’l–Wafā’}\PrNote{1}{248}{\Name{Carra de Vaux}, \textit{L’Almageste d’Abû} \textit{’l-Wéfa al-Bûzdjâni} (Journal Asiatique, ser. VIII, t. 19, 1892, p. 428).}, \Name{Oloug Beg} p. 145––146 text. (195–196 vers.), et passim in \textit{Libros del saber de astronomia} quos ex Arabicis fontibus rex Alphonsus X conflari iussit. Eam in animo habuisse \Name{Ptolemaeus} in \textit{Tetrabiblo} videtur; cfr. \Name{Nabod} l. c. et quae infra e \textit{Libros del saber} adducam.

Sint PSP′N circulus meridianus, NES horizon (ubi N punctum boreale, S australe, E orientale), BB′ aequator caelestis, A{♈}X ecliptica, {♈} initium Arietis, P et P′ aequatoris poli, A punctum eclipticae tunc in horizonte orientali exstans scilicet ascendens. — Iubet ante omnia \Name{al–Battānī} horas temporales puncti A\PrNote{2}{248}{[Ergo horas temporales ascendentis, non horas Solis ut \Name{Delambre} p. 45 putat. — \textsc{Schiaparelli}.]} sumere (« \textit{tempora horaria} \textit{gradus ascendentis in eo climate} ») easque duplicare; quod idem est ac aequatoris arcum \textit{a}B′ (arcum semidiurnum puncti A), \textit{a}B (arcum seminocturnum) eorumque oppositos in hemisphaerio occidentali dividere in ternas partes aequales. Circulis declinationis per loca sectionum ductis, duae series inaequales fusorum oriuntur; quarum in altera fusi binas horas temporales diurnas ascendentis complectuntur, in altera binas horas nocturnas. Aequator sectus apparet in \textit{a}, 2, 3, 4 ..... 10, 11, 12; ecliptica in A (ascendente), II, III, IV (paxillo Terrae) ..... X (medio Caelo), XI, XII, quae sunt initia vel cuspides domorum. Arcubus aequatoris cognitis, tabulae ascensionum rectarum statim dabunt arcus eclipticae correspondentes.

Cognitio arcus semidiurni et seminocturni ascendentis est cognitio quoque ascensionum rectarum paxillorum, i. e. cuspidum I, IV, VII, X domus. Reliquae regulis \Name{Albatenianis}\PrNote{3}{248}{[Angulus B′P\textit{a} est arcus semidiurnus puncti A, angulus \textit{a}PB arcus seminocturnus eiusdem A vel arcus semidiurnus eius nadir. Qua re si arcus semidiurnus cuiuslibet eclipticae puncti addatur arcui semidiurno eius nadir, semper 180° proveniunt; item summa fusi maioris et fusi minoris $\dfrac{\text{180°}}{3} = \text{60°}$ semper erit. Unde praeceptum Albatenianum p. 74, l. 9-10. — \textsc{Schiaparelli}.]} invenientur:
\LDisp{}{\ARsign{} initii XI domus $=$ \ARsign{} medii Caeli $+ \dfrac{\text{arc. semid. ascendentis}}{3}$}
\LDisp{}{\ARsign{} initii XII domus $=$ \ARsign{} initii XI $+ \dfrac{\text{arc. semid. ascendentis}}{3}$}
\LDisp{}{\ARsign{} initii II domus $=$ \ARsign{} ascendentis $+ \left(\text{60°} - \dfrac{\text{arc. semid. ascendentis}}{3}\right)$}
\LDisp{}{\ARsign{} initii III domus $=$ \ARsign{} initii II $+ \left(\text{60°} - \dfrac{\text{arc. semid. ascendentis}}{3}\right)$}
\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (148.40,152.00);
\draw[line width=1.22pt] (71.47,77.00) circle[radius=64.68];  % the circle of the equator
\draw[line width=1.00pt] (71.47,77.22) -- (61.82,13.04);  % the radius to 5
\draw[line width=1.02pt] (71.47,77.22) -- (106.91,22.89);  % the radius to 4
\draw[line width=1.08pt] (71.47,77.22) -- (122.21,36.89);  % the radius to 3
\draw[line width=1.06pt] (71.47,77.22) -- (132.47,55.49);  % the radius to 2
\draw[line width=1.09pt] (71.47,77.22) -- (136.15,76.55);  % the radius to a
\draw[line width=1.13pt] (71.47,77.22) -- (120.82,118.82);  % the radius to 12
\draw[line width=0.91pt] (71.47,77.22) -- (81.37,140.92);  % the radius to 11
\draw[line width=1.10pt] (71.47,77.22) -- (36.44,131.38);  % the radius to 10
\draw[line width=0.98pt] (71.47,77.22) -- (21.43,117.98);  % the radius to 9
\draw[line width=0.93pt] (71.47,77.22) -- (10.74,99.26);  % the radius to 8
\draw[line width=1.08pt] (71.47,77.22) -- (6.79,77.17);  % the radius to 7
\draw[line width=1.12pt] (71.47,77.22) -- (22.05,35.27);  % the radius to 6
\node at (63.24,6.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.97pt}{5.23pt}{5}};
\node at (112.16,18.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.11pt}{5.92pt}{4}};
\node at (127.86,32.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.42pt}{6.06pt}{3}};
\node at (139.88,54.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.94pt}{6.41pt}{2}};
\node at (143.83,77.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.09pt}{4.30pt}{a}};
\node at (130.67,119.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.87pt}{6.27pt}{12}};
\node at (79.76,148.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.70pt}{6.15pt}{11}};
\node at (31.43,137.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.47pt}{5.84pt}{10}};
\node at (13.67,122.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.57pt}{6.17pt}{9}};
\node at (4.75,102.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.54pt}{6.65pt}{8}};
\node at (1.31,76.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.46pt}{5.93pt}{7}};
\node at (18.52,31.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.68pt}{5.72pt}{6}};
\node at (50.04,34.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.41pt}{6.41pt}{V}};
\node[rotate=11.33] at (77.19,32.11) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.40pt}{7.19pt}{IV}};
\node[rotate=12.93] at (103.46,40.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.14pt}{6.77pt}{III}};
\node[rotate=15.9] at (112.14,53.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.32pt}{6.67pt}{II}};
\node[rotate=11.38] at (116.64,68.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.43pt}{6.90pt}{I}};
\node at (109.35,87.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.70pt}{6.98pt}{XII}};
\node at (91.11,112.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.98pt}{6.75pt}{XI}};
\node at (64.26,114.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{6.28pt}{X}};
\node at (39.90,110.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.57pt}{6.15pt}{IX}};
\node[rotate=8.0] at (34.39,97.55) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{13.95pt}{6.50pt}{VIII}};
\node at (28.66,84.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.81pt}{7.58pt}{VII}};
\node at (27.74,60.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{6.99pt}{VI}};
\end{tikzpicture}}

\noindent \Nal{249}Initia V, VI, VIII, IX sunt nadir XI, XII, II, III.

In hac domorum partitione igitur non solum duae series inaequales fusorum oriuntur, sed etiam absurditas reperitur quam his verbis \Name{Delambre}, p. 502 de Alcabitio loquens, notat\PrNote{1}{249}{Ut evidentior sit res, figuram adiicio quae proiectionem domorum in planum aequatoris caelestis ostendat.}: « Les six maisons dernières sont toujours diamétralement opposées aux six premières; il en résulte cependant une espèce d’absurdité. Le quart de l’équateur, entre le méridien et l’horizon occidental, se trouve divisé suivant les arcs nocturnes, quoiqu’il appartienne au jour; le quart entre l’horizon occidental et le méridien inférieur, est divisé suivant les heures du jour, quoiqu’il appartienne à la nuit. Au reste, le calcul de cette méthode est extrêmement simple, et c’est peut–être ce qui a fait passer sur l’absurdité que nous venons de remarquer ».

Supputandi ratio \Name{Albateniana} reperitur quoque in \textit{Libros del saber de Astronomia} aut nomine \Name{Ptolemaei} aut \Name{al–Battānī}. Nam t. II, p. 60–61 (\textit{Libro de las armellas}, lib. II, cap. XLIII): « De saber yguar las XII casas segund la opinion de Ptolomeo et de el Bateni »; t. II, p. 193 (\textit{Libro del astrolabio redondo,} libro II, cap. LIX): « De saber ygualar las doze casas segun la opinion de Ptolomeo et de Veles »\PrNote{2}{249}{I. e. \Gr{Οὐαλῆς}, Arabum \Name{Wālīs}, \Name{Vettius} \Name{Valens} Antiochenus, astrologus celeberrimus cuius aetas incerta inter II et IV Chr. saeculum.}; t. III, p. 71 (\textit{Libros de la lámina} \textit{universal,} pars II, cap. LXII): « de saber ygualar las casas que caen entre los ángulos, segund la opinion de Ptolomeo »; t. III, p. 204 (\textit{Libro de la açafeha,} cuius auctor \Name{az–Zarqālī}, cap. LVI): « De saber eguar las casas segund la oppinion de Ptholomeo », supputatio ab Albateniana non differt\PrNote{3}{249}{Alibi supputatio \Name{Hermetis} exponitur; t. II, p. 193 (\textit{Libro del astrolabio redondo,} lib. II, cap. LX), t. III, p. 72 (\textit{Libros de la lámina universal,} pars II, cap. LXIII), et 209-210 (\textit{Libro de la açafeha,} cap. LXIII). }. Nec diversae sunt regulae quas \Name{Ḥabash} et \Name{Oloug Beg} (in initio capitis) docent.
\ComHead{Ad caput XXXVI}{A36}{}{Ad caput XXXVI.}
\ComPar{A36a}{a}{\Go{la-n75}{Pag. 75, l. 27-30}.}{}
\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (114.00,146.00);
\draw[line width=1.39pt] (58.10,89.88) circle[radius=54.69];  % the circle about T
\draw[line width=1.52pt] (68.73,36.25) circle[radius=18.79];  % the epicycle about O
\draw[line width=0.99pt] (58.60,89.16) -- (71.74,16.94);  % the line from T through O to M
\draw[line width=1.07pt] (58.60,89.16) -- (46.71,21.32);  % the tangent TK, drawn on beyond K
\draw[line width=1.15pt] (58.60,89.16) -- (93.01,30.98);  % the tangent TI, drawn on beyond I
\draw[line width=0.81pt] (68.14,36.76) -- (49.96,39.75);  % the radius OK
\draw[line width=0.92pt] (68.14,36.76) -- (84.54,45.33);  % the radius OI
\node at (72.71,10.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.69pt}{7.46pt}{M}};
\node at (72.43,32.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.06pt}{7.11pt}{O}};
\node at (44.61,42.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.69pt}{K}};
\node at (85.26,50.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.24pt}{6.86pt}{I}};
\node at (50.79,91.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{7.23pt}{T}};
\end{tikzpicture}}

[Quae de Luna dicit vera sunt; Solem quod attinet addere debebat pro numeris 95° et 265° ponendum esse 90 $+$ maxima aequatio centri, et 270 $-$ maxima aequatio centri; ergo, in numeris rotundis, 92° et 268°.

\Nal{250}Cuius causa haec est. Motus medius, in figura hoc loco descripta, est motus centri O epicycli; cum Sol est in I, scilicet in linea epicyclo tangenti, motu medio quoque movetur, nam tunc eius motus in epicyclo nec accelerat nec retardat velocitatem angularem respectu Terrae T; idque evenit exstante arcu MI (i. e. anomalia) $=$ 90° $+$ OTI $=$ 90° $+$ maxima aequatio centri. Similiter cum Sol in altera tangente est; tunc anomalia $=$ MIK $=$ 270° $-$ KTO $=$ 270° $-$ maxima aequatio centri. In Sole maxima aequatio est 2° fere; itaque MI $=$ 92°, MIK $=$ 268°. In Luna, cuius maxima aequatio in syzygiis 5° complectitur, MI $=$ 95°, MIK $=$ 265° ut \Name{al–Battānī} habet.

Quoad Lunam tamen animadverti debet maximam aequationem posse excentricitatis causa mutari et 7° 40′ attingere; qua re in quadraturis, ubi effectus excentricitatis maximus est, fiunt MI $=$ 97° 40′, MIK $=$ 262° 20′. Omnes has considerationes nimio brevitatis studio \Name{al–} \Name{–Battānī} omisit. — \textsc{Schiaparelli}.]
\ComHead{Ad caput XXXVII}{A37}{}{Ad caput XXXVII.}
\ComPar{A37a}{a}{\Go{la-n75}{Pag. 75–76}.}{}

\textit{Motus nodi} retrogradus est, qua re a 360° demendus.

Nomina \textit{caput} et \textit{cauda} ignota astronomis Graecis, apud quos \Gr{ὁ ἀναβιβάζων} [\Gr{σύνδεσμος}] « ascendens [nodus] » est nodus borealis, \Gr{ὁ καταβιβάζων} « descendens » australis. Caput et cauda ad caelestem Draconem referuntur, quem e Chaldaeorum superstitionibus primi Christi saeculi receperant Gnostici et astrologi Graeci quidam; cfr. A. \Name{Bouché–Leclercq}, \textit{L’astrologie grecque,} Paris 1899, p. 121–123.

Vox \textit{ǵawzahar,} e Persico \textit{gawzahr} \AR{ڭوزهر}, significat: 1) circulum pareclipticum (cfr. p. 45, adn. 3) Lunae seu orbitam lunarem; 2) nodos orbitae lunaris, et praesertim nodum ascendentem; 3) nodos orbitae cuiuscumque planetae. Probabiliter est vox Zendica \textit{gaocithra} « semen bovum [servans] », epitheton Lunae in libro \textit{Avestā} inscripto; putabant enim Lunam semen primi bovis servavisse, et ex eo varia armentorum genera procreavisse\PrNote{1}{250}{F. \Name{Spiegel}, \textit{Erânische Alterthumskunde,} Leipzig 1871-1878, t. II, p. 70 (quem locum mihi I. \Name{Pizzi} suppeditavit). }. Apud scriptores Latinos saeculi XI et seqq. nomen Arabicum corruptum in \textit{iozahar, iehuzar, gehuzahar,} \textit{geuzaar, genzahar, zeunzaar, çeuçahat} saepe invenitur; cfr. M. \Name{Steinschneider}, \textit{Lettera seconda a D. B. Boncompagni, intorno al libro} « \textit{Saraceni cuiusdam de eris} », Roma 1863, p. 15–16 et 19.
\ComHead{Ad caput XXXVIII}{A38}{}{Ad caput XXXVIII.}
\ComPar{A38a}{a}{\Go{la-n76}{Pag. 76, l. 10-17}.}{}

\textit{Argumentum latitudinis,} quod est arcus orbitae lunaris inter quoddam orbitae punctum et Lunae locum dato temporis momento, \Name{Ptolemaeus} et \Name{Theon} (\textit{Tables manuelles} t. I, p. 55 et passim) numerant a \textit{termino boreali} (\Gr{βόρειον πέρας}) scilicet a puncto orbis lunaris in \Nal{251}quo maxima habetur latitudo borealis; 90° a nodo ascendenti (vel boreali) distat. \Name{Al–Battānī} contra, et reliqui Arabes, ab ipso nodo argumentum supputant, \Name{Indorum} usum sequentes; Indi autem in hoc probabiliter astrologos \Name{Chaldaeo–Graecos} sectati sunt, apud quos nodi Lunae, et praecipue nodus borealis, magnae erat auctoritatis et potestatis in genituris (vel genesibus), nam si planetae in eo benefici reperirentur genesis etiam mediocris et abiecta splendidior et erecta evadebat. Ipsi astrologi saepe nodos orbis lunaris planetis adnumerant\PrNote{1}{251}{« On est tenté de reporter à des Chaldéens authentiques ou à des rénovateurs de vieilles superstitions orientales l’idée baroque qui consiste à assimiler aux planètes et à noter dans les thèmes de géniture les noeuds ascendant et descendant de l’orbite lunaire, qui font le tour de l’écliptique en dix-huit ans. Ptolémée ne connaît pas ou ne veut pas connaître ces planètes fictives: mais Tertullien, un demi-siècle plus tard, parle déjà de l’influence que leur attribuaient les astrologues. Les Grecs du Bas-Empire et surtout les Arabes firent grand état des noeuds écliptiques, appelés la Tête {☊} et la Queue {☋} du Dragon ». (\Name{Bouché-Leclercq}, l. l. p. 121-22). }.

Formula \Name{Albateniana}
\LDisp{(\Gr{α})}{sin latit. {☾} $= \dfrac{\text{sin argum. lat. × sin maximae lat. {☾}}}{\text{\textit{R}}}$}

\noindent apud \Name{Ptolemaeum} et \Name{Theonem} non reperitur; simillima est regulae qua declinatio Solis e longitudine et obliquitate eclipticae elicitur (pag. 12 et 162). In proiectione orthographica e similitudine duorum triangulorum facillime colligitur; nec differt a notissimo theoremate triangulorum sphaeralium rectangulorum
\LDisp{}{sin catheti : sin anguli oppositi $=$ sin hypotenusae : \textit{R}.}
\ComHead{Ad caput XXXIX}{A39}{}{Ad caput XXXIX.}
\ComPar{A39a}{a}{\Go{la-n77}{Pag. 77, l, 23–24}.}{}

A constructionibus geometricis \Name{Ptolemaei} V, 19 (ed. Halma t. I, p. 360–62), si A vocetur angulus quem ecliptica cum circulo verticali per Lunam transeunti efficit, aequationes facile deducuntur quas \Name{al–Battānī} infra, p. 81, l. 4–6 enuntiat:
\LDisp{}{parallaxis latitudinis $= \dfrac{\text{sin \textit{A} × parallaxis altitudinis}}{\text{\textit{R}}}$}
\LDisp{}{parallaxis longitudinis $= \dfrac{\text{cos \textit{A} × parallaxis altitudinis}}{\text{\textit{R}}}\,.$}

\noindent E quibus consequitur regula hoc loco ab \Name{al–Battānī} data:
\LDisp{(\Gr{α})}{parall. latit. : parall. longit. $=$ sin \textit{A} : cos \textit{A}.}
\ComPar{A39b}{b}{\Go{la-n77}{Pag. 77, l. 25–27}.}{}
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (108.80,96.70);
\draw[line width=1.35pt] (9.92,87.40) arc[start angle=-135.22,end angle=-119.43,radius=318.57];
\draw[line width=1.38pt] (105.25,76.87) arc[start angle=76.79,end angle=93.43,radius=363.30];
\draw[line width=1.30pt] (38.92,22.47)--(41.73,25.99) (42.90,27.76)--(44.39,30.27) (45.83,32.43)--(47.78,35.86) (48.85,37.18)--(50.43,40.73) (51.65,42.75)--(53.24,46.25) (56.19,52.52)--(57.32,55.67) (58.02,57.58)--(58.93,60.54) (59.91,63.10)--(60.95,66.39);
\draw[line width=1.30pt] (53.65,47.07)--(54.35,49.87);
\node at (38.67,13.87) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.61pt}{6.52pt}{Z}};
\node at (84.21,33.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.45pt}{7.39pt}{B}};
\node at (57.49,42.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{7.16pt}{L}};
\node at (67.99,63.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.10pt}{6.98pt}{L′}};
\node at (104.52,83.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{6.86pt}{H}};
\node at (9.58,91.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{7.51pt}{A}};
\node at (49.80,90.31) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{40.08pt}{6.88pt}{horizon}};
\end{tikzpicture}}

[« \textit{Parallaxis semper in eam latitudinis plagam declinat in qua est gradus} [\textit{eclipticae}] \textit{quem} etc. ».

Locus haud satis clarus et fortasse aliquantulum corruptus. Si a zenith ducatur arcus circuli maximi ad punctum eclipticae (aut potius paralleli latitudinis) in quo est Luna, parallaxis in latitudine fit australis aut borealis prout hic arcus ultra eclipticam (aut parallelum latitudinis) productus ad plagam australem aut ad borealem tendit. Sit AB ecliptica (vel parallelus latitudinis), Z zenith, L locus Lunae; arcus ZL ultra AB producatur; Luna, quae \Nal{252}est in L, conspicietur inferior in L′, et parallaxis ita erit in plagam versus, quam arcus ZL productus designat, scilicet a parte opposita zenith. Melius ergo \Name{al–Battānī} scribere poterat: « parallaxis semper in eam latitudinis plagam declinat, quam designat circulus ultra eum eclipticae gradum productus a zenith medii Caeli ». Nam hic non de medio Caelo agitur quod in XXXV cap. memoratur, sed de zenith quod est in medio Caeli visibilis.

Parallaxis longitudinis, de qua postea \Name{al–Battānī} loquitur, fit ab ea parte a quo ecliptica horizonti appropinquat; ergo versus A si AL minor 90 gradibus.

Ambo praecepta brevius indicari poterant: parallaxis longitudinis fit versus ascendens si hoc propinquius est, secus versus descendens. — \textsc{Schiaparelli}.]
\ComPar{A39c}{c}{\Go{la-n77}{Pag. 77, l. 32–34}.}{}

\textit{Parallaxis Veneris et Mercurii} sensibilis; in Mercurio perigeo aequalis parallaxi Lunae apogeae.

Discrepat nunc \Name{al–Battānī} a \Name{Ptolemaei} IX, 1 (ed. Halma t. II, p. 115) sententia, parallaxes quinque planetarum omnium insensibiles esse. Sed iam ante al–Battānī scripserat \Name{al–} \Name{–Farghānī} cap. XXVII, p. 100 ed. Golii: « In superioribus quidem planetis, qui nempe consistunt supra Solem, de hac parallaxi [altitudinis] haud quicquam deprehenditur, quod ullatenus queat sensu dignosci. Quod ad Solem spectat, neque eius etiam parallaxis observando animadvertitur; at cum subducitur ex [nota] Solis distantia a Terra, summum eius quod prope horizontem colligitur, 3 sunt minuta. \textit{In Venere autem, Mercurio et Luna} \textit{parallaxis sensibilis} est; praesertim in Luna ..... ».

Cur Ptolemaei sententiam Arabes reiecerint, iam \Name{Delambre} p. 50 et 167–69 animadvertit. \Name{Ptolemaeus} distantias sphaerarum quinque planetarum a Terra non determinat; Solem quod attinet, ex \Name{Aristarchi} theoria de distantiis Solis et Lunae deducit parallaxim solarem 2′ 51″ (vel rotunde 3 minutorum), sed addit eam non posse observationibus directis supputari (cfr. p. 77, adn. 4). Qua re, licet ex antiquorum traditione Venerem et Mercurium sub Sole ponat, eorum parallaxes insensibiles existimare potest. — Sed \Name{al–Farghānī} et \Name{al–Battānī}, ut reliqui Arabes, sententiam illorum sequuntur, qui sphaeras planetarum contiguas putant, ita ut maxima distantia inferioris sit minima planetae statim superioris (cfr. adn. \textbf{\textit{a}} ad cap. L). Ergo maxima Mercurii parallaxis debet minimae Lunae aequari.

Notatu dignae sunt censurae quas, priore XII Chr. saec. medietate, \Name{Ǵābir ibn Aflaḥ} in Ptolemaeum intulit\PrNote{1}{252}{\Name{Gebri filii Affla Hispalensis} \textit{de} \textit{astronomia libri IX, in quibus Ptolemaeum, alioqui doctissimum, emendavit, alicubi etiam industria superavit.} Norimbergae 1541 (in calce operis: \textit{Instrumentum sinuum seu primi mobilis nuper} \textit{a} \Name{Petro Apiano} \textit{inventum}), lib. VII, p. 103. Versio Latina est Gherardi Cremonensis, sed tam barbarica ut huius loci nihil \Name{Delambre} p. 184 intellexerit. }. Considerationibus \Name{Ptolemaicis} (\textit{Alm.} IX, 1, ed. Halma t. II, p. 114--115) de ordine sphaerarum planetarum expositis, has addit observationes: Graecus astronomus Venerem et Mercurium sub Sole ponit, cui parallaxim 2′ 51″ tribuit, eaque utitur in eclipsibus solaribus; at ambos inferiores planetas negat sensibilem parallaxim habere. Demonstrat postea Ptolemaeus radium epicycli Veneris 43\textsuperscript{\textit{p}} $\qfrac{1}{6}$, excentricitatem 1\textsuperscript{\textit{p}} $\qfrac{1}{4}$ esse e partibus quarum 60 tribuuntur radio excentrici. Igitur Venus in maxima distantia deberet a centro Terrae amplius 104\textsuperscript{\textit{p}} abesse, in minima minus 16\textsuperscript{\textit{p}}. Itaque si Sol, qui a Terra semper amplius 104\textsuperscript{\textit{p}} distat, parallaxim trium fere minutorum habet, quo modo Ptolemaeus potest Venerem \Nal{253}parallaxe destitutam censere? Veneri minus 16\textsuperscript{\textit{p}} a centro Terrae distanti parallaxis esse deberet circiter $\qfrac{1}{3}$ unius ex illis partibus quibus distantiam geocentricam indicavimus\PrNote{1}{253}{« Cum ergo sit Sol super eam [i. e. Venerem], et erit longitudo eius semper a centro Terrae plus 104 partibus, et est ei diversitas aspectus, cuius summa est fere tria minuta, tunc quia non invenitur, ut stellae Veneris, cum inter ipsam et inter centrum Terrae est minus 16 partibus diversitas aspectus, cui sit quantitas manifesta, et oportet, ut sit secundum quod partium eius longitudini circiter tertiam partis ».}. Item si Mercurius [statim] sub Sole consisteret, cum perigeum epicycli occuparet deberet parallaxim 7 fere minutorum habere. Verum est parallaxes amborum planetarum in perigeo observari non posse, quia illi tunc in coniunctione sunt cum Sole\PrNote{2}{253}{« Et oportet iterum, si stella Mercurii est sub Sole, ut sit diversitas aspectus eius, quum est in longitudine propiori orbis revolutionis suae, fere 7 minuta, licet diversitas aspectus utriusque in istis locis non sit possibilis, propterea quod uterque est in constructione Solis ».}; id tamen possibile est in locis ei propinquis, et praesertim cum planetae sint in tangentibus ad epicyclum ductis, tunc enim digressionem totam habent. Cum autem centrum epicycli sit in alterutro nodo, planeta iacet in plano eclipticae, et parallaxis, tunc latitudine carens, 6′ circiter in Venere, 4′ circiter in Mercurio fieri debet. — Quo modo igitur Ptolemaeus, postquam Soli parallaxim 3′ fere, nullam autem Veneri et Mercurio tribuerit, potuit planetas illos sub Sole censere?

Ita recte \Name{Ǵābir}, cuius verba ad sensum retuli. Sed fortasse Ptolemaeus haud multum parallaxe solari 2′ 51″ confidebat, nec sphaerarum ordinem certum esse arbitrabatur.

[Iuxta rationes maximarum et minimarum distantiarum quas \Name{al–Battānī} cap. L, p. 120––21, ex vetere traditione refert, si radius Terrae $=$ 1\textsuperscript{\textit{p}} sumatur invenitur
\begin{LBlock}{31.8mm}{30.8mm}
\DL{\mbox{}\rlap{\hspace*{43.15mm}\smash{\makebox[0pt][c]{distantia}}}\rlap{\hspace*{59.92mm}\smash{\makebox[0pt][c]{apogea}}}\rlap{\hspace*{69.17mm}\smash{\rlap{{☾},}}}\rlap{\hspace*{82.30mm}\smash{\makebox[0pt][c]{perigea}}}\rlap{\hspace*{92.88mm}\smash{\makebox[0pt][c]{{☿}}}}\rlap{\hspace*{106.23mm}\smash{\llap{64}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{113.88mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{131.72mm}\smash{\makebox[0pt][c]{parallaxis}}}\rlap{\hspace*{148.00mm}\smash{\llap{53}\rlap{′}}}\rlap{\hspace*{155.21mm}\smash{\llap{34}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{43.15mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{59.92mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{69.17mm}\smash{\rlap{{☿},}}}\rlap{\hspace*{82.30mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{92.88mm}\smash{\makebox[0pt][c]{{♀}}}}\rlap{\hspace*{106.23mm}\smash{\llap{166}}}\rlap{\hspace*{113.88mm}\smash{\llap{0}}}\rlap{\hspace*{131.72mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{148.00mm}\smash{\llap{20}}}\rlap{\hspace*{155.21mm}\smash{\llap{42}}}}
\par\vspace{-0.08mm}
\DL{\mbox{}\rlap{\hspace*{43.15mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{59.92mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{69.17mm}\smash{\rlap{{♀},}}}\rlap{\hspace*{82.30mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{92.88mm}\smash{\makebox[0pt][c]{{⊙}}}}\rlap{\hspace*{106.23mm}\smash{\llap{1070}}}\rlap{\hspace*{113.88mm}\smash{\llap{0}}}\rlap{\hspace*{131.72mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{148.00mm}\smash{\llap{3}}}\rlap{\hspace*{155.21mm}\smash{\llap{13}}}}
\end{LBlock}
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (123.20,105.20);
\draw[line width=1.42pt] (61.17,40.51) circle[radius=24.68];  % the epicycle CD about I
\draw[line width=1.25pt] (61.35,15.52) -- (60.88,97.62);  % the line from C through I and D to T
\draw[line width=1.47pt] (3.86,38.84) arc[start angle=-134.62,end angle=-47.54,radius=80.80];
\node at (62.90,8.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.83pt}{6.83pt}{C}};
\node at (3.64,31.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.11pt}{7.63pt}{A}};
\node at (118.78,33.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.90pt}{6.56pt}{B}};
\node at (65.53,39.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.17pt}{7.99pt}{I}};
\node at (66.04,69.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.34pt}{6.46pt}{D}};
\node at (64.49,100.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.36pt}{6.92pt}{T}};
\end{tikzpicture}}

\noindent Unde patet cur \Name{Ǵābir} dicat parallaxim Veneris ({♀}), si Venus sub Sole et supra Mercurium ({☿}) ponatur, in distantia perigea 20′ attingere. Addit postea parallaxim Mercurii, etiam si inferior Sole et superior Venere collocetur, in perigeo epicycli inter 6′ et 7′ esse. Nam sit T Terra, AB orbita Solis, CD epicyclus Mercurii; Ptolemaeus docet IC $=$ 0,375 × IT circiter; ergo erit TD : TC $=$ 0,625 : 1,375. Si parallaxis Solis 3′ sumatur, parallaxis Mercurii in D proveniet 3′ $\dfrac{\text{1,375}}{\text{0,625}} =$ 6′,52. Ob excentricitatem orbitae Mercurii potest interdum aliquantulum haec quantitas augeri. — \textsc{Schiaparelli}.]
\ComPar{A39d}{d}{\Go{la-n78}{Pag. 78, l. 15-26}.}{}

\textit{Distantiam geocentricam Lunae in syzygiis}\PrNote{3}{253}{Tunc centrum epicycli apogeum excentrici occupat. } supputare.

Sit \Gr{ψ} anomalia aequata (pro qua, si 180° superat, eius differentia a 360° sumitur), \textit{e} radius epicycli id est sinus maximae aequationis centri; \Name{al–Battānī} docet, si anomalia inter 0° et 90° continetur,
\LDisp{(\Gr{α})}{dist. geoc. $= \sqrt{\left(\dfrac{e \cos \psi}{R} + 60^{p}\right)^{2} + \left(\dfrac{e \sin \psi}{R}\right)^{2}}\,,$}

\noindent \Nal{254}et, anomalia inter 90° et 180° exstante,
\LDisp{(\Gr{β})}{dist. geoc. $= \sqrt{\left(\dfrac{e \cos \psi}{R}\right)^{2} + \left(60^{p} - \dfrac{e \sin \psi}{R}\right)^{2}}\,.$}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (56.00,151.00);
\draw[line width=1.49pt] (25.95,43.31) circle[radius=24.67];  % the epicycle about A
\draw[line width=1.30pt] (25.74,18.63) -- (28.07,148.23);  % the line from H through M, A and F to the Earth E
\draw[line width=1.15pt] (44.56,27.61) -- (28.07,148.23);  % the line from G to E
\draw[line width=0.99pt] (26.18,42.93) -- (44.56,27.61);  % the radius AG
\draw[line width=1.35pt] (25.91,27.96) -- (44.56,27.61);  % the perpendicular MG
\node at (24.51,11.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.40pt}{6.54pt}{H}};
\node at (18.22,26.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.29pt}{6.55pt}{M}};
\node at (51.05,22.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.57pt}{6.69pt}{G}};
\node at (16.68,44.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.25pt}{A}};
\node at (19.59,122.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.04pt}{6.66pt}{F}};
\node at (20.91,145.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.59pt}{6.79pt}{E}};
\end{tikzpicture}}

Has formulas \Name{Ptolemaeus} non habet; sed facillime hac constructione deducuntur: Sit E centrum Terrae et eclipticae, F centrum excentrici, G locus Lunae, HG itaque anomalia minor 90 gradibus; manifeste
\LDisp{}{$EG = \sqrt{(AE + AM)^{2} + \overline{MG}^{2}}\,.$}

\noindent In hanc formulam introducantur valores
\LDisp{}{$AM = \dfrac{AG \times \cos HAG}{R} = \dfrac{e \cos \psi}{R}$}
\LDisp{}{$MG = \dfrac{AG \times \cos MGA}{R} = \dfrac{e \sin \psi}{R}$}
\LDisp{}{$AE =$ radius circuli parecliptici $=$ 60\textsuperscript{\textit{p}},}

\noindent et statim proveniet regula (\Gr{α}).

[Quod in lineis 25–26 addit auctor: « \textit{de singulis huius distantiae gradibus minutum} \textit{deme} » etc. parum habet utilitatis: nam distantia Lunae \textit{a superficie Terrae} nunquam eadem est ac distantia Lunae \textit{a loco observationis,} qua Astronomi recentiores utuntur ad computandam Lunae diametrum apparentem. Praeterea notandum est, etiam in syzygiis Lunae distantiam a centro Terrae nunquam fere 60 partibus aequari: unde patet regulam a veritate etiam nonnihil aberrare. Satius fuisset, partem unam demere de sexaginta partibus, quibus constat distantia AE. — \textsc{Schiaparelli}.]
\ComPar{A39e}{e}{\Go{la-n78}{Pag. 78, l. 27–29}.}{}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (102.00,192.00);
\draw[line width=1.49pt] (53.75,120.40) circle[radius=19.60];  % the epicycle about N
\draw[line width=1.27pt] (90.47,10.19) -- (91.98,190.49);  % the line from A through F and E
\draw[line width=1.22pt] (91.21,99.09) -- (41.25,101.11);  % the tangent EK, drawn on beyond K
\draw[line width=1.14pt] (91.21,99.09) -- (34.58,116.33);  % the line EG
\draw[line width=1.23pt] (91.21,99.09) -- (36.50,129.70);  % the line from E through N to H
\draw[line width=1.23pt] (53.75,120.40) -- (52.87,100.59);  % the radius NK
\draw[line width=0.99pt] (53.75,120.40) -- (34.58,116.33);  % the radius NG
\draw[line width=1.09pt] (34.58,116.33) -- (40.46,127.50);  % the perpendicular GM
\draw[line width=1.37pt] (91.98,190.49) arc[start angle=89.28,end angle=269.76,radius=90.15];
\draw[line width=1.22pt] (91.49,132.75) arc[start angle=89.21,end angle=269.84,radius=60.84];
\node at (87.65,1.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.41pt}{7.48pt}{A}};
\node at (97.39,70.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{7.26pt}{F}};
\node at (52.36,95.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{7.36pt}{K}};
\node at (96.92,98.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.80pt}{7.74pt}{E}};
\node at (27.34,114.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.19pt}{6.69pt}{G}};
\node at (52.69,125.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.20pt}{6.32pt}{N}};
\node at (44.38,130.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.74pt}{5.97pt}{M}};
\node at (28.39,131.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{7.49pt}{H}};
\end{tikzpicture}}

[« \textit{Sume productum minutorum quartae columnae in quintam columnam} ..... ».

Vult nunc \Name{al–Battānī} supputare quantitatem semidiametri epicycli quae ex Terra conspicitur, scilicet angulum NEK qui est maxima aequatio anomaliae cum centrum epicycli punctum N occupet. Numerum quintae columnae non potest cognosci nisi data sit anomalia HNK; sed haec ignoratur, eademque id ipsum est quod inveniri debet, nam HNK $=$ 90° $+$ NEK. Ergo non « \textit{in quintam columnam} », sed « \textit{in maximum numerum quintae columnae} » i. e. in 2° 40′ erat scribendum. \textsc{Schiaparelli}.]
\ComPar{A39f}{f}{\Go{la-n78}{Pag. 78, l. 31–32 et seqq}.}{}

\textit{Distantiam geocentricam Lunae extra syzygias} supputare, nempe cum epicycli centrum non sit in apogeo excentrici.

[In his et in sequentibus multa videntur corrupta esse: nec facile est Auctoris mentem coniectura assequi. Duas problematis solutiones mihi videtur Albatenius exponere: quod si verum est, in codice et in Platone multa exciderunt, quorum reliquiae sunt verba Italicis litteris impressa; qua re finis prioris solutionis et initium posterioris desiderantur. — Cognito radio epicycli, seu NK $=$ 5\textsuperscript{\textit{p}} 15′ e partibus quarum AE 60\textsuperscript{\textit{p}} complectitur, ex angulo NEK nuper invento statim NE deducitur, scilicet distantia Terrae ab epicycli centro; per quam, data anomalia HNG, problema resolvitur ut antea pro syzygiis mediis (v. adn. \textbf{\textit{d}}) factum est; provenit distantia GE Lunae a centro Terrae.

\Nal{255}Lacuna hoc modo restitui potest: « sinus huius summae est semidiametrus epicycli declivis; [\textit{per eum divide 5}\textsuperscript{\textit{p}} \textit{15′, et quod exibit in 60}\textsuperscript{\textit{p}} \textit{multiplica; proveniet distantia} \textit{centri epicycli a Terra.}] Ea utere eodem modo quo supra usus es [\textit{distantia apogea eiusdem centri in syzygiis;}] invenies hypotenusam Lunae aequatam ad declivitatem epicycli »\PrNote{1}{255}{I. e. distantiam quaesitam Lunae a centro Terrae; cfr. p. 78, l. 24. }.
\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (74.00,260.00);
\draw[line width=1.29pt] (31.56,54.13) circle[radius=30.91];  % the epicycle about A
\draw[line width=1.31pt] (33.73,132.96) circle[radius=30.99];  % the epicycle about N
\draw[line width=1.03pt] (36.55,248.63) -- (31.03,23.22);  % the line from E through N, M, H, A and M' to H'
\draw[line width=1.15pt] (36.55,248.63) -- (59.43,41.40);  % the line EG'
\draw[line width=1.12pt] (36.55,248.63) -- (61.63,120.13);  % the line EG
\draw[line width=1.17pt] (59.43,41.40) -- (61.63,120.13);  % the line G'G
\draw[line width=1.35pt] (31.50,41.83) -- (59.43,41.40);  % the perpendicular M'G'
\draw[line width=1.09pt] (31.56,54.13) -- (59.43,41.40);  % the radius AG'
\draw[line width=1.23pt] (33.52,120.69) -- (61.63,120.13);  % the perpendicular MG
\draw[line width=1.18pt] (33.73,132.96) -- (61.63,120.13);  % the radius NG
\node at (33.21,13.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.77pt}{9.25pt}{H′}};
\node at (67.63,37.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{7.49pt}{G′}};
\node at (22.88,39.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.84pt}{9.22pt}{M′}};
\node at (24.37,55.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{6.27pt}{A}};
\node at (26.82,98.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.81pt}{7.23pt}{H}};
\node at (68.06,117.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.67pt}{6.31pt}{G}};
\node at (24.84,119.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.92pt}{7.46pt}{M}};
\node at (26.34,133.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{6.41pt}{N}};
\node at (37.93,255.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{6.53pt}{E}};
\end{tikzpicture}}

« [\textit{Si aliter vis, absque tabularum usu, eandem distantiam supputare, distantiam} \textit{apogeam centri epicycli et semidiametrum epicycli 5}\textsuperscript{\textit{p}} \textit{15′ sume, ut supra fecisti; hinc} \textit{eodem quem diximus modo hypotenusam Lunae quaere.}] Postea sume duplam elongationem ..... ».

Haec nova solutio in hoc consistit, quod, loco supputandi distantiam Lunae quando epicycli centrum a Terra quantitate NE distat, calculus incipitur ponendo AE pro NE; postea quaeritur correctio ei afferenda. Sit AE $=$ 60\textsuperscript{\textit{p}}, distantia apogea centri epicycli; eadem via quae in adn. \textbf{\textit{d}} exponitur, et semper radio AG′ $=$ 5\textsuperscript{\textit{p}} $\qfrac{1}{4}$ adhibendo, supputatur EG′ scilicet \textit{hypotenusa Lunae.} Sit postea EN vera distantia centri epicycli a Terra; vera distantia Lunae erit EG. Cum anguli in E valde sint parvi, et NA quoque parva respectu AE, triangulum EGG′ longissimum erit, qua re, multum proxime, EG′ $=$ EG $+$ GG′ $=$ EG $+$ NA. Et quoniam NA $=$ AE $-$ NE $=$ 60\textsuperscript{\textit{p}} $-$ NE $=$ \textit{portio duplae excentricitatis} (p. 79, l. 6), erit proxime distantia Lunae quaesitae EG $=$ EG′ $-$ NA $=$ (\textit{hypotenusa Lunae ad declivitatem epicycli aequata}) $-$ (\textit{portio duplae excentricitatis}). Adproximatio semper sufficit, nam angulus in G′, nempe EG′G $=$ H′EG′ nunquam 5° 1′ superat; angulus G′EG minor illo erit, quia in theoria Lunae semper GG′ $<$ EG. Quoad p. 79, l. 7, vide adn. \textbf{\textit{g}}, — Cum centrum N epicycli ad punctum apogeum excentrici pervenit, distantia NA nulla fit. Cum vero centrum epicycli ad punctum perigeum pervenit, eadem distantia fit maxima, et quidem duplo excentricitatis circuli excentrici aequalis. Centro epicycli alios locos, quam perigeum et apogeum, occupante, distantia NA semper est minor dupla excentricitate, ita ut \textit{portio} vel fractio quaedam \textit{duplae excentricitatis} appellari possit; quo nomine, ut vides, Albatenius revera usus est. — \textsc{Schiaparelli}.]
\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (160.00,171.00);
\draw[line width=1.31pt] (81.21,92.01) circle[radius=77.35];  % the circle about E
\draw[line width=1.17pt] (81.48,76.32) circle[radius=60.99];  % the eccentric about F
\draw[line width=1.34pt] (47.78,127.15) circle[radius=23.38];  % the epicycle about N
\draw[line width=1.30pt] (81.02,14.66) -- (81.64,169.36);  % the line from A through F and E
\draw[line width=1.23pt] (31.88,144.30) -- (89.40,83.89);  % the line from H through N and E to L
\draw[line width=1.45pt] (47.78,127.15) -- (81.27,76.74);  % the line NF
\draw[line width=1.13pt] (24.41,126.42) -- (81.33,91.93);  % the line GE
\draw[line width=1.09pt] (24.41,126.42) -- (47.78,127.15);  % the radius GN
\draw[line width=1.37pt] (81.27,76.74) -- (89.40,83.89);  % the perpendicular FL
\node at (79.48,7.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.53pt}{6.63pt}{A}};
\node at (85.70,71.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.60pt}{6.99pt}{F}};
\node at (93.98,83.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.62pt}{6.64pt}{L}};
\node at (86.72,95.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.44pt}{7.00pt}{E}};
\node at (19.36,124.13) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.74pt}{6.72pt}{G}};
\node at (56.67,125.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.61pt}{6.18pt}{N}};
\node at (39.65,141.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.48pt}{6.40pt}{H}};
\end{tikzpicture}}

Formula trigonometrica quam \Name{al–Battānī} p. 78–79 ad supputandam NE praebet, facile derivatur a constructionibus geometricis \Name{Ptolemaei}, \textit{Alm.} V, 13 (ed. Halma t. I, p. 334–36). Producatur NE usque quo in L rectam FL ad angulos rectos secet; erit AEN arcus duplae elongationis 2 ({☾} $-$ {⊙}), et FE excentricitas \Gr{ε} ($=$ 10\textsuperscript{\textit{p}} 19′). Manifeste in triangulo rectangulo FEL
\LDisp{}{$FL = \dfrac{FE \times \sin FEL}{R} = \dfrac{\text{\Gr{ε}} \sin FEL}{R}\,,$}

\noindent et, quoniam sin \textit{FEL} $=$ sin [180° $-$ 2 ({☾} $-$ {⊙})] $=$ sin 2 ({☾} $-$ {⊙}), erit
\LDisp{}{$FL = \dfrac{\text{\Gr{ε}} \sin 2\,({☾} - {⊙})}{R}\,.$}
\LDisp{Similiter}{$EL = \dfrac{\text{\Gr{ε}} \cos 2\,({☾} - {⊙})}{R}\,.$}
\LDisp{Qua re}{$NL =$ latus aequatum $= \sqrt{\text{radius}^{2}\ \text{excentrici} - \left(\dfrac{\text{\Gr{ε}} \sin 2\,({☾} - {⊙})}{R}\right)^{2}}\,.$}

\noindent \Nal{256}At radius excentrici \textit{FN} $=$ \textit{AE} $-$ \Gr{ε} $=$ 60\textsuperscript{\textit{p}} $-$ \Gr{ε}; unde
\LDisp{}{$NL = \sqrt{(60^{p} - \text{\Gr{ε}})^{2} - \left(\dfrac{\text{\Gr{ε}} \sin 2\,({☾} - {⊙})}{R}\right)^{2}}$}
\LDisp{(\Gr{α})}{$NE = NL - EL = \sqrt{(60^{p} - \text{\Gr{ε}})^{2} - \left(\dfrac{\text{\Gr{ε}} \sin 2\,({☾} - {⊙})}{R}\right)^{2}} - \dfrac{\text{\Gr{ε}} \cos 2\,({☾} - {⊙})}{R}\,.$}
\ComPar{A39g}{g}{\Go{la-n79}{Pag. 79, l. 7}.}{}

[Repetenda hic sunt quae p. 254, sub fine adn. \textbf{\textit{d}} huius capitis dixi. — \textsc{Schiaparelli}.]
\ComPar{A39h}{h}{\Go{la-n79}{Pag. 79, l. 9-12}.}{}

\textit{Distantiam geocentricam Solis} supputare.

Regula ad hoc inserviens eadem est qua distantia Lunae in syzygiis (adn. \textbf{\textit{d}}) supputatur, cum pro sinu aequationis centri Lunae (5\textsuperscript{\textit{p}} 15′) adhibeatur sinus aequationis Solis.

Numerus ita proveniens indicat distantiam Solis cum distantia media 60 partium, ut pro Luna, sumatur. Oportet nunc eam in radios terrestres convertere, quorum media Solis distantia (iuxta cap. XXX, p. 61) 1108 complectitur; itaque numerus praecedenti supputatione repertus multiplicandus videri potest in $\dfrac{1108}{60} =$ 18\textsuperscript{\textit{p}} 28′ 0″. At probabiliter consideravit \Name{al–Battānī} distantiam \textit{lunarem} 60 partium \textit{mediam} esse respectu epicycli, sed \textit{maximam} respectu excentrici; qua re non iniuria loco mediae distantiae Solis (1108 radiorum) maluit numerum medium inter mediam et maximam (1146) Solis distantiam sumere, scilicet 1127. Tunc 1127 : 60 $=$ 18\textsuperscript{\textit{p}} 47′ 0″ erit factor quo opus est uti ad nuper dictam reductionem conficiendam.

Partes 38 \AR{لح} codicis manifestus sunt error amanuensium pro \AR{ىح} seu \AR{يح} 18; in minutis, tam in cod. quam apud Platonem, perperam 46′ \AR{مو} loco 47′ \AR{مر} exstant. Quo modo autem secundae ortae sint (24″ in cod., 50″ apud Plat.) non intelligo; falsae omnino videntur.
\ComPar{A39i}{i}{\Go{la-n79}{Pag. 79, l. 34-39}.}{}
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (139.00,143.50);
\draw[line width=1.01pt] (73.36,76.74) circle[radius=55.36];  % the meridian ABGD
\draw[line width=1.09pt] (18.07,73.98) arc[start angle=101.89,end angle=77.94,radius=266.44];
\draw[line width=0.96pt] (74.53,21.39) arc[start angle=-11.44,end angle=12.28,radius=269.33];
\draw[line width=1.01pt] (59.69,23.09) arc[start angle=-37.57,end angle=-13.14,radius=256.76];
\node at (54.71,16.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.18pt}{7.17pt}{Z}};
\node at (76.99,15.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.09pt}{6.44pt}{A}};
\node at (84.65,49.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.76pt}{H}};
\node at (9.30,72.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.47pt}{7.27pt}{B}};
\node at (133.16,71.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.54pt}{6.82pt}{D}};
\node at (94.38,74.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.78pt}{7.04pt}{T}};
\node at (83.97,85.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{7.65pt}{E}};
\node at (73.69,138.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{7.42pt}{G}};
\end{tikzpicture}}

Luna in ecliptica exstante, eius \textit{distantiam zenithalem} \Gr{ζ} et \textit{altitudinem h} supputare.

Sit ABGD meridianus, BED horizon, ZHT ecliptica, A zenith, H Luna, Z gradus eclipticae culminans scilicet medium Caeli; erit ZA distantia zenithalis gradus culminantis vel complementum eius altitudinis; HE $=$ \textit{h} $=$ 90° $-$ \Gr{ζ}; T $=$ gradus ascendens. \Name{Ptolemaeus} II, 12 (ed. Halma t. I, p. 130–31) demonstrat
\LDisp{}{$\dfrac{\text{chorda } 2ZB}{\text{chorda } 2BA} = \dfrac{\text{chorda } 2ZT}{\text{chorda } 2TH} \times \dfrac{\text{chorda } 2HE}{\text{chorda } 2EA}$}

\noindent Si pro chordis adhibeantur sinus:
\LDisp{}{$\dfrac{\text{sin alt. grad. culm.}}{R} = \dfrac{\text{sin dist. gr. culm. ab ascend.}}{\text{sin dist. {☾} ab ascend.}} \times \dfrac{\sin h}{R}\,,$}

\noindent unde regula \Name{al–Battānī}:
\LDisp{(\Gr{α})}{$\cos \text{\Gr{ζ}} = \sin h = R\,\dfrac{\text{sin dist. {☾} ab ascend.}}{\text{sin dist. gr. culm. ab asc.}} \times \dfrac{\text{sin alt. gr. culm.}}{R}\,.$}
\ComPar{A39k}{k}{\Go{la-n79}{Pag. 79, l. 40—pag. 80, l. 7}.}{\Nal{257}}

Luna in ecliptica exstante\PrNote{1}{257}{Cum extra eclipticam sit, correctio necessaria est quae p. 82, l. 8-26 et adn. \textbf{\textit{r}} exponitur.}, ex data distantia zenithali \Gr{ζ} Lunae, nempe complemento altitudinis \textit{h}, \textit{angulos quos ecliptica cum circulo verticali} per Lunam transeunti efficit cognoscere.

Angulus ecliptica et verticali interceptus appellatur \textit{angulus latitudinis}; eius complementum est \textit{angulus longitudinis}, interceptus circulo verticali et circulo per gradum longitudinis Lunae et per eclipticae polos transeunti.

Angulus latitudinis est rectus cum Luna 90° ab ascendente distet. Si longinquitas maior vel minor est 90°, et altitudo australis, regula \Name{al-Battānī} est
\LDisp{(\Gr{α})}{sin ang. long. $=$ cos ang. lat. $= \dfrac{\text{cos dist. {☾} ab asc.}}{\text{sin dist. {☾} ab asc.}} \times \dfrac{\sin h}{\cos h} \times R.$}
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (136.00,140.00);
\draw[line width=1.15pt] (68.44,67.60) circle[radius=54.22];  % the meridian ABGD
\draw[line width=1.10pt] (14.23,67.45) arc[start angle=102.26,end angle=76.81,radius=246.09];
\draw[line width=1.20pt] (68.17,13.35) arc[start angle=-168.30,end angle=-191.96,radius=264.55];
\draw[line width=1.17pt] (42.02,20.24) arc[start angle=-53.13,end angle=-11.29,radius=150.72];
\draw[line width=1.17pt] (64.13,94.72) arc[start angle=91.66,end angle=30.05,radius=51.15];
\node at (71.83,6.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.01pt}{8.23pt}{A}};
\node at (42.00,13.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.53pt}{7.41pt}{Z}};
\node at (69.10,37.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.54pt}{6.92pt}{H}};
\node at (7.62,69.66) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.28pt}{9.33pt}{B}};
\node at (56.88,68.04) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.10pt}{7.29pt}{E}};
\node at (87.85,66.78) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.24pt}{7.63pt}{T}};
\node at (110.07,64.22) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{9.10pt}{7.40pt}{M}};
\node at (129.64,65.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.32pt}{8.73pt}{D}};
\node at (98.00,88.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.93pt}{6.69pt}{L}};
\node at (58.68,95.36) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.82pt}{7.39pt}{K}};
\node at (104.02,115.96) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.11pt}{9.04pt}{N}};
\node at (68.80,128.08) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.32pt}{8.83pt}{G}};
\end{tikzpicture}}

Hoc e constructione geometrica \Name{Ptolemaei} II, 12 (ed. Halma t. I, p. 131–32) deducitur: Sit ABGD meridianus, BED horizon, A zenith, ZHTN ecliptica, AHEG verticalis, ZHA angulus latitudinis. Ex II, tanquam polo sumpto, arcus KLM circuli maximi describatur; AE, EM, KM erunt quadrantes maximorum circulorum, et KL arcus qui metitur angulum latitudinis. Ptolemaeus demonstrat
\LDisp{}{$\dfrac{\text{chorda } 2HE}{\text{chorda } 2EK} = \dfrac{\text{chorda } 2HT}{\text{chorda } 2TL} \times \dfrac{\text{chorda } 2LM}{\text{chorda } 2KM}\,;$}

\noindent sinibus pro chordis positis
\LDisp{}{$\dfrac{\sin h}{\cos h} = \dfrac{\text{sin dist. {☾} ab asc.}}{\text{cos dist. {☾} ab asc.}} \times \dfrac{\text{cos ang. lat.}}{R}\,,$}

\noindent unde regula \Name{Albateniana}. — De iis quae sequuntur cfr. adn. \textbf{\textit{l}}.
\ComPar{A39l}{l}{\Go{la-n80}{Pag. 80, l. 7-9}.}{}

[« \textit{At si altitudo est supra horizontem borealem} » (i. e. cum gradus eclipticae culminans est a septentrionibus zenith) « \textit{res invertitur; nam arcus} ..... ». — Falsum, nam arcus semper erit angulus longitudinis ut antea. Quod mutatur est signum parallaxis in latitudine. — \textsc{Schiaparelli}.]

Error ab \Name{al–Battānī} non provenit; eum esse ineptissimam interpolationem illius lectoris qui, ut vidimus videbimusque, alia quoque stultissime vitiavit, satis patet ex iis quae statim infra sequuntur: « sed hoc non evenit in ceteris\PrNote{2}{257}{Exspectandum erat « nostris »; vide p. 81, l. 15-18, ubi res clarius exponitur. } regionibus ..... », ubi manifeste de signo parallaxis lunaris agitur. — Formulam quoque pag. 81, l. 31–33, interpolator similiter corrupit.
\ComPar{A39m}{m}{\Go{la-n80}{Pag. 80, l. 37-39}.}{}

\textit{Parallaxis Solis}, cum e tabulis sumitur, \textit{augenda ipsius decima octava parte} « ob diversitatem quae distantiae Solis a Terra contigit ».

Melius dici poterat: « ob mutatam a nobis distantiam Ptolemaicam Solis a centro Terrae ». In XXX cap., p. 61, maximam distantiam 1146 radiorum terrestrium, minimam 1070 statuit; \Nal{258}\Name{Ptolemaeus} maximam 1210 invenerat, nempe 64 radiis maiorem quam Albatenianam. Et cum $\dfrac{1210}{64} = 18\dfrac{29}{32}$ sit, \Name{al–Battānī} autem tabulam parallaxium Solis ex \textit{Almagesto} sumpserit, manifeste numeris ibi repertis $\qfrac{1}{18}$ ipsorum addi debet. Lectio igitur codicis $\qfrac{1}{8}$ falsa est.

Distantiae diminutio \Name{Albateniana} est parva mutatio in peius, nam quantitas \Name{Ptolemaica} iam multo minor erat vera. Astronomi hodierni mediam Solis distantiam 23430 radiorum circiter faciunt, parallaxim 8″,80.

Parallaxis iuxta \Name{Ptolemaeum} est 2′ 51″; mutatis distantiis, \Name{al–Battānī} invenit:
\LDisp{}{sin parall. {⊙} apogei $= 60^{p}\,\dfrac{1}{1146} =$ 3′ 8″ 29‴;\qquad parall. 3′ 0″}
\LDisp{}{sin parall. {⊙} perigei $= 60^{p}\,\dfrac{1}{1070} =$ 3′ 21″ 52‴;\qquad parall. 3′ 13″,}

\noindent unde differentia tredecim secundarum ab apogeo ad perigeum quae p. 80. l. ult., memoratur.
\ComPar{A39n}{n}{\Go{la-n81}{Pag. 81, l. 4-6}.}{}

Regulae facile deducuntur e constructionibus geometricis \Name{Ptolemaei}; cfr. adn. \textbf{\textit{a}}, p. 251.
\ComPar{A39o}{o}{\Go{la-n81}{Pag. 81, l. 23-34}.}{}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (97.00,105.00);
\draw[line width=1.23pt] (51.76,56.35) circle[radius=40.50];  % the meridian
\draw[line width=1.20pt] (11.29,56.67) arc[start angle=98.00,end angle=83.29,radius=316.29];
\draw[line width=1.18pt] (52.28,15.86) arc[start angle=-138.65,end angle=-172.97,radius=80.07];
\draw[line width=1.32pt] (13.08,44.39) arc[start angle=130.96,end angle=100.50,radius=152.47];
\node at (66.75,8.16) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{25.93pt}{5.99pt}{Zenith}};
\node at (65.12,54.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{37.06pt}{8.05pt}{horizon}};
\node at (5.09,37.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.20pt}{7.04pt}{G}};
\node at (3.60,57.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.36pt}{7.13pt}{B}};
\node at (29.50,65.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{6.78pt}{H}};
\node[rotate=-27.33,anchor=base] at (39.92,70.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.36pt}{5.41pt}{e}};
\node[rotate=-25.76,anchor=base] at (43.83,72.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.09pt}{5.41pt}{c}};
\node[rotate=-24.44,anchor=base] at (47.15,74.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.00pt}{8.51pt}{l}};
\node[rotate=-23.32,anchor=base] at (49.99,75.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.00pt}{7.69pt}{i}};
\node[rotate=-21.84,anchor=base] at (53.79,77.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.94pt}{5.73pt}{p}};
\node[rotate=-20.29,anchor=base] at (57.81,78.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.38pt}{6.98pt}{t}};
\node[rotate=-19.1,anchor=base] at (60.91,79.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.00pt}{7.69pt}{i}};
\node[rotate=-17.78,anchor=base] at (64.39,80.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.09pt}{5.41pt}{c}};
\node[rotate=-16.1,anchor=base] at (68.88,82.25) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.97pt}{5.45pt}{a}};
\node[rotate=14.73,anchor=base] at (64.17,103.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{4.50pt}{m}};
\node[rotate=21.86,anchor=base] at (69.92,101.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.99pt}{4.56pt}{e}};
\node[rotate=26.8,anchor=base] at (73.75,99.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.74pt}{4.47pt}{r}};
\node[rotate=30.94,anchor=base] at (76.84,98.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.74pt}{6.47pt}{i}};
\node[rotate=35.69,anchor=base] at (80.21,95.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.68pt}{7.16pt}{d}};
\node[rotate=40.43,anchor=base] at (83.39,93.47) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.74pt}{6.47pt}{i}};
\node[rotate=45.09,anchor=base] at (86.30,90.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.55pt}{4.59pt}{a}};
\node[rotate=51.26,anchor=base] at (89.80,86.87) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{4.50pt}{n}};
\node[rotate=57.53,anchor=base] at (92.91,82.53) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.72pt}{4.56pt}{u}};
\node[rotate=62.79,anchor=base] at (95.14,78.65) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.51pt}{4.56pt}{s}};
\end{tikzpicture}}

Luna in ecliptica exstante, supputare \textit{angulum ecliptica et} \textit{circulo verticali} per Lunam transeunti \textit{interceptum}, cum Luna in ascendente sit.

Iubet antea \textit{latitudinem aequatam} climatis deprehendere, scilicet latitudinem loci terrestris dati $\mp$ declinationem gradus eclipticae culminantis. Quo facto formula est:
\LDisp{(\Gr{α})}{sin ang. long. $=$ cos ang. lat. $= R\,\dfrac{\text{cos latit. aequatae}}{\text{sin dist. {☾} a gr. culm.}}\,.$}

Regulam probabiliter hoc modo reperit. Sit H ascendens et Luna, G gradus eclipticae culminans; manifeste ZHG erit angulus latitudinis, cuius complementum GHB angulus longitudinis; GB altitudo gradus culminantis, quae (ob hoc ipsum cap., p. 79, et cap. XV, p. 30) est summa aut differentia complementi latitudinis \Gr{φ} urbis et declinationis \Gr{δ} gradus culminantis. In triangulo sphaerico rectangulo GBH est (cfr. p. 181, adn. 1)
\LDisp{}{sin \textit{GH} : sin \textit{GB} $=$ sin \textit{HBG} : sin \textit{GHB}.}
\LDisp{At}{sin \textit{GB} $=$ sin $\bigl[$(90° $-$ \Gr{φ}) $\pm$ \Gr{δ}$\bigr]$ $=$ cos (\Gr{φ} $\mp$ \Gr{δ}) $=$ cos latit. aequatae;}
\LDisp{ergo}{sin dist. {☾} a gr. culm. : cos lat. aeq. $= R$ : sin ang. long.,}

\noindent unde formula \Name{al-Battānī}.

[Quae Italicis litteris impressa sequuntur, falsa sunt, et ab eodem interpolatore proveniunt qui similem errorem p. 80, l. 7–9 addidit (cfr. adn. \textbf{\textit{l}}).

\Name{Ptolemaeus} hoc problema neglexerat, nam ad eius solutionem regula generalis, in adn. \textbf{\textit{k}}, p. 257 enunciata, sufficere poterat. — \textsc{Schiaparelli}.]
\ComPar{A39p}{p}{\Go{la-n81}{Pag. 81, l. 38—pag. 82, l. 4}.}{}

\textit{Angulum latitudinis} supputare cum Luna sit in meridiano et in ecliptica.

Aut regula generalis (p. 80 et adn. \textbf{\textit{k}}) est adhibenda, aut
\LDisp{(\Gr{α})}{sin ang. long. $=$ cos ang. lat. $= R\,\dfrac{\text{sin decl. gr. culm.} \times \text{cos dist. {☾} ab Ariete vel Libra}}{\text{cos decl. gr. culm.} \times \text{sin dist. {☾} ab Ariete vel Libra}}\,.$}
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (139.00,153.00);
\draw[line width=1.06pt] (68.64,83.08) circle[radius=59.47];  % the sphere
\draw[line width=1.34pt] (68.31,23.62) arc[start angle=-8.25,end angle=8.49,radius=408.51];
\draw[line width=1.16pt] (9.17,83.16) arc[start angle=106.35,end angle=73.81,radius=212.26];
\draw[line width=1.11pt] (119.12,51.66) arc[start angle=-103.21,end angle=-142.00,radius=179.06];
\draw[line width=1.09pt] (69.36,133.14) arc[start angle=92.77,end angle=167.90,radius=63.82];
\node at (66.50,17.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.24pt}{6.56pt}{A}};
\node at (125.55,49.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.47pt}{7.18pt}{G}};
\node at (66.03,66.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{7.04pt}{H}};
\node at (2.48,81.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.56pt}{6.36pt}{C}};
\node at (133.55,83.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.30pt}{6.46pt}{D}};
\node at (42.30,86.26) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{10.00pt}{5.30pt}{♈}};
\node at (66.00,97.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.70pt}{6.34pt}{E}};
\node at (30.70,108.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.54pt}{5.97pt}{L}};
\node at (12.76,119.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.33pt}{6.69pt}{F}};
\node at (74.53,130.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.40pt}{5.30pt}{K}};
\node at (70.25,148.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{6.44pt}{B}};
\node[rotate=27.21,anchor=base] at (82.18,74.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.33pt}{4.97pt}{e}};
\node[rotate=25.82,anchor=base] at (85.86,72.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.06pt}{4.97pt}{c}};
\node[rotate=24.66,anchor=base] at (88.98,71.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.98pt}{7.81pt}{l}};
\node[rotate=23.68,anchor=base] at (91.65,70.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.98pt}{7.06pt}{i}};
\node[rotate=22.38,anchor=base] at (95.21,68.49) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.91pt}{5.26pt}{p}};
\node[rotate=21.01,anchor=base] at (98.97,66.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.35pt}{6.41pt}{t}};
\node[rotate=19.97,anchor=base] at (101.88,65.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.98pt}{7.06pt}{i}};
\node[rotate=18.81,anchor=base] at (105.14,64.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.06pt}{4.97pt}{c}};
\node[rotate=17.32,anchor=base] at (109.33,63.39) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.93pt}{5.00pt}{a}};
\node[rotate=3.95,anchor=base] at (84.10,99.01) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.69pt}{5.34pt}{a}};
\node[rotate=5.12,anchor=base] at (88.57,98.65) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.12pt}{5.30pt}{e}};
\node[rotate=6.33,anchor=base] at (93.18,98.19) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.97pt}{5.47pt}{q}};
\node[rotate=7.64,anchor=base] at (98.16,97.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.87pt}{5.30pt}{u}};
\node[rotate=8.91,anchor=base] at (102.99,96.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.69pt}{5.34pt}{a}};
\node[rotate=9.95,anchor=base] at (106.95,96.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.19pt}{6.84pt}{t}};
\node[rotate=10.96,anchor=base] at (110.76,95.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.40pt}{5.30pt}{o}};
\node[rotate=12.06,anchor=base] at (114.89,94.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.86pt}{5.21pt}{r}};
\end{tikzpicture}}

\Nal{259}In \textit{Almagesto} hoc peculiare problema non consideratur. Solutio \Name{Albateniana} probabiliter auxilio theorematis \Name{Menelai} (p. 192) inventa est, iuxta Graecorum morem. Sit AEB meridianus, {♈} initium Arietis, H gradus eclipticae culminans et gradus Lunae. Ex H, tanquam polo sumpto, arcus KLC circuli maximi describatur; erunt HK, EC, KC quadrantes circulorum maximorum; ergo KL metietur angulum LHE $=$ AHG $=$ ang. latit., cum sit nunc meridianus ipse circulus verticalis. Theoremate Menelai, sinibus pro chordis positis,
\LDisp{}{$\dfrac{\sin HE}{\sin EK} = \dfrac{\sin H\text{{♈}}}{\sin \text{{♈}}L} \times \dfrac{\sin LC}{\sin KC}\,,$}
\LDisp{}{$\dfrac{\text{sin decl. gr. culm.}}{\text{cos decl. gr. culm.}} = \dfrac{\text{sin dist. {☾} ab {♈}}}{\text{cos dist. {☾} ab {♈}}} \times \dfrac{\text{sin (90°} - \text{ang. lat.)}}{R}\,.$}
\ComPar{A39q}{q}{\Go{la-n82}{Pag. 82, l. 5-8}.}{}

Locus procul dubio corruptus aut interpolatus. Quae nunc e codice et Platone colliguntur falsa sunt, scilicet arcum horizontis, ascendente et directione (azimuth) Lunae interceptum, aequari angulo latitudinis. Nam si Luna in horizonte consistat, arcus ille horizontis manifeste in nihilum redigetur, quod e contra angulo latitudinis minime continget. [Fortasse scripserat \Name{al–Battānī} angulum illum supputandum esse inter partem eclipticae a Luna ad medium Caelum progredientem et partem verticalis a Luna ad zenith; arcum horizontis inter eclipticam (vel ascendens) et verticalem, ab austro aut a septentrionibus eclipticae exstare, prout angulus latitudinis a borea aut ab austro eclipticae sit. Tamen haec restitutio summopere est dubia. — \textsc{Schiaparelli}.]
\ComPar{A39r}{r}{\Go{la-n82}{Pag. 82, l. 8-26}.}{}

\textit{Correctio distantiae zenithalis} Lunae et \textit{correctio angulorum,} cum Luna extra eclipticam sit.

I. \textit{Correctio distantiae zenithalis.} — Sit \Gr{ζ} distantia zenithalis gradus longitudinis Lunae, quae formula adn. \textbf{\textit{h}}, p. 256, cognoscitur; sit \textit{z} distantia zenithalis Lunae, \Gr{β} Lunae latitudo; regula \Name{al–Battānī} est
\LDisp{(\Gr{α})}{$\sin z = \sqrt{\sin^{2}\left[\text{\Gr{ζ}} \mp \text{arc}\left(\dfrac{\text{sin \Gr{β} sin ang. latit.}}{R}\right)\right] + \left(\dfrac{\text{sin \Gr{β} sin ang. long.}}{R}\right)^{2}}\,.$}
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (110.00,153.00);
\draw[line width=1.13pt] (64.39,59.08) -- (68.89,142.19);  % the circle of latitude EBD
\draw[line width=1.09pt] (64.39,59.08) -- (78.75,62.14);  % the perpendicular EL
\draw[line width=1.17pt] (48.82,132.10) -- (68.80,142.37);  % the perpendicular KD
\draw[line width=1.18pt] (-2.28,101.26) arc[start angle=90.81,end angle=85.47,radius=1185.12];
\draw[line width=1.10pt] (80.85,16.12) arc[start angle=12.36,end angle=50.23,radius=153.57];
\draw[line width=1.04pt] (80.85,16.13) arc[start angle=-5.12,end angle=36.00,radius=171.30];
\draw[line width=1.05pt] (80.85,16.12) arc[start angle=-16.77,end angle=27.60,radius=167.68];
\draw[line width=1.15pt] (62.48,16.04)--(62.57,19.53) (62.77,20.32)--(62.70,24.40) (63.10,26.51)--(63.18,30.60) (63.49,32.32)--(63.42,36.40) (63.57,38.34)--(63.68,42.19) (63.90,43.45)--(63.87,47.18) (64.02,48.71)--(64.25,52.23) (64.16,54.81)--(64.39,59.08);
\node at (56.04,18.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{6.55pt}{Q}};
\node at (88.31,13.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{7.29pt}{Z}};
\node at (57.55,55.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.82pt}{7.05pt}{E}};
\node at (83.24,62.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.14pt}{7.04pt}{L}};
\node at (5.25,96.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{6.01pt}{G}};
\node at (59.97,95.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{6.68pt}{B}};
\node at (103.88,93.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.95pt}{6.56pt}{A}};
\node at (27.39,107.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{5.73pt}{T}};
\node at (88.16,104.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.97pt}{6.45pt}{H}};
\node at (46.47,137.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{6.56pt}{K}};
\node at (67.71,147.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{6.93pt}{D}};
\end{tikzpicture}}

Quo modo auctor hanc formulam repererit investigemus. Eadem figura utamur quam \textit{Almag.} V, 19 (ed. Halma t. I, p. 370–72) habet; est GA ecliptica, Q eius polus, Z zenith, BE et BD duae Lunae latitudines (borealis nempe et australis, prout alterutra sumitur), B gradus longitudinis Lunae, demum ZT, ZK, ZD arcus circulorum verticalium. Ducantur arcus EL, KD perpendiculares ad ZK; erit ABZ angulus latitudinis, cuius complementum EBL angulus longitudinis.

In triangulo sphaerico rectangulo ELB ($=$ BKD) est (cfr. p. 181, adn. 1):
\LDisp{}{$\sin EL = \sin DK = \dfrac{\sin EB \times \sin EBL}{R} = \dfrac{\text{sin \Gr{β} sin ang. long.}}{R}\,.$}

\Nal{260}Si, ob parvitatem triangulorum, figuram tanquam rectilineam consideremus, debet esse ang. LEB $=$ 90° $-$ EBL $=$ 90° $-$ ang. long. $=$ ang. latit., qua re in triangulo sphaerico ELB vel BKD \textit{proxime} habetur:
\LDisp{}{$\sin BL = \sin KB = \dfrac{\sin EB \times \sin LEB}{R} = \dfrac{\text{sin \Gr{β} sin ang. latit.}}{R}\,.$}

Si Luna est borealis, ZL $=$ ZB $-$ BL $=$ \Gr{ζ} $-$ BL; si australis, ZK $=$ ZB $+$ KB $=$ \Gr{ζ} $+$ BL; ergo, ob aequationes nuper inventas, \textit{proxime} saltem erit
\LDisp{}{$\sin ZL = \sin\left[\text{\Gr{ζ}} - \text{arc}\left(\dfrac{\text{sin \Gr{β} sin ang. latit.}}{R}\right)\right],$\qquad $\sin ZK = \sin\left[\text{\Gr{ζ}} + \text{arc}\left(\dfrac{\text{sin \Gr{β} sin ang. latit.}}{R}\right)\right].$}

Adproximatio paulo maior est quam quae \textit{Almagestum} habet; ibi enim simplicius ponitur
\LDisp{}{$BL = \dfrac{\text{\Gr{β} sin ang. latit.}}{R}\,,$\qquad $EL = \dfrac{\text{\Gr{β} sin ang. long.}}{R}\,,$}
\LDisp{}{$ZL = \text{\Gr{ζ}} - \dfrac{\text{\Gr{β} sin ang. latit.}}{R}\,,$\qquad $ZK = \text{\Gr{ζ}} + \dfrac{\text{\Gr{β} sin ang. latit.}}{R}\,.$}

Restat ut ZE $=$ \Gr{ζ} supputetur. \Name{Ptolemaeus} (cfr. quoque ed. Halma t. I, p. 369–370) triangulum ZEL rectilineum ponit, invenitque
\LDisp{}{$z^{2} = \overline{ZL}^{2} + \overline{EL}^{2} = \left(\text{\Gr{ζ}} \mp \dfrac{\text{\Gr{β} sin ang. latit.}}{R}\right)^{2} + \left(\dfrac{\text{\Gr{β} sin ang. long.}}{R}\right)^{2}.$}

\Name{Al–Battānī} manifeste noluit simplices lineas rectas pro arcubus ponere; arcubus substituit eorum sinus, et tunc, triangulum ZEL tanquam rectilineum ducens, statuit:
\LDisp{}{$\sin^{2} z = \sin^{2} ZL + \sin^{2} EL = \sin^{2}\left[\text{\Gr{ζ}} \mp \text{arc}\left(\dfrac{\text{sin \Gr{β} sin ang. latit.}}{R}\right)\right] + \left(\dfrac{\text{sin \Gr{β} sin ang. long.}}{R}\right)^{2}.$}

[In resolvendo triangulo sphaerico ELZ rectangulo in L, vera formula quae \textit{z} (vel ZE) praebet est
\LDisp{}{$\cos ZE = \cos EL \cos ZL$}
\LDisp{unde oritur}{$\cos^{2} ZE = \cos^{2} EL \cos^{2} ZL$}
\LDisp{scilicet}{$1 - \sin^{2} ZE = (1 - \sin^{2} EL)\;(1 - \sin^{2} ZL)$}
\LDisp{vel etiam}{$\sin^{2} ZE = \sin^{2} EL + \sin^{2} ZL - \sin^{2} EL \sin^{2} ZL.$}
\LDisp{\Name{Al–Battānī} contra:}{$\sin^{2} ZE = \sin^{2} EL + \sin^{2} ZL\;\cdot$}

\noindent Unde patet eius sin\textsuperscript{2} ZE veritatem excedere quantitate sin\textsuperscript{2} EL sin\textsuperscript{2} ZL. Cum EB $=$ \Gr{β} summum 5° attingat, et angulus EBZ summum 23° 35′, invenitur EL summum esse 2° 0′; qua re maximus valor sin\textsuperscript{2} EL est $\dfrac{1}{821}$, radio $=$ 1 sumpto. Apud \Name{Albatenium} igitur error quantitatis sin\textsuperscript{2} ZE summum est $\dfrac{1}{821}$ sin\textsuperscript{2} ZL; et argumentatione quam referre nunc opus non est, invenio maximum errorem contingentem parallaxi altitudinis ob ZE ita imperfecte supputatum, $\dfrac{1}{1642}$ ipsius parallaxis non posse excedere, summum ergo 3″ vel 4″, etiam si exaggerata parallaxis \Name{Ptolemaei} adhibeatur cum Luna est in perigeo excentrici. Formula igitur \Name{Albateniana}, licet tantum adproximata, optime inservit. Formula rudior \Name{Ptolemaei} quoque sufficit; nam differentia inter arcus ZE, EL nunquam multum sensibilis est, et alicuius momenti fit tantum cum Luna zenith appropinquet, scilicet cum ZE haud multos gradus complectatur. Tunc e methodo \Name{Albatenii} et methodo \Name{Ptolemaei} eadem fere quantitas colligitur, cum pro sinibus possint arcus poni absque multa variatione in eo quod provenit. — \textsc{Schiaparelli}.]
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (126.00,152.00);
\draw[line width=1.11pt] (76.33,58.37) -- (89.84,143.39);  % the circle of latitude EBD
\draw[line width=1.25pt] (76.33,58.37) -- (90.36,62.01);  % the perpendicular EL
\draw[line width=1.22pt] (69.02,134.36) -- (89.95,143.08);  % the perpendicular KD
\draw[line width=1.46pt] (17.91,111.00) arc[start angle=-99.06,end angle=-98.33,radius=8371.75];
\draw[line width=1.37pt] (89.22,17.75) arc[start angle=11.17,end angle=41.40,radius=190.17];
\draw[line width=1.22pt] (89.22,17.73) arc[start angle=-8.08,end angle=27.73,radius=192.51];
\draw[line width=1.26pt] (89.23,17.76) arc[start angle=-20.26,end angle=19.70,radius=183.85];
\draw[line width=1.15pt] (69.81,17.16)--(70.60,20.98) (70.54,21.91)--(71.29,26.65) (71.75,28.10)--(72.39,32.50) (72.61,33.75)--(73.21,37.50) (73.44,39.16)--(74.21,43.17) (74.29,44.67)--(74.89,48.42) (74.93,49.52)--(75.70,54.00) (75.82,55.15)--(76.33,58.37);
\node at (62.91,19.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.31pt}{7.98pt}{Q}};
\node at (95.41,12.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{7.53pt}{Z}};
\node at (70.34,57.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.13pt}{8.37pt}{E}};
\node at (93.59,61.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{6.69pt}{L}};
\node at (23.31,102.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.71pt}{8.24pt}{G}};
\node at (76.08,96.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.90pt}{7.63pt}{B}};
\node at (119.05,89.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.85pt}{7.99pt}{A}};
\node at (48.46,111.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.28pt}{T}};
\node at (103.47,102.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.09pt}{7.76pt}{H}};
\node at (67.20,141.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.86pt}{8.22pt}{K}};
\node at (91.86,147.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.50pt}{7.41pt}{D}};
\end{tikzpicture}}

II. \textit{Correctio angulorum.} — \Name{Ptolemaeus}, l. l., angulum longitudinis correctum putat ATZ esse, vel AHZ si Luna ab austro eclipticae consistit. \Name{Al–Battānī} similiter, sed falso ut infra dicemus. Ambo postea, perperam triangulis sphaericis tribuentes proprietatem rectilineorum, faciunt
\LDisp{}{ang. long. correctus $= ATZ = ABZ - BZT,$}

\noindent \Nal{261}et, pro Luna australi,
\LDisp{}{ang. long. correctus $= AHZ = ABZ + DZK.$}

Hactenus \Name{Ptolemaeus}. \Name{Al-Battānī} supputationem \textit{variationis anguli} i. e. BZT docet hoc modo:
\LDisp{}{$\sin BZT = \dfrac{\text{sin \Gr{β} sin ang. long.}}{R}\,,$}

\noindent unde
\LDisp{(\Gr{α})}{ang. long. correctus $=$ ang. long. $\pm$ arc $\left(\dfrac{\text{sin \Gr{β} sin ang. long.}}{R}\right)$}
\LDisp{(\Gr{β})}{ang. latit. correctus $=$ ang. latit. $\pm$ arc $\left(\dfrac{\text{sin \Gr{β} sin ang. long.}}{R}\right).$}

Sed calculus quoque « variationis anguli » haud rectus est. Nam sin BZT $=$ R $\dfrac{\text{sin EL}}{\text{sin ZE}}$; qua re, ob valores horum sinuum antea repertos:
\LDisp{}{$\sin BZT = \dfrac{R\,\dfrac{\text{sin \Gr{β} cos }ABZ}{R}}{\sin z} = \dfrac{\text{sin \Gr{β} sin ang. long.}}{\sin z}$\PrMark{1}.}\PrText{1}{261}{[\Name{Ptolemaeus} per \textit{z} dividit, faciens
\LDisp{}{$\sin BZT = \dfrac{\text{\Gr{β} sin ang. long.}}{z}\,.$}

\noindent Sed \textit{z} pro sin \textit{z} ponere semper falsum est; proxime tantum fieri potest cum Luna paulum a zenith distet, ita ut sin \textit{z} haud multum a \textit{z} differat. — \textsc{Schiaparelli}.]}

Ad veritatem restituendam in hoc calculo variationis anguli oporteret igitur aliquid in l. 22–23 addere: « postea quod e divisione anguli longitudinis provenerat\PrNote{2}{261}{I. e.\quad $\dfrac{\text{sin \Gr{β} sin ang. long.}}{R}$.} rursus sume [\textit{et} \textit{in semidiametrum multiplica; productum per sinum distantiae zenithalis aequatae} \textit{Lunae divide; quod invenies}] in arcum converte; exibit variatio anguli ». Sed hanc correctionem in animo \Name{al–Battānī} habuisse vehementer dubitandum est, ut p. 262 ostendetur.

Procul dubio ad hunc angulorum correctorum calculum pertinent censurae quas \Name{Ibn} \Name{Yūnus}, introd. (ap. \Name{Caussin} p. 72) infert: « Item falsum est quod Abū ’l–‘Abbās al–Faḍl ibn Ḥātim \Name{an–Nayrīzī}\PrNote{3}{261}{Obiit circa annum 310 heg. (922-23 Chr ); \Name{Suter} nr. 88, p. 45. }, Abū ‘Abd Allāh Muḥammad ibn Ǵābir ibn Sinān \Name{al–Battānī} aliique dicunt de angulis quibus opus est ad cognoscendam parallaxim lunarem in longitudine et latitudine, in calculo eclipsium Solis; id enim ad veram cognitionem loci apparentis Lunae non ducit, cum non adhibeantur methodi quabus ad veritatem perveniatur ». Sed hae censurae (quas \Name{Caussin} perperam ad XLIV cap. al–Battānī pertinere censet) \Name{Ptolemaeum}, magis etiam quam \Name{Albatenium} attingunt; et re vera \Name{Tannery}, \textit{Recherches sur l’hist.} \textit{de l’astron. ancienne}, Paris 1893, p. 221, adn., haud paulum ob has correctiones Graecum astronomum obiurgat.

[Solutio problematis nullo modo calculum anguli in T requirit, ut \Name{Ptolemaeus} et \Name{al–Battānī} habent; verus \textit{angulus longitudinis}, qui respectu B est ZBQ, respectu Lunae E est ZEQ; hic autem facillime deducitur per proportionem sinuum, triangulo ZEB considerato. — Falsissima, ut antea dictum est, aequatio BZT $+$ ATZ $=$ ABZ, quae tantum constaret si triangula essent rectilinea. — Demum in calculo anguli ATZ ambo scriptores erraverunt. Parva tamen mutatione, supputatio \Name{Albateniana} potest satis idonee corrigi.
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (152.00,160.00);
\draw[line width=0.87pt] (90.81,68.17) -- (104.10,54.63);  % the arc EL of the parallel
\draw[line width=1.02pt] (55.25,34.21) arc[start angle=-85.21,end angle=-24.21,radius=86.20];
\draw[line width=0.91pt] (57.40,34.42) arc[start angle=-60.66,end angle=14.17,radius=86.42];
\draw[line width=1.40pt] (135.05,58.54) arc[start angle=13.19,end angle=52.39,radius=174.80];
\draw[line width=1.26pt] (91.04,68.57) arc[start angle=-73.88,end angle=-54.49,radius=116.33];
\fill (90.71,68.19) circle[radius=1.85];  % the Moon at E
\draw[line width=0.88pt] (65.58,19.57)--(64.10,22.21) (63.56,23.18)--(62.10,25.79) (61.21,27.40)--(59.80,29.93) (58.64,32.00)--(57.69,33.70) (56.93,35.08)--(55.46,37.70) (54.33,39.74)--(52.80,42.49) (52.21,43.54)--(51.13,45.48) (49.88,47.72)--(48.61,49.99);
\draw[line width=0.88pt] (46.93,53.01)--(45.95,54.77) (44.89,56.67)--(42.89,60.26) (42.20,61.50)--(40.19,65.10) (39.37,66.57)--(37.58,69.79) (36.86,71.07)--(34.44,75.42) (33.51,77.08)--(31.56,80.58) (30.89,81.78)--(29.10,85.00) (28.51,86.05)--(27.11,88.56);
\draw[line width=0.88pt] (26.00,90.55)--(23.60,94.85) (23.18,95.62)--(21.88,97.95) (20.98,99.56)--(19.57,102.08) (18.86,103.36)--(15.25,109.83);
\draw[line width=1.01pt] (65.82,19.51)--(69.14,25.88) (69.70,26.94)--(71.53,30.44) (72.78,32.84)--(74.21,35.58) (74.50,36.12)--(75.41,37.87) (76.66,40.26)--(78.14,43.09) (78.75,44.26)--(80.70,47.99) (81.09,48.73)--(82.94,52.27) (83.38,53.10)--(85.25,56.70);
\draw[line width=1.01pt] (85.87,57.87)--(87.05,60.13) (87.28,60.58)--(89.01,63.88) (89.25,64.34)--(90.28,66.32) (92.33,70.24)--(92.89,71.31) (94.71,74.78)--(96.49,78.20) (97.25,79.65)--(98.78,82.58) (98.99,82.98)--(100.37,85.62) (100.78,86.41)--(102.36,89.43);
\draw[line width=1.01pt] (103.22,91.07)--(104.30,93.14) (104.86,94.20)--(106.19,96.75) (106.50,97.34)--(108.03,100.27) (108.49,101.15)--(110.17,104.36) (110.48,104.96)--(113.02,109.82) (114.21,112.09)--(115.89,115.30) (116.65,116.75)--(118.42,120.15) (119.16,121.56)--(120.83,124.76);
\draw[line width=1.01pt] (121.42,125.88)--(124.66,132.09) (125.25,133.21)--(128.60,139.63);
\draw[line width=0.97pt] (65.26,19.77)--(68.10,22.21) (69.34,23.27)--(71.41,25.06) (72.18,25.72)--(76.11,29.11) (77.14,29.99)--(80.23,32.66) (81.01,33.33)--(83.27,35.27) (84.17,36.05)--(87.58,38.98) (89.13,40.32)--(97.51,47.54) (99.64,49.37)--(102.66,51.97);
\draw[line width=0.97pt] (103.18,52.42)--(105.20,54.16) (105.95,54.80)--(108.99,57.42) (109.82,58.13)--(112.21,60.19) (113.70,61.48)--(116.26,63.68) (117.14,64.44)--(120.01,66.91) (121.23,67.96)--(123.87,70.24) (125.09,71.29)--(129.46,75.05) (133.01,78.11)--(134.96,79.78);
\draw[line width=0.97pt] (135.72,80.43)--(139.00,83.26);
\draw[line width=1.11pt] (92.60,68.37)--(93.29,68.59) (100.86,70.95)--(104.73,72.17) (107.63,73.07)--(110.77,74.06) (112.59,74.62)--(115.62,75.57) (116.39,75.81)--(119.61,76.82) (120.81,77.20)--(122.77,77.81) (124.00,78.19)--(124.86,78.46) (126.06,78.84)--(127.74,79.36);
\draw[line width=1.11pt] (130.66,80.28)--(133.56,81.18) (134.94,81.62)--(138.80,82.82);
\draw[line width=0.90pt] (14.88,109.74)--(19.73,108.67) (20.81,108.44)--(24.63,107.60) (27.38,106.99)--(31.02,106.19) (32.92,105.77)--(36.35,105.02) (39.52,104.32)--(43.29,103.49) (45.22,103.07)--(48.58,102.33) (50.78,101.84)--(54.44,101.04) (56.58,100.57)--(59.61,99.90);
\draw[line width=0.90pt] (61.68,99.45)--(65.81,98.54) (68.99,97.84)--(71.84,97.21) (72.57,97.05)--(75.36,96.44) (77.40,95.99)--(80.14,95.39) (81.63,95.06)--(85.54,94.20) (88.72,93.50)--(92.14,92.75) (94.05,92.33)--(96.17,91.86) (100.18,90.98)--(101.92,90.60);
\draw[line width=0.90pt] (103.82,90.18)--(107.43,89.39) (110.10,88.80)--(113.29,88.10) (115.61,87.59)--(118.81,86.88) (121.25,86.35)--(124.10,85.72) (127.66,84.94)--(129.96,84.43) (132.28,83.92)--(138.27,82.60);
\draw[line width=0.93pt] (14.58,109.05)--(23.60,111.43) (26.69,112.24)--(30.02,113.12) (30.90,113.36)--(36.21,114.76) (37.77,115.17)--(41.95,116.27) (45.03,117.09)--(47.56,117.75) (49.65,118.31)--(54.51,119.59) (56.29,120.06)--(59.85,121.00) (61.02,121.31)--(65.54,122.50);
\draw[line width=0.93pt] (66.82,122.84)--(71.34,124.03) (73.63,124.64)--(77.30,125.61) (79.71,126.24)--(83.89,127.35) (85.84,127.86)--(90.47,129.08) (94.23,130.08)--(97.73,131.00) (99.48,131.46)--(102.66,132.30) (103.06,132.41)--(107.24,133.51) (108.58,133.87)--(112.53,134.91);
\draw[line width=0.93pt] (113.42,135.14)--(116.50,135.96) (118.15,136.39)--(120.98,137.14) (122.25,137.48)--(128.47,139.12);
\draw[line width=1.00pt] (142.40,60.03)--(141.86,62.91) (141.73,63.61)--(140.57,69.78) (140.40,70.71)--(139.66,74.64) (139.35,76.29)--(138.47,80.98) (138.22,82.32)--(137.34,86.99) (137.00,88.80)--(136.15,93.36) (135.78,95.30)--(135.11,98.91) (134.79,100.62)--(134.05,104.53);
\draw[line width=1.00pt] (133.56,107.17)--(132.76,111.40) (132.28,113.99)--(130.77,121.99) (130.40,124.01)--(129.62,128.15) (129.38,129.45)--(128.49,134.16) (128.13,136.06)--(127.10,141.56) (126.95,142.35)--(126.18,146.47) (125.65,149.29)--(124.93,153.13) (124.63,154.75)--(123.90,158.63);
\node at (63.79,14.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.19pt}{7.06pt}{ζ}};
\node at (48.91,35.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.01pt}{7.05pt}{Z}};
\node at (108.22,48.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{5.97pt}{L}};
\node at (131.54,54.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{6.91pt}{A}};
\node at (146.64,58.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.82pt}{5.24pt}{α}};
\node at (81.85,71.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.68pt}{8.01pt}{E}};
\node at (142.83,87.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.96pt}{8.87pt}{β}};
\node at (128.59,91.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{8.46pt}{B}};
\node at (11.03,103.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.41pt}{6.69pt}{O}};
\node at (98.91,137.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{8.00pt}{T}};
\node at (130.83,139.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{5.83pt}{τ}};
\node at (68.07,150.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.69pt}{7.54pt}{G}};
\end{tikzpicture}}

Sit AG ecliptica, Z zenith, E Luna, EB circulus latitudinis, ZB et ZT circuli verticales per B et E ducti. Loco arcus perpendicularis EL ducendi, arcus paralleli describatur, ita ut L, E pariter a Z distent; quoniam EL 2° summum attingit, licet alterum alteri arcui surrogare. — Ex centro O sphaerae ducantur tria plana quae in sphaera tres arcus vel latera trianguli \Nal{262}sphaerici ZBT determinent; in E et L tangentes \Gr{ζτ, ζβ} ducantur, quae manifeste concurrent in puncto \Gr{ζ} rectae OZ productae. Per has duas tangentes imaginemur transire planum \Gr{ζτβ}; in quod proiiciamus quadrilaterum sphaericum ELTB, cuius proiectio igitur quadrilaterum rectilineum EL\Gr{τβ} erit. Ob amborum quadrilaterorum parvitatem, anguli et latera alterius ab alterius different quantitate prorsus in hoc problemate negligenda, et pro sphaerico quadrilaterum planum considerari poterit; tunc, si loco anguli sphaerici in Z utamur angulo plano in \Gr{ζ}, verae erunt omnes Ptolemaei et al–Battānī considerationes. Differentia angulorum \Gr{ζβα, ζτα} eadem circiter erit quae inter ZBA, ZTA: differentia illa non angulus sphaericus in Z, sed planus in \Gr{ζ} erit, quo pro Z posito quantitas satis bona et veritati proxima colligetur. Angulus in \Gr{ζ} est R $\dfrac{\text{EL}}{\text{\Gr{ζ}L}}$; manifeste \Gr{ζ}L $=$ tg ZL $=$ tg ZE $=$ tg \textit{z}; ergo \textit{proxime}
\LDisp{}{ang. \Gr{ζ} $= R\,\dfrac{EL}{\text{tg}\,z} = \dfrac{\text{sin \Gr{β} sin ang. long.}}{\text{tg}\,z} = \dfrac{\cos z\ \text{sin \Gr{β} sin ang. long.}}{R \sin z}\,.$}

\noindent Qua re regula \Name{Albateniana} fiet vera, si locus p. 82, l. 22–23 ita restituatur: « postea quod e divisione anguli longitudinis provenerat rursus sume [\textit{et in cosinum distantiae zenithalis aequatae Lunae multiplica; productum per sinum eiusdem distantiae divide;} \textit{quod invenies}] in arcum converte; exibit variatio anguli ».

Itaque \Name{Ptolemaeus} et \Name{al–Battānī} culpam negligentiae vitavissent si in calculis suis angulo \Gr{ζ} (loco anguli Z) et arcus L\Gr{ζ} tangente (loco arcus LZ) usi essent. — \textsc{Schiaparelli}.]
\ComPar{A39s}{s}{\Go{la-n82}{Pag. 82, l. 27-36}.}{}

\textit{Tabulae parallaxium lunarium} in climatibus, e tabulis \Name{Theonis} sumptae.

[\Name{Theon} tabulas supputavit obliquitate eclipticae 23° 51′ sumpta, 16′ igitur maiore quam obliquitate \Name{Albateniana}. Ex hoc parva differentia in calculo parallaxis oriri debet; maximam quantitatem attingit in parallaxe latitudinis cum Luna, in Cancro et in termino boreali exstans, in circulo meridiano culminat. Tunc Luna a zenith urbis ar–Raqqah 7° $\qfrac{1}{2}$ tantum abest; parallaxis (posita parallaxe horizontali 60 minutorum) 7′ $\qfrac{1}{2}$ circiter complectitur; variatio 16′ in distantia zenithali tunc variationem 16″ circiter in parallaxe gignit, quae erat quantitas eo tempore negligenda.

Recte tamen \Name{al–Battānī} monet tabulas illas, licet commodiores supputatione directa, aliquot parvos errores gignere. Id ob varias causas. Prima diversa obliquitas qua Theon usus est. Secunda interpolationes magno faciendae intervallo 15° graduum anguli horarii, et dimidiae horae in climate datae urbis; talibus interpolationibus in accurata computatione uti non licet. Tertia demum has tabulas nonnisi cum latitudo Lunae parva sit (ut semper in eclipsibus Solis evenit) valere. — \textsc{Schiaparelli}.]
\ComPar{A39t}{t}{\Go{la-n84}{Pag. 84, l. 3-18}.}{}

[Docet nunc quando parallaxis longitudinis addenda est longitudini, quando demenda.
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (124.00,117.00);
\draw[line width=1.22pt] (63.83,61.88) circle[radius=53.56];  % the horizon
\draw[line width=1.15pt] (63.56,8.32) -- (63.06,115.43);  % the meridian
\draw[line width=0.97pt] (63.32,60.16) -- (75.53,84.54);  % the vertical circle ZN
\draw[line width=1.27pt] (25.22,98.99) arc[start angle=88.90,end angle=26.79,radius=101.66];
\draw[line width=1.24pt] (63.50,21.40) arc[start angle=170.06,end angle=167.82,radius=1638.16];
\node at (57.86,20.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.90pt}{7.04pt}{P}};
\node at (120.64,39.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.26pt}{6.56pt}{A}};
\node at (57.38,59.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{7.29pt}{Z}};
\node at (56.10,87.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{7.87pt}{M}};
\node at (78.47,87.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{8.33pt}{N}};
\node at (17.83,101.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.71pt}{6.58pt}{D}};
\end{tikzpicture}}

Manifeste parallaxis inter ascendens et nonagesimum\PrNote{1}{262}{Appellatur \textit{nonagesimus} punctum eclipticae quod ab ascendente 90° distat; est punctum eclipticae omnium altissimum supra horizontem. } longitudinem auget, inter nonagesimum\Nal{263} et descendens longitudinem minuit. At nonagesimus in meridiano non est nisi quando initium Cancri et initium Capricorni culminant; aliter ecliptica collocata, nonagesimus ab ortu vel ab occasu meridiani consistit, et, iuxta diversa climata, eius angulus horarius 1 horae vel magis etiam esse potest. In tabulis parallaxium \Name{Theonis} semper igitur investigare oportet quo loco parallaxes positivae (in longitudine) desinant et negativae incipiant.

Sit Z zenith, AD ecliptica, A ascendens, D descendens, N nonagesimus, M medium Caelum; si Luna inter M et N reperitur, est in horis orientalibus, attamen, ob parallaxim. in occasum declinat et parallaxis longitudinis negativa fit. Res contraria evenire potest cum N ab occasu sit meridiani. Angulus horarius puncti N, nempe (quoniam P est polus) angulus ZPN, horam excedit interdum in climatibus quae tabulae \Name{Theonis} complectuntur; duas horas attingere potest in climatibus borealioribus.
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (195.00,90.00);
\draw[line width=1.05pt] (19.47,48.58) -- (184.41,46.70);  % the line DA
\draw[line width=0.97pt,line join=round] (21.15,78.12) -- (21.65,78.06) -- (22.15,78.06) -- (22.65,78.00) -- (23.15,77.88) -- (23.65,77.78) -- (24.15,77.64) -- (24.65,77.52) -- (25.15,77.46) -- (25.65,77.28) -- (26.15,77.10) -- (26.65,77.04) -- (27.15,76.90) -- (27.65,76.72) -- (28.15,76.55) -- (28.65,76.38) -- (29.15,76.26) -- (29.65,76.14) -- (30.15,76.02) -- (30.65,75.90) -- (31.15,75.78) -- (31.65,75.72) -- (32.15,75.60) -- (32.65,75.48) -- (33.15,75.36) -- (33.65,75.30) -- (34.15,75.24) -- (34.65,75.18) -- (35.15,75.10) -- (35.65,75.00) -- (36.15,74.94) -- (36.65,74.82) -- (37.15,74.76) -- (37.65,74.70) -- (38.15,74.64) -- (38.65,74.54) -- (39.15,74.40) -- (39.65,74.34) -- (40.15,74.28) -- (40.65,74.22) -- (41.15,74.10) -- (41.65,74.04) -- (42.15,73.92) -- (42.65,73.80) -- (43.15,73.74) -- (43.65,73.68) -- (44.15,73.50) -- (44.65,73.38) -- (45.15,73.32) -- (45.65,73.14) -- (46.15,73.02) -- (46.65,72.90) -- (47.15,72.78) -- (47.65,72.72) -- (48.15,72.54) -- (48.65,72.36) -- (49.15,72.24) -- (49.65,72.12) -- (50.15,71.98) -- (50.65,71.82) -- (51.15,71.70) -- (51.65,71.52) -- (52.15,71.46) -- (52.65,71.28) -- (53.15,71.12) -- (53.65,70.92) -- (54.15,70.74) -- (54.65,70.64) -- (55.15,70.51) -- (55.65,70.34) -- (56.15,70.17) -- (56.65,70.02) -- (57.15,69.90) -- (57.65,69.72) -- (58.15,69.54) -- (58.65,69.36) -- (59.15,69.18) -- (59.65,68.94) -- (60.15,68.82) -- (60.65,68.58) -- (61.15,68.46) -- (61.65,68.40) -- (62.15,68.26) -- (62.65,68.12) -- (63.15,67.86) -- (63.65,67.74) -- (64.15,67.50) -- (64.65,67.38) -- (65.15,67.28) -- (65.65,67.06) -- (66.15,66.84) -- (66.65,66.72) -- (67.15,66.54) -- (67.65,66.36) -- (68.15,66.18) -- (68.65,66.06) -- (69.15,65.94) -- (69.65,65.82) -- (70.15,65.58) -- (70.65,65.46) -- (71.15,65.26) -- (71.65,65.00) -- (72.15,64.74) -- (72.65,64.62) -- (73.15,64.38) -- (73.65,64.14) -- (74.15,63.90) -- (74.65,63.70) -- (75.15,63.54) -- (75.65,63.30) -- (76.15,63.06) -- (76.65,62.88) -- (77.15,62.64) -- (77.65,62.46) -- (78.15,62.22) -- (78.65,61.98) -- (79.15,61.74) -- (79.65,61.56) -- (80.15,61.30) -- (80.65,61.08) -- (81.15,60.78) -- (81.65,60.60) -- (82.15,60.36) -- (82.65,60.18) -- (83.15,59.99) -- (83.65,59.74) -- (84.15,59.49) -- (84.65,59.24) -- (85.15,58.99) -- (85.65,58.86) -- (86.15,58.62) -- (86.65,58.34) -- (87.15,57.96) -- (87.65,57.72) -- (88.15,57.42) -- (88.65,57.24) -- (89.15,56.98) -- (89.65,56.66) -- (90.15,56.40) -- (90.65,56.10) -- (91.15,55.86) -- (91.65,55.56) -- (92.15,55.14) -- (92.65,54.82) -- (93.15,54.48) -- (93.65,54.12) -- (94.15,53.76) -- (94.65,53.40) -- (95.15,53.04) -- (95.65,52.60) -- (96.15,52.20) -- (96.65,51.72) -- (97.15,51.42) -- (97.65,51.06) -- (98.15,50.74) -- (98.65,50.40) -- (99.15,50.04) -- (99.65,49.74) -- (100.15,49.50) -- (100.65,49.20) -- (101.15,49.00) -- (101.65,48.78) -- (102.15,48.52) -- (102.65,46.89) -- (103.15,46.48) -- (103.65,46.35) -- (104.15,46.17) -- (104.65,45.95) -- (105.15,45.66) -- (105.65,45.18) -- (106.15,44.82) -- (106.65,44.52) -- (107.15,44.38) -- (107.65,44.06) -- (108.15,43.80) -- (108.65,43.50) -- (109.15,43.26) -- (109.65,42.90) -- (110.15,42.58) -- (110.65,42.30) -- (111.15,42.12) -- (111.65,41.80) -- (112.15,41.40) -- (112.65,41.00) -- (113.15,40.60) -- (113.65,40.20) -- (114.15,39.90) -- (114.65,39.60) -- (115.15,39.30) -- (115.65,39.06) -- (116.15,38.68) -- (116.65,38.26) -- (117.15,37.98) -- (117.65,37.62) -- (118.15,37.44) -- (118.65,37.02) -- (119.15,36.82) -- (119.65,36.60) -- (120.15,36.36) -- (120.65,36.06) -- (121.15,35.88) -- (121.65,35.58) -- (122.15,35.24) -- (122.65,35.00) -- (123.15,34.80) -- (123.65,34.62) -- (124.15,34.32) -- (124.65,34.08) -- (125.15,33.74) -- (125.65,33.44) -- (126.15,33.18) -- (126.65,32.94) -- (127.15,32.64) -- (127.65,32.34) -- (128.15,32.04) -- (128.65,31.80) -- (129.15,31.50) -- (129.65,31.14) -- (130.15,30.84) -- (130.65,30.72) -- (131.15,30.40) -- (131.65,30.16) -- (132.15,29.88) -- (132.65,29.58) -- (133.15,29.34) -- (133.65,29.04) -- (134.15,28.74) -- (134.65,28.36) -- (135.15,28.08) -- (135.65,27.90) -- (136.15,27.66) -- (136.65,27.42) -- (137.15,27.10) -- (137.65,26.80) -- (138.15,26.58) -- (138.65,26.40) -- (139.15,26.10) -- (139.65,25.86) -- (140.15,25.74) -- (140.65,25.53) -- (141.15,25.26) -- (141.65,24.99) -- (142.15,24.73) -- (142.65,24.66) -- (143.15,24.44) -- (143.65,24.14) -- (144.15,23.88) -- (144.65,23.58) -- (145.15,23.40) -- (145.65,23.10) -- (146.15,22.96) -- (146.65,22.76) -- (147.15,22.56) -- (147.65,22.38) -- (148.15,22.14) -- (148.65,22.02) -- (149.15,21.84) -- (149.65,21.62) -- (150.15,21.36) -- (150.65,21.18) -- (151.15,20.94) -- (151.65,20.76) -- (152.15,20.52) -- (152.65,20.36) -- (153.15,20.16) -- (153.65,19.98) -- (154.15,19.80) -- (154.65,19.74) -- (155.15,19.58) -- (155.65,19.38) -- (156.15,19.14) -- (156.65,18.96) -- (157.15,18.78) -- (157.65,18.60) -- (158.15,18.34) -- (158.65,18.18) -- (159.15,18.06) -- (159.65,17.82) -- (160.15,17.64) -- (160.65,17.52) -- (161.15,17.44) -- (161.65,17.30) -- (162.15,17.10) -- (162.65,16.98) -- (163.15,16.86) -- (163.65,16.68) -- (164.15,16.38) -- (164.65,16.16) -- (165.15,15.96) -- (165.65,15.72) -- (166.15,15.54) -- (166.65,15.36) -- (167.15,15.24) -- (167.65,15.14) -- (168.15,15.12) -- (168.65,14.95) -- (169.15,14.79) -- (169.65,14.62) -- (170.15,14.52) -- (170.65,14.42) -- (171.15,14.28) -- (171.65,14.16) -- (172.15,14.04) -- (172.65,13.98) -- (173.15,13.92) -- (173.65,13.80) -- (174.15,13.74) -- (174.65,13.68) -- (175.15,13.50) -- (175.65,13.26) -- (176.15,13.12) -- (176.65,12.96) -- (177.15,12.84) -- (177.65,12.78) -- (178.15,12.66) -- (178.65,12.60) -- (179.15,12.54) -- (179.65,12.54);  % the curve of the parallaxes
\draw[line width=1.14pt] (27.69,48.03)--(27.69,52.89) (27.69,54.87)--(27.69,58.05) (27.69,59.91)--(27.69,63.09) (27.69,64.59)--(27.69,67.65) (27.69,69.51)--(27.69,72.45) (27.69,73.47)--(27.69,77.19);
\draw[line width=1.08pt] (55.71,47.67)--(55.71,51.81) (55.71,53.55)--(55.71,56.61) (55.71,57.39)--(55.71,60.45) (55.71,63.03)--(55.71,65.61) (55.71,66.99)--(55.71,70.77);
\draw[line width=1.08pt] (84.03,47.37)--(84.03,49.89) (84.03,51.27)--(84.03,53.49) (84.03,54.63)--(84.03,56.73) (84.03,57.75)--(84.03,60.03);
\draw[line width=1.08pt] (112.53,40.65)--(112.53,42.93) (112.53,44.07)--(112.53,46.29) (112.53,46.71)--(112.53,47.97);
\draw[line width=1.08pt] (141.15,24.81)--(141.15,28.53) (141.15,30.87)--(141.15,33.69) (141.15,35.43)--(141.15,37.89) (141.15,39.15)--(141.15,41.73) (141.15,43.11)--(141.15,45.33) (141.15,45.87)--(141.15,47.67);
\draw[line width=1.02pt] (169.05,14.43)--(169.05,19.41) (169.05,21.51)--(169.05,24.57) (169.05,26.43)--(169.05,29.61) (169.05,31.59)--(169.05,34.89) (169.05,36.51)--(169.05,39.21) (169.05,40.71)--(169.05,43.53) (169.05,44.67)--(169.05,47.37);
\node at (167.65,9.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.27pt}{9.42pt}{III}};
\node at (141.71,19.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.71pt}{8.94pt}{II}};
\node at (112.62,34.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.26pt}{7.03pt}{I}};
\node at (84.14,42.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.10pt}{7.18pt}{0}};
\node at (89.27,38.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.95pt}{3.77pt}{h}};
\node at (55.23,42.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{7.15pt}{1}};
\node at (59.82,38.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.09pt}{4.36pt}{h}};
\node at (28.30,42.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{7.53pt}{2}};
\node at (35.06,39.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.09pt}{4.13pt}{h}};
\node at (14.03,41.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{19.12pt}{4.95pt}{vesper}};
\node at (100.64,42.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.17pt}{7.64pt}{X}};
\node at (186.88,42.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{19.71pt}{4.09pt}{mane}};
\node at (15.57,51.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.59pt}{7.77pt}{D}};
\node at (114.16,54.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{6.79pt}{1}};
\node at (118.77,51.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.95pt}{3.89pt}{h}};
\node at (141.94,54.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{6.82pt}{2}};
\node at (147.31,50.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.23pt}{3.30pt}{h}};
\node at (166.29,53.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.50pt}{6.34pt}{3}};
\node at (171.56,50.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.53pt}{2.83pt}{h}};
\node at (182.91,54.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{6.68pt}{A}};
\node at (83.73,66.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.23pt}{7.29pt}{0}};
\node at (57.33,75.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{7.75pt}{I}};
\node at (28.82,82.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.63pt}{8.46pt}{II}};
\end{tikzpicture}}

In tabellis Cancri et Capricorni signum parallaxis longitudinis mutatur in meridiano. In reliquis tabellis oportet minimum numerum quaerere et numerum e duobus ei finitimis qui altero minor sit; inter hos punctum incidit in quo parallaxis nulla habetur. — Ut haec demonstremus, in linea AD horas scribamus, dextrorsum matutinas, sinistrorsum vespertinas. Lineae verticales I, II, III, tot millimetrorum ducantur quot sunt minuta parallaxium longitudinis correspondentium in tabella qualibet \Name{Theonis}; extremitates harum linearum lineam continuam obliquam efficient. Punctum X, in quo lineam horizontalem secat, respondet tempori quo parallaxis longitudinis nulla est. Hora cui minima parallaxis respondet manifeste est I matutina; ex ei finitimis 0, II, minima parallaxis ad horam 0 pertinet; ergo X inter I et 0 incidit, non inter I et II ut primo aspectu censeri poterat. — Interdum X inter I et II reperitur; tunc parallaxis horae I minor est parallaxe meridiei, sicut e nova figura apparet; sed regula investigandi semper eadem est. Interdum X etiam inter II et III reperitur, ut non raro evenit in tabellis septimi climatis, t. II, p. 101.
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (158.00,88.00);
\draw[line width=1.23pt] (8.03,56.49) -- (156.17,56.04);  % the horizontal line
\draw[line width=1.08pt,line join=round] (10.91,77.28) -- (11.41,77.28) -- (11.91,77.28) -- (12.41,77.22);  % the curve of the parallaxes, piece 1
\draw[line width=1.08pt,line join=round] (13.91,77.22) -- (14.41,77.28) -- (14.91,77.46) -- (15.41,77.46) -- (15.91,77.44) -- (16.41,77.34) -- (16.91,77.34) -- (17.41,77.28) -- (17.91,77.28) -- (18.41,77.28) -- (18.91,77.28) -- (19.41,77.13) -- (19.91,77.00) -- (20.41,76.87) -- (20.91,76.73) -- (21.41,76.68) -- (21.91,76.56) -- (22.41,76.46) -- (22.91,76.32) -- (23.41,76.20) -- (23.91,76.20) -- (24.41,76.08) -- (24.91,75.96) -- (25.41,75.90) -- (25.91,75.78) -- (26.41,75.60) -- (26.91,75.42) -- (27.41,75.36) -- (27.91,75.24) -- (28.41,75.06) -- (28.91,75.06) -- (29.41,74.94) -- (29.91,74.82) -- (30.41,74.70) -- (30.91,74.56) -- (31.41,74.40) -- (31.91,74.34) -- (32.41,74.22) -- (32.91,74.10) -- (33.41,73.98) -- (33.91,73.86) -- (34.41,73.86) -- (34.91,73.80) -- (35.41,73.68) -- (35.91,73.40);  % the curve of the parallaxes, piece 2
\draw[line width=1.08pt,line join=round] (37.41,72.68) -- (37.91,72.54) -- (38.41,72.48) -- (38.91,72.42) -- (39.41,72.30) -- (39.91,71.94) -- (40.41,71.94) -- (40.91,71.76) -- (41.41,71.46) -- (41.91,71.34) -- (42.41,71.16) -- (42.91,70.98) -- (43.41,70.76) -- (43.91,70.50) -- (44.41,70.20) -- (44.91,69.90) -- (45.41,69.72) -- (45.91,69.58) -- (46.41,69.38) -- (46.91,69.12) -- (47.41,68.88) -- (47.91,68.73) -- (48.41,68.40) -- (48.91,68.07) -- (49.41,67.73) -- (49.91,67.40) -- (50.41,67.24) -- (50.91,66.84) -- (51.41,66.54) -- (51.91,66.28) -- (52.41,65.84) -- (52.91,65.46) -- (53.41,65.22) -- (53.91,64.92) -- (54.41,64.56) -- (54.91,64.22) -- (55.41,63.90) -- (55.91,63.66) -- (56.41,63.30) -- (56.91,63.00) -- (57.41,62.64) -- (57.91,62.36) -- (58.41,62.00) -- (58.91,61.62) -- (59.41,61.26) -- (59.91,60.84) -- (60.41,60.54) -- (60.91,60.14) -- (61.41,59.76) -- (61.91,59.34) -- (62.41,58.92) -- (62.91,58.62) -- (63.41,58.26) -- (63.91,57.94) -- (64.41,57.74) -- (64.91,57.60) -- (65.41,56.90) -- (65.91,55.31) -- (66.41,54.96) -- (66.91,54.79) -- (67.41,54.45) -- (67.91,53.94) -- (68.41,53.52) -- (68.91,53.04) -- (69.41,52.56) -- (69.91,52.08) -- (70.41,51.50) -- (70.91,51.06) -- (71.41,50.46) -- (71.91,49.98) -- (72.41,49.50) -- (72.91,48.88) -- (73.41,48.34) -- (73.91,47.70) -- (74.41,47.28) -- (74.91,46.86) -- (75.41,46.47) -- (75.91,45.85) -- (76.41,45.24) -- (76.91,44.64) -- (77.41,44.03) -- (77.91,43.60) -- (78.41,43.32) -- (78.91,42.92) -- (79.41,42.50) -- (79.91,42.00) -- (80.41,41.58) -- (80.91,41.16) -- (81.41,40.86) -- (81.91,40.44) -- (82.41,40.12) -- (82.91,39.78) -- (83.41,39.48) -- (83.91,39.18) -- (84.41,38.82) -- (84.91,38.48) -- (85.41,38.14) -- (85.91,37.80) -- (86.41,37.50) -- (86.91,37.26) -- (87.41,36.90) -- (87.91,36.64) -- (88.41,36.22) -- (88.91,35.88) -- (89.41,35.64) -- (89.91,35.34) -- (90.41,35.10) -- (90.91,34.78) -- (91.41,34.46) -- (91.91,34.14) -- (92.41,33.90) -- (92.91,33.66) -- (93.41,33.42) -- (93.91,33.10) -- (94.41,32.78) -- (94.91,32.52) -- (95.41,32.28) -- (95.91,31.92) -- (96.41,31.68) -- (96.91,31.34) -- (97.41,30.98) -- (97.91,30.72) -- (98.41,30.60) -- (98.91,30.30) -- (99.41,30.12) -- (99.91,29.74) -- (100.41,29.52) -- (100.91,29.28) -- (101.41,29.10) -- (101.91,28.86) -- (102.41,28.68) -- (102.91,28.56) -- (103.41,28.44) -- (103.91,28.19) -- (104.41,27.92) -- (104.91,27.66) -- (105.41,27.40) -- (105.91,27.24) -- (106.41,27.12) -- (106.91,26.88) -- (107.41,26.70) -- (107.91,26.46) -- (108.41,26.34) -- (108.91,26.20) -- (109.41,25.98) -- (109.91,25.86) -- (110.41,25.62) -- (110.91,25.38) -- (111.41,25.26) -- (111.91,25.08) -- (112.41,24.96) -- (112.91,24.72) -- (113.41,24.60) -- (113.91,24.48) -- (114.41,24.36) -- (114.91,24.16) -- (115.41,24.08) -- (115.91,23.94) -- (116.41,23.76) -- (116.91,23.64) -- (117.41,23.58) -- (117.91,23.50) -- (118.41,23.28) -- (118.91,23.22) -- (119.41,22.98) -- (119.91,22.86) -- (120.41,22.86) -- (120.91,22.78) -- (121.41,22.64) -- (121.91,22.50) -- (122.41,22.38) -- (122.91,22.26) -- (123.41,22.20) -- (123.91,22.08) -- (124.41,22.04) -- (124.91,21.90) -- (125.41,21.84) -- (125.91,21.72) -- (126.41,21.66) -- (126.91,21.54) -- (127.41,21.48) -- (127.91,21.48) -- (128.41,21.36) -- (128.91,21.36) -- (129.41,21.30) -- (129.91,21.16) -- (130.41,21.08) -- (130.91,20.94) -- (131.41,20.94) -- (131.91,21.00) -- (132.41,21.02) -- (132.91,20.94) -- (133.41,20.87) -- (133.91,20.80) -- (134.41,20.76) -- (134.91,20.76) -- (135.41,20.64) -- (135.91,20.40) -- (136.41,20.40) -- (136.91,20.40) -- (137.41,20.22) -- (137.91,20.16) -- (138.41,20.10) -- (138.91,20.02) -- (139.41,19.98) -- (139.91,19.98) -- (140.41,19.80) -- (140.91,19.74) -- (141.41,19.74) -- (141.91,19.68) -- (142.41,19.68) -- (142.91,19.68) -- (143.41,19.68) -- (143.91,19.68) -- (144.41,19.62) -- (144.91,19.56) -- (145.41,19.52) -- (145.91,19.50) -- (146.41,19.32) -- (146.91,19.26) -- (147.41,19.26);  % the curve of the parallaxes, piece 3
\draw[line width=1.25pt] (20.09,56.01)--(20.09,61.29) (20.09,63.63)--(20.09,67.89) (20.09,68.79)--(20.09,72.33) (20.09,72.75)--(20.09,77.43);
\draw[line width=1.25pt] (48.95,55.89)--(48.95,59.73) (48.95,61.11)--(48.95,64.77) (48.95,65.67)--(48.95,68.49);
\draw[line width=1.25pt] (76.61,44.55)--(76.61,53.13) (76.61,54.51)--(76.61,56.73);
\draw[line width=1.25pt] (104.51,27.39)--(104.51,31.65) (104.51,34.47)--(104.51,37.29) (104.51,39.27)--(104.51,43.65) (104.51,45.63)--(104.51,48.93) (104.51,49.35)--(104.51,52.65) (104.51,53.79)--(104.51,56.67);
\draw[line width=1.25pt] (133.13,20.43)--(133.13,24.21) (133.13,26.67)--(133.13,30.81) (133.13,33.75)--(133.13,37.29) (133.13,39.03)--(133.13,42.81) (133.13,44.67)--(133.13,47.97) (133.13,48.39)--(133.13,52.17) (133.13,53.91)--(133.13,56.61);
\node at (132.10,16.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.28pt}{7.40pt}{IV}};
\node at (103.44,22.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.40pt}{7.87pt}{III}};
\node at (76.21,37.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.25pt}{7.39pt}{II}};
\node at (18.10,50.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{6.35pt}{0}};
\node at (23.61,47.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.95pt}{3.42pt}{h}};
\node at (45.53,50.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{6.20pt}{1}};
\node at (50.27,47.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.93pt}{4.60pt}{h}};
\node at (63.28,50.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.85pt}{6.69pt}{X}};
\node at (74.94,62.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{6.93pt}{2}};
\node at (80.68,60.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.07pt}{3.89pt}{h}};
\node at (102.11,63.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.81pt}{6.22pt}{3}};
\node at (108.48,60.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.34pt}{4.36pt}{h}};
\node at (131.82,63.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.27pt}{6.20pt}{4}};
\node at (137.98,60.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.34pt}{4.36pt}{h}};
\node at (47.26,74.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.14pt}{7.51pt}{I}};
\node at (18.70,83.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{7.06pt}{0}};
\end{tikzpicture}}

« \textit{Quod cum eveniat et horae} ..... ». I. e. cum contingat parallaxim longitudinis nullam fieri inter medium Caelum et unam e duobus primis finitimis horis; minus obscure dici poterat: \textit{Quod cum eveniat inter medium Caelum et unius horae distantiam ab ea} \textit{parte in qua minuta longitudinis desinunt,} [\textit{aut inter primam et secundam horam}]. \textit{minuta longitudinis} etc. Hoc praecepto docere vult quod, cum necessaria sit interpolatio inter duas parallaxes longitudinales contrarii signi, tanquam differentia duarum parallaxium non debet sumi \textit{differentia} numerorum qui minuta parallaxium indicant, sed numerorum \textit{summa.} Nam manifeste\quad $(+\,a) - (-\,b) = a + b$.

l. 30: « \textit{Idque, Deo volente, propius erit veritati si Luna in ecliptica exstiterit} ». Recte, nam si Luna extra eclipticam consistit, parallaxes hoc modo repertae possunt errore etiam 4′ et 5′ affici. — \textsc{Schiaparelli}.]
\ComHead{Ad caput XL}{A40}{\Nal{264}}{Ad caput XL.}
\ComPar{A40a}{a}{\Go{la-n84}{Pag. 84, l. 38-40}.}{}

\textit{Parallaxibus correctis} Lunae longitudinis et latitudinis, e tabulis Theonis sumptis, \textit{quantitas addenda}, quae iuxta Platonem $\qfrac{1}{18}$, iuxta cod. $\qfrac{1}{38}$ ipsarum est.

\Name{Theon}, \textit{Tables manuelles,} t. I, p. 68, ait parallaxibus e tabulis correctionis sumptis addendam esse $\qfrac{1}{20}$ ipsarum, propter parallaxim Solis. Nam tabulas parallaxium lunarium supputavit ac si de parallaxe Lunae iam parallaxim Solis detraxisset. — Si parallaxis Solis 3′ minutorum rotunde sumatur (cfr. p. 252 et 258), haec 3′ sunt decima octava pars 54′, quae, iuxta \Name{Ptolemaeum} et \Name{Albatenium}, parallaxim Lunae in primo termino (53′ 34″, cfr. tabulas t. II, p. 94) conficiunt. Ergo numerus Platonis $\qfrac{1}{18}$ bonus est.

Ob diversam obliquitatem eclipticae qua \Name{Theon} utitur, differentia sensibilis in parallaxe non oritur; cfr. p. 262, adn. \textbf{\textit{s}}.
\ComPar{A40b}{b}{\Go{la-n85}{Pag. 85, l. 1-27}.}{}

I. — \textit{Parallaxim lunarem altitudinis observationibus deprehendere} (l. 1–18).

Optime \Name{al–Battānī} docet Lunam in nonagesimo (cfr. p. 262, adn.) observare; nam tunc circulus latitudinis per centrum Lunae et nonagesimum transiens evadit circulus verticalis seu altitudinis, qua re parallaxis longitudinis in nihilum redigitur, et parallaxis latitudinis est ipsa parallaxis altitudinis.

Eadem methodo \Name{Tycho Brahe} quoque interdum usus est: « Nunc ternas alias [parallaxes] extra Meridianum observatas adiungam, quando Luna iuxta 90 Eclipticae ab Horizonte gradum erat, tunc nullam differentiam Longitudinis visae et verae insinuans, sed totam in Latitudinem vertens; collata itaque Latitudine vera facilima [sic] erit Parallaxeos investigatio »\PrNote{1}{264}{\Name{Tychonis Brahe Dani}, \textit{Astronomiae} \textit{instauratae progymnasmata}, Uraniburgi et Pragae 1610, t. I, p. 461. Cfr. quoque \Name{Riccioli}, \textit{Almagestum novum}, Bononiae 1651, t. I, p. 221. — In aliis problematibus iam \Name{Hipparchus} Lunam in nonagesimo consulto observaverat, ut parallaxim longitudinis vitaret; cfr. \textit{Almag.} V, 3 (ed. Halma t. I, 293-94, 295), et V, 5 (ed. Halma I, 304); \Name{Delambre}, \textit{Astr. anc.}, II, 188, 189, 194; et \Name{Pappi} considerationes apud \Name{Delambre}, \textit{Astr. anc.}, II, 579. }.

\Name{Ptolemaeus} V, 13 (ed. Halma t. I, p. 332–38) aliam viam secutus erat, meridianum loco nonagesimi deligens. Nam XIII die mensis athyr anni 20 Hadriani, vel 882 Nabonassaris, 5 $\qfrac{1}{2}$ $+$ $\qfrac{1}{3}$ horis aequinoctialibus post meridiem, Lunam prope tropicum Capricorni (exacte in 3° 10′ Capric.) observaverat, ut circulus latitudinis proxime fieret meridianus (\Gr{ἔγγιστα ἦν τότε τῷ} \Gr{μεσημβρινῷ}) et parallaxis altitudinis a parallaxe latitudinis non differret. Cfr. etiam \Name{Delambre}, \textit{Astron. ancienne,} II, 209 et 210.

II. — Distantia zenithali et parallaxe cognitis, \textit{distantiam Lunae a centro Terrae} supputare, radio Terrae unius partis sumpto (l. 19–27).
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (130.00,95.00);
\draw[line width=1.00pt] (4.49,81.99) -- (125.83,82.53);  % the diameter AB
\draw[line width=1.37pt] (65.49,82.26) -- (65.50,22.78);  % the vertical EZ
\draw[line width=1.20pt] (65.49,61.47) -- (103.53,35.64);  % the line FL
\draw[line width=1.29pt] (65.49,82.26) -- (103.60,35.84);  % the line EL
\draw[line width=1.44pt] (5.22,81.99) arc[start angle=-179.29,end angle=-0.18,radius=59.94];
\draw[line width=1.43pt] (44.52,82.17) arc[start angle=-179.40,end angle=-0.08,radius=20.92];
\draw[line width=1.30pt] (64.33,62.28)--(62.41,63.63) (61.92,63.97)--(59.36,65.76) (59.04,65.98)--(55.61,68.39);
\draw[line width=1.30pt] (55.69,67.93)--(56.75,69.47) (57.11,70.00)--(59.62,73.68) (59.94,74.14)--(63.70,79.65) (63.77,79.75)--(64.79,81.24);
\node at (65.91,16.92) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.97pt}{7.53pt}{Z}};
\node at (107.17,30.54) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.35pt}{8.34pt}{L}};
\node at (59.31,56.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.64pt}{8.48pt}{F}};
\node at (53.38,73.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.49pt}{6.46pt}{Q}};
\node at (65.10,87.18) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.23pt}{7.65pt}{E}};
\node at (4.28,89.02) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.42pt}{7.88pt}{A}};
\node at (123.97,89.30) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.55pt}{7.77pt}{B}};
\end{tikzpicture}}

Sit \Gr{ζ} distantia zenithalis apparens Lunae, \textit{p} summa parallaxium Solis et Lunae in circulo verticali; \textit{a} semidiametrus Terrae; \Name{al–Battānī} duas problematis solutiones praebet, quae, ob multa in codice et apud Platonem omissa, perperam in unam coaluerunt.

\Nal{265}I. Sit E centrum Terrae, F locus observationis, Z zenith, L Luna; erunt ang. ZFL $=$ \Gr{ζ}, ang. FLE $=$ \textit{p}, EL $=$ distantia geocentrica quaesita. Producatur FL usque quo in Q cum recta EQ angulum rectum efficiat. Manifeste:
\LDisp{}{$\sin FLE = R\,\dfrac{EQ}{EL}\,,$\qquad $\sin QFE = R\,\dfrac{EQ}{EF}\,,$}
\LDisp{id est}{$\sin p = R\,\dfrac{EQ}{\text{dist.}}\,,$\qquad $\sin \text{\Gr{ζ}} = R\,\dfrac{EQ}{a}\,,$}
\LDisp{unde}{distantia geocentr. $\times \sin p = a \sin \text{\Gr{ζ}}$.}

\noindent Et quoniam \textit{a} $=$ 1 sumitur, statim prior formula \Name{al–Battānī} oritur:
\LDisp{(\Gr{α})}{distantia geocentrica $= \dfrac{\sin \text{\Gr{ζ}}}{\sin p}\,.$}
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (159.00,96.00);
\draw[line width=0.94pt] (5.32,84.11) -- (152.14,84.07);  % the diameter AB
\draw[line width=1.27pt] (78.96,84.09) -- (78.86,12.01);  % the vertical EZ
\draw[line width=1.25pt] (78.92,59.68) -- (122.94,25.97);  % the line FL
\draw[line width=1.19pt] (78.96,84.09) -- (123.12,26.33);  % the line EL
\draw[line width=1.34pt] (5.99,84.12) arc[start angle=-179.50,end angle=-0.54,radius=72.74];
\draw[line width=1.20pt] (54.20,84.10) arc[start angle=-179.55,end angle=-0.48,radius=24.61];
\fill (80.00,39.37) circle[radius=0.75];  % a dot of the arc of the angle z at -88.67 deg
\fill (81.97,39.46) circle[radius=0.75];  % a dot of the arc of the angle z at -86.14 deg
\fill (84.32,39.68) circle[radius=0.75];  % a dot of the arc of the angle z at -83.11 deg
\fill (86.44,39.99) circle[radius=0.75];  % a dot of the arc of the angle z at -80.37 deg
\fill (88.78,40.45) circle[radius=0.75];  % a dot of the arc of the angle z at -77.32 deg
\fill (95.99,42.73) circle[radius=0.75];  % a dot of the arc of the angle z at -67.62 deg
\fill (97.85,43.54) circle[radius=0.75];  % a dot of the arc of the angle z at -65.02 deg
\fill (100.58,44.93) circle[radius=0.75];  % a dot of the arc of the angle z at -61.09 deg
\fill (102.96,46.34) circle[radius=0.75];  % a dot of the arc of the angle z at -57.55 deg
\fill (104.69,47.50) circle[radius=0.75];  % a dot of the arc of the angle z at -54.89 deg
\draw[line width=1.39pt] (79.96,60.47)--(82.12,62.11) (82.23,62.20)--(85.09,64.38) (85.51,64.70)--(88.26,66.80) (88.45,66.94)--(90.05,68.16);
\node at (77.92,5.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.51pt}{7.89pt}{Z}};
\node at (127.01,22.04) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.22pt}{7.63pt}{L}};
\node at (92.39,40.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{6.60pt}{z}};
\node at (72.64,55.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{8.36pt}{F}};
\node at (91.99,72.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.71pt}{6.19pt}{Q}};
\node at (7.03,89.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.83pt}{8.34pt}{A}};
\node at (78.96,89.16) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.62pt}{6.82pt}{E}};
\node at (154.30,89.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.78pt}{8.11pt}{B}};
\end{tikzpicture}}

II. [Altera regula, cuius maxima pars desideratur, procul dubio haec erat: Sit \textit{z} distantia zenithalis \textit{vera}, nempe ZEL; perpendicularis FQ ducatur; eodem quo antea pro EL modo facillime invenitur FL $= a\,\dfrac{\sin z}{\sin p}$. Ob parvitatem anguli FLE, sine errore sensibili potest QL $=$ FL $= a\,\dfrac{\sin z}{\sin p}$ statui; est autem EQ $= \dfrac{a \cos z}{R}$; ergo
\LDisp{}{distantia geocentrica $= EL = QL + EQ = a\,\dfrac{\sin z}{\sin p} + a\,\dfrac{\cos z}{R}\,.$}

\noindent Si \textit{a} $=$ 1 sumatur, et in secundo termino altitudo vera \textit{h} pro eius complemento \textit{z}, oritur altera formula \Name{al–Battānī}:
\LDisp{(\Gr{β})}{distantia geocentrica $= \dfrac{\sin z}{\sin p} + \dfrac{\sin h}{R}\,.$}

Pag. 85, l. 23–24, verba « \textit{in semidiametrum multiplica, et productum} » delenda sunt. — \textsc{Schiaparelli}.]
\ComHead{Ad caput XLI}{A41}{}{Ad caput XLI.}
\ComPar{A41a}{a}{\Go{la-n85}{Pag. 85, l. 37–39}.}{}

\textit{Novilunii cognitio} maximi est momenti apud nationes Muslimicas, non solum ob chronologiam Arabicam, sed etiam ob praecepta religionis de ieiunio mensis ramaḍān. Incipit enim cum Luna nova mensis ramaḍān apparet; cessat cum Luna nova mensis shawwāl cernitur. Oportet igitur ut Muslimi novam Lunam explorent ultima die (vicesima nona) mensis sha‘bān\PrNote{1}{265}{Qui ramaḍān praecedit. Non obliviscendum apud Muslimos diem civilem ab occasu Solis incipere.}, et, si viderint illam, ieiunium incipiant. Prima dies ramaḍān « dies dubitationis » (\textit{yawm} \textit{ash–shakk}) vocatur; in ea enim fieri potest ut, licet aer serenus sit, Luna nova maneat invisibilis, qua re incertum utrum debeant homines ieiunare an non. Hoc die elapso ieiunium semper est incipiendum, etiamsi ob aeris condiciones novilunium haud possit cerni.

Eo « dubitationis die », si in aere aliquod impedimentum sit quo Luna apparere nequeat, ieiunium incipi debet cum iudex religiosus (\textit{qāḍī}) urbis susceperit testimonium unius hominis veridici, qui asserat se novam Lunam vidisse, sive vir est, sive mulier, sive liber, sive servus\PrNote{2}{265}{Si de novilunio in fine ramaḍān et initio shawwāl agitur, necessarium est testimonium duorum virorum veridicorum. — Muslimi qui iuris doctrinam ḥanafiticam, mālikitam et ḥanbaliticam profitentur, cum quadam urbe die dubitationis testimonium unius viri iudex receperit putant « ubique terrarum » (\AR{على جميع الدنيا}) ieiunium esse agendum; quod tantum hodie in imperio Turcarum, telegraphi gra tia, re vera fit. Qui contra doctrinam shāfi‘iticam sequuntur, ieiunium tunc nonnisi in locis haud nimis longinquis agendum existimant; celeberrimus \Name{al-Ghazālī}, \textit{Iḥyā’ ‘ulūm ad-dīn}, Kahirae 1302, t I, p. 209, maximam distantiam statuit esse bidui iter (\AR{مرحلتان}).}. Si autem in aere nullum sit impedimentum, nullius recipitur testimonium, donec viderint\Nal{266} novam Lunam multi homines e quorum testimonio res certissime constet\PrNote{1}{266}{Quanta possit esse exspectatio novilunii et quam incerta res apud Muslimos, satis apparet ex \Name{al-Ǵabartī}, \textit{‘Aǵā’ib al-āthār fī ’t-tarāǵim wa} \textit{’l-akhbār}, Kahirae 1301-2 heg. (in marg. Annalium Ibn al-Athīr), t. VIII, p. 171 (ultimo die ramaḍān 1217 heg., in quo aer nubilus in Aegypto erat), et t. XII, p. 216 (ineunte mense shawwāl anni 1235 heg., in quo Lunae visus perdifficilis et magnae de apparitione disputationes). — \Name{Ibn al-Fāriḍ} poeta (m. 632 heg., 1235 Chr.) de viro quem nimius extenuaverat amor ait:
\LDisp{}{\AR{كهلال الشكّ لولا انه} \AR{أنّ عيني عينَهُ لم تتأيّ}}

\noindent « [extenuatus est] ut Luna nova dubitationis; nisi ingemuisset, oculus meus corpus eius cernere non potuisset » (\textit{Dīwān}, Kahirae 1310 heg., t. I, p. 19).}. — Nihili faciunt supputationes astronomicas novilunii, praeter paucos quosdam theologos et iurisconsultos scholae shāfi‘iticae, e quibus \Name{Ibn Surayǵ} (m. 306 heg., 918 Chr.).

\Name{Thābit ibn Qurrah}, m. 288 heg., 901 Chr., composuit epistulam « de supputanda apparitione Lunae novae »\PrNote{2}{266}{Ita titulus corrigatur apud \Name{Suter}, \textit{Die} \textit{Mathematiker}, p. 35, l. 1, et p. 36.}, cuius exemplar in Musaeo Britannico asservatur; eius methodus exponetur in fine adn. \textbf{\textit{c}}. \Name{Al–Bīrūnī}, \textit{Chron.} p. 196 text. $=$ 176–77 vers., haec scribit: « Calculus apparitionis Lunae novae est longissima et difficillima quaestio, cuius expositio longos calculos multasque tabulas requirit. De hoc sufficiunt quae in opere astronomico Muḥammad ibn Ǵābir \Name{al–Battānī}, aut in aliquo operum \Name{Ḥabash} calculatoris\PrNote{3}{266}{\Name{Ḥabash}, cod. Berol., f. 150,v.–151,v. } scripta leguntur ».
\ComPar{A41b}{b}{\Go{la-n86}{Pag. 86, l. 2-8}.}{}

Qui hoc modo errabant probabiliter erant scriptores iuris (nam apud Muslimos ritus etiam religionis, ut orandi, ieiunii agendi, peregrinandi, sunt pars iuris), aut viri qui, rudimentis aliquot astronomicis imbuti, auxilio paucorum instrumentorum quotidie in sacris aedibus horas canonicarum orationum statuunt pro diversa dierum longitudine in ea urbe, et solariis aliisque horologiis templi inspiciendis praepositi sunt. Appellantur \textit{muwaqqit} « tempora determinantes »; eorum scientia (\textit{‘ilm al–mīqāt} « scientia temporum definiendorum ») complectitur supputationem horarum temporalium et aequinoctialium, usum astrolabii et constructionem quadrantum atque solariorum.
\ComPar{A41c}{c}{\Go{la-n86}{Pag. 86, l. 17—pag. 87, l. ult}.}{}

\Name{Albatenii} theoria \textit{apparitionum vespertinarum Lunae.}

[Praeter aerem limpidum, tres condiciones auctor statuit quibus praecipue possit falx Lunae cerni tempore occasus post novilunium.
\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (86.00,163.00);
\begin{scope}\clip (55.85,82.92) circle[radius=19.25];
\clip (15.35,82.44) -- (96.35,83.01) -- (96.05,125.51) -- (15.05,124.94) -- cycle;
\draw[line width=0.84pt] (35.60,63.74) -- (76.10,63.74);
\draw[line width=0.84pt] (35.60,65.30) -- (76.10,65.30);
\draw[line width=0.84pt] (35.60,66.86) -- (76.10,66.86);
\draw[line width=0.84pt] (35.60,68.42) -- (76.10,68.42);
\draw[line width=0.84pt] (35.60,69.98) -- (76.10,69.98);
\draw[line width=0.84pt] (35.60,71.54) -- (76.10,71.54);
\draw[line width=0.84pt] (35.60,73.10) -- (76.10,73.10);
\draw[line width=0.84pt] (35.60,74.66) -- (76.10,74.66);
\draw[line width=0.84pt] (35.60,76.22) -- (76.10,76.22);
\draw[line width=0.84pt] (35.60,77.78) -- (76.10,77.78);
\draw[line width=0.84pt] (35.60,79.34) -- (76.10,79.34);
\draw[line width=0.84pt] (35.60,80.90) -- (76.10,80.90);
\draw[line width=0.84pt] (35.60,82.46) -- (76.10,82.46);
\draw[line width=0.84pt] (35.60,84.02) -- (76.10,84.02);
\draw[line width=0.84pt] (35.60,85.58) -- (76.10,85.58);
\draw[line width=0.84pt] (35.60,87.14) -- (76.10,87.14);
\draw[line width=0.84pt] (35.60,88.70) -- (76.10,88.70);
\draw[line width=0.84pt] (35.60,90.26) -- (76.10,90.26);
\draw[line width=0.84pt] (35.60,91.82) -- (76.10,91.82);
\draw[line width=0.84pt] (35.60,93.38) -- (76.10,93.38);
\draw[line width=0.84pt] (35.60,94.94) -- (76.10,94.94);
\draw[line width=0.84pt] (35.60,96.50) -- (76.10,96.50);
\draw[line width=0.84pt] (35.60,98.06) -- (76.10,98.06);
\draw[line width=0.84pt] (35.60,99.62) -- (76.10,99.62);
\draw[line width=0.84pt] (35.60,101.18) -- (76.10,101.18);
\end{scope}
\draw[line width=1.20pt,white] (57.22,83.55) -- (70.84,92.50);  % the radius LB, blank in the hatching
\draw[line width=1.03pt] (55.85,82.92) circle[radius=19.25];  % the Moon
\draw[line width=0.97pt] (10.41,151.57) -- (11.11,5.51);  % the line TS
\draw[line width=0.97pt] (55.96,82.73) -- (56.08,6.95);  % the line LE produced to S
\draw[line width=1.06pt] (10.41,151.57) -- (55.66,82.72);  % the line TL through F
\draw[line width=1.03pt] (36.60,82.59) -- (75.10,82.86);  % the diameter CD
\draw[line width=1.00pt] (55.96,82.73)--(48.78,78.01) (48.57,77.87)--(39.88,72.15);
\node at (2.02,6.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{7.07pt}{S}};
\node at (48.21,6.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.36pt}{7.07pt}{S}};
\node at (60.08,58.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.50pt}{6.93pt}{E}};
\node at (34.72,66.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{6.44pt}{A}};
\node at (60.54,77.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.06pt}{7.16pt}{L}};
\node at (29.66,83.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.92pt}{6.95pt}{C}};
\node at (80.80,80.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{7.65pt}{D}};
\node at (76.60,96.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.03pt}{B}};
\node at (44.64,106.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.54pt}{6.69pt}{F}};
\node at (10.09,158.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.29pt}{7.04pt}{T}};
\end{tikzpicture}}

I. \textit{Distantia angularis Lunae a Sole,} quae metitur magnitudinem falcis visibilis. Sit T observator in superficie Terrae, TS directio Solis, L Luna, LS recta quae Lunam Soli coniungit. Ob maximam Solis distantiam possunt TS, LS rectae parallelae censeri. Hemisphaerium Lunae illuminatum erit CED, quod determinatur plano CD perpendiculari ad TS et LS; hemisphaerium quod potest a spectatore conspici est AFB, determinatum plano AB perpendiculari ad TL; pars Lunae visibilis ad imaginem falcis erit fusus CLA, cuius amplitudo in gradibus \Nal{267}est angulus CLA $=$ STL, nempe angulus quem centra Solis et Lunae in oculo observatoris T efficiunt. — \Name{Al–Battānī} ait, datis mediis condicionibus in quibus hae observationes fiant, primo falcem lunarem visibilem esse cum angulus STL 12 sit graduum. Addit hos 12° perpaulo differre a motu medio quo Luna in die elongetur a Sole, nempe 12° 11′; id ergo circiter confirmare sententiam eorum qui dicant Lunam nonnisi 24\textsuperscript{\textit{h}} fere post veram coniunctionem conspici posse. Tanquam calculi fundamentum 12° 11′ deligit.

II. \textit{Lumen imi Caeli eo loco quo Luna tempore occasus reperitur,} quod autem determinatur profunditate Solis sub horizonte eo temporis momento. Luna et Sole in aequatore positis (quod plerumque non evenit, sed est media rerum condicio), ex observatione nuper exposita apparet eam profunditatem sufficere quotiescumque ab occasu Solis ad occasum Lunae tot minuta elapsa sint quot respondeant arcui 12° interpositi; ergo $\qfrac{4}{5}$ horae. His $\qfrac{4}{5}$ horae Luna a Sole $\qfrac{2}{5}$ gradus seu 24′ recedit; itaque si, occidente Luna, elongatio duorum luminarium 12° 11′ fuerit, occidente Sole erit 24′ minor, nempe 11° 47′. \Name{Al–Battānī} rotunde 11° 45′ scribit.

Sed quando linea duo luminaria coniungens non est ad aequatorem parallela, arcus 12° 11′ nequit esse limes apparitionis. In ipso climate urbis ar-Raqqah, linea illa potest esse fere ad horizontem parallela, ob eclipticae obliquitatem et latitudinem Lunae; interdum quoque per pendicularis fit ad horizontem. Tunc magnitudo illa non est quantitas profunditatis Solis sub horizonte, et luminis Caeli. — Itaque \Name{al–Battānī} tanquam regulam generalem statuit $\qfrac{4}{5}$ horae esse arcum paralleli solaris qui horizontem transgressus sit inter occasum Solis occasumque Lunae; ponit postea, tanquam regulam generalem, inter ambos occasus, datis mediis condicionibus, praeteriisse 12° aequatoris vel $\qfrac{4}{5}$ horae, quod, ut dixi, respondet differentiae 11° 45′ tempore occasus Solis. Tunc Solis profunditas sub horizonte fere constans erit; in climate ar–Raqqah, iuxta diversa anni tempora, inter 10° et 8° circiter variare poterit.

III. \textit{Longinquitas Lunae a Terra.} \Name{Al–Battānī} apparitionem Lunae ponit etiam ab apparenti latitudine falcis luminosae pendere; quae, aequalibus datis condicionibus, est proportionalis ad parallaxim horizontalem Lunae, et easdem variationis leges sequitur. In his variationibus supputandis considerat mutationes distantiae Lunae iuxta eius situs in epicyclo; et ponit medium statum rerum haberi cum Luna sit in distantia media, scilicet a Terra tanto distet quanto epicycli centrum, et sexagesimae partes correctionis anomaliae propter parallaxim sint 30′ in tertia columna\PrNote{1}{267}{Ita \Name{al-Battānī} p. 87, nam binas numerorum series pro duabus columnis supputat. Alioquin II; inscribitur: « Portiones longinquitatum Lunae ». } tabulae t. II, p. 89. Ponit quoque quantitates constantes 12° et $\qfrac{4}{5}$ horae (de quibus supra dixi) respondere mediae distantiae lunari.

His positis, \Name{al–Battānī} hoc modo ratiocinatur. Condicio qua Luna visibilis est provenit a tribus factoribus variabilibus, quorum alter crescendo potest deminutionem alterius compensare. Ut exemplum praebeam, si Lunae elongatio a Sole maior fuerit, falx erit proportionaliter amplior; qua re ad Lunam visibilem efficiendam minor Solis sub horizonte profunditas necessaria erit, et ea proportione poterit \textit{arcus apparitionis} fundamentalis (11° 45′) minui. Si Luna vicinior fuerit Terrae quam distantia media, magnitudo apparens proportionaliter crescet, et minor profunditas Solis erit ad apparitionem Lunae necessaria. Si demum elongatio et propinquitas\Nal{268} simul maiores fuerint, correctiones inferendae \textit{arcui apparitionis} medio in unum colligentur. — Hinc \Name{al–Battānī} regulas suas deducit, quae ita exponi possunt:

I. Die data, tempore occasus Solis deducantur e tabulis situs Solis et Lunae (in hac includenda est parallaxis), et quaeratur quanto temporis intervallo occasus situs Lunae ita supputati sequatur occasum Solis. Sit A hoc intervallum, gradibus expressum. — Manifeste si tunc Luna falcem regularem haberet, quae respondet 12° 11′ elongationis, et mediam distantiam a Terra, problema solveretur comparando A cum fundamentali apparitionis arcu 11° 45′. Luna erit eo vespere visibilis si A maior 11° 45′ fuerit.

II. Si tunc temporis elongatio Lunae a Sole differat a 12° 11′, elongatio (parallaxi inclusa) supputetur qualis apparet observatori in superficie Terrae\PrNote{1}{268}{Quod satis proxime fit ponendo hanc elongationem quasi hypotenusam trianguli rectanguli, cuius catheti sint latitudo Lunae et eius differentia longitudinis a Sole. Eos qui calculum exactiorem cupiunt \Name{al-Battānī} iubet (p. 87, l. 11-13) aliis praeceptis uti.}; eius ratio ad elongationem fundamentalem 12° 11′ supputetur. Si ratio 1 superat, arcus fundamentalis apparitionis 11° 45′ proportionaliter minuatur; si contra ratio minor 1, arcus proportione inversa augeatur. Exibit \textit{arcus apparitionis} reductus ad elongationem fundamentalem 12° 11′. Nam si vera elongatio maior est fundamentali, falx Lunae proportionaliter latior debet esse, Luna igitur visibilis sub arcu apparitionis minore. Hic arcus B ita reductus ille est qui cum numero A comparari deberet si Luna mediam distantiam a Terra occuparet.

III. At si Luna mediam distantiam non tenet, auxilio anomaliae aequatae lunaris intrandum est in tertiam\PrNote{2}{268}{Aut « secundam »; cfr. p. 267, adn. 1.} columnam tabulae t. II, p. 89, quae ad analogam reductionem parallaxis inservit; parallaxis horizontalis et amplitudo apparens falcis lunaris eadem decrescunt proportione qua distantia. Falx media respondet numero 30 columnae III, minima numero 0, maxima numero 60. Variatio 30 partium efficit $\qfrac{1}{12}$ longitudinis apparentis ipsius falcis; qua re, si \textit{n} vocetur numerus tertiae columnae respondens anomaliae datae, cum fuerit $n < 30$ falx minuetur iuxta rationem 1 ad $1 - \dfrac{1}{12}\cdot\dfrac{30 - n}{30}$; et cum $n > 30$, falx augebitur iuxta rationem 1 ad $1 + \dfrac{1}{12}\cdot\dfrac{n - 30}{30}$. Si falx est augenda (nempe si \textit{n} maior 30), eadem ratione minuatur arcus apparitionis B antea supputatus; si falx est minuenda ($n < 30$), ratione inversa augeatur arcus B. Proveniet quantitas C, quae erit \textit{arcus} correctus propter ambas variationes, elongationis scilicet et distantiae a Terra. Cum C comparandus postremo erit numerus A; si hic maior fuerit, Luna visibilis erit in caelo sereno et puro; si A minor, diem posterum exspectare oportebit.

Tota haec theoria ingeniosissime et elegantissime condita est. Proportiones equidem quibus nititur haud ita simplices fortasse sunt ut auctor ponit; exempli gratia non est certum duplicatione amplitudinis falcis arcum apparitionis fieri dimidium absque eo quod visibilitas Lunae mutetur. Tamen hodie etiam difficillimum est melius facere; et multis observationibus opus foret ad veras rationes, quibus necesse est uti, bene determinandas. — \textsc{Schiaparelli}.]

\Name{Al–Farghānī} cap. XXV, ed. Golii p. 93–96, ait Lunam novam post coniunctionem conspici cum 12° circiter aequatoris a Sole iam distet, elapso nempe nychthemero fere a coniunctione\PrNote{3}{268}{Haec iam ante Arabum aetatem \Name{Indi} cognoscebant; cfr. \textit{Sūrya-Siddhānta}, X, 1 (vers. \Name{Burgess-Whitney} p. 236), et \textit{Pañcasiddhāntikā} V, 1-3, pag. 38 versionis (titulum indicavi p. 206, adn. 2). In hoc libro dicitur distantia « correcta » Solis et Lunae (i. e. distantia in aequatore) 2 \textit{nāḍikā} complecti debere; ergo 48\textsuperscript{\textit{m}} $=$ 12°. }. Similiter \Name{al–Ǵaghmīnī} p. 256–57. — \Name{Ḥabash}, f. 150,v.–151,v., supputationes ab ovo incipit, nempe a correctione mediorum motuum Solis et Lunae, et « tabulam parallaxis\Nal{269} lunaris propter visionem Lunae novae » praebet; sed eius methodus ab \Name{Álbateniana} differt et multo ea imperfectior videtur. Statuit Lunam novam conspici posse cum arcus depressionis Solis sub horizonte sit 10° aut amplius; nunquam apparere cum hic arcus sit 9° aut paulo minus. Tunc quantitatem luminis Lunae hoc modo inveniri:
\LDisp{}{sin luminis {☾} $= R\,\dfrac{\text{sin differ. longit. }({☾} - {⊙})}{\sqrt{\text{sin}^{2}\ \text{latit. }{☾} + \text{sin}^{2}\ \text{differ. longit. }({☾} - {⊙})}}\,.$}

Iuvat nunc multa referre ex iis quae \Name{al–Khāzinī}, \textit{az–zīǵ as–sanǵarī}, cod. Vatic. fol. 87,r.–90,v. (tractat. IX, pars I) narrat: « \textit{Caput II:} de iis qui [in calculo novilunii] nituntur arcubus simplicibus, inter se non compositis. — Arcus, cum aliis non compositis, qui adhibentur in supputanda visione Lunae novae quatuor sunt: \textit{arcus lucis, arcus morae,} \textit{arcus depressionis, arcus altitudinis}\PrNote{1}{269}{\AR{الباب الثاني في ذكر من اعتمد على القسي المفردة}
\LArab{البسيطة. القسي المفردة المستعملة في عمل معرفة رؤية الهلال اربع احداها قوس النور والثانية قوس المكث والثالثة قوس الانحطاط}

\noindent \AR{والرابعة قوس الارتفاع}. — Ex f. 87,v.-88,r. patet arcum morae esse moram Lunae post occasum Solis, arcum depressionis depressionem Solis sub horizonte tempore occasus Lunae, arcum altitudinis altitudi nem Lunae tempore quo Sol occidit.}. — Dicunt multi e \Name{gente libri}\PrNote{2}{269}{\AR{قالت طائفة من اهل الكتاب}. \textit{Gentem libri} appellant Muslimi Christianos, Iudaeos et Ṣābios (non Sabaeos), qui a Deo revelationem scriptam acceperunt. — Hoc loco probabiliter Iudaei intelliguntur quorum calendarium est lunisolare.}: [Cum fuerit] inter 10 et 12, et amplius, Luna erit intra limites visionis et poterit cerni. — Dicunt \Name{Indi}, \Name{Sinenses} et \Name{Muḥammad ibn Mūsà al–Khuwārizmī}: Si arcus morae fuerit 12 et amplius, Luna nova conspicietur; secus non. — Dicit Aḥmad ibn ‘Abd Allāh \Name{Ḥabash} calculator: Cum fuerit Solis depressio, tempore occasus Lunae, 10° et amplius, conspicietur; secus non. Et secundum eundem auctorem narrat \Name{as–Sa‘īdī}\PrNote{3}{269}{Cod. \AR{السعدى}. Fortasse ut \Name{Suter} mihi litteris proposuit, est Muḥammad ibn Aḥmad al-–Ḥāzimī as-Sa‘īdī, ignotae hucusque aetatis, qui Almagestum in epitomem redegit; cfr. \Name{Suter}, \textit{Die} \textit{Mathem. u. Astronomen der Araber}, p. 202, nr. 520.} quod si arcus fuerit 8° $\qfrac{2}{3}$ et amplius conspicietur; si minus, non. — Dicit \Name{Kūshiyār}\PrNote{4}{269}{Floruit ineunte XI Chr. saec.; \Name{Suter}, p 83–-84, nr. 192.}: Quod verisimile duco (\AR{المعتبر عندي}) est arcum lucis 10°, arcum morae 8°, arcum altitudinis apparentis 6°, arcum depressionis 8° usque ad 7° $\qfrac{1}{2}$ complecti. Si hi arcus ita fuerint aut maiores, Luna nova erit visibilis; si minores, non. Dicit quoque: Si summa arcuum lucis et depressionis fuerit 18° vel amplius, Luna nova conspicietur ». — In III capite \Name{al–Khāzinī} docet quo modo arcus illi deprehendantur (f. 87,v.–88,r.); postea haec habet (f. 88,r.–89,r.): « \textit{Caput IV:} de principiis quibus \Name{al-Battānī} nititur (\AR{في ذكر ما اعتمد عليه البتاني}). — Inter calculos [variis arcubus] compositos (\AR{ومن المركبات}) est quod \Name{al-Battānī} memorat, qui arcu morae nititur eumque corrigit (\AR{وعدله}) duplici modo per arcum lucis. — \textit{Prior methodus.} Dicit: Nocte trigesimi diei\PrNote{5}{269}{Iuxta usum civilem Muslimorum dies ab occasu Solis incipit; nox igitur diem praecedit. } mensis Arabici verum locum Solis et Lunae determinemus (\AR{قوّمنا النيرين}) tempore occasus Solis; locum Lunae in longitudine et latitudine corrigamus (\AR{عدلنا}), et deprehendamus arcum lucis et arcum morae tunc exstantes. Arcum lucis observemus; si 12° $\qfrac{1}{6}$ fuerit, arcus medius apparitionis, qui 11° 45′ complectitur, iam erit aequatus. Si arcus lucis maior aut minor fuerit 12° 10′, ad eum debebimus arcum medium apparitionis, seu 11° 45′, corrigere. Aequatio haec est: differentiam sumamus inter arcum lucis repertum et 12° 10′, et cum hac differentia intrando in primam tabulam aequationis visionis ab \Name{al–Battānī} confectam, gradus et minuta ei respondentia accipiamus, quae servabimus quia nondum erunt aequata. Postea in eandem tabulam cum anomalia Lunae [aequata] etiam intrando, sumamus minuta proportionalia (\AR{دقائق النسب}), quae erunt crescentia aut decrescentia prout differentia antea sumpta fuerit super 12° 10′ crescens\Nal{270} aut ab his decrescens. Minuta proportionalia reperta multiplicemus in [gradus et minuta] servata; productum per 60 dividamus; exibit \textit{aequatio,} quam addamus arcui medio apparitionis (scilicet 11° 45′) si differentia erat decrescens, aut de arcu 11° 45′ demamus si differentia crescens erat. Proveniet \textit{arcus apparitionis correctus} (\AR{قوس الرؤية المصححة}). Si arcus morae fuerit huic arcui apparitionis correcto aequalis aut maior, Luna nova apparebit; si minor non. — \textit{Altera eius} [Albatenii] \textit{methodus.} Dicit: Locum verum Solis et Lunae nocte trigesimi diei mensis Arabici determinemus, atque ambos arcus lucis et morae tunc exstantes. Si arcus lucis 13° 40′ fuerit, arcus medius apparitionis, qui 10° 50′ complectitur, iam erit aequatus. At si arcus lucis maior aut minor fuerit quam 13° 40′, ad eum debebimus arcum apparitionis corrigere. Correctio haec est: Differentiam inter arcum lucis inventum et 13° 40′ sumamus; cum ea in secundam tabulam \Name{Albatenianam} aequationis visionis intrando, gradus et minuta ei respondentia accipiamus et servemus. Postea cum anomalia aequata [Lunae] in eandem secundam tabulam intrando, sumamus minuta proportionalia ei respondentia; erunt crescentia aut decrescentia prout ad arcum lucis inventum aut ad arcum 13° 40′ differentia pertinebat. Ea in [gradus minutaque] servata multiplicemus; productum per 60 dividamus; prodibit \textit{aequatio generalis} (\AR{تعديل مطلق}), quae erit in gradus ascensionum convertenda. Hoc est eam addamus gradui cum quo Luna occidit, si differentia ad arcum 13° 40′ pertinuerit; ascensionem obliquam nadir gradus ita provenientis sumamus, et ascensionem nadir gradus cum quo Luna occidit; minorem de maiore demamus; proveniet \textit{aequatio aequata} (\AR{التعديل المعدل}). Eam addamus 10° 50′, si differentia ad arcum 13° 40′ pertinebat, aut de 10° 50′ demamus si ad arcum lucis spectabat; proveniet \textit{arcus apparitionis} \textit{correctus.} Postea si arcus morae fuerit arcui correcto apparitionis aequalis aut maior, Luna nova conspicietur; si minor, non apparebit ».

Exponit postea methodum Thābit ibn Qurrah (f. 89,r.–v.): « \textit{Caput V: de eo quod memorat} \Name{Thābit ibn Qurrah} al–Ḥarrānī\PrNote{1}{270}{Cfr. p. 266, sub fine adn. \textbf{\textit{a}}.}, qui arcum depressionis aequat per arcum lucis. Dicit: Locum verum Solis et Lunae determinemus (\AR{قومنا النيرين}) tempore occasus Lunae, nocte trigesimi\PrNote{2}{270}{Cfr. p. 269, adn. 5.} diei mensis Arabici; item cognoscamus arcus lucis, morae, depressionis, nec non distantiam Lunae a loco incidentiae perpendicularis (sive catheti) lucis (\AR{مسقط عمود النور})\PrNote{3}{270}{Ut ex fol. 87,r., apparet, supputatur formula:
\LDisp{}{cos dist. {☾} a perpendic. lucis $= \dfrac{\text{cos arcus lucis}}{R\ \text{cos depress. Solis}}\,.$} }. — \textit{Sectio:} de limitibus totalibus (\AR{في الحدود الكلية}), e tabula [sumendis]. Cum eos quaerimus, in tabulam limitum visionis, a \Name{Thābit} confectam, cum anomalia Lunae intremus, et sumamus quod ei respondet ex arcubus totalibus generalibus (\AR{المطلقة}), [scilicet] arcu lucis, aequatione, extremo distantiae; haec omnia separatim servemus. — \textit{Sectio:} de consideratione facienda (\AR{في الاعتبار}). Arcum lucis calculo repertum observemus; si fuerit minor arcu lucis e tabula sumpto, ne speremus visionem Lunae ob parvitatem luminis in corpore Lunae; si aequalis fuerit extremo distantiae aut maior, Luna conspicietur die ante Solis occasum, nec erunt necessariae supputationes; demum si fuerit maior arcu lucis e tabula sumpto, sed minor extremo distantiae, necessaria erit aequatio. — \textit{Sectio:} de arcu lucis corrigendo. Si eum corrigere voluerimus, complementum arcus distantiae Lunae a loco incidentiae perpendicularis lucis multiplicabimus in arcum lucis e tabula sumpto; productum per 360 dividemus; proveniet \textit{depressio correcta,} quam seorsum servabimus. Differentiam inter arcum lucis repertum [observatione] et arcum lucis e tabula provenientem sumamus et in depressionem correctam multiplicemus; productum dividamus per arcum aequationis tabulae; exibit \textit{secunda aequatio.} Si differentia pertinebat ad arcum lucis repertum [observatione], aequationem\Nal{271} secundam dememus a depressione correcta; si ad arcum lucis e tabula sumptum differentia pertinebat, aequationem secundam addemus depressioni correctae. Prodibit \textit{depressio adhibenda} (\AR{الانحطاط المحصى}). — \textit{Sectio:} De consideratione rursus facienda. Si depressio Solis quam calculo invenimus tempore occasus Lunae est aequalis depressioni adhibendae aut maior, Luna nova conspicitur; si minor, non conspicitur ».

Postremo (cap. VI, f. 89,v.-90,v.) \Name{al–Khāzinī} methodum suam docet, quam, cum sit Albatenio serior, nunc referre operis pretium non est.
\ComPar{A41d}{d}{\Go{la-n88}{Pag. 88, l. 1–34}.}{}

[« \textit{Ut nunc ad opinionem revertamur.....} ». — \Name{Al–Battānī} nunc aliam rationem eiusdem calculi ducendi exponit; iisdem nititur principiis, sed alios numeros tanquam fundamentum sumit. Ponit Lunam, in maxima distantia a Terra i. e. minima diametro apparenti praeditam, visibilem fieri cum \textit{arcus apparitionis} sit 10° 50′ et distantia angularis a Sole 13° 40′. Modo satis peregrino delectum horum numerorum explicat, dicens priorem esse \textit{minimum} qui fieri possit motum relativum Solis et Lunae in ecliptica (nempe cum Sol maximum motum horarium habeat, Luna minimum); alterum esse motum relativum \textit{maximum,} cum Sol quam tardissime, Luna quam celerrime moveatur. Sed quomodocumque res sit, condicio rerum his numeris repraesentata haud multum differt a condicione in praecedenti solutione delecta. Iuxta quae antea posuerat invenitur 11° 45′ $\dfrac{13}{12}\cdot\dfrac{\text{12° 11′}}{\text{13° 40′}} =$ 11° 21′ $=$ \textit{arcus apparitionis} respondens maximae distantiae lunari et elongationi 13° 40′. Nunc pro 11° 21′ al–Battānī 10° 50′ tantum ponit; differentia parvi momenti est, attamen iuxta novum calculum interdum Luna nova potest visibilis iudicari in condicionibus in quibus iuxta priorem calculum apparere nequibat. — Regula autem supputationis eadem est quae casus praecedentis, hoc tantum excepto quod in ratione ducenda distantiae Lunae a Terra tanquam fundamentum illius rationis sumitur distantia maxima pro media, et consequenter est operandum. — \textsc{Schiaparelli}.]
\ComPar{A41e}{e}{\Go{la-n89}{Pag. 89, l. 31–32}.}{}

[« \textit{Spatium inter duos arcus est novae Lunae imago} ». — Constructio auctoris inclinationem lineae cornuum respectu eclipticae satis exacte praebet, eo usque saltem quo differentia longitudinis inter Solem et Lunam non fiat multo maior differentia quae solet primae apparitionis die haberi. Animadvertendum etiam est GT esse \textit{veram latitudinem fusi} lunaris visibilis, non latitudinem \textit{falcis} quae fuso multo subtilior est, nam ibi superficies lunaris sub magna obliquitate conspicitur. Hoc modo intelligenda sunt verba « est novae Lunae imago ». Melius infra p. 90, l. 18–19: « Linea TG erit ..... quantitas digitorum lucis lunaris ». — \textsc{Schiaparelli}.]
\ComPar{A41f}{f}{\Go{la-n91}{Pag. 91, l. 11 et seqq}.}{}

I. \textit{Horizontis locum e quo Luna nova apparebit} cognoscere.
\LFig{\begin{tikzpicture}[x=0.9871pt,y=-0.9871pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (210.00,187.50);
\draw[line width=1.32pt] (138.43,78.72) circle[radius=58.89];  % the horizon ABCD
\draw[line width=1.32pt] (39.03,159.70) circle[radius=25.85];  % the astrolabe
\draw[line width=1.13pt] (138.33,19.83) -- (138.32,137.60);  % the meridian AC
\draw[line width=1.31pt] (79.55,78.47) -- (197.32,78.56);  % the line BD
\draw[line width=1.17pt] (184.14,41.60) -- (19.01,176.06);  % the line GEKM
\draw[line width=1.21pt] (22.69,139.66) -- (55.53,179.59);  % the diameter TS
\draw[line width=1.30pt] (79.54,78.79) arc[start angle=-140.68,end angle=-38.44,radius=75.64];
\draw[line width=1.22pt] (175.25,48.85) arc[start angle=1.11,end angle=59.38,radius=75.27];
\node at (136.64,12.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.36pt}{9.09pt}{A}};
\node at (188.51,39.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{9.57pt}{G}};
\node at (171.12,44.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.14pt}{7.45pt}{F}};
\node at (133.08,45.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.51pt}{7.45pt}{L}};
\node at (176.17,66.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.02pt}{6.39pt}{H}};
\node at (132.76,71.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{8.05pt}{E}};
\node at (73.26,78.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{8.27pt}{B}};
\node at (204.78,79.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.54pt}{7.46pt}{D}};
\node at (132.41,111.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.61pt}{8.04pt}{P}};
\node at (18.70,133.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.39pt}{8.87pt}{T}};
\node at (60.23,136.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.68pt}{6.97pt}{K}};
\node at (139.28,144.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.37pt}{7.47pt}{C}};
\node at (9.06,176.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.04pt}{8.37pt}{M}};
\node at (60.35,181.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{10.03pt}{S}};
\end{tikzpicture}}

[In figura huius paginae quaedam sunt cum textu minime convenientia; et in textu ipso quaedam, Italicis litteris impressa, haud recta. Quoniam EG est circulus verticalis per Lunam F transiens eiusque directionem G in horizonte indicans, punctum H eclipticae cum Luna culminans debebit non in linea a G ad E, sed in circulo maximo qui a Luna F ad polum caelestem procedit esse. Attamen in textu codicis et Platonis linea KEHFG memoratur! Figura male descripta, et textus ad eius errores accommodatus, ut alibi quoque vidimus, \Nal{272}sunt. Veram \Name{Albatenii} imaginem eam fuisse existimo quam hoc loco describo; tunc quae p. 91 Italicis litteris sunt impressa deleri debent. Ipsum punctum H omnino est inutile. Cur Luna debeat esse \textit{australis,} et nonnisi in D haberi Libra, nescio; minus etiam intelligo cur H initium Scorpii esse debeat. — \textsc{Schiaparelli}.]

II. \Name{Al–Battānī} p. 91, l. 1, 5, 9, 11, 34, usum \textit{tuborum} in observationibus memorat, quibus, ut notum est, magna pars radiorum lucis caelestis diffusae, qui visionem perturbant, impediuntur. Haec omnium antiquissima mentio tuborum apud Arabes est; nam qui historiam opticae scripserunt nonnisi tubum cognoscunt aptatum magno sextanti, quo \Name{Naṣīr ad–dīn} \Name{aṭ–Ṭūsī} in specula Marāghensi (anno 657 heg., 1259 Chr. condita) Solem observabat; loco alhidadae (dioptrae) tubus radios solares ad divisiones sextantis ducebat.

Apud \textit{astronomos Graecos} nulla exstat tuborum mentio, si \Name{Pseudo–Plutarchi} libellus \textit{de facie in orbe Lunae} excipiatur, in quo de observanda Luna agitur. \Name{Aristoteles}, \textit{de generatione animalium,} V, 1, visionem comparat motui: « ita igitur potissimum res cernerentur longinquae, si illico ab oculo veluti fistula (\Gr{αὐλός}) quaedam porrecta usque ad rem cernendam continuaretur; sic enim nulla ex parte dissolveretur motus, qui a re visibili proficeretur. Sed cum ita non sit, quo amplius porrigitur, eo longius cernatur, necesse est ». \Name{Polybius} X, 43 seqq. memorat dioptram, duabus instructam cannis, qua \Name{Cleoxenus} et \Name{Democletus} signa a longinquis militibus facta observabant. In \textit{Talmūd} narratur \Name{Rabbī} \Name{Gamĕlī’ēl} tubum habuisse ad metiendas locorum distantias et profunditates vallium. In Europa demum \Name{Walafried} anno 825 in pago Reichenau usum tubi didicit. — Cfr. R. \Name{Wolf}, \textit{Handbuch der Astronomie, ihrer Geschichte und Litteratur,} Zürich 1890–93, t. I, p. 318––19, § 133; et S. \Name{Günther}, \textit{Das gläserlose Sehrohr im Altertum und Mittelalter,} in Bibliotheca Mathematica hrsg. von G. Eneström, Neue Folge, t. VIII, Stockholm 1894, p. 15–23.

\Name{Schiaparelli} locum mihi indicat vetustissimi libri Sinici \textit{Shù–King}\PrNote{1}{272}{Pars II, lib. 1, nr. 3 iuxta versionem Anglicam \Name{Legge} (\textit{The sacred books of the East,} t. III, Oxford 1879, p. 38-39); vel pars I, cap. 2, nr. 5 iuxta vers. Gallicam \Name{Gaubil} a G. Pauthier recognitam (\textit{Les livres sacrés de l’Orient,} Paris 1840, p. 49). Sinice et Latine apud \Name{Zottoli}, \textit{Cursus litteraturae} \textit{Sinicae,} t. III, p. 333. } inscripti, in quo de Shun rege (2255–2205 ante Chr.) haec narrantur: « Observavit gemmatam (aut gemmeam?) sphaeram et gemmis–ornatum tubum, et cognovit septem dirigentes [planetas] ». Sed e notitiis quas humanissime cl. sinologus L. \Name{Nocentini} mihi suppeditavit, patet hanc versionem non omni parte certam esse, et commentariis II saec. ante Chr. niti. Praeterea e descriptione celeberrimi interpretis Ts‘ai C‘in (1167–1230 Chr.), qui vetustioribus illis commentariis usus est, atque tubum transverse positum dicit, minime liquet utrum ad observandum stellas an potius sphaeram ipsam armillarem tubus inserviisset.
\ComHead{Ad caput XLII}{A42}{\Nal{273}}{Ad caput XLII.}
\ComPar{A42a}{a}{\Go{la-n94}{Pag. 94, l. 5–11}.}{}

[Praecepta pertinent ad secundam aequationem calculi evectionis. Si pro dupla elongatione 180° radius apparens epicycli (ergo velocitas etiam qua aequatio anomaliae crescit) augetur a 5° 1′ ad 7° 40′, quanto crescet pro dupla elongatione 2\Gr{ε}°? Manifeste $\dfrac{\text{2° 39′}}{\text{5° 1′}}\cdot\dfrac{\text{2\Gr{ε}°}}{\text{180°}}$ circiter. Eadem proportione velocitas aequationis anomaliae crescet in segmento superiore epicycli contra ordinem signorum, in segmento inferiore ad signorum ordinem (ab occasu ad ortum). Haec velocitas media horaria cum sit 33′ circumferentiae epicycli, in oculo observatoris, qui duodecies longius consistit quam centrum epicycli, subtendet arcum duodecies minorem, seu $\dfrac{\text{33′}}{\text{12}} = \text{165″}$; cuius quantitatis sumenda erit pars indicata ratione antea exposita. Ergo motus horarius apparens anomaliae in epicyclo crescet (et decrescet motus horarius Lunae in ecliptica cum Luna fuerit apogea, crescet cum fuerit perigea) quantitate horaria:
\LDisp{}{$\text{165″}\,\dfrac{\text{2° 39′}}{\text{5° 1′}}\cdot\dfrac{\text{2\Gr{ε}°}}{\text{180°}} = \dfrac{\text{33″}}{\text{18}}\cdot\dfrac{\text{159}}{\text{301}}\cdot\dfrac{\text{\Gr{ε}°}}{\text{1°}} = \dfrac{\text{5247″}}{\text{5418}}\cdot\dfrac{\text{\Gr{ε}°}}{\text{1°}}\,.$}

\noindent Coefficiens tam paulum ab unitate differt ut fere 1 sumi possit; dicemus tunc \textit{ob appropinquationem epicycli ad observatorem cum Luna extra mediam coniunctionem sit, motum} \textit{eius horarium apparentem in parte apogea epicycli tot secundis singula hora retardari} \textit{quot gradus contineantur elongatione} \Gr{ε}°; \textit{totidemque hunc motum horarium accelerari} \textit{in epicycli parte perigea.} Hic ponit \Name{Albatenius} Lunam esse prope perigeum aut apogeum epicycli; effectus in maximis aequationibus anomaliae nullus est. At manifeste auctor rudem adproximationem sufficere existimavit.

Ex iis quae diximus patet usus tabellae in parte dextera t. II, p. 88 et cur in adpendice H (pag. 150) signum correctionis dicatur negativum esse a 265° ad 95° (in segmento epicycli superiore), positivum a 95° ad 265° (in segmento inferiore). Tabella ultra 7° non procedit, quia elongatio media tempore verae coniunctionis 7° paulum excedere potest, et nunquam 8° attingit. — \textsc{Schiaparelli}.]
\ComPar{A42b}{b}{\Go{la-n95}{Pag. 95, l. 33—pag. 96, l. 2}.}{}

[Causa qua \textit{anomaliae lunari} $\qfrac{1}{6}$ + $\qfrac{1}{8}$ differentiae longitudinis adduntur.

Praecepto pag. 93, l. 38–40 et eius rudi demonstratione quam nunc praebet, \Name{al–Battānī} aliquo modo vult calculum evectionis non negligere, cum tempus coniunctionis verae aliquot horis distet a tempore mediae. Primum casuum ab Albatenio datorum ponamus, nempe tempore mediae coniunctionis locum verum Solis in ecliptica praecedere verum locum Lunae; \Gr{ε} esse differentiam longitudinis in gradibus. Luna Soli appropinquabit uno gradu singulis duabus horis fere exacte; ergo vera coniunctio eveniet fere 2\Gr{ε} horas post mediam, elongatio media (quae tempore mediae coniunctionis nulla erat) in coniunctione vera \Gr{ε} erit, at longitudo \textbf{\textit{media}} Lunae \Gr{ε} gradibus longitudinem mediam Solis \textit{excedet,} et elongatio media lunaris erit 2\Gr{ε} gradibus in ortum versus, scilicet in directione positiva.
\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (172.00,206.00);
\draw[line width=0.81pt] (86.30,109.75) circle[radius=82.20];  % the eccentric AK about O
\draw[line width=0.94pt] (36.93,43.21) circle[radius=30.64];  % the epicycle about Q
\draw[line width=0.80pt] (85.50,27.56) -- (87.24,191.94);  % the diameter AK
\draw[line width=0.89pt] (21.67,16.64) -- (86.60,130.98);  % the line RQE
\draw[line width=0.86pt] (24.18,15.35) -- (86.83,152.88);  % the line PQN
\fill (86.30,109.75) circle[radius=1.15];  % O
\fill (86.60,130.98) circle[radius=0.85];  % E
\fill (86.83,152.88) circle[radius=0.85];  % N
\fill[even odd rule] (49.89,12.72) -- (49.95,13.02) -- (50.14,13.12) -- (50.22,13.26) -- (50.88,13.60) -- (51.04,13.78) -- (51.34,13.87) -- (51.45,14.01) -- (51.82,14.10) -- (51.94,14.26) -- (52.26,14.38) -- (52.86,14.94) -- (53.26,15.10) -- (53.38,15.24) -- (53.70,15.30) -- (53.82,15.43) -- (54.22,15.51) -- (54.48,15.70) -- (54.78,16.02) -- (54.84,16.36) -- (54.34,16.48) -- (54.04,17.08) -- (54.82,17.59) -- (54.84,17.50) -- (55.44,17.46) -- (55.56,17.62) -- (56.02,17.79) -- (56.86,17.88) -- (57.36,18.12) -- (57.52,18.30) -- (57.84,18.43) -- (58.26,18.43) -- (58.50,18.18) -- (58.60,17.86) -- (58.54,17.44) -- (58.36,17.20) -- (58.18,17.10) -- (58.02,16.80) -- (57.24,16.12) -- (56.94,15.70) -- (56.86,15.37) -- (56.70,15.18) -- (56.62,14.59) -- (56.44,14.32) -- (56.14,14.14) -- (55.80,14.26) -- (55.72,14.38) -- (55.68,15.16) -- (55.62,15.22) -- (55.30,15.22) -- (55.24,15.10) -- (54.84,14.94) -- (54.76,14.82) -- (53.86,14.50) -- (53.76,14.34) -- (53.55,14.28) -- (52.75,13.66) -- (52.42,13.56) -- (52.32,13.42) -- (51.82,13.18) -- (51.48,13.12) -- (51.10,12.70) -- (50.32,12.60) -- cycle;  % the arrow at the top, part 1
\fill[even odd rule] (44.28,8.86) -- (44.10,9.12) -- (44.22,9.64) -- (44.44,9.72) -- (44.64,9.94) -- (44.74,10.18) -- (45.18,10.60) -- (45.04,10.66) -- (44.61,11.14) -- (44.04,11.14) -- (43.75,11.22) -- (43.54,11.46) -- (43.56,12.06) -- (44.16,12.18) -- (44.82,12.10) -- (45.00,11.94) -- (45.58,11.92) -- (45.70,12.00) -- (45.42,12.10) -- (45.25,12.45) -- (45.39,12.82) -- (45.58,12.90) -- (46.78,12.88) -- (46.86,13.15) -- (46.84,13.60) -- (47.16,13.72) -- (47.61,13.56) -- (48.45,13.60) -- (48.76,13.54) -- (48.94,13.32) -- (49.00,13.12) -- (49.24,12.88) -- (49.42,12.82) -- (49.56,12.64) -- (49.75,12.60) -- (49.72,12.18) -- (49.81,11.98) -- (50.14,11.82) -- (50.16,11.26) -- (49.78,11.14) -- (49.54,11.26) -- (49.50,11.56) -- (49.42,11.68) -- (49.24,11.73) -- (48.84,11.68) -- (48.60,11.32) -- (48.48,10.50) -- (48.31,10.36) -- (47.98,9.78) -- (47.61,9.72) -- (47.38,9.84) -- (47.34,10.36) -- (47.53,10.48) -- (47.82,11.01) -- (47.82,12.06) -- (47.98,12.12) -- (48.12,12.34) -- (48.22,12.34) -- (48.52,12.76) -- (48.06,12.90) -- (47.56,12.84) -- (47.34,12.64) -- (47.10,12.16) -- (46.89,12.04) -- (47.10,11.88) -- (47.26,11.52) -- (46.84,11.08) -- (46.84,10.26) -- (46.62,9.96) -- (46.54,9.54) -- (46.42,9.48) -- (46.09,8.86) -- (45.52,8.82) -- (45.31,9.06) -- (45.04,9.00) -- (44.86,8.86) -- cycle (45.36,10.54) -- (45.78,10.12) -- (46.06,10.36) -- (46.14,10.62) -- (46.03,10.74) -- (45.72,10.78) -- (45.39,10.66) -- cycle;  % the arrow at the top, part 2
\fill[even odd rule] (11.22,70.94) -- (10.56,70.94) -- (9.96,71.28) -- (9.72,71.76) -- (9.66,72.24) -- (8.72,72.74) -- (8.46,73.40) -- (8.40,73.92) -- (8.10,74.34) -- (7.80,74.52) -- (7.64,74.40) -- (7.64,74.04) -- (7.80,73.46) -- (8.28,72.66) -- (8.48,72.44) -- (8.60,72.00) -- (9.06,71.48) -- (9.12,70.58) -- (9.02,70.32) -- (8.82,70.10) -- (8.66,70.20) -- (8.36,70.80) -- (8.40,71.34) -- (8.34,71.48) -- (7.82,71.78) -- (7.70,71.66) -- (7.68,71.48) -- (7.92,71.06) -- (7.94,70.82) -- (7.86,70.40) -- (7.80,70.34) -- (7.32,70.40) -- (7.16,70.58) -- (6.92,71.16) -- (6.84,71.64) -- (6.86,72.44) -- (7.28,72.80) -- (7.34,72.98) -- (7.16,73.40) -- (6.80,73.92) -- (6.68,74.54) -- (6.18,75.20) -- (6.06,75.14) -- (6.02,74.36) -- (6.48,73.58) -- (6.50,72.60) -- (6.48,72.48) -- (6.18,72.24) -- (5.88,72.24) -- (5.58,72.54) -- (5.36,73.50) -- (5.24,74.90) -- (5.12,75.20) -- (5.10,75.66) -- (5.16,75.92) -- (5.52,76.14) -- (5.70,76.38) -- (4.58,79.70) -- (4.34,80.10) -- (4.08,81.14) -- (3.72,82.08) -- (3.48,83.48) -- (3.30,84.00) -- (3.14,84.84) -- (3.18,85.56) -- (3.08,85.64) -- (2.82,85.62) -- (2.54,85.32) -- (2.36,84.86) -- (1.86,84.54) -- (1.62,84.50) -- (1.40,84.78) -- (1.40,85.26) -- (1.74,86.34) -- (1.86,87.30) -- (2.30,89.12) -- (2.52,89.40) -- (2.82,89.36) -- (2.94,89.24) -- (3.00,88.82) -- (3.32,88.56) -- (3.30,88.14) -- (3.02,88.16) -- (2.96,88.08) -- (3.26,88.02) -- (3.42,87.84) -- (4.02,87.54) -- (4.16,87.36) -- (4.28,86.82) -- (5.04,86.30) -- (5.94,85.28) -- (6.06,85.04) -- (6.00,84.50) -- (5.72,84.32) -- (5.46,84.32) -- (4.62,85.28) -- (4.40,85.74) -- (3.92,85.88) -- (3.50,85.68) -- (3.74,85.46) -- (3.84,85.26) -- (3.90,84.48) -- (4.10,83.88) -- (4.58,81.62) -- (4.94,81.14) -- (5.36,79.70) -- (5.90,78.26) -- (6.14,77.22) -- (6.36,76.98) -- (7.34,77.06) -- (8.06,76.52) -- (8.48,76.34) -- (8.58,76.16) -- (8.60,75.84) -- (8.36,75.66) -- (7.70,75.74) -- (7.10,76.08) -- (6.90,76.04) -- (6.84,75.78) -- (6.92,75.50) -- (7.10,75.30) -- (7.22,75.26) -- (7.82,75.36) -- (8.10,75.30) -- (9.50,74.58) -- (9.60,74.18) -- (9.38,73.98) -- (9.06,73.94) -- (9.08,73.68) -- (9.66,73.10) -- (10.40,72.62) -- (10.68,72.06) -- (10.94,71.76) -- (11.46,71.54) -- (11.42,71.16) -- cycle;  % the arrow at the left, part 1
\draw[line width=0.79pt] (59.87,31.92)--(61.00,36.08) (61.41,37.68)--(62.43,41.76) (63.01,43.88)--(64.22,48.28) (66.40,55.89)--(67.28,59.15) (67.71,60.31)--(68.67,64.72) (69.45,66.96)--(70.22,70.05) (70.83,71.98)--(71.73,75.61) (72.26,77.40)--(73.31,81.52);
\draw[line width=0.79pt] (74.20,84.99)--(75.09,88.56) (75.83,91.08)--(76.52,93.99) (77.06,95.74)--(78.12,99.49) (78.96,102.37)--(79.95,106.26) (80.76,108.92)--(81.56,112.34) (82.37,114.93)--(83.33,118.73) (83.81,120.55)--(84.67,123.62);
\node at (16.66,13.58) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.78pt}{7.60pt}{R}};
\node at (25.13,9.77) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.10pt}{7.52pt}{P}};
\node at (83.34,19.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.20pt}{6.51pt}{A}};
\node at (55.37,38.57) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.84pt}{7.07pt}{S}};
\node at (30.21,43.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.09pt}{5.14pt}{Q}};
\node at (91.86,105.41) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.87pt}{5.32pt}{O}};
\node at (91.55,129.77) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.72pt}{6.57pt}{E}};
\node at (92.00,149.96) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.11pt}{6.78pt}{N}};
\node at (88.09,199.40) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.86pt}{6.75pt}{K}};
\end{tikzpicture}}

Sit AK circulus excentricus Lunae. O centrum, E Terra, N centrum aequantis seu punctum circa quod motus centri epicycli semper uniformis apparet (cfr. p. 237), qua re EN $=$ EO. \Nal{274}Punctum S indicet directionem Solis; angulus AES sit elongatio media, cuius duplum AEQ; erit Q centrum epicycli, punctum P origo mediarum anomaliarum seu apogeum medium, R apogeum verum, PR aequatio anomaliae \textit{addenda} anomaliae mediae ut vera proveniat. Oportet demonstrare in locis propinquis coniunctioni angulum RPQ esse $\qfrac{1}{6}$ + $\qfrac{1}{8}$ $=$ $\qfrac{7}{24}$ elongationis mediae QES, vel $\qfrac{7}{48}$ duplae elongationis QEA.

Cum anguli in E, N omnes sint multum parvi, possumus noto opticae theoremate uti et affirmare angulos QEA, QNA, sub quibus arcus QA e punctis E et N cernitur, inter se esse ratione inversa distantiarum horum punctorum ab arcu; ergo QEA : QNA $=$ $=$ NA : EA, unde QEA $-$ QNA : QEA $=$ NA $-$ EA : NA, vel NQE : QEA $=$ EN : NA. Et quoniam, iuxta Ptolemaeum, si EA $=$ 60\textsuperscript{\textit{p}} sumatur est NE $=$ 10\textsuperscript{\textit{p}} 19′, et quoniam NQE $=$ RQP $=$ \textit{portio} seu aequatio argumenti, erit
\LDisp{}{aequatio argumenti $=$ dupla elongatio $\dfrac{10^{p}\,19'}{70^{p}\,19'} =$ elongatio $\dfrac{20^{p}\,38'}{70^{p}\,19'}\,.$}

\noindent Quod tanto erit veritati propius quanto minores fuerint anguli considerati; semper autem pro usu huius calculi astronomici satis exactum.

Ratio $\dfrac{20^{p}\,38'}{70^{p}\,19'}$ in numeris decimalibus 0,2934 efficit; \Name{al–Battānī} a rudiore sua supputatione $\qfrac{1}{6}$ + $\qfrac{1}{8}$ $=$ 0,2916 deducit. Concordantia optima. — \textsc{Schiaparelli}.]
\ComPar{A42c}{c}{\Go{la-n96}{Pag. 96, l. 3–9}.}{}
\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (108.00,228.00);
\begin{scope}\clip (53.36,220.62) -- (39.66,18.71) -- (40.82,18.31) -- (41.98,17.94) -- (43.16,17.61) -- (44.34,17.32) -- (45.53,17.06) -- (46.73,16.83) -- (47.94,16.64) -- (49.15,16.48) -- (50.37,16.36) -- (51.59,16.28) -- (52.81,16.23) -- (54.03,16.22) -- cycle;  % the wedge AB hatched
\draw[line width=0.59pt] (38.66,16.55) -- (55.03,16.55);
\draw[line width=0.59pt] (38.66,18.14) -- (55.03,18.14);
\draw[line width=0.59pt] (38.66,19.76) -- (55.03,19.76);
\draw[line width=0.59pt] (38.66,21.44) -- (55.03,21.44);
\draw[line width=0.59pt] (38.66,22.79) -- (55.03,22.79);
\draw[line width=0.59pt] (38.66,24.32) -- (55.03,24.32);
\draw[line width=0.59pt] (38.66,25.85) -- (55.03,25.85);
\draw[line width=0.59pt] (38.66,27.62) -- (55.03,27.62);
\draw[line width=0.59pt] (38.66,29.30) -- (55.03,29.30);
\draw[line width=0.59pt] (38.66,31.25) -- (55.03,31.25);
\draw[line width=0.59pt] (38.66,32.93) -- (55.03,32.93);
\draw[line width=0.59pt] (38.66,34.76) -- (55.03,34.76);
\draw[line width=0.59pt] (38.66,36.50) -- (55.03,36.50);
\draw[line width=0.59pt] (38.66,38.33) -- (55.03,38.33);
\draw[line width=0.59pt] (38.66,39.92) -- (55.03,39.92);
\draw[line width=0.59pt] (38.66,41.81) -- (55.03,41.81);
\draw[line width=0.59pt] (38.66,43.73) -- (55.03,43.73);
\draw[line width=0.59pt] (38.66,45.41) -- (55.03,45.41);
\draw[line width=0.59pt] (38.66,47.06) -- (55.03,47.06);
\draw[line width=0.59pt] (38.66,49.01) -- (55.03,49.01);
\draw[line width=0.59pt] (38.66,51.05) -- (55.03,51.05);
\draw[line width=0.59pt] (38.66,52.82) -- (55.03,52.82);
\draw[line width=0.59pt] (38.66,55.10) -- (55.03,55.10);
\draw[line width=0.59pt] (38.66,57.35) -- (55.03,57.35);
\draw[line width=0.59pt] (38.66,59.54) -- (55.03,59.54);
\draw[line width=0.59pt] (38.66,61.28) -- (55.03,61.28);
\draw[line width=0.59pt] (38.66,63.32) -- (55.03,63.32);
\draw[line width=0.59pt] (38.66,64.88) -- (55.03,64.88);
\draw[line width=0.59pt] (38.66,66.56) -- (55.03,66.56);
\draw[line width=0.59pt] (38.66,68.36) -- (55.03,68.36);
\draw[line width=0.59pt] (38.66,70.34) -- (55.03,70.34);
\draw[line width=0.59pt] (38.66,72.29) -- (55.03,72.29);
\draw[line width=0.59pt] (38.66,74.09) -- (55.03,74.09);
\draw[line width=0.59pt] (38.66,76.01) -- (55.03,76.01);
\draw[line width=0.59pt] (38.66,77.72) -- (55.03,77.72);
\draw[line width=0.59pt] (38.66,79.58) -- (55.03,79.58);
\draw[line width=0.59pt] (38.66,81.53) -- (55.03,81.53);
\draw[line width=0.59pt] (38.66,83.24) -- (55.03,83.24);
\draw[line width=0.59pt] (38.66,85.25) -- (55.03,85.25);
\draw[line width=0.59pt] (38.66,87.59) -- (55.03,87.59);
\draw[line width=0.59pt] (38.66,89.78) -- (55.03,89.78);
\draw[line width=0.59pt] (38.66,91.73) -- (55.03,91.73);
\draw[line width=0.59pt] (38.66,93.29) -- (55.03,93.29);
\draw[line width=0.59pt] (38.66,94.97) -- (55.03,94.97);
\draw[line width=0.59pt] (38.66,96.47) -- (55.03,96.47);
\draw[line width=0.59pt] (38.66,99.11) -- (55.03,99.11);
\draw[line width=0.59pt] (38.66,101.51) -- (55.03,101.51);
\draw[line width=0.59pt] (38.66,103.40) -- (55.03,103.40);
\draw[line width=0.59pt] (38.66,105.20) -- (55.03,105.20);
\draw[line width=0.59pt] (38.66,106.94) -- (55.03,106.94);
\draw[line width=0.59pt] (38.66,108.32) -- (55.03,108.32);
\draw[line width=0.59pt] (38.66,109.94) -- (55.03,109.94);
\draw[line width=0.59pt] (38.66,111.95) -- (55.03,111.95);
\draw[line width=0.59pt] (38.66,113.63) -- (55.03,113.63);
\draw[line width=0.59pt] (38.66,115.31) -- (55.03,115.31);
\draw[line width=0.59pt] (38.66,116.90) -- (55.03,116.90);
\draw[line width=0.59pt] (38.66,118.55) -- (55.03,118.55);
\draw[line width=0.59pt] (38.66,119.99) -- (55.03,119.99);
\draw[line width=0.59pt] (38.66,121.67) -- (55.03,121.67);
\draw[line width=0.59pt] (38.66,123.44) -- (55.03,123.44);
\draw[line width=0.59pt] (38.66,125.18) -- (55.03,125.18);
\draw[line width=0.59pt] (38.66,126.83) -- (55.03,126.83);
\draw[line width=0.59pt] (38.66,128.60) -- (55.03,128.60);
\draw[line width=0.59pt] (38.66,130.22) -- (55.03,130.22);
\draw[line width=0.59pt] (38.66,131.72) -- (55.03,131.72);
\draw[line width=0.59pt] (38.66,133.46) -- (55.03,133.46);
\draw[line width=0.59pt] (38.66,135.26) -- (55.03,135.26);
\draw[line width=0.59pt] (38.66,136.88) -- (55.03,136.88);
\draw[line width=0.59pt] (38.66,138.62) -- (55.03,138.62);
\draw[line width=0.59pt] (38.66,140.21) -- (55.03,140.21);
\draw[line width=0.59pt] (38.66,141.74) -- (55.03,141.74);
\draw[line width=0.59pt] (38.66,143.24) -- (55.03,143.24);
\draw[line width=0.59pt] (38.66,144.89) -- (55.03,144.89);
\draw[line width=0.59pt] (38.66,146.69) -- (55.03,146.69);
\draw[line width=0.59pt] (38.66,148.19) -- (55.03,148.19);
\draw[line width=0.59pt] (38.66,150.02) -- (55.03,150.02);
\draw[line width=0.59pt] (38.66,152.09) -- (55.03,152.09);
\draw[line width=0.59pt] (38.66,153.95) -- (55.03,153.95);
\draw[line width=0.59pt] (38.66,155.72) -- (55.03,155.72);
\draw[line width=0.59pt] (38.66,157.49) -- (55.03,157.49);
\draw[line width=0.59pt] (38.66,159.29) -- (55.03,159.29);
\draw[line width=0.59pt] (38.66,160.58) -- (55.03,160.58);
\draw[line width=0.59pt] (38.66,162.26) -- (55.03,162.26);
\draw[line width=0.59pt] (38.66,163.67) -- (55.03,163.67);
\draw[line width=0.59pt] (38.66,165.29) -- (55.03,165.29);
\draw[line width=0.59pt] (38.66,166.70) -- (55.03,166.70);
\draw[line width=0.59pt] (38.66,168.41) -- (55.03,168.41);
\draw[line width=0.59pt] (38.66,170.33) -- (55.03,170.33);
\draw[line width=0.59pt] (38.66,172.04) -- (55.03,172.04);
\draw[line width=0.59pt] (38.66,173.69) -- (55.03,173.69);
\draw[line width=0.59pt] (38.66,175.46) -- (55.03,175.46);
\draw[line width=0.59pt] (38.66,177.20) -- (55.03,177.20);
\draw[line width=0.59pt] (38.66,178.82) -- (55.03,178.82);
\draw[line width=0.59pt] (38.66,180.14) -- (55.03,180.14);
\draw[line width=0.59pt] (38.66,181.61) -- (55.03,181.61);
\draw[line width=0.59pt] (38.66,183.26) -- (55.03,183.26);
\draw[line width=0.59pt] (38.66,184.67) -- (55.03,184.67);
\draw[line width=0.59pt] (38.66,185.99) -- (55.03,185.99);
\draw[line width=0.59pt] (38.66,186.89) -- (55.03,186.89);
\draw[line width=0.59pt] (38.66,188.24) -- (55.03,188.24);
\draw[line width=0.59pt] (38.66,189.68) -- (55.03,189.68);
\draw[line width=0.59pt] (38.66,191.18) -- (55.03,191.18);
\draw[line width=0.59pt] (38.66,192.83) -- (55.03,192.83);
\draw[line width=0.59pt] (38.66,194.42) -- (55.03,194.42);
\draw[line width=0.59pt] (38.66,195.74) -- (55.03,195.74);
\draw[line width=0.59pt] (38.66,196.94) -- (55.03,196.94);
\draw[line width=0.59pt] (38.66,198.56) -- (55.03,198.56);
\end{scope}
\begin{scope}\clip (53.36,220.62) -- (83.31,28.42) -- (84.07,29.20) -- (84.81,30.00) -- (85.53,30.82) -- (86.22,31.66) -- (86.90,32.52) -- (87.55,33.39) -- (88.18,34.28) -- (88.79,35.19) -- (89.37,36.11) -- (89.93,37.04) -- (90.46,37.99) -- (90.97,38.96) -- cycle;  % the wedge ab hatched
\draw[line width=0.59pt] (52.36,33.23) -- (91.97,33.23);
\draw[line width=0.59pt] (52.36,34.70) -- (91.97,34.70);
\draw[line width=0.59pt] (52.36,36.08) -- (91.97,36.08);
\draw[line width=0.59pt] (52.36,37.58) -- (91.97,37.58);
\draw[line width=0.59pt] (52.36,39.17) -- (91.97,39.17);
\draw[line width=0.59pt] (52.36,41.27) -- (91.97,41.27);
\draw[line width=0.59pt] (52.36,42.98) -- (91.97,42.98);
\draw[line width=0.59pt] (52.36,44.66) -- (91.97,44.66);
\draw[line width=0.59pt] (52.36,46.58) -- (91.97,46.58);
\draw[line width=0.59pt] (52.36,48.05) -- (91.97,48.05);
\draw[line width=0.59pt] (52.36,49.64) -- (91.97,49.64);
\draw[line width=0.59pt] (52.36,51.26) -- (91.97,51.26);
\draw[line width=0.59pt] (52.36,53.06) -- (91.97,53.06);
\draw[line width=0.59pt] (52.36,54.77) -- (91.97,54.77);
\draw[line width=0.59pt] (52.36,56.42) -- (91.97,56.42);
\draw[line width=0.59pt] (52.36,58.10) -- (91.97,58.10);
\draw[line width=0.59pt] (52.36,59.60) -- (91.97,59.60);
\draw[line width=0.59pt] (52.36,61.28) -- (91.97,61.28);
\draw[line width=0.59pt] (52.36,62.96) -- (91.97,62.96);
\draw[line width=0.59pt] (52.36,64.79) -- (91.97,64.79);
\draw[line width=0.59pt] (52.36,66.68) -- (91.97,66.68);
\draw[line width=0.59pt] (52.36,68.69) -- (91.97,68.69);
\draw[line width=0.59pt] (52.36,70.40) -- (91.97,70.40);
\draw[line width=0.59pt] (52.36,72.26) -- (91.97,72.26);
\draw[line width=0.59pt] (52.36,74.00) -- (91.97,74.00);
\draw[line width=0.59pt] (52.36,75.65) -- (91.97,75.65);
\draw[line width=0.59pt] (52.36,77.54) -- (91.97,77.54);
\draw[line width=0.59pt] (52.36,79.61) -- (91.97,79.61);
\draw[line width=0.59pt] (52.36,81.35) -- (91.97,81.35);
\draw[line width=0.59pt] (52.36,83.39) -- (91.97,83.39);
\draw[line width=0.59pt] (52.36,85.13) -- (91.97,85.13);
\draw[line width=0.59pt] (52.36,86.90) -- (91.97,86.90);
\draw[line width=0.59pt] (52.36,88.61) -- (91.97,88.61);
\draw[line width=0.59pt] (52.36,90.11) -- (91.97,90.11);
\draw[line width=0.59pt] (52.36,91.82) -- (91.97,91.82);
\draw[line width=0.59pt] (52.36,93.50) -- (91.97,93.50);
\draw[line width=0.59pt] (52.36,95.18) -- (91.97,95.18);
\draw[line width=0.59pt] (52.36,96.98) -- (91.97,96.98);
\draw[line width=0.59pt] (52.36,98.54) -- (91.97,98.54);
\draw[line width=0.59pt] (52.36,100.31) -- (91.97,100.31);
\draw[line width=0.59pt] (52.36,102.32) -- (91.97,102.32);
\draw[line width=0.59pt] (52.36,104.18) -- (91.97,104.18);
\draw[line width=0.59pt] (52.36,105.80) -- (91.97,105.80);
\draw[line width=0.59pt] (52.36,107.66) -- (91.97,107.66);
\draw[line width=0.59pt] (52.36,109.76) -- (91.97,109.76);
\draw[line width=0.59pt] (52.36,111.41) -- (91.97,111.41);
\draw[line width=0.59pt] (52.36,113.30) -- (91.97,113.30);
\draw[line width=0.59pt] (52.36,114.95) -- (91.97,114.95);
\draw[line width=0.59pt] (52.36,116.48) -- (91.97,116.48);
\draw[line width=0.59pt] (52.36,118.22) -- (91.97,118.22);
\draw[line width=0.59pt] (52.36,120.02) -- (91.97,120.02);
\draw[line width=0.59pt] (52.36,122.06) -- (91.97,122.06);
\draw[line width=0.59pt] (52.36,123.53) -- (91.97,123.53);
\draw[line width=0.59pt] (52.36,125.09) -- (91.97,125.09);
\draw[line width=0.59pt] (52.36,126.74) -- (91.97,126.74);
\draw[line width=0.59pt] (52.36,128.33) -- (91.97,128.33);
\draw[line width=0.59pt] (52.36,129.80) -- (91.97,129.80);
\draw[line width=0.59pt] (52.36,131.36) -- (91.97,131.36);
\draw[line width=0.59pt] (52.36,133.31) -- (91.97,133.31);
\draw[line width=0.59pt] (52.36,134.81) -- (91.97,134.81);
\draw[line width=0.59pt] (52.36,136.37) -- (91.97,136.37);
\draw[line width=0.59pt] (52.36,137.93) -- (91.97,137.93);
\draw[line width=0.59pt] (52.36,139.70) -- (91.97,139.70);
\draw[line width=0.59pt] (52.36,141.17) -- (91.97,141.17);
\draw[line width=0.59pt] (52.36,142.76) -- (91.97,142.76);
\draw[line width=0.59pt] (52.36,144.17) -- (91.97,144.17);
\draw[line width=0.59pt] (52.36,145.82) -- (91.97,145.82);
\draw[line width=0.59pt] (52.36,147.26) -- (91.97,147.26);
\draw[line width=0.59pt] (52.36,148.91) -- (91.97,148.91);
\draw[line width=0.59pt] (52.36,150.71) -- (91.97,150.71);
\draw[line width=0.59pt] (52.36,152.33) -- (91.97,152.33);
\draw[line width=0.59pt] (52.36,153.95) -- (91.97,153.95);
\draw[line width=0.59pt] (52.36,155.39) -- (91.97,155.39);
\draw[line width=0.59pt] (52.36,156.71) -- (91.97,156.71);
\draw[line width=0.59pt] (52.36,158.66) -- (91.97,158.66);
\draw[line width=0.59pt] (52.36,160.01) -- (91.97,160.01);
\draw[line width=0.59pt] (52.36,161.33) -- (91.97,161.33);
\draw[line width=0.59pt] (52.36,162.65) -- (91.97,162.65);
\draw[line width=0.59pt] (52.36,164.03) -- (91.97,164.03);
\draw[line width=0.59pt] (52.36,165.17) -- (91.97,165.17);
\draw[line width=0.59pt] (52.36,166.49) -- (91.97,166.49);
\draw[line width=0.59pt] (52.36,168.02) -- (91.97,168.02);
\draw[line width=0.59pt] (52.36,169.19) -- (91.97,169.19);
\draw[line width=0.59pt] (52.36,170.66) -- (91.97,170.66);
\draw[line width=0.59pt] (52.36,172.13) -- (91.97,172.13);
\draw[line width=0.59pt] (52.36,173.63) -- (91.97,173.63);
\draw[line width=0.59pt] (52.36,175.16) -- (91.97,175.16);
\draw[line width=0.59pt] (52.36,176.57) -- (91.97,176.57);
\draw[line width=0.59pt] (52.36,178.01) -- (91.97,178.01);
\draw[line width=0.59pt] (52.36,179.72) -- (91.97,179.72);
\draw[line width=0.59pt] (52.36,181.07) -- (91.97,181.07);
\draw[line width=0.59pt] (52.36,182.60) -- (91.97,182.60);
\draw[line width=0.59pt] (52.36,184.01) -- (91.97,184.01);
\draw[line width=0.59pt] (52.36,185.33) -- (91.97,185.33);
\draw[line width=0.59pt] (52.36,186.80) -- (91.97,186.80);
\draw[line width=0.59pt] (52.36,188.03) -- (91.97,188.03);
\draw[line width=0.59pt] (52.36,189.53) -- (91.97,189.53);
\draw[line width=0.59pt] (52.36,190.91) -- (91.97,190.91);
\draw[line width=0.59pt] (52.36,192.35) -- (91.97,192.35);
\draw[line width=0.59pt] (52.36,193.49) -- (91.97,193.49);
\draw[line width=0.59pt] (52.36,194.75) -- (91.97,194.75);
\draw[line width=0.59pt] (52.36,196.10) -- (91.97,196.10);
\draw[line width=0.59pt] (52.36,197.36) -- (91.97,197.36);
\draw[line width=0.59pt] (52.36,198.50) -- (91.97,198.50);
\draw[line width=0.59pt] (52.36,199.76) -- (91.97,199.76);
\draw[line width=0.59pt] (52.36,200.81) -- (91.97,200.81);
\end{scope}
\draw[line width=0.96pt] (53.84,57.90) circle[radius=41.68];  % the epicycle about C
\draw[line width=0.59pt] (39.66,18.71) -- (53.36,220.62);  % the line AE
\draw[line width=0.77pt] (54.03,16.22) -- (53.36,220.62);  % the line BE
\draw[line width=0.71pt] (83.31,28.42) -- (53.36,220.62);  % the line aE
\draw[line width=0.53pt] (90.97,38.96) -- (53.36,220.62);  % the line bE
\draw[line width=0.64pt] (100.37,46.87) -- (53.36,220.62);  % the tangent from E through alpha and beta
\node at (36.58,11.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.50pt}{6.81pt}{A}};
\node at (54.97,9.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.03pt}{6.51pt}{B}};
\node at (85.22,25.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{4.53pt}{a}};
\node at (94.46,35.69) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.30pt}{7.82pt}{b}};
\node at (59.62,55.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.52pt}{6.49pt}{C}};
\node at (101.26,61.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.30pt}{4.16pt}{α}};
\node at (96.46,76.94) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.19pt}{8.35pt}{β}};
\node at (36.38,101.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.82pt}{7.34pt}{A′}};
\node at (59.91,103.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.94pt}{7.10pt}{B′}};
\node at (58.24,222.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.25pt}{6.89pt}{E}};
\end{tikzpicture}}

[« \textit{In hoc Ptolemaeus} ..... ». — Satis obscure vult nunc \Name{al-–Battānī} ostendere cur antea Lunam consideraverit in epicycli positione cui respondet aequatio 3°, cum primo aspectu censeri possit casus maioris momenti esse in positione respondenti aequationi 5°. Auctor ait, aequatione fere 3° et correctione anomaliae 1° $\qfrac{1}{2}$ exstantibus, errorem provenientem a neglecta nova correctione maximam suam quantitatem attingere; posita vero aequatione $=$ 5°, correctionem nullam aut parvi esse momenti. Haec vera esse e sequentibus patebit: Sit C centrum epicycli, E Terra. Arcus \textit{ab} et \Gr{αβ} sint $\qfrac{7}{24}$ elongationis; \textit{ab} in loco quo aequatio CE\textit{a} $=$ 3°, \Gr{αβ} in loco quo aequatio CE\Gr{α} $=$ 5°. Manifeste si correctio illarum $\qfrac{7}{24}$ elongationis negligitur, error in priore loco est angulus \textit{a}E\textit{b}, multo maior errore qui fit in loco posteriore ubi nullus aut negligendus apparet.

Sed quis\PrNote{1}{274}{[In textu: « Ptolemaeus ». Sed causa qua Ptolemaeus (cfr. p. 96, adn. 2) 7° 24′ statuerat, nihil pertinet ad hoc problema; disserebat enim de terminis eclipticis Solis. — \textsc{Schiaparelli}.] } poterit dicere: Cur tanquam locum maximi erroris partem AB epicycli non sumis? Nonne est angulus AEB (erroris quantitas) maior etiam quam in praecedentibus casibus? \Name{Al–Battānī} ita respondet: Si Luna in A aut B (vel etiam in A′ aut B′) consistit, \Nal{275}elongatio pendit a sola aequatione Solis, et summum 2° est; ergo eius $\qfrac{7}{24}$ paulo dimidium gradum excedunt, et saepe ne dimidium quidem attingunt. Unde consequitur re vera \textit{ab} (vel loca circa \textit{ab}) esse puncta in quibus, a neglectis iis $\qfrac{7}{24}$ elongationis, maximus provenit error; hic autem $\qfrac{1}{8}$ gradus vel $\qfrac{1}{4}$ horae circiter\PrNote{1}{275}{Pag. 96, l. 6, cod. et Plato $\qfrac{1}{8}$ horae habent. Sed corrigendum videtur $\qfrac{1}{8}$ gradus, ut p. 96, l. 1.} est in motu relativo duorum luminarium. — \textsc{Schiaparelli}.]
\ComHead{Ad caput XLIII}{A43}{}{Ad caput XLIII.}
\ComPar{A43a}{a}{\Go{la-n97}{Pag. 97, l. 35}.}{}
\LFig{\begin{tikzpicture}[x=1.0147pt,y=-1.0147pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (132.00,121.00);
\draw[line width=1.07pt] (42.07,44.73) circle[radius=16.37];  % the Moon at a
\draw[line width=1.10pt] (68.89,43.87) circle[radius=16.39];  % the Moon at b
\draw[line width=1.09pt] (95.81,43.29) circle[radius=16.44];  % the Moon at c
\draw[line width=1.27pt] (41.38,45.01) -- (96.65,43.26);  % the path of the Moon from a to c
\draw[line width=1.11pt] (69.14,14.90) -- (69.48,67.66);  % the radius AO
\draw[line width=1.13pt] (122.34,65.04) arc[start angle=-362.96,end angle=-79.44,radius=52.87];
\draw[line width=1.13pt] (80.13,15.97) arc[start angle=-78.45,end angle=-11.88,radius=52.87];
\fill (69.48,67.66) circle[radius=0.95];  % O
\draw[line width=1.32pt,line cap=round] (9.84,46.01)--(10.52,45.99) (11.88,45.95)--(14.00,45.88) (15.61,45.83)--(17.61,45.77) (18.49,45.74)--(24.07,45.56) (25.07,45.53)--(27.20,45.46) (28.68,45.42)--(30.54,45.36) (32.27,45.30)--(34.15,45.24) (35.63,45.20)--(38.09,45.12);
\draw[line width=1.32pt,line cap=round] (39.23,45.08)--(40.97,45.03) (97.78,43.23)--(99.89,43.16) (100.89,43.13)--(103.36,43.05) (104.36,43.02)--(106.96,42.94) (107.96,42.91)--(110.08,42.84) (110.62,42.82)--(112.77,42.75) (113.73,42.72)--(118.37,42.58);
\node at (67.01,8.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.98pt}{7.28pt}{A}};
\node at (63.53,23.08) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.07pt}{7.40pt}{K}};
\node at (63.24,37.66) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.21pt}{7.20pt}{b}};
\node at (96.62,38.92) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.32pt}{4.88pt}{c}};
\node at (40.26,39.94) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.00pt}{4.29pt}{a}};
\node at (67.80,74.56) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.26pt}{6.60pt}{O}};
\end{tikzpicture}}

[Vocem \textit{moram} \Name{al–Battānī} vario sensu usurpat. Sit O centrum umbrae, \textit{b} centrum Lunae in medio eclipsis, \textit{a} centrum Lunae in fine totalitatis, \textit{c} in initio. Hoc loco et p. 98, l. 36, \textit{minuta morae} sunt quantitas AK qua magnitudo eclipsis totalis 12 digitos excedit; at p. 98, l. 6 et passim saepe, \textit{minuta} \textit{morae} sunt $\qfrac{1}{2}$ longitudo \textit{bc} spatii quod Luna intra umbram percurrit ab initio ad finem totalitatis. \textit{Horae morae} vel \textit{tempus morae} indicant temporis intervallum in quo Luna a \textit{b} ad \textit{a} pervenit, nempe dimidium tempus totalitatis. Demum \textit{totam} \textit{moram} appellat maximum valorem morae, qui eclipsi centrali respondet; est igitur dimidia differentia diametrorum umbrae et Lunae. — \textsc{Schiaparelli}.]
\ComPar{A43b}{b}{\Go{la-n98}{Pag. 98, l. 39—pag. 99, l. 3}.}{}
\LFig{\begin{tikzpicture}[x=1.0147pt,y=-1.0147pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (216.00,113.00);
\draw[line width=1.14pt] (69.98,39.44) circle[radius=23.53];  % the Moon about D
\draw[line width=1.19pt] (153.52,51.58) circle[radius=24.23];  % the Moon about B
\draw[line width=1.16pt] (2.12,92.71) -- (212.67,96.64);  % the ecliptic
\draw[line width=1.18pt] (104.52,4.07) -- (105.31,114.65);  % the perpendicular through O
\draw[line width=1.06pt] (56.64,18.69) -- (105.17,94.63);  % the line GDO
\draw[line width=0.77pt] (172.17,34.62) -- (105.17,94.63);  % the line FBO
\draw[line width=0.95pt] (69.78,39.53) -- (104.77,39.68);  % DC
\draw[line width=0.95pt] (104.85,50.57) -- (153.40,51.37);  % HB
\draw[line width=1.06pt] (69.78,39.53) -- (153.40,51.37);  % DIB
\draw[line width=1.23pt] (69.78,39.53) -- (69.97,93.98);  % DE
\draw[line width=1.16pt] (153.40,51.37) -- (153.56,95.54);  % BA
\draw[line width=1.23pt,line join=round] (21.18,112.18) -- (21.18,111.94) -- (21.18,111.70) -- (21.18,111.46) -- (21.18,111.22) -- (21.06,110.98) -- (21.06,110.74) -- (20.94,110.50) -- (20.94,110.26) -- (20.94,110.02) -- (20.94,109.78) -- (20.82,109.54) -- (20.82,109.30) -- (20.82,109.06) -- (20.70,108.82) -- (20.70,108.58) -- (20.70,108.34) -- (20.70,108.10) -- (20.58,107.86) -- (20.58,107.62) -- (20.58,107.38) -- (20.58,107.14) -- (20.58,106.90) -- (20.58,106.66) -- (20.46,106.42) -- (20.46,106.18) -- (20.46,105.94) -- (20.34,105.70) -- (20.34,105.46) -- (20.22,105.22) -- (20.22,104.98) -- (20.22,104.74) -- (20.22,104.50) -- (20.22,104.26) -- (20.22,104.02) -- (20.22,103.78) -- (20.22,103.54) -- (20.22,103.30) -- (20.22,103.06) -- (20.22,102.82) -- (20.10,102.58) -- (20.10,102.34) -- (20.10,102.10) -- (20.10,101.86) -- (19.98,101.62) -- (19.98,101.38) -- (19.98,101.14) -- (19.98,100.90) -- (19.98,100.66) -- (19.98,100.42) -- (19.98,100.18) -- (19.98,99.94) -- (19.98,99.70) -- (19.86,99.46) -- (19.86,99.22) -- (19.74,98.98) -- (19.74,98.74) -- (19.74,98.50) -- (19.74,98.26) -- (19.74,98.02) -- (19.74,97.78) -- (19.74,97.54) -- (19.74,97.30) -- (19.74,97.06) -- (19.74,96.82) -- (19.74,96.58) -- (19.74,96.34) -- (19.74,96.10) -- (19.74,95.86) -- (19.74,95.62) -- (19.74,95.38) -- (19.74,95.14) -- (19.74,94.90) -- (19.74,94.66) -- (19.74,94.42) -- (19.74,94.18) -- (19.74,93.94) -- (19.74,92.02) -- (19.74,91.78) -- (19.74,91.54) -- (19.74,91.30) -- (19.74,91.06) -- (19.74,90.82) -- (19.74,90.58) -- (19.74,90.34) -- (19.74,90.10) -- (19.74,89.86) -- (19.74,89.62) -- (19.74,89.38) -- (19.74,89.14) -- (19.74,88.90) -- (19.74,88.66) -- (19.86,88.42) -- (19.98,88.18) -- (19.98,87.94) -- (19.98,87.70) -- (19.98,87.46) -- (19.98,87.22) -- (19.98,86.98) -- (19.98,86.74) -- (19.98,86.50) -- (19.98,86.26) -- (19.98,86.02) -- (20.10,85.78) -- (20.10,85.54) -- (20.10,85.30) -- (20.10,85.06) -- (20.10,84.82) -- (20.10,84.58) -- (20.10,84.34) -- (20.10,84.10) -- (20.22,83.86) -- (20.22,83.62) -- (20.22,83.38) -- (20.22,83.14) -- (20.22,82.90) -- (20.34,82.66) -- (20.34,82.42) -- (20.34,82.18) -- (20.46,81.94) -- (20.46,81.70) -- (20.46,81.46) -- (20.46,81.22) -- (20.46,80.98) -- (20.46,80.74) -- (20.58,80.50) -- (20.58,80.26) -- (20.70,80.02) -- (20.70,79.78) -- (20.82,79.54) -- (20.82,79.30) -- (20.82,79.06) -- (20.82,78.82) -- (20.82,78.58) -- (20.82,78.34) -- (20.82,78.10) -- (20.94,77.86) -- (20.94,77.62) -- (21.06,77.38) -- (21.06,77.14) -- (21.18,76.90) -- (21.18,76.66) -- (21.18,76.42) -- (21.18,76.18) -- (21.18,75.94) -- (21.30,75.70) -- (21.30,75.46) -- (21.42,75.22) -- (21.42,74.98) -- (21.42,74.74) -- (21.54,74.50) -- (21.66,74.26) -- (21.66,74.02) -- (21.66,73.78) -- (21.66,73.54) -- (21.66,73.30) -- (21.78,73.06) -- (21.90,72.82) -- (22.02,72.58) -- (22.02,72.34) -- (22.02,72.10) -- (22.02,71.86) -- (22.14,71.62) -- (22.14,71.38) -- (22.14,71.14) -- (22.26,70.90) -- (22.26,70.66) -- (22.38,70.42) -- (22.38,70.18) -- (22.50,69.94) -- (22.62,69.70) -- (22.62,69.46) -- (22.62,69.22) -- (22.62,68.98) -- (22.74,68.74) -- (22.74,68.50) -- (22.74,68.26) -- (22.74,68.02) -- (22.86,67.78) -- (22.98,67.54) -- (23.10,67.30) -- (23.22,67.06) -- (23.22,66.82) -- (23.22,66.58) -- (23.34,66.34) -- (23.46,66.10) -- (23.46,65.86) -- (23.46,65.62) -- (23.58,65.38) -- (23.58,65.14) -- (23.70,64.90) -- (23.82,64.66) -- (23.82,64.42) -- (23.94,64.18) -- (24.06,63.94) -- (24.06,63.70) -- (24.18,63.46) -- (24.30,63.22) -- (24.30,62.98) -- (24.42,62.74) -- (24.42,62.50) -- (26.22,62.26) -- (26.46,62.02) -- (26.58,61.78) -- (26.70,61.54) -- (26.76,61.30) -- (26.82,61.06) -- (26.82,60.82) -- (26.82,60.58) -- (26.82,60.34) -- (26.58,60.10) -- (26.34,59.86) -- (26.22,59.62) -- (25.86,59.38) -- (25.74,59.14) -- (25.74,58.90) -- (25.74,58.66) -- (25.86,58.42) -- (25.98,58.18) -- (25.98,57.94) -- (26.10,57.70) -- (26.22,57.46) -- (26.34,57.22) -- (26.46,56.98) -- (26.58,56.74) -- (26.70,56.50) -- (26.70,56.26) -- (26.94,56.02) -- (26.94,55.78) -- (27.06,55.54) -- (27.06,55.30) -- (27.30,55.06) -- (27.42,54.82) -- (27.42,54.58) -- (27.54,54.34) -- (27.66,54.10) -- (27.78,53.86) -- (27.90,53.62) -- (28.02,53.38) -- (28.14,53.14) -- (28.14,52.90) -- (28.26,52.66) -- (28.50,52.42) -- (28.62,52.18) -- (28.62,51.94) -- (28.74,51.70) -- (28.86,51.46) -- (28.98,51.22) -- (29.10,50.98) -- (29.22,50.74) -- (29.34,50.50) -- (29.46,50.26) -- (30.42,48.34) -- (30.54,48.10) -- (30.78,47.86) -- (30.90,47.62) -- (31.02,47.38) -- (31.14,47.14) -- (31.26,46.90) -- (31.26,46.66) -- (31.50,46.42) -- (31.62,46.18) -- (31.86,45.94) -- (31.98,45.70) -- (32.10,45.46) -- (32.22,45.22) -- (32.34,44.98) -- (32.46,44.74) -- (32.58,44.50) -- (32.71,44.29) -- (33.01,43.84) -- (33.30,43.38) -- (33.60,42.93) -- (33.91,42.48) -- (34.20,42.02) -- (34.51,41.59) -- (34.83,41.15) -- (35.17,40.72) -- (35.49,40.29) -- (35.82,39.86) -- (36.27,38.84) -- (36.61,38.41) -- (36.95,37.99) -- (37.32,37.59) -- (37.67,37.17) -- (38.02,36.75) -- (38.91,35.37) -- (39.27,34.96) -- (39.62,34.54) -- (39.98,34.14) -- (40.35,33.73) -- (40.70,33.32) -- (41.07,32.92) -- (41.43,32.51) -- (41.78,32.09) -- (42.15,31.68) -- (42.52,31.29) -- (42.88,30.88) -- (43.24,30.46) -- (43.62,30.08) -- (44.00,29.69) -- (44.39,29.30) -- (44.78,28.92) -- (45.17,28.54) -- (45.57,28.16) -- (45.97,27.79) -- (46.37,27.41) -- (46.76,27.03) -- (47.14,26.65) -- (47.55,26.27) -- (47.95,25.91) -- (48.37,25.56) -- (48.78,25.20) -- (49.20,24.84) -- (49.61,24.49) -- (50.02,24.12) -- (50.38,23.70) -- (50.78,23.31) -- (51.19,22.95) -- (51.61,22.60) -- (52.00,22.21) -- (52.41,21.84) -- (52.83,21.48) -- (53.24,21.12) -- (53.69,20.79) -- (54.13,20.47) -- (54.58,20.15) -- (55.02,19.82) -- (55.45,19.48) -- (55.91,19.17) -- (57.28,18.26) -- (57.75,17.97) -- (58.21,17.68) -- (58.68,17.39) -- (59.16,17.12) -- (59.64,16.85) -- (60.13,16.59) -- (60.62,16.34) -- (61.10,16.07) -- (61.59,15.83) -- (62.11,15.63) -- (62.62,15.42) -- (63.10,15.16) -- (63.58,14.90) -- (64.06,14.63) -- (64.54,14.37) -- (65.03,14.12) -- (65.52,13.87) -- (66.02,13.64) -- (66.51,13.40) -- (67.00,13.15) -- (67.49,12.91) -- (67.97,12.64) -- (68.46,12.41) -- (68.96,12.18) -- (70.47,11.53) -- (70.98,11.31) -- (71.49,11.11) -- (71.99,10.90) -- (72.50,10.70) -- (73.03,10.53) -- (73.53,10.33) -- (74.05,10.14) -- (74.57,9.96) -- (75.08,9.77) -- (75.59,9.58) -- (76.11,9.39) -- (76.63,9.21) -- (77.14,9.03) -- (77.66,8.85) -- (78.18,8.69) -- (78.71,8.53) -- (79.23,8.38) -- (79.76,8.22) -- (80.28,8.06) -- (80.81,7.92) -- (81.33,7.76) -- (81.87,7.64) -- (82.40,7.50) -- (82.93,7.36) -- (83.45,7.22) -- (83.98,7.08) -- (84.51,6.95) -- (85.05,6.82) -- (85.58,6.69) -- (86.12,6.59) -- (86.65,6.49) -- (87.19,6.38) -- (87.73,6.28) -- (88.27,6.20) -- (88.80,6.09) -- (89.34,5.99) -- (89.88,5.89) -- (90.42,5.79) -- (90.96,5.71) -- (91.50,5.62) -- (92.04,5.55) -- (92.58,5.47) -- (93.12,5.39) -- (93.66,5.33) -- (94.20,5.27) -- (94.75,5.24) -- (95.29,5.17) -- (95.83,5.11) -- (96.38,5.08) -- (96.93,5.04) -- (97.47,5.00) -- (98.01,4.96) -- (98.56,4.92) -- (99.10,4.88) -- (99.65,4.88) -- (100.19,4.84) -- (100.73,4.81) -- (101.28,4.79) -- (101.82,4.76) -- (102.37,4.75) -- (102.91,4.73) -- (103.46,4.72) -- (105.09,4.68) -- (105.64,4.67) -- (106.18,4.70) -- (106.72,4.79) -- (107.27,4.81) -- (107.81,4.83) -- (108.36,4.84) -- (108.90,4.86) -- (109.44,4.92) -- (109.98,4.97) -- (110.52,5.02) -- (111.07,5.06) -- (111.61,5.10) -- (112.15,5.14) -- (112.69,5.22) -- (113.23,5.27) -- (113.77,5.33) -- (114.31,5.38) -- (114.85,5.47) -- (115.38,5.54) -- (115.92,5.60) -- (116.46,5.69) -- (116.99,5.78) -- (117.53,5.89) -- (118.06,5.96) -- (118.60,6.03) -- (119.14,6.11) -- (119.67,6.19) -- (120.21,6.28) -- (120.74,6.37) -- (121.27,6.46) -- (121.81,6.56) -- (122.34,6.67) -- (122.87,6.79) -- (123.40,6.90) -- (123.92,7.04) -- (124.44,7.20) -- (124.96,7.33) -- (125.49,7.46) -- (126.02,7.58) -- (126.54,7.70) -- (127.07,7.82) -- (127.60,7.95) -- (128.11,8.13) -- (128.62,8.30) -- (129.14,8.45) -- (129.66,8.60) -- (130.18,8.75) -- (130.70,8.89) -- (131.21,9.06) -- (131.73,9.22) -- (132.25,9.37) -- (132.76,9.55) -- (133.27,9.72) -- (133.78,9.91) -- (134.28,10.10) -- (134.79,10.27) -- (135.30,10.45) -- (135.80,10.66) -- (136.30,10.86) -- (136.80,11.07) -- (137.30,11.26) -- (137.81,11.45) -- (138.31,11.65) -- (138.81,11.85) -- (139.33,12.00) -- (139.83,12.20) -- (140.33,12.41) -- (140.83,12.62) -- (141.29,12.90) -- (141.77,13.15) -- (142.27,13.37) -- (142.75,13.60) -- (143.24,13.83) -- (143.72,14.06) -- (144.20,14.32) -- (144.68,14.56) -- (145.16,14.80) -- (145.64,15.05) -- (146.12,15.30) -- (146.59,15.56) -- (147.06,15.81) -- (147.54,16.06) -- (148.01,16.32) -- (148.48,16.58) -- (148.95,16.84) -- (149.42,17.10) -- (149.90,17.35) -- (150.37,17.62) -- (150.83,17.89) -- (151.29,18.18) -- (151.75,18.46) -- (152.21,18.74) -- (152.67,19.02) -- (154.45,20.22) -- (154.91,20.50) -- (155.36,20.80) -- (155.80,21.11) -- (156.24,21.42) -- (156.68,21.73) -- (157.12,22.04) -- (157.54,22.37) -- (157.97,22.69) -- (158.41,23.01) -- (158.84,23.33) -- (159.27,23.65) -- (159.69,23.98) -- (160.12,24.30) -- (160.55,24.64) -- (160.97,24.97) -- (161.39,25.30) -- (161.82,25.63) -- (162.24,25.97) -- (162.66,26.30) -- (163.07,26.65) -- (163.48,27.00) -- (163.89,27.35) -- (164.29,27.70) -- (164.69,28.06) -- (165.14,28.36) -- (165.56,28.70) -- (165.98,29.04) -- (166.41,29.37) -- (166.85,29.69) -- (167.30,30.00) -- (167.75,30.31) -- (168.16,30.66) -- (168.57,31.01) -- (168.96,31.40) -- (169.37,31.75) -- (169.75,32.13) -- (170.13,32.52) -- (170.87,33.31) -- (171.28,33.67) -- (171.67,34.05) -- (173.80,36.50) -- (174.15,36.91) -- (174.50,37.33) -- (174.82,37.76) -- (175.13,38.21) -- (175.44,38.65) -- (175.75,39.10) -- (176.51,40.56) -- (176.83,40.99) -- (177.15,41.43) -- (177.47,41.86) -- (177.79,42.30) -- (178.10,42.74) -- (178.42,43.17) -- (178.72,43.61) -- (179.03,44.06) -- (179.40,44.46) -- (179.70,44.91) -- (180.00,45.36) -- (180.30,45.81) -- (180.59,46.26) -- (180.89,46.71) -- (181.21,47.14) -- (181.52,47.59) -- (181.81,48.05) -- (182.09,48.50) -- (182.36,48.97) -- (182.63,49.44) -- (182.91,49.90) -- (183.18,50.37) -- (183.44,50.84) -- (183.70,51.32) -- (184.53,52.71) -- (184.78,53.19) -- (185.03,53.67) -- (185.27,54.15) -- (185.51,54.64) -- (186.28,56.07) -- (186.51,56.56) -- (186.73,57.05) -- (187.02,57.51) -- (187.25,58.01) -- (187.48,58.50) -- (187.69,58.99) -- (187.91,59.49) -- (188.11,59.99) -- (188.33,60.49) -- (188.55,60.99) -- (188.76,61.48) -- (189.00,61.97) -- (189.21,62.47) -- (189.40,62.98) -- (189.59,63.49) -- (189.66,63.78) -- (189.72,64.02) -- (189.78,64.26) -- (189.90,64.50) -- (189.90,64.74) -- (190.14,64.98) -- (190.26,65.22) -- (190.38,65.46) -- (190.38,65.70) -- (190.38,65.94) -- (190.62,66.18) -- (190.62,66.42) -- (190.74,66.66) -- (190.74,66.90) -- (190.86,67.14) -- (190.98,67.38) -- (191.10,67.62) -- (191.10,67.86) -- (191.22,68.10) -- (191.34,68.34) -- (191.34,68.58) -- (191.46,68.82) -- (191.46,69.06) -- (191.58,69.30) -- (191.58,69.54) -- (191.70,69.78) -- (191.82,70.02) -- (191.82,70.26) -- (191.94,70.50) -- (191.94,70.74) -- (192.06,70.98) -- (192.18,71.22) -- (192.18,71.46) -- (192.30,71.70) -- (192.30,71.94) -- (192.42,72.18) -- (192.54,72.42) -- (192.66,72.66) -- (192.66,72.90) -- (192.78,73.14) -- (192.78,73.38) -- (192.90,73.62) -- (193.02,73.86) -- (193.02,74.10) -- (193.02,74.34) -- (193.14,74.58) -- (193.26,74.82) -- (193.38,75.06) -- (193.38,75.30) -- (193.38,75.54) -- (193.38,75.78) -- (193.50,76.02) -- (193.50,76.26) -- (193.62,76.50) -- (193.62,76.74) -- (193.67,76.78) -- (193.72,77.02) -- (193.78,77.26) -- (193.83,77.50) -- (193.89,77.74) -- (193.94,77.98) -- (193.99,78.22) -- (194.05,78.46) -- (194.10,78.70) -- (194.15,78.94) -- (194.20,79.18) -- (194.25,79.42) -- (194.30,79.66) -- (194.35,79.90) -- (194.39,80.14) -- (194.44,80.38) -- (194.49,80.62) -- (194.53,80.86) -- (194.58,81.10) -- (194.62,81.34) -- (194.67,81.58) -- (194.71,81.82) -- (194.75,82.06) -- (194.80,82.30) -- (194.84,82.54) -- (194.88,82.78) -- (194.92,83.02) -- (194.96,83.26) -- (195.00,83.50) -- (195.04,83.74) -- (195.07,83.98) -- (195.11,84.22) -- (195.15,84.46) -- (195.18,84.70) -- (195.22,84.94) -- (195.25,85.18) -- (195.28,85.42) -- (195.32,85.66) -- (195.35,85.90) -- (195.38,86.14) -- (195.41,86.38) -- (195.44,86.62) -- (195.47,86.86) -- (195.50,87.10) -- (195.53,87.34) -- (195.56,87.58) -- (195.59,87.82) -- (195.61,88.06) -- (195.64,88.30) -- (195.66,88.54) -- (195.69,88.78) -- (195.71,89.02) -- (195.74,89.26) -- (195.76,89.50) -- (195.78,89.74) -- (195.80,89.98) -- (195.82,90.22) -- (195.84,90.46) -- (195.86,90.70) -- (195.88,90.94) -- (195.90,91.18) -- (195.92,91.42) -- (195.93,91.66) -- (195.95,91.90) -- (195.97,92.14) -- (195.98,92.38) -- (196.00,92.62) -- (196.01,92.86) -- (196.02,93.10) -- (196.04,93.34) -- (196.05,93.58) -- (196.06,93.82) -- (196.07,94.06) -- (196.08,94.30) -- (196.09,94.54) -- (196.10,94.78) -- (196.10,95.02) -- (196.11,95.26) -- (196.14,95.46) -- (196.14,97.38) -- (196.14,97.62) -- (196.02,97.86) -- (196.02,98.10) -- (196.02,98.34) -- (196.02,98.58) -- (196.02,98.82) -- (196.14,99.06) -- (196.14,99.30) -- (196.14,99.54) -- (196.14,99.78) -- (196.14,100.02) -- (196.14,100.26) -- (196.14,100.50) -- (196.14,100.74) -- (196.14,100.98) -- (196.14,101.22) -- (196.14,101.46) -- (196.14,101.70) -- (196.14,101.94) -- (196.14,102.18) -- (196.02,102.42) -- (196.02,102.66) -- (196.02,102.90) -- (196.02,103.14) -- (196.02,103.38) -- (196.02,103.62) -- (196.02,103.86) -- (196.02,104.10) -- (195.90,104.34) -- (195.90,104.58) -- (195.90,104.82) -- (195.78,105.06) -- (195.78,105.30) -- (195.78,105.54) -- (195.78,105.78) -- (195.78,106.02) -- (195.78,106.26) -- (195.78,106.50) -- (195.78,106.74) -- (195.78,106.98) -- (195.78,107.22) -- (195.66,107.46) -- (195.66,107.70) -- (195.54,107.94) -- (195.54,108.18) -- (195.42,108.42) -- (195.42,108.66) -- (195.42,108.90) -- (195.42,109.14) -- (195.42,109.38) -- (195.42,109.62) -- (195.30,109.86) -- (195.30,110.10) -- (195.30,110.34) -- (195.30,110.58) -- (195.18,110.82) -- (195.18,111.06) -- (195.18,111.30) -- (195.18,111.54) -- (195.06,111.78) -- (195.06,112.02) -- (195.06,112.26) -- (195.06,112.50) -- (195.06,112.74) -- (194.94,112.98) -- (194.94,113.22) -- (194.94,113.46) -- (194.94,113.70) -- (194.82,113.94) -- (194.82,114.18) -- (194.70,114.42) -- (194.70,114.66) -- (194.70,114.90) -- (194.58,115.14) -- (194.58,115.38) -- (194.58,115.62);  % the shadow of the Earth
\node at (54.90,11.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.94pt}{7.08pt}{G}};
\node at (110.10,37.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.55pt}{6.96pt}{C}};
\node at (63.81,40.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.30pt}{6.58pt}{D}};
\node at (151.72,45.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{6.56pt}{B}};
\node at (99.26,49.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.23pt}{6.92pt}{I}};
\node at (68.83,98.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{6.82pt}{E}};
\node at (110.55,100.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{6.82pt}{O}};
\node at (154.22,102.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.98pt}{6.68pt}{A}};
\node at (174.97,31.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{6.20pt}{F}};
\node at (109.15,55.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.79pt}{6.69pt}{H}};
\node[rotate=-114.51,anchor=base] at (25.41,45.50) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.37pt}{3.87pt}{u}};
\node[rotate=-111.05,anchor=base] at (22.30,52.91) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{9.57pt}{3.87pt}{m}};
\node[rotate=-107.69,anchor=base] at (19.72,60.25) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.84pt}{6.16pt}{b}};
\node[rotate=-105.47,anchor=base] at (18.26,65.18) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.36pt}{3.87pt}{r}};
\node[rotate=-103.23,anchor=base] at (16.97,70.21) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.94pt}{3.87pt}{a}};
\node[rotate=-99.16,anchor=base] at (15.14,79.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.65pt}{5.80pt}{T}};
\node[rotate=-96.65,anchor=base] at (14.34,85.23) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.90pt}{3.87pt}{e}};
\node[rotate=-94.63,anchor=base] at (13.88,89.88) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.36pt}{3.87pt}{r}};
\node[rotate=-92.73,anchor=base] at (13.59,94.27) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.36pt}{3.87pt}{r}};
\node[rotate=-90.49,anchor=base] at (13.45,99.47) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.94pt}{3.87pt}{a}};
\node[rotate=-88.13,anchor=base] at (13.51,104.93) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.90pt}{3.87pt}{e}};
\node[rotate=-1.07] at (186.40,92.65) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{41.43pt}{8.98pt}{ecliptica}};
\end{tikzpicture}}

[Verba Italicis litteris impressa aliquot erroribus scatent ab amanuensium negligentia provenientibus. Probabilis restitutio, ut facile e figura apparet, haec est: « Ab hoc motu, ut vidimus, latitudinem Lunae ambobus temporibus disce [BA vel DE], \textit{eiusque quadratum deme de quadratum semidifferentiae} [OB vel OD] \textit{duarum diametrorum quae est quantitas minutorum} \textit{totius morae}\PrNote{2}{275}{Cfr. supra adn. \textbf{\textit{a}}. }. \textit{Quantitati residuae} [$\overline{\text{OA}}^{2}$ vel $\overline{\text{OE}}^{2}$, sive, quod idem est, $\overline{\text{HB}}^{2}$ vel $\overline{\text{DC}}^{2}$] \textit{adde quadratum differentiae} inter latitudines Lunae in medio eclipsis et eo tempore [$\overline{\text{IH}}^{2}$ vel $\overline{\text{IC}}^{2}$]; radicem huius summae [$\sqrt{\overline{\text{HB}}^{2} + \overline{\text{IH}}^{2}} = \text{IB}$, vel $\sqrt{\overline{\text{DC}}^{2} + \overline{\text{IC}}^{2}} = \text{ID}$] divide per praecessionem Lunae. Quod e tempore initii provenit ..... ». Similiter demonstrantur praecedentes regulae p. 98. — \textsc{Schiaparelli}.]
\ComPar{A43c}{c}{\Go{la-n99}{Pag. 99, l. 22—pag. 100, l. 8}.}{}

[\textit{Calculus superficiei disci lunaris occultatae.}
\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (236.00,168.00);
\draw[line width=1.13pt] (90.23,87.19) circle[radius=79.80];  % the shadow of the Earth about S
\draw[line width=1.23pt] (181.34,86.11) circle[radius=38.87];  % the Moon about V
\draw[line width=1.05pt] (9.95,87.47) -- (220.85,85.86);  % the line ZA
\draw[line width=1.04pt] (162.03,52.38) -- (162.84,120.29);  % the common chord BC
\draw[line width=1.02pt] (89.52,86.87) -- (162.03,52.38);  % SB
\draw[line width=1.10pt] (89.52,86.87) -- (162.84,120.29);  % SC
\draw[line width=1.06pt] (182.01,86.18) -- (162.03,52.38);  % VB
\draw[line width=0.96pt] (182.01,86.18) -- (162.84,120.29);  % VC
\node at (164.47,45.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{7.84pt}{B}};
\node at (125.14,64.98) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.71pt}{4.43pt}{a}};
\node at (175.46,66.72) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.95pt}{4.54pt}{c}};
\node at (87.39,81.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.59pt}{7.04pt}{S}};
\node at (3.98,87.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{7.03pt}{Z}};
\node at (226.49,86.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.80pt}{7.36pt}{A}};
\node at (156.81,91.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.64pt}{7.14pt}{L}};
\node at (186.65,92.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.96pt}{7.13pt}{V}};
\node at (120.71,92.28) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.79pt}{6.69pt}{b}};
\node at (136.31,92.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.13pt}{7.02pt}{N}};
\node at (173.67,91.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.39pt}{7.01pt}{K}};
\node at (164.79,128.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.28pt}{6.81pt}{C}};
\node[rotate=-18.03,anchor=base] at (66.25,160.87) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.55pt}{5.69pt}{u}};
\node[rotate=-11.54,anchor=base] at (74.72,163.10) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{9.84pt}{5.69pt}{m}};
\node[rotate=-5.27,anchor=base] at (83.10,164.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.01pt}{9.05pt}{b}};
\node[rotate=-1.12,anchor=base] at (88.71,164.66) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.49pt}{5.69pt}{r}};
\node[rotate=3.07,anchor=base] at (94.37,164.56) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.11pt}{5.69pt}{a}};
\node[rotate=10.68,anchor=base] at (104.58,163.33) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.84pt}{8.53pt}{T}};
\node[rotate=15.38,anchor=base] at (110.77,161.90) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.04pt}{5.69pt}{e}};
\node[rotate=19.15,anchor=base] at (115.64,160.39) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.49pt}{5.69pt}{r}};
\node[rotate=22.7,anchor=base] at (120.12,158.67) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.49pt}{5.69pt}{r}};
\node[rotate=26.89,anchor=base] at (125.27,156.29) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.11pt}{5.69pt}{a}};
\node[rotate=31.3,anchor=base] at (130.48,153.40) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.04pt}{5.69pt}{e}};
\end{tikzpicture}}

Regulas auctoris ad supputationem \textit{sagittarum} Lunae et umbrae non memini me apud \Nal{276}alios scriptores invenisse; hoc modo possunt demonstrari. Ait \Name{al–Battānī} sagittam LK umbrae $= \dfrac{\text{KA} \times \text{KN}}{2\,\text{SV}}$. Sit \textit{a} semidiametrus umbrae, \textit{c} semidiametrus Lunae, \textit{b} $=$ VS distantia centrorum. Haec distantia per chordam communem BC dividitur in duas partes SL $=$ \textit{y}, LV $=$ \textit{x}; qua re \textit{x} + \textit{y} $=$ \textit{b}. Tunc notum \Name{Euclidis} (II, 13) theorema docet in triangulo SBV esse
\LDisp{}{$a^{2} = b^{2} + c^{2} - 2b{\cdot}x$}
\LDisp{}{$c^{2} = b^{2} + a^{2} - 2b{\cdot}y$}
\LDisp{ergo}{$x = \dfrac{b^{2} - a^{2} + c^{2}}{2b}$\qquad $y = \dfrac{b^{2} + a^{2} - c^{2}}{2b}\,.$}

\noindent Facile nunc est ambas sagittas LK $=$ \textit{a} $-$ \textit{y}, LN $=$ \textit{c} $-$ \textit{x} supputare. Valores nuper inventos linearum \textit{y} et \textit{x} surrogando: $LK = a - y = a - \dfrac{b^{2} + a^{2} - c^{2}}{2b} = \dfrac{2ab - b^{2} - a^{2} + c^{2}}{2b} = \dfrac{c^{2} - (a - b)^{2}}{2b} = \dfrac{1}{2b}\Bigl\{c + (b - a)\Bigr\}\Bigl\{c - (b - a)\Bigr\}\,,$ unde
\LDisp{(\Gr{α})}{$LK = \text{sagitta umbrae} = \dfrac{1}{2SV}\,KA \times KN.$}

\noindent Similiter $LN = c - x = c - \dfrac{b^{2} - a^{2} + c^{2}}{2b} = \dfrac{2bc - b^{2} + a^{2} - c^{2}}{2b} = \dfrac{a^{2} - (b - c)^{2}}{2b} = \dfrac{1}{2b}\Bigl\{a + (b - c)\Bigr\}\Bigl\{a - (b - c)\Bigr\}\,,$
\LDisp{}{$LN = \text{sagitta disci lunaris} = \dfrac{1}{2SV}\,ZN \times KN.$}

\noindent \Name{Al–Battānī} formulam (\Gr{α}) proponit; sagittam disci lunaris a sagitta umbrae directe deducit statuens
\LDisp{(\Gr{β})}{$LN = \text{sagitta disci lunaris} = NK - LK = \text{digiti eclipsis correcti} - \text{sagitta umbrae}.$}

Solutio vere elegantissima.

Postea \Name{al-Battānī} semichordam BL (\textit{dimidium sinum communem}) supputat, utens nota regula BL $= \sqrt{\text{NL} \times \text{LA}}$:
\LDisp{(\Gr{γ})}{dimidius sinus communis $= \sqrt{\text{sag. disc. lun.} \times (\text{digit. diam. lun.} - \text{sag. disc. lun.})}$.}

Aream trianguli BVC (\textit{trianguli Lunae}) invenit multiplicando dimidium sinum communem BL in distantiam LV; haec autem distantia est LV $=$ KV + LK $=$ (semidiam. {☾} $-$ digit. eclipsis correcti) + sagitta umbrae\PrNote{1}{276}{Cod. et Plato perperam « sagittam disci lunaris » habent (p. 99, l. 28-30). }. Similiter \textit{trianguli umbrae} BSC area supputatur. — Quo facto \textit{aream arcus Lunae}, idest sectoris VBNC, deducit multiplicando semidiametrum Lunae VN in \textit{arcum Lunae}, scilicet in arcum BN, e tabulis sumptum auxilio sinus BL. Similiter \textit{arcus umbrae} BK $\times$ semidiametrus SK umbrae $=$ \textit{area arcus umbrae}. — Demum
\LDisp{(\Gr{δ})}{(area arcus {☾} + area arcus umbrae) $-$ (triang. {☾} + triang. umbrae) $=$}
\LDisp{}{$=$ area partis occultatae disci lunaris,}

\noindent quae est area figurae curvilineae NBKC. — \textsc{Schiaparelli}.]
\ComHead{Ad caput XLIV}{A44}{\Nal{277}}{Ad caput XLIV.}
\ComPar{A44a}{a}{\Go{la-n104}{Pag. 104–106}.}{}

Calculus \textit{coniunctionis apparentis Solis et Lunae.}

[Ratio inter coniunctionem apparentem et coniunctionem veram intercedens in eclipsibus Solis, duo diversa problemata gignit. Cum tempus coniunctionis apparentis cognoscatur e directa eclipsis observatione, epocha verae coniunctionis facillime elicitur. Sufficit effectum parallaxis tempore coniunctionis verae supputare; tunc differentia verarum longitudinum Solis et Lunae invenietur, a qua differentia, cognito motu horario synodico vel relativo, facile tempus verae coniunctionis deducetur.
\LFig{\begin{tikzpicture}[x=1.0000pt,y=-1.0000pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (212.00,268.00);
\draw[line width=1.13pt] (24.24,260.57) -- (121.60,222.10);  % the ecliptic AB, from A to the ring S'
\draw[line width=1.13pt] (125.24,220.67) -- (200.80,190.81);  % the ecliptic AB, from the ring S' to B
\draw[line width=1.02pt] (63.78,68.65) -- (113.57,55.63);  % L'L2
\draw[line width=0.87pt] (63.78,68.65) -- (60.34,198.76);  % L'lambda'
\draw[line width=0.90pt] (113.57,55.63) -- (120.56,197.20);  % L2 lambda2
\draw[line width=0.93pt] (60.34,198.76) -- (120.56,197.20);  % lambda'lambda2
\draw[line width=1.22pt] (60.51,198.13) circle[radius=2.42];
\draw[line width=1.08pt] (120.31,196.80) circle[radius=2.04];
\draw[line width=0.86pt] (123.42,221.38) circle[radius=1.96];
\draw[line width=1.12pt] (140.77,214.53) circle[radius=1.99];
\fill[even odd rule] (55.20,250.70) -- (55.00,250.70) -- (54.96,250.58) -- (54.52,250.58) -- (54.48,250.46) -- (54.15,250.46) -- (54.12,250.34) -- (53.32,250.34) -- (53.29,250.46) -- (53.08,250.46) -- (53.04,250.58) -- (52.71,250.58) -- (52.68,250.70) -- (51.64,250.70) -- (51.60,250.58) -- (51.42,250.60) -- (49.71,251.30) -- (49.71,251.50) -- (49.80,251.50) -- (49.83,251.62) -- (50.04,251.62) -- (50.08,251.74) -- (50.40,251.74) -- (50.44,251.86) -- (50.64,251.86) -- (50.68,251.98) -- (50.80,252.01) -- (50.76,252.25) -- (50.56,252.25) -- (50.40,252.50) -- (50.20,252.50) -- (50.17,252.62) -- (49.96,252.62) -- (49.92,252.74) -- (49.60,252.74) -- (49.56,252.86) -- (49.36,252.86) -- (49.32,252.98) -- (49.12,252.98) -- (49.08,253.10) -- (48.64,253.10) -- (48.60,253.22) -- (48.40,253.22) -- (48.36,253.34) -- (48.15,253.34) -- (48.12,253.46) -- (47.92,253.46) -- (47.88,253.58) -- (47.68,253.58) -- (47.64,253.70) -- (47.20,253.70) -- (47.17,253.82) -- (46.83,253.82) -- (46.68,254.06) -- (46.48,254.06) -- (46.44,254.18) -- (46.24,254.18) -- (46.20,254.30) -- (46.00,254.30) -- (45.96,254.42) -- (45.76,254.42) -- (45.73,254.54) -- (45.27,254.54) -- (45.24,254.66) -- (44.92,254.66) -- (44.88,254.78) -- (44.56,254.78) -- (44.52,254.90) -- (44.32,254.90) -- (44.29,255.01) -- (44.08,255.01) -- (44.04,255.13) -- (43.71,255.13) -- (43.68,255.01) -- (43.48,255.01) -- (43.44,254.90) -- (42.76,254.90) -- (42.73,254.78) -- (42.52,254.78) -- (42.48,254.66) -- (42.27,254.66) -- (42.24,254.54) -- (41.80,254.54) -- (41.70,254.44) -- (41.10,254.68) -- (41.08,254.98) -- (40.96,255.01) -- (40.96,255.22) -- (40.83,255.25) -- (40.68,255.50) -- (40.48,255.50) -- (40.44,255.62) -- (40.12,255.62) -- (40.08,255.50) -- (39.27,255.50) -- (39.24,255.62) -- (39.04,255.62) -- (39.04,256.54) -- (37.83,256.58) -- (37.83,256.79) -- (37.71,256.82) -- (37.71,257.26) -- (37.92,257.26) -- (37.96,257.38) -- (38.29,257.38) -- (38.32,257.50) -- (38.44,257.54) -- (38.44,258.34) -- (38.52,258.34) -- (38.56,258.46) -- (39.12,258.46) -- (39.15,258.34) -- (39.40,258.37) -- (39.40,258.70) -- (39.27,258.74) -- (39.12,258.98) -- (39.04,258.98) -- (39.04,259.18) -- (38.80,259.34) -- (38.80,259.42) -- (38.92,259.46) -- (38.92,259.66) -- (39.00,259.66) -- (39.04,259.79) -- (39.24,259.79) -- (39.27,259.91) -- (39.36,259.91) -- (39.40,259.79) -- (39.60,259.79) -- (39.64,259.66) -- (39.85,259.66) -- (39.85,259.58) -- (39.96,259.54) -- (39.96,259.46) -- (40.08,259.42) -- (40.24,259.18) -- (40.44,259.18) -- (40.60,258.94) -- (40.92,258.94) -- (40.96,259.06) -- (41.76,259.06) -- (41.80,258.94) -- (42.00,258.94) -- (42.00,258.74) -- (42.12,258.70) -- (42.12,258.62) -- (42.24,258.58) -- (42.24,258.50) -- (42.36,258.46) -- (42.52,258.22) -- (42.73,258.22) -- (42.76,258.10) -- (43.32,258.10) -- (43.36,257.98) -- (43.56,257.98) -- (43.56,257.90) -- (43.68,257.86) -- (43.83,257.62) -- (43.92,257.62) -- (43.92,257.42) -- (44.17,257.26) -- (44.17,257.06) -- (44.29,257.03) -- (44.29,256.82) -- (44.40,256.79) -- (44.40,256.70) -- (44.29,256.66) -- (44.29,256.22) -- (44.17,256.18) -- (44.17,255.98) -- (44.29,255.94) -- (44.44,255.70) -- (44.76,255.70) -- (44.80,255.58) -- (45.12,255.58) -- (45.15,255.46) -- (45.36,255.46) -- (45.40,255.34) -- (45.60,255.34) -- (45.64,255.22) -- (46.08,255.22) -- (46.12,255.10) -- (46.32,255.10) -- (46.36,254.98) -- (46.68,254.98) -- (46.71,254.86) -- (47.04,254.86) -- (47.20,254.62) -- (47.40,254.62) -- (47.44,254.50) -- (47.76,254.50) -- (47.80,254.38) -- (48.00,254.38) -- (48.04,254.26) -- (48.36,254.26) -- (48.40,254.15) -- (48.73,254.15) -- (48.76,254.03) -- (48.96,254.03) -- (49.00,253.91) -- (49.20,253.91) -- (49.24,253.79) -- (49.68,253.79) -- (49.71,253.66) -- (49.92,253.66) -- (49.96,253.54) -- (50.40,253.54) -- (50.44,253.42) -- (50.88,253.42) -- (50.92,253.30) -- (51.24,253.30) -- (51.27,253.18) -- (51.52,253.22) -- (51.52,253.66) -- (51.27,253.82) -- (51.27,254.62) -- (51.36,254.62) -- (51.40,254.74) -- (52.08,254.74) -- (52.08,254.66) -- (52.20,254.62) -- (52.20,254.54) -- (52.32,254.50) -- (52.48,254.26) -- (52.56,254.26) -- (52.56,254.06) -- (52.68,254.03) -- (52.83,253.79) -- (52.92,253.79) -- (52.92,253.58) -- (53.04,253.54) -- (53.20,253.30) -- (53.29,253.30) -- (53.29,253.10) -- (53.40,253.06) -- (53.40,252.98) -- (53.52,252.94) -- (53.68,252.70) -- (53.88,252.70) -- (53.88,252.62) -- (54.00,252.58) -- (54.15,252.34) -- (54.24,252.34) -- (54.24,252.13) -- (54.36,252.10) -- (54.36,252.01) -- (54.48,251.98) -- (54.48,251.90) -- (54.60,251.86) -- (54.76,251.62) -- (54.96,251.62) -- (55.00,251.50) -- (55.20,251.50) -- (55.20,251.30) -- (55.32,251.26) -- (55.32,250.94) -- (55.20,250.91) -- cycle (43.48,256.46) -- (43.48,256.79) -- (43.24,256.94) -- (43.24,257.15) -- (43.12,257.18) -- (43.08,257.30) -- (42.52,257.30) -- (42.48,257.42) -- (42.15,257.42) -- (42.12,257.54) -- (41.92,257.54) -- (41.92,257.62) -- (41.80,257.66) -- (41.80,257.74) -- (41.68,257.78) -- (41.52,258.01) -- (41.20,258.01) -- (41.17,258.13) -- (40.60,258.13) -- (40.56,258.01) -- (40.32,257.98) -- (40.36,257.86) -- (40.56,257.86) -- (40.60,257.74) -- (40.80,257.74) -- (40.96,257.50) -- (41.29,257.50) -- (41.32,257.38) -- (41.52,257.38) -- (41.68,257.15) -- (41.88,257.15) -- (41.92,257.03) -- (42.24,257.03) -- (42.24,256.94) -- (42.36,256.91) -- (42.52,256.66) -- (42.73,256.66) -- (42.76,256.54) -- (42.96,256.54) -- (43.00,256.42) -- cycle (40.08,256.46) -- (40.68,256.42) -- (40.71,256.54) -- (40.12,256.58) -- cycle (42.00,255.74) -- (42.12,255.70) -- (42.15,255.58) -- (42.48,255.58) -- (42.52,255.94) -- (42.15,255.98) -- cycle;  % the arrow, part 1
\draw[line width=1.00pt,line cap=round] (65.64,12.25)--(65.61,14.38) (65.52,17.67)--(65.42,19.58) (65.23,23.43)--(65.21,24.72) (65.11,28.37)--(65.08,29.90) (64.88,33.60)--(64.85,35.00) (64.70,38.56)--(64.62,41.41) (64.49,44.81)--(64.46,46.46) (64.25,50.33)--(64.26,52.69);
\draw[line width=1.00pt,line cap=round] (64.09,56.42)--(64.01,59.03) (63.93,61.69)--(63.83,64.06) (63.66,68.69)--(63.74,66.42);
\draw[line width=1.00pt,line cap=round] (111.85,13.97)--(111.97,15.05) (112.26,17.49)--(112.34,19.75) (112.39,22.23)--(112.51,24.72) (112.61,27.95)--(112.61,30.19) (112.69,33.39)--(112.75,36.23) (112.84,40.05)--(112.97,41.60) (113.31,44.83)--(113.13,46.98) (113.33,49.99)--(113.46,52.97);
\draw[line width=1.00pt,line cap=round] (63.76,69.54)--(64.54,71.53) (65.08,73.04)--(66.32,76.01) (67.19,78.58)--(68.24,81.00) (69.59,84.32)--(70.20,85.74) (71.60,89.14)--(72.49,91.73) (73.98,95.50)--(74.66,97.29) (76.18,100.92)--(77.02,103.18) (78.41,106.79)--(79.02,108.38);
\draw[line width=1.00pt,line cap=round] (80.51,112.08)--(81.20,113.66) (82.44,116.75)--(82.81,117.76) (84.57,122.22)--(85.09,123.65) (86.32,126.70)--(87.03,128.61) (88.11,131.41)--(88.52,132.53) (90.06,136.43)--(91.12,138.90) (92.61,142.79)--(93.11,144.24) (94.59,148.13)--(95.25,150.08);
\draw[line width=1.00pt,line cap=round] (96.28,152.48)--(97.52,155.45) (99.02,159.30)--(99.52,160.74) (100.98,164.04)--(101.21,165.06) (102.81,168.86)--(103.29,170.35) (104.75,173.84)--(105.36,175.26) (106.64,178.46)--(107.41,180.34) (108.72,183.72)--(109.55,185.94) (110.75,189.12)--(111.44,190.70);
\draw[line width=1.00pt,line cap=round] (112.43,193.44)--(113.12,195.02) (114.06,197.37)--(114.82,199.29) (115.85,201.83)--(116.46,203.42) (117.64,206.47)--(118.29,207.82) (119.61,211.24)--(119.99,212.36) (121.20,215.30)--(121.87,216.87) (122.77,219.49)--(123.83,222.19);
\draw[line width=1.00pt,line cap=round] (113.94,56.67)--(115.28,60.12) (116.48,62.61)--(117.07,64.22) (117.92,66.71)--(118.40,68.20) (119.35,70.92)--(120.16,72.83) (121.32,75.48)--(121.63,76.42) (122.59,79.20)--(123.48,81.26) (124.76,84.45)--(125.35,86.06) (126.28,88.23)--(126.71,89.46);
\draw[line width=1.00pt,line cap=round] (128.20,93.29)--(128.65,94.75) (130.00,98.45)--(130.08,98.51) (131.13,101.42)--(131.41,102.38) (132.64,105.37)--(133.63,108.05) (134.78,110.76)--(135.59,112.52) (136.88,115.98)--(137.39,117.22) (138.60,120.32)--(138.95,121.27) (140.14,124.16)--(140.58,125.29);
\draw[line width=1.00pt,line cap=round] (141.83,128.72)--(142.28,129.99) (143.52,133.15)--(143.94,134.09) (144.99,137.05)--(145.40,138.17) (146.62,141.16)--(147.48,143.34) (148.44,145.89)--(149.52,148.24) (150.34,150.72)--(151.18,152.98) (152.57,156.61)--(153.22,158.33) (154.67,161.60)--(155.28,163.02);
\draw[line width=1.00pt,line cap=round] (156.30,165.92)--(157.01,167.61) (158.12,170.70)--(158.63,171.94) (159.81,175.19)--(160.36,176.36) (161.75,180.44)--(162.43,181.78) (163.86,185.87)--(164.70,187.73) (165.94,190.68)--(166.78,192.94) (168.34,196.57)--(168.96,197.95) (170.55,202.76)--(169.69,200.56);
\draw[line width=1.00pt,line cap=round] (62.93,203.92)--(63.66,205.54) (64.58,207.71)--(65.23,209.35) (66.34,212.04)--(67.18,214.30) (68.09,216.70)--(68.98,218.89) (70.03,221.70)--(70.15,221.85) (71.07,224.28)--(72.01,226.70) (73.04,229.06)--(73.93,231.65) (74.83,233.83)--(75.58,235.77);
\draw[line width=1.00pt,line cap=round] (77.15,239.67)--(76.32,237.57);
\draw[line width=1.00pt,line cap=round] (123.12,202.52)--(123.84,204.33) (125.27,207.72)--(125.96,209.30) (127.38,212.72)--(128.09,214.41) (129.72,215.20)--(129.67,215.68) (129.94,218.81)--(129.15,216.94);
\node at (71.51,10.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{6.84pt}{Z}};
\node at (75.10,11.05) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.05pt}{9.63pt}{′}};
\node at (117.83,11.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{7.08pt}{Z}};
\node at (124.57,9.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{3.48pt}{2}};
\node at (119.28,53.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.03pt}{8.27pt}{L}};
\node at (124.57,49.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{3.96pt}{2}};
\node at (55.27,67.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{7.79pt}{L}};
\node at (58.22,67.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.85pt}{10.08pt}{′}};
\node at (50.45,197.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{7.64pt}{λ}};
\node at (55.26,197.75) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.65pt}{15.58pt}{′}};
\node at (127.93,192.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.56pt}{7.99pt}{λ}};
\node at (132.97,187.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{3.84pt}{2}};
\node at (132.64,212.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{6.90pt}{σ}};
\node at (138.87,207.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.12pt}{3.24pt}{2}};
\node at (145.93,219.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.59pt}{7.57pt}{S}};
\node at (150.95,214.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.62pt}{3.48pt}{2}};
\node at (123.28,229.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.98pt}{6.97pt}{S}};
\node at (126.47,228.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{1.83pt}{8.71pt}{′}};
\node at (172.88,208.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.36pt}{8.27pt}{Σ}};
\node at (198.73,184.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.90pt}{B}};
\node at (78.49,244.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.85pt}{8.07pt}{σ}};
\node at (83.15,242.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.44pt}{9.17pt}{′}};
\node at (22.12,255.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.01pt}{8.02pt}{A}};
\node[rotate=21.56] at (44.30,246.05) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{33.10pt}{7.82pt}{ecliptica}};
\end{tikzpicture}}

Sed cum datum sit tempus verae coniunctionis, ad coniunctionem apparentem deducendam necesse est cognoscere parallaxim tempore apparentis coniunctionis, quod ipsum tempus ignotum est. Problema igitur directe non potest resolvi, sed tantum per adproximationes. \Name{Al–} \Name{–Battānī} aliquot subsequentibus correctionibus adproximatis utitur, et hoc modo procedit.

Sit AB ecliptica in regione sphaerae caelestis in qua Sol et Luna consistunt tempore eclipsis; tempore coniunctionis verae (qualis nempe ex centro Terrae conspiceretur, et qualis e tabulis astronomicis deducitur) sit L′ locus verus Lunae, S′ locus verus Solis, L′S′ perpendicularis ad AB. Sit L′Z′ directio circuli verticalis Lunae eodem temporis momento; ob parallaxim altitudinis Luna observatori apparebit non in L′, sed in \Gr{λ}′. Si ex \Gr{λ}′ ducatur perpendicularis \Gr{λ}′\Gr{σ}′, arcus eclipticae S′\Gr{σ}′ manifeste id erit quod \Name{al–Battānī} \textit{primam parallaxim} [longitudinis] vocat, nempe differentia longitudinis quae re vera observatur inter Solem S′ et Lunam \Gr{λ}′ tempore verae coniunctionis; quod temporis momentum nos \Gr{ϑ} appellabimus. In casu quem figura repraesentat, Luna est ab occasu nonagesimi (seu gradus qui 90° ab ascendente distat); et quoniam Luna in ecliptica retro est respectu Solis (scilicet \Gr{σ}′ retro respectu S′), ei quodam tempore opus erit ut longitudinem Solis consequatur. Hoc temporis spatium est quod invenire debemus.

Si effectus parallaxis in longitudine semper unus idemque maneret, sufficeret arcum S′\Gr{σ}′ per motum horarium relativum duorum luminarium dividere; tempus quaesitum proveniret. At parallaxis celeri gressu mutatur; et quoniam intervallum inter coniunctionem veram et apparentem potest duas horas fere interdum attingere, ne eam quidem uniformi modo mutari arbitrari possumus. Si igitur, ut \Name{al–Battānī} iubet, parallaxim longitudinis S′\Gr{σ}′ sumimus et per motum horarium relativum dividimus, non invenimus tempus quo coniunctio apparens respectu verae retardatur, sed tantum quantitatem illi tempori vicinam. Sit \Gr{ε}′ hoc tempus vero proximum, nempe, ut \Name{al–Battānī} dicit, \textit{horae primae parallaxis}. Addatur tempori \Gr{ϑ}; exibit prima adproximatio problematis et temporis quaesiti, scilicet \Gr{ϑ} + \Gr{ε}′.

\Nal{278}Postea arcus S′\Gr{σ}′ addatur longitudini Lunae, anomaliae, et argumento latitudinis; hoc est ponatur Lunam in orbita sua caelesti a L′ ad L² progressam esse, percurrendo arcum L′L² $=$ S′\Gr{σ}′. Pro tempore correcto \Gr{ϑ} + \Gr{ε}′ rursus ascendens determinetur; et per novum locum L² Lunae denuo parallaxis altitudinis L²\Gr{λ}² supputetur; \Gr{λ}² erit locus in quo Luna cernetur tempore \Gr{ϑ} + \Gr{ε}′. Parallaxis longitudinis (\textit{parallaxis secunda} Albatenii) erit \Gr{Σσ}², determinata perpendicularibus ex L² et \Gr{λ}² ad eclipticam ductis. Sit S² locus Solis tempore \Gr{ϑ} + \Gr{ε}′. Si S² et \Gr{σ}² inter se congruerint, problema resolutum erit. Secus nova correctio tempori \Gr{ϑ} + \Gr{ε}′ erit inferenda, ut exeat tempus coniunctionis apparentis; similiter \textit{parallaxis secunda} denuo corrigenda, licet semper multo vicinior sit veritati quam prima parallaxis.

Qua re, \Name{al–Battānī} inquit, si \textit{secundam parallaxim} per motum horarium relativum duorum luminarium diviserimus, inveniemus correctionem \Gr{ε}² temporis meliorem correctione \Gr{ε}′. Hanc \Gr{ε}² vocat \textit{horas secundae parallaxis}. Pro novo tempore exactiore \Gr{ϑ} + \Gr{ε}² rursus ascendens, medium Caelum, locus Lunae, anomalia Lunae inveniantur; ab iis nova parallaxis (\textit{tertia parallaxis}) deducatur. Si haec fuerit aequalis secundae, problema resolutum erit, et tempus \Gr{ϑ} + \Gr{ε}² indicabit tempus coniunctionis apparentis; nam tunc certissime sciemus parallaxim secundam et tertiam exacte esse aequales differentiae verarum longitudinum Solis et Lunae, qua re luminarium longitudines apparentes inter se aequales exstare.

Sed ex hoc \Name{al–Battānī} quaedam \textit{falsa} concludit, Italicis litteris impressa p. 104, l. 41––42, p. 105, l. 1–3, 24–25, 34, p. 110, l. 25–26. Dicit enim: Si tertia parallaxis aequalis est secundae, etiam longitudines apparentes duorum luminarium sunt aequales. Qua re si tertia parallaxis a secunda differt quadam quantitate, eadem differunt inter se longitudines apparentes correspondentes Solis et Lunae; id est ea quantitate tertia parallaxis excedere debet differentiam verarum longitudinum Lunae et Solis. — Id verum non est; nam ex eo quod duae differentiae inter se coaequantur cum nullae sint, minime consequitur eas etiam esse aequales quando nullae non sunt.

Sit \Gr{Δ} differentia longitudinum apparentium, quam ut investigemus restat, verae longitudini Lunae applicando tertiam parallaxim: debemus hanc differentiam residuam in nihilum redigere, aliquantum rursus corrigentes tempus \Gr{ϑ} + \Gr{ε}². Sufficit velocitatem motus apparentis relativi Solis et Lunae in longitudine supputare; per hanc velocitatem dividatur \Gr{Δ}, proveniet tempus coniunctionis apparentis. — Pro quantitate \Gr{Δ}, \Name{al–Battānī} perperam \textit{differentiam inter secundam et tertiam parallaxim} adhibet. Si hic \textit{error} excipiatur, \Name{Albatenii} supputatio vera est, et hoc modo explicatur:

Motus relativus apparens horarius Lunae et Solis deducitur a motu relativo horario vero quem tabulae praebent (\textit{praecessio Lunae respectu Solis,} ut Arabes dicunt), ab hoc demendo (et nunquam ei \textit{addendo}) variationem horariam parallaxis, absolute consideratam sine distinctione signi. Si ea uniformis esset, id est proportionalis ad variationem anguli horarii, variatio parallaxis respondens minuto temporis facillime inveniretur differentiam inter duas parallaxes repertas dividendo per minuta temporis ab altera ad alteram elapsa. At variatio tam rapide mutatur, ut ne intra spatium quidem unius horae possit aequabilis censeri; calculus igitur pro tam longo temporis intervallo duci nequit. Oportet altera saltem adproximatione uti, nempe alteram saltem parallaxim determinare et tempus \Gr{ϑ} + \Gr{ε}′ ei correspondens. Error huius temporis erit tunc parva fractio horae, in qua licebit variationem parallaxis existimare uniformem, et uniformem quoque motum relativum apparentem longitudinis. Melius etiam si tertiam parallaxim supputemus, et tempus \Gr{ϑ} + \Gr{ε}² ei respondens.— Problema nunc est cognoscere velocitatem horariam motus relativi apparentis in brevi temporis intervallo necessario ad redigendam in nihilum differentiam residuam \Gr{Δ} longitudinum apparentium.

\Nal{279}\Name{Al–Battānī} p. 105, l. 6–24, statuit breve temporis intervallum in quo variatio parallaxis uniformis censenda sit non posse excedere $\qfrac{1}{6}$ horae, seu 10\textsuperscript{\textit{m}} anguli horarii in tempore. Duarum parallaxium quibus opus est uti, una iam nota est, et angulo horario \Gr{ϑ} + \Gr{ε}² respondet, ut nuper vidimus. Auctor duos distinguit casus:

1. Si angulus horarius seu tempus \Gr{ϑ} + \Gr{ε}² ab hora integra proxima magis $\qfrac{1}{6}$ horae differt, oportet nos parallaxim novam pro tempore \Gr{ϑ} + \Gr{ε}² + $\qfrac{1}{6}$ vel \Gr{ϑ} + \Gr{ε}² $-$ $\qfrac{1}{6}$ directe supputare. Differentia duarum parallaxium erit variatio parallactica in $\qfrac{1}{6}$ horae; eam in 6 multiplicando inveniemus motum parallacticum horarium, qui demendus erit a « praecessione Lunae » (motu horario relativo longitudinis verae), ut exeat « \textit{motus aequatus} » Albatenii, scilicet motus horarius relativus apparens longitudinis amborum luminarium. — Tabulis Theonis uti non possumus, quia proximum datum in his tabulis respondet intervallo maiori $\qfrac{1}{6}$ horae ab angulo horario \Gr{ϑ} + \Gr{ε}².

2. At si fractio horae in tempore \Gr{ϑ} + \Gr{ε}² minor est $\qfrac{1}{6}$ aut maior $\qfrac{5}{6}$ (exempli gratia $\qfrac{1}{8}$, $\qfrac{1}{10}$ ..... aut $\qfrac{7}{8}$, $\qfrac{9}{10}$ .....), calculum brevius ducere possumus utentes hora integra proxima, scilicet tanquam intervallum sumentes $\qfrac{1}{8}$, $\qfrac{1}{10}$ ..... Limites intervalli tunc erunt angulus horarius \Gr{ϑ} + \Gr{ε}² cuius parallaxis iam nota, et angulus horarius constans horis integris, cuius parallaxis indicatur in tabulis Theonis. Hoc modo aliquid laboris vitatur. — Manifeste tale commodum haberi nequit nisi intervallum $\qfrac{1}{8}$, $\qfrac{1}{10}$ ..... horae sumatur; intervallum $\qfrac{1}{6}$ vitari debet, nam extra horam integram ducit. — « \textit{Motus aequatus} » ut antea supputabitur.

\Name{Al–Battānī} postea iure observat parallaxim longitudinis decrescere cum tempore et angulo horario, si Luna inter ascendens et nonagesimum consistat; crescere, si Luna inter nonagesimum et descendens reperiatur. In priore casu docet (l. 27–33) $\qfrac{1}{6}$ horae \textit{demere} de \Gr{ϑ} + \Gr{ε}² ad efficiendum intervallum inter angulos horarios \Gr{ϑ} + \Gr{ε}² et \Gr{ϑ} + \Gr{ε}² $-$ $\qfrac{1}{6}$; in casu posteriore \textit{addere} $\qfrac{1}{6}$ horae, ut intervallum inter angulos horarios \Gr{ϑ} + \Gr{ε}² et \Gr{ϑ} + \Gr{ε}² + $\qfrac{1}{6}$ proveniat. Hoc praeceptum dat ut nova parallaxis auxiliaria semper maior sit parallaxe anguli \Gr{ϑ} + \Gr{ε}². Res \textit{utilis} ad vitandos errores signi, at non \textit{necessaria}; praesertim cum praeceptum ad casum 1. tantum pertineat, non ad 2.

Demum per \textit{motum aequatum} dividatur differentia residua \Gr{Δ} longitudinum apparentium Solis et Lunae; proveniet tempusculum \Gr{τ}, quod tempori adproximato \Gr{ϑ} + \Gr{ε}² addendum aut detrahendum erit, prout Luna eo tempore \Gr{ϑ} + \Gr{ε}² Solem in longitudine sequebatur aut praecedebat. Prodibit \textit{tempus quaesitum coniunctionis apparentis}.

Omnia auctoris praecepta ita breviter exponi possunt. Pro dato tempore \Gr{ϑ} verae coniunctionis supputetur prima parallaxis et per « praecessionem Lunae » dividatur; exibit tempus \Gr{ε}′ qui primam adproximationem \Gr{ϑ} + \Gr{ε}′ dabit. Hoc novo tempore \Gr{ϑ} + \Gr{ε}′ rursus longitudines Solis et Lunae, anomalia Lunae, ascendens supputentur; ab iis nova parallaxis deducatur, quae, per praecessionem Lunae divisa, tempus \Gr{ε}² praebebit; hinc secunda adproximatio \Gr{ϑ} + \Gr{ε}². Hoc tertio tempore denuo longitudines Solis et Lunae, anomalia Lunae, ascendens supputentur; tertia parallaxis ab iis cognoscatur. Ea addatur verae longitudini Lunae; exibit longitudo apparens Lunae. Si haec fuerit longitudini Solis apparenti aequalis, problema resolutum erit. Si differentia ± \Gr{Δ} exstiterit, motus horarius relativus apparens Solis et Lunae (« motus aequatus ») supputetur ut supra docuimus; per eum dividatur \Gr{Δ}: tempus ex divisione proveniens iuxta suum signum applicetur ad \Gr{ϑ} + \Gr{ε}²; exibit tempus coniunctionis apparentis. — \textsc{Schiaparelli}.]

Ratio qua \Name{al–Battānī} operatur a ratione vetustiorum aliquantum differt. Iuvat quae \Name{al–Khāzinī}, \textit{az–zīǵ as–sanǵarī,} fol. 80,r.–81,r. (tractat. VIII, pars II, cap. II « de corrigendis horis medii eclipsis ») narrat referre.

« \textit{Methodus prima,} iuxta \Name{Ptolemaeum}. — Dicit: Cognoscamus distantiam horarum \Nal{280}verae coniunctionis a meridie, altitudinem Lunae, parallaxim Lunae in circulo altitudinis. Ab hac parallaxe parallaxim Solis demamus; restat parallaxis apparens. Per has horas veras angulum longitudinis deprehendamus, et ab eo parallaxim in longitudine, quam \textit{primam parallaxim} vocabimus. Eam per praecessionem veram Lunae dividamus: exibunt \textit{horae primae parallaxis,} quas dememus ab horis verae coniunctionis si Luna minus 90° ab ascendente distaverit, secus addemus. Prodibunt \textit{horae secundae coniunctionis}. Iterum per has horas deprehendamus altitudinem Lunae, parallaxim apparentem, angulum longitudinis, et parallaxim longitudinis quam \textit{secundam parallaxim} vocabimus. Si aequalis fuerit primae parallaxi, horae secundae coniunctionis erunt ipsae horae medii eclipsis; si diversa, eam aequare nobis opus erit. Aequatio haec est: Cognoscamus differentiam inter duas parallaxes illas; postea proportionem resolvendo
\LCenter{« quantitas incognita : differentia $=$ differentia : parallaxis minor,}

\noindent « nempe quadratum differentiae per minorem parallaxim dividendo, inveniemus quantitatem incognitam (\textit{al–ǵuz’ al–maǵhūl}). Hanc addamus differentiae, si parallaxis secunda fuerit maior prima, aut de differentia demamus, si prima maior; exibit differentia aequata, quae, addita primae parallaxis longitudinis, \textit{parallaxim aequatam} efficiet. Hanc per veram praecessionem Lunae dividamus; exibunt \textit{horae parallaxis apparentis}. Eas demamus ab horis coniunctionis verae si Luna ab ascendente minus 90° distaverit, secus addamus; prodibunt \textit{horae aequatae praecisae (murattabah) medii eclipsis}. — In his determinemus veros locos amborum luminarium et nodi, anomaliam Lunae, Lunae altitudinem, parallaxim lunarem latitudinis eiusque plagam; a loco Lunae apparenti et a nodo cognoscemus latitudinem veram Lunae, et deprehendemus eius latitudinem correctam.

« \textit{Methodus secunda,} e traditione accepta (\textit{‘amaluhu mursalan}). — Dicunt \Name{Thābit}\PrNote{1}{280}{Obiit 288 heg., 901 Chr.; \Name{Suter}, p. 34-38, nr. 66.}, auctores \textit{Tabulae Probatae}\PrNote{2}{280}{Quam astronomi khalifae al-Ma’mūn condiderunt. }, et \Name{Indi}: Cognoscamus distantiam horarum coniunctionis verae a meridie, et parallaxim Lunae in longitudine; parallaxim per veram praecessionem Lunae dividamus, exibunt \textit{horae primae parallaxis}. Si Luna ab ascendente minus 90° distaverit, eas ab horis verae coniunctionis demamus ut exeant \textit{horae secundae coniunctionis}; item primam parallaxim longitudinis de gradu coniunctionis demamus, et proveniet \textit{locus} \textit{apparens Lunae}. Si contra amplius 90° distaverit Luna ab ascendente, horas primae parallaxis addemus horis coniunctionis verae ut exeant \textit{horae secundae coniunctionis,} atque primam parallaxim adiiciemus gradui coniunctionis ut prodeat \textit{locus apparens Lunae}. — Postea his horis utendo rursus parallaxim longitudinis supputemus; si fuerit aequalis primae parallaxi, horae secundae coniunctionis erunt ipsae horae medii eclipsis, et Luna apparens erit Luna medii eclipsis. Si autem duae illae parallaxes fuerint diversae, secundam per praecessionem veram Lunae dividamus; exibunt \textit{horae secundae parallaxis}. Eas addamus horis coniunctionis verae, parallaxim autem gradui coniunctionis, aut demamus ut supra diximus. Provenient \textit{horae tertiae coniunctionis}. Si haec fuerit aequalis secundae, erit ipsa quod quaeritur; si differens, quartum et quintum horas coniunctionis supputabimus, nec desinemus calculos hoc modo pluries iterare usque quo numerum invenerimus numero praecedenti aequalem. Horae quae postremo exibunt erunt \textit{horae medii eclipsis,} et Luna apparens ipsa erit quae quaerebatur.

« \textit{Methodus tertia,} iuxta \Name{al–Battānī}. — Dicit: Distantiam inter horas coniunctionis verae et meridiem sumamus, atque parallaxim longitudinis aequatam investigemus, quae \Nal{281}erit \textit{prima parallaxis}. Eam per praecessionem veram Lunae dividamus; provenient \textit{horae} \textit{primae parallaxis}. Si Luna minus 90° ab ascendente distaverit, eas ab horis verae coniunctionis, et primam parallaxim a gradu [eiusdem coniunctionis] dememus; si magis 90° distaverit, ambas res addemus; provenient \textit{horae secundae coniunctionis,} et \textit{locus apparens} \textit{Lunae}. Per has quantitates iterum parallaxim longitudinis cognoscamus; postea ut supra operemur eam per praecessionem Lunae dividendo, et additione et subductione deinde utendo. Si secunda parallaxis ipsa fuerit aequalis primae, et \textit{horae tertiae coniunctionis} aequales horis secundae, erunt hae horae medii eclipsis, atque Luna apparens erit quae quaerebatur. At si secunda parallaxis fuerit a prima diversa, differentiam inter eas\PrNote{1}{281}{\Name{Albatenii} error, de quo cfr. p. 278. Brevitatis studio \Name{al–Khāzinī} casum simpliciorem considerat, cum scilicet prima adproximatio \Gr{ϑ} + \Gr{ε}′ sufficiat.} dividamus per praecessionem \textit{apparentem in ea hora}\PrNote{2}{281}{\Name{Al-Battānī} p. 105, l. 23 et 33.}, \textit{et non per praecessionem veram} (\AR{وقسمناه على السبق المرئي لتلك الساعة خاصة دون سبقه الحقيقي}); quod proveniet erit fractio horae. Si secunda parallaxis fuerit maior prima, fractionem addemus horis secundae parallaxis ut fiant \textit{aequatae}; si autem secunda fuerit minor prima parallaxe, fractionem dememus, inveniemusque \textit{horas aequatas}. Postea si gradus coniunctionis ab ascendente minus 90° distaverit, has horas aequatas de horis verae coniunctionis dememus; si distantia maior 90°, horas aequatas addemus. Quod a subductione aut additione proveniet erunt \textit{horae medii eclipsis}. — Postea has horas aequatas multiplicemus in motus Solis, Lunae, nodi, anomaliae Lunae; producta addamus locis correspondentibus tempore coniunctionis, si horae aequatae erant additivae, aut demamus si horae erant subtractivae; nodo tantum excepto, cum quo operandum est contrarie\PrNote{3}{281}{Hoc praeceptum \Name{al-Battānī} p. 106, l. 7--11, explicate non habet; sed facile subauditur, nam motus nodi est retrogradus. }. Exibunt \textit{loca praecisa} (\textit{al–murattabah}) ».

\Name{Ḥabash}, f. 133,r.–134,v., methodum Ptolemaicam sequitur.
\ComPar{A44b}{b}{\Go{la-n106}{Pag. 106, l. 22-26}.}{}

\textit{Latitudines apparentes} intra quas Luna esse debet ut eclipsis Solis fiat.

[Hi limites latitudinis in codice omnino falsi; multo melius apud Platonem. Nam horum terminorum
\LDisp{}{maximus $=$ max. semidiam. {⊙} + max. semid. {☾} $=$ $\qfrac{1}{2}$ (33′ 40″ + 35′ 20″) $=$ 34′ 30″}
\LDisp{}{minimus $=$ min. semidiam. {⊙} + min. semid. {☾} $=$ $\qfrac{1}{2}$ (31′ 20″ + 29′ 30″) $=$ 30′ 25″.}

\noindent Diametri Albatenianae Solis et Lunae sunt p. 58. — \textsc{Schiaparelli}.]

Hunc locum fusius exponunt \textit{Tabulae Alphonsinae}: « Est ergo regula \Name{Albategni} de necessitate eclipsis Solis talis: quod inveniantur semidiameter Solis et semidiameter Lunae tempore verissimae coniunctionis: et iungentur simul. Et ad idem tempus inveniatur latitudo Lunae visa. et tunc si latitudo Lunae visa fuerit aequalis aggregato ex semidiametris Solis et Lunae: transibit Luna prope Solem: et non eclipsabitur Sol. Et si latitudo Lunae fuerit maior: impossibile est fieri eclipsim Solis. Sed si latitudo fuerit minor quam aggregatum ex semidiametris: necessario fit eclipsis Solis » (\textit{Tabulae astronomicae Divi} \Name{Alphonsi} \textit{Regis Romanorum et Castellae, nuper quam diligentissime cum additionibus emendatae,} Venetiis 1518, fol. 19,r., prop. XXXII).
\ComPar{A44c}{c}{\Go{la-n106}{Pag. 106, l. 31-33}.}{}

[« \textit{Si hoc deprehendere calculo mavis} ..... ». — Totus hic locus, Italicis litteris impressus, manifeste alio deperdito surrogatus est ab imperito viro. Explicari debebat alia ratio \Nal{282}supputandi diametrum apparentem Solis, sed ad eam nihil pertinent quae nunc in cod. et apud Platonem scripta leguntur. Quid in vero textu \Name{al–Battānī} esset, et qualis nova ratio, fortasse coniici potest e pag. 58, l. 31 et seqq., ubi auctor animadvertit diametros apparentes Solis esse proportionales ad velocitatem motus zodiacalis horarii. Hic motus est in tabella t. II, p. 88. Regula igitur haec erat: « Minimam diametrum apparentem Solis (31′ 20″) multiplica in motum horarium inaequalem Solis qui datae anomaliae Solis respondeat; productum per minimum motum horarium 2′ 23″ divide ». — \textsc{Schiaparelli}.]
\ComHead{Ad caput XLVII}{A47}{}{Ad caput XLVII.}
\ComPar{A47a}{a}{\Go{la-n115}{Pag. 115, l. 15 et 19}.}{}

« \textit{Columna latitudinis borealis, afīǵiyūn septentrionum appellata} ..... \textit{Columna latitudinis australis, ferīǵiyūn austri appellata} ». — Plato: « \textit{effregion septentrionalis} », « \textit{effregio meridiana} »; item in tabula latitudinum planetarum superiorum, t. II, p. 140, quae ex \textit{Almagesto} ed. Halma t. II, p. 412–13 est sumpta, ad marginem ultimae columnae scriptum legitur: \AR{افيثخون هو الشمال فرنجيون هو الجنوب} « \Gr{ἀπόγειον} est septentriones, \Gr{περίγειον} auster ».

Quo modo Graeca haec vocabula ad plagas latitudinum superiorum planetarum pertineant, primo aspectu non liquet. In tabula \Name{Ptolemaei} columna latitudinis borealis \Gr{βόρειον πέρας} « terminus borealis » inscribitur, columna latitudinis australis \Gr{νότιον πέρας} « terminus australis ». Sed in versione Latina Almagesti quam \Name{Gherardus Cremonensis} ex Arabico fecit\PrNote{1}{282}{\textit{Almagestum} Cl. \Name{Ptolemei Pheludiensis Alexandrini} \textit{astronomorum principis; opus ingens ac nobile omnes celorum motus} \textit{continens Felicibus astris eat in lucem ductu Petri Liechtenstein}, Venetiis 1515, f. 149,r. — Fuit Gherardus annis 1114-1187.}, prior columna « \textit{Efegion–Septentrio} », posterior « \textit{Efregion–Meridies} » inscribitur. Haec igitur ab Arabicis Almagesti exemplaribus \Name{al–Battānī} mutuatus est. Talia nomina ex eo orta puto, quod in Ptolemaei systemate latitudo trium superiorum planetarum borealis fit quotiescumque centrum epicycli est in illo excentrici segmento in quo reperitur apogeum excentrici; australis quando est in illo in quo perigeum consistit.

Eadem Graeca vocabula, in scriptura Arabica haud paucum deturpata, invenio apud \Name{al–} \Name{-Khāzinī}, \textit{az–zīǵ as–sanǵarī,} at sensu contrario usui Albateniano. Nam (cod. Vatic., f. 167 pro Saturno, 178 pro Iove, 176 pro Marte) in tabulis latitudinum planetarum superiorum hos titulos semper habet: \AR{افرنجٮون زحل وهو صاعد في الشمال} « \Gr{περίγειον} Saturni [aut Iovis, aut Martis], et id [est] ascendens in plaga boreali »; \AR{افحٮون زحل وهو هابط في الجنوب} « \Gr{ἀπόγειον} Saturni, et id [est] descendens in plaga australi ».

E Platonis versione puto ea vocabula irrepsisse in librum Iohannis \Name{Schoneri}\PrNote{2}{282}{Natus in vico Karlstadt prope Würzburg anno 1477, mortuus Norimbergae 1547. }, qui \textit{Tabulae resolutae astronomicae} (Witenbergae 1587) inscribitur. Ibi enim, p. 27, haec invenio: « et quod in communi angulo inveneris de latitudine septentrionali aut meridionali, extra notabis cum parte sua latitudinis aut septentrionali, quae \textit{efregion septentrionale} dicitur, aut meridionali, quae \textit{efregion meridionale} nominatur, et sicuti tituli in capitibus tabularum admonent ». Qua re in tabulis latitudinum planetarum superiorum, columna latitudinis borealis « \textit{effregion septentrionale} » inscribitur, latitudinis australis « \textit{effregion meridionale} ».
\ComPar{A47b}{b}{\Go{la-n116}{Pag. 116, l. 24}.}{\Nal{283}}

I. — « \textit{Ob eorum velocem circa Solem cursum} ».— Similiter infra, p. 117, l: 11. Planetae inferiores a \Name{Platone Atheniensi} \Gr{ἰσοδρόμοι ἡλίῳ} « cursum Solis aequantes » appellantur; a \Name{Ptolemaeo} IX, 1 (ed. Halma t. II, p. 115, ubi versio parum bona), \Gr{περὶ αὐτὸν ἀεὶ} \Gr{φερόμενοι} « circa eum [scil. Solem] semper ducti ». His et similibus scriptorum Graecorum Latinorumque locutionibus nonnisi apparentem Veneris et Mercurii motum circa Solem, dextrorsum et sinistrorsum, indicari, doctissime ostendit G. \Name{Schiaparelli}, \textit{I precursori di Copernico nell’antichità,} Milano 1873. Cfr. quoque \Name{Hultzsch}, s. v. \textit{Astronomie,} in \Name{Pauly}– \Name{Wissowa}, \textit{Real–Encyclopädie der classischen Altertumswissenschaft,} t. II, col. 1859.

Item XIII saec. Chr. \Name{al–Qazwīnī}, \textit{Cosmographia,} tract. I, cap. III (t. I, p. 34 in edit. Kahirensi anni 1311 heg.) Mercurium dicit « multas habere retrogradationes et praegressiones, atque \textit{circa} Solem revolvi \AR{يدور حول الشمس} ».

II. — Scribit \Name{Ibn Yūnus}, introd. (\Name{Caussin} p. 70): « [Ex erroribus] quoque sunt quae speciatim evenerunt Muḥammadi ibn Ǵābir ibn Sinān \Name{al–Battānī} in plaga\PrNote{1}{283}{\Name{Caussin}: « s’est trompé sur la latitude »; vocis \AR{جهة} significationem technicam non agnovit, qua re \AR{في جهة} « in plaga » male interpretatus est « quoad, quod attinet ».} latitudinis Mercurii [statuenda] ». Errorem non invenio; praecepta p. 115–16 et tabulae non differunt a quae Ptolemaeus habet. Fortasse Ibn Yūnus exemplar operis Albateniani hoc loco mendosum prae manibus habebat, ut ipse cod. Escurialensis (non vero Plato) p. 116.
\ComHead{Ad caput XLVIII}{A48}{}{Ad caput XLVIII.}
\ComPar{A48a}{a}{\Go{la-n117}{Pag. 117, l. 28-29}.}{}

\textit{Arcus « aequatoriales » apparitionum} planetarum.

Iuxta \Name{al–Battānī} hos vere esse \textit{aequatoris} arcus, patet etiam e sequentibus praeceptis, ubi arcus comparandi dicuntur cum arcu ascensionis rectae (« temporibus occasuum vel ascensionum ») respondente differentiae longitudinis inter Solem et planetam datum. Idemque e fine XLIX capitis, p. 120, apparet.

\Name{Ptolemaeus} contra arcus \textit{eclipticae,} scilicet ipsam differentiam longitudinis delegit\PrNote{2}{283}{In \textit{Almag.} XIII, 7 (ed. Halma t. II, p. 420-2) supputavit quoque minimam depressionem Solis sub horizonte necessaria ut hi ortus et occasus heliaci planetarum fieri possint; invenit pro Saturno 11°, pro Iove 10°, pro Marte 11° $\qfrac{1}{2}$, pro Venere 5°, pro Mercurio 10°. Cfr. R. \Name{Wolf}, \textit{Handbuch der Astronomie,} Zürich 1890-93, t. I, p. 423-24, § 191,\textit{c}, qui miro modo se hos numeros in Almagesto non reperisse fatetur; quae in Almagesto desunt sunt quantitates arcuum stellarum fixarum (cfr. adn. \textbf{\textit{b}} ad cap. XLIX). }: « Ex ea consideratione observationum ortuum planetarum invenimus prope (\Gr{περί}) initium Cancri in universum (\Gr{ὡς ἐπίπαν}) Saturnum apparere (\Gr{ἀνατέλλει}) cum a Sole vero 14° distet, Iovem 12° $\qfrac{1}{2}$ + $\qfrac{1}{4}$, Martem 14° $\qfrac{1}{2}$, Venerem vespere 5° $\qfrac{2}{3}$, Mercurium vespere 11° $\qfrac{1}{2}$ » (\textit{Almag.} XIII, 7, ed. Halma t. II, p. 418–19). At cum hos apparitionum limites Ptolemaeus prope initium Cancri definivisset, ubi aequator et ecliptica fere sunt paralleli et ascensiones rectae paulo ab arcubus correspondentibus zodiaci diversae, absque sensibili errore potuit al–Battānī numeros limites Ptolemaicos in aequatorem transferre.

\Nal{284}Iure \Name{al–Battānī} maluit elementa calculi in arcubus aequatoris supputare; nam, si arcus essent eclipticae, in eodem climate haud paulum in diversis anni partibus mutarentur ob variam inclinationem eclipticae respectu horizontis\PrNote{1}{284}{[Animadvertendum tamen est arcus illos tam aequatoris quam eclipticae diversos esse pro diversis Terrae latitudinibus. — \textsc{Schiaparelli}.]}.

Arcum apparitionis \Name{al–Battānī} tantum p. 118, l. 14–28, in \textit{ecliptica} numerat; nam tunc usum tabularum apparitionum et occultationum planetarum (t. II, p. 142–43) explicat, quas pro latitudine 36° 0′ urbis ar–Raqqah construxit, ad similitudinem tabularum \Name{Ptolemaei}, in eorum usum qui calculum directum (meliorem tamen) vitare studeant.

\Name{Ḥabash}, f. 67,v.–70,v. (tabulae f. 73,r.–76,v.), et \Name{Oloug Beg} p. 142 text., 192 vers., arcus eclipticae semper considerant. — \Name{Barhebraeus} p. 79–80 text., de depressione Solis sub horizonte (quae in circulo verticali Solis numeratur) iuxta Ptolemaeum loquitur.

\Name{Indi} limites visionis planetae in aequatore, ut al–Battānī, statuerunt; sed eorum numeri a Graecis et Arabicis differunt; v. \textit{Sūrya–Siddhānta,} vers. Burgess–Whitney, IX, 4–9, p. 365––67, et \Name{al–Bīrūnī}, \textit{India,} cap. LVII, p. 246–47 text., t. II, p. 90–92 vers.
\ComHead{Ad caput XLIX}{A49}{}{Ad caput XLIX.}
\ComPar{A49a}{a}{\Go{la-n119}{Pag. 119, l. 3–41}.}{}

\textit{Configurationes stellarum fixarum} cum Sole.

Vocibus \textit{tashrīq} et \textit{taghrīb} astronomi Arabici plerumque \textit{ortum} et \textit{occasum heliacum} stellarum designant, ut e definitione lexici \textit{Mafātīḥ al–‘ulūm} apparet: « \textit{Tashrīq} fit cum stella in plaga orientali ascendere cernatur ante Solis ortum; \textit{taghrīb} cum in plaga occidentali post occasum Solis occidere conspiciatur »\PrNote{2}{284}{\textit{Liber Mafâtih al-‘olûm, auctore} \Name{Abû} \Name{‘Abdallâh Mohammed al-Khowârezmî}, edidit G. van Vloten, Lugduni Batavorum 1895, p. 229-230. — Liber intra annos 363 et 381 heg. (973 et 991 Chr.) confectus. }. At haec definitio non semper cum usu Albateniano in hoc capite congruit; qua re malui voces \textit{ortum anteriorem} et \textit{occasum anteriorem} adhibere.

Quae in hoc capite describuntur sunt novem genera (\Gr{τρόποι}) configurationum (\Gr{σχηματισμοί}) stellarum fixarum respectu Solis, iam descripta a \Name{Ptolemaeo} VIII, 4 (ed. Halma t. II, p. 100––104), cuius nomina Graeca, cum versione Halma, referre placet ut cum Albatenianis comparentur:

1. \Gr{πρωϊνὸς ἀπηλιώτης} subsolaire du matin (vent d’est), tribus modis: \Gr{ἐπανατολή} lever subsequent, \Gr{συνανατολὴ ἀληϑινή} lever simultané vrai, \Gr{προανατολή} lever antérieur.

2. \Gr{πρωϊνὸν μεσουράνημα} culmination matutinale; quae esse potest: \Gr{ἑῷον συμμεσουράνημα μὴ} \Gr{φαινόμενον} culmination simultanée non apparente, \Gr{ἑῷον συμμεσουράνημα ἀληϑινόν} vrai, \Gr{ἑῷον προ}- \Gr{μεσουράνημα} culmination matutinale antérieure.

3. \Gr{πρωϊνὸς λίψ} coucher du matin (du vent d’ouest); cuius species: \Gr{ἑῷα ἐπικατάδυσις} coucher matutinal postérieur, \Gr{ἑῷα συγκατάδυσις ἀληϑινή} c. m. simultané vrai, \Gr{ἑῷα πρόδυσις} c. m. antérieur.

4. \Gr{μεσημβρινὸς ἀπηλιώτης} lever méridional oriental; qui potest esse: \Gr{ἡμερινός} diurne, et \Gr{νυκ}- \Gr{τερινός} nocturne.

5. \Gr{μεσημβρινὸν μεσουράνημα} culmination méridienne.

\Nal{285}6. \Gr{μεσημβρινὸς λίψ} coucher méridional–oriental.

7. \Gr{ὀψινὸς ἀπηλιώτης} lever du soir; cuius tres species: \Gr{ἑσπερία ἐπανατολὴ φαινομένη} lever du soir postérieur et visible; \Gr{ἑσπερία συνανατολὴ ἀληϑινή} l. d. s. simultané vrai, \Gr{ἑσπερία προα}- \Gr{νατολὴ μὴ φαινομένη} l. d. s. antérieur et non visible.

8. \Gr{ὀψινὸν μεσουράνημα} culmination du soir; cuius species: \Gr{ἑσπερινὸν ἐπιμεσουράνημα φαι}- \Gr{νόμενον} culmination postérieure du soir, \Gr{ἑσπερινὸν συμμεσουράνημα ἀληϑινόν} culm. vraie simultanée du soir, \Gr{ἑσπερινὸν προμεσουράνημα μὴ φαινόμενον} culm. antérieure du soir non visible.

9. \Gr{ὀψινὸς λίψ} coucher occidental du soir; cuius tres species: \Gr{ἑσπερία ἐπικατάδυσις φαινομένη} coucher du soir postérieur et visible, \Gr{ἑσπερία συγκατάδυσις ἀληϑινή} c. d. s. simultané et vrai, \Gr{ἑσπερία πρόδυσις μὴ φαινομένη} c. d. s. antérieur et invisible.
\ComPar{A49b}{b}{\Go{la-n120}{Pag. 120, l. 1–7}.}{}

\textit{Arcus aequatoriales apparitionis} stellarum fixarum, iuxta traditionem communiter receptam (« dicunt »).

Hi arcus in circulo aequinoctiali supputantur, ut iam p. 283 ostendi. — \Name{Ptolemaeus}, \textit{Almag.} VIII, 6 (ed. Halma t. II, p. 108–113), de apparitionibus et occultationibus fixarum disserit; solutionem problematis perdifficilem esse ostendit, at nullam eorum arcuum quantitatem praebet. Recte L. \Name{Ideler}, \textit{Handbuch der mathematischen und technischen Chronologie,} Berlin 1825–26, t. I, p. 55, ait nullo fundamento niti quae in multis astronomicis libris circumferuntur, \Name{Ptolemaeum} scilicet determinavisse arcum apparitionis stellarum primae magnitudinis 12°, secundae 13°, tertiae 14°, quartae 15°, quintae 16°, sextae demum (quae conspiciuntur cum omnino desit crepusculum) 18°. Huiusmodi nihil in libris \Name{Ptolemaei} notis reperitur. Praeterea animadvertendum est hos arcus esse \textit{depressionem} Solis sub horizonte, quae in \textit{circulo verticali} supputatur.

\Name{Ptolemaeus} ait se opusculum conscripsisse in quo arcus apparitionis stellarum fixarum tam in circulo verticali quam in ecliptica determinavisset. Libellus ad nos non pervenit; tamen L. \Name{Ideler}, \textit{Ueber den Kalender des Ptolemaeus}\PrNote{1}{285}{In Schriften der k. Akademie der Wissenschaften zu Berlin, 1816 et 1817. — Versio Gallica exstat in calce operis \textit{Table chronologique des règnes; apparition des étoiles fixes de} C. \Name{Ptolémée}, \Name{Théon} etc., publiées et traduites par Halma, Paris 1819.}, a notitiis contentis libro Ptolemaico \textit{de apparitionibus fixarum} (\Gr{φάσεις ἀπλανῶν ἀστέρων}) deduxit astronomum Graecum depressionem Solis 11° et 7° supputasse pro stellis primae magnitudinis, 14° et 8° $\qfrac{1}{2}$ pro stellis secundae magnitudinis; numeros 11 et 14 valere cum stella et Sol in eadem horizontis plaga ascendant aut occidant, 7 et 8 $\qfrac{1}{2}$ cum in duabus plagis oppositis sint.

Numerus 15° in stellis primae magnitudinis fortasse provenit a libro \Name{Autolyci} \textit{de ortibus et occasibus} (\Gr{περὶ ἐπιτολῶν καὶ δύσεων}), aetate al–Battānī iam Arabibus notissimo; nam \Name{Qosṭā ibn Lūqā} eum Arabice verterat, et \Name{Thābit ibn Qurrah} emendaverat. \Name{Autolycus} (IV saec. ante Chr.) tamen arcum apparitionis in \textit{ecliptica} numerat, et pro stellis fixis omnibus 15° statuit\PrNote{2}{285}{P. \Name{Tannery}, \textit{Autolycos de Pitane,} in Mémoires de la Société des sciences physiques et naturelles de Bordeaux, III série, t. II, fasc. 1, 1885, p. 173-199. — \Name{Eudoxus} in \textit{Parapegmate} arcus differentes praebet, qui a 20° $\qfrac{1}{4}$ vel 21° (Pleiadum, Hyadum, Orionis, Canis) ad 8° $\qfrac{3}{4}$ (Delphini) variant; \Name{Tannery}, l. l., p. 190-191. }.

Sed qua ratione statuerint arcus aequatoriales apparitionis ordinatim tribus gradibus crescere, ita ut in stellis sextae magnitudinis 30° fere sint, non liquet. [Probabile est haec omnia \Nal{286}a rudibus calculis et observationibus provenire; scilicet Arabes ante al–Battānī statuisse sidera primae magnitudinis apparere 1\textsuperscript{\textit{h}} ($=$ 15°) ante ortum Solis et 1\textsuperscript{\textit{h}} post Solis occasum, sidera autem sextae magnitudinis 2\textsuperscript{\textit{h}} ($=$ 30°) ante ortum et post occasum Solis. Intra hos limites reliqui ordines magnitudinis stellarum collocari ordinatim. — \textsc{Schiaparelli}.]

\Name{Oloug Beg} p. 143 text., 193 vers., \textit{depressionem} Solis sub horizonte considerat; eam 12° circiter pro stellis primae magnitudinis supputat, 14° pro stellis secundae, et hoc modo, cum regulari incremento 2° in subsequentibus ordinibus, 22° pro stellis sextae magnitudinis statuit. Addit hoc verum esse in stellis quae prope eclipticam sunt\PrNote{1}{286}{Apud reliquos astronomos Arabicos editos nihil invenio. De \Name{Ibn Yūnus}, \Name{Delambre} p. 112 tantum ait: « Chap. XVI. Durée du crepuscule. Abaissement 18°. Rien de neuf ». — \Name{Alhazen} ($=$ \Name{Ibn} \Name{al-Haytham}), \textit{De crepusculis,} nonnisi profunditatem 19° Solis in fine crepusculi indicat.}.
\ComHead{Ad caput L}{A50}{}{Ad caput L.}
\ComPar{A50a}{a}{\Go{la-n120}{Pag. 120, l. 18}.}{}

\textit{Distantiae planetarum a Terra} « iuxta ea quae recentiores sapientes \textit{post} Ptolemaeum longo labore statuerunt ».

Codex, ut suo loco monui, « ante » habet, quod cum verbis « recentiores sapientes » male componitur. Dubitatio autem facile dirimitur si consideremus fundamenta omnium horum calculorum esse excentricitates et magnitudines epicyclorum a \Name{Ptolemaeo} definitas, ut ex adn. \textbf{\textit{b}} patebit.

Haec distantiarum theoria nititur principio sphaeras septem planetarum contiguas esse et nullo intervallo ab alteris disiunctas; qua re minimam distantiam planetae superioris aequari maximae planetae statim inferioris. Quod principium ab omnibus mihi notis Arabicis astronomis receptum est; ipso XV saec. Chr. apud Persicum scriptorem \Name{‘Alī Qūshǵī} invenitur (ap. \Name{Delambre} p. 198). Disputatio philosophica est in epistulis quas X saec. Chr. in urbe al–Baṣrah de diversis scientiis scripserunt viri \textit{Ikhwān aṣ–ṣafā’} « socii fideles » appellati, quorum doctrina tam ab Aristotele quam a Neopythagoricis et Neoplatonicis proveniebat\PrNote{2}{286}{\Name{Dieterici}, \textit{Die Naturanschauung und} \textit{Naturphilosophie der Araber im zehnten Jahrhundert, aus den Schriften der lautern Brüder übersetzt,} Posen 1864, p. 27-28.}.

Iam ante \Name{al–Battānī} haec narrat \Name{al–Farghānī} cap. XXI, p. 80 ed. Golii: « \Name{Ptolemaeus} quidem in libro suo exposuit quanta sit distantia duntaxat Solis et Lunae; neque comperimus quicquam ab illo proditum de distantiis siderum reliquorum, nisi quod docuerit quantum dissideant centra orbium a centro Terrae, quantique sint orbes epicycli. — Quod igitur si ponamus distantiam Lunae, respectu utriusque simul orbis (excentrici et epicycli), remotissimam esse eandem cum distantia Mercurii proxima, et eadem ratione utamur ut diximus; procedentes similiter in Mercurio et Venere, inveniemus summam Veneris in utroque simul orbe distantiam aequari Solis distantiae minimae, quam explicuit \Name{Ptolemaeus}. Cuius rei indicium ex eo capimus, quod inter orbes nihil est vacui ».

Addit postea \Name{al–Farghānī}, p. 81–82, distantias in radiis Terrae et in milliariis Arabicis, radio Terrae 3250 milliariorum\PrNote{3}{286}{In meo \textit{Il valore metrico del grado di meridiano} etc. ostendi haec milliaria 1973 m. esse. } sumpto. Numeros aliquantum diversos exhibet, ante annum 301 heg. (inc. 6 Aug. 913), \Name{Ibn Rosteh} p. 18–20, qui Terrae radium 3818 milliariorum \Nal{287}facit. Demum, priore XII saeculi Chr. medietate, Hebraeo–Hispanus \Name{Abrāhām bar Ḥiyyā}\PrNote{1}{287}{\textit{Sphaera mundi autore Rabbi} \Name{Abrahamo} \Name{Hispano filio R. Haijae}. \textit{Osw. Schreckenfuchsius vertit in linguam Latinam, Seb. Munsterus} \textit{illustravit annotationibus.} Basileae 1546, cap. IX, p. 190-92 textus Hebraici (versio huius capitis deest et surrogatur brevi Latino compendio). — Quantitates milliariorum innumeris mendis scatent.}, distantias in radiis ($=$ 3250 milliariorum) milliariisque indicat, et addit: « Hic quem exposuimus calculus est secundum opinionem viri appellati \Name{al–Battānī}, unius e sapientibus qui hoc argumentum investigaverunt tempore memorati regis al–Ma’mūn [sic!]. Ille fuit qui in hoc calculo [distantias] minuit quas ante eum sapientes metiti erant; veteres enim multum his quantitatibus addebant ». Distantiae in radiis Terrae iuxta hos tres auctores sunt:
\begin{LBlock}{12.5mm}{5.5mm}
\DL{\mbox{}\rlap{\hspace*{92.31mm}\smash{\makebox[0pt][c]{Al–Farghānī}}}\rlap{\hspace*{129.12mm}\smash{\makebox[0pt][c]{Ibn Rosteh}}}\rlap{\hspace*{162.02mm}\smash{\makebox[0pt][c]{Bar Ḥiyyā}}}}
\par\vspace{0.41mm}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Minima distantia Lunae}}}\rlap{\hspace*{92.77mm}\smash{\llap{33}}}\rlap{\hspace*{94.37mm}\smash{\rlap{$\qfrac{1}{2}$}}}\rlap{\hspace*{100.77mm}\smash{\rlap{$\qfrac{1}{20}$}}}\rlap{\hspace*{108.46mm}\smash{\rlap{\PrMark{2}}}}\rlap{\hspace*{119.62mm}\smash{\rlap{. . . . .}}}\rlap{\hspace*{163.40mm}\smash{\llap{33}}}\rlap{\hspace*{165.31mm}\smash{\rlap{$\qfrac{1}{2}$}}}}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Maxima {☾}, minima Mercurii}}}\rlap{\hspace*{92.77mm}\smash{\llap{64}}}\rlap{\hspace*{94.37mm}\smash{\rlap{$\qfrac{1}{6}$}}}\rlap{\hspace*{129.29mm}\smash{\llap{64}}}\rlap{\hspace*{131.04mm}\smash{\rlap{$\qfrac{1}{6}$}}}\rlap{\hspace*{137.98mm}\smash{\rlap{\PrMark{3}}}}\rlap{\hspace*{163.40mm}\smash{\llap{64}}}}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Maxima {☿}, minima Veneris}}}\rlap{\hspace*{92.77mm}\smash{\llap{167}}}\rlap{\hspace*{129.29mm}\smash{\llap{166}}}\rlap{\hspace*{163.40mm}\smash{\llap{166}}}}
\par\vspace{-0.04mm}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Maxima {♀}, minima Solis}}}\rlap{\hspace*{92.77mm}\smash{\llap{1120}}}\rlap{\hspace*{129.29mm}\smash{\llap{1079}}}\rlap{\hspace*{163.40mm}\smash{\llap{1080}}}\rlap{\hspace*{165.95mm}\smash{\rlap{\PrMark{4}}}}}
\par\vspace{0.05mm}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Maxima {⊙}, minima Martis}}}\rlap{\hspace*{92.77mm}\smash{\llap{1220}}}\rlap{\hspace*{129.29mm}\smash{\llap{1260}}}\rlap{\hspace*{163.40mm}\smash{\llap{1146}}}}
\par\vspace{-0.05mm}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Maxima {♂}, minima Iovis}}}\rlap{\hspace*{92.77mm}\smash{\llap{8876}}}\rlap{\hspace*{129.29mm}\smash{\llap{8820}}}\rlap{\hspace*{131.68mm}\smash{\rlap{\PrMark{5}}}}\rlap{\hspace*{163.40mm}\smash{\llap{8000}}}\rlap{\hspace*{165.84mm}\smash{\rlap{\PrMark{6}}}}}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Maxima {♃}, minima Saturni}}}\rlap{\hspace*{92.77mm}\smash{\llap{14405}}}\rlap{\hspace*{129.29mm}\smash{\llap{14187}}}\rlap{\hspace*{131.73mm}\smash{\rlap{\PrMark{7}}}}\rlap{\hspace*{163.40mm}\smash{\llap{12400}}}\rlap{\hspace*{165.84mm}\smash{\rlap{\PrMark{8}}}}}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Maxima Saturni}}}\rlap{\hspace*{92.77mm}\smash{\llap{20110}}}\rlap{\hspace*{129.29mm}\smash{\llap{19880}}}\rlap{\hspace*{163.40mm}\smash{\llap{18000}}}\rlap{\hspace*{165.85mm}\smash{\rlap{\PrMark{9}}}}}
\DL{\mbox{}\rlap{\hspace*{14.53mm}\smash{\rlap{Stellarum fixarum}}}\rlap{\hspace*{92.77mm}\smash{\llap{20110}}}\rlap{\hspace*{129.29mm}\smash{\llap{20000}}}\rlap{\hspace*{163.40mm}\smash{\llap{18000}}}\rlap{\hspace*{165.85mm}\smash{\rlap{(9)}}}}
\end{LBlock}\PrText{2}{287}{Ita recte in versione Latina Norimbergae 1537 impressa, nam milliaria sunt 109037 (perperam in textu Arabico Golii 109026). In edit. et vers. Golii male 33 $\qfrac{1}{2}$ $\qfrac{1}{5}$.}\PrText{3}{287}{In textu male 64 $\qfrac{1}{2}$ (pro \AR{ونصف} l. \AR{ونصف ثلث}), nam milliaria sunt 244988 $\qfrac{1}{3}$.}\PrText{4}{287}{\Name{Al-Battānī}, p. 121, habet 1070, licet potius 1079 exspectandum esset, ut suo loco monui.}\PrText{5}{287}{In textu milliaria perperam 33682760 loco 33674760.}\PrText{6}{287}{\Name{Al-Battānī} 8022.}\PrText{7}{287}{Male in textu 4187.}\PrText{8}{287}{\Name{Al-Battānī} 12924.}\PrText{9}{287}{\Name{Al–Battānī} 18094.}

Principium quo haec distantiarum theoria nititur, Arabes seriores quidam ipsi \Name{Ptolemaeo} tribuunt. Ita, XIII Chr. saec., \Name{al–Qazwīnī}, \textit{Cosmographia,} Kahirae 1311 heg. (in marg. ad–Damīrī), t. I, p. 26, tract. I: « \Name{Ptolemaeus} memoravit spissitudinem\PrNote{10}{287}{I. e. intervallum inter superficiem interiorem et exteriorem, seu differentia inter minimam et maximam distantiam.} sphaerarum caelestium, et magnitudinem corporis, circumferentiae et diametrorum cuiusque planetae. Id difficillimum ne putes; difficile enim non est nisi ignorantibus scientiam geometricam. Qui secundum librum Euclidis absolverit, si perspicax fuerit hoc facile inveniet ». Et in capitibus sequentibus (II–IX) eiusdem I tractatus indicat quot milliaria spissitudo sphaerae cuiusque septem planetarum complectatur, « secundum opinionem \Name{Ptolemaei}, observationum auctoris, qui eam deduxit demonstrationibus geometricis ».

Profecto al–Qazwīnī auctoritas haud magna est in his rebus. Sed memoratu dignum est testimonium celeberrimi astronomi \Name{al–Bīrūnī}, \textit{India,} cap. LV, p. 234–36 text., t. II, p. 68––69 vers. Exponit ille doctrinam distantiarum quam, anno 161 heg. (inc. 8 Oct. 777 Chr.), ex libris Indorum collexerat \Name{Ya‘qūb ibn Ṭāriq}; hoc est inter maximam distantiam planetae inferioris et minimam superioris intercedere spatium aequale diametro planetae inferioris\PrNote{11}{287}{Diversissimo principio nititur liber \textit{Sūrya--Siddhānta} XII, 84-90 (vers. \Name{Burgess} et \Name{Whitney}, p. 397). Ponit omnes planetas habere eandem mediam velocitatem \textit{linearem}; Lunam 32 diametris terrestribus abesse; reliquorum planetarum distantias tanto maiores esse distantia Lunae quanto eorum revolutiones sidereae maiores revolutione siderea Lunae.}.

Nam, radio Terrae tanquam unitate mensurae sumpto, \Name{Ya‘qūb} ponebat:
\LMark{\Nal{288}}
\begin{LBlock}{31.5mm}{36.8mm}
\DL{\mbox{}\rlap{\hspace*{67.48mm}\smash{\rlap{dist minima}}}\rlap{\hspace*{94.37mm}\smash{\rlap{dist. maxima}}}\rlap{\hspace*{130.54mm}\smash{\rlap{diametrus}}}}
\par\fontsize{10.21}{13.8}\selectfont
\par\vspace{0.48mm}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Luna}}}\rlap{\hspace*{74.47mm}\smash{\llap{35}}}\rlap{\hspace*{76.33mm}\smash{\rlap{$\qfrac{15}{21}$}}}\rlap{\hspace*{105.11mm}\smash{\llap{56}}}\rlap{\hspace*{106.92mm}\smash{\rlap{$\qfrac{4}{21}$}}}\rlap{\hspace*{135.91mm}\smash{\llap{4}}}\rlap{\hspace*{138.04mm}\smash{\rlap{$\qfrac{16}{21}$}}}}
\par\vspace{-0.11mm}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Mercurius}}}\rlap{\hspace*{74.31mm}\smash{\llap{60}}}\rlap{\hspace*{75.43mm}\smash{\rlap{$\qfrac{20}{21}$}}}\rlap{\hspace*{104.42mm}\smash{\llap{251}}}\rlap{\hspace*{106.87mm}\smash{\rlap{$\qfrac{9}{21}$}}}\rlap{\hspace*{135.91mm}\smash{\llap{4}}}\rlap{\hspace*{138.04mm}\smash{\rlap{$\qfrac{16}{21}$}}}}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Venus}}}\rlap{\hspace*{74.47mm}\smash{\llap{256}}}\rlap{\hspace*{76.33mm}\smash{\rlap{$\qfrac{4}{21}$}}}\rlap{\hspace*{105.43mm}\smash{\llap{1095}}}\rlap{\hspace*{107.24mm}\smash{\rlap{$\qfrac{5}{21}$}}}\rlap{\hspace*{136.34mm}\smash{\llap{19}}}\rlap{\hspace*{138.36mm}\smash{\rlap{$\qfrac{1}{21}$}}}}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Sol}}}\rlap{\hspace*{74.42mm}\smash{\llap{1114}}}\rlap{\hspace*{76.23mm}\smash{\rlap{$\qfrac{6}{21}$}}}\rlap{\hspace*{105.22mm}\smash{\llap{2104}}}\rlap{\hspace*{107.35mm}\smash{\rlap{$\qfrac{16}{21}$}}}\rlap{\hspace*{136.23mm}\smash{\llap{19}}}\rlap{\hspace*{138.20mm}\smash{\rlap{$\qfrac{1}{21}$}}}}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Mars}}}\rlap{\hspace*{74.47mm}\smash{\llap{2123}}}\rlap{\hspace*{76.44mm}\smash{\rlap{$\qfrac{17}{21}$}}}\rlap{\hspace*{105.33mm}\smash{\llap{8000}}}\rlap{\hspace*{136.34mm}\smash{\llap{19}}}\rlap{\hspace*{138.36mm}\smash{\rlap{$\qfrac{1}{21}$}}}}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Iupiter}}}\rlap{\hspace*{74.63mm}\smash{\llap{8019}}}\rlap{\hspace*{76.55mm}\smash{\rlap{$\qfrac{1}{21}$}}}\rlap{\hspace*{105.43mm}\smash{\llap{13714}}}\rlap{\hspace*{107.35mm}\smash{\rlap{$\qfrac{6}{21}$}}}\rlap{\hspace*{136.34mm}\smash{\llap{19}}}\rlap{\hspace*{138.41mm}\smash{\rlap{$\qfrac{1}{21}$}}}}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Saturnus}}}\rlap{\hspace*{74.63mm}\smash{\llap{13733}}}\rlap{\hspace*{76.60mm}\smash{\rlap{$\qfrac{7}{21}$}}}\rlap{\hspace*{105.11mm}\smash{\llap{17161}}}\rlap{\hspace*{107.83mm}\smash{\rlap{$\qfrac{19}{21}$}}}\rlap{\hspace*{136.44mm}\smash{\llap{19}}}\rlap{\hspace*{138.52mm}\smash{\rlap{$\qfrac{1}{21}$}}}}
\par\vspace{0.02mm}
\DL{\mbox{}\rlap{\hspace*{33.53mm}\smash{\rlap{Zodiacus}}}\rlap{\hspace*{74.84mm}\smash{\llap{19047}}}\rlap{\hspace*{76.76mm}\smash{\rlap{$\qfrac{13}{21}$}}}\rlap{\hspace*{85.96mm}\smash{\rlap{\PrMark{1}}}}}
\end{LBlock}\PrText{1}{288}{Est igitur inter maximam distantiam Saturni et zodiacum spatium vacuum 1885 $\qfrac{15}{21}$ radiorum terrestrium.}

Postea \Name{al–Bīrūnī} addit: « Haec opinio ab ea differt supra quam \Name{Ptolemaeus}, in libro \textit{al–manshūrāt,} calculum distantiarum condidit, quem veteres et recentiores secuti sunt. Horum enim principium est maximam cuiuslibet planetae distantiam esse minimam planetae statim superioris, nec inter ambas sphaeras exstare locum actione destitutum. — Sed iuxta illam [\Name{Indorum}] opinionem inter duas sphaeras est locus ambabus vacuus, et in eo [aliquid] prehendens instar axis [rotae], circa quod rotatio fit; quasi ii credidissent aliquid gravitatis in aethere esse, ita ut sphaerae interiori [res] prehendens opus esset quae eam in medio [sphaerae] exterioris teneret ».

Librum \textit{al–manshūrāt,} aliunde ignotum, memoratum quoque invenio in libello \Name{al–Bīrūnī} \textit{de elementis astronomiae,} fol. 33,r., ubi de quaestione simili distantiarum planetarum agitur. « An quantitates corporum planetarum cognoscantur. Diametrus Lunae nota est iuxta rationem qua semidiametrus Terrae 1 sumitur; eam \Name{Ptolemaeus} a parallaxe deduxit. Similiter diametrus Solis nota est eadem ratione; eam in V libro \textit{Almagesti} ab eclipsibus deduxit. Rationes autem diametrorum planetarum et fixarum ad diametrum Solis notae quoque sunt, ex aliorum sententia, ab observatione, ut narratur in libro \textit{al–manshūrāt.} Hoc nos in tabula posuimus iuxta opinionem et inventionem \Name{Ptolemaei}, quoniam aliorum sententiae nobis tam firmae non videntur »\PrNote{2}{288}{\AR{وقد وضعنا ذلك في جدول بحسب راي بطلميوس ووجوده اذ لم يتقرر عندنا راي غيره الى هذه الغاية}. Sequitur tabula diametrorum (respectu Solis) pertinentium ad singulos planetas et ad sex ordines magnitudinis stellarum fixarum; sed numeri haud paulum mendosi.}.

Demum referre oportet locum astrologiae \Name{Ibn Hibintà}, fol. 210,v., cum quo comparandus \Name{al–Battānī} p. 123, l. 4–8. Narrat Ibn Hibintà: « \Name{Ptolemaeus} ait molem omnium stellarum primae magnitudinis sexies et nonagies Terram complecti; moles postea pro singulis reliquis stellarum ordinibus minui quantitate sexdecies Terram complectente, usque quo ad \textit{as–Suhà}\PrNote{3}{288}{Prope \Gr{ζ} Ursae maioris; deest in Catalogo stellarum Ptolemaei, nec conspicitur nisi ab iis qui magna oculorum acie praediti sint. Cfr. \Name{aṣ-Ṣūfī} pag. 50. } perveniatur, quae est omnium minima stella visibilis in zodiaco [sic!]; eius molem sexdecies complecti Terram, nec ultra eam aliquid visibile esse. — Sed Muḥammad ibn Ǵābir \Name{al–Battānī}, qui anno 295 hegirae in urbe ar–Raqqah observabat, narrat stellas omnes primae magnitudinis centies octies Terram complecti; [in sequentibus magnitudinis ordinibus] ordinatim decrescere usque ad as–Suhà, quam ponit duodevicies Terram \Nal{289}complecti »\PrNote{1}{289}{Cod. \AR{فيجعله مثل الارض ثماني عشرة منه}. Sed \AR{منه} censeo calami lapsum pro \AR{مره}; secus nullum sensum locus praeberet.}. — Quae de \Name{Albatenio} narrat haud bene cum textu cod. Escurialensis et Platonis conveniunt; quae de \Name{Ptolemaeo}, in operibus eius cognitis non reperiuntur.

Nunc Graecos interrogemus. \Name{Schiaparelli} mihi locum suppeditat e \Name{Procli} \textit{Hypotyposibus}\PrNote{2}{289}{\textit{Hypothèses et époques des planètes de} C. \Name{Ptolémée}, \textit{et Hypotyposes de} \Name{Proclus Diadochus} [\textit{publiées}] \textit{et traduites par Halma,} Paris 1820, p. 145-46. — Fuit Proclus saeculo V Chr.}, ubi haec distantiarum supputandarum ratio memoratur, Lunam, Mercurium, Venerem et Solem quod attinet. Ait enim « quosdam (\Gr{τίνες}), ponentes nullum spatium vacuum in mundo exstare et omnia intervalla impleri sphaeris intermediis », supputavisse eorum planetarum distantias. Maxima Lunae 64\textsuperscript{r} 10′ radiorum terrestrium, minima Solis 1160\textsuperscript{r} [ex Almagesto] sumptis, « invenisse demonstratam [a Ptolemaeo] distantiam apogei epicycli Mercurii a centro zodiaci [vel Terrae] esse ad distantiam perigei ut 91\textsuperscript{r} 30′ ad 34\textsuperscript{r} 4′. Facientes postea 34\textsuperscript{r} 4′ ad 91\textsuperscript{r} 30′ ut maxima distantia Lunae (64\textsuperscript{r} 10′) ad quartum terminum quemdam, ex hac proportione invenisse 277\textsuperscript{r} 33′ quae sint distantia apogea Mercurii ..... Item Veneris distantiam perigeam a centro zodiaci sumentes ad apogeam ut 15\textsuperscript{r} 35′ ad 204\textsuperscript{r} 25′ esse, eandemque intercedere rationem inter distantiam apogeam Mercurii (277\textsuperscript{r} 33′) et quartum alium terminum, hunc invenisse 1150\textsuperscript{r}, qui fere sunt distantia perigea Solis (1160) ».

Hi calculi, quorum elementa ab \textit{Almagesto} sumpta sunt, facile potuerunt ab Arabibus tribui ipsi Ptolemaeo. Sed hoc iam \Name{Graecos} fecisse me \Name{Schiaparelli} monet. \Name{Simplicius}\PrNote{3}{289}{\Name{Simplicii} \textit{in Aristotelis de caelo commentaria, ed. Heiberg,} Berolini 1894, p. 474 ($=$ Commentaria in Aristotelem Graeca edita consilio et auctoritate Academiae litterarum regiae Borussicae, t.VII). In editione Karstenii (Traiecti ad Rhenum 1865) locus est p. 213,\textit{b}.} enim, qui posterior est Proclo, narrat: « Mercurium sub Venere consistere ostendunt observationes in quibus Mercurius sub Venere currens deprehenditur. Id etiam demonstratur ratione distantiae eorum apogeorum et perigeorum; nam maximam Veneris distantiam esse fere distantiam Solis demonstratur, qua re Venerem proximam esse Soli; item maximam Mercurii aequalem fere minimae Veneris, et maximam Lunae aequalem fere minimae Mercurii. Haec enim demonstrantur in \textit{Syntaxi} [$=$ Almagesto] \Name{Ptolemaei}, rationem illam deducendo ab excentricitate horum planetarum respectu centri Terrae »\PrNote{4}{289}{\Gr{Ταῦτα γὰρ δέδεικται ἐν τῇ Πτολεμαίου Συντά}- \Gr{ξει μεταφερομένου τοῦ λόγου τῆς τῶν ἀστέρων ἐκκεν}- \Gr{τρότητος εἰς τὸν λόγον τῆς ἐκ τοῦ κέντρου τῆς γῆς}. }.

\Name{Simplicius} summam operam posuerat in studio librorum Procli, quem « magistrum magistri mei » appellat. Fortasse, ut \Name{Schiaparelli} recte coniicit, doctrinas Almagesti non e textu originali, intellectu difficillimo, sed ex aliquo compendio, ut Hypotyposes (« Primae lineae seu rudimenta » motuum planetarum) sunt, cognoverat; itaque facile censere potuit omnia quae Proclus in iis narrat, et etiam calculum distantiarum planetarum, a Ptolemaeo provenire. — Res cum ita sint, haud improbabile puto illum \textit{Kitāb al–manshūrāt,} quem nonnisi in duobus iis locis \Name{al–Bīrūnī} memoratum invenio, « Librum rerum vulgatarum [de astronomia] » significare, quae versio esset nominis Graeci \Gr{Ὑποτυπώσεις}; \Name{Ptolemaei} igitur non esse, sed \Name{Procli}; Arabum quosdam demum in eundem errorem lapsos esse in quo Simplicius iam versatus erat.
\ComPar{A50b}{b}{\Go{la-n120}{Pag. 120–122}.}{}

[I. \textit{Diametri planetarum respectu Terrae.} Hoc modo supputantur: Sit \Gr{Δ} diametrus angularis apparens Solis, \textit{R} eius distantia media; diametrus linearis Solis erit R\Gr{Δ}. Item sit \Gr{δ} \Nal{290}diametrus angularis apparens planetae, \textit{r} eius distantia media; erit \textit{r}\Gr{δ} diametrus linearis planetae. Itaque
\LDisp{}{$\dfrac{\text{diametrus planetae}}{\text{diametrus Solis}} = \dfrac{r\text{\Gr{δ}}}{R\Delta} = \dfrac{r}{R} \times \dfrac{\text{\Gr{δ}}}{\Delta}$.}

\noindent Diametrus Solis complectitur 5 $\qfrac{1}{2}$ diametros terrestres; ergo
\LDisp{}{$\dfrac{\text{diametrus planetae}}{\text{diametrus Terrae}} = \text{5 $\qfrac{1}{2}$} \times \dfrac{r}{R} \times \dfrac{\text{\Gr{δ}}}{\Delta} = r \times \dfrac{\text{\Gr{δ}}}{\Delta} \times \dfrac{1}{\left(\dfrac{R}{\text{5 $\qfrac{1}{2}$}}\right)}$.}

\noindent Sed $R = 1108$, $\dfrac{R}{\text{5 $\qfrac{1}{2}$}} = \text{201 $\qfrac{5}{11}$}$, ergo
\LDisp{}{$\dfrac{\text{diametrus planetae}}{\text{diametrus Terrae}} = r \times \dfrac{\text{\Gr{δ}}}{\Delta} \times \dfrac{1}{\text{201 $\qfrac{5}{11}$}}$,}

\noindent quae est regula \Name{Albatenii}, seu potius eorum qui ante eum hos calculos instituerant. Manifeste cum de ratione observata inter diametros planetarum diametrumque Solis loquitur, vult semper rationem \textit{diametrorum apparentium,} non verarum.
\LFig{\begin{tikzpicture}[x=0.9864pt,y=-0.9864pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (80.00,138.50);
\draw[line width=1.33pt] (40.37,40.05) circle[radius=29.72];  % the epicycle about O
\draw[line width=1.26pt] (41.20,129.34) -- (6.86,34.88);  % the tangent XA, from the eye X to the end of its ink above A
\draw[line width=1.18pt] (41.20,129.34) -- (76.23,28.32);  % the tangent XB, from the eye X to the end of its ink above B
\draw[line width=1.18pt,line cap=round] (41.07,129.53)--(40.65,39.71);
\draw[line width=1.37pt,line cap=round] (40.65,40.49)--(41.65,40.82) (43.41,41.27)--(44.79,41.77) (46.93,42.68)--(49.13,43.32) (52.13,44.41)--(53.99,44.97) (56.41,45.75)--(58.61,46.46) (61.16,47.22)--(64.12,48.17) (66.02,48.90)--(68.78,49.81);
\node at (40.14,33.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.91pt}{6.16pt}{O}};
\node at (5.19,50.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.14pt}{6.25pt}{A}};
\node at (73.92,50.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.19pt}{6.25pt}{B}};
\node at (45.61,133.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.67pt}{6.62pt}{X}};
\end{tikzpicture}}

II. \textit{Arcus quos diametri apparentes epicyclorum in oculo subtendunt.} Diametrus apparens epicycli est angulus contentus duabus lineis tangentibus ductis ab oculo ad utramque epicycli partem, scilicet angulus AXB. — In \textit{Mercurio} et \textit{Venere} hic angulus manifeste est summa digressionis maximae et minimae, ut al–Battānī habet. — Aliter in planetis superioribus. \textit{Martem} quod attinet, \Name{Ptolemaeus} X, 8 (ed. Halma t. II, 236) demonstrat radium excentrici esse ad radium epicycli ut 60\textsuperscript{\textit{p}} ad 39\textsuperscript{\textit{p}} 30′, hoc est ut 1 ad 0,65833.... Hic numerus (vel 39\textsuperscript{\textit{p}} 30′) est sinus anguli OXB, qui in oculo subtendit radium OB epicycli; ergo OXB $=$ 41° 10′ $\qfrac{1}{2}$, et AXB $=$ 82° 21′. — In \textit{Iove} \Name{Ptolemaeus} XI, 2 (ed. Halma t. II, p. 262) statuit radium excentrici esse ad radium epicycli ut 60\textsuperscript{\textit{p}} ad 11\textsuperscript{\textit{p}} 30′, vel ut 1 ad 0,19666..... Itaque angulus OXB $=$ 11° 3′, et diametrus angularis epicycli AXB $=$ 22° 6′. — In \textit{Saturno} \Name{Ptolemaeus} XI, 6 (ed. Halma t. II, p. 287) statuit radium excentrici ad radium epicycli ut 60\textsuperscript{\textit{p}} ad 6\textsuperscript{\textit{p}} 30′, vel ut 1 ad 0.10833.... Itaque OXB $=$ 6° 13′, et AXB $=$ 12° 26′.— \textsc{Schiaparelli}.]

\Name{Tycho Brahe}, \textit{Astronomiae instauratae progymnasmata,} Uraniburgi et Pragae 1610, t. I, p. 467–71, exponit quae de distantiis magnitudinibusque corporum caelestium al–Farghānī et al–Battānī dicunt, postea docens « qua Methodo et demonstrationis processu Albategnius potissimum usus sit, in Stellarum Magnitudinibus praefiniendis ex data eorum distantia et visibili Diametro in aliquota parte solaris diametri, iuxta apparentiam ».
\ComPar{A50c}{c}{\Go{la-n122}{Pag. 122, l. 33}.}{}

[« \textit{Diametrus Solis subtendit arcum 39° 48′} ». Quid hoc sibi velit, nescio. Si de \textit{epicyclo} Solis agitur, eius diametrus est duplum maximae aequationis centri, ergo 3° 58′, quod minime convenit cum 39° 48′ codicis (hic et p. 123, l. 21) et 49° 48′ vel 9° 48′ Platonis. Si de \textit{diametro} apparenti \textit{Solis} agitur, eius quantitatem mediam \Name{al–Battānī}, pag. 58, statuit 32′ 30″. Est igitur stulta interpolatio censenda, ut ea de qua in adnotatione sequenti dicam. — \textsc{Schiaparelli}.]
\ComPar{A50d}{d}{\Go{la-n123}{Pag. 123, l. 18–20 et 20–30}.}{}

[Totus hic locus, in quo omnes fere codicis numeri a numeris Platonis differunt, sanari nequit; attamen antea omnia recte procedebant. Manifeste non \Name{al–Battānī}, sed ineptissimus interpolator diametros apparentes maximas, medias, minimas planetarum omnium addere conatus\Nal{291} est. Occurrunt rursus 39° 48′ quasi diametrus apparens constans Solis, de quo errore in adn. \textbf{\textit{c}} iam dixi. Diametri planetarum in distantiis maximis, mediis et minimis debent a praecedenti ad sequentem crescere; hoc loco contra diametrus media fere semper est ceteris minor, in Venere autem maior. Interpolatorem voluisse diametros apparentes planetarum praebere patet non solum ex eius explicationibus, sed etiam e numeris Lunae; qui (neglecto errore manifesto in media distantia) probabiliter sunt diametri apparentes Lunae iuxta astronomorum aliquem \textit{diversum ab} \Name{Albatenio}.

Principiis nisus quae \Name{al–Battānī} in anteriore huius capitis parte exponit, id est sumptis maximis, mediis, minimis distantiis ab eo indicatis, atque diametris mediarum distantiarum in fractionibus mediae diametri Solis 32′ 30″ (ut al–Battānī ponit) supputatis, hos numeros, menti Albatenii respondentes, inveni:
\begin{LBlock}{45.0mm}{38.5mm}
\DL{\mbox{}\rlap{\hspace*{112.33mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont \textbf{Diametrus apparens}}}}}}
\par\vspace{0.18mm}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{82.58mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{61.04mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\par\vspace{-0.99mm}
\DL{\mbox{}\rlap{\hspace*{87.82mm}\smash{\makebox[0pt][c]{{\fontsize{6.9}{9}\selectfont \textbf{apogea}}}}}\rlap{\hspace*{111.98mm}\smash{\makebox[0pt][c]{{\fontsize{6.9}{9}\selectfont \textbf{media}}}}}\rlap{\hspace*{136.12mm}\smash{\makebox[0pt][c]{{\fontsize{6.9}{9}\selectfont \textbf{perigea}}}}}}
\par\vspace{0.66mm}
\DL{\mbox{}\rlap{\hspace*{46.99mm}\smash{\rlap{Luna}}}\rlap{\hspace*{85.66mm}\smash{\llap{29}\rlap{′}}}\rlap{\hspace*{93.15mm}\smash{\llap{30}\rlap{″}}}\rlap{\hspace*{109.79mm}\smash{\llap{32}\rlap{′}}}\rlap{\hspace*{116.91mm}\smash{\llap{25}\rlap{″}}}\rlap{\hspace*{133.66mm}\smash{\llap{35}\rlap{′}}}\rlap{\hspace*{140.86mm}\smash{\llap{20}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{46.99mm}\smash{\rlap{Mercurius}}}\rlap{\hspace*{85.66mm}\smash{\llap{1}}}\rlap{\hspace*{93.15mm}\smash{\llap{30}}}\rlap{\hspace*{109.79mm}\smash{\llap{2}}}\rlap{\hspace*{116.91mm}\smash{\llap{10}}}\rlap{\hspace*{133.66mm}\smash{\llap{3}}}\rlap{\hspace*{140.86mm}\smash{\llap{54}}}}
\DL{\mbox{}\rlap{\hspace*{46.99mm}\smash{\rlap{Venus}}}\rlap{\hspace*{85.66mm}\smash{\llap{1}}}\rlap{\hspace*{93.15mm}\smash{\llap{53}}}\rlap{\hspace*{109.79mm}\smash{\llap{3}}}\rlap{\hspace*{116.91mm}\smash{\llap{15}}}\rlap{\hspace*{133.66mm}\smash{\llap{12}}}\rlap{\hspace*{140.86mm}\smash{\llap{6}}}}
\DL{\mbox{}\rlap{\hspace*{46.99mm}\smash{\rlap{Sol}}}\rlap{\hspace*{85.66mm}\smash{\llap{31}}}\rlap{\hspace*{93.15mm}\smash{\llap{20}}}\rlap{\hspace*{109.79mm}\smash{\llap{32}}}\rlap{\hspace*{116.91mm}\smash{\llap{30}}}\rlap{\hspace*{133.66mm}\smash{\llap{33}}}\rlap{\hspace*{140.86mm}\smash{\llap{40}}}}
\DL{\mbox{}\rlap{\hspace*{46.99mm}\smash{\rlap{Mars}}}\rlap{\hspace*{85.66mm}\smash{\llap{0}}}\rlap{\hspace*{93.15mm}\smash{\llap{56}}}\rlap{\hspace*{109.79mm}\smash{\llap{1}}}\rlap{\hspace*{116.91mm}\smash{\llap{37}}}\rlap{\hspace*{133.66mm}\smash{\llap{6}}}\rlap{\hspace*{140.86mm}\smash{\llap{30}}}}
\DL{\mbox{}\rlap{\hspace*{46.99mm}\smash{\rlap{Iupiter}}}\rlap{\hspace*{85.66mm}\smash{\llap{2}}}\rlap{\hspace*{93.15mm}\smash{\llap{12}}}\rlap{\hspace*{109.79mm}\smash{\llap{2}}}\rlap{\hspace*{116.91mm}\smash{\llap{42}}}\rlap{\hspace*{133.66mm}\smash{\llap{3}}}\rlap{\hspace*{140.86mm}\smash{\llap{32}}}}
\DL{\mbox{}\rlap{\hspace*{46.99mm}\smash{\rlap{Saturnus}}}\rlap{\hspace*{85.66mm}\smash{\llap{1}}}\rlap{\hspace*{93.15mm}\smash{\llap{33}}}\rlap{\hspace*{109.79mm}\smash{\llap{1}}}\rlap{\hspace*{116.91mm}\smash{\llap{48}}}\rlap{\hspace*{133.66mm}\smash{\llap{2}}}\rlap{\hspace*{140.86mm}\smash{\llap{10}}}}
\end{LBlock}

\noindent qui a numeris codicis et Platonis longissime dissident. — \textsc{Schiaparelli}.]

Validissimis his argumentationibus, quae certissime ostendunt hunc locum (l. 20–30) esse interpolatum, aliud indicium quoque addi potest. Hoc solo totius operis Albateniani loco Saturnus non \textit{Zuḥal} sed \textit{al–Muqātil} « pugnax » vocatur; Mercurius autem non \textit{‘Uṭārid} sed \textit{al–Kātib} « scriba » vel « scriptor », quod nomen nonnisi in adpendice D (p. 221, l. 15 textus, p. 147, l. 30 versionis) occurrit, quam spuriam procul dubio esse demonstrabimus. Ambae appellationes ignotae prorsus sunt Arabicis astronomis qui inter Nilum et Gangem floruerunt, nec in lexicis Arabicis notantur. Non ignotae contra Arabibus qui Africam boreo–occidentalem et Hispaniam incolebant; et revera \Name{Dozy}, \textit{Supplément aux dictionnaires arabes,} Leyde 1881, t. II, p. 308 et 442, eas recepit a glossario quodam Latino–Arabico, XII Chr. saec. in Hispania australi confecto\PrNote{1}{291}{Est: \textit{Glossarium Latino-Arabicum, primum edidit C. F. Seybold,} Berlin 1900 ($=$ Semitistische Studien, fasc. 15-17).}; ego ex Africanis astronomiae scriptoribus (\Name{al–Akhḍarī} et \Name{al–Wānsharīshī}) aliquot exempla adducere possum\PrNote{2}{291}{\Name{Saḥnūn al–Wānsharīshī}, \textit{Mufīd} \textit{al-muḥtāǵ ‘alà} ..... \Name{al-Akhḍarī}, Kahirae 1314 heg., p. 46, 47, 49, 53-56. — ‘Abd ar-Raḥmān al--Akhḍarī, viginti annos natus, carmen astronomicum absolvit mense Dhū ’l-qa‘dah 939 heg. (Iunio 1533 Chr.), in provincia Algeriensi; al-Wānsharīshī, eiusdem provinciae, carmen commentariis instruxit.}. Item in codice Latino 16208 Bibliothecae Parisiensis, XII aut XIII saec. Chr. scripto, inter alia opuscula inveni versionem (in Hispania factam) libelli astrologici astronomi Arabico–Hispani \Name{az–Zarqālī}\PrNote{3}{291}{Titulus libelli: « \textit{Liber} \Name{Arçhachelis} \textit{introductorius ad librum iudiciorum Arabum} ». }, in cuius initio (fol. 26,v.) haec sunt verba: « \textit{Almicatil} i. Saturnus ».

Arabs occidentis igitur esse debebat qui his nominibus utebatur; et occidentis item erat qui apographum confecit unde postea codex Escurialensis transcriptus est, ut manifeste apparet ex additamentis in fine tabularum geographicarum et in inscriptionibus tabularum ascensionum\Nal{292} signorum in urbe ar–Raqqah. Idemque glossator Africanus aut Hispanus in fine operis (f. 241,v.–244,r.) addidit tabulas sumptas e libro \Name{Maslamah al–Maǵrīṭī}, qui Cordubae posteriore X saec. Chr. medietate fuerat et compendium tabularum Albatenii confecerat.
\ComHead{Ad caput LI}{A51}{}{Ad caput LI.}
\ComPar{A51a}{a}{\Go{la-n124}{Pag. 124, l. 19-33}.}{}

I. — \textit{Epocha catalogi Ptolemaici} stellarum fixarum.

\Name{Ptolemaeus} VII, 4 (ed. Halma t. II, p. 30) ait se longitudines stellarum ad primum annum Antonini regis posuisse, qui est annus 885 Nabonassaris, incipiens 20 Iulii 137 Chr.— Cur \Name{al–Battānī}, l. 20, dicat primum Antonini annum esse 886 Nabonassaris nescio; amanuensium error non videtur, nam \Name{aṣ–Ṣūfī}, p. 42, 886 quoque scribit, et addit inter observationem Menelai anni 845 et epocham catalogi Ptolemaici 41 annos elapsos esse.

II. — \textit{Motus stellarum fixarum} in longitudine, seu \textit{praecessio aequinoctiorum.}

Post quae \Name{Schiaparelli} et Th. M. \Name{Martin} scripserunt, notum est \Name{Hipparchum} (circa 130 ante Chr. n.) primum cognovisse aequinoctiorum praecessionem\PrNote{1}{292}{An rudi aliquo modo in ea invenienda Babylonii Hipparchum praecurrerint adhuc ignoramus; cfr. F. X. \Name{Kugler}, \textit{Die babylon. Mondrechnung:} \textit{zwei Systeme d. Chaldäer über den Lauf des Mondes} \textit{und der Sonne,} Freiburg i. B. 1900, p. 103–104, § 60.}. Eius quantitatem annuam 36″ minimum statuerat; postea ab aliis observationibus quantitates inter 42″ et 46″,8 deduxerat. \Name{Ptolemaeus} male delegit minimum valorem repertum, posuitque motum praecessionis 1° in 100 annis Aegyptiis (365 dierum), vel 36″ quotannis, conficere\PrNote{2}{292}{\Name{Delambre}, \textit{Hist. de l’astr. ancienne,} t. II. p. 249 et 254; \Name{Tannery}, \textit{Recherches sur} \textit{l’hist. de l’astron. ancienne,} p. 265-270.}.

Quantitate Ptolemaica perraro Arabes utuntur; eam invenio apud \Name{al–Farghānī} cap. XIX, et, saec. XIII Chr., \Name{al–Qazwīnī} (\textit{Cosmogr.,} tract. I, cap. IX, ed. Kahir. 1311 heg., t. I, p. 43).

\Name{Al–Battānī}, observationibus suis cum \Name{Menelai} comparatis, in 782 annis invenit longitudines 11° 50′ crevisse; motus igitur ei apparuit fuisse 54″,4757 $=$ 54″ 28‴ in anno, seu 1° in 66 $\dfrac{318}{3268}$ annis. Recte tamen al–Battānī animadvertit fractiones secundarum ipsasque fortasse secundas incertas esse, nec in observationibus stellarum fixarum eo tempore magni momenti esse errorem aliquot minutorum; neglecta igitur perpaulula fractione, illum motum posuit 1° gradus in 66 annis, seu 54″ 33‴ in anno solari\PrNote{3}{292}{Secundum \Name{Bessel} praecessio totalis annua pro anno \textit{t} ante 1750 Chr. est 50″,21129 $-$ 0″,000 244 296 6·\textit{t}; ergo anno 880, epocha catalogi Albateniani, 50″,0 erat.}.

Quantitas ab Albatenio delecta omnino concordat cum ea quam iam antea astronomi khalifae al–Ma’mūn invenerant et in \textit{Tabula Probata} posuerant (teste, inter alios, \Name{aṣ–Ṣūfī} p. 33 et 42); eandem quoque circa annum 850 Chr. determinaverant \Name{Filii} (banū) \Name{Mūsà} \Name{ibn Shākir}\PrNote{4}{292}{\Name{Ibn Yūnus} cap. V, apud \Name{Caussin} p. 150.}. — Hanc quantitatem plerumque Arabici astronomi delegerunt; ita \Name{aṣ–Ṣūfī} p. 43, \Name{al–Bīrūnī}\PrNote{5}{292}{\textit{Chron.} p. 352 text., 354 vers.; \textit{India} p. 196 text., t. I, p. 392 vers.; \textit{Elementa astronomiae,} cod. Paris., f. 28,r.}, \Name{Ḥabash}\PrNote{6}{292}{Fol. 28,v., ubi est tabula ad annos hegirae accommodata. — Iuxta \Name{Ibn Yūnus} cap. V (\Name{Caussin} p. 169), in \textit{Tabula Arabica} \Name{Ḥabash} hunc motum fecerat 1° in 70 annis. Id error \Name{Ibn Yūnus} videtur; cfr. ipsam adnotationem 3 Caussinii.}, \Name{al–Kharaqī}, \Name{al–Khāzinī} (f. 129,r.), \Name{al–Ǵaghmīnī} p. 229, \Name{Barhebraeus} p. 12, 26 et 42 text., Tabulae Persicae Graeci \Name{Chrysococcae}\PrNote{7}{292}{In calce operis I. \Name{Bullialdi} \textit{Astronomia} \textit{philolaica,} Parisiis 1545, pars II, p. 225; dicitur ibi praecessio esse 1° in 68 annis, sed anni lunares intelliguntur, quorum 68 efficiunt 66 solares. Corrigantur igitur quae \Name{Rudloff} et \Name{Hochheim} ad \Name{al-Ǵaghmīnī} p. 229 adnotant. — De tabularum \Name{Chrysococcae} aetate cfr. p. 159, adn. 8.}. \Nal{293}Etiam circa annum 1260 Chr., \Name{Muḥyī ad–dīn al–Maghrabī} cum aliis in specula urbis Marāghah (prope lacum Urmiyah) praecessionem 1° in 66 annis solaribus invenit, observando Aldebaran, \Gr{α} Scorpii aliaque sidera\PrNote{1}{293}{\Name{Abū ’l–faẓl i ‘Allāmī} (de quo p. 243), \textit{Āyīn-i-akbarī,} t. II, p. 11 text. (III, 20 vers.).}. — Eadem quantitas apud Iudaeos \Name{Abrāhām bar} \Name{Ḥiyyā’}, cap. X, et \Name{Leonem de Balneolis} (de quo p. 218), tract. I, cap. 58, fol. 46,v.,\textit{a}.

Praecessionem 1° in 70 annis Aegyptiis vel Persicis (365 dierum), id est 51″ $\qfrac{3}{7}$ ($=$ 51″ 25‴ 42\textsuperscript{iv} 51\textsuperscript{v} $\qfrac{3}{7}$) in anno, invenerunt \Name{Ibn al–A‘lam}\PrNote{2}{293}{\Name{Ibn Yūnus} cap. V, apud \Name{Caussin} p. 169; \Name{Qāḍī-zādeh}, \textit{comment. ad Tadhkirah} \Name{Naṣīr} \Name{ad-dīn}, cod. Laurent. f. 39,v. (tract. II, cap. IV); \Name{Abū ’l–Faẓl i ‘Allāmī}, l. l. (in vers. « sixty » est error pro « seventy »). — Ibn al–A‘lam obiit ineunte anno 375 heg. (inc. 23 Maii 985 Chr.); \Name{Suter}, p. 62, nr. 137.}, \Name{Naṣīr ad–dīn aṭ–Ṭūsī}\PrNote{3}{293}{In \textit{Tabulis īlkhānicis} cod. Laurent. f. 102,r.}, \Name{Quṭb} \Name{ad–dīn Maḥmūd ash–Shīrāzī} et \Name{Oloug Beg}\PrNote{4}{293}{Pag. 149 text., 200 vers. (in qua perperam « soixante » pro « soixante-dix »).}. — False hanc praecessionem \Name{Albatenio} tribuit Iudaeus \Name{Yōsēph ben Elī‘ezer}, qui circa 1358 Chr. scripsit\PrNote{5}{293}{Apud M. \Name{Steinschneider}, \textit{Études sur} \textit{Zarkali,} in Bullettino di bibliografia e di storia delle scienze matematiche, t XX, Roma 1887-88, pag. 97.}.

Demum \Name{Ibn Yūnus}, cap. VIII (ap. \Name{Caussin} p. 169 et 237, \Name{Delambre} 98) motum fixarum statuit 1° in 70 $\qfrac{1}{4}$ annis Aegyptiis, hoc est 51″ 14‴ 43\textsuperscript{iv} 59\textsuperscript{v} quotannis\PrNote{6}{293}{L. P. \Name{Sédillot}, \textit{Matériaux pour servir} \textit{à l’histoire comparée des sciences mathématiques,} Paris 1845-50, t. I, p. 280 seq., ait \Name{az-Zarqālī} (Arzachel) praecessionem annuam 49″ $\qfrac{1}{2}$ vel 50″ supputavisse. Sed est Sédillotii mera coniectura; eam quantitatem potuerat az-Zarqālī a quibusdam suis observationibus facile deducere, at re vera non deduxisse videtur. Theoricam trepidationis fixarum profitebatur.}.

In libro Indico \textit{Sūrya–Siddhānta,} III, 9–12 (vers. \Name{Burgess} et \Name{Whitney} p. 243-44) ante saeculum V Chr. confecto, coniuncta doctrinae trepidationis fixarum memoratur praecessio annua 54″, quae ab Albateniana fere non discrepat. At locus iste tarda interpolatio censetur\PrNote{7}{293}{Cfr. adnotationes \Name{Whitney}, p. 244-49, 432-33, et G. \Name{Thibaut}, \textit{Astronomie, Astrologie} \textit{und Mathematik} [\textit{der Inder}], Strassburg 1899, p. 45 ($=$ Grundriss der indo-arischen Philologie und Altertumskunde, t. III, fasc. 9). — \Name{Bhāskara} (scribens 1150 Chr.) in \textit{Siddhānta-Śiromaṇi,} Golādhyāya, VI, 17 (vers. Wilkinson, Calcutta 1861, p. 157) aliam lectionem praebet, iuxta quam praecessio annua in \textit{Sūrya-Siddhānta} nonnisi 9″ fuisset, et cum doctrina trepidationis non coniuncta. }; \Name{Varāha–Mihira}, qui circa annum 505 Chr. in suo \textit{Pañcasiddhāntikā} doctrinas aliorum librorum (e quibus Sūrya–Siddhānta ipse) exposuit, praecessionem ignorat. Anno 628 \Name{Brahmagupta} eandem negat, licet iam 499 ab \Name{Āryabhaṭa}, simul cum trepidationis doctrina, recepta esset. Cfr. H. \Name{Colebrooke}, \textit{On the notions of the Hindu astronomers concerning the precession of the equinoxes,} in Asiatic Researches, t. XII, London 1818 (rursus impressum in \Name{Colebrooke’s} \textit{Miscellaneous essays,} London 1837, t. II).
\ComPar{A51b}{b}{\Go{la-n124}{Pag. 124, l. 34–37}.}{}

I. — \textit{Additio 11° 10′ longitudinibus Ptolemaicis} stellarum fixarum.

Plurimi \Name{Ptolemaeus} VII, 3 (ed. Halma t. II, p. 25 et 27) fecerat observationes Romae a \Name{Menelao} perfectas, qui, stellas cum Luna comparando, nocte inter 15 et 16 Mechir primi anni Traiani, 845 Nabonassaris (i. e. 9–10 Febr. 98 Chr.), Spicam seu \Gr{α} Virginis in 176° $\qfrac{1}{4}$ long. invenerat, et nocte inter 18 et 19 Mechir eiusdem anni (i. e. 12–13 Febr.) stellam borealem frontis Scorpii seu \Gr{β} Scorpii in 215° 55′.

\Nal{294}Longitudines Menelaicas \Gr{β} Scorpii et \Gr{α} Leonis \Name{al–Battānī}, post 782 annos, invenit 11° 50′ crevisse. Qua re hoc modo manifeste ratiocinatus est: Ptolemaeus catalogum suum 41 annis\PrNote{1}{294}{Ita \Name{al-Battānī} et \Name{aṣ-Ṣūfī}; sed verum intervallum 40 fuit; cfr. adn. \textbf{\textit{b}}, nr. I (pag. 292). Error tamen nullius momenti, nam in anno praecessio est 54″ 33‴, quantitas tunc temporis in hoc calculo prorsus negligenda.} post Menelaum condidit; in hoc intervallo praecessio est 37′ 21″; ergo longitudinibus Ptolemaei addi debent 11° 50′ $-$ 0° 37′ 21″ $=$ 11° 12′ 39″, i. e. rotunde 11° 13′. At Ptolemaeus nonnisi fractionibus $\qfrac{1}{2}$, $\qfrac{1}{3}$, $\qfrac{1}{6}$ (perraro $\qfrac{1}{4}$) gradus utitur, qua re eius longitudines in decadibus integris minutorum exprimuntur. Si 11° 13′ addo, minuta fere omnia longitudinum in numerum 3 desinent, quod et mirum videbitur et aliquem adducere in errorem poterit numeros incertos pro exactis habendi. Differentia aliquot minutorum, et etiam unius gradus, minimi est momenti in longitudinibus fixarum; ergo pro 11° 13′ tantum 11° 10′ addam.

Ratiocinatio \Name{Albateniana} optima esset si Ptolemaeus eandem praecessionem annuam adhibuisset qua al–Battānī usus est. At praecessio Graeci astronomi erat 36″; qua re, ob intervallum 41 annorum, longitudinibus Menelai 25′, non 37′ 21″, Ptolemaeus addiderat. Itaque Ptolemaeo 11° 50′ $-$ 0° 25′ $=$ 11° 25′ adiicere \Name{al–Battānī} debebat, loco suorum 11° 10′.

Mirum \Name{al-Battānī} non animadvertisse discrepantiam hinc provenientem inter longitudines stellarum a se et Menelao observatarum atque longitudines catalogi Ptolemaei. Nam:
\begin{LBlock}{6.3mm}{3.6mm}
\DL{\mbox{}\rlap{\hspace*{58.70mm}\smash{\makebox[0pt][c]{al-Battānī}}}\rlap{\hspace*{92.99mm}\smash{\makebox[0pt][c]{Ptolemaeus}}}\rlap{\hspace*{127.20mm}\smash{\makebox[0pt][c]{Differ. a Menelao}}}\rlap{\hspace*{162.74mm}\smash{\makebox[0pt][c]{Differ. a Ptolemaeo}}}}
\par\fontsize{10.21}{13.8}\selectfont
\par\vspace{0.48mm}
\DL{\mbox{}\rlap{\hspace*{8.27mm}\smash{\rlap{\Gr{β} Scorpii\PrMark{2}}}}\rlap{\hspace*{49.87mm}\smash{\llap{17°}}}\rlap{\hspace*{57.21mm}\smash{\llap{45′}}}\rlap{\hspace*{59.71mm}\smash{\rlap{Scorpii}}}\rlap{\hspace*{84.29mm}\smash{\llap{6°}}}\rlap{\hspace*{85.84mm}\smash{\rlap{$\qfrac{1}{2}$}}}\rlap{\hspace*{92.33mm}\smash{\rlap{Scorpii}}}\rlap{\hspace*{127.95mm}\smash{\makebox[0pt][c]{11° 50′}}}\rlap{\hspace*{162.32mm}\smash{\makebox[0pt][c]{11° 25′}}}}
\DL{\mbox{}\rlap{\hspace*{8.32mm}\smash{\rlap{\Gr{α} Leonis}}}\rlap{\hspace*{50.08mm}\smash{\llap{14°}}}\rlap{\hspace*{57.10mm}\smash{\llap{0′}}}\rlap{\hspace*{60.09mm}\smash{\rlap{Leonis}}}\rlap{\hspace*{84.67mm}\smash{\llap{2°}}}\rlap{\hspace*{86.21mm}\smash{\rlap{$\qfrac{1}{2}$}}}\rlap{\hspace*{92.38mm}\smash{\rlap{Leonis}}}\rlap{\hspace*{127.76mm}\smash{\makebox[0pt][c]{11° 50′}}}\rlap{\hspace*{162.18mm}\smash{\makebox[0pt][c]{11° 30′}}}}
\end{LBlock}\PrText{2}{294}{Cfr. p. 124, adn. 6. }

\Name{Aṣ–Ṣūfī} in reducendis longitudinibus Ptolemaei, errorem Albatenii vitavit. Nam p. 42––43, hoc modo supputat: Catalogum meum ad annum 1276 aerae Dhū ’l–qarnayn (inc. 1 Octobris 964) condidi; a Menelai tempore 866 anni elapsi sunt. In iis praecessio 13° 7′ 16″ attigit; Ptolemaeus iam numeris Menelai 25′ addidit, ergo Ptolemaeo adiicere debeo 13° 7′ $-$ 0° 25′ $=$ 12° 42′. — Hinc intelligitur cur longitudines aṣ–Ṣūfī longitudines Albatenianas 1° 32′ excedant, loco 1° 17′ quae sunt praecessionis incrementum in intervallo 85 annorum.

II. — « \textit{Nullam differentiam sensibilem latitudinis invenimus} ».

\Name{Tycho Brahe}, \textit{Astron. instauratae progymnasmata,} t. I, p. 246, acriter \Name{al–Battānī} obiurgat latitudines fixarum Ptolemaicas servantem « quamvis Eclipticae ad aequatorem inclinationem multo minorem prodat quam Veteres, utpote part. 23 . | . 36 [sic] deficientem ab illorum annotatione quarta gradus parte, quod sane aliquid discriminis in Latitudinibus Stellarum ipsius aevo, collatione facta ingerere potuit. Verum is mihi potius antecedentium credulus atque Antiquorum inventis, hac in parte nimis secure contentus, censetur, quam quod propriam aliquam, eamque satis accuratam, circa Latitudines Stellarum scrupulose rimandas, adhibuerit Observationem; ex quibus etiam satis liquet ipsum, vel non apprime idoneis subtiliterque omnia exhibentibus usum fuisse Instrumentis, aut etiam nimis negligenter, hanc considerationem administrasse ».

Quam iniusta haec sint nemo est qui non videat. Primo non « \textit{nullam differentiam} » sed « \textit{non sensibilem} » \Name{al–Battānī} se reperisse dicit; revera in problematibus, per coordinatas fixarum eclipticas resolvendibus, discrepantia $\qfrac{1}{2}$ gradus in latitudinibus nullius momenti illa aetate erat. Non obliviscendum postea latitudines Ptolemaicas nullam gradus fractionem complecti praeter quae 10′, 15′, 20′, 30′, 40′, 45′ et 50′ respondent; hoc est non praecise sed proxime tantum in minutis indicari, qua re tuta absolutaque comparatio impossibilis evadit. \Nal{295}Sciebat demum al–Battānī in suas fixarum observationes errores aliquot minutorum facile irrepere posse. Iure igitur noluit incertis valde correctionibus tabulas latitudinum Ptolemaicas emendare. — Ceterum in temporis intervallo inter Ptolemaeum et al–Battānī \textit{maxima} latitudinum variatio (stellis prope 90° et 270° longitudinis positis contingens) ob deminutam eclipticae obliquitatem nonnisi 6 minutorum fuit; aut quartae gradus partis si obliquitates a Ptolemaeo et Albatenio repertae considerentur.
\ComPar{A51c}{c}{\Go{la-n125}{Pag. 125, l. 3–4}.}{}

« \textit{Praeter odh–dhu’ābah, al-fard et al–mirzam} ». Hunc \Name{Albatenii} locum\PrNote{1}{295}{Idem error pag. 126, l. 5–6.} valde improbat \Name{aṣ–Ṣūfī} p. 38: « Il [al–Battānī] dit encore que toutes les étoiles rapportées par Ptolémée dans le livre \textit{al–maǵisṭī}\PrNote{2}{295}{In nominibus Arabicis scribendis nostris litteris rationem sequor quam in reliquis libri partibus adhibui, non rationem Schjellerup.} sont au nombre de mille vingt deux, sans compter \textit{adh–dhu’ābah,} le Chevelure, \textit{al–fard,} la Solitaire, et \textit{al–mirzam.} Or \textit{al–fard} est la brillante étoile située sur le cou du Serpent (L’Hydre \AR{الشجاع}). Les Arabes lui ont donné ce nom, qui signifie isolée, parce qu’elle se trouve séparée des autres de même grandeur, et comme isolée \AR{منفرد} au sud. Les Arabes nomment \textit{al–mirzam} toute étoile qui précède une brillante. Ainsi l’étoile qui précède \textit{ash–shi‘rà al–yamāniyyah,} Sirius, et qui est à la patte de devant du Chien, celle qui précède \textit{ash–shi‘rà al–ghumayṣā’} Procyon, se nomment \textit{les deux} \textit{mirzam des deux Shi‘rà} \AR{مرزمي الشعريين}\PrNote{3}{295}{Sunt \Gr{β} Canis maioris et \Gr{β} Canis minoris.}. De même l’étoile qui est sur l’épaule gauche du Géant est appelée \textit{al–mirzam}\PrNote{4}{295}{Est \Gr{γ} Orionis.}. Quant à \textit{adh–dhu’ābah,} la Chevelure, c’est une des trois étoiles que Ptolémée désigne sous le nom \textit{aḍ–ḍafīrah,} la Boucle de cheveux, et qu’il a omise dans sa nomenclature des étoiles\PrNote{5}{295}{Verum igitur, non falsum, est quod \Name{al--Battānī} de \textit{adh-dhu’ābah} narrat. In Catalogo suo Ptolemaeus tres stellas Comae indicat; sed in fine Catalogi, ubi stellarum numerum recenset, eas omittit.}; cela prouve donc qu’il n’a connu ni \textit{al–fard,} ni \textit{al–mirzam} ».
\ComPar{A51d}{d}{\Go{la-n125}{Pag. 125, l. 10–22}.}{}

\textit{Stationes vel mansiones lunares Arabum.}

In iis enumerandis \Name{al–Battānī} in nonnullos errores incidit, quos \Name{aṣ–Ṣūfī} p. 37–38 acriter obiurgat: « De même \Name{al–Battānī}, lorsqu’il veut faire croire qu’il connaît les mansions de la lune et les étoiles suivant la méthode des Arabes \AR{مذهب العرب}, et en s’occupant des choses étrangères à son sujet, a mis à nu son ignorance. Il a ainsi rapporté dans son livre le nombre d’étoiles que comprend chacune des douze constellations, comme les indique Ptolemée dans son libre \textit{al–maǵisṭī,} et il dit, entre autre en parlant du Bélier, que \textit{ash–sharaṭāni} se trouve dans la corne et \textit{al–buṭayn} dans la queue; c’est une erreur, car \textit{al–buṭayn} se compose de trois étoiles disposées en triangle, ce qui est mentionné auparavant. Il dit aussi sur le Taureau que \textit{ath–thurayyā,} les Pléiades, se trouve sur le dos et \textit{ad–dabarān} à la racine de l’oreille\PrNote{6}{295}{Al-Battānī in cod.: « Pleiades in cornu, et ad-dabarān in dorso »; sed Plato: « in cuius dorso est Achoria [ath-thurayyā], in radice vero ipsius cornu [sic] Aldebaram ponitur ». Haec fortasse vera lectio Albatenii est; cfr. quoque catalogum stellarum, nr. 8 Tauri (t. II, p 156), ubi erroris causam explicare conatus sum. }; c’est aussi une erreur, car \textit{ad–dabarān,} qui est la brillante étoile rouge des cinq de la face, se trouve à l’oeil méridional. Il dit que \textit{al–haq‘ah,} \Nal{296}\textit{al–han‘ah} et \textit{muqaddam adh–dhirā‘ayn,} appartiennent aux Gémeaux; c’est encore une faute, car \textit{al–haq‘ah} fait part du Géant, étant située dans la tête, entre les épaules; et il ne dit pas dans quel endroit des Gémeaux sont \textit{al–han‘ah} et \textit{adh–dhirā‘.} Or, \textit{al–han‘ah} se compose de deux étoiles situées dans leurs pieds, et \textit{adh–dhirā‘} consiste de deux étoiles brillantes dans leurs têtes. Il se trompe encore en mettant \textit{al–ghafr} dans la Balance; car \textit{al–ghafr} se compose de trois étoiles, dont deux sur le pan de la robe \AR{ذيل} de la Vierge, et une sur son pied gauche; cette dernière est la plus méridionale des trois. Il place dans le Scorpion \textit{az–zubānayāni,} les deux zubānà, ainsi que \textit{al–iklīl,} la Couronne; c’est une double erreur: \textit{az–zubānayāni} appartiennent à la Balance, et sont situés sur les deux bassins, tandis qu’il a cru que c’étaient les deux serres du Scorpion, c’est-àdire ses cornes, suivant les Arabes. Il a soupçonné qu’\textit{al–iklīl} se compose de trois étoiles situées sur le front du Scorpion, dans la figure même, tandis que ce sont trois étoiles disposées en ligne transversale, au-dessus du front du Scorpion. L’une d’entre elles, la plus boréale, se trouve dans le zubānà boréal de la Balance; c’est la huitième de la table de Ptolémée, et elle est de la quatrième grandeur. La deuxième, qui est au milieu des trois, est une des étoiles autour de la Balance, en dehors de la figure; c’est la sixième de ces étoiles. La troisième enfin, qui est la plus méridionale des trois, est également au nombre des étoiles externes de la Balance, et la huitième de celles-là. Toutes trois sont de la quatrième grandeur et forment une ligne courbe, semblable à celle que présentent les trois étoiles du front. Il dit que \textit{an–na‘ā’im,} les Autruches, et \textit{al–baldah,} se trouvent dans le Sagittaire. C’est une faute, car \textit{al–baldah} est un endroit du ciel, en arrière d’\textit{al–qilādah}\PrNote{1}{296}{Quae \Gr{ξ, ο, π}, \textit{d}, \Gr{ρ, υ} Sagittarii complectitur.}, où il n’y a point d’étoiles, et c’est pourquoi on le nomme \textit{al–baldah,} la Ville. J’ai vu, sur plusieurs sphères, que l’on a designé \textit{an–na‘ām al–wārid}\PrNote{2}{296}{\Gr{σ, φ, τ, ζ} Sagittarii.} par \textit{an-na‘ā’im,} et \textit{an–na‘ām aṣ–ṣādir}\PrNote{3}{296}{\Gr{γ, δ, ε, η} Sagittarii. } par \textit{al–baldah.} Les Arabes n’ont fait de mansion qu’au milieu entre les deux autruches. Sous le Capricorne il fait mention de \textit{sa‘d adh–dhābiḥ,} et \textit{sa‘d bula‘}; c’est une faute, car \textit{sa‘d bula‘} se trouve dans la main gauche du Verseau, au-dessus du dos du Capricorne. Il dit encore que \textit{al–fargh al–awwal} [$=$ \textit{al–fargh al–muqaddam}] et \textit{al–fargh} \textit{ath–thānī} [$=$ \textit{al–fargh al–mu’akhkhar}], sont situées dans les Poissons, mais il se trompe en cela, parce que \textit{al–farghāni,} les deux fargh, font partie de la figure du Cheval, vers le côté nord. Quant au premier \textit{fargh,} la plus boréale de ses deux étoiles, se trouve sur l’épaule droite, où commence la jambe \AR{قامة}, et la méridionale sur le dos où commence le cou. Quant au second \textit{fargh,} la plus boréale de ses deux étoiles se trouve sur le nombril (du Cheval), et en même temps dans la tête de la Femme enchainée [$=$ Andromeda], étant commune à ces deux constellations; la méridionale est située sur les reins \AR{متن} du Cheval. Aucune de ces étoiles ne fait partie des figures zodiacales. Ainsi il n’a connu ni les Poissons, ni le Cheval ».

Additis postea quae in adn. \textbf{\textit{c}} retuli, \Name{aṣ–Ṣūfī} ita concludit: « S’il [\Name{al–Battānī}] eût suivi sa voie et se fût borné à ses propres doctrines \AR{مذهبه} et se fût contenté de ce qu’il a exposé dans son livre sur les sphères célestes, sur les sept étoiles [planetae] et leur mouvement, sur les éclipses du soleil et de la lune et d’autres choses (nécessaires) concernant les étoiles, il n’eût pas encouru de tels errements; on lui décernerait, à cause de sa célébrité et de sa supérieurité dans l’art, suivant la méthode des astronomes, aussi des connaissances, suivant la méthode des Arabes ».

\Nal{297}Iam ante Mahometum \Name{Arabes} zodiacum in 28 partes diviserant; 28 enim loca delegerant inter se tanto distantia quanti est Lunae iter apparens in die et nocte. Ea loca stationes vel mansiones lunares (\textit{manzil al–qamar,} plur. \textit{manāzil al–qamar}) vocaverant. Occasus \textit{cosmicos}\PrNote{1}{297}{Non \textit{heliacos,} ut \Name{Sprenger} et \Name{Suter} habent. Cfr. quae \Name{Schjellerup} ad \Name{aṣ-Ṣūfī} p. 135-36 adnotavit.} harum stationum, scilicet occasus in plaga occidentali horizontis tempore aurorae, \textit{naw’} (plur. \textit{anwā’}) appellaverant; ex iis multa prognostica metheorologica deducebant. Qua re, iam ante Albatenii aetatem, nonnulli Arabes de \textit{anwā’} peculiares libros scripserunt, ut \Name{al–Ḥasan ibn Sahl ibn Nawbakht}, \Name{Ibn Qutaybah}, \Name{Abū Ḥanīfah ad–Dīnawarī} et \Name{Thābit ibn Qurrah}\PrNote{2}{297}{Cfr. \Name{Suter}, \textit{Die Mathematiker,} pag. 16 (nr. 27), 31 (nr. 57 et 60), 36 (nr. 66).}.

De stationibus lunaribus Arabicis consulantur L. \Name{Ideler}, \textit{Untersuchungen über den} \textit{Ursprung und die Bedeutung der Sternnamen,} Berlin 1809, qui Cosmographia \Name{al–Qazwīnī}\PrNote{3}{297}{\Name{Zakarija} ..... \Name{El-Cazwini}, \textit{Kosmographie herausgegeben von F. Wüstenfeld,} Gottingen 1848-49, t. I, p. 41-51 $=$ edit. Kahirensis 1311 heg., t. I, p. 68-82.} usus est; \Name{al–Bīrūnī}, \textit{Chron.,} p. 336–356 (text. et vers.); \Name{aṣ–Ṣūfī}, passim; \Name{Barhebraeus}, \textit{Astronomia,} p. 122-25 text.; \Name{al–Farghānī}, cap. XX; \Name{Sprenger}, in \textit{Zeit.} \textit{der deutschen morgenländ. Gesellschaft,} t. XIII, 1859, p. 162–64, qui al–Qazwīnī et Waṭwāṭ nititur; \Name{Steinschneider}, \textit{Ueber die Mondstationen und das Buch Arcandam,} in Zeitschr. d. deutsch. morgenl. Ges., XVIII, 1864, p. 118–201, et XXV, 1871. 379–390\PrNote{4}{297}{Minimi momenti est tardissimae aetatis (XVIII saec. Chr.?) libellum \textit{Les mansions lunaires} \textit{des Arabes, texte arabe en vers de} \Name{Moh’ammed} \Name{El-Moqri} \textit{traduit et annoté par A. de C. Motylinski,} Alger 1899.}. — Liber de occasibus cosmicis stationum lunarium, seu de \textit{anwā’,} ab \Name{‘Arīb ibn Sa‘d} scriptus, editus est sub titulo: \textit{Le calendrier de Cordoue de l’année 961, texte arabe et ancienne traduction latine, publiée par R. Dozy,} Leyde 1873\PrNote{5}{297}{Versionem Latinam iam ediderat G. \Name{Libri}, \textit{Histoire des sciences mathématiques en Italie,} Paris 1838-41, t. I, p. 393-458.}.

De stationum lunarium origine viri docti magnopere discrepant, eam alii apud Arabes, alii apud Indos (qui stationes appellant \textit{nakshatra}), alii apud Sinenses, alii demum apud Babylonios quaerentes. Veritas adhuc ignoratur, ut G. \Name{Thibaut}, \textit{Astronomie, Astrologie und} \textit{Mathematik} [\textit{der Inder}], Strassburg 1899, p. 13–16, prudenter monet\PrNote{6}{297}{Quaedam notatu digna apud F.K \Name{Ginzel}, \textit{Die astronomischen Kenntnisse der Babylonier,} I et III pars (in opere periodico Beiträge zur alten Geschichte, t. I, Leipzig 1901-02. p 12–25, 369-373), qui Babylonicam originem defendit. }.
\ComPar{A51e}{e}{\Go{la-n126}{Pag. 126, l. 6-7}.}{}

« \textit{Stellas} [\textit{in catalogo}] \textit{notavimus quibus notas qualitates in libro Ptolemaei invenimus} ».

Vox \textit{mizāǵ,} quam « qualitates » verti, proprie significat « mixturam » aut « corporis temperamentum »; sed parum infra (textus Arabici p. 189, l. 14) simul designat omnia quae stellae situm determinant, scilicet longitudinem, latitudinem et latitudinis plagam. Sensus igitur esse videtur \Name{al–Battānī} stellas delegisse de quarum locis nulla dubitatio vel discrepantia exstaret in codicibus versionis Arabicae Almagesti. Hanc interpretationem confirmat \Name{aṣ–Ṣūfī}, p. 30: « J’ai regardé avec attention beaucoup d’exemplaires d’al–maǵisṭī, et j’ai trouvé qu’ils différaient par rapport à un grand nombre d’étoiles. J’ai cherché ensuite ces mêmes étoiles dans le livre d’al–Battānī, parmi celles qu’il prétend avoir observées, et j’ai trouvé qu’il \Nal{298}avait supprimé toutes les étoiles sur lesquelles il y a, dans les exemplaires, la moindre différence. Il a supprimé ainsi beaucoup d’étoiles de la troisième et de la quatrième grandeur, tandis qu’il en rapporte beaucoup de la cinquième et de la sixième ».

Non deest in his verbis aṣ–Ṣūfī malignitas; vitio enim et fraudi Albatenio vertit quae ipse Albatenius se fecisse profitetur.
\ComHead{Ad caput LII}{A52}{}{Ad caput LII.}
\ComPar{A52a}{a}{\Go{la-n126}{Pag. 126, l. 35 et seqq}.}{}

Doctrina quorumdam astrologorum de \textit{trepidatione fixarum.}

I. — « \textit{Narrat Ptolemaeus in libro suo.....} ». Non \Name{Ptolemaeus}, sed \Name{Theon Alexandrinus} (IV saec. Chr.) in \textit{Tabulis Manualibus,} ed. Halma t. I, p. 53, cap. de \textit{conversione} (\Gr{περὶ τροπῆς}): « Quoniam iuxta opiniones quasdam (\Gr{κατά τινας δόξας}) veteres astrologorum (\Gr{οἱ παλαιοὶ τῶν ἀποτελεσματικῶν}) volunt puncta tropica, post epocham quandam, in consequentia [i. e. in orientem versus] 8 gradibus transferri, totidemque postea regredi, — quod quidem \Name{Ptolemaeo} non videtur, propter hoc quod, sine tali hypothesi, supputationes aequinoctiales ex tabulis sumptae concordant cum iis quae instrumentis deducuntur\PrNote{1}{298}{\Gr{Ὅπερ τῷ Πτολεμαίῳ οὐ δοκεῖ, διὰ τὸ ἄνευ} \Gr{τῆς ἐκ τοῦ τοιούτου ἐπιλογισμοῦ προϑέσεως, συμφωνειν} \Gr{τὰς ἰσημερινὰς διὰ τῶν κανονογραφιῶν ψηφοφορίας ταις} \Gr{διὰ τῶν ὀργάνων καταλήψεσιν}.}; qua re nos quoque hortamur (\Gr{ὅϑεν καὶ ἡμεῖς παραινοῦμεν}) ne talis sententia recipiatur; — rationem calculi quam illi adhibebant exponemus. — Nam, 128 annos qui regnum Augusti antecesserunt sumentes tanquam epocham in qua maxima digressio 8° in orientem versus facta esset, et addentes 313 annos elapsos post regnum Augusti usque ad regnum Diocletiani, atque annos post Diocletianum praeteritos [usque ad tempus datum], hac summa inveniunt locum [punctorum tropicorum], motum sumendo 1° gradus in 80 annis; postea, quotiente huius divisionis dempto de 8 gradibus, residuum (quod indicat gradum ad quem tunc temporis puncta tropica pervenerint) addunt gradibus, per hos calculos sumptis, loci Solis, Lunae et quinque planetarum ».

\Name{Theonis} verba: « quod Ptolemaeo non videtur », aliquantum sunt ambigua; significant probabiliter Ptolemaeum tacite doctrinam illam reiecisse, cum eius nunquam mentionem fecisset. \Name{Al–Battānī} contra interpretatus est Ptolemaeum astrologos illos memoravisse et refutavisse\PrNote{2}{298}{Ipse \Name{Delambre}, \textit{Hist. de l’astron. ancienne,} t. II, p. 625-27, in loco Theonis interpretando incertus aliquantulum apparet. Cfr. sententias \Name{Letronnii} et \Name{Martinii} quas infra adducam.}.

Reliqui Arabici scriptores Theonem, non Ptolemaeum, de doctrina trepidationis testem adducunt\PrNote{3}{298}{Hebraeo-Hispanus \Name{Abhrāhām bar Ḥiyyā}, qui, ut infra videbimus, trepidationem non ignotam Ptolemaeo fuisse dicit, notitiam suam ab \Name{Albatenii} opere ipso mutuavit.}. \Name{Thābit ibn Qurrah} (m. 288 heg., 901 Chr.), in epistula ad Isḥāq ibn Ḥunayn\PrNote{4}{298}{Obiit mense rabī‘ posteriore 298 heg., scilicet anno 910 Chr. exeunte; \Name{Suter}, \textit{Die Mathematiker,} p. 39–40, nr. 74. } quam \Name{Ibn Yūnus}, IV cap. (apud \Name{Caussin} p. 116) nobis tradidit, recte narrat: « Putaverunt nonnulli, quos \Name{Theon} aliique memorant et dicunt astrologos (\textit{aṣḥāb al–aḥkām}) fuisse, zodiaco esse motum quo 8° progrederetur, postea totidem rediret; hunc motum singulis 80 annis unum gradum conficere ».

\Nal{299}Item \Name{Alpetragius} seu \Name{al–Biṭrūǵī}, cuius verba refero secundum versionem Latinam e versione quadam Hebraica factam\PrNote{1}{299}{\Name{Alpetragii} \textit{Arabi} [sic] \textit{planetarum} \textit{theorica phisicis.} [sic] \textit{rationibus probata, nuperrime Latinis litteris mandata a Calo Calonymos} \textit{Hebreo Neapolitano,} Venetiis 1531, fol. 11,v.-12,r. — Fuit Alpetragius XII Chr. saeculo; \Name{Suter} p. 131, nr. 325.}: « Praecessores ut \Name{Hermes} et posteriores eorum qui dant operam imaginibus [$=$ astrologi, \Gr{ἀποτελεσματικοί}] dicunt quod hae stellae habent motum aliquem secundum ordinem signorum et aliquando contra et quasi hoc esset eis quid per se notum seu traditum a maioribus. Et cum accesserint posteriores ut \Name{Caldei} et qui invenerunt motum harum stellarum ante aetatem Bactenzar [$=$ Bukhtanaṣṣar, Nabonassar] ut veritatem demonstrarent de eo quod comperiere priores non invenerunt eis motum et dimiserunt motum illum dictum a primoribus antiquis ». Addit Hipparchum et Ptolemaeum ab observationibus Timocharis, Aristylli et Menelai deduxisse praecessionem continuam fixarum; deinde ita pergit: « Et opinatus est quidam post Ptolemaeum, et est \Name{Taun} [$=$ Theon] Alexandrinus\PrNote{2}{299}{Theoni ipsi tribuit quae Theon tantum de astrologis quibusdam narrat.} quod stellae fixae habent motum accessus et motum recessus et quilibet eorum constat ex octo gradibus et habent etiam cum hoc motum secundum ordinem signorum singulis centum annis uno gradu. Quem quidem motum posteriores reiecerunt invenientes loca earum secundum observationem in locis praeter loca in quibus erant situatae in locatione sua priori, nam aliquem addunt et aliquem diminuunt iuxta tempora determinata eis. Ulterius \Name{Albategnus} declaravit quod stellae fixae currunt ex puncto aequinoctii vernalis temporibus aequalibus cursu diverso et ideo praetermisit hunc motum ».

Similiter \Name{Ibn al–Qifṭī} (m. 646 heg., inc. 25 Apr. 1248) existimat \Name{Ḥabash}\PrNote{3}{299}{Locum Ibn al-Qifṭī impressum habemus in adnotationibus ad \textit{Kitâb al-Fihrist herausgegeben} \textit{von G. Flügel, J. Roediger und A. Müller,} Leipzig 1871–72, t. II, p. 130. — \Name{Ḥabash} trepidationem nonnisi in iuvenili tabularum libro, ad Indicas doctrinas accommodato, professus erat; in libris serioribus, ut in eo quem codex Berolinensis exhibet, praecessionem continuam adhibuit.} Indicam trepidationis notionem accommodasse Theonis Alexandrini praeceptis; et \Name{Barhebraeus}\PrNote{4}{299}{\Name{Gregorii Abulpharagii} \textit{sive} \Name{Bar–} \Name{–Hebraei} \textit{Chronicon Syriacum, ediderunt et verterunt P. J. Bruns et G. Kirsch,} Lipsiae 1789, p. 59 text., 56 vers.$=$ \Name{Bar Hebraei} \textit{Chronicum Syriacum e codd. mss. emendatum} [\textit{edidit P. Bedjan}], Paris 1890, p. 54. — Cfr. \Name{Barhebraei} \textit{Astronomiam Syriacam,} p. 103-104 text.} de Theone narrat: « Inter eius libros, qui per totum fere orbem celebrantur, est ...... liber Canonis, in quo rationem exposuit secundum quam mutatio punctorum tropicorum supputaretur, si singulis 80 annis unum gradum usque ad octo gradus progrederentur et postea reverterentur; quod Ptolemaeo visum non est, quia, sine hac additione, calculi concordant cum motibus deductis ope instrumentorum ad observationes inservientium »\PrNote{5}{299}{\Name{Barhebraeus} in \textit{Chronico} suo putat Theonem eadem qua Ptolemaeum aetate floruisse, nempe Tito Antonino imperatore. Cfr. J. \Name{Lippert}, \textit{Studien auf dem Gebiete der griechisch-arabischen} \textit{Uebersetzungslitteratur,} Braunschweig 1894, p. 40.}.

II. — Hunc \Name{Albatenii} locum \Name{Letronne}\PrNote{6}{299}{\textit{Nouvelles recherches sur le calendrier des} \textit{anciens Égyptiens,} Mémoire II, § 4, p. 103 sqq. (in Mémoires de l’Académie des Inscriptions, t. XXIV, 2\textsuperscript{e} partie, 1864).} et Th. H. \Name{Martin}\PrNote{7}{299}{\textit{Mémoire sur cette question: La précession} \textit{des équinoxes a-t-elle été connue des Égyptiens ou} \textit{de quelque autre peuple de l’antiquité avant Hipparque?,} cap. V, p. 450 (in Mémoires présentés à l’Académie des Inscriptions par des savants étrangers, I\textsuperscript{e} série, t. VIII, 1\textsuperscript{e} partie, 1869). — Martin nonnisi e dissertatione Letronniana locum Albatenii cognoverat. } iam perpenderunt; non recte tamen, nam putavere al–Battānī de Arabicis astrologis locutum esse et adnumeravisse Ptolemaeum illis qui doctrinam trepidationis veram existimavissent. Ambo autem iure \Nal{300}arbitrati sunt verba Theonis illa \Gr{ὅπερ τῷ Πτολεμαίῳ οὐ δοκεῖ} significare Ptolemaeum talem doctrinam ne quidem memoratu dignam censuisse.

Doctrinam trepidationis, cuius mentio qnoque est, V Chr. saeculo, apud \Name{Proclum}\PrNote{1}{300}{\textit{Hypothèses de} C. \Name{Ptolémée} \textit{et Hypotyposes de} \Name{Proclus Diadochus} [\textit{publiées et}] \textit{traduites par Halma,} Paris 1820, p. 88: « Alii autem arbitrati sunt puncta tropica quidem moveri; non tamen per totum circulum [eclipticae], sed aliquot gradibus, et postea denuo iisdem regredi ».}, ortam ambo putant\PrNote{2}{300}{\Name{Letronne}, § 4, p. 106–110; \Name{Martin}, cap. IV, p. 445-447.} studio conciliandi inter se hypothesim Chaldaeo–Aegyptiam punctorum aequinoctialium immobilium et theoriam praecessionis quam Hipparchus observationibus per minus duo saecula institutis deduxerat. Octo gradus illos provenire a mutatione, false interpretata, quam Hipparchus divisioni eclipticae intulisset cum, iuxta antiquiorum morem, initia Arietis, Cancri, Librae et Capricorni restituisset ad puncta aequinoctialia et solstitialia; quae initia Meton, Eudoxus, aliique posuissent 8° ab occasu aequinoctiorum et solstitiorum.

Quae de \Name{Eudoxo} (altera medietate IV saec. ante Chr.) et \Name{Metone} (priore medietate V saec.) narrant \Name{Letronne} et \Name{Martin} vera non sunt censenda; referuntur enim a \Name{Columella}\PrNote{3}{300}{\textit{De re rustica,} IX, 14: « Ab aequinoctio primo, quod mense Martio circa VIII kal. Aprilis in octava parte Arietis conficitur. ..... Nec me fallit Hipparchi ratio, quae docet solstitia et aequinoctia non octavis, sed primis partibus signorum confici. Verum in hac ruris disciplina sequor nunc Eudoxi et Metonis, antiquorumque fastos astrologorum, qui sunt aptati publicis sacrificiis; quia et melior est ista vetus agricolis concepta opinio ».}, parvae in his rebus auctoritatis. \Name{Hipparchus}\PrNote{4}{300}{\textit{Enarrationes ad Arati et Eudoxi Phaenomena,} lib. II, cap. III: « Primum illud intelligendum est, zodiaci circuli partitionem ab Arato sic institui, ut a tropicis et aequinoctialibus punctis incipiat, eaque sint initia signorum. Eudoxus autem ita dividit, ut illa puncta media sint; illa Cancri et Capricorni; haec Arietis et Librae. ..... Hac ratione [Arati] zodiacum circulum mathematici veteres propemodum omnes aut plerique partiti sunt. ..... Eudoxus vero tropica puncta se in mediis collocare signis manifestum facit his verbis: Secundus est circulus in quo conversiones aestivae (\Gr{ϑεριναὶ} \Gr{τροπαί}) fiunt; in eo situm est medium Cancri. Item: tertius, ait, est circulus in quo fiunt aequinoctia; in eo positum est Arietis et Librae medium. Quartus in quo conversiones hibernae accidunt; in eo Capricorni medium est. Hoc ipsum manifestius illic etiam significat, ubi de coluris circulis agens, qui per polos et tropica aequinoctialiaque puncta ducuntur, ita dicit: Alii sunt circuli duo bifariam invicem ad angulos rectos per polos mundi secantes; in iis haec astra sunt: primo polus mundi semper apparens; postea medium Ursae iuxta latitudinem, et Cancri medium. Paulo post addit: Atque cauda Piscis Australis, et medium Capricorni ». — Ab Hipparcho dissentit \textit{Parapegma} adiectum \textit{Elementis Astronomicis} \Name{Gemini}; colligitur enim ex eo Callippum (330 ante Chr.) et Euctemonem solstitium aestivum in initio Cancri posuisse; Eudoxum vero solstitium hiemale in 4° Capricorni, et aequinoctium vernum in 6° Arietis. Locum mihi \Name{Schiaparelli} indicavit.} contra explicate affirmat \Name{Eudoxum} puncta aequinoctialia et solstitialia posuisse in \textit{centro,} i. e. 15°, signorum Arietis, Cancri, Librae et Capricorni; de qua re non dubitant qui nostro tempore de Graecorum astronomia scripserunt\PrNote{5}{300}{Excepto P. \Name{Tannery}, \textit{Recherches sur} \textit{l’histoire de l’astron. ancienne,} Paris 1893, p. 130, qui dicit: « Il [Hipparchus] a donné un sens mathématique précis à des textes d’Eudoxe qui n’indiquaient que des tracés approximatifs, et il en a profité pour critiquer plus à son aise les descriptions du Cnidien..... ». }. Nec dubitat \Name{Schiaparelli}, qui mihi hoc modo Columellae errorem explicat: Eudoxi tempore, Graecos annum aestate ordiri, unde usum zodiaci a Cancro incipiendi provenisse qui apparet e loco \Name{Hipparchi} nuper adducto et e \textit{Parapegmate} seu calendario in calce Elementorum astronomiae \Name{Gemini} posito. Constellationem Cancri dimidium fere signum, i. e. 15 circiter gradus, occupare. Grammaticorum quemdam, cum audivisset Eudoxum in medio Cancri solstitium aestivum ponere, confusis inter se \textit{dodecatemoriis} et \textit{constellationibus,} putavisse Eudoxum in 7° $\qfrac{1}{2}$ Cancri, scilicet in \textit{octavo} gradu, solstitium \Nal{301}aestivum ponere. Grammaticum vel astrologum illum probabiliter fuisse post tempus quo astronomi Graeci usum graduum cognovissent, scilicet post medietatem II saeculi ante Chr.

Certum est, sicut \Name{Bouché–Leclercq}, \textit{L’astrologie grecque,} Paris 1899, p. 129, adn. 1 exponit, \Name{Manilium} (I saec. Chr.), \Name{Pseudo–Manethonem} (II et III) « et autres astrologues routiniers » quatuor anni partes ab \textit{octavis} gradibus signorum orditos esse; quibus auctoribus, et \Name{Columella} (I saec.) addi potest et \Name{Hyginus}\PrNote{1}{301}{\textit{Astronomicon,} ed. Bunte, p. 101: « Sol ab omnium signorum octava parte incipit exoriri..... ». Locum debeo \Name{Schiaparelli}. — \Name{Achilles Tatius}, \textit{Isagoge ad Arati Phaenomena,} cap. 23: « Hanc porro conversionem (seu solstitium, \Gr{τροπήν}) alii circa initium Cancri a Sole confici volunt, alii circa octavam partem, alii circa duodecimam, alii circa decimamquintam ».}. — Sed talis usus origo apud veteres \Name{Chaldaeos} est quaerenda; nam F. X. \Name{Kugler}, \textit{Die babylonische Mondrechnung,} Freiburg i. Br. 1900, p. 79, 99, 104, 212, a tabulis cuneatis deduxit Babylonios, iam IV et III saec. ante Chr., quatuor anni puncta in 8° 15′ (interdum 10° et 8° 0′ 30″) Arietis, Cancri, Librae et Capricorni posuisse, iuxta eclipticam fixam Babylonicam, seu in 5° eorumdem iuxta nostram et Hipparchi eclipticam mobilem.

Memoratu dignum mihi videtur iam \Name{al–Bīrūnī}, \textit{Chron.} p. 325–26 text., 322 vers., perspexisse illos 8 gradus astrologorum trepidationem profitentium connectendos esse cum Chaldaica ratione partes anni incipiendi, et erravisse tantum in doctrina trepidationis antiquissima ducenda. Narrat enim: « De initiis quatuor anni partium discrepant inter se auctores. \Name{Ptolemaeus}, in sua Introductione ad artem sphaericam (\textit{al–madkhal ilà ’ṣ–ṣinā‘ah al–kurriyyah}) ait Graecos ea initia posuisse ab ingressu Solis in puncta aequinoctialia et solstitialia. \Name{Chaldaei} dicuntur talia initia collocavisse 8° post aequinoctia et solstitia; quod ego puto [dictum esse] ob retardationem eorum supputationum (in tabulis quae illis tribuebantur) respectu eius quod observationes et tabulae Graecorum reposcebant; et hanc quantitatem 8° graduum idcirco constitutam esse quod existimarent differentiam illam oriri a motu sphaerae prorsum et retrorsum, cuius esset maxima quantitas 8 graduum. Sed quid ii voluissent Deus melius scit. Explicatio huius motus, omnium optima aptissimaque, est in \textit{zīǵ aṣ–ṣafā’iḥ,} cuius auctor \Name{Abū Ǵa‘far al–Khāzin}\PrNote{2}{301}{Obiit intra annos circiter 350 et 360 heg. (961-971); \Name{Suter}, p. 58, nr. 124.}, et in libro de motibus Solis quem \Name{Ibrāhīm} \Name{ibn Sinān}\PrNote{3}{301}{Nepos celeberrimi Thābit ibn Qurrah; obiit, 38 annos natus, mense muḥarram 335 (Aug. 946); \Name{Suter}, p. 53, nr. 113.} composuit ».

\Name{Al–Battānī} p. 127, l. 14, ponit astrologos illos \textit{ante} Hipparchum fuisse; \Name{Letronne} et \Name{Martin} validis argumentis demonstrant eos procul dubio \textit{post} Hipparchum, sed fortasse ante Ptolemaeum floruisse. Cuius rei aliud forte indicium praebet quantitas praecessionis ab iis sumpta, 1 gradus scilicet in 80 annis vel 45″ in anno\PrNote{4}{301}{Non 40″ ut \Name{Letronne} p. 110 et \Name{Martin} existimant; de quo errore dixi p. 206.}, quae a praecessione annua Ptolemaei 36″ haud parum differt. Nam si Hipparchi annus tropicus cum eiusdem anno sidereo comparatur, praecessio annua 46″,807 deducitur, vel motus 1° in 77 fere annis; astrologi illi autem mihi hanc praecessionem Hipparchianam sumpsisse videntur, et insensibili prorsus quantitate minuisse ut simpliciores redderent supputationes.

\Name{Thābit ibn Qurrah}, qui in epistula antea (p. 298) memorata se de vero motu stellarum fixarum incertum praebet ob multas discrepantias inter Graecas et Arabicas observationes, in seriore (ut videtur) libello \textit{de motu octavae sphaerae} ingeniosam trepidationis doctrinam proponit et hoc \Name{Albatenii} caput memorat\PrNote{5}{301}{Cod. Vatic. Latin. 4275, fol. 84,v., col. II; alia versio Latina in cod. Vatic. Lat. 4083, ubi locus iste est f. 55.v. — Cfr. \Name{Delambre} p. 74, qui codice Parisino usus est. }: « Et illud est quod Ptholomeus recepit stellas\Nal{302} fixas revolvi in 100 annis gradu uno, quatenus numeravit earum longitudines ab aequatore diei, et fecit esse necessarium quod non sint fixae; existimavit igitur quod ipsae moventur motu continuo secundum continuitatem signorum ..... Et invenerunt consideratores motum stellarum fixarum in 66 annis gradum unum, et exceperunt secundum Ptholomeum et Abrachis [$=$ Hipparchum] in parte meridiei ex vicino finis eius in meridie, fuit igitur tarditas diversitatis\PrNote{1}{302}{Locus perobscurus. In versione codicis 4083: « Alii vero qui post Ptolomaeum hunc motum consideraverunt invenerunt ipsum in 66 annis spatium unius gradus continere [?]. Unde demum Ptolomeum et Abracis correxerunt in iis quae circa partem meridiei circa finem partis meridianae construxerant [?]. Invenerunt enim motum tardari ».}. Demum post Ptholomeum appropinquavit caput Arietis aequatoris diei et secuit ipsum, et factum est in parte septentrionis, et velocis fuit motus. Nec tamen etiam facta exceptio secundum Ptholomeum in eo quod oportuit. Qua propter dubitavit \Name{Albategnj} in illo, et dixit: Video hanc exceptionem non secundum proportiones in velocitate et tarditate. Ergo fuit in orbe motus quem ignoramus, et quem non comprehendimus; et qui venerit post nos consideret et verificet sicut nos fecimus. Demum reversus est post hunc suum sermonem ad id quod dignius fuit et convenientius et similius secundum semitam extimationis, ut bona foret opera eius et quod ipse aliquid perfecisset [?]. Nos autem signabimus hunc motum et situs eius diversos, secundum Dei benedictiones ».

Verba demum Hebraei–Hispani \Name{Abrāhām bar Ḥiyyā}\PrNote{2}{302}{Cap. X, p. 196–200 textus Hebraici (versio Latina huius capitis desideratur). — De eo libro cfr. pag. 287. } referam, quae ad hoc \Name{Albatenii} caput attinent. Dicit enim « sapientes Indiae, omnes terrae Romanorum incolas, et veteres e sapientibus Chaldaeorum, hanc tantum de stellis fixis opinionem habuisse, stellas non totum Caelum percurrere, sed octo dumtaxat gradibus zodiaci ante et retro, in orientem et in occidentem, moveri. Causam huius motus esse polum eclipticae, qui in parvo circulo, [cuius diametrus] 8° zodiaci, in orientem et occidentem circumvolveretur. Illum polum circulum [totum] 1600 annis perficere; ob [hunc] poli ambitum in circulo viros doctos quosdam imaginatos esse stellas fixas totum Caelum ambire, quia arcanum illud non appareret iis manifestum et ignorarent revolutionem poli eclipticae, qua stellae fixae ab occasu ad ortum per 800 annos moverentur, et postea ad locum pristinum, in occasum versus, denuo restituerentur post 1600 annos perfectos. ..... Haec sunt quae Indi narrant ad suam opinionem defendendam. — \Name{Ptolemaeus} hunc motum [trepidationis] memoravit, sed noluit eum improbare aut probare. — Sapientes Ismaelis [i. e. Arabes] qui tempore [khalifae] al–Ma’mūn fuerunt, collegerunt vires ad Indorum argumenta evertenda. Ex iis \Name{al–Battānī}, ut refutaret Indicam opinionem, dixit veteres qui ante Ptolemaeo fuissent observavisse situs illarum stellarum et in libris suis posuisse; 420 annis post, venisse Ptolemaeum, earum situs determinavisse, et inter observationes suas et antiquorum invenisse differentiam 4° $\qfrac{1}{5}$; unde deduxisse earum motum in 100 annis 1° conficere. Annis circiter 720 post Ptolemaeum elapsis, \Name{al–Battānī} venit; his rebus vacavit, atque inter suam et Ptolemaei investigationem reperit differentiam 11° circiter, a qua deduxit earum progressum 1° $\qfrac{1}{2}$ in 100 annis fuisse. Ergo inventum est stellas fixas, ab antiquorum tempore ad Albatenii aetatem, in 1140 annis 15° $\qfrac{1}{5}$ progressas esse; cum, iuxta Indorum effata, 11° 36′ tantum esse debuissent si initium supputationis a progressu, vel 3° 36′ si a regressu ducamus aut a medio puncto motus directi. Similiter inter Ptolemaeum et al–Battānī nonnisi 7° $\qfrac{1}{5}$, in orientem versus, debuissent inveniri addenda loco Ptolemaei, si a regressu ordiamur. Et indifferenter a medio puncto progressus aut a medio regressus incipere possumus. — Magnum contra eos argumentum\Nal{303} est illos dixisse stellas fixas progredi et regredi 8° gradus, cum vero, secundum \Name{Albatenii} observationem, 15° progressae sint a loco quem tempore observationis antiquorum tenebant. Opiniones igitur Indorum eversae atque dirutae evadunt si quae \Name{al–Battānī} narrat vera sunt ».

III. — Al–Battānī astrologos \textit{veteres} tantum nominat, licet, ut iam ex iis quae diximus patuit, non defuissent inter \Name{Arabes} qui doctrinam illam professi essent. Eam plerumque ab \Name{Indis}\PrNote{1}{303}{Iam anno 499 Chr. \Name{Āryabhaṭa} trepidationem profitebatur; ex Indis serioribus plurimi eam secuti sunt, pauci praecessionem continuam. Cfr. librum \Name{Colebrooke} iam p. 293 indicatum; adnotationes \Name{Whitney} ad \textit{Sūrya-Siddhānta} III, 12 (p. 244-48); Th. H. \Name{Martin}, cap. VI, § 5, p. 482--90. Arcum oscillationis varie sumebant; quidam 48°, quidam 54°, etc.} receperant; ita \Name{Ḥabash} in primo libro suo (non in serioribus), in quo, teste Ibn al–Qifṭī, calculos libri Indici \textit{as–Sindhind} (i. e. \textit{Siddhānta}) sequebatur; ita \Name{Muḥammad} ibn Ismā‘īl \Name{at–Tanūkhī}\PrNote{2}{303}{Incertae aetatis, sed ante 1250 Chr.; \Name{Suter}, \textit{Die Mathematiker,} p. 196-97, nr. 489.}, qui, ad perfectas cognitiones sibi comparandas, « varias peragravit regiones, et Indiam visitavit, unde peregrinas astronomiae notiones duxit, sicut motum progressus et regressus [i. e. trepidationem] aliaque »\PrNote{3}{303}{\Name{Ibn al-Qifṭī} apud \Name{Casiri}, \textit{Bibliotheca Arabico-Hispana Escurialensis,} Matriti 1760--70, t. I, p. 429-30, et in introductione \Name{Sédillot} ad textum \Name{Oloug Beg}, pag. LXXXVIII.}; ita demum \Name{Ibn al–Adamī}\PrNote{4}{303}{De eo \Name{Suter}, p. 44, nr. 82.}, qui in libro post eius mortem a discipulo quodam anno 308 heg. (inc. 22 Maii 920) evulgato, « siderum motus ad methodum [libri] \textit{as–Sindhind} supputavit, et de motu progressus et regressus sphaerae caelestis quaedam narravit quae ante eum nemo exposuerat. Ante apparitionem huius libri audiebantur de illo motu res quae nec intelligi nec ad regulam fixam reduci poterant; cum autem hic liber prodiit, forma illius peregrini motus intelligi potuit, et id causa fuit cur [multi] eam doctrinam attente perpenderent. \Name{Ṣā‘id ibn al–Ḥasan} al–Andalusī\PrNote{5}{303}{\Name{Suter}, p. 103-07, nr. 244; obiit mense shawwāl 462 heg. (Iul.-Aug. 1070).}, iudex Toleti, narrat: Post hunc librum perlectum apparuerunt mihi de eo motu res quas adhuc puto nemini apparuisse, et in eo animadverti causas quas in libro meo, \textit{Correctione motuum stellarum} inscripto, exposui »\PrNote{6}{303}{\Name{Ibn al–Qifṭī} ap. \Name{Casiri} t. I, p. 430, et \Name{Sédillot} p. XXXV; textum Arabicum complevi teuns codice Bibliothecae Lyncaeorum, f. 92,r.-v.}.

Graeca etiam via nonnulli Arabes ad hypothesim trepidatoriam pervenerunt; e quibus \Name{Thābit ibn Qurrah}, qui, ut pag. 298 et 301–02 vidimus, praesertim verbis Theonis et incertitudine veterum observationum motus, novam theoricam\PrNote{7}{303}{De ea \Name{Delambre} p. 73-75.} condidit, ut variationes obliquitatis eclipticae, longitudinis anni varias quantitates, et discrepantias in motu stellarum fixarum aliquo modo explicaret. \Name{Alpetragius} (v. supra, p. 299) auctoritatem ficti et vetustissimi philosophi \Name{Hermetis} adducit, cuius opera apocrypha vel pseudepigraphica Arabes e Graeca lingua transtulerant; demum Augustinus \Name{Ricci} narrat a magistro suo \Name{Abraham Zachut}\PrNote{8}{303}{Iudaeo-Hispanus, qui exeunte XV saec. fuit, et sapientiam suam astronomicam a libris Arabicis et Hebraicis deprompsit. Haec de trepidatione hausit e VI capite secundi tractatus libri \textit{de Mundi} \textit{Fundamento} (\textit{Yĕsōd hā ‘ōlām}), quem \Name{Isaacus} \Name{Israelita} (Yiṣḥāq ben Yōsēph Yiçrĕ’ēlī) anno 1310 Chr. Toleti scripserat.} se didicisse doctrinam Arabicam trepidationis niti duabus observationibus stellarum, quas \Name{Hermes} 1985 annis ante epocham catalogi Ptolemaici fecisset, et quibus longitudines stellarum 7 gradibus inventae essent maiores quam longitudines Ptolemaicae\PrNote{9}{303}{A. \Name{Ricii}, \textit{De motu octavae sphaerae, opus} \textit{mathematica atque philosophia plenum,} Parisiis 1521, p. 23; quem locum iam I. B. \Name{Riccioli}, \textit{Almag. novum,} t. I, pag. 166 (sed e priore Ricii editione, anni 1513), et Th. H. \Name{Martin}, cap. V, p. 448 indicaverunt. — Ricci natus est Bodincomagi, seu Casali Sancti Evasii, hodie Casale, in regione Pedemontana Italiae borealis. }.

\Nal{304}Saeculo IV heg (X Chr.) vidimus, p. 301, \Name{Abū Ǵa‘far al-Khāzin}\PrNote{1}{304}{Ne cum al-Khāzinī confundatur.} et \Name{Ibrāhīm ibn} \Name{Sinān} doctrinam trepidationis secutos esse. Sed post hanc aetatem, astronomi qui in parte orientali khalifatus, ab Aegypto ad extremam Indiam, floruere trepidationem reiecerunt\PrNote{2}{304}{Cfr. praesertim \Name{Naṣīr ad-dīn aṭ-Ṭūsī}, \textit{at- Tadhkirah,} tract. II, cap. IV, eiusque expositorem \Name{Qāḍī-zādeh}, cod. Laurent., f. 39,v.-40,v.}. Non ita vero in Africa occidentali et in Hispania; ubi \Name{Arzachel} (az-Zarqālī), \Name{Ṣā‘id al–Andalusī}, \Name{Alpetragius} et \Name{Abū ‘Alī al–Ḥasan} (Aboul Hhassan) per doctrinam trepidatoriam conati sunt discrepantias inter vetustissimas et Arabicas observationes explicare. Ex eorum scriptis Latinae \textit{Tabulae Alphonsinae} (anni 1251 Chr.) et multi astronomi Europaei usque ad medietatem XVI saeculi, eam receperunt.
\ComPar{A52b}{b}{\Go{la-n127}{Pag. 127, l. 12-13}.}{}

\textit{Annus tropicus 365\textsuperscript{d} 6\textsuperscript{h} 12\textsuperscript{m}} quo astrologi illi utebantur.

Eum apud Graecos scriptores nunquam memoratum invenio; non differt ab anno quem \Name{al–Battānī}, in XXVII capite, « quibusdam Aegyptiis et Babyloniis » tribuit, de quo fuse disserui in pag. 204-209. Verisimile est Aegyptios et Babylonios illos nonnisi hos astrologos esse, quos al-Battānī, falso quidem, ante Hipparchum fuisse ducit. Nec obliviscendum ab Orientalibus saepe inventionem doctrinae trepidationis Hermeti Trismegisto atque vetustissimis Chaldaeis et Aegyptiis tribui, ut e locis al-Bīrūnī, Alpetragii, Abrāhām bar Ḥiyyā et Ricii, in adn. \textbf{\textit{a}} adductis, apparet. Quod fortasse haud falsum est, si pro vetustissimis Chaldaeis et Aegyptiis Chaldaei et Aegyptii ponantur qui post Hipparchum fuerunt.
\ComHead{Ad caput LIII}{A53}{}{Ad caput LIII.}
\ComPar{A53a}{a}{\Go{la-n128}{Pag. 128, l. 12 et seqq}.}{}

Nomen \textit{revolutionis annorum} adhibui, quia apud omnes astrologos nostrates vulgatum; sed clarius erat dicere « de conversione annorum civilium in annos tropicos ». Nam problema in astrologia frequentissimum hoc est: Natus sit quidam anno 1100 Dhū ’l–qarnayn, mensis aylūl 26, horis 17\textsuperscript{h} 45\textsuperscript{m}, Sole existente in gradu $x$ eclipticae; quaeritur momentum temporis quo, anno 1126 (i. e. completo sexto et vigesimo anno aetatis, seu currente septimo et vigesimo), Sol ad idem revertetur punctum. Haec supputatio appellatur \textit{revolutio annorum nativitatum} (\textit{taḥwīl sinī al–mawālīd}); si autem non de hominis vita, sed de vicissitudinibus urbium, populorum, nationum etc. agitur, pro quibus plerumque calculus a coniunctionibus magnis planetarum ducitur, \textit{revolutio annorum mundi} (\textit{taḥwīl sinī al–‘ālam}) vocatur. — Brevius idem argumentum al–Battānī pertractat in adpendice E. p. 148.

Supputatio mathematica facillima est, et in omnibus astronomicis libris Arabum exponitur. At praedictiones astrologicae ab ea deducendae immanem et summopere obscuram intricatamque materiem efficiunt; qua re permulti ex Arabibus\PrNote{3}{304}{Eorum decem, iam ante Albatenii aetatem, memorat \Name{Suter}, nr. 7, 8, 17, 26, 30, 34, 45, 53, 62, 68. Librorum \Name{Messahalae} (Mā shā’ Allāh) et \Name{Albumasaris} (Abū Ma‘shar) versiones Latinae impressae exstant. } peculiares libros de revolutionibus annorum composuerunt. Arabes ipsi librum \Name{Hermetis} philosophi de revolutionibus nativitatum,\Nal{305} e Graeco translatum, cognoscebant; cuius versio Latina, ex Arabico, pluries est impressa. Textus Graeci tamen hodie ignorantur, teste \Name{Bouché–Leclercq}, \textit{L’astrologie} \textit{grecque,} Paris 1899, p. 506, adn. 2: « Je suppose que ce sont ces renouvellements et contrôles du thème de géniture que l’annotateur de Paul d’Alexandrie appelle des \Gr{ἀντιγενέσεις}. A part cette mention problématique et de basse époque\PrNote{1}{305}{Adnotator \Name{Schaton} pertinet enim ad aevum medium.}, je ne trouve pas trace du système dans les textes grecs publiés jusqu’ici ».
\ComHead{Ad caput LIV}{A54}{}{Ad caput LIV.}
\ComPar{A54a}{a}{\Go{la-n130}{Pag. 130, l. 5}.}{}

« \textit{Dimidio amborum corporum spatio recedat} ».

Paulum aliter in \textit{Tetrabibli} I, 24 textu Graeco\PrNote{2}{305}{I, 21 in versione Latina, e Graeco, Francofurti anno 1622 impressa (C. \Name{Ptolemaei} \textit{de} \textit{praedictionibus astronomicis, cui titulum fecerunt} \textit{Quadripartitum, libri IV.} Editio posterior). Elegantissimae huius versionis auctor ignoratur}: \Gr{καὶ καϑόλου δὲ συνάπτειν μὲν λέγονται} \Gr{τοῖς ἑπομένοις οἱ προηγούμενοι, ἀπεῤῥυηκέναι δὲ οἱ ἑπόμενοι τῶν προηγουμένων, ἔφ’ ὅσων ἂν μὴ μα}- \Gr{κρὸν ᾖ τὸ μεταξὺ αὐτῶν διάστημα} « in universum dicuntur se applicare sequentibus praecedentes, defluere vero a praecedentibus sequentes; \textit{sed ita ne longum sit inter eas intervallum} ». Item \Name{Pseudo–Proclus} et \Name{Porphyrius} magnitudinem intervalli non determinant\PrNote{3}{305}{\textit{In} Cl. \Name{Ptolemaei} \textit{Quadripartitum} \textit{enarrator ignoti nominis, quem tamen} \Name{Proclum} \textit{fuisse quidam existimant. Item} \Name{Porphyrii} \textit{philosophi introductio in} \Name{Ptolemaei} \textit{opus de effectibus astrorum.} [Graece et Latine]. Basileae 1559 p. 11 Pseudo-Procli, 187 Porphyrii.}.

Sed in duabus versionibus Latinis \textit{Tetrabibli,} quae ex Arabico factae sunt et cum versione commentarii \Name{‘Alī ibn Riḍwān} impressae\PrNote{4}{305}{\textit{Liber Quadripartiti} \Name{Ptolemaei}, \textit{Centiloquium eiusdem,} etc., Venetiis 1519.}, res ut apud \Name{al–Battānī} exponitur; altera enim habet: « Cum planetae vadunt ut aliis appropinquent dicitur applicatio eorum, nisi ab eis multum fuerint elongati transeundo \textit{medietatem corporum duorum planetarum,} sive sit applicatio corporalis sive per figuram aliarum praedictarum »; altera\PrNote{5}{305}{Haec etiam est impressa in calce operis cui titulus: \Name{Iulii Firmici Materni} \textit{iunioris Siculi Astronomic\Gr{ῶ}n libri VIII per Nic. Prucknerum nuper ab innumeris mendis vindicati,} Basileae 1533 (vel 1551, ut in aliis exemplaribus).}: « ..... quod planetae qui praecedunt, et qui aliorum petunt coniunctionem, sint in eorum alictisal\PrNote{6}{305}{Est vox Arabica \textit{al-ittiṣāl,} i. e. \textit{applicatio} Latinorum astrologorum. }, nisi grandis sit inter eos longitudo, quae \textit{duabus medietatibus corporum duorum planetarum} maior existat, si fuerit alictisal ex coniunctione, vel ex dictarum figurarum aliqua ».
\ComPar{A54b}{b}{\Go{la-n130}{Pag. 130, l. 11–13}.}{}

\textit{Vis luminis in applicationibus.}

In \Name{Ptolemaei} \textit{Tetrabiblo} III, 10 ($=$ III, 14 vers. Francofurti impressae) invenio Iovem lumen suum radio 12° in applicationibus emittere, Venerem radio 8°; quod cum Albatenio concordat. Sed radii reliquorum planetarum non indicantur.

\Name{Porphyrius}, l. c., p. 204, in fine operis sui haec narrat: « Radii Solis sparguntur in partes 30: 15 ante et 15 post. Luna 24: 12 ante et 12 post. Saturnus et Iupiter 18: 9 \Nal{306}ante et 9 post. Mars 16: ante 8 et 8 post. Venus et Mercurius 14: 7 ante et totidem post ». Iidem Porphyrii numeri sunt apud \Name{Sahl ibn Bishr}\PrNote{1}{306}{\Name{Zahel} \textit{de interrogationibus,} fol. 112,r. (impressus Venetiis 1519, simul cum Commentario Haly Heben Rodan in Quadripartitum). — Auctor floruit prima saec III heg. (IX Chr.) medietate; \Name{Suter}, p 15-16, nr. 26; M. \Name{Steinschneider} in \textit{Zeitschrift der deutschen morgenländ. Gesellsch.,} t. LIV, 1900, p. 39-46.}, \Name{‘Alī Ibn Abī ’r–Riǵāl}\PrNote{2}{306}{\Name{Albohazen Haly} \textit{filii Abenragel de} \textit{iudiciis astrorum libri octo, doctorum aliquot virorum opera in Latinum sermonem conversi, postremo a barbarie vindicati et puritati linguae donati per Ant. Stupam,} Basileae 1571, lib. I, cap. 6, pag. 20.}, et in commentario \Name{‘Alī ibn Riḍwān} (Haly Heben Rodan) ad cap. 24 libri I \textit{Tetrabibli,} qui postea addit: « Haec enim est opinio universitatis astrologorum. \Name{Ptolemaeus} tamen tenet quod sit alio modo secundum quod in verbis suis apparet\PrNote{3}{306}{Ubi sint haec Ptolemaei verba nescio; nec in \textit{Tetrabiblo} (praeter locum antea adductum) nec in apocrypho \textit{Centiloquio} seu \Gr{Καρπός} ea invenio. }; nam tenet quod totum corpus Solis ante et retro sit 17 gra., et Lunae 12 et medietatis, et Saturni 10, et Iovis 12, Martis 7 et medietatis, Veneris 8, Mercurii 7 ». Sed etiam hi numeri, quos ‘Alī ibn Riḍwān Ptolemaicos putat, cum \Name{Albatenianis} non conveniunt, exceptis Iovis, Veneris et Mercurii.

Quanam ratione tales radii luminis supputati sint non liquet; fortasse merae nugae sunt astrologorum.
\ComPar{A54c}{c}{\Go{la-n131}{Pag. 131, l. 15–19}.}{}
\LFig{\begin{tikzpicture}[x=0.9907pt,y=-0.9907pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (139.50,73.00);
\draw[line width=0.82pt] (9.09,61.70) -- (132.63,62.21);  % the base AB (the ecliptic), over its ink
\draw[line width=0.94pt] (50.65,44.92) -- (50.74,61.87);  % the arc RS, from the inner arc to the base
\draw[line width=0.88pt] (70.95,20.54) -- (70.86,61.96);  % the arc P'Q through P, from the outer arc to the base
\draw[line width=0.96pt] (10.21,61.71) arc[start angle=-158.09,end angle=-21.44,radius=65.67];
\draw[line width=1.00pt] (10.26,61.71) arc[start angle=-124.38,end angle=-55.15,radius=106.88];
\node at (72.19,13.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.84pt}{6.29pt}{P′}};
\node at (50.31,39.55) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.14pt}{5.77pt}{R}};
\node at (9.24,66.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.32pt}{5.81pt}{A}};
\node at (49.45,67.27) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.80pt}{5.74pt}{S}};
\node at (71.05,68.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.42pt}{5.44pt}{Q}};
\node at (130.41,67.93) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{5.93pt}{B}};
\node at (73.97,40.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.20pt}{6.29pt}{P}};
\end{tikzpicture}}

[« \textit{Quadratura quae omnibus stellis.....} » Planeta P e \textit{quadrato} aspectu alterum planetam aspiciat, hoc est ab eo 90 gradibus circuli maximi distet. Duo radii quos P in eclipticam proiiciet erunt tunc duo arcus AP, PB circuli maximi, quorum quisque 90° complectitur. Per arcum perpendicularem PQ (qui manifeste latitudo planetae erit) proiiciatur planeta supra eclipticam in Q; tunc puncta A, B erunt poli arcus PQ, qua re etiam AQ $=$ QB $=$ 90°. Idem eveniret si planeta esset P′, et arcus P′A $=$ 90°. Unde patet « \textit{quadraturam ...... semper eandem esse, nec a 90°} \textit{unquam differre, sive parva sive magna fuerit planetae} \textit{latitudo} ». \Name{Al–Battānī} hoc amplius explicat comparans circulum maximum, cuius poli A et B sunt, cum aequatore sphaerae, qui semper in aequales quadrantes dividit circulos omnes per ambos polos transeuntes; « \textit{idque in sphaera, supra cuius polos circuli incidunt,} \textit{manifeste cognoscitur} ».

Sit autem planeta R in \textit{aspectu sextili} cum alio sidere; in eclipticam radium RA $=$ 60° proiiciet. Arcus RS perpendicularis ad eclipticam ducatur, qui erit latitudo planetae; proiectio aspectus seu radiationis \textit{sextilis} in ecliptica erit arcus AS, manifeste \textit{minor} quam 60°. At si planeta R in \textit{trino} esset aspectus, proiectio arcus RB $=$ 120° esset arcus SB, semper \textit{maior} quam 120°, quoniam AS $+$ SB semper debent aequales 180° haberi. — \textsc{Schiaparelli}.]
\LFig{\begin{tikzpicture}[x=0.9907pt,y=-0.9907pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (108.00,66.00);
\draw[line width=1.10pt] (55.36,15.47) -- (55.13,55.09);  % the arc RS, from its round top at R to the ecliptic at S
\draw[line width=0.96pt] (24.44,39.00) -- (55.36,15.89);  % the ray RA, from the dotted circle at A to R
\draw[line width=0.98pt] (55.13,55.09) -- (104.61,55.18);  % the ecliptic right of S
\draw[line width=0.59pt] (6.51,54.82) -- (55.13,55.09);  % the ecliptic left of S, thinner as printed
\fill (55.36,15.47) circle[radius=0.55];  % the round top of RS at R
\draw[line width=1.14pt,line cap=round] (55.26,54.51)--(51.27,54.25) (49.49,54.00)--(48.49,53.83) (46.39,53.37)--(45.68,53.19) (43.49,52.54)--(41.74,51.92) (39.85,51.14)--(38.50,50.51) (36.60,49.52)--(32.60,46.97) (30.75,45.54)--(29.43,44.40) (27.99,43.04)--(26.32,41.28);
\draw[line width=1.14pt,line cap=round] (24.93,39.63)--(24.05,38.48) (22.52,36.26)--(21.45,34.49) (20.31,32.31)--(19.54,30.65) (18.64,28.38)--(17.92,26.16) (17.32,23.88)--(16.97,22.20);
\node at (61.67,11.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.66pt}{5.89pt}{R}};
\node at (16.79,38.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.44pt}{6.28pt}{A}};
\node at (53.11,60.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.80pt}{5.74pt}{S}};
\node at (89.60,60.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{34.20pt}{6.54pt}{ecliptica}};
\end{tikzpicture}}

\Name{Ibn Yūnus} in introductione (ap. \Name{Caussin} p. 73) scribit: « Item falsum est quod Muḥammad ibn Ǵābir ibn Sinān \Name{al–Battāni} ait de loco in quem incidunt radii stellarum, cum stellae latitudinem habuerint; nam, iuxta eius principia, stella latitudine 60 graduum praedita sextilem non habet. Quod intolerabile (\AR{فظيع}) est ». Re vera si radiatio RA $=$ latitudini RS $=$ 60° ponatur, radiatio ipsa eclipticam nonnisi in S, quod est locus longitudinis planetae, tanget; ergo proiectio radiorum nulla erit. Sed ad hoc vitandum radiatio debet modo ab Albateniano diverso intelligi; quid autem \Name{Ibn Yūnus} de proiectione\Nal{307} radiorum senserit ignoramus. Praeterea animadvertendum est radiationem dumtaxat planetarum astrologos adhibere, non stellarum fixarum (p. 131, l. 4); latitudines igitur semper multo minores quam 60° esse.
\ComPar{A54d}{d}{\Go{la-n131}{Pag. 131, l. 20–38}.}{}

\textit{Supputatio proiectionis radiorum.}

I. — \textit{Supputatio Albateniana.} Proiectio radiationis quadratae in eclipticam semper est 90°, ut auctor antea dixerat et in adn. \textbf{\textit{c}} explicatum est. Proiectio radiationis trini $=$ 180° $-$ proiectio sextilis; sufficit igitur proiectionem radii sextilis cognoscere.
\LFig{\begin{tikzpicture}[x=0.9942pt,y=-0.9942pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (66.00,58.50);
\draw[line width=0.95pt,line join=miter] (3.13,48.44) -- (3.57,48.20) -- (4.02,47.96) -- (4.46,47.72) -- (4.90,47.48) -- (5.35,47.24) -- (5.79,47.00) -- (6.23,46.75) -- (6.68,46.51) -- (7.12,46.26) -- (7.56,46.02) -- (8.00,45.77) -- (8.44,45.53) -- (8.88,45.28) -- (9.32,45.03) -- (9.76,44.78) -- (10.20,44.53) -- (10.63,44.28) -- (11.07,44.03) -- (11.51,43.78) -- (11.94,43.53) -- (12.38,43.28) -- (12.82,43.02) -- (13.25,42.77) -- (13.69,42.52) -- (14.12,42.26) -- (14.56,42.01) -- (14.99,41.75) -- (15.42,41.49) -- (15.85,41.23) -- (16.29,40.98) -- (16.72,40.72) -- (17.15,40.46) -- (17.58,40.20) -- (18.01,39.93) -- (18.44,39.67) -- (18.87,39.41) -- (19.30,39.15) -- (19.73,38.88) -- (20.16,38.62) -- (20.58,38.35) -- (21.01,38.09) -- (21.44,37.82) -- (21.87,37.55) -- (22.29,37.29) -- (22.72,37.02) -- (23.14,36.75) -- (23.57,36.48) -- (23.99,36.21) -- (24.41,35.94) -- (24.84,35.67) -- (25.26,35.39) -- (25.68,35.12) -- (26.11,34.85) -- (26.53,34.57) -- (26.95,34.30) -- (27.37,34.02) -- (27.79,33.75) -- (28.21,33.47) -- (28.63,33.19) -- (29.05,32.91) -- (29.47,32.63) -- (29.88,32.35) -- (30.30,32.07) -- (30.72,31.79) -- (31.14,31.51) -- (31.55,31.23) -- (31.97,30.95) -- (32.38,30.66) -- (32.80,30.38) -- (33.21,30.09) -- (33.63,29.81) -- (34.04,29.52) -- (34.45,29.23) -- (34.87,28.95) -- (35.28,28.66) -- (35.69,28.37) -- (36.10,28.08) -- (36.51,27.79) -- (36.92,27.50) -- (37.33,27.21) -- (37.74,26.91) -- (38.15,26.62) -- (38.56,26.33) -- (38.97,26.03) -- (39.38,25.74) -- (39.78,25.44) -- (40.19,25.15) -- (40.60,24.85) -- (41.00,24.55) -- (41.41,24.25) -- (41.82,23.95) -- (42.22,23.65) -- (42.62,23.35) -- (43.03,23.05) -- (43.43,22.75) -- (43.83,22.45) -- (44.24,22.15) -- (44.64,21.84) -- (45.04,21.54) -- (45.44,21.23) -- (45.84,20.93) -- (46.24,20.62) -- (46.64,20.32) -- (47.04,20.01) -- (47.44,19.70) -- (47.84,19.39) -- (48.24,19.08) -- (48.64,18.77) -- (49.03,18.46) -- (49.43,18.15) -- (49.83,17.84) -- (50.22,17.52) -- (50.62,17.21) -- (51.01,16.90) -- (51.41,16.58) -- (51.80,16.27) -- (52.20,15.95) -- (52.59,15.63) -- (52.98,15.32) -- (53.37,15.00) -- (53.77,14.68) -- (54.16,14.36) -- (54.55,14.04) -- (54.58,14.55) -- (54.62,15.05) -- (54.66,15.56) -- (54.69,16.07) -- (54.72,16.57) -- (54.75,17.08) -- (54.78,17.59) -- (54.81,18.09) -- (54.84,18.60) -- (54.87,19.11) -- (54.90,19.61) -- (54.92,20.12) -- (54.95,20.63) -- (54.97,21.14) -- (54.99,21.64) -- (55.01,22.15) -- (55.03,22.66) -- (55.05,23.16) -- (55.07,23.67) -- (55.09,24.18) -- (55.11,24.68) -- (55.12,25.19) -- (55.14,25.70) -- (55.15,26.21) -- (55.16,26.71) -- (55.17,27.22) -- (55.18,27.73) -- (55.19,28.23) -- (55.20,28.74) -- (55.21,29.25) -- (55.22,29.75) -- (55.22,30.26) -- (55.23,30.77) -- (55.23,31.28) -- (55.23,31.78) -- (55.23,32.29) -- (55.23,32.80) -- (55.23,33.30) -- (55.23,33.81) -- (55.23,34.32) -- (55.23,34.83) -- (55.22,35.33) -- (55.22,35.84) -- (55.21,36.35) -- (55.20,36.85) -- (55.19,37.36) -- (55.18,37.87) -- (55.17,38.38) -- (55.16,38.88) -- (55.15,39.39) -- (55.13,39.90) -- (55.12,40.41) -- (55.10,40.91) -- (55.09,41.42) -- (55.07,41.93) -- (55.05,42.43) -- (55.03,42.94) -- (55.01,43.45) -- (54.99,43.96) -- (54.97,44.46) -- (54.94,44.97) -- (54.92,45.48) -- (54.89,45.99) -- (54.87,46.49) -- (54.84,47.00) -- (54.81,47.51) -- (54.78,48.02) -- (54.75,48.52) -- (54.25,48.58) -- (53.75,48.64) -- (53.24,48.70) -- (52.74,48.76) -- (52.24,48.81) -- (51.74,48.87) -- (51.24,48.92) -- (50.73,48.98) -- (50.23,49.03) -- (49.73,49.08) -- (49.23,49.13) -- (48.73,49.17) -- (48.23,49.22) -- (47.72,49.26) -- (47.22,49.31) -- (46.72,49.35) -- (46.22,49.39) -- (45.72,49.43) -- (45.22,49.47) -- (44.71,49.51) -- (44.21,49.55) -- (43.71,49.58) -- (43.21,49.62) -- (42.71,49.65) -- (42.21,49.68) -- (41.70,49.71) -- (41.20,49.74) -- (40.70,49.77) -- (40.20,49.80) -- (39.70,49.82) -- (39.20,49.85) -- (38.70,49.87) -- (38.19,49.89) -- (37.69,49.91) -- (37.19,49.93) -- (36.69,49.95) -- (36.19,49.97) -- (35.69,49.98) -- (35.19,50.00) -- (34.68,50.01) -- (34.18,50.02) -- (33.68,50.04) -- (33.18,50.05) -- (32.68,50.06) -- (32.18,50.06) -- (31.68,50.07) -- (31.18,50.07) -- (30.67,50.08) -- (30.17,50.08) -- (29.67,50.08) -- (29.17,50.08) -- (28.67,50.08) -- (28.17,50.08) -- (27.67,50.08) -- (27.17,50.07) -- (26.66,50.07) -- (26.16,50.06) -- (25.66,50.05) -- (25.16,50.04) -- (24.66,50.03) -- (24.16,50.02) -- (23.66,50.01) -- (23.16,49.99) -- (22.66,49.98) -- (22.16,49.96) -- (21.65,49.95) -- (21.15,49.93) -- (20.65,49.91) -- (20.15,49.88) -- (19.65,49.86) -- (19.15,49.84) -- (18.65,49.81) -- (18.15,49.79) -- (17.65,49.76) -- (17.15,49.73) -- (16.65,49.70) -- (16.14,49.67) -- (15.64,49.64) -- (15.14,49.61) -- (14.64,49.57) -- (14.14,49.54) -- (13.64,49.50) -- (13.14,49.46) -- (12.64,49.42) -- (12.14,49.38) -- (11.64,49.34) -- (11.14,49.30) -- (10.64,49.25) -- (10.14,49.21) -- (9.63,49.16) -- (9.13,49.11) -- (8.63,49.06) -- (8.13,49.01) -- (7.63,48.96) -- (7.13,48.91) -- (6.63,48.85) -- (6.13,48.80) -- (5.63,48.74) -- (5.13,48.68) -- (4.63,48.63) -- (4.13,48.57) -- (3.63,48.50) -- cycle;  % the triangle: the hypotenuse, the side beta and the side x as one outline, the corners mitred
\draw[line width=1.23pt,line join=round] (3.13,48.44) -- (3.57,48.20) -- (4.02,47.96) -- (4.46,47.72) -- (4.90,47.48) -- (5.35,47.24) -- (5.79,47.00) -- (6.23,46.75) -- (6.68,46.51) -- (7.12,46.26) -- (7.56,46.02) -- (8.00,45.77) -- (8.44,45.53) -- (8.88,45.28) -- (9.32,45.03) -- (9.76,44.78) -- (10.20,44.53) -- (10.63,44.28) -- (11.07,44.03) -- (11.51,43.78) -- (11.94,43.53) -- (12.38,43.28) -- (12.82,43.02) -- (13.25,42.77) -- (13.69,42.52) -- (14.12,42.26) -- (14.56,42.01) -- (14.99,41.75) -- (15.42,41.49) -- (15.85,41.23) -- (16.29,40.98) -- (16.72,40.72) -- (17.15,40.46) -- (17.58,40.20) -- (18.01,39.93) -- (18.44,39.67) -- (18.87,39.41) -- (19.30,39.15) -- (19.73,38.88) -- (20.16,38.62) -- (20.58,38.35) -- (21.01,38.09) -- (21.44,37.82) -- (21.87,37.55) -- (22.29,37.29) -- (22.72,37.02) -- (23.14,36.75) -- (23.57,36.48) -- (23.99,36.21) -- (24.41,35.94) -- (24.84,35.67) -- (25.26,35.39) -- (25.68,35.12) -- (26.11,34.85) -- (26.53,34.57) -- (26.95,34.30) -- (27.37,34.02) -- (27.79,33.75) -- (28.21,33.47) -- (28.63,33.19) -- (29.05,32.91) -- (29.47,32.63) -- (29.88,32.35) -- (30.30,32.07) -- (30.72,31.79) -- (31.14,31.51) -- (31.55,31.23) -- (31.97,30.95) -- (32.38,30.66) -- (32.80,30.38) -- (33.21,30.09) -- (33.63,29.81) -- (34.04,29.52) -- (34.45,29.23) -- (34.87,28.95) -- (35.28,28.66) -- (35.69,28.37) -- (36.10,28.08) -- (36.51,27.79) -- (36.92,27.50) -- (37.33,27.21) -- (37.74,26.91) -- (38.15,26.62) -- (38.56,26.33) -- (38.97,26.03) -- (39.38,25.74) -- (39.78,25.44) -- (40.19,25.15) -- (40.60,24.85) -- (41.00,24.55) -- (41.41,24.25) -- (41.82,23.95) -- (42.22,23.65) -- (42.62,23.35) -- (43.03,23.05) -- (43.43,22.75) -- (43.83,22.45) -- (44.24,22.15) -- (44.64,21.84) -- (45.04,21.54) -- (45.44,21.23) -- (45.84,20.93) -- (46.24,20.62) -- (46.64,20.32) -- (47.04,20.01) -- (47.44,19.70) -- (47.84,19.39) -- (48.24,19.08) -- (48.64,18.77) -- (49.03,18.46) -- (49.43,18.15) -- (49.83,17.84) -- (50.22,17.52) -- (50.62,17.21) -- (51.01,16.90) -- (51.41,16.58) -- (51.80,16.27) -- (52.20,15.95) -- (52.59,15.63) -- (52.98,15.32) -- (53.37,15.00) -- (53.77,14.68) -- (54.16,14.36) -- (54.55,14.04);  % the hypotenuse once more in its own width
\draw[line width=1.08pt,line join=round,line cap=round] (50.05,47.59) -- (49.98,47.29) -- (49.94,46.98) -- (49.93,46.67) -- (49.96,46.36) -- (50.03,46.06) -- (50.13,45.77) -- (50.25,45.48) -- (50.41,45.22) -- (50.60,44.97) -- (50.81,44.75) -- (51.05,44.55) -- (51.31,44.38) -- (51.58,44.24) -- (51.87,44.13) -- (52.17,44.05) -- (52.48,44.00) -- (52.78,43.99) -- (53.09,44.01) -- (53.40,44.07);  % the inner arc of the right angle
\draw[line width=0.86pt,line join=round,line cap=round] (48.84,48.19) -- (48.75,47.90) -- (48.68,47.60) -- (48.64,47.30) -- (48.62,46.99) -- (48.63,46.69) -- (48.65,46.38) -- (48.70,46.08) -- (48.78,45.79) -- (48.87,45.50) -- (48.99,45.22) -- (49.12,44.94) -- (49.28,44.68) -- (49.46,44.44) -- (49.66,44.20) -- (49.87,43.98) -- (50.10,43.78) -- (50.34,43.60) -- (50.60,43.43) -- (50.87,43.29) -- (51.14,43.17) -- (51.43,43.06) -- (51.73,42.98) -- (52.02,42.93) -- (52.33,42.89) -- (52.63,42.88) -- (52.94,42.89) -- (53.24,42.93) -- (53.54,42.99);  % the outer arc of the right angle
\node[rotate=10.0] at (27.93,25.17) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.55pt}{8.00pt}{60°}};
\node at (60.92,29.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.01pt}{8.32pt}{β}};
\node[rotate=-25.0] at (45.73,40.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.86pt}{7.88pt}{90°}};
\node at (31.18,55.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.58pt}{4.31pt}{x}};
\end{tikzpicture}}

Formulae Albatenianae primo iam aspectu summopere longae et intricatae apparent; quo modo demonstrari possint non intelligitur. Si analytice per functiones trigonometricas evolvantur horribilia monstra fiunt. Haec \Name{Albatenium} scripsisse nemo credere poterit\PrNote{1}{307}{Si ab al-Battānī provenirent, obiurgarentur ab \Name{Ibn Yūnus} loco p. 306 adducto.}; stultissimi interpolatoris manus rursus agnoscitur.

Qualis solutio \Name{Albatenii} fuerit indicium praebent verba l. 22–23. Problema simile est primo capitis XXVI: data stella latitudinis \Gr{β} et stella in ecliptica consistens, alterius distantiam ab altera in circulo maximo per ambas transeunte supputare. Nunc vero distantia (60°) iam est data; quantitas incognita $x$ est quantitas L $-$ L′ cap. XXVI.

Iuxta nomina eo loco (p. 39) constituta erunt nunc
\LDisp{}{I latus $= x$,\qquad II latus $= 2$ arc $\left(\sin\dfrac{x}{2} \times \dfrac{\cos\text{\Gr{β}}}{R}\right)$,\qquad III latus $=$ crd \Gr{β}.}

\noindent et regula illius capitis fiet
\LDisp{}{crd I lateris $\times$ crd II lateris $=$ quad. crd 60° $-$ quadr. III lateris,}

\noindent id est\PrNote{2}{307}{In adnotat., p. 202, tribus locis perperam $\dfrac{\cos\text{\Gr{β}}}{2R}$ pro $\dfrac{\cos\text{\Gr{β}}}{R}$ impressum est. }
\LDisp{}{$\text{crd}\;x \times \text{crd}\;x\,\dfrac{\cos\text{\Gr{β}}}{R} = \text{crd}^2\;\text{60°} - \text{crd}^2\;\text{\Gr{β}}$,\qquad crd$^2$ $x = R\,\dfrac{\text{crd}^2\,\text{60°} - \text{crd}^2\,\text{\Gr{β}}}{\cos\text{\Gr{β}}}$}

\noindent unde demum
\LDisp{(\Gr{α})}{crd $x = \sqrt{R\,\dfrac{\text{crd}^2\,\text{60} - \text{crd}^2\,\text{\Gr{β}}}{\cos\text{\Gr{β}}}}$}

\noindent quam formulam \Name{al–Battānī} fuisse existimo. Et re vera ad hanc regulam restituendam sufficit in textu Albateniano pauca omittere, longe pauciora addere, \textit{reliqua intacta} servare; ergo, aliquot punctis indicans omittenda et nunc omissa, non dubito \Name{al–Battānī} hoc modo scripsisse: « in tabulis sinuum inveni cosinum latitudinis [eumque per semidiametrum divide; quod proveniet erit nunc] chorda integra secundi lateris, quod tantum in capite de diagonalibus quadrilaterorum et in hoc ipso capite in quo sumus memoravimus. Hanc secundi lateris chordam serva. Inveni postea chordam latitudinis, quae est sinus duplicatus dimidiae latitudinis. ..... Quadratum chordae latitudinis deme de 3600\textsuperscript{\textit{p}}, idest de quadrato chordae aspectus sextilis .....; residuum divide per [chordam servatam] secundi lateris [et quotientis radicem quadratam sume]; ..... exibit chorda quaesita, quam in arcum converte ut chordae integrae arcuantur, etc. ».

Ut certiores fiamus hanc esse veram Albatenii regulam, eam ad directam resolutionem trianguli sphaerici reducamus. Quoniam
\LDisp{}{$\text{crd}^2\,x = 4 \sin^2\dfrac{x}{2} = 4\,\dfrac{R^2 - R \cos x}{2} = 2R^2 - 2R \cos x$\,,}

\noindent \Nal{308}formula supra inventa
\LDisp{}{$\text{crd}^2\,x = R\,\dfrac{\text{crd}^2\,\text{60°} - \text{crd}^2\,\text{\Gr{β}}}{\cos\text{\Gr{β}}}$}

\noindent scribi poterit etiam
\LDisp{}{$2R^2 - 2R \cos x = R\,\dfrac{(2R^2 - 2R \cos \text{60°}) - (2R^2 - 2R \cos\text{\Gr{β}})}{\cos\text{\Gr{β}}}$\,.}

\noindent Omnia per 2\textit{R} dividendo,
\LDisp{}{$R - \cos x = R\,\dfrac{(R - \cos \text{60°}) - (R - \cos\text{\Gr{β}})}{\cos\text{\Gr{β}}} = -\,\dfrac{R \cos \text{60°}}{\cos\text{\Gr{β}}} + R$}
\LDisp{unde}{$\cos x = R\,\dfrac{\cos \text{60°}}{\cos\text{\Gr{β}}}$\,.}

Hanc regulam, \textit{tanquam methodo Albatenii respondentem,} praebet \textit{Libro de las taulas} \textit{alfonsies,} in LII cap. quod « de proiiciendis planetarum radiis in eclipticam, iuxta opinionem \Name{Al–Battānī} »\PrNote{1}{308}{Del fazer echamiento de los rayos de los planetas en el zodiacho. segund oppinion de Al Bateny. – In \textit{Libros del saber de astronomia del Rey} D. \Name{Alfonso X de Castilla}, \textit{copilados, anotados y comentados por D Manuel Rico y Sinobas,} Madrid 1863-67, t. IV, p. 181.}, inscribitur. Solutio ibi haec est: « Si planeta latitudinem habuerit, 1800 divide\PrNote{2}{308}{Perperam in editione 180; nam 1800 $=$ 60\textsuperscript{\textit{p}} $\times$ $\times$ 30\textsuperscript{\textit{p}} $=$ \textit{R} cos 60°.} per sinum complementi latitudinis planetae; quod proveniet in arcum converte, eo modo quo sinus arcuantur; arcum prodeuntem [deme de 90°, et quod relinquetur]\PrNote{3}{308}{Verba uncis inclusa restitui ex tuta coniectura. Textus Hispanicus totius loci est: « Pues si ouier el planeta ladeza del zodiacho. parte todauía CLXXX [sic!] sobrel signo del complimiento de la ladeza del planeta. et lo que le salier archéalo archeamiento de los signos. et lo que fuer ell archo [adde: míngualo de 90. et lo que fincar] aquel será argumento del sextil ». Haec quantitas addatur aut dematur de longitudine planetae; exibit locus radiationis sinistrae aut locus radiationis dexterae in ecliptica.} erit argumentum sextilis ». — Similiter nonnisi de solutione trianguli sphaerici\PrNote{4}{308}{Cuius latera sunt planetae latitudo, arcus 60° et radiatio quaerenda.} per varia instrumenta agitur in aliis locis eorundem \textit{Libros del saber de astronomia}: t. II, p. 65 (\textit{Libro de} \textit{las armellas,} lib. II, cap. XLVI): « de saber ell echamiento de los rayos segund la opinion del \Name{Bateni} »; t. III, p. 123 (\textit{Libro de la lámina universal,} lib. II, pars IV, cap. LXIV): « de saber cuemo se deuen fazer los echamientos de los rayos de qual planeta quier. segund la oppinion de \Name{Albateni} »; demum t. III, p. 206–207 (\textit{Segunda parte del libro de la} \textit{açafeha,} cap. LIX): « de los echamientos de los rayos segund la oppinion de \Name{Albateni} ». Hic ultimus locus est versio libri \Name{Arzachelis} seu \Name{az–Zarqālī} de saphaeae constructione et usu; textus Arabicus est in cod. Escurial. 962 (ap. \Name{Casiri} nr. 957), fol. 51,r.–52, r.

Eodem modo regulas Albatenianas optime intellexit \Name{Henricus Bates}\PrNote{5}{308}{\textit{Magistralis compositio astrolabij} \Name{Hanrici} [sic] \Name{Bate} \textit{ad petitionem fratris Vuilhelmi de} \textit{Morbeka ordinis predicatorum domini pape penitentiarij et capellani,} fol. d2,v.,–d3,r. (in calce operis: \Name{Abraham Iudei} \textit{de nativitatibus,} Venetijs, Erh. Ratdolt, 1485). — Opusculum auctor explevit Machlinii (Malines, in Belgica) quinto idus Octobris 1274; de eo cfr. etiam M. \Name{Steinschneider} in \textit{Orientalistische Litteratur-Zeitung,} IV Jahrg., 15 Novemb. 1901, col. 444-45.}, qui, duabus aliis proiectionum rationibus commemoratis, caput habet « de aspectibus secundum communitatem astrologorum et specialiter secundum \Name{Albategni} », ubi narrat: « Est et modus tertius in aspectibus accipiendis ..... et est per gradus equales\PrNote{6}{308}{De quibus dixi p. 28, adn. 3. } qui sunt çodiaci: uniformiter acceptus: et hoc esse verum affirmat Albategni in quinquagesimoquarto capitulo libri sui: nisi stella cuius aspectus queritur latitudinem habuerit aliqualem ab ecliptica linea. ..... Quod \Nal{309}si quam latitudinem habuerit stella ..... imaginandus est circulus magnus transiens per stellam cuius aspectus querimus secet lineam eclipticam in duo media: hoc pacto quod ab una illarum sectionum usque ad stellam sint gradus .60. de gradibus illius magni circuli: et gradus çodiaci qui sunt ab illa eadem sectione usque ad gradum çodiaci in quo est eadem stella in longitudine quamvis in latitudine sit extra sunt gradus çodiaci qui sextili aspectui debentur ... ». Et, f. d3,v., iisdem quas al–Battānī (cfr. supra p. 306) considerationibus de radio quadrato uberrime expositis, operationes in astrolabio faciendas docet, quae manifeste respondent calculi catheti trianguli sphaerici rectanguli cum alter cathetus et hypotenusa cognoscantur.

II. — \textit{De proiectione radiorum ante al–Battānī.}

De \Gr{ἀκτινοβολία} seu radiorum proiectione apud Graecos disseruerunt Cl. \Name{Salmasius}, \textit{De annis climactericis et antiqua astrologia diatribae,} Lugduni Batavorum 1648, p. 398––409, atque A. \Name{Bouché–Leclercq}, \textit{L’astrologie grecque,} Paris 1899, p. 247–51. Sed ambo eius philosophica principia eiusque in praedictionibus usum tantum consideravere; quanam autem mathematica ratione et in quo caelesti circulo Graeci radios supputavissent, investigare neglexerunt.

Multi probabiliter, planetae latitudine neglecta, radiationes supputabant longitudini planetae simpliciter 60°, 90°, 120° pro diversis aspectibus addendo vel subtrahendo; quod etiam \Name{al–Qabīṣī} vel Alcabitium\PrNote{1}{309}{\textit{Libellus ysagogicus} \Name{Abdilazi}, \textit{qui dicitur} \Name{Alchabitius}, \textit{ad magisterium iudiciorum} \textit{astrorum, interpretatus a Ioanne Hispalensi,} Venetiis 1485, fol. aa4, in cap. de aspectibus planetarum $=$ \textit{Praeclarum} \Name{Alchabitii} \textit{opus ad scrutanda stellarum magisteria isagogicum,} Venetiis 1521, f. 4,r. — Fuit IV saec. heg., X Chr.; \Name{Suter}, p. 60-61, nr. 132.} et Iudaeum \Name{Abrāhām Ibn ‘Ezrā} (Avenezra) fecisse scimus.

Aliae Graecae rationes possunt a libris Arabicis deprehendi. Narrat \Name{Ibn Hibintà}, fol. 33,v., \Name{Hermetem} in libro suo \AR{العرض}\PrNote{2}{309}{Si \textit{al-‘araḍ,} ut probabile est, legitur, significat librum « accidentis » (sensu philosophico, nempe quod contrarium est « substantiae »); si \textit{al–‘arḍ,} librum « latitudinis ». Cfr. M. \Name{Steinschneider}, \textit{Die arabischen Uebersetzungen aus dem Griechischen,} in Zeitschr. d. deutsch. morgenländ. Gesellsch., t. L, 1896, p. 189.} inscripto radiationes per « gradus aequales » (de quibus p. 28, adn. 3) sumere; \Name{Dorotheus} autem, testibus eodem \Name{Ibn Hibintà} et \Name{Muḥammad} ibn ‘Omar \Name{ibn al–Farrukhān}\PrNote{3}{309}{\Name{Omar} \textit{de nativitatibus,} lib. I, p. 123 (cum aliis libris astrologicis post \Name{Firmici} editionem iam p. 305, adn. 5 indicatam). — Fuit auctor circa 850 Chr.; \Name{Suter} p. 17, nr. 34.}, radiationes non in ecliptica sed in aequatore numerabat, ponens radium sextilem esse aequatoris arcum contentum inter ascensionem rectam gradus longitudinis planetae et ascensionem rectam respondentem (longitudini planetae $\pm$ 60°). Rationem \Name{Hermetis} exponunt quoque \textit{Libros del saber de astronomia}\PrNote{4}{309}{T. II, p. 65 (\textit{Libro de las armellas,} lib. II, cap. XLV: « de saber ell echamiento de los rayos segund la opinion de Hermes »), t. II, p. 308 (\textit{Libros dell astrolábio llano,} lib. II, cap. VII: « de saber cuemo fazen los echamientos de los rayos segund la opinion de Hermes »), et t III, p. 211 (\textit{Segunda parte del libro de la açafeha,} cap. LXIV: « de saber los echamientos del rayo segund la oppinion de Hermes »).}, unde haec praecepta colliguntur: Cognoscatur aequatoris gradus incidens in circulum positionis (cfr. p. 311, adn. 3) per datum planetam ductum; ei 60° (vel 90°, vel 120°) addantur aut subtrahantur; gradus eclipticae incidens in circulum positionis, per summam illam aut residuum arcus aequatorialis ductum, erit gradus sextilis (vel quadraturae vel trini) sinistri et dexteri.

\Name{Valens}\PrNote{5}{309}{Incertae aetatis; eum \Name{Salmasius} et \Name{Bouché-Leclercq}, p. XIII, putant fuisse Constantini tempore; E. \Name{Reiss}, autem et W. \Name{Kroll} aetati Hadriani et Antonini adscribunt. } demum, testibus \Name{az–Zarqālī} in \textit{Libros del saber de astronomia} III, 204–5 (\textit{Segunda parte del libro de la açafeha,} cap. LVII) et \Name{Rabiçag de Toledo} ibid. II, 62 \Nal{310}(\textit{Libro de las armellas,} liber II, cap. XLIV), methodum sequebatur, quam Arabes plerumque Ptolemaeo tribuunt et de qua nunc est dicendum.

Apud \Name{Ibn Abī Uṣaybi‘ah}\PrNote{1}{310}{\textit{‘Uyūn al-anbā’ fī ṭabaqāt al-aṭibbā’, ed.} A. \textit{Müller,} Kairo-Konigsberg 1884, t. I, p. 308-309. Locum e codd. mss. iam F. \Name{Wüstenfeld}. \textit{Geschichte der Arabischen Aerzte und Naturforscher,} Gottingen 1840, pag. 5 et 20, cognoverat, unde M. \Name{Steinschneider}, \textit{Zur Geschichte der Uebersetzungen aus dem Indischen,} p. 338 (in Zeitschr. d. deutsch. morgenl. Gesellsch., t. XXIV, 1870) quoque recepit. Sed non bene « refractionem » (\textit{Brechung der Lichtstrahlen}) interpretati sunt. – Eadem Ibn Abī Uṣaybi‘ah verba, usque ad « translato reperiuntur », sunt apud \Name{Ibn al-Qifṭī} (in \Name{Casiri}, \textit{Bibliotheca Arabico-Hispana Escurialensis,} Matriti 1760-70, t. I, p. 436).}. in vita medici et astrologi Rabban aṭ–Ṭabarī, haec sunt: « \Name{Abū Ma‘shar}\PrNote{2}{310}{Albumasar aevi medii; mense Martio 886 Chr. obiit; \Name{Suter}, p. 28-30, nr 53.}, de radiorum proiectione interrogatus, multa narravit; demum dixit: In \textit{Almagesti}\PrNote{3}{310}{\textit{Almagesti} procul dubio error est pro « \textit{Quadripartito} »; Ḥunayn hunc librum tantum verterat, nec verisimile est astrologum medicumque Rabban Almagesti versionem edidisse. Praeterea in Almagesto minime exspectandum erat caput de radiationibus, quod contra aptissimum habuisset in Tetrabiblo locum. Quae infra dicam de capite addito versioni Latinae, ex Arabico, Tetrabibli, coniecturam meam confirmant. – Ita correctio a \Name{Suter} p. 14 proposita (Isḥāq ibn Ḥunayn pro Ḥunayn) inutilis fit} exemplaribus a Graeco sermone derivatis, translatores nec radios nec eorum proiectionem memorant, quae nonnisi in exemplari a \Name{Rabban aṭ–Ṭabarī}\PrNote{4}{310}{Ineunte IX saec. Chr.; \Name{Suter}, p. 14-15, nr. 25; M. \Name{Steinschneider}, passim, eum suspicatur eundem esse virum qui alias Sahl ibn Bishr vocatur.} medico translato reperiuntur. In vetustis exemplaribus proiectio radiorum Ptolemaei non invenitur; eamque nec \Name{Thābit} nec \Name{Ḥunayn al–Qallūsī} nec \Name{al–Kindī}\PrNote{5}{310}{Omnes IX saec. Chr. fuerunt; \Name{Suter} p. 34–-38 (nr. 66). 21-23 (nr. 44), 23-26 (nr. 45).} nec ullus eorum magnorum interpretum nec ullus familiae \Name{Nawbakht}\PrNote{6}{310}{Saec. VIII, et initio IX Chr.; \Name{Suter} p 3 (nr. 2), 5 (nr. 7), 16 (nr. 27 et 28).} cognoscunt ». In \textit{Libros del saber} \textit{de astronomia} t. II, p. 69 (\textit{Libro de las armellas,} lib. II, cap. LII) haec narrantur, quae ex Hispanica lingua verto: « Omnia quae hic dixi opinionem \Name{Ptolemaei} de proiectione radiorum et directione [astrologica] fuisse, scias me in nullo Ptolemaei librorum invenisse, sed ita narrasse \Name{Abū Ma‘shar} et Abū Isḥāq \Name{az–Zarqālī}. Non impossibile est eam non fuisse Ptolemaei opinionem, sed ei [falso] tributam esse; ut saepe contingit errores in versiones irrepere, et nomina ab altero in alterum mutari, praesertim tanto temporis intervallo, amplius mille annis, quod post Ptolemaeum elapsum est\PrNote{7}{310}{« Et quanto yo aquí dixe ..... sabe que non lo fallé en ninguno de los libros de Ptolomeo. fora ende que lo dixeron assí Abumassar. et Abuçac el Zarquiel. Et bien puede seer que non fué opinion de Ptolomeo. Et apusiérongelo cuemo contesce muchas ueces. que cae yerro en el trasladar. et mudan el nombre de uno á otro. quanto mas en tan gran sazon que a que fué Ptolomeo. que mas a de mil annos ».}. Si recte Tetrabiblum Ptolemaei intellexeris, eius opinionem potius ad sententiam Ibn Mu‘ādh quam aliorum inclinare invenies »\PrNote{8}{310}{« Et quando entendieres bien el quarto partido de Ptolomeo. entendrás que mas tira su opinion á lo que dixo Aben-Mohat que non á otro ». — Muḥammad \Name{Ibn Mu‘ādh al-Ǵayyānī} X aut XI saec. Chr. fuit; cum viro a \Name{Suter} nr. 213 memorato non confundendus, ut Suter ipse agnovit in \textit{Nachträge und Berichtigungen} editis in \textit{Abhandlungen zur Geschichte der mathematischen Wissenschaften,} t XIV.}. — Demum in \textit{Libro tabularum Iahen cum regulis suis,} X exeunte aut XI saec. Chr. Arabice confecto et XII saec. a Gherardo Cremonensi Latine reddito, multi dicuntur errores fieri in aliquot radiorum proiiciendorum rationibus: « primum namque illius [i. e. erroris], et est opus quod attribuitur Ptolomaeo. Et transtulit illud ab eo Albumasar. quamvis Abunasar non est veridicus in hac scientia, scilicet in scientia formae orbis »\PrNote{9}{310}{Apud M \Name{Steinschneider}, \textit{Lettere a} \textit{D. B. Boncompagni: II. Intorno al libro « Saraceni cuiusdam de eris » ed al libro « Tabule Jahen »,} Roma 1863, p. 13. — Abunasar est corruptus ab Albumasar; « scientia formae orbis » est versio litteralis Arabici \textit{‘ilm al-hay’ah,} quod « astronomiam » significat.}.

\Nal{311}\Name{Albumasaris} seu \Name{Abū Ma‘shar} locus, ut primus M. \Name{Steinschneider} (\textit{Lettere,} p. 15 adn. 3, et p. 20) animadvertit, est caput « In extraendis stellarum radiis iuxta Ptholomeum », quod in opere inscripto \textit{Introductorium in astronomiam} \Name{Albumasaris Abalachi} \textit{octo continens libros partiales,} Venetiis 1506, lib. VII, cap. 7, reperitur, et cuius haec sunt prima verba: « In extrahendis stellarum radii multa diversitas per diversos tractatus invenitur quam alibi. Nam his Ptholomeum elegimus cuius ipsa haec verba..... » — Eadem revera praecepta, Latina dictione parum mutata, invenio post finem versionis commentarii \Name{‘Alī ibn} \Name{Riḍwān} (Haly Heben Rodan) in \textit{Tetrabiblum}\PrNote{1}{311}{\textit{Liber Quadripartiti} \Name{Ptolemei}; \textit{Centiloquium eiusdem,} etc., Venetiis 1519, fol. 94,v.-95,r.}. Ibi enim capita nonnulla adduntur, quos nemo adhuc animadvertit, quorum primum « scientia proiectionis radiorum » inscribitur. Hoc non dubito locum esse quem nonnisi in exemplari \Name{Rabban aṭ–Ṭabarī} exstitisse dicunt Ibn al–Qifṭī et Ibn Abī Uṣaybi‘ah. Methodus calculi tamen non iniuria \Name{Ptolemaeo} tribuitur, ut infra ostendam.

Regulae haec sunt, cum stella inter ascendens et medium Caelum consistat\PrNote{2}{311}{Fuse omnes casus exponit \Name{Iohannes de} \Name{Saxonia}, in commentario quem anno 1331 Chr. scripsit in \Name{Alchabitium} (cfr. supra p. 309, adn. 1); fol. ff7,r.-gg2,v. in edit. anni 1485; 30,r.-32,v. in edit. 1521. Mirum est eum in fine expositionis dicere: « Hunc modum non vidi expositum nec positum in aliquo libro ». — Si pro horis distantiae sumatur simplex distantia $=$ \ARsign{} gradus stellae $-$ \ARsign{} medii Caeli, in formula radiationis aequatae divisor non 6 sed arcus semidiurnus gradus stellae erit.}:
\LCenter{$\dfrac{\text{\ARsign{} gradus stellae} - \text{\ARsign{} medii Caeli}}{\text{tempora horaria gradus stellae}} =$ horae distantiae a medio Caelo.}
\LCenter{arcus eclipticae respondens (\ARsign{} gradus stellae $+$ 60°) $=$ radiatio prima.}
\LCenter{arcus eclipticae respondens (asc. obliq. grad. stellae $+$ 60°) $=$ radiatio secunda.}
\LCenter{radiatio I $\pm \dfrac{(\text{radiatio I} - \text{radiatio II})}{6} \times$ horae distantiae $=$ radiatio aequata,}

\noindent scilicet longitudo loci eclipticae in quem radiatio sextilis sinistra incidit. Si dextera quaeritur, pro $+$ 60° ponantur $-$ 60°; si radiationes quadratae aut trinae investigandae, pro 60 erunt 90° aut 120° ponendi.

Multo facilius supputatio cum planeta sit in meridiano; tunc enim radiatio indicatur gradibus eclipticae respondentibus (\ARsign{} planetae $\pm$ 60°). — Cum in ascendente consistat:
\LCenter{radiatio $=$ gradus eclipt. respondentes (asc. obliq. gradus planetae $\pm$ 60°).}

Cum demum in occidente vel descendente exsistat:
\LCenter{radiatio $=$ gradus eclipt. respond. (asc. obliq. nadir gradus $\pm$ 60°) $+$ 180°.}

Manifeste haec « \Name{Ptolemaei} » methodus eadem est qua astrologi \textit{directiones} vel \textit{profectiones} determinant, ut in adnotationibus ad LV cap. ostendam; quantitatem radiationis ab utraque parte longitudinis stellae considerant igitur esse arcum eclipticae contentum inter gradum longitudinis planetae et circulum positionis\PrNote{3}{311}{Circuli positionis sunt circuli maximi qui per communes meridiani et horizontis intersectiones transeunt; eorum poli sunt in primo verticali. } ductum per aequatoris punctum quod ab ascensione recta planetae 60° aut 90° aut 120° ante vel retro distat. Sed hoc modo (quem etiam \Name{Ḥabash} f. 114, r.–v., habet, licet Ptolemaeum non memoret) stella ponitur latitudine carere et in ecliptica consistere. Si latitudo negligenda non censetur, supputatio paucum debet mutari sicut in directione stellarum quae latitudinem habent; id est pro gradu eclipticae qui longitudinem sideris numerat adhibeatur gradus simul cum dato sidere culminans, quando \Nal{312}ascensiones rectae supputantur, aut gradus cum sidere ascendens quando ascensiones obliquae sumendae sunt. Sed astrologi plerumque hoc in radiationibus neglexisse videntur; error inde proveniens saepe minimus est, quoniam planetae tantum, non stellae fixae, in hoc problemate considerantur.

Multi Arabici astronomi hanc « Ptolemaei rationem » simul cum aliis docent; ita Abū Naṣr \Name{al–Qummī}\PrNote{1}{312}{Ut patet ex indice capitum apud W. \Name{Ahlwardt}, \textit{Verzeichniss der arabischen Handschriften der k. Bibliothek zu Berlin,} Berlin 1887-99, t. V, p. 148, nr 5661. — Al-Qummī fuit IV saec. heg. (X Chr.); \Name{Suter} p. 74-75, nr. 174.}, \Name{al–Bīrūnī} in \textit{Canone Mas‘ūdico}\PrNote{2}{312}{\Name{Ahlwardt} V. p. 154, nr. 5667.}, et \Name{Oloug Beg} p. 157–58 text., 209–210 vers., qui supputationem directe per circulos positionis ducit et latitudinem stellae non negligit.

Non iniuria Arabes hunc radiationum calculum vocant « methodum Ptolemaei »; nam in \textit{Tetrabiblo} III, 10 ($=$ III, 15 vers. Francof.) haec de directionibus scripta reperio: « Significatore invento, duo modi sumendi sunt; alter secundum ordinem signorum, \textit{qui vocatur} \textit{proiectio radiorum} (\Gr{ἀκτινοβολία}), cum videlicet significator est in locis orientalibus, a medio Caelo usque ad ascendens; alter vero simul et secundum ordinem signorum et contra, iuxta rationem horariam, cum videlicet significator est in locis cadentibus a medio Caelo ». Qua re male \Name{Bouché–Leclercq} p. 248, adn. 1, scripsisse puto: « La théorie de l’\Gr{ἀκτινοβολία} est probablement postérieure à Ptolémée ».

\Name{Az–Zarqālī}, loco iam p. 308 memorato, ait: « \Name{Persae} [veteres] dicuntur proiectiones radiorum in sphaera recta tantum facere; quod nonnisi iis inservit qui sub circulo aequinoctiali incolunt. Nos igitur de eo mentionem non facimus ». Haec verba probabiliter significant Persas veteres ascensioni rectae stellae addere aut subtrahere 60°, 90°, 120°; arcum autem eclipticae respondentem ascensioni rectae eo modo auctae aut deminutae considerare gradum longitudinis in quem sinistra aut dextera radiatio in eclipticae incidat. Hanc methodum\PrNote{3}{312}{\Name{Iohannes de Saxonia} in \textit{Commentario in Alchabitium,} l. c., de ea dicit: « Et hoc modo Ptolemaeus iubet accipere aspectus [i. e. radiationes] in 60\textsuperscript{a} propositione Centiloquii, ubi loquitur de causis dierum creticorum ». Haec \textit{Centiloquii} \Name{Pseudo-Ptolemaei} propositio est: « In aegrotis criticos dies inspice, ac Lunae peragrationem (\Gr{ἐποχήν}) in angulis figurae sexdecim laterum; ubi enim eos angulos bene affectos inveneris, bene erit languenti; contra male, si afflictos inveneris ». Ex his theoriam radiationum deducere haud facile mihi videtur.}, cum aliis, memorat etiam Ioannes a Monteregio seu \Name{Regiomontanus}, in XXXI Problemate \textit{Tabularum directionum profectionumque} (anni 1475); eadem, si quae \Name{Ibn} \Name{Hibintà} f. 34, r.–v. narrat recte intelligo, nisus est \Name{Muḥammad ibn Mūsà al–Khuwārizmī}\PrNote{4}{312}{Obiit post annum 232 heg. (inc. 27 Aug. 846), ut ostendi in meo \textit{Al-Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo} (Memorie della R. Accad. dei Lincei, Cl. di scienze morali, ser. V, vol. 2\textsuperscript{o}, parte 1\textsuperscript{a}, 1894-95, p. 9). — False \Name{Nöldeke} in \textit{Zeitschrift der deutsch. morgenländischen Gesellschaft,} t. LV, 1901, p. 683, adn. 1, confundit nostrum auctorem cum Muḥammad ibn Mūsà ibn Shākir. Eadem confusio in indicibus ad \textit{Annales} \Name{aṭ-Ṭabarī}; duo illi viri in unum conflati sunt. Loca quae ad al–Khuwārizmī spectant sunt III, 551, 937, 1085; reliqua (et epitheton \textit{al–munaǵǵim}) ad Muḥ. ibn Mūsà ibn Shākir pertinent.} in tabulis radiationum construendis, quas Ibn Hibintà f. 35,r.–37,v. praebet. Notum est al–Khuwārizmī in opere suo astronomico praesertim Indorum methodos secutum esse.

Manifeste omnes hae proiectionis supputationes, quae a Graecis, Indis et Persis originem ducere videntur, principiis multo minus rationalibus quam \Name{Albatenianis} nituntur multoque minus elegantes apparent\PrNote{5}{312}{Astrologi mathematici nostrates XVI saeculi proiectiones eodem quo al-Battānī modo intellexerunt, et calculum directe per formulam
\LDisp{}{$\cos x = \dfrac{\cos \text{60°}}{\cos\text{\Gr{β}}}$} duxerunt. Cfr. \Name{Magini} ap. \Name{Delambre} p. 486, et \textit{Instrumentum sinuum seu primi mobilis nuper a} \Name{Petro Apiano} \textit{inventum,} Norimbergae 1541, pronunciatum XCIV.}.

\Nal{313}Peculiares de radiationibus libellos, ante Albatenii aetatem, scripserunt \Name{Messahala} seu \Name{Mā shā’ Allāh}, e vetustissimis Arabicis astrologis, \Name{al–Kindī} (cuius liber Latine quoque versus est), et \Name{‘Abd Allāh ibn Masrūr an–Naṣrānī}, discipulus Abū Ma‘shar.
\ComHead{Ad caput LV}{A55}{}{Ad caput LV.}
\ComPar{A55a}{a}{\Go{la-n131}{Pag. 131, l. 45—pag. 132, l. 9}.}{}

\textit{Paxillos,} ut p. 248 fusius dixi, appellant Arabes quatuor eclipticae puncta quae sectione horizontis et meridiani determinantur; nempe ascendens, medium Caelum, descendens vel occidens, imum Caelum vel paxillus Terrae. Arcus aequatoris, ab initio Arietis supputatus, qui simul cum dato sidere per meridianum transit est sideris ascensio recta; arcus aequatoris qui cum data stella ab horizonte ascendit aut descendit est stellae ascensio aut descensio obliqua seu ascensio aut descensio in climate. De his arcubus iam in praecedentibus capitibus auctor egit. Restat ut cognoscamus arcus aequatoris simul cum dato sidere quocumque alio sphaerae loco ascendentes, hoc est aequatoris arcum sive angulum horarium quem planeta aut gradus eclipticae datus percurrere debent ut circulum positionis\PrNote{1}{313}{Cfr. p. 311, adn 3.} alterius planetae aut gradus pertranseant\PrNote{2}{313}{\textit{Libros del saber de astronomia,} t. II, p. 65--66 (\textit{Libro de las armellas,} lib. II, cap. XLVII): « De saber los sobimientos de los signos sobre los cercos que son semeiantes al cerco dell orizon quando fuer el signo entre los ángulos »; ibid. III, 207-208 (\textit{Segunda parte del libro de la açafeha,} cap. LX): « De saber los sobimientos de los signos entre los ángulos. — Estos sobimientos son los tiempos del passage de los signos. et de sus grados. por los çercos mayores que passan por los dos polos del çerco de orient et de occident. et los semeiables á los çercos de los orizones ».}.

Hoc problema, in astronomia inutile, \Name{al–Battānī} p. 134 ult. dicit necessarium astrologis ad supputandas \textit{directiones}\PrNote{3}{313}{Eodem modo quidam proiectiones radiorum considerant, ut p. 311-12 ostendi. }; dirigere enim punctum A ad B est invenire post quantum aequatoris tempus A ad circulum positionis per B ductum perveniat.

Ut melius huius supputationis causa intelligatur, definitiones aliquot exponam. Vitam hominum et gentium comparantes equo e carceris hostio versus metam circi emisso, astrologi veteres dicebant vitam plus minusve fortiter dimitti (\Gr{ἀφίεσθαι}) e quodam zodiaci puncto, quod \Gr{τόπος ἀφετικός} « locus dimittens », \textit{locus apheticus} seu \textit{prorogans} seu \textit{hilegialis} vocaretur; loca aphetica esse medium Caelum, ascendens, initium undecimae domus (\Gr{ἀγαϑοδαίμων}), initium septimae seu descendens, initium nonae (\Gr{ϑεός}). Vitam autem a loco aphetico dimissam perire vel saltem in periculo versari cum in ecliptica ad aliquod impedimentum pervenisset, quod \Gr{τόπος ἀναιρετικός} « locus interimens, destruens » appellaretur; gradus aequatoris respondentes intervallo inter locum apheticum et locum anaereticum, iuxta diversas rationes esse in annos convertendos, qui annos vitae a nativitate ad infaustum eventum vel ad mortem numerarent.

Stella quae, cum nativitatis tempore locum apheticum teneat, debet princeps et moderator vitae sumi, a Graecis \Gr{ἀφέτης} « dimissor » vel \Gr{κύριος τῆς ζωῆς} « dominus vitae » appellatur; ab Arabibus \textit{dalīl} (plur. \textit{dalā’il, adillā’, adillah}) « praemonstrator, indicans » vel, voce Persica, \textit{haylāǵ} (plur. \textit{hayāliǵ}); a Latinis aevi medii et recentioribus \textit{apheta, significator,\Nal{314} prorogator, vitae gubernator, liberator, dispositor, hileg, hylech.} Aphetae quinque sunt: Sol, Luna, ascendens, planeta qui maximam potestatem (\Gr{οἰκοδεσποτεία}) habet in gradum partis Fortunae\PrNote{1}{314}{\Gr{Ὁ κλῆρος τῆς τύχης}, Arabice \textit{sahm as-sa‘ādah,} est eclipticae locus qui ab ascendente iuxta successionem signorum tantum distat, quantum est zodiaci intervallum inter Solem et Lunam.}, et planeta qui maximam potestatem habet in gradum ultimae coniunctionis aut oppositionis Solis et Lunae. Apheta per se ipsum nihil valet, nisi in loco aphetico reperiatur. Qualis aphetarum autem pro diversis casibus sumendus sit, iuxta Ptolemaei doctrinam, legatur apud V. \Name{Nabod}, \textit{Enarratio elementorum astrologiae,} Coloniae 1560, p. 383–84, 388–90, et \Name{Bouché–Leclercq}, p. 415–19. — Stella demum cuius corpus vel hostiles radii, significatori in profectionibus obviantes, vitam incidunt aut saltem eidem magna pericula imminere portendunt, \Gr{ἀναιρέτης} « interfector », vel \Gr{μοῖρα ἀναιρετική} « gradus interimens, destruens » a Graecis appellabatur, \textit{promissor} a Latinis XV, XVI et XVII saeculi.

\textit{Directio} seu \textit{prorogatio,} Graece \Gr{ἄφεσις}, Arabice \textit{tasyīr} (unde apud nostrates aevi medii \textit{alazir, alaçir, alhacir}) est arcus aequatoris qui coascendit vel condescendit arcui eclipticae inter significatorem et promissorem posito, respectu circuli positionis in quo alter eorum iacet. Duplicem directionem astrologi distinguunt; quarum altera \textit{directio directa} seu ad signorum successionem (\Gr{ἄφεσις εἰς τὰ ἑπόμενα τῶν ζωδίων}, ab occasu ad ortum) vocatur, in qua videlicet promissor (\Gr{ἀναιρέτης}) seu « locus sequens » (\Gr{ἑπόμενος τόπος}) intelligitur ad « locum praecedentem » (\Gr{προηγούμενος τόπος}) idest ad circulum positionis significatoris seu aphetae transferri. Altera \textit{directio conversa} seu contra successionem signorum (\Gr{ἄφεσις εἰς τὰ προηγούμενα τῶν} \Gr{ζωδίων}) appellatur, in qua significator ad circulum promissoris transferri intelligitur. In ambabus, cum de nativitatibus hominum agitur, quisque gradus aequatoris significat annum; cum de revolutionibus annorum mundi et nativitatum, gradus significat diem, etc.

\textit{Profectio} est aequalis motus significatoris secundum successionem signorum. In profectione nativitatis \textit{annua} unicuique anno solari unum zodiaci signum tribuitur; quamobrem si nativitas vel genitura data habeat signum Arietis in ascendente, secundus annus habebit signum Tauri, tertius signum Geminorum etc. In profectione quam \textit{menstruam} vocant annus solaris in 13 partes aequales vel menses profectionales dividitur, quorum unicuique unum tribuitur signum; qua re signum profectionis annuae est signum primi mensis eiusdem anni. In profectione autem \textit{diurna} mensis profectionalis in 13 subdividitur aequales partes, quarum unicuique unum signum datur.

Doctrina directionis, usum astrologicum quod attinet, summopere obscura et intricata est; alii praeterea astrologorum aliis principiis nituntur ad prognostica ducenda, qua re maxima confusio oritur, quam Cl. \Name{Salmasius} ipse, \textit{De annis climactericis et antiqua astrologia} \textit{diatribae,} Lugduni Batavorum 1648, p. 264–398, 407–439, vitare nescivit. Consulatur \Name{Bouché–Leclercq} p. 411–419\PrNote{2}{314}{Pag. 411, adn. 1: « Ce n’est pas sans hésitation que je m’aventure dans les ténèbres de la théorie aphétique, ténèbres épaissies par la logomachie et les contradictions des astrologues anciens (surtout Vettius Valens et Paulus d’Alexandrie), des Arabes et des érudits de la Renaissance, lesquels s’acharnent à mélanger, combiner, troquer les deux systèmes principaux, empruntant la durée de la vie à l’un et la répartition du temps à l’autre ». }, qui tamen, ut semper, de supputationibus mathematicis nihil aut parum bona disserit.
\ComPar{A55b}{b}{\Go{la-n132}{Pag. 132, l. 10—pag. 134, l. 46}.}{}

\textit{Supputatio ascensionum signorum extra quatuor paxillos} est supputatio \textit{directionis} \textit{significatoris} ad promissorem et promissoris ad significatorem. — Recte igitur Henricus \Name{Bates} \Nal{315}(cfr. p. 308, adn. 5), qui Albatenianum opus attente perlegerat, f. d2,r.: « Scientia autem ascensionum signorum inter celi quartas », ait, « eadem est cum scientia directionum: propter quod scito uno: scitur et reliquum ».

De his ascensionibus in spatiis inter paxillos disseruit \Name{al–Battānī} in peculiari libello, ut in praefatione satis dixi. Eius edendi causa procul dubio fuit astrologorum inscitia, qui, in rebus mathematicis parum versati, in calculis directionum vehementer errarent. Nam quidam fortasse directionem existimabant esse differentiam ascensionum rectarum significatoris et promissoris, quod verum tantum est cum gradus ad quem directio fit meridianum superiorem (paxillum medii Caeli) aut inferiorem (paxillum Terrae) occupet\PrNote{1}{315}{Nam tunc circulus positionis gradus ad quem directio fit est ipse meridianus.}; quidam differentiam ascensionum aut descensionum obliquarum sumebant, quod tamen verum non est nisi gradus ad quem fit directio in ascendente aut descendente (occidente) consistat\PrNote{2}{315}{Nam circulus positionis ad quem planeta dirigitur est tunc horizon ipse.}; alii demum, ut \Name{Ptolemaeus} ipse, licet bene ascensiones rectas obliquis commiscerent, latitudinem planetarum negligebant.
\LFig{\begin{tikzpicture}[x=0.9950pt,y=-0.9950pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (196.00,188.50);
\draw[line width=1.07pt] (82.16,98.86) circle[radius=78.64];  % the horizon
\draw[line width=1.10pt] (81.55,20.22) -- (83.03,177.49);  % the meridian NS, between its meetings with the horizon
\draw[line width=1.89pt] (106.00,132.55) -- (122.79,129.91);  % the bold arc BC of the parallel EE', from B to the circle of position at C
\draw[line width=1.10pt] (81.43,20.22) arc[start angle=-61.15,end angle=60.06,radius=90.26];
\draw[line width=1.08pt] (15.61,140.74) arc[start angle=103.71,end angle=64.55,radius=267.76];
\draw[line width=1.11pt] (6.56,123.11) arc[start angle=123.81,end angle=102.88,radius=328.49];
\draw[line width=2.29pt] (106.21,146.45) arc[start angle=84.17,end angle=80.15,radius=267.22];
\fill (83.00,69.61) circle[radius=1.40];  % the dot of P
\fill (127.60,106.71) circle[radius=1.90];  % the dot of A
\fill (106.00,132.21) circle[radius=2.00];  % the dot of B
\draw[line width=0.95pt,line cap=round] (166.50,95.09)--(166.46,95.11) (164.81,95.76)--(161.99,96.85) (159.50,97.77)--(157.27,98.57) (154.41,99.56)--(151.60,100.49) (148.52,101.46)--(146.02,102.22) (142.43,103.25)--(139.73,103.98) (135.70,105.02)--(133.75,105.49) (130.28,106.28)--(128.97,106.57);
\draw[line width=0.95pt,line cap=round] (126.46,107.09)--(126.17,107.15) (124.41,107.50)--(122.43,107.88) (117.76,108.69)--(115.16,109.10) (111.05,109.69)--(108.56,110.01) (104.96,110.42)--(101.75,110.74) (97.75,111.08)--(95.24,111.25) (91.98,111.44)--(90.46,111.51) (86.34,111.65)--(85.30,111.67);
\draw[line width=0.95pt,line cap=round] (173.16,111.19)--(173.11,111.22) (155.20,120.95)--(155.20,120.95) (152.44,122.17)--(150.48,122.99) (147.13,124.31)--(144.71,125.20) (140.88,126.52)--(138.22,127.36) (136.21,127.96)--(132.71,128.92) (129.48,129.73)--(123.99,130.91) (98.58,133.50)--(96.94,133.51);
\draw[line width=0.95pt,line cap=round] (93.30,133.45)--(91.19,133.38) (88.89,133.27)--(87.38,133.17) (84.73,132.96)--(84.09,132.91);
\draw[line width=0.95pt,line cap=round] (83.94,71.25)--(84.40,71.98) (85.66,74.04)--(86.97,76.26) (88.73,79.36)--(89.69,81.15) (91.37,84.40)--(92.22,86.13) (94.26,90.51)--(94.87,91.89) (96.51,95.82)--(97.62,98.66) (99.34,103.45)--(100.02,105.50) (100.98,108.57)--(101.65,110.87);
\draw[line width=0.95pt,line cap=round] (102.34,113.38)--(102.85,115.34) (104.05,120.50)--(104.50,122.66) (105.39,127.55)--(106.56,136.19) (106.91,139.94)--(107.08,142.17) (107.25,145.20)--(107.27,145.52);
\draw[line width=0.95pt,line cap=round] (84.77,70.78)--(85.19,71.12) (87.02,72.68)--(88.40,73.90) (90.89,76.22)--(93.18,78.48) (96.23,81.70)--(97.75,83.42) (99.88,85.93)--(101.23,87.61) (103.16,90.13)--(104.53,92.02) (106.08,94.26)--(107.18,95.93) (109.63,99.88)--(110.91,102.10);
\draw[line width=0.95pt,line cap=round] (112.54,105.13)--(113.56,107.13) (115.26,110.74)--(116.54,113.70) (117.84,117.00)--(118.49,118.74) (119.53,121.79)--(120.18,123.85) (121.01,126.70)--(121.91,130.17) (122.49,132.72)--(122.52,132.86) (123.25,136.54)--(123.46,137.75) (123.77,139.65)--(124.04,141.59);
\draw[line width=0.95pt,line cap=round] (85.18,70.07)--(85.65,70.27) (89.07,71.81)--(91.22,72.87) (93.32,73.97)--(96.45,75.77) (98.19,76.83)--(100.01,78.01) (101.95,79.35)--(104.69,81.36) (107.11,83.28)--(108.98,84.87) (111.76,87.40)--(112.79,88.39) (115.52,91.19)--(116.66,92.43);
\draw[line width=0.95pt,line cap=round] (119.21,95.41)--(119.91,96.28) (121.43,98.23)--(122.10,99.14) (124.23,102.17)--(125.00,103.33) (126.39,105.55)--(126.81,106.26) (128.16,108.62)--(129.36,110.87) (131.32,114.94)--(132.05,116.60) (133.46,120.11)--(133.97,121.50) (134.94,124.38)--(135.94,127.77);
\draw[line width=0.95pt,line cap=round] (136.66,130.53)--(137.10,132.46) (137.53,134.61)--(137.88,136.57) (138.16,138.37)--(138.42,140.28);
\draw[line width=0.95pt,line cap=round] (85.36,69.37)--(87.67,69.48) (91.29,69.80)--(92.75,69.97) (96.09,70.47)--(96.94,70.62) (102.13,71.74)--(103.26,72.04) (106.28,72.91)--(107.79,73.40) (111.76,74.84)--(112.72,75.22) (116.13,76.71)--(117.19,77.21) (119.89,78.57)--(121.38,79.38);
\draw[line width=0.95pt,line cap=round] (124.89,81.45)--(125.30,81.71) (127.92,83.45)--(130.10,85.01) (132.01,86.47)--(134.63,88.64) (137.47,91.21)--(138.50,92.20) (140.99,94.76)--(142.41,96.33) (144.81,99.19)--(147.01,102.08) (148.00,103.47)--(148.68,104.46) (150.60,107.46)--(152.01,109.87);
\draw[line width=0.95pt,line cap=round] (153.29,112.24)--(154.37,114.39) (155.61,117.08)--(156.25,118.60) (158.43,124.55)--(159.06,126.61) (159.56,128.41)--(159.95,129.95) (160.41,131.92)--(160.71,133.35);
\draw[line width=0.95pt,line cap=round] (-6.41,132.46)--(-6.41,132.46) (-5.72,130.86)--(-5.61,130.61) (85.27,68.87)--(89.58,68.79) (92.49,68.84)--(93.65,68.88) (97.52,69.11)--(99.68,69.30) (102.47,69.61)--(105.08,69.97) (109.38,70.72)--(111.34,71.12) (114.07,71.75)--(117.05,72.52);
\draw[line width=0.95pt,line cap=round] (119.96,73.37)--(121.62,73.90) (126.14,75.48)--(128.12,76.25) (131.30,77.59)--(132.85,78.28) (137.40,80.51)--(139.85,81.83) (141.25,82.61)--(143.68,84.06) (146.39,85.77)--(148.46,87.16) (149.61,87.96)--(151.36,89.23) (154.21,91.42)--(155.85,92.75);
\draw[line width=0.95pt,line cap=round] (158.30,94.85)--(159.19,95.64) (161.77,98.06)--(162.15,98.43) (164.25,100.55)--(165.83,102.21) (167.31,103.86)--(168.19,104.86) (169.90,106.90)--(171.09,108.38) (173.36,111.37)--(174.22,112.55) (175.94,115.05)--(177.23,117.04) (179.26,120.37)--(180.00,121.67);
\draw[line width=0.95pt,line cap=round] (181.40,124.22)--(182.38,126.13) (193.29,167.37)--(193.36,168.84);
\node at (79.64,14.25) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.98pt}{7.74pt}{N}};
\node at (85.47,62.37) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.00pt}{7.15pt}{P}};
\node at (73.62,111.21) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.76pt}{9.54pt}{F′}};
\node at (76.53,131.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.79pt}{10.27pt}{E′}};
\node at (131.78,100.83) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{7.02pt}{A}};
\node at (98.80,126.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.10pt}{8.09pt}{B}};
\node at (127.10,128.83) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.91pt}{8.70pt}{C}};
\node at (86.31,144.05) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.70pt}{6.81pt}{D}};
\node at (162.11,119.49) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.47pt}{6.69pt}{E}};
\node at (165.63,93.01) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.63pt}{8.23pt}{F}};
\node at (139.56,145.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.06pt}{4.32pt}{a}};
\node at (105.20,151.89) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.65pt}{7.69pt}{b}};
\node at (124.07,149.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.87pt}{4.55pt}{c}};
\node at (185.51,130.11) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.58pt}{5.00pt}{α}};
\node at (163.11,140.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.92pt}{8.24pt}{β}};
\node at (81.64,183.27) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{8.11pt}{S}};
\node at (49.88,143.35) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.56pt}{4.94pt}{♈}};
\node[rotate=65.62,anchor=base] at (7.74,65.14) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.52pt}{8.03pt}{h}};
\node[rotate=62.8,anchor=base] at (9.49,61.51) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.89pt}{5.05pt}{o}};
\node[rotate=60.45,anchor=base] at (11.08,58.56) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.11pt}{5.05pt}{r}};
\node[rotate=58.6,anchor=base] at (12.42,56.29) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.40pt}{7.11pt}{i}};
\node[rotate=56.52,anchor=base] at (14.01,53.78) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.80pt}{5.11pt}{z}};
\node[rotate=53.94,anchor=base] at (16.11,50.76) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.89pt}{5.05pt}{o}};
\node[rotate=51.12,anchor=base] at (18.56,47.57) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.51pt}{5.05pt}{n}};
\node[rotate=-33.62,anchor=base] at (9.30,120.91) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.44pt}{4.47pt}{e}};
\node[rotate=-33.02,anchor=base] at (12.18,122.80) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.33pt}{4.47pt}{c}};
\node[rotate=-32.52,anchor=base] at (14.57,124.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.28pt}{7.10pt}{l}};
\node[rotate=-32.1,anchor=base] at (16.57,125.60) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.36pt}{6.29pt}{i}};
\node[rotate=-31.51,anchor=base] at (19.40,127.36) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.19pt}{4.99pt}{p}};
\node[rotate=-30.9,anchor=base] at (22.36,129.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.63pt}{5.71pt}{t}};
\node[rotate=-30.46,anchor=base] at (24.54,130.45) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.36pt}{6.29pt}{i}};
\node[rotate=-29.95,anchor=base] at (27.04,131.91) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.33pt}{4.47pt}{c}};
\node[rotate=-29.27,anchor=base] at (30.36,133.79) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.16pt}{4.47pt}{a}};
\node[rotate=-14.15,anchor=base] at (12.44,144.90) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.41pt}{3.04pt}{a}};
\node[rotate=-13.29,anchor=base] at (16.40,145.87) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.64pt}{3.04pt}{e}};
\node[rotate=-12.43,anchor=base] at (20.39,146.78) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.45pt}{3.09pt}{q}};
\node[rotate=-11.46,anchor=base] at (24.93,147.74) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.73pt}{3.04pt}{u}};
\node[rotate=-10.49,anchor=base] at (29.47,148.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.41pt}{3.04pt}{a}};
\node[rotate=-9.72,anchor=base] at (33.06,149.26) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.78pt}{3.88pt}{t}};
\node[rotate=-8.99,anchor=base] at (36.47,149.82) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.05pt}{3.04pt}{o}};
\node[rotate=-8.22,anchor=base] at (40.12,150.37) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.24pt}{3.04pt}{r}};
\node[rotate=90.0] at (75.88,67.59) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{54.93pt}{7.42pt}{meridianus}};
\end{tikzpicture}}

Sit A « locus anterior » scilicet planeta significator vel apheta, ad quem, in directione directa, « locus sequens » B (scilicet promissor vel anaereta) dirigi debet secundum successionem signorum. Ambo extra paxillos consistant; nam, si B aliquem paxillorum tenet, problema ad differentiam ascensionum rectarum aut obliquarum reducitur, ut nuper dixi. — Sit NAS circulus positionis per A ductus, P polus aequatoris; debemus invenire quot gradus complectatur arcus \textit{b c} aequatoris, quem B percurrit ut ad C perveniat.

Duas calculandi \textit{bc} rationes \Name{al–Battānī} indicat, quarum hic demonstrationem dabo.

I. – Sint EE′, FF′ arcus paralleli quos B et A motu sphaerae diurno ab horizonte ad meridianum percurrunt; per E et F circuli declinationis ducantur usque ad aequatorem productum; arcus aequatoris D\Gr{β} erit arcus semidiurnus planetae B, arcus D\Gr{α} arcus semidiurnus planetae A. Quoniam P\textit{b}, P\textit{c}, P\textit{a} circuli declinationis sunt, arcus directionis quaesitae, scilicet \textit{b c}, erit:
\LDisp{}{$bc = (\text{{♈}}a - \text{{♈}}b) - ca =$ (asc. recta $A$ $-$ asc. recta $B$) $-$ $ca$.}

Si A meridianum teneret, arcus \textit{ca} in nihilum redigeretur; nam circulus positionis fieret meridianus ipse, in quem A et C inciderent. Si contra A horizontem in F occuparet, circulus positionis fieret horizon ipse, in quo etiam C incideret; qua re arcus \textit{ca} maximam suam quantitatem attingeret, scilicet \Gr{βα} fieret, quae est differentia inter arcum semidiurnum planetae A et arcum semidiurnum B. Quoniam motus sphaerae uniformis ponitur, censet auctor quantitatem arcus \textit{ca} eo magis crescere quo magis A a meridiano distet; et hoc est quod \Name{al–Battānī} ait p. 132, l. 10–36. Itaque \textit{ex eius sententia} haec proportio oritur\PrNote{3}{315}{[Hoc theorema ad geometricam rationem non posse reduci manifestum est; nam, si verum esset, circulus positionis NAS deberet una eademque ratione dividere omnes parallelorum arcus interceptos meridiano et horizonte. Principium auctoris maxime a veritate aberrat pro stellis quae in humili loco prope horizontem culminant, sive in boreali, sive in australi plaga; ne dicam de stellis polo proximis, pro quibus regula Albatenii plane in absurdum labitur. Sed cum planetae raro 25° vel 30° declinationis excedant, error iste non ita magnus fit, praesertim in climatibus urbium ar-Raqqah, Antiochiae, Baghdād; fit etiam minor in australioribus Terrae locis prope circulum aequinoctialem. — \textsc{Schiaparelli}.] Hac adproximatione iam usos esse \Name{Ptolemaeum} et Graecos alios, e p. 317 patebit.}:
\LDisp{}{$ca : (\text{arcus semid. } A - \text{arcus semid. } B\;) = \text{dist. } A \text{ a meridiano : arcus semid. } A$,}

\noindent \Nal{316}unde
\LDisp{}{$ca = (\text{arcus semid. } A - \text{arcus semid. } B) \times \dfrac{\text{distantia } A \text{ a meridiano}}{\text{arcus semidiurnus } A}$.}

\noindent Si distantiam in horis temporalibus indicamus\PrNote{1}{316}{Ut ipse auctor p. 132-33 monet, horae temporales distantiae a medio Caelo sunt differentia inter ascens. rectam sideris et ascens. medii Caeli, divisa per tempora horaria sideris.}, quarum arcus semidiurnus sex complectitur, manifeste
\LDisp{}{$ca = (\text{arc. semid. } A - \text{arc. semid. } B) \times \dfrac{\text{horae distantiae } A}{6}$.}

\noindent A praeceptis XIX capitis deducitur:
\LDisp{}{arc. semid. $A = 90° +$ differentia inter asc. rectam $A$ et asc. obliq. $A$}
\LDisp{}{arc. semid. $B = 90° +$ differentia inter asc. rectam $B$ et asc. obliq. $B$,}

\noindent ergo (arc. semid. $A$ $-$ arc. semid. $B$) $=$ (asc. obliq. $A$ $-$ asc. obliq. $B$) $-$ (asc. recta $A$ $-$ asc. recta $B$). Si littera \Gr{α} indicemus differentiam ascensionum rectarum, littera \Gr{β} differentiam obliquarum, regula \Name{al–Battānī} est\PrNote{2}{316}{Pag. 133, l. 29 pro « cognoscuntur. Idest » legatur « cognoscuntur; idest »; et l. 31 pro « deprehende; si gradus » corrigatur « deprehendes. – Si gradus ».}:
\LDisp{(\Gr{α})}{$\text{directio} = \text{\Gr{α}} \pm (\text{\Gr{β}} - \text{\Gr{α}}) \times \dfrac{\text{horae temporales distantiae } A}{6}$\,,}
\LFig{\begin{tikzpicture}[x=0.9950pt,y=-0.9950pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (200.00,183.00);
\draw[line width=1.15pt] (118.75,94.75) circle[radius=79.95];  % the horizon
\draw[line width=1.22pt] (118.39,14.80) -- (119.21,174.70);  % the meridian NS, between its meetings with the horizon
\draw[line width=1.16pt] (118.25,14.80) arc[start angle=210.48,end angle=149.21,radius=156.88];
\draw[line width=1.21pt] (8.42,123.49) arc[start angle=114.70,end angle=75.38,radius=263.84];
\draw[line width=1.30pt] (42.76,69.23) arc[start angle=139.85,end angle=104.78,radius=259.13];
\draw[line width=2.34pt] (62.79,141.37) arc[start angle=102.24,end angle=93.67,radius=263.57];
\fill (117.90,68.31) circle[radius=1.60];  % the dot of P
\fill (96.60,108.71) circle[radius=1.80];  % the dot of A
\fill (64.50,129.01) circle[radius=1.90];  % the dot of B
\draw[line width=2.32pt,line join=round] (64.50,129.01) -- (67.87,129.15) -- (68.36,129.27) -- (68.84,129.39) -- (69.32,129.55) -- (69.81,129.70) -- (70.31,129.73) -- (70.80,129.83) -- (71.29,129.94) -- (71.78,130.03) -- (72.28,130.06) -- (72.77,130.15) -- (73.26,130.26) -- (73.75,130.38) -- (74.24,130.47) -- (74.73,130.55) -- (75.23,130.63) -- (75.72,130.76) -- (76.21,130.86) -- (76.70,130.92) -- (77.20,131.01) -- (77.69,131.08) -- (78.18,131.20) -- (78.67,131.30) -- (79.16,131.37) -- (79.64,131.53) -- (80.14,131.59) -- (80.63,131.70) -- (81.12,131.83) -- (81.61,131.89) -- (82.12,131.89) -- (82.62,131.90) -- (83.12,131.98) -- (83.61,132.05) -- (84.10,132.14) -- (84.60,132.22) -- (85.10,132.26) -- (85.58,132.42) -- (86.07,132.53) -- (86.57,132.55) -- (87.07,132.57) -- (87.57,132.61) -- (88.07,132.63) -- (88.56,132.75) -- (89.05,132.84) -- (89.55,132.87) -- (90.05,132.96) -- (90.54,133.03) -- (90.97,133.57) -- (91.46,133.65) -- (91.96,133.68) -- (92.54,133.21) -- (93.03,133.27) -- (93.53,133.36) -- (94.03,133.39) -- (94.53,133.41) -- (95.02,133.50) -- (95.52,133.57) -- (96.01,133.64) -- (96.51,133.71) -- (97.00,133.77) -- (97.50,133.84) -- (98.00,133.90) -- (98.51,133.87) -- (99.01,133.89) -- (101.70,134.18);  % the bold arc BC of the parallel E''E', from B to the circle of position at C
\draw[line width=0.95pt,line cap=round] (117.42,109.49)--(116.20,109.47) (112.80,109.38)--(110.79,109.31) (107.17,109.14)--(104.60,108.98) (101.90,108.78)--(100.21,108.64) (98.60,108.49)--(98.51,108.48) (95.89,108.22)--(95.36,108.17) (92.43,107.83)--(90.38,107.57) (87.76,107.22)--(86.06,106.97);
\draw[line width=0.95pt,line cap=round] (83.28,106.54)--(83.02,106.50) (77.76,105.58)--(74.90,105.03) (71.53,104.33)--(68.98,103.76) (65.91,103.04)--(63.71,102.50) (60.61,101.70)--(57.68,100.90) (54.92,100.10)--(52.43,99.35) (50.10,98.63)--(48.48,98.11) (45.28,97.04)--(43.95,96.58);
\draw[line width=0.95pt,line cap=round] (42.49,96.06)--(40.12,95.20);
\draw[line width=0.95pt,line cap=round] (109.04,134.65)--(106.73,134.53) (104.07,134.36)--(103.11,134.29) (55.93,126.37)--(53.06,125.59) (51.01,125.01)--(45.20,123.26) (22.50,114.96)--(22.50,114.96);
\draw[line width=0.95pt,line cap=round] (61.34,139.86)--(61.42,139.45) (61.76,137.95)--(62.36,135.49) (62.98,133.19)--(64.14,129.35) (64.68,127.74)--(64.97,126.90) (65.99,124.16)--(66.49,122.87) (67.71,119.98)--(69.13,116.86) (70.87,113.40)--(71.58,112.08) (73.46,108.76)--(74.13,107.66);
\draw[line width=0.95pt,line cap=round] (75.42,105.60)--(76.21,104.40) (78.18,101.55)--(79.05,100.34) (81.08,97.69)--(82.03,96.50) (84.29,93.82)--(84.96,93.06) (87.56,90.24)--(88.38,89.40) (91.61,86.25)--(92.54,85.39) (94.66,83.53)--(95.86,82.51) (98.30,80.54)--(99.77,79.41);
\draw[line width=0.95pt,line cap=round] (102.47,77.45)--(104.47,76.07) (107.10,74.37)--(108.71,73.39) (110.67,72.24)--(112.20,71.39) (114.59,70.13)--(115.58,69.62);
\draw[line width=0.95pt,line cap=round] (101.63,141.77)--(101.64,140.73) (101.66,138.89)--(101.71,136.91) (102.00,130.96)--(102.09,129.69) (102.30,127.03)--(102.56,124.40) (103.06,120.07)--(103.07,119.98) (103.65,115.90)--(104.06,113.39) (104.57,110.53)--(105.04,108.11) (105.72,104.89)--(106.24,102.60);
\draw[line width=0.95pt,line cap=round] (107.04,99.35)--(107.54,97.46) (108.56,93.82)--(109.06,92.15) (109.86,89.58)--(110.40,87.92) (111.43,84.90)--(112.86,80.97) (113.81,78.52)--(114.92,75.80) (115.45,74.53)--(117.03,70.93) (101.66,145.67)--(101.65,145.05) (101.63,142.85)--(101.63,142.77);
\draw[line width=0.95pt,line cap=round] (90.30,144.68)--(90.42,142.88) (90.66,139.85)--(90.81,138.31) (91.17,135.18)--(91.54,132.44) (91.88,130.26)--(92.54,126.52) (93.26,122.99)--(93.82,120.56) (96.19,111.81)--(96.84,109.74) (97.70,107.16)--(98.18,105.81) (98.92,103.78)--(99.49,102.28);
\draw[line width=0.95pt,line cap=round] (100.83,98.95)--(101.92,96.41) (102.90,94.25)--(103.02,93.97) (103.85,92.21)--(104.41,91.06) (105.77,88.37)--(107.08,85.91) (108.29,83.75)--(109.42,81.79) (110.82,79.48)--(111.79,77.93) (112.82,76.34)--(113.82,74.83) (115.04,73.04)--(115.96,71.73);
\draw[line width=0.95pt,line cap=round] (40.92,134.40)--(41.23,133.39) (42.19,130.51)--(43.18,127.83) (44.13,125.46)--(44.13,125.46) (44.92,123.63)--(46.62,120.00) (47.97,117.37)--(49.14,115.25) (50.41,113.08)--(51.38,111.50) (53.40,108.43)--(54.44,106.93) (57.56,102.82)--(59.17,100.86);
\draw[line width=0.95pt,line cap=round] (61.24,98.49)--(63.38,96.20) (67.18,92.50)--(67.27,92.41) (70.26,89.76)--(71.71,88.56) (75.17,85.89)--(76.06,85.24) (79.99,82.55)--(81.82,81.40) (85.35,79.33)--(86.09,78.92) (88.95,77.43)--(90.78,76.54) (94.30,74.95)--(95.90,74.29);
\draw[line width=0.95pt,line cap=round] (99.52,72.91)--(101.03,72.39) (103.74,71.52)--(105.07,71.13) (107.71,70.41)--(110.08,69.83) (112.07,69.40)--(115.36,68.77);
\draw[line width=0.95pt,line cap=round] (16.81,125.62)--(17.48,124.22) (18.65,121.91)--(19.70,119.93) (21.44,116.89)--(22.27,115.52) (24.86,111.53)--(25.93,110.00) (27.58,107.75)--(29.32,105.51) (30.85,103.63)--(32.63,101.57) (34.88,99.12)--(36.58,97.37) (39.91,94.17)--(40.27,93.85);
\draw[line width=0.95pt,line cap=round] (42.20,92.13)--(44.61,90.12) (46.96,88.28)--(48.78,86.93) (51.21,85.22)--(53.83,83.49) (56.45,81.88)--(59.27,80.27) (61.46,79.09)--(63.57,78.03) (66.34,76.72)--(69.97,75.16) (73.03,73.98)--(76.01,72.93) (79.52,71.83)--(81.86,71.17);
\draw[line width=0.95pt,line cap=round] (85.14,70.36)--(88.74,69.59) (91.13,69.16)--(93.76,68.75) (96.08,68.46)--(97.51,68.30) (101.72,67.95)--(104.89,67.81) (107.69,67.77)--(110.38,67.80) (112.40,67.88)--(115.37,68.06);
\node at (116.96,8.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.74pt}{N}};
\node at (124.09,66.71) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.52pt}{8.34pt}{P}};
\node at (31.84,90.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.92pt}{9.42pt}{F″}};
\node at (91.23,102.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.01pt}{7.50pt}{A}};
\node at (123.91,108.35) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.54pt}{7.87pt}{F′}};
\node at (36.62,122.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.11pt}{8.36pt}{E″}};
\node at (60.62,123.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.65pt}{8.27pt}{B}};
\node at (114.71,138.59) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{8.12pt}{E′}};
\node at (123.74,151.75) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.65pt}{6.45pt}{D}};
\node at (88.11,151.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.44pt}{4.09pt}{a}};
\node at (62.24,144.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.91pt}{8.86pt}{b}};
\node at (99.59,151.55) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.87pt}{4.20pt}{c}};
\node at (12.92,131.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.88pt}{4.30pt}{α}};
\node at (37.57,143.03) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.15pt}{9.49pt}{β}};
\node at (119.76,180.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.89pt}{7.53pt}{S}};
\node at (150.82,142.57) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.04pt}{3.64pt}{♈}};
\node[rotate=90.0] at (123.11,37.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{41.41pt}{4.53pt}{meridianus}};
\node[rotate=-30.17,anchor=base] at (112.19,123.45) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.59pt}{3.93pt}{e}};
\node[rotate=-29.36,anchor=base] at (115.31,125.24) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.48pt}{3.93pt}{c}};
\node[rotate=-28.7,anchor=base] at (117.92,126.69) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.38pt}{6.25pt}{l}};
\node[rotate=-28.14,anchor=base] at (120.09,127.86) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.47pt}{5.54pt}{i}};
\node[rotate=-27.36,anchor=base] at (123.18,129.49) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.38pt}{4.40pt}{p}};
\node[rotate=-26.55,anchor=base] at (126.41,131.13) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.75pt}{5.03pt}{t}};
\node[rotate=-25.96,anchor=base] at (128.80,132.31) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.47pt}{5.54pt}{i}};
\node[rotate=-25.28,anchor=base] at (131.53,133.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.48pt}{3.93pt}{c}};
\node[rotate=-24.39,anchor=base] at (135.15,135.29) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.35pt}{3.93pt}{a}};
\node[rotate=10.8,anchor=base] at (167.91,141.82) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.15pt}{5.08pt}{a}};
\node[rotate=11.64,anchor=base] at (171.68,141.07) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.42pt}{5.08pt}{e}};
\node[rotate=12.49,anchor=base] at (175.47,140.26) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.19pt}{5.16pt}{q}};
\node[rotate=13.45,anchor=base] at (179.76,139.28) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.45pt}{5.08pt}{u}};
\node[rotate=14.4,anchor=base] at (184.00,138.22) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.15pt}{5.08pt}{a}};
\node[rotate=15.15,anchor=base] at (187.33,137.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.62pt}{6.49pt}{t}};
\node[rotate=15.87,anchor=base] at (190.49,136.47) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.82pt}{5.08pt}{o}};
\node[rotate=16.63,anchor=base] at (193.84,135.49) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.05pt}{5.08pt}{r}};
\node[rotate=10.92,anchor=base] at (133.70,172.20) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.65pt}{8.12pt}{h}};
\node[rotate=14.97,anchor=base] at (139.12,170.95) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.86pt}{5.10pt}{o}};
\node[rotate=18.33,anchor=base] at (143.56,169.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.88pt}{5.10pt}{r}};
\node[rotate=20.99,anchor=base] at (147.00,168.39) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.00pt}{7.19pt}{i}};
\node[rotate=23.97,anchor=base] at (150.79,166.82) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.74pt}{5.16pt}{z}};
\node[rotate=27.67,anchor=base] at (155.38,164.61) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.86pt}{5.10pt}{o}};
\node[rotate=31.71,anchor=base] at (160.21,161.85) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.64pt}{5.10pt}{n}};
\end{tikzpicture}}

\noindent ubi pro (\Gr{β} $-$ \Gr{α}) ponitur (\Gr{α} $-$ \Gr{β}) si \Gr{α} $>$ \Gr{β}; secundus terminus secundi membri signum $-$ habet quando \Gr{α} $>$ \Gr{β}, signum $+$ quando \Gr{α} $<$ \Gr{β}.

Haec si A et B in hemisphaerio orientali sunt. Quando in occidentali consistunt, pro ascensionibus obliquis A et B sumantur ascensiones obliquae (A $+$ 180°) et (B $+$ 180°), scilicet descensiones A et B. Cur ita faciendum e figura hic posita satis apparet.

Si A et B in duobus diversis hemisphaeriis reperiuntur, operandum est ut \Name{al–Battānī} p. 134, l. 16–20 docet: dirige B ad meridianum superiorem aut inferiorem (prout alteruter inter B et A exsistit), quae directio est differentia inter ascensionem rectam B et ascensionem rectam medii Caeli aut paxilli Terrae; huic differentiae adde quantitatem D\textit{c}, scilicet horas temporales distantiae A ab eodem meridiano \textit{multiplicatas} \textit{in tempora horaria B}\PrNote{3}{316}{Hanc multiplicationem cod. et Plato non memorant; sed si negligitur falsum est praeceptum, nam D\textit{a}, non D\textit{c} cognoscitur. Cfr. quae infra ad secundam Albatenii regulam demonstrandam dicam. }; exibit directio quaesita.

Haec supputandi ratio cum radiationum calculo quem Arabes saepe Ptolemaicum vocant (p. 309–10) congruit, hoc tantum excepto quod ibi pro \Gr{α} et \Gr{β} sumuntur arcus eclipticae correspondentes.\Nal{317} Idem directionis calculus, paulo seriore aetate, exponitur ab \Name{Alcabitio}, diff. IV, cap. VII, f. dd3,v.–dd5,v. edit. 1485, vel 17r.–18r. edit. 1521.

II. — \textit{Aliam regulam} \Name{Albatenius} p. 134, l. 21 seqq. indicat; id est, si A et B in orientali hemisphaerio consistant:
\LDisp{(\Gr{β})}{$\text{directio} = (\text{asc. recta } B - \text{asc. medii Caeli}) - \text{horae dist. } A \times \text{tempora horaria } B.$}

Quod ita demonstrari potest: E priore figura deducitur \textit{proxime} (cfr. pag. 315, adn. 3)
\LDisp{}{$E'C : F'A = E'E : F'F$\qquad seu\qquad $Dc : Da = D\text{\Gr{β}} : D\text{\Gr{α}}$}

\noindent id est
\LDisp{}{$Dc : (\text{asc. recta } A - \text{asc. recta med. Caeli}) = \text{tempora hor. } B : \text{tempora hor. } A$,}
\LDisp{unde}{$Dc = \dfrac{\text{asc. recta } A - \text{asc. recta med. Caeli}}{\text{tempora horaria } A} \times \text{tempora horaria } B$}
\LDisp{}{$Dc = \text{horae temporales dist. } A \text{ a medio Caelo} \times \text{tempora horaria } B.$}

\noindent Sed est etiam
\LDisp{}{$Dc = bc + Db = \text{directio} + (\text{asc. recta } B - \text{asc. medii Caeli})$;}

\noindent ergo, ut \Name{al–Battānī} habet:
\LDisp{}{$\text{directio} = \text{horae dist. } A \times \text{tempora hor. } B - (\text{asc. recta } B - \text{asc. medii Caeli}).$}

Similiter demonstrantur praecepta adhibenda cum stellae sint in hemisphaerio occidentali, aut in duobus diversis hemisphaeriis.

In fine capitis\PrNote{1}{317}{Ultima verba: « \textit{hoc modo hilegia} etc. » probabiliter esse interpolata monui in praefatione.} hanc dicit esse Ptolemaei supputationem. Recte quidem, nam in \textit{Tetrabiblo} III, 10 ($=$ III, 15 vers. Francof.) \textit{secunda} Albatenii ratio exponitur, atque exemplo numerali illustratur. Cur ita operandum, \Name{Ptolemaeus} hoc explicat modo: « At si locus praecedens in his cardinibus non exstiterit, sed in spatia media inciderit, non tempora arcubus ascendentibus aut descendentibus aut culminantibus correspondentia, locum sequentem ad praecedentem deducent, sed diversa. Similis enim idemque locus est, qui similem et in iisdem gradibus situm habet, et ad horizontem et ad meridianum. Hoc vero \textit{proxime} (\Gr{ἔγγιστα}) accidit iis qui cadunt in unum eundemque semicirculum eorum qui per communes horizontis et meridiani sectiones ducuntur; [quorum semicirculorum, inter se] aequali proxime intervallo consistentium, quisque unam horam [temporalem] conficit. Perpetuo autem ad illorum semicirculorum quemcumque, et horizontem et meridianum, aequator eodem modo inclinatur, perinde ac si circa illas sectiones converteretur; eclipticae gradus contra et mutant suam ad quemcumque semicirculum habitudinem, et in inaequalibus temporibus utrobique transeunt. Eodemque modo in quamcumque partem versus a cardinibus [i. e. paxillis] significator distet, tempore non aequali eos semicirculos pertransit. Unam tamen constituemus viam, qua ..... numerus temporum aequinoctialium qui praecedentem locum ad sequentem deducat, proportione confici possit ».

Sed \Name{Ptolemaeus} (ut \Name{Alcabitius} aliique) semper eclipticae puncta considerat, quasi nunquam planetae dirigendi latitudinem haberent. Recte contra \Name{al–Battānī}, cum planeta a zodiaco deflectat, pro eclipticae gradu qui eius longitudinem numerat iubet gradum cum planeta culminantem sumere in calculo ascensionum rectarum, et gradum cum planeta ascendentem in calculo ascensionum obliquarum. — Ut Albatenius, ita \Name{Iohannes de Saxonia} in commentario in VII caput quartae differentiae \Name{Alcabitii}\PrNote{2}{317}{Fol. ll7,v.-mm2,r. editionis anni 1485, vel 57,r.-59,r. edit. 1521. }; qui de suo calculo pro planetis latitudine praeditis ait: « et non vidi [hunc] modum expositum in aliquo libro » (fol. mm1,v. $=$ 58,v.). sicut quoque de radiationibus ad modum directionis supputatis iam affirmaverat (cfr. quae exposui p. 311, adn. 2). Manifeste hoc Albatenii caput ignorabat aut eius oblitus erat.
\ComHead{Ad caput LVI}{A56}{\Nal{318}}{Ad caput LVI.}
\ComPar{A56a}{a}{\Go{la-n137}{Pag. 137, l. 12–19}.}{}
\LFig{\begin{tikzpicture}[x=0.9921pt,y=-0.9921pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (58.00,103.00);
\draw[line width=1.13pt] (7.42,18.28) -- (43.29,18.01);  % the arc CA, perpendicular to the meridian, from C to A
\draw[line width=1.58pt] (7.42,18.28) -- (6.89,96.42);  % the meridian CB of Mekkah, from C to B (printed heavier)
\draw[line width=1.69pt,line join=round,line cap=round] (43.29,18.01) -- (43.09,18.93) -- (42.87,19.84) -- (42.65,20.75) -- (42.43,21.66) -- (42.20,22.57) -- (41.97,23.48) -- (41.74,24.39) -- (41.50,25.29) -- (41.27,26.20) -- (41.14,27.02) -- (41.04,27.77) -- (40.95,28.43) -- (40.86,29.01) -- (40.80,29.51) -- (40.63,30.01) -- (40.47,30.51) -- (40.29,31.01) -- (40.14,31.51) -- (39.96,32.01) -- (39.80,32.51) -- (39.61,33.01) -- (39.44,33.51) -- (39.26,34.01) -- (39.09,34.51) -- (38.91,35.01) -- (38.76,35.51) -- (38.60,36.01) -- (38.43,36.51) -- (38.25,37.01) -- (38.06,37.51) -- (37.84,38.01) -- (37.64,38.51) -- (37.45,39.01) -- (37.27,39.51) -- (37.08,40.01) -- (36.88,40.51) -- (36.68,41.01) -- (36.48,41.51) -- (36.26,42.01) -- (36.06,42.51) -- (35.88,43.01) -- (35.68,43.51) -- (35.48,44.01) -- (35.28,44.51) -- (35.06,45.01) -- (34.84,45.51) -- (34.64,46.01) -- (34.45,46.51) -- (34.27,47.01) -- (34.06,47.51) -- (33.85,48.01) -- (33.64,48.51) -- (33.44,49.01) -- (33.22,49.51) -- (33.03,50.01) -- (32.83,50.51) -- (32.61,51.01) -- (32.40,51.51) -- (32.18,52.01) -- (31.99,52.51) -- (31.78,53.01) -- (31.58,53.51) -- (31.35,54.01) -- (31.14,54.51) -- (30.91,55.01) -- (30.69,55.51) -- (30.44,56.01) -- (30.21,56.51) -- (29.98,57.01) -- (29.74,57.51) -- (29.52,58.01) -- (29.31,58.51) -- (29.08,59.01) -- (28.86,59.51) -- (28.62,60.01) -- (28.35,60.51) -- (28.09,61.01) -- (27.84,61.51) -- (27.56,62.01) -- (27.31,62.51) -- (27.08,63.01) -- (26.86,63.51) -- (26.66,64.01) -- (26.46,64.51) -- (26.25,65.01) -- (26.04,65.51) -- (25.81,66.01) -- (25.54,66.51) -- (25.29,67.01) -- (25.00,67.51) -- (24.72,68.01) -- (24.37,68.51) -- (24.08,69.01) -- (23.82,69.51) -- (23.55,70.01) -- (23.29,70.51) -- (23.06,71.01) -- (22.80,71.51) -- (22.53,72.01) -- (22.27,72.51) -- (22.00,73.01) -- (21.76,73.51) -- (21.52,74.01) -- (21.24,74.51) -- (20.96,75.01) -- (20.67,75.51) -- (20.40,76.01) -- (20.10,76.51) -- (19.81,77.01) -- (19.54,77.51) -- (19.28,78.01) -- (18.98,78.51) -- (18.69,79.01) -- (18.39,79.51) -- (18.09,80.01) -- (17.78,80.51) -- (17.48,81.01) -- (17.18,81.51) -- (16.89,82.01) -- (16.59,82.51) -- (16.29,83.01) -- (15.99,83.51) -- (15.68,84.01) -- (15.34,84.51) -- (15.00,85.01) -- (14.67,85.51) -- (14.36,86.01) -- (14.06,86.51) -- (13.80,87.01) -- (13.50,87.51) -- (13.20,88.01) -- (12.88,88.51) -- (12.56,89.01) -- (12.21,89.51) -- (11.91,90.01) -- (11.61,90.51) -- (11.31,91.01) -- (11.01,91.51) -- (10.72,92.01) -- (10.41,92.51) -- (10.08,93.01) -- (9.74,93.51) -- (9.42,94.01) -- (9.12,94.51) -- (8.55,95.09) -- (8.60,95.51) -- (6.89,96.42);  % the great circle AB from the city A to Mekkah B, traced along its centre line
\draw[line width=1.55pt,line join=round,line cap=round] (42.02,22.45) -- (41.71,22.65) -- (41.37,22.80) -- (41.02,22.91) -- (40.66,22.98) -- (40.29,23.00) -- (39.92,22.96) -- (39.56,22.88) -- (39.21,22.76) -- (38.88,22.58) -- (38.58,22.37) -- (38.31,22.12) -- (38.07,21.84) -- (37.87,21.52) -- (37.72,21.19) -- (37.61,20.83) -- (37.54,20.47) -- (37.53,20.10) -- (37.57,19.73) -- (37.65,19.37) -- (37.78,19.02) -- (37.95,18.69) -- (38.17,18.39) -- (38.42,18.12);  % the inner arc of the mark of the angle at A
\draw[line width=1.25pt,line join=round,line cap=round] (41.67,25.04) -- (41.23,25.20) -- (40.78,25.31) -- (40.32,25.38) -- (39.85,25.41) -- (39.39,25.39) -- (38.92,25.33) -- (38.47,25.22) -- (38.03,25.07) -- (37.60,24.88) -- (37.19,24.65) -- (36.81,24.38) -- (36.46,24.08) -- (36.13,23.74) -- (35.84,23.38) -- (35.59,22.99) -- (35.37,22.57) -- (35.20,22.14) -- (35.06,21.69) -- (34.97,21.23) -- (34.93,20.77) -- (34.92,20.30) -- (34.97,19.84) -- (35.05,19.38);  % the outer arc of the mark of the angle at A
\node at (7.22,9.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{5.86pt}{C}};
\node at (44.17,10.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{5.93pt}{A}};
\node at (7.13,102.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.91pt}{5.70pt}{B}};
\end{tikzpicture}}

\textit{Azimuth qiblae} supputare.

Sit A urbs data (cuius longitudo \Gr{λ}′, latitudo \Gr{φ}′), B Mekkah (cuius longitudo \Gr{λ}, latitudo \Gr{φ}), BC arcus meridiani terrestris per Mekkah transeuntis, et AB arcus circuli maximi ambas urbes coniungens scilicet earum distantiam metiens. Arcus AC circuli maximi ducatur perpendicularis ad meridianum BC, ita ut lineam ortus et occasus repraesentet, a qua Arabes azimuth numerare incipiunt. Erit igitur angulus BAC azimuth qiblae quaesitum.

\Name{Al–Battānī} ponit:
\LDisp{(\Gr{α})}{$\text{sin azimuth} = R\,\dfrac{\text{sin }(\text{\Gr{φ}}' - \text{\Gr{φ}})}{\text{sin distantiae}}$\,,}

\noindent quod proxime tantum verum est, nam BC non potest esse praecise differentia latitudinum $\text{\Gr{φ}}' - \text{\Gr{φ}}$.

Praeterea docet:
\LDisp{(\Gr{β})}{$\text{sin distantiae} = \sqrt{\text{sin}^{2}\,(\text{\Gr{φ}}' - \text{\Gr{φ}}) + \text{sin}^{2}\,(\text{\Gr{λ}} - \text{\Gr{λ}}')}$}

\noindent quod in figura sphaerali falsum est.

Vera formula ad azimuth qiblae supputandum erat:
\LDisp{}{$\text{cos azimuth} = \text{cos } BAC = R\,\dfrac{\text{sin } AC}{\text{sin } AB} = R\,\dfrac{\text{sin }(\text{\Gr{λ}} - \text{\Gr{λ}}')\;\text{cos \Gr{φ}}'}{\text{sin distantiae}}$\;.}

Distantia autem eadem regula inveniri debebat, qua \Name{al–Battānī} in XXVI capite docet longinquitatem inter duas stellas diversae latitudinis supputare; quae regula,
\LDisp{}{$\text{crd distantiae} = \sqrt{\text{crd }(\text{\Gr{λ}} - \text{\Gr{λ}}')\,\dfrac{\text{cos \Gr{φ}}}{R} \times \text{crd }(\text{\Gr{λ}} - \text{\Gr{λ}}')\,\dfrac{\text{cos \Gr{φ}}'}{R} + \text{crd}^{2}\,(\text{\Gr{φ}}' - \text{\Gr{φ}})}$\,,}

\noindent ut pag. 202–3 ostendi, ad nostram
\LDisp{}{$\text{cos distantiae} = \text{sin \Gr{φ} sin \Gr{φ}}' + \text{cos \Gr{φ} cos \Gr{φ}}'\,\text{cos }(\text{\Gr{λ}} - \text{\Gr{λ}}')$}

\noindent facillime reducitur.

Vix credibile quis existimabit \Name{al–Battānī} falsas formulas docuisse, cum ipse veras iam in reliquis similibus problematibus adhibuisset. Sed cur id fecerit non est difficile intellectu. Cognitione azimuth qiblae nonnisi architectis opus erat, qui Muslimorum templa construere debuissent; loculus enim in pariete interiore templi ponitur, \textit{miḥrāb} vocatus, qui directionem indicat urbis Mekkah, ad quam orantes, e Qorani praecepto, faciem semper convertere debent. Quoniam error paucorum graduum tunc minimi est momenti, et quoniam architecti illi plerumque non multum erant in calculis trigonometricis versati, \Name{al–Battānī} voluit iis formulas adproximatas tantum, sed veris longe faciliores, praebere. Cum differentia longitudinum parva sit, et latitudo datae urbis haud tanta ut arcus paralleli multum differant ab arcubus circuli maximi, error fere insensibilis est; in Syria et Mesopotamia 3° vel 4° circiter attingit. — Ceterum formulam adproximatam (\Gr{β}) iam p. 87, l. 8–11 docuerat ad supputandam distantiam inter Solem et Lunam « \textit{fere} » intercedentem, sed monens « \textit{veram} » problematis solutionem eam esse quam in XXVI capite exposuisset.

In usum Muslimorum qui regiones desertas peragrare debeant, ut sciant in quam partem vertenda facies sit in orationibus canonicis, solent delineari circuli in aliquot sectores divisi; \Nal{319}in centro Mekkah ponitur, et in sectoribus nomina provinciarum maiorum scribuntur iuxta suas respectu Mekkah directiones. Tales imagines possunt apud \Name{Yāqūt}, \Name{Ibn al–Wardī} et \Name{Lelewel}, \textit{Géographie du moyen âge}, Bruxelles 1852, atlas, conspici.
\ComPar{A56b}{b}{\Go{la-n137}{Pag. 137, l. 20 sqq}.}{}

\textit{Sciotherici} imaginem, in codice et apud Platonem pessime exaratam, rursus delineavit \Name{Schiaparelli} secundum auctoris praecepta, pro latitudine 36°, et stilo 12 millimetrorum facto. Azimuth qiblae indicavit sumens coordinatas geographicas Albatenianas (cfr. t. II, p. 37–38 et 41):
\begin{LBlock}{43.4mm}{40.5mm}
\DL{\mbox{}\rlap{\hspace*{45.37mm}\smash{\rlap{Mekkah}}}\rlap{\hspace*{68.40mm}\smash{\rlap{long.}}}\rlap{\hspace*{80.12mm}\smash{\rlap{77°}}}\rlap{\hspace*{87.64mm}\smash{\rlap{53′}}}\rlap{\hspace*{112.53mm}\smash{\rlap{latit.}}}\rlap{\hspace*{123.45mm}\smash{\rlap{N}}}\rlap{\hspace*{129.42mm}\smash{\rlap{21°}}}\rlap{\hspace*{136.99mm}\smash{\rlap{40′}}}}
\DL{\mbox{}\rlap{\hspace*{45.75mm}\smash{\rlap{ar–Raqqah}}}\rlap{\hspace*{71.65mm}\smash{\rlap{»}}}\rlap{\hspace*{80.71mm}\smash{\rlap{73°}}}\rlap{\hspace*{88.33mm}\smash{\rlap{15′}}}\rlap{\hspace*{116.26mm}\smash{\rlap{»}}}\rlap{\hspace*{124.14mm}\smash{\rlap{»}}}\rlap{\hspace*{129.63mm}\smash{\rlap{36°}}}\rlap{\hspace*{139.28mm}\smash{\rlap{0′.}}}}
\end{LBlock}

\noindent Error in longitudinibus haud parvus, nam iuxta hodiernos differentia est 50′ fere. Sed longitudines a diversis et inter se discrepantibus fontibus proveniunt, sicut in t. II, in commentario in tabulas geographicas ostendam.

Constructio sciotherici Albateniani iam notissima erat \Name{Graecis}; cfr. \Name{Fr. Woepcke}, \textit{Disquisitiones archaeologico–mathematicae circa solaria veterum}, Berolini 1842.

Libros de sciothericis conficiendis scripserunt ante Albatenii aetatem complures: \Name{Muḥammad ibn ‘Omar ibn al–Farrukhān}, \Name{Muḥammad ibn Mūsà al–Khuwārizmī}, \Name{al–Farghānī}, \Name{Ḥabash}, al–Ḥusayn ibn Muḥammad \Name{al–Adamī}, \Name{Thābit ibn Qurrah}.
\ComHead{Ad caput LVII}{A57}{}{Ad caput LVII.}
\ComPar{A57a}{a}{\Go{la-n141}{Pag. 141, l. 37}.}{}
\LFig{\begin{tikzpicture}[x=0.9935pt,y=-0.9935pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (40.00,50.00);
\fill[even odd rule] (25.67,4.61) -- (25.13,4.61) -- (25.07,4.73) -- (24.65,4.85) -- (24.65,5.03) -- (24.41,5.21) -- (24.41,5.39) -- (24.29,5.45) -- (24.17,5.87) -- (23.69,6.29) -- (23.57,6.71) -- (22.25,7.97) -- (22.25,8.15) -- (21.65,8.69) -- (21.65,8.87) -- (21.29,9.17) -- (21.29,10.19) -- (21.65,10.49) -- (21.65,13.19) -- (21.59,13.25) -- (21.17,13.25) -- (20.99,13.01) -- (20.81,13.01) -- (20.75,12.89) -- (20.33,12.89) -- (20.15,12.71) -- (20.15,12.53) -- (20.03,12.47) -- (20.03,12.17) -- (20.15,12.11) -- (20.15,11.69) -- (20.27,11.63) -- (20.27,11.09) -- (20.15,11.03) -- (20.15,10.85) -- (19.91,10.61) -- (19.37,10.61) -- (19.31,10.73) -- (19.13,10.73) -- (18.77,11.09) -- (18.77,11.27) -- (18.65,11.33) -- (18.59,11.09) -- (18.47,11.03) -- (18.47,10.85) -- (18.11,10.49) -- (17.57,10.49) -- (17.45,10.61) -- (17.45,10.79) -- (17.33,10.85) -- (17.33,11.03) -- (17.21,11.09) -- (17.21,11.75) -- (17.09,11.81) -- (17.09,12.59) -- (16.97,12.65) -- (16.85,13.07) -- (16.55,13.37) -- (16.37,13.37) -- (16.07,13.73) -- (15.89,13.73) -- (15.59,14.09) -- (15.41,14.09) -- (14.75,14.81) -- (14.57,14.81) -- (14.45,14.93) -- (14.45,15.11) -- (14.09,15.41) -- (14.09,15.59) -- (13.97,15.65) -- (13.97,15.83) -- (13.85,15.89) -- (13.85,16.55) -- (14.09,16.73) -- (14.09,16.91) -- (14.45,17.27) -- (14.75,17.27) -- (14.81,17.39) -- (15.11,17.39) -- (15.17,17.27) -- (15.83,17.27) -- (16.01,17.03) -- (16.19,17.03) -- (16.25,16.91) -- (16.43,16.91) -- (16.61,16.67) -- (16.79,16.67) -- (17.09,16.31) -- (17.51,16.31) -- (17.57,16.19) -- (18.47,16.19) -- (18.65,16.37) -- (18.65,17.39) -- (18.41,17.57) -- (18.41,18.35) -- (18.53,18.41) -- (18.53,18.95) -- (18.65,19.01) -- (18.65,19.19) -- (18.77,19.31) -- (18.95,19.31) -- (19.01,19.55) -- (19.13,19.67) -- (19.37,19.73) -- (19.37,19.91) -- (19.55,19.91) -- (19.61,20.03) -- (19.79,20.03) -- (19.85,20.15) -- (20.03,20.15) -- (20.09,20.27) -- (20.63,20.27) -- (20.69,20.39) -- (20.99,20.39) -- (21.05,20.51) -- (21.23,20.51) -- (21.41,20.69) -- (21.41,20.87) -- (21.53,20.93) -- (21.53,23.75) -- (21.41,23.81) -- (21.41,26.27) -- (21.53,26.33) -- (21.53,26.99) -- (21.65,27.05) -- (21.65,30.59) -- (21.77,30.65) -- (21.77,31.55) -- (21.65,31.61) -- (21.65,32.15) -- (21.77,32.21) -- (21.77,32.87) -- (21.65,32.93) -- (21.65,33.23) -- (21.77,33.29) -- (21.77,36.95) -- (21.65,37.01) -- (21.65,37.31) -- (21.77,37.37) -- (21.77,38.51) -- (21.65,38.57) -- (21.65,42.23) -- (21.47,42.41) -- (19.97,42.41) -- (19.91,42.53) -- (19.13,42.53) -- (19.07,42.65) -- (18.17,42.65) -- (18.11,42.77) -- (16.97,42.77) -- (16.91,42.89) -- (16.73,42.89) -- (16.67,43.01) -- (15.29,43.01) -- (15.23,43.13) -- (14.93,43.13) -- (14.87,43.25) -- (14.69,43.25) -- (14.51,43.49) -- (14.33,43.49) -- (13.97,43.85) -- (13.97,44.03) -- (13.85,44.09) -- (13.85,44.27) -- (13.73,44.33) -- (13.73,45.47) -- (13.85,45.53) -- (13.85,45.71) -- (14.09,45.95) -- (14.27,45.95) -- (14.33,46.07) -- (14.75,46.07) -- (14.81,46.19) -- (15.59,46.19) -- (15.65,46.31) -- (16.19,46.31) -- (16.25,46.43) -- (17.27,46.43) -- (17.33,46.31) -- (19.19,46.31) -- (19.25,46.19) -- (20.27,46.19) -- (20.33,46.31) -- (22.31,46.31) -- (22.37,46.19) -- (23.99,46.19) -- (24.05,46.07) -- (24.59,46.07) -- (24.65,46.19) -- (24.95,46.19) -- (25.01,46.31) -- (25.31,46.31) -- (25.37,46.43) -- (25.67,46.43) -- (25.73,46.31) -- (26.39,46.31) -- (26.45,46.19) -- (26.75,46.19) -- (26.81,46.07) -- (27.71,46.07) -- (27.77,46.19) -- (28.19,46.19) -- (28.25,46.31) -- (28.91,46.31) -- (28.97,46.19) -- (31.91,46.19) -- (31.97,46.07) -- (32.39,46.07) -- (32.45,45.95) -- (32.99,45.95) -- (33.05,46.07) -- (33.35,46.07) -- (33.41,45.95) -- (33.59,45.95) -- (33.65,45.83) -- (34.19,45.83) -- (34.25,45.95) -- (34.67,45.95) -- (34.73,46.07) -- (35.27,46.07) -- (35.33,45.95) -- (35.75,45.95) -- (35.75,45.65) -- (35.87,45.59) -- (35.87,45.41) -- (36.23,45.35) -- (36.59,44.99) -- (36.59,44.81) -- (36.95,44.51) -- (36.95,44.33) -- (37.07,44.27) -- (37.07,43.73) -- (36.95,43.67) -- (36.95,43.49) -- (36.83,43.43) -- (36.83,42.29) -- (36.71,42.17) -- (36.53,42.17) -- (36.47,42.05) -- (35.57,42.05) -- (35.51,41.93) -- (34.85,41.93) -- (34.79,41.81) -- (33.77,41.81) -- (33.71,41.93) -- (32.69,41.93) -- (32.63,41.81) -- (32.09,41.81) -- (32.03,41.93) -- (31.61,41.93) -- (31.55,42.05) -- (29.81,42.05) -- (29.75,41.93) -- (29.21,41.93) -- (29.03,41.75) -- (29.03,41.33) -- (28.91,41.27) -- (28.91,40.73) -- (29.03,40.67) -- (29.03,39.65) -- (28.91,39.59) -- (28.91,38.09) -- (29.03,38.03) -- (29.03,35.45) -- (29.15,35.39) -- (29.15,32.21) -- (29.03,32.15) -- (29.03,31.37) -- (29.15,31.25) -- (29.03,31.19) -- (29.03,30.89) -- (29.15,30.83) -- (29.15,30.41) -- (29.27,30.35) -- (29.27,29.57) -- (29.15,29.51) -- (29.15,23.09) -- (29.03,23.03) -- (29.03,22.25) -- (29.15,22.19) -- (29.15,21.77) -- (29.27,21.71) -- (29.27,20.93) -- (29.15,20.87) -- (29.15,20.69) -- (29.33,20.51) -- (30.23,20.51) -- (30.41,20.27) -- (30.95,20.27) -- (31.01,20.15) -- (31.31,20.15) -- (31.37,20.03) -- (31.55,20.03) -- (31.61,19.91) -- (31.79,19.91) -- (31.85,19.79) -- (32.15,19.79) -- (32.51,19.43) -- (32.51,19.25) -- (32.87,18.95) -- (32.87,18.77) -- (33.11,18.59) -- (33.11,18.41) -- (33.35,18.23) -- (33.35,18.05) -- (33.59,17.87) -- (33.59,17.57) -- (33.71,17.51) -- (33.71,17.21) -- (33.83,17.15) -- (33.83,16.61) -- (33.95,16.55) -- (33.95,16.25) -- (34.07,16.19) -- (34.07,15.89) -- (33.95,15.83) -- (33.95,15.65) -- (33.83,15.53) -- (33.29,15.53) -- (33.23,15.65) -- (32.93,15.65) -- (32.87,15.77) -- (32.69,15.77) -- (32.63,15.89) -- (31.85,15.89) -- (31.79,16.01) -- (31.49,16.01) -- (31.43,16.13) -- (30.89,16.13) -- (30.83,16.25) -- (30.05,16.25) -- (29.99,16.13) -- (29.69,16.13) -- (29.63,16.01) -- (29.33,16.01) -- (29.03,15.71) -- (29.15,15.59) -- (29.15,14.33) -- (29.27,14.27) -- (29.27,13.49) -- (29.15,13.43) -- (29.15,11.69) -- (29.27,11.63) -- (29.27,11.33) -- (29.39,11.27) -- (29.39,10.25) -- (29.51,10.19) -- (29.51,9.77) -- (29.63,9.71) -- (29.63,9.17) -- (29.51,9.11) -- (29.51,8.81) -- (29.39,8.75) -- (29.39,8.57) -- (29.03,8.27) -- (29.03,7.97) -- (28.55,7.55) -- (28.55,7.37) -- (28.43,7.25) -- (28.25,7.25) -- (28.07,7.01) -- (27.65,6.89) -- (27.59,6.65) -- (26.63,5.75) -- (26.63,5.57) -- (26.39,5.39) -- (26.39,5.21) -- (26.15,5.03) -- (26.15,4.85) -- (25.97,4.85) -- (25.91,4.73) -- (25.73,4.73) -- cycle (27.83,10.55) -- (27.89,10.79) -- (28.01,10.85) -- (28.01,12.59) -- (27.89,12.65) -- (27.89,13.91) -- (27.77,13.97) -- (27.77,16.67) -- (27.89,16.73) -- (27.89,17.27) -- (27.77,17.33) -- (27.77,19.55) -- (27.89,19.61) -- (27.89,20.63) -- (27.77,20.69) -- (27.77,21.23) -- (27.89,21.29) -- (27.89,27.83) -- (27.77,27.89) -- (27.77,30.11) -- (27.89,30.17) -- (27.89,30.47) -- (27.77,30.53) -- (27.77,34.43) -- (27.65,34.49) -- (27.65,34.79) -- (27.53,34.85) -- (27.53,35.15) -- (27.65,35.21) -- (27.65,37.67) -- (27.53,37.79) -- (27.65,37.85) -- (27.65,38.39) -- (27.77,38.45) -- (27.77,39.23) -- (27.89,39.29) -- (27.89,41.39) -- (27.77,41.45) -- (27.77,41.63) -- (27.59,41.81) -- (27.41,41.81) -- (27.41,41.99) -- (27.29,42.05) -- (27.29,42.47) -- (27.53,42.65) -- (27.53,42.83) -- (27.77,43.07) -- (27.95,43.07) -- (28.01,43.19) -- (28.19,43.19) -- (28.25,43.31) -- (28.55,43.31) -- (28.61,43.19) -- (28.91,43.19) -- (28.97,43.31) -- (29.99,43.31) -- (30.05,43.19) -- (30.59,43.19) -- (30.65,43.31) -- (30.95,43.31) -- (31.01,43.19) -- (32.03,43.19) -- (32.09,43.31) -- (32.75,43.31) -- (32.81,43.43) -- (33.59,43.43) -- (33.65,43.31) -- (35.03,43.31) -- (35.45,43.73) -- (35.33,43.85) -- (35.33,44.15) -- (35.03,44.45) -- (34.85,44.45) -- (34.79,44.57) -- (34.13,44.57) -- (34.07,44.69) -- (33.05,44.69) -- (32.99,44.81) -- (32.81,44.81) -- (32.75,44.93) -- (31.61,44.93) -- (31.55,45.05) -- (30.53,45.05) -- (30.47,44.93) -- (30.35,45.05) -- (29.21,45.05) -- (29.15,45.17) -- (28.97,45.17) -- (28.91,45.29) -- (28.13,45.29) -- (28.07,45.17) -- (27.05,45.17) -- (26.99,45.29) -- (25.97,45.29) -- (25.91,45.17) -- (22.49,45.17) -- (22.43,45.29) -- (22.13,45.29) -- (22.07,45.17) -- (17.45,45.17) -- (17.39,45.29) -- (16.61,45.29) -- (16.55,45.17) -- (16.01,45.17) -- (15.59,44.75) -- (15.59,44.09) -- (15.65,44.03) -- (16.19,44.03) -- (16.25,44.15) -- (16.91,44.15) -- (16.97,44.03) -- (18.95,44.03) -- (19.01,43.91) -- (20.63,43.91) -- (20.69,43.79) -- (20.99,43.79) -- (21.05,43.67) -- (21.35,43.67) -- (21.41,43.55) -- (21.83,43.55) -- (21.89,43.43) -- (22.19,43.43) -- (22.25,43.31) -- (22.43,43.31) -- (22.49,43.19) -- (22.91,43.07) -- (22.91,42.89) -- (23.03,42.83) -- (23.03,42.05) -- (22.91,41.99) -- (22.91,38.57) -- (23.03,38.51) -- (23.03,38.21) -- (22.91,38.15) -- (22.91,36.65) -- (23.03,36.59) -- (23.03,34.37) -- (22.91,34.31) -- (22.91,32.33) -- (23.03,32.27) -- (23.03,31.97) -- (22.91,31.91) -- (22.91,28.97) -- (23.03,28.91) -- (23.03,28.37) -- (22.91,28.31) -- (22.91,26.09) -- (22.79,26.03) -- (22.79,25.13) -- (22.91,25.07) -- (22.91,24.05) -- (22.79,23.99) -- (22.79,22.25) -- (22.91,22.19) -- (22.91,21.89) -- (22.79,21.83) -- (22.79,20.69) -- (23.09,20.39) -- (25.07,20.39) -- (25.13,20.51) -- (25.91,20.51) -- (25.97,20.39) -- (26.39,20.27) -- (26.57,20.03) -- (26.75,20.03) -- (26.87,19.91) -- (26.87,19.61) -- (26.99,19.55) -- (26.99,19.13) -- (27.11,19.07) -- (27.11,18.29) -- (26.99,18.23) -- (26.99,17.93) -- (26.87,17.87) -- (26.87,16.61) -- (26.75,16.55) -- (26.75,16.37) -- (26.57,16.37) -- (26.39,16.13) -- (26.21,16.13) -- (26.15,16.01) -- (23.81,16.01) -- (23.75,15.89) -- (23.57,15.89) -- (23.51,15.77) -- (23.33,15.77) -- (23.27,15.65) -- (23.03,15.59) -- (23.03,15.41) -- (22.91,15.35) -- (22.91,12.41) -- (23.03,12.35) -- (23.03,11.81) -- (22.91,11.75) -- (22.91,10.97) -- (23.03,10.91) -- (23.03,10.73) -- (23.21,10.55) -- (24.59,10.55) -- (24.65,10.67) -- (24.95,10.67) -- (25.01,10.55) -- (26.15,10.55) -- (26.21,10.43) -- (27.47,10.43) -- (27.53,10.55) -- cycle (23.63,8.57) -- (23.75,8.51) -- (23.75,8.33) -- (24.35,7.79) -- (24.35,7.61) -- (24.59,7.43) -- (24.65,7.19) -- (25.07,7.07) -- (25.25,6.83) -- (25.79,6.83) -- (25.85,6.95) -- (26.03,6.95) -- (27.17,8.09) -- (27.17,8.27) -- (27.29,8.33) -- (27.29,8.51) -- (27.41,8.57) -- (27.53,8.99) -- (27.17,9.05) -- (27.11,9.17) -- (25.61,9.17) -- (25.55,9.29) -- (24.29,9.29) -- (24.23,9.17) -- (24.05,9.17) -- (23.99,9.05) -- (23.81,9.05) -- (23.63,8.87) -- cycle;  % the equulus, traced outline
\end{tikzpicture}}

\textit{Polus} (Arabice \textit{al–quṭb}, unde apud nostrates \textit{alchiloth}) vel \textit{axis} (Arabice \textit{al–miḥwar}, unde apud nostrates \textit{almehuar}) vel \textit{clavis} est clavus. magno capite praeditus, qui medium alhidadae, tabularum, retis et matris astrolabii transfigit. Prope cuspidem, quae e dorso astrolabii exit, foramen habet, cui parvus clavus cupreus vel aeneus inseritur ut partes instrumenti, polo transfixas, restringat et firmet; ob eius formam \textit{equulus} (\textit{al–faras} « equus », unde apud nostrates \textit{alphorat} vel \textit{alferath}) appellatur.

Sunt qui polum ab axe distinguant, \textit{polum} vocantes foramen in medio alhidadae, tabularum, retis et matris factum, \textit{axim} contra clavum has instrumenti partes transfigientem\PrNote{1}{319}{\textit{Libros del saber de astronomia}, t. II, p. 264 (\textit{Libro dell astrolábio llano}, lib. II, cap. V): « Al forado que está en medio dell alhidada. et de la madre. et de las otras tablas. et de la red. llaman \textit{polo}. et nombran \textit{almehuar} al clauo que entra en estos forados sobredichos et traspásalas. Et dizen \textit{cauallet} al pedaço que entra en almehuar para affirmar las partes dell astrolábio que dichas son ».}; sed \Name{al–Battānī} talem distinctionem non facere patet ex hoc ipso loco et e pag. 144, l. 1.
\ComPar{A57b}{b}{\Go{la-n139}{Pag. 139-141}.}{}

Descriptio \textit{sphaerae armillaris}, quinque praeditae armillis\PrNote{2}{319}{Instrumenti imaginem hic appositam \Name{Schiaparelli} e descriptione Albateniana restituit. }.

Hoc instrumentum, ingeniosissime et elegantissime constructum, in unum colligit usus \Nal{320}omnes duorum Graecorum instrumentorum, \textit{astrolabii sphaerici}\PrNote{1}{320}{\Gr{Ὄργανον ἀστρολάβον} \Name{Ptolemaei} V, 1, \Name{Procli} etc. Cfr. \Name{Tannery}, \textit{Recherches sur l’histoire de l’astron. ancienne}, p. 70-73.} videlicet et \textit{sphaerae solidae}\PrNote{2}{320}{\Gr{Στερεὰ σφαῖρα} \Name{Ptol.} VIII, 3 (ed. Halma t. II, p. 92-97); sphaeram caelestem repraesentat, et tres habet armillas (coluri solstitiorum, meridiani, horizontis).}. Illud fortasse \Name{al–Battānī} primus invenit et confecit, quem artificum industria deficere non poterat; ea enim aetate omnium optima instrumenta praesertim in urbe Ḥarrān, qua al–Battānī oriundus, construebantur. Praecipuorum opificum nomina auctor libri \textit{al–Fihrist}\PrNote{3}{320}{\textit{Kitâb al-Fihrist}, p. 285; Germanice translatum ab \Name{H. Suter}, \textit{Das Mathematiker-Verzeichniss im Fihrist}, in \textit{Abhandlungen zur Geschichte} \textit{der Mathematik}, t. VI, Leipzig 1892, p. 41-42 ($=$ Supplement zum Bd. 37. der Zeitschrift für Mathematik und Physik).} nobis tradidit, quibus \Name{pater} etiam Albatenii fortasse adnumeratur\PrNote{4}{320}{Cfr. quae in praefatione dixi. }.
\LFig{\begin{tikzpicture}[x=0.9935pt,y=-0.9935pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (358.20,462.00);
\node[anchor=north west,inner sep=0pt] at (0,0) {\Armilla};
\node at (186.15,45.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.10pt}{8.46pt}{S}};
\node at (83.32,97.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.39pt}{8.46pt}{E}};
\node at (99.80,125.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.59pt}{8.57pt}{G}};
\node at (197.50,168.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.70pt}{8.34pt}{C}};
\node at (271.92,168.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.60pt}{8.20pt}{B}};
\node at (57.04,206.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.12pt}{8.56pt}{B}};
\node at (65.89,267.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.52pt}{8.33pt}{H}};
\node at (287.69,268.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.85pt}{7.50pt}{H}};
\node at (107.72,308.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.43pt}{7.98pt}{L}};
\node at (76.58,339.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.60pt}{8.08pt}{B}};
\node at (267.84,340.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.84pt}{8.56pt}{B}};
\node at (121.68,359.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.11pt}{7.99pt}{D}};
\node at (190.06,359.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.06pt}{9.04pt}{C}};
\node at (197.34,409.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{8.23pt}{D}};
\node at (169.20,456.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.46pt}{7.75pt}{S}};
\node at (188.78,80.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.40pt}{7.87pt}{D}};
\node at (148.27,173.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.61pt}{7.74pt}{F}};
\node at (267.69,201.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{8.20pt}{A}};
\node at (71.99,231.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{8.56pt}{A}};
\node at (152.84,281.57) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.75pt}{7.68pt}{H}};
\node at (152.42,357.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.73pt}{7.84pt}{A}};
\end{tikzpicture}}

\Nal{321}Quoniam instrumenti descriptio aliquantum in textu Albateniano est obscura, operis pretium duco eam multo brevius et clarius exponere; verba mea optime illustrat imago quam \Name{Schiaparelli} humanissime delineavit. — Sed antea rogo ut in textu t. III, p. 210, l. 2, quaedam restituantur in impressione oblita: post \AR{الى هذا الموضع} loco vocabuli \AR{فوصفنا} ponatur \AR{واتينا على كلّ ما يحتاج ان يُقَدَّمَ ذكرُهُ بقدر الطاقة فنرى ان نختِم في هذا الموضع بوصفنا}. Qua re versio t. I, p. 139, l. 10 ita corrigenda: « Quoniam in hoc libro ad hunc pervenimus locum et pro [nostris] viribus omnia quorum commemorationem praemittere necesse erat attulimus, visum est nobis hoc loco concludere [librum] describendo instrumentum » etc.

\textit{Globus caelestis} in binis aequatoris polis ope duorum axium suspensus exstat minimae armillarum omnium, quae \textit{meridianum mobilem} AAA effingit; hic autem meridianus in plano suo volvitur intra \textit{meridianum immotum} BBB (cuius limbus numeros graduum fert), ut ad quamcumque terrestrem latitudinem instrumentum aptari possit. Ambo meridiani eiusdem sunt spissitudinis, et sibi invicem bene applicati, qua re unam armillam tantum efficere videntur. Meridianus immotus immutabiliter connexus cum duabus armillis HHH et CC, quae \textit{horizontem} et \textit{primum verticalem} repraesentant; diametri exteriores harum trium armillarum aequales, unde unicum systema orbiculare exoritur, cui, iuxta lineas zenith et nadir indicantes, duae spinae vel clavi infixi sunt, duos polos efficientes. Provenit hoc modo axis circa quem totum systema volvitur intra \textit{maximam armillarum} DDD; haec autem circa eundem axim SS libere volvitur, verticalem quemcumque effingit, et in limbo numerationem graduum praebet. Eius officium est \textit{indicem radiorum solarium} E gerere, qui, ope duarum pinnularum, potest in directione radiorum collocari sicut figura ostendit.

[Indici praeterea coniunctus est acus F, qui potest versus machinae centrum pelli usque quo globum tangat et in eo directionem Solis indicet, aut retrahi ne rotationem armillarum interiorum respectu maximae exterioris impediat. Radiorum index demum geritur cursore G, seu adpendice mobili, quae movetur in lata fissura circulari L maximae armillae; ita ad libitum supra horizontem elevari potest, iuxta varias Solis altitudines.

Totum instrumentum, ope duorum clavorum seu axium, inferioris et superioris, aptatur fulcimento cuicumque ligneo aut ferreo, sicut al–Battānī indicat. Tamen, si nimium non habet pondus, suspendi potest annulo coniuncto axi superiori, et manu gestari; tunc ob ipsum instrumenti pondus, axis manet verticalis. Sed ego necessarium in hoc casu existimo indicem radiorum aequilibrare alio segmento eiusdem ponderis, quod moveatur in fissura maximae armillae facta in azimuth opposito indici ipsi. Hunc duplicem modum sphaerae armillaris sustentandae, aut fulcimento fixo aut manu, al–Battānī indicat, sed aliquantum confuse.

Omnes sphaerae circuli in hoc instrumento habentur, qua re problemata omnia usum sphaerae armillaris requirentia resolvi possunt, ut exemplis aliquot al–Battānī p. 142 demonstrat. — \textsc{Schiaparelli}.]
\ComPar{A57c}{c}{\Go{la-n143}{Pag. 143–144}.}{}

\textit{Triquetrum} sive \textit{regulae parallacticae}.

Instrumenti nomen apud \Name{al–Battānī} est \textit{al–‘iḍādah aṭ–ṭawīlah} « alhidada longa » aut \textit{al–‘iḍādatāni aṭ–ṭawīlatāni} « duae alhidadae longae »; apud alios Arabes \textit{dhāt ash–} \textit{–shu‘batayn} « [instrumentum] duobus praeditum ramis », cum quibus possunt duae hastae seu regulae mobiles comparari. \Name{Barhebraeus}, \textit{Astronomia} p. 205 text., nomen Arabicum Syriace vertit \RtoL{\Wd{SY}{ܐܘܪܓܢܘܢ} \Wd{SY}{ܬܪܰܝܳܢܳܝ} \Wd{SY}{ܦܶܫܚܳܐ}} \textit{ōrganōn trayānāy peshḥā} « instrumentum binis ramorum bifurcis praeditum » (minus recte \textit{instrument à deux fentes} in versione Gallica \Name{Nau}, pag. 180).

\Nal{322}In hoc a regulis parallacticis Ptolemaei differt, quod apud \Name{Albatenium} gradus inscribuntur regulae HM, apud \Name{Ptolemaeum} regulae FH ad cuius divisionem postea debet HM referri. Iuxta R. \Name{Wolf}, \textit{Handbuch der Astronomie}, t. II, p. 26, § 333, \Name{Regiomontanus} primus divisionem graduum in regula HM signavit\PrNote{1}{322}{Ut puto in opere quod inscribitur Joh. de \Name{Monteregio} \textit{et} G. \Name{Purbachii} \textit{Epitome, continens} \textit{propositiones et annotationes, quibus totum Almagestum ..... dilucida et brevi doctrina declaratur} \textit{et exponitur}, Basileae 1543, lib. V, cap. III, p. 95 (« regulas Ptolemaei fabricare »)}; summopere verisimile est Regiomontanum id ex Albatenii libro didicisse.
\ComHead{Ad adpendicem A}{AA}{}{Ad adpendicem A.}
\ComPar{AAa}{a}{\Go{la-n145}{Pag. 145}.}{}

\textit{In adpendices A–H animadversiones generales.}

Hae adpendices, quibus nullus inscribitur numerus in textu Arabico, omnino desunt apud Platonem, tam in editionibus impressis quam in codicibus manu scriptis. Eas tamen (D et probabiliter F exceptis) genuinas esse non est cur dubitemus. Nam:

1\textsuperscript{o}. Ut locis suis in versione indicavi, semper ad genuinas tabulas Albatenianas referuntur.

2\textsuperscript{o}. Elementa astronomica et sermo Arabicus non differunt ab iis, quae in reliquis libri partibus narrantur.

3\textsuperscript{o}. Adpendices A, B, C necessarium sunt complementum XXXII capitis, cuius in fine auctor eas pollicitus erat\PrNote{2}{322}{Pag. 71, l. 4-5, ita versio emendetur: « ...mensium posuimus; quo modo per eas operandum sit explicavimus prope tabulas illas, ut, si Deus vult, ... » Similiter Plato: « tabulas etenim quibus mensium initia sciantur, quarum opus in ipsis explanatur, ut scientia qua opus huius » [ita editt., sed recte cod. Vatic.: habemus] « semper levis existat, posuimus ».}; iis omissis, non potest usus tabularum t. II, p. 7–8 intelligi.

4\textsuperscript{o}. Adpendix E, necessaria ad intelligendas tabulas t. II, p. 187–88, iam erat in fine LIII capitis (p. 129) his verbis indicata: « ..... tabulas confecimus, quarum usum \textit{in ultimo} \textit{capitum post finem libri} explicavimus, ut facile etc. ». Verba Italicis litteris impressa Plato omittit, qua re sensus non intelligitur.

5\textsuperscript{o}. Similiter adpendix H in cap. XLII (pag. 94, l. 10-11) erat his verbis praenuntiata: « ..... post additas motui Lunae aut ab eo detractas secundas, quas sub differentia inter Solem et Lunam eo modo inveneris quem in illo capite \textit{prope illas tabulas} docuimus ». Quae Plato etiam vertit: « viam quam in ipso capitulo in ipsis tabulis docuimus ».

Ex hoc ultimo loco et e fine XXXII capitis nuper memorata elucet harum adpendicum quasdam \Name{al–Battānī} prope ipsas tabulas, quarum usum illustrare debebant, collocavisse\PrNote{3}{322}{Cfr. etiam titulum adp. C, p. 146: « Caput de inveniendis per \textit{has} tabulas aeris Arabum etc. ». }; librarios postea eas omnes in calcem capitum reduxisse. Si ita res se habet, facile intelligitur cur nullum numerum gerant, et cur Plato, qui tabulas omiserat, eas neglexerit quoque.
\ComPar{AAb}{b}{\Go{la-n145}{Pag. 145, l. 8 et seqq}.}{}

I. — Cum « signa » in sola tabula annorum collectorum quaerantur, iubet \Name{al–Battānī} signo ibi reperto semper unitatem addere; non ita vero cum e sola tabula annorum singulorum aut ex ambabus simul deducantur.

In intervallo unius anni non bisextilis signa 4 unitatibus crescunt; in intervallo 30 annorum\Nal{323} 5 unitatibus. Quoniam, iuxta astronomos Arabicos, epocha hegirae fuit feria quinta (dies Iovis), signum primi hegirae anni est 5; ergo ficto anno 0 signum 1 respondisse ponitur.

Post 210 annos Arabicos perfectos signa annorum semper ad pristinum ordinem redeunt; cognitis igitur 210 (seu 7 $\times$ 30) prioribus, reliqua omnia cognoscuntur. Qua re Albatenius potuit duas tantum conficere tabulas, quarum in altera priores triginta anni ab hegira describuntur, in altera septem priores multipli triginta.

Annus 30 excedens repraesentatur summa duarum quantitatum, quarum altera 30 aut $x \times 30$, altera 0 aut numerus minor 30 sit. Terminus 30 aut $x \times 30$ est intervallum annorum supputatum a ficto anno 0, cui signum 0 respondeat; terminus contra minor 30 numeratur ab hegira, seu a ficto anno 0 cuius signum 1. Ergo signum trigesimi anni hegirae est unitate maius signo ultimi anni cycli tricennalis, seorsum sumpti.

Haec causa fuit cur \Name{al–Battānī} in tabula annorum collectorum \textit{signa minueret unitate}; anni collecti ita considerantur intervalla quaecumque annorum addenda annis singillatim descriptis. At si anni collecti intervallum temporis ab hegira elapsum indicent, manifesto eorum signa erunt unitate augenda, sicut al–Battānī docet.

In hoc faciendo \Name{Albatenium} aliam quam auctorum \textit{Tabulae Probatae} rationem secutum esse testatur \Name{al–Khāzinī}, cod. Vatic., f. 110,v.

II. — Hoc loco et in tabula t. II, p. 7 codex Escurialensis annis bisextilibus adnumerat qui in cyclo tricennali ..... VIII, ..... XIX, ..... XXVII locum obtinent. Utrobique ..... VII, .... XVIII, ..... XXVI, restitui, sicut astronomi Arabici fere omnes habent et sicut Muslimi iuxta civilem usum semper receperunt; nam codicis numeri manifeste ab ineptissimo glossatore proveniunt, qui tam stulte operatus est ut non animadverteret suas correctiones repugnare et contra ipsa annorum signa in tabula t. II, p. 7, et contra tabulas omnes t. II, p. 9–18, 20 et 25!

Glossator suum intercalationis ordinem fortasse a ratione astronomi Ḥabash mutuavit, qui 8, 11, .... 19, ..... 27 pro 7, 10, ..... 18, ..... 26 ponebat. Praeter codicem Berolinensem \Name{Ḥabash}, ubi omnes motus caelestes in annis Arabicis iuxta talem intercalandi rationem supputantur, cfr. quae de Ḥabash narrat \Name{al–Bīrūnī}, \textit{Chron.}, p. 197–98 text., 178–80 vers. (et adnot. \Name{Sachau}, p. 416).
\ComHead{Ad adpendicem B}{AB}{}{Ad adpendicem B.}
\ComPar{ABa}{a}{\Go{la-n145}{Pag. 145–146}.}{}

Aeram Dhū ’l–qarnayn, vel Seleucidarum, iuxta \Name{al–Battānī} a 1 Septembris (aylūl), non a 1 Octobris 312 ante Chr. n. incipere, iam in adn. \textbf{\textit{a}} ad cap. XXXII (p. 242) et passim monui.

Tabula t. II, p. 8 priores tantum 28 annos complectitur, nam, post 28 annos elapsos, signa ad pristinum ordinem redeunt. Sed cur Albatenius signa annorum mensiumque minuerit unitate, non intelligo; nam postea signo e tabula sumpto unitatem addere rursus debet. Multo commodius erat signa absque deminutione in tabula ponere.

Falsa ceterum est \Name{Albatenii} regula, scilicet annis datis semper annum addere. Id verum esset si anni Romani semper essent communes; cum enim in intervallo anni communis signa unitate crescant, in tabula annum $x + 1$ quaerere idem est ac signum anni $x$ repertum unitate augere. Sed in anno bisextili signa duabus unitatibus crescunt; qua re praeceptum Albatenianum falsum fit quotiescumque annus datus $x$ est bisextilis, nam signum anni $x + 1$ tunc est signum anni $x$ auctum \textit{duabus} unitatibus. Vera regula erat in tabulam cum anno $x$ dato semper intrare, et \textit{signo} correspondenti unitatem addere.
\ComHead{Ad adpendicem D}{AD}{\Nal{324}}{Ad adpendicem D.}
\ComPar{ADa}{a}{\Go{la-n147}{Pag. 147}.}{}

[Totum hoc caput, crassae ignorantiae monumentum, nemo unquam credet \Name{Albatenii} opus, praesertim cum contra vera praecepta XLVI capitis (p. 114) repugnet. Interpolator stulte significationem et usum tabularum stationum planetarum interpretatus est, quae sunt in \textit{Almagesto} XII, 7 (ed. Halma t. II, p. 354–55) et, cum paulula mutatione in numeris Martis, apud \Name{al–Battānī}, t. II, p. 138–39. Tabularum fundamentum hoc est: cum epicycli centrum moveatur in circumferentia circuli excentrici respectu Terrae, ratio semidiametri epicycli ad eius distantiam geocentricam variat in variis excentrici locis; maxima est in perigeo, minima in apogeo. Ergo loca et epochae stationum non possunt uno eodemque fundamento numerali supputari in diversis excentrici locis, sed pro singulis quantitatibus longitudinis in excentrico peculiaria elementa sumi debent; stationes respondent diversis inter se epicycli punctis atque diversis valoribus anomaliae. Hos valores Ptolemaeus in tabulis praebet ad omnes situs centri epicycli in excentrico.

Interpolator, qui haec omnia fortasse ignorabat, absurde tabulas interpretatus est. Dicit \Name{Ptolemaeus} Saturnum, cum epicycli centrum teneat apogeum excentrici, primam stationem facere in 112° 45′ anomaliae, secundam in 247° 15′; cum vero epicycli centrum in perigeo consistat, primam in 115° 29′, secundam in 244° 31′. Hos numeros per motum anomaliae diurnum dividendo, numeri dierum cognoscuntur qui ab epocha apogei in epicyclo ad epocham primae et secundae stationis praetereunt. — \Name{Interpolator} noster contra dicit Saturnum ab apogeo epicycli usque ad anomaliam 112° 45′ directum esse, qualiscumque fuerit planetae situs in zodiaco; postea ab anomalia 112° 45′ ad 115° 29′ morari; inde usque ad anomaliam 244° 31′ regredi; denuo usque ad anomaliam 247° 15′ morari; demum progredi directo motu usque ad 360°, scilicet usque quo ad apogeum epicycli redeat. Nec animadvertit quot absurda ex hac interpretatione oriantur, praesertim in Marte, cui ille audet stationem 25 $\qfrac{1}{3}$ dierum tribuere! — \textsc{Schiaparelli}.]

Caput non genuinum etiam apparet ex usu vocis \textit{al–Kātib} ad Mercurium designandum; cfr. quae dixi p. 291, in adn. \textbf{\textit{d}} ad L caput.

Numeros non poteram nisi \textit{ad insipientis interpolatoris mentem} emendare. Itaque gradus anomaliae a tabula stationum t. II, p. 138–39 deduxi; eosque per medium motum diurnum anomaliae cuiusque planetae dividens, numeros dierum inveni.
\ComHead{Ad adpendicem E}{AE}{}{Ad adpendicem E.}
\ComPar{AEa}{a}{\Go{la-n148}{Pag. 148}.}{}

Usum tabularum t. II, p. 187–88 explicat, sicut in LIII capite, pag. 129, l. 9–11, facere promiserat.
\ComHead{Ad adpendicem F}{AF}{\Nal{325}}{Ad adpendicem F.}
\ComPar{AFa}{a}{\Go{la-n149}{Pag. 149}.}{}

Adpendix spuria videtur; brevius exponit quae iam auctor in LV capite docuerat, considerationibus omissis quae ad planetas latitudine praeditos spectabant (p. 133 et 317). Omnia satis explicavi in adnotationibus ad caput illud, pag. 313-17.

In titulo adpendicis melius erat vertere: « et scias hanc directionem id esse quod Ptolemaeus in \textit{directione} hilegii explicat ». In textu, t. III, p. 224, l. 11, \AR{تسيُّر} (i. e. ambulatio, peragratio) recepi, quod voce « profectione » verti; at non recte. Nunquam enim, quantum scio, ita Arabes \textit{profectionem} vocaverunt; eam, quando a directione (\AR{تسيير}) distinguunt, voce \textit{intihā’} (\AR{انتهاء}) designant. Fefellerat me codicis eo loco mendosa scriptio \AR{تسير} pro \AR{تسيير} (i. e. directio), et verba libri \textit{Mafātīḥ al–‘ulūm} p. 230 (s. v. \AR{هيلاج}): \AR{وذلك انها تسيُّر الى السعود والنحوس}, in quibus procul dubio \AR{تسيُّر} est editoris error pro \AR{تُسَيَّر} « diriguntur ». — In sequentibus, l. 14 textus (bis), loco \AR{تَسِير} melius erat \AR{تُسَيِّر} legere; qua re in versione (l. 15 et 16) pro « directionem incipere » et « directionem pervenire » nonnisi « dirigere » restituendum puto. Sensus tamen non mutatur.

Vox \textit{ǵuwīrāst}, qua nunc \Name{Ptolemaeus} dicitur in \textit{Tetrabiblo} uti cum de profectione significatoris loquatur, Persicam originem certe ostendit\PrNote{1}{325}{\textit{Rāst} $=$ rectus, directus, directe; prior autem vocabuli pars manifeste a verbo \textit{ǵustan} (thema praesentis: \textit{ǵūy}) « quaerere, exquirere » provenit. — Codicis corruptela \AR{الجواراسب} ex eo orta quod archetypus \AR{الجوى راست} praebebat; amanuensis, vo cabulum ignorans, primam nominis partem censuit vocem Arabicam in \textit{alif maqṣūrah} desinentem, qua re, maghrebina scribendi ratione, \AR{ا} loco \AR{ى} posuit.}; sed eam nec in textu Graeco, nec in duabus Latinis versionibus redactionis Arabicae \textit{Tetrabibli}\PrNote{2}{325}{Impressae ambae sunt cum commentario \Name{‘Alī ibn Riḍwān} (Haly Heben Rodan), Venetiis 1493 et 1519. Prior, typis pluries excusa, a Platone Tiburtino ex Arabico est facta, et ab editoribus Venetis alteri addita; posterior, ut Commentarius ‘Alī, ex Hispanica lingua ab Aegidio de Tebaldis, iussu Alphonsi X confecta.} invenio. In uno tantum Arabicorum librorum adhuc impressorum vocabulum mihi occurrit, nempe in \textit{Mafātīḥ al–‘ulūm}, qui est parvum lexicum multas voces technicas scientiarum omnium explicans, in Persia boreali intra annos 363-381 hegirae (973–991 Chr.) confectum: « Ascensiones sphaerae rectae sunt quantitates aequatoris caelestis quae cum arcubus eclipticae in linea aequinoctiali ascendunt; Persice [vocantur] \textit{ǵuwī rāst}\PrNote{3}{325}{\textit{Liber Mafâtih al–‘olûm auctore} \Name{Abù ‘Abdallàh Mohammed ibn Ahmed al-Khowàrezmì}, \textit{edidit G. van Vloten}, Lugduni Batavorum 1895, p. 219.} ».

In lexicis Persicis vocabulum deest. — In indice capitum libri astronomici \textit{az–zīǵ al–ǵāmi‘} inscripti\PrNote{4}{325}{Index est apud \Name{Ahlwardt}, \textit{Verzeichniss} \textit{der arabischen Handschriften der k. Bibliothek zu} \textit{Berlin}, Berlin 1887-99, t. V, nr. 5751, p. 206,\textit{a}. — De auctore \Name{Suter}, p. 83-84, nr. 192. } et in altera medietate IV saec. heg. (X Chr.) a \Name{Kūshiyār ibn Labbān} in Persia boreali confecti, non solum tabulas ascensionum « in linea aequatoris » (\textit{bi khaṭṭ al–istiwā’}), i. e. rectarum, inveneram sed etiam « ascensionum signorum per \textit{ǵuwīrāst} » \AR{مطالع البروج بالجويراست}. Rogatu meo clar. Ed. \Name{Sachau}, magna qua est humanitate, in usum meum tabulas e codice Berolinensi transcripsit, quas illico vidi praebere ascensiones \textit{rectas} omnium zodiaci graduum \textit{ab initio Capricorni} supputatas (cfr. p. 163–64). — Itaque falsum videtur \Nal{326}quod in titulo huius adpendicis narratur, scilicet nomen \textit{ǵuwīrāst} tam ascensionibus rectis quam obliquis dari in problemate astrologico directionum et profectionum.

In l. 21 et 26–27 pro « eamque de residuorum differentia deme; quod remanet ..... » restituendum est: « \textit{illudque nomen sume e residuorum differentia; quod fuerit} ..... ».

Voces « appella » (\textit{sammi}) et « nomen » (\textit{ism}) hic sensum technicum habent qui nec in lexicis nec in reliquis huius libri partibus unquam occurrit, sed apud mathematicos Arabicos Africae occidentalis et Hispaniae\PrNote{1}{326}{Ab aliis tamen non usurpari affirmare nequeo, cum tam pauca arithmeticae scripta Arabica typis edita sint. — Vocem \textit{tasmiyah} etiam in libro \textit{al-ma‘ūnah}, quem Aḥmad \Name{Ibn al–Hā’im} Aegyptius mense sha‘bān 791 (Aug. 1389) absolvit, occur rere patet ex indice libri apud \Name{Ahlwardt}, t. V, nr. 5984, p. 339,\textit{b}.}, ut \Name{al–Ḥaṣṣār}\PrNote{2}{326}{Saeculi XII Chr. circiter; eius liber Germanice in compendium redactus ab H. \Name{Suter}, \textit{Das} \textit{Rechenbuch des Abù Zakarijà} \Name{el-Ḥaṣṣàr} (Bibliotheca Mathematica herausgegeben von G. Eneström, ser. III, t. II, 1901, p. 12-40). De \textit{tasmiyah} p. 17-20 et 35.}, \Name{Ibn al–Bannā’}\PrNote{3}{326}{Circa 740 hegirae (inc. 8 Iulii 1339) mortuus; cfr. \Name{Suter}, \textit{Die Mathematiker}, p. 162-64, nr. 399. Eius compendium (\textit{talkhīṣ}) Gallice versum ab A. \Name{Marre}, \textit{Le Talkhys d’}\Name{Ibn Albannâ} \textit{publié} [sic!] \textit{et traduit} (Atti dell’Accademia Pontificia de’ Nuovi Lincei, t. XVII, 1863-64, p. 289-319). De \textit{tasmiyah} (« dénomination ») p. 302, 306, 310.} et \Name{al–Qalaṣādī}\PrNote{4}{326}{Mense dhū ’l-ḥiǵǵah 891, id est exeunte anno 1486 Chr. mortuus; \Name{Suter}, \textit{Die Mathematiker}, p. 180-82, nr. 444. Eius \textit{kashf al-asrār} Gallice versus a F. \Name{Woepcke}, \textit{Traduction du traité d’arithmétique d’Aboùl Haçan Ali ben Mohammed} \Name{Alkalçàdì} (Atti dell’Accademia Pontificia de’ N. L., t. XII, 1858-59, p. 230-275, 399-438); de \textit{tasmiyah} agit parte I, cap. 6 et 8, p. II, cap. 5 (in textu anno 1315 heg. Fez lithographice impresso, pag. 17–18, 20-21, 26).} invenitur. Hi enim \textit{appellationem} seu \textit{denominationem} (\textit{tasmiyah}) vocant divisionem numeri minoris per alium maiorem, ita ut indicetur aggregato fractionum quarum denominatores sint factores (primi aut non) numeri maioris\PrNote{5}{326}{De hac operatione H. \Name{Hankel}, \textit{Storia} \textit{delle matematiche presso gli Arabi, traduzione di} \textit{F. Keller} (in Bullettino di bibliografia e di storia delle scienze matematiche, t. V, 1872, p. 370-71); \Name{Cantor}, \textit{Vorlesungen über Geschichte der Mathematik}, t. I, ed. altera (Leipzig 1894), p. 764-65. }. Rei exempla $7 : 15 = \dfrac{2}{5} + \dfrac{1}{3} \cdot \dfrac{1}{5}$, quod scribitur $\dfrac{\text{\makebox[1.2em]{2}\makebox[1.2em]{1}}}{\text{\makebox[1.2em]{5}\makebox[1.2em]{3}}}$; item $196 : 385 = \dfrac{5}{11} + \dfrac{4}{11} \cdot \dfrac{1}{7} + \dfrac{1}{11} \cdot \dfrac{1}{7} \cdot \dfrac{1}{5}$, quod scribitur $\dfrac{\text{\makebox[1.2em]{5}\makebox[1.2em]{4}\makebox[1.2em]{1}}}{\text{\makebox[1.2em]{11}\makebox[1.2em]{7}\makebox[1.2em]{5}}}$, et vocatur « 196 \textit{a} 385 \textit{denominare} ». Tunc numerator « denominatum » (\textit{al–musammà}) dicitur, denominator « id a quo denominatur » (\textit{al–musammà minhu}). — Idem verbum interdum sensu generaliore usurpant ad fractionem cuius denominator numeratore maior sit indicandam; ita \Name{al–Qalaṣādī}, parte I, cap. IV (ed. Fez 1315, p. 13 in marg.): \AR{وان بقي لك بقية اقلّ من المقسوم عليه فسَمِّها منه} « si [in fine divisionis] residuum tibi superest divisore minus, illud ab eo [divisore] appella », quod iure \Name{Woepcke} reddidit: « faites en une fraction ayant pour dénominateur le diviseur ».

Locus igitur l. 21 significat: « distantiam (in gradibus aequatoris) divide per arcum semidiurnum; et iuxta hanc rationem sume partem proportionalem ex differentia residuorum », id est:
\LDisp{}{$\text{differentia residuorum} \times \dfrac{\text{distantia}}{\text{arcus semidiurnus}}$\,,}

\noindent ubi manifeste factor $\dfrac{\text{distantia}}{\text{arcus semidiurnus}} = \dfrac{\text{horae temporales distantiae}}{6}$. Regula ita congruit cum praeceptis p. 316 expositis.

Pro « appella » et « nomen » aliae voces technicae in l. 31 et 36 adhibentur « \textit{compara} » (\textit{insib}) et « \textit{ratio} » (\textit{nisbah}), minus fortasse ab usu mathematicorum Mesopotamiae \Nal{327}et Persiae recedentes; scriptor enim Arabicus aetatis nostrae, \Name{Buṭrus al–Bustānī}, operationem quam Arabes occidentales \textit{tasmiyah} vocent, a Persis \textit{nisbah} appellari affirmat\PrNote{1}{327}{Apud \Name{Suter} ad \Name{al–Ḥaṣṣār} p. 17, adn. 2; cfr. fractiones quas Arabes ipsi Occidentis « relativas » (\textit{kusūr muntasibah}) vocant (\Name{al-Qalaṣādī}, pars II, introd.; \Name{Ibn al-Bannā’}, pars II, cap. 1).}.

Ob ea omnia insolita vocabula et novas dicendi rationes ab Albatenianis prorsus abhorrentes vix dubitari potest hanc adpendicem, capitis LV supervacaneum compendium, \textit{spuriam} esse. Quis fuerit ille interpolator iudicare nequeo, nam, ut vidimus, vocem \textit{ǵuwīrāst} (hic falso interpretatam) adhuc nonnisi apud duos scriptores Arabico–Persicos inveni, alias vero nonnisi apud Arabico–Africanos et Hispanos.
\ComHead{Ad adpendicem H}{AH}{}{Ad adpendicem H.}
\ComPar{AHa}{a}{\Go{la-n150}{Pag. 150, l. 24–30}.}{}

De hac adpendice cfr. quae antea, p. 322, dixi; praecepta iam explicavit \Name{Schiaparelli}, p. 273, in adn. \textbf{\textit{a}} ad XLII caput.

\clearpage\PartTwo\clearpage\pagestyle{nal}\NalPart{int}{Praefatio Partis II}{Praefatio Partis II}\NHead{}{\NalOnly{I}\NalOnly{III}\NalOnly{IV}\Nal{V}§ 1, Quali ratione tabulas emendaverim. — § 2, Nova de versione Hispanica eiusque codice Parisiensi.}{\80\247 1, Quali ratione tabulas emendaverim. \9040\024 \80\247 2, Nova de versione Hispanica eiusque codice Parisiensi.}
\begin{LBlock}{8.3mm}{109.4mm}
\DL{\mbox{}\rlap{\hspace*{10.26mm}\smash{\rlap{\textbf{— § 3, Fontes et ordo tabularum.}}}}}
\end{LBlock}

\textbf{§ 1.} — Monui interdum in notis meis numeros codicis Escurialensis crebris scatere mendis, ita ut nulla tabula in codice occurrat erroribus destituta. Ex 180 sinibus, ut exemplum praebeam, 74 in minutis aut secundis mendosi sunt. Pigebat tabulas vitiatas, quales in codice exstabant, proferre; taedebat omnes lectiones falsas recensere quae nullius utilitatis erant; visum est igitur tabulas pro viribus meis expurgatas edere, iis tantum lectionibus codicis indicatis quarum emendatio minus certa aut perspicua.

Astronomi Arabum numeros tabularum non figuris quas nunc Arabicas vocamus scribunt, sed litteris alphabeti quibus valores numerales tribuunt. E permutationibus similium litterarum, festinanter aut negligenter a librariis exaratarum, facile corruptelae oriuntur. Litterae crebrius inter se commutatae hoc nostro codice, characteribus Arabico–occidentalibus seu maghrebinis scripto, haec sunt:
\begin{LBlock}{31.4mm}{27.7mm}
\DL{\mbox{}\rlap{\hspace*{37.51mm}\smash{\llap{\AR{ب}}}}\rlap{\hspace*{42.30mm}\smash{\rlap{(\AR{ٮ}) 2 cum \AR{ى} 10 aut \AR{د} 4.}}}\rlap{\hspace*{112.01mm}\smash{\llap{\AR{ج}}}}\rlap{\hspace*{116.91mm}\smash{\rlap{3 cum \AR{ح} 8.}}}}
\DL{\mbox{}\rlap{\hspace*{37.51mm}\smash{\llap{\AR{د}}}}\rlap{\hspace*{42.30mm}\smash{\rlap{4 cum \AR{ه} 5 aut \AR{و} 6.}}}\rlap{\hspace*{112.01mm}\smash{\llap{\AR{ه}}}}\rlap{\hspace*{116.91mm}\smash{\rlap{5 cum \AR{ط} 9.}}}}
\DL{\mbox{}\rlap{\hspace*{37.51mm}\smash{\llap{\AR{ز}}}}\rlap{\hspace*{42.30mm}\smash{\rlap{(\AR{ر}) 7 cum \AR{و} 6 aut \AR{ن} 50.}}}\rlap{\hspace*{112.01mm}\smash{\llap{\AR{ط}}}}\rlap{\hspace*{116.91mm}\smash{\rlap{9 cum \AR{ك} 20.}}}}
\par\vspace{0.10mm}
\DL{\mbox{}\rlap{\hspace*{37.51mm}\smash{\llap{\AR{ي‍}}}}\rlap{\hspace*{42.30mm}\smash{\rlap{(\AR{ٮ‍}) 10 cum \AR{ل‍} 30 aut \AR{ن‍} 50.}}}\rlap{\hspace*{112.01mm}\smash{\llap{\AR{ك‍}}}}\rlap{\hspace*{116.91mm}\smash{\rlap{20 cum \AR{ل‍} 30.}}}}
\DL{\mbox{}\rlap{\hspace*{37.51mm}\smash{\llap{\AR{ن‍}}}}\rlap{\hspace*{42.30mm}\smash{\rlap{50 cum \AR{ڢ‍} 80 aut \AR{ف‍} 100.}}}\rlap{\hspace*{112.01mm}\smash{\llap{\AR{‍ع‍}}}}\rlap{\hspace*{116.91mm}\smash{\rlap{70 cum \AR{‍ڡ‍} (\AR{‍ڢ‍}) 80.}}}}
\par\vspace{0.17mm}
\DL{\mbox{}\rlap{\hspace*{37.51mm}\smash{\llap{\AR{ص}}}}\rlap{\hspace*{42.30mm}\smash{\rlap{60 cum \AR{ض} 90.}}}}
\end{LBlock}

Rarius mendae ex eo proveniunt quod alter est valor numeralis nonnullarum litterarum in scriptura maghrebina codicis, alter in scriptura Arabico–orientali seu naskhī qua al-Battānī procul dubio est usus. Qui archetypum maghrebinum scripsit, unde codex Escurialensis codicesque a Platone Tiburtino et ab interprete Hispano adhibiti fluxerunt, interdum (raro tamen) opportunas mutationes negligens numeros vitiavit. Nam \AR{س} 60, \AR{ص} 90, \AR{ف} 80, \AR{ض} 800, \AR{ظ} 900 Albatenii significant 300, 60, 100, 90 et 800 in codice Escurialensi. Confusionis exemplum memoravi t. III, p. 230, adǹ. 8.

\Nal{VI}Rarius etiam errores ex exemplari Arabico–orientali recepti videntur, ut commutationes \AR{ب} 2 cum \AR{ج} 3, vel \AR{ج} 3 cum \AR{د} 4; Arabes enim orientales in libris mathematicis numerum 3 scribunt omissis puncto et cauda\PrNote{1}{VI}{Ita apud Ḥabash, Ibn Yūnus, Kūshiyār ibn Labbān, Abū ’l-fidā’ etc. Cfr. \Name{Muḥammad Sibṭ} \Name{al-Māridīnī} apud \Name{Woepcke}, \textit{Sur l’introduction de l’arithmétique indienne en Occident}, Rome 1859, p. 69: in litteris alphabeti quae ad numeros fractionum sexagesimarum designandos inserviunt, « il ne peut y avoir de l’incertitude que relativement à deux de ces lettres, qui sont le \textit{noûn} (qu’on pourrait confondre) avec le \textit{yâ}; et le \textit{djîm} (qu’on pourrait confondre) avec le \textit{hâ}. On est convenu, à cause de cela, de donner toujours le point au \textit{noûn}, à l’exclusion des autres (lettres), et à couper le \textit{djîm} de la manière suivante: \AR{ح‍} ». }, scilicet \AR{ح‍} (sed 8 semper \AR{ح}). Nostrates, qui hanc rem non animadverterunt, in edendis aut vertendis libris Arabum orientalium perfrequenter erraverunt ac 8 pro 3 posuerunt.

Septies pro \AbjadZero{} 0 negationem Arabicam \AR{لا} \textit{lā} scriptam invenimus, quae, iuxta litterarum valorem, 31 significat; idque p. 53 (in minutis latit. urbis as-Siraǵān), 57 (in secundis declinationis pro 1°), 84 (in secundis motus latitudinis, ult. lin.), 93 (in secundis tertii termini pro 20° et 32°), 160 (in gradibus latit. octavae stellae Virginis), et 185 (in gradibus cum quibus nr. 63 oritur). Eadem res interdum in exemplari occurrebat quod interpres Hispanus adhibuit, ut t. II, p. 215, adn. 66, p. 217, adn. 261, et p. 271 monui. Cfr. t. II, p. 266, l. 5–9, ubi talis erroris exemplum ex \textit{Tabulis Alphonsinis} praebui.

Corruptelas sanandas quod attinet, triplex est tabularum genus. \textit{Primum} tabularum quarum numeri ab alteris deducuntur per additiones aut subductiones datae quantitatis; tunc error numerum in codice afficiens si numeris sequentibus non propagatur, manifeste librariis est tribuendus ac facillime emendandus. \textit{Alterum} habetur genus cum inter numeros tabulae ratio quaedam sit, tamen non adeo certa ut possint discrepantiae unius vel duarum secundarum (si secundae exhibeantur), unius vel duorum minutorum (si haec tantum occurrant cum gradibus) ad mentem auctoris tutissime restitui; aut etiam cum numeri nullam rationem manifestam inter se habeant ac singillatim sint supputatione trigonometrica deducendi, in qua discrepantiae unius vel duarum unitatum in secundis aut in minutis possunt ab ipsis auctoris calculis provenire. \textit{Tertium} genus tunc habetur cum numeri inter se nullam rationem habeant nec calculis deduci possint (ut in tabulis geographicis et catalogo fixarum), qua re tabulae nonnisi proxime emendabiles sint per collationem fontium e quibus manaverint.

Errores \textit{primi} generis tacite emendavi. Errores \textit{alterius} certissime sanavi quotiescumque Ptolemaei aut Theonis comparatio succurrebat; his subsidiis deficientibus, ut in declinationibus Solis et ascensionibus signorum, oportuit numeros logarithmis supputare, ad quorum fidem discrepantiae maiores una vel duabus vel tribus etiam secundis emendare licebat. Numeros falsos tabularum \textit{tertii} generis quantum potui ad mentem auctoris restituendos curavi quotiescumque restitutiones parvis ac facillimis litterarum permutationibus obtinebantur; semper autem in notis numeros codicis exposui. — Uberiora de correctionibus adhibitis in commentario in singulas tabulas narravi.

In hoc taediosissimo labore tot milia numerorum probandi, summa qua est benevolentia socius mihi \Name{Ioh. Schiaparelli} fuit, qui tabulas a me primo emendatas iterum diligentissime examinavit. Solus Schiaparelli tabulas expurgavit quibus declinationes Solis (p. 57-58), longitudines dierum (p. 59), status fixarum anno 1211 Dhū-l-qarnayn (p. 178-186), altitudines et directiones horarum (p. 188) exhibentur.

\Nal{VII}\textbf{§ 2.} — Sicut in praefatione t. I monui, versio Platonis tabulas non complectitur. \textit{Versio} \textit{Hispanica} mihi post tabulas iam typis expressas innotuit; sed aliquid utilitatis solummodo tertio tabularum generi afferre poterat ac attulit, sicut in commentariis exposui. Ab eodem enim Arabico–occidentali archetypo vitiato provenit, a quo cod. Escurialensis et codex Platonis; in tabulis \textit{crebriores} quam cod. Escurial. mendas praebet, magna ex parte ortas a confusione similium litterarum Arabicarum. Ad fidem versionis Hispanicae potui lacunam in Catalogo fixarum explere (t. II, p. 274–277).

Post ea quae anno 1903 exscribenda ex Versione Hispanica curaveram, plagulas photographicas aliquot locorum textus ac earum quas optaveram tabularum ineunte anno 1904 accepi a clariss. viris \Name{Graffin} et \Name{Nau}, quibus maximas gratias publice ago. Harum plagularum auxilio, nunc etiam quae t. I, p. \textsc{lx} exposueram aliqua ex parte emendare possum; nam e paucis locis VI capitis certissime colligitur \textit{interpretes Hispanos textum Arabicum, non} \textit{versionem Platonis prae manibus habuisse}. Locus t. I, p. 18, l. 11-12, « sex illas habitatas insulas reperiri, quae Beatorum (\textit{as-su‘adā’}) appellentur », apud Platonem (p. 12,r. edit. Norimbergensis) est: « 6 insulae ... ex inhabitatis insulis, quae vocantur insulae \textit{fortunatorum} »; in versione Hispanica (fol. 8,r., col. II): « las .VI. yslas ... son yslas pobladas et dizenle las yslas de \textit{Soade} ». — T. I, p. 18, l. 12 Gadira urbs vocatur \textit{Gadir} a Platone, \textit{Adira} ab interprete Hispano qui \AR{عديرة} pro \AR{غديرة} legit\PrNote{1}{VII}{Glossamque addidit: « et dizenle eneste tiempo en que fue trasladado este libro. Calyz ».}. — T. I, p. 18, \textit{Cyrnus} insula Arabice est \AR{قرنس} \textit{Qurnos}; apud Platonem, qui \AR{القريس} legit, \textit{Alcaris} (ita cod. Vatic., perperam editt. \textit{Alcayir}); in versione Hispanica \textit{Farandiz} scilicet \AR{فرندس}. — Urbs \textit{Lādhiqah} facta est iure \textit{Alledhica} apud Platonem, sed \textit{Ladaquia} ab interprete Hispano qui \AR{لادقية} legit. — T. I, p. 19, Europa est Arabice \textit{Ūrūfī} vel \textit{Ewrūfī} \AR{اوروفي} (cod. Escur. \AR{اورنقى}), recte \textit{Europa} apud Platonem, sed \textit{Oriqui} in versione Hispanica iuxta falsam lectionem \AR{اوريقى}. — Bis occurrit t. I, p. 19 urbs \textit{al-‘Arīsh}. Veram lectionem prae oculis habuit Plato, qui, iuxta vulgarem significationem vocabuli apud Arabes occidentales\PrNote{2}{VII}{Cfr. \textit{Vocabulista in Arabico pubblicato da} C. \Name{Schiaparelli}, Firenze 1871, p. 142 et 633; \Name{Dozy}, \textit{Supplément} s. v.}, reddidit \textit{Vitis} (p. 12,v. edit. Norimb.); at Hispanus interpres false pro \AR{العريش} legit \AR{الغرس} \textit{al-Furs} « Persae », vertitque « tierra de \textit{Perssia} ».

Vidimus t. II, p. 271 ac alibi ex exemplari litteris Arabico–occidentalibus scripto fluxisse etiam versionem Hispanicam; qua desiderantur conspectus regum et khalifarum, ac tabula altitudinum horarum (t. II, p. 188). Summopere breviatas praebet tabulas geographicas, inabsolutam concordantiam annorum hegirae cum Romanis; caret parvis interpolationibus quas t. II, p. 198 et 222 memoravi, atque tabulis quae ab ipso codice Escurialensi tanquam aliunde repetitae indicantur, praeter unam (cfr. t. II, p. 317). Spuria etiam adpendix D (v. t. I, p. 147): « capitulo de saber quando es la planeta endereçada. et quando es estacionaria. et quando es retrograda », occurrit f. 63,v.–64,r. inter tabulas parallaxium lunarium in climatibus et tabulas motuum mediorum planetarum. Genuina autem adpendix G (v. t. I, p. 150), usque ad verba « arcus erit argumentum diversitatis diei quod ad decades collectas pertinet »\PrNote{3}{VII}{« Et aquel arco sera la parte daquella dezenaria en que tu obraste la que es ayuntada de la diuerssidat del dia. Et adelantre fallaras esto a todos los signos pora [sic] cada diez grados ». }, est f. 43,v. prope tabellam ascensionum rectarum pro decadibus graduum zodiaci; atque necessaria \Nal{VIII}adpendix H (t. I, p. 250), f. 57,r. reperitur prope tabellam inaequalium Solis et Lunae motuum in syzygiis (t. II, p. 88), cuius usum illustrat. — Ordo tabularum codici Escurialensi quadrat; sinus tamen f. 28,r.–v. praebentur ante reliquas omnes tabulas, et praecessionis vel fixarum motus collocatur post apparitiones et occultationes planetarum. Rectius quam in codice Escurialensi, termini ecliptici indicantur paginis mensium ad syzygias supputandas (cfr. t. II, p. 207).

Disserueram t. I, \textsc{lvii}–\textsc{lviii}, de codice Versionis Hispanicae olim ad Juan Cortés pertinenti, qui hoc nostro tempore deperditus videbatur. Sed eius descriptio apud Nicolaum \Name{Antonium} ita codici \textit{Bibliothecae Arsenalis Parisiensis} quadrat\PrNote{1}{VIII}{Parvae orthographicae discrepantiae in primis codicis verbis, quas t. I, p. \textsc{lvii} notavi, imputandae sunt descriptoribus N. Antonio et de Ochoa, qui scribendi rationem codicis interdum ad usum recentiorem accommodaverunt. Liber de « \textit{el quadrante} \textit{sennero} » XIII capita complectens, et liber de « \textit{el} \textit{quadrante fixo} », sunt binae partes eiusdem libri a \Name{Rabiçag de Toledo} confecti; sicut patet ex praefatione operis (cod. Paris., f. 136,r., col. \textsc{ii}).}, ut exemplar Parisiense esse ipsum exemplar olim J. Cortés existimandum videatur. Eadem, eodemque ordine disposita, scripta exhibent; membranacei ambo in–folio, sumptuosissime ac variis atramentorum coloribus exarati, quasi Bibliothecae Regiae destinarentur. Sententia mea confirmatur a Bibliothecae Arsenalis praefecto, \Name{Henry Martin}\PrNote{2}{VIII}{Qui ad me ita humanissime scripsit: « Le ms. de l’Arsenal n.\textsuperscript{o} 8322 de mon Catalogue contenant les \textit{Canones d’Albateni}, etc., peut parfaitement être le même qui figurait au XVII\textsuperscript{e} siècle dans la bibliothèque de Don Juan Cortés. Tout ce que j’ai pu connaître de son origine est que vers la fin du XVII\textsuperscript{e} siècle il se trouvait à Lyon dans la bibliothèque des Augustins déchaussés de la Croix–Rousse. Plus tard il appartint au b\textsuperscript{on} d’Heiss, puis au marquis de Paulmy. — Vous pourriez voir làdessus mon Catalogue des mss. de l’Arsenal, t. VIII, p. 245-274, et plus spécialement p. 266; mais j’ignore de quelle collection l’avaient tiré les Augustins déchaussés de Lyon. — La Bibliothèque de l’Arsenal est l’ancienne bibliothèque du marquis de Paulmy ».}.

\textbf{§ 3.} — In tabulis \textit{Arabicis} pauca interpolata aut ab imperita manu correcta inveniuntur: p. 6 khalifae post al-Mu‘taḍid (cfr. 198); p. 7 tabella dexterae partis (cfr. 198 et 200); p. 8 nomina Latina mensium (cfr. 201 seqq.); p. 31 et 87 prima ultimaque tabella (cfr. 206); p. 188 directiones horarum (cfr. 296); demum additamenta in titulis tabularum de quibus p. 222. Corruptelae fere insanabiles in conspectu nonnullarum stellarum pro anno 1211 Seleucidarum, p. 178-186, exponuntur p. 293-294. — Sicut monui p. 218-220 et 308-309, tabulae proprie spuriae ipso codice plerumque indicantur.

Mediocrem \textit{Almagesti} versionem al-Battānī prae oculis habuisse iam t. I, p. \textsc{xli} monui; idque patet etiam e quibusdam stellarum descriptionibus, ut t. II, p. 270, 274 nr. 8, et 184 nr. 61, ubi \Gr{ἀσπιδίσκη} « scutulum » male vertitur \textit{tadwīr} « rotunditas »\PrNote{3}{VIII}{Versio \Name{al-Ḥaǵǵāǵ}, ut \Name{aṣ-Ṣūfī}, recte \textit{turays}.}. E \textit{Syriaco} factam conieci II, 234; haud differre videtur ab ea quam \Name{aṣ-Ṣūfī}, in codice Petropolitano, « veterem translationem » (\textit{an-naql al-qadīm}) appellat; huius enim error in latitudinis plaga (\Name{aṣ-Ṣūfī}, p. 102, n. 2) etiam apud al-Battānī, II, 151, adn. 7 occurrit\PrNote{4}{VIII}{Error alter ad stellam quam al-Battānī omisit pertinet. }. — Tabulas quas ex \textit{Almagesto} aut \Name{Theone Alexandrino} exscripsit, auctor in textu aut in ipsarum tabularum titulis indicat semper fere. Tacite Theonis exemplum secutus est in ascensionibus rectis ab initio Capricorni numerandis; cfr. t. II, addenda ad I, p. \textsc{lxxii}.

Fontes \textit{Syro-christianos} indicavi p. 192-195, 210-211.

\Nal{IX}Ordo tabularum non semper optimus est; etiamsi hoc consideretur quod, ob diversam naturam problematum quibus inserviebant, nonnullae tabulae aliter antiquis collocandae erant, aliter nobis. Iuvat earum conspectum praebere, rationibus nostri temporis accommodatum: \textit{Chronologica et geographica:}

Tabulae regum et khalifarum, p. 1-6.

Signa annorum Arabicorum et Romanorum, p. 7-8.

Concordantia annorum Arabicorum cum Romanis, p. 9-18.

Longitudines et latitudines regionum et urbium, p. 33-54. \textit{Trigonometria et sphaerica astronomica:}

Tabulae sinuum, p. 55-56.

Tabulae umbrarum rectarum, p. 60.

Declinationes Solis pro singulis eclipticae gradibus, p. 57-58.

Dimidia incrementa longissimorum dierum, p. 59.

Ascensiones rectae et aequatio temporis, p. 61-64.

Ascensiones rectae earumque sinus pro decadibus graduum, p. 58.

Ascensiones signorum in climatibus septem, p. 65-66.

Ascensiones et horae temporales in urbibus Mekkah, Baghdād et Ḥarrān, p. 67.

Ascensiones et horae temporales in urbe ar-Raqqah, p. 68-71.

Azimuth ortuum et occasuum signorum in climatibus, p. 92.

Revolutiones sphaerae annis tropicis, p. 188.

Altitudines et directiones horarum, p. 188. \textit{Sol, Luna, Eclipses, Parallaxes:}

Motus medii {⊙}, {☾}, anomaliae {☾}, nodi, annis et mensibus Arabicis, p. 19-23.

Motus medii annis et mensibus Romanis, p. 72-77.

Motus medii {☾}, anomaliae {☾}, nodi, annis tropicis, p. 187.

Syzygiae mediae annis et mensibus Aegyptiis, p. 29-32.

Syzygiae mediae annis et mensibus Romanis, p. 84-87.

Motus varii Solis et Lunae, p. 88.

Aequationes Solis et Lunae, p. 78-83.

Tabulae pro eclipsibus Solis et Lunae, p. 89-91.

Tabulae parallaxium altitudinis Solis et Lunae, p. 93-94.

Tabulae parallaxium longitudinis et latitudinis {☾}, p. 95-101. \textit{Planetae:}

Motus medii annis et mensibus Arabicis, p. 24-28.

Motus medii annis et mensibus Romanis, p. 102-106.

Motus medii annis tropicis, p. 187.

Aequationes planetarum, p. 108-137.

Stationes et regressus, p. 138-139.

Latitudines, p. 140-141.

Apparitiones et occultationes, p. 142-143. \Nal{X}\textit{Stellae fixae:}

Motus fixarum seu praecessionis, p. 107.

Situs et magnitudines, pro 1191 Seleucidarum, p. 144-177 (supplem. 274-277).

Declinationes, altitudines meridianae, gradus cum quibus culminant, oriuntur, occidunt praecipuae stellae, pro anno 1211 Seleucidarum, p. 178-186.

Quo modo tabulae conditae sint amplissime in adnotationibus exposui. Non raro brevior fuissem, si perplexas Almagesti doctrinas perspicue enarratas et constructiones tabularum Ptolemaei recte expositas apud nostrates invenissem; sed hac in re ipse Delambre interdum nullius est adiumenti.

Tomus hic per longissimum temporis spatium prelo subiectus est; maxima tabularum pars iam anno 1902 impressae. Unde factum est ut plus iusto copiosa evaderent addenda; in quibus praeterea nonnulla exponere debebam quae minus opportunum locum in adnotationibus ipsis habuissent.

Grato animo nunc mihi commemorare liceat praeclaros viros H. Bosmans, A. von Braunmühl, C. Brockelmann, G. Gabrieli, E. B. Knobel, H. Suter, P. Tannery, qui de primo ac tertio tomo benignissimum iudicium publice dederunt; summas autem agere gratias Academiae Scientiarum Regiae Taurinensi, quae, carissimo meo magistro I. Pizzi referente, opus meum praemio honorandum decrevit.

Dabam Panormi mense Martio 1907.
\begin{LBlock}{84.4mm}{8.4mm}
\DL{\mbox{}\rlap{\hspace*{132.17mm}\smash{\makebox[0pt][c]{CAROLUS ALPHONSUS NALLINO}}}}
\par\fontsize{8.28}{10.68}\selectfont
\par\vspace{0.93mm}
\DL{\mbox{}\rlap{\hspace*{133.05mm}\smash{\makebox[0pt][c]{\textbf{Linguae et litterarum Arabicarum}}}}}
\DL{\mbox{}\rlap{\hspace*{131.98mm}\smash{\makebox[0pt][c]{\textbf{in Regia Universitate Panormitana Professor.}}}}}
\end{LBlock}
\NHead{Q04}{\Nal{XI}\Name{Albohazen} = \Name{Albohazen Haly filii Abenragel}, \textit{scriptoris Arabici, de iudiciis} \textit{astrorum libri octo, doctorum aliquot virorum opera in latinum sermonem conversi,} \textit{postremo autem summa cura et diligenti studio a barbarie vindicati et puritati lin-}}{Albohazen = Albohazen Haly filii Abenragel, scriptoris Arabici, de iudiciis astrorum libri octo, doctorum aliquot virorum opera in latinum sermonem conversi, postremo autem summa cura et diligenti studio a barbarie vindicati et puritati lin-}

\noindent \textit{guae donati, per Antonium Stupam Rhaetum Praegalliensem. Accessit huic operi} \textit{hac demum editione, Compendium duodecim domorum caelestium, ex clarissimis} \textit{et vetustissimis authoribus, scilicet, Messahalla, Aomare, Alkindo, Zaele, Albenait,} \textit{Dorotheo, Iergi, Aristotele et Ptolemaeo collectum ... authore Petro Liechtenstein}\PrNote{1}{XI}{Haec altera pars anno 1509 a Liechtenstein edita erat; sed, \textit{Liber novem iudicum} inscripta, iam XIII saeculo nota. }. Basileae 1571, in–4\textsuperscript{o}, 32+586 pp. — Prioribus 410 paginis liber Albohazen continetur, quae (litteris tamen minus nitidis ac numeris paginarum minoribus) ad amussim quadrant paginis editionis prioris: \Name{Albohazen Haly filii Abenragel} \textit{libri de iudiciis astrorum, summa cura et diligenti studio de extrema barbarie vindicati, ac latinitati} \textit{donati, per Antonium Stupam Rhaetum Praegalliensem. Additus est huic authori} \textit{Index capitum singularium octo partium, seu librorum.} Basileae 1551, in-4\textsuperscript{o}, 18+410 pp.

\LIn Expoliverat enim Stupa barbarum sermonem versionis Latinae circa annum 1256 ex Hispanico factae ab \Name{Aegidio de Tebaldis} et \Name{Petro de Regio}; quae primo typis expressa prodiit ita inscripta: \textit{Praeclarissimus liber completus in iudiciis astrorum:} \textit{quem edidit} \Name{Albohazen Haly}, \Name{filius Abenragel}. \textit{Finit feliciter liber ... bene} \textit{revisus et fideli studio emendatus per dominum Bartholomeum de Alten de Nursia.} \textit{Impressus est arte et impensis Erhardi Ratdolt de Augusta} 1485. Venetiis; in-4\textsuperscript{o}. Huic altera subsecuta erat editio: \textit{Praeclarissimus in iudiciis astrorum} \Name{Albohazen} \Name{Haly filius Abenragel} \textit{noviter impressus et fideliter emendatus}, Venetiis 1503, in-4\textsuperscript{o}, 98 foll. Tertia editio: \Name{Albohazen Haly filius Abenragel} \textit{in iudiciis} \textit{astrorum, noviter impressus et emendatus}, Venetiis 1523, in-4\textsuperscript{o}, 84 foll.

\LIn Auctor, \Name{Abū ’l-ḥasan ‘Alī ibn Abī ’r-Riǵāl}, opus composuit haud ante 428 heg. (inc. 24 Oct. 1036) nec post 454 (inc. 14 Ian. 1062); v. \Name{Suter}, p. 100, 214, eiusdemque \textit{Nachträge} 172-73; item \Name{Baldi} extr. p. 63, 68, 91-93.

\LIn Geographica sumpsi ex 37\textsuperscript{o} capite libri VIII (p. 406-08 edd. Basil.), quo longitudines et latitudines praecipuarum urbium, per septem climata distributarum, praebentur « secundum quod tradidit \Name{Harix}, incipiens in suis tabulis ab occidente » i. e. a meridiano littoris Africani occidentalis. Textus \textit{Arabicus} (cod. Paris. nr. 2590, fol. 349,v. \AR{على ما ذكر حٮس فى رٮحه}) ostendit hunc Harix, de quo a nonnullis falsae coniecturae propositae erant, esse ex \Name{Habix} i. e. \Name{Ḥabash} corruptum. Adeo neglegenter exaratum est hoc caput in codice \textit{Arabico Parisiensi}, ut nullam ex eo utilitatem capiendam existimaverim; versione igitur \textit{Latina} solummodo nisus sum, cuius Basileenses editiones in hoc capite nullam\Nal{XII} discrepantem lectionem a Veneto exemplari anni 1523 exhibent. — Albohazen \textit{gradus} solos, neglectis \textit{minutis}, longitudinum ac latitudinum praebet.

\LHang \Name{al-Bekrī} = \textit{Abu ’Obeid ’Abdallah} \Name{el-Bekrí}, \textit{das geographische Wörterbuch nach den} \textit{Hss. zu Leiden, Cambridge, London und Mailand hrsg. von F. Wüstenfeld.} Göttingen 1876. — Natus Cordubae anno 432 (inc. 10 Sept. 1040), eademque in urbe mortuus 487 (inc. 20 Ian. 1094).

\LHang \Name{ad-Dimashqī} = \textit{Manuel de la cosmographie du moyen âge traduit de l’arabe de} \Name{Shems ed-dîn} \textit{Abou-‘Abdallah} \Name{Moh’ammed} \textit{de Damas, par A. F. Mehren.} Copenhague 1874. — Textus Arabicus, ab eodem Mehren editus, adducitur t. II, p. 201, n. 1. — Mortuus anno 727 (inc. 26 Nov. 1326).

\LHang \Name{Ibn al-Faqīh} = \textit{Compendium libri Kitâb al-Boldân auctore} \Name{Ibn al-Fakîh al-Hamadhânî}, \textit{edidit M. J. de Goeje}, Lugduni Batavorum 1885 (= Bibliotheca Geographorum Arabicorum, t. V). — Scriptum annis 289-90 (901-03 Chr.).

\LHang \Name{Ibn Ḥawqal} = \textit{Viae et regna, descriptio ditionis moslemicae auctore} \Name{Abu ’l-Kásim} \Name{ibn Haukal}, \textit{edidit M. J. de Goeje.} Lugduni Batavorum 1873 (= Biblioth. Geogr. Arab., t. II). — Liber absolutus anno 367 (inc. 18 Aug. 977).

\LHang \Name{al-Iṣṭakhrī} = \textit{Viae regnorum, descriptio ditionis moslemicae auctore} \Name{Abu Ishák al-Fárisí al-Istakhrí}, \textit{edidit M. J. de Goeje.} Lugd. Bat. 1870 (= Bibl. Geogr. Arab., t. I). — Liber paulo ante 340 (inc. 8 Iun. 951) confectus.

\LHang \Name{al-Khuwārizmī}, \textit{Kitāb ṣūrat al-arḍ} « Liber figurae terrae », cod. Argentoratensis nota « L. arab. Cod. Spitta 18 » insignitus. — Iussu khalifae al-Ma’mūn (813-833 Chr.) conscriptus; de auctoris aetate v. t. I, p. 312, n. 4. Cfr. \Name{Suter}, p. 10-11 (nr. 19), et \textit{Nachträge}, p. 158-160.

\LHang \Name{Naṣīr ad-dīn}, \textit{Recensio Almagesti} (\textit{taḥrīr al-Maǵisṭī}), cod. Florentiae in Bibliotheca Laurentiana asservatus, nota « Orient. 156 » insignitus (in Catal. \Name{Assemani} nr. 284); 136 folia complectens quibus unum etiam subsequi debebat, ita ut codex abrupte nunc tabula apparitionum et occultationum planetarum desinat. Atramentum, potissimum in titulis rubris, interdum fere obliteratum; in marginibus copiosissimae glossae charactere ta‘līq exaratae, quarum in fine (f. 136,v., marg.) legimus: \AR{وفرغ من كتابة الحواشي زين العابدين بن محمد الحسيني المشتهر بالا ... في حادي عشرين المحرم سنة ٩١٢ )\LR{aut\ \AR{٩١٣}}(}. — Locorum quibus mihi opus erat benevolentissime plagulas photographicas mihi D. S. \Name{Margoliouth} suppeditavit ex codice Bibliothecae Bodleianae « Pococke 369 »; qui in Catalogo \Name{Uri} (t. I, p. 192,\textit{b}, nr. 888, 2\textsuperscript{o}) perperam pro Almagesti \textit{versione} anonyma habetur, sicut etiam apud \Name{Knobel} locis t. II, p. 272, n. 1, et 284, n. 2 allatis\PrNote{1}{XII}{Knobel errorem Uri non agnovit, quia solum catalogum fixarum inspexit, exhibentem longitudines stellarum Ptolemaicas, non auctas ob motum praecessionis.}. Nullum Almagesti Arabici exemplar in Bibliotheca Bodleiana\PrNote{2}{XII}{Nam ex ipso catalogo \Name{Uri} (t. I, p. 198,\textit{b} et p. 203) elucet nr. 913 \textsc{iv}, 920 \textsc{i}, et 940 parva dumtaxat excerpta contineri. Ita emendandus \Name{Steinschneider}, \textit{Die arab. Uebers. aus dem Griechischen}, ZDMG., L, 1896, p. 205. } occurrit.

\LIn Iuxta Catal. \Name{Assemani} nr. 292, recensionis Naṣīr ad-dīn alterum exemplar in Bibliotheca Laurentiana asservatur. Falsum; codex enim, nunc « Orient. nr. 94 », acephalus et 184 foliis scriptura maghrebina exaratis constans, est amplissimum \textit{commentarium} in \textit{Centiloquium} (\Gr{Καρπός}). Sed ordinem originalem expositor haud servavit; Centiloquii sententias ita disposuit ut, per octo tractatus (\textit{maqālah}) distributae, simul exstarent quae \Nal{XIII}ad eandem astrologiae partem pertinerent. Sententiis semper ipsarum numerus ordinis superscribitur, praemissa littera \AR{آ} (ut videtur pro \AR{في الاصل}). Expositoris verba semper phrasi \AR{قال المفسّر} introducuntur. Soli ultimi sex tractatus integri in cod. exstant; tertius ita incipit f. 24,r.: \AR{المقالة الثالثة في جمل من القول على المسائل وهي يه كلمة\hspace{29.1pt}قال بطلميوس\LR{\PrMark{1}} موضع اقوى الادلة في المسئلة يدل على ما في ضمير السائل\hspace{26.6pt}قال المفسر من هنا اخذ بطلميوس في ذكر المسائل وهي من الامور التي كثر الاختلاف فيما بين القدماء ...}\PrText{1}{XIII}{Superscribitur \AR{آضّد}; re vera est XCIV sententia Centiloquii.}. — Tractatus IV (f. 46,r.) est \AR{في تحويل سني العالم وكيفية تغيير الاهوية بالانواء والامطار وهي و كلمات}; tract. V (f. 56,v.) \AR{في تاثير الكسوف ودلائل الكواكب ذوات الذوائب والنيازك وهي د كلمات}; tract. VIII (f. 173,r.) \AR{في البحارين والمرضى والادوية المسهلة وهي ثماني كلمات}. Quis huius commentarii auctor nescio; praeter Ptolemaeum ipsum, nullum alium scriptorem memorare videtur. Textus Centiloquii illi optime quadrat quem in commentario suo conscribendo \Name{Ibn ad-Dāyah} prae oculis habuit.

\LHang \textit{Propädeutik} = \textit{Die Propädeutik der Araber im 10. Jahrhundert, aus dem Arabischen} \textit{übersetzt von} \Name{Fr. Dieterici}, Berlin 1865. — Est una epistularum sectae philosophicae \Gr{τῶν} Ikhwān aṣ-Ṣafā’, de quibus t. I, p. 286.

\LHang \Name{Pseudo–Abū Ma‘shar} = \textit{Kitāb al-muḥaqqiq al-mudaqqiq al-yūnānī al-faylasūf ash-shahīr bi} \Name{Abī Ma‘shar} \textit{al-falakī al-kabīr}, Kahirae (typogr. al-ḥamīdiyyah), s. a. (circiter 1320 heg.), 121 + 2 pagg. in–12\textsuperscript{o}.

\LIn Liber pseudepigraphus, cuius ultima redactio haud anterior saeculo XVI Chr., cum nonnullis locis (p. 63, 81, 92 etc.) memorentur mulieres quae potionem coffeae Arabicae in hortis bibere (\AR{شرب القهوة}) ament. Redactor videtur Aegyptius, nam mensibus Copticis dumtaxat utitur, et (p. 2-4) prognostica de inundatione Nili exponit. — Paucis praepositis de vaticiniis capiendis ex primo anni die, ac de naturis planetarum, dierum, horarum, deque calculo victoris et victi, prognostica capienda ex ascendente nativitatis iuxta decanum (\textit{waǵh}) quem in dato signo zodiaci tenet recenset; primum pro viris (p. 10-61), postea pro mulieribus (p. 62-118). Sequuntur duodecim amuleta (\textit{ḥiǵāb}, pl. \textit{ḥuǵub}) Salomonis, ab eodem Abū Ma‘shar tradita. Non desunt imagines signorum zodiaci.

\LIn Licet idem habeat exordium\PrNote{2}{XIII}{\AR{الحمد لله الذي خلـق الانسان من سلالة من طين ثم جعله نطفة في قـرار مكين ثم خلق النطفة علقـــة فخلق العلقة مضغة فخلق المضغة عظاما الخ} }, differt a libro \textit{Bughyat aṭ-ṭālib fī ma‘rifat aḍ-ḍamīr li-’l-maṭlūb wa ’ṭ-ṭālib}, qui eodem Abū Ma‘shar tribuitur, et prognostica iuxta signum (non decanum) quod ascendens nativitatis occupat pro viris et mulieribus similiter docet. Hic libellus Bughyat aṭ-ṭālib, similibus imaginibus signorum instructus quibus alter liber, saepius lithographice impressus prodiit (Kahirae, 1280 heg., 1287, 1316).

\LIn Similes libelli, eodem Abū Ma‘shar false tributi, apud \Name{Ahlwardt}, V, 278-79, nr. 5881 et 5882.

\Name{Quṭb ad-dīn ash-Shīrāzī}, \textit{Nihāyat al-idrāk}, cod. Biblioth. Nation. Parisiensis, nr. 2517.

\LHang \textit{Tāǵ al-azyāǵ wa ghunyat al-muḥtāǵ}, cod. Escurial., nr. 932 (apud \Name{Casiri}, t. I, p. 368-69, nr. 927), quo auctor vocatur Abū ‘Abd Allāh \Name{Muḥammad ibn Abī ’sh-Shukr} al-Maghrabī. Scriptura maghrebina exaratus, 22 cm altus, 14 cm latus, 119 folia duodevicenas lineas habentia complectens. F. 2,v.–59,r. textum exhibet in 100 capita (\textit{bāb}) divisum; f. 60,v.–119,v. tabulas. F. 66,v.–70,v. sunt tabulae longitudinum et latitudinum 146 urbium,\Nal{XIV} secundum ordinem crescentem distantiarum a meridiano Insularum Fortunatarum (\textit{al-ǵazā’ir al-khālidāt}); urbium indicantur longitudo, latitudo, regio (\textit{al-amākin}), clima.

\LIn Titulus libri\PrNote{1}{XIV}{Desideratur apud \Name{Brockelmann}.} et auctor aliunde ignoti. Dubitat igitur \Name{Suter}, p. 156, an amanuensis incuriā pars nominis exciderit, et verus auctor \Name{Yaḥyà ibn Muḥ. ibn Abī ’sh-Shukr} al-Maghrabī Muḥyī ad-dīn fuerit, astronomus astrologusque insignis addictus speculae urbis Marāghah\PrNote{2}{XIV}{Speculam condidit Hūlāgū Khān anno 657 hegirae (inc. 28 Dec. 1258).} tempore Naṣīr ad-dīn ac post eius mortem. Res quidem facilis; oporteret tamen librum ipsum diligentissime perpendere ac tabularum elementa. Considerationes aliquot faciam, nisus parte geographica libri, quam solam mihi explorare contigit. Illarum 146 urbium longitudines et latitudines ab iis saepissime discrepant, quas \Name{Naṣīr} \Name{ad-dīn} in \textit{Tabulas īlkhānicas} recepit 253 loca recensens\PrNote{3}{XIV}{Persice et Latine in libro: \textit{Binae Tabulae} \textit{Geographicae una} \Name{Nassir Eddini} \textit{Persae, altera} \Name{Ulug Beigi} \textit{Tatari, opera et studio Ioh.} \textit{Gravii}, Oxonii 1652. Haec ipsa editio iterum impressa in: \textit{Geographiae veteris scriptores Graeci} \textit{minores, cum interpretatione Latina, dissertationibus ac annotationibus} [curante Ioh. Hudson], Oxoniae 1698-1712, t. III, p. 77-152 ultimae numerationis. Ex his Graeca editio fluxit \Gr{Δύο πίνακες γεωγρα}- \Gr{φικοί, ὁ μὲν Νασσὶρ Ἐδδίνου Πέρσου, ὁ δὲ Οὐλοὺγ Μπεῖ} \Gr{Τατάρου, ἐπιμελείᾳ Δημητρίου Ἀλεξανδρίδου}, 79 pp. (in calce Abulfedae \Gr{Περιγραφὴ Χωρασμίας, Μαουαραλνάχρης} \Gr{ἤτοι τῶν πέραν τοῦ Ποταμοῦ Ὤξου τόπων, Ἀραβίας, Αἰ}- \Gr{γύπτου, Περσίδος, ἔτι δὲ τῆς περσικῆς καὶ ἐρυϑρᾶς ϑα}- \Gr{λάσσης, ἐκδοϑεῖσα ἀραβιστὶ καὶ μεταφρασϑεῖσα ὑπὸ Δ}. \Gr{Ἀλε}- \Gr{ξανδρίδου}. \Gr{Ἐν Βιέννῃ} 1807). Gallice demum ambae apud \Name{Lelewel}, \textit{Géogr. du moyen âge}, Atlas p. 10-11 (et considerationes generales t. I, Cartes de géographes, p. 116-19). — \Name{Oloug Beg} tabulam geographicam \Name{Naṣīr ad-dīn} exscripsit, 7 omissis urbibus sed addita Qālīqalā; Persice et Gallice etiam apud \Name{Oloug Beg}, in notis ad vers. p. 257-71, iuxta codices Parisienses.}; longe melius quadrant, Persiam potissimum quod attinet, numeris ex magno \Name{al-Bīrūnī} opere excerptis ab \Name{Abū} \Name{’l-fidā’}. Urbium in \textit{Tāǵ} memoratarum, 61, seu dimidia fere pars, desunt apud Naṣīr ad-dīn, qui tamen 168 habet loca in \textit{Tāǵ} omissa. Locorum Africae occidentalis et Hispaniae novem exhibet Naṣīr ad-dīn, scilicet Sūs, Tāhart superiorem, Tāhart inferiorem, Siǵilmāsah, Fās, al-Qayrawān, al-Mahdiyyah, Tripolim, Cordubam; quarum priores quatuor liber \textit{Tāǵ} neglexit, ex illis regionibus memorans Silves, Santarem, Tanger, Fās, Ghānah, Sabtah (Ceuta), Sevilla, Málaga, Cordubam, Almeria, Grenada, Toletum, Murcia, Zaragoza, Valencia, Biǵāyah (Bougie), Tūnis, al-Qayrawān, al-Mahdiyyah, Kūkawa (\AR{كوكو}), Qābes, Tripolim. Ex Persica provincia Ādharbayǵān decem urbes \Name{Naṣīr ad-dīn} adducit, nempe Salamās, Marand, Siyāh-kūh, Awǵān, Khuwayy, Nakhčewān, Tebrīz, Urmiyah, Marāghah, Ardebīl; nullam vero liber \textit{Tāǵ}, ne Marāghah quidem! — Praeterea omnino numeri in libro \textit{Tāǵ} discrepant a numeris quos \Name{Aboul Hhassan}\PrNote{4}{XIV}{Qui p. 202 sqq. latitudines 135 urbium, p. 315 sqq. longitudines 131 refert; 41 latitudines ex sua caelesti observatione. — Collectae etiam apud \Name{Lelewel}, Atlas, p. 6-7 (consid. generales t. I, Cartes de géogr., p. 134–41).} et \Name{Ibn Sa‘īd al-Maghrabī}\PrNote{5}{XIV}{Abū ’l-ḥasan Nūṛ ad-dīn ‘Alī ibn Mūsà ibn Muḥammad ibn Sa‘īd, Hispanus, mortuus anno 685 (inc. 26 Febr. 1286) aut, iuxta alios, 673 (inc. 6 Iul. 1274), post multas Orientis terras peragratas. De eo \Name{Suter}, p. 219 (adn. 77); \Name{Brockelmann}, I, 336-37; \Name{Reinaud}, \textit{Introd. générale à la Géogr. d’Aboulféda}, p. \textsc{cxli}-\textsc{cxliii} et \textsc{cccxvi}-\textsc{cccxix}. Longitudines et latitudines 223 urbium ad eius fidem praebet \Name{Abū ’l-fidā’}, etiam a \Name{Lelewel} collectas (Atlas, p. 11-12, et considerationes generales, t. I, Cartes de géogr., p. 123-28). } statuerunt; vetustiorem duobus his scriptoribus fontem auctor adhibuit. — Prudentius igitur est nomen in codice scriptum non emendare, librumque \textit{patri} illius noti Yaḥyà tribuere. At si \Name{Suteri} coniectura vera esset, Yaḥyà librum confecisset ante quam ex Hispania se in Persiam contulisset.

\LHang \Nal{XV}\textit{Tetrabibli versio Arabica}, est versio a \Name{Ḥunayn ibn Isḥāq} facta et a \Name{Thābit ibn} \Name{Qurrah} recognita, cod. Bibliothecae Laurentianae « Orient. 352 » (nr. 314 in catalogo \Name{Assemani}), 235 foliis undenarum linearum constans perperam ordine Europaeo numeratis, forma oblonga in–12\textsuperscript{o}; scriptura naskhī ad ta‘līq vergenti exaratus; in ultimis foliis puncta diacritica omittens. Ignotus librarius codicem absolvit nocte diei Iovis 15 rabī‘ I 893, i. e. nocte diei Mercurii 27 Februarii 1488. — Inc. f. 235,r.: \AR{كتاب الاربع مقالات في الاحكام لبطليموس القلوذي ترجمة حنين بن اسحق اصلاح ثابت بن قرة الحراني ، جمل ما في المقالة الاولى من هذا الكتاب في القضاء من النجوم على الحوادث}. Indice capitum primi libri absoluto, ita pergit f. 233,v.: \AR{المقالة الاولى من كتاب بطليموس في القضاء من النجوم على الحوادث ، الباب الاول في صدر الكتاب ، قال بطليموس ان الامور التي بها تكون تقدمة المعرفة الماخوذة من علم النجوم يا سوري اعظمها واجلها قدرا شيئان احدهما وهو المقدم منهما في المرتبة وفي القوة العلم الذي بـــه يدرك اشكال الشمس والقمر والكواكب الخمسة التي تحدث لهـــا بسبب حركتها اذا قيس بعضها الى بعض واذا قيست الى الارض}.

\LIn Omnium vulgatissima; ex collatione enim cum codice Laurentiano invenio certissime hanc versionem secutos esse \Name{‘Alī ibn Riḍwān} (Haly Heben Rodan) in commentario suo, \Name{al-Hamdānī} (\textit{Geogr. der arab. Halbinsel}, ed. D. H. Müller, p. 28–44) in exscribendo toto fere tertio capite libri II (\Gr{περὶ τῆς τῶν χωρῶν πρὸς τὰ τρίγωνα καὶ τοὺς ἀστέρας συνοικειώ}- \Gr{σεως}), et \Name{Platonem Tiburtinum} in versione Latina sua conficienda. Aliquantulum diversa ab excerptis e Tetrabiblo \textit{Berolinensibus}, de quibus t. I, p. \textsc{xx}–\textsc{xxiii} egi; tamen quae \Name{Ahlwardt} refert haud sufficiunt ad iudicium certum ferendum.

\LHang \Name{Ulugh Beg} = eius catalogus stellarum fixarum, iuxta editionem alteram \Name{Th. Hyde}, de qua t. II, p. 284, n. 1.

\Nal{XVI}Pag. \textsc{xi}, lin. 17: melius \textit{muliere natura aspera}; cfr. \textit{Glossarium} ad \Name{Ṭabarī}, p. \textsc{ccxxxi}.

\textsc{xvii}, n. 1, lin. 3 a f.: pro \textsc{xiv} l. \textsc{xiii}.

\textsc{xvii}, n. 3: pro \textit{Princeton} l. \textit{New Haven}.

\LHang \textsc{xxv} et \textsc{xlix}: Incertam, dum scribebam, quaestionem de auctore et anno versionis \textit{Planisphaerii} Ptolemaei ex Arabico, nunc tandem definivit A. A. \Name{Björnbo}, \textit{Hermannus Dalmata als Uebersetzer astronomischer Arbeiten} (Biblioth. Mathem., 3. Folge, 4. Bd., 1903, p. 130–33): praefationis auctor idem est qui libri interpres, scilicet \Name{Hermannus Dalmata} vel \Name{Secundus}; annus quo versio facta, 1143.

\LHang \textsc{xxvi}: Teste \Name{Fr. Boll}, \textit{Sphaera}, p. 421, Latina versio libri \Name{Shādhān} exstat etiam pulcherrimo codice Monacensi Clm. 826 (fol. 24,v.–33,r.) et Brussellensi nr. 1464. — Iuxta catalogum \Name{Rieu}, p. 624,\textit{a}, nr. 1348, liber ignoti auctoris de astrologia, 7 tractatus (\textit{maqālāt}) complectens ac Musaeo Britannico asservatus, fontibus suis adnumerat \AR{ابـــو معشر البلخي من المدخل الكبير ]و[من مذاكرته مع سادار مي بحر}, cuius ultima verba non ex \AR{شادين بـــن نجران} corrupta sunt ut \Name{Rieu} proposuit, sed ex \AR{شاذان بن بحر}; ergo: « \Name{Abū Ma‘shar} al–Balkhī, ex [eius] \textit{Introductorio magno} [et] ex eius \textit{Colloquio} cum \Name{Shādhān ibn} \Name{Baḥr} ». — Locus \Name{Ibn Khaldūn} est p. 293 edit. Berytensis 1879 (faṣl III, cap. LIV).

\LHang \textsc{xxx}, lin. 8–10: Probabile existimat \Name{Suter} (Bibl. Math., 3. F., 5. Bd., 1904, p. 80) nomine \Name{Bethen}, \Name{Bereni} etc. designari \Name{Apollonium Thyaneum}. Eo res mihi valde incerta quod Apollonii scripta, ab Arabibus memorata aut Arabice et Latine adhuc exstantia, materiem haud paucum diversam pertractant.

\textsc{xxxi}, lin. 1: pro \textit{ad-darīǵan} l. \textit{ad-darīǵān}.

\LHang \textsc{xxxiii}, lin. 13–14: Ut etiam \Name{Suter} litteris me monuit, ignotus adhuc libri \textit{tasṭīḥ aṣ-ṣuwar} auctor est \Name{al-Bīrūnī}, qui hoc opusculum suum recenset in catalogo librorum usque ad annum 427 heg. conscriptorum (in praefat. \Name{Sachau} ad textum \textit{Chronol.}, p. \textsc{xliii}). Libellus dicatus regi al-Malik al-‘Ādil Khuwārizmshāh, i. e. al-Ma’mūn ibn al-Ma’mūn ibn Muḥammad (m. 407 heg.), cui septem annos al-Bīrūnī operam dedit.

\LHang \textsc{xxxvi}, n. 1: Indicia sequens a \Name{Phil. Angelitti} mihi suppeditata, inveni libellum \textit{de motu} \textit{octave spere}, Bononiae 1480 impressum, omnino congruere priori parti ultimi capitis (« de motu octavae sphaerae ») \textit{Theoricarum novarum planetarum} \Name{Georgii Purbachii}\PrNote{2}{XVI}{\textit{Theoricarum nouarum Textus} \Name{Georgii Purbachij} \textit{cum utili ac praeclarissima} \textit{expositione Domini Francisci Capuani de Manfredonia}, Parrhisiis 1515; totum caput p. 53,r.-61,v. — \textit{Theoricae novae Planetarum} \Name{Georgii Purbachii}... \textit{cum expositione d. Ioannis Baptistae Capuani de Manfredonia}, p. 259,v.-268,r. (in opere cui titulus: \textit{Sphaerae tractatus}, Venetiis in aedibus Luceantonii Junte, 1531). — \textit{Eras. Oswaldi Schreckenfuchsii Commentaria in Novas Theoricas Planetarum} \Name{Georgii Purbachij}, Basileae 1556, p. 390-411. }, ex quibus igitur excerptum iudicandum esse. Post ultima libelli Bononiensis verba (« cum autem talis motus accessus et recessus fuerit semicirculo minor equatio erit semper addenda sed cum maior fuerit minuenda »), ita \Name{Purbachius} pergit in Theoricis:\Nal{XVII} « Thebith vero duplicem tantum octavae sphaerae motum inesse dixit ... », ac rationem Thebith suasque in eam considerationes exponit. Eo ipso capite dicit Purbachius se anno 1460 scribere: « Nunc nostro tempore, scilicet anno Domini MCCCCLX, factum est caput Arietis septentrionale fere 66 gradibus a sectione parvi circuli et aequatoris distans ... ». — Albatenii notitiam manifeste e \Name{Gherardi} Theorica sumpserat.

\LHang \textsc{xlviii}, lin. 3-4: Litteris me \Name{Suter} monuit numerum 194 esse delendum, cum eo loco de triangulo obliquangulo agatur; delenda etiam verba « et formulam \Gr{α} ... ».

\textsc{lx}, lin. 18-21: De versionis \textit{Hispanicae} origine nunc vide t. II, p. \textsc{vii}.

\LHang \textsc{lxvi}, lin. 26-27 ita emendentur: \textit{editus, titulo Arabico omisso qui pag. 49 illarum Notices} \textit{occupabat; qua re paginarum numeri hac editione semper 15 sunt meis minores} \textit{pro pag. 16–48 Notices} (= \textit{1-33 extr.}), \textit{16 pro reliquis.}

\LHang \textsc{lxxii} et 163-164: Tabulis \Name{Theonis} (I, 148-155) inspectis, reperi in iis quoque rectas ascensiones signorum manifeste ab initio Capricorni numerari, indeque ipsarum tabularum inscriptionem intelligi: \Gr{ὀρϑὴ σφκῖρα μεσουρ\AcK{}νησις πανταχῇ} « [signorum ascensiones in] sphaera recta, [quae et signorum sunt] culminatio ubicumque [terrarum] ». Graecum igitur exemplum \Name{al-Battānī} prae oculis habuit. — Tabulae ascensionum rectarum graduum eclipticae, a Capricorni initio numeratarum, compluribus exstant libris ut apparet ex \Name{Ahlwardt}, \textit{Verzeichniss der Arab. Hss.}, t. V, nr. 5710, 5758, 5771, 5772, 5798, 5808; colligitur ex nr. 5710, 5758 et 5772, eas a quibusdam serioribus scriptoribus \textit{maṭāli‘ az-zawāl} « ascensiones culminationis », vel (ex nr. 5808) \textit{maṭāli‘ al-qubbah} « ascensiones Fornicis [Terrae] » appellari. — Cfr. etiam \Name{Barhebraei} \textit{Astron.}, p. 170 text., 150 vers.

\LHang \textsc{lxxv} et 266: Alia exempla confusionis Muslimorum in Luna nova cernenda et initio mensis statuendo, apud \Name{Ibn Ǵubayr} (\textit{The travels of ibn Jubair edited by W. Wright}, Leyden 1852), p. 163, 168-70, 172\PrNote{1}{XVII}{Et \Name{Ibn Ǵubayr}, \textit{Viaggio in Ispagna,} \textit{Sicilia, Siria e Palestina, Mesopotamia, Arabia,} \textit{Egitto, trad. da C. Schiaparelli}, Roma 1906, p. 144, 150-152, 154.}. — Iocosi de die dubitationis (\AR{يوم الشك}) versus apud \Name{Abū} \Name{Nuwās}, \textit{al-Fukāhah wa ’l-īlinās fī muǵūn Abī Nuwās}, Kahirae 1316 heg., p. 114.

\LHang \textsc{lxxv} et 272: Alter locus \Name{Abū ’l-‘Alā’}, a \Name{von Kremer} adductus, est \textit{Luzūm} p. 154, lin. 17 ed. Bombay = t. I, p. 390 ed. Kahirensis:
\begin{LBlock}{34.9mm}{40.2mm}
\DL{\mbox{}\rlap{\hspace*{119.93mm}\smash{\makebox[0pt][c]{\AR{ومرآة المنجّم وهي صُغْرَى}}}}\rlap{\hspace*{69.05mm}\smash{\makebox[0pt][c]{\AR{أَرَتْــهُ كلَّ عامرة وقَفْــرِ}}}}}
\end{LBlock}

\noindent « et \textit{mir’āh} astronomi, quamquam admodum parva, ei omnem terram cultam omneque desertum ostendit ». — Tertius locus addendus ex \textit{epistula} secunda\PrNote{2}{XVII}{\textit{The letters of} \Name{Abu ’l-‘Alā} \textit{edited} .... \textit{with translation, notes, indices and biography by} \textit{D. S. Margoliouth}, Oxford 1898, p. 18, ult. lin. textus = \textit{Rasā’il}, Beyrūt 1894, p. 48-49. — Vertit p. 24 vers. \Name{Margoliouth}: « the astrologer's glass ».}, quae ita de lexico quodam dicit: \AR{فقد ناب في كلام العرب الصميم ، مَنابَ مرآة المنجّم في علم التنجيم ، شخصُها ضَئِـــلٌ ملموم ، وفيها القمران والنجوم} « in Arabum sermone puro obtinuit locum, quem in scientia astronomiae \textit{mir’āh} astronomi; cuius [i. e. mir’āh] corpus exiguum in se collectum\PrNote{3}{XVII}{Glossa edit. Beyrūt vocem \AR{ملموم} vix recte \AR{مدور} explicat; \Name{Margoliouth}: « a thin but compact object that contains sun ..... ».}, tamen in ea Sol, Luna, stellae ». — Procul dubio astrolabium; ut etiam ex hoc loco Lexici bibliographici a \Name{Ḥāǵǵī Khalīfah}\PrNote{4}{XVII}{Ed. Flügel, I, 324-25, nr. 815 = ed. Constantinop. (anni 1311 heg.) I, 111.} conscripti elucet: « \textit{aṣṭurlāb} Graeca est vox ... cuius significatio est bilanx Solis, vel, ut alii dicunt, \textit{mir’āh} et \textit{miqyās}\PrNote{5}{XVII}{I e. instrumentum quo aliquid mensuratur.} stellae\PrNote{6}{XVII}{Pro \AR{النجم} habet ed. Constant. \AR{المنجم} « astronomi ». }. Graece \textit{aṣṭurlāfūn} etiam vocatur; \textit{aṣṭur} [\Gr{ἀστήρ}] stellam significat, \Nal{XVIII}\textit{lāfūn} [\Gr{λαβών}] mir’āh ». — Conferendum etiam est septem versuum carmen, homoeoteleuton in -\textit{ūḥ} habens, quo \Name{Kushāǵim} poeta, m. 350 heg. (inc. 19 Febr. 961) astrolabium describit\PrNote{1}{XVIII}{\textit{Dīwān Abī ’l-fatḥ Maḥmūd ibn al-Ḥusayn} \textit{al-ma‘rūf bi} \Name{Kushāǵim}, Beyrūt 1313 heg., p. 29. — \Name{Brockelmann}, I, 85 et \Name{Huart}, p. 101 eum Ibn Kushāǵim vocant; sed in \textit{dīwān}, apud \Name{Ibn Khallikān} (nr. 256 Wüst, 243 Aegyp., s. v. as-Sarī) plerosque alios fontes Kushāǵim. In \textit{Yatīmat ad-dahr} I, 216-220, cum ac sine Ibn.}; optime enim epigramma Abū ’l-‘Alā’ illustrat.

\LIn Monet \Name{Suter}, Bibl. Math., 3. F., 5. Bd., 1904, p. 81, diarium \Name{Valafridi Strabonis}, ad cuius fidem notitia de usu tuborum apud nostrates aevi medii ab hodiernis scriptoribus circumfertur, fictum esse a \Name{P. Marty}; notitiam tamen aliquo historico fundamento inniti, « denn in der Tat existiert im Codex 18 der St. Galler Stiftsbibliothek (aus dem 10. Jahrh.) p. 43 ein Bild eines Mönchs, der auf einem Schemel stehend durch ein langes Fernrohr nach dem Himmel blickt (in Holzschnitt reproduziert in den \textit{Mitteilungen der antiquarischen Gesellschaft zu Zürich} \textbf{19}, 1877) ».

\LHang \textsc{lxxvii}, n. 1: Ex libri initio (\AR{اعلم ان البروج الاثني عشر منها ست ذكور وست اناث}) patet hoc opusculum \Name{Sahl ibn Bishr} asservari, absque auctoris nomine ac false \textit{nawādir al-qaḍā’} inscriptum, in Musaeo Britannico (\textit{Catal.}, p. 197, n. 415 III).

\LHang \textsc{lxxviii} et 297: Usus astrologicus vocum \textit{mumāzaǵah} et \textit{mizāǵ} e sequentibus exemplis patebit. \Name{Abū Ma‘shar}, \textit{Kitāb al-qirānāt} « liber de coniunctionibus [planetarum] »\PrNote{2}{XVIII}{Opus \Name{Albumasar} \textit{de magnis coniunctionibus}, Augustae 1489 etc. impressum, non est \textit{Kitāb al-qirānāt} ut plerumque dicitur (etiam \Name{Suter}, p. 29), sed \textit{Kitāb fīhi ǵumal min dalālāt al-ash-khāṣ al-‘alawiyyah} « liber summam complectens significationum personarum caelestium »; quod agnoverunt \Name{Steinschneider}, \textit{Zur Geschichte der Uebersetzungen aus dem Indischen}, ZDMG., t. XXV, 1871, p. 394-95, et \Name{Loth}, \textit{al-Kindī} p. 271.}, praef.: \AR{فهذه اسطر تتضمن شرح قرانات الكواكب في البروج الاثني عشر وشرح ممازجاتها بالاتصالات بعضها ببعض} « hae lineae complectuntur expositionem coniunctionum planetarum in signis duodecim, et expositionem eorum commixtionum ad invicem per applicationes »\PrNote{3}{XVIII}{Iuxta codicem Bibl. Bodleianae, in \textit{Catal.} \Name{Pusey}, t. II, p. 277,\textit{a} (add. ad nr. 284). }; eodemque libello tabula occurrit (\Name{Pusey}, p. 278,\textit{a}) \AR{يشتمل على شرح اتصالات الكواكب العلوية وممازجاتها الكواكب السفلية} « exhibens expositionem applicationum planetarum superiorum, eorumque commixtiones cum inferioribus ». — Apud \Name{Abū Naṣr al-Qummī}, \textit{al-Bāri‘}, tract. V, cap. I inscribitur: \AR{في افعال الكواكب في الممازجات وذكر طرق الاحكام} « de planetarum effectibus in commixtionibus et expositio rationum iudiciorum [eliciendorum] » (\Name{Ahlwardt}, \textit{Verzeichn.}, t. V, p. 148, nr. 5661). — \Name{At-Tahānawī}, \textit{Dictionary of technical} \textit{terms}, ed. Sprenger, p. 1386 (s. v. \AR{نظر}): \AR{ونظرات القمر تسمى امتزاجات وممازجات القمر} « [quatuor astrologici] aspectus Lunae vocantur Lunae \textit{imtizāǵāt} vel \textit{mumāzaǵāt} ». — \Name{Naṣīr ad-dīn aṭ-Ṭūsī}, \textit{al-mukhtaṣar fī ‘ilm at-tanǵīm}, caput XIII inscriptum habet: \AR{في مزاجات القمر مع الكواكب وانتقالاته} « de Lunae cum planetis commixtionibus deque eius translationibus » (apud \Name{Nicoll}, \textit{Catal. Bibl. Bodleianae}, nr. 301, p. 300,\textit{a}). — \Name{Oloug} \Name{Beg}, p. 119 text., 164 vers. tabulam pollicitur \AR{از براى اتصال قمر با كوكب} « pro Lunae applicationibus ad singulos planetas »; tabula autem (v. vers. p. 164, n. 1) inscribitur \AR{جدول مزاجات قمر بالكواكب} « tabula commixtionum Lunae cum planetis ». — Patet \textit{mumāzaǵah}, rariusque \textit{mizāǵ}, esse applicationes planetarum inter se aut ad Lunam.

\LIn Eodem sensu Graeci vocem \Gr{σύγκρασις} « commixtionem » usurpabant; \Name{Pseudo-Proclus} in \textit{Tetrabiblum}, p. 76, lin. 26 sq.: \Gr{χρὴ τὰς συγκράσεις μὴ μόνον ποιεῖσϑαι τοὺς πλα}- \Gr{νωμένους πρὸς ἀλλήλους λαμβάνοντα, ἀλλὰ καὶ πρὸς τὰ ζῴδια καὶ πρὸς τοὺς ἀπλανεῖς ἀστέρας} \Gr{τοὺς παρανατέλλοντας αὐτοῖς} « oportet ut commixtiones facias non solum planetas respectu \Nal{XIX}planetarum sumens, sed etiam respectu signorum et stellarum fixarum iis coorientium ». \Name{Vettius Valens} caput de influxibus applicationum planetarum ita incipit: \Gr{ὑποτάξωμεν} \Gr{δὲ καὶ τὰς συμπαρουσίας καὶ συγκράσεις ἑκάστου ἀστέρος} (\textit{Catal. codd. astrol. Graec.}, IV, p. 174). In cod. quodam Laurentiano (apud \Name{Boll}, \textit{Sphaera}, p. 10) caput est cui titulus \Gr{ἀνάκρισις ἐκ τῆς τῶν ἀστέρων συγκράσεως περὶ οὗ τις ἐρωτᾶν βούλεται} « ex siderum commixtione id exquirere de quo aliquis interrogare cupit ». Rarius \Gr{μῖξις}, ut in \Name{Palchi} fragmento (\textit{Catal. codd. astrol.}, I, p. 114): \Gr{οὐ μόνον γὰρ τὴν τῶν ε}ʹ \Gr{ἀστέρων καὶ ἡλίου καὶ} \Gr{σελήνης μῖξιν πρὸς ἀλλήλους δεῖ σκοπεῖν, ἀλλὰ καὶ πρὸς τοὺς τῆς αὐτῆς φύσεως κεκοινωνηκότας} \Gr{τῶν ἀπλανῶν}. — Hoc sensu \Name{Firmicus Maternus} « mixturam » adhibet; ed. Kroll, I, 2: « si stellarum \textit{mixturis} mores hominibus coloresque tribuuntur ... »; I, 4: « quid difficilius putes esse ... an inventis stellarum cursibus definire postea quid per omnem terrarum tractum \textit{mixtura} ipsarum radiatioque perficiat? »; ac saepe. — Syriace \textit{mūzāgā} « mixtura »; \Name{Bardesanes} (154-222 Chr.), \textit{Le livre des lois des pays, texte} \textit{syriaque et traduction française par F. Nau}, Paris 1899, p. 18-19 text., 44 vers.: \RtoL{\Wd{SY}{ܩܪ̈ܝܢ} \Wd{SY}{ܠܟ} \Wd{SY}{ܟܬܒ̈ܐ} \Wd{SY}{ܕܟ̈ܠܕܝܐ} \Wd{SY}{ܕܒܒܠ}: \Wd{SY}{ܗ̇ܢܘܢ} \Wd{SY}{ܕܒܗܘܢ} \Wd{SY}{ܟܬܝܒ} \Wd{SY}{ܡܢܐ} \Wd{SY}{ܣܥܪ̈ܝܢ} \Wd{SY}{ܟܘ̈ܟܒܐ} \Wd{SY}{ܒܡ̈ܘܙܓܝܗܘܢ} \Wd{SY}{ܒܒܝܬ} \Wd{SY}{ܝ̈ܠܪܐ} \Wd{SY}{ܕܒ̈ܢܝܢܫܐ}’} « legistine Chaldaeorum Babylonis libros, quibus scriptum inest quid planetae, commixtionibus suis, in nativitates hominum efficiant? ».

\LIn \textit{Mizāǵ} apud astrologos etiam sensu \textit{temperamenti, naturae} singulorum corporum caelestium occurrit; exemplum e \textit{Tetrabiblo} Arabico dedi t. II, p. 290.

\LHang \textsc{lxxviii} et 301: Monet \Name{Suter} (Bibl. Math., 1904, p. 84-85), ut iam \Name{Steinschneider} animadverterat, librum illum \textit{Introductorium Ptolemaei ad artem sphaericam} esse versionem Arabicam \textit{Elementorum Astronomiae} (\Gr{Εἰσαγωγὴ εἰς τὰ φαινόμενα}) quae vulgo \Name{Gemino} (\Gr{Γεμῖνος}) tribuuntur\PrNote{1}{XIX}{Fuit I saec. ante Chr. n. De eius aetate, patria, scriptis fuse disseruit \Name{C. Manitius} (\Name{Gemini} \textit{Elementa astronomiae ad codicum fidem} \textit{recensuit, Germanica interpretatione et commentariis instruxit C. Manitius}, Lipsiae 1898, p. 237-252), demonstrans librum nobis notum nonnisi epitomem esse operis \Gr{ἐξήγησις Γεμίνου τῶν Ποσειδωνίου} \Gr{περὶ μετεώρων}, IV aut V saec. Chr. factam. De \textit{Arabica} versione a \Name{Gherardo Cremonensi} Latine reddita, ita iudicat p. \textsc{xx}: « codex Graecus ab interprete Arabico adhibitus, si cum nostris comparatur, vetustate multo praestantior fuisse putandus est ». }. Locus ab \Name{al-Bīrūnī} adductus occurrit p. 286 ed. Manitius, ex versione Latina quae lacunam textus Graeci I, 9 explet: « et duae conversiones [i. e. tropica] et duae aequalitates fiunt secundum sententiam quidem iudiciorum astrologorum Graecorum in gradibus primis horum signorum, et secundum sententiam quidem Chaldaeorum fiunt in gradibus octavis horum signorum. ... Et non est diversitas inter Graecos et Chaldaeos nisi in divisione signorum, quoniam puncta prima signorum non apud eos simul conveniunt, verum apud Chaldaeos praecedunt 8 gradibus. Est ergo punctum tropici aestivi secundum sententiam quidem Graecorum in parte prima Cancri, et secundum sententiam quidem Chaldaeorum in parte octava eius. Et similiter currit res in reliquis punctis ». Ergo in textu \Name{al-Bīrūnī} a Sachau edito pro \AR{وحُكي} « et [Chaldaei] dicuntur » legendum est \AR{وحَكَى} « et narrat [etiam Ptolemaeus] ».

\LIn Locus ab \Name{al-Mas‘ūdī} adductus est ex \Name{Gemini} XVI, 19 et 21-24 conflatus.

\LIn Ad fidem rerum nuper expositarum emendandus \Name{Fr. Boll}, \textit{Sphaera}, p. 339, n. 5: « die Frage bleibt offen ob sie [Babylonii] die Jahrpunkte in die Mitte der Zeichen oder, wie dies Eudoxos in seinen \textit{kalendarischen} Schriften that, auf den \textit{achten} Grad oder vielmehr Tag gesetzt habe. Das letztere behauptet Albirūni, unter Berufung auf eine bisher nicht gefundene Stelle des Ptolemaios (vgl. Cumont, Textes et monuments de \Nal{XX}Mithra, I, 92, 1). ... Die Astrologenpraxis spricht allerdings dafür, das Eudoxos auch die Einleitung \Gr{κατὰ μέσα τὰ ζῴδια} von den Babyloniern hatte ».

\LHang \textsc{lxxix} et 309, n. 2: \Name{Hermetis} liber, cuius nullum adhuc exemplar cognoscebatur, exstat codice ad Dr. \Name{Griffini} pertinenti, quem t. II, p. 235 memoravi. Incipit: \AR{هذا كتاب هرمس ثلاثة اضعاف\LR{\PrMark{2}} جميع علمــهم وهو الكتاب}\PrText{2}{XX}{Cod. \AR{اصناف}. Phrasis tota reddit Graecum \Gr{Τρισμέγιστος}.} (cod. sine punctis) \AR{المفضَّل\LR{\PrMark{1}} على جميع العلماء بمثل الذي يسمَّى عرض مفتاح النجوم وضعه على تحويل سني العالم ، وانما يُعلم سني العالم اذا دخلت الشمس اول دقيقة من الحمل فانه ينبغي لك تلك الساعة ان تقيم الطالع في درجته ودقيقته حتى لا يخفى عليك من ذلك شيء ثم تقيم الاوتاد الاربعة ايضا في درجاتها ودقائقها}\PrText{1}{XX}{Cod. \AR{المفصل}, superposito litterae \AR{ص‍} signo quod litteram puncto destitutam indicat.}. — Ita explicit: \AR{وقد اسمت لكم كلامي في هذه الصفة التي اضع )اصع \LR{cod.}( عنكم كثرة الكلام والغي اوضحت لكم من انقلاب السنين )السنن \LR{cod.}( على جميــع الابواب من قــولي وكتابي كالذي كان ذلك في الطلوع في تصنيف ابواب الفلك على طبائعها هذا ما اوصيتك به عند منقلب سنة العالم ان شاء الله تعالى ، كمل هذا الكتاب الذي هو كتاب هرمس على منقلب سني العالم وما فيها من القضا وهو من قول الحكيم وكان ترجمة الكتاب في ذي القعدة سنــة خمس وعشرين ومائــة هجرية\LR{\PrMark{3}} وكان الفراغ من نساخة هذا الكتاب نهــار الجمعة المبارك السابع عشر من شهر ربيــع الاول سنة ٧١ والف من الهجرة النبوية\LR{\PrMark{4}}}\PrText{3}{XX}{Si datum hoc est verum, unam antiquissimarum versionum habemus; mense Septembri 743 Chr. factam.}\PrText{4}{XX}{Iuxta astronomicum usum; nam, iuxta civilem, dies XVII rabī‘ prioris est sabbathum 20 Novembris 1660 Chr.}. Liber in capita (\textit{bāb}) haud numerata divisus; diversus a \Name{Hermetis} \textit{philosophi de revolutionibus nativitatum}, duos libros complectenti, ex Arabico verso et impresso cum \Name{Pseudo-Procli} expositione Tetrabibli\PrNote{5}{XX}{\Gr{Εἰς τὴν τετράβιβλον τοῦ Πτολεμαίου ἐξηγήτης} \Gr{ἀνώνυμος}, \textit{In Cl. Ptolemaei Quadripartitum enarrator ignoti nominis, quem tamen} \Name{Proclum} \textit{fuisse quidam existimant. Item} \Gr{Πορφυρίου φιλοσόφου} \Gr{εἰσαγωγὴ εἰς τὴν ἀποτελεσματικὴν τοῦ Πτολεμαίου} \Name{Porphyrii} \textit{philosophi introductio in Ptolemaei opus} \textit{de effectibus astrorum. Praeterea} \Name{Hermetis} \textit{philosophi de revolutionibus nativitatum libri duo,} \textit{incerto interprete.} Basileae 1559. — Occupat Hermes p. 217-279. — Nonnulla de hoc libro, cuius verus auctor videtur Muslimus fuisse, legantur apud \Name{Th.-H.} \Name{Martin}, \textit{Mémoire sur ..... la précession des équinoxes}, p. 449, adn. 1, et \Name{Bouché-Leclercq}. p. 506-507. }. — In fine codicis liber dicitur esse \AR{كتاب عرض مفتاح اسرار نجوم السماء الاول}, cui subsequendus \AR{الكتاب الثاني ]و[هو طول مفتاح اسرار النجوم}. — Uberrimam libri descriptionem ipse Dr. \Name{Griffini} daturus.

\LHang Pag. \textbf{3}, lin. 7-8 (et n. 1): l. « et de longitudine apogei Solis quae simul cum hac [inaequalitate motus] eruitur ». Cfr. t. II, p. 358, s. v. \AR{وضع}.

\LHang \textbf{27},14-15: leg. « si igitur aliquo loco signum \textit{amplius quam} ascensione sua recta ascendit, nadir illius signi eo ipso loco \textit{tantodem minus} quam sua ascensione recta ascendit ».

\textbf{43}, titulo et lin. 9-10: emendentur ut t. II, p. 358, s. v. \AR{وضع} indicavi.

\LHang \textbf{64},4: leg. « est ipsa quantitas [\textit{sinus}] mediae aequationis planetae ». Perperam vox \textit{sinus} omissa in cod. (= t. III, p. 95, lin. 16 \AR{يكون بقدر تعديله الاوسط}) et a Plat. (« est ut eius aequalis aequatio »).

\textbf{67},13: l. \textit{isfandārmadh-māh}.

\LHang \textbf{92-93}: hoc capite \textit{aera Coptorum}, \textit{anni Coptorum} designant annos Aegyptios seu vagos ab aera Dhū-’l-qarnayn numeratos, ut t. II, p. 205 exposui. Emendetur igitur nota 4 pag. 92.

\textbf{115},18: pro 360° l. 270°.

\textbf{125}, n. 1: pro \Gr{ἡ} l. \Gr{ὁ πλόκαμος}.

\LHang \Nal{XXI}\textbf{125}, \textbf{n}. 7 et seqq.: Ut passim \Name{aṣ-Ṣūfī} in opere suo, ita \Name{al-Bīrūnī} in \textit{Chron.}, p. 353-356 text., 355-356 vers., indicat quales stellae catalogi Ptolemaici singulas \textit{stationes lunares} Arabum conficiant; ambo omnino consentiunt, qua re, in hodiernis stellarum nominibus designandis pro singulis stationibus nulla alia incertitudo haberi potest quam quae exsistit in statuenda convenientia nominum Ptolemaicorum cum hodiernis. Ergo, si Bayeri litterae adhibeantur quas \Name{Baily} in edendo catalogo Ptolemaei delegit (cfr. hoc ipso t. II, p. 272-273), pro stationibus in quibus \Name{Ideler} a \Name{Schjellerup} discrepat hae stellae colliguntur:

\LIn \textit{al-buṭayn} = Ptolem. 7\textsuperscript{a}, 8\textsuperscript{a}, 11\textsuperscript{a} Arietis = \Gr{ε, δ, ρ}′ (Schjell. \Gr{ρ}) Arietis.

\LIn \textit{al-haq‘ah} = Ptolem. 1\textsuperscript{a} Orionis = \Gr{λ} Orionis.

\LIn \textit{sa‘d bula‘} = Ptolem. 6\textsuperscript{a}, 7\textsuperscript{a}, 8\textsuperscript{a} Aquarii = \Gr{ν} vel Fl. 13 (Schjell. Fl. 7), \Gr{μ, ε} Aquarii.

\LIn \textit{sa‘d as-su‘ūd} = Ptolem. 4\textsuperscript{a}, 5\textsuperscript{a} Aq., 28\textsuperscript{a} Capric. = \Gr{β, ξ} Aq., \textit{c′} (Schjell. \textit{c}) Capric.

\LIn \textit{al-fargh al-mu’akhkhar} = Ptolem. 1\textsuperscript{a}, 2\textsuperscript{a} Pegasi = Fl. 21 Androm. (Schjell. \Gr{δ} Pegasi), \Gr{γ} Pegasi.

\textbf{143},4, 5: pro \textit{C} l. \textit{B}; cfr. « quadrans » in indice rerum.

\textbf{149}: in titulo adp. F pro \textit{profectione} l. \textit{directione}, ut t. I, p. 325 monui.

\textbf{153}, n. 1: in numeratore fractionis pro — ponendum + crd \textit{q} crd (180° — \textit{p}).

\textbf{157},24: pro \textit{‘Alī ibn Mūsà} l. \textit{‘Alī ibn ‘Īsà}.

\textbf{160}, n. 3: l. (\textit{cfr. p. 157, adn. 4}).

\LHang \textbf{161}, n. 3: Quae de \Name{Euclide} et \textit{eclipticae obliquitate} narrantur, primam originem ducunt ab \Name{Heronis Alexandrini} (I saec. ante Chr.) commentariis in Euclidem. Nam haec apud \Name{an-Nayrīzī}\PrNote{1}{XXI}{\Name{Anaritii} \textit{in decem libros priores Elementorum Euclidis commentarii, ex interpretatione Gherardi Cremonensis, ed. Maximilianus} \textit{Curtze}, Lipsiae 1899, p. 152 (ad IV, 16).} invenio: « In figura sextadecima [libri IV] dixit Yrinus [= Īron, Heron], quod ipsa est, sicut dixit Euclides, que ubilibet est necessaria superioribus spheris. In his enim spheris necessarium est, ut sit in arcu, qui est inter circulum equinoctialem et inter unumquemque duorum circulorum solstitialium, figura habens duodecim [sic! leg.: quindecim] bases, et astrologi dixerunt, scilicet quod arcus, qui est inter circulum equinoctii et inter unum duorum circulorum solstitialium, quod scilicet est arcus unius circulorum, qui transeunt per polos sphere, scilicet polos tocius, \textit{recipit} \textit{figuram duodecim} [sic!] \textit{basium equalium, et ideo Euclides apposuit hanc figuram, ut nihil praetermittatur non probatum} ».

\LIn Similia \Name{Proclus Diadochus} (m. 485 Chr.) narrat\PrNote{2}{XXI}{\Name{Procli-Diadochi} \textit{in primum Euclidis Elementorum librum commentarii ex recognitione Godofredi Friedlein}, Lipsiae 1873, p. 268-69 (= pag. 72 edit. Grynaei).} ad octavam primi libri Euclidis propositionem\PrNote{3}{XXI}{Si duo triangula duo latera duobus lateribus aequalia habeant alterum alteri, et basim basi aequalem, duos angulos etiam qui aequalibus lateribus continentur aequales habebunt. }. Cum enim monuisset octavam etiam absque septimae auxilio demonstrari posse, Euclidem ita defendit: « Haud egregie (\Gr{περιττῶς}), aiunt, ea [septima propositio] ab Elementorum auctore (\Gr{στοιχειωτής}) attexta est; nam si eam solummodo octavae gratia assumpserimus, octava autem etiam sine ea demonstretur, quomodo septima inutilis omnino non apparebit? His [obiurgationibus] ea respondenda sunt quae et antecessores nostri (\Gr{οἱ πρὸ ἡμῶν}) dixerunt: demonstrationem septimae utillimam iis esse qui astronomicis vacent (\Gr{τοῖς τὰ ἀστρονομικὰ δεινοῖς}) in quaestionibus de eclipsibus. Ea enim utentes, dicunt tres ordine eclipses aeque inter se distantes non posse fieri, scilicet ita ut tanto temporis intervallo secunda a prima distet, quanto a secunda tertia\Nal{XXII} ..... Ita rem esse, per septimam propositionem demonstrari. Neque hanc solam pro suscepto [geometrico] operi supervacaneam quidem, at quasi nos ad astronomiam paratos efficientem, elementorum auctorem demonstrare\PrNote{1}{XXII}{\Gr{Καὶ οὐ τοῦτο μόνον τὸν στοιχειωτὴν ὡς πρὸς} \Gr{ἀστρονομίαν ἡμῖν συντελοῦν ὁδοῦ πάρεργον δεικνύναι}.}, sed et multa alia theoremata ac problemata. Ultimam igitur libri quarti, qua latus pentedecagoni circulo inscribit, dicitne quis alia causa auctorem proferre quam ob huius problematis relationem ad astronomiam? \textit{Nam cum circulo per polos transeunti inscribant pentedecagonum, distantiam habent inter polos aequinoctialis et polos zodiaci; distant enim ab alteris latere} \textit{pentedecagoni}\PrNote{2}{XXII}{’\Gr{Εγγράψαντες γὰρ εἰς τὸν διὰ τῶν πόλων κύ}- \Gr{κλον τὸ πεντεκαιδεκάγωνον ἔχουσι τὴν ἀπόστασιν τῶν} \Gr{πόλων τοῦ τε ἰσημερινοῦ καὶ τοῦ ζῳδιακοῦ}. \Gr{πεντεκαιδε}- \Gr{καγωνικὴν γὰρ ἀλλήλων πλευρὰν ἀφεστήκασιν}.}. Elementorum auctor igitur, astronomiam quoque respiciens, multa praemonstranda existimavit ut ad illam etiam disciplinam nos praepararet ».

\LIn Vetusta haec lateris pentedecagoni inscripti comparatio cum quantitate obliquitatis eclipticae. Nam ex \Name{Eudemi} (IV saec. a Chr.) auctoritate \Name{Theon Smyrnaeus} dicit\PrNote{3}{XXII}{\Name{Theonis Smyrnaei} \textit{philosophi Platonici expositio rerum mathematicarum ad legendum Platonem utilium, recensuit Ed. Hiller}, Lipsiae 1878, p. 199 (= ed. Th. H. Martin, p. 324). — Fuit Theon Smyrnaeus circa 130 ante Chr. n.} astronomos qui post Anaximandrum floruissent invenisse « stellas fixas circa axem per polos [aequinoctialis circuli] transeuntem moveri, planetas autem circa axem zodiaci, zodiaco perpendicularem; axem fixarum ab axe planetarum distare latere pentedecagoni, hoc est gradibus 24 » (\Gr{ἀπέχουσι δ’ἀλλήλων ὅ τε τῶν ἀπλανῶν καὶ τῶν πλανωμένων ἄξων} \Gr{πεντεκαιδεκαγώνου πλευρὰν ὅ ἐστι μοῖραι κδ}ʹ). — Item p. 203 (ed. Martin, p. 334): « fiunt 24 gradus ex 360 gradibus totius portio quindecima; nam quindecies 24 fiunt 360. Ob hoc dicimus latere pentedecagoni inscripti sphaerae distare ab invicem duos axes illos, axem scilicet fixarum et axem planetarum ».

\LHang \textbf{167-175}: Geographica his similia apud Niẓām ad-dīn \Name{al-Ḥasan al-Qummī an-Naysābūrī}, \textit{Tafsīr}, Kahirae 1321 heg. (in marg. tafsīr aṭ-Ṭabarī), t. II, p. 76-79, ubi \textit{Qorāni} II, 159 exponit. Commentarius est anno 728 (inc. 16 Nov. 1327) confectus\PrNote{4}{XXII}{De auctore \Name{Suter}, p. 161, nr. 395; magna apud \Name{Brockelmann}, I, 131 ac 191-92 confusio (cfr. ZDMG., L, 1896, 207 et LVII, 1903, 395).}. Parvis adiacentium regionum descriptionibus omissis, quae narrat haec sunt: Exeunt e \textit{Mari Circumdanti} « sinus quatuor, quorum primus, ab occasu si incipiamus, \textit{Sinus Barbaricus}, [ita vocatus] quia fines conficit \textit{Barbarorum Aethiopiae}; longitudo eius ab austro ad boream 160 parasangarum [= 480 milliar.], latitudo 35 [= 105 mill.] ..... — Secundus est \textit{Sinus Ruber}\PrNote{5}{XXII}{Cfr. idem nomen t. I, p. 177, locis ex \Name{Quṭb} \Name{ad-dīn ash-Shīrāzī} et \Name{Qāḍī-zādeh} sumptis. }, cuius longitudo ab austro ad boream 460 paras. [= 1380 mill.], latitudo prope eius finem (\AR{منتهاه}) 60 paras. [= 180 mill.]; inter eius extremitatem (\AR{طرفه}) ac \textit{al-Fusṭāṭ Aegypti} terrestre tridui iter ..... — Tertius est \textit{Sinus Persidis}, cuius longitudo ab austro ad boream 460 paras. [= 1380 mill.], latitudo fere 180 [= 540 mill.] ..... — Quartus est \textit{Sinus Viridis}, figurae triangularis, ab austro ad boream pergens .....; latus eius occidentale 500 paras. [= 1500 mill.] circiter. Ad littora huius lateris sunt regiones \textit{al-Qatā} et \textit{aṣ-Ṣīn}, qua re \textit{Mare aṣ-Ṣīn} vocatur; ad eius angulum vero orientalem [sic], prope Persidis Mare, \textit{Mare Indorum} vocatur ..... — [Ex \textit{Mari Circumdanti}], intrat etiam in terram habitatam, ex occasus parte, sinus magnus, ab austro multas terras \textit{al-Maghrib} tangens, \textit{Nigritiam} prospiciens, ad \textit{Aegyptum} et \textit{Syriam} perveniens; a septentrionibus autem regiones \textit{Hispaniae, al-Ǵalāliqah,} \textit{Slavorum} usque ad \textit{Romanorum} terras ac \textit{Syriam}. Ab eo ramus protenditur, a septentrionibus\Nal{XXIII} \textit{Slavorum} et ad terram \textit{Bulgarorum Muslimorum}\PrNote{1}{XXIII}{Sunt Bulgari ad flumen Volga incolentes, qui circa annum 310 heg. (922-923 Chr.) islāmicam religionem receperant omnes (cfr. \Name{Marquart}, \textit{Osteurop. u. ostasiat. Streifzüge}, p. 25-26, 337)}, qui \textit{Mare Varengorum}\PrNote{2}{XXIII}{Ed. (p. 78) \AR{ورتك}. Nomen non ita infrequens ut t. I, p. 171, n. 6, ad fidem \Name{Abū ’l-fidā’} dixeram; v. \Name{al-Qazwīnī}, ed. Wüstenfeld, t. II, p. 416, \Name{ad-Dimashqī}, p. 19, 21, 182, 193, ac potissimum C. M. \Name{Frähn}, \textit{Ibn Foszlan's und anderer Araber} \textit{Berichte über die Russen älterer Zeit}, St. Petersburg 1823, p. 177-204, qui Arabicos et Persicos de hoc mari testes usque ad XVII saec. Chr. collegit.} appellatur; eius longitudo nota 100 paras. [= 300 mill.], latitudo 33 paras. [= 99 mill.]. Iis regionibus praetergressis, in orientem porrigitur, ultra inaccessos montes terrasque haud habitatas. Alius etiam ramus ab eo divellitur; \textit{Mare Trapezuntis} (\textit{Ṭarābazūn}, edit. \AR{طراترون}) vocatum. — ..... Marium haud coniunctorum \textit{Mari Circumdanti}, maximum est \textit{Mare Ṭabaristān, Ǵīlān, Bāb al-Abwāb, Chazarorum, Ābaskūn} (edit. \AR{البكون}), quae sunt regiones ad eius littora positae, figurae oblongae, ab ortu ad occasum amplius 250 paras. [= 750 mill.] porrectum, ab austro ad boream 200 circiter [= 600 mill.]. — ..... \textit{Indorum Mari} 1370 insulae habitatae et non habitatae inesse dicuntur; quarum insula magna extremo mari, ab ortu \textit{Indiam} prospiciens ac prope \textit{Sinarum} terras, insula \textit{Sarandīb} vocata, circuitum 3000 milliariorum habens; magnis montibus multisque amnibus praedita, ex qua rubini proveniunt. Circa hanc insulam 19 insulae habitatae, urbibus et pagis abundantes. Ex insulis huius maris sunt quoque \textit{Kalah}, a qua stamnum importatur, et \textit{Sarbozah} (edit. \AR{سريرة}) a qua camphora provenit ».

\LIn Parvae discrepantiae in numeris eo ortae quod auctor milliaria fontis suae in numeros rotundos parasangarum convertit.

\LIn Ex descriptione \Name{al-Kharaqī}, quam t. I, p. 169-175 retuli, videtur suam descriptionem marium hausisse \Name{Fakhr ad-dīn ar-Rāzī} (m. 606 heg., 1209 Chr.), \textit{Comm. in} \textit{Qorānum}, Kahirae 1308-10 heg., t. II, p. 69, ita incipientem: « Narrant \Name{al-Ǵayhānī} (ed. \AR{الجبائى}) aliique sapientes in cognitione situs marium ..... ». Hic illic parva omittit quae apud al-Kharaqī leguntur; ut exemplum praebeam, mare \textit{Aylah} ita brevius describit: « ... eius latitudinem 700 milliaria; eius finem esse versus mare qui \textit{Viride} appelletur; in eius extremitate \textit{al-Qolzum} esse, unde nomen mare accepisse; ex oriente eius terram \textit{al-Yemen} et \textit{‘Aden} esse, ab occasu\PrNote{3}{XXIII}{Ita melius quam « ab austro » ut \Name{al-Kharaqī} habet, } \textit{Aethiopiam} ». Recte sinum in extremam Indorum terram progredientem vocat \textit{Sinum Viridem} (\textit{al-khalīǵ al-akhḍar}); cfr. quae t. I, p. 170, adn. 4 dixeram.

\LHang \textbf{175–177}: Iuvat quae ad me \Name{de Goeje} scripsit referre: « Dans ma note sur \Name{Qodāmah} j'ai voulu dire ceci: Dans les mots \AR{المتصل بالبحر الاخضر} la \textit{Mer Verte} ne peut pas être l'Atlantique, mais dans ce qui suit immédiatement ce nom signifie bien certainement cette dernière. J'en conclus que \Name{Qodāmah} avait mal compris sa source. J'aime mieux croire maintenant que le texte de Q. est lacuneux et corrompu, notamment que les mots ..... \AR{والموضع الاخضر} on pris la place d'autres mots (p. ex. de ceux qu'emploie \Name{Ibn Rosteh}), leur propre place étant avant \AR{وهذا البحر الاخضر}, et qu'il y a une lacune après \AR{مائتا ميـل} Quoiqu'il en soit, le passage de \Name{Qodāmah} ne peut pas servir à élucider la question. La solution que vous proposez p. 177 est très ingénieuse, mais elle reste nécessairement incertaine tant que nous n'avons pas d'autre témoignage indépendant que le golfe \textit{d'al-Qolzum} ait eu le nom de \textit{Mer Verte}. La même incertitude plane au-dessus du nom de \AR{البحر الاخير} d'\Name{Ibn Rosteh}. Je ne connais ce dernier nom que dans la \textit{Chronique} \Nal{XXIV}\textit{Samaritaine} (citée par \Name{Juynboll} dans ses notes sur le \textit{Marāṣid}), où il se trouve deux fois p. \AR{١٠} au milieu et p. \AR{٢٢}, l. dern., dans la définition des confins de l'empire israélite projété. Il y semble désigner la Méditerranée, mais peut-être aussi le golfe d'\textit{Aylah}.

\LIn « Mais je ne peux me rallier à la leçon \AR{وعرض طريقه} qui\PrNote{1}{XXIV}{Eandem Plato et interpres Hispanus prae oculis habuerunt; vertunt enim « in parte commeabili » et « enel logar do lo passan ». Nec aliter \Name{al-Kharaqī}, duobus locis.} dans mon opinion est une défiguration de \AR{طرفه} (ou de \AR{طرفيه}). Dans deux des trois passages où l'expression se lit, elle est l'opposé de \AR{عرضـه في الاصل}. Dans le premier passage, celui du \AR{الخليــج البربري} (\Name{Batt.} \AR{٢٦} 5, vers. p. 17, lin. 31), \Name{Ibn Rosteh} et \Name{al-Kharaqī} ont tous les deux \AR{طرفه}. Chez \Name{al-Mas‘ūdī} la leçon \AR{طرفيه} peut être bonne, car — et cela me mène à un autre point de vue — il y a deux extrémités, celle d'Aylah et celle d'al-Qolzum. Cette dernière correspond au \textit{Yam ṣūf}. L'autre extrémité, le golfe d'Aylah ou d'‘Aqabah, est plus proche de la Syrie (\AR{الطرف الادنى}) et appartient géographiquement à la Syrie, comme l'autre à l'Égypte. Cette dernière a pu avoir le nom de \AR{البحر الاخير}. Dans ce cas \AR{الاخضر} d'\Name{al-Battānī} et d'\Name{al-Kharaqī} serait une altération de \AR{الاخير}, ou bien on aura confondu les deux.

\LIn « Le texte d'\Name{al-Kharaqī} est le plus complet, parce qu'il ne parle pas seulement de l'extrémité la plus proche, mais aussi de l'extrémité la plus étroite où se trouve al-Qolzum. Je crois que dans ce texte \AR{الى طرف} doit être lu \AR{الطرف}. On peut suppléer \AR{اعني} d'\Name{Ibn Rosteh} ».

\textbf{189},3: Formula \Name{Ḥabash} est $\sin m = \dfrac{\mathrm{tg}\,\text{\Gr{φ}}\ \mathrm{tg}\,\text{\Gr{δ}}}{R}$. Item \textbf{163},24: $\sin \alpha = \dfrac{\mathrm{tg}\,\text{\Gr{δ}}\ \mathrm{cotg}\,\text{\Gr{ε}}}{R}$.

\textbf{217},21: pro 11″ $\dfrac{12}{299}$ l. 12″ $\dfrac{12}{299}$. — Ibid., n. 5: pro X l. XI.

\LHang \textbf{222},30-37: Quinta ratio est quam astronomi khalifae al-Ma’mūn in \textit{Tabula Probata} adhibuerunt, sicut apparet ex loco quem fortuito \Name{Steinschneider}, \textit{Schriften der Araber} \textit{in hebräischen Handschriften} (ZDMG., XLVII, 1893) p. 355-56 adducit ex V capite libri \textit{Ma‘āriǵ al-fikr al-wahīǵ}, cuius auctor \Name{Muḥammad ibn Abī Bakr al-Fārisī}, posteriore medietato saec. VII heg. (XIII Chr.) scribens\PrNote{2}{XXIV}{Ita \Name{Suter} in \textit{Nachträge}, p. 175, recte quidem, ut alia fortasse occasione demonstrabo. — Notitiae apud \Name{Brockelmann}, I, 474 et II, 214 emendationibus egent. — Alium, qui ignorabatur, librum eiusdem auctoris memoravi hoc t. II p. 235, n. 1.}. Quinque rationes, ait, tabularum aequationis temporis condendarum habentur, quarum prima \Name{Ptolemaei}, quinta a \Name{Yaḥyà ibn Abī Manṣūr} inventa. « Initium, quod is tanquam radicem aequationis temporis statuit, sumpsit ab initio Arietis; nam, cum apogeum Solis observatione anno 199 Iezdegerdis [inc. 28 Apr. 830] in 82° 39′ deprehendisset idemque in opere astronomico suo constituisset, apogeum observatione captum reduxit\PrNote{3}{XXIV}{Leg. \AR{القَهْـقَرَى} quod a \AR{ردّ} pendet.} ad primum diem regni Iezdegerdis; pro quo die longitudo apogei 79° 38′ circiter prodiit. Per hoc apogeum, maxima aequatione Solis sumpta 1° 59′, longitudinem mediam Solis deduxit pro tempore quo in Arietem intrat\PrNote{4}{XXIV}{Pro \RtoL{\Wd{HE}{לנאלהא}} leg. \RtoL{\Wd{HE}{לנזולהא}}; confusio facilis in scriptura Hebraeo-rabbinica. Astronomi persaepe \AR{نزول} cum accus. usurpant, cum de Solis introitu in signa zodiaci agitur; cfr. \Name{Dorn}, \textit{Drei astronomische Instrumente mit arab. Inschriften}, p. 32, n. 1.}, invenitque Solis longitudinem mediam 358° 4′, veram in initio Arietis, ascensiones rectas eius longitudinis\PrNote{5}{XXIV}{Pro \RtoL{\Wd{HE}{מכאנה}} leg. \RtoL{\Wd{HE}{מכאנהא}}; item in fine loci a Steinschneider adducti. } verae 360°. Ergo differentia ascensionis [a long. \Nal{XXV}media] fuit 1° 56′; et quia differentia ad ascensionem spectabat, necesse ei fuit, ad [tempus] verum eruendum, 1° 56′ demere ab ascensionibus Solis veri; deinde differentiam repertam inter ascensiones deminutas et mediam longitudinem Solis dividere\PrNote{1}{XXV}{Pro \RtoL{\Wd{HE}{ויקוומה}} leg. \RtoL{\Wd{HE}{ויקסמה}}.} per 15; divisionis proventum fuit aequatio temporis. — Rei exemplum hoc est, quod\PrNote{2}{XXV}{Pro \RtoL{\Wd{HE}{ביאנא}} leg. \RtoL{\Wd{HE}{באננא}}. } pro anno 634 Iezd. [inc. 9 Ianuarii 1265] longitudinem mediam Solis eruamus ita ut differentia ad longitudinem mediam spectet, apogeo Solis 89° 13′ et maxima Solis aequatione 1° 59′ sumptis; et inveniamus longitudinem mediam Solis in 59° 2′, veram in signo Geminorum ..... ». Sequentia \Name{Steinschneider} non affert.

\LHang \textbf{284-285}: Hae stellarum configurationes cum Sole, nobis inutiles, in astrologia adhibebantur. \Name{Ptolemaeus} ipse in \textit{Tetrab.}, II, 7 (\Gr{περὶ τοῦ γένους τῶν διατιϑεμένων} « de eventuum genere »), ad prognostica ex eclipsibus eruenda de natura rerum quae gentibus, urbibus, regionibus etc. eventurae sint, haec inter alia praecipit: « Fixarum autem stellarum eam assumemus quae cum loco eclipsis ipso maximam habeat consuetudinem, primum ob splendorem in paxillo praecedente (\Gr{ἐπὶ τῆς παροιχομένης κεντρώσεως}), iuxta configurationes modis novem apparentes, quae a nobis in prima Syntaxi [i. e. in \textit{Almagesto}] expositae sunt (\Gr{κατὰ τοὺς διωρισμένους ἡμῖν ἐν τῇ πρώτῃ Συντάξει τῶν ἐννέα τρόπων φαινομένους σχη}- \Gr{ματισμούς}); postea in paxillo ascendentis aut medii Caeli, sequenti locum eclipsis, repertam ..... ».

\LHang \textbf{287}: Locus \Name{al-Qazwīnī} in edit. Wüstenfeld est t. I, p. 18, iisdem servatis lectionibus. Sed procul dubio post \AR{المقالة الثانية} excidit \AR{عشرة}; non enim II, at XII liber \Name{Euclidis} intelligendus, cuius 18\textsuperscript{a} propositio: « sphaerae inter se sunt ratione cubica (\Gr{ἐν τριπλασίονι λόγῳ}) suarum diametrorum ». Hoc theoremate potissimum calculi innituntur.

\LHang \textbf{288} et \textbf{289}: Libri \textit{al-manshūrāt}, qui \Name{Ptolemaeo} tribuitur ab \Name{al-Bīrūnī}, tertiam nunc mentionem, apud \Name{Barhebraeum} absconditam, adducere possum. Elementis \textit{Almagesti} innitens et sphaeris planetarum sibi contiguis consideratis, supputat primo (p. 215-19 text., 188-91 vers.) distantias geocentricas caelestium corporum. Iuxta Ptolemaeum est 1160 radiorum terrestrium minima distantia Solis; ergo maxima Veneris. At iuxta Ptolemaeum ipsum semidiametrus epicycli Veneris 43\textsuperscript{\textit{p}} $\qfrac{1}{6}$ complectitur qualium semidiametrus deferentis 60\textsuperscript{\textit{p}}; excentricitas deferentis respectu Terrae est 1 $\qfrac{1}{4}$ earundem partium; ergo minima Veneris distantia, in sexagesimis semidiametri deferentis, erit
\LCenter{60\textsuperscript{\textit{p}} — (43\textsuperscript{\textit{p}} $\qfrac{1}{6}$ + 1\textsuperscript{\textit{p}} $\qfrac{1}{4}$) = 60\textsuperscript{\textit{p}} — 44\textsuperscript{\textit{p}} 25′ = 15\textsuperscript{\textit{p}} 35′,}

\noindent maxima autem
\LCenter{60\textsuperscript{\textit{p}} + (43\textsuperscript{\textit{p}} $\qfrac{1}{6}$ + 1\textsuperscript{\textit{p}} $\qfrac{1}{4}$) = 60\textsuperscript{\textit{p}} + 44\textsuperscript{\textit{p}} 25′ = 104\textsuperscript{\textit{p}} 25′.}

\noindent Sed vidimus hanc maximam distantiam esse 1160 semidiametrorum terrestrium; ergo
\LCenter{1160 : 104\textsuperscript{\textit{p}} 25′ = dist. minima : 15\textsuperscript{\textit{p}} 35′}
\LCenter{dist. minima = $\dfrac{\text{1160}\times\text{15}^{p}\,\text{35′}}{\text{104}^{p}\,\text{25}}$ = 174 semidiam. terrestres,}

\noindent quae etiam erit maxima distantia Mercurii. — Similibus supputationibus has minimas distantias invenit:
\begin{LBlock}{19.8mm}{17.4mm}
\DL{\mbox{}\rlap{\hspace*{21.80mm}\smash{\rlap{Lunae}}}\rlap{\hspace*{50.80mm}\smash{\rlap{33 $\qfrac{1}{2}$ $\qfrac{1}{20}$}}}\rlap{\hspace*{82.60mm}\smash{\rlap{Soli}}}\rlap{\hspace*{106.50mm}\smash{\rlap{1160}}}\rlap{\hspace*{129.10mm}\smash{\rlap{Saturno}}}\rlap{\hspace*{158.20mm}\smash{\rlap{14259}}}}
\DL{\mbox{}\rlap{\hspace*{21.80mm}\smash{\rlap{Mercurio}}}\rlap{\hspace*{50.80mm}\smash{\rlap{64 $\qfrac{1}{6}$}}}\rlap{\hspace*{82.60mm}\smash{\rlap{Marti}}}\rlap{\hspace*{106.50mm}\smash{\rlap{1260}}}\rlap{\hspace*{129.10mm}\smash{\rlap{Stellis fixis}}}\rlap{\hspace*{158.20mm}\smash{\rlap{19963}}}}
\DL{\mbox{}\rlap{\hspace*{21.80mm}\smash{\rlap{Veneri}}}\rlap{\hspace*{50.80mm}\smash{\rlap{174}}}\rlap{\hspace*{82.60mm}\smash{\rlap{Iovi}}}\rlap{\hspace*{106.50mm}\smash{\rlap{8820}}}}
\end{LBlock}

\LIn Supputat postea (p. 220-222 text. = 191-93 vers.) diametros et moles Lunae et Solis respectu Terrae; innititur propositione \Name{Euclidis}, XII, 18, atque principio quod ratio \Nal{XXVI}semidiametrorum Solis et Lunae sit ut ratio distantiarum geocentricarum. Quoniam Ptolemaeus semidiametrum {☾} invenit 17′ 33″, et mediam distantiam {⊙} 1210 radiorum terrestrium,
\LCenter{semid. {⊙} : 1210 = 17′ 33″ : 64 $\qfrac{1}{6}$}
\LCenter{semid. {⊙} = $\dfrac{\text{17′ 33″}\times\text{1210}}{\text{64 $\qfrac{1}{6}$}}$ = 5 $\qfrac{1}{2}$ semid. Terrae.}

\noindent Cubo facto, reperiuntur
\LCenter{moles Terrae = 39 $\qfrac{1}{4}$ moles Lunae}
\LCenter{moles Solis = 166 $\qfrac{1}{4}$ $\qfrac{1}{8}$ mol. Terrae\PrNote{1}{XXVI}{\Name{Barhebraeus} monet: « Ptolemaeus 170 invenit. Forte quadratum et cubum fecit numeri maioris quam 5 $\qfrac{1}{2}$, nisi in supputando erraverit ».} = 6644 moles Lunae.}

\LIn Sequuntur (p. 222-32 text., 193-200 vers.) supputationes diametrorum et molium quinque planetarum ac inerrantium siderum. Innituntur his diametris [angularibus apparentibus] in distantiis geocentricis mediis\PrNote{2}{XXVI}{Eaedem diametri apud \Name{al-Battānī}; easdem \Name{al-Bīrūnī} exponit ad fidem libri \textit{al-manshūrāt}, additis $\qfrac{1}{20}$ pro fixis primae magnitudinis, $\qfrac{4}{81}$ pro fixis secundae, $\qfrac{5}{109}$ pro fixis tertiae, $\qfrac{1}{24}$ pro fixis quartae, $\qfrac{2}{55}$ pro fixis quintae, $\qfrac{1}{36}$ pro fixis sextae.}:
\begin{LBlock}{35.5mm}{22.4mm}
\DL{\mbox{}\rlap{\hspace*{37.50mm}\smash{\rlap{Mercurii}}}\rlap{\hspace*{62.60mm}\smash{\makebox[0pt][c]{$\dfrac{1}{15}$}}}\rlap{\hspace*{66.30mm}\smash{\rlap{diametri Solis}}}\rlap{\hspace*{105.70mm}\smash{\rlap{Iovis}}}\rlap{\hspace*{130.80mm}\smash{\makebox[0pt][c]{$\dfrac{1}{12}$}}}\rlap{\hspace*{134.60mm}\smash{\rlap{diametri Solis}}}}
\par\vspace{4.42mm}
\DL{\mbox{}\rlap{\hspace*{37.50mm}\smash{\rlap{Veneris}}}\rlap{\hspace*{62.60mm}\smash{\makebox[0pt][c]{$\dfrac{1}{10}$}}}\rlap{\hspace*{74.50mm}\smash{\rlap{»}}}\rlap{\hspace*{88.60mm}\smash{\rlap{»}}}\rlap{\hspace*{105.70mm}\smash{\rlap{Saturni}}}\rlap{\hspace*{130.80mm}\smash{\makebox[0pt][c]{$\dfrac{1}{18}$}}}\rlap{\hspace*{142.90mm}\smash{\rlap{»}}}\rlap{\hspace*{154.70mm}\smash{\rlap{»}}}}
\par\vspace{4.48mm}
\DL{\mbox{}\rlap{\hspace*{37.50mm}\smash{\rlap{Martis}}}\rlap{\hspace*{62.80mm}\smash{\makebox[0pt][c]{$\dfrac{1}{20}$}}}\rlap{\hspace*{74.80mm}\smash{\rlap{»}}}\rlap{\hspace*{89.10mm}\smash{\rlap{»}}}}
\end{LBlock}

\noindent Has diametros affirmat ab \Name{Hipparcho} auxilio triquetri\PrNote{3}{XXVI}{P. 222, l. 7 text., 193 vers. (ubi \Name{Nau} « dioptre »): \textit{b-ōrganōn trayānāy peshḥā}, quod certissime triquetrum designat p. 205 text. (cfr. quae dixi t. I, p. 321-322). Sed \Name{Ptolemaeus}, \textit{Almag.}, V, 14 (ed. Halma, t. I, p. 339), instrumentum quo diametri apparentes Solis et Lunae capiuntur dicit esse « dioptram, praeditam regula quatuor cubitorum, ab Hipparcho descriptam » \Gr{τὴν ὑποδεδειγμένην ὑπὸ τοῦ} \Gr{Ἰππάρχου διὰ τοῦ τετραπήχους κανόνος διόπτραν}. Eo forte \Name{Barhebraeus} in errorem lapsus, quia uni laterum triquetri parva dioptra semper aptatur. — Sed alibi (p. 209 text., 183 vers.), de mensura diametri solaris agens, dioptram recte designat: « Hipparchus ..... instrumentum illud cui duo foramina (\textit{nqābā}) sunt paravit, eoque usus est ». } observatas et a \Name{Ptolemaeo} relatas; postea (p. 224-25 text., 195 vers.) de tribus planetis superioribus ita narrat: « \Name{Hipparchus}, diametros trium superiorum primus determinans, non explicavit in quanam distantia eas observaverit. \Name{Ptolemaeus}, libro \RtoL{\Wd{SY}{ܕܢܣܝܪ̈ܐ}}, putavit id ab eo in distantia media observatum esse; nec a veritate aberravit, cum notum sit in distantia maxima non posse planetas superiores observari ..... ». — Sequuntur diametri lineares et moles eadem ratione supputatae qua apud al-Battānī.

\LIn Titulus libri \Name{Ptolemaei} nuper memorati versus est « du Fruit » a \Name{Nau}, qui \RtoL{\Wd{SY}{ܢܣܝܪ̈ܐ}} putavit corruptum ex Arabico \AR{الثمرة} « fructus », noto nomine \textit{Centiloquii} (\Gr{Καρπός} « fructus ») false \Name{Ptolemaeo} tributi. Sed talis corruptela perdifficilis tam Arabicis quam Syriacis litteris; praeterea quae exponuntur centum aphorismis astrologicis \textit{Centiloquii} toto Caelo differunt a rebus ex libro \RtoL{\Wd{SY}{ܢܣܝܪ̈ܐ}} excerptis. Syriace hoc \textit{ktābā da-nsīrē} significat « librum prismatum »; Arabice \textit{al-manshūrāt} complura designat: « res expansas, explicitas », « res evulgatas », « res serrā divisas vel sectas », « diplomata regia non clausa sigillis », et etiam « prismata », licet hoc sensu plurale \textit{manāshīr} potius adhibeatur. Ea de distantiis magnitudinibusque caelestium corporum sumpsit \Name{Barhebraeus} \Nal{XXVII}ex eodem \textit{Kitāb al-manshūrāt}, ex quo ipsissimas res \Name{al-Bīrūnī} hausit; titulum libri, parum opportune, Syriace vertit « Librum prismatum ».

\LIn Al-Battānī, hoc L capite, et astronomi in adnotationibus meis memorati satis ostendunt apud Arabes IX saec. Chr. pervulgata esse scripta de \textit{distantiis magnitudinibusque} corporum caelestium, praeter notum \Name{Aristarchi} libellum \Gr{περὶ μεγεϑῶν καὶ ἀποστημάτων} \Gr{ἡλίου καὶ σελήνης}. Aliud adducam testimonium ex \textit{Introductorio} quod anno Chr. 849 \Name{Abū} \Name{Ma‘shar}\PrNote{1}{XXVII}{\textit{Introductorium in astronomiam} \Name{Albumasaris Abalachi} \textit{octo continens libros partiales}, Augustae Vindelicorum 1489, lib. IV, cap I, fol. \textit{c7}.r. } scripsit: « Constat enim ex \textit{libris intervallorum celestium corporum} lune circulum quo terre proximus est a terre superficiem .128. miliarium milibus ac vere [sic] .94. miliaribus distare singula miliaria ex ternis cubitorum milibus ». Videtur radium Terrae 3818 milliariorum fecisse, ut \Name{Ibn Rosteh}; tunc minima distantia Lunae in radiis Terrae eadem invenitur quam \Name{al-Farghānī} indicat, nam 128 094 per 3818 divisa fiunt 33.55 seu 33 $\qfrac{1}{2}$ $\qfrac{1}{20}$.

\LHang \textbf{305}, n. 1: pro \textit{adnotator Schaton} l. \textit{adnotator ab Andrea Schatone editus} (\Name{Pauli Alexandrini} \Gr{Εἰσαγωγὴ εἰς τὴν ἀποτελεσματικήν}, \textit{Rudimenta in doctrinam de praedictis} \textit{natalitiis}, Witebergae 1586).
\LFig{\begin{tikzpicture}[x=0.9906pt,y=-0.9906pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (150.24,148.33);
\draw[line width=0.96pt,line join=miter] (91.19,24.13) -- (90.81,24.64) -- (90.42,25.14) -- (90.04,25.64) -- (89.66,26.14) -- (89.29,26.64) -- (88.91,27.14) -- (88.54,27.64) -- (88.17,28.14) -- (87.81,28.64) -- (87.44,29.14) -- (87.08,29.64) -- (86.72,30.14) -- (86.36,30.64) -- (86.01,31.14) -- (85.66,31.64) -- (85.31,32.14) -- (84.96,32.64) -- (84.61,33.14) -- (84.27,33.64) -- (83.93,34.14) -- (83.59,34.64) -- (83.25,35.14) -- (82.92,35.64) -- (82.59,36.14) -- (82.26,36.64) -- (81.93,37.14) -- (81.61,37.64) -- (81.28,38.14) -- (80.96,38.64) -- (80.64,39.14) -- (80.33,39.64) -- (80.01,40.14) -- (79.70,40.64) -- (79.39,41.14) -- (79.08,41.64) -- (78.78,42.14) -- (78.48,42.64) -- (78.18,43.14) -- (77.88,43.64) -- (77.58,44.14) -- (77.29,44.64) -- (76.99,45.14) -- (76.70,45.64) -- (76.42,46.14) -- (76.13,46.64) -- (75.85,47.14) -- (75.57,47.64) -- (75.29,48.14) -- (75.01,48.64) -- (74.73,49.14) -- (74.46,49.64) -- (74.19,50.14) -- (73.92,50.64) -- (73.65,51.14) -- (73.39,51.64) -- (73.13,52.14) -- (72.87,52.64) -- (72.61,53.14) -- (72.35,53.64) -- (72.10,54.14) -- (71.84,54.64) -- (71.59,55.15) -- (71.34,55.65) -- (71.10,56.15) -- (70.85,56.65) -- (70.61,57.15) -- (70.37,57.65) -- (70.13,58.15) -- (69.89,58.65) -- (69.66,59.15) -- (69.43,59.65) -- (69.19,60.15) -- (68.97,60.65) -- (68.74,61.15) -- (68.51,61.65) -- (68.29,62.15) -- (68.07,62.65) -- (67.85,63.15) -- (67.63,63.65) -- (67.42,64.15) -- (67.20,64.65) -- (66.99,65.15) -- (66.78,65.65) -- (66.57,66.15) -- (66.37,66.65) -- (66.16,67.15) -- (65.96,67.65) -- (65.76,68.15) -- (65.56,68.65) -- (65.36,69.15) -- (65.17,69.65) -- (64.97,70.15) -- (64.78,70.65) -- (64.59,71.15) -- (64.40,71.65) -- (64.22,72.15) -- (64.03,72.65) -- (63.85,73.15) -- (63.67,73.65) -- (63.49,74.15) -- (63.31,74.65) -- (63.14,75.15) -- (62.96,75.65) -- (62.79,76.15) -- (62.62,76.65) -- (62.45,77.15) -- (62.28,77.65) -- (62.12,78.15) -- (61.95,78.65) -- (61.79,79.15) -- (61.63,79.65) -- (61.47,80.15) -- (61.31,80.65) -- (61.16,81.15) -- (61.00,81.65) -- (60.85,82.15) -- (60.70,82.65) -- (60.55,83.15) -- (60.41,83.65) -- (60.26,84.15) -- (60.12,84.65) -- (59.97,85.15) -- (59.83,85.65) -- (59.69,86.16) -- (59.55,86.66) -- (59.42,87.16) -- (59.28,87.66) -- (59.15,88.16) -- (59.02,88.66) -- (58.89,89.16) -- (58.76,89.66) -- (58.63,90.16) -- (58.51,90.66) -- (58.38,91.16) -- (58.26,91.66) -- (58.14,92.16) -- (58.02,92.66) -- (57.90,93.16) -- (57.79,93.66) -- (57.67,94.16) -- (57.56,94.66) -- (57.45,95.16) -- (57.34,95.66) -- (57.23,96.16) -- (57.12,96.66) -- (57.01,97.16) -- (56.91,97.66) -- (56.81,98.16) -- (56.70,98.66) -- (56.60,99.16) -- (56.50,99.66) -- (56.41,100.16) -- (56.31,100.66) -- (56.21,101.16) -- (56.12,101.66) -- (56.03,102.16) -- (55.94,102.66) -- (55.85,103.16) -- (55.76,103.66) -- (55.67,104.16) -- (55.59,104.66) -- (55.50,105.16) -- (55.42,105.66) -- (55.34,106.16) -- (55.26,106.66) -- (55.18,107.16) -- (55.10,107.66) -- (55.03,108.16) -- (54.95,108.66) -- (54.88,109.16) -- (54.81,109.66) -- (54.73,110.16) -- (54.66,110.66) -- (54.59,111.16) -- (54.53,111.66) -- (54.46,112.16) -- (54.40,112.66) -- (54.33,113.16) -- (54.27,113.66) -- (54.21,114.16) -- (54.15,114.66) -- (54.09,115.16) -- (54.03,115.66) -- (53.97,116.16) -- (53.92,116.66) -- (53.86,117.17) -- (53.81,117.67) -- (53.76,118.17) -- (53.71,118.67) -- (53.66,119.17) -- (53.61,119.67) -- (53.56,120.17) -- (53.52,120.67) -- (53.47,121.17) -- (53.43,121.67) -- (53.38,122.17) -- (53.34,122.67) -- (53.30,123.17) -- (53.26,123.67) -- (53.22,124.17) -- (53.18,124.67) -- (53.15,125.17) -- (53.11,125.67) -- (53.08,126.17) -- (53.04,126.67) -- (53.01,127.17) -- (52.98,127.67) -- (52.95,128.17) -- (52.92,128.67) -- (52.89,129.17) -- (52.86,129.67) -- (52.84,130.17) -- (52.81,130.67) -- (52.79,131.17) -- (52.76,131.67) -- (52.74,132.17) -- (53.36,132.17) -- (53.99,132.17) -- (54.61,132.18) -- (55.23,132.18) -- (55.86,132.18) -- (56.48,132.19) -- (57.10,132.19) -- (57.73,132.19) -- (58.35,132.19) -- (58.97,132.20) -- (59.60,132.20) -- (60.22,132.20) -- (60.84,132.20) -- (61.47,132.21) -- (62.09,132.21) -- (62.71,132.21) -- (63.33,132.22) -- (63.96,132.22) -- (64.58,132.22) -- (65.20,132.22) -- (65.83,132.23) -- (66.45,132.23) -- (67.07,132.23) -- (67.70,132.23) -- (68.32,132.24) -- (68.94,132.24) -- (69.57,132.24) -- (70.19,132.24) -- (70.81,132.25) -- (71.44,132.25) -- (72.06,132.25) -- (72.68,132.26) -- (73.31,132.26) -- (73.93,132.26) -- (74.55,132.26) -- (75.18,132.27) -- (75.80,132.27) -- (76.42,132.27) -- (77.05,132.27) -- (77.67,132.28) -- (78.29,132.28) -- (78.92,132.28) -- (79.54,132.29) -- (80.16,132.29) -- (80.79,132.29) -- (81.41,132.29) -- (82.03,132.30) -- (82.66,132.30) -- (83.28,132.30) -- (83.90,132.30) -- (84.53,132.31) -- (85.15,132.31) -- (85.77,132.31) -- (86.40,132.31) -- (87.02,132.32) -- (87.64,132.32) -- (88.27,132.32) -- (88.89,132.33) -- (89.51,132.33) -- (90.14,132.33) -- (90.76,132.33) -- (91.38,132.34) -- (92.00,132.34) -- (92.63,132.34) -- (93.25,132.34) -- (93.87,132.35) -- (94.50,132.35) -- (95.12,132.35) -- (95.74,132.36) -- (96.37,132.36) -- (96.99,132.36) -- (97.61,132.36) -- (98.24,132.37) -- (98.86,132.37) -- (99.48,132.37) -- (100.11,132.37) -- (100.73,132.38) -- (101.35,132.38) -- (101.98,132.38) -- (102.60,132.38) -- (103.22,132.39) -- (103.85,132.39) -- (104.47,132.39) -- (105.09,132.40) -- (105.72,132.40) -- (106.34,132.40) -- (106.96,132.40) -- (107.59,132.41) -- (108.21,132.41) -- (108.83,132.41) -- (109.46,132.41) -- (110.08,132.42) -- (110.70,132.42) -- (111.33,132.42) -- (111.95,132.43) -- (112.57,132.43) -- (113.20,132.43) -- (113.82,132.43) -- (114.44,132.44) -- (115.07,132.44) -- (115.69,132.44) -- (116.31,132.44) -- (116.94,132.45) -- (117.56,132.45) -- (118.18,132.45) -- (118.81,132.45) -- (119.43,132.46) -- (120.05,132.46) -- (120.67,132.46) -- (121.30,132.47) -- (121.92,132.47) -- (122.54,132.47) -- (123.17,132.47) -- (123.79,132.48) -- (124.41,132.48) -- (125.04,132.48) -- (125.66,132.48) -- (126.28,132.49) -- (126.91,132.49) -- (126.90,131.99) -- (126.89,131.49) -- (126.88,130.99) -- (126.87,130.48) -- (126.86,129.98) -- (126.85,129.48) -- (126.83,128.98) -- (126.82,128.48) -- (126.80,127.98) -- (126.79,127.47) -- (126.77,126.97) -- (126.75,126.47) -- (126.73,125.97) -- (126.70,125.47) -- (126.68,124.97) -- (126.66,124.46) -- (126.63,123.96) -- (126.61,123.46) -- (126.58,122.96) -- (126.55,122.46) -- (126.52,121.96) -- (126.49,121.45) -- (126.45,120.95) -- (126.42,120.45) -- (126.39,119.95) -- (126.35,119.45) -- (126.31,118.95) -- (126.27,118.44) -- (126.23,117.94) -- (126.19,117.44) -- (126.15,116.94) -- (126.11,116.44) -- (126.06,115.94) -- (126.01,115.43) -- (125.97,114.93) -- (125.92,114.43) -- (125.87,113.93) -- (125.82,113.43) -- (125.76,112.93) -- (125.71,112.42) -- (125.65,111.92) -- (125.60,111.42) -- (125.54,110.92) -- (125.48,110.42) -- (125.42,109.92) -- (125.36,109.41) -- (125.29,108.91) -- (125.23,108.41) -- (125.16,107.91) -- (125.10,107.41) -- (125.03,106.91) -- (124.96,106.40) -- (124.89,105.90) -- (124.81,105.40) -- (124.74,104.90) -- (124.66,104.40) -- (124.59,103.90) -- (124.51,103.39) -- (124.43,102.89) -- (124.35,102.39) -- (124.27,101.89) -- (124.18,101.39) -- (124.10,100.89) -- (124.01,100.38) -- (123.92,99.88) -- (123.83,99.38) -- (123.74,98.88) -- (123.65,98.38) -- (123.56,97.88) -- (123.46,97.37) -- (123.36,96.87) -- (123.26,96.37) -- (123.16,95.87) -- (123.06,95.37) -- (122.96,94.87) -- (122.86,94.37) -- (122.75,93.86) -- (122.64,93.36) -- (122.53,92.86) -- (122.42,92.36) -- (122.31,91.86) -- (122.20,91.36) -- (122.08,90.85) -- (121.97,90.35) -- (121.85,89.85) -- (121.73,89.35) -- (121.61,88.85) -- (121.49,88.35) -- (121.36,87.84) -- (121.24,87.34) -- (121.11,86.84) -- (120.98,86.34) -- (120.85,85.84) -- (120.72,85.34) -- (120.59,84.83) -- (120.45,84.33) -- (120.32,83.83) -- (120.18,83.33) -- (120.04,82.83) -- (119.90,82.33) -- (119.75,81.82) -- (119.61,81.32) -- (119.46,80.82) -- (119.31,80.32) -- (119.16,79.82) -- (119.01,79.32) -- (118.86,78.81) -- (118.71,78.31) -- (118.55,77.81) -- (118.39,77.31) -- (118.23,76.81) -- (118.07,76.31) -- (117.91,75.80) -- (117.74,75.30) -- (117.58,74.80) -- (117.41,74.30) -- (117.24,73.80) -- (117.07,73.30) -- (116.90,72.79) -- (116.72,72.29) -- (116.55,71.79) -- (116.37,71.29) -- (116.19,70.79) -- (116.01,70.29) -- (115.82,69.78) -- (115.64,69.28) -- (115.45,68.78) -- (115.26,68.28) -- (115.07,67.78) -- (114.88,67.28) -- (114.69,66.77) -- (114.49,66.27) -- (114.29,65.77) -- (114.09,65.27) -- (113.89,64.77) -- (113.69,64.27) -- (113.49,63.76) -- (113.28,63.26) -- (113.07,62.76) -- (112.86,62.26) -- (112.65,61.76) -- (112.44,61.26) -- (112.22,60.75) -- (112.00,60.25) -- (111.78,59.75) -- (111.56,59.25) -- (111.34,58.75) -- (111.11,58.25) -- (110.89,57.75) -- (110.66,57.24) -- (110.43,56.74) -- (110.20,56.24) -- (109.96,55.74) -- (109.73,55.24) -- (109.49,54.74) -- (109.25,54.23) -- (109.01,53.73) -- (108.76,53.23) -- (108.52,52.73) -- (108.27,52.23) -- (108.02,51.73) -- (107.77,51.22) -- (107.52,50.72) -- (107.26,50.22) -- (107.01,49.72) -- (106.75,49.22) -- (106.49,48.72) -- (106.22,48.21) -- (105.96,47.71) -- (105.69,47.21) -- (105.42,46.71) -- (105.15,46.21) -- (104.88,45.71) -- (104.60,45.20) -- (104.33,44.70) -- (104.05,44.20) -- (103.77,43.70) -- (103.48,43.20) -- (103.20,42.70) -- (102.91,42.19) -- (102.62,41.69) -- (102.33,41.19) -- (102.04,40.69) -- (101.74,40.19) -- (101.45,39.69) -- (101.15,39.18) -- (100.85,38.68) -- (100.54,38.18) -- (100.24,37.68) -- (99.93,37.18) -- (99.62,36.68) -- (99.31,36.17) -- (99.00,35.67) -- (98.68,35.17) -- (98.36,34.67) -- (98.04,34.17) -- (97.72,33.67) -- (97.40,33.16) -- (97.07,32.66) -- (96.74,32.16) -- (96.41,31.66) -- (96.08,31.16) -- (95.74,30.66) -- (95.41,30.15) -- (95.07,29.65) -- (94.73,29.15) -- (94.38,28.65) -- (94.04,28.15) -- (93.69,27.65) -- (93.34,27.14) -- (92.99,26.64) -- (92.63,26.14) -- (92.28,25.64) -- (91.92,25.14) -- (91.56,24.64) -- cycle;  % the meridians and the equator as one outline, the corners mitred
\draw[line width=1.07pt,line join=round] (61.32,80.62) -- (61.83,80.40) -- (62.33,80.19) -- (62.83,79.97) -- (63.33,79.76) -- (63.83,79.55) -- (64.33,79.35) -- (64.83,79.14) -- (65.33,78.94) -- (65.83,78.74) -- (66.34,78.54) -- (66.84,78.34) -- (67.34,78.15) -- (67.84,77.95) -- (68.34,77.76) -- (68.84,77.57) -- (69.34,77.38) -- (69.84,77.20) -- (70.34,77.01) -- (70.84,76.83) -- (71.35,76.65) -- (71.85,76.47) -- (72.35,76.30) -- (72.85,76.12) -- (73.35,75.95) -- (73.85,75.78) -- (74.35,75.61) -- (74.85,75.44) -- (75.35,75.28) -- (75.85,75.11) -- (76.36,74.95) -- (76.86,74.79) -- (77.36,74.64) -- (77.86,74.48) -- (78.36,74.33) -- (78.86,74.17) -- (79.36,74.02) -- (79.86,73.88) -- (80.36,73.73) -- (80.87,73.58) -- (81.37,73.44) -- (81.87,73.30) -- (82.37,73.16) -- (82.87,73.03) -- (83.37,72.89) -- (83.87,72.76) -- (84.37,72.63) -- (84.87,72.50) -- (85.37,72.37) -- (85.88,72.24) -- (86.38,72.12) -- (86.88,72.00) -- (87.38,71.88) -- (87.88,71.76) -- (88.38,71.64) -- (88.88,71.53) -- (89.38,71.41) -- (89.88,71.30) -- (90.38,71.19) -- (90.89,71.09) -- (91.39,70.98) -- (91.89,70.88) -- (92.39,70.78) -- (92.89,70.68) -- (93.39,70.58) -- (93.89,70.48) -- (94.39,70.39) -- (94.89,70.30) -- (95.39,70.21) -- (95.90,70.12) -- (96.40,70.03) -- (96.90,69.95) -- (97.40,69.86) -- (97.90,69.78) -- (98.40,69.70) -- (98.90,69.63) -- (99.40,69.55) -- (99.90,69.48) -- (100.41,69.41) -- (100.91,69.34) -- (101.41,69.27) -- (101.91,69.20) -- (102.41,69.14) -- (102.91,69.07) -- (103.41,69.01) -- (103.91,68.95) -- (104.41,68.90) -- (104.91,68.84) -- (105.42,68.79) -- (105.92,68.74) -- (106.42,68.69) -- (106.92,68.64) -- (107.42,68.59) -- (107.92,68.55) -- (108.42,68.51) -- (108.92,68.47) -- (109.42,68.43) -- (109.92,68.39) -- (110.43,68.36) -- (110.93,68.32) -- (111.43,68.29) -- (111.93,68.26) -- (112.43,68.23);  % the arc CA
\draw[line width=0.84pt,line join=round] (55.13,107.51) -- (55.63,107.03) -- (56.13,106.55) -- (56.63,106.07) -- (57.13,105.60) -- (57.63,105.13) -- (58.14,104.66) -- (58.64,104.19) -- (59.14,103.73) -- (59.64,103.27) -- (60.14,102.82) -- (60.65,102.37) -- (61.15,101.92) -- (61.65,101.47) -- (62.15,101.03) -- (62.65,100.59) -- (63.16,100.15) -- (63.66,99.71) -- (64.16,99.28) -- (64.66,98.85) -- (65.16,98.43) -- (65.67,98.01) -- (66.17,97.59) -- (66.67,97.17) -- (67.17,96.75) -- (67.67,96.34) -- (68.18,95.93) -- (68.68,95.53) -- (69.18,95.13) -- (69.68,94.73) -- (70.18,94.33) -- (70.69,93.93) -- (71.19,93.54) -- (71.69,93.15) -- (72.19,92.77) -- (72.69,92.38) -- (73.20,92.00) -- (73.70,91.63) -- (74.20,91.25) -- (74.70,90.88) -- (75.20,90.51) -- (75.71,90.14) -- (76.21,89.78) -- (76.71,89.42) -- (77.21,89.06) -- (77.71,88.70) -- (78.22,88.35) -- (78.72,87.99) -- (79.22,87.65) -- (79.72,87.30) -- (80.22,86.96) -- (80.72,86.61) -- (81.23,86.28) -- (81.73,85.94) -- (82.23,85.61) -- (82.73,85.28) -- (83.23,84.95) -- (83.74,84.62) -- (84.24,84.30) -- (84.74,83.98) -- (85.24,83.66) -- (85.74,83.34) -- (86.25,83.03) -- (86.75,82.72) -- (87.25,82.41) -- (87.75,82.10) -- (88.25,81.80) -- (88.76,81.49) -- (89.26,81.19) -- (89.76,80.90) -- (90.26,80.60) -- (90.76,80.31) -- (91.27,80.02) -- (91.77,79.73) -- (92.27,79.44) -- (92.77,79.16) -- (93.27,78.88) -- (93.78,78.60) -- (94.28,78.32) -- (94.78,78.05) -- (95.28,77.78) -- (95.78,77.51) -- (96.29,77.24) -- (96.79,76.97) -- (97.29,76.71) -- (97.79,76.45) -- (98.29,76.19) -- (98.80,75.93) -- (99.30,75.67) -- (99.80,75.42) -- (100.30,75.17) -- (100.80,74.92) -- (101.31,74.67) -- (101.81,74.43) -- (102.31,74.19) -- (102.81,73.95) -- (103.31,73.71) -- (103.81,73.47) -- (104.32,73.23) -- (104.82,73.00) -- (105.32,72.77) -- (105.82,72.54) -- (106.32,72.31) -- (106.83,72.09) -- (107.33,71.87) -- (107.83,71.64) -- (108.33,71.42) -- (108.83,71.21) -- (109.34,70.99) -- (109.84,70.78) -- (110.34,70.56) -- (110.84,70.35) -- (111.34,70.15) -- (111.85,69.94) -- (112.35,69.73) -- (112.85,69.53) -- (113.35,69.33) -- (113.85,69.13) -- (114.36,68.93) -- (114.86,68.73) -- (115.36,68.54);  % the arc BA
\draw[line width=1.31pt,line join=round,line cap=round] (123.32,74.04) -- (123.50,74.46) -- (123.74,74.78) -- (124.01,75.12) -- (124.31,75.42) -- (124.61,75.77) -- (124.86,76.10) -- (125.12,76.52) -- (125.31,76.91) -- (125.49,77.33) -- (125.65,77.70) -- (125.80,78.12) -- (125.95,78.50) -- (126.06,78.94) -- (126.18,79.35) -- (126.27,79.76) -- (126.36,80.16) -- (126.43,80.56) -- (126.49,80.95) -- (126.56,81.42) -- (126.62,81.86) -- (126.66,82.26) -- (126.70,82.69) -- (126.73,83.16) -- (126.76,83.63) -- (126.78,84.04) -- (126.80,84.50) -- (126.80,84.94) -- (126.80,85.35) -- (126.80,85.76) -- (126.80,86.24) -- (126.82,86.70) -- (126.85,87.12) -- (126.90,87.59) -- (126.92,88.02) -- (126.92,88.44) -- (126.92,88.84) -- (126.92,89.24) -- (126.94,89.70) -- (126.96,90.12) -- (127.00,90.59) -- (127.02,91.02) -- (127.04,91.44) -- (127.06,91.84) -- (127.11,92.24) -- (127.19,92.70) -- (127.29,93.12) -- (127.38,93.59) -- (127.46,94.02) -- (127.56,94.44) -- (127.67,94.84) -- (127.80,95.24) -- (127.93,95.70) -- (128.03,96.12) -- (128.13,96.59) -- (128.26,97.02) -- (128.51,97.44) -- (128.80,97.76) -- (129.21,98.08) -- (129.58,98.33) -- (129.96,98.56) -- (130.34,98.78) -- (130.75,99.04) -- (131.14,99.34) -- (131.37,99.68) -- (131.44,100.10) -- (131.33,100.52) -- (131.25,100.99) -- (131.21,101.41) -- (131.18,101.87) -- (131.15,102.34) -- (131.12,102.77) -- (131.09,103.18) -- (131.09,103.61) -- (131.11,104.08) -- (131.12,104.48) -- (131.14,104.95) -- (131.19,105.42) -- (131.22,105.86) -- (131.25,106.26) -- (131.29,106.69) -- (131.34,107.16) -- (131.38,107.63) -- (131.43,108.04) -- (131.50,108.50) -- (131.57,108.94) -- (131.62,109.35) -- (131.70,109.76) -- (131.76,110.16) -- (131.82,110.63) -- (131.89,111.10) -- (131.96,111.54) -- (132.06,111.94) -- (132.12,112.34) -- (132.20,112.74) -- (132.27,113.18) -- (132.33,113.63) -- (132.39,114.02) -- (132.48,114.46) -- (132.58,114.87) -- (132.67,115.34) -- (132.74,115.74) -- (132.84,116.18) -- (132.93,116.63) -- (133.00,117.02) -- (133.06,117.46) -- (133.10,117.87) -- (133.16,118.34) -- (133.19,118.81) -- (133.18,119.26) -- (133.12,119.70) -- (133.02,120.10) -- (132.94,120.54) -- (132.86,120.94) -- (132.78,121.34) -- (132.69,121.74) -- (132.58,122.18) -- (132.43,122.63) -- (132.24,123.02) -- (132.02,123.46) -- (131.79,123.87) -- (131.60,124.26) -- (131.42,124.62) -- (131.36,125.04) -- (131.36,125.10);  % the brace of phi' (the latitude of A)
\draw[line width=1.31pt,line join=round,line cap=round] (52.64,110.46) -- (52.40,110.82) -- (52.20,111.24) -- (51.99,111.62) -- (51.79,112.02) -- (51.62,112.43) -- (51.48,112.88) -- (51.42,113.34) -- (51.39,113.78) -- (51.42,114.24) -- (51.49,114.70) -- (51.58,115.10) -- (51.68,115.51) -- (51.78,115.95) -- (51.86,116.41) -- (51.95,116.86) -- (52.00,117.31) -- (51.95,117.79) -- (51.85,118.26) -- (51.75,118.67) -- (51.63,119.10) -- (51.48,119.48) -- (51.31,119.86) -- (51.12,120.24) -- (50.91,120.62) -- (50.66,121.02) -- (50.43,121.34) -- (50.14,121.67) -- (49.85,122.02) -- (49.64,122.41) -- (49.60,122.86) -- (49.72,123.31) -- (49.84,123.70) -- (49.89,124.18) -- (49.87,124.59) -- (49.83,125.02) -- (49.81,125.48) -- (49.77,125.94) -- (49.69,126.38) -- (49.61,126.79) -- (49.51,127.26) -- (49.42,127.67) -- (49.34,128.10) -- (49.32,128.56) -- (49.33,129.02) -- (49.35,129.46) -- (49.38,129.87) -- (49.44,130.34) -- (49.51,130.74) -- (49.67,131.18) -- (49.91,131.56) -- (50.18,131.86) -- (50.54,132.24) -- (50.84,132.54);  % the brace of phi (the latitude of B)
\node at (89.65,16.43) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.25pt}{8.55pt}{P}};
\node at (122.03,65.57) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.29pt}{8.89pt}{A}};
\node at (52.86,78.83) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.78pt}{8.90pt}{C}};
\node at (46.88,108.29) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.06pt}{7.94pt}{B}};
\node at (89.21,43.30) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{19.55pt}{10.46pt}{λ−λ′}};
\node at (140.16,97.75) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{9.50pt}{14.95pt}{φ′}};
\node at (40.39,125.43) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.89pt}{7.53pt}{φ}};
\node at (86.80,141.79) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{54.30pt}{8.01pt}{aequator}};
\end{tikzpicture}}

\LHang \textbf{318}: Iure monet \Name{Suter} (Bibl. Math. 3. F., 5. Bd., 1904, p. 88) demonstrationem meam esse emendandam. Ex Terrae polo ductis usque ab aequatorem meridianis per urbem datam A et per Mekkah B transeuntibus, coniungantur A et B per arcum circuli maximi qui urbium distantiam metietur; arcus AC circuli maximi quoque describatur perpendicularis ad meridianum \textit{datae urbis}, scilicet linea ortus et occasus; azimuth qiblae erit angulus BAC. In triang. PAB
\LDisp{}{$\text{sin } PAB = \dfrac{\text{sin } PB\ \text{sin } P}{\text{sin } AB} = \dfrac{\text{sin}(\text{\Gr{λ}} - \text{\Gr{λ}}')\,\text{cos \Gr{φ}}}{\text{sin distantiae}}$;}

\noindent et quia PAB = 90° + azimuth
\LDisp{}{$\text{cos azimuth} = \dfrac{\text{sin }(\text{\Gr{λ}} - \text{\Gr{λ}}')\ \text{cos \Gr{φ}}}{\text{sin distantiae}}$,}

\noindent quae formula a mea differt ob \Gr{φ} loco \Gr{φ}′ positum.

\LIn Error ex regula rudiori \Name{al-Battānī} proveniens nonnisi 1°—2° in Syria et Mesopotamia attingit.

Pag. \textbf{5}, ult. lin.: pro \textit{28} l. \textit{23}.

\textbf{22}, col. Solis, ad nr. 10: pro \textit{25″} cod. l. \textit{24″}.

\textbf{22}, col. nodi, ad nr. 21: pro \textit{45″} cod. l. \textit{44″}.

\textbf{23}, col. Solis, ad nr. 3: pro \textit{25″} cod. l. \textit{24″}.

\textbf{23}, col. anom., paenult. lin.: pro \textit{13″} l. \textit{14″}.

\textbf{31},10: pro \textit{monsis} l. \textit{mensis}.

\LHang \textbf{32}, col. dierum, ad nr. 4 pro \textit{50″} l. \textit{40″}; — ad nr. 11 pro \textit{29″} l. \textit{39″}; — ad nr. 19 pro \textit{13″} l. \textit{23″}.

\Nal{XXVIII}\textbf{32},3 a fine: pro \textit{191° 16′} et \textit{348° 44″} l. \textit{190° 56″} et \textit{349° 4″}.

\textbf{35}, nr. 72, latit.: pro codicis \textit{37°} l. \textit{36°} (cfr. t. II, p. 215).

\LHang \textbf{35}, n. ad nr. 77: Urbem \textit{Marw ar-rūdh} eam esse quae hodie Marwčūq seu Marūčāq (apud Persicos scriptores \AR{مروچق} et \AR{مروچاق}) dixeram, ad fidem H. \Name{Rawlinson}, Ch. \Name{Schefer}, V. \Name{Žukovsky}. Sed optimis argumentis \Name{de Goeje}, \Name{Tomaschek}, \Name{Yate} et potissimum V. \Name{Barthold}\PrNote{1}{XXVIII}{\textit{Merverrud}, in Zapiski vostočnago otdjelenija Imperatorskago Russkago archeologičeskago Obščestva, t. XIV, 1902, p. 28-32. } demonstraverunt Marw ar-rūdh extitisse loco nunc Bālā Murghāb appellato. — Ubi nunc Marwčūq probabiliter olim fuit \textit{Qaṣr Ibn Aḥnaf}, quem \Name{al-Muqaddasī} 5 parasangis (29,6 km.) a Marw ar-rūdh collocat; v. G. \Name{Le Strange}, \textit{Description of Persia and Mesopotamia in the year 1340 A. D. from the Nuzhatul-Ḳulūb of Ḥamd–Allah Mustawfī} (Journal of the R. Asiatic Society. London 1902, pag. 757).

\LHang \textbf{35}, n. ad nr. 80: \textit{Binkat} (hodie \textit{Tāshkend}), caput regionis ash-Shāsh, respondere veterum \Gr{Λί}- \Gr{ϑινος πύργος}, error est \Name{al-Bīrūnī}, \textit{India}, p. 149 text. (I, 298 vers.), eo decepti quod nomen Turcicum \textit{Tāshkend} « urbem lapideam » significat, Graecum « turrim lapideam ». Anno 1888 W. \Name{Tomaschek} putavit \Gr{Λίϑινος πύργος} locum fuisse hodie \textit{Ūlūgh-čat} appellatum, ab occasu urbis Kāshghar, ad fluvium Qyzyl-ṣū vel Kāshghar-daryā; sed ostendit J. \Name{Marquart}, \textit{Ērānśahr nach der Geographie des Ps. Moses Xorenacʿi}, Berlin 1901 (Abhand. d. kgl. Ges. d. Wiss. zu Göttingen, philol.-hist. Kl., N. F. Bd. III, nr. 2), p. 155, exstitisse prope \textit{Khotan} (\AR{ختن}) seu \textit{Ilči}, 80° E Gr., in valle fluminis Tarīm.

\textbf{38-53}: Parvas emendationes, auxilio Versionis \textit{Hispanicae} erutas, v. t. II, p. 216-17.

\textbf{39}, lin. 3 notae 114: pro \textit{sud} l. \textit{sed}.

\textbf{40}, n. ad nr. 137: pro \textit{al-Matkh} l. \textit{al-Maṭkh}.

\textbf{41}, n. ad nr. 150: pro \textit{1835} l. \textit{1836}.

\textbf{41}, n. ad nr. 152: pro \textit{37° 53′} l. \textit{36° 53′}.

\textbf{41}, n. ad nr. 155: pro \textit{appellata} l. \textit{appellatam}.

\LHang \textbf{44}, n. ad nr. 189: Exactius erat \textit{ad-Daybul} paulum ab occasu hodiernae Karāčī, duabus parasangis ab ostio occidentali fluminis Mihrān seu Indi quod nunc ostium Pittī vocatur, prope seriorem vicum Lāhurī seu Lārī-bandar: v. \Name{Tomaschek}, \textit{Topographische Erläuterung der Küstenfahrt Nearchs} (Sitzsber. d. phil.–hist. Klasse d. k. Ak. d. Wiss. zu Wien, t. CXXI, 1890), p. 5 et 8 sq.; \Name{Marquart}, \textit{Ērānśahr}, pag. 45.

\LHang \textbf{45}, n. ad nr. 199: Forma \textit{Qiṭisfān} nec Talmūdicae \textit{Aqṭēsifōn}, nec Syriacae \textit{Qṭīsfūn} congruit, nec iis quas frequentant scriptores Arabico-Nestoriani (\AR{قطيسفون} apud \Name{Maris}, \Name{Amri} \textit{et} \Name{Slibae}, \textit{de Patriarchis Nestorianorum commentaria ed. H. Gismondi}, Romae 1896-1899, pars I, Mārī, p. 3 et 5 text.; \AR{اقطسفون} ibid., pars II, ‘Amr et Ṣalībā, p. 8 text.). — Forma \textit{Ṭaysafūn} apud \Name{ad-Dimashqī}, p. 251, quoque..

\LHang \textbf{47}, n. ad nr. 213: Aliud formae \textit{Asdūd} exemplum invenio loco, fontibus Hebraicis hausto, apud \Name{Ḥamzah al-Iṣfahānī}, \textit{Annales}, p. 91, l. 3 a fine (ex libro quem a Finḥās ibn Ṭāṭā al-‘Ibrānī confectum dicit).

\textbf{48}, n. ad nr. 219: pro \textit{V, 15, 1} l. \textit{V, 15, 2}: error in indice ed. Nobbe.

\textbf{49}, n. ad nr. 230: pro \textit{VI, 7, 4} l. \textit{VI, 7, 5}; error in indice ed. Nobbe.

\LHang \textbf{49}, n. ad nr. 231: \Gr{Σήρα μητρόπολις} erat paulum ab austro occasuque urbis Ho-nan-fu; scilicet Lo-yang urbs caput dynastiae Han secundae (annis 25-220 Chr.); v. \Name{Marquart}, p. 155.

\textbf{50}, nr. 238: in long. pro \textit{81°} l. \textit{82°}.

\LHang \Nal{XXIX}\textbf{51}, n. ad nr. 239: Cfr. nunc quoque \Name{de Goeje}, \textit{Mémoire sur les migrations des Tsiganes} \textit{à travers l'Asie}, Leyde 1903, p. 9-12 et 62-63.

\LHang \textbf{52}, n. ad nr. 248: \textit{An-Nīrūn} est nunc Ḥaydarābād (provinciae Sindh), quam incolae etiam hodie Nērūn-kōt appellant, ad sinistram Indi ripam; v. \Name{Marquart}, p. 188-89.

\textbf{60}, in titulo: pro \AR{جزءً} et \AR{وعرف} l. \AR{جزءًا} et \AR{يعرف}.

\textbf{71}, lin. ult., col. V: pro codicis \textit{13° 33′} l. \textit{13° 34′}.

\LHang \textbf{79}, ad nr. 35-37: numeri aequationis Lunae, in codice mendosi, ita restituendi: 2° 40′ \textit{52″} (\AR{نب} pro \AR{يب} 12″), 2° \textit{44′ 57″} (\AR{مد نز} pro \textit{45′ 17″} \AR{مه يز}), 2° 49′ \textit{22″} (pro \textit{42″}).

\textbf{87}: in tabella tertia (inferiore) quaedam emendanda ut indicavi t. II, p. 230.

\LHang \textbf{88}: in terminis eclipsium Solis, ut t. II, p. 209 et 231 monui, pro \AR{قضا يو} \textit{191° 16′} et \AR{سمح مد} \textit{348° 44′} l. \AR{قض نو} \textit{190° 56′} et \AR{سمط د} 349° 4′.

\textbf{89}, ad nr. 18: in port. longinq. pro \textit{1′ 22″} l. \textit{1′ 42″}. — In titulo l. \AR{جدول التقويم}.

\textbf{95}, in titulo: pro cod. \AR{يو لب} \textit{16° 32′} l. \AR{يو لط} \textit{16° 39′}.

\textbf{96}, in titulo: pro cod. \AR{كد} \textit{24°} l. \AR{كد ه} \textit{24° 5′}.

\textbf{97}: parall. long. ad 2\textsuperscript{\textit{h}} Cancri post culm., pro \textit{21′} cod. l. \textit{22′}.

\textbf{101}, in titulo: pro cod. \AR{مح يج} \textit{48° 13′} l. \AR{مح نج} \textit{48° 53′}.

\textbf{116}, ult. lin.: aeq. anom. et centri pro cod. \textit{5° 14′} \AR{يد} l. \textit{5° 15′} \AR{يه}.

\textbf{117},1: aeq. anom. et centri pro \textit{5° 14′} cod. l. \textit{5° 15′}.

\textbf{142–143}: quaedam emendanda iuxta t. II, p. 269, l. 1–3.

\LHang \textbf{144-177}: consulenda semper supplementa t. II, p. 278-83; praeterea emendationes ad nr. 3 Ursae minoris, 15 et 16 Sagittarii, 2 Orionis, 20 (l. 22) Centauri, 3 (l. 4) Piscis australis.

\textbf{182}, n. ad nr. 40: pro \textit{59′} et \textit{39′} l. \textit{59°} et \textit{39°}.

\LHang \textbf{194}: Ptolemaeus Lagus ab \Name{Ibn al-Athīr}, ed. Kahir., I, 126 vocatur \textit{Baṭlīmūs ibn Lāghūs}; ab \Name{Abū ’l-fidā’}, \textit{Annales}, ed. Constantinopolitana, I, 62 (= \textit{Historia anteislamica}, ed. Fleischer, p. 104) « \textit{Baṭlamyūs Sūtīr} (\Gr{σωτήρ}, edd. \AR{سشون}) \textit{ibn Lāghūs} qui et \textit{al-Manṭiqī} appellabatur ».

\LHang \textbf{194–195}: Nomen \textit{Māmā} Syriace brevibus vocalibus (\RtoL{\Wd{SY}{ܡܰܡܰܐ}}) instruitur a \Name{Payne-Smith} in \textit{Thesauro} suo; sed, ut videtur, arbitrium \Name{Assemani} sequens, nam textus ab eo adducti vocalibus carent. Locum ex \Name{Bar ‘Alī} allatum non invenio in edit. G. Hoffmann. Vocales breves (\RtoL{\Wd{SY}{ܡܰܡܰܐ}} et \RtoL{\Wd{SY}{ܡܰܡܰܐܝܰܐ}}) habet quoque M. \Name{Lidzbarski}, \textit{Ephemeris für semitische} \textit{Epigraphik}, t. I, 1900-01, p. 76 et 96; manifeste \Name{Payne-Smith} fretus. — Vocales \textit{longas} ego posui, quas non solum peritissimus iudex \Name{Abū ’l-faraǵ} seu \Name{Barhebraeus} exhibet\PrNote{1}{XXIX}{V. locum Arabicum t. II, p. 195, l. 1-2 adductum, et \textit{Chronicon Syriacum}, ed. Bruns et Kirsch, p. 60 text., 57 vers.: \RtoL{\Wd{SY}{ܐܠܟܣܢܕܪܘܣ} \Wd{SY}{ܩܣܪ} \Wd{SY}{ܒܪ} \Wd{SY}{ܡܐܡܐ}}.}, sed etiam reposcit genuina traditio in nominibus propriis Arabicis \textit{Māmāy} et \textit{Māmāyah} servata (de quibus cfr. quoque M. \Name{Hartmann}, Deutsche Litteraturzeitung, 1901, nr. 17, col. 1046-47).

\LHang \textbf{195}: Genuina nominis forma \textit{Daqyūs} exstat in traditionibus aevi medii de nonnullis Africae boreo–occidentalis urbibus\PrNote{2}{XXIX}{Cfr. de his traditionibus R. \Name{Basset}, \textit{Notes de lexicographie berbère: le dialecte des Beni} \textit{Menacer}, in Journ. Asiatique, VIII série, t. IV, 1884, p. 523-24 n.; A. \Name{Mouliéras}, \textit{Le Maroc inconnu}, Oran-Paris 1895-99, t. I, p. 89 (de urbe Bādis seu Velez de la Gomera).}, quae a Decio imperatore exstructae aut a Septem Dormientibus olim habitatae dicuntur; praeter \Name{Basset}, l. c., cfr. \Name{al–‘Ayyāshī}, \textit{Riḥlah}, Fez 1316 heg., t. I, p. 92 de Lebdah (seu Lepti Magna) urbe, et II, 406-07 de urbe Daqyūs\PrNote{3}{XXIX}{\textit{Taqiyūs} apud vetustiores Arabum scriptores (al-Ya‘qūbī, al-Muqaddasī, Yāqūt, auctor libri al-bayān al-mughrib, al-Edrisī, Ibn Khaldūn; tamen \textit{Daqyūs} apud ‘Abd al-Wāḥid al-Marrākushī); hodie \textit{Daqāsh}, vel, ut vulgo effertur, \textit{Dgāsh} (in mappis Gallicis \textit{Deguèche}), fere 2 km. a boreali ripa Shaṭṭ al-Ǵerīd, 11 km. NE ab urbe Tūzer, 8 km. ESE ab al-Ḥāmmah. Hodierna nominis forma iam apud \Name{ad-Dimashqī} occurrit, cuius editor, locum non agnoscens, perperam \AR{دقاس} in textu p. 238, « Deqàs » in vers. p. 337 impressit. Apud \Name{ash-Shammākhī} (m. 928 heg., 1522 Chr.), \textit{Kitāb as-siyar}, [Kahirae 1301], p. 386, lin. 9, \textit{Taqyūs}. — Mortuus est al-‘Ayyāshī mense dhū ’l-qa‘dah anni 1090 heg. (Decemb. 1679).}. \Nal{XXX}Tribus Daqyūs vocata etiamnunc cum tribu Benī Mnāṣer prope Shershāl (Cherchel) incolit; exstat demum in tractu Algeriensi Daqyūs tanquam nomen viri, memoratum (« Dekious \AR{دقيوس} ») in \textit{Vocabulaire destiné à fixer la transcription en français des noms} \textit{des indigènes}, Alger 1891, p. 118.

\LHang \textbf{195–197}: \textit{Heraclium imperatorem} cum mythico \textit{Hercule} confusum fuisse nunc pro certo habeo. Textus Syriacus VIII saeculi Chr.\PrNote{1}{XXX}{Apud P. \Name{Lagarde}, \textit{Analecta Syriaca}, Lipsiae 1858, p. 201, l. 23.}, quem mihi I. \Name{Guidi} suppeditavit, narrat quo modo purpuram invenisset « Hercules vir sapiens » (\textit{heraqlīs gabrā ḥkīmā}). — Narratio Arabica de \textit{Sibylla} Herculis aut Heraclii filia habetur Gallice versa a R. \Name{Basset}, \textit{Les apocryphes éthiopiens}, fasc. X (Paris 1900), p. 41 sqq., qui etiam \textit{Aethiopicam} redactionem transtulit ibid. p. 27–40 (« Sabēllā filia Ḥĕrqāl, {\Wd{ET}{ሰቤላ} \Wd{ET}{፡} \Wd{ET}{ወለተ} \Wd{ET}{፡} \Wd{ET}{ሕርቃል}}, capitis sapientum urbis Ēfēson »). — Miro autem modo \textit{Hiraql al-ḥakīm} adhibet \Name{ash-Shahrastānī}\PrNote{2}{XXX}{Ed. \textit{Cureton}, p. 296-97 (vers. \textit{Haarbrücker}, II, 137-38); ed. Kahirensis 1317-21 heg., t. III, p. 15-16 (in marg. Ibn Ḥazm).} ad \textit{Heraclitum} philosophum designandum, cuius doctrinas exponit.

\LIn Fabulosa de Heraclio eiusque somnio narratio quam Marraccius adducit, alio etiam opere nuperrime edito eiusdem \Name{Ibn Taymiyyah} occurrit (\textit{al-ǵawāb aṣ-ṣaḥīḥ li man} \textit{baddal dīn al-Masīḥ}, Kahirae 1323 heg., 1905 Chr., t. I, p. 97-98).

\LHang \textbf{201–202}: Nomina latina omnium mensium passim occurrunt apud \Name{Ibn Ǵubayr} ed. Wright (Leyden 1852), ad amussim nominibus codicis Escurialensis quadrantia (excepto \textit{shutanbar}). — Praeterea v. \Name{Muḥammad ibn aṭ-Ṭayyib al-‘Alamī} a me laudatum t. II, pag. 315.

\LHang \textbf{218}, n. 2: recentiores etiam explorationes ruinarum Qal‘at Banī Ḥammād breviter exponit G. \Name{Marçais}, \textit{Revue de l'art musulman en Berbérie} (Revue Africaine, 1906, p. 412-14).

\LHang \textbf{234},6: deleantur verba \textit{nomina intra minimum circulum omittens}. Insunt enim, licet haud paucum depravata. — Lin. 8 l. \AR{قاطاعرقا}.

\textbf{235}, n. 1, lin. 3: l. \textit{sapientis}.

\textbf{291},14: pro \textit{haec quantitates} l. \textit{hae quantitates}.

\textbf{312},24: pro \Gr{ζοδιακῷ} l. \Gr{ζωδιακῷ}.

\textbf{338},6: pro \textit{und} l. \textit{and}.

Pag. \AR{٢١}, lin. 22, forte l. \AR{السّٰنَوِيّ} = \AR{السَّانَوِيّ}. — \AR{٢٦},18, l. \AR{الأَنْدَلُس}. — \AR{٢٨},12, l. \AR{اوقيانس}. — \AR{٣٥}, n. 3, l. addidi ex coniectura. — \AR{٤٢},15, l. \AR{المُعْوَجَّة}. — \AR{٧٣},12, l. \AR{كب} (cod. \AR{كه}) \AR{لط كز} (cfr. t. I, 48). — \AR{٨٣},7, l. \AR{صار ]مركزُه[ مركزَ فلــك البروج} (cfr. I, 54, n. 11). — \AR{٩٥},16, l. \AR{يكون بقدر ]وتــر[ تعديله الاوسط}\Nal{XXXI} (cfr. II, p. \textsc{xx}). — \AR{١١٢},4, l. \AR{حِدَته}. — \AR{١٣٧},1, pro \AR{القمر} l. \AR{سمت القمر}. — \AR{١٦١},3, pro \AR{الشمس} l. \AR{القمر} (cfr. I, 106, n. 5). — \AR{١٨١},18, l. \AR{المتأَخرون}. — \AR{١٨٩},7 post \AR{الفرغ المؤَخّر} inserendum \AR{والرِّشَاء}. — \AR{١٩١},3, l. \AR{او نحوه} (cfr. I, 127, n. 3). — \AR{١٩٨},5, l. \AR{وفي الاقاليم} (cfr. I, 132, n. 3). — \AR{٢٠٢},4 ut monui t. I, p. 316, n. 3, procul dubio post \AR{الذي وصفت لك} nonnulla in cod. et Plat. exciderunt, hoc modo circiter restituenda: \AR{فما كان ٱضربه في ازمان ساعات الجزء التالي}. — \AR{٢١٠},2 pro \AR{فوصفنا} ponendum, ut cod. habet, \AR{واتينا على كلّ ما يحتاج ان يقـدَّم ذكرُهُ بقدر الطاقة فنرى ان نختم في هذا الموضع بوصفنا} (cfr. t. I, p. 321). — \AR{٢١٢}, 13 pro \AR{نحيز . . . حيزًا} codicis, l. \AR{نحُزّ . . . حَزًّا} (ut recte \AR{٢١٢},20 et \AR{٢١٣},10). — \AR{٢١٧},10 l. \AR{خيط الشاقول} (cfr. \AR{٢١٥},12). — \AR{٢٢٤},11, l. \AR{تسيير} (cod. \AR{تسير}). — \AR{٢٢٨}, in titulo probabiliter l. \AR{تاريخ} (cfr. II, 191). — \AR{٢٢٩},4 col. I, l. \AR{ارنبا} (cfr. II, 194). — \AR{٢٣٠},8 col. II et \AR{٢٣١},6, probabiliter l. \AR{صاحب العـــرف} (cfr. II, 19 5–197 et \textsc{xxx}). — \AR{٢٣١},3 a fine, l. \AR{الشُّورَى}. — \AR{٢٥١}, in secunda stella Aurigae, pro \AR{العيوق} l. \AR{العنز}. — \AR{٢٦٤}, n. 2, pro \AR{ذراع} l. \AR{عضد}.

\WidePages\marks\UnMarks{Tabulae}\TabKey{tf-kings}{Reges et khalifae}
\ArHid{227}\ArHid{228}\begin{NTab}{1}{178mm}{S}{000}
\begin{center}In nomine Dei clementis et misericordis.\end{center}
\begin{center}Propitius est Deus aeternamque salutem praestat |domino nostro\\Muḥammad, suo nobili legato, et genti et sociis eius.\end{center}
\begin{center}\small Fol. 154,r.-155,v. = Textus, t. III, p. 228-231.\end{center}
\begin{center}\fbox{\parbox{0.95\textwidth}{\centering\bfseries \AR{جدول تاريخ الملوك اليونانيـة من لدن بختنصر الاول |ومنـه بتاريخ المجسطـي}\\Tabula regum Graecorum [sic] post Bukhtanaṣṣar primum,\\secundum chronologiam Almagesti.}}\end{center}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small
\begin{tabular}{p{43mm}|r|r}
\shortstack{\AR{اسماء الملوك}\\Nomina regum.} & \rotatebox{90}{\shortstack[l]{\AR{عدد ما ملكوا}\\Anni regni.}} & \rotatebox{90}{\shortstack[l]{\AR{مجموع السنين}\\Annor. summa.}} \\ \hline
\hangindent=4mm\hangafter=1 Bukhtanaṣṣar [i. e. Nabonas-\newline sarus] primus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14} \\
\hangindent=4mm\hangafter=1 Nadius. & 2 & 16 \\
\hangindent=4mm\hangafter=1 Chinzerus. & 5 & 21 \\
\hangindent=4mm\hangafter=1 Ilulaeus. & 5 & 26 \\
\hangindent=4mm\hangafter=1 Mardocempadus. & 12 & 38 \\
\hangindent=4mm\hangafter=1 Arceanus. & 5 & 43 \\
\hangindent=4mm\hangafter=1 Ἀβασίλευτος [i. e. interre-\newline gnum] primus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} \\
\hangindent=4mm\hangafter=1 Bilibus. & 3 & 48 \\
\hangindent=4mm\hangafter=1 Aparanadius. & 6 & 54 \\
\hangindent=4mm\hangafter=1 Regebelus. & 1 & 55 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{43mm}|r|r}
\shortstack{\AR{اسماء الملوك}\\Nomina regum.} & \rotatebox{90}{\shortstack[l]{\AR{عدد ما ملكوا}\\Anni regni.}} & \rotatebox{90}{\shortstack[l]{\AR{مجموع السنين}\\Annor. summa.}} \\ \hline
\hangindent=4mm\hangafter=1 Ἀβασίλευτος [i. e. interre-\newline gnum] secundus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{59} \\
\hangindent=4mm\hangafter=1 Mesesimordacus. & 8 & 67 \\
\hangindent=4mm\hangafter=1 Asaridinus. & 13 & 80 \\
\hangindent=4mm\hangafter=1 Saosduchinus. & 20 & 100 \\
\hangindent=4mm\hangafter=1 Ciniladanus. & 22 & 122 \\
\hangindent=4mm\hangafter=1 Bukhtanaṣṣar secundus [i. e.\newline Nabopolassarus]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{143} \\
\hangindent=4mm\hangafter=1 Bukhtanaṣṣar tertius [i. e. Na-\newline bocolassarus], Hierosoly-\newline morum expugnator. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{186} \\
\hangindent=4mm\hangafter=1 Illoarudamus. & 2 & 188 \\
\end{tabular}}\end{minipage}\par\vspace{4mm}
\end{NTab}
\ArHid{229}\ArHid{230}\begin{NTab}{2}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{43mm}|r|r}
\shortstack{Nomina regum.} & \rotatebox{90}{\shortstack[l]{Anni regni.}} & \rotatebox{90}{\shortstack[l]{Annor. summa.}} \\ \hline
\hangindent=4mm\hangafter=1 Belshaṣṣar [i. e. Nericasolas-\newline sarus]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{192} \\
\hangindent=4mm\hangafter=1 Darius Medus [i. e. Nabona-\newline dius]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{209} \\
\hangindent=4mm\hangafter=1 Cyrus. & 9 & 218 \\
\hangindent=4mm\hangafter=1 Cambyses. & 8 & 226 \\
\hangindent=4mm\hangafter=1 Darius. & 36 & 262 \\
\hangindent=4mm\hangafter=1 Akhashwīrus [i. e. Xerxes]. & 21 & 283 \\
\hangindent=4mm\hangafter=1 Arṭakhshast [i. e. Artaxer-\newline xes] prior. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{43}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{326}} \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{43mm}|r|r}
\shortstack{Nomina regum.} & \rotatebox{90}{\shortstack[l]{Anni regni.}} & \rotatebox{90}{\shortstack[l]{Annor. summa.}} \\ \hline
\hangindent=4mm\hangafter=1 Gaius. & 4 & 363 \\
\hangindent=4mm\hangafter=1 Claudius. & 14 & 377 \\
\hangindent=4mm\hangafter=1 Nero. & 14 & 391 \\
\hangindent=4mm\hangafter=1 Vespasianus. & 10 & 401 \\
\hangindent=4mm\hangafter=1 Titus. & 3 & 404 \\
\hangindent=4mm\hangafter=1 Domitianus. & 15 & 419 \\
\hangindent=4mm\hangafter=1 Nerva. & 1 & 420 \\
\end{tabular}}\end{minipage}\par\vspace{4mm}
\end{NTab}
\ArHid{231}\begin{NTab}{3}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{43mm}|r|r}
\shortstack{Nomina regum.} & \rotatebox{90}{\shortstack[l]{Anni regni.}} & \rotatebox{90}{\shortstack[l]{Annor. summa.}} \\ \hline
\hangindent=4mm\hangafter=1 Anastasius. & 27 & 841 \\
\hangindent=4mm\hangafter=1 Iustinus prior. & 9 & 850 \\
\hangindent=4mm\hangafter=1 Iustinianus. & 37 & 887 \\
\hangindent=4mm\hangafter=1 Iustinus posterior. & 14 & 901 \\
\hangindent=4mm\hangafter=1 Tiberius. & 4 & 905 \\
\hangindent=4mm\hangafter=1 Mauricius. & 20 & 925 \\
\hangindent=4mm\hangafter=1 Phocas. & 8 & 933 \\
\hangindent=4mm\hangafter=1 Heraclius sapiens. & 31 & 964 \\
\hangindent=4mm\hangafter=1 Constantinus. & 1 & 965 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{43mm}|r|r}
\shortstack{Nomina regum.} & \rotatebox{90}{\shortstack[l]{Anni regni.}} & \rotatebox{90}{\shortstack[l]{Annor. summa.}} \\ \hline
\hangindent=4mm\hangafter=1 Constantinus. & 27 & 992 \\
\hangindent=4mm\hangafter=1 Leontius. & 16 & 1008 \\
\hangindent=4mm\hangafter=1 Tiberius posterior. & 10 & 1018 \\
\hangindent=4mm\hangafter=1 Iustinianus. & 3 & 1021 \\
\hangindent=4mm\hangafter=1 Philippicus. & 7 & 1028 \\
\hangindent=4mm\hangafter=1 Constantinus. & 6 & 1034 \\
\hangindent=4mm\hangafter=1 Philippicus. & 3 & 1037 \\
\hangindent=4mm\hangafter=1 Anastasius. & 2 & 1039 \\
\hangindent=4mm\hangafter=1 Theodosius. & 1 & 1040 \\
\end{tabular}}\end{minipage}\par\vspace{4mm}
\begin{center}\fbox{\parbox{0.95\textwidth}{\centering\bfseries \AR{جدول ما بين التواريخ}\\Anni qui inter aeras intercesserunt.}}\end{center}
\noindent\begin{tabular}{|p{\dimexpr\textwidth-24mm\relax}|r|}\hline
\hangindent=4mm\hangafter=1 A rege Bukhtanaṣṣar primo usque ad Alexandri Macedonis mortem, anni Aegyptii. & 434 \\
\hangindent=4mm\hangafter=1 Regnavit postea Philippus pater Dhū ’l–qarnayni, et ab eo rege usque ad Augu-\newline stum regem Romanum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{294} \\
\hangindent=4mm\hangafter=1 Ab Augusto Romano rege usque ad Diocletianum, qui est ex regibus Christia-\newline norum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{313} \\
\hangindent=4mm\hangafter=1 A Diocletiano rege usque ad Iulianum Paganum regem. & 77 \\
\hangindent=4mm\hangafter=1 Deinde regnavit Iulianus, rediitque imperium Christianis rege Ioviano. & 2 \\
\hangindent=4mm\hangafter=1 A Diocletiano rege usque ad regem Heraclium, sapientem. & 336 \\
\hangindent=4mm\hangafter=1 Deinde regnaverunt Arabes, et a secessione (\textit{hiǵrah}) Prophetae usque ad Umay-\newline yadarum dynastiam. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} \\
\hangindent=4mm\hangafter=1 Et usque ad tempus quo pervenit imperium ad ‘Abbāsidas et apud eos remansit. & 127 \\
\hline\end{tabular}
\end{NTab}
\ArHid{232}\begin{NTab}{4}{178mm}{S}{000}
\begin{center}\small Fol. 156,r.-157,r. = Textus, t. III, p. 231-234.\end{center}
\begin{center}\fbox{\parbox{0.95\textwidth}{\centering\bfseries \AR{جدول تاريخ الخلفاء من لدن هجرة النبي |صلّى الله عليه وسلّم}\\Chronologia khalifarum a secessione Prophetae, cui Deus propitius est\\et salutem praestat.}}\end{center}
\setlength{\tabcolsep}{2.5pt}\noindent\begin{tabular}{|p{\dimexpr\textwidth-60mm\relax}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|}\hline
\parbox[b]{\dimexpr\textwidth-62mm\relax}{\centering\small\vspace{1mm}\AR{اسماء الخلفاء الراشدين من لدن الهجرة على ان اول يوم من المحرّم الجمعة}\\\AR{والذي يُعمَل عليه في التاريخ الخميس وهذا المحرّم لاوّل سنة الهجرة}\\Nomina khalifarum iustorum a secessione (\textit{hiǵrah}), cum dies Veneris ponatur primus dies mensis muḥarram. Sed in chronologia [astronomorum] a die Iovis incipitur. Pertinet hic muḥarram ad primum hegirae annum.\vspace{1mm}} & \multicolumn{3}{c|}{\parbox[b]{23mm}{\centering\small \AR{ما ملك كل واحد منهم}\\Quot quisque eorum regnaverit tempus.\vspace{1mm}}} & \multicolumn{3}{c|}{\parbox[b]{23mm}{\centering\small \AR{مجموعة السنين}\\Annorum summa.\vspace{1mm}}} \\ \cline{2-7}
 & \rotatebox{90}{\scriptsize\shortstack[l]{\AR{سنون}\\Anni.}} & \rotatebox{90}{\scriptsize\shortstack[l]{\AR{شهور}\\Menses.}} & \rotatebox{90}{\scriptsize\shortstack[l]{\AR{ايام}\\Dies.}} & \rotatebox{90}{\scriptsize\shortstack[l]{\AR{سنون}\\Anni.}} & \rotatebox{90}{\scriptsize\shortstack[l]{\AR{شهور}\\Menses.}} & \rotatebox{90}{\scriptsize\shortstack[l]{\AR{ايام}\\Dies.}} \\ \hline
\hangindent=4mm\hangafter=1 Fuit secessio Prophetae cui est aeterna salus, ab urbe\newline Mekkah ad al–Medīnah primo anno. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} \\
\hline\end{tabular}
\end{NTab}
\ArHid{233}\begin{NTab}{5}{178mm}{S}{000}
\setlength{\tabcolsep}{2.5pt}\noindent\begin{tabular}{|p{\dimexpr\textwidth-60mm\relax}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|}\hline
\parbox[b]{\dimexpr\textwidth-62mm\relax}{\centering\small\vspace{1mm}Nomina khalifarum iustorum.\vspace{1mm}} & \multicolumn{3}{c|}{\parbox[b]{23mm}{\centering\small Quot quisque eorum regnaverit tempus.\vspace{1mm}}} & \multicolumn{3}{c|}{\parbox[b]{23mm}{\centering\small Summa annorum.\vspace{1mm}}} \\ \cline{2-7}
 & \rotatebox{90}{\scriptsize\shortstack[l]{Anni.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Menses.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Dies.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Anni.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Menses.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Dies.}} \\ \hline
\hangindent=4mm\hangafter=1 Deinde pervenit imperium ad stirpem Banū Hāshim. &  &  &  &  &  &  \\
\hangindent=4mm\hangafter=1 Abū ’l–‘Abbās ‘Abd Allāh ibn Muḥammad as–Saffāḥ. & 4 & 8 & 2 & 135 & 11 & 14 \\
\hangindent=4mm\hangafter=1 Et usque ad tempus quo Abū Ǵa‘far khalifa salu-\newline tatus est. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{135} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} \\
\hangindent=4mm\hangafter=1 Abū Ǵa‘far al–Manṣūr ‘Abd Allāh ibn Muḥammad. & 21 & 11 & 8 & 157 & 11 & 6 \\
\hangindent=4mm\hangafter=1 Et usque ad tempus quo pervenit nuntium ad al–\newline –Mahdī. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{157} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} \\
\hline\end{tabular}
\end{NTab}
\ArHid{234}\begin{NTab}{6}{178mm}{S}{000}
\setlength{\tabcolsep}{2.5pt}\noindent\begin{tabular}{|p{\dimexpr\textwidth-60mm\relax}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|>{\raggedleft\arraybackslash}p{5.5mm}|}\hline
\parbox[b]{\dimexpr\textwidth-62mm\relax}{\centering\small\vspace{1mm}Nomina khalifarum iustorum.\vspace{1mm}} & \multicolumn{3}{c|}{\parbox[b]{23mm}{\centering\small Quot quisque eorum regnaverit tempus.\vspace{1mm}}} & \multicolumn{3}{c|}{\parbox[b]{23mm}{\centering\small Summa annorum.\vspace{1mm}}} \\ \cline{2-7}
 & \rotatebox{90}{\scriptsize\shortstack[l]{Anni.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Menses.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Dies.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Anni.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Menses.}} & \rotatebox{90}{\scriptsize\shortstack[l]{Dies.}} \\ \hline
\hangindent=4mm\hangafter=1 Al–Mu‘taḍid bi–llāh Aḥmad ibn al–Muwaffaq. & 9 & 9 & 2 & 288 & 3 & 22 \\
\hangindent=4mm\hangafter=1 Al–Muktafī bi–llāh ‘Alī ibn al–Mu‘taḍid. & 6 & 6 & 4 & 294 & 9 & 26 \\
\hangindent=4mm\hangafter=1 \textit{Al–Muqtadir bi–llāh Ǵa‘far ibn Aḥmad.} & \textit{24} & \textit{11} & \textit{15} & \textit{319} & \textit{3} & \textit{18} \\
\hangindent=4mm\hangafter=1 \textit{Al-Qāhir bi–llāh Muḥammad ibn Aḥmad.} & \textit{1} & \textit{6} & \textit{6} & \textit{320} & \textit{10} & \textit{24} \\
\hangindent=4mm\hangafter=1 \textit{Ar–Rāḍī bi–llāh Muḥammad ibn Ǵa‘far.} & \textit{6} & \textit{10} & \textit{9} & \textit{327} & \textit{9} & \textit{3} \\
\hangindent=4mm\hangafter=1 \textit{Al–Muttaqī li–llāh Ibrāhīm ibn Ǵa‘far.} & \textit{3} & \textit{11} & \textit{4} & \textit{331} & \textit{8} & \textit{7} \\
\hline\end{tabular}
\end{NTab}
\TabKey{tf-signs}{Signa annorum et mensium}
\begin{NTab}{7}{186mm}{S}{000}
\begin{center}{\small f. 157,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}
%
}} &  &  & 18 & 4 & B \\ \cline{1-2}\cline{6-7}
\raggedright al–muḥarram & 0 & 19 & 7 & 30 & \raggedright al–muḥarram & 5 & 19 & 2 &  \\
\raggedright ṣafar & 2 & 20 & 4 & 29 & \raggedright ṣafar & 7 & 20 & 6 &  \\
\raggedright rabī‘ I & 3 & 21 & 1 & 30 & \raggedright rabī‘ I & 1 & 21 & 3 & B \\
\raggedright rabī‘ II & 5 & 22 & 6 & 29 & \raggedright rabī‘ II & 3 & 22 & 1 &  \\
\raggedright ǵumādà I & 6 & 23 & 3 & 30 & \raggedright ǵumādà I & 4 & 23 & 5 &  \\
\raggedright ǵumādà II & 1 & 24 & 7 & 29 & \raggedright ǵumādà II & 6 & 24 & 2 & B \\
\raggedright raǵab & 2 & 25 & 5 & 30 & \raggedright raǵab & 7 & 25 & 7 &  \\
\raggedright sha‘bān & 4 & 26 & 2 & 29 & \raggedright sha‘bān & 2 & 26 & 4 & B \\
\raggedright ramaḍān & 5 & 27 & 7 & 30 & \raggedright ramaḍān & 3 & 27 & 2 &  \\
\raggedright shawwāl & 0 & 28 & 4 & 29 & \raggedright shawwāl & 5 & 28 & 6 &  \\
\raggedright dhū ’l–qa‘dah & 1 & 29 & 1 & 30 & \raggedright dhū ’l–qa‘dah & 6 & 29 & 3 & B \\
\raggedright dhū ’l–ḥiǵǵah & 3 & 30 & 6 & 29 & \raggedright dhū ’l–ḥiǵǵah & 1 & 30 & 1 &  \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{8}{186mm}{S}{000}
\begin{center}{\small f. 158,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.05}
\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}||>{\centering\arraybackslash}p{11mm}||>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|}\hline\hline
\multicolumn{14}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{علامات شهور الروم بتاريخ ذي القرنين المقسوم على كح كح بزيادة سنة}}\\\textbf{Signa mensium Romanorum secundum aeram Dhū ’l-qarnayn,}\\\textbf{quae est per 28 dividenda et uno anno augenda.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو الروم المبسوطة}\\Singuli Romanorum anni.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{ستنبر}\\September.\\Aylūl.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{اكتوبر}\\October.\\Tishrīn I.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{نونبر}\\November.\\Tishrīn II.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{دجنبر}\\December.\\Kānūn I.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{ينير}\\Ianuarius.\\Kānūn II.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{فبرير}\\Februarius.\\Subāṭ.\\28 d.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سطور الكبائس}\\Anni Bisextiles.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{مارس}\\Martius.\\Ādhār.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{ابريل}\\Aprilis.\\Nīsān.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{مايه}\\Maius.\\Ayyār.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{يونيه}\\Iunius.\\Ḥazīrān.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{يليه}\\Iulius.\\Tammūz.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{}c@{}}\AR{اغشت}\\Augustus.\\Āb.\\31 d.\end{tabular}} \\ \hline\hline
1 & 6 & 1 & 4 & 6 & 2 & 5 & 15 & 5 & 1 & 3 & 6 & 1 & 4 \\
2 & 7 & 2 & 5 & 7 & 3 & 6 & 30 & 6 & 2 & 4 & 7 & 2 & 5 \\
3 & 1 & 3 & 6 & 1 & 4 & 7 & 45 & 7 & 3 & 5 & 1 & 3 & 6 \\
4 & 2 & 4 & 7 & 2 & 5 & 1 & B & 2 & 5 & 7 & 3 & 5 & 1 \\
5 & 4 & 6 & 2 & 4 & 7 & 3 & 15 & 3 & 6 & 1 & 4 & 6 & 2 \\
6 & 5 & 7 & 3 & 5 & 1 & 4 & 30 & 4 & 7 & 2 & 5 & 7 & 3 \\
7 & 6 & 1 & 4 & 6 & 2 & 5 & 45 & 5 & 1 & 3 & 6 & 1 & 4 \\
8 & 7 & 2 & 5 & 7 & 3 & 6 & B & 7 & 3 & 5 & 1 & 3 & 6 \\
9 & 2 & 4 & 7 & 2 & 5 & 1 & 15 & 1 & 4 & 6 & 2 & 4 & 7 \\
10 & 3 & 5 & 1 & 3 & 6 & 2 & 30 & 2 & 5 & 7 & 3 & 5 & 1 \\
11 & 4 & 6 & 2 & 4 & 7 & 3 & 45 & 3 & 6 & 1 & 4 & 6 & 2 \\
12 & 5 & 7 & 3 & 5 & 1 & 4 & B & 5 & 1 & 3 & 6 & 1 & 4 \\
13 & 7 & 2 & 5 & 7 & 3 & 6 & 15 & 6 & 2 & 4 & 7 & 2 & 5 \\
14 & 1 & 3 & 6 & 1 & 4 & 7 & 30 & 7 & 3 & 5 & 1 & 3 & 6 \\
15 & 2 & 4 & 7 & 2 & 5 & 1 & 45 & 1 & 4 & 6 & 2 & 4 & 7 \\
16 & 3 & 5 & 1 & 3 & 6 & 2 & B & 3 & 6 & 1 & 4 & 6 & 2 \\
17 & 5 & 7 & 3 & 5 & 1 & 4 & 15 & 4 & 7 & 2 & 5 & 7 & 3 \\
18 & 6 & 1 & 4 & 6 & 2 & 5 & 30 & 5 & 1 & 3 & 6 & 1 & 4 \\
19 & 7 & 2 & 5 & 7 & 3 & 6 & 45 & 6 & 2 & 4 & 7 & 2 & 5 \\
20 & 1 & 3 & 6 & 1 & 4 & 7 & B & 1 & 4 & 6 & 2 & 4 & 7 \\
21 & 3 & 5 & 1 & 3 & 6 & 2 & 15 & 2 & 5 & 7 & 3 & 5 & 1 \\
22 & 4 & 6 & 2 & 4 & 7 & 3 & 30 & 3 & 6 & 1 & 4 & 6 & 2 \\
23 & 5 & 7 & 3 & 5 & 1 & 4 & 45 & 4 & 7 & 2 & 5 & 7 & 3 \\
24 & 6 & 1 & 4 & 6 & 2 & 5 & B & 6 & 2 & 4 & 7 & 2 & 5 \\
25 & 1 & 3 & 6 & 1 & 4 & 7 & 15 & 7 & 3 & 5 & 1 & 3 & 6 \\
26 & 2 & 4 & 7 & 2 & 5 & 1 & 30 & 1 & 4 & 6 & 2 & 4 & 7 \\
27 & 3 & 5 & 1 & 3 & 6 & 2 & 45 & 2 & 5 & 7 & 3 & 5 & 1 \\
28 & 4 & 6 & 2 & 4 & 7 & 3 & B & 4 & 7 & 2 & 5 & 7 & 3 \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-concordance}{Anni Arabici cum Romanis comparati}
\begin{NTab}{9}{182mm}{S}{000}
\begin{center}{\small f. 158,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الاول من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula I ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو الهجرة}\\Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{اسم اول يوم من محرم}\\Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو ذي القرنين}\\Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize \AR{الايام الماضية من الشهر\\الرومي الذي بقع اول\\المحرم فيه}\\Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
1 & 5 & 933 & 15 & tammūz & 31 & 3 & 962 & 23 & āb \\
2 & 2 & 934 & 4 & \hspace{3mm}» & 32 & 7 & 963 & 11 & \hspace{3mm}» \\
3 & 7 & 935 & 23 & ḥazīrān & 33 & 5 & 964 & 1 & \hspace{3mm}» \\
4 & 4 & 936 & 12 & \hspace{3mm}» & 34 & 2 & 965 & 21 & tammūz \\
5 & 1 & 937 & 1 & \hspace{3mm}» & 35 & 6 & 966 & 10 & \hspace{3mm}» \\[1.2mm]
6 & 6 & 938 & 22 & ayyār & 36 & 4 & 967 & 29 & ḥazīrān \\
7 & 3 & 939 & 10 & \hspace{3mm}» & 37 & 1 & 968 & 18 & \hspace{3mm}» \\
8 & 1 & 940 & 30 & nīsān & 38 & 6 & 969 & 8 & \hspace{3mm}» \\
9 & 5 & 941 & 19 & \hspace{3mm}» & 39 & 3 & 970 & 28 & ayyār \\
10 & 2 & 942 & 8 & \hspace{3mm}» & 40 & 7 & 971 & 16 & \hspace{3mm}» \\[1.2mm]
11 & 7 & 943 & 28 & ādhār & 41 & 5 & 972 & 6 & \hspace{3mm}» \\
12 & 4 & 944 & 17 & \hspace{3mm}» & 42 & 2 & 973 & 25 & nīsān \\
13 & 1 & 945 & 6 & \hspace{3mm}» & 43 & 6 & 974 & 14 & \hspace{3mm}» \\
14 & 6 & 946 & 24 & subāṭ & 44 & 4 & 975 & 3 & \hspace{3mm}» \\
15 & 3 & 947 & 13 & \hspace{3mm}» & 45 & 1 & 976 & 23 & ādhār \\[1.2mm]
16 & 7 & 948 & 1 & \hspace{3mm}» & 46 & 5 & 977 & 12 & \hspace{3mm}» \\
17 & 5 & 949 & 22 & kānūn II & 47 & 3 & 978 & 2 & \hspace{3mm}» \\
18 & 2 & 950 & 11 & \hspace{3mm}» & 48 & 7 & 979 & 19 & subāṭ \\
19 & 7 & 951 & 1 & \hspace{3mm}» & 49 & 5 & 980 & 8 & \hspace{3mm}» \\
20 & 4 & 952 & 20 & kānūn I & 50 & 2 & 981 & 28 & kānūn II \\[1.2mm]
21 & 1 & 953 & 9 & \hspace{3mm}» & 51 & 6 & 982 & 17 & \hspace{3mm}» \\
22 & 6 & 954 & 29 & tishrīn II & 52 & 4 & 983 & 7 & \hspace{3mm}» \\
23 & 3 & 955 & 18 & \hspace{3mm}» & 53 & 1 & 984 & 26 & kānūn I \\
24 & 7 & 956 & 6 & \hspace{3mm}» & 54 & 5 & 985 & 15 & \hspace{3mm}» \\
25 & 5 & 957 & 27 & tishrīn I & 55 & 3 & 986 & 5 & \hspace{3mm}» \\[1.2mm]
26 & 2 & 958 & 16 & \hspace{3mm}» & 56 & 7 & 987 & 24 & tishrīn II \\
27 & 7 & 959 & 6 & \hspace{3mm}» & 57 & 5 & 988 & 13 & \hspace{3mm}» \\
28 & 4 & 960 & 24 & aylūl & 58 & 2 & 989 & 2 & \hspace{3mm}» \\
29 & 1 & 961 & 13 & \hspace{3mm}» & 59 & 6 & 990 & 22 & tishrīn I \\
30 & 6 & 962 & 3 & \hspace{3mm}» & 60 & 4 & 991 & 12 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{10}{182mm}{S}{000}
\begin{center}{\small f. 159,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الثاني من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula II ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram}} \\ \hline\hline
61 & 1 & 992 & 31 & aylūl & 91 & 6 & 1021 & 8 & tishrīn II \\
62 & 5 & 993 & 19 & \hspace{3mm}» & 92 & 3 & 1022 & 28 & tishrīn I \\
63 & 3 & 994 & 9 & \hspace{3mm}» & 93 & 1 & 1023 & 18 & \hspace{3mm}» \\
64 & 7 & 994 & 29 & āb & 94 & 5 & 1024 & 6 & \hspace{3mm}» \\
65 & 4 & 995 & 17 & \hspace{3mm}» & 95 & 2 & 1025 & 25 & aylūl \\[1.2mm]
66 & 2 & 996 & 7 & \hspace{3mm}» & 96 & 7 & 1026 & 15 & \hspace{3mm}» \\
67 & 6 & 997 & 27 & tammūz & 97 & 4 & 1027 & 4 & \hspace{3mm}» \\
68 & 4 & 998 & 17 & \hspace{3mm}» & 98 & 2 & 1027 & 24 & āb \\
69 & 1 & 999 & 5 & \hspace{3mm}» & 99 & 6 & 1028 & 13 & \hspace{3mm}» \\
70 & 5 & 1000 & 24 & ḥazīrān & 100 & 3 & 1029 & 2 & \hspace{3mm}» \\[1.2mm]
71 & 3 & 1001 & 14 & \hspace{3mm}» & 101 & 1 & 1030 & 23 & tammūz \\
72 & 7 & 1002 & 3 & \hspace{3mm}» & 102 & 5 & 1031 & 11 & \hspace{3mm}» \\
73 & 4 & 1003 & 22 & ayyār & 103 & 2 & 1032 & 30 & ḥazīrān \\
74 & 2 & 1004 & 12 & \hspace{3mm}» & 104 & 7 & 1033 & 20 & \hspace{3mm}» \\
75 & 6 & 1005 & 1 & \hspace{3mm}» & 105 & 4 & 1034 & 9 & \hspace{3mm}» \\[1.2mm]
76 & 3 & 1006 & 20 & nīsān & 106 & 1 & 1035 & 28 & ayyār \\
77 & 1 & 1007 & 9 & \hspace{3mm}» & 107 & 6 & 1036 & 18 & \hspace{3mm}» \\
78 & 5 & 1008 & 29 & ādhār & 108 & 3 & 1037 & 7 & \hspace{3mm}» \\
79 & 3 & 1009 & 19 & \hspace{3mm}» & 109 & 1 & 1038 & 27 & nīsān \\
80 & 7 & 1010 & 8 & \hspace{3mm}» & 110 & 5 & 1039 & 15 & \hspace{3mm}» \\[1.2mm]
81 & 4 & 1011 & 25 & subāṭ & 111 & 2 & 1040 & 4 & \hspace{3mm}» \\
82 & 2 & 1012 & 14 & \hspace{3mm}» & 112 & 7 & 1041 & 25 & ādhār \\
83 & 6 & 1013 & 3 & \hspace{3mm}» & 113 & 4 & 1042 & 14 & \hspace{3mm}» \\
84 & 3 & 1014 & 23 & kānūn II & 114 & 1 & 1043 & 2 & \hspace{3mm}» \\
85 & 1 & 1015 & 13 & \hspace{3mm}» & 115 & 6 & 1044 & 20 & subāṭ \\[1.2mm]
86 & 5 & 1016 & 1 & \hspace{3mm}» & 116 & 3 & 1045 & 9 & \hspace{3mm}» \\
87 & 3 & 1017 & 22 & kānūn I & 117 & 1 & 1046 & 30 & kānūn II \\
88 & 7 & 1018 & 11 & \hspace{3mm}» & 118 & 5 & 1047 & 19 & \hspace{3mm}» \\
89 & 4 & 1019 & 30 & tishrīn II & 119 & 2 & 1048 & 7 & \hspace{3mm}» \\
90 & 2 & 1020 & 19 & \hspace{3mm}» & 120 & 7 & 1049 & 28 & kānūn I \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{11}{182mm}{S}{000}
\begin{center}{\small f. 159,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الثالث من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula III ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
121 & 4 & 1050 & 17 & kānūn I & 151 & 2 & 1079 & 25 & kānūn II \\
122 & 1 & 1051 & 6 & \hspace{3mm}» & 152 & 6 & 1080 & 13 & \hspace{3mm}» \\
123 & 6 & 1052 & 25 & tishrīn II & 153 & 4 & 1081 & 3 & \hspace{3mm}» \\
124 & 3 & 1053 & 14 & \hspace{3mm}» & 154 & 1 & 1082 & 23 & kānūn I \\
125 & 7 & 1054 & 3 & \hspace{3mm}» & 155 & 5 & 1083 & 12 & \hspace{3mm}» \\[1.2mm]
126 & 5 & 1055 & 24 & tishrīn I & 156 & 3 & 1084 & 1 & \hspace{3mm}» \\
127 & 2 & 1056 & 12 & \hspace{3mm}» & 157 & 7 & 1085 & 20 & tishrīn II \\
128 & 7 & 1057 & 2 & \hspace{3mm}» & 158 & 5 & 1086 & 10 & \hspace{3mm}» \\
129 & 4 & 1058 & 21 & aylūl & 159 & 2 & 1087 & 30 & tishrīn I \\
130 & 1 & 1059 & 10 & \hspace{3mm}» & 160 & 6 & 1088 & 18 & \hspace{3mm}» \\[1.2mm]
131 & 6 & 1059 & 30 & āb & 161 & 4 & 1089 & 8 & \hspace{3mm}» \\
132 & 3 & 1060 & 19 & \hspace{3mm}» & 162 & 1 & 1090 & 27 & aylūl \\
133 & 7 & 1061 & 8 & \hspace{3mm}» & 163 & 5 & 1091 & 16 & \hspace{3mm}» \\
134 & 5 & 1062 & 29 & tammūz & 164 & 3 & 1092 & 5 & \hspace{3mm}» \\
135 & 2 & 1063 & 17 & \hspace{3mm}» & 165 & 7 & 1092 & 25 & āb \\[1.2mm]
136 & 6 & 1064 & 6 & \hspace{3mm}» & 166 & 4 & 1093 & 14 & \hspace{3mm}» \\
137 & 4 & 1065 & 26 & ḥazīrān & 167 & 2 & 1094 & 4 & \hspace{3mm}» \\
138 & 1 & 1066 & 15 & \hspace{3mm}» & 168 & 6 & 1095 & 23 & tammūz \\
139 & 6 & 1067 & 4 & \hspace{3mm}» & 169 & 4 & 1096 & 13 & \hspace{3mm}» \\
140 & 3 & 1068 & 24 & ayyār & 170 & 1 & 1097 & 2 & \hspace{3mm}» \\[1.2mm]
141 & 7 & 1069 & 13 & \hspace{3mm}» & 171 & 5 & 1098 & 21 & ḥazīrān \\
142 & 5 & 1070 & 3 & \hspace{3mm}» & 172 & 3 & 1099 & 10 & \hspace{3mm}» \\
143 & 2 & 1071 & 21 & nīsān & 173 & 7 & 1100 & 30 & ayyār \\
144 & 6 & 1072 & 10 & \hspace{3mm}» & 174 & 4 & 1101 & 19 & \hspace{3mm}» \\
145 & 5 & 1073 & 31 & ādhār & 175 & 2 & 1102 & 9 & \hspace{3mm}» \\[1.2mm]
146 & 1 & 1074 & 20 & \hspace{3mm}» & 176 & 6 & 1103 & 27 & nīsān \\
147 & 6 & 1075 & 9 & \hspace{3mm}» & 177 & 4 & 1104 & 17 & \hspace{3mm}» \\
148 & 3 & 1076 & 26 & subāṭ & 178 & 1 & 1105 & 6 & \hspace{3mm}» \\
149 & 7 & 1077 & 15 & \hspace{3mm}» & 179 & 5 & 1106 & 26 & ādhār \\
150 & 5 & 1078 & 5 & \hspace{3mm}» & 180 & 3 & 1107 & 15 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{12}{182mm}{S}{000}
\begin{center}{\small f. 160,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الرابع من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula IV ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
181 & 7 & 1108 & 4 & ādhār & 211 & 5 & 1137 & 12 & nīsān \\
182 & 4 & 1109 & 21 & subāṭ & 212 & 2 & 1138 & 1 & \hspace{3mm}» \\
183 & 2 & 1110 & 11 & \hspace{3mm}» & 213 & 7 & 1139 & 21 & ādhār \\
184 & 6 & 1111 & 31 & kānūn II & 214 & 4 & 1140 & 10 & \hspace{3mm}» \\
185 & 3 & 1112 & 19 & \hspace{3mm}» & 215 & 1 & 1141 & 27 & subāṭ \\[1.2mm]
186 & 1 & 1113 & 9 & \hspace{3mm}» & 216 & 6 & 1142 & 17 & \hspace{3mm}» \\
187 & 5 & 1114 & 29 & kānūn I & 217 & 3 & 1143 & 6 & \hspace{3mm}» \\
188 & 3 & 1115 & 19 & \hspace{3mm}» & 218 & 1 & 1144 & 26 & kānūn II \\
189 & 7 & 1116 & 7 & \hspace{3mm}» & 219 & 5 & 1145 & 15 & \hspace{3mm}» \\
190 & 4 & 1117 & 26 & tishrīn II & 220 & 2 & 1146 & 4 & \hspace{3mm}» \\[1.2mm]
191 & 2 & 1118 & 16 & \hspace{3mm}» & 221 & 7 & 1147 & 25 & kānūn I \\
192 & 6 & 1119 & 5 & \hspace{3mm}» & 222 & 4 & 1148 & 13 & \hspace{3mm}» \\
193 & 3 & 1120 & 24 & tishrīn I & 223 & 1 & 1149 & 2 & \hspace{3mm}» \\
194 & 1 & 1121 & 14 & \hspace{3mm}» & 224 & 6 & 1150 & 22 & tishrīn II \\
195 & 5 & 1122 & 3 & \hspace{3mm}» & 225 & 3 & 1151 & 11 & \hspace{3mm}» \\[1.2mm]
196 & 2 & 1123 & 22 & aylūl & 226 & 7 & 1152 & 30 & tishrīn I \\
197 & 7 & 1124 & 11 & \hspace{3mm}» & 227 & 5 & 1153 & 20 & \hspace{3mm}» \\
198 & 4 & 1125 & 31 & āb & 228 & 2 & 1154 & 9 & \hspace{3mm}» \\
199 & 2 & 1125 & 21 & \hspace{3mm}» & 229 & 7 & 1155 & 29 & aylūl \\
200 & 6 & 1126 & 10 & \hspace{3mm}» & 230 & 4 & 1156 & 17 & \hspace{3mm}» \\[1.2mm]
201 & 3 & 1127 & 29 & tammūz & 231 & 1 & 1157 & 6 & \hspace{3mm}» \\
202 & 1 & 1128 & 19 & \hspace{3mm}» & 232 & 6 & 1157 & 27 & āb \\
203 & 5 & 1129 & 8 & \hspace{3mm}» & 233 & 3 & 1158 & 16 & \hspace{3mm}» \\
204 & 2 & 1130 & 27 & ḥazīrān & 234 & 7 & 1159 & 4 & \hspace{3mm}» \\
205 & 7 & 1131 & 16 & \hspace{3mm}» & 235 & 5 & 1160 & 25 & tammūz \\[1.2mm]
206 & 4 & 1132 & 5 & \hspace{3mm}» & 236 & 2 & 1161 & 14 & \hspace{3mm}» \\
207 & 2 & 1133 & 26 & ayyār & 237 & 7 & 1162 & 4 & \hspace{3mm}» \\
208 & 6 & 1134 & 15 & \hspace{3mm}» & 238 & 4 & 1163 & 22 & ḥazīrān \\
209 & 3 & 1135 & 3 & \hspace{3mm}» & 239 & 1 & 1164 & 11 & \hspace{3mm}» \\
210 & 1 & 1136 & 23 & nīsān & 240 & 6 & 1165 & 1 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{13}{182mm}{S}{000}
\begin{center}{\small f. 160,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الخامس من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula V ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram}} \\ \hline\hline
241 & 3 & 1166 & 21 & ayyār & 271 & 1 & 1195 & 28 & ḥazīrān \\
242 & 7 & 1167 & 9 & \hspace{3mm}» & 272 & 5 & 1196 & 17 & \hspace{3mm}» \\
243 & 5 & 1168 & 29 & nīsān & 273 & 3 & 1197 & 7 & \hspace{3mm}» \\
244 & 2 & 1169 & 18 & \hspace{3mm}» & 274 & 7 & 1198 & 27 & ayyār \\
245 & 6 & 1170 & 7 & \hspace{3mm}» & 275 & 4 & 1199 & 15 & \hspace{3mm}» \\[1.2mm]
246 & 4 & 1171 & 27 & ādhār & 276 & 2 & 1200 & 5 & \hspace{3mm}» \\
247 & 1 & 1172 & 16 & \hspace{3mm}» & 277 & 6 & 1201 & 24 & nīsān \\
248 & 6 & 1173 & 6 & \hspace{3mm}» & 278 & 4 & 1202 & 14 & \hspace{3mm}» \\
249 & 3 & 1174 & 23 & subāṭ & 279 & 1 & 1203 & 2 & \hspace{3mm}» \\
250 & 7 & 1175 & 12 & \hspace{3mm}» & 280 & 5 & 1204 & 22 & ādhār \\[1.2mm]
251 & 5 & 1176 & 1 & \hspace{3mm}» & 281 & 3 & 1205 & 12 & \hspace{3mm}» \\
252 & 2 & 1177 & 21 & kānūn II & 282 & 7 & 1206 & 1 & \hspace{3mm}» \\
253 & 6 & 1178 & 10 & \hspace{3mm}» & 283 & 4 & 1207 & 18 & subāṭ \\
254 & 4 & 1179 & 31 & kānūn I & 284 & 2 & 1208 & 7 & \hspace{3mm}» \\
255 & 1 & 1180 & 19 & \hspace{3mm}» & 285 & 6 & 1209 & 27 & kānūn II \\[1.2mm]
256 & 5 & 1181 & 8 & \hspace{3mm}» & 286 & 3 & 1210 & 16 & \hspace{3mm}» \\
257 & 3 & 1182 & 28 & tishrīn II & 287 & 1 & 1211 & 6 & \hspace{3mm}» \\
258 & 7 & 1183 & 17 & \hspace{3mm}» & 288 & 5 & 1212 & 25 & kānūn I \\
259 & 5 & 1184 & 6 & \hspace{3mm}» & 289 & 3 & 1213 & 15 & \hspace{3mm}» \\
260 & 2 & 1185 & 26 & tishrīn I & 290 & 7 & 1214 & 4 & \hspace{3mm}» \\[1.2mm]
261 & 6 & 1186 & 15 & \hspace{3mm}» & 291 & 4 & 1215 & 23 & tishrīn II \\
262 & 4 & 1187 & 5 & \hspace{3mm}» & 292 & 2 & 1216 & 12 & \hspace{3mm}» \\
263 & 1 & 1188 & 23 & aylūl & 293 & 6 & 1217 & 1 & \hspace{3mm}» \\
264 & 5 & 1189 & 12 & \hspace{3mm}» & 294 & 3 & 1218 & 21 & tishrīn I \\
265 & 3 & 1190 & 2 & \hspace{3mm}» & 295 & 1 & 1219 & 11 & \hspace{3mm}» \\[1.2mm]
266 & 7 & 1190 & 22 & āb & 296 & 5 & 1220 & 29 & aylūl \\
267 & 5 & 1191 & 11 & \hspace{3mm}» & 297 & 3 & 1221 & 19 & \hspace{3mm}» \\
268 & 2 & 1192 & 31 & tammūz & 298 & 7 & 1222 & 8 & \hspace{3mm}» \\
269 & 6 & 1193 & 20 & \hspace{3mm}» & 299 & 4 & 1222 & 28 & āb \\
270 & 4 & 1194 & 10 & \hspace{3mm}» & 300 & 2 & 1223 & 17 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{14}{182mm}{S}{000}
\begin{center}{\small f. 161,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول السادس من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula VI ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
301 & 6 & 1224 & 6 & āb & 331 & 4 & 1254 & 14 & aylūl \\
302 & 3 & 1225 & 26 & tammūz & 332 & 1 & 1255 & 3 & \hspace{3mm}» \\
303 & 1 & 1226 & 16 & \hspace{3mm}» & 333 & 6 & 1255 & 23 & āb \\
304 & 5 & 1227 & 4 & \hspace{3mm}» & 334 & 3 & 1256 & 12 & \hspace{3mm}» \\
305 & 2 & 1228 & 23 & ḥazīrān & 335 & 7 & 1257 & 1 & \hspace{3mm}» \\[1.2mm]
306 & 7 & 1229 & 13 & \hspace{3mm}» & 336 & 5 & 1258 & 22 & tammūz \\
307 & 4 & 1230 & 2 & \hspace{3mm}» & 337 & 2 & 1259 & 10 & \hspace{3mm}» \\
308 & 2 & 1231 & 22 & ayyār & 338 & 7 & 1260 & 30 & ḥazīrān \\
309 & 6 & 1232 & 11 & \hspace{3mm}» & 339 & 4 & 1261 & 19 & \hspace{3mm}» \\
310 & 3 & 1233 & 30 & nīsān & 340 & 1 & 1262 & 8 & \hspace{3mm}» \\[1.2mm]
311 & 1 & 1234 & 20 & \hspace{3mm}» & 341 & 6 & 1263 & 28 & ayyār \\
312 & 5 & 1235 & 8 & \hspace{3mm}» & 342 & 3 & 1264 & 17 & \hspace{3mm}» \\
313 & 2 & 1236 & 28 & ādhār & 343 & 7 & 1265 & 6 & \hspace{3mm}» \\
314 & 7 & 1237 & 18 & \hspace{3mm}» & 344 & 5 & 1266 & 26 & nīsān \\
315 & 4 & 1238 & 7 & \hspace{3mm}» & 345 & 2 & 1267 & 14 & \hspace{3mm}» \\[1.2mm]
316 & 1 & 1239 & 24 & subāṭ & 346 & 6 & 1268 & 3 & \hspace{3mm}» \\
317 & 6 & 1240 & 13 & \hspace{3mm}» & 347 & 4 & 1269 & 24 & ādhār \\
318 & 3 & 1241 & 3 & \hspace{3mm}» & 348 & 1 & 1270 & 13 & \hspace{3mm}» \\
319 & 1 & 1242 & 23 & kānūn II & 349 & 6 & 1271 & 2 & \hspace{3mm}» \\
320 & 5 & 1243 & 12 & \hspace{3mm}» & 350 & 3 & 1272 & 19 & subāṭ \\[1.2mm]
321 & 2 & 1244 & 31 & kānūn I & 351 & 7 & 1273 & 8 & \hspace{3mm}» \\
322 & 7 & 1245 & 21 & \hspace{3mm}» & 352 & 5 & 1274 & 29 & kānūn II \\
323 & 4 & 1246 & 10 & \hspace{3mm}» & 353 & 2 & 1275 & 18 & \hspace{3mm}» \\
324 & 1 & 1247 & 29 & tishrīn II & 354 & 6 & 1276 & 6 & \hspace{3mm}» \\
325 & 6 & 1248 & 18 & \hspace{3mm}» & 355 & 4 & 1277 & 27 & kānūn I \\[1.2mm]
326 & 3 & 1249 & 7 & \hspace{3mm}» & 356 & 1 & 1278 & 16 & \hspace{3mm}» \\
327 & 1 & 1250 & 28 & tishrīn I & 357 & 6 & 1279 & 6 & \hspace{3mm}» \\
328 & 5 & 1251 & 17 & \hspace{3mm}» & 358 & 3 & 1280 & 24 & tishrīn II \\
329 & 2 & 1252 & 5 & \hspace{3mm}» & 359 & 7 & 1281 & 13 & \hspace{3mm}» \\
330 & 7 & 1253 & 25 & aylūl & 360 & 5 & 1282 & 3 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{15}{182mm}{S}{000}
\begin{center}{\small f. 161,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول السابع من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula VII ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
361 & 2 & 1283 & 23 & tishrīn I & 391 & 7 & 1312 & 30 & tishrīn II \\
362 & 6 & 1284 & 11 & \hspace{3mm}» & 392 & 4 & 1313 & 19 & \hspace{3mm}» \\
363 & 4 & 1285 & 1 & \hspace{3mm}» & 393 & 2 & 1314 & 9 & \hspace{3mm}» \\
364 & 1 & 1286 & 20 & aylūl & 394 & 6 & 1315 & 29 & tishrīn I \\
365 & 5 & 1287 & 9 & \hspace{3mm}» & 395 & 3 & 1316 & 17 & \hspace{3mm}» \\[1.2mm]
366 & 3 & 1287 & 29 & āb & 396 & 1 & 1317 & 7 & \hspace{3mm}» \\
367 & 7 & 1288 & 18 & \hspace{3mm}» & 397 & 5 & 1318 & 26 & aylūl \\
368 & 5 & 1289 & 8 & \hspace{3mm}» & 398 & 3 & 1319 & 16 & \hspace{3mm}» \\
369 & 2 & 1290 & 28 & tammūz & 399 & 7 & 1320 & 4 & \hspace{3mm}» \\
370 & 6 & 1291 & 16 & \hspace{3mm}» & 400 & 4 & 1320 & 24 & āb \\[1.2mm]
371 & 4 & 1292 & 6 & \hspace{3mm}» & 401 & 2 & 1321 & 14 & \hspace{3mm}» \\
372 & 1 & 1293 & 25 & ḥazīrān & 402 & 6 & 1322 & 3 & \hspace{3mm}» \\
373 & 5 & 1294 & 14 & \hspace{3mm}» & 403 & 3 & 1323 & 22 & tammūz \\
374 & 3 & 1295 & 3 & \hspace{3mm}» & 404 & 1 & 1324 & 12 & \hspace{3mm}» \\
375 & 7 & 1296 & 23 & ayyār & 405 & 5 & 1325 & 1 & \hspace{3mm}» \\[1.2mm]
376 & 4 & 1297 & 12 & \hspace{3mm}» & 406 & 2 & 1326 & 20 & ḥazīrān \\
377 & 2 & 4298 & 2 & \hspace{3mm}» & 407 & 7 & 1327 & 9 & \hspace{3mm}» \\
378 & 6 & 1299 & 20 & nīsān & 408 & 4 & 1328 & 29 & ayyār \\
379 & 4 & 1300 & 10 & \hspace{3mm}» & 409 & 2 & 1329 & 19 & \hspace{3mm}» \\
380 & 1 & 1301 & 30 & ādhār & 410 & 6 & 1330 & 8 & \hspace{3mm}» \\[1.2mm]
381 & 5 & 1302 & 19 & \hspace{3mm}» & 411 & 3 & 1331 & 26 & nīsān \\
382 & 3 & 1303 & 8 & \hspace{3mm}» & 412 & 1 & 1332 & 16 & \hspace{3mm}» \\
383 & 7 & 1304 & 25 & subāṭ & 413 & 5 & 1333 & 5 & \hspace{3mm}» \\
384 & 4 & 1305 & 14 & \hspace{3mm}» & 414 & 2 & 1334 & 25 & ādhār \\
385 & 2 & 1306 & 4 & \hspace{3mm}» & 415 & 7 & 1335 & 14 & \hspace{3mm}» \\[1.2mm]
386 & 6 & 1307 & 24 & kānūn II & 416 & 4 & 1336 & 3 & \hspace{3mm}» \\
387 & 4 & 1308 & 13 & \hspace{3mm}» & 417 & 2 & 1337 & 21 & subāṭ \\
388 & 1 & 1309 & 2 & \hspace{3mm}» & 418 & 6 & 1338 & 10 & \hspace{3mm}» \\
389 & 5 & 1310 & 22 & kānūn I & 419 & 3 & 1339 & 30 & kānūn II \\
390 & 3 & 1311 & 12 & \hspace{3mm}» & 420 & 1 & 1340 & 19 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{16}{182mm}{S}{000}
\begin{center}{\small f. 162,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الثامن من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula VIII ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
421 & 5 & 1341 & 8 & kānūn II & 451 & 3 & 1370 & 16 & subāṭ \\
422 & 2 & 1342 & 28 & kānūn I & 452 & 7 & 1371 & 5 & \hspace{3mm}» \\
423 & 7 & 1343 & 18 & \hspace{3mm}» & 453 & 5 & 1372 & 25 & kānūn II \\
424 & 4 & 1344 & 6 & \hspace{3mm}» & 454 & 2 & 1373 & 14 & \hspace{3mm}» \\
425 & 1 & 1345 & 25 & tishrīn II & 455 & 6 & 1374 & 4 & \hspace{3mm}» \\[1.2mm]
426 & 6 & 1346 & 15 & \hspace{3mm}» & 456 & 4 & 1375 & 24 & kānūn I \\
427 & 3 & 1347 & 4 & \hspace{3mm}» & 457 & 1 & 1376 & 12 & \hspace{3mm}» \\
428 & 1 & 1348 & 24 & tishrīn I & 458 & 6 & 1377 & 2 & \hspace{3mm}» \\
429 & 5 & 1349 & 13 & \hspace{3mm}» & 459 & 3 & 1278 & 21 & tishrīn II \\
430 & 2 & 1350 & 2 & \hspace{3mm}» & 460 & 7 & 1379 & 10 & \hspace{3mm}» \\[1.2mm]
431 & 7 & 1351 & 22 & aylūl & 461 & 5 & 1380 & 30 & tishrīn I \\
432 & 4 & 1352 & 10 & \hspace{3mm}» & 462 & 2 & 1381 & 19 & \hspace{3mm}» \\
433 & 1 & 1352 & 30 & āb & 463 & 6 & 1382 & 8 & \hspace{3mm}» \\
434 & 6 & 1353 & 20 & \hspace{3mm}» & 464 & 4 & 1383 & 28 & aylūl \\
435 & 3 & 1354 & 9 & \hspace{3mm}» & 465 & 1 & 1384 & 16 & \hspace{3mm}» \\[1.2mm]
436 & 7 & 1355 & 28 & tammūz & 466 & 5 & 1385 & 5 & \hspace{3mm}» \\
437 & 5 & 1356 & 18 & \hspace{3mm}» & 467 & 3 & 1385 & 26 & āb \\
438 & 2 & 1357 & 7 & \hspace{3mm}» & 468 & 7 & 1386 & 15 & \hspace{3mm}» \\
439 & 7 & 1358 & 27 & ḥazīrān & 469 & 5 & 1387 & 4 & \hspace{3mm}» \\
440 & 4 & 1359 & 15 & \hspace{3mm}» & 470 & 2 & 1388 & 24 & tammūz \\[1.2mm]
441 & 1 & 1360 & 4 & \hspace{3mm}» & 471 & 6 & 1389 & 13 & \hspace{3mm}» \\
442 & 6 & 1361 & 25 & ayyār & 472 & 4 & 1390 & 3 & \hspace{3mm}» \\
443 & 3 & 1362 & 14 & \hspace{3mm}» & 473 & 1 & 1391 & 21 & ḥazīrān \\
444 & 7 & 1363 & 2 & \hspace{3mm}» & 474 & 5 & 1392 & 10 & \hspace{3mm}» \\
445 & 5 & 1364 & 22 & nīsān & 475 & 3 & 1393 & 31 & ayyār \\[1.2mm]
446 & 2 & 1365 & 11 & \hspace{3mm}» & 476 & 7 & 1394 & 20 & \hspace{3mm}» \\
447 & 7 & 1366 & 1 & \hspace{3mm}» & 477 & 5 & 1395 & 9 & \hspace{3mm}» \\
448 & 4 & 1367 & 20 & ādhār & 478 & 2 & 1396 & 28 & nīsān \\
449 & 1 & 1368 & 9 & \hspace{3mm}» & 479 & 6 & 1397 & 17 & \hspace{3mm}» \\
450 & 6 & 1369 & 27 & subāṭ & 480 & 4 & 1398 & 7 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{17}{182mm}{S}{000}
\begin{center}{\small f. 162,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول التاسع من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula IX ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
481 & 1 & 1399 & 26 & ādhār & 511 & 6 & 1428 & 4 & ayyār \\
482 & 5 & 1400 & 15 & \hspace{3mm}» & 512 & 3 & 1429 & 23 & nīsān \\
483 & 3 & 1401 & 5 & \hspace{3mm}» & 513 & 1 & 1430 & 13 & \hspace{3mm}» \\
484 & 7 & 1402 & 22 & subāṭ & 514 & 5 & 1431 & 1 & \hspace{3mm}» \\
485 & 4 & 1403 & 11 & \hspace{3mm}» & 515 & 2 & 1432 & 21 & ādhār \\[1.2mm]
486 & 2 & 1404 & 31 & kānūn II & 516 & 7 & 1433 & 11 & \hspace{3mm}» \\
487 & 6 & 1405 & 20 & \hspace{3mm}» & 517 & 4 & 1434 & 28 & subāṭ \\
488 & 4 & 1406 & 10 & \hspace{3mm}» & 518 & 2 & 1435 & 18 & \hspace{3mm}» \\
489 & 1 & 1407 & 30 & kānūn I & 519 & 6 & 1436 & 6 & \hspace{3mm}» \\
490 & 5 & 1408 & 18 & \hspace{3mm}» & 520 & 3 & 1437 & 26 & kānūn II \\[1.2mm]
491 & 3 & 1409 & 8 & \hspace{3mm}» & 521 & 1 & 1438 & 16 & \hspace{3mm}» \\
492 & 7 & 1410 & 27 & tishrīn II & 522 & 5 & 1439 & 5 & \hspace{3mm}» \\
493 & 4 & 1411 & 16 & \hspace{3mm}» & 523 & 2 & 1440 & 24 & kānūn I \\
494 & 2 & 1412 & 5 & \hspace{3mm}» & 524 & 7 & 1441 & 14 & \hspace{3mm}» \\
495 & 6 & 1413 & 25 & tishrīn I & 525 & 4 & 1442 & 3 & \hspace{3mm}» \\[1.2mm]
496 & 3 & 1414 & 14 & \hspace{3mm}» & 526 & 1 & 1443 & 22 & tishrīn II \\
497 & 1 & 1415 & 4 & \hspace{3mm}» & 527 & 6 & 1444 & 11 & \hspace{3mm}» \\
498 & 5 & 1416 & 22 & aylūl & 528 & 3 & 1445 & 31 & tishrīn I \\
499 & 3 & 1417 & 12 & \hspace{3mm}» & 529 & 1 & 1446 & 21 & \hspace{3mm}» \\
500 & 7 & 1418 & 1 & \hspace{3mm}» & 530 & 5 & 1447 & 10 & \hspace{3mm}» \\[1.2mm]
501 & 4 & 1418 & 21 & āb & 531 & 2 & 1448 & 28 & aylūl \\
502 & 2 & 1419 & 10 & \hspace{3mm}» & 532 & 7 & 1449 & 18 & \hspace{3mm}» \\
503 & 6 & 1420 & 30 & tammūz & 533 & 4 & 1450 & 7 & \hspace{3mm}» \\
504 & 3 & 1421 & 19 & \hspace{3mm}» & 534 & 1 & 1450 & 26 & āb \\
505 & 1 & 1422 & 9 & \hspace{3mm}» & 535 & 6 & 1451 & 16 & \hspace{3mm}» \\[1.2mm]
506 & 5 & 1423 & 27 & ḥazīrān & 536 & 3 & 1452 & 5 & \hspace{3mm}» \\
507 & 3 & 1424 & 17 & \hspace{3mm}» & 537 & 1 & 1453 & 26 & tammūz \\
508 & 7 & 1425 & 6 & \hspace{3mm}» & 538 & 5 & 1454 & 15 & \hspace{3mm}» \\
509 & 4 & 1426 & 26 & ayyār & 539 & 2 & 1455 & 3 & \hspace{3mm}» \\
510 & 2 & 1427 & 15 & \hspace{3mm}» & 540 & 7 & 1456 & 23 & ḥazīrān \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{18}{182mm}{S}{000}
\begin{center}{\small f. 163,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول العاشر من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Tabula X ad inveniendam aeram Arabum per aeram Romanorum}\\\textbf{et Romanorum per Arabum.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni hegirae.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomen primi diei\\mensis muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni aerae\\Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize Dies transacti\\mensis Romani\\in quem\\incidit initium\\mensis muḥarram.}} \\ \hline\hline
541 & 4 & 1457 & 12 & ḥazīrān & 571 & 2 & 1486 & 21 & tammūz \\
542 & 1 & 1458 & 1 & \hspace{3mm}» & 572 & 6 & 1487 & 9 & \hspace{3mm}» \\
543 & 6 & 1459 & 21 & ayyār & 573 & 4 & 1488 & 29 & ḥazīrān \\
544 & 3 & 1460 & 10 & \hspace{3mm}» & 574 & 1 & 1489 & 18 & \hspace{3mm}» \\
545 & 7 & 1461 & 29 & nīsān & 575 & 5 & 1490 & 7 & \hspace{3mm}» \\[1.2mm]
546 & 5 & 1462 & 19 & \hspace{3mm}» & 576 & 3 & 1491 & 27 & ayyār \\
547 & 2 & 1463 & 7 & \hspace{3mm}» & 577 & 7 & 1492 & 16 & \hspace{3mm}» \\
548 & 7 & 1464 & 28 & ādhār & 578 & 5 & 1493 & 6 & \hspace{3mm}» \\
549 & 4 & 1465 & 17 & \hspace{3mm}» & 579 & 2 & 1494 & 25 & nīsān \\
550 & 1 & 1466 & 6 & \hspace{3mm}» & 580 & 6 & 1495 & 13 & \hspace{3mm}» \\[1.2mm]
551 & 6 & 1467 & 24 & subāṭ & 581 & 4 & 1496 & 3 & \hspace{3mm}» \\
552 & 3 & 1468 & 12 & \hspace{3mm}» & 582 & 1 & 1497 & 23 & ādhār \\
553 & 7 & 1469 & 1 & \hspace{3mm}» & 583 & 5 & 1498 & 12 & \hspace{3mm}» \\
554 & 5 & 1470 & 22 & kānūn II & 584 & 3 & 1499 & 1 & \hspace{3mm}» \\
555 & 2 & 1471 & 11 & \hspace{3mm}» & 585 & 7 & 1500 & 18 & subāṭ \\[1.2mm]
556 & 6 & 1472 & 30 & kānūn I & 586 & 4 & 1501 & 7 & \hspace{3mm}» \\
557 & 4 & 1473 & 20 & \hspace{3mm}» & 587 & 2 & 1502 & 28 & kānūn II \\
558 & 1 & 1474 & 9 & \hspace{3mm}» & 588 & 6 & 1503 & 17 & \hspace{3mm}» \\
559 & 6 & 1475 & 29 & tishrīn II & 589 & 4 & 1504 & 6 & \hspace{3mm}» \\
560 & 3 & 1476 & 17 & \hspace{3mm}» & 590 & 1 & 1505 & 26 & kānūn I \\[1.2mm]
561 & 7 & 1477 & 6 & \hspace{3mm}» & 591 & 5 & 1506 & 15 & \hspace{3mm}» \\
562 & 5 & 1478 & 27 & tishrīn I & 592 & 3 & 1507 & 5 & \hspace{3mm}» \\
563 & 2 & 1479 & 16 & \hspace{3mm}» & 593 & 7 & 1508 & 23 & tishrīn II \\
564 & 6 & 1480 & 4 & \hspace{3mm}» & 594 & 4 & 1509 & 12 & \hspace{3mm}» \\
565 & 4 & 1481 & 24 & aylūl & 595 & 2 & 1510 & 2 & \hspace{3mm}» \\[1.2mm]
566 & 1 & 1482 & 13 & \hspace{3mm}» & 596 & 6 & 1511 & 22 & tishrīn I \\
567 & 6 & 1483 & 3 & \hspace{3mm}» & 597 & 4 & 1512 & 11 & \hspace{3mm}» \\
568 & 3 & 1483 & 22 & āb & 598 & 1 & 1513 & 30 & aylūl \\
569 & 7 & 1484 & 11 & \hspace{3mm}» & 599 & 5 & 1514 & 19 & \hspace{3mm}» \\
570 & 5 & 1485 & 1 & \hspace{3mm}» & 600 & 3 & 1515 & 9 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-motions1}{Motus medii ad annos Romanos}
\begin{NTab}{19}{182mm}{S}{000}
\begin{center}{\small f. 164,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصّة القمر والعقد الشمالي في السنين العربية المجموعة}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis}\\\textbf{in annis Arabicis collectis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو العرب المجموعة}\\Anni Arabum colle-\\cti [ab initio hegirae].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير الشمس الاوسط}\\{}Solis longitudo media.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير القمر الاوسط}\\{}Lunae longitudo media.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة حاصّة القمر}\\{}Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العقد الشمالي}\\{}Longitudo\\nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{113\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{58\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{4\rlap{″}} & \makebox[\Dw][r]{119\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{46\rlap{″}} & \makebox[\Dw][r]{106\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{″}} & \makebox[\Dw][r]{233\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{45\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{″}} \\
31 & \makebox[\Dw][r]{152}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
61 & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
91 & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
121 & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{325}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{26} \\[1.2mm]
151 & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{168}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
181 & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
211 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
241 & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{66}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{297}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
271 & \makebox[\Dw][r]{100}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{231}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
301 & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{164}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
331 & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{98}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
361 & \makebox[\Dw][r]{215}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{219}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
391 & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
421 & \makebox[\Dw][r]{292}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{15} \\[1.2mm]
451 & \makebox[\Dw][r]{330}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
481 & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{240}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
511 & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
541 & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{286}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
571 & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
601 & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
631 & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{175}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
661 & \makebox[\Dw][r]{240}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
691 & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
721 & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{63}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[1.2mm]
751 & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{252}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{266}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{22} \\
781 & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
811 & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
841 & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
871 & \makebox[\Dw][r]{149}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{150}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{20}{182mm}{S}{000}
\begin{center}{\small f. 165,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصة القمر والعقد الشمالي في السنين العربية المبسوطة}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis}\\\textbf{in singulis Arabum annis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو العرب المبسوطة}\\Singuli Arabum\\anni.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير الشمس الاوسط}\\{}Solis iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير القمر الاوسط}\\{}Lunae iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة حاصة القمر}\\{}Motus\\anomaliae Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العقد الشمالي}\\{}Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{348\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{55\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{″}} & \makebox[\Dw][r]{344\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{″}} & \makebox[\Dw][r]{305\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{″}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{44\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{41\rlap{″}} \\
2 & \makebox[\Dw][r]{338}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
3 & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
4 & \makebox[\Dw][r]{316}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{310}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
5 & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{43} \\[1.2mm]
6 & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
7 & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
8 & \makebox[\Dw][r]{274}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{319}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{150}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
9 & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{259}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{168}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
10 & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
11 & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
12 & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
13 & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{243}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
14 & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{262}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
15 & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{281}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
16 & \makebox[\Dw][r]{188}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
17 & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
18 & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{181}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{337}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
19 & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{126}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
20 & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{141}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
21 & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
22 & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
23 & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
24 & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
25 & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{28} \\[1.2mm]
26 & \makebox[\Dw][r]{81}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
27 & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{146}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
28 & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
29 & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
30 & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{202}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{21}{182mm}{S}{000}
\begin{center}{\small f. 165,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{32mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركة الشمس والقمر وحاصة القمر والعقد الشمالي في الشهور العربية}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis}\\\textbf{in mensibus Arabicis.}\vspace{1mm}}} \\ \hline
\parbox[c]{32mm}{\centering\scriptsize \AR{اسماء شهور العرب}\\Nomina\\mensium Arabicorum.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير الشمس الاوسط}\\{}Solis\\iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير القمر الاوسط}\\{}Lunae\\iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة حاصة القمر}\\{}Motus\\anomaliae Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العقد الشمالي}\\{}Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
al–muḥarram. & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{34\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{″}} & \makebox[\Dw][r]{35\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{17\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{″}} & \makebox[\Dw][r]{31\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{58\rlap{″}} & \makebox[\Dw][r]{1\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{19\rlap{″}} \\[2.2mm]
ṣafar. & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{27} \\[2.2mm]
rabī‘ prior. & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{45} \\[2.2mm]
rabī‘ posterior. & \makebox[\Dw][r]{116}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{54} \\[2.2mm]
ǵumādà prior. & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{150}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{133}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{13} \\[2.2mm]
ǵumādà posterior. & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{152}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{21} \\[2.2mm]
raǵab. & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{207}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[2.2mm]
sha‘bān. & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{48} \\[2.2mm]
ramaḍān. & \makebox[\Dw][r]{262}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{7} \\[2.2mm]
shawwāl. & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{254}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{15} \\[2.2mm]
dhū ’l-qa‘dah. & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{286}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{33} \\[2.2mm]
dhū ’l–ḥiǵǵah\\comm. & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
bisext. & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{22}{182mm}{S}{000}
\begin{center}{\small f. 166,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركة الشمس والقمر وحاصة القمر والعقد الشمالي في ايام الشهر القمري}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis}\\\textbf{in diebus mensis lunaris.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{عدد ايام الشهر}\\Numerus dierum.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير الشمس الاوسط}\\{}Solis iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير القمر الاوسط}\\{}Lunae iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة حاصة القمر}\\{}Motus\\anomaliae Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العقد الشمالي}\\{}Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{54\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{″}} \\
2 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
3 & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
4 & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
5 & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
6 & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{79}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{78}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
7 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
8 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
9 & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{117}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
10 & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
11 & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
12 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
13 & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
14 & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
15 & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
16 & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
17 & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
18 & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
19 & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{250}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{248}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
20 & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{34} \\[1.2mm]
21 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{274}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
22 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
23 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
24 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{316}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{313}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
25 & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{26} \\[1.2mm]
26 & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{339}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
27 & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
28 & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
29 & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
30 & \makebox[\Dw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{23}{182mm}{S}{000}
\begin{center}{\small f 166,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصة القمر والعقد الشمالي في الساعات المعتدلة}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis}\\\textbf{in horis aequinoctialibus.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{عدد الساعات المعتدلة}\\Numerus horarum\\aequinoctialium.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير الشمس الاوسط}\\{}Solis iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{مسير القمر الاوسط}\\{}Lunae iter medium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة حاصة القمر}\\{}Motus\\anomaliae Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العقد الشمالي}\\{}Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{32\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{32\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{″}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{7} \\[1.2mm]
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{24}{182mm}{S}{000}
\begin{center}{\small f. 168,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في السنين العربية المجموعة}}\\\textbf{Tabula motuum quinque planetarum in annis Arabicis collectis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{لسنون العربية المجموعة}\\Anni Arabum colle-\\cti [ab initio hegirae].\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط زحل}\\{}Saturni\\longitudo media.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المشتري}\\{}Iovis\\longitudo media.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المريخ}\\{}Martis\\longitudo media.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة الزهرة}\\{}Anomalia Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة عطارد}\\{}Anomalia Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{116\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{332\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{211\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{48\rlap{′}} & \makebox[\Dw][r]{45\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{′}} & \makebox[\Dw][r]{73\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}} \\
31 & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{340}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
61 & \makebox[\Dw][r]{108}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{299}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{193}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{248}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
91 & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
121 & \makebox[\Dw][r]{100}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
151 & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{330}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
181 & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
211 & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
241 & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{202}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
271 & \makebox[\Dw][r]{81}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{314}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{319}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
301 & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{126}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
331 & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{333}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{297}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
361 & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
391 & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{301}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
421 & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{17} \\[1.2mm]
451 & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{79}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
481 & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
511 & \makebox[\Dw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{227}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{298}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
541 & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{302}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
571 & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
601 & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
631 & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
661 & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{239}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
691 & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{139}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{313}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
721 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
751 & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{277}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
781 & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{270}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{176}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
811 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{250}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
841 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{324}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
871 & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{266}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{25}{182mm}{S}{000}
\begin{center}{\small f. 168,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في السنين العربية المبسوطة}}\\\textbf{Tabula motuum quinque planetarum in singulis Arabum annis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو العرب المبسوطة}\\Singuli Arabum\\anni.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط زحل}\\{}Saturni\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المشتري}\\{}Iovis\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المريخ}\\{}Martis\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة الزهرة}\\{}Motus anomaliae\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة عطارد}\\{}Motus anomaliae\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{11\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{52\rlap{′}} & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{185\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}} & \makebox[\Dw][r]{218\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{19\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{46\rlap{′}} \\
2 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
3 & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
4 & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{117}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
5 & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[1.2mm]
6 & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{176}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
7 & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{147}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
8 & \makebox[\Dw][r]{94}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{307}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
9 & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{231}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{166}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
10 & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{294}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{10} \\[1.2mm]
11 & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{324}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{243}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
12 & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
13 & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{254}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
14 & \makebox[\Dw][r]{166}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{79}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{178}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{292}\hspace{2.6mm}\makebox[\Mw][r]{22} \\
15 & \makebox[\Dw][r]{178}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{81}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{9} \\[1.2mm]
16 & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{255}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
17 & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{277}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{354}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
18 & \makebox[\Dw][r]{213}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
19 & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{199}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{288}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
20 & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{12} \\[1.2mm]
21 & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
22 & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{288}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{125}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{126}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
23 & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
24 & \makebox[\Dw][r]{284}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
25 & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{162}\hspace{2.6mm}\makebox[\Mw][r]{17} \\[1.2mm]
26 & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{185}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
27 & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
28 & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{159}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
29 & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{345}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
30 & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{26}{182mm}{S}{000}
\begin{center}{\small f. 169,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{32mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في الشهور العربية}}\\\textbf{Tabula motuum quinque planetarum in mensibus Arabum.}\vspace{1mm}}} \\ \hline
\parbox[c]{32mm}{\centering\scriptsize \AR{اسماء الشهور العربية}\\Nomina\\mensium Arabicorum.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط زحل}\\{}Saturni\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المشتري}\\{}Iovis\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المريخ}\\{}Martis\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة الزهرة}\\{}Motus\\anomaliae\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة عطارد}\\{}Motus\\anomaliae\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
al–muḥarram. & \makebox[\Dw][r]{1\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{93\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{12\rlap{′}} \\[2.2mm]
ṣafar. & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{18} \\[2.2mm]
rabī‘ prior. & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{30} \\[2.2mm]
rabī‘ posterior. & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[2.2mm]
ǵumādà prior. & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[2.2mm]
ǵumādà posterior. & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[2.2mm]
raǵab. & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{108}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[2.2mm]
sha‘bān. & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{10} \\[2.2mm]
ramaḍān. & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{139}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{22} \\[2.2mm]
shawwāl. & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{181}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{27} \\[2.2mm]
dhū ’l–qa‘dah. & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[2.2mm]
dhū ’l–ḥiǵǵah. & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{185}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{27}{182mm}{S}{000}
\begin{center}{\small f. 169,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{حركات الكواكب الخمسة المتحيرة في ايام الشهر القمري}}\\\textbf{Motus quinque planetarum in diebus mensis lunaris.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{عدد ايام الشهر}\\Numerus dierum\\mensis.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize \AR{مسير زحل}\\{}Saturni iter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{مسير المشتري}\\{}Iovis iter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{مسير المريخ}\\{}Martis iter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة الزهرة}\\{}Motus anomaliae\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة عطارد}\\{}Motus anomaliae\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{36} \\[1.2mm]
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{8} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
25 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
26 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
27 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
28 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
29 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
30 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{28}{182mm}{S}{000}
\begin{center}{\small f. 170,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في الساعات المعتدلة}}\\\textbf{Tabula motuum quinque planetarum in horis aequinoctialibus.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{عدد الساعات المعتدلة}\\Numerus horarum\\diei.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize \AR{مسير زحل}\\{}Saturni iter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{مسير المشتري}\\{}Iovis iter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{مسير المريخ}\\{}Martis iter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حركة حاصة الزهرة}\\{}Motus anomaliae\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حركة حاصة عطارد}\\{}Motus anomaliae\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{1\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} \\[1.2mm]
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{33} \\[1.2mm]
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-syzygies1}{Syzygiae mediae ad annos Romanos}
\begin{NTab}{29}{182mm}{S}{000}
\begin{center}{\small f. 170,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول اجتماعات الشمس والقمر الوسطى في السنين المصرية المجموعة}}\\\textbf{Tabula mediarum coniunctionum Solis et Lunae in annis Aegyptiis collectis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{السنون المجموعة}\\Anni collecti\\{}[ab aera].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{ايام توت}\\Dies mensis Tōt.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسطَيِ النيّرين}\\Amborum luminarium\\motus medii.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركته في العرض}\\Lunae motus\\latitudinis.\par\vspace{0.7mm}} \\ \hline\hline
915 & \makebox[\Dw][r]{22\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{44\rlap{″}} & \makebox[\Dw][r]{26\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{27\rlap{″}} & \makebox[\Dw][r]{75\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{50\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{33\rlap{″}} & \makebox[\Dw][r]{247\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{38\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{″}} \\
940 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{133}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
965 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
990 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{239}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{29} \\[1.2mm]
1015 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
1040 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1065 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
1090 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{117}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
1115 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{338}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
1140 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
1165 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{339}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
1190 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{16} \\[1.2mm]
1215 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{314}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{22} \\
1240 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1265 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{302}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
1290 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
1315 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
1340 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{284}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
1365 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
1390 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{314}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{3} \\[1.2mm]
1415 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{266}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
1440 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{188}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
1465 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{254}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
1490 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{248}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{63}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{26} \\[1.2mm]
1515 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
1540 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{297}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1565 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
1590 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
1615 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
1640 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{299}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
1665 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
1690 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{30}{182mm}{S}{000}
\begin{center}{\small f. 171,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول مقابلات الشمس والقمر الوسطى في السنين المصرية المجموعة}}\\\textbf{Tabula mediarum oppositionum Solis et Lunae in annis Aegyptiis collectis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{السنون المجموعة}\\Anni collecti\\{}[ab aera].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{ايام توت}\\Dies mensis Tōt.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسط الشمس والقمر قبالته}\\Motus medius\\Solis, et Lunae\\in opposita parte.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركته في العرض}\\Lunae motus\\latitudinis.\par\vspace{0.7mm}} \\ \hline\hline
915 & \makebox[\Dw][r]{7\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{49\rlap{″}} & \makebox[\Dw][r]{11\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{″}} & \makebox[\Dw][r]{242\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} & \makebox[\Dw][r]{52\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{4\rlap{″}} \\
940 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
965 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{286}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
990 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{22} \\[1.2mm]
1015 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{161}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1040 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{341}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
1065 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{227}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
1090 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{284}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{152}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
1115 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{323}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{341}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
1140 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
1165 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
1190 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{9} \\[1.2mm]
1215 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{299}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{211}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
1240 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
1265 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
1290 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{281}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
1315 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1340 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{244}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
1365 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
1390 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{252}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
1415 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{252}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{310}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
1440 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
1465 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{64}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1490 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{227}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{19} \\[1.2mm]
1515 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{179}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{345}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
1540 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
1565 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{294}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{219}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
1590 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{336}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{43} \\[1.2mm]
1615 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
1640 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
1665 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{328}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
1690 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{221}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{31}{182mm}{S}{000}
\begin{center}{\small f. 171,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{32mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول تجزئة ايام الشهور وشهور القبط وجملة سنين مفردة للزيادة او النقصان}}\\\textbf{Tabula divisionis dierum et mensium Coptorum, et intervalla annorum}\\\textbf{addenda aut demenda.}\vspace{1mm}}} \\ \hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\normalsize \AR{جدول ما يحتاج اليه من تجزئة ايام الشهر القبطي}}\\{Tabula divisionis dierum Coptici mensis qua opus est uti.}\vspace{1mm}}} \\ \hline
\raggedright Sexta mensis pars. & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{64}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
\raggedright Quarta mensis pars. & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\raggedright Tertia mensis pars. & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
\raggedright Monsis dimidium. & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول الاجتماعات والمقابلات في الشهور القبطية}}\\\textbf{Tabula coniunctionum et oppositionum in mensibus Coptorum.}\vspace{1mm}}} \\ \hline
\parbox[c]{32mm}{\centering\scriptsize \AR{عدد الشهور}\\Numerus mensium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{الايام القمرية}\\Dies lunares.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسطي النيّرين}\\Amborum lumina-\\rium motus medii.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العرض}\\Lunae motus\\latitudinis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{29\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{50\rlap{″}} & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{25\rlap{″}} & \makebox[\Dw][r]{25\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{49\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{″}} & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{″}} \\
2 & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
3 & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
4 & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{116}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{57} \\[1.2mm]
5 & \makebox[\Dw][r]{147}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
6 & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
7 & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
8 & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{245}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
9 & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
10 & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{291}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
11 & \makebox[\Dw][r]{324}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{337}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
12 & \makebox[\Dw][r]{354}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{309}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
\hline\hline
\parbox[c]{32mm}{\centering\scriptsize \AR{جملة سنين مفردة تزاد او}\\\AR{تنقص}\\Intervalla annorum\\quae adduntur aut de-\\trahuntur.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{تنقص مما يستانف وتزاد}\\\AR{على ما تقدم}\\Demitur de eo\\quod futurum est,\\et additur ei quod\\praecessit.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{تزاد على ما يستانف}\\\AR{وتنقص مما تقدم}\\Additur ei quod\\futurum est, et de-\\mitur de eo quod\\praecessit.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{تزاد على ما يستانف}\\\AR{وتنقص مما تقدم}\\Additur ei quod\\futurum est, et de-\\mitur de eo quod\\praecessit.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{تزاد على ما يستانف}\\\AR{وتنقص مما تقدم}\\Additur ei quod\\futurum est, et de-\\mitur de eo quod\\praecessit.\par\vspace{0.7mm}} \\ \hline\hline
50 & \makebox[\Dw][r]{5\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{34\rlap{″}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{‴}} & \makebox[\Dw][r]{348\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{″}} & \makebox[\Dw][r]{114\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{″}} & \makebox[\Dw][r]{234\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{24\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{12\rlap{″}} \\
100 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{336}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{108}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
200 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{98}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{217}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
300 & \makebox[\Dw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{288}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{328}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
400 & \makebox[\Dw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
500 & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{240}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
600 & \makebox[\Dw][r]{66}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{292}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{32}{182mm}{S}{000}
\begin{center}{\small f. 172,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول الاجتماعات والاستقبالات الوسطى في السنين المصرية المبسوطة}}\\\textbf{Tabula mediarum coniunctionum et oppositionum in singulis annis Aegyptiis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{السنون المبسوطة}\\Singuli anni.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{زيادات الايام}\\Incrementa dierum.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسطي النيّرين}\\Amborum luminarium\\motus medii.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العرض}\\Motus\\latitudinis Lunae.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{18\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{53\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{52\rlap{″}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{335\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{″}} & \makebox[\Dw][r]{38\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} \\
2 & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
3 & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
4 & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
5 & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
6 & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
7 & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
8 & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{6} \\[1.2mm]
9 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
10 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{321}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
11 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{271}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{211}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
12 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
13 & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
14 & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
15 & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{304}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
16 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{11} \\[1.2mm]
17 & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
18 & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
19 & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
20 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
21 & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
22 & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
23 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
24 & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
\hline\hline\end{tabular}\end{center}
\vspace{-1mm}\begin{center}\setlength{\tabcolsep}{4pt}\begin{tabular}{>{\centering\arraybackslash}p{13mm}>{\centering\arraybackslash}p{30mm}>{\centering\arraybackslash}p{30mm}>{\centering\arraybackslash}p{30mm}>{\centering\arraybackslash}p{30mm}}
25 & 0\textsuperscript{d} 57′ 13″ 5\textsuperscript{\textsc{iii}} 0\textsuperscript{\textsc{iv}} & 354° 1′ 35″ 6\textsuperscript{\textsc{iii}} 26\textsuperscript{\textsc{iv}} & 57° 21′ 44″ 0\textsuperscript{\textsc{iii}} & 117° 12′ 5″ 51\textsuperscript{\textsc{iii}} \\
\end{tabular}\end{center}\vspace{2mm}
\noindent\hspace*{6mm}\parbox{\dimexpr\textwidth-12mm}{\setlength{\parindent}{6mm}\indent \textit{Termini eclipsis Solis} (\AR{حدود كسوف الشمس}). — Si latitudinis motus medius a 159° 44′ ad 191° 16′ fuerit, a 0° ad 20° 16′, et a 348° 44′ ad 360°, poterit Sol deficere; alioquin nequibit.}\par\vspace{1mm}
\noindent\hspace*{6mm}\parbox{\dimexpr\textwidth-12mm}{\setlength{\parindent}{6mm}\indent \textit{Termini eclipsis Lunae} (\AR{وحدود كسوف القمر}). — Si medius latitudinis motus a 165° 13′ ad 194° 47′, a 0° ad 14° 47′, et a 345° 13′ ad 360° fuerit, poterit Luna deficere; alioquin nequibit.}\par\vspace{1mm}
\end{NTab}
\TabKey{tf-places}{Regiones et urbes}
\ArHid{235}\begin{NTab}{33}{178mm}{S}{000}
\begin{center}{\small Fol. 172,v.-175,r. = Textus, t. III, p. 234-241.}\end{center}
\begin{center}\fbox{\parbox{0.95\textwidth}{\centering\large\bfseries Tabula mediorum punctorum regionum, et sunt 94 regiones, iuxta quod\\in Libro Figurae Terrae invenitur.}}\end{center}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 1. Insula *Yūberniyā\newline *Breḥṭānīqā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{13°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{58°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} \\
\hangindent=4mm\hangafter=1 2. Insula *Alūyōn\newline *Brehṭānīqī. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 3. *Sfāniyā *Behṭiqā,\newline supra al–Andalus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} \\
\hangindent=4mm\hangafter=1 4. *Sfāniyā *Lusiṭāniyā,\newline al–Andalus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} \\
\hangindent=4mm\hangafter=1 5. *Sfāniyā *Ṭārāqūnī-\newline siyā, al–Andalus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 6. *Ghāliyā *Aqwīṭā-\newline niyā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} \\
\hangindent=4mm\hangafter=1 7. *Ghāliyā *Lūghdunī-\newline siyā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
\hangindent=4mm\hangafter=1 8. *Ghāliyā *Belghīqī. & 26 & 50 & 47 & 1 \\
\hangindent=4mm\hangafter=1 9. *Ghāliyā *Narbūnī-\newline siyā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} \\
\hangindent=4mm\hangafter=1 10. *Ǵehrmāniyā maior. & 34 & 2 & 52 & 0 \\
\hangindent=4mm\hangafter=1 11. *Rāṭiyā *Windeli-\newline qiyā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} \\
\hangindent=4mm\hangafter=1 12. *Nūrīqon. & 36 & 0 & 46 & 0 \\
\hangindent=4mm\hangafter=1 13. *Bānūniyā superior. & 39 & 30 & 47 & 13 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 14. *Bānūniyā inferior. & 41° & 2′ & 45° & 4′ \\
\hangindent=4mm\hangafter=1 15. *Īlūros *Libūrniyā. & 45 & 0 & 44 & 0 \\
\hangindent=4mm\hangafter=1 16. *Dalmāṭiyā. & 46 & 0 & 42 & 0 \\
\hangindent=4mm\hangafter=1 17. Paeninsula *Īṭāliyah. & 36 & 40 & 41 & 40 \\
\hangindent=4mm\hangafter=1 18. Insula Qurnos. & 32 & 0 & 40 & 2 \\
\hangindent=4mm\hangafter=1 19, Insula Sardāniyah. & 31 & 50 & 38 & 6 \\
\hangindent=4mm\hangafter=1 20. Insula Siqilliyah. & 39 & 8 & 36 & 19 \\
\hangindent=4mm\hangafter=1 21. *Sarmāṭiyah *Ew-\newline rōfī. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{49} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 22. *Ṭāwrīqī *Kersūnīsos\newline \AR{بارالاس} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{62} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 23. *Yāzūghūs *Mehṭā-\newline nīsā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 24. *Dāqiyā. & 50 & 0 & 46 & 0 \\
\hangindent=4mm\hangafter=1 25. *Muwehsiyā supe-\newline rior. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 26. *Muwehsiyā inferior. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 27. \AR{ماقى} regio al–Qusṭan-\newline ṭīniyyah [Constanti-\newline nopolis]. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 28. *Kersūnīsos \AR{اطربز}\newline \AR{ماليقه} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{41} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 1 (1). In latitudine cod. \AR{يح} 18° pro \AR{نح} 58° (iam a \Name{Lelewel} correctum).
\par\hangindent=8mm\hangafter=1 Nr. 3. Fortasse \AR{على} « supra » error pro \AR{من} « ex », aut \AR{وهي} « quae est » (cfr. nr. 4 et 5): \textit{al–Andalus} est nomen Arabicum Hispaniae.
\par\hangindent=8mm\hangafter=1 Nr. 6. In longitudine cod. \AR{يج} 13° pro \AR{يح} 18° (corr. \Name{Lelewel}).
\par\hangindent=8mm\hangafter=1 Nr 12. In long. cod. \AR{لد} 34° pro \AR{لو} 36°.
\par\hangindent=8mm\hangafter=1 Nr. 15 et 16 Tabula \Name{Ptolemaica} provinciarum « Illyriam quae etiam appellatur Dalmatia » (Ἰλλυρὶς ἡ καὶ Δαλματία) distinguit a Λιβουρνία.
\par\hangindent=8mm\hangafter=1 Nr. 21. Long. in cod. \AR{لز} 37° pro \AR{ٮز} = \AR{نز} 57°.
\par\hangindent=8mm\hangafter=1 Nr. 22. Latit. in cod. \AR{لح} 38° pro \AR{مح} 48° (corr. \Name{Lelewel}). — Vocem \AR{بارالاس} explicare nequeo; fortasse \textit{bārālyās} = παραλία « regio maritima »; cfr. \Name{Ptolemaei} \textit{Geographiam} III, 6, 1: Ἡ Ταυρικὴ Χερσόνησος περιορίζεται ..... ταῖς τοῦ τε Πόντου καὶ τοῦ Κιμμερίου Βοσπόρου ..... παραλίοις.
\par\hangindent=8mm\hangafter=1 Nr. 27. Pro \AR{ماقى} codicis lego \AR{ما في} « id quod est in »; sed fortasse est vocis \AR{ثراقي} \textit{Tharāqī} = Θρακία corruptio.
\par\hangindent=8mm\hangafter=1 Nr. 28. Verba \AR{اطربز ماليقه}, procul dubio corrupta, restituere nequeo.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) Legantur antea animadversiones generales ad has tabulas geographicas in fine tabularum omnium.}\par
\end{NTab}
\ArHid{236}\begin{NTab}{34}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 29. *Māqādhūniyā. & 50° & 0′ & 41° & 0′ \\
\hangindent=4mm\hangafter=1 30. *Īfīrūs. & 46 & 0 & 39 & 0 \\
\hangindent=4mm\hangafter=1 31. *Akhāyā. & 50 & 0 & 38 & 30 \\
\hangindent=4mm\hangafter=1 32. Insula *Hawbuwā\newline [Euboea]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 33. Paeninsula *Fūlūfū-\newline nīsūs [Peloponnesus]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 34. Insula *Qrīṭī. & 54 & 0 & 35 & 0 \\
\hangindent=4mm\hangafter=1 35. *Mawriṭāniyā *Ṭiǵi-\newline ṭāniyā, regio Ṭanǵah. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 36. *Mawriṭāniya *Qeh-\newline sarensiyā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 37. Regio Ifrīqiyah [A-\newline frica]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 38. *Nūmīdhiyah. & 30 & 30 & 30 & 0 \\
\hangindent=4mm\hangafter=1 39. *Fenṭāfūlūs [Penta-\newline polis]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{29} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 40. *Marmārīqī. & 52 & 0 & 28 & 0 \\
\hangindent=4mm\hangafter=1 41. *Lībuwāy. & 57 & 0 & 29 & 0 \\
\hangindent=4mm\hangafter=1 42. *Eghifṭos inferior, re-\newline gio Miṣr. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{61} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 43. *Thībāyis. & 62 & 0 & 24 & 0 \\
\hangindent=4mm\hangafter=1 44. *Lībuwāy intra Ifrī-\newline qiyah. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 45. Kūsh, quae supra\newline Miṣr. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{62°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} \\
\hangindent=4mm\hangafter=1 46. Kūsh interior, quae\newline ultra aequatorem. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{{\scriptsize\bfseries austr.}} \\
\hangindent=4mm\hangafter=1 47. *Bīthūniyā. & 58 & 0 & 42 & 0 \\
\hangindent=4mm\hangafter=1 48. *Āsiyā. & 58 & 0 & 38 & 0 \\
\hangindent=4mm\hangafter=1 49. *Frūǵiyā. & 63 & 0 & 38 & 0 \\
\hangindent=4mm\hangafter=1 50. *Lūqiyā. & 60 & 0 & 37 & 0 \\
\hangindent=4mm\hangafter=1 51. *Ghālāṭiyā *Qāriyā. & 62 & 0 & 41 & 0 \\
\hangindent=4mm\hangafter=1 52. *Faflāghūniyā. & 63 & 0 & 44 & 0 \\
\hangindent=4mm\hangafter=1 53. *Fānfūliyā. & 64 & 0 & 37 & 0 \\
\hangindent=4mm\hangafter=1 54. *Qāfādhūqiyā & 67 & 0 & 41 & 0 \\
\hangindent=4mm\hangafter=1 55. *Armīniyah minor. & 71 & 0 & 39 & 0 \\
\hangindent=4mm\hangafter=1 56. *Qilīqiyah, regio Ṭa-\newline rasūs. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{68} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 57. *Sarmāṭiyā, quae in\newline *Āsiyā. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{74} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{47} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 58. *Qūlkhīs. & 73 & 0 & 45 & 0 \\
\hangindent=4mm\hangafter=1 59. *Ībīriyā. & 75 & 0 & 45 & 0 \\
\hangindent=4mm\hangafter=1 60. *Albāniyā, regio al–\newline –Bāb. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{78} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 61. Armīniyah maior. & 77 & 0 & 41 & 0 \\
\hangindent=4mm\hangafter=1 62. Insula Qubrus [Cy-\newline prus]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{66} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 34. Cod. \AR{طرنقى}, sed manifeste \AR{قريطى} legendum (\textit{Qirīṭī} = Κρήτη). Insula plerumque ab Arabibus \textit{Aqrīṭish} vocatur; ita quoque ab ipso \Name{al-Battānī} p. 27, l. 6 textus Arabici.
\par\hangindent=8mm\hangafter=1 Nr. 35. Ṭanǵah est nomen Arabicum urbis quam nos \textit{Tangeri} vocamus.
\par\hangindent=8mm\hangafter=1 Nr. 36. In long. cod. \AR{يج} 13° pro \AR{يح} 18°.
\par\hangindent=8mm\hangafter=1 Nr. 42. Cod. \AR{ما} 41° pro \AR{صا} 61° (corr. \Name{Lelewel}). — \textit{Miṣr} est nomen Arabicum Aegypti.
\par\hangindent=8mm\hangafter=1 Nr. 43. Cod. \AR{مو} 46° pro \AR{صب} 62°.
\par\hangindent=8mm\hangafter=1 Nr. 44. Cod. \AR{يح} 18° pro \AR{لح} 38°.
\par\hangindent=8mm\hangafter=1 Nr. 45. Nomen \AR{كوش} corruptum in cod. in \AR{كونين}; est Biblicum \textit{Kūsh} = Aethiopia. \Name{Ptolemaeus}: Αἰθιοπία ὑπὸ Αἴγυπτον. — In lat. cod. \AR{لو} 36° pro \AR{ٮو} = \AR{يو} 16° (corr. \Name{Lelewel}).
\par\hangindent=8mm\hangafter=1 Nr. 46. Lat. in cod. sine punctis; lectio 12° \AR{يب} (et non \AR{نب} 52°) certissima est. \Name{Al-Khuwārizmī} quoque Kūsh al-wāghilah (i. e. interior) 50° 0′, 12° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 49 Long. in cod. \AR{صح} 68° pro \AR{صج} 63°. — Apud \Name{Ptolemaeum} Φρυγία non est provincia ab aliis seiuncta, sed est pars Asiae propriae (ἡ ἰδίως Ἀσία).
\par\hangindent=8mm\hangafter=1 Nr. 51. Apud \Name{Ptolemaeum} Καρία est pars provinciae Asiae propriae.
\par\hangindent=8mm\hangafter=1 Nr. 52. Apud \Name{Ptolemaeum} Παφλαγονία est pars Galatiae (Γαλατία).
\par\hangindent=8mm\hangafter=1 Nr. 57. In lat. cod. \AR{لز} 37° pro \AR{مز} 47°.
\par\hangindent=8mm\hangafter=1 Nr. 60. Al-Bāb « portam », vel Bāb al-Abwāb « portam portarum » appellabant Arabes Portas Albanias (Ἀλβάνιαι πύλαι), quae nunc angustiae \textit{Derbend} vocantur.
\par}
\end{NTab}
\begin{NTab}{35}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 63. Sūriyā profunda, re-\newline gio Ḥaleb [Aleppo] et\newline al–ʿAmq. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{71°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{36°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0′} \\
\hangindent=4mm\hangafter=1 64. Sūriyā *Fūnīqī, re-\newline gio al–Ghawr et Di-\newline mashq [Damasci]. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{71} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 65. Regio Iudaeorum, Fi-\newline lasṭīn. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{67} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 66. Regiones Arabum\newline scenitarum habitatae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{68} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{29} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 67. *Babilūniyā, regio\newline Bābil. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{78} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 68. *Athūr, regio al-Maw-\newline ṣil [Mossul]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{80} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 69. Ādharbayǵān. & 83 & 0 & 39 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 70. as–Sūs, regio al–Ah-\newline wāz. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{83°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} \\
\hangindent=4mm\hangafter=1 71. Regio Fāris. & 90 & 0 & 32 & 0 \\
\hangindent=4mm\hangafter=1 72. Regio [urbis] Iṣfahān. & 96 & 0 & 37 & 0 \\
\hangindent=4mm\hangafter=1 73. Kirmān deserta. & 96 & 0 & 32 & 0 \\
\hangindent=4mm\hangafter=1 74. Kirmān habitata. & 99 & 0 & 25 & 0 \\
\hangindent=4mm\hangafter=1 75. Regiones habitatae\newline Arabum scenitarum,\newline al-Yemen et al-Ḥiǵāz. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{83} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 76. Regio Ǵorǵān. & 95 & 0 & 40 & 0 \\
\hangindent=4mm\hangafter=1 77. Regio [urbis] Marw\newline ar–rūdh. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{104} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{41} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 78. Regio [urbis] Balkh. & 116 & 0 & 41 & 0 \\
\hangindent=4mm\hangafter=1 79. Regio aṣ–Ṣoghd. & 114 & 0 & 45 & 0 \\
\hangindent=4mm\hangafter=1 80. Regio ash–Shāsh. & 133 & 0 & 43 & 0 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 63. Sūriyā profunda est versio Graeci nominis Συρία κοίλη (Coelesyria). — Ḥaleb est urbs quam nos \textit{Aleppo} vocamus. — Al-ʿAmq fertilissima planities, N-E ab urbe Antiochia, quam flumina Qarā-ṣū, ʿAfrīn et Nahr al-ʿĀṣ (Orontes) irrigant; itaque regio fere nāḥiyah \textit{ar-Rīḥāniyyah} hodie appellata. Assyriace, in annalibus regis Tiglath Pileser, \textit{unḳi}. Cfr. \Name{Ritter}, \textit{Erdkunde}, 2. Ausg., t. XVII (1855), p. 1609-1617; \Name{M. Hartmann}, \textit{Das liwa Haleb}, Berlin 1895, p. 73 sqq. (ex Zeitschrift der Gesellschaft der Erdkunde, t. XXIX); \Name{Yāqūt}, III, 725; \Name{Abū ’l-fidā’}, p. 41 et 50 (= t. II, p. 51 et 62 vers.); \textit{Tāǵ al-ʿarūs}, Kahirae 1307 heg., t. VII, p. 24 et 25.
\par\hangindent=8mm\hangafter=1 Nr. 64. Fūnīqī = Φοινίκη. — Al-Ghawr (vel, ut hodie efferunt, al-Ghōr) est vallis Iordani.
\par\hangindent=8mm\hangafter=1 Nr. 65. Παλαιστίνη Ἰουδαία.
\par\hangindent=8mm\hangafter=1 Nr. 66. Vox « habitata » (al-ʿāmirah) confusio cum nr. 75 videtur; est Ἀραβία Πετραία.
\par\hangindent=8mm\hangafter=1 Nr. 69. Μηδία \Name{Ptolemaei}.
\par\hangindent=8mm\hangafter=1 Nr. 70. \Name{Ptolemaei} Σουσιανή. In inscriptionibus Palaeo-persicis cuneatis \textit{Uvža-}, unde \textit{Ahwāz} (plur. Arabicus e singul. \textit{hūz}) et hodiernum nomen \textit{Khūz-istān}; praecipua, Arabum aetate, urbs erat al-Ahwāz, hodie quoque ad sinistram fluminis Kārūn exstans. Nomen as-Sūs raro Arabes adhibebant.
\par\hangindent=8mm\hangafter=1 Nr. 71–75. Sunt \Name{Ptolemaei} Περσίς, Παρθία, Καρμανία Ἔρημος, Καρμανία, Ἀραβία εὐδαίμων.
\par\hangindent=8mm\hangafter=1 Nr. 76. \Name{Ptolemaei} Ὑρκανία; nomen Graecum et Arabicum ab eadem voce Zendica \textit{vĕhrka-} proveniunt.
\par\hangindent=8mm\hangafter=1 Nr. 77. Μαργιανή; in inscriptionibus Palaeo-persicis cuneatis \textit{Margu-}; in Zendica (vel Avestica) lingua \textit{mōuru-}, unde Marw Persarum recentiorum et Arabum. — Marw ar-rūdh (Persice Marw-i-rōdh « Marw fluminis ») erat urbs ad ripam dexteram fluminis Murgh-āb, 30 circiter kilometra E-S-E urbis Pangdeh (i. e. « quinque vici »); hodie Turcico nomine \textit{Marw-čūq} \AR{مروچوق} « parva Marw » (in mappis Maruchak, Marutschak) appellata. Cum Marw ash-shāhiǵān « Marw regia » ne confundatur, cuius ruinae parum ab ortu urbis Merw exstant.
\par\hangindent=8mm\hangafter=1 Nr. 78. Βακτριανή; in inscriptionibus Palaeo-persicis cuneatis \textit{Bākhtri-sh}, in Avesta \textit{Bākhdhi-}, Pehlevice \textit{Bākhr} vel \textit{Balkh}, unde nomen urbis hodiernae.
\par\hangindent=8mm\hangafter=1 Nr. 79. Σογδιανή \Name{Ptolemaei}.
\par\hangindent=8mm\hangafter=1 Nr. 80. Incertum in cod. utrum \AR{قلح} an \AR{قلج}; longitudo ergo potest \AR{قلح} 138°, \AR{قلج} 133°, \AR{قيح} 118°, \AR{قيج} 113°, \AR{قنح} 158°, \AR{قنج} 153° legi. Ash-Shāsh erat regio quam Σάκαι incolebant; urbs praecipua Binkat, \Name{Ptolemaei} Λίθινος πύργος « Turris lapidea » (\textit{Geogr.}, VI, 13, 2), hodie \textit{Tāshkend} \AR{تاشكند} (Turcice = « urbs lapidea »). Est igitur Σακῶν θέσις Ptolemaei, qua re lectionem 133° deligo, licet male cum longitudine Arabica urbis aṭ-Ṭurāraband (sub nr. 196) componatur. Rectius \Name{al-Khuwārizmī} Graecam longitudinem reiecerat, et provinciae « ash-Shāsh atque Ṭurāraband » 98° 0′ long., 42° 0′ lat. tribuerat.
\par}
\end{NTab}
\ArHid{237}\begin{NTab}{36}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 81. Regio at–Turk citra\newline montem *Himāwus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{120°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} \\
\hangindent=4mm\hangafter=1 82. Regio at–Turk trans\newline montem. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{150} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 83. Regio Ṭabaristān. & 165 & 0 & 45 & 0 \\
\hangindent=4mm\hangafter=1 84. Regio Herāt. & 104 & 0 & 37 & 0 \\
\hangindent=4mm\hangafter=1 85. Regio Farghānah. & 116 & 0 & 35 & 0 \\
\hangindent=4mm\hangafter=1 86. Regio Siǵistān. & 108 & 0 & 29 & 0 \\
\hangindent=4mm\hangafter=1 87. Regio ar–Rukhkhaǵ. & 115 & 0 & 29 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Regionum nomina. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 88. Regio as-Sind. & 110° & 0′ & 23° & 0′ \\
\hangindent=4mm\hangafter=1 89. Al–Hind, quae intra\newline flumen Ghanǵis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{132} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 90. Al–Hind, quae extra\newline flumen. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{150} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 91. Insula Sarandīb. & 124 & 0 & 3 & 0 \\
\hangindent=4mm\hangafter=1 92. Centrum regionum\newline Ḥimyar. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{82} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} \\
\hangindent=4mm\hangafter=1 93. Regio aṣ–Ṣīn. & 177 & 0 & 22 & 0 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 81. \Name{Ptolemaei} Σκυθία ἡ ἐντὸς Ἰμάου ὄρους.
\par\hangindent=8mm\hangafter=1 Nr. 82. Σκυθία ἡ ἐκτὸς Ἰμάου ὄρους.
\par\hangindent=8mm\hangafter=1 Nr. 83. Ṭabaristān est regio Persica ad littus australe Caspii Maris, quam hodie \textit{Māzanderān} vocant; continebatur igitur provinciis Media et Hyrcania iam sub nr. 69 et 76 memoratis. Numeri et collatio catalogi Ptolemaici provinciarum sine dubio ostendunt Σηρικὴ intelligendam esse. Error ut sub nr. 85.
\par\hangindent=8mm\hangafter=1 Nr. 84. Ἀρεία \Name{Ptolemaei}. Cfr. nr. 191 et 232.
\par\hangindent=8mm\hangafter=1 Nr. 85. Farghānah (in mappis nostris Fergana) erat et est regio ad medium cursum fluminis Sīr–daryā; urbs caput olim Akhsīkat; aliae urbes magnae Khōqand, Andiǵān, Nāmanǵān, Marghīlān (vel Marghīnān). Igitur iam continebatur provincia Sacorum, nr. 80. Sed numeri et catalogus \Name{Ptolemaei} satis ostendunt hic de Παροπανισάδαι agi, i. e. de regione cuius caput nunc Kābul. Error ut sub nr. 83.
\par\hangindent=8mm\hangafter=1 Nr. 86, 87, 88. Sunt Δραγγιανή, Ἀραχωσία, Γεδρωσία.
\par\hangindent=8mm\hangafter=1 Nr. 90. Ἰνδικὴ ἡ ἐκτὸς Γάγγου ποταμοῦ. Long. in cod. \AR{قف} 180° pro \AR{قن} 150° (corr. \Name{Lelewel}).
\par\hangindent=8mm\hangafter=1 Nr. 91. Iidem numeri apud \Name{al-Khuwārizmī}; Ταπροβάνη \Name{Ptolemaei} (hodie \textit{Ceylon}).
\par\hangindent=8mm\hangafter=1 Nr. 92. Deest apud \Name{Ptolemaeum} tanquam provincia; nam Ὁμηριτῶν χώρα, regio Ḥimyaritarum (nimirum al-Yemen et Ḥaḍramūt), iam continetur provincia Arabiae Felicis (nr. 75). — In long. cod. \AR{قب} 102° pro \AR{فب} 82° (corr. \Name{Lelewel}).
\par\hangindent=8mm\hangafter=1 Nr. 93. Σῖναι \Name{Ptolemaei}.
\par}
\end{NTab}
\begin{NTab}{37}{178mm}{S}{000}
\begin{center}\fbox{\parbox{0.95\textwidth}{\centering\large\bfseries Tabula latitudinum et longitudinum urbium, iuxta quod reperitur\\in Libro Figurae [Terrae] et quod etiam probatum est.}}\end{center}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 94. *[Ǵīrā] *mītrūfūlis. & 36° & 30′ & 18° & 0′ \\
\hangindent=4mm\hangafter=1 95. *Niǵīrā. & 25 & 5 & 17 & 15 \\
\hangindent=4mm\hangafter=1 96. \AR{سونا ثليا} & 80 & 0 & 16 & 30 \\
\hangindent=4mm\hangafter=1 97. *Sāffārā. & 78 & 0 & 14 & 30 \\
\hangindent=4mm\hangafter=1 98. Insula *Sarāfis. & 94 & 0 & 17 & 30 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 99. *Thīnā. & 180° & 0′ & 13° & 0′ \\
\hangindent=4mm\hangafter=1 100. *Diyusfūlīs maxima. & 62 & 0 & 23 & 50 \\
\hangindent=4mm\hangafter=1 101. *Uwasīs maior [sic!]. & 59 & 50 & 28 & 30 \\
\hangindent=4mm\hangafter=1 102. \AR{بجلزا} [vel \AR{بجلنرا}?]. & 43 & 0 & 23 & 30 \\
\hangindent=4mm\hangafter=1 103. Mekkah, custodita & & & & \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 94 Cod. \AR{جسروقولس} quod recte iam \Name{Lelewel} interpretatus est. — \Name{Ptol.} \textit{Geogr.}, IV, 6, 31: Γεῖρα μητρόπολις 36° 0′, 18° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 95. \Name{Ptol.} IV, 6, 27: Νίγειρα 25° 40′, 17° 40′. \Name{Al-Khuwārizmī} \textit{Nighīrā} scribit (ut \Name{Edrisi}, \textit{Description de l’Afrique et de l’Espagne} ed. Dozy et de Goeje, p. 30 textus; vers. Jaubert I, 107) cum numeris 25° 30′, 18° 20′.
\par\hangindent=8mm\hangafter=1 Nr. 96. Corruptela vix emendabilis. Proposuerat \Name{Lelewel} Σάββαθα μητρόπολις (in Arabia Felici, \Name{Ptol.} VI, 7, 38: 87° 0′, 16° 30′); sed differentia in longitudinibus male explicari potest tanquam ex amanuensium erroribus orta. Probabilius est \AR{ف} 80° pro \AR{ى} 10° scriptum exstare. et urbem esse Ἰάρζειθα in Libya interiore (\Name{Ptol.} IV, 6, 6: 10° 0′, 15° 30′), cuius etiam in enumerandis provinciis \Name{Ptolemaeus} (VIII, 16, 4) separatim meminit. Urbem, cum iisdem Ptolemaei numeris, \Name{al-Khuwārizmī} quoque recepisse videtur; in cod. Strassburgensi nomen tineis erosum est, qua re tantum \AR{ا}.....\AR{ا}... supersunt, sed in numeris nulla dubitatio exstat. Qua re vera Albatenii lectio \AR{يارزثا} Yārzithā, non \AR{سباثا} Sabbāthā, videtur.
\par\hangindent=8mm\hangafter=1 Nr. 97. Cum \Name{Lelewel} pro \AR{سافقاوا} codicis lego \AR{ساففارا} i. e. Σάπφαρα μητρόπολις (VI, 7, 41: 78° 0′, 14° 30′), qua re pro \AR{يز} 17° cod. in lat. \AR{يد} 14° restituo. Est Ẓafār regionis al-Yemen, praecipua Ḥimyaritarum urbs, et diversa a Ẓafār regionis Mahrah sub nr. 241 indicata. Ex \Name{al-Hamdānī}, \textit{Geographie der arabischen Halbinsel} hrsg. von D. H. Müller, Leiden 1884–91, p. 44, l. 18 sqq., scimus eam sub eodem fere meridiano quo urbem Ṣanʿā’ fuisse, ab austro huius urbis 1° latitudinis gradu; erat ergo prope hodiernam Yarīm; cfr. \Name{M. Hartmann}, \textit{Jamānijāt} in Zeitschrift für Assyriologie, X, 1895, p. 163–64. \Name{H. C. Kay} in adnotationibus ad \textit{Yaman, its early mediaeval history by} Najm ad-din \Name{ʿOmārah}, London 1892, p. 246, eam putat esse vicum \textit{Yaḥḍib al-ʿUlū} parum ab austro Yarīm. An Σαφαρ μητρόπολις \textit{Peripli Maris Erythraei} ipsa Σάπφαρα Ptolemaei sit, incertum est; affirmat \Name{Glaser}, \textit{Skizze der Geschichte und Geographie Arabiens}, Berlin 1890, t. II, p. 241; negat \Name{C. de Landberg}, \textit{Arabica}, Leide 1898, t. V, p. 56 adn., qui Σαφαρ Peripli in ruinis nunc \textit{Thafar} \AR{ثفر} dictis prope Naqb al-Hagar \AR{نقب الهجر} (in Ḥaḍramūt) ponit. — Long. et lat. Ptolemaicae sunt, qua re nullo modo cum long. et lat. Ṣanʿā’ (nr. 180) componuntur.
\par\hangindent=8mm\hangafter=1 Nr. 98. Nomen in cod. corruptum \AR{سراقس}, et long. \AR{صد} 64° pro \AR{ضد} 94°; iam \Name{Lelewel} intellexit esse Σαραπίδος νῆσος ad littora sinus Σαχαλίτης in Arabia austro-orientali, nimirum insulam hodie \textit{al-Maṣīrah} dictam. \Name{Ptol.} VI, 7, 46 (et cfr. VIII, 22, 18): 94° 0′, 10° 30′ (sed versiones Latinae 17° 30′, ut al-Battānī, habent); \Name{Ritter}, \textit{Erdkunde}, t. XII (1846), p. 348–350 (ubi nomen Massera).
\par\hangindent=8mm\hangafter=1 Nr. 99. Codicis \AR{بثبا} iam \Name{Lelewel} correxit; \Name{Ptol.} VII, 3, 6: μητρόπολις Θῖναι 180° 40′, 3° 0′ austr.
\par\hangindent=8mm\hangafter=1 Nr. 100. \Name{Ptol.} IV, 5, 73: Διὸς πόλις μεγάλη 62° 0′, 25° 30′. Sunt Thebae Aegypti.
\par\hangindent=8mm\hangafter=1 Nr 101. Manifestus error pro « parva » (cfr. nr. 108); in lat. pro \AR{كج} 23° codicis legendum \AR{كح} 28°. \Name{Ptol.} IV, 5, 37: Ὄασις μικρά 60° 15′, 28° 45′; hodie \textit{al-Wāḥ ad-Dākhil}.
\par\hangindent=8mm\hangafter=1 Nr. 102. Quid sit nescio. \Name{Lelewel} proposuit promontorium Βάζιον ἄκρα (\Name{Ptol.} IV, 5, 15: 65° 0′, 23° 0′) ad littora maris Rubri, cui nomen hodie \textit{Rās an-Nāshif}; qua re long. \AR{مج} 43° emendavit \AR{صج} 63°. Sed res mihi vehementer dubia videtur.
\par\hangindent=8mm\hangafter=1 Nr. 103. Numeri a \Name{Ptolemaei} differunt (VI, 7, 32: Μακοράβα 73° 20′, 22° 0′); \Name{al-Khuwārizmī} 67° 0′,
\par}
\end{NTab}
\begin{NTab}{38}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 \phantom{103.} [a Deo], cuius long.\newline iuxta quod probatum\newline est 77° 53′. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{71°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{21°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{40′} \\
\hangindent=4mm\hangafter=1 104. Yathrib sancta [al–\newline Medīnah]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{75} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 105. *Khalqīdhun [sic]\newline maxima. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} \\
\hangindent=4mm\hangafter=1 106. *Lehfṭis maior. & 41 & 0 & 31 & 0 \\
\hangindent=4mm\hangafter=1 107. *Qāṭābāthmūs maior. & 54 & 30 & 31 & 10 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 108. *Uwasīs maior. & 59° & 5′ & 27° & 10′ \\
\hangindent=4mm\hangafter=1 109. Al–Iskandariyyah\newline [Alexandria] in Ae-\newline gypto. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{60} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{18} \\
\hangindent=4mm\hangafter=1 110. *Qaysāriyā *afūmi-\newline yūs. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{67} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} \\
\hangindent=4mm\hangafter=1 111. Filasṭīn. & 66 & 15 & 32 & 30 \\
\hangindent=4mm\hangafter=1 112. \AR{سقراطاوس} & 67 & 30 & 33 & 40 \\
\hangindent=4mm\hangafter=1 113. ʿAsqalān & 65 & 0 & 31 & 50 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 21° 0′. Latitudo Albateniana confirmatur tabula ascensionum obliquarum urbis, f. 182,v., et satis bene cum latitudine urbis aṭ-Ṭā’if componitur (nr. 193); at differentia longitudinum explicari nequit, cum, in mappis nostris, 40′ vel 1° sit. Similiter long. Medinae (nr. 104) nullo modo cum utroque numero Meccae convenit. Omnium harum urbium plerumque longitudines ita sunt apud Arabes: Mekkah 77° 0′, aṭ-Ṭā’if 77° 30′, al-Medīnah 75° 20′; sed omnes ab itinerariis potius quam a bonis observationibus astronomicis deductae esse videntur. — \Name{J. J. Hess}, \textit{Die geographische Lage Mekka’s und die Strasse von Gidda nach Mekka}, Freiburg i. S. 1900, e recentiorum itinerariorum comparatione (nam observatio astronomica anno 1807 a \Name{Badia y Leblich} i. e. \Name{Ali Bey el Abassi} suscepta parum bona fuit) deduxit pro templo Kaʿbah 39° 52′.5 long. E Gr. (possibilis error ± 3′.2), 21° 21′.7 (possibilis error ± 3′.8) lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 104. Numeri non Ptolemaici; \Name{Ptol.} VI, 7, 31: Ἰαθρίππα ed Nobbe Λαθρίππα) 71° 40′, 23° 20′. Est urbs post Mahometum \textit{al-Medīnah} dicta; \Name{al-Khuwārizmī} 65° 20′, 25° 0′, et cfr. nr. 103. — Coordinatae adhuc incertae, nam ab itinerariis deductae; \Name{G. Cora}, \textit{L’Hegiaz settentrionale} (in Cosmos di Guido Cora, t. VIII, Torino 1884–85, p. 347–48) ex itinere diligentissimo Ṣādiq Bey supputavit 39° 53′ E Gr., 24° 34′ lat. N; \Name{H. Kiepert}, anno 1864, 40° 3′ $\tfrac{1}{2}$, 24° 27′ $\tfrac{1}{2}$ delegerat, \Name{B. Hassenstein} (1881) 40° 2′, 24° 26′; \Name{C. M. Doughty} (1884) 39° 58′ $\tfrac{1}{4}$, 24° 30′; \Name{H. Habenicht} (1887) 40° 0′, 24° 26′ $\tfrac{1}{3}$.
\par\hangindent=8mm\hangafter=1 Nr. 105. Carthaginis nomen Graecum Καρχηδὼν μέγα ἄστυ (\Name{Ptol.} IV, 3, 7: 34° 50′, 32° 40′), Arabibus iam ignotum, confudit cum notissima Χαλκηδών, Arabice Khalqīdhūn, Bithyniae urbe ad Bosphori littus. Fortasse \AR{ى} 10′ long. est facilis lapsus calami pro \AR{ن} 50′.
\par\hangindent=8mm\hangafter=1 Nr. 106. \Name{Ptol.} IV, 3, 13: Λέπτις μεγάλη 42° 0′, 31° 40′. — Arabica nominis forma, ut iam apud \Name{al-Yaʿqūbī} ed. de Goeje, p. 346, occurrit et hodie quoque viget, \textit{Lebdah} est.
\par\hangindent=8mm\hangafter=1 Nr. 107. \Name{Ptol.} IV, 5, 4: Καταβαθμὸς μέγας 54° 30′, 31° 15′; \Name{al-Khuwārizmī}: Qadabathmūs 46° 0′, 31° 30′. — Marmaricae urbs ad Mediterranei littus; versio Arabica Graeci nominis, \textit{al-ʿAqabah al-kabīrah} « magna (montis) declivitas », est hodiernum loci nomen.
\par\hangindent=8mm\hangafter=1 Nr. 108. Cfr. ad nr. 101. — \Name{Ptol.} IV, 5, 37: Ὄασις μεγάλη 59° 50′, 26° 55′; hodie \textit{Wāḥ al-Khāriǵah}.
\par\hangindent=8mm\hangafter=1 Nr. 109. Ptol. IV, 5, 9: Ἀλεξάνδρεια 60° 30′, 31° 0′; \Name{al-Khuwārizmī} 51° 20′, 31° 5′. — Cfr. animadversiones in fine huius tomi. — Pharus novus (in extremitate occidentali) 29° 51′ 39″ E Gr., 31° 11′ 43″ N.
\par\hangindent=8mm\hangafter=1 Nr. 110. \Name{Ptol.} V, 15, 21: Καισάρεια πανιάς 67° 40′, 33° 0′; quam geographi Arabici omnes nomine hodierno \textit{Bāniyās} appellant. Est prope Iordani fontes, nec cum Bāniyās ad Syriae littus, 35° 11′ $\tfrac{1}{2}$ lat. N., confundenda. Cfr. \Name{M. Van Berchem}, \textit{Le château de Bânyâs et ses inscriptions}, in Journal Asiatique, ser. VIII, t. 12, 1888, p. 440-470.
\par\hangindent=8mm\hangafter=1 Nr. 111. Apud Arabicos geographos est nomen regionis (Palaestinae); sed hic, ut iam \Name{Lelewel} agnovit, Καισάρεια στράτωνος (\Name{Ptol.} V, 16, 2: 66° 15′, 32° 30′), Romanorum tempore caput Palaestina, et ab Arabibus olim et hodie \textit{Qaysāriyyah} \AR{قيسارية} appellata. Ad maris littus, 32° 30′ 0″ lat.
\par\hangindent=8mm\hangafter=1 Nr. 112. Nomen ignotum et procul dubio valde corruptum. Minime probanda coniectura \Name{Lelewel}: Καπαρκοτνεῖ (V, 16, 4) 67° 15′, 32° 35′.
\par\hangindent=8mm\hangafter=1 Nr. 113. Ἀσκαλών (V, 16, 2) 65° 10′, 31° 40′; \Name{al-Khuw.} 55° 20′, 33° 0′; iuxta hodiernos 31° 39′ 40″ lat.
\par}
\end{NTab}
\begin{NTab}{39}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 114. Sabasṭiyah. & 66° & 30′ & \textit{31°} & \textit{50′} \\
\hangindent=4mm\hangafter=1 115. ar–Ramleh. & 65 & 50 & \textit{31} & \textit{35} \\
\hangindent=4mm\hangafter=1 116. *Lādhiqiyyā *Frūǵis. & 59 & 45 & 38 & 40 \\
\hangindent=4mm\hangafter=1 117. Insula Rūdhis. & 58 & 40 & 36 & 0 \\
\hangindent=4mm\hangafter=1 118. \AR{سلماوس} & 66 & 45 & 35 & 30 \\
\hangindent=4mm\hangafter=1 119. Ṭarasūs. & 67 & 40 & 36 & 55 \\
\hangindent=4mm\hangafter=1 120. Adhanah. & 68 & 15 & 36 & 50 \\
\hangindent=4mm\hangafter=1 121. al–Maṣṣīṣah. & 68 & 50 & 36 & 45 \\
\hangindent=4mm\hangafter=1 122. al–Lādhiqiyyah. & 68 & 30 & 35 & 5 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 123. Aṭrābulus [Tripo-\newline lis]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{67°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20′} \\
\hangindent=4mm\hangafter=1 124. ʿIrqah [vel ʿArqah]. & 68 & 30 & 34 & 0 \\
\hangindent=4mm\hangafter=1 125. Ṣūr [Tyrus]. & 67 & 0 & 33 & 20 \\
\hangindent=4mm\hangafter=1 126. Ṣaydā’ [Sidon]. & 67 & 20 & 33 & 30 \\
\hangindent=4mm\hangafter=1 127. ʿAkkā. & 66 & 50 & 33 & 0 \\
\hangindent=4mm\hangafter=1 128. Ḥimṣ. & 69 & 5 & 34 & 0 \\
\hangindent=4mm\hangafter=1 129. ar–Rastan. & 69 & 30 & 34 & 10 \\
\hangindent=4mm\hangafter=1 130. Ḥamāh. & 69 & 30 & 34 & 20 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 114. In long. pro \AR{صر} 67° cod. lego \AR{صو} 66°; Σεβαστὴ Ἰουδαίας (V, 16, 6): 66° 40′, 32° 20′. Hodie \textit{Sebasṭiyah}, Hebraeorum Samaria, N-W urbis Nābulus, 32° 16′ $\tfrac{1}{2}$ lat.; qua re latitudo Ptolemaica multo Albateniana melior. Sud suspicor in codice, ob calami lapsum, latitudinem urbis praecedentis repetitam esse.
\par\hangindent=8mm\hangafter=1 Nr. 115. Ei nihil apud \Name{Ptolemaeum} respondet; \Name{al-Khuwār.} 55° 40′, 32° 40′. Notus vicus inter Yāfā (Giaffa) et Ierusalem, 31° 55′ $\tfrac{2}{3}$ lat. N; ergo lat. Albateniana nimis parva respectu ʿAsqalān (nr. 113) et Ierusalem (nr. 273). Exspectandus erat numerus inter 32° et 32° 10′.
\par\hangindent=8mm\hangafter=1 Nr. 116. Λαοδίκεια ἐπὶ Λύκῳ (V, 2, 18) 59° 15′, 38° 40′; hodie \textit{Eskī Ḥiṣār}. Sed iuxta \Name{Ptolemaeum} ad Cariam, non ad Phrygiam pertinebat.
\par\hangindent=8mm\hangafter=1 Nr. 117. Λίνδος Ῥόδου (V, 2, 34) 58° 40′, 36° 0′; \Name{al-Khuwār.} 50° 0′, 35° 30′. Vocales posui ut \Name{al-Bekrī} 431 et \Name{Yāqūt} II, 832 iubent.
\par\hangindent=8mm\hangafter=1 Nr. 118. Nomen Arabibus ignotum; Σαλαμὶς Κύπρου (V, 14, 3) 66° 40′, 35° 30′; cfr. quoque nr. 62.
\par\hangindent=8mm\hangafter=1 Nr. 119. Ταρσός (V, 8, 7) 67° 40′, 36° 50′; \Name{al-Khuwār.} 58° 0′, 36° 55′.
\par\hangindent=8mm\hangafter=1 Nr. 120. Ἄδανα (V, 8, 7) 68° 15′, 36° 50′. Iussu imperiali dato 16 raǵab 1290 heg. (9 Sept. 1873) nomen Turcae scribunt \AR{اطنه}, licet \textit{Adana} efferant; v. \Name{Foy}, \textit{Der Purismus bei den Osmanen}, in Mittheilungen des Seminars für oriental. Sprachen, t. I, pars II, Berlin 1898, p. 38.
\par\hangindent=8mm\hangafter=1 Nr. 121. In cod. long. \AR{صر} 67° manifestus error pro \AR{صح} 68°, urbs enim ab ortu, non ab occasu Adanah est. \Name{Ptol.} (V, 8, 7): Μοψουεστία 68° 50′, 36° 45′; \Name{al-Khuwār.} 59° 40′, 36° 0′ (vel 45′?). Forma Albateniana nominis est quae semper Arabici scriptores adhibebant; Turcae hodie \textit{Missīs} \AR{مسيس} scribunt. Ad ripam sinistram fluminis Pyrami (Ǵīḥān); \Name{Ritter}, \textit{Erdkunde}, t. XIX (1859), p. 97-111.
\par\hangindent=8mm\hangafter=1 Nr. 122. Λαοδίκεια (V, 15, 3) 68° 30′, 35° 5′; \Name{al-Khuwār.} 61° 0′, 35° 0′. Hodierni lat. 35° 31′ statuerunt.
\par\hangindent=8mm\hangafter=1 Nr. 123. Τρίπολις (V, 15, 4) 67° 30′, 34° 30′; \Name{al-Khuwār.} 60° 35′, 34° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 124. Ἄρκα (V, 15, 21) 68° 20′, 34° 0′; \Name{al-Khuwār.} 61° 15′, 34° 16′. Ab antiquis etiam Caesarea appellata; ruinae in \textit{Tell ʿArqah}; \Name{Ritter}, t. XVII (1855), p. 808-811.
\par\hangindent=8mm\hangafter=1 Nr. 125. Τύρος (V, 15, 5 et 27) 67° 0′, 33° 20′; \Name{al-Khuwār.} 59° 15′, ..... (1).
\par\hangindent=8mm\hangafter=1 Nr. 126. Σιδών (V, 15, 5) 67° 10′, 33° 40′; \Name{al-Khuwār.} 59° 20′, .....
\par\hangindent=8mm\hangafter=1 Nr. 127. Πτολεμαΐς (V, 15, 5) 66° 50′, 33° 0′; \Name{al-Khuwār.} 58° 25′, .....
\par\hangindent=8mm\hangafter=1 Nr. 128. Ἔμισσα (V, 15, 19) 69° 40′, 34° 0′; \Name{al-Khuwār.} 61° 10′, 34° 0′. Nomen hodie \textit{Ḥomṣ} efferunt; iuxta observationes astronomicas a \Name{Vignes} anno 1864 institutas, 36° 42′ 22″ E Gr., 34° 43′ 20″ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 129. Deest apud \Name{Ptolemaeum} et \Name{al-Khuwār.} — \textit{Arethusa} veterum; ad ripam dexteram Orontis (Nahr al-ʿĀṣ) in via quae a Ḥimṣ ad Ḥamāh pergit, \Name{Ritter} XVII (1855), p. 1028-30; \Name{Ed. Sachau}, \textit{Reise in Syrien und Mesopotamien}, Leipzig 1883, p. 65-66 (qui male Restân scribit).
\par\hangindent=8mm\hangafter=1 Nr. 130. Lat. in cod. \AR{له} 35° pro \AR{لد} 34° (corr. \Name{Lelewel}). Ἐπιφάνεια (V, 15, 16) 69° 35′, 34° 25′; \Name{al-Khuwār.} 62° 15′ (?), ..... Iuxta observationes astronomicas \Name{Vignes} anni 1864, 36° 43′ 39″ E Gr., 35° 8′ N.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) Latitudines quarumdam Syriae urbium nimis sunt in al-Khuwārizmī codice corrupta ut nunc referri queant.}\par
\end{NTab}
\ArHid{238}\begin{NTab}{40}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 131. Salamiyyah. & 69° & 50′ & 34° & 50′ \\
\hangindent=4mm\hangafter=1 132. Fāmiyah [Apamea]. & 70 & 0 & 34 & 45 \\
\hangindent=4mm\hangafter=1 133. Dimashq [Damas-\newline cus]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{69} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 134. Baʿlabakk [Baalbek]. & 68 & 20 & 33 & 15 \\
\hangindent=4mm\hangafter=1 135. Tadmur. & 72 & 0 & 34 & 0 \\
\hangindent=4mm\hangafter=1 136. Ḥaleb [Aleppo]. & 71 & 0 & 34 & 50 \\
\hangindent=4mm\hangafter=1 137. Qinnasrīn. & 70 & 40 & 35 & 35 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 138. Maʿarrat an-Nuʿmān & 69° & 55′ & 34° & 0′ \\
\hangindent=4mm\hangafter=1 139. Qūros. & 70 & 10 & 36 & 20 \\
\hangindent=4mm\hangafter=1 140. Dolūk. & 70 & 40 & 37 & 0 \\
\hangindent=4mm\hangafter=1 141. Raʿbān. & 71 & 0 & 37 & 15 \\
\hangindent=4mm\hangafter=1 142. Anṭākiyah [Antio-\newline chia]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{69} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} \\
\hangindent=4mm\hangafter=1 143. Malaṭyah. & 71 & 0 & 39 & 0 \\
\hangindent=4mm\hangafter=1 144. Shimshāṭ. & 73 & 20 & 38 & 40 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 131. Lat. in cod. \AR{لو ه} 36° 5′ pro \AR{لد ن} 34° 50′; cfr. nr. 129 et 130. \Name{Al-Khuwār.} 62° 45′, ..... — \textit{Salaminias} veterum; hodie \textit{Salamiyyah} vel \textit{Salamyah}, E-S-E urbis Ḥamāh, 37° 7′ E Gr., 35° 1′ N.
\par\hangindent=8mm\hangafter=1 Nr. 132. Ἀπάμεια (V, 15, 19) 70° 0′, 34° 45′; \Name{al-Khuwār.} 62° 20′, 34° 20′. Hodie \textit{Qalʿat al-Maḍīq} ab ortu Orontis.
\par\hangindent=8mm\hangafter=1 Nr. 133. Δαμασκός (V, 15, 22) 69° 0′, 33° 0′; \Name{al-Khuwār.} 60° 0′, 33° 0′. Anno 1860 longitudinem telegraphice \Name{Mansell} determinavit 36° 18′ 24″ E Gr., lat. 33° 30′ $\tfrac{1}{2}$ N.
\par\hangindent=8mm\hangafter=1 Nr. 134. Ἡλίου πόλις (V, 15, 22) 68° 40′, 33° 40′.
\par\hangindent=8mm\hangafter=1 Nr. 135. Πάλμυρα (V, 15, 24) 71° 30′, 34° 0′; \Name{al-Khuwār.} 66° 0′ (vel 67° ?), 35° 0′. Anno 1864 \Name{Vignes} astronomice 38° 14′ 44″ E Gr., 34° 32′ 30″ N invenit.
\par\hangindent=8mm\hangafter=1 Nr. 136. Χαλυβών (V, 15, 17) 71° 20′, 35° 0′; \Name{al-Khuwār.} 63° 0′, ..... Arx urbis, iuxta \Name{Chesney} observationibus anni 1835, 37° 9′ E Gr., 36° 11′ 38″ N (\Name{Niebuhr} 36° 11′ 32″).
\par\hangindent=8mm\hangafter=1 Nr. 137. Χαλκίς (V, 15, 18) 70° 30′, 35° 20′. Post X Chr. saec. pristinum splendorem amisit; eius ruinae \textit{Qinnasrīn} ab Arabibus, \textit{Eskī Ḥaleb} a Turcis dictae, sunt ubi flumen Quwayq in paludem al-Matkh influit, 37° E Gr., 36° N iuxta mappam \Name{R. Kiepert}, \textit{Syrien und Mesopotamien}, 1 : 850000 (ad librum \Name{M. von Oppenheim}, \textit{Vom Mittelmeer zum Persischen Golf}, Berlin 1899-1900, t. I). Cfr. \Name{G. Le Strange}, \textit{Palestine under the Moslems}, London 1890, p. 486 sq.; \Name{Ritter}, t. XVII (1855), p. 1592-99.
\par\hangindent=8mm\hangafter=1 Nr. 138. Μαριάμη (V, 15, 16) 69° 20′, 34° 0′; \Name{al-Khuwār.} 62° 30′, 34° 50′; cfr. Tell Mannas nr. 207 Est \textit{Arra} Itinerarii Antonini; 31′ fere a septentrionibus urbis Ḥamāh.
\par\hangindent=8mm\hangafter=1 Nr. 139. Long. in cod. \AR{ن} 50′ pro \AR{ى} 10′. \Name{Ptol.} V, 15, 13: Κύρος 70° 10′, 36° 10′. A geographis saepe memorata: \Name{Ibn Khurdādhbeh} 75, 97; \Name{Qudāmah} 253; \Name{al-Yaʿqūbī} 363; \Name{Ibn Rosteh} 107; \Name{al-Iṣṭakhrī} 65, 67; \Name{Ibn Ḥawqal} 125-127; \Name{Ibn al-Faqīh} 111; \Name{Yāqūt} IV, 199. A Byzantinis anno 293 heg. (906 Chr.) vastata; cfr. \Name{ʿArīb}, \textit{Tabari continuatus} ed. de Goeje, Lugduni Batavorum 1897, p. 13; \Name{aṭ-Ṭabarī}, \textit{Annales}, ser. III, t. 3, p. 2268. Eius ruinae, \textit{al-Qalʿah} dictae, 25 minutis sunt inter S et S-S-W a pago Marsowà in valle superiore fluminis ʿAfrīn, in parte boreali provinciae Aleppensis; \Name{M. Hartmann}, \textit{Das Liwa Haleb}, p. 56 et 57.
\par\hangindent=8mm\hangafter=1 Nr. 140. Δολίχη (V, 15, 10) 70° 40′, 36° 50′. Hodie \textit{Tell Dolūk}, 2 horis ab ʿAyntāb; cfr. \Name{Puchstein}, \textit{Reise in Kurdistan}, Sitzsber. d. k. preuss. Ak. d. Wiss. zu Berlin, 11 Ian. 1883, p. 32-33; iuxta mappam \Name{R. Kiepert}, \textit{Syrien und Mesopotamien}, 7-8 km., linea recta, N-W ʿAyntāb.
\par\hangindent=8mm\hangafter=1 Nr. 141. A Dolūk parum distabat; \Name{al-Yaʿqūbī} 363; \Name{Ibn Rosteh} 107; \Name{Ibn Khurdādhbeh} 75, 97; \Name{Qudāmah} 254; \Name{al-Bekrī} 418; \Name{Yāqūt} II, 791; \Name{ad-Dimashqī} vers. Mehren, 279.
\par\hangindent=8mm\hangafter=1 Nr. 142. Ἀντιόχεια ἐπὶ τοῦ Ὀρόντου (V, 15, 16) 69° 0′, 35° 30′; \Name{al-Khuwār.} 61° 35′, ..... Iuxta cap. XXX (t. I, p. 56, l. 26 et adn. 12, p. 57, l. 23) astronomice invenit inter Antiochiam et ar-Raqqah (n. 150) differentiam longitudinalem maiorem 10ᵐ (= 2° $\tfrac{1}{2}$), minorem 15ᵐ (= 3° 45′); qua re long. Antiochiae intra limites 69° 30′ et 70° 45′ continetur. In mappa (1 : 220000) adiecta libro \Name{M. Hartmann}, \textit{Das Liwa Haleb}, locus urbis est 36° 8′ $\tfrac{2}{3}$ E Gr., 36° 11′ 52″ N.
\par\hangindent=8mm\hangafter=1 Nr. 143. Μελιτηνή (V, 7, 5) 71° 0′, 39° 30′; \Name{al-Khuwār.} 61° 0′, 39° 0′. Nomen Turcae hodie \AR{ملاطية} \textit{Malāṭiyah} scribunt.
\par\hangindent=8mm\hangafter=1 Nr. 144. Ἀρσαμόσατα (V, 13, 19) 73° 0′, 38° 20′; \Name{al-Khuwār.} 62° 40′, 38° 45′. Situs oppidi certissime non
\par}
\end{NTab}
\begin{NTab}{41}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 145. Mayyāfāriqīn. & 76° & 0′ & 38° & 0′ \\
\hangindent=4mm\hangafter=1 146. Āmid. & 75 & 15 & 38 & 0 \\
\hangindent=4mm\hangafter=1 147. Arzan. & 76 & 40 & 38 & 0 \\
\hangindent=4mm\hangafter=1 148. Sumaysāṭ. & 72 & 0 & 37 & 50 \\
\hangindent=4mm\hangafter=1 149. Bālis. & 71 & 40 & 35 & 50 \\
\hangindent=4mm\hangafter=1 150. ar–Raqqah, probata. & 73 & 15 & 36 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 151. Qirqīsiyā’. & 74° & 40′ & 35° & 20′ \\
\hangindent=4mm\hangafter=1 152. Ḥarrān. & 73 & 0 & 36 & 40 \\
\hangindent=4mm\hangafter=1 153. ar–Rohā’ [Edessa]. & 72 & 50 & 37 & 0 \\
\hangindent=4mm\hangafter=1 154. Manbiǵ. & 71 & 15 & 36 & 15 \\
\hangindent=4mm\hangafter=1 155. Tell Mawzan. & 73 & 30 & 37 & 0 \\
\hangindent=4mm\hangafter=1 156. Ra’s al–ʿayn. & 74 & 0 & 36 & 50 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 constat; sed erat in planitie parum a septentrionibus fluminis Murād-ṣū (Euphratis orientalis), inter Kharpūt (Ḥiṣn Ziyād vel Khartbirt geographorum Arabicorum) et Pālū; cfr. \Name{G. Le Strange} in \textit{Journal of the R. Asiatic Society}, 1895, p. 57.
\par\hangindent=8mm\hangafter=1 Nr. 145. Δούρβητα (V, 18, 9) 76° 0′, 38° 0′; \Name{al-Khuwār.} 65° 40′, 37° 55′ (aut 15′). Ab urbe Diyārbekr 65–70 km. linea recta, versus E-N-E, distat.
\par\hangindent=8mm\hangafter=1 Nr. 146. \Name{Al-Khuwār.} 65° 50′, 37° 52′.
\par\hangindent=8mm\hangafter=1 Nr. 147. \Name{Al-Khuwār.} 66° 0′, 39° 15′. Cfr. Khilāṭ (nr. 164), unde patet non esse Arzan ar-Rūm = Qālīqalā = Erzerūm \AR{ارضروم} (v. \Name{Ritter}, t. X (1843), p. 723-24 et 757), sed Arzan cuius ruinae in liwā’ vel provincia Sʿört (Isʿird) exstant, 100 km. fere ab ortu Diyārbekr, ad sinistram fluvii Arzan-ṣū (Yezīdkhāneh-ṣū) qui in Tigrim influit. Iam aetate \Name{Yāqūt} (I, 205) fere diruta.
\par\hangindent=8mm\hangafter=1 Nr. 148. Σαμόσατα (V, 15, 11) 71° 30′, 37° 45′; \Name{al-Khuwār.} 62° 35′, 36° 20′. Nomen hodie \textit{Samsāṭ}, quod Turcae \textit{Ṣamṣād} scribunt; iuxta mappam \Name{R. Kiepert}, \textit{Syrien und Mesopotamien}, 38° 33′ $\tfrac{2}{3}$ E Gr., 37° 30′ N, ad Euphratem.
\par\hangindent=8mm\hangafter=1 Nr. 149. \Name{Ptol.} V, 15, 17: Βαρβαρισσός 71° 55′, 35° 45′; \Name{al-Khuwār.} 65° 15′ (aut 55′), 36° 0′; \Name{Ritter}, X (1843), p. 1000 et 1065 sqq. Vetus \textit{Barbalissus} est hodierna \textit{Qalʿat Bālis} ad Euphratis ripam dexteram; 7 km. W-N-W est Bālis nova, ad Euphratem, 36° 2′ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 150. \Name{Ptol.} V, 18, 6: Νικηφόριον 73° 5′, 35° 20′; \Name{al-Khuwār.} 66° 0′, 36° 0′. Longitudinem iam indicaverat in cap. XXXIV et XLII (t. I, p. 72 et 95); latitudinem quod attinet cfr. t. I, p. 12, adn. 4. Urbs plures pagos complectebatur; anno 1835 \Name{Chesney}, pro angulo boreali occidentali ruinarum palatii a Hārūn ar-Rashīd exstructi, astronomice invenit 39° 3′ 57″ E Gr., 35° 55′ 35″ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 151. Cod. in lat. \AR{لد} 34° pro \AR{له} 35°; \Name{al-Khuwār.} 66° 50′, 35° 20′; fortasse \Name{Ptolemaei} (V, 18, 6) Χαβώρα 74° 0′, 35° 10′. Ruinae exstant ad ripam sinistram fluminis Khābūr, 2 km. ab ortu vici Kalneh, ad quem Khābūr in Euphratem influit; visitatae sunt anno 1880 a \Name{Sachau}, 1887 a \Name{Moritz} et \Name{Koldewey}. Cfr. quoque \Name{Ritter}, t. XI (1844), p. 695 sqq.
\par\hangindent=8mm\hangafter=1 Nr. 152. Κάῤῥαι (V, 18, 12) 73° 15′, 36° 10′; \Name{al-Khuwār.} 65° 0′ (vel 66° 0′?), 36° 40′. Latitudo confirmatur in tabula ascensionum obliquarum urbis, f. 182,v. In mappa \Name{R. Kiepert} 39° 8′ E Gr., 37° 53′ N; sed ex observationibus astronomicis non proveniunt.
\par\hangindent=8mm\hangafter=1 Nr. 153. Ἔδεσσα (V, 18, 10) 72° 30′, 37° 30′; \Name{al-Khuwār.} 66° 0′ (?), 36° 40′. Hodie \textit{Ūrfah} \AR{اورفة}; iuxta mappam \Name{R. Kiepert} 38° 51′ E Gr., 37° 9′ N.
\par\hangindent=8mm\hangafter=1 Nr. 154. Ἱεράπολις (V, 15, 13) 70° 15′, 36° 15′; \Name{al-Khuwār.} 63° 45′, 35° 30′ (scripturae error pro 36° 30′ ut e collatione cum Ǵisr Manbiǵ patet). Iuxta mappam \Name{R. Kiepert} 37° 54′ $\tfrac{1}{2}$ E Gr., 36° 32′ $\tfrac{1}{2}$ N; cfr. \Name{Ritter}, X (1843), p. 1041–1061.
\par\hangindent=8mm\hangafter=1 Nr. 155. Urbem, Mawzan quoque appellata, nec \Name{Ptolemaeus}, nec \Name{al-Khuwār.} habent. Vetustissima erat, inter Ra’s al-ʿayn et Sarūǵ, in ditione Ḥarrānensi et Edessena. Praeter \Name{Yāqūt} consulantur \Name{Chwolson}, \textit{Die Ssabier und der Ssabismus}, St. Petersburg 1856, t. I, p. 480; \Name{al-Bekrī} (ubi male Mawzin) 72, 565; \Name{Ibn Khurdādhbeh} 73; \Name{Qudāmah} 246; \Name{Ibn al-Faqīh} 133; \Name{Ibn al-Athīr}, \textit{Annales}, s. a. 18 (ed. Kahirensis 1301 heg., t. II, p. 263); \textit{Tāǵ al-ʿarūs}, Kahirae 1307 heg., t. IX, p. 361, etc.
\par\hangindent=8mm\hangafter=1 Nr. 156. Ῥέσαινα (V, 18, 13) 74° 40′, 35° 40′; \Name{al-Khuwār.} 68° 0′, 37° 0′; \textit{Theodosiopolis} Byzantinorum; \Name{Ritter} XI (1844), p. 375-379. Iuxta mappam \Name{R. Kiepert} 39° 59′ E Gr., 36° 50′ N.
\par}
\end{NTab}
\begin{NTab}{42}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 157. Kafar Tūthā. & 74° & 35′ & 37° & 5′ \\
\hangindent=4mm\hangafter=1 158. Naṣībīn. & 75 & 30 & 37 & 0 \\
\hangindent=4mm\hangafter=1 159. Dārā. & 75 & 15 & 37 & 10 \\
\hangindent=4mm\hangafter=1 160. Māridīn. & 75 & 0 & 37 & 15 \\
\hangindent=4mm\hangafter=1 161. Balad. & 77 & 40 & 36 & 35 \\
\hangindent=4mm\hangafter=1 162. al–Mawṣil [Mos-\newline sul]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{78} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} \\
\hangindent=4mm\hangafter=1 163. Sinǵār. & 77 & 30 & 36 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 164. Khilāṭ. & 78° & 0′ & 39° & 20′ \\
\hangindent=4mm\hangafter=1 165. Dabīl. & 79 & 40 & 42 & 0 \\
\hangindent=4mm\hangafter=1 166. Taflīs [vel Tiflīs]. & 82 & 0 & 43 & 0 \\
\hangindent=4mm\hangafter=1 167. Bardhaʿah. & 84 & 0 & 42 & 0 \\
\hangindent=4mm\hangafter=1 168. Baghdād, urbs salu-\newline tis, probata. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{80} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} \\
\hangindent=4mm\hangafter=1 169. Surra man ra’à. & 79 & 10 & 34 & 0 \\
\hangindent=4mm\hangafter=1 170. al–Kūfah. & 79 & 30 & 31 & 30 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 157. Deest apud \Name{Ptol.} et \Name{al-Khuwār.}; hodie parvus vicus \textit{Kafr Tūt} ad flumen Zirqān–čāy, W–S–W urbis Mārdīn, iuxta mappam \Name{R. Kiepert} 40° 28′ E Gr., 37° 4′ N.
\par\hangindent=8mm\hangafter=1 Nr. 158. Νίσιβις (V, 18, 11) 75° 10′, 37° 30′; \Name{al-Khuwār.} 67° 50′, 36° 0′ (l. 37° 0′?). Iuxta mappam \Name{R. Kiepert} 41° 15′ E Gr., 37° 2′ N; cfr. \Name{Ritter}, t. XI (1844), p. 413-438; \Name{von Oppenheim}, \textit{Vom Mittelmeer zum Persischen Golf}, Berlin 1899-1900, t. II, p. 29-36.
\par\hangindent=8mm\hangafter=1 Nr. 159. Deest apud \Name{Ptol.} et \Name{al-Khuwār.}; τὸ Δάρας vel Ἀναστασιούπολις Byzantinorum; \Name{Ritter}, XI (1844), p. 398-413; in mappa \Name{R. Kiepert} 41° 0′ E Gr., 37° 14′ N.
\par\hangindent=8mm\hangafter=1 Nr. 160. Deest apud \Name{Ptol.} et \Name{al-Khuwār}; notissima urbs de qua \Name{Ritter}, XI, 379-396.
\par\hangindent=8mm\hangafter=1 Nr. 161. \Name{Al-Khuwār.} 68° 45′, 36° 20′. Ut iam XVIII saec. \Name{D’Anville} agnovit, hodierna \textit{Eskī Mōṣul}, ad Tigridis dexteram ripam, sub 36° 30′ lat. fere; \Name{Ritter}, XI (1844), 159-164; \Name{von Oppenheim}, t. II, p. 163-164 et 412.
\par\hangindent=8mm\hangafter=1 Nr. 162. \Name{Al-Khuwār.} 69° 0′, 35° 30′; cfr. nr. 173. De urbe, ad Tigridis dexteram sub 36° 21′ N, \Name{von Oppenheim} II, 169-180.
\par\hangindent=8mm\hangafter=1 Nr. 163. Σίγγαρα (V, 18, 9) 76° 0′, 37° 0′. Incolae hodie vicum plerumque \textit{Balad} appellant; \Name{E. Sachau}, \textit{Am Euphrat und Tigris}, Leipzig 1900, p. 129-130. In mappa \Name{R. Kiepert} 42° 1′ E Gr., 36° 20′ N.
\par\hangindent=8mm\hangafter=1 Nr. 164. Vel Akhlāṭ, ad lacum Wān. \Name{Al-Khuwār.} 67° 50′ (?), 39° 50′.
\par\hangindent=8mm\hangafter=1 Nr. 165. Erat urbs Armeniae, inter lacum Gokča (vel Sevanga) et Araxem, ad flumen Karhni–čur qui ex sinistra parte in Araxem influit. Arabice quoque Dawīn, Armeniace Tovin vel Tevin, apud Byzantinos Δούβιος vel Τιβίον; condita anno circiter 350 a Khosrov II rege Armeniae, qui eam caput regni pro veteribus Ἀρτάξατα, parum ab austro positis, fecit. Cfr. \Name{J. Saint-Martin}, \textit{Mémoires historiques et géographiques sur l’Arménie}, Paris 1818-19, t. I, p. 119-120; \Name{Ritter}, X, 399–400.
\par\hangindent=8mm\hangafter=1 Nr. 166. Specula astronomica urbis 44° 47′ 49″ E Gr., 41° 43′ 8″.
\par\hangindent=8mm\hangafter=1 Nr. 167. \Name{Al-Khuwār.} 73° 0′, 43° 0′. In mappis nostris \textit{Berda}, ad flumen Terter quod in Kurr influit, in regione Transcaucasica; E-S-E urbis Ielisavetpol (Gangah \AR{گنجه}). Apud Armenos \textit{Bardav, Parta, Perde}; \Name{Saint-Martin}, t. I, p. 87-88.
\par\hangindent=8mm\hangafter=1 Nr. 168. Lat. confirmatur tabula ascensionum obliquarum urbis, f. 182,v.; \Name{al-Khuwār.} 70° 0′, 33° 9′. Long. respectu ar-Raqqah (nr. 150) fortasse nimis magna; latitudinem \Name{Ḥabash}, f. 109,r. sq., 112, r. sq., statuit 33° 25′, ut etiam \Name{Abū ’l-Wafā’} anno 987 (\Name{Delambre}, p. 156). Minaretum moscheae Sūq al-ghazl determinavit \Name{F. Jones}, anno 1853, esse 44° 25′ 0″ E Gr., 33° 20′ 0″ N. De urbe, khalifarum tempore, \Name{G. Le Strange}, \textit{Baghdad during the Abbasid Caliphate}, Oxford 1900; \Name{M. Streck}, \textit{Die alte Landschaft Babyloniens nach den arabischen Geographen}, Leiden 1900 sqq., t. I, p. 47-164; de urbe hodierna, multo quam vetere minore, \Name{von Oppenheim}, t. II, 236–281.
\par\hangindent=8mm\hangafter=1 Nr. 169. Vel Sāmarrā; \Name{al-Khuwār.} 69° 45′, 34° 0′. Ad ripam sinistram Tigridis, 34° 11′ $\tfrac{1}{2}$ lat.; \Name{von Oppenheim} II, 221-227.
\par\hangindent=8mm\hangafter=1 Nr. 170. In lat. minuta fortasse \AR{ن} 50′ pro \AR{ل} 30′ restituenda; cfr. nr. 176 et \Name{al-Khuwār.} 69° 30′, 31° 50′. Vicus al-Kūfah et veteris urbis ruinae sunt circiter sub 32° 3′ lat. N, 8-10 km. ab ortu Neǵef (vel Mash-had ʿAlī); vestigia magna invenit \Name{Niebuhr} saeculo XVIII, minora \Name{Loftus} (1853-54) et \Name{B. Meissner}, \textit{Von Babylon nach den Ruinen von Ḥira und Ḫuarnaq}, Leipzig 1901, p. 14-15 (= Sendschriften der deutschen Orient-Gesellschaft, Nr. 2). Cfr. quoque \Name{Ritter}, X (1843), p. 183–187.
\par}
\end{NTab}
\ArHid{239}\begin{NTab}{43}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 171. Bābil celeberrima. & 79° & 0′ & 35° & 0′ \\
\hangindent=4mm\hangafter=1 172. ar–Rayy. & 86 & 0 & 36 & 30 \\
\hangindent=4mm\hangafter=1 173. Nīnawà [Ninive]. & 78 & 0 & 36 & 40 \\
\hangindent=4mm\hangafter=1 174. al–Baṣrah [Bas-\newline sora]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{84} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 175. Sīrāf. & 89 & 30 & 29 & 29 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 176. Wāsiṭ. & 81° & 30′ & 32° & 30′ \\
\hangindent=4mm\hangafter=1 177. Dimyāṭ [Damietta]. & 63 & 30 & 31 & 25 \\
\hangindent=4mm\hangafter=1 178. al–Fusṭāṭ. & 63 & 0 & 30 & 0 \\
\hangindent=4mm\hangafter=1 179. ʿAyn Zarbah. & 68 & 30 & 37 & 0 \\
\hangindent=4mm\hangafter=1 180. al–Ǵisr, Ǵisr Anṭā-\newline kiyah. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{69} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{4}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 171. Βαβυλών (V, 20, 6) 79° 0′, 35° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 172. Pro \AR{صو} 66° cod. lego \AR{ڡو} = \AR{فو} 86°; cfr. nr. 190 (Qazwīn), 197 (Qumm), 264 (Sāriyah). \Name{Al-Khuwār.} 74° 0′ (vel 75° 0′?), 35° 45′. Veterum Rhagae, Ῥάγα; deserta evasit cum, exeunte XVIII Chr. saec., Āqā Muḥammad Khān, primus dynastiae Qāǵārorum rex, regni sedem ab ea ad urbem Ṭeherān transtulit. Ruinae exstant prope vicum \textit{Shāh} (vel \textit{Shāhzādeh}) \textit{ʿAbd ul-ʿAẓīm}, 5 $\tfrac{1}{2}$ km, inter S et S-S-E, a Ṭeherān; 51° 27′ $\tfrac{1}{2}$ E Gr., 35° 37′ N iuxta mappas 1 : 840000 apud \Name{A. F. Stahl}, \textit{Zur Geologie von Persien}, Gotha 1897. Cfr. \Name{Ritter}, VIII (1838), 595-604.
\par\hangindent=8mm\hangafter=1 Nr. 173. Νῖνος vel Νινευί (VI, 1, 3) 78° 0′, 36° 40′. Cfr. nr. 162.
\par\hangindent=8mm\hangafter=1 Nr. 174. Pro \AR{قى} 110° cod. lego \AR{فد} 84°; \Name{al-Khuwār.} 74° 0′, 31° 0′. Urbs vetus erat 12-15 km. S-W hodiernae al-Baṣrah (cuius « dogana » 47° 51′ 23″ E Gr., 30° 32′ N), ubi nunc est vicus \textit{Zubeyr} (\textit{Zobēr}; cfr. \Name{Ritter}, XI (1844), p. 1032-1056, et quoque, de urbe hodierna XVII saec. condita, \Name{von Oppenheim}, \textit{Vom Mittelmeer zum Persischen Golf}, Berlin 1899–1900, t. II, p. 293-304.
\par\hangindent=8mm\hangafter=1 Nr. 175. \Name{Al-Khuwār.} 79° 30′, 29° 30′. Celeber portus sinus Persici, ubi nunc est vicus \textit{Ṭāhireh}, 27° 38′ lat. N; cfr. \Name{A. W. Stiffe}, \textit{Ancient trading centres in the Persian Gulf: I. Sīrāf} (in Geographical Journal, t. VI, nr. 2, 1895, p. 166–173).
\par\hangindent=8mm\hangafter=1 Nr. 176. In lat. pro \AR{ل ل} 30° 30′ cod. restitui, \Name{Lelewel} duce, \AR{لب ل} 32° 30′; \Name{al-Khuwār.} 71° 30′, 32° 30′. Condita anno 83 heg. (inc. 3 Febr. 702) ad ambas veteris Tigridis ripas; hodie, ut videtur, \textit{Wāsiṭ al-ḥayy} cuius situs incertus in medio magnae insulae duobus ramis Shaṭṭ al-ḥayy contentae, S-S-E urbis Kūt al-Amārah \AR{كوت الأمارة}. Cfr. \Name{Ritter}, X (1843), p. 188-193; \Name{G. Le Strange}, in \textit{Journal of the R. Asiatic Society}, 1895, p. 44–45. Sed in mappis nostris lat. 31° 45′ circiter apparet, paulo minor latitudine al-Kūfah (nr. 170).
\par\hangindent=8mm\hangafter=1 Nr. 177. \Name{Al-Khuwār.} 53° 55′, 31° 25′. Domum Graecorum Catholicorum astronomice anno 1798 determinavit \Name{Nouet} (\textit{Description de l’Égypte}, 2ᵉ éd., Paris 1820–30, t. XI, p. 11-13) 31° 49′ 59″ E Gr., 31° 25′ 0″ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 178. \Name{Lelewel} duce, pro 31° lat. lego 30°; \Name{al-Khuwār.}: « Castellum Kahirae » (Qaṣr Miṣr) 54° 55′, 30° 0′ (1). \Name{Ptol.} IV, 5, 54: Βαβυλὼν Αἰγύπτου 62° 15′, 30° 0′. Nomen e Graeco-byzantino φοσσᾶτον (= fossatum, castra) ortum; urbem condiderat ʿAmr ibn al-ʿĀṣī anno 20 heg. (inc. 20 Dec. 640), contiguam (e parte septentrionum) castello Romano Babyloni, cuius moenia adhuc exstant. Hodie \textit{al-Fusṭāṭ} vel frequentius \textit{Miṣr} (vulgo \textit{Maṣr}) \textit{al-ʿatīqah} « vetus Kahira », ad Nili dexteram, 1 $\tfrac{1}{4}$ km. ab austro novae Kahirae, anno 969 Chr. conditae; 30° 0′ 50″ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 179. In lat. cod. \AR{ل} 30° pro \AR{لر} 37°, ut recte \Name{Lelewel} correxit. Καισάρεια πρὸς Ἀναζάρβῳ (V, 8, 7) 68° 30′, 37° 0′. Ruinae, \textit{Anāwarzā} vocatae, exstant ad rivum qui ex dextera parte in Pyramum (Ǵīḥān) influit, et fere E-N-E urbis Adanah; \Name{Ritter}, XIX (1859), p. 56-67.
\par\hangindent=8mm\hangafter=1 Nr. 180. I. e. « Pons, pons Antiochiae ». Nomen apud Arabicos geographos non invenio; nisi fallor est hodierna \textit{Ǵisr al-ḥadīd} « Pons ferri », ad sinistram Orontis vel Nahr al-ʿĀṣ ripam, in via quae Antiochia ab urbe per Eylīǵah et Dānah ad urbem Aleppo (Ḥaleb) ducit. Qua re in long. pro \AR{د} 4′ cod.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) Apud \Name{Abū ’l-fidā’} p. 118 text, al-Fusṭāṭ iuxta « rasm » (i. e. librum al-Khuwārizmī) ponitur 54° 40′, 29° 55′; sed hi sunt numeri quos codex al-Khuwār. urbi Memphi tribuit. Cfr. ipsum \Name{Abū ’l-fidā’} p. 116 text. et meum \textit{Al-Ḫuwārizmī e il suo rifacimento della Geogr. di Tolomeo}, p. 31.}\par
\end{NTab}
\begin{NTab}{44}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 181. Rūmiyah maxima\newline [Roma]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{41°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40′} \\
\hangindent=4mm\hangafter=1 182. al–Qusṭanṭīniyyah\newline [Constantinopolis]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} \\
\hangindent=4mm\hangafter=1 183. ʿAmmūriyah [Amo-\newline rium]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{38}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} \\
\hangindent=4mm\hangafter=1 184. Ṣanʿā’. & 73 & 0 & 14 & 30 \\
\hangindent=4mm\hangafter=1 185. ʿAden. & 74 & 0 & 13 & 38 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 186. Tubbat. & 130° & 0′ & 38° & 0′ \\
\hangindent=4mm\hangafter=1 187. Ǵorzān. & 81 & 0 & 44 & 0 \\
\hangindent=4mm\hangafter=1 188. Suwān al–Ḥaba-\newline shah. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{65} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} \\
\hangindent=4mm\hangafter=1 189. ad–Daybul. & 100 & 0 & 25 & 20 \\
\hangindent=4mm\hangafter=1 190. Qazwīn. & 84 & 0 & 37 & 0 \\
\hangindent=4mm\hangafter=1 191. Herāt. & 95 & 0 & 37 & 0 \\
\hangindent=4mm\hangafter=1 192. al–Yamāmah. & 76 & 0 & 21 & 30 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 fortasse est \AR{ر} 7′ vel \AR{ى} 10′ legendum; in lat. pro \AR{ل} 30° cod. posui \AR{له} 35°; cfr. Antiochiam, nr. 142. In mappa apud \Name{M. Hartmann}, \textit{Das Liwa Haleb}, est 36° 20′ 45″ E Gr., 36° 14′ 20″ N.
\par\hangindent=8mm\hangafter=1 Nr. 181. Ῥώμη (III, 1, 61): 36° 40′, 41° 40′; \Name{al-Khuwār.} 35° 25′, 41° 50′.
\par\hangindent=8mm\hangafter=1 Nr. 182. Pro 36° cod. lego, \Name{Lelewel} duce, \AR{نو} 56°. Βυζάντιον (III, 11, 5) 56° 0, 43° 5′; \Name{al-Khuwār.} 49° 50′, 45° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 183. Long. procul dubio mendosa; pro \AR{لح} 38° legendum \AR{نح} 58°, vel potius cum \Name{Lelewel} \AR{صج} 63° (cfr. nr. 143). In lat. pro \AR{مط} 49° cod. restituo cum Lelewel \AR{لط} 39°. Ἀμόριον (V, 2, 23) 60° 30′, 41° 15′; \Name{al-Khuwār.} 53° 0′, 38° 0′. Celeberrima IX Chr. saec. in bellis inter Arabes et Byzantinos; eius ruinae nunc \textit{Hergān Qalʿeh} vel \textit{Āsār-kiöy} (\AR{آثار كوي}) vocantur, 1 $\tfrac{1}{4}$ hora S-S-E vici Ḥamzah Ḥāǵī, 95 km. circiter E-N-E Afyūn Qarā Ḥiṣār, et 55 S-W Pessinuntis (Bālā Ḥiṣār); \Name{Ritter}, XVIII (1858), p. 580-86.
\par\hangindent=8mm\hangafter=1 Nr. 184. In lat. pro \AR{لد} 34° cod., cum \Name{Lelew.} \AR{ىد} = \AR{يد} 14° legendum. \Name{Al-Khuwār.} 63° 30′, 14° 30′. \Name{Cruttenden}, anno 1836, astronomice invenerat 44° 31′ 4″ E Gr., 15° 22′ N; \Name{R. Manzoni}, annis 1877–78 et 1880, 44° 33′ 30″ E Gr., 15° 15′ N; demum \Name{Ed. Glaser}, anno 1883, latitudinem centri urbis statuit 15° 23′ 36″ (cfr. \Name{M. Hartmann}, \textit{Jamānijāt}, in Zeitschr. f. Assyriologie, t. X, 1895, p. 318–319).
\par\hangindent=8mm\hangafter=1 Nr. 185. Cod. in lat. \AR{لج} 33° pro \AR{ىج} = \AR{يج} 13° (corr. \Name{Lelewel}). \Name{Al-Khuwār.} 64° 0′, 13° 0′ (var. 13° 40′). Statio telegraphica est 44° 59′ 7″ E Gr., 12° 46′ 40″ N; urbs Arabica paulo borealior.
\par\hangindent=8mm\hangafter=1 Nr. 186. Pro \AR{فو} 86° cod. restitui \AR{قل} 130°; \Name{al-Khuwār.} 130° 0′, 38° 0′. Est regio Asiae interioris quam nos \textit{Thibet} vocamus.
\par\hangindent=8mm\hangafter=1 Nr. 187. \Name{Al-Khuwār.} 71° 0′, 44° 0′. Interdum in libris Arabicis, ob parvam scripturae corruptelam, Kharzān \AR{خرزان} vel Khazrān \AR{خزران} pro Ǵorzān \AR{جرزان} vocatur; erat in Armeniae parte in qua flumen Kurr oritur.
\par\hangindent=8mm\hangafter=1 Nr. 188. I. e. « Suwān Abessiniae ». Συήνη (IV, 5, 73) 62° 0′, 23° 50′; \Name{al-Khuwār.} 56° 0′, 22° 30′. Nominis forma frequentior Oswān \AR{اسوان}; hodie scribunt et efferunt \textit{Aṣwān} \AR{اصوان}; Coptice \textit{Souan}. Iuxta observationes astronomicas a \Name{Nouet} anno 1799 factas, 32° 55′ 3″ E Gr., 24° 5′ 23″ N (\textit{Description de l’Égypte}, 2ᵉ éd., Paris 1820-30, t. XI, p. 25-29).
\par\hangindent=8mm\hangafter=1 Nr. 189. In lat. fortasse pro \AR{كه} 25° cod. est \AR{كد} 24° legendum; \Name{al-Khuwār.} 92° 0′, 24° 20′. Hodie \textit{Karāčī} (Kurrachee), notus Indiae portus haud longe ab Indi ostio occidentali (cuius pharus 66° 58′ E Gr., 24° 47′ 20″ N), ut ostendit \Name{H. M. Elliot}, \textit{The history of India as told by its own historians}, London 1867-77, t. I, p. 375.
\par\hangindent=8mm\hangafter=1 Nr. 190. Pro codicis \AR{كد} 24° in long. lego \AR{ڡد} = \AR{فد} 84°; \Name{al-Khuwār.} 75° 0′, 37° 0′. Iuxta mappas 1 : 840000 apud \Name{A. F. Stahl}, \textit{Zur Geologie von Persien}, Gotha 1897 (Ergänzungsheft nr. 122 zu Petermann’s Mitteilungen), 50° E Gr., 36° 15′ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 191. Pro codicis \AR{فه} 85° lego \AR{ضه} 95°, ut patet ex nr. 84, 232 et e \Name{Ptolemaeo}: Ἀρεία πόλις (VI, 17, 7) 95° 0′, 35′ 0°. Numeri ergo semper Graeci sunt et nullo modo cum reliquis Persiae urbibus componuntur. Latitudo ut in nr. 84.
\par\hangindent=8mm\hangafter=1 Nr. 192. \Name{Al-Khuwār.} 71° 45′, 21° 30′. Caput provinciae eiusdem nominis (hodiernas regiones al-Yamāmah, al-ʿĀriḍ, al-Washm, al-Aflāǵ complectentis) in Arabia interiore; Ǵaww quoque appellabatur, et ab ortu urbis Manfūḥah exstabat. Interdum cum Ḥaǵr confunditur, quae iam X saec. praecipua
\par}
\end{NTab}
\begin{NTab}{45}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 193. aṭ–Ṭā’if. & 74° & 30′ & 21° & 20′ \\
\hangindent=4mm\hangafter=1 194. Tinnīs. & 64 & 0 & 31 & 20 \\
\hangindent=4mm\hangafter=1 195. al–Faramā. & 64 & 40 & 31 & 30 \\
\hangindent=4mm\hangafter=1 196. aṭ–Ṭurāraband. & 106 & 0 & \textit{36} & 0 \\
\hangindent=4mm\hangafter=1 197. Qumm. & 85 & 0 & 36 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 198. Ḥulwān. & 81° & 0′ & 35° & 0′ \\
\hangindent=4mm\hangafter=1 199. *Qisṭifān [Ctesi-\newline phon], al–Madā’in. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{80} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} \\
\hangindent=4mm\hangafter=1 200. Madīnat al–Abwāb. & 80 & 0 & 47 & 0 \\
\hangindent=4mm\hangafter=1 201. ar–Ruṣāfah. & 72 & 50 & 35 & 40 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 urbs erat, itinere diei et noctis ab al-Yamāmah distanti. Cfr. \Name{al-Hamdānī} p. 161; \Name{F. Wüstenfeld}, \textit{Bahrein und Jemâma nach arabischen Geographen}, in Abhandlungen der k. Gesellsch. d. Wissenschaften zu Göttingen, t. XIX, 1874, histor.-philolog. Classe, p. 198–199.
\par\hangindent=8mm\hangafter=1 Nr. 193. \Name{Al-Khuwār.} 68° 20′, 21° 20′. Cfr. quae dixi ad nr. 103. De urbe \Name{Ritter} XIII (1847), p. 56–65; \Name{Ch. Didier}, \textit{Ein Aufenthalt bei dem Gross-Scherif von Mekka, übersetzt von H. Lobedan}, Leipzig 1862, p. 312–318.
\par\hangindent=8mm\hangafter=1 Nr. 194. \Name{Al-Khuwār.} 54° 0′, 31° 40′. \textit{Thinnesus} apud \Name{Cassianum}, Θεννεσι Coptorum, in parva insula (hodie quoque \textit{Tinnīs} vel \textit{Shīsh wa Tinnīs} vocata) lacus vel paludis Menzaleh; moenia et aedificia diruta anno 624 heg. (1227) ab al-Malik al-Kāmil, qua re pauca tantum vestigia exstant. V. \Name{Quatremère}, \textit{Mémoires géographiques et historiques sur l’Égypte}, Paris 1811, t. I, p. 286-289 et 304-335; \Name{Andréossy}, \textit{Mémoire sur le lac Menzaleh}, in Description de l’Égypte, 2ᵉ éd., Paris 1820-30, t. XI, p. 547-548. Observationibus astronomicis anno 1798 \Name{Nouet} long. insulae 32° 12′ 29″, lat. 31° 12′ 0″ determinavit (cfr. \textit{Description de l’Égypte}, t. XI, p. 35). Ut iam \Name{D’Anville}, \textit{Mémoire sur l’Égypte ancienne et moderne}, Paris 1766, p. 94, recte intellexit, non debet cum Τάνις, hodie Ṣā el-ḥaǵar, confundi.
\par\hangindent=8mm\hangafter=1 Nr. 195. \Name{Al-Khuwār.} 54° 40′, 31° 30′. Coptorum Περεμουν, Cruciatorum tempore celeberrima; inter al-ʿArīsh et Ṭīneh (Pelusium) ad littus maris, erat prima magna Aegypti urbs quae viatori a Syria provenienti occurreret.
\par\hangindent=8mm\hangafter=1 Nr. 196. \Name{Al-Khuwār.} 96° 30′, 39° 35′; de variis nominis corruptelis (in cod. \AR{الطارنيد}) cfr. quae dixi in meo \textit{Al-Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo}, p. 36, adn. 3 (in Memorie della R. Accademia dei Lincei, Classe di scienze morali, ser. V, t. II, 1894–95), et addatur \Name{Yāqūt} II, 410, III, 524, IV, 334 \AR{طراربند} habere, sed I, 34, l. 4 et 23 corrupte \AR{طرابزندة}. Erat in Turkestān orientali; lat. cod. procul dubio error pro 39°.
\par\hangindent=8mm\hangafter=1 Nr. 197. In long. pro \AR{فد} 84° cod. lego \AR{فه} 85°, cfr. nr. 172, 190, 210; \Name{al-Khuwār.} 74° 55′ (vel 15′), 35° 40′. In mappis \Name{A. F. Stahl} 50° 53′ 50″ E Gr., 34° 38′ $\tfrac{1}{2}$ N.
\par\hangindent=8mm\hangafter=1 Nr. 198. In lat. pro \AR{لح} 38° cod. lego cum \Name{Lelewel} \AR{له} 35°; \Name{al-Khuwār.} 71° 45′, 34° 0′ (vel 35° 0′ ?). Urbis olim florentis ruinae sunt circa vicum \textit{Sar-i-pul}, ad dexteram fl. Ḥulwān (quod in Diyālā influit), ab austro Zōhāb, inter Qaṣr Shīrīn et Kirind; \Name{Ritter}, IX (1840), 470-478; \Name{J. de Morgan}, \textit{Mission scientifique en Perse}, Paris 1894–96, t. II, 106–110 (et mappa regionis IV, 169), qui minus bene nomen fluminis Hulwān \AR{هلوان} et Hūlwān \AR{هولوان} scribit.
\par\hangindent=8mm\hangafter=1 Nr. 199. Long. et lat. Ptolemaicae, qua re nec cum Baghdād (nr. 168) nec cum Ḥulwān (nr. 198) componi possunt; Κτησιφῶν (VI, 1, 3) 80° 0′, 35° 30′; \Name{al-Khuwār.} 73° 0′, 33° 0′. — Nomen Qisṭifān, e Graeco corruptum, apud alios Arabicos scriptores non invenio, qui contra formam Persicam \textit{Ṭaysafūn} vel \textit{Ṭōsafūn} cognoscunt. Regias sedes, quarum praecipua Ctesiphon erat, ad ambas Tigridis ripas, uno nomine Arabes al-Madā’in « urbes » vocaverunt. Ruinae magni Sāsānidarum palatii, 1 km. ab ortu fluminis, 33° 6′ N, hodie \textit{Ṭāq-i-Kesrà} appellantur; \Name{von Oppenheim}, II, 285–87.
\par\hangindent=8mm\hangafter=1 Nr. 200. Long. et lat. Ptolemaicae, qua re haud bene cum Taflīs (nr. 166) et Bardhaʿah (nr. 167) componuntur; Ἀλβάνιαι πύλαι (V, 9, 15) 80° 0′, 47° 0′. Hodierna \textit{Derbend}, ad littus Caspii maris.
\par\hangindent=8mm\hangafter=1 Nr. 201. Cod. in long. \AR{عه} 75° pro \AR{عٮ} = \AR{عب} 72°; cfr. ar-Raqqah (nr. 150) et Ῥήσαφα (V, 15, 24) 72° 15′, 34° 45′. Saeculo VI et VII nominibus Σεργιούπολις et Ἀναστασιούπολις innotuit; Ῥατταφά apud Georgium Cyprium (cfr. \Name{M. Hartmann} in \textit{Zeitschrift für Assyriologie}, t. XIV, 1899-1900, p. 340–41). Urbs celebris Ommiadarum et ʿAbbāsidarum priorum tempore; ruinae hodiernae describuntur ab
\par}
\end{NTab}
\begin{NTab}{46}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 202. Ǵubayl. & 67° & 30′ & 33° & 45′ \\
\hangindent=4mm\hangafter=1 203. \AR{جزيل}, et sunt rui-\newline nae (?). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{80} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 204. Ūrim. & 71° & 40′ & 37° & 20′ \\
\hangindent=4mm\hangafter=1 205. *Zoghmah. & 71 & 40 & 37 & 9 \\
\hangindent=4mm\hangafter=1 206. Shayzar. & 69 & 20 & 34 & 30 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 \Name{Oestrup}, \textit{Historisk-topografiske bidrag til kendskabet til den syriske Oerken}, p. 72-79 (= Det kgl. danske videnskabernes Selskabs Skrifter, 6. raekke, hist.-filos. Afd. IV, 2, Köbenhavn 1895). In mappa \Name{R. Kiepert}, \textit{Syrien und Mesopotamien}, 38° 46′ E Gr., 35° 39′ N.
\par\hangindent=8mm\hangafter=1 Nr. 202. Γάβαλα Φοινίκης (V, 15, 21) 67° 15′, 33° 10′. Est Hebraica \textit{Gĕbal}, Assyriaca \textit{Gubal}, \textit{Byblus} Graecorum et Romanorum; hodie quoque \textit{Ǵubayl} (vulgo \textit{Ǵebēl}), ad maris littus 34° 8′ lat. N, a septentrionibus urbis Beyrūt (nr. 227). Latitudo Ptolemaica ergo omnino falsa est; Albateniana multo melior, sed 10′ fere nimis magna respectu Beyrūt.
\par\hangindent=8mm\hangafter=1 Nr. 203. Nomen non intelligo. \Name{Lelewel} proposuit Ἄρβηλα (VI, 1, 5) 80° 0′, 37° 15′, quae Arabice \AR{اربل} \textit{Irbil} (male Turcae \AR{اربيل} \textit{Irbīl} scribunt) vocantur, ab ortu fere al-Mawṣil, 44° 2′ E Gr., 36° 11′ $\tfrac{1}{2}$ N; sed potest quoque Γαυγάμηλα (VI, 1, 5) 79° 30′, 37° 15′ esse, ab Arabibus aetatis mediae \textit{Ǵawmal} appellata (1). Si Arbela aut Gaugamela est, minuta latitudinis \AR{نه} 55′ sunt calami lapsus pro \AR{يه} 15′. Sed etiam verba sequentia « quae sunt ruinae » mihi non omnino certa videntur; cod. \AR{خرد} vel \AR{خرب}.
\par\hangindent=8mm\hangafter=1 Nr. 204. Οὔριμα (V, 15, 14) 71° 45′, 37° 30′, ad Euphratem inter ostia fluminis Singae (hodie Gök-ṣū \AR{ڭوك صو}) et Zeugma. Nomen Castra Urima apparet etiam apud Syros IX Chr. saec. (\textit{Ūrīm Qasṭrā}), ergo temporis Albatenii; posterius, inde ab initio XII saec., nomine « Castello Romanorum » Qalʿat ar-Rūm innotuit, et hodie quoque \textit{Rūm Qalʿeh} ad Merzifān ṣū (Marsyas \Name{Plinii}), prope locum quo rivus in Euphratem influit; cfr. \Name{B. Moritz}, \textit{Syrische Inschriften aus Syrien und Mesopotamien}, in Mittheilungen des Seminars für orientalische Sprachen zu Berlin, t. I, 1898, Westasiatische Studien, p. 131. Quae \Name{Ritter}, X (1843), p. 931-940 et 1070 habet, nonnullis erroribus scatent; confundit quoque cum Urimis nostris Urmam Giganti itinerarii Antonini, quae est hodierna \textit{Killiz} \AR{كلز} (apud Turcas \textit{Kilīs} \AR{كليس}) a septentrionibus Aleppo (Ḥaleb). — \Name{Yāqūt}, I, 401-02, quatuor enumerat Ūrim, ad ditionem Aleppensem pertinentes: 1°. Ūrim al-kubrà, de qua \Name{Ritter}, XVII (1855), p. 1663. in mappa \Name{R. Kiepert}, \textit{Syrien und Mesopotamien}, W-S-W Aleppo, 36° 57′ E Gr., 36° 6′ $\tfrac{1}{2}$ N.; 2°. Ūrim aṣ-ṣughrà, de qua \Name{Ritter}, XVII, 1663, unius horae itinere a praecedenti distans; 3°. Ūrim al-ǵawz, cum ruinis Graecis, de qua \Name{Ritter}, l. c. p. 1057, 1063, 1100, in mappa \Name{R. Kiepert} 6 km. ab occasu (vel W-S-W) Riḥā, in via quae ad Orontem flumen ducit; 4°. Ūrim al-barāmikah, quam ab aliis memoratam non invenio, et cuius situm ignoro. Priores tres nullo modo possunt Urima \Name{Ptolemaei} et \Name{Albatenii} esse.
\par\hangindent=8mm\hangafter=1 Nr. 205. Ζεῦγμα (V, 15, 14) 72° 0′, 37° 0′; cum ponte magno in Euphrate, ad fluminis sinistram, ex adverso Apameae (Bīreǵik \AR{بيره جك}). Ex Arabicis scriptoribus solus \Name{Yāqūt}, II, 935, urbem memorat: « \AR{زغموا} (Zoghmū?), vetustus vicus ad ripam occidentalem Euphratis, cui sunt vestigia castelli et magni aedificii, omnino deletorum. Inter eum et al-Bīrah [= Bīreǵik] milliarium [= 1973 m.] vel paulo amplius. Sunt quoque ruinae pontis in Euphrate, cuius capitis vestigia exstant. Haec narrat Kaynūk ». De variis Zeugmis, \Name{Ritter}, X, 959–1003.
\par\hangindent=8mm\hangafter=1 Nr. 206. Λάρισσα Συρίης κοίλης (V, 15, 16) 69° 40′, 34° 55′; \Name{al-Khuwār.} 62° 10′, 34° 20′. Hodie \textit{Sayǵar} (vulgo \textit{Sēǵar}) vel \textit{Qalʿat Sayǵar} ad Orontem, N-W urbis Ḥamāh; \Name{Ed. Sachau}, \textit{Reise in Syrien und Mesopotamien}, Leipzig 1883, p. 68 sq.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) Apud Syros \textit{Gōmal}; v. \Name{G. Hoffmann}, \textit{Auszüge aus syrischen Akten persischer Märtyrer übersetzt und erläutert}, Leipzig 1880, p. 194-95 (= Abhandlungen für die Kunde des Morgenlandes, t. VII, nr. 3) Hodie \textit{Tell Ǵawmal} (vulgo \textit{Tell Ǵōmal}), N-N-E al-Mawṣil (Mossul), ad rivum Ǵōmal qui in Ghāzir (non Khāzir ut in mappa \Name{R. Kiepert}) influit; eam visitavit mense Martio anni 1898 \Name{Ed. Sachau} (\textit{Am Euphrat und Tigris}, Leipzig 1900, pag. 117 et tab. IV). — De Arbelis cfr. eundem \Name{Sachau} p. 111-113.}\par
\end{NTab}
\begin{NTab}{47}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 207. Tell Mannas. & 70° & 0′ & 35° & 0′ \\
\hangindent=4mm\hangafter=1 208. Ḥuwwārīn. & 70 & 0 & 33 & 40 \\
\hangindent=4mm\hangafter=1 209. al–ʿĀqūl. & 79 & 0 & 33 & 55 \\
\hangindent=4mm\hangafter=1 210. Hamadhān. & 83 & 20 & 36 & 0 \\
\hangindent=4mm\hangafter=1 211. ʿAmawās. & 66 & 10 & 31 & 45 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 212. *Rāfiyah. & 65° & 0′ & 31° & 30′ \\
\hangindent=4mm\hangafter=1 213. Asdūd. & 65 & 15 & 31 & 55 \\
\hangindent=4mm\hangafter=1 214. Zibaṭrah. & 70 & 0 & 38 & 44 \\
\hangindent=4mm\hangafter=1 215. *Kusūmī, urbs re-\newline gis Kūsh [Aethiopiae]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{65} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 207. Θελμενισσός (V, 15, 19) 69° 40′, 35° 0′. Hodie \textit{Tell Menis}, unius horae itinere ab ortu Maʿarrat an-Nuʿmān (nr. 138); cfr. \Name{Moritz}, \textit{Zur antiken Topographie der Palmyrene}, in Abhandlungen der kgl. preuss. Akad. der Wissenschaften, Berlin 1889, p. 32. Male \Name{Mordtmann}, in \textit{Zeitschr. der deutsch. morgenl. Gesellsch.}, t. XLI, 1887, p. 306, posuerat Tell Mannas et Θελμενισσός esse hodiernam \textit{Tell Loṭmān}, inter Maʿarrat an-Nuʿmān et Ḥamāh. — Longitudo optima respectu Maʿarrat an-Nuʿmān, nr. 138; latitudo cum Ḥamāh (nr. 130) convenit, a cuius septentrionibus 30′ circiter iuxta hodiernas mappas distat. Sed non deberet latitudo a Maʿarrah differre; fortasse in nr. 138 pro \AR{لد} 34° est \AR{له} 35° restituendum.
\par\hangindent=8mm\hangafter=1 Nr. 208. Αὐερία vel Αὔειρα (V, 14, 24) 71° 30′, 33° 40′. \textit{Eumara} in \textit{Itinerario Antonini}; \textit{Euhara}, Εὐάριος, Εὐαρείας apud scriptores ecclesiasticos; tempore Iustiniani florentissima urbs Christiana. Arabum aetate parvus vicus, in quo khalifa Yazīd I obiit, anno 64 heg. (inc. 29 Aug. 683 Chr.); praeter historicos conferantur \Name{Yāqūt} II, 354–55; \Name{al-Masʿūdī}, \textit{Prairies}, V, 127–28; \Name{al-Masʿūdī}, \textit{at-Tanbīh}, p. 306; \Name{al-Balādhurī}, \textit{Liber expugnationis regionum}, ed. de Goeje, p. 112; \Name{al-Akhṭal}, \textit{Dīwān} ed. Ṣālḥānī, Beyrūt 1891–92, p. 289. Est haud longe a Qārā (nr. 226), in via a Damasco ad Emessam (nr. 128); hodie \textit{Ḥawwārīn}, cum magnis ruinis quas describunt \Name{E. Sachau}, \textit{Reise in Syrien und Mesopotamien}, Leipzig 1883, p. 52-55 (ubi male Khawwārīn scribitur), et \Name{Moritz}, \textit{Zur antiken Topographie der Palmyrene}, p. 17. In mappa \Name{R. Kiepert} 37° 3′ 50″ E Gr., 34° 17′ N.
\par\hangindent=8mm\hangafter=1 Nr. 209. Plerumque Dayr al-ʿĀqūl vocabatur; ad sinistram Tigridis ripam, a Ctesiphonte paulo magis quam Ctesiphon a Baghdād aberat. Olim florentissima, sed iam aetate Yāqūt fere diruta et a flumine milliarium (1973 metra) distans.
\par\hangindent=8mm\hangafter=1 Nr. 210. In long. cod. 60° 20′; correxi alias Persiae urbes comparans, ut nr. 190, 261-64, et \Name{al-Khuwār.} 73° 0′, 36° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 211. Cod in long. \AR{ض} 90° pro \AR{صز} 67° (ut \Name{Lelewel} emendavit) vel potius \AR{صو} 66°; cfr. nr. 273. Ἐμμαοῦς (V, 16, 7) 65° 45′, 31° 45′. Hodie \textit{ʿAmwās} inter Yāfā (Giaffa) et Ierusalem 34° 58′ 15″ E Gr., 31° 50′ 20″ N.
\par\hangindent=8mm\hangafter=1 Nr. 212. Iam \Name{Lelewel} agnoverat pro \AR{ارقينه} esse \AR{رافيه} legendum. Ῥάφεια (V, 16, 6) 65° 0′, 31° 30′; cfr. al-Faramā nr. 195. Apud Arabicos geographos \textit{Rafaḥ}; hodie \textit{Tell Rifaḥ}, ubi est terminus Syriae in Aegyptum versus, 3 $\tfrac{1}{2}$ km. a maris littore, 31° 20′ $\tfrac{2}{3}$ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 213. Ἄζωτος (V, 16, 2) 65° 15′, 31° 50′. Nomen in cod. \AR{اسدد}, i. e. cum \textit{s}, ut hodie quoque efferunt et in Hebraico \textit{Ashdūd}, Assyriaco \textit{Asdudu} apparet. Geographi Arabes \textit{Azdūd} habent (cfr. \Name{Ibn Khurdādhbeh} 80, \Name{Qudāmah} 219, \Name{al-Muqaddasī} 177 et 192, \Name{al-Masʿūdī}, \textit{at-Tanbīh}, 273) vel \textit{Yazdūd} (\Name{Ibn Ḥawqal} 94 et 95, \Name{al-Edrīsī} apud \Name{Brandel}, \textit{Om och ur den arabiske geographen Idrīsī}, Upsala 1894, p. 6 text. = 7 vers.). In via ab Ascalone (ʿAsqalān) ad Yāfā (Giaffa); fere 5 km. a littore maris, 31° 45′ $\tfrac{1}{2}$ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 214. Σιζόατρα (V, 7, 10) 70° 0′, 38° 20′; \Name{al-Khuwār.} 59° 20′, 39° 0′. Cum Marʿash, Malaṭyah et Sumaysāṭ erat e praecipuis Muslimorum oppidis ad terminos Mesopotamiae boreales et occidentales, versus imperium Byzantinum; Σάπετρον apud Simeonem Logothetam, Σωζοπέτρας apud Theophanis continuatorem; ineunte XIV Chr. saec. iam fere diruta, ut \Name{Abū ’l-fidā’} p. 234 text. narrat. \Name{Le Strange} (\textit{Journal of the R. Asiatic Society}, 1895, p. 65-66) probabile putat eius ruinas esse quas nunc \textit{Wīrān-Shehr} « dirutam urbem » appellant (cfr. \Name{Ritter}, X, 850-51), inter Gözeneh \AR{گوزنه} et Sürgü \AR{سوركى} prope fontes fluviorum Sulṭān-ṣū et Gök-ṣū; ergo S-S-W a Malaṭyah.
\par\hangindent=8mm\hangafter=1 Nr. 215. Αὐξούμη βασίλειον (IV, 7, 25) 65° 30′, 11° 0′. Nomen sacrae urbis Abessiniae ignotum Arabicis geo
\par}
\end{NTab}
\ArHid{240}\begin{NTab}{48}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 216. \AR{داڡا} urbs Persa-\newline rum (?). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{71°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} \\
\hangindent=4mm\hangafter=1 217. *Athīnas, urbs sa-\newline pientum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} \\
\hangindent=4mm\hangafter=1 218. *Ṭrāqiyah (?). & \textit{54} & 0 & 41 & 40 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 219. al–Iskandarūnah & 69° & 0′ & 36° & 10′ \\
\hangindent=4mm\hangafter=1 220. Ǵindāros. & 70 & 0 & \textit{36} & 40 \\
\hangindent=4mm\hangafter=1 221. Waǵh al–ḥaǵar. & 67 & 35 & 34 & 10 \\
\hangindent=4mm\hangafter=1 222. *Orthūsiyah & 67 & 35 & 34 & 20 \\
\hangindent=4mm\hangafter=1 223. Sanǵah. & 71 & 0 & 37 & 22 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 graphis; qui de historia anteislāmica scripserunt \textit{Aksūm} et \textit{Yaksūm} habent (cfr. \Name{Nöldeke}, \textit{Gesch. der Perser und der Araber unter den Sasaniden}, Leiden 1879, p. 198–99).
\par\hangindent=8mm\hangafter=1 Nr. 216. Quid sit nescio; numeri, praesertim latitudinis, mendosi videntur. Pro « urbs Persarum » (\textit{al-furs}) verti potest « urbs equi » (\textit{al-faras}).
\par\hangindent=8mm\hangafter=1 Nr. 217. Ἀθῆναι (III, 15, 22) 52° 45′, 37° 15′. Madīnat al-ḥukamā’ « urbs sapientum » apud Arabes Athenas indicat; v. \Name{Ibn Yūnus}, cap. IV (ap. Caussin p. 144); item « Athīniyyah urbs sapientum » in \textit{Tāǵ al-azyāǵ}, f. 67.r., et, saeculo XVI Chr., apud Persicum \Name{Abū ’l-faẓl ʿAllāmī}, \textit{Āyīn i Akbarī} edited by H. Blochmann, Calcutta 1867-77, t II, p. 39 (= translated by H. Blochmann and H. S. Jarrett, Calcutta 1873-74, t. III, p. 78).
\par\hangindent=8mm\hangafter=1 Nr. 218. Nomen apud alios scriptores non invenio; urbs Thraciae videtur, cfr. nr. 27. In long., si hoc verum est, pro \AR{نز} 57° debemus, cum \Name{Lelewel}, \AR{ند} 54° legere; secus in mare incidimus. Nomen potest ex \AR{هراقليه} Hirāqliyyah corruptum esse; tunc numeri optime cum Ἡράκλεια (III, 11, 13) 54° 20′, 41° 50′ convenirent, urbe Thraciae ad Propontidem, ubi nunc \textit{Ereglī} \AR{اركلي}.
\par\hangindent=8mm\hangafter=1 Nr. 219. Ἀλεξάνδρεια κατὰ Ἰσσόν (V, 15, 1) 69° 30′, 36° 15′. Hodie \textit{Iskanderūn}, \textit{Alessandretta} Italorum, ad mare 36° 35′ lat. N.
\par\hangindent=8mm\hangafter=1 Nr. 220. Γίνδαρος (V, 15, 15) 70° 0′, 35° 40′. Lat. Albateniana nimis magna respectu Aleppo (nr. 136), nam iuxta mappas hodiernas differentia est 12′ vel 13′; gradus probabiliter sunt \AR{له} 35°, ut apud \Name{Ptolemaeum}, restituendi. Nomen etiam apud \Name{al-Masʿūdī}, \textit{at-Tanbīh} 59, et \Name{ad-Dimashqī}, vers. Mehren, p. 158 et 279 (ubi perperam Ǵindarās, littera \AR{ا} transposita). Hodie \textit{Ǵindarīs} vel \textit{Tell Ǵindarīs}, haud longe a dextera fluminis ʿAfrīn ripa, W-N-W Aleppo; \Name{M. Hartmann}, \textit{Das Liwa Haleb}, p. 97; \Name{E. Sachau}, \textit{Am Euphrat und Tigris}, Leipzig 1900, p. 148.
\par\hangindent=8mm\hangafter=1 Nr. 221. Tripolim (nr. 123), Ǵubayl (nr. 202) et Orthosiam (nr. 222) comparans, pro \AR{له م} 35° 40′ cod. in lat. lego \AR{لد ى} 34° 10′. Waǵh al-ḥaǵar « saxorum vultus » dicitur a \Name{Yāqūt} IV, 907 et \Name{ad-Dimashqī} 189 esse montis aspera declivitas (\textit{ʿaqabah}) prope Ǵubayl; inter Beyrūt et Tripolim indicatur in V folio mappae nauticae maris Mediterranei, quam anno 958 heg. (inc. 8 Ian. 1551) delineavit \Name{ʿAlī ibn Aḥmad} ibn Muḥammad \Name{ash-Sharqī} aṣ-Ṣafāqusī (1); item Waǵh in globo caelesti quem \Name{Riḍwān Efendī} ibn ʿAbd Allāh mense ṣafar 1113 heg. (Iulio 1701) perfecit (2). Differre non videtur a vico Anf al-ḥaǵar « naso saxorum », quem \Name{al-Edrīsī} (apud \Name{Brandel}, p. 23 text., 28 vers.) ad littus maris collocat, 5 milliaribus a Batharūn, 8 a Tripoli; Anafah apud \Name{Yāqūt}, et hodie quoque \textit{al-Anfeh} (\textit{il Enfe} in mappa \Name{R. Kiepert}), fere 2′ $\tfrac{1}{2}$ a septentrionibus promontorii ash-Shaqʿah (3), quod veteres Θεοῦ πρόσωπον « Dei vultum » appellabant (\Name{Ptol.} V, 15, 4: 67° 20′, 34° 20′).
\par\hangindent=8mm\hangafter=1 Nr. 222. Nomen hac forma ignotum Arabicis geographis; \Name{al-Edrīsī} ap. Brandel 24 text., 29 vers., Orṭūsiyyah scribit; hodie ruinae \textit{Arḍ Arṭūzī} appellatae, ad maris littus, 15 km. circiter E-N-E a Tripoli. \Name{Ptol.} V, 15, 4: Ὀρθωσία 67° 10′, 34° 50′; cum \Name{Lelewel} pro \AR{لج} 33° cod. in lat. correxi \AR{لد} 34°.
\par\hangindent=8mm\hangafter=1 Nr. 223. Σίγγα (V, 15, 10) 71° 0′, 37° 40′; cum \Name{Lelewel} pro \AR{لو} 36° cod. restitui \AR{لز} 37° (cfr. Sumaysāṭ
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) Codex Arabicus Bibliothecae Nationalis Parisiensis, nr. 2278; cfr. \Name{Reinaud} in versione \Name{Abū ’l-fidā’}, t. I (Introduction générale), p. \textsc{clxx}.}\par
{\small (2) Apud \Name{Dorn}, \textit{Drei ..... astronomische Instrumente mit arabischen Inschriften}, St. Petersburg 1865, p. 40, nr. 73 (in Mémoires de l’Académie Impériale des Sciences, t. IX, nr. 1).}\par
{\small (3) \AR{الشقعة}, non ash-Shaqʿā ut in mappa \Name{R. Kiepert}; cfr. Arabicum \textit{al-Mashriq}, ann. III, Beyrūt 1900, p. 453, 573, 669 (paen. l.).}\par
\end{NTab}
\begin{NTab}{49}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 224. Ǵabalah. & 68° & 22′ & 34° & 35′ \\
\hangindent=4mm\hangafter=1 225. Rūsis. & 69 & 20 & 35 & 40 \\
\hangindent=4mm\hangafter=1 226. Qārā. & 69 & 49 & 33 & 30 \\
\hangindent=4mm\hangafter=1 227. Beyrūt. & \textit{69} & 30 & 33 & 20 \\
\hangindent=4mm\hangafter=1 228. Beyt Ǵibrīn. & 66 & 0 & 31 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 229. Sūrā. & \textit{80°} & \textit{30′} & \textit{36°} & \textit{0′} \\
\hangindent=4mm\hangafter=1 230. *Arām (?) urbs re-\newline gis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{69} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 231. *Sīrās, regio Tur-\newline carum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{77} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 nr. 148). Ad flumen Σίγγας (hodie Gök-ṣū), parum longe a loco quo in Euphratem influit; \Name{Ritter}, t. X (1843), p. 942-43. Pons prope Sanǵah in Euphrate memoratur laudibusque extollitur a geographis Arabicis.
\par\hangindent=8mm\hangafter=1 Nr. 224. Γάβαλα Συρίας κοίλης (V, 15, 3) 68° 20′, 34° 55′; hodie quoque \textit{Ǵabalah} (vulgo \textit{Ǵebleh}) ad maris littus sub 35° 25′ $\tfrac{1}{2}$ lat. N. — Fortasse minuta lat. pro \AR{له} 35′ debent \AR{نه} 55′ esse ut apud \Name{Ptolemaeum}.
\par\hangindent=8mm\hangafter=1 Nr. 225. Ῥῶσος (V, 15, 2) 69° 20′, 35° 40′. Memoratur quoque ab \Name{al-Balādhurī}, \textit{Liber expugnationis regionum}, ed. de Goeje, Lugduni Batavorum 1866, p 161; minus bene \Name{al-Masʿūdī}, \textit{Prairies}, I, 264, et \Name{Yāqūt} II, 840, Rūsīs scribunt. Hodie \textit{Arsūz}, ad littus maris, parum a septentrionibus promontorii Rās al-khanzīr, S-W urbis Alessandretta (Iskanderūn); \Name{M. Hartmann}, \textit{Das Liwa Haleb}, p. 104.
\par\hangindent=8mm\hangafter=1 Nr. 226. In via ab Emessa (Ḥimṣ) ad Damascum, fere 34° 10′ lat. N; cfr. quoque nr. 208.
\par\hangindent=8mm\hangafter=1 Nr. 227. Error procul dubio in long.; \Name{Lelewel} correxit 67° 30′. — Βηρυτός (V, 15, 5) 67° 30′, 33° 45′; \Name{al-Khuwār.} 59° 30′, 34° 0′ (var. 33° 20′); iuxta observationes astronomicas hodiernas 35° 29′ 4″ E Gr., 33° 54′ 27″ N.
\par\hangindent=8mm\hangafter=1 Nr. 228. \textit{Eleutheropolis} veterum, inter Ghazzah et Ierusalem. Hodie quoque \textit{Beyt Ǵibrīn}, ut plerumque apud geographos Arabicos; \Name{al-Edrīsī}, \Name{al-Muqaddasī}, \Name{ad-Dimashqī} scribunt Beyt Ǵibrīl, de quo cfr. \Name{Goldziher}, \textit{Muhammedanische Studien}, Halle 1889-90, II, 353.
\par\hangindent=8mm\hangafter=1 Nr. 229. In numeris procul dubio error; Σοῦρα Συρίας κοίλης (V, 15, 25) 72° 40′, 35° 40′; Σοῦρα Ἀσσυρίας (VI, 1, 6) 83° 0′, 36° 40′. Sura priora erant oppidum Romanum contra Parthos exstructum, cuius ruinae, ad Euphratis dexteram, hodie \textit{Sūriyyah} aut \textit{al-Ḥammām} vocantur; insulam eis in flumine obiectam \Name{Chesney} astronomice determinavit 38° 46′ 40″ $\tfrac{1}{2}$ E Gr., 35° 54′ 34″ N; cfr. \Name{Ritter} X (1843), p. 1080-1086, et \Name{Moritz}, \textit{Zur antiken Topogr. der Palmyrene}, p. 29. Sed long. non potest pertinere ad locum ab occasu urbis ar-Raqqah (nr. 150), nec cum Ptolemaeo ipso concordat; praeterea nullus Arabum scriptor, ut videtur, haec Sura memorat (1). — Si long. bona est in cod., parum ab ortu Baghdād (nr. 168) incidit; et re vera in ʿIrāq duas urbes Sūrā Arabici scriptores cognoscunt: alteram prope locum quo canalis eiusdem nominis (hodie verus Euphrates) a sinistra Euphratis originem ducebat, 20-25 km. circiter a septentrionibus Babylonis; alteram, celeberrimae scholae Iudaicae sedem, in hodiernis mappis quoque ad Euphratis dexteram ripam indicatam, 31° 50′ lat. circiter, parum ab austro urbis Dīwāniyyeh. Si cod. latitudo \AR{لو} 36° error pro \AR{لٮ} = \AR{لب} 32° esset, collatis latitudinibus Albatenianis Baghdād 33° 9′ et al-Kūfah 31° 30′, probabile appareret eam esse Sūrā a septentrionibus Babylonis, licet long. nimis magna sit respectu al-Kūfah 79° 30′ et melius cum altera Sūrā ab austro Dīwāniyyeh componatur (2).
\par\hangindent=8mm\hangafter=1 Nr. 230. Nomen ignotum. \Name{Lelewel} in lat. \AR{كب} 22° pro \AR{لب} 32° proposuit, comparans Ζαβρὰμ vel Ζααρὰμ μητρόπολις (VI, 7, 4) 69° 20′, 22° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 231. Nomen ignotum; fortasse cum \Name{Lelewel} pro \AR{عز} 77° cod. legendum \AR{قعز} 177°, et Σῆρα μητρόπολις (VI, 16, 8) 177° 0′, 38° 35′ interpretandum.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) Alia \Name{Ptolemaei} Σοῦρα, in Assyria, quid sint ignoratur.}\par
{\small (2) De duabus Arabicis Sūrā earumque canalibus disseruit \Name{De Goeje} in \textit{Zeitschr. der deutschen morgenländischen Gesellschaft}, t. XXXIX, 1885, p. 7–15; de canalibus \Name{M. Streck}, \textit{Die alte Landschaft Babylonien nach den arab. Geographen}, Leiden 1900 seqq., t. I, p. 28-32. Mappam regionis X Chr. saeculo praebuit \Name{G. Le Strange} in \textit{Journal of the R. Geographical Society}, 1895.}\par
\end{NTab}
\begin{NTab}{50}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 232. *Niṣībis, quae in Herāt. & 111° & 0′ & 35° & 20′ \\
\hangindent=4mm\hangafter=1 233. \AR{بلد اور ملك الملك وبلد}\newline \AR{الترك} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{70} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} \\
\hangindent=4mm\hangafter=1 234. Urbs *Alqis, ex al-\newline –Yemen. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{73} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 235. *Mārā, ex al–Ye-\newline men. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{73°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55′} \\
\hangindent=4mm\hangafter=1 236. \AR{برهور} ex al–Yemen. & 79 & 0 & 13 & 0 \\
\hangindent=4mm\hangafter=1 237. Ḥaḍramūt. & 81 & 0 & 14 & 30 \\
\hangindent=4mm\hangafter=1 238. Madīnat aṭ–Ṭīb. & 81 & 0 & 5 & 30 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 232. Νίσιβις Ἀρείας (VI, 17, 7) 111° 0′, 35° 20′; cfr. adnotationes generales in fine tabularum.
\par\hangindent=8mm\hangafter=1 Nr. 233. I. e. « regio \textit{ʾwr}, dominium regis (vel: regis dominii), et regio Turcarum », nisi \AR{ملك الملك} error est pro \AR{ملك الملوك} « regis regum » (cfr. titulum regum Turcarum veterum khāqān et khāqān khāqānorum). Nomen ignotum, et numeri procul dubio mendosi, nam in Arabiam incidunt Avares indicari, ut \Name{Lelewel} proposuit, perdifficile; eos nec Ptolemaeus nec Arabes cognoverunt. Melior fortasse comparatio Leleweliana cum Ναύαρις (V, 9, 16) 70° 0′, 55° 0′, in Sarmatia Asiatica.
\par\hangindent=8mm\hangafter=1 Nr. 234. Minuta latit. in cod. \AR{نه} 55′ pro \AR{يه} 15′; \Name{al-Khuwār.} 63° 0′, 12° 15′; \Name{Ibn Yūnus} 63° 0′, 12° 15′ (cod. Lugd.-Batav., p. 133). Nomen quoque apud \Name{al-Farghānī}, ed. Golii, p. 36 corruptum \AR{الڡين}; in eiusdem \Name{al-Farghānī} cod. Parisiensi nr. 2504, f. 125,v., l. 2, \AR{العين}, quam lectionem, XII Chr. saec., prae oculis habuit \Name{Iohannes Hispalensis} (\textit{Rudimenta astronomica Alfragrani}, Norimbergae 1537, cap. IX, f. 9,r.), vertens « et Alam et Fons » quod est editionis corruptela pro « et Alain idest Fons ». Item \Name{Albohazen}, p. 406, « Alcaz cuius lon. 63. lat. 12 » (cfr. meas adnotationes in fine tabularum Albatenii); \textit{Tāǵ al-azyāǵ}, f. 68,v.: « urbs \AR{القس} » 73° 0′, 12° 15′ (\AR{ىه}) in al-Yemen, primi climatis; demum « urbs \AR{القس} » in globo caelesti sub nr. 221 iam indicato, quod \Name{Dorn} « die Stadt Kuss » vertit. — Vocales apposui existimans esse corruptum ex Ὄκηλις ἐμπόριον (VI, 7, 7, et passim) 75° 0′, 12° 0′, ut me monuit \Name{M. Hartmann} epistula 7 Maii 1895; in Arabia Felici, ad Arabicum sinum prope fretum Bāb al-Mandeb, circa vicum Shēkh Saʿīd; \Name{Ritter} XII (1848), p. 243-44.
\par\hangindent=8mm\hangafter=1 Nr. 235. Lat. in cod. \AR{نه} 55° pro \AR{يه} 15°, quod iam \Name{Lelewel} correxerat. — Item \AR{مارا} apud \Name{al-Khuwār.} 63° 0′, 15° 15′ (urbs maritima); \Name{Ibn Yūnus} (cod. Lugd.-Bat., p. 134) 63° 0′, 15° 15′ (\AR{ىه}); \Name{al-Farghānī}, cap. IX, p. 36 ed. Golii (in versione \Name{Iohannis Hispalensis}, l. c., « Mediae »); \Name{Albohazen}, p. 406, « Mery in terra de Hemen, cuius long. 63. lat. 15 »; \Name{Quṭb ad-dīn ash-Shīrāzī}, \textit{Nihāyat al-idrāk}, f. 112,r.; et in globo caelesti de quo ad nr. 221. Corrupte \AR{ما وراء} apud \Name{Ibn Rosteh} 96, l. 9 et in libro \textit{Mufīd al-ʿulūm} (1), Kahirae 1310 heg. p. 73; in ambobus pro \AR{وما وراء تالة} restituatur \AR{ومارا وتبالة} ut apud \Name{al-Farghānī}. — \Name{Ptolemaei} (VI, 7, 37) Μάρα μητρόπολις 76° 0′, 18° 20′, non est urbs maritima sed interior; iuxta \Name{Sprenger}, \textit{Alte Geographie Arabiens}, Bern 1875, p. 157, hodierna Ṣaʿdah, 200 km. a septentrionibus urbis Ṣanʿā’ (nr. 184). Geographi khalīfae al-Maʾmūn perperam Μάρα cum Μούζα ἐμπόριον (VI, 7, 7) 74° 30′, 14° 0′, ad maris littus, confudisse videntur; Μούζα est fortasse hodierna \textit{Mawzaʿ} vel \textit{Mūzaʿ}, quae tamen nunc a mare et ab urbe Makhā (Mokha) 32 km. circiter in orientem versus distat; \Name{Ritter} XII (1848), p. 769–70.
\par\hangindent=8mm\hangafter=1 Nr. 236. Quid sit nescio. In lat. cod. \AR{نج} 53° pro \AR{يج} 13°; \Name{al-Khuwār.} « urbs \AR{مرهوذا} » (m.r.h.w.dhā) 69° 0′, 13° 0′, in primo climate.
\par\hangindent=8mm\hangafter=1 Nr. 237. \Name{Al-Khuwār.} et \Name{Ibn Yūnus} 71° 0′, 12° 30′ (l. 14° 30′) in primo climate. Intelligitur \textit{Shibām}, olim praecipua regionis Ḥaḍramūt urbs; in mappa 1 : 800000 adiecta \Name{L. Hirsch}, \textit{Reise in Süd-Arabien, Mahra-Land und Ḥaḍramūt}, Leiden 1897, est 48° 25′ E Gr., 16° 37′ $\tfrac{1}{2}$ N.
\par\hangindent=8mm\hangafter=1 Nr. 238. I. e. « Aromatum urbs » = Ἀρώματα ἐμπόριον (IV, 7, 10) 83° 0′, 6° 0′. In lat. pro \AR{د} 4° codicis legi \AR{ه} 5°, sequens certissimos numeros \Name{al-Khuwār.} 72° 0′, 5° 30′; cfr. meum \textit{Al-Ḫuwârizmî e il suo rifacimento etc.}, p. 28, adn. 4. \Name{Albohazen}, p. 406: « civitas Datyb, cuius lon. est 122 gra. et lat.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) In edit. auctor perperam \Name{Abū Bakr al-Khuwārizmī} (qui anno 383 heg., 993 Chr. obiit) vocatur; nam ineunte VI saec. hegirae (XII Chr.) librum composuit \Name{Ǵalāl ad-dīn al-Qazwīnī}, cfr. \Name{I. Goldziher}, \textit{Die Sabbathinstitution im Islam}, 1901, pag. \textsc{xv–xvi}.}\par
\end{NTab}
\begin{NTab}{51}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 239. Urbs al–Mayd. & 107° & 0′ & 9° & 0′ \\
\hangindent=4mm\hangafter=1 240. Urbs \AR{المعلى} [vel \AR{المعلا}]. & 83 & 55 & 15 & 42 \\
\hangindent=4mm\hangafter=1 241. Ẓafār. & 88 & 0 & 15 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 242. Saba’. & 74 & 0 & 17 & 0 \\
\hangindent=4mm\hangafter=1 243. Ǵorash. & 75 & 0 & 17 & 0 \\
\hangindent=4mm\hangafter=1 244. Mahrah. & 74 & 0 & 18 & 30 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 « 4 gra. ». Erat in littore orientali Africae quod nos \textit{Benādir} vocamus. Quidam lat. corruperunt 15° 30′, inter quos \Name{Ibn Yūnus}, l. c., 72° 0′, 15° 30′; seriores igitur astronomi urbem in provincia al-Yemen Arabiae ponunt: \textit{Tāǵ al-azyāǵ}, fol. 69,v., 82° 0′, 15° 30′ in al-Yemen; \Name{Quṭb ad-dīn ash-Shīrāzī}, \textit{Nihāyah}, f. 112,r., « I clima ... transit per Sinum Persicum et paeninsulam Arabicam, postea per extremitatem australem [provinciae] al-Ḥiǵāz et plurimas urbes [provinciae] al-Yemen, ut al-Mayd (cod. \AR{المد}), Medīnat aṭ-Ṭīb, M.ʿallā (\AR{معَلَّا}), Ḥaḍramūt, Ṣanʿā’ ... ». Demum, anno 1594 Chr., Persicus scriptor \Name{Abū ’l-faẓl ʿAllāmī}, \textit{Āyīn-i-Akbarī} edited by H. Blochmann, Calcutta 1867–1877, t. II, p. 31, urbem in al-Yemen quoque ponit, qua re translatores Anglici nihil intellexerunt (translated by H. Blochmann and H. S. Jarrett, Calcutta 1873–94, t. III, p. 54).
\par\hangindent=8mm\hangafter=1 Nr. 239. Cod. \AR{المزد} pro \AR{المند} aut \AR{الميد}; adhuc incertum enim utrum al-Mand an al-Mayd vera lectio sit. \Name{Al-Khuwār.} magnam insulam al-Mayd (al-Mand) vel al-Kurk (1) cognoscit, fluvio rigatam, et tres urbes complectentem, quarum una 107° 0′, 9° 0′ obtinet (itemque \Name{Ibn Yūnus}, cfr. meum \textit{al-Ḫuwârizmî e il suo rifacimento etc.} p. 39); \textit{Tāǵ al-azyāǵ} fol. 70,v.: « urbs al-Mayd in India (al-Hind) 97° 0′ (sic), 9° 0′ »; cfr. \Name{Quṭb ad-dīn ash-Shīrāzī} in adn. ad nr. 238. Al-Mayd erant piratarum genus, quatuor dierum et dimidii itinere ab ortu ostiorum Indi incolens, cuius saepe Arabici scriptores IX et X saec. Chr. meminerunt; cfr. \Name{Elliot}, \textit{The history of India as told by its own historians}, London 1867-77, t. I, p. 508 sqq., 519–531; \Name{de Goeje}, \textit{Bijdrage tot de geschiedenis der Zigeuners}, in Verslagen en Mededeelingen der k. Ak. van Wetenschappen, Afdeel. Letterk., 2ᵉ reeks, V deel, Amsterdam 1876, p. 59-61, 68, 70.
\par\hangindent=8mm\hangafter=1 Nr. 240. Sine articulo M.ʿlā (vel M.ʿllā) apud \Name{al-Khuwār.} 73° 0′, 12° 45′, \Name{Ibn Yūnus} 73° 15′ (vel 55′ \AR{ىه}), 14° 45′, \Name{Quṭb ad-dīn ash-Shīrāzī} f. 112,r. (ubi M.ʿallā, cfr. ad nr. 238), \Name{Qāḍī-zādeh} ad \textit{Tadhkirah}, tract. III, cap. I, f. 124,v., et \Name{Abū ’l-faẓl ʿAllāmī}, t. II, 31 (vers. III, 54, ubi translatores Muʿallā legunt et male putant esse urbem in al-Ḥiǵāz), qui omnes eam in I climate et in provincia al-Yemen collocant. Quid sit nescio.
\par\hangindent=8mm\hangafter=1 Nr. 241. \Name{Al-Khuwār.} 78° 0′, 15° 0′; est Ẓafār provinciae Mahrah (diversa a nr. 97) cuius exstant ruinae prope vicos Reysūt et Khōr el-belid, ad littus Oceani, haud longe a Mirbāṭ; lat. fere 17° N. \Name{Ritter} XII (1847), p. 251-55; \Name{Ed. Glaser}, \textit{Skizze der Geschichte und Geographie Arabiens bis zum Propheten Muhammad}, Berlin 1890, t. II, p. 181.
\par\hangindent=8mm\hangafter=1 Nr. 242. Codicis \AR{صد} 64° et \AR{نز} 57° correxi \AR{عد} 74° et \AR{يز} 17°, \Name{Lelewel} praeeunte; \Name{al-Khuwār.} 64° 0′, 17° 10′; Σάβη (VI, 7, 38) 73° 40′, 17° 10′. Est hodierna \textit{Mārib}, 100 km. circiter E-N-E a Ṣanʿā’ (nr. 184). Latitudo ergo parum diversa a Ṣanʿā’ esse debebat; discrepantia ex eo provenit quod al-Khuwārizmī et al-Battānī quoad Saba’ \Name{Ptolemaeum} sequuntur, quoad Ṣanʿā’ astronomos huius urbis. Hi enim, teste \Name{al-Hamdānī}, p. 44 (et cfr. 25-26 de Ptolemaeo) Ṣanʿā’ in 14° 30′ lat, Mārib in 14° 40′ ponebant.
\par\hangindent=8mm\hangafter=1 Nr. 243. \Name{Al-Khuwār.} 65° 0′, 17° 0′. Territorium Arabiae in hodierna provincia ʿAsīr; urbs caput erat prope initium torrentis Wādī Bīsheh, et, iuxta al-Hamdānī p. 186, l. 22, sub eadem latitudine qua Kutneh, provinciae al-Ḥiǵāz initium, nempe 17° $\tfrac{1}{10}$ + $\tfrac{1}{6}$ + $\tfrac{1}{20}$ = 17° 19′. Cfr. ad nr. 245.
\par\hangindent=8mm\hangafter=1 Nr. 244. Pro cod. \AR{نح} 58° in lat. \AR{يح} 18° cum \Name{Lelewel} restituo. \Name{Al-Khuwār.}: « Mahrah [provinciae] al-Yemen (2), in II climate, 64° 0′, 18° 30′ »; \Name{Ibn Yūnus} 65° 0′ (ubi \AR{سه} scripturae error pro \AR{سد} 64°),
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}
{\small (1) Ita, de Goeje monente, corrigantur \AR{الكرل} apud \Name{al-Khuwār.} et \Name{al-Farghānī}, \AR{الكول} \Name{Ibn Rosteh} 96, al-Kark apud \Name{Yāqūt}, I, 29. \Name{Albohazen}, p. 406: « insula Calcul » i. e. D-alcul = \AR{الكول}.}\par
{\small (2) Apud geographos Arabicos vetustiores al-Yemen interdum ipsam provinciam Ḥaḍramūt complectebatur, ut apud Graecos Ἀραβία Εὐδαίμων; cfr. \Name{al-Hamdānī}, p. 51 et 85.}\par
\end{NTab}
\begin{NTab}{52}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 245. Tabālah. & \textit{77°} & \textit{0′} & 19° & 0′ \\
\hangindent=4mm\hangafter=1 246. al–Baḥrayn. & 84 & 20 & 25 & 45 \\
\hangindent=4mm\hangafter=1 247. ʿOmān. & 94 & 30 & 19 & 45 \\
\hangindent=4mm\hangafter=1 248. an–Nīrūn. & 104 & 20 & 23 & 30 \\
\hangindent=4mm\hangafter=1 249. \AR{مصره} ex al–Yemen. & \textit{66} & \textit{0} & \textit{25} & \textit{25} \\
\hangindent=4mm\hangafter=1 250. Akhmīm. & 66 & 30 & 25 & 30 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 251. Qūṣ. & 65° & 30′ & \textit{20°} & \textit{30′} \\
\hangindent=4mm\hangafter=1 252. al–Qolzum. & 66 & 30 & 27 & 30 \\
\hangindent=4mm\hangafter=1 253. al–Ǵār, littus [ur-\newline bis] Mekkah [sic!]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{69} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{30}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{0}} \\
\hangindent=4mm\hangafter=1 254. Haǵar. & 83 & 20 & 25 & 45 \\
\hangindent=4mm\hangafter=1 255. Ǵīruft. & 98 & 0 & 31 & 15 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 18° 30′; \textit{Tāǵ al-azyāǵ} f. 69,r.: « Mahrah in al-Yemen, 74° 0′, 13° 30′ (\AR{يج} 13° pro \AR{يح} 18°) ». Longitudo non convenit notae regionis Mahrah inter Ḥaḍramūt et ʿOmān; aut error al-Khuwārizmī (aliorumque qui eum secuti sunt), aut locus mihi ignotus. \Name{Al-Farghānī}, cap. IX, p. 35 ed. Golii, et ex eo \Name{Ibn Rosteh} 96, urbem Mahrah in I climate ponunt, qua re patet eos in lat. 13° 30′ pro 18° 30′ legisse; in long. tamen numeros \Name{al-Khuwār.} habuerunt, nam Mahrah simul cum Ǵorash et Saba’ nominant. \Name{Lelewel} conferre voluit Μαράσδου (VI, 7, 36) 74° 30′, 18° 30′.
\par\hangindent=8mm\hangafter=1 Nr. 245. \Name{Al-Khuwār.} 66° 0′, 19° 0′; long. cum al-Medīnah vel Yathrib (nr. 104) satis bene componitur, sed cum aṭ-Ṭā’if (nr. 193) melius si, cum \Name{al-Khuwārizmī}, pro \AR{عز} 77° legatur \AR{عو} 76°. Est in regione quam hodie ʿAsīr vocant, in via peregrinatorum a Ṣanʿā’ ad Mekkah, medio circiter itinere inter Sadwān et Raghdān; olim celeberrima ob ubertatem vallis. Iuxta \Name{al-Hamdānī}, p. 187, l. 5-6, latitudo 18° $\tfrac{1}{3}$ + $\tfrac{3}{10}$ = 18° 38′; a latit. Ǵorash (nr. 243) igitur nimis apud al-Khuwār. et al-Battānī differre videtur.
\par\hangindent=8mm\hangafter=1 Nr. 246. \Name{Al-Khuwār.} 74° 20′, 25° 45′. Erat urbs praecipua insulae eiusdem nominis (vel Owāl, Awāl) in sinu Persico; cfr. \Name{Wüstenfeld}, \textit{Bahrein und Jemâma}, p. 183-84.
\par\hangindent=8mm\hangafter=1 Nr. 247. Ὄμανον ἐμπόριον (VI, 7, 36) 87° 20′, 19° 15′; \Name{al-Khuwār.} 84° 30′, 19° 45′. Intelligitur \textit{Ṣoḥār}, olim praecipua provinciae ʿOmān urbs.
\par\hangindent=8mm\hangafter=1 Nr. 248. Cum \Name{Lelewel} pro \AR{صد} 64° in long. \AR{ٯد} = \AR{قد} 104° restituo; sed vera lectio fortasse \AR{ٯٮ} = \AR{قب} 102°, nam \Name{al-Khuwār.} 92° 20′, 23° 30′ certissime habet. In littore Sind, ab ortu ad-Daybul (nr. 189); incertum utrum vera nominis forma an-Nīrūn \AR{النيرون} an al-Bīrūn \AR{البيرون} sit. Cfr. \Name{Elliot}, \textit{The history of India}, t. I, p. 396 sq.
\par\hangindent=8mm\hangafter=1 Nr. 249. Nomen mihi ignotum; numeri ad Aegyptum non ad al-Yemen pertinent.
\par\hangindent=8mm\hangafter=1 Nr. 250. In lat. cod. \AR{له} 35° pro \AR{كه} 25°; \Name{al-Khuwār.} 55° 30′, 26° 50′; Πανόπολις (IV, 5, 72) 62° 0′, 27° 20′. Ad Nili dexteram ripam.
\par\hangindent=8mm\hangafter=1 Nr. 251. Lat. manifeste mendosa; \Name{al-Khuwār.} 60° 0′, 23° 0′; Ἀπόλλωνος πόλις μικρά (Apollinopolis parva, IV, 5, 73) 62° 30′, 25° 50′. Ad dexteram Nili ripam, a septentrionibus Thebarum.
\par\hangindent=8mm\hangafter=1 Nr. 252. Κλύσμα (IV, 5, 14) 63° 20′, 28° 50′; \Name{al-Khuwār.} 56° 30′, 28° 20′. Eius ruinae 1 $\tfrac{1}{2}$ km. a septentrionibus \textit{Suez} (es-Suways, vulgo \textit{es-Suwēs}), cuius pharus Tewfik (Tawfīq), 3 km. S-W ab urbe, 32° 33′ 30″ E Gr., 29° 56′ 9″ N. Cfr. \Name{Quatremère}, \textit{Mémoires géographiques et historiques sur l’Égypte}, Paris 1811, t. I, p. 151-88 et 514, qui, contra sententiam \Name{Gosselin} et \Name{Langlès}, demonstravit unam tantum urbem Clysma et al-Qolzum exstitisse, non duas.
\par\hangindent=8mm\hangafter=1 Nr. 253. Latitudo procul dubio falsa; cfr. al-Medīnah vel Yathrib (nr. 104), et \Name{al-Khuwār.} 64° 20′, 24° 0′. Erat portus urbis al-Medīnah, non Mekkah; eius ruinae 23° 40′ lat. N, ubi parvus sinus est \textit{Sherm Buraykah}, 12-15 km. a septentrionibus promontorii Rās al-Abyaḍ; \Name{Ritter}, XII (1847), p. 182–83.
\par\hangindent=8mm\hangafter=1 Nr. 254. Pro \AR{مه} 45° cod. in lat., cum \Name{Lelewel} \AR{كه} 25° lego; \Name{al-Khuwār.} 73° 40′, 24° (vel 25° ut apud \Name{Ibn Yūnus}) 55′ (\AR{ىه} aut 15′); cfr. nr. 246. Haud longe a sinu Persico; usque ad finem VI saec. hegirae urbs caput provinciae al-Aḥsā’ (al-Baḥrayn); probabiliter quae hodie \textit{Wāb} vocatur.
\par\hangindent=8mm\hangafter=1 Nr. 255. \Name{Al-Khuwār.} 88° 0′, 31° 45′. Magna olim urbs provinciae Kirmān; hodie nomen regiunculae inter 57°-58° E Gr., 28° $\tfrac{1}{2}$ N, 100 km. circiter S-W a Bamm. Veteris urbis ruinas \Name{R. Murdoch Smith} invenit in loco \textit{Shahr-i-Daqyānūs} appellato, ad ripas fluminis Khalīl-rūd, parum ab occasu vici Sarǵaz; cfr. \Name{G. Le Strange}, \textit{The cities of Kirmān}, in Journal of the R. Asiatic Society, 1901, p. 282.
\par}
\end{NTab}
\ArHid{241}\begin{NTab}{53}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 256. Kābul. & 110° & 0′ & 28° & 0′ \\
\hangindent=4mm\hangafter=1 257. Donqolah, urbs an–\newline Nūbah [Nubiae]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{63} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} \\
\hangindent=4mm\hangafter=1 258. ar–Rūyān. & 86 & 35 & 37 & 10 \\
\hangindent=4mm\hangafter=1 259. al–Muḥammadiy-\newline yah. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{100} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} \\
\hangindent=4mm\hangafter=1 260. Qaṣr al-milḥ. & 91 & 0 & 32 & 0 \\
\hangindent=4mm\hangafter=1 261. as-Sīraǵān. & 93 & 0 & 32 & 0 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 262. Donbāwend. & 86° & 30′ & 36° & 35′ \\
\hangindent=4mm\hangafter=1 263. Āmul. & 87 & 20 & 37 & 45 \\
\hangindent=4mm\hangafter=1 264. Sāriyah. & 87 & 30 & 38 & 0 \\
\hangindent=4mm\hangafter=1 265. Aṭrābazundah. & 73 & 0 & 43 & 0 \\
\hangindent=4mm\hangafter=1 266. Khuwayy. & 82 & 0 & 41 & 40 \\
\hangindent=4mm\hangafter=1 267. Osrūshanah. & 101 & 10 & 36 & 40 \\
\hangindent=4mm\hangafter=1 268. ʿAbbādān. & 84 & 55 & 31 & 0 \\
\hangindent=4mm\hangafter=1 269. Ṭūs. & 92 & 0 & 37 & 0 \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 256. \Name{Al-Khuwār.} 100° 0′, 28° 0′.
\par\hangindent=8mm\hangafter=1 Nr. 257. \Name{Al-Khuwār.} 53° 0′, ..... 30′.
\par\hangindent=8mm\hangafter=1 Nr. 258. \Name{Al-Khuwār.} 76° 35′, 36° 15′ (\AR{ىه} vel 55′). Erat urbs et regio in montibus provinciae Ṭabaristān (hodie Māzanderān), haud longe a declivitate boreali montis Elburz.
\par\hangindent=8mm\hangafter=1 Nr. 259. \Name{Al-Khuwār.} 90° 0′, 31° 45′. Erat ad littus maris in provincia Mokrān, prope confinia as-Sind (Indiae).
\par\hangindent=8mm\hangafter=1 Nr. 260. \Name{Al-Khuwār.} 81° 0′, 32° 30′. Vetustissima urbs Persica provinciae Kirmān, cuius situm iam ipse \Name{Yāqūt} non cognoscebat.
\par\hangindent=8mm\hangafter=1 Nr. 261. In lat. cod. \AR{ىد} quod \AR{لٮ} = \AR{لب} 32° lego; \Name{al-Khuwār.} 83° 0′, 32° 0′. Usque ad medietatem IV hegirae saec. (X Chr.) urbs caput provinciae Kirmān; post 1400 Chr. ignota. Hodie nomen tractus (Sīrǵān) inter 55° $\tfrac{1}{2}$-56° $\tfrac{1}{2}$ E Gr., 29°-30° N, ab austro montis Kūh-i-Pārīz, et ab occasu parvae regionis Bardsīr \AR{بردسير}; eius caput Saʿīd-ābād, 200 km. circiter ab ortu lacus Bakhtegān vel Nīrīz. \Name{A. Houtum-Schindler} (\textit{Journal of the R. Asiatic Society}, 1898) veterem urbem Sīraǵān esse hodiernam \textit{Saʿīd-ābād} putat; sed \Name{G. Le Strange}, \textit{The cities of Kirmān} (in Journ. R. Asiat. Soc. 1900, p. 282-83, 285-90) ex Arabum notitiis deducit eam fuisse ubi nunc \textit{Bahrām-ābād}, caput regionis Rafsinǵān, a septentrionibus montis Kūh-i-Pārīz et ab occasu urbis Kirmān, iuxta mappas \Name{A. Stahl} 55° 56′ $\tfrac{1}{2}$ E Gr., 30° 27′ $\tfrac{1}{2}$ N. Differentia igitur latitudinis nimis parva respectu Ǵīruft (nr. 255), differentia longitudinis nimis magna.
\par\hangindent=8mm\hangafter=1 Nr. 262. In long. cod. \AR{فه ل} 85° 30′, sed cfr. nr. 172, 263, 264; in lat. pro \AR{نز} 57° lego \AR{لو} 36°; \Name{al-Khuwār.} 75° 30′, 36° 15′. Appellatur quoque \textit{Demāwend}, quod est nomen hodiernum; ab ortu Ṭeherān, iuxta mappas \Name{Stahl} 52° 2′ $\tfrac{1}{4}$ E Gr., 35° 33′ $\tfrac{1}{2}$ N.
\par\hangindent=8mm\hangafter=1 Nr. 263. \Name{Al-Khuwār.} 77° 20′, 37° 45′. In hodierna provincia Māzanderān ad flumen Hārhāz vel Lār; in mappis \Name{A. F. Stahl} 52° 26′ $\tfrac{1}{2}$ E Gr., 36° 25′ N; urbs vetus parum erat ab occasu urbis hodiernae, ut narrat \Name{J. de Morgan}, \textit{Mission scientifique en Perse}, Paris 1894-96, t. I, p. 170-78.
\par\hangindent=8mm\hangafter=1 Nr. 264. \Name{Al-Khuwār.} 77° 50′, 38° 0′. Hodie \textit{Sārī}; in mappis \Name{Stahl} 53° 2′ $\tfrac{1}{4}$ E Gr., 36° 33′ 20″ N; \Name{J. de Morgan}, t. I, p. 165-68.
\par\hangindent=8mm\hangafter=1 Nr. 265. Cod. \AR{اطربزنده}, sed \Name{Yāqūt}, \Name{Ibn Ḥawqal}, \Name{al-Iṣṭakhrī}, \Name{al-Muqaddasī}, \Name{al-Masʿūdī}, semper \AR{اطرابزندة} vel \AR{طرابزندة}. Τραπεζοῦς (V, 6, 5) 70° 45′, 43° 5′. Hodie Italice \textit{Trebisonda}, Turcice \textit{Ṭrabizōn} \AR{طربزون}; 39° 46′ 24″ E Gr., 41° 1′ 0″ N.
\par\hangindent=8mm\hangafter=1 Nr. 266. Cod. \AR{خونى} Notissima urbs provinciae Ādharbayǵān, N-N-W lacus Urmiyah; nomen hodie efferunt \textit{Khōy}.
\par\hangindent=8mm\hangafter=1 Nr. 267. \Name{Al-Khuwār.} 91° 10′, 36° 40′. Erat inter Samarqand et flumen Sayḥūn (Sīr daryā, Iaxartem); in eius ditione urbes Zāmīn et Dīzak quae adhuc exstant (in mappis Saamin, Dshizak).
\par\hangindent=8mm\hangafter=1 Nr. 268. \Name{Al-Khuwār.} 75° (vel 74° ?) 15′, 31° 0′. Ad ripam sinistram Shaṭṭ al-ʿArab, et, usque ad XIII saec., ad littus sinus Persici a quo nunc circiter 30 km. distat; N-N-W urbis Fāw. \Name{Ritter}, X (1843), p. 53-54, 182, 280.
\par\hangindent=8mm\hangafter=1 Nr. 269. In lat. pro \AR{له} 35° lego cum \Name{Lelewel} \AR{لز} 37°; \Name{al-Khuwār.} 82° 50′, 37° 0′. Olim praecipua urbs provinciae Khorāsān; hodie parvus vicus N-N-W urbis Meshhed; \Name{Ritter}, VIII (1838), p. 287-92.
\par}
\end{NTab}
\ArHid{242}\begin{NTab}{54}{178mm}{S}{000}
\noindent\begin{minipage}[t]{0.5\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 270. Sarakhs. & 94° & 0′ & 37° & 0′ \\
\hangindent=4mm\hangafter=1 271. Hīt. & 78 & 30 & 33 & 35 \\
\hangindent=4mm\hangafter=1 272. *Arādhūs. & 68 & 0 & 34 & 30 \\
\end{tabular}}\end{minipage}\vrule\,\vrule\hfill\begin{minipage}[t]{0.48\textwidth}{\small \begin{tabular}{p{40mm}|r@{\hspace{1.4mm}}r|r@{\hspace{1.4mm}}r}
\centering Nomina urbium. & \multicolumn{2}{c|}{Longit.} & \multicolumn{2}{c}{Latitudo.} \\ \hline
\hangindent=4mm\hangafter=1 273. Bayt al-Maqdis [Ie-\newline rusalem]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{66°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50′} \\
\end{tabular}}\end{minipage}
\par\vspace{3mm}{\small
\par\hangindent=8mm\hangafter=1 Nr. 270. Pro cod. \AR{ڧو} 106° (in scriptura maghrebina \AR{ڧ} = \AR{ق}) in long. cum \Name{Lelewel} \AR{ضد} 94° restituo; \Name{al-Khuwār.} 83° 20′, 38° 0′. In via a Nīshāpūr ad Merw, prope dexteram fluminis Herī-rūd; in opposita ripa est Sarakhs hodierna.
\par\hangindent=8mm\hangafter=1 Nr. 271. \Name{Al-Khuwār.} 68° 30′, 33° 15′. Ad Euphratis dexteram ripam, iuxta observationes astronomicas \Name{Chesney} 42° 52′ 15″ E Gr., 33° 38′ 8″ N; \Name{Ritter}, XI (1844), p. 749–62.
\par\hangindent=8mm\hangafter=1 Nr. 272. Pro cod. \AR{ضح} 98° in long. lego \AR{صح} 68°; Ἄραδος (V, 15, 27) 68° 0′, 34° 30′. Mirum al-Battānī Graecum nomen servavisse, cum Arabes semper dixerint Arwād (hodie \textit{Arwād} vel \textit{Ruwād}) ut Hebraice \textit{Arwād}, Assyriace \textit{Arwada} Parva insula et urbs littoris Syriae inter Tripolim (nr. 123) et Laodiceam (nr. 122).
\par\hangindent=8mm\hangafter=1 Nr. 273. Ἱεροσόλυμα (V, 16, 8) 66° 0′, 31° 40′; \Name{al-Khuwār.} 56° 0′, 32° 5′. Ecclesia S. Sepulchri 35° 13′ 6″ E Gr., 31° 46′ 30″ N.
\par}
\end{NTab}
\TabKey{tf-spherical}{Sinus, declinationes, umbrae, ascensiones}
\begin{NTab}{55}{186mm}{S}{000}
\begin{center}{\small f. 176,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}
} \\ \hline\hline
\makebox[\Dw][r]{0\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{24\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{0\rlap{″}} & 1\rlap{°} & 179\rlap{°} & 181\rlap{°} & 359\rlap{°} & \makebox[\Dw][r]{11\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{53\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{29\rlap{″}} & 31\rlap{°} & 149\rlap{°} & 211\rlap{°} & 329\rlap{°} \\
\makebox[\Dw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{48}\hspace{2.2mm}\makebox[\Mw][r]{0} & 2 & 178 & 182 & 358 & \makebox[\Dw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{25} & 32 & 148 & 212 & 328 \\
\makebox[\Dw][r]{1}\hspace{2.2mm}\makebox[\Mw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{59} & 3 & 177 & 183 & 357 & \makebox[\Dw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{10} & 33 & 147 & 213 & 327 \\
\makebox[\Dw][r]{1}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{57} & 4 & 176 & 184 & 356 & \makebox[\Dw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{40} & 34 & 146 & 214 & 326 \\
\makebox[\Dw][r]{1}\hspace{2.2mm}\makebox[\Mw][r]{59}\hspace{2.2mm}\makebox[\Mw][r]{54} & 5 & 175 & 185 & 355 & \makebox[\Dw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{59} & 35 & 145 & 215 & 325 \\[1.2mm]
\makebox[\Dw][r]{2}\hspace{2.2mm}\makebox[\Mw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{49} & 6 & 174 & 186 & 354 & \makebox[\Dw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{4} & 36 & 144 & 216 & 324 \\
\makebox[\Dw][r]{2}\hspace{2.2mm}\makebox[\Mw][r]{47}\hspace{2.2mm}\makebox[\Mw][r]{41} & 7 & 173 & 187 & 353 & \makebox[\Dw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{56} & 37 & 143 & 217 & 323 \\
\makebox[\Dw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{31} & 8 & 172 & 188 & 352 & \makebox[\Dw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{35} & 38 & 142 & 218 & 322 \\
\makebox[\Dw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{17} & 9 & 171 & 189 & 351 & \makebox[\Dw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{58} & 39 & 141 & 219 & 321 \\
\makebox[\Dw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{59}\hspace{2.2mm}\makebox[\Mw][r]{1} & 10 & 170 & 190 & 350 & \makebox[\Dw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{54}\hspace{2.2mm}\makebox[\Mw][r]{8} & 40 & 140 & 220 & 320 \\[1.2mm]
\makebox[\Dw][r]{4}\hspace{2.2mm}\makebox[\Mw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{42} & 11 & 169 & 191 & 349 & \makebox[\Dw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{2} & 41 & 139 & 221 & 319 \\
\makebox[\Dw][r]{4}\hspace{2.2mm}\makebox[\Mw][r]{46}\hspace{2.2mm}\makebox[\Mw][r]{17} & 12 & 168 & 192 & 348 & \makebox[\Dw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{31}\hspace{2.2mm}\makebox[\Mw][r]{41} & 42 & 138 & 222 & 318 \\
\makebox[\Dw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{9}\hspace{2.2mm}\makebox[\Mw][r]{49} & 13 & 167 & 193 & 347 & \makebox[\Dw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{3} & 43 & 137 & 223 & 317 \\
\makebox[\Dw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{33}\hspace{2.2mm}\makebox[\Mw][r]{16} & 14 & 166 & 194 & 346 & \makebox[\Dw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{9} & 44 & 136 & 224 & 316 \\
\makebox[\Dw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{56}\hspace{2.2mm}\makebox[\Mw][r]{37} & 15 & 165 & 195 & 345 & \makebox[\Dw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{0} & 45 & 135 & 225 & 315 \\[1.2mm]
\makebox[\Dw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{53} & 16 & 164 & 196 & 344 & \makebox[\Dw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{43}\hspace{2.2mm}\makebox[\Mw][r]{33} & 46 & 134 & 226 & 314 \\
\makebox[\Dw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{43}\hspace{2.2mm}\makebox[\Mw][r]{4} & 17 & 163 & 197 & 343 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{50} & 47 & 133 & 227 & 313 \\
\makebox[\Dw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{7} & 18 & 162 & 198 & 342 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{48} & 48 & 132 & 228 & 312 \\
\makebox[\Dw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{29}\hspace{2.2mm}\makebox[\Mw][r]{3} & 19 & 161 & 199 & 341 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{29} & 49 & 131 & 229 & 311 \\
\makebox[\Dw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{51}\hspace{2.2mm}\makebox[\Mw][r]{53} & 20 & 160 & 200 & 340 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{51} & 50 & 130 & 230 & 310 \\[1.2mm]
\makebox[\Dw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{36} & 21 & 159 & 201 & 339 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{55} & 51 & 129 & 231 & 309 \\
\makebox[\Dw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{37}\hspace{2.2mm}\makebox[\Mw][r]{12} & 22 & 158 & 202 & 338 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{36} & 52 & 128 & 232 & 308 \\
\makebox[\Dw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{59}\hspace{2.2mm}\makebox[\Mw][r]{37} & 23 & 157 & 203 & 337 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{38}\hspace{2.2mm}\makebox[\Mw][r]{2} & 53 & 127 & 233 & 307 \\
\makebox[\Dw][r]{9}\hspace{2.2mm}\makebox[\Mw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{56} & 24 & 156 & 204 & 336 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{53}\hspace{2.2mm}\makebox[\Mw][r]{7} & 54 & 126 & 234 & 306 \\
\makebox[\Dw][r]{9}\hspace{2.2mm}\makebox[\Mw][r]{44}\hspace{2.2mm}\makebox[\Mw][r]{5} & 25 & 155 & 205 & 335 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{52} & 55 & 125 & 235 & 305 \\[1.2mm]
\makebox[\Dw][r]{10}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{5} & 26 & 154 & 206 & 334 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{16} & 56 & 124 & 236 & 304 \\
\makebox[\Dw][r]{10}\hspace{2.2mm}\makebox[\Mw][r]{27}\hspace{2.2mm}\makebox[\Mw][r]{54} & 27 & 153 & 207 & 333 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{19} & 57 & 123 & 237 & 303 \\
\makebox[\Dw][r]{10}\hspace{2.2mm}\makebox[\Mw][r]{49}\hspace{2.2mm}\makebox[\Mw][r]{34} & 28 & 152 & 208 & 332 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{1} & 58 & 122 & 238 & 302 \\
\makebox[\Dw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{3} & 29 & 151 & 209 & 331 & \makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{21} & 59 & 121 & 239 & 301 \\
\makebox[\Dw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{32}\hspace{2.2mm}\makebox[\Mw][r]{22} & 30 & 150 & 210 & 330 & \makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{20} & 60 & 120 & 240 & 300 \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{58}{186mm}{S}{000}
\begin{center}{\small f. 178,r.}\end{center}\vspace{-3mm}
\noindent\begin{minipage}[t]{0.52\textwidth}\vspace{0pt}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}||}\hline
\multicolumn{5}{||c||}{\parbox{75mm}{\centering\vspace{1mm}{\large \AR{تمام جداول ميل الشمس ونطاق البروج}}\\\textbf{Finis tabularum declinationis Solis}\\\textbf{et [arcuum] zodiaci.}\vspace{1mm}}} \\ \hline
\multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{26mm}{\centering\scriptsize Declinatio.\par\vspace{0.7mm}}}} & \multicolumn{4}{c||}{\parbox[c]{42mm}{\centering\scriptsize Numeri quadruplices zodiaci.\par\vspace{0.7mm}}} \\ \cline{2-5}
 & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{جوزاء}\\Gemini.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سرطان}\\Cancer.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{قوس}\\Sagittarius.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{جدي}\\Capricornus.\end{tabular}} \\ \hline\hline
\makebox[\Dw][r]{20\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{28\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{57\rlap{″}} & 61\rlap{°} & 119\rlap{°} & 241\rlap{°} & 299\rlap{°} \\
\makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{41}\hspace{2.2mm}\makebox[\Mw][r]{11} & 62 & 118 & 242 & 298 \\
\makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{53}\hspace{2.2mm}\makebox[\Mw][r]{2} & 63 & 117 & 243 & 297 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{4}\hspace{2.2mm}\makebox[\Mw][r]{30} & 64 & 116 & 244 & 296 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{36} & 65 & 115 & 245 & 295 \\[1.2mm]
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{17} & 66 & 114 & 246 & 294 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{34} & 67 & 113 & 247 & 293 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{46}\hspace{2.2mm}\makebox[\Mw][r]{28} & 68 & 112 & 248 & 292 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{56} & 69 & 111 & 249 & 291 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{0} & 70 & 110 & 250 & 290 \\[1.2mm]
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{39} & 71 & 109 & 251 & 289 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{52} & 72 & 108 & 252 & 288 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{29}\hspace{2.2mm}\makebox[\Mw][r]{42} & 73 & 107 & 253 & 287 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{37}\hspace{2.2mm}\makebox[\Mw][r]{5} & 74 & 106 & 254 & 286 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{44}\hspace{2.2mm}\makebox[\Mw][r]{2} & 75 & 105 & 255 & 285 \\[1.2mm]
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{33} & 76 & 104 & 256 & 284 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{56}\hspace{2.2mm}\makebox[\Mw][r]{38} & 77 & 103 & 257 & 283 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{2}\hspace{2.2mm}\makebox[\Mw][r]{16} & 78 & 102 & 258 & 282 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{29} & 79 & 101 & 259 & 281 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{15} & 80 & 100 & 260 & 280 \\[1.2mm]
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{34} & 81 & 99 & 261 & 279 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{24} & 82 & 98 & 262 & 278 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{50} & 83 & 97 & 263 & 277 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{48} & 84 & 96 & 264 & 276 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{29}\hspace{2.2mm}\makebox[\Mw][r]{18} & 85 & 95 & 265 & 275 \\[1.2mm]
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{31}\hspace{2.2mm}\makebox[\Mw][r]{21} & 86 & 94 & 266 & 274 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{32}\hspace{2.2mm}\makebox[\Mw][r]{56} & 87 & 93 & 267 & 273 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{5} & 88 & 92 & 268 & 272 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{46} & 89 & 91 & 269 & 271 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{0} & 90 & 90 & 270 & 270 \\
\hline\end{tabular}\end{minipage}\hfill\begin{minipage}[t]{0.46\textwidth}\vspace{0pt}\begin{center}{\large\AR{مراتب الميل في الصعود والهبوط وشكلها}}\\\textbf{Ordines declinationis in ascensu et descensu}\\\textbf{eorumque imago.}\end{center}\vspace{-2mm}
\begin{center}\begin{tikzpicture}[x=1mm,y=1mm,font=\itshape\scriptsize]
\draw (0,0) circle (34.0);
\draw (-34.0,0)--(0,34.0)--(34.0,0)--(0,-34.0)--cycle;
\draw (-25.515,0)--(0,25.515)--(25.515,0)--(0,-25.515)--cycle;
\draw (-29.143,4.857)--(-21.870,3.645);
\draw (-24.286,9.714)--(-18.225,7.290);
\draw (-19.429,14.571)--(-14.580,10.935);
\draw (-14.571,19.429)--(-10.935,14.580);
\draw (-9.714,24.286)--(-7.290,18.225);
\draw (-4.857,29.143)--(-3.645,21.870);
\draw (4.857,29.143)--(3.645,21.870);
\draw (9.714,24.286)--(7.290,18.225);
\draw (14.571,19.429)--(10.935,14.580);
\draw (19.429,14.571)--(14.580,10.935);
\draw (24.286,9.714)--(18.225,7.290);
\draw (29.143,4.857)--(21.870,3.645);
\draw (29.143,-4.857)--(21.870,-3.645);
\draw (24.286,-9.714)--(18.225,-7.290);
\draw (19.429,-14.571)--(14.580,-10.935);
\draw (14.571,-19.429)--(10.935,-14.580);
\draw (9.714,-24.286)--(7.290,-18.225);
\draw (4.857,-29.143)--(3.645,-21.870);
\draw (-4.857,-29.143)--(-3.645,-21.870);
\draw (-9.714,-24.286)--(-7.290,-18.225);
\draw (-14.571,-19.429)--(-10.935,-14.580);
\draw (-19.429,-14.571)--(-14.580,-10.935);
\draw (-24.286,-9.714)--(-18.225,-7.290);
\draw (-29.143,-4.857)--(-21.870,-3.645);
\node[align=center] at (0,39.0) {\AR{الجنوب}\\Meridies};
\node[align=center] at (0,-39.0) {Septentriones\\\AR{الشمال}};
\node[rotate=90,align=center] at (-39.0,0) {\AR{المشرق}\\Oriens};
\node[rotate=-90,align=center] at (38.0,0) {[Occidens]};
\node[rotate=90,align=center] at (0.00,11.48) {Capricornus\\\AR{الجدي}};
\node[rotate=0,align=center] at (-12.76,0.00) {Libra\\\AR{الميزان}};
\node[rotate=0,align=center] at (12.76,0.00) {Aries\\\AR{الحمل}};
\node[rotate=90,align=center] at (0.00,-11.48) {Cancer\\\AR{السرطان}};
\node[rotate=45,align=center,font=\itshape\tiny] at (-20.73,20.73) {Ordines\\descensus australis\\\AR{مراتب هبوط الجنوب}};
\node[rotate=-45,align=center,font=\itshape\tiny] at (20.73,20.73) {Ordines\\ascensus australis\\\AR{مراتب صعود الجنوب}};
\node[rotate=135,align=center,font=\itshape\tiny] at (-20.73,-20.73) {Ordines\\descensus borealis\\\AR{مراتب هبوط الشمال}};
\node[rotate=225,align=center,font=\itshape\tiny] at (20.73,-20.73) {Ordines\\ascensus borealis\\\AR{مراتب صعود الشمال}};
\node[rotate=45,font=\itshape\footnotesize] at (-23.38,6.38) {15°};
\node[rotate=45,font=\itshape\footnotesize] at (-19.13,10.63) {30°};
\node[rotate=45,font=\itshape\footnotesize] at (-14.88,14.88) {45°};
\node[rotate=45,font=\itshape\footnotesize] at (-10.63,19.13) {60°};
\node[rotate=45,font=\itshape\footnotesize] at (-6.38,23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (6.38,23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (10.63,19.13) {60°};
\node[rotate=-45,font=\itshape\footnotesize] at (14.88,14.88) {45°};
\node[rotate=-45,font=\itshape\footnotesize] at (19.13,10.63) {30°};
\node[rotate=-45,font=\itshape\footnotesize] at (23.38,6.38) {15°};
\node[rotate=45,font=\itshape\footnotesize] at (23.38,-6.38) {15°};
\node[rotate=45,font=\itshape\footnotesize] at (19.13,-10.63) {30°};
\node[rotate=45,font=\itshape\footnotesize] at (14.88,-14.88) {45°};
\node[rotate=45,font=\itshape\footnotesize] at (10.63,-19.13) {60°};
\node[rotate=45,font=\itshape\footnotesize] at (6.38,-23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (-6.38,-23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (-10.63,-19.13) {60°};
\node[rotate=-45,font=\itshape\footnotesize] at (-14.88,-14.88) {45°};
\node[rotate=-45,font=\itshape\footnotesize] at (-19.13,-10.63) {30°};
\node[rotate=-45,font=\itshape\footnotesize] at (-23.38,-6.38) {15°};
\node[rotate=0,font=\itshape\footnotesize] at (-27.67,0.00) {0°};
\node[rotate=0,font=\itshape\footnotesize] at (0.00,27.67) {90°};
\node[rotate=0,font=\itshape\footnotesize] at (27.67,0.00) {0°};
\node[rotate=0,font=\itshape\footnotesize] at (0.00,-27.67) {90°};
\end{tikzpicture}\end{center}\vspace{2mm}
\begin{center}\setlength{\tabcolsep}{4pt}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{24mm}||}\hline\hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{عشرات العدد}\\Decades\\numerorum.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{مطالع العشرات في}\\\AR{الفلك المستقيم}\\Ascensiones\\decadum\\in sphaera recta.\par\vspace{0.7mm}} & \parbox[c]{24mm}{\centering\scriptsize \AR{واوتار المطالع المنصفة}\\Sinus\\ascensionum.\par\vspace{0.7mm}} \\ \hline\hline
10\rlap{°} & \makebox[\Dw][r]{9\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{10\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{46\rlap{″}} & \bfseries \makebox[\Dw][r]{9\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{34\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{17\rlap{″}} \\
20 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{51} & \bfseries \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{57}\hspace{2.2mm}\makebox[\Mw][r]{10} \\
30 & \makebox[\Dw][r]{27}\hspace{2.2mm}\makebox[\Mw][r]{53}\hspace{2.2mm}\makebox[\Mw][r]{4} & \bfseries \makebox[\Dw][r]{28}\hspace{2.2mm}\makebox[\Mw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{41} \\
40 & \makebox[\Dw][r]{37}\hspace{2.2mm}\makebox[\Mw][r]{33}\hspace{2.2mm}\makebox[\Mw][r]{40} & \bfseries \makebox[\Dw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{36} \\
50 & \makebox[\Dw][r]{47}\hspace{2.2mm}\makebox[\Mw][r]{31}\hspace{2.2mm}\makebox[\Mw][r]{25} & \bfseries \makebox[\Dw][r]{44}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{12} \\
60 & \makebox[\Dw][r]{57}\hspace{2.2mm}\makebox[\Mw][r]{47}\hspace{2.2mm}\makebox[\Mw][r]{26} & \bfseries \makebox[\Dw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{45}\hspace{2.2mm}\makebox[\Mw][r]{56} \\
70 & \makebox[\Dw][r]{68}\hspace{2.2mm}\makebox[\Mw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{24} & \bfseries \makebox[\Dw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{45}\hspace{2.2mm}\makebox[\Mw][r]{50} \\
80 & \makebox[\Dw][r]{79}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{35} & \bfseries \makebox[\Dw][r]{58}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{12} \\
90 & \makebox[\Dw][r]{90}\hspace{2.2mm}\makebox[\Mw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{0} & \bfseries \makebox[\Dw][r]{60}\hspace{2.2mm}\makebox[\Mw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{0} \\
\hline\hline\end{tabular}\end{center}\end{minipage}
\end{NTab}
\begin{NTab}{59}{186mm}{S}{000}
\begin{center}{\small f. 178,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||}\hline
\multicolumn{6}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{جدول لمعرفة نصف زيادة النهار الاطول من قبل ارتفاع القطب في كل بلد ومعرفة ارتفاع القطب}\\\AR{من قبل زيادة النهار الاطول ان شاء اللّٰه}}\\\textbf{Tabula qua cognoscuntur dimidium incrementum diei longissimi quocumque}\\\textbf{Terrae loco per altitudinem poli, et altitudo poli per incrementum diei lon-}\\\textbf{gissimi, si Deus vult.}\vspace{1mm}}} \\ \hline
\parbox[c]{22mm}{\centering\scriptsize \AR{ارتفاع القطب}\\Altitudo poli.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{نصف زيادة النهار}\\\AR{الاطول}\\Dimidium incremen-\\tum diei longissimi.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize \AR{ارتفاع القطب}\\Altitudo poli.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{نصف زيادة النهار}\\\AR{الاطول}\\Dimidium incremen-\\tum diei longissimi.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize \AR{ارتفاع القطب}\\Altitudo poli.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{نصف زيادة النهار}\\\AR{الاطول}\\Dimidium incremen-\\tum diei longissimi.\par\vspace{0.7mm}} \\ \hline\hline
\makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{13\rlap{′}} & \makebox[\Dw][r]{20\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{9\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{23\rlap{′}} & \makebox[\Dw][r]{40\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{21\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{53\rlap{′}} \\
\makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
\makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
\makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
\makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{2} \\
\makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
\makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
\makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{24} \\
\makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
\makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
\makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
\makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
\makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{55} \\
\makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
\makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{32} \\
\makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{6} \\
\makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{22} \\[1.2mm]
\makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
\makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
\makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{57} \\
\makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
\makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{24} \\
\makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
\makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{53} \\
\makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{34} \\[1.2mm]
\makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{26} \\
\makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
\makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
\makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{14} \\
\makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{15} \\[1.2mm]
\makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{19} \\
\makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
\makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
\makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
\makebox[\Dw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{60}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{7} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{60}{186mm}{S}{000}
\begin{center}{\small f. 179,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||}\hline
\multicolumn{6}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{جدول لمعرفة الظل من قبل الارتفاع بالمقدار الذي تكون به اجزاء المقياس يب جزءً ومعرفة الارتفاع}\\\AR{من قبل هذا الظل المبسوط وبهذه الجداول وعرف احدهما من قبل الآخر}}\\\textbf{Tabula qua cognoscitur umbra per altitudinem poli iuxta rationem qua gno-}\\\textbf{mon in 12 partes dividitur, et altitudo poli per hanc umbram extensam.}\\\textbf{His tabulis altera ex altera deprehenditur.}\vspace{1mm}}} \\ \hline
\parbox[c]{22mm}{\centering\scriptsize \AR{قوس الارتفاع}\\Arcus\\altitudinis.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{اصابع الظل}\\Digiti umbrae.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize \AR{قوس الارتفاع}\\Arcus\\altitudinis.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{اصابع الظل}\\Digiti umbrae.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize \AR{قوس الارتفاع}\\Arcus\\altitudinis.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{اصابع الظل}\\Digiti umbrae.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{687\rlap{\textsuperscript{\,dig.}}}\hspace{7mm}\makebox[\Mw][r]{29\rlap{′}} & 31 & \makebox[\Dw][r]{19\rlap{\textsuperscript{\,dig.}}}\hspace{7mm}\makebox[\Mw][r]{58\rlap{′}} & 61 & \makebox[\Dw][r]{6\rlap{\textsuperscript{\,dig.}}}\hspace{7mm}\makebox[\Mw][r]{39\rlap{′}} \\
2 & \makebox[\Dw][r]{343}\hspace{7mm}\makebox[\Mw][r]{38} & 32 & \makebox[\Dw][r]{19}\hspace{7mm}\makebox[\Mw][r]{12} & 62 & \makebox[\Dw][r]{6}\hspace{7mm}\makebox[\Mw][r]{23} \\
3 & \makebox[\Dw][r]{228}\hspace{7mm}\makebox[\Mw][r]{58} & 33 & \makebox[\Dw][r]{18}\hspace{7mm}\makebox[\Mw][r]{29} & 63 & \makebox[\Dw][r]{6}\hspace{7mm}\makebox[\Mw][r]{7} \\
4 & \makebox[\Dw][r]{171}\hspace{7mm}\makebox[\Mw][r]{36} & 34 & \makebox[\Dw][r]{17}\hspace{7mm}\makebox[\Mw][r]{47} & 64 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{51} \\
5 & \makebox[\Dw][r]{137}\hspace{7mm}\makebox[\Mw][r]{10} & 35 & \makebox[\Dw][r]{17}\hspace{7mm}\makebox[\Mw][r]{8} & 65 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{36} \\[1.2mm]
6 & \makebox[\Dw][r]{114}\hspace{7mm}\makebox[\Mw][r]{10} & 36 & \makebox[\Dw][r]{16}\hspace{7mm}\makebox[\Mw][r]{31} & 66 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{21} \\
7 & \makebox[\Dw][r]{97}\hspace{7mm}\makebox[\Mw][r]{44} & 37 & \makebox[\Dw][r]{15}\hspace{7mm}\makebox[\Mw][r]{55} & 67 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{6} \\
8 & \makebox[\Dw][r]{85}\hspace{7mm}\makebox[\Mw][r]{23} & 38 & \makebox[\Dw][r]{15}\hspace{7mm}\makebox[\Mw][r]{21} & 68 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{51} \\
9 & \makebox[\Dw][r]{75}\hspace{7mm}\makebox[\Mw][r]{46} & 39 & \makebox[\Dw][r]{14}\hspace{7mm}\makebox[\Mw][r]{49} & 69 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{36} \\
10 & \makebox[\Dw][r]{68}\hspace{7mm}\makebox[\Mw][r]{3} & 40 & \makebox[\Dw][r]{14}\hspace{7mm}\makebox[\Mw][r]{18} & 70 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{22} \\[1.2mm]
11 & \makebox[\Dw][r]{61}\hspace{7mm}\makebox[\Mw][r]{44} & 41 & \makebox[\Dw][r]{13}\hspace{7mm}\makebox[\Mw][r]{48} & 71 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{8} \\
12 & \makebox[\Dw][r]{56}\hspace{7mm}\makebox[\Mw][r]{27} & 42 & \makebox[\Dw][r]{13}\hspace{7mm}\makebox[\Mw][r]{20} & 72 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{54} \\
13 & \makebox[\Dw][r]{51}\hspace{7mm}\makebox[\Mw][r]{59} & 43 & \makebox[\Dw][r]{12}\hspace{7mm}\makebox[\Mw][r]{52} & 73 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{40} \\
14 & \makebox[\Dw][r]{48}\hspace{7mm}\makebox[\Mw][r]{8} & 44 & \makebox[\Dw][r]{12}\hspace{7mm}\makebox[\Mw][r]{26} & 74 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{26} \\
15 & \makebox[\Dw][r]{44}\hspace{7mm}\makebox[\Mw][r]{47} & 45 & \makebox[\Dw][r]{12}\hspace{7mm}\makebox[\Mw][r]{0} & 75 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{13} \\[1.2mm]
16 & \makebox[\Dw][r]{41}\hspace{7mm}\makebox[\Mw][r]{51} & 46 & \makebox[\Dw][r]{11}\hspace{7mm}\makebox[\Mw][r]{35} & 76 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{59} \\
17 & \makebox[\Dw][r]{39}\hspace{7mm}\makebox[\Mw][r]{15} & 47 & \makebox[\Dw][r]{11}\hspace{7mm}\makebox[\Mw][r]{11} & 77 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{46} \\
18 & \makebox[\Dw][r]{36}\hspace{7mm}\makebox[\Mw][r]{56} & 48 & \makebox[\Dw][r]{10}\hspace{7mm}\makebox[\Mw][r]{48} & 78 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{32} \\
19 & \makebox[\Dw][r]{34}\hspace{7mm}\makebox[\Mw][r]{51} & 49 & \makebox[\Dw][r]{10}\hspace{7mm}\makebox[\Mw][r]{26} & 79 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{19} \\
20 & \makebox[\Dw][r]{32}\hspace{7mm}\makebox[\Mw][r]{58} & 50 & \makebox[\Dw][r]{10}\hspace{7mm}\makebox[\Mw][r]{4} & 80 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{6} \\[1.2mm]
21 & \makebox[\Dw][r]{31}\hspace{7mm}\makebox[\Mw][r]{16} & 51 & \makebox[\Dw][r]{9}\hspace{7mm}\makebox[\Mw][r]{43} & 81 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{54} \\
22 & \makebox[\Dw][r]{29}\hspace{7mm}\makebox[\Mw][r]{42} & 52 & \makebox[\Dw][r]{9}\hspace{7mm}\makebox[\Mw][r]{22} & 82 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{41} \\
23 & \makebox[\Dw][r]{28}\hspace{7mm}\makebox[\Mw][r]{16} & 53 & \makebox[\Dw][r]{9}\hspace{7mm}\makebox[\Mw][r]{3} & 83 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{28} \\
24 & \makebox[\Dw][r]{26}\hspace{7mm}\makebox[\Mw][r]{57} & 54 & \makebox[\Dw][r]{8}\hspace{7mm}\makebox[\Mw][r]{43} & 84 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{15} \\
25 & \makebox[\Dw][r]{25}\hspace{7mm}\makebox[\Mw][r]{44} & 55 & \makebox[\Dw][r]{8}\hspace{7mm}\makebox[\Mw][r]{24} & 85 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{2} \\[1.2mm]
26 & \makebox[\Dw][r]{24}\hspace{7mm}\makebox[\Mw][r]{36} & 56 & \makebox[\Dw][r]{8}\hspace{7mm}\makebox[\Mw][r]{6} & 86 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{50} \\
27 & \makebox[\Dw][r]{23}\hspace{7mm}\makebox[\Mw][r]{33} & 57 & \makebox[\Dw][r]{7}\hspace{7mm}\makebox[\Mw][r]{48} & 87 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{37} \\
28 & \makebox[\Dw][r]{22}\hspace{7mm}\makebox[\Mw][r]{34} & 58 & \makebox[\Dw][r]{7}\hspace{7mm}\makebox[\Mw][r]{30} & 88 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{25} \\
29 & \makebox[\Dw][r]{21}\hspace{7mm}\makebox[\Mw][r]{40} & 59 & \makebox[\Dw][r]{7}\hspace{7mm}\makebox[\Mw][r]{13} & 89 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{12} \\
30 & \makebox[\Dw][r]{20}\hspace{7mm}\makebox[\Mw][r]{47} & 60 & \makebox[\Dw][r]{6}\hspace{7mm}\makebox[\Mw][r]{56} & 90 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{61}{186mm}{S}{000}
\begin{center}{\small f. 179,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{ابتداء جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{Initium tabularum ascensionum signorum in sphaera recta et aequationis}\\\textbf{nychthemerōn.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{العدد المشترك}\\Numeri [omnibus]\\communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الجدي}\\\AR{درج المطالع}\\Capricornus.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize \AR{تعديل الايام بلياليها}\\Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الدلو}\\\AR{درج المطالع}\\Aquarius.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الحوت}\\\AR{درج المطالع}\\Pisces.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{1\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{41\rlap{′}} & \makebox[\Dw][r]{33\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{63\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{12\rlap{′}} \\
2 & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{34}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{15} \\
3 & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{17} \\
4 & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{36}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{65}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{20} \\
5 & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{66}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{22} \\[1.2mm]
6 & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{67}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{25} \\
7 & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{39}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{68}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{28} \\
8 & \makebox[\Dw][r]{8}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{32} \\
9 & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{41}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{70}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{35} \\
10 & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{38} \\[1.2mm]
11 & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{72}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{42} \\
12 & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{44}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{45} \\
13 & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{74}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{49} \\
14 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{46}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{54} \\
15 & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{47}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{76}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{58} \\[1.2mm]
16 & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{48}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{77}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{3} \\
17 & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{7} \\
18 & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{12} \\
19 & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{79}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{16} \\
20 & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{21} \\[1.2mm]
21 & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{53}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{81}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{25} \\
22 & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{54}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{30} \\
23 & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{83}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{34} \\
24 & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{56}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{84}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{39} \\
25 & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{85}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{44} \\[1.2mm]
26 & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{58}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{86}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{49} \\
27 & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{87}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{54} \\
28 & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{88}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{0} \\
29 & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{5} \\
30 & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{62}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{90}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{10} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{62}{186mm}{S}{000}
\begin{center}{\small f. 180,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{Ex tabulis ascensionum signorum in sphaera recta et aequationis}\\\textbf{nychthemerōn.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Numeri [omnibus]\\communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الحمل}\\\AR{درج المطالع}\\Aries.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الثور}\\\AR{درج المطالع}\\Taurus.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الجوزاء}\\\AR{درج المطالع}\\Gemini.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{90\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{55\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{118\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{41\rlap{′}} & \makebox[\Dw][r]{148\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{33\rlap{′}} \\
2 & \makebox[\Dw][r]{91}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{119}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{149}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\
3 & \makebox[\Dw][r]{92}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{150}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\
4 & \makebox[\Dw][r]{93}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{121}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{151}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\
5 & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{122}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{153}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\[1.2mm]
6 & \makebox[\Dw][r]{95}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{123}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} \\
7 & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{124}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{29} \\
8 & \makebox[\Dw][r]{97}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{26} \\
9 & \makebox[\Dw][r]{98}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{126}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{157}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{23} \\
10 & \makebox[\Dw][r]{99}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{20} \\[1.2mm]
11 & \makebox[\Dw][r]{100}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{128}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{159}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{17} \\
12 & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{129}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{160}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{15} \\
13 & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{161}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{12} \\
14 & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{131}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{162}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{10} \\
15 & \makebox[\Dw][r]{103}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{163}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{8} \\[1.2mm]
16 & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{133}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{164}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{5} \\
17 & \makebox[\Dw][r]{105}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{134}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{165}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{0} \\
18 & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{135}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{58} \\
19 & \makebox[\Dw][r]{107}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{56} \\
20 & \makebox[\Dw][r]{108}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{137}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{53} \\[1.2mm]
21 & \makebox[\Dw][r]{109}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{138}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{170}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{49} \\
22 & \makebox[\Dw][r]{110}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{139}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{171}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{46} \\
23 & \makebox[\Dw][r]{111}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{140}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{172}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{43} \\
24 & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{141}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{173}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{40} \\
25 & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{142}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{174}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{36} \\[1.2mm]
26 & \makebox[\Dw][r]{114}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{175}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{33} \\
27 & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{144}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{176}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{30} \\
28 & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{145}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{177}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{27} \\
29 & \makebox[\Dw][r]{116}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{178}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{24} \\
30 & \makebox[\Dw][r]{117}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{20} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{63}{186mm}{S}{000}
\begin{center}{\small f. 180,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{Ex tabulis ascensionum signorum in sphaera recta, et aequationis}\\\textbf{nychthemerōn.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Numeri [omnibus]\\communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{السرطان}\\\AR{درج المطالع}\\Cancer.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الاسد}\\\AR{درج المطالع}\\Leo.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{السنبلة}\\\AR{درج المطالع}\\Virgo.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{181\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{17\rlap{′}} & \makebox[\Dw][r]{213\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{243\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{48\rlap{′}} \\
2 & \makebox[\Dw][r]{182}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{214}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{51} \\
3 & \makebox[\Dw][r]{183}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{54} \\
4 & \makebox[\Dw][r]{184}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{245}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{57} \\
5 & \makebox[\Dw][r]{185}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{217}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{1} \\[1.2mm]
6 & \makebox[\Dw][r]{186}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{218}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{6} \\
7 & \makebox[\Dw][r]{187}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{219}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{248}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{11} \\
8 & \makebox[\Dw][r]{188}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{220}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{249}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{16} \\
9 & \makebox[\Dw][r]{189}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{221}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{250}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{21} \\
10 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{222}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{251}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{26} \\[1.2mm]
11 & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{252}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{31} \\
12 & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{224}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{36} \\
13 & \makebox[\Dw][r]{194}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{225}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{254}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{41} \\
14 & \makebox[\Dw][r]{195}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{226}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{46} \\
15 & \makebox[\Dw][r]{196}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{256}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{51} \\[1.2mm]
16 & \makebox[\Dw][r]{197}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{228}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{56} \\
17 & \makebox[\Dw][r]{198}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{1} \\
18 & \makebox[\Dw][r]{199}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{230}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{6} \\
19 & \makebox[\Dw][r]{200}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{231}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{259}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{11} \\
20 & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{232}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{260}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{16} \\[1.2mm]
21 & \makebox[\Dw][r]{202}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{261}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{21} \\
22 & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{262}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{26} \\
23 & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{235}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{263}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{31} \\
24 & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{236}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{264}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{36} \\
25 & \makebox[\Dw][r]{206}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{237}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{41} \\[1.2mm]
26 & \makebox[\Dw][r]{208}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{238}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{266}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{45} \\
27 & \makebox[\Dw][r]{209}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{50} \\
28 & \makebox[\Dw][r]{210}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{240}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{268}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{55} \\
29 & \makebox[\Dw][r]{211}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{269}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{59} \\
30 & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{242}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{4} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{64}{186mm}{S}{000}
\begin{center}{\small f. 181,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{Finis tabularum ascensionum signorum in sphaera recta, et aequationis}\\\textbf{nychthemerōn.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Numeri [omnibus]\\communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الميزان}\\\AR{درج المطالع}\\Libra.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{العقرب}\\\AR{درج المطالع}\\Scorpio.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{القوس}\\\AR{درج المطالع}\\Sagittarius.\\Gradus ascen-\\sionum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Aequatio\\nychthemerōn.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{270\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{55\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{9\rlap{′}} & \makebox[\Dw][r]{298\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{49\rlap{′}} & \makebox[\Dw][r]{328\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{59\rlap{′}} \\
2 & \makebox[\Dw][r]{271}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{55} \\
3 & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{50} \\
4 & \makebox[\Dw][r]{273}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{301}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{43} \\
5 & \makebox[\Dw][r]{274}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{38} \\[1.2mm]
6 & \makebox[\Dw][r]{275}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{303}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{32} \\
7 & \makebox[\Dw][r]{276}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{304}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{27} \\
8 & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{22} \\
9 & \makebox[\Dw][r]{278}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{306}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{17} \\
10 & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{12} \\[1.2mm]
11 & \makebox[\Dw][r]{280}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{6} \\
12 & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{59} \\
13 & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{341}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{53} \\
14 & \makebox[\Dw][r]{282}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{311}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{46} \\
15 & \makebox[\Dw][r]{283}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{312}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{39} \\[1.2mm]
16 & \makebox[\Dw][r]{284}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{313}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} \\
17 & \makebox[\Dw][r]{285}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{25} \\
18 & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{315}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{18} \\
19 & \makebox[\Dw][r]{287}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{348}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{11} \\
20 & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{4} \\[1.2mm]
21 & \makebox[\Dw][r]{289}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{318}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{57} \\
22 & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{351}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{49} \\
23 & \makebox[\Dw][r]{291}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{320}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{42} \\
24 & \makebox[\Dw][r]{292}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{321}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{34} \\
25 & \makebox[\Dw][r]{293}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{27} \\[1.2mm]
26 & \makebox[\Dw][r]{294}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{323}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{19} \\
27 & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{356}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{12} \\
28 & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{325}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{357}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{4} \\
29 & \makebox[\Dw][r]{296}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{358}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{56} \\
30 & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{49} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{65}{186mm}{S}{000}
\begin{center}{\small f. 181,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||c|c|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}||}\hline
\multicolumn{8}{||c||}{\parbox{175mm}{\centering\vspace{1mm}{\large \AR{جدول مطالع البروج في الاقاليم بتفاضل ربع ساعة وعشرة اجزاء في العدد}}\\\textbf{Tabulae ascensionum signorum, per decades graduum, in climatibus intervallo}\\\textbf{quadrantis horae descriptis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{اسماء البروج}\\Nomina signorum.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{عدد الاجزاء}\\Decades graduum.\end{tabular}} & \parbox[c]{23mm}{\centering\scriptsize I clima,\\lat. 16° 39′.\\Horae 13\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\\AR{المطالع}\\Gradus\\ascensionum.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize Lat. 20° 28′.\\Horae 13\textsuperscript{h} 15\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascensionum.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize II clima,\\lat. 24° 5′.\\Horae 13\textsuperscript{h} 30\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascensionum.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize Lat. 27° 28′.\\Horae 13\textsuperscript{h} 45\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascensionum.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize III clima,\\lat. 30° 40′.\\Horae 14\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascensionum.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize Lat. 33° 37′.\\Horae 14\textsuperscript{h} 15\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascensionum.\par\vspace{0.7mm}} \\ \hline\hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aries.}} & 10 & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{59\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{42\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{24\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{6\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{49\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{32\rlap{′}} \\
 & 20 & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{11} \\
 & 30 & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{5} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Taurus.}} & 40 & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{22} \\
 & 50 & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{39}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{36}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{10} \\
 & 60 & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{48}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{46}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{35} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Gemini.}} & 70 & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{56}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{54}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{42} \\
 & 80 & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{68}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{66}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{62}\hspace{2mm}\makebox[\Mw][r]{34} \\
 & 90 & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{76}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{7} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Cancer.}} & 100 & \makebox[\Dw][r]{93}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{91}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{88}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{86}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{84}\hspace{2mm}\makebox[\Mw][r]{19} \\
 & 110 & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{99}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{97}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{0} \\
 & 120 & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{114}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{111}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{109}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{108}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Leo.}} & 130 & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{124}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{122}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{121}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 140 & \makebox[\Dw][r]{137}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{135}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{134}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{133}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{15} \\
 & 150 & \makebox[\Dw][r]{148}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{145}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{144}\hspace{2mm}\makebox[\Mw][r]{19} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Virgo.}} & 160 & \makebox[\Dw][r]{159}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{157}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{17} \\
 & 170 & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{10} \\
 & 180 & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Libra.}} & 190 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{50} \\
 & 200 & \makebox[\Dw][r]{200}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{202}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{43} \\
 & 210 & \makebox[\Dw][r]{211}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{213}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{213}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{214}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{41} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Scorpio.}} & 220 & \makebox[\Dw][r]{222}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{224}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{225}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{226}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{45} \\
 & 230 & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{235}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{237}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{238}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 240 & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{245}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{248}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{250}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{252}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Sagittarius.}} & 250 & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{260}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{264}\hspace{2mm}\makebox[\Mw][r]{0} \\
 & 260 & \makebox[\Dw][r]{266}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{268}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{273}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{275}\hspace{2mm}\makebox[\Mw][r]{41} \\
 & 270 & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{283}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{285}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{52} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Capricornus.}} & 280 & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{291}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{293}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{27} \\
 & 290 & \makebox[\Dw][r]{298}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{303}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{18} \\
 & 300 & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{311}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{313}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{25} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aquarius.}} & 310 & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{320}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{323}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{50} \\
 & 320 & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{38} \\
 & 330 & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{55} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Pisces.}} & 340 & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{49} \\
 & 350 & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{28} \\
 & 360 & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{66}{186mm}{S}{000}
\begin{center}{\small f. 182,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||c|c|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}||}\hline
\multicolumn{9}{||c||}{\parbox{175mm}{\centering\vspace{1mm}{\large \AR{جدول مطالع البروج في الاقاليم بتفاضل ربع ساعة وعشرة اجزاء في العدد}}\\\textbf{Tabulae ascensionum signorum, per decades graduum, in climatibus intervallo}\\\textbf{quadrantis horae descriptis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomina signorum.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Decades graduum.\end{tabular}} & \parbox[c]{20mm}{\centering\scriptsize IV clima,\\lat. 36° 22′.\\Hor. 14\textsuperscript{h} 30\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascension.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize Lat. 38° 54′.\\Hor. 14\textsuperscript{h} 45\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascension\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize V clima,\\lat. 41° 15′.\\Horae 15\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascension.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize Lat. 43° 25′.\\Hor. 15\textsuperscript{h} 15\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascension.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize VI clima,\\lat. 45° 22′.\\Hor. 15\textsuperscript{h} 30\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascension.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize Lat. 47° 12′.\\Hor. 15\textsuperscript{h} 45\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascension.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize VII clima,\\lat. 48° 53′.\\Horae 16\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Gradus\\ascension.\par\vspace{0.7mm}} \\ \hline\hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aries.}} & 10 & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{14\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{57\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{40\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{24\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{8\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{52\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{36\rlap{′}} \\
 & 20 & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{21} \\
 & 30 & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{22} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Taurus.}} & 40 & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{49} \\
 & 50 & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 60 & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{34}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{46} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Gemini.}} & 70 & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{47}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{44}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{39} \\
 & 80 & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{58}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{53}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{42} \\
 & 90 & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{67}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{65}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{63}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Cancer.}} & 100 & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{76}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{29} \\
 & 110 & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{92}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{90}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{87}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{85}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{83}\hspace{2mm}\makebox[\Mw][r]{58} \\
 & 120 & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{103}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{100}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{98}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{97}\hspace{2mm}\makebox[\Mw][r]{11} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Leo.}} & 130 & \makebox[\Dw][r]{118}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{117}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{116}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{114}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{110}\hspace{2mm}\makebox[\Mw][r]{50} \\
 & 140 & \makebox[\Dw][r]{131}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{128}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{126}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{124}\hspace{2mm}\makebox[\Mw][r]{42} \\
 & 150 & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{142}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{141}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{140}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{140}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{139}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{138}\hspace{2mm}\makebox[\Mw][r]{36} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Virgo.}} & 160 & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{153}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{152}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{152}\hspace{2mm}\makebox[\Mw][r]{26} \\
 & 170 & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{15} \\
 & 180 & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Libra.}} & 190 & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{45} \\
 & 200 & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{206}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{207}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{207}\hspace{2mm}\makebox[\Mw][r]{36} \\
 & 210 & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{217}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{218}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{219}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{219}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{220}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{221}\hspace{2mm}\makebox[\Mw][r]{24} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Scorpio.}} & 220 & \makebox[\Dw][r]{228}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{231}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{232}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{235}\hspace{2mm}\makebox[\Mw][r]{18} \\
 & 230 & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{242}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{243}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{245}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{249}\hspace{2mm}\makebox[\Mw][r]{10} \\
 & 240 & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{256}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{259}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{261}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{262}\hspace{2mm}\makebox[\Mw][r]{49} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Sagittarius.}} & 250 & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{269}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{274}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{276}\hspace{2mm}\makebox[\Mw][r]{2} \\
 & 260 & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{283}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{284}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{31} \\
 & 270 & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{292}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{294}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{296}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{298}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Capricornus.}} & 280 & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{301}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{304}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{306}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{18} \\
 & 290 & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{312}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{315}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{21} \\
 & 300 & \makebox[\Dw][r]{318}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{321}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{325}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{14} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aquarius.}} & 310 & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 320 & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{11} \\
 & 330 & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{341}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{38} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Pisces.}} & 340 & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{348}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{39} \\
 & 350 & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{24} \\
 & 360 & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{67}{186mm}{S}{000}
\begin{center}{\small f. 182,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||c|c|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}||}\hline
\multicolumn{8}{||c||}{\parbox{175mm}{\centering\vspace{1mm}{\large \AR{جدول مطالع البروج وازمان الساعات بمكة وبغداد وحران}}\\\textbf{Ascensiones signorum et tempora horaria in urbibus Mekkah, Baghdād}\\\textbf{et Ḥarrān.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Nomina signorum.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Decades graduum.\end{tabular}} & \parbox[c]{23mm}{\centering\scriptsize \AR{درج المطالع مكة}\\Ascensiones\\Mekkah,\\lat. 21° 40′.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize \AR{ازمان الساعات}\\Tempora\\horaria\\13\textsuperscript{h} 20\textsuperscript{m}.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize \AR{درج المطالع بغداد}\\Ascensiones\\Baghdād,\\lat. 33° 9′.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize \AR{ازمان الساعات}\\Tempora\\horaria\\14\textsuperscript{h} 12\textsuperscript{m} 32\textsuperscript{s}.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize \AR{درج المطالع حران}\\Ascensiones\\Ḥarrān,\\lat. 36° 40′.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize \AR{ازمان الساعات}\\Tempora\\horaria\\14\textsuperscript{h} 32\textsuperscript{m}.\par\vspace{0.7mm}} \\ \hline\hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aries.}} & 10 & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{36\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{16\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{34\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{12\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{30\rlap{′}} \\
 & 20 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{59} \\
 & 30 & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{26} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Taurus.}} & 40 & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{55} \\
 & 50 & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{19} \\
 & 60 & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{41}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Gemini.}} & 70 & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} \\
 & 80 & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{62}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 90 & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{70}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{10} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Cancer.}} & 100 & \makebox[\Dw][r]{91}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{84}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 110 & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} \\
 & 120 & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{108}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Leo.}} & 130 & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{118}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{19} \\
 & 140 & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{55} \\
 & 150 & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{144}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{26} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Virgo.}} & 160 & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{59} \\
 & 170 & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{30} \\
 & 180 & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Libra.}} & 190 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{30} \\
 & 200 & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{1} \\
 & 210 & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{34} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Scorpio.}} & 220 & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{5} \\
 & 230 & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{41} \\
 & 240 & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{251}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Sagittarius.}} & 250 & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{263}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} \\
 & 260 & \makebox[\Dw][r]{268}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{275}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 270 & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{289}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{50} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Capricornus.}} & 280 & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 290 & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} \\
 & 300 & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{318}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aquarius.}} & 310 & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{41} \\
 & 320 & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{5} \\
 & 330 & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{34} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Pisces.}} & 340 & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{1} \\
 & 350 & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{30} \\
 & 360 & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{68}{186mm}{S}{000}
\begin{center}{\small f. 183,v.-184,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{اول جداول مطالع البروج بمدينة الرقة والعرض لو والساعات يد كح}}\\\textbf{Initium tabularum ascensionum signorum in urbe ar-Raqqah, cuius latitudo}\\\textbf{36° 0′ et horae 14\textsuperscript{h} 28\textsuperscript{m}.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{العدد المشترك}\\Numeri communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الحمل — المطالع}\\Ascensiones\\Arietis.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize \AR{ازمان الساعات}\\Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الثور — المطالع}\\Ascensiones\\Tauri.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الجوزاء — المطالع}\\Ascensiones\\Geminorum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{20\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{16\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{28\rlap{′}} & \makebox[\Dw][r]{43\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{17\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{38\rlap{′}} \\
2 & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} \\
3 & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{44}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{41} \\
4 & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} \\
5 & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{46}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{44} \\[1.2mm]
6 & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{47}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{46} \\
7 & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{48}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{47} \\
8 & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{49} \\
9 & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{50} \\
10 & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{52} \\[1.2mm]
11 & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{53} \\
12 & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{53}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{54} \\
13 & \makebox[\Dw][r]{8}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{54}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{55} \\
14 & \makebox[\Dw][r]{8}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} \\
15 & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{57} \\[1.2mm]
16 & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{56}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{58} \\
17 & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{59} \\
18 & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{58}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{0} \\
19 & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{1} \\
20 & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} \\[1.2mm]
21 & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{34}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} \\
22 & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{63}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} \\
23 & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{36}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} \\
24 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{65}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} \\
25 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{66}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} \\[1.2mm]
26 & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{67}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} \\
27 & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{39}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{68}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
28 & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
29 & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{41}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{70}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
30 & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{69}{186mm}{S}{000}
\begin{center}{\small f. 184,r.-v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج بمدينة الرقة}}\\\textbf{Ex tabulis ascensionum signorum in urbe ar-Raqqah.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Numeri communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{السرطان — المطالع}\\Ascensiones\\Cancri.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الاسد — المطالع}\\Ascensiones\\Leonis.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{السنبلة — المطالع}\\Ascensiones\\Virginis.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{72\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{36\rlap{′}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{107\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{51\rlap{′}} & \makebox[\Dw][r]{17\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{34\rlap{′}} & \makebox[\Dw][r]{144\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{48\rlap{′}} & \makebox[\Dw][r]{16\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{23\rlap{′}} \\
2 & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{109}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{20} \\
3 & \makebox[\Dw][r]{74}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{110}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} \\
4 & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{111}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{148}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{15} \\
5 & \makebox[\Dw][r]{77}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{149}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{12} \\[1.2mm]
6 & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{150}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{9} \\
7 & \makebox[\Dw][r]{79}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{152}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{6} \\
8 & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{116}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{153}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{3} \\
9 & \makebox[\Dw][r]{81}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{117}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} \\
10 & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{118}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{58} \\[1.2mm]
11 & \makebox[\Dw][r]{83}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{157}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{55} \\
12 & \makebox[\Dw][r]{85}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{121}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} \\
13 & \makebox[\Dw][r]{86}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{122}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{159}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{49} \\
14 & \makebox[\Dw][r]{87}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{123}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{160}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{46} \\
15 & \makebox[\Dw][r]{88}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{161}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{43} \\[1.2mm]
16 & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{126}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{163}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{40} \\
17 & \makebox[\Dw][r]{90}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{164}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{37} \\
18 & \makebox[\Dw][r]{92}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{128}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{165}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{34} \\
19 & \makebox[\Dw][r]{93}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{32} \\
20 & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{131}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{29} \\[1.2mm]
21 & \makebox[\Dw][r]{95}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{26} \\
22 & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{133}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{170}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{23} \\
23 & \makebox[\Dw][r]{98}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{135}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{171}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{20} \\
24 & \makebox[\Dw][r]{99}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{172}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{17} \\
25 & \makebox[\Dw][r]{100}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{137}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{173}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{15} \\[1.2mm]
26 & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{138}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{175}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{12} \\
27 & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{139}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{176}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{9} \\
28 & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{141}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{177}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{6} \\
29 & \makebox[\Dw][r]{105}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{142}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{178}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{3} \\
30 & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{70}{186mm}{S}{000}
\begin{center}{\small f. 185,r.-v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج بمدينة الرقة}}\\\textbf{Ex tabulis ascensionum signorum in urbe ar-Raqqah.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Numeri communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الميزان — المطالع}\\Ascensiones\\Librae.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{العقرب — المطالع}\\Ascensiones\\Scorpii.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{القوس — المطالع}\\Ascensiones\\Sagittarii.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{181\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{13\rlap{′}} & \makebox[\Dw][r]{14\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{57\rlap{′}} & \makebox[\Dw][r]{217\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{38\rlap{′}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{32\rlap{′}} & \makebox[\Dw][r]{254\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{12\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{22\rlap{′}} \\
2 & \makebox[\Dw][r]{182}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{218}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} \\
3 & \makebox[\Dw][r]{183}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{220}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{19} \\
4 & \makebox[\Dw][r]{184}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{221}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} \\
5 & \makebox[\Dw][r]{186}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{222}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{259}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{16} \\[1.2mm]
6 & \makebox[\Dw][r]{187}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{260}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{14} \\
7 & \makebox[\Dw][r]{188}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{224}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{261}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{13} \\
8 & \makebox[\Dw][r]{189}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{226}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{263}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{11} \\
9 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{264}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{10} \\
10 & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{228}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{8} \\[1.2mm]
11 & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{266}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{7} \\
12 & \makebox[\Dw][r]{194}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{231}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{6} \\
13 & \makebox[\Dw][r]{195}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{232}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{269}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{5} \\
14 & \makebox[\Dw][r]{196}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{4} \\
15 & \makebox[\Dw][r]{198}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{271}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} \\[1.2mm]
16 & \makebox[\Dw][r]{199}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{236}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{2} \\
17 & \makebox[\Dw][r]{200}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{237}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{273}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{1} \\
18 & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{238}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{274}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{0} \\
19 & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{276}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{59} \\
20 & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} \\[1.2mm]
21 & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{242}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{278}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} \\
22 & \makebox[\Dw][r]{206}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{243}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} \\
23 & \makebox[\Dw][r]{207}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{280}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} \\
24 & \makebox[\Dw][r]{209}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} \\
25 & \makebox[\Dw][r]{210}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{282}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} \\[1.2mm]
26 & \makebox[\Dw][r]{211}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{248}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{284}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} \\
27 & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{249}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{285}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
28 & \makebox[\Dw][r]{213}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{250}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
29 & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{252}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{287}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
30 & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{71}{186mm}{S}{000}
\begin{center}{\small f. 185,v.-186,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{تمام جداول مطالع البروج بمدينة الرقة ولعرض لو وساعات يد كح}}\\\textbf{Finis tabularum ascensionum signorum in urbe ar-Raqqah, cuius latitudo}\\\textbf{36° 0′ et horae 14\textsuperscript{h} 28\textsuperscript{m}.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Numeri communes.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الجدي — المطالع}\\Ascensiones\\Capricorni.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الدلو — المطالع}\\Ascensiones\\Aquarii.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize \AR{الحوت — المطالع}\\Ascensiones\\Piscium.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize Tempora\\horaria.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{289\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{35\rlap{′}} & \makebox[\Dw][r]{11\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{55\rlap{′}} & \makebox[\Dw][r]{318\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{38\rlap{′}} & \makebox[\Dw][r]{12\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{341\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{20\rlap{′}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} \\
2 & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{40} \\
3 & \makebox[\Dw][r]{291}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{320}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{43} \\
4 & \makebox[\Dw][r]{292}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{321}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{45} \\
5 & \makebox[\Dw][r]{293}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{48} \\[1.2mm]
6 & \makebox[\Dw][r]{294}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{51} \\
7 & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{323}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{54} \\
8 & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{57} \\
9 & \makebox[\Dw][r]{298}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{325}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} \\
10 & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{2} \\[1.2mm]
11 & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{5} \\
12 & \makebox[\Dw][r]{301}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{348}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} \\
13 & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{11} \\
14 & \makebox[\Dw][r]{303}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{14} \\
15 & \makebox[\Dw][r]{304}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{17} \\[1.2mm]
16 & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{351}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{20} \\
17 & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{351}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{23} \\
18 & \makebox[\Dw][r]{306}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{26} \\
19 & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{28} \\
20 & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{31} \\[1.2mm]
21 & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} \\
22 & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{37} \\
23 & \makebox[\Dw][r]{311}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{40} \\
24 & \makebox[\Dw][r]{312}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{356}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{43} \\
25 & \makebox[\Dw][r]{313}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{356}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{45} \\[1.2mm]
26 & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{357}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{48} \\
27 & \makebox[\Dw][r]{315}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{358}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{51} \\
28 & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{358}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{54} \\
29 & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{359}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{57} \\
30 & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-motions2}{Motus medii ad annos Arabicos}
\begin{NTab}{72}{182mm}{S}{000}
\begin{center}{\small f. 186,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}
\begin{tabular}{|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركة الشمس والقمر وحاصة القمر في السنين الرومية المجموعة}}\\\textbf{Tabula motus Solis, Lunae, anomaliae Lunae [et nodi borealis] in annis}\\\textbf{Romanorum collectis [ab aera].}\vspace{1mm}}} \\ \hline
\parbox[c]{17mm}{\centering\scriptsize \AR{سنو الروم}\\\AR{المجموعة}\\Anni\\Romanor.\\collecti.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسط الشمس}\\{}Solis\\longitudo media.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسط القمر}\\{}Lunae\\longitudo media.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\{}Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{العقد الشمالي}\\{}Longitudo\\nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
931 & \makebox[\Dw][r]{340\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{″}} & \makebox[\Dw][r]{228\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{58\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{5\rlap{″}} & \makebox[\Dw][r]{312\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{″}} & \makebox[\Dw][r]{187\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{53\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{″}} \\
951 & \makebox[\Dw][r]{340}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{73}{182mm}{S}{000}
\begin{center}{\small f. 187,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصة القمر والعقد الشمالي في السنين الرومية المبسوطة}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis in singulis}\\\textbf{Romanorum annis.}\vspace{1mm}}} \\ \hline
\parbox[c]{17mm}{\centering\scriptsize \AR{سنو الروم}\\\AR{المبسوطة}\\Singuli\\anni\\Romanor.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسط الشمس}\\{}Solis motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسط القمر}\\{}Lunae motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\{}Motus anomaliae\\Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{العقد الشمالي}\\{}Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{359\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{45\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{46\rlap{″}} & \makebox[\Dw][r]{129\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{″}} & \makebox[\Dw][r]{88\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{″}} & \makebox[\Dw][r]{19\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{19\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{38\rlap{″}} \\
2 & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{74}{182mm}{S}{000}
\begin{center}{\small f. 187,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{38mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصة القمر والعقد الشمالي في الشهور الرومية}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis}\\\textbf{in mensibus Romanis.}\vspace{1mm}}} \\ \hline
\parbox[c]{38mm}{\centering\scriptsize \AR{اسماء الشهور الرومية}\\Nomina mensium\\Romanorum.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Solis\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Lunae\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus\\anomaliae Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus\\nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
ādhār [Martius]. & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{33\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{19\rlap{″}} & \makebox[\Dw][r]{48\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{″}} & \makebox[\Dw][r]{45\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{52\rlap{″}} & \makebox[\Dw][r]{1\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{38\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{″}} \\[2.2mm]
nīsān [Aprilis]. & \makebox[\Dw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{75}{182mm}{S}{000}
\begin{center}{\small f. 188,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{حركات الشمس والقمر وحاصة القمر والعقد الشمالي في الايام}}\\\textbf{Motus Solis, Lunae, anomaliae Lunae et nodi borealis in diebus.}\vspace{1mm}}} \\ \hline
\parbox[c]{17mm}{\centering\scriptsize \AR{عدد الايام}\\Numerus\\dierum.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Solis motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Lunae motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus\\anomaliae Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{54\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{″}} \\
2 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{76}{182mm}{S}{000}
\begin{center}{\small f. 188,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركة الشمس والقمر وحاصة القمر والعقد الشمالي في الساعات}}\\\textbf{Tabula motus Solis, Lunae, anomaliae Lunae et nodi borealis in horis.}\vspace{1mm}}} \\ \hline
\parbox[c]{17mm}{\centering\scriptsize \AR{عدد الساعات}\\\AR{المستوية}\\Numerus\\horarum\\aequino-\\ctialium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Solis motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Lunae motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus\\anomaliae Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{32\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{32\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{″}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{77}{182mm}{S}{000}
\begin{center}{\small f. 189,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصة القمر والعقد الشمالي في السنين الرومية المفردة}}\\\textbf{Tabula motuum Solis, Lunae, anomaliae Lunae et nodi borealis}\\\textbf{in intervallis annorum Romanorum.}\vspace{1mm}}} \\ \hline
\parbox[c]{17mm}{\centering\scriptsize \AR{سنون رومية}\\\AR{مفردة}\\Intervalla\\annorum\\Romanor.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Solis motus medius.\\0° 11′ 10″ 14‴ 35\textsuperscript{\textsc{iv}}\\31\textsuperscript{\textsc{v}} 30\textsuperscript{\textsc{vi}}.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Lunae motus medius.\\133° 35′ 33″ 11‴ 4\textsuperscript{\textsc{iv}}\\59\textsuperscript{\textsc{v}} 45\textsuperscript{\textsc{vi}}.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus\\anomaliae Lunae.\\39° 41′ 59″ 15‴ 5\textsuperscript{\textsc{iv}}\\38\textsuperscript{\textsc{v}} 55\textsuperscript{\textsc{vi}}\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize Motus nodi borealis.\par\vspace{0.7mm}} \\ \hline\hline
20 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{″}} & \makebox[\Dw][r]{133\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{33\rlap{″}} & \makebox[\Dw][r]{39\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{41\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{59\rlap{″}} & \makebox[\Dw][r]{26\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{48\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{″}} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-equations}{Aequationes Solis et Lunae}
\begin{NTab}{78}{186mm}{S}{000}
\begin{center}{\small f. 189,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}%
} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize \AR{البعد الاقرب}\\In longinquita-\\te minima.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize \AR{عرض القمر}\\Latitudo Lunae.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize \AR{مستوي}\\Ordo\\rectus.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize \AR{منكوس}\\Ordo\\inversus.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize \AR{دقائق تزيد}\\Minuta\\addenda.\par\vspace{0.5mm}} & & \\ \hline\hline
1 & 359 & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{2\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{1\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{4\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{50\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{9\rlap{′}} & 0\rlap{′} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{5\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{13\rlap{″}} \\
2 & 358 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{18} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
3 & 357 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{27} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{40} \\
4 & 356 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{53} \\
5 & 355 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{7} \\[1.2mm]
6 & 354 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{53} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{19} \\
7 & 353 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
8 & 352 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{11} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{42} \\
9 & 351 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{20} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
10 & 350 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{1} \\[1.2mm]
11 & 349 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{38} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
12 & 348 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
13 & 347 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
14 & 346 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{4} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
15 & 345 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{13} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{33} \\[1.2mm]
16 & 344 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{22} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
17 & 343 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{31} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{33} \\
18 & 342 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
19 & 341 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{48} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
20 & 340 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{57} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
21 & 339 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{5} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
22 & 338 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{14} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
23 & 337 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{23} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{8} \\
24 & 336 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{31} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
25 & 335 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{40} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{37} \\[1.2mm]
26 & 334 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
27 & 333 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{57} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{2} \\
28 & 332 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{6} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
29 & 331 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{15} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
30 & 330 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{23} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{79}{186mm}{S}{000}
\begin{center}{\small f. 190,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{Ex tabulis aequationis Solis, aequationis Lunae (cui semper adiectae}\\\textbf{portiones ambarum longinquitatum) et latitudinis Lunae.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize Columnae\\numerorum.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio Solis.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio\\simplex Lunae.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize Aequatio\\anomaliae.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Portiones\\longinquit.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize In longinquita-\\te minima.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Latitudo Lunae.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize Ordo\\rectus.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize Ordo\\inversus.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize Minuta\\addenda.\par\vspace{0.5mm}} & & \\ \hline\hline
31 & 329 & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{35\rlap{″}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{24\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{3\rlap{″}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{32\rlap{′}} & 3\rlap{′} & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{12\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{34\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{24\rlap{″}} \\
32 & 328 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
33 & 327 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
34 & 326 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
35 & 325 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{7} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
36 & 324 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{15} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{11} \\
37 & 323 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{24} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
38 & 322 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{33} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
39 & 321 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{41} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
40 & 320 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{50} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
41 & 319 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{59} & 6 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
42 & 318 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{7} & 6 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
43 & 317 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{16} & 6 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
44 & 316 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{25} & 7 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{15} \\
45 & 315 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{33} & 7 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{0} \\[1.2mm]
46 & 314 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{42} & 7 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{41} \\
47 & 313 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{50} & 8 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
48 & 312 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{58} & 8 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
49 & 311 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{7} & 8 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
50 & 310 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{15} & 9 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
51 & 309 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{23} & 9 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
52 & 308 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{32} & 9 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
53 & 307 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{40} & 10 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{28} \\
54 & 306 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{48} & 10 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
55 & 305 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{56} & 10 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{38} \\[1.2mm]
56 & 304 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{4} & 11 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{37} \\
57 & 303 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{12} & 11 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
58 & 302 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{20} & 11 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
59 & 301 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{28} & 12 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{7} \\
60 & 300 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{36} & 12 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{80}{186mm}{S}{000}
\begin{center}{\small f. 190,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{Ex tabulis aequationis Solis, aequationis Lunae (cui semper adiectae}\\\textbf{portiones ambarum longinquitatum) et latitudinis Lunae.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize Columnae\\numerorum.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio Solis.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio\\simplex Lunae.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize Aequatio\\anomaliae.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Portiones\\longinquit.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize In longinquita-\\te minima.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Latitudo Lunae.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize Ordo\\rectus.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize Ordo\\inversus.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize Minuta\\addenda.\par\vspace{0.5mm}} & & \\ \hline\hline
61 & 299 & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{42\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{18\rlap{″}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{11\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{33\rlap{″}} & \makebox[\Dw][r]{8\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{44\rlap{′}} & 12\rlap{′} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{22\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{20\rlap{″}} \\
62 & 298 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{52} & 13 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
63 & 297 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{59} & 13 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{14} \\
64 & 296 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{7} & 14 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{34} \\
65 & 295 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{15} & 14 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
66 & 294 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{22} & 15 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{59} \\
67 & 293 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{30} & 15 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
68 & 292 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{37} & 16 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
69 & 291 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{44} & 16 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
70 & 290 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{52} & 17 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{52} \\[1.2mm]
71 & 289 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{59} & 17 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{38} \\
72 & 288 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{6} & 18 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
73 & 287 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{13} & 18 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
74 & 286 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{20} & 19 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
75 & 285 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} & 19 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{44} \\[1.2mm]
76 & 284 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{34} & 20 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{3} \\
77 & 283 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{41} & 20 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
78 & 282 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{48} & 21 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
79 & 281 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{55} & 21 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{28} \\
80 & 280 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{2} & 22 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{25} \\[1.2mm]
81 & 279 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{8} & 22 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
82 & 278 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{15} & 22 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
83 & 277 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{21} & 23 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{45} \\
84 & 276 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{27} & 23 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
85 & 275 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{33} & 23 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
86 & 274 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{39} & 24 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{15} \\
87 & 273 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{44} & 24 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
88 & 272 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{50} & 25 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
89 & 271 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{55} & 25 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
90 & 270 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{0} & 26 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{81}{186mm}{S}{000}
\begin{center}{\small f. 191,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{Ex tabulis aequationis Solis, aequationis Lunae (cui semper adiectae}\\\textbf{portiones ambarum longinquitatum), et latitudinis Lunae.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize Columnae\\numerorum.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio Solis.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio\\simplex Lunae.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize Aequatio\\anomaliae.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Portiones\\longinquit.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize In longinquita-\\te minima.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Latitudo Lunae.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize Ordo\\rectus.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize Ordo\\inversus.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize Minuta\\addenda.\par\vspace{0.5mm}} & & \\ \hline\hline
91 & 269 & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{8\rlap{″}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{26\rlap{″}} & \makebox[\Dw][r]{12\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{5\rlap{′}} & 26\rlap{′} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{56\rlap{″}} \\
92 & 268 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{10} & 27 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
93 & 267 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{15} & 27 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
94 & 266 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{20} & 28 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{15} \\
95 & 265 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{24} & 29 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
96 & 264 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{28} & 30 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
97 & 263 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{32} & 30 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{45} \\
98 & 262 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{36} & 31 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
99 & 261 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{39} & 31 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
100 & 260 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{42} & 32 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{25} \\[1.2mm]
101 & 259 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{45} & 32 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
102 & 258 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{48} & 33 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
103 & 257 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{51} & 33 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
104 & 256 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{54} & 34 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{3} \\
105 & 255 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{56} & 34 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{44} \\[1.2mm]
106 & 254 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{58} & 35 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
107 & 253 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{0} & 35 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
108 & 252 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{2} & 36 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
109 & 251 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{4} & 37 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{38} \\
110 & 250 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{5} & 37 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{52} \\[1.2mm]
111 & 249 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{6} & 38 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
112 & 248 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{7} & 38 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
113 & 247 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{8} & 39 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
114 & 246 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{9} & 39 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{59} \\
115 & 245 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{9} & 40 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
116 & 244 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{8} & 40 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{34} \\
117 & 243 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{7} & 41 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{14} \\
118 & 242 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{6} & 41 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
119 & 241 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{5} & 42 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
120 & 240 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{4} & 43 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{46} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{82}{186mm}{S}{000}
\begin{center}{\small f. 191,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{Ex tabulis aequationis Solis, aequationis Lunae (cui semper adiectae}\\\textbf{portiones ambarum longinquitatum) et latitudinis Lunae.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize Columnae\\numerorum.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio Solis.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio\\simplex Lunae.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize Aequatio\\anomaliae.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Portiones\\longinquit.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize In longinquita-\\te minima.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Latitudo Lunae.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize Ordo\\rectus.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize Ordo\\inversus.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize Minuta\\addenda.\par\vspace{0.5mm}} & & \\ \hline\hline
121 & 239 & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{53\rlap{″}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{29\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{26\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{3\rlap{′}} & 43\rlap{′} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{17\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{7\rlap{″}} \\
122 & 238 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{1} & 44 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
123 & 237 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{59} & 44 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
124 & 236 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{56} & 45 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{36} \\
125 & 235 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{53} & 45 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{38} \\[1.2mm]
126 & 234 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{50} & 46 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
127 & 233 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{46} & 46 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{28} \\
128 & 232 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{41} & 47 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
129 & 231 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{36} & 47 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
130 & 230 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} & 48 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
131 & 229 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{23} & 48 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
132 & 228 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{16} & 48 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{51} \\
133 & 227 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{9} & 49 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
134 & 226 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{2} & 49 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{51} \\
135 & 225 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{54} & 50 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{10} \\[1.2mm]
136 & 224 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{46} & 50 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
137 & 223 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{38} & 51 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
138 & 222 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{29} & 51 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{55} \\
139 & 221 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{20} & 52 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
140 & 220 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{11} & 52 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
141 & 219 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{2} & 52 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
142 & 218 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{53} & 53 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
143 & 217 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{43} & 53 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
144 & 216 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{33} & 53 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{10} \\
145 & 215 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{22} & 54 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
146 & 214 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{11} & 54 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
147 & 213 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{0} & 54 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
148 & 212 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{48} & 55 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
149 & 211 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{35} & 55 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
150 & 210 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{22} & 55 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{83}{186mm}{S}{000}
\begin{center}{\small f. 192,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{تمام جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{Finis tabularum aequationis Solis, aequationis Lunae (cui semper adiectae}\\\textbf{portiones ambarum longinquitatum) et latitudinis Lunae.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize Columnae\\numerorum.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio Solis.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Aequatio\\simplex Lunae.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize Aequatio\\anomaliae.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Portiones\\longinquit.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize In longinquita-\\te minima.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize Latitudo Lunae.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize Ordo\\rectus.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize Ordo\\inversus.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize Minuta\\addenda.\par\vspace{0.5mm}} & & \\ \hline\hline
151 & 209 & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{29\rlap{″}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{49\rlap{″}} & \makebox[\Dw][r]{9\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{8\rlap{′}} & 55\rlap{′} & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{32\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{25\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{17\rlap{″}} \\
152 & 208 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{53} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{40} \\
153 & 207 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{38} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{2} \\
154 & 206 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{22} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
155 & 205 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{5} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
156 & 204 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{48} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
157 & 203 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{32} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{8} \\
158 & 202 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{14} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
159 & 201 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{56} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
160 & 200 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{39} & 58 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
161 & 199 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{21} & 58 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
162 & 198 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{3} & 58 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
163 & 197 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{45} & 58 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{33} \\
164 & 196 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{27} & 58 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{34} \\
165 & 195 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{8} & 58 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{34} \\[1.2mm]
166 & 194 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
167 & 193 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{30} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
168 & 192 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{11} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
169 & 191 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{52} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
170 & 190 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{32} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{1} \\[1.2mm]
171 & 189 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
172 & 188 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{52} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{42} \\
173 & 187 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
174 & 186 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{19} \\
175 & 185 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{50} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{7} \\[1.2mm]
176 & 184 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{53} \\
177 & 183 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{40} \\
178 & 182 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
179 & 181 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{23} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{13} \\
180 & 180 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-syzygies2}{Syzygiae mediae ad annos Arabicos}
\begin{NTab}{84}{182mm}{S}{000}
\begin{center}{\small f. 192,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول اجتماعات الشمس والقمر الوسطى في السنين الرومية المجموعة}}\\\textbf{Tabulae mediarum coniunctionum Solis et Lunae in annis Romanis}\\\textbf{collectis [ab aera].}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو الروم المجموعة}\\Anni Romanorum\\collecti [ab aera].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{ايام اذار للاجتماعات}\\Dies mensis ādhār\\{}[Martii] usque ad\\coniunctiones.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسطي النيرين}\\Amborum luminarium\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركة العرض}\\Motus latitudinis\\Lunae.\par\vspace{0.7mm}} \\ \hline\hline
879 & \makebox[\Dw][r]{13\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape dies}}}\hspace{4.6mm}\makebox[\Mw][r]{58\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{4\rlap{″}} & \makebox[\Dw][r]{353\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{″}} & \makebox[\Dw][r]{31\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{256\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} \\
903 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{33}\hspace{4.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
927 & \makebox[\Dw][r]{23}\hspace{4.6mm}\makebox[\Mw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
951 & \makebox[\Dw][r]{27}\hspace{4.6mm}\makebox[\Mw][r]{43}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{354}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{55} \\[1.2mm]
975 & \makebox[\Dw][r]{2}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{302}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
999 & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
1023 & \makebox[\Dw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1047 & \makebox[\Dw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{32}\hspace{4.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{270}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
1071 & \makebox[\Dw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{146}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
1095 & \makebox[\Dw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
1119 & \makebox[\Dw][r]{0}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
1143 & \makebox[\Dw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
1167 & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{56}\hspace{4.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
1191 & \makebox[\Dw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{298}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
1215 & \makebox[\Dw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1239 & \makebox[\Dw][r]{23}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
1263 & \makebox[\Dw][r]{28}\hspace{4.6mm}\makebox[\Mw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{141}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1287 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
1311 & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1335 & \makebox[\Dw][r]{12}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{78}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
1359 & \makebox[\Dw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
1383 & \makebox[\Dw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
1407 & \makebox[\Dw][r]{26}\hspace{4.6mm}\makebox[\Mw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
1431 & \makebox[\Dw][r]{1}\hspace{4.6mm}\makebox[\Mw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
1455 & \makebox[\Dw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{233}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
1479 & \makebox[\Dw][r]{10}\hspace{4.6mm}\makebox[\Mw][r]{30}\hspace{4.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
1503 & \makebox[\Dw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1527 & \makebox[\Dw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{40}\hspace{4.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{55} \\[1.2mm]
1551 & \makebox[\Dw][r]{24}\hspace{4.6mm}\makebox[\Mw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{310}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1575 & \makebox[\Dw][r]{28}\hspace{4.6mm}\makebox[\Mw][r]{51}\hspace{4.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
1599 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{54}\hspace{4.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1623 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{29}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{85}{182mm}{S}{000}
\begin{center}{\small f. 193,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول مقابلات الشمس والقمر الوسطى في السنين الرومية المجموعة}}\\\textbf{Tabulae mediarum oppositionum Solis et Lunae in annis Romanis}\\\textbf{collectis [ab aera].}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}Anni Romanorum\\collecti [ab aera].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{ايام اذار لمعرفة الاستقبالات}\\Dies mensis ādhār\\ad cognoscendas\\oppositiones.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسط الشمس قبالة القمر}\\Solis motus medius\\in parte opposita\\Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركته في العرض}\\Motus latitudinis\\Lunae.\par\vspace{0.7mm}} \\ \hline\hline
879 & \makebox[\Dw][r]{28\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape dies}}}\hspace{4.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{59\rlap{″}} & \makebox[\Dw][r]{8\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{13\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{27\rlap{″}} & \makebox[\Dw][r]{224\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{17\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{52\rlap{″}} & \makebox[\Dw][r]{91\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{57\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{″}} \\
903 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{47}\hspace{4.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
927 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
951 & \makebox[\Dw][r]{12}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{161}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
975 & \makebox[\Dw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{32}\hspace{4.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
999 & \makebox[\Dw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1023 & \makebox[\Dw][r]{26}\hspace{4.6mm}\makebox[\Mw][r]{43}\hspace{4.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1047 & \makebox[\Dw][r]{1}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{44} \\[1.2mm]
1071 & \makebox[\Dw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{313}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
1095 & \makebox[\Dw][r]{10}\hspace{4.6mm}\makebox[\Mw][r]{56}\hspace{4.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1119 & \makebox[\Dw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{32}\hspace{4.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{168}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
1143 & \makebox[\Dw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
1167 & \makebox[\Dw][r]{24}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
1191 & \makebox[\Dw][r]{29}\hspace{4.6mm}\makebox[\Mw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1215 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
1239 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{56}\hspace{4.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
1263 & \makebox[\Dw][r]{13}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
1287 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{175}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1311 & \makebox[\Dw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{164}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
1335 & \makebox[\Dw][r]{27}\hspace{4.6mm}\makebox[\Mw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{58} \\[1.2mm]
1359 & \makebox[\Dw][r]{2}\hspace{4.6mm}\makebox[\Mw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
1383 & \makebox[\Dw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{219}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1407 & \makebox[\Dw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{30}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
1431 & \makebox[\Dw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{319}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{54} \\[1.2mm]
1455 & \makebox[\Dw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
1479 & \makebox[\Dw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{178}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1503 & \makebox[\Dw][r]{0}\hspace{4.6mm}\makebox[\Mw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{256}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
1527 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{54}\hspace{4.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
1551 & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{30}\hspace{4.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
1575 & \makebox[\Dw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
1599 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{40}\hspace{4.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{333}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1623 & \makebox[\Dw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{86}{182mm}{S}{000}
\begin{center}{\small f. 193,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول الاجتماعات والاستقبالات في السنين الرومية المبسوطة}}\\\textbf{Tabulae coniunctionum et oppositionum in singulis Romanorum annis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو الروم المبسوطة}\\Anni Romanorum\\singillatim.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{ايام اذار للاجتماعات}\\\AR{والاستقبالات}\\Dies mensis ādhār\\ad syzygias.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسطي الشمس والقمر}\\Solis et Lunae\\motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركته في العرض}\\Lunae motus\\in latitudine.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{18\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape dies}}}\hspace{4.6mm}\makebox[\Mw][r]{53\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{52\rlap{″}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{335\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{″}} & \makebox[\Dw][r]{38\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} \\
2 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
3 & \makebox[\Dw][r]{27}\hspace{4.6mm}\makebox[\Mw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
4 & \makebox[\Dw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
5 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{53}\hspace{4.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
6 & \makebox[\Dw][r]{23}\hspace{4.6mm}\makebox[\Mw][r]{47}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
7 & \makebox[\Dw][r]{13}\hspace{4.6mm}\makebox[\Mw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
8 & \makebox[\Dw][r]{1}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{6} \\[1.2mm]
9 & \makebox[\Dw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
10 & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{47}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{321}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
11 & \makebox[\Dw][r]{28}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
12 & \makebox[\Dw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
13 & \makebox[\Dw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
14 & \makebox[\Dw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
15 & \makebox[\Dw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{304}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
16 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{11} \\[1.2mm]
17 & \makebox[\Dw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
18 & \makebox[\Dw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
19 & \makebox[\Dw][r]{0}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
20 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{35}\hspace{4.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
21 & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
22 & \makebox[\Dw][r]{26}\hspace{4.6mm}\makebox[\Mw][r]{51}\hspace{4.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{207}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
23 & \makebox[\Dw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{13}\hspace{4.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
24 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{35}\hspace{4.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{87}{182mm}{S}{000}
\begin{center}{\small f. 194,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{21mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول تجزئة ايام الشهر للاجتماعات والاستقبالات الاوسطين}}\\\textbf{Tabulae divisionis mensis ad [inveniendas] coniunctiones et oppositiones medias.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{|l|}{Dimidium mensis.} & \makebox[\Dw][r]{14\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape dies}}}\hspace{4.6mm}\makebox[\Mw][r]{45\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{55\rlap{″}} & \makebox[\Dw][r]{14\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{33\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{12\rlap{″}} & \makebox[\Dw][r]{192\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{54\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{″}} & \makebox[\Dw][r]{195\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{20\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{″}} \\
\multicolumn{2}{|l|}{Tertia pars mensis.} & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{50}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
\multicolumn{2}{|l|}{Quarta pars mensis.} & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\multicolumn{2}{|l|}{Sexta pars mensis.} & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{64}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
\hline\hline
\multicolumn{6}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول الشهور الرومية للاجتماعات والاستقبالات الاوسطين}}\\\textbf{Tabulae mensium Romanorum ad [inveniendas] coniunctiones}\\\textbf{et oppositiones medias.}\vspace{1mm}}} \\ \hline
\parbox[c]{21mm}{\centering\scriptsize \AR{شهور الروم}\\Menses\\Romanorum.\par\vspace{0.7mm}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{جملة ايام مدة الشهور}\\Summa dierum\\mensium.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize \AR{ايام الشهور القمرية}\\Dies mensium\\lunarium.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{وسطي النيرين}\\Amborum lumina-\\rium motus medius.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حاصة القمر}\\Anomalia Lunae.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize \AR{حركته في العرض}\\Motus Lunae\\in latitudine.\par\vspace{0.7mm}} \\ \hline\hline
ādhār. & 31 & \makebox[\Dw][r]{29\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape dies}}}\hspace{4.6mm}\makebox[\Mw][r]{31\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{50\rlap{″}} & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{25\rlap{″}} & \makebox[\Dw][r]{25\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{49\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{″}} & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{″}} \\
nīsān. & 61 & \makebox[\Dw][r]{59}\hspace{4.6mm}\makebox[\Mw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
ayyār. & 92 & \makebox[\Dw][r]{88}\hspace{4.6mm}\makebox[\Mw][r]{35}\hspace{4.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
ḥazīrān. & 122 & \makebox[\Dw][r]{118}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{116}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{57} \\[1.2mm]
tammūz. & 153 & \makebox[\Dw][r]{147}\hspace{4.6mm}\makebox[\Mw][r]{39}\hspace{4.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
āb. & 184 & \makebox[\Dw][r]{177}\hspace{4.6mm}\makebox[\Mw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
aylūl. & 214 & \makebox[\Dw][r]{206}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
tishrīn I. & 245 & \makebox[\Dw][r]{236}\hspace{4.6mm}\makebox[\Mw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{245}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
tishrīn II. & 275 & \makebox[\Dw][r]{265}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
kānūn I. & 306 & \makebox[\Dw][r]{295}\hspace{4.6mm}\makebox[\Mw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{291}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
kānūn II. & 337 & \makebox[\Dw][r]{324}\hspace{4.6mm}\makebox[\Mw][r]{50}\hspace{4.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{337}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
subāṭ. & 365 & \makebox[\Dw][r]{354}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{309}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
\hline\hline
\multicolumn{6}{||c||}{\rule{0pt}{5mm}\textbf{Intervalla annorum} (\AR{سنون مفردة}).} \\[1mm] \hline
\multicolumn{2}{|c|}{48} & \makebox[\Dw][r]{9\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{9\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{29\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{16\rlap{″}} & \makebox[\Dw][r]{215\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{″}} & \makebox[\Dw][r]{218\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{″}} \\
\multicolumn{2}{|c|}{72} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
\multicolumn{2}{|c|}{96} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
\multicolumn{2}{|c|}{192} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
\multicolumn{2}{|c|}{288} & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
\multicolumn{2}{|c|}{384} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
\multicolumn{2}{|c|}{480} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-eclipses}{Eclipses}
\begin{NTab}{88}{184mm}{S}{000}
\begin{center}{\small f. 194,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{||c||c||}\hline\hline
\multicolumn{2}{||c||}{\parbox{165mm}{\centering\vspace{1mm}{\large \AR{جدول حركتي الشمس والقمر المختلفة في الساعة المعتدلة في اوقات الاجتماعات والمقابلات}}\\\textbf{Tabula inaequalium motuum Solis et Lunae in hora aequinoctiali}\\\textbf{temporibus coniunctionum et oppositionum.}\vspace{1mm}}} \\ \hline
\begin{tabular}[t]{>{\centering\arraybackslash}p{21mm}|>{\centering\arraybackslash}p{24mm}|>{\centering\arraybackslash}p{24mm}}
\parbox[c]{20mm}{\centering\scriptsize \AR{سطري العدد}\\\AR{المتفاضلين و و}\\Columnae nume-\\rorum intervallo\\6 graduum.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize \AR{حركة الشمس}\\\AR{المختلفة في الساعة}\\Motus inaequalis\\horarius Solis.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize \AR{حركة القمر المختلفة}\\\AR{في الساعة}\\Motus inaequalis\\horarius Lunae.\par\vspace{0.7mm}} \\ \hline
\makebox[\Dw][r]{0}\hspace{3.5mm}\makebox[\Mw][r]{360} & \makebox[\Mw][r]{2}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{23}\rlap{″} & \makebox[\Mw][r]{30}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{18}\rlap{″} \\
\makebox[\Dw][r]{6}\hspace{3.5mm}\makebox[\Mw][r]{354} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
\makebox[\Dw][r]{12}\hspace{3.5mm}\makebox[\Mw][r]{348} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
\makebox[\Dw][r]{18}\hspace{3.5mm}\makebox[\Mw][r]{342} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{24} \\[1.2mm]
\makebox[\Dw][r]{24}\hspace{3.5mm}\makebox[\Mw][r]{336} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
\makebox[\Dw][r]{30}\hspace{3.5mm}\makebox[\Mw][r]{330} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
\makebox[\Dw][r]{36}\hspace{3.5mm}\makebox[\Mw][r]{324} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{42}\hspace{3.5mm}\makebox[\Mw][r]{318} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
\makebox[\Dw][r]{48}\hspace{3.5mm}\makebox[\Mw][r]{312} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
\makebox[\Dw][r]{54}\hspace{3.5mm}\makebox[\Mw][r]{306} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
\makebox[\Dw][r]{60}\hspace{3.5mm}\makebox[\Mw][r]{300} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
\makebox[\Dw][r]{66}\hspace{3.5mm}\makebox[\Mw][r]{294} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{38} \\[1.2mm]
\makebox[\Dw][r]{72}\hspace{3.5mm}\makebox[\Mw][r]{288} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
\makebox[\Dw][r]{78}\hspace{3.5mm}\makebox[\Mw][r]{282} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
\makebox[\Dw][r]{84}\hspace{3.5mm}\makebox[\Mw][r]{276} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
\makebox[\Dw][r]{90}\hspace{3.5mm}\makebox[\Mw][r]{270} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{41} \\[1.2mm]
\makebox[\Dw][r]{96}\hspace{3.5mm}\makebox[\Mw][r]{264} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
\makebox[\Dw][r]{102}\hspace{3.5mm}\makebox[\Mw][r]{258} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
\makebox[\Dw][r]{108}\hspace{3.5mm}\makebox[\Mw][r]{252} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
\makebox[\Dw][r]{114}\hspace{3.5mm}\makebox[\Mw][r]{246} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{55} \\[1.2mm]
\makebox[\Dw][r]{120}\hspace{3.5mm}\makebox[\Mw][r]{240} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\makebox[\Dw][r]{126}\hspace{3.5mm}\makebox[\Mw][r]{234} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
\makebox[\Dw][r]{132}\hspace{3.5mm}\makebox[\Mw][r]{228} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
\makebox[\Dw][r]{138}\hspace{3.5mm}\makebox[\Mw][r]{222} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
\makebox[\Dw][r]{144}\hspace{3.5mm}\makebox[\Mw][r]{216} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
\makebox[\Dw][r]{150}\hspace{3.5mm}\makebox[\Mw][r]{210} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
\makebox[\Dw][r]{156}\hspace{3.5mm}\makebox[\Mw][r]{204} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{162}\hspace{3.5mm}\makebox[\Mw][r]{198} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{52} \\[1.2mm]
\makebox[\Dw][r]{168}\hspace{3.5mm}\makebox[\Mw][r]{192} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
\makebox[\Dw][r]{174}\hspace{3.5mm}\makebox[\Mw][r]{186} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
\makebox[\Dw][r]{180}\hspace{3.5mm}\makebox[\Mw][r]{180} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
\end{tabular}
&
\begin{minipage}[t]{76mm}\vspace{0pt}\centering\begin{tabular}{||>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}||}
\parbox[c]{29mm}{\centering\scriptsize \AR{فضل ما بين الشمس}\\\AR{والقمر الاوسط}\\Media differentia\\{}[longitudinis] inter\\Solem et Lunam.\par\vspace{0.7mm}} & \parbox[c]{29mm}{\centering\scriptsize \AR{الزيادة والنقصان في}\\\AR{حركة الشمس والقمر}\\\AR{في الساعة}\\Incrementum et\\diminutio motuum\\horariorum Solis\\et Lunae.\par\vspace{0.7mm}} \\ \hline
\makebox[\Mw][r]{1}\rlap{°} & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{1}\rlap{″} \\
\makebox[\Mw][r]{2} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
\makebox[\Mw][r]{3} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\makebox[\Mw][r]{4} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
\makebox[\Mw][r]{5} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
\makebox[\Mw][r]{6} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\makebox[\Mw][r]{7} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
\hline\hline\end{tabular}\par\vspace{8mm}
\begin{RightToLeft}{AR}\noindent\hangindent=-6mm\hangafter=1 اما حدود كسوف الشمس اذا كانت حركة العرض الوسطى من قنط مد الى قضا يو ومن \AbjadZero{} الى ك يو ومن سمح مد الى تمام سص فانه يمكن ان تنكسف الشمس والا فلا تنكسف\par\end{RightToLeft}\vspace{3mm}
\begin{RightToLeft}{AR}\noindent\hangindent=-6mm\hangafter=1 واما حدود كسوف القمر اذا كانت حركة العرض الوسطى من قصه يج الى قضد مز ومن \AbjadZero{} الى يد مز ومن سمه يج الى تمام سص فانه يمكن ان ينكسف القمر والا فلا تنكسف\par\end{RightToLeft}\vspace{3mm}
\vspace{6mm}
{\small\noindent\hangindent=6mm\hangafter=1 \textit{Termini eclipsis Solis.} — Si latitudinis motus medius a 159° 44′ ad 191° 16′ fuerit, et a 0° ad 20° 16′, et a 348° 44′ ad 360°, poterit Sol deficere; alioquin nequibit.\par}\vspace{3mm}
{\small\noindent\hangindent=6mm\hangafter=1 \textit{Termini eclipsis Lunae.} — Si latitudinis motus medius a 165° 13′ ad 194° 47′ fuerit, et a 0° ad 14° 47′, et a 345° 13′ ad 360°, poterit Luna deficere, alioquin nequibit.\par}\vspace{3mm}
\end{minipage} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{89}{184mm}{S}{000}
\begin{center}{\small f. 195,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}
\begin{tabular}[t]{||>{\centering\arraybackslash}p{19mm}|>{\centering\arraybackslash}p{15mm}|>{\centering\arraybackslash}p{7mm}|>{\centering\arraybackslash}p{7mm}||}\hline\hline
\multicolumn{4}{||c||}{\parbox{52mm}{\centering\vspace{1mm}{\large \AR{جدول لتقويم}}\\\textbf{Tabula correctionis.}\vspace{1mm}}} \\ \hline
\parbox[c]{18mm}{\centering\scriptsize \AR{سطرا العدد}\\\AR{المتفاضلان ستة}\\\AR{اجزاء}\\Columnae\\numerorum\\intervallo 6°.\par\vspace{0.7mm}} & \parbox[c]{14mm}{\centering\scriptsize \AR{حصص ابعاد}\\\AR{القمر}\\Portiones\\longinqui-\\tatum Lu-\\nae.\par\vspace{0.7mm}} & \rotatebox{90}{\parbox{22mm}{\centering\scriptsize \AR{فلك التدوير}\\Epicyclus.}} & \rotatebox{90}{\parbox{22mm}{\centering\scriptsize \AR{الفلك الخارج}\\Excentricus.}} \\ \hline
\makebox[\Dw][r]{6}\hspace{3mm}\makebox[\Mw][r]{354} & \makebox[\Mw][r]{0}\rlap{′}\hspace{2mm}\makebox[\Mw][r]{21}\rlap{″} & \makebox[\Mw][r]{0}\rlap{′} & \makebox[\Mw][r]{0}\rlap{′} \\
\makebox[\Dw][r]{12}\hspace{3mm}\makebox[\Mw][r]{348} & \makebox[\Mw][r]{0}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Mw][r]{0} & \makebox[\Mw][r]{0} \\
\makebox[\Dw][r]{18}\hspace{3mm}\makebox[\Mw][r]{342} & \makebox[\Mw][r]{1}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Mw][r]{0} & \makebox[\Mw][r]{1} \\
\makebox[\Dw][r]{24}\hspace{3mm}\makebox[\Mw][r]{336} & \makebox[\Mw][r]{2}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Mw][r]{1} & \makebox[\Mw][r]{2} \\
\makebox[\Dw][r]{30}\hspace{3mm}\makebox[\Mw][r]{330} & \makebox[\Mw][r]{4}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Mw][r]{1} & \makebox[\Mw][r]{3} \\[1.2mm]
\makebox[\Dw][r]{36}\hspace{3mm}\makebox[\Mw][r]{324} & \makebox[\Mw][r]{5}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Mw][r]{1} & \makebox[\Mw][r]{4} \\
\hline\hline\end{tabular}\hspace{1mm}\begin{tabular}[t]{||>{\centering\arraybackslash}p{8mm}|>{\centering\arraybackslash}p{15mm}|>{\centering\arraybackslash}p{15mm}||>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}||}\hline\hline
\multicolumn{7}{||c||}{\parbox{92mm}{\centering\vspace{1mm}{\large \AR{وقدر اصابع الكسوف وانحراف القمر في الظلم في البدء والانجلا}}\\\textbf{Et [tabula] quantitatis digitorum eclipsis atque}\\\textbf{inclinationis Lunae in obscuritate in initio}\\\textbf{[immersionis] et [fine] emersionis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\parbox{60mm}{\centering\tiny \AR{عدد اصابع الكسوف من قطري النيرين}\\Digiti diametrorum Solis et Lunae qui eclipsantur.}} & \rotatebox{90}{\parbox{60mm}{\centering\tiny \AR{قدر ما ينكسف من دائرة الشمس بالمقدار}\\\AR{الذي به يكون تكسير دائرتها اثنتي عشرة اصبعا}\\Quantitas disci solaris quae eclipsatur, cum sit\\area disci in duodecim digitos divisa.}} & \rotatebox{90}{\parbox{60mm}{\centering\tiny \AR{قدر ما ينكسف من دائرة القمر بالمقدار}\\\AR{الذي به يكون تكسير دائرته اثني عشر جزءًا}\\Quantitas disci lunaris quae eclipsatur, cum sit\\area disci in duodecim partes divisa.}} & \rotatebox{90}{\parbox{60mm}{\centering\tiny \AR{عدد اصابع الكسوف من اقطار النيرين}\\Digiti ex diametris Solis et Lunae qui eclipsantur.}} & \rotatebox{90}{\parbox{60mm}{\centering\tiny \AR{اول كسوف الشمس واخر انجلائها}\\Initium eclipsis Solis et finis emersionis.}} & \rotatebox{90}{\parbox{60mm}{\centering\tiny \AR{اول كسوف القمر واخر انجلائه}\\Initium immersionis Lunae et finis emersionis.}} & \rotatebox{90}{\parbox{60mm}{\centering\tiny \AR{اخر كسوف القمر واول انجلائه}\\Finis immersionis Lunae et initium emersionis.}} \\
\hline\hline\end{tabular}
\end{center}
\vspace{-2mm}\noindent\hfill{\small 12}\hspace*{6mm}
\end{NTab}
\begin{NTab}{90}{184mm}{S}{000}
\begin{center}{\small f. 195,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}
\begin{tabular}[t]{||>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{19mm}||}\hline\hline
\multicolumn{4}{||c||}{\parbox{70mm}{\centering\vspace{1mm}{\large \AR{الكسوفات القمرية في البعد الابعد}}\\\textbf{Eclipses Lunae in maxima}\\\textbf{longinquitate.}\vspace{1mm}}} \\ \hline
\parbox[c][25mm][c]{16mm}{\centering\scriptsize \AR{عرض القمر}\\\AR{الحقيقي}\\Latitudo\\vera Lunae.\par\vspace{0.7mm}} & \parbox[c][25mm][c]{16mm}{\centering\scriptsize \AR{مقادير السقوط}\\Quantitates\\incidentiae.\par\vspace{0.7mm}} & \parbox[c][25mm][c]{16mm}{\centering\scriptsize \AR{مقدار المكث}\\Quantitas\\{}[dimidiae]\\morae.\par\vspace{0.7mm}} & \parbox[c][25mm][c]{18mm}{\centering\scriptsize \AR{عدد الاصابع}\\\AR{المنكسفة من قطر}\\\AR{القمر}\\Digiti diame-\\tri lunaris\\qui\\eclipsantur.\par\vspace{0.7mm}} \\ \hline
\makebox[\Mw][r]{53}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} & 0 \\
\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 1 \\
\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 2 \\
\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 3 \\[1.2mm]
\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 4 \\
\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 5 \\
\hline\hline\end{tabular}\hspace{4mm}\begin{tabular}[t]{||>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{19mm}||}\hline\hline
\multicolumn{4}{||c||}{\parbox{70mm}{\centering\vspace{1mm}{\large \AR{الكسوفات القمرية في البعد الاقرب}}\\\textbf{Eclipses Lunae in minima}\\\textbf{longinquitate.}\vspace{1mm}}} \\ \hline
\parbox[c][25mm][c]{16mm}{\centering\scriptsize Latitudo\\vera Lunae.\par\vspace{0.7mm}} & \parbox[c][25mm][c]{16mm}{\centering\scriptsize Quantitates\\incidentiae.\par\vspace{0.7mm}} & \parbox[c][25mm][c]{16mm}{\centering\scriptsize Quantitas\\{}[dimidiae]\\morae.\par\vspace{0.7mm}} & \parbox[c][25mm][c]{18mm}{\centering\scriptsize Digiti diame-\\tri lunaris\\qui\\eclipsantur.\par\vspace{0.7mm}} \\ \hline
\makebox[\Mw][r]{63}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{36}\rlap{″} & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} & 0 \\
\makebox[\Mw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 1 \\
\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 2 \\
\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 3 \\[1.2mm]
\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 4 \\
\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & 5 \\
\hline\hline\end{tabular}
\end{center}\vspace{1mm}
\noindent\makebox[\textwidth]{\parbox[t]{82mm}{\centering\AR{تفاضله \AbjadZero{} ب كز ل}\\Eius [i. e. latitudinis] intervallum 0° 2′ 27″ 30‴}\hspace{4mm}\parbox[t]{82mm}{\centering\AR{تفاضله \AbjadZero{} ب نو ل}\\Eius [i. e. latitudinis] intervallum 0° 2′ 56″ 30‴}}
\end{NTab}
\begin{NTab}{91}{184mm}{S}{000}
\begin{center}{\small f. 196,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}
\begin{tabular}[t]{||>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{19mm}|>{\centering\arraybackslash}p{17mm}||}\hline\hline
\multicolumn{3}{||c||}{\parbox{54mm}{\centering\vspace{1mm}{\large \AR{اقدار كسوف الشمس في بعد}\\\AR{القمر الابعد}}\\\textbf{Eclipses Solis in maxima}\\\textbf{longinquitate Lunae.}\vspace{1mm}}} \\ \hline
\parbox[c][26mm][c]{16mm}{\centering\scriptsize \AR{عرض القمر}\\\AR{المرئي}\\Latitudo\\apparens\\Lunae.\par\vspace{0.7mm}} & \parbox[c][26mm][c]{18mm}{\centering\scriptsize \AR{الاصابع}\\\AR{المنكسفة من}\\\AR{قطر الشمس}\\Digiti diame-\\tri solaris\\qui\\eclipsantur.\par\vspace{0.7mm}} & \parbox[c][26mm][c]{16mm}{\centering\scriptsize \AR{مقادير السقوط}\\Quantitates\\incidentiae.\par\vspace{0.7mm}} \\ \hline
\makebox[\Mw][r]{31}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} & 0 & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} \\
\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{18} & 1 & \makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{35} & 2 & \makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{53} & 3 & \makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{55} \\[1.2mm]
\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{10} & 4 & \makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{28} & 5 & \makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
\hline\hline\end{tabular}\hspace{22mm}\begin{tabular}[t]{||>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{19mm}|>{\centering\arraybackslash}p{17mm}||}\hline\hline
\multicolumn{3}{||c||}{\parbox{54mm}{\centering\vspace{1mm}{\large \AR{اقدار كسوف الشمس في بعد}\\\AR{القمر الاقرب}}\\\textbf{Eclipses Solis in minima}\\\textbf{longinquitate Lunae.}\vspace{1mm}}} \\ \hline
\parbox[c][26mm][c]{16mm}{\centering\scriptsize Latitudo\\apparens\\Lunae.\par\vspace{0.7mm}} & \parbox[c][26mm][c]{18mm}{\centering\scriptsize Digiti diame-\\tri solaris\\qui\\eclipsantur.\par\vspace{0.7mm}} & \parbox[c][26mm][c]{16mm}{\centering\scriptsize Quantitates\\incidentiae.\par\vspace{0.7mm}} \\ \hline
\makebox[\Mw][r]{34}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} & 0 & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{0}\rlap{″} \\
\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{18} & 1 & \makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{35} & 2 & \makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{53} & 3 & \makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{10} & 4 & \makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{28} & 5 & \makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
\hline\hline\end{tabular}
\end{center}\vspace{1mm}
\noindent\makebox[\textwidth]{\parbox[t]{82mm}{\centering\AR{تفاضله \AbjadZero{} ب مب ل}\\Eius [i. e. latitudinis] intervallum\\0° 2′ 42″ 30‴}\hspace{4mm}\parbox[t]{82mm}{\centering\AR{تفاضله \AbjadZero{} ب مب ل}\\Eius [i. e. latitudinis] intervallum\\0° 2′ 42″ 30‴}}
\end{NTab}
\TabKey{tf-climes}{Circuli septem climatum}
\ArHid{243}\ArHid{245}\begin{NTab}{92}{188mm}{S}{000}
\begin{center}{\small f. 196,v.}\\[2mm]\textbf{Circuli septem climatum, cum circulis horizontum concentrici,\\item gradus azimuth ascensionum et occasuum signorum in singulis climatibus,\\i. e. eorum elongationes ab ortu et occasu aequinoctiali\\versus septentriones et austrum.}\end{center}\vspace{-3mm}
\begin{center}
\end{center}
\end{NTab}
\TabKey{tf-parallax}{Parallaxes}
\begin{NTab}{93}{186mm}{S}{000}
\begin{center}{\small f. 197,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{15mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{21mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{16mm}||}\hline\hline
\multicolumn{9}{||c||}{\parbox{140mm}{\centering\vspace{1mm}{\large \AR{جداول اختلاف منظر القمر في دائرة الارتفاع في حدود الابعاد الاربعة من قبل القسي والزوايا}\\\AR{وهي لبطليموس من كتاب المجسطي ان شاء الله}}\\\textbf{Tabulae ad cognoscendas per arcus et angulos parallaxes Lunae in circulo}\\\textbf{altitudinis, in quatuor terminis. Ex Almagesto Ptolemaei, si Deus vult.}\vspace{1mm}}} \\ \hline
 & & \multicolumn{4}{c|}{\small [Parallaxis Lunae.]} & \multicolumn{3}{c||}{\small [Sexagesimae partes.]} \\ \cline{3-9}
\rotatebox{90}{\parbox{27mm}{\centering\tiny \AR{سطر العدد المتفاضل}\\\AR{بجزئين جزئين}\\{}Numeri, intervallo duorum\\graduum.}} & \parbox[c][27mm][c]{15mm}{\centering\scriptsize \AR{اختلاف}\\\AR{منظر الشمس}\\{}Parallaxis\\Solis.} & \parbox[c][27mm][c]{16mm}{\centering\scriptsize \AR{الحد الاول}\\{}Primus\\terminus.} & \parbox[c][27mm][c]{16mm}{\centering\scriptsize \AR{الحد الثاني}\\{}Secundus\\terminus.\\{\tiny [Differentia].}} & \parbox[c][27mm][c]{21mm}{\centering\scriptsize \AR{الحد الثالث}\\{}Tertius\\terminus.} & \parbox[c][27mm][c]{17mm}{\centering\scriptsize \AR{الحد الرابع}\\{}Quartus\\terminus.\\{\tiny [Differentia].}} & \parbox[c][27mm][c]{17mm}{\centering\scriptsize \AR{فلك التدوير}\\{}[In apogeo]\\epicycli.} & \parbox[c][27mm][c]{17mm}{\centering\scriptsize \AR{فلك التدوير}\\{}[In perigeo]\\epicycli.} & \parbox[c][27mm][c]{16mm}{\centering\scriptsize \AR{الفلك الخارج}\\{}In excen-\\trico.} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{94}{186mm}{S}{000}
\begin{center}{\small f. 198,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{15mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{21mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{17mm}|>{\centering\arraybackslash}p{16mm}||}\hline\hline
\multicolumn{9}{||c||}{\parbox{140mm}{\centering\vspace{1mm}{\large \AR{بقية جداول بطاميوس ذات التسعة الصفوف المتخذة لاختلاف منظر القمر في دائرة الارتفاع}\\\AR{في حدود الابعاد الاربعة من قبل القسي والزوايا التامة ان شاء الله}}\\\textbf{Expliciunt tabulae Ptolemaei, novem columnis praeditae, sumendae ad cogno-}\\\textbf{scendas per arcus et angulos parallaxes Lunae in circulo altitudinis, in}\\\textbf{quatuor terminis distantiarum, si Deus vult.}\vspace{1mm}}} \\ \hline
 & & \multicolumn{4}{c|}{\small [Parallaxis Lunae.]} & \multicolumn{3}{c||}{\small [Sexagesimae partes.]} \\ \cline{3-9}
\rotatebox{90}{\parbox{27mm}{\centering\tiny Numeri, intervallo duorum\\graduum.}} & \parbox[c][27mm][c]{15mm}{\centering\scriptsize Parallaxis\\Solis.} & \parbox[c][27mm][c]{16mm}{\centering\scriptsize Primus\\terminus.} & \parbox[c][27mm][c]{16mm}{\centering\scriptsize Secundus\\terminus.\\{\tiny [Differentia].}} & \parbox[c][27mm][c]{21mm}{\centering\scriptsize Tertius\\terminus.} & \parbox[c][27mm][c]{17mm}{\centering\scriptsize Quartus\\terminus.\\{\tiny [Differentia].}} & \parbox[c][27mm][c]{17mm}{\centering\scriptsize [In apogeo]\\epicycli.} & \parbox[c][27mm][c]{17mm}{\centering\scriptsize [In perigeo]\\epicycli.} & \parbox[c][27mm][c]{16mm}{\centering\scriptsize In excen-\\trico.} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{95}{186mm}{S}{000}
\begin{center}{\small f. 198,v.}\end{center}\vspace{-3mm}
\begin{center}\small\setlength{\tabcolsep}{1.6pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||}\hline\hline
\multicolumn{18}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول اختلاف منظر القمر في الاقليم الاول وعرضه يو لب وساعاته يج}}\\\textbf{Tabulae parallaxium Lunae in longitudine et latitudine, in primo climate}\\\textbf{cuius latitudo 16° 32′ et horae 13ʰ.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\parbox{17mm}{\centering\tiny \AR{ساعات السرطان}\\Horae Cancri.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny \AR{اختلاف}\\\AR{منظر القمر}\\Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny \AR{ساعات الاسد}\\Horae Leonis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny \AR{ساعات السنبلة}\\Horae Virginis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny \AR{ساعات الميزان}\\Horae Librae.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny \AR{ساعات العقرب}\\Horae Scorpii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny \AR{ساعات القوس}\\Horae Sagittarii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{96}{186mm}{S}{000}
\begin{center}{\small f. 199,v.}\end{center}\vspace{-3mm}
\begin{center}\small\setlength{\tabcolsep}{1.6pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||}\hline\hline
\multicolumn{18}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول اختلاف منظر القمر في الطول والعرض للاقليم الثاني وعرضه كد وساعاته يج ل}}\\\textbf{Tabulae parallaxium Lunae in longitudine et latitudine, in secundo climate}\\\textbf{cuius latitudo 24° et horae 13ʰ 30ᵐ.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Cancri.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Leonis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Virginis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Librae.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Scorpii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Sagittarii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{97}{186mm}{S}{000}
\begin{center}{\small f. 200,v.}\end{center}\vspace{-3mm}
\begin{center}\small\setlength{\tabcolsep}{1.6pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||}\hline\hline
\multicolumn{18}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول اختلاف منظر القمر في الطول والعرض للاقليم الثالث وعرضه ل م وساعاته يد}}\\\textbf{Tabulae parallaxium Lunae in longitudine et latitudine, in tertio climate}\\\textbf{cuius latitudo 30° 40′ et horae 14ʰ.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Cancri.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Leonis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Virginis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Librae.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Scorpii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Sagittarii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} \\
\hline\hline\end{tabular}\end{center}
\vspace{-2mm}\noindent\hfill{\small 13}\hspace*{10mm}
\end{NTab}
\begin{NTab}{98}{186mm}{S}{000}
\begin{center}{\small f. 201,v.}\end{center}\vspace{-3mm}
\begin{center}\small\setlength{\tabcolsep}{1.6pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||}\hline\hline
\multicolumn{18}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول اختلاف منظر القمر في الطول والعرض للاقليم الرابع وعرضه لو كب وساعاته يد ل}}\\\textbf{Tabula parallaxium Lunae in longitudine et latitudine, in quarto climate}\\\textbf{cuius latitudo 36° 22′ et horae 14ʰ 30ᵐ.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Cancri.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Leonis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Virginis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Librae.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Scorpii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Sagittarii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{99}{186mm}{S}{000}
\begin{center}{\small f. 202,v.}\end{center}\vspace{-3mm}
\begin{center}\small\setlength{\tabcolsep}{1.6pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||>{\centering\arraybackslash}p{9mm}|>{\raggedleft\arraybackslash}p{6mm}>{\raggedright\arraybackslash}p{9mm}||}\hline\hline
\multicolumn{18}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول اختلاف منظر القمر في الطول والعرض للاقليم الخامس وعرضه ما يه وساعاته يه}}\\\textbf{Tabula parallaxium Lunae in longitudine et latitudine, in quinto climate}\\\textbf{cuius latitudo 41° 15′ et horae 15ʰ.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Cancri.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Leonis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Virginis.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Librae.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Scorpii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} & \rotatebox{90}{\parbox{17mm}{\centering\tiny Horae Sagittarii.}} & \multicolumn{2}{c|}{\parbox[c]{14mm}{\centering\tiny Parallaxis\\Lunae.}} \\
\hline\hline\end{tabular}%
\end{center}
\end{NTab}
\TabKey{tf-motions3}{Motus medii planetarum ad annos Arabicos}
\begin{NTab}{102}{182mm}{S}{000}
\begin{center}{\small f. 205,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}%
} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط زحل}\\{}Longitudo media\\Saturni.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المشتري}\\{}Longitudo media\\Iovis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المريخ}\\{}Longitudo media\\Martis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة الزهرة}\\{}Anomalia\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة عطارد}\\{}Anomalia\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
931 & \makebox[\Dw][r]{87\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{260\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{117\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{58\rlap{′}} & \makebox[\Dw][r]{231\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{′}} & \makebox[\Dw][r]{263\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} \\
951 & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{147}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{277}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
971 & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{238}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{291}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
991 & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{281}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1011 & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
1031 & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{179}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
1051 & \makebox[\Dw][r]{115}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
1071 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1091 & \makebox[\Dw][r]{244}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{78}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1111 & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{325}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{84}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{8} \\[1.2mm]
1131 & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
1151 & \makebox[\Dw][r]{259}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{100}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
1171 & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{338}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
1191 & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
1211 & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{28} \\[1.2mm]
1231 & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
1251 & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{256}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1271 & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
1291 & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{298}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1311 & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
1331 & \makebox[\Dw][r]{301}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
1351 & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{233}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
1371 & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{221}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
1391 & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{330}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
1411 & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{250}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[1.2mm]
1431 & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1451 & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
1471 & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1491 & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{307}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
1511 & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{231}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{24} \\[1.2mm]
1531 & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{336}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
1551 & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{166}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1571 & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
1591 & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{94}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{173}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{103}{182mm}{S}{000}
\begin{center}{\small f. 206,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في السنين الرومية المبسوطة}}\\\textbf{Tabula motuum quinque planetarum in singulis annis Romanis.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{سنو الروم المبسوطة}\\Anni Romani\\singillatim.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط زحل}\\{}Motus medius\\Saturni.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المشتري}\\{}Motus medius\\Iovis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{وسط المريخ}\\{}Motus medius\\Martis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة الزهرة}\\{}Motus anomaliae\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة عطارد}\\{}Motus anomaliae\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{12\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{′}} & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{21\rlap{′}} & \makebox[\Dw][r]{191\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{17\rlap{′}} & \makebox[\Dw][r]{225\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{53\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{57\rlap{′}} \\
2 & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
3 & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{213}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{161}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
4 & \makebox[\Dw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
5 & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
6 & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{270}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
7 & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{259}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
8 & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
9 & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
10 & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{185}\hspace{2.6mm}\makebox[\Mw][r]{37} \\[1.2mm]
11 & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{333}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{316}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{239}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
12 & \makebox[\Dw][r]{146}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
13 & \makebox[\Dw][r]{159}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{328}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
14 & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{159}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
15 & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{95}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{98}\hspace{2.6mm}\makebox[\Mw][r]{28} \\[1.2mm]
16 & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{125}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
17 & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
18 & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
19 & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
20 & \makebox[\Dw][r]{244}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
\cline{2-6}
\multicolumn{1}{|c}{} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 244° 42′ 44″\\20\textsuperscript{\textsc{iii}}}} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 247° 17′ 34″\\26\textsuperscript{\textsc{iii}}}} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 228° 22′ 10″\\49\textsuperscript{\textsc{iii}}}} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 183° 43′ 2″}} & \multicolumn{1}{c|}{\parbox[t]{26mm}{\centering 14° 27′ 43″\\20\textsuperscript{\textsc{iii}}}} \\[1mm] \hline\hline
\multicolumn{6}{||c||}{\rule{0pt}{6mm}\textit{Summae annorum} (\AR{سنون مجموعة}).} \\[2mm] \hline\hline
\textit{40} & \makebox[\Dw][r]{129\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{25\rlap{′}} & \makebox[\Dw][r]{134\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{′}} & \makebox[\Dw][r]{96\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{44\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{28\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{55\rlap{′}} \\
\textit{60} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{325}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
\textit{80} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{193}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
\textit{100} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
\textit{200} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{37} \\[1.2mm]
\textit{400} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\textit{600} & \makebox[\Dw][r]{141}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{104}{182mm}{S}{000}
\begin{center}{\small f. 206,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{38mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جداول حركات الكواكب الخمسة المتحيرة في الشهور الرومية}}\\\textbf{Tabulae motuum quinque planetarum in mensibus Romanis.}\vspace{1mm}}} \\ \hline
\parbox[c]{38mm}{\centering\scriptsize \AR{اسماء الشهور الرومية}\\Nomina mensium\\Romanorum.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize \AR{زحل}\\{}[Motus medius]\\Saturni.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize \AR{المشتري}\\{}[Motus medius]\\Iovis.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize \AR{المريخ}\\{}[Motus medius]\\Martis.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize \AR{الزهرة}\\{}[Motus anoma-\\liae] Veneris.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize \AR{عطارد}\\{}[Motus anoma-\\liae] Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
ādhār [Martius]. & \makebox[\Dw][r]{1\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{′}} & \makebox[\Dw][r]{16\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{19\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{′}} & \makebox[\Dw][r]{96\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{′}} \\[2.2mm]
nīsān [Aprilis]. & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{30} \\[2.2mm]
ayyār [Maius]. & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[2.2mm]
ḥazīrān [Iunius]. & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{63}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{1} \\[2.2mm]
tammūz [Iulius]. & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{94}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{115}\hspace{2.6mm}\makebox[\Mw][r]{19} \\[2.2mm]
āb [Augustus]. & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{211}\hspace{2.6mm}\makebox[\Mw][r]{38} \\[2.2mm]
aylūl [September]. & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{304}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[2.2mm]
tishrīn I [October]. & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{9} \\[2.2mm]
tishrīn II [November]. & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{21} \\[2.2mm]
kānūn I [December]. & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{188}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[2.2mm]
kānūn II [Ianuarius]. & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{176}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{207}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{57} \\[2.2mm]
subāṭ [Februarius].\\comm. & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
bisext. & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{105}{182mm}{S}{000}
\begin{center}{\small f. 207,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جداول حركات الكواكب الخمسة المتحيرة في الساعات المعتدلة}}\\\textbf{Tabulae motuum quinque planetarum in horis aequinoctialibus.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{الساعات المستوية}\\Horae\\aequinoctiales.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize \AR{زحل}\\{}[Motus medius]\\Saturni.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{المشتري}\\{}[Motus medius]\\Iovis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{المريخ}\\{}[Motus medius]\\Martis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة الزهرة}\\{}Motus anomaliae\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize \AR{حاصة عطارد}\\{}Motus anomaliae\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{1\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} \\[1.2mm]
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{33} \\[1.2mm]
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\hline\hline\end{tabular}\end{center}
\vspace{-2mm}\noindent\hfill{\small 14}\hspace*{14mm}
\end{NTab}
\begin{NTab}{106}{182mm}{S}{000}
\begin{center}{\small f. 207,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جداول حركات الكواكب الخمسة المتحيرة في الايام للشهر الرومي}}\\\textbf{Tabulae motuum quinque planetarum in diebus mensis Romani.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{}c@{}}\AR{عدد الايام}\\Numerus dierum.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize [Motus medius]\\Saturni.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize [Motus medius]\\Iovis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize [Motus medius]\\Martis.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize Motus anomaliae\\Veneris.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize Motus anomaliae\\Mercurii.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{36} \\[1.2mm]
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{8} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
25 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
26 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
27 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
28 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
29 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
30 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{107}{182mm}{S}{000}
\begin{center}{\small f. 208,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}
\end{center}
\end{NTab}
\TabKey{tf-planets}{Aequationes quinque planetarum}
\begin{NTab}{108}{184mm}{S}{000}
\begin{center}{\small f. 208,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد زحل الابعد سنة اقضا لذي القرنين رمد كح مسير حاصة زحل ليوم \AbjadZero{} نز}\\[1mm]{\small [Longitudo] apogei Saturni anno 1191 a Dhū ’l-Qarnayn 244° 28′; motus diurnus anomaliae Saturni 0° 57′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\vspace{-2mm}\noindent\hfill{\small 15}\hspace*{14mm}
\end{NTab}
\begin{NTab}{114}{184mm}{S}{000}
\begin{center}{\small f. 211,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد المشتري الابعد لسنة اقضا لذي القرنين قصد كح مسير حاصة المشتري ليوم \AbjadZero{} ند}\\[1mm]{\small [Longitudo] apogei Iovis anno 1191 a Dhū ’l-qarnayn 164° 28′; motus diurnus anomaliae Iovis 0° 54′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\end{NTab}
\begin{NTab}{120}{184mm}{S}{000}
\begin{center}{\small f. 214,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد المريخ الابعد لسنة اقضا لذي القرنين قكو نح مسير حاصة المريخ ليوم \AbjadZero{} كح}\\[1mm]{\small [Longitudo] apogei Martis anno 1191 a Dhū ’l-qarnayn 126° 58′; motus diurnus anomaliae Martis 0° 28′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\end{NTab}
\begin{NTab}{126}{184mm}{S}{000}
\begin{center}{\small f. 217,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد الزهرة الابعد لسنة اقضا لذي القرنين قب يد}\\[1mm]{\small [Longitudo] apogei Veneris anno 1191 a Dhū ’l-Qarnayn 82° 14′; [motus diurnus anomaliae Veneris 0° 37′.]}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\end{NTab}
\begin{NTab}{132}{184mm}{S}{000}
\begin{center}{\small f. 220,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد عطارد الابعد لسنة اقضا لذي القرنين را كح مسير حاصة عطارد ليوم ج و}\\[1mm]{\small [Longitudo] apogei Mercurii anno 1191 a Dhū ’l-qarnayn 201° 28′; motus diurnus anomaliae Mercurii 3° 6′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\rlap{\hspace{1.5mm}\raisebox{3.2cm}[0pt][0pt]{\rotatebox{-90}{\small \AR{افيثخون هو الشمال فرنجيون هو الجنوب}\quad « \Gr{ἀπόγειον} est septentriones, \Gr{περίγειον} auster ».}}}
}\end{center}
\end{NTab}
\begin{NTab}{141}{184mm}{S}{00}
\begin{center}{\small f. 225,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}\makebox[\textwidth]{%
}\end{center}
\end{NTab}
\TabKey{tf-apparitions}{Apparitiones et occultationes planetarum}
\begin{NTab}{142}{184mm}{S}{00}
\begin{center}{\small f. 225,v.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.1}%
\end{center}
\end{NTab}
\TabKey{tf-stars}{Catalogus stellarum fixarum}
\begin{NTab}{144}{178mm}{S}{000}
\begin{center}{\small Fol. 226,v.-237,r. = Textus, t. III, p. 245-274.}\end{center}
\begin{center}{\large\bfseries Situs et magnitudines stellarum fixarum\\anno 1191 a Dhū ’l-qarnayn.}\end{center}
\begin{center}\rule{30mm}{.4pt}\end{center}
\begin{center}I.\end{center}
\begin{center}Constellationes quae sunt a septentrionibus zodiaci.\end{center}
\begin{center}%
\end{center}
{\small
\par\hspace*{8mm}\textbf{Ursa minor} (1):
\par\hangindent=12mm\hangafter=1 1. Cod. « in extremitate genus » (\AR{ركبة} pro \AR{ذنب}).
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{قا ك} 101° 20′ pro \AR{فز ى} 87° 10′ (ut Pt., S.) vel \AR{فا م} 81° 40′ (ut codex quidam Ptolemaei).
\par\hangindent=12mm\hangafter=1 3. Cod. « in secundo » \AR{الثاني} pro « in sequenti » \AR{التالي}; Pt. ἐν τῇ ἑπομένῃ πλευρᾷ, ut S. — Long. cod. \AR{قنج} 153° pro \AR{قيح} 118°; minuta congruunt cum L. et S. (sed H. et B. 30′). — Minuta lat. cod. \AR{ى} 10′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 4. Cod. « in secundo » ut nr. 3. — Long. cod. \AR{قنز} 157° pro \AR{قكز} 127°.
\par\hspace*{8mm}\textbf{Ursa maior}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{قعو} 176° pro \AR{ضو} 96°. — Minuta lat. cod. \AR{كب} 22′ pro \AR{ن} 50′.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) Conferantur animadversiones generales post finem tabularum omnium.}
\end{NTab}
\ArHid{246}\begin{NTab}{145}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
6 & Quae est in tenuiore parte ventris. & 123° & 20′ & 44° & 30′ & b & 2 & β \\
7 & Quae est in radice caudae. & 134 & \textit{20} & 51 & 0 & b & 3 & δ \\
8 & Quae est in radice poplitis sinistri poste-\newline\hspace*{4mm}rioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{134} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
9 & Anterior quae est in extremitate pedis sini-\newline\hspace*{4mm}stri posterioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{123} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{29} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{λ} \\
10 & Quae eam sequitur. & 125 & 20 & 28 & 15 & b & 3 & μ \\
11 & Borealis ex iis quae sunt in extremitate\newline\hspace*{4mm}pedis dexteri posterioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{141} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ν} \\
12 & Australis ex iis. & 141 & 30 & 25 & 0 & b & 3 & ξ \\
13 & Anterior e tribus quae sunt in cauda. & 143 & 20 & 53 & 30 & b & 2 & ε \\
14 & Media e tribus his. & 149 & 10 & 55 & 40 & b & 2 & ζ \\
15 & Tertia quae est in extremitate caudae. & 161 & 0 & 54 & 0 & b & 2 & η \\
 & \multicolumn{7}{l}{\hspace*{4mm}Et ex eius [stellis] quae in figura Ursae non sunt:} & \\
16 & Quae est sub cauda a parte australi. & 159 & 0 & 39 & 45 & b & 3 & 12 Canum \\
17 & Quae est inter pedem anteriorem Ursae et\newline\hspace*{4mm}caput Leonis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{116} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40 Lync.} \\
18 & Obscura quae reliquas tres obscuras se-\newline\hspace*{4mm}quitur. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{117} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{obscura} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10 Leo. M.} \\
19 & Obscura hanc praecedens. & 113 & 20 & 22 & 50 & b & obscura &  \\
20 & Obscura ante hanc. & 112 & 20 & \textit{20} & \textit{20} & b & obscura &  \\
21 & Quae est ante hanc, inter eam et Geminos. & 101 & 10 & 22 & 15 & b & obscura & 31 Lync. \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 6. Gradus long. cod. \AR{قلج} 133° pro \AR{قكج} 123°; minuta ut L. et S. (sed B. et H. 40′). — Minuta lat. cod. \AR{ى} 10′ pro \AR{ل} 30′.
\par\hangindent=12mm\hangafter=1 7. Min. long. cod. \AR{\AbjadZero{}} 0′; L. et S. 20′; B. et H. 40′.
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{قلج ل} 133° 30′ pro \AR{قلد ى} 134° 10′.
\par\hangindent=12mm\hangafter=1 9. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Lat. cod. \AR{مط} 49° pro \AR{كط} 29°.
\par\hangindent=12mm\hangafter=1 10. Lat. cod. \AR{نه} 55′ pro \AR{يه} 15′.
\par\hangindent=12mm\hangafter=1 11. Cod. « australis »! — Lat. cod. \AR{مه} 45° pro \AR{كه} 25°.
\par\hangindent=12mm\hangafter=1 12. Lat. cod. \AR{كح} 28° pro \AR{كه} 25°.
\par\hangindent=12mm\hangafter=1 13. Long. cod. \AR{قعج} 173° pro \AR{قمج} 143°.
\par\hangindent=12mm\hangafter=1 16. Lat. cod. \AR{نط} 59° pro \AR{لط} 39°.
\par\hangindent=12mm\hangafter=1 17. Lat. cod. \AR{نز} 57° pro \AR{يز} 17°.
\par\hangindent=12mm\hangafter=1 19. Lat. cod. \AR{كد} 24° pro \AR{كب} 22°; minuta ut B. et H., sed L. et S. 45′. — \Name{Baily}: « I cannot find any « star that corresponds with the position given by Ptolemy ».
\par\hangindent=12mm\hangafter=1 20. Lat. discrepans a B., H., S. (qui 23° 0′ habent) et a L. (23° 15′). Error fortasse iam in Graeco aliquo exemplari (κγ′ 20° $\tfrac{1}{3}$ pro κγ 23°). — \Name{Baily}: « I cannot find any star that corresponds with the « position given by Ptolemy ».
\par}
\end{NTab}
\ArHid{247}\begin{NTab}{146}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Draco} (\textit{tinnīn}).}} & \\ \cline{2-8}
1 & Stella quae est in extremitate linguae Dra-\newline\hspace*{4mm}conis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{217°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{76°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{μ} \\
2 & Stella quae est supra caput. & 250 & 50 & 75 & 30 & b & 3 & γ \\
3 & Stella quae est supra oculum Draconis. & 234 & 20 & 75 & 40 & b & 3 & β \\
4 & Stella ex triangulo quae est a parte occi-\newline\hspace*{4mm}dentali. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{169} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{84} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ζ} \\
5 & Borealis e duabus quae versus occidentem\newline\hspace*{4mm}sequuntur. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{171} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{78} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{η} \\
6 & E duabus illis quae sequitur praecedentem\newline\hspace*{4mm}longinquam. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{142} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{65} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
7 & Quae hanc stellam sequitur. & 120 & 20 & 61 & 15 & b & 3 & κ \\
8 & Stella quae est in extremitate caudae Dra-\newline\hspace*{4mm}conis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{114} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{λ} \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Cephaeus} (\textit{Qīfāwus}, sive \textit{al–multahib} « exardescens »).}} & \\ \cline{2-8}
1 & Tangens in humero dextero. & 357 & 50 & 69 & 0 & b & 3 & α \\
2 & Tangens in cubito dextero. & 350 & 30 & 72 & 0 & b & 4 & η \\
3 & Stella quae est in brachio sinistro. & 18 & 40 & 62 & 30 & b & 4 magna & ι \\
4 & Australis e tribus quae sunt in tiara. & 357 & 30 & 60 & 15 & b & 5 & ε \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Draco}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{رنا ى} 251° 10′ pro \AR{رن ن} 250° 50′. — Lat. cod. \AR{ى} 10′ pro \AR{ل} 30′.
\par\hangindent=12mm\hangafter=1 3. Lat. cod. \AR{عد} 74° pro \AR{عه} 75°.
\par\hangindent=12mm\hangafter=1 4. Lat. cod. \AR{فه} 85° pro \AR{فد} 84°.
\par\hangindent=12mm\hangafter=1 7. Lat. cod. \AR{مه} 45′ pro \AR{ٮه} = \AR{يه} 15′; B., H. et S. 15′; L. 35′ (\AR{له}).
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{م} 40′ pro \AR{لـ} 20′.
\par\hspace*{8mm}\textbf{Cephaeus}:
\par\hangindent=12mm\hangafter=1 2. Lat. cod. \AR{يه} 15′ pro \AR{\AbjadZero{}} 0′. — Magnitudo cod. « 4 magna »; sed procul dubio « magna » pertinet ad stellam sequentem, ut Pts., L., S. et Arg. habent.
\par\hangindent=12mm\hangafter=1 3. Long. cod. \AR{صح يج} 68° 13′ pro \AR{يح م} 18° 40′. — Magnitudo cod. 4, sed cfr. adn. praecedentem.
\par\hangindent=12mm\hangafter=1 4. Cod. « media » \AR{المتوسط}; si hoc verum esset, long. 358° 30′, lat. 61° 15′ haberi deberent. Cfr. nr. 10 Bootis. — Long. cod. \AR{يج} 13′ pro \AR{ل} 30′; magnitudo cod. \AR{د} 4 (quod cum « media » conveniret) pro \AR{ه} 5.
\par}
\end{NTab}
\ArHid{248}\begin{NTab}{147}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Bootes} (\textit{al–ghūl} « daemon », sive \textit{ḥāris ash–shamāl} « custos septentrionis »,\\sive \textit{al–baqqār} « bubulcus »).}} & \\ \cline{2-8}
1 & Quae est in humero sinistro. & 180° & 50′ & 49° & 0′ & b & 3 & γ \\
2 & Stella quae est in capite. & 187 & 50 & 53 & 50 & b & 4 magna & β \\
3 & Stella quae est in humero dextero. & 196 & 50 & 48 & 40 & b & 4 magna & δ \\
4 & Stella quae est sub humero sinistro. & 198 & 50 & 46 & \textit{30} & b & 4 magna &  \\
5 & Quae est in poplite dextero, in cingulo et\newline\hspace*{4mm}vinculo. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{191} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ε} \\
6 & Praecedens e duabus quae sunt in cingulo. & 186 & 10 & 42 & 10 & b & 4 magna & ρ \\
7 & Stella quae est in talo dextero. & 196 & 30 & 28 & 0 & b & 3 & ζ \\
8 & Borealis ex tribus quae sunt in crure sini-\newline\hspace*{4mm}stro. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{182} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{η} \\
9 & Media e tribus his. & 181 & 40 & 26 & 30 & b & 4 & τ \\
10 & Stella australis e tribus his. & 182 & 30 & 25 & 0 & b & 4 & υ \\
11 & \textit{as–Simāk ar–rāmiḥ} « praeeminens ha-\newline\hspace*{4mm}stam gerens », quae est inter duo fe-\newline\hspace*{4mm}mora daemonis, extra figuram. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{188} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{α} \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Corona borealis} (\textit{al–fakkah}).}} & \\ \cline{2-8}
1 & Lucida e stellis Coronae. & 205 & 50 & 44 & 30 & b & 2 magna & α \\
2 & Praecedens e stellis Coronae. & 202 & 50 & 46 & 30 & b & 4 magna & β \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Bootes}:
\par\hangindent=12mm\hangafter=1 2. Perperam lat. H. 57° 50′.
\par\hangindent=12mm\hangafter=1 3. Magnitudo cod. ut Pts. et S.; L. 4; Arg. 3.
\par\hangindent=12mm\hangafter=1 4. Pt. et S: « borealior e duabus quae sunt sub humero, in baculo ». — Lat. cod. ut H.; sed probabiliter pro \AR{ل} 30′ restituendum \AR{ى} 10′ ut B., L. et S. — Magnitudo ut B., H, L. et Pts.; S. « 5 magna ». — \Name{Baily}: « I am uncertain whether to designate this star as Flamsteed's 1 or 2 \textit{Coronae Borealis} »; \Name{Schjellerup} p. 65, adn. 1, proponit η Coronae, sed non sine haesitatione.
\par\hangindent=12mm\hangafter=1 5. Fortasse pro \AR{والرباط} « et vinculo » legendum \AR{وهي الرباط} « sive vinculo »; Pt. ὁ ἐπὶ τοῦ δεξιοῦ μηροῦ ἐν τῷ περιζώματι.
\par\hangindent=12mm\hangafter=1 6. Lat. cod. \AR{ل} 30′ pro \AR{ى} 10′; magnitudo ut Pts. et S. (L. sine « magna »).
\par\hangindent=12mm\hangafter=1 7. Long. cod. \AR{قصو} 166° pro \AR{قضو} 196°.
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{قعب ى} 172° 10′ pro \AR{قفب ل} 182° 30′.
\par\hangindent=12mm\hangafter=1 10. Cod. « media »; error ut in nr. 4 Cephei. — Long. cod. \AR{ى} 10′ pro \AR{ل} 30′; magnitudo cod. \AR{ج} 3 pro \AR{د} 4.
\par\hspace*{8mm}\textbf{Corona australis}:
\par\hangindent=12mm\hangafter=1 1. Magnitudo ut L.; sed Pts., S. et Arg. sine « magna ».
\par\hangindent=12mm\hangafter=1 2. Magnitudo ut L. et Arg.; Pts. et S. sine « magna ».
\par}
\end{NTab}
\ArHid{249}\begin{NTab}{148}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Hercules} (\textit{al–ǵāthī} « incumbens genibus »).}} & \\ \cline{2-8}
1 & Qnae est in capite Herculis. & 238° & 50′ & 37° & 30′ & b & 3 & α \\
2 & Quae est in humero dextero prope axillam. & 224 & 50 & 43 & 0 & b & 3 & β \\
3 & Quae est in brachio dextero. & 222 & 50 & 40 & 10 & b & 3 & γ \\
4 & Quae est in humero sinistro. & 237 & 50 & 48 & 0 & b & 3 & δ \\
5 & Quae est in brachio sinistro. & 243 & 10 & 49 & 30 & b & 4 magna & λ \\
6 & Quae est in cubito sinistro. & 248 & 50 & 52 & 0 & b & 4 magna & μ \\
7 & Australis ex tribus quae sunt in carpo si-\newline\hspace*{4mm}nistro. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{252} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ξ} \\
8 & Stella quae est in latere dextero. & 224 & 50 & 50 & 40 & b & 3 magna & ζ \\
9 & Quae est in radice poplitis sinistri. & 232 & 20 & 58 & 30 & b & 3 & c \\
10 & Quae eam sequitur ex tribus in poplite\newline\hspace*{4mm}sinistro. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{237} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{61} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ρ} \\
11 & Quae est in radice poplitis dexteri. & 221 & 50 & 64 & 0 & b & 4 magna & η \\
12 & Quae est in genu dextero. & 206 & 50 & 65 & 30 & b & 4 magna & τ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Lyra} (\textit{an–nasr al–wāqiʿ} « aquila ruens »).}} & \\ \cline{2-8}
1 & Lucida quae est in tiara tenentis lyram\newline\hspace*{4mm}(\textit{lūrah}); ipsaque est \textit{an–nasr} « aquila ». & \raisebox{-1\normalbaselineskip}[0pt][0pt]{268} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{62} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
2 & Borealis e duabus ei propinquis. & 271 & 30 & 62 & 40 & b & 4 magna & ε \\
3 & Australis e duabus iis. & 271 & 30 & 61 & 0 & b & 4 magna & ζ \\
4 & Australis e duabus quae sunt in anteriore\newline\hspace*{4mm}[parte] praecedentis lancis librae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{272} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ν¹} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Hercules}:
\par\hangindent=12mm\hangafter=1 5. Magnitudo ut L. et Pts.; S. et Arg. 5; B. et H. 4.
\par\hangindent=12mm\hangafter=1 6. Magnitudo ut L. et Pts.; S. 4; Arg. 3 parva.
\par\hangindent=12mm\hangafter=1 7. Magnitudo L., Pts. et Arg. 4 magna; B. et H. 4; S. 4.
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{ركز} 227° pro \AR{ركد} 224°. — Lat. cod. ut H.; B. 53° 0′; L. 56° 10′; S. 53° 10′. — Magnitudo ut L. et Arg.; Pts. et S. 3; B. et H. 4.
\par\hangindent=12mm\hangafter=1 9. Long. cod. \AR{رله} 235° pro \AR{رلب} 232°.
\par\hangindent=12mm\hangafter=1 10. Magnitudo ut L. et Pts.; S. et Arg. 4.
\par\hangindent=12mm\hangafter=1 11. Long. cod. \AR{ركج ى} 223° 10′ pro \AR{ركا ن} 221° 50′. — Lat. ut H. (ξδ); sed rectius L., B. et S. 60° 15′ (ξ ιε′). Magnitudo ut L. et Pts.; B., H. et S. 4; Arg. 3.
\par\hspace*{8mm}\textbf{Lyra}:
\par\hangindent=12mm\hangafter=1 1. Mira stellae descriptio; Pt. ὁ λαμπρὸς ἐπὶ τοῦ ὀστράκου καλούμενος λύρα « lucida in testa (testudinis); \textbf{Lyra} « vocata ».
\par\hangindent=12mm\hangafter=1 2. Magnitudo ut Pts. et S.; L. et Arg. 4.
\par\hangindent=12mm\hangafter=1 3. Magnitudo ut Pts. et S.; L. et Arg. 4.
\par\hangindent=12mm\hangafter=1 4. Mira descriptio; Pt.: ὁ νοτιώτερος αὐτῶν (i. e. τῶν ἐν τῷ ζυγώματι προηγουμένων β) « australior earum (i. « e. duarum praecedentium in zygomate lyrae) ».
\par}
\end{NTab}
\ArHid{250}\begin{NTab}{149}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
5 & Australis e duabus quae sunt in anteriore\newline\hspace*{4mm}[parte] posterioris lancis librae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{272°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{λ} \\
6 & Borealis prior e duabus quae sunt in po-\newline\hspace*{4mm}steriore lance librae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{272} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
7 & Borealis posterior e duabus quae sunt in\newline\hspace*{4mm}posteriore lance librae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{276} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Cygnus} (\textit{ad–daǵāǵah} « gallina »).}} & \\ \cline{2-8}
1 & Quae est in rostro. & 284 & 50 & 49 & 20 & b & 3 & β \\
2 & Quae est in medio colli. & 297 & 30 & 54 & 30 & b & 4 & η \\
3 & Quae est in pectore. & 309 & 40 & 57 & 20 & b & 3 & γ \\
4 & Stella lucida quae est in cauda. & 320 & 20 & 60 & 0 & b & 2 & α \\
5 & Stella quae est in cubito alae dexterae. & 300 & 30 & 64 & 40 & b & 3 & δ \\
6 & Media e tribus quae sunt in ala sinistra. & 302 & 20 & 71 & 30 & b & 4 magna & ι² \\
7 & Stella a septentrionibus eius, in extremitate\newline\hspace*{4mm}alae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{297} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{74} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{κ} \\
8 & Quae est in cubito alae sinistrae. & 312 & 0 & 49 & 30 & b & 3 & ε \\
9 & Quae est in pede sinistro. & 321 & 10 & 55 & 10 & b & 4 magna & ν \\
10 & Quae est in genu sinistro. & 325 & 40 & 57 & 0 & b & 4 magna & ξ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Cassiopea} (\textit{dhāt al–kursī} « [mulier] throno praedita »).}} & \\ \cline{2-8}
1 & Quae est in capite. & 19 & 0 & 45 & 20 & b & 3 & ζ \\
2 & Quae est in pectore. & 22 & 0 & 46 & 45 & b & 3 & α \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 5. Pt.: ὁ νοτιώτερος αὐτῶν (i. e. τῶν ἐν τῷ ζυγώματι ἑπομένων β) « australior earum (i. e. duarum sequentium « in zygomate lyrae) ». — Long. cod. ut H.; sed rectius B., L. et S. 275° 10′; qua re fortasse \AR{رعب} 272° error pro \AR{رعه} 275°. — Magnitudo ut L. et Pts. (H. et B. 4); S. et Arg. 5 parva.
\par\hangindent=12mm\hangafter=1 6. Pt.: τῶν ἐν τῷ ζυγώματι προηγουμένων β ὁ βορειότερος « borealior duarum praecedentium in zygomate lyrae ».— Lat. cod. \AR{م} 40′ pro \AR{ى} 10′.
\par\hangindent=12mm\hangafter=1 7. Pt.: τῶν ἐν τῷ ζυγώματι ἑπομένων β ὁ βορειότερος « borealior duarum sequentium in zygomate lyrae ».
\par\hspace*{8mm}\textbf{Cygnus}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{رفز لـ} 287° 20′ pro \AR{رفد ن} 284° 50′, quae reposcit nr. 27 tabulae statuum fixarum ad annum 1211 (fol. 238,r.); Pt. et S. 285° 40′. — Lat. ut L. et S.; B. et H. 49° 0′.
\par\hangindent=12mm\hangafter=1 2. Magnitudo cod. \AR{ج} 3 pro \AR{د} 4; B. et H. 4; L. et Pts. 4 magna; S. 5; Arg. 4 parva.
\par\hangindent=12mm\hangafter=1 6. Lat. cod. \AR{عد ى} 74° 10′ pro \AR{عا ل} 71° 30′. — Magnitudo ut Pts. et L.; S. et Arg. 4.
\par\hangindent=12mm\hangafter=1 8. Cod. \AR{طرف} « extremitate » pro \AR{مرفق} « cubito » (ὁ ἐπὶ τοῦ ἀγκῶνος τῆς ἀριστερᾶς πτέρυγος).
\par\hangindent=12mm\hangafter=1 9. Magnitudo ut Pts. et L.; S. et Arg. 4.
\par\hangindent=12mm\hangafter=1 10. Long. cod. \AR{سكو لـ} 326° 20′ pro \AR{سكه م} 325° 40′. — Magnitudo ut Pts.; L., S. et Arg. 4.
\par\hspace*{8mm}\textbf{Cassiopea}:
\par\hangindent=12mm\hangafter=1 1. Magnitudo B., H. et Arg. 4; Pts., L. et S. 4 magna.
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{نب} 52° pro \AR{كب} 22°.
\par}
\end{NTab}
\ArHid{251}\begin{NTab}{150}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
3 & Quae est a septentrionibus eius, in zona. & 24° & 10′ & 47° & 50′ & b & 4 magna & η \\
4 & Stella quae est in genu. & 31 & 50 & 45 & 30 & b & 3 & δ \\
5 & Stella quae est in medio throni. & 19 & 0 & 51 & 40 & b & 3 & β \\
6 & Quae est supra pedem throni. & 26 & 10 & 52 & 40 & b & 4 parva & κ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Perseus} (\textit{Firsāwus; al–fāris al–mumsik li–ra’s al–ghūl}\\« eques caput daemonis gestans »)}} & \\ \cline{2-8}
1 & Quae est in extremitate manus dexterae\newline\hspace*{4mm}. equitis. & 37 & 50 & 40 & 30 & b & nebulosa & χ \\
2 & Lucida quae est in latere dextero. & 46 & 0 & 30 & 0 & b & 2 & α \\
3 & Quae est in humero dextero. & 43 & 50 & 34 & 30 & b & 3 & γ \\
4 & Posterior ex tribus quae sunt in latere\newline\hspace*{4mm}dextero. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ} \\
5 & Quae est in femore sinistro. & 48 & 0 & 21 & 50 & b & 4 & ν \\
6 & Lucida ex iis quae sunt in capite daemonis. & 40 & 50 & 23 & 0 & b & 2 & β \\
7 & Stella quae est in talo sinistro. & 45 & 20 & 12 & 0 & b & 3 parva & ο \\
8 & Quae eam sequitur, in pede sinistro. & 47 & 30 & 11 & 0 & b & 3 & ζ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Auriga} (\textit{dhū ’l–aʿinnah} « habenas tenens », idemque est \textit{al–ʿannāz al–ǵanūbī}\\« caprarius australis »).}} & \\ \cline{2-8}
1 & Stella quae est in capite aurigae. & 73 & 40 & 30 & 0 & b & 4 & δ \\
2 & Quae est in humero sinistro, et appellatur\newline\hspace*{4mm}\textit{al–ʿanz} « capra ». & \raisebox{-1\normalbaselineskip}[0pt][0pt]{66} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 3. Long. cod. \AR{كج ن} 23° 50′ pro \AR{كد ى} 24° 10′. — Magnitudo ut Arg.; Pts., L et S. 4.
\par\hangindent=12mm\hangafter=1 5. Magnitudo cod. 4 parva; sed hoc manifeste pertinet ad stellam sequentem. Correxi iuxta Pt., S. et Arg.
\par\hangindent=12mm\hangafter=1 6. De magnitudine cfr. nr. 5; cod. « nebulosa » quod ad sequentem stellam pertinet. Correxi iuxta Pts., S. et Arg.; L. 4.
\par\hspace*{8mm}\textbf{Perseus}:
\par\hangindent=12mm\hangafter=1 1. In magnitudine cod. 4 parva, quod pertinet ad praecedentem stellam.
\par\hangindent=12mm\hangafter=1 2 et 3. Numeri magnitudinum in codice inter se permutati.
\par\hangindent=12mm\hangafter=1 4. Magnitudo Pt., S. et Arg. 3; sed emendare non audeo.
\par\hangindent=12mm\hangafter=1 5. Magnitudo cod. \AR{ب} 2 pro \AR{د} 4, ut habent B., S. et Arg.; L. 4 magna; H. 5.
\par\hangindent=12mm\hangafter=1 7. Long. cod. \AR{\AbjadZero{}} 0′ pro \AR{لـ} 20′.
\par\hangindent=12mm\hangafter=1 8. Long. ut B., L. et S.; H. 40′. — Magnitudo ut Arg.; Pts. et S. 3 parva; L. 3 magna.
\par\hspace*{8mm}\textbf{Auriga}:
\par\hangindent=12mm\hangafter=1 1. Magnitudo cod. \AR{ج} 3 pro \AR{د} 4.
\par\hangindent=12mm\hangafter=1 2. Male in textu \AR{العيوق} \textit{al-ʿayyūq} (nomen Arabicum sideris illius) pro \AR{العير} cod. emendare proposui. Le-
\par}
\end{NTab}
\begin{NTab}{151}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
3 & Quae est in humero dextero. & 74° & 0′ & 20° & 0′ & b & 2 & β \\
4 & Stella quae est in malleolo sinistro. & 61 & 0 & 10 & 10 & b & 3 parva & ι \\
5 & Quae est in malleolo dextero. & 66 & 50 & 5 & 0 & b & 3 magna & γ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Ophiuchus} (\textit{al–ḥawwā’ alladhī yamsik al–ḥayyah}\\« psyllus qui serpentem tenet »).}} & \\ \cline{2-8}
1 & Stella quae est in capite psylli. & 246 & 0 & 36 & 0 & b & 3 magna & α \\
2 & Praecedens e duabus quae sunt in humero\newline\hspace*{4mm}dextero. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{249} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
3 & Prima e duabus quae sunt in extremitate\newline\hspace*{4mm}manus sinistrae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{226} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ} \\
4 & Quae eam sequitur in extremitate manus. & 227 & 10 & 16 & 30 & b & 3 & ε \\
5 & Stella quae est in genu dextero. & 242 & 20 & 7 & 30 & b & 3 & η \\
6 & Stella quae est in crure dextero. & 244 & 50 & 2 & 15 & b & 3 magna & 40 Ophi \\
7 & Secunda e quatuor quae sunt in pede. & 245 & 30 & 1 & 30 & b & 4 magna &  \\
8 & Borealis quae est in linea trium borealium. & 233 & 20 & 11 & 50 & b & 3 magna & ζ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Serpens} (\textit{al–ḥayyah allatī yamsik–hā al–ḥawwā’} « serpens quem psyllus tenet »).}} & \\ \cline{2-8}
1 & Quae est in tempore serpentis quem psyllus\newline\hspace*{4mm}tenet. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{215} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
2 & Contigua naribus serpentis. & 212 & 50 & 40 & 0 & b & 4 & ρ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 gendum erat \AR{العنز} \textit{al-ʿanz}, quae est versio nominis Ptolemaici αἴξ, ut cod. ipse praebet in nr. 3 tabulae statuum fixarum ad annum 1211. Cfr. \Name{Ṣūfī}, p. 93.
\par\hangindent=12mm\hangafter=1 5. Long. cod. \AR{صز ى} 67° 10′ pro \AR{صو ن} 66° 50′. — Magnitudo ut L. et Pts.; S. et Arg. 2.
\par\hspace*{8mm}\textbf{Ophiuchus}:
\par\hangindent=12mm\hangafter=1 1. Lat. cod. ut B., L. et S.; H. 36° 30′. — Magnitudo L., Pts. et S. 3; sed Arg. 2.
\par\hangindent=12mm\hangafter=1 2. Magnitudo ut Pts; L. 4 magna; S. 3 parva; Arg. 3.
\par\hangindent=12mm\hangafter=1 4. Magnitudo ut L.; Pts., S et Arg. 3 parva.
\par\hangindent=12mm\hangafter=1 5. Long. cod. \AR{م} 40′ pro \AR{لـ} 20′.
\par\hangindent=12mm\hangafter=1 6. Long. cod. ut L. et S.; minus bene B. et H. 247° 50′. — Magnitudo cod. ut L., sed vix recte; B. et H. 4; Pts. 4 magna; S. 4 parva vel 5 magna; Arg. 5.
\par\hangindent=12mm\hangafter=1 7. Lat. cod. \AR{له} 35′ pro \AR{ل} 30′; male H 4° 30′. — Plaga cod. ut L., codex quidam Graecus, et vetus translatio Arabica (apud \Name{Ṣūfī}, p. 102, adn. 2); sed melius B., H. et S. australis (tunc, iuxta \Name{Baily}, 42 Ophiuchi; iuxta \Name{Schjellerup}, ϑ Ophiuchi).
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{رنج} 253° pro \AR{رلج} 233°. — Magnitudo ut Arg.; L, Pts. et S. 3.
\par\hspace*{8mm}\textbf{Serpens}:
\par\hangindent=12mm\hangafter=1 1. Long. ut B, L. et S.; male H. 212° 30′.
\par}
\end{NTab}
\ArHid{252}\ArHid{253}\begin{NTab}{152}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
3 & Quae est prope initium colli. & 213° & 10′ & 34° & 15′ & b & 3 & β \\
4 & Quae est post vertebram anteriorem colli. & 212 & 50 & 29 & 15 & b & 3 & δ \\
5 & Media e tribus quae sunt post illam ver-\newline\hspace*{4mm}tebram. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{215} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
6 & Stella australis ex iis. & 217 & 30 & 24 & 0 & b & 3 magna & ε \\
7 & Stella australis quae est post femur psylli. & 244 & 50 & 10 & 30 & b & 4 magna & ν \\
8 & Quae sequitur primam e tribus in cauda\newline\hspace*{4mm}serpentis positis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{259} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{η} \\
9 & Quae est in extremitate caudae serpentis. & 269 & 30 & 27 & 0 & b & 4 & θ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Sagitta} (\textit{uwīsṭos} « ὀϊστός » id est \textit{an–naṣl} « cuspis sagittae »).}} & \\ \cline{2-8}
1 & Stella solitaria in sagitta. & 291 & 20 & 39 & 20 & b & 4 & γ \\
2 & Stella quae est in extremitate sagittae. & 284 & 30 & 38 & 40 & b & 5 & β \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Aquila} (\textit{an–nasr aṭ–ṭā’ir} « aquila volans »).}} & \\ \cline{2-8}
1 & Praecedens e duabus quae sunt in humero\newline\hspace*{4mm}sinistro. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{284} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
2 & Quae sequitur stellam in medio capitis, et\newline\hspace*{4mm}est in collo. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{286} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
3 & \textit{an–nasr aṭ–ṭā’ir} « aquila volans », quae\newline\hspace*{4mm}est lucida inter humeros. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{285} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{29} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
4 & Stella borealis propinqua \textit{an–nasr aṭ–ṭā’ir}. & 285 & 50 & 30 & 0 & b & 3 parva & ο \\
5 & Quae est sub \textit{an–nasr}, ab hac longe dis-\newline\hspace*{4mm}sita, in latere Viae lacteae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{273} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ζ} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 3. Lat. cod. \AR{ى} 10′ pro \AR{ٮه} = \AR{يه} 15′.
\par\hangindent=12mm\hangafter=1 4. Lat. cod. \AR{نط} 59° pro \AR{كط} 29°.
\par\hangindent=12mm\hangafter=1 6. Magnitudo L. et Pts. 3; S. et Arg. 3 parva.
\par\hangindent=12mm\hangafter=1 7. Long. cod. \AR{ى} 10′ pro \AR{ن} 50′; lat. cod. \AR{يز} 17° pro \AR{ي} 10°. — Magnitudo L, Pts. et S. 4; Arg. 4 parva.
\par\hangindent=12mm\hangafter=1 8. Minuta lat. ut S.; Pt. 10′.
\par\hspace*{8mm}\textbf{Sagitta}:
\par\hangindent=12mm\hangafter=1 1. Long. ut B., L. et S.; male H. 297° 10′.
\par\hangindent=12mm\hangafter=1 2. Lat. ut S.; L. 38° 45′; B. et H. 37° 40′. Magnitudo cod. \AR{د} 4 pro \AR{ه} 5.
\par\hspace*{8mm}\textbf{Aquila}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{رضد} 294° pro \AR{رفد} 284°.
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{رفد لـ} 284° 20′ pro \AR{رفو \AbjadZero{}} 286° 0′.
\par\hangindent=12mm\hangafter=1 3. Magnitudo cod. \AR{ج} 3 pro \AR{ب} 2.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{رفو ى} 286° 10′ pro \AR{رفه ن} 285° 50′.
\par}
\end{NTab}
\begin{NTab}{153}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Delphinus} (\textit{ad–dulfīn,} sive \textit{aṣ–ṣalīb} « crux »).}} & \\ \cline{2-8}
1 & Praecedens e tribus quae sunt in cauda. & 298 & 50 & 29 & 10 & b & 3 parva & ε \\
2 & Australis praecedens in primo latere. & 299 & 40 & 32 & 0 & b & 3 parva & β \\
3 & Contigua australis quae est in linea fulci-\newline\hspace*{4mm}menti rostri. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{302} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ} \\
4 & Borealis in latere posteriore. & 304 & 40 & 33 & 10 & b & 3 parva & γ \\
5 & Borealis in primo latere. & 301 & 20 & 33 & 50 & b & 3 parva & α \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Equuleus} (\textit{buruṭūmis} « [ἵππου] προτομή », sive \textit{al–faras} « equus »).}} & \\ \cline{2-8}
1 & Prima anterior e duabus quae sunt in ca-\newline\hspace*{4mm}pite \textit{buruṭūmis,} qui est equus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{307} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{obscura} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
2 & Secunda, quae est e duabus his posterior. & 309 & 10 & 20 & 40 & b & obscura & β \\
3 & Praecedens e duabus quae sunt in ore. & 307 & 30 & 25 & 30 & b & obscura & γ \\
4 & Posterior ex iis. & 308 & 50 & 25 & 0 & b & obscura & δ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}[\textbf{Pegasus}].}} & \\ \cline{2-8}
1 & Media ex iis quae sunt in capite Androme-\newline\hspace*{4mm}dae, quae est mulier maritum non ha-\newline\hspace*{4mm}bens. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{358} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2 parva} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{α Andr.} \\
2 & Quae est in dorso equi et in apice eius\newline\hspace*{4mm}humeri. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{353} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Delphinus}:
\par\hangindent=12mm\hangafter=1 3. Pt., S. et \Name{Ulugh Beg}: « australis [duarum] in sequenti latere rhombi » (τῆς ἑπομένης τοῦ ῥόμβου πλευρᾶς ὁ νότιος). — Long. cod. \AR{ى} 10′ pro \AR{ل} 30′; lat cod. \AR{لج} 33° pro \AR{لب} 32°.
\par\hangindent=12mm\hangafter=1 4. Minuta long. ut L. et S.; B. et H. 20′.
\par\hangindent=12mm\hangafter=1 5. Minuta lat. ut B. et L.; H. 20′; S. 15′.
\par\hspace*{8mm}\textbf{Equuleus}:
\par\hangindent=12mm\hangafter=1 1. Male long. H. 307° 50′.
\par\hangindent=12mm\hangafter=1 2. Lat. cod. \AR{كه} 25° pro \AR{ك} 20°.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{\AbjadZero{}} 0′ pro \AR{ن} 50′. — Lat. cod. \AR{ل} 30′ pro \AR{\AbjadZero{}} 0′.
\par\hspace*{8mm}\textbf{Pegasus}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. non amanuensium corruptela pro 359° 0′, quae Pt. et S. praebent, sed Albatenii correctio, [cuius numeri veritati sunt propinquiores quam Ptolemaici. — \textsc{Schiaparelli}].
\par\hangindent=12mm\hangafter=1 2. Pt., S. et \Name{Ulugh Beg}: « quae est in lumbo et in margine alae » (ὁ ἐπὶ τῆς ὀσφύος καὶ ἄκρου τοῦ πτεροῦ); versio Arabica Almagesti, quam al-Battānī prae oculis habuit, voci ἄκρον alterum sensum apicis (\textit{ra’s}) seu cacuminis tribuerat. Cfr. nr. 3 Andromedae.
\par}
\end{NTab}
\ArHid{254}\begin{NTab}{154}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
3 & \textit{Mankib al–faras} « humerus equi », quae\newline\hspace*{4mm}est in humero dextero ubi oritur pes. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{343°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
4 & Quae est inter duos humeros in humero alae. & 337 & 50 & 19 & 40 & b & 2 parva & α \\
5 & Borealis e duabus quae sunt in genu dex-\newline\hspace*{4mm}tero. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{340} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{η} \\
6 & Praecedens e duabus quae sunt in collo. & 330 & 0 & 18 & 0 & b & 3 & ζ \\
7 & Borealis e duabus quae sunt in capite. & 320 & 20 & 16 & 50 & b & 3 & θ \\
8 & Stella quae est in faucibus. & 316 & 30 & 22 & 30 & b & 3 magna & ε \\
9 & Quae est in malleolo dextero. & 334 & 50 & 41 & 10 & b & 4 magna & π² \\
10 & Quae est in genu sinistro. & 328 & 50 & 34 & 15 & b & 4 magna & ι \\
11 & Quae est in malleolo sinistro. & 323 & 30 & 36 & 50 & b & 4 magna & κ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Andromeda} (\textit{Andrūmīdhis,} sive mulier quae maritum non vidit).}} & \\ \cline{2-8}
1 & Quae est inter duos humeros Andromedae. & 6 & 30 & 24 & 30 & b & 3 & δ \\
2 & Australis e tribus quae sunt supra eius\newline\hspace*{4mm}zonam. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
3 & Praecedens extra tres quae sunt in manu\newline\hspace*{4mm}dextera. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{352} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ο} \\
4 & Stella quae est supra pedem sinistrum. & 28 & 0 & 28 & 0 & b & 3 & γ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Triangulum} (\textit{ṭrighānus} « τρίγονος » sive \textit{al–muthallath} « triangulum »).}} & \\ \cline{2-8}
1 & Stella quae est in summitate trianguli. & 22 & 10 & 16 & 30 & b & 3 & α \\
2 & Praecedens e tribus quae sunt in base. & 27 & 10 & 20 & 40 & b & 3 & β \\
3 & Postrema harum trium. & 28 & 0 & 19 & 0 & b & 3 & γ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 7. Lat. cod. \AR{نو} 56° pro \AR{يو} 16°.
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{سمو لج} 346° 33′ pro \AR{سٮو ل} = \AR{سيو ل} 316° 30′. — Magnitudo ut L.; Arg. 2 parva; Pts. et S. 3.
\par\hangindent=12mm\hangafter=1 9. Lat. cod. \AR{كا} 21° pro \AR{ما} 41°. — Magnitudo ut L. et Pts.; S. et Arg. 4.
\par\hangindent=12mm\hangafter=1 10. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Magnitudo ut L. et Pts.; S. et Arg. 4.
\par\hangindent=12mm\hangafter=1 11. Magnitudo ut Pts.; L., S. et Arg. 4.
\par\hspace*{8mm}\textbf{Andromeda}:
\par\hangindent=12mm\hangafter=1 2. Lat. ut L. et S.; B. et H. 25° 20′.
\par\hangindent=12mm\hangafter=1 3. Cod. « quae sunt in eius capite »; fortasse restituendum « quae sunt in apice [eius manus dexterae] »; nam Arabice \textit{ra’s} tam « caput » quam « apicem » significat. Graece ἐν τῷ δεξιῷ ἀκροχειρίῳ « in an- « teriore parte brachii dexteri »; ἄκρον = \textit{ra’s} ut in nr. 2 Pegasi. — Long. cod. \AR{سله} 335’ pro \AR{سنب} 352°.
\par\hspace*{8mm}\textbf{Triangulum}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{فب} 82° pro \AR{كب} 22°.
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{كج} 23° pro \AR{كز} 27°.
\par}
\end{NTab}
\ArHid{255}\begin{NTab}{155}{178mm}{S}{000}
\begin{center}II.\end{center}
\begin{center}Constellationes zodiaci.\end{center}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Aries} (\textit{al–ḥamal}).}} & \\ \cline{2-8}
1 & Praecedens e duabus quae sunt in cornu. & 17° & 50′ & 7° & 20′ & b & 3 parva & γ \\
2 & Posterior e duabus iis. & 18 & 50 & 8 & 20 & b & 3 & β \\
3 & Borealis e duabus quae sunt in ore. & 22 & 10 & 7 & 40 & b & 5 & η \\
4 & Australis e duabus iis. & 22 & 40 & 6 & 0 & b & 5 & θ \\
5 & Stella quae est in collo Arietis. & 17 & 40 & 5 & 30 & b & 5 & ι \\
6 & Quae est in dorso. & 28 & \textit{40} & 6 & 0 & b & 6 & ν \\
7 & Quae est ubi oritur cauda. & 32 & 30 & 4 & 50 & b & 5 & ε \\
8 & Praecedens e tribus quae sunt in cauda. & 35 & 0 & 1 & 40 & b & 4 & δ \\
9 & Media ex iis. & 36 & 30 & 2 & 30 & b & 4 & ζ \\
10 & Postrema ex his tribus. & 38 & 10 & 1 & 50 & b & 4 & τ² \\
11 & Quae est post femur. & 30 & 50 & 1 & 10 & b & 5 & ρ¹ \\
12 & Quae est supra medium femoris. & 29 & 10 & 1 & 30 & austr. & 5 & σ \\
13 & Quae est in dorso pedis posterioris. & 28 & 10 & 5 & 15 & a & 4 \textit{magna} &  \\
 & \multicolumn{7}{l}{\hspace*{4mm}Et ex iis quae non sunt in figura:} & \\
14 & Quae est supra caput. & 21 & \textit{30} & 10 & 0 & b & 3 & α \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Taurus} (\textit{ath–thawr}).}} & \\ \cline{2-8}
1 & Borealis e quatuor quae sunt in sectione\newline\hspace*{4mm}Tauri. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{f}} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Aries}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{يد م} 14° 40′ pro \AR{يز ن} 17° 50′.
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{م} 40′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{لـ} 20′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 6. Long. cod. ut L., sed fortasse pro \AR{م} 40′ sunt \AR{ن} 50′ restituenda, ut B., H. et S. habent.
\par\hangindent=12mm\hangafter=1 7. Lat. cod. \AR{م} 40′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 8. Lat. cod. \AR{ن} 50′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 11. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Minuta lat. ut L. et S.; B. et H. 30′.
\par\hangindent=12mm\hangafter=1 12. Lat. cod. \AR{ى} 10′ pro \AR{ل} 30′.
\par\hangindent=12mm\hangafter=1 13. Magnitudo ut L.; sed Pts. et S. 4, Arg. 5. Probabile est « magnam » pertinere ad stellam sequentem (Pts. et S. 3 magna; Arg. 2). — Iuxta \Name{Baily} est 87 Ceti; iuxta \Name{Delambre} et \Name{Schjellerup} μ Ceti.
\par\hangindent=12mm\hangafter=1 14. Long. ut H; sed probabiliter pro \AR{ل} 30′ restituenda \AR{ن} 50′ ut B., L. et S. habent. — Lat. ut L. et S; B. et H. 10° 30′. — De magnitudine cfr. nr. 13.
\par\hspace*{8mm}\textbf{Taurus}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{لو} 36° pro \AR{لز} 37°.
\par}
\end{NTab}
\ArHid{256}\begin{NTab}{156}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
2 & Secunda ex iis quatuor, quae sequitur. & 37° & 10′ & 7° & 15′ & a & 4 & \textit{s} \\
3 & Australis ex quatuor iis, quae sunt in se-\newline\hspace*{4mm}ctione. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ο} \\
4 & Stella quae est in pectore Tauri. & 44 & 50 & 8 & 0 & a & 3 & λ \\
5 & Quae est in humero dextero. & 40 & 50 & 9 & 30 & a & 5 & \textit{e} \\
6 & Quae est in vultu in naso, et est e stellis\newline\hspace*{4mm}\textit{ad–dabarān} appellatis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
7 & Quae est inter hanc stellam et oculum bo-\newline\hspace*{4mm}realem. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ¹} \\
8 & Aldebaran (\textit{ad–dabarān} « sequens »), quae\newline\hspace*{4mm}est in oculo et sub cornu australi. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
9 & Quae est inter primam stellarum \textit{ad–daba-\newline\hspace*{4mm}rān} et oculum australem. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{θ¹} \\
10 & Sequens hanc, in oculo boreali. & 53 & 0 & 3 & 0 & a & 3 & ε \\
11 & Quae est in initio cornus, prope aurem au-\newline\hspace*{4mm}stralem. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{i}} \\
12 & Quae est in medio cornu, ex duabus quae\newline\hspace*{4mm}sunt in cornu australi. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{61} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{m}} \\
13 & Quae est in initio cornus borealis. & 56 & 50 & 4 & 0 & a & 4 & τ \\
14 & Quae est in extremitate cornus australis. & 68 & 50 & 2 & 30 & a & 3 & ζ \\
15 & Quae est in extremitate cornus borealis et\newline\hspace*{4mm}in pede Aurigae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{66} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{لو ن} 36° 50′ pro \AR{لز ى} 37° 10′.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{مو ل} 46° 30′ pro \AR{مد ن} 44° 50′.
\par\hangindent=12mm\hangafter=1 5. Long. et lat. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Magnitudo \AR{د} 4 pro \AR{ه} 5.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{\AbjadZero{}} 0′ pro \AR{ى} 10′.
\par\hangindent=12mm\hangafter=1 7. Lat. cod. \AR{ا} 1° pro \AR{د} 4°.
\par\hangindent=12mm\hangafter=1 8. Pt.: ὁ λαμπρὸς τῶν ὑάδων ἐπὶ τοῦ νοτίου ὀφθαλμοῦ ὑπόκιρρος « lucida Hyadum in oculo australi; subrufa ». Quae al-Battānī habet « et sub cornu » falsa sunt; fortasse versio Arabica Almagesti, qua ille usus est, pro ὑπόκιρρος « subrufa » in textu ὑπὸ κέρατος « sub cornu » legerat. Cfr. quae \Name{Ṣūfī} p. 37 de Albatenio narrat, et quae in adn. \textit{d} ad cap. LI dixi.
\par\hangindent=12mm\hangafter=1 9. Cod. « et alterum oculum australem ».
\par\hangindent=12mm\hangafter=1 10. Long. B., H. et S. 54°; sed L. 53° ut al-Battānī [quod veritatem magis appropinquat. \textsc{Schiaparelli}]. — Magnitudo cod. \AR{د} 4 pro \AR{ج} 3; L. 3; Pts. et S. 3 parva; Arg. 4 magna.
\par\hangindent=12mm\hangafter=1 11. Long. cod. \AR{نز} 57° pro \AR{نح} 58°. — Male H. lat. 0° 15′. — Magnitudo ut S.; Pt. 4.
\par\hangindent=12mm\hangafter=1 13. Latitudo falsa, sed e Graeco exemplari proveniens (δ 4° pro δ′ $\tfrac{1^\circ}{4}$), nam etiam apud L. et S.; S. autem addit: « latitudo, iuxta quod in Caelo conspicitur, debet esse 0° 0′ ». Vera Ptolemaei lectio 0° 15′, ut B. et H. praebent. De plaga \Name{Baily} dicit: « All the copies have the latitude \textit{south}, except L., where « it is described as \textit{north}, and which appears to be the most correct ».
\par\hangindent=12mm\hangafter=1 14. Lat. cod. \AR{ن} 50′ pro \AR{ل} 30′.
\par\hangindent=12mm\hangafter=1 15. Lat. cod. ut B., L. et S.; nam eadem est quae nr. 5 Aurigae; H. 6°. — Perperam magnitudo cod. « 3 « nebulosa ».
\par}
\end{NTab}
\ArHid{257}\begin{NTab}{157}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
16 & Borealis e Pleiadibus (\textit{ath–thurayyā}), quae\newline\hspace*{4mm}est in linea anteriore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} &  \\
17 & Australis e Pleiadibus, quae est in extremi-\newline\hspace*{4mm}tate lateris anterioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} &  \\
18 & Parva posterior quae est in posteriore la-\newline\hspace*{4mm}tere Pleiadum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} &  \\
19 & Parva exterior in parte boreali Pleiadum. & 44 & 50 & 5 & 0 & b & 4 &  \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Gemini} (\textit{at–taw’amāni}).}} & \\ \cline{2-8}
1 & Quae est in capite Gemini anterioris. & 94 & 30 & 9 & 30 & b & 2 & α \\
2 & Quae est in capite Gemini posterioris. & 97 & 50 & 6 & 15 & b & 2 & β \\
3 & Quae est ante pedem Gemini anterioris. & 77 & 40 & 1 & 30 & a & 4 magna & η \\
4 & Quae est in extremitate pedis Gemini an-\newline\hspace*{4mm}terioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{81} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ν} \\
5 & Quae est in extremitate pedis sinistri Ge-\newline\hspace*{4mm}mini posterioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{83} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
6 & Quae est in extremitate pedis dexteri Ge-\newline\hspace*{4mm}mini posterioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{85} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ξ} \\
7 & Quae est in sinistro genu Gemini poste-\newline\hspace*{4mm}rioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{89} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{40}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ζ} \\
8 & Quae est in media flexura dextera huius\newline\hspace*{4mm}Gemini. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{92} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{50}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{λ} \\
9 & Quae est in latere sinistro huius Gemini. & 92 & \textit{50} & 0 & 30 & a & 3 & δ \\
10 & Quae est in genu sinistro Gemini ante-\newline\hspace*{4mm}rioris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{84} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ε} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 16. Lat. cod. \AR{ه} 5° pro \AR{د} 4°. — Magnitudo cod. 3 nebulosa.
\par\hangindent=12mm\hangafter=1 17. Long. ut B.; H., L. et S. 40′. — Magnitudo cod. 4 nebulosa.
\par\hangindent=12mm\hangafter=1 18. Lat. ut S. et nonnulli codices Graeci; L. 5° 20′; B. et H. 3° 40′. — Magnitudo cod. 3 nebulosa.
\par\hangindent=12mm\hangafter=1 19. Magnitudo cod. 4 nebulosa.
\par\hspace*{8mm}\textbf{Gemini}:
\par\hangindent=12mm\hangafter=1 1. Lat. cod. \AR{لـ} 20′ pro \AR{ل} 30′; B., H. et S. 9° 30′; L. 9° 40′.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{قا} 101° pro \AR{فا} 81°. — Magnitudo ut Pts.; L. 4; S. 3 parva.
\par\hangindent=12mm\hangafter=1 5. Long. cod. \AR{قج} 103° pro \AR{فج} 83°.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{قه} 105° pro \AR{فه} 85°; male H. 82°.
\par\hangindent=12mm\hangafter=1 7. Long. cod. \AR{قط} 109° pro \AR{فط} 89°; minuta incerta sunt, nam B. et H. 25′, S. 10′, L. 20′.
\par\hangindent=12mm\hangafter=1 8. Long. cod. ut trium codicum Graecorum; B., H., L. et S. 92° 30′. — Lat. ut L. et S.; B. et H. 6° 10′.
\par\hangindent=12mm\hangafter=1 9. Long ut S.; sed pro \AR{ن} 50′ fortasse \AR{ل} 30′ restituenda, quae B., H. et L. praebent.
\par\hangindent=12mm\hangafter=1 10. Long. cod. \AR{قد} 104° pro \AR{فد} 84°. — Lat. cod. \AR{ى} 10′ pro \AR{ل} 30′. — Magnitudo L. 3; Pts. et S. 3 parva; Arg. 4 magna.
\par}
\end{NTab}
\ArHid{258}\begin{NTab}{158}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Cancer} (\textit{as–saraṭān}).}} & \\ \cline{2-8}
1 & Medium praesepis, nebulosa quae est in pe-\newline\hspace*{4mm}ctore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{111°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{40}′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{nebulosa} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ε} \\
2 & Borealis e duabus quae sunt prope quadri-\newline\hspace*{4mm}laterum nebulosum in tenebris. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{108} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{η} \\
3 & Australis e duabus iis, et appellantur qua-\newline\hspace*{4mm}drilaterum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{109} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{θ} \\
4 & Quae est in chela boreal Cancri. & 109 & 30 & 11 & 50 & b & 4 magna & ι \\
5 & Quae est in chela australi. & 117 & 40 & 5 & 30 & a & 4 & α \\
6 & Quae est in extremitate pedis posterioris\newline\hspace*{4mm}australis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{108} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
7 & Quae est in extremitate pedis posterioris\newline\hspace*{4mm}borealis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{103} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{μ²} \\
8 & \textit{Australis e duabus quas memoravimus.} & \textit{108} & \textit{20} & \textit{7} & \textit{30} & \textit{a} & \textit{4 magna} & β \\
9 & Borealis e duabus quae sunt prope nebu-\newline\hspace*{4mm}losam, et appellantur « duo asini » (\textit{al–\newline\hspace*{4mm}–ḥimārāni}). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{111} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{γ} \\
10 & Australis e duabus iis. & 112 & 30 & 0 & 10 & a & 4 & δ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Leo} (\textit{al–asad}).}} & \\ \cline{2-8}
1 & Stella quae est in extremitate narium. & 119 & 30 & 10 & 0 & b & 4 & κ \\
2 & Borealis e duabus quae sunt in capite. & 125 & 30 & 12 & 0 & b & 3 & μ \\
3 & Media e tribus quae sunt in collo. & 133 & 20 & 8 & 30 & b & 2 & γ \\
4 & Praecedens, eaque borealis, e tribus quae\newline\hspace*{4mm}sunt in collo. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{131} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ζ} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Cancer}:
\par\hangindent=12mm\hangafter=1 1. Lat. ut L.; sed fortasse \AR{م} 40′ error cod pro \AR{لـ} 20′ quae B., H. et S. praebent.
\par\hangindent=12mm\hangafter=1 2. Rectius Pt. et S.: τοῦ περὶ τὸ νεφέλιον τετραπλεύρου τῶν προηγουμένων β ὁ βορειότατος « borealior duarum « praecedentium quadrilateri [quod est] circa nebulosam ». — Long. cod. \AR{قيا} 111° pro \AR{قح} 108°.
\par\hangindent=12mm\hangafter=1 3. Long. cod. \AR{قيب} 112° pro \AR{قط} 109°.
\par\hangindent=12mm\hangafter=1 4. Magnitudo L., Pts., S. et Arg. 4, sine « magna ».
\par\hangindent=12mm\hangafter=1 5. Long. cod. \AR{قيا} 111° pro \AR{قيز} 117°.
\par\hangindent=12mm\hangafter=1 6. Plaga cod. « borealis »; sed cfr. nr. 8. — Magnitudo cod. \AR{ه} 5 pro \AR{د} 4; L. et Arg. 4 magna; Pts. et S. 4 (cfr. nr. 8).
\par\hangindent=12mm\hangafter=1 7. Magnitudo cod. \AR{د} 4 pro \AR{ه} 5; ergo permutatio cum praecedenti.
\par\hangindent=12mm\hangafter=1 8. Est eadem stella quae sub nr. 6.
\par\hangindent=12mm\hangafter=1 9. Long. ut B., L. et S.; male H. 114° 10′. — Magnitudo ut L. et Pts.; S. 4; Arg. 4 parva.
\par\hspace*{8mm}\textbf{Leo}:
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{\AbjadZero{}} 0′ pro \AR{ل} 30′.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{قله} 135° pro \AR{قلا} 131°. Magnitudo \AR{د} pro \AR{ـحـ} = \AR{ـجـ} 3.
\par}
\end{NTab}
\ArHid{259}\begin{NTab}{159}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
5 & Australis ex his tribus quae sunt in collo. & 131° & 50′ & 4° & 30′ & b & 3 & η \\
6 & \textit{Qalb al–asad} « cor Leonis », et vocatur\newline\hspace*{4mm}etiam \textit{al–malakī} (?) « regia ». & \raisebox{-1\normalbaselineskip}[0pt][0pt]{134} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
7 & Praecedens e duabus quae sunt in dorso. & 142 & 30 & 12 & 15 & b & 5 & \textit{b} \\
8 & Stella quae hanc sequitur. & 145 & 20 & 13 & 40 & b & 2 parva & δ \\
9 & Quae est in femore posteriore. & 151 & 30 & 5 & 50 & b & 3 & ι \\
10 & Secunda quae etiam est in femore posteriore. & 152 & 50 & 1 & 15 & b & 4 & σ \\
11 & Quae etiam est in medio femoris posterioris. & 158 & 40 & 3 & 0 & a & 5 & υ \\
12 & \textit{aṣ–Ṣarfah} « conversio », stella quae est\newline\hspace*{4mm}in extremitate caudae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{155} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
13 & Borealis e duabus quae sunt in postica parte\newline\hspace*{4mm}Leonis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{145} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{71 Leo.} \\
14 & Australis e duabus iis. & 147 & 30 & 9 & 40 & b & 3 & θ \\
15 & Stella quae est in dextero genu. & 128 & 30 & 0 & 0 & 0 & 5 & ψ \\
 & \multicolumn{7}{c||}{Stellae Comae, quae non sunt in figura Leonis:} & \\
16 & Prima earum \textit{Bulūqāmos} « πλόκαμος (co-\newline\hspace*{4mm}ma) », quae est stella inter caudam Leo-\newline\hspace*{4mm}nis et \textit{as–Simāk ar–rāmiḥ} (α Bootis). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{156} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{\textit{15}} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{conspicua} &  \\
17 & Praecedens magna quae est in crinibus ple-\newline\hspace*{4mm}xis et vocatur \textit{ʿurf al–asad} « iuba\newline\hspace*{4mm}Leonis ». & \raisebox{-2\normalbaselineskip}[0pt][0pt]{155} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{obscura} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{4 Comae} \\
18 & Stella quae eam sequitur in crinibus plexis. & 159 & 40 & 25 & 30 & b & obscura & 21 Comae \\
 & \multicolumn{7}{c||}{Hae tres appellantur \textit{adh–dhawā’ib} « comae ».} & \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 6. Cod. \AR{الماكن} \textit{al-mākin} « potestatem habens »; sed nomen mihi aliunde ignotum, qua re puto ab amanuensibus esse corruptum e notissimo \AR{الملكى} \textit{al–malakī} « [stella] regia » i. e. βασιλ΄σκος, Regulus. — Long. cod. est quam ipse al-Battānī observaverat (cfr. t. I, p. 124, cap. LI); Pt. et S 133° 40′.
\par\hangindent=12mm\hangafter=1 7. Magnitudo ut L. et Pts.; S. 5 magna; Arg. 4 parva; B. et H. 6.
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{قمد} 144° pro \AR{قمه} 145°. — Magnitudo cod. \AR{د} 4 pro \AR{ٮ} = \AR{ب} 2; Arg. 2 parva, ut cod.; L., Pts. et S. 2.
\par\hangindent=12mm\hangafter=1 9. Long. cod. \AR{قنب} 152° pro \AR{قنا} 151°. — Lat. cod. \AR{د} 4° pro \AR{ه} 5°.
\par\hangindent=12mm\hangafter=1 11. Lat. ut L. et S.; H. 3° 10′; B. 3° 12′.
\par\hangindent=12mm\hangafter=1 12. Long. cod. \AR{قنه} 155° pro \AR{قند} 154°. — Lat. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 13. Lat. cod. ut L.; B. et H. 10′; S. 20′. — \Name{Schjellerup} 72 Leonis, aliam stellam considerans.
\par\hangindent=12mm\hangafter=1 15. Long. cod. \AR{لـ} 20′ pro \AR{ل} 30′.
\par\hangindent=12mm\hangafter=1 16. Magnitudo in cod. definitur \AR{مشهور} « conspicua, nota, celebris, vulgata »; L. « luminosa »; versio Trapezuntii (1), e Graeco exemplari facta, « splendida »; e contra B et H. ἀμαυρός « obscura ». \Name{Ṣūfī}, qui eam quintae magnitudinis existimat, p. 154 ait eandem Ptolemaeum ex « obscuris » fecisse. — Lat. cod. paulo differt a Pt. et S. (30° 0′). — \Name{Baily}: « I cannot identify this star. ..... The lati- « tude accords with 31 Comae Berenices; but the longitude differs as much as 8° ». Iuxta \Name{Schjellerup} est Fl. 15 Comae.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) \Name{Claudii Ptolemaei Pheludiensis Alexandrini} \textit{Almagestum, seu magnae constructionis mathematicae opus plane divinum, Latina donatum lingua ab Georgio Trapezuntio}, Venetiis 1528.}
\end{NTab}
\ArHid{260}\begin{NTab}{160}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Virgo} (\textit{al–ʿadhrā’} « virgo » sive \textit{as–sunbulah} « spica »).}} & \\ \cline{2-8}
1 & Australis e duabus quae sunt in capite Vir-\newline\hspace*{4mm}ginis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{157°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ν} \\
2 & Borealis e duabus iis. & 158 & 10 & 5 & 40 & b & 5 & ξ \\
3 & Quae est in dorso prope alam sinistram. & 160 & 10 & 0 & 10 & b & 3 & β \\
4 & Praecedens e quatuor quae sunt in ala si-\newline\hspace*{4mm}nistra. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{169} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{η} \\
5 & Stella quae hanc sequitur. & 174 & 20 & 2 & 50 & b & 3 & γ \\
6 & Quae est in latere dextero sub mammis. & 175 & 30 & 8 & 30 & b & 3 & δ \\
7 & Postrema ex his quatuor memoratis. & 182 & 10 & 1 & 40 & b & 4 & θ \\
8 & Quae est in extremitate pedis sinistri. & 201 & 10 & 0 & 30 & b & 4 & λ \\
9 & Quae est in extremitate pedis dexteri bo-\newline\hspace*{4mm}realis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{203} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{μ} \\
10 & Quae est in cursu caudae vestis. & 197 & 50 & 7 & 30 & b & 4 & ι \\
11 & Quae est e tribus in ala boreali, [appel-\newline\hspace*{4mm}lata] \textit{al–mutaqaddim li-’l-qaṭāf} « pro-\newline\hspace*{4mm}« cedens ad vindemiandum ». & \raisebox{-2\normalbaselineskip}[0pt][0pt]{173} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{ε} \\
12 & Lucida quae est in extremitate manus sini-\newline\hspace*{4mm}strae, et appellatur \textit{as-sunbulah} « spica »\newline\hspace*{4mm}sive \textit{as–simāk al–aʿzal} « praeeminens\newline\hspace*{4mm}« inermis ». & \raisebox{-3\normalbaselineskip}[0pt][0pt]{187} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{α} \\
13 & Quae est in zona et nate dextera. & 186 & 0 & 8 & 40 & b & 3 & ζ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Virgo}:
\par\hangindent=12mm\hangafter=1 1. Long. ut L. et S.; minus bene B. et H. 156° 30′. — Male H. lat. 1° 15′.
\par\hangindent=12mm\hangafter=1 2. Lat. cod. \AR{ى} 10′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 3. In cod. lat. 1° 10′ ex permutatione cum lat. stellae sequentis.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{قصا} 161° pro \AR{قصط} 169°. — Lat. cod. 0° 10′; cfr. nr. 3. — Magnitudo cod. \AR{د} 4 pro \AR{ـحـ} = \AR{ـجـ} 3.
\par\hangindent=12mm\hangafter=1 5. Long. cod. \AR{قعب} 172° pro \AR{قعد} 174°.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{قعب} 172° pro \AR{قعه} 175°.
\par\hangindent=12mm\hangafter=1 7. Long. cod. \AR{قعب} 172° pro \AR{قفب} 182°.
\par\hangindent=12mm\hangafter=1 9. Cod.: « Borealis quae est in extremitate pedis dexteri ». — Male H. long. 203° 30′, et lat. 0° 50′. — Magnitudo ut L. et Arg.; Pts. et S. 4 magna; B. et H. 3.
\par\hangindent=12mm\hangafter=1 10. Long. ut L. et S.; B. et H. 197° 30′.
\par\hangindent=12mm\hangafter=1 11. Long. cod. \AR{رج} 203° pro \AR{قعج} 173°. — Lat. cod. \AR{ل} 30′ pro \AR{ى} 10′, ut L. et S.; B. et H. 16° 0′. — Magnitudo ut L. et S.; Pts. 3 parva; Arg. 3 magna; male B. et H. 5.
\par\hangindent=12mm\hangafter=1 12. Long. cod. \AR{رز ل} 207° 30′ pro \AR{قفز ن} 187° 50′. — Plaga cod.: borealis (e litterarum permutatione cum stella sequenti).
\par\hangindent=12mm\hangafter=1 13. Long. cod. \AR{رو} 206° pro \AR{قفو} 186°. — Plaga cod.: australis (e permutatione cum plaga praecedentis stellae).
\par}
\end{NTab}
\begin{NTab}{161}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Libra} (\textit{al–mīzān}).}} & \\ \cline{2-8}
1 & Stella lucida e stellis lancis australis. & 209° & 10′ & 2° & 0′ & b & 2 & α \\
2 & Obscura a septentrionibus huius stellae. & 208 & 10 & 2 & 30 & b & 5 & μ \\
3 & Lucida ex iis quae sunt in extremitate lan-\newline\hspace*{4mm}cis borealis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{213} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
4 & Media ex iis quae sunt in lance australi. & 215 & 10 & 1 & 40 & a & 4 & ι¹ \\
5 & Stella hanc praecedens. & 212 & 30 & 1 & 15 & b & 4 & ν¹ \\
6 & Stella media in lance boreali. & 219 & 0 & 4 & 45 & b & 4 & γ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Scorpius} (\textit{al–ʿaqrab}).}} & \\ \cline{2-8}
1 & Borealis e tribus quae sunt inter oculos. & 227 & 40 & 1 & 20 & b & 3 & β \\
2 & Media ex his tribus. & 226 & 50 & 1 & 40 & a & 3 & δ \\
3 & Australis ex his tribus. & 226 & 50 & 5 & 0 & a & 3 & π \\
4 & Praecedens e tribus lucidis quae sunt in\newline\hspace*{4mm}pectore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{231} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{σ} \\
5 & \textit{Qalb al–ʿaqrab} « cor Scorpii », earum me-\newline\hspace*{4mm}dia, rubra. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{233} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
6 & Posterior ex his tribus. & 235 & 40 & 5 & 30 & a & 3 & τ \\
7 & Quae hanc sequitur in prima vertebra. & 239 & 40 & 11 & 0 & a & 3 & ε \\
8 & Quae est in secunda vertebra. & 240 & 0 & 15 & 0 & a & 3 & μ \\
9 & Borealis duplae quae est in tertia vertebra. & 241 & 10 & 18 & 40 & a & 4 & ζ¹ \\
10 & Quae eam sequitur in quarta vertebra. & 244 & 20 & 19 & 30 & a & 3 & η \\
11 & Eas sequens in quinta vertebra. & 249 & 20 & 18 & 50 & a & 3 & θ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Libra}:
\par\hangindent=12mm\hangafter=1 1. Lat. cod. inserviit quoque ad supputanda elementa nr. 45 tabulae statuum fixarum ad annum 1211; Pt. et S. 0° 40′.
\par\hangindent=12mm\hangafter=1 3. Long. cod. \AR{ه} 5′ pro \AR{لـ} 20′. — Lat. cod. confirmatur elementis nr. 46 tabulae statuum fixarum ad annum 1211; B., H. et S. 8° 50′; L. 8° 30′.
\par\hangindent=12mm\hangafter=1 4. Plaga cod.: borealis.
\par\hangindent=12mm\hangafter=1 5. Cod.: « sequens ».
\par\hspace*{8mm}\textbf{Scorpius}:
\par\hangindent=12mm\hangafter=1 1. Minuta long. cod. incerta; t. I, p. 124, cap. LI, ait se eam in 227° 45′ (Plato 20′) observavisse, quod comparatione cum Menelai longitudine confirmatur (cfr. I, 124, adn. 6). At Pt. et S. 227° 30′.
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Lat. cod. \AR{لـ} 20′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 3. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 5 Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{ل} 30′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 9. Cod.: « dupla borealis ..... »; Pt.: τοῦ ἐν τῷ τρίτῳ σπονδύλῳ διπλοῦ ὁ βόρειος.
\par\hangindent=12mm\hangafter=1 10. Long. cod. \AR{رمه} 245° pro \AR{رمد} 244°. — Magnitudo cod. \AR{د} 4 pro \AR{ـحـ} = \AR{ـجـ} 3.
\par}
\end{NTab}
\ArHid{261}\begin{NTab}{162}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
12 & Quae eas sequitur in sexta vertebra. & 251° & 40′ & 16° & 40′ & a & 3 & ι \\
13 & Quae est in septima vertebra prope acu-\newline\hspace*{4mm}leum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{250} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ϰ} \\
14 & Posterior e duabus quae sunt in aculeo. & 248 & 40 & 13 & 20 & a & 3 & λ \\
15 & Praecedens e duabus iis. & 248 & 10 & 13 & 30 & a & \textit{4} & υ \\
 & \multicolumn{7}{l}{\hspace*{4mm}Et ex iis quae non sunt in figura:} & \\
16 & Borealis nebulosa quae aculeum sequitur. & 252 & 20 & 13 & 15 & a & nebulosa &  \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Sagittarius} (\textit{ar–rāmī} « iaculator » sive \textit{al–qaws} « arcus » et \textit{as–sahm}\\« sagitta » simul).}} & \\ \cline{2-8}
1 & Stella quae est in cuspide sagittae. & 255 & 40 & 6 & 20 & a & 3 & γ \\
2 & Quae est in initio manus sinistrae. & 258 & 50 & 6 & 30 & a & 3 & δ \\
3 & Quae est in parte australi arcus. & 259 & 10 & 10 & 50 & a & 3 & ε \\
4 & Australis e duabus quae sunt in parte bo-\newline\hspace*{4mm}reali arcus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{260} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{λ} \\
5 & Borealis e duabus iis, in extremitate arcus. & 257 & 50 & 2 & 50 & b & 3 & μ \\
6 & Quae est in humero Sagittarii. & 266 & 30 & 3 & 10 & a & 3 & σ \\
7 & Quae est ante hanc in sagitta. & 264 & 10 & 3 & 45 & a & 4 \textit{parva} & φ \\
8 & Dupla nebulosa quae est in oculo Sagittarii. & 266 & 20 & 0 & 45 & b & nebulosa & ν² \\
9 & Quae est in malleolo anteriore sinistro. & 268 & \textit{50} & 23 & 0 & a & 3 & β \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 15. Magnitudo cod. \AR{ـجـ} 3 pro \AR{د} 4; Pt. et Arg. 4; S. 3 parva.
\par\hangindent=12mm\hangafter=1 16. Long. cod. \AR{\AbjadZero{}} 0′ pro \AR{لـ} 20′. — Lat. cod. \AR{لـ} 20′ pro \AR{يه} 15′.
\par\hspace*{8mm}\textbf{Sagittarius}:
\par\hangindent=12mm\hangafter=1 1. Male H. long. 260° 40′. — Magnitudo cod.: « 3 nebulosa ».
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 3. Lat. ut B., L. et S.; male H. 20° 20′. — Magnitudo cod. \AR{د} 4 pro \AR{ـحـ} = \AR{ـجـ} 3.
\par\hangindent=12mm\hangafter=1 6. Cod. plagam et magnitudinem cum nr. 8 permutavit (\textit{b}; nebulosa).
\par\hangindent=12mm\hangafter=1 7. Minuta lat. discrepant a B. et H. (30′), atque a L. et S. (50′). — Plaga cod. borealis. — Magnitudo « 4 parva » error videtur; L. 4; Pts., S. et Arg. 4 magna.
\par\hangindent=12mm\hangafter=1 8. Magnitudo cod. 3, e confusione cum nr. 6.
\par\hangindent=12mm\hangafter=1 9. Minuta long. in cod. \AR{ل} 30′ pro \AR{ن} 50′; correxi secundum Pt. et S., sed nescio an recte. Nam etiam in catalogi Albateniani exemplari quod \Name{Ṣūfī} prae oculis habuit minuta 30′ erant; qua re \Name{Ṣūfī}, p. 30, maligne et procul dubio iniuria dicit: « Il [i. e. al-Battānī] dit ensuite qu’il a observé les étoiles du « Sagittaire (1), et qu’il a trouvé l’étoile située sur le jarret de la jambe gauche de devant, dans « 28° 30′ du Sagittaire. Il apporte aussi dans son livre qu’il a trouvé, au temps de son observation, « que l’addition à faire à chaque étoile rapportée dans l’\textit{al-madjistī}, était de 11° 10′. Or, d’après ce « qu’il a dit sur l’addition à faire à chaque étoile, cette étoile devait être dans 28° 50′ du Sagittaire; « puisque son lieu rapporté dans l’\textit{al-madjistī} est dans 17° 40′, d’où il suit qu’il en a retranché 20
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) Falsum est; id nullo loco al–Battānī narrat.}
\end{NTab}
\ArHid{262}\begin{NTab}{163}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
10 & Media, in humero, e tribus quae sunt in\newline\hspace*{4mm}dorso. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{268°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{τ} \\
11 & Sequens quae est sub axilla et est proxima\newline\hspace*{4mm}mediae ex iis quae sunt in dorso. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{267} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ζ} \\
12 & Quae est in genu sinistro. & 268 & 10 & 18 & 0 & a & 3 & α \\
13 & Quae est in malleolo pedis anterioris. & 257 & 50 & 13 & 0 & a & 3 & η \\
14 & Quae est in femore sinistro. & 278 & 30 & 13 & 30 & a & 3 & θ \\
15 & Quae est in crure dextero posteriore. & \textit{277} & \textit{30} & 20 & 10 & a & 3 & ι \\
16 & Borealis e quatuor quae sunt in initio cau-\newline\hspace*{4mm}dae; et dicitur \textit{ʿurqūb ar–rāmī} « mal-\newline\hspace*{4mm}leolus Sagittarii » [sic!]. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{274} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{ω} \\
17 & Quae eam sequitur in latere boreali. & 280 & 0 & 4 & 50 & a & 5 & A \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Capricornus} (\textit{al–ǵady} « haedus »).}} & \\ \cline{2-8}
1 & Praecedens e tribus quae sunt in cornu po-\newline\hspace*{4mm}steriore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{288} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α¹} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 « pour faire croire qu’il a observé cette étoile (1). La preuve qu’il ne l’a ni observée ni connue, « et qu’elle n’a pas été plus connue des autres astronomes, depuis que l’on a composé des tables, « fait des sphères et dessiné dessus les étoiles, c’est qu’ils ont marqué dans leurs livres et sur leurs « sphères cette étoile comme de la deuxième grandeur, tandis qu’elle est des moindres de la qua- « trième ». Sed magnitudo cod. 3, quod verum est; B., H., L. et Pts. 2; fortasse Albatenii emendatio, ut in nr. 12.
\par\hangindent=12mm\hangafter=1 10. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Magnitudo cod. \AR{ـجـ} 3 fortasse Albatenii emendatio; L., Pts., S. et Arg. 4 magna.
\par\hangindent=12mm\hangafter=1 12. Magnitudo 3 videtur ab al-Battānī ipso provenire; \Name{Ṣūfī} p. 30: « Il a aussi trouvé dans l’\textit{al-madjistī} « que l’étoile au genou de la même jambe de devant était des petites de la deuxième grandeur, et « néanmoins il l’a marquée de la troisième. C’est l’étoile qui se trouve très-près de la 6ᵉ étoile de « la Couronne, parce qu’elles ont la même longitude; l’étoile du genou est seulement plus méridio- « nale de 50′. Elles sont toutes les deux de la quatrième grandeur. Peut-être les traducteurs ou les « copistes ont-ils marqué la grandeur de ces deux étoiles par un \AR{د} \textit{dâl}, qu’un copiste a pris pour « un \AR{ب} \textit{bâ}, et ainsi les a marqué de la deuxième grandeur ». Tamen non amanuenses, sed Ptolemaeus ipse erraverat et stellam duxerat secundae magnitudinis; L. 2 parva.
\par\hangindent=12mm\hangafter=1 13. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 15. Long. cod. incerta; B. et H. 274° 0′; L. 277° 50′; S. 278° 0′.
\par\hangindent=12mm\hangafter=1 16. \textit{ʿUrqūb ar-rāmī} « malleolus Sagittarii » apud reliquos Arabes est β Sagittarii, scilicet nr. 9 Albatenii. — Long. cod. est quae, iuxta B. et H., ad nr. 15 pertineret; lat. et magnitudo quoque valde a Ptolemaicis differunt. Exspectandum erat: long. 278° 30′ (L. 279° 50′, S. 278° 50′), lat. 4° 50′, magnitudo 5. Sed numeris falsis codicis al–Battānī supputavit elementa nr. 48 tabulae statuum fixarum ad annum 1211.
\par\hangindent=12mm\hangafter=1 17. Long. cod. \AR{لـ} 20′ pro \AR{\AbjadZero{}} 0′.
\par\hspace*{8mm}\textbf{Capricornus}:
\par\hangindent=12mm\hangafter=1 1. Cod. « praecedens », sed rectius « borealis ».
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) Sed cfr. quae dixi in adn. \textit{e} ad LI caput.}
\end{NTab}
\ArHid{263}\begin{NTab}{164}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
2 & Media e tribus his. & 288° & 50′ & 6° & 40′ & b & 6 & ν \\
3 & Australis ex his tribus memoratis. & 288 & 30 & 5 & 0 & b & 3 & β \\
4 & Australis e tribus quae sunt in ore. & 290 & 10 & 0 & 45 & b & 6 & ο \\
5 & Praecedens duarum reliquarum ex tribus\newline\hspace*{4mm}quae sunt in ore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{289} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{π} \\
6 & Tertia stella quae eas duas sequitur in ore. & 290 & 0 & 1 & 30 & b & 6 & ρ \\
7 & Quae est sub genu dextero. & 292 & 0 & 6 & 30 & a & 4 & ψ \\
8 & Quae est in genu sinistro. & 292 & 50 & 8 & 40 & a & 4 & ω \\
9 & Praecedens ex duabus sibi invicem proximis\newline\hspace*{4mm}quae sunt in ventre. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{301} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ζ} \\
10 & Stella hanc sequens in ventre. & 301 & 30 & 6 & 0 & a & 5 &  \\
11 & Praecedens e duabus quae sunt prope\newline\hspace*{4mm}caudam. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{305} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
12 & Stella quae eam sequitur. & 307 & 30 & 2 & 0 & a & 3 & δ \\
13 & Australis e tribus his reliquis. & 309 & 50 & 0 & 0 & 0 & 5 & μ \\
14 & Media e tribus iis. & 308 & 50 & 2 & 50 & b & 5 & λ \\
15 & Borealis ex iis quae sunt in extremitate\newline\hspace*{4mm}caudae. & 309 & 50 & 4 & 20 & b & 5 & \textit{c}¹ \\
16 & Praecedens e duabus quae sunt in spina dorsi. & 304 & 30 & 4 & 45 & a & 4 & ε \\
17 & Praecedens e duabus quae sunt in dorso. & 297 & 50 & 0 & 0 & a & 4 & θ \\
18 & Australis e quatuor quae sunt in parte bo-\newline\hspace*{4mm}reali caudae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{303} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{μ} \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Aquarius} (\textit{as–sāqī} « aquator » sive \textit{ad–dalw} « situla »).}} & \\ \cline{2-8}
1 & Stella quae est in capitê Aquarii. & 311 & 30 & 15 & 45 & b & 5 & \textit{d} \\
2 & Lucida e duabus quae sunt in humero\newline\hspace*{4mm}dextero. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{317} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 4. Lat. cod. \AR{مه مه} 45° 45′ pro \AR{\AbjadZero{} مه} 0° 45′.
\par\hangindent=12mm\hangafter=1 7. Male lat. H. 6° 20′. — Plaga cod. borealis.
\par\hangindent=12mm\hangafter=1 10. Iuxta \Name{Delambre} et \Name{Schjellerup} \textit{b} Capricorni; iuxta \Name{Baily} Fl. 35 Capricorni.
\par\hangindent=12mm\hangafter=1 11. Long. cod. \AR{سط} 309°, quod in scriptura Arabico-maghrebina facile oritur ex \AR{سه} 305°. Hunc numerum igitur recepi, qui etiam cum observationibus hodiernis, \Name{Schiaparelli} teste, melius quam alii congruit. B., L. et S. 306°; H. 303°. — Lat. cod. \AR{ل} 30′ pro \AR{ى} 10′.
\par\hangindent=12mm\hangafter=1 12-14. Numeri cod. sine erroribus, sed nomina stellarum inter se commutata. Nam duodecima stella in cod. est: « Praecedens e quatuor quae sunt in parte boreali caudae », quod est sidus in hoc catalogo Albateniano omissum; item cod. nomen stellae 14 loco 13, 15 loco 14, 12 loco 15 ponit, et 13 omittit. — In long. nr. 13 male H. 301° 50′.
\par\hangindent=12mm\hangafter=1 18. Est mera repetitio nr. 13, mutata long. iuxta falsam lectionem quam etiam H. praebet. — Lat. cod. \AR{ج} 3° pro \AR{\AbjadZero{}} 0°. — Magnitudo cod. \AR{د} 4 pro \AR{ه} 5.
\par\hspace*{8mm}\textbf{Aquarius}:
\par\hangindent=12mm\hangafter=1 1. Lat. cod. \AR{ه} 5° pro \AR{يه} 15°.
\par}
\end{NTab}
\ArHid{264}\begin{NTab}{165}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
3 & Obscura quae est sub ea. & 316° & 20′ & 9° & 40′ & b & 5 & ο \\
4 & Quae est in humero sinistro. & 307 & 40 & 8 & 50 & b & 3 & β \\
5 & Stella sequens e tribus quae sunt in manu\newline\hspace*{4mm}sinistra. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{298} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ν} \\
6 & Media e tribus his. & 297 & 20 & 8 & 0 & b & 4 & μ \\
7 & Praecedens ex his tribus. & 295 & 50 & 8 & 40 & b & 3 & ε \\
8 & Quae est in brachio dextero. & 320 & 40 & 8 & 45 & b & 3 & γ \\
9 & Borealis e tribus quae sunt in extremitate\newline\hspace*{4mm}manus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{322} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{π} \\
10 & Praecedens e duabus australibus reliquis. & 323 & 10 & 9 & 0 & b & 3 & ζ \\
11 & Stella hanc sequens. & 324 & 30 & 8 & 30 & b & 3 & η \\
12 & Australis e duabus quae sunt in crure dextero. & 322 & 50 & 7 & 30 & a & 3 & δ \\
13 & Praecedens e quinque quae sunt in loco exi-\newline\hspace*{4mm}tus aquae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{326} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} &  \\
14 & Quae eam sequitur ad austrum. & 326 & 0 & 0 & 10 & b & 4 & λ \\
15 & Quae hanc sequitur post ansam. & 328 & 50 & 1 & 10 & a & 4 & \textit{h}¹ \\
16 & Quae eam etiam sequitur. & 331 & 10 & 0 & 30 & a & 4 & φ \\
17 & Australis ex iis quae sunt in ansa. & 331 & 40 & 1 & 40 & a & 4 & χ \\
18 & Postrema earum quae sunt in loco finis\newline\hspace*{4mm}aquae, et appellatur \textit{fam al–ḥūt al–ǵa-\newline\hspace*{4mm}nūbī} « os piscis australis ». & \raisebox{-2\normalbaselineskip}[0pt][0pt]{318} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{α Piscis Austr.} \\
19 & Borealis e duabus quae sunt ab austro stel-\newline\hspace*{4mm}larum ansae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{330} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ψ¹} \\
20 & Praecedens e duabus sibi invicem proximis\newline\hspace*{4mm}quae sunt in crure [dextero]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{322}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{50}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{30}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{3}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{θ} \\
21 & Quae est in nate dextera Aquarii. & 319 & 50 & 0 & 50 & a & 5 & σ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 3. Lat. cod. \AR{ن} 50′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{لـ} 20′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 5. Cod. « sequens tres .....», omissa scilicet particula \AR{من} « ex ».
\par\hangindent=12mm\hangafter=1 7. Lat. cod. \AR{لـ} 20′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 8. Cod. \AR{فخذ} « femore » pro \AR{عضد} « brachio ». — Lat. cod. \AR{ر} 7′ pro \AR{مه} 45′.
\par\hangindent=12mm\hangafter=1 9. Cod. \AR{ذنبه} « caudae » pro \AR{يده} « manus ».
\par\hangindent=12mm\hangafter=1 12. Plaga cod. borealis.
\par\hangindent=12mm\hangafter=1 13. \Name{Baily}: « This star is probably [Flamsteed] 67 Aquarii; but the longitude should be increased nearly « 2° ». Item \Name{Schjellerup}: Fl. 67.
\par\hangindent=12mm\hangafter=1 15. Lat. ut B. et H.; L. et S. 1° 0′.
\par\hangindent=12mm\hangafter=1 16. Long. cod. \AR{م} 40′ pro \AR{ى} 10′. — Lat. cod. \AR{ـجـ \AbjadZero{}} 3° 0′ pro \AR{\AbjadZero{} ل} 0° 30′.
\par\hangindent=12mm\hangafter=1 18. Lat cod. ut B.; male H., L. et S. 23° 0′ (ϰγ pro ϰγ′).
\par\hangindent=12mm\hangafter=1 20. Plaga excepta, numeri omnes falsi; ad nr. 12 pertinent. Veri erant: 317° 20′, 3° 0′, b, 4.
\par\hangindent=12mm\hangafter=1 21. Intra nr. 20 et 21 cod. perperam denuo stellam 19 inserit. — Lat. cod. 3° 20′, e confusione cum lat. stellae 19 falso in cod. repetitae. — Magnitudo cod. ut L.; Pts. 4; S. 4 parva; Arg. 5 magna.
\par}
\end{NTab}
\ArHid{265}\begin{NTab}{166}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
22 & Media e tribus quae sunt in prima curva-\newline\hspace*{4mm}tura ansae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{333°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A²} \\
23 & Prima e tribus quae sunt in secunda cur-\newline\hspace*{4mm}vatura ansae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{323} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{c}¹} \\
24 & Australis e duabus quae sunt in nate sinistra. & 312 & 50 & 1 & 40 & a & 4 & ι \\
25 & Media e tribus aliis quae sunt in prima\newline\hspace*{4mm}curvatura ansae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{328} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{b}²} \\
26 & Borealis e duabus quae sunt in crure sini-\newline\hspace*{4mm}stro sub genu. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{319} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{g}¹} \\
 & \multicolumn{7}{l}{\hspace*{4mm}Et ex iis quae non sunt in figura:} & \\
27 & Praecedens e tribus quae sequuntur ansam\newline\hspace*{4mm}amphorae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{337} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2 Ceti.} \\
28 & Borealis e duabus reliquis. & 340 & 50 & 14 & 40 & a & 4 magna & 6 Ceti. \\
29 & Stella eas sequens post ansam amphorae. & 340 & 10 & 18 & 15 & a & 4 magna & 7 Ceti. \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Pisces} (\textit{as–samakatāni} « duo pisces »).}} & \\ \cline{2-8}
1 & Quae est in ore Piscis anterioris sive au-\newline\hspace*{4mm}stralis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{332} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
2 & Australis e duabus quae sunt in capite hu-\newline\hspace*{4mm}ius Piscis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{335} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
3 & Borealis e duabus his quae sunt in capite. & 337 & 10 & 9 & 20 & b & 4 & \textit{b} \\
4 & Praecedens e duabus quae sunt in dorso. & 339 & 20 & 9 & 30 & b & 4 & θ \\
5 & Secunda e duabus quae sunt in dorso. & 341 & 50 & 7 & 30 & b & 4 & ι \\
6 & Praecedens e duabus quae sunt in ventre\newline\hspace*{4mm}Piscis australis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{337} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ϰ} \\
7 & Posterior e duabus iis. & 340 & 50 & 3 & 30 & b & 4 & λ \\
8 & Quae est in cauda huius Piscis. & 347 & 10 & 6 & 20 & b & 4 & ω \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 22. Long. cod. \AR{\AbjadZero{}} 0′ pro \AR{لـ} 20′ (B., H. et S.); L. 50′. — Plaga cod. borealis. — Magnitudo cod. \AR{د} 4 pro \AR{ه} 5.
\par\hangindent=12mm\hangafter=1 23. Gradus long. cod. \AR{سكح} 328° pro \AR{سكج} 323°; minuta long. ut B., H. et S.; L. 5′. — Lat. ut B. et H.; L. et S. 14° 50′.
\par\hangindent=12mm\hangafter=1 24. Long. cod. \AR{سير} 317° pro \AR{سيب} 312°. — Lat. cod. \AR{يا} 11° pro \AR{ا} 1°.
\par\hangindent=12mm\hangafter=1 26. Plaga cod. borealis ut L.
\par\hangindent=12mm\hangafter=1 27. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Magnitudo cod. \AR{ب} 2 pro \AR{د} 4; L. 4; Pts. et S. 4 magna; Arg. 4 parva.
\par\hangindent=12mm\hangafter=1 28 et 29. Magnitudo ut Pts. et S.; L. 4; Arg. 5 magna.
\par\hspace*{8mm}\textbf{Pisces}:
\par\hangindent=12mm\hangafter=1 1. Magnitudo ut Pts. et L.; S. 4; Arg. 5 magna.
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{سلد} 334° pro \AR{سله} 335°. — Magnitudo cod. \AR{ـجـ} 3 pro \AR{د} 4.
\par\hangindent=12mm\hangafter=1 5. Lat. cod. \AR{لـ} 20° pro \AR{ر} 7°.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{سم} 340° pro \AR{سلر} 337°; fortasse e confusione cum sequenti stella. — Lat. cod. \AR{ـجـ} 3° pro \AR{د} 4°.
\par\hangindent=12mm\hangafter=1 7. Long. cod. \AR{سمٮ} 342° vel \AR{سمر} 347° pro \AR{سم} 340°.
\par}
\end{NTab}
\ArHid{266}\begin{NTab}{167}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
9 & Praecedens ex iis quae sunt in cauda in\newline\hspace*{4mm}filo lini. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{352°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{d}} \\
10 & Quae hanc sequitur. & 354 & 10 & 3 & 45 & b & 6 & Fl. 51. \\
11 & Praecedens e tribus lucidis quae sunt post\newline\hspace*{4mm}eas quarum praecessit mentio. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{358} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ} \\
12 & Media ex iis. & 1 & 40 & 1 & 10 & b & 4 & ε \\
13 & Quae hanc sequitur, e tribus. & 4 & 10 & 6 & 0 & a & 4 & ζ \\
14 & Borealis e duabus proximis quae sunt in\newline\hspace*{4mm}\textit{ansa}. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{e}} \\
15 & Australis e duabus iis. & 4 & 30 & 5 & 0 & a & 6 & \textit{f} \\
16 & Media e tribus quae sunt post \textit{ansam}. & 9 & 30 & 4 & 40 & a & 4 & ν \\
17 & Quae est in nodo duorum filorum lini. & 13 & 40 & 8 & 30 & a & 3 & α \\
18 & Praecedens a septentrionibus nodi. & 11 & 40 & 1 & 20 & b & 4 & ο \\
19 & Media e tribus quae sunt in nodo. & 11 & 50 & 5 & 20 & b & 3 & η \\
20 & Borealis e duabus quae sunt in ore Piscis\newline\hspace*{4mm}borealis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{13} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{g}} \\
21 & Borealis e tribus quae sunt in extremi-\newline\hspace*{4mm}tate caudae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ρ} \\
22 & Praecedens e tribus quae sunt in spina dorsi\newline\hspace*{4mm}huius Piscis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ψ¹} \\
23 & Media ex iis. & 7 & 50 & 13 & 0 & b & 4 & ψ² \\
24 & Postrema ex his tribus. & 8 & 50 & 12 & 0 & b & 4 & ψ³ \\
25 & Borealis e duabus quae sunt in ventre. & 13 & 20 & 17 & 0 & b & 4 & υ \\
26 & Australis e duabus iis. & 11 & 0 & 15 & 20 & b & 4 & φ \\
27 & Quae est in spina posteriore prope cau-\newline\hspace*{4mm}dam. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{b} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{χ} \\
28 & Et ex iis quae sunt fere sub quadrila-\newline\hspace*{4mm}tero. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{342} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{Fl. 27.} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 9. Pt.: « Prima ex iis quae sunt in filo lini, [incipiendo] a cauda » (τῶν κατὰ τὸν λίνον αὐτοῦ ὁ πρῶτος ἀπὸ τῆς οὐρᾶς). Sed etiam L.: « prima stellarum quae sunt in cauda »; pro ἀπὸ legerunt ἐπί.
\par\hangindent=12mm\hangafter=1 10. Long. cod. \AR{سنه} 355° pro \AR{سند} 354°. — Magnitudo cod. \AR{ه} 5 pro \AR{و} 6.
\par\hangindent=12mm\hangafter=1 12. Long. ut L.; B., H. et S. 1° 20′.
\par\hangindent=12mm\hangafter=1 13. Lat. ut H. et S.; L. 1° 20′; sed rectius B. 0° 10′ (ϛ′ $\tfrac{1^\circ}{6}$ pro ϛ 6°). — Plaga cod. borealis.
\par\hangindent=12mm\hangafter=1 14. « Ansa » error, ut in nr. 16, pro « voluta (seu curvatura) lini » καμπή. — Plaga cod. borealis.
\par\hangindent=12mm\hangafter=1 15. Plaga cod. borealis.
\par\hangindent=12mm\hangafter=1 16. Plaga cod. borealis.
\par\hangindent=12mm\hangafter=1 18. Lat. ut S.; L. 5° 20′; B. et H. 1° 40′. — Plaga ut L. et S; B. et H. australis.
\par\hangindent=12mm\hangafter=1 23. Lat. ut L. et S.; B. et H. 13° 15′ — Magnitudo cod. \AR{ـجـ} 3 pro \AR{د} 4.
\par\hangindent=12mm\hangafter=1 25. Male long. H. 12° 50′. — Magnitudo cod. \AR{و} 6 pro \AR{د} 4.
\par\hangindent=12mm\hangafter=1 28. Long. cod. \AR{سنب مو} 352° 46′ pro \AR{سمب لـ} 342° 20′.
\par}
\end{NTab}
\ArHid{267}\begin{NTab}{168}{178mm}{S}{000}
\begin{center}III.\end{center}
\begin{center}Constellationes ab austro zodiaci.\end{center}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Cetus} (\textit{qīṭos} « ϰῆτος » sive \textit{sabuʿ al–baḥr} « bellua marina »).}} & \\ \cline{2-8}
1 & Quae est in extremitate nasi. & 28° & 50′ & 7° & 45′ & a & 4 & λ \\
2 & Postrema e tribus quae sunt in gutture\newline\hspace*{4mm}in extremitate maxillae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
3 & Media ex iis, in medio oris. & 23 & 50 & 11 & 30 & a & 3 & γ \\
4 & Praecedens e tribus quae sunt in barba. & 21 & 40 & 14 & 0 & a & 3 & δ \\
5 & Quae est in fronte supra oculum. & \textit{21} & \textit{20} & 8 & 10 & a & 4 & ν \\
6 & Australis lateris posterioris. & 18 & 10 & 27 & 30 & a & 3 & π \\
7 & Media e tribus quae sunt in corpore. & 3 & 10 & 25 & 20 & a & 3 & τ \\
8 & Borealis ex his tribus. & 6 & 10 & 20 & 0 & a & 3 & ζ \\
9 & Posterior e duabus quae sunt in cauda. & 0 & 50 & 15 & 20 & a & 3 & θ \\
10 & Anterior e duabus iis. & 356 & 10 & 15 & 40 & a & 3 & η \\
11 & Borealis quae est in latere anteriore. & 350 & 30 & 13 & 0 & a & 5 magna &  \\
12 & Borealis prope duas quae sunt in extremi-\newline\hspace*{4mm}tate caudae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{345} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3 parva} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ι} \\
13 & Australis quae est in extremitate caudae. & 346 & 50 & 20 & 20 & a & 3 magna & β \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Orion} (\textit{al–ǵabbār} « gigas »).}} & \\ \cline{2-8}
1 & Nebulosa quae est in capite. & 68 & 10 & 16 & 30 & a & nebulosa & λ \\
2 & Lucida quae est supra humerum dexterum,\newline\hspace*{4mm}et appellatur \textit{mankib al–ǵawzā’} « hu-\newline\hspace*{4mm}« merus \textit{al–ǵawzā’} ». & \raisebox{-2\normalbaselineskip}[0pt][0pt]{73} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1 parva} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{α} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Cetus}:
\par\hangindent=12mm\hangafter=1 1. Magnitudo cod. \AR{ـجـ} 3 pro \AR{د} 4.
\par\hangindent=12mm\hangafter=1 4. Male lat. H. 14° 15′.
\par\hangindent=12mm\hangafter=1 5. Long. B. 21° 30′; H. 22° 20′ (quod, \Name{Schiaparelli} teste, verius est); L. 21° 50′; S. 20° 30′. — Lat. cod. \AR{مه} 45′ pro \AR{ى} 10′.
\par\hangindent=12mm\hangafter=1 9. Lat. ut L. et S.; B. et H. 15° 40′.
\par\hangindent=12mm\hangafter=1 10. Long. cod. \AR{سمو} 346° pro \AR{سنو} 356°. — Lat. cod. \AR{ل} 30′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 11. Magnitudo ut Pts.; L. 5; S. 5 parva vel 6 magna; Arg. 6. — \Name{Baily}: « I cannot identify this star of « the quadrilateral figure, alluded to by Ptolemy: in fact, the figure itself is not easily recognised, « so as to correspond with the description ».
\par\hangindent=12mm\hangafter=1 12. Magnitudo cod. 3 magna, perperam enim in sequenti stella « parvam » pro « magna » scripsit. Pts., S. et Arg 3 parva; L. 3.
\par\hangindent=12mm\hangafter=1 13. Long. cod. \AR{سمه} 345° pro \AR{سمو} 346°. — Lat. cod. \AR{م} 40′ pro \AR{لـ} 20′. — Magnitudo cod. 4 parva (cfr. nr. 12); Pts., L. et S. 3 magna; Arg. 2.
\par}
\end{NTab}
\ArHid{268}\begin{NTab}{169}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
3 & Quae est in humero sinistro. & 65° & 10′ & 17° & 30′ & a & 2 parva & γ \\
4 & Stella sub hac quae est in humero sinistro. & 66 & 10 & 18 & 0 & a & 4 parva & A \\
5 & Quae est in cubito dextero. & 75 & 30 & 14 & 30 & a & 4 & μ \\
6 & Borealis ex novem quae sunt in pelle manu\newline\hspace*{4mm}sinistra gestata. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{61} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{Fl. 15.} \\
7 & Sexta earum, in parte boreali. & 56 & 0 & 15 & 50 & a & 3 & π¹ \\
8 & Septima, quae est post hanc in parte boreali. & 56 & 0 & 17 & 10 & a & 3 & π³ \\
9 & Octava, quae est post eam in parte boreali. & 56 & 30 & 20 & 20 & a & 3 & π⁵ \\
10 & Nona ex iis quae sunt in pelle, ipsaque est\newline\hspace*{4mm}in parte australi et vocatur \textit{al–miǵlad}\newline\hspace*{4mm}« flagellum ». & \raisebox{-2\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{π⁶} \\
11 & Praecedens e tribus quae sunt in zona. & 66 & 30 & 24 & 10 & a & 2 & δ \\
12 & Media ex iis. & 68 & 30 & 24 & 50 & a & 2 & ε \\
13 & Postrema e tribus quae sunt in zona. & 69 & 20 & 25 & 40 & a & 2 & ζ \\
14 & Quae est prope capulum ensis. & 65 & 0 & 25 & 50 & a & 3 & η \\
15 & Borealis ex tribus collectis quae sunt prope\newline\hspace*{4mm}cuspidem ensis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{67} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{c}} \\
16 & Media ex his tribus. & 67 & 50 & 29 & 10 & a & 3 parva & θ² \\
17 & Praecedens et australis ex his tribus. & 67 & 50 & 29 & 50 & a & 3 & ι \\
18 & Lucida quae est in extremitate pedis sinistri\newline\hspace*{4mm}et appellatur \textit{riǵl al–ǵawzā’} « pes \textit{al–}\newline\hspace*{4mm}« \textit{–ǵawzā’} ». & \raisebox{-2\normalbaselineskip}[0pt][0pt]{61} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{β} \\
19 & Stella a septentrionibus huius, supra mal-\newline\hspace*{4mm}leolum. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{62} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{τ} \\
20 & Externa sub talo sinistro. & 64 & 30 & 31 & 10 & a & 4 & \textit{e} \\
21 & Quae est sub genu dextero posteriore. & 71 & 20 & 33 & 30 & a & 3 magna & ϰ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Orion}:
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{لـ} 20′ pro \AR{ى} 10′. — Lat. cod \AR{ح} 8° pro \AR{يح} 18°.
\par\hangindent=12mm\hangafter=1 5. Male H. lat. 14° 20′.
\par\hangindent=12mm\hangafter=1 9. Lat. cod. \AR{كا} 21° pro \AR{ك} 20°.
\par\hangindent=12mm\hangafter=1 10. Nomen \textit{al-miǵlad} mihi aliunde ignotum et ex coniectura restitutum cod. \AR{المحله}. — Lat. cod. \AR{كط} 29° pro \AR{كا} 21°. — Magnitudo ut B., L et Pts.; H. 2; S. 4; Arg. 5 magna.
\par\hangindent=12mm\hangafter=1 12. Lat. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 13. Magnitudo ut B., Pts., S. et Arg.; H. et L. 3.
\par\hangindent=12mm\hangafter=1 15. Long. cod. \AR{ن} 50′ pro \AR{م} 40′. — Gradus lat. cod. \AR{لـ} 20° pro \AR{كح} 28°; minuta lat. ut L. et S; B. et H. 20′.
\par\hangindent=12mm\hangafter=1 16. Long. ut B., L. et S.; male H. 64° 30′. — Minuta lat. ut B. et S.; H. 0′; L. 40′.
\par\hangindent=12mm\hangafter=1 17. Long. ut S.; Pt. 68° 10′.
\par\hangindent=12mm\hangafter=1 18. Long. ut B. et S.; male H. 62° 0′, L. 60° 20′.
\par\hangindent=12mm\hangafter=1 19. Magnitudo L., Pts. et S. 4 magna; Arg. 4.
\par\hangindent=12mm\hangafter=1 21. Magnitudo ut Arg.; L. 3; Pts. et S. 3 parva.
\par}
\end{NTab}
\ArHid{269}\begin{NTab}{170}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Eridanus} (\textit{an–nahr} « fluvius »).}} & \\ \cline{2-8}
1 & Quae est in extremitate pedis Orionis et in\newline\hspace*{4mm}initio fluvii. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{59°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{λ} \\
2 & Lucida magna, quae est ultima stellarum\newline\hspace*{4mm}fluvii. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{θ} \\
3 & Sequens ex quatuor quae sunt in intervallo\newline\hspace*{4mm}[ulteriore]. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
4 & Tertia ante mediam. & 35 & 20 & 28 & 50 & a & 3 & δ \\
5 & Anterior ex quatuor. & 33 & 10 & 28 & 0 & a & 3 & ε \\
6 & Postrema ex quatuor. & 28 & 20 & 25 & 30 & a & 3 & ζ \\
7 & Tertia quae est ante hanc quartam. & 23 & 20 & 23 & 30 & a & 3 & η \\
8 & Quae est in curvatura fluvii et in fine pe-\newline\hspace*{4mm}ctoris Ceti. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{τ¹} \\
9 & Borealis quae est in latere anteriore ex\newline\hspace*{4mm}quatuor quae sunt in trapezio (?). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{41} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{τ⁶} \\
10 & Postrema ex his quatuor. & 35 & 50 & 43 & 20 & a & 4 & τ⁹ \\
11 & Posterior e duabus quae sunt post curva-\newline\hspace*{4mm}turam et appellatur \AR{التربه}. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{υ⁵} \\
12 & Postrema e tribus quae sunt post has duas. & 29 & 0 & 53 & 0 & a & 4 & υ³ \\
13 & Borealis e duabus inter se oppositis. & 45 & 20 & 53 & 20 & a & 4 & υ⁶ \\
14 & Australis e duabus iis. & 46 & 10 & 51 & 45 & a & 4 & υ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Eridanus}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{صط} 69° pro \AR{نط} 59°. — Lat. cod. \AR{ل} 30° pro \AR{لا} 31°. — Magnitudo L., Pts, S. et Arg. 4 (sine « magna »).
\par\hangindent=12mm\hangafter=1 2. Long. ut B., L. et S.; H. incertus utrum 18° 50′ an 358° 40′. — Lat. cod. \AR{لج} 33° pro \AR{نج} 53°. — \Name{Baily}, cui \Name{Schiaparelli} assentit, iure dicit: « Most of the commentators on Ptolemy’s catalogue have « supposed this star to be \textit{Achernar} (1): but neither the longitude nor latitude of any of the copies « will agree with the position of that star; and moreover \textit{Achernar} was not visible at Alexandria. « The magnitude has probably changed since Ptolemy’s time ». Est ϑ Eridani, 225 Lacaille.
\par\hangindent=12mm\hangafter=1 3. Cod. « sequens quatuor ..... », omissa particula \AR{من} « ex ». — Lat. ut B., L. et S; H. 33° 10′.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{ل} 30′ pro \AR{لـ} 20′.
\par\hangindent=12mm\hangafter=1 7. Lat. ut quidam codices Graeci; L. et S 23° 50′; B. et H. 24° 30′.
\par\hangindent=12mm\hangafter=1 9. Cod. \AR{في الجوزا} quod non intelligo; fortasse \AR{في الجواز} « in vado »? Pt. ἐν τραπεζίῳ.
\par\hangindent=12mm\hangafter=1 11. Nomen cod. \textit{at-turbah} significat « tumulum, sepulchrum »; sed lectio procul dubio falsa. L. « beemum ».
\par\hangindent=12mm\hangafter=1 12. Minuta lat. ut B., L. et S; H. 10′.
\par\hangindent=12mm\hangafter=1 13. Gradus lat. cod. \AR{صج} 63° pro \AR{نج} 53°, quos H. et S. habent; sed vera lectio est 50° 20′ ut apud B. et L., atque ut e descriptione Ptolemaica patet.
\par\hangindent=12mm\hangafter=1 14. Lat. cod. \AR{ن} 50′ pro \AR{مه} 45′.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) I. e. α Eridani. Ita etiam \Name{Schjellerup}.}
\end{NTab}
\ArHid{270}\begin{NTab}{171}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Lepus} (\textit{al–arnab}).}} & \\ \cline{2-8}
1 & Borealis in latere anteriore ex quatuor quae\newline\hspace*{4mm}sunt in \textit{dorso}. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{60°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{30}′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ι} \\
2 & Borealis in latere posteriore ex iis. & 62 & 30 & 35 & 40 & a & 5 & ν \\
3 & [Australis ex iis in latere anteriore]. & 61 & 0 & 36 & 30 & a & 5 & ϰ \\
4 & Quae est in mento. & 60 & 20 & 39 & 15 & a & 4 magna & μ \\
5 & Quae est ante extremitatem pedis anterio-\newline\hspace*{4mm}ris sinistri. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ε} \\
6 & Quae est in medio corporis. & 67 & 0 & 41 & 30 & a & 3 & α \\
7 & Quae est sub ventre. & 65 & 30 & 44 & 20 & a & 3 & β \\
8 & Borealis e duabus quae sunt in pedibus po-\newline\hspace*{4mm}sterioribus. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{72} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ} \\
9 & Australis e duabus iis. & 70 & 10 & 45 & 50 & a & 4 magna & γ \\
10 & Quae est in dorso. & 71 & 10 & 38 & 20 & a & 4 magna & ζ \\
11 & Quae est in extremitate caudae. & 73 & 50 & 38 & 10 & a & 4 magna & η \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Canis maior} (\textit{al–kalb}).}} & \\ \cline{2-8}
1 & Stella quae est in auribus. & 90 & 50 & 35 & 0 & a & 4 & θ \\
2 & Quae est in capite. & 92 & 30 & 36 & 30 & a & 5 & μ \\
3 & Lucida quae est in ore Canis et vocatur\newline\hspace*{4mm}\textit{ash–shiʿrā al–yamāniyyah}. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{88} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
4 & Quae est in extremitate pedis anterioris. & 82 & 10 & 41 & 20 & a & 3 & β \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hspace*{8mm}\textbf{Lepus}:
\par\hangindent=12mm\hangafter=1 1. « In dorso » falsum est; Pt. ceterique « in auribus ». — Minuta long. cod. fortasse falsa; L. et S. 50′; B. et H. 10′.
\par\hangindent=12mm\hangafter=1 3. In columna nominum siderum scriba hanc stellam praetergressus est, sed eius numeros in columnis reliquis servavit. Unde factum est ut numeri reliquarum stellarum Leporis et priorum quinque Canis maioris non stellis suis sed stellis sequentibus convenirent. Ut veram congruentiam demum restitueret, insulsus scriba in columna nominum, inter quintam et sextam stellam Canis maioris falso inseruit: « Quae est in initio femoris dexteri ». Lacuna ita impleta, numeri et stellae sequentes inter se conveniunt. Textum Arabicum ut in cod. est edidi; in versione formam genuinam restitui.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{صا} 61° pro \AR{صز} 67°.
\par\hangindent=12mm\hangafter=1 7. Long. ut S.; B., H. et L. 66° 0′. — Lat. cod. \AR{ن} 50′ pro \AR{لـ} 20′; male H. 41° 20′.
\par\hangindent=12mm\hangafter=1 9. Lat. cod. \AR{مه} 45′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 10. Lat. cod. \AR{م} 40′ pro \AR{لـ} 20′.
\par\hspace*{8mm}\textbf{Canis maior}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′. — De quinque prioribus stellis cfr. quae dixi ad nr. 3 Leporis.
\par\hangindent=12mm\hangafter=1 3. Long. cod. \AR{قح} 108° pro \AR{فح} 88°. — Lat. cod. \AR{نط} 59° pro \AR{لط} 39°.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{قب} 102° pro \AR{فب} 82°.
\par}
\end{NTab}
\ArHid{271}\begin{NTab}{172}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
5 & Quae est in initio femoris sinistri. & 97° & 50′ & 48° & 45′ & a & 3 parva & δ \\
6 & Quae est sub ventre inter duo femora. & 94 & 50 & 51 & 30 & a & 3 & ε \\
7 & Quae est in pede dextero. & 80 & 50 & 53 & 45 & a & 3 & ζ \\
8 & Quae est in cauda. & 103 & 20 & 50 & 40 & a & 3 parva & η \\
 & \multicolumn{7}{l}{\hspace*{4mm}Et ex iis quae non sunt ei in figura:} & \\
9 & Posterior e duabus lucidis. & 70 & 10 & 59 & 40 & a & 2 & β Columbae. \\
10 & Praecedens e duabus iis. & 67 & 10 & 57 & 40 & a & 2 & α Columbae. \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Canis minor} (\textit{muqaddam al–kalb} « ante Canem positus, προκύων »).}} & \\ \cline{2-8}
1 & Quae est in collo. & 96 & 10 & 14 & 0 & a & 4 & β \\
2 & Lucida quae est post eam, et appellatur\newline\hspace*{4mm}\textit{ash–shiʿrā ash–sha’miyyah}. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{100} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}[\textit{Desideratur in codice folium, quo continebantur stellae Navis atque Hydrae,\\et primae stellae Crateris}].}} & \\ \cline{2-8}
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Reliquae stellae Crateris} (\textit{aqrāṭīros} « ϰρατήρ », sive \textit{al–ka’s} « poculum »).}} & \\ \cline{2-8}
1 & Quae est in labro boreali oris. & 160 & 30 & 13 & 40 & a & 4 & ε \\
2 & Quae est in ansa australi. & 170 & 20 & 16 & 10 & a & 4 & η \\
3 & Quae est in ansa boreali. & 162 & 50 & 11 & 50 & a & 4 & θ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Corvus} (\textit{al–ghurāb}).}} & \\ \cline{2-8}
1 & Quae est in rostro Corvi, prope Hydram\newline\hspace*{4mm}(\textit{ash–shuǵāʿ}). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{176} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 5. Male H lat. 48° 50′. — Magnitudo ut L.; Pts. et S. 3; Arg. 2.
\par\hangindent=12mm\hangafter=1 7. Long. cod. \AR{ق} 100° pro \AR{ف} 80°.
\par\hangindent=12mm\hangafter=1 8. Lat. cod. \AR{ل} 30° pro \AR{ن} 50°. — Magnitudo cod. « nebulosa parva »; L. et Pts. 3; S. 3 parva; Arg. 3 magna.
\par\hspace*{8mm}\textbf{Canis minor}:
\par\hangindent=12mm\hangafter=1 1. Lat. cod. \AR{ند} 54° pro \AR{يد} 14°.
\par\hangindent=12mm\hangafter=1 2. Minuta long. ut L. et S.; B. et H. 40′. — Lat. cod. \AR{نو} 56° pro \AR{يو} 16°.
\par\hspace*{8mm}\textbf{Crater}:
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{قعا} 171° pro \AR{قع} 170°. — Magnitudo ut L.; Pts. et S. 4 parva; Arg. 5.
\par\hangindent=12mm\hangafter=1 3. Long. ut S.; B. 162° 30′; H. male 174° 20′; L. ...° 50′. — Lat. cod. \AR{ل} 30′ pro \AR{ن} 50′. — Magnitudo cod. \AR{ه} 5 pro \AR{د} 4.
\par\hspace*{8mm}\textbf{Corvus}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{قفو} 186° pro \AR{قعو} 176°.
\par}
\end{NTab}
\ArHid{272}\begin{NTab}{173}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
2 & Quae est in collo prope caput. & 175° & 30′ & 19° & 40′ & a & 3 & ε \\
3 & Quae est in ala anteriore dextera. & 174 & 40 & 14 & 50 & a & 3 & γ \\
4 & Praecedens e duabus quae sunt in ala po-\newline\hspace*{4mm}steriore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{177} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ} \\
5 & Posterior e duabus iis. & 178 & 10 & 11 & 45 & a & 4 & η \\
6 & Quae est in extremitate pedis prope Hydram. & 181 & 40 & 18 & 10 & a & 3 & β \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Centaurus} (\textit{Qinṭāwuros} sive imago hominis equique, et appellatur etiam\\\textit{az–ẓulmān} « struthiocameli mares »).}} & \\ \cline{2-8}
1 & Australis e quatuor quae sunt in capite. & 201 & 40 & 21 & 40 & a & 5 magna & \textit{g} \\
2 & Borealis ex iis. & 201 & 10 & 18 & 50 & a & 5 magna & \textit{h} \\
3 & Praecedens e duabus mediis reliquis. & 200 & 20 & 20 & 30 & a & 4 magna & \textit{i} \\
4 & Posterior ex his duabus, et est reliqua ex\newline\hspace*{4mm}quatuor. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{201} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{k}} \\
5 & Quae est in humero anteriore sinistro. & 197 & 20 & 25 & 40 & a & 3 & ι \\
6 & Quae est in humero posteriore dextero. & 206 & 50 & 22 & 30 & a & 3 & θ \\
7 & E duabus reliquis quae est in summo surculo. & 213 & 10 & 18 & 15 & a & 4 magna & π \\
8 & Praecedens e tribus quae sunt in latere\newline\hspace*{4mm}dextero. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{204} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{τ} \\
9 & Media ex iis. & 205 & 10 & 29 & 20 & a & 4 magna & υ \\
10 & Posterior ex his tribus. & 206 & 20 & 28 & 0 & a & 4 magna & φ \\
11 & Quae est in brachio dextero. & 207 & 30 & 26 & 30 & a & 4 magna & \textit{m} \\
12 & Quae est in parte anteriore brachii dexteri. & 214 & 0 & 25 & 15 & a & 3 & ϰ \\
13 & Lucida quae est in initio lateris sinistri. & 209 & 10 & 33 & 30 & a & 3 & λ \\
14 & Posterior ex obscuris a septentrionibus eius. & 208 & 50 & 31 & 0 & a & 5 & \textit{n} \\
15 & Praecedens ex obscuris a septentrionibus\newline\hspace*{4mm}eius. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{208} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{χ} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{قفح} 188° pro \AR{قعه} 175°.
\par\hangindent=12mm\hangafter=1 4. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 5. Lat. cod. \AR{ن} 50′ pro \AR{ى} 10′. — Magnitudo \AR{د} 4 pro \AR{ـحـ} = \AR{ـجـ} 3.
\par\hspace*{8mm}\textbf{Centaurus}:
\par\hangindent=12mm\hangafter=1 1. Long. cod. \AR{لـ} 20′ pro \AR{م} 40′.
\par\hangindent=12mm\hangafter=1 1-4. Magnitudines ut Pts.; L. et S. « magnam » omittunt.
\par\hangindent=12mm\hangafter=1 4. Cod. « et est secunda ex quatuor »; scilicet \AR{الثاني} pro \AR{الباقي}.
\par\hangindent=12mm\hangafter=1 6. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 7. Magnitudo L., Pts. et S. 4, sine « magna ».
\par\hangindent=12mm\hangafter=1 10. Magnitudo ut L. et Pts.; S. 4, sine « magna ».
\par\hangindent=12mm\hangafter=1 13. Magnitudo ut S; L. et Pts. 3 magna.
\par\hangindent=12mm\hangafter=1 14. Magnitudo cod. \AR{د} 4 pro \AR{ه} 5.
\par\hangindent=12mm\hangafter=1 15. Male H. lat. 33° 0′
\par}
\end{NTab}
\begin{NTab}{174}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
16 & Postrema e tribus quae sunt in dorso a\newline\hspace*{4mm}dextera. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{197°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{μ} \\
17 & Praecedens e duabus sibi invicem vicinis in\newline\hspace*{4mm}femore dextero equi. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{193} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
18 & Praecedens e duabus quae sunt sub ventre\newline\hspace*{4mm}equi. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{207} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} &  \\
19 & Posterior e duabus iis. & 208 & 50 & 43 & 45 & a & 3 &  \\
20 & Quae est in poplite dextero prope pedem. & 201 & 10 & 51 & 10 & a & 2 & ν \\
21 & Quae est in ungula pedis sinistri. & 202 & 20 & 55 & 20 & a & 2 & ζ \\
22 & Lucida quae est in extremitate pedis dex-\newline\hspace*{4mm}teri anterioris et vocatur \textit{riǵl al–faras}\newline\hspace*{4mm}« pes equi ». & \raisebox{-2\normalbaselineskip}[0pt][0pt]{199} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{41} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{α} \\
23 & Quae est in genu sinistro a parte pedis. & 215 & 20 & 45 & 20 & a & 2 & γ \\
24 & Quae est in malleolo dextero. & 206 & 30 & 51 & 40 & a & 2 & ξ \\
25 & Sexta ex iis quae sunt in pede posteriore\newline\hspace*{4mm}dextero. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{205} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{49} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ε} \\
26 & Quae est sub medio poplitis sinistri. & 197 & 30 & 55 & 10 & a & 4 & \textit{f} \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Lupus} (\textit{as–sabuʿ} « bellua »).}} & \\ \cline{2-8}
1 & Quae est in extremitate pedis posterioris. & 219 & 10 & 24 & 50 & a & 3 & ο \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 16. Long. cod. \AR{قضج} 193° pro \AR{قضز} 197°.
\par\hangindent=12mm\hangafter=1 17. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 18. Long. cod. \AR{لـ} 20′ pro \AR{ل} 30′. — \Name{Baily}, in adnotationibus ad Catalogum \Name{Ulugh Beg}: « I cannot « identify this star ». \Name{Schjellerup} ε Centauri, quam \Name{Baily} e contra putat nr. 25 Catalogi Albateniani respondere.
\par\hangindent=12mm\hangafter=1 19. \Name{Ṣūfī} p. 244 et 249 ait nullam hoc Caeli loco stellam exsistere. \Name{Baily}, in adnotationibus ad Catalogum \Name{Ulugh Beg}: « There is no star of any considerable magnitude near the spot indicated by Pto- « lemy, and unobserved by him [i. e. Ulugh Beg], except 1088 in Lacaille’s catalogue; but neither « the longitude nor latitude will agree with Ptolemy’s description or position ».
\par\hangindent=12mm\hangafter=1 20. Reliqui Arabes eam \textit{riǵl qinṭāwuros} « pedem Centauri » vocant. — Long. ut L., sed ex errore in signo zodiacali provenit; legerunt enim 9° 30′ Librae pro 9° 30′ Scorpii (= 229° 30′) ut B et S. habent. H. 4° 10′ Scorpii (= 224° 10′). Errorem Albatenii et plurium codicum Almagesti memorat \Name{Ṣūfī} p. 32, qui testatur in eundem illapsos esse auctores \textit{Tabulae probatae}. — Male H. lat. 42° 20′.
\par\hangindent=12mm\hangafter=1 23. Long. cod. \AR{ريو \AbjadZero{}} 216° 0′ pro \AR{ريه ك} 215° 20′.
\par\hangindent=12mm\hangafter=1 24. Long. cod. \AR{رر} 207° pro \AR{رو} 206°.
\par\hangindent=12mm\hangafter=1 25. Pt. ὁ ἐκτὸς ὑπὸ τὸν δεξιὸν ὀπισθιόποδα « quae extra [est], sub dextero pede posteriore »; sed versio qua al–Battānī usus est legerat in Graeco ἕκτος i. e. « sexta » (cfr. ad nr. 1 Coronae australis). Idem error H., qui vertit « la sixième ». — Magnitudo cod. \AR{و} 6 pro \AR{د} 4; B., H., Pts. et S. 4; L. 3. — Perperam \Name{Schjellerup} ϑ Centauri, quae est nr. 6.
\par\hangindent=12mm\hangafter=1 26. Magnitudo ut L. et Pts.; B. et H. 2; S. 3 parva; hodie 3. Situs Ptolemaicus magno errore affectus. \Name{Schjellerup} stellam putat esse δ Crucis.
\par\hspace*{8mm}\textbf{Lupus}:
\par\hangindent=12mm\hangafter=1 1. Nomen ut H. et S.; rectius B. non ὀπισθίου « posterioris » sed ἐμπροσθίου « anterioris ».
\par}
\end{NTab}
\ArHid{273}\begin{NTab}{175}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
2 & Quae est in medio poplitis posterioris. & 217° & 0′ & 29° & 10′ & a & 3 & α \\
3 & Borealis e tribus quae sunt in extremitate\newline\hspace*{4mm}caudae. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{214} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{29} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ϰ} \\
4 & Australis e duabus quae sunt in pede an-\newline\hspace*{4mm}teriore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{218} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ε} \\
5 & Borealis e duabus quae sunt in collo. & 230 & 30 & 15 & 20 & a & 4 magna & μ \\
6 & Borealis e duabus quae sunt in pede ante-\newline\hspace*{4mm}riore. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{217} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{δ} \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Ara} (\textit{al–miǵmarah} « thuribulum » sive \textit{al–murīḥ} « odores spargens »).}} & \\ \cline{2-8}
1 & Borealis e duabus quae sunt in base thu-\newline\hspace*{4mm}ribuli. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{248} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{γ} \\
2 & Quae est in medio partis superioris i. e. in\newline\hspace*{4mm}loco ignis. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{247} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
3 & Australis e duabus sibi invicem proximis\newline\hspace*{4mm}quae sunt in flamma. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{246} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4 magna} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{ζ} \\
4 & Quae est in extremitate flammae. & 242 & 0 & 34 & 0 & a & 4 &  \\
5 & [Australis e duabus quae sunt in base thu-\newline\hspace*{4mm}ribuli.] & \raisebox{-1\normalbaselineskip}[0pt][0pt]{254} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} &  \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Corona australis} (\textit{al–iklīl al–ǵanūbī}).}} & \\ \cline{2-8}
1 & Praecedens e sex quae sunt in curvatura\newline\hspace*{4mm}australi. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{260} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{α} \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 2. Long. cod. \AR{ريو م} 216° 40′ pro \AR{رير \AbjadZero{}} 217° 0′.
\par\hangindent=12mm\hangafter=1 4. Lat. ut L. et S.; B. et H. 11° 50′. — Magnitudo ut L.; Pts. 4; S. 6 parva.
\par\hangindent=12mm\hangafter=1 6. Male H. long. 218° 40′. — Magnitudo ut L. et Pts.; S. 5 parva.
\par\hspace*{8mm}\textbf{Ara} (1):
\par\hangindent=12mm\hangafter=1 2. Long. ut L. et S.; B. 247° 30′; H. 249° 30′.
\par\hangindent=12mm\hangafter=1 4. Lat. ut L. et S.; B. et H. 34° 15′.
\par\hangindent=12mm\hangafter=1 5. Scriptor cod. nomen stellae e neglegentia omisit. — Long. ut H.; B. 254° 20′; S. 251° 30′ false; L 221° 30′ (i. e. 11° 30′ Scorpii loco Sagittarii). — Lat. cod. \AR{كا} 21° pro \AR{كه} 25°.
\par\hspace*{8mm}\textbf{Corona australis}:
\par\hangindent=12mm\hangafter=1 1. Pt.: τῆς νοτίου περιφερείας ὁ προηγούμενος ἕκτος « peripheriae australis sexta praecedens ». Versiones Almagesti quibus S. et \Name{Ulugh Beg} usi sunt, in Graeco ἐκτός « extra » pro ἕκτος legerant (cfr. ad nr. 25 Centauri): « praecedens extra peripheriam australem ».
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) Litterae Bayer ad hanc constellationem pertinentes, teste \Name{Baily} in tabula erratorum (et p. 176, ad Catalogum Halleyanum stellarum australium), fere omnes « are prob bly erroneous and it is very difficult « to apply them correctly ». \Name{Schjellerup} eas hoc modo indicat: σ, α, γ, ζ, ϑ. Numeri in Catalogo Lacaille (\textit{Caelum australe stelliferum}, Parisiis 1763), iuxta \Name{Baily}, sunt: 1443, 1436, 1422, 1386, 1480 Lac.}
\end{NTab}
\ArHid{274}\begin{NTab}{176}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
2 & Quarta ex his sex. & 266° & 0′ & 20° & 0′ & a & 4 & β \\
3 & Quae eam sequitur ante genu Sagittarii. & 267 & 20 & 18 & 30 & a & 5 & η \\
4 & Lucida quae hanc sequitur a septentrionibus. & 268 & 10 & 17 & 10 & a & 2 & θ \\
5 & Stella a septentrionibus huius lucidae. & 268 & 0 & 16 & 0 & a & 4 & γ \\
6 & Praecedens e duabus obscuris. & 265 & 50 & 14 & 50 & a & 6 & ν \\
7 & Reliqua e duabus obscuris. & 263 & 0 & 14 & 40 & a & 5 & ι \\
8 & Stella quae hanc ipsam praecedit. & 260 & 50 & 15 & 50 & a & 5 & ϰ \\
9 & Reliqua ab austro huius. & 260 & 20 & 18 & 30 & a & 5 & λ \\
 & \multicolumn{7}{c||}{\parbox{150mm}{\centering\rule{0pt}{5mm}\textbf{Piscis australis} (\textit{al–ḥūt al–ǵanūbī}).}} & \\ \cline{2-8}
1 & Quae est in ore Piscis in extremitate aquae. & . . . & . . & . . & . . & . . & . . . . . & α \\
2 & [Praecedens e tribus in curvatura australi\newline\hspace*{4mm}capitis.] & \raisebox{-1\normalbaselineskip}[0pt][0pt]{311} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{β} \\
3 & Quae hanc sequitur. & 315 & 20 & 22 & 15 & a & 4 & γ \\
4 & Tertia postrema e tribus his praecedentibus. & 316 & 30 & 22 & 30 & a & 4 & δ \\
5 & Quae est in gutture Piscis. & 315 & 30 & 16 & 15 & a & 4 magna & ε \\
6 & Australis quae est in spina dorsi australi. & 306 & 20 & 19 & 30 & a & 5 & μ \\
7 & Posterior e duabus quae sunt in ventre. & 312 & 20 & 15 & 10 & a & 5 & ζ \\
8 & Praecedens e duabus iis. & 310 & 0 & 14 & 40 & a & 4 & λ \\
9 & Postrema e tribus quae sunt in spina dorsi\newline\hspace*{4mm}boreali. & \raisebox{-1\normalbaselineskip}[0pt][0pt]{306} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{a} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{η} \\
10 & Media ex his tribus. & 303 & 0 & 16 & 30 & a & 4 & θ \\
11 & Praecedens ex his tribus. & 302 & 10 & 18 & 10 & a & 4 & ι \\
12 & Quae est in extremitate caudae. & 301 & 20 & 22 & 15 & a & 4 & ϰ \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 4. Magnitudo Pt. 4, S. 5; sed cfr. nr. 72 tabulae statuum fixarum ad annum 1211.
\par\hangindent=12mm\hangafter=1 5. Long. cod. \AR{رعب} 272° pro \AR{رصح} 268° quae L. et S. habent; B. et H. 267° 30′.
\par\hangindent=12mm\hangafter=1 7. Lat. ut H., L. et S.; B. 15° 50′.
\par\hangindent=12mm\hangafter=1 8. Long. cod. \AR{ل} 30′ pro \AR{ن} 50′.
\par\hangindent=12mm\hangafter=1 9. Lat. cod. \AR{ن} 50′ pro \AR{ل} 30′; B., H. et L. 18° 30′; S. 8° 0′.
\par\hspace*{8mm}\textbf{Piscis australis}:
\par\hangindent=12mm\hangafter=1 1. Est α Piscis austr., quae iam in constellatione Aquarii, nr. 18, a Pt. et Albatenio descripta est. Itaque al–Battānī eius numeros hic omisit, ut quoque L. fecit. Scriptor cod., causam lacunae ignorans, numeros secundae stellae tribuit primae, et nomen secundae stultissime omisit, ne vacuum aliquid appareret.
\par\hangindent=12mm\hangafter=1 3. Lat. cod. \AR{ى} 10′ pro \AR{ل} 30′.
\par\hangindent=12mm\hangafter=1 5. Lat. cod. \AR{ى} 10′ pro \AR{يه} 15′. — Magnitudo L., Pts., S. et Arg. 4, sine « magna ».
\par\hangindent=12mm\hangafter=1 6. Lat. cod. \AR{ط} 9° pro \AR{ىط} = \AR{يط} 19°.
\par\hangindent=12mm\hangafter=1 7. Male H. long. 313° 20′. — Magnitudo cod. \AR{د} 4 pro \AR{ه} 5 (S. 6 parva).
\par\hangindent=12mm\hangafter=1 8. Magnitudo cod. \AR{ـجـ} 3 pro \AR{د} 4 (S. 5 parva).
\par\hangindent=12mm\hangafter=1 9. Lat. cod. \AR{يب} 12° pro \AR{يه} 15°.
\par}
\end{NTab}
\ArHid{275}\begin{NTab}{177}{178mm}{S}{000}
\begin{center}\begin{tabular}{r||p{66mm}|r@{\hspace{2.2mm}}r|r@{\hspace{2.2mm}}r|c|c||l}\cline{2-8}
 & \centering Stellarum descriptio. & \multicolumn{2}{c|}{Longitudo.} & \multicolumn{2}{c|}{Latitudo.} & \parbox{9mm}{\centering\small\rule{0pt}{10pt}Plaga Caeli.\rule[-4pt]{0pt}{4pt}} & Magnitudo. & \\ \cline{2-8}
 & \multicolumn{7}{l}{\hspace*{4mm}Et ex iis quae non sunt ei in figura:} & \\
13 & Praecedens e tribus lucidis. & 289° & 10′ & 22° & 20′ & a & 3 parva &  \\
14 & Media ex his tribus. & 292 & 20 & 22 & 10 & a & 3 parva &  \\
15 & Postrema ex his tribus. & 295 & 10 & 21 & 0 & a & 3 parva &  \\
16 & Obscura quae est ante eam. & 293 & 10 & 20 & 50 & a & 5 &  \\
\cline{2-8}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 13-16. Quatuor hae stellae, quae re vera ad quintam magnitudinem pertinent, a S. et \Name{Ulugh Beg} aspectae non sunt, et in catalogis omissae. — Nr. 13 est fortasse 1694 Lacaille; nr. 14 fortasse 1717 Lac. nr. 16 fortasse 1704 Lac. — Long. nr. 14 in cod. \AR{رصب ى} 262° 10′ pro \AR{رضب لـ} 292° 20′. — Lat. nr. 15 ut L.; B. et H. 21° 10′. Magnitudo cod. \AR{د} 4 pro \AR{ـحـ} = \AR{ـجـ} 3. — Magnitudo nr. 16 in cod. \AR{د} 4 pro \AR{ه} 5.
\par}
\end{NTab}
\TabKey{tf-status}{Status stellarum fixarum anno 1211}
\begin{NTab}{178}{178mm}{S}{000}
\begin{center}{\small F. 237,v.-239,r.}\end{center}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \multicolumn{15}{c|}{\rule{0pt}{6mm}\textbf{Status praecipuarum stellarum fixarum anno 1211 a Dhū ’l-qarnayn.}} \\ \cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
1 & \Name{as–Simāk ar–rā-}\newline\hspace*{3mm}\Name{miḥ} (α Bootis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{79°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{110°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{202°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{180°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{239°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
2 & \Name{an–Nasr al–wāqiʿ}\newline\hspace*{3mm}(α Lyrae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{92} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{125} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{269} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{224} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{314} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
3 & \Name{al–ʿAnz} sive \Name{al–ʿAy-}\newline\hspace*{3mm}\Name{yūq} (α Aurigae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{97} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{132} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{61} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{84} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
4 & \Name{ad–Dabarān} (α Tau-\newline\hspace*{3mm}ri). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{13} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{67} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{99} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{61} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
5 & \Name{Qalb al–asad} (α\newline\hspace*{3mm}Leonis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{47} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{70} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{47} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{102} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{134} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{134} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{134} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
6 & \Name{Dhanab al–asad}\newline\hspace*{3mm}(β Leonis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{73} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{105} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{160} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{153} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{175} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
7 & Postrema cursus a-\newline\hspace*{3mm}quae (α Piscis au-\newline\hspace*{3mm}stralis). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{\textit{33}} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{\textit{45}} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{\textit{20}} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{\textit{15}} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{63} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{325} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{350} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{312} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 1. Cum \textit{P} (1) consentiunt δ et \textit{h}. — \textit{A} potius pro anno 1216 valeret; tamen pro anno 1211 error nonnisi + 4′ est. Datis \textit{P} et \textit{A} bene dati \textit{B} et \textit{C} deducuntur.
\par\hangindent=12mm\hangafter=1 2. In \textit{h} cod. \AR{ضو} 96° pro \AR{ضٮ} = \AR{ضب} 92°; in \textit{B} cod. \AR{ٯكد} = \AR{قكد} 124° pro \AR{ركد} 224°. — \textit{P} differt − 3′ ab eo qui cum δ et \textit{h} conveniret. Optime \textit{A}, cum qua et cum \textit{P} conveniunt \textit{B} et \textit{C}.
\par\hangindent=12mm\hangafter=1 3. In \textit{h} cod. \AR{صز} 67° pro \AR{ضز} 97°; in \textit{C} cod. \AR{قز} 107° pro \AR{فد} 84°. — \textit{P}, δ, \textit{h} inter se convenientes. \textit{A} differt + 2′ vel + 3′ a vera quantitate pro 1211.
\par\hangindent=12mm\hangafter=1 4. In \textit{A} cod. \AR{له} 35° pro \AR{نه} 55°; in \textit{B} \AR{ى} 10′ pro \AR{د} 4′; in \textit{C} \AR{رنا} 251° pro \AR{نا} 51°.
\par\hangindent=12mm\hangafter=1 5. Ex δ et \textit{h} proveniret \textit{P} 102° 40′ loco codicis 102° 50′; sed hoc numero auctor usus est ad \textit{B} et \textit{C} supputandos. Tam δ quam \textit{A} concordant cum catalogo ad annum 1211 reducto, quod sane perraro in his tabulis evenit.
\par\hangindent=12mm\hangafter=1 6. \textit{P}, δ, \textit{h} satis inter se convenientes; \textit{A} quantitate 3′ nimis parva.
\par\hangindent=12mm\hangafter=1 7. Plaga cod. borealis. — Magnus error in δ et \textit{h}. In \textit{P} cod. \AR{سج} 303° pro \AR{صج} 63°; in \textit{B} cod. \AR{سز م} 307° 40′ pro \AR{سن يه} 350° 15′. Quibus correctis, data \textit{A} (quae − 2° differt ab anno 1211) bene \textit{B} et \textit{C} deducuntur.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) Adnotationes omnes ad hanc tabulam nituntur longissimis taediosissimisque supputationibus quibus \Name{Schiaparelli} multos codicis errores, quantum fieri poterat, emendare conatus est. Multa incerta semper esse patet quoque ex animadversionibus generalibus sub fine huius tomi impressis. — Littera δ declinationem, \textit{h} altitudinem, \textit{P} arcum semidiurnum (dimidium commorationis supra Terram), \textit{A} culminationem, \textit{B} ortum, \textit{C} occasum indico. — De magnitudinibus, praeter animadversiones generales, cfr. p. 183, adn. 1.}
\end{NTab}
\begin{NTab}{179}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
8 & \Name{as–Simāk al–aʿzal}\newline\hspace*{3mm}(α Virginis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{49′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{49°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{11′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{86°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{186°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{188°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{184°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
9 & Initium caudae Sa-\newline\hspace*{3mm}gittarii (ω Sagitta-\newline\hspace*{3mm}rii). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{65} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{274} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{280} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{268} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} \\
10 & \Name{Mankib al–ǵawzā’}\newline\hspace*{3mm}(α Orionis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{59} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{94} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{76} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{89} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{64} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
11 & \Name{Riǵl al-ǵawzā’} (β\newline\hspace*{3mm}Orionis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{82} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{69} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{94} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{49} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
12 & Postrema stellarum\newline\hspace*{3mm}Fluvii (θ Eridani). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{43}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{45}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{10}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{15}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{98} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{353} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
13 & \Name{ash–Shiʿrà ’l–ya-}\newline\hspace*{3mm}\Name{māniyyah} (α Ca-\newline\hspace*{3mm}nis maioris). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{78} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{89} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{115} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{63} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} \\
14 & \Name{ash–Shiʿrà ’sh-}\newline\hspace*{3mm}\Name{–sha’miyyah} (α\newline\hspace*{3mm}Canis minoris). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{60} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{94} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{41} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{99} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{110} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{86} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{1} \\
15 & \Name{Suhayl al–yamānī}\newline\hspace*{3mm}(Canopus). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{89} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{159} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
16 & \textit{Riǵl Qinṭāwuros}\newline\hspace*{3mm}« \textit{Pes Centauri} »\newline\hspace*{3mm}(β Columbae). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{78} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{123} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 8. Plaga cod. borealis. In \textit{h} cod. \AR{ما} 41′ pro \AR{ٮا} = \AR{يا} 11′; in \textit{P} cod. \AR{قو} 106° pro \AR{فو} 86°; in \textit{B} cod. \AR{قعج} 173° pro \AR{قڡح} = \AR{قفح} 188°; in \textit{C} cod. \AR{قعد} 174° pro \AR{قڡد} = \AR{قفد} 184°. — \textit{P} et δ bene inter se convenientes; a \textit{P} et \textit{A} optime \textit{B} et \textit{C} proveniunt.
\par\hangindent=12mm\hangafter=1 9. Plaga cod. borealis. E catalogo suo fixarum al–Battānī long. 274° 0′, lat. 6° 30′ sumpsit (cfr. p. 163, nr. 16), cum quibus omnia optime congruunt.
\par\hangindent=12mm\hangafter=1 10. In \textit{B} cod. \AR{قط} 109° pro \AR{فط} 89°. \textit{P}, \textit{h}, δ optime inter se conveniunt; item reliqua.
\par\hangindent=12mm\hangafter=1 11. Plaga cod. borealis. In \textit{P} cod. \AR{قب} 102° pro \AR{فب} 82°; in \textit{C} cod. \AR{مد \AbjadZero{}} 44° 0′ pro \AR{مط م} 49° 40′. — \textit{P} satis convenit cum δ et \textit{h}, sed hae et \textit{A} discrepant a catalogo ad annum 1211 reducto. Tamen numeris datis exacte \textit{B} et \textit{C} deducuntur.
\par\hangindent=12mm\hangafter=1 12. De hac stella cfr. p. 170, nr. 2. — Plaga cod. borealis. A catalogo fixarum deducerentur δ 43° 32′, \textit{P} 46° 21′, \textit{A} 38° 57′. Sed a codicis \textit{P} et \textit{A} exacte deducuntur \textit{B} et \textit{C}. Cum \textit{P} cod. conveniret δ 43° 49′ pro 43° 45′; error in scriptura maghrebina facillimus.
\par\hangindent=12mm\hangafter=1 13. Plaga cod. borealis. In \textit{P} cod. \AR{ن} 50′ pro \AR{ه} 5′; in \textit{A} \AR{قط} 109° pro \AR{فط} 89°; in \textit{C} \AR{سنج} 353° pro \AR{صج} 63° (in archetypo, iuxta scripturam orientalem, \AR{سج} 63°). Reliqua optime.
\par\hangindent=12mm\hangafter=1 14. In \textit{C} cod. \AR{قو} 106° pro \AR{فو} 86°.
\par\hangindent=12mm\hangafter=1 15. In \textit{A} cod. \AR{قط} 109° pro \AR{فط} 89°; in \textit{B} cod. \AR{قيط} 119° pro \AR{قنط} 159°; in \textit{C} \AR{نط} 59° pro \AR{يط} 19°. Quibus correctis, \textit{A}, \textit{B}, \textit{C} inter se conveniunt. Cum \textit{P} et cum anno 1211 satis bene consentiunt δ et \textit{h}.
\par\hangindent=12mm\hangafter=1 16. Stellae nomen falsum; non enim est α Centauri, sed β Columbae (nr. 9 constellationis Canis maioris in catalogo Albateniano, p. 172). Vero suo nomine rursus indicatur infra nr. 60; elementa autem ad
\par}
\end{NTab}
\ArHid{276}\begin{NTab}{180}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
17 & Latus Ursae minoris\newline\hspace*{3mm}(β Ursae minoris). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{91°}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{17′}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{145°}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{17′}} & \multicolumn{2}{c|}{\multirow{8}{*}{\rotatebox{90}{\parbox{48mm}{\centering\scriptsize Hae octo stellae supra Terram semper apparent;\\nec ortum nec occasum habent, et in suis revolutio-}}}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{130°}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{0′}} & \multicolumn{4}{c|}{\multirow{8}{*}{\rotatebox{90}{\parbox{48mm}{\centering\scriptsize nibus lineam medii Caeli bis attingunt, altera vice su-\\pra polum cum gradibus in hac tabula descriptis, al-\\tera vice sub polo.}}}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
18 & Eius latus etiam (γ\newline\hspace*{3mm}Ursae minoris). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{91}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{15}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{145}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{15}} & \multicolumn{2}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{142}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{24}} & \multicolumn{4}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
19 & Dorsus Ursae maio-\newline\hspace*{3mm}ris (α Ursae maio-\newline\hspace*{3mm}ris). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{66} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{120} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{20} & \multicolumn{2}{c|}{} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{142} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \multicolumn{4}{c|}{} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
20 & Tenuior pars ventris\newline\hspace*{3mm}eius (β Ursae ma-\newline\hspace*{3mm}ioris). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{60} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{114} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \multicolumn{2}{c|}{} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{143} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \multicolumn{4}{c|}{} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
21 & Eius femur (γ Ur-\newline\hspace*{3mm}sae maioris). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{111} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \multicolumn{2}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{178}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{35}} & \multicolumn{4}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
22 & Eius cauda (ε Ursae\newline\hspace*{3mm}maioris). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{60} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{114} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{26} & \multicolumn{2}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{168}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{10}} & \multicolumn{4}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
23 & Eius cauda etiam (ζ\newline\hspace*{3mm}Ursae maioris). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{59} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{113} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \multicolumn{2}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{187} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \multicolumn{4}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
24 & Eius cauda etiam (η\newline\hspace*{3mm}Ursae maioris). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{108} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \multicolumn{2}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{196} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \multicolumn{4}{c|}{} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
25 & Lucida Coronae bo-\newline\hspace*{3mm}realis (α Coronae\newline\hspace*{3mm}bor.). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{85} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{\textit{134°}} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{\textit{18′}} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{224} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{192°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{32′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{267°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{6′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
26 & Cauda Cygni (α Cy-\newline\hspace*{3mm}gni). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{96} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{131} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{298} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{245} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{345} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
27 & Rostrum Cygni (β Cy-\newline\hspace*{3mm}gni). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{80} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{111} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{279} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{244} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{311} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{4}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 α Centauri pertinentes nescio quo modo translata sint infra, sub nr. 70. — In \textit{C} pro \AR{يط} 19′ cod. legendum \AR{لط} 39′; magnitudo cod. 1, quae cum falso nomine Pede Centauri convenit. \textit{P}, δ et \textit{h} inter se congruunt; \textit{A} cum catalogo ad annum 1211 reducto; \textit{B} et \textit{C} cum \textit{A}.
\par\hangindent=12mm\hangafter=1 17-24. Quoniam his circumpolaribus stellis \textit{P}, \textit{B}, \textit{C} desunt, impossibile fit numeros ex ipsorum inter se collatione emendare. Si cum catalogo fixarum comparantur, apparent hic illic gravissimae mendae, quarum naturam causamque investigare non possumus. Reliqui numeri, rudi quodam modo, inter se congruunt; nisi minuta essent corrupta, interdum \textit{A} anno 1211 conveniret. Itaque codicis numeros intactos servavi, inclinatis seu Italicis notis imprimens qui gravioribus scateant mendis. In nr. 22 minuta δ et \textit{h} aequalia esse deberent; discrepantia ab amanuense provenit (\AR{كر} 27, \AR{كو} 26).
\par\hangindent=12mm\hangafter=1 25. Multum δ et \textit{h} differunt ab eo quod praeberet \textit{P}, qui manifeste falsus est, et 116° 44′ circiter complecti debebat. Nam, hac quantitate, et data \textit{A} (cod. \AR{نا} 51′ pro \AR{يا} 11′) deducuntur numeri satis cum \textit{B} et \textit{C} congruentes; parvae tantum differentiae exstant quas non possumus explicare. In \textit{h} cod. \AR{قه} 105° pro \AR{فه} 85°.
\par\hangindent=12mm\hangafter=1 26. In \textit{C} cod. \AR{سمد} 344° pro \AR{سمه} 345°. Cum \textit{P} congruunt δ et \textit{h}; \textit{A} est 10′ minor quam quae a catalogo fixarum deducitur pro 1211, sed numero Albateniano exacte reperiuntur \textit{B} et \textit{C}.
\par\hangindent=12mm\hangafter=1 27. Magnitudo in cod. \AR{ب} 2 pro \AR{ـجـ} 3. \textit{A} cum catalogo ad annum 1211 reducto convenit; tunc proxime deducuntur \textit{B} (cuius vera quantitas 244° 29′) et \textit{C} (ubi 4′ error pro 35′).
\par}
\end{NTab}
\begin{NTab}{181}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
28 & Latus Persei (α Per-\newline\hspace*{3mm}sei). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{98°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{134°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{340°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{63°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
29 & Caput daemonis (Me-\newline\hspace*{3mm}dusae) in manu\newline\hspace*{3mm}Persei (β Persei). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{90} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{121} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{356} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
30 & Capulus ensis (χ Per-\newline\hspace*{3mm}sei). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{104} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{152} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{295} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{64} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{neb.} \\
31 & Humerus Aurigae (β\newline\hspace*{3mm}Aurigae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{96} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{131} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{69} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{90} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
32 & \Name{an–Nasr aṭ–ṭā’ir}\newline\hspace*{3mm}« aquila volans »\newline\hspace*{3mm}(α Aquilae). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{60} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{94} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{282} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{261} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{301} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
33 & \textit{Caput} Andromedae\newline\hspace*{3mm}(ο Andromedae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{37}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{14}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{91} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{122} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{331} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{281} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} \\
34 & Ala Pegasi (α Pe-\newline\hspace*{3mm}gasi). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{64} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{97} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{330} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{309} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{343} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
35 & Humerus Pegasi (β\newline\hspace*{3mm}Pegasi). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{76} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{107} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{330} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{296} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{351} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
36 & Dorsus Pegasi (γ Pe-\newline\hspace*{3mm}gasi). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{63} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{96} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{348} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{332} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{356} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
37 & Initium colli Serpen-\newline\hspace*{3mm}tis (β Serpentis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{74} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{105} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{225} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{202} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{257} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 28. In \textit{C} amanuensis maghrebinus in exemplari scriptura orientali seu nasḫī exarato invenerat \AR{شج} 303° pro \AR{سج} 63°; posuit igitur, scriptura maghrebina, \AR{سج} 303° loco \AR{صج} 63°. Cum \textit{P} congruunt δ et \textit{h}; \textit{A} convenit potius anno 1223 quam 1211, sed ab ea deducuntur bene \textit{B} et \textit{C}.
\par\hangindent=12mm\hangafter=1 29. In \textit{B} cod. \AR{سنج ج} 353° 3′ pro \AR{سنو نج} 356° 53′. \textit{P}, δ, \textit{h} bene inter se congruentes. \textit{A} (ubi minuta 12′ pro 6′) anno 1216 conveniret; sed ei \textit{B} et \textit{C} bene respondent.
\par\hangindent=12mm\hangafter=1 30. In \textit{P} cod. \AR{قيب} 112° pro \AR{قنب} 152°; in \textit{B} \AR{رصه} 265° pro \AR{رضه} 295°; in magnitudine 2 pro « nebulosa ». Proxime δ et \textit{h} cum \textit{P} congruunt; \textit{A} (17° 40′ pro 17° 17′) conveniret anno 1237, sed ei \textit{B} et \textit{C} bene respondent.
\par\hangindent=12mm\hangafter=1 31. \textit{P}, \textit{h}, δ bene congruentes; \textit{A} excedit 1° 38′ quantitatem ad annum 1211 pertinentem, sed exacte gignit \textit{B} et \textit{C} (ubi 53′ pro 51′ apparent).
\par\hangindent=12mm\hangafter=1 32. δ et \textit{h} differunt + 6′ ab iis quas \textit{P} reposcit, et − 4′ ab iis quae catalogo fixarum deducuntur pro 1211. \textit{A} e contra cum 1211 et \textit{B}, \textit{C}, optime congruit.
\par\hangindent=12mm\hangafter=1 33. Nomen falsum, de quo cfr. p. 154, nr. 3. Magnitudo in cod. \AR{ب} 2 pro \AR{ـجـ} 3. In \textit{h} cod. \AR{ضد} 94° pro \AR{ضا} 91°. Cum \textit{P} conveniret δ 36° 26′. Optime \textit{A} pro anno 1211, et \textit{B}, \textit{C}.
\par\hangindent=12mm\hangafter=1 34. In \textit{B} cod. \AR{صط} 69° pro \AR{سط} 309°; in \textit{C} cod. \AR{م} 40′ pro \AR{مح} 48′. A \textit{P} differt δ 5′ minutis. \textit{A} veritatem 24′ excedit, et anno 1240 respondet; sed a \textit{P} et \textit{A} codicis proxime \textit{B} et \textit{C} deducuntur.
\par\hangindent=12mm\hangafter=1 35. In \textit{C} cod. \AR{سند د} 354° 4′ pro \AR{سنا مد} 351° 44′. Reliqua optime.
\par\hangindent=12mm\hangafter=1 36. In \textit{A} cod. \AR{لح} 38′ pro \AR{ىح} = \AR{يح} 18′. A \textit{P} discrepat δ 3′. \textit{A} convenit anno 1218, sed cum \textit{B} et \textit{C} congruit.
\par\hangindent=12mm\hangafter=1 37. In \textit{P} cod. \AR{مو} 46′ pro \AR{كد} 24′, quae \textit{h} et δ reposcunt. Magnitudo cod. \AR{ب} 2 pro \AR{ـجـ} 3. \textit{A} congruit cum anno 1211; \textit{B} et \textit{C} cum \textit{A} et \textit{P} correcto.
\par}
\end{NTab}
\ArHid{277}\begin{NTab}{182}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
38 & Caput \Name{Afollon} («’Α-\newline\hspace*{3mm}πόλλων» i. e. Ge-\newline\hspace*{3mm}mini anterioris, α\newline\hspace*{3mm}Gemin.). & \raisebox{-3\normalbaselineskip}[0pt][0pt]{32°} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{49′} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{106°} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{49′} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{117°} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{57′} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{95°} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{10′} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{86°} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{28′} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{104°} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{32′} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{2} \\
39 & Caput \Name{Īraqlās} («‘Η-\newline\hspace*{3mm}ρακλῆς» i. e. Ge-\newline\hspace*{3mm}mini posterioris, β\newline\hspace*{3mm}Gemin.). & \raisebox{-3\normalbaselineskip}[0pt][0pt]{29} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{103} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{114} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{98} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{93} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{104} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-3\normalbaselineskip}[0pt][0pt]{2} \\
40 & Medium Pleiadum,\newline\hspace*{3mm}nebulosa (η Tauri). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{73} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{104} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{13} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{4} \\
41 & Pectus Cancri, ne-\newline\hspace*{3mm}bulosa (Praesepe). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{76} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{107} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{111} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{111} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{112} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{neb.} \\
42 & Dorsus Leonis (δ Leo-\newline\hspace*{3mm}nis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{79} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{109} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{151} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{141} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{168} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
43 & \textit{Caput Orionis} (α\newline\hspace*{3mm}Andromedae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{73} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{105} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{347} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{319} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} \\
44 & \textit{Mulier (Cassiopea)}\newline\hspace*{3mm}\textit{quae vocatur al-}\newline\hspace*{3mm}\textit{–kaff al–khaḍīb}\newline\hspace*{3mm}\textit{« manus tincta »}\newline\hspace*{3mm}(α Ophiuchi). & \raisebox{-4\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{68} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{100} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{251} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{228} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{278} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{34} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{3} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 38. Nomen \textit{Afollon} in catalogo fixarum non memoratur. In \textit{P} cod. \AR{يز} 17′ pro \AR{نز} 57′; in \textit{B} cod. \AR{قو} 106° pro \AR{فو} 86°. Omnia optime; \textit{A} anno 1211 convenit.
\par\hangindent=12mm\hangafter=1 39. Nomen \textit{Īraqlās} in catalogo non memoratur. In \textit{C} cod. \AR{ل} 30′ pro \AR{له} 35′. Omnia optime pro anno 1211.
\par\hangindent=12mm\hangafter=1 40. In δ et \textit{h} cod. \AR{لح} 38′ pro \AR{ىح} = \AR{يح} 18′; in \textit{B} cod. \AR{نط} 59′ pro \AR{لط} 39′; in \textit{C} cod. \AR{قمد ل} 144° 30′ pro \AR{مد ىر} 44° 17′; magnitudo cod. \AR{ـجـ} 3 pro \AR{د} 4. Pro anno 1211 debebant esse δ 20° 18′,8, \textit{P} 105° 36′, \textit{A} 42° 10′,7; sed e datis numeris bene \textit{B} et \textit{C} proveniunt.
\par\hangindent=12mm\hangafter=1 41. In \textit{P} cod. \AR{مه} 45′ pro \AR{ىه} = \AR{يه} 15′; in magnitudine cod. 3 pro « nebulosa ». Omnia optime inter se congruentia; \textit{A} pro anno 1211. Sed iuxta catalogum fixarum δ 22° 27′,8 esse debebat.
\par\hangindent=12mm\hangafter=1 42. In \textit{A} cod. \AR{قيا} 111° pro \AR{قنا} 151°; in \textit{B} cod. 30′ pro 34′; in \textit{C} cod. 40′ pro 44′. Omnia optime; \textit{A} pro anno 1211. Sed iuxta catalogum δ 25° 50′,7 debebat esse.
\par\hangindent=12mm\hangafter=1 43. Nomen falsum; caput Orionis infra, nr. 54, occurrit. Stella cui elementa hic exposita satis bene conveniunt est Caput Andromedae, prima stellarum Pegasi in catalogo p. 153, et falso supra (nr. 33) indicata. Calculis, iuxta catalogi elementa, pro anno 1211 ductis, pauca tantum minuta differentiae in \textit{A}, sed 3° 35′ in δ colliguntur. At δ codicis confirmatur arcu semidiurno \textit{P}; a quo et ab \textit{A} codicis optime \textit{B} et \textit{C} proveniunt. Elementa igitur, inter se congruentia, pertinent ad locum Caeli circiter 3° $\tfrac{1}{2}$ ab austro α \textit{Andromedae}, in quo nulla stella priorum magnitudinum conspicitur. In \textit{C} cod. \AR{رب} 202° pro \AR{ب} 2°.
\par\hangindent=12mm\hangafter=1 44. Nomen falsum, nam est prima stellarum Ophiuchi p. 154. Quantitate + 3′ discrepant δ et \textit{h} a dato \textit{P} a quo et ab \textit{A} (anno 1211 convenienti) bene \textit{B} et \textit{C} proveniunt. In \textit{B} cod. 50′ pro 58′.
\par}
\end{NTab}
\ArHid{278}\begin{NTab}{183}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
45 & Lanx australis Li-\newline\hspace*{3mm}brae (α Librae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{83°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{210°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{208°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{213°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
46 & Lanx borealis Librae\newline\hspace*{3mm}(β Librae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{87} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{216} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{210} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{227} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
47 & Cor Scorpionis (α\newline\hspace*{3mm}Scorpii). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{72} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{229} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{232} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{224} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
48 & Malleolus Sagittarii\newline\hspace*{3mm}(β Sagittarii). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{34} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{268} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{300} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{235} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} \\
49 & Quae sequitur acu-\newline\hspace*{3mm}leum Scorpionis,\newline\hspace*{3mm}nebulosa. & \raisebox{-2\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{23} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{250} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{262} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{235} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{neb.} \\
50 & Oculus Sagittarii, ne-\newline\hspace*{3mm}bulosa (ν² Sagitta-\newline\hspace*{3mm}rii). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{14} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{72} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{266} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{266} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{267} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{3} \\
51 & Cuspis sagittae Sagit-\newline\hspace*{3mm}tarii (γ Sagittarii). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{29} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{66} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{255} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{260} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{31} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{248} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} \\
52 & Coma Leonis, crines\newline\hspace*{3mm}plexi (Prima in Co-\newline\hspace*{3mm}ma Berenices). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{90} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{121} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{170} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{146} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{215} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{obsc.} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 45 (1). Omnia optime; \textit{A} pro 1211. In \textit{P} cod. \AR{قج} 103° pro \AR{فج} 83°; in \textit{B} \AR{له} 35′ pro \AR{كه} 25′.
\par\hangindent=12mm\hangafter=1 46. In δ cod. \AR{ح مز} 8° 47′ pro \AR{ج مج} 3° 43′; in \textit{h} \AR{لز} 37′ pro \AR{ىز} = \AR{يز} 17′; in \textit{P} \AR{قز} 107° pro \AR{فز} 87°. Omnia satis bene; \textit{A} pro 1211.
\par\hangindent=12mm\hangafter=1 47. In elementis huius stellae supputandis, ut in nr. 43, auctor situ falso usus est, longitudine perperam 230° 0′ pro 233° 50′ sumpta. Quantitate − 7′,8 discrepat δ ab eo quod \textit{P} praeberet; a \textit{P} et \textit{A} (anno 1211 satis convenienti) optime \textit{B} et \textit{C} deducuntur. In \textit{A} cod. \AR{نه} 55′ pro \AR{يه} 15′; in \textit{C} \AR{يه} 15′ pro \AR{ه} 5′.
\par\hangindent=12mm\hangafter=1 48. Una e paucis stellis in quibus omnia, etiam δ et \textit{h}, ad amussim inter se et cum catalogo ad 1211 reducto congruunt.
\par\hangindent=12mm\hangafter=1 49. In \textit{P} cod. \AR{يح} 18° pro \AR{نح} 58°; in \textit{h} \AR{يج} 13° pro \AR{يح} 18°. Omnia optime; \textit{A} pro 1211.
\par\hangindent=12mm\hangafter=1 50. In \textit{h} cod. \AR{ند} 54′ pro \AR{يد} 14′; in \textit{B} cod. \AR{رصز} 267° pro \AR{رصو} 266°. Omnia optime; \textit{A} pro 1211.
\par\hangindent=12mm\hangafter=1 51. In δ cod. \AR{\AbjadZero{}} 0′ pro \AR{ح} 8′; in \textit{h} \AR{\AbjadZero{} كه} 25° 0′ pro \AR{كد نب} 24° 52′; in \textit{A} \AR{مز} 47′ pro \AR{ىز} = \AR{يز} 17′. Omnia optime, etiam δ et \textit{h}, non solum inter se sed etiam cum catalogo pro 1211 reducto.
\par\hangindent=12mm\hangafter=1 52. In \textit{P} cod. \AR{يح} 18′ pro \AR{نح} 58′; in \textit{B} et \textit{C} minuta rotunda (40′ et 50′ pro 41′ et 53′); in \textit{C} cod. \AR{رنه} 255° pro \AR{ريه} 215°. Ab eo quod arcui semidiurno conveniret discrepant δ et \textit{h} 7′; \textit{A} est 8′ minor quam quae anno 1211 responderet. Datis \textit{A} et \textit{P} bene \textit{B} et \textit{C} deducuntur.
\par\hangindent=12mm\hangafter=1 53. Fortasse vox \AR{العقرب} « Scorpio » corrupta ex \AR{الضفيرة} « Crines plexi » i. e. Coma Berenices. In δ minuta sunt rotunda facta, 40′ nempe pro 44′; unde \textit{h} quoque 40′ pro 44′. In \textit{A} cod. \AR{ند} 54′ pro \AR{يد} 14′; quibus correctis, optime respondet \textit{B}, \textit{C} et anno 1211.
\par}
\par\vspace{2mm}\begin{center}\rule{40mm}{.4pt}\end{center}{\small (1) Huius stellae, a qua fol. 238,v. codicis incipit, et sequentium non indicatur in codice magnitudo; omnesque, iuxta titulum folii, tertiae magnitudinis dicuntur. Veras quantitates restitui ad fidem catalogi pro anno 1191.}
\end{NTab}
\begin{NTab}{184}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
53 & Una duarum obscu-\newline\hspace*{3mm}rarum quae sunt\newline\hspace*{3mm}in \textit{Scorpione} (Se-\newline\hspace*{3mm}cunda Comae Be-\newline\hspace*{3mm}renices). & \raisebox{-4\normalbaselineskip}[0pt][0pt]{31°} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{40′} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{85°} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{40′} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{116°} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{41′} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{167°} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{14′} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{148°} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{22′} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{203°} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{29′} & \raisebox{-4\normalbaselineskip}[0pt][0pt]{obsc.} \\
54 & Caput Orionis (λ O-\newline\hspace*{3mm}rionis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{59} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{93} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{71} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{84} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{59} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{neb.} \\
55 & Humerus sinister O-\newline\hspace*{3mm}rionis (γ Orionis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{47} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{B} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{47} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{92} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{68} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{82} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
56 & Prima ex iis quae\newline\hspace*{3mm}sunt in eius zona\newline\hspace*{3mm}(δ Orionis). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{32} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{28} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{88} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{11} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{70} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{89} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
57 & Media earum (ε O-\newline\hspace*{3mm}rionis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{6} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{87} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{72} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{91} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
58 & Tertia earum (ζ O-\newline\hspace*{3mm}rionis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{87} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{73} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{92} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
59 & Lucida quae sequi-\newline\hspace*{3mm}tur Canem (α Co-\newline\hspace*{3mm}lumbae). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{76} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{120} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{34} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{2} \\
60 & Secunda ab ea (β Co-\newline\hspace*{3mm}lumbae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{78} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{123} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
61 & [In] rotunditate Na-\newline\hspace*{3mm}vis (ε Navis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{15} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{54} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{124} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{165} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{23} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{75} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
62 & [In] sectione eius ta-\newline\hspace*{3mm}bulatus (? Navis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{36} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{19} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{17} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{41} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{128} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{166} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{81} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 54. Quantitate + 6′ discrepant δ et \textit{h} ab iis quae cum \textit{P} convenirent; in \textit{h} cod. \AR{نو} 56′ pro \AR{يو} 16′. Iuxta catalogum fixarum deberet \textit{A} esse 70° 53′,6; auctor rotunde 71° posuit, a quibus \textit{B} bene, \textit{C} proxime deducitur. In \textit{B} cod. \AR{فه} 85° pro \AR{فد} 84°; in \textit{C} vera quantitas 59° 51′.
\par\hangindent=12mm\hangafter=1 55. \textit{P}, δ, \textit{h} bene inter se congruentia; optime \textit{A} cum anno 1211, \textit{B} et \textit{C}.
\par\hangindent=12mm\hangafter=1 56. In \textit{P} cod. \AR{نا} 51′ pro \AR{يا} 11′. — \textit{P}, δ, \textit{h} inter se convenientes; \textit{A} praecise anno 1211, \textit{B} et \textit{C} respondens.
\par\hangindent=12mm\hangafter=1 57. In \textit{P} cod. \AR{قز} 107° pro \AR{فز} 87°; \textit{P}, δ, \textit{h} congruentes. At in reliquis supputationibus auctor \textit{P} 87° 30′ posuit, nam hac quantitate et data \textit{A} (optime anno 1211 convenienti) praecise \textit{B} et \textit{C} deducuntur.
\par\hangindent=12mm\hangafter=1 58. In \textit{P} cod. \AR{قز} 107° pro \AR{فز} 87°; in \textit{C} aliquis minuta rotunda fecit, qua re cod. 30′ pro 33′. \textit{P} cum δ et \textit{h} optime; item \textit{A} cum anno 1211, \textit{B} et \textit{C}.
\par\hangindent=12mm\hangafter=1 59. Cod. in δ \AR{ك} 20′ pro \AR{كه} 25′; in \textit{h} \AR{نح} 58° pro \AR{يح} 18°. Bene δ et \textit{h} cum \textit{P}. \textit{A} praecise pro anno 1211: sed miro modo auctor \textit{B} et \textit{C} deduxit \textit{A} 76° 45′ sumendo, quod pro anno 1223 valeret.
\par\hangindent=12mm\hangafter=1 60. Repetitio nr. 16, ubi nomen falsum. In \textit{h} cod. \AR{نو} 56° pro \AR{يو} 16°.
\par\hangindent=12mm\hangafter=1 61. In \textit{h} cod. \AR{نه} 55° pro \AR{يه} 15°. Deest in catalogo ob folium deperditum quo stellae Navis continebantur; apud \Name{Ptolemaeum} est 31ª Navis: ὁ ὑποκάτω τῶν γ τῆς ἑπομένης ἀσπιδίσκης « quae est sub tribus « sequentis scutuli ». Iuxta \Name{Baily} ε Navis seu Argûs (Lacaille 830), iuxta \Name{Schjellerup} λ Navis. — A \textit{P} debebant δ 38° 18′,8, \textit{h} 15° 41′,2 deduci; datis \textit{P} et \textit{A} exacte \textit{B} et \textit{C} respondent.
\par\hangindent=12mm\hangafter=1 62. In \textit{h} cod. \AR{نز} 57° pro \AR{يز} 17°. Apud \Name{Ptolemaeum} 32ª Navis: ὁ ἐπὶ τῆς ἀποτομῆς τοῦ καταστρώματος; iuxta \Name{Baily} Lacaille 864, iuxta \Name{Schjellerup} ψ Navis. — A \textit{P} debebant exactius δ 36° 21′,5, \textit{h} 17° 38′,5 deduci; vel, datis δ et \textit{h}, \textit{P} 57° 43′,4. Inter se \textit{P}, \textit{A}, \textit{B}, \textit{C} optime congruunt.
\par}
\end{NTab}
\ArHid{279}\begin{NTab}{185}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
63 & Quae est sub tabu-\newline\hspace*{3mm}latu (ζ Navis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{37°}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{45′}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{59°}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{55′}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{14′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{118°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{162°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{67°} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40′} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
64 & Quae est sub eius\newline\hspace*{3mm}\textit{pectore} (? Navis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{50} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{18} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{112} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{177} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{24} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{42} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{27} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
65 & Praecedens e tribus\newline\hspace*{3mm}eius (? Navis). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{8} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{122} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{191} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{40} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
66 & Lucida Hydrae (α Hy-\newline\hspace*{3mm}drae). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{55} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{51} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{5} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{87} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{125} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{58} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{139} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{107} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
67 & Venter equi Centau-\newline\hspace*{3mm}ri (? Centauri). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{48}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{45}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{5}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{15}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{35}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{10}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{192}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{30}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{239}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{0}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{118}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{\textit{10}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
68 & Medium poplitis equi\newline\hspace*{3mm}(ν Centauri). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{169} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{52} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{221} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{92} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
69 & Ungula huius equi\newline\hspace*{3mm}(ζ Centauri). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{56} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \multicolumn{4}{c|}{\parbox{30mm}{\centering\scriptsize Haec linea est\\semper occulta sub\\horizonte australi,\\sine ortu, qua re}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{165} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{7} & \multicolumn{4}{c|}{\parbox{30mm}{\centering\scriptsize neque commoratio-\\nem habet supra\\Terram neque cul-\\minationem.}} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
70 & Pes huius equi (α Cen-\newline\hspace*{3mm}tauri). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{38} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{9} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{22} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{44} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{177} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{215} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{113} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{20} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{1} \\
71 & Genu huius equi (γ\newline\hspace*{3mm}Centauri). & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{57} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{191} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{261} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{85} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{3} & \raisebox{-1\normalbaselineskip}[0pt][0pt]{2} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 63. In \textit{P} cod. \AR{ند} 54′ pro \AR{يد} 14′; in \textit{C} \AR{سز} 307° pro \AR{صز} 67°. Apud \Name{Ptolemaeum} 35ª Navis: ὑπὸ τὸ κατάστρωμα λαμπρός « lucida sub tabulatu »; \Name{Baily} ζ Navis (Lac. 737), \Name{Schjellerup} γ Navis. — \textit{P}, \textit{A}, \textit{B}, \textit{C} optime congruunt; sed δ et \textit{h} falsae, nam ex \textit{P} oriuntur δ 40° 8′, \textit{h} 13° 52′.
\par\hangindent=12mm\hangafter=1 64. In δ cod. \AR{نب} 52′ pro \AR{مب} 42′; in \textit{h} \AR{ح} 8′ pro \AR{ىح} = \AR{يح} 18′; in \textit{P} \AR{\AbjadZero{}} 0′ pro \AR{كه} 25′. His correctis, omnia bene congruunt. — Apud \Name{Ptol.} 36ª Navis: ἐπὶ τῆς κάτω τρόπεως λαμπρός « lucida infra, in carina »; \Name{Baily} η Navis (Lac. 721), \Name{Schjellerup} χ Navis.
\par\hangindent=12mm\hangafter=1 65. In δ cod. \AR{ب} 2′ pro \AR{ح} 8′; in \textit{A} \AR{قلب} 132° pro \AR{قكب} 122°; quibus correctis omnia optime congruunt. — Apud \Name{Ptol.} 37ª Navis: τῶν ἑπομένων τούτῳ γ ὁ προηγούμενος « anterior trium hanc sequentium »; \Name{Baily} \textit{q} Navis (Lac. 786), \Name{Schjellerup} δ Navis.
\par\hangindent=12mm\hangafter=1 66. In \textit{P} cod. \AR{يج} 13′ pro \AR{نج} 53′. Omnia optime. In catalogo, ob folium deperditum, deest ut nr. 61-65.
\par\hangindent=12mm\hangafter=1 67. Nullo modo elementa huius stellae \Name{Schiaparelli} emendare potuit. Fortasse δ et \textit{A} potius 23ª stellarum Centauri in catalogo (p. 174) indicarent; sed reliqui numeri non concordant.
\par\hangindent=12mm\hangafter=1 68. In Catalogo est 20ª stella Centauri: « in poplite dextero prope pedem » (p. 174). In δ cod. \AR{يج} 13° pro \AR{نج} 53°. Optime congruunt inter se \textit{h} et δ; item optime inter se \textit{P}, \textit{A}, \textit{B}, \textit{C}; sed inter δ (et \textit{h}) et \textit{P} magna habetur discrepantia. Error ex eo provenit quod auctor, in \textit{B} et \textit{C} supputandis, arcum diurnum pro arcu semidiurno sumpsit; i. e. posuit \textit{P} 30° 0′ (ut cod. habet) loco 15° 0′. \textit{A} anno 1211 non convenit. — Iuxta \Name{Baily} ν Centauri (Lac. 1070); \Name{Schjellerup} γ Crucis.
\par\hangindent=12mm\hangafter=1 69. In δ cod. \AR{يو} 16° pro \AR{نو} 56° (iuxta catalogum 57° 17′ pro 1211). \textit{A} est 4′ maior quam quae anno 1211 conveniret. Iuxta \Name{Baily} ζ Centauri (Lac. 1082); \Name{Schjellerup} α Crucis. In urbe ar-Raqqah non aspicitur. Magnitudo ut S. et Pts.; Almagesta graeca 4.
\par\hangindent=12mm\hangafter=1 70. In \textit{P} cod. \AR{نج} 53′ pro \AR{ى} 10′; error ab auctore provenit, qui, in 90° − \textit{m} = \textit{P} scribendo, legit \textit{m} 45° 7′ loco 45° 50′ (\AR{ز} pro \AR{ن}). Sed omnia optime congruunt cum \textit{P} 44° 10′, quem recepi. \textit{A} est 6′,6 maior quam quae anno 1211 conveniret.
\par\hangindent=12mm\hangafter=1 71. In \textit{B} cod. \AR{\AbjadZero{}} 0′ pro \AR{ل} 30′; in \textit{C} \AR{قكه} 125° pro \AR{فه} 85°. Quantitate − 2′ discrepat δ ab ea quam \textit{P} praeberet. Datis \textit{P} et \textit{A} (quae tamen + 1° 20′ ab epocha 1211 differt) deducuntur satis bene \textit{B} et \textit{C} (ve-
\par}
\end{NTab}
\begin{NTab}{186}{178mm}{S}{000}
\begin{center}\footnotesize\begin{tabular}{r|p{30mm}|r@{\hspace{1.5mm}}r|c|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r|r@{\hspace{1.5mm}}r||c|}\cline{2-16}
 & \centering Stellarum nomina. & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{14mm}{\centering\scriptsize Declinatio.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Plaga Caeli.}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Altitudo meridiana.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Dimidium commorationis supra Terram.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus culminant.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus oriuntur.}}} & \multicolumn{2}{c|}{\rotatebox{90}{\parbox{24mm}{\centering\scriptsize Gradus cum quibus occidunt.}}} & \rotatebox{90}{\parbox{14mm}{\centering\scriptsize Ordines magnitudinis.}} \\ \hline
72 & Lucida e stellis Co-\newline\hspace*{3mm}ronae australis (θ\newline\hspace*{3mm}Cor. Austr.). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{40°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{44′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{13°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{16′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{51°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{14′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{268°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{27′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{288°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{248°} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{11′} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{4} \\
73 & Initium cursus a-\newline\hspace*{3mm}quae ab ansa am-\newline\hspace*{3mm}phorae (? Aquarii). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{16} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{21} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{37} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{77} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{39} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{323} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{325} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{321} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{} \\
74 & Medium cursus a-\newline\hspace*{3mm}quae ab ansa (? A-\newline\hspace*{3mm}quarii). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{10} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{7} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{43} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{53} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{82} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{325} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{46} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{322} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{45} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{327} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{30} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{4} \\
75 & Finis cursus aquae\newline\hspace*{3mm}ab ansa (χ Aqua-\newline\hspace*{3mm}rii). & \raisebox{-2\normalbaselineskip}[0pt][0pt]{12} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{25} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{A} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{41} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{35} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{80} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{48} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{332} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{26} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{333} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{0} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{330} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{33} & \raisebox{-2\normalbaselineskip}[0pt][0pt]{4} \\
\cline{2-16}\end{tabular}\end{center}
{\small
\par\hangindent=12mm\hangafter=1 rae quantitates 261° 26′,6, 84° 58′,1). — Iuxta \Name{Baily} γ Centauri (Lac. 1185); \Name{Schjellerup} β Centauri.
\par\hangindent=12mm\hangafter=1 72. In \textit{h} cod. \AR{لو} 36′ pro \AR{ىو} = \AR{يو} 16′; in \textit{P} \AR{يا ند} 11° 54′ pro \AR{نا يد} 51° 14′; in \textit{C} \AR{د} 4′ pro \AR{يا} 11′. Quibus correctis, omnia optime congruunt; sed \textit{A} discrepat + 13′,1 ab epocha 1211, qua re potius ad 1223 pertinet.
\par\hangindent=12mm\hangafter=1 73. Omnia satis bene inter se congruentia: sed ad locum constellationis Aquarii pertinent (long. 322° 12′ pro 1211, vel 321° 54′ pro anno 1191 catalogi; lat. austr. 2° 17′), in quo nullum sidus catalogus Albatenianus indicat.
\par\hangindent=12mm\hangafter=1 74. In \textit{P} cod. \AR{قيا نج} 111° 53′ pro \AR{فب لج} 82° 33′; in \textit{C} \AR{سلز} 337° pro \AR{سكز} 327°. Optime δ et \textit{h} cum \textit{P}; exacte \textit{A} pro anno 1211; satis proxime \textit{B} et \textit{C}. — Est tertiadecima stella Aquarii in catalogo, p. 165.
\par\hangindent=12mm\hangafter=1 75. In \textit{P} cod. \AR{قب} 102° pro \AR{ف} 80°; in \textit{B} \AR{سلب ك} 332° 20′ pro \AR{سلج لا} 333° 0′. Omnia optime; \textit{A} praecise pro anno 1211. — Est septimadecima stellarum Aquarii, p. 165.
\par}
\end{NTab}
\TabKey{tf-revolutions}{Revolutiones annorum; altitudines et directiones horarum}
\begin{NTab}{187}{184mm}{S}{000}
\begin{center}{\small f. 239,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3.2pt}\renewcommand{\arraystretch}{1.1}\begin{tabular}{||>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}|>{\centering\arraybackslash}p{16mm}||}\hline\hline
\multicolumn{9}{||c||}{\parbox{150mm}{\centering\vspace{2mm}{\Large \AR{جدول زيادات الكواكب التي يزاد اوساطها في الاصل للتحاويل}}\\\textbf{Tabula incrementorum quibus planetarum loci medii in origine augendi sunt}\\\textbf{ad revolutiones [annorum supputandas].}\vspace{2mm}}} \\ \hline
\rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize Numerus annorum\\Romanorum integrorum.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة وسط القمر}\\{}Incrementum\\loci medii Lunae.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة حاصة القمر}\\{}Incrementum\\anomaliae Lunae.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة العقد الشمالي}\\{}Incrementum\\nodi borealis.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة وسط زحل ونقصان حاصته}\\{}Incrementum loci medii\\et deminutio anomaliae\\Saturni.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة وسط المشتري ونقصان حاصته}\\{}Incrementum loci medii\\et deminutio anomaliae\\Iovis.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة وسط المريخ ونقصان حاصته}\\{}Incrementum loci medii\\et deminutio anomaliae\\Martis.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة حاصة الزهرة}\\{}Incrementum\\anomaliae Veneris.}} & \rotatebox{90}{\parbox[c]{40mm}{\centering\scriptsize \AR{زيادة حاصة عطارد}\\{}Incrementum\\anomaliae Mercurii.}} \\ \hline\hline
\rule{0pt}{8.5mm}\textbf{1} & \makebox[\Dw][r]{132\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{33\rlap{′}} & \makebox[\Dw][r]{91\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{52\rlap{′}} & \makebox[\Dw][r]{19\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{20\rlap{′}} & \makebox[\Dw][r]{12\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{14\rlap{′}} & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{22\rlap{′}} & \makebox[\Dw][r]{191\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{25\rlap{′}} & \makebox[\Dw][r]{225\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{11\rlap{′}} & \makebox[\Dw][r]{54\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{42\rlap{′}} \\
\rule{0pt}{8.5mm}\textbf{2} & \makebox[\Dw][r]{265}\hspace{2.5mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{183}\hspace{2.5mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{38}\hspace{2.5mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{24}\hspace{2.5mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{60}\hspace{2.5mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{22}\hspace{2.5mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{90}\hspace{2.5mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{109}\hspace{2.5mm}\makebox[\Mw][r]{23} \\
\rule{0pt}{8.5mm}\textbf{3} & \makebox[\Dw][r]{37}\hspace{2.5mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{275}\hspace{2.5mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{58}\hspace{2.5mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{36}\hspace{2.5mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{91}\hspace{2.5mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{214}\hspace{2.5mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{315}\hspace{2.5mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{164}\hspace{2.5mm}\makebox[\Mw][r]{4} \\
\rule{0pt}{8.5mm}\textbf{4} & \makebox[\Dw][r]{170}\hspace{2.5mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{7}\hspace{2.5mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{77}\hspace{2.5mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{48}\hspace{2.5mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{121}\hspace{2.5mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{45}\hspace{2.5mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{180}\hspace{2.5mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{218}\hspace{2.5mm}\makebox[\Mw][r]{45} \\
\rule{0pt}{8.5mm}\textbf{5} & \makebox[\Dw][r]{302}\hspace{2.5mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{99}\hspace{2.5mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{96}\hspace{2.5mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{61}\hspace{2.5mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{151}\hspace{2.5mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{237}\hspace{2.5mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{45}\hspace{2.5mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{273}\hspace{2.5mm}\makebox[\Mw][r]{27} \\
\rule{0pt}{8.5mm}\textbf{6} & \makebox[\Dw][r]{75}\hspace{2.5mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{191}\hspace{2.5mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{116}\hspace{2.5mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{73}\hspace{2.5mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{182}\hspace{2.5mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{68}\hspace{2.5mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{271}\hspace{2.5mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{327}\hspace{2.5mm}\makebox[\Mw][r]{8} \\
\rule{0pt}{8.5mm}\textbf{7} & \makebox[\Dw][r]{207}\hspace{2.5mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{283}\hspace{2.5mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{135}\hspace{2.5mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{85}\hspace{2.5mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{212}\hspace{2.5mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{259}\hspace{2.5mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{136}\hspace{2.5mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{22}\hspace{2.5mm}\makebox[\Mw][r]{50} \\
\rule{0pt}{8.5mm}\textbf{8} & \makebox[\Dw][r]{340}\hspace{2.5mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{14}\hspace{2.5mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{154}\hspace{2.5mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{97}\hspace{2.5mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{242}\hspace{2.5mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{91}\hspace{2.5mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{2.5mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{77}\hspace{2.5mm}\makebox[\Mw][r]{32} \\
\rule{0pt}{8.5mm}\textbf{9} & \makebox[\Dw][r]{113}\hspace{2.5mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{106}\hspace{2.5mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{174}\hspace{2.5mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{110}\hspace{2.5mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{273}\hspace{2.5mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{282}\hspace{2.5mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{226}\hspace{2.5mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{132}\hspace{2.5mm}\makebox[\Mw][r]{13} \\
\rule{0pt}{8.5mm}\textbf{10} & \makebox[\Dw][r]{245}\hspace{2.5mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{198}\hspace{2.5mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{193}\hspace{2.5mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{122}\hspace{2.5mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{303}\hspace{2.5mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{114}\hspace{2.5mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{91}\hspace{2.5mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{186}\hspace{2.5mm}\makebox[\Mw][r]{54} \\
\rule{0pt}{8.5mm}\textbf{11} & \makebox[\Dw][r]{18}\hspace{2.5mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{290}\hspace{2.5mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{212}\hspace{2.5mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{134}\hspace{2.5mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{334}\hspace{2.5mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{305}\hspace{2.5mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{316}\hspace{2.5mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{241}\hspace{2.5mm}\makebox[\Mw][r]{35} \\
\rule{0pt}{8.5mm}\textbf{12} & \makebox[\Dw][r]{150}\hspace{2.5mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{22}\hspace{2.5mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{232}\hspace{2.5mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{146}\hspace{2.5mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{2.5mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{136}\hspace{2.5mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{182}\hspace{2.5mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{296}\hspace{2.5mm}\makebox[\Mw][r]{16} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{188}{184mm}{S}{000}
\begin{center}{\small f. 240,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.1}
\begin{tabular}[t]{|c|c||c|c|}\hline
\multicolumn{4}{|c|}{\parbox{68mm}{\centering\vspace{2mm}{\large \AR{جدول تحاويل السنين الرومية}}\\\textbf{Tabula revolutionum annorum\\Romanorum [tropicorum].}\vspace{2mm}}} \\ \hline
\rotatebox{90}{\parbox[c]{27mm}{\centering\scriptsize \AR{السنون المجموعة للتحاويل}\\{}Anni collecti\\ad revolutiones.}} & \rotatebox{90}{\parbox[c]{27mm}{\centering\scriptsize \AR{ازمان المطالع}\\{}Tempora\\ascensionum.}} & \rotatebox{90}{\parbox[c]{27mm}{\centering\scriptsize \AR{لسنون المبسوطة للتحاويل}\\{}Anni singuli\\ad revolutiones.}} & \rotatebox{90}{\parbox[c]{27mm}{\centering\scriptsize \AR{ازمان المطالع}\\{}Tempora\\ascensionum.}} \\ \hline\hline
\multirow{2}{*}{20} & \multirow{2}{*}{\makebox[\Dw][r]{292\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{0\rlap{′}}} & 1 & \makebox[\Dw][r]{86\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{36\rlap{′}} \\[1.2mm]
 &  & 2 & \makebox[\Dw][r]{173}\hspace{2.5mm}\makebox[\Mw][r]{12} \\[1.2mm]
\multirow{2}{*}{40} & \multirow{2}{*}{\makebox[\Dw][r]{224}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 3 & \makebox[\Dw][r]{259}\hspace{2.5mm}\makebox[\Mw][r]{48} \\[1.2mm]
 &  & 4 & \makebox[\Dw][r]{346}\hspace{2.5mm}\makebox[\Mw][r]{24} \\[1.2mm]
\multirow{2}{*}{60} & \multirow{2}{*}{\makebox[\Dw][r]{156}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 5 & \makebox[\Dw][r]{73}\hspace{2.5mm}\makebox[\Mw][r]{0} \\[1.2mm]
 &  & 6 & \makebox[\Dw][r]{159}\hspace{2.5mm}\makebox[\Mw][r]{36} \\[1.2mm]
\multirow{2}{*}{80} & \multirow{2}{*}{\makebox[\Dw][r]{88}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 7 & \makebox[\Dw][r]{246}\hspace{2.5mm}\makebox[\Mw][r]{12} \\[1.2mm]
 &  & 8 & \makebox[\Dw][r]{332}\hspace{2.5mm}\makebox[\Mw][r]{48} \\[1.2mm]
\multirow{2}{*}{100} & \multirow{2}{*}{\makebox[\Dw][r]{20}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 9 & \makebox[\Dw][r]{59}\hspace{2.5mm}\makebox[\Mw][r]{24} \\[1.2mm]
 &  & 10 & \makebox[\Dw][r]{146}\hspace{2.5mm}\makebox[\Mw][r]{0} \\[1.2mm]
\multirow{2}{*}{120} & \multirow{2}{*}{\makebox[\Dw][r]{312}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 11 & \makebox[\Dw][r]{232}\hspace{2.5mm}\makebox[\Mw][r]{36} \\[1.2mm]
 &  & 12 & \makebox[\Dw][r]{319}\hspace{2.5mm}\makebox[\Mw][r]{12} \\[1.2mm]
\multirow{2}{*}{140} & \multirow{2}{*}{\makebox[\Dw][r]{244}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 13 & \makebox[\Dw][r]{45}\hspace{2.5mm}\makebox[\Mw][r]{48} \\[1.2mm]
 &  & 14 & \makebox[\Dw][r]{132}\hspace{2.5mm}\makebox[\Mw][r]{24} \\[1.2mm]
\multirow{2}{*}{160} & \multirow{2}{*}{\makebox[\Dw][r]{176}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 15 & \makebox[\Dw][r]{219}\hspace{2.5mm}\makebox[\Mw][r]{0} \\[1.2mm]
 &  & 16 & \makebox[\Dw][r]{305}\hspace{2.5mm}\makebox[\Mw][r]{36} \\[1.2mm]
\multirow{2}{*}{180} & \multirow{2}{*}{\makebox[\Dw][r]{108}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 17 & \makebox[\Dw][r]{32}\hspace{2.5mm}\makebox[\Mw][r]{12} \\[1.2mm]
 &  & 18 & \makebox[\Dw][r]{118}\hspace{2.5mm}\makebox[\Mw][r]{48} \\[1.2mm]
\multirow{2}{*}{200} & \multirow{2}{*}{\makebox[\Dw][r]{40}\hspace{2.5mm}\makebox[\Mw][r]{0}} & 19 & \makebox[\Dw][r]{205}\hspace{2.5mm}\makebox[\Mw][r]{24} \\[1.2mm]
 &  & 20 & \makebox[\Dw][r]{292}\hspace{2.5mm}\makebox[\Mw][r]{0} \\[1.2mm]
\hline\end{tabular}
\hspace{1mm}
\begin{tabular}[t]{|c|c|c|}\hline
\multicolumn{3}{|c|}{\parbox{80mm}{\centering\vspace{2mm}{\large \AR{جداول الساعات}}\\[1mm]\textbf{Tabulae horarum.}\vspace{2mm}}} \\ \hline
\rotatebox{90}{\parbox[c]{18mm}{\centering\scriptsize \AR{الساعات}\\{}Horae.}} & \parbox[c][20mm][c]{34mm}{\centering\small \AR{الارتفاع}\\Altitudo.\\[2ex]\AR{ساعات الجدي}\\Horae Capricorni.} & \parbox[c][20mm][c]{34mm}{\centering\small \AR{الارتفاع}\\Altitudo.\\[2ex]\AR{ساعات السرطان}\\Horae Cancri.} \\ \hline\hline
1 & \makebox[\Mw][r]{8\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Mw][r]{13\rlap{°}}\hspace{2.5mm}\makebox[\Mw][r]{17\rlap{′}} \\
2 & \makebox[\Mw][r]{15}\hspace{2.5mm}\makebox[\Mw][r]{18} & \makebox[\Mw][r]{27}\hspace{2.5mm}\makebox[\Mw][r]{1} \\
3 & \makebox[\Mw][r]{21}\hspace{2.5mm}\makebox[\Mw][r]{28} & \makebox[\Mw][r]{41}\hspace{2.5mm}\makebox[\Mw][r]{56} \\
4 & \makebox[\Mw][r]{26}\hspace{2.5mm}\makebox[\Mw][r]{18} & \makebox[\Mw][r]{56}\hspace{2.5mm}\makebox[\Mw][r]{29} \\
5 & \makebox[\Mw][r]{29}\hspace{2.5mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{70}\hspace{2.5mm}\makebox[\Mw][r]{3} \\
6 & \makebox[\Mw][r]{30}\hspace{2.5mm}\makebox[\Mw][r]{25} & \makebox[\Mw][r]{77}\hspace{2.5mm}\makebox[\Mw][r]{35} \\
7 & \makebox[\Mw][r]{29}\hspace{2.5mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{70}\hspace{2.5mm}\makebox[\Mw][r]{3} \\
8 & \makebox[\Mw][r]{26}\hspace{2.5mm}\makebox[\Mw][r]{18} & \makebox[\Mw][r]{56}\hspace{2.5mm}\makebox[\Mw][r]{29} \\
9 & \makebox[\Mw][r]{21}\hspace{2.5mm}\makebox[\Mw][r]{28} & \makebox[\Mw][r]{41}\hspace{2.5mm}\makebox[\Mw][r]{56} \\
10 & \makebox[\Mw][r]{15}\hspace{2.5mm}\makebox[\Mw][r]{18} & \makebox[\Mw][r]{27}\hspace{2.5mm}\makebox[\Mw][r]{1} \\
11 & \makebox[\Mw][r]{8}\hspace{2.5mm}\makebox[\Mw][r]{3} & \makebox[\Mw][r]{13}\hspace{2.5mm}\makebox[\Mw][r]{17} \\
12 & \makebox[\Mw][r]{0}\hspace{2.5mm}\makebox[\Mw][r]{0} & \makebox[\Mw][r]{0}\hspace{2.5mm}\makebox[\Mw][r]{0} \\
\hline\hline
\multicolumn{3}{|c|}{\parbox{80mm}{\centering\vspace{3mm}{\large \AR{جدول سموت الساعات}}\\[1mm]\textbf{Tabula directionum horarum.}\vspace{3mm}}} \\ \hline
\rotatebox{90}{\parbox[c]{22mm}{\centering\scriptsize \AR{عدد الساعات}\\{}Numerus horarum.}} & \parbox[c][24mm][c]{37mm}{\centering\small \AR{ساعات راس السرطان}\\Horae initii Cancri.\\[2ex]\AR{سمت الساعات}\\Directio horarum.} & \parbox[c][24mm][c]{37mm}{\centering\small \AR{ساعات راس الجدي}\\Horae initii Capricorni.\\[2ex]\AR{سمت الساعات}\\Directio horarum.} \\ \hline\hline
1 & \makebox[\Mw][r]{19\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{40\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{0\rlap{″}}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [ad bor.]} & \makebox[\Mw][r]{37\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{2\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{″}}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [ad austr.]} \\
2 & \makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} & \makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} \\
3 & \makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} & \makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} \\
4 & \makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [ad austr.]} & \makebox[\Mw][r]{65}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} \\
5 & \makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} & \makebox[\Mw][r]{77}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} \\
6 & \makebox[\Mw][r]{90}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} & \makebox[\Mw][r]{90}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.5mm}\makebox[13.5mm][l]{\footnotesize [id.]} \\
\hline\end{tabular}
\end{center}
\end{NTab}
\NormalPages
\clearpage\PartTwo\clearpage\pagestyle{nal}\NalPart{not}{Adnotationes ad tabulas}{Adnotationes ad tabulas}\NHead{}{\NalOnly{189}\Nal{191}\textit{Ad pag. 1–3.} — \textbf{Tabulae regum peregrinorum.}}{Ad pag. 1\9040\0233. \9040\024 Tabulae regum peregrinorum.}

In titulo\PrNote{1}{191}{Textus Arabicus harum tabularum est t. III, p. 228-31. In versione Hispanica hae tabulae omittuntur, praeter (f. 29,r.) conspectum intervallorum, quem infra, p. 197, edam.} lectionem codicis servavi; censeo tamen al-Battānī \AR{تاريخ} pro \AR{بتاريخ} scripsisse, scilicet « et ab eo [incipit] chronologia Almagesti », sicut etiam apud \Name{al-Bīrūnī}, \textit{Chron.} \Ln{5}p. 88 text., 101 vers., scriptum invenimus. Re vera in \textit{Almagesto} \Name{Ptolemaeus} semper fere annis aerae Nabonassaris utitur.

Graece et Franco-Gallice exstant hae tabulae, a Ptolemaeo usque ad Antoninum mortuum, ab ignoto Graeco usque ad Constantinopolim a Turcis captam perductae, in libro \textit{Chronologie de} \Name{Ptolémée}: \textit{table chronologique des règnes, apparition des étoiles fixes de} \Ln{10}C. \Name{Ptolémée}, \Name{Théon} etc. [\textit{publiées et}] \textit{traduites par Halma,} Paris 1819, 2\textsuperscript{e} partie, p. 3–5. Usque ad Diocletianum regem optime tabulas edidit etiam \Name{Ideler}, \textit{Handbuch der mathematischen und technischen Chronologie,} Berlin 1825–26, t. I, p. 111–14; regum Assyriae (quorum ultimus Nabonadius) illustravit Eb. \Name{Schrader}, \textit{Die keilinschriftliche babylonische} \textit{Königsliste,} in Sitzungsberichte der k. preussischen Akad. der Wissenschaften zu Berlin, 1887, \Ln{15}nr. XXXI, p. 579–607.

Apud \Name{Ptolemaeum} Graecumque eius continuatorem ita reges distinguuntur: \textit{Assyriorum et Medorum,} \Gr{Ἀσσυρίων καὶ Μηδῶν βασιλεῖς}, usque ad Nabonadium mortuum; \textit{Persarum,} \Gr{Περσῶν βασιλεῖς}, a Cyro ad Alexandrum Macedonem; \textit{anni regum Macedonum,} \Gr{ἔτη βασιλέων} \Gr{Μακεδόνων}, a Philippo ad Cleopatram; \textit{regum Romanorum,} \Gr{Ῥωμαίων βασιλέων}, ab Augusto ad \Ln{20}quartum Constantini annum absolutum; \textit{regum Christianorum Romanorum,} \Gr{Χριστιανῶν Ῥω}- \Gr{μαίων βασιλέων}, inde ab initio quinti anni Constantini.

Eadem tabula Albateniana, usque ad Basilium imperatorem porrecta, apud \Name{al-Bīrūnī}, \textit{Chron.,} p. 88–89 et 92–96 text., 101 et 103–105 vers.

Ex aliis fontibus manant tabulae regum ab Augusto ad Heraclium apud \Name{aṭ-Ṭabarī}, \Ln{25}\textit{Annales,} ser. I, t. II, p. 741–44; \Name{Ibn al-Athīr}, \textit{Annales,} Kahirae 1301–02 heg., t. I, \Nal{192}p. 139–40 (ed. Tornberg I, p. 228–230); \Name{Ḥamzah al-Iṣfahānī}, \textit{Annales} ed. Gottwaldt, p. 67–69; \Name{Abū ’l-fidā’}, \textit{Ta’rīkh,} Constantinopoli 1286 heg., t. I, p. 63–69; — atque tabulae ab Augusto ad Constantinum Porphyrogenitum (m. 959 Chr.) apud \Name{Ḥamzah} p. 76-79, et \Name{Ibn} \Name{al-Athīr} I, p. 141–48 (ed. Tornberg I, p. 230-42).

\Ln{5}Albatenii tabulas regum (ut etiam geographicas) ab archetypo Graeco per versionem aliquam \textit{Syro-christianam} provenisse existimo. Syriacam originem redolent « \textit{Bukhtanaṣṣar} \textit{tertius,} qui est Hierosolymorum expugnator » pro \Gr{Ναβοκολάσσαρος}\PrNote{1}{192}{\Gr{Ναβουχοδονόσωρ} apud \Name{Georgium Syncellum}, ed. G. Dindorf, I, p. 393.}; \textit{Belshaṣṣar}\PrNote{2}{192}{Hebraice \textit{Bēlshaṣṣar} \RtoL{\Wd{HE}{בֵּלְשַׁאצַּר}} est ultimus Chaldaeorum rex (\textit{Bēl-shar-uṣur}), Nabonidi filius; \textit{Bēlṭĕshaṣṣar} \RtoL{\Wd{HE}{בֵּלְטְשַׁאצַּר}} nomen Danielis in regia Babyloniae aula. Ambo \Gr{Βαλτάσαρ} apud Septuaginta, \RtoL{\Wd{SY}{ܒܠܛܫܨܪ}} in Syriaca Bibliorum versione (quod \Name{Payne Smith}, \textit{Thesaurus Syriacus,} s. v., \textit{Bliṭshāṣār} vel \textit{Blīṭshāṣār} legit, \Name{Bar Bahlūl} contra rectius, ut me \Name{I. Guidi} docet, Belṭshāṣār). Nomen regis Belshaṣṣar ut \Name{al-Battānī} praebent \Name{Ḥamzah} p. 94, ac \Name{aṭ-Ṭabarī} ser. I, t. I, p. 216; t. II, p. 652 (ubi editor male \AR{بلتشصر} recepit); ex librariorum corruptela \AR{بلتنصر} apud \Name{Ibn Khaldūn}, ed. Būlāq 1284 heg., t. II, p. 117. Apud \Name{Ibn al-Athīr} \AR{بلتاصر}; \Name{Eutychium} (\textit{Contextio gemmarum, sive Eutychii Patriarchae Alexandrini Annales ed. Edw. Pocockio,} Oxoniae 1659, t. I, p. 257) \AR{بلتاسر}; sed fortasse in ambobus \AR{ـتـ} est ex \AR{ـشـ} corrupta. Ad formam Syriacam, \Name{al-Bīrūnī} l. c. et \Name{Abū ’l-faraǵ} ed. Ṣālḥānī, Beyrūt 1890, p. 78, \AR{بلطشاصر}.} pro \Gr{Νηρικασολάσσαρος}\PrNote{3}{192}{\Gr{Νιριγασολάσαρος} et \Gr{Βαλτάσαρ} apud \Name{Syncellum}.}; \textit{Darius Medus} pro \Gr{Ναβονάδιος}; \textit{Akhashwīros} pro \Gr{Ξέρξης}; \textit{Arnabā} pro (Ptolemaeo) \Gr{Λάγος}; corruptela nominis \textit{Alexandri} [Severi] \textit{filii Mammaeae,} de qua p. 194 \Ln{10}agam; demum vox \textit{al-ḥanīf,} Iuliano adposita, qua \Gr{Παραβάτης} « apostata » vertitur. — Ille \textit{Syriacus} scriptor sub Leone Isaurico (717–741) floruisse videtur, quia ultimus regum est Theodosius III, anno 717 Chr. mortuus.

Non desunt parvae a textu Graeco discrepantiae. Regno prioris Artaxerxis 41 annos \Name{Ptolemaeus} tribuit; \Name{al-Battānī} et \Name{al-Bīrūnī} 43, ita ut summa usque ad Ochum mortuum\Ln{15} duobus augeatur annis. Regna Arogi, Darii filii Arsakh, Alexandri Macedonis, 2 + 4 + 8 = 14 annos apud \Name{Ptolemaeum} complectuntur; 10 + 6 + 6 = 22 (seu \AR{ى} 10 pro \AR{ٮ} 2, \AR{و} 6 pro \AR{د} 4, \AR{و} 6 pro \AR{ح} 8) apud \Name{al-Battānī}; 2 + 6 + 8 = 16 apud \Name{al-Bīrūnī}; qua re regnorum summa usque ad Alexandrum mortuum 424 in \textit{Canone} \Name{Ptolemaei}, 434 apud \Name{al-Battānī}, 428 apud \Name{al-Bīrūnī}. Miro modo p. 231 textus (t. II, p. 3 vers.) ac in Hispanica\Ln{20} versione intervallum a Bukhtanaṣṣar ad Alexandrum mortuum \AR{تكد} 424 annorum statuitur, quod in versione \AR{تلد} 434 ad fidem tabulae regum legendum putavi. — Error in sequentibus evanescit, cum a Philippo (Aridaeo) nova incipiat numeratio, scilicet aera ab Alexandro mortuo appellata (vide t. I, p. 242–43).

Postea omnia bene congruunt cum \textit{Canone Ptolemaico} usque ad Antoninum mortuum; \Ln{25}post quem \Name{al-Battānī} et \Name{al-Bīrūnī} Commodum cum 32 annis collocant, in unum regna Marci Antonini (19 annorum) et Commodi (13) colligentes. Item regna Severi (18) ac Antonini Caracallae (7) in unum conflant; sed annorum summae nulla discrepantia manifeste afficiuntur. Rursus a \textit{Canone} differunt in regnis Philippi Decii et Galli (6 + 1 + 3 loco 7 + 1 + 2); summa vero non immutatur. Diocletiano 21 annos pro 20 tribuunt; parvaeque in sequentibus \Ln{30}annis discrepantiae insunt, quae tamen paulatim ita vicissim compensantur ut annorum summae ad Iulianum paganum mortuum apud Graecum et Arabes aequentur. Constantino Pogonato (Leontio apud \Name{al-Battānī}) 17 annos Graecus tribuit loco 16, sed Philippico 2 loco 3; summa igitur ad Theodosium mortuum 1040 est apud omnes\PrNote{4}{192}{Perperam 1042 in editione Halma; error a summa Constantii incipit, ubi 994 pro 992 editor scripsit.}.

\Nal{193}At quamquam \textit{\textbf{numerorum}} ordo \textit{Albatenianus} cum Graeco et al-Bīrūnī congruit, in \textit{\textbf{nominibus}} quibusdam confusio inest in codice Escurialensi, quam auferre nolui. Permutantur enim apud \Name{al-Battānī} nomina (non numeri) Secundi Interregni et Mesesimordaci, Theodosii magni et Valentis; praeterea, post duos Constantinos qui Heraclio subsequuntur, \Name{Graecus} \Ln{5}et \Name{al-Bīrūnī} hoc ordine regum nomina praebent: Constantinum Pogonatum pro Leontio, Iustinianum posteriorem pro Tiberio, Leontium pro Iustiniano, Tiberium pro Philippico I, Iustinianum pro Constantino, Philippicum, Anastasium, Theodosium. Ceterum in codice Escurialensi haec nomina adeo sunt corrupta ut in eis legendis non raro dubitatio oriatur; qua re affirmare non ausim omnes has nominum permutationes ab al-Battānī provenire.

\Ln{10}Restat ut de nominibus quibusdam agam.

\textit{Darius Medus,} i. e. Nabonadius, in textu est Darius \textit{al-ādharī,} seu « e provincia Ādharbayǵān »; etiam in tabula geographica t. II, p. 35, nr. 69, haec regio censetur \textit{Mediae} Ptolemaei respondere. In archetypo Syriaco procul dubio \textit{mādāyā} \RtoL{\Wd{SY}{ܡܕܝܐ}} erat, quod \Name{al-Bīrūnī}, \textit{Chron.,} p. 89 text., 101 vers. servavit: « Darius (\AR{دريوس}) \textit{al-Mādāy} primus ». Apud \Name{aṭ-Ṭabarī}, \textit{Annales,} ser. I, t. II, p. 649 et 652 occurrit Darius (\AR{داريوش}) \textit{al-Mādhawī,} quod utrobique\Ln{15} dicitur nomen relativum a maiore eius quodam Mādhī vocato; apud \Name{Eutychium} t. I, p. 257, « Darius... \textit{al-Mādī,} scilicet e progenie Mādānī » \AR{داريوش بن امرير المادي اعني من ولد ماداني}; apud \Name{Abū ’l-faraǵ} ed. Ṣālḥānī, p. 78 et 80, Darius (\AR{داريوش}) \textit{al-Mādī,} et in eiusdem Chronico Syriaco: \textit{Mādāyā.} — Ex alio fonte, Persico nempe, alibi \Name{al-Bīrūnī}, \textit{Chron.,} p. 111 \Ln{20}text., 115 vers., \textit{Dārā al-Māhī} i. e. ex regione Māh, quae est forma Persica recentior vetustissimi nominis \textit{Māda} (Media). — In textu Arabico \AR{داريوس}, optime cum Graeco \Gr{Δαρεῖος} convenientem, recepi ut codex habet; sed vix dubito \Name{al-Battānī} in fonte suo \AR{داريوش} \textit{Dārīwash} invenisse, ut fere omnes Arabum historici scriptores habent, iuxta Syriacam et Hebraicam formam \textit{Dāryāwesh} (in inscriptionibus cuneatis Persicis \textit{Dārayawaush,} Babylonicis \textit{Dāriyāmush}).\Ln{25}

\textit{Arogus} in textu \AR{غيرون} et apud \Name{al-Bīrūnī}, \textit{Chron.,} p. 89 text., 101 vers. \AR{ڡٮرون}; quae vix orta videntur ex \Gr{Ἀρωγός} \textit{Canonis Ptolemaici,} vel ex \Gr{Ἄρσης} (varr. \Gr{Ἄρσις, Ναρσῆς, Ὀάρσης}) ut ab aliis rex ille vocatur. Erat filius Artaxersis III (Ochi); qua re ex \Gr{Ἄρσις Ὤχου}\PrNote{1}{193}{Ut apud \Name{Eusebii} \textit{Chronicorum canonum libri duo edd. A. Maius et Ioh. Zohrabus,} Mediolani 1818, p. 107. — Apud \Name{Syncellum} \Gr{Ναρσῆς} \Gr{Ὤχου ἀδελφός}.} interdum \textit{Arsisochus} conflatus est. Apud \Name{Eutychium} t. I, p. 266, \Name{al-Khāzinī} f. 106,v., \Ln{30}\Name{Abū ’l-faraǵ} p. 89, ipsumque \Name{al-Bīrūnī}, \textit{Chron.,} p. 111 text., 115 vers. (sed ex alio fonte), \textit{Arsīs.}

\textit{Darius} [\textit{filius}] \textit{Arsakh} (\AR{ارسخ}) in \textit{Canone Ptolemaico} est \textit{Darius tertius.} Plerumque ab Arabibus, e Persico fonte, \textit{Dārā filius Dārā} vocatus. \Name{Al-Bīrūnī} tamen (\textit{Chron.} p. 89 text., 101 vers.) \textit{Darius filius Arsīkh} (\AR{ارسيخ}), et in eiusdem inedito \textit{Canone Mas‘ūdico} (teste \Name{Sachau} in notis ad vers. \textit{Chron.} p. 400) \textit{Darius\Ln{35} filius Arsaq} \AR{ارسق}; \Name{Abū ’l-faraǵ} ed. Ṣālḥānī p. 91, \textit{Darius filius Arshak} \AR{ارشك}, ut in eiusdem \textit{Chronico Syriaco,} ed. Bruns et Kirsch, Lipsiae 1789, p. 38 text., 36 vers. (\RtoL{\Wd{SY}{ܕܪܝܘܫ} \Wd{SY}{ܒܪ} \Wd{SY}{ܐܪܫܟ}}). — False omnino \Name{Eutychius} I, 266, \textit{Darius filius Arsīs}; et Aethiopica historiae Arabis \Name{Elmacini} (al-Makīn) redactio \textit{Dārā filius} \textit{Arsēs} {\Wd{ET}{ዳራ፡} \Wd{ET}{ወልደ፡} \Wd{ET}{አርሴስ፡}}\PrNote{2}{193}{Apud L. \Name{Goldschmidt}, \textit{Die abessinischen Handschriften der Stadtbibliothek zu Frankfurt am Main,} Berlin 1897, nr. 21, p. 75.}. — Apud \Name{al-Mas‘ūdī}, \textit{Prairies} II, p. 100, nomen occurrit \Ln{40}\AR{دارو اليسع}, quod, non improbabili coniectura, \Name{J. Marquart}\PrNote{3}{193}{\textit{Die Assyriaka des Ktesias,} in Philologus, VI Supplementband, 2. Hälfte, Göttingen 1893, p. 653, adn. 634.} putat al-Bīrūnicum \textit{Darium} \Nal{194}\textit{filium Arsīkh} esse, et Graeco \Gr{Δαρεῖος Ἀρσάμου} respondere; \Gr{Ἀρσάμης} enim (Persice \textit{Arshāma}) erat Darii III avus. Si ita res se habet, error in scriptura Syriaca explicatur, cum ex \RtoL{\Wd{SY}{ܐܪܣܡ}} \textit{Arsam} facile \RtoL{\Wd{SY}{ܐܪܣܟ}} \textit{Arsak} et \RtoL{\Wd{SY}{ܐܪܣܚ}} \textit{Arṡaḥ} (\textit{Arsakh}) oriantur.

\textit{Philippus pater Dhū ’l-qarnayn,} loco Philippi \textit{Aridaei} qui Alexandri Magni erat frater\Ln{5} uterinus. Error apud Arabes haud infrequens; cfr. t. I, p. 243. — De nomine Dhū ’l-qarnayn t. I, p. \textsc{lxxiv}.

\textit{Alexander conditor} est in \textit{Canone Ptolemaico} \Gr{Ἀλέξανδρος ἄλλος}. Sicut in linea praecedenti Philippum Aridaeum cum Macedone confuderat, ita nunc \Name{al-Battānī} vel eius fons nomine Conditoris (\textit{al-bannā’}) Alexandrum alterum appellat quod, ut recte habet \Name{al-Bīrūnī}\PrNote{1}{194}{\textit{Chron.} 92 (omissum in vers. p. 103), et 28 text. (32 vers.). — Unde \Name{al-Maqrīzī}, \textit{al-Mawā‘iẓ} \textit{wa ’l-i‘tibār,} Būlāq 1270 hegirae, I, 260, l. 5 a f.: \AR{الاسكندر البناء المقدوني} « Alexander conditor Macedon ».}, ad Alexandrum Magnum spectat. Hic enim \Gr{ὁ\Ln{10} κτίστης} « [Alexandriae] conditor » in \textit{Tabulis Manualibus} \Name{Ptolemaei} (ed. Halma p. 2) ac \Name{Theonis} (ed. Halma t. I, p. 27) vocatur. — Eadem confusio apud \Name{Kūshiyār al-Ǵīlī} (\Name{Ideler}, \textit{Handb. d. mathem. u. techn.} \textit{Chronol.,} II, 626), et \Name{Ḥāǵǵī Khalīfah} ed. Flügel III, 470, nr. 6471, qui Theonem dicit « in opere suo astronomico, Canone appellato et ab observationibus illis deducto, aeram adhibuisse\Ln{15} Philippi Romani, Conditoris, fratris \Gr{τοῦ} Dhū ’l-qarnayn » (\AR{استعمل في زيجه المسمّى بالقانون المحصول من الرصد المذكور تاريخ فيلبس الرومي البناء اخي ذي القرنين}). Quem locum \Name{J. Lippert}, \textit{Studien} \textit{auf dem Gebiete der griechisch-arabischen Uebersetzungslitteratur,} Braunschweig 1894, p. 41, adn. 2, commemorans, non iniuria affirmat illud « Philippum conditorem » corruptum esse ex aliquo Graeco textu \Gr{Φίλιππος ὁ μετ’ Ἀλέξανδρον τὸν κτίστην} « Philippus qui [fuit] post \Ln{20}Alexandrum conditorem ».

\textit{Ptolemaeus Lepus.} Melius erat « Ptolemaeum \textit{Arnabā} » scribere, ut est in codice Escurialensi (\AR{اربيا}, l. \AR{ارنبا}). In textu edendo t. III, p. 229, \AR{ارنب} \textit{arnab,} i. e. « lepus », emendandum putavi; vix recte, nam si auctor « leporem » voluisset voci \textit{arnab} articulum \textit{al-} praeposuisset. Similiter « Ptolemaeus filius \textit{Arnabā} » apud \Name{al-Bīrūnī}, \textit{Chron.,} p. 92 text. Eius pater enim \Ln{25}Graece \Gr{Λάγος} « lepus » vocabatur; quod nomen a Syriaco interprete optime \textit{arnĕbā} versum, ab \Name{al-Battānī} et \Name{al-Bīrūnī} (seu potius ab utriusque fonte Arabico) pro Graeca voce habitum est. Recte alii Arabes \textit{al-arnab,} ut \Name{Ḥamzah} p. 66 text. « Ptolemaeus filius Leporis »; \Name{Eutychius} I, 298 « Ptolemaeus qui lepus cognominatur » (\AR{بطليموس ويلقّب الارنب}); \Name{al-Khāzinī} f. 117,r. « Ptolemaeus \AR{منثوس} (?) filius Lūghūs Leporis »; \Name{Abū ’l-faraǵ} p. 98 « Ptolemaeus\Ln{30} filius Lāghūs id est filius Leporis ». — Interdum \AR{الارنب} \textit{al-arnab} corrumpitur \AR{الاريب} \textit{al-arīb} « intelligens, callidus, astutus »; vide adnot. de Goeje ad \Name{al-Mas‘ūdī}, \textit{at-Tanbīh,} p. 114 (locus libri \textit{Mafātīḥ} ibi adductus nunc in edit. van Vloten est p. 113: \AR{بطليموس الاريب بن اديب}).

\textit{Ptolemaeus Cleopatra.} Pro viro interdum habetur; vide quae narrat \Name{al-Bīrūnī}, \textit{Chron.,} \Ln{35}p. 92 text., 103 vers.

\textit{Alexander filius Mammaeae,} \Gr{Ἀλέξανδρος Μαμαίας}, seu Alexander Severus, est in cod. Escur. \textit{Aleksandros Brnmā} (\AR{برنما}), in codicibus \Name{al-Bīrūnī}, \textit{Chron.} p. 94 text., \textit{Aleksandros} \textit{Bzymā} (\AR{بزيما}), quod originem Syriacam ostendit. Primus enim Arabicus huius tabulae interpres Syriacum \RtoL{\Wd{SY}{ܒܰܪ} \Wd{SY}{ܡܳܡܳܐ}} \textit{bar Māmā} « filium Mammaeae » pro unico vocabulo habuit, Alexandri \Ln{40}cognomine; qua re \AR{برمما} \textit{Barmamā} scripsit, a librariis postea varie corruptum. — Forma Syriaca genuina nominis \Gr{Μαμαία} est \RtoL{\Wd{SY}{ܡܡܐ}} \textit{Māmā,} in inscriptionibus Phoeniciis \RtoL{\Wd{HE}{ממה}}, in Palmyrenis \RtoL{\Wd{HE}{ממי}} (cfr. \Name{Nöldeke}, \textit{Beiträge zur semitischen Sprachwissenschaft,} Strassburg 1904, p. 94); qua \Nal{195}re optime \Name{Abū ’l-faraǵ} ed. Ṣālḥānī p. 126, e Syriacis fontibus recepit « \textit{Aleksandrūs,} cuius matris nomen erat \textit{Māmā} ». — Traditio autem Arabica quae ex \textit{Graeco} manat, genitivum Graecum \Gr{Μαμαίας} servat, quem pro Alexandri cognomine habuit; ita \Name{al-Mas‘ūdī}, \textit{Prairies} II, 306, \textit{al-Iskandar Māmayās;} \Name{al-Mas‘ūdī}, \textit{at-Tanbīh} p. 133, « \textit{al-Ikṣandros} \Ln{5}(\AR{الاكصندرس}) et cognominatur \textit{Māmayās} », sicut etiam \Name{Ibn al-Athīr}, ed. Kahirensis, t. I, p. 143 (perperam 145 impressum) in altero regum catalogo habet.

\textit{Decius.} In \textit{Canone} \Gr{Δέκιος}, et apud \textit{historicos} Arabum scriptores \textit{Dāqiyūs, Daqyūs, Dīqiyūs.} Sed \Name{al-Battānī} \textit{Dāqiyānūs,} ut semper hic rex vocatur in \textit{Arabico-Muslimicis} redactionibus fabulosae narrationis de « gente cavernae » (\textit{ahl al-kahf}) i. e. de septem Dormientibus\Ln{10} Ephesi; \textit{Deqyānūs} apud \Name{al-Ḥasan al-Qummī an-Naysābūrī}, \textit{Tafsīr} (in marg. \textit{tafsīr} aṭ-Ṭabarī) t. XV, p. 114; \Name{ath-Tha‘labī}, \textit{‘Arā’is al-maǵālis,} Kahirae 1297 heg., p. 369 sqq.; \Name{az-Zamakhsharī}, \textit{al-Kashshāf,} Kahirae 1307 heg., t. I, p. 567; \Name{al-Bayḍāwī} ed. Fleischer, t. I, p. 559 seq.; \Name{ad-Damīrī}, \textit{Ḥayāt al-ḥayawān,} Kahirae 1311 heg., t. II, p. 240–45 (s. v. \AR{كلب}); [Pseudo-] \Name{Ibn Iyās}, \textit{Badā’i‘ az-zuhūr,} Kahirae 1310 heg., \Ln{15}p. 182–85, etc. — \Name{Aṭ-Ṭabarī} in \textit{Annalibus,} ser. I, t. II, p. 778 (de septem Dormientibus agens) ac magno in Qoranum \textit{Commentario} t. XV, p. 123–26, 128, 134–38, \textit{Daqīnūs} \AR{دقينوس}. Nomen exstat in vico \textit{Shahr-i-Daqyānūs} « Deciani urbs » quo sunt ruinae urbis Ǵiruft (vide tabulas geographicas nr. 255). — Miro modo \textit{Daqyūs} a \textit{Daqyānūs} distinguit lexicon \textit{Qāmūs} inscriptum eiusque Commentarius \textit{Tāǵ al-‘arūs,} ed. altera, t. IV, p. 152: \AR{)دقيوس بالفتح( اسم )ملك( اعجمي )اتخذ مسجدًا على اصحاب الكهف( زاد الصاغاني )ودقيانوس( اسم )ملك هربوا منه( وقصتهم مذكورة}\Ln{20}. — In scriptis Syriacis \RtoL{\Wd{SY}{ܕܩܝܘܣ}} vel \RtoL{\Wd{SY}{ܕܩܝܣ}} \textit{Deqyūs;} unde \textit{Daqyūs} in historia \textit{Arabico-Christiana} septem Dormientium apud \Name{I. Guidi}, \textit{Testi orientali inediti sopra i Sette Dormienti di Efeso,} in Memorie dell’Accad. dei Lincei, Classe di scienze morali, ser. III, t. XII, 1884, p. 391, adn. 1; tamen \textit{Deqyānūs} in alia narratione \textit{Arabico-Christiana} apud \Name{Guidi} p. 301. In \textit{Synaxario} \Ln{25}Arabico-Coptico Iacobitarum \textit{Dākiyūs} (\Name{Guidi} p. 426), ex fonte Graeco, cum quo Aethiopicum {\Wd{ET}{ዳክዮስ፡}} \textit{Dākyōs} congruit, semper in libris sub Zar’a Yā‘qōb (1434–1468 Chr.) conscriptis occurrens (apud \Name{Guidi} p. 406–19 et 429), vel cum {\Wd{ET}{ዳኬዎስ፡}} \textit{Dākēwōs} Synaxarii Aethiopici (apud \Name{Guidi} p. 427). — Formam \textit{Dāqiyānūs} vel \textit{Deqyānūs} vel \textit{Daqīnūs} puto e scriptura Syriaca ortam, ob \RtoL{\Wd{SY}{ܕܩܝܘܣ}} male \RtoL{\Wd{SY}{ܕܩܝܢܘܣ}} lectum\PrNote{1}{195}{Cfr. M. J. \Name{de Goeje} sententiam: « Daarentegen hebben de Arabische, naar mijne meening uit oude Syrische bronnen afkomstige, berichten Dakianus » (\textit{De legende der Zevenslapers van Efeze,} in Verslagen en Mededeelingen der kon. Akad. van Wetenschappen, Afdeeling Letterkunde, 4\textsuperscript{e} reeks, deel III, Amsterdam 1900, p. 12).}.

\Ln{30}\textit{Iulianus} « \textit{paganus} » (p. 2 et 3). Arabice \textit{al-ḥanīf,} eodem sensu quo vox Syriaca \textit{ḥanpā;} in Graeco \Gr{παραβάτης} « apostata ». De illa verbi \textit{ḥanīf} significatione vide Glossarium De Goeje ad \Name{al-Mas‘ūdī}, \textit{at-Tanbīh,} p. \textsc{xvii–xviii}.

\textit{Heraclius} (\textit{Hiraqlis} et \textit{Hiraql}) « \textit{sapiens} » (p. 2 et 3). In codice \AR{صاحب العرب} \textit{ṣāḥib al--‘arab} « dominus arabum », quod t. III, p. 230 ac 231 servavi, licet nullo modo explicare \Ln{35}possem; item versio Hispanica paulum infra adducenda: « Hercules \textit{el de los Alaraues} ». Legendum duco \AR{صاحب العرف} \textit{ṣāḥib al-‘irf} « dominus cognitionis, cognitione praeditus »; littera \AR{ف} in scriptura maghrebina punctum inferne habet, qua re facillime cum \AR{ب} confunditur. Coniectura mea innititur \Name{al-Bīrūnī}, \textit{Chron.,} p. 96 text., 105 vers., ubi \textit{Hiraqlis al-ḥakīm} « Heraclius sapiens ». Cur ita vocatus non bene intelligo; in Graeco \Gr{Ἡράκλειος} tantum. Fortasse \Ln{40}quod Heraclius imperator de rebus astronomicis scripsit; fragmentum eius chronologicum memoravi t. I, p. 244–45. Anno 618 Chr. luculentam in Tabulas Manuales Ptolemaei expositionem\Nal{196} composuit, qua supputationes Solis, Lunae, quinque planetarum docuit, sicut apparet ex \Name{Iac. Morellii} \textit{Bibliotheca manuscripta Graeca et Latina,} Bassani 1802, p. 205–06 et 209; cfr. etiam \Name{Stephani} philosophi (priore VIII Chr. saeculi medietate) fragmentum de arte mathematica editum in \textit{Catalogo codicum astrologorum Graecorum,} fasc. II, Brussellis 1900, \Ln{5}p. 182: \Gr{Ὅ τε γὰρ Πτολομαῖος} [sic] \Gr{τοῖς ἀπὸ τοῦ Ναβουχοδόνοσορ ἔτεσιν ἐχρήσατο καὶ μησὶν Αἰγυ}- \Gr{πτιακοῖς, ὁ δέ γε Θέων καὶ Ἡράκλειος καὶ ὁ Ἀμμώνιος τοῖς τοῦ Φιλίππου καὶ μησὶν Αἰγυπτιακοῖς}. — Aḥmad ibn ‘Abd al-ḥalīm \Name{Ibn Taymiyyah} in libro \textit{takhǵīl ahl al-inǵīl} « vituperationis asseclarum Evangelii »\PrNote{1}{196}{Apud L. \Name{Marraccium}, \textit{Alcorani textus} \textit{universus,} Patavii 1698, t. I (Prodromus ad refutationem Alcorani), pars I, p. 44. — Heraclium tanquam verum Prophetam Mahometum coluisse affirmat idem \Name{Ibn Taymiyyah}, \textit{ar-risālah al-qubruṣiyyah,} Kahirae 1319 heg., p. 15. — Obiit auctor primo diluculo (\textit{saḥar}) diei Lunae 20 dhū ’l-qa‘dah 728, i. e. ultima nocte inter diem Dominicam 25 et diem Lunae 26 Septembris 1328 (« Dienstag 22. Ḏù ’lqa‘da = 29 Sept. » apud \Name{Brockelmann} II, p. 101 falsum, ac e \Name{Schreiner}, ZDMG, LII, 1898, p. 562 repetitum; falsum quoque « primo diluculo diei Lunae 10 dhū ’l-qa‘dah » apud \Name{Ibn al-Ālūsī}, \textit{Ǵalā’ al-‘aynayn,} Būlāq 1298 heg., p. 9, unde fluxit in biographiam antepositam libro \Name{Ibn Taymiyyah}, \textit{al-wāsiṭah bayn al-khalq wa ’l-ḥaqq,} Kahirae 1318 heg., p. 8).}, Heraclium imperatorem affirmat insignem astrologum fuisse, ac e stellarum motibus adventum « Regis circumcisionis », nempe Muḥammad, cognovisse; sed, \Ln{10}iuxta vetustiores Arabicas traditiones\PrNote{2}{196}{\textit{Kitāb al-Aghānī} t. VI, p. 94; \Name{aṭ-Ṭabarī}, \textit{Annales,} ser. I, t. III, p. 1561 sq.}, eum Heraclius in somnio viderat. Narrant alii Heraclium, epistula Prophetae accepta, ad novam religionem se populumque suum convertere primo voluisse, sed principum populique minas irritum tale consilium fecisse\PrNote{3}{196}{\textit{Aghānī} VI, p. 94–96 (cfr. XV, p. 58, l. 14-15); \Name{aṭ-Ṭabarī}, l. c., p. 1562-68; \Name{Ibn Sa‘d} apud \Name{Wellhausen}, \textit{Skizzen,} t. IV (Berlin 1899) p. 2 text., 98 vers.; \Name{al-Wāqidī}, vers. Wellhausen, p. 329; \Name{Ibn al-Athīr}, Kahirae 1301-02, t. II, p. 101–02 (ed. Tornberg II, p. 162-63); \Name{al-Bukhārī}, Būlāq 1289 heg., t. I, p. 3-5, II, p. 130-31 (ǵihād), III, p. 93-94 (tafsīr, ad Qor. III, 57).}. — Philosophorum concilium apud Heraclium (\textit{Hiraql}) regem, eorumque de musica sententias, ex auctoritate \AR{امٮوس} (Ammonii?) commemorat \Name{al-Kindī} (IX saec. Chr.) in inedito de musica libello, \Ln{15}tract. II, cap. IV, apud \Name{Steinschneider} ad \Name{Baldi} p. 437 (extr. 12, cum additamentis). — Demum non impossibilis censenda est aliqua cum mythico \textit{Hiraql} (Heraclio aut Hercule) confusio, quem \Name{Ibn al-Qifṭī} (in adnot. Flügel ad \textit{Fihrist,} t. II, p. 125) dicit « sapientem (\textit{ḥakīm}) Babylonium, unum e septem sapientibus » qui olim septem templis Babylonis praefuissent. Huic Hiraql tribuit \Name{an-Nadīm}, \textit{al-Fihrist,} p. 270 et 285, librum \textit{ad-dawāyir wa} \Ln{20}\textit{’d-dawālīb} « de rotis [omnimodis] et rotis aquariis »\PrNote{4}{196}{\textit{Dawāyir} verti « rotas omnimodas »; cfr. \textit{Le livre des appareils pneumatiques et des machines hydrauliques de} \Name{Philon de Byzance} \textit{édité} \textit{d’après les versions arabes et traduit par Carra} \textit{de Vaux,} in Notices et extraits des mss. de la Bibliothèque Nationale, t. XXXVIII, Paris 1902, p. 29, 30, 231.}; eidem aut alii Hiraql magnum de \textit{alchymia} librum ipse \Name{an-Nadīm}, p. 353. l. 24, atque p. 354, l. 27, et \Name{Ḥāǵǵī Khalīfah} ed. Flügel, t. V, p. 171 (cfr. etiam \Name{Steinschneider}, \textit{Die arabischen Uebersetzungen aus} \textit{dem Griechischen,} in Zeitschr. d. deutsch. morgenl. Gesellsch., t. L, 1896, p. 362, ubi alchymiae scriptor dicitur, quo fundamento nescio, ipse Heraclius imperator esse). — In Bibliotheca \Ln{25}Nationali Parisiensi codex Arabicus XIII saeculi Chr. asservatur, quem Catalogus impressus (nr. 178, 3\textsuperscript{o}) ita describit: « Comment Sibylle (\AR{سبلا}) fille de Héraclius (\AR{هرقل}), chef des philosophes, expliqua le songe que cent hommes eurent, la même nuit, dans la ville de Rome, sous le règne d’Auguste César ». — Mythicus Hercules est cuius imago in codice quodam Graeco Bononiensi occurrit, subscripta \Gr{Ἀστρονόμος ὁ Ἱρακλῇς} (\textit{Catal. codd. astrologorum Graecorum,} \Ln{30}fasc. IV, 1903, p. 45); cfr. \Name{Bouché-Leclercq}, \textit{L’astrologie grecque,} p. 577: « C’est bien \Nal{197}l’Hercules de Tyr que Nonnus appelle \Gr{ἀστροχίτων} (XL, 408, 579), \Gr{πρόμος ἄστρων} (ibid. 567). Cet Hercule fait un cours d’histoire à Bacchus et lui fait cadeau de sa robe constellée, la vêtement légendaire des astrologues ».

Conspectum intervallorum iuxta \textit{Hispanicam} versionem (f. 29,r.) nunc praebebo: « Lo \Ln{5}que a entre Nabuchodonosor el primero fata la muerte de Alexandro el primero .CCCC. et .XXIIII.\PrNote{1}{197}{Legit \AR{تكد} ut in cod. Escurialensi; vide supra p. 192.} annos egipcianos. ⸿ Et depues [sic] regno Phelippo padre de Alexandre el Macedonio. et ouo entrel. et entrel començamiento del regnado de Augusto el primero cesar .CC. et .LXIIII.\PrNote{2}{197}{Perperam legit \AR{رصد} pro \AR{رضد} 294.} annos. ⸿ Et desde que regno Cesar Augusto el romano. fata el començamiento del regno de Dioclecianos el xristiano .CCC. et .XIII. annos. ⸿ Et desde que \Ln{10}regno Dioclecianos fata el començamiento del regno de Bolianoz\PrNote{3}{197}{Legit \AR{بليانس}, ut cod. Escur. hac pagina habet, pro \AR{يليانس} (cod. Esc. f. 155,r. \AR{بوليانس}); omisit \textit{al--ḥanīf} « paganum ».} .LXXVII. annos. ⸿ Et despues mataron\PrNote{4}{197}{Legit \AR{قتل} « interfectus est » pro \AR{ملك} « regnavit ».} a Bolianoz. et tornosse el regno a los xristianos assi como fue.\PrNote{5}{197}{Textum corruptum manifeste interpretari nescivit; postea duorum annorum intervallum omisit.} Et fue del començamiento del regno de Dioclecianos. fata el comienço que regno Hercules el de los Alaraues .CCC. et .XXVI.\PrNote{6}{197}{Legit \AR{سكو} ut cod. Escur.} annos. ⸿ Et desi regnaron los Alaraues del començamiento de la alhigera. fata que regno Mauya que fue de fiios de Vmaya. depues [sic] de \Ln{15}la muerte de Ahly aben Abitali\PrNote{7}{197}{I. e. ‘Alī ibn Abī Ṭālib; deest incisum in cod. Escur.} .XXXIX. annos. et finco el regnado en los fijos de Vmaya. fata que se torno a los fijos de Alahbez a complimiento de .C. et .XXVII. annos de la alhigera ».
\NHead{T02}{\textit{Ad pag. 4-6.} — \textbf{Tabula khalifarum.}}{Ad pag. 4-6. \9040\024 Tabula khalifarum.}

Eadem\PrNote{8}{197}{Textus Arabicus in t. III, p. 231-34. In versione Hispanica omissae.}, usque ad al-Muṭī‘ mortuum (336 heg.) porrecta apud \Name{al-Mas‘ūdī}, \textit{Prairies,} t. IX, p. 38–49, qui se \Name{al-Battānī} praesertim secutum esse fatetur; eadem etiam, usque\Ln{20} ad al-Muktafī mortuum (334 heg.) perducta, at summis annorum omissis et non sine erroribus, apud \Name{Ḥamzah} p. 156–58 text. Iuvat nonnulla ex \Name{al-Mas‘ūdī} l. c., p. 38–39 referre: « In anteriore huius libri parte iam peculiare caput constitueramus pro regum chronologia .... usque ad hoc tempus, deducta e supputatione atque ex iis quae narrantur in libris biographiarum,\Ln{25} historiarum ac eorum qui historiae khalifarum et regum vacaverunt. Sed illo loco non exposueramus quae in astronomicis operibus (\textit{fī kutub az-zīǵāt}) narrant astronomi (\textit{aṣḥāb an-nuǵūm}) sua temporum ratione innitentes. Hoc igitur capite omnia quae illi in astronomicis operibus statuerint ab hegira ad nostrum tempus memorabimus, ut libri utilitas augeatur et cognitio discrepantiae inter historicos ac caelestium rerum scriptores deprehendatur\Ln{30} ». Postea, p. 48–49: « Inter hanc et historicorum biographorumque chronologiam discrepantia (\textit{tafāwut}) est ob incrementa (\textit{ziyādāt}) mensium et dierum. In chronologia ab hegira ad hoc tempus statuenda usi sumus iis quae in operibus astronomicis invenimus; nam qui huic [rerum caelestium] arti vacant tempora illa accurate servant (\textit{yurā‘ūn}) eorumque cognitionem absolutissime definitam (\textit{‘alà ’t-taḥdīd}) adipiscuntur. Quae retulimus, ex opere \Ln{35}astronomico Abū ‘Abd Allāh Muḥammad ibn Ǵābir \Name{al-Battānī}\PrNote{9}{197}{In edit. \AR{البناني}, qua re in versione Gallica \textit{Bennani.}} aliisque astronomicis operibus sumpsimus ». — De tabulis chronologicis vide etiam \Name{al-Mas‘ūdī}, \textit{at-Tanbīh,} p. 329.

\Nal{198}Anni et menses huius tabulae lunares sunt, iuxta Muslimorum calendarium. De hegira die Iovis constituta in adnot. ad tabulam p. 7 dicam.

« \textit{Khalifarum iustorum} » nomen in inscriptionibus servavi, sicut in codice inveneram. Sed plerumque nonnisi quatuor priores khalifae ita vocantur; nec impossibile est nomen, ab \Ln{5}\Name{al-Battānī} quatuor illis dumtaxat praepositum, amanuensium errore etiam reliquis omnibus tributum esse.

\textit{Banū Hāshim,} in initio p. 5 memorati, tribus vel gens sunt a qua khalifae ‘Abbāsidae originem ducebant.

Discrepantiae ab \Name{al-Mas‘ūdī} minimi sunt momenti, ut ex earum conspectu patebit:
\begin{LBlock}{0.0mm}{0.0mm}
\RawBlock{\hspace*{14mm}\begin{tabular}{@{}l@{\hspace{6mm}}r@{\hspace{2.2mm}}r@{\hspace{2.2mm}}r@{\hspace{3mm}}|@{\hspace{3mm}}r@{\hspace{2.2mm}}r@{\hspace{2.2mm}}r@{\hspace{3mm}}||@{\hspace{3mm}}r@{\hspace{2.2mm}}r@{\hspace{2.2mm}}r@{\hspace{3mm}}|@{\hspace{3mm}}r@{\hspace{2.2mm}}r@{\hspace{2.2mm}}r@{}}
& \multicolumn{6}{c||}{\Name{al-Battānī} p. 4} & \multicolumn{6}{c}{\Name{al-Mas‘ūdī} IX, 42}\\[3pt]
‘Omar ibn ‘Abd al-Malik & 2\sa & 5\sm & \textit{13}\sd & 100\sa & 6\sm & \textit{26}\sd & 2\sa & 5\sm & \textit{15}\sd & 100\sa & 6\sm & \textit{28}\sd\\
Yazīd ibn ‘Abd al-Malik & 4 & 0 & 1 & 104 & 6 & \textit{27} & 4 & 0 & 1 & 104 & 6 & \textit{29}\\
Hishām ibn ‘Abd al-Malik & 19 & 8 & \textit{9} & 124 & 3 & 6 & 19 & 8 & \textit{7} & 124 & 3 & 6\\[8pt]
& \multicolumn{6}{c||}{\Name{al-Battānī} p. 5} & \multicolumn{6}{c}{\Name{al-Mas‘ūdī} IX, 46}\\[3pt]
al-Mutawakkil & 14\sa & 9\sm & \textit{9}\sd & 246\sa & 9\sm & \textit{3}\sd & 14\sa & 9\sm & \textit{7}\sd & 246\sa & 9\sm & \textit{1}\sd\\
al-Muntaṣir & 0 & 6 & 0 & 247 & 3 & \textit{3} & 0 & 6 & 0 & 247 & 3 & \textit{1}\\
al-Musta‘īn & 2 & 9 & 3 & 250 & 0 & \textit{6} & 2 & 9 & 3 & 250 & 0 & \textit{4}\\
usque ad al-Mu‘tazz & 0 & 0 & \textit{8} & 250 & 0 & 14 & 0 & 0 & \textit{10} & 250 & 0 & 14\\
\end{tabular}}
\end{LBlock}

\Ln{10}Omnes qui post \textit{al-Muktafī} memorantur (Italicis seu inclinatis litteris expressi), quoniam seriore aetate quam \Name{Albatenii} fuerunt, manifeste ab aliquo lectore additi sunt, qui in annorum \textit{al-Muqtadir} summa perperam 18 dies loco 11 posuit et reliquas summas igitur etiam vitiavit. Nec parvae sunt in his interpolatis discrepantiae ab \Name{al-Mas‘ūdī}.

Sed fortasse ultimus khalifa ab \Name{al-Battānī} memoratus erat \textit{al-Mu‘taḍid;} numeri enim \Ln{15}sequentis al-Muktafī cum \Name{al-Mas‘ūdī} IX, 47 non congruunt:
\LCenter{\Name{al-Battānī} 6\sa\ 6\sm\ \textit{4}\sd\ \ |\ \ 294\sa\ \textit{9}\sm\ \textit{26}\sd\ \ ||\ \ \Name{al-Mas‘ūdī} 6\sa\ 6\sm\ \textit{20}\sd\ \ |\ \ 294\sa\ \textit{10}\sm\ \textit{12}\sd}

Historici scriptores, sicut \Name{aṭ-Ṭabarī}, ser. III, t. V, p. 2280, \Name{al-Mas‘ūdī}, \textit{at-Tanbīh,} p. 371 (ubi \AR{وستّة اشهر} inserendum), aliique, khalifatum al-Muktafī 6 annorum, 6 mensium, 19 dierum faciunt.

\Ln{20}Rogo demum ut p. 5, ult. l., pro codicis \AR{كح} 28 restituantur \AR{كج} 23 anni.
\NHead{T03}{\textit{Ad pag. 7.} — \textbf{Signa annorum Arabicorum.}}{Ad pag. 7. \9040\024 Signa annorum Arabicorum.}

Tabulam auctor memorat t. I, p. 71 (cap. XXXII), explicat p. 145 (adp. A).

Duae signorum rationes occurrunt; altera, quam I vocabo, in sinistra paginae parte, altera (II) in dextera. Mihi II, in Hispanica versione (f. 29,r.) omissa, \textit{spuria} videtur; inutilis \Ln{25}prorsus cum iam I praebeatur, et altera minus commoda, quia ad signum anni dati reperiendum necesse est signo illius anni in tabula scripto signum mensis al-muḥarram semper addere. Signum primi anni hegirae erit nempe 7 + 5 = 5, signum secundi 4 + 5 = 2, etc. Iuxta rationem I signum anni iam in tabula est, nec additio requiritur nisi ad invenienda signa mensium qui primo (al-muḥarram) subsequuntur. \Name{Al-Battānī}, l. c., rationem I exponit; II ne \Ln{30}memorat quidem\PrNote{1}{198}{Tertia ratio ex opere \Name{Maslamah al-Maǵrīṭī}, in tabulis spuriis f. 240,v. et 241,r.}.

\Nal{199}Signa annorum collectorum iustis esse unitate minora \Name{al-Battānī} monet; cur ita factum exposui t. I, p. 323.

« Anni collecti » (\textit{sinūn maǵmū‘ah}) significant, apud astronomos Arabicos, summam annorum ab epocha aerae, non annorum spatium a quocumque temporis momento numeratum. \Ln{5}« Anni singuli » vel, ut Arabice vocantur, « expansi » (\textit{sinūn mabsūṭah}), sunt anni singillatim sumpti, a quocumque tempore numerati. Nomina annorum \textit{collectorum} et \textit{expansorum} e scriptis Arabicis in \textit{Tabulas Toletanas, Alphonsinas} aliasque multas aevi medii et recentiores irrepserunt.

Apud Arabes, ut apud Latinos veteres et astronomos omnes, hebdomada a die dominica \Ln{10}(feria prima) orditur; sabbatum (feria septima) hebdomadam concludit.

\Name{Al-Battānī} epocham hegirae ponit \textit{die Iovis} (feria quinta) 15 Iulii 622 Chr. Ex astronomis Arabicis\PrNote{1}{199}{Sicut astronomi, ita astrologi diem Iovis 15 Iulii 622 pro epocha aerae habere solent; e quibus \Name{al-Kindī} apud O. \Name{Loth}, \textit{al-Kindî als Astrolog,} in Morgenländische Forschungen, Festschrift an H. L. Fleischer, Leipzig 1875, p. 294. — Cum 3624 dierum faciant intervallum inter aeras hegirae et Iezdegerdis, patet in eadem sententia versari \Name{Albumasar} [Abū Ma‘shar] \textit{de magnis coniunctionibus,} Venetiis 1515, tract. IV in fine, ac tract. VIII, diff. 2; et \Name{Alchabitium} [al-Qabīṣī], diff. IV, cap. VI, fol. dd 3,r. edit. 1485, vel f. 17,r. edit. 1521 (titulos ambarum dedi t. I, p. 309, adn. 1).} quos inspexi, soli \Name{Ḥabash} et \Name{al-Khāzinī} (f. 22,v. etc.) usum civilem Muslimicum sequuntur epochae hegirae die Veneris (feria sexta) 16 Iulii constituendae. Iuvat quae \Name{Ḥabash} f. 2,v. narrat suis ipsis verbis referre: « Cum sacrarum traditionum narratores\PrNote{2}{199}{\textit{Ruwāt al-ḥadīth,} i. e. qui dicta et facta Prophetae eiusque sociorum diligentissime collecta tradebant.}\Ln{15} et viros computandi peritissimos invenissem novilunium (\AR{مستهَلّ}) al-muḥarram anni quo Arabicus\PrNote{3}{199}{Ex ipso \textit{Qorano} apparet Qoranum esse « \textit{librum Arabicum} », vel « \textit{claro Arabico sermone} \textit{scriptum} », omnesque Prophetas qui ante Muḥammad fuerint ad alias quam Arabicam nationes missos. Unde nomen « \textit{Prophetae Arabici} » quo saepe Muḥammad vocatur, praesertim in initio ac fine carminum interiectorum popularibus iisque longissimis narrationibus \textit{Sīrat Banī Hilāl} inscriptis ac res gestas gentis Banī Hilāl concelebrantibus (in editt. Berytensibus, a Christianis factis, illi primi ultimique versus omittuntur).} Propheta Muḥammad (propitius est salutemque aeternam praestat ei Deus et purae genti eius domus) feria quinta ponere, investigavi verumne hoc esset (\AR{يصحّ}) iuxta computationem. Coniunctionem luminarium ad novilunium al-muḥarram anni primi hegirae reperi fuisse Mekkah in urbe post mediam noctem cuius mane (\AR{صبيحة}) feria quarta [i. e. dies \Ln{20}Mercurii] fuit, ac supputando inveni apparitionem Lunae novae in Mekkah fuisse nocte diei Veneris novilunium al-muḥarram anni hegirae. Igitur nihil invenimus quod feriam quintam [diem Iovis] indicaret in coniunctione aut in apparitione; unde nobis patuit gentem illam al-muḥarram a nocte diei Iovis iuxta usum communem dumtaxat computasse, toto calculo suo mensem dhū ’l-ḥiǵǵah elapsum [statuendo] 29 dierum fuisse\PrNote{4}{199}{Triginta dierum fuerat iuxta peculiarem \Name{Ḥabash} intercalandi rationem, qua ultimus annus cycli tricennalis pro bisextili habetur; cfr. t. I, p. 323. Ab hegira novus ciclus orditur.}. Igitur ad apparitionem \Ln{25}Lunae novae reversi sumus, et initium al-muḥarram anni primi hegirae constituimus nocte diei Veneris in Mekkah, [cuius] mane dies XXVIII mensis afrawardīn-māh anni 44 ab Abarwīz\PrNote{5}{199}{Chosroes II, cuius regnum a die 27 Iunii 590 Chr. supputatum esse certissime constat; vide \Name{Tabari}’s \textit{Geschichte der Perser und Araber zur} \textit{Zeit der Sasaniden übers. von Th. Nöldeke,} Leiden 1879, p. 430-31, \Name{Th. Nöldeke}, \textit{Zur persischen Chronologie,} in ZDMG., t. L, 1896, p. 141, et etiam tabulas omnes Sāsānidarum regum apud \Name{al--Bīrūnī}, \textit{Chron.,} p. 121-31 text., 123-28 vers. Ergo 16 Iulii 622 fuit XXVIII dies mensis afrawardīn anni 32 (non 44 ut in codice Ḥabash) a Chosroe II rege.} rege, et 9 annis ac 338 diebus ante Yazdaǵird regem. Item nocte cuius mane \Nal{200}fuit XVI dies tammūz [Iulii] anni 933 Alexandri; et a primo die tishrīn prioris\PrNote{1}{200}{Seu Octobris; iuxta communem usum (ab \textit{Albateniano} diversum) annos Seleucidarum a I Octobris computat.} ad XV tammūz, toto XV computato, 288 dies fuerunt. Item mane XXIII diei mensis kiyahk anni 1389 a Bukhtanaṣṣar; et a primo die tūt ad XXII kiyahk, die XXII computato, 112 dies fuerunt, qui, additis quinque epagomenis (\textit{al-ayyām al-lawāḥiq}), 117 fiunt. Hos \Ln{5}quinque propterea adiecimus quia a [mense Persico] daymāh\PrNote{2}{200}{Aera Nabonassaris die I daymāh incepit.} numeramus, [ex quo] cum 12 elapsi sunt annus Coptorum perfectus est ».

Iuxta civilem Muslimorum usum dies ab occasu Solis computatur, ita ut nox ad sequens mane pertineat. Astronomi diem a meridie supputant (t. I, p. 221); ergo nox diei Veneris iuxta usum civilem fit apud eos nox diei Iovis. Diei discrepantia in epocha hegirae ita explicatur. \Ln{10}\Name{Ḥabash} autem aliis calculis fretus est.

Usum mensium lunarium Mekkanis Propheta praecepisse videtur anno 9 hegirae, quo \textit{Qorani} IX, 36–37 versiculos probabiliter edidit\PrNote{3}{200}{Iuxta \Name{Nöldeke}, \textit{Geschichte des Qorâns,} Göttingen 1860, p. 166.}; praecepta anno sequenti in ultima sua contione iteravit\PrNote{4}{200}{\Name{Ibn Hishām}, ed. Wüstenfeld, p. 968–69; \Name{aṭ-Ṭabarī}, \textit{Annales,} ser. I, t. IV, p. 1753-54; omnesque sacrarum traditionum scriptores. De tota ea contione, varie tradita partimque fortasse ficta, cfr. \Name{Snouck Hurgronje}, \textit{Het mekkaansche feest,} Leiden 1880, p. 43–45. — Nullam certam rationem in chronologia rerum a Propheta gestarum habuisse vetustissimos historiae scriptores iure monet \Name{Ed.} \Name{Sachau}, p. \textsc{xxxv} praefationis suae in I partem tomi III operis \Name{Ibn Saad}, \textit{Biographien Muhammeds, seiner Gefährten und der späteren Träger} \textit{des Islams hrsg. von E. Sachau,} Leiden 1904 sqq.}. Quo calendario \Name{Mekkani} antea uterentur non liquet; doctissimorum virorum coniecturas vide apud A. \Name{Caussin de Perceval}, \textit{Mémoire sur le calendrier} \Ln{15}\textit{arabe avant l’Islamisme} (Journal Asiatique, ser. IV, t. 1, 1843, p. 342–79); \Name{Mahmoud} \Name{Effendi}, \textit{Mémoire sur le calendrier arabe avant l’Islamisme et sur la naissance et l’âge} \textit{du prophète Mohammad} (Journ. Asiat., V, 11, 1858, p. 109–92); A. \Name{Sprenger}, \textit{Ueber den} \textit{Kalender der Araber vor Muḥammad} (Zeitschr. d. deutsch. morgenländ. Gesellsch., t. XIII, 1859, p. 134-75); J. \Name{Wellhausen}, \textit{Reste arabischen Heidentums,} ed. altera, Berlin 1897, \Ln{20}p. 94–101; H. \Name{Winckler}, \textit{Altorientalische Forschungen,} ser. II, t. II (1900), p. 324–50, 374–81. Suam ipsam sententiam postea \Name{Winckler}\PrNote{5}{200}{\textit{Arabisch-Semitisch-Orientalisch, kulturgeschichtlich-mythologische Untersuchung,} Berlin 1901-02, p. 81–90 (= Mitteilungen der vorderasiatischen Gesellschaft, VI Jahrg., 1901, fasc. 4–5).} paulo mutavit, affirmans Prophetae tempore Mekkanos calendarium \textit{solare} habuisse, a Christianis Arabiae australis, Abrahah duce, post 525 Chr. allatum; Prophetam autem, post Mekkam anno 8 heg. captam, vetustissimum calendarium Mekkanorum \textit{lunare} restituisse quod ad cultum Dei lunaris Hubal olim pertinuisset.\Ln{25}

Nonnulli, quos \Name{aṭ-Ṭabarī} (\textit{Annales,} ser. I, t. III, p. 1250–56) recenset, epocham aerae ab ipso Muḥammad institutam dicunt; plurimi, rectius quidem, a khalifa ‘Omar anno 16 (vel 17 vel 18). Epocha est I dies al-muḥarram anni quo Propheta, ab urbe Mekkah secedens, al-Madīnah pervenit; quod, iuxta Arabicos et nostros astronomos, die Lunae 8 rabī‘ prioris \Ln{30}iuxta usum civilem (20 Sept. 622) fuit vel die Dominica 7 eiusdem (19 Sept.) iuxta astronomicam temporum rationem. Vide \Name{Mahmoud Effendi}, l. c., p. 121; \Name{Loth}, \textit{al-Kindî als Astrolog,} p. 293–94; \Name{al-Bīrūnī}, \textit{Chron.,} p. 330 text., 327–28 vers. Errant Arabes illi qui diem 12 rabī‘ I deligunt.

De codicis erroribus in annis bisextilibus designandis dixi t. I, p. 323, II; omnia ad \Name{Albatenii} mentem restitui.\Ln{35}
\NHead{T04}{\Nal{201}\textit{Ad pag. 8.} — \textbf{Signa mensium annorumque Romanorum.}}{Ad pag. 8. \9040\024 Signa mensium annorumque Romanorum.}

Huius tabulae, t. I, p. 71 (cap. XXXII) memoratae, auctor usum explanavit in adp. B (t. I, p. 146). Cur signa unitate sint deminuta et cur anni per 28 dividendi exposui t. I, p. 323.

In tabulis similibus apud \Name{al-Bīrūnī}, \textit{Chron.,} p. 195 text., 175 vers., et \Name{Oloug Beg}, \Ln{5}p. 18 text., 17 vers., nulla deminutione signa afficiuntur, et aerae initium prima die Octobris, ut communis est mos, non Septembris constituitur.

Columna bisextilium praebet sexagesimas partes diei. Cum annus Romanus 365 $\qfrac{1}{4}$ dierum seu 365 $\qfrac{15}{60}$ sit, sexagesimae sibi ipsis adiectae diem integrum intercalandum quarto quoque anno conficiunt.

\Ln{10}Nomina Latina mensium puto ab \textit{interpolatore Arabico-occidentali} addita. Nunquam ab \Name{al-Battānī} in capitibus de chronologia memorantur; differunt etiam a nominibus apud scriptores \textit{Arabico-orientales}\PrNote{1}{201}{Iique paucissimi sunt: \Name{Ḥabash} f. 4,v., qui ea appellat nomina « mensium Graecorum (\textit{al-yūnāniyyīn}) »; \Name{al-Bīrūnī}, \textit{Chron.,} p. 50 text. (59 vers.) et 71 text. (83 vers.), « menses Graecorum » aut « Romanorum »; Chems eddin Abou Abdallah Mohammed \Name{ed-Dimichqui}, \textit{Cosmographie, texte} \textit{arabe publié d’après l’édition commencée par C.} \textit{M. Fraehn par M. F. Mehren,} St. Pétersbourg 1866, cap. IX, sect. 8, « menses Graecorum et Romanorum ». — \AR{ذقمبرس} in subscriptione codicis Arabico--Christiani, in Syria anno 1188 Alexandri, 877 Chr., exarati (vide periodicum \textit{al-Mashriq,} t. VI, 1903, pag. 1011).} occurrentibus, scilicet: \textit{yānuwāriyūs, fībruwāriyūs, marṭiyūs, abrīliyūs, māyūs, yūniyūs, yūliyūs, aghūsṭūs, sābṭānbriyūs, oqṭūmbriyūs, nuwāmbriyūs, dīqembriyūs,} quae e Graecis proveniunt: \Gr{Ἰανουάριος, Φεβρουάριος, Μάρτιος, Ἀπρίλλιος}, \Ln{15}\Gr{Μάϊος, Ἰούνιος, Ἰούλιος, Αὔγουστος, Σεπτέμβριος, Ὀκτώβριος, Νοέμβριος, Δεκέμβριος}. Apud \textit{Arabes} \textit{orientales} nomina directe e \textit{Latino} aut linguis \textit{Neolatinis} sumpta nonnisi XII saeculo Christi innotuere, per Cruciatorum bella et per foedera ab Italicis praesertim rebuspublicis cum Aegypti dynastibus inita\PrNote{2}{201}{Ut \textit{māy, yūniyuh, aghusht,} in foederibus XII ac XIII saec. inter Genuenses et Aegyptum, apud M. \Name{Amari}, \textit{Nuovi ricordi arabici su la storia di} \textit{Genova,} Genova 1873, p. 5, 10, 16 (= Atti della Società Ligure di storia patria, t. V).}; unde factum est ut hoc nostro tempore menses calendarii Iuliani ab Arabibus \textit{Aegypti} ita designentur: \textit{yanāyir, fabrāyir, mārs, abrīl, māyū, yūniyah, yūliyah,\Ln{20} oghusṭus, sebtembar, oktūbar, nōfembar, dīsembar.} — Miro modo \textit{mārt, māyus} et \textit{oghostūs} (\AR{اغستوس}) soli recepti sunt in annum Iulianum quo \textit{Turcae,} post 1675 Chr., in rebus ad aerarium spectantibus utuntur, dum reliqui menses Syriacis nominibus vocantur.

Nomina huius tabulae spuria, etiam in tabula f. 241,v. (ex opere Arabico-Hispani \Name{Maslamah al-Maǵrīṭī} sumpta) occurrentia, haec sunt: \textit{yannayr, fabrayr, mārs, ibrīl, māyuh,\Ln{25} yūniyuh, yulyuh} (\AR{يليه}), \textit{aghusht, sutambar, aktūbar, nuwanbar, duǵanbar.} Eadem (paulum mutatis \textit{marsuh, ibrīr, yūliyuh}) appellantur « menses \textit{occidentalium} » (\AR{المغاربة}) ab \Name{al-Bīrūnī}, \textit{Chron.,} p. 50 et 71 text., 59 et 83 vers.; et in astrolabio occurrunt anno 420 heg. (inc. 19 Ianuar. 1029) Toleti confecto, paulum mutatis \textit{yūliyuh, shutanbar, dukanbar}\PrNote{3}{201}{F. \Name{Woepcke}, \textit{Ueber ein in der k. Bibliothek zu Berlin befindliches arabisches Astrolabium,} in Abhandl. der mathem. Klasse der k. Ak. der Wissensch. zu Berlin, Jahrg. 1858, p. 5.}. — Sub finem VI saec. heg. (XII Chr.), \Name{Ibn Ǵubayr}, scriptor Arabico-Hispanus, iter suum \Ln{30}per Siciliam describens memorat \textit{yannayr} (apud \Name{Amari}, \textit{Bibl. Arabo-sicula,} text. p. 96). \Nal{202}\textit{fabrayr} (p. 101) et \textit{duǵanbar} (p. 77, 94). — In opere \textit{Vocabulista in arabico pubblicato} \textit{da C. Schiaparelli,} Firenze 1871, in Hispania meridionali saec. XIII confecto, memorantur \textit{fibrayr, abrīl, māyuh, yūniyuh, yūliyuh, aghusht, shutanbar, nuwanbar, dhuǵanbar}\PrNote{1}{202}{In Siciliae \textit{Chronico Cantabrigensi} (apud \Name{Amari}, \textit{Biblioteca arabo-sicula,} textus, Lipsia 1857, p. 165–76), a Christiano Siculo quodam sub finem X saec. Chr. Arabice scripto, occurrunt \textit{ǵennāriyūh,} \textit{mārsuh, abrīl, māyuh, yūniyūh, yūliyūh, awsuh,} \textit{sutanbar, aktūbar, duǵanbar.} Post Panormum a Rogerio Comite, Normannorum duce, captam (1072 Chr.), \textit{yannār, marṭiyūs} seu \textit{mārsū, abrīl, māyū,} \textit{awsuh, sutanbar, aqtūbar, duǵanbar} invenio passim apud \Name{Cusa}, \textit{I diplomi greci ed arabi di Sicilia pubblicati} ecc., Palermo 1868-82. Item \textit{māyuh} et \textit{nuwanbar} in inscriptionibus annorum 1149 et 1153, apud \Name{Amari}, \textit{Le epigrafi arabiche di Sicilia,} parte II (iscrizioni sepolcrali), Palermo 1879-81, p. 87 et 96 (= Documenti pubbl. a cura della Società Siciliana per la storia patria, serie III, vol. I). — Demum \textit{abrīl, māyuh, yūniyuh, yūliyūh} \AR{يوليوه}, \textit{shutanbar, duǵanbar,} in foederibus inter Pisanos et dynastas Tuneti, Marocci, Hispaniae, apud \Name{Amari}, \textit{I diplomi arabi del R. Archivio Fiorentino,} Firenze 1863–67, t. I, p. 13, 15, 87, 97, 101, 111, 135, 150, 171, 235, et t. II, p. 8; omnia intra annos 1181 et 1445.}. Hae \textit{Arabico-occidentales} formae a Latino sermone non per virorum doctorum sed per popularem \Ln{5}traditionem derivatae sunt; apud agricolas enim Africae boreo-occidentalis et Nigritiae annus Iulianus et nomina Latina mensium ditioni Romanae superfuerunt ac etiam nunc vigent, sicut J. \Name{Lippert} animadvertit in Mittheilungen des Seminars für orientalische Sprachen zu Berlin, t. II, pars 2\textsuperscript{a} (Westasiatische Studien), 1899, p. 253\PrNote{2}{202}{Cfr. quoque E. \Name{Doutté}, \textit{Un texte arabe} \textit{en dialecte oranais,} Mémoires de la Société de linguistique de Paris, t. XII, 1903, p. 349-50.}. Qua re semper memorantur in libellis de astronomia ab Arabibus Algeriensibus et Maroccanis in usum scholarum conscriptis; ita \Ln{10}\Name{Saḥnūn al-Wānsharishī} (de quo t. I, p. 204), p. 14–15, ubi aperte etiam testatur tale calendarium ab agricolis adhiberi, et \Name{Muḥammad as-Sūsī al-Marghitī}\PrNote{3}{202}{De quo t. I, p. 205, adn. 1, et p. \textsc{lxxiii}. Libellus etiam nunc assidue perlegitur in scholis Arabicis urbis Fez seu Fās et regionis Algeriensis; v. \Name{Delphin}, \textit{L’astronomie au Maroc,} in Journal Asiatique, ser. VIII, t. XVII, 1891, p. 195–96; \Name{Motylinski}, p. XI libri a me t. I, p. 297, adn. 4, memorati.}, \textit{al-Mumta‘} \textit{fī sharḥ al-maqna‘} fasc. III, p. 4 sqq., et VI, p. 2, ubi haec « mensium anni \textit{peregrini}\PrNote{4}{202}{\textit{Sanah ‘aǵamiyyah} appellat annum solarem Iulianum, die 1 Ianuarii incipientem, quo agricolae utuntur.} nomina Romana » ita esse efferenda docet: \textit{yannayr, fabrā’ir} seu \textit{fābrā’ir, mārs} vel \textit{māris} vel \textit{mars, ibrīl, māyuh} vel \textit{māy, yūniyuh} vel \textit{yunyuh, yūliyuh} vel \textit{yulyuh, aghusht, shutanbir,\Ln{15} aktūbir} seu \textit{aktubir, nuwanbir, duǵanbir.} In provincia Maroccana Figīg (\AR{فقيق} seu \AR{فجيج}), nuperrime tractui Algeriensi adiecta, haec hodie nomina vigent: \textit{yennayr, fubrayr, mars,} \textit{ibrīr, māyū, yūlyū, yūlyūz, ghusht, shutānbīr, ktūber, nuwānbīr, duwānbīr}\PrNote{5}{202}{Teste E. \Name{Doutté}, \textit{Figuig, notes et impressions,} in La Géographie, Bulletin de la Société de Géographie, Paris 1903, p. 198, qui etiam addit: « L’année musulmane, en effet, n’est employée à Figuig que par les lettrés, ou lorsqu’on veut dater une époque; en tout autre circonstance, on se sert non des mois lunaires, mais des mois du calendrier julien, dont les véritables noms ont été conservés en berbère depuis l’antiquité, et non pas, comme on le crois parfois, réintroduits par nous ».}. In Maroccano imperio boreali, iuxta J. \Name{Lerchundi}, \textit{Vocabulario español-arábigo del dialecto de} \textit{Marruecos,} Tánger 1892, nomina sunt: \textit{yinnayr, febrāyar} seu \textit{ibrāyr, mars} seu \textit{mārs,} \Ln{20}\textit{ebrīl, māyū} seu \textit{māyuh, yunyuh, yulyuh, ghosht, shutanbir, ektūber, nuwanbir, duǵanbir.} Nomina similia Arabum Algeriensium legantur in lexicis eorum dialecti. — Animadvertendum est miras formas \textit{ibrīlaz} (simul cum \textit{ibrīl}), \textit{māyb} (cum \textit{māyuh}), \textit{yulyuz} (cum \textit{yulyuh}), \textit{ghushtaǵǵ} (cum \textit{aghusht}), \textit{aktubiraǵǵ} (cum \textit{aktubir}) et \textit{nuwanbirad} (cum \textit{nuwanbir}) apud \Nal{203}\Name{al-Akhḍarī} et \Name{al-Wānsharīshī} occurrentes, e versibus memorialibus quorumdam scriptorum male intellectis ortas esse, ut sunt versus apud \Name{al-Marghītī}, fasc. V, p. 6:
\LVerse{\AR{وَمَنْ يُرِدْ مَدْخَلَ شَهْرٍ يُنْشِدِ}}{\AR{يَنَّيْرَ آ فَابْرَائرَدْ وَمَرْصَدِ}}
\LVerse{\AR{أَبْرِيلَ زِ مَايَبْ وَهَاءَ يُنْيُهِ}}{\AR{يلْيُزْ أَغُشْتَجَّ شُتَنْبِرَوْ فُهِ}}
\LVerse{\AR{أَكْتبِرَحْ نُوَنْبِرَدْ دُجَنْبِرَوْ}}{\AR{مَجْمُوعُهَا أَدَدْ زَبَهْ زَجَوْ حَدَوْ}}

\noindent « qui vult initium mensis recitet: \textit{yannayr-ā, fābrā’ir-ad,} et \textit{marṣ-ad,} | \textit{ibrīl-azi, māy--ab,} et \textit{hā’ yunyuh, yulyu-z, aghusht-aǵǵa, shutanbir-aw} pronuntia, | \textit{aktubir-aḥ, nuwanbir-ad, duǵanbir-aw;} quarum [consonantium] summa est \textit{adad zabaḥ zaǵaw ḥadaw} ». Consonantes nominibus adiectae si suo valore numerali accipiantur (\textit{ā} = 1, \textit{d} = 4, \Ln{10}\textit{z} = 7 etc.) indicant diem hebdomadae quo mensis ordiri debet.

Nomina « mensium Romanorum » quibus \Name{al-Battānī} et astronomi \Name{orientales} (nec non \Name{Arabes Christiani} Syriae et Mesopotamiae hoc nostro tempore) utuntur, a \textit{Syriacis} his repetita sunt: \textit{teshrī qdem} (vel \textit{qdīm}), \textit{teshrī ḥrāy} (\RtoL{\Wd{SY}{ܐ̄ܚܪܳܝ}}), \textit{kānūn qdem} (vel \textit{qdīm}), \textit{kānūn} \textit{ḥrāy, shbāṭ, ādār, nīsān, iyār, ḥzīrān, tāmūz, āb, īlūl.}

\Ln{15}« Romani », \textit{ar-Rūm,} ab Arabibus vocantur incolae omnes imperii Byzantini; eodem sensu \Gr{Ῥωμαῖοι} apud Graecos tardae aetatis, Procopium, Zonaram, Cedrenum, Theophanem etc.
\NHead{T05}{\textit{Ad pag. 9–18.} — \textbf{Annorum Arabicorum cum Romanis concordantia.}}{Ad pag. 9\9040\02318. \9040\024 Annorum Arabicorum cum Romanis concordantia.}

Hae tabulae in fine XXXII capitis (t. I, p. 71) et adp. C (t. I, p. 146) memorantur ac explanantur.

\Ln{20}Parvos codicis errores in numeris dierum facillime emendavi, optimis fretus \textit{Vergleichungs--Tabellen der muhammedanischen und christlichen Zeitrechnung hrsg. von} F. \Name{Wüstenfeld}, Leipzig 1854. Numeri dierum semper sunt unitate minores quam Wüstenfeldianis, quia \Name{al-Battānī} initium aerae die 15 Iulii, non 16, constituit.

Duas codicis paginas (f. 163,v. ac 164,r.), concordantiam usque ad annum 720 producentes,\Ln{25} omittendas censui; \textit{spuriae} enim procul dubio sunt. Multis mendis scatent, non ex librariorum incuria sed e manifestis computandi erroribus ortis, ut evenit quotiescumque ineptus interpolator aliquid Albatenio addere conatur. Concordantiam usque ad 600 hegirae, id est per amplius 300 annos a tabularum epocha duxisse, sat \Name{Albatenio} erat. — In versione Hispanica, f. 30,r.–35,v., hae tabulae inabsolutae reperiuntur; nam in dextera sectione f. 35,v. \Ln{30}anni hegirae usque ad 488 scribuntur (7 ultimis lineis vacuis exstantibus), nomina autem primi diei al-muḥarram et anni Dhū ’l-qarnayn (quorum ultimus 1492) nonnisi usque ad lineam anni 477 heg., dies demum ac menses Romani usque ad lineam anni 470 heg. tantum. Tabulam amanuensem non absolvisse eo puto, quod hac pagina ubicumque in centenis annorum hegirae falso 400 pro 500 scripsisse animadvertisset, praetereaque loco omissi signi al-muḥarram\Ln{35} anni 452 (leg. 552) posuisse signum anni 453 (leg. 553), et extra sua loca signa sequentia constituisse.
\NHead{T06}{\textit{Ad pag. 19-23.} — \textbf{Medii motus Solis et Lunae ad calendarium Arabicum.}}{Ad pag. 19-23. \9040\024 Medii motus Solis et Lunae ad calendarium Arabicum.}

De his tabulis agitur cap. XXVII et XXXIII (t. I, p. 42 et 71).

In columnarum titulis codex semper \textit{al-masīr al-awsaṭ} « iter medium » habet, quod \Ln{40}nonnisi p. 20–23 convenit, nam in iis \textit{motus medii,} scilicet gradus quos Sol, Luna etc. dato \Nal{204}temporis intervallo motu medio conficiunt, praebentur. At p. 19 indicantur \textit{longitudines mediae} quas Sol, Luna etc. ineuntibus annis I, XXXI etc. hegirae tenebant; numeri igitur sunt \textit{epochae} seu \textit{radices} mediorum motuum, a quibus postea longitudines pro quocumque temporis momento deducuntur. Qua re titulos columnarum p. 19, Arabice sicut in codice exstabant\Ln{5} servatos, paululum in versione mutavi. Cfr. quoque adnotationes ad pag. 24–28, 72–77, 102–103.

Motus \textit{nodi} retrogradus est; sed in tabulis \Name{Albatenianis} ita supputatur ac si esset directus, qua re ipse auctor t. I, p. 75–76 (cap. XXXVII) iubet motum nodi e tabulis sumptum semper de 360° demere.

\Ln{10}\textbf{\textsf{Pag. 19}}, sub annis 661 et sqq., facile fuit gradus anomaliae Lunae restituere, in codice omissos.

\textbf{\textsf{Pag. 21}}, cod. nonnisi dhū ’l-ḥiǵǵah annorum communium praebet, ut p. 74 subāṭ (Februarium); nam tabulae Albatenianae pro annis collectis et singulis ita conditae sunt, ut in computando nunquam opus sit bisextiles a communibus annis distinguere. Suadente tamen \Name{Schiaparelli}, dhū ’l-ḥiǵǵah bisextilium addidi.\Ln{15}

\textbf{\textsf{Pag. 22}}, duo codicis errores, qui me effugerunt, emendentur: secundae itineris Solis in 10 diebus (ubi cod. et versio 25″ \AR{كه} loco 24″ \AR{كد}), et secundae nodi in 21 diebus (ubi 45″ \AR{مه} pro 44″ \AR{مد}). — Eadem tabula p. 75, cum tribus discrepantiis ab ipso \Name{al-Battānī} provenientibus, nempe 15″ in motu Solis in novem diebus, 23″ in decem, et 38′ 59″ (pro 39′ 0″) in \Ln{20}anomalia Lunae in decem diebus.

\textbf{\textsf{Pag. 23}}, duo codicis errores, qui in versionem irrepserunt, emendentur: 25″ \AR{كه} cod. pro 24″ \AR{كد} in Solis itinere trium horarum, et 13″ \AR{يج} (cod. \AR{لج} 33″) pro 14″ \AR{يد} in anomalia lunari 23 horarum. — Eadem tabula p. 76, ubi in motu lunari quatuordecim horarum 11″ loco 10″, et in anomalia decem horarum 37″ loco 38″ (exacte 5° 26′ 37″ 28‴ 17\textsuperscript{IV}....); ambae discrepantiae\Ln{25} ab \Name{al-Battānī} provenire videntur.
\NHead{T07}{\textit{Ad pag. 24-28.} — \textbf{Motus medii quinque planetarum} \textbf{ad calendarium Arabicum.}}{Ad pag. 24-28. \9040\024 Motus medii quinque planetarum ad calendarium Arabicum.}

Tabulas memorat auctor t. I, p. 71 et 113 (exeunte XXXIII et ineunte XLV cap.).

Columnae p. 24 Arabice ut p. 25–26 inscriptae; paulo aliter in versione, ut in adn. ad \Ln{30}p. 19–23 monui. — P. 27 et 28 necessario a p. 106 et 105 non differunt.

In tabulis suis \Name{Ptolemaeus} IX, 4 (ed. Halma, t. II, p. 126–55) anomalias planetarum superiorum et motus medios longitudinis inferiorum addit. Quae \Name{al-Battānī} omittit, iure t. I, p. 113 (cap. XLV) animadvertens in systemate Ptolemaico medium motum anomaliae trium superiorum eumdem esse quem motum medium longitudinis Solis imminutum medio motu anomaliae\Ln{35} ipsorum planetarum; atque medium motum longitudinis Veneris ac Mercurii non differre a medio Solis motu.

De parvis discrepantiis in motuum quantitatibus a \Name{Ptolemaeo} vide t. I, p. 66, et adnotationes meas t. I, p. 239, 242.

Folium 167 codicis, in versione omissum, erat additamentum nihil ad tabulas Albatenianas\Ln{40} attinens.
\NHead{T08}{\Nal{205}\textit{Ad pag. 29-32.} — \textbf{Syzygiae mediae ad annos Aegyptios.}}{Ad pag. 29-32. \9040\024 Syzygiae mediae ad annos Aegyptios.}

Tabularum usum partim illustravit auctor cap. XLII (t. I, p. 92–93).

In his tabulis miro modo anni \textit{Aegyptii} (seu \textit{vagi,} sine intercalatione Iuliana) coniuncti apparent cum aera Dhū ’l-qarnayn, quae alibi semper per annos \textit{fixos Iulianos} computatur. \Ln{5}Tabulis attente perspectis certissime patet hos annos vagos a Dhū ’l-qarnayn numerari, sed 1 thōth i. e. anni initium semper cum 1 thōth congruere annorum Nabonassaris, a \Name{Ptolemaeo} in \textit{Almagesto} adhibitorum; qua re 1 thōth primi anni a Dhū ’l-qarnayn fuit 1 thōth 437 Nabonassaris, 9 Novembris 312 ante Chr. n., id est 69 diebus post initium aerae Dhū ’l-qarnayn iuxta usum Albatenianum. Manifeste hanc tabulam \Name{al-Battānī} in usum eorum condidit qui \Ln{10}annis \textit{Aegyptiis vagis} Nabonassaris cum \Name{Ptolemaeo} uti vellent; sed cur eos maluerit a Dhū ’l-qarnayn numerare nescio.

Confusio etiam oriri potest e nomine « \textit{mensium Coptorum} » quod p. 31 occurrit. Nam, iuxta t. I, p. 67, l. 19–20, \textit{annus Copticus} est fixus, eiusque 1 thōth (I, p. 68, l. 23 sqq., et p. 69, l. 7–21) semper in 29 Augusti incidit; praeterea, sicut in adn. t. I, p. 244–45 exposui, \Ln{15}Albatenio \textit{aera Coptorum} est aera quaedam Augusti vel Alexandrina, a \Name{Theone} quoque adhibita, annis fixis praedita, cuius initium fuit 29 Aug. 25 ante Chr. n., seu 287 annis, 3 diebus detractis, post aeram Dhū ’l-qarnayn. Hic tamen sunt menses annorum \textit{vagorum,} quos miro modo etiam t. I, p. 70, l. 30 sqq. \textit{annos Coptorum} vocat, addens eos « annos esse Aegyptios a Dhū ’l-qarnayn »; eodemque sensu in praeceptis ad syzygias supputandas (t. I, p. 92–93) accipiuntur.

\Ln{20}Animadvertendum etiam est diem 29 Aug. 25 ante Chr. n., aerae Coptorum seu Augusti initium, esse primum diem thōth anni 724 Nabonassaris, 300 Aridaei seu Alexandri mortui, ac initium anni 287 a Dhū ’l-qarnayn iuxta Copticum incipiendi morem (a 29 Aug.). Qua re t. I, p. 70 et 92–93, ad annos vagos Coptorum, a Dhū ’l-qarnayn numeratos, convertendos in annos fixos, iubet \Name{al-Battānī} ab annis datis detrahere 287, ac residuum per 4 dividere. \Ln{25}Re vera initium anni 287 Dhū ’l-qarnayn, \textit{Coptico} ordiendi more, cadit 29 Augusti tam iuxta annos vagos quam fixos, ut etiam tribus sequentibus annis; quod postea nonnisi quadriennio rursus eveniet cuius primus annus 287 + 365 × 4 = 1747 Dhū ’l-qarnayn. Quem annum tabulae \Name{Albatenianae} non assequuntur.

Quinque tabularum columnae haec praebent:

\Ln{30}I. Annos aut menses datos, cum quibus est in tabulas intrandum.

II. Dies primi mensis Aegyptii (thōth), et partes dierum sexagesimas, quibus dati anni prima coniunctio aut oppositio media evenit.

III. Mediam longitudinem Solis, temporis momento in II indicato.

IV. Anomaliam mediam Lunae eodem temporis momento.

\Ln{35}V. Argumentum latitudinis Lunae seu distantiam a nodo boreali.

\Name{Ptolemaeus}\PrNote{1}{205}{Cuius tabulae in \textit{Almag.} VI, 3 (ed. Halma, t. I, p. 378-83); earum usus, et conversio syzygiarum mediarum in veras postea docetur VI, 4 (Halma, I, 384-87).} in III non mediam longitudinem Solis exhibet, at Solis distantiam (\Gr{ἀποχή}) ab apogeo, quod perperam in 65° 30′ fixum arbitrabatur; in V argumentum latitudinis Lunae a limite boreali (= longit. nodi + 90°) numeratum. In reliquis constructio tabularum apud utrumque aequalis; sed elementa pro annis collectis aliquantulo discrepant ob motum Solis \Ln{40}in tabulis Albatenianis diversum et ob longitudinis intervallum inter urbem Alexandriam et ar-Raqqah. Elementa sua \Name{Ptolemaeus} VI, 2 (ed. Halma, t. I, p. 374–78) exposuit, quae vide \Nal{206}etiam apud \Name{Delambre}, \textit{Hist. de l’astron. ancienne,} t. II, p. 223–24; sua \Name{al-Battānī} non indicat. Ut discrepantiae quantitas cognoscatur, primam coniunctionem anni \textit{vagi} 915 Dhū ’l-qarnayn, 1351 Nabonassaris supputo iuxta \textit{Almagestum.} Ultimus annus tabulae Ptolemaei est 1101 Nabonassaris;
\begin{LBlock}{0.0mm}{0.0mm}
\DL{\hspace*{30mm}\makebox[74mm][l]{prima coniunctio anni 1101 Nabonassaris}\makebox[7mm][c]{}\makebox[7mm][r]{22}\rlap{\textsuperscript{\textit{d}}}\makebox[7mm][r]{41}\rlap{′}\makebox[7mm][r]{45}\rlap{″}\hspace{2.5mm}thōth}
\DL{\hspace*{30mm}\makebox[74mm][l]{variatio intervallo 250 annorum vagorum}\makebox[7mm][c]{—}\makebox[7mm][r]{0}\rlap{}\makebox[7mm][r]{27}\rlap{}\makebox[7mm][r]{51}\rlap{}}
\par\nointerlineskip\vspace{1pt}\noindent\hspace*{111mm}\rule{22mm}{.4pt}\par\nointerlineskip\vspace{2pt}
\DL{\hspace*{30mm}\makebox[74mm][l]{pro 1351 Nabonassaris, 915 Dhū ’l-qarn.}\makebox[7mm][c]{}\makebox[7mm][r]{22}\rlap{\textsuperscript{\textit{d}}}\makebox[7mm][r]{13}\rlap{′}\makebox[7mm][r]{54}\rlap{″}\hspace{2.5mm}thōth}
\end{LBlock}

T. I, pag. 42, cap. XXVII, differentiam horariam inter Alexandriam et ar-Raqqah statuit al-Battānī « circiter $\qfrac{2}{3}$ horae aequinoctialis », seu 10° seu 0\textsuperscript{\textit{d}} 1′ 40″; igitur
\begin{LBlock}{0.0mm}{0.0mm}
\DL{\hspace*{30mm}\makebox[74mm][l]{}\makebox[7mm][c]{}\makebox[7mm][r]{22}\rlap{\textsuperscript{\textit{d}}}\makebox[7mm][r]{13}\rlap{′}\makebox[7mm][r]{54}\rlap{″}}
\DL{\hspace*{30mm}\makebox[74mm][l]{}\makebox[7mm][c]{+}\makebox[7mm][r]{0}\rlap{}\makebox[7mm][r]{1}\rlap{}\makebox[7mm][r]{40}\rlap{}}
\par\nointerlineskip\vspace{1pt}\noindent\hspace*{111mm}\rule{22mm}{.4pt}\par\nointerlineskip\vspace{2pt}
\DL{\hspace*{30mm}\makebox[74mm][l]{pro meridiano ar-Raqqah iuxta \Name{Ptolem.}}\makebox[7mm][c]{}\makebox[7mm][r]{22}\rlap{\textsuperscript{\textit{d}}}\makebox[7mm][r]{15}\rlap{′}\makebox[7mm][r]{34}\rlap{″}}
\DL{\hspace*{30mm}\makebox[74mm][l]{iuxta tabulam \Name{Albatenii}}\makebox[7mm][c]{}\makebox[7mm][r]{22}\rlap{}\makebox[7mm][r]{14}\rlap{}\makebox[7mm][r]{44}\rlap{}}
\par\nointerlineskip\vspace{1pt}\noindent\hspace*{111mm}\rule{22mm}{.4pt}\par\nointerlineskip\vspace{2pt}
\DL{\hspace*{30mm}\makebox[74mm][r]{differentia a \Name{Ptolemaeo}}\makebox[7mm][c]{—}\makebox[7mm][r]{0}\rlap{\textsuperscript{\textit{d}}}\makebox[7mm][r]{0}\rlap{′}\makebox[7mm][r]{50}\rlap{″}\hspace{2.5mm}= — 0\textsuperscript{\textit{h}} 20\textsuperscript{\textit{m}}.}
\end{LBlock}

\Ln{15}Si differentiam longitudinis inter Alexandriam et ar-Raqqah sumimus 12° 45′ = 0\textsuperscript{\textit{h}} 51\textsuperscript{\textit{m}} = = 0\textsuperscript{\textit{d}} 2′ 7″.5, ut a tabulis geographicis Albatenianis (t. II, nr. 109 ac 150) deducitur, differentia in coniunctione fit — 0\textsuperscript{\textit{d}} 1′ 17″.5 = — 0\textsuperscript{\textit{h}} 31\textsuperscript{\textit{m}}.

\textbf{\textsf{Pag. 29-30}}, pro \textit{annis collectis.} Periodos 25 annorum delegit, \Name{Ptolemaei} exemplum sequens, quia 25 anni vagi (seu 9125 dies) 309 lunationes fere exacte complectuntur; differentia \Ln{20}ab illis 9125 diebus demenda nonnisi 0\textsuperscript{\textit{d}} 2′ 47″ 5‴ seu 0\textsuperscript{\textit{d}} 1\textsuperscript{\textit{h}} 6\textsuperscript{\textit{m}} 50\textsuperscript{\textit{s}} attingit, qua re per multas periodos 25 annorum vagorum una tantum coniunctio unaque oppositio mensi thōth primi anni periodi erit, taliumque coniunctionum aut oppositionum tempora paululo ab alteris different. — Oppositionum tabula construitur, a diebus coniunctionum dimidiam lunationem seu 14\textsuperscript{\textit{d}} 45′ 55″ demendo, motusque huic lunationi respondentes a motibus coniunctionum.

\Ln{25}\textbf{\textsf{Pag. 31}}. — \textbf{[}Trium tabellarum quae hac pagina continentur, una, \textit{mensium} scilicet, est necessaria et in \textit{Almagesto} quoque (VI, 3, ed. Halma t. I, p. 383) exhibetur. — \textit{Prima} inutilis; quis enim per quadrantes mensis Aegyptii seu Coptici, i. e. per 7 $\qfrac{1}{2}$ dies unquam computabit? — \textit{Ultima,} pro annorum intervallis a quolibet temporis momento numeratis, parvae est utilitatis; praeterea ultima eius columna manifeste in codice ab imperito lectore suppleta erat, nam motus \Ln{30}latitudinis Lunae supputabatur quasi 108° 47′ 19″ $\qfrac{1}{2}$ esset intervallo 100 annorum vagorum, loco 108° 48′ 23″ $\qfrac{1}{2}$ quae e tabulis Albatenianis p. 29–30 eliciuntur. Eam denuo supputavi ut cum Albatenii elementis congrueret. — Primam ultimamque tabellam \textit{spurias} esse suspicor; p. 87 tamen similes exstant\PrNote{1}{206}{Item in Hispanica versione f. 41,v. et 56,v.}. Tituli columnarum ultimae significant pro tempore futuro numeros dierum esse subtrahendos, motuum autem addendos. — \textsc{Schiaparelli}.\textbf{]} — Ultima linea \Ln{35}primae tabellae pro « monsis » legendum « mensis ». Tabellae prima et secunda eaedem sunt quae p. 87, cum duabus parvis discrepantiis: sub $\qfrac{1}{4}$ mensis hic 57″, illic 58″ in diebus; sub III mense (ayyār) hic 1″, illic 0″ in anomalia Lunae.

\textbf{\textsf{Pag. 32}}, pro \textit{annis singulis.} Ad amussim cum \Name{Ptolemaica} VI, 3 (ed. Halma t. I, p. 382) congruit; eius supputatio facillima. Excessus 13 lunationem super 365 dies anni vagi est 18\textsuperscript{\textit{d}} \Ln{40}53′ 51″ 43‴; ergo si A vocemus dies mensis thōth ac diei sexagesimas respondentes primo anni cuiusdam novilunio (aut plenilunio), anno sequenti primum novilunium (aut plenilunium) \Nal{207}eveniet tempore A + 18\textsuperscript{\textit{d}} 53′ 52″. Quod, si lunationem integram seu 29\textsuperscript{\textit{d}} 31′ 50″ superaverit, erit secundum mensis thōth novilunium, aut (30 dies excedente) novilunium mensis sequentis; tunc ad primam coniunctionem aut oppositionem anni reperiendam oportebit de summa lunationem demere ac de motibus columnarum reliquarum motus lunationi respondentes. — In \Ln{5}columna dierum emendanda sunt: 40″ pro 50″ sub anno 6, 39″ pro 29″ sub 11, 24″ pro 34″ sub 14, 23″ pro 13″ sub 19.

\textit{Termini eclipsium} (\Gr{ὅροι ἐκλειπτικοί}). — Eos « in pagina mensium syzygiarum » indicavisse \Name{al-Battānī} affirmat cap. XLII et XLIV (t. I, p. 96 ac 104), et eo quidem loco in versione Hispanica (f. 41,v. et 56,v.) termini occurrunt; sed codex Escurialensis eos praebet \Ln{10}hic sub tabula annorum singulorum et pag. 88. Suos \Name{Ptolemaeus} in tabula syzygiarum pro annis singulis dedit, eorum supputationem postea docens (VI, 5, ed. Halma t. I, p. 388–96); ob diversam Solis aequationem diversasque diametros angulares luminarium et umbrae necessario \textit{Ptolemaici} ab \textit{Albatenianis} differunt. Cum nullo loco \Name{al-Battānī} doceat quo modo terminos supputaverit, numeros codicis qui ad \textit{eclipses solares} spectant, manifestissimis mendis affectos, \Ln{15}proxime emendare studueram, numeros deligens e quibus facilius amanuensium errores orti viderentur, et proportiones terminorum Almagesti quantum fieri poterat servans. Correctionum conspectum praebeo, primo numeros codicis hac pagina 32 (f. 172,r.) contentos indicans, deinde numeros codicis pag. 88 (f. 194,v.), tertio numeros receptos, quarto errorum explicationem:
\begin{LBlock}{32.0mm}{23.6mm}
\DL{\hspace*{34.0mm}\makebox[5.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[12.00mm][r]{\textit{154}\rlap{\textit{°}}}\makebox[9.00mm][r]{44\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{159\rlap{°}}\makebox[9.00mm][r]{44\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{159\rlap{°}}\makebox[9.00mm][r]{44\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{\AR{قند} pro \AR{قنط}}}}
\DL{\hspace*{34.0mm}\makebox[5.00mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{\textit{190}}}\makebox[9.00mm][r]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{\textit{167}}}\makebox[9.00mm][r]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{191}}\makebox[9.00mm][r]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{\AR{قض} et \AR{قصز} pro \AR{قضا}}}}
\DL{\hspace*{34.0mm}\makebox[5.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[12.00mm][r]{\smash{0}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{0}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{0}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{}}}
\DL{\hspace*{34.0mm}\makebox[5.00mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{20}}\makebox[9.00mm][r]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{20}}\makebox[9.00mm][r]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{20}}\makebox[9.00mm][r]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{}}}
\DL{\hspace*{34.0mm}\makebox[5.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[12.00mm][r]{\smash{348}}\makebox[9.00mm][r]{\smash{\textit{57}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{\textit{345}}}\makebox[9.00mm][r]{\smash{\textit{53}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{348}}\makebox[9.00mm][r]{\smash{44}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{\AR{نز} et \AR{نج} pro \AR{مد}; \AR{سمه} pro \AR{سمح}}}}
\DL{\hspace*{34.0mm}\makebox[5.00mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{360}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{360}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{360}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{}}}
\end{LBlock}

\Ln{25}Si iustae essent emendationes\PrNote{1}{207}{Numeros addo Hispanicae versionis f. 41,v., inter parentheses notans discrepantias f. 56,v. Termini eclipsium Solis: 159° 44′ — 197° 16′ (190° 57′), 0° — 20° 16′, 348° 21′ (348° 57′) — 360°. Termini Lunae: 165° 53′ (165° 13′) — 194° 47′, 0° — 14° 47′, 345° 13′ — 360°.}, distantiam Lunae a nodo necessariam ut contactus discorum eveniat \Name{al-Battānī} statuisset 20° 16′ in boream, 11° 16′ in austrum. \Name{Ptolemaeus} 20° 41′ et 11° 22′. Sed non impossibile est pro 191° emendationis meae esse 190° codicis servandum, tunc vero 349° \AR{سمط} loco codicis \AR{سمه} 345° (qui error in scriptura maghrebina facillimus) et \AR{سمح} 348°; distantiae a nodo ita fiunt 20° 16′, 10° 26′. — Sed nunc puto veros numeros\Ln{30} \textit{alios esse quam quos in tabulis imprimendis receperam.}

Ut melius dubitationis causa in emendando appareat, rationem qua \Name{Ptolemaeus} terminos \textit{eclipsium solarium} constituit exponam. Sit \Gr{Σ} summa semidiametrorum Solis et Lunae in eclipsibus, sive distantia centrorum necessaria ut contactus fiat. Parallaxis Lunae negligi non potest; maximam parallaxim latitudinis, quae omnibus septem Terrae climatibus inter Meroëm\Ln{35} (cuius maximus dies 13\textsuperscript{\textit{h}}) et Boristhenis ostia (ubi maximus dies 16\textsuperscript{\textit{h}}) contentis contingere possit, Ptolemaeus considerat esse 58′ in austrum, 8′ in boream; tunc maximas parallaxes lunares longitudinis esse 15′ (in Scorpio Piscibusque) et 30′ (in Leone ac Geminis). Ergo latitudo apparens Lunae necessaria ad contactum erit summum \Gr{Σ} + 58′ pro Luna boreali, \Gr{Σ} + 8′ pro australi. Ab his latitudinibus, per tabulas aut per regulam
\LCenter{\Ln{40}sin dist. {☾} a nodo boreali $= \mathit{R}\;\dfrac{\text{sin datae lat. {☾}}}{\text{sin maximae lat. {☾}}}$\,,}

\noindent \Nal{208}deducuntur distantiae apparentes \Gr{Δ} et \Gr{Δ}′ Lunae a nodo, seu loci coniunctionis \textit{apparentis.} Vera coniunctio sit etiam adhuc futura; parallaxes longitudinis (15′ pro Luna australi, 30′ pro boreali) addantur distantiis \Gr{Δ} et \Gr{Δ}′; provenient distantiae D et D′ seu loci veri \textit{verae} coniunctionis. Coniunctio media adhuc sit futura; quantitas
\LCenter{\Ln{5}(\Gr{α})\hspace{14mm}maxima aequatio {⊙} $+\;\dfrac{\text{maxima aeq. {⊙} $+$ maxima aeq. simpl. {☾}}}{12}$\,,}

\noindent quam Ptolemaeus statuit esse maximam differentiam longitudinis quae inter locum verum verae coniunctionis et medium mediae cadere possit, addatur distantiis D et D′; exibunt distantiae maximae Lunae a nodo in \textit{mediis} coniunctionibus, seu \textit{limites eclipsium solarium.}

Ita \Name{Ptolemaeus}, quem tamen \Name{Regiomontanus}\PrNote{1}{208}{I. \Name{de Monteregio} \textit{et} G. \Name{Purbachii} \textit{Epitome in Cl. Ptolemaei magnam compositionem,} Basileae 1543, lib. VI, prop. VII, p. 118.} monet erravisse in D ac D′ supputandis;\Ln{10} non enim parallaxes longitudinis erant addendae, sed ipsarum duodecima pars, quia tempore quo Luna spatium parallaxis longitudinis percurrit, Sol eius duodecimam conficit. — \Name{Al-Battānī}, cap. XXX (t. I, p. 58), in eclipsibus statuit maximam semidiametrum angularem Solis 16′ 50″, maximam Lunae 17′ 40″; ergo summa semidiametrorum est 34′ 30″. Si \textit{parallaxibus Ptolemaicis} usus esset, invenisset
\begin{LBlock}{34.0mm}{49.0mm}
\DL{\hspace*{36.0mm}\makebox[36.00mm][l]{\smash{latitudinem {☾} austr.}}\makebox[15.00mm][r]{\smash{34′ 30″}}\makebox[7.00mm][c]{\smash{+}}\makebox[14.00mm][r]{\smash{58′ 0″}}\makebox[7.00mm][c]{\smash{=}}\makebox[22.00mm][r]{\smash{1° 32′ 30″}}}
\DL{\hspace*{36.0mm}\makebox[36.00mm][l]{\smash{latitudinem {☾} boreal.}}\makebox[15.00mm][r]{\smash{34′ 30″}}\makebox[7.00mm][c]{\smash{+}}\makebox[14.00mm][r]{\smash{8′ 0″}}\makebox[7.00mm][c]{\smash{=}}\makebox[22.00mm][r]{0° 42′ 30″\rlap{,}}}
\end{LBlock}

\noindent quibus latitudinibus respondent distantiae a nodo 17° 58′ 48″.6 et 8° 9′ 16″\PrNote{2}{208}{Ita iuxta tabulas logarithmicas et formulam Albatenianam praecedenti pagina memoratam. E tabulis \Name{Albatenii} t. II, p. 78, in quibus interpolatio rudior fit ob intervallum 1° in argumento tabularum, 17° 59′ 48″ et 8° 9′ 18″.}. \Name{Albatenio} maxima aequatio Solis est 1° 59′ 10″, maxima simplex Lunae 5° 1′; ergo (\Gr{α}) est 2° 34′ 10″. Unde distantiae provenient:
\begin{LBlock}{32.0mm}{38.0mm}
\DL{\hspace*{34.0mm}\makebox[52.00mm][c]{\smash{iuxta rationem Ptolemaei}}\makebox[10.00mm][l]{\smash{}}\makebox[52.00mm][c]{\smash{iuxta eandem emendatam}}}
\DL{\hspace*{36.0mm}\makebox[10.00mm][r]{17\rlap{°}}\makebox[9.00mm][r]{59\rlap{′}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{8\rlap{°}}\makebox[9.00mm][r]{9\rlap{′}}\makebox[16.00mm][l]{\smash{}}\makebox[10.00mm][r]{17\rlap{°}}\makebox[9.00mm][r]{59\rlap{′}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{8\rlap{°}}\makebox[9.00mm][r]{9\rlap{′}}}
\DL{\hspace*{36.0mm}\makebox[10.00mm][r]{\smash{}}\makebox[9.00mm][r]{\smash{15}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{\smash{}}\makebox[9.00mm][r]{\smash{30}}\makebox[16.00mm][l]{\smash{}}\makebox[10.00mm][r]{\smash{}}\makebox[9.00mm][r]{\smash{1}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{\smash{}}\makebox[9.00mm][r]{\smash{3}}}
\DL{\hspace*{36.0mm}\makebox[10.00mm][r]{\smash{2}}\makebox[9.00mm][r]{\smash{34}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{\smash{2}}\makebox[9.00mm][r]{\smash{34}}\makebox[16.00mm][l]{\smash{}}\makebox[10.00mm][r]{\smash{2}}\makebox[9.00mm][r]{\smash{34}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{\smash{2}}\makebox[9.00mm][r]{\smash{34}}}
\par\nointerlineskip\vspace{1pt}\noindent\hspace*{36.0mm}\rule{10.0mm}{.4pt}\rule{9.0mm}{.4pt}\hspace{8.0mm}\rule{10.0mm}{.4pt}\rule{9.0mm}{.4pt}\hspace{16.0mm}\rule{10.0mm}{.4pt}\rule{9.0mm}{.4pt}\hspace{8.0mm}\rule{10.0mm}{.4pt}\rule{9.0mm}{.4pt}\par\nointerlineskip\vspace{2pt}
\DL{\hspace*{36.0mm}\makebox[10.00mm][r]{20\rlap{°}}\makebox[9.00mm][r]{48\rlap{′}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{11\rlap{°}}\makebox[9.00mm][r]{13\rlap{′}}\makebox[16.00mm][l]{\smash{}}\makebox[10.00mm][r]{20\rlap{°}}\makebox[9.00mm][r]{34\rlap{′}}\makebox[8.00mm][l]{\smash{}}\makebox[10.00mm][r]{10\rlap{°}}\makebox[9.00mm][r]{46\rlap{′}}}
\end{LBlock}

\Ln{25}Sed distantiae utraque ratione supputatae, cum numeris codicis non congruunt. Calculos iterum suscipiam, ponens \Name{al-Battānī} parvam differentiam in semidiametro Solis repertam neglexisse et quantitate \textit{Ptolemaica} usum esse (15′ 40″); summa semidiametrorum tunc 15′ 40″ + 17′ 40″ = 33′ 20″. Quibus addantur parallaxes latitudinis 58′ et 8′; provenient latitudines apparentes 1° 31′ 20″ in boream, 0° 41′ 20″ in austrum, sicut in \textit{Almagesto.} Ab \Ln{30}iis per tabulas nostras logarithmicas deducuntur distantiae apparentes a nodo 17° 44′ 45″, 7° 55′ 45″; per tabulas \Name{Albatenii} 17° 45′ 42″, 7° 55′ 45″. Sed ponamus \Name{al-Battānī} quantitates recepisse quas \Name{Ptolemaeus} rudiore supputatione invenerat, 17° 27′ et 7° 52′. His latitudinibus addantur parallaxes longitudinis 15′ et 30′; utrique summae adiiciatur quantitas (\Gr{α}) iuxta aequationes \textit{Albatenianas} luminarium seu 2° 34′ (iuxta aequationes Ptolemaei 3°); prodibunt\Ln{35}
\begin{LBlock}{0.0mm}{51.0mm}
\DL{\hspace*{0.0mm}\makebox[54.00mm][l]{\smash{}}\makebox[16.00mm][r]{\smash{17° 27′}}\makebox[7.00mm][c]{\smash{+}}\makebox[13.00mm][r]{\smash{0° 15′}}\makebox[7.00mm][c]{\smash{+}}\makebox[13.00mm][r]{\smash{2° 34′}}\makebox[7.00mm][c]{\smash{=}}\makebox[18.00mm][r]{\smash{20° 16′}}}
\DL{\hspace*{0.0mm}\makebox[54.00mm][l]{\smash{}}\makebox[16.00mm][r]{\smash{7° 52′}}\makebox[7.00mm][c]{\smash{+}}\makebox[13.00mm][r]{\smash{0° 30′}}\makebox[7.00mm][c]{\smash{+}}\makebox[13.00mm][r]{\smash{2° 34′}}\makebox[7.00mm][c]{\smash{=}}\makebox[18.00mm][r]{10° 56′\rlap{.}}}
\end{LBlock}

\noindent Prior numerus ad amussim cum terminis borealibus codicis congruit; alter cum australibus convenit si \AR{نو} 56′ pro \AR{يو} 16′ cod., \AR{د} 4′ pro \AR{نج} 53′ et \AR{نز} 57′ cod., \AR{سمط} 349° (ut antea iam proposueram)\Nal{209} pro \AR{سمه} 345° et \AR{سمح} 348° cod. restituantur. — Rogo igitur ut hic et pag. 88, \textit{termini} \textit{eclipsium Solis ita emendentur:}
\begin{LBlock}{48.0mm}{17.0mm}
\DL{\hspace*{50.0mm}\makebox[5.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[11.00mm][r]{159\rlap{°}}\makebox[9.00mm][r]{44\rlap{′}}\makebox[22.00mm][l]{\smash{}}\makebox[5.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[11.00mm][r]{0\rlap{°}}\makebox[9.00mm][r]{0\rlap{′}}\makebox[22.00mm][l]{\smash{}}\makebox[5.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[11.00mm][r]{\textit{349}\rlap{\textit{°}}}\makebox[9.00mm][r]{\textit{4}\rlap{\textit{′}}}}
\DL{\hspace*{50.0mm}\makebox[5.00mm][l]{\smash{}}\makebox[11.00mm][r]{\smash{\textit{190}}}\makebox[9.00mm][r]{\smash{\textit{56}}}\makebox[22.00mm][l]{\smash{}}\makebox[5.00mm][l]{\smash{}}\makebox[11.00mm][r]{\smash{20}}\makebox[9.00mm][r]{\smash{16}}\makebox[22.00mm][l]{\smash{}}\makebox[5.00mm][l]{\smash{}}\makebox[11.00mm][r]{\smash{360}}\makebox[9.00mm][r]{\smash{0}}}
\end{LBlock}

\Ln{5}\Name{Regiomontanus}, l. c., affirmat \Name{al-Battānī} invenisse 20° 12′ et 10° 40′; quo modo hos numeros supputaverit nescio. — \Name{Ḥabash}, f. 122,r. et 133,r. terminos Ptolemaei servavit.

\textit{Termini eclipsium lunarium} certissime restitui potuerunt:
\begin{LBlock}{34.0mm}{20.6mm}
\DL{\hspace*{36.0mm}\makebox[6.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[12.00mm][r]{165\rlap{°}}\makebox[9.00mm][r]{\smash{...}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\textit{355}\rlap{\textit{°}}}\makebox[9.00mm][r]{\textit{53}\rlap{\textit{′}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{165\rlap{°}}\makebox[9.00mm][r]{13\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{\AR{سنه} false pro \AR{قصه}, et \AR{نج} pro \AR{يج}}}}
\DL{\hspace*{36.0mm}\makebox[6.00mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{194}}\makebox[9.00mm][r]{\smash{47}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{\textit{167}}}\makebox[9.00mm][r]{\smash{\textit{44}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{194}}\makebox[9.00mm][r]{\smash{47}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{\AR{قصز} false pro \AR{قضد}, et \AR{مد} pro \AR{مر}}}}
\DL{\hspace*{36.0mm}\makebox[6.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[12.00mm][r]{\smash{0}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{0}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{0}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{}}}
\DL{\hspace*{36.0mm}\makebox[6.00mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{14}}\makebox[9.00mm][r]{\smash{47}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{14}}\makebox[9.00mm][r]{\smash{47}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{14}}\makebox[9.00mm][r]{\smash{47}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{}}}
\DL{\hspace*{36.0mm}\makebox[6.00mm][l]{\smash{\raisebox{-6.9pt}{$\left\{\rule[-10pt]{0pt}{20pt}\right.$}}}\makebox[12.00mm][r]{\smash{345}}\makebox[9.00mm][r]{\smash{\textit{53}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{345}}\makebox[9.00mm][r]{\smash{\textit{53}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{345}}\makebox[9.00mm][r]{\smash{13}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{\AR{نج} false pro \AR{يج}}}}
\DL{\hspace*{36.0mm}\makebox[6.00mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{360}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{360}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.00mm][r]{\smash{360}}\makebox[9.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[60.00mm][l]{\smash{}}}
\end{LBlock}

Unde elucet \Name{al-Battānī} distantiam maximam Lunae a nodo in \textit{mediis} oppositionibus ad \Ln{15}contactum cum umbra posuisse 14° 47′. Supputatio facilis. In eclipsibus reperit (t. I, p. 58) maximam semidiametrum Lunae 17′ 40″, maximam umbrae 46′ 0″; earum summa 1° 3′ 40″, cui latitudini respondet distantia a nodo 12° 16′ 23″ iuxta tabulas nostras logarithmicas, 12° 16′ 25″ iuxta tabulas \Name{al-Battānī} t. II, p. 78. Procul dubio \Name{Albatenius} rudiorem valorem 12° 13′ recepit, proximum 12° 12′ \textit{Almagesti;} quibus addita quantitate (\Gr{α}) seu 2° 34′, proveniunt\Ln{20} 14° 47′. — Miro modo \Name{Regiomontanus}, VI, 8, p. 119, ex sua coniectura: « Albategni tamen dicit terminum esse 14. grad. 15. minut. ». — \Name{Ḥabash}, f. 122, r., quantitatem \Name{Ptolemaei} servat, i. e. 15° 12′ a nodo.
\NHead{T09}{\textit{Ad pag. 33–54.} — \textbf{Tabulae geographicae.}}{Ad pag. 33\9040\02354. \9040\024 Tabulae geographicae.}

Memorantur t. I, p. 20, 30, 73, 137 (l. 2), seu cap. VI, XIV, XXXIV, LVI. — Textus \Ln{25}Arabicus, in quo codicis numeros immutatos servavi, est t. III, p. 234–41.

Arabice et Gallice eas iam ediderat ac illustraverat J. \Name{Lelewel}, \textit{Géographie du moyen} \textit{âge,} Breslau 1852, t. IV, Épilogue, p. 61–100 (tabulae, cum notis, p. 64–93), iuxta apographum codicis Escurialensis charta pellucida factum. Sed linguae fere ignarus multisque Arabicis subsidiis destitutus, non semper potuit clarus vir bonas emendationes et coniecturas proponere, \Ln{30}nec de tabularum loco in historia geographiae recte iudicare. Duae etiam mappae quas ad Albatenii mentem construere studuit plurimis locis emendandae sunt.

Easdem tabulas ego Italice edidi et multis notis praemissaque dissertatione illustravi in meo \textit{Le tabelle geografiche d’al-Battâni,} Torino 1898, seorsum edito ex \textit{Cosmos di} \Name{Guido} \Name{Cora}, ser. II, t. XII, p. 161–83. Quae tunc scripseram, aucta et passim etiam emendata, hic \Ln{35}atque in notis ad ipsas tabulas praebeo.

Longitudines ac latitudines praecipuarum urbium in omnibus astronomicis operibus Arabum indicantur, et in Tabulis manualibus \Name{Theonis Alexandrini}. Desunt in \textit{Almagesto,} quia \Name{Ptolemaeo}, ut ipse II, 12 (ed. Halma, t. I, p. 148) dicit, in animo erat Geographiam seorsum edere.

\Ln{40}Ex ipsarum tabularum inscriptionibus (t. II, p. 33 ac 37) et ex iis quae t. I, p. 19–20 narrat, patet \Name{al-Battānī} situs urbium e \textit{Libro Figurae Terrae} (\textit{Kitāb ṣūrat al-arḍ}) sumpsisse, \Nal{210}quo longitudines et latitudines aut observationibus astronomicis aut itinerariis « modo veritati proximo » (p. 20, l. 4 et 9) deductae erant. Addit etiam p. 20: Has tabulas geographicas condidimus « ad fidem descriptionis (\textit{rasm}) quam in noto libro \textit{Figurae Terrae}\PrNote{1}{210}{Plato addit: « qui vocatur \textit{Geographia} ».} invenimus; item media loca provinciarum et regionum, quae 94 sunt, separatim notavimus, ut \Name{Ptolemaeus}\PrNote{2}{210}{Cfr. t. I, p. 20, adn. 2.} fecit. Sed hoc libro [Figurae Terrae] errores longitudinum et latitudinum reperiuntur\Ln{5} ». In fine etiam XIV capitis (t. I, p. 30) monet: « Latitudo loci quae e tabula latitudinum urbium deprehenditur, veritati tantum est propinqua, nec ita certa ut latitudo observationibus cognita ». Nec multum fidei longitudinibus illis \Name{al-Battānī} tribuisse, ex eo quoque elucet quod t. I intervalla inter meridianum ar-Raqqah et meridianos Alexandriae atque Antiochiae\Ln{10} aliquanto diversa sumpsit quam quae e tabulis eruuntur. Posuit enim
\begin{LBlock}{14.0mm}{14.0mm}
\DL{\hspace*{16.0mm}\makebox[42.00mm][l]{\smash{t. I, p. 56, l. 26:}}\makebox[62.00mm][l]{\smash{inter ar-Raqqah et Antiochiam}}\makebox[52.00mm][r]{\smash{\textit{amplius} 10\textsuperscript{\textit{m}} = 2° 30′}}}
\DL{\hspace*{16.0mm}\makebox[42.00mm][l]{\smash{t. I, p. 57, l. 22–23:}}\makebox[62.00mm][l]{\smash{}}\makebox[52.00mm][r]{\smash{\textit{fere} $\qfrac{1}{4}$ horae = 3° 45′}}}
\DL{\hspace*{16.0mm}\makebox[42.00mm][l]{\smash{in tabulis nr. 150 et 142:}}\makebox[62.00mm][l]{\smash{}}\makebox[52.00mm][r]{\smash{73° 15′ — 69° 0′ = 4° 15′}}}
\end{LBlock}

\noindent servata scilicet Antiochiae longitudine Ptolemaica. In nostris mappis intervallum 2° 55′ circiter. \Ln{15}— Item
\begin{LBlock}{15.0mm}{14.0mm}
\DL{\hspace*{17.0mm}\makebox[41.00mm][l]{\smash{t. I, p. 42:}}\makebox[114.00mm][r]{\smash{inter ar-Raqqah et Alexandriam \textit{circiter} $\qfrac{2}{3}$ horae = 10° 0′}}}
\DL{\hspace*{17.0mm}\makebox[41.00mm][l]{\smash{in tabulis nr. 150 et 109}}\makebox[114.00mm][r]{\smash{73° 15′ — 60° 30′ = 12° 45′}}}
\end{LBlock}

\noindent servata longitudine Ptolemaica Alexandriae. In mappis nostris intervallum 9° 12′.

Latitudines autem urbium Mekkah (nr. 103), Ḥarrān (nr. 152) et Baghdād (nr. 168) etiam \Ln{20}t. II, p. 67 adhibuit quales his tabulis geographicis indicantur. Situm ar-Raqqah suis astronomicis observationibus determinavit.

Nunc quid ille « \textit{Liber Figurae Terrae,} qui vocatur \textit{Geographia} » fuerit investigandum est. Collatis sitibus tabularum Albatenii cum iis quos Abū ’l-fidā’\PrNote{3}{210}{\textit{La Géographie d’}\Name{Aboulféda}, \textit{texte arabe} \textit{publié par Reinaud et Mac Guckin de Slane,} Paris 1840 (Gallice versa a Reinaud et Guyard, Parisiis 1848–83, 3 tom.); ex opere al-Khuwārizmī, quod plerumque \textit{rasm} vocat, longitudines et latitudines 92 urbium excerpsit.} iuxta \Name{al-Khuwārizmī} passim praebet, \Name{Lelewel} putavit illum esse librum \textit{Figurae Terrae} a \Name{Muḥammad ibn} \Ln{25}\Name{Mūsà al-Khuwārizmī} iussu khalifae al-Ma’mūn conscriptum\PrNote{4}{210}{Innitebantur \textit{mappis} Ptolemaicis \textit{Graecis} (non versione Syriaca Geographiae ut saepe dicitur a nostratibus), quibus multas easque saepe optimas emendationes intulerat. Vide quae disserui \textit{al-Ḫuwârizmî e il suo rifacimento della Geografia di} \textit{Tolomeo,} in Memorie della R. Accademia dei Lincei, Classe di scienze morali, ser. V, t. II, 1894-95, p. 3-53. — Cfr. t. I, p. 312, adn. 4.}. Sed melius re perpensa et integro al-Khuwārizmī libro perlecto qui in codice Bibliothecae Argentoratensis nunc exstat, sententiam illam esse abiiciendam statim elucet. Nomina Graeca saepe aliter ab al-Khuwārizmī, aliter ab al-Battānī scribuntur; cfr. prioris \textit{Ghermāniyā, Muwesiyah, Ǵanǵis, Nighīrā, Qadabathmūs} cum alterius \textit{Ǵehrmāniyā, Muwehsiyā, Ghanǵis, Niǵīrā; Qāṭābathmūs.} Littera \Gr{γ} \Ln{30}Graecorum ab al-Khuwārizmī semper \AR{غ} \textit{gh} redditur\PrNote{5}{210}{\textit{Ǵanǵis} quia haec est forma Arabica nominis fluvii.}, ab al-Battānī modo \AR{غ} \textit{gh,} modo \AR{ج} \textit{ǵ:} \textit{Ghāliyā, Belghīqī, Yāzūghūs, Lūghdunīsiyā, Eghifṭos, Ghālāṭiyā, Faflāghūniyā, Ghanǵis} (nr. 89), \textit{Ǵehrmāniyā, Ṭiǵiṭāniyā, Frūǵiyā, Niǵīrā, Frūǵis} (nr. 116). Loca media 56 provinciarum al-Khuwārizmī determinat in longitudine et latitudine; al-Battānī 93 provinciarum (quae sunt \Gr{ἐπαρχίαι} seu \Gr{χῶραι} Ptolemaei), etiam in coordinatis geographicis ab al-Khuwārizmī \Ln{35}discrepans. Praeterea, neglectis octo nominibus (nr. 102, 112, 203, 216, 230, 231, 233, 249) \Nal{211}quorum lectio nimis incerta, 58 urbes occurrunt in tabulis Albatenianis quae apud al-Khuwārizmī desiderantur. Ex situbus 172 urbium quarum nomina certa sunt in Albatenii codice, 68 e \textit{Geographia} \Name{Ptolemaei}\PrNote{1}{211}{Nr. 94-101, 105-111, 113, 114, 116-128, 130, 132-136, 139, 140, 142, 144, 145, 149, 158 (?), 171, 173, 179, 181, 182, 191, 199, 200, 204, 205 (?), 206 (?), 212-215, 217–220, 223-225, 232, 272, 273.} proveniunt, 57 ex \Name{al-Khuwārizmī} (in longitudinibus additis 10 gradibus\PrNote{2}{211}{Nr. 115, 143, 152, 164, 168, 169 (?), 170, 174-177, 183 (?), 184–187, 188 (?), 190, 194-196, 198, 210, 212, 227, 234-248, 250, 252, 254–261, 262 (?), 263, 264, 267-269, 271.}, demum 47 ex \textit{alio fonte Arabico} sed mappis Ptolemaicis plus minusve feliciter\Ln{5} accommodati\PrNote{3}{211}{Nr. 103, 104, 129, 131, 137, 138, 146, 147, 148 (?), 150 (ex Albatenii observationibus), 151, 153-157, 159–163, 165–167, 172, 178, 180, 189, 192, 193, 197, 201, 202, 207, 208, 209, 211 (?), 221 (?), 222 (?), 226, 228, 229 (?), 251 (?), 253, 265, 266, 270.}. Ex urbibus ab al-Khuwārizmī non memoratis haec sunt quarum situs cum Ptolemaicis\PrNote{4}{211}{Litteris inclinatis indico nomina Graeca Arabibus fere omnibus ignota.} congruunt: \textit{94, 97, 98, 99, 100, 101, 105, 106, 108, 110,} 111, 114, 134, 139, 140, 171, 173, 179, 191, 200, 204, \textit{205, 212,} 213, \textit{215, 217, 218,} 219, 220, 223, 224, 225, \textit{232, 272;} haec autem quarum longitudines et latitudines ab alio fonte\PrNote{5}{211}{Stellula * designo urbes quibus nihil in Geographia Ptolemaei respondet.} manant: 137, *141, *155, *157, *159, *160, 163, *165, *166, *180, 201, 202, 207, 208, *209, 211, \Ln{10}221, \textit{222,} *226, *228, 229, *249, 265, *266.

Igitur auctor \textit{Libri Figurae Terrae} prae manibus Geographiam \Name{Ptolemaei} et opus \Name{al-Khuwārizmī} habuit, quibus non pauca addidit. Ptolemaeum \textit{Syriace} versum\PrNote{6}{211}{Versio Syriaca etiam X saec. Christi exstabat, teste \textit{Kitāb al-Fihrist} p. 268. — Prima versio Arabica illa videtur quam, priore IX saec. Chr., in usum suum conscribendam \Name{al-Kindī} curaverat (\textit{Fihrist} l. c.).} aut \textit{Arabice} e \textit{Syriaco,} cognovit; Syriacam enim originem redolent \textit{eh} pro \Gr{ε} in \textit{Brehṭanīqī,} \textit{Ǵehrmāniyā, Mehṭānīsā, Muwehsiyā, Qehsarensiyā, Lehfṭis,} biblicum \textit{Kūsh} pro \Gr{Αἰϑιοπία} \Ln{15}(nr. 45 et 46) et fortasse \textit{Asdūd} (nr. 213) pro Azdūd. Duo vici \textit{Ḥuwwārīn} (nr. 208) et \textit{Ūrim} (nr. 204) memorantur, ignoti fere Arabicis geographis at, quia episcoporum sedes, a scriptoribus \textit{Syro-Christianis} non raro celebrati. Nec praetereundum est e \textit{Syriaco} archetypo etiam fluxisse geographica VI capitis (vide adn. t. I, p. 166–77) et chronologica t. II, p. 1–3; fortasse etiam ventorum rosam t. II, p. 92. Forte « Liber Figurae Terrae qui vocatur Geographia\Ln{20} » est recensio Arabica operis Ptolemaei, quam Ḥarrānensis celeberrimus \Name{Thābit ibn} \Name{Qurrah} (211–288 heg., 826-901 Chr.), Graecae linguae ac Syriacae peritissimus, composuerat. Verisimile enim est, IX saeculo Chr., Thābit Geographiam Ptolemaei non sine mutationibus transtulisse ut novis temporibus melius responderet; inde \Name{al-Battānī} eas urbes delegisse, \textit{Syriae} praesertim et \textit{Mesopotamiae,} quae sibi praecipuae viderentur.

\Ln{25}Loco VI capitis antea allato ac in tabularum titulo (t. II, p. 33) provinciae, quarum puncta media indicantur, 94 esse dicuntur; totidem enumerantur VIII libro Geographiae \Name{Ptolemaei}. At nonnisi 93 postea in tabulis invenimus; quod ex librariorum negligentia aut etiam ex aliqua auctoris confusione ortum esse potest, cuius causa ipse Ptolemaeus. Hic enim libro VIII, § 3 conspectus generalis, affirmat Europam 34 aut 35 regiones, Libyam 12, Asiam 49 complecti, \Ln{30}quarum summa est 95 aut 96; sed § 4 eas esse 87 dicit! Eodem VIII libro, cap. 29, Europae 34 provincias tribuit, 12 Libyae, 49 Asiae (ergo summa 95); sed postea nomina 46 dumtaxat memorat in Asia, qua re summa fit 92. Tamen lib. VIII, cap. 29, § 29, Ptolemaeus ipse summam conficit invenitque 94! Nec aliae parvae discrepantiae desunt si haec omnia cum prioribus septem libris comparentur.

\Ln{35}In tabulis quas al-Battānī e \textit{Libro Figurae Terrae} excerpsit, provinciae \textit{Europae} ad \Nal{212}amussim Ptolemaicis respondent, excepta parva differentia in notis ad nr. 15 et 16 indicata; deest \textit{Africae} \Gr{Μερόη} (quae tamen in conspectu generali IV libri Ptolemaei pro \Gr{ἐπαρχία} ab aliis distincta non habetur), sed Numidia, ut in IV libri conspectu, ab Africa provincia distinguitur, qua re regionum numerus semper est 12. Discrepantiae et errores quoque in provinciis\Ln{5} \textit{Asiaticis} occurrunt. Phrygia et Paphlagonia, quae apud Ptolemaeum pertinent altera ad Asiam Propriam altera ad Galatiam, duae peculiares provinciae in tabulis Albatenii fiunt; earumque additio compensat Arabiam Desertam et Mesopotamiam miro modo omissas. Duo errores parvi momenti in nr. 51 et 66; longe maior in nr. 92, quia Ḥimyaritarum regio iam nr. 75 continetur, et hoc modo provinciae Asiaticae 47 loco 46 fiunt. — Alia quoque animadvertenda\Ln{10} sunt. Provinciae \textit{Europae} ac \textit{Africae,} item \textit{Asiae} usque ad nr. 68, Graecis nominibus immutatis aut summum Arabice versis designantur; at inde a nr. 69 loco Graecorum nomina provinciarum ab Arabibus usurpata ponuntur. Non semper recte, nam Ṭabaristān in extremo Oriente collocatur ad \Gr{Σηρική} repraesentandam (nr. 83), et regionis Farghānah latitudo septem gradibus minuitur ut Paropanisadis respondeat. — In latitudinibus longitudinibusque \Ln{15}provinciarum a 21 ad 93 codex minuta omittit; qua de causa nescio. — Situs provinciarum omnium sunt mediae quantitates inter extremas longitudines ac latitudines singulis provinciis a \Name{Ptolemaeo} assignatas.

Longe maioris ponderis quam provinciarum tabula est urbium series, in quibus Graeca traditio novis Arabum studiis geographicis certat.

\Ln{20}In \textit{Africa} urbes paucae memorantur, eaeque, praeter Aegyptias, nominibus ac situbus omnino Ptolemaicis\PrNote{1}{212}{\textit{Madīnat aṭ-Ṭīb} (nr. 238) excipienda, Graecae originis quidem sed ex al-Khuwārizmī sumpta, e quo etiam \textit{Donqolah} (nr. 257) provenit.}; Aegyptus vero nomina Arabica situsque Khuwārizmicos complectitur, licet ambae Oases, Diospolis Magna et Alexandria originem Graecam redoleant. \textit{Europa,} seu quatuor urbes Roma, Ṭrāqiyah (?), Athenae, Constantinopolis, omnino Ptolemaica, sicut \textit{Asia} \textit{Minor} (excepta ‘Ammūriyah) et extrema \textit{Asia Orientalis} (Thinae ac Sera). \textit{India, Turkestān,\Ln{25} Persia} ex al-Khuwārizmī sumptae, 10 gradibus semper ad longitudines adiectis\PrNote{2}{212}{Cuius rei infra causam exponam. — Miro modo incrementum longitudinis non acceperunt \textit{Tubbat} (nr. 186) et \textit{al-Mayd} (nr. 239); fortasse ex librariorum errore.}; situum Ptolemaicorum nonnisi Herāt (nr. 191) et Nisibis in Herāt (nr. 232) supersunt, a reliquis Persiae urbibus ita multum discrepantes. In \textit{Armenia} et \textit{Caucasicis} regionibus auctor al-Khuwārizmī ducem habet, sed eius coordinatas aliquanto mutat ut situs illos cum Ptolemaicis Asiae Minoris et Khuwārizmicis Persiae aliquo modo componere possit. Sed miro modo, \Ln{30}simul cum Dabīl, Ǵorzān, Taflis, Bardha‘ah aliisque apparet Madīnat al-Abwāb (nr. 200) seu Albaniae Portae eodem situ quo apud Ptolemaeum memoratur!

In \textit{Syria} potissimum, \textit{Mesopotamia} et \textit{Arabia} arduus auctoris labor apparet Ptolemaei cum al-Khuwārizmī conciliandi. In \textit{Syria} et \textit{Mesopotamia} amplius dimidia pars situum Ptolemaici sunt\PrNote{3}{212}{Nr. 110–114, 119-128, 130, 132–136, 139, 140, 142, 144, 145, 148, 149, 153, 156, 158, 163 (?), 171, 173, 199, 202-205, 207, 211-213, 219, 222 (?), 223-225, 272, 273.}; alii multi Arabicae originis sed Graecis accommodati\PrNote{4}{212}{Nr. 129, 131, 137, 138, 141, 150, 151, 154, 155, 157, 159-162, 180, 201, 206, 208, 209, 220, 221, 226, 228, 229 (?).}; 11 tantum ex al-Khuwārizmī\Ln{35} absque mutationibus (praeter 10° longitudinibus adiectos) sumpti, nempe ar-Ramleh, Āmid, Ḥarrān, Baghdād, Surra man ra’à, al-Kūfah, al-Baṣrah, Wāsiṭ, Ḥulwān, Beyrūt ac Hīt. Itaque verum monstrum est situs Beyrūt (nr. 227), si cum aliis Syriae urbibus comparetur. — In \textit{Arabia} 17 situs ex al-Khuwārizmī sumpti; sed aṭ-Ṭā’if, al-Ǵār, al-Yamāmah locusque non probatus urbis Mekkah aliam originem ostendunt, nec possunt cum Khuwārizmicis\Nal{213} componi. Mappae Ptolemaicae nonnisi Sāffārā (nr. 97), insula Serapidis (nr. 98) et fortasse nr. 230 superfuerunt.

Satis patet auctorem \textit{Libri Figurae Terrae,} traditionem Graecam omnino respuere non ausum, fontes suos non semper feliciter commiscuisse. Cuius rei vestigia certa etiam apud \Ln{5}nonnullos seriores astronomos inveniuntur, qui tabulas geographicas vetustiorum auctorum fere exscribunt, incerta ac inutilia interdum servantes sicut in notis ad nr. 234, 235, 238, 239, 240 ostendi.

Tribus locis, idest Mekkah (nr. 103), ar-Raqqah (nr. 150), Baghdād (nr. 168), additur \textit{mumtaḥan} « [situs] probatus, verificatus ». Procul dubio observationibus astronomicis suis \Ln{10}quoad ar-Raqqah; aliorum quoad Baghdād, nam huius urbis coordinatae eaedem sunt ac Khuwārizmicae, et longitudo ita erat determinata iam ab astronomis khalifae al-Ma’mūn in \textit{az-zīǵ al-mumtaḥan} « opere astronomico probato » sicut \Name{al-Mas‘ūdī}, \textit{at-Tanbīh} p. 45 testatur. Situs Mekkah ab ipso Albatenio constitutus videtur, sed longitudinem in codice errore affectam puto. — Cur autem situm Antiochiae iuxta suas observationes al-Battānī non emendaverit\Ln{15} nescio.

Restat ut de \textit{meridiano primo} nonnulla dicam. Dissertatione mea \textit{Al-Ḫuwârizmî e il} \textit{suo rifacimento} etc., p. 24-25, ostendi primum meridianum Khuwārizmicum eundem esse ac Ptolemaicum \textit{Insularum Fortunatarum;} sed, cum felicissime Arabs 9° vel 10° minuisset longitudinem Ptolemaicam Maris Mediterranei et 10° circiter etiam situs ab ortu huius maris,\Ln{20} false seriores Geographos Arabicos putavisse \textit{primum meridianum Khuwārizmicum a} \textit{Ptolemaico differre} et per littora \textit{Africae Occidentalis,} 10° ab ortu Insularum Fortunatarum, transire. — Dicit \Name{al-Battānī} t. I, p. 19 et 20, longitudines « ab Insulis Habitatis (\textit{al-ǵazā’ir al-‘āmirah}), quae sunt mari Oceani Occidentalis (\textit{ūqiyānus al-gharbī}), » numerari; sed his tabulis longitudines omnium locorum ex al-Khuwārizmī sumptorum semper 10° \Ln{25}\textit{augentur}\PrNote{1}{213}{Cfr. p. 21, adn. 2.}. Unde patet iam auctorem \textit{Libri Figurae Terrae} primum meridianum Khuwārizmicum a Ptolemaico diversum perperam existimavisse, et hoc modo novum eumque falsum meridianum Insularum Fortunatarum instituisse, quo irrita facta est optima emendatio ab al-Khuwārizmī longitudini Mediterranei illata. Potuit ita quidem auctor \textit{Libri Figurae Terrae} satis bene longitudines Khuwārizmicas cum Ptolemaicis conciliare; sed eandem rem assecutus \Ln{30}esset, et longe melius, si, longitudinibus al-Khuwārizmī servatis, Ptolemaicas a Mediterranei ortu 10 gradibus fere minuisset.

Cum his tabulis nullo certo ordine urbes memorentur, earum, per regiones distributarum, conspectum addere visum est.
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace{2pt}\noindent{\lineskiplimit=-\maxdimen\begin{minipage}[t]{51.4mm}\vspace{0pt}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{Europa.}}}
\par\vspace{1\baselineskip}
\DL{Athenae 217.}
\DL{Constantinopolis 182.}
\DL{Roma 181.}
\DL{Ṭrāqiyah (?) 218.}
\par\vspace{0.5\baselineskip}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{Africa.}}}
\par\vspace{0.5\baselineskip}
\DL{Akhmīm 250.}
\DL{Alexandria 109.}
\end{minipage}\begin{minipage}[t]{51.4mm}\vspace{0pt}
\DL{Auxume 215.}
\DL{Catabathmus magnus 107.}
\DL{Carthago 105.}
\DL{Dimyāṭ 177.}
\DL{Diospolis magna 100.}
\DL{Donqolah 257.}
\DL{al-Faramā 195.}
\DL{al-Fusṭāṭ 178.}
\DL{Gira metropolis 94.}
\DL{Iarzitha (? \AR{سونا ثليا}) 96.}
\end{minipage}\begin{minipage}[t]{51.4mm}\vspace{0pt}
\DL{Leptis magna 106.}
\DL{Madīnat aṭ-Ṭīb 238.}
\DL{Nigira 95.}
\DL{Oasis maior 108.}
\DL{Oasis minor 101.}
\DL{al-Qolzum 252.}
\DL{Qūṣ 251.}
\DL{Syene 188.}
\DL{Tinnīs 194.}
\end{minipage}}\par
\end{LBlock}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace{2pt}\noindent{\lineskiplimit=-\maxdimen\begin{minipage}[t]{51.4mm}\vspace{0pt}
\par\vspace{0.5\baselineskip}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{Asia Minor.}}}
\par\vspace{0.5\baselineskip}
\DL{Adhanah 120.}
\DL{‘Ammūriyah 183.}
\DL{‘Ayn Zarbah 179.}
\DL{Laodicea Phrygia 116.}
\DL{Malaṭyah 143.}
\DL{al-Maṣṣīṣah 121.}
\DL{Rhodus 117.}
\DL{Salamis Cypri (?) 118.}
\DL{Ṭarasūs 119.}
\DL{Trapezus 265.}
\DL{Zibaṭrah 214.}
\par\vspace{0.5\baselineskip}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{Armenia.}}}
\par\vspace{0.5\baselineskip}
\DL{Bardha‘ah 167.}
\DL{Dabīl 165.}
\DL{Ǵorzān 187.}
\DL{Khilāṭ 164.}
\DL{Madīnat al-abwāb 200.}
\DL{Taflīs 166.}
\par\vspace{0.5\baselineskip}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{Arabia.}}}
\par\vspace{0.5\baselineskip}
\DL{‘Aden 185.}
\DL{Alqis (Ocelis?) 234.}
\DL{al-Baḥrayn 246.}
\DL{\AR{برهور} 236.}
\DL{al-Ǵār 253.}
\DL{Ǵorash 243.}
\DL{Ḥaḍramūt 237.}
\DL{Haǵar 254.}
\DL{Mārā 235.}
\DL{Mahrah 244.}
\DL{Mekkah 103.}
\DL{\AR{مصره} 249.}
\DL{\AR{المعلى} 240.}
\DL{‘Omān 247.}
\DL{Saba’ 242.}
\DL{Ṣan‘ā’ 184.}
\DL{Sapphara 97.}
\DL{Serapidis insula 98.}
\DL{Tabālah 245.}
\DL{aṭ-Ṭā’if 193.}
\DL{al-Yamāmah 192.}
\DL{Yathrib (Medina) 104.}
\DL{Ẓafār 241.}
\end{minipage}\begin{minipage}[t]{51.4mm}\vspace{0pt}
\par\vspace{0.5\baselineskip}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{Syria et Palaestina.}}}
\par\vspace{0.5\baselineskip}
\DL{‘Akkā 127.}
\DL{‘Amawās 211.}
\DL{Antiochia 142.}
\DL{Aradus 272.}
\DL{Asdūd 213.}
\DL{‘Asqalān 113.}
\DL{Ba‘labakk 134.}
\DL{Bayt al-Maqdis (Ierusalem) 273.}
\DL{Bayt Ǵibrīn 228.}
\DL{Beyrūt 227.}
\DL{Caesarea Panias 110.}
\DL{Damascus 133.}
\DL{Dolūk 140.}
\DL{Fāmiyah 132.}
\DL{Filasṭīn 111.}
\DL{Ǵabalah 224.}
\DL{Ǵindāros 220.}
\DL{Ǵisr Anṭākiyah 180.}
\DL{Ǵubayl 202.}
\DL{Ḥaleb (Aleppo) 136.}
\DL{Ḥamāh 130.}
\DL{Ḥimṣ 128.}
\DL{Hīt 271.}
\DL{Ḥuwwārīn 208.}
\DL{‘Irqah (‘Arqah) 124.}
\DL{al-Iskandarūnah 219.}
\DL{Laodicea 122.}
\DL{Ma‘arrat an-Nu‘mān 138.}
\DL{Orthosia 222.}
\DL{Qārā 226.}
\DL{Qinnasrīn 137.}
\DL{Qūros 139.}
\DL{Ra‘bān 141.}
\DL{Rāfiyah 212.}
\DL{ar-Ramleh 115.}
\DL{ar-Rastan 129.}
\DL{ar-Ruṣāfah 201.}
\DL{Rūsis 225.}
\DL{Sabasṭiyah 114.}
\DL{Salamiyyah 131.}
\DL{Sanǵah 223.}
\DL{Ṣaydā’ (Sidon) 126.}
\DL{Shayzar 206.}
\DL{Ṣūr (Tyrus) 125.}
\end{minipage}\begin{minipage}[t]{54mm}\vspace{0pt}
\DL{Tadmur (Palmyra) 135.}
\DL{Tell Mannas 207.}
\DL{Tripolis 123.}
\DL{Ūrim 204.}
\DL{Waǵh al-ḥaǵar 221.}
\DL{Zoghmah 205.}
\par\vspace{0.5\baselineskip}
\DL{\makebox[51.4mm][c]{\fontsize{7.82}{10}\selectfont\textbf{Mesopotamia.}}}
\par\vspace{0.5\baselineskip}
\DL{‘Abbādān 268.}
\DL{Āmid 146.}
\DL{al-‘Āqūl 209.}
\DL{Arzan 147.}
\DL{Babel 171.}
\DL{Baghdād 168.}
\DL{Balad 161.}
\DL{Bālis 149.}
\DL{al-Baṣrah 174.}
\DL{Ctesiphon (al-Madā’in) 199.}
\DL{Dārā 159.}
\DL{Ḥarrān 152.}
\DL{Kafar Tūthā 157.}
\DL{al-Kūfah 170.}
\DL{Manbiǵ 154.}
\DL{Māridīn 160.}
\DL{al-Mawṣil (Mossul) 162.}
\DL{Mayyāfāriqīn 145.}
\DL{Naṣībīn 158.}
\DL{Ninive 173.}
\DL{Qirqīsiyā’ 151.}
\DL{ar-Raqqah 150.}
\DL{Ra’s al-‘ayn 156.}
\DL{ar-Rohā’ (Edessa) 153.}
\DL{Shimshāṭ 144.}
\DL{Sinǵār 163.}
\DL{Sumaysāṭ 148.}
\DL{Sūrā 229.}
\DL{Surra man ra’à (Sāmarrā) 169.}
\DL{Tell Mawzan 155.}
\DL{Wāsiṭ 176.}
\par\vspace{0.5\baselineskip}
\DL{\makebox[51.4mm][c]{\fontsize{7.82}{10}\selectfont\textbf{Persia.}}}
\par\vspace{0.5\baselineskip}
\DL{Āmul 263.}
\DL{Donbāwend 262.}
\DL{Ǵiruft 255.}
\DL{Hamadhān 210.}
\DL{Herāt 191.}
\end{minipage}}\par
\end{LBlock}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace{2pt}\noindent{\lineskiplimit=-\maxdimen\begin{minipage}[t]{51.4mm}\vspace{0pt}
\DL{Ḥulwān 198.}
\DL{Kābul 256.}
\DL{Khuwayy 266.}
\DL{al-Muḥammadiyyah 259.}
\DL{Nisibis Ariae 232.}
\DL{Qaṣr al-milḥ 260.}
\DL{Qazwīn 190.}
\DL{Qumm 197.}
\DL{ar-Rayy 172.}
\DL{ar-Rūyān 258.}
\DL{Sarakhs 270.}
\end{minipage}\begin{minipage}[t]{51.4mm}\vspace{0pt}
\DL{Sāriyah 264.}
\DL{Sīrāf 175.}
\DL{as-Sīraǵān 261.}
\DL{Ṭūs 269.}
\par\vspace{0.5\baselineskip}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{India et Asia Orientalis.}}}
\par\vspace{0.5\baselineskip}
\DL{ad-Daybul 189.}
\DL{al-Mayd 239.}
\DL{an-Nīrūn 248.}
\DL{Osrūshanah 267.}
\DL{Sīrās 231.}
\end{minipage}\begin{minipage}[t]{51.4mm}\vspace{0pt}
\DL{Thinae 99.}
\DL{Tubbat 186.}
\DL{aṭ-Ṭurāraband 196.}
\par\vspace{0.5\baselineskip}
\DL{\CenterLine{\fontsize{7.82}{10}\selectfont\textbf{Incertae.}}}
\par\vspace{0.5\baselineskip}
\DL{\AR{بجلزا} seu \AR{بجلنرا} 102.}
\DL{\AR{سقراطاوس} 112.}
\DL{\AR{ارام} 230.}
\DL{\AR{جزيل} 203.}
\DL{\AR{بلد اور} 233.}
\DL{\AR{داڡا مدينة الفرس} 216.}
\end{minipage}}\par
\end{LBlock}

\NalOnly{214}\Nal{215}Qua ratione codicis numeros emendaverim ex ipsis notis patet; consulantur quoque \textit{Addenda et Emendanda.} Quae iam \Name{Lelewel} feliciter coniecerat semper suis locis memoravi; illius praeclari viri mendas etiam notare inutile duxi. \Name{Ptolemaei} \textit{Geographia} usus sum \Ln{35}iuxta editionem C. Fr. A. Nobbe, ed. stereotypa, Lipsiae 1881 (3 tomi in-18°); \Name{Ibn Yūnus} ad fidem codicis Lugduno-Batavi (p. 133–36) adhibui. Nomina Graeca nunquam apud Arabicos scriptores vulgata semper stellula * instruxi.

Versio Hispanica (f. 42,v.), quam hic referre iuvat, 129 urbes ex tabula Albateniana excerpsit, tribus aliis Hispaniae urbibus praemissis quae apud al-Battānī desunt. Urbibus addo \Ln{40}ipsarum numeros ordinis iuxta textum Arabicum; longitudines et latitudines falsas discrepantesque a codice Escurialensi stellula * instruo, falsas sed codici Escurialensi communes litteris inclinatis seu Italicis indico.
\begin{LBlock}{0.0mm}{55.5mm}
\par\noindent\rule{157mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\rule{157mm}{.4pt}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{36.6mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{7.5mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{36.2mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{6.9mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{Cordoua despanna}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{9\rlap{°}}\makebox[7.00mm][r]{9\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{38\rlap{°}}\makebox[7.50mm][r]{20\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{56. Tarçoç}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{68\rlap{°}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{37\rlap{°}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{Toledo}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{8}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{39}}\makebox[7.50mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{62. ysla de cabroz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{66}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{35}}\makebox[6.90mm][r]{\smash{\textit{30}}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{çaragoça despanna}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{11}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{42}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{63. Çorya}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{71}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{16. Dalmathya}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{46}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{42}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{66. Tierra de arabigos}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*60}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{29}}\makebox[6.90mm][r]{\smash{*31}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{17. ysla de ythalia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{36}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{41}}\makebox[7.50mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{68. Assur}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{80}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{37}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{19. ysla de sardenna}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{31}}\makebox[7.00mm][r]{\smash{*}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{38}}\makebox[7.50mm][r]{\smash{*}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{70. açuç}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{83}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{20. cezilia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{39}}\makebox[7.00mm][r]{\smash{*}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{37}}\makebox[7.50mm][r]{\smash{*}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{71. perssia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{90}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{32}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{35. Taniar}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{8}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{32}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{72. azpahen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{96}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*34}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{37. affrica}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{36}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{74. poblado de carmen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{99}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{25}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{45. cuç desuso degipto}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{62}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{\textit{36}}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{76. Iorgen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{95}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*48}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{46. Cuç la de dentro}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{50}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*42}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{78. Balach}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{116}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{41}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{55. arminna la menor}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{71}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{39}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{79. açooth}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{114}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{45}}\makebox[6.90mm][r]{\smash{}}}
\end{LBlock}

\noindent \Ln{55}17. \textit{Ysla,} quia Arabice \textit{ǵazīrah} insulam ac paeninsulam significat.

\LHang 66. Minuta latit. 31′ forte quia translator Hispanus in exemplari suo invenerat hoc loco, ad 0′ designandum, negationem Arabicam \AR{لا} (sicut ter vel quater etiam in cod. Escur. fit), quam iuxta suum valorem numeralem accipiendam putavit.

\LHang 72. Lat. 34° (ergo \AR{لد}), in cod. Esc. 37° \AR{لر}. \Name{Ptolemaeus} VI, 5 extremas latitudines 33° ac 39° statuit; \Ln{60}vera lectio igitur 36° \AR{لو}, quae p. 35 restituenda.

79. Nomen legit \AR{الصعد} pro \AR{الصغد}.
\LMark{\Nal{216}}
\begin{LBlock}{0.0mm}{55.5mm}
\par\noindent\rule{157mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\rule{157mm}{.4pt}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{36.6mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{7.5mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{36.2mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{6.9mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{81. Turcos de dentro}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{120\rlap{°}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{*16\rlap{°}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{127. acre}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{66\rlap{°}}\makebox[7.00mm][r]{50\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{33\rlap{°}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{82. los turcos de fuera}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*107}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*43}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{128. hemz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{69}}\makebox[7.00mm][r]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{83. Tabarçathen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*162}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{45}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{130. hama}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{69}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{\textit{35}}}\makebox[6.90mm][r]{\smash{20}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{85. fragana}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{116}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{35}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{133. Damascho}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{69}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{33}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{86. çarazthen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{108}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{29}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{134. balbach}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{68}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{33}}\makebox[6.90mm][r]{\smash{15}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{87. Tierras dazinge}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{115}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{29}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{136. halab}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{71}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*35}}\makebox[6.90mm][r]{\smash{50}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{88. Tierras daçindi}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{110}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{23}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{138. magarat anaomen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{69}}\makebox[7.00mm][r]{\smash{55}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{89. India dalle del rio}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{132}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*26}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{139. coriz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{70}}\makebox[7.00mm][r]{\smash{\textit{50}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*34}}\makebox[6.90mm][r]{\smash{20}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{90. India daquen del}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{142. Anthiochia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{69}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{35}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{\hspace*{6mm}Ryo}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*180}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{22}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{143. malthya}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{71}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{39}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{91. Isla de çarandib}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{124}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{3}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{144. Simxath}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{73}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{38}}\makebox[6.90mm][r]{\smash{40}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{92. comedio de he-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{150. Arraca}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{73}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[6.90mm][r]{\smash{*47}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{\hspace*{6mm}myar}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{102}}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{12}}\makebox[7.50mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{152. harran}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{73}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[6.90mm][r]{\smash{40}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{93. Tierras daçin}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{177}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{22}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{153. azuhe}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{72}}\makebox[7.00mm][r]{\smash{*}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*50}}\makebox[6.90mm][r]{\smash{*37}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{102. Hara}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{43}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{23}}\makebox[7.50mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{156. Raçaalahyn}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{74}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[6.90mm][r]{\smash{50}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{103. mecha}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{71}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{21}}\makebox[7.50mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{157. cafartota}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{74}}\makebox[7.00mm][r]{\smash{35}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{37}}\makebox[6.90mm][r]{\smash{5}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{109. alexandria degipto}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{60}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{30}}\makebox[7.50mm][r]{\smash{58}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{159. Dara}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{75}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{37}}\makebox[6.90mm][r]{\smash{10}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{104. yaçrib de moho-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{160. maraditzh}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{75}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{37}}\makebox[6.90mm][r]{\smash{15}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{\hspace*{6mm}mat}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{75}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{25}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{162. almauçil}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{78}}\makebox[7.00mm][r]{\smash{10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{111. falaztyn}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{66}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{32}}\makebox[7.50mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{163. çiniar}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{77}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{113. azcalen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{65}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[7.50mm][r]{\smash{50}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{164. hylach}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{78}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{39}}\makebox[6.90mm][r]{\smash{20}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{115. arrambla}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{65}}\makebox[7.00mm][r]{\smash{*7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[7.50mm][r]{\smash{\textit{35}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{167. bardaha}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*104}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{42}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{117. ysla de Rodyz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{58}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{168. baldach}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{80}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{33}}\makebox[6.90mm][r]{\smash{9}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{118. Çalmaoz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*46}}\makebox[7.00mm][r]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{35}}\makebox[7.50mm][r]{\smash{*50}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{169. curramanrae}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{79}}\makebox[7.00mm][r]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{119. Tarçoz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*57}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[7.50mm][r]{\smash{*50}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{170. Alcufa}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{79}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{120. Edane}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{68}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[7.50mm][r]{\smash{50}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{171. babillonia la anti-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{121. Almaçeyça}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{67}}}\makebox[7.00mm][r]{\smash{50}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[7.50mm][r]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{\hspace*{6mm}gua}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{79}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{35}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{122. aladaquia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{68}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{35}}\makebox[7.50mm][r]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{172. Arryo}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*96}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*37}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{123. Tripolo}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{67}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[7.50mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{173. Niniue}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{78}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[6.90mm][r]{\smash{*49}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{124. Tarcha}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{68}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{174. Albaçra}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*80}}\makebox[7.00mm][r]{\smash{*10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{125. Çor}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{67}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{33}}\makebox[7.50mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{175. cayraf}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*109}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{29}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{126. Çayde}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*66}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{33}}\makebox[7.50mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{176. Vaçith}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*101}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*34}}\makebox[6.90mm][r]{\smash{30}}}
\end{LBlock}

\noindent 87. Nomen legit \AR{الزنج} \textit{az-Zinǵ} pro \AR{الرخج} \textit{ar-Rukhkhaǵ.} 102. Nomen incertum videtur \AR{حارا} legisse. \Ln{35}103. Omittit longitudinem urbis probatam. 109. Minuta latitudinis 58′ \AR{نح} longe meliora quam 18′ \AR{يح} codicis Escurialensis, a me p. 38 haud recte servata. 118. Nomen sicut in cod. Escur. scriptum est invenit. 124. Nominis corruptela amanuensi Hispano tribuenda videtur. 153. Nomen legit \AR{الزها} pro \AR{الرها}; numeri false ab amanuensi quodam collocati pro 72° 50′, 37° 0′. \Ln{40}164. Nominis corruptela (pro \textit{hylath}) amanuensi Hispano tribuenda. 169. Minuta long. ut apud \Name{al-Khuwārizmī}; minus recte cod. Escur. 10′, a me pag. 42 servata.

\LHang 175. Minuta latit. iustiora quam 29′ cod. Escur., a me pag. 43 servata et ex numero graduum false repetito orientia.

\LHang 176. Gradus latit. emendationem meam pag. 43 confirmant; cod. Escur. 30° \AR{ل}, interpres Hispanus 34° \AR{لد}, \Ln{45}vera lectio 32° \AR{لٮ} (= \AR{لب}).
\LMark{\Nal{217}}
\begin{LBlock}{0.0mm}{55.5mm}
\par\noindent\rule{157mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\rule{157mm}{.4pt}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{36.6mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{7.5mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{36.2mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{6.9mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{177. Damiatha}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{63\rlap{°}}\makebox[7.00mm][r]{50\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{31\rlap{°}}\makebox[7.50mm][r]{25\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{225. Roçyz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{69\rlap{°}}\makebox[7.00mm][r]{20\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{35\rlap{°}}\makebox[6.90mm][r]{40\rlap{′}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{178. alfiztath}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{63}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{\textit{31}}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{227. bayroth}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{69}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{\textit{33}}}\makebox[6.90mm][r]{\smash{\textit{20}}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{181. Rama [sic!]}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{36}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{41}}\makebox[7.50mm][r]{\smash{*45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{235. Tierra del ayman}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*74}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{15}}\makebox[6.90mm][r]{\smash{15}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{182. costantinopla}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{56}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{43}}\makebox[7.50mm][r]{\smash{10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{236. çipdat en alyaman}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{79}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*33}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{183. amorya}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*53}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{39}}\makebox[7.50mm][r]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{237. hadramauth}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*101}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{14}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{184. çanaaha}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{73}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*64}}\makebox[7.50mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{238. medina datep}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*102}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{\textit{4}}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{185. aaden}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{74}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{\textit{33}}}\makebox[7.50mm][r]{\smash{\textit{38}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{241. Dyffar}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{88}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*35}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{188. Tierra de los ne-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{242. çabaa}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*94}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{17}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{\hspace*{6mm}gros}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{65}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{22}}\makebox[7.50mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{244. mahra}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{74}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{18}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{191. hara}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*104}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{37}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{245. Tabela}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{77}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{19}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{192. Alyamema}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*72}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{21}}\makebox[7.50mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{246. albahrayn}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*104}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{25}}\makebox[6.90mm][r]{\smash{45}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{193. Altayf}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{74}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{21}}\makebox[7.50mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{247. Aamen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*90}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{19}}\makebox[6.90mm][r]{\smash{45}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{194. Tannyz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{64}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[7.50mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{248. albayroz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*110}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*28}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{195. Alfarme}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{64}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[7.50mm][r]{\smash{*35}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{250. Ahmym}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{65}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{25}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{198. haluen}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*101}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{\textit{38}}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{251. cothz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*64}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{24}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{200. çipdat de las puer-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{252. Alculzum}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*46}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*37}}\makebox[6.90mm][r]{\smash{30}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{\hspace*{6mm}tas}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{80}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{47}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{253. Aliar}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*96}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{24}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{201. Arroçaffa}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{72}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{35}}\makebox[7.50mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{254. haiar}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{83}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*7}}\makebox[6.90mm][r]{\smash{15}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{210. hamaden}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{60}}}\makebox[7.00mm][r]{\smash{*4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*39}}\makebox[7.50mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{256. quebul}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{110}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{28}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{219. Alexandria de per-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{257. diola dal nuba}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{63}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{14}}\makebox[6.90mm][r]{\smash{15}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{\hspace*{6mm}sia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{69}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[7.50mm][r]{\smash{10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{259. Almuhamadia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{100}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[6.90mm][r]{\smash{45}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{221. vasalhaiar}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{67}}\makebox[7.00mm][r]{\smash{*55}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[7.50mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{260. cazhr almahelx}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{91}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{32}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{222. arçocia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{67}}\makebox[7.00mm][r]{\smash{35}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{34}}\makebox[7.50mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{261. açabrahan}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*63}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{*34}}\makebox[6.90mm][r]{\smash{*30}}}
\end{LBlock}

\noindent 177. Minuta longit. 50′ \AR{ن} meliora quam 30′ \AR{ل} cod. Escur. a me servata; \Name{al-Khuw.} 55′. \Ln{25}183. Numeri, meliores quam cod. Escur., cum emendationibus meis maxima ex parte congruunt.

\LHang 188. Eandem lectionem codicis Escur. \AR{سواد} « territorium agrique oppidi » pro \AR{سوان} \textit{Suwān} prae oculis habuit.

200. Versio nominis Arabici.

\LHang 201. Gradus long. emendationem meam confirmant; minuta nescio an iustiora quam cod. Escur. 30′ a \Ln{30}me servata.

\LHang 219. « De Persia » false ab interprete additum. Minuta long., cum \Name{Ptolemaicis} congruentia, iustiora 0′ cod. Escur. quod servavi pag. 48.

221. Latitudo emendationes meas confirmat (sed 15′ pro meis 10′).

\LHang 235. Nomen \textit{Mārā} sibi ignotum interpres omisit. Minuta latit. 15′ \AR{يه} meliora quam cod. Escur. 55′ \AR{نه} \Ln{35}a me servata.

236. Ignotum nomen interpres omisit.

238. Pag. 50 gradus long. 81° sunt typothetae lapsus pro 82°.

242. Latit. emendationem meam confirmat.

\LHang 248. Nomen legit \AR{البيروز} (cod. Escur. \AR{النيروز}). — Longit. gradus 110° \AR{قى} falsi, sed emendationem a me in \Ln{40}nota propositam (102° \AR{قٮ} = \AR{قب}) confirmant.

250. Gradus long. iustiora quam cod. Escur. a me servata; gradus latit. sicut emendavi.

251. Gradus latit. nescio an omnino iusti, sed longe meliores quam cod. Escur.

\LHang 253. Gradus longit. falsi ex amanuensis Hispani incuria (96° pro 69°); latit., in cod. Escur. falsa, nunc potest pag. 52 certissime restitui.

\Ln{45}257. Nomen false \AR{ديولة} pro \AR{دنقلة} lectum.

\LHang 261. Nomen false \AR{السبرحان} pro \AR{السيرجان} lectum. — Minuta latit. in cod. Escur. recte \AR{لا} (negatio Arabica = 0′; cfr. paulum supra ad nr. 66); interpres \AR{ل} 30′ legit.
\LMark{\Nal{218}}
\begin{LBlock}{0.0mm}{55.5mm}
\par\noindent\rule{157mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\rule{157mm}{.4pt}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{36.6mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{7.5mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{36.2mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{6.9mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{262. denaonth}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\textit{135}\rlap{\textit{°}}}\makebox[7.00mm][r]{30\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{36\rlap{°}}\makebox[7.50mm][r]{*45\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{269. Tothz}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{*62\rlap{°}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{34\rlap{°}}\makebox[6.90mm][r]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{267. çucia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*81}}\makebox[7.00mm][r]{\smash{10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{36}}\makebox[7.50mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{273. Iherusalem}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{66}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[6.90mm][r]{\smash{50}}}
\DL{\hspace*{0.0mm}\makebox[36.60mm][l]{\smash{268. ahbeden}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{*44}}\makebox[7.00mm][r]{\smash{55}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{31}}\makebox[7.50mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[36.20mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.00mm][r]{\smash{}}\makebox[6.90mm][r]{\smash{}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{36.6mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{7.5mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{1.2pt}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{36.2mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{6.0mm}\hspace{6.9mm}\par\nointerlineskip
\par\noindent\rule{157mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\rule{157mm}{.4pt}\par
\end{LBlock}

\LHang 262. Gradus latit. emendationem meam confirmant; minuta nescio an meliora quam cod. Escur. (35′) a \Ln{5}me servata.

267. Nomen legit \AR{سوسية} pro \AR{اسروشنة} (cod. Escur. \AR{سروسيه}).

269. Latit. 34° \AR{لد} emendationem meam 37° \AR{لر} confirmare videtur.

Satis patet numeros versionis Hispanicae crebrioribus corruptelis scatere quam codicis Escurialensis; earum autem maximam partem ex Arabica scriptura oriri. In nr. 109, 169, \Ln{10}175, 177, 183, 201, 219, 221, 235, 242, 248, 250, 251, 253, 262 tamen meliores lectiones occurrunt.

F. 176,r. (= t. III, p. 241–242) sub titulo « \textit{Longitudines et latitudines cognitarum} \textit{ac probatarum urbium oppidorumque al-Andalus} [i. e. Hispaniae] \textit{et al-Maghrib} [i. e. Mauritaniae] », duae series urbium praebentur, in Hispanica versione omissae, quarum nomina\Ln{15} per se ipsa satis ostendunt tabulam \textit{interpolatam} esse\PrNote{1}{218}{Quod iam \Name{Lelewel}, l. c., p. 95-97 agnovit, quamquam non omnia ab eo exposita bona sunt.} a codicis scriptore \textit{Arabico-Occidentali,} qui posteriore XI saeculi Chr. medietate fuisse videtur. Nam (ut etiam f. 184,r. et 185,v., cfr. adn. ad tabulas II, p. 68–71) urbem \textit{Biǵāyah} memorat, anno 457 heg. (inc. 12 Dec. 1064) ab an-Nāṣir ibn ‘Alnās conditam loco quo antea pastorum pagus erat, ac sedem dynastiae Ḥammāditarum factam; item \textit{Qal‘at Banī Ḥammād}\PrNote{2}{218}{Erat 12 milliaria Arabica, seu 23 $\qfrac{1}{2}$ Km. circiter, ab ortu et borea al-Masīlah (Msila), in rupibus imminentibus fluvio nunc Wād Selmān vocato (in Shoṭṭ al-Ḥoḍnah influenti); magnas eius ruinas, \textit{Qaṣr al-manār} appellatas, illustravit \Name{Blanchet} in \textit{Comptes-rendus de l’Acad. des Inscriptions,} 3 Sept. 1897.} ultimo vicennio IV saec. \Ln{20}heg. (X Chr.) a Ḥammād ibn Yūsuf Bulukkīn conditam, et regni caput usque ad Biǵāyah exstructam; sed \textit{Marrākush} sive Marocco omittit, anno 454 heg. (inc. 14 Ian. 1062) vel paulo post a Yūsuf ibn Tāshufīn aedificatam ac serius praecipuam Almoravidarum urbem, et \textit{Tilimsān} (Tlemcen) florentissimum iam XII saeculo oppidum.

Loca memorata ea sunt quae in astrolabiis Hispano-Arabicis et Africanis signari solent. \Ln{25}— Ad emendandos numeros prioris seriei, in cod. satis bonos, potissimum iuvat tabulas geographicas \Name{Abrāhām bar Ḥiyyā}\PrNote{3}{218}{Tabula 23 urbium continetur eius opere Hebraico \textit{Sēpher hā-‘ibbūr} (\Name{Abraham bar Chyiah}, \textit{Mathematical and technical chronology of the} \textit{Hebrews, Nazarites, Mahometans etc. edited by} \textit{H. Filipowski,} London 1851, p. 120); Gallice versa apud \Name{Lelewel}, t. I, Prolégomènes p. \textsc{l}. — A Latinis \Name{Savasorda} vocatus; in Hispania priore XII saeculi Chr. medietate scribebat. Cfr. M. \Name{Steinschneider}, \textit{Die Mathematik bei den Juden,} in Bibliotheca Mathematica hrsg. von G. Eneström, Neue Folge, t. X, Stockholm 1896, p. 33-42.} et \Name{Aboul Hhassan}\PrNote{4}{218}{Latitudines praebet cap. XXVI, p. 202-204; longitudines cap. LXVI, p. 315-317. Omnia etiam apud \Name{Lelewel}, Atlas p. 6-7.}, quos siglis \textit{Abr.} et \textit{Abou.} indico, conferre.
\LMark{\Nal{219}}
\begin{LBlock}{0.0mm}{18.2mm}
\par\noindent\hspace*{0.00mm}\rule{167.83mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{167.83mm}{.4pt}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][c]{\smash{\raisebox{-.5\baselineskip}{\Name{\textsc{Urbes}}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{{\fontsize{6.9}{9}\selectfont Longitu-}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{\raisebox{-.5\baselineskip}{{\fontsize{6.9}{9}\selectfont Latitudines}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][c]{\smash{\raisebox{-.5\baselineskip}{\Name{\textsc{Notae}}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{{\fontsize{6.9}{9}\selectfont dines}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2mm}\hspace{1.2pt}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{1.2pt}\rule{.4pt}{2mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{167.83mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3mm}\hspace{1.2pt}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{1.2pt}\rule{.4pt}{3mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Aṭrābulus Barqah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{41\rlap{°}}\makebox[7.00mm][r]{40\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{32\rlap{°}}\makebox[7.00mm][r]{0\rlap{′}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Tripolis Africae.} — Al-Khuwārizmī 40° 40′, 32° 0′;}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}Ibn Yūnus 40° 40′, 33° 0′; Abou. 48° 30′, 33° 15′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Qarṭāǵannah Hispaniae}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{33}}}\makebox[7.00mm][r]{\smash{\textit{45}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{52}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Cartagena.} — Long. mendosa; lat. cum reliquis male}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}conveniens. Ibn Yūnus 27° 0′, 52° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Qurṭubah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{27}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{38}}\makebox[7.00mm][r]{\smash{\textit{38}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Córdoba.} — Minuta lat. 30′ restituantur; tunc omnia}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}cum Abr. et Abou. congruent.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Ishbīliyah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{25}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{37}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Sevilla.} — Ut Abr. et Abou.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Ṭulayṭilah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{28}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{40}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Toledo.} — Ut Abou.; Abr. 28° 15′, 39° 52°.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Gharnāṭah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{27}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{37}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Grenada.} — Ut Abr. et Abou.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Shantarīn}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{23}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{45}}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Santarem.} — Long. ut Abr. et Abou. Gradus lat. 40°}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}emendandi; Abr. 40° 15′, Abou. 40° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Mālaqah\PrMark{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{26}}\makebox[7.00mm][r]{\smash{22}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{37}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Málaga.} — Ut Abr.; Abou. 26° 20′, 37° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{al-Mariyyah\PrMark{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{28}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{36}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Almeria.} — Ut Abr. et Abou.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Mursiyah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{29}}\makebox[7.00mm][r]{\smash{\textit{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{37}}\makebox[7.00mm][r]{\smash{\textit{37}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Murcia.} — Minuta long. et lat. 30′ restituenda, ut Abr.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}et Abou. habent.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Balansiyah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{30}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{37}}\makebox[7.00mm][r]{\smash{\textit{37}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Valencia.} — Abr. 30° 20′, 36° 25′; Abou. 30° 50′, 37° 30′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Saraqusṭah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{29}}\makebox[7.00mm][r]{\smash{55}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{41}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Zaragoza.} — Ut Abou.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Ṭanǵah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{24}}\makebox[7.00mm][r]{\smash{10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{35}}\makebox[7.00mm][r]{\smash{\textit{55}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Tanger.} — In lat. \AR{يه} 15′ pro \AR{نه} 55′ restituendum.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}Abou. 24° 10′, 35° 10′; latit. apud Arzachel\PrMark{3} et Ibn}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}Yūnus 35° 15′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Fās}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{25}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{33}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Fez.} — Ut Abr.; Abou. 24° 0′, 33° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Sabtah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{25}}\makebox[7.00mm][r]{\smash{40}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{35}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Ceuta.} — Ut Abr. et Abou.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Biǵāyah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{36}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{36}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Bougie.} — Abou. 36° 5′, 36° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{al-Qal‘ah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{36}}}\makebox[7.00mm][r]{\smash{\textit{17}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{36}}}\makebox[7.00mm][r]{\smash{\textit{37}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{Seu \textit{Qal‘at Banī Ḥammād.} — Numeri mendosi; Abou.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}35° 40′, 34° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{167.83mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{167.83mm}{.4pt}\par
\end{LBlock}\PrText{1}{219}{Nonnulli Arabum scriptores \textit{Māliqah} efferendum ducunt; at recte \textit{Tāǵ al-‘arūs,} VII, 73: \AR{ومالقة بفتح اللام والعامة تكسرها قال الصاغاني وهو غلط واكثر الاندلسيين يضبطونه بفتحها}.}\PrText{2}{219}{\Name{Yāqūt} aliique \textit{al-Murriyyah} scribendum praecipiunt, quod in textum recepi; sed vera lectio \textit{al-Mariyyah} « specula ex qua hostes appropinquantes observantur », sicut \Name{Dozy} statuit (\Name{Edrisi}, \textit{Description de l’Afrique et de l’Espagne, texte} \textit{arabe publié avec une traduction, des notes et un} \textit{glossaire par R. Dozy et M J. de Goeje,} Leyde 1866, p. 243, adn.).}\PrText{3}{219}{Ex \Name{Arzachelis} (az-Zarqālī) \textit{Canonibus} \textit{super tabulas Toletanas,} Latine versis a Gherardo Cremonensi. Geographica, iuxta cod. Parisiensem 7421, edidit \Name{Lelewel}, Atlas p. 16 (cfr. t. II, Cartes de géographes, p. 78-80).}

\textit{Altera urbium series,} in qua iterum Saraqusṭah ac Tudmīr (seu Mursiyah) occurrunt, e \textit{duobus diversis fontibus} manifeste est conflata; quorum alter longitudines praebebat iuxta \Ln{30}eos qui (ut \Name{al-Khuwārizmī}, \Name{Ibn Yūnus}, \Name{Arzachel}, partimque \Name{Ibn Sa‘īd}) in extrema Africa occidentali et Hispania Ptolemaeum potissimum imitabantur; alter longitudines cum prioris seriei concordantes.
\LMark{\Nal{220}}
\begin{LBlock}{0.0mm}{18.2mm}
\par\noindent\hspace*{0.00mm}\rule{167.83mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{167.83mm}{.4pt}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][c]{\smash{\raisebox{-.5\baselineskip}{\Name{\textsc{Urbes}}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{{\fontsize{6.9}{9}\selectfont Longitu-}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{\raisebox{-.5\baselineskip}{{\fontsize{6.9}{9}\selectfont Latitudines}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][c]{\smash{\raisebox{-.5\baselineskip}{\Name{\textsc{Notae}}}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{{\fontsize{6.9}{9}\selectfont dines}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.00mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2mm}\hspace{1.2pt}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{15.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{2mm}\hspace{1.2pt}\rule{.4pt}{2mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{167.83mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3mm}\hspace{1.2pt}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{1.2pt}\rule{.4pt}{3mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Salā’}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\textit{10}\rlap{\textit{°}}}\makebox[7.00mm][r]{\textit{0}\rlap{\textit{′}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\textit{27}\rlap{\textit{°}}}\makebox[7.00mm][r]{\textit{0}\rlap{\textit{′}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Salé.} — Probabiliter omnia ita emendanda: 6° 0′, 34° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Aṣīlā’}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{26}}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{35}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Arzila.} — Long. mendosa; fortasse 6° 15′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Māridah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{8}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{41}}\makebox[7.00mm][r]{\smash{55}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Mérida.} — Ut Arzachel; cfr. Ptolemaei \Gr{Αὐγούστα Ἠμε}-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}\Gr{ριτα} 8° 0′, 39° 30′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Madīnat Sālim}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{9}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{40}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Medinaceli.}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Ṭurṭūshah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{32}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{37}}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Tortosa.} — In lat. fortasse \AR{م} 40° restituendum; Pto-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}lemaeus (\Gr{Δερτῶσα}) et Ibn Sa‘īd lat. 40° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Saraqusṭah}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{8}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{41}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Zaragoza.}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Tudmīr}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{10}}\makebox[7.00mm][r]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{37}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Murcia.}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Ghānah\PrMark{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{10}}}\makebox[7.00mm][r]{\smash{\textit{0}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{17}}}\makebox[7.00mm][r]{\smash{\textit{0}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{Numeri mendosi videntur. Ibn Yūnus 15° 30′, 10° 45′;}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}Abou. 18° 0′, 10° 0′; qua re fortasse long. et lat. in-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}ter se commutandae.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Ǵayyān}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{28}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{38}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Jaen.} — Sicut in \textit{Libro tabularum Jahen,} ignoti au-}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}ctoris, a Gherardo Cremonensi Latine verso\PrMark{2};}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}Abou. 27° 30′, 38° 30′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{al-Ǵazīrah al-khaḍrā’}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{26}}\makebox[7.00mm][r]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{36}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Algeciras.} — Abou. 25° 40′, 36° 0′.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Baṭalyūs}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{\textit{25}}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{39}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Badajoz.} — Abou. 24° 32′, 39° 30′; in long. pro \AR{كه} 25°}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{}}\makebox[7.00mm][r]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\hspace*{4mm}fortasse \AR{كد} 24° emendandum.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[40.00mm][l]{\smash{Qal‘at Rabāḥ}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{9}}\makebox[7.00mm][r]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.00mm][r]{\smash{39}}\makebox[7.00mm][r]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[96.00mm][l]{\smash{\textit{Calatrava.}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{40.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{8.0mm}\hspace{7.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{96.0mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{167.83mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{167.83mm}{.4pt}\par
\end{LBlock}\PrText{1}{220}{Urbs et regio Sūdān occidentalis, apud Arabes olim celeberrima. Urbs aut hodierna \textit{Walātah} \AR{ولاتة} aut illi proxima; regnum, ab Atlantico ad Niger porrectum, et circa 300 Chr. conditum, anno 1203-1204 a gente Mandingo subactum est. Vide P. C. \Name{Meyer}, \textit{Erforschungsgeschichte und Staatenbildungen des Westsudan,} Gotha 1897, p. 59-61 (Ergänzungsheft nr. 121 zu Petermann’s Mitteilungen). — Aliqua nominis similitudine decepti, putaverunt nonnulli Ghānah eandem esse urbem ac \textit{Ǵennē} \AR{جنى}, eo loco quo Baulē in dexteram Niger ripam influit.}\PrText{2}{220}{Apud \Name{Steinschneider}, \textit{Intorno ad} \textit{alcuni matematici del medio evo ed alle opere da} \textit{essi composte, lettere a D. B. Boncompagni,} Roma 1863-67, Lettera II: intorno al libro \textit{Saraceni cuiusdam de eris} ed al libro \textit{Tabule Jahen,} p. 10, adn. 3. — De incerto libri auctore v. \Name{Suter}, \textit{Nachträge und Berichtigungen} p. 170.}

Quae ad fontem, ut ita dicam, \textit{Ptolemaicum} in longitudinibus pertinent sunt Salé, Arzila, Mérida, Medinaceli, Zaragoza, Murcia, Calatrava.
\NHead{T10}{\textit{Ad pag. 55-56.} — \textbf{Tabulae sinuum.}}{Ad pag. 55-56. \9040\024 Tabulae sinuum.}

\Ln{25}Memorantur t. I, p. 10–11 (cap. III) et passim.

Codicis errores (74 in 180 numeris minutorum et secundarum!) facile emendavi, sinus \Name{Albatenii} cum chordis \textit{Almagesti} (I, 9, ed. Halma; t. I, p. 38–45) iam a \Name{Delambre} correctis (cfr. ed. Halma, notes, p. 2) comparando. Ut certior emendatio fieret adhibui etiam sinuum tabulam pro singulis 15′ arcus ab \Name{Aboul Hhassan} p. 103–114 supputata; ubicumque\Ln{30} dubitatio aliqua oriebatur tabulis nostris logarithmicis calculos iterum suscepi. — Omnia \Nal{221}optime cum \Name{Ptolemaeo} congruunt; interdum discrepantiae + 1″ ab \Name{Aboul Hhassan}, apud quem, in sinibus integrorum et dimidiorum graduum (quos tantum examinavi), haec sunt emendanda:
\begin{LBlock}{42.0mm}{36.0mm}
\DL{\hspace*{44.0mm}\makebox[7.00mm][l]{\smash{sin}}\makebox[8.00mm][r]{24\rlap{°}}\makebox[7.00mm][r]{0\rlap{′}}\makebox[6.00mm][c]{\smash{=}}\makebox[8.00mm][r]{24\rlap{\textsuperscript{\textit{p}}}}\makebox[7.00mm][r]{24\rlap{′}}\makebox[7.00mm][r]{55\rlap{″}}\makebox[34.00mm][c]{\smash{pro editionis}}\makebox[8.00mm][r]{24\rlap{\textsuperscript{\textit{p}}}}\makebox[7.00mm][r]{24\rlap{′}}\makebox[7.00mm][r]{\textit{15}\rlap{\textit{″}}}}
\DL{\hspace*{44.0mm}\makebox[7.00mm][l]{\smash{sin}}\makebox[8.00mm][r]{60\rlap{°}}\makebox[7.00mm][r]{30\rlap{′}}\makebox[6.00mm][c]{\smash{=}}\makebox[8.00mm][r]{52\rlap{\textsuperscript{\textit{p}}}}\makebox[7.00mm][r]{12\rlap{′}}\makebox[7.00mm][r]{46\rlap{″}}\makebox[34.00mm][c]{\smash{»\hspace{15mm}»}}\makebox[8.00mm][r]{52\rlap{\textsuperscript{\textit{p}}}}\makebox[7.00mm][r]{\textit{13}\rlap{\textit{′}}}\makebox[7.00mm][r]{\textit{17}\rlap{\textit{″}}}}
\DL{\hspace*{44.0mm}\makebox[7.00mm][l]{\smash{sin}}\makebox[8.00mm][r]{71\rlap{°}}\makebox[7.00mm][r]{0\rlap{′}}\makebox[6.00mm][c]{\smash{=}}\makebox[8.00mm][r]{56\rlap{\textsuperscript{\textit{p}}}}\makebox[7.00mm][r]{33\rlap{′}}\makebox[7.00mm][r]{52\rlap{″}}\makebox[34.00mm][c]{\smash{»\hspace{15mm}»}}\makebox[8.00mm][r]{56\rlap{\textsuperscript{\textit{p}}}}\makebox[7.00mm][r]{\textit{43}\rlap{\textit{′}}}\makebox[7.00mm][r]{52\rlap{″.}}}
\end{LBlock}
\NHead{T11}{\textit{Ad pag. 57-58.} — \textbf{Tabulae declinationis Solis.}}{Ad pag. 57-58. \9040\024 Tabulae declinationis Solis.}

Memoratae t. I, p. 13, cap. IV.

Tabulae \Name{Ptolemaei} I, 12 (ed. Halma, t. I, p. 59) et \Name{Theonis} pro obliquitate 23° 51′ 20″ \Ln{10}supputatae; tabulas igitur \Name{Albatenii} nonnisi per calculos nostris tabulis logarithmicis institutos \Name{Schiaparelli} emendare potuit, discrepantiis 1″ aut 2″ neglectis. Logarithmis sufficit pro longitudine 1° declinationem supputare (sin \Gr{δ} = sin L sin \Gr{ε}); reliqui termini deducuntur differentias logarithmicas sinuum pro singulis gradibus perpetuo addendo primo logarithmo; cfr. \textit{notes de} M. \Name{Delambre}, apud Halma, t. I, notes p. 5–6.

\Ln{15}\textbf{\textsf{Pag. 58}}, \textit{ordines declinationis.} Tabella memoratur in fine adp. G (t. I, p. 150); de iis ordinibus cap. IV, t. I, p. 13, et etiam adnotationes meas t. I, p. 13, adn. 2, et LXXI. In codicis figura perperam voces \textit{ascensus} et \textit{descensus} inter se commutatae, qua re prope ambo latera circuli amanuensis \AR{منكوس} « invertendum » scripsit; versio Hispanica (f. 43,v.) eosdem praebet errores, et vocem \textit{mankūs} vertit « conuerso ».

\Ln{20}\textbf{\textsf{Pag. 58}}, \textit{ascensiones rectae decadum graduum et sinus correspondentes.} Memorantur adp. G, t. I, p. 150. Ascensiones ab initio Arietis numeratae, non ab initio Capricorni ut in tabulis t. II, pag. 61–64 (cfr. adnot. t. I, p. 163–64 et Addenda). In titulo tertiae columnae perperam cod. \AR{ازمان ..... المنصّفة} « tempora dimidiata » loco \AR{اوتار ..... المنصّفة} « chordae dimidiatae » seu sinus. — Tabulam ascensionum rectarum ad decades graduum, sed sinibus omissis et pro alia \Ln{25}obliquitate, \Name{Ptolemaeus} quoque II, 8 (ed. Halma, t. I, p. 103) exhibet.
\NHead{T12}{\textit{Ad pag. 59.} — \textbf{Dierum magnitudines pro diversis latitudinibus.}}{Ad pag. 59. \9040\024 Dierum magnitudines pro diversis latitudinibus.}

Cfr. cap. VIII et IX, t. I, p. 21–22.

Tabula a \Name{Schiaparelli} emendata. Incrementa dierum indicantur gradibus circuli aequinoctialis, quorum 15° horam aequinoctialem conficiunt.
\NHead{T13}{\Ln{30}\textit{Ad pag. 60.} — \textbf{Tabula umbrarum.}}{Ad pag. 60. \9040\024 Tabula umbrarum.}

Memoratur cap. X, t. I, p. 22–23

Sunt cotangentes pro radio 12 partium supputatae; tabulis logarithmicis facile potui codicis mendas sanare. Duae primae umbrae in cod. 687\textsuperscript{\textit{p}} 26′ et 663\textsuperscript{\textit{p}} (\AR{حصج} pro \AR{سمج} 343\textsuperscript{\textit{p}}) 39′; sed fortasse parvae hae minutorum discrepantiae ab ipso \Name{al-Battānī} proveniunt, qui minuta \Ln{35}illa deduxerit divisione sinuum usque ad secundas tantum radii 60 partium supputatorum.
\NHead{T14}{\textit{Ad pag. 61–64.} — \textbf{Ascensiones rectae et aequationes dierum.}}{Ad pag. 61\9040\02364. \9040\024 Ascensiones rectae et aequationes dierum.}

Tabulae memorantur cap. XIII, XXIX, XXXIV, XLII, et adp. E (ubi tabularum usus docetur), scilicet t. I, p. 28, 49, 72–73, 95, 148.

\Nal{222}Ascensiones rectae ab \textit{initio Capricorni} numerantur; ut ab initio \textit{Arietis} fiant oportet 90° ab ascensionibus tabulae demere. Cfr. t. I, p. 163–64 et Addenda. — \Name{Ptolemaeus} nonnisi ascensiones rectas decadum graduum in tabulis posuit, sicut antea monui, ad pag. 58.

Aequationum temporis tabula apud Ptolemaeum desideratur; quo modo apud \Name{Albatenium} aequatio illa intelligenda sit (semper nempe subtractiva) dictum est in adnotationibus\Ln{5} t. I, p. 221–22.
\NHead{T15}{\textit{Ad pag. 65-66.} — \textbf{Ascensiones obliquae pro singulis climatibus.}}{Ad pag. 65-66. \9040\024 Ascensiones obliquae pro singulis climatibus.}

Tabularum mentio cap. XIII et XXXV, t. I, p. 27–28, 29, 73.

Ab initio \textit{Arietis} numerantur, non a Capricorno ut ascensiones rectae. Differunt a \textit{Ptolemaicis} II, 8 (ed. Halma, t. I, p. 104–108) ad graduum decades quoque supputatis, ob diversam\Ln{10} eclipticae obliquitatem diversasque igitur climatum latitudines. — Est quaedam proportio in augmento ascensionum respondentium intervallo quadrantis horae in longitudine diei; qua re codicis mendas sanare haud difficile erat. Nonnullis locis in quibus dubitatio exstabat, calculos duxi utens tabulis Albatenianis declinationum, ascensionum rectarum, et formula
\LCenter{\Ln{15}sin \textit{m} = tg \Gr{φ} tg \Gr{δ}.}
\NHead{T16}{\textit{Ad pag. 67.} — \textbf{Ascensiones obliquae urbium Mekkah, Baghdād et Ḥarrān.}}{Ad pag. 67. \9040\024 Ascensiones obliquae urbium Mekkah, Baghd\81\001d et \9036\044arr\81\001n.}

« Tempora horaria » (\textit{azmān as-sā‘āt,} \Gr{ὡριαῖοι χρόνοι}) sunt durationes horarum temporalium indicatae gradibus circuli aequinoctialis, quorum 15° horam aequinoctialem conficiunt. — Sequens f. 183,r. codicis vacuum erat.
\NHead{T17}{\Ln{20}\textit{Ad pag. 68-71.} — \textbf{Ascensiones obliquae urbis ar-Raqqah.}}{Ad pag. 68-71. \9040\024 Ascensiones obliquae urbis ar-Raqqah.}

Tabulae cap. XIII et XXXV, t. I, p. 27–28, 29, 73, memoratae.

In titulo interpolator Arabico-Africanus addidit f. 184,r.: \AR{وهي مطالع بجاية والمرية} « et hae sunt ascensiones [urbium] Biǵāyah (Bougie) et Almeria », f. 184,v.–185,r.: \AR{وما حاذاها مشرق ومغرب} « et eius quod illis e regione respondet [in] Oriente et Occidente »; f. 185,v.: \AR{وبجاية والمرية وما حاذاها}\Ln{25} « et Biǵāyah et Almeriae et eius quod illis e regione respondet ». Cfr. quae p. 218 dixi.

\textbf{\textsf{Pag. 71}}, ult. lin., tempora horaria 30° Aquarii ponantur \AR{يج لد} 13° 34′ loco \AR{يج لج} 13° 33′ codicis et versionis.
\NHead{T18}{\textit{Ad pag. 72-77.} — \textbf{Medii motus Solis, Lunae, nodi ad calendarium Romanum.}}{Ad pag. 72-77. \9040\024 Medii motus Solis, Lunae, nodi ad calendarium Romanum.}

Tabulae cap. XXVII, XXXIII ac XXXVII, t. I, p. 42, 71, 75 memoratae.

\Ln{30}De columnarum titulis eadem sunt dicenda quae ad similes tabulas p. 19–23 iam exposui. Aera est Dhū ’l-qarnayn vel Seleucidarum, sed iuxta annum fictum a 1 \textit{ādhār} (Martii) anni \textit{praecedentis} incipientem, ne quid incommodi ex intercalatione Iuliana oriatur; cfr. t. I, p. 246. Hunc tabularum Albatenii usum ita memorat \Name{Samps Puchares} (de quo t. I, p. XXX, adn. 5), \Nal{223}loco in \textit{Catal. codd. astrol. Graecorum,} t. I, p. 88 relato: \Gr{Καὶ τὴν ἀρχὴν τοῦ χρόνου}\PrNote{1}{223}{\Gr{Χρόνος} apud Byzantinos scriptores \textit{annum} significat.} \Gr{ἐκεί}- \Gr{νου} [i. e. \Gr{Ἀλεξάνδρου τοῦ υἱοῦ Φιλίππου, οὗτος Δουλκαρνάην ὀνομάζεται}] \Gr{τινὲς ἀπὸ τοῦ ͵}ʹ \Gr{κρατοῦσι}· \Gr{τὸ ὄνομα δὲ τοῦ μηνὸς ἐκείνων Ἀδάρ, διὰ τοῦτο ὅτι ἡ ἀρχὴ τοῦ κόσμου εἰς τοῦτον τὸν μῆνα ἀνα}- \Gr{καινίζεται ἤτοι λαμβάνει ἀρχήν}. \Gr{διὰ τοῦτο καὶ ὁ Πατανῆς} [= al-Battānī] \Gr{τὴν ὁδὸν τῶν ἀστέρων εἰς} \Ln{5}\Gr{τὴν σύνταξιν αὐτοῦ ἐν τούτῳ τῷ ἔτει}\PrNote{2}{223}{\Gr{Ἔτος} est « \textit{annorum periodus} ».} \Gr{τέϑεικε, τὴν ἀρχὴν δὲ τοῦ ἔτους αὐτοῦ ἀπὸ τοῦ Ἀδὰρ ἔθηκε}.

De quantitate motus Lunae cfr. t. I, p. 225; de epocha fundamentali v. quae \Name{Schiaparelli}, t. I, p. 246 dixit.

\textbf{\textsf{Pag. 74}}. Codex \textit{subāṭ} (Februarium) dumtaxat communium annorum indicat; placuit subāṭ etiam bisextilium addere, ut p. 21 pro dhū ’l-ḥiǵǵah feceram (cfr. adn. p. 204).

\Ln{10}\textbf{\textsf{Pag. 75–76}}. Cfr. quae de aequalibus tabulis p. 22–23, in adnotationibus p. 204 dixi.

\textbf{\textsf{Pag. 77}}. Motus 20 annorum in cod. omissi, forte quia in titulis (excepto motu nodi) indicati.
\NHead{T19}{\textit{Ad pag. 78-83.} — \textbf{Aequationes Solis et Lunae, latitudo Lunae.}}{Ad pag. 78-83. \9040\024 Aequationes Solis et Lunae, latitudo Lunae.}

Tabulae aequationum cap. XXVII, XXX, XXXIII, XXXVI, XLII (t. I, p. 47, 51, 52, 53–-54,\Ln{15} 72, 75, 93) memorantur; latitudinis cap. XXXVIII ac XLIII (t. I, p. 76 et 97).

Col. II: \textit{Aequatio Solis.} — A tabula \Name{Ptolemaei} III, 5 (ed. Halma, t. I, p. 201) differt ob diversam aequationis maximae quantitatem, de qua t. I, p. 213–14 dixi. Ptolemaeus praeterea tabulae argumentum (anomaliam mediam) intervallo 6 graduum in primo et quarto quadrante, 3 graduum in secundo ac tertio, exhibet; in aequatione secundas omittit. — In tabula \Ln{20}\textit{Albateniana,} cuius argumentum per singulos gradus procedit, intervalla in aequatione Solis satis sunt regularia ut numeri codicis statim emendari possint; raro mihi opus fuit calculos ducere formula tg aequat. = $\dfrac{e_1 \sin m}{1 + e_1 \cos m}$, ubi $e_1$ est epicycli radius aut excentricitas orbitae in partibus decimalibus radii orbitae = 1, i. e. Albatenianum $\dfrac{e}{60}$. Cfr. t. I, p. 48 et 219–20.

Col. III–VI: \textit{Inaequalitas motus lunaris longitudinis.} — Nonnulla praemittenda sunt \Ln{25}ut clarius tabularum constructio et usus intelligantur.

In hypothesi Ptolemaica, quam breviter \Name{al-Battānī} cap. XXX (t. I, p. 50–54) exponit, motus lunares in plano circuli \textit{deflectentis,} seu \textit{obliqui} respectu zodiaci, fiunt. \textit{Nodi,} seu intersectiones obliqui et parecliptici, circulum pareclipticum motu retrogrado ambiunt 3 minunutorum circiter in die.

\Ln{30}Luna in circumferentia movetur \textit{epicycli}\PrNote{3}{223}{Superne in praecedentia (ab ortu ad occasum), inferne in consequentia signorum (ab occasu ad ortum).}, cuius radius 5\textsuperscript{\textit{p}} 15′ partium est qualium radius obliqui 60\textsuperscript{\textit{p}}. Si centrum epicycli circumferentiam obliqui percurreret, inaequalitas motus Lunae una esset, ut inaequalitas motus Solis. At centrum epicycli lunaris ambit circumferentiam excentrici (deferentis), qui in uno puncto, scilicet in apogeo A excentrici, circulum obliquum tangit; qua re primae inaequalitati (cuius correctio vocatur \textit{aequatio simplex}) semper \Ln{35}altera adiungitur quotiescumque centrum epicycli seu Luna ab apogeo excentrici recedat. Excentricitas est 10\textsuperscript{\textit{p}} 19′ partium qualium radius obliqui 60\textsuperscript{\textit{p}}; itaque radius excentrici 60\textsuperscript{\textit{p}} — — 10\textsuperscript{\textit{p}} 19′ = 49\textsuperscript{\textit{p}} 41′. Et quoniam apogeum excentrici particeps est motus retrogradi obliqui, centrum excentrici circellum describit circa centrum Terrae (vel zodiaci, vel parecliptici) cuius radius est ipsa excentricitas.
\LFig{\begin{tikzpicture}[x=0.07mm,y=-0.07mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\coordinate (E) at (955,678);
\coordinate (F) at (955,585);
\coordinate (Fp) at (955,771);
\coordinate (A) at (955,155);
\coordinate (P) at (955,1015);
\coordinate (M) at (656,894);
\coordinate (L) at (999,646);
\coordinate (Hup) at (847,177);
\coordinate (Hlow) at (855,970);
\draw (E) circle[radius=525];
\draw (F) circle[radius=430];
\draw (A) circle[radius=110];
\draw (P) circle[radius=110];
\draw (M) circle[radius=110];
\draw[dashed] (A) -- (955,265);
\draw (955,265) -- (955,1203);
\draw (811,10) -- (E);
\draw (Hup) -- (A);
\draw (F) -- (M);
\draw (L) -- (567,958);
\draw (F) -- (L);
\draw (Fp) -- (554,936);
\draw (E) -- (639,1097);
\draw (E) -- (827,1052);
\draw (Hlow) -- (P);
\node at (957,122) {A};
\node at (822,210) {H};
\node at (988,296) {G};
\node at (410,580) {B};
\node at (985,560) {F};
\node at (1030,632) {L};
\node at (1505,632) {D};
\node at (983,700) {E};
\node at (995,776) {F′};
\node at (780,812) {R};
\node at (660,855) {M};
\node at (994,870) {G};
\node at (525,925) {H};
\node at (558,985) {G};
\node at (752,1005) {K};
\node at (825,960) {H};
\node at (980,985) {P};
\node at (632,1140) {N};
\node at (975,1155) {S};
\node at (948,1238) {C};
\end{tikzpicture}}

\Nal{224}Praeterea apogeum epicycli distinguitur in \textit{verum} (\Gr{τὸ ἀκριβὲς ἀπόγειον}) et \textit{medium} (\Gr{τὸ} \Gr{μέσον ἀπόγειον}). Verum, seu G (in circello cuius centrum M), est epicycli punctum in quod incidit linea recta ex centro Terrae per centrum epicycli ducta; medium (seu H eiusdem circelli), a quo anomalia media numeratur, \Ln{5}epicycli punctum in quod cadit linea recta per centrum epicycli ducta ex puncto F′ lineae apsidalis excentrici, quod a centro E Terrae tanto distat quanto, in opposita parte, centrum excentrici ab eodem puncto E. Differentia\Ln{10} apogeorum veri et medii, seu arcus GH, a \Name{Ptolemaeo} \Gr{ἡ πρόσνευσις τοῦ τῆς} \Gr{σελήνης ἐπικύκλου} « adsensus epicycli Lunae » vocatur; maxima (13° 9′) in 60° et 120° elongationis Lunae a Sole, nulla in syzygiis \Ln{15}(i. e. Luna in apogeo excentrici consistente) et in quadraturis (seu Luna perigeum excentrici occupante). Ob hanc prosneusim \textit{p,} aequatio simplex Lunae non pendet, ut Solis, ab anomalia media \textit{m,} sed ab anomalia \Ln{20}correcta \textit{m} + \textit{p}; qua re, si \textit{r} vocemus radium epicycli in partibus radii obliqui 60\textsuperscript{\textit{p}} partium, aequatio simplex Lunae supputabitur formula (cfr. t. I, p. 219–20)
\LCenter{tang aequat. simplicis = $R\,\dfrac{r \sin (m + p)}{60^{p}\,R + r \cos (m + p)}$\,,}

\noindent quam nos, ponendo $r_1 = \dfrac{r}{60}$ (i. e. radium epicycli in partibus decimalibus radii obliqui = 1), \Ln{25}et radium \textit{R,} ad quem functiones trigonometricae referuntur, 1 partis, scribemus
\LCenter{tang aequat. simplicis = $\dfrac{r_1 \sin (m + p)}{1 + r_1 \cos (m + p)}$\,.}

Nunc \textit{p} supputemus. Angulus AEM seu FEM, quem linea apsidum excentrici cum linea apsidum epicycli efficit, demonstratur semper aequari duplae elongationi Lunae mediae a Sole medio, nempe 2 ({☾} — {⊙}) esse. Sit \Gr{ρ} distantia variabilis Lunae seu centri epicycli a Terra, \Ln{30}\textit{e} excentricitas in partibus quarum 60 radio obliqui tribuuntur; ut ipse \Name{al-Battānī} capite XXXIX docet, erit
\LDisp{}{$\rho = \sqrt{(60^{p} - e)^2 - \left(\dfrac{e \sin 2\,({☾} - {⊙})}{R}\right)^{2}} \pm \dfrac{e \cos 2\,({☾} - {⊙})}{R}$\,,}

\noindent vel, sumptis \textit{R} et radio obliqui = 1\textsuperscript{\textit{p}}, et excentricitate $e_1$ in eius partibus:
\LDisp{}{$\rho = \sqrt{(1 - e_1)^2 - e_1^{\,2} \sin^2 2\,({☾} - {⊙})} \pm e_1 \cos 2\,({☾} - {⊙})$.}

\Ln{35}In figura est ME = \Gr{ρ}, arcus HG = ang. HMG = ang. EMF′ = \textit{p}; considerando triangulo MEF′ (ducta perpendiculari ex F′ ad latus ME) statim deducitur
\LCenter{tang $p$ = tang $EMF'$ = $R\,\dfrac{EF' \sin F'EM}{R \times EM - EF' \cos F'EM} = R\,\dfrac{EF' \sin FEM}{R \times EM + EF' \cos FEM}$}
\LCenter{tang $p$ = $R\,\dfrac{e \sin 2\,({☾} - {⊙})}{R\rho + e \cos 2\,({☾} - {⊙})} = R\,\dfrac{\left(\dfrac{e}{\rho}\right) \sin 2\,({☾} - {⊙})}{R + \left(\dfrac{e}{\rho}\right) \cos 2\,({☾} - {⊙})}$}

\noindent \Nal{225}vel, pro \textit{e} sumpto $e_1$, $R$ = 1 facto, \Gr{ρ} in partibus decimalibus delecto ($\rho_1$):
\LCenter{tg $p = \dfrac{e_1 \sin 2\,({☾} - {⊙})}{\rho_1 + \varepsilon_1 \cos 2\,({☾} - {⊙})} = \dfrac{\left(\dfrac{e_1}{\rho_1}\right) \sin 2\,({☾} - {⊙})}{1 + \left(\dfrac{e_1}{\rho_1}\right) \cos 2\,({☾} - {⊙})}$\,.}

\noindent Ergo prosneusis \textit{p} est functio duplae elongationis. In IV columna, cuius argumentum dupla elongatio media, reperitur et ab \Name{al-Battānī} optime \textit{aequatio anomaliae} vocatur\PrNote{1}{225}{Haec prosneusis est dimidia fere pars tertiae inaequalitatis lunaris a \Name{Tychone Brahe} inventae et \textit{variationis} nomine notae; praeter quae t. I, p. 224 dixi, cfr. I. \Name{Bullialdi}, \textit{Astronomia} \textit{philolaica,} Parisiis 1645, p. 173.}.

\Ln{5}\textit{Secunda inaequalitas} ab excentrico epicyclum deferenti provenit, ob accessum centri epicycli Lunae ad Terram, dum ab apogeo excentrici recedit duplo motu elongationis Lunae a Sole; semper, ut dixi, primae inaequalitati additur extra syzygias i. e. quotiescumque centrum epicycli (seu Luna) ab apogeo excentrici divellitur. Quando Luna est in quadraturis (\Gr{διχοτομίαι}) mediis, scilicet perigeum excentrici occupat, distantia \Gr{ρ} non 60\textsuperscript{\textit{p}} sed 60\textsuperscript{\textit{p}} — 2\textit{e} = \Ln{10}= 60\textsuperscript{\textit{p}} — 20\textsuperscript{\textit{p}} 38′ = 39\textsuperscript{\textit{p}} 22′ fit; qua re \textit{r} formulae aequationis simplicis tunc ad radium 39\textsuperscript{\textit{p}} 22′ refertur, et non $\dfrac{5^{p}\,15'}{60^{p}}$ sed $\dfrac{5^{p}\,15'}{39^{p}\,22'}$ vel $\dfrac{8^{p}}{60^{p}}$ est. Calculis ita ductis, aequatio perigea Lunae invenitur 7° 40′, hoc est excedere aequationem simplicem apogeam (5° 1′) quantitate 2° 39′. Haec differentia « \textit{secunda inaequalitas} » vocatur, cuius dimidiam partem hodie astronomi Europaei \textit{evectionem} appellant; in VI columna tabulae exhibetur pro singulis anomaliae aequatae\Ln{15} gradibus.

Similiter in distantiis intermediis (cognita \Gr{ρ} ex dupla elongatione Lunae a Sole) supputatur quanto debeat aequatio simplex (vel apogea) augeri. Portiones pro singulis distantiis intermediis addendas \Name{Ptolemaeus} V, 7 (ed. Halma, t. I, p. 313–15), ut simpliciorem tabulam conderet, ad maximam differentiam 2° 39′ retulit; hoc est in tabula indicavit quota pars, \Ln{20}pro distantiis respondentibus duplae elongationi datae, sumi debeat ex secunda inaequalitate, cum haec in unitatem (1° = 60′) conversa sit. Tales \textit{sexagesimae partes proportionales} in V columna, cuius argumentum dupla elongatio media, indicantur.

Ergo operationes ad supputandam \textit{aequationem totam} seu \textit{compositam} Lunae hae sunt:

1\textsuperscript{o}. Ex tabulis mediorum motuum sumantur longitudo Lunae media, longitudo media \Ln{25}Solis, anomalia media Lunae; duplicata differentia longitudinum erit dupla elongatio media.

2\textsuperscript{o}. Cum dupla elongatione media in tabulam intrando, sumatur ex IV columna correctio anomaliae mediae, ex V fractio sexagesima; correctio addatur anomaliae in primo et quarto quadrante, subtrahatur in secundo et tertio.

3\textsuperscript{o}. Cum anomalia aequata seu correcta intrando, sumantur aequatio simplex vel apogea\Ln{30} ex III col., et « minima longinquitas » (sive correctio in perigeo afferenda aequationi apogeae) ex VI.

4\textsuperscript{o}. Sit \textit{c} correctio e VI col. sumpta, \textit{f} fractio sexagesima ex V; correctio aequationis simplicis in III col. repertae erit $\dfrac{c \times f}{60'}$. Hoc est de \textit{c} pars proportionalis ad minuta \textit{f} sumatur.

5\textsuperscript{o}. Aequatio simplex + $\dfrac{c \times f}{60'}$ = aequatio centri correcta; quae longitudini mediae \Ln{35}subtrahitur vel additur, prout longitudo minor vel maior 180 gradibus est. Proveniet \textit{longitudo vera} Lunae quaesita.

\Nal{226}Tabulae Albatenii nituntur \textit{Ptolemaica} V, 7 (ed. Halma, t. I, p. 316–17), quae inscribitur \Gr{κανόνιον τῆς καϑόλου σεληνιακῆς ἀνωμαλίας} « tabella universae inaequalitatis lunaris »; at non sine bonis mutationibus. Argumentum tabulae apud \Name{Ptolemaeum} per senos gradus in primo et quarto quadrante, per ternos in secundo et tertio, collectum, apud \Name{al-Battānī} per \Ln{5}singulos gradus procedit. — Aequationem III col. (\Gr{πλάτους καὶ μήκους προσϑαφαιρέσεις ἐπικύκλου} « prosthaphaereses latitudinis et longitudinis epicycli ») \Name{Ptolemaeus} absque secundis et rudiore modo supputavit\PrNote{1}{226}{Eadem aequationis simplicis tabula (\Gr{κανό}- \Gr{νιον τῆς πρώτης καὶ ἁπλῆς ἀνωμαλίας τῆς σελήνης}) etiam IV, 9 (ed. Halma, t. I, p. 273).}, qua re apud eum errores saepe 1′ (semel 1′ 9″) attingunt, ut e tabella apud \Name{Delambre}, \textit{Hist. de l’astron. ancienne,} t. II, p. 176 apparet\PrNote{2}{226}{In hac \Name{Delambrii} tabella haec emendentur: sub 78, 84, 114 aequationes sunt 4° \textit{48}′ 18″ (Del. 8′), 4° 55′ \textit{43}″ (Del. 39″), 4° 44′ \textit{17}″ (Del. 23″).}. Longe melius \Name{al-Battānī}, qui secundas etiam supputavit. Ut codicis mendas sanarem, logarithmis septem\Ln{10} decimalium et formula\quad tg aeq. = $\dfrac{e \sin m}{1 + \cos m}$\quad $\left(\text{ubi } e = \dfrac{5^{p}\,15'}{60^{p}}\right)$ pro numeris multiplis 6 denuo calculos institui; reliqua, praeter paucos casus in quibus logarithmos adhibui, facili interpolatione probavi. Pag. 79 tres errores emendare oportet:
\begin{LBlock}{35.0mm}{11.9mm}
\DL{\hspace*{37.0mm}\makebox[7.00mm][l]{\smash{sub}}\makebox[8.00mm][r]{35\rlap{°}}\makebox[7.00mm][r]{2\rlap{°}}\makebox[8.00mm][r]{40\rlap{′}}\makebox[8.00mm][r]{\textit{52}\rlap{\textit{″}}}\makebox[13.00mm][c]{\smash{\AR{نب}}}\makebox[9.00mm][l]{\smash{pro}}\makebox[14.00mm][l]{\smash{codicis}}\makebox[15.00mm][r]{12\rlap{″}}\makebox[14.00mm][c]{\smash{\AR{يب}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[13.00mm][l]{\smash{exacte}}\makebox[5.00mm][r]{2\rlap{°}}\makebox[7.00mm][r]{40\rlap{′}}\makebox[9.00mm][r]{52\rlap{″.6}}}
\DL{\hspace*{37.0mm}\makebox[7.00mm][l]{\smash{»}}\makebox[8.00mm][r]{36\rlap{°}}\makebox[7.00mm][r]{\smash{2}}\makebox[8.00mm][r]{\smash{\textit{44}}}\makebox[8.00mm][r]{\smash{57}}\makebox[13.00mm][c]{\smash{\AR{مد نز}}}\makebox[9.00mm][l]{\smash{»}}\makebox[14.00mm][l]{\smash{»}}\makebox[15.00mm][r]{45′ 17\rlap{″}}\makebox[14.00mm][c]{\smash{\AR{مه يز}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[13.00mm][l]{\smash{}}\makebox[5.00mm][r]{\smash{2}}\makebox[7.00mm][r]{\smash{44}}\makebox[9.00mm][r]{59\rlap{. 5}}}
\DL{\hspace*{37.0mm}\makebox[7.00mm][l]{\smash{»}}\makebox[8.00mm][r]{37\rlap{°}}\makebox[7.00mm][r]{\smash{2}}\makebox[8.00mm][r]{\smash{49}}\makebox[8.00mm][r]{\smash{\textit{2}}}\makebox[13.00mm][c]{\smash{\AR{ب}}}\makebox[9.00mm][l]{\smash{»}}\makebox[14.00mm][l]{\smash{»}}\makebox[15.00mm][r]{42\rlap{″}}\makebox[14.00mm][c]{\smash{\AR{مب}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[13.00mm][l]{\smash{}}\makebox[5.00mm][r]{\smash{2}}\makebox[7.00mm][r]{\smash{49}}\makebox[9.00mm][r]{\smash{4}}}
\end{LBlock}

\noindent Saepe secundae etiam apud \Name{al-Battānī} cum numeris per logarithmos repertis ad amussim congruunt; interdum discrepantiae 1″, 2″, 3″ occurrunt, perraro maiores (5° 0′ 57″ pro 5° 1′ 9″ sub 96°; 4° 53′ 30″ pro 4° 53′ 19″ sub 108°; 4° 52′ 10″ pro 4° 52′ 3″ sub 109°; 4° 44′ 6″ pro 4° 44′ 17″ sub 114°).

\Ln{20}In IV col. (\Gr{ἐκκέντρου προσϑαφαιρέσεις ἀπογείου} « prosthaphaereses apogei excentrici ») \Name{al-Battānī} numeros Ptolemaicos omnes recepit (tantum sub 108 Ptol. 13° 3′, Alb. 13° 2′), et reliquos interpolatione deduxit. « Cette colonne n’est juste qu’à une ou deux minutes près, ce qui est suffisant », affirmat \Name{Delambre} (apud Halma, notes, I, 36). — Cod. in his tabulis Lunae \AR{الحصة} \textit{al-ḥiṣṣah} semper pro \AR{الحاصة} \textit{al-ḥāṣṣah} exhibet; sed \AR{الحاصة} restituere non dubitavi, \Ln{25}ut al-Battānī in reliquis tabulis et in capitibus habet. Error ab amanuensi provenit, qui usum quorundam scriptorum \textit{Arabo-Africanorum} secutus est. Ex hoc usu Arabum occidentalium, per versiones \Name{Gherardi Cremonensis} et \textit{Tabulas Alphonsinas,} apud multos nostrates XVII saeculi etiam voces \textit{Argumentum verum, Argumentum medium, Aequatio argumenti} pro anomalia vera, anomalia media, aequatione anomaliae (Lunae) irrepserunt; cfr. \Ln{30}definitiones apud I. B. \Name{Riccioli}, \textit{Almagestum Novum,} Bononiae 1651, t. I, p. 259.

In V col. (\Gr{διάφορα ἑξηκοστῶν} « differentiae partium sexagesimarum ») secundas omittit, quas \Name{Ptolemaeus} habet.

In VI col. (\Gr{ἐπικύκλου διάφορα} « differentiae epicycli ») est quantitas qua aequatio perigea apogeam excedit. \Name{Al-Battānī} numeros \Name{Ptolemaei} recepit\PrNote{3}{226}{Interdum ± 1′ discrepantiae, quam manifeste Albatenius ipse voluit; maxima quantitas 2° 40′ pro Ptolemaei 2° 39′.}; reliquos interpolavit. De \Ln{35}Ptolemaicis ita \Name{Delambre}, \textit{Astr. ancienne} II, 200 iudicat: « J’en ai calculé quelques exemples qui m’ont prouvé que les quantités (équat. périgée–équat. apogée) ou différences de \Nal{227}l’épicycle ne sont quelquefois exactes qu’à 2′ près. Plus souvent l’erreur est de 1′ ou moindre encore ».

Col. VII: \textit{Latitudo Lunae.} — Tabula \Name{Ptolemaei} quoque est cum tabula inaequalitatum lunarium collecta, qua re apud eum argumentum (motus latitudinis) non per singulos \Ln{5}sed per senos aut ternos gradus procedit. \Name{Ptolemaeus} praeterea secunda omittit; argumentum autem a \textit{limite boreali} (\Gr{βόρειον πέρας}) numerat, non a nodo ascendenti, qua re in argumento 0° Ptol. = 90° Albatenii (cfr. t. I, p. 250–51). — Tabulam suam \Name{al-Battānī} formula\quad sin lat. = $\dfrac{\text{sin argum. lat.} \times \text{sin maximae latit.}}{R}$\quad supputavit; eandem tabulis logarithmicis \Name{Schiaparelli} probavit.
\NHead{T20}{\Ln{10}\textit{Ad pag. 84–87.} — \textbf{Syzygiae mediae ad annos mensesque Romanos.}}{Ad pag. 84\9040\02387. \9040\024 Syzygiae mediae ad annos mensesque Romanos.}

Tabulae t. I, p. 92, cap. XLII memoratae.

Antea, p. 29–32, syzygias medias ad annos vagos seu Aegyptios exhibuerat, nunc ad annos Romanos seu Iulianos aerae Dhū ’l-qarnayn constituit. Sed non est obliviscendum quod antea p. 222–23 et t. I, p. 246 dixi, in tabulis suis al-Battānī \textit{ficto anno} Romano uti, cuius \Ln{15}initium 1 ādhār (Martii) anni \textit{chronologici iam incepti;} ergo menses a Septembri ad Februarium absolutum pertinent in tabulis ad anteriorem annum, sicut ex hoc conspectu patebit:
\begin{LBlock}{29.0mm}{49.4mm}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{}}\makebox[18.00mm][c]{\smash{}}\makebox[26.60mm][c]{\smash{{\fontsize{6.9}{9}\selectfont in communi}}}\makebox[36.00mm][r]{\smash{}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{}}\makebox[18.00mm][c]{\smash{{\fontsize{6.9}{9}\selectfont in tabulis}}}\makebox[26.60mm][c]{\smash{{\fontsize{6.9}{9}\selectfont \Name{computatione}}}}\makebox[36.00mm][r]{\smash{{\fontsize{6.9}{9}\selectfont anni Christi}}}}
\par\vspace{4mm}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{September}}\makebox[18.00mm][c]{\smash{1190}}\makebox[26.60mm][r]{\smash{init. 1191}}\makebox[36.00mm][r]{\smash{879}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{October}}\makebox[18.00mm][c]{\smash{1190}}\makebox[26.60mm][r]{\smash{1191}}\makebox[36.00mm][r]{\smash{879}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{November}}\makebox[18.00mm][c]{\smash{1190}}\makebox[26.60mm][r]{\smash{1191}}\makebox[36.00mm][r]{\smash{879}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{December}}\makebox[18.00mm][c]{\smash{1190}}\makebox[26.60mm][r]{\smash{1191}}\makebox[36.00mm][r]{\smash{879}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Ianuarius}}\makebox[18.00mm][c]{\smash{1190}}\makebox[26.60mm][r]{\smash{1191}}\makebox[36.00mm][r]{\smash{init. 880}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Februarius}}\makebox[18.00mm][c]{\smash{1190}}\makebox[26.60mm][r]{\smash{1191}}\makebox[36.00mm][r]{\smash{880}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{56.00mm}\smash{\raisebox{1.5pt}{$\underbrace{\hspace{44.60mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Martius}}\makebox[44.60mm][c]{\smash{1191}}\makebox[36.00mm][r]{\smash{880}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Aprilis}}\makebox[44.60mm][c]{\smash{1191}}\makebox[36.00mm][r]{\smash{880}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Maius}}\makebox[44.60mm][c]{\smash{1191}}\makebox[36.00mm][r]{\smash{880}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Iunius}}\makebox[44.60mm][c]{\smash{1191}}\makebox[36.00mm][r]{\smash{880}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Iulius}}\makebox[44.60mm][c]{\smash{1191}}\makebox[36.00mm][r]{\smash{880}}}
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{Augustus}}\makebox[44.60mm][c]{\smash{1191}}\makebox[36.00mm][r]{\smash{880}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{56.00mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{44.60mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\DL{\hspace*{31.0mm}\makebox[25.00mm][l]{\smash{September}}\makebox[18.00mm][c]{\smash{1191}}\makebox[26.60mm][r]{\smash{init. 1192}}\makebox[36.00mm][r]{\smash{880}}}
\end{LBlock}

Unde elucet cur t. I, p. 92 praecipiat currentem annum non supputandum esse nisi Februario iam elapso, et cur in tabula annorum singulorum t. II, p. 86, bisextiles faciat qui per 4 exacte possint dividi, quod in communi chronologia pro annis Dhū ’l-qarnayn vel Seleucidarum\PrNote{1}{227}{Cum a 1 Sept. aut a 1 Oct. anni huius aerae ordiantur, bisextiles sunt qui, per 4 divisi, residuum 3 relinquunt.}\Ln{35} falsum est.

\Nal{228}Cum tabulis p. 29–32 optime concordant. Dies 1 thōth 1012, iuxta annos vagos, cadit in diem 1 ādhār 1011 (seu 1 Martii 700 Chr.), iuxta annos Romanos tabularum \Name{Albatenii} p. 84–87; tunc primum medium novilunium ita eruitur:
\begin{LBlock}{6.0mm}{6.1mm}
\DL{\mbox{}\rlap{\hspace*{49.00mm}\smash{\makebox[0pt][c]{e tabulis p. 29–32}}}\rlap{\hspace*{140.40mm}\smash{\makebox[0pt][c]{e tabulis p. 84–87}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{8.00mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{81.30mm}}$}}}\rlap{\hspace*{98.90mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{81.00mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\DL{\hspace*{8.0mm}\makebox[12.00mm][r]{\smash{990}}\makebox[2.50mm][l]{\smash{}}\makebox[40.00mm][l]{\smash{annis vagis ab aera}}\makebox[10.10mm][r]{22\rlap{\textsuperscript{\textit{d}}}}\makebox[9.00mm][r]{6\rlap{′}}\makebox[7.70mm][r]{23\rlap{″}}\makebox[9.60mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{999}}\makebox[1.50mm][l]{\smash{}}\makebox[43.40mm][l]{\smash{annis Romanis ab aera}}\makebox[10.10mm][r]{7\rlap{\textsuperscript{\textit{d}}}}\makebox[6.80mm][r]{22\rlap{′}}\makebox[7.20mm][r]{9\rlap{″}}}
\DL{\hspace*{8.0mm}\makebox[12.00mm][r]{\smash{22}}\makebox[2.50mm][l]{\smash{}}\makebox[40.00mm][l]{\smash{annis vagis}}\makebox[10.10mm][r]{\smash{2}}\makebox[9.00mm][r]{\smash{19}}\makebox[7.70mm][r]{\smash{18}}\makebox[9.60mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{12}}\makebox[1.50mm][l]{\smash{}}\makebox[43.40mm][l]{\smash{annis Romanis}}\makebox[10.10mm][r]{\smash{17}}\makebox[6.80mm][r]{\smash{3}}\makebox[7.20mm][r]{\smash{31}}}
\par\nointerlineskip\vspace{1pt}\noindent\hspace*{8.0mm}\rule{12.0mm}{.4pt}\rule{2.5mm}{.4pt}\rule{40.0mm}{.4pt}\rule{10.1mm}{.4pt}\rule{9.0mm}{.4pt}\rule{7.7mm}{.4pt}\hspace{9.6mm}\rule{12.0mm}{.4pt}\rule{1.5mm}{.4pt}\rule{43.4mm}{.4pt}\rule{10.1mm}{.4pt}\rule{6.8mm}{.4pt}\rule{7.2mm}{.4pt}\par\nointerlineskip\vspace{2pt}
\DL{\hspace*{8.0mm}\makebox[12.00mm][r]{\smash{1012}}\makebox[2.50mm][l]{\smash{}}\makebox[40.00mm][l]{\smash{annis vagis ab aera}}\makebox[10.10mm][r]{24\rlap{\textsuperscript{\textit{d}}}}\makebox[9.00mm][r]{25\rlap{′}}\makebox[7.70mm][r]{41\rlap{″}}\makebox[9.60mm][l]{\smash{}}\makebox[12.00mm][r]{\smash{1011}}\makebox[1.50mm][l]{\smash{}}\makebox[43.40mm][l]{\smash{annis Romanis ab aera}}\makebox[10.10mm][r]{24\rlap{\textsuperscript{\textit{d}}}}\makebox[6.80mm][r]{25\rlap{′}}\makebox[7.20mm][r]{40\rlap{″}}}
\end{LBlock}

At parvae discrepantiae inveniuntur ab elementis \textit{tabularum mediorum motuum.} Ex his enim elicitur: \Ln{10}pro \textit{1 ādhār 1191} (= 1 Martii 880 Chr.):
\begin{LBlock}{6.0mm}{6.1mm}
\DL{\mbox{}\rlap{\hspace*{28.90mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{60.90mm}\smash{\rlap{342° 48′ 50″}}}\rlap{\hspace*{88.80mm}\smash{\rlap{seu}}}\rlap{\hspace*{98.70mm}\smash{\rlap{360°}}}\rlap{\hspace*{109.50mm}\smash{\rlap{—}}}\rlap{\hspace*{121.30mm}\smash{\llap{17}\rlap{°}}}\rlap{\hspace*{129.40mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{137.50mm}\smash{\llap{10}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{28.90mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{121.30mm}\smash{\llap{165}}}\rlap{\hspace*{129.40mm}\smash{\llap{40}}}\rlap{\hspace*{137.50mm}\smash{\llap{17}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{113.20mm}\rule{24.80mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{59.50mm}\smash{\rlap{elongatio media {☾} — {⊙}}}}\rlap{\hspace*{121.30mm}\smash{\llap{182}\rlap{°}}}\rlap{\hspace*{129.40mm}\smash{\llap{51}\rlap{′}}}\rlap{\hspace*{137.50mm}\smash{\llap{27}\rlap{″}}}\rlap{\hspace*{140.60mm}\smash{\rlap{= 658287″.}}}}
\end{LBlock}

\noindent Motus medius synodicus diurnus Lunae apud Ptolemaeum et al-Battānī est 12° 11′ 26″.67 = \Ln{15}= 43886″.67; ergo\quad $\dfrac{658287''}{43886''.67}$ = 14\textsuperscript{\textit{d}} 59′ 58″.9\quad sunt intervallum temporis inter 1 ādhār 1191 et novilunium seu coniunctionem mediam anteriorem. Hoc intervallum de lunatione integra dematur:
\begin{LBlock}{6.0mm}{6.1mm}
\DL{\mbox{}\rlap{\hspace*{89.70mm}\smash{\llap{29}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{97.40mm}\smash{\llap{31}\rlap{′}}}\rlap{\hspace*{105.00mm}\smash{\llap{50}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{89.70mm}\smash{\llap{14}}}\rlap{\hspace*{97.40mm}\smash{\llap{59}}}\rlap{\hspace*{105.00mm}\smash{\llap{59}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{83.80mm}\rule{22.60mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{89.70mm}\smash{\llap{14}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{97.40mm}\smash{\llap{31}\rlap{′}}}\rlap{\hspace*{105.00mm}\smash{\llap{51}\rlap{″}}}}
\end{LBlock}

\noindent quod est temporis momentum mensis ādhār in quod prima media coniunctio ficti anni 1191 cadet. — Tabula \Name{Albatenii} p. 84: 14\textsuperscript{\textit{d}} 31′ \textit{49″}; differentia — 2″ = — 48\textsuperscript{\textit{s}}. \textit{Pro 1 ādhār 1215} (= 1 Martii 904 Chr.):
\begin{LBlock}{6.0mm}{6.1mm}
\DL{\mbox{}\rlap{\hspace*{29.30mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{60.40mm}\smash{\rlap{343° 2′ 14″}}}\rlap{\hspace*{86.10mm}\smash{\rlap{seu}}}\rlap{\hspace*{94.70mm}\smash{\rlap{360°}}}\rlap{\hspace*{105.50mm}\smash{\rlap{—}}}\rlap{\hspace*{119.50mm}\smash{\llap{16}\rlap{°}}}\rlap{\hspace*{127.10mm}\smash{\llap{57}\rlap{′}}}\rlap{\hspace*{134.80mm}\smash{\llap{46}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{29.30mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{119.50mm}\smash{\llap{109}}}\rlap{\hspace*{127.10mm}\smash{\llap{58}}}\rlap{\hspace*{134.80mm}\smash{\llap{57}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{111.80mm}\rule{24.00mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{57.70mm}\smash{\rlap{media elongatio {☾} — {⊙}}}}\rlap{\hspace*{119.50mm}\smash{\llap{126}\rlap{°}}}\rlap{\hspace*{127.10mm}\smash{\llap{56}\rlap{′}}}\rlap{\hspace*{134.80mm}\smash{\llap{43}\rlap{″}}}\rlap{\hspace*{138.40mm}\smash{\rlap{= 457003″.}}}}
\DL{\mbox{}\rlap{\hspace*{23.40mm}\smash{\raisebox{-.55\baselineskip}{\rlap{$\dfrac{457003''}{43886''.67}$ = 10\textsuperscript{\textit{d}} 24′ 47″.7}}}}\rlap{\hspace*{105.00mm}\smash{\llap{29}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{113.20mm}\smash{\llap{31}\rlap{′}}}\rlap{\hspace*{120.80mm}\smash{\llap{50}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{105.00mm}\smash{\llap{10}}}\rlap{\hspace*{113.20mm}\smash{\llap{24}}}\rlap{\hspace*{120.80mm}\smash{\llap{48}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{99.20mm}\rule{22.40mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{105.00mm}\smash{\llap{19}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{113.20mm}\smash{\llap{7}\rlap{′}}}\rlap{\hspace*{120.80mm}\smash{\llap{2}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{59.10mm}\smash{\rlap{Albatenius p. 84:}}}\rlap{\hspace*{105.00mm}\smash{\llap{19}}}\rlap{\hspace*{113.20mm}\smash{\llap{7}}}\rlap{\hspace*{120.80mm}\smash{\llap{0}}}\rlap{\hspace*{124.00mm}\smash{\rlap{; diff. — 2″ = — 48\textsuperscript{\textit{s}}.}}}}
\end{LBlock}

\noindent \textit{Pro 1 ādhār 1239} (= 1 Martii 928 Chr.):
\begin{LBlock}{6.0mm}{4.0mm}
\DL{\mbox{}\rlap{\hspace*{29.30mm}\smash{\rlap{long. media {⊙}}}}\rlap{\hspace*{60.90mm}\smash{\rlap{343° 15′ 38″}}}\rlap{\hspace*{88.40mm}\smash{\rlap{seu}}}\rlap{\hspace*{97.40mm}\smash{\rlap{360°}}}\rlap{\hspace*{107.70mm}\smash{\rlap{—}}}\rlap{\hspace*{119.50mm}\smash{\llap{16}\rlap{°}}}\rlap{\hspace*{127.10mm}\smash{\llap{44}\rlap{′}}}\rlap{\hspace*{135.30mm}\smash{\llap{22}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{29.30mm}\smash{\rlap{long. media {☾}}}}\rlap{\hspace*{119.50mm}\smash{\llap{54}}}\rlap{\hspace*{127.10mm}\smash{\llap{17}}}\rlap{\hspace*{135.30mm}\smash{\llap{36}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{112.30mm}\rule{24.70mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{60.00mm}\smash{\rlap{media elongatio {☾} — {⊙}}}}\rlap{\hspace*{119.50mm}\smash{\llap{71}\rlap{°}}}\rlap{\hspace*{127.10mm}\smash{\llap{1}\rlap{′}}}\rlap{\hspace*{135.30mm}\smash{\llap{58}\rlap{″}}}\rlap{\hspace*{139.30mm}\smash{\rlap{= 255718″.}}}}
\DL{\mbox{}\rlap{\hspace*{23.40mm}\smash{\raisebox{-.55\baselineskip}{\rlap{$\dfrac{255718''}{43886''.67}$ = 5\textsuperscript{\textit{d}} 49′ 36″.4}}}}\rlap{\hspace*{105.00mm}\smash{\llap{29}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{113.20mm}\smash{\llap{31}\rlap{′}}}\rlap{\hspace*{120.80mm}\smash{\llap{50}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{105.00mm}\smash{\llap{5}}}\rlap{\hspace*{113.20mm}\smash{\llap{49}}}\rlap{\hspace*{120.80mm}\smash{\llap{36}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{99.20mm}\rule{22.40mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{105.00mm}\smash{\llap{23°}}}\rlap{\hspace*{113.20mm}\smash{\llap{42}\rlap{′}}}\rlap{\hspace*{120.80mm}\smash{\llap{14}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{59.10mm}\smash{\rlap{Albatenius p. 84:}}}\rlap{\hspace*{105.00mm}\smash{\llap{23}}}\rlap{\hspace*{113.20mm}\smash{\llap{42}}}\rlap{\hspace*{120.80mm}\smash{\llap{11}}}\rlap{\hspace*{124.00mm}\smash{\rlap{; diff. — 3″ = — 1\textsuperscript{\textit{m}} 12\textsuperscript{\textit{s}}.}}}}
\end{LBlock}

\Nal{229}Item numeri \textit{reliquarum columnarum} pro annis collectis discrepant ab iis qui tabulis mediorum motuum deducuntur. Nam\PrNote{1}{229}{Tabulae mediorum motuum non praebent motum latitudinis Lunae sed motum nodi retrogradum; cui si motus longitudinis addatur, exibit motus latitudinis (\Gr{ἡ κατὰ πλάτος κίνησις}). Manifeste autem in coniunctionibus longitudo Lunae a longitudine Solis non differt.} \textit{pro 1191 ādhār} 14\textsuperscript{\textit{d}} 31′ 49″ = 14\textsuperscript{\textit{d}} 12\textsuperscript{\textit{h}} 43\textsuperscript{\textit{m}} 36\textsuperscript{\textit{s}}:
\begin{LBlock}{17.7mm}{18.4mm}
\DL{\mbox{}\rlap{\hspace*{73.80mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Long. media {⊙}}}}}\rlap{\hspace*{113.30mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Anom. media {☾}}}}}\rlap{\hspace*{153.10mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Motus latit. {☾}}}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{59.30mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{28.50mm}}$}}}\rlap{\hspace*{99.40mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{28.00mm}}$}}}\rlap{\hspace*{138.80mm}\smash{\raisebox{-5.5pt}{$\overbrace{\hspace{28.10mm}}$}}}\par\nointerlineskip\vspace{4pt}\prevdepth=\dp\strutbox
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{1191}}}\rlap{\hspace*{32.30mm}\smash{\rlap{ab aera}}}\rlap{\hspace*{69.20mm}\smash{\llap{342}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{48}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{50}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{108}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{20}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{0}\rlap{″.}}}\rlap{\hspace*{146.50mm}\smash{\llap{176}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{23}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{0}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{14}}}\rlap{\hspace*{32.30mm}\smash{\rlap{diebus}}}\rlap{\hspace*{69.20mm}\smash{\llap{13}}}\rlap{\hspace*{77.10mm}\smash{\llap{47}}}\rlap{\hspace*{84.60mm}\smash{\llap{56}}}\rlap{\hspace*{106.10mm}\smash{\llap{182}}}\rlap{\hspace*{114.20mm}\smash{\llap{54}}}\rlap{\hspace*{121.50mm}\smash{\llap{35}}}\rlap{\hspace*{146.50mm}\smash{\llap{0}}}\rlap{\hspace*{154.80mm}\smash{\llap{44}}}\rlap{\hspace*{162.30mm}\smash{\llap{29}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{12}}}\rlap{\hspace*{32.30mm}\smash{\rlap{horis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{29}}}\rlap{\hspace*{84.60mm}\smash{\llap{34}}}\rlap{\hspace*{106.10mm}\smash{\llap{6}}}\rlap{\hspace*{114.20mm}\smash{\llap{31}}}\rlap{\hspace*{121.50mm}\smash{\llap{57}}}\rlap{\hspace*{146.50mm}\smash{\llap{0}}}\rlap{\hspace*{154.80mm}\smash{\llap{1}}}\rlap{\hspace*{162.30mm}\smash{\llap{35}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{43}\rlap{.5}}}\rlap{\hspace*{35.40mm}\smash{\rlap{minutis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{1}}}\rlap{\hspace*{84.60mm}\smash{\llap{47}}}\rlap{\hspace*{106.10mm}\smash{\llap{0}}}\rlap{\hspace*{114.20mm}\smash{\llap{23}}}\rlap{\hspace*{121.50mm}\smash{\llap{40}\rlap{. 7}}}\rlap{\hspace*{146.50mm}\smash{\llap{0}}}\rlap{\hspace*{154.80mm}\smash{\llap{0}}}\rlap{\hspace*{162.30mm}\smash{\llap{5}\rlap{. 6}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{59.30mm}\rule{28.50mm}{.4pt}}\rlap{\hspace*{99.40mm}\rule{28.00mm}{.4pt}}\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{69.20mm}\smash{\llap{357}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{8}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{7}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{298}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{10}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{12}\rlap{.″7}}}\rlap{\hspace*{146.50mm}\smash{\llap{177}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{9}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{9}\rlap{″.6}}}}
\DL{\mbox{}\rlap{\hspace*{132.90mm}\smash{\rlap{+}}}\rlap{\hspace*{146.50mm}\smash{\llap{357}}}\rlap{\hspace*{154.80mm}\smash{\llap{8}}}\rlap{\hspace*{162.30mm}\smash{\llap{7}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{146.50mm}\smash{\llap{174}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{17}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{16}\rlap{″.6}}}}
\DL{\mbox{}\rlap{\hspace*{20.30mm}\smash{\rlap{al-Battānī}}}\rlap{\hspace*{69.20mm}\smash{\llap{357}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{7}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{39}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{298}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{3}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{41}\rlap{″}}}\rlap{\hspace*{146.50mm}\smash{\llap{174}}}\rlap{\hspace*{154.80mm}\smash{\llap{17}}}\rlap{\hspace*{162.30mm}\smash{\llap{21}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{59.30mm}\rule{28.50mm}{.4pt}}\rlap{\hspace*{99.40mm}\rule{28.00mm}{.4pt}}\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{39.20mm}\smash{\rlap{differentia}}}\rlap{\hspace*{84.60mm}\smash{\llap{— 28}\rlap{″}}}\rlap{\hspace*{114.20mm}\smash{\llap{— 6}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{32}\rlap{″}}}\rlap{\hspace*{162.30mm}\smash{\llap{+ 4}\rlap{″}}}}
\end{LBlock}

\noindent \textit{Pro 1215 ādhār} 19\textsuperscript{\textit{d}} 7′ 0″ = 19\textsuperscript{\textit{d}} 2\textsuperscript{\textit{h}} 48\textsuperscript{\textit{m}}:
\begin{LBlock}{18.3mm}{19.1mm}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{1211}}}\rlap{\hspace*{32.30mm}\smash{\rlap{ab aera}}}\rlap{\hspace*{69.20mm}\smash{\llap{343}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{0}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{0}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{148}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{1}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{59}\rlap{″}}}\rlap{\hspace*{146.50mm}\smash{\llap{203}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{23}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{4}}}\rlap{\hspace*{32.30mm}\smash{\rlap{annis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{2}}}\rlap{\hspace*{84.60mm}\smash{\llap{14}}}\rlap{\hspace*{106.10mm}\smash{\llap{7}}}\rlap{\hspace*{114.20mm}\smash{\llap{56}}}\rlap{\hspace*{121.50mm}\smash{\llap{23}}}\rlap{\hspace*{146.50mm}\smash{\llap{77}}}\rlap{\hspace*{154.80mm}\smash{\llap{21}}}\rlap{\hspace*{162.30mm}\smash{\llap{41}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{19}}}\rlap{\hspace*{32.30mm}\smash{\rlap{diebus}}}\rlap{\hspace*{69.20mm}\smash{\llap{18}}}\rlap{\hspace*{77.10mm}\smash{\llap{43}}}\rlap{\hspace*{84.60mm}\smash{\llap{38}}}\rlap{\hspace*{106.10mm}\smash{\llap{248}}}\rlap{\hspace*{114.20mm}\smash{\llap{14}}}\rlap{\hspace*{121.50mm}\smash{\llap{5}}}\rlap{\hspace*{146.50mm}\smash{\llap{1}}}\rlap{\hspace*{154.80mm}\smash{\llap{0}}}\rlap{\hspace*{162.30mm}\smash{\llap{23}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{2}}}\rlap{\hspace*{32.30mm}\smash{\rlap{horis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{4}}}\rlap{\hspace*{84.60mm}\smash{\llap{56}}}\rlap{\hspace*{106.10mm}\smash{\llap{1}}}\rlap{\hspace*{114.20mm}\smash{\llap{5}}}\rlap{\hspace*{121.50mm}\smash{\llap{19}}}\rlap{\hspace*{146.50mm}\smash{\llap{0}}}\rlap{\hspace*{154.80mm}\smash{\llap{0}}}\rlap{\hspace*{162.30mm}\smash{\llap{16}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{48}}}\rlap{\hspace*{32.30mm}\smash{\rlap{minutis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{1}}}\rlap{\hspace*{84.60mm}\smash{\llap{58}}}\rlap{\hspace*{106.10mm}\smash{\llap{0}}}\rlap{\hspace*{114.20mm}\smash{\llap{26}}}\rlap{\hspace*{121.50mm}\smash{\llap{7}\rlap{. 7}}}\rlap{\hspace*{146.50mm}\smash{\llap{0}}}\rlap{\hspace*{154.80mm}\smash{\llap{0}}}\rlap{\hspace*{162.30mm}\smash{\llap{6}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{59.30mm}\rule{28.50mm}{.4pt}}\rlap{\hspace*{99.40mm}\rule{28.00mm}{.4pt}}\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{69.20mm}\smash{\llap{1}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{52}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{46}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{45}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{43}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{54}\rlap{″}}}\rlap{\hspace*{146.50mm}\smash{\llap{281}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{33}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{49}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{132.90mm}\smash{\rlap{+}}}\rlap{\hspace*{146.50mm}\smash{\llap{1}}}\rlap{\hspace*{154.80mm}\smash{\llap{52}}}\rlap{\hspace*{162.30mm}\smash{\llap{46}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{146.50mm}\smash{\llap{283}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{26}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{35}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{20.30mm}\smash{\rlap{al-Battānī}}}\rlap{\hspace*{69.20mm}\smash{\llap{1}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{52}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{17}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{45}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{37}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{24}\rlap{″}}}\rlap{\hspace*{146.50mm}\smash{\llap{283}}}\rlap{\hspace*{154.80mm}\smash{\llap{26}}}\rlap{\hspace*{162.30mm}\smash{\llap{38}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{59.30mm}\rule{28.50mm}{.4pt}}\rlap{\hspace*{99.40mm}\rule{28.00mm}{.4pt}}\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{39.20mm}\smash{\rlap{differentia}}}\rlap{\hspace*{84.60mm}\smash{\llap{— 29}\rlap{″}}}\rlap{\hspace*{114.20mm}\smash{\llap{— 6}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{30}\rlap{″}}}\rlap{\hspace*{162.30mm}\smash{\llap{+ 3}\rlap{″}}}}
\end{LBlock}

\noindent \Ln{25}\textit{Pro 1239 ādhār} 23\textsuperscript{\textit{d}} 42′ 11″ = 23\textsuperscript{\textit{d}} 16\textsuperscript{\textit{h}} 52\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}}:
\begin{LBlock}{17.7mm}{19.1mm}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{1231}}}\rlap{\hspace*{32.30mm}\smash{\rlap{ab aera}}}\rlap{\hspace*{69.20mm}\smash{\llap{343}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{10}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{187}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{43}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{58}\rlap{″}}}\rlap{\hspace*{146.50mm}\smash{\llap{229}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{59}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{47}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{8}}}\rlap{\hspace*{32.30mm}\smash{\rlap{annis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{4}}}\rlap{\hspace*{84.60mm}\smash{\llap{28}}}\rlap{\hspace*{106.10mm}\smash{\llap{15}}}\rlap{\hspace*{114.20mm}\smash{\llap{52}}}\rlap{\hspace*{121.50mm}\smash{\llap{48}}}\rlap{\hspace*{146.50mm}\smash{\llap{154}}}\rlap{\hspace*{154.80mm}\smash{\llap{43}}}\rlap{\hspace*{162.30mm}\smash{\llap{21}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{23}}}\rlap{\hspace*{32.30mm}\smash{\rlap{diebus}}}\rlap{\hspace*{69.20mm}\smash{\llap{22}}}\rlap{\hspace*{77.10mm}\smash{\llap{40}}}\rlap{\hspace*{84.60mm}\smash{\llap{11}}}\rlap{\hspace*{106.10mm}\smash{\llap{300}}}\rlap{\hspace*{114.20mm}\smash{\llap{29}}}\rlap{\hspace*{121.50mm}\smash{\llap{41}}}\rlap{\hspace*{146.50mm}\smash{\llap{1}}}\rlap{\hspace*{154.80mm}\smash{\llap{13}}}\rlap{\hspace*{162.30mm}\smash{\llap{5}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{16}}}\rlap{\hspace*{32.30mm}\smash{\rlap{horis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{39}}}\rlap{\hspace*{84.60mm}\smash{\llap{25}}}\rlap{\hspace*{106.10mm}\smash{\llap{8}}}\rlap{\hspace*{114.20mm}\smash{\llap{42}}}\rlap{\hspace*{121.50mm}\smash{\llap{36}}}\rlap{\hspace*{146.50mm}\smash{\llap{0}}}\rlap{\hspace*{154.80mm}\smash{\llap{2}}}\rlap{\hspace*{162.30mm}\smash{\llap{7}}}}
\DL{\mbox{}\rlap{\hspace*{30.10mm}\smash{\llap{52}\rlap{.5}}}\rlap{\hspace*{35.60mm}\smash{\rlap{minutis}}}\rlap{\hspace*{69.20mm}\smash{\llap{0}}}\rlap{\hspace*{77.10mm}\smash{\llap{2}}}\rlap{\hspace*{84.60mm}\smash{\llap{9}}}\rlap{\hspace*{106.10mm}\smash{\llap{0}}}\rlap{\hspace*{114.20mm}\smash{\llap{28}}}\rlap{\hspace*{121.50mm}\smash{\llap{34}\rlap{. 6}}}\rlap{\hspace*{146.50mm}\smash{\llap{0}}}\rlap{\hspace*{154.80mm}\smash{\llap{0}}}\rlap{\hspace*{162.30mm}\smash{\llap{6}\rlap{. 8}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{59.30mm}\rule{28.50mm}{.4pt}}\rlap{\hspace*{99.40mm}\rule{28.00mm}{.4pt}}\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{69.20mm}\smash{\llap{6}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{37}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{23}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{153}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{17}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{38}\rlap{″}}}\rlap{\hspace*{146.50mm}\smash{\llap{25}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{58}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{27}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{132.90mm}\smash{\rlap{+}}}\rlap{\hspace*{146.50mm}\smash{\llap{6}}}\rlap{\hspace*{154.80mm}\smash{\llap{37}}}\rlap{\hspace*{162.30mm}\smash{\llap{23}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{146.50mm}\smash{\llap{32}\rlap{°}}}\rlap{\hspace*{154.80mm}\smash{\llap{35}\rlap{′}}}\rlap{\hspace*{162.30mm}\smash{\llap{50}\rlap{″}}}}
\DL{\mbox{}\rlap{\hspace*{20.30mm}\smash{\rlap{al-Battānī}}}\rlap{\hspace*{69.20mm}\smash{\llap{6}\rlap{°}}}\rlap{\hspace*{77.10mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{84.60mm}\smash{\llap{55}\rlap{″}}}\rlap{\hspace*{106.10mm}\smash{\llap{153}\rlap{°}}}\rlap{\hspace*{114.20mm}\smash{\llap{11}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{7}\rlap{″}}}\rlap{\hspace*{146.50mm}\smash{\llap{32}}}\rlap{\hspace*{154.80mm}\smash{\llap{35}}}\rlap{\hspace*{162.30mm}\smash{\llap{56}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{59.30mm}\rule{28.50mm}{.4pt}}\rlap{\hspace*{99.40mm}\rule{28.00mm}{.4pt}}\rlap{\hspace*{138.80mm}\rule{28.10mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{39.20mm}\smash{\rlap{differentia}}}\rlap{\hspace*{84.60mm}\smash{\llap{— 28}\rlap{″}}}\rlap{\hspace*{114.20mm}\smash{\llap{— 6}\rlap{′}}}\rlap{\hspace*{121.50mm}\smash{\llap{31}\rlap{″}}}\rlap{\hspace*{162.30mm}\smash{\llap{+ 6}\rlap{″}}}}
\end{LBlock}

Harum omnium discrepantiarum causam recte non intelligo.

\Nal{230}\textbf{\textsf{Pag. 84–85}}, pro \textit{annis collectis.} Data prima numerorum linea, reliqui numeri inveniuntur semper addendo 4\textsuperscript{\textit{d}} 35′ 11″ in columna dierum, et motus medios huic temporis intervallo respondentes in columnis reliquis; at si dierum summa lunationem integram (29\textsuperscript{\textit{d}} 31′ 50″) excedit, novilunium repertum erit novilunium secundum mensis ādhār aut primum mensis sequentis,\Ln{5} qua re de summa erit lunatio integra demenda ac de motibus reliquarum columnarum motus lunationi respondentes.

\textbf{\textsf{Pag. 86}}, pro \textit{annis singulis.} Sit A temporis momentum quo primum novilunium ādhār contigit anno quocumque; anno sequenti novilunium ādhār erit A + 18\textsuperscript{\textit{d}} 53′ 52″ si annus sequens communis fuerit, aut A — 1\textsuperscript{\textit{d}} + 18\textsuperscript{\textit{d}} 53′ 52″ si annus sequens bisextilis; ut semper, quando \Ln{10}summa spatium lunationis (29\textsuperscript{\textit{d}} 31′ 50″) excedit debent lunatio motusque ei respondentes demi. — \textbf{[}Pro anno 11 codex praebet 28\textsuperscript{\textit{d}} 9′ 39″, 358° 32′ 6″, 271° 4′ 19″, 211° 11′ 43″; pro anno 22 codex 26\textsuperscript{\textit{d}} 19′ 18″, 357° 4′ 18″, 182° 8′ 39″, 62° 23′ 27″. Hos numeros ex tabula p. 32 ineptus \Name{interpolator} sumpsit, quid discriminis inter tabulam pro annis vagis et tabulam pro annis Iulianis intercederet non intelligens. Nam, ob bisextiles, dies integri secundae columnae in \Ln{15}tabula annorum Romanorum quarto quoque anno diem amittunt respectu tabulae annorum Aegyptiorum; hoc est initium mensis quod primo anno in ambabus tabulis unum idemque erat, quarto quoque anno differentiam diei exhibet, post octo annos duorum dierum, post duodecim annos trium etc. Potest igitur fieri ut novilunium thōth tabulae Aegyptiae in mensem ādhār tabulae Romanae non cadat, sed in mensem subāṭ (Februarium). Quod undecimo tabularum \Ln{20}anno evenit. In tabulis Aegyptiis, adiecta quantitate 18\textsuperscript{\textit{d}} 53′ 52″ ad 11\textsuperscript{\textit{d}} 47′ 37″, pro novilunio thōth 30\textsuperscript{\textit{d}} 41′ 29″ exeunt, manifeste dies thōth excedentia; dempta igitur lunatione novilunium relinquitur thōth 1\textsuperscript{\textit{d}} 9′ 39″ (29″ est typothetae menda). Sed in calendario Romano hoc novilunium ad subāṭ (Februarium) pertinet; nam ad 9\textsuperscript{\textit{d}} 47′ 37″ tabulae Romanae addenda sunt, ob sequentem bisextilem, 17\textsuperscript{\textit{d}} 53′ 52″, unde ādhār 28\textsuperscript{\textit{d}} 41′ 29″ oritur, a quo nihil detrahendum.\Ln{25} — Similiter anno 22 res se habet. Hae differentiae semper frequentiores fierent si tabulae ultra 24 annos producerentur; post 120 annos thōth e mense ādhār seu Martio (cum quo ab initio communia primum diem et novilunium habebat) omnino exiret, qua re Lunae mensis ādhār fierent omnes a Lunis thōth diversae. Haec non animadvertens, \Name{interpolator} tabulam Romanam ad fidem Aegyptiae et Ptolemaei emendandam falso putaverat\PrNote{1}{230}{Versio Hispanica f. 56, r. hoc interpolatum exemplar sequitur.}, licet dies \Ln{30}integros secundae columnae quales ob bisextiles oriebantur servavisset. — \textsc{Schiaparelli}.\textbf{]}

In secundis dierum anno 6 respondentium pro 40″, ut impressum est, restituatur 50″. — Secundae in III columna nonnihilo (2″ circiter) discrepant a secundis p. 32; \Name{al-Battānī} hanc columnam ex novo supputasse apparet, motu diurno elongationis perpaulo diverso fortasse sumpto.

\textbf{\textsf{Pag. 87}}, pro \textit{mensibus} etc. Cfr. quae p. 206 de similibus tribus tabulis (p. 31) exposita \Ln{35}sunt. In tertia tabella, quae multis mendis in cod. scatet (praesertim quod ultimam columnam attinet) hi lapsus emendandi sunt, ut me \Name{Schiaparelli} monet:

2\textsuperscript{o} numero ultimae columnae l. 52″ pro 54″ (cod. \AR{و} 6″!)

5\textsuperscript{o} numero IV col. l. 184° \AR{قفد} pro 189° \AR{قفط}; ultimae col. 51′ pro 56′ (cod. \AR{يح} 18′!)

6\textsuperscript{o} numero ultimae col. l. 275° 48′ 22″ pro 306° 28′ 36″ (cod. 275° 4′ 10″)

\Ln{40}7\textsuperscript{o} numero ultimae col. l. 321° 45′ 17″ pro 23° 5′ 45″ (cod. 291° 0′ 40″!).
\NHead{T21}{\Nal{231}\textit{Ad pag. 88-91.} — \textbf{Tabulae ad eclipses supputandas.}}{Ad pag. 88-91. \9040\024 Tabulae ad eclipses supputandas.}

\textbf{\textsf{Pag. 88}}, tabella \textit{inaequalium motuum.} Memoratur cap. XLII, t. I, p. 94; apud \Name{Ptolemaeum} desideratur. — De minori tabella in dextera parte paginae, cuius mentio t. I, p. 94 et 150 occurrit, vide quae \Name{Schiaparelli} t. I, p. 273, adn. \textit{a}, exposuit.

\Ln{5}\textit{Termini eclipsium} Solis emendentur sicut p. 209 docui, nempe: 159° 44′ — \textit{190° 56′}, 0° 0′ — 20° 16′, \textit{349° 4′} — 360°.

\textbf{\textsf{Pag. 89}}, tabula \textit{correctionis.} Memorata cap. XXXIX, XLI, XLIII, XLIV (t. I, p. 80, 83, 87, 88, 97, 101, 106, 110–11). Est \Gr{κανόνιον διορϑώσεως} \Name{Ptolemaei} VI, 8 (ed. Halma, t. I, p. 430), qua tamen nonnisi \Gr{διαφόρων ἑξηκοστά} « sexagesimae partes differentiarum » exhibentur.\Ln{10} Columnas omnes praebet \Name{Theon}, \textit{Tabulae manuales,} t. I, p. 146. Sub numero 18, pro 1′ 22″ restituendum 1′ 42″. — « Portiones longinquitatum Lunae » sunt partes proportionales ex variatione diametri Lunae (aut Solis) inter apogeam distantiam ac perigeam sumendae, ut cognoscatur diametrus respondens anomaliae aequatae Lunae cum qua in tabulam intrandum. Praeterea t. I, p. 80, anomalia Solis tamquam argumento sumpta, portiones ad \Ln{15}statuendam variationem parallaxis Solis inserviunt. — Duae reliquae columnae, a codicis scriptore perperam in unam conflatae, correctionem parallaxi Lunari latitudinis et longitudinis afferendam ob epicyclum et ob excentricum docent; argumentum columnae epicycli est anomalia aequata Lunae, excentrici est dupla elongatio media. — Omnes columnae in \textit{Tabulis Alphonsinis} occurrunt, p. 116, r. editionis t. I, p. \textsc{xxxvi}, adn. 7, commemoratae; titulus ibi \Ln{20}est: « Tabula aequationis diversitatis aspectus [i. e. parallaxis] sive tabula \textit{Attacium} ». Restituendum « \textit{attacuim} » i. e. \textit{at-taqwīm,} quo nomine \Name{al-Battānī} etiam hanc correctionem designat\PrNote{1}{231}{\Name{Steinschneider}, \textit{Zur Gesch. der Uebersetzungen aus dem Indischen,} in Zeit. d. deutsch. morgenl. Ges., XXIV, 1870, p. 384, perperam \textit{attacium} ex \textit{at-tasyīr} (quod directionem seu profectionem astrologicam significat) corruptum putat!}.

\textbf{\textsf{Pag. 89}}, \textit{digiti eclipsati.} Tres columnae ad eorum computationem inservientes memorantur cap. XLIII et XLIV (t. I, p. 101 et 111–12); occurrunt apud \Name{Ptolemaeum} VI, 8 \Ln{25}(ed. Halma, t. I, p. 430) ac \Name{Theonem} II, 95. In tertia columna, l. 3, Ptolemaeus 2 $\qfrac{1}{15}$ (= 2\textsuperscript{\textit{dig}} 4′), Theon 2 $\qfrac{1}{5}$; l. 9, perperam in edit. Halma, 9\textsuperscript{\textit{dig}} 10′ (\Gr{ϛ} ″) pro 9\textsuperscript{\textit{dig}} $\qfrac{1}{2}$ (\Gr{ϛ}″).

\textbf{\textsf{Pag. 89}}, \textit{inclinationes partium eclipsatarum} respectu eclipticae, quatuor ultimis columnis indicatae. Earum mentio cap. XLIII et XLIV (t. I, p. 101 et 112); tabulae etiam apud \Name{Ptolemaeum} VI, 11 (ed. Halma t. I, p. 449), qui secundas etiam praebet, ac \Name{Theonem} I, \Ln{30}146 et II, 95 (\Gr{ἡλίου καὶ σελήνης προσνεύσεις}), quorum ope facile fuit parvas codicis mendas sanare. — \Name{Delambre}, \textit{Astr. ancienne,} t. II, p. 238: « Ptolémée passe ensuite\PrNote{2}{231}{\textit{Almag.} VI, 11 et 12 (Halma, I, 442-453).} à une recherche moins importante et négligée depuis par les modernes; c’est celle de la direction de la partie éclipsée soit par rapport à l’écliptique, soit par rapport aux différens points de l’horizon\PrNote{3}{231}{Directiones in horizonte vel azimuth indicantur figura Albatenii t. II, p. 92.}. Cette direction change à chaque instant, il se borne à la déterminer pour les \Ln{35}points les plus importans, comme le commencement, la fin, le milieu, l’immersion et l’émersion. Il fait passer un grand cercle par les deux centres et prolonge cet arc jusqu’à l’écliptique et jusqu’à l’horizon. Le problème est donc purement trigonométrique. Il y néglige l’inclinaison de l’orbite ». Luculentam expositionem harum directionum, iuxta \Name{Theonis} Commentarium, praebet alio loco \Name{Delambre} II, p. 597-605. — Numeri manifeste duabus\Nal{232} formulis supputantur (cfr. figuram t. I, p. 102 et 112):
\LCenter{sin inclin. = $R\,\dfrac{\text{latitudo Lunae}}{\text{radius {⊙}} + \text{radius {☾}}}$\,, in eclipsibus Solis;}
\LCenter{sin inclin. = $R\,\dfrac{\text{latitudo Lunae}}{\text{radius umbrae} \pm \text{radius {☾}}}$\,, in eclipsibus Lunae.}

\noindent \Ln{5}Tabulae argumentum sunt digiti eclipsati.

\textbf{\textsf{Pag. 90}}, \textit{eclipses Lunae.} Memorantur tabulae cap. XLIII, t. I, p. 101. Similes praebet \Name{Ptolemaeus} VI, 7 (ed. Halma, t. I, p. 428–29); sed tanquam argumentum tabulae sumit distantiam veram Lunae a limite boreali, cum intervallo 30′ in maxima longinquitate a Terra, 34′ in minima; numeri omnes discrepant. Apud \Name{Theonem} II, 90, argumentum est latitudo \Ln{10}vera Lunae, ut in tabulis \Name{Albatenii}; cum quibus etiam commune habet nomen « \textit{morae} » (\Gr{μονή}) pro « \textit{dimidiae morae} » (\Gr{ἡμίσυ μονῆς}) in tertiis columnis (cfr. t. I, p. 275). Sed Theon secundas omittit et rudiore calculo quam Albatenii utitur.

\textbf{\textsf{Pag. 91}}, \textit{eclipses Solis.} Tabularum argumentum est latitudo apparens Lunae (seu latitudo vera ± parallaxis), sicut in tabula simili \Name{Theonis} II, 90. A \Name{Ptolemaeo} VI, 7 (ed. \Ln{15}Halma, I, p. 426–27) distantia apparens a limite boreali sumitur, cum intervallo 30′ minutorum; numeri reliqui ab Albatenianis discrepant.
\NHead{T22}{\textit{Ad pag. 92.} — \textbf{Azimuth ascensionum et occasuum signorum in climatibus.}}{Ad pag. 92. \9040\024 Azimuth ascensionum et occasuum signorum in climatibus.}

Haec figura memoratur XLIII capite, t. I, p. 101–102.

Similis \Gr{ὁριζόντων καταγραφή} exstat apud \Name{Ptolemaeum} VI, 11 (ed. Halma, t. I, p. 450–51),\Ln{20} sed aliis numeris ob diversam obliquitatem eclipticae. Indicantur amplitudines ortivae et occiduae initii singulorum signorum, quae formula\quad sin amplit. = $R\,\dfrac{\sin \delta}{\cos \varphi}$\quad deducuntur (t. I, p. 21). Figura inservit ad inclinationem partis eclipsatae supputandam respectu horizontis; cfr. antea p. 231. Numeri a sinistra parte radii « \textit{azimuth meridiei} » indicant climata, numeri a dextera latitudines climatum; fortasse \Name{al-Battānī} latitudines omnes cum minutis scripserat,\Ln{25} qua re dextera pars ita restituenda: [16° 39′], 24° 5′, 30° 40′, [36° 22′], 41° 15′, 45° 22′, [48° 53′].

Circuli in 16 partes aequales dividuntur, respondentes praecipuis ventis nostrae, quam vocamus, \textit{rosae.} Duodecim radiis, intra circulum minimum, \Name{Ptolemaeus} (aut interpolator quidam) adscribit ventorum nomina ad illas directiones spirantium; reliquos quatuor radios \Ln{30}vocat « ortum hiemalem » \Gr{χειμερινὴ ἀνατολή} (SSE), « ortum aestivum » \Gr{ϑερινὴ ἀνατολή} (NNE), « occasum aestivum » \Gr{ϑερινὴ δύσις} (NNW), « occasum hiemalem » \Gr{χειμερινὴ δύσις} (SSW). Hae quatuor nomina in \Name{Albatenii} figura\PrNote{1}{232}{Arabice pluralia sunt: \textit{Ortus hiemales, occasus hiemales} etc.} ad quatuor angulos paginae collocata sunt, adiectis Graecis nominibus adeo corruptis ut perdifficile sit eorum restitutio; eandemque collocationem invenio in \textit{Almagesto Arabico} Bibliothecae Nationalis Parisiensis nr. 2482, f. 128, v., in quo \Ln{35}nomina sunt: « ortus hiemalis » \textit{al-mashriq ash-shatawī,} « occasus hiemalis » \textit{al-maghrib} \textit{ash-shatawī,} « ortus aestivus » \textit{al-mashriq aṣ ṣayfī,} « occasus aestivus » \textit{al-maghrib aṣ-ṣayfī}\PrNote{2}{232}{Ad latera dexterum et sinistrum paginae: « occasus aequatoris » \textit{maghrib al-istiwā’,} « ortus aequatoris » \textit{mashriq al-istiwā’,} sicut in figura Albatenii supplevi.}. Almagestum Arabicum eiusdem Bibliothecae nr. 2483, f. 191, v. circulos praebet \Nal{233}sine numeris et nominibus. — Intra circulum minimum autem, pro quatuor illis \Name{Ptolemaei} (?) notis, \Name{al-Battānī} alia Graeca ventorum nomina scribit, valde, ut reliqua, corrupta; quod iam in \textit{Almagestis Arabicis} evenisse verisimile est\PrNote{1}{233}{Nomina omnia intra circulum minimum, adeo iam a librariis vitiata ut legi non possent, omittunt ambo \textit{codices} nuper memorati et \textit{versio Gherardi} \textit{Cremonensis} ex Arabico (Venetiis 1515 impressa). — In \textit{Almagesti recensione} a \Name{Naṣīr ad-dīn aṭ-Ṭūsī} facta, cod. Laur. orient. 156, f. 73, v., ventorum nomina et inscriptiones ad quatuor folii angulos exstant quidem, sed, ob atramentum fere deleto, interdum vix legi possunt.}.

Ad Graeca restituenda oportet ante oculos conspectum ventorum habere, quem \Name{Schiaparelli} humanissime e \Name{Salmasii} \textit{Exercitationibus\Ln{5} Plinianis in Solinum} et \Name{Ideleri} \textit{Metheorologia Graeca et Romana} excerpsit. Sunt venti quorum directio certissime aut satis certe constat; referuntur ad rosam normalem duodecim ventorum quae a Ptolemaeo et maxima scriptorum parte post Aristotelem adhibita est.
\begin{LBlock}{0.0mm}{18.5mm}
\par\noindent\hspace*{0.00mm}\rule{167.55mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{167.55mm}{.4pt}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3mm}\hspace{1.2pt}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{6.0mm}\hspace{13.3mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{0.0mm}\hspace{2.4mm}\hspace{135.2mm}\hspace{0.0mm}\rule{.4pt}{3mm}\hspace{1.2pt}\rule{.4pt}{3mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{1.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{N}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{ἀπαρκτίας, γαυρίς, μελανοβορέας, ὀρνιϑίας} (?), Septentrio.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{2.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{N $\qfrac{1}{3}$ E}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{μέσης, βορέας, καυνίας}, Aquilo.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{3.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{E $\qfrac{1}{3}$ N}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{καικίας, ϑηβάνας} (\textit{ortus aestivus}).}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{4.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{E}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{ἀπηλιώτης, ἑλλησποντίας, καρνάβας, βερεκυνϑίας, ποταμεύς, συριάνας},}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\hspace*{15.9mm}Solanus, Subsolanus.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{5.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{E $\qfrac{1}{3}$ S}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{εὖρος, ὀρνιϑίας} (?), Vulturnus (\textit{ortus hiemalis}).}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{6.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{S $\qfrac{1}{3}$ E}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{φοινικίας, εὐρόνοτος, ὀρϑρόνοτος, κάρβας}.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{7.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{S}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{νότος}, Auster, Altanus.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{8.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{S $\qfrac{1}{3}$ W}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{λιβόνοτος, λευκόνοτος, λιβοφοίνιξ}.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{9.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{W $\qfrac{1}{3}$ S}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{λίψ}, Africus (\textit{occasus hiemalis}).}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{10.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{W}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{ζέφυρος}, Favonius, Subvesperus.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{11.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{W $\qfrac{1}{3}$ N}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{ἰάπυξ, ἀργέστης, ὀλυμπίας, σκίρων, σκιλλετῖνος}, Atabulus, Corus (\textit{oc-}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\hspace*{15.9mm}\textit{casus aestivus}).}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{12.}}\makebox[6.00mm][l]{\smash{}}\makebox[13.30mm][c]{\smash{N $\qfrac{1}{3}$ W}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[2.40mm][l]{\smash{}}\makebox[135.20mm][l]{\smash{\Gr{ϑρασκίας, κερκίας, στρυμονίας}, Gallicus.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{6.0mm}\hspace{13.3mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{0.0mm}\hspace{2.4mm}\hspace{135.2mm}\hspace{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{167.55mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{167.55mm}{.4pt}\par
\end{LBlock}

\textbf{[}Vix credere possum \Name{Ptolemaeum} in hac figura nomina ventorum scripsisse\PrNote{2}{233}{Cfr. etiam \Name{Delambre}, \textit{Astron. ancienne,} II, p. 239: « Cette carte, au reste, est peut-être une addition des copistes, car Ptolémée n’en parle pas; il nous dit lui-même qu’on ne calcule ces directions que grossièrement ».}. Directiones ortuum et occasuum hiemalium ac aestivorum in figura Almagesti cum meridiano \Ln{25}angulos 22° $\qfrac{1}{2}$ graduum tantum efficiunt, quod nullo modo veritati respondet; quo modo eo 22° $\qfrac{1}{2}$ spatio inter puncta illa et lineam meridiei et boreae intercepto collocabuntur venti quales Boreas et Thrascias, Euronotus et Libonotus, quocumque climate multo viciniores meridiano quam puncta ortuum occasuumque aestivorum et hiemalium? In figura directiones ventorum omnium falsae; falsissimae directiones ortus et occasus solstitialium. Puto nomina a manu Graeca \Ln{30}\textit{seriore} esse apposita, praeter fortasse quatuor ventorum cardinalium quorum directiones in diagrammate iustae sunt; sed manifeste ea \Name{Albatenius} in suo Almagesti exemplari iam invenerat.

Ptolemaeus, vel potius interpolator, nonnisi 12 ventos collocat; duodecim enim continebantur rosa normali veterum, per aequalia intervalla 30 graduum distributi. Sed quoniam figura Almagesti 16 habet radios, quatuor directiones superfluae insignitae sunt nominibus ortus aestivi,\Ln{35} ortus hiemalis, occasus aestivi, occasus hiemalis qui venti non sunt\PrNote{3}{233}{Si venti essent, absurdum oriretur eos esse collaterales vento meridiei et vento septentrionis. — Graece \Gr{ϑερινὴ ἀνατολή, χειμερινὴ ἀνατολή, ϑερινὴ δύσις}, \Gr{χειμερινὴ δύσις}.}. Hoc modo dire\Name{ctiones}\Nal{234} omnes nomen aliquod receperunt, sed anguli quos octo venti secundarii cum quatuor cardinalibus faciunt falsi evaserunt; nam in 12 ventorum rosa ita delineata, intervalla contigua punctis S et N sunt 45 graduum, reliqua 22° $\qfrac{1}{2}$. — Rosa 16 ventorum omnibus Graecis Romanisque scriptoribus est ignota. — \textsc{Schiaparelli}.\textbf{]}

\Ln{5}His omnibus bene perpensis, non difficile fuit corruptelas codicis Escurialensis in nominibus Graecis circuli interioris hoc modo sanare:
\begin{LBlock}{9.8mm}{60.7mm}
\par\noindent\hspace*{11.75mm}\rule{128.59mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{11.75mm}\rule{128.59mm}{.4pt}\par
\DL{\hspace*{11.75mm}\rule[-1mm]{.4pt}{16.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{16.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][16.30mm][c]{11.08mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \rotatebox{90}{\bfseries\shortstack{Azimuth\\in\\figura.}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{16.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][16.30mm][c]{11.43mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \rotatebox{90}{\bfseries\shortstack{Azimu-\\\Name{thorum}\\directiones.}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{16.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][16.30mm][c]{25.08mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode Nomina\\in Almagesto.}}\hspace{1.5mm}\rule[-1mm]{.4pt}{16.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][16.30mm][c]{11.57mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \rotatebox{90}{\bfseries\shortstack{Nomina\\in\\codice.}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{16.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][16.30mm][c]{52.46mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{Probabiles restitutiones.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{16.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{16.30mm}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{128.59mm}{.4pt}\par\nointerlineskip
\par\fontsize{9.568}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{2mm}\hspace{1.2pt}\rule{.4pt}{2mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{2mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{2mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{2mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{2mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{2mm}\hspace{1.2pt}\rule{.4pt}{2mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{0\rlap{°}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{S}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{νότος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{ٮوطس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{نوطس} \Gr{νότος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{22\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{SSE}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{ortus hiemalis}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{بوبوطس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{اورونوطس} \Gr{εὐρόνοτος} (= \Gr{φοινικίας})}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{\smash{45}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{SE}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{εὐρόνοτος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{هوٮڡس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{فونقيس} \Gr{φοινικίας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{67\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{ESE}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{εὖρος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{صدوس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{اوروس} \Gr{εὖρος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{\smash{90}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{E}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{ἀπηλιώτης}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{اڡلٮطس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{افليوطس} \Gr{ἀπηλιώτης}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{112\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{ENE}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{καικίας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{سعاٮس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{ثيبانس} \Gr{ϑηβάνας} (= \Gr{καικίας})}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{\smash{135}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{NE}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{βορέας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{بورٮوٮ}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{بورياس} \Gr{βορέας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{157\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{NNE}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{ortus aestivus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{افر}...\AR{ٮطس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{افرقطيس} \Gr{ἀπαρκτίας} (= \Gr{ὀρνιϑίας})}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{\smash{180}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{N}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{ἀπαρκτίας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{بعدٮاس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{ارنيثياس} \Gr{ὀρνιϑίας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{202\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{NNW}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{occasus aestivus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{افريقس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{قرقيس} \Gr{κερκίας} (= \Gr{ϑρασκίας})}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{\smash{225}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{NW}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{ϑρασκίας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{برقسٮس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{ثرسقيس} \Gr{ϑρασκίας}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{247\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{WNW}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{ἰάπυξ}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{اٮاقونس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{يافوقس} \Gr{ἰάπυξ}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{\smash{270}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{W}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{ζέφυρος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{رهڡرس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{زهفرس} \Gr{ζέφυρος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{292\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{WSW}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{λίψ}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{لٮعوس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{ليبوس} \Gr{λίψ} (ex genit. \Gr{λιβός})}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{\smash{315}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{SW}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{\Gr{λιβόνοτος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{ليبونطس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{ليبونطس} \Gr{λιβόνοτος}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\DL{\hspace*{11.75mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.16mm][r]{337\rlap{ $\qfrac{1}{2}$}}\makebox[4.92mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{SSW}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.08mm][c]{\smash{occasus hiemalis}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.57mm][c]{\smash{\AR{بونطس}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[52.46mm][l]{\smash{\AR{لوقونطس} \Gr{λευκόνοτος} (= \Gr{λιβόνοτος}).}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1.5mm}\hspace{1.2pt}\rule{.4pt}{1.5mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{11.75mm}\rule{.4pt}{1mm}\hspace{1.2pt}\rule{.4pt}{1mm}\hspace{1.5mm}\hspace{6.16mm}\hspace{4.92mm}\hspace{1.5mm}\rule{.4pt}{1mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1mm}\hspace{1.5mm}\hspace{25.08mm}\hspace{1.5mm}\rule{.4pt}{1mm}\hspace{1.5mm}\hspace{11.57mm}\hspace{1.5mm}\rule{.4pt}{1mm}\hspace{1.5mm}\hspace{52.46mm}\hspace{1.5mm}\rule{.4pt}{1mm}\hspace{1.2pt}\rule{.4pt}{1mm}\par\nointerlineskip
\par\noindent\hspace*{11.75mm}\rule{128.59mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{11.75mm}\rule{128.59mm}{.4pt}\par
\end{LBlock}

Ex hoc conspectu patet in \textit{Graeco} Almagesti exemplari, unde versio \textit{Arabica} Albatenio \Ln{25}nota fluxit, ad quatuor radios redundantes librarium (pro \textit{ortibus} et \textit{occasibus} nostrae redactionis Graecae) aliis nominibus Graecis ventos propinquos repetivisse. Versio Arabica autem e \textit{Syriaco} facta videtur ob nomen zephyri Arabice \textit{zehfiros} scriptum; cfr. p. 210–11.

\textbf{[}Quatuor nomina autem ad quatuor angulos paginae non paucum corrupta. In figura \textit{Almagesti} directiones ortuum et occasuum collaterales sunt septentrioni et meridiei, nam cum \Ln{30}meridiano angulum 22 $\qfrac{1}{2}$ graduum efficiunt. Venti cum his directionibus convenientes sunt: \textit{Ortui hiemali} \Gr{εὐρόνοτος}, qui in rosa Graeca est collateralis vento meridiei a parte orientis; codicis \AR{اورى نطس} est igitur \AR{اورونطس} \textit{ewrūnoṭos.} — Collateralis fere vento septentrionis a parte orientis est \Gr{ὀρνιϑίας}, cuius nomen probabiliter apud \textit{ortum aestivum;} tunc pro \AR{اريقنفوس} codicis erit \AR{ارنيثيس} \textit{ornīthiyas} legendum. — \textit{Occasui aestivo} ad amussim \Gr{ἀργέστης} respondet; igitur \Ln{35}\AR{ارقطوس} codicis videtur \AR{ارغسطوس} \textit{arghesṭūs} emendandum. — Apud \textit{occasum hiemalem} cod. \Nal{235}\AR{قاطرغربا} praebet, cum quo nullum Graecum nomen ventorum componi potest; fortasse \Gr{κάρβας}, sed directio non quadrat. — \textsc{Schiaparelli}.\textbf{]}

In uno foliorum codicis Arabici miscellanei\PrNote{1}{235}{Nota « Jemen C nr. 86 » insignitus; praeter fragmenta varia complectitur \Name{Hermetis} librum \textit{latitudinis clavis stellarum,} librum sapienti Persici \textit{Ǵāmāsp} (? cod. \AR{حاماس}) Arabice a \Name{Muḥammad} \Name{ibn Abī Bakr} al-Fārisī conscripto, Commentarium Aḥmad ibn Yūsuf \Name{Ibn ad-Dāyah} in \textit{Centiloquium} Pseudoptolemaei.}, quem cum aliis multis ex Arabia meridionali advectis apud Dr. \Name{Eugenium Griffini} (cui maximas gratias ago) Mediolani Insubrum\Ln{5} nuperrime inspexi, hanc ipsam ventorum figuram cum iisdem numeris Albatenii (hic illic calami lapsibus affectis) delineavit amanuensis, nomina intra minimum circulum omittens, sed ad quatuor angulos folii inscriptiones Albatenianas servans:
\begin{LBlock}{17.5mm}{75.7mm}
\DL{\mbox{}\rlap{\hspace*{110.30mm}\smash{\llap{\AR{المغارب الشتوية ڡاطاعرقا}}}}\rlap{\hspace*{71.30mm}\smash{\llap{\AR{المشارق الشتوية لورٮرڡطس}}}}}
\par\vspace{1mm}
\DL{\mbox{}\rlap{\hspace*{110.30mm}\smash{\llap{\AR{المغارب الصيفية ارڡطوس}}}}\rlap{\hspace*{71.30mm}\smash{\llap{\AR{المشارق الصيفيــة ارقطيقس}}}}}
\end{LBlock}

\noindent \Ln{10}Titulus figurae in hoc codice Griffini: \AR{سمت مطالع اوائل البروج ومغاربها من دواير افاق الاقاليم السبعة} « azimuth ortuum occasuumque initiorum signorum in horizontibus septem climatum ».

Sequens folium 197, r. tabulam astrologicam spuriam exhibet, quam vide prope finem huius tomi.
\NHead{T23}{\textit{Ad pag. 93-94.} — \textbf{Parallaxes solares et lunares altitudinis.}}{Ad pag. 93-94. \9040\024 Parallaxes solares et lunares altitudinis.}

\Ln{15}De his tabulis cap. XXXIX, t. I, p. 79 et 80.

\textit{Parallaxes Solis.} Ut ipse auctor monet, ex \textit{Almagesto} V, 18 (ed. Halma t. I, p. 359) sumptae\PrNote{2}{235}{In edit. Halma perperam minuta, secundae, tertiae pro gradibus, minutis, secundis.}; sed, ob distantiam Solis aliter receptam, \Name{al-Battānī} iubet numeris tabulae semper ipsorum decimamoctavam partem addere; cfr. t. I, p. 257–58, et p. \textsc{xxxviii}, adn. 3. Argumentum est distantia zenithalis vera (seu geocentrica) \textit{z}; parallaxes supputantur formula \Ln{20}tg parall. altitudinis $=\dfrac{\sin\pi\,\sin z}{1-\sin\pi\,\cos z}$\,,\quad ubi\quad $\sin\pi=\dfrac{\text{radius Terrae}}{\text{distantia a Terra}}$\,. \Name{Ptolemaeus} calculos instituit quasi \textit{sinus} parallaxis pro \textit{tangente} colligeretur; quod in angulis tam parvis errorem sensibilem non gignit. Praeterea variationes distantiae Solis negliguntur.

\textit{Parallaxes Lunae.} Ex \textit{Almagesto} l. c. sumptae; sed in tertio ac quarto termino \Name{al-Battānī} rudiores numeros Ptolemaei aliquantum emendavit. Argumentum columnarum quatuor terminos\Ln{25} praebentium est \textit{distantia zenithalis vera Lunae.}

Variationes distantiae a Terra, parvi momenti in Sole, nequeunt in Luna negligi ad parallaxim altitudinis supputandam. \Name{Ptolemaeus}\PrNote{3}{235}{\textit{Almag.} V, 17 (ed. Halma, t. I, p. 348–57); usus tabularum explicatur V, 19 (Halma I, p. 360-61).} quatuor praecipuas distantias seu quatuor terminos ita delegit: Statuit distantiam apogeam centri epicycli sive Lunae esse 59\textsuperscript{\textit{p}} si radius Terrae 1 partis sumatur, perigeam 38\textsuperscript{\textit{p}} 43′; et quoniam hac ratione radius epicycli 5\textsuperscript{\textit{p}} 10′ censetur,\Ln{30} I terminum constituit 59\textsuperscript{\textit{p}} + 5\textsuperscript{\textit{p}} 10′ = 64\textsuperscript{\textit{p}} 10′ (i. e. Luna apogeum simul excentrici et epicycli occupante), II terminum 59\textsuperscript{\textit{p}} — 5\textsuperscript{\textit{p}} 10 = 53\textsuperscript{\textit{p}} 50′ (i. e. Luna apogeum excentrici at perigeum epicycli occupante), III terminum 38\textsuperscript{\textit{p}} 43′ + 5\textsuperscript{\textit{p}} 10′ = 43\textsuperscript{\textit{p}} 53′ (Luna in perigeo excentrici at apogeo epicycli exstante), IV terminum 38\textsuperscript{\textit{p}} 43′ — 5\textsuperscript{\textit{p}} 10′ = 33\textsuperscript{\textit{p}} 33′ (Luna in perigeo simul excentrici et epicycli collocata). His quatuor distantiis a Terra parallaxes (pro 90° distantiae\Ln{35} verae zenithalis) erunt\PrNote{4}{235}{In numeris apud \Name{Delambre}, \textit{Astron. ancienne,} II, p. 218, mendae typographicae non desunt.}:
\LMark{\Nal{236}}
\begin{LBlock}{18.9mm}{55.5mm}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{I.}}}\rlap{\hspace*{27.50mm}\smash{\rlap{sin parall. $=$}}}\rlap{\hspace*{54.80mm}\smash{\makebox[0pt][c]{$\dfrac{1}{64^{p}\,10'}$}}}\rlap{\hspace*{70.30mm}\smash{\llap{$=$ sin}}}\rlap{\hspace*{78.70mm}\smash{\llap{53′}}}\rlap{\hspace*{84.60mm}\smash{\llap{34″}\rlap{.7;}}}\rlap{\hspace*{96.70mm}\smash{\rlap{Ptolemaeus}}}\rlap{\hspace*{124.40mm}\smash{\llap{53′}}}\rlap{\hspace*{130.50mm}\smash{\llap{34″}}}}
\par\vspace{4.65mm}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{II.}}}\rlap{\hspace*{27.50mm}\smash{\rlap{sin parall. $=$}}}\rlap{\hspace*{54.80mm}\smash{\makebox[0pt][c]{$\dfrac{1}{53^{p}\,50'}$}}}\rlap{\hspace*{70.30mm}\smash{\llap{$=$ sin}}}\rlap{\hspace*{78.70mm}\smash{\llap{63′}}}\rlap{\hspace*{84.60mm}\smash{\llap{51″}\rlap{.8;}}}\rlap{\hspace*{105.50mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{124.40mm}\smash{\llap{63′}}}\rlap{\hspace*{130.50mm}\smash{\llap{51″}}}}
\par\vspace{4.65mm}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{III.}}}\rlap{\hspace*{27.50mm}\smash{\rlap{sin parall. $=$}}}\rlap{\hspace*{54.80mm}\smash{\makebox[0pt][c]{$\dfrac{1}{43^{p}\,53'}$}}}\rlap{\hspace*{70.30mm}\smash{\llap{$=$ sin}}}\rlap{\hspace*{78.70mm}\smash{\llap{78′}}}\rlap{\hspace*{84.60mm}\smash{\llap{20″}\rlap{.7;}}}\rlap{\hspace*{105.50mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{124.40mm}\smash{\llap{79′}}}\rlap{\hspace*{130.50mm}\smash{\llap{0″}}}}
\par\vspace{4.65mm}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{IV.}}}\rlap{\hspace*{27.50mm}\smash{\rlap{sin parall. $=$}}}\rlap{\hspace*{54.80mm}\smash{\makebox[0pt][c]{$\dfrac{1}{33^{p}\,33'}$}}}\rlap{\hspace*{70.30mm}\smash{\llap{$=$ sin}}}\rlap{\hspace*{78.70mm}\smash{\llap{102′}}}\rlap{\hspace*{84.60mm}\smash{\llap{28″}\rlap{.9;}}}\rlap{\hspace*{105.50mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{124.40mm}\smash{\llap{104′}}}\rlap{\hspace*{130.50mm}\smash{\llap{0″}\rlap{.}}}}
\end{LBlock}

\Ln{5}Ex his parallaxibus horizontalibus $\pi$, pro quoque termino parallaxes altitudinis respondentes distantiae zenithalis verae \textit{z} deducuntur formula antea in Sole memorata.

Tabula praebet \textit{parallaxes} primi termini (col. III) ac tertii (col. V), nec non \textit{differentiam} inter secundum et primum (col. IV), inter quartum et tertium (col. VI), pro quoque secundo gradu distantiae verae zenithalis Lunae.
\LFig{\begin{tikzpicture}[x=0.07mm,y=-0.07mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,0);
\coordinate (E) at (28,207);
\coordinate (A) at (585.5,201.4);
\coordinate (H) at (694.5,200.3);
\coordinate (G) at (632,102.8);
\coordinate (M) at (632,200.9);
\draw (A) circle[radius=109];
\draw (E) -- (H);
\draw (E) -- (G);
\draw (A) -- (G);
\draw[dash pattern=on 2pt off 1.6pt] (G) -- (M);
\node at (632,69) {G};
\node at (729,202) {H};
\node at (571,227) {A};
\node at (639,229.5) {M};
\node at (448,232.5) {K};
\node at (46,241.5) {E};
\end{tikzpicture}}

\Ln{10}Tres reliquae columnae ad supputandas parallaxes in distantiis intermediis a Terra inserviunt; idque per partes sexagesimas proportionales. — Ponit \Name{Ptolemaeus} variationes parallaxium proxime esse proportionales ad variationes distantiae a Terra; has autem distantias considerat variare ob Lunae motum anomalisticum in circumferentia epicycli et ob motum centri epicycli in circumferentia excentrici. Centro epicycli occupante apogeum A excentrici, \Ln{15}anomalia vera seu Lunae elongatio ab apogeo vero H epicycli sit HG = 60°; tunc\PrNote{1}{236}{In sequentibus calculis omnia referuntur ad distantias Lunae a \textit{centro} (non, ut antea, a superficie) Terrae; cfr. t. I, p. 77.}, formula qua distantia Lunae a Terra in syzygiis supputatur (cfr. t. I, p. 253–54), invenitur EG esse 62\textsuperscript{\textit{p}} 48′ partium quarum EH (primus terminus) 65\textsuperscript{\textit{p}} 15′, EK (secundus terminus) 54\textsuperscript{\textit{p}} 45′, KH (differentia inter secundum et primum terminum) 10\textsuperscript{\textit{p}} 30′ sunt. Ergo distantia EG a primo termino quantitate — 2\textsuperscript{\textit{p}} 27′ \Ln{20}differt; et si differentia tota KH tamquam unitas (1\textsuperscript{\textit{p}} = 60′) sumatur, illa 2\textsuperscript{\textit{p}} 27′ fient 60′ $\dfrac{2^{p}\,27'}{10^{p}\,30'}=$ 14′. Hinc elucet, in distantia apogea centri epicycli et Luna anomaliam veram 60° habente, addendas esse primo termino (distantiae zenithalis datae respondenti) 14 sexagesimas differentiae inter primum et secundum terminum eiusdem distantiae zenithalis. — Modo simili operandum erit cum centrum \Ln{25}epicycli teneat perigeum excentrici\PrNote{2}{236}{Tunc in formula ad computandam distantiam (t. I, p. 254) pro 60\textsuperscript{\textit{p}} ponetur 39\textsuperscript{\textit{p}} 22′.}, id est cum Lunae distantia a Terra sit inter tertium et quartum terminum. — Haec omnia, pro quoque secundo gradu \textit{anomaliae verae} supputata, \Name{Ptolemaeus} in VII col. (centro epicycli apogeum excentrici occupante) et VIII (centro epicycli in perigeo excentrici collocato) scripsit. Sed argumentum ambarum columnarum est \textit{dimidia pars} anomaliae verae, non anomalia integra; qua re sub 30°, non sub 60°, illa 14′ reperientur.\Ln{30} Ita \Name{Ptolemaeus} fecit quia etiam argumentum columnae IX dimidiaverat, ut in tabulam non cum dupla elongatione sed cum simplici ingredi opus esset.

Hae correctiones sufficiunt cum centrum epicycli teneat apogeum aut perigeum excentrici. In reliquis punctis nova correctio afferenda, ob diversam distantiam centri epicycli a Terra. Dupla elongatio media Lunae a Sole sit 60 graduum, hoc est centrum epicycli sumatur absolvisse\Ln{35} 30° excentrici ab apogeo excentrici; ex formula qua distantiae geocentricae extra syzygias supputantur (t. I, p. 255–56) colligitur tunc distantiam Lunae a centro Terrae esse 54\textsuperscript{\textit{p}} 3′ partium quarum distantia apogea est 60\textsuperscript{\textit{p}}, perigea 39\textsuperscript{\textit{p}} 22′, earumque differentia 20\textsuperscript{\textit{p}} 38′. \Nal{237}Apogea igitur distantiam datam excedet 5\textsuperscript{\textit{p}} 57′, quae, si differentia tota 20\textsuperscript{\textit{p}} 38′ tanquam unitas (1\textsuperscript{\textit{p}} = 60′) sumatur, fient 60′ $\dfrac{5^{p}\,57'}{20^{p}\,38'}=$ 17′ 18″. Haec in IX columna sub 30° scripta leguntur, et ad corrigendam parallaxim per anteriores columnas repertam inserviunt. Argumentum IX columnae est igitur \textit{simplex elongatio media} Lunae a Sole.

\Ln{5}Hinc tabularum usus liquet. Cum distantia zenithali vera Lunae in tabulam intra, et sume parallaxim primi atque tertii termini (col. III ac V) cum differentiis contiguis (col. IV et VI). Anomaliam aequatam Lunae cognosce, aut, si 180° excedit, eius supplementum ad 360°; cum dimidia eius parte in tabulam introitu facto, sume sexagesimas VII et VIII columnae. Differentiam ex IV sumptam multiplica in sexagesimas VII, et differentiam VI columnae in sexagesimas\Ln{10} VIII; has partes proportionales adde parallaxibus III et V columnae. Exibunt duae parallaxes quarum differentiam supputa. Postea mediam elongationem Lunae a Sole aut a puncto diametraliter opposito cognosce, et cum ea in tabulam intrans sexagesimas IX columnae sume, in quas differentiam parallaxium antea compertam multiplica; productum adde minori duarum parallaxium; summa erit parallaxis quaesita.
\NHead{T24}{\Ln{15}\textit{Ad pag. 95–101.} — \textbf{Parallaxes lunares longitudinis et latitudinis.}}{Ad pag. 95\9040\023101. \9040\024 Parallaxes lunares longitudinis et latitudinis.}

Tabulae cap. XL et XLIV (t. I, p. 84, 105, 110) memoratae; earum usus cap. XXXIX (t. I, p. 82–84) docetur.

Ut auctor ipse t. I, p. 82, monet, ex \Name{Theonis} \textit{Tabulis Manualibus} (ed. Halma t. II, p. 98–111) sumptae, nec ad exactiores supputationes semper bene inservientes; cfr. etiam adnot. \Ln{20}t. I, p. 262 et addenda eiusdem tomi, p. \textsc{lxxv}. In titulis latitudines climatum \Name{Theonis} (pro obliquitate eclipticae 23° 51′ 20″ supputatas) mutavit, sicut nova obliquitas 23° 35′ exposcebat.

Locis quibus in versione \textit{culm}[\textit{inationem}] scripsi nihil est in codice praeter lineam rectam, totam paginam pertranseuntem; ad alteram eius extremitatem \AR{خط الزوال} « linea meridiei », ad alteram \AR{خط نصف النهار} « linea meridiani » adnotatum est. Malui \textit{culminationem} vertere, \Ln{25}\Name{Schiaparelli} suadente, nam iis locis de transitu primi puncti Cancri, primi Leonis etc. per meridianum agitur. — Ut melius quam e solis titulis \textit{austr.} et \textit{bor.} appareret quales parallaxes latitudinis negativae, quales positivae essent, positivis signum + praeposui. Parallaxes longitudinis quando sint additivae, quando subtractivae elucet e praeceptis t. I, p. 84 et 262–63\PrNote{1}{237}{Parallaxes longitudinis, \textit{hora culminationis} dati signi, positivae sunt a Cancro ad Capricornum, negativae a Capricorno ad Cancrum, nullae in Cancro et Capricorno.}.

Numeros codicis mendosos facile erat sanare, nam in singulis climatibus semper bis repetuntur\Ln{30} eaedem parallaxes; collatio cum \Name{Theone} certiores etiam emendationes faciebat. Tabulae Theonianae non paucis typothetae lapsibus in editione Halma scatent, pluribus in eiusdem versione Gallica.

In titulis tabularum numeros latitudinum climatum servaveram sicut in codice inveneram; sed iniuria, nam haec emendanda sunt:
\begin{LBlock}{15.1mm}{33.7mm}
\DL{\mbox{}\rlap{\hspace*{17.10mm}\smash{\rlap{Pag.}}}\rlap{\hspace*{32.90mm}\smash{\llap{95:}}}\rlap{\hspace*{41.70mm}\smash{\llap{16°}}}\rlap{\hspace*{47.40mm}\smash{\llap{39′}}}\rlap{\hspace*{51.00mm}\smash{\makebox[0pt][c]{\AR{لط}}}}\rlap{\hspace*{54.90mm}\smash{\rlap{pro 16° 32′ \AR{لب} cod. (praecise 16° 38′ 48″)}}}}
\par\vspace{0.6mm}
\DL{\mbox{}\rlap{\hspace*{20.40mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{32.90mm}\smash{\llap{96:}}}\rlap{\hspace*{41.70mm}\smash{\llap{24°}}}\rlap{\hspace*{47.40mm}\smash{\llap{5′}}}\rlap{\hspace*{51.00mm}\smash{\makebox[0pt][c]{\AR{ه}}}}\rlap{\hspace*{54.90mm}\smash{\rlap{pro 24° cod. (omisso \AbjadZero{} 0′; praecise 24° 4′ 47″)}}}}
\par\vspace{1.2mm}
\DL{\mbox{}\rlap{\hspace*{20.40mm}\smash{\makebox[0pt][c]{»}}}\rlap{\hspace*{32.90mm}\smash{\llap{101:}}}\rlap{\hspace*{41.70mm}\smash{\llap{48°}}}\rlap{\hspace*{47.40mm}\smash{\llap{53′}}}\rlap{\hspace*{51.00mm}\smash{\makebox[0pt][c]{\AR{نج}}}}\rlap{\hspace*{54.90mm}\smash{\rlap{pro 48° 13′ \AR{يج} cod. (praecise 48° 52′ 46″).}}}}
\end{LBlock}

\noindent Duae priores mendae etiam in tabulis p. 65 occurrebant in codice, quas in versione correxi. Pag. 97, ad II horam Cancri post culminationem, parall. long. 22′ restituatur pro 21′.
\NHead{T25}{\Nal{238}\textit{Ad pag. 102-106.} — \textbf{Motus medii planetarum ad calendarium Romanum.}}{Ad pag. 102-106. \9040\024 Motus medii planetarum ad calendarium Romanum.}

Annus Romanus hic est annus \textit{fictus} a 1 ādhār (Martii) anni chronologici iam incepti computatus, de quo antea p. 227 dixi. Cur medius anomaliae motus in planetis superioribus, medius longitudinis in inferioribus omissus sit, iam p. 204 exposui. — Motus omnes harum \Ln{5}tabularum aliquantulo a \Name{Ptolemaicis}\PrNote{1}{238}{Tabulae \Name{Ptolemaei} praeterea ad aliam aeram et ad annos vagos (sine intercalatione Iuliana) referuntur.} discrepant longis temporis intervallis; cfr. t. I, p. 239 et 242.

De titulis columnarum p. 102, eadem repetenda quae p. 203–04 memoravi. — P. 103, minuta motus anomaliae Mercurii, annis singulis a 10 ad 17, rudiori modo supputata, 1′ et 2′ a iustis discrepant. — P. 104, ad mensem subāṭ librarius ubique 0 scripserat; numeros restitui, et \Ln{10}subāṭ bisextilium (quamquam supervacaneus est, cfr. t. II, p. 223, ad II, 74) addidi. — P. 105, horarum, et 106, dierum, necessario cum p. 28 et 27 congruunt.
\NHead{T26}{\textit{Ad pag. 108-137.} — \textbf{Aequationes planetarum.}}{Ad pag. 108-137. \9040\024 Aequationes planetarum.}

Tabulae memoratae XXXI et XLV cap. (t. I, p. 64 et 113-14).

Innituntur \Name{Ptolemaicis} XI, 11 (ed. Halma t. II, p. 300–09), quibus titulus: \Gr{ἔκϑεσις} \Ln{15}\Gr{κανόνων τῆς κατὰ μῆκος τῶν ε}′ \Gr{πλανωμένων διευκρινήσεως} « expositio tabularum correctionis quinque planetarum in longitudine ». \Name{Ptolemaeus} argumentum per senos gradus in primo ultimoque quadrante disposuerat, per ternos in secundo ac tertio; \Name{al-Battānī} per singulos gradus semper\PrNote{2}{238}{Ita iam \Name{Theon}, ed. Halma, II, p. 134-93.}, quantitates Ptolemaicas recipiens, reliquas interpolans. Columnarum titulos aptius quam Ptolemaeus delegit. Peropportune demum in unam fudit duas columnas Ptolemaei \Ln{20}quae \Gr{μήκους προσϑαφαίρεσις} « prosthaphaeresis\PrNote{3}{238}{I. e. quantitas modo addenda, modo demenda; \textit{aequatio} Arabum et nostratum.} longitudinis » et \Gr{διάφορα προσϑέσεως} (aut \Gr{δ}. \Gr{ἀφαι}- \Gr{ρέσεως}) « differentiae additionis » (aut « diff. subtractionis ») inscriptae sunt; ergo III columna Albatenii (aequatio anomaliae et centri) est summa \textit{algebrica} columnarum III et IV Ptolemaei, ut infra ostendam. — Albatenii IV est Ptolemaei VIII; reliquae, id est V, VI et VII eundem numerum apud utrumque habent.

\Ln{25}\Name{Ḥabash} f. 42,r.–44,v., 46,r.–48,v., 50,r.–52,v., 54,r.–56,v., 58,r.–60,v., tabulas aequationum eodem quo \Name{al-Battānī} modo conditas praebet.

Duo codicis lapsus etiam emendandi: in III columna p. 116, ult. l., et p. 117, l. 1\textsuperscript{a}, 5° 15′ \AR{يه} legatur pro 5° 14′ \AR{يد}\PrNote{4}{238}{In \textit{Almagesti} ed. Halma, aequatio anomaliae Veneris respondens 174 gradibus perperam 14° 41′ pro 14° 47′ scribitur.}.

Motus longitudinis \textit{planetarum superiorum} et \textit{Veneris} ita in systemate \Name{Ptolemaei} \Ln{30}explicantur. Unicuique horum quatuor planetarum circulus \textit{excentricus} (\Gr{ὁ ἔκκεντρος}) respectu centri Terrae vel eclipticae est, in cuius peripheria centrum \textit{epicycli} movetur; plerumque ab Arabibus eorumque asseclis e nostratibus \textit{deferens} (\textit{al-ḥāmil}) vocatur\PrNote{5}{238}{Apud \Name{Ptolemaeum} interdum \Gr{ὁ φέρων τὸν} \Gr{ἐπίκυκλον ἔκκεντρος} vel \Gr{ὁ ἔκκεντρος κύκλος ἐφ’ οὗ φέ}- \Gr{ρεται τὸ τοῦ ἐπικύκλου κέντρον}.}. Centrum epicycli secundum successionem signorum (ab occasu ad ortum) circumferentiam deferentis ambit, sed motu inaequali tam respectu centri M deferentis quam centri E Terrae; motu aequabili autem circa \Ln{35}punctum E′, a centro M deferentis tanto distans quanto in opposita parte centrum E Terrae. Fictus hic circulus, eiusdem diametri cuius deferens, a \Name{Ptolemaeo} \Gr{ἔκκεντρος τῆς ὁμαλῆς κινήσεως} (seu \Gr{παρόδου}) « excentricus motus aequabilis », ab Arabibus \textit{al-mu‘addil li ’l-masīr} « aequans motum », a nostratibus \textit{aequans} vocatur; merus circulus, non sphaera seu orbis consideratur.

\Nal{239}Centrum epicycli \textit{Veneris} ambitum deferentis conficit anno sidereo Solis; \textit{trium superiorum} aliis temporis intervallis. \textit{Venus} igitur semper est in media cum Sole coniunctione. — \textit{Superiores} uno anno sidereo circumferentiam epicycli absolvunt\PrNote{1}{239}{Planetae omnes in superiore medietate epicycli ad successionem signorum (ab occasu ad ortum) moventur, contra in inferiore. Trium \textit{superiorum} motus in epicyclo adaequat excessum medii motus longitudinis Solis super ipsorum medios motus centri epicycli.}, et quotannis semel (in apogeo vero epicycli consistentes) Soli coniunguntur coniunctione media, semel (in perigeo vero \Ln{5}epicycli) media oppositione opponuntur. \textit{Venus} autem medio motu epicyclum conficit 583 diebus, 22 horis, 15 minutis, seu 19 mensibus circiter solaribus.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,-8);
\coordinate (Ep) at (477.6,409);
\coordinate (M) at (477.6,493.5);
\coordinate (E) at (478,578);
\coordinate (H) at (230,694);
\coordinate (P) at (104.1,752.9);
\coordinate (Q) at (138.9,798.9);
\draw (Ep) circle[radius=319.6];
\draw (M) circle[radius=319.5];
\draw (H) circle[radius=139];
\draw (477.4,89.5) -- (478.1,813);
\draw (Ep) -- (Q);
\draw (E) -- (P);
\fill (Ep) circle[radius=4];
\fill (M) circle[radius=4];
\fill (E) circle[radius=4];
\node at (500,204) {G};
\node at (518,400) {E\rlap{$'$}};
\node at (525.5,485) {M};
\node at (518,570.5) {E};
\node at (228,727) {H};
\node at (66.5,756.5) {P};
\node at (119.5,837.5) {Q};
\node at (495.5,849) {K};
\end{tikzpicture}}

Linea KG absidum excentrici constantem directionem servat respectu stellarum fixarum; in \textit{Venere} et \textit{Marte} coincidit cum linea maximae inclinationis plani excentrici ad planum eclipticae; in \textit{Iove} 20° ab occasu huius lineae deflectit; in \Ln{10}\textit{Saturno} 50° ab ortu. Apogea excentricorum \textit{Saturni, Iovis,} \textit{Martis} semper in boream ab ecliptica vergunt, perigea semper in austrum; at apogeum et perigeum \textit{Veneris} omnes vices subeunt, modo borealem, modo australem latitudinem sortientia, nonnunquam vero in eclipticae plano consistentia. — \Ln{15}Eadem linea KG circa centrum E Terrae motu praecessionis seu fixarum movetur, secum puncta E′ ac M ferens.

In quatuor his planetis excentricitas est EM, cuius duplum EE′. Apogeum epicycli \textit{verum} est quodcumque in exteriore semicircumferentia epicycli punctum in quod cadit \Ln{20}linea recta ex centro E Terrae per centrum H epicycli producta; apogeum epicycli \textit{medium} punctum in quod cadit linea recta ex aequantis centro E′ per centrum epicycli ducta. Medium et verum concurrunt quotiescumque centrum epicycli est in apogeo G aut perigeo K excentrici.

In tribus superioribus linea ex centro epicycli ad planetam ducta, in coniunctionibus et \Ln{25}oppositionibus mediis cum Sole coincidit cum linea medii motus Solis; extra coniunctiones et oppositiones illi est parallela. In inferioribus linea medii motus in excentrico est parallela lineae medii motus Solis.

Circuli antea memorati in diversis ab eclipticae planis iacent; sed quoniam eorum inclinationes sensibiliter non mutant longitudines planetarum, ad explicandos motus longitudinis \Ln{30}\Name{Ptolemaeus} circulos omnes in eodem plano quo ecliptica descriptos esse ponit\PrNote{2}{239}{\textit{Almag.} IX, 6 (ed. Halma, t. II, p. 160). — Alibi, supputationem latitudinum planetarum docens (XIII, 4, ed. Halma, t. II, p. 386, 388, 393-94, 397, 400), demonstrat maximam differentiam additivam aut subtractivam longitudinibus ob \textit{inclinationem} epicycli contingentem esse 2′ in Venere, 3′ in Mercurio, 1′ in Saturno, 1′ in Iove, nullam in Marte (calculis exactius ductis, \Name{Delambre}, in notis ad Almagestum ed. Halma, invenit 1′ 40″, 6′ 55″, 0′ 17″, 0′ 15″, 1′ 31″); maximam autem ex \textit{reflexione} epicycli exorientem 1′ in Venere, 6′ in Mercurio (Halma, II, p. 406, 407; \Name{Delambre} in notis 1′ 0″, 7′ 29″).}, sicut et in Luna fecerat.

Sit ABD ecliptica, GHK deferens, H centrum epicycli dato temporis momento, G apogeum excentrici (cuius longitudo in ecliptica A). Iuxta suum motum medium circa centrum E′ aequantis, centrum epicycli in ecliptica longitudinem Z tenebit; sed iuxta motum verum, sicut \Ln{35}e centro E Terrae cernitur, longitudinem X numerabit. Arcus ZX, differentia inter locum medium et verum, a \Name{Ptolemaeo} \Gr{ἡ ζωδιακὴ ἀνωμαλία} « inaequalitas zodiacalis », ab \Name{Albatenio} Arabibusque « \textit{aequatio\Nal{240} anomaliae et centri} »\PrNote{1}{240}{\textit{Ta‘dīl al-ḥāṣṣah wa ’l-markaz;} eius quantitas enim est etiam differentia inter epicycli apogeum verum et medium, qua uti oportet ad anomaliam mediam in veram convertendam. Quid \textit{centrum} sit infra statim dicam.} vocatur, unde nomen \textit{aequationis} \textit{centri} quo hodierni etiam astronomi utuntur. Hanc aequationem metitur angulus XHZ = E′HE. Ductis perpendicularibus EN et MS ad lineam rectam ZHE′ productam, statim apparet
\LDisp{}{sin aequat. centri $=$ sin $E'HE=R\,\dfrac{NE}{HE}$\,.}

\noindent \Ln{5}Sit \textit{m} quod Arabes et nostrates aevi medii \textit{centrum} (\textit{al-markaz}) vocant, sive arcus eclipticae AZ inter longitudinem apogei excentrici et medium locum planetae interceptus; eum metitur angulus AE′Z in centro aequantis. Sit \textit{e} excentricitas, seu EM = ME′; tunc
\LDisp{}{$NE=E'E\,\dfrac{\sin NE'E}{R}=2e\,\dfrac{\sin m}{R}$\,.}
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\itshape\small,inner sep=1pt}]
\path (0,20);
\coordinate (Ep) at (391,331);
\coordinate (M) at (391,402);
\coordinate (E) at (391,485);
\coordinate (H) at (213,252);
\coordinate (Z) at (124.7,212.7);
\coordinate (X) at (160,182.5);
\coordinate (S) at (424,347.5);
\coordinate (N) at (456.5,361);
\draw (389.5,488) circle[radius=382];
\draw (391,412) circle[radius=239];
\draw (391,106) -- (391,871);
\draw (Z) -- (Ep);
\draw (X) -- (E);
\begin{scope}[dash pattern=on 1.8pt off 1.2pt]
\draw (Ep) -- (N);
\draw (H) -- (M);
\draw (M) -- (449,303);
\draw (E) -- (N);
\end{scope}
\node at (391.5,61) {A};
\node at (418,206) {G};
\node at (85,206) {Z};
\node at (157,144) {X};
\node at (253,240) {H};
\node at (361,295) {E\rlap{$'$}};
\node at (436,329) {S};
\node at (481,351) {N};
\node at (370,419) {M};
\node at (363,512) {E};
\node at (363,682.5) {K};
\node at (390.5,904) {B};
\node at (797.5,485) {D};
\end{tikzpicture}}

\noindent Restat ut $HE=\sqrt{\overline{HN}^2+\overline{NE}^2}=\sqrt{(HS+SN)^2+\overline{NE}^2}$ cognoscamus.
\LDisp{}{$HS=\sqrt{\overline{HM}^2-\overline{MS}^2}$\,,\quad ubi\quad $HM=$ radius deferentis $=\rho$.}
\LDisp{}{$MS=E'M\,\dfrac{\sin ME'S}{R}=e\,\dfrac{\sin m}{R}$\,,}
\LDisp{ergo}{$HS=\sqrt{\rho^2-\left(\dfrac{e\sin m}{R}\right)^2}$\,.}

\noindent \Ln{10}Praeterea $SN=E'N-E'S$
\LDisp{}{$E'N=E'E\,\dfrac{\sin NEE'}{R}=E'E\,\dfrac{\cos NE'E}{R}=2\,e\,\dfrac{\cos m}{R}$}
\LDisp{}{$E'S=E'M\,\dfrac{\sin E'MS}{R}=E'M\,\dfrac{\cos NE'E}{R}=e\,\dfrac{\cos m}{R}$\,.}
\LDisp{Ergo}{$\overline{HE}^2=\Bigl\{\sqrt{\rho^2-\left(\dfrac{e\sin m}{R}\right)^2}+\dfrac{2e\cos m}{R}-\dfrac{e\cos m}{R}\Bigr\}^2+\left(\dfrac{2e\sin m}{R}\right)^2$}
\LDisp{}{$HE=\sqrt{\Bigl\{\sqrt{\rho^2-\left(\dfrac{e\sin m}{R}\right)^2}+\dfrac{e\cos m}{R}\Bigr\}^2+\left(\dfrac{2e\sin m}{R}\right)^2}$\,,}

\noindent \Ln{15}quae est \textit{distantia geocentrica centri epicycli.} Unde demum:
\LDisp{}{sin aequat. centri $=\dfrac{2e\sin m}{\text{dist.\ centri epicycli a Terrae centro}}$\,.}

\noindent \Ln{20}Qua formula, constructionibus geometricis \Name{Ptolemaei} deducta, procul dubio \Name{al-Battānī} aliique multi (ac ipse \Name{Regiomontanus}) tabulam aequationis centri condiderunt aut probaverunt.

Tangentibus adhibitis, regula longe simplicior reperitur:
\LDisp{}{tang aequat. centri $=$ tang $E'HE=R\,\dfrac{NE}{HN}=\dfrac{2e\sin m}{\sqrt{\rho^2-\left(\dfrac{e\sin m}{R}\right)^2}+\dfrac{e\cos m}{R}}$\,;}

\noindent \Ln{25}\textit{R} autem ac \Gr{ρ} unius partis sumptis, ac \textit{e} ad \Gr{ρ} = 1 relata:
\LDisp{}{tang aequat. centri $=\dfrac{2e_1\sin m}{\sqrt{1-(e_1\sin m)^2}+e_1\cos m}$\,.}

\Nal{241}Hac aequatione tam discrepantia cognoscitur ex inaequali centri epicycli motu exoriens, quam differentia inter \textit{anomaliam mediam} (seu arcum epicycli ab apogeo epicycli medio computatum) et \textit{veram} \Gr{ψ} (arcum epicycli ab apogeo vero epicycli numeratum). — Talis aequatio in III columna \Name{Albatenii} exhibetur. — \Name{Ptolemaeus} vero hanc inaequalitatem in ecliptica \Ln{5}exorientem ex centri epicycli motu in deferente (quam « \textit{zodiacalem inaequalitatem} », \Gr{ἡ ζω}- \Gr{διακὴ ἀνωμαλία}, vocat) non solum in constructionibus geometricis, sed etiam in tabulis semper in duas partes distinguit; quarum altera (\Gr{προσϑαφαίρεσις μήκους} « prosthaphaeresis longitudinis ») est aequatio ita simpliciter (\Gr{κατὰ τὸ ἁπλοῦν}) supputata ac si centrum epicycli circumferentiam aequantis perambularet, non deferentis; qua re, $2e_1$ vocata excentricitate aequantis in partibus\Ln{10} decimalibus radii aequantis, radioque ipso aequantis unius partis sumpto, III columnam \Name{Ptolemaei} nos supputare possumus formula
\LDisp{}{tang prosthaphaeresis longitudinis $=\dfrac{2e_1\sin m}{1+2e_1\cos m}$\,,}
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,37);
\coordinate (Ep) at (269.5,343);
\coordinate (M) at (269.5,421);
\coordinate (E) at (270,505);
\coordinate (H) at (118,232);
\coordinate (h) at (72.2,198.4);
\draw (266.75,343) circle[radius=243.5];
\draw (266.75,424.25) circle[radius=242.5];
\draw (269.5,99) -- (269.5,669);
\draw (h) -- (Ep);
\draw (E) -- (h);
\draw (E) -- (H);
\fill (M) circle[radius=4];
\node at (59.5,164) {h};
\node at (133,210) {H};
\node at (297,338) {E\rlap{$'$}};
\node at (296.5,420) {M};
\node at (295.5,499.5) {E};
\end{tikzpicture}}

\noindent sicut in hypothesi excentrici Lunae operandum diximus. Sed quoniam centrum epicycli in circumferentia deferentis, non aequantis, veraciter movetur, distantia centri epicycli a centro aequantis\Ln{15} bis tantum in tota circumferentia deferentis erit 1 (aut 60\textsuperscript{\textit{p}} iuxta veterum usum); pro reliquis omnibus locis igitur prosthaphaeresis longitudinis corrigi debebit. Quaerit ergo \Name{Ptolemaeus} quanto crescat in perigeo, quanto decrescat in apogeo; has correctiones prosthaphaeresibus longitudinis afferendas in IV columna suarum tabularum (\Gr{διάφορα προσϑέσεως} aut \Gr{διάφορα ἀφαιρέσεως}) constituit. Res e sequenti diagrammate clarior apparebit. Prosthaphaeresim \Ln{20}longitudinis, seu III columnam, \Name{Ptolemaeus} supputat ac si centrum epicycli in puncto \textit{h} aequantis esset, non in puncto H deferentis; loco igitur verae anomaliae zodiacalis (seu aequationis centri) EHE′ considerat angulum EhE′ (prosthaphaeresim longitudinis). Error inde proveniens est angulus hEH, modo prosthaphaeresi addendus, modo demendus; in IV columna \Name{Ptolemaei} \Ln{25}exhibetur. — Summa algebrica columnarum III et IV aequationem centri conficit. Sed \Name{Ptolemaeus} ipse XI, 10 (ed. Halma t. II, p. 295) haec monet: « Hic vero, utpote in Syntaxi, oportebat talem distinctionem inaequalitatis zodiacalis ante oculos facere, ideoque in duabus columnis collocare; sed in eius usu etiam una columna, ex summa algebrica\Ln{30} illarum duarum collecta, sufficiet » (\Gr{ἐνϑάδε μὲν οὖν, ὡς ἐν συντάξει, προσῆκον ἦν τὴν} \Gr{τοιαύτην διάκρισιν τῆς ζωδιακῆς ἀνωμαλίας ὑπ’ ὄψιν ποιήσασϑαι, καὶ διὰ τοῦτο ἐν δυσὶ σελιδίοις ἐκϑέσϑαι}, \Gr{ἐπὶ μέντοι τῆς χρείας αὐτῆς ἀπαρκέσει καὶ ἓν σελίδιον ἐκ τῆς ἀμφοτέρων τούτων προσϑαφαιρέσεως} \Gr{ἐπισυνηγμένον}).

Alteram correctionem nunc longitudini inferre oportet ob varium planetae situm in circumferentia\Ln{35} \textit{epicycli.}

Sit planeta in T; quaeritur arcus XY seu angulus XEY. Perpendiculari Tt ducta:
\LDisp{}{sin $XEY=R\,\dfrac{Tt}{ET}=R\,\dfrac{Tt}{\text{dist.\ geocentr.\ planetae}}$}
\LDisp{}{$Tt=\dfrac{TH\times\sin XHT}{R}=\dfrac{r\sin\psi}{R}$\,,}

\noindent ubi \textit{r} est radius epicycli notus, in partibus qualium 60 radium deferentis et aequantis conficiunt.

\Ln{40}Distantia autem planetae a centro Terrae est
\LDisp{}{$ET=\sqrt{(EH+Ht)^2+Tt^2}$\,;}

\noindent \Nal{242}sed EH = distantia geocentrica centri epicycli, antea reperta,
\LDisp{}{$Ht=\dfrac{TH\times\sin HTt}{R}=\dfrac{r\cos\psi}{R}$\,,}
\LDisp{ergo}{$ET=\sqrt{\left(\text{dist.\ centri epicycli}+\dfrac{r\cos\psi}{R}\right)^2+\left(\dfrac{r\sin\psi}{R}\right)^2}$\,.}
\LDisp{Demum}{sin aequat. anomaliae $=\dfrac{r\sin\psi}{\text{distantia geocentrica planetae}}$\,.}
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,-22);
\coordinate (Ep) at (471,340);
\coordinate (M) at (471,424);
\coordinate (E) at (471,507);
\coordinate (H) at (258,340);
\coordinate (T) at (183,396);
\coordinate (t) at (237,323.5);
\coordinate (Z) at (87.2,340);
\coordinate (X) at (142.5,249.5);
\coordinate (Y) at (80.3,356.4);
\draw (469.5,511.5) circle[radius=419];
\draw (470,425) circle[radius=226.6];
\draw (H) circle[radius=95.5];
\draw (471,89) -- (471,935);
\draw (Z) -- (Ep);
\draw (X) -- (E);
\draw (Y) -- (E);
\draw (H) -- (T);
\draw[dash pattern=on 1pt off 1.2pt] (T) -- (t);
\fill (M) circle[radius=4];
\node at (470,56.5) {A};
\node at (501.5,169.5) {G};
\node at (121.5,220) {X};
\node at (189,255) {x};
\node at (247,298) {t};
\node at (61.5,315.5) {Z};
\node at (510,333) {E\rlap{$'$}};
\node at (52.5,373.5) {Y};
\node at (271,374) {H};
\node at (508,425) {M};
\node at (171.5,431) {T};
\node at (503,516) {E};
\node at (926,506.5) {D};
\node at (508,678.5) {K};
\node at (485.5,970.5) {B};
\end{tikzpicture}}

\Ln{5}Haec \textit{aequatio anomaliae} (\Gr{ἀνωμαλίας προσϑαφαίρεσις}) est differentia inter verum locum centri epicycli et verum locum planetae in ecliptica, seu est arcus eclipticae contentus linea veri loci centri epicycli et linea veri loci planetae. — Tangentibus adhibitis, formula fit:
\LDisp{}{tang aequat. anomaliae $=$ tang $XEY=R\,\dfrac{Tt}{Et}$}
\LDisp{}{$Et=EH+Ht=$ dist. centri epicycli $+\,\dfrac{r\cos\psi}{R}$}
\LDisp{}{tang aequat. anomaliae $=\dfrac{r\sin\psi}{\text{dist.\ centri epic.}+\dfrac{r\cos\psi}{R}}$\,,}

\noindent \Ln{10}vel, R = 1 facto ut etiam radio deferentis, et \textit{r} in partibus decimalibus radii deferentis sumpto:
\LDisp{}{tang aequat. anomaliae $=\dfrac{r_1\sin\psi}{\text{dist.\ centri epic.}+r_1\cos\psi}$\,.}

\Ln{15}E constructionibus factis colligitur:

1.° Aequationem centri nullam fieri, centro epicycli apogeum aut perigeum excentrici (deferentis) occupante; maximam in binis punctis mediis. Locis deferentis diametraliter oppositis aequalem esse, sicut et locis utrimque ab apogeo aut a perigeo deferentis aeque distantibus.

2.° Aequationem centri esse centro medio subducendam in priore semicirculo AYB \Ln{20}(in quo longitudo X veri centri praecedit longitudinem Z centri medii), addendam in posteriore. — Contrario modo eandem aequationem centri esse anomaliae mediae addendam et subducendam.

3.° Aequationem anomaliae nullam esse cum, centro epicycli apogeum aut perigeum excentrici (deferentis) obtinente, planeta apogeum aut perigeum epicycli occupet; tunc enim epicycli apogeum et perigeum vera cum mediis coincidunt. Maximam quando centrum epicycli \Ln{25}in perigeo excentrici sit, planeta autem in eo epicycli puncto quod designatur linea tangente ex centro mundi ad circumferentiam epicycli ducta.

4.° Aequationem anomaliae in priore semicirculo epicycli addendam esse longitudini veri centri, in posteriore demendam.

Una columna sufficeret ad aequationem anomaliae exhibendam si centrum epicycli eandem \Ln{30}semper distantiam a centro Terrae servaret. Quod cum non fiat, ad aequandos motus absque nimio tabularum numero oportebit variationes aequationibus contingentibus ob diversas distantias indicare per minuta proportionalia. Quoniam variatio a perigeo ad apogeum in his quinque planetis adeo est magna, ut minuta proportionalia, si simpliciter constituantur sicut in Luna factum est, errores sensibiles gignant, \Name{Ptolemaeus}, quem \Name{al-Battānī} sequitur, in VI columna\Ln{35} aequationem anomaliae pro media distantia centri epicycli a Terra posuit; in V quantitatem a sexta demendam ut aequatio pro maxima epicycli distantia exeat; in VII excessum aequationis pro minima distantia super aequationem pro media; in VIII demum minuta proportionalia\Nal{243} ad aequationes eruendas in distantiis intermediis. Haec minuta proportionalia supputata sunt pro maximis aequationibus, nempe iis quae contingunt in tangente a centro Terrae ad circumferentiam epicycli ducta; correctiones enim aequationum ceteris epicycli punctis contingentium eandem proportionem sensibiliter servant (cfr. \textit{Almag.} XI, 10, ed. Halma t. II, \Ln{5}p. 296–99). — Ergo, iis comparatis quae de tabulis lunaribus diximus (p. 225), praecepta \Name{Albatenii} t. I, p. 113–114, facile intelligentur.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (260,3.5);
\draw (545,388) circle[radius=282.5];
\draw (545.5,546) circle[radius=283.4];
\draw (544.5,468.5) circle[radius=78.6];
\draw (545,105) -- (545,830);
\fill (545,468.5) circle[radius=4];
\fill (545,627) circle[radius=4];
\node at (558,72) {G};
\node at (578,369) {M};
\node at (575.5,467.5) {F};
\node at (572,572) {E\rlap{$'$}};
\node at (577,619) {E};
\node at (567,684) {K};
\end{tikzpicture}}

Perplexior res est in \textit{Mercurio;} in quo centrum M deferentis\PrNote{1}{243}{In \textit{Hypothesibus} ed. Halma p. 48, l. 10, centra aequantis et deferentis Mercurii intra eclipticae vel Terrae centrum et limitem \textit{australem} (\Gr{νότιον} \Gr{πέρας}) collocantur; sed forte error est illius parum bonae editionis pro \textit{boreali.}} non obtinet medium locum inter centrum E′ aequantis et centrum E Terrae, sed circellum (ab Arabibus \textit{al-mudīr} « revolventem » vocatum) ambit, cuius centrum F ab M et ab E′ tanto \Ln{10}distat quanto centrum aequantis a centro Terrae. Qua re interdum centrum deferentis in centrum aequantis cadit; tunc punctum apogei deferentis perigeum aequantis obtinet, amboque circuli coincidunt\PrNote{2}{243}{Excentrici (deferentis) radio 60\textsuperscript{\textit{p}} sumpto, distantia puncti E ab E′, sicut E′ ab F, in \textit{Almagesto} 3\textsuperscript{\textit{p}} statuitur; qua re excentricitas deferentis intra 3\textsuperscript{\textit{p}} et 9\textsuperscript{\textit{p}} variat. In serioribus \textit{Hypothesibus,} p. 48, distantia E ab E′ 3\textsuperscript{\textit{p}} servata, radius FE′ circelli 2\textsuperscript{\textit{p}} 50′ sumitur, ita ut excentricitas intra 3\textsuperscript{\textit{p}} et 8\textsuperscript{\textit{p}} 40′ variet. Hinc fractiones apud \Name{Tannery}, \textit{Recherches sur l’hist. de l’astr. ancienne,} p. 251, l. 4-8, intelliguntur.}. Linea absidum aequantis circa E ad motum praecessionis movetur sicut in reliquis planetis. Centrum epicycli circumferentiam deferentis \Ln{15}secundum successionem signorum uno anno sidereo Solis conficit; eodemque tempore, contra successionem signorum (ab ortu ad occasum) centrum deferentis circellum revolventem perambulat, et linea absidum deferentis integrum circulum describit; unde fit ut, ob summam horum aequalium sed contrariorum motuum, bis in anno \Ln{20}sidereo centrum epicycli apogeum excentrici (deferentis) teneat, bis perigeum. Eadem causa semper tanta est distantia angularis apogei aequantis ab apogeo deferentis quanta, in opposita parte, a centro epicycli. — Medius motus centri epicycli medium motum longitudinis Solis adaequat; Mercurius autem diebus circiter 115, horis 21, minutis 5, epicyclum suum motu medio absolvit. — Minima epicycli distantia a Terra tum \Ln{25}contingit cum centrum epicycli ex alterutra parte ab apogeo aequantis 120° circuli gradibus absit; non vero cum perigeum fixum aequantis aut perigeum mobile deferentis teneat. Idque ob aequales sed contrarios motus centri epicycli et centri deferentis. — Linea absidum aequantis est in \Ln{30}linea maximae inclinationis plani excentrici ad planum eclipticae; apogeum et perigeum modo borealia, modo australia, modo in eclipticae plano consistunt.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (40,38.5);
\coordinate (E) at (779,970);
\coordinate (Ep) at (779.5,851);
\coordinate (M) at (779.5,601);
\coordinate (F) at (779,726);
\coordinate (I) at (864.7,635);
\coordinate (N) at (838.6,913.7);
\coordinate (H) at (425,475);
\coordinate (T) at (245,480);
\coordinate (X) at (260,244.4);
\coordinate (Z) at (229.3,267.5);
\coordinate (Y) at (121.8,366.9);
\draw (E) ++(214.6:892) arc[start angle=214.6, end angle=253.6, radius=892];
\draw (779.5,115) -- (779.5,1153);
\draw (H) circle[radius=177];
\draw (F) circle[radius=125];
\draw (E) -- (X);
\draw (Ep) -- (Z);
\draw (E) -- (Y);
\draw (H) -- (T);
\draw (F) -- (I);
\begin{scope}[dash pattern=on 1.6pt off 1.4pt]
\draw (H) -- (M);
\draw (M) -- (I);
\draw (I) -- (Ep);
\draw (Ep) -- (N);
\draw (N) -- (E);
\end{scope}
\draw (F) ++(-90:30) arc[start angle=-90, end angle=-47, radius=30];
\draw (F) ++(-90:37) arc[start angle=-90, end angle=-47, radius=37];
\draw (Ep) ++(-90:30) arc[start angle=-90, end angle=-133.3, radius=30];
\draw (Ep) ++(-90:37) arc[start angle=-90, end angle=-133.3, radius=37];
\node at (821.5,130.5) {G};
\node at (259,203.5) {X};
\node at (196.5,250) {Z};
\node at (343.5,277) {P};
\node at (251.5,339.5) {Q};
\node at (102.5,347) {Y};
\node at (454,442.5) {H};
\node at (209,502.5) {T};
\node at (812,580) {M};
\node at (884.5,613) {I};
\node at (747,726.5) {F};
\node at (815,822) {E\rlap{$'$}};
\node at (876.5,917) {N};
\node at (805.5,992) {E};
\node at (826,1151.5) {K};
\end{tikzpicture}}

Nunc Mercurii aequationes supputemus. Sit GK linea absidum aequantis; dato temporis momento centrum M \Ln{35}deferentis motu suo retrogrado ad punctum I pervenisse ponatur. Ob ea quae antea dixi, centrum epicycli tunc in H erit, ita ut angulus GE′H (seu centrum medium \textit{m}) aequetur angulo GFI. Erit X longitudo apogei veri P epicycli, \Nal{244}Z (in linea recta ZHE′) longitudo apogei medii Q epicycli; ergo, planeta in T (cuius longitudo vera Y) exsistente, QT anomalia media, PT anomalia vera.

E tabulis mediorum motuum colliguntur \textit{m} et arcus QT; nota est quoque excentricitas \textit{e} = EE′ = E′F = FI. — In triangulo isosceli IFE′ est
\LDisp{}{$IE':E'F=\sin IFE':\sin FIE'$}
\LDisp{vel}{$IE':\;e\;=\sin\,(180^\circ-m):\sin\left(\dfrac{m}{2}\right)$\,,}
\LDisp{unde}{$IE'=\dfrac{e\sin(180^\circ-m)}{\sin\left(\dfrac{m}{2}\right)}=\dfrac{e\sin m}{\sin\left(\dfrac{m}{2}\right)}$\,;}
\LDisp{et quia}{$\sin m=\sin 2\left(\dfrac{m}{2}\right)=2\sin\left(\dfrac{m}{2}\right)\cos\left(\dfrac{m}{2}\right)$\,,}
\LDisp{erit demum}{$IE'=2e\cos\left(\dfrac{m}{2}\right)$\,.}

\Ln{5}\Ln{10}In triangulo E′IH est angulus\quad $IE'H=m+\dfrac{m}{2}$\,,\quad radius autem deferentis IH = 60\textsuperscript{\textit{p}};
\LDisp{ergo}{$E'H=\dfrac{IE'\times\cos IE'H}{R}+\sqrt{\overline{IH}^2-\left(\dfrac{IE'\times\sin IE'H}{R}\right)^2}$}
\LDisp{}{$E'H=\dfrac{2e}{R}\cos\left(\dfrac{m}{2}\right)\cos\left(m+\dfrac{m}{2}\right)+\sqrt{60^2-\left[\dfrac{2e}{R}\cos\left(\dfrac{m}{2}\right)\sin\left(m+\dfrac{m}{2}\right)\right]^2}$}

\noindent quae est \textit{distantia centri epicycli a centro aequantis.} Eam \Gr{Δ} vocemus.

Nunc ad rectam HE′, quantum necesse est productam, perpendicularis EN ducatur. In \Ln{15}triangulo rectangulo E′NE:
\LDisp{}{$NE=E'E\,\dfrac{\sin NE'E}{R}=\dfrac{e\sin m}{R}$\,,\qquad $E'N=E'E\,\dfrac{\sin E'EN}{R}=\dfrac{e\cos m}{R}$\,;}

\noindent ergo in triangulo HNE: \textit{distantia geocentrica centri epicycli} $=HE=\sqrt{(E'H+E'N)^2+\overline{NE}^2}$
\LDisp{}{$=\sqrt{\left(\Delta+\dfrac{e\cos m}{R}\right)^2+\left(\dfrac{e\sin m}{R}\right)^2}$\,.}

\noindent \Ln{20}Et in eodem triangulo HNE:
\LDisp{}{sin \textit{aequat. centri} $=$ sin $E'HE=R\,\dfrac{NE}{HE}=\dfrac{e\sin m}{\text{dist.\ geocentr.\ centri epicycli}}$\,.}

\noindent Supputatio autem \textit{aequationis anomaliae} (seu anguli HEY = arcus XY) eodem modo quo in reliquis planetis fit. \textit{Tabulae Mercurii} sicut in reliquis planetis docui institutae sunt.

Tabularum omnium elementa, tam in sexagesimis radii deferentis 60\textsuperscript{\textit{p}} sumpti quam in \Ln{25}decimalibus eiusdem radii 1\textsuperscript{\textit{p}} facti, haec sunt:
\begin{LBlock}{17.0mm}{38.4mm}
\DL{\mbox{}\rlap{\hspace*{50.10mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Excentricitas aequantis\PrMark{1}}}}}\rlap{\hspace*{111.30mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Radius epicycli in distantia media.}}}}}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{Saturno}}}\rlap{\hspace*{44.10mm}\smash{\llap{6}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{52.40mm}\smash{\llap{50′}}}\rlap{\hspace*{54.60mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{57.40mm}\smash{\rlap{0.113888 ...}}}\rlap{\hspace*{95.90mm}\smash{\llap{6}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{103.30mm}\smash{\llap{30′}}}\rlap{\hspace*{106.00mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{108.90mm}\smash{\rlap{0.108333 ...}}}}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{Iovi}}}\rlap{\hspace*{44.10mm}\smash{\llap{5}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{52.40mm}\smash{\llap{30′}}}\rlap{\hspace*{54.60mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{57.40mm}\smash{\rlap{0.091666 ...}}}\rlap{\hspace*{95.90mm}\smash{\llap{11}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{103.30mm}\smash{\llap{30′}}}\rlap{\hspace*{106.00mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{108.90mm}\smash{\rlap{0.191666 ...}}}}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{Marti}}}\rlap{\hspace*{44.10mm}\smash{\llap{12}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{52.40mm}\smash{\llap{0′}}}\rlap{\hspace*{54.60mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{57.40mm}\smash{\rlap{0.2}}}\rlap{\hspace*{95.90mm}\smash{\llap{39}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{103.30mm}\smash{\llap{30′}}}\rlap{\hspace*{106.00mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{108.90mm}\smash{\rlap{0.658333 ...}}}}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{Veneri}}}\rlap{\hspace*{44.10mm}\smash{\llap{2}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{52.40mm}\smash{\llap{30′}}}\rlap{\hspace*{54.60mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{57.40mm}\smash{\rlap{0.041666 ...}}}\rlap{\hspace*{95.90mm}\smash{\llap{43}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{103.30mm}\smash{\llap{10′}}}\rlap{\hspace*{106.00mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{108.90mm}\smash{\rlap{0.719444 ...}}}}
\DL{\mbox{}\rlap{\hspace*{20.90mm}\smash{\rlap{Mercurio}}}\rlap{\hspace*{44.10mm}\smash{\llap{3}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{52.40mm}\smash{\llap{0′}}}\rlap{\hspace*{54.60mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{57.40mm}\smash{\rlap{0.05}}}\rlap{\hspace*{95.90mm}\smash{\llap{22}\rlap{\textsuperscript{\textit{p}}}}}\rlap{\hspace*{103.30mm}\smash{\llap{30′}}}\rlap{\hspace*{106.00mm}\smash{\makebox[0pt][c]{=}}}\rlap{\hspace*{108.90mm}\smash{\rlap{0.375}}}}
\end{LBlock}\PrText{1}{244}{Quae Veneri et Superioribus est duplum excentricitatis deferentis.}

\Nal{245}Eadem in \textit{Canopi inscriptione,} anno 10 Antonini (seu annos fere sex post Almagestum) condita, quae radices vel fundamenta (\Gr{ἀρχαὶ}) caelestium motuum praebet, et ad calcem Hypothesium plerumque adiungitur (ed. Halma p. 57–58); in \textit{Hypothesibus} autem, inscriptione illa serioribus, radius epicycli Mercurii 22\textsuperscript{\textit{p}} 15′ = 0.3708333 ..., excentricitas aequantis Saturni\Ln{5} 6\textsuperscript{\textit{p}} 40′ = 0.11111 ... statuuntur\PrNote{1}{245}{Apud \Name{Tannery}, \textit{Recherches,} p. 251, qui Hypotheses sequitur, emendentur radius epicycli Veneris (false 0.71777...), Martis (false 0.65333...), et excentricitas aequantis Iovis (false 0.09666...).}.
\NHead{T27}{\textit{Ad pag. 138-139.} — \textbf{Stationes planetarum.}}{Ad pag. 138-139. \9040\024 Stationes planetarum.}

De his tabulis cfr. cap. XLVI (t. I, p. 114) et adp. spuriam D (t. I, p. 147).

A \textit{Ptolemaicis} XII, 7 (ed. Halma t. II, p. 354–55) propterea in minutis discrepant, quod \Name{Ptolemaeus} non \textit{centrum verum} sed \textit{medium} (\Gr{τὸ περιοδικὸν μῆκος}) tanquam tabularum \Ln{10}argumentum sumpsit. Sed congruunt cum \Name{Theonis} t. III, p. 11–15, quo collato facile fuit numeros codicis probare\PrNote{2}{245}{Sed apud \Name{Theonem} perperam I statio Iovis sub 42° et 54° argumenti est 124° \textit{21}′ et 128° \textit{46}′ loco 124° \textit{28}′ et 128° \textit{43}′ ut recte \Name{al-Battānī} habet. Praeterea, \Name{Schiaparelli} monente, falsa erant minuta stationum Martis sub 90° apud \Name{Theonem} et codicem \Name{Escurialensem} (25′ et 35′ loco iustorum 22′ et 38′.}. Animadvertendum etiam est summam stationum semper 360° esse; nam, ut e sequentibus patebit, si 180° — \Gr{ψ} est anomalia aequata priorem stationem seu initium regressus efficiens, 180° + \Gr{ψ} erit anomalia aequata alteram stationem seu finem regressus gignens.

Breviter doctrinam Ptolemaicam stationum (\Gr{στηριγμοί}) et regressuum (\Gr{προηγήσεις}) planetarum \Ln{15}exponam (\textit{Almag.} XII, 1–7, ed. Halma t. II, p. 312–355), ut ratio tabularum supputandarum cognoscatur.

E centro Terrae linea recta ad situm planetae in circumferentia epicycli ducatur; protrahaturque ita ut epicyclum secet. Quotiescumque ratio dimidiae rectae epicyclo contentae ad partem rectae exteriorem maior est ratione velocitatis epicycli (in circumferentia deferentis) \Ln{20}ad velocitatem planetae (in circumferentia epicycli) planeta \textit{retrogradus} est; quotiescumque vero hae rationes aequantur, planeta est \textit{stationarius.}

Vidimus (p. 238) centrum epicycli aequabili motu moveri circa punctum quoddam diversum a centro Terra et a centro deferentis. Elongatio media centri epicycli a longitudine apogei, sive centrum medium (p. 240), sit \textit{m}; quaeritur quantum motu vero respectu centri \Ln{25}Terrae moveatur epicyclus dum motu medio parvum angulum \textit{a} perambulat. Supputentur aequationes centri respondentes quantitatibus \textit{m} + \textit{a} et \textit{m}; aequationum differentia subtrahatur aut addatur, pro opportunitate, arcui \textit{a}; exibit arcus motu vero ab epicycli centro confectus, seu \textit{velocitas vera epicycli} tunc temporis. Qua cognita, tempus \textit{t} respondens medio motui \textit{a} e tabulis eruatur; facile tunc erit medium motum anomaliae (seu planetae in epicyclo) \Ln{30}correspondentem deducere, cui addendum aut subtrahendum erit quod subtractum aut additum est arcui \textit{a}\PrNote{3}{245}{I. e. addendum quod antea subtractum erat etc.}; exibit \textit{velocitas vera planetae} in epicyclo.

Nunc quantum, in initio regressus aut initio progressus, planeta ab apogeo vero epicycli distat cognoscere oportet. Ex centro E Terrae, linea recta epicyclum secans duobus punctis T et K hac ratione ducatur, ut $\dfrac{\mathrm{TK}}{2}$ (seu LT) sit ad TE sicut velocitas epicycli ad velocitatem planetae;\Ln{35} erit igitur T punctum epicycli in quo planeta stationarius cernitur et incipit regredi. Ducatur HL, necessario perpendicularis ad TK.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,7.8);
\coordinate (H) at (196.5,267);
\coordinate (E) at (192,755);
\coordinate (K) at (96.5,185);
\coordinate (T) at (128.7,377.5);
\coordinate (L) at (112.6,281.1);
\draw (H) circle[radius=129.5];
\draw (196.5,137.5) -- (E);
\draw (K) -- (E);
\begin{scope}[dash pattern=on 1.2pt off 1.4pt]
\draw (H) -- (L);
\draw (H) -- (T);
\end{scope}
\node at (209,102) {P};
\node at (91.5,154) {K};
\node at (230.5,261.5) {H};
\node at (92,285) {L};
\node at (96.5,407.5) {T};
\node at (222,426.5) {D};
\node at (232,781) {E};
\end{tikzpicture}}

\Nal{246}Ob constructiones factas nota est ratio LT ad TE, ergo et 2LT (seu KT) ad TE, et KE ad TE. — Recta HD nota est, quia radius epicycli; HE, quia distantia centri epicycli a centro Terrae, supputanda regulis alibi a me expositis; fiunt igitur notae PE ac DE. Sed est\PrNote{1}{246}{Si ex puncto extra circulum ducantur duae secantes, rectangulum contentum altera secante ipsiusque portione exteriore aequabitur rectangulo contento altera secante ipsiusque portione exteriore (corollarium prop. 36\textsuperscript{ae} libri III \Name{Euclidis}).} PE × DE = KE × TE; vidimus autem rationem KE ad TE notam esse; qua re etiam singulae\Ln{5} KE, TE innotescent, unde quoque KT, eius dimidia pars LT, et LE.
\LDisp{}{Angulus LHT notus ex regula\quad sin $LHT=R\,\dfrac{LT}{HT}$\,,}
\LDisp{}{angulus HEL notus ex regula\quad cos $HEL=R\,\dfrac{LE}{HE}$\,;}

\noindent noti igitur ang. LHE = 90° — HEL, ang. THD = LHE — LHT, et arcus TD quaesitus ut innotesceret epicycli punctum in quo planeta esset stationarius \Ln{10}regressumque inciperet si \textit{centrum epicycli non moveretur.} — Ad cognoscendam alteram stationem et initium progressus sufficit in dextera parte epicycli omnia repetere quae in sinistra exposui; patebit quoque, \textit{situ epicycli non mutato,} initium regressus et initium progressus aequaliter ab apogeo vero epicycli distare.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (37,21);
\coordinate (H) at (229.5,306.5);
\coordinate (Ep) at (696,345);
\coordinate (E) at (705,485);
\coordinate (Q) at (75,293.8);
\coordinate (P) at (84.4,252);
\coordinate (T) at (289,449.6);
\coordinate (h) at (217,350);
\draw (H) circle[radius=155];
\draw (677.5,48) -- (712,595);
\draw (Q) -- (Ep);
\draw (P) -- (E);
\draw (T) -- (E);
\draw[dash pattern=on 1.6pt off 1.6pt] (h) -- (E);
\node at (61.5,214) {P};
\node at (49.5,298) {Q};
\node at (242.5,271) {H};
\node at (218,375.5) {h};
\node at (378,352) {D};
\node at (363,414) {d};
\node at (292,484) {T};
\node at (725,322) {E\rlap{$'$}};
\node at (728.5,491.5) {E};
\end{tikzpicture}}

\Ln{15}Quaeritur nunc \textit{verus} epicycli arcus quem planeta ab initio ad medium retrogradationis perambulat.

Sit E centrum Terrae, E′ aequantis, H epicycli; ergo P apogeum epicycli verum, D perigeum epicycli verum, Q apogeum epicycli medium. Sit T planeta in eo epicycli puncto in \Ln{20}quo regredi incipit. Arcus TD iam e praecedentibus notus; eum tamen planeta in dimidia parte regressus praecise non absolvit, nam, accedente planeta in epicyclo ad perigeum verum D, centrum epicycli ab apogeo deferentis amplius elongatur. Hoc est, in medio verae retrogradationis centrum epicycli \Ln{25}in \textit{h,} perigeum verum epicycli in \textit{d} erit; ergo verus retrogradationis arcus Td, qui prope innotescet cum noto angulo DET subtrahatur angulus quem linea veri motus epicycli describit tempore dimidiae retrogradationis suppositae TD. Medius motus epicycli hoc temporis spatio directe e tabulis elicitur; sitque \textit{n.} Accipiantur aequationes centri respondentes centro medio \textit{m,} antea memorato, et quantitati \textit{m} + \textit{n}; aequationes repertae suis mediis centris addantur aut \Ln{30}subducantur, pro opportunitate; exibunt centra vera, quorum differentia erit arcus ab epicyclo motu vero absolutus tempore dimidiae retrogradationis TD. Arcus ille dematur de noto angulo DET; prope relinquetur verus arcus retrogradationis quaesitus, cuius duplum erit fere verus arcus a planeta contra successionem signorum descriptus tempore totius regressus. Solutio quidem adproximata, sed sufficiens.

\Ln{35}Inde constructio tabularum patet. Via nunc descripta, \Name{Ptolemaeus} priorem et alteram stationem quaerit pro maxima, media, minima distantia centri epicycli a centro Terrae. Sit I differentia inter maximam et mediam distantiam epicycli, II differentia inter distantiam centri epicycli in quodam dato deferentis puncto et distantiam mediam, III differentia inter stationem pro epicyclo apogeum deferentis occupante et stationem pro epicyclo in media distantia; ponit tunc
\LDisp{}{statio pro dato epicycli situ in deferente $=$ statio pro media distantia $\pm\,\dfrac{\mathit{II}\times\mathit{III}}{\mathit{I}}$\,.}

\noindent \Ln{40}\Nal{247}Similiter procedens quoque in iis epicycli situbus qui inter mediam et minimam distantiam centri epicycli a Terra sunt, stationes ad senos gradus elongationis \textit{mediae}\PrNote{1}{247}{\textit{Verae} in tabulis \Name{Theonis} et \Name{al-Battānī.}} epicycli ab apogeo deferentis constituit. Quo in faciendo ponit stationes illas crescere aut decrescere proportionaliter ad decrementum aut incrementum distantiae geocentricae epicycli respectu distantiae\Ln{5} mediae; quod, licet verum non sit, insensibilem tamen errorem gignit. — Binae columnae in tabulis singulis planetis assignatae exhibent anomalias veras seu aequatas (\Gr{αἱ τῆς} \Gr{διευκρινημένης ἀνωμαλίας ἀποχαὶ ἀπὸ τῶν φαινομένων ἀπογείων τῶν ἐπικύκλων}) priorem alteramque stationem gignentes.
\NHead{T28}{\textit{Ad pag. 140-141.} — \textbf{Latitudines planetarum.}}{Ad pag. 140-141. \9040\024 Latitudines planetarum.}

\Ln{10}De his tabulis agit auctor cap. XLVII (t. I, p. 115–116); sumptae ex \textit{Almagesto} XIII, 5 (ed. Halma, t. II, p. 412–13). In edit. Halma obliquitas Mercurii sub 30° vel 330° perperam 45′ loco 55′ est; de minutis autem maximae latitudinis australis Saturni (ed. Halma 3° 4′) videas t. I, p. 116, adn. 8. — In ultima columna pag. 141 \textit{gradus} et \textit{minuta} scripsi, codice Escurialensi fretus; sed \textit{minuta} et \textit{secundae} sunt.

\Ln{15}De inscriptione ad dexterum latus pag. 140, egi t. I, p. 282.

Doctrinam latitudinum planetarum, summopere perplexam, \Name{Ptolemaeus} XIII, 1-6 (ed. Halma t. II, p. 367–416) perobscure exponit; eandem nunc breviter docere conabor, ut tabularum constructio pateat.

A \textit{tribus superioribus planetis} ordiamur, quorum latitudo ex duabus partibus constat: \Ln{20}inclinatione plani deferentis respectu plani eclipticae, et inclinatione plani epicycli ad planum deferentis\PrNote{2}{247}{Numerantur in circulo maximo perpendiculari ad planum eclipticae per cuius polos transit; \textit{Almag.} XIII, 3 (ed. Halma, t. II, p. 375–76).}. Immutabilis prior; variabilis altera, nam epicycli apogeum (et perigeum) verum quemdam circellum (\Gr{κυκλίσκος}) perpendicularem ad planum deferentis, in cuius circumferentia centrum suum habet, hac lege describit: quod semicircumferentiam circelli absolvit dum epicycli centrum ab altero nodorum (seu ab altero intersectionis locorum deferentis et plani eclipticae) \Ln{25}ad alterum pervenit; unde consequitur apogeum verum (et perigeum) inaequali motu circellum perambulare, et revolutiones motu aequabili non circa proprium circelli centrum absolvere sed circa aliud punctum circumferentiae deferentis quod a circelli centro eadem ratione distet qua centrum deferentis a centro Terrae\PrNote{3}{247}{\textit{Almag.} XIII, 2 (ed. Halma, t. II, p. 373): \Gr{τὰς} \Gr{μέντοι πρὸς ὁμαλὴν κίνησιν περιφορὰς οὐ περὶ τὸ ἴδιον} \Gr{κέντρον ἔχουσιν ἀποτελουμένας, περί τι δὲ ἕτερον τὸ} \Gr{ποιῆσον τὴν αὐτὴν ἐκκεντρότητα πρὸς τὸν κυκλίσκον τῇ} \Gr{κατὰ μῆκος τοῦ ἀστέρος πρὸς τὸν διὰ μέσων τῶν ζωδίων} \Gr{κύκλον}.}. Centro epicycli in nodis exstante, linea apogei perigeique epicycli cum plano simul deferentis et eclipticae coincidit; extra nodos apogea epicycli semper \Ln{30}inter planum deferentis planumque eclipticae consistunt, perigea ultra planum deferentis. Hinc elucet maximam latitudinem contingere planetis superioribus in perigeo vero epicycli.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (300,-50);
\coordinate (H) at (386,369);
\coordinate (E) at (400,1240);
\coordinate (D) at (585,58);
\coordinate (A) at (190,680);
\coordinate (T) at (38,483);
\coordinate (K) at (234,610);
\coordinate (L) at (441,410);
\coordinate (B) at (624,530);
\coordinate (N) at (389,610);
\draw (388,369.5) circle[radius=368];
\draw (20,368) -- (756,366);
\draw (D) -- (A);
\draw (H) -- (E);
\draw (B) -- (E);
\begin{scope}[dash pattern=on 2pt off 1.6pt]
\draw (T) -- (H);
\draw (T) -- (L);
\draw (T) -- (K);
\draw (T) -- (E);
\draw (K) -- (B);
\draw (K) -- (N);
\draw (K) -- (E);
\draw (L) -- (B);
\draw (L) -- (E);
\end{scope}
\node at (613,31) {D};
\node at (-10,370) {G};
\node at (374,325) {H};
\node at (794,367) {Z};
\node at (470,403) {L};
\node at (14.5,494.5) {T};
\node at (651.5,523.5) {B};
\node at (190,617) {K};
\node at (362,649) {N};
\node at (174.5,712.5) {A};
\node at (407,1281) {E};
\end{tikzpicture}}

In plano ad planum eclipticae perpendiculari sit EB communis horum planorum sectio, EH eiusdem plani perpendicularis et plani deferentis sectio, DHA sectio plani perpendicularis et plani epicycli, E centrum Terrae et eclipticae, H centrum epicycli ZDGA. Planum epicycli \Ln{35}ita collocetur ut omnes rectae in epicycli superficie ad diametrum DA perpendiculariter ductae sint parallelae ad planum eclipticae\PrNote{4}{247}{Ita faciendum, nam in Ptolemaicis latitudinum planetarum superiorum hypothesibus diametri quae ad angulos rectos secant diametros apogeorum ac perigeorum epicyclorum necessario semper sunt ad planum eclipticae parallelae; cfr. \textit{Almag.,} l. c. (ed. Halma, t. II, p. 372).}. Sit A apogeum verum epicycli, T locus planetae in \Nal{248}epicyclo dato temporis momento; erit arcus AT anomalia vera seu aequata \Gr{ψ}. Recta TK ducatur perpendicularis ad DA (ergo parallela ad planum eclipticae); TL et KB demittantur perpendiculares ad planum eclipticae; quadrilaterum TKBL manifeste rectangulum erit. Rectis BL, ET, EL descriptis, angulus TEL erit \textit{latitudo} supputanda. \Ln{5}Demum KN perpendicularis ad EH, et rectae TH, EK ducantur.

In triangulo HKT, rectangulo in K, cognoscuntur angulus THK (anomalia vera, \Gr{ψ}) et latus HT (radius epicycli, \textit{r}); notae igitur fiunt
\LDisp{}{$KT=\dfrac{r\sin\psi}{R}$\,,\qquad $KH=\dfrac{r\cos\psi}{R}$\,.}

\Ln{10}In triangulo HKN, rectangulo in N, notus est angulus KHN seu epicycli inclinatio ad deferentem (\textit{i}); ergo
\LDisp{}{$KN=KH\,\dfrac{\sin i}{R}=\dfrac{r\cos\psi\sin i}{R^2}$\,,}
\LDisp{}{$HN=KH\,\dfrac{\cos i}{R}=\dfrac{r\cos\psi\cos i}{R^2}$\,.}

\Ln{15}Et quia situs centri epicycli in deferente datus censetur, nota erit, per formulam pag. 240,
\LDisp{}{$NE=EH\mp HN=$ dist. geocentr. epicycli $\mp\,\dfrac{r\cos\psi\cos i}{R^2}$\,.}

\noindent In triangulo rectangulo KNE sunt
\LDisp{}{$KE=\sqrt{\overline{NE}^2+\overline{KN}^2}=\sqrt{\left(\text{dist.\ epic.}\mp\dfrac{r\cos\psi\cos i}{R^2}\right)^2+\left(\dfrac{r\cos\psi\sin i}{R^2}\right)^2}$}
\LDisp{}{sin $KEN=R\,\dfrac{KN}{KE}=\dfrac{r\cos\psi\sin i}{R\sqrt{\left(\text{dist.\ epic.}\mp\dfrac{r\cos\psi\cos i}{R^2}\right)^2+\left(\dfrac{r\cos\psi\sin i}{R^2}\right)^2}}$\,.}

\noindent \Ln{20}Unde colliguntur
\LDisp{}{BEK = KEN + BEH = KEN + inclinatio deferentis ad eclipticam,}

\noindent et, quia triangulum KBE ob factas constructiones est rectangulum in B,
\LDisp{}{$KB=KE\,\dfrac{\sin BEK}{R}$\,,\qquad $EB=KE\,\dfrac{\cos BEK}{R}$\,.}

\noindent \Ln{25}In triangulo LBE, rectangulo in B, est\quad $EL=\sqrt{\overline{EB}^2+\overline{BL}^2}$\,,\quad ubi etiam BL nota, quia aequalis opposito lateri KT (quadrilateri rectanguli TKBL) antea supputato; ob constructiones factas angulus ELT rectus est, ergo\quad $ET=\sqrt{\overline{EL}^2+\overline{LT}^2}$\,,\quad et innotescet
\LDisp{}{sin latit. $=$ sin $TEL=R\,\dfrac{LT}{ET}=R\,\dfrac{KB}{ET}$\,.}

Hac via, quam supputationi trigonometricae accommodavi, \Name{Ptolemaeus} pro senis ac \Ln{30}ternis anomaliae verae gradibus deduxit latitudines maximas planetarum \textit{superiorum,} quae fiunt in limite boreali deferentis (col. I cuiuscumque horum planetarum) et in australi (col. II eorumdem). Ad latitudines in locis intermediis deferentis supputandas adhibuit partes proportionales, de quibus infra dicendum erit\PrNote{1}{248}{\textit{Limes borealis,} \Gr{τὸ βόρειον πέρας}, est punctum deferentis maxime in septentriones declinans, 90° gradibus igitur ab utroque nodo in boream distans; \textit{limes australis,} \Gr{τὸ νότιον πέρας}, punctum deferentis oppositum. In Marte limes borealis est quoque apogeum deferentis, limes australis perigeum; non ita vero in Saturno et Iove. Saturni limes borealis 50° ab apogeo deferentis in occasum versus distat; Iovis 20° ab apogeo in ortum; quod iam pag. 239, l. 8-10, vidimus.}.

\Nal{249}Ut calculus simplicior et ad nostras tabulas logarithmicas aptior fiat, ita operandum est:
\LDisp{\PrMark{1}}{tang\enspace $KEN=R\,\dfrac{KN}{NE}=R\,\dfrac{r\cos\psi\sin i}{R^2\,\text{dist.\ epic.}\mp r\cos\psi\cos i}$}\PrText{1}{249}{Quia\quad $R\,\dfrac{\sin\psi}{\cos\psi}=$ tang \Gr{ψ}.}
\LDisp{}{$BEK=KEN+BEH=KEN+$ inclinat. deferentis}
\LDisp{}{$KE=R\,\dfrac{KN}{\sin KEN}=\dfrac{r\cos\psi\sin i}{R\sin KEN}$}
\LDisp{}{$EB=KE\,\dfrac{\cos BEK}{R}=\dfrac{r\cos\psi\sin i\cos BEK}{R^2\sin KEN}$}
\LDisp{}{tang\enspace $BEL=R\,\dfrac{BL}{EB}$\,,\qquad sed $BL=KT=\dfrac{r\sin\psi}{R}$\,,\qquad ergo (1)}
\LDisp{\PrMark{2}}{tang $BEL=R\,\dfrac{r\sin\psi\,R^2\sin KEN}{R\,r\cos\psi\sin i\cos BEK}=R\,\dfrac{\text{tang}\,\psi\sin KEN}{\sin i\cos BEK}$\,.}\PrText{2}{249}{\textit{Almag.} XIII, 1 (ed. Halma t. II, p. 370): \Gr{Ὥστε καὶ ἐκ τούτου συνάγεσϑαι διότι αἱ μὲν τῶν ἐκκέν}- \Gr{τρων ἐγκλίσεις κινούμεναι καὶ αὐταὶ συναποκαϑίστανται} \Gr{ταῖς περιόδοις τῶν ἐπικύκλων}.}
\LDisp{Cognitis}{$LT=KB=EB\,\dfrac{\sin BEK}{\cos BEK}=\dfrac{EB\,\text{tang}\,BEK}{R}$}
\LDisp{et}{$EL=R\,\dfrac{EB}{\cos BEL}$\,,\enspace statim innotescet}
\LDisp{(3)}{tang latit. $=$ tang\enspace $TEL=R\,\dfrac{LT}{EL}=\dfrac{\cos BEL\,\text{tang}\,BEK}{R}$\,.}

\Ln{5}\Ln{10}Tribus formulis 1, 2, 3 igitur \textit{latitudines planetarum superiorum} computantur.

Ad \textit{planetas inferiores} (Venerem et Mercurium) nunc pergamus. Tres inaequalitates in latitudine sortiuntur, quas singillatim enumerabo:

I\textsuperscript{a} inaequalitas est deferentis ad planum eclipticae inclinatio (\Gr{ἔγκλισις τοῦ ἐκκέντρου}, apud \Ln{15}nonnullos nostratum \textit{deviatio}); eaque non ut in superioribus fixa, sed variabilis ad verum centri epicycli cursum (2). Nulla enim, centro epicycli alterutrum nodum (seu communem planorum deferentis et eclipticae sectionem) occupante, crescit postea gradatim cum epicyclus a nodis recedat, Venerem semper in boream ferens, Mercurium semper in austrum; maximam attingit quantitatem (10′ ad boream in Venere, 45′ ad austrum in Mercurio) in apogeo aut perigeo \Ln{20}deferentis. Quoniam epicyclus in anno sidereo circumferentiam deferentis conficit, patet ex dictis apogeum deferentis dimidio anno esse boreale, dimidio anno australe.

II\textsuperscript{a} inaequalitas (\Gr{ἔγκλισις τοῦ ἐπικύκλου} « inclinatio epicycli », Arabum \textit{mayl falak at--tadwīr,} nostratum \textit{inclinatio} vel \textit{declinatio}) est inclinatio illius diametri epicycli, quae apogeum ac perigeum verum epicycli coniungit, ad planum deferentis. Apogeum et perigeum epicycli \Ln{25}circellum quidem describunt perpendicularem ad planum deferentis, sicut in superioribus planetis vidimus; sed hac differentia quod inclinatio Veneri et Mercurio maxima fit in nodis, nulla in apogeo aut perigeo deferentis, nam in apogeo et perigeo deferentis diametrus illa epicycli in plano deferentis iacet. In apogeo deferentis verum apogeum epicycli Veneris ad boream deferentis incipit vergere, perigeum ad austrum; res contraria Mercurio contingit. In perigeo \Ln{30}deferentis apogeum verum epicycli Veneris ad austrum, perigeum ad boream deferentis vergere \Nal{250}incipit; Mercurio res contraria evenit. — Situs nodi ascendentis Veneris non idem est ac Mercurii; Venus enim a nodo ascendente recedens est a parte apogei deferentis, Mercurius a parte perigei\PrNote{1}{250}{Haec vult \textit{Almag.} XIII, 2 (ed. Halma, t. II, p. 373): \Gr{καὶ ἔτι καὶ ἐπὶ τούτων ἡ τῆς ὁμοίας ἀφέσεως} \Gr{ἀρχή τε καὶ ἀποκατάστασις, ἐπὶ μὲν τοῦ τῆς Ἀφροδίτης} \Gr{ἀπὸ τοῦ κατὰ τὸ προσϑετικὸν ἡμικύκλιον συνδέσμου συ}- \Gr{νίσταται, ἐπὶ δὲ τοῦ τοῦ Ἑρμοῦ ἀπὸ τοῦ κατὰ τὸ ἀφαι}- \Gr{ρετικόν} « praeterea talis cursus initium et restitutio Veneri ex nodo semicirculi additivi fiunt, Mercurio ex nodo subtractivi ».}.

III\textsuperscript{a} inaequalitas (\Gr{λόξωσις} « obliquitas », Arabum \textit{inḥirāf, warāb, iltiwā’,} nostratum \Ln{5}\textit{obliquatio} vel \textit{reflexio}) est inclinatio variabilis illius diametri epicycli quae puncta mediarum distantiarum coniungit, id est illius diametri quae ad angulos rectos diametrum per apogeum et perigeum verum epicycli ductam secat. Talis diametri extremitates (90° — 270°) circellos quoque describunt, sed perpendiculares ad planum eclipticae et habentes centra in diametris ad planum eclipticae parallelis. Haec centra eadem qua cetera velocitate moventur (\Gr{ἰσοταχῶς τοῖς} \Ln{10}\Gr{ἄλλοις}). Haec obliquitas, ut secunda superiorum planetarum inclinatio, maxima est in apogeo aut perigeo deferentis; nulla in nodis in quibus diametrus illa cum plano simul deferentis et eclipticae coincidit. In apogeo deferentis, extremitas orientalis huius diametri epicycli Veneris est ad boream, in perigeo ad austrum; res contraria Mercurio contingit.

E rebus nuper expositis satis colligitur omnia quae Veneri ad boream vergenti contingant, \Ln{15}eadem et iisdem legibus Mercurio declinanti in austrum evenire.

In planetis superioribus vidimus latitudinem partim ex deferentis inclinatione, partim ex epicycli constare; ambas vero ita esse commixtas ut seorsum nunquam exsistant. Tres contra inaequalitates maximae Veneris et Mercurii singillatim facile possunt observationibus capi et numeris supputari; planetae enim inferiores perigeum aut apogeum epicycli tunc occupant \Ln{20}cum centrum epicycli in apogeum aut perigeum deferentis incidit\PrNote{2}{250}{\textit{Almag.} XIII, 3 (ed. Halma, t. II, p. 376).}, qua re utroque loco ab ecliptica pariter in boream aut austrum declinantes apparent; praeterea cum epicycli inclinatio maxima, nulla tunc obliquitas epicycli.

Tabularum constructio pro inferioribus planetis haec est. Maxima inclinatio diametri apogei–perigei epicycli, quam vidimus fieri cum epicycli centrum alterutrum deferentis nodum \Ln{25}teneat, observationibus\PrNote{3}{250}{\textit{Almag.} XIII, 3 (ed. Halma, t. II, p. 377-78).} comperta est 2° $\qfrac{1}{2}$ Veneri\PrNote{4}{250}{
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\coordinate (A) at (90,313);
\coordinate (P) at (458,101);
\coordinate (E) at (772,313);
\coordinate (H) at (268,210);
\draw (A) -- (P) -- (E) -- cycle;
\draw (H) -- (E);
\draw[dash pattern=on 2pt off 1.8pt] (H) -- (134,180);
\draw (H) ++(-29.8:55) arc[start angle=-29.8, end angle=11.5, radius=55];
\draw (H) ++(-29.8:67) arc[start angle=-29.8, end angle=11.5, radius=67];
\node at (467.5,70) {P};
\node at (276.5,165) {H};
\node[font=\bfseries\small] at (393,180) {2°$\frac{1}{2}$};
\node at (57.5,285) {A};
\node at (793.5,326.5) {E};
\end{tikzpicture}}

Haec est quantitas in \textit{centro epicycli;} alia est inclinatio e \textit{Terra} visa. Lineis rectis iungantur cum Terrae centro E centrum H epicycli, extremitas apogea A diametri et extremitas perigea P. Inclinatio 2° $\qfrac{1}{2}$ diametri subtendet oculo observatoris terrestris angulum HEA 1° 2′ in extremitate apogea, HEP 6° 22′ in perigea.}, 6° $\qfrac{1}{4}$ Mercurio\PrNote{5}{250}{Respectu \textit{centri Terrae} 1° 46′ in extremitate apogea, 4° 5′ in perigea.}. Centro epicycli semper in nodis constituto, quaeritur singulis aliis circumferentiae punctis quanta sit haec maxima \textit{inclinatio,} e centro Terrae visa.

In plano ad planum eclipticae perpendiculari sit EH amborum communis sectio, H epicycli centrum in alterutro nodo consistens, AD plani perpendicularis et plani epicycli sectio. Sit E \Ln{30}centrum Terrae eclipticaeque; erit EH distantia geocentrica epicycli tempore inclinationis maximae. Circa H epicyclo DGAZ orthogonaliter ad planum illud perpendiculare descripto, diametrus GZ perpendicularis ad AD demittatur. Rectae omnes in superficie epicycli perpendiculariter ad AD ductae manifeste erunt parallelae ad eclipticae planum; recta autem GZ in ipsa superficie eclipticae iacebit. — Cognoscuntur EH, AH (\textit{r,} epicycli radius), arcus AT seu angulus THA \Ln{35}(\Gr{ψ}, anomalia vera planetae T).

\Nal{251}Ducatur TK perpendicularis ad AH; item KL, TN perpendiculares ad planum eclipticae; exoritur quadrilaterum TKLN rectangulum. Ductis EN, ET, erit TEN angulus supputandus inclinationis puncti T epicycli. Demonstratio \Name{Ptolemaei} XIII, 4 (ed. Halma, t. II, p. 383–86) geometrica ac numeralis ita ad amussim trigonometrice redditur: In triangulo rectangulo THK
\LDisp{}{$TK=\dfrac{TH\times\sin THK}{R}=\dfrac{r\sin\psi}{R}$\,,\qquad $KH=\dfrac{TH\times\cos THK}{R}=\dfrac{r\cos\psi}{R}$\,;}
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (50,38);
\coordinate (H) at (396.5,354);
\coordinate (T) at (106,311);
\coordinate (K) at (199,467);
\coordinate (L) at (397,463);
\coordinate (N) at (306,300);
\coordinate (E) at (412,1022);
\draw (396,356) circle[radius=292.5];
\draw (246.5,104.5) -- (548,605);
\draw (143,501) -- (650,209);
\draw (520,262) -- (538,293);
\draw (T) -- (H);
\draw (T) -- (K);
\draw (K) -- (L);
\draw (H) -- (E);
\begin{scope}[dash pattern=on 2pt off 1.6pt]
\draw (T) -- (N);
\draw (N) -- (L);
\draw (N) -- (E);
\draw (T) -- (E);
\end{scope}
\node at (227.5,64.5) {G};
\node at (694,198) {D};
\node at (296,266) {N};
\node at (71.5,305) {T};
\node at (423,314) {H};
\node at (216,438) {K};
\node at (425.5,469) {L};
\node at (101.5,517.5) {A};
\node at (585,629.5) {Z};
\node at (413,1047) {E};
\end{tikzpicture}}

\noindent \Ln{5}nota igitur LN = TK.

In triangulo rectangulo KHL, angulus KHL notus, quia maxima inclinatio \textit{i} diametri apogei-perigei ad deferentem; ergo
\LDisp{}{$KL=TN=\dfrac{KH\times\sin KHL}{R}=\dfrac{r\cos\psi\sin i}{R^2}$}
\LDisp{}{$LH=\dfrac{KH\times\cos KHL}{R}=\dfrac{r\cos\psi\cos i}{R^2}$\,;}

\noindent \Ln{10}itaque nota
\LDisp{}{$EL=HE\mp LH=$ dist. epicycli $\mp\,\dfrac{r\cos\psi\cos i}{R^2}$}
\LDisp{}{$EN=\sqrt{\overline{EL}^2+\overline{LN}^2}=$}
\LDisp{}{$=\sqrt{\left(\text{dist.\ epic.}\mp\dfrac{r\cos\psi\cos i}{R^2}\right)^2+\left(\dfrac{r\sin\psi}{R}\right)^2}$\,.}
\LDisp{}{$ET=\sqrt{\overline{EN}^2+\overline{TN}^2}=\sqrt{\left(\text{dist.\ epic.}\mp\dfrac{r\cos\psi\cos i}{R^2}\right)^2+\left(\dfrac{r\sin\psi}{R}\right)^2+\left(\dfrac{r\cos\psi\sin i}{R^2}\right)^2}$\,.}

\noindent \Ln{15}Notus igitur angulus inclinationis quaesitus:\quad sin $TEN=R\,\dfrac{TN}{ET}$\,. Ita, pro senis ac ternis anomaliae verae \Gr{ψ} gradibus, supputat \Name{Ptolemaeus} priorem columnam planetarum inferiorum, quae maximam inclinationem diametri apogei–perigei epicycli (in nodis deferentis contingentem) exhibet, qualis e Terrae centro cernitur.

\Ln{20}Simplicior calculus si tangentibus utamur:
\LDisp{(1)}{tang\enspace $LEN=R\,\dfrac{LN}{EL}=R\,\dfrac{TK}{EL}=\dfrac{r\sin\psi}{\text{dist.\ epic.}\mp\dfrac{r\cos\psi\cos i}{R^2}}$}
\LDisp{}{$EN=R\,\dfrac{LN}{\sin LEN}=\dfrac{r\sin\psi}{\sin LEN}$}
\LDisp{}{tang\enspace $TEN=R\,\dfrac{TN}{EN}=R\,\dfrac{KL}{EN}=R\,\dfrac{\;\dfrac{r\cos\psi\sin i}{R^2}\;}{\dfrac{r\sin\psi}{\sin LEN}}=R\,\dfrac{r\cos\psi\sin i\sin LEN}{R^2\,r\sin\psi}$}

\noindent et, quoniam\quad $R\,\dfrac{\cos\psi}{\sin\psi}=$ cotg \Gr{ψ},
\LDisp{(2)}{tang\enspace $TEN=\dfrac{\text{cotg}\,\psi\sin i\sin LEN}{R^2}$\,.}

\noindent \Ln{25}Duabus igitur formulis (1) et (2) supputatio logarithmica ducitur.

\Nal{252}Nunc ad \textit{maximas obliquitates} diametri mediarum distantiarum pergamus, contingentes in apogeo et in perigeo deferentis. Observationibus et calculis comperit \Name{Ptolemaeus}\PrNote{1}{252}{\textit{Almag.} XIII, 3 (Halma, II, 376) ac potissimum XIII, 4 (Halma II, 407-10).} maximam Veneris obliquitatem in apogeo deferentis 2° 27′, in perigeo 2° 34′; maximam Mercurii 2° 17′ in apogeo, 2° 46′ in perigeo\PrNote{2}{252}{Sunt obliquitates e centro Terrae visae; in centro epicycli 3° $\qfrac{1}{2}$ Veneri, 7° Mercurio.}. Unde colligitur in media distantia geocentrica epicycli \Ln{5}obliquitatem 2° $\qfrac{1}{2}$ proxime utrique planetae contingere; maximae enim discrepantiae ab hac quantitate media sunt\enspace — 3′ et + 4′ Veneri, — 13′ et + 16′ Mercurio. Tales variationes Veneris, adeo parvae ut instrumentis capi nequeant, omnino negligi possunt; itaque tabula pro media epicycli obliquitate 2° $\qfrac{1}{2}$ condita sufficiet ad omnes distantias geocentricas epicycli Veneris. At variatio Mercurio contingens est $\qfrac{1}{4}$ gradus circiter, seu $\qfrac{1}{10}$ illorum 2° $\qfrac{1}{2}$; qua re \Ln{10}tabula, pro media distantia geocentrica instituta, emendatione quadam egebit pro reliquis distantiis epicycli Mercurii.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (40,-30);
\coordinate (H) at (283,360);
\coordinate (N) at (282,248);
\coordinate (T) at (480,248);
\coordinate (M) at (409,341);
\coordinate (E) at (287.5,1388);
\draw (278.5,361.75) circle[radius=231];
\draw (282,130.75) -- (E);
\draw (N) -- (T);
\draw (H) -- (T);
\draw (T) -- (E);
\draw[dash pattern=on 1.8pt off 1.4pt] (N) -- (M);
\draw[dash pattern=on 1.4pt off 1.4pt] (T) -- (M);
\draw[dash pattern=on 0.9pt off 1.3pt] (M) -- (E);
\node at (278,86) {Q};
\node at (256,244) {N};
\node at (506.5,239) {T};
\node at (246,365) {H};
\node at (382,366.5) {M};
\node at (279,1433) {E};
\end{tikzpicture}}

Demonstrat \Name{Ptolemaeus} XIII, 4 (ed. Halma, t. II, p. 401–03) in quacumque distantia geocentrica centri epicycli maximam obliquitatem accidere binis punctis contactus, seu punctis quibus circumferentia epicycli tangitur a lineis tangentibus e centro Terrae productis. Angulus\Ln{15} in centro Terrae ab alterutra tangente et a recta per centra Terrae et epicycli ducta contentus, est digressio vel elongatio maxima planetae a medio loco Solis, \Gr{ἡ μεγίστη} [\Gr{τῆς τοῦ} \Gr{ἡλίου μέσης παρόδου}] \Gr{ἀπόστασις} seu \Gr{διάστασις}: 46° circiter Veneri, 22° circiter Mercurio. His positis, haud difficile esset pro singulis epicycli punctis obliquitatem exacte supputare sicut e centro Terrae conspicitur, neglecta, utpote pro hoc instituto insensibili, inclinatione deferentis \Ln{20}ad eclipticam. Constructionibus nempe ad similes casus alibi adhibitis, ita \textit{potuisset} \Name{Ptolemaeus} supputationem ducere:

Sit T situs planetae in epicyclo, Q epicycli apogeum verum; erit arcus QH seu angulus QHT anomalia vera \Gr{ψ}, quae nota censetur. Recta HT nota, quia semidiametrus \textit{r} epicycli. Demittatur TN perpendicularis\Ln{25} ad QH; item TM perpendicularis ad planum deferentis seu eclipticae et ad NM quae in hoc plano iacet. Notae erunt
\LDisp{}{$NT=\dfrac{r\sin\psi}{R}$\qquad $NH=\dfrac{r\cos\psi}{R}$\,,}

\noindent nota igitur tota $NE=NH+$ distantia geocentrica centri epicycli.
\LDisp{}{$ET=\sqrt{\overline{NE}^2+\overline{NT}^2}=\sqrt{\left(\text{dist.\ epic.}\pm\dfrac{r\cos\psi}{R}\right)^2+\left(\dfrac{r\sin\psi}{R}\right)^2}$\,.}

\noindent \Ln{30}Angulus TNM notus, quia maxima obliquitas \textit{o} plani epicycli ad deferentis (3° $\qfrac{1}{2}$ Veneri, 7° Mercurio, ut adn. 2 huius pag. dixi), ergo
\LDisp{}{$MT=\dfrac{NT\sin TNM}{R}=\dfrac{r\sin\psi\sin o}{R^2}$\,.}

\noindent Quoniam MT est perpendicularis ad planum deferentis seu eclipticae, necessario perpendicularis et ad EM erit, centrum E Terrae iungentem \Ln{35}puncto M plani deferentis; angulus igitur TME rectus, et
\LDisp{}{sin obliq. $=$ sin\enspace $TEM=R\,\dfrac{MT}{ET}=\dfrac{r\sin\psi\sin o}{R\sqrt{\left(\text{dist.\ epic.}\pm\dfrac{r\cos\psi}{R}\right)^2+\left(\dfrac{r\sin\psi}{R}\right)^2}}$\,.}

\noindent Simplicior calculus per tangentes. Differentiam longitudinis inter centrum epicycli et planeta consideremus, quae est angulus in plano \textit{eclipticae} (vel deferentis) contentus recta EN et \Nal{253}\textit{proiectione} rectae TE per planetam ipsum transeuntis; consideremus scilicet angulum NEM, trianguli in N rectanguli et habentis cathetum\quad $NM=$ proiectioni $NT'=\dfrac{r\sin\psi\cos o}{R^2}$\,.\enspace Erit \PrNote{1}{253}{Quas hoc capite \Gr{μήκους προσϑαφαιρέσεις} vel \Gr{κατὰ μῆκος προσϑαφαιρέσεις} appellat, nomen haud omnino recte e theoria aequationum planetarum sumens; cfr. paulum infra.} tang\enspace $NEM=R\,\dfrac{NM}{NE}=R\,\dfrac{\;\dfrac{r\sin\psi\cos o}{R^2}\;}{\text{dist.\ epic.}\pm\dfrac{r\cos\psi}{R}}=\dfrac{r\sin\psi\cos o}{R\times\text{dist.\ epic.}\pm r\cos\psi}$\,.
\LDisp{}{tang\enspace $TEM=$ tang obliquitatis $=R\,\dfrac{MT}{EM}$\,.}

\noindent \Ln{5}Quoniam in triangulo NME, rectangulo in N, est\quad $EM=R\,\dfrac{NM}{\sin NEM}$\,,\quad erit
\LDisp{}{tang\enspace $TEM=R\,\dfrac{MT}{R\,\dfrac{NM}{\sin NEM}}=\dfrac{MT}{NM}\,\sin NEM$\,.}

\noindent Sed in triangulo rectangulo NMT est\quad $MT:NM=\sin o:\cos o$\,;\quad ergo
\LDisp{\PrMark{2}}{tang obliq. $=$ tang\enspace $TEM=\dfrac{\sin o}{\cos o}\,\sin NEM=\dfrac{\text{tang}\,o\,\sin NEM}{R}$\,.}\PrText{2}{253}{Recta est linea EIM, quod puncta omnia E, I, M in communi sectione sunt plani eclipticae planique ad angulos rectos eclipticam secantis.}

Formulae (1) et (2) ad calculum logarithmicum sufficiunt.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (5,15);
\coordinate (H) at (366,460);
\coordinate (E) at (364,1152);
\coordinate (D) at (669,635);
\coordinate (N) at (620,213);
\coordinate (F) at (461,797);
\coordinate (M) at (499,199);
\coordinate (I) at (418,787);
\coordinate (K) at (563,605);
\draw (365.5,457) circle[radius=352.7];
\draw (366,104.3) -- (E);
\draw (H) -- (D);
\draw (D) -- (E);
\draw (N) -- (E);
\begin{scope}[dash pattern=on 1.8pt off 1.5pt]
\draw (N) -- (M);
\draw (M) -- (E);
\draw (I) -- (F);
\draw (D) -- (K);
\draw (K) -- (E);
\end{scope}
\node at (358,65.5) {G};
\node at (442.5,204) {M};
\node at (654,193.5) {N};
\node at (325,453.5) {H};
\node at (579,646) {K};
\node at (699,655) {D};
\node at (393.5,771) {I};
\node at (457,826) {F};
\node at (372,1189) {E};
\end{tikzpicture}}

\Ln{10}Sed \Name{Ptolemaeus}, ne nimium susciperet laborem, directam supputationem omisit aliamque viam ingressus est. Absque demonstratione statuit XIII, 4 (ed. Halma, t. II, p. 410) maximas digressiones (1) ad maximas obliquitates epicycli eandem habere rationem quam alia quaepiam digressio seu elongatio ad obliquitatem puncti correspondentis epicycli. Ut res clarius eluceat, sit E centrum Terrae, H centrum epicycli, EH communis sectio planorum eclipticae et epicycli. \Ln{15}Ducantur ED tangens ad epicyclum, et quaecumque secans EFN; ex punctis F, D, N demittantur FI, DK, NM perpendiculares ad planum eclipticae; demum in eclipticae plano rectae EK, EIM describantur (2). Anguli DEK, NEM, FEI, sunt obliquitates (e centro Terrae visae) punctorum D, N, F epicycli, quorum \Ln{20}digressiones a Sole erunt anguli DEG, NEG, FEG. \Name{Ptolemaeus} statuit
\LDisp{}{$DEG:DEK=NEG:NEM=FEG:FEI$}

\noindent seu
\LDisp{}{maxima digressio : maxima obliquitas $=NEG:NEM$\,; etc.}

\noindent \Ln{25}Quod non exacte sed proxime verum est\PrNote{3}{253}{Cfr. \Name{J. de Monte Regio} \textit{et} \Name{G. Purbachii} \textit{Epitome in Cl. Ptolemaei magnam compositionem,} Basileae 1543, p. 259–60 (lib. XIII, prop. 19).}. Digressiones illae manifeste idem sunt quod in theoria aequationum planetarum \Name{Ptolemaeus} \Gr{ἀνωμαλίας προσϑαφαίρεσις}, \Name{al-Battānī} « aequationem anomaliae » vocaverunt; qua re tabulam obliquitatis facile condidit, ex correspondentibus aequationibus (in tabulis aequationum\Ln{30} Veneris et Mercurii positis) sumens partem proportionalem ad $\dfrac{46^\circ}{2^\circ 30'}$ pro Venere, ad $\dfrac{22^\circ}{2^\circ 30'}$ pro Mercurio.

\Nal{254}Ratione exposita qua binae columnae \textit{superiorum} et \textit{inferiorum} planetarum a \Name{Ptolemaeo} supputatae sunt, ad explicandam columnam \textit{partium proportionalium} pergamus, quae omnibus planetis est communis, ac t. II, p. 141 reperitur. Praecedentes columnae conditae sunt pro centro epicycli aut in punctis maximarum latitudinum aut in nodis deferentis posito. \Ln{5}Oportet columnas illas etiam ad puncta deferentis intermedia aptare. Supputatio directa nimis longus est labor et permultas tabulas requirit; ad praecedentes igitur columnas pro quolibet alio situ centri epicycli aptandas Ptolemaeus adhibuit partes proportionales. Eas tamen directe non supputavit; at considerans XIII, 4 (ed. Halma, II, p. 411) inclinationes obliquitatesque eadem proxime ratione crescere aut decrescere qua latitudines Lunae, ex tabulis universas \Ln{10}has latitudines lunares, exacte iam supputatas, accepit et in 12 multiplicavit ut sexagesimae partes fierent; nam maxima Lunae latitudo est 5°, unde\enspace 5° × 12 = 60°.\enspace Facillime ita ultima columna prodiit.

Tabularum usum satis explicat \Name{al-Battānī} cap. XLVII (t. I, p. 115–16), cum quo potest \textit{Almag.} XIII, 6 (ed. Halma, t. II, p. 414–16) comparari. Longitudini verae Saturni 50° addendi, \Ln{15}Iovis 20° demendi propterea sunt, quod linea absidum (seu apogei et perigei) deferentis in Saturno 50° elongatur ab ortu lineae maximae inclinationis plani deferentis ad planum eclipticae, in Iove 20° ab occasu. In reliquis planetis ambae lineae coincidunt. — Obliquitati Mercurii modo est addenda modo demenda ipsius decima pars, quod columna obliquitatis ad mediam distantiam geocentricam centri epicycli condita est; variationes autem in distantia apogea aut \Ln{20}perigea contingentes $\qfrac{1}{10}$ circiter sunt maximae obliquitatis 2° $\qfrac{1}{2}$ distantiae mediae, sicut p. 252 dixi. — In supputanda inclinatione, longitudini verae Veneris 90° adduntur, Mercurii 270°, quod inclinatio maxima in nodis fit, seu 90° et 270° elongationis ab apogeo deferentis. — T. I, p. 116, iubet auctor Veneri $\qfrac{1}{6}$, Mercurio $\qfrac{3}{4}$ accipi partium sexagesimarum quas ex ultima columna sumpsimus cum iterum in tabulam cum longitudine intravimus. Id faciendum \Ln{25}ne parva deferentis ad eclipticam inclinatio negligatur, quam vidimus $\dfrac{1^\circ}{10}$ Veneri, 45′ seu $\dfrac{3^\circ}{4}$ Mercurio esse.

Quae \Name{Delambre}, \textit{Histoire de l’astron. ancienne,} t. II, p. 406, de tabulis latitudinum Ptolemaicis iudicat, vix recta sunt; calculos enim non ad astronomi Graeci mentem duxit. In gravi autem errore versatur cum scribit: « Ainsi pour l’obliquation de Mercure, il avertit \Ln{30}qu’ayant trouvé dans sa Table des erreurs\enspace — 13′ et + 16′, il avait corrigé sa Table à raison de $\qfrac{1}{4}$ de degré, pour se rapprocher des observations. Cependant ses nombres cadrent avec les miens; il n’a donc point exécuté ce changement qu’il annonce ». Manifeste non intellexit locum ed. Halma, t. II, p. 410, quo Ptolemaeus monet columnam illam supputatam esse ad mediam distantiam geocentricam epicycli Mercurii, emendatione igitur proportionali \Ln{35}ad $\qfrac{1}{4}$ gradus egere pro distantiis apogeis et perigeis; cfr. paulum supra et p. 252.

Aliam, eamque longe simpliciorem omnibusque planetis communem, doctrinam latitudinum occurrere in \textit{Hypothesibus} existimat \Name{Alwin Haebler}, \textit{Die Lehren des Claudius Ptolemaeus von den Bewegungen der Planeten,} in Zeitschr. für Mathematik und Physik, 45. Bd., 1900, hist.-litter. Abteilung, p. 171, 192, 198\PrNote{1}{254}{Dissertatio tota pag. 161-198 periodici occupat. Primo considerationes generaliores de Graeca astronomia (p. 161-176) exhibet, acriter sed iure Halma arguens ob editiones versionesque librorum astronomicorum quas post Almagestum dedit (p. 167-171). Doctrinam Ptolemaicam motuum Solis, Lunae, planetarum in longitudine summatim p. 176-191 adumbrat; monet postea Delambrii disquisitiones minime ad latitudines planetarum explicandas sufficere (p. 192), et Almagesti de hac re doctrinam breviter exponit, omnibus omissis quae ad mathematicam supputationem inserviunt (p. 192-198). — P. 191 numeri excentricitatum deferentis Mercurii et Veneris erroribus affecti sunt.}. Sed iniuria. In \textit{Hypothesibus} enim \Nal{255}(ed. Halma, p. 48–56), quae sunt Almagesto seriores, summatim pro singulis planetis sphaeras \Name{Ptolemaeus} recenset quibus eorum motus omnes repraesentantur. Circulum pareclipticum (\Gr{ὁ ὁμόκεντρος τῷ ζωδιακῷ κύκλος}) in zodiaci plano ab occasu ad ortum se eodem quo stellae fixae motu revolventem, circulum obliquum (\Gr{ὁ ἐγκεκλιμένος κύκλος, ὁ λοξός}), deferentem (\Gr{ὁ ἔκκεν}- \Ln{5}\Gr{τρος}, Mercurio mobilem, reliquis fixum), centrum aequantis (\Gr{περὶ ὃ κινεῖται ἰσοταχῶς}) describit, sicut ego p. 238–39 ac 243 exposui; duabus parvis discrepantiis in Mercurio exceptis, quas p. 243, adn. 1 et 2, memoravi. Peculiaritates autem epicyclorum pro singulis planetis ita enarrat: \textit{Circellus} (\Gr{κυκλίσκος}) in epicycli sphaera, cui concentricus sit, censeatur, in obliqui plano iacens; recta e centro aequantis per circelli centrum producta semper teneat bina circelli puncta quae \Ln{10}apogeum et perigeum [epicycli] vocabimus; huius circelli magnitudo non determinatur. \textit{Circellus alter} sit, priori concentricus et in eodem obliqui plano, ita se aequabiliter revolvens circa centrum suum ut, ab apogeo [epicycli] incipiens, ab ortu ad occasum (\Gr{ἐπὶ τὰ αὐτὰ τῇ} \Gr{τοῦ κόσμου περιστροφῇ} « in eandem partem in quam revolutio mundi ») moveatur eodem motu quo centrum epicycli [circumferentiam aequantis] ambit; huius etiam circelli magnitudo non \Ln{15}memoratur. \textit{Tertius} demum \textit{circellus,} secundo primoque concentricus sed ad eorum planum inclinatus censeatur, cuius circumferentiam planeta [motu suo anomalistico] aequabiliter ab occasu ad ortum (\Gr{ἐπὶ τὰ ἐναντία τῇ τοῦ κόσμου περιστροφῇ}) ambiat; inclinatio et radius huius tertii circelli pro singulis planetis indicantur. — Manifestum est tertium hunc circellum esse verum epicyclum; duos priores autem, sicut circulum pareclipticum, inutiles esse ad mathematicam\Ln{20} rationem, et solummodo ad philosophicam caelestium sphaerarum inservire. Manifestum etiam tota hac \textit{Hypothesium} expositione nonnisi generalem adumbrationem motuum planetarum contineri, \textit{nihil} vero eius quod ad supputandas \textit{latitudines} inserviat.

Monendum est elementa \textit{Hypothesium} non raro ab \textit{Almagesti} differre:
\begin{LBlock}{0.0mm}{36.1mm}
\DL{\mbox{}\rlap{\hspace*{80.70mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Saturno}}}}\rlap{\hspace*{95.20mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Iovi}}}}\rlap{\hspace*{110.90mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Marti}}}}\rlap{\hspace*{125.80mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Veneri}}}}\rlap{\hspace*{141.60mm}\smash{\makebox[0pt][c]{{\fontsize{8.74}{11}\selectfont Mercurio}}}}}
\par\vspace{1mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\raisebox{-.55\baselineskip}{\rlap{Inclinatio epicycli ad excentricum}}}}\rlap{\hspace*{54.90mm}\smash{\raisebox{-.55\baselineskip}{\rlap{$\left\{\rule[-8.5pt]{0pt}{17pt}\right.$}}}}\rlap{\hspace*{58.30mm}\smash{\rlap{Almag.}}}\rlap{\hspace*{77.90mm}\smash{\llap{4}\rlap{°}}}\rlap{\hspace*{83.00mm}\smash{\llap{30}\rlap{′}}}\rlap{\hspace*{92.90mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{98.30mm}\smash{\llap{30}\rlap{′}}}\rlap{\hspace*{108.20mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{113.70mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{124.00mm}\smash{\llap{2}\rlap{°}}}\rlap{\hspace*{129.20mm}\smash{\llap{30}\rlap{′}}}\rlap{\hspace*{139.60mm}\smash{\llap{6}\rlap{°}}}\rlap{\hspace*{144.70mm}\smash{\llap{15}\rlap{′}}}}
\par\vspace{0.6mm}
\DL{\mbox{}\rlap{\hspace*{58.30mm}\smash{\rlap{Hypoth.}}}\rlap{\hspace*{77.90mm}\smash{\llap{2}}}\rlap{\hspace*{83.00mm}\smash{\llap{30}}}\rlap{\hspace*{92.90mm}\smash{\llap{1}}}\rlap{\hspace*{98.30mm}\smash{\llap{30}}}\rlap{\hspace*{108.20mm}\smash{\llap{1}}}\rlap{\hspace*{113.70mm}\smash{\llap{50}}}\rlap{\hspace*{124.00mm}\smash{\llap{3}}}\rlap{\hspace*{129.20mm}\smash{\llap{30}}}\rlap{\hspace*{139.60mm}\smash{\llap{6}}}\rlap{\hspace*{144.70mm}\smash{\llap{30}}}}
\par\vspace{1.2mm}
\DL{\mbox{}\rlap{\hspace*{0.00mm}\smash{\raisebox{-.55\baselineskip}{\rlap{Inclinatio excentrici ad eclipticam}}}}\rlap{\hspace*{54.90mm}\smash{\raisebox{-.55\baselineskip}{\rlap{$\left\{\rule[-9.5pt]{0pt}{19pt}\right.$}}}}\rlap{\hspace*{58.30mm}\smash{\rlap{Almag.}}}\rlap{\hspace*{77.90mm}\smash{\llap{2}}}\rlap{\hspace*{83.00mm}\smash{\llap{30}}}\rlap{\hspace*{92.90mm}\smash{\llap{1}}}\rlap{\hspace*{98.30mm}\smash{\llap{30}}}\rlap{\hspace*{108.20mm}\smash{\llap{1}}}\rlap{\hspace*{113.70mm}\smash{\llap{0}}}\rlap{\hspace*{124.00mm}\smash{\llap{0}}}\rlap{\hspace*{129.20mm}\smash{\llap{10}}}\rlap{\hspace*{139.60mm}\smash{\llap{0}}}\rlap{\hspace*{144.70mm}\smash{\llap{45}}}}
\par\vspace{1.6mm}
\DL{\mbox{}\rlap{\hspace*{58.30mm}\smash{\rlap{Hypoth.}}}\rlap{\hspace*{77.90mm}\smash{\llap{2}}}\rlap{\hspace*{83.00mm}\smash{\llap{30}}}\rlap{\hspace*{92.90mm}\smash{\llap{1}}}\rlap{\hspace*{98.30mm}\smash{\llap{30}}}\rlap{\hspace*{108.20mm}\smash{\llap{1}}}\rlap{\hspace*{113.70mm}\smash{\llap{50}}}\rlap{\hspace*{124.00mm}\smash{\llap{0}}}\rlap{\hspace*{129.20mm}\smash{\llap{10}}}\rlap{\hspace*{139.60mm}\smash{\llap{0}}}\rlap{\hspace*{144.70mm}\smash{\llap{10}}}}
\end{LBlock}

In \textit{Inscriptione Canopi} quantitates Almagesti occurrunt, praeter inclinationes excentricorum\Ln{30} Saturni (2°26′) et Iovis (1°24′).
\NHead{T29}{\textit{Ad pag. 142–143.} — \textbf{Apparitiones et occultationes planetarum.}}{Ad pag. 142\9040\023143. \9040\024 Apparitiones et occultationes planetarum.}

Tabulae memoratae t. I, p. 117–18, cap. XLVIII, quo et ipsarum usus docetur.

De his apparitionibus et occultationibus respectu Solis exorientibus, \Gr{φάσεις καὶ κρύψεις πρὸς} \Gr{τὸν ἥλιον γινόμεναι}, agit \Name{Ptolemaeus} XIII, 7–10 (ed. Halma, t. II, p. 416–31), qui tabulas \Ln{35}ab Albatenianis necessario diversas praebet XIII, 10 (Halma, II, 430–31).

Pauca praemittenda sunt, quae \Name{Ptolemaeus} et \Name{al-Battānī} exponere negligunt; a \Name{Barhebraeo}, \textit{Astron.} p. 78–79 text., 66–68 vers., luculenter enarrata. \textit{Superiores planetae,} quia Sole tardiores, veluti stellae fixae apparitionem semper habent matutinam, occultationem\Nal{256} semper vespertinam; orientales, seu matutini, seu Solem praecedentes, evadunt a coniunctione cum Sole (quae fit superioribus planetis apogeum epicycli occupantibus) ad oppositionem (in epicycli perigeo), hoc est in sinistro epicycli semicirculo; occidentales, seu vespertini, seu Solem subsequentes, ab oppositione ad coniunctionem, hoc est in dextero epicycli \Ln{5}semicirculo. — \textit{Inferiores planetae,} Sole velociores, duplicem habent apparitionem et duplicem occultationem, matutinam scilicet et vespertinam. Orientales evadunt a coniunctione cum Sole in perigeo epicycli ad alteram coniunctionem in apogeo, hoc est in dextero epicycli semicirculo; occidentales a coniunctione apogea ad perigeam, idest in epicycli semicirculo sinistro. Post coniunctionem enim in epicycli perigeo, quo retrogradi sunt, Solem in ortu antecedunt; qua \Ln{10}re mane in ortu apparent, usque quo Sol ab iis quantitate semidiametri epicycli\PrNote{1}{256}{Id est Veneri 43\textsuperscript{\textit{p}} $\qfrac{1}{2}$ partium qualium semidiametrus deferentis est 60; Mercurio 22\textsuperscript{\textit{p}} $\qfrac{1}{2}$. Fractione neglecta, hinc intelliguntur numeri anomaliae verae quos \Name{al-Battānī} t. I, p. 117, l. 12-19 adducit; Veneri scilicet 180° ± 43°, Mercurio 90° + 22° et 270° — 22°.} elongatus sit. Tunc incipiunt Soli appropinquare, et mane in oriente occultantur. Iterum coniunguntur Soli cum apogeum epicycli attingunt; directo semper cursu ab apogeo et Sole discedentes, vespere in occidente cernuntur, usque quo a Sole quantitate semidiametri epicycli elongati sint. Soli tunc appropinquant, et vespere in occidente occultantur usque ad novam coniunctionem \Ln{15}perigeam.

Tabulae pro data terrestri latitudine exhibent planetarum elongationes apparentes a Sole vero, tempore apparitionis et occultationis (\Gr{αἱ φαινόμεναι τῶν ἀνατολῶν καὶ κρύψεων ἀπὸ τοῦ} \Gr{ἀκριβοῦς ἡλίου διαστάσεις}), cum planetae in initio singulorum signorum zodiaci ponantur.

Elongationes, quae ad apparitiones et occultationes requiruntur, tribus causis variant: diversis\Ln{20} planetarum magnitudinibus, diversis inclinationibus horizontis ad eclipticam, variatione latitudinum planetarum. \Name{Ptolemaeus} arcum delegit qui variationem nonnisi ob diversas planetarum magnitudines patiretur; estque arcus circuli maximi per horizontis polos transeuntis (scilicet circuli verticalis), interceptus inter horizontem et Solis centrum eo tempore quo planeta in horizonte apparet aut occultatur. Hic arcus ab Arabibus nostratibusque \textit{arcus visionis} \Ln{25}appellatur. — Compluribus observationibus, Chaldaeorum potissimum, fretus, statuit XIII, 7 (ed. Halma, t. II, p. 419) generaliter (\Gr{ὡς ἐπίπαν}) in initio Cancri\PrNote{2}{256}{Expediebat has observationes facere, Sole prope solstitium aestivum existente, quia tunc aer quam maxime tenuis est ac purus in nostris climatibus.} Saturnum apparere 14° zodiaci elongatum a Sole vero, Iovem 12° $\qfrac{3}{4}$, Martem 14° $\qfrac{1}{2}$, Venerem vespere 5° $\qfrac{2}{3}$, Mercurium vespere 11° $\qfrac{2}{3}$. Factae sunt hae observationes in climate Phoeniciae, cuius longissimus dies 14\textsuperscript{\textit{h}} $\qfrac{1}{4}$ horas aequinoctiales complectitur. Sit nunc BA horizon, DEG ecliptica, ZBD arcus \Ln{30}circuli altitudinis seu verticalis qui per centrum D Solis transit; item E punctum quo planeta latitudine carens, H aut T punctum quo planeta latitudine praeditus oritur. Ducantur HK, TL perpendiculares\PrNote{3}{256}{Ad eclipticam, non ad horizontem sicut in figuris ed. Halma.}. Ob parvitatem horum arcuum omnium, pro iis possunt ipsorum \textit{chordae} \Ln{35}sumi, a quibus sensibiliter (\Gr{πρὸς αἴσϑησιν}) non differunt. De planetarum latitudinibus agens, demonstraverat \Name{Ptolemaeus} Saturnum ac Iovem fere in ecliptica esse cum in initio Cancri oriantur, Martem vero latitudinem borealem fere 0°12′ sortiri. Ergo sit E situs Saturni et \Ln{40}Iovis orientium, H situs Martis orientis (eiusque latitudo \Nal{257}borealis HK proxime); quantitas lineae vel arcus visionis BD pro quoque planeta invariabilis, ut diximus; arcus DE eclipticae erit elongatio (observationibus antea memoratis comperta) Saturni aut Iovis a Sole vero D, arcus DK elongatio nota Martis. Angulus BED horizontis et eclipticae\PrNote{1}{257}{Est angulus contentus horizonte et portione eclipticae supra horizontem exstante; aequalis in puncto eclipticae orienti et in puncto eclipticae diametraliter opposito tunc occidenti. Haud opportune igitur saepe \textit{angulus orientis} aut \textit{orientalis} vocatur.} cognoscitur praeceptis II, 11 (ed. Halma, t. I, p. 120–22), quae pro puncto E eclipticae\Ln{5} ita trigonometrice redduntur:
\LDisp{}{sin ang. $=R\,\dfrac{\text{sin altit.\ gradus culminantis}}{\text{sin arcus eclipticae inter }E\text{ et gradum culmin.}}$\,.}
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (60,-37);
\draw (153,116) -- (147.5,717);
\draw (150,333) -- (970,343);
\draw (150,566) -- (928,181);
\draw[dash pattern=on 1.6pt off 1.4pt] (361,336) -- (407,440);
\draw[dash pattern=on 1.6pt off 1.4pt] (869,340) -- (820,238);
\node at (132.5,83) {Z};
\node at (917,143) {G};
\node at (800.5,199) {L};
\node at (359,296.5) {H};
\node at (601,292.5) {E};
\node at (92,340.5) {B};
\node at (858.5,388) {T};
\node at (955,380.5) {A};
\node at (438.5,467) {K};
\node at (99.5,573.5) {D};
\end{tikzpicture}}

\noindent Pro Phoeniciae climate et ad initium E Cancri, hunc angulum BED supputat « esse 103 talium [partium], qualium \textit{duo} anguli recti 360 sunt, rationem igitur rectarum circa angulos rectos [consistentium] ut 94 ad 75 proxime, et hypotenusas 120° earundem [partium]; »\PrNote{2}{257}{\Gr{Τὴν ὑπὸ ΒΕΔ γωνίαν εὑρίσκομεν τοιούτων ργ}, \Gr{οἵων αἱ δύο ὀρϑαὶ τξ, καὶ τὸν λόγον διὰ τούτου τῶν} \Gr{περὶ τὰς ὀρϑὰς γωνίας τὸν τῶν ϟδ πρὸς τὰ οε ἔγγιστα}, \Gr{τοιούτων δὲ καὶ τὰς ὑποτεινούσας ρκ} (ed. Halma, t. II, p. 419).} quibus \Ln{10}verbis vult $BED=\dfrac{103^\circ}{2}=51^\circ$ $\qfrac{1}{2}$,\quad unde, triangulis figurae pro rectilineis habitis,
\LDisp{}{$HK:KE=94:75$\,,\qquad $DE:DB=120:94$\,,}

\noindent sive, ut nostra utar trigonometria,
\LDisp{}{$\dfrac{KE}{HK}=\dfrac{\text{cotg}\,BED}{R}=\dfrac{75}{94}$\,,\qquad $\dfrac{DB}{DE}=\dfrac{\sin BED}{R}=\dfrac{94}{120}$\,.}

\noindent Tunc manifeste pro Saturno et Iove in initio E Cancri collocatis:
\LDisp{}{arcus visionis $=BD=DE\,\dfrac{94}{120}$\,,}

\noindent \Ln{15}ubi DE notus (14° et 12° 45′) ex observationibus antea memoratis. Pro Marte in H consistenti eadem inservit formula; sed tunc DK, non DE, ex observationibus illis cognoscitur, qua re
\LDisp{}{$DE=DK+KE=DK+HK\,\dfrac{75}{94}=14^\circ\,30'+0^\circ\,12'\,\dfrac{75}{94}=14^\circ\,40'$\,.}

\noindent Similiter et in inferiores planetas operans, \textit{arcum visionis} BD invenit 11° Saturno, 10° Iovi, \Ln{20}11° $\qfrac{1}{2}$ Marti, 5° Veneri, 10° Mercurio; quae quantitates invariabiles sunt.

Elongationes a Sole vero in apparitionibus et occultationibus facile nunc est supputare, quolibet eclipticae puncto in E constituto. \textit{Angulus} BED elicitur formula antea memorata; \textit{latitudo} HK vel TL planetae nota; arcus DE, cum \Name{Ptolemaeo} triangulis illis tanquam
\LDisp{}{proxime rectilineis habitis, erit $DE=R\,\dfrac{BD}{\sin BED}$\,.\qquad Postea}
\LDisp{}{$KE=\dfrac{HK\,\text{cotg}\,BED}{R}$\,,\qquad vel $EL=\dfrac{TL\,\text{cotg}\,BED}{R}$\,,}

\noindent \Ln{25}unde quantitates quaesitae
\LDisp{}{$DK=DE-KE$\,,\qquad vel $DL=DE+EL$\,.}

Verae regulae, quales e consideratione triangulorum sphaericorum eliciuntur, erant quidem:
\LDisp{}{sin $DE=R\,\dfrac{\sin BD}{\sin BED}$\,,\qquad sin $KE=\dfrac{\text{tang}\,HK\,\text{cotg}\,BED}{R}$\,,}
\LDisp{}{sin $EL=\dfrac{\text{tang}\,TL\,\text{cotg}\,BED}{R}$\,;}

\noindent \Ln{30}sed in parvis his triangulis differentia prorsus negligenda.

\Nal{258}Ad nostram igitur scribendi rationem aptata, haec est regula \textit{Ptolemaica:}
\LDisp{}{elongatio a {⊙} $=R\,\dfrac{\text{arcus visionis}}{\sin BED}\mp\dfrac{\text{latit.\ planetae}\times\text{cotg}\,BED}{R}$\,;}

\noindent ubi angulus BED intelligitur ad planetae situm effectus, si planeta latitudine caruerit; ad punctum eclipticae simul cum planeta ascendens, si planeta latitudinem habuerit.

\Ln{5}Hac ratione \Name{Ptolemaeus} XIII, 9 (ed. Halma, t. II, p. 427–28) dicit tabulas construxisse, quibus, longitudine [vera] planetarum in initiis signorum constituta, elongationes apparentes planetarum a Sole vero exhibentur necessariae ad apparitiones et occultationes (\Gr{τὰς φαινομένας} \Gr{τῶν ἀνατολῶν καὶ κρύψεων ἀπὸ τοῦ ἀκριβοῦς ἡλίου διαστάσεις ὡς αὐτῶν τῶν ἀστέρων ἐν ταῖς ἀρχαῖς} \Gr{τῶν δωδεκατημορίων ὑποκειμένων, ὑπετάξαμεν}, l. c., Halma, II, 428), seu arcus eclipticae inter initium\Ln{10} signi a planeta tunc apparenti aut occidenti occupatum et Solem verum. Si planeta extra signorum initia fuerit, tabulae interpolandae erunt, sicut etiam \Name{al-Battānī} t. I, p. 118, l. 18–25, docet. — Tabula \textit{Ptolemaica}\PrNote{1}{258}{In edit. \Name{Halma} aliquot mendis scatet; consulenda igitur editio a \Name{Heiberg} curata.} est ad Phoeniciae clima, seu ad latitudinem circiter 33° condita; ab \textit{Albateniana} his causis discrepare debet: 1°) ob diversam eclipticae obliquitatem, unde anguli BED diversi fiunt; — 2°) ob diversam latitudinem terrestrem ad quam \Ln{15}tabulae referuntur; — 3°) ob longum temporis intervallum, quo longitudines nodorum planetarum auctae sunt motu praecessionis, ita ut dato eclipticae loco latitudo planetae mutata sit.

Quanam ratione latitudines planetarum in tabulis his conficiendis supputaverint, nec \Name{Ptolemaeus} nec \Name{al-Battānī} docent; frustra ego permultum temporis et laboris in tabularum constructionem enucleandam impendi. Nec rem attentaverunt (aut fortasse attentatam dereliquerunt)\Ln{20} \Name{Purbachius}, \Name{Regiomontanus}, \Name{Maginus}, \Name{Riccioli} aliique ab XV ad XVII saec. astronomi, et \Name{Delambre} atque recentiores qui historiam astronomiae narraverunt. Impossibile igitur fuit numeros codicis certissime emendare.

Quae frustra expertus sum longius ac inutile hic est referre; nonnullas considerationes tamen addere iuvat.

\Ln{25}\textit{Species apparitionis} aut \textit{occultationis} colligitur ex anomalia aequata, i. e. ex arcu epicycli quem planeta ab apogeo vero epicycli peregit. Superiores enim planetae paulo post apogeum epicycli prope sunt apparitionem matutinam, paulo ante prope occultationem vespertinam. Planetae inferiores paulo post apogeum epicycli appropinquant apparitioni vespertinae, paulo ante apogeum occultationi matutinae; paulo ante perigeum vespertinae occultationi, paulo post perigeum epicycli \Ln{30}matutinae apparitioni. Quantitates anomaliae proxime necessarias ad apparitiones et occultationes \Name{Theon} ac \Name{al-Battānī} (t. I, p. 117) paulo aliter quam \Name{Ḥabash} (f. 67,v.—68,r.) constituunt:
\begin{LBlock}{3.6mm}{40.5mm}
\par\noindent\hspace*{5.60mm}\rule{139.93mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{5.60mm}\rule{139.93mm}{.4pt}\par\nointerlineskip
\par\fontsize{8.74}{11.5}\selectfont
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[34.78mm][c]{\smash{Saturno}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[35.31mm][c]{\smash{Iovi}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[34.96mm][c]{\smash{Marti}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[34.78mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{31.78mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[35.31mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{32.31mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[34.96mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{31.96mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\par\nointerlineskip
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[15.63mm][c]{\smash{\textbf{apparit.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.01mm][c]{\smash{\textbf{occult.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.01mm][c]{\smash{\textbf{apparit.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.16mm][c]{\smash{\textbf{occult.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[15.66mm][c]{\smash{\textbf{apparit.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.16mm][c]{\smash{\textbf{occult.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{2.5pt}\hspace{1.2pt}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[19.93mm][c]{}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[15.63mm][c]{\rule[1pt]{16.63mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[16.01mm][c]{\rule[1pt]{17.01mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.2pt}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[16.01mm][c]{\rule[1pt]{17.01mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[16.16mm][c]{\rule[1pt]{17.16mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.2pt}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[15.66mm][c]{\rule[1pt]{16.66mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[16.16mm][c]{\rule[1pt]{17.16mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.2pt}\rule{.4pt}{2.5pt}\par\nointerlineskip
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{15.63mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.01mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.01mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.16mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{15.66mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.16mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][l]{\smash{al-Battānī. .}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[15.63mm][c]{20\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.01mm][c]{340\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.01mm][c]{20\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.16mm][c]{340\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[15.66mm][c]{20\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.16mm][c]{340\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][l]{\smash{Ḥabash . . .}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[15.63mm][c]{\smash{20}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.01mm][c]{\smash{340}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.01mm][c]{\smash{14}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.16mm][c]{\smash{346}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[15.66mm][c]{\smash{28}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[16.16mm][c]{\smash{332}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{15.63mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.01mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.01mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.16mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{15.66mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{16.16mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{5.60mm}\rule{139.93mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{0.60mm}\hspace{1.2pt}\rule{.4pt}{0.60mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{0.60mm}\hspace{1.5mm}\hspace{54.53mm}\hspace{1.5mm}\rule{.4pt}{0.60mm}\hspace{1.2pt}\rule{.4pt}{0.60mm}\hspace{1.5mm}\hspace{54.21mm}\hspace{1.5mm}\rule{.4pt}{0.60mm}\hspace{1.2pt}\rule{.4pt}{0.60mm}\par\nointerlineskip
\par\fontsize{8.74}{11.5}\selectfont
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[54.53mm][c]{\smash{Veneri}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[54.21mm][c]{\smash{Mercurio}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[54.53mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{51.53mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[54.21mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{51.21mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\par\nointerlineskip
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.96mm][c]{\smash{apparitioni}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.43mm][c]{\smash{occultationi}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.15mm][c]{\smash{apparitioni}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[25.92mm][c]{\smash{occultationi}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[25.96mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{22.96mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[25.43mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{22.43mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[25.15mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{22.15mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.5mm}\makebox[25.92mm][c]{\smash{\raisebox{-0.10mm}{$\overbrace{\hspace{22.92mm}}$}}}\hspace{1.5mm}\rule{.4pt}{2.20mm}\hspace{1.2pt}\rule{.4pt}{2.20mm}\par\nointerlineskip
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{\textbf{vespert.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.39mm][c]{\smash{\textbf{matut.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.04mm][c]{\smash{\textbf{vespert.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.25mm][c]{\smash{\textbf{matut.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[10.86mm][c]{\smash{\textbf{vespert.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.15mm][c]{\smash{\textbf{matut.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.46mm][c]{\smash{\textbf{vespert.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.32mm][c]{\smash{\textbf{matut.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{2.5pt}\hspace{1.2pt}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[19.93mm][c]{}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[11.43mm][c]{\rule[1pt]{12.43mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[11.39mm][c]{\rule[1pt]{12.39mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[11.04mm][c]{\rule[1pt]{12.04mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[11.25mm][c]{\rule[1pt]{12.25mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.2pt}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[10.86mm][c]{\rule[1pt]{11.86mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[11.15mm][c]{\rule[1pt]{12.15mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[11.46mm][c]{\rule[1pt]{12.46mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.5mm}\makebox[11.32mm][c]{\rule[1pt]{12.32mm}{.3pt}}\hspace{1.5mm}\rule{.4pt}{2.5pt}\hspace{1.2pt}\rule{.4pt}{2.5pt}\par\nointerlineskip
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.39mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.04mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.25mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{10.86mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.15mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.46mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.32mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][l]{\smash{al-Battānī. .}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{20\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.39mm][c]{200\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.04mm][c]{160\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.25mm][c]{340\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[10.86mm][c]{20\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.15mm][c]{200\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.46mm][c]{160\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.32mm][c]{340\rlap{°}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{5.6mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[19.93mm][l]{\smash{Ḥabash . . .}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.43mm][c]{\smash{24}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.39mm][c]{\smash{184}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.04mm][c]{\smash{176}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.25mm][c]{\smash{336}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[10.86mm][c]{\smash{51}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.15mm][c]{\smash{204}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.46mm][c]{\smash{156}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.32mm][c]{\smash{309}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{5.6mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{19.93mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.43mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.39mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.04mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.25mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{10.86mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.15mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.46mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{11.32mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\par\noindent\hspace*{5.60mm}\rule{139.92mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{5.60mm}\rule{139.92mm}{.4pt}\par
\end{LBlock}

\Nal{259}Nescio quo modo hi numeri supputati (\Gr{παχυμέστερον} « rudissime » ut \Name{Theon} I, 63 dicit); discrepantiae nullius momenti prorsus in calculo latitudinum.

Anguli BED, eclipticae et horizontis, aequales fiunt ad eclipticae puncta pariter ab uno aequinoctiorum dissita; item angulus ad punctum eclipticae oriens aequatur angulo ad oppositum\Ln{5} punctum quod simul occidit. Ergo, si planetae semper in plano eclipticae iacerent, scilicet latitudine destituti essent,

1° apparitionum (aut occultationum) arcus essent aequales in punctis pariter ab uno aequinoctiorum elongatis;

2° apparitionis arcus puncti \textit{x} aequarentur arcubus occultationis puncti \textit{x} + 180°;

\Ln{10}3° in punctis solstitialibus (90° et 270°), quae pariter ab aequinoctiis distant et diametraliter inter se opposita sunt, arcus apparitionum aequarentur arcubus occultationum;

4° arcus apparitionum aut occultationum planetarum omnium pro dato eclipticae puncto essent proportionales ad arcus visionis ipsorum planetarum; nam, in formula pro planetis in ecliptica iacentibus, ad idem eclipticae punctum solus arcus visionis variaret.

\Ln{15}Nunc planetarum superiorum tabulas inspiciamus.

In \textit{Saturno} apud \Name{Ptolemaeum} aequales sunt numeri apparitionum (aut occultationum) respondentes signis pariter ab alterutro aequinoctio remotis; discrepantes numeri pro signis diametraliter oppositis (solstitiis exceptis); discrepantes etiam apparitiones ab occultationibus punctorum oppositorum; demum maximae minimaeque quantitates in aequinoctiis occurrunt. \Ln{20}Inde patet Saturno esse latitudines \textit{aequales} proxime in longitudinibus a 0° aut 180° aeque distantibus, \textit{maximas} circa aequinoctia, prope solstitia \textit{nullas;} hoc est Saturni nodos prope solstitia (90° et 270°) incidere, sicut etiam e doctrina latitudinum Ptolemaica elucet\PrNote{1}{259}{Longitudo limitis borealis Saturni aequatur longitudini apogei detractis 50°, ut p. 239, l. 8-9, dixi; ergo, iuxta Ptolemaeum, 224° 10′ — 50° 0′ = 174° 10′. Qua re nodus ascendens 174° 10′ — 90° = 84° 10′, seu haud longe ab initio Cancri; descendens 264° 10′, sex fere gradibus ante initium Capricorni.}. — Sed in tabula \Name{al-Battānī} arcus apparitionis haud multum differt ab arcu occultationis in initiis Cancri et Capricorni, nec multum (infra 1° semper) discrepant inter se arcus apparitionum (aut \Ln{25}occultationum) locis ab uno aequinoctiorum aeque distantibus; unde colligitur latitudines Saturni \textit{nullas} esse punctis nonnihilo a solstitiis remotis, \textit{maximas} locis nonnihilo ab aequinoctiis dissitis. Re vera Albatenio longitudo apogei Saturni pro 1191 Dhū ’l-qarnayn est 244° 28′; ergo
\LDisp{}{longitudo limitis borealis = 244° 28′ — 50° 0′ = 194° 28′}
\LDisp{}{longitudo nodi ascendentis = 194° 28′ — 90° 0′ = 104° 28′.}

\noindent \Ln{30}Nodi scilicet in media puncta Cancri et Capricorni cadunt.

In \textit{Iove} apud \Name{Ptolemaeum} omnia quae in Saturno occurrunt; \textit{nullae} latitudines igitur paulo a solstitialibus punctis longe, \textit{maximae} circa aequinoctia, \textit{aequales} locis ab alterutro aequinoctio pariter remotis. Re vera apud Ptolemaeum long. limitis borealis Iovis = long. \Ln{35}apogei + 20° = 152° 9′ + 20° = 172° 9′; cadunt igitur nodi 8° ante initium Cancri et Capricorni. — Nec aliter apud \Name{al-Battānī}, iuxta quem:
\LDisp{}{limes borealis Iovis = 164° 28′ + 20° 0′ = 184° 28′,}

\noindent ita ut nodi 4° $\qfrac{1}{2}$ post initia Cancri et Capricorni incidant.

In \textit{Marte,} apud \Name{Ptolemaeum}, quae de Saturno et Iove diximus non occurrunt; sed \Ln{40}arcus apparitionum haud multum differunt ab arcubus occultationum punctorum diametraliter \Nal{260}oppositorum. Unde liquet nodos quidem esse a punctis solstitialibus remotos\PrNote{1}{260}{Limes borealis Martis longitudinem habet apogei; Ptolemaeo 106° 40′. Nodi igitur 16° 40′ et 196° 40′.}, sed latitudines planetae temporibus apparitionum et occultationum non esse magnas. — Apud \Name{al-Battānī}, si numeris impressis parvae emendationes inferantur, haec colliguntur:

1.° arcum apparitionis initii dati signi aequari arcui occultationis signi de diametro \Ln{5}oppositi;

2.° aequales esse arcus apparitionum (aut occultationum) pro punctis pariter ab alterutro aequinoctio remotis.

Iuxta al-Battānī, anno 1191 Dhū ’l-qarnayn, long. limitis borealis Martis = long. apogei = = 126° 58′; nodi igitur 36° 58′ et 216° 58′, seu longe a punctis aequinoctialibus et solstitialibus \Ln{10}dissitis. Maximae autem latitudines Martis in duabus oppositis plagis Caeli contingunt, nec eadem quantitate; nam latitudo borealis maxima est 4° 21′, australis 7° 7′. Ergo proprietates tabularum Martis nuper memoratae nonnisi ex hoc possunt ortae censeri, quod al-Battānī latitudinem Martis \textit{neglexerit.} Quod mirum non esse e sequentibus patebit: Ad Theonis exemplum, putat al-Battānī apparitiones (aut occultationes) Martis tunc esse exspectandas cum anomalia aequata \Ln{15}circiter 20° (aut 340°) fuerit. Huic anomaliae respondent in tabulis t. II, p. 140, latitudines Martis 0° 11′ in boream, 0° 5′ in austrum; harum latitudinum sexagesimis sumptis iuxta Albatenii praecepta (t. I, p. 115–116), quantitates iis minores eliciuntur, sicut ad initium Arietis — 0° 3′, Tauri — 0° 0′ 37″, Geminorum + 0° 4′ 17″, Cancri + 0° 8′ 45″, Librae + 0° 6′ 36″, Capricorni — 0° 3′ 58″, Aquarii — 0° 4′ 47″, Piscium — 0° 4′ 35″ etc. Tabulae apparitionum ad \Ln{20}\Gr{φ} = 36° 0′ conditae, ubi maximus angulus BED est 77° 35′ (in Librae initio), minimus 30° 25′ (in initio Arietis). Cum igitur perpaulae sint latitudines Martis pro instituto nostro sumendae, magni autem anguli eclipticae ac horizontis, differentia longitudinum planetae et puncti eclipticae cum planeta ascendentis adeo fiet parva ut, absque sensibili errore, possint anguli BED (quorum sinu et cotangente uti debemus) ad longitudinem planetae ipsam supputari. Praeterea \Ln{25}terminus ∓ lat. plan. × cotg BED Marti plerumque insensibilis fit; maxima enim cotangens adhibenda apud al-Battānī est, radio 1 partis sumpto, 1.73. Maximae quantitates illius termini sunt
\begin{LBlock}{28.5mm}{55.0mm}
\DL{\mbox{}\rlap{\hspace*{30.50mm}\smash{\rlap{+ (0° 3′ × 1.73)}}}\rlap{\hspace*{65.50mm}\smash{\rlap{=}}}\rlap{\hspace*{69.90mm}\smash{\rlap{+}}}\rlap{\hspace*{74.30mm}\smash{\rlap{0° 5′.19}}}\rlap{\hspace*{93.70mm}\smash{\rlap{in initio Arietis,}}}}
\DL{\mbox{}\rlap{\hspace*{30.50mm}\smash{\rlap{— (0° 8′.75 × 0.836)}}}\rlap{\hspace*{65.50mm}\smash{\rlap{=}}}\rlap{\hspace*{69.90mm}\smash{\rlap{—}}}\rlap{\hspace*{74.30mm}\smash{\rlap{0° 7′.31}}}\rlap{\hspace*{93.70mm}\smash{\rlap{in initio Cancri;}}}}
\end{LBlock}

\noindent \Ln{30}longe minores et etiam fere \textit{nullae} in aliis signis. — Poterat igitur al-Battānī tam parvas emendationes, ex latitudine exorientes, negligere in supputandis tabulis nonnisi ad rudiores calculos inservientibus.

Neglecta latitudine, nobis etiam facilis fieri debet tabularum constructio; tamen, calculis meis ductis, quantitates invenio multum ab Albatenianis discrepantes. Tria exempla adducam \Ln{35}numerorum qui, ut ex collatione cum variis lectionibus infra exhibenda apparebit, in codice Escurialensi certissimi sunt; arcus nempe apparitionum in initiis Arietis, Leonis, Virginis, quibus arcus occultationum in Libra, Aquario, Piscibus aequantur.

Primo anguli BED, ad initia E signorum ascendentia et latitudinem terrestrem \Gr{φ} = 36°, supputandi:

\Ln{40}gradus culminans = arcus eclipticae respondens quantitati (ascens. obl. E + 90°), tamquam ascensio recta consideratae\PrNote{2}{260}{In tabulis Albatenii, ascensiones rectas auctas 90° praebentibus, sufficit ascensionem obliquam E, absque augmento, in tabula ascensionum rectarum quaerere, arcumque eclipticae correspondentem sumere.};
\LMark{\Nal{261}}
\begin{LBlock}{6.4mm}{67.8mm}
\DL{\mbox{}\rlap{\hspace*{8.40mm}\smash{\rlap{altitudo gradus culminantis = (90° — \Gr{φ}) ± \Gr{δ} = 54° ± \Gr{δ}}}}}
\end{LBlock}
\LDisp{}{sin $BED=R\,\dfrac{\text{sin altit.\ gradus culm.}}{\text{sin arcus eclipt.\ inter }E\text{ et gradum culm.}}$\,.}

\noindent Ergo pro 0° longitudinis (initio Arietis):
\begin{LBlock}{6.1mm}{48.3mm}
\DL{\mbox{}\rlap{\hspace*{8.10mm}\smash{\rlap{asc. obl. 0° = 0°}}}\rlap{\hspace*{61.40mm}\smash{\rlap{grad. culm. = 270°}}}\rlap{\hspace*{111.30mm}\smash{\rlap{\Gr{δ} =}}}\rlap{\hspace*{122.90mm}\smash{\llap{23}\rlap{°}}}\rlap{\hspace*{128.70mm}\smash{\llap{35}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{8.40mm}\smash{\rlap{alt. gr. culm. = 54° — 23° 35′ = 30° 25′}}}\rlap{\hspace*{79.60mm}\smash{\rlap{sin}}}\rlap{\hspace*{91.30mm}\smash{\llap{30}\rlap{°}}}\rlap{\hspace*{97.10mm}\smash{\llap{25}\rlap{′}}}\rlap{\hspace*{117.00mm}\smash{\rlap{9.704 3947}}}}
\DL{\mbox{}\rlap{\hspace*{59.00mm}\smash{\rlap{$BED$ = 30° 25′}}}}
\end{LBlock}

\noindent Pro 120° (initio Leonis):
\begin{LBlock}{6.1mm}{48.3mm}
\DL{\mbox{}\rlap{\hspace*{8.10mm}\smash{\rlap{asc. obl. 120° = 106° 37′}}}\rlap{\hspace*{61.30mm}\smash{\rlap{grad. culm. = 18° 2′}}}\rlap{\hspace*{111.30mm}\smash{\rlap{\Gr{δ} =}}}\rlap{\hspace*{122.90mm}\smash{\llap{7}\rlap{°}}}\rlap{\hspace*{128.70mm}\smash{\llap{7}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{8.10mm}\smash{\rlap{alt. gr. culm. = 54° + 7° 7′ = 61° 7′}}}\rlap{\hspace*{79.40mm}\smash{\rlap{sin}}}\rlap{\hspace*{91.30mm}\smash{\llap{61}\rlap{°}}}\rlap{\hspace*{97.10mm}\smash{\llap{7}\rlap{′}}}\rlap{\hspace*{117.00mm}\smash{\rlap{9.942 3083}}}}
\DL{\mbox{}\rlap{\hspace*{42.60mm}\smash{\rlap{sin ($E$ — gr. culm.) = sin}}}\rlap{\hspace*{91.30mm}\smash{\llap{101}\rlap{°}}}\rlap{\hspace*{97.10mm}\smash{\llap{58}\rlap{′}}}\rlap{\hspace*{117.00mm}\smash{\rlap{9.990 4580}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{116.90mm}\rule{16.50mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{51.80mm}\smash{\rlap{$BED$ = 63° 30′ 57″}}}\rlap{\hspace*{117.00mm}\smash{\rlap{9.951 8503}}}}
\end{LBlock}

\noindent Pro 150° (initio Virginis):
\begin{LBlock}{6.1mm}{48.3mm}
\DL{\mbox{}\rlap{\hspace*{8.10mm}\smash{\rlap{asc. obl. 150° = 143° 35′}}}\rlap{\hspace*{61.30mm}\smash{\rlap{grad. culm. = 55° 36′}}}\rlap{\hspace*{111.30mm}\smash{\rlap{\Gr{δ} =}}}\rlap{\hspace*{122.90mm}\smash{\llap{19}\rlap{°}}}\rlap{\hspace*{128.70mm}\smash{\llap{21}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{8.10mm}\smash{\rlap{alt. gr. culm. = 54° + 19° 21′ = 73° 21′}}}\rlap{\hspace*{79.50mm}\smash{\rlap{sin}}}\rlap{\hspace*{91.30mm}\smash{\llap{73}\rlap{°}}}\rlap{\hspace*{97.10mm}\smash{\llap{21}\rlap{′}}}\rlap{\hspace*{117.00mm}\smash{\rlap{9.981 3986}}}}
\DL{\mbox{}\rlap{\hspace*{42.90mm}\smash{\rlap{sin ($E$ — gr. culm.) = sin}}}\rlap{\hspace*{91.30mm}\smash{\llap{94}\rlap{°}}}\rlap{\hspace*{97.10mm}\smash{\llap{4}\rlap{′}}}\rlap{\hspace*{117.00mm}\smash{\rlap{9.998 9052}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{116.90mm}\rule{16.50mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{52.10mm}\smash{\rlap{$BED$ = 73° 50′ 26″}}}\rlap{\hspace*{117.00mm}\smash{\rlap{9.982 4934}}}}
\end{LBlock}

Supputandi postea arcus appar. $=R\,\dfrac{\text{arcus visionis}}{\sin BED}$\,, ubi arcus visionis est 11° 30′ = = 41400″.
\begin{LBlock}{0.0mm}{35.9mm}
\DL{\mbox{}\rlap{\hspace*{51.00mm}\smash{\makebox[0pt][c]{0° (Arietis)}}}\rlap{\hspace*{86.60mm}\smash{\makebox[0pt][c]{120° (Leonis)}}}\rlap{\hspace*{122.40mm}\smash{\makebox[0pt][c]{150° (Virginis)}}}}
\DL{\mbox{}\rlap{\hspace*{15.30mm}\smash{\rlap{arc. visionis}}}\rlap{\hspace*{43.80mm}\smash{\rlap{4.617 0003}}}\rlap{\hspace*{79.50mm}\smash{\rlap{4.617 0003}}}\rlap{\hspace*{115.60mm}\smash{\rlap{4.617 0003}}}}
\DL{\mbox{}\rlap{\hspace*{15.30mm}\smash{\rlap{sin $BED$}}}\rlap{\hspace*{43.80mm}\smash{\rlap{9.704 3947}}}\rlap{\hspace*{79.50mm}\smash{\rlap{9.951 8503}}}\rlap{\hspace*{115.50mm}\smash{\rlap{9.982 4934}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{43.70mm}\rule{16.50mm}{.4pt}}\rlap{\hspace*{79.40mm}\rule{16.50mm}{.4pt}}\rlap{\hspace*{115.40mm}\rule{16.50mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{43.80mm}\smash{\rlap{4.912 6056}}}\rlap{\hspace*{79.70mm}\smash{\rlap{4.665 1500}}}\rlap{\hspace*{115.50mm}\smash{\rlap{4.634 5069}}}}
\DL{\mbox{}\rlap{\hspace*{34.10mm}\smash{\rlap{81772″ = 22° 42′ 52″}}}\rlap{\hspace*{71.40mm}\smash{\rlap{46254″ = 12° 50′ 54″}}}\rlap{\hspace*{108.70mm}\smash{\rlap{43103″ = 11° 58′ 23″}}}}
\par\vspace{2mm}
\DL{\mbox{}\rlap{\hspace*{0.50mm}\smash{\rlap{Ergo:}}}\rlap{\hspace*{31.60mm}\smash{\rlap{Arieti}}}\rlap{\hspace*{73.80mm}\smash{\rlap{Leoni}}}\rlap{\hspace*{113.40mm}\smash{\rlap{Virgini}}}}
\DL{\mbox{}\rlap{\hspace*{0.30mm}\smash{\rlap{al-Battānī}}}\rlap{\hspace*{35.70mm}\smash{\llap{29}\rlap{°}}}\rlap{\hspace*{41.70mm}\smash{\llap{0}\rlap{′}}}\rlap{\hspace*{76.60mm}\smash{\llap{16}\rlap{°}}}\rlap{\hspace*{82.60mm}\smash{\llap{7}\rlap{′}}}\rlap{\hspace*{117.40mm}\smash{\llap{15}\rlap{°}}}\rlap{\hspace*{123.40mm}\smash{\llap{8}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{0.40mm}\smash{\rlap{mea supputatio}}}\rlap{\hspace*{35.70mm}\smash{\llap{22}}}\rlap{\hspace*{41.70mm}\smash{\llap{43}}}\rlap{\hspace*{76.60mm}\smash{\llap{12}}}\rlap{\hspace*{82.60mm}\smash{\llap{51}}}\rlap{\hspace*{117.40mm}\smash{\llap{11}}}\rlap{\hspace*{123.40mm}\smash{\llap{58}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{31.30mm}\rule{11.50mm}{.4pt}}\rlap{\hspace*{72.40mm}\rule{11.30mm}{.4pt}}\rlap{\hspace*{113.20mm}\rule{11.30mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{8.00mm}\smash{\rlap{differentia}}}\rlap{\hspace*{35.70mm}\smash{\llap{6}\rlap{°}}}\rlap{\hspace*{41.70mm}\smash{\llap{17}\rlap{′}}}\rlap{\hspace*{76.60mm}\smash{\llap{3}\rlap{°}}}\rlap{\hspace*{82.60mm}\smash{\llap{16}\rlap{′}}}\rlap{\hspace*{117.40mm}\smash{\llap{3}\rlap{°}}}\rlap{\hspace*{123.40mm}\smash{\llap{10}\rlap{′}}}}
\end{LBlock}

Tantae sunt hae discrepantiae ut nullo modo eas explicare possim. Alias multas experientias quas institueram hic referre inutile puto.

\Ln{30}Utrum \Name{al-Battānī} has tabulas (quibus \textit{ne nimium confidatur monet}) ipse condiderit an ab aliis Arabicis astronomis iam supputatas acceperit, incertum erat. Cum codex Escurialensis vocalibus destitutus sit, locus t. III, p. 178, l. 4–7: \AR{وقد وضعت لها اقدار الرؤية بدرج البروج في كل اقليم على ما رصد من ظهورها في كل برج. ورسم ذلك في رؤس البروج وان كان ذلك ليس على الحقيقة من قبل ما يعرض من اختلاف عروضها ولذلك اقتصرنا على اثبات هذه الاقدار في اقليم واحد .....}, duplicem interpretationem sortitur ob \Ln{35}duplicem modum quo vox \AR{وضعت} signis vocalium instrui potest. Nam, si \AR{وُضِعَتْ} legatur, sensus fit: « iis (i. e. planetis) \textit{constitutae sunt} quantitates apparitionis, in signorum gradibus, pro omni climate, iuxta id apparitionum eorum quod observatum est in singulis signis; idque in initiis signorum descriptum est, licet non sit ad veritatem ob variationem in eorum (planetarum) latitudinibus exorientem. Qua re satis habuimus has quantitates ad unum tantum clima notare\Ln{40} .... ». Si \AR{وَضَعْتُ} legatur, ita erit vertendum: « iis \textit{constitui} (vel: \textit{constitueram}) quantitates\Nal{262} apparitionis.... », ut t. I. p. 118, l. 14 sqq.; usus promiscuus primae personae singularis et primae pluralis in verbo apud al-Battānī et Arabes res est haud rara. \Name{Plato} ita locum transtulit: « Quantitatem vero visus per gradus signorum omnibus planetis in unoquoque climate fore scriptam secundum eorum apparitionis in unoquoque climate considerationem addiscas,\Ln{5} quod licet prorsus veritati non concordat, eo quod latitudinum diversitas ibi contigit, in signorum tamen initiis scripsimus. Ideoque huius quantitates uni soli climati commendavimus ». — Priorem interpretationem (\textit{constitutae sunt}) videbimus p. 266 veram esse, quia al-Battānī tabulam suam iam ab aliis supputatam acceperit.

Certum est \Name{Albatenii} numeros, amanuensium mendis exceptis, ad amussim tabulae \Ln{10}\Name{Ḥabash} pro IV climate seu \Gr{φ} = 36° institutae concordare; qui Ḥabash, f. 73,r.—76,v., apparitiones et occultationes primo pro urbe Baghdād « usque ad latitudinem 34° 0′ » exhibet, postea pro singulis septem climatibus\PrNote{1}{262}{De ratione tabulas supputandi nihil dicit.}. — Auctores \textit{Tabularum Alphonsinarum} eandem quam Albatenii tabulam receperunt, nec fontem memorantes, nec eam tantum ad datum clima datumque tempus inservire monentes. — Sequenti igitur conspectu exhibebo pro quantitatibus \Ln{15}proxime a \Name{Schiaparelli} restitutis et p. 142–43 huius tomi impressis, varias lectiones codicis Escurialensis, versionis Hispanicae (f. 83,v.), operis Ḥabash, Tabularum Alphonsinarum\PrNote{2}{262}{Hac editione utor: \textit{Divi} \Name{Alphonsi} \textit{Romanorum et Hispaniarum Regis astronomicae tabulae in propriam integritatem restitutae.... Qua in} \textit{re Paschasius Hamellius Mathematicus insignis} \textit{idemque Regius professor, sedulam operam suam} \textit{praestitit.} Parisiis 1545. — Tabulae sunt p. 86 Veneri, p. 87 Mercurio, p. 88-90 superioribus planetis.}. — \Name{Theone} postea et \textit{Almagesto} Latino (ex Arabico) collatis, poterimus genuinas quantitates depromere.
\LCenter{\textbf{\Name{Saturnus.}}}
\begin{LBlock}{0.0mm}{36.8mm}
\par\noindent\hspace*{0.00mm}\rule{149.19mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.19mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.60mm][c]{17.60mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.60mm][c]{60.03mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Apparitiones}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{10.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.60mm][c]{60.66mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Occultationes}}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.60mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\hspace{1.5mm}\hspace{17.60mm}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.5mm}\makebox[60.03mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{63.03mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[60.66mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{63.66mm}{.4pt}}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{17.60mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}\\~}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.70mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.58mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.70mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.79mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.70mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.86mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.89mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.60mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.19mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{17.6mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{2.4mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.16mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.66mm}\hspace{7.2mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.22mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\par\nointerlineskip
\par\fontsize{8.556}{17.2}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{\hspace*{1.6mm}\AR{كد}24°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{\hspace*{1.6mm}\AR{كو}26°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{\AR{ل}30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{ز} 7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{\AR{ن}50′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{\AR{ز} 7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{لح}38′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{\AR{مج}43′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{\hspace*{1.6mm}\AR{يج}13°}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يو}16′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{14° \AR{مر}47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{\AR{لو}36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{لو}36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{\AR{لر}37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{\AR{لو}36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{لو}36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.60mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{مر}47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{\hspace*{1.6mm}\AR{كه}25°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.66mm][c]{\smash{—}}\makebox[7.20mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{17.6mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{1.2mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.16mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.66mm}\hspace{7.2mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.22mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{149.19mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.19mm}{.4pt}\par
\end{LBlock}
\LCenter{\Nal{263}\textbf{\Name{Iupiter.}}}
\begin{LBlock}{0.0mm}{37.2mm}
\par\noindent\hspace*{0.00mm}\rule{148.76mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.76mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.60mm][c]{17.69mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.60mm][c]{60.11mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Apparitiones}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{10.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.60mm][c]{60.06mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Occultationes}}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{10.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.60mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\hspace{1.5mm}\hspace{17.69mm}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.5mm}\makebox[60.11mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{63.11mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[60.06mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{63.06mm}{.4pt}}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{17.69mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}\\~}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.75mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.66mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.70mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.58mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.79mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.72mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.61mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.60mm][c]{12.52mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.60mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.60mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.76mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{17.69mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.61mm}\hspace{7.14mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{1pt}{2.4mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.16mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.12mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\par\nointerlineskip
\par\fontsize{8.556}{17.2}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{ير}17′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{لج}33′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{مد}44′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{\AR{ل}30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{لر}37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{ما}41′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{مد}44′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{\hspace*{1.6mm}\AR{كا}21°}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{\AR{نا}51′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{ا} 1′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{17.69mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.61mm}\hspace{7.14mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{1pt}{1.2mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.16mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.12mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.76mm}{1.3pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{13.90mm}\hspace{1.2pt}\rule{.4pt}{13.90mm}\hspace{1.5mm}\hspace{144.36mm}\hspace{1.5mm}\rule{.4pt}{13.90mm}\hspace{1.2pt}\rule{.4pt}{13.90mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[144.36mm][c]{\smash{\textbf{\Name{Mars.}}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.90mm}\hspace{1.2pt}\rule{.4pt}{6.90mm}\hspace{1.5mm}\hspace{144.36mm}\hspace{1.5mm}\rule{.4pt}{6.90mm}\hspace{1.2pt}\rule{.4pt}{6.90mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{148.76mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.76mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{17.69mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.61mm}\hspace{7.14mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{1pt}{2.4mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.16mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.12mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\par\nointerlineskip
\par\fontsize{8.556}{17.2}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{\AR{ر} 7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{\AR{ٮ} 2′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.61mm][c]{\smash{\AR{يه}15° \AR{يب}12′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{12′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{\AR{ٮا}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يا}11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{\hspace*{1.6mm}\AR{يو}16°}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{\AR{ٮد}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{\AR{ٮه}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يا}11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يب}12′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{12′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{\AR{يا}11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يا}11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{ر} 7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.66mm][c]{\smash{\AR{لح}38° \AR{نه}55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{\AR{نه}55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{—}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{\AR{ند}54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{ير}17′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.69mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.61mm][c]{\smash{\hspace*{1.6mm}\AR{كٮ}22°}}\makebox[7.14mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{\AR{نا}51′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يا}11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.16mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.12mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{17.69mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.61mm}\hspace{7.14mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{1pt}{1.2mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.16mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.12mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.76mm}{1.3pt}\par\nointerlineskip
\end{LBlock}
\LCenter{\Nal{264}\textbf{Apparitiones Veneris.}}
\begin{LBlock}{0.0mm}{37.7mm}
\par\noindent\hspace*{0.00mm}\rule{148.26mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.26mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{10.80mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.80mm][c]{17.62mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{10.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.80mm][c]{60.19mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Ortus Vespertinus}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{10.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][10.80mm][c]{59.55mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Occasus matutinus}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{10.80mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{10.80mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\hspace{1.5mm}\hspace{17.62mm}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.5mm}\makebox[60.19mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{63.19mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[59.55mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{62.55mm}{.4pt}}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{17.62mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}\\~}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{12.80mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{12.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{12.61mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{12.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{12.69mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{12.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{12.80mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.80mm][c]{11.91mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.80mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.80mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.26mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.7mm}\hspace{1.2pt}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{17.62mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.7mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.24mm}\hspace{6.67mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.2pt}\rule{.4pt}{3.7mm}\par\nointerlineskip
\par\fontsize{8.556}{17.2}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{ما}41′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{لا}31′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{\hspace*{1.6mm}\AR{يب}12°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{\AR{كط}29′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ح} 8°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{\hspace*{1.6mm}\AR{ح} 8°}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.61mm][c]{\smash{\AR{ح} 8° \AR{لط}39′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{لط}39′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{\AR{كح}28′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{نح}58′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{لح}38′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{لح}38′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\AR{ير}17′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{\AR{نح}58′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{نط}59′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\AR{يط}19′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.91mm][c]{\smash{\AR{ح} 8° \AR{نط}59′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\AR{نج}53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{نج}53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{نج}53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{نج}53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\AR{مر}47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{نز}57′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{نز}57′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{نز}57′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{ط} 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{ط} 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\AR{ط} 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{\AR{ط} 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.80mm][c]{\smash{\AR{ر} 7° \AR{نا}51′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ر} 7° \AR{نا}51′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.61mm][c]{\smash{\AR{ر} 7° \AR{يا}11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{\AR{ر} 7° \AR{يا}11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{نو}56′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يو}16′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{نو}56′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[12.69mm][c]{\smash{\AR{يب}12° \AR{كز}27′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{يب}12° \AR{كد}24′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.80mm][c]{\smash{12° 27′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.91mm][c]{\smash{12° 77′!}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{نح}58′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{نح}58′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{يه}15° \AR{كج}23′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{\hspace*{1.6mm}\AR{يه}15°}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{\AR{يه}15° \AR{ك}20′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.3mm}\hspace{1.2pt}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{17.62mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.3mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.5mm}\hspace{5.24mm}\hspace{6.67mm}\hspace{1.5mm}\rule{.4pt}{3.3mm}\hspace{1.2pt}\rule{.4pt}{3.3mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.26mm}{1.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{8.70mm}\hspace{1.2pt}\rule{.4pt}{8.70mm}\hspace{1.5mm}\hspace{143.86mm}\hspace{1.5mm}\rule{.4pt}{8.70mm}\hspace{1.2pt}\rule{.4pt}{8.70mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[143.86mm][c]{\smash{\textbf{Occultationes Veneris.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.40mm}\hspace{1.2pt}\rule{.4pt}{2.40mm}\hspace{1.5mm}\hspace{143.86mm}\hspace{1.5mm}\rule{.4pt}{2.40mm}\hspace{1.2pt}\rule{.4pt}{2.40mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{148.26mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.26mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{8.45mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{8.45mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][8.45mm][c]{17.62mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\hspace{1.5mm}\rule[-1mm]{.4pt}{8.45mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][8.45mm][c]{60.19mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Ortus matutinus}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{8.45mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][8.45mm][c]{59.55mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Occasus vespertinus}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{8.45mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{8.45mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\hspace{1.5mm}\hspace{17.62mm}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.5mm}\makebox[60.19mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{63.19mm}{1.2pt}}\hspace{1.5mm}\rule{1pt}{0.40mm}\hspace{1.5mm}\makebox[59.55mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{62.55mm}{1.2pt}}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.8mm}\hspace{1.2pt}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{17.62mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.8mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.5mm}\hspace{5.24mm}\hspace{6.67mm}\hspace{1.5mm}\rule{.4pt}{3.8mm}\hspace{1.2pt}\rule{.4pt}{3.8mm}\par\nointerlineskip
\par\fontsize{8.556}{17.2}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{\hspace*{1.6mm}\AR{ب} 2°}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ب} 2°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{\hspace*{1.6mm}\AR{ب} 2°}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[12.69mm][c]{\smash{\AR{ج} 3° \AR{ل}30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{3° 30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.80mm][c]{\smash{3° 30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.91mm][c]{\smash{3° 30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{ند}54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{مه}45′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{يب}12′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{مه}45′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{ير}17′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{مه}45′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{\hspace*{1.6mm}\AR{يا}11°}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{كو}26′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{م}40′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{يج}13′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.06mm][c]{\smash{\AR{ا} 1′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{—}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ر} 7°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{\hspace*{1.6mm}\AR{ر} 7°}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.61mm][c]{\smash{\AR{ر} 7° \AR{مح}....}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{\hspace*{1.6mm}\AR{ر} 7°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ه} 5° \AR{نب}52′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ه} 5°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{\hspace*{1.6mm}\AR{ه} 5°}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ر} 7°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ب} 2° \AR{لح}38′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.61mm][c]{\smash{\AR{ب} 2° \AR{لو}36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{\AR{ب} 2° \AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{\hspace*{1.6mm}\AR{ر} 7°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ب} 2° \AR{لح}38′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ب} 2°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.24mm][c]{\smash{\hspace*{1.6mm}\AR{ب} 2°}}\makebox[6.67mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ح} 8°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ا} 1° \AR{لو}36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.61mm][c]{\smash{\AR{ا} 1° \AR{كه}25′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{\AR{ا} 1° \AR{لو}36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[12.69mm][c]{\smash{\AR{ا} 1° \AR{نب}52′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ا} 1° \AR{ند}54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.80mm][c]{\smash{\AR{ا} 1° \AR{يب}12′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.91mm][c]{\smash{\AR{ا} 1° \AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.62mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{ر} 7°}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ب} 2° \AR{مح}48′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{\hspace*{1.6mm}\AR{ب} 2°}}\makebox[7.06mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{\AR{ب} 2° \AR{مه}45′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[12.69mm][c]{\smash{\AR{ا} 1° \AR{لا}31′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{1° 31′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.80mm][c]{\smash{\AR{ب} 2° 31′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[11.91mm][c]{\smash{1° 31′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.6mm}\hspace{1.2pt}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{17.62mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.06mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.6mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.5mm}\hspace{5.24mm}\hspace{6.67mm}\hspace{1.5mm}\rule{.4pt}{3.6mm}\hspace{1.2pt}\rule{.4pt}{3.6mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.26mm}{1.3pt}\par\nointerlineskip
\end{LBlock}
\LCenter{\Nal{265}\textbf{Apparitiones Mercurii.}}
\begin{LBlock}{0.0mm}{36.6mm}
\par\noindent\hspace*{0.00mm}\rule{149.38mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.38mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{11.00mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.00mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.00mm][c]{17.50mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.00mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.00mm][c]{60.77mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Ortus vespertinus}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{11.00mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.00mm][c]{60.21mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Occasus matutinus}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.00mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.00mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\hspace{1.5mm}\hspace{17.50mm}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.5mm}\makebox[60.77mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{63.77mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[60.21mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{63.21mm}{.4pt}}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{17.50mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}\\~}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{13.05mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{12.89mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{12.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{12.68mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{12.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Codex\\Escurialensis}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{12.70mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Versio\\Hispanica}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{12.88mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Ḥabash}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][11.90mm][c]{12.58mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Tabulae\\Alphonsinae}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{11.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{11.90mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.38mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.75mm}\hspace{1.2pt}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{17.5mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.74mm}\hspace{7.31mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.22mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.1mm}\hspace{1.5mm}\rule{1pt}{3.75mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.21mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.2pt}\rule{.4pt}{3.75mm}\par\nointerlineskip
\par\fontsize{8.556}{17.2}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{كد}24′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{\hspace*{1.6mm}\AR{ك}20°}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{لح}38′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{يج}13′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{لر}37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{لر}37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{لر}37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{لط}39′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{\AR{يج}13′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{13′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{13′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{\AR{نج}53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{يج}13′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{يا}11° \AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{ن}50′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{ن}50′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{\AR{يط}19′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{لط}39′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{يط}19′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{\hspace*{1.6mm}\AR{يج}13°}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{\hspace*{1.6mm}\AR{ك}20°}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{\AR{ك}20° \AR{نه}55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.68mm][c]{\smash{20° \AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{ح} 8′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{يد}14′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.5mm}\hspace{1.2pt}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{17.5mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{5.74mm}\hspace{7.31mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.22mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.1mm}\hspace{1.5mm}\rule{1pt}{3.5mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.21mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{.4pt}{3.5mm}\hspace{1.2pt}\rule{.4pt}{3.5mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.38mm}{1.3pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{8.80mm}\hspace{1.2pt}\rule{.4pt}{8.80mm}\hspace{1.5mm}\hspace{144.98mm}\hspace{1.5mm}\rule{.4pt}{8.80mm}\hspace{1.2pt}\rule{.4pt}{8.80mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[144.98mm][c]{\smash{\textbf{Occultationes Mercurii.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.50mm}\hspace{1.2pt}\rule{.4pt}{2.50mm}\hspace{1.5mm}\hspace{144.98mm}\hspace{1.5mm}\rule{.4pt}{2.50mm}\hspace{1.2pt}\rule{.4pt}{2.50mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{149.38mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.38mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{8.55mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{8.55mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][8.55mm][c]{17.50mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\hspace{1.5mm}\rule[-1mm]{.4pt}{8.55mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][8.55mm][c]{60.77mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Ortus matutinus}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{8.55mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][8.55mm][c]{60.21mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \textsc{Occasus vespertinus}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{8.55mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{8.55mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\hspace{1.5mm}\hspace{17.50mm}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.5mm}\makebox[60.77mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{63.77mm}{1.2pt}}\hspace{1.5mm}\rule{1pt}{0.40mm}\hspace{1.5mm}\makebox[60.21mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{63.21mm}{1.2pt}}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.75mm}\hspace{1.2pt}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{17.5mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.74mm}\hspace{7.31mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.22mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.1mm}\hspace{1.5mm}\rule{1pt}{3.75mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.21mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{.4pt}{3.75mm}\hspace{1.2pt}\rule{.4pt}{3.75mm}\par\nointerlineskip
\par\fontsize{8.556}{17.2}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{\AR{يد}14° \AR{ط} 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.70mm][c]{\smash{\AR{يب}12° \AR{ط} 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.88mm][c]{\smash{12° 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.58mm][c]{\smash{12° 9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{\hspace*{1.6mm}\AR{كد}24°}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.68mm][c]{\smash{\AR{كد}24° \AR{لب}32′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{\AR{نب}52′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{52′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{\hspace*{1.6mm}\AR{يج}13°}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{88′!}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{كه}25′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{\AR{لر}37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.05mm][c]{\smash{\AR{يد}14° \AR{كط}29′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{\AR{كط}29′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{14° 29′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{29′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{\AR{يح}18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.05mm][c]{\smash{\AR{يب}12° \AR{ي}10′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.89mm][c]{\smash{12° 10′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.73mm][c]{\smash{12° 10′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.68mm][c]{\smash{12° 10′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{\hspace*{1.6mm}\AR{يب}12°}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.68mm][c]{\smash{12° \AR{يو}16′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{\hspace*{1.6mm}\AR{ير}17°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{17°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{17°}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{17°}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{\AR{نو}56′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\AR{يو}16′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{\AR{يه}15′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{\hspace*{1.6mm}\AR{يد}14°}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.50mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.74mm][c]{\smash{—}}\makebox[7.31mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.22mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.58mm][c]{\smash{—}}\makebox[7.10mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{\AR{مر}47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.67mm][c]{\smash{—}}\makebox[7.21mm][c]{\smash{47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.54mm][c]{\smash{—}}\makebox[7.04mm][c]{\smash{47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{17.5mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.74mm}\hspace{7.31mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.22mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.58mm}\hspace{7.1mm}\hspace{1.5mm}\rule{1pt}{3.9mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.67mm}\hspace{7.21mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.54mm}\hspace{7.04mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.38mm}{1.3pt}\par\nointerlineskip
\end{LBlock}

\Nal{266}Satis apparet has omnes discrepantias non ex diversis supputationibus ortas esse, sed ex \textit{Arabicis} exemplaribus unius et eiusdem archetypi. In Tabulis ipsis Alphonsinis impressis hi lapsus tantum ab Europaeis amanuensibus vel typothetis proveniunt: minuta 77′ (pro 27′) in apparitione Veneris ad occasum matutinum pro initio Sagittarii; minuta 32′ (pro 23′) ac 88′ \Ln{5}(pro 8′) in occultatione Mercurii ad ortum matutinum pro initiis Tauri et Librae. Minuta 31′ pro 0′ in apparitione Veneris ad ortum vespertinum in initio Arietis, ex eo probabiliter orta sunt, quod codex aliquis Arabicus eo loco cyphrum (0) indicavisset negatione Arabica \AR{لا} « non » (sicut perraro etiam in codice Escurialensi), quam interpres Latinus iuxta valorem numeralem litterarum recepit.

\Ln{10}Mirum summopere quod posterius animadverti, \textit{Latina} versione \textit{Almagesti,} a \Name{Gherardo} \Name{Cremonensi} ex Arabico facta et Venetiis anno 1515 typis expressa (curante P. Liechtenstein), f. 152,r. non tabulam textus Graeci exhiberi, sed \textit{aliam} Albatenianae, Ḥabashi et Alphonsinae quadrantem. Quis eam posuerit loco verae Ptolemaicae, scriba aliquis Graecus an interpres Arabicus (al-Ḥaǵǵāǵ) an Gherardus an editor, nescio; perutilis ad veras lectiones eruendas\Ln{15} ut infra patebit.

Quae antecedunt typis iam exprimenda curaveram, cum \Name{Theonis} \textit{Canones} iterum perlegi a quibus nullum auxilium in hanc rem exspectandum erat; nec paucum stupui quantitates \Name{Albatenii} apud eum inveniens. Nam t. III, p. 30–31, eandem tabulam quam \Name{Ptolemaeus} in \textit{Almagesto Graeco} praebet, inscriptam \Gr{φάσεων ἀποστάσεις πρὸς τὸν ἀκριβῆ ἥλιον} « elongationes\Ln{20} phasium a Sole vero », cuius nulla mentio in praeceptis de canonum usu t. I, p. 61–66; sed eodem t. III, p. 16-29, pro singulis septem climatibus quorum longissimi dies a 13\textsuperscript{\textit{h}} ad 16\textsuperscript{\textit{h}} per intervalla dimidiae horae variant, apparitiones et occultationes planetarum\PrNote{1}{266}{In \textit{superioribus} \Gr{φάσεις ἑῴας ἀνατολῆς} « apparitiones ortus matutini » et \Gr{φάσεις ἑσπερίας δύσεως} « apparitiones occasus vespertini » inscriptae; in \textit{inferioribus} planetis \Gr{φάσεις ἑσπερίας ἀνατολῆς, φ}. \Gr{ἑῴας} \Gr{κρύψεως, φ}. \Gr{ἑῴας ἀνατολῆς, φ}. \Gr{ἑσπερίας κρύψεως}. Tituli pagg. 23-25 false a Halma collocati; pertinent enim ad p. 25, 23, 24 (loco 23, 24, 25).} exhibet numeris \textit{qui nullo modo} possunt cum \textit{Ptolemaicis componi!} Has tabulas singulis climatibus accommodatas memorat \Name{Theon} in praeceptis t. I, p. 63, unde certissime elucet easdem complecti\Ln{25} « distantias phasium (i. e. apparitionum et occultationum) a Sole in ecliptica metitas » (\Gr{αἱ πρὸς τὸν ἥλιον ἐπὶ τοῦ διὰ μέσων τῶν ζωδίων τῶν φάσεων ἀποστάσεις}), planeta semper in initiis signorum collocato. Omnes columnae IV climatis, cuius longissimus dies 14\textsuperscript{\textit{h}} $\qfrac{1}{2}$ et latitudo 36°, \textit{Albatenianis} etc. congruunt; qua re, licet unica editio Halma crebris scateat mendis, auxilio Graecarum lectionum cum reliquis collatarum possumus fere ubique errores codicis Escurialensis\Ln{30} certissime emendare.

De ratione et elementis quibus hae tabulae climatum constructae sunt \Name{Theon} nihil narrat; res igitur nobis ut antea obscurissima. Diversa obliquitas eclipticae a Theone recepta (23° 51′) permodicam differentiam immittit angulis BED eclipticae et horizontum\PrNote{2}{266}{Calculis ductis ad Theonis tabulas ascensionum obliquarum et rectarum, exeunt pro \Gr{φ} = 36° anguli 30° 9′ in initio Arietis, 31° 49′ Tauri, 50° 1′ Cancri, 63° 36′ Leonis, 74° 4′ Virginis (Albat. 30° 25′, 32° 26′, 50° 5′, 63° 31′, 73° 50′) etc.}, quae nullius momenti est in tabularum constructione. At longitudines apogeorum a Theone sumptae\PrNote{3}{266}{Occurrunt in titulis tabularum aequationum planetarum, ubi \Gr{ἐπιλήψεις} « prehensiones, retentiones » vocantur: Saturno 110° 30′, Iovi 38° 30′, Marti 353° 0′, Veneri 292° 30′, Mercurio 67° 30′. Hoc est 113° 40′ (Iovi 113° 39′) \textit{minus} quam longitudines apogeorum \Name{Ptolemaei}! Unde sumptas Theon non dicit. Apogeum (\Gr{ἐπίληψις}) Solis est 65° 30′ ut in Almagesto.} \Ln{35}minime conveniunt tabulis ipsis, quibus contra quadrant apogea Albatenii ut p. 259 vidimus; qua re de tabularum origine in summa perplexitate versamur.
\LCenter{\Nal{267}\textbf{Variae lectiones \textit{Almagesti} ed. \Name{Liechtenstein}}\PrNote{1}{267}{Numeri intra parentheses falsi; qui Italicis sive inclinatis litteris (simul cum typis Arabicis) impressi sunt, incerti; reliqui iusti.}.}
\begin{LBlock}{0.0mm}{37.1mm}
\par\noindent\hspace*{0.00mm}\rule{148.92mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.92mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{17.71mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{39.04mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Saturnus}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{38.98mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Iupiter}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{38.94mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Mars}}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.20mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\hspace{1.5mm}\hspace{17.71mm}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.5mm}\makebox[39.04mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{42.04mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[38.98mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{41.98mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[38.94mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{41.94mm}{.4pt}}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.71mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}\\~}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.95mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.95mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.95mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.89mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.99mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.81mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.70mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.92mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{17.71mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{1pt}{3.9mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.87mm}\hspace{10.02mm}\hspace{1.5mm}\rule{1pt}{3.9mm}\hspace{1.5mm}\hspace{7.92mm}\hspace{10.07mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.83mm}\hspace{9.98mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\par\nointerlineskip
\par\fontsize{8.556}{15}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{(33′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{(12′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{(7′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{(16°)}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{(8′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{(14′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{(14′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{(17°)}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{44′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{(15′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{(14′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{(15′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{(12′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{(14′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{(36′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{(15′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{(14′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{(14′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{21′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{17.71mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{1pt}{4mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.87mm}\hspace{10.02mm}\hspace{1.5mm}\rule{1pt}{4mm}\hspace{1.5mm}\hspace{7.92mm}\hspace{10.07mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.83mm}\hspace{9.98mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.92mm}{1.3pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{9.20mm}\hspace{1.2pt}\rule{.4pt}{9.20mm}\hspace{1.5mm}\hspace{144.52mm}\hspace{1.5mm}\rule{.4pt}{9.20mm}\hspace{1.2pt}\rule{.4pt}{9.20mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{148.91mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.91mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.30mm][c]{17.78mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.30mm][c]{60.14mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Venus}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{9.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.30mm][c]{60.09mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Mercurius}}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.30mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.5mm}\makebox[60.14mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{63.14mm}{1.2pt}}\hspace{1.5mm}\rule{1pt}{0.40mm}\hspace{1.5mm}\makebox[60.09mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{63.09mm}{1.2pt}}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{17.78mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.53mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.47mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.39mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.56mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{6.30mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.80mm}\hspace{1.2pt}\rule{.4pt}{1.80mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.5mm}\makebox[28.53mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.53mm}}$}}}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.5mm}\makebox[28.47mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.47mm}}$}}}\hspace{1.5mm}\rule{1pt}{1.80mm}\hspace{1.5mm}\makebox[28.39mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.39mm}}$}}}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.5mm}\makebox[28.56mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.56mm}}$}}}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.2pt}\rule{.4pt}{1.80mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{17.78mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus vesp.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.66mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. mat.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.70mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus mat.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. vesp.}}}\hspace{1.5mm}\rule[-1mm]{1pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.52mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus vesp.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. mat.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.80mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus mat}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.62mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. vesp.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{5.20mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.91mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.9mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\par\nointerlineskip
\par\fontsize{8.556}{15}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{(31′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{2°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{12°}}\makebox[7.07mm][c]{\smash{9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{(29′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{3°}}\makebox[7.07mm][c]{\smash{30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{\hspace*{1.6mm}\AR{كد} \textit{24°}}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{39′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{(4′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{(38′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{(12′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{19′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{45}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{(11°)}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{(53′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{(40′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{(56′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{57′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{50′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{29′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{7°}}\makebox[7.13mm][c]{\smash{(51′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{12°}}\makebox[7.17mm][c]{\smash{10′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{56′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{12°}}\makebox[7.09mm][c]{\smash{27′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{7°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{5°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\AR{يو} \textit{16′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{17°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{58′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{(18′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{2°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{2°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{(19′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{(19′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{(16′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{1°}}\makebox[7.11mm][c]{\smash{36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{(3°)}}\makebox[7.07mm][c]{\smash{(24′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{20°}}\makebox[7.01mm][c]{\smash{(15′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{15°}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{2°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{31′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{(18′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{(14′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.7mm}\hspace{1.2pt}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.7mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.2pt}\rule{.4pt}{3.7mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.91mm}{1.3pt}\par\nointerlineskip
\end{LBlock}
\LCenter{\Nal{268}\textbf{Variae lectiones \Name{Theonis}}\PrNote{1}{268}{Numeri intra parentheses falsi; qui Italicis seu inclinatis litteris expressi sunt (simul cum Graecis typis) incerti; reliqui recipiendi.}.}
\begin{LBlock}{0.0mm}{37.1mm}
\par\noindent\hspace*{0.00mm}\rule{148.92mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.92mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{17.71mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{39.04mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Saturnus}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{38.98mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Iupiter}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{13.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.20mm][c]{38.94mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Mars}}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.20mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\hspace{1.5mm}\hspace{17.71mm}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.5mm}\makebox[39.04mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{42.04mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[38.98mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{41.98mm}{.4pt}}\hspace{1.5mm}\rule{1pt}{0.10mm}\hspace{1.5mm}\makebox[38.94mm][l]{\hspace*{-1.50mm}\rule[0.05mm]{41.94mm}{.4pt}}\hspace{1.5mm}\rule{.4pt}{0.10mm}\hspace{1.2pt}\rule{.4pt}{0.10mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.71mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}\\~}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.95mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.95mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.95mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.89mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.99mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.70mm][c]{17.81mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.70mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.70mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.92mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{17.71mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{1pt}{3.9mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.87mm}\hspace{10.02mm}\hspace{1.5mm}\rule{1pt}{3.9mm}\hspace{1.5mm}\hspace{7.92mm}\hspace{10.07mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{7.83mm}\hspace{9.98mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\par\nointerlineskip
\par\fontsize{8.556}{15}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{\Gr{κα} \textit{21′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{(14°)}}\makebox[10.05mm][c]{\smash{53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{52′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{\Gr{ϑ} \textit{9′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{44′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{(27°)}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{(20′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{42′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{(20′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{7′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{56′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.71mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.90mm][c]{\smash{—}}\makebox[10.05mm][c]{\smash{21′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.87mm][c]{\smash{—}}\makebox[10.02mm][c]{\smash{\Gr{λα} \textit{31′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[7.92mm][c]{\smash{—}}\makebox[10.07mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.83mm][c]{\smash{—}}\makebox[9.98mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{17.71mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{1pt}{4mm}\hspace{1.5mm}\hspace{7.9mm}\hspace{10.05mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.87mm}\hspace{10.02mm}\hspace{1.5mm}\rule{1pt}{4mm}\hspace{1.5mm}\hspace{7.92mm}\hspace{10.07mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.5mm}\hspace{7.83mm}\hspace{9.98mm}\hspace{1.5mm}\rule{.4pt}{4mm}\hspace{1.2pt}\rule{.4pt}{4mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.92mm}{1.3pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{9.20mm}\hspace{1.2pt}\rule{.4pt}{9.20mm}\hspace{1.5mm}\hspace{144.52mm}\hspace{1.5mm}\rule{.4pt}{9.20mm}\hspace{1.2pt}\rule{.4pt}{9.20mm}\par\nointerlineskip
\par\noindent\hspace*{0.00mm}\rule{148.91mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{148.91mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.30mm][c]{17.78mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode ~\\ \textbf{\textsc{Signa}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.30mm][c]{60.14mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Venus}}}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{9.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][9.30mm][c]{60.09mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{8.74}{11}\selectfont \Name{\textsc{Mercurius}}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{9.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{9.30mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.5mm}\makebox[60.14mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{63.14mm}{1.2pt}}\hspace{1.5mm}\rule{1pt}{0.40mm}\hspace{1.5mm}\makebox[60.09mm][l]{\hspace*{-1.50mm}\rule[0.20mm]{63.09mm}{1.2pt}}\hspace{1.5mm}\rule{.4pt}{0.40mm}\hspace{1.2pt}\rule{.4pt}{0.40mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{17.78mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{\Name{\textsc{zodiaci}}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.53mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.47mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{1pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.39mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Apparitio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][6.30mm][c]{28.56mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode \textbf{{\fontsize{6.072}{8}\selectfont Occultatio}}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{6.30mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{6.30mm}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.80mm}\hspace{1.2pt}\rule{.4pt}{1.80mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.5mm}\makebox[28.53mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.53mm}}$}}}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.5mm}\makebox[28.47mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.47mm}}$}}}\hspace{1.5mm}\rule{1pt}{1.80mm}\hspace{1.5mm}\makebox[28.39mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.39mm}}$}}}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.5mm}\makebox[28.56mm][c]{\smash{\raisebox{-0.30mm}{$\overbrace{\hspace{25.56mm}}$}}}\hspace{1.5mm}\rule{.4pt}{1.80mm}\hspace{1.2pt}\rule{.4pt}{1.80mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{17.78mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus vesp.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.66mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. mat.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.70mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus mat.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. vesp.}}}\hspace{1.5mm}\rule[-1mm]{1pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.52mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus vesp.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. mat.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.80mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont ortus mat.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][5.20mm][c]{12.62mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{6.072}{8}\selectfont occas. vesp.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{5.20mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{5.20mm}}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.91mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.9mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.9mm}\hspace{1.2pt}\rule{.4pt}{3.9mm}\par\nointerlineskip
\par\fontsize{8.556}{15}\selectfont
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Aries}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{41′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.63mm][c]{\smash{2° \Gr{κ} \textit{20′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{12°}}\makebox[7.07mm][c]{\smash{9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Taurus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{3°}}\makebox[7.07mm][c]{\smash{30′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{(21°)}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{52′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Gemini}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{39′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{37′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Cancer}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{44′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Leo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\Gr{α} \textit{1′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{19′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{45′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{(32°)}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{59′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Virgo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{53′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[12.70mm][c]{\smash{(26°) \Gr{ιε} \textit{15′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Libra}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{57′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{9′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{50′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{29′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{18′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Scorpius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{7°}}\makebox[7.13mm][c]{\smash{11′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{—}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{12°}}\makebox[7.17mm][c]{\smash{10′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Sagittarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{56′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{12°}}\makebox[7.09mm][c]{\smash{27′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{7°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{5°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{\Gr{ιϛ} \textit{16′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{17°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Capricornus}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{58′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{58′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{2°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{2°}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{56}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Aquarius}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{\Gr{νζ} \textit{57′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{(9′)}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{1°}}\makebox[7.11mm][c]{\smash{36′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{1°}}\makebox[7.07mm][c]{\smash{54′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{20°}}\makebox[7.01mm][c]{\smash{55′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[17.78mm][l]{\smash{Pisces}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{(11°)}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.57mm][c]{\smash{—}}\makebox[7.09mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.59mm][c]{\smash{2°}}\makebox[7.11mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.56mm][c]{\smash{(4°)}}\makebox[7.07mm][c]{\smash{31′}}\hspace{1.5mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{1.5mm}\makebox[5.51mm][c]{\smash{—}}\makebox[7.01mm][c]{\smash{\Gr{λε} \textit{35′}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.60mm][c]{\smash{—}}\makebox[7.13mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.63mm][c]{\smash{—}}\makebox[7.17mm][c]{\smash{—}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.55mm][c]{\smash{—}}\makebox[7.07mm][c]{\smash{47′}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.7mm}\hspace{1.2pt}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{17.78mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.57mm}\hspace{7.09mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.59mm}\hspace{7.11mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.56mm}\hspace{7.07mm}\hspace{1.5mm}\rule{1pt}{3.7mm}\hspace{1.5mm}\hspace{5.51mm}\hspace{7.01mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.6mm}\hspace{7.13mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.63mm}\hspace{7.17mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.5mm}\hspace{5.55mm}\hspace{7.07mm}\hspace{1.5mm}\rule{.4pt}{3.7mm}\hspace{1.2pt}\rule{.4pt}{3.7mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{148.91mm}{1.3pt}\par\nointerlineskip
\end{LBlock}

\Nal{269}Ergo ad tabulam \Name{al-Battānī} omni ex parte emendandam recipiantur lectiones omnes \Name{Theonis} omnesque \textit{Almagesti} ed. \Name{Liechtenstein}, quae nec incertae nec falsae in conspectibus p. 267 et 268 apparent; praeterea gradus occasus vespertini Veneris 2° restituantur.

Restat ut moneamus collocationem quaternarum columnarum Veneris et Mercurii (p. 143) \Ln{5}sub binis titulis generalioribus « apparitionis » et « occultationis », quam e codice Escurialensi recepi, vix esse probandam; bini enim ortus sub \textit{apparitione,} bini occasus sub \textit{occultatione} collocandi erant. Parvam mendam non habet versio Hispanica, quia quaternas planetarum inferiorum columnas titulo generaliore « parescimiento de Venus (Mercurio) et so ascondimiento » instruit.
\NHead{T30}{\Ln{10}\textit{Ad pag. 144–177.} — \textbf{Catalogus fixarum pro anno 1191 Dhū ’l-qarnayn.}}{Ad pag. 144\9040\023177. \9040\024 Catalogus fixarum pro anno 1191 Dh\81\153 \9040\031l-qarnayn.}

Memoratus cap. LI (t. I, p. 124–26); Arabice editus t. III, p. 245–74. — Eius epocha 1 ādhār 1191 Dhū ’l-qarnayn, seu 1 Martii 888 Chr.\PrNote{1}{269}{Praeter \Name{aṣ-Ṣūfī} testimonium et ea quae t. I, p. 293-94 exposui, catalogus ipse certissime ostendit annum 299 heg., ad quem nonnulli de vita Albatenii testes Arabici (ex unico primo fonte haurientes) dicunt al-Battānī stellas fixas in opere suo constituisse, false scriptum esse pro 267 heg. (v. t. I, p. \textsc{viii}, adn. 11). Annus 1191 est epocha fundamentalis ad quam radices etiam mediorum motuum referuntur ab auctore; catalogi reductio ad annum 299 heg. (inc. 28 āb 1222 Dhū ’l-qarnayn, seu 28 Aug. 911 Chr.) non solum nihil utilitatis attulisset, sed incommodam valde discordantiam ab aliis tabulis interdum genuisset.}.

\Name{Ptolemaeus} VII, 5 et VIII, 1 (ed. Halma, t. II, p. 32–83) stellas 1025 recenset\PrNote{2}{269}{Plerumque 1022 dicuntur, quia tres stellas Comae (\Gr{ὁ πλόκαμος}) seorsim numerat. Fiunt 1028 si tres repetitae computentur, iure a Ptolemaeo in summis conficiendis omissae; nam XXIX Herculis = IX Bootis, XXI Tauri = XI Aurigae, I Piscium = XLII Aquarii.}, quarum 360 e constellationibus borealibus, 349 e zodiaco, 316 ex australibus. De eius fontibus \Ln{15}non est hic disserere; monendum tamen puto haud rectam nunc sententiam scriptorum XIX saeculi haberi, catalogum Ptolemaei nonnisi catalogum esse \Name{Hipparchi}, longitudinibus auctis quantitate 2° 40′ ob praecessionem eo temporis intervallo a Ptolemaeo receptam. Nam \Name{Fr. Boll}, \textit{Die Sternkataloge des Hipparch und des Ptolemaios} (Bibliotheca Mathematica hrsg. von G. Eneström, 3. Folge, 2. Band, 1901, p. 185-95) ex novis Graecis fontibus ostendit Hipparchum\Ln{20} 850 stellas tantum descripsisse, iisque Ptolemaeum 175 adiecisse; quibus notitiis motus, rem amplius perpendit \Name{A. A. Björnbo}, \textit{Hat Menelaos aus Alexandria einen Fixsternkatalog} \textit{verfasst?} (Bibl. Mathem., 3. F., 2. Bd., 1901, p. 196–212), p. 206 affirmans Ptolemaeum additiones suas stellarum ad catalogum Hipparchi hausisse e scriptoribus diversarum aetatum absque opportunis reductionibus, ita ut, quadam ex parte, longitudines catalogi Almagesti ad nullam \Ln{25}certam epocham referri possint.

\Name{Björnbo} tamen in gravi errore versatur cum ex Arabum, et potissimum Albatenii\PrNote{3}{269}{De quo p. 203-07 agit; Albatenium e vers. Platonis et editione mea textus Arabici cognovit. — Falsam eius sententiam accepit \Name{Boll}, l. c., p. 195.}, testimonio concludere vult Arabes cognovisse aliquam stellarum descriptionem a Menelao confectam; immo affirmat p. 207: « dass \Name{Al-Battānī} in der That entweder ein astronomisches Werk von \Name{Menelaos}, oder wenigstens Nachrichten, die wir nicht kennen, über ein solches \Ln{30}besass ». Argumenta quibus innititur facile nunc refelluntur ope versionis et mearum adnotationum t. I. Primo \Name{al-Battānī} minime dicit se 11° 50′ longitudinibus Ptolemaei addidisse (Björnbo, p. 205); nam, ut t. III, p. 188, adn. 3 et t. I, p. 124, adn. 9 monui, « undecim gradus et dimidiam ac tertiam » Platonis, seu \AR{والنصف والثلث} codicis Escurialensis, parvus sunt error amanuensium loco \AR{ونصف الثلث} « et dimidium tertiae » i. e. 10′; falsa scriptio eo facilius orta quod \Nal{270}perpaulo antea 11° 50′ memorabantur. Quo modo autem hanc quantitatem 11° 10′ Ptolemaeo addendam al-Battānī delegerit, exposui t. I, p. 293–94. Tertio dicit Björnbo Albatenium observationes Menelaicas Reguli (\Gr{α} Leonis) et Sirii (\Gr{α} Canis maioris) cognovisse, in Almagesto non memoratas; sed in hoc ambigua versione Platonis deceptus est: « In una illarum observationum\Ln{5} per quas Ptolemaeus operatus est, fuit observatio Menelai, qua usus est anno 842 a Nabuchodonosor rege, dixitque stellam septentrionalem, quae inter duos scorpionis oculos ponitur, velut per Lunam cum sphaera circulorum experimentatus est, illo anno in 2 graduum, et 22 minutorum scorpii existere, ac secundum quod \textit{ipse in libro suo scripserat,} cor Leonis illo eodem anno in 2 gradibus, et sexta Leonis scehere, Leumia\PrNote{1}{270}{Legendum: « et sexta Leonis; Scehere Leumia.... » i. e. \textit{ash-shi‘rà al-yamāniyyah} (Sirius).} vero in 17 gradu \Ln{10}Geminorum \textit{esse debuerat} ». Textus Arabicus, t. III, p. 187, l. 15–20, ita ad verbum transtulendus: « Una ex observationibus stellarum qua Ptolemaeus usus est, fuit observatio quam Menelaus narravit, ex anno 845 dicti regis Nabonassaris; et narravit stellam borealem ex iis quae sunt inter duos oculos Scorpii fuisse eo anno, cum eam sphaera armillari metitus esset per Lunam, in 5° 55′ Scorpii. Et \textit{necesse erat, iuxta id quod descripsit}\PrNote{2}{270}{Aut « descriptum est », si, voci \AR{رسم} vocalibus appositis, \textit{rusima} loco \textit{rasama} legatur.} \textit{in libro} \Ln{15}\textit{suo,} ut esset Cor Leonis eo anno memorato in 2° $\qfrac{1}{6}$ Leonis, ac esset Sirius in 17° Geminorum ». Subiectum illius « descripsit in libro suo » \Name{Ptolemaeus} est, ut t. I, p. 124, l. 23 recepi, non Menelaus; collatis igitur longitudinibus catalogi Almagesti cum eo quod de praecessione inter se et Menelaum Ptolemaeus « in libro suo » narrat, al-Battānī \textit{coniecit} eo anno 845 Nabonassaris Regulum 2° 10′ Leonis, Sirium 17° Geminorum occupavisse\PrNote{3}{270}{Monendum ergo t. I, p. 294, l. 1 et 18, erat, nonnisi Albatenii ex Almagesto \textit{coniectura} Menelaicam esse longitudinem \Gr{α} Leonis.}. — Sed his \Ln{20}omnibus considerationibus etiam omissis, quicumque tabulas Albatenii et adnotatiunculas meas inspexerit videbit Arabicum astronomum nullum catalogum stellarum Graecum praeter Ptolemaei adhibuisse; qua re non inutilem fore ad \textit{editionem criticam} huius \textit{Almagesti} partis \textit{tandem constituendam.}

Lacuna codicis Escurialensis ad fidem versionis Hispanicae impleta, catalogus \Name{al-Battānī} \Ln{25}533 stellas complectitur, seu 149 constellationum borealium, 198 zodiacalium, 186 australium; quanam ratione delectae sint haud certe constat, sed cfr. t. I, p. 297–98. — Emendationes numeris Ptolemaicis nonnisi in prima stella Pegasi, sexta Leonis, prima Scorpii et undecima Capricorni illatae videntur; valde incertum an discrepantiae in notis ad nonam, decimam, duodecimam Sagittarii memoratae sint emendationes auctoris censendae. De discrepantiis in prima \Ln{30}Cygni, prima ac tertia Librae, sextadecima Sagittarii, vide quae locis suis monui.

Magnitudines 7\textsuperscript{ae} Herculis, 1\textsuperscript{ae} Cassiopeae, 4\textsuperscript{ae} Persei, consulto mutatae ab auctore videntur; 3\textsuperscript{ae} Cassiopeae, 1\textsuperscript{ae} et 8\textsuperscript{ae} Ophiuchi, 9\textsuperscript{ae} et 12\textsuperscript{ae} Sagittarii optime emendatae; sed possunt hae apparentes emendationes esse errores felices amanuensium. — In stellis describendis versionem Arabicam mediocrem \textit{Almagesti} secutus est, ex qua manant mendae ad secundam \Ln{35}stellam Pegasi, tertiam Andromedae, octavam Tauri, vigesimam quintam Centauri indicatae.

Quo modo crebras codicis Escurialensis mendas in numeris sanare potuerim, satis ostendunt adnotatiunculae singulis catalogi paginis appositae, ac supplementum p. 278 sqq. editum. Aliquot considerationes generales nunc sufficient. Ubicumque codex cum \Name{Ptolemaeo} congruit, lectio pro bona est habenda; primo igitur editionem catalogi Ptolemaici adhibui a \Name{Baily} curatam,\Ln{40} quam criticam fere appellare possumus\PrNote{4}{270}{\textit{The catalogues of Ptolemy, Ulugh Beigh,} \textit{Tycho Brahé, Halley, Hevelius, deduced from the} \textit{best Authorities. With various notes and corrections and a preface to each catalogue. To which} \textit{is added the synonym of each Star, in the Catalogues of Flamsteed or Lacaille, as far as the same} \textit{can be ascertained. By} \Name{Francis Baily}, \textit{Esq.} — Efficit tomum XIII operis: Memoirs of the R Astronomical Society, London 1843, 48 et 248 pp. in-1°; pag. 1-18 praefationis complectuntur « Preface to Ptolemy’s Catalogue », pag. 1-77 autem textus catalogum Ptolemaei Graece, sed numeros characteribus nostris impressos et fractiones in minuta conversas.}; innititur duobus codicibus Graecis iam a \Nal{271}Halma collatis, versione Latina ex Arabico anno 1515 Venetiis edita, versione Latina ex Graeco a Georgio Trapezuntio facta et anno 1528 cura Lucae Gaurici impressa, demum textu Graeco qui anno 1538 Basileae opera Grynaei prodiit\PrNote{1}{271}{\Name{Baily}, p. 6 praef. monet ex 1028 stellis catalogi Ptolemaei, 780 circiter discrepantias longit. aut latit. in fontibus exhibere.}.

Maximi momenti erat quoque catalogus Ptolemaicus admirabili diligentia ad annum 1276 \Ln{5}Seleucidarum (inc. 1 Octobris 964 Chr.) reductus ab \Name{aṣ-Ṣūfī}; cuius collatio quantum profuerit ad veras Albatenii lectiones restituendas, ex adnotatiunculis meis elucet.

In textu Arabico edendo errores codicis servatos volui. In \textit{versione} autem, ad corruptelas numerorum sanandas, hanc rationem secutus sum: Numeros cum Graecis editionum Baily et Halma congruentes servavi; ubi discrepantiae occurrebant,

\Ln{10}1° concordantibus inter se Baily, versione Latina a Liechtenstein edita, et aṣ-Ṣūfī, horum lectiones recepi;

2° concordantibus, quod non raro evenit, Liechtenstein et aṣ-Ṣūfī cum al-Battānī, contra Baily aut Halma, lectiones codicis servavi, utpote Arabicae traditioni Almagesti respondentes ac interdum Graecis meliores;

\Ln{15}3° codicis numeros tunc etiam haud mutandos censui, cum solus Liechtenstein aut solus aṣ-Ṣūfī codici Escurialensi quadraret; quod sane raro evenit;

4° discordantibus fontibus omnibus a codice Escurialensi, sed partim etiam inter se discrepantibus, numeros duorum congruentium (ut Liechtenstein et aṣ-Ṣūfī, multo rarius Graeci et Liechtenstein, rarissime Graeci et aṣ-Ṣūfī) recepi; alioquin numeros codicis, litteris \textit{Italicis} \Ln{20}seu inclinatis impressos, mutare ausus non sum. Quod summopere rarum fuit.

Iam abhinc longo tempore Catalogus impressus erat, cum altera pars \textit{Almagesti} a \Name{Heiberg} editi prodiit\PrNote{2}{271}{\Name{Claudii Ptolemaei} \textit{Opera quae exstant} \textit{omnia.} Volumen I: \textit{Syntaxis mathematica edidit} \textit{J. L. Heiberg;} pars I, libros I–VI continens, pars II, libros VII-XIII continens. Lipsiae 1898–1903.}, qua stellae fixae p. 38–169 recensentur. Catalogus huius editionis nititur quatuor iisque bonae notae codicibus, quorum unus iam a Halma adhibitus est; optimas lectiones plerumque praebet, qua re, nisi Heiberg reliqua omnia auxilia neglexisset, critice editus \Ln{25}appellari posset ac textui Baily substitui. Varias lectiones editionis Heibergianae in supplemento infra posito (p. 278 seqq.) refero.

Item, post tabulas omnes iam typis expressas, accepi plagulas photographicas \textit{versionis} \textit{Hispanicae} catalogi Albatenii. Crebrioribus quam codex Escurialensis mendis scatet, plerumque ob litterarum Arabicarum confusionem. Hispanus enim interpres saepe \AR{ف} 100 et \AR{ڢ} 80, \AR{ن‍} 50 \Ln{30}et \AR{ي‍} 10 inter se commutavit; et, quoniam exemplar litteris maghrebinis seu Arabico-occidentalibus exaratum in promptu habuit, saepe \AR{ز} 7 pro \AR{ن} 50, \AR{د} 4 vel \AR{ه} 5 pro \AR{ط} 9, \AR{ط} 9 pro \AR{ك} 20 legit. Praeterea negationem \AR{لا}, interdum in exemplari suo inventam ad cyphrum (0) designandum, iuxta valorem numeralem litterarum recepit, et 31 loco 0 scripsit. Tribus aut quatuor tantum locis Hispanica translatio meliores lectiones praebet, procul dubio recipiendas; sed felicissime\Ln{35} lacunam implet quam, ob folium in codice Escurialensi deperditum, hoc ipso t. II, p. 172 indicaveram.

\Nal{272}Haud parva difficultas erat in \textit{magnitudinibus} recte statuendis. Facillimae, in libris Arabicis manu exaratis, confusiones inter \AR{ب} 2 et \AR{د} 4, inter \AR{ح‍} (aut \AR{ج‍}) 3 et \AR{د} 4, inter \AR{د} 4 et \AR{ه} 5. Praeterea, in distinguendis stellis magnis et parvis eiusdem magnitudinis maxima est in Graecis exemplaribus incertitudo. In Graeca Grynaei editione verba \Gr{μείζων} « maior », \Gr{ἐλάσσων} « minor », \Ln{5}in margine impressa sunt, sed adeo negligenter collocata ut saepe non possit dignosci ad qualem duarum subsequentium stellarum distinctio illa pertineat. Creberrimae autem discrepantiae inter Latinam editionem a Liechtenstein editam\PrNote{1}{272}{\Name{E. B. Knobel}, \textit{On Al-Sūfi’s Star Magnitudes} (Monthly Notices of the R. Astron. Society, t. XLV, 1885), p. 419 monet has magnitudinum subdivisiones indicari « in the Liechtenstein Latin \textit{Almagest,} translated from the Arabic by Gerard of Cremona, by « em » (presumably for \Gr{μείζων}) and « el » (\Gr{ἐλάσσων}). In the British Museum Arabic \textit{Almagest} of A D. 1218, by the Arabic letters mīm \AR{م} and lām \AR{ل}. (These two last examples suggest that the original Arabian scribe, who translated from the Greek, had no idea of the meaning or the application of the words \Gr{μείζων} and \Gr{ἐλάσσων}, and therefore appended the initials of the Greek words in Arabic letters). In the Bodleian Library Arabic \textit{Almagest} and the several mss. of Al-Sūfi and Ulugh Beigh, these subdivisions are expressed by the letters Kāf and Sād, being the initials of the words \AR{كبير} (large) and \AR{صغير} (small) ».} et Latinam Georgii Trapezuntii. Ob tantam rei incertitudinem \Name{Halma} et \Name{Baily} vocabula illa omiserunt. Auxilium igitur mihi soli \Name{Liechtenstein} et \Name{aṣ-Ṣūfī} praebebant; aṣ-Ṣūfī potissimum, qui, descriptiones stellarum \Ln{10}generales praemittens catalogis singularum constellationum, accuratissime magnitudines in Almagesti exemplaribus indicatas recenset\PrNote{2}{272}{Omnium conspectum praebet \Name{Schjellerup}, p. 5-23 editionis aṣ-Ṣūfī. — Caelum denuo perlustrans statuit aṣ-Ṣūfī interdum magnitudines a Ptolemaeo indicatas emendandas esse; emenda tiones solas in catalogis singularum constellationum notavit. Varias lectiones harum emendatarum magnitudinum collegit e duobus aliis codicibus \Name{Knobel}, dissertatione nuper memorata et p. 417-25 illius tomi complectente; sed eas inutiles esse iure monuit \Name{Schjellerup}, \textit{On Al-Sūfi and Ptolemy’s Catalogues,} ibid. p. 465-66.}. Versio \textit{Hispanica} illa « magna » et « parva » omittit; sed \Name{Heiberg}, sigla \smash{\shortstack{{\fontsize{6.5}{6.5}\selectfont \Gr{ε}}\\\Gr{μ}}} et \Gr{ἐλ}\textsuperscript{\Gr{ς}} suorum codicum recipiens, optimi adiumenti mihi fuit in supplemento adnotatiuncularum infra posito conficiendo.

In stellis definiendis versio Arabica Almagesti qua al-Battānī est usus redderat Graecum \Ln{15}\Gr{ἐν} (\Gr{τῷ}) particula Arabica \AR{في}, \Gr{ἐπὶ} (\Gr{τοῦ}, rarius \Gr{ὑπὲρ τόν}) particula \AR{على}, \Gr{ἐπάνω} (\Gr{τοῦ}) particula \AR{فوق}; duas priores verti \textit{in,} ultimam \textit{supra.}

In margine notas posui quibus, post \Name{Iohannis Bayer} \textit{Uranometriam} (1603), astronomi stellas designant; qua in re facienda \Name{Baily} optimum ducem habui. Iuvat eius verba (p. 16 praefationis) referre: « I have also, in the last column, referred to the corresponding \Ln{20}observations of the same stars, by \Name{Flamsteed} and \Name{Lacaille}, as far as I have been able to identify them. This had been previously done by \Name{Bode}\PrNote{3}{272}{\Name{Claudius Ptolemäus}, \textit{Astronom zu} \textit{Alexandrien im zweyten Jahrhundert, Beobachtung} \textit{und Beschreybung der Gestirne, und der Bewegung} \textit{der himmlischen Sphäre.} Berlin und Stettin, 1795, 1 vol. octavo.} and \Name{Delambre}\PrNote{4}{272}{\Name{Delambre}, \textit{Hist. de l’Astron. Ancienne,} vol. II.}; but, on examining their references, I have had frequent occasion to differ from them in opinion. It may perhaps be sometimes difficult to decide as to the precise star that was intended to have been observated. ..... \Name{Bayer’s} characters are such as I have retained \Ln{25}in \Name{Flamsteed’s} catalogue, published in my « Account » of his Life\PrNote{5}{272}{\textit{An account of the Rev.} \Name{John Flamsteed}, \textit{the first Astronomer Royal; compiled from} \textit{his own manuscripts, and other authentic documents, never before published: to which is added} \textit{his British Catalogue of Stars corrected and enlarged. By} \Name{Francis Baily}, \textit{Esq.} London 1835, 1 vol. quarto. — Supplement, London 1837.}, and which in some \Nal{273}case differ from those adopted by \Name{Flamsteed} himself. On a revision of the stars in the southern hemisphere, since the printing of \textit{this} catalogue, there are a few on which I have seen reason to alter my opinion as to their identity,.....: but wherever this has occurred I have made the requisite correction in the list of Errata ». Cfr. notam meam 1 pag. 175. \Ln{5}— \Name{Schjellerup}, p. 5–23 edit. aṣ-Ṣūfī, stellarum nomina hodierna quoque praebuit, nihil de ratione quam in hoc faciendo secutus est dicens. Discrepant interdum, praesertim in constellationibus australibus, a notis apud Baily occurrentibus; quod duabus fit causis. Primo quia fortasse Schjellerup hic illic Bayeri litteras aliter esse accipiendas quam apud Baily censuit; secundo quod litteras necessario statuit ad mentem \Name{aṣ-Ṣūfī}, qui, in descriptionibus generalibus\Ln{10} ante singulos constellationum catalogos collocatis, Almagestum recte interpretari voluit, eius stellas rursus in caelo quaerendo et accuratissime determinando\PrNote{1}{273}{Cfr. \Name{Schjellerup} p. 4: « Le description des étoiles fixes donnée par Sûfi est fondée, il est vrai, sur celle de \Name{Ptolémée}, mais n’en est point une simple traduction. Toutes les étoiles en ont été cherchées et recherchées au ciel dans leur propre position, comme l’indique le Catalogue de Ptolémée, et chacune a réellement été soumise à un examen attentif ».}.

\textit{Numeros} stellarum pro singulis constellationibus, qui in sinistro margine paginarum leguntur, ipse adieci commoditatis causa, quamquam desunt in codice Escurialensi et in versione Hispanica.

\Ln{15}His compendiis usus sum in adnotatiunculis conscribendis: \textit{Arg.} = Argelander, i. e. magnitudines stellarum nostris temporibus ab \Name{Argelander} in sua
\LDisp{}{\textit{Uranometria nova} definitae; sumptae e conspectu quem \Name{Schjellerup}, p. 5–23}
\LDisp{}{edit. aṣ-Ṣūfī, praebuit.}

\noindent \textit{B.} = Baily, seu numeri ab eo recepti. \Ln{20}\textit{H.} = Halma, seu numeri in \textit{textu Graeco} Almagesti a Halma edito; in \textit{versione Gallica}
\LDisp{}{mendae aliquot occurrunt, praesertim ob confusionem inter \Over{\Gr{ϛ}} $\qfrac{1}{6}$ et \Gr{ϛ} $\qfrac{1}{2}$, inter}
\LDisp{}{\Gr{γ}″ $\qfrac{1}{3}$ et \Gr{γο}″ $\qfrac{2}{3}$. Nonnullas varias lectiones, manifeste mendosas et ad comparationem}
\LDisp{}{cum Albatenio inutiles, neglexi.}

\noindent \textit{L.} = Liechtenstein, seu numeri versionis Almagesti ex Arabico in Latinum factae a Ghe-
\LDisp{}{rardo Cremonensi, et typis expressae a P. Liechtenstein\PrMark{2}.}\PrText{2}{273}{\textit{Almagestum} Cl. \Name{Ptolemei} \textit{Pheludiensis} \textit{Alexandrini Astronomorum principis: Opus ingens ac nobile omnes Celorum motus continens.} \textit{Felicibus Astris eat in lucem: Ductu Petri Liechtenstein Coloniensis Germani.} Anno Virginei Partus .1515. Die .10. Ja. Venetiis.}

\noindent \Ln{25}\textit{Pt.} = Lectiones in Almagestis Baily, Halma et Liechtenstein congruentes. \textit{Pts.} = Magnitudines stellarum iuxta Almagesti exemplaria ab aṣ-Ṣūfī adhibita; cfr. p. 272. \textit{S.} = aṣ-Ṣūfī.
\LDisp{}{Duo alia scribendi compendia addantur, quibus in sequentibus utar:}

\noindent \Ln{30}\textit{Hg.} = Heiberg, seu numeri Almagesti ab eo editi. \textit{Vh.} = Versio Hispanica.

Ut comparatio commodius fieret, in adnotatiunculis \textit{longitudines ex Almagesto et aṣ-Ṣūfī} sumptas semper \textit{ad Albatenii aetatem reductas} exhibui, scilicet 11° 10′ additis Ptolemaeo, 1° 32′ demptis aṣ-Ṣūfī\PrNote{3}{273}{Ptolemaeus et aṣ-Ṣūfī in Catalogo longitudines non ab Arietis initio, ut al-Battānī, sed a singulorum signorum initiis numerant; i. e. signum, gradus signi, minuta indicant.}.

\Ln{35}Codicis Escurialensis \textit{lacuna} ita nunc explenda ad fidem versionis Hispanicae f. 90,v.–91,r.
\LMark{\Nal{274}}
\begin{LBlock}{0.0mm}{24.8mm}
\par\noindent\hspace*{4.97mm}\rule{121.81mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{3.50mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{1.47mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{56.88mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Stellarum descriptio.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{14.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Longitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{12.77mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Latitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{6.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode Plaga\\Caeli.}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{13.83mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Magnitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{2.40mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{32.00mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}}
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{1.3pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{4.40mm}\hspace{1.2pt}\rule{.4pt}{4.40mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{4.40mm}\hspace{1.2pt}\rule{.4pt}{4.40mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[3.50mm][c]{\smash{}}\makebox[1.47mm][c]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[117.40mm][c]{\smash{\textbf{Navis.}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][c]{\smash{}}\makebox[32.00mm][c]{\smash{}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{4.00mm}\hspace{1.2pt}\rule{.4pt}{4.00mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{4.00mm}\hspace{1.2pt}\rule{.4pt}{4.00mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.6mm}\hspace{1.2pt}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.2pt}\rule{.4pt}{2.6mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\par\fontsize{9.568}{13.8}\selectfont
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{1}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Anterior duarum stellarum quae}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}sunt in extremitate (« cabo ») navis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{111\rlap{°}}\makebox[5.64mm][r]{30\rlap{′}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{42\rlap{°}}\makebox[5.72mm][r]{30\rlap{′}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{5}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{e} Navis.}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{2}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella posterior earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{115}}\makebox[5.64mm][r]{\smash{30}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{43}}\makebox[5.72mm][r]{\smash{20}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ι}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{3}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella borealis duarum [contigua-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}rum] in puppi navis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{110}}\makebox[5.64mm][r]{\smash{0}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{45}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ξ}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{4}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella lucida in medio puppis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{107}}\makebox[5.64mm][r]{\smash{30}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{47}}\makebox[5.72mm][r]{\smash{15}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{κ}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{5}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella quae est in extremitate (« ca-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}bo ») puppis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{115}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{49}}\makebox[5.72mm][r]{\smash{50}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{χ}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{6}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Borealis earum quae sunt in tabu-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}latu (« lecho ») puppis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{\textit{117}}}\makebox[5.64mm][r]{\smash{\textit{10}}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{55}}\makebox[5.72mm][r]{\smash{30}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{5}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{f} (Lac. 664)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{7}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Lucida stellarum quae sunt in tabu-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}latu puppis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{122}}\makebox[5.64mm][r]{\smash{20}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{58}}\makebox[5.72mm][r]{\smash{20}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{2}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{δ} (Lac. 729)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{8}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Australis duarum stellarum quae}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}sunt in parte anteriore (« en la}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}delantrera ») puppis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{105}}\makebox[5.64mm][r]{\smash{\textit{30}}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{58}}\makebox[5.72mm][r]{\smash{40}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{λ} (Lac. 627)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{9}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella anterior duarum obscurarum}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}quae sunt sub lucida.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{119}}\makebox[5.64mm][r]{\smash{20}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{60}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{5}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ω}\textsuperscript{1} (Lac. 704)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{10}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella posterior earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{122}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{59}}\makebox[5.72mm][r]{\smash{20}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{5}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ω}\textsuperscript{2} (Lac. 746)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{11}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Borealis trium stellarum [quae sunt}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}in scutulis, in eo fere in quod}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}reclinatur malus navis].}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{136}}\makebox[5.64mm][r]{\smash{50}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{51}}\makebox[5.72mm][r]{\smash{30}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{p}\textsuperscript{1} (Lac. 781)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{12}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella media earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{137}}\makebox[5.64mm][r]{\smash{20}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{55}}\makebox[5.72mm][r]{\smash{40}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{p}\textsuperscript{2} (Lac. 792)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{13}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella australis earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{135}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{57}}\makebox[5.72mm][r]{\smash{10}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{p}\textsuperscript{2} (Lac. 776)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{14}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Borealis duarum quae sunt in me-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}dio [mali].}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{130}}\makebox[5.64mm][r]{\smash{30}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{49}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{o}\textsuperscript{2}}}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\end{LBlock}

\textbf{Navis seu Argus:}

\LHang 1. Long. H. 114° 10′ (false legit \Gr{ιγ} pro \Gr{ι γ}′). — Lat. L. 42° 40′. — Magnitudo Vh. 4 \AR{د} pro 5 \AR{ه} quod reliqui \Ln{30}omnes habent (Arg. 5 magna).

4. Magnitudo Pts., Hg., H., B. 3; L. 4; S. 4 magna; Arg. 4 parva.

5. Long. Vh. 114° 50′ \AR{قيد ن} pro 115° 10′ \AR{قيه ى}; correxi ut reliqui omnes habent.

\LHang 6. Long. falsa; S. 110° 40′; L., B., H., Hg. 111° 20′. — Lat. ut omnes, praeter B. qui, ut videtur ex mera coniectura, 56° 30′ habet.

\Ln{35}7. Magnitudo Vh. 3 \AR{ج‍} pro 2 \AR{ب} quod est apud reliquos omnes.

\LHang 8. Long. ut S.; sed reliqui 105° 10′. — Nomen Graece \Gr{ὁ νοτιώτερος αὐτῶν} [id est \Gr{τῶν ἐν τῇ τρόπει τῆς πρύμνης}] « australior earum quae sunt in carina puppis », sicut etiam L. et S; sed Arabicus interpres, quem \Name{al-Battānī} secutus est, voci \Gr{τρόπις} sensum « principii », quem metaphorice tantum habet, tribuit.

11. Magnitudo Hg. 4 magna; reliqui 4.

\Ln{40}12. Lat. Vh. 20′ pro 40′, quod reliqui omnes habent. — Magnitudo ad fidem Hg. et L.; Pts. et S. 4.

13. Magnitudo ad fidem Hg. et L.; Pts. et S. 4.

14. Magnitudo ut Pts., B., H., Hg.; sed L. et S. 4.
\LMark{\Nal{275}}
\begin{LBlock}{0.0mm}{24.8mm}
\par\noindent\hspace*{4.97mm}\rule{121.81mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{3.50mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{1.47mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{56.88mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Stellarum descriptio.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{14.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Longitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{12.77mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Latitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{6.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode Plaga\\Caeli.}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{13.83mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Magnitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{2.40mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{32.00mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}}
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{1.3pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.4mm}\hspace{1.2pt}\rule{.4pt}{2.4mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\par\fontsize{9.568}{13.9}\selectfont
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{15}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Quae est sub tertia stella circuli se-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}quentis.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\textit{115}\rlap{°}}\makebox[5.64mm][r]{20\rlap{′}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{54\rlap{°}}\makebox[5.72mm][r]{30\rlap{′}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{2}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ε} (Lac. 830)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{16}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella quae est in\PrMark{1} tabulatu (« so-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}brel lecho »).}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{148}}\makebox[5.64mm][r]{\smash{40}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{51}}\makebox[5.72mm][r]{\smash{15}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{2 [parva]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{Lac. 864}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{17}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella quae est in pectore guber-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}naculi.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{112}}\makebox[5.64mm][r]{\smash{20}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{63}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{i} (Lac. 655)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{18}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella lucida quae est sub tabulatu,}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}sequens antea memoratam.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{131}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{63}}\makebox[5.72mm][r]{\smash{50}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{2}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ζ} (Lac. 737)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{19}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Lucida quae est in pectore navis}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}ab austro [stellae] antea memo-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}ratae.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{139}}\makebox[5.64mm][r]{\smash{40}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{69}}\makebox[5.72mm][r]{\smash{40}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{\textit{3}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{η} (Lac. 721)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{20}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella \textit{posterior} trium \textit{anteriorum}.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{146}}\makebox[5.64mm][r]{\smash{40}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{65}}\makebox[5.72mm][r]{\smash{40}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{q} (Lac. 786)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{21}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella media earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{152}}\makebox[5.64mm][r]{\smash{30}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{65}}\makebox[5.72mm][r]{\smash{50}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ϑ} (Lac. 796)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{22}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella \textit{anterior} harum trium memo-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}ratarum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{157}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{67}}\makebox[5.72mm][r]{\smash{20}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{\textit{3}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ν} (Lac. 849)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{23}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Anterior duarum stellarum eam se-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}quentium.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{162}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{62}}\makebox[5.72mm][r]{\smash{50}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{b} (Lac. 851)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{24}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Posterior earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{169}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{62}}\makebox[5.72mm][r]{\smash{15}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{c} (Lac. 868)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{25}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Anterior duarum quae sunt in gu-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}bernaculo anteriore.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{75}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{65}}\makebox[5.72mm][r]{\smash{50}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{Lac. 471}}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\end{LBlock}\PrText{1}{275}{Pro meo « in », hic, ut nr. 19 Navis et 11 Hydrae, Vh. \textit{sobre} « supra »; ita enim solet Arabicum \AR{على} reddere (cfr. p. 272, l. 14-16). Particulam \AR{فوق} « supra » vertit \textit{dessuso}.}

\LHang 15. Long. falsa; L. 116° 20′ (ex errore unius signi); S. et B. 146° 20′; H. et Hg. 145° 20′. — Gradus lat. Vh. 44° \AR{مد} pro 54° \AR{ند} reliquorum omnium.

\LHang 16. Long. Vh. 178° 10′ \AR{قعح ى} pro 148° 40′ \AR{قمح م} B., H., Hg., S.; ex errore signi zodiaci L. 118° 40′. — Minuta \Ln{25}lat. Vh. 55′ \AR{نه} pro 15′ \AR{يه} reliquorum. — Magnitudinem restitui ad fidem Pts., Hg., L.; S. 3; Vh. 4 \AR{د} pro 2 \AR{ب}. — Nomen Graece \Gr{ὁ ἐπὶ τῆς ἀποτομῆς τοῦ καταστρώματος} « quae est in sectione tabulatus » = L. et S.

\LHang 17. Long. L. false 122° 50′; Vh. gradus 152° \AR{قنب} pro 112° \AR{قيب}. — Magnitudo Vh. 3 \AR{ج‍} pro 4 \AR{د} reliquorum (S. 4 magna). — Nomen Graece \Gr{ὁ μεταξὺ τῶν πηδαλίων ἐν τῇ τρόπει} « quae est inter gubernacula in carina » = L. et S.

\Ln{30}18. Gradus lat: Vh. 43° \AR{مج} pro 63° \AR{صج} (iuxta scripturam maghrebinam).

\LHang 19. Magnitudo Pts., L., B., Hg. 2; S. 4. — Nomen Graece \Gr{ὁ τούτου πρὸς νότον ἐπὶ τῆς κάτω τρόπεως λαμπρός} « lucida ad austrum huius, in carina inferiore » = L. et S.

\LHang 20. Long. B., H., Hg., L. 146° 20′; S. 145° 40′. — Lat. minuta Vh. 20′ pro 40′ reliquorum. — Nomen Vh. « la estrella çaguera de las tres delantreras », sed falsum; Graece \Gr{τῶν ἑπομένων τούτῳ τριῶν ὁ προηγούμενος} \Ln{35}« trium hanc sequentium antecedens » = L. et S.

21. Long. minuta Vh. 20′ pro 30′ B., H., Hg., S.; perperam L. 35′. — Lat. ut B., H., Hg. et L.; S. 30′.

\LHang 22. Lat. L. 65° 50′ false. — Magnitudo ut S.; sed B., H., Hg., L., Pts. 2. — Nomen Vh. falsum: « la estrella delantrera destas tres sobredichas »; Graece \Gr{ὁ ἑπόμενος τῶν τριῶν} « sequens trium earum » = L. et S.

\LHang 23. Long. gradus Vh. 166° \AR{قصو} pro 162° \AR{قصٮ} reliquorum omnium. — Lat. minuta Vh. 7′ \AR{ز} pro 50′ \AR{ن} reliquorum.\Ln{40}

24. Lat. ut H., Hg. et S.; B. et L. 65° 15′. — Magnitudo ut B., H., Hg. et L.; Pts. 2; S. 4 magna.

25. Long. L. 73° 10′. — Magnitudo restituta ut Hg., L., Pts.
\LMark{\Nal{276}}
\begin{LBlock}{0.0mm}{24.8mm}
\par\noindent\hspace*{4.97mm}\rule{121.81mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{3.50mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{1.47mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{56.88mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Stellarum descriptio.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{14.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Longitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{12.77mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Latitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{6.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode Plaga\\Caeli.}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{13.83mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Magnitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{2.40mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{32.00mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}}
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{1.1pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.6mm}\hspace{1.2pt}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.2pt}\rule{.4pt}{2.6mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\par\fontsize{9.568}{13.9}\selectfont
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{26}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella posterior earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{91\rlap{°}}\makebox[5.64mm][r]{20\rlap{′}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{65\rlap{°}}\makebox[5.72mm][r]{40\rlap{′}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{g} (Lac. 557)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{27}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella anterior duarum quae sunt in}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}extremitate (« cabo ») guberna-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}culi, et vocatur \textit{Suhayl} (« çuhen »).}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{88}}\makebox[5.64mm][r]{\smash{20}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{75}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{1}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{α} (Lac. 519)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{28}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella posterior earum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{100}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{71}}\makebox[5.72mm][r]{\smash{45}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\textit{h} (Lac. 579)}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{3.0mm}\hspace{1.2pt}\rule{.4pt}{3.0mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{3.0mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{3.0mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{3.0mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{3.0mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{3.0mm}\hspace{1.2pt}\rule{.4pt}{3.0mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{4.00mm}\hspace{1.2pt}\rule{.4pt}{4.00mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{4.00mm}\hspace{1.2pt}\rule{.4pt}{4.00mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[3.50mm][c]{\smash{}}\makebox[1.47mm][c]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[117.40mm][c]{\smash{\textbf{Hydra} (« la culuebra »).}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][c]{\smash{}}\makebox[32.00mm][c]{\smash{}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{4.00mm}\hspace{1.2pt}\rule{.4pt}{4.00mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{4.00mm}\hspace{1.2pt}\rule{.4pt}{4.00mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.8mm}\hspace{1.2pt}\rule{.4pt}{2.8mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.8mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.8mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.8mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.8mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.8mm}\hspace{1.2pt}\rule{.4pt}{2.8mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{1}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Australis ex quinque quae sunt in}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}eius capite.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{115}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{15}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{σ}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{2}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Postrema ex quinque quae sunt in}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}eius capite.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{119}}\makebox[5.64mm][r]{\smash{0}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{12}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ζ}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{3}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Media trium quae sunt in plicatura}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}colli eius.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{130}}\makebox[5.64mm][r]{\smash{0}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{15}}\makebox[5.72mm][r]{\smash{20}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{τ}\textsuperscript{2}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{4}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella obscura quae est ab austro}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}duarum contiguarum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{130}}\makebox[5.64mm][r]{\smash{20}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{19}}\makebox[5.72mm][r]{\smash{45}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{6}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{A (Fl. 28)}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{5}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella lucida duarum contiguarum.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{131}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{20}}\makebox[5.72mm][r]{\smash{30}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{2}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{α}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{6}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella anterior quae est post eam in}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}linea in qua sunt tres.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{149}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{24}}\makebox[5.72mm][r]{\smash{40}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{μ}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{7}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella borealis duarum quae sunt}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}contiguae.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{\textit{140}}}\makebox[5.64mm][r]{\smash{\textit{2}}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{\textit{60}}}\makebox[5.72mm][r]{\smash{\textit{0}}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{\textit{4}}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{8}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Borealis duarum quae sunt in basi}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}\textit{sellae}.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{162}}\makebox[5.64mm][r]{\smash{40}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{25}}\makebox[5.72mm][r]{\smash{45}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{β} Crateris}}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.5mm}\hspace{1.2pt}\rule{.4pt}{2.5mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\end{LBlock}

\LHang 26. Long. gradus Vh. 41° \AR{ما} pro 91° \AR{ضا} reliquorum. — Lat. minuta 5′ \AR{ه} pro 40′ \AR{م} reliquorum. — Magnitudo Vh. 4 \AR{د} pro 3 \AR{ج‍}; Hg. et L. 3 magna; Pts. 3; S. 3 parva.

\LHang \Ln{25}27. Long. gradus Vh. 18° \AR{يح} pro 88° \AR{فح} reliquorum (S. minuta 10′). — Lat. L. 69° 0′. — Nomen Graecum \Gr{κάνωβος} (Canopus).

\LHang 28. Long. Vh. 105° \AR{قه} pro 100° \AR{ق} reliquorum. — Lat. L. 61° 50′. — Magnitudo Vh. 4 false; Pts. et L. 3; Hg. 3 magna; S. 3 parva.
\LStarHead{\textbf{Hydra:}}

\noindent \Ln{30}1. Lat. gradus Vh. 45° \AR{مه} pro 15° \AR{ٮه} (\AR{يه}) reliquorum. 2. Long. gradus Vh. 115°\AR{قيه} pro 119° \AR{قيط} B., H. et S.; L. et Hg. 118° 40′. — Lat. ut L. et S.; B., H. et Hg. 12° 15′. 3. Long. L. 129° 30′.

\LHang 5. \Name{Baily} p. 69: « The actual position of this star would indicate that the longitude ought to be 23° 0, (\Gr{κγ} instead of \Gr{κγ}′) [ergo 133° 50′ Albatenio], but none of the copies have this reading ».

\LHang \Ln{35}6. Long. Vh. 140° 9′ false. — Lat. minuta Vh. 20′ pro 40′ reliquorum. — Magnitudo Vh. 4 pro 3 reliquorum (Pts. et S. 3 parva).

7. Nomen et numeri mendis scatent; quid sit nescio.

\LHang 8. Lat. minuta Vh. 15′ \AR{يه} (\AR{ٮه}) pro 45′ \AR{مه} reliquorum. — Magnitudo ut Hg., L., Pts. — In stella definienda textus Arabicus, quem ante oculos interpres Hispanus habuit, pro \AR{الكاس} « crateris » videtur \AR{الكرسي} \Ln{40}« sellae » praebuisse. Graece \Gr{τῶν μετὰ τὴν βάσιν τοῦ κρατῆρος δύο ὁ βόρειος} « duarum, post basim Crateris, borealis » = L. et S.
\LMark{\Nal{277}}
\begin{LBlock}{0.0mm}{24.8mm}
\par\noindent\hspace*{4.97mm}\rule{121.81mm}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\DL{\hspace*{0.0mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{3.50mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{1.47mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{56.88mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Stellarum descriptio.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{14.73mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Longitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{12.77mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Latitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{6.63mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode Plaga\\Caeli.}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.5mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{13.83mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode {\fontsize{8.096}{10}\selectfont Magnitudo.}}}\hspace{1.5mm}\rule[-1mm]{.4pt}{13.90mm}\hspace{1.2pt}\rule[-1mm]{.4pt}{13.90mm}\raisebox{-1mm}{\parbox[b][13.90mm][c]{2.40mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}\raisebox{-1mm}{\parbox[b][13.90mm][c]{32.00mm}{\centering\fontsize{6.9}{9}\selectfont\leavevmode }}}
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{1.2pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.6mm}\hspace{1.2pt}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.6mm}\hspace{1.2pt}\rule{.4pt}{2.6mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\par\fontsize{9.568}{13.9}\selectfont
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{9}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Posterior trium stellarum quae sunt}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}in triangulo.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{177\rlap{°}}\makebox[5.64mm][r]{20\rlap{′}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{31\rlap{°}}\makebox[5.72mm][r]{20\rlap{′}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{β} Hydrae}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{10}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella quae est post Corvum prope}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}caudam Hydrae.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{191}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{13}}\makebox[5.72mm][r]{\smash{40}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{γ}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{11}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella quae est in\PrMark{1} extremitate}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}caudae Hydrae.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{204}}\makebox[5.64mm][r]{\smash{40}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{17}}\makebox[5.72mm][r]{\smash{40}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{π}}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{1.70mm}\hspace{1.2pt}\rule{.4pt}{1.70mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{1.70mm}\hspace{1.2pt}\rule{.4pt}{1.70mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[3.50mm][c]{\smash{}}\makebox[1.47mm][c]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[117.40mm][l]{\hspace*{5.6mm}\smash{Ex stellis quae sunt extra figuram:}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][c]{\smash{}}\makebox[32.00mm][c]{\smash{}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{1.50mm}\hspace{1.2pt}\rule{.4pt}{1.50mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{1.50mm}\hspace{1.2pt}\rule{.4pt}{1.50mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{12}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella quae est ab austro capitis Hy-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}drae.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{113}}\makebox[5.64mm][r]{\smash{40}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{23}}\makebox[5.72mm][r]{\smash{15}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{Fl. 1 Crateris}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{13}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Quae sequitur stellam in eius collo}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}positam, ab ea dissita.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{142}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{16}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{3}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{1.8mm}\hspace{1.2pt}\rule{.4pt}{1.8mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{1.8mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{1.8mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{1.8mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{1.8mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{1.8mm}\hspace{1.2pt}\rule{.4pt}{1.8mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{3.90mm}\hspace{1.2pt}\rule{.4pt}{3.90mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{3.90mm}\hspace{1.2pt}\rule{.4pt}{3.90mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[3.50mm][c]{\smash{}}\makebox[1.47mm][c]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[117.40mm][c]{\smash{\textbf{Crater} (« el uaso »).}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][c]{\smash{}}\makebox[32.00mm][c]{\smash{}}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.50mm}\hspace{1.47mm}\rule{.4pt}{3.90mm}\hspace{1.2pt}\rule{.4pt}{3.90mm}\hspace{1.5mm}\hspace{117.40mm}\hspace{1.5mm}\rule{.4pt}{3.90mm}\hspace{1.2pt}\rule{.4pt}{3.90mm}\hspace{2.40mm}\hspace{32.00mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{3.2mm}\hspace{1.2pt}\rule{.4pt}{3.2mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{3.2mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{3.2mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{3.2mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{3.2mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{3.2mm}\hspace{1.2pt}\rule{.4pt}{3.2mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{1}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Stella quae est in basi Crateris, con-}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}iuncta Hydrae.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{157}}\makebox[5.64mm][r]{\smash{30}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{23}}\makebox[5.72mm][r]{\smash{0}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{α}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{2}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Australis duarum quae sunt in medio}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}Crateris.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{163}}\makebox[5.64mm][r]{\smash{40}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{19}}\makebox[5.72mm][r]{\smash{30}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{β}}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{3}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{Australis quae est in circulo oris}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{}}\makebox[5.64mm][r]{\smash{}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{}}\makebox[5.72mm][r]{\smash{}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{}}}
\DL{\hspace*{0.0mm}\makebox[3.50mm][r]{\smash{}}\makebox[1.47mm][l]{\smash{}}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[56.88mm][l]{\smash{\hspace*{3.8mm}Crateris.}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[7.20mm][r]{\smash{168}}\makebox[5.64mm][r]{\smash{10}}\makebox[1.89mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[5.20mm][r]{\smash{18}}\makebox[5.72mm][r]{\smash{30}}\makebox[1.85mm][l]{\smash{}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[6.63mm][c]{\smash{a}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.5mm}\makebox[13.83mm][c]{\smash{4 [magna]}}\hspace{1.5mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\makebox[2.40mm][l]{\smash{}}\makebox[32.00mm][l]{\smash{\Gr{ζ} (Fl. 27)}}}
\par\fontsize{10.21}{13.8}\selectfont
\par\nointerlineskip\noindent\hspace*{0.0mm}\hspace{3.5mm}\hspace{1.47mm}\rule{.4pt}{2.0mm}\hspace{1.2pt}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{56.88mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{7.2mm}\hspace{5.64mm}\hspace{1.89mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{5.2mm}\hspace{5.72mm}\hspace{1.85mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{6.63mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.5mm}\hspace{13.83mm}\hspace{1.5mm}\rule{.4pt}{2.0mm}\hspace{1.2pt}\rule{.4pt}{2.0mm}\hspace{2.4mm}\hspace{32.0mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{4.97mm}\rule{121.81mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{4.97mm}\rule{121.81mm}{1.2pt}\par
\end{LBlock}\PrText{1}{277}{V. pag. 275, adn. 1.}

\noindent \Ln{20}9. Long. gradus Vh. 174° \AR{قعد} pro 177° \AR{قعر}. — Lat. L. 31° 40′. — Magnitudo Vh. 4. 10. Magnitudo ad fidem Hg. et Pts.; L. 4.

\LHang 11. Long. gradus Vh. 244° pro 204° reliquorum. — Magnitudo ad fidem Hg. et Pts.; L. 4. — \Name{Baily} p. 69: « The description of this star would indicate it to be 49 \textit{Hydrae} \Gr{π}, but the position dóes not accord either in longitude or latitude ».

\Ln{25}12. Long. gradus Vh. 153° \AR{قنج} pro 113° \AR{قيج}.

\LHang 13. Long. gradus Vh. 1052°! — Lat. gradus Vh. 56° \AR{نو} pro 16° \AR{يو} (B., H., S. 16° 0′; L. 26° 0′; Hg, ex unius codicis auctoritate, 16° 20′). — \Name{Baily} p. 69: « This star cannot now be identified, as there is no star of any considerable magnitude that will accord with the description. The only one that approaches there to is 2 \textit{Sextantis}, and if we supposed the latitude to be 10° 10′ instead of 16° 0′ (\Gr{ι}\Over{\Gr{ϛ}} mistaken\Ln{30} for \Gr{ι}\Over{\Gr{ϛ}}′) this ordinate would nearly correspond: but the longitude would still be discordant nearly 13° ». \Name{Schjellerup}: Fl. 15 Sextantis.
\LStarHead{\textbf{Crater:}}

\LHang 3. Long. L. 191° 10′. Magnitudo ut Hg. et Pts.; L. 4. — Sequuntur stellae Crateris quae etiam in codice Escu rialensi supersunt.

\Nal{278}Restat ut \textit{supplementum adnotatiuncularum} ad pag. 144-77 edam, quo illas variarum lectionum \textit{versionis Hispanicae} et \textit{Almagesti Heibergiani} praebeam e quibus aliquid utilitatis capi possit.
\LStarHead{\textbf{Ursa minor:}}

\noindent \Ln{5}1. Nomen Vh. recte: « La estrella que es sobrel cabo de la cola de la ossa menor ». 2. Long. Vh. ut cod.

\LHang 3. Nomen Vh. ut cod. (« enel lado segundo »). — Pag. 144, adn., minuta long. apud B., H., Hg. 40′, non 30, (ut impressum) sunt.

4. Nomen Vh. ut cod.; gradus long. recte 127°.
\LStarHead{\textbf{Ursa maior:}}

\noindent \Ln{10}1. Numeri Vh. sicut recepi. 7. Minuta long. Vh. ut cod.; Hg. 20′. 9. Lat. Vh. ut recepi. 11. Vh. « la estrella meridional.... » ut cod. \Ln{15}12 et 13. Numeri Vh. ut recepi. 19. Lat. Vh. ut recepi; minuta etiam Hg. 50′. 20. Lat. Vh. ut cod.; Hg. 23° 0′. Error Albatenii etiam in cod. Graeco quem Hg. vocat B.
\LStarHead{\textbf{Draco:}}

\noindent 1. Minuta long. Vh. ut recepi. \Ln{20}4. Lat. Vh. ut recepi. 8. Long. Vh. ut recepi.
\LStarHead{\textbf{Cephaeus:}}

\noindent 4. Vh. ut cod.: « La mediana de las tres estrellas que son sobrel so coron ».
\LStarHead{\textbf{Bootes:}}

\noindent \Ln{25}4. Nomen Vh. ut cod.: « La estrella que es deyus [sic] so siniestro ombro ». — Minuta lat. 30′, ut cod., H., Hg. 5. Nomen Vh. ut cod.: « La estrella que es en so diestro muslo. et en la cinta ». 8. Long. Vh. ut recepi. 10. Nomen Vh. recte: « La meridional destas tres estrellas sobredichas ».
\LStarHead{\textbf{Corona borealis:}}

\noindent \Ln{30}1 et 2. Magnitudines ut etiam Hg.
\LStarHead{\textbf{Hercules:}}

\noindent 5, 6 et 7. Magnitudines ut Hg. 8. Long. Hg. \textit{false} 225° 50′. — Lat. Hg. ut recepi. — Magnitudo Hg. 3. 9. Gradus long. Vh. ut recepi. \Ln{35}10. Magnitudo Hg. ut recepi. 11. Lat. Hg. 60° 15′, sed quatuor codd. apud eum 64° 0′. — Magnitudo ut Hg.
\LStarHead{\textbf{Lyra:}}

\noindent 1. Nomen Vh.: « La estrella luziente a quien dizen el buytre cayente ». 2 et 3. Magnitudines ut Hg. \Ln{40}4. Nomen Vh. recte: « La meridional de las dos estrellas las delantreras que son enesta figura ». 5. Nomen Vh. recte: « La meridional de las dos estrellas çagueras que son enesta figura ». Magnitudo ut Hg. 6. Nomen Vh. recte: « La primera estrella septentrional de las dos estrellas delantreras las sobredichas ». 7. Nomen Vh. recte: « La estrella septentrional de las dos estrellas çagueras las sobredichas ».
\LStarHead{\textbf{Cygnus:}}

\noindent \Ln{45}1. Long. Vh. 283° 20′. — Lat. ut etiam duo codd. apud Hg.; Hg. 49° 0′. 2. Magnitudo Vh. 3 ut cod.; Hg. 4 magna. 4. Nomen Vh.: « La estrella luziente que es en la cola de la gallina \textit{a quien dizen arridfi} » i. e. \textit{ar-ridf}. 6. Magnitudo ut Hg. 8. Nomen Vh. ut cod. (« en cabo de la ala »). \Ln{50}9. Magnitudo ut Hg. 10. Long. Vh. 335° 20′. — Magnitudo ut Hg.
\LStarHead{\textbf{Cassiopea:}}

\noindent \Nal{279}1. Magnitudo Hg. 4 magna. 2. Long. Vh. ut recepi. 3. Magnitudo Hg. 4. \Ln{5}6. Magnitudo ut Hg.
\LStarHead{\textbf{Perseus:}}

\noindent 1. Magnitudo Vh. 3. 2 et 3. Magnitudines Vh. ut cod. 5. Magnitudo Hg. 4 magna. \Ln{10}6. Nomen Vh.: « La estrella que es en su cabeça \textit{a quien dizen la cabeça del gol} » i. e. \textit{ra’s al-ghūl}. 8. Long. ut etiam Vh. et Hg. — Magnitudo Hg. 3 magna.
\LStarHead{\textbf{Auriga:}}

\noindent 2. Nomen Vh.: « La estrella que es en so siniestro ombro. a quien dizen \textit{alayoch} » i. e. \textit{al-‘ayyūq}. 5. Magnitudo ut Hg.
\LStarHead{\textbf{Ophiuchus:}}

\noindent \Ln{15}1. Lat. ut etiam Vh. et Hg. — Magnitudo Hg. 3. 2. Magnitudo Hg. 4 magna, Vh. 3. 4. Magnitudo Hg. 3. 6. Long. ut Vh. et Hg. — Magnitudo Hg. 3. \Ln{20}7. Plaga Vh. borealis, Hg. australis 8. Magnitudo Hg. 3.
\LStarHead{\textbf{Serpens:}}

\noindent 1. Long. ut Hg.; Vh. 255° 30′. 4. Lat. Vh. ut recepi. \Ln{25}6. Magnitudo Hg. 3. 7. Magnitudo Hg. 4.
\LStarHead{\textbf{Sagitta:}}

\noindent 2. Lat. ut Vh. et Hg.
\LStarHead{\textbf{Aquila:}}

\noindent \Ln{30}1. Long. Vh. ut recepi.
\LStarHead{\textbf{Delphinus:}}

\noindent 3. Nomen Vh. ut cod.: « La estrella meridional la aunadida que es en la linna del espinazo ». 4. Minuta long. ut Vh.; Hg. 20′. 5. Minuta lat. ut Hg.; Vh. 5′.
\LStarHead{\textbf{Equuleus:}}

\noindent \Ln{35}4. Minuta long. Vh. 30′ \AR{ل}. — Lat. Vh. ut recepi.
\LStarHead{\textbf{Pegasus:}}

\noindent 2. Nomen Vh. ut cod.: « La estrella que es en su costado en somo dell espalda ». 8. Long. gradus Vh. 337° \AR{سلر}. — Magnitudo ut Hg. \Ln{40}9, 10 et 11. Magnitudo ut Hg.
\LStarHead{\textbf{Andromeda:}}

\noindent 3. Nomen Vh. ut cod.: « La estrella delantrera de las tres que son en su cabeça ». — Long. gradus Vh. 354° \AR{سند}.
\LStarHead{\textbf{Triangulum:}}

\noindent 1 et 2. Long. Vh. ut recepi.
\LStarHead{\textbf{Aries:}}

\noindent \Ln{45}6. Minuta long. Vh. ut cod.; Hg. 50′. 7 et 8. Lat. Vh. ut recepi. 11. Minuta lat. ut Vh.; Hg. 30′. 13. Magnitudo ut Hg. \Ln{50}14. Long. ut Vh.; Hg. 50′. — Lat. ut Vh.; Hg. 30′. — Magnitudo Hg. 3 magna.
\LStarHead{\textbf{Taurus:}}

\noindent 4. Long. Vh. ut recepi. 5. Minuta lat. Vh. 7′ \AR{ز}, meam emendationem confirmantia. \Nal{280}8. Nomen Vh. ut cod.: « La que es sobre so oio so’ so cuerno el meridional a quien dizen aldebaran ». 9. Nomen Vh. recte: « La que es entre la estrella sobredicha et entrell oio meridional ». 10. Long. ut Vh. et Hg. — Magnitudo Hg. 3 parva. 13. Lat. ut Vh.; Hg. 0° 15′. \Ln{5}15. Lat. ut Vh. et Hg. — Magnitudo Vh. ut recepi. 16. Lat. Vh. ut recepi. — Magnitudo Vh. 3. — Iuxta \Name{Baily} est 19 Flamsteed.

\LHang 17. Long. Vh. ut recepi; Hg. 43° 40′. — Magnitudo Vh. 3; sed B., H., Hg., S. 5, iuxta quos emendanda. — \Name{Baily}: 23 Fl.

18. Lat. ut Vh. et Hg. — Magnitudo Vh. 3. — \Name{Baily}: 27 Fl. (?).

\Ln{10}19. Magnitudo Vh. 3.
\LStarHead{\textbf{Gemini:}}

\noindent 1. Minuta lat. Hg. 30′. 4. Long. Vh. ut recepi. — Magnitudo ut Hg. 5, 6, 7. Long. Vh. ut recepi; in 7 minuta Hg. 25′. \Ln{15}8. Long. minuta Vh. 7′ \AR{ز} (pro 50′ \AR{ن}); Hg. 50′. — Lat. ut Vh. et Hg. 9. Long. minuta Vh. 7′ \AR{ز} (pro 50′ \AR{ن}); Hg. 50′. Nihil ergo mutandum. 10. Long. Vh. ut recepi. — Magnitudo Hg. 3.
\LStarHead{\textbf{Cancer:}}

\noindent 1. Minuta lat. Vh. ut cod. et L.; Hg. 20′.

\LHang \Ln{20}2. Nomen Vh. ut cod. fere: « La septentrional de las dos que son entre la estrella nublosa. las que son enel quadrante ».

4. Magnitudo Hg. 4.

6. Plaga Vh. ut cod. borealis. — Magnitudo Hg. 4 magna; Vh. 4.

7. Magnitudo Vh. ut recepi.

\Ln{25}8. Idem error Vh., quae postea stellam nr. 7 repetit.
\LStarHead{\textbf{Leo:}}

\noindent 2. Long. minuta Vh. ut recepi. 3. et 4. In Vh. nr. 4 praecedit nr. 3. Magnitudo nr. 4 Vh. ut recepi.

\LHang 6. Nomen Vh.: « Cor de Leo a quien dizen el Real », quod emendationem meam confirmare videtur. Sidus \Ln{30}ab Arabibus \textit{Qalb al-asad} « cor Leonis » vocatur; tamen in stellarum catalogis a Ptolemaico derivatis etiam \textit{al-malakī} « Regia » occurrit ut \Name{aṣ-Ṣūfī} p. 35, 152, 157; \textit{Libro de la ochaua espera et} \textit{de sus XLVIII figuras} (Libros del saber de astronomia del Rey D. \Name{Alfonso} X, t. I) p. 69: « la ochena [estrella] es en el coraçon. et dizenle \textit{el real} », ac p. 134: « et dízenle otrossí \textit{al-meliqui}. que quier dezir \textit{real} »; \Name{Barhebraeus}, \textit{Astron. Syriaca} p. 116 text., 101 vers.: « lucida illa quae \Ln{35}est in eius corde, primae magnitudinis, \textit{regia} (\textit{malkāyā}) vocatur ». \Name{Gherardus Cremonensis}, in Almagesto ex Arabico vertendo, pro \AR{الملكى} videtur \AR{الملك} legisse; nam editio Veneta 1515, f. 83 habet: « Quae est super cor et dicitur \textit{rex} ». — Arabes igitur loco \Gr{βασιλίσκος} « regulus » legerant \Gr{βασιλικός} « regius », ut etiam apparet ex hoc \textit{Tetrabibli} (lib. I, cap. 9) loco in versione \Name{Ḥunayn ibn Isḥāq}, a Thābit emendata, cod. Laurent. f. 202, r.: \AR{فاما الكوكب النيّر الذي في قلب الاسد الذي يسمى باسلقوس وتفسيره الملكي....}\Ln{40} « stella autem lucida quae est in corde Leonis et \textit{bāsiliqūs}, cuius interpretatio est \textit{al-malakī} [= regia], vocatur.... ». \Name{Plato Tiburtinus} vertit: « stella vero lucida in corde leonis posita, quam vocant \textit{regiam}.... »; translatio ex \textit{Hispanico} (Venetiis 1519, f. 12, v.): « et lucens quae est in corde leonis: quae dicta est etiam \textit{regalis}.... », cui commentarius \Name{Haly Heben Rodan} [‘Alī ibn Riḍwān] addit: « Hoc est cor leonis cui sapientes antiqui nomen posuerunt regale: eo quod est \Ln{45}magis circa çodiacum ceteris stellis magnis fixis et eam propter hoc in prima magnitudine ordinaverunt: quamquam in secunda magnitudine sit pro certo »!

7. Magnitudo Hg. 6.

8. Long. et magnitudo Vh. ut recepi.

9. Lat. Vh. ut recepi.

\Ln{50}11. Lat. Hg. 3° 12′.

12. Lat. minuta Vh. 7′ \AR{ز}, quod meam emendationem confirmat.

13. Minuta lat. Vh. ut cod.; Hg. 10′.

16. Magnitudo Vh. 5; Hg. \Gr{ἀμαυρός} « obscura », sed monens tres codices superscribere \Gr{λαμπρ}[\Gr{ός}] « lucida ».

17 et 18. Magnitudo Vh. 5.
\LStarHead{\textbf{Virgo:}}

\noindent \Nal{281}1. Long. ut Vh. et Hg. 2. Minuta lat. Vh. ut recepi. 4. Long. et magnitudo Vh. ut recepi. \Ln{5}9. Nomen Vh. ut cod.: « La septentrional que es son el cabo del diestro pie ». 10. Deest in Vh. — Long. ut Hg. — Lat. Hg. 7° 10′ ex unius codicis auctoritate. 11. Long. Vh. ut recepi. — Minuta lat. Hg. 10′. — Magnitudo Hg. 3 magna. 12. Long. et plaga Vh. ut recepi. 13. Plaga deest Vh. — Long. Vh. 188° 10′.
\LStarHead{\textbf{Libra:}}

\noindent \Ln{10}3. Long. Vh. ut recepi. — Lat. Vh. et Hg. 8° 50′. 5. Nomen Vh. ut cod.: « La que sigue a esta estrella sobredicha ».
\LStarHead{\textbf{Scorpius:}}

\noindent 1. Minuta long. Vh. 30′. \Ln{15}5. Long. Vh. ut recepi. 9. Nomen Vh. ut cod.: « La estrella doblada septentrional. et es en la tercera sortija ».
\LStarHead{\textbf{Sagittarius:}}

\noindent 7. Minuta lat. ut Vh; Hg. 30′. — Plaga Vh. borealis. — Magnitudo Hg. 4. 9. Minuta long. Vh. 30′. — Magnitudo Vh. 2; Hg. 3. \Ln{20}10. Magnitudo Vh. 3; Hg. 4 magna. 12. Magnitudo Vh. 3; Hg. 2 parva. 15. Long. Vh. 247° 30′; Hg. 275° 0′ ut B. et H. (274° in notis meis p. 163 est lapsus typothetae).

\LHang 16. Nomen Vh. ut cod.: « La estrella septentrional de las quatro que son en rayz de su cola a quien dizen rouiello del ballestrero ». — Long. Vh. ut cod. (274° 0′); secunda linea meae notae p. 163 ita \Ln{25}emendanda: « Long. cod. est quae, iuxta B., \textit{Hg}. et H., ad nr. 15 pertineret, \textit{si in long. 275°} \AR{رعه} \textit{pro 274°} \AR{رعد} \textit{restituerentur} ». Ultimae duae lineae eiusdem notae \textit{deleantur}.
\LStarHead{\textbf{Capricornus:}}

\noindent 1. Nomen Vh. (« la delantrera... ») ut cod. 4. Lat. Vh. ut recepi. \Ln{30}11. Long. Vh. ut cod. (309°); Hg. 306°. 12-14. Eadem in Vh. confusio nominum quae in cod. 18. Omnia iu Vh. ut in cod.
\LStarHead{\textbf{Aquarius:}}

\noindent 1. Lat. Vh. ut recepi. \Ln{35}3. Nomen Vh. ut cod.: « La estrella que sigue a las tres . . ». 8. Nomen Vh. ut cod.: « La estrella que es en so diestro muslo ». 9. Nomen Vh. ut cod.: « La estrella septentrional de las tres que son en cabo de su cola ». 12. Plaga Vh. borealis. 15. Lat. ut Vh. et Hg. \Ln{40}16. Error lat. etiam Vh. 18. Lat. ut Vh. et Hg. 21. Omnia quae de cod. dixi etiam in Vh. — Magnitudo Hg., B., H. 4. 22. Minuta long. Hg. 20′. 23. Long. et lat. Vh. et Hg. ut recepi. \Ln{45}24 et 25. Omissae in Vh. 26. Plaga Vh. borealis. 27. Long. et magnitudo Vh. ut recepi. 28 et 29. Magnitudo ut Hg.
\LStarHead{\textbf{Pisces:}}

\noindent \Ln{50}1. Magnitudo Hg. 4. 2. Long. et magn. Vh. ut recepi. 5 Lat. Vh. 7° 32′. 6. Long. Vh. 317° 10′ pro 337° 10′ (\AR{سٮر} = \AR{سيز} pro \AR{سلر}). — Magnitudo Vh. ut recepi. 7. Omissa Vh. \Nal{282}9. Nomen Vh.: « La delantrera de las que son en su cola do es el filo el que es entre ambos los peçes ». 10. Long. Vh. ut recepi. — Magnitudo Vh. 4 \AR{د} (pro 6 \AR{و}). 12. Long. ut Vh. et Hg. 13. Lat. ut Vh; Hg. 0° 10′. \Ln{5}14. Nomen Vh. tantum: « La septentrional de las dos estrellas ». — Plaga Vh. ut recepi. 15 et 16. Plaga Vh. ut recepi. 18. Lat. ut Vh.; Hg. 1° 40′. — Plaga Vh. borealis; Hg. australis. 23. Lat. ut Vh.; Hg. 13° 15′. — Magnitudo Vh. ut recepi. 25. Magnitudo Vh. ut recepi.

\LHang \Ln{10}28. Iure Vh. anteponit huic stellae inscriptionem: « De la estrellas que son fuera de la figura de piscis » (\textit{Almag.} \Gr{οἱ περὶ αὐτοὺς ἀμόρφωτοι}). — Nomen Vh.: « La estrella que es cerca de piscis a quien dizen el quadrado »; \textit{Almag.} \Gr{τοῦ ὑπὸ τὸν ἡγούμενον ἰχϑὺν τετραπλεύρου τῶν βορείων β ὁ ἡγούμενος}.
\LStarHead{\textbf{Cetus:}}

\noindent 1. Magnitudo Vh. ut recepi. \Ln{15}5. Long. ut Vh.; Hg. 22° 20′. 9. Lat. ut Vh.; Hg. 15° 40′. 10. Long. Vh. 357° (\AR{سنر}) 30′ (\AR{ل} pro \AR{ى}). 11 et 12. Magnitudo ut Hg. 13. Magnitudo Hg. 3.
\LStarHead{\textbf{Orion:}}

\noindent \Ln{20}2 Pro « \textit{supra} humerum dexterum » lege « \textit{in} humero dextero ». 4 et 5. Omissae in Vh.

\LHang 10. Nomen Vh. nonnisi: « La estrella nouena la que es a parte de meridie de las que son enel cuerpo ». — Magnitudo ut Vh. et Hg.

\Ln{25}12. Minuta lat. Vh. ut recepi.

13. Magnitudo ut Vh. et Hg.

15. Minuta long. Vh. ut recepi. — Lat. Vh. ut recepi; Hg. minuta 20′.

16. Long. ut Vh. et Hg. — Minuta lat. ut Vh. et Hg.

18. Long. ut Vh. et Hg.

\Ln{30}19. Magnitudo Hg. 4 magna.

21. Magnitudo ut Hg.
\LStarHead{\textbf{Eridanus:}}

\noindent 1. Lat. Vh. ut recepi. — Magnitudo ut Hg. 2. Long. ut Vh. et Hg. \Ln{35}3. Nomen Vh. ut cod.: « La estrella que sigue a las quatro que son en la linna ». — Lat. ut Vh. et Hg. 7. Lat. ut Vh. et Hg.

\LHang 9. Nomen Vh.: « La estrella septentrional la que es en la partida delantrera de las quatro que uienen en par »; pro \AR{في الجوزا} cod., legit interpres \AR{في الجوز}.

\LHang 11. Nomen Vh.: « La çaguera de las dos estrellas que son una cerca de otra »; \textit{Almag.} \Gr{τῶν ἐφεξῆς μετὰ} \Ln{40}\Gr{τὴν καμπὴν δύο ὁ ἑπόμενος}.

12. Minuta lat. ut Vh. et Hg.

13. Gradus lat. Vh. 43° (\AR{مج}); Hg. 50° 20′.
\LStarHead{\textbf{Lepus:}}

\noindent 1. False etiam Vh.: « ... en su costado ». — Minuta long. Vh. 50′, ut Hg., L. et S. \Ln{45}3. Eadem confusio in Vh. 6. Long. Vh ut recepi. 7. Long. Hg. 66° 0′.
\LStarHead{\textbf{Canis maior:}}

\noindent 1. Long. Vh. ut recepi.

\LHang \Ln{50}3. Nomen Vh.: « La estrella que es en su boca a quien dizen alabor » i. e. \textit{ash-shi‘rà al-‘abūr} (aliud Sirii nomen).

5. Magnitudo ut Hg.

7. Gradus long. Vh. ut recepi.

8. Magnitudo Vh. 3; Hg. 3 parva.
\LStarHead{\textbf{Canis minor:}}

\noindent \Nal{283}1. Nomen Vh.: « La estrella que es en so pescueço \textit{a quien dizen almarzan} » i. e. \textit{al-mirzam}.

\LHang 2. Nomen Vh.: La estrella luziente que es en su goliella \textit{a quien dizen algumayza} » i. e. \textit{al-ghumayṣā’} (aliud illius stellae nomen). — Minuta long. ut Vh. et Hg.
\LStarHead{\textbf{Crater:}}

\noindent \Ln{5}2. Long. Vh. ut recepi. — Magnitudo Hg. 4 parva.

\LHang 3. Long. ut Vh. et Hg. — Lat. Vh. 11° 30′ ut cod. et Hg. (ex unius codicis auctoritate). — Magnitudo Vh. ut recepi.
\LStarHead{\textbf{Corvus:}}

\noindent \Ln{10}1. Long. gradus Vh. 174° (\AR{قعد}). 2. Gradus long. Vh. 178°. 4. Minuta long. Vh. 7′ \AR{ز} meam emendationem confirmantia.
\LStarHead{\textbf{Centaurus:}}

\noindent 1-4. Magnitudines ut Hg. \Ln{15}4. Nomen Vh. recte: « ... et es la que finco [\AR{الباقي}] de las quatro sobredichas ». 6. Long. Vh. ut recepi. 10 et 13. Magnitudo ut Hg. 15. Lat. Hg. 33° 0′ false. 17. Long. Vh. ut recepi.

\LHang \Ln{20}22 (perperam 20 in notis p. 174). Etiam Vh.: « ... a quien dizen pie del cauallo ». — Long. Hg. 229° 30′. In nota p. 174 pro 9° 30′ bis 19° 30′ emendetur; item 14° 10′ pro 4° 10′.

25. Etiam Vh.: « la sesena .. »; p. 174 in nota legendum \Gr{ὀπισϑόποδα}. — Magnitudo Hg. 4.

26. Magnitudo Hg. 2.
\LStarHead{\textbf{Lupus:}}

\noindent \Ln{25}1. Nomen ut Vh. et Hg. 4. Latitudo Hg. 11° 50′. — Magnitudo ut Hg. 6. Magnitudo ut Hg.
\LStarHead{\textbf{Ara:}}

\noindent 2. Long. ut Hg. \Ln{30}4 Lat. Hg. 34° 15′.

\LHang 5. Nomen Vh.: « La primera meridional la que es en su fondon ». — Long. ut Hg. — Lat. gradus Vh. 24° \AR{كد} (pro 25° \AR{كه}).
\LStarHead{\textbf{Corona australis:}}

\noindent 1. In nomine Hg. falsam lectionem \Gr{ἐκτός} sequitur. \Ln{35}5. Long. Hg. 268° 0′. 7 et 8. Lat. ut Hg.
\LStarHead{\textbf{Piscis australis:}}

\noindent 1. Idem error in Vh. 3. In notis p. 176 est 3 error pro 4. \Ln{40}5. Magnitudo ut Hg. (4 magna). 8. Magnitudo Vh. ut recepi. 9. Lat. Vh. ut recepi. 14. Long. Vh. ut recepi. 15. Lat. Hg. 21° 10′. — Magnitudo Vh. ut recepi.

\Ln{45}\textbf{\textsf{Excursus de rubro aliquot stellarum colore.}} — In Graecis \textit{Almagesti} exemplaribus sex stellae \Gr{ὑπόκιῤῥος} dicuntur, qua voce, plerumque « subrufa » versa, color inter flavum et rubrum designatur, vel etiam quem Germani \textit{hellgelb} appellant. Hae stellae sunt:
\LTab{@{}l@{\hskip .75em}l@{\hskip .75em}l@{}}{Arcturus (\Gr{α} Bootis) & Pollux (\Gr{β} Geminorum) & Betelgeuze (\Gr{α} Orionis) \\
Aldebaran (\Gr{α} Tauri) & Antares (\Gr{α} Scorpii) & Sirius (\Gr{α} Canis maioris). \\}

\Ln{50}Sed in \textit{traditione Arabica} discrepantiae non desunt; ut e sequenti conspectu patebit, complectente Latinam versionem (ex Arabica al-Ḥaǵǵāǵ ibn Yūsuf ibn Maṭar) \Name{Gherardi Cremonensis} a P. Liechtenstein editam, Almagesti recensionem Arabicam \Name{Naṣīr\Nal{284} ad-dīn} aṭ-Ṭūsī, textum \Name{Albatenii}, catalogum Arabicum \Name{aṣ-Ṣūfī} (qui in stellis definiendis plerumque versionem al-Ḥaǵǵāǵ sequitur), catalogum Persicum \Name{Ulugh Beg}\PrNote{1}{284}{Editum ac Latine versum t. I, p. 1-151 operis \textit{Syntagma dissertationum quas olim auctor} \textit{doctissimus} \Name{Thomas Hyde} \textit{S. T. P. separatim} \textit{edidit. Accesserunt nonnulla ejusdem opuscula hactenus inedita ...... Omnia diligenter recognita a} \textit{Gregorio Sharpe LL. D.} Oxonii 1767 (2 voll. in-4°). Iuxta hanc editionem Catalogum dedit \Name{Baily} paginis 79-125, omisso textu Persico. — Prior editio inscribitur: \textit{Tabulae longitudinis et latitudinis Stellarum fixarum ex observatione} \Name{Ulug Beighi}; \textit{ex tribus invicem collatis Mss. Persicis iamprimum luce ac Latio donavit et commentariis illustravit} \Name{Th. Hyde}. \textit{Accesserunt Mohammedis} \Name{Tizini} \textit{Tabulae declinationum et réctarum ascensionum.} Oxonii 1665. Sed posterior illa editio praeferenda; facta enim est ad exemplar prioris ipsa Hyde manu emendatum.}. Praeterea, ad \Gr{α} Scorpii et \Gr{α} Orionis, addere possum versionem Arabicam a versione al-Ḥaǵǵāǵ \textit{diversam} (in \Ln{5}codice Musaei Britannici nr. 390), ad fidem E. B. \Name{Knobel}\PrNote{2}{284}{\textit{Note on the Descriptions of two Stars in} \textit{Ptolemy’s Catalogue} (Monthly Notices of the R. Astron. Society, vol. XLV, 1885, p. 145-51), p. 147-48. Textus Arabicos denuo retulit ipse \Name{Knobel}, \textit{Note} \textit{on an obscure arabic word in ms. of Ptolemy,} \textit{Al-Sufi and other derivative arabic mss.} (Actes du onzième Congrès international des Orientalistes [Paris 1897]. Troisième section, Paris 1899, p. 35-37).— \textit{Altera} Arabica versio, quam iuxta codicem Bibliothecae Bodleianae \Name{Knobel} adducit, est Almagesti recensio a \Name{Naṣīr ad-dīn} aṭ-Ṭūsī facta.}.
\LDisp{}{\textit{Arcturus}, \Gr{α} Bootis:}

\noindent \Name{Ptolemaeus}: \Gr{ὁ μεταξὺ τῶν μηρῶν ὁ καλούμενος ἀρκτοῦρος ὑπόκιῤῥος}. \Name{Liechtenstein}: « quae est inter duas coxas: et est ea quae dicitur ascimech aremeah:

« et nominatur audiens »\PrNote{3}{284}{« \textit{Et nominatur audiens} », nisi inepta amanuensium glossa est, videtur ex Graeco \Gr{ὑπόκιῤῥος} (per compendium scripto indeque false \Gr{ὑπακουός} vel \Gr{ὑπακούων} lecto) orta.}. \Ln{10}\Name{Naṣīr ad-dīn} f. 79,r.: \AR{الذي بين الفخذين ويسمّى السماك الرامح} « quae est inter duo femora, et vo-

« catur as-simāk ar-rāmiḥ ». \Name{al-Battānī} II, 147: « as-simāk ar-rāmiḥ, quae est inter duo femora daemonis, extra figuram ». \Name{aṣ-Ṣūfī} p. 69: « l’étoile qui se trouve entre les cuisses, nommée al-simâk al-râmih ». \Name{Ulugh Beg} p. 22-23: \AR{آنك در ميان دو فخذ صورت است — سماك الرامح} « quae est inter duo femora

\Ln{15}« figurae. Simāk ar-rāmiḥ [vocata] ».
\LDisp{}{\textit{Aldebaran}, \Gr{α} Tauri:}

\noindent \Name{Ptolemaeus}: \Gr{ὁ λαμπρὸς τῶν ὑάδων ἐπὶ τοῦ νοτίου ὀφϑαλμοῦ ὑπόκιῤῥος}. \Name{Liechtenstein}: « lucida quae trahit ad aerem clara valde et ex forma aldebaran quinta:

« et est ut cerea »\PrNote{4}{284}{Hyades quinque omnes saepe ab Arabibus \textit{ad-dabarān} vocantur. — « \textit{Et est ut cerea} » procul dubio glossa ex alia Almagesti versione Arabica sumpta, et a Gherardo in exemplari suo inventa. Cfr. quae de voce \Gr{ὑπόκιῤῥος} in Almagesto Arabico Musaei Britannici dicam. — Ex quali autem corruptela vocis \AR{الخوصي} orta sit versio « \textit{ad aerem} », in Polluce quoque occurrens, non intelligo.}. \Ln{20}\Name{Naṣīr ad-dīn} f. 83,v.: \AR{النيّر الذي يضرب الى الخوصي وهو العين الجنوبيّة ويسمّى الدبران} « lucida quae ten-

« dit ad \AR{الخوصى}, et est oculus australis, et vocatur \textit{ad-dabarān} ». \Name{al-Battānī} II, 156: « Aldebaran, quae est in oculo et sub cornu australi ». \Name{aṣ-Ṣūfī} p. 138: « la brillante qui tire sur le rouge \AR{يضرب الى الخوصى} (rougeâtre), et qui ap-

« partient à la figure du \textit{dâl}, dans l’oeil méridional, nommée \textit{al-dabarân} ». \Ln{25}\Name{Ulugh Beg} p. 62-63: \AR{آن روشن وبزرك كه بسرخى ميزند از صورت دال كه بر چشم جنوبيست — عين الثور}

« lucida illa ac magna quae tendit ad rubedinem, ex figura [litterae] \textit{dāl}, et est in oculo

« australi. — Oculus Tauri [vocata] ».
\LDisp{}{\textit{Pollux}, \Gr{β} Geminorum:}

\noindent \Nal{285}\Name{Ptolemaeus}: \Gr{ὁ ἐπὶ τῆς κεφαλῆς τοῦ ἑπομένου διδύμου ὑπόκιῤῥος}. \Name{Liechtenstein}: « quae trahit ad aerem: et est ea quae est super caput geminorum: et
\LDisp{}{« est cerea »\PrMark{1}.}\PrText{1}{285}{« \textit{Et est cerea} », glossa ut in Aldebaran.}

\noindent \Ln{5}\Name{Naṣīr ad-dīn} f. 84,r.: \AR{الذي يضرب الى الخوصى وهو على راس التوأم التالي} « quae tendit ad \AR{الخوصى}, et est

« in capite Gemini sequentis ». \Name{al-Battānī} II, 157: « quae est in capite Gemini posterioris ». \Name{aṣ-Ṣūfī} p. 147: « celle qui tire sur le rouge et qui est dans la tête du jumeau postérieur ». \Name{Ulugh Beg} p. 68-69: \AR{آنك بسرخى ميزند وبر سر توءم تالى است — راس التوءم المؤخر} « quae ad rubedi-

\Ln{10}« nem tendit, et est in capite Gemini sequentis. — Caput Gemini posterioris [vocata] ».
\LDisp{}{\textit{Antares}, \Gr{α} Scorpii:}

\noindent \Name{Ptolemaeus}: \Gr{ὁ μέσος αὐτῶν καὶ ὑπόκιῤῥος καλούμενος ἀντάρης}. \Name{Liechtenstein}: « media earum, quae tendit ad rapinam\PrNote{2}{285}{Vix potest « rapinam » ex « rubedinem » corruptum censeri, nam etiam in Betelgeuze occurrit, ubi, \Name{Knobel} teste, lectio editionis confirmatur tribus codicibus. Forte \Name{Gherardus} in exemplari suo Arabico pro \AR{الخوصي} invenerat \AR{الحرص} \textit{al-ḥirṣ} « aviditatem, cupiditatem ». — Parum verisimile duco quod dicit \Name{Knobel} p. 150: « It is not an improbable suggestion that Gerard of Cremona found in his MS. the same untranslatable word which I have found in the MSS. quoted [i. e. \AR{الخوصي} cum varr. lect.]; and one case being the principal star of \textit{Scorpio}, ‘ the accursed constellation and the baleful source of war and discord ’, and the other, the principal star of \textit{Orion} who was held tho ‘ portend tempests and misfortune ’, he translated it by the word ‘ rapine ’, having the \textit{astrological} significance of these constellations and of these particular star ».}: quae dicitur cor scorpionis ». Versio \Name{Musaei Britannici}: \AR{الكوكب الاوسط منها وهو قاب العقرب وهو شمعي ويسمّى بالرومي انطرس}

\Ln{15}« stella media ex iis, estque Cor Scorpii et cerea [colore]; vocatur Graece Antares ». \Name{Naṣīr ad-dīn} fol. 85,v.: (cod. \AR{انطرنس}) \AR{الوسط منها الذي يضرب الى الخوصى وهو قلب العقرب ويقال له انطريس}

\PrNote{3}{285}{Cod. \AR{خلڡه المرٮح}. Manifeste interpretatio nominis \Gr{Ἀντάρης}; v. Glossarium s. v.} \AR{وفي نسخة خِلْقَة المرّيخ} « media ex iis, quae tendit ad \AR{الخوصى}, et est Cor Scorpii; vocatur

« [etiam] Antares, et in exemplari quodam \textit{khilqat al-mirrīkh} [i. e. Natura Martis] ». \Name{al-Battānī} II, 161: « Cor Scorpii, earum media, rubra ». \Ln{20}\Name{aṣ-Ṣūfī} p. 174: « leur mitoyenne qui tire sur le rouge (\AR{يضرب الى الخوصى}), nommée le coeur
\LDisp{}{« du Scorpion ».}

\noindent \Name{Ulugh Beg} p. 86-87: \AR{اوسط همان سه كه بزرك وسرخ است — قلب العقرب} « media trium, quae ma-

« gna est ac rubra. — Cor Scorpii [vocata] ».
\LDisp{}{\textit{Betelgeuze}, \Gr{α} Orionis:}

\noindent \Ln{25}\Name{Ptolemaeus}: \Gr{ὁ ἐπὶ τοῦ δεξιοῦ ὤμου λαμπρὸς ὑπόκιῤῥος}. \Name{Liechtenstein}: « lucida quae est super humerum dextrum: et ipsa tendit ad rapinam\PrNote{4}{285}{Cfr. adn. 2.}

« < quia appropinquat ad terram in humero Orionis > »\PrNote{5}{285}{Iure monet \Name{Knobel}, p. 145, qꝛ edit. Liechtenstein \textit{quia} legendum esse, non \textit{quae} ut apud \Name{Baily} [aut \textit{quum} ut apud \Name{Schiaparelli}, \textit{Rubra Canicula}, p. 7]. Praeterea (p. 146) verba intra signa < > esse \textit{additionem} seriorem alicuius lectoris; nam desunt in omnibus tribus codicibus versionis Gherardi (anni 1300 fere unus, 1387 circiter alter, saec. XV tertius) quos ipse contulerit. De hac additione scribit p. 150: « And, as has been suggested to me by Dr. Garnett, Liechtenstein’s addition of ‘ quia appropinquat ad terram in humero Orionis ’, was a continuation of the astrological idea erroneously started by the mistranslation by Gerard of Cremona of \AR{الحوصي}, or one of the words given above » (cfr. supra meam adn. 2).}. \Nal{286}Versio \Name{Musaei Britannici}: \AR{الكوكب المضيء الشمعي الذي على المنكب الايمن} « stella fulgens, [colore]

« cerea, quae est in humero dextero ». \Name{Naṣīr ad-dīn} f. 88.v.: \AR{النير الذي على المنكب الايمن وهو يضرب الى الخوصى} « lucida quae est in humero

« dextero, ac tendit ad \AR{الخوصى} ». \Ln{5}\Name{al-Battānī} II, 168: « lucida quae est in humero dextero, et appellatur \textit{mankib al-ǵawzā’} ». \Name{aṣ-Ṣūfī} p. 209: « la brillante qui est sur l’épaule droite et qui tire sur le rouge (\AR{يضرب الى}
\LDisp{}{« \AR{الخوصى}) ».}

\noindent \Name{Ulugh Beg} p. 112-13: \AR{كوكب زوشن كه بر منكب ايمن است وبا مرخى ميزند — منكب الجوزا — يد الجوزا اليمنى}

« stella lucida, quae est in humero dextero et ad rubedinem tendit. — Humerus Orio-

\Ln{10}« nis, manus dextera Orionis [vocata] ».

\textit{Sirius}, \Gr{α} Canis maioris: \Name{Ptolemaeus}: \Gr{ὁ ἐν τῷ στόματι λαμπρότατος καλούμενος κύων καὶ ὑπόκιῤῥος}. \Name{Liechtenstein}: « quae est in ore in ultimitate luminis: et dicitur canis et est asehere
\LDisp{}{« aliemeni alahabor ».}

\noindent \Ln{15}\Name{Naṣīr ad-dīn} f. 89,v.: \AR{الذي في الفم وهو في غاية الضياء ويقال له الكلب ويضرب الى الخوصى وهو الشعرى اليمانيّة}

\AR{والعبور} « quae est in ore, in maximo [gradu] splendcris, vocatur Canis, tendit ad \AR{الخوصى},

« et est \textit{ash-shi‘rà al-yamāniyyah} et \textit{al-‘abūr} ». \Name{al-Battānī} II, 171: « lucida quae est in ore Canis et vocatur \textit{ash-shi‘rà al-yamāniyyah} »

(Vh \textit{al-‘abūr}; v. pag. 282). \Ln{20}\Name{aṣ-Ṣūfī} p. 221: « l’étoile qui est sur la bouche, très-brillante (\AR{هو في غاية الضياء}), nommée le

« Chien ou \textit{al-schira al-jamanija} ou \textit{al-abúr} ». \Name{Ulugh Beg} p. 122-23: \AR{آنك بر دهن است واو در غايت روشنى است واورا كاب وشعرا عبور خوانند — الشعرى}

\AR{اليمانيّة} « quae est in ore, in maximo [gradu] splendoris, quam Canem et \textit{shi‘rà ‘abūr} vo-

« cant. — \textit{Ash-shi‘rà al-yamāniyyah} ».

\Ln{25}Pauca dicenda de voce \AR{الخوصى}, colorem designante ad quem tendunt stellae iuxta versionem Almagesti ab \Name{al-Ḥaǵǵāǵ} factam et eos qui hanc versionem potissimum sequuntur (\Name{aṣ-Ṣūfī}, \Name{Naṣīr ad-dīn}); quam \Name{Ulugh Beg} Persice \AR{سُرْخى} « rubedinem » vertit, et \Name{Gherardus Cremonensis} (mendosis fretus lectionibus) bis « aerem », bis « rapinam » Latine reddidit. Vox multifarie in codicibus corrupta: \AR{الخوصى}, \AR{الحوصى}, \AR{الحوض}, \AR{الحرض}; at frequentior et probabilior\Ln{30} lectio quam \Name{Schjellerup} et ego recepimus. Eam lexica Arabica omnino ignorant, nec Knobelio (\textit{Note on an obscure arabic word} etc.) viros doctos de eius sensu publice interroganti aliquis respondit. \Name{Schjellerup} « rouge » vertit ex mera coniectura, quam postea exposuit perbrevi scripto suo \textit{On Al-Sūfi and Ptolemy’s Catalogues,} Monthly Notices of the R. Astron. Society, vol. XLV, 1885, p. 465–66; sed parva nota addita huic scripto \Ln{35}p. 466, satis ostendit \Name{Knobel} eam vanam esse ac respuendam. Si in tanta rei perplexitate novam coniecturam proponere licet, non impossibile puto \AR{الخوصي} (\textit{al-khūṣī}) pro nomine relativo seu derivato a \AR{خوص} (\textit{khūṣ}) « palmae dactyliferae rami » habendum esse; tunc designaret colorem horum ramorum, in inferiore potissimum parte prope truncum, cúm exsiccari incipiunt, flavum nempe ad rubedinem vergentem (ac saepe rubrum fere), quod optime cum Graeco \Ln{40}\Gr{ὑπόκιῤῥος} convenit. Talia nomina relativa, a plantis aut ab aliis rebus derivata, non infrequentia sunt ad colores designandos, ut \AR{أُرْجُوَانيّ}, \AR{بَنَفْسَجيّ}, \AR{دُرِّيّ}, \AR{زَعْفَرَانيّ}, \AR{زَيْتُونِيّ}, \AR{سَمَاوِيّ}, \AR{سِنْجَابِيّ}, \AR{شَمَعِيّ}, (in altera Almagesti versione occurrens), \AR{فُسْتُقِيّ}, \AR{قِرْمِزيّ}, \AR{لَازُوَرْدِيّ}, \AR{وَرْدِيّ} etc., quorum nonnulla \textit{lexicis} desunt, sed a \Name{Dozy} et a \Name{Fleischer} in Supplementis suis collecta sunt. — Altera Almagesti versio, in nr. 390 Musaei Britannici asservata, \Gr{ὑπόκιῤῥος} vertit \AR{شمعي} (\textit{shama‘ī}). « [colore]\Ln{45} cereus » i. e. ut cera nondum purgata, cuius color flavus.

\Nal{287}E nuper dictis patet \textit{quatuor tantum stellas} epitheto \Gr{ὑπόκιῤῥος} designari in Almagesti traditione \textit{Arabica,} i. e. versione al-Ḥaǵǵāǵ (Latinaque Gherardi Cremonensis), versione altera nr. 390 Musaei Britannici, catalogo aṣ-Ṣūfī, catalogo Persico Ulugh Beg; illudque epitheton \textit{shama‘ī} « ceream » verti in nr. 390 Musaei Britannici, « ad rubedinem (\textit{surkhī}) vergentem » \Ln{5}ab Ulugh Beg, « ad \AR{الخوصى} tendentem » a reliquis. Quatuor has stellas esse \textit{Aldebaran, Pollucem, Antarem, Betelgeuze.} — Solus Naṣīr ad-dīn iis et \textit{Sirium} addit. — \textit{Arcturus} rubris stellis adnumeratur a solo aṣ-Ṣūfī; non tamen in catalogo p. 69, sed in sua descriptione generali constellationis Bootis (p. 65), qua Ptolemaeum ad fidem suarum observationum illustrat ac emendat\PrNote{1}{287}{Item non in catalogo, sed in descriptionibus generalibus ex observatione sua \textit{rubras} (\textit{aḥmar}) dicit Algol seu \Gr{β} Persei (p. 87) et \Gr{α} Hydrae (p. 233).}. In Almagesti exemplaribus e quibus Arabicae versiones fluxerunt, epitheton\Ln{10} \Gr{ὑπόκιῤῥος} Arcturo quidem non defuisse videtur, sed ita corruptum ut ab Arabibus false explicatum esset; cfr. p. 284, adn. 3, ac infra quae de Barhebraeo dicam.

\Name{Al-Battānī} solum \textit{Antarem} vocat « rubrum » (\textit{aḥmar}); \textit{Aldebarano} (ut in notis p. 156, nr. 8 Tauri monui) \Gr{ὑπόκιῤῥος} false lectum ac interpretatum in versione Almagesti invenit; reliquis stellis nihil habet, aut saltem nihil habebat archetypus operis Albateniani ex quo codex \Ln{15}Escurialensis et versio Hispanica\PrNote{2}{287}{Quae, ob spatii ut videtur defectum, ne \textit{Antari} quidem adiectivum « rubrum » adiicit.} manant.

Veterem traditionem Arabicam sequitur etiam \Name{Sulaymān ibn Aḥmad al-Fishtālī}, in dissertatione de quadrante murali mense sha‘bān 1188 heg. (Octobri 1774 Chr.) absoluta, et \textit{bughyat dhawī ’r-raghabāt fī sharḥ ‘awīṣ risālat al-Māridīnī fī ’r-rub‘ al-muǵayyab} \textit{min al-mīqāt} inscripta\PrNote{3}{287}{Impressa in margine \Name{Muḥammad ibn} \Name{‘Alī al-Aghzāwī}, \textit{Itḥāf al-mubāshir li naẓm} \textit{Ibn ‘Āshir,} Fez 1317 heg.}; cuius prope finem, p. 91–111, constellationes breviter describit ac \Ln{20}stellas quae in astrolabiis indicantur\PrNote{4}{287}{Stellarum ascensiones rectas et declinationes indicat, quales [pro urbe Kahira] et anno 1090 heg. (inc. 11 Febr. 1679 Chr.) constituerat [\Name{Riḍwān} \Name{Efendī} ibn ‘Abd Allāh in libro] \textit{al-ǵawharah al-lāmi‘ah wa ’n-natīǵah al-ǵāmi‘ah.}}. \textit{Pollucem,} in astrolabiis neglectum, omittit; de colore \textit{Algol} (p. 99), \textit{Sirii} (p. 101–02), \Gr{α} \textit{Hydrae} (p. 104) nihil habet; « rubras » (\textit{aḥmar}) vocat \textit{Betelgeuze} (p. 105), \textit{Arcturum} (p. 110), \textit{Aldebaran} (p. 98), et \textit{Antarem} (p. 111) de quo ita scribit: « Narrat \Name{al-Bīrūnī} in [libro] \textit{at-tafhīm,} Cor Scorpii stellam esse coloris rubri turbiduli, quam astronomi Naturam Martis (\textit{ṭabī‘at al-Mirrīkh}) vocent » \AR{قال البيروني في التفهيم قلب العقرب كوكب احمر مضطرب يسمّيه المنجمون طبيعة المريخ}\Ln{25}

\Name{Barhebraeus}, anno 1279 Chr. scribens, \textit{Graecam} linguam perpaucum callens aut omnino ignorans\PrNote{5}{287}{Cfr. p. 288, adn. 2, et J. \Name{Horovitz}, \textit{Spuren} \textit{griechischer Mimen im Orient,} Berlin 1905, p. 59.}, sed libros Syriace et Arabice ex Graeco versos qui ad nos non pervenerunt prae manibus habens, VIII capite primae partis suae Astronomiae Syriacae summatim constellationes praecipuasque earum stellas describit. \textit{Aldebarano} (p. 115 text., 100 vers.) et \Ln{30}\textit{Polluci} (ibid.) nullum tribuit colorem; sed \textit{Antarem} (p. 116 text., 102 vers.) ac \textit{Betelgeuze} (p. 118 text., 103 vers.) \textit{sūmāqā} \RtoL{\Wd{SY}{ܣܘܡܩܐ}} « rubros » vocat\PrNote{6}{287}{Epitheton in edit. et vers. \Name{Nau} non Betelgéuzi sed stellae Rigel (\Gr{α} Orionis) datum videtur; sed parva transpositio sufficit ad veritatem restituendam.}. Miro autem modo ita reliquas duas describit: « Lucida illa quae primae est magnitudinis et \textit{arqṭūrūs ūpīqūrūs} appellatur idest septentrionum custos » \RtoL{\Wd{SY}{ܢܨܝܚܐ} \Wd{SY}{ܗܰܘ} \Wd{SY}{ܕܡܢ} \Wd{SY}{ܪܒܘܬܐ} \Wd{SY}{ܩܕܡܝܬܐ} \Wd{SY}{ܡܬܩܕܐ} \Wd{SY}{ܐܪܩܛܘܪܘܣ} \Wd{SY}{ܐܘܦܝܩܘܪܘܣ} \Wd{SY}{ܐܘܟܝܬ} \Wd{SY}{ܢܳܛܪ} \Wd{SY}{ܓܪܒܝܐ}} (p. 111 text, 96 vers.); — « Lucida illa, quae in eius ore, ca est \textit{sīryūn}. \Ln{35}primae magnitudinis, peculiariter \textit{canis} (\textit{kalbā}) et \textit{ūpqrūs} cognominata\PrNote{7}{287}{Versio \Name{Nau} emendanda.} quia post Orionem ex orientis parte ascendit et quasi post eum latrans cogitatur\PrNote{8}{287}{Verum Sirii nomen Syriace est \textit{kalbā d-gabbārā} \RtoL{\Wd{SY}{ܟܠܒܐ} \Wd{SY}{ܕܓܢ̄ܒܪܐ}} « Canis Orionis ».}; \textit{sīryūn arabīqūn} (\Gr{σείριος} \Nal{288}\Gr{ἀραβικός}) quoque vocatur\PrNote{1}{288}{Videtur Graeca translatio nominis Arabici \textit{ash-shi‘rà al-yamāniyyah} i. e. Sirius Yemeniticus (seu ex al-Yemen, Arabia Felici).}, quia in regione Arabiae occidit » \RtoL{\Wd{SY}{ܘܗܰܘ} \Wd{SY}{ܢܨܝܚܐ} \Wd{SY}{ܕܒܦܘܡܗ} \Wd{SY}{ܕܗܘܝܘ} \Wd{SY}{ܣܝܪܝܘܢ} \Wd{SY}{ܡܢ} \Wd{SY}{ܪܒܘܬܐ} \Wd{SY}{ܩܕܡܝܬܐ} \Wd{SY}{ܕܝܠܢܐܝܬ} \Wd{SY}{ܟܠܒܐ} \Wd{SY}{ܘܐܘܦܩܪܘܣ} \Wd{SY}{ܡܬܟܰܢܐ}. \Wd{SY}{ܒܗܳܝ} \Wd{SY}{ܕܒܬܪ} \Wd{SY}{ܓܢܒܪܐ} \Wd{SY}{ܣܳܠܩ} \Wd{SY}{ܡܢ} \Wd{SY}{ܡܕܢܚܐ}. \Wd{SY}{ܘܐܝܟ} \Wd{SY}{ܗܰܘ} \Wd{SY}{ܕܢܳܒܰܚ} \Wd{SY}{ܒܬܪܗ} \Wd{SY}{ܡܬܗܓܓ}. \Wd{SY}{ܘܣܝܪܝܘܢ} \Wd{SY}{ܐܪܒܝܩܘܢ} \Wd{SY}{ܬܘܒ} \Wd{SY}{ܡܬܩܪܐ}. \Wd{SY}{ܒܗܳܝ} \Wd{SY}{ܕܒܦܢܝܬ} \Wd{SY}{ܐܪܒܝܐ} \Wd{SY}{ܥܳܪܒ}} (p. 118 text., 103–104 vers.). In constellationibus describendis, Barhebraeus\Ln{5} videtur \textit{globis caelestibus} et \textit{Almagesto} usus esse; hoc autem probabiliter Arabice aut Syriace versum prae manibus habuisse\PrNote{2}{288}{\Name{Nau}, p. \textsc{vii} praefationis in vers.: « notre auteur n’a pas utilisé directement le texte grec, car les mots grecs qu’il cite dans son texte sont, la plupart du temps, trop déformés, pour que nous puissions admettre qu’il les a transcrits lui-même ». — Almagesti multa saepe ad verbum refert.}, et in exemplari, ni fallor, ex alio exscripto, cuius in margine lector aliquis nomina stellarum Graeca adnotavisset, ad fidem Graecorum aut Syriacorum textuum. Si ita res se habet, facillime intelligitur quo modo lector ille, ambigua Ptolemaei descriptione \textit{Arcturi} (\Gr{ὁ καλούμενος ἀρκτοῦρος ὑπόκιῤῥος}) et \textit{Sirii} (\Gr{καλούμενος} \Ln{10}\Gr{κύων καὶ ὑπόκιῤῥος}) deceptus, vocem \Gr{ὑπόκιῤῥος}, in Almagestis Arabicis omissam\PrNote{3}{288}{\textit{Sirio} certe omissam, \textit{Arcturo} forte male intellectam ut supra monui, p. 284, adn. 3.}, potuisset nomen proprium horum duorum siderum censere.

Magni momenti in physica caelesti est quaestio de antiquo colore \textit{Sirii,} qui nunc albus est. Traditio Almagesti Arabica in hoc minime est spernenda. In praefatione ad \Name{aṣ-Ṣūfī}, p. 25, \Name{Schjellerup}, nonnullis Graecorum et Latinorum scriptorum locis collatis, potissimum silentio\Ln{15} \Name{aṣ-Ṣūfī} fretus coniecit vetustiores Arabicos interpretes nihil in Catalogo Almagesti de Sirii colore invenisse\PrNote{4}{288}{Sed in errore versatur cum affirmat: « \Name{Al-Battani} .... ne rapporte, dans son ouvrage: De numero stellarum, que cinq étoiles rougeâtres, tandis que l’Almageste grec nous en présente six ». Procul dubio in mente habuit locum t. I, p. 126, l. 5, quo, sicut iam in Almagesto, quinque stellae \textit{nebulosae} in Caelo esse dicuntur (Plato: « et quinque nubilosae, quae nubibus assimilantur »); nebulosas cum subrufis confudit.}, et conclusit: « il faut vraisemblablement lire dans l’Almageste \Gr{Ὁ ἐν τῷ} \Gr{στόματι λαμπρότατος καλούμενος κύων καὶ σείριος} (au lieu \Gr{καὶ ὑπόκιῤῥος} d’après Halma [et Heiberg]), conformément aux désignations que donne Ptolémée aux autres étoiles brillantes qui portent un nom propre, comme \Gr{α} Bootis (\Gr{ἀρκτοῦρος}), \Gr{α} Leonis (\Gr{βασιλίσκος}), \Gr{α} Scorpii (\Gr{ἀντάρης}), etc. ».

\Ln{20}Admirabili eruditione rem pertractavit \Name{Schiaparelli}, \textit{Rubra Canicula: considerazioni} \textit{sulla mutazione di colore che si dice avvenuta in Sirio} (37 pp., ex: Atti dell’I. R. Accademia di Scienze, Lettere ed Arti degli Agiati, serie III, vol. II, fasc. 2°, Rovereto 1896), iterumque \textit{Rubra Canicula: nuove considerazioni circa la mutazione di colore} etc. (24 pp.; ex: Atti dell’I. R. Accademia, serie III, vol. III, fasc. 1°, Rovereto 1897), quo altero scripto \Ln{25}valide oppugnat refellitque contrarias conclusiones astronomi T. J. J. \Name{See}\PrNote{5}{288}{\textit{History of the colour of Sirius} (Astronomy and Astrophysics, vol. XI, Northfield 1892, p. 269-74 et 372-86).}. Uberrime demonstrat aliter esse interpretanda nomina Sirii quae, primo obtutu, rubrum stellae colorem apud nonnullos veteres scriptores designare possunt videri; quoad catalogum autem \Name{Ptolemaei}, monet auctoritatem Graecarum editionum nonnihilo infirmari vetere traditione Almagesti Arabica servata apud \Name{aṣ-Ṣūfī} et versionem Latinam Gherardi Cremonensis, ita ut certum\Ln{30} fiat complures Almagesti codices Graecos, Arabibus notos, nomen \Gr{ὑπόκιῤῥος} haud tribuisse Sirio. Qua re de \Name{Schjellerupi} coniectura (\Gr{καὶ σείριος} loco \Gr{ὑπόκιῤῥος}) ita sentit p. 13 prioris dissertationis: « Simili correzioni ipotetiche sono sempre pericolose: nel presente caso tuttavia, dopo vedute le ragioni sopra addotte, la proposta dello Schjellerup potrà sembrare non solo ingegnosa ma anche abbastanza probabile ». Textus Orientales, a me antea adducti, quae \Ln{35}de vetustiore traditione Arabica Schjellerup et Schiaparelli dixerunt optime confirmant. — \Nal{289}Praeterea duos locos ex \textit{Tetrabiblo} laudat Schiaparelli, p. 10–12 prioris dissertationis, qui etiam indicare videntur Ptolemaeum rubrum colorem Sirio non tribuisse. Prior locus talis est naturae ut comparatio multorum codicum utilis sit ad omnem dubitationem dirimendam; est nonum caput (septimum in Francofurtensi editione Latina) libri I, de fortitudinibus inerrantium \Ln{5}siderum agens, quo colores aliquot stellarum memorantur. Iuxta ambas Graecas editiones, Norimbergensem anni 1535 ac Basileensem anni 1553, necnon iuxta \Name{Hephaestionem Thebanum} qui, circa 380 post Chr. n., hoc Tetrabibli caput exscripsit in sua astrologia (\Gr{περὶ} \Gr{καταρχῶν}), voce \Gr{ὑπόκιῤῥος} designantur \textit{Aldebaran, Antares, Arcturus,} nihil vero de Sirii colore dicitur. Nec aliter in Tetrabiblo \textit{Arabice} verso a \Name{Ḥunayn ibn Isḥāq} et emendato \Ln{10}a Thābit ibn Qurrah, cod. Laurent. Orient. 352, tres illae solummodo rubrae dicuntur: f. 203,v.: \AR{فمزاج النير منها الذي يميل لونه الى الحمرة الناصعة وهو الدبران} « et complexio lucidae ex iis [in capite Tauri] cuius color ad puram rubedinem vergit, et est \textit{Aldebaran} »\PrNote{1}{289}{\Name{Plato Tiburtinus}, Tetrabiblum ad fidem huius textus Arabici Ḥunayn ibn Isḥāq vertens, haec ita reddit: « at stellarum in tauri vertice lucidiorisque clarae rubedinis similitudinem gerit, et dicitur aldebaran ». — Versio \textit{Latina, ex} \textit{Hispanica,} ad eundem textum Arabicum facta et commentario ‘Alī ibn Riḍwān iuncta (ed. Venetiis 1519, f. 12, v.): « et de his quae sunt in capite tauri complexio lucentis quae in eis est: cuius color tendit versus vermilionum [sic] finum, quae est aldebaran ».}; f. 201,r.: \AR{واما الثلثة الاوسط منها نير ولونه مائل الى الحمرة الناصعة ويقال له قاب العقرب} (cod. \AR{التي}) \AR{التي في فمها الذي} « media trium quae in eius ore sunt, lucida, cuius color ad puram rubedinem vergens, quae \textit{Cor Scorpii} vocatur\Ln{15} »\PrNote{2}{289}{\Name{Plato}: « Trium etiam quae in eius ore sunt media quae lucidissima est: et parum huius rubedinis vocaturque cor scorpionis ». — Versio \textit{ex Hispanica} (f. 13,r.): « ...... habens colorem tendentem ad vermilium finum ».}; f. 199,r.: \AR{الرامح} (cod. \AR{الشمال}) \AR{واما الكوكب النير الذي يميل لونه الى الحمرة ويسمى السماك} « stella autem lucida, cuius color ad rubedinem vergit, quae vocatur \textit{as-Simāk ar-rāmiḥ} »\PrNote{3}{289}{\Name{Plato}: « Stella quidem lucida colorem rubeum obtinens quae dicitur azimech ariamech ». — Versio \textit{ex Hispanica} (f. 13,v.): « Et lucens cuius color tendit ad vermilium quae dicta azimeth colanza » (interpres Hispanus \textit{ar-rāmiḥ} « hastatus » recte verterat « con lanza », quod Latinus translator Arabicum nomen censuit!).}.
\NHead{T31}{\textit{Ad pag. 178-186.} — \textbf{Status praecipuarum fixarum anno 1211 Dhū ’l-qarnayn.}}{Ad pag. 178-186. \9040\024 Status praecipuarum fixarum anno 1211 Dh\81\153 \9040\031l-qarnayn.}

Memoratae t. I, p. 126, cap. LI; textus Arabicus t. III, p. 275-79.

In titulis singularum paginarum codex semper annum 1251 \AR{ارنا} habet, loco 1211 \AR{اريا}; idemque\Ln{20} error iam LI cap. in codice occurrebat\PrNote{4}{289}{Quo loco \Name{Plato}, aut eius editor, false numerum 1191 antea pluries memoratum repetit.}. Recte versio Hispanica (f. 92,r.—93,v.): « Los logares de las estrellas fixas enell anno de mill. et .CC. et .XI. de los annos de alexandre al logar do son las horas de so dia mayor .XIIII. horas et .XXVIII. menudos »\PrNote{5}{289}{I. e. pro latitudine 36° 0′ urbis ar-Raqqah, sicut e tabula t. II, p. 59 ac titulis t. II, p. 68 et 71, statim colligitur.}. Additio versionis Hispanicae (« eo loco quo longissimus dies 14\textsuperscript{\textit{h}} 28\textsuperscript{\textit{m}} complectitur ») opportuna; nam quinque ultimae columnae pro una latitudine terrestri valent, ut auctor monuerat t. I, p. 126.

\Ln{25}\textit{Epocha tabulae} huius est 1 ādhār 1211 Dhū ’l-qarnayn censenda, seu 1 Martii 900 Chr., nam tabularum epochae ad initium ficti referuntur anni, de quo t. II, p. 227. Codicis annus 1251 (cuius 1 ādhār est 1 Martii 930 Chr.) ex hoc ipso improbabilis apparet quod \Name{al-Battānī} anno 317 heg. = 13 Febr. 929 — 1 Febr. 930, mortuum scimus. Nec debent quae \Name{Ibn al-Qifṭī} narrat (vide t. I, p. \textsc{viii}) negligi, partem observationum in opere astronomico memoratarum \Ln{30}anni 267 heg. esse, partem anni 287; nam procul dubio Ibn al-Qifṭī, vel eius fons potius, epochas duorum catalogorum fixarum in mente habuit, et annus 267 heg. incipit 11 āb 1191, \Nal{290}seu 11 Augusti 880 Chr., quinque menses et aliquot dies post epocham prioris catalogi, annus autem 287 heg. = 6 kānūn II 1211 — 24 kānūn I 1212 (seu 6 Ianuarii 900 — 24 Dec. 900 Chr.) epocham alterius, de quo nunc agimus, indicare videtur. — Tabularum inspectio has coniecturas confirmat, ac epocham 1 ādhār 1211 Dhū ’l-qarnayn certissime statuit.

\Ln{5}Commodi causa addidi in sinistro margine \textit{numerationem} stellarum, quae in cod. et versione Hispanica deest. — \textit{Magnitudines}, in dextero margine indicatae, desunt in Hispanica versione; in cod. Escurialensi nonnisi ad priores 44 stellas adnotantur in margine tabulae. Iis quae p. 183, adn. 1, monui, haec sunt addenda. Ut e textu Arabico t. III, p. 275–79 apparet, catalogus hic in codice quatuor paginis contentus est, quibus semper titulus praeponitur: f. 237, v., \Ln{10}priores 24 stellas complectenti, « Status stellarum fixarum \textit{primae magnitudinis} anno ...... », quamquam nr. 16–24 secundae sunt magnitudinis; f. 238,r., stellas 25–44 complectenti partim ad secundum partim ad tertium magnitudinis ordinem pertinentes, « Status ...... fixarum \textit{secundae magnitudinis} ...... »; f. 238,v. et 239,r., quibus stellae saepius magnitudinis secundae, semel primae, raro tertiae, perraro quartae continentur, « Status ..... fixarum \textit{tertiae magnitudinis} ...... ». Nulla igitur ratio magnitudinum in stellis enumerandis; tituli autem minime\Ln{15} veritati respondentes et vix dubie interpolati, qua re eos in versione omittendos censui. Magnitudines ad fidem catalogi pro anno 1191 Dhū ’l-qarnayn restitui; unde colligitur hic sexdecim stellas magnitudinis primae\PrNote{1}{290}{Nr. 1-15, 70; sed. nr. 9 false primae magnitudinis dicitur, nam est quintae ut iam ad alterum catalogum (p. 163, nr. 13) notavi.} recenseri, quadraginta secundae\PrNote{2}{290}{Nr. 16-26, 28, 29, 31, 32, 34-36, 38, 39, 42, 45-47, 55-69, 71.}, octo tertiae\PrNote{3}{290}{Nr. 27, 33, 37, 43, 44, 48, 50, 51.}, quatuor quartae\PrNote{4}{290}{Nr. 40, 72, 74, 75.}, quatuor nebulosas\PrNote{5}{290}{Nr. 30, 41, 49, 54.}, duas obscuras\PrNote{6}{290}{Nr. 52, 53.}, unam incertae magnitudinis (nr. 73). \Ln{20}Caelum stelliferum \textit{Ptolemaicum} 15 primae, 45 secundae, 208 tertiae, 474 quartae, 5 nebulosas, 9 obscuras enumerat.

Nomina \textit{Caput Apollinis} et \textit{Caput Herculis,} quibus stellae nr. 38 et 39 designantur\PrNote{7}{290}{Pro iis versio Hispanica habet: « la que es en la cabeza de Geminis el delantrero » (nr. 38), et « la que es en la otra cabeça » (nr. 39). Interpres Hispanus videtur nominibus sibi obscurioribus textus Arabici alia sibi magis nota subrogasse in hoc catalogo; qua re nr. 13 vocat \textit{Alabor} (\textit{al-‘abūr}), nr. 14 \textit{Lagumeyza} (\textit{al-ghumayṣā’}). Falsas lectiones alibi sequitur ut infra dicam.}, nec in altero Catalogo nec in \textit{Almagesto} nec apud \Name{Arabicos} astronomos adhuc editos occurrunt; Arabibus tamen haud ignota, nam a \Name{Ptolemaeo} in \textit{Tetrabiblo} I, 9 (= I, 7 vers. \Ln{25}Francofurtensis) usurpantur: \Gr{τῶν δὲ ἐν ταῖς κεφαλαῖς δύο λαμπρῶν ὁ μὲν ἐν τῇ προηγουμένῃ τῷ} \Gr{τοῦ Ἑρμοῦ, καλεῖται δὲ καὶ Ἀπόλλωνος· ὁ δὲ ἐν τῇ ἑπομένῃ τῷ τοῦ Ἄρεως, καλεῖται δὲ καὶ Ἡρα}- \Gr{κλέους} « duarum lucidarum in capitibus, ea quae in anteriore est capite [effectum habet similem] Mercurio, et Apollinis [caput] quoque vocatur; quae in posteriore [effectum similem] Marti, et Herculis [caput] quoque vocatur ». Versio Tetrabibli \textit{Arabica}, f. 203,r.—202,v. \Ln{30}\AR{واما الكوكبان النيران اللذان في الراسين فان قوة احدهما وهو المتقدم مثل قوة كوكب عطارد ويقال لهذا الكوكب افالن واما} (leg. \AR{ايرقلاوس}) \AR{الكوكب المتاخر منهما فمزاجه شبيه بمزاج المريخ ويقال لهذا الكوكب تلاوس}; quod ita redditur in versione Latina ex \textit{Hispanica} (ed. 1519, f. 12,v.): « et duarum stellarum magnarum quae sunt in duobus capitibus, virtus anterioris, scilicet earum, est talis ut illa mercurii, et haec stellae vocantur [leg.: haec stella vocatur] in graeco \textit{affalon} [\textit{afālon}]: haec est pes gemini\PrNote{8}{290}{« Haec est pes gemini » \textit{glossa} interpretis Hispani; deest in textu Arab. et in versione Platonis.}. \Ln{35}Et alia stella\PrNote{9}{290}{Legit \AR{الاخر} « alia » pro \AR{المتاخر} « sequens, posterior ».} harum duarum habet complexionem similem illi martis et dicitur in graeco \textit{hercides} [leg. hercules]: hoc est manus gemini\PrNote{10}{290}{\textit{Glossa} ut supra.} ». \Name{Plato}, in hoc Tetrabibli loco vertendo, \Nal{291}scribit \textit{auellar} (aut potius \textit{anellar,} legens \AR{انالر} pro \AR{افالن}) et \textit{abracaleus} (\AR{ابرقلاوس} pro \AR{ايرقلاوس} \textit{īraqlāwus}). — Haec nomina etiam ex \Name{Teucri} scriptis Arabice versis Arabes cognoscebant; sed in Teucri fragmentis Graecis apud \Name{Fr. Boll}, \textit{Sphaera, neue griechische Texte und Untersuchungen zur Geschichte der Sternbilder}, Leipzig 1903, p. 17, 43–44, 128, ita permutata \Ln{5}ut Apollon Geminum posteriorem, Hercules anteriorem designet. Ad astrologicam traditionem, non ad astronomicam veram, pertinent; iam apud \Name{Varronem} (cfr. \Name{Boll}, p. 122–26, 128).

Sex numerorum columnis haec quantitates exhibentur:
\LDisp{}{I. Declinatio \Gr{δ} stellae.}
\LDisp{}{II. Altitudo meridiana \textit{h} stellae.}
\LDisp{}{III. Arcus semidiurnus \textit{P} stellae, pro latitudine boreali 36° urbis ar-Raqqah.}
\LDisp{}{IV. Longitudo \textit{A} puncti eclipticae eodem tempore quo stella culminantis, pro lat. 36°.}
\LDisp{}{V. Longitudo \textit{B} puncti eclipticae eodem tempore orientis quo stella, pro lat. 36°.}
\LDisp{}{VI. Longitudo \textit{C} puncti eclipticae eodem tempore occidentis quo stella, pro lat. 36°.}

\Ln{10}Quo modo haec quantitates supputentur \Name{al-Battānī} suis locis t. I docuit. Formulae ad \Ln{15}computum \textit{logarithmicum} commodiores omnibus libris de astronomia sphaerica pro quatuor prioribus quantitatibus exponuntur. Sit \Gr{λ} longitudo stellae, \Gr{β} eiusdem latitudo, \Gr{α} eius ascensio recta, \textit{m} differentia ascensionalis, \Gr{φ} latitudo datae urbis, \Gr{ε} obliquitas eclipticae; quantitate auxiliaria ficta N deinde ita sumpta ut sit tang N = $\smash{\dfrac{\text{tang \Gr{β}}}{\text{sin \Gr{λ}}}}$, habebimus:
\LDisp{}{tang \Gr{α} = $\dfrac{\text{tang \Gr{λ} cos (\textit{N} + \Gr{ε})}}{\text{cos \textit{N}}}$}
\LDisp{(col. I)}{tang \Gr{δ} = sin \Gr{α} tang (\textit{N} + \Gr{ε})}
\LDisp{(col. II)}{\textit{h} = complem. \Gr{φ} ± \Gr{δ} = 54° ± \Gr{δ}}
\LDisp{}{sin \textit{m} = tang \Gr{δ} tang \Gr{φ}}
\LDisp{(col. III)}{\textit{P} = 90° ± \textit{m}}
\LDisp{(col. IV)}{tang \textit{A} = $\dfrac{\text{tang \Gr{α}}}{\text{cos \Gr{ε}}}$.}
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=1pt,line join=round,line cap=round,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,17);
\coordinate (M) at (66,568);
\coordinate (N) at (892,550);
\coordinate (Z) at (474,145);
\coordinate (Ep) at (200,252);
\coordinate (Kp) at (138,322);
\coordinate (P) at (745,246);
\coordinate (V) at (347,487);
\coordinate (E) at (480,606);
\coordinate (K) at (630,598);
\coordinate (S) at (800,572);
\draw plot[smooth] coordinates {(M) (67,520) (73,480) (83,440) (98,400) (116,360) (Kp) (156,300) (174,280) (Ep) (242,220)
  (272,200) (312,180) (367,160) (420,150) (Z) (530,149) (588,160) (644,180) (684,200) (716,220) (P) (783,280) (816,320)
  (840,360) (860,400) (874,440) (884,480) (889,520) (N)};
\draw plot[smooth] coordinates {(M) (100,576) (150,585) (200,593) (250,598) (300,603) (350,606) (400,608) (450,608) (E)
  (550,606) (600,602) (K) (675,594) (725,587) (775,578) (S) (850,563) (N)};
\draw plot[smooth] coordinates {(Ep) (212,280) (232,320) (255,360) (282,400) (310,440) (326,460) (V) (380,520) (424,560)
  (E)};
\draw plot[smooth] coordinates {(Kp) (155,340) (200,380) (250,420) (305,460) (V) (410,520) (454,540) (506,560) (562,580)
  (K)};
\draw plot[smooth] coordinates {(V) (365,460) (396,420) (434,380) (482,340) (548,300) (650,260) (700,250) (P)};
\draw (P) -- (E);
\draw plot[smooth] coordinates {(P) (754,260) (770,300) (784,340) (794,380) (801,420) (804,460) (805,480) (804,520)
  (802,540) (S)};
\fill (Z) circle[radius=5];
\foreach \a in {0,60,120} \draw[line width=0.8pt] (S) ++(\a:9) -- ++(\a+180:18);
\node at (472,103) {Z};
\node at (198,205) {E\rlap{$'$}};
\node at (787,215) {P};
\node at (88,305) {K\rlap{$'$}};
\node[font=\normalsize] at (318,510) {♈};
\node at (50,610) {M};
\node at (477,648) {E};
\node at (650,635) {K};
\node at (797,625) {S};
\node at (916,580) {N};
\end{tikzpicture}}

\Ln{20}\Ln{25}Ad reliquas duas columnas supputandas hae formulae inserviunt quas mihi \Name{Schiaparelli} proposuit. Sit MZN meridianus, MEN horizon orientalis, P polus borealis, EE′ aequator caelestis, E punctum orientis, KK′ ecliptica, {♈} punctum aequinoctii vernalis, S stella oriens; quaeritur punctum K eclipticae simul cum stella oriens, scilicet arcus {♈}K, qui e consideratione trianguli {♈}EK elicitur, cuius nota sunt latus {♈}E \Ln{30}binique anguli ei adiacentes. Nam, ductis arcubus {♈}P, EP, SP circulorum maximorum, mensura arcus {♈}E erit angulus {♈}PE = {♈}PS—EPS = \Gr{α} — \textit{m} = \Gr{ω}, pro stellis quarum declinatio \textit{borealis}\PrNote{1}{291}{Si declinatio est \textit{australis} sumendum \Gr{ω} = \Gr{α} + \textit{m}.}. Angulus ad {♈} = \Gr{ε} = 23° 35′; angulus ad E = arcus E′ PN = 90° + \Gr{φ} = 90° \Ln{35}+ 36°; ergo si vocemus \textit{B} arcum quaesitum {♈}K, \textit{c} arcum EK (amplitudinem ortivam puncti K), adhibitis postea \textit{analogiis} quas \textit{Neperianas} dicunt inveniemus
\LDisp{}{tang $\qfrac{1}{2}$(\textit{B} + \textit{c}) = tang $\qfrac{1}{2}$ \Gr{ω} $\dfrac{\text{cos $\qfrac{1}{2}$ (90° + \Gr{φ} — \Gr{ε})}}{\text{cos $\qfrac{1}{2}$ (90° + \Gr{φ} + \Gr{ε})}}$ = tang $\qfrac{1}{2}$ \Gr{ω} $\dfrac{\text{cos 51° 12′.5}}{\text{cos 74° 47′.5}}$}
\LDisp{}{tang $\qfrac{1}{2}$(\textit{B} — \textit{c}) = tang $\qfrac{1}{2}$ \Gr{ω} $\dfrac{\text{sin $\qfrac{1}{2}$ (90° + \Gr{φ} — \Gr{ε})}}{\text{sin $\qfrac{1}{2}$ (90° + \Gr{φ} + \Gr{ε})}}$ = tang $\qfrac{1}{2}$ \Gr{ω} $\dfrac{\text{sin 51° 12′.5}}{\text{sin 74° 47′.5}}$;}
\LDisp{unde}{\textit{x} = $\qfrac{1}{2}$(\textit{B} + \textit{c}), \textit{y} = $\qfrac{1}{2}$(\textit{B} — \textit{c}), \textit{B} = \textit{x} + \textit{y}, \textit{c} = \textit{x} — \textit{y}.}

\noindent \Nal{292}Manifeste pro singulis stellis sola quantitas \Gr{ω} variat.

Si quaeritur \textit{C}, seu punctum eclipticae cum quo stella \textit{occidit,} fit \Gr{ω} = \Gr{α} + \textit{m} pro stellis \textit{borealem} declinationem habentibus et \Gr{ω} = \Gr{α} — \textit{m} pro stellis \textit{australis} declinationis; in formulis\Ln{5} autem factor fractionarius fit divisor illius tang $\qfrac{1}{2}$ \Gr{ω}.

Improbum laborem mendas innumeras codicis quantum fieri poterat multis tentaminibus sanandi \Name{Schiaparelli} suscepit, cuius observationes generales hic referre iuvat.

\textbf{[}Miro modo persaepe \textit{codex}, in tribus ultimis columnis potissimum, numeros minutorum in cyphrum (0) exeuntes praebet. Stellis nr. 15—75 consideratis, minuta earum trium columnarum\Ln{10} in \textit{codice} sexagies quinquies in 0, centies in reliquas novem figuras desinunt; minuta culminationis stellarum Ursarum (nr. 17–24) sexies in 0, bis in reliquas figuras. Quod ex amanuensium negligentia in unitatibus scribendis ortum videtur, cum nulla causa sit cur numeri trigonometrica supputatione ex aliis deducti tam saepe in 0 desinant.

Alii multi, iique crassissimi errores occurrunt. Si nulla inesset huic tabulae menda, longitudines\Ln{15} stellarum ex eius numeris erutae semper una eademque quantitate differrent a longitudinibus Catalogi pro 1191 Dhū ’l-qarnayn, scilicet quantitate praecessionis dato temporis intervallo. Sed quot incredibiles prorsus discrepantiae occurrant pauca exempla ostendent; deductis triginta stellarum longitudinibus ex numeris columnarum I (declinationis) et IV (culminationis) quales in \textit{codice} exstant, hae differentiae a longitudinibus Catalogi 1191 reperiuntur:
\begin{LBlock}{0.0mm}{42.0mm}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{nr. 1.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Bootis}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{74′.5}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{nr. 29.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Caput daemonis}}\makebox[6.00mm][c]{\smash{—}}\makebox[11.50mm][r]{\smash{23′.5}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{2.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Lyrae}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17.2}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{30.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Capulus ensis}}\makebox[6.00mm][c]{\smash{—}}\makebox[11.50mm][r]{\smash{60.3}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{3.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Aurigae}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{9.4}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{32.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Aquilae}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{16.5}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{4.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Tauri}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{11.8}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{34.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Ala Pegasi}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{32.6}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{5.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Leonis}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17.2}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{37.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Init. colli Serp.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{34.0}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{7.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Piscis austr.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{97.2}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{38.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Caput Gem. ant.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{18.0}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{10.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Orionis}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{86.8}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{39.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Caput Gem. post.}}\makebox[6.00mm][c]{\smash{—}}\makebox[11.50mm][r]{\smash{58.3}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{11.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{β} Orionis}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{222.5}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{41.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Nebulosa Cancri}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{20.4}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{12.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{ϑ} Eridani}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{96.7}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{45.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Librae lanx austr.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{8.7}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{13.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Sirius}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{26.0}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{47.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Cor Scorpii}}\makebox[6.00mm][c]{\smash{—}}\makebox[11.50mm][r]{\smash{143.8}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{14.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Procyon}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17.0}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{51.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Cuspis Sagittae}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{46.3}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{22.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Ursa mai. 1\textsuperscript{a} caud.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{70.8}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{55.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Hum. sin. Orion.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17.0}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{23.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Ursa mai. 2\textsuperscript{a} caud.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{217.0}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{56.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Zonae Orion. 1\textsuperscript{a}}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{18.9}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{26.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Cauda Cygni}}\makebox[6.00mm][c]{\smash{—}}\makebox[11.50mm][r]{\smash{38.2}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{57.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Zonae Orion. 2\textsuperscript{a}}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{19.4}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{28.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Latus Persei}}\makebox[6.00mm][c]{\smash{—}}\makebox[11.50mm][r]{\smash{30.6}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{58.}}\makebox[39.60mm][l]{\smash{\hspace*{1.2mm}Zonae Orion. 3\textsuperscript{a}}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{21.3}}}
\end{LBlock}

\Ln{35}Tamen ex his ipsis triginta stellis, decem discrepantiam circiter + 18′ a Catalogo pro 1191 exhibent:
\begin{LBlock}{0.0mm}{42.8mm}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{nr. 2.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Lyrae}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17′.2}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{nr. 55.}}\makebox[37.50mm][l]{\smash{\hspace*{1.2mm}Hum. sin. Orionis}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17′.0}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{5.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Leonis}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17.2}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{56.}}\makebox[37.50mm][l]{\smash{\hspace*{1.2mm}Zonae Orion. 1\textsuperscript{a}}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{18.9}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{14.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Procyon}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{17.0}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{57.}}\makebox[37.50mm][l]{\smash{\hspace*{1.2mm}Zonae Orion. 2\textsuperscript{a}}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{19.4}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{32.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}\Gr{α} Aquilae}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{16.5}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{58.}}\makebox[37.50mm][l]{\smash{\hspace*{1.2mm}Zonae Orion. 3\textsuperscript{a}}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{21.3}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{38.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Cap. Gem. ant.}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{18.0}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[66.26mm][l]{\rule[2.6pt]{68.1mm}{.4pt}}}
\DL{\hspace*{0.0mm}\makebox[14.00mm][r]{\smash{41.}}\makebox[41.00mm][l]{\smash{\hspace*{1.2mm}Nebul. Cancri}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{\smash{20.4}}\hspace{2.3mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{2.0mm}\makebox[11.26mm][r]{\smash{}}\makebox[37.50mm][l]{\smash{\hspace*{23.1mm}Medium}}\makebox[6.00mm][c]{\smash{+}}\makebox[11.50mm][r]{18′.2\rlap{9}}}
\end{LBlock}

\noindent \Nal{293}Juxta praecessionem Albatenianam unius gradus in 66 annis solaribus, hoc incrementum 18′.29 respondet annis 20.12, qui sunt temporis intervallum inter epochas duorum Catalogorum seu inter 1191 et 1211 Dhū ’l-qarnayn. Licet igitur magnas reliquarum stellarum discrepantias tanquam ex erroribus scribarum ortas censere.

\Ln{5}Sex quantitatum quas haec tabula praebet, duae (III et IV) possunt pro fundamentalibus haberi, nam ex iis, cum latitudine terrestri 36° et obliquitate eclipticae 23° 35′ compositis, reliquae omnes deducuntur. Sufficit III sola ad I et II determinandas, a quibus ipsa determinatur; per III et IV supputantur V et VI. Cum igitur diversis rationibus diversisque hypothesibus instituissem calculos quibus quantitates illae ab invicem deducuntur, plerumque potui numeros \Ln{10}mendosos agnoscere et sanare. Perpaucae sunt stellae quae errore non afficiantur; nonnullae tribus et quatuor vitiantur. Labore perfecto haec inveni:

\textit{a}) Emendationibus factis\PrNote{1}{293}{Ad numeros qui facili similium litterarum corruptela poterant vitiati censeri.}, quantitates III, IV, V, VI plerumque inter se conveniunt; nam ex datis III et IV semper aut exacte aut proxime datae V et VI eruuntur. Parvae discordantiae interdum occurrunt, potissimum cum minuta in cyphrum (0) desinant, quod antea \Ln{15}dixi arbitrio amanuensium tribuendum.

\textit{b}) Quantitates I, II, III sibi invicem plerumque quadrant, proxime saltem. Interdum tamen (semel circiter in quinis stellis) I et II inter se congruunt, sed a III aliquot minutis discrepant; nec potest error quantitati III (arcui semidiurno) tribui, cum haec, licet ab I et II discrepet, optime semper quadret quantitatibus V et VI. Tunc igitur discrimen habetur intrinsecum:\Ln{20} I et II sibi conveniunt, sibi etiam III, IV, V, VI; at I, II discordant a III. Ut consensus generalis fieret, oporteret I, II (sibi fere semper quadrantes) mutare modo prorsus arbitrario, non simplici permutatione similium litterarum Arabicarum.

\textit{c}) Quantitates fundamentales III, IV pendent a stellae situ in longitudine et latitudine; putaveram igitur eas omnes calculo erui posse ex sitibus Catalogi Albateniani reductis ad \Ln{25}aliquam epocharum 1191, 1211, 1251 etc. Dhū ’l-qarnayn. Frustra multum laboris mei impendi; nonnisi enim pro dimidia circiter parte stellarum quantitas IV aut exacte aut satis proxime elicitur e sitibus Catalogi reductis ad annum 1211 Dhū ’l-qarnayn. In reliquis stellis discrepantia saepe notabilis exstat, cuius causam ignoro. — Quantitas III autem \textit{semper} ab ea discordat quae ex Catalogo ad unicam quamlibet epocham reducto eruitur; et a Catalogo\Ln{30} etiam \textit{semper} I, II discrepant, sive quantitati III quadrent sive non. — Ergo tabula haec innititur \textit{duobus saltem ordinibus elementorum diversae originis}.

\textit{d}) Fortasse anno 1211 \Name{al-Battānī} instrumentis observavit declinationes harum stellarum, quantitatibusque ita captis columnas I, II, III tabulae supputavit. Cum autem ascensiones rectas\PrNote{2}{293}{Deficientibus tunc temporis horologiis nostris, non poterant directa observatione capi.} non haberet, ad IV computandam necessarias, columnam IV fortasse deducere voluit \Ln{35}a sitibus Catalogi reductis ad annum 1211; quod si ita esset, partim res antea expositae intelligerentur, sicut et delectus epochae 1211 pro 1191\PrNote{3}{293}{Hac etiam causa poterat seriorem epocham malle, quod huius tabulae quantitates, cum inaequalem variationem progressu temporis patiantur, post paucos annos ad computos caelestes non inserviunt.}. Sed cur hoc pro dimidia tantum parte stellarum fecerit, undeque pro altera dimidia parte numeros sumpserit nescio: sicut etiam causam discrepantiarum interdum inter III et I, II occurrentium (quas sub \textit{b} memoravi) non intelligo.

\Ln{40}Nec omnino potest suspicio auferri illam \textit{seriorem ac imperitam manum,} cuius vestigia alibi reperimus, numeros in archetypo huius tabulae depravatos aut omissos emendare aut \Nal{294}supplere voluisse auxilio elementorum aliorum librorum. Certum est hanc tabulam totam haud parva negligentia conditam esse. Errores supputationis certissime occurrunt, ut ad nr. 30, 34, 36, 40, 43, 47, 59, 67, 68, 70 adnotatum est. Numeri omnes stellae nr. 73 optime sibi quadrant; stella tamen nec in Catalogo nec in Caelo exsistit. Nonnullae falsum nomen habent, nr. 16, 43, \Ln{5}44, 70. Ex octo stellis Ursarum, duae (nr. 17, 18) declinationem maiorem 90° habent, quae tamen altitudini meridianae quadrat\PrNote{1}{294}{Sed forte amanuensium mendae.}; et in his octo stellis gradus culminationis fere omnes mendis crassis scatent, quae emendari nequeunt cum comparatio columnarum III, V, VI necessario desit. Addantur quae de inepto ordine et delectu stellarum p. 290 dictum est. — \textsc{Schiaparelli}.\textbf{]}

\Ln{10}\textit{Versio Hispanica} huius tabulae (cfr. p. 289 et 290, adn. 7) ad genuinum textum restituendum non inservit, cum omnibus fere mendis quibus codex Escurialensis scateat, iisque alias addat ex corruptela scripturae Arabicae ortas. Pauca notatu digna recensebo: nr. 7. — \textit{P} 63° 50′ ut receptum; \textit{B} 307° 45′, cuius minuta (45′ \AR{مه} pro 15′ \AR{ٮه} = \AR{يه}) emenda-
\LDisp{}{tionem confirmant.}

\noindent \Ln{15}nr. 10. — \textit{B} 89° 45′ ut receptum. nr. 16. — Nomen ut cod.: \textit{el pie de cantoryz} (sic). nr. 17. — Minuta \textit{h} 57′ \AR{نز} loco 17′ \AR{يز} codicis (ambo numeri incerti). nr. 18. — Minuta \textit{A} 14′ pro 24′ codicis (ambo incerti). nr. 21. — \textit{A} 168° 15′ \AR{قصح ٮه} pro 178° 35′ \AR{قعح له} (incerti). \Ln{20}nr. 22. — Gradus \textit{A} 178° pro codicis 168° (incerti). nr. 24. — Minuta \textit{A} 20′. nr. 25. — \textit{P} 116° 38′, optime coniecturam \Name{Schiaparelli} confirmans. nr. 32. — Nomen falsum: \textit{el buytre cayente} (« vultur cadens » id est \Gr{α} Lyrae). nr. 33. — Nomen falsum: \textit{la que es en la cabeça de cantoriz} (sic) « quae est in capite Centauri ». \Ln{25}nr. 36. — Minuta \textit{A} 18′ ut receptum. nr. 37. — Nomen falsum: \textit{el oio de la sierpe} « oculus serpentis »; interpres legit \AR{عين} « ocu-

« lum » pro \AR{عنق} « collo », confusio in scriptura maghrebina facilior quam in Arabica-
\LDisp{}{orientali (naskhī).}

\noindent nr. 38 et 39. — De nominibus vide p. 290, adn. 7. — In nr. 38 minuta \textit{P} 57′ ut receptum. \Ln{30}nr. 40. — Gradus \textit{B} recte 39° (in adnot. p. 182, nr. 40, pro 59′ et 39′ lege 59° et 39°). nr. 43. — Nomen ut cod.: \textit{la cabeça del podiente.} nr. 44. — Nomen ut cod.: \textit{Alhadip.} nr. 46. — Minuta \textit{h} recte 17′. nr. 49. — Gradus \textit{P} recte 58°. \Ln{35}nr. 50. — Minuta \textit{h} 14′ ut receptum. nr. 52. — Nomen falsum: \textit{la que es en la boca del ballestrero} « quae est in ore Sagittarii ». nr. 53. — Nomen contractum: \textit{la una de las dos tenebrosas.} — Minuta \textit{A} recte 14′. nr. 54. — Gradus \textit{B} recte 84°. nr. 56. — Minuta \textit{P} recte 11′. \Ln{40}nr. 58. — Minuta \textit{C} recte 33′. nr. 64. — Nomen ut cod.: \textit{la que es en son su pecho de la naue.} nr. 65. — Gradus \textit{A} recte 122°. nr. 69. — Gradus \Gr{δ} 56°. nr. 71. — Recte minuta \textit{B} 30′; gradus \textit{C} non leguntur.
\NHead{T32}{\Nal{295}\textit{Ad pag. 187.} — \textbf{Mediorum motuum incrementa ad revolutiones annorum} \textbf{supputandas.}}{Ad pag. 187. \9040\024 Mediorum motuum incrementa ad revolutiones annorum supputandas.}

Tabula memorata t. I, p. 129 (cap. LIII) et 148 (adp. E); non disiungenda a tabella sinistrae partis p. 188 huius II tomi.

\Ln{5}« Annorum integrorum » (\textit{sinūn tāmmah}) nomine non annos Romanos seu Iulianos calendarii designat, sed annos \textit{tropicos} qui, iuxta Albatenii observationes, 365\textsuperscript{\textit{d}} 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}} complectuntur. Nomen « Romanorum » inepta interpolatio mihi videtur.

Tabella p. 188 indicat angulum quem Sol motu diurno circa Terram absolvit anno tropico praeter 365 revolutiones diurnas integras, i. e. sphaerae revolutionem illis 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}} quibus annus\Ln{10} tropicus 365 dies integros excedit. Haec 5\textsuperscript{\textit{h}} 46\textsuperscript{\textit{m}} 24\textsuperscript{\textit{s}} in gradus (« tempora ascensionum ») conversa efficiunt 86° 36′ quae sub anno 1 scripta reperiuntur. Tabella igitur ad supputandam quantitatem motus diurni pro quocumque annorum tropicorum numero inservit.

Quid revolutiones annorum sint t. I, p. 304–05 exposui; tabularum usus satis auctor t. I, p. 148, declarat.

\Ln{15}Ultimi quinque Iovis numeri in codice et versione Hispanica (Vh.) falsi; amanuensis enim, post iustam quantitatem 212° 33′ scriptam, rursus 182° 11′ posuit (in 142° 15′ corruptum) et sequentes, duos ultimos numeros 334° 0′ et 4° 22′ omittens quia tabula non continebantur, sicut e sequenti conspectu patebit:
\begin{LBlock}{18.0mm}{68.7mm}
\DL{\hspace*{20.0mm}\makebox[75.20mm][l]{\hspace*{25.9mm}\smash{Numeri codicis et Vh.}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[17.66mm][l]{\hspace*{0mm}\smash{Numeri emendati}}}
\par\nointerlineskip\noindent\hspace*{20.0mm}\hspace{10.7mm}\hspace{5.6mm}\hspace{58.9mm}\hspace{3.0mm}\rule{.4pt}{1.55mm}\hspace{1.4mm}\hspace{12.06mm}\hspace{5.6mm}\par\nointerlineskip
\DL{\hspace*{20.0mm}\makebox[10.70mm][r]{182\rlap{°}}\makebox[5.60mm][r]{51\rlap{′}}\makebox[58.90mm][l]{\smash{\hspace*{1.9mm}(\AR{نا} pro \AR{يا} 11′)}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[12.06mm][r]{182\rlap{°}}\makebox[5.60mm][r]{11\rlap{′}}}
\par\nointerlineskip\noindent\hspace*{20.0mm}\hspace{10.7mm}\hspace{5.6mm}\hspace{58.9mm}\hspace{3.0mm}\rule{.4pt}{0.9mm}\hspace{1.4mm}\hspace{12.06mm}\hspace{5.6mm}\par\nointerlineskip
\DL{\hspace*{20.0mm}\makebox[10.70mm][r]{\smash{212}}\makebox[5.60mm][r]{\smash{33}}\makebox[58.90mm][l]{\smash{}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[12.06mm][r]{\smash{212}}\makebox[5.60mm][r]{\smash{33}}}
\par\nointerlineskip\noindent\hspace*{20.0mm}\hspace{10.7mm}\hspace{5.6mm}\hspace{58.9mm}\hspace{3.0mm}\rule{.4pt}{0.9mm}\hspace{1.4mm}\hspace{12.06mm}\hspace{5.6mm}\par\nointerlineskip
\DL{\hspace*{20.0mm}\makebox[10.70mm][r]{\smash{142}}\makebox[5.60mm][r]{\smash{15}}\makebox[58.90mm][l]{\smash{\hspace*{1.9mm}(\AR{قمب يه} pro \AR{قفب يا} 182° 11′)}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[12.06mm][r]{\smash{242}}\makebox[5.60mm][r]{\smash{55}}}
\par\nointerlineskip\noindent\hspace*{20.0mm}\hspace{10.7mm}\hspace{5.6mm}\hspace{58.9mm}\hspace{3.0mm}\rule{.4pt}{0.9mm}\hspace{1.4mm}\hspace{12.06mm}\hspace{5.6mm}\par\nointerlineskip
\DL{\hspace*{20.0mm}\makebox[10.70mm][r]{\smash{217}}\makebox[5.60mm][r]{\smash{33}}\makebox[58.90mm][l]{\smash{\hspace*{1.9mm}(\AR{رير} pro \AR{ريب} 212°; Vh. 214°)}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[12.06mm][r]{\smash{273}}\makebox[5.60mm][r]{\smash{17}}}
\par\nointerlineskip\noindent\hspace*{20.0mm}\hspace{10.7mm}\hspace{5.6mm}\hspace{58.9mm}\hspace{3.0mm}\rule{.4pt}{0.9mm}\hspace{1.4mm}\hspace{12.06mm}\hspace{5.6mm}\par\nointerlineskip
\DL{\hspace*{20.0mm}\makebox[10.70mm][r]{\smash{242}}\makebox[5.60mm][r]{\smash{55}}\makebox[58.90mm][l]{\smash{\hspace*{1.9mm}(Vh. 15′ seu \AR{يه} pro \AR{نه})}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[12.06mm][r]{\smash{303}}\makebox[5.60mm][r]{\smash{38}}}
\par\nointerlineskip\noindent\hspace*{20.0mm}\hspace{10.7mm}\hspace{5.6mm}\hspace{58.9mm}\hspace{3.0mm}\rule{.4pt}{0.9mm}\hspace{1.4mm}\hspace{12.06mm}\hspace{5.6mm}\par\nointerlineskip
\DL{\hspace*{20.0mm}\makebox[10.70mm][r]{\smash{273}}\makebox[5.60mm][r]{\smash{17}}\makebox[58.90mm][l]{\smash{\hspace*{1.9mm}(Vh. 40′ seu \AR{م} pro \AR{ٮر} = \AR{يز})}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[12.06mm][r]{\smash{334}}\makebox[5.60mm][r]{\smash{0}}}
\par\nointerlineskip\noindent\hspace*{20.0mm}\hspace{10.7mm}\hspace{5.6mm}\hspace{58.9mm}\hspace{3.0mm}\rule{.4pt}{0.9mm}\hspace{1.4mm}\hspace{12.06mm}\hspace{5.6mm}\par\nointerlineskip
\DL{\hspace*{20.0mm}\makebox[10.70mm][r]{\smash{63}}\makebox[5.60mm][r]{\smash{38}}\makebox[58.90mm][l]{\smash{\hspace*{1.9mm}(\AR{صج} pro \AR{سج} 303°)}}\hspace{3.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.4mm}\makebox[12.06mm][r]{\smash{4}}\makebox[5.60mm][r]{\smash{22}}}
\end{LBlock}
\NHead{T33}{\textit{Ad pag. 188.} — \textbf{Altitudines et directiones horarum.}}{Ad pag. 188. \9040\024 Altitudines et directiones horarum.}

De tabella quae sinistram partem occupat egi in adnot. ad paginam precedentem; restat ut de duabus tabellis partis dexterae dicam, quae t. I, p. 138, cap. LVI (et cfr. I, 135, adn. 1) \Ln{30}memorantur.

Ridicule inscriptio communis ambarum tabellarum ita in cod. depravata: \AR{جداول ساعات تحاويل هذه السنين} « Tabulae horarum revolutionum horum annorum »; deest versioni Hispanicae, quae nonnisi inferiorem tabellam exhibet.

Inserviunt ambae ad binas extremitates linearum horariarum delineandas in sciotherico \Ln{35}horizontali, scilicet ad supputandum punctum M punctumque L cuiusque horae \textit{temporalis} iuxta figuram t. I, p. 137; quae puncta determinantur longitudine umbrae gnomonis et azimuth umbrae tunc temporis cum singulae horae \textit{temporales} I, II, III ..... XII in diebus solstitii hiemalis aut solstitii aestivi incipiunt. Primo igitur oportet pro utroque solstitio arcum semidiurnum Solis, cuius sexta pars horam temporalem conficit, supputare, et angulos horarios respondentes\Ln{40} singulis horis (ab ortu ad occasum Solis) elicere.
\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.6pt,line join=round,line cap=round,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (-25,-30);
\coordinate (Z) at (107,87);
\coordinate (S) at (42,274);
\coordinate (P) at (590,301);
\draw plot[smooth] coordinates {(Z) (100,100) (90,120) (80,140) (72,160) (64,180) (58,200) (52,220) (47,240) (44,260) (S)};
\draw plot[smooth] coordinates {(Z) (120,86) (160,84) (200,84) (240,88) (280,96) (320,106) (360,120) (400,138) (440,160)
  (480,186) (520,220) (560,261) (P) (604,320) (616,340) (626,360) (637,388)};
\draw plot[smooth] coordinates {(S) (60,272) (80,265) (100,260) (140,252) (180,244) (220,240) (260,238) (300,238) (340,240)
  (380,244) (420,250) (460,258) (500,270) (540,282) (560,290) (P)};
\draw[line width=0.9pt] (S) circle[radius=18.5];
\fill (538,258) circle[radius=3];
\node at (102,52) {Z};
\node at (124,128) {\Gr{μ}};
\node at (26,158) {q};
\node at (367,92) {c};
\node at (77,236) {\Gr{ν}};
\node at (322,272) {b};
\node at (505,246) {\Gr{θ}};
\node at (630,285) {P};
\node at (22,323) {S};
\end{tikzpicture}}

\Nal{296}\textbf{[}Quovis temporis momento longitudo umbrae aequatur longitudini gnomonis multiplicatae in tangentem distantiae zenithalis Solis; azimuth vel directio umbrae, scilicet angulus hac umbra et meridiano interceptus, idem est quod azimuth Solis. Tabellae hae Albatenii exhibent complementa distantiae zenithalis et azimuth Solis ad 90°, ergo \textit{altitudinem} Solis et \textit{amplitudinem\Ln{5} ortivam} vel \textit{occiduam}. Problema hoc est: Datis angulo horario Solis (una, duobus, tribus ..... horis temporalibus), distantia zenith a polo (54° 0′ pro ar-Raqqah), atque Solis distantia a polo in utroque solstitio (66° 25′ aestivo, 113° 35′ hiemali pro ar-Raqqah), \textit{azimuth} et \textit{distantiam zenithalem} Solis reperire. Problema \Name{al-Battānī} t. I resolvit; sed formulae ad \Ln{10}logarithmicam supputationem aptiores deducuntur auxilio analogiis Neperianis. Sit P polus, Z zenith, S Sol, \Gr{θ} angulus horarius ZPS, \Gr{μ} azimuth Solis (in Z), \Gr{ν} angulus parallacticus Solis (in S). Tempore solstitii \textit{aestivi} est \textit{b} = 66° 25′, \textit{c} = 54° 0′ pro ar-Raqqah; analogiae Neperianae praebent
\LDisp{}{tang $\qfrac{1}{2}$(\Gr{μ} + \Gr{ν}) = cotg $\qfrac{1}{2}$ \Gr{θ} $\dfrac{\text{cos $\qfrac{1}{2}$(66° 25′ — 54° 0′)}}{\text{cos $\qfrac{1}{2}$(66° 25′ + 54° 0′)}}$}
\LDisp{}{tang $\qfrac{1}{2}$(\Gr{μ} — \Gr{ν}) = cotg $\qfrac{1}{2}$ \Gr{θ} $\dfrac{\text{sin $\qfrac{1}{2}$(66° 25′ — 54° 0′)}}{\text{sin $\qfrac{1}{2}$(66° 25′ + 54° 0′)}}$,}

\noindent \Ln{15}ubi factores fractionales pro omnibus angulis horariis aequales sunt. Statim inde colliguntur:
\LDisp{}{\textit{x} = $\qfrac{1}{2}$(\Gr{μ} + \Gr{ν}), \textit{y} = $\qfrac{1}{2}$(\Gr{μ} — \Gr{ν}), \Gr{μ} = \textit{x} + \textit{y}, \Gr{ν} = \textit{x} — \textit{y}.}

\noindent Noto igitur \textit{azimuth} \Gr{μ}, ex proportione $\smash{\dfrac{\text{sin \textit{q}}}{\text{sin \textit{b}}}=\dfrac{\text{sin \Gr{θ}}}{\text{sin \Gr{μ}}}}$ facile elicitur \textit{distantia zenithalis q} \Ln{20}quaesita. — Tempore solstitii hiemalis pro 90° — \Gr{ε} = 66° 25′ erit 90° + \Gr{ε} = 113° 35′ adhibendum.

His cognitis, pro utroque solstitio poterunt in plano horizontali sciotherici puncta L et M cuiusque horae temporalis signari, per azimuth \Gr{μ} et longitudinem umbrae (= long. gnomonis × tang \textit{q}). Lineā rectā coniunctis punctis L et M pertinentibus ad eandem horam, prodibit tota \Ln{25}linea horaria, quae \textit{proxime} indicabit horam illam toto anni tempore. Vera linea horaria horarum temporalium non recta sed aliquantulum curva est, et nonnisi diebus aequinoctiorum solstitiorumque coincidit cum recta nuper descripta. Error potest aliquot minuta attingere, quae tamen veteres pauci fecisse videntur. Sola linea horaria meridiei etiam horis temporalibus recta est. — \textsc{Schiaparelli}.\textbf{]}

\Ln{30}Hac ratione \Name{Schiaparelli} numeros codicis ad veram lectionem reduxit, qui in inferiore tabella adeo a veritate abhorrebant ut ab aliena manu ex aliis elementis suppleti censendi essent. Tabellam directionum seu amplitudinum ad Albatenii mentem condidit etiam \Name{Delambre}, \textit{Histoire de l’astron. du moyen âge}, p. 60, cuius numeri ad amussim numeris Schiaparelli quadrant. Codex et versio Hispanica (Vh.) has quantitates praebebant:
\begin{LBlock}{30.7mm}{68.7mm}
\DL{\mbox{}\rlap{\hspace*{52.60mm}\smash{\makebox[0pt][c]{\textbf{Cancri}}}}\rlap{\hspace*{94.80mm}\smash{\makebox[0pt][c]{\textbf{Capricorni.}}}}}
\DL{\mbox{}\rlap{\hspace*{41.00mm}\smash{\llap{19}\rlap{°}}}\rlap{\hspace*{46.70mm}\smash{\llap{36}\rlap{′}}}\rlap{\hspace*{52.30mm}\smash{\llap{32}\rlap{″}}}\rlap{\hspace*{83.00mm}\smash{\llap{36}\rlap{°}}}\rlap{\hspace*{88.80mm}\smash{\llap{35}\rlap{′}}}\rlap{\hspace*{94.40mm}\smash{\llap{24}\rlap{″}}}\rlap{\hspace*{98.70mm}\smash{\rlap{(Vh. 37°)}}}}
\DL{\mbox{}\rlap{\hspace*{41.00mm}\smash{\llap{10}}}\rlap{\hspace*{46.70mm}\smash{\llap{5}}}\rlap{\hspace*{52.30mm}\smash{\llap{11}}}\rlap{\hspace*{83.00mm}\smash{\llap{46}}}\rlap{\hspace*{88.80mm}\smash{\llap{28}}}\rlap{\hspace*{94.40mm}\smash{\llap{35}}}}
\DL{\mbox{}\rlap{\hspace*{41.00mm}\smash{\llap{1}}}\rlap{\hspace*{46.70mm}\smash{\llap{18}}}\rlap{\hspace*{52.30mm}\smash{\llap{35}}}\rlap{\hspace*{54.20mm}\smash{\rlap{(Vh. 38′)}}}\rlap{\hspace*{83.00mm}\smash{\llap{54}}}\rlap{\hspace*{88.80mm}\smash{\llap{3}}}\rlap{\hspace*{94.40mm}\smash{\llap{50}}}}
\DL{\mbox{}\rlap{\hspace*{41.00mm}\smash{\llap{11}}}\rlap{\hspace*{46.70mm}\smash{\llap{21}}}\rlap{\hspace*{52.30mm}\smash{\llap{31}}}\rlap{\hspace*{83.00mm}\smash{\llap{65}}}\rlap{\hspace*{88.80mm}\smash{\llap{29}}}\rlap{\hspace*{94.40mm}\smash{\llap{57}}}}
\DL{\mbox{}\rlap{\hspace*{41.00mm}\smash{\llap{32}}}\rlap{\hspace*{46.70mm}\smash{\llap{58}}}\rlap{\hspace*{52.30mm}\smash{\llap{30}}}\rlap{\hspace*{54.20mm}\smash{\rlap{(Vh. 35″)}}}\rlap{\hspace*{83.00mm}\smash{\llap{77}}}\rlap{\hspace*{88.80mm}\smash{\llap{24}}}\rlap{\hspace*{94.40mm}\smash{\llap{57}}}}
\DL{\mbox{}\rlap{\hspace*{41.00mm}\smash{\llap{79}}}\rlap{\hspace*{46.70mm}\smash{\llap{36}}}\rlap{\hspace*{52.30mm}\smash{\llap{4}}}\rlap{\hspace*{83.00mm}\smash{\llap{85}}}\rlap{\hspace*{88.80mm}\smash{\llap{1}}}\rlap{\hspace*{94.40mm}\smash{\llap{0}}}}
\end{LBlock}

\noindent Nec codex nec Vh. plagas indicant harum directionum, quas, uncis inclusas, addendas putavimus.
\LFig{
}
\NHead{T33b}{\Nal{297}TABULAE SPURIAE}{TABULAE SPURIAE}
\LRule
\LMark{\ArHid{244}\Nal{299}}
\begin{LBlock}{0.0mm}{0.0mm}
\par\noindent\rule{\linewidth}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\rule{\linewidth}{.4pt}\par
\end{LBlock}
\LCenter{Fol. 197,r.}

Circulus hic complectitur dominos terminorum duodecim signorum, dominos eorum triplicitatum die et nocte\PrNote{1}{299}{Cod. « nocte et die ».}, dominos facierum\PrNote{2}{299}{Cod. « signorum ».}, dominos domiciliorum, et dominos exaltationum, si Deus vult.
\LFig{%
}

\Ln{5}Primus circulus \textit{terminis} [inservit]; qui eum sequitur \textit{triplicitatibus}; qui ambos sequitur \textit{faciebus}; qui tres illos sequitur \textit{domiciliis}\PrNote{3}{299}{Cod. « exaltationi ».}; qui omnes eos sequitur, ac intimus est, \textit{exaltationibus}\PrNote{4}{299}{Cod. « domiciliis ». Emendationes figurae illatas in commentario recensebo.}. Nec est [imago haec] ex archetypo.
\LCenter{\Nal{300}f. 240,v.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 2.434mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent%
\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{0}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-2.7pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-2.7pt}{al-muḥarram}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-2.7pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{10}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{20}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-0.7pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-0.7pt}{ṣafar}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-0.7pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{30}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{40}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{1.6pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{1.6pt}{rabī‘ I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{1.6pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{50}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{60}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{3.6pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{3.6pt}{rabī‘ II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{3.6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{70}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{80}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{5.6pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{5.6pt}{ǵumādà I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{5.6pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{90}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{100}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{7.7pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{7.7pt}{ǵumādà II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{7.7pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{110}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-7.2pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-7.2pt}{raǵab}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-7.2pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{120}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{130}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-5.3pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-5.3pt}{sha‘bān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-5.3pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{140}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{150}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-2.9pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-2.9pt}{ramaḍān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-2.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{160}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{170}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-0.7pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-0.7pt}{shawwāl}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-0.7pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{180}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{190}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{1.6pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{1.6pt}{dhū ’l-qa‘dah}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{1.6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{200}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{210}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{3.5pt}{29 et $\qfrac{11}{30}$}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{3.5pt}{dhū ’l-ḥiǵǵah}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{3.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.48mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.48mm}{1.2pt}\par
\end{LBlock}
\LCenter{\Nal{301}f. 241,r.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 2.074mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.828,-62.271);
\fill (0.000,0.000) rectangle (149.828,-0.422);
\fill (0.000,-0.773) rectangle (149.828,-0.914);
\fill (0.000,0.000) rectangle (0.141,-62.271);
\fill (0.562,0.000) rectangle (0.703,-62.271);
\fill (149.125,0.000) rectangle (149.265,-62.271);
\fill (149.687,0.000) rectangle (149.828,-62.271);
\fill (76.238,-0.914) rectangle (76.378,-62.271);
\fill (76.800,-0.914) rectangle (76.941,-62.271);
\fill (0.000,-61.814) rectangle (149.828,-62.271);
\fill (0.703,-24.899) rectangle (76.238,-25.040);
\fill (0.703,-47.463) rectangle (46.216,-47.603);
\fill (15.103,-47.463) rectangle (15.244,-61.814);
\fill (23.484,-24.899) rectangle (23.835,-61.814);
\fill (38.065,-47.463) rectangle (38.206,-61.814);
\fill (46.216,-24.899) rectangle (46.567,-61.814);
\fill (69.747,-24.899) rectangle (69.888,-61.814);
\fill (76.941,-25.322) rectangle (149.125,-25.463);
\fill (76.941,-44.104) rectangle (149.125,-44.245);
\fill (109.421,-44.104) rectangle (109.561,-61.814);
\fill (115.281,-44.104) rectangle (115.422,-61.814);
\fill (120.932,-44.104) rectangle (121.072,-61.814);
\fill (126.372,-44.104) rectangle (126.513,-61.814);
\fill (132.153,-44.104) rectangle (132.293,-61.814);
\fill (137.933,-44.104) rectangle (138.074,-61.814);
\fill (143.454,-44.104) rectangle (143.595,-61.814);
\node[anchor=center] at (38.954,-10.548) {\fontsize{13.4}{16.1}\selectfont \AR{جدول علامات العرب}};
\node[anchor=base] at (38.657,-19.050) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula signorum Arabum.};
\node[anchor=center] at (12.354,-34.805) {\fontsize{10.6}{12.7}\selectfont \AR{المبسوطة}};
\node[anchor=base] at (12.121,-40.379) {\fontsize{10.0}{12.0}\selectfont [Anni] collecti.};
\node[anchor=center] at (34.988,-34.911) {\fontsize{10.6}{12.7}\selectfont \AR{المجموعة}};
\node[anchor=base] at (35.179,-40.464) {\fontsize{10.0}{12.0}\selectfont [Anni] singuli.};
\node[anchor=center] at (8.163,-51.823) {\fontsize{10.1}{12.1}\selectfont \AR{عدد}};
\node[anchor=base] at (8.029,-56.903) {\fontsize{7.4}{8.9}\selectfont Numerus};
\node[anchor=base] at (8.227,-59.161) {\fontsize{7.4}{8.9}\selectfont [annorum].};
\node[anchor=center] at (31.051,-51.823) {\fontsize{10.1}{12.1}\selectfont \AR{عدد}};
\node[anchor=base] at (30.797,-56.903) {\fontsize{7.4}{8.9}\selectfont Numerus};
\node[anchor=base] at (30.734,-59.161) {\fontsize{7.4}{8.9}\selectfont [annorum].};
\node[anchor=center,rotate=90] at (18.147,-54.804) {\fontsize{9.2}{11.0}\selectfont \AR{علامات}};
\node[anchor=center,rotate=90] at (22.112,-54.892) {\fontsize{7.8}{9.4}\selectfont Signa.};
\node[anchor=center,rotate=90] at (40.795,-54.804) {\fontsize{9.2}{11.0}\selectfont \AR{علامات}};
\node[anchor=center,rotate=90] at (44.824,-54.892) {\fontsize{7.8}{9.4}\selectfont Signa.};
\node[anchor=center] at (57.714,-41.938) {\fontsize{10.5}{12.6}\selectfont \AR{الشهور}};
\node[anchor=base] at (57.968,-47.519) {\fontsize{9.3}{11.2}\selectfont Menses.};
\node[anchor=center,rotate=90] at (72.820,-43.646) {\fontsize{9.9}{11.9}\selectfont \AR{علامات} Signa.};
\node[anchor=center] at (113.249,-10.717) {\fontsize{13.4}{16.1}\selectfont \AR{جدول علامات الفرس}};
\node[anchor=base] at (113.143,-19.509) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula signorum Persarum.};
\node[anchor=center] at (113.249,-33.408) {\fontsize{11.1}{13.3}\selectfont \AR{من زيج مسلمة}};
\node[anchor=base] at (113.333,-38.594) {\fontsize{9.8}{11.8}\selectfont Ex opere astronomico Maslamae.};
\node[anchor=center] at (93.310,-49.586) {\fontsize{10.1}{12.1}\selectfont \AR{اسماء الشهور الفارسية}};
\node[anchor=base] at (93.119,-55.210) {\fontsize{9.5}{11.4}\selectfont Nomina mensium};
\node[anchor=base] at (93.331,-58.279) {\fontsize{9.5}{11.4}\selectfont Persicorum.};
\node[anchor=base] at (112.421,-54.398) {\fontsize{10.1}{12.1}\selectfont 1};
\node[anchor=base] at (118.177,-54.398) {\fontsize{10.1}{12.1}\selectfont 2};
\node[anchor=base] at (123.722,-54.398) {\fontsize{10.1}{12.1}\selectfont 3};
\node[anchor=base] at (129.333,-54.398) {\fontsize{10.1}{12.1}\selectfont 4};
\node[anchor=base] at (135.113,-54.398) {\fontsize{10.1}{12.1}\selectfont 5};
\node[anchor=base] at (140.764,-54.398) {\fontsize{10.1}{12.1}\selectfont 6};
\node[anchor=base] at (146.360,-54.398) {\fontsize{10.1}{12.1}\selectfont 7};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.866mm}\hspace{1.2pt}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{3.866mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{3.866mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{1.2pt}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{1.2pt}\rule{.4pt}{3.866mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{30}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{60}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{0.4pt}{al-muḥarram}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{0.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{0.4pt}{farwardīn-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{0.4pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{0.4pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{0.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{0.4pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{0.4pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{0.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{0.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{90}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{120}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-5.9pt}{ṣafar}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-5.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{-5.9pt}{ardibihisht-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-5.9pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-5.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-5.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-5.9pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-5.9pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-5.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-5.9pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{150}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{180}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{210}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{1.8pt}{rabī‘ I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{1.8pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{1.8pt}{khurdādh-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{1.8pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{1.8pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{1.8pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{1.8pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{1.8pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{1.8pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{1.8pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{240}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{8}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{270}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{9}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-4.5pt}{rabī‘ II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-4.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{-4.5pt}{tīr-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-4.5pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-4.5pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-4.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-4.5pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-4.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-4.5pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-4.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{300}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{330}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{11}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{360}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{12}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{2.9pt}{ǵumādà I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{2.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{2.9pt}{murdādh-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{2.9pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{2.9pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{2.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{2.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{2.9pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{2.9pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{2.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{390}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{13}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{420}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{14}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-3.4pt}{ǵumādà II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-3.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{-3.4pt}{shahrīwar-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-3.4pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-3.4pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-3.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-3.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-3.4pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-3.4pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-3.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{450}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{480}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{510}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{17}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{3.9pt}{raǵab}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{3.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{3.9pt}{mihr-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{3.9pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{3.9pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{3.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{3.9pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{3.9pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{3.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{3.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{540}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{18}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{570}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{19}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-2.4pt}{sha‘bān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-2.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{-2.4pt}{ābān-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-2.4pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-2.4pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-2.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-2.4pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-2.4pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-2.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-2.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{600}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{630}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{21}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{660}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{22}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{4.6pt}{ramaḍān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{4.6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{4.6pt}{ādhar-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{4.6pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{4.6pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{4.6pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{4.6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{4.6pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{4.6pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{4.6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{690}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{23}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{720}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{24}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-1.5pt}{shawwāl}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-1.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{-1.5pt}{day-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-1.5pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-1.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-1.5pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-1.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-1.5pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-1.5pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-1.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{750}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{25}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{780}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{26}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{810}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{27}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{6pt}{dhū ’l-qa‘dah}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{6pt}{bahman-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{6pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{6pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{6pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{6pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{6pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{840}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{28}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{870}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{29}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-0.5pt}{dhū ’l-ḥiǵǵah}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-0.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{2.61mm}\smash{\raisebox{-0.5pt}{isfandārmadh-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-0.5pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-0.5pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-0.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-0.5pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-0.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-0.5pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-0.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{900}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{2.61mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.08mm}\hspace{1.2pt}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{4.08mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{4.08mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{1.2pt}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{1.2pt}\rule{.4pt}{4.08mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.83mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.83mm}{1.2pt}\par
\end{LBlock}
\LCenter{\Nal{302}f. 241,v.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 1.15mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.945,-60.189);
\fill (0.000,0.000) rectangle (149.945,-0.422);
\fill (0.000,-0.773) rectangle (149.945,-0.914);
\fill (0.000,0.000) rectangle (0.141,-60.189);
\fill (0.562,0.000) rectangle (0.703,-60.189);
\fill (149.242,0.000) rectangle (149.382,-60.189);
\fill (149.804,0.000) rectangle (149.945,-60.189);
\fill (0.000,-22.818) rectangle (149.945,-22.958);
\fill (0.000,-59.732) rectangle (149.945,-60.189);
\fill (10.263,-22.958) rectangle (10.404,-59.732);
\fill (18.684,-22.958) rectangle (18.824,-59.732);
\fill (27.064,-22.958) rectangle (27.205,-59.732);
\fill (35.365,-22.958) rectangle (35.505,-59.732);
\fill (47.595,-22.958) rectangle (47.736,-59.732);
\fill (55.956,-22.958) rectangle (56.096,-59.732);
\fill (64.356,-22.958) rectangle (64.497,-59.732);
\fill (72.767,-22.958) rectangle (72.908,-59.732);
\fill (81.108,-22.958) rectangle (81.248,-59.732);
\fill (89.528,-22.958) rectangle (89.669,-59.732);
\fill (97.759,-22.958) rectangle (97.899,-59.732);
\fill (106.249,-22.958) rectangle (106.390,-59.732);
\fill (114.230,-22.958) rectangle (114.371,-59.732);
\fill (122.231,-22.958) rectangle (122.371,-59.732);
\fill (10.404,-36.562) rectangle (18.684,-36.702);
\fill (18.824,-36.562) rectangle (27.064,-36.702);
\fill (27.205,-36.562) rectangle (35.365,-36.702);
\fill (47.736,-36.562) rectangle (55.956,-36.702);
\fill (56.096,-36.562) rectangle (64.356,-36.702);
\fill (64.497,-36.562) rectangle (72.767,-36.702);
\fill (72.908,-36.562) rectangle (81.108,-36.702);
\fill (81.248,-36.562) rectangle (89.528,-36.702);
\fill (89.669,-36.562) rectangle (97.759,-36.702);
\fill (97.899,-36.562) rectangle (106.249,-36.702);
\fill (106.390,-36.562) rectangle (114.230,-36.702);
\fill (114.371,-36.562) rectangle (122.231,-36.702);
\node[anchor=center] at (74.690,-8.220) {\fontsize{13.6}{16.3}\selectfont \AR{جدول علامات السريان على ان الكبس في دجنبر وهو مذهب الروم}};
\node[anchor=base] at (74.881,-15.706) {\fontsize{12.5}{15.0}\selectfont\bfseries Tabula signorum Syrorum, intercalatione mense Decembri posita};
\node[anchor=base] at (74.415,-19.445) {\fontsize{12.5}{15.0}\selectfont\bfseries secundum methodum Romanorum.};
\node[anchor=center,rotate=90] at (3.761,-41.508) {\fontsize{9.8}{11.8}\selectfont \AR{سطر العدد}};
\node[anchor=center,rotate=90] at (8.262,-41.303) {\fontsize{9.55}{11.5}\selectfont Numerus annorum.};
\node[anchor=center,rotate=90] at (39.215,-41.621) {\fontsize{9.8}{11.8}\selectfont \AR{سطر الكبس}};
\node[anchor=center,rotate=90] at (44.147,-41.324) {\fontsize{9.55}{11.5}\selectfont Columna intercalationis.};
\node[anchor=center,rotate=90] at (14.259,-30.360) {\fontsize{9.6}{11.5}\selectfont 31 dies};
\node[anchor=center,rotate=90] at (13.243,-48.302) {\fontsize{11.0}{13.2}\selectfont \AR{اكتوبر}};
\node[anchor=center,rotate=90] at (17.011,-48.281) {\fontsize{7.4}{8.9}\selectfont\bfseries October.};
\node[anchor=center,rotate=90] at (22.535,-30.191) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (22.154,-48.387) {\fontsize{11.0}{13.2}\selectfont \AR{نونبر}};
\node[anchor=center,rotate=90] at (25.266,-48.345) {\fontsize{7.4}{8.9}\selectfont\bfseries November.};
\node[anchor=center,rotate=90] at (30.826,-30.339) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (30.445,-48.704) {\fontsize{11.0}{13.2}\selectfont \AR{دجنبر}};
\node[anchor=center,rotate=90] at (33.535,-48.345) {\fontsize{7.4}{8.9}\selectfont\bfseries December.};
\node[anchor=center,rotate=90] at (51.209,-30.402) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (51.061,-48.662) {\fontsize{11.0}{13.2}\selectfont \AR{ينير}};
\node[anchor=center,rotate=90] at (53.982,-48.493) {\fontsize{7.4}{8.9}\selectfont\bfseries Ianuarius.};
\node[anchor=center,rotate=90] at (59.563,-30.177) {\fontsize{9.6}{11.5}\selectfont 28};
\node[anchor=center,rotate=90] at (59.274,-48.345) {\fontsize{11.0}{13.2}\selectfont \AR{فبرير}};
\node[anchor=center,rotate=90] at (62.258,-48.620) {\fontsize{7.4}{8.9}\selectfont\bfseries Februarius.};
\node[anchor=center,rotate=90] at (67.882,-30.297) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (67.035,-48.514) {\fontsize{11.0}{13.2}\selectfont \AR{مارس}};
\node[anchor=center,rotate=90] at (70.612,-48.387) {\fontsize{7.4}{8.9}\selectfont\bfseries Martius.};
\node[anchor=center,rotate=90] at (76.221,-30.212) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (75.586,-48.577) {\fontsize{11.0}{13.2}\selectfont \AR{ابريل}};
\node[anchor=center,rotate=90] at (79.227,-48.302) {\fontsize{7.4}{8.9}\selectfont\bfseries Aprilis.};
\node[anchor=center,rotate=90] at (84.596,-30.339) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (83.411,-48.345) {\fontsize{11.0}{13.2}\selectfont \AR{مايه}};
\node[anchor=center,rotate=90] at (87.327,-48.239) {\fontsize{7.4}{8.9}\selectfont\bfseries Maius.};
\node[anchor=center,rotate=90] at (92.943,-30.233) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (92.837,-48.324) {\fontsize{11.0}{13.2}\selectfont \AR{يونيه}};
\node[anchor=center,rotate=90] at (95.673,-48.450) {\fontsize{7.4}{8.9}\selectfont\bfseries Iunius.};
\node[anchor=center,rotate=90] at (101.268,-30.445) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (100.605,-48.366) {\fontsize{11.0}{13.2}\selectfont \AR{يليه}};
\node[anchor=center,rotate=90] at (103.978,-48.641) {\fontsize{7.4}{8.9}\selectfont\bfseries Iulius.};
\node[anchor=center,rotate=90] at (109.566,-30.402) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (108.613,-48.281) {\fontsize{11.0}{13.2}\selectfont \AR{اغشت}};
\node[anchor=center,rotate=90] at (112.593,-48.324) {\fontsize{7.4}{8.9}\selectfont\bfseries Augustus.};
\node[anchor=center,rotate=90] at (117.919,-30.297) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (117.009,-48.599) {\fontsize{11.0}{13.2}\selectfont \AR{شتنبر}};
\node[anchor=center,rotate=90] at (120.883,-48.345) {\fontsize{7.4}{8.9}\selectfont\bfseries September.};
\node[anchor=center] at (135.135,-35.899) {\fontsize{10.2}{12.2}\selectfont \AR{سطري المطرّح كح كح}};
\node[anchor=base west] at (122.908,-40.965) {\fontsize{9.1}{10.9}\selectfont\bfseries Columnae};
\node[anchor=base west] at (138.853,-40.965) {\fontsize{9.1}{10.9}\selectfont\bfseries [nume-};
\node[anchor=base west] at (125.137,-44.034) {\fontsize{9.1}{10.9}\selectfont\bfseries rorum]};
\node[anchor=base west] at (138.853,-44.034) {\fontsize{9.1}{10.9}\selectfont\bfseries subtra-};
\node[anchor=base west] at (125.137,-47.068) {\fontsize{9.1}{10.9}\selectfont\bfseries hendorum,};
\node[anchor=base west] at (142.988,-47.068) {\fontsize{9.1}{10.9}\selectfont\bfseries [qu};
\node[anchor=base west] at (125.137,-50.101) {\fontsize{9.1}{10.9}\selectfont\bfseries sunt]};
\node[anchor=base west] at (133.124,-50.101) {\fontsize{9.1}{10.9}\selectfont\bfseries multipli};
\node[anchor=base west] at (144.597,-50.101) {\fontsize{9.1}{10.9}\selectfont\bfseries 28};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.297mm}\hspace{1.2pt}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{1.2pt}\rule{.4pt}{4.297mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{1}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{28}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{840}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{2}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{56}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{868}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{3}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{Bisext.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{84}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{896}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{4}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{112}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{924}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.26mm}\hspace{1.2pt}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{1.2pt}\rule{.4pt}{2.26mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{5}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{140}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{952}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{6}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{168}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{980}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{7}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{196}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1008}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{8}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{224}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1036}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.22mm}\hspace{1.2pt}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{1.2pt}\rule{.4pt}{2.22mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{9}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{252}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1064}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{10}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{280}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1092}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{11}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{308}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1120}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{12}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{336}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1148}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{13}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{364}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1176}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{14}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{392}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1204}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{15}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{420}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1232}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{16}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{448}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1260}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{17}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{476}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1288}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{18}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{504}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1316}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{19}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{532}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1344}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{20}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{560}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1372}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{21}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{588}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1400}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{22}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{616}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1428}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{23}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{644}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1456}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{24}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{672}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1484}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.87mm}\hspace{1.2pt}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{1.2pt}\rule{.4pt}{1.87mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{25}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{700}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1512}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{26}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{728}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1540}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{27}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{756}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1568}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{28}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{784}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1596}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{812}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1624}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\vspace{-0.735mm}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.94mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.94mm}{1.2pt}\par
\end{LBlock}
\LCenter{\Nal{303}f. 242,r.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 2.73mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.223,-58.200);
\fill (0.000,0.000) rectangle (149.223,-0.422);
\fill (0.000,-0.773) rectangle (149.223,-0.914);
\fill (0.000,0.000) rectangle (0.141,-58.200);
\fill (0.562,0.000) rectangle (0.703,-58.200);
\fill (148.521,0.000) rectangle (148.661,-58.200);
\fill (149.083,0.000) rectangle (149.223,-58.200);
\fill (0.000,-29.803) rectangle (149.223,-29.943);
\fill (0.000,-57.743) rectangle (149.223,-58.200);
\fill (12.973,-48.810) rectangle (136.361,-48.951);
\fill (12.973,-29.943) rectangle (13.114,-57.743);
\fill (23.104,-29.943) rectangle (23.244,-57.743);
\fill (33.224,-29.943) rectangle (33.365,-57.743);
\fill (43.515,-29.943) rectangle (43.655,-57.743);
\fill (53.845,-29.943) rectangle (53.986,-57.743);
\fill (64.296,-29.943) rectangle (64.436,-57.743);
\fill (74.496,-29.943) rectangle (74.637,-57.743);
\fill (84.707,-29.943) rectangle (84.848,-57.743);
\fill (94.988,-29.943) rectangle (95.128,-57.743);
\fill (105.358,-29.943) rectangle (105.499,-57.743);
\fill (115.669,-29.943) rectangle (115.809,-57.743);
\fill (125.869,-29.943) rectangle (126.010,-57.743);
\fill (136.220,-29.943) rectangle (136.361,-57.743);
\node[anchor=center] at (74.323,-10.767) {\fontsize{13.3}{16.0}\selectfont \AR{جدول لمعرفة رؤس سني القبط ورؤس شهورهم والكبس في اخر السنة}};
\node[anchor=base] at (74.196,-19.043) {\fontsize{12.8}{15.4}\selectfont\bfseries Tabula ad cognoscenda initia annorum et mensium Coptorum;};
\node[anchor=base] at (74.471,-22.853) {\fontsize{12.8}{15.4}\selectfont\bfseries et est intercalatio in fine anni.};
\node[anchor=center,rotate=90] at (4.847,-44.323) {\fontsize{10.2}{12.2}\selectfont \AR{سطر العدد}};
\node[anchor=center,rotate=90] at (9.631,-43.984) {\fontsize{9.7}{11.6}\selectfont Numeri [annorum].};
\node[anchor=center,rotate=90] at (16.009,-39.772) {\fontsize{10.5}{12.6}\selectfont \AR{توت}};
\node[anchor=center,rotate=90] at (20.306,-39.772) {\fontsize{9.55}{11.5}\selectfont Tūt.};
\node[anchor=base] at (18.109,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (26.042,-39.610) {\fontsize{10.5}{12.6}\selectfont \AR{بابه}};
\node[anchor=center,rotate=90] at (30.508,-39.328) {\fontsize{9.55}{11.5}\selectfont Bābah.};
\node[anchor=base] at (28.234,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (36.788,-39.624) {\fontsize{10.5}{12.6}\selectfont \AR{هتور}};
\node[anchor=center,rotate=90] at (40.788,-39.349) {\fontsize{9.55}{11.5}\selectfont Hatūr.};
\node[anchor=base] at (38.440,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (46.214,-38.756) {\fontsize{10.5}{12.6}\selectfont \AR{كيهك}};
\node[anchor=center,rotate=90] at (51.696,-39.518) {\fontsize{9.55}{11.5}\selectfont Kiyahk.};
\node[anchor=base] at (48.750,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (56.818,-39.116) {\fontsize{10.5}{12.6}\selectfont \AR{طوبه}};
\node[anchor=center,rotate=90] at (61.581,-39.328) {\fontsize{9.55}{11.5}\selectfont Ṭūbah.};
\node[anchor=base] at (59.141,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (66.816,-39.603) {\fontsize{10.5}{12.6}\selectfont \AR{امشير}};
\node[anchor=center,rotate=90] at (71.515,-39.412) {\fontsize{9.55}{11.5}\selectfont Amshīr.};
\node[anchor=base] at (69.466,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (77.830,-39.709) {\fontsize{10.5}{12.6}\selectfont \AR{برمهوت}};
\node[anchor=center,rotate=90] at (81.746,-39.476) {\fontsize{9.55}{11.5}\selectfont Barmahūt.};
\node[anchor=base] at (79.672,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (88.145,-39.285) {\fontsize{10.5}{12.6}\selectfont \AR{برموذه}};
\node[anchor=center,rotate=90] at (92.040,-39.306) {\fontsize{9.55}{11.5}\selectfont Barmūdhah.};
\node[anchor=base] at (89.918,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (98.016,-39.391) {\fontsize{10.5}{12.6}\selectfont \AR{بشانس}};
\node[anchor=center,rotate=90] at (102.482,-39.285) {\fontsize{9.55}{11.5}\selectfont Bashāns.};
\node[anchor=base] at (100.243,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (108.811,-39.518) {\fontsize{10.5}{12.6}\selectfont \AR{بوونه}};
\node[anchor=center,rotate=90] at (112.663,-39.455) {\fontsize{9.55}{11.5}\selectfont Bawūnah.};
\node[anchor=base] at (110.584,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (118.646,-39.469) {\fontsize{10.5}{12.6}\selectfont \AR{ابيب}};
\node[anchor=center,rotate=90] at (122.901,-39.455) {\fontsize{9.55}{11.5}\selectfont Abīb.};
\node[anchor=base] at (120.839,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (129.067,-39.433) {\fontsize{10.5}{12.6}\selectfont \AR{مسري}};
\node[anchor=center,rotate=90] at (133.322,-39.412) {\fontsize{9.55}{11.5}\selectfont Misrī.};
\node[anchor=base] at (131.115,-54.391) {\fontsize{9.9}{11.9}\selectfont 35};
\node[anchor=center,rotate=90] at (139.679,-44.132) {\fontsize{10.4}{12.5}\selectfont \AR{الكبائس}};
\node[anchor=center,rotate=90] at (144.611,-44.090) {\fontsize{9.7}{11.6}\selectfont Bisextiles.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.263mm}\hspace{1.2pt}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{1.2pt}\rule{.4pt}{4.263mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{1}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{2}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{Bisext.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{3}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{4}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.314mm}\hspace{1.2pt}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{1.2pt}\rule{.4pt}{2.314mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{5}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{6}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{7}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{8}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{9}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{10}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{11}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{12}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.455mm}\hspace{1.2pt}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{1.2pt}\rule{.4pt}{2.455mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{13}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{14}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{15}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{16}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{17}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{18}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{19}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{20}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{21}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{22}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{23}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{24}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{25}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{26}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{27}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{28}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.072mm}\hspace{1.2pt}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{1.2pt}\rule{.4pt}{4.072mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.22mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.22mm}{1.2pt}\par
\end{LBlock}
\LCenter{\Nal{304}f. 242,v.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 1.143mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.978,-80.509);
\fill (0.000,0.000) rectangle (149.978,-0.422);
\fill (0.000,-0.773) rectangle (149.978,-0.914);
\fill (0.000,0.000) rectangle (0.141,-80.509);
\fill (0.562,0.000) rectangle (0.703,-80.509);
\fill (149.275,0.000) rectangle (149.415,-80.509);
\fill (149.837,0.000) rectangle (149.978,-80.509);
\fill (0.000,-29.337) rectangle (149.978,-29.478);
\fill (0.000,-80.052) rectangle (149.978,-80.509);
\fill (10.653,-66.675) rectangle (149.275,-66.816);
\fill (10.653,-29.478) rectangle (10.794,-80.052);
\fill (25.675,-66.816) rectangle (25.816,-80.052);
\fill (36.957,-66.816) rectangle (37.098,-80.052);
\fill (48.281,-66.816) rectangle (48.422,-80.052);
\fill (60.464,-29.478) rectangle (60.604,-80.052);
\fill (75.417,-66.816) rectangle (75.558,-80.052);
\fill (86.953,-66.816) rectangle (87.094,-80.052);
\fill (98.192,-66.816) rectangle (98.333,-80.052);
\fill (110.154,-29.478) rectangle (110.295,-80.052);
\fill (125.519,-66.816) rectangle (125.659,-80.052);
\fill (136.970,-66.816) rectangle (137.110,-80.052);
\node[anchor=center] at (74.859,-11.014) {\fontsize{13.9}{16.7}\selectfont \AR{جدول تحويل التواريخ بعضها الى بعض في مجموعة العرب}};
\node[anchor=base] at (74.732,-21.449) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula conversionis aerarum in alias, secundum annos Arabicos collectos.};
\node[anchor=center,rotate=90] at (4.099,-55.273) {\fontsize{11.1}{13.3}\selectfont \AR{سنو العرب المجموعة}};
\node[anchor=center,rotate=90] at (8.050,-55.062) {\fontsize{10.0}{12.0}\selectfont Anni Arabum collecti [ab aera].};
\node[anchor=base west] at (14.457,-35.680) {\fontsize{9.9}{11.9}\selectfont\makebox[39.455mm][s]{\AR{سنو الروم مكبسة محولة لسني الهجرة}}};
\node[anchor=base west] at (14.287,-41.783) {\fontsize{9.9}{11.9}\selectfont\makebox[42.841mm][s]{\AR{— الاصل الرومي قبل الهجرة غلب ط}}};
\node[anchor=base east] at (56.981,-46.722) {\fontsize{9.9}{11.9}\selectfont\AR{يز \AbjadZero{}}};
\node[anchor=base west] at (64.241,-35.680) {\fontsize{9.9}{11.9}\selectfont\makebox[39.666mm][s]{\AR{سنو القبط المكبسة محولة لسني الهجرة}}};
\node[anchor=base west] at (63.818,-41.783) {\fontsize{9.9}{11.9}\selectfont\makebox[43.180mm][s]{\AR{— الاصل القبطي قبل الهجرة سلز}}};
\node[anchor=base east] at (106.807,-46.341) {\fontsize{9.9}{11.9}\selectfont\AR{ى يط مه}};
\node[anchor=base west] at (114.237,-35.786) {\fontsize{9.9}{11.9}\selectfont\makebox[28.321mm][s]{\AR{سنو الفرس مطلقة محولة}}};
\node[anchor=base west] at (113.961,-41.282) {\fontsize{9.9}{11.9}\selectfont\makebox[31.157mm][s]{\AR{لسني الهجرة — الاصل}}};
\node[anchor=base east] at (145.330,-46.426) {\fontsize{9.9}{11.9}\selectfont\AR{الفارسي بعد الهجرة ط يا ط}};
\node[anchor=base west] at (17.251,-51.237) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[39.963mm][s]{Anni Romanorum, intercala-}};
\node[anchor=base west] at (14.372,-54.271) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.757mm][s]{tionem habentes, secundum an-}};
\node[anchor=base west] at (14.245,-57.270) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.841mm][s]{nos hegirae conversi. Aerae ini-}};
\node[anchor=base west] at (14.372,-60.304) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.799mm][s]{tium, ante hegiram, 932 an.,}};
\node[anchor=base west] at (14.160,-63.373) {\fontsize{9.1}{10.9}\selectfont\bfseries 9 m., 17 d., 0 fract.};
\node[anchor=base west] at (67.162,-51.237) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[39.751mm][s]{Anni Coptorum, intercalatio-}};
\node[anchor=base west] at (64.029,-54.271) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.799mm][s]{nem habentes, secundum annos}};
\node[anchor=base west] at (63.987,-57.270) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.884mm][s]{hegirae conversi. Aerae initium,}};
\node[anchor=base west] at (63.945,-60.304) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[43.011mm][s]{ante hegiram, 337 an., 10 m.,}};
\node[anchor=base west] at (64.156,-63.373) {\fontsize{9.1}{10.9}\selectfont\bfseries 19 d., 45 fract.};
\node[anchor=base west] at (116.861,-51.237) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[28.702mm][s]{Anni Persarum, sine}};
\node[anchor=base west] at (113.940,-54.271) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.496mm][s]{intercalatione, secun-}};
\node[anchor=base west] at (113.771,-57.340) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.792mm][s]{dum annos heg. con-}};
\node[anchor=base west] at (113.940,-60.304) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.750mm][s]{versi. Aerae initium,}};
\node[anchor=base west] at (113.940,-63.408) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.665mm][s]{p. heg., 9 a., 11 m., 9 d.}};
\node[anchor=center] at (18.175,-72.496) {\fontsize{10.8}{13.0}\selectfont \AR{سنون}};
\node[anchor=base] at (18.182,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=center] at (31.108,-72.792) {\fontsize{10.8}{13.0}\selectfont \AR{شهور}};
\node[anchor=base] at (31.489,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=center] at (42.947,-72.496) {\fontsize{10.8}{13.0}\selectfont \AR{ايام}};
\node[anchor=base] at (42.630,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=center] at (54.617,-71.734) {\fontsize{10.8}{13.0}\selectfont \AR{كسور}};
\node[anchor=base] at (54.469,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Fraction.};
\node[anchor=center] at (67.924,-72.453) {\fontsize{10.8}{13.0}\selectfont \AR{سنون}};
\node[anchor=base] at (68.030,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=center] at (81.146,-72.834) {\fontsize{10.8}{13.0}\selectfont \AR{شهور}};
\node[anchor=base] at (81.358,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=center] at (92.802,-72.496) {\fontsize{10.8}{13.0}\selectfont \AR{ايام}};
\node[anchor=base] at (92.569,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=center] at (104.592,-71.734) {\fontsize{10.8}{13.0}\selectfont \AR{كسور}};
\node[anchor=base] at (104.401,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Fraction.};
\node[anchor=center] at (117.962,-72.510) {\fontsize{10.8}{13.0}\selectfont \AR{سنون}};
\node[anchor=base] at (117.919,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=center] at (131.008,-72.475) {\fontsize{10.8}{13.0}\selectfont \AR{شهور}};
\node[anchor=base] at (131.452,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=center] at (143.150,-72.559) {\fontsize{10.8}{13.0}\selectfont \AR{ايام}};
\node[anchor=base] at (143.129,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{7.126mm}\hspace{1.2pt}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{1.2pt}\rule{.4pt}{7.126mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{30}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{961}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{10}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{25}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{366}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{11}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{28}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{19}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{2}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{12}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{60}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{990}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{12}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{396}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{1}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{2}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{48}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{3}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{28}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{90}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1020}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{1}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{425}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{2}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{10}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{77}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{5}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{14}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{120}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1049}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{2}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{16}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{454}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{3}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{19}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{106}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{7}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{0}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{150}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1078}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{3}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{25}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{483}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{4}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{28}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{135}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{8}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{16}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{180}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1107}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{5}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{512}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{6}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{7}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{164}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{10}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{2}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{210}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1136}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{6}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{13}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{541}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{7}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{15}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{193}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{11}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{18}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{240}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1165}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{7}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{21}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{570}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{8}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{24}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{223}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{0}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{29}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{270}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1194}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{9}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{0}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{599}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{10}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{3}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{252}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{2}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{15}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{300}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1223}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{10}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{628}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{11}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{12}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{281}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{4}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{1}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{330}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1252}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{11}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{18}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{658}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{15}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{310}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{5}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{17}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{360}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1282}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{0}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{21}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{687}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{1}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{24}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{339}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{7}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{3}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{390}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1311}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{2}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{0}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{716}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{3}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{3}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{368}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{8}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{19}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{420}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1340}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{3}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{745}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{4}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{11}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{397}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{10}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{5}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{450}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1369}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{4}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{17}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{774}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{5}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{20}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{426}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{11}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{21}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{480}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1398}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{5}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{26}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{803}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{6}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{29}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{456}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{1}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{2}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{510}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1427}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{7}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{832}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{8}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{8}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{485}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{2}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{18}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{540}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1456}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{8}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{14}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{861}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{9}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{16}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{514}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{4}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{4}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{570}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1485}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{9}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{22}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{890}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{10}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{25}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{543}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{5}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{20}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{600}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1514}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{11}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{1}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{919}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{12}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{4}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{572}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{7}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{6}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{630}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1544}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{0}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{949}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{1}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{7}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{601}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{8}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{22}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{660}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1573}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{1}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{13}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{978}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{2}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{16}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{630}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{10}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{8}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{5.458mm}\hspace{1.2pt}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{1.2pt}\rule{.4pt}{5.458mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.98mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.98mm}{1.2pt}\par
\end{LBlock}
\LCenter{\Nal{305}f. 243,r.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 0.953mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\useasboundingbox (0,0) rectangle (149.190,-52.273);
\fill (0.000,0.000) rectangle (149.190,-0.422);
\fill (0.000,-0.773) rectangle (149.190,-0.914);
\fill (0.000,0.000) rectangle (0.141,-52.273);
\fill (0.562,0.000) rectangle (0.703,-52.273);
\fill (148.487,0.000) rectangle (148.628,-52.273);
\fill (149.050,0.000) rectangle (149.190,-52.273);
\fill (0.000,-24.229) rectangle (149.190,-24.369);
\fill (0.000,-51.816) rectangle (101.075,-52.273);
\fill (101.426,-70.104) rectangle (148.487,-70.561);
\fill (20.414,-44.450) rectangle (101.075,-44.591);
\fill (10.383,-24.369) rectangle (10.524,-52.273);
\fill (20.274,-24.369) rectangle (20.414,-52.273);
\fill (32.068,-44.591) rectangle (32.208,-51.816);
\fill (43.392,-44.591) rectangle (43.533,-51.816);
\fill (54.751,-44.591) rectangle (54.892,-51.816);
\fill (66.364,-24.369) rectangle (66.505,-52.273);
\fill (78.141,-44.591) rectangle (78.281,-51.816);
\fill (89.528,-44.591) rectangle (89.669,-51.816);
\fill (101.075,-24.369) rectangle (101.426,-52.273);
\fill (129.336,-24.369) rectangle (129.477,-52.273);
\fill (138.377,-24.369) rectangle (138.517,-52.273);
\node[anchor=center] at (74.478,-9.045) {\fontsize{13.8}{16.6}\selectfont \AR{جدول تحويل التواريخ بعضها الى بعض على مبسوطة العرب وشهورهم}};
\node[anchor=base] at (74.754,-16.962) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula conversionis aerarum in alias, secundum singulos Arabum annos};
\node[anchor=base] at (74.309,-20.772) {\fontsize{12.7}{15.2}\selectfont\bfseries et menses.};
\node[anchor=center,rotate=90] at (3.838,-38.255) {\fontsize{10.1}{12.1}\selectfont \AR{سنو العرب المبسوطة}};
\node[anchor=center,rotate=90] at (8.241,-38.361) {\fontsize{7.45}{8.9}\selectfont\bfseries Anni Arabum singuli.};
\node[anchor=center,rotate=90] at (13.321,-37.895) {\fontsize{11.0}{13.2}\selectfont \AR{كبائس العرب}};
\node[anchor=center,rotate=90] at (17.808,-38.467) {\fontsize{7.4}{8.9}\selectfont\bfseries Bisextiles Arabum.};
\node[anchor=center] at (43.102,-30.635) {\fontsize{9.85}{11.8}\selectfont \AR{مبسوطة السريان وهي مكبسة}};
\node[anchor=base] at (43.039,-36.329) {\fontsize{9.8}{11.8}\selectfont Anni singuli Syrorum};
\node[anchor=base] at (43.187,-39.469) {\fontsize{9.8}{11.8}\selectfont cum intercalatione.};
\node[anchor=center] at (83.891,-28.878) {\fontsize{9.85}{11.8}\selectfont \AR{مبسوطة الفرس وهي مطلقة}};
\node[anchor=center] at (83.933,-33.472) {\fontsize{9.85}{11.8}\selectfont \AR{غير مكبسة}};
\node[anchor=base] at (83.912,-39.469) {\fontsize{9.8}{11.8}\selectfont Anni singuli Persarum};
\node[anchor=base] at (83.869,-42.467) {\fontsize{9.8}{11.8}\selectfont sine intercalatione.};
\node[anchor=base] at (26.360,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=base] at (37.811,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=base] at (49.220,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=base] at (60.353,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Fract.};
\node[anchor=base] at (72.461,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=base] at (84.060,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=base] at (95.617,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=center] at (115.076,-36.583) {\fontsize{10.65}{12.8}\selectfont \AR{شهور العرب تستعمل}};
\node[anchor=center] at (115.499,-42.404) {\fontsize{10.65}{12.8}\selectfont \AR{في جميع التواريخ}};
\node[anchor=base west] at (104.958,-48.253) {\fontsize{9.4}{11.3}\selectfont \makebox[22.479mm][s]{Menses Arabum,}};
\node[anchor=base west] at (103.307,-51.252) {\fontsize{9.4}{11.3}\selectfont \makebox[24.172mm][s]{qui [conversioni-}};
\node[anchor=base west] at (103.392,-54.285) {\fontsize{9.4}{11.3}\selectfont \makebox[24.003mm][s]{bus] omnium ha-}};
\node[anchor=base west] at (103.477,-57.355) {\fontsize{9.4}{11.3}\selectfont \makebox[23.707mm][s]{rum aerarum in-}};
\node[anchor=base west] at (103.350,-60.318) {\fontsize{9.4}{11.3}\selectfont serviunt.};
\node[anchor=center,rotate=90] at (132.708,-47.928) {\fontsize{10.5}{12.6}\selectfont \AR{شهور}};
\node[anchor=center,rotate=90] at (136.624,-47.463) {\fontsize{9.8}{11.8}\selectfont Menses [harum aerarum].};
\node[anchor=center,rotate=90] at (141.986,-47.505) {\fontsize{10.25}{12.3}\selectfont \AR{ايام}};
\node[anchor=center,rotate=90] at (145.436,-47.463) {\fontsize{9.8}{11.8}\selectfont Dies.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.825mm}\hspace{1.2pt}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{4.825mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{1.2pt}\rule{.4pt}{4.825mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{1}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{0}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{11}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{24}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{0}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{11}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{24}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{2}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{1}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{11}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{13}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{1}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{11}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{14}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{3}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{2}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{11}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{2}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{2}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{11}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{3}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{4}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{3}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{10}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{21}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{3}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{10}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{22}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{5}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{4}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{10}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{11}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{4}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{10}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{12}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{6}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{5}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{29}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{5}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{10}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{1}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{9.23pt}{al-muḥarram}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{9.23pt}{1}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{9.23pt}{0}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{7}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{6}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{19}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{6}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{9}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{21}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{8}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{7}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{8}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{7}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{9}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{10}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{5.12pt}{ṣafar}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{5.12pt}{1}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{5.12pt}{29}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{9}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{8}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{27}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{8}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{8}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{29}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{10}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{9}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{16}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{9}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{8}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{19}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{1.1pt}{rabī‘ I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{1.1pt}{2}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{1.1pt}{29}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{11}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{10}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{5}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{10}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{8}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{8}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{12}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{11}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{7}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{24}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{11}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{7}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{27}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{3.31pt}{rabī‘ II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{3.31pt}{3}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{3.31pt}{28}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{13}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{12}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{7}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{14}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{12}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{7}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{17}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{14}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{13}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{7}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{2}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{13}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{7}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{6}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-1pt}{ǵumādà I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-1pt}{4}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-1pt}{28}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{15}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{14}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{6}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{21}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{14}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{6}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{25}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{16}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{15}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{6}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{11}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{15}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{6}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{15}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{1.1pt}{ǵumādà II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{1.1pt}{5}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{1.1pt}{27}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{17}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{16}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{6}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{0}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{16}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{6}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{4}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{18}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{17}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{19}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{17}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{5}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{24}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-3.01pt}{raǵab}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-3.01pt}{6}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-3.01pt}{27}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{19}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{18}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{8}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{18}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{5}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{13}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{20}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{19}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{27}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{19}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{5}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{2}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-7.23pt}{sha‘bān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-7.23pt}{7}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-7.23pt}{26}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{21}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{20}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{17}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{20}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{4}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{22}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{22}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{21}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{5}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{21}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{4}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{11}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-4.62pt}{ramaḍān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-4.62pt}{8}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-4.62pt}{26}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{23}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{22}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{3}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{24}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{22}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{4}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{0}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{24}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{23}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{3}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{14}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{23}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{3}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{20}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{25}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{24}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{3}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{3}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{24}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{3}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{9}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{4.72pt}{shawwāl}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{4.72pt}{9}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{4.72pt}{25}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{26}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{25}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{2}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{22}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{25}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{2}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{29}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-6.83pt}{dhū ’l-qa‘dah}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-6.83pt}{10}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-6.83pt}{25}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{27}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{26}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{2}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{11}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{26}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{2}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{18}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{28}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{27}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{2}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{0}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{27}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{2}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{7}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{29}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{28}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{1}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{20}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{28}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{1}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{27}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{2.91pt}{dhū ’l-ḥiǵǵah}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{2.91pt}{11}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{2.91pt}{24}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{30}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{29}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{1}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{8}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{29}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{1}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{16}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.012mm}\hspace{1.2pt}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{4.012mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{1.2pt}\rule{.4pt}{4.012mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.19mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.19mm}{1.2pt}\par
\end{LBlock}
\LCenter{\Nal{306}f. 243,v.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 4.62mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (150.208,-68.783);
\fill (0.000,0.000) rectangle (150.208,-0.422);
\fill (0.000,-0.773) rectangle (150.208,-0.914);
\fill (0.000,0.000) rectangle (0.141,-68.783);
\fill (0.562,0.000) rectangle (0.703,-68.783);
\fill (149.505,0.000) rectangle (149.646,-68.783);
\fill (150.068,0.000) rectangle (150.208,-68.783);
\fill (0.000,-31.623) rectangle (150.208,-31.764);
\fill (0.000,-68.326) rectangle (150.208,-68.783);
\fill (12.733,-59.507) rectangle (149.505,-59.647);
\fill (12.733,-31.764) rectangle (12.874,-68.326);
\fill (21.901,-59.647) rectangle (22.041,-68.326);
\fill (30.854,-59.647) rectangle (30.995,-68.326);
\fill (40.724,-31.764) rectangle (40.864,-68.326);
\fill (49.714,-59.647) rectangle (49.854,-68.326);
\fill (59.577,-59.647) rectangle (59.718,-68.326);
\fill (67.896,-59.647) rectangle (68.036,-68.326);
\fill (76.574,-31.764) rectangle (76.715,-68.326);
\fill (85.739,-59.647) rectangle (85.880,-68.326);
\fill (95.455,-59.647) rectangle (95.595,-68.326);
\fill (103.816,-59.647) rectangle (103.956,-68.326);
\fill (112.535,-31.764) rectangle (112.675,-68.326);
\fill (121.850,-59.647) rectangle (121.990,-68.326);
\fill (131.629,-59.647) rectangle (131.769,-68.326);
\fill (139.947,-59.647) rectangle (140.088,-68.326);
\node[anchor=center] at (75.099,-12.481) {\fontsize{13.0}{15.6}\selectfont \AR{جدول اجتماعات الشمس والقمر في السنين العربية المجموعة}};
\node[anchor=base] at (74.810,-23.636) {\fontsize{12.85}{15.4}\selectfont\bfseries Tabula coniunctionum Solis et Lunae in annis Arabicis collectis.};
\node[anchor=center,rotate=90] at (4.036,-50.306) {\fontsize{11.2}{13.4}\selectfont \AR{السنون العربية المجموعة}};
\node[anchor=center,rotate=90] at (7.740,-50.158) {\fontsize{9.8}{11.8}\selectfont Anni Arabici collecti};
\node[anchor=center,rotate=90] at (11.021,-50.327) {\fontsize{9.8}{11.8}\selectfont [ab aera].};
\node[anchor=center] at (26.825,-37.585) {\fontsize{10.2}{12.2}\selectfont \AR{الاول}};
\node[anchor=center] at (26.825,-43.575) {\fontsize{10.2}{12.2}\selectfont \AR{ايام الزيادة على التاريخ}};
\node[anchor=base] at (26.719,-49.530) {\fontsize{9.7}{11.6}\selectfont I.};
\node[anchor=base] at (26.741,-52.564) {\fontsize{9.7}{11.6}\selectfont Dies incrementi};
\node[anchor=base] at (26.973,-55.598) {\fontsize{9.7}{11.6}\selectfont supra aeram.};
\node[anchor=center] at (58.554,-37.331) {\fontsize{10.2}{12.2}\selectfont \AR{الثاني}};
\node[anchor=center] at (58.554,-43.427) {\fontsize{10.2}{12.2}\selectfont \AR{وسطي النيرين}};
\node[anchor=base] at (58.575,-49.530) {\fontsize{9.7}{11.6}\selectfont II.};
\node[anchor=base] at (58.766,-52.564) {\fontsize{9.7}{11.6}\selectfont Amborum luminarium};
\node[anchor=base] at (58.829,-55.598) {\fontsize{9.7}{11.6}\selectfont motus medius.};
\node[anchor=center] at (94.594,-39.088) {\fontsize{10.2}{12.2}\selectfont \AR{الثالث}};
\node[anchor=center] at (94.594,-44.824) {\fontsize{10.2}{12.2}\selectfont \AR{خاصة القمر}};
\node[anchor=base] at (94.361,-50.871) {\fontsize{9.7}{11.6}\selectfont III.};
\node[anchor=base] at (94.721,-53.904) {\fontsize{9.7}{11.6}\selectfont Anomalia Lunae.};
\node[anchor=center] at (130.450,-40.294) {\fontsize{10.2}{12.2}\selectfont \AR{الرابع}};
\node[anchor=center] at (130.450,-44.993) {\fontsize{10.2}{12.2}\selectfont \AR{حركة العرض}};
\node[anchor=base] at (130.874,-50.976) {\fontsize{9.7}{11.6}\selectfont IV.};
\node[anchor=base] at (130.831,-54.046) {\fontsize{9.7}{11.6}\selectfont Motus latitudinis.};
\node[anchor=base] at (17.484,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Dies.};
\node[anchor=base] at (26.296,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Horae.};
\node[anchor=base] at (35.878,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Minuta.};
\node[anchor=base] at (45.198,-63.500) {\fontsize{7.1}{8.5}\selectfont\bfseries Signa};
\node[anchor=base] at (45.198,-65.758) {\fontsize{7.1}{8.5}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (54.942,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Gradus.};
\node[anchor=base] at (63.966,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Min.};
\node[anchor=base] at (72.270,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Sec.};
\node[anchor=base] at (81.231,-63.500) {\fontsize{7.1}{8.5}\selectfont\bfseries Signa};
\node[anchor=base] at (81.231,-65.758) {\fontsize{7.1}{8.5}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (90.847,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Gradus.};
\node[anchor=base] at (99.977,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Min.};
\node[anchor=base] at (108.253,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Sec.};
\node[anchor=base] at (117.285,-63.500) {\fontsize{7.1}{8.5}\selectfont\bfseries Signa};
\node[anchor=base] at (117.285,-65.758) {\fontsize{7.1}{8.5}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (126.852,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Gradus.};
\node[anchor=base] at (136.116,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Min.};
\node[anchor=base] at (144.851,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Sec.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.403mm}\hspace{1.2pt}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{1.2pt}\rule{.4pt}{6.403mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{1}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{29\rlap{\textsuperscript{\textit{d}}}\hspace*{2.85mm}}\makebox[8.95mm][r]{1\rlap{\textsuperscript{\textit{h}}}\hspace*{4.32mm}}\makebox[9.80mm][r]{23\rlap{\textsuperscript{\textit{m}}}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{4\rlap{\textsuperscript{\textit{s}}}\hspace*{2.02mm}}\makebox[9.86mm][r]{22\rlap{°}\hspace*{3.38mm}}\makebox[8.32mm][r]{36\rlap{′}\hspace*{2.17mm}}\makebox[8.61mm][r]{31\rlap{″}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{4\rlap{\textsuperscript{\textit{s}}}\hspace*{2.09mm}}\makebox[9.72mm][r]{6\rlap{°}\hspace*{3.31mm}}\makebox[8.36mm][r]{9\rlap{′}\hspace*{2.25mm}}\makebox[8.65mm][r]{19\rlap{″}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{0\rlap{\textsuperscript{\textit{s}}}\hspace*{2.29mm}}\makebox[9.78mm][r]{2\rlap{°}\hspace*{3.53mm}}\makebox[8.32mm][r]{30\rlap{′}\hspace*{2.33mm}}\makebox[9.49mm][r]{58\rlap{″}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{31}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{1}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{6}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{1}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{5}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{11}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{2}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{10}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{9}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{3}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{55}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{2}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{61}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{2}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{9}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{33}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{50}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{11}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{11}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{0}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{5}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{19}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{6}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{91}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{2}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{8}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{18}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{2}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{29}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{9}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{11}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{50}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{6}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{10}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{121}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{2}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{9}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{26}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{8}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{7}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{12}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{41}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{8}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{7}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{14}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{151}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{3}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{11}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{4}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{59}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{47}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{5}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{13}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{31}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{9}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{18}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{181}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{3}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{0}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{13}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{28}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{26}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{3}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{14}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{22}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{10}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{55}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{22}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{211}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{3}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{1}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{21}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{57}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{5}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{0}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{15}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{12}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{12}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{19}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{26}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{241}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{4}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{2}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{30}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{25}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{44}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{10}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{16}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{3}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{13}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{30}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{271}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{4}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{4}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{8}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{54}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{23}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{8}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{16}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{53}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{15}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{7}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{34}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{301}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{4}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{5}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{17}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{23}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{3}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{6}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{17}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{44}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{16}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{38}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{331}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{5}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{6}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{25}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{51}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{42}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{4}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{18}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{34}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{17}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{55}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{42}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{361}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{5}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{8}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{4}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{20}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{22}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{1}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{25}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{19}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{19}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{47}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{391}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{5}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{9}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{12}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{49}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{1}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{11}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{20}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{15}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{20}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{51}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{421}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{6}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{10}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{21}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{17}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{40}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{9}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{21}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{5}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{22}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{7}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{55}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{451}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{6}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{11}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{29}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{46}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{19}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{7}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{21}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{56}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{23}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{59}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{481}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{6}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{1}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{8}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{14}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{58}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{5}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{22}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{46}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{24}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{56}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{3}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{511}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{7}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{2}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{16}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{37}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{2}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{23}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{36}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{26}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{20}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{7}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{541}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{7}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{3}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{25}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{12}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{16}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{0}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{24}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{26}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{27}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{44}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{11}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{571}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{7}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{5}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{3}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{40}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{55}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{10}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{25}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{16}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{29}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{8}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{15}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{601}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{8}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{6}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{12}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{9}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{34}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{8}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{26}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{6}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{5}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{0}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{32}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{19}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{631}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{8}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{20}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{38}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{14}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{6}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{26}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{57}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{1}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{1}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{56}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{23}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{5.274mm}\hspace{1.2pt}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{1.2pt}\rule{.4pt}{5.274mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{150.21mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{150.21mm}{1.2pt}\par
\end{LBlock}
\LCenter{\Nal{307}f. 244,r.}
\begin{LBlock}{0.0mm}{0.0mm}
\par\vspace*{\dimexpr 4.49mm-\baselineskip\relax}\prevdepth=0pt
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.718,-68.656);
\fill (0.000,0.000) rectangle (149.718,-0.422);
\fill (0.000,-0.773) rectangle (149.718,-0.914);
\fill (0.000,0.000) rectangle (0.141,-68.656);
\fill (0.562,0.000) rectangle (0.703,-68.656);
\fill (149.015,0.000) rectangle (149.156,-68.656);
\fill (149.578,0.000) rectangle (149.718,-68.656);
\fill (0.000,-31.411) rectangle (149.718,-31.552);
\fill (0.000,-68.199) rectangle (149.718,-68.656);
\fill (12.943,-59.436) rectangle (149.015,-59.577);
\fill (12.943,-31.552) rectangle (13.084,-68.199);
\fill (21.823,-59.577) rectangle (21.964,-68.199);
\fill (30.946,-59.577) rectangle (31.087,-68.199);
\fill (40.764,-31.552) rectangle (40.904,-68.199);
\fill (49.869,-59.577) rectangle (50.010,-68.199);
\fill (59.542,-59.577) rectangle (59.683,-68.199);
\fill (68.157,-59.577) rectangle (68.298,-68.199);
\fill (76.694,-31.552) rectangle (76.835,-68.199);
\fill (85.704,-59.577) rectangle (85.845,-68.199);
\fill (95.737,-59.577) rectangle (95.878,-68.199);
\fill (104.077,-59.577) rectangle (104.217,-68.199);
\fill (112.715,-31.552) rectangle (112.855,-68.199);
\fill (121.730,-59.577) rectangle (121.870,-68.199);
\fill (131.593,-59.577) rectangle (131.734,-68.199);
\fill (139.954,-59.577) rectangle (140.095,-68.199);
\node[anchor=center] at (74.246,-12.368) {\fontsize{13.2}{15.8}\selectfont \AR{جدول استقبالات الشمس والقمر في السنين العربية المجموعة}};
\node[anchor=base] at (74.584,-23.551) {\fontsize{12.85}{15.4}\selectfont\bfseries Tabula oppositionum Solis et Lunae in annis Arabicis collectis.};
\node[anchor=center,rotate=90] at (4.939,-50.052) {\fontsize{9.75}{11.7}\selectfont Anni Arabum collecti};
\node[anchor=center,rotate=90] at (8.262,-49.946) {\fontsize{9.75}{11.7}\selectfont [ab aera].};
\node[anchor=base] at (26.585,-43.194) {\fontsize{9.7}{11.6}\selectfont I.};
\node[anchor=base] at (26.508,-46.235) {\fontsize{9.7}{11.6}\selectfont Dies incrementi};
\node[anchor=base] at (26.762,-49.340) {\fontsize{9.7}{11.6}\selectfont supra aeram.};
\node[anchor=base] at (58.618,-43.406) {\fontsize{9.7}{11.6}\selectfont II.};
\node[anchor=base] at (58.780,-46.411) {\fontsize{9.7}{11.6}\selectfont Amborum luminarium};
\node[anchor=base] at (58.886,-49.481) {\fontsize{9.7}{11.6}\selectfont motus medius.};
\node[anchor=base] at (94.700,-44.965) {\fontsize{9.7}{11.6}\selectfont III.};
\node[anchor=base] at (94.636,-48.041) {\fontsize{9.7}{11.6}\selectfont Anomalia Lunae.};
\node[anchor=base] at (130.831,-45.050) {\fontsize{9.7}{11.6}\selectfont IV.};
\node[anchor=base] at (130.789,-48.069) {\fontsize{9.7}{11.6}\selectfont Motus latitudinis.};
\node[anchor=base] at (17.533,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Dies.};
\node[anchor=base] at (25.979,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Horae.};
\node[anchor=base] at (36.054,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Minuta.};
\node[anchor=base] at (45.332,-63.592) {\fontsize{7.25}{8.7}\selectfont\bfseries Signa};
\node[anchor=base] at (45.332,-65.850) {\fontsize{7.25}{8.7}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (54.998,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Gradus.};
\node[anchor=base] at (64.050,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Min.};
\node[anchor=base] at (72.552,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Sec.};
\node[anchor=base] at (81.351,-63.592) {\fontsize{7.25}{8.7}\selectfont\bfseries Signa};
\node[anchor=base] at (81.351,-65.850) {\fontsize{7.25}{8.7}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (90.988,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Gradus.};
\node[anchor=base] at (99.949,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Min.};
\node[anchor=base] at (108.458,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Sec.};
\node[anchor=base] at (117.277,-63.592) {\fontsize{7.25}{8.7}\selectfont\bfseries Signa};
\node[anchor=base] at (117.277,-65.850) {\fontsize{7.25}{8.7}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (126.944,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Gradus.};
\node[anchor=base] at (136.038,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Min.};
\node[anchor=base] at (144.406,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Sec.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.392mm}\hspace{1.2pt}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{1.2pt}\rule{.4pt}{6.392mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{1}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{14\rlap{\textsuperscript{\textit{d}}}\hspace*{2.56mm}}\makebox[9.12mm][r]{7\rlap{\textsuperscript{\textit{h}}}\hspace*{4.10mm}}\makebox[9.75mm][r]{1\rlap{\textsuperscript{\textit{m}}}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{4\rlap{\textsuperscript{\textit{s}}}\hspace*{1.97mm}}\makebox[9.67mm][r]{8\rlap{°}\hspace*{3.03mm}}\makebox[8.61mm][r]{3\rlap{′}\hspace*{2.22mm}}\makebox[8.47mm][r]{15\rlap{″}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{9\rlap{\textsuperscript{\textit{s}}}\hspace*{1.88mm}}\makebox[10.03mm][r]{23\rlap{°}\hspace*{3.27mm}}\makebox[8.34mm][r]{13\rlap{′}\hspace*{2.23mm}}\makebox[8.57mm][r]{49\rlap{″}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{6\rlap{\textsuperscript{\textit{s}}}\hspace*{1.74mm}}\makebox[9.87mm][r]{2\rlap{°}\hspace*{3.08mm}}\makebox[8.36mm][r]{30\rlap{′}\hspace*{2.02mm}}\makebox[8.99mm][r]{58\rlap{″}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{31}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{7}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{5}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{16}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{31}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{54}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{7}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{14}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{40}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{3}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{55}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{2}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{61}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{7}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{6}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{25}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{0}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{33}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{5}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{15}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{32}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{5}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{6}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{91}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{8}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{8}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{3}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{29}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{13}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{3}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{16}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{24}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{6}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{43}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{10}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{121}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{8}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{9}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{11}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{57}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{52}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{0}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{17}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{16}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{8}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{14}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{151}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{8}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{10}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{20}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{26}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{31}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{18}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{8}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{9}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{31}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{18}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{181}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{9}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{11}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{28}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{55}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{10}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{8}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{19}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{0}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{10}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{55}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{22}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{211}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{9}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{1}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{7}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{23}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{50}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{19}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{52}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{12}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{26}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{241}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{9}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{2}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{15}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{52}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{29}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{4}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{20}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{43}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{13}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{43}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{30}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{271}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{10}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{3}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{24}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{21}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{8}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{1}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{21}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{35}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{15}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{34}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{301}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{10}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{5}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{2}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{49}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{48}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{11}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{22}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{27}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{16}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{31}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{38}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{331}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{10}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{6}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{11}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{18}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{27}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{9}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{23}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{19}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{17}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{55}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{42}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{361}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{11}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{7}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{19}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{47}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{6}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{7}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{24}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{11}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{19}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{47}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{391}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{11}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{8}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{28}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{15}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{46}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{5}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{25}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{3}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{20}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{43}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{51}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{421}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{11}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{10}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{6}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{44}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{25}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{25}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{55}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{22}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{55}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{451}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{12}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{11}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{15}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{13}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{4}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{0}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{26}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{47}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{23}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{31}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{59}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{481}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{12}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{0}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{23}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{41}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{44}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{27}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{39}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{24}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{56}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{3}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{511}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{12}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{2}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{2}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{10}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{23}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{8}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{28}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{31}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{26}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{20}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{7}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{541}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{13}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{3}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{10}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{39}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{2}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{29}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{23}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{27}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{44}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{11}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{571}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{13}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{4}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{19}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{7}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{42}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{3}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{30}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{15}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{29}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{8}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{15}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{601}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{13}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{5}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{27}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{36}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{21}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{1}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{31}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{7}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{11}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{0}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{32}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{19}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{631}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{14}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{7}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{6}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{5}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{0}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{11}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{31}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{59}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{7}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{1}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{56}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{23}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{5.033mm}\hspace{1.2pt}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{1.2pt}\rule{.4pt}{5.033mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.72mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.72mm}{1.2pt}\par
\end{LBlock}
\NHead{T34}{\Nal{308}\textit{Ad pag. 299-307.} — \textbf{Considerationes generales.}}{Ad pag. 299-307. \9040\024 Considerationes generales.}

Cur hasce tabulas, quae \textit{versioni Hispanicae} praeter unam desunt, spurias censeam breviter est dicendum\PrNote{1}{308}{De binis tabellis spuriis, quibus longitudines et latitudines urbium Africae borealis et Hispaniae exhibentur, p. 218-20 egi.}.

\textit{Rosa}, ut ita dicam, \textit{astrologica} pag. 299, folium 197,r. codicis occupat, id est inter azimuthorum\Ln{5} figuram (p. 92) et tabulas parallaxium altitudinis (p. 93) locum obtinet. Non solum nunquam ab \Name{al-Battānī} memoratur, sed eius operi omnino est inutilis cum de rebus agat ad solam astrologiam iudiciariam pertinentibus, non ad mathematicas et astronomicas astrologorum supputationes. Praeterea in fine tituli ea \AR{وليست من الام} « et non est ex archetypo » scripta leguntur, quae hoc tantum significare possunt rosam illam esse ex aliis libris depromptam\PrNote{2}{308}{In circulo \textit{domorum} semel Mars voce Persica \textit{bahrām} designatur, ab \Name{Albatenio} nunquam usurpata; sed cum omnibus reliquis, iisque permultis, rosae locis vox Arabica \textit{mirrīkh} adhibeatur, manifestum est \textit{bahrām} illud non a rosae auctore sed ab aliquo amanuensium provenire.}.

\Ln{10}Reliquae tabulae in codice post tabulas p. 187-188 collocantur, quae, iuxta titulum adp. \textit{E} (t. I, p. 148: « de cognoscendis per tabulas \textit{quas in fine libri posuimus} ..... ») librum concludebant, et in versione Hispanica quidem concludunt. Nec possunt tabulae illae ab amanuensibus perperam in finem operis translatae putari ex alio libri loco, cum, ut e sequentibus patebit, certissime ab Albatenio non proveniant.

\Ln{15}\textbf{\textsf{Pag. 300–301}} in titulo ipso ex opere astronomico Arabis Hispani \Name{Maslamah} [\Name{al-Maǵrīṭī}] sumptae dicuntur\PrNote{3}{308}{Matriti, ut videtur, natus, Cordubae vixit et anno 398 (inc. 16 Sept. 1007) obiit.}. Tabula signorum Arabum non solum hoc loco inutilis erat cum iam p. 7 eadem res tabellis pertractata esset, sed condita est ratione omnino diversa a ratione quam \Name{al-Battānī} t. I, p. 145 exponit. — Tabula signorum Persarum inutilis \Name{Albatenio}, qui Persica chronologia non utitur et hanc tabulam nunquam memorat.

\Ln{20}\textbf{\textsf{Pag. 302}} omnino inutilis, cum iam pag. 8 signa annorum et mensium aerae Dhū ’l-qarnayn exhibeantur. In titulis valde suspecta nomina mensium iuxta formam \textit{Latinam} solummodo adducta (cfr. p. 201–03), et vox \textit{as-Suryān}, Albatenio ignota, ad Syros designandos. Demum tabulae inspectio ostendit haec signa ad annos Iulianos vel Romanos aerae Dhū ’l-qarnayn referri, non a \textit{Septembris} initio ut est \Name{Albatenii} mos, sed ab \textit{Octobri} computatos.

\Ln{25}\textbf{\textsf{Pag. 303}} nunquam ab \Name{al-Battānī} memoratur; praeterea \textit{fixis} innititur annis\PrNote{4}{308}{Utrum ab aera Alexandrina, quam \Name{al-Battānī} adhibet, an ab aera Diocletiani numerentur non liquet; utraque feria VI (die Veneris) incipit.}, cum in tabulis suis \Name{al-Battānī} annos Copticos tanquam annos \textit{vagos} ab aera Dhū ’l-qarnayn numeratos consideret, ut p. 205 monui.

\textbf{\textsf{Pag. 304–305}} nullo capitum loco memorantur, atque ad aeras Romanam et Copticam referuntur ab \Name{Albatenianis} diversas, ut in adnotationibus peculiaribus ostendam. Pag. 305 \Ln{30}praeterea vox \textit{as-Suryān} suspecta occurrit.

\textbf{\textsf{Pag. 306–307}} nullo loco memoratae; item inutiles \Name{Albatenio}, qui in capite de syzygiis supputandis semper annis Romanis Dhū ’l-qarnayn aut Copticis utitur. Omnino autem usui \Name{Albateniano} absona numeratio per \textit{signa}, gradus, minuta etc. (scilicet non ab Arietis initio, sed ab initiis singulorum signorum), ne in stellarum quidem Catalogo occurrens in quo tamen \Ln{35}\Name{Ptolemaeus} hanc numerandi rationem secutus erat.

Haud improbabile est tabulas p. 302–307 ex opere \Name{Maslamah} quoque, ut de p. 300–301 \Nal{309}affirmatur, exscriptas esse; tabulas syzygiarum ad annos Hegirae non poterat Maslamah omittere, quem scimus annis Arabicis etiam aliorum canones accommodavisse\PrNote{1}{309}{\Name{Ibn Abī Uṣaybi‘ah} II, 39 teste, opus astronomicum \Gr{τοῦ} al-Khuwārizmi denuo edidit, reductis ad calendarium Arabicum mediis motibus quos auctor ad annos vagos Iezdegerdis constituerat.}.
\NHead{T35}{\textit{Ad pag. 299.} — \textbf{Rosa astrologica.}}{Ad pag. 299. \9040\024 Rosa astrologica.}

Figura pessime in codice exarata; duo circuli intimi, domiciliorum et exaltationum, in \Ln{5}unum coaluerant, et numerum quinque librarius restituerat circulum triplicitatum in duos resolvens. Nec paucae mendae in numeros irrepserant, sicut facile videbit qui figuram emendatam versionis cum figura codicis, t. III, p. 244 impressa, comparaverit. — Ob spatii defectum in versione haec symbola adhibui, quibus astronomi hodierni utuntur:
\begin{LBlock}{13.4mm}{32.1mm}
\DL{\mbox{}\rlap{\hspace*{17.50mm}\smash{\llap{{♄}}}}\rlap{\hspace*{19.60mm}\smash{\rlap{Saturnus}}}\rlap{\hspace*{56.33mm}\smash{\llap{{⊙}}}}\rlap{\hspace*{58.57mm}\smash{\rlap{Sol}}}\rlap{\hspace*{97.80mm}\smash{\llap{{☾}}}}\rlap{\hspace*{100.00mm}\smash{\rlap{Luna}}}}
\DL{\mbox{}\rlap{\hspace*{17.50mm}\smash{\llap{{♃}}}}\rlap{\hspace*{19.60mm}\smash{\rlap{Iupiter}}}\rlap{\hspace*{56.33mm}\smash{\llap{{♀}}}}\rlap{\hspace*{58.57mm}\smash{\rlap{Venus}}}\rlap{\hspace*{97.80mm}\smash{\llap{{☊}}}}\rlap{\hspace*{100.00mm}\smash{\rlap{Nodus ascendens (\textit{Caput})}}}}
\DL{\mbox{}\rlap{\hspace*{17.50mm}\smash{\llap{{♂}}}}\rlap{\hspace*{19.60mm}\smash{\rlap{Mars}}}\rlap{\hspace*{56.33mm}\smash{\llap{{☿}}}}\rlap{\hspace*{58.57mm}\smash{\rlap{Mercurius}}}\rlap{\hspace*{97.80mm}\smash{\llap{{☋}}}}\rlap{\hspace*{100.00mm}\smash{\rlap{Nodus descendens (\textit{Cauda})}}}}
\end{LBlock}

« Familiaritas est planetis », ait \Name{Ptolemaeus}, \textit{Tetrab.} I, 18 (= I, 15 vers. Francof.), « cum partibus zodiaci propter domicilia, triplicitates, exaltationes, terminos et similes quasdam proprietates ». Has familiaritates figura codicis exhibere vult, additis faciebus quas \Name{Ptolemaeus} ignorat.\Ln{15}

\textbf{\textsf{Termini.}} — « Licet ipsum signum alienae sit potestatis et alterius habeat domicilium », ut \Name{Firmicus} II, 6 narrat, .« tamen partes eius quasi propriae singulis stellis dividuntur, quae partes \textit{fines} stellarum nominantur: hos fines Graeci \Gr{ὅρια} vocant ». Arabice \textit{ḥadd} (pl. \textit{ḥudūd}), unde apud astrologos nostros aevi medii \textit{termini}. Triplex de terminis seu finibus doctrina in \Ln{20}\textit{Tetrabiblo} I, 21 (= I, 18 et 19 vers. Francof.) traditur\PrNote{2}{309}{Quae Graeci astrologi de hac re sentierunt optime exponit \Name{Bouché-Leclercq}, \textit{L’astrologie} \textit{grecque}, p. 206-215.}. Prima \textit{Aegyptia}, quae, nulla apparenti ac certa ratione habita, gradus singulorum signorum inaequaliter per quinque planetas distribuit\PrNote{3}{309}{Hanc solam rationem habent \Name{Dorotheus} \Name{Sidonius}, \Name{Firmicus} et \Name{Paulus Alexandrinus}. Maxima quantitas planeti contingens est 12°, minima 2°.}. Altera \textit{Chaldaica}, ad triplicitatum gubernationem accommodata, gradus singulorum signorum hac ratione distribuit: 8° + 7° + 6° + 5° + 4° = 30°. Ptolemaeo neutra placet: Aegyptiam nimis irregularem iudicat, Chaldaicam simpliciorem et probabiliorem; \Ln{25}tamen Aegyptiae plus fidei tribuendum esse ob vetustam traditionem. Sed postea \textit{tertiam} doctrinam proponit, quam se invenisse dicit in « antiquo volumine aliqua ex parte vetustate consumpto », et Aegyptia rationaliorem. — Quamquam errores numeris codicis non desunt, facile cognoscitur hac nostra tabula terminos \Name{Ptolemaei} exhiberi: omnia emendavi ad fidem versionis \textit{Francofurtensis} Tetrabibli, a qua \Name{Bouché-Leclercq} (p. 211, nisus editione Graeco-Latina\Ln{30} a \Name{Iunctino} in \textit{Speculum Astrologiae} recepta) nonnisi in signo Geminorum discrepat, Iovi 6°, Marti 6° tribuens\PrNote{4}{309}{Ut Bouché-Leclercq, ita commentarius \Name{‘Alī} \Name{ibn Riḍwān} (Haly Heben Rodan), qui tamen in Tauro 2° assignat Saturno, 6° Marti, et in Piscibus 5° Marti ac Saturno.}.

Ratio Ptolemaica apud Graecos a solo \Name{Hephaestione Thebano} recepta videtur.

\textit{Quarta} ratio, \Gr{κατὰ τὴν ἑπτάζωνον} vocata, apud \Name{Vettium Valentem} occurrit.

Aegyptiam rationem plerumque Arabes sequuntur. Monet enim \Name{Albohazen} I, 5 (p. 15-16 \Nal{310}editt. 1551 et 1571): « Sapientes antiqui etsi discordes sint in terminis, et habeant quinque opiniones: quarum una est \textit{Aegyptiorum}, alia \textit{Ptolemaei}, tertia illorum de \textit{Babylonia}, quarta \textit{Indorum}, quinta \textit{Attarathyh}: tamen opinio maioris partis, et magis veridica et magis experta est opinio Aegyptiorum, quoniam pauci utuntur terminis Ptolemaei, aliorumque opiniones \Ln{5}penitus respuunt omnes, nec eas inspicere dignantur: quia sunt a veritate remotae ». \Name{Albumasar}, \textit{Introductorium} V, 8: « alii.... sunt egyptiorum termini, alii caldeorum, alii Ptholomei, alii Aristotue, alii indorum »; sed monet Aegyptios potissimum adhiberi\PrNote{1}{310}{Postea disserit V, 9 de terminis egyptiorum; V, 10 de terminis indorum. Caput V, 11 de terminis caldeorum inscribitur, sed de triplicitatibus agit.}. \Name{Alchabitius} I, 8 (f. aa 5,v. edit. 1485) « terminos egyptiorum et dicuntur esse Hermetis » dumtaxat praebet; et \Name{‘Alī ibn Riḍwān}, in commentario in Tetrabiblum, affirmat: « Hermes, \Ln{10}Dorotheus, et Mellius\PrNote{2}{310}{L. Vellius, i. e Wālis (\Gr{Οὐάλης}, Vettius Valens).} et alii astrologi excollegerunt terminos egyptianos magis quam alios ».

\textbf{\textsf{Triplicitates.}} — Graecorum \Gr{τρίγωνα}, Latinorum \textit{trigona} vel \textit{triquetra}, Arabum \textit{muthallathāt} (sing. \textit{muthallathah}), quod interpretes nostri aevi medii plerumque satis inepte \textit{triplicitates} verterunt. Duodecim zodiaci signa in quatuor triangula aequilatera divisa sunt, ita ut \Ln{15}singulis nonnisi signa eiusdem sexus (masculini aut feminini) continerentur. Cuique triangulo bini planetae tanquam domini praesunt, quibus tertius planeta quasi socius additur; dominorum (\Gr{οἰκοδεσπόται} seu \Gr{τριγωνοκράτορες}, \textit{rabb} pl. \textit{arbāb}) alter die alter noctu potestatem (\Gr{οἰκο}- \Gr{δεσποτεία}) gerit. In figura pars circuli exterior dominos diurnos indicat, interior nocturnos. Triplicitatum enim schema hoc est:
\begin{LBlock}{0.0mm}{34.1mm}
\DL{\mbox{}\rlap{\hspace*{18.62mm}\smash{\llap{I\textsuperscript{a}, ignea:}}}\rlap{\hspace*{20.84mm}\smash{\rlap{Aries}}}\rlap{\hspace*{51.80mm}\smash{\rlap{Sole (die)}}}\rlap{\hspace*{94.02mm}\smash{\llap{II\textsuperscript{a}, terrea:}}}\rlap{\hspace*{96.06mm}\smash{\rlap{Taurus}}}\rlap{\hspace*{128.69mm}\smash{\rlap{Venere (d.)}}}}
\DL{\mbox{}\rlap{\hspace*{20.84mm}\smash{\rlap{Leo}}}\rlap{\hspace*{39.41mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,37.6pt) -- (0,0);}}}}}\rlap{\hspace*{41.10mm}\smash{\rlap{cum}}}\rlap{\hspace*{49.39mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,0) -- (0,37.6pt);}}}}}\rlap{\hspace*{51.80mm}\smash{\rlap{Iove (noctu)}}}\rlap{\hspace*{96.06mm}\smash{\rlap{Virgo}}}\rlap{\hspace*{116.31mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,37.6pt) -- (0,0);}}}}}\rlap{\hspace*{118.02mm}\smash{\rlap{cum}}}\rlap{\hspace*{126.23mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,0) -- (0,37.6pt);}}}}}\rlap{\hspace*{128.69mm}\smash{\rlap{Luna (n.)}}}}
\DL{\mbox{}\rlap{\hspace*{20.84mm}\smash{\rlap{Sagittarius}}}\rlap{\hspace*{51.80mm}\smash{\rlap{Saturno}}}\rlap{\hspace*{96.06mm}\smash{\rlap{Capricornus}}}\rlap{\hspace*{128.69mm}\smash{\rlap{Marte}}}}
\DL{\mbox{}\rlap{\hspace*{18.66mm}\smash{\llap{III\textsuperscript{a}, aerea:}}}\rlap{\hspace*{20.84mm}\smash{\rlap{Gemini}}}\rlap{\hspace*{51.80mm}\smash{\rlap{Saturno (d.)}}}\rlap{\hspace*{94.78mm}\smash{\llap{IV\textsuperscript{a}, aquea:}}}\rlap{\hspace*{96.20mm}\smash{\rlap{Cancer}}}\rlap{\hspace*{129.08mm}\smash{\rlap{Venere (d.)}}}}
\DL{\mbox{}\rlap{\hspace*{20.84mm}\smash{\rlap{Libra}}}\rlap{\hspace*{39.52mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,37.6pt) -- (0,0);}}}}}\rlap{\hspace*{41.22mm}\smash{\rlap{cum}}}\rlap{\hspace*{49.37mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,0) -- (0,37.6pt);}}}}}\rlap{\hspace*{51.80mm}\smash{\rlap{Mercurio (n.)}}}\rlap{\hspace*{96.20mm}\smash{\rlap{Scorpius}}}\rlap{\hspace*{116.63mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,37.6pt) -- (0,0);}}}}}\rlap{\hspace*{118.31mm}\smash{\rlap{cum}}}\rlap{\hspace*{126.72mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,0) -- (0,37.6pt);}}}}}\rlap{\hspace*{129.08mm}\smash{\rlap{Marte (n.)}}}}
\DL{\mbox{}\rlap{\hspace*{20.84mm}\smash{\rlap{Aquarius}}}\rlap{\hspace*{51.80mm}\smash{\rlap{Iove}}}\rlap{\hspace*{96.20mm}\smash{\rlap{Pisces}}}\rlap{\hspace*{129.08mm}\smash{\rlap{Luna}}}}
\end{LBlock}

\noindent In hac triplicitatum divisione nulla dissensio haberi videtur; cfr. \textit{Tetrab.} I, 19 (= I, 16 vers. Francof.), \Name{Firmicus} II, 11, \Name{Zahel} [= Sahl ibn Bishr] \textit{de interrogationibus} cap. I, p. 111,v. (Venetiis 1519, cum ‘Alī ibn Riḍwān), \Name{Albumasar} V, 11 (sub falso titulo « de terminis caldeorum »), \Name{Alchabitius} I, 4 (f. aa 3,v.—aa 4,r.), \textit{Propädeutik} 52-53, \textit{Mafātīḥ al-‘ulūm} \Ln{30}225–26 etc.\PrNote{3}{310}{De Graecorum doctrinis \Name{Bouché-Leclercq}, p. 199–205; de triplicitatum convenientia cum regionibus terrae iuxta doctrinam Ptolemaicam, ibid. p. 338-46.}.

\textbf{\textsf{Facies.}} — \Name{Ptolemaeo} ignotae, vocantur a Graecis \Gr{δεκανοί} vel etiam \Gr{πρόσωπα} « facies, effigies »\PrNote{4}{310}{Proprie sunt planetae habentes « faciem » seu potestatem in decanos; saepe tamen a decanis ipsis non distinguuntur.}; a Latinis veteribus \textit{decani}; ab Arabibus \textit{waǵh} (pl. \textit{wuǵūh}) « facies », \textit{ṣūrah} (pl. \textit{ṣuwar}) « imagines »\PrNote{5}{310}{Proprie hoc nomen designat \Gr{παρανατέλλοντα} \Name{Teucri}, scilicet constellationes quae cum dato decano ex horizonte ascendunt.}, \textit{darīǵān}\PrNote{6}{310}{Apud \Name{Alchabitium} IV, 11 (f. dd 6,r., ubi Latinus interpres \textit{adorogen} scripsit) planetam dominum decani significat. Vox Indica \textit{drekkāṇa}, ex Graeco orta.}, \textit{dahaǵ}\PrNote{7}{310}{Vox Persica decadem significans.}; ab astrologis aevi medii \textit{facies}, raro \textit{decani}. Sunt trientes signorum; signa enim zodiaci in ternas aequales partes, 10 graduum, \Ln{35}dividuntur, ita ut decani vel facies 12 × 3 = 36 sint. Apud Aegyptios peculiaribus Diis consacrati;\Nal{311} apud Graecos astrologos a vetusta traditione Aegyptia recedentes, Soli, Lunae et quinque planetis hac ratione tribuuntur, ut, initio sumpto a Marte cui primi 10° Arietis pertinent, reliqua sidera iuxta sphaerarum ordinem collocentur. Haec ratio \textit{Graecorum} praebetur figura nostri codicis; eadem apud \Name{Firmicum}\PrNote{1}{311}{II, 4; sed IV, 22 decanos Aegyptios, Diis consacratos, exponit.}, \Name{Paulum Alexandrinum}, \Name{Demophilum}, \Name{Alchabitium} (I, 8, f. aa 5,v.–aa 6,r.), \Name{‘Alī\Ln{5} ibn Riḍwān} (in \textit{Tetrab.} I, 22). \Name{Albumasar} V, 12, \textit{Propädeutik} p. 53, \Name{Albohazen} I, 3 (p. 3–4); eademque innituntur apud \Name{Pseudo-Abū Ma‘shar} prognostica de viris et mulieribus iuxta faciem quam ascendens tempore nativitatis occupabat\PrNote{2}{311}{Perperam p. 12-13, ubi de ascendentibus virorum agit, facies Arietis Saturno, Iovi, Marti tribuit qui sunt domini facierum Piscium; sed p. 63, de ascendentibus mulierum in Ariete agens, veros dominos enuntiat.}.

Praeter hanc rationem, quam \Name{Albohazen} I, 5 (p. 16) Graecorum appellat, et \Name{Albumasar} l. c. « iuxta Persas, Babilones et Egyptios », duae aliae ab Arabum scriptoribus memorantur.\Ln{10} « Similiter [sapientes antiqui] discordes sunt » inquit \Name{Albohazen} I, 5 (p. 16). « in faciebus, et habent tres opiniones: quarum una est \textit{Graecorum}, eaque est secundum ordinationem caelorum, incipiendo a Marte: alia est \textit{Indorum}, et est incepta super ordinationem triplicitatum: alia est \textit{Alkindi}\PrNote{3}{311}{Al-Kindī circa annum 260 heg. (873-74 Chr.) mortuus.}: quarum prima est magis veridica, et in illa concordant,\Ln{15} et ea utitur maior pars hominum ». — Indicam rationem docet \Name{Albumasar} V, 13; licet versio Latina impressa corruptelis laboret\PrNote{4}{311}{« Iam Indis aliter visum est licet eandem partitionem faciant, non tamen eundem ordinem in distributione sequuntur: tripartito siquidem omni signo secundam .5. domino: tertiam .9. per ordinem signorum trigoni. Ut {♈} primam {♂}: secundam {⊙}: tertiam {♃} atque in hunc modum. Idque ita recte facere putant ut trinorum per trigonos signorum domini trinis signorum partitionibus per ordinem imperent prior tamen distributio [i. e. Graeca] plurium usuum celebrata obtinuit ».}, certe colligitur dominos facierum esse septem planetas, ita dispositos ut primo sint planetae habentes domicilium\PrNote{5}{311}{De domiciliis vide infra, p. 313.} in signis primae triplicitatis (Ariete, Leone, Sagittario), postea qui domicilium in signis secundae triplicitatis (Tauro, Virgine, Capricorno) habeant etc.; series igitur haec est: Mars, Sol, Iupiter, Venus, Mercurius, \Ln{20}Saturnus, etc.

Ratio al-Kindī exponitur alio \Name{Albohazen} loco (II, 2, pag. 53), quo minime exspectanda erat: « Error porro in quo \Name{Alkindus} erravit, est quia negavit partitionem sapientum antiquorum ad facies signorum et dicit in illo suo libro 4. \textit{aphorismorum}\PrNote{6}{311}{Hunc librum eadem p. 53 \Name{Albohazen} ita memorat: « Erravit similiter [al-Kindī] in libro suo in 9. cap. 40 [sic] \textit{aphorismorum} ».} quod modo subjicimus de litera ad literam, sicut eo in libro est. Et quodlibet (inquit) signorum est divisum\Ln{25} in tres partes, et in qualibet parte sunt decem gradus, et hae partes nominatae sunt facies, quia sunt significatores facierum, et maior pars hominum dederunt primam faciem Arietis Marti, secundam Soli, et tertiam Veneri: et ita secundum ordinem istum in omnibus faciebus signorum per ordinem caelorum planetarum unum post alium, quousque ultima facies Piscium fiat Martis. Haec autem divisio non est bene posita, nec in se ipsa concordat: quia \Ln{30}ultimam faciem Piscium sequitur prima facies Arietis, et ita secundum hanc divisionem dantur duae facies una post alteram uni planetae. Erit autem divisio recta et integra, secundum intellectum nostrum, et sicut eam posuimus in libro nostro maiori qui dictus est \textit{Liber secretorum stellarum}: in quo fecimus divisionem facierum per ordinem signorum hoc modo: Primam faciem Arietis dedimus Marti qui est dominus\PrNote{7}{311}{Manifeste hic dominus significat habentem domicilium.} Arietis, secundam Veneri quae \Nal{312}est domina Tauri, tertiam Mercurio qui est dominus Geminorum, et ita consequenter usque ad finem signorum: simili modo primam faciem alterius signi ignei voluimus esse Martis, et fiet secundum hunc ordinem ultima facies Scorpionis Iovis qui est dominus Piscium, et ultima facies Piscis similiter Iovis qui est dominus Piscis, et revertitur divisio primae faciei \Ln{5}id est, Arietis ad Martem. Hactenus Alkindus »\PrNote{1}{312}{\Name{Albohazen} haec monet: « Ego autem dico quod ille qui redarguit, non sane intellexit, quia ultima facies Piscium, et prima facies Arietis sequuntur se mutuo, et sunt unius planetae: quod non accidit in omnibus 12. signis nisi in hoc solo: quodque ipse non vidit nec animadvertit in partitione sua, quia facies sequuntur se in tribus locis ad Saturnum, una vice in signo Cancri, altera in signo Scorpionis, et terra [sic] in Piscibus ».}.

De decanis iuxta Graecos astrologos disseruit \Name{Bouché-Leclercq} p. 215–35, qui iure etiam p. 43–44 Aegyptiam decanorum originem vindicat, sicut \Name{Fr. Boll}, \textit{Sphaera}, p. 81, 336–37 et 373, contra sententiam eorum (\Name{Hommel} et \Name{Winckler}) qui, textus arbitrario emendantes et explicantes, decanorum inventionem Babyloniis tribuunt. Monendum etiam Aegyptiis\Ln{10} veteribus decanos fuisse aequatoris caelestis divisionem, non eclipticae (\Name{Bouché-Leclercq} p. 220, \Name{Boll} p. 316).

Scriptor Syrus \Name{Bardesanes}, anno 154 Chr. natus et 222 mortuus, facies appellat Graeco nomine \textit{deqansē} \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}}\PrNote{2}{312}{\Name{Bardesane} \textit{l’astrologue, Le livre des lois} \textit{des pays, texte syriaque et traduction française} \textit{par F. Nau}, Paris 1899, p. 26, l. 18 textus (p. 53 versionis).}; saec. XI aut XII Chr. liber \textit{Causae Causarum} \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}} et \textit{parṣūphē} \RtoL{\Wd{SY}{ܦܪ̈ܨܘܦܐ}} (\Gr{πρόσωπα}). Sed apud \Name{Barhebraeum}, \textit{Astr. Syr.}, p. 102 et 230 text., 86 et 198 vers., \Ln{15}vox \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}} \textit{stellas fixas} designat, quod mirum satis est et hoc modo mihi explicandum videtur. Frequenter apud astrologos Graecos occurrunt conspectus constellationum cum singulis decanis exorientium (\Gr{τὰ παρανατέλλοντα}) sicut ex \Name{Teucri} fragmentis\PrNote{3}{312}{Apud \Name{Boll}, p. 16-21; cfr. versus Iohannis \Name{Camateri} (\Gr{ὁ Καματηρός}, XII saec.), ibid. p. 25-30, et \Name{Abū Ma‘shar} Arabice ac Germanice ibidem p. 490-539.} multisque aliis scriptis elucet; item conspectus eorum quos \Gr{παρανατέλλοντες} vocabant, scilicet stellarum fixarum notabiliorum (\Gr{λαμπροὶ ἀστέρες}) simul cum dato signo aut dato zodiaci gradu\PrNote{4}{312}{Exempla apud \Name{Boll} p. 6, 23-24, 368, 394.} aut etiam cum dato \Ln{20}decano ascendentium. Magni enim momenti haec \Gr{παρανατέλλοντα} « coascendentia [signa] » et \Gr{παρανατέλλοντες} « coascendentes [stellae] » erant in praedictionibus; qua re \Name{Demophilus} apud \Name{Porphyrii} \textit{Introductionem in Cl. Ptolemaei opus de effectibus astrorum}, Basileae 1559 (in calce commentarii Pseudo-Procli in Tetrabiblum), p. 199 monet: \Gr{Ὑπόκενται τούτοις τοῖς} \Gr{δεκανοῖς οἱ εἰρημένοι ἐν τῷ ζοδιακῷ κύκλῳ παρανατέλλοντες} « subiacent his decanis [stellae] quae \Ln{25}dicuntur coascendentes zodiaco »\PrNote{5}{312}{De usu particulae \Gr{ἐν} post \Gr{παρανατέλλειν} vide \Name{Boll} p. 78.}; \Name{Paulus Alexandrinus}, IV Chr. saec., caput habet \Gr{περὶ τῶν λϛ}ʹ \Gr{δεκανῶν καὶ τῶν παρανατελλόντων ἐν αὐτοῖς ἀστέρων καὶ τῶν προσώπων αὐτῶν} « de 36 decanis, et stellis cum iis ascendentibus, et planetis decanorum dominis » (apud \Name{Bouché-Leclercq} p. 227, adn. 3); \Name{Pseudo-Ptolemaeus} in \Gr{Καρπός} vel \textit{Centiloquio}, nr. 95: \Gr{κιν}- \Gr{δυνεύει τὰ παρανατέλλοντα ἑκάστῳ δεκανῷ δηλοῦν τὴν προαίρεσιν τοῦ γεννωμένου καὶ τὴν τέχνην ἣν} \Ln{30}\Gr{μετέρχεται} « [constellationes] cum singulis decanis exorientes possunt inclinationem nati et artem ad quam tendit significare »; et apud Byzantinum astrologum quemdam \Gr{τῶν παρανατελ}- \Gr{λόντων τὰ δεκανικὰ ἀποτελέσματα} « coascendentium [stellarum aut constellationum] decanicos effectus » memoratos invenimus. Maior exemplorum copia apud \Name{Boll}, p. 77, 78, 79. Unde factum est ut \Gr{οἱ παρανατέλλοντες} \textit{stellas fixas} significaret, nunquam planetas. — Ex iam frequenti\Ln{35} decanorum cum constellationibus singulisque stellis connexione nova significatio vocis \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}} oriri potuit.

\Nal{313}\textbf{\textsf{Domicilia.}} — Graece \Gr{οἶκοι} et etiam \Gr{τόποι}, \textit{domicilia} apud Latinos veteres, Arabice \textit{bayt} (pl. \textit{buyūt}), \textit{domus} et \textit{domicilia} iuxta astrologos nostros aevi medii. Post \Name{Ptolemaeum} (\textit{Tetrab.} I, 18 = I, 15 vers. Francof.) nulla est de domiciliis inter astrologos dissensio; duodecim zodiaci signa ita septem planetis distributa sunt, ut Sol ac Luna singula, reliqui bina \Ln{5}sortiantur signa, quasi domus suas quibus libere gaudeant (\Gr{χαίρειν}). Est ergo planeta dominus (\Gr{οἰκοδεσπότης}, \textit{ṣāḥib, rabb}) domicilii sui. Ut ex ipsa figura elicitur, domicilia haec sunt:
\begin{LBlock}{11.7mm}{54.2mm}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Leo — Soli}}}\rlap{\hspace*{58.14mm}\smash{\rlap{Sagittarius}}}\rlap{\hspace*{76.46mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{78.85mm}\smash{\raisebox{-.55\baselineskip}{\rlap{Iovi}}}}\rlap{\hspace*{98.87mm}\smash{\rlap{Libra}}}\rlap{\hspace*{112.90mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{115.91mm}\smash{\raisebox{-.55\baselineskip}{\rlap{Veneri}}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Cancer — Lunae}}}\rlap{\hspace*{58.14mm}\smash{\rlap{Pisces}}}\rlap{\hspace*{98.87mm}\smash{\rlap{Taurus}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Capricornus}}}\rlap{\hspace*{34.21mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{36.17mm}\smash{\raisebox{-.55\baselineskip}{\rlap{Saturno}}}}\rlap{\hspace*{58.14mm}\smash{\rlap{Scorpius}}}\rlap{\hspace*{76.59mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{78.95mm}\smash{\raisebox{-.55\baselineskip}{\rlap{Marti}}}}\rlap{\hspace*{98.87mm}\smash{\rlap{Gemini}}}\rlap{\hspace*{112.84mm}\smash{\makebox[0pt][c]{\smash{\raisebox{-16.6pt}{\tikz\draw[line width=.55pt,decorate,decoration={brace,amplitude=2.3pt}] (0,25.8pt) -- (0,0);}}}}}\rlap{\hspace*{115.23mm}\smash{\raisebox{-.55\baselineskip}{\rlap{Mercurio}}}}}
\DL{\mbox{}\rlap{\hspace*{13.67mm}\smash{\rlap{Aquarius}}}\rlap{\hspace*{58.14mm}\smash{\rlap{Aries}}}\rlap{\hspace*{98.87mm}\smash{\rlap{Virgo}}}}
\end{LBlock}

\noindent Cfr. \Name{Bouché-Leclercq} p. 182–92; \Name{Boll} p. 233–34; \Name{Firmicus} II, 2; \Name{Albumasar} V, 3; \Name{Alchabitius} I, 2 (f. aa 3); \textit{Propädeutik} p. 50; \textit{Mafātīḥ al-‘ulūm} p. 225; \Name{Muḥammad as-Sūsī}, \textit{al-Mumta‘}, fasc. IX, p. 4 et 8, etc.

\textbf{\textsf{Exaltationes.}} — Graecorum \Gr{ὑψώματα}, \textit{sublimitates} Plinii, \textit{altitudines} Firmici, Arabum \Ln{15}\textit{sharaf} (pl. \textit{ashrāf}) « elatio, dignitas, gloria », unde apud astrologos aevi medii \textit{exaltationes}\PrNote{1}{313}{\Name{Albumasar} V, 5-7 eas \textit{principatus} vocat; ait etiam in initio 5\textsuperscript{i} capitis: « deinceps eam stellarum dignitatem quam nos principatum vocamus sive regnum alii sive potestatem seu quo alio nomine appellent persequi ordo postulat ».}. Exaltatio est zodiaci signum in quo planeta maximam suam potestatem obtinet (ita \Name{Ptolemaeus}, \textit{Tetrab.} I, 20 = I, 17 vers. Francof.; \textit{Propädeutik} p. 50–51; \textit{Mafātīḥ al-‘ulūm} p. 225), vel peculiaris gradus illius signi (ut plerique astrologi sentiunt). De signibus omnes concordant; de gradibus sola fortasse dissensio in exaltatione Saturni. Numeri qui colliguntur \Ln{20}ex \Name{Albumasar} V, 5 (« de stellarum principatu iuxta ceteros astrologos »), \Name{Alchabitio}, I, 3 (f. aa 3,v.), \Name{al-Akhḍarī} p. 61–63, \Name{Muḥammad as-Sūsī} l. c., Iudaeo \Name{Ibn ‘Ezrā} (\textit{Opera} \textit{astrologica}, Venetiis 1507, p. \textsc{iv} sq.), et hoc nostro codice Escurialensi (ubi in Cancro false \AR{يد} 14° pro \AR{يه} 15°) omnino concordant quantitatibus in poemate \Name{Dorothei Sidonii} expositis\PrNote{2}{313}{Vide \Name{Bouché-Leclercq} p. 195 (p. 192-199 Graecam exaltationum doctrinam enarrat).}:
\begin{LBlock}{25.4mm}{58.4mm}
\DL{\mbox{}\rlap{\hspace*{27.40mm}\smash{\rlap{Solis}}}\rlap{\hspace*{45.17mm}\smash{\llap{in}}}\rlap{\hspace*{52.55mm}\smash{\llap{19°}}}\rlap{\hspace*{54.60mm}\smash{\rlap{Arietis}}}\rlap{\hspace*{79.60mm}\smash{\rlap{Martis}}}\rlap{\hspace*{97.31mm}\smash{\llap{in}}}\rlap{\hspace*{104.73mm}\smash{\llap{28°}}}\rlap{\hspace*{106.88mm}\smash{\rlap{Capricorni}}}}
\DL{\mbox{}\rlap{\hspace*{27.40mm}\smash{\rlap{Lunae}}}\rlap{\hspace*{45.17mm}\smash{\llap{»}}}\rlap{\hspace*{52.55mm}\smash{\llap{3°}}}\rlap{\hspace*{54.60mm}\smash{\rlap{Tauri}}}\rlap{\hspace*{79.60mm}\smash{\rlap{Veneris}}}\rlap{\hspace*{97.31mm}\smash{\llap{»}}}\rlap{\hspace*{104.73mm}\smash{\llap{27°}}}\rlap{\hspace*{106.88mm}\smash{\rlap{Piscium}}}}
\DL{\mbox{}\rlap{\hspace*{27.40mm}\smash{\rlap{Saturni}}}\rlap{\hspace*{45.17mm}\smash{\llap{»}}}\rlap{\hspace*{52.55mm}\smash{\llap{21°}}}\rlap{\hspace*{54.60mm}\smash{\rlap{Librae}}}\rlap{\hspace*{79.60mm}\smash{\rlap{Mercurii}}}\rlap{\hspace*{97.31mm}\smash{\llap{»}}}\rlap{\hspace*{104.73mm}\smash{\llap{15°}}}\rlap{\hspace*{106.88mm}\smash{\rlap{Virginis}}}}
\DL{\mbox{}\rlap{\hspace*{27.40mm}\smash{\rlap{Iovis}}}\rlap{\hspace*{45.17mm}\smash{\llap{»}}}\rlap{\hspace*{52.55mm}\smash{\llap{15°}}}\rlap{\hspace*{54.60mm}\smash{\rlap{Cancri}}}}
\end{LBlock}

\noindent Tamen Saturni exaltatio collocatur in 20° (pro 21°) Librae a \Name{Plinio}\PrNote{3}{313}{\textit{Hist. Nat.} II, 16, qui falso sublimitatem Solis in XXIX (pro XIX) parte Arietis, Lunae in IV (pro III) Tauri, Veneris in XVII (pro XXVII) Piscium.}, \Name{Firmico} (II, 3) et Indico \Name{Varāha-Mihira}\PrNote{4}{313}{\textit{Laghu-Jātaka}, apud A. \Name{Weber}, \textit{Zur Geschichte der indischen Astrologie} (Indische Studien, t. II, 1853), p. 277 sq.; item apud \Name{al-Bīrūnī}, \textit{India}, t. II, p. 217 vers. ({⊙} in 10° Arietis). Indi exaltationis signum vocant \textit{uccastha}, peculiarem exaltationis gradum \textit{paramoccastha}.}; quod igitur pervetustus error videtur.

\Ln{30}\Name{Al-Bal‘amī}, qui anno 352 heg. (963 Chr.) annales aṭ-Ṭabarī Persice in epitomen redegit, has exaltationes putat fuisse loca planetarum tempore quo mundus creatus est\PrNote{5}{313}{\textit{Chronique d’Abou Djafer Mohammed....} \Name{Tabari}, \textit{traduite sur la version persane d’Abou} \textit{’Ali Mohammed....} \Name{Bel’ami} \textit{par H. Zotenberg}, Paris 1867-74, t. I, p. 3.}; eius numeri nostris quadrant, praeter Solem in 29° Arietis collocatum.

\Name{Albumasar} V, 5, \Name{Alchabitius} l. c., codex Escurialensis, \textit{Mafātīḥ al-‘ulūm} l. c., etiam nodis Lunae exaltationem tribuunt, Capiti nempe in 3° Geminorum, Caudae in 3° Sagittarii.\Ln{35} Quod apud Graecos non reperi.

\Nal{314}Stellarum principatus « iuxta \Name{Hermetem} post Abidemon » docet \Name{Albumasar} V, 7, quae non differunt a Ptolemaicis iam ab ipso \Name{Albumasar} V, 6 expositis (« de stellarum principatu iuxta Ptholomeum »).

Loco diametraliter exaltationi opposito planeta minima auctoritate gaudet; locus ille igitur \Ln{5}vocatur \Gr{ταπείνωμα, ταπείνωσις}, raro \Gr{κοίλωμα} a Graecis, \textit{deiectio} a Latinis, \textit{hubūṭ} ab Arabibus, \textit{casus} ab astrologis aevi medii.
\NHead{T36}{\textit{Ad pag. 300.} — \textbf{Signa annorum ac mensium Arabum.}}{Ad pag. 300. \9040\024 Signa annorum ac mensium Arabum.}

Tabula priores 210 annos tantum complectitur, quia post 210 annos signa pristino ordine repetuntur; v. t. I, p. 323. In hac tabula conficienda \Name{Maslamah} artificio ab Albateniano \Ln{10}diverso usus est; de industria signa annorum tam singulorum quam collectorum unitate minuit, signa mensium unitate auxit. Hoc modo igitur operandum est: si initium cuiusvis mensis cuiuslibet anni hegirae quaeris, signo anni adde signum mensis; si autem anni initium quaeris, eius signo adde signum primi mensis (al-muḥarram) i. e. 1. — Ut exemplum praebeam, quaero initium anni 680. Est 680 = (210 × 3) + 50; ergo cum 50 in tabulam intro, cui respondet \Ln{15}signum 1. Addito 1, quod est signum al-muḥarram, provenit 2; qua re initium anni 680 fuit feria secunda seu die Lunae.

Simplicius erat, quoniam Maslamah annum 0 habet, nihil signis annorum detrahere nihilque signis mensium addere. — Tabula huic aequalis est in initio versionis Hispanicae tabularum \Name{az-Zarqālī} (\textit{Libro de las tablas del Zarquiel}), f. 94,r. eiusdem codicis quo versio \Ln{20}Hispanica Albatenii continetur.
\NHead{T37}{\textit{Ad pag. 301.} — \textbf{Signa Arabum et Persarum.}}{Ad pag. 301. \9040\024 Signa Arabum et Persarum.}

I. \textbf{\textsf{Signa Arabum.}} — Sicut in tabula praecedenti, signa annorum sunt unitate deminuta, mensium aucta. Eodem igitur modo operandum; sed divisio per 210 vitatur. Tamen prior tabula perpetua vocari potest.

\Ln{25}II. \textbf{\textsf{Signa Persarum.}} — Inserviunt ad aeram Iezdegerdis, cuius anni semper 365 dies complectuntur; et quoniam 365 = (7 × 52) + 1, manifeste post 7 annos absolutos signa pristino ordine repetuntur, septennisque cyclus in perpetuum sufficit. Usus tabulae igitur hic: Numerum dati anni per 7 divide; residuum indicabit columnam ex qua signum sumendum. Quaeritur initium mensis tīr-māh anni 200; est 200 = (7 × 28) + 4, ergo ex IV columna numerus 5 \Ln{30}eruitur, qui significat illum mensem incepisse feria quinta seu die Iovis. — Menses Persarum tricenis constant diebus; quinque dies intercalares, iuxta communem usum, post finem ābān-māh collocantur, sicut ex ipsa tabula colligitur. Sunt tamen inter Arabicos astronomos qui dies intercalares, commodi causa, in finem anni reiiciant, ut \Name{Oloug Beg} p. 20 text., 19 vers., facit.
\NHead{T38}{\textit{Ad pag. 302.} — \textbf{Signa Syrorum seu Romanorum.}}{Ad pag. 302. \9040\024 Signa Syrorum seu Romanorum.}

\Ln{35}De nomine \textit{as-Suryān} « Syri » et de mensium nominibus Latinis in hac tabula breviter egi p. 308.

Pars tituli: « \textit{intercalatione mense Decembri posita iuxta methodum Romanorum} » est ineptissima interpolatio; signa ipsa tabulae ostendunt intercalationem semper in fine Februarii\Nal{315} positam esse, nam annis communibus (quibus Februarius 28 = 7 × 4 dies complectitur) signa Februarii et Martii aequalia sunt, annis bisextilibus (quia 29 = 7 × 4 + 1) signum Martii unitate superat Februarii signum. Signa autem Ianuarii tribus semper Decembris excedunt; December enim 31 = (7 × 4) + 3 diebus constat. — At insulsus lector, cum bisextiles in tabula\Ln{5} indicatos vidisset inter columnam Decembris et columnam Ianuarii, tabulae constructionem non intelligens putavit intercalationem fieri in fine Decembris mensemque haberi 32 dierum. Inaudita prorsus res in chronologicis! Sed magis etiam mirum eundem stultissimum errorem propagatum fuisse serioribus Hispaniae et Africae occidentalis de rebus astronomicis et chronologicis scriptoribus. Iussu Alphonsi X anno circiter 1272 Chr. conscribentes \textit{Libro de las} \Ln{10}\textit{taulas alfonsíes}, de annis Romanis haec narrant \Name{Yhuda filius Moysis} et \Name{Rabiçag} \Name{Aben Cayut} (cap. II; in \textit{Libros del saber de astronomia}, t. IV, p. 121): « Dissentiunt de mense cui dies bissextus addere debeant; alii enim mensi Decembri eum addunt, alii Februario. Ita [seu Februario] nunc Romani omnes hoc nostro tempore faciunt; ita nos quoque his nostris tabulis constituimus »\PrNote{1}{315}{« Et son desacordados en el mes do an de annadir el bissiesto. porque ay algunos dellos que lo annaden en el mes de deciembre. et otros ay que lo annaden en el mes de hebrero. Et ansí lo fazen agora todos los romanos en este nuestro tiempo. et assí lo possiemos nos en estas nuestras tablas ».}. \Name{Muḥammad as-Sūsī}, \textit{al-Mumta‘ fī sharḥ al-maqna‘}, Fez 1313 heg., fasc. III, p. 3, de anno \textit{‘aǵamiyyah} « peregrino » seu Iuliano\PrNote{2}{315}{Qui a Ianuario orditur; annum aerae Seleucidarum, ab Octobri incipientem, vocat annum Romanorum.}\Ln{15} agens, in commentario ad versum:
\begin{LBlock}{24.2mm}{58.3mm}
\DL{\mbox{}\rlap{\hspace*{95.54mm}\smash{\makebox[0pt][c]{\AR{ايّامُها سَهْصٌ ورُبْعٌ كَبْسَا}}}}\rlap{\hspace*{53.18mm}\smash{\makebox[0pt][c]{\AR{وزاده الرومُ سُباطَ حِسَّا}}}}}
\end{LBlock}

\noindent dicit: « quarta pars diei ob intercalationem quam in quarti anni fine invenimus, ita ut tunc annus 366 dierum sit; idque est quod pervulgatum habetur (\AR{هاذا هو المشهور}). Romani autem \Ln{20}hanc quartam non in fine anni sed in fine subāṭ sive Februarii addunt, qui quarto anno 29 fit dierum ». Item VI, 1: « quia December fit 32 dierum anno intercalationis ». Ipse \Name{Muḥammad as-Sūsī}, \textit{al-Maṭla‘ ‘alà masā’il al-maqna‘} (in marg. operis praecedentis), V, 4-5, in eundem versum: \AR{وزاده الروم سباط اي ان نصارى مدينة رومة يزيدون هذا اليوم الذي ينشأ من الكبس في آخر شهر سباط وهو فبرائر ..... واما اليونانيون\LR{\PrMark{3}} والاسكندريون فانهم يزيدونه في آخر دجنبر فيكون من اثنين وثلاثين يوما وهو المشهور المعمول\LR{\PrMark{4}} به عندنا وتركنا ذكره في البيت لشهرته ولم نذكر الا خلافه}\PrText{3}{315}{Ita recte in editione huius libelli \textit{al-maṭla‘} impressa Tuneti 1302 heg., minus bona quam Maroccana. Editio Fez \AR{اليمانيون}. — Libellus scriptus est anno 1947 Seleucidarum (inc. 1 Oct. 1635 Chr.) seu 1046 heg. (inc. 4 Iunii 1636), ut auctor monet V, 6 marg. (= p. 11 ed. Tunet.).}\PrText{4}{315}{Ita ed. Tunet.; Maroccana \AR{والعمل}.}\Ln{25} « [Verba versus] \textit{et Romani eum} \textit{mensi subāṭ addunt} significant Christianos urbis Romae hunc diem ex intercalatione exorientem addere in fine subāṭ sive Februarii ..... Sed Graeci et Alexandrini eum addunt in fine Decembris, qui tunc fint 32 dierum; hoc est quod pervulgatum est et apud nos adhibetur, sed ob ipsam suam celebritatem id in versu non memoravi, alterum usum dumtaxat \Ln{30}exponens ». — Similiter \Name{Muḥammad ibn aṭ-Ṭayyib al-‘Alamī} (m. anno 1134 aut 1135 heg.), \textit{al-Anīs al-muṭrib fīman laqītuhu min udabā’ al-Maghrib}, Fez 1315 heg., p. 112, fortuito nominibus « Romanis » (\AR{بالرومية}) mensium anni « peregrini » memoratis\PrNote{5}{315}{\textit{Yannā’ir, fabrā’ir, mārs, ibrīl, māyuh,} \textit{yunyuh, yulyuh, ghusht, shutanbir, aktūbir, nuwanbir, duǵanbir}. De quibus nominibus egi p. 201–03.}, docet: « sed December interdum, scilicet intercalationis anno, 32 dierum est », et Februarium semper 28 dierum facit. — Demum XI aut XII saeculo heg. (XVII aut XVIII Chr.) \Name{Saḥnūn al-Wānsharīshī} p. 16: « [ex quartis partibus diei] colligitur quatuor annis dies, qui additur\Nal{316} in fine Decembris, ita ut hic 32 dierum fiat anno bisextili ...... Dies anni peregrini 365 sunt et quarta diei; haec autem [$\qfrac{1}{4}$] est quantitas qua Sol, in occasu noctis sabbathi, tardavit Iosuae (salus aeterna ei) contra Gigantes (\textit{al-ǵabābirah}) pugnanti; nec tardavit nisi timens \Ln{5}ne sabbathum ingrederetur ac pugna ob hoc impediretur. Quartis diei partibus collectis, quatuor annis dies integer tibi exoritur, qui additur in fine illius quarti anni, bisextilis vocati, ita ut 366 dierum fiat. Peregrini Hispaniae (\textit{‘aǵam al-andalus}) illum diem in fine Decembris collocant; qua re Ianuarius anni intercalationem sequentis intrat tertio die respectu initii anni cui dies ille in fine adiectus est ».

\Ln{10}Quoniam primus mensis in tabula October, et Octobris signum primo anno 2, certum est hic aeram Dhū ’l-qarnayn vel Seleucidarum iuxta \textit{communem} usum (ab \Name{Albatenii} diversum) considerari, cuius initium feria secunda vel die Lunae 1 Octobris 312 ante Chr. n. Tabula hoc etiam ab Albateniana p. 8 differt, quod signa iusta, non de industria unitate deminuta, praebet. Congruit tabulis \Name{al-Bīrūnī}, \textit{Chron.} p. 195 text., 175 vers., et \Name{Oloug} \Ln{15}\Name{Beg} p. 18 text., 17 vers., qui tamen commodum conspectum numerorum per 28 divisibilium non praebent. De hoc cyclo 28 annorum v. t. I, p. 323.
\NHead{T39}{\textit{Ad pag. 303.} — \textbf{Signa Coptorum.}}{Ad pag. 303. \9040\024 Signa Coptorum.}

Quid haec aera Coptica sit, annis fixis seu Iulianis praedita, non bene liquet. Ex signo primi mensis thot (\textit{tūt}) elucet aerae initium fuisse feria sexta seu die Veneris; quod tam \Ln{20}aerae Augusti ab \Name{al-Battānī} memoratae (t. I, p. 244-45) quadrat, quam aerae Diocletiani hodie etiam apud Coptos vigenti, cuius epocha dies Veneris 29 Augusti 284 Chr. n. Verisimile tamen est in auctoris (\Name{Maslamah}?) mente aeram \textit{Diocletiani} fuisse, quia haec in tabula sequenti indicatur. Nec obliviscendum nullius usus fere esse apud Arabes aeram Augusti (t. I, p. 245).
\NHead{T40}{\Ln{25}\textit{Ad pag. 304–305.} — \textbf{Aerarum in alias conversio.}}{Ad pag. 304\9040\023305. \9040\024 Aerarum in alias conversio.}

Quales hae aerae sint certissime e prima tabula colligitur. Epocha hegirae sit 15 Iulii 622 Chr., iuxta astronomorum Arabicorum et tabularum praecedentium usum; id est 196\textsuperscript{o} die anni incepti 622, vel post Chr. n. 621 annis Iulianis absolutis et 196 diebus. Titulus columnae Romanae\PrNote{1}{316}{De voce \textit{as-Suryān} « Syri » p. 305 occurrenti, vide p. 308 et 314.} ponit pro initio aerae Romanae intervallum 932 annorum Iulianorum, 9 mensium, \Ln{30}17 dierum ante hegiram; ergo
\begin{LBlock}{26.8mm}{46.8mm}
\DL{\mbox{}\rlap{\hspace*{51.12mm}\smash{\llap{932}}}\rlap{\hspace*{53.30mm}\smash{\rlap{anni Iuliani absoluti}}}\rlap{\hspace*{92.50mm}\smash{\makebox[0pt][c]{+}}}\rlap{\hspace*{101.67mm}\smash{\llap{287}}}\rlap{\hspace*{103.95mm}\smash{\rlap{dies}}}}
\DL{\mbox{}\rlap{\hspace*{28.84mm}\smash{\rlap{detractis}}}\rlap{\hspace*{51.12mm}\smash{\llap{621}}}\rlap{\hspace*{53.30mm}\smash{\rlap{annis Iulianis absolutis}}}\rlap{\hspace*{92.50mm}\smash{\makebox[0pt][c]{+}}}\rlap{\hspace*{101.67mm}\smash{\llap{196}}}\rlap{\hspace*{103.95mm}\smash{\rlap{diebus}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{45.86mm}\rule{67.65mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{51.12mm}\smash{\llap{311}}}\rlap{\hspace*{53.30mm}\smash{\rlap{anni Iuliani absoluti}}}\rlap{\hspace*{92.50mm}\smash{\makebox[0pt][c]{+}}}\rlap{\hspace*{101.67mm}\smash{\llap{91}}}\rlap{\hspace*{103.95mm}\smash{\rlap{dies ante Chr. n.}}}}
\end{LBlock}

\noindent Epocha aerae igitur 1 Octobris 312 ante Chr. n.; est aera \textit{Dhū ’l-qarnayn} vel \textit{Seleucidarum}, iuxta \textit{communem} usum.\Ln{35}

\Nal{317}Titulus columnae ponit inter aeram Coptorum et aeram hegirae spatium 337 annorum Iulianorum et 319 dierum. Ergo
\begin{LBlock}{18.9mm}{54.6mm}
\DL{\mbox{}\rlap{\hspace*{20.91mm}\smash{\rlap{epocha hegirae}}}\rlap{\hspace*{51.70mm}\smash{\llap{621}}}\rlap{\hspace*{53.84mm}\smash{\rlap{annis absolutis}}}\rlap{\hspace*{80.60mm}\smash{\makebox[0pt][c]{+}}}\rlap{\hspace*{89.95mm}\smash{\llap{196}}}\rlap{\hspace*{92.00mm}\smash{\rlap{diebus post Chr. n.}}}}
\DL{\mbox{}\rlap{\hspace*{20.91mm}\smash{\rlap{epocha aerae}}}\rlap{\hspace*{52.05mm}\smash{\llap{337}}}\rlap{\hspace*{54.05mm}\smash{\rlap{annis absolutis}}}\rlap{\hspace*{80.60mm}\smash{\makebox[0pt][c]{+}}}\rlap{\hspace*{89.95mm}\smash{\llap{319}}}\rlap{\hspace*{92.00mm}\smash{\rlap{diebus ante hegiram}}}}
\par\nointerlineskip\vspace{1pt}\noindent\rlap{\hspace*{46.22mm}\rule{44.03mm}{.4pt}}\par\nointerlineskip\vspace{2pt}
\DL{\mbox{}\rlap{\hspace*{51.60mm}\smash{\llap{283}}}\rlap{\hspace*{53.50mm}\smash{\rlap{anni absoluti}}}\rlap{\hspace*{80.60mm}\smash{\makebox[0pt][c]{+}}}\rlap{\hspace*{89.95mm}\smash{\llap{242}}}\rlap{\hspace*{92.00mm}\smash{\rlap{dies post Chr. n.}}}}
\end{LBlock}

\noindent Epocha igitur aerae Coptae, cum annus 284 Chr. bisextilis sit, incidit in diem Veneris 29 Augusti 284 Chr., quae est epocha aerae \textit{Martyrum} vel \textit{Diocletiani}.

Inter aeram hegirae et Persicam 9 annos \textit{vagos,} 11 menses, 9 dies tabula constituit, seu 3624 dies, qui sunt notum intervallum inter hegiram astronomorum Arabum et aeram \textit{Iezdegerdis} (cuius epocha dies Martis 16 Iunii 632 Chr.). Cfr. t. I, p. 69.\Ln{10}

\textit{Fractiones} sunt sexagesimae partes diei; ergo 45′ = $\qfrac{3}{4}$ diei.

\textit{Menses} Romani, Copti, Persici hac tabula semper \textit{tricenorum} dierum sumuntur. Annus Romanus et Copticus igitur 12 mensibus, 5 diebus et $\qfrac{1}{4}$ (vel 15′) diei constat; annus Persicus mensibus 12 et diebus 5. Inde intelligitur discrepantia — 5 dierum aut — 5 $\qfrac{1}{4}$ in intervallo \Ln{15}duarum subsequentium linearum quotiescumque a numero mensium 11 aut 12 + dierum \textit{x} transitur ad menses 1 aut 0 cum incremento anni integri; et intelligitur quoque cur sub 60 in columna Romana sint (990\textsuperscript{\textit{a}}) 12\textsuperscript{\textit{m}} 4\textsuperscript{\textit{d}} 30′, et sub 600 in columna Coptica (919\textsuperscript{\textit{a}}) 12\textsuperscript{\textit{m}} 4\textsuperscript{\textit{d}} 15′. — Tabula fortasse anno hegirae 600 absolvebatur. Ineptus \textit{interpolator} eam protrahere voluit; sed quae nuper exposui ignorans, in columnis Romana et Coptica operatus est quasi annus 12 \Ln{20}mensibus tantum conficeretur, et pro numeris iustis a me receptis posuit:
\begin{LBlock}{13.1mm}{63.1mm}
\DL{\mbox{}\rlap{\hspace*{31.68mm}\smash{\llap{1544}\rlap{\textsuperscript{\textit{a}}}}}\rlap{\hspace*{39.16mm}\smash{\llap{0}\rlap{\textsuperscript{\textit{m}}}}}\rlap{\hspace*{49.53mm}\smash{\llap{10}\rlap{\textsuperscript{\textit{l}}}}}\rlap{\hspace*{58.95mm}\smash{\llap{15}\rlap{′}}}\rlap{\hspace*{74.26mm}\smash{\makebox[0pt][c]{\smash{\rule[-16.6pt]{.4pt}{25.1pt}}}}}\rlap{\hspace*{89.57mm}\smash{\llap{928}}}\rlap{\hspace*{91.50mm}\smash{\rlap{(sic)}}}\rlap{\hspace*{103.00mm}\smash{\llap{1}\rlap{\textsuperscript{\textit{m}}}}}\rlap{\hspace*{113.17mm}\smash{\llap{13}\rlap{\textsuperscript{\textit{d}}}}}\rlap{\hspace*{122.91mm}\smash{\llap{0}\rlap{′}}}}
\DL{\mbox{}\rlap{\hspace*{31.68mm}\smash{\llap{1573}}}\rlap{\hspace*{39.16mm}\smash{\llap{1}}}\rlap{\hspace*{49.53mm}\smash{\llap{19}}}\rlap{\hspace*{58.95mm}\smash{\llap{0}}}\rlap{\hspace*{89.57mm}\smash{\llap{967}}}\rlap{\hspace*{91.50mm}\smash{\rlap{(sic)}}}\rlap{\hspace*{103.00mm}\smash{\llap{2}}}\rlap{\hspace*{113.17mm}\smash{\llap{21}}}\rlap{\hspace*{122.91mm}\smash{\llap{45}}}}
\end{LBlock}

Miro modo ambas has tabulas spurias etiam \textit{Versio Hispanica} praebet, f. 36,r., irreptas post concordantiam annorum hegirae et Romanorum; sed anni hegirae collecti dumtaxat \Ln{25}intervallum temporis a 330 ad 600 complectuntur. Columnarum tituli pro annis collectis hi sunt: 1.\textsuperscript{o} Annos de Alexandre el macedonio. que son bissiestos. 2.\textsuperscript{o} Annos de declacianos. et son bissiestos. 3.\textsuperscript{o} Annos de diezdeiart. et non son bissiestos. Titulus columnae Syrorum pro annis singulis: \Ln{30}Todos los annos bissiestos. Romanos et egipcianos. Scriptor codicis quid fractiones essent non intelligens, eas vocavit \textit{defflectiones}.
\NHead{T41}{\textit{Ad pag. 306–307.} — \textbf{Syzygiae in annis Arabicis.}}{Ad pag. 306\9040\023307. \9040\024 Syzygiae in annis Arabicis.}

In tabula coniunctionum, ultimae decem lineae motus latitudinis in codice mendis et lacunis refertae; earum restitutio facilis et calculo et comparatione cum numeris oppositionum a quibus \Ln{35}6° exacte discrepare debent. — In tabula oppositionum haud paucis mendis affecti ultimi 12 secundarum numeri col. II, et ultimi 11 minutorum columnae IV. — Quibus elementis constructae non liquet. — De arcubus eclipticae per \textit{signa}, gradus etc. indicatis v. p. 308.

\clearpage\PartTwo\clearpage\pagestyle{nal}\NalPart{glo}{Glossarium}{Glossarium}{\linespread{1.17}\selectfont\Nal{319}De Albatenii sermone brevissime t. I, p. \textsc{xlv} egi; pauca notanda supersunt. Generis \textit{feminini} sunt (praeter \AR{رجْل}, \AR{عين}, \AR{يد} in catalogo fixarum plus semel occurrentia, et \AR{اصبع} ac \AR{قوس}):
\begin{LBlock}{0.0mm}{8.5mm}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{أُذْن}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٥٦}, \AR{٢٧١} bis.}}}\rlap{\hspace*{86.75mm}\smash{\llap{\AR{فخذ}}}}\rlap{\hspace*{90.52mm}\smash{\rlap{\AR{٢٤٥}, \AR{٢٤٨} ter, \AR{٢٥٠}, \AR{٢٦٢}, \AR{٢٧٠}, \AR{٢٧٢} ter, \AR{٢٧٣}.}}}}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{أرنب}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٦٩} pluries.}}}\rlap{\hspace*{86.75mm}\smash{\llap{\AR{قدم}}}}\rlap{\hspace*{90.52mm}\smash{\rlap{\AR{٢٥٠}, \AR{٢٥٩} bis, \AR{٢٧٢}.}}}}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{ذراع}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٤٨} bis, \AR{٢٧٢}.}}}\rlap{\hspace*{86.75mm}\smash{\llap{\AR{كتف}}}}\rlap{\hspace*{90.52mm}\smash{\rlap{\AR{٢٤٧}, \AR{٢٤٨}, \AR{٢٥٠}, \AR{٢٥١} ter, \AR{٢٥٢}, \AR{٢٥٣}, \AR{٢٦٣} bis,}}}}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{ساق}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٥١}, \AR{٢٦٢}, \AR{٢٦٣} bis, \AR{٢٦٤}.}}}\rlap{\hspace*{93.87mm}\smash{\rlap{\AR{٢٦٧} ter, \AR{٢٧١} bis.}}}}
\end{LBlock}

\noindent \textit{Masculini} generis vero:
\begin{LBlock}{0.0mm}{43.7mm}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{جناح}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٤٩} ter, \AR{٢٥٩} bis, \AR{٢٧١} bis.}}}\rlap{\hspace*{86.75mm}\smash{\llap{\AR{قرن}}}}\rlap{\hspace*{90.52mm}\smash{\rlap{\AR{٢٥٦} quinquies (fem. \AR{٢٦٢}).}}}}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{ساعد}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٤٧}, \AR{٢٤٨}, \AR{٢٧٢}.}}}\rlap{\hspace*{86.75mm}\smash{\llap{\AR{مرفق}}}}\rlap{\hspace*{90.52mm}\smash{\rlap{\AR{٢٤٧}, \AR{٢٤٨}, \AR{٢٦٧}.}}}}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{ضِلْع}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٥٣} ter, \AR{٢٥٩}.}}}\rlap{\hspace*{86.75mm}\smash{\llap{\AR{منكب}}}}\rlap{\hspace*{90.52mm}\smash{\rlap{\AR{٢٥٣}.}}}}
\DL{\mbox{}\rlap{\hspace*{11.61mm}\smash{\llap{\AR{عرقوب}}}}\rlap{\hspace*{15.38mm}\smash{\rlap{\AR{٢٥٠} paen., \AR{٢٥١} bis, \AR{٢٥٤} bis, \AR{٢٧٢}.}}}}
\end{LBlock}

Collectivum \AR{دَرَجٌ} (e quo n. un. \AR{دَرَجَةٌ} fit) ab al-Battānī reliquisque astronomis semper tamquam fem. sing. construitur; cfr. \Name{Nöldeke}, \textit{Zur Grammatik des klassischen Arabisch}, \Ln{15}Wien 1896, p. 84.

Nominativum dualis in \AR{يْن}, pluralis in \AR{ين} exire semper in numeralibus, non raro in substantivis et adiectivis, in cod. Escurialensi, monui t. I, p. \textsc{lxi}; quod cum potius amanuensi quam auctori tribuendum esset, in textu edendo emendavi\PrNote{1}{319}{Cfr. de hac re A. \Name{Müller}, \textit{Ueber Text und} \textit{Sprachgebrauch von Ibn Abī Uṣeibi‘a’s Gesch. der} \textit{Aerzte} (Sitzungsber. d. k. bayer. Akad. d. WW., philosoph.-philol. Cl., 1884), p. 914–15. }. Sed nominativus \AR{سطري العدد} etc. persaepe et constanter in tabulis occurrens, procul dubio ita ab Albatenio ipso scriptus est; nam idem \Ln{20}usus apud ceteros astronomos et mathematicos viget. — Concordantiam numeralium cum genere substantivorum mendosam, quae saepe in codice reperitur, nolui servare, cum vix ab Albatenio proveniat. — De \AR{اوّلة} v. Glossarium s. v. — Memoratu dignae fractiones sexagesimae inferiorum ordinum, p. \AR{١٠} in tabella contentae, ac potissimum \AR{عواشرين} « sexagesimae ordinis vicesimi ».

\Nal{320}Litterae quibus puncta, lineae, arcus, figurae geometricae designantur, in genetivo epexegetico (\AR{اضافة تفسيريّة}) censentur; ergo \AR{قوْسَا \ArOver{اب} و \ArOver{ج د}}, \AR{خطُّ \ArOver{ب ج}} etc., ut semper apud mathematicos. — Annexiones impropriae quas grammatici in numeris cardinalibus memorant\PrNote{1}{320}{\Name{Fleischer}, \textit{Kleinere Schriften}, II, 48-54.}, etiam cum fractionibus invenimus: \AR{الربْع يوم} \AR{٦٢}\textsubscript{12}, \AR{١٩١}\textsubscript{6}; \AR{الربْع اليوم} \AR{٦١}\textsubscript{18}, \AR{٦٢}\textsubscript{13}, \AR{٦٣}\textsubscript{5, 18, 21}, \AR{١٩٣}\textsubscript{4}; \AR{الخُمْسَيْ ساعة}\Ln{5} \AR{٦٣}\textsubscript{18}; \AR{الثُّلْثَيْ يوم والربْع يوم} \AR{٦٣}\textsubscript{3}; \AR{النصف والربْع ساعة} \AR{٦٥}\textsubscript{9-10}; \AR{الثُّلْث عُشْرٍ} \AR{٩١}\textsubscript{21}; \AR{ذلك النصف السدس} \AR{١٣٢}\textsubscript{2}\PrNote{2}{320}{\Name{Ḥabash}, f. 124,r.: \AR{معرفة ذلك بالنصف سدس}.}. — Aliae quoque constructiones vix regulares cum numeris occurrunt: \AR{تلك السبعة الاجزاء وثلثي جزء} \AR{١٨٢}\textsubscript{18}; \AR{على المائتين وواحد ونصف} \AR{١٨٣}\textsubscript{5}; \AR{على المائتين والواحد ونصف} \AR{١٨٤}\textsubscript{15}; \AR{على المائتين وواحد ونصف الذي هو قُطْر الارض} \AR{١٨٥}\textsubscript{3}. Interdum numeri per se ipsos determinati censentur, articulo omisso: \AR{فٱضْرِبْها في ثلثة اجزاء وثماني دقائق ونصف التي هي قدر} \AR{١٤٩}\textsubscript{14}; \AR{وٱقْسِمْه على سبعة وسبعين التي هي قطر الظلّ}\Ln{10} \AR{١٤٩}\textsubscript{16}; \AR{فزِدْها على احدى وثلثين اصبعًا وخُمْس اصبع التي هي اقلّ قطر الظلّ} \AR{١٤٩}\textsubscript{17}. — Distributiva per numeri repetitionem multifarie exprimuntur: \AR{اربعةً اربعةً} \AR{١٩٣}\textsubscript{5}; \AR{سبعةً سبعةً} \AR{١٠١}\textsubscript{15, 20}, \AR{١٠٢}\textsubscript{3, 6, 9, 13, 16}; \AR{سبعةً بسبعةٍ} \AR{١٠١}\textsubscript{10}; \AR{درجةً بدرجة} \AR{٢٠}\textsubscript{22}, \AR{١١٣}\textsubscript{9}; \AR{لدرجة درجة} \AR{١٨}\textsubscript{18}, \AR{٤٠}\textsubscript{4}; \AR{المتفاضلة بعشرين عشرين} \AR{١٠٦}\textsubscript{9}; \AR{المتفاضلة ثلاثين ثلاثين} \AR{١٠٧}\textsubscript{6}; \AR{المتفاضلين بستّة ستّة اجزاء} \AR{١٧٣}\textsubscript{13}; \AR{المتفاضليْن بستّة اجزاء ستّة اجزاء} \AR{١٧٤}; \AR{تفاضُل عشرة عشرة اجزاء} \AR{٢٢٥}\textsubscript{17}; \AR{ثلثين ثلثين} \AR{٢١٩}\textsubscript{7}; \AR{وأَسْقِطْها مائتين وعشر مائتين وعشر}\Ln{15} \AR{٢١٨}\textsubscript{12}; \AR{فأَلْقِهِ ثمانية وعشرين ثمانية وعشرين} \AR{٢١٩}\textsubscript{16}.

Genetivus a duobus vel tribus nominibus simul pendens invenitur non raro in fractionibus designandis, licet regularior constructio frequens sit: \AR{نصف ورُبْع ساعة} \AR{٦٣}\textsubscript{13}, \AR{٦٥}\textsubscript{2}, \AR{٨٦}\textsubscript{13}; \AR{نصف ورُبْع دقيقة} \AR{٦٨}\textsubscript{10}; \AR{نصف ورُبْع جزء} \AR{٨٣}\textsubscript{3}; \AR{نصف ورُبْع يوم} \AR{٦٣}\textsubscript{2, 16}; \AR{نصف وثُلْث يوم} \AR{٦٣}\textsubscript{1}; \AR{نصف وثُلْث ساعة} \AR{٨٥}\textsubscript{21}; \AR{نصف وثُلْث قُطْره} \AR{٨٦}\textsubscript{7}, \AR{٨٧}\textsubscript{1}; \AR{ثُلْث ورُبْع ساعة} \AR{٨٦}\textsubscript{17}; \AR{خُمْس وسُدْس يوم} \AR{١٠١}\textsubscript{7}, \AR{١٠٤}\textsubscript{10}; \AR{بسُدْس وثُمْن ساعة}\Ln{20} \AR{٨٦}\textsubscript{17}; \AR{خُمْس وسُدْس يوم} \AR{١٠١}\textsubscript{7}, \AR{١٠٤}\textsubscript{10}; \AR{بسُدْس وثُمْن الفضل} \AR{١٤٤}\textsubscript{7, 14}; \AR{نصف وسُدْس دقيقة} \AR{١٨٢}\textsubscript{19}; \AR{نصف وثُلْث وثُمْن قطره} \AR{٨٦}\textsubscript{12}. Sed praeter fractionum usum, haec tantum exempla rei inveni: \AR{مطالع ومغارب البروج} \AR{١٢٩}\textsubscript{11}, \AR{١٣٠}\textsubscript{11}, \AR{١٣٢}\textsubscript{14}, \AR{٢٤٣}\textsubscript{1}; \AR{سمت مطلع ومغيب غير هاتين النقطتين} \AR{٢٩}\textsubscript{18}; \AR{سمت مطلع ومغيب ايّ درجة شئْتَ} \AR{٣٠}\textsubscript{1}\PrNote{3}{320}{Cfr. \Name{Wright}\textsuperscript{3}, II, 201 (§ 78, rem. \textit{b}); \Name{Vernier}, II, 200-201 (iuxta al-Ushmūnī et aṣ-Ṣabbān grammaticos); \Name{Fleischer}, \textit{Klein. Schr.}, I, 624-625 (qui unum exemplum e Kitāb al-Fihrist adducit, reliqua vero e tardae aetatis scriptoribus, ut an-Nawawī et al-Maqqarī). Alia exempla apud \Name{Ḥamzah} \Name{al-Iṣfahānī} ed. Gottwaldt, p. 9 (l. 1 et 3), p. 200 (l. 6-7: \AR{كانوا يسمونها سني وادوار الهزارات}); \Name{Ḥabash}, f. 68,v. (\AR{عند تشاريق او تغاريب ظهور الكوكب}), f. 94,r. et 162,v. (\AR{عن مطلع ومغرب الاعتدال}), f. 106,r. (\AR{معرفة درجة طول وعرض الكوكب}), f. 124,v. (\AR{فتخرج دقائق وثواني مسير ساعة القمر}), f. 145,v. (\AR{اجزاء ودقائق تعديل تكسير سطح دائرة القمر}), f. 164,v. (\AR{مطلع او مغرب راس الحمل}). }.

\AR{مَا} « quilibet, quicumque, quodlibet » etc., haud infrequens apud mathematicos, raro adhibetur:\Ln{25} \AR{دائرة ما} \AR{١٣}\textsubscript{18}.

Bis \AR{مِنْ} occurrit ubi simplex genetivus exspectandus: \AR{التي هي قدر الدائرة من القمر} « quae est quantitas disci lunaris » (\AR{١٤٩}\textsubscript{14}); \AR{فهو سهم الدائرة من الظلّ} « ipsa fit sagitta circuli umbrae » (\AR{١٥٠}\textsubscript{3-4}). Sed fortasse id ab amanuensi provenit qui \AR{الدائرة} cum articulo incaute scriptum delere noluit, et per \AR{من} rectam constructionem servare putavit. — Ad designandam comparationem \Ln{30}loci adhibetur p. \AR{٢٧٣}: \AR{المقدّم من هذا} « quae hanc praecedit », \AR{الكوكب الباقي الجنوبيّ من هذا} « stella reliqua ab austro huius ».

Memoratu digna superlativa \AR{اطول ما يكون} \AR{٣٢}\textsubscript{14}; \AR{اقصر ما يكون} ibid.; \AR{اتمّ ما يكون} \AR{٨٣}\textsubscript{11}, \AR{١٤٦}\textsubscript{13}; \AR{اكثر ما يكون} \AR{٩٥}\textsubscript{9}; de quibus v. \Name{Fleischer}, \textit{Klein. Schr.}, I, 475-477.

\Nal{321}\AR{قد} saepe imperfecto praeponitur; tunc per verbum « posse » optime vertitur\PrNote{1}{321}{Cfr. apud Grammaticos \AR{قَدْ} cum genetivo aut accusativo.}: \AR{وقد تكتفي} « potes satis habere », « tibi sufficere potest » \AR{١٧}\textsubscript{5}, \AR{٤٠}\textsubscript{3}; \AR{وقد تعرف} « potes etiam cognoscere » \AR{٣٤}\textsubscript{9}, \AR{٥٠}\textsubscript{11}, \AR{٢٠٨}\textsubscript{20}; \AR{وقد يُعْرَف} « potest etiam cognosci » \AR{٤٣}\textsubscript{4}; \AR{وقد يمكن} « fieri etiam potest » \AR{١٠٠}\textsubscript{3}, \AR{١٢٦}\textsubscript{13}, \AR{١٤٦}\textsubscript{8}, \AR{١٩٦}\textsubscript{2}, \AR{٢٠٥}\textsubscript{15}, \AR{٢٠٩}\textsubscript{8, 13, 14}; \AR{قد يجوز أن} « fieri potest ut » \AR{١٣٣}\textsubscript{4}; \AR{قد يكسِف} « potest \Ln{5}tegere » \AR{٨٣}\textsubscript{20, 22}; \AR{وقد يُقال} « et potest appellari » \AR{١٧٩}\textsubscript{17}. — Alia exempla \AR{١٨٨}\textsubscript{19}, \AR{١٩١}\textsubscript{16}, \AR{١٩٦}\textsubscript{6, 10}, \AR{٢٠٠}\textsubscript{17}, \AR{٢٠٩}\textsubscript{21, 22}, \AR{٢١٨}\textsubscript{3}. — Sive verbo « posse » sive adverbio « interdum »\PrNote{2}{321}{\Name{Fleischer}, I, 464-66; \Name{Reckendorf}, p. 299-300; \Name{Nöldeke}, p. 70; \Name{Lane}, s. v.} bene vertitur \AR{١٣٠}\textsubscript{15}, \AR{١٣٢}\textsubscript{8, 10}.

\AR{إِلَّا أَنْ} « nisi quatenus » (Italice « a meno che », Anglice « unless ») \AR{١٠٢}\textsubscript{2}, \AR{١١٩}\textsubscript{20}, \AR{١٣٣}\textsubscript{3}, \AR{١٤٠}\textsubscript{2}; cfr. \Name{Lane}, in fine v. \AR{الا} et \Name{Reckendorf}, p. 719. — Sensu negativo \AR{إنْ} occurrit \AR{١٢٥}\textsubscript{7}: \AR{وإنْ يتهيّأ أَنْ يكون اكثرَ منها إِلّا اذا كان.....}.

\Ln{10}Saepe \AR{أَنْ} pro \AR{لك أَنْ} adhibetur: ... \AR{وإن شئتَ أن تعرف خطّ ما بين} « et si mavis potes cognoscere lineam inter ... » (\AR{٣٦}\textsubscript{13}); ... \AR{وإن شئتَ أن تنظر الى الفضل الذي} « et si mavis, potes residuum considerare quod ... » (\AR{٤١}\textsubscript{14}). Alia exempla \AR{٤٥}\textsubscript{12}, \AR{٥٠}\textsubscript{9}, \AR{٦٧}\textsubscript{8}, \AR{١٤٧}\textsubscript{20}.

Quoad verborum ordinem in periodo cfr. \AR{٦٠}\textsubscript{11}: \AR{وَتَرُ نصفِ ما بينهما من اجزاء الطول المنصَّفُ} « chorda dimidiata graduum longitudinis inter eas intercedentium »; — \AR{١٢١}\textsubscript{10}: \AR{في اختلاف منظر القمر في دائرة الارتفاع هذا}\Ln{15} « in hanc parallaxim lunarem altitudinis »; — \AR{١٣٠}\textsubscript{2}: \AR{فعلم المقدار في اقليم واحد واذا عُلم ذلك في اقليم واحد كان ذلك معلومًا في سائر الاقاليم هو الذي تجتمع آراء الناس عليه...} « cognitio ergo huius quantitatis in uno climatum (et si in uno climatum cognoscitur etiam in reliquis nota fit) est id in quo opiniones hominum versantur ... ». Alia perplexarum periodorum exempla in I capite et p. \AR{١٩٨}\textsubscript{6-10}.

\Ln{20}Memoratu digna sequentia: \AR{فٱعرفْ وَتَر نصف قوس النهار راجعا} « deprehende sinum versum arcus semidiurni » (\AR{٤٥}\textsubscript{1-2}); — \AR{فاعرف وتره راجعًا} « eius sinum versum cognosce » (\AR{٤٦}\textsubscript{10}); — \AR{اعْرفْ وتر نصف قوس نهار الكوكب راجعًا} « sinum versum arcus semidiurni stellae deprehende » (\AR{٥١}\textsubscript{4}); — \AR{فاعرفْ وتر هذا البعد راجعًا} « sinum versum huius distantiae cognosce » (\AR{٥٣}\textsubscript{6}); — \AR{ثمّ ٱعرفْ وتر عرض الكوكب تامًّا} « postea chordam integram latitudinis stellae cognosce » (\AR{١٩٧}\textsubscript{5}). Hi \AR{راجعًا} et \Ln{25}\AR{تامًّا}\PrNote{3}{321}{Item \AR{٥٣}\textsubscript{8}: \AR{فقَوِّسْهُ مُسْتَوِيًا} « eum recte [i. e. tanquam sinum rectum] arcua ».} accusativi sunt adverbiales, non \AR{الحال}, ut Arabum grammatici aiunt, qui ad subiectum verbi referantur; quod melius etiam nonnulla loca ex \Name{Ḥabash}\PrNote{4}{321}{Qui vocem \AR{قوس} feminini generis constanter facit. } demonstrabunt: f. 81,r. (l. 3 a f.) \AR{هو قوس الجيب معكوسًا} « isque est arcus versus sinus »; — ibid. (l. 2 a f.) \AR{وأردنا قوسه معكوسًا}; — ibid. (l. 1 a f.) \AR{هو قوس الجيب الزائدة على س معكوسًا} « est arcus sinus versi excedens 60\textsuperscript{\textit{p}} »; — f. 99,v. (l. 4 a f.) \AR{ناخذ قوسه معكوسًا}; — f. 100,r. (l. 4 a f.) \AR{اخذنا جيبه معكوسًا}\Ln{30}; — ibid. (l. 3 a f.) \AR{وهو جيب قوس النهار معكوسًا لذلك اليوم} « estque sinus versus arcus diurni illius diei »; — f. 101,r. (paen.) \AR{فٱجْعَلْهُ قوسًا مستويًا} « eum recte arcua »; — f. 102,v. (l. 9) \AR{فهو جيب ناخذ قوسَهُ معكوسًا} « isque erit sinus cuius arcum versum sumemus »; — f. 107,r. (l. 9) \AR{فهو جيب معكوس ناخذ قوسه معكوسًا} « eritque sinus versus cuius arcum versum sumemus ».

\Ln{35}Alia quae ad syntaxim particularum spectant vide in glossario s. v. \AR{بعد}, \AR{بين}, \AR{جزّأ}, \AR{قسم}.

Pauca in glossarium recepi quae quidem Lane et Dozy habent, sed e multo quam Albatenio serioribus scriptoribus. Graeca ad astronomiam et astrologiam pertinentia ex \textit{Almagesto} et \textit{Tetrabiblo} Ptolemaei sumpsi, nisi contrarium indicatur.

\LEnt \Nal{322}\AR{ابد} — \AR{أَبَدًا} \textit{semper}, \AR{١٠٢}\textsubscript{5, 13, 22}, \AR{١٠٣}\textsubscript{10}, \AR{١٠٤}\textsubscript{19}, \AR{١٠٥}\textsubscript{2}, \AR{١١٢}\textsubscript{13}, \AR{١١٥}\textsubscript{17}, \AR{١١٧}\textsubscript{10}, \AR{١١٨}\textsubscript{2}, \AR{١٢٠}\textsubscript{21}, \AR{١٢١}\textsubscript{2}, \AR{١٢٢}\textsubscript{4}, \AR{١٤٠}\textsubscript{3}, \AR{١٥١}\textsubscript{21}, \AR{١٥٢}\textsubscript{16}, \AR{١٥٦}\textsubscript{16, 17}, \AR{١٧٥}\textsubscript{15}, \AR{١٤٣}\textsubscript{5}, \AR{١٤٦}\textsubscript{22}, \AR{١٦٤}\textsubscript{12}, \AR{١٦٩}\textsubscript{10}, \AR{١٧٩}\textsubscript{8}, \AR{١٩٦}\textsubscript{22}, \AR{٢١٦}\textsubscript{1}, \AR{٢١٨}\textsubscript{13, 21}, \AR{٢٢٤}\textsubscript{6}.

\LEnt \AR{اثر} — \AR{بِأَثَرِ} seu \AR{بِإِثْرِ} \textit{post}, \AR{٢٦٥}; cfr. \textit{Gloss. ‘Arīb}, p. \textsc{x}; \textit{Gloss. aṭ-Ṭabarī}, p. \textsc{civ}; I. \Name{Friedlaender}, \textit{Das Sprachgebrauch des Maimonides}, I (Frankfurt a. M., 1902) p. 1,\textit{b}.

\LEnt \Ln{5}\AR{احد} — \AR{أَحَدٌ} pl. \AR{آحَادٌ} \textit{unitas arithmetica}, \AR{٨}, \AR{٩}; cfr. \Name{Fleischer}, \textit{Klein. Schr.}, I, 687, et mathematicos omnes.

\LEnt \AR{اخر} — \AR{مُؤَخَّرٌ} \Gr{ἑπόμενος}, punctum eclipticae aut sidus altero \textit{orientalius}, punctum eclipticae aut sidus cuius longitudo est alterius longitudine maior, \textit{sequens} (saepissime in Catalogo fixarum). — \AR{مُؤَخَّرُ مَصَبّ الماءِ} postrema stella cursus aquae, \Gr{α} \textit{Piscis australis} \AR{٢٧٥}. — \AR{مُؤَخَّر النهر}\Ln{10} postrema stella fluvii, \Gr{ϑ} (vel iuxta alios \textit{Achernar}, \Gr{α}) \textit{Eridani}, \Gr{ὁ ἔσχατος τοῦ πο}- \Gr{ταμοῦ}, \AR{١٨١}\textsubscript{6}, \AR{٢٧٥}; cfr. t. II, p. 170, n. 2. — \AR{الجهة المتاخِّرة} i. q. \AR{الجهة التالية}, \AR{١٩٥}\textsubscript{11}.

\LEnt \AR{اصل} — II \textit{constituit, tanquam fundamentum posuit}: \AR{٧}\textsubscript{3} \AR{فيما اصَّلوه فيها من الاعمال} « in operationibus quas in iis [libris] faciendas constituerunt »; \AR{٣٢}\textsubscript{7} \AR{وهي على ما اصّلنا عليه الحساب قمد} « et, iuxta id quod calculi fundamentum posuimus, sunt 144 »; \AR{٣٢}\textsubscript{9} \AR{ومبلغ ذلك ابدًا سبعمائة وعشرون على هذا الاصل الذي اصّلنا}\Ln{15} « eius quantitas semper 720 erit iuxta fundamentum quod constituimus »; \AR{٧٥}\textsubscript{14} \AR{وعلى هذا الاصل الذي اصّلنا في كتابنا هذا} « iuxta hoc fundamentum quod hoc nostro libro statuimus ». — Cfr. \AR{اصّل الاصول} apud \Name{Lane} (ex TA).

\LEnt \AR{افريجيون} apud \Name{al-Khāzinī} (I, 282) idem quod \AR{فريجيون}.

\LEnt \AR{افق} — \AR{أُفْقُ المَشْرِق} \Gr{ὁ ἀνατολικὸς ὁρίζων}, \textit{horizon orientalis}, i. e. horizontis punctum oriens, plaga \Ln{20}orientalis, \AR{١٢١}\textsubscript{19}, \AR{١٢٢}\textsubscript{15} (ubi definitur \AR{الطالع}), \AR{١٢٢}\textsubscript{20}, \AR{١٨٠} pluries = \AR{الافق الشرقي} \AR{١٢٢}\textsubscript{9, 13}, \AR{١٩٨}\textsubscript{22}. — \AR{أُفْقُ المَغْرِب} \textit{horizon occidentalis} \AR{١٢١}\textsubscript{21}, \AR{١٢٢}\textsubscript{19, 21}, \AR{١٨٠} plur. — \AR{الافْقَانِ} \textit{horizontis plaga orientalis} \textit{et plaga occidentalis} \AR{١٢٢}\textsubscript{2}, \AR{١٢٧}\textsubscript{8}, \AR{١٦٦}\textsubscript{9}, \AR{١٩٨}\textsubscript{8}.

\LEnt \AR{أَفُلُّن} \Gr{Ἀπόλλων} (in \textit{Tetrabiblo}), \textit{Geminus anterior}, \AR{رأس افلّن} \textit{Castor}, \Gr{α} \textit{Geminorum} \AR{٢٧٧} (cfr. II, 290-91); in \textit{Tetrabiblo} a \Name{Ḥunayn ibn Isḥāq} verso \AR{افالن}, v. II, 290-91.

\LEnt \Ln{25}\AR{افيجيون الشمال} \Gr{ἀπόγειον}, perperam apud nonnullos Arabes \textit{plagam borealem latitudinis planetarum} designat \AR{١٧٤}\textsubscript{13}, vel simplicius \AR{افيجيون} II, 140; cfr. I, 282. Recte \textit{Mafātīḥ}, 221: \AR{الافيجيون هو الاوج باليونانية والافريجيون هو الحضيض}.

\LEnt \AR{اقراطيرس} \Gr{ὁ Κρατήρ} (ex genet. \Gr{κρατῆρος}), constellatio \textit{Crateris} \AR{٢٧٠}.

\LEnt \AR{امر} – \AR{جُزْءٌ آمِرٌ} \Gr{προστάσσον τμῆμα} (« zodiaci locus praecipiens ») i. q. \AR{جُزْءٌ عَالٍ} \textit{gradus zodiaci hemisphaerii\Ln{30} borealis ab uno punctorum aequinoctialium tanto distans quanto alter} (\AR{سامع}) \textit{in hemisphaerio australi}; astrologorum vox \AR{١٩٥}\textsubscript{18} (cfr. I, 130, n. 9).

\LEnt \AR{اندروميذس} \Gr{Ἀνδρομέδα} (ex genet. \Gr{Ἀνδρομέδης}), constellatio \textit{Andromedae} \AR{٢٥٣}, \AR{٢٥٤}, \AR{٢٧٧}.

\LEnt \AR{انف} — \AR{ما يُسْتَأْنَفُ} \textit{id quod futurum est} II, 31 quater; \AR{فيما يُسْتَأْنَفُ} \textit{in sequentibus} \AR{١٥}\textsubscript{18}, \AR{٢٨}\textsubscript{ult}, \AR{٣٤}\textsubscript{10}, \AR{٩٣}\textsubscript{paen.}, ; \AR{جداولُ مُسْتَأْنَفَةٌ} \textit{tabulae in fine libri positae} \AR{١٩٣}\textsubscript{21}. — Cfr. \Name{Lane} \Ln{35}s. v. \AR{أُنُفٌ} in fine; \Name{Dozy}, I, 41,\textit{b} (\AR{في المُسْتَأْنَف} \textit{dans la suite, plus tard}, Gl. Fragm.); \Name{al-Bīrūnī}, \textit{Chron.}, text. 145, lin. 14.

\LEnt \AR{أَوْجٌ} pl. \AR{أَوْجَاتٌ} \Gr{τὸ ἀπόγειον τοῦ ἐκκέντρου}, \textit{apogeum} Solis, \textit{apogeum excentrici} planetarum (nunquam epicycli); cfr. t. I, p. \textsc{xlii}, n. 1. Vox Albatenio ignota; v. \AR{بعد}. Apud nostrates aevi medii \textit{aux} (genet. \textit{augis}).

\LEnt \Ln{40}\AR{أول} — Simul cum feminino regulari \AR{أُولَى} occurrit interdum \AR{أَوَّلَةٌ}: \AR{الزاويتين الاوّلتين} \AR{١٢٤}\textsubscript{6}; \AR{الخمس عشرة درجة الاوّلة}\Nal{323} \AR{١٩}\textsubscript{20}; \AR{تلك الازمان الاوّلة} \AR{١٣٤}\textsubscript{6}; \AR{مواضعها الاوّلة} \AR{١٨٨}\textsubscript{6}; \AR{الدرجة الاوّلة} \AR{٢٠٢}\textsubscript{21}; \AR{الحلقتين الاوّلتين} \AR{٢١١}\textsubscript{21}; \AR{السطور الاوّلة} \AR{٢٢٠}\textsubscript{5}. — Cfr. \Name{Spitta}, \textit{Gramm. d. arab. Vulgärdial. von Aegypten}, p. 161, complura ex Kitāb al-Fihrist exempla adducentem; \Name{Fleischer}, \textit{Klein.} \textit{Schr.}, I, 336-337; \Name{Ḥabash}, f. 61,r.: \AR{مقامات الكواكب الاوّلة}.

\LEnt \Ln{5}\AR{اويسطس} \Gr{ὁ Ὀϊστός}, constellatio \textit{Sagittae} \AR{٢٥٢}.

\LEnt \AR{رأس ايرقلاس} \Gr{Ἡρακλῆς} (in \textit{Tetrabiblo}), \textit{Pollux}, \Gr{β} \textit{Geminorum}, \AR{٢٧٧}; in \textit{Tetrab.} verso a \Name{Ḥunayn ibn Isḥāq} \AR{ايرقلاوس} (ex genet. \Gr{Ἡρακλέους}), v. t. II, 290-91.

\LEnt \AR{بدأ} — \AR{بَدِيئًا} seu \AR{بَدِيًّا} \textit{antea} \AR{٢١}\textsubscript{13}, \AR{٤١}\textsubscript{13}, \AR{٦٨}\textsubscript{12}, \AR{٧١}\textsubscript{1}, \AR{٨٢}\textsubscript{14}, \AR{٩٨}\textsubscript{9}, \AR{١٠٩}\textsubscript{13}, \AR{١٥٠}\textsubscript{21}, \AR{١٧٨}\textsubscript{15}. Codex semper \AR{بديا} quod vix recte \AR{بَدْئِيًّا} legendum duxeram.

\LEnt \Ln{10}\AR{برطومس} \Gr{Ἵππου προτομή}, constellatio \textit{Equulei} \AR{٢٥٣}.

\LEnt \AR{بُرْهَانٌ} \textit{demonstratio geometrica} \AR{١٣}\textsubscript{13}, \AR{١٤}\textsubscript{15. 16, 17, 18}, \AR{١٥}\textsubscript{11}, \AR{٧٦}\textsubscript{10}, \AR{٧٧}\textsubscript{14}, \AR{٩٥}\textsubscript{7}, \AR{١٢٩}\textsubscript{15}; — \AR{البرهان الهندسيّ والعدديّ} \textit{demonstratio geometrica et arithmetica} \AR{٧}\textsubscript{9}; — \AR{القياس البرهانيّ} \textit{deductio geometrica} \AR{٨٤}\textsubscript{20}. Cfr. \Name{Woepcke}, \textit{Extrait du Fakhrì, traité d’algèbre par Aboù} \textit{Bekr Mohammed} ... \textit{Alkarkhî}, Paris 1853, p. 6, adn.: « Je fais remarquer à cette occasion\Ln{15} que \AR{برهان} signifie, chez les algébristes arabes plus spécialement, une démonstration au moyen d’une construction géométrique, et que \AR{شرح} ‘ explication ’ correspond ici à ce que nous appelerions une demonstration algébrique ou arithmétique ».

\LEnt \AR{بَسَطَ} u, in calculo sexagesimali est \textit{datam fractionem sexagesimam in} (\AR{الى}) \textit{aliam minoris} \textit{ordinis convertere}, ut secundas in tertias, quartas etc., \AR{١١}\textsubscript{6, 7, 15, 16}, \AR{١٢}\textsubscript{19, 20}. Ex quo intelligitur\Ln{20} \Name{Ibn Yūnus} (\Name{Caussin}, 151-157, 231) de signis zodiaci convertendis in gradus ab initio Arietis supputatos: \AR{وسط الشمس في السنة الفارسيّة يا كط مه لط مه ثالثة يكون مبسوطها شنط مه لط مه} « motus medius Solis anno Persico 11\textsuperscript{\textit{s}} 29° 45′ 39″ 45‴, seu in gradibus 359° 45′ 39″ 45‴ ». \Name{Muḥammad} ibn Aḥmad \Name{ibn Ghāzī}\PrNote{1}{323}{Natus, iuxta meliorem traditionem, 841 heg. (inc. 4 Iul. 1437) in urbe Miknāsah (Mequinez), mortuus quarta feria 9 ǵumādà prioris 919 (i. e. 13 Iulii 1513) Fez in urbe. De eo \Name{al-Kattānī}, \textit{Salwat} \textit{al-anfās}, Fez 1310, II, 73-77; \Name{Aḥmad Bābā}, \textit{Nayl} \textit{al-ibtihāǵ}, Fez 1317, p. 359-70; \Name{Ibn al-Qāḍī}, \textit{Ǵadhwat al-iqtibās}, Fez 1309, p. 203-204; \Name{Ibn ‘Askar}, \textit{Dawḥat an-nāshir}, Fez 1309, p. 36-37; \Name{Suter}, p. 186, nr. 451; \Name{Brockelmann}, II, 240. }, \textit{Bughyat aṭ-ṭullāb fī sharḥ munyat al-ḥussāb}, Fez 1317, fasc. XIII, p. 6:
\begin{LBlock}{24.2mm}{56.7mm}
\DL{\mbox{}\rlap{\hspace*{98.20mm}\smash{\makebox[0pt][c]{\AR{وبَسْطُها رَدُّك ما فيها ألِفْ}}}}\rlap{\hspace*{51.10mm}\smash{\makebox[0pt][c]{\AR{الى أدقّها وذلك يختَلِفْ}}}}}
\end{LBlock}

\noindent \AR{اي وبَسْط الكسر ان تَرُدّ جميع ما وُجد فيها من الاجزاء الى اصغر الاجزاء}. — \AR{بَسِيط} \textit{superficies} \textit{plana, planities} \AR{٣٢}\textsubscript{1, 14}, \AR{٩٣}\textsubscript{19} (ubi opponitur corpori sphaerico et figurae sphaerali); ita etiam \Name{Ibn Yūnus} (Caussin, 179 ult.) \AR{في بسيط دائرتها} « in planitie eius circuli ». Sed plerumque apud mathematicos est \Gr{ἐπιφάνεια}, \textit{superficies} quaelibet plana sive non, sicut \Ln{30}\AR{سَطْح}; v. \Name{Klamroth}, ZDMG., XXXV, 1881, 297; \textit{Mafātīḥ}, 206-207; \Name{al-Qazwīnī} ed. Wüst., I, 16, l. 12 (\AR{الفلك جسم بسيط كرّيّ}); \Name{Naṣīr ad-dīn}, \textit{Euclidis recensio}, Romae 1594, p. 4, l. 4 etc. — \AR{الآلة البسيطة} \textit{horologium sciothericum horizontale} \AR{٢٠٣}\textsubscript{6, 10}. — \AR{السنون المبسوطة} \Gr{ἔτη ἁπλᾶ}, \textit{anni expansi} ut nostrates aevi medii verterunt (« annos expandidos » in \textit{Libros del saber de astronomia}) et seriores usque ad XVIII saeculum dixerunt, i. \Ln{35}e. anni in prima columna tabularum singillatim descripti; contrarium \AR{السنون المجموعة}. Innumera exempla apud al-Battānī aliosque Arabes. — \AR{ظلّ مبسوط} v. \AR{ظلّ}.

\LEnt \Nal{324}\AR{البُطَيْنُ} secunda statio lunaris complectens \Gr{ε, δ, ρ}′ \textit{Arietis}, \AR{١٨٨}\textsubscript{21}. Iuxta \Name{Ideler}, \Gr{ε, δ, π}; iuxta \Name{Lane} \Gr{ε, π, ν}; iuxta notationem \Name{Schjellerup}, \Gr{ε, δ, ρ}. Cfr. quae in additamentis huius tomi de nonnullis stationibus lunaribus expono.

\LEnt \AR{بَعُدَ} et \AR{بُعْد} in codice cum \AR{من} et cum \AR{عن} construuntur indifferenter; in textu edendo \AR{عن} recepi.\Ln{5} — \AR{بُعْد} pluralem habet \AR{أَبْعَاد} saepe occurrentem; cfr. \textit{Mafātīḥ}, 203 \AR{الابعاد} « tres dimensiones » i. e. longitudo, latitudo, altitudo. \Name{Dozy} pluralem ex Abū ’l-Walīd cognoscit; \Name{Friedländer}, \textit{Arab.-deutsch. Lex. zum Sprachgebrauch des Maimonides}, Frankfurt a. M. 1902, 9,\textit{b}. — \AR{البُعْد عن فلك معدِّل النهار} \textit{declinatio} puncti sphaerae caelestis aut sideris quod in ecliptica non iaceat (si in ecliptica est, eius declinatio \AR{مَيْل} vocatur) \Ln{10}\AR{٤٦}, \AR{٤٧} ac persaepe; diversitas a \AR{مَيْل} optime ex \AR{٥٣}\textsubscript{21-22} patet. — \AR{البُعْد الأَبْعَد من الفلك الخارج المركز} vel tantum \AR{البعد الابعد} \Gr{ἀπόγειον τοῦ ἐκκέντρου}, \textit{apogeum excentrici} Solis, Lunae, planetarum, \AR{٦٧}\textsubscript{1, 12}, \AR{٩٥}–\AR{٩٦}, \AR{١٧٢}–\AR{١٧٣} etc.; idem quod \AR{اوج} aliorum astronomorum. — \AR{البعد الاقرب} \Gr{περίγειον τοῦ ἐκκέντρου}, \textit{perigeum excentrici} Solis, Lunae, planetarum \AR{٧٠}\textsubscript{2}, \AR{٩٦}\textsubscript{11}, \AR{٩٧}\textsubscript{13} etc. — \AR{البعد الابعد في فلك التدوير} \Gr{ἀπόγειον τοῦ ἐπικύκλου}, \textit{apogeum epicycli} Lunae, \Ln{15}planetarum \AR{٩٦}\textsubscript{19}, etc. — (seu \AR{الحقيقيّ}) \AR{البعد الابعد الحقّيّ} \Gr{τὸ ἀκριβὲς ἀπόγειον}, \textit{apogeum} \textit{verum epicycli} Lunae (\AR{٧٨}\textsubscript{4}), planetarum (\AR{٩٦}\textsubscript{21}, \AR{٩٧}\textsubscript{2, 8}). — \AR{البعد الابعد الاوسط} \Gr{τὸ μέσον} \Gr{ἀπόγειον}, \textit{apogeum medium epicycli} Lunae et planetarum, \AR{٩٦}\textsubscript{21}, \AR{٩٧}\textsubscript{2, 9}. — \AR{بُعْد القمر المُضْعَف} (\AR{عن الشمس}), \Gr{ἡ μέση ἀποχὴ τοῦ ἡλίου καὶ τῆς σελήνης διπλασιασϑεῖσα}, \textit{dupla elongatio Lunae mediae a Sole medio}, \AR{٨٠}\textsubscript{13}, \AR{٨٢}\textsubscript{12} etc. — \AR{البعد عن خطّ وَسَط السماء} \textit{angulus horarius} aut \textit{eius\Ln{20} complementum} \AR{١٢٤}\textsubscript{20}, \AR{١٩٨} seqq.

\LEnt \AR{البَقَّارُ} \Gr{ὁ Βοώτης}, constellatio \textit{Bootis} (nomen Arabicum versio Graeci) \AR{٢٤٧}. \Name{Dozy} ex Ellyūs Boqṭor.

\LEnt \AR{البَلْدَةُ} vigesima prima statio lunaris complectens regiunculam Caeli stellis destitutam, sub \Gr{ξ, ο}, \Gr{π}, \textit{d}, \Gr{ρ, υ} Sagittarii, \AR{١٨٩}\textsubscript{5}.

\LEnt \Ln{25}\AR{بلوقامس} \Gr{ὁ Πλόκαμος}, constellatio \textit{Comae Berenices} \AR{٢٥٨}.

\LEnt \AR{بُهْتٌ} pl. \AR{أَبْهَاتٌ} \textit{motus verus} (seu \textit{inaequalis}) Solis, Lunae, planetarum \textit{in die} (nychthemero); vox Albatenio ignota, de qua t. I, p. \textsc{xliii}, n. 2 egi. Definitio \textit{Tāǵ al-‘arūs}, I, 529, l. 10 a f. (\AR{والبهت حساب من حساب النجوم وهو مسيرها المستوي في يوم}), quam \Name{Lane} sequitur, vera fit si pro \AR{النجوم} et \AR{المستوي} ponatur \AR{الكواكب السيّارة} et \AR{المختلف}. Recte \Name{Ḥabash}, \Ln{30}f. 113,r.: « \textit{buht} errantium siderum est ipsorum iter (\AR{مسير}) inaequale pro die (\AR{ليوم}) »; cfr. \Name{at–Tahānawī}, \textit{Dictionary}, ed. Sprenger, p. 1553. Si motus verus (vel inaequalis) spatio decem aut quinque dierum dividatur per 10 aut 5, exit \textit{buht medius} (\AR{اوسط}); si autem hic \textit{buht} ita corrigatur ut fiat motus verus in nychthemero dato, habetur \textit{buht} \textit{aequatus} \AR{البهت المعدّل}. V. \Name{Ḥabash}, f. 113,r.–v.; \Name{Oloug Beg}, p. 116–120 text. = 161–165\Ln{35} vers. (ubi « vitesse »); \textit{Mafātīḥ}, 223 (ubi tantum: \AR{البُهْت المعدَّل هو سير الكوكب المعدَّل ليوم وليلة}). Pluralis \AR{أَبْهَات} occurrit etiam in adpendice ignoti auctoris ad Tabulas \Name{Ibn ash–Shāṭir} (Catal. Paris., n. 2522) et \Name{Oloug Beg}, p. 118, l. 1 et 2 text. Vox Persica ex Indico \textit{bhukti}, cuius forma Prākritica \textit{bhuttī} (v. \Name{Sachau} ad \Name{al-Bīrūnī}, \textit{India}, vers., t. II, p. 346).

\LEnt \Ln{40}\AR{بَيْتٌ} pl. \AR{أَبْيَاتٌ} et \AR{بُيُوتٌ} \textit{areola} (Italice « casella ») quadrata in tabulis per lineas aequidistantes \Nal{325}verticales et horizontales divisis, \AR{٩}\textsubscript{20, 21, 22}, \AR{١٠}\textsubscript{20}, \AR{٢١٠}\textsubscript{19, 20, 21}, \AR{٢١١}\textsubscript{ult.}, \AR{٢١٢}\textsubscript{1, 10, 11}, \AR{٢١٣}\textsubscript{6, 7}. Cfr. \Name{Dorn}, \textit{Drei arab. astron. Instrum.}, p. 16 et 117; \Name{Dozy}, I, 131,\textit{b} (ex Ibn Khaldūn et serioribus scriptoribus). — \AR{بَيْتٌ} pl. \AR{بُيُوتٌ} \Gr{τόπος}, una e \textit{duodecim domibus caelestibus} \AR{١٠٩}–\AR{١١١}. — \AR{بَيْت} pl. \AR{بيوت} \Gr{οἶκος} (aliis \Gr{τόπος}), \textit{domicilium} Solis, Lunae, planetarum, iuxta \Ln{5}astrologos, \AR{٢٤٤} (tabula spuria).

\LEnt \AR{بَيْضَةٌ} \Gr{στερεὰ σφαῖρα}, \textit{globus caelestis}, quo stellarum situs indicantur \AR{٥}\textsubscript{18}, \AR{٢٠٩} in titulo, \AR{٢١٠}\textsubscript{3, 4}. V. \textit{Mafātīḥ}, 235; \Name{‘Umar ibn Muḥ. al-Kindī}\PrNote{1}{325}{Floruit posteriore IV saec. heg. (X Chr.) medietate; libellum excerpsit ex libro ampliore patris sui Abū ‘Umar Muḥammad al-Kindī, quem plus semel laudat. Perperam ergo \Name{Wüstenfeld}, et \Name{Brockelmann}, I, 149 libelli auctorem dicunt Abū ‘Umar Muḥammad, ut monui in \textit{Cosmos di} \textit{G. Cora}, t. XIII, 1901, p. 40.}, \textit{Faḍā’il Miṣr}, ed. Oestrup, p. 192 (= vers. 223); \Name{al-Ya‘qūbī}, \textit{Hist.}, ed. Houtsma, I, 150.

\LEnt \AR{بين} — Termino \AR{ما بَيْنَ} vel \AR{فيما بَيْنَ} respondet \AR{الى} (\AR{١٧}\textsubscript{6}, \AR{٢٧}\textsubscript{14}, \AR{٣٩}\textsubscript{17, 23}, \AR{٤٠}\textsubscript{3, 9, 10, 11, 20, 21}, \AR{٥١}\textsubscript{10, 11}, \Ln{10}\AR{٥٦}\textsubscript{2, 4}, \AR{٦٤}\textsubscript{22}, \AR{٦٦}\textsubscript{2}, \AR{٨٢}\textsubscript{14}, \AR{١١٥}\textsubscript{9}, \AR{١٦١}\textsubscript{1}) aut simplex \AR{و} (\AR{٢٩}\textsubscript{7-8}, \AR{٣٥}\textsubscript{8, 10}, \AR{٣٦}\textsubscript{13, 14}); sed simplici \AR{بَيْنَ} aliud \AR{بَيْنَ} respondet (\AR{١٧٧}\textsubscript{13, 15, 16}, \AR{١٩٢}\textsubscript{1, 4} etc.). Qua re fortasse emendanda quae habet \Name{Reckendorf}, \textit{Syntakt. Verh.}, p. 239-240.

\LEnt \AR{تام} — \AR{التَّوْءمَانِ} \Gr{οἱ Δίδυμοι}, constellatio \textit{Geminorum} \AR{١٨٨}\textsubscript{22}, \AR{٢٥٦} (in Catalogo fixarum ex \textit{vetere} \textit{Almagesti versione}); sed alibi semper nomen Arabicum \AR{الجَوْزَاء} auctor adhibet. — Cfr. \Ln{15}\Name{Lane} ex al-Qazwīnī.

\LEnt \AR{التربه} (?) \Gr{υ}\textsuperscript{5} \textit{Eridani} \AR{٢٦٩} (cfr. t. II, p. 170, n.).

\LEnt \AR{تَلَا} u, de sideribus, \Gr{ἕπεσθαι}, \textit{sequi}, i. e. ab oriente alterius esse, maiorem quam aliud sidus longitudinem habere\PrNote{2}{325}{Qua re serius per meridianum transit. }, passim in catalogo fixarum \AR{٢٤٥}–\AR{٢٧٤}. — \AR{التَّالي} i. q. \AR{المؤَخَّر} \Gr{ἑπόμενος}, \textit{sequens} sidus, ab oriente alterius, passim in catal. fixarum. - - \AR{الجِهَةُ التَّاليَةُ} (\AR{٦٨}\textsubscript{5, 21}, \AR{١٩٥}\textsubscript{18}) \Ln{20}i. q. \AR{الى تَوَالي البُرُوج} seu \AR{الى جهة توالي البروج} \Gr{εἰς τὰ ἑπόμενα τῶν ζωδίων}, \textit{in consequentia}, \textit{iuxta ordinem} vel \textit{successionem signorum}, i. e. ab occasu in ortum versus, \AR{٦٨}\textsubscript{3, 4}, \AR{٧٦}\textsubscript{21}, \AR{٧٧}\textsubscript{8}, \AR{٩٥}\textsubscript{13, 14}, \AR{٩٨}\textsubscript{17}, \AR{١١١}\textsubscript{9}. Eius contrarium \AR{الى خِلاف توالي البروج} (\AR{٦٨}\textsubscript{18}, \AR{٧٦}\textsubscript{19}. \AR{٧٧}\textsubscript{7}) i. q. \AR{الجهة المتقدّمة}.

\LEnt \AR{تَمَام} \Gr{αἱ λοιπαὶ εἰς τὸ τεταρτημόριον μοῖραι}, \textit{complementum} sensu geometrico ac trigonometrico, \Ln{25}i. e. quod quantitati angulari datae deest ad perficiendos 90°; \AR{تمام الارتفاع الى رُبْع الدائرة} \textit{complementum altitudinis ad 90°} \AR{٣٧}\textsubscript{17} ac persaepe.

\LEnt \AR{ثبت} — IV \textit{scribere, notare}; \AR{١٠٦}\textsubscript{13} \AR{فأَثْبِتْ كلّ جنس تحت جنسه تحت الذي أَثْبَتَّ اوَّلًا}; \AR{١٠٦}\textsubscript{15} \AR{وأثْبِتْ تلك الدرج والدقائق والثواني تحت الذي أثْبَتَّه قَبْلُ كلَّ جنس تحت جنسه}; item \AR{٦٤}\textsubscript{6}, \AR{٧٥}\textsubscript{17}, \AR{١٠٦}\textsubscript{11, 18, 19, 21}, \AR{١٠٧}\textsubscript{1, 10, 13}, \AR{١١٢}\textsubscript{5, 10, 11, 12, 13}, \AR{١٢٠} pluries, etc. Cfr. \Name{Ibn Ǵubayr}, editio \Ln{30}Wright \AR{٢١٤}\textsubscript{4-5}: \AR{وهذه الاثار الكريمة تَلَقَّيْنَاها من أَلْسِنة اشياخ من اهل البلد فاثبتناها حسبما نقلوها الينا والله اعلم بصحة ذلك} « has venerabiles traditiones ex ore quorumdam seniorum urbis collegimus, et [hoc nostro diario] perscripsimus eo modo quo nobis traditae sunt ... ». Congruit fere cum peculiari sensu a \Name{Lane}, I, 329,\textit{a} recepto (\textit{He set it down, registered} \textit{it}, or \textit{recorded it}, i. e., a man’s name, \AR{في الديوان} \textit{in the register of soldiers} or \textit{pensioners} \Ln{35}or \textit{accounts}), quod apud \Name{Cusa}, \textit{I diplomi greci ed arabi di Sicilia}, t. I, p. 625, l. 4 a f. occurrit \AR{وأَثْبَتُوه حيث يجبُ اثباته من دفاتر الايصال الديوانية}. Ceterum his diplomatibus \Nal{326}XII saeculi Chr. frequentior I forma; \Name{Cusa}, p. 82, l. 5 \AR{وثبتت اسماهم في اخر هذا السجل} = p. 80 \Gr{ὧν τὰ ὀνόματα κατωτέρως γραφήσονται}; p. 104, l. 5 a f. \AR{وثبت عندي ما ذكر من ثبات توكيل وقبول}; p. 105, l. 4 \AR{وثبت شهادتهما عندي}; p. 516 \AR{ثبت حدود هذه على الشرح ما هو مثبوت في هذا السجل بالرومي} = \Gr{ταῦτ’ οὖν οὕτω διαχωρισϑέντα καὶ διορησϑέντα ἐγγρα}- \Ln{5}\Gr{φῶς ἐν τῷδε τοῦ κράτους ἡμῶν σιγιλλίῳ}. Cfr. \Name{Dozy}, I, 157,\textit{a} (sub I et \AR{ثابت}). — \AR{البُرُوجُ الثَّابِتَةُ} \Gr{ζώδια στερεά}, \textit{signa fixa} i. e. Taurus, Leo, Scorpius, Aquarius, in \textit{Tetrabibli versione}, v. t. I, p. \textsc{xxi}, n. 2.

\LEnt \AR{ثُخْنٌ} \textit{latitudo} superficiei exterioris armillae, \AR{٢١١}\textsubscript{12}: \AR{ثمّ تتّخذ حلقة من نحاس قائمة السطوح ... يكون سَمْكها بقدر عرض الابهام وثُخْنها مقدار ما تحتاج الى قوّته لكيلا تضطرب} quod \Name{Plato Tiburtinus} ita vertit (cod. Bibliothecae Marcianae, f. 83,v., col. \textit{a–b}): « aeneum circulum\Ln{10} planae superficiei cuius latitudo sit unius digiti, \textit{grossitudo} vero sit mediocris ita tamen quod nunquam curvari aut alterari possit ». Versio \textit{Hispanica}, f. 23,v.: « et desi toma una armella de arambre ... que aya en su anchura tanto como un dedo y que sea su \textit{gordura} deguisa que non se ajetra ». In sequentibus auctor semper \AR{غِلْظ} pro \AR{ثخن} \Ln{15}adhibet. Res notanda, quia apud astronomos plerumque \AR{ثخن} est quod ab al-Battānī \AR{سَمْك} vocatur; \Name{al-Qazwīnī} ed. Wüst., t. I, p. 17 ult. (= ed. Kahir. I, 26) \AR{ثخن فلك القمر وهو بعد ما بين سطحه الاعلى وسطحه الادنى}; \Name{al-Ǵaghmīnī}, p. 221 ult., etc.

\LEnt \AR{ثقل} — [\AR{ثَقِيلٌ}] pl. \AR{ثِقَالٌ} planeta \textit{altero tardior} in motu \AR{١٩٥}\textsubscript{2, 3}. Cfr. \Name{Sahl} ap. \Name{Loth}, \textit{al-Kindî} (Morgenl. Forsch. p. 256 n.); \Name{Alchabitium}, ed. 1485, f. cc5,r.–6,r. pluries (diff. III, c. 3\textsuperscript{o}).

\LEnt \Ln{20}\AR{ثلث} — \AR{ثَالِثَةٌ} pl. \AR{ثَوَالِثُ} \textit{tertia pars sexagesima, minutum tertium}, \AR{٨}\textsubscript{21}, \AR{٩}\textsubscript{5, 9, 10}, \AR{١٠}, \AR{١١}; et ita mathematici omnes. — \AR{تَثْلِيثٌ} \Gr{τὸ τρίγωνον}, \textit{trinus aspectus, trigonum} \AR{١٩٤}–\AR{١٩٧}; cfr. \Name{Dozy}, I, 162,\textit{b}. — \AR{المُثَلَّثُ} \Gr{τὸ Τρίγωνον}, constellatio \textit{Trianguli} \AR{٢٥٤} (ex vetere Almagesti versione); cfr. \Name{Dozy}, I, 163,\textit{a}. — \AR{مُثَلَّثَةٌ} \textit{triangulum} geometricum, \AR{٣٢}, \AR{١٥٠} pluries, \AR{١٦٥} pluries, \AR{٢٠٦}\textsubscript{23}; masc. \AR{مُثَلَّثٌ} \AR{٣٨}, \AR{٦٩}, \AR{٧٠}, \AR{٧١}, \AR{٢٠٦}\textsubscript{21}. — [\AR{مُثَلَّثَة}] pl. \AR{مُثَلَّثَاتٌ} \Gr{τὸ τρίγωνον}, \textit{trigonum, triquetrum,\Ln{25} triplicitas astrologica}, in tabula spuria \AR{٢٤٤} bis (et t. II, p. 311); cfr. \Name{Dozy}, I, 162,\textit{b}, s. v. \AR{تثليث}.

\LEnt \AR{الجَاثي} \Gr{ὁ ἐν γόνασιν} « nixus in genibus, ingeniculus », constellatio \textit{Herculis} \AR{٢٤٨}; cfr. \Name{Lane}.

\LEnt \AR{جَدْوَلَ} \Gr{ἡ κανονοποιΐα}, \textit{in tabulis mathematicis describere, tabulas mathematicas conficere}, « tabulare » ut scriptores aevi medii serioresque dicunt, \AR{٢١}\textsubscript{3} (ubi pro \AR{تَجَدْوَل} l. \AR{تُجَدْوَل}), \Ln{30}\AR{٤٠}\textsubscript{4}, \AR{٢٢٦}\textsubscript{1}. — \AR{جَدْوَلٌ} pl. \AR{جَدَاوِلُ} \textit{columna} tabulae mathematicae, qua functiones argumenti exhibentur (nam columnae argumentum exhibentes \AR{سطر} vocantur), ac \textit{tabula} ipsa\PrNote{1}{326}{\Name{Ptolemaeus} tabulam vocat \Gr{κανών} vel \Gr{κανόνιον}, columnam (tam argumenti quam functionum) \Gr{σελίδιον}. }, \AR{١٠} pluries, \AR{١١} pluries, \AR{١٢}\textsubscript{19}, \AR{١٥}\textsubscript{22}, \AR{١٦}\textsubscript{3} etc. Cfr. \Name{Lane} ex TA; \Name{Dozy}, I, 175–176. — \AR{جُدَيْوِلٌ} \textit{tabella} mathematica \AR{٢٢٦}\textsubscript{3}. Grammatici \AR{جُدَيِّل} malunt, sed \AR{جُدَيْوِل} sinunt; \Name{Fleischer}, \textit{Klein. Schr.}, I, 222; \Name{Sībawayhi}, ed. Derenbourg, II, 132–133 (vers. Jahn, II, 437–38); \Ln{35}\Name{az-Zamakhsharī}, \textit{Mufaṣṣal}, ed. Bloch\textsuperscript{2}, p. 86 (ed. Kahir., 1323 heg., p. 204).

\LEnt \AR{جذر} — \AR{تَجْذيرٌ} \textit{radicis mathematicae extractio}, \AR{١}\textsubscript{15}, \AR{١٠}\textsubscript{24}, ut semper apud mathematicos. Sed verbum finitum \AR{جَذَّرَ} al–Battānī et veteres scriptores non usurpant; dicunt enim \AR{أَخَذَ جِذْرَهُ}, \Gr{τὴν πλευρὰν λαμβάνειν}.

\LEnt \Nal{327}\AR{جري} — IV \textit{operari}; \AR{٧}\textsubscript{6-7} \AR{أَجْرَيْتُ في تصحيح ذلك ... على مذهب بطلميوس} « in his emendandis operatus sum iuxta Ptolemaei rationem »; \AR{١٠٢}\textsubscript{3} \AR{وأَجْرِ فيه على الرسم ... من الطرح} « et in hoc operare, iuxta praeceptum, subtractione utens »; \AR{١٠٢}\textsubscript{9-10} \AR{وأَجْرِ على الرَسم من إِلْقائها} « et operare iuxta praeceptum in illis subducendis ». Sed \AR{١٠٢}\textsubscript{13} cum obiecto: \AR{ومَا بَقِيَ ... فأَجْرِهِ على الرسم المتقدّم}\Ln{5} « quod remanserit tracta iuxta praecedens praeceptum »; \AR{٨٧}\textsubscript{15} \AR{وأَجْرَى الحسابَ على ذلك}.

\LEnt \AR{جزأ} — II, apud al-Battānī et mathematicos non cum duplici accusativo, sed cum \AR{ب} partium in quas data res dividitur construitur; cfr. \AR{قسم}. — \AR{جُزْءٌ} \Gr{μοῖρα}, \textit{pars, gradus mathematicus}, i. q. \AR{درجة}; \AR{٨}\textsubscript{19-20} (ubi definitur), ac persaepe. — \AR{أَجْزَاء العلوم} v. t. I, p. \textsc{xi}, n. 8.

\LEnt \Ln{10}\AR{جسد} — III, n. act. \AR{مُجَاسَدَةٌ}, \Gr{σωματικῶς συνάπτειν, ἡ τῶν σωμάτων συναφή}, \textit{corporaliter congredi, congressus corporeus} siderum, i. e. coniunctio quae fit non solum eodem gradu longitudinis, sed et eodem latitudinis \AR{١٩٤}\textsubscript{21, 22}, \AR{١٩٦}\textsubscript{15}. Definitio apud \Name{at–Tahānawī}, \textit{Dictionary}, ed. Sprenger, p. 196 et 1386, ed. Constant. 216 \AR{)مقارنة الكوكب بعقدة القمر(.} haud recta. — \AR{بروج ذوات الجَسَدَيْن} \Gr{ζώδια δίσωμα}, \textit{signa zodiaci bicorpora} seu \textit{communia}, \Ln{15}i. e. Gemini, Virgo, Sagittarius, Pisces, t. I, p. \textsc{xxi}, n. 2 (ex \textit{Tetrabibli} versione).

\LEnt \AR{مُجَسَّمٌ} \textit{solidum, corpus geometricum}, \AR{٩٢}\textsubscript{10}, \AR{٩٣}\textsubscript{19}; cfr. \Name{Dozy}, I, 195,\textit{a}, ex Prol. et Bc.; \Name{Lane} s. v. \AR{جَسَّمَ}.

\LEnt \AR{المِجْلَدُ} (?) \Gr{π}\textsuperscript{6} \textit{Orionis} \AR{٢٦٧} (cfr. II, 169 n.).

\LEnt \AR{اِنْجلَاءٌ} \Gr{ἀναπλήρωσις}, \textit{emersio} ex umbra, in eclipsibus, \AR{١٤٦} etc.

\LEnt \Ln{20}\AR{المِجْمَرَةُ} \Gr{τὸ Θυμιατήριον}, constellatio \textit{Arae}, \AR{٢٧٣}.

\LEnt \AR{الٱجْتِمَاعَاتُ} \Gr{σύνοδοι}, \textit{coniunctiones} Solis et Lunae, persaepe; cfr. \Name{Dozy}, I, 217,\textit{b} e serioribus scriptoribus.

\LEnt \AR{جنب} — \AR{جَنْبُ الدُّبّ الصغير} \Gr{β} \textit{Ursae minoris}, \AR{٢٧٦}. — \AR{جَنْب فرساوس} \Gr{α} \textit{Persei}, \AR{٢٧٦}.

\LEnt \AR{جنح} — \AR{جَنَاح الفَرَس} \Gr{α} \textit{Pegasi} \AR{٢٧٧}.

\LEnt \Ln{25}\AR{الجَوْزَهَرُ} in titulo cap. XXXVII, p. \AR{١١٣}, sed fortasse vox interpolata ut I, p. \textsc{xliii} monui. De vocis sensu v. I, 250.

\LEnt \AR{جُوِي رَاسْت} \textit{ascensio recta}, loco spurio \AR{٢٢٤}\textsubscript{11, 12}. De hac voce v. I, 325–26.

\LEnt \AR{جَيْبٌ} \textit{sinus} trigonometricus, vox Albatenio ignota, v. I, 155–156. — \AR{جَيْب النهار} \textit{sinus versus arcus semidiurni}, apud \Name{Ḥabash} aliosque t. I, 190.

\LEnt \Ln{30}\AR{حَدٌّ} pl. \AR{حُدُودٌ} unus ex quatuor \textit{terminis} (\Gr{ὅροι}) parallaxium lunarium altitudinis, \AR{١١٦}, \AR{١١٨}, et II, 93, 94, 235–36. — \Gr{Ὅροι}, \textit{termini} planetarum iuxta astrologos, in tabula spuria p. \AR{٢٤٤}; cfr. II, 309 et \Name{Dozy}, I, 255,\textit{a} (ex Ibn Khaldūn). — \AR{الحدود الكُسُوفيّة} \Gr{ὅροι ἐκλειπτικοί}, \textit{termini ecliptici}, i. e. maximae distantiae longitudinales Lunae ab alterutra nodi lunaris parte, intra quas eclipses Solis aut Lunae fieri possunt, \AR{١٤٦}\textsubscript{8}, \AR{١٥٧}\textsubscript{9} et II, 32, 88, 206–209.

\LEnt \Ln{35}\AR{حرس} — \AR{حَارِسُ الشَّمَال} \Gr{ὁ Βοώτης}, constellatio \textit{Bootis}, \AR{٢٤٧}. Versio alterius nominis Graeci (ab \Name{Arato}, \Name{Vettio Valente} aliisque, at non a \Name{Ptolemaeo} usurpati) \Gr{Ἀρκτοφύλαξ}, quo tam Arcturus (\Gr{α} Bootis) quam constellatio tota designatur. Apud \Name{aṣ-Ṣūfī} constellationem totam designat p. 64, Arcturum p. 66.

\LEnt \AR{حرف} — \AR{اِنْحِرَافٌ} \Gr{λόξωσις}, \textit{obliquitas, obliquatio, reflexio}, in Venere et Mercurio, i. e. inclinatio\Ln{40} diametri epicycli puncta mediarum distantiarum 90° et 270° coniungentis, respectu \Nal{328}plani deferentis, \AR{١٧٤} pluries, \AR{١٧٥}\textsubscript{10}, et II, 141, 250 sqq. — \AR{انحراف فلك التدوير} \Gr{ἡ ἀπὸ τοῦ} \Gr{ἀπογείου τοῦ ἐκκέντρου ἀποχὴ τοῦ ἐπικύκλου}, \textit{elongatio centri epicycli} Lunae \textit{ab apogeo} \textit{excentrici}, in ecliptica ad successionem signorum computata, quae semper aequatur duplae elongationi Lunae mediae a Sole medio; \AR{فلك التدوير المُنْحَرِف} \textit{epicyclus declivis, epicyclus} Lunae \textit{ab\Ln{5} apogeo excentrici elongatus}, \AR{٧٨}\textsubscript{8, 9}, \AR{٧٩}\textsubscript{8}, \AR{٨٠}\textsubscript{6}, \AR{٨١}\textsubscript{3}, \AR{١١٧}\textsubscript{11, 12}, \AR{١١٨}\textsubscript{3}. Item in quinque planetis, \textit{elongatio centri epicycli ab apogeo excentrici}, in ecliptica vel in aequante ad successionem signorum computata, \AR{٩٥}\textsubscript{16}, \AR{٩٧}\textsubscript{17, 22}. — \AR{انحراف الظُّلْمة} \Gr{πρόσνευσις} \Gr{ἐπισκοτήσεως}, \textit{inclinatio obscuritatis} respectu eclipticae in eclipsibus, \AR{١٥١} pluries, \AR{١٦٦}. — \AR{انحراف الانجلاء} \Gr{πρόσνευσις τοῦ ἀναπληρουμένου}, \textit{inclinatio emersionis} (seu partis emergentis) \Ln{10}respectu eclipticae in eclipsibus, \AR{١٥١} pluries.

\LEnt \AR{حصص} — \AR{حِصَّةٌ} 1) \textit{portio} quaecumque; — 2) quantitas ad quam alia proportionalis debet ex tertia data sumi, \textit{quantitas proportionalis}: \AR{١٩}\textsubscript{9} et \AR{١٧٢}\textsubscript{22} \AR{فخذ لها بحصَّتها من تفاضل} « ex intervallo [numerorum] sume partem ad quantitatem eius proportionalem »\PrNote{1}{328}{Eius synonymum \AR{بقدره}, \AR{٤٠}\textsubscript{ult.}, etc.}; \AR{٦٧}\textsubscript{20-21} \AR{ومعرفة حصّة درجة منه} « et cognitio portionis eius (i. e. portionis ex aequatione centri Solis)\Ln{15} [respondens] gradui [motus medii] »; \AR{٧٣}\textsubscript{9} \AR{فهو حصّة تلك الاجزاء التي للحاصّة التي عملْتَ بها لأيّ الكواكب قصدت من اختلاف حركته وهو تعديل الكوكب} « et hoc erit portio inaequalitatis motus, seu aequationis planetae, pertinens ad gradus anomaliae quibus usus es, pro quocumque planeta quem volueris »; \AR{٧٥}\textsubscript{16-17} \AR{وأخذنا حصّة كلّ جزء من اجزاء البروج من مقدار اختلاف الايّام بلياليها} « et ex quantitate inaequalitatis nychthemerōn sumpsimus\Ln{20} portionem respondentem singulis gradibus eclipticae »; item \AR{١٤٤}\textsubscript{15} et \AR{١٥٠}\textsubscript{12, 17}. Inde \AR{الحِصَص} \textit{partes proportionales} sexagesimae, quarum artificio tabulae simpliciores fiunt, \Gr{ἑξηκοστά}, \AR{١٠٧}\textsubscript{10}, \AR{١١٢}\textsubscript{5}, \AR{١٢١}\textsubscript{4}, \AR{١٣١}\textsubscript{16}, \AR{١٤٦}\textsubscript{20}, ac saepe in tabularum inscriptionibus. — 3) \textit{argumentum}, quantitas per quam alia, praesertim ex tabulis, requiritur; \AR{١٩}\textsubscript{16} \AR{اذا كانت حصّة الميل من \AbjadZero{} الى قف فالميل شماليّ} « cum fuerit argumentum declinationis [eclipticae] a 0° \Ln{25}ad 180°, erit declinatio borealis » i. e. puncta eclipticae, quorum longitudo a 0° ad 180°, declinationem habent borealem; \AR{١٩}\textsubscript{6-7} \AR{فخذ من اوّل الحمل الى درجة الشمس او غيرها ممّا تريد ان تعرف ميله فما كان فهو حصّة الميل} « intervallum ab Arietis initio ad gradum Solis vel alium gradum, cuius declinationem scire cupis, sume; id erit argumentum declinationis » etc. — 4) quoniam anomalia est argumentum per quod in tabulis aequatio centri \Ln{30}requiritur, apud nonnullos designat \textit{anomaliam} Solis, Lunae, planetarum; cfr. II, 226 et \Name{Ḥabash} f. 19,r. (\AR{فهو خاصة الشمس ويسمى الحصة ايضًا}), 24,r.–v., 26,r.; \textit{Mafātīḥ}, 223: \AR{الخاصّة هو سير الكوكب نفسه في فلك التدوير ويسمَّى الحِصّة وهو بالفارسيّة الكَنْدَر}. — \AR{حصّة السَّمْت} \textit{argumentum azimuthi} apud nonnullos, i. q. sinus differentiae horizontis apud al-Battānī et Ibn Yūnus, v. I, 183. — \AR{حِصَّة العَرْض} \textit{argumentum latitudinis}, i. e. elongatio \Ln{35}a dato puncto excentrici per quam in tabulis latitudo Lunae quaeritur, \AR{١١٣}\textsubscript{16, 17, 19}, \AR{١١٤}\textsubscript{1, 2}. Cfr. \Name{at–Tahānawī} ed. Sprenger, p. 308, ed. Constant., p. 338. — \AR{حَاصَّة} \textit{anomalia}, i. e. arcus epicycli quem ab apogeo ipsius epicycli Sol, Luna, planetae iam perambulaverunt\PrNote{2}{328}{\textit{Alm.} IX, 3 (Halma II, 121; Heiberg, II, 214): \Gr{ἀκουστέον δὲ καϑόλου} ... \Gr{ἀνωμαλίαν δὲ τὴν} [\Gr{κίνησιν}] \Gr{τοῦ ἀστέρος περὶ τὸν ἐπίκυκλον} « generaliter intelligendum est anomaliae nomine motum planetae in circumferentia epicycli ». }; \Nal{329}de Sole, \AR{٧٢}\textsubscript{18} (ubi definitio), \AR{١٠٧}\textsubscript{10, 13}, \AR{١١١}\textsubscript{ult.}, \AR{١٢١}\textsubscript{4}, \AR{١٤١}\textsubscript{16}; de Luna et planetis \AR{٧٢}\textsubscript{18}, \AR{٧٣}\textsubscript{9}, \AR{٧٨} etc. In planetis intelligitur arcus ab apogeo medio epicycli computatus ab occidente in orientem versus; si ab apogeo vero epicycli numeratur est \AR{الحاصّة المعدَّلة} \textit{anomalia aequata} seu \textit{vera}, \AR{٩٧}–\AR{٩٨}, \AR{١٧٢} etc. Proprie \AR{الحركة الحاصّة} « motus [peculiaris in epicyclo]\Ln{5} contingens [Soli, Lunae, planetae dato] »\PrNote{1}{329}{Cfr. \Name{al-Bīrūnī}, \textit{India}, vers. II, 363 (adn. Sachau).}; \Name{Plato Tiburtinus} semper \textit{portionem} vertit. Plerumque ceteri astronomi \AR{الخاصّة} « [motum] proprium » eam vocant, unde \Gr{τὸ ἴδιον, ἡ ἰδία κίνησις} in versione \Name{Sampsucharis}, in tabulis \Name{Chrysococcae}, in tertia parte \Name{Theodoris Meliteniotae}; cfr. \AR{٦٨}\textsubscript{7} \AR{هي حركة الاختلاف الخاصّ للكوكب}; \AR{٧٨}\textsubscript{5} \AR{ان قوس ط ح اختلاف حركة القمر في مسيره الخاصّ له في فلك التدوير}; \AR{٨٣}\textsubscript{3} \AR{مسيره الخاصّ له} \Ln{10}(de Luna); \AR{٨٥}\textsubscript{6} \AR{مسيره الخاصّ في فلك التدوير} (de Luna).

\LEnt \AR{حصر} — VII, \textit{computari, numerari, numero comprehendi}; \AR{١٨٣}\textsubscript{6} \AR{وشيئًا يسيرًا لا ينحصر}; \AR{١٨٤}\textsubscript{5} \AR{غير شيء يسير لا ينحصر}; \Name{Freytag} ex Golii Marg.\PrNote{2}{329}{Sensus quem \Name{Dozy}, I, 294,\textit{b} ex solo Bc recepit, « C. \AR{في} \textit{se réduire à, se renfermer dans, se} restreindre à », occurrit in commentario \Name{as-Sanūsī} in suam \textit{Umm al-barāhīn}, ed. Kahir. 1315 cum glossis ad-Dasūqī, p. 26 (\AR{الحُكْم العقليّ ينحصر في ثلاثة اقسام}), 34 etc.}. Cfr. \AR{حصر} apud \Name{Dozy}, I, 294,\textit{b}; \Name{Friedlaender}, 25,\textit{a}; \textit{Gloss. Tanbīh}, XVI.

\LEnt \AR{حطّ} (I et VII) v. \AR{رفع}.

\LEnt \Ln{15}\AR{حكم} — IV, \textit{accurate deprehendere, definire}, \AR{١٢٣}\textsubscript{15}, \AR{١٤٨}\textsubscript{11, 24}; cfr. \Name{Lane} et \Name{Dozy}, I, 309,\textit{b}. — \AR{مُحْكَمٌ} \textit{praecise definitus, correctus, exacte constitutus}, oppos. \AR{مُطْلَقٌ}, \AR{١٤٨}\textsubscript{20, 23}, \AR{٢٢٦}\textsubscript{6}; eius synonymum \AR{مُعَدَّلٌ} \AR{١٥٩}\textsubscript{20, 21}, \AR{١٦٠}\textsubscript{1, 8}, \AR{١٦٧} pluries. — \AR{أَحْكَمُ} comparativus a \AR{مُحْكَمٌ}: \AR{١٤٥}\textsubscript{2} \AR{انّ ذلك هو اصحّ واحكم} « id certius et verius cognoscitur »; \AR{١٧٨}\textsubscript{16} \AR{اصحّ واحكم} « melius et certius ». Cfr. \textit{Gloss. Tabari}, p. \textsc{cxcix}.

\LEnt \Ln{20}\AR{حَلْقَةٌ} pl. \AR{حَلَقٌ} \textit{armilla, circulus metallicus} in instrumentis astronomicis, \AR{٢١١}–\AR{٢١٤}; unde \AR{ذات الحَلَق} \Gr{ἡ κρικωτὴ σφαῖρα}, \textit{sphaera armillaris}, \AR{١٨٧}\textsubscript{18} (cfr. \Name{Dozy} ex Prol.). — \textit{Armilla suspensoria} astrolabii, unde apud nostrates \textit{alhantica, alphantia, abalhantica}, \AR{٢١٣}\textsubscript{17}; cfr. \Name{Dorn}, \textit{Drei Instr.}, 27, 141; \Name{Dozy}, I, 317,\textit{a}; et quae s. v. \AR{عروة} expono.

\LEnt \AR{الحِمَارَانِ} \Gr{οἱ ὄνοι}, \textit{Aselli}, \Gr{γ} et \Gr{δ} \textit{Cancri}, \AR{٢٥٧}; cfr. \Name{aṣ–Ṣūfī}, 151. Perperam \Name{Lane} \Gr{α} et \Gr{δ}.

\LEnt \Ln{25}\AR{الحامل} v. \AR{فلك}.

\LEnt \AR{حَنِيفٌ} \Gr{παραβάτης}, \textit{apostata} \AR{٢٣٠}, \AR{٢٣١}, ex fonte historico Syriaco; cfr. II, 195. Praeterea \textit{Gloss.} \textit{Tabari}, \textsc{ccvi}: « \AR{حنف} I, \textit{deviavit a vera fide, malae religionis fuit} »; \Name{Lane}, etc.

\LEnt \AR{حوت} — \AR{الحُوت الجَنُوبيّ} \Gr{ὁ νότιος Ἰχϑύς}, constellatio \textit{Piscis Australis}, \AR{٢٧٤} (ex vetere Almagesti versione); cfr. \Name{Lane} ex al–Qazwīnī. — \AR{فَمْ الحُوت الجَنُوبيّ} \Gr{α} \textit{Piscis australis, Fomalhaut}, \Ln{30}\AR{٢٦٤}, \AR{٢٧٤}; \Name{Lane} ex al–Qazwīnī.

\LEnt \AR{حول} — \AR{تحويل السِّنِين} \textit{revolutiones annorum tropicorum}\PrNote{3}{329}{Perperam « permutationes » in vers. \Name{al-Bīrūnī}, \textit{Chron.}, 265, l. 35 (= text. 270, l. 15). }, \AR{١٩٢}–\AR{١٩٣}; \AR{تحويل سِنِي المواليد} \textit{revolutiones annorum tropicorum inde a nativitatis momento}, \AR{٢٢٣}–\AR{٢٢٤}. - - \AR{وَقْت التحويل} pl. \AR{أوْقات التحاويل} \textit{temporis momentum quo revolutio anni tropici perficitur}.

\LEnt \AR{الحَوَّاءُ} \Gr{ὁ Ὀφιοῦχος}, constellatio \textit{Ophiuchi} vel \textit{Serpentarii}, \AR{٢٥١}, \AR{٢٥٢}; \Name{Lane} ex al–Qazwīnī.

\LEnt \Ln{35}\AR{الحَيَّةُ} \Gr{ὁ Ὄφις}, constellatio \textit{Serpentis}, \AR{٢٥١}; ac ita \Name{aṣ–Ṣūfī}, 58, 95, \Name{al–Qazwīnī}, ed. Wüstenfeld,\Nal{330} I, 33 et reliqui omnes. Perperam \Name{Lane}, II, 681,\textit{c}: « \textit{the constellation Draco}, commonly called \AR{التِّنِّينُ} ».

\LEnt \AR{خرج} — \AR{خَارِجُ المَرْكَز} \Gr{ὁ ἔκκεντρος}, circulus \textit{excentricus}, persaepe. — \AR{مَخْرَج عُنْق الحَيَّة} \Gr{β} \textit{Serpentis}, \AR{٢٧٧}.

\LEnt \AR{خسوف} v. \AR{كسوف}.

\LEnt \Ln{5}\AR{خطّ} — \AR{خَطّ ]ما بين[ المشرق والمغرب} \textit{linea E–W}, linea punctum ortus cum puncto occasus in plano horizontis coniungens, \AR{٣٥}, \AR{٣٦}. — \AR{خطّ ]ما بين[ الشمال والجَنُوب} \textit{linea N–S}, \AR{٣٥}–\AR{٣٦}. — \AR{خَطّ الٱسْتِوَاء} apud al–Battānī et astronomos omnes est \textit{aequator terrestris}, non caelestis.

\LEnt \AR{]خَفِيفٌ[} pl. \AR{خِفَافٌ} planeta \textit{altero velocior}, \AR{١٩٥}\textsubscript{2}. Cfr. scriptores s. v. \AR{ثقيل} adductos.

\LEnt \AR{خفض} — \AR{اِنْخِفَاض القُطْب عن الأُفْق} \textit{depressio poli sub horizonte} \AR{٢٢}\textsubscript{12}, oppos. \AR{ارتفاع} (cfr. \AR{١٢٩}\textsubscript{4}). \Ln{10}Perperam impressum \AR{انحفاض} apud \Name{Oloug Beg} 66 (l. 2, 7), 98–99 text.; igitur emendanda adnotatio Sédillot, p. 254 vers. Synonymum \AR{انحطاط}, quo \Name{Ḥabash} utitur, occurrit etiam \Name{Oloug Beg}, 100–101 text. — \AR{مُنْخَفِضٌ} (planeta) i. q. \AR{سامع} vel \AR{مطيع}, \AR{١٩٥}\textsubscript{19, 20}.

\LEnt \AR{اِخْتِفَاءٌ} \Gr{κρύψις}, \textit{occultatio} planetae sub radiis Solis, \AR{١٧٦}–\AR{١٧٨}.

\LEnt \AR{خلف} — \AR{وَتَر اختلاف الأُفْق} v. \AR{٣٤}\textsubscript{4} et I, 183. — \AR{اختلاف الحَرَكة} \textit{a}) \Gr{τῆς κινήσεως ἀνωμαλία}, i. q. \AR{تعديل} \Ln{15}\textit{aequatio centri}, i. e. differentia inter veram et mediam longitudinem Solis aut planetarum, \AR{٦٤}, \AR{٦٧}\textsubscript{20}, \AR{٦٩}\textsubscript{18}, \AR{٧٠}\textsubscript{17}, \AR{٧٢}\textsubscript{8, 10}, \AR{٧٣}\textsubscript{10}, \AR{٧٤}\textsubscript{14} = \AR{اختلاف المسير}, \AR{٩٥}\textsubscript{6}; \textit{b}) \Gr{ἀνωμαλία, ἡ τῆς} \Gr{ἀνωμαλίας κίνησις}, \textit{anomalia, motus anomalisticus, argumentum anomaliae} (v. I, 213), i. q. \AR{الحاصة}, \AR{٧٨}\textsubscript{5}. — \AR{حركة الاختلاف} (\AR{٦٨}\textsubscript{7}) vel \AR{الحركة في الاختلاف} (\AR{٨٦}\textsubscript{9}) vel \AR{المسير في الاختلاف} (\AR{٨٥}\textsubscript{19}, \AR{٨٦}\textsubscript{20}) \Gr{ἡ τῆς ἀνωμαλίας κίνησις}, \textit{motus anomalisticus} in epicyclo inde ab apogeo epicycli,\Ln{20} i. q. \AR{الحاصّة}. — \AR{الاختلاف المُفْرَد} \Gr{ἡ πρώτη ἀνωμαλία, ἡ ἁπλῆ ἀνωμαλία}, \textit{inaequalitas simplex} Lunae, \AR{٧٦}\textsubscript{7}, \AR{٧٧}\textsubscript{11}, \AR{٧٨}\textsubscript{10} etc. — \AR{الاختلاف الثاني} \Gr{ἡ δευτέρα ἀνωμαλία}, \textit{inaequalitas secunda} Lunae \AR{٧٦}\textsubscript{9}, \AR{٧٩}\textsubscript{4} etc. — \AR{اختلاف رُبْع دائرة الكوكب} \textit{differentia ascensionalis} stellae cuiuslibet, \AR{٤٩}\textsubscript{3, 4} (cfr. I, 195). — \AR{اختلاف النهار في رُبْع الدائرة} \Gr{ἡ ὑπεροχὴ τῶν ἐπὶ τῆς ὀρϑῆς} \Gr{καὶ τῆς ἐγκεκλιμένης σφαίρας ἀναφορῶν}, \textit{differentia ascensionalis} puncti eclipticae \AR{٣٩}\textsubscript{18, 21}, \Ln{25}\AR{٤٠}\textsubscript{5, 6} (cfr. I, 187 et 195). — \AR{نِصْف اختلاف النهارَيْن} \textit{differentia duorum arcuum semidiurnorum}, \AR{٤٩}\textsubscript{18, 19, 21}, \AR{٥٠}\textsubscript{3, 4}. — \AR{اختلاف مَجَاز الكوكب في وَسَط السماء} \textit{differentia inter} \textit{ascensionem rectam stellae et ascensionem rectam gradus longitudinis eiusdem stellae}, \AR{٤٨} pluries (cfr. I, 194). — \AR{اختلاف المَنْظَر} \Gr{παράλλαξις}, \textit{parallaxis}, quae fit \AR{في الطول} \Gr{κατὰ} \Gr{μῆκος}, \textit{longitudinis}, \AR{في العَرْض} \Gr{κατὰ πλάτος}, \textit{latitudinis}, \AR{في الارتفاع} \Gr{ἐπὶ τοῦ διὰ τοῦ κατὰ κο}- \Ln{30}\Gr{ρυφὴν σημείου καὶ τοῦ κέντρου τῆς σελήνης γραφομένου μεγίστου κύκλου}, \textit{altitudinis}, \AR{١١٤}–\AR{١٢٧} et II, 92–101. — \AR{حَرَكَةٌ مُخْتَلِفَةٌ} (oppos. \AR{الحركة الوُسْطَى}) \Gr{ἡ ἀνώμαλος κίνησις}, \textit{motus inaequalis} seu \textit{verus}, \AR{٦٧}\textsubscript{ult.} — \AR{يَوْمٌ مُخْتَلِفٌ} (oppos. \AR{اليوم الاوسط}) \Gr{ἀνώμαλον} seu \Gr{καιρικὸν νυχϑήμερον}, \textit{dies} \textit{inaequalis}, \AR{٧٣}\textsubscript{2} etc.

\LEnt \AR{خلق} — \AR{خِلْقَةُ المِرِّيخِ}, iuxta coniecturam meam pro \AR{خلعه المرٮح} codicis, « natura Martis », nomen \Ln{35}\textit{Antaris} seu \Gr{α} \textit{Scorpii} in quodam Almagesti exemplari apud \Name{Naṣīr ad-dīn aṭ–Ṭūsī} (v. hoc t. II, 285); apud \Name{al-Bīrūnī}, quem t. II, 287 laudavi, \AR{طبيعة المرّيخ}. Est versio Graeci nominis \Gr{Ἀντάρης}. \Name{Ptolemaeus}, \textit{Tetrab.}, I, 9 (= Francof., I, 7) Antarem assimilat Marti (\Gr{Ἄρης}), et perpaulum etiam Iovi, naturā effectibusque; ei quoque Iovis et Martis naturam tribuit \Name{Hermes}, \textit{De stellis beibeniis}, f. 108 editionis impressae in calce commentarii \Ln{40}Haly [‘Alī ibn Riḍwān] in Quadripartitum, Venetiis 1519. Cfr. \Name{Bouché–Leclercq}, \Nal{331}143, n. 3: « Le scorpion est le domicile de Mars (Arès), qui y a son Sosie, Antarès, \Gr{τῷ} \Gr{Ἄρει τὴν χρόαν ὅμοιος} (Cleomed., II, 11) »; et 191, n. 3: « C’est en l’honneur de Mars (\Gr{Ἄρης}) — ou peut-être comme force antagoniste et atténuante, participant un peu de la nature de Jupiter (Ptol., \textit{Tetrab.}, II [sic], 9) — que l’étoile la plus brillante du \Ln{5}Scorpion porte le nom d’ \Gr{Ἀντάρης} ».

\LEnt \AR{]خَامِسَةٌ[} pl. \AR{خَوَامِسُ} \textit{quintae partes sexagesimae, minuta quinta}, \AR{٩}\textsubscript{10}, \AR{١٠}.

\LEnt \AR{خُوصِيٌّ} iuxta coniecturam II, 285, 286–87, in \textit{Almagesto} verso ab \Name{al-Ḥaǵǵāǵ ibn Yūsuf}, \Gr{ὑπόκιῤῥος}, \textit{subrufus, coloris inter flavum et rubrum}. Adiectivis relativis colores designantibus, quae p. 286 memoravi, alia multa addere possum: \AR{زُبْدِيّ} apud \Name{Dozy}; \AR{آسِيّ}, \Ln{10}\AR{بَهَارِيّ}, \AR{خَمْريّ}, \AR{فِضِّيّ} apud \Name{Fleischer}, \textit{Kl. Schr.}, II, 178 (et \AR{عُصْفُرِيّ} II, 639); \AR{قَرَظِيّ} « lohfarben » apud \Name{Ibn Durayd}, \textit{Geneal. Handbuch}, p. 56, l. 5; complura alia apud \Name{ad-Dimashqī}, p. 62-69 text., 69-80 vers., et \Name{Ahmed Teifascite}, \textit{Fior di pensieri}, p. 10, 11, 14, 24, 34, 35 text.\PrNote{1}{331}{Praeterea abstracta \AR{بِلَّوْريّة} (Dim. 69 ult., 70 pr. text.), \AR{كُحْلِيّة} (Teif. 44), \AR{سَمَاويّة} (Teif. 49, Dim. 65), \AR{وَرْديّة} (Teif. 49, Dim. 65).}. Idem fit hodiernis dialectis; exemplorum copia apud \Name{Harfouch}, \textit{Drogman arabe}, Beyrouth 1894, p. 64, ac \Name{Eidenschenk} et \Name{Cohen–Solal}, \Ln{15}\textit{Mots usuels de la langue arabe}, Alger 1897, p. 167.

\LEnt \AR{الدَّجَاجَةُ} \Gr{ἡ Ὄρνις} « gallina » (apud Eratosthenem ac Teucrum etiam \Gr{ὁ Κύκνος, τὸ Ὄρνεον}), constellatio \textit{Cygni}, \AR{٢٤٩}, \AR{٢٧٦}. Cfr. \Name{Lane} (ex al-Qazwīnī).

\LEnt \AR{مَدْخَلٌ} \textit{initium} mensis, \textit{prima dies} mensis, \AR{١٠٢}\textsubscript{11}, \AR{١٠٣}\textsubscript{10}; ac ita chronologi omnes, qui vocem etiam de \textit{prima die anni} usurpant. \Name{Lane}: « a time of entrance » (sine auctoritate).

\LEnt \Ln{20}\AR{دَرَجَةٌ} coll. \AR{دَرَجٌ} pl. \AR{دَرَجَاتٌ} i. q. \AR{جُزْءٌ} (\AR{٨}\textsubscript{19-20}) \Gr{μοῖρα}, \textit{gradus} circuli. Plur. auctor post numeralia dumtaxat adhibet, \AR{٤٠}\textsubscript{14}, \AR{٤١}\textsubscript{2} etc.; sine numeralibus adpendice spuria \AR{٢٢٤}–\AR{٢٢٥}. Cfr. \Name{Lane} ex TA.

\LEnt \AR{دَرِيجَانٌ} pl. \AR{دَرِيجَانَاتٌ} \Gr{δεκανός, πρόσωπον}, \textit{adorogen, decanus, facies} astrologica, vox Albatenio ignota, v. I, p. \textsc{xxx}–\textsc{xxxi}, et t. II, 310–312; \Name{al-Bīrūnī}, \textit{India}, p. 307 text., II, 222 vers.

\LEnt \AR{]دَلِيلٌ[} pl. \AR{أدِلَّاءُ} \Gr{ὁ ἀφέτης, ὁ κύριος τῆς ζωῆς}, \textit{apheta, significator, hileg, hilegium}, \AR{٢٠٣}\textsubscript{1}; cfr. t. I, \Ln{25}p. 313–314. Inepta definitio apud \Name{Dozy}, I, 455–56 (ex Prol.), qui singul. solum praebet. Est \RtoL{\Wd{SY}{ܡܕܰܒܪܳܢܳܐ}} « rector, gubernator, administrator » apud \Name{Bardesane}, \textit{Le Livre des lois} \textit{des pays}, pluribus locis collectis a Nau in introd. p. 18 (Nau « conducteurs » vertit). — \AR{دَلَالَةٌ} pl. \AR{دَلَالَاتٌ} et \AR{دَلَائِلُ} \Gr{ἐπισημασία}, \textit{significatio}, res quam caelestia eventuram portendunt, vers. \textit{Tetrabibli} loco laud. t. I, p. \textsc{xxii}; \Name{Abū Ma‘shar}, l. l. hoc t. II in addit. ad I, \Ln{30}p. \textsc{lxxviii}; \Name{Abū Ma‘shar}, \textit{Introductorium}, maqālah VI, faṣl I (apud \Name{Boll}, \textit{Sphaera}, p. 490 pluries); \Name{Nicoll}, \textit{Catal. Bodlei.}, p. 238 sq.

\LEnt \AR{الدُّلْفِينُ} \Gr{ὁ Δελφίν}, constellatio \textit{Delphini}, \AR{٢٥٣}; \Name{Lane} ex al-Qazwīnī.

\LEnt \AR{دَوْرٌ} pl. \AR{أَدْوَارٌ} \Gr{κύκλος}, \textit{circulus, quantitas 360 graduum}, \AR{٩}\textsubscript{16, 17, 18}, \AR{٤١}\textsubscript{ult.}, \AR{٤٢} (\AR{دورة}), \AR{٧٨}\textsubscript{16}, \AR{١٠٦}\textsubscript{ult.}, \AR{١٠٧}\textsubscript{1, 8}, \AR{١١٠}\textsubscript{3, 4}, \AR{١١٢}\textsubscript{20} (\AR{دورة}) etc. — \AR{تَدْوِيرٌ} \textit{rotunditas}, \AR{٢٧٠}\textsubscript{ult.}\PrNote{2}{331}{Hoc loco etiam Almagestum ab \Name{al-Ḥaǵǵāǵ} versum habebat \AR{تدوير}, ut \Name{Gherardi} interpretatio ostendit: « quae est super revolutionem oris vasis super arcum meridianum ». Graece: \Gr{ὁ ἐπὶ} \Gr{τῆς νοτίου περιφερείας τοῦ στόματος}. }, \AR{٢٧٨}\textsubscript{paen.}; cfr. \Name{al-Edrīsī}, ed. \Ln{35}Amari et Schiaparelli, \AR{٧}\textsubscript{2}: \AR{انّ الارض مدوَّرة كتدوير الكرة}. — \AR{تدوير السَّفِينَة} \Gr{ε} \textit{Navis} (seu \Nal{332}Lac. 864) iuxta \Name{Baily}, \Gr{ψ} \textit{Navis} iuxta \Name{Schjellerup}, \AR{٢٧٨}. — \AR{فَلَك التدوير} \textit{epicyclus}, v. \AR{فلك}. — \AR{مِدْوَارٌ} \textit{circinus}, \AR{١٥٤}\textsubscript{18}, \AR{١٧٠}\textsubscript{5}, \AR{٢٠٤}\textsubscript{19}, \AR{٢١٠}\textsubscript{9}, \AR{٢١١} quinquies. — \AR{الفلك المُدِير} v. \AR{فلك}.

\LEnt \AR{دَوْلَابِيٌّ} motus \textit{ad similitudinem rotae aquariae}, rotatio (\AR{دَوْر}) \textit{quae verticaliter fit} circa axem horizontalem, \AR{٢١}\textsubscript{22}, \AR{٢٤}\textsubscript{11} (cfr. I, 14, n. 2). Item \AR{حركة دولابيّة} \Name{al–Qazwīnī}, ed. Wüstenfeld, \Ln{5}I, 16, l. 5 a f. (ed. Kahir., I, 24), et II, 384, l. 10; \AR{دولابيّة الحركة} \Name{ad-Dimashqī} 27 text., 25 vers. Apud \Name{Dozy}, I, 478,\textit{a}: « \AR{دولابيّ} \textit{ayant un mouvement de rotation}, Maml., II, 1, 3 ».

\LEnt \AR{الذُّؤَابَةُ} \Gr{ὁ Πλόκαμος}, constellatio \textit{Comae Berenices}, \AR{١٨٨}\textsubscript{15}, \AR{١٨٩}\textsubscript{1, 12}, \AR{٢٥٨}, \AR{٢٧٨}; plur. \AR{الذَّوَائِب}, \AR{٢٥٩}.

\LEnt \AR{الذَّنَبُ} \Gr{ὁ καταβιβάζων} (\Gr{σύνδεσμος}), \textit{nodus descendens} orbitae Lunae, \AR{٧٦}\textsubscript{16}, \AR{١١٣} plur., \AR{١١٤}\textsubscript{6, 7}. — \Ln{10}\AR{ذَنَب الأَسَد} \textit{Denebola}, \Gr{β} \textit{Leonis}, \AR{٢٥٨}, \AR{٢٧٥} (\Name{Lane} sine auctor.). — \AR{ذَنَب الدَّجَاجَة} \textit{Deneb}, \Gr{α} \textit{Cygni}, \AR{٢٧٦} (\Name{Lane} sine auctor.).

\LEnt \AR{الرَّأْس} \Gr{ὁ ἀναβιβάζων} (\Gr{σύνδεσμος}), \textit{nodus ascendens} orbitae Lunae, \AR{٧٦}\textsubscript{15}, \AR{١١٣} plur., \AR{١١٤}\textsubscript{6}. — \AR{رَأْس} dicitur, apud al-Battānī, de solis punctis aequinoctialibus et solstitialibus: \AR{رَأْس الحَمَل} \textit{initium Arietis}, \AR{٢٣}\textsubscript{18}, \AR{٥٥}\textsubscript{2, 4}, \AR{٢١٠}\textsubscript{18, 22}; \AR{راس الجَدْي} \textit{initium Capricorni}, \AR{٢٣}\textsubscript{14}, \AR{٢٩}\textsubscript{16}, \AR{٤٧}–\AR{٤٨} pluries,\Ln{15} \AR{١٩٥}\textsubscript{10, 15}, \AR{١٩٦}\textsubscript{8}, \AR{٢٠٣}\textsubscript{15}, \AR{٢١٠}\textsubscript{17}; \AR{راس السَّرَطان} \textit{initium Cancri}, \AR{٢٣}\textsubscript{12, 17}, \AR{٢٩}\textsubscript{16}, \AR{٣٠}\textsubscript{18}, \AR{٤٧}–\AR{٤٨} pluries, \AR{١٩٥}\textsubscript{10}. \AR{١٩٦}\textsubscript{8}, \AR{٢٠٤}\textsubscript{7}, \AR{٢٠٨}\textsubscript{18}, \AR{٢١٠}\textsubscript{17}; \AR{راس الميزان} \textit{initium Librae}, \AR{٢١٠}\textsubscript{8}. Pro initiis reliquorum signorum \AR{اوّل} dumtaxat adhibet, quo interdum etiam principia signorum aequinoctialium et solstitialium designat. Sed apud \Name{Ḥabash} de omnibus signis dicitur (f. 77,r. paen.: \AR{مَدْخَل الشمس رؤوس البروج}). — \AR{راس أفُلّن} v. \AR{افلّن}. — \AR{راس ايرقلاس} v. \AR{ايرقلاس}. — \AR{راس الجَبَّار} \Ln{20}\Gr{λ} \textit{Orionis}, \AR{٢٧٨}. — \AR{راس الغُول} \textit{Algol}, \Gr{β} \textit{Persei}, \AR{٢٧٦}.

\LEnt \AR{مِرْآةٌ} \textit{instrumentum quo res cernuntur}, v. t. I, p. \textsc{lxxv} (et addit. hoc II tomo). — \AR{قَوْس الرُّؤْيَة} \textit{a}) \textit{arcus apparitionis} Lunae novae, \textit{medius} \AR{الوُسْطَى} et \textit{aequatus} \AR{مُعَدَّلة}, \AR{١٣٠}\textsubscript{3, 10}, \AR{١٣١}\textsubscript{18}, \AR{١٣٢}\textsubscript{5, 7, 8}, \AR{١٣٣}\textsubscript{13}, \AR{١٣٤} plur.; cfr. t. I, 267–271. \textit{b}) \textit{arcus apparitionis} planetarum, \AR{١٧٧} quater; cfr. II, 255–262. — \AR{مَرْئِيّ} \Gr{φαινόμενος}, locus \textit{visus}, \textit{apparens}; de Sole i. q. locus \Ln{25}\textit{verus} (\AR{١١٦}\textsubscript{6}: \AR{ونَجدُ موضع الشمس المرئيّ موافقًا لموضع الشمس الحقيقيّ}), de Luna locus observatione deprehensus et correctione parallaxium egens, \AR{٥٢} pluries, \AR{٥٣}\textsubscript{ult.}, \AR{٨٥}\textsubscript{21}, \AR{٨٨}\textsubscript{5} etc.

\LEnt \AR{ربط} — VIII, \textit{colligari}, constr. cum \AR{مع}, \AR{١٩٤}\textsubscript{14}. — \AR{البروج المُرْتَبِطَة} \textit{signa zodiaci cognata} i. e. quae inter se per aliquem aspectum astrologicum consociantur, \AR{١٩٤}\textsubscript{14}.

\LEnt \AR{ربع} — II, \textit{in quatuor partes dividere}\PrNote{1}{332}{Ergo \Name{Abulfathi} \textit{Annales Samaritani}, p 118, l. 14: \AR{والاربع مقالات التي تسمّى مربّعة بطلميوس} (\Gr{ἡ Τετράβιβλος}, Quadripartitum).}, \AR{٣٥}\textsubscript{8}, \AR{٣٦}\textsubscript{1}, \AR{١٣٤}\textsubscript{20} (\AR{ورَبِّعْها بخَطَّيْن يتقاطعان على المركز على زوايا قائمة}\Ln{30}), \AR{١٥٤}\textsubscript{16} (\AR{ثمّ رَبِّعِ الدائرتَيْن أرْباعًا متساويةً}), \AR{١٥٥}\textsubscript{20}, \AR{١٧٠}\textsubscript{2}, \AR{٢٠٣}\textsubscript{12}, \AR{٢٠٥}\textsubscript{2}, \AR{٢٠٧}\textsubscript{21}. Cfr. \AR{تربيع} et \Name{Lane} (« he made it four »). — \AR{رُبْع} i. q. \AR{لِبْنَة}, \textit{quadrans muralis}, \AR{٤٣}\textsubscript{21}, \AR{٤٥}\textsubscript{1}, \AR{١٢٨}\textsubscript{1}; cfr. \Name{Dozy}, I, 503,\textit{b} (« Rba’a–el–moudjib », l. \AR{الرُّبْع المُجَيَّب} « quadrans muralis in quo sinus trigonometrici inscripti sunt » ita ut quantitates observatae non indigeant reductione per tabulas trigonometricas). — \AR{الرَّابِعُ} (pro \AR{الوَتَد الرابع}) \textit{paxillus quartus}, \textit{imum} \Ln{35}\textit{Caelum}, punctum eclipticae in meridiano inferiore, \AR{١١٠}\textsubscript{8} (cfr. I, 248). — \AR{]رَابِعَة[} pl. \AR{رَوَابعُ} \textit{quartae partes sexagesimae, minuta quarta}, \AR{٩} quater, \AR{١٠}, \AR{١١}. — \AR{تَرْبِيعٌ} \textit{quadratura}, \textit{quarta circuli pars}\PrNote{2}{332}{Cui subtenditur latus quadrati circulo inscripti. }, arcus 90°; \AR{١٨١}\textsubscript{ult.} \AR{على تربيع الشمس الاوسط} « in media quadratura \Nal{333}a Sole »; \AR{٢١١}\textsubscript{5} \AR{على تربيع جزء الكوكب من فلك البروج} « [circini extremitatem ponemus] in ecliptica, 90° a gradu stellae »\PrNote{1}{333}{Ergo apud \Name{Ḥabash} f. 135,v., 136,r. et v., 138,r. et v., \AR{تربيع الطالع} \textit{nonagesimus}.}; \AR{١١٦}\textsubscript{16} \AR{في تربيعَيِ الشَّهْر} \Gr{ἐν ταῖς διχοτόμοις ἀμφοτέραις} « in ambabus quadraturis mensis [lunaris] » i. e. 90° et 270° ab oppositione Lunae cum Sole. Item apud astrologos \Gr{τὸ τετράγωνον}, \textit{quadratura, quadratus aspectus, tetragonum}, \AR{١٩٤}–\AR{١٩٧}. \Ln{5}— \AR{المُرَبَّع} \Gr{η} \textit{ac} \Gr{ϑ} \textit{Cancri}, \AR{٢٥٧}.

\LEnt \AR{مُرَتَّبٌ} \textit{praecisus, bene definitus, exacte constitutus}, t. I, 280 et 281 (ex \Name{al-Khāzinī}), i. q. \AR{مُحْكَمٌ} et \AR{مُعَدَّلٌ}. — \AR{مَرْتَبَةٌ} pl. \AR{مَرَاتِبُ} \Gr{βαθμός} (\Name{Theonis}), v. \AR{صعد} et \AR{هبط}.

\LEnt \AR{رَجَعَ} i, \textit{regredi, retrogradum esse}, de planetis, \AR{١٧٣}\textsubscript{17, 21}. — \AR{رَاجِعٌ} \Gr{προηγούμενος}, \textit{retrogradus} planeta, \AR{١٧٣}\textsubscript{16}, \AR{١٧٨}\textsubscript{2}. — \AR{رُجُوعٌ} \Gr{προήγησις}, \textit{regressus, retrogradatio} planetarum, \AR{٩٨} sq., \AR{١٧٣} \Ln{10}et II, 138–139. — V. \AR{قَوْس} et \AR{وَتَر}.

\LEnt \AR{رجل} — \AR{رِجْل الجَوْزَاء} \textit{Rigel}, \Gr{β} \textit{Orionis}, \AR{٢٦٨}, \AR{٢٧٥}. — \AR{رِجْل الفَرَس} \Gr{α} \textit{Centauri}, \AR{٢٧٢}, \AR{٢٧٩}; apud reliquos astronomos \AR{رجل قنطورس} (v. II, 174, n.).

\LEnt \AR{رحي} — \AR{دَوْرٌ رَحَاوِيٌّ} \textit{rotatio ad similitudinem molae}, i. e. \textit{rotatio horizontalis circa axem} \textit{verticalem} \AR{٢٤}\textsubscript{11} bis, cfr. I, 16, n. \Name{Al-Qazwīnī}, ed. Wüst., I, 16, l. 5 a f. (= ed. Kahir., I, \Ln{15}24) et II, 384, l. 10, \AR{حركة رَحَوِيَّة}; \Name{ad-Dimashqī}, 27 text., 25 vers. \AR{دَوَرَانًا رَحَوِيًّا}.

\LEnt \AR{رُخَامَةٌ} \textit{horologium sciothericum}, praesertim \textit{horizontale}, \AR{٢٠٣}–\AR{٢٠٦}; \AR{الرخامة القائمة} \textit{sciothericum} \textit{verticale}, \AR{٢٠٨}\textsubscript{14}. Vox iam apud \Name{al-Farghānī}, \Name{al-Khuwārizmī} etc. V. etiam \Name{Dozy}, I, 519,\textit{a} (ex Dorn et Catal. Leid.); \Name{al-Ǵaghmīnī}, 234 (cum emend. mea ZDMG. XLVIII, 1894, 122); \Name{Beigel}, \textit{Ueber die Gnomik} [sic] \textit{der Araber}, Fundgruben des Orients, \Ln{20}t. I, 1809, 412, etc.

\LEnt \AR{المرْزَمُ} \Gr{β} \textit{Canis minoris}, \AR{١٨٨}\textsubscript{15} (cfr. I, 125, n. 3 et 295), \AR{١٨٩}\textsubscript{12}, ac II, 283 (ex vers. Hispanica). Cfr. \Name{Lane}.

\LEnt \AR{رِسَالَةٌ} \textit{praecepta calculi, processus supputandi}, apud nonnullos scriptores. Exemplis t. I, p. \textsc{xxxii}, n. 3, collectis addantur: glossa lectoris cuiusdam in textum \Name{Ḥabash}, f. 146,r. irrepta,\Ln{25} \AR{وامّا الذي في الرسالة الصحيحة لحبش فهو ان نضرب جملة الخاصّة المعدَّلة بالجدول الاول في جيب...}; item apud \Name{Ibn Abī Uṣaybi‘ah}, II, 40 (vita Aṣbagh b. Muḥ. Ibn as-Samḥ) \AR{زيجه الذي الفه على احد مذاهب الهند المعروف بالسندهند وهو كتاب كبير مقسم على جزئين احدهما في الجداول والآخر في رسائل الجداول} « quarum altera tabulas exhibebat, altera rationes supputandi per tabulas ipsas », quod \Name{Suter}, p. 85, « Abhandlungen (Erläuterungen) » \Ln{30}reddidit. — \AR{مُرْسَلٌ} \textit{a}) \textit{vulgo traditus, e traditione acceptus, communiter receptus}, \AR{١١٦}\textsubscript{5} \AR{الى الالف والمائتين والعشرة التي جعلها بُعْد الشمس المُرْسَل عن مركز الارض} « ad ea 1210 quae [Ptolemaeus] posuit tanquam distantiam Solis geocentricam communiter recipiendam »; \AR{١٨١}, in titulo capitis, \AR{وذكرُها مرسلًا على نحو ما ذكرته القدماء والاوائل} « iuxta traditionem receptam, quam veteres tradiderunt ». Item I, 280 (ex \Name{al-Khāzinī}) \AR{القول الثاني عَمَلُه مرسلًا} « methodus\Ln{35} secunda, e traditione accepta [Indorum] ». Cfr. \textit{Gloss. Tabari}, p. \textsc{cclxii} sq.: « \AR{مُرْسَلٌ} \textit{communis} de mensura »\PrNote{2}{333}{Locum parallelum \textit{Annalium} \Name{Ibn al–Athīr}, ed. Tornberg, VI, 254 (\AR{كيلًا مرسلًا}) male « mesure comble » vertit \Name{Sauvaire}, \textit{Matériaux}, 3\textsuperscript{e} partie (J. As., 8, t. VII, 1886, 452). }; \Name{Dozy} \AR{الكلام المُرْسَل} « prose simple et libre, sans \Nal{334}rime ». Fortasse ad hanc significationem pertinet primum exemplorum apud \Name{Friedlaender}, 48: \AR{يكاد لا تجد بوجه شخصا ضفي له هذا الباب نعم ولا تجد فيه كلاما مرسلا لاحد الا على تشويش كثير} « nullum fere invenies cui hoc argumentum sit clarum; immo nullius hominis sermonem vulgo receptum de hoc invenies qui valde inordinatus non sit »; \Ln{5}Friedl.: « eine deutliche (?) Ansicht ». \Name{Ibn al-Haytham}, \textit{ḥay’at al-‘ālam}\PrNote{1}{334}{Apud \Name{Steinschneider}, \textit{Supplément à} \textit{la notice sur un ouvrage astron. d’Ibn Haitam} (Bullettino di bibliografia e di storia delle scienze matematiche, XVI, 1883, p. 510).}. \AR{لم يزل كثير من اصحاب التعليم ممن انعم النظر في علم الهيئة ... يجردون قولا مرسلا يشرحون فيه بالجليل من القول شكل العالم وكل واحد من اجزائه ... الا انهم سلكوا في ذلك طريقا ...} « non desierunt mathematici, in rebus caelestibus optime versati, ... ab eo quod seorsum ponerent sermonem communiter receptum, quo egregie ostenderent formam mundi omniumque eius \Ln{10}partium ...; sed in hoc faciendo secuti sunt viam ... ». Ibn al-Haytham postea res vult non uberius sed nova ratione docere. Interpres Hebraicus \Name{Jacob ben Machir} (Bullet. XIV, 1881, p. 737) vertit: \RtoL{\Wd{HE}{יכונו} \Wd{HE}{מאמר} \Wd{HE}{פשוט} \Wd{HE}{יבארו} \Wd{HE}{בו} \Wd{HE}{במאמר} \Wd{HE}{נכבד} \Wd{HE}{מספיק}} « sermonem simplicem instituerent, quo explicarent illustri ac sufficienti sermone ... ». Hebraica versio \Name{Salomonis ibn Pater}, an. 1322 facta (Bullet. ibid., 739): \RtoL{\Wd{HE}{להפריד} \Wd{HE}{מאמר} \Wd{HE}{משולח} \Wd{HE}{יבארו} \Wd{HE}{בו} \Wd{HE}{במאמר} \Wd{HE}{גם} \Wd{HE}{אבו׳}}\Ln{15} « quod missum\PrNote{2}{334}{I. e. \AR{مُرْسَل}. \Name{Steinschn.}, Bull. XVI, 1883, 507: « \RtoL{\Wd{HE}{משולח}} ce qui est ordinairement la version de \AR{مطلق}, \textit{absolu} ». Eodem loco pro \RtoL{\Wd{HE}{אבו׳}} restituendum autumat \RtoL{\Wd{HE}{נכבד} \Wd{HE}{אוכית}}. } sermonem separarent, quo exponerent, sermone etiam illustri ... ». \Name{Abraham de Balmes} (Bull. XIV, 733) ex Hebraico: « ut simplicem sermonem intenderent quo nobili narratione ac sufficienti notam facerent ... ». \textit{b}) \textit{rerum summam obiter tangens} sermo, \textit{res summatim exponens}, \AR{١٠٩}\textsubscript{20-21} \AR{قد تقدم ذكره في هذا الكتاب ... ذكرًا مُرْسَلًا} « id hoc libro iam summatim expositum est ». Item \Name{Ḥamzah\Ln{20} al-Iṣfahānī}, ed. Gottwaldt, p. 8 (bāb I, faṣl I): \AR{الفصل الاول من الباب الاوّل في ذكر طبقات ملوك الفرس الاربع ذكرًا مرسلًا مجرَّدًا من الاخبار والسير والاوصاف}; re vera simplex est index chronologicus, qui postea illustratur II faṣl \AR{في اعادة ذكر بعض ما مضى في الفصل الاوّل من التاريخ مع شرح له اتى به موسى بن عيسى الكسروي}. Cfr. \Name{Friedlaender}, 48,\textit{b}: « Ham 4, 17 \AR{ذكر ال\RtoL{\Wd{HE}{מִצְווֹת}} ذكرًا مرسلا} eine blosse Erwähnung, ohne weitere Ausführung, vgl. 5 \Ln{25}l. Z. dafür \AR{ذكرا مطلقا} ». Fortasse ad hanc ipsam significationem reducendum secundum trium exemplorum apud Friedlaender (\AR{بقول مرسل} « mit klaren Worten »).

\LEnt \AR{الرِّشَاء} ultima stationum lunarium, circa \Gr{β} \textit{Andromedae}, \AR{١٨٩}\textsubscript{7}, etiam \AR{بطن الحوت} vocata; cfr. \Name{aṣ-Ṣūfī}, 118 et 120 n. 1; \Name{al-Bīrūnī}, \textit{Chron.}, 346 et 348 text., 350 et 352 vers.; \Name{Barhebraei} \textit{Astron. Syr.}, 125 text., 110 vers.; \Name{al-Qazwīnī}, I, 51 (ed. Kah., I, 81–82), etc. \Ln{30}In calculis instituendis \Gr{β} Andromedae sola consideratur, unde discrepantiae quas \Name{Lane} notavit.

\LEnt \AR{]رَصْدٌ[} pl. \AR{أَرْصَادٌ} \Gr{τήρησις}, \textit{observatio astronomica}, \AR{٧}\textsubscript{4, 10}, \AR{٦١}\textsubscript{20, 21}, \AR{٦٢}\textsubscript{2, 3, 17}, \AR{٦٣}\textsubscript{6, 9}, \AR{٦٤}\textsubscript{20}, \AR{٦٦}\textsubscript{21}, \AR{٧٣}\textsubscript{13}, \AR{٨٤}\textsubscript{17}, \AR{٨٨}\textsubscript{17, 18}, \AR{٩٩}\textsubscript{16, 19}, \AR{١٢٩}\textsubscript{20}, \AR{١٨٧}\textsubscript{15, 21}, \AR{١٩١}\textsubscript{16, 17, 21}, \AR{١٩٢}\textsubscript{1, 2}, \AR{٢٠٩}\textsubscript{8}, ut apud astronomos omnes. Cfr. \Name{Dozy}, I, 532,\textit{b} (ex Prol. et Bc). — \AR{رَصَدٌ} \textit{specula astronomica}, v. t. I, p. \textsc{xi}. \Ln{35}n. 7; adde \textit{Catal. Leid.}, III, 111, nr. 1101 (ex opere Yaḥyà b. Muḥ. b. Abī ’sh-Shukr), \Nal{335}versus poetae et mathematici Abū ’ṣ-Ṣalt Umayyah apud \Name{al-Maqqarī}, ed. Leid., I, 326 (ed. Kahir. 1302-1304, I, 232) etc.

\LEnt \AR{رَفَعَ} a, cum \AR{الى}, fractionem sexagesimam ordinis inferioris \textit{in aliam superioris convertere}, ut secundas in minuta, minuta in gradus, \AR{١٠٦}\textsubscript{19, 21}; \Name{al-Bīrūnī}, \textit{Chron.}, text. 146, l. 19-20. \Name{Ḥabash}, cum duplici accusativo: f. 77,r., l. 7 \AR{فيجتمع\Ln{5} من الضرب دقائق نرفعها درجًا}; f. 78,v., l. 6 a f. \AR{فيجتمع من الضرب ثواني نرفع كل س منها دقيقة} (= 119,r., l. 6 et 7-8; 127,r., ult.; 135,r., l. 8-9); f. 89,r., l. 10 \AR{فيجتمع من الضرب دقائق نرفع كل س دقيقة منه جزءًا} (= 93,v., l. 2; 94,v., l. 6 a f.; 99,v., l. 5; 103,r., l. 8-9; 115,v., l. 5-4 a f.; 117,r., l. 6); f. 89,r. « quod exit \AR{رفعناه مَرْتَبَةً} » (i. e. in 60 multiplicabimus). Ergo \Name{Oloug Beg} 24 text. (vers. 24 parum bona): \AR{تاريخ رومى پيش از تاريخ هجريست بچندين روز ٣٤٠٧٠٠ وچون مرفوع كنند چنين باشد ا لد لح ك}\Ln{10} \AR{وپيش از تاريخ فارسى است بچندين روز ٣٤٤٣٢٤ وچون مرفوع كنند چنين باشد ا له لح مد وتاريخ عربى پيش از تاريخ فارسى است بچندين روز ٣٢٦٤ وچون مرفوع كنند چنين باشد \AbjadZero{} ا \AbjadZero{} كد} « Seleucidarum aera aeram hegirae antecessit 340700 diebus, qui, si [pro sexagesimis tertiis habeantur et] in ordines superiores convertantur, 1° 34′ 38″ 20‴ fiunt. Aeram \Ln{15}autem Persarum diebus 344324 [antecessit], qui, in sexagesimas ordinum superiorum conversi, 1° 35′ 38″ 44‴ fiunt. Aera Arabica Persicam diebus 3264 praecessit, qui, in sexagesimas ordinum superiorum conversi, 0° 1′ 0″ 24‴ fiunt ». Idem \AR{مرفوع كنند} p. 29 text., 30 vers. \Name{Mīram Čelebī} apud Oloug Beg, vers. p. 70, 71, 77, 78, 82, 143 (in notis: \textit{marfū‘} « haussé » = « in 60 multiplicata » fractio sexagesima; « bis elevata » = \Ln{20}« in 60 × 60 multiplicata »). V. praeterea Badr ad-dīn Muḥ. Sibṭ al-Māridīnī apud \Name{Woepcke}, \textit{Sur l’introduction de l’arithmétique indienne en Occident}, Rome 1859, p. 67, 69. Oppositum est \AR{حَطَّ} u (cfr. \AR{٩}\textsubscript{7, 9}); \Name{Ḥabash}, f. 88,v. et f. 98,r. « quod exit \AR{نحطّهُ مرتبةً} » i. e. per 60 dividimus, seu \textit{in fractionem sexagesimam ordinis inferioris convertimus}; f. 145,v. \AR{بعد ان نحطّه منزلةً}; f. 124,v. \AR{ضربتَه في ه وحططته مرتبةً ... وكذلك ... فتضربه في ه وتنصّفه وتحطّه مرتبة}\Ln{25}. — VIII, cum \AR{الى}, \textit{conversa est fractio sexagesima in aliam superioris ordinis}, \AR{١٠٦}\textsubscript{20, 22}; cfr. \Name{Ḥabash}, f. 19,r., l. 1, \AR{ورفعنا ما ارتفع} « rursusque in ordinem superiorem convertimus quod antea iam conversum erat ». Oppositum est \AR{اِنْحَطَّ} \textit{in fractionem ordinis inferioris conversa est sexagesima fractio}, \AR{٩}\textsubscript{7, 9}; unde \AR{منحطّ ڭيرند} apud \Name{Oloug Beg}, 119 paen. (vers. 165 « abaissé ») et \Name{Mīram Čelebī} (in notis \Ln{30}ad vers. Oloug Beg, 74, 75, 83, 143). — \AR{ارتفاع اوّل الحَمَل او اوّل الميزان} \textit{complementum} \textit{latitudinis urbis datae, complementum altitudinis poli in ea urbe}, \AR{٤٤}\textsubscript{1, 14, 15}, \AR{٥٠}\textsubscript{24}, \AR{٥١}\textsubscript{1}, \AR{٥٤}\textsubscript{10} etc. (cfr. I, 196). — \AR{الارتفاع في وَسَط السماء} \textit{altitudo meridiana}, \AR{٥٠}–\AR{٥١}, \AR{٥٣}\textsubscript{7}.

\LEnt \AR{رقّ} — \AR{مَرَاقُّ بَطْنِ الدُّبّ} \textit{Merak}, \Gr{β} \textit{Ursae maioris}, \AR{٢٧٦}.

\LEnt \AR{مَرْكَزٌ} \textit{centrum} (apud nostrates aevi medii), arcus eclipticae inter longitudinem apogei excentrici \Ln{35}et mediam longitudinem planetae (seu centri epicycli) a W ad E computatus, \AR{٩٧}\textsubscript{12, 15}, \AR{١٧٢}\textsubscript{2} (ubi definitio), \AR{١٧٣}\textsubscript{12}; cfr. II, 240. — \AR{المركز المعدَّل} \textit{centrum aequatum} ope aequationis centri, \textit{centrum verum}, arcus eclipticae a longitudine apogei excentrici ad longitudinem veram planetae (seu centri epicycli) computatus, \AR{٩٧}–\AR{٩٨}, \AR{١٧٢}\textsubscript{6} (ubi definitio), \AR{١٧٤}\textsubscript{7}; i. q. \AR{المركز الحقّيّ} (\AR{٩٧}\textsubscript{15}). In \textit{Isagoge} \Name{Pauli Alexandrini} (378 p. Chr. n.) \Gr{κέντρον}, apud Indos \textit{\textbf{ken}}\textit{dra}.\Ln{40} — \AR{تعديل الحاصّة والمركز} v. \AR{تعديل}.

\LEnt \Nal{336}\AR{الرَّامِي} \Gr{ὁ Τοξότης}, constellatio \textit{Sagittarii}, in catalogo fixarum ex Almagesto, \AR{٢٦١}; sed alibi semper \AR{القوس}. Cfr. \Name{Lane}. — \AR{عُرْقُوب الرامي} \AR{٢٦٢} et \AR{٢٧٨}, sed cfr. II, 163 n.

\LEnt \AR{الأَرْنَبُ} \Gr{ὁ Λαγώς}, constellatio \textit{Leporis}, gen. femin., \AR{٢٦٩}; cfr. \Name{Lane} ex al-Qazwīnī.

\LEnt \AR{المُرِيحُ} \Gr{τὸ Θυμιατήριον}, constellatio \textit{Arae}, \AR{٢٧٣}, etiam \AR{المِجْمَرَةُ} vocata. Nomen \AR{المريح} perrarum apud \Ln{5}ceteros astronomos.

\LEnt \AR{الزُّبْرَةُ} undecima statio lunaris complectens \Gr{δ} \textit{et} \Gr{ϑ} \textit{Leonis}, \AR{١٨٩}\textsubscript{2}. Cfr. \Name{aṣ-Ṣūfī}, \Name{al-Bīrūnī} etc.

\LEnt \AR{الزُّبَانَيَان} sextadecima statio lunaris \Gr{α} \textit{et} \Gr{β} \textit{Librae} complectens, \AR{١٨٩}\textsubscript{4}. Cfr. \Name{aṣ-Ṣūfī}, \Name{al-Bīrūnī} etc.

\LEnt \AR{زجّ} — \AR{زُجُّ سَهْم الرامي} \Gr{γ} \textit{Sagittarii}, \AR{٢٧٨}.

\LEnt \Ln{10}\AR{زمن} — \AR{أَزْمَان الساعات} \Gr{ὡριαῖοι χρόνοι}, \textit{tempora horaria} i. e. gradus circuli aequinoctialis (quorum 15 horam aequinoctialem conficiunt) unam horam temporalem metientes, duratio unius horae temporalis in gradibus circuli aequinoctialis computata, \AR{٤٢} ac persaepe. — \AR{أَزْمَان فَلَك مُعَدِّل النَّهَار} \Gr{τοῦ ἰσημερινοῦ χρόνοι}, \textit{gradus circuli aequinoctialis}, \AR{٢٠} (unde, et e \AR{٧٣}\textsubscript{ult.}, res clarissime patet), \AR{٣٩}\textsubscript{8} etc. — \AR{أَزْمَان المَطَالِع} \Gr{ἀναφορικοὶ χρόνοι}, \textit{tempora ascensionalia} i. e. \textit{gradus\Ln{15} ascensionum}, \AR{٣٩}\textsubscript{22}, \AR{٤١} ter, ac saepissime. — \AR{أَزْمَان المغارب} \textit{gradus aequatoriales occasuum signorum}, \AR{١٣٣}\textsubscript{20, 22}, \AR{١٧٧}\textsubscript{16}. — \AR{زَمَان الكُسُوف} pl. \AR{أزْمَان} et \AR{أَزْمِنَة}, \Gr{χρό}- \Gr{νοι τῶν τῆς ἐκλίψεως ἐπισημασιῶν}, \textit{una ex eclipsium phasibus}, quae in eclipsibus totalibus sunt quinque: \AR{بَدْءُ الكسوف} \Gr{τοῦ πρώτου ἐκλείποντος χρόνος}, initium eclipsis; \AR{بَدْء المَكْث} \Gr{ἀρχὴ τῆς μονῆς}, initium morae; \AR{وَسَط الكسوف} \Gr{μέσος χρόνος τῆς ἐκλείψεως}, medium eclipsis; \Ln{20}\AR{بدء الانجلاء} \Gr{τοῦ πρώτου ἀναπληρουμένου χρόνος}, initium emersionis; \AR{تمام الانجلاء} \Gr{τοῦ ἐσχάτου} \Gr{ἀναπληρουμένου χρόνος}, finis emersionis, \AR{١٤٨} etc.

\LEnt \AR{]زَوْجٌ[} pl. \AR{أَزْوَاجٌ} \Gr{ἄρτιος}, \textit{numerus par}, \AR{١١}\textsubscript{3, 7}; cfr. \Name{Lane}.

\LEnt \AR{زَوَالٌ} \Gr{μεσουράνησις}, \textit{transitus per meridianum, culminatio}, \AR{١٢٥}\textsubscript{5, 6}, \AR{١٢٦}\textsubscript{17, 18, 22} et II, 95-101 (cfr. II, 237), quibus locis de Luna et signis quae Luna occupat agitur: ergo \AR{خَطّ الزَّوَال} \Ln{25}in tabulis II, 95-101 i. q. \AR{خَطّ نِصْف النهار} \textit{meridianus} datae urbis. Si de Sole agitur est \textit{transitus Solis per meridianum} i. e. \textit{meridies verus}, ut apud \Name{Ḥabash} (f. 100,v.) ceterosque astronomos, et apud traditionistas ac iurisconsultos de orandi temporibus agentes. Recte \Name{al-Ghazālī}, \textit{al-Munqidh}, Kahirae 1309, p. 32: \AR{ولا فَرْقَ بين الزوال وبين كوْن الشمس في وسط السماء}. Cfr. etiam \Name{Dozy}, I, 615,\textit{a}. — \AR{مطالع الزوال} v. \AR{مطالع}.

\LEnt \Ln{30}\AR{زَاويَةٌ} pl. \AR{زَوَايَا} \Gr{αἱ γωνίαι τῆς ὁρίζοντος} (\textit{Almag.}, VI, 11, ed. Halma, t. I, 444), quatuor \textit{puncta} \textit{cardinalia} horizontis, in versione \textit{Tetrabibli}, v. t. I, p. \textsc{xxi}, n. I. — \AR{زاوية الطول} \textit{angulus} \textit{ecliptica et dato circulo verticali interceptus}, \AR{١٢١}–\AR{١٢٤}, \AR{١٢٦}\textsubscript{7} (cfr. I, 257). — \AR{زاوية العرض} \textit{angulus latitudinis, complementum anguli longitudinis}, \AR{١٢١}–\AR{١٢٤}.

\LEnt \AR{زِيجٌ} v. t. I, p. \textsc{xxxi}, n. 5.

\LEnt \Ln{35}\AR{سَائِرٌ} sensu \textit{omnium} occurrit \AR{٩}\textsubscript{12}, \AR{١١}\textsubscript{3}, \AR{٢٢}\textsubscript{12}, \AR{٢٨}\textsubscript{1}, \AR{٧٤}\textsubscript{8}, \AR{٨٣}\textsubscript{20} (planetae omnes), \AR{١٠٧}\textsubscript{22}, \AR{١١٥}\textsubscript{10}, \AR{١٩٣}\textsubscript{13}, \AR{١٩٦}\textsubscript{22}. \AR{٢٠٩}\textsubscript{18}, \AR{٢١١}\textsubscript{ult.} Cfr. \textit{Tāǵ al-‘arūs}, III, 251; \Name{Lane}; \Name{Friedlaender}, 53; saepe libro \textit{Alf laylah} etc.

\LEnt \AR{]سَابِعَةٌ[} pl. \AR{سَوَابِعُ} \textit{septima pars sexagesima, minutum septimum}, \AR{١٠} ter. — \AR{السَّبُعُ} \Gr{τὸ Θηρίον} constellatio \textit{Lupi}, \AR{٢٧٢}; \Name{Lane} ex al-Qazwīnī. — \AR{سَبُعُ البَحْر} \Gr{τὸ Κῆτος}, constellatio \textit{Ceti}, \AR{٢٦٦}.

\LEnt \Ln{40}\AR{سبق} — \AR{سَبْقُ القَمَر ]للشمس[} \textit{motus synodicus vel relativus Lunae}, \AR{١٣٠}\textsubscript{8}, \AR{١٤٥} etc. — \AR{سَبْق القمر المُخْتَلِف للشمس في الساعة} \textit{motus inaequalis relativus Lunae in hora}, \AR{١٤١}\textsubscript{21}.

\LEnt \Nal{337}\AR{سَحَابِيٌّ} \Gr{νεφελοειδής}, \textit{nebulosa} (stella), \AR{١٨٩}\textsubscript{12}, \AR{٢٥٧} quater, \AR{٢٦١} bis, \AR{٢٦٧}; i. q. \AR{غَمَامِيّ}.

\LEnt \AR{]سَادِسَة[} pl. \AR{سَوَادِسُ} \textit{sexta pars sexagesima, minutum sextum}, \AR{١٠}, \AR{١١} ter, \AR{١٢}. — \AR{تَسْدِيسٌ} \Gr{ἑξά}- \Gr{γωνον}, \textit{sextilis aspectus}, i. e. sexta circuli eclipticae pars, intervallum 60° inter longitudines duorum siderum. \AR{١٩٤}–\AR{١٩٧} (cfr. \Name{Dozy}, I, 642 ex Prol., Bc, 1001 N).

\LEnt \Ln{5}\AR{سَرِيرٌ} \Gr{κατάστρωμα}, \textit{tabulatus navis}, \AR{٢٧٨}\textsubscript{ult.}, \AR{٢٧٩} (cfr. II, 275 in vers. Hispan. « lecho »).

\LEnt \AR{سطر} — \AR{سَطْرُ العَدَد} pl. \AR{سُطُور العَدَد} vel \AR{سُطُور الأَعْدَاد} \Gr{τοῦ ἀριϑμοῦ σελίδιον}, \textit{columna tabulae mathethematicae exhibens argumentum}, \AR{١٥}\textsubscript{21}, \AR{١٦} pluries, \AR{١٨}–\AR{١٩}, \AR{٣٢}\textsubscript{23}, \AR{٣٣}\textsubscript{9}, \AR{١١٢}\textsubscript{8}, \AR{٢١٨}\textsubscript{14} ac persaepe; item in titulis tabularum fere omnium\PrNote{1}{337}{Ita quoque \Name{Ḥabash}, \Name{Oloug Beg}, \Name{al-Bīrūnī} (\textit{Chron.}, 162-166 text.) etc.}. Columnae quibus functiones exhibentur appellantur \AR{جداول}. — \AR{سُطُور العَدَد المربَّع} \textit{columna quadruplicis argumenti}, t. II, p. 57-58.\Ln{10} — \AR{سَطْر العَدَد المُشْتَرِك} \Gr{ἀριϑμοὶ κοινοί}, \textit{columna exhibens argumentum commune pluribus tabulis}, \AR{٤٠}\textsubscript{18}, \AR{٤١}\textsubscript{9}, \AR{٤٣}\textsubscript{1}, et t. II, 61-64, 68-71.

\LEnt \AR{سعد} — \AR{سَعْدُ بُلَعَ} vigesima tertia statio lunaris complectens \Gr{ν} vel \textit{Fl. 13} (iuxta Schjellerup \textit{Fl. 7}), \Gr{μ} \textit{et} \Gr{ε} \textit{Aquarii}, \AR{١٨٩}\textsubscript{6}; cfr. hoc t. II addit. ad I, 125. — \AR{سَعْدُ السُّعُودِ} vigesima quarta statio lunaris complectens \Gr{β} \textit{et} \Gr{ξ} \textit{Aquarii ac c'} (Schjell. \textit{c}) \textit{Capricorni}.

\LEnt \Ln{15}\AR{السَّفِينَةُ} \Gr{ἡ Ἀργώ}, constellatio \textit{Navis} vel \textit{Argūs}, \AR{٢٧٨}; \Name{Lane} ex al-Qazwīnī.

\LEnt \AR{سُقُوطٌ} \Gr{ἔμπτωσις, ἀρχὴ τῆς ἐκλίψεως}, \textit{immersio}, una ex eclipsium phasibus, \AR{١٤٧} sqq.

\LEnt \AR{السَّاقِي} \Gr{ὁ Ὑδροχόος}, constellatio \textit{Aquarii}, in catalogo fixarum ex Almagesto \AR{٢٦٣}; sed alibi semper \AR{الدَّلْو}.

\LEnt \AR{سلس} — \AR{٣٤}\textsubscript{17} \AR{مَوْضع سَلِسُ الوَجْهِ} locus \textit{planae} superficiei (Plato Tiburt.: « planaeque faciei »); \Ln{20}\AR{٢٠٣}\textsubscript{10-11} \AR{صفيحة نُحَاس مستوية السطح سَلِسَة الوجه} « aequalis et \textit{laevigatae} superficiei »; \AR{٢١٠}\textsubscript{5} \AR{سلسة السطح} « \textit{expolitae} superficiei »; \AR{٢١٥}\textsubscript{8} \AR{ويكون وجه اللِّبْنَة سَلِسًا} « lateris superficies sit \textit{expolita} ».

\LEnt \AR{سمت} \textit{directio} quaelibet, \AR{٩٢}\textsubscript{21}, \AR{٩٣}\textsubscript{18}, \AR{٩٦}\textsubscript{17}, \AR{١٣٦}\textsubscript{19}, \AR{١٨٧}\textsubscript{13}; unde \AR{سَمْت الرَّأْس} vel \AR{سَمْت الرُّؤُس} « directio capitis », \Gr{ἡ κορυφή, τὸ κατὰ κορυφὴν σημεῖον}, « zenith capitis » vel « zenith capitum » \Ln{25}apud Platonem Tiburtinum, « el zonte (el zont) de la cabeça » in versione Hispanica\PrNote{2}{337}{In nonnullis ex \textit{Libros del saber de astronomia} \AR{سمت} est « zonte », \AR{سمت الراس} « cenit ».}. — \AR{سَمْت ... من دائرة الأُفْق} « directio ... in circulo horizontis » in gradibus circuli computata, \textit{azimuth} (« zenith »\PrNote{3}{337}{« De azimuth » est spuria inscriptio cap. XI (ed. Norimberg., f. 15,r.) Inscriptio genuina in indice capitum (f. 2,r.): « In cognitione zenith altitudinis et umbrae circuli horizontis ... ». } apud Platonem Tiburtinum), cuius exempla innumera. Notandum quod Arabes veteres \textit{azimuth} a puncto E vel W horizontis numerant, nos a puncto S vel N; qua re azimuth punctorum eclipticae apud Arabes ab \textit{amplitudine} non differt. \Ln{30}Solis p. \AR{٢٩}–\AR{٣٠} et \AR{٣٤} al-Battānī \AR{من دائرة الافق} omittit; ergo \AR{سمت المَطْلَع} \textit{amplitudo ortiva}, \AR{سمت المَغِيب} \textit{amplitudo occidua}, \AR{سمت الجَنُوب} \textit{azimuth} seu \textit{directio meridiei}. — \AR{سمت القِبْلَة} \textit{azimuth qiblae, directio qiblae}, i. e. angulus interceptus arcu circuli magni perpendicularis ad meridianum datae urbis et arcu circuli magni datam urbem cum Mekkah coniungentis, \AR{٢٠٦}–\AR{٢٠٨}.

\LEnt \Ln{35}\AR{سَمِعَ} a, cum \AR{ل}, \Gr{ἀκούειν}, \textit{audire}, de puncto eclipticae quod ab aequinoctiali puncto retrorsum (i. e. in hemisphaerio australi) tanto distat quanto antrorsum aliud punctum (\AR{آمِرٌ}), \AR{١٩٥}\textsubscript{19}, \Nal{338}\AR{١٩٦}\textsubscript{1}. — \AR{جُزْءٌ سَامِعٌ} \Gr{ἀκοῦον τμῆμα}, \textit{gradus audiens, obediens}, apud astrologos, i. q. \AR{مُنْخَفِضٌ}, \AR{مُطِيعٌ}, \AR{١٩٦}\textsubscript{6}.

\LEnt \AR{سَمْكٌ} \textit{crassitudo} armillae, scilicet spatium inter superficiem concavam interiorem et convexam superiorem, \AR{٢١١}\textsubscript{12, 16}, \AR{٢١٢}\textsubscript{7, 14, 16, 21}, \AR{٢١٣}\textsubscript{1, 2, 12}; ita geometrae designant \textit{profunditatem} (\Gr{τὸ} \Ln{5}\Gr{βάϑος}) corporum. Cfr. \Name{Lane}: « in the present day, it signifies the \textit{extent} of anything \textit{from} \textit{top to bottom}; its \textit{height, depth} und \textit{thickness} ». — \AR{السَّمَكَتَانِ} \Gr{οἱ Ἰχϑύες}, constellatio \textit{Piscium}, in catalogo fixarum ex Almagesto, \AR{٢٦٥}; sed alibi semper \AR{الحوت}. Cfr. \Name{Lane}.

\LEnt \AR{سَمَّى} cum acc. et \AR{من}, \textit{quantitatem minorem per alteram maiorem dividere}, iuxta Arabes occidentales, loco spurio \AR{٢٢٥}\textsubscript{2}: \AR{وسَمِّ ذلك من نصف قوس الليل وخذ ذلك الاسم من فضلة الفضلتيْن}\Ln{10}. V. quae dixi t. I, p. \textsc{lxxix-lxxx} et 326; praeterea \Name{Muḥ}. b. \Name{Aḥmad} b. Muḥ. \Name{aṣ–Ṣabbāgh} (m. post 1060 heg.), \textit{Silk farā’id al-yawāqīt}, Fez 1319, p. 25: \AR{فصل في التسمية وهي من انواع القسمة الا انها مختصّة بقسمة قليل على كثير فلا يخرج فيها عدد صحيح ابدًا ... وهي قِسْمانِ تسمية صحيح من صحيح وتسمية كسر او مع صحيح من صحيح او مع كسر}. Cfr. infra s. v. \AR{نسبة}. — \AR{اِسْمٌ} \textit{ratio} mathematica (i. q. \AR{نسبة}), loco spurio nuper adducto; cfr. I, \Ln{15}326 et s. v. \AR{نسبة}. — \AR{المُسَمَّى} fractionis \textit{numerator}, I, 326; \AR{المسمَّى منه} \textit{denominator}, I, 326.

\LEnt \AR{السُّنْبُلَةُ} \textit{a}) \Gr{ἡ Πάρϑενος}, constellatio \textit{Virginis}, persaepe. \textit{b}) \Gr{ὁ Στάχυς}, \textit{Spica}, \Gr{α} \textit{Virginis}, i. q. \AR{السِّمَاك الأَعْزَل}, in catal. fixarum \AR{٢٥٩}.

\LEnt \AR{سنو} — \AR{سنون مَبْسُوطة} v. \AR{بسط}. — \AR{سنون مَجْمُوعَة} \textit{anni collecti} ab aera, annorum summa ab epocha aerae computata, non annorum spatium a quolibet temporis momento numeratum, \Ln{20}v. II, 199 ac persaepe. — \AR{سنون تَامَّة} \textit{anni tropici}, \AR{١٩٢}, \AR{٢٢٣} ac tabula II, 187 (cfr. II, 295). — Valde incertum \AR{٢١}\textsubscript{22} \AR{ودور الفلك هناك دَوْلابيّ وهو السنوي}. Verti I, 14: « et sphaera ad similitudinem rotae aquariae vel rotae putei », respiciens \AR{سَانِيَة} i. q. \AR{دَوْلاب}\PrNote{1}{338}{\Name{Plato} \AR{وهو السنوي} omittit; quae antecedunt vertit: « coelique circumrotatio tornatoris instrumenti formam obtinet ».}. Sed tunc legendum \AR{السّنَوِيّ} = \AR{السَّانَوِيّ} videtur. Est rotatio \textit{verticalis} circa axem horizontalem.

\LEnt \AR{سهم} — \AR{سَهْم دائرة الشمس} \textit{sagitta disci solaris}, i. e. sagitta partis disci eclipsatae, \AR{١٦٤}\textsubscript{21, 22}; \Ln{25}\AR{سهم دائرة القمر} \textit{sagitta disci lunaris}, \AR{١٦٥}\textsubscript{2}; \AR{سهم الظِّلّ} \textit{sagitta umbrae} in eclipsibus, \AR{١٥٠} pluries. V. I, 276. — \AR{سَهْمُ السَّعَادَة} \Gr{ὁ κλῆρος τῆς Τύχης}, \textit{pars Fortunae}, v. I, 314, n. 1, ubi veram definitionem dedi, qualis e placitis Ptolemaei\PrNote{2}{338}{\textit{Tetrab.}, III, 10 (= Francof. III, 12): « Pars Fortunae est quod omni tempore (\Gr{πάντοτε}), die et nocte, colligitur ex numero graduum intervalli a {⊙} ad {☾}; quem numerum ab ascendente proiciemus (\Gr{ἀφαι}- \Gr{ροῦντες ἀπὸ τοῦ ὡροσκόπου}) in consequentia signorum (i. e. in ortum versus computantes). Quo inciderit numerus, illum zodiaci gradum et locum obtineri a Parte Fortunae dicemus; ut quam rationem (\Gr{λόγον}) quamque configurationem (\Gr{σχηματι}- \Gr{σμόν}, i. e. distantiam angularem) Sol ad ascendens (\Gr{πρὸς τὸν ἀνατολικὸν ὁρίζοντα}) habet, eandem Luna habeat ad Partem Fortunae, quae ita quasi ascendens lunare (\Gr{ὥσπερ σεληνιακὸς ὡροσκόπος}) fiet ». } maximaeque partis astrologorum Arabicorum colligitur. Genituras diurnas a nocturnis non distinguunt. Nec a Ptolemaica ratione differunt praecepta \Name{Nechepsonis} et \Name{Petosiris}, quamquam duplici \Ln{30}modo, diurno et nocturno, Partem Fortunae inveniendam statuunt. Die enim intervallum a {⊙} ad {☾}, iuxta ordinem signorum sumptum, addunt ascendenti « in \textit{sinistram} partem » (i. e. iuxta ordinem signorum); nocte intervallum a {☾} ad {⊙}, i. e. complementum intervalli diurni ad 360°, addunt ascendenti « in \textit{dexteram} partem ». Quod alterutra via \Nal{339}colligitur semper est unum et idem, ac rationi Ptolemaicae congruit. Tamen \Name{Vettius} \Name{Valens}, quem \Name{Firmicus} interdum sequitur, additionem in sinistram partem semper fieri iubet; qua re diversus fit locus Partis Fortunae diurnus a nocturno\PrNote{1}{339}{De parte Fortunae apud veteres v. \Name{Bouché-Leclercq}, 288-96. — \Gr{Οἱ κλῆροι}, \textit{partes}, \AR{سِهَامٌ} multae sunt; cfr. \Name{Alcabitium}, toto V tractatu, f. dd 8,r.-ee 3,v. in edit. 1485.}. Definitio \Name{at-Tahānawī}, \textit{Dictionary}, p. 698 (ed. Constant. 772), nisi mutila est, Vettii Valentis sententiam\Ln{5} sequitur: « \textit{Die} sumunt [intervallum longitudinis] a {⊙} ad gradum {☾}, eique gradum ascendentis addunt; postea ab ascendente per tricenos gradus summam proiciunt, ac quo subtractio pervenerit ibi erit locus Partis Fortunae. \textit{Noctu} [intervallum] a {☾} ad gradum {⊙} sumunt, eique gradum ascendentis addunt ». Sequitur exemplum diurnum: Sit ascendens in 10° Arietis, {⊙} 20° Leonis, {☾} 15° Librae; tunc {⊙} — {☾} = 55°, quibus addendi 10° \Ln{10}ascendentis. Fiunt 65°. Datis 30° Arieti, Tauro 30°, relinquuntur 5° Geminis; erit igitur locus Partis Fortunae in 5° Geminorum.

\LEnt \AR{سوع} — \AR{سَاعَةٌ مُسْتَوِيَةٌ} (\AR{٢١٤}\textsubscript{12}) vel \AR{سَاعَةٌ مُعْتَدِلَةٌ} (persaepe) vel \AR{سَاعَةُ الٱعْتِدَالِ} (saepe), \Gr{ἡ ὁμαλὴ} vel \Gr{ἴση} vel \Gr{ἰσημερινὴ ὥρα}, \textit{hora aequinoctialis}, vigesimaquarta pars rotationis diurnae, complectens 15° aequatoris. — \AR{سَاعَةٌ مُعْوَجَّةٌ} (\AR{٤٢}\textsubscript{15}), \AR{سَاعَةٌ زَمَانِيَّةٌ} (persaepe), \Gr{ἡ ἀνώμαλος} vel \Gr{ἄνισος} \Ln{15}vel \Gr{καιρικὴ ὥρα}, \textit{hora temporalis}, duodecima pars arcus diurni aut arcus nocturni Solis. Definitio \Name{al-Mas‘ūdī}, \textit{Tanbīh}, p. 225, l. 18-21, bona; sed omnino falsa quae in \textit{Gloss.} \textit{Tanbīh}, p. \textsc{xxxviii}, s. v. \AR{عوج} dicuntur.

\LEnt \AR{سوى} — \AR{دَرَجُ السَّوَاء} \textit{gradus eclipticae}, ita vocati cum respectu correspondentium ascensionum rectarum aut obliquarum considerantur, \textit{gradus aequales} apud nostrates aevi medii, \textit{grados\Ln{20} eguales} in \textit{Libros del saber de astronomia}, \RtoL{\Wd{HE}{מעלות} \Wd{HE}{השוה}} in versione Hebraica libri \Name{az-Zarqālī}\PrNote{2}{339}{In textu Arabico \AR{درج السواء}. V. \Name{Steinschneider}, \textit{Étud. sur Zark.} (Bull. XVIII, 1885, p. 344 = extr. 56).}, \AR{٤١}\textsubscript{7} (\AR{التي هي درج البروج}) et in titulis tabularum II, 69-71. Vox iam apud \Name{Muḥ}. b. \Name{‘Omar} b. \Name{al-Farrukhān}\PrNote{3}{339}{\Name{Omar} \textit{de nativitatibus}, lib. I, loco quo de proiectione radiorum agit, « gradus aequales » (p. 123 in calce ad edit. Basileenses Firmici Materni). }; frequens apud \Name{Ḥabash}; praeterea v. \Name{Ibn} \Name{Hibintà}, f. 33,v., 34,r.; \Name{al-Bīrūnī} (apud Nicoll, \textit{Catal. Bodlei.}, II, p. 538,\textit{a}); \Name{Barhebraei}, \textit{Astr. Syr.}, 163 text., 144 vers., aliaque exempla a me t. I, p. 28, n. 3 adducta. \Ln{25}— \AR{خَطُّ الٱسْتِوَاء} \Gr{ὁ ἰσημερινὸς κύκλος}, \textit{linea aequinoctialis, aequator terrestris}, at non caelestis (cfr. perspicuam definitionem \Name{al-Ǵaghmīnī}, 232), \AR{٢٠}\textsubscript{7}, \AR{٢١}\textsubscript{11} ac saepe. Ex Arabico nomine \Gr{ἡ ὀρϑὴ γραμμή} in tabulis geographicis \Name{Chrysococcae}. — \AR{ساعة مُسْتَوِيَة} v. \AR{ساعة}. — \AR{ظِلّ مُسْتَوٍ} v. \AR{ظلّ}.

\LEnt \AR{تَسْيِيرٌ} pl. \AR{تَسْيِيرَاتٌ} \Gr{ἡ ἄφεσις}, actio \textit{dirigendi} aphetam, \textit{directio astrologica} aphetae, \AR{٦١}\textsubscript{1}, \AR{١٩٦}\textsubscript{17}, \Ln{30}\AR{٢٠٣}\textsubscript{1} et adpend. spuria \AR{٢٢٤}–\AR{٢٢٥}; v. quae dixi t. I, 325. Nec exactae nec sufficientes definitiones \textit{Mafātīḥ}, 230; \Name{at-Tahānawī}, ed. Sprenger, 285 (ed. Constant., 313, s. v. \AR{حدّ}); \Name{Dozy}, I, 712 (ex Prol.). — \AR{الكَوَاكِبُ السَّيَّارَةُ} \textit{septem planetae}, i. e. \textit{Sol et Luna et quinque planetae}, \AR{١٧٩}\textsubscript{13} (\AR{الكواكب الجارية وهي السيّارة المتحيّرة}), \AR{١٨٧}\textsubscript{14} (\AR{الكواكب الجارية وهي السبعة السيّارة}). Si de 5 planetis proprie dictis solummodo agitur, dicitur \AR{الكواكب الخمسة المتحيّرة}; \Ln{35}cf. \Name{Mīram Čelebī} in notis ad \Name{Oloug Beg}, p. 102 text.: \AR{شمس وقمررا نيّرين ڭويند وپنج كوكب ديڭررا متحيّره وهر يك از سبعه سياره‌را فلكى است كه ...}\Nal{340}; \Name{Dozy}, I, 712,\textit{b} (ex M); \Name{at-Tahānawī}, \textit{Dictionary}, ed. Sprenger, 664, ed. Constant., 733. Ergo \Name{Lane} emendandus. In \textit{Almagesto} ac \textit{Tetrabiblo} \Gr{οἱ πλανώμενοι ἀστέρες} semper sunt soli 5 planetae, excepto ultimo \textit{Tetrab.} capite (IV, 9 = Francof. IV, 11, de temporum partitione) quo \Gr{ἑπτὰ} \Ln{5}\Gr{πλανώμενοι} occurrunt. — \AR{المَسِيرُ الأَوْسَطُ} \textit{a}) \textit{motus medius}, \textit{b}) \textit{longitudo media} Solis, Lunae, planetarum; v. II, 203-204. Item \Gr{ἡ μέση πάροδος}.

\LEnt \AR{الشُّجَاعُ} \Gr{ὁ Ὕδρος}, constellatio \textit{Hydrae}, \AR{٢٧١} bis, \AR{٢٧٩}.

\LEnt \AR{الشَّرَطَانِ} \textit{prima stationum lunarium} complectens \Gr{β} \textit{et} \Gr{γ} \textit{Arietis}, \AR{١٨٨}\textsubscript{21}. Perperam \Name{Lane} \Gr{α} et \Gr{β}.

\LEnt \AR{]شَرَفٌ[} pl. \AR{أَشْرَافٌ} \Gr{ὕψωμα}, \textit{exaltatio, altitudo astrologica} i. e. signum zodiaci vel zodiaci gradus \Ln{10}quo planeta maximam potestatem obtinet, in tabula spuria \AR{٢٤٤} bis; cfr. II, 313. Definitio nimis brevis apud \Name{Dozy}, I, 749,\textit{a} (ex Prol.).

\LEnt \AR{تَشْرِيقٌ} \textit{ortus} planetarum aut fixarum \textit{quotiescumque cum situ Solis comparatur}\PrNote{1}{340}{Ut t. I, 284 dixi, « ortum anteriorem » vel « ortum matutinum » verti, cum aliam aptiorem vocem non cognoverim. Definitio \textit{Mafātīḥ}, quam ibid. attuli, solum ortum heliacum perperam spectat. }, ut facile elicitur e locis quibus vox occurrit, \Gr{ἀνατολὴ} seu \Gr{φάσις ἡ πρὸς τὸν ἥλιον γινομένη}, \AR{١٧٦}\textsubscript{11} (ubi \AR{الطلوع} definitur, sed de apparitione ex radiis Solis agitur), \AR{١٧٩}\textsubscript{17} (\AR{وقد يقال التشريق اذا طلع الكوكب قبل الشمس}\Ln{15} i. e. \textit{hortus heliacus}), et II, 142. Unde: \AR{تَشْرِيقُ الغَدَوَاتِ} \textit{cum}, \textit{Sole et stella in orientali plaga exstantibus, stella post Solem aut simul cum Sole} \textit{oriatur}, \AR{١٧٩}\textsubscript{14} (cfr. I, 284, nr. 1); in tabulis planetarum inferiorum II, 142 \AR{طلوع الغدوات} \Gr{φάσις ἑῴας ἀνατολῆς}. \AR{وَسَطُ سَمَاء التَّشْرِيق} \textit{cum stella meridianum superiorem teneat perpaulo post Solis ortum aut oriente Sole}, \AR{١٧٩}\textsubscript{18} (cfr. I, 284, nr. 2). \AR{جَنُوبِيُّ التَّشْرِيقِ} \textit{cum} \Ln{20}\textit{stella ex oriente oriatur perpaulo ante aut perpaulo post Solem aut simul cum Solis culminatione superiore vel inferiore}, \AR{١٨٠}\textsubscript{2} (cfr. I, 284, nr. 4). — \AR{مَشْرِقُ الٱعْتِدَالِ} \Gr{ἰση}- \Gr{μερινή ἀνατολή}, \textit{punctum E horizontis, plaga orientalis} \AR{٣٠}\textsubscript{18} (i. q. \AR{مَطْلَع الاعتدال} \AR{٢٤٣}\textsubscript{2}). — \AR{مَشَارِقُ شَتَوِيَّةٌ} \Gr{χειμερινὴ ἀνατολή}, \textit{hortus hiemales}, et \AR{مَشَارِقُ صَيْفِيَّةٌ} \Gr{ϑερινὴ ἀνατολή}, \textit{ortus} \textit{aestivi}, \AR{٢٩}\textsubscript{16-17}, \AR{٢١٤}\textsubscript{15}, \AR{٢٤٣}.

\LEnt \Ln{25}\AR{شرك} — VIII \textit{consociatus est} planeta cum (\AR{مع}) alio in (\AR{في}) aliquo aspectuum, \AR{١٩٤}\textsubscript{13, 14, 16}, \AR{١٩٦}\textsubscript{4, 5}; cfr. \Name{Dozy}, I, 752,\textit{a} de usu \AR{مع}. — \AR{سطور العدد المشترك} v. \AR{سطر}.

\LEnt \AR{شُطْبَةٌ} vel \AR{شَطْبَةٌ} \Gr{πρισμάτιον}, \textit{pinnula} alhidadae \AR{١٨٥}\textsubscript{20}, \AR{٢١٦} ter, \AR{٢١٧} quater, \AR{٢١٨} bis; cfr. \textit{Libros del} \textit{saber de astronomia}, II, 264 (Libros dell astrolabio llano, lib. I, cap. V): « \textit{Axatabas} dizen á los dos pedaços que estan fincados uno en drecho dotro en la alhidada », ac saepissime \Ln{30}\textit{axataba} eodem t. II. Item \Name{Dorn}, \textit{Drei Instrum.}, 77, 79. I. q. \AR{شَظِيَّةٌ} (pl. \AR{شَظَايَا}), quem solum habent \textit{Mafātīḥ}, 233; \Name{at-Tahānawī}, ed. Sprenger, 806, ed. Constant., 887.

\LEnt \AR{شعّ} — \AR{أَلْقَى شُِعَاعَهُ على ... من ...}, n. act. \AR{إِلْقَاءٌ}, \Gr{ἀκτῖνα ἐπιφέρειν}, \textit{radios suos in} eclipticam \textit{proiecit} planeta \textit{ex} aliquo aspectuum, \AR{١٩٦} quater, \AR{١٩٧}\textsubscript{2}. Cfr. I, 307-312, quibus \Gr{ἀκτινοβολία}, \textit{proiectio radiorum} astrologica exponitur.

\LEnt \Ln{35}\AR{شعب} — \AR{ذَاتُ الشُّعْبَتَيْنِ} (scil. \AR{آلَةٌ}), \Gr{ὄργανον παραλλακτικόν}, \textit{triquetrum, regulae parallacticae} (Albatenii \AR{العِضَادَة الطويلة}) I, 321.

\LEnt \AR{شَاقُولٌ} \textit{perpendiculum} piumbeum, \AR{١٣٧}\textsubscript{3}, \AR{٢٠٥}\textsubscript{19}, \AR{٢١٥}\textsubscript{12} (\AR{بإِرْسالنا خيط الشاقول من طرف العود ... على طرف ...}), \AR{٢١٧}\textsubscript{10} (\AR{ويقع خيط الشاقول اذا أُرْسِل من نقطة ز الى نقطة ط}). Cfr. \textit{Mafātīḥ}, 37 \Nal{341}(et \Name{Wiedemann}, \textit{Beiträge z. Gesch. d. Naturwiss.}, VI, 1906, p. 54-55); \Name{Dorn}, \textit{Drei} \textit{Instrum.}, 6, 12; \Name{Dozy}, I, 775,\textit{b} (et \Name{Fleischer}, \textit{Kl. Schr.}, II, 580).

\LEnt \AR{يَوْمُ الشَّكِّ} \textit{prima dies mensis ramaḍān} apud scriptores iuris; I, p. 265-266 et \textsc{lxxv} (atque addit. hoc II tomo). Cfr. \Name{Dozy}, II, 855,\textit{b}, s. v. \AR{يوم}.

\LEnt \Ln{5}\AR{شَكْلٌ} pl. \AR{أَشْكَالٌ} \Gr{σχηματισμοί}, \textit{configurationes} planetarum aut fixarum respectu Solis, i. e. species ortuum et occasuum respectu situs Solis eo temporis momento, \AR{١٧٦}\textsubscript{17}, \AR{١٧٨}\textsubscript{16}, \AR{١٧٩}–\AR{١٨٠}, \AR{١٩٠}\textsubscript{6}. — \AR{أشْكَالُ الٱتِّصَالَاتِ} \Gr{σχηματισμοί} (Ptolemaei, aliorum \Gr{ὄψεις} \AR{أَنْظَار}), \textit{aspectus} planetarum ad invicem, i. e. oppositio, trinus, quadratura, sextilis, \AR{١٩٤} quinquies, \AR{١٩٦} quater = \AR{المُشَاكَلَاتُ} \AR{١٩٦}\textsubscript{3}. — \AR{الشَّكْلُ القَطَّاعُ} v. I, 192, n. 2.

\LEnt \Ln{10}\AR{شَمَعِيٌّ} colore \textit{cereus}, i. e. \Gr{ὑπόκιῤῥος}, inter flavum et rubrum, in una versionum Almagesti, v. II, 284, n. 4, 285, l. 4 et 14–15, 286, l. 1 et paen.; \Name{ad-Dimashqī}, text. 69 paen., 80 vers. Cfr. \Name{Dozy}, I, 788,\textit{a}: « cérumineux » (ex Yāqūt et Bc).

\LEnt \AR{شِهْرٌ} \textit{tornus, tornatoris instrumentum}, \AR{٢٠٤}\textsubscript{17}, \AR{٢١٠}\textsubscript{5}, \AR{٢١٥}\textsubscript{11}; cfr. \Name{Dozy}, I, 795,\textit{b} (ex Catal. Leid. et Payne Smith), ac \Name{Fleischer}, \textit{Kl. Schr.}, II, 586-87.

\LEnt \Ln{15}\AR{إصْبَعٌ} pl. \AR{أَصَابِعُ} \textit{duodecima pars gnomonis}, \AR{٣٣}\textsubscript{16} et II, 60. — \Gr{Δάκτυλος}, \textit{a}) \textit{duodecima pars} diametri Solis aut Lunae, in eclipsibus supputandis, \AR{١٤٧}\textsubscript{16}, \AR{١٤٩}\textsubscript{10}, \AR{١٦١}\textsubscript{15} etc.; — \textit{b}) \textit{duodecima pars} disci Solis aut Lunae, etiam \AR{اصابع الكسوف} vocata, \AR{١٤٩}\textsubscript{9-10} (ubi definitio), \AR{١٤٩}–\AR{١٥٠}, \AR{١٥٢}, \AR{١٦٤}, \AR{١٦٥}. Cfr. \textit{Almag.}, VI, 7 (ed. Halma, I, 420): « Cum autem plurimi eorum qui eclipsium ostenta (\Gr{τὰς ἐκλειπτικὰς ἐπισημασίας}) observant, non diametris circulorum metiantur \Ln{20}magnitudines obscurationum, sed omnino totis ipsorum superficiebus, simplici obtutu comparantes partem visibilem [astri] parti invisibili, nos tabulis his aliam brevem tabellam addidimus ... ». Est tabella ad convertendos digitos diametrorum in digitos superficierum, quam al-Battānī quoque II, 89 praebet. Hoc nostro tempore astronomi per diametrorum digitos solummodo computant magnitudines eclipsium.

\LEnt \Ln{25}\AR{صَحِيحٌ} \textit{integer} numerus, \AR{١٩٤}\textsubscript{7} \AR{ممّا له منها جزْء صحيح} « numero 12 alter non invenitur qui ex illis 12 habeat portionem integram » i. e. numerus integer qui pluries illis 12 exacte contineatur; \AR{٨}\textsubscript{7} \AR{وغير ذلك من الكسور التي ليست صحيحةً لكثير من الاعداد}, « nam 360 habent dimidiam, tertiam, quartam aliasque partes quae in multis aliis numeris non possunt per integros indicari ». Item \Name{Ḥabash}, f. 145,v. \AR{دَرَجٌ صِحَاحٌ} « gradus integri » i. e. sine fractionibus;\Ln{30} cfr. \Name{Dozy}, I, 818,\textit{b} (ex Bc).

\LEnt \AR{صدر} — \AR{صَدْرُ ٱلكِتَابِ} \textit{a}) \textit{libri praefatio, libri initium}, \AR{١}\textsubscript{14}, \AR{٦}\textsubscript{1}. \textit{b}) \textit{pars anterior libri}, \AR{٤٥}\textsubscript{2, 12}, \AR{٦٠}\textsubscript{2}, \AR{١١٠}\textsubscript{4}, \AR{١١٩}\textsubscript{1}, \AR{١٢٨}\textsubscript{4}, \AR{١٣١}\textsubscript{2, 9}, \AR{١٥١}\textsubscript{3}, \AR{١٥٧}\textsubscript{15}, \AR{١٧٢}\textsubscript{23}, \AR{١٩٩}\textsubscript{17}, \AR{٢٠٣}\textsubscript{16}, \AR{٢٠٥}\textsubscript{9, 16}, \AR{٢٢٥}\textsubscript{21}.

\LEnt \AR{مُنْصَرِفٌ} \Gr{ἀποῤῥέων}, planeta \textit{defluens} ab (\AR{عن}) altero tardiore post applicationem, ab altero discedens, \AR{١٩٥}; cfr. \Name{Dozy}, I, 830,\textit{b} (ex M), \Name{at-Tahānawī} s. v. \AR{اِتِّصَال}. In \textit{Tetrabiblo} a \Name{Platone} \Name{Tiburtino} verso ex Arabico (lib. I, cap. 24) \textit{alnisigref} est \AR{الانصراف} \Gr{ἡ\Ln{35} ἀπόῤῥοια}, \textit{defluxus} astrologicus.

\LEnt \AR{صَعِدَ} a, n. act. \AR{صُعُودٌ}, \Gr{ἀναβαίνειν} (iuxta \Name{Theonem} \Name{Alexandrinum} aliosque), \textit{ascendere}. Sol dicitur ad boream ascendere vel in boreali ascensu esse cum longitudinem habeat a 0° ad 90°; in australi plaga (\AR{في الجنوب}) ascendere cum longit. a 270° ad 360°, \AR{١٩}\textsubscript{14-16} (et \Ln{40}I, 162-163, \textsc{lxxii}). Item Luna est \AR{صاعد في الشمال} cum eius distantia a nodo boreali intra \Nal{342}0° et 90°; \AR{صاعد من الجنوب} cum distantia intra 270° et 360°, \AR{١١٤}\textsubscript{2-5}. Planeta \AR{صاعد} est cum, latitudine boreali praeditus, anomaliam a 0° ad 180° habeat; vel cum, australis in latitudine, anomaliam 180°–360° possideat, \AR{١٧٦}. V. \AR{هبط}.

\LEnt \AR{صَفِيحَةٌ} — \AR{ذَاتُ الصَّفَائِحِ} \textit{astrolabium}, \AR{١٣٧}\textsubscript{8}, \AR{١٣٨}\textsubscript{11, 12}, \AR{٢١٣} quater, \AR{٢١٦}\textsubscript{17}; i. q. \AR{اسطرلاب} \AR{٢١٦}\textsubscript{15}, \AR{٢١٧}\textsubscript{4}.

\LEnt \Ln{5}\AR{الصَّلِيبُ} constellatio \textit{Delphini}, \AR{٢٥٣} bis. Nomen hoc sensu ignotum. Iuxta \Name{aṣ-Ṣūfī}, 110 (et \Name{Ideler}, \textit{Unters. über die Sternnamen}, 110) designat quatuor stellas rhomboidis in constellatione Delphini, i. e. \Gr{α, β, γ, δ} \textit{Delphini} (cfr. \Name{Lane}); appellatur autem \AR{عَمُود الصَّلِيب} \Gr{ε} \textit{Delphini}.

\LEnt \AR{صنع} — V. \AR{نجم}.

\LEnt \Ln{10}\AR{صنوبر} — \AR{ظِلُّ ٱلأَرْض الصَّنَوْبَرِيُّ} \Gr{ὁ κῶνος τῆς σκιᾶς}, \textit{conus umbrae} in eclipsibus lunaribus, \AR{٨٣}\textsubscript{6, 9} (cfr. \Name{Lane}, sine auctor.). \AR{الشَّكْلُ الصَّنَوْبَرِيُّ} \textit{figura conica}, \AR{١١٨}\textsubscript{8}. Cfr. \Name{Ḥabash}, f. 168,v., \AR{نأخذ شخصًا مستويًا صنوبريًّا} « accipiemus gnomonem rectum et conicum »; \textit{Mafātīḥ}, 207 \AR{الشكل الصنوبريّ} \textit{conus}\PrNote{1}{342}{Vox Arabica Graecam vertit; \Gr{κῶνος} enim proprie est « nux pini piceaeque ».}; versio Arabica \textit{Conicarum} \Name{Apollonii} Pergaei in initio (Catal. Musaei Britann., nr. 427, 16°) « figura ex hac lineae rectae rotatione exoriens dicitur\Ln{15} \textit{conus} (\AR{شكلا صنوبريًّا}) »; \Name{Dieterici}, \textit{Propädeutik}, Gloss. p. 174 « konisch \AR{المخروط الصنوبري} »; \Name{Dozy}, I, 845,\textit{b} (ex Auw. et Bc).

\LEnt \AR{صُورَةٌ} pl. \AR{صُوَرٌ} \Gr{ἀστερισμός}, \textit{constellatio}, \AR{١٨٥}\textsubscript{14}, \AR{١٨٨}–\AR{١٨٩}, \AR{٢٤٥} sqq. — \Gr{Δεκανός, πρόσωπον} (Ptolemaeo ignota), \textit{decanus, facies} astrologica, v. II, 310.

\LEnt \AR{ضعف} — III, \textit{pluries} quantitatem alteri \textit{addere} \AR{٨}\textsubscript{22}, \AR{٩}\textsubscript{1}; cfr. I, p. \textsc{lxx–lxxi}. — \AR{ضِعْفٌ} apud \Ln{20}mathematicos i. q. \AR{مرّة} vel \AR{مَثَل}, v. I, p. \textsc{lxx–lxxi}; cfr. \Name{Lane}. Item aliis linguis; cfr. \Name{Nestle}, \textit{Zu den hebräischen Vervielfältigungszahlen}, ZDMG., LVII, 1903, 750.

\LEnt \AR{الضَّفِيرَةُ} \Gr{ὁ Πλόκαμος}, \textit{Coma Berenices}, \AR{٢٧٨}; cfr. \Name{Dozy}, II, 11,\textit{a}.

\LEnt \AR{طبع} — \AR{طَبِيعَةُ ٱلمِرِّيخ} \Gr{Ἀντάρης}, \textit{Antares}, \Gr{α} \textit{Scorpii}, apud \Name{al-Bīrūnī} iuxta \Name{al-Aghzāwī}, v. II, 287 et quae s. v. \AR{خلقة} dixi.

\LEnt \Ln{25}\AR{الطَّرْفُ} nona statio lunaris complectens \Gr{κ} \textit{Cancri} et \Gr{λ} \textit{Leonis}, \AR{١٨٩}\textsubscript{1}.

\LEnt \AR{طريغانس} \Gr{τὸ Τρίγωνον}, constellatio \textit{Trianguli}, \AR{٢٥٤} (ex vetere Almagesti versione).

\LEnt \AR{طلسم} — \AR{أَصْحَابُ الطِّلْسَمَات} \Gr{οἱ ἀποτελεσματικοί}, \textit{astrologi}, \AR{١٩٠}\textsubscript{12, 15}.

\LEnt \AR{طُلُوعٌ} v. \AR{عشيّات}. — \AR{الطَّالِعُ} \Gr{ἡ ἀνατέλλουσα μοῖρα, ὁ ὡροσκόπος}, \textit{ascendens}, \AR{٤٥} ac persaepe; plur. \AR{طَوَالعُ}, \AR{١٩٢}\textsubscript{9}, \AR{٢٢٣}\textsubscript{2, 5}. Definitio apud \Name{Lane} mendosa; est « punctum eclipticae in horizonte \Ln{30}oriens dato temporis momento ». — \AR{مَطْلَعُ الٱعْتِدَالِ} v. \AR{اعتدال}. — \AR{مَطَالِعُ} \Gr{ἀναφορά}, \textit{ascensio}, pessime definita apud \Name{Lane}. Hoc sensu pluralis dumtaxat adhibetur, ut facile colligitur ex \AR{٢}\textsubscript{17, 18}, \AR{٢٠}\textsubscript{19}, \AR{٣٩}\textsubscript{7, 9, 11, 24}, \AR{٤١}\textsubscript{1, 4, 6, 20} ac innumeris aliis locis Albatenii et reliquorum astronomorum; qua re \Name{Plato} \Name{Tiburtinus} « ascensiones », \textit{Libros del saber} « sobimientos », \Name{Iudaici} interpretes \RtoL{\Wd{HE}{עליות}} hanc vocem semper vertunt\PrNote{2}{342}{J. J. \Name{Sédillot}, in \Name{Aboul} \Name{Hhassan} vertendo, p. 219, n., iniuria putavit \AR{مطالع} esse « \textit{muthâlië}, participe actif de la troisième conjugaison de \textit{thalaa} », deceptus nomine \textit{coascendentis} quod apud nonnullos astronomos nostrates XVI saec. et seqq. invenitur. Si ita esset non solum \AR{مطالع} deberet tanquam singulare masculinum construi (quod nunquam fit), sed nisbah eius esset \AR{مطالعيّ}. Pro qua invenimus solummodo \AR{دَرَجٌ مَطْلَعِيَّةٌ} « arcus aequinoctialis circuli respondens, tanquam ascensio recta, dato arcui eclipticae » (\Name{Ḥabash}, f. 137,v.- 138,r.; \Name{Ibn} \Name{Hibintà}, f. 34,r.; \Name{Oloug} \Name{Beg}, vers. 212, n. 1, \AR{هر سال يك درجه شمس مطلعى} « singulus annus pro uno gradu ascensionis rectae Solis computatur »).}. Ex hoc plurali \Nal{343}potest \textit{dualis} confici cum ascensiones rectae obliquis opponantur; itaque \Name{Ḥabash}, f. 150,v., l. 5, f. 166,r. ult., et f. 166,v., l. 1: \AR{الفضل بين المَطَالِعَيْنِ}. Monendum est Arabes vocem \AR{مطالع} usurpare de \textit{punctis eclipticae} ac de \textit{Sole} tantum, non de quocumque sidere aut puncto sphaerae caelestis ut nostrates faciunt. Duplex ascensionum genus: \textit{a}) \AR{المَطَالِعُ في الفَلَك المُسْتَقِيم}\Ln{5} (vel \AR{مطالع البروج}), vel \AR{مطالع الفلك المستقيم} \Gr{ἀναφορὰ ἐπ’ ὀρϑῆς τῆς σφαίρας}, \textit{ascensio recta} Solis vel puncti eclipticae, persaepe (\AR{٢٠}\textsubscript{7}: \AR{في موضع خَطّ الٱسْتِوَاء}). Si de punctis aut sideribus \textit{extra eclipticam}\PrNote{1}{343}{V. quae disserui apud \Name{Wiedemann}, \textit{Beitr. z. Gesch. d. Naturwissenschaften}, IX (Erlangen 1906), 192–193.} agitur: \AR{مطالع الاجزاء التي تتوسّط السماءَ مع الكوكب} « ascensiones graduum [zodiaci] qui simul cum stella Caelum mediant » seu culminant seu per meridianum superiorem transeunt. \textit{b}) \AR{الإِقْلِيم} \AR{في} (vel \AR{مطالع البروج}) \AR{المطالع}, vel \AR{المطالع في البلد}\Ln{10}, vel \AR{مطالع الاقليم} \Gr{ἡ ἐπὶ τῆς ἐγκεκλιμένης σφαίρας ἀναφορά, ἀναφορὰ τοῦ κλίματος} vel \Gr{ἐν τῷ κλίματι}, \textit{ascensio obliqua} puncti eclipticae (aut Solis), \AR{٣٩} ac persaepe. Pro sideribus vel punctis \textit{extra eclipticam}: \AR{مطالع الاجزاء التي يطلع معها الكوكب في البلد} « ascensiones graduum [eclipticae] cum quibus stella in urbe data ascendit [ab horizonte] »; apud alios etiam \AR{مطالع الكوكب في التَّوَسُّط}. — \AR{مطالع البروج في وَسَط السماء} \textit{signorum culminatio, signorum\Ln{15} transitus per meridianum superiorem}, \AR{٢١}\textsubscript{1}, \AR{٣٩}\textsubscript{8, 11}, \AR{١٩٨}\textsubscript{21}. — \AR{مطالع البروج فيما بَيْنَ الأوْتاد في ارْباع الفلك} \textit{arcus circuli aequinoctialis directionem astrologicam} (\AR{تسيير}) \textit{computans, arcus aequatoris caelestis respondens angulo horario quem data} \textit{stella conficit ut a loco suo pristino ad quemlibet circulum positionis datum perveniat}, \AR{١٩٨} seqq. — \AR{مطالع الزَّوَال} vel \AR{مطالع القُبَّة} \textit{ascensiones rectae ab initio Capricorni} \Ln{20}\textit{computatae}, apud seriores scriptores; v. hoc II tomo addenda ad I, \textsc{lxxvii}.

\LEnt \AR{مُطْلَقٌ} \textit{adproximatus, proxime tantum definitus} et ulteriore correctione indigens (oppos. \AR{مُحْكَم}), \AR{١٤٢}\textsubscript{2}, \AR{١٤٣}\textsubscript{2}, \AR{١٤٨}\textsubscript{14, 15}, \AR{١٦١} ter, \AR{١٦٢}–\AR{١٦٤}, \AR{١٦٨}\textsubscript{17, 18}.

\LEnt \AR{أَطَاعَ} \textit{obedire} sensu astrologico, i. q. \AR{سمع}, \AR{١٩٥}\textsubscript{19}, \AR{١٩٦}\textsubscript{1}. — \AR{جُزْءٌ مُطِيعٌ} i. q. \AR{سامع}, \AR{١٩٥}\textsubscript{18}.

\LEnt \AR{طول} — \AR{حَرَكَةُ الطُّولِ} vel \AR{الحركة في الطول} \Gr{μήκους κίνησις, κατὰ μῆκος κίνημα}, \textit{motus longitudinis} \Ln{25}Lunae et planetarum, persaepe\PrNote{2}{343}{\textit{Almag.}, IX, 3 (ed. Halma, II, 121, ed. Heiberg, II, 214): \Gr{ἀκουστέον δὲ καϑόλου μήκους μὲν κίνη}- \Gr{σιν τὴν τοῦ κέντρου τοῦ ἐπικύκλου περὶ τὸν ἔκκεντρον} « generaliter motus longitudinis nomine intelligendus est motus centri epicycli in [circumferentia] excentrici ». }. — \AR{زاوية الطول} v. \AR{زاوية}.

\LEnt \AR{ظِلّ} — \AR{ظِلٌّ مَبْسُوطٌ} (apud alios \AR{ظِلٌّ ثانٍ} vel \AR{ظِلٌّ مُسْتَوٍ}), \textit{umbra recta, extensa}, umbra gnomonis verticalis in plano horizontali, \AR{٣٢}\textsubscript{6, 23} et II, 60; si gnomon tot partium sumitur quot radius in functionibus trigonometricis, \textit{cotangens}, I, 181-182. — \AR{ظِلٌّ مُنْتَصِبٌ} seu \AR{ظِلٌّ قَائِمٌ} (aliis \AR{ظِلّ أوَّل} vel \AR{ظلّ مَعْكُوس}) \textit{umbra versa, umbra erecta}, gnomonis horizontalis in \Ln{30}plano verticali, \AR{٣٢}\textsubscript{13}, \AR{٣٣}\textsubscript{12}; \textit{tangens trigonometrica}, I, 181–182. — \AR{قُطْرُ الظِّلّ} \textit{cosecans} apud \Name{Ḥabash}, v. I, 182.

\LEnt \AR{ظُلْمَةٌ} \Gr{ἡ ἐπισκότησις}, \textit{obscuratio} in eclipsibus, \AR{١٤٦} ac persaepe. — \AR{ظُلَامَةٌ} \textit{tributum iniuste exactum}, v. I, p. \textsc{viii}, n. 13. — \AR{مُظْلِمٌ} \Gr{ἀμαυρός}, \textit{obscura} stella, \AR{١٨٩}\textsubscript{12}, \AR{٢٤٦} octies, \AR{٢٦٠}, \AR{٢٧٢}, \AR{٢٧٣} bis, \AR{٢٧٤}. — \AR{الظلمان} \Gr{ὁ Κένταυρος} constellatio \textit{Centauri}, \AR{٢٧١}. Quo modo legendum nescio; solummodo\Nal{344} plur. \AR{الظُّلْمَانُ} « struthiocameli mares » cum nominis forma congruit\PrNote{1}{344}{Iuxta \Name{aṣ-Ṣūfī} (cfr. \Name{Lane}) \AR{الظَّلِيمُ} \Gr{α} \textit{Piscis} \textit{australis} aut \Gr{α} \textit{Eridani}; \AR{الظَّلِيمَانِ} \Gr{ι, λ} \textit{Aquilae} aut \Gr{λ, μ} \textit{Sagittarii}.}. Si lexica formam \AR{ظَلْمَانُ} praeberent, putarem constellationis nomen esse versionem Graeci \Gr{Χείρων} « Centaurus, Chiron » (Ptolemaeo ignoti), quia \Gr{χείρων} « peior, deterior ».

\LEnt \AR{ظَهْرٌ} \textit{superficies} corporis rotundi; \AR{ظَهْرُ الأَرْض} \AR{١١٤}\textsubscript{18}, \AR{١١٦}\textsubscript{9}; \AR{ظَهْرُ الكُرَة} \AR{٢١٠}\textsubscript{6}, \AR{٢١١}\textsubscript{10}. Cfr. \Name{Lane} 1928,\textit{c} \Ln{5}(\AR{ظهر القدم} et \AR{ظهر اللسان}); \Name{Dozy}, II, 88,\textit{a}. — \AR{ظَهْرُ الأسَد} \Gr{δ} \textit{Leonis}, \AR{٢٧٧}. — \AR{ظَهْرُ الدُّبّ الكَبِير} \textit{Dubhe}, \Gr{α} \textit{Ursae maioris}, \AR{٢٧٦}. — \AR{ظَهْرُ الفَرَس} \Gr{β} \textit{Pegasi}, \AR{٢٧٧}. — \AR{ظُهُورٌ} \Gr{φάσις}, \textit{apparitio} planetarum e radiis Solis, \AR{١٧٦}–\AR{١٧٨}.

\LEnt \AR{عجم} — \AR{سَنَةٌ عَجَمِيَّةٌ} \textit{annus Iulianus} Byzantinorum et Syrorum ab initio Septembris aut Octobris computatus, \AR{١٠٠}\textsubscript{16}; cfr. \Name{al-Ya‘qūbī}, \textit{Hist.}, ed. Houtsma, II, 129, qui narrat Muḥammad\Ln{10} mortuum esse « mense peregrinorum » (\AR{شهر العجم}) ādhār i. e. Martio. Eadem voce Arabes occidentales, quibus \AR{عَجَمٌ} sunt Christiani Hispaniae\PrNote{2}{344}{V. \Name{Fagnan}, \textit{Hist.} ... \textit{intitulée al-Bayano} \textit{’l-mogrib}, Alger 1901-1904, t. II, p. \textsc{ii}. — Cfr. \AR{عَجَمِيَّة} \textit{lingua Hispana}, apud \Name{Dozy}, II, 98,\textit{b}. }, designant \textit{annum Iulianum} nostrum a Ianuarii initio computatum, ut apparet ex exemplis I, 204 et II, 202 n.; ergo \AR{شهر...العجمي} de mensibus Christiano–Latinis apud \Name{Ibn} \Name{Ǵubayr}, ed. Wright, \AR{٣٠}\textsubscript{10}, \AR{٢٨٤}\textsubscript{11}.

\LEnt \AR{عَدَدٌ} \Gr{ὁ ἀριϑμός, οἱ ἀριϑμοί}, \textit{argumentum} tabularum mathematicarum, sensu collectivo et mascul.\Ln{15} generis usurpatur; exempla innumera, ut \AR{٤١}\textsubscript{11} \AR{فان كان تفاضل العدد بدرجة ... وان كان تفاضله بعشر درجات}; \AR{٢١٧}\textsubscript{18} \AR{ونعلَم على كم من العدد المقسوم في مسطرة ط م} « et sciamus quantos numerorum in regula HM distributorum ... ». V. \AR{سطر}.

\LEnt \AR{تَعْدِيلٌ} \textit{interpolatio} tabularum mathematicarum, \AR{٣٣}\textsubscript{3, 13, 15}, \AR{١٢٥}\textsubscript{9}, \AR{١٤١}\textsubscript{18}; ac ita \Name{Ḥabash} saepe (f. 17,r. et 150,v., \AR{عَدَّلَ} \textit{interpolando deducere} quantitatem \textit{a tabulis}), ceterique. Plenius \Ln{20}\Name{Oloug} \Name{Beg}, 57-58 text., \AR{تعديل ما بين السطرَيْن} (in vers. « équation de l’interligne »). \textit{b}) \Gr{Διευκρίνησις}, \textit{actio aequandi}, i. e. convertendi medium motum in verum, \AR{٦٧}\textsubscript{22}. \textit{c}) \Gr{Προ}- \Gr{σϑαφαίρεσις}, \textit{aequatio} astronomica, i. e. quantitas addenda aut subducenda mediis valoribus quos tabulae praebent ut veri fiant, ergo: \AR{تَعْدِيلٌ} \Gr{προσϑαφαίρεσις τῆς ἀνωμαλίας}, \textit{aequatio centri} Solis et planetarum, \AR{٧٢}\textsubscript{ult.}, \AR{٧٣}\textsubscript{10} (ubi, et \AR{٧٤}\textsubscript{14}, definitur \AR{اختلاف الحركة}), \AR{١٠٧} etc. \Ln{25}\AR{التعديل الأَوْسَط} \Gr{προσϑαφαίρεσις μήκους}, \textit{media aequatio centri} planetarum, i. e. in circumferentia aequantis, \AR{٧٢}\textsubscript{13}, \AR{٧٣}\textsubscript{14}, \AR{٩٥}\textsubscript{16, 17}; \AR{التعديل الاوسط المعدَّل بانحراف فلك التدوير}, i. q. \AR{تعديل الحاصة والمركز}, \AR{٩٧}\textsubscript{22}. \AR{تعديل الأيَّام بِلَيَالِيهَا} \textit{aequatio temporis}, \AR{١٠٨}\textsubscript{24} et II, 61-64. \AR{تعديل الحاصّة} \Gr{πρόσνευσις τοῦ τῆς σελήνης ἐπικύκλου}, \textit{aequatio anomaliae} Lunae, \AR{١١٢}\textsubscript{5} et II, 78-83 (cfr. 224-25). \AR{تعديل الحاصّة والمركز} \Gr{ζωδιακὴ ἀνωμαλία}, \textit{aequatio centri} planetarum, \AR{٩٥}\textsubscript{11, 21}, \Ln{30}\AR{٩٧}\textsubscript{12, 15}, \AR{١٧٢} plur., II, 108-137 (cfr. 239-41). \AR{التعديل المجموع الكلّيّ} \Gr{αἱ συγκρινόμεναι ἀνωμα}- \Gr{λίαι}, \textit{summa aequationum omnium} planetae, II, 108-137. \AR{التعديل المُرَكَّب} \Gr{διπλῆ ἀνωμαλία}, \textit{aequatio tota} Lunae, i. e. aggregatus aequationis simplicis et secundae inaequalitatis, \AR{١١٢}\textsubscript{13, 14}. \AR{التعديل المُفْرَد} \Gr{προσϑαφαίρεσις τῆς ἁπλῆς ἀνωμαλίας, προσϑαφαίρεσις ἀπογείου τοῦ ἐκ}- \Gr{κέντρου}, \textit{aequatio simplex} Lunae, \AR{٧٢}\textsubscript{13}, \AR{١١٢}\textsubscript{11}, II, 78-83. — \AR{مُعَدَّلٌ} \Gr{διευκρινημένος} \textit{aequatus}, \Ln{35}ope (\AR{ب}) alicuius aequationis \textit{correctus}, qua re saepe i. q. \textit{verus} (syn. \AR{مقوَّم}); ergo \AR{الحاصّة المعدَّلة} \Gr{ἡ διευκρινημένη ἀνωμαλία}, \textit{anomalia aequata} Lunae et planetarum, \AR{٩٨}\textsubscript{1}, \AR{١١٢} ter, \Nal{345}\AR{١٧٢}\textsubscript{6} (ubi defin.); \AR{البُعْد المعدَّل} \textit{distantia} zenithalis Lunae \textit{correcta} propter parallaxim altitudinis, \AR{١١٨}\textsubscript{12, 13}; \AR{المَسِير المعدَّل} \textit{motus synodicus} Lunae \textit{aequatus ob parallaxim longitudinis}, \AR{١٦٣} pluries; etc. — \AR{مُعَدِّلُ النَّهار} (subaud. \AR{دائرة} vel \AR{فَلَك}) \Gr{ὁ ἰσημερινός}, \textit{circulus} \textit{aequinoctialis}, \textit{aequator caelestis}, non terrestris, persaepe; false \Name{Dozy} vocales \AR{معدَّل} \Ln{5}recepit et « ligne équinoxiale » vertit. — \AR{ساعة الاعتدال} vel \AR{ساعة معتدلة} \Gr{ὁμαλὴ} vel \Gr{ἴση} vel \Gr{ἰσημερινὴ ὥρα}, \textit{hora aequinoctialis} quae 15° aequatoris complectitur, \AR{٣١}\textsubscript{12}, \AR{٤٢}, \AR{٤٣}\textsubscript{9}, \AR{٤٥}\textsubscript{15} etc. — \AR{مَشْرِق الاعتدال} vel \AR{مَطْلَع الاعتدال} \textit{ortus aequinoctialis}, \textit{punctum E horizontis}, seu intersectio orientalis horizontis et aequatoris caelestis, \AR{٣٠}\textsubscript{18}, \AR{٣٦}\textsubscript{14}, \AR{٣٧}\textsubscript{20}; eius oppositum \AR{مغرب الاعتدال}, \AR{٣٦}\textsubscript{14}. — \AR{النَّهار المُعْتَدِل} \Gr{ἡ ἰσημερινὴ ἡμέρα}, \textit{dies aequinoctialis} \AR{٣٠}\textsubscript{12}, \AR{٣١}\textsubscript{13}.

\LHang \Ln{10}>> Quae \Name{Dozy}, II, 103,\textit{b}, s v. \AR{تعديل} habet, ita sunt emendanda: \AR{تعديل}, apud Arabes Occidentis, \textit{supputatio locorum siderum} ex tabulis astronomicis, vel \textit{ephemeridum caelestium} (almanachorum) \textit{constructio}\PrNote{1}{345}{Locus \textit{Prol.}, III, 107, 12 (= ed. Beyrūt 1879, p. 427) hic est: \AR{ويسمَّى استخراج مواضع للكواكب تعديلًا} (i. e. \AR{علم الازياج}) \AR{الصناعة} \AR{لهذه} \AR{المفروض} \AR{للوقت وتقويمًا}. — Cfr. H. Kh. ed. Constant., I, 292: \AR{علم التعديل هو علم يتعرف منه كيفية تفاوت الليل والنهار وتداخل الساعات في الليل والنهار عند تفاوتها في الصيف والشتاء ونفع هذا العلم عظيم انتهى كلام المولى ابو الخير}.‛ Quae sequuntur ostendunt vocem auctori antea ignotam fuisse.}; \AR{اهل التعديل} \textit{qui caelestes ephemerides conficiunt}; \AR{تعديل القِرانات الانتقاليّة} \textit{supputatio mediarum coniunctionum Saturni et Iovis}, quae, singulis 240 annis, ab una in alteram triplicitatem transferuntur\PrNote{2}{345}{\AR{القران الاوسط}, \Name{al-Bīrūnī}, \textit{Chron.}, p. 79, l. 13 text. }. Titulus libri \Ln{15}\Name{Ibn} \Name{al-Bannā‛}, \AR{منهاج الطالب في تعديل الكواكب} est « Via quaerentis loca (vera et media) astrorum per tabulas determinare ».

\LEnt \AR{العَذْرَاءُ} \Gr{ἡ Παρϑένος}, constellatio \textit{Virginis}, \AR{٢٦٠} (in catalogo fixarum ex Almagesto; sed alibi semper \AR{السنبلة}). V. \Name{Lane}.

\LEnt \AR{عرض} — \AR{حركة العرض} \Gr{ἡ κατὰ πλάτος κίνησις} vel \Gr{πάροδος}, \textit{motus latitudinis} Lunae, \textit{argumentum} \Ln{20}\textit{latitudinis} Lunae, saepe (cfr. II, 227).

\LEnt \AR{عرف} — \AR{عُرْفُ الأَسَدِ} est \textit{4 Comae}, \AR{٢٥٩}; versio Graeci nominis totius constellationis (\Gr{ὁ Πλόκαμος}). Iuxta \Name{Ibn} \Name{Qutaybah} apud \Name{Sprenger}, Journ. of the Asiat. Soc. of Bengal, t. XVII, 1848, p. 678, idem quod \AR{الخَرَاتَانِ}, \AR{الزُّبْرَتَانِ}, \AR{زُبْرَةُ الأَسَد} (\Gr{δ} \textit{et} \Gr{ϑ} \textit{Leonis}), v. \Name{Dorn}, \textit{Drei Instr.}, 54 et \Name{Dozy}, II, 116,\textit{b}. Sed fortasse Ibn Qutaybah simili significatione vocum \AR{زبرة} et \AR{عرف} \Ln{25}deceptus est.

\LEnt \AR{عرقب} — \AR{عُرْقُوبُ الرَّامِي} \Gr{β} \textit{Sagittarii} \AR{٢٧٨} (p. \AR{٢٦٢} falso alii stellae nomen apponitur, cfr. II, 163).

\LEnt \AR{عُرْوَةٌ} \textit{ansa} astrolabii, \AR{٢١٣}\textsubscript{17}; cfr. \Name{Dorn}, 27; \Name{Dozy}, II, 122,\textit{b}; \textit{Libros del saber de astronomia}, II, 261 (Libros dell astrolabio llano, lib. II, cap. I): « ... la armella redonda en que ponen la cuerda. porque es sobre las otras partes dél. Et llámanla los aráuigos \textit{alhelca} \Ln{30}[\AR{الحَلْقَة}]. que quier dezir \textit{armella}. Et algunos dellos la nombran \textit{alhilaca} [\AR{العلاقة}]. que quier tanto dezir cuemo \textit{colgadero}. porque cuelgan della ell astrolábio quando toman la altura. Et dizen á la armella pequenna en que está metida esta otra. \textit{alharua} [\AR{العروة}]. que quier dezir lazo ».

\LEnt \AR{عَشَرَاتٌ} \textit{decades}, \AR{٤١}\textsubscript{5}, \AR{٢٢٥}\textsubscript{ult.}, \AR{٢٢٦}\textsubscript{1}; II, 58. — \AR{العَاشِرُ} \Gr{μεσουράνημα}, \textit{medium Caelum}, intersectio \Nal{346}eclipticae et meridiani superioris, loco spurio \AR{٢٢٤}\textsubscript{20}. Cfr. I, 248. — \AR{]عَاشِرَةٌ[} pl. \AR{عَوَاشِرُ} \textit{decima pars sexagesima, minutum decimum}, \AR{٨}\textsubscript{22}, \AR{١٠}. — \AR{عواشرين} \textit{vigesimae partes sexagesimae}, \AR{١٠}.

\LEnt \AR{عَشِيَّاتٌ}. Hoc plurale (et \AR{غَدَوَاتٌ}), cuius singulare astronomi nunquam adhibent, eodem modo \Ln{5}explicatur quo \AR{مُغَيْربَنَاتِ الشمس} « tempore occasus Solis » apud \Name{Fleischer}, \textit{Kl. Schr.}, I, 224-225, et illud \AR{عَصَارَى} (e sing. \AR{عَصْرِيَّة}), quod lexicis deest sed a scriptoribus nostri temporis frequentissime usurpatur, « tempore pomeridiano »\PrNote{1}{346}{Exspectandum erat potius \AR{عَصَارِيَّ} ut e singularibus typi \AR{فِعْلِيَّة} (\Name{Fleischer}, \textit{Kl. Schr.}, I, 292-293; \Name{Vernier}, \textit{Gramm. arabe}, I, 283); sed usus \AR{عَصَارَى} statuit. — \Name{Dozy}, II, 134,\textit{a}, solummodo habet: « \AR{العصريات} et \AR{من العصريات} \textit{dans} \textit{l’après midi}, Bc ». }. Ergo: \AR{اِخْتِفَاءُ العَشِيَّاتِ} \Gr{ἑσπερία δύσις}, \textit{occultatio} vel \textit{occasus vespertinus} planetarum, \AR{١٧٩}\textsubscript{9}, i. q. \AR{الاختفاء بالعشيّات} vel \AR{غروب العشيّات} \AR{١٧٦}\textsubscript{15}, \AR{١٧٧}\textsubscript{4} et II, 143. — \AR{الظُّهور بالعشيّات}, \AR{١٧٧}\textsubscript{6} vel \AR{طلوع العشيّات} \Ln{10}\AR{١٨٦}\textsubscript{18} et II, 143, \Gr{ἑσπερία ἀνατολή}, \textit{ortus vespertinus} Veneris et Mercurii. Cfr. \AR{١٧٦}\textsubscript{22}. — \AR{طُلُوع العشيّات} \Gr{ὀψινὸς ἀπηλιώτης}, cum stella fixa oritur occidente Sole, \AR{١٨٠}\textsubscript{13}. — \AR{تغريب العشيَّات} \Gr{ὀψινὸς λίψ}, cum stella et Sol in occidentali plaga simul occidunt, \AR{١٨٠}\textsubscript{19}.

\LEnt \AR{عِضَادَةٌ} \textit{alhidada, dioptra}, \AR{١٣٧}\textsubscript{8, 11}, \AR{١٣٨}\textsubscript{12}, \AR{١٨٥}\textsubscript{20}, \AR{١٨٦}\textsubscript{1}. — \AR{العِضَادَةُ الطَّوِيلَة} (\AR{١٨}\textsubscript{5}, \AR{٢١٦}\textsubscript{4}) vel \AR{العضادتَانِ الطويلتَانِ} (\AR{١٢٨}\textsubscript{1}). \Gr{ὄργανον παραλλακτικόν}, \textit{regulae parallacticae, triquetrum}.

\LEnt \Ln{15}\AR{عَقْدٌ} et \AR{عُقْدَةٌ} \Gr{σύνδεσμος}, \textit{nodus}, intersectio orbitae Lunaris et eclipticae. Promiscue al-Battānī ceterique formam masculinam et femininam usurpant; in duali plerumque \AR{عُقْدَتان} (\AR{٧٦}\textsubscript{15}, \AR{٨٣}\textsubscript{6}, \AR{١٤٦}\textsubscript{13}; tamen \AR{عَقْدَانِ} \AR{٧٦}\textsubscript{16}); cum adiectivis \AR{شماليّ} et \AR{جنوبيّ} semper, ut videtur, \AR{عَقْد}. — \AR{عقدة الرَّأْس} (\AR{١١٤}\textsubscript{6}, \AR{١٤٦}\textsubscript{11}) i. q. \AR{العقد الشماليّ}, \Gr{ὁ ἀναβιβάζων}, \textit{nodus ascendens}. \AR{عُقْدَة الذَّنَب} (\AR{١١٤}\textsubscript{7}, \AR{١٤٦}\textsubscript{11}) i. q. \AR{العقد الجنوبيّ}, \Gr{ὁ καταβιβάζων}, \textit{nodus descendens} Lunae.

\LEnt \Ln{20}\AR{المِعْلَفُ} \Gr{ἡ Φάτνη}, \textit{Praesepe}, congeries nebulosa (\Gr{νεφελοειδὴς συστροφή}) stellarum cuius medium locum obtinet \Gr{ε} \textit{Cancri}, \AR{٢٥٧}.

\LEnt \AR{علم} — V, \textit{notare, signare}, \AR{٣٤}\textsubscript{21}, \AR{٣٥}\textsubscript{2, 3}, \AR{٣٦}\textsubscript{22}, \AR{١٣٥}\textsubscript{9}, \AR{١٥٤}\textsubscript{19, 21, 22}, \AR{١٥٥}\textsubscript{3}, \AR{١٧٠}\textsubscript{6}; quibus locis \AR{تَعَلَّمْ} legendum, ut certissime patet ex \AR{٢١٠}\textsubscript{5} (\AR{ونتعلّم}), \AR{٢١٠}\textsubscript{11} (\AR{فنتعلّم}) et \AR{٢١٦}\textsubscript{9} (\AR{ونتعلَّم}). Cfr. \Name{Dozy} (ex Voc.). — \AR{عَلَامَةٌ} pl. \AR{عَلَامَاتٌ} apud chronologos \textit{signum}, i. e. littera inserviens ad supputandam\Ln{25} feriam qua incipit datus annus aut mensis, \AR{١٠٢}, \AR{٢١٨}–\AR{٢١٩}, \AR{٢٢٠}–\AR{٢٢١}, et II, 7-8.

\LEnt \AR{عَالٍ} \Gr{προστάσσον} (\Gr{τμῆμα}), \textit{sublimis, imperans} i. q. \AR{آمِرٌ}; de puncto eclipticae in hemisphaerio boreali tanto ab alterutro puncto aequinoctiali distans quanto aliud ex altera parte, \AR{١٩٥} ter.

\LEnt \AR{عمد} — \AR{عَمُودُ النُّور} (apud al-Khāzinī) v. I, 270.

\LEnt \AR{عنّ} — \AR{ذُو الأَعِنَّةِ} \Gr{ὁ Ἡνίοχος}, constellatio \textit{Aurigae}, \AR{٢٥١}, \AR{٢٧٧}; cfr. \Name{Dozy}, II, 178,\textit{b}, \AR{ذو العِنان} (ex \Ln{30}Bc). Plerumque, apud ceteros, \AR{مُمْسِك الأَعِنَّة}.

\LEnt \AR{العَنْزُ} \Gr{ὁ Αἴξ}, \textit{Capella}, \Gr{α} \textit{Aurigae}, \AR{٢٥١} (cfr. II, 150, n.), \AR{٢٧٥}. — \AR{العَنَّازُ الجَنُوبِيُّ} \Gr{ὁ Ἡνίοχος}. constellatio \textit{Aurigae}, \AR{٢٥١}. Nomen ignotum \Name{Dorn} et \Name{Ideler}. Tanquam constellationis nomen occurrit \AR{العناز} in uno duorum codd. \Name{aṣ-Ṣūfī} quibus usus est Schjellerup, qui, p. 91, legendum duxit \AR{العِنَاز} « Caprae », quasi esset versio Graeci \Gr{Αἴξ καὶ ἔριφοι} « Capra et haedi », \Ln{35}quo constellatio Aurigae in \textit{Catasterismis} Pseudo-Eratosthenis designatur. Sed \AR{الجنوبي} singularem requirit. Legi ergo \AR{العَنَّازُ}, quo, iuxta \Name{aṣ-Ṣūfī}, 93, Capella (\Gr{α} Aurigae) designatur\PrNote{1}{347}{Nomen \textit{stellae} etiam in \textit{Libros del saber} \textit{de astronomia}, I, 39: « et la tercera es en ell ombro siniestro. et llámanle \textit{alayoc}. et dízenle otrossí en aráuigo \textit{alaanac}. que quier dezir \textit{cabrerizo} »; ibid. I, 129: « et dízenle otrossí \textit{alahannez}. que quier dezir \textit{cabrerizo} ».}.\Nal{347} Nomina communia constellationi ac stellae haud infrequentia sunt: \AR{حارس الشمال} \Gr{Ἀρκτοφύλαξ} (Bootes et \Gr{α} Bootis); \AR{النسر الواقع} \Gr{Λύρα} (Lyra et \Gr{α} Lyrae); \AR{النسر الطائر} (Aquila et \Gr{α} Aquilae); \AR{السنبلة} (Virgo et \Gr{α} Virginis), \Gr{Κύων} (Canis maior et \Gr{α} Canis maioris).

\LEnt \AR{مُعْوَجٌّ} v. \AR{ساعة}.

\LEnt \Ln{5}\AR{عين} — \AR{عَيْنُ الثَّوْرِ} \textit{Aldebaran}, \Gr{α} \textit{Tauri} apud \Name{Ulugh} \Name{Beg}, v. II, 284. — \AR{عَيْنُ الرَّامِي} \Gr{ν}\textsuperscript{2} \textit{Sagittarii}, \AR{٢٧٨}.

\LEnt \AR{غَدَوَاتٌ}\PrNote{2}{347}{Sing. \AR{الغَدَاةُ} solummodo \AR{١٣٤}\textsubscript{11}. De plur. v. quae dixi s. v. \AR{عشيّات}.} \textit{matutinum tempus}, \AR{١٣٤}\textsubscript{8}, \AR{١٧٦}\textsubscript{20}, \AR{١٧٧}\textsubscript{1, 2, 7, 8}; ergo \AR{طُلُوعُ الغدوات} \Gr{ἑῴα φάσις} vel \Gr{ἀνα}- \Gr{τολή}, \textit{apparitio} vel \textit{ortus matutinus} planetarum ex radiis Solis, \AR{١٧٦}\textsubscript{15, 20}, \AR{١٧٨}\textsubscript{9} et II, 143; \AR{غروب الغدوات} \Gr{ἑῴα δύσις} vel \Gr{κρύψις}, \textit{occultatio} vel \textit{occasus matutinus} Veneris aut Martis \Ln{10}sub radiis Solis, II, 143. — \AR{تَشْرِيقُ الغَدَوَاتِ} \Gr{πρωϊνὸς ἀπηλιώτης}, cum, exstantibus Sole et stella fixa in orientali plaga, stella post Solem aut simul cum Sole oriatur, \AR{١٧٩}\textsubscript{14}.

\LEnt \AR{الغَارِبُ} \textit{punctum eclipticae occidens} dato temporis momento, \AR{١١٠}\textsubscript{8}, \AR{١١٥} pluries, \AR{١٢٣}\textsubscript{9}, \AR{١٣٨}\textsubscript{2}, \AR{١٥١}\textsubscript{15}, \AR{١٥٢}\textsubscript{3, 6}, \AR{١٥٣} pluries. — \AR{مَغَارِبُ البَلَدِ} \textit{descensio obliqua} punctorum eclipticae, \AR{١٣٣}\textsubscript{8} (cfr. l. 20, 22). — \AR{مَغَارِبُ شَتَوِيَّةٌ} \Gr{χειμερινὴ δύσις}, \textit{occasus hiemalis} punctorum eclipticae; \AR{مغارب صَيْفِيَّة} \Ln{15}\Gr{ϑερινὴ δύσις}, \textit{occasus aestivus}, \AR{٢٩}\textsubscript{4, 16-17}, \AR{٢١٤}\textsubscript{16}, \AR{٢٤٣}. — \AR{مَغْرِبٌ جَنُوبِيٌّ} \Gr{μεσημβρινὸς λίψ}, cum stella occidit Sole in meridiano superiore aut inferiore exstante, \AR{١٨٠}\textsubscript{10}. — \AR{تَغْرِيبٌ} \textit{occasus} siderum si respectu situs Solis\PrNote{3}{347}{Solummodo ex parte vera definitio \textit{Mafātīḥ}, 230: \AR{التغريب ان ترى في المغرب ]الكوكب[ يغرب بعد غروب الشمس}; qua solus occasus heliacus designatur. — Cfr. quae s. v. \AR{تشريق} dixi.} consideratur, \AR{١٧٦}\textsubscript{14} (ubi synon. \AR{اخْتفاء}) et II, 142; ergo \AR{تغريب الصُّبْح} \Gr{πρωϊνὸς λίψ}, cum, oriente Sole, sidus prope occidentalem plagam consistat et paulo post (\AR{صبحيّ التغريب}) aut paulo ante ortum Solis aut simul cum ortu Solis occidat, \Ln{20}\AR{١٧٩}–\AR{١٨٠}; \AR{تغريب العَشِيَّات} \Gr{ὀψινὸς λίψ}, cum stella et Sol in occidentali plaga simul occidant, \AR{١٨٠}\textsubscript{19}.

\LEnt \AR{الغَفْرُ} decimaquinta statio lunaris complectens \Gr{ι, κ, λ} \textit{Virginis}, ut recte \Name{Lane} statuit, \AR{١٨٩}\textsubscript{4}.

\LEnt \AR{غِلَظٌ} \textit{latitudo} armillae (cfr. s. v. \AR{ثخن}), \AR{٢١٢}\textsubscript{14, 17, 18}, \AR{٢١٣} quinquies, \AR{٢١٤}\textsubscript{8}; latitudo regulae, \AR{٢١٧}\textsubscript{6, 7}.

\LEnt \AR{غَمَامِيٌّ} i. q. \AR{سحابيّ}, \Gr{νεφελοειδής}, \textit{nebulosa} stella, \AR{٢٦١} bis, \AR{٢٦٧}, \AR{٢٧٠}, \AR{٢٧٧} bis, \AR{٢٧٨} bis.

\LEnt \Ln{25}\AR{غُمْقٌ} \textit{profunditas}, \AR{٩٠}\textsubscript{15}, \AR{١٨٢}\textsubscript{20}, \AR{١٨٣}\textsubscript{7}, \AR{١٨٤}\textsubscript{4, 16}, \AR{١٨٥}\textsubscript{5, 13}. Haec forma cum \AR{غ} pro \AR{ع} occurrit in dialectis Naǵd, Ḥaḍramōt, Syriae et Africae boreo-occidentalis, ut patet e locis collectis apud \Name{Dozy}, II, 173,\textit{a}, et \Name{Marçais}, \textit{Dialecte arabe de Tlemcen}, p. 18. In cod. Christiano Sinaitico \AR{غمق} et \AR{غميق}, apud \Name{N. Marr}, \textit{Kreščenije armjan, gruzin, abchazov i alanov} \textit{svjatim Grigorijem} (Zapiski vostočn. otdjelenija, XVI, 1905, 189).

\LEnt \Ln{30}\AR{الغُولُ} constellatio \textit{Bootis}, \AR{٢٤٧} bis; cfr. \Name{Ibn} \Name{Hibintà}, f. 202,v.: \AR{والعوا وهو الغول حارس الشمال}, qua re vix potest \AR{الغول} male scriptum pro \AR{العَوَّاء} censeri\PrNote{4}{347}{Arabs qui \Gr{Βοώτης} « bubulcus » vertit \AR{العوّاء} vel \AR{الصَّيَّاح} manifeste vocem a \Gr{βοάω} « vociferor, strepo » derivavit (\Gr{βοήτης} « clamans, vociferans »). }. Apud alios scriptores nomen hoc nunquam inveni.

\LEnt \Nal{348}\AR{غَيْرٌ} — \AR{٨}\textsubscript{5} \AR{واحتجّوا في ذلك بغَيْر حِجَّة} « et in hoc faciendo \textit{pluribus} causis nisi sunt »; sicut apud scriptores aetatis nostrae \AR{غَيْرَ مَرَّةٍ} « plus semel, saepius », \AR{غَيْرُ وَاحِدٍ} « plures ». Cfr. apud \Name{Dozy}, II, 234,\textit{a}, \AR{غير ما} « plus d’un, plusieurs ».

\LEnt \AR{فخذ} — \AR{فَخِذُ الدُّبِّ الكَبِيرِ} \Gr{γ} \textit{Ursae maioris}, \AR{٢٧٦}.

\LEnt \Ln{5}\AR{]فَرْدٌ[} pl. \AR{أَفْرَادٌ} \Gr{περισσός}, \textit{numerus impar}, \AR{١١}\textsubscript{5}; \Name{Friedlaender}, 85,\textit{b}; \Name{Klamroth}, ZDMG., XXXV, 1881, 301. — \AR{التعديل المُفْرَدُ} v. \AR{تعديل}. — \AR{سِنُونَ مُفْرَدَةٌ} \textit{anni disiecti, intervalla} \textit{annorum qualiacumque}, annorum summae haud numeratae ab epocha aerae, II, 31 bis, 77 bis, 87.

\LEnt \AR{فَرَسٌ} \textit{equulus} astrolabii, \AR{٢١٣}\textsubscript{16}. — \AR{الفَارِسُ المُمْسِك لرَأْس الغُول} \Gr{ὁ Περσεύς}, constellatio \textit{Persei}, \AR{٢٥٠}.

\LEnt \Ln{10}\AR{فرساوس} \Gr{ὁ Περσεύς}, constellatio \textit{Persei}, \AR{٢٥٠}, \AR{٢٧٦} bis.

\LEnt \AR{فَرَضَ} i, apud mathematicos i. q. \AR{جَعَلَ}, \Gr{διδόναι}, \textit{dare}, \AR{١٣}\textsubscript{12}, \AR{٢٩}\textsubscript{20}, \AR{٣١}\textsubscript{ult.}, \AR{٣٧}\textsubscript{3}, \AR{٥٧}\textsubscript{20}, \AR{٦٥}\textsubscript{12} etc. \AR{مَفْرُوضٌ} \Gr{δοϑείς}, \textit{datus}, \AR{١}\textsubscript{20}, \AR{٢} ter, \AR{١٠}\textsubscript{24} etc. Cfr. \Name{Dozy}, II, 254,\textit{b} (ex Catal. Leid.); \Name{Friedlaender}, 85-86; \Name{Klamroth}, 297.

\LEnt \AR{الفَرْغُ المُؤَخَّرُ} vigesima septima statio lunaris, complectens \textit{Fl. 21 Androm.} (iuxtá notationem \Ln{15}\Name{Baily}, vel \Gr{δ} \textit{Pegasi} iuxta notat. \Name{Schjellerup}) et \Gr{γ} \textit{Pegasi}, \AR{١٨٩}\textsubscript{7}; v. hoc tomo II additam. ad I, 125. — \Name{Ideler}: \Gr{γ} \textit{Pegasi} et \Gr{α} \textit{Andromedae}.

\LEnt \AR{أَفْرَاقٌ} \textit{partes}, plur. a \AR{فِرْق}, \AR{٢٨}\textsubscript{4}. In lexicis desideratur.

\LEnt \AR{فريجيون الجنوب} \AR{١٧٤}\textsubscript{15}, et II, 140 marg. V. I, 282.

\LEnt \AR{فضل} — \AR{فَضْلُ الدَّوْرِ} apud \Name{Ḥabash} quantitas (in gradibus) qua Solis ambitus totus in ecliptica \Ln{20}excedit 365 dies, I, 211.

\LEnt \AR{فَلَكٌ} pl. \AR{أَفْلَاكٌ}, ut apud Graecos astronomos \Gr{σφαῖρα}, tres sensus obtinet: \textit{a}) \textit{Sphaera caelestis}, in qua stellae fixae, planetae, motus omnes caelestes consistere videntur, \AR{٢١}-\AR{٢٢} etc.; ergo \AR{ما دار من الفلك} \textit{angulus horarius}. I. q. \AR{الكُرَة العُظْمَى}, \AR{١٧}\textsubscript{ult.} (cfr. \AR{١٧٩}\textsubscript{7}). \textit{b}) \textit{Sphaera}, seu, ut nostrates interdum dixerunt, \textit{Caelum} Solis, Lunae, planetarum singulorum, fixarum; \Ln{25}scilicet spatium inter duas superficies sphaericas concentricas, quo spatio omnes motus sideris dati fiunt, \AR{١٨١}–\AR{١٨٨}. \textit{c}) \textit{Circulus} caelestis qui datum motum dati sideris repraesentat, ut ecliptica, excentricus, aequans, epicyclus. — Ergo: \AR{فلك البروج} \Gr{ὁ λοξὸς κύκλος, ὁ διὰ μέσων} \Gr{τῶν ζωδίων κύκλος}, \textit{ecliptica}. — \AR{فلك التَّدْوِير} pl. \AR{أفْلاك التداوير} \Gr{ἐπίκυκλος}, \textit{epicyclus}. — \AR{الفلك الحامِل} pl. \AR{الحوامل} \Gr{ὁ φέρων τὸν ἐπίκυκλον ἔκκεντρος, ὁ ἔκκεντρος κύκλος ἐφ’ οὗ φέρεται τὸ τοῦ ἐπι}- \Ln{30}\Gr{κύκλου κέντρον}, \textit{deferens}, nomen ab Albatenio non usurpatum, II, 238. — \AR{الفلك الخَارِجُ المَرْكَزِ} \Gr{ὁ} \Gr{ἔκκεντρος}, excentricus. — \AR{الفلك المائل} \Gr{ὁ λοξὸς κύκλος} (\Gr{τῆς σελήνης}), \Gr{ὁ ἐγκεκλιμένος} (\Gr{τῶν πλα}- \Gr{νωμένων}), \textit{obliquus} vel \textit{deflectens} Lunae (\AR{٧٦}\textsubscript{12}) et planetarum (\AR{٩٥}\textsubscript{8}, \AR{٩٦}\textsubscript{4}). — \AR{الافلاك المائلة عن فلك معدّل النهار} \Gr{οἱ παράλληλοι}, \textit{circuli caelestes paralleli circulo aequinoctiali}, \AR{٢١}\textsubscript{10}. — \AR{الفلك المُدِير}, vox Albatenio ignota, \textit{circellus quem centrum deferentis Mercurii ambit}, II, 243. — \AR{الفلك\Ln{35} المُسْتَقِيم} \Gr{ἡ ὀρϑὴ σφαῖρα}, \textit{sphaera recta}, sphaera tota caelestis qualis apparet hominibus circa aequatorem habitantibus, i. e. in qua circulus aequinoctialis cum horizonte angulum rectum facit et per zenith transit. — \AR{الفلك المعدِّل للمَسِير} \Gr{ὁ ἔκκεντρος} \Gr{τῆς ὁμαλῆς κινήσεως} vel \Gr{παρόδου}, \textit{aequans} planetarum, vox apud al-Battānī non occurrens, II, 238. — \AR{فلكُ معدِّلِ النهار} v. \AR{معدّل}. — \AR{الفلك المُمَثَّلُ )لفلك البروج(} v. \AR{ممثّل}. — \AR{فلك نصف النهار}\Ln{40} \Gr{ὁ μεσημβρινός}, \textit{circulus meridianus}.

\LEnt \Nal{349}\AR{في} cum verbis motus, v. t. I, p. \textsc{viii}, n. 13.

\LEnt \AR{القُبَّةُ} punctum intersectionis armillae aequinoctialis et armillae meridiani, \AR{٢١٢}\textsubscript{19}, \AR{٢١٣}\textsubscript{1}. — \AR{قُبَّة الأَرْض} intersectio aequatoris terrestris et meridiani 90° ab insulis Fortunatis; v. Indicem geographicum s. v. \textit{Fornix Terrae} et \Name{Dozy}, II, 297–298.

\LEnt \Ln{5}\AR{قبض} — \AR{مِقْبَضُ السِّكِّينِ} \Gr{χ} \textit{Persei}, \AR{٢٧٧}.

\LEnt \AR{قبل} — \AR{حركة مُقْبِلَة ومُدْبِرَة} \textit{motus trepidationis} fixarum, \AR{١٩٠}\textsubscript{12}. — \AR{مُقَابِلَ} \textit{ex adverso, e regione}, \AR{٢٦}\textsubscript{13, 17}, \AR{٢٧}\textsubscript{1}, \AR{١٨٣}\textsubscript{11, 13}. — \AR{مُقَابَلَةٌ} pl. \AR{مُقَابَلَات} \textit{a}) \Gr{ἡ πανσέληνος}, \textit{oppositio} Solis et Lunae, \AR{٩١}\textsubscript{16}, \AR{١٣٨}\textsubscript{20}, \AR{١٣٩}\textsubscript{20}, \AR{١٤٦}\textsubscript{8} et II, 85, 88; sed hoc sensu longe frequentior \AR{الاستقبال}, quem \Name{Plato} \Name{Tiburtinus} aliique interpretes aevi medii\PrNote{1}{349}{Ita libro \Name{al-Kindī} \textit{de pluviis et ventis}, ac apud \Name{Bonatti}; emendanda igitur coniectura \Name{Steinschneider}, ZDMG., XVIII, 1864, 182, n. 2.} vertunt « praeventionem ». \textit{b}) \Gr{κατὰ} \Ln{10}\Gr{διάμετρον}\PrNote{2}{349}{In \textit{Almagesto} \Gr{ἡ ἀκρόνυκτος}.}, \textit{oppositio} planetarum inter se vel cum Sole, \AR{١٩٤}–\AR{١٩٦}, quo sensu nunquam \AR{استقبال} adhibetur.

\LEnt \AR{المُقَاتِلُ} \textit{Saturnus} planeta, loco spurio \AR{١٨٦}\textsubscript{6}; cfr. I, 291 (et \textsc{lxxvi}). Fortasse e \Gr{Τιτάν}, epitheto Solis et Saturni?

\LEnt \AR{قَدْ} cum imperfecto, v. p. 321.

\LEnt \Ln{15}\AR{قَدْرٌ} pl. \AR{أَقْدَارٌ} \Gr{τὸ μέγεϑος, τῶν μεγεϑῶν τάξεις}, \textit{magnitudines} fixarum, \AR{١٨١}\textsubscript{3}, \AR{١٨٥} pluries, \AR{١٨٨}\textsubscript{16}; i. q. \AR{مراتب العَظَمَة} (\AR{٢٤٥}–\AR{٢٧٤}), \AR{عِظَمٌ} (\AR{٢٧٥} sqq.).

\LEnt \AR{قَدَمٌ} pl. \AR{أَقْدَامٌ}, vox Albatenio ignota, \textit{pars} gnomonis, quarum gnomon 7 aut 6 $\qfrac{1}{2}$ aut 6 $\qfrac{2}{3}$ complectitur, I, 182. — \AR{مُقَدَّمٌ} \Gr{προηγούμενος}, \textit{anterior, occidentalior}, punctum aut sidus cuius long. minor longitudine alterius, saepissime \AR{٢٤٥}–\AR{٢٧٤}. — \AR{مُقَدَّمُ الذِّرَاعَيْن} \textit{Castor}, \Gr{α} \textit{Geminorum}, \AR{\Ln{20} ١٨٨}\textsubscript{22}. — \AR{مقدَّم الكَلْب} v. \AR{كلب}.

\LEnt \AR{مُقَارَنَةٌ} \Gr{ἡ σύνοδος}, \textit{coniunctio} planetarum inter se aut cum Sole aut cum Luna, \AR{١٧٦}\textsubscript{8}, \AR{١٩٤}\textsubscript{8, 12, 17, 21}; i. q. \AR{اِقْتِرَانٌ}, \AR{١٩٤}\textsubscript{18, 19, 20}. — Coniunctionem Solis cum Luna semper \AR{اجتماع} dicit.

\LEnt \AR{قَسَمَ} i, ut mos est mathematicorum\PrNote{3}{349}{Exempla in \Name{Euclide} ab al-Ḥaǵǵāǵ ibn Yūsuf verso. }, constr. cum \AR{ب}, non cum accus. partium in quas res dividitur; \AR{بِنِصفينِ}, \AR{٣٥}\textsubscript{5}, \AR{٣٦}\textsubscript{1, 6}, \AR{٨٩}\textsubscript{5}, \AR{١٣٥}\textsubscript{12}, \AR{٢١٠}\textsubscript{6}; \AR{بأربعة اقسام}, \AR{٨}\textsubscript{8}, \AR{٢٧}\textsubscript{13}; \AR{بتسعين}, \AR{١٣٤}\textsubscript{21}; etc. \Ln{25}Sed \AR{ونقسمها أَرْبَاعًا متساوية}, \AR{٢١٠}\textsubscript{6-7}, \AR{٢١١}\textsubscript{ult.} Item cum \AR{ب} construitur \AR{جَزَّأَ}, \AR{٨}\textsubscript{5}. — VII, cum \AR{الى} partium in quas res dividitur, \AR{٨} ter, etc. Tamen \AR{٣٥}\textsubscript{9} \AR{وتنقسم الدائرة بهذين الخطّيْن ارباعًا}. — Cfr. \Name{Friedlaender}, 91,\textit{b} ubi constructiones cum \AR{الى}, \AR{ل}, \AR{ب}, \AR{على} occurrunt.

\LEnt \AR{قُطْبٌ} \textit{polus} astrolabii, \textit{axis}, \AR{٢١٣}\textsubscript{14, 16}, \AR{٢١٦}\textsubscript{17}, \AR{٢١٧}\textsubscript{4}.

\LEnt \AR{قُطْرٌ} \textit{hypotenusa}, \AR{٣٢} quinquies, \AR{٢٠٦}\textsubscript{21, 23}; cfr. I, 181, n. 2. Inde \AR{قطر القمر} \textit{distantia geocentrica} \Ln{30}\textit{Lunae} in figura quadam, \AR{١١٧}\textsubscript{6, 12}. — \textit{Diagonalis} quadrilateri, \AR{٥٧}\textsubscript{14, 16}, \AR{٥٩}\textsubscript{1, 17}.

\LEnt \AR{قَطَعَ} a, \textit{pertransire}, \AR{١٨}\textsubscript{1} \AR{دائرة وسط السماء القاطعة لقُطْبَيْ فلك معدِّل النهار} « circulus meridianus per binos aequatoris caelestis polos transiens »; \AR{٢١٣}\textsubscript{3} \AR{القاطعة بين الشمال والجنوب} « per punctum N et punctum S transiens »; \AR{٢١٣}\textsubscript{5} \AR{القاطعة فيما بين المشرق والمغرب}. — \textit{Percurrere, perambulare, spatium conficere}, \AR{٢٢}\textsubscript{10}, \AR{٢٤}\textsubscript{2, 19}, \AR{٦٤}–\AR{٦٥} pluries, \AR{٦٦}\textsubscript{6}, \AR{٦٩}\textsubscript{ult.}, \AR{٧٢}\textsubscript{17}, \AR{١٠٧}\textsubscript{4}, \Ln{35}\AR{٢١٤}\textsubscript{9} et loco spurio \AR{٢٢١}–\AR{٢٢٢}. Similiter \Name{aṭ-Ṭabarī}, I, 19, l. 13: \AR{وان الساعات انما هي قطع الشمس والقمر درجات الفلك}; I, 22, l. 18–20: \AR{شهور اهل الدنيا التي تُعَدّ ساعاتها وايّامها بقطع الشمس والقمر درج الفلك}. Cfr. \Name{Dozy}, II, 367,\textit{a} (ex Pseudo-Wâkidî).

\LEnt \Nal{350}\AR{قطف} — \AR{المُتَقَدِّمُ للقَطَافِ} \Gr{ὁ Προτρυγητήρ, ε} \textit{Virginis}, \AR{٢٥٩}.

\LEnt \AR{قلب} — \AR{قَلْبُ الأَسَد} \Gr{ὁ Βασιλίσκος}, \textit{Regulus}, \Gr{α} \textit{Leonis}, \AR{٩٩}\textsubscript{19}, \AR{١٨١}\textsubscript{5}, \AR{١٨٩}\textsubscript{2}, \AR{٢٥٨}, \AR{٢٧٥}; \Name{Dozy} (ex Dorn et \textit{Libros del saber}). — \AR{قَلْبُ العَقْرَبِ} \Gr{ὁ Ἀντάρης}, \textit{Antares}, \Gr{α} \textit{Scorpii}, \AR{١٨٩}\textsubscript{5}, \AR{٢٦٠}, \AR{٢٧٨}. — \AR{مُنْقَلَبٌ} \Gr{τροπικὸν σημεῖον}, \textit{punctum solstitiale}, \AR{١٨}\textsubscript{8}, \AR{٢٣}\textsubscript{12, 14}, \AR{٢٤} pluries, \AR{٣٥}\textsubscript{11} etc.; i. q. \AR{نُقْطة الانقلاب}\Ln{5}. Cfr. \Name{Dozy}, II, 392,\textit{a}: « \AR{اِنْقِلاب} \textit{solstice}, Bc, Auw. ». — \AR{بُرُوجٌ مُنْقَلِبَةٌ} \Gr{ζώδια τρο}- \Gr{πικά}, \textit{signa zodiaci mobilia}, i. e. Aries, Cancer, Libra, Capricornus; iam in Tetrabibli versione, v. t. I, p. \textsc{xxi}, n. 2.

\LEnt \AR{قَلَنْسُوَةٌ} \Gr{τιάρα}, \textit{tiara}, \AR{٢٤٨}\textsubscript{paen.}; cfr. \Name{Dozy}, II, 401,\textit{a}.

\LEnt \AR{القَمَرَان} \textit{Sol et Luna} apud \Name{Abū ’l–‘Alā’}, hoc t. II, add. ad I, \textsc{lxxv}; \Name{Dozy}, II, 403,\textit{b} (ex poetis \Ln{10}apud Macc.).

\LEnt \AR{قنطاورس} \Gr{ὁ Κένταυρος}, constellatio \textit{Centauri}, \AR{٢٧١} bis, \AR{٢٧٩}; apud ceteros plerumque \AR{قنطورس}. — \AR{رجل قنطاورس} v. II, 174 et 179.

\LEnt \AR{قوس} — II, n. act. \AR{تَقْوِيسٌ} \textit{arcuare, arcum respondentem} datae chordae aut datae functioni trigonometricae \textit{elicere}, \AR{١٦}\textsubscript{18}, \AR{١٧}\textsubscript{11, 12}, \AR{١٨}\textsubscript{16}, \AR{٢٠}\textsubscript{17}, \AR{٢٩}\textsubscript{12, 21}, \AR{٣٠}\textsubscript{4}, \AR{٤٥}\textsubscript{5}, \AR{٥٣}\textsubscript{8} etc.; item \AR{تقويس المطالع}\Ln{15} est \textit{ex data ascensione recta aut obliqua arcum respondentem eclipticae elicere}, \AR{٤١}\textsubscript{7}, \AR{٤٥}\textsubscript{18}. Sensu generaliore apud \Name{Ḥabash} \AR{قوّس} \textit{in tabulis arcum argumenti respondentem functioni datae reperire}. — \AR{قَوْسٌ رَاجِعَةٌ} pl. \AR{قِسِيٌّ} \textit{arcus respondens dato} \textit{sinui verso}, \AR{١٧}\textsubscript{1, 3, 4}, \AR{٤٥}\textsubscript{5, 7}, \AR{٥١}\textsubscript{6, 7}, \AR{٥٢}\textsubscript{1}. — \AR{قَوْسُ اللَّيْل} \textit{arcus nocturnus}; \AR{قَوْسُ النَّهَار} \textit{arcus} \textit{diurnus}; \AR{نِصْف قَوْس النهار} \textit{arcus semidiurnus} sideris cuiuscumque. — \AR{قَوْس النُّور} apud \Ln{20}\Name{al-Khāzinī} est \textit{vera elongatio Lunae a Sole} prope tempus coniunctionis, v. I, 269-270. — \AR{قوس الرُّؤية} v. \AR{رأى}. — \AR{تَقْوِيسٌ} \textit{curvatura, limbus curvus}, \AR{٢١٥}\textsubscript{16}, \AR{٢٧٣}.

\LEnt \AR{قوم} — II, n. act. \AR{تَقْوِيمٌ}, \textit{locum verum} (non medium) Solis, Lunae, planetarum pro (\AR{ل}) dato temporis momento \textit{deprehendere}, \AR{٧٤}\textsubscript{7}, \AR{٩٨}\textsubscript{6}, \AR{١٠٨} pluries, \AR{١١١}\textsubscript{7}, \AR{١٣٠}\textsubscript{18}; \AR{١٣٣}\textsubscript{7}, \AR{١٣٤}\textsubscript{15}, \AR{١٤١}\textsubscript{4}, \AR{١٧٢}\textsubscript{20}; \AR{١٧٧}\textsubscript{18, 21}. — IV, n. act. \AR{إِقَامَةٌ}, ascendens aut initia domorum caelestium \textit{definire}, \AR{١٠٩}\textsubscript{16}, \Ln{25}\AR{١١٠}\textsubscript{13}, \AR{١٥١}\textsubscript{2}, \AR{١٥٧}\textsubscript{13}, \AR{١٦٠}\textsubscript{15}, \AR{١٦٢}\textsubscript{4}; ac ita \Name{Ḥabash} ceterique astronomi. Nec aliter \Name{aṭ-Ṭabarī}, I, 824, l. 8: \AR{واقام له الطالعَ} « eiusque ascendens definivit ». Pro \AR{اقام}, cum de domibus agitur, dicunt etiam \AR{سَوَّى}. — \AR{تَقْوِيمٌ} \Gr{διόρϑωσις}, \textit{correctio, conversio quantitatis mediae in veram}; ergo \AR{جداول التقويم} \Gr{κανόνιον διορϑώσεως}, \textit{tabula correctionis} eclipsium; \AR{ساعات التقويم} \textit{horae aequinoctiales reductae ad tempus medium urbis} ar-Raqqah, \AR{١٠٨}–\AR{١٠٩}, \AR{١٩٣}\textsubscript{11, 12}, \Ln{30}\AR{٢٢٣} plur. — \AR{مُقَوَّمٌ} \Gr{διευκρινημένος}, \textit{aequatus} ope (\AR{ب}) aequationis, i. q. \AR{مُعَدَّلٌ}, \AR{١١٣}\textsubscript{15, 16}, \AR{١٢٥}\textsubscript{21}, \AR{١٢٦}\textsubscript{2, 4}, \AR{١٢٧}\textsubscript{19}, \AR{١٤٤}\textsubscript{15}, \AR{١٤٦}\textsubscript{17}, \AR{١٤٨}\textsubscript{15}, \AR{١٥٠} etc.; ergo \AR{موضع مقوّم} i. q. \AR{موضع حقّيّ} \textit{longitudo vera}. — \AR{مَقَامٌ} pl. \AR{مَقَامَاتٌ} \Gr{στηριγμός}, \textit{statio} planetarum, \AR{١٧٣}, \AR{١٨٣} et II, 138, 139. — \AR{اِسْتِقَامَةٌ} \Gr{ὑπολει}- \Gr{πτικὴ μετάβασις}, \textit{cursus directus} planetarum, \AR{١٧٣}; \AR{مُسْتَقِيمٌ} \textit{directus} planeta, \AR{١٧٣}\textsubscript{17, 21}. — \AR{الفلك المستقيم} v. \AR{فلك}.

\LEnt \Ln{35}\AR{قُوَّةٌ} pl. \AR{قُوًى} \Gr{ἐνέργεια}, \textit{fortitudo, vis} astrologica, I, p. \textsc{xix} (n. 3) et \textsc{xxi} (l. 10); \AR{قُوَّةُ الأَنْوَار} \textit{vis} \textit{luminis} planetarum in applicationibus, \AR{١٩٥}\textsubscript{3-8}; \AR{أَجْزَاءٌ مُسْتَوِيَة فِي القُوَّة} \Gr{ἰσοδυναμοῦντα μέρη}, \textit{aeque pollentes gradus}, i. e. puncta eclipticae pariter a dato puncto solstitiali distantia, \AR{١٩٥}\textsubscript{11-17}. — \AR{في القُوَّة} \textit{necessarie}, \AR{٩٢}\textsubscript{20}.

\LEnt \AR{قَاسَ} i, \textit{instrumentis observare} motus caelestium corporum, \textit{astronomicis observationibus} \Ln{40}\textit{determinare} seu \textit{metiri}, \AR{٣٧}\textsubscript{1}, \AR{٤٤}\textsubscript{22}, \AR{٦٣}\textsubscript{10}; ac ita \Name{al-Farghānī}, \Name{Ḥabash} omnesque astronomi\PrNote{1}{351}{Iniuria \textit{Tanbīh}, p. 222, l. 8, de Goeje pro \AR{قِيسَ} legendum \AR{قُبِسَ} duxit.}.\Nal{351} — \AR{قِيَاسٌ} pl. \AR{قِيَاسَاتٌ} \textit{observatio astronomica, definitio locorum} corporum caelestium ex observationibus capta, \textit{determinatio astronomica per instrumenta}, \AR{٢}\textsubscript{22}, \AR{٣}\textsubscript{7}, \AR{٢٨}\textsubscript{16}, \AR{٤٤}\textsubscript{19, 21}, \AR{٤٥} pluries, \AR{٥٠}\textsubscript{19, 21}, \AR{٥١} quinquies, \AR{٥٢}\textsubscript{4}, \AR{٥٤}\textsubscript{10}, \AR{٥٤}\textsubscript{ult.}, \AR{٥٥}\textsubscript{1, 5, 6} ac saepissime. \Name{Ḥabash}, f. 96,r., igitur eclipsim directa observatione (\AR{القياس}) cognitam opponit eclipsi \Ln{5}per tabulas (\AR{الحساب}) supputatae. In \textit{Gloss. Tabari}, \textsc{cdxlii}, non bene vertitur \textit{ratio astrologica}; locus enim significat: « situs [errantium astrorum] pro temporis momento quo puer natus erat determinavit, eiusque ascendens definivit ». — \AR{مِقْيَاسٌ} \Gr{γνώμων}, \AR{٣١}–\AR{٣٣} et II, 60.

\LEnt \AR{قيطس} \Gr{τὸ Κῆτος}, constellatio \textit{Ceti}, \AR{٢٦٦}, \AR{٢٦٨}\textsubscript{ult.}

\LEnt \Ln{10}\AR{قيفاوس} \Gr{ὁ Κηφεύς}, constellatio \textit{Cephei}, \AR{٢٤٧}.

\LEnt \AR{الكَأسُ} \Gr{ὁ Κρατήρ}, constellatio \textit{Crateris}, \AR{٢٧٠}.

\LEnt \AR{الكَاتِبُ} (et \AR{المُكَاتِبُ}) \textit{Mercurius} planeta, locis spuriis \AR{١٨٦}\textsubscript{10}, \AR{٢٢٢}\textsubscript{15}; cfr. I, 291 (et \textsc{lxxvi}).

\LEnt \AR{كتف} — \AR{كَتِفُ الجَبَّار اليُسْرَى} \Gr{γ} \textit{Orionis}, \AR{٢٧٨}. — \AR{كَتِفُ ذِي الأَعِنَّةِ} \Gr{β} \textit{Aurigae}, \AR{٢٧٧}.

\LEnt \AR{كرس} — \AR{ذَاتُ الكُرْسِيِّ} \Gr{Κασσιέπεια}, constellatio \textit{Cassiopeae}, \AR{٢٥٠}. In fragmento \Name{Teucri} (I saec. \Ln{15}Chr.) apud \Name{Rhetorium} (initio VI saec.), \Gr{ἡ Κασσιέπεια ἐπὶ ϑρόνου καϑεζομένη}; v. \Name{Boll}, \textit{Sphaera}, p. 107, 213.

\LEnt \AR{كُرِيٌّ} (subst.) \textit{figura} seu \textit{superficies sphaerica}, \AR{٥٨}\textsubscript{4, 12}, \AR{٧٧}\textsubscript{18}, \AR{٩٦}\textsubscript{6}. Adiectivum habent \Name{Lane} (ex al-Bayḍāwī); \Name{Dozy}, II, 462,\textit{a}; \Name{Friedlaender}, 99,\textit{b}.

\LEnt \AR{كَسَرَ} i, \textit{fractionem sumere} ex (\AR{من}); \AR{٩}\textsubscript{14} \AR{فانّه يُكْسَر له من الجنس الذي هو اعلى منه واحدًا فيُحْسَب ستّين جُزْءًا}\Ln{20} « ex ordine superiore unitas pro eo sumitur ac tanquam 60 partes computatur »; \AR{١٥٨}\textsubscript{19} \AR{على حَسَب ما يُمْكِن وما لا تحتاج معه ان تكسِر من الساعات ساعة} « prout fieri potest, ne ullam horarum integrarum frangere opus sit ». — \AR{تَكْسِيرٌ} \textit{area, mensura superficiei}, \AR{١٤٩}\textsubscript{9, 15, 19}, \AR{١٥٠} pluries, \AR{١٦٤}\textsubscript{11, 14}, \AR{١٦٥} pluries. Cfr. \Name{al-Farghānī}, ed. Golii, cap. VIII, p 31: \AR{كان ما يجتمع من ذلك مساحة بسيط جميع الارض مكسرا} « quodque ex eo \Ln{25}colligetur erit totius superficiei terrestris area »; ibid.: \AR{وتكون مساحة جميع ربع المسكون مكسرا} « totius quadrantis terrae habitatae area superficie sua continebit ... ». Quibus locis \Name{Golius} haec notat p. 75: « \AR{مكسرا}. Utuntur voce hac plerumque Geometrae, cum superficiei vel corporis capacitatem, ductis in invicem dimensionibus collectam, mensurae numero exprimuntur. Cum aream, \AR{تكسير السطح} est; cum solidum \AR{تكسير المجسّم}. Ita quoque \Ln{30}\AR{ذراع مكسرة} modo \textit{cubitum quadratum} notat, modo \textit{cubicum}. Verbum ipsum proprie est \textit{in partes frangere}. Causa autem, cur huc translatum, videtur esse, quod capacitas illa haud melius repraesentari potest, quam ipsis spaciis in frusta quadrata vel cubica divisis; vel, quod, multiplicatis in se dimensionum quantitatibus, facti partes earundem partibus numerosiores produci solent ». Prima explicatio verisimilior, si conferatur ratio \Ln{35}qua geometrae superficierum et voluminum computationem demonstrant. Verbum \AR{كَسَّرَ} habent \Name{Dozy}, II, 465,\textit{b} et \Name{Friedlaender}, 99,\textit{b}. \Name{Ibn ‘Ezrā} \RtoL{\Wd{HE}{שִׁבּוּר}} usurpat\PrNote{2}{351}{\Name{Steinschneider}, \textit{Abraham ibn Esra}, Abhandl. z. Gesch. d. Math., III, 1880, 106-107, adn. 180. }, exacte Arabico \AR{تكسير}, sensu proprio ac translato, respondens.

\LEnt \Nal{352}\AR{كُسُوفٌ} pl. \AR{كُسُوفَاتٌ}, verbumque \AR{كَسَفَ}. Albatenius (\AR{٧٩}\textsubscript{3}, \AR{٨٣}, et saepe) atque ceteri astronomi etiam de eclipsibus Lunae usurpant; \AR{خُسُوف} ignorant. Perperam omnino \Name{Dozy}, II, 467 (quem \Name{Friedlaender}, 99,\textit{b} sequitur), \AR{كُسُوفات} plurale pluralis existimat. — \AR{ازمان الكسوف} v. \AR{زمن}.

\LEnt \Ln{5}\AR{مُكَعَّبٌ} \Gr{κύβος}, \textit{cubus, mensura cubica, volumen}, \AR{٩٠} pluries; \Name{Dozy}, II, 474,\textit{a} (ex Bc).

\LEnt \AR{كفّ} — \AR{كَفَّةُ المِيزَانِ الجَنُوبِيَّةُ} \Gr{α} \textit{Librae}, \AR{كَفَّة الميزان الشَّمَالِيَّةُ} \Gr{β} \textit{Librae}, \AR{٢٧٨}.

\LEnt \AR{الإِكْلِيلُ} vigesima septima statio lunaris, complectens \Gr{β, δ, π} \textit{Scorpii}, \AR{١٨٩}\textsubscript{5}. — \AR{الإِكْلِيلُ الجَنُوبِيُّ} \Gr{ὁ Στέφανος νότιος}, constellatio \textit{Coronae australis}, \AR{٢٧٣}, \AR{٢٧٩}.

\LEnt \AR{الكَلْبُ} \Gr{ὁ Κύων}, constellatio \textit{Canis maioris}, \AR{٢٧٠}. — \AR{مُقَدَّمُ الكَلْبِ} \Gr{ὁ Προκύων}, constellatio \textit{Canis} \Ln{10}\textit{minoris}, \AR{٢٧٠}.

\LEnt \AR{كلف} — V, \AR{على نحو ما تَكَلَّفَهُ المتأخّرون} « iuxta id quod posteriores \textit{longo labore statuerunt} », \AR{١٨١}\textsubscript{18}.

\LEnt \AR{كَوْكَبٌ} pl. \AR{كَوَاكِبُ} ubi sensus rem clare ostendit, \Gr{οἱ πλανώμενοι} (\Gr{ἀστέρες}), quinque \textit{planetae}, \AR{٧٢}\textsubscript{13}, \AR{٧٣}\textsubscript{9}, \AR{٨٣}\textsubscript{20, 22}, \AR{٨٤}\textsubscript{4, 6}; ac ita apud omnes astronomos. Ubi res dubia esse potest, \textit{planetae} \Ln{15}vocantur \AR{الكواكب الخَمْسَةُ} (\AR{٩٥}\textsubscript{4, 6}) vel \AR{الكواكب الخمسة المتَحَيِّرَةُ}. — \AR{الكواكب الجَاريَةُ} seu \AR{الكواكب السَّيَّارَة} \textit{Sol, Luna et quinque planetae}, v. \AR{سير}. — \AR{الكَوْكَبانِ السُّفْلِيَّانِ} \textit{planetae inferiores}, Venus et Mercurius, \AR{٩٩}\textsubscript{19} et II, 139, 141, 143. — \AR{الكواكب العَلَوِيَّة}\PrNote{1}{352}{Vocales incertae; malunt nonnulli \AR{العُلْوِيّة} (\textit{Mafātīḥ}, 229, ex uno codicum). } vel \AR{الثَّلٰثَةُ العَلَوِيَّة} \textit{planetae superiores}, Mars, Iupiter, Saturnus, \AR{٩٩} ter, \AR{١٧٨} ter, \AR{٢٢٤}\textsubscript{2} et II, 138, 140, 142.

\LEnt \AR{مَكَانٌ} pl. \AR{أَمْكِنَةٌ}, vox Albatenio ignota, \Gr{τόπος}, una e duodecim \textit{domorum caelestium}, v. I, 247, n. 1.

\LEnt \Ln{20}\AR{لِبْنَةٌ} \Gr{τὸ τεταρτημόριον} seu \Gr{ἡ πλινϑίς}, \textit{quadrans muralis}, \AR{١٨}\textsubscript{5}, \AR{٢٠٩}, \AR{٢١٤}\textsubscript{ult.}, \AR{٢١٥} quater, \AR{٢١٦}\textsubscript{2}; i. q. \AR{الرُّبْع}.

\LEnt \AR{اللَّوَاحِقُ} \Gr{αἱ ἐπαγόμεναι ἡμέραι}, \textit{dies epagomenae} in calendario Coptorum, \AR{٦٢}\textsubscript{5, 6}, \AR{١٠١}\textsubscript{3}, \AR{١٠٢}\textsubscript{18}, \AR{١٠٣}\textsubscript{2}; \Name{Dozy}, II, 521 (ex M).

\LEnt \AR{لقي} — IV, n. act. \AR{إِلْقَاءٌ}, c. acc. et \AR{من}, \Gr{ἐκβάλλειν ἐκ} ..., \textit{proiicere, eiicere} i. e. \textit{computare} \Ln{25}\textit{numerum incipiendo a ...}, \AR{١٠١}–\AR{١٠٥} persaepe, \AR{١٨٩}\textsubscript{paen.}, \AR{١٩٠}\textsubscript{3}, \AR{٢١٨}–\AR{٢٢١} saepe.

\LEnt \AR{المُلْتَهِبُ} \Gr{ὁ Κηφεύς}, constellatio \textit{Cephei}, \AR{٢٤٧}; \Name{Dozy}, II, 552,\textit{a}.

\LEnt \AR{لُورَةٌ} \Gr{λύρα}, \textit{lyra}, \AR{٢٤٨}\textsubscript{paen.}

\LEnt \AR{اِلْتِوَاءٌ} (Albatenii \AR{انحراف}) \Gr{λόξωσις}, \textit{obliquatio} vel \textit{reflexio} planetarum inferiorum, inclinatio diametri 90°–270° epicycli ad planum deferentis, II, 250.

\LEnt \Ln{30}\AR{مُمَثَّلٌ} circulus \textit{concentricus} alteri (\AR{ب}); \AR{٢٤٣}\textsubscript{1} \AR{مدار الاقاليم السبعة الممثّلة بدواير الآفاق}. — \AR{الفلك الممثّل )لفلك البروج(} \Gr{ὁ ὁμόκεντρος τῷ ζωδιακῷ κύκλος}, \textit{circulus pareclipticus}, persaepe, v. I, 45, n. 3. \Name{At-Tahānawī}, ed. Sprenger, p. 1345 scribit \AR{ممثِّل}; definitio \Name{Mīram Čelebi} ad Oloug Beg, 102 text.: \AR{هر يك از سبعه سياره‌را فلكى است كه بمركز ومنطقه وقطبين موافق فلك البروج باشد آنرا ممثل ڭويند}.

\LEnt \Ln{35}\AR{مرأ} — \AR{المَرْأَةُ التي لَيْسَ لها بَعْلٌ} (\AR{٢٥٣}) vel \AR{المرْأَةُ التي لَمْ تَرَ بَعْلًا} (\AR{٢٥٤}; \Name{aṣ-Ṣūfī}, 116; \Name{Abū Ma‘shar} apud \Name{Boll}, \textit{Sphaera}, 496, l. 8), \Gr{ἡ Ἀνδρομέδα}, constellatio \textit{Andromedae}. Agnovit \Name{Boll}, 429, n., nomen Arabicum ex \Gr{Ἀνδρομέδα} false \Gr{ἄνδρα μὴ εἶδε} interpretata ortum esse.

\LEnt \AR{مِزَاجٌ} \textit{a}) \textit{situs stellae fixae in longitudine et latitudine determinatus}, \AR{١٨٩}\textsubscript{13, 14}; v. I, 297 (et \Nal{353}\textsc{lxxviii}) atque addit. hoc t. II. \textit{b}) \textit{temperamentum, natura} astrologica astrorum, t. II, 290 (ex Tetrabiblo a \Name{Ḥunayn} verso). \textit{c}) i. q. \AR{مُمَازَجَةٌ} et \AR{اِمْتِزَاجٌ} \Gr{σύγκρασις} vel \Gr{μῖξις} nonnullorum Graecorum, \textit{mixtura} Firmici Materni, \RtoL{\Wd{SY}{ܡܽܘܙܳܓܳܐ}} Syrorum, \textit{applicatio} astrologica, i. q. \AR{اتّصال}, v., hoc II tomo, addit. ad I, p. \textsc{lxxviii}. Cfr. \Name{Dozy}, II, 587,\textit{a} (ex M), \Ln{5}de Luna sola.

\LEnt \AR{مَكْثٌ} \Gr{μονή, μονῆς ἥμισυ}, \textit{mora} et \textit{dimidia mora} in eclipsibus, \AR{١٤٧} sqq.

\LEnt \AR{اِمْتِلَاءٌ} \Gr{τὸ πανσέληνον}, \textit{oppositio} Lunae cum Sole, \AR{١١٦}\textsubscript{16}, \AR{١٥٧}\textsubscript{9}, \AR{١٨١}\textsubscript{ult.}; \Name{Ḥabash}, f. 113,v.; \Name{Barhebraei} \textit{Astron. Syr.}, 81 text., 69 vers.; \Name{at-Tahānawī}, ed. Sprenger, 1313 (\AR{واما الامتلاء عند المنجمين عبارة عن الاستقبال}). Sed longe frequentius \AR{استقبال} adhibet.

\LEnt \Ln{10}\AR{المَلَكِيُّ} \Gr{ὁ Βασιλίσκος}, \textit{Regulus}, \Gr{α} \textit{Leonis}, \AR{٢٥٨}. V. exempla collecta II, 280, quibus haec addantur: \Name{al-Bīrūnī}, \textit{Chron.}, 343, l. 14 text., 345 vers., \AR{ويسمّون الجنوبيّ منها قلب الاسد ]و[الملكيَّ} (\Name{Sachau} \AR{المَلِكِيّ} recepit, vertitque: « Heart of the Royal Lion »); ibid., 354 text., \AR{الذي على القَلْب ويقال له الملكيّ}.

\LEnt \AR{مَيْلٌ} vel \AR{مَيْل ... عن فلك معدِّل النهار} \Gr{λόξωσις}, \textit{declinatio} Solis aut puncti cuiuslibet eclipticae, \Ln{15}\AR{١٨} ac persaepe (sed de declinatione astrorum extra eclipticam nunquam dicitur); \AR{مَيْلُ فلك البروج} (\AR{١٧} ac persaepe), \AR{المَيْلُ كُلُّهُ} (\AR{٢٠} ac saepissime), \textit{obliquitas eclipticae}\PrNote{1}{353}{Aliis \AR{الميْل الكُلّيّ}. E contrario \AR{الميل الجُزْئِيّ} est \textit{declinatio} singulorum punctorum eclipticae; v. \Name{al-Aghzāwī}, p. 21 et \Name{al-Fishtālī}, \textit{Sharḥ al-Māridīnī fī ’r-rub‘} (in margine prioris) p. 15. }. — \AR{مَيْلٌ} \textit{declinatio secunda}, \AR{٤٧}\textsubscript{15}, \AR{٥٦}\textsubscript{paen.}; \textit{inclinatio quaelibet}, \AR{١١٥} quater. — \AR{مَيْل الفلك المائل} \Gr{ἔγκλι}- \Gr{σις τοῦ ἐγκεκλιμένου}, \textit{inclinatio obliqui} seu \textit{deflectentis} ad planum eclipticae \AR{٩٥}\textsubscript{9}. — \AR{مَيْل فلك التدوير} \Gr{ἔγκλισις τοῦ ἐπικύκλου}, \textit{inclinatio} vel \textit{declinatio} diametri 0°–180° epicycli planetarum\Ln{20} inferiorum ad planum deferentis, \AR{١٧٤}\textsubscript{17}, \AR{١٧٥}\textsubscript{3} et II, 141. — \AR{الارتفاع الذي لا مَيْلَ لسَمْته} \textit{altitudo in primo verticali}, i. e. in circulo verticali per puncta E et W horizontis transeunti, \AR{٣٦}\textsubscript{14, 21}, \AR{٣٨}\textsubscript{3, 21}, \AR{٢٠٥}\textsubscript{16} (cfr. \AR{٣٧}\textsubscript{20}). — \AR{خَطّ مَائِلٌ عن خَطّ الٱسْتِوَاء} \Gr{παράλληλος}, \textit{linea} \textit{parallela lineae aequatoriali}, i. e. ab aequatore deflectens in boream aut austrum, \AR{٢١}–\AR{٢٥}. — \AR{فَلَكٌ مَائِلٌ عن فلك مُعَدِّل النهار} \Gr{παράλληλος}, \textit{circulus caelestis parallelus aequatori} \Ln{25}\textit{caelesti}, in boream (\AR{الى جهة الشمال}) vel austrum, \AR{٢١}–\AR{٢٥}, \AR{١٧٩}\textsubscript{9}.

\LEnt \AR{النَّثْرَةُ} octava statio lunaris, complectens \Gr{ε} \textit{Cancri}, \AR{١٨٩}\textsubscript{1}.

\LEnt \AR{نجم} — \AR{أَصْحَابُ النُّجُومِ} \textit{astronomi} (non astrologi), \AR{١٣}\textsubscript{9}. \textit{Astrologi} sunt \AR{اصحاب الطِّلْسَمَات}. — \AR{عِلْمُ صِنَاعَة النجوم} \textit{astronomia} (non astrologia), \AR{٦}\textsubscript{14}, \AR{٧}\textsubscript{13}. Item \textit{az-Zīǵ al-ma’mūnī al-mumtaḥan}, cod. Escur. 927 (= Casiri nr. 922), f. 2,v.: \AR{اما بعد فانّا وجدنا اهل صناعة النجوم من الاوائل وضعوا زيجات مختلفة}\Ln{30} « invenimus astronomos veteres condidisse tabulas caelestes inter se discrepantes ». \textit{Astrologia} appellabatur \AR{صناعَة أحْكام النجوم}, ut patet e titulis librorum \Name{al-Qabīṣī} et \Name{Kūshiyār ibn Labbān}, \AR{المُدْخَلُ الى صناعة احكام النجوم}. Cfr. \Name{al-Bīrūnī}, \textit{Chron.}, p. 78 ult. text., \AR{اصحاب احكام النجوم} \textit{astrologi}. — \AR{مُنَجِّمٌ} \textit{astronomus}, \AR{١٢٤}\textsubscript{7} (de Theone Alexandrino).

\LEnt \Ln{35}\AR{نُزُولٌ} Solis introitus in (\AR{ه}) signa zodiaci, v. hoc t. II addit. ad I, 222.

\LEnt \AR{نَسَبَ} i, \textit{rationem mathematicam} quantitatis (\AR{ه}) ad (\AR{الى}) alteram \textit{statuere}, \AR{١٢١}\textsubscript{5} \AR{فما كان فاعرف مقداره وٱنْسِبْهُ الى ستّين} « et eius rationem ad 60 deprehende ». Hinc, apud alios mathematicos,\Nal{354} \textit{numerum minorem} per (\AR{من}) maiorem \textit{dividere}, locis spuriis \AR{٢٢٥}\textsubscript{6, 11}; v. I, 326-327 et \textsc{lxxx}. I. q. \AR{سَمَّى} Arabum occidentalium, v. \AR{سمو}. — \AR{نِسْبَةٌ} pl. \AR{نِسَبٌ} \textit{a}) \Gr{λόγος}, \textit{ratio} \textit{mathematica} quantitatis ad (\AR{الى}) alteram, \AR{٣٨} ac saepissime. \AR{نِسبَة قائمة} si, divisione facta, quotiens est numerus integer; \AR{١٩٤}\textsubscript{6-7}: numerus 12 non habet \AR{شيْءٌ يعُدّها مما له منها جزء صحيح اعني نسبة قائمة الّا الستّة مرّتين والاربعة ثلث مرّات ...}\Ln{5}. \textit{b}) \textit{divisio numeri minoris}, per maiorem, locis spuriis \AR{٢٢٥}\textsubscript{6, 11}; \RtoL{\Wd{HE}{קֶצֶב}} et \RtoL{\Wd{HE}{עֵרֶךְ}} Iudaeorum, v. I, 326-327 et \textsc{lxxx}. — \AR{مُنَاسِبٌ} \textit{proportionalis} ad (\AR{ل}), \AR{٣٨}\textsubscript{6}. — \AR{مُتَنَاسِبُ الأَضْلَاع} triangulum \textit{habens notas laterum proportiones}, \AR{٨٠}\textsubscript{12}. — \AR{كُسُورٌ مُنْتَسِبَةٌ} \textit{fractiones relativae}, v. I, 327, n.

\LEnt \AR{نسر} — \AR{النَّسْرُ الطَّائِرُ} \textit{a}) \Gr{ὁ Ἀετός}, constellatio \textit{Aquilae}, \AR{٢٥٢}. \textit{b}) \textit{Althair}, \Gr{α} \textit{Aquilae}, \AR{٢٥٢}, \AR{٢٧٧}. — \Ln{10}\AR{النَّسْرُ الوَاقِعُ} \textit{a}) \Gr{ἡ Λύρα}, constellatio \textit{Lyrae}, \AR{٢٤٨}. \textit{b}) \Gr{ἡ Λύρα}, \textit{Wega}, \Gr{α} \textit{Lyrae}, \AR{٢٤٨}, \AR{٢٧٥}.

\LEnt \AR{نصف} — \AR{خَطُّ نِصْفِ النَّهَار} \textit{linea meridiana}, \AR{٣٤}–\AR{٣٥} et II, 237. — \AR{وَقْت انتصاف اللَّيْلِ} \textit{tempus} \textit{mediae noctis}, \AR{٣٧}\textsubscript{4}. — \AR{وقت انتصاف النهار} \textit{tempus meridiei}, \AR{٧}\textsubscript{16}, \AR{٢١} ter, \AR{٢٣} pluries, etc. — \AR{الوَتَرُ المُنَصَّفُ} v. \AR{وتر}.

\LEnt \AR{النَّصْلُ} \Gr{ὁ Οἰστός}, constellatio \textit{Sagittae}, \AR{٢٥٢}. Hoc sensu nomen mihi aliunde ignotum.

\LEnt \Ln{15}\AR{نطق} — \AR{نِطَاقُ البُرُوجِ} et \AR{مِنْطَقَةُ ٱلبُرُوجِ} \Gr{ὁ ζωδιακός}, \textit{zodiacus}, ipsaque \textit{ecliptica}, saepe; cfr. \Name{Dozy}, II, 684,\textit{b} (\AR{منطقة}).

\LEnt \AR{نَظَرَ} u, c. \AR{الى}, \Gr{βλέπειν}, \textit{intueri} (de planeta in applicationibus seu aspectibus), \AR{١٩٥}\textsubscript{14}; apud alios Graecos \Gr{ὁρᾶν, ὁρᾶσϑαι, ἐπιβλέπειν, ϑεωρεῖν}. Loco al-Maqqarī (I, 216, l. 21) quem \Name{Dozy}, I, 686,\textit{b} adducit, \AR{النَّظَر} non « astrologia » sed \textit{aspectus} est planetae. — \AR{نَظِيرٌ} et \AR{نَظِيرَةٌ} \textit{punctum} circuli \textit{diametraliter\Ln{20} alteri oppositum}, \AR{٣٩}\textsubscript{12}, \AR{٤١} ult., \AR{٤٣}\textsubscript{3}, \AR{٥٠}\textsubscript{7, 11}, \AR{٥١}\textsubscript{10, 12}, \AR{١٠٨}\textsubscript{22}, \AR{١١٠}\textsubscript{8}, \AR{١١١} pluries, \AR{١٣١}\textsubscript{6}, \AR{٢٠٢}\textsubscript{15}. Pluralis \AR{نَظَائِرُ} apud \Name{Ḥabash}, f. 102,v., \Name{Oloug Beg}, 145 et 147 text. — \AR{اختلاف المنظر} v. \AR{اختلاف}.

\LEnt \AR{النَّعَائِمُ} vigesima statio lunaris, Caeli spatium inter \Gr{σ, φ, τ, ζ} \textit{Sagittarii} et \Gr{γ, δ, ε, η} eiusdem, \AR{١٨٩}\textsubscript{5}.

\LEnt \AR{نقر} — \AR{مِنْقَارُ الدَّجَاجَةِ} \Gr{β} \textit{Cygni}, \AR{٢٧٦}.

\LEnt \Ln{25}\AR{نكب} — \AR{مَنْكِبُ الجَوْزَاء} \Gr{α} \textit{Orionis}, \AR{٢٦٧}, \AR{٢٧٥}. — \AR{مَنْكِبُ الفَرَس} \Gr{β} \textit{Pegasi}, \AR{٢٥٣}, \AR{٢٧٧}.

\LEnt \AR{النَّهْرُ} \Gr{ὁ Ποταμός}, constellatio \textit{Eridani}, \AR{٢٦٧}, \AR{٢٧٥}.

\LEnt \AR{اِنْتِهَاءٌ} pl. \AR{اِنْتِهَاءاتٌ} \Gr{ἄφεσις}\PrNote{1}{354}{\textit{Directionem} et \textit{profectionem} Graeci eodem nomine vocant; \Gr{ἄφεσις} igitur est « directio » in \textit{Tetrab.}, III, 10 (Francof., III, 15), « profectio » in ultimo capite IV, 9 (Francof., IV, 11). Ambos sensus habet \Gr{ἄφεσις} apud \Name{Vettium Valentem}, ut e multis locis passim a Salmasio (\textit{De annis climactericis}) laudatis patet. In \textit{Centiloquio} Pseudo-Ptolemaei, prop. 25, 77, 88, \Gr{ὁ περίπατος} « directionem » designat; prop. 55 et 66 « profectionem ».}, \textit{profectio} astrologica, \textit{alynthie}\PrNote{2}{354}{Ita in versionibus Commentarii \Name{‘Ali ibn} \Name{Riḍwān} (Haly Heben Rodan) in \textit{Tetrabiblum} (ed. Venet., 1519, f. 93,v., 94,r. pluries) et Commentarii \Name{Ibn ad-Dāyah} in \textit{Centiloquium}. — Perperam Sédillot in vers. \Name{Oloug Beg} « termes », et Sachau in vers. \Name{al-Bīrūnī}, \textit{Chron.}, 265, l. 35 (= text. 270, l. 15) « Terminationes ».}, v. I, 325. Vox ab Albatenio non usurpata.

\LEnt \AR{نَوْءٌ} pl. \AR{أَنْوَاءٌ} \textit{occasus cosmicus} (non heliacus) \textit{stationis lunaris} (et ortus cosmicus stationis diametraliter\Ln{30} oppositae), v. I, 297, n. 1\PrNote{3}{354}{Et \Name{Ginzel}, \textit{Handbuch d. mathem. u.} \textit{techn. Chronol.}, Leipzig 1906, t. I, p. 247 n. }. Definitio Abū Ḥanīfah apud \Name{Ibn Sīdah}, \textit{al-Mukhaṣṣaṣ}, Būlāq 1316-20, t. IX, 13: \AR{ونَوْءه اوّل سقوط يُدرِكه في الأُفُق بالغداة قبل انمِحاق الكواكب بضوء الصبح}. Item \textit{Le calendrier de Cordoue ... et ancienne trad. latine publié} \Nal{355}\textit{par R. Dozy}, Leyde 1873, p. 4: \AR{ومعنى النوء سقوط احد المنازل في المغرب مع الفجر فيقال نَاءَ ذلك النجم للغروب اي مال} « et intentio quidem \textit{anou} est casus unius mansionum in occidente cum crepusculo. Dicitur ergo \textit{ne} illa stella, scilicet declinat ad occidentem ».

\LEnt \AR{]نُورٌ[} pl. \AR{أَنْوَارٌ} \textit{lumen} siderum in applicationibus, v. \AR{قوّة}. — \AR{نَيِّرٌ} et \AR{مُنِيرٌ} \Gr{λαμπρός}, \textit{lucida}, \textit{splendens} stella, saepe in Catalogo fixarum, \AR{\Ln{5} ٢٤٥}–\AR{٢٧٤}. — \AR{النَّيِّرَانِ} \Gr{τὰ φῶτα}, \textit{luminaria}, i. e. \textit{Sol} \textit{et Luna}, \AR{٧}\textsubscript{6}, \AR{٨٧}\textsubscript{3} etc. Cfr. \Name{Friedlaender}, 112,\textit{b}. — \AR{النيّر من الشُّجَاع} \textit{Alphard}, \Gr{α} \textit{Hydrae}, \AR{٢٧٩}. — \AR{مُنِيرُ الفَكَّةِ} \Gr{α} \textit{Coronae borealis}, \AR{٢٧٦}. — \AR{إِنَارَةٌ} \Gr{λαμπήνη}, \textit{alchinara}, \textit{carpentum}, apud astrologos est condicio planetae qui duas aut plures ex quatuor dignitatibus (quae Ptolemaeo sunt domicilium, triplicitas, exaltatio, terminus) assecutus est, v. t. I, p. \textsc{xxi}, \Ln{10}n. 4; breviter \Name{Bouché–Leclercq}, \textit{Astrol. grecque}, 244.

\LEnt \AR{نَيْزَكٌ} pl. \AR{نَيَازِكُ} \Gr{οἱ διάττοντες} (Centiloquii), \textit{acontia}, \textit{stella cadens}, in vetere \textit{Centiloquii} versione (nr. 98 et 99); v. hoc II tomo p. \textsc{xiii}, l. 8, et \Name{Ahlwardt}, \textit{Verzeichn. Berlin}, V, 273,\textit{b}, l. 15 ubi pro \AR{المنازل} restituendum \AR{النيازك}; \Name{Belot}, \textit{Vocabulaire arabe-français}, 6\textsuperscript{e} éd., 1899 (« \textit{au plur.} {✜} étoiles filantes »); ac scriptum S. \Name{Ronzevalle} cui titulus \AR{النيازك} \Ln{15}(in \textit{al-Mashriq}, I, 1898, 49-55). — Addito \AR{بذنب}, vox \textit{cometem} designat apud \Name{‘Īsà} b. \Name{al-Muṭahhar}, \textit{Rawḥ ar-rūḥ} (ms.) sub mense sha‘bān anni 985: \AR{ظهر نجم من المغرب من النيازك واقام اياما يسيرة يسير سيرا ظاهرا}; cfr. \Name{Dozy}, II, 659,\textit{b} (« comète »). — Apud Syros \RtoL{\Wd{SY}{ܢܰܝܙܟܳܐ}}, quod vix bene lexicon Brockelmann \textit{cometem} vertit\PrNote{1}{355}{Sed J. \Name{Brun}, \textit{Dict. syr.-lat.} (1895), p. 349: « meteorum (\textit{gall.} étoile filante, bolide) »; \Name{Payne-Smith}, col. 2360.}; certissime \Name{Barhebraei} \textit{Astron. Syr.}, p. 14, l. 21, \textit{acontias} designat nomine \RtoL{\Wd{SY}{ܢܝ̈ܙܟܐ} \Wd{SY}{ܢܰܒܪܶ̈ܫܬܳܢܳܝܶܐ}} « hastae \Ln{20}igneae ». An Pehlevicum \textit{nēzak} acontiam quoque significasset ignoratur.

\LEnt \AR{هَبَطَ} u, n. act. \AR{هُبُوطٌ}, \Gr{καταβαίνειν} (apud Theonem Alexandrinum) \textit{descendere}. Sol dicitur de borea descendere, cum longitudinem a 90° ad 180° habeat\PrNote{2}{355}{Cfr. \Name{al-Mas‘ūdī}, \textit{Prairies}, III, 402: die XVIII Iunii \AR{منه رجوع الشمس هابطة من الشمال}. }; ad austrum descendere, cum a 180° ad 270°, \AR{١٩}\textsubscript{14-15}. Luna est \AR{هابط من الشمال} si a nodo boreali 90°–180° distat; \AR{هابط في الجنوب} si 180°–270; \AR{١١٤}\textsubscript{2-5}. Planeta \AR{هابط} dicitur, cuius latitudo sit borealis et decrescens\Ln{25} aut australis et crescens, \AR{١٧٦}\textsubscript{1-2} (de tribus superioribus cfr. \AR{١٧٦}\textsubscript{4-7}). — \AR{مَرَاتِبُ الصعود والهبوط} \textit{ordines ascensus et descensus} Solis, \AR{١٩}\textsubscript{18-21} et II, 58.

\LEnt \AR{الهَقْعَةُ} quinta statio lunaris complectens \Gr{λ} \textit{Orionis} (nebulosam tribus parvis proximisque stellis compositam, qua re \Name{Ideler} \Gr{λ, φ}′, \Gr{φ}″), \AR{١٨٨}\textsubscript{22}.

\LEnt \AR{الهَنْعَةُ} sexta statio lunaris complectens \Gr{γ, ξ} \textit{Geminorum}, \AR{١٨٨}\textsubscript{22}.

\LEnt \Ln{30}\AR{هَيْلَاجٌ} pl. \AR{هَيْلَاجَاتٌ} \Gr{ἀφέτης}, \textit{significator}, \textit{apheta}, \textit{alhyleg}, \textit{alhylech}, \textit{hilegium}, locis spuriis \AR{٢٠٣}\textsubscript{3} et \AR{٢٢٤}\textsubscript{11}; cfr. \AR{دليل}. Versio \textit{Tetrabibli} a Ḥunayn ibn Isḥāq facta et a Thābit revisa, semper \AR{هيلاج} adhibet. Ex Persico \AR{هَيْلِجْ} « dominus aedis, dominus domus », quasi esset apheta dominus loci aphetici. Haud recte \AR{هيلاج} astrologorum a \Name{Sachau} redditur « mater familias »; nam locus \Name{al-Bīrūnī}, \textit{Chron.}, p. 79, l. 1 text. (= 90 ult., vers.): \AR{ان يكون الشمس فيها هيلاجًا وكَدْخُداهًا اعني في بيتها او شرفها}\Ln{35} ita vertendus: « Cum Sol simul fuerit apheta et \Gr{οἰκοδεσπότης}, scilicet in loco aphetico suo nativitatis domicilium etiam astrologicum aut exaltationem habuerit ». Est enim \Gr{οἰκοδεσπότης τῆς γενέσεως} vel \textit{kadkhudāh} (unde nostrates\Nal{356} \textit{alchochoden} fecerunt) planeta qui in loco aphetico nativitatis plurimas habeat dignitates (domicilium, terminum, exaltationem, decanum, dominium triplicitatis); interdum igitur ipse apheta est \Gr{οἰκοδεσπότης}.

\LEnt \AR{وَتَدٌ} pl. \AR{أَوْتَادٌ} « paxillus », \Gr{κέντρον}\PrNote{1}{356}{I. e. « cuspis, aculeus; cardo ».}, \Gr{κέντρωσις}, \textit{angulus}, \textit{cardo geniturae}, \AR{١٩٣}\textsubscript{16}, \AR{١٩٦}\textsubscript{15}, \AR{١٩٨}–\AR{٢٠٣}. \Ln{5}Sunt quatuor puncta quibus ecliptica a circulo horizontis et a circulo meridiano secatur; i. e. ascendens, medium Caelum (seu initium X\textsuperscript{ae} domus), occidens (seu initium VII\textsuperscript{ae} domns), imum Caelum (initium IV\textsuperscript{ae}). Ita astronomi et astrologi omnes\PrNote{2}{356}{Cfr. \Name{Alchabitium}, edit. Venetae 1485, f. \textit{bb} 2,r. (diff. 1, cap. 19): « Et ascendens et quarta et septima et decima dicuntur \textit{alamed} [leg. \textit{alauted}] id est quos nos angulos vocamus ut pulchrius sonet ». — \Name{Dozy}, II, 778,\textit{a} et \Name{Friedlaender}, 114,\textit{a} emendatione indigent.}. Ergo: \AR{وتد وسط السماء} \Gr{τὸ μεσουράνημα}, \textit{medium Caelum}, intersectio eclipticae et meridiani superioris, \AR{١١٠}\textsubscript{8}; \AR{وتد الطالع} \Gr{τὸ ἀνατολικὸν κέντρον}, \textit{ascendens}, \AR{وتد الغارب} \Gr{τὸ δυτικὸν κέντρον}, \textit{occidens}, \Ln{10}\AR{وتد الارض} \Gr{τὸ ὑπόγειον μεσουράνημα}, \textit{imum Caelum}, intersectio eclipticae et meridiani inferioris, \AR{١٩٨} seqq. — Apud Ibn ‘Ezrā \RtoL{\Wd{HE}{יָתֵד}}.

\LEnt \AR{وتر} — II, \Gr{ὑποτείνειν}, \textit{subtendere} arcum vel angulum, \AR{٦٦}\textsubscript{16}, \AR{٦٩}\textsubscript{10}, \AR{٧١}\textsubscript{12, 20}, \AR{٧٢}\textsubscript{5}, \AR{٨٨}–\AR{٨٩} pluries, \AR{١٨٢}–\AR{١٨٦}, \AR{٢٠٦}\textsubscript{21}. — \AR{وَتَرٌ} pl. \AR{أَوْتَارٌ} \Gr{ἡ ἐν τῷ κύκλῳ εὐϑεία}, \textit{chorda} geometrica, \AR{١٣}–\AR{١٧}; i. q. \AR{وتر تَامّ}, \AR{٥٩}–\AR{٦٠}. — \AR{وَتَرٌ مُنَصَّفٌ} \textit{sinus} trigonometricus \AR{١٥}, brevitatis causa postea semper \AR{وتر} solummodo vocatus. \Ln{15}Reliqui mathematici \AR{جَيْب} adhibent. — \AR{وَتَرٌ رَاجِعٌ} \textit{sinus versus}, \AR{١٦}, \AR{٤٥}\textsubscript{2, 5}; reliquis mathematicis \AR{جَيْب راجع}. — \AR{وتر ما يبْقَى لتَمَام ... الى تسعين} \textit{cosinus}, persaepe; reliquis ... \AR{جيب}.

\LEnt \AR{وَجْهٌ} \textit{operandi ratio}; \AR{١١}\textsubscript{15} \AR{فانَّ الوجه في ذلك أن يُبْسَط ...}; \AR{٧٢}\textsubscript{19} \AR{ووجه العَمَل}; \AR{١١٣}\textsubscript{22} \AR{فاذا عرفتَ عرض القمر بأيّ الوجهَيْن كان} (alibi \AR{الجهتين}); \AR{٣٧}\textsubscript{6}. — \AR{وَجْهٌ} pl. \AR{وُجُوهٌ} \Gr{δεκανός} seu \Gr{πρόσωπον} (ignota Ptolemaeo), \textit{decanus}, \textit{facies} astrologica, in tab. spuria \AR{٢٤٤} bis; cfr. II, 310–312. \Name{Dozy}, \Ln{20}II, 785,\textit{b} (ex Prol.). — \AR{جِهَةٌ} \textit{plaga Caeli}, respectu aequatoris caelestis si de declinationibus agitur, \AR{١٩}\textsubscript{17}, \AR{٣٣}\textsubscript{23}, \AR{٣٤}\textsubscript{3, 5, 9}, \AR{٥٤}\textsubscript{12} ..... \AR{٢٧٥}–\AR{٢٨٠}; respectu eclipticae si de latitudinibus corporum caelestium est sermo, \AR{٤٧}\textsubscript{15}, \AR{١١٣}\textsubscript{13}, \AR{١٨٨}\textsubscript{12, 19} ..... \AR{٢٤٥}–\AR{٢٧٤}; cfr. I, 283, n. 1. — \AR{جِهَاتُ الأُفُق} quatuor \textit{horizontis plagae} seu \textit{cardines}, intersectiones horizontis cum circulo aequinoctiali et cum meridiano, \AR{٣٥}\textsubscript{10} (ubi definitio) ..... \AR{١٣٤}\textsubscript{20}. — \AR{الى الجِهَة المُتَقَدِّمَة} \Ln{25}(\AR{من فلك البروج}) \Gr{εἰς τὰ προηγούμενα τῶν ζωδίων}, \textit{in antecedentia}, \textit{contra ordinem} vel \textit{successionem signorum}, \textit{ab ortu in occasum}\PrNote{3}{356}{I. q. \AR{الى خِلَاف تَوَالي البروج}. }, \AR{٦٧}\textsubscript{13}, \AR{٦٨}\textsubscript{5, 18}, \AR{٩٧}\textsubscript{16}, \AR{١٧٦}\textsubscript{8}, \AR{١٩٥}\textsubscript{11, 18} etc. — \AR{الى الجِهة التَّالِيَة} \Gr{εἰς τὰ ἑπόμενα τῶν ζωδίων}, \textit{in consequentia}, \textit{iuxta successionem signorum}, \textit{ab occasu ad ortum}, v. \AR{تلو}. — \AR{مُوَاجَهَةٌ} \Gr{ἰδιοπροσωπία}, \textit{visio faciei ad faciem}, \textit{almugea}, v. t. I, p. \textsc{xxi}, n. 4 ex versione \textit{Tetrabibli}. Planeta \Gr{ἰδιοπροσωπεῖ} cum eundem \Ln{30}aspectum ad Solem aut Lunam servat quem habet domicilium eius ad eorum domicilia. Cfr. \Name{Bouché–Leclercq}, \textit{Astrol. grecque}, 242-43.

\LEnt \AR{وَرَابٌ} (ignota Albatenio vox) \Gr{λόξωσις}, \textit{obliquatio} vel \textit{reflexio} planetarum inferiorum (II, 250), v. \AR{انحراف} et \AR{التواء}.

\LEnt \AR{ورى} (pro \AR{رأى}) — \AR{المُورِي} \textit{stilus}, \textit{ostensor}, \textit{index} in instrumentis astronomicis, \textit{almuri}, \AR{٣٥}\textsubscript{16}, \Ln{35}\AR{٣٦} quater, \AR{٢٠٤} ter, \AR{٢٠٥} quater, \AR{٢٠٦}\textsubscript{2, 3}, \AR{٢٠٨}\textsubscript{12, 19}, \AR{٢١٣} pluries, \AR{٢١٤}\textsubscript{3, 17}. Ambas formas \AR{المري} et \AR{الموري} memorat ‘Alī an-Nabtītī apud \Name{Dorn}, \textit{Drei Instr.}, 8, n. 3.

\LEnt \Nal{357}\AR{مَوْزُونٌ} superficies \textit{perpendiculo aequata}, \textit{perfecte horizontalis} aut \textit{verticalis}; \AR{٣٤}\textsubscript{18} \AR{موضع ... موزون السطح} « locus cuius superficies horizontalis, non inclinata »; \AR{١٣٧}\textsubscript{3} \AR{ليكُنْ سطحُهُ مستويًا موزونًا بالشاقول} « sit eius superficies plana, perpendiculo aequata »; \AR{٢٠٥}\textsubscript{19} \AR{بعد ان يكون وجهه موزونًا بالشاقول}; \AR{٢١٧}\textsubscript{12} \AR{ويكون وجه سطح المِسْطَرة قائمًا على خطّ نصف النهار موزونًا عليه} \Ln{5}« sitque superficies regulae perpendicularis ad lineam meridianam et perfecte verticalis ». Cfr. \Name{Dozy}, II, 800,\textit{a}: \AR{وَزَنَ} « \textit{librare terram, aquam, prendre le niveau de la terre, de} \textit{l’eau, mesurer au niveau, niveler} » (ex Edr. et Auw.).

\LEnt \AR{وسط} — V, n. act. \AR{تَوَسُّطٌ}, \textit{in medio rei esse}; ergo \AR{تَوَسَّطَ السَّمَاءَ} \Gr{μεσουρανεῖν}, \textit{Caelum mediare}, \textit{culminare, per meridianum transire}; \AR{تَوَسُّطُ الكوكب السَّمَاءَ} \textit{sideris culminatio}, \textit{sideris} \Ln{10}\textit{transitus per meridianum}; \AR{الاجزاء التي تتوسّط السماء مع الكوكب} \textit{punctum eclipticae eodem} \textit{tempore quo stella per meridianum transiens}; persaepe. — \AR{وَسَطٌ} pl. \AR{أَوْسَاطٌ} \Gr{μέση πάροδος}, \Gr{μέση κίνησις}, \textit{a}) \textit{motus medius} longitudinis, i. q. \AR{الحركة الوُسْطَى} vel \AR{المسير الاوسط}, \AR{٦٤}\textsubscript{8} (ubi definitur) ac persaepe; item II, 25, 26, 31, 32, 73, 74, 75, 76, 77, 86, 87, 103. \textit{b}) \textit{longitudo} \textit{media}, i. q. \AR{الموضع الاوسط}, \AR{٧٨}\textsubscript{14}, \AR{١١٢} pluries, \AR{١٧١}–\AR{١٧٢} et II, 24, 29–30, 72, 84, 85, 102. — \AR{وَسَطُ السَّمَاءِ}\Ln{15} \Gr{τὸ μεσουράνημα}, \textit{medium Caelum}, intersectio eclipticae et meridiani superioris, saepissime; ergo: \AR{دَائِرَةُ وسط السماء} et \AR{خطّ وسط السماء} \Gr{ὁ μεσημβρινός}, \textit{meridianus} caelestis et terrestris, \AR{١٨}\textsubscript{1}, \AR{٢٢}\textsubscript{15, 16}, \AR{٣٥}\textsubscript{10, 15} etc.; \AR{الارتفاع في وسط السماء} \textit{altitudo meridiana}, \AR{٣٧}\textsubscript{7, 8} etc.; \AR{البُعْد عن خطّ وسط السماء} \textit{angulus horarius}, \AR{٤٥}\textsubscript{13}, \AR{٥٣}\textsubscript{7}; \AR{المَمَرُّ في وسط السماء} \textit{transitus per meridianum, culminatio}, \AR{٧٤}\textsubscript{15}; \AR{وسط سماء التشريق} v. \AR{تشريق}; \AR{وسط السماء الجَنُوبيُّ}\Ln{20} \Gr{μεσημβρινὸν μεσουράνημα}, cum stella superne culminat consistente Sole in meridiano superiore aut inferiore, \AR{١٨٠}\textsubscript{6}; \AR{وسط السماء العَشَوِيُّ} \Gr{ὀψινὸν μεσουράνημα}, cum, occidente Sole, stella meridianum superiorem aut inferiorem occupat, \AR{١٨٠}\textsubscript{16}. — \AR{وَسَطُ الثُّرَيَّا} \Gr{η} \textit{Tauri}, \AR{٢٧٧}. — \AR{وَسَطُ الكُسُوفِ} \Gr{μέσος χρόνος τῆς ἐκλείψεως}, \textit{medium eclipsis}, \AR{١٤٧}\textsubscript{19} etc. — \AR{أَوْسَطُ} \Gr{μέσος}, \textit{medius}, de longitudine aut motu aut syzygia ita supputati ac si motus caelestes essent \Ln{25}aequabiles; oppos. \AR{حَقِّيٌّ} \Gr{ἀκριβής}, verus.

\LEnt \AR{وسع} — \AR{سَعَةُ المَشْرقِ} \Gr{ἡ τοῦ ὁρίζοντος περιφέρεια ὑπό τε τοῦ ἰσημερινοῦ καὶ τοῦ λοξοῦ κύκλου}, \textit{amplitudo ortiva}, arcus horizontis inter punctum E et punctum eclipticae in horizonte ascendens, \AR{٣٤}\textsubscript{2, 4}.

\LEnt \AR{وصل} — VIII, \Gr{συνάπτειν}, \textit{applicavit se} alteri (\AR{ب}) planeta, alteri consociatus est per aliquem \Ln{30}aspectuum (trinum, sextilem, quadraturam, oppositionem) aut per coniunctionem\PrNote{1}{357}{Cfr. \Name{Bouché-Leclercq}, \textit{Astrol. grecque}, p. 246: « Ils [astrologi] ont remplacé la règle de sens commun, en vertu de laquelle la rencontre des planètes doit être réelle (\Gr{κατὰ συμπαρουσίαν} ou \Gr{σω}- \Gr{ματικῶς}), par cette autre règle astrologique que l’aspect (\Gr{σχῆμα}) vaut ou vaut presque la présence réelle. Par conséquent, toute planète peut être remplacée, par toute relation entre astres,... par le ‘ rayon ’ qu’elles lancent suivant un des aspects polygonaux ». }, \AR{١٩٥}\textsubscript{2, 3}, \AR{١٩٦}\textsubscript{10}. \AR{اِتِّصَالٌ} pl. \AR{اِتِّصَالَاتٌ} \Gr{συναφή}, \textit{applicatio}, \textit{alictisal}, consociatio planetarum (aut Solis aut Lunae) cum aliis per aliquem aspectum aut per coniunctionem, \AR{١٩٤} seqq. — \AR{الٱتِّصَالَاتُ} \Gr{αἱ} \Gr{συζυγίαι}, \textit{syzygiae}, coniunctiones et oppositiones Solis cum Luna, \AR{٧}\textsubscript{6}; plerumque \AR{الاجتمَاعات والاستقبالات}.

\LEnt \Ln{35}\AR{وضع} — \AR{مَوْضِعُ كوكب من فلك البروج} vel brevius \AR{مَوْضِعٌ} pl. \AR{مَوَاضِعُ} \Gr{κατὰ μῆκος ἐποχή, ἡ ἐποχή}, \textit{longitudo} astri, \AR{\Nal{358} ٣}\textsubscript{18}, \AR{٤}\textsubscript{10, 11}, \AR{٥}\textsubscript{3}, \AR{٧}\textsubscript{14} ac saepissime. Locus \AR{٣}\textsubscript{18} (\AR{وما يظهَر معه من مواضع بُعْدها الابعد من اجزاء البروج}), vers. I, 3 (et n. 1) ac titulo I, 43, ita vertendus: « et longitudines apogei Solis quae simul cum ea [inaequalitate motus solaris] eruuntur ». Item \AR{٦٤}\textsubscript{18-19} (\AR{وما يظهر مع ذلك من موضع نقطة بعدها الابعد عن مركز الارض في فلك البروج}), vers. I, 43, \Ln{5}l. 9–10: « et qualis sit longitudo apogei Solis simul cum hac [inaequalitate motus] deprehendenda ».

\LEnt \AR{وقع} — II, \textit{inscriptione} seu \textit{titulo} tabulam (\AR{على}) \textit{instruere}; \AR{١٠٧}\textsubscript{12} \AR{الجَدْوَل الأوّل ... الموقَّع عليه تعديل الشمس}; \AR{١١٣}\textsubscript{19} \AR{الجدول الموقَّع عليه عرض القمر}; \AR{١٢٠}\textsubscript{5} \AR{الموقّع عليهما فلك التدوير}; \AR{٢٢٠}\textsubscript{10} \AR{الموقّع عليه اوّل المحرّم}. Cfr. \AR{٩٣}\textsubscript{16} \AR{وسنُصَوِّر الشكل ونُوَقِّع فيه عشر دواير للقمر}. Item \Name{Ḥabash}, f. 17,v., \Ln{10}l. 4 \AR{الجدول} \AR{راس} \AR{على} (sic) \AR{موقع} \AR{نجده} \AR{ما} \AR{حسب}; f. 27,v., l. 4 a f. \AR{موقع على راس الجدول}; f. 77,r., paen. \AR{الجدول الموقع عليه مدخل الشمس رؤوس البروج}. — \AR{تَوْقِيعٌ} \textit{inscriptio} tabulae vel columnae, \AR{١٢٦}\textsubscript{7}, \AR{١٧٢}\textsubscript{8, 9}, \AR{٢١٩}\textsubscript{20}, \AR{٢٢١}\textsubscript{3}.

\LEnt \AR{مَوْلِدٌ} pl. \AR{مَوَالِيدُ}\PrNote{1}{358}{Ut \AR{مراسيل} ex \AR{مُرْسَل} et \AR{مناكير} ex \AR{مُنْكَر}.
\LRule} \Gr{γένεσις}, \textit{genitura}, \textit{nativitas}, \AR{٦١}\textsubscript{2}, \AR{١٩٢}\textsubscript{12, 15, 16}, \AR{١٩٦}\textsubscript{17}, \AR{٢٠٣}\textsubscript{1}, \AR{٢٢٣}\textsubscript{6}, \AR{٢٢٤}\textsubscript{6}. Singulare \AR{مَوْلُودٌ} aut plurale \AR{مَوَالِدُ} ab astronomis et astrologis nunquam usurpari videntur. Definitio\Ln{15} \Name{Dozy}, II, 840,\textit{b} haud exacta.

\LEnt \AR{يَاقُوتٌ أَحْمَرُ} \textit{rubinus} (loco parallelo Geographiae Ptolemaei \Gr{ὑάκινϑος}), \AR{٢٦}\textsubscript{14}; \Name{Dozy}, II, 847,\textit{b} (ex Bc et Niebuhr). — \AR{يَاقُوتٌ لَوْنُ السَّمَاءِ} \textit{sapphirus} (\Gr{βήρυλλος} Ptolemaei), ibid.; \Name{Dozy} \AR{ياقوت ازرق} (ex Bc).

\LEnt \AR{يوم} — \AR{اليَوْمُ بِلَيْلَتِهِ} pl. \AR{الأَيَّامُ بِلَيَالِيهَا} \Gr{τὸ νυχϑήμερον}, \textit{nychthemerum}, temporis spatium 24 horarum\Ln{20} quibus Terra rotationem perficit, \AR{٧٣}–\AR{٧٥} ac saepissime. — \AR{اليَوْمُ الأَوْسَطُ} \Gr{ὁμαλὸν νυχϑή}- \Gr{μερον}, \textit{nychthemerum medium}; \AR{اليَوْم المُخْتَلِفُ} \Gr{ἀνώμαλον νυχϑήμερον}, \textit{nychthemerum inaequale}, \AR{٧٣}–\AR{٧٥} etc. — \AR{تَعْدِيلُ الأَيّام بلياليها} \textit{aequatio temporis}, \AR{١٠٨}\textsubscript{24} et II, 61–64.
\par}
\clearpage\PartTwo\clearpage\pagestyle{nal}\NalPart{ind}{Indices}{Indices}\begin{multicols}{2}\InCols \NHead{I01}{\Nal{359}INDEX GEOGRAPHICUS}{INDEX GEOGRAPHICUS}
\LRule

Numeri inclinatis characteribus impressi indicant Albatenii locos, reliqui adnotationes meas.

Compendia haec sunt: lin. = linea. n. = nota, in imis paginis. nr. = numerus. add. = cum additionibus. add. t. II = cum additionibus initio t. II collocatis. emend. = cum emendationibus.

\Ln{5}Permulto post tabulas impressas prodiit optimus liber G. \Name{Le Strange}, \textit{The lands of the Eastern Caliphate, Mesopotamia, Persia, and Central Asia from the Moslem conquest to the time of Timur}, Cambridge 1905, qui pro compluribus nominibus conferri nunc potest.

\LEnt Ābaskūn (Abuskūn, Abiskūn) 172 et n. (et add. t. II).

\LEnt ‘Abbādān II, \textit{53} (et 218).

\LEnt Achaia II, \textit{34}.

\LEnt Adana v. Adhanah.

\LEnt ‘Aden \textit{15}, 170 (et add. t. II); II, \textit{44} (et 217) Sinus ‘Aden v. Barbaricus sinus.

\LEnt Adhanah II, \textit{39} (et 216: Edane), 43 n. 179.

\LEnt Ādharbayǵān II, \textit{35}, 193, 53 n. 266.

\LEnt Adrias v. Sinus Adrias.

\LEnt Aegyptus (\textit{Miṣr}), \textit{18}, \textit{19} quater, 172 (et add. t. II); II, \textit{34} nr. 42 ac 45; \textit{Eghifṭos} inferior II, \textit{34}, 210. V. Mare Aegypti.

\LEnt Aelana 17 n. 6. V. Aylah.

\LEnt Aethiopes, Aethiopia (\textit{al-ḥabash}) \textit{17} ter, \textit{18} bis, \textit{19} bis, 170 ter, 171 (et add. t. II); II, \textit{44}. V. Kūsh.

\LEnt al-Aflāǵ regio II, 44 n. 192.

\LEnt Africa, quo modo eius littus in Albatenii fonte descriptum 167. \textit{Ifrīqiyyah}, sensu strictiore Romano, 172; II, \textit{34} (et 215), 212; eius mare I, 171. \textit{Ifrīqiyyah}, sensu lato, II, \textit{34} nr. 44. V. Libya.

\LEnt ‘Afrīn II, 35 n 63, 40 n. 139, 48 n. 220.

\LEnt Afyūn Qarā Ḥiṣār II, 44 n. 183.

\LEnt al-Aḥsā’ II, 52 n. 254.

\LEnt al-Ahwāz II, \textit{35}.

\LEnt Akhlāṭ v. Khilāṭ.

\LEnt Akhmīm II, \textit{52} (et 217).

\LEnt Akhsīkat II, 36 n. 85.

\LEnt ‘Akkā II, \textit{39} (et 216).

\LEnt Aksūm v. Auxume.

\LEnt Alani (\textit{al-Lān}) 172.

\LEnt Albania II, \textit{34}. — Albaniae Portae v. Porta.

\LEnt Albion Britannica (\textit{Alūyōn Brehṭanīqī}) II, \textit{33} nr. 2, 211.

\LEnt Alcaz v. Alqis.

\LEnt Aleppo v. Ḥalab.

\LEnt Alexandria (\textit{al-Iskandariyyah}) \textit{41} bis et n. 2, \textit{42} et n. 3, 73 n. 3, 160, 172; II, \textit{38} (et 216), 170 n. 2, 206, 210 plur., 212.

\LEnt Alexandria ad Issum v. Iskandarūnah.

\LEnt Algeciras II, 220.

\LEnt Almeria v. al-Mariyyah.

\LEnt Alqis (?) II, \textit{50} et n.

\LEnt ‘Amawās II, \textit{47}.

\LEnt Āmid II, \textit{41}, 212.

\LEnt ‘Ammūriyah (Amorium) II, \textit{44} (et 217), 212.

\LEnt al-‘Amq II, \textit{35} et n.

\LEnt Āmul II, \textit{53}.

\LEnt ‘Amwās v. ‘Amawās.

\LEnt Anafah II, 48 n. 221. Cfr. \textit{al-Mashriq}, V, 1902, p. 109-111.

\LEnt Anastasiopolis (\textit{Dārā}) II, 42 n. 159; (\textit{ar-Ruṣāfah}) II, 45 n. 201.

\LEnt Anāwarzā II, 43 n. 179. Cfr. F. X. \Name{Schaffner}, \Nal{360}\textit{Cilicia}, Gotha 1903 (Ergänzungsheft 141 zu den Petermann’s Mitteilungen) p. 41-42; iuxta mappam annexam, 35° 56′ $\qfrac{2}{3}$ E Gr., 37° 16′ lat. N.

\LEnt Anazarba v. ‘Ayn Zarbah.

\LEnt al-Andalus v. Hispania.

\LEnt Andīǵān II, 36 n. 85.

\LEnt Anezān 172 n. 4.

\LEnt Anf al-ḥaǵar II, 48 n. 221.

\LEnt el-Anfeh II, 48 n. 221.

\LEnt Antiochia (\textit{Anṭākiyah}) \textsc{xvii}, \textsc{xxxii}; observationes in ea factae eiusque longitudo \textit{56}, \textit{57}; 67 n. 1, 172, 228 (long. iuxta Hartmann), 231, 233, 316 n.; II, \textit{40} (et 216), 210 pluries, 213. — V. Ǵisr Anṭākiyah.

\LEnt Apamea ad Orontem v. Fāmiyah; — ad Euphratem v. Bīreǵik.

\LEnt Apollinopolis parva v. Qūṣ.

\LEnt Āqā Muḥammad Khān II, 43 n. 172.

\LEnt al-‘Aqabah 17 n. 6. — V. Aylah.

\LEnt al-‘Aqabah al-kabīrah (Catabathmus magnus) II, 38 n. 107.

\LEnt al-‘Āqūl II, \textit{47}. Cfr. \Name{Streck}, II 289-293.

\LEnt Arabia 170 (cfr. al-Ḥiǵāz, Ḥimyar, ‘Omān, al-Yemen); II, 212; eius urbes II, 212-213, 214. — Arabia habitata (Petraea) II, \textit{35} n. 66 (et 215); (Felix) II, \textit{35} n. 75, 36 n. 92.

\LEnt Arabicus sinus 17 n. 6.

\LEnt Arachosia v. ar-Rukhkhaǵ.

\LEnt Aradus II, \textit{54}.

\LEnt Aral lacus 172, 207 n. 2.

\LEnt Arām (?) metropolis II, \textit{49}.

\LEnt Araxes fluvius II, 42 n. 165.

\LEnt Arbela II, 46 n. 203.

\LEnt Arḍ Arṭūzī II, 48 n. 222.

\LEnt Arethusa II, 39 n. 129.

\LEnt Arīa v. Herāt.

\LEnt al-‘Āriḍ regio II, 44 n. 192.

\LEnt Arīn (Arim, Arym) \textsc{xxxv}, 165.

\LEnt al-‘Arīsh \textit{19} bis (et II, \textsc{vii}); II, 45 n. 195.

\LEnt Armenia maior et minor II, \textit{34}, 212, 215 nr. 55. Urbes Armeniae II, 214.

\LEnt Aromata emporium v. Madīnat aṭ-Ṭīb.

\LEnt ‘Arqah v. ‘Irqah.

\LEnt Arra II, 40 n. 138.

\LEnt Arsamosata v. Shimshāṭ.

\LEnt Arsūz II, 49 n. 225.

\LEnt Artaxata II, 42 n. 165.

\LEnt Arwād II, 54 n.

\LEnt Arzan II, \textit{41}. — Arzan ar-Rūm II, 41 n. 147.

\LEnt Arzila v. Aṣīlā’.

\LEnt al-‘Āṣ (Orontes) II, 35 n. 63, 39 n. 129, 40 n. 132, 43 n. 180, 46 n. 204 et 206.

\LEnt Āsār-kiöy II, 44 n. 183.

\LEnt Ascalon v. ‘Asqalān.

\LEnt Asdūd II, \textit{47} (et add. t. II), 211.

\LEnt Asiae provinciae et urbes II, 211-12, 212-13, 214-15. — Asia maior (\textit{Asiyā al-kubrà}) \textit{19}. — Asia propria II, \textit{34}, 212.

\LEnt Aṣīlā’ (Arzila) II, 220 bis.

\LEnt ‘Asīr regio II, 51 n. 243, 52 n. 245.

\LEnt ‘Asqalān II, \textit{38} et 216, 39 n. 115, 47 n. 213.

\LEnt Assyria v. Athūr. — Reges Assyriae v. in Indice historico.

\LEnt Asterābād 172 n. 4.

\LEnt Aṣwān (Assuan) v. Suwān.

\LEnt Athenae (\textit{Athīnas}) \textit{41}; « urbs sapientum » II, \textit{48}, 212.

\LEnt Athūr (Assyria) II, \textit{2} (false pro Macedonia, cfr. II, 191), \textit{35} (et 215).

\LEnt Aṭrābazundah v. Trapezus.

\LEnt Aṭrābulus v. Tripolis.

\LEnt Augusta Emerita v. Māridah.

\LEnt Auxume (Kusūmī) II, \textit{47}.

\LEnt Avēra, Averia v. Ḥuwwārīn.

\LEnt Awāl insula II, 52 n. 246.

\LEnt Aylah \textit{17} et n. 6, \textit{18}, \textit{19}, 170 bis (et add. t. II).

\LEnt al-‘Ayn v. Alqis.

\LEnt ‘Ayn Zarbah (Anazarba) II, \textit{43}; v. Anāwarzā.

\LEnt ‘Ayntāb II, 40 n. 140.

\LEnt Azdūd v. Asdūd.

\LEnt Azīn 165.

\LEnt Azotus v. Asdūd.

\LEnt Baalbek v. Ba‘labakk.

\LEnt al-Bāb, Bāb al-Abwāb v. Portae Caucasicae.

\LEnt Bāb al-Mandab fretus 177; II, 50 n. 234.

\LEnt Babylon Aegypti II, 43 n. 178.

\LEnt Babylon Asiae (\textit{Bābil}) II, \textit{43} (et 216), 49 n. 229. — Babylonia regio (\textit{Babilūnyā}, Balad Bābil) II, \textit{35}; cfr. in Indice historico.

\LEnt Bactriana regio v. Balkh.

\LEnt \Nal{361}Bādis (Velez de la Gomera) II, \textsc{xxix} n.

\LEnt Badajoz v. Baṭalyūs.

\LEnt Baghdād \textsc{viii}, \textsc{ix}, \textsc{x}, \textsc{xvii}, \textsc{xviii}, 157 bis, 159, 160 pluries, 211, 214, 316 n.; II, \textit{42} (et 216: baldach), 49 n. 229, \textit{67} (adn. 222), 210, 212, 213 bis, 262.

\LEnt Bahrām-ābād II, 53 n. 261.

\LEnt al-Baḥrayn urbs et regio II, \textit{52} (et 217) ac n. 254.

\LEnt Bakhtegān lacus II, 53 n. 261.

\LEnt Bālā Ḥiṣār II, 44 n. 183.

\LEnt Bālā Murghāb II, \textsc{xxviii}.

\LEnt Ba‘labakk II, \textit{40} (et 216).

\LEnt Balad II, \textit{42}. — I. q. Sinǵār II, 42 n. 163.

\LEnt Balansiyah (Valencia) II, 219.

\LEnt Bālis II, \textit{41}; Bālis nova ibid. n. 149.

\LEnt Balkh regio (Bactriana) II, \textit{35} (et 215).

\LEnt Bamm II, 52 n. 255.

\LEnt Bāniyās Palaestinae II, 38 n. 110; Syriae ibid.

\LEnt Barbalissus, Barbarissus v. Bālis.

\LEnt Barbari (\textit{al-Barbar}) \textit{17}, 170 (et II, \textsc{xxii}). — Barbaria quid apud Ptolemaeum 168 n. 2. — V. Sinus Barbaricus.

\LEnt Bardav v. Bardha‘ah.

\LEnt Bardha‘ah II, \textit{42} (et 216), 212.

\LEnt Bardsīr II, 53 n. 261.

\LEnt Barsukhān 172 et n. 8.

\LEnt al-Baṣrah (Bassora) \textit{17} bis, 286; II, \textit{43} (et 216), 212; al-Baṣrah nova II, 43 n. 174. — V. Mare al-Baṣrah.

\LEnt Baṭalyūs (Badajoz) II, 220.

\LEnt \Gr{Βατάνη} \textsc{xiii}.

\LEnt Batharūn II, 48 n. 221.

\LEnt Batnae \textsc{xiii}.

\LEnt Baṭnān \textsc{xiii}-\textsc{xiv}.

\LEnt Battān (Bittān) \textsc{x} bis, \textsc{xii}-\textsc{xiv}.

\LEnt Baulē fluvius II, 220 n.

\LEnt Bayt Ǵibrīn II, \textit{49}.

\LEnt Bayt al-Maqdis v. Hierosolyma.

\LEnt Bazium promontorium II, 37 n. 102.

\LEnt Benādir regio II, 51 n.

\LEnt Benī Mnāṣer gens II, \textsc{xxx}.

\LEnt Berda v. Bardha‘ah.

\LEnt Beyrūt (Berytus) II, 46 n. 202, 48 n. 221, \textit{49} (et 217), 212.

\LEnt Beyt Ǵibrīl v. Bayt Ǵibrīn.

\LEnt Biǵāyah (Bougie) II, 218 pluries, 219, 222.

\LEnt Binkat II, 35 n. 80 (et emend. t. II, \textsc{xxviii}).

\LEnt al-Bīrah, Bīreǵik \AR{بيرهجك} \textsc{xiii}; II, 46 n. 205 bis.

\LEnt al-Bīrūn v. an-Nīrūn.

\LEnt Bīsheh (wādī) II, 51 n. 243.

\LEnt \Gr{Βιτάνη} \textsc{xiii}.

\LEnt Bithynia II, \textit{34}.

\LEnt Bogos gens \textsc{xv} n. 5.

\LEnt Bougie v. Biǵāyah.

\LEnt B.r.hūr (?) II, \textit{50} (et 217 nr. 236).

\LEnt Britannia (\textit{Berṭāniyah}) \textit{17}, \textit{18} bis, 171 bis.

\LEnt Bulgari (\textit{Bulghār}) muslimi 171 et n. 6; II, \textsc{xxiii} et n.

\LEnt Buraykah v. Sherm Buraykah.

\LEnt Byblus v. Ǵubayl.

\LEnt Byzantium v. Constantinopolis.

\LEnt Caesarea ad Anazarbum II, 43 n. 179.

\LEnt Caesarea Panias (\textit{Qaysāriyā Afūmiyūs}) II, \textit{38}.

\LEnt Cairo v. Kahira.

\LEnt Calatrava v. Qal‘at Rabāḥ.

\LEnt Callaeci v. al-Ǵalāliqah.

\LEnt Callinicum \textsc{xvi} n. 3.

\LEnt Cambodge 170 n. 8.

\LEnt Caparcotnei II, 38 n. 112.

\LEnt Cappadocia II, \textit{34}.

\LEnt Carchedon v. Khalqīdūn.

\LEnt Caria II, \textit{34}.

\LEnt Carmania (\textit{Kirmān}) habitata et deserta II, \textit{35} (et 215).

\LEnt Carrhae v. Ḥarrān.

\LEnt Cartagena II, 219.

\LEnt Carthago v. Khalqīdūn.

\LEnt Catabathmus magnus (\textit{Qāṭābāthmūs al-kubrà}) II, \textit{38}, 210.

\LEnt Ceuta v. Septa.

\LEnt Ceylon v. Sarandīb.

\LEnt Chabora urbs II, 41 n. 151.

\LEnt Chalcedon Bithyniae II, 38 n. 105.

\LEnt Chalcis v. Qinnasrīn.

\LEnt Chalybon v. Ḥaleb.

\LEnt Chazari 172 bis (et II, \textsc{xxiii}).

\LEnt Cherchel v. Shershāl.

\LEnt Chersonesus Taurica v. Taurica.

\LEnt Chersonesus Thracia (ubi \AR{اطربز مالياقية} corruptela et dittographia ex \AR{طراقية} ?) II, \textit{33}.

\LEnt \Nal{362}Chorasmiae (\textit{Khuwārizm}) lacus 172.

\LEnt Cilicia II, \textit{34}.

\LEnt Clysma 17 n. 6. V. al-Qolzum.

\LEnt Coelesyria II, \textit{35} (n. 63).

\LEnt Colchis II, \textit{34}.

\LEnt Constantinopolis (\textit{al-Qusṭanṭīniyyah}) \textit{18}, \textit{19} ter, 67 n. 1, 172; II, \textit{33}, \textit{44}, 212, 217 nr. 182. — Amnis (i. e. fretus) Constantinopolitanus \textit{19} (l. 3-4, 17), 169, 172.

\LEnt Córdoba, Corduba (\textit{Qurṭubah}) II, 215, 219.

\LEnt Creta (\textit{Aqrīṭish}, \textit{Qirīṭī}) insula, \textit{18}, 169, 171; II, \textit{34}.

\LEnt Ctesiphon (\textit{Qisṭifān}) v. al-Mada’in.

\LEnt Cyprus (\textit{Qubrus}) insula \textit{18}, 169, 171; II, \textit{33}, 39 n. 118, 215 n. 62.

\LEnt Cyrnus (\textit{Qurnus}) insula \textit{18}, 169; II, 33.

\LEnt Cyrus, Cyrrhus (\textit{Qūros}) urbs, v. Qūrus.

\LEnt Dabīl II, \textit{42}, 212. Cfr. etiam M. \Name{Ghazarian}, \textit{Armenien unter der arabischen Herrschaft}, Marburg 1903, p. 71 (ex Ztsch. f. armenische Philol., II. Bd.).

\LEnt Dacia II, \textit{33}.

\LEnt Dalmatia II, \textit{33} et n.

\LEnt Damascus (\textit{Dimashq}) 157, 160 bis, 211 ter, 214; II, \textit{35}, \textit{40} (et 216).

\LEnt Damietta v. Dimyāṭ.

\LEnt Dānah II, 43 n. 180.

\LEnt Daqāsh (Deguèche) II, \textsc{xxx} n.

\LEnt Daqyūs v. Daqāsh et Taqiyūs.

\LEnt Dārā, Daras II, \textit{42} (et 216).

\LEnt Dawīn v. Dabīl.

\LEnt ad-Daybul II, \textit{44} (emend. II, \textsc{xxviii}), 52 n. 248.

\LEnt Dayr al-‘Āqūl v. al-‘Āqūl.

\LEnt Deguèche v. Daqāsh.

\LEnt Demāwend v. Donbāwend.

\LEnt Derbend 172; II, 34 n., 45 n.

\LEnt Dertosa v. Ṭurṭūshah.

\LEnt ad-Dībaḥāt insulae 170.

\LEnt Dībat al-mahal insulae 170 n 7.

\LEnt Dimyāṭ (Damietta) II, \textit{43} (et 217).

\LEnt Diospolis magna II, \textit{37}, 212.

\LEnt Dīwāniyyeh II, 49 n. 229.

\LEnt Diyālā fluvius II, 45 n. 198.

\LEnt Diyārbekr II, 41 n. 145 et 147.

\LEnt Dīzak II, 53 n. 267.

\LEnt Dolūk (Doliche) II, \textit{40}.

\LEnt Donbāwend II, \textit{53} (et 218: denaonth).

\LEnt Donqolah II, \textit{53} (et 217: diola), 212 n.

\LEnt Drangiana v. Siǵistān.

\LEnt Dshizak v. Dīzak.

\LEnt Dubius II, 42 n. 165.

\LEnt Durbeta v. Mayyāfāriqīn.

\LEnt Edessa v. ar-Rohā’.

\LEnt Ēlath 17 n. 6.

\LEnt Elburz mons II, 53 n. 258.

\LEnt Eleutheropolis II, 49 n. 228.

\LEnt Emessa (\textit{Ḥimṣ}) II, 39 n. 128.

\LEnt Emmaus v. ‘Amawās.

\LEnt el-Enfeh v. el-Anfeh.

\LEnt Epiphania (\textit{Ḥamāh}) II, 39.

\LEnt Epirus II, \textit{34}.

\LEnt Ereglī II, 48 n. 218.

\LEnt Erẓerūm II, 41 n. 147.

\LEnt Eskī Ḥaleb II, 40 n. 137.

\LEnt Ẹskī Ḥiṣār II, 39 n. 116.

\LEnt Eskī Mōṣul II, 42 n. 161.

\LEnt Euboea II, \textit{34}.

\LEnt Eumara II, 47 n. 208.

\LEnt Europa (\textit{Ewrūfī}) \textit{19}.

\LEnt Evarias, Evarius v. Ḥuwwārīn.

\LEnt Eylīǵah II, 43 n. 180.

\LEnt Fāmiyah II, \textit{40}.

\LEnt al-Faramā II, \textit{45} (et 217), 47 n. 212.

\LEnt Farghānah regio (false pro Paropanisadis) II, \textit{36} (et 216), 212.

\LEnt Fāris (Persis) 170; II, \textit{35} (et 215). — V. Sinus Persicus.

\LEnt Fās (Fez) II, 202 n., 219.

\LEnt Fāw (Faọ) II, 53 n. 268.

\LEnt Fergana v. Farghānah.

\LEnt Fez v. Fās.

\LEnt Figīg II, 202 bis.

\LEnt Filasṭīn urbs II, \textit{38} (et 216); regio v. Palaestina

\LEnt Franci (\textit{Faranǵah}) 172.

\LEnt Fretus v. Constantinopolis.

\LEnt al-Fusṭāṭ II, \textsc{xxii}, \textit{43} (et 217).

\LEnt Gabala Coelesyriae v. Ǵabalah. — Gabala Phoeniciae v. Ǵubayl.

\LEnt \Nal{363}Ǵabalah II, \textit{49}.

\LEnt Gadira (\textit{Ghadīrah}) \textit{18} bis, 171.

\LEnt al-Ǵalāliqah (Callaeci) 171 (et II, \textsc{xxii}).

\LEnt Galatia II, \textit{34}, 210, 212.

\LEnt Galicia 171 n. 4.

\LEnt Gallaeci v. al-Ǵalāliqah.

\LEnt Gallia Aquitania, Belgica, Lugdunensis, Narbonensis II, \textit{33}, 210.

\LEnt Ganǵah (Jelisavetpol) II, 42 n. 167.

\LEnt Ganges (\textit{Ghanǵis}) fluvius II, \textit{36}, 210 ter.

\LEnt al-Ǵār II, \textit{52} (et 217: Aliar), 212.

\LEnt Ǵāwa insula 170 n. 6.

\LEnt Gaugamela v. Ǵawmal.

\LEnt Ǵawmal II, \textit{46} (?) et n. 203.

\LEnt Ǵaww regio II, 44 n. 192.

\LEnt Ǵayyān v. Jaen.

\LEnt al-Ǵazā’ir al-Khālidāt v. Insulae Aeternae.

\LEnt al-Ǵazīrah al-Khaḍrā’ (Algeciras) II, 220.

\LEnt Ǵebēl v. Ǵubayl.

\LEnt Ǵebleh v. Ǵabalah.

\LEnt Ǵennē II, 220 n.

\LEnt Germania (\textit{Ǵehrmāniyā}) maior II, \textit{33}, 210 ter, 211.

\LEnt Ǵez (vel Gez) 172 n. 4.

\LEnt Ghānah II, 220 et n.

\LEnt Gharnāṭah II, 219.

\LEnt al-Ghawr (al-Ghōr) regio II, \textit{35} nr. 64.

\LEnt Ghāzir fluvius II, 46 n.

\LEnt Ghazzah II, 49 n. 228.

\LEnt al-Ghōr v. al-Ghawr.

\LEnt Giaffa v. Yāfā.

\LEnt Giava insula 170 n. 6.

\LEnt Ǵīḥān fluvius (Pyramus) II, 39 n. 121, 43 n. 179.

\LEnt Ǵindāros (Ǵindarīs) II, \textit{48}.

\LEnt Gira metropolis II, \textit{37}.

\LEnt Ǵīruft II, \textit{52}, 53 n. 261, 195.

\LEnt al-Ǵisr, Ǵisr Anṭākiyah II, \textit{43}.

\LEnt Ǵisr al-ḥadīd II, 43 n. 180.

\LEnt Gök-ṣū (Singas) fluvius II, 46 n. 204, 47 n. 214, 49 n.

\LEnt Gokča lacus II, 42 n. 165.

\LEnt Ǵōmal v. Ǵawmal.

\LEnt Ǵorash II, \textit{51}, 52 n. 244 et 245.

\LEnt Ǵorǵān (Hyrcania) regio II, \textit{35} (et 215). — Urbs 172 n. 4 — V. Mare Ǵorǵān.

\LEnt Ǵorzān II, \textit{44}, 212.

\LEnt Gözeneh II, 47 n. 214.

\LEnt Grenada v. Gharnāṭah.

\LEnt Ǵubayl II, \textit{46}, 48 n. 221 bis.

\LEnt Gümüsh-tepeh 172 n. 4.

\LEnt Ǵundīsābūr 211.

\LEnt Gurgān fluvius 172 n. 4.

\LEnt al-Ḥaḍr \textsc{xviii}-\textsc{xix}.

\LEnt Ḥaḍramūt regio II, 36 n. 92, 37 n. 97; interdum pars al-Yemen censetur II, 51 n. 2. Urbs caput (Shibām) II, \textit{50} (et 217).

\LEnt Hadriaticum v. Sinus Adrias.

\LEnt Haǵar II, \textit{52} (et 217).

\LEnt Ḥaleb (Aleppo, Chalybon) II, \textit{35} nr. 63, \textit{40} (et 216), 43 n. 180, 46 n. 204 pluries, 48 n. 220.

\LEnt Hamadhān II, \textit{47} (et 217).

\LEnt Ḥamāh II, \textit{39} (et 216), 46 n. 206, 47 n. 207.

\LEnt al-Ḥāmmah (in Bilād al-Ǵerīd, prope Tūzar) II, \textsc{xxx} n.

\LEnt al-Ḥammām II, 49 n. 229.

\LEnt Ḥamzah Ḥāǵī II, 44 n. 183.

\LEnt Hara II, 216 nr. 102.

\LEnt Hārhāz fluvius II, 53 n. 263.

\LEnt Ḥarrān \textsc{viii}, \textsc{ix}, \textsc{x}, \textsc{xii}, \textsc{xiii}, \textsc{xiv}-\textsc{xv}, \textsc{xvii}, 320; II, \textit{41} (et 216), 210, 212; tabulae ascensionum et horarum temporalium pro Ḥarrān II, \textit{67} (adn. 222). — De urbis vetere historia v. etiam A. \Name{Mez}, \textit{Gesch der Stadt Harrân} \textit{in Mesopotamien bis zum Einfall der} \textit{Araber}, Strassburg 1892 (66 pp.).

\LEnt al-Ḥasā’ v. al-Aḥsā’.

\LEnt Hatra v. al-Ḥaḍr.

\LEnt Ḥawwārīn v. Ḥuwwārīn.

\LEnt Ḥaydarābād (provinciae Sindh) II, \textsc{xxix}.

\LEnt Heliopolis v. Ba‘labakk.

\LEnt Heraclea Propontidis (?) II, \textit{48} et n.

\LEnt Herāt regio (Arīa) II, \textit{36}, \textit{50}, 212. Urbs II, \textit{44} (et 217), 212.

\LEnt Herculis vadus (\textit{ma‘barat Hiraqlas}) 171 (cfr. 174 n. 7 et 175 n. 11), 173.

\LEnt Hergān Qal‘eh II, 44 n. 183.

\LEnt Herī-rūd fluvius II, 54 n.

\LEnt Hibernia Britannica II, \textit{33} nr. 1.

\LEnt Hierapolis v. Manbiǵ.

\LEnt Hierosolyma (\textit{Bayt al-Maqdis}) II, \textit{1}, \textit{54} (et 218), 39 n. 115 bis, 47 n. 211, 49 n. 228.

\LEnt \Nal{364}al-Ḥiǵāz regio \textit{18}, 170; II, \textit{35}; eius terminus australis II, 50 n. 243.

\LEnt Himaus mons II, \textit{36}.

\LEnt Ḥimṣ (Emessa) II, \textit{39} (et 216), 47 n. 208, 49 n. 226.

\LEnt Ḥimyar (Homeritae) gens II, \textit{36} (et 216), 37 n. 97, 212.

\LEnt al-Hind (India) v. India.

\LEnt Ḥiṣn Ziyād II, 41 n.

\LEnt Hispania (\textit{al-Andalus}) \textit{18} ter, 171 ter (et t. II, \textsc{xxii}), 172; II, \textit{33} nr. 3-5. Eius urbes loco spurio II, 218-220.

\LEnt Hispania (\textit{Sfāniyā}) Baetica, Lusitania, Tarraconensis II, \textit{33}. — Espanna II, 215.

\LEnt Hīt II, \textit{54}, 212.

\LEnt Homeritae v. Ḥimyar.

\LEnt Ḥomṣ v. Ḥimṣ.

\LEnt Ho-nan-fu II, \textsc{xxiii}.

\LEnt Ḥulwān II, \textit{45} (et 217), 212.

\LEnt Ḥuwwārīn II, \textit{47}, 211.

\LEnt Hyrcania v. Ǵorǵān regio, et II, 36 n. 83.

\LEnt Jaen (\textit{Ǵayyān}) II, 220.

\LEnt Iarzitha (?) II, \textit{37} n. 96.

\LEnt Iaxartes v. Sīr-daryā.

\LEnt Iathrippa (\textit{Yathrib}) II, 38 n. 104.

\LEnt Iazygi Metanastae II, \textit{33}, 210, 211.

\LEnt Iberia II, \textit{34}.

\LEnt Ibernia v. Hibernia.

\LEnt Jelisavetpol II, 42 n. 167.

\LEnt Ierusalem v. Hierosolyma.

\LEnt Ifrīqiyyah v. Africa.

\LEnt Ilči II, \textsc{xxviii}.

\LEnt Illyria Liburnia II, \textit{33}.

\LEnt Imaus mons II, \textit{36}.

\LEnt Insula, v. Britannia, Creta, Cyprus, Cyrnus, Dībaḥāt, Dībat al-mahal, Gadira, Giava, Kalah, Laccadivae, Maldivae, al-Maṣīrah, Menuthiadis, Owāl, Qumayr, Rhodus, Samus, Sarbozah (Sarīrah), Sardinia, Sarandīb, Serapidis, Sicilia, Sumatra, Taprobana, Thule, az-Zābiǵ.

\LEnt Insula aequatoris (\textit{ǵazīrat istiwā’ al-layl wa} \textit{’n-nahār}) \textit{17} (l. 16-20, 27) et adn. 165.

\LEnt Insulae Aeternae (\textit{ǵazā’ir al-khālidāt}) vel Beatorum (\textit{ǵazā’ir as-su‘adā’}) \textit{17} (l. 7, 10, 19, n. 2), \textit{18} (et II, \textsc{vii}), \textit{19} (ult. l), \textit{20}, 171. Earum meridianus II, 213 pluries.

\LEnt Insulae Fortunatae v. Insulae Aeternae.

\LEnt Insulae maris Ǵorǵān (Caspii) \textit{19}, 169, 172.

\LEnt Insulae Oceani Indiani circa Taprobanam \textit{18}, 169, 170 (et II, \textsc{xxiii}).

\LEnt Iordanus fluvius II, 35 n. 64, 38 n. 110.

\LEnt Irbil II, \textit{46} (?) et n. 203.

\LEnt ‘Irqah (‘Arqah) II, \textit{39} (et 216: Tarcha).

\LEnt Iṣfahān regio (Parthia) II, \textit{35} (et 215).

\LEnt Ishbīliyah (Sevilla) II, 219.

\LEnt Is‘ird (S‘ört) II, 41 n. 147.

\LEnt al-Iskandariyyah v. Alexandria Aegypti.

\LEnt al-Iskandarūnah (Alessandretta) II, \textit{48} (et 217 nr. 219), 49 n. 225.

\LEnt Īssik-kūl lacus 172 et n. 8.

\LEnt Italia II, \textit{33}, 215 (nr. 17).

\LEnt Itil fluvius 172.

\LEnt Iudaeorum regio (\textit{bilād al-Yahūd}) II, \textit{35}; v. Palaestina.

\LEnt Ka‘bah II, 38 n.

\LEnt Kābul II, 36 n. 85, \textit{53} (et 217).

\LEnt Kafar Tūthā II, \textit{42} (et 216).

\LEnt Kafr Tūt v. Kafar Tūthā.

\LEnt Kahira (Cairo, \textit{Miṣr al-Qāhirah}) 160; II, 43 n. 178. — Kahira vetus (\textit{Miṣr al-‘Atīqah}, \textit{Fusṭāṭ}) II, 43 n. 178 (et II, \textsc{xxii}).

\LEnt Kalah insula 170 (et II, \textsc{xxiii}).

\LEnt Kalneh II, 41 n. 151.

\LEnt Karāčī (Kurrachee) II, 44 n. 189 (et add. t. II, \textsc{xxviii}).

\LEnt Karhni-čur fluvius II, 42 n. 165.

\LEnt Kārūn fluvius II, 35 n. 70.

\LEnt Kāshghar II, \textsc{xxviii}.

\LEnt Kēdā (Quedah) 170 n. 9.

\LEnt Khābūr fluvius II, 41 n. 151.

\LEnt Khalīl-rūd fluvius II, 52 n. 255.

\LEnt Khalqīdun (Carchedon, Carthago) II, \textit{38}.

\LEnt Khalqīdhūn (Chalcedon) Bithyniae II, 38 n. 105.

\LEnt Kharāb-i-shehr 172 n. 4.

\LEnt Kharpūt II, 41 n.

\LEnt Khartbirt II, 41 n.

\LEnt Kharzān (corruptela ex Ǵorzān) II, 44 n. 187.

\LEnt Khawwārīn v. Ḥuwwārīn.

\LEnt Khāzir fluvius II, 46 n.

\LEnt \Nal{365}Khazrān (corruptela ex Ǵorzān) II, 44 n. 187.

\LEnt Khilāṭ II, 41 n. 147, \textit{42} (et 216: hylach).

\LEnt Khmēr regio 170 n. 8.

\LEnt Khōqand II, 36 n. 85.

\LEnt Khōr el-belīd II, 51 n. 241.

\LEnt Khorāsān regio II, 53 n. 269.

\LEnt Khotan II, \textsc{xxviii}.

\LEnt Khōy v. Khuwayy.

\LEnt Khuwārizm regio 172; quid 207 n. 2; calendarium eius incolarum 207. V. Chorasmia.

\LEnt Khuwayy (Khōy) II, \textit{53}.

\LEnt Khūzistān regio II, 35 n. 70 (nominis etymon).

\LEnt Kilīs seu Killiz II, 46 n. 204.

\LEnt Kirīnd II, 45 n. 198.

\LEnt Kirmān (Carmania) habitata et deserta II, \textit{35} (et 215), 52 n. 255, 53 n. 260 et 261.

\LEnt al-Kūfah II, \textit{42} (et 216), 43 n. 176, 49 n. 229, 212.

\LEnt Kūh-i-Pāriz mons II, 53 n. 261.

\LEnt al-Kūl, corruptela ex al-Kurk.

\LEnt al-Kurk gens II, 51 n. 239 (add. II, \textsc{xxix}). — Memoratur in I climate ab \Name{Abū Naṣr} al-Ḥasan b. ‘Alī \Name{al-Qummī} (apud \Name{Lelewel} I, 161); \RtoL{\Wd{HE}{אלכירך}} in \textit{Semita Fidei} anno 1362 a \Name{Me’īr al-Dabī} has-Sephardī scripta (v. \Name{Lelewel}, Atlas, p. 14).

\LEnt Kurr fluvius II, 42 n. 167, 44 n. 187.

\LEnt Kurrachee v. Karāčī.

\LEnt Kūsh (Aethiopia) supra Aegyptum, Kūsh interior II, \textit{34}, \textit{47}, 211, 215 (cuç).

\LEnt Kuss v. Alqis.

\LEnt Kusūmī v. Auxume.

\LEnt Kūt al-Amārah II, 43 n. 176.

\LEnt Kutneh II, 51 n. 243.

\LEnt Laccadivae insulae 170 n. 7.

\LEnt Lacus Chorasmiae seu Aral 172.

\LEnt Lacus Īssik-kūl 172.

\LEnt Lacus Tiberiadis 172.

\LEnt Lādhiqah v. Lāziqah.

\LEnt Lādhiqiyyā Phrygiae v. Laodicea Phrygiae.

\LEnt al-Lādhiqiyyah v. Laodicea Syriae.

\LEnt Lāhurī II, \textsc{xxviii}.

\LEnt al-Lān v. Alani.

\LEnt Laṅkā insula 165.

\LEnt Laodicea Phrygiae (sic, Lādhiqiyyā) II, \textit{39}.

\LEnt Laodicea Syriae (al-Lādhiqiyyah) II, \textit{39} (et 216), 54 n.

\LEnt Lār fluvius II, 53 n. 263.

\LEnt Lārī-bandar II, \textsc{xxviii}.

\LEnt Larissa Coelesyriae v. Shayzar.

\LEnt Lathrippa v. Iathrippa.

\LEnt Lāziqah vel al-Lādhiqah \textit{18} (et n. 11), 172.

\LEnt Lebdah II, \textsc{xxix}, 38 n. 106.

\LEnt Leptis magna (\textit{Lehfṭis al-kubrà}) II, \textit{38}, 211; v. Lebdah.

\LEnt Liburnia v. Illyria.

\LEnt Libya (\textit{Lūbiyā}) \textit{19}; Libya (\textit{Lībuwāy}) et Libya interior II, \textit{34}.

\LEnt Lindus Rhodi II, 39 n. 117.

\LEnt \Gr{Λίϑινος πύργος} II, 35 n. 80 (emend. t. II, \textsc{xxviii}).

\LEnt Lo-yang II, \textsc{xxviii}.

\LEnt Lycia II, \textit{34}.

\LEnt Ma‘arrat an-Nu‘mān II, \textit{40} (et 216: Magarat anaomen), 47 n. 207.

\LEnt Macedonia II, \textit{34}.

\LEnt Machlinium (Malines) 308 n. 5.

\LEnt Macoraba v. Mekkah.

\LEnt al-Madā’in (Ctesiphon, Qisṭifān) II, \textit{45} (et add. \textsc{xxviii}), 47 n. 209. Cfr. \Name{Streck}, II, 246-279.

\LEnt Madīnat al-Abwāb (Albaniae Portae, Derbend) v. Porta.

\LEnt Madīnat Sālim (Medinaceli) II, 220 bis.

\LEnt Madīnat aṭ-Ṭīb II, \textit{50} (et 217 nr. 238), 212 n.

\LEnt Maeotis (\textit{Māyuṭis}) palus \textit{19} ter, 169, 172.

\LEnt al-Maghrib (Mauritania) 172 (et II, \textsc{xxii}). Eius urbes loco spurio II, 218-220.

\LEnt Māh (= Māda, Media) II, 193.

\LEnt Mahrah urbs II, \textit{51} (et 217); regio II, 51 n. 244.

\LEnt al-Makhā (Mokha) II, 50 n. 235.

\LEnt Makrān v. Mukrān.

\LEnt Malacca 170 n. 9.

\LEnt Málaga (\textit{Mālaqah}) II, 219 et n.

\LEnt Malaṭyah II, \textit{40} (et 216), 47 n. 214 bis.

\LEnt Maldivae insulae 170 n. 7.

\LEnt Malines v. Machlinium.

\LEnt Manbiǵ II, \textit{41}.

\LEnt al-Mand v. al-Mayd.

\LEnt Mandaei \textsc{xv}.

\LEnt Mandingo gens II, 220 n.

\LEnt \Nal{366}al-Manfūḥah II, 44 n. 192.

\LEnt Mārā II, \textit{50} (et 217 nr. 235).

\LEnt Maracanda v. Samarqand.

\LEnt Marāghah \textsc{x} n. 5, 160, 161 n. 4, 272, 293; eius specula II, \textsc{xiv} n. 2.

\LEnt Marasdu II, 52 n. 244.

\LEnt Mar‘ash II, 47 n. 214.

\LEnt Mārdīn v. Māridīn.

\LEnt Mare Ābaskūn 172 bis (et II, \textsc{xxiii}).

\LEnt Mare Aegypti v. Mare Romanorum.

\LEnt Mare al-Baṣrah \textit{17}, 168, 170, 176 n. 3.

\LEnt Mare Chazarorum (\textit{al-Khazar}, Caspium) 172 (et II, \textsc{xxiii}).

\LEnt Mare Circumdans (\textit{al-baḥr al-muḥīṭ}) v. Oceanus occidentalis (cfr. \textit{18} l. 9).

\LEnt Mare Ǵī’ān (Caspium) II, \textsc{xxiii}.

\LEnt Mare Ǵorǵān seu Portae (Caspium) \textit{19}, 169, 170, 172 (et II, \textsc{xxiii}).

\LEnt Mare Indorum vel Indorum Sinarumque \textit{17}, \textit{18}, \textit{19}, 168 (et II, \textsc{xxii}, \textsc{xxiii}), 169, 170 bis, 171, 173. False a Reinaud et Lelewel effictum 167.

\LEnt Mare Magnum (\textit{al-baḥr al-akbar}, Mediterraneum) \textit{19}.

\LEnt Mare Mediterraneum v. Mare Magnum et Mare Romanorum.

\LEnt Mare Occidentis (\textit{baḥr al-Maghrib}) 169, 171 pluries; v. Oceanus Occidentalis.

\LEnt Mare Ponticum (\textit{baḥr Bunṭus}) \textit{18}, \textit{19} ter, 169, 170, 172.

\LEnt Mare Portae [Caucasicae] v. Mare Ǵorǵān.

\LEnt Mare Prasodes 18 n. 2, 175.

\LEnt Mare al-Qolzum (Sinus Arabicus) \textit{17}, 168, 170, 173, 175, 177 (et add. t. II, \textsc{xxiii} bis, \textsc{xxiv}).

\LEnt Mare Romanorum (et Aegypti et Syriae) \textit{18} ter, \textit{19} quater, 168 (et II, \textsc{xxii}), 169, 171, 172, 173. Eius longitudo ab Arabibus emendata II, 213.

\LEnt Mare Rubrum nostri temporis (\textit{al-Qolzum} Arabum, Sinus Arabicus) 17 n. 6, 176 (et add. t. II, \textsc{xxiii}–\textsc{xxiv}), 177; apud \Name{Iacobum} \Name{Edessenum} 177.

\LEnt Mare Sinarum (\textit{aṣ-Ṣīn}) v. Mare Indorum.

\LEnt Mare Syriae v. Mare Romanorum.

\LEnt Mare Trapezuntis (\textit{Ṭarābazand}, \textit{Ṭarābazūn}) 172 (et II, \textsc{xxiii}).

\LEnt Mare Ultimum (\textit{al-akhīr} pro \textit{al-akhḍar} « Viridi » aliorum) 176 (et add. t. II, \textsc{xxiii}-\textsc{xxiv}).

\LEnt Mare Varengorum (\textit{baḥr Warank}) 171 et n. 1, 172 (et add. t. II, \textsc{xxiii} ac n.).

\LEnt Mare Viride (\textit{al-baḥr al-akhḍar}) \textit{17} (adn. 175-177 et add. t. II, \textsc{xxiii}-\textsc{xxiv}), 170.

\LEnt Mare Viride (Oceanus Atlanticus) \textit{19} bis et n. 4, 176 (et II, \textsc{xxiii}).

\LEnt Mare Viride (Mediterraneum) 176, 177.

\LEnt Mare v. Sinus.

\LEnt Marghīlān (Marghīnān) II, 36 n. 85.

\LEnt Margiana regio v. Marw ar-rūdh.

\LEnt Mariame v. Ma‘arrat an-Nu‘mān.

\LEnt Mārib II, 51 n. 242.

\LEnt Māridah (Mérida) II, 220 bis.

\LEnt Māridīn (Mārdīn) \textsc{lxi} n.; II, \textit{42} (et 216: maraditzh).

\LEnt al-Mariyyah (Almeria) II, 219 et n., 222.

\LEnt Marmarica regio II, \textit{34}, 38 n. 107.

\LEnt Marocco urbs v. Marrākush.

\LEnt Marrākush II, 218.

\LEnt Marsowà II, 40 n. 139.

\LEnt Marsyas fluvius II, 46 n. 204.

\LEnt Marūčaq seu Marw-čūq II, 35 n. 77 (et emend. II, \textsc{xxviii}).

\LEnt Marw ar-rūdh regio (Margiana) II, \textit{35}; urbs II, 35 n. 77 (et add. t. II, \textsc{xxviii}).

\LEnt Marw ash-shāhiǵān (Merv) II, 35 n. 77.

\LEnt Mashhad ‘Alī II, 42 n. 170.

\LEnt al-Masīlah (Msila) II, 218 n.

\LEnt al Maṣīrah (Massera, Mossera) insula II, 37 n. 98.

\LEnt al-Maṣṣīṣah II, \textit{39} (et 216).

\LEnt al-Maṭkh II, 40 n. 137 (ubi male impressum al-Matkh).

\LEnt Mauritania Tingitana et Caesarensis II, \textit{34}, 210, 211.

\LEnt al-Mawṣil (Mossul) II, \textit{35}, \textit{42} (et 216).

\LEnt Mawza‘ II, 50 n. 235.

\LEnt Mawzan v. Tell Mawzan.

\LEnt al-Mayd insula II, \textit{51}, 212 n. V. al-Kurk.

\LEnt Mayyāfāriqīn II, \textit{41}.

\LEnt Māzanderān regio II, 36 n. 83, 53 n. 258 et 263.

\LEnt Media v. Ādharbayǵān; praeterea II, 36 n. 83, 193. Reges Medorum v. in Indice historico.

\LEnt al-Medīnah (Medina) v. Yathrib.

\LEnt \Nal{367}Medinaceli v. Madīnat Sālim.

\LEnt Mekkah \textit{4}; eius azimuth vel directio \textit{136} ter, \textit{137} pluries, \textit{138} bis (adn. 318-319 cum emend. II, \textsc{xxvii}); II, \textit{4}, \textit{37} (et 216), \textit{52}, 199, 210, 212, 213 bis; tabula ascensionum et horarum temporalium in ea urbe II. \textit{67} (adn. 222); eius calendarium vetus II, 200.

\LEnt Melitene v. Malaṭyah.

\LEnt Memphis II, 43 n. 1.

\LEnt Menuthiadis insula 18 n. 2, 175.

\LEnt Menzaleh palus II, 45 n. 194.

\LEnt Mérida v. Māridah.

\LEnt Meroe II, 212.

\LEnt Merw v. Marw ash-shāhiǵān.

\LEnt Merzīfān-ṣū fluvius II, 46 n. 204.

\LEnt Meshhed II, 53 n. 263. V. Mashhad ‘Alī.

\LEnt Mesopotamia, in tabulis omissa, II, 212.

\LEnt Mirbāṭ II, 51 n. 241.

\LEnt Miṣr v. Aegyptus et Kahira.

\LEnt Missīs II, 39 n. 121.

\LEnt al-M.‘.là II, \textit{51}.

\LEnt Moesia superior et inferior II, \textit{33}, 210 bis, 211.

\LEnt Mokha v. al-Makhā.

\LEnt Mokrān v. Mukrān.

\LEnt Mopsuestia v. al-Maṣṣīṣah.

\LEnt Mossul v. al-Mawṣil.

\LEnt Msila v. al-Masīlah.

\LEnt M.ṣ.rah (?) II, \textit{52}.

\LEnt Mu‘allā (?) v. al-M.‘.là.

\LEnt al-Muḥammadiyyah II, \textit{53} (et 217).

\LEnt Mukrān regio 170; II, 53 n. 259.

\LEnt Murād-ṣū fluvius II, 41 n.

\LEnt Murgh-āb fluvius II, 35 n. 77 (et II, \textsc{xxviii}).

\LEnt Murcia (Mursiyah, Tudmīr) II, 219 bis, 220.

\LEnt Mūsī fluvius 170 n. 10.

\LEnt Muza emporium (Mūza‘) II, 50 n. 235.

\LEnt Nābulus (Naplusa) II, 39 n. 114.

\LEnt Nāmanǵān II, 36 n. 85.

\LEnt Naqb al-haǵar (\AR{الهجر}, non al-ḥaǵar ut persaepe nostrates scribunt) II, 37 n. 97.

\LEnt Narbonensis terra (\textit{arḍ Narbūnah}) \textit{18}, 171. V. Sinus Narbonensis. — Gallia Narbonensis (\textit{Ghāliyā Narbūnīsiyā}) II, \textit{33}.

\LEnt Naṣībīn (Nisibis Mesopotamiae) II, \textit{42}.

\LEnt Navaris II, 50 n. 233.

\LEnt Nayrīz v. Nīrīz.

\LEnt an-Nayrûn v. an-Nīrūn.

\LEnt Neǵef II, 42 n. 170.

\LEnt Nērūn-kōt II, \textsc{xxix}.

\LEnt Nicephorium \textsc{xvi} n. 3; v. ar-Raqqah.

\LEnt Niger fluvius II, 220 n. bis.

\LEnt Nigira II, \textit{37}, 210 ter.

\LEnt Nigritia (\textit{arḍ as-Sūdān}) 171 (et II, \textsc{xxii}); II, 220 n.

\LEnt Ninive (\textit{Nīnawà}) II, \textit{43} (et 216).

\LEnt Nīrīz lacus II, 53 n. 261.

\LEnt an-Nīrūn II, \textit{52} (et emend. II, \textsc{xxix}), 217 (al-bayroz).

\LEnt Nīshāpūr II, 54 n.

\LEnt Nisibis Ariae (\textit{Niṣībis}, sed littera ṣ pro \Gr{σ} suspecta, qua re opinor \AR{بصيلس} codicis corruptum ex \AR{نصيبين} \textit{Naṣībīn}) II, \textit{50}, 212.

\LEnt Nisibis Mesopotamiae v. Naṣībīn.

\LEnt Noricum regio II, \textit{33}.

\LEnt an-Nūbah (Nubia) gens II, \textit{53}.

\LEnt Numidia regio II, \textit{34}, 212.

\LEnt Nūshaǵān (falsa sed communis lectio pro Barsukhān) 172 n. 8.

\LEnt Oasis maior II, \textit{38}, 212.

\LEnt Oasis minor II, \textit{37}, 212.

\LEnt Oceanus Atlanticus v. Mare circumdans; interdum Mare Viride vocatus \textit{19} bis (et n. 4), 176 (et emend. t. II, \textsc{xxiii}).

\LEnt Oceanus Indicus v. Mare Indorum; interdum Mare Viride vocatus 176.

\LEnt Oceanus Occidentalis (\textit{Ūqiyānos al-gharbī}) \textit{17} ter, \textit{18} quater, \textit{19} l. 11 et 35, 171, 173. I. q. Mare circumdans. Vocatus Mare Occidentis (\textit{baḥr al-Maghrib}) 169, 171 pluries.

\LEnt Ocelis (?) v. Alqis.

\LEnt ‘Omān regio 170; urbs (Omanum emporium) II, \textit{52} (et 217).

\LEnt Orontes fluvius (\textit{Nahr al-‘Āṣ}) II, 35 n. 63, 39 n. 129, 40 n. 132, 43 n. 180, 46 n. 204 et 206.

\LEnt Orthosia (\textit{Orthūsiyyah}) II, \textit{48} (et 217).

\LEnt Osrhoëne regio \textsc{xiii}.

\LEnt Osrūshanah regio II, \textit{53} (et 218: çusia).

\LEnt Ossethi gens 172 n. 6.

\LEnt Oswān v. Suwān.

\LEnt \Nal{368}Owāl insula II, 52 n. 246.

\LEnt Ozene 165.

\LEnt Palaestina (\textit{Filasṭīn}) regio 172; II, \textit{35}, 38 n. 111, 214. Urbs (Caesarea Stratonis) II, \textit{38} (et 216).

\LEnt Palembang 170 n. 10.

\LEnt Palmyra v. Tadmur.

\LEnt Pālū II, 41 n.

\LEnt Pamphylia regio II, \textit{34}.

\LEnt Panǵdeh II, 35 n. 77.

\LEnt Pannonia superior et inferior II, \textit{33}.

\LEnt Panopolis v. Akhmīm.

\LEnt Paphlagonia II, \textit{34}, 210, 212.

\LEnt Paropanisadae regio (perperam pro Farghānah habita) II, 36 n., 212.

\LEnt Parta v. Bardha‘ah.

\LEnt Parthia v. Iṣfahān regio.

\LEnt Peloponnesus II, \textit{34}.

\LEnt Pelusium II, 45 n. 195.

\LEnt Pentapolis II, \textit{34}.

\LEnt Persis v. Fāris, Sinus Persicus. Cfr. Indicem historicum.

\LEnt Pessinus II, 44 n. 183.

\LEnt Phoenicia regio II, 258; v. Syria Phoenicia.

\LEnt Phrygia regio II, \textit{34}, \textit{39} nr. 116, 210, 212.

\LEnt Pisarak 172 n. 4.

\LEnt Pittī (Indi ostium) II, \textsc{xxviii}.

\LEnt Pontus v. Mare Ponticum.

\LEnt Portae Albaniae seu Caucasicae (\textit{al-Bāb}, \textit{Bâb} \textit{al-abwāb}, \textit{Madīnat al-Abwāb}) \textit{19}, 172 (et II, \textsc{xxiii}); II, \textit{34} nr. 60, \textit{45} (217: çipdat de las puertas), 212. V. Mare Portae.

\LEnt Prasodes mare 18 n. 2, 175.

\LEnt Ptolemais v. ‘Akkā.

\LEnt Pyramus fluvius (\textit{Ǵīḥān}) II, 39 n. 121, 43 n. 179.

\LEnt al-Qal‘ah (Qūros) II, 40 n. 139.

\LEnt Qal‘at Bālis II, 41 n. 149.

\LEnt Qal‘at Banī Ḥammād II, 218 et n. 2 (add. \textsc{xxx}), 219.

\LEnt Qal‘at al-Maḍīq (Apamea) II, 40 n. 132.

\LEnt Qal‘at Rabāḥ (Calatrava) II, 220 bis.

\LEnt Qal‘at ar-Rūm II, 46 n. 204.

\LEnt Qal‘at Sēǵar v. Sayǵar.

\LEnt Qālīqalā II, 41 n. 147.

\LEnt Qārā II, 47 n. 208, \textit{49}.

\LEnt Qarā-ṣū fluvius II, 35 n. 63.

\LEnt Qarṭāǵannah Hispaniae v. Cartagena.

\LEnt Qaṣr al-ǵiṣṣ \textsc{viii}, \textsc{ix}, \textsc{x}, \textsc{xviii}. Cfr. \Name{Streck} II, 211.

\LEnt Qaṣr al-ḥaḍr (corruptum ex Qaṣr al-ǵiṣṣ) \textsc{ix} n. 8, \textsc{x} n. 3, \textsc{xviii}.

\LEnt Qaṣr Ibn Aḥnaf II, \textsc{xxviii}.

\LEnt Qaṣr al-manār II, 218 n.

\LEnt Qaṣr al-milḥ II, \textit{53} (et 217).

\LEnt Qaṣr Shīrīn II, 45 n. 198.

\LEnt al-Qass v. Alqis.

\LEnt al-Qatā regio II, \textsc{xxii}.

\LEnt al-Qayn v. Alqis.

\LEnt Qaysāriyyah II, 38 n. 111.

\LEnt Qazwīn II, \textit{44}.

\LEnt Qinnasrīn II, \textit{40}.

\LEnt Qirqīsiyā’ II, \textit{41}.

\LEnt Qisṭifān v. al-Madā’in.

\LEnt al-Qolzum (Clysma, Suez) 17 n. 6, 170; II, \textit{52} (et 217). V. Mare al-Qolzum et Sinus Aylah.

\LEnt Quedah 170 n. 9.

\LEnt Qumār 170 n. 8.

\LEnt Qumayr insula 170.

\LEnt Qumm II, \textit{45}.

\LEnt Qūros II, \textit{40} (et 216)

\LEnt Qūṣ II, \textit{52} (et 217: cothz).

\LEnt al-Qusṭanṭīniyyah v. Constantinopolis.

\LEnt Quwayq fluvius II, 40 n. 137.

\LEnt Qyzyl-ṣū fluvius II, \textsc{xxviii}.

\LEnt Ra‘bān II, \textit{40}.

\LEnt Raetia Vindelicia regio II, \textit{33}.

\LEnt Rafaḥ II, 47 n. 212.

\LEnt ar-Rāfiqah \textsc{xvi}.

\LEnt Rāfiyah II, \textit{47}.

\LEnt Rafsinǵān II, 53 n. 261.

\LEnt Raghdān II, 52 n. 245.

\LEnt ar-Ramleh II, \textit{39} (et 216), 212.

\LEnt ar-Raqqah \textsc{viii}, \textsc{ix}, \textsc{xiii}, \textsc{xvi}-\textsc{xvii}, \textsc{xviii}, \textsc{xlv}, \textit{3}, \textit{5}, \textit{6} (observationes in ea factae), \textit{12} bis (latitudo eius), \textit{27}, \textit{42} bis (eius longitudo respectu Alexandriae), \textit{56-57} (observationes in ea factae), \textit{72} ter, \textit{93}, \textit{94}, \textit{95}, \textit{113}, \textit{126}. 160, 165, 210 (eius long. respectu Alexandriae et iuxta Chesney), 226, 228 pluries. \Nal{369}230, 231, 232, 233, 237, 267, 288, 292, 316 n., 319; — II, \textit{41} (et 216: arraca), 49 n. 229, 206, 210, 213 bis, 289 n., 291; ascensiones obliquae et horae temporales in ea II, \textit{68-71} (adn. 222).

\LEnt ar-Raqqah as-sawdā’ \textsc{xvi}.

\LEnt Rās al-abyaḍ II, 52 n. 253.

\LEnt Ra’s al-‘ayn II, \textit{41} (et 216).

\LEnt Rās al-khanzīr II, 49 n. 225.

\LEnt Rās an-Nāshif (Bazium promont.) II, 37 n. 102.

\LEnt Rās ash-Shaq‘ah v. ash-Shaq‘ah.

\LEnt ar-Rastan II, \textit{39}.

\LEnt ar-Rayy II, \textit{43} (et 216).

\LEnt Restan v. ar-Rastan.

\LEnt Reysūt II, 51 n. 241.

\LEnt Rha fluvius 172 n. 7.

\LEnt Rhaga, Rhagae II, 43 n. 172.

\LEnt Rhaphīa v. Rāfiyah.

\LEnt Rhesaina v. Ra’s al-‘ayn.

\LEnt Rhesapha, Rhettapha v. ar-Ruṣāfah.

\LEnt Rhodus (\textit{Rūdhis}) insula 12 n. 4, 41 n. 2, 160, 171 (= 175 \textit{rūdhiṣ}); II, \textit{39} (et 216).

\LEnt Rhossus v. Rūsis.

\LEnt Rīḥā II, 46 n. 204.

\LEnt ar-Rīḥāniyyah II, 35 n. 63.

\LEnt ar-Rohā’ (Edessa, Ūrfah) \textsc{xiii}; II, \textit{41} (et 216: azuhe).

\LEnt Roma (\textit{Rūmiyah}) \textit{18}, 171; II, \textit{44} (et 217). 196, 212.

\LEnt Romani (\textit{ar-Rūm}) \textit{18} bis, \textit{19} bis; eorum calendarium \textit{67-71}; quid sint II, 203. V. Mare Romanorum.

\LEnt ar-Rukhkhaǵ (Arachosia) II, \textit{36} et 216 (nr. 87).

\LEnt Rūm Qal‘eh II, 46 n. 204.

\LEnt ar-Ruṣāfah II, \textit{45} (et 217).

\LEnt Rūsis II, \textit{49} (et 217).

\LEnt Russi (\textit{ar-Rūs}) gens 171, 172.

\LEnt Ruwād II, 54 n.

\LEnt ar-Rūyān II, \textit{53}.

\LEnt Ṣā el-ḥaǵar II, 45 n. 194.

\LEnt Saamin v. Zāmīn.

\LEnt Saba’ II, \textit{51} (et 217), 52 n. 244.

\LEnt Sabasṭiyah II, \textit{39}.

\LEnt Sabbatha II, 37 n. 96.

\LEnt Sabii v. in Indice historico.

\LEnt Sabtah (Ceuta) v. Septa.

\LEnt Sacae gens v. ash-Shāsh et II, 36 n. 85.

\LEnt Sachalites sinus II, 37 n. 98.

\LEnt Ṣa‘dah II, 50 n. 235.

\LEnt Sadwān II, 52 n. 245.

\LEnt Sāffārā v. Sapphara.

\LEnt Sa‘īd-ābād II, 53 n. 261.

\LEnt Salā’ (Salé) II, 220 bis.

\LEnt Salaminias II, 40 n. 131.

\LEnt Salamiyyah II, \textit{40}.

\LEnt Salamis Cypri (\textit{Salmāwus}) II, \textit{39} (et 216).

\LEnt Samaria urbs II, 39 n. 114.

\LEnt Samarqand 160, 211; II, 53 n. 267.

\LEnt Sāmarrā’ (Surra man ra’à) \textsc{x}, \textsc{xviii}; t. II, \textit{42} (et 216), 212. Cfr. \Name{Streck}, II, 182-219.

\LEnt Sam-bo-tsai 170 n. 10.

\LEnt Samosata v. Sumaysāṭ.

\LEnt Ṣamṣād, Samsāṭ II, 41 n. 147.

\LEnt Samus (\textit{Sāmos}) insula 171 (= 175).

\LEnt Ṣan‘ā’ \textit{15}; II, 37 n. 97 bis, \textit{44} (et 217), 49 n. 235, 51 n. 242, 52 n. 245.

\LEnt Sanǵah II, \textit{48}.

\LEnt Santarem v. Shantarīn.

\LEnt Sapetrum II, 47 n. 214.

\LEnt Saphar metropolis II, 37 n. 97.

\LEnt Sapphara II, \textit{37}, 213.

\LEnt Sarāfis v. Serapidis insula.

\LEnt Sarakhs II, \textit{54}; Sarakhs nova ibid. n. 270.

\LEnt Sarandīb (Ceylon) \textit{18}, 170 (et II, \textsc{xxiii}); II, \textit{36} (et 216). V. Taprobana.

\LEnt Saraqusṭah v. Zaragoza.

\LEnt Sarbozah insula (saepe corrupte Sarīrah) 170 (et II, \textsc{xxiii}).

\LEnt Sardinia (\textit{Sardāniyah}) insula \textit{18}, 169; II, \textit{33}, 215 (nr. 19).

\LEnt Sarǵaz II, 52 n. 255.

\LEnt Sārī v. Sāriyah.

\LEnt Sar-i-pul II, 45 n. 198.

\LEnt Sarīrah v. Sarbozah.

\LEnt Sāriyah II, \textit{53}.

\LEnt Sarmatia Europaea II, \textit{33}.

\LEnt Sarūǵ \textsc{xiii}-\textsc{xiv}; t. II, 41 n. 155.

\LEnt Ṣaydā’ v. Sidon.

\LEnt Sayǵar (Shayzar) II, 46 n. 206.

\LEnt Sayḥūn fluvius v. Sīr daryā.

\LEnt Scythia v. at-Turk

\LEnt \Nal{370}Sēǵar v. Sayǵar.

\LEnt Selmān (wādī) II, 218.

\LEnt Septa (\textit{Sebṭā}), fretus Gaditanus, \textit{18} lin. 13-14; urbs (Ceuta, \textit{Sabtah}) II, 219.

\LEnt Sera (?, \textit{Sīrās}) II, \textit{49} (emend. II, \textsc{xxviii}), 212.

\LEnt Serapidis insula II, \textit{37}, 213.

\LEnt Sergiopolis II, 45 n. 201.

\LEnt Serica (false Persicae provinciae Ṭabaristān aequiparata) II, 36 n., 212.

\LEnt Serīrah v. Sarbozah.

\LEnt Sevanga lacus II, 42 n. 165.

\LEnt Sevilla v. Ishbīliyah.

\LEnt Shāh ‘Abd ul-‘Aẓīm II, 43 n. 172.

\LEnt Shāhābād v. Ǵundīsābūr.

\LEnt Shahr-i-Daqyānūs II, 52 n. 255, 195.

\LEnt ash-Shammāsiyyah 157, 211 ter et n. 1.

\LEnt Shantarīn (Santarem) II, 219.

\LEnt ash-Shaq‘ah promont. II, 48 n. 221.

\LEnt ash-Shāsh regio (Sacae) II, \textit{35} (et emend. t. II); cfr. II, 36 n. 85.

\LEnt Shaṭṭ al-‘Arab fluvius II, 53 n. 268.

\LEnt Shaṭṭ al-Ǵerīd palus II, \textsc{xxx} n.

\LEnt Shaṭṭ al-ḥayy II, 43 n. 176.

\LEnt Shayzar II, \textit{46}. De urbis historia multa apud H. \Name{Derenbourg}, \textit{Ousâma Ibn Mounḳidh, un émir syrien} etc., 1\textsuperscript{ère} partie, Paris 1893; topographica apud \Name{van Berchem}, J. As. \textsc{ix}, 19, 1902, 400-404 (cum diagrammate).

\LEnt Shēkh Sa‘īd II, 50 n. 234.

\LEnt Sherm Buraykah II, 52 n. 253.

\LEnt Shershāl (Cherchel) II, \textsc{xxx}.

\LEnt Shibām II, 50 n. 237.

\LEnt Shimshāṭ (Arsamosata) II, \textit{40} (et 216). Cfr. \Name{Ghazarian} p. 72-73.

\LEnt Shīsh wa Tinnīs insula II, 45 n. 194.

\LEnt Shoṭṭ al-Ḥuḍnah lacus II, 218 n.

\LEnt Sicilia, \textit{Ṣiqilliyyah} \textit{18}; \textit{Siqilliyyah} 169, 171; II, \textit{33}, 215 (nr. 20).

\LEnt Sidon (\textit{Ṣaydā’}) \textit{18}, 19 n. 7; II, \textit{39} (et 216).

\LEnt Siǵistān regio (Drangiana) II, \textit{36}.

\LEnt Sinae, Sinenses (\textit{aṣ-Ṣīn}) \textit{17} quat., \textit{18} bis, \textit{19} bis, 170 (et II, \textsc{xxii}, \textsc{xxiii}), 269, 272 (add. \textsc{lxxv}), 297; II, \textit{36} (et 216). V. Mare Sinarum.

\LEnt as-Sind (Gedrosia) regio II, \textit{36} (et 216), 52 n. 248, 53 n. 259.

\LEnt Sinǵār 165; II, \textit{42} (et 216).

\LEnt Singa urbs v. Sanǵah.

\LEnt Singas fluvius II, 46 n. 204, 49 n.

\LEnt Sinus Adrias, Mare Hadriaticum (\textit{khalīǵ Adhriyas}) \textit{18}, 169, 171; apud Syros Mediterraneum 171 n. 7.

\LEnt Sinus Arabicus 17 n. 6; v. Mare al-Qolzum.

\LEnt Sinus Aylah (hodie Sinus al-‘Aqabah) \textit{17}, \textit{18}, 170 bis (et II, \textsc{xxiii}).

\LEnt Sinus Barbaricus (hodie Sinus ‘Aden), \textit{al-khalīǵ al-barbarī}, \textit{17}, 168 (II, \textsc{xxii}), 170, 173.

\LEnt Sinus Narbonensis (\textit{khalīǵ Narbūnah}) \textit{18}, 169, 171.

\LEnt Sinus Persicus (\textit{al-khalīǵ al-fārisī}) \textit{17}, \textit{18}, 169 (et II, \textsc{xxii}), 170; cfr. Mare al-Baṣrah et Persidis.

\LEnt Sinus Ruber (\textit{al-khalīǵ al-aḥmar}) male scriptum pro \textit{al-akhḍar} « Viridi » in codd. al-Kharaqī, 170 n. 4. — Mare Erythraeum, Oceanus Indicus, 176 bis (et II, \textsc{xxii}).

\LEnt Sinus Viridis (\textit{al-khalīǵ al-akhḍar}) \textit{18}, 168 (et II, \textsc{xxii}, \textsc{xxiii}), 170 n. 4

\LEnt Sīr daryā fluvius II, 36 n. 85, 53 n. 267.

\LEnt Sīrāf II, \textit{43} (et 216).

\LEnt as-Sīraǵān II, \textit{53} (et 217: açabrahan).

\LEnt Sīrás v. Sera.

\LEnt Sizoatra II, 47 n. 214.

\LEnt Slavi (\textit{aṣ-Ṣaqālibah}) 171 ter et n. 1 (et II, \textsc{xxii}), 172.

\LEnt aṣ-Ṣoghd (Sogdiana) regio II, \textit{35} (et 214: açooth). — Eius calendarium 207.

\LEnt Ṣoḥār v. ‘Omān urbs.

\LEnt S‘ört (Is‘ird) II, 41 n. 147.

\LEnt Sozopetras II, 47 n. 214.

\LEnt Ṣubbī, Ṣubbah (Mandaei) \textsc{xv} n. 3 (et \textsc{lxx}).

\LEnt as-Sūdān v. Nigritia.

\LEnt Suez (es-Suways) 17 n. 6.

\LEnt Sulṭān-ṣū fluvius II, 47 n. 214.

\LEnt Sumatra insula 170 n. 10.

\LEnt Sumaysāṭ (Samosata) II, \textit{41}, 47 n. 214.

\LEnt Ṣūr v. Tyrus.

\LEnt Sūrā II, \textit{49}.

\LEnt Sürgü II, 47 n. 214.

\LEnt Sūriyyah II, 49 n. 229.

\LEnt Surra man ra’à v. Sāmarrā’.

\LEnt as-Sūs regio (Susiana) II, \textit{35} (et 215: açuç).

\LEnt \Nal{371}as-Sūs ultima, regio Maroccana 171.

\LEnt Suwān (Syene, Oswān, Aṣwān) II, \textit{44} (et 217 nr. 188).

\LEnt Syria (\textit{ash-Sha’m}) 172 bis (et II, \textsc{xxii}). — V. Mare Syriae. — Syriae urbes II, 211, 212, 214.

\LEnt Syria Phoenicia regio II, \textit{35}.

\LEnt Syria Profunda (Coelesyria, \textit{Sūriyyā al-‘amīqah}) II, \textit{35} (et 215: Çorya).

\LEnt Tabālah II, \textit{52} (et 217).

\LEnt Ṭabaristān regio (false pro Serica) II, \textit{36} (et 216), 212; II, 52 n. 258; eius mare (Caspium) II, \textsc{xxiii}.

\LEnt Tadmur (Palmyra) 165; II, \textit{40}.

\LEnt Taflīs (Tiflis) II, \textit{42}, 212.

\LEnt Tāhart 171 et n. 3 (add. \textsc{lxxiii}).

\LEnt Ṭāhireh II, 43 n. 175.

\LEnt aṭ-Ṭā’if II, 38 n. bis, \textit{45} (et 217), 52 n. 245, 212.

\LEnt Tanais fluvius (\textit{Ṭanāys}) \textit{18}, \textit{19} ter; (\textit{Ṭānays}) 172.

\LEnt Ṭanǵah (Tanger) v. Tingis.

\LEnt Tanis II, 45 n. 194.

\LEnt Taprobana (\textit{Ṭabrubānī}, \textit{Ṭabrūbānī}) insula \textit{18}, 165, 169, 170; II, 36 n. — V. Sarandīb.

\LEnt Tāqdemt 171 n. 3.

\LEnt Ṭāq-i-Kesrà II, 45 n. 199.

\LEnt Taqyūs (Daqyūs, Daqāsh) II, \textsc{xxix}-\textsc{xxx}.

\LEnt Ṭarasūs (Tarsus) II. \textit{34} nr. 56, \textit{39} (et 215: tarçoç).

\LEnt Tarīm fluvius II, \textsc{xxviii}.

\LEnt Tārūdānt 171 n. 2.

\LEnt Tāshkend II, 35 n. 80 (et emend. t. II, \textsc{xxviii}).

\LEnt Taurica Chersonesus regio II, \textit{33}.

\LEnt Tawzar v. Tūzer.

\LEnt Ṭaysafūn (Ctesiphon) II, 45 n. 199 (et add. II, \textsc{xxviii}).

\LEnt Ṭeherān II, 43 n. 172, 53 n. 262.

\LEnt Tell ‘Arqah v. ‘Irqah.

\LEnt Tell Dolūk v. Dolūk.

\LEnt Tell Ǵawmal (Ǵōmal) v. Ǵawmal.

\LEnt Tell Ǵindarīs v. Ǵindāros.

\LEnt Tell Mannas II, \textit{47}.

\LEnt Tell Mawzan II, \textit{41}.

\LEnt Tell Menīs v. Tell Mannas.

\LEnt Tell Rifaḥ II, 47 n. 212.

\LEnt Terter fluvius II, 42 n. 167.

\LEnt Tevin v. Dabīl.

\LEnt Thafar II, 37 n. 97.

\LEnt Thebae Aegypti v. Diospolis magna.

\LEnt Thelmenissus v. Tell Mannas.

\LEnt Theodosiopolis v. Ra’s al-‘ayn.

\LEnt Theu Prosopon II, 48 n. 221.

\LEnt Thibet regio v. Tubbat.

\LEnt Thinae (\textit{Thīnā}) gens II, \textit{37}.

\LEnt Thinnesus v. Tinnīs.

\LEnt Thracia regio II, \textit{33} (? cfr. nr. 27).

\LEnt Thule (\textit{Thūlī}) insula \textit{17} bis.

\LEnt aṭ-Ṭīb v. Madīnat aṭ-Ṭīb.

\LEnt Tiberias (\textit{Ṭabariyyah}) 172.

\LEnt Tibet regio v. Tubbat.

\LEnt Tibium II, 42 n. 165.

\LEnt Tiflis v. Taflīs.

\LEnt at-Tihāmah regio 18 n. 1.

\LEnt Tiharet 171 n. 3 (et add. \textsc{lxxiii}).

\LEnt Tilimsān (Tlemcen) II, 218.

\LEnt Ṭīneh II, 45 n. 195.

\LEnt Tingis (\textit{Ṭanǵah}, Tanger) \textit{18}, 171 bis; II, \textit{34}, 215 nr. 35, 219.

\LEnt Tinnīs II, \textit{45} (et 217).

\LEnt Tiyāret 171 n. 3 (et add. \textsc{lxxiii}).

\LEnt Tīz 170.

\LEnt Tlemcen v. Tilimsān.

\LEnt Toletum (\textit{Ṭulayṭilah}, Toledo) 160; II, 215, 219.

\LEnt Tortosa v. Ṭurṭūshah.

\LEnt Ṭōsafūn (Ctesiphon) II, 45 n. 199 (et II, \textsc{xxviii}).

\LEnt Tovin v. Dabīl.

\LEnt Trapezus (Trebisonda, \textit{Aṭrābazundah}) II, \textit{53}; (\textit{Ṭarābazund}, \textit{Ṭarābazūn}) I, 172 (et II, \textsc{xxiii}).

\LEnt Ṭrāqiyah (? aut Hirāqliyah?) II, \textit{48}, 212.

\LEnt Tripolis Syriae (\textit{Aṭrābulus}) II, \textit{39} (et 216), 48 n. 221 bis, 54 n.

\LEnt Tripolis Africae (\textit{Aṭrābulus Barqah}) II, 219.

\LEnt Tubbat regio (Thibet) II, \textit{44}, 212 n.

\LEnt Tudmīr v. Mursiyah.

\LEnt Ṭulayṭilah v. Toletum.

\LEnt aṭ-Ṭurāraband regio II, 35 n. 80, \textit{45}.

\LEnt at-Turk (Turcae) intra et extra Himaum (= Scythia) II, \textit{36} (et 216); II, \textit{49}.

\LEnt Turris Lapidea v. Lithinus Pyrgus.

\LEnt \Nal{372}Ṭurṭūshah (Tortosa) II, 220.

\LEnt Ṭūs II, \textit{53} (et 218).

\LEnt Tūzer (Tawzar) II, \textsc{xxx} n.

\LEnt Tyrus (\textit{Ṣūr}) \textit{18}, 19 n. 7; II, \textit{39} (et 216).

\LEnt Uǵayn (Ujjayinī) 165.

\LEnt Ūlūgh-čat II, \textsc{xxviii}.

\LEnt Urbes quarum nomina incerta II, 215.

\LEnt Urbs Persarum (?) II, \textit{48}.

\LEnt Urbs sapientum II, \textit{48} et n.; v. Athenae.

\LEnt Ūrfah v. ar-Rohā’.

\LEnt Ūrim (Urma Giganti) II, \textit{46}, 211.

\LEnt Ūrmiyah lacus 293; II, 53 n. 266.

\LEnt Uzayn 165.

\LEnt Valencia v. Balansiyah.

\LEnt Varengi (\textit{Warank}) gens eorumque mare 171 et n. 6 (et emend. t. II, \textsc{xxiii} n.), 172.

\LEnt Volga fluvius 172 n. 7.

\LEnt Wāb II, 52 n. 254.

\LEnt Waǵh al-ḥaǵar II, \textit{48} (et 217). Cfr. \textit{al-Mashriq} V, 1902, 24-26.

\LEnt al-Wāḥ ad-dākhil II, 37 n. 101.

\LEnt Wāḥ al-Khāriǵah II, 38 n. 108.

\LEnt Walātah gens II, 220 n.

\LEnt Wān lacus II, 42 n. 164.

\LEnt Warank (Wäringer, Waräger) v. Varengi.

\LEnt al-Washm regio II. 44 n. 192.

\LEnt Wāsiṭ II, \textit{43} (et 216), 212. Cfr. \Name{Streck}, II, 318-333.

\LEnt Wāsiṭ ar-Raqqah \textsc{xvi}.

\LEnt Wīrān-shehr II, 47 n. 214,

\LEnt Yāfā (Giaffa) II, 39 n. 115, 47 n. 211 et 213.

\LEnt Yaḥḍib al-‘Ulū II, 37 n. 97.

\LEnt Yaksūm v. Auxume.

\LEnt Yām Sūph apud Hebraeos, Yamā dh-sūph apud Syros, 177 (et add. t. II, \textsc{xxiii}-\textsc{xxiv}).

\LEnt al-Yamāmah II, \textit{44} (et 217), 212.

\LEnt Yarīm II, 37 n. 97 bis.

\LEnt Yathrib (Medīnah) II, \textit{4} bis. \textit{38}, 52 n. 245 et 253, 200.

\LEnt Yazdūd v. Asdūd.

\LEnt al-Yemen regio \textit{15}, \textit{18}, \textit{19}; II, \textit{35}, 36 n. 92, 37 n. 97, \textit{50} ter, 51 n. pluries, \textit{52}; interdum Ḥaḍramūt complectitur II, 51 n. 2.

\LEnt Yezīdkhāneh-ṣū fluvius II, 41 n. 147.

\LEnt Zaaram vel Zabram II, 49 n. 230.

\LEnt az-Zābiǵ insulae 170.

\LEnt Ẓafār provinciae al-Mahrah II, \textit{51} (et 217: Dyffar).

\LEnt Ẓafār provinciae al-Yemen II, 37 n. 97.

\LEnt Zāmīn II, 53 n. 267.

\LEnt Zanzibar v. Menuthiadis insula.

\LEnt Zaragoza (\textit{Saraqusṭah}) II, 215, 219, 220.

\LEnt Zeugma II, 46 n. 204 et 205.

\LEnt Zibaṭrah II, \textit{47}.

\LEnt Zirqān-čāy fluvius II, 42 n. 157.

\LEnt Zobēr v. Zubayr.

\LEnt Zoghmah (Zoghmū) II, \textit{46}.

\LEnt Zōhāb II, 45 n. 198.

\LEnt az-Zoqāq fretus 171.

\LEnt Zubeyr (Zobēr, al-Baṣrah vetus) II, 43 n. 174.
\LMark{\Nal{373}}
\begin{LBlock}{0.0mm}{0.0mm}
\par\noindent\rule{\linewidth}{1.2pt}\par\nointerlineskip\vspace{1pt}\noindent\rule{\linewidth}{.4pt}\par
\end{LBlock}
\NHead{}{INDEX HISTORICUS ET RERUM}{INDEX HISTORICUS ET RERUM}
\LRule

Omittuntur regum et khalifarum nomina, tabulis II, 1-6 contenta, iis exceptis de quibus in adnotationibus disseritur. Item fere nunquam glossarii paginae indicantur quibus voces technicae explicatae occurrunt. Litterae initiales praenominum sunt quae patrio ipsorum virorum sermone adhibentur; \Ln{5}Iohannes igitur littera \textit{G.} (Giovanni) designatur si vir Italus est, littera \textit{J.} (John) si Anglus, etc.

Scribendi compendiis iam p. 359 indicatis haec addantur: adn. = adnotationes ampliores in calce versionis capitum aut tabularum. b. = ibn (i. e. filius). em. = emendatus, emendatio. emend. = emendandum iuxta ... l. = lege, legendum. Muḥ. = Muḥammad. plur. = pluries. v. = vide. Vh. = versio Hispanica.

\LEnt Abāqā Khān \textsc{lxvii}.

\LEnt Abarwīz v. Chosroes.

\LEnt al-‘Abbās b. Sa‘īd al-Ǵawharī 157 bis, 211.

\LEnt ‘Abd Allāh b. Masrūr an-Naṣrānī 313.

\LEnt ‘Abd al-Qādir al-Fayyūmī 164.

\LEnt ‘Abd ar-Raḥmān al-Akhḍarī 204-205, 291 et n. 2; II, 203, 313.

\LEnt ‘Abd ar-Raḥmān al-Ǵādirī (vel al-Gādirī \AR{الڭادري}) 205 et n., 206, 208.

\LEnt ‘Abd al-Wāḥid al-Marrākushī II, \textsc{xxx} n.

\LEnt Aben Mohat v. Ibn Mu‘ādh.

\LEnt Abohaly (Abū ‘Alī al-Khayyāṭ) \textsc{lvi}, 247 n. 6.

\LEnt Aboul Hhassan (Abū ‘Alī al-Ḥasan al-Marrākushī) \textsc{lxv} (eius nomen et aetas), 28 n., 67 n., 68 n., 159, 164, 182, 183, 184, 187, 190, 192 bis, 193, 217 bis, 304; II, \textsc{xiv} et n., 218 et n., 219 plur., 220 plur., 221 em., 342.

\LEnt Aboulféda v. Abū ’l-fidā’.

\LEnt Abrachis v. Hipparchus.

\LEnt Abrahah II, 200.

\LEnt Abrāhām ben ‘Ezrā (Abraham Iudaeus, Avenezra, Avenares) \textsc{xxvi}, \textsc{xxviii}, \textsc{xxxiii}, \textsc{xxxv} n., \textsc{lxxi}, \textsc{lxxviii}, \textsc{lxxx}, 157 n., 216\PrNote{1}{373}{Iuxta valde probabilem coniecturam \Name{Suter}, \textit{Der Verfasser des Buches ‘ Gründe der Tafeln} \textit{des Chowârezmî’} (Bibl. Math. III F., 4. Bd., 1903, 127-129), cui \Name{Steinschneider} (Orient. Litter.-Zeit., VI, 1903, col. 485-486) assentit, auctor libri Arabici ab Ibn ‘Ezrā versi celeberrimus est \Name{al-Bīrūnī}. }, 248, 309; II, 313, 351, 356. — Natus Toleti 1092; mortuus 23 Ian. 1167; libros astrologicos Lucae vel Mantuae scripsit anno 1145; v. K. \Name{Albrecht}, \textit{Studien zu den Dichtungen Abrahams ben Ezra}, ZDMG. LVII, 1903, 427–428.

\LEnt Abraham de Balmes II, 334.

\LEnt Abraham Hispanus v. Abrāhām bar Ḥiyyā.

\LEnt Abrāhām bar Ḥiyyā (Abraham Hispanus, Savasorda) \textsc{xxxiii}, \textsc{lxxi}, \textsc{lxxx}, 6 n. (ubi pro 1165 l. 1135), 159, 287, 293, 298 n., 302-303, 304; II, 218 et n., 219 plur. — V. etiam Savasorda. — De eo \Name{Steinschneider}, \textit{Die Mathematik bei den Juden} (Bibl. Math., N. F., X, 1896, 33-42).

\LEnt Abraham Iudaeus v. Abrāhām ben ‘Ezrā.

\LEnt Abū ’l-‘Alā’ al-Ma‘arrī \textsc{lxxv} (et II, \textsc{xvii}).

\LEnt Abū ‘Alī al-Ḥasan al-Marrākushī v. Aboul Hhassan.

\LEnt Abū ‘Alī Yaḥyà al-Khayyāṭ v. Abohaly.

\LEnt Abü Bakr al-Khuwārizmī II, 50 n.

\LEnt Abū Bakr ibn al-Musharraf \textsc{lxxii}.

\LEnt Abū ’l-faraǵ \textsc{x}, 67 n.; II, \textsc{xxix}, 192 n., 193 ter, 194, 195. — Syriace scribens est Barhebraeus.

\LEnt \Nal{374}Abū ’l-faẓl ‘Allāmī \textsc{xxxiii}, 243, 244, 245, 293 n. bis; II, 48, 51 bis.

\LEnt Abū ’l-fidā’ (Aboulféda), geographica \textsc{lxv}, 17 n., 165, 169, 171 bis; II, \textsc{xiv} et n., \textsc{xxiii} n., 35, 43 n., 47, 48 n., 210 et n. — Historica \textsc{x}, \textsc{xii}, \textsc{xv}, \textsc{xxxii} (lin. 1); II, \textsc{xxix}, 192.

\LEnt Abū Ǵa‘far al-Khāzin 301, 304.

\LEnt Abū Ḥanīfah ad-Dīnawarī 297; II, 354.

\LEnt Abū ’l-ḥasan v. Aboul Hhassan.

\LEnt Abū ’l-ḥasan al-Ahwāzī 217 n.

\LEnt Abū ’l-ḥasan ‘Alī at-Tamīmī v. ‘Alī b. Ziyād.

\LEnt Abū Ma‘shar al-Balkhī (Albumasar, Apomasares) \textsc{xxv}-\textsc{xxvi}, \textsc{xxix} n., \textsc{xxxv}, \textsc{xliv}, \textsc{lxxviii}, \textsc{lxxix}, 6 n., 218 n., 247, 304 n., 310 plur., 311 ter, 313; II, \textsc{xvi}, \textsc{xviii} et n., \textsc{xxvii}, 199 n., 310 bis, 311, 312 n., 313 ter, 314, 331, 352. — Pseudo-Abū Ma‘shar II, \textsc{xiii}, 311.

\LEnt Abū ’l-Muṭahhar (Muḥ. b. Aḥmad) \textsc{xvii} n.

\LEnt Abū Naṣr Manṣūr Ibn ‘Irāq 215 et n.

\LEnt Abū Naṣr al-Qummī (al-Ḥasan b. ‘Alī) \textsc{lxxix}, 312; II, 365.

\LEnt Abū Nuwās II, \textsc{xvii}.

\LEnt Abū ’ṣ-Ṣalt Umayyah II, 335.

\LEnt Abū ‘Umar Muḥ. al-Kindī II, 325 n.

\LEnt Abū ’l-Wefā’ 154, 159, 160, 182, 183 ter, 224; II, 42.

\LEnt Abualcasim filius Asaphar (Abū ’l-Qāsim Ibn aṣ-Ṣaffār) \textsc{lvi}.

\LEnt Abulcacim Abnaçahm v. Ibn as-Samḥ.

\LEnt Abulfathi \textit{Annales} II, 332.

\LEnt Abunasar (= Abū Ma‘shar) 311 n.

\LEnt \textit{al-‘abūr}, Sirius II, 282 (Vh.).

\LEnt Achilles Tatius 301 n.

\LEnt acceleratio motus lunaris \textsc{xxxix}-\textsc{xl}.

\LEnt \textit{achernar}, \Gr{α} Eridani II, 170 n.

\LEnt Açophius (aṣ-Ṣūfī) \textsc{xxxv} n.

\LEnt Adan \textsc{xxvi}.

\LEnt Addā bar Ahăbā \textsc{xxxiii}.

\LEnt additicii dies, epagomenae in anno Coptorum, \textit{67}.

\LEnt Adelardus Bathoniensis 154-155.

\LEnt \textit{adorogen} II, 310 n. 6.

\LEnt Aegyptii \textit{40} (add. \textsc{lxxiii}; adn. 204-206, 208, 304), 216; astrologica II, 309-310, 311-312. — V. Graeci Aegyptii, Copti.

\LEnt Aeneas medicus \textsc{lvi}.

\LEnt aequans, in theoria planetarum, 237 (et n. 1, ubi pro \textit{al-mumaththil} l. \textit{al-mu‘addil}); II, 238, 243, 244-245.

\LEnt aequatio v. Sol, Luna, planetae. — Origo nominis aequationis centri 213; II, 240.

\LEnt aequatio temporis v. nychthemera.

\LEnt aequator terrestris, motus sphaerae ex eo apparens \textit{14}; an prope eum homines vivant \textit{14-15}.

\LEnt aequinoctium vernum, eius proprietates \textit{6}. — Aequinoctia \textit{6}; certius quam solstitia determinantur \textit{41} (lin. 3-8 et ult.); observata ab Hipparcho et Ptolemaeo \textit{41}; ab al-Battāni \textit{42} (adn. 209-210), \textit{43} (adn. 212-213); in 8° signorum collocata a quibusdam 300-301 (et add. II, \textsc{xix}-\textsc{xx}).

\LEnt aera Alexandri Dhū ’l-qarnayn v. aera Romanorum.

\LEnt aera Alexandri Macedonis vel ab Alexandro mortuo (aera Philippi) v. aera Romanorum.

\LEnt aera Alexandrina v. aera Augusti.

\LEnt aera Arabum vel hegirae \textit{66-71}, \textit{146}; conversio eius annorum in alios, ibid. et tabula II, \textit{9-18} (adn. 203), 304-305 (adn. 316-317); eius epocha II, 199-200. — V. annus Arabum.

\LEnt aera Augusti vel Alexandrina: \textit{a}) iuxta Theonem 244-245; II, 205; — \textit{b}) iuxta Ptolemaeum 244; — \textit{c}) iuxta Arabes 245.

\LEnt aera Coptorum: \textit{a}) iuxta al-Battānī, aera Augusti vel Alexandrina \textit{68} (lin. 23-32), \textit{69} (lin. 8-22), adn. 244-245; diversa ab « aera Romanorum apud Coptos » de qua \textit{67} (lin. 20-21); — \textit{b}) iusta alios, aera Diocletiani vel Martyrum, 244 n., 245 n. 1; II, 308 n., 316; — \textit{c}) iuxta alios, aera Nabonassaris 244 et n. — V. annus Coptorum.

\LEnt aera Dhū ’l-qarnayn v. aera Romanorum.

\LEnt aera Diocletiani vel Martyrum v. aera Coptorum.

\LEnt aera Iezdegerdis v. aera Persarum.

\LEnt aera Nabonassaris, \textit{71} lin. 1 (et n.), 244 et n.; II, \textit{1}, 205.

\LEnt aera Persarum vel Iezdegerdis, et eius annorum in alios conversio, \textit{67}, \textit{68}, \textit{69}, \textit{70} (adn. 245-246); II, 304-305 (adn. 316-317); cur \Nal{375}a multis astronomis adhibeatur \textsc{xxxiii} n. 3. — V. annus Persarum.

\LEnt aera Philippi Aridaei v. aera Romanorum.

\LEnt aera Romanorum: \textit{a}) a Dhū ’l-qarnayn, aera Seleucidarum, \textit{67} (adn. 242), \textit{68-71}, \textit{146}; II, \textit{9-18} (adn. 203), 302, 304-305 (adn. 316-317); — \textit{b}) apud Graecos Aegyptios, aera ab Alexandro mortuo vel Philippi Aridaei, \textit{67} (adn. 242-243), \textit{69}, \textit{70}, \textit{127} (lin. 7). — V. annus Coptorum et annus Romanus.

\LEnt aerarum intervalla II, \textit{3} (adn. 197).

\LEnt aether \textit{120}.

\LEnt \textit{afīǵiyūn} septentrionum \textit{115} (\textsc{xliii} et adn. 282).

\LEnt \textit{afollon} v. Apollinis caput.

\LEnt al-Aghzāwī v. Muḥ. b. ‘Alī.

\LEnt Agnellini T. (Ḍa‘fī) \textsc{lxi} n. 1.

\LEnt \textit{Agriculturae Nabathaeae} liber v. Ibn Waḥshiyyah.

\LEnt \textit{ahl al-kahf}, septem Dormientes Ephesi, II, 195.

\LEnt \textit{ahl al-kitāb} v. gens libri.

\LEnt Ahlwardt W. \textsc{xx}-\textsc{xxi}, \textsc{xxii}, \textsc{xxv}, \textsc{lxvi}, \textsc{lxxix}, 312 n. bis, 325 n., 326 n.; II, \textsc{xiii}, \textsc{xv}, \textsc{xvii}, \textsc{xviii}.

\LEnt Aḥmad Bābā II, 323 n.

\LEnt Aḥmad b. al-Hā’im v. Ibn al-Hā’im.

\LEnt Aḥmad b. al-Ḥusayn... az-Zayyāt, Abū Ṭālib \textsc{xviii}, \textsc{xliv}.

\LEnt Aḥmad b. Mūsà b. Shākir v. Banū Mūsà.

\LEnt Aḥmad an-Nahāwandī 211.

\LEnt Aḥmad an-Nāṣirī as-Salāwī \textsc{lxxv}.

\LEnt Aḥmad as-Siǵzī \textsc{xxxiii}.

\LEnt Aḥmad b. Tamīm \textsc{xx}.

\LEnt Aḥmad at-Tayfāshī (Teifascite) II, 331 et n.

\LEnt Aḥmad b. aṭ-Ṭayyib as-Sarakhsī 166 bis, 168 n.

\LEnt Aḥmad b. Yūsuf Ibn ad-Dāyah \textsc{xxviii} n., \textsc{lvii}; II, \textsc{xiii}, 235 n., 354 n.

\LEnt Aḥmad b. az-Zayyāt v. Aḥmad b. al-Ḥusayn.

\LEnt al-Ahwāzī v. Abū ’l-Ḥasan al-Ahwāzī.

\LEnt \textit{aiotarit} \textsc{lxxvi}.

\LEnt Akhashwīros (Xerxes, Assuerus) II, \textit{2} (adn. 192).

\LEnt al-Akhḍarī v. ‘Abd al-Raḥmān.

\LEnt al-Akhṣāṣī (Muḥ. —) \textsc{lxxii}.

\LEnt al-Akhṭal II, 47.

\LEnt \Gr{ἀκτινοβολία} 309.

\LEnt \textit{al-}, articulus, \textsc{xxix}-\textsc{xxx}.

\LEnt \textit{alamar} \textsc{lxxvi}.

\LEnt Albaten Harecensis (al-Battānī) \textsc{xxxv}.

\LEnt Albatene (al-Battānī) \textsc{xlix}.

\LEnt Albaterich, Albaterius \textsc{xxiii}.

\LEnt Albertus Magnus \textsc{xxiv}, \textsc{xxvii}, \textsc{xxxvi}, \textsc{lxviii} n 2.

\LEnt Albettam \textsc{xxiv}.

\LEnt Albohali 247; v. Abohaly.

\LEnt Albohazen Haly filius Abenragel, v. Ibn Abī ’r-Riǵāl.

\LEnt Albrecht K. II, 373.

\LEnt Albubater (Ibn al-Khaṣīb) 247.

\LEnt Albumasar v. Abū Ma‘shar.

\LEnt Alcabitius seu Alchabitius (al-Qabīṣī) 246 et n. 1, 247 et n. 2, 248, 309 (editiones), 311 n., 317 ter; II, 199 n., 310 ter, 311, 313 ter, 326, 339 n., 353, 356 n.

\LEnt \textit{alchinara} \textsc{xxi} n. 4; II, 355.

\LEnt \textit{alchitoth} astrolabii 319.

\LEnt Alchoarismus v. al-Khuwārizmī.

\LEnt \textit{alchochoden} II, 356.

\LEnt \textit{aldebaran}, \Gr{α} Tauri, \textit{125}, 295; II, \textit{156} (et 280 lin. 1), \textit{178}; eius color II, 283-284, 287 plur., 289. — Hyades II, \textit{156}, 284 n. 4.

\LEnt Alexander Conditor (al-Iskandar al-bannā’) II, \textit{2} (adn. 194).

\LEnt Alexander Macedon (al-Iskandar al-Māqadhūnī, II, \textit{2}; v. aera.

\LEnt Alexander Magnus, v. Dhū ’l-qarnayn.

\LEnt Alexander (Aleksandros) filius Mammaeae II, \textit{2} (adn. 192, 194-195, et \textsc{xxix}).

\LEnt \textit{alferath} astrolabii 319.

\LEnt Alfraganus v. al-Farghānī.

\LEnt \textit{algol} v. \textit{ra’s al-ghūl}.

\LEnt Algorismus v. al-Khuwārizmī.

\LEnt Alhazen v. Ibn al-Haytham.

\LEnt Alheitam v. Albettam.

\LEnt alhidada astrolabii \textit{91} (lin. 4, 8, ult.); dioptra ad metiendas diametros corporum caelestium \textit{123}; aptata triquetro \textit{143-144}; II, \textsc{xxvi} n.

\LEnt alhidada longa, duae alhidadae longae v. triquetrum.

\LEnt ‘Alī b. Abī ’l-Qāsim al-Bayhaqī \textsc{xi}, \textsc{xii}.

\LEnt ‘Alī b. Aḥmad b. Muḥ. ash-Sharqī aṣ-Ṣafāqusī II, 48.

\LEnt ‘Alī b. Aḥmad an-Nasawī v. an-Nasawī.

\LEnt Ali Bey el Abassi i. q. Badia y Leblich.

\LEnt \Nal{376}‘Alī b. ‘Īsà al-Asṭurlābī \textsc{xiv} n. 3, 157 (ubi perperam Mūsà), 211.

\LEnt ‘Alī an-Nabtītī II, 356.

\LEnt ‘Alī Qūshǵī 286.

\LEnt ‘Alī b. Riḍwān (Haly Heben Rodan) \textsc{xxiii}, \textsc{xxviii} n. 1, \textsc{lvi}, \textsc{lxxix}, 305, 306, 311, 325 n.; II, \textsc{xv}, 280, 289 n., 309 n., 310, 311, 354 n.

\LEnt ‘Alī b. Ziyād at-Tamīmī Abū ’l-ḥasan 218 n. 4.

\LEnt Alkasem filius Achasith (al-Ḥasan b. al-Khaṣīb) \textsc{lvi}, 247 n. 8.

\LEnt Alkindus v. al-Kindī.

\LEnt ‘Allāmī v. Abū ’l-faẓl.

\LEnt \textit{almagesti parvum} vel \textit{minus}, liber, \textsc{xxvi}-\textsc{vii}, \textsc{xxxv}, \textsc{xxxvi} lin. 12, \textsc{lxxiii}.

\LEnt Almansor astrologus \textsc{lvi}.

\LEnt \textit{almehuar} astrolabii 319.

\LEnt Almeon 157. — Cfr. \Name{Steinschneider}, \textit{Études sur Zarkali}, Bull. di bibliogr. delle scienze matem., XX, 1887, 593-596.

\LEnt \textit{almereg} \textsc{lxxvi}.

\LEnt \textit{almicatil} \textsc{lxxvi}, \textsc{lxxviii}.

\LEnt Almoravidae II, 218.

\LEnt \textit{almugea} \textsc{xxi} n. 4.

\LEnt \textit{almustaim} \textsc{lxxvi}.

\LEnt Alpetragius (al-Biṭrūǵī) 299, 303, 304 bis.

\LEnt Alphonsus \textsc{x}, Castiliae rex, \textsc{xxxvi}, \textsc{lvii}, 325 n. 2. V. etiam Libros del saber et Tabulae Alphonsinae.

\LEnt \textit{alphorat} astrolabii 319.

\LEnt altitudo in primo verticali (quae azimuth non habet) 25 n. 1; v. altit. Solis.

\LEnt altitudo astrologica planetarum, Solis, Lunae II, 313.

\LEnt altitudo cuiuslibet gradus eclipticae \textit{79} (adn. 256).

\LEnt altitudo gradus eclipticae culminantis \textit{79} lin. 27-33 = altitudo Solis meridiana.

\LEnt altitudo initii Arietis (90° — \Gr{φ}) \textit{21} lin. 1-2; supputata \textit{29} lin. 38-42, \textit{30} lin. 14-15; \textit{36} lin. 20-21.

\LEnt altitudo Lunae consistentis in ecliptica \textit{79} (adn. 256); correctio pro Luna extra eclipticam v. distantia zenithalis; quando melius observanda \textit{85} (adn. 264); altitudo apparens \textit{34} lin. 27-34.

\LEnt altitudo poli borealis (= latitudo urbis) ab incremento diei longissimi deducta \textit{21} (adn. 179); ab altitudine Solis meridiana \textit{29-30} (adn. 189); a tabulis geographicis \textit{30} lin. 1-3. — Ex ea incrementum diei longissimi elicere \textit{21-22} (adn. 180); tabulae II, \textit{59} (adn. 221).

\LEnt altitudo Solis a gnomonis umbris deducta \textit{22} (adn. 180-181); a tabulis \textit{22-23} et II, \textit{60} (adn. 221); ab horis elapsis diei \textit{31} (adn. 192); in primo verticali \textit{25-26} (adn. 186-187), \textit{136} et n. 1. — Altitudinis azimuth \textit{23} (adn. 183-185). — Altitudo Solis meridiana ex \Gr{φ} et Solis declinatione eruta \textit{30} (adn. 189) = alt. gradus eclipticae culminantis.

\LEnt altitudo stellae in meridiano \textit{33-34}; alt. ex horis elapsis noctis eruta \textit{34-35} (adn. 196).

\LEnt Amari M. 18 n. 12; II, 201 bis, 202 n. ter.

\LEnt Amirucius G. 203-204.

\LEnt Ammonius \textsc{xxxv} n. 5; II, 196 bis.

\LEnt amplitudo ortiva et occidua (\textit{sa‘at al-mashriq} \textit{wa ’l-maghrib}) seu azimuth ortuum occasuumque punctorum eclipticae \textit{20}, 177 n. 1; tabula pro septem climatibus II, \textit{92} (adn. 232-235 et \textsc{xxx}); ampl. punctorum solstitialium (ampl. solstitialis) ex incremento longissimi diei eruta \textit{20} lin. 22-30 (adn. 177-178); puncti cuiuslibet eclipticae ex increm. diei longissimi \textit{20} lin. 34-41 (adn. 178); ex altitudine poli seu lat. urbis \textit{21} (adn. 178); \textit{23} lin. 25-28; per sphaeram armillarem \textit{142}.

\LEnt ‘Amr b. al-‘Āṣī II, 43 n. 178.

\LEnt ‘Amr b. Mattà II, \textsc{xxviii}.

\LEnt anaereta (\Gr{ἀναιρέτης}), promissor 314, 315.

\LEnt Anaritius v. an-Nayrīzī.

\LEnt Anastās al-Karmalī \textsc{xv} n. 3.

\LEnt Andréossy II, 45.

\LEnt Andres G. \textsc{xli} n. 1.

\LEnt Andromedae constellatio II, \textit{154} (cum add. 279).

\LEnt Angelitti F. II, \textsc{xvi}; v. quadrans.

\LEnt angulus v. paxillus.

\LEnt angulus horarius v. arcus revolutus sphaerae. distantia Solis a medio Caelo, horae diei elapsae.

\LEnt angulus latitudinis et longitudinis (ang. eclipticae cum verticali Lunae) supputatus pro \Nal{377}{☾} in eclipt. consistenti \textit{80} lin. 6 seqq. (adn. 257); pro {☾} in ascendente simul et ecliptica \textit{81} (adn. 258); pro {☾} in meridiano et ecliptica simul \textit{81-82} (adn. 258-259); eius correctio pro {☾} extra eclipticam \textit{82} (adn. 260-266).

\LEnt angulus orientis seu orientalis II, 257 n.

\LEnt anni quatuor partes \textit{5} (lin. 27), \textit{6}; ipsarum longitudines ab al-Battānī observatae \textit{43} (adn. 212-213).

\LEnt anni collecti et expansi, quid II, 199.

\LEnt anni hegirae, eorum initia a me iuxta astronomicum Arabum usum indicata VIII n. 5.

\LEnt anni integri (\textit{sinūn tāmmah}) = anni tropici \textit{128}, \textit{148} (et n.); II, 295.

\LEnt anni siderei longitudo iuxta veteres Aegyptios Babyloniosque astronomos \textit{40} (cum add. \textsc{lxxiii} et adn. 204-209); iuxta astrologos qui trepidationem profitebantur \textit{127} (cfr. annus tropicus); iuxta veteres Indos et Persas 206-208, 209.

\LEnt anni tropici longitudo iuxta Hipparchum et Ptolemaeum \textit{40-42}, \textit{127}; iuxta al-Battānī \textit{42}, \textit{127}; iuxta Arabes ante eum 210-211; iuxta astrologos qui trepidationem profitebantur \textit{127} (adn. 304, cfr. 204-209); — eius conversio in annos Iulianos v. revolutiones annorum.

\LEnt annus Aegyptius seu vagus \textit{70} lin. 31 et ult.

\LEnt annus Arabum lunaris \textit{66}; v. signa.

\LEnt annus Coptorum i. q. annus Romanus sed a 29 Augusti mensis computatus \textit{67} lin. 19-20, \textit{68} lin. 23 sqq., \textit{69} lin. 7-21. — Sed « anni Coptorum » sunt anni vagi ab epocha aerae Dhū ’l-qarnayn \textit{70} lin. 30 sqq., \textit{71} lin. 1, \textit{92-93}, cfr. II, 205.

\LEnt annus fictus a 1 ādhār (Martii) ordiens 246; t. II, 222-223 ac potissimum II, 227.

\LEnt annus Iudaicus \textsc{xxxiii}.

\LEnt annus peregrinus i. e. Romanus Hispaniae.

\LEnt annus Persarum \textit{67}; II, 314; v. signa.

\LEnt annus Romanus (Iulianus) a 1 Septembris computatus \textit{67}, \textit{68}; v. signa. — A 1 Octobris II, 302 (adn. 316). — Annus Romanus Hispaniae, annus peregrinus II, 302 (adn. 314-316).

\LEnt anomalia, duplicem habet sensum 213; v. Sol, Luna, planetae.

\LEnt Antiqui v. Veteres.

\LEnt Antoninus (Anṭūnīnūs) \textit{41}, \textit{124}.

\LEnt Antonius N. \textsc{lvii}; II, \textsc{viii} et n.

\LEnt d’Anville II, 42, 45.

\LEnt \textit{anwā’}, occasus cosmici stationum lunarium, 297 (et n. 1).

\LEnt \textit{al-‘anz}, \Gr{α} Aurigae, II, \textit{150} (Vh. 279 al-‘ayyūq), \textit{178}.

\LEnt \Gr{ἄφεσις} II, 354 n.

\LEnt apheta (\Gr{ἀφέτης}) 313-314, 315; v. significator. — Locus apheticus seu hilegialis 313.

\LEnt Apianus P. (Peter Bienevitz 1495-1552) 252 n. 1, 313 n.

\LEnt apogeum excentrici et epicycli eadem voce ab al-Battānī designatum \textsc{xlii} n. 1. — V. Sol, Luna, planetae.

\LEnt Apollinis caput, \Gr{α} Geminorum II, \textit{182} (adn. 290-291).

\LEnt Apollonius Pergaeus II, 342.

\LEnt Apollonius Tyaneus \textsc{xxxi}; II, \textsc{xvi}.

\LEnt apparitiones v. figurae novem, planetae.

\LEnt applicatio (coniunctio planetarum per coniunctionem propriam aut per quemcumque quatuor aspectuum) \textit{129-131}; quando planetae applicaturi dicuntur \textit{130} lin. 6-9, \textit{130-131} (adn. 305); vis luminis in applicationibus \textit{130} (adn. 305-306).

\LEnt Apseudes (Afsawdis) rex \textit{41}.

\LEnt Aquarii stellae II, \textit{164-166} (et add. 281).

\LEnt Aquilae stellae II, \textit{152} (et add. 279).

\LEnt Arae stellae II, \textit{175} (et add. 283).

\LEnt Arabes cur novilunium accurate observent \textit{85} (adn. 265-266 et add. \textsc{lxxv} ac II, \textsc{xvii}); eorum calendarium \textit{66-71} etc. (v. aera, annus).

\LEnt Aratus 300 n. 4, 327.

\LEnt Archimedes \textsc{xxiv}, 9 n.

\LEnt Arcturus, \Gr{α} Bootis, v. as-Simāk ar-rāmiḥ.

\LEnt arcuatio chordarum vel sinuum, quid \textit{11}; ascensionum, quid \textit{28} lin. 15.

\LEnt arcus v. chordae, sinus.

\LEnt arcus apparitionis planetarum \textit{117}; II, 259, 260, 261; — fixarum \textit{120} (adn. 285-286); — Lunae novae v. Luna nova. — Cfr. arcus visionis.

\LEnt \Nal{378}arcus depressionis 269 (et n. 1), 270-271.

\LEnt arcus diurnus aut semidiurnus Solis, e tabulis ascensionum duplici modo erutus \textit{28-29}; e temporibus horariis \textit{29}; definitus \textit{32} lin. 31-32; maximus vel minimus ex data \Gr{φ} \textit{21-22} (adn. 180).

\LEnt arcus diurnus aut semidiurnus stellae e declinatione captus \textit{32} (adn. 195).

\LEnt arcus lucis 269, 270.

\LEnt arcus Lunae in eclipsibus {☾} \textit{99-100} (adn. 275-276); in eclipsibus {⊙} \textit{109}.

\LEnt arcus morae 269 n. 1, 270.

\LEnt arcus revolutus sphaerae ab ortu Solis \textit{30} (adn. 189-191); ab occasu Solis \textit{34}; ab ortu stellae \textit{34} (adn. 195-196); in parte anni tropici excedente 365 dies II, \textit{188} (adn. 295).

\LEnt arcus Solis in eclipsibus {⊙} \textit{109}.

\LEnt arcus umbrae in eclipsibus Lunae \textit{99-100} (adn. 275-276).

\LEnt arcus versus (arcus respondens dato sinui verso) \textit{30–31}, \textit{34}.

\LEnt arcus visionis II, 256-257.

\LEnt Argelander Fr. W., passim in notis II, 144-177, 273, 274-277.

\LEnt argestes (\textit{arghesṭūs}) II, \textit{92} (adn. 234).

\LEnt argumentum (\textit{ḥiṣṣah}) azimuthi 183; — declinationis Solis aut eclipticae \textit{13}; — diversitatis diei in quadrante v. dies.

\LEnt argumentum i. q. anomalia apud nonnullos II, 226.

\LEnt ‘Arīb, annales et glossarium, \textsc{xx} n. 1; II, 40, 322.

\LEnt ‘Arīb b. Sa‘d 297.

\LEnt Arietis stellae II, \textit{155} (cum add. 279).

\LEnt Aristarchus 208, 252; II, \textsc{xxvii}.

\LEnt Aristoteles 173, 272 (add. \textsc{lxxv}), 286.

\LEnt Aristyllus 299.

\LEnt Armanus \textsc{xxxv} n. 5; v. Humenus.

\LEnt Arogus rex II, \textit{2} (adn. 193).

\LEnt Arsames (unde Arsaḥ, Arsakh?) II, 194.

\LEnt Arses (Arsīs, Narses, Oarses) II, 193.

\LEnt Arsisochus II, 193.

\LEnt \textit{Art de vérifier les dates}, liber 244 n. 2.

\LEnt Āryabhaṭa 293, 303 n. 1.

\LEnt \textit{ārya–siddhānta}, duo libri 206.

\LEnt Arzachel (Arzechel etc.) v. az–Zarqālī.

\LEnt Aṣbagh b. as-Samḥ v. Ibn as-Samḥ.

\LEnt ascendens (\textit{ṭāli‘}) ex arcu revoluto sphaerae cognoscere die \textit{30} lin. 36-38, nocte \textit{34}; uberiora praecepta \textit{73}; ex distantia {⊙} a linea medii Caeli \textit{31} lin. 1-5; ex observatione {☾} aut alterius sideris \textit{34}; tempore nativitatis \textit{128-129}, \textit{148}.

\LEnt ascensiones\PrNote{1}{378}{A Graecis et Arabibus intelliguntur ascensiones (obliquae aut rectae) Solis et punctorum eclipticae. Ascensiones siderum extra eclipticam consistentium per periphrases designantur ut monui II, 343. } in climatibus (ascensiones obliquae) \textit{27-28} (adn. 187-189); tabulae II, \textit{65-66} (adn. 222). Azimuth earum v. amplitudo.

\LEnt ascensiones in sphaera recta (ascensiones rectae) \textit{13-14}; commodi causa in tabulis a Capricorni initio numeratae \textit{14} (adn. 163-164, cum add. \textsc{lxxii} et II, \textsc{xvii}, \textsc{xxiv}), 325; tabulae II, \textit{61-64} (adn. 221-222); tabulae pro decadibus graduum eclipticae, initio a 0° Arietis sumpto, II, \textit{58} (adn. 221), ipsarumque usus \textit{150}; aequantur descensibus oppositorum punctorum \textit{27} lin. 14-16 (cum emend. II, \textsc{xx}); aequantur ascensionibus in paxillo medii Caeli et paxillo Terrae (i. e. in meridiano) \textit{132} et n. 2 (cfr. 163-164).

\LEnt ascensiones rectae stellarum v. stellae; — formulae nostrae, datis \Gr{λ} et \Gr{β}, II, 291.

\LEnt ascensiones in sphaerae quartis quae quatuor paxillis intercipiuntur (i. q. directio significatoris) duplici ratione supputatae \textit{131-134} (adn. 314-317).

\LEnt ascensionum arcuatio, quid \textit{28} lin. 15.

\LEnt ascensionum rectarum et obliquarum differentia, differentia ascensionalis v. dies.

\LEnt ascensionum tempora (gradus, minuta etc. aequatoris), II, 336.

\LEnt ascensus graduum eclipticae v. ortus.

\LEnt ascensus et descensus ordo v. ordines.

\LEnt Aselli, \Gr{γ} et \Gr{δ} Cancri, v. al-ḥimārāni.

\LEnt Ashenton J. v. Iohannes Anglicanus.

\LEnt \textit{aṣl} in chronologicis v. origo.

\LEnt aspectus (oppositio, trinus, quadratura, sextilis), quid \textit{129}, \textit{130} lin. 6–8; cur aspectus fiant \Nal{379}etiam si latitudo planetarum negligatur \textit{129} lin. 30–31; calculus radiationum in aspectibus \textit{131} (adn. 307-309).

\LEnt Assemani (as-Sam‘ānī) Ios. Sim. \textsc{xiii} n. 6; II, \textsc{xxix}.

\LEnt Assemani Sim. \textsc{xli} n. 1.

\LEnt Assemani Steph. Evodius \textsc{lxvi}, \textsc{lxvii}; II, \textsc{xii} bis, \textsc{xv}.

\LEnt Assyriorum reges II, \textit{1-2}.

\LEnt astrolabium \textit{91} bis, \textit{142} lin. 4; eius polus, equulus, ansa \textit{141} lin. 34-38 (adn. 319); pinnulae \textit{143}; eius polus \textit{144} lin. 1, 7; astrolabium sphaericum (\Gr{ὄργανον ἀστρολάβον}) 320; — urbes quae solent indicari in astrolabiis Hispano-Arabicis et Africanis II, 218; — descriptio poetica II, \textsc{xvii}-\textsc{xviii}.

\LEnt astrologi (\textit{aṣḥāb aṭ-ṭilsamāt}), de trepidatione fixarum \textit{126-127} (adn. 298-303); annus tropicus eorum \textit{127} (adn. 304, cfr. 204-209). — Astrologi Ḥarrānenses \textsc{xliv}.

\LEnt astrologica in libris astronomorum et Albatenii \textsc{xlv}.

\LEnt astrologica II, 299 (adn. 309-314); v. directio, proiectio radiorum, domus.

\LEnt astronomi khalifae al-Ma’mūn v. al-Ma’mūn.

\LEnt astronomia, eius excellentia \textit{5}; perfectibilis semper \textit{5}; libri de ea \textit{5}; astronomi \textit{9}; astronomi post Ptolemaeum \textit{120-123}; boni astronomi qualitates \textit{139}; astronomi Arabico-Occidentales II, 226.

\LEnt ‘Atāb ad-dīn 154 n.

\LEnt \textit{atazir}, \textit{ataçir}, \textit{athacir} 314.

\LEnt \textit{attacium} in Tabulis Alphonsinis II, 231.

\LEnt Attarathyh (Aristotue) II, 310.

\LEnt Aurigae stellae II, \textit{150-151} (et add. 279).

\LEnt Autolycus 285.

\LEnt Avenares, Avenezra v. Abrāhām ben ‘Ezrā.

\LEnt \textit{Avestā} liber 250.

\LEnt \textit{awǵ}, apogeum excentrici \textsc{xlii}.

\LEnt \textit{al-‘awwā’}, statio lunaris, \textit{125}.

\LEnt \textit{āyīn-i-akbarī} liber v. Abū ’l-faẓl ‘Allāmī.

\LEnt al-‘Aynī \textsc{x}.

\LEnt al-‘Ayyāshī II, \textsc{xxix}, \textsc{xxx} n.

\LEnt \textit{al-‘ayyūq}, Capella, \Gr{α} Aurigae, \textit{178}, 279.

\LEnt \textit{azara} \textsc{lxxvi}.

\LEnt azimuth altitudinis Solis (aut puncti eclipticae cuiuslibet) \textit{23} (adn. 183); horarum v. horae; meridiei, stilo aut calculis repertum \textit{24-26}; ortuum et occasuum signorum v. amplitudo; Lunae \textit{35}, \textit{90-91}; qiblae \textit{136-137} (adn. 318-319 emendanda iuxta II, \textsc{xxvii}); obscuritatis et emersionis v. eclipses Solis et Lunae; stellae, ex altitudine et declinatione erutum \textit{35}; umbrae \textit{23}. — A linea E-W numeratur 101 n. 8, 184.

\LEnt Babylonii et Chaldaei (\textit{ahl bābil}) \textsc{xxix}, \textit{40} (add. \textsc{lxxiii}, adn. 204-206, 208-209), 66 n., 216, 218, 236 n. 2, 250, 251 et n. 1, 292 n., 297, 299, 300, 301 bis, 302, 304; II, \textsc{xix} bis, 256, 309, 310, 311, 312.

\LEnt Badia y Leblich D. II, 38.

\LEnt \textit{bahrām} II, 308 n.

\LEnt Baily Fr. \textsc{xvii} n. 1; II, 144-177 (praesertim 145 bis, 147, 151, 155, 156, 159, 164, 165, 168, 170, 174 ter, 175 bis), 184 bis, 185 quinquies, 186, 270-271, 272 plur., 273 plur., 276, 277 bis, 280 ter, 284 n., 285 n.

\LEnt Bailly J. S. \textsc{xiv} n. 2, \textsc{xl}, 56 n., 205, em. 216.

\LEnt al-Balādhurī 18 n. 11; II, 47, 49.

\LEnt al-Bal‘amī II, 313.

\LEnt \textit{al-baldah}, statio lunaris \textit{125} (adn. 296).

\LEnt Baldi B. \textsc{vii} n. 2 (editiones), \textsc{xxviii} ter, \textsc{lxxviii}, 158 n. 5; II, \textsc{xi}, 196.

\LEnt Baltasar II, 192 n.

\LEnt Baneth E. \textsc{xxxiv} n. 4.

\LEnt Banū Amāǵūr 159, 211, 214.

\LEnt Banū Hāshim II, \textit{5} (adn. 198).

\LEnt Banū Hilāl II, 199 n.

\LEnt Banū Mūsà ibn Shākir \textsc{xlii}, 159 et n. 1, 160, 208 n. 4, 211, 214, 292. — Muḥ. b. Mūsà b. Shākir 208 bis, 312 n. 4. — Aḥmad b. Mūsà 208, 211, 214.

\LEnt Banū az-Zayyāt \textsc{viii}, \textsc{xvii}-\textsc{xviii}.

\LEnt Bar ‘Alī II, \textsc{xxix}, 384.

\LEnt Bar Bahlūl II, 192 n.

\LEnt Bardesanes II, \textsc{xix}, 312, 331.

\LEnt Bareni \textsc{xxviii}.

\LEnt Barhebraeus \textsc{lxv}, 45, 159, 169 ter, 177, 182, 216 n. 5, 236 bis, 242, 284, 292, 297, 299 ter, 321; II, \textsc{xvii}, \textsc{xxv}-\textsc{xxvii}, 255, 280, 287-288, 312, 334, 339, 353. — Graecum linguam ignorans aut perpaucum callens II, \Nal{380}287, 288 n. — Eius Chronicon Syriacum II, \textsc{xxix}, 193 bis. — Arabice scribens v. Abū ’l-faraǵ.

\LEnt Barthold V. 172 n. 8.

\LEnt Bashyaṣī v. Ēliyyāh.

\LEnt \Gr{βασιλίσκος} et corrupte \Gr{βασιλικός}, Regulus, \Gr{α} Leonis II, 280.

\LEnt Basset R. 171 n. 3; II, \textsc{xxix} bis, \textsc{xxx}.

\LEnt Bates Henr. \textsc{xxxv}, 308-309, 314-315.

\LEnt \Gr{βαϑμός} 13 n. 2 (add. \textsc{lxxi}), v. ordines.

\LEnt al-Battānī, vita ab Arabibus narrata \textsc{vii}-\textsc{xi}; observationes in has notitias \textsc{xi}-\textsc{xix}; nominis origo ignota \textsc{xii}-\textsc{xiv}; pater eius \textsc{xiv}; Sabiusne fuerit \textsc{xiv}-\textsc{xvi}; fueritne ex ash-Shu‘ūbiyyah \textsc{xliii}-\textsc{xliv}; liber de ascensionibus signorum in Caeli quartis \textsc{xix}, 315; liber de quantitatibus applicationum \textsc{xix}-\textsc{xx}; commentarius in Tetrabiblum \textsc{xx}-\textsc{xxiii}; novem scripta ei false tributa \textsc{xxiii}-\textsc{xxxi}; opus astronomicum \textsc{xxxi}- \textsc{xxxii}; iudicia de eo Orientalium et Occidentalium \textsc{xxxii}-\textsc{xli}; iudicium nostrum \textsc{xli}-\textsc{xlix} (emend. II, \textsc{xvi}-\textsc{xvii}); duae Latinae versiones \textsc{xlix}-\textsc{lvi}; versio Hispanica \textsc{lvii}-\textsc{lx} (cum emend. II, \textsc{vii}-\textsc{viii}); codex Escurialensis \textsc{lx}- \textsc{lxii} (et II, \textsc{viii}); ratio editionis et versionis \textsc{lxii}-\textsc{lxiv} (et II, \textsc{vi}-\textsc{viii}); quali ratione librum confecerit \textit{5-6}; observationes eius caelestes \textit{42}, \textit{43}, \textit{44}, \textit{52} lin. 3-5, \textit{56-57}, \textit{58}, \textit{59} lin. 4-6, \textit{60-61}, \textit{65-66} etc.; — loci eius adducti ab Abrāhām bar Ḥiyyā 287, 302-303; ab Alpetragio 299; a Bate 308-309; ab al-Bīrūnī 239, 266; ab Ibn Hibintà 288-289; ab Ibn Yūnus 158, 214, 235, 261, 283, 306; ab al-Khāzinī 161, 269-270; in Libros del saber de astronomia 158, 249, 308 quater; ab al-Mas‘ūdī 166 n.; II, 197; a Rabiçag de Toledo 158; a Santritter 281 (cfr. add. \textsc{lxxv}); a Sams Puchare II, 223; ab aṣ-Ṣūfī 295-296, 297-298; II, 162 (n. 20), 163, 174; a Thābit b. Qurrah 301-302 (emend. \textsc{lxxviii}-\textsc{lxxix}); a Tychone Brahe 290, 294; a Yōsēph ben Elī‘ezer 293; ab az-Zarqālī 217, 240, 308. — Eius elementa apud al-Ǵaghmīnī, Ibn as-Samḥ, al-Kharaqī 240. — Cfr. Plato Tiburtinus, ar-Raqqah, Versio Hispanica.

\LEnt \textit{al-Bayān al-mughrib} liber II, 344.

\LEnt \textit{al-bayḍah} v. globus caelestis.

\LEnt al-Bayḍāwī II, 195.

\LEnt Bayer J., eius litterae mendosae in constellatione Arae II, 175; eius litterae II, 272-273.

\LEnt al-Bayhaqī v. ‘Alī b. Abī ’l-Qāsim.

\LEnt \textit{beibeniae} stellae \textsc{xxx} n. 8.

\LEnt Beigel G. W. S. II, 333.

\LEnt al-Bekrī II, \textsc{xii}, 39, 40, 41.

\LEnt Beleni, Belini (Apollonius Tyaneus) \textsc{xxxi}.

\LEnt Belot J. B. II, 355.

\LEnt Belshaṣṣar (Baltasar, Nericasolassarus) II, 192 et n.

\LEnt Bēlṭĕshaṣṣar II, 192 n.

\LEnt Benfey Th. 207.

\LEnt van Berchem M. II, 38, 370.

\LEnt Bereni \textsc{xxviii}.

\LEnt Bessel Fr. W. 159, 292 n. 3.

\LEnt Betelgeuze, \Gr{α} Orionis v. mankib al-ǵawzā’.

\LEnt Bethen, Bethem \textsc{xxviii}-\textsc{xxxi}; II, \textsc{xvi}.

\LEnt Béziat L. \textsc{lvi} n. 2.

\LEnt Bhāskara v. Siddhānta-śiromaṇi.

\LEnt \textit{bhukti} II, 324.

\LEnt Bianchini G. \textsc{xxxviii} n. 6, 198 (cum emend. \textsc{lxxiii}).

\LEnt Björnbo A. A. II, \textsc{xvi}, em. 269-270; v. Tabulae Pisanae, Thābit.

\LEnt Biot J.-B. 244.

\LEnt al-Bīrūnī, \textsc{xxxiii} ter, \textsc{lxx}. Eius \textit{Canon Mas‘ūdicus} 171 n. 6, 312; II, \textsc{xiv}, 193; — \textit{India} \textsc{lxv}, 165, em. 170 n. 8, 207, 213, 217 n., 284, 287-288, 292; II, \textsc{xxviii}, 313 n., 324, 329 n., 331; — \textit{Chronologia} \textsc{xxvi}, \textsc{lxv}, \textsc{lxxiii}, \textsc{lxxiv} lin. 5, 67 n., 68 n., 207 quater, em. 208 n. 4, 215 bis, 216 n., 217 n., 218 n., 221, 243, 245 bis, 261, 292, 297, 301 (cfr. \textsc{lxxviii} et II, \textsc{xix} em.), 304, 323; II, \textsc{xxi}, 191 bis, 192 plur., 193 plur., 194 plur., 195, 200 bis, 201 ter, 316, 322, 329 n., 334, 335, 337 n., 345 n., 353 bis, 354 n , 355; — \textit{libellus astronomicus} \textsc{lxv}, 214, em. 239 bis, 288, 292 n.; II, \textsc{xxvi} n., \textsc{xxvii}; — liber \textit{at-tafhīm} II, 287, 330, 339, 342; — liber\textit{t asṭīḥ aṣ-ṣuwar} \textsc{xxxiii} (cfr. add. II, \textsc{xvi}); — liber \textit{de fundamentis tabularum al-Khuwārizmī} Hebraice versus II, 373 n.

\LEnt \Nal{381}al-Biṭrūǵī v. Alpetragius.

\LEnt Blanchet II, 218 n.

\LEnt Blanchinus v. Bianchini.

\LEnt Blanco Soto \textsc{xx}.

\LEnt Blochmann H., em. 51 bis, em. 243 n. 3.

\LEnt Bode J. E. II, 272.

\LEnt Boetem \textsc{xxviii}.

\LEnt Boll Fr. II, \textsc{xvi}, \textsc{xix} bis, 269 et n. 3, 291 bis, 312 plur., 313, 351, 352 bis.

\LEnt Bonatti (Bonatus) G. \textsc{xlii}-\textsc{xliii} n., 247 et n. 9; II, 349 n.

\LEnt Boncompagni B. \textsc{xxix} n. 2, \textsc{xxxv} n. 2, \textsc{li}, \textsc{lvi}.

\LEnt Bonfils v. ‘Immānū’ēl ben Ya‘ăqōb.

\LEnt Bootis stellae II, \textit{147} (cum add. 278). — Cur constellatio \textit{al-‘awwā’} vel \textit{aṣ-ṣayyāḥ} appelletur II, 347 n. 4.

\LEnt de Borbon F. \textsc{lxii}.

\LEnt Bosmans H. II, \textsc{x}.

\LEnt Bouché-Leclercq A. 129, 130 ter, 250, 251, 301, 305, 309 bis, 312, 314 bis; II, \textsc{xx} n., 196, 309 ter, 310 n., 312 bis, 313 bis, 330-331, 339 n., 355, 356, 357 n.

\LEnt Bozorg (\AR{بزرك}) b. Shahriyār 170.

\LEnt Brahe Tycho \textsc{xxxviii}, 162, 214, 223, 224, 264, 290, 294; II, 225 n.

\LEnt Brahmagupta 207, 217, 218, 293; v. Brahmasiddhānta.

\LEnt \textit{Brahma-siddhānta} liber 155, 206, 207 bis, 217, 218, 293.

\LEnt Brandel R. A. II, 47, 48 bis.

\LEnt von Braunmühl A. \textsc{xxxviii} bis, \textsc{xl}, \textsc{xlvi}, \textsc{xlviii}, 154 ter, 155 bis, 156 bis, 181, 182 bis, 183, 185 bis, 186, 191, 203 n. 1; II, \textsc{x}.

\LEnt Brockelmann C. \textsc{vii}, \textsc{xv} n. 4, \textsc{xvii} n. 3, \textsc{xxv}, \textsc{xxvi} n. 2, \textsc{xxxiii} n. 4, \textsc{lxvi}; II, \textsc{x}, \textsc{xiv} n. 1 et 5, em. \textsc{xviii} n., em. \textsc{xxii} n., em. \textsc{xxiv} n., em. 196 n., 323 n., em. 325 n.; v. al-Ǵayhānī.

\LEnt Browne Ed. \textsc{xxvi} n. 2.

\LEnt Brun J. II, 355 n.

\LEnt \textit{al-bu‘d al-awsaṭ} \textsc{xlv} (cfr. \textsc{xlii} n. 1).

\LEnt \textit{Bughyat aṭ-ṭālib} liber II, \textsc{xiii}.

\LEnt \textit{buht}, \textit{buth} \textsc{xliii}.

\LEnt al-Bukhārī II, 196 n.

\LEnt Bukhtanaṣṣar primus v. Nabonassar.

\LEnt Bukhtanaṣṣar tertius, Nabocolassarus II, \textit{1} (adn. 192).

\LEnt Bullialdus (Boulliau) Ism. \textsc{xxxi} n. 5, 159 n. 8, 214, 292 n. 7; II, 225 n.

\LEnt \textit{bulūqāmos}, constellatio Comae II, \textit{159}.

\LEnt al-Būnī \textsc{lxvi}, \textsc{lxxviii}, \textsc{lxxix}.

\LEnt Burgess E. 155, 217 bis.

\LEnt Burgess J. 206.

\LEnt \textit{al-buṭayn} \textit{125}, 295 (add. II, \textsc{xxi}).

\LEnt Byzantini an Albatenium cognoverint \textsc{xxxvii}; Romani ab Arabibus vocati II, 203.

\LEnt Caelum imum, « paxillus Terrae » 248.

\LEnt Caelum medium, \Gr{μεσουράνημα}, « paxillus medii Caeli » 248.

\LEnt calculatores (\textit{aṣḥāb al-ḥisāb}) \textit{22} lin. 17.

\LEnt \textit{Calendrier de Cordoue} liber 297; II, 354.

\LEnt Callippus 300 n. 4.

\LEnt Camaterus Ioh. II, 312 n.

\LEnt Campanus (Giov. Campano) 247 bis.

\LEnt Canal J. \textsc{lxxiii}.

\LEnt Cancri stellae II, \textit{158} (et add. 280).

\LEnt Canis maioris stellae II, \textit{171-172} (et add. 282).

\LEnt Canis minoris stellae II, \textit{172} (et add. 283).

\LEnt canna perforata v. tubus.

\LEnt \textit{Canon regum} Ptolemaei eiusque continuatorum II, 191-196.

\LEnt Canopus stella v. Suhayl.

\LEnt Cantor M. \textsc{xl}, 154 ter, 155, 156, em. 184-185, em. 191, 203 n. 1, 326 n.

\LEnt Capella sidus v. al-‘anz.

\LEnt Capella v. Martianus.

\LEnt caput Lunae \textit{50}, \textit{75-76} (adn. 250).

\LEnt carbas (?) ventus II, \textit{92} (adn. 235).

\LEnt cardines geniturae 248.

\LEnt Carra de Vaux \textsc{xliii} n. 6, 161 n. 2, 183, 224 bis, 248; II, 196 n.

\LEnt Casiri M. \textsc{viii} n. 2 et 13, \textsc{ix} n. 2, \textsc{lxi} n. 2, \textsc{lxvi}, 160, 303 n. bis, 308, 310 n. 1; II, \textsc{xiii}, 353.

\LEnt Cassianus II, 45.

\LEnt Cassiopeae stellae II, \textit{149-150} (et add. 279).

\LEnt casus astrologicus II, 314.

\LEnt \textit{Catalogus codd. astrolog. Graecorum} \textsc{xxxi} n. 5, \textsc{xxxv} n. 5, \textsc{xliv}, \textsc{lxxi}; II, \textsc{xix}, 196 bis.

\LEnt \textit{catha} 165.

\LEnt cauda Lunae \textit{50}, \textit{76} (adn. 250).

\LEnt Caussin \textsc{xxxii} n. 3, \textsc{lxvi} (cfr. II, \textsc{xvii}), 42 n. 2, \Nal{382}44 n. 3, 157 n. 4 et 5, 158, 159 plur., 209 n. 3, 210-211, 213, 214 plur., 216, 218, 219 plur., 221, 224, 226, 235, 239, em. 241, 242, em. 261 bis, em. 283 n., 292 n. bis, 293 bis, 298, 306; II, 48.

\LEnt Caussin de Perceval A. P. II, 200.

\LEnt el-Cazwini v. al-Qazwīnī.

\LEnt Cedrenus II, 203.

\LEnt Censorinus 67 n. 5.

\LEnt Centauri stellae II, \textit{173-174} (et add. 283).

\LEnt \textit{Centiloquium Bethem} \textsc{xxviii}-\textsc{xxxi}.

\LEnt \textit{Centiloquium} Ptolemaei v. Ptolemaeus.

\LEnt centrum (\textit{markaz}) planetarum v. planetae.

\LEnt Cephei stellae II, \textit{146} (et add. 278).

\LEnt Černik \textsc{xiii} n. 5.

\LEnt Ceti stellae II, \textit{168} (et add. 282).

\LEnt \textit{çeuçahat} 250.

\LEnt Chaldaei v. Babylonii.

\LEnt Chasles M. 155 n.

\LEnt Chesney Fr. R. \textsc{xvi}, 210, 226; II, 40, 41, 49, 54.

\LEnt chordae circuli \textit{9-11} (adn. 153-154); perraro chordis integris utitur 11 n. 2; chordae nomine designat sinus \textit{10-11}; nominis Indica origo 155.

\LEnt Chosroes secundus Abarwīz II, 199 n.

\LEnt \textit{Chronicon Cantabrigense} II, 202 n. (auctor potius est Muslimus, Christianis fontibus utens et Muslimicis).

\LEnt \textit{Chronicon Samaritanum} II, \textsc{xxiii}-\textsc{xxiv}.

\LEnt chronologia Arabum, Coptorum, Persarum, Romanorum \textit{66-71}; II, \textit{7-18}, 300-305; v. aera, annus, khalifae, menses, reges, signa.

\LEnt \Gr{χρόνος} i. q. annus apud Byzantinos II, 223 n.

\LEnt Chrysococces G. \textsc{xxxi} n. 5, 159, 292; II, 329, 339.

\LEnt Chwolsohn (seu Chwolson) D. \textsc{vii}, \textsc{ix} n., \textsc{x}, \textsc{xiii}- \textsc{xiv}, \textsc{xv} n., \textsc{xvi} n., \textsc{xix} n., \textsc{xxiv} bis, \textsc{lxx}; II, 41.

\LEnt circulus, \Gr{κύκλος}. quid 71 n. 9; eius divisio \textit{6-7} (cum add. \textsc{lxx}); diametri ratio ad circumferentiam \textit{9}; v. deflectens, excentricus, pareclipticus.

\LEnt circulus positionis 247, 311 n. 3.

\LEnt Clemens Alexandrinus \textsc{lxxiv}.

\LEnt Cleoxenus 272.

\LEnt Colebrooke H. 293, 303 n. 1.

\LEnt color aliquot stellarum II, 283-289.

\LEnt Columella 300, 301.

\LEnt Coma Berenices v. adh-dhu’ābah.

\LEnt comparativus pro superlativo apud Latinos aevi medii \textsc{xxxi} n. 1.

\LEnt coniunctio non adnumerata aspectibus astrologicis \textit{129} (et n. 10); vera coniunctio seu corporeus congressus \textit{129-130} (adn. 305).

\LEnt coniunctiones Solis et Lunae v. syzygiae.

\LEnt Conti Rossini C. \textsc{xv} n. 5.

\LEnt Copernicus N. \textsc{xxxviii}.

\LEnt Copti (\textit{al-Qibṭ}), eorum menses \textit{67} (add. \textsc{lxxiv}, et 209 n. 3, 243); annum a 29 Augusti mensis computant, qua re Graecos Aegyptios tribus diebus (quarto quoque anno duobus) in anni initio antecedunt \textit{68} lin. 23 sqq., \textit{69} lin. 7-21, \textit{93} lin. 6, 244-245; eorum aera Alexandrina \textit{68} lin. 23-32, \textit{69} lin. 8-22 (adn. 244-245); aliae Coptorum aerae v. aera; annus eorum fixus v. annus; eorum intercalatio 245; tamen anni Coptici sunt anni vagi a Nabonassar \textit{70-71}, vel a Dhū ’l-qarnayn \textit{70} lin. 30-35 et II, 205.

\LEnt Cor Leonis v. Regulus.

\LEnt Cor Scorpii v. qalb al-‘aqrab.

\LEnt Cora G. II, 38, 209.

\LEnt Coranus v. Qorānus.

\LEnt Coronae australis stellae II, \textit{175-176} (et add. 283).

\LEnt Coronae borealis stellae II, \textit{147} (et add. 278).

\LEnt corporeus congressus, corporaliter congredi \textit{129-130} (adn. 305).

\LEnt Cortés J. \textsc{lvii}; II, \textsc{viii}.

\LEnt Corvi stellae II, \textit{172-173} (et add. 283).

\LEnt cosecantes apud Ḥabash 182.

\LEnt cosinus, « chorda complementi » vocatus ab al-Battānī, 11 n. 1 (ubi pro « complementi » l. « dupli complementi »); propositio cosinus 184-185.

\LEnt cotangentes 181-182; v. trigonometria.

\LEnt Crateris stellae II, \textit{172} (et add. 283, et suppl. ex versione Hispanica 277).

\LEnt Cruttenden C. J. II, 44.

\LEnt cubitus Arabicus 144 n. 3.

\LEnt culminatio (\textit{tawassuṭ as-samā’} « in medio Caeli consistere »): punctum eclipticae culminans \Nal{383}eruere ex ascendente, per ascensionum tabulas \textit{14} (adn. 163-164); punctum eclipticae simul cum data stella culminans ex \Gr{β} et \Gr{δ} stellae deprehendere \textit{31-32} (adn. 193-195; formulae nostrae II, 291); punctum eclipticae cum stella culminans, ex datis azimuth ortus vel occasus stellae et gradu cum stella ascendenti \textit{35-36} (adn. 196-197); tabulae graduum cum praecipuis stellis culminantium II, \textit{178-186} (adn. 289-294). — Differentia culminationis seu transitus stellae per medium Caelum \textit{32} (adn. 194).

\LEnt Cumont Fr. \textsc{xxxv} n. 5; II, \textsc{xix}.

\LEnt cupola Terrae v. fornix.

\LEnt Curtze M. \textsc{xxxi} n. 1, \textsc{lv}, \textsc{lvi}, \textsc{lxxiii}, em. 182.

\LEnt Cusa S. II, 201 n., 325, 326.

\LEnt Cusanus N. \textsc{xxxviii}.

\LEnt Cygni stellae II, \textit{149} (et add. 278).

\LEnt cyphrum (0) interdum negatione \textit{lā} indicatum ac 31 false lectum II, \textsc{vi}, 215 n., 217 n., 266, 271.

\LEnt \textit{ad-dabarān} v. Aldebaran.

\LEnt Ḍa‘fī T. v. Agnellini.

\LEnt \textit{aḍ-ḍafīrah} 295.

\LEnt \textit{dahaǵ} II, 310.

\LEnt ad-Damīrī II, 195.

\LEnt Dantes Alighieri 16 n. 1.

\LEnt Danti Ign. 162.

\LEnt Dāqiyānus v. Decius.

\LEnt Dārā filius Dārā v. Darius [filius] Arsakh.

\LEnt \textit{darīǵān} v. facies.

\LEnt Darius Hystaspis 207.

\LEnt Darius [filius] Arsakh, Darius tertius, II, \textit{2} (adn. 193-194).

\LEnt Darius Medus (al-ādharī), Nabonadius II, \textit{2} (adn. 192-193).

\LEnt decanus v. facies.

\LEnt Decius II, \textit{2} (adn. 195 et add. \textsc{xxix}-\textsc{xxx}).

\LEnt declinatio Solis aut puncti ecclipticae distinguitur a declinatione sideris extra eclipticam 2 n. 6; eius calculus \textit{12-13} (adn. 162); tabulae II, \textit{57-58} (adn. 221); Solis declinatio prope solstitia lente variat \textit{24} (adn. 185-186), \textit{41} lin. 7; Solis ascensus et descensus in declinatione \textit{13} l. 15-18 (adn. 162-163 et add. \textsc{lxxii}); ordines declinationis Solis in ascensu et descensu \textit{13} (et n. 2) ac II, \textit{58} (adn. 221). — Declinatio stellae ex datis longitudine et latitudine eruta \textit{31-32} (adn. 192-193); ex azimuth eius ortus aut occasus et gradu eclipticae cum ea ascendenti \textit{35-36} (adn. 196); declinationes praecipuarum stellarum II, \textit{178-186} (adn. 289-294).

\LEnt declinatio [secunda] punctorum eclipticae \textit{32} et n. 1 (adn. 192 n. 1), \textit{37} et n. 1, 193, 199.

\LEnt declinatio, inclinatio epicycli planetarum inferiorum II, \textit{141}, 249, 250-251.

\LEnt declinatio aequata, loco spurio \textit{36-37} (adn. 197-198).

\LEnt declivitas epicycli (elongatio a dato puncto excentrici) \textit{52} et n. 6, \textit{64} lin. 5-6, \textit{65} lin. 8 et 14.

\LEnt deferens (excentricus) Lunae \textit{50-54} (et II, 223); eius semidiametrus \textit{52} lin. 27-28.

\LEnt deferens (excentricus) planetarum \textit{63}, \textit{64}; superiorum et Veneris II, 238-239; Mercurii II, 243; directio absidum deferentis II, 239, 248-249 n.; eius deviatio seu inclinatio in superioribus planetis II, 247, 254, 255; deviatio in inferioribus II, 249, 254, 255.

\LEnt deflectens seu obliquus Lunae \textit{50}, \textit{51} lin. 5; II, 223.

\LEnt deflectens seu obliquus planetarum \textit{63}, \textit{64}; cfr. deferens.

\LEnt deiectio astrologica II, 314.

\LEnt Delambre J.-B. \textsc{xvii} n. 1, \textsc{xxxviii} n. 1, \textsc{xl}, \textsc{xlv}, \textsc{xlix}, \textsc{lx}, \textsc{lxiii}, \textsc{lxix}, 12 n., 44 n., 56 n., 97 n., 121 n., 136 n., 153 n., 157 n., 158 n., 164, 181-182, em. 182 n., 183, 184 bis, 186 ter (em. n. 3), em. 191, 192, 193 bis, em. 194-195, em. 198 quater (cfr. \textsc{lxxiii}), 199, em. 200, em. 201 n., 204, em. 213 bis, 214 n., 215, em. 216 bis, 218 n., 221, 222, 223 bis, 236 bis, 237, 238 bis, em. 241 n., 244 n., em. 245 n., em. 246, em. 247, em. 248, 249, em. 252 bis, 264 et n., 286 bis, 292 n., 293, 298, 301 n., 303 n., 313 n.; II, 42, 155, 164, 206, 220, 221, 226 ter (em. n. 2), 231, 232, 233 n., 235 n., 239 n., em. 254, 258, 272, 296.

\LEnt Delisle L. \textsc{xxvii}.

\LEnt \Nal{384}Delphin G. II, 202 n.

\LEnt Delphini stellae II, \textit{153} (et add. 279).

\LEnt Democletus 272.

\LEnt Demophilus II, 311, 312.

\LEnt denominare v. sammà; denominatio quid apud Arabes occidentales 326 (add. \textsc{lxxix}-\textsc{lxxx}).

\LEnt \textit{deqansā} (pl. \textit{deqansē}) II, 312. — \Name{Bar ‘Alī} (ineunte \textsc{x} saec. Chr.) ed. Hoffmann 114 \RtoL{\Wd{SY}{ܕܵܩܹܢܣܵܐ}} scribit (\Name{Payne-Smith} \RtoL{\Wd{SY}{ܕܳܩܶܢܣܳܐ}}) vertitque \AR{الكواكب الثابتة}.

\LEnt Derenbourg H. \textsc{xx}; II, 370.

\LEnt \textit{Description de l’Égypte} liber II, 43, 44, 45 bis.

\LEnt deviatio deferentis planetarum v. deferens.

\LEnt Devic M. \textsc{l} n. 2.

\LEnt adh-Dhahabī \textsc{xii}, \textsc{xiii} n. 4.

\LEnt \textit{dhanab al-asad}, \Gr{β} Leonis, II, \textit{178}.

\LEnt \textit{dhāt ash-shu‘batayn} 321.

\LEnt Dhū ’l-qarnayn, cur ita Alexander Magnus vocatus \textsc{lxxiv}; v. aera.

\LEnt \textit{adh-dhu’ābah}, constellatio Comae \textit{125} bis (et n. 1), \textit{126}, 295 plur.; \textit{bulūqāmos}, \textit{adh-dhawā’ib} II, \textit{159}.

\LEnt diametri divisio \textit{9}; ratio ad circumferentiam \textit{9}.

\LEnt diametri apparentes caelestium corporum \textit{123} (adn. 290-291 et II, \textsc{xxv}-\textsc{xxvi}).

\LEnt diametri v. planetae, stellae.

\LEnt \textit{Dictionary of the tecnical terms} v. at-Tahānawī.

\LEnt Didier Ch. II, 45.

\LEnt dies astronomicus a meridie [aut a media nocte] computatus \textit{48} (adn. 221), \textit{72} et n. 6; II, 200.

\LEnt dies civilis ab occasu Solis computatus apud Muslimos 265 n. 1, 269 n. 5; II, 200.

\LEnt dies, eius varia longitudo \textit{16-17}, v. nychthemerum; dies longissimus ex urbis latitudine erutus \textit{21-22} (adn. 180); dies initii Cancri est dies longissimus [in hemisphaerio boreali] \textit{22} lin. 15-16; e longissimo die amplitudines cognoscere \textit{20} (adn. 177-178); ex eodem altitudinem poli seu urbis latitudinem \textit{21} (adn. 179); tabula longissimorum dierum pro diversis latitudinibus II, \textit{59} (adn. 221); dies longissimus in urbibus Mekkah, Baghdād, Ḥarrān II, \textit{67}. — Argumentum diversitatis diei in quadrante circuli [i. e. differentia ascensionalis pro punctis eclipticae] \textit{27} (adn. 187-189 cum emend. II, \textsc{xxiv}). — Duorum dierum semidifferentia v. semidifferentia.

\LEnt dies dubitationis apud Muslimos 265-266 (add. \textsc{lxxv} et II, \textsc{xvii}).

\LEnt Dieterici Fr. 286 n.

\LEnt differentia ascensionalis punctorum eclipticae (« argumentum diversitatis diei in quadrante circuli ») \textit{27} (adn. 187-189 et II, \textsc{xxiv}); stellae cuiuslibet (« differentia quadrantis circuli stellae ») \textit{32} lin. 35 sqq. (adn. 195).

\LEnt differentia horizontis v. horizon.

\LEnt differentia duorum dierum v. semidifferentia.

\LEnt differentia transitus stellae per medium Caelum [i. e. differentia inter AR stellae et AR gradus longitudinis stellae \textit{32} (adn. 194-195).

\LEnt digitus, duodecima gnomonis pars qua umbras metiuntur astronomi, \textit{22}, \textit{23} (adn. 182); II, \textit{60}.

\LEnt digitus, duodecima pars diametrorum Solis aut Lunae ad supputandas eclipsium magnitudines, in eclipsibus Lunae \textit{97-98} et II, \textit{89} (adn. 231); in eclipsibus Solis \textit{107-108}, \textit{110-111} et II, \textit{89} (adn. 231).

\LEnt ad-Dimashqī 171; II, \textsc{xii}, \textsc{xxiii} n., \textsc{xxviii}, \textsc{xxx}, 40, 48 bis, 49, 201 n., 331 et n., 332, 333, 341.

\LEnt dioptra v. alhidada.

\LEnt directio astrologica (\Gr{ἄφεσις}, \textit{tasyīr}) \textit{40} lin. 21 (ubi pro « profectiones » melius « directiones » erat), \textit{131} lin. 8, \textit{134} (tribus ult. lin.); eius supputatio v. ascensiones in sphaerae quartis, et adp. F spuriam (\textit{149}, adn. 325); quid sit 313-314; apud Arabes distincta a pro fectione 314, 325.

\LEnt directio qiblae et Mekkah v. azimuth.

\LEnt distantia a circulo aequinoctiali v. declinatio stellae.

\LEnt distantia ascensus initii Cancri a puncto ortus aequinoctii [= amplitudo solstitialis] \textit{21} lin. 19-20, cfr. 179; a puncto boreali [= amplitudo solstitialis + 90°] \textit{21} lin. 19-20 (adn. 179).

\LEnt distantia Lunae a centro Terrae maxima iuxta Ptolemaeum \textit{60}; necessaria ut eclipses totales Solis eveniant iuxta al-Battānī \textit{61}; eius (« hypotenusae lunaris ») supputatio in syzygiis mediis \textit{78} (adn. 253-254); supputatio \Nal{385}extra syzygias \textit{78-79} (adn. 254-256, cfr. \textit{120}); eruta e datis distantia zenithali et parallaxi altitudinis \textit{85} (adn. 264-265).

\LEnt distantia Solis a centro Terrae iuxta Ptolemaeum \textit{59-60}; variabilis iuxta al-Battānī \textit{61} (cfr. \textit{80-81}, \textit{121} et adn. 257-258); eius supputatio quocumque tempore \textit{79} (adn. 256); distantia a linea medii Caeli \textit{30} lin. 39-40, \textit{31} lin. 12-15.

\LEnt distantia gradus [longitudinis] stellae ab initio Cancri aut Capricorni [= angulus horarius longitudine stellae et alterutro puncto contentus, differentia inter AR gradus longitudinis stellae et AR puncti] \textit{32} lin. 7-12.

\LEnt distantia stellae a linea medii Caeli duplici ratione supputata [= angulus horarius iis interceptus, differentia inter AR stellae et AR medii Caeli] \textit{34-35}, \textit{132-133} (cfr. adn. 315-316); ab ascendente aut occidente \textit{35} lin. 5-10, \textit{133} lin. 24-26; distantia stellae ab altera, in circulo maximo per ambas ducto \textit{37-40} (adn. 200-204); distantia a circulo positionis alterius stellae v. ascensiones in Caeli quartis.

\LEnt distantia zenithalis, v. altitudo (cuius est complementum).

\LEnt distantia zenithalis Lunae in ecliptica consistentis \textit{79} (adn. 256); correctio pro Luna extra eclipticam \textit{82} (adn. 259-260).

\LEnt distantiae caelestium corporum et sphaerarum a Terra, in semidiametris Terrae \textit{120-123} (adn. 286-289 et add. II, \textsc{xxv}-\textsc{xxvii}).

\LEnt divisio, quid \textit{8}; fractionum sexagesimarum \textit{8-9}.

\LEnt domicilium Solis, Lunae, planetarum II, 299 (adn. 313).

\LEnt domus caelestes duodecim \textit{73-74} (adn. 246-249).

\LEnt Donado G. B. \textsc{lx}-\textsc{lxi}.

\LEnt Dormientes septem Ephesi II, 195.

\LEnt Dorn B. 172 n. 4; II, \textsc{xxiv} n., 48, 50, 325, 329, 340, 341, 345 bis, 346, 356.

\LEnt dorogen v. adorogen.

\LEnt Dorotheus Sidonius (I aut init. II saec.) \textsc{xxvi}, 309; II, 309 n., 313.

\LEnt Doughty C. M. II, 38.

\LEnt Doutté Edm. II, 202 n. bis.

\LEnt Dozy R. P. \textsc{viii} n. 13, \textsc{xi} n. 7, 291; II, \textsc{vii} n., 219 n., 286, 322, 324 bis, 325, 326 quinquies, 327 ter, 329 plur., 331 bis, 332 plur., 333 plur., 334, 336, 337, 339, 340 bis, 341 plur., 342 bis, 344 bis, em. 345 plur., 346 ter, 347, 348 bis, 349 bis, 350 plur., 351 bis, em. 352 ter, 353, 354 bis (em.), 356 n., 357, 358 ter.

\LEnt Draconis stellae II, \textit{146} (et add. 278).

\LEnt \textit{drekkāṇa} II, 310 n. 6.

\LEnt Dunthorne R. \textsc{xxxix}-\textsc{xl}.

\LEnt eclipses, earum condiciones a Ptolemaeo sumptae in calculo distantiarum et diametrorum {⊙} et {☾} haud rectae \textit{55-56}; termini ecliptici II, \textit{32} (adn. 207-209, ubi emend.), \textit{88}; tabulae ad eclipses supputandas II, \textit{88-91} (adn. 231-232); veterum incertitudo in definiendo eclipsis initio 233-234; quinque eclipsium tempora II, 336; digiti eclipsium II, 341.

\LEnt eclipses Lunae a Ptolemaeo et al-Battānī observatae \textit{51-52}; earum causa \textit{54-55}; duae ab al-Battānī observatae \textit{57} (adn. 230-234); quibus condicionibus fiant \textit{96-97}; earum supputatio \textit{96-104}; — digiti et phasium tempora supputata \textit{97-99} (adn. 275); eadem tabulis deducta \textit{101}; eadem delineata \textit{102-103}; — imago eclipsis \textit{102-104}; superficies disci occultata \textit{99-100} (adn. 275-276); — inclinatio ad eclipticam et azimuth obscuritatis et emersionis supputata \textit{100-101}; tabulis deducta \textit{101-102}; delineata \textit{103-104}; tabula II, \textit{89} (adn. 231-232).

\LEnt eclipses Solis, earum causa \textit{55}; duae ab al-Battānī observatae \textit{56-57} (adn. 226-229, 232-234); annulares \textit{58} (adn. 236-237); quando fieri possint \textit{104}, \textit{106} lin. 22-26 (adn. 281 et emend. \textsc{lxxv}) et lin. 36-37; earum calculus \textit{104-113} (adn. 277-282); — digiti et phasium tempora supputata \textit{107-108}; eadem tabulis deducta \textit{110-111}; tabula II, \textit{89} (adn. 231); superficies disci occultata \textit{108-109}; eadem tabulis deducta \textit{111-112}; — imago eclipsis \textit{112-113}; — inclinatio ad eclipticam et azimuth obscurationis et emersionis supputata tabulis et delineata \textit{112-113}; tabula II, \textit{89} (adn. 231-232).

\LEnt ecliptica, eius obliquitas \textit{5} (et. n. 9), \textit{12} (adn. \Nal{386}157-162 et emend. \textsc{lxxviii}-\textsc{lxxix}); II, \textsc{xxi}- \textsc{xxii}; eclipticae punctum simul cum data stella oriens aut occidens \textit{33} (adn. 195) et II, 291-292; tabula punctorum cum praecipuis stellis orientium aut occidentium II, \textit{178-186} (adn. 289-294); v. ascensiones, culminatio, declinatio. — « Gradus eclipticae in quo stella reperitur » = stellae longitudo.

\LEnt al-Edrīsī 18 n. 12, 171 n. 3; II, 37, 47, 48 bis, 49, 219 n., 331.

\LEnt \textit{efegion} 282 (cfr. \textsc{xxxvii} n.).

\LEnt \textit{effregion}, \textit{efregion} \textsc{xxxvii} n., 282.

\LEnt Eidenschenk II, 331.

\LEnt elementa quatuor \textit{120}.

\LEnt \textit{elgeib} 154-155.

\LEnt Elias Misrachi (Mizrāḥī) \textsc{lxxi} n. 1.

\LEnt Ēliyyāh ben Mōsheh Bashyaṣī (\RtoL{\Wd{HE}{בשיצי}}) \textsc{xxxiv}.

\LEnt Elliot H. M. II, 44, 51, 52.

\LEnt Elmacinus (al-Makīn) aethiopice versus II, 193.

\LEnt \Gr{ἔγκλισις τοῦ ἐκκέντρου, ἔγκλισις τοῦ ἐπικύκλου} in inferioribus planetis II, 249.

\LEnt epagomenae v. additicii dies.

\LEnt epicyclus (\textit{falak at-tadwīr}), eius hypothesis ad motum verum Solis explicandum \textit{45-46} (adn. 219); semidiametrus epicycli Solis vel excentricitas orbitae solaris \textit{45-46}, \textit{48}, \textit{61} lin. 14.

\LEnt epicyclus Lunae \textit{50-54}; II, 223; eius declivitas [i. e. elongatio a linea Solis] \textit{51}, \textit{52}; eius semidiametrus quae est sinus aequationis simplicis \textit{48} lin. 1 et 17 (adn. 220-221), \textit{51} paen.

\LEnt epicyclus planetarum \textit{63-65}; II, 238-239; eius semidiametrus quae est sinus aequationis mediae \textit{48} lin. 1 et 18-20 (adn. 220-221), \textit{64} lin. 4 (emend. II, \textsc{xx}); declivitas eius [i. e. elongatio centri epicycli ab apogeo excentrici] \textit{64} lin. 5 et n. 3, \textit{65}; II, 328; — eius apogeum verum et medium \textit{64}, \textit{65} (cfr. 114 n. 2); II, 239; — inclinatio epicyclorum planetarum superiorum II, 239 n., 247, 255; inclinatio et obliquitas (reflexio) epicyclorum planetarum inferiorum \textit{115}; II, 239 n., 249-250, 250-253, 255.

\LEnt \Gr{ἐπίληψις}, apogei excentrici longitudo apud Theonem Alexandrinum II, 266 n.

\LEnt Equulei stellae II, \textit{153} (add. 279).

\LEnt equulus astrolabii \textit{141} lin. 37 (adn. 319).

\LEnt Eratosthenes 159 n. 9, 160 et n., 161.

\LEnt ‘ērek \RtoL{\Wd{HE}{עֵרֶךְ}} \textsc{lxxx}.

\LEnt Eridani stellae II, \textit{170} (et add. 282).

\LEnt errores in observationibus \textit{139}.

\LEnt \Gr{ἔτος}, annorum periodus apud Byzantinos II, 223 n.

\LEnt Euclides 38 n. 1, 276, 287; II, \textsc{xxv} bis, 246 n.; cur pentedecagoni propositionem statuerit 161 n. 3 (et add. II, \textsc{xxi}-\textsc{xxii}).

\LEnt Euctemon 41 n. 6, 300 n. 4.

\LEnt Eudemus II, \textsc{xxii}.

\LEnt Eudoxus 285 n. 2, 300 plur.; II, \textsc{xix}-\textsc{xx}.

\LEnt Eulerus L. 162.

\LEnt euronotus II, \textit{92} (adn. 234).

\LEnt Eusebius II, 193.

\LEnt Euting J. 14 n. 2.

\LEnt Eutychius II, 192 n., 193 ter, 194.

\LEnt evectio II, 225.

\LEnt exaltatio II, 299 (adn. 313-314).

\LEnt excentricitas orbitae Solis \textit{44} lin. 12-13 (adn. 213-214), \textit{47} lin. 5-6; eius variatio saecularis ab az-Zarqālī affirmata 214. — Excentricitas orbitae Lunae \textit{52} lin. 11-29. — Excentricitas unde fiunt aequationes anomaliae et centri planetarum \textit{64} lin. 9-10; a Ptolemaeo bisecta (excepta Mercurii) \textsc{xxxix} n. 1.

\LEnt excentricus ad explicandum verum motum Solis \textit{45}, \textit{47}; excentricus Lunae \textit{50-54} et II, 223; eius semidiametrus \textit{52} lin. 27-28; — excentricus planetarum \textit{63}, \textit{64}; v. deferens planetarum.

\LEnt facies astrologica II, 299 (adn. 310-312).

\LEnt \textit{faḍl ad-dawr} 211.

\LEnt Fagnan E. II, 344 n.

\LEnt Fakhr ad-dīn ar-Rāzī II, \textsc{xxiii}.

\LEnt falx Lunae v. Luna nova.

\LEnt \textit{fam al-ḥūt al-ǵanūbī}, \Gr{α} Pisc. austr., II, \textit{165} (et 282 nr. 18 Piscis).

\LEnt familiaritates (\Gr{οἰκειώσεις}) seu dignitates Solis, Lunae, planetarum cum partibus zodiaci II, 309.

\LEnt \textit{al-fard}, \Gr{α} Hydrae, \textit{125}, \textit{126}, 295 plur.

\LEnt \textit{al-fargh al-mu’akhkhar} et \textit{al-fargh al-muqaddam} \textit{125} (adn. 296 et II, \textsc{xxi}).

\LEnt \Nal{387}al-Farghānī (Alfraganus) \textsc{xliv} n. 4, \textsc{lvii}, \textsc{lxv}, \textsc{lxxi} n. 2, \textsc{lxxvi}, 16 n., 45 n., 67 n., 157 (liber de astrolabio), 158 ter, 221 (em. n. 1), 237, 243, 244, 252 bis, 268, 286 bis, em. 287, 290, 292, 297, 319; II, \textsc{xxvii}, em. 50 ter, em. 51 n., 52, 333, 350, 351.

\LEnt \textit{al-farwardaǵān} \textit{67}.

\LEnt \textit{ferīǵiyūn} \textsc{xliii}, \textit{115} (adn. 282); II, \textit{140} in margine.

\LEnt figura sector 192 n. 2.

\LEnt figurae novem seu stellarum ortus, culminationes, occasus respectu Solis \textit{118-120} (adn. 284-285 et II, \textsc{xxv}), \textit{126} lin. 26-27.

\LEnt fines astrologici v. termini.

\LEnt Finḥās b. Ṭāṭā al-‘Ibrānī II, \textsc{xxviii}.

\LEnt Firmicus Maternus I. \textsc{xxviii} (editiones), 247 bis, 305 n.; II, \textsc{xix}, 309 bis, 310, 311, 312, 313, 339, 353.

\LEnt al-Fīrūzābādī \textsc{xii}-\textsc{xiii}; v. al-Qāmūs.

\LEnt al-Fishtālī (Sulaymān b. Aḥmad) II, 353 n.

\LEnt Flamsteed J. II, 272-273.

\LEnt Fleischer H. L. II, 286, 320 ter, 321 n., 322, 323, 326, 331, 341 bis, 346 et n.

\LEnt Flügel G. \textsc{xiv} n. 2, \textsc{xxvi} n. 1; II, 196.

\LEnt Fluvii ultima (\Gr{α} aut \Gr{ϑ} Eridani) \textit{120}; II, \textit{170} (et n. 2), \textit{179}.

\LEnt fornix (cupola) Terrae \textit{17} (adn. 165), \textit{141} lin. 9 et 14.

\LEnt Foy K. II, 39.

\LEnt fractiones sexagesimae v. gradus.

\LEnt Fraehn C. M. II, \textsc{xxiii} n.

\LEnt Fréret 205.

\LEnt Friedlaender I. II, 322, 324, 329, 334 plur., 336, 348 bis, 349, 351 bis, em. 352, 355, 356 n.

\LEnt al-Ǵabartī 266 n.

\LEnt \textit{al-ǵabhah} \textit{125}.

\LEnt \textit{gabhūt} \RtoL{\Wd{HE}{גּבְהוּת}} 216 n. 4.

\LEnt Ǵābir b. Aflaḥ (Geber) \textsc{xxv} n. 3, \textsc{xxvii}, \textsc{xxxv} n. 3, \textsc{li} n. 1, \textsc{lxxvi}, 155 paen., 252-253.

\LEnt Ǵābir b. Sinān al-Ḥarrānī, fortasse Albatenii pater, \textsc{xiv}, \textsc{xvii} lin. 1.

\LEnt Gabrieli G. II, \textsc{x}.

\LEnt al-Ǵādirī v. ‘Abd ar-Raḥmān.

\LEnt \textit{ǵadwal} \textsc{xxxi} n. 4.

\LEnt Ǵa‘far b. al-Muktafī \textsc{viii}, \textsc{xviii}, \textsc{xxxii}, \textsc{lxx}.

\LEnt al-Ǵaghmīnī \textsc{xxxii} n. 4, \textsc{lxv}-\textsc{lxvi}, 14 n. 2, 16 n., 28 n., 159, 182, 213 n. 1, 214, 237, em. 240 bis, 268, 292, em. 293 n.; II, 326, 333, 339.

\LEnt Ǵalāl ad-dīn al-Qazwīnī II, 50 n. (ubi 1900 pro 1901 legendum).

\LEnt Ǵāmāsp II, 235 n.

\LEnt Gamĕlī’ēl (Rabbī) 272.

\LEnt Ǵamshīd al-Kāshī v. Ghiyāth ad-dīn.

\LEnt \textit{gaocithra} 250.

\LEnt Gardīzī 172 n. 8. — Perperam a nonnullis Gurdēzī vocatus.

\LEnt Garnett II, 285 n. 5.

\LEnt \textit{ǵawzahar} \textit{75} (sed locus probabiliter spurius ut \textsc{xliii} monui), 250.

\LEnt \textit{ǵayb} 154-156 (cfr. \textsc{xlii}).

\LEnt al-Ǵayhānī (Abū ‘Abd Allāh Aḥmad b. Muḥ. b. Naṣr) 166, 167-169 (et add. II, \textsc{xxiii}). — Librum post 310 heg. (inc. 30 apr. 922) composuit, cuius tardum miserrimumque excerptum ad nos pervenit; cfr. \Name{an-Nadīm} 138; Ḥ. Kh. V, 518 nr. 11872; \Name{Reinaud}, \textit{Introd. à Aboulféda} \textsc{lxiii}; \Name{Sprenger}, \textit{Postu. Reiserouten} \textsc{xvii}; \Name{Brockelmann} I, 228 (ubi non omnia recte); \Name{al-Muqaddasī} 3-4; \Name{Marquart}, \textit{Osteur. Streifz.}, 26 (ubi datum 310 statuitur).

\LEnt Gazulus Joh. 247 et n. 4.

\LEnt Geber alchimiae scriptor \textsc{xiv} n. 2.

\LEnt Geber v. Ǵābir b. Aflaḥ.

\LEnt Geminorum stellae II, \textit{157} (et add. 280).

\LEnt Geminus 300 bis; Pseudo-Gemini introductio in artem sphaericam 301 lin. 16 (Ptolemaeo tribuitur ab al-Bīrūnī; add. \textsc{lxxviii} et emend. II, \textsc{xix}).

\LEnt gens Libri \textsc{xv}, 269 n. 2.

\LEnt geographica: marium terrarumque descriptio \textit{17-19} (adn. 166-177 et II, \textsc{xxii}-\textsc{xxiii}); longitudines et latitudines praecipuarum regionum et urbium II, \textit{33-54} (adn. 209-220); v. gradus meridiani.

\LEnt Georgius Cyprius II, 45 n. 201.

\LEnt Georgius Pachymeres \textsc{xxxvii} n. 2.

\LEnt Georgius Trapezuntius v. Trapezuntius.

\LEnt Gerardus v. Gherardus.

\LEnt Gerbertus \textsc{lxxv}.

\LEnt \Nal{388}geuzahar 250.

\LEnt \textit{al-ghafr} \textit{125} (adn. 296).

\LEnt al-Ghazālī 266 n.; II, 336.

\LEnt Ghazarian M. II, 370.

\LEnt Gherardus Cremonensis \textsc{xxxi} n. 1, \textsc{xliv} n. 4, \textsc{lxxviii} (cfr. Geminus), 155, 156 n. 1, 252 n., 282, 310; II, \textsc{xix} n., 219 n., 220, 226, 233 n., 266, 272 n., 273, 280, 283-287, 331 n.; cfr. Liechtenstein.

\LEnt Gherardus a Sabloneta \textsc{xxxv}, \textsc{xxxvi} n. 1 (cfr. II, \textsc{xvi}-\textsc{xvii}), \textsc{lxxviii}.

\LEnt Ghiyāth ad-dīn Ǵamshīd al-Kāshī 154 (de eius aetate n. 1).

\LEnt \textit{al-ghumayṣā’}, \Gr{α} Canis minoris II, 283 (ex Vh.).

\LEnt \textit{ǵīb} 155.

\LEnt Ginzel F. K. 55 n., 233, 297 n. 6; II, 354 n.

\LEnt Glaser Ed. II, 37, 44, 51.

\LEnt globus caelestis, armillis instructus, ab al-Battānī invento \textit{139-142} (adn. 319-321).

\LEnt \textit{Glossarium Arabico-Latinum} 291 n. 1.

\LEnt gnomon (\textit{miqyās}), quomodo divisus \textit{22}, \textit{23} (adn. 182 et \textsc{xlvii}); eius umbra \textit{29} lin. 40, \textit{30} lin. 27; indicat umbram superioris limbi disci solaris 182; v. umbra.

\LEnt Gnostici \textsc{xv}, 250.

\LEnt de Goeje M. J. 170 n. 8, 171 n. 3, 176 bis (cfr. add. II, \textsc{xxiii}-\textsc{xxiv}); II, \textsc{xxix}, 49 n., 51 bis, 195 bis. Cfr. ‘Arīb (glossarium), aṭ-Ṭabarī (glossarium).

\LEnt Goldschmidt L. II, 193 n.

\LEnt Goldziher I. \textsc{xliii} n. 5, \textsc{xliv} n. 1, 208 n. 1; II, 49, 50 n. (ubi l. 1900).

\LEnt Golius J. 45 n. 3, em. 221 n. 1; II, 351.

\LEnt \Gr{γωνία} i. q. paxillus 248.

\LEnt Gosselin II, 52.

\LEnt gradus circuli \textit{6}; eius partes sexagesimae \textit{6-8} (emend. \textsc{lxx}-\textsc{lxxi}).

\LEnt gradus aequales seu aequalitatis \textit{28} et n. 3; II, 339.

\LEnt gradus in quo stella est = longitudo stellae.

\LEnt gradus meridiani terrestris \textit{19} (adn. 164-165).

\LEnt gradus se mutuo intuentes et aequipollentes \textit{130} lin. 16-22; imperantes vel sublimes, obedientes vel humiles \textit{130} lin. 23-28.

\LEnt Graeci (\textit{yūnāniyyūn}) Aegyptii annis Dhū’lqarnayn utuntur a 1 Sept. ordientibus \textit{67} lin. 1-7, \textit{68} lin. 3 sqq. et 23, \textit{69} lin. 14 et 33 sqq., \textit{93} lin. 6, 244-245.

\LEnt Graeca astronomia Chaldaeo-hellenistica, a Ptolemaica diversa 208-209.

\LEnt Graffin II, \textsc{vii}.

\LEnt grammaticae Arabicae res II, 319-321.

\LEnt Griffini E. II, \textsc{xx} bis, 235.

\LEnt Grynaeus Sim. II, 271.

\LEnt Guidi I. II, \textsc{xxx}, 192 n., 195 plur.

\LEnt Guilielmus Alvernus \textsc{xxxv}.

\LEnt Günther S. 203 (em.), 272 (add. \textsc{lxxv} et II, \textsc{xviii}).

\LEnt von Gutschmid A. 207.

\LEnt \textit{ǵuwīrāst}, loco spurio \textit{149} (adn. 325).

\LEnt Ḥabash \textsc{xxxii} n. 3, \textsc{xxxiii} n. 2, \textsc{xlv}, \textsc{xlviii}, eius aetas \textsc{lxvi}; — 67 n., 155, 156 bis, 159, 163 (et emend. II, \textsc{xxiv}), 164, 178; eius trigonometria 182; — 184, 186-187, 189 (et emend. II, \textsc{xxiv}), 190, 192, 210 quater, 214, 219, 221, 222, 224, 226, 239, 241 n., 242, 243, 244, 245, 248, 249, 266 (et n. 3); doctrina novilunii 268-269; — 269, 281, 284, 292 bis, 299 et n. 3, 303, 311, 319, 323 ter; II, \textsc{xi}, 42, epocha hegirae 199-200; — 201 n., 209 bis, 238, 258, 262-265, 266, 320 n., 321, 323, 324 bis, 327, 328, 330, 332, 333 bis, 335 ter, 336, 337 n., 339, 341, 342 et n., 343 bis, 344, 348, 350 ter, 351, 353, 354, 358.

\LEnt Habenicht H. II, 38.

\LEnt \textit{ḥadd} plur. \textit{ḥudūd} v. termini.

\LEnt Haebler Al. II, 254-255 (em.).

\LEnt al-Ḥaǵǵāǵ b. Yūsuf b. Maṭar II, \textsc{viii} n., 266, 283, 284, 286, 287, 331 bis, 349 n.

\LEnt Ḥāǵǵī Khalīfah (Haji Khalfa) \textsc{ix}, \textsc{xi} n. 7, \textsc{xxiv}, \textsc{xxxii}, \textsc{xxxiii}, \textsc{lxvi}, 218 n. 4; II, \textsc{xvii}, 194, 196, 345 n., 387.

\LEnt Halley Edm. \textsc{xvii} n., \textsc{xxxviii}-\textsc{ix}, \textsc{li}, \textsc{lvi}, \textsc{lxiii}, 42 n. 6, 44 n., 56 plur., 57 plur., 124, 227, 228, 229, 230, 231, 232.

\LEnt Halma Nic. \textsc{lxviii}-\textsc{ix}, 244; II, 192 n., 235 n., 237, 258 n., 266 bis, 271, 272, 273, 288; passim in notis II, 144-177 et 274-277.

\LEnt Haly Heben Rodan v. ‘Alī b. Riḍwān.

\LEnt al-Hamdānī II, \textsc{xv}, 37, 45, 51 ter, 52.

\LEnt \Nal{389}Ḥammād b. Yūsuf Bulukkīn et Ḥammāditae II, 218.

\LEnt Ḥamzah al-Iṣfahānī \textsc{xxvi}, 208 ter et n. 1, 218 n. 4; II, \textsc{xxviii}, 192 ter, 194, 198, 320 n., 334.

\LEnt \textit{al-han‘ah} \textit{125} (adn. 296).

\LEnt \textit{ḥanīf} « apostata » II, 195.

\LEnt Hankel H. \textsc{xl}, 154, 155, em. 184, em. 191, 326 n.

\LEnt Hansen Pet. And. 225, 226.

\LEnt \textit{al-haq‘ah} \textit{125} (adn. 295-296 et II, \textsc{xxi}).

\LEnt Harfouch II, 331.

\LEnt Harix II, \textsc{xi}.

\LEnt Ḥarrānenses viri docti \textsc{xiv}, \textsc{xliv}; cfr. Ḥarrān in indice geographico.

\LEnt Hartmann M. 228 n. 1, 233; II, \textsc{xxix}, 35, 37, 40 bis, 44 bis, 45, 48, 49, 50.

\LEnt Hārūn b. Muḥ. b. . . . . az-Zayyāt \textsc{xvii}-\textsc{xviii}.

\LEnt Hārūn ar-Rashīd 226 n. 2.

\LEnt al-Ḥasan b. al-Khaṣīb v. Ibn al-Khaṣīb.

\LEnt al-Ḥasan al-Marrākushī v. Aboul Hhassan.

\LEnt al-Ḥasan al-Qummī an-Naysābūrī II, \textsc{xxii}-\textsc{xxiii}, 195.

\LEnt al-Ḥasan b. Sahl b. Nawbakht 297.

\LEnt \textit{ḥāṣṣah} 213.

\LEnt al-Ḥaṣṣār 326 bis.

\LEnt Hassenstein B. II, 38.

\LEnt \textit{haylāǵ} v. hilegium.

\LEnt hegira II, \textit{4}, 199-200; v. aera.

\LEnt Heiberg J. L. II, 258, 271, 272, 273 et passim in notis II, 274-283, 288; — em. II, 278 (ad nr. 8 Herc.), 281 (ad nr. 10 Virg.), 283 (ad nr. 15 Cent. et 1 Cor. austr.).

\LEnt Henry-Martin \textsc{lvii} n. 7; II, \textsc{viii}.

\LEnt Hephaestion Thebanus \textsc{xxi} n. 4; II, 289, 309.

\LEnt Heraclitus II, \textsc{xxx}.

\LEnt Heraclius imperator, eius fragmenta astronomica \textsc{xxxv} n. 5, 244-245; « sapiens » vocatus II, \textit{2}, \textit{3} (adn. 195-197 et add. \textsc{xxx}).

\LEnt Hercules (Hiraql, Hiraqlis) sapiens II, 196-197 (et add. \textsc{xxx}).

\LEnt Herculis stellae II, \textit{148} (et add. 278).

\LEnt Herculis caput, \Gr{β} Geminorum, v. Pollux.

\LEnt Hermannus Dalmata vel Secundus \textsc{xlix} n. 1; II, \textsc{xvi}.

\LEnt Hermes Trismegistus \textsc{xxxv}, 249, 299, 303, 304 bis, 309 (liber \textit{al-‘arḍ}, cfr. emend. \textsc{lxxix}) plur.; II, \textsc{xx} bis (liber \textit{al-‘arḍ}), 235 n., 310, 314, 330 (liber \textit{de beibeniis}).

\LEnt Hero Alexandrinus II, \textsc{xxi}.

\LEnt Hess J. J. II, 38.

\LEnt Hibat Allāh Ibn al-Akfānī \textsc{x}, \textsc{xii}, \textsc{xiii}.

\LEnt Hjelt A. 165, 167, 177.

\LEnt \textit{hiǵrah} v. hegira.

\LEnt \textit{ḥikmah}, quid \textsc{xi} n. 8.

\LEnt \textit{hilegium} (\textit{haylāǵ}), locis spuriis \textit{134} ult. (cfr. \textsc{xliii}), \textit{149}; v. apheta, significator.

\LEnt \textit{al-ḥimarāni}, Aselli (\Gr{γ} et \Gr{δ} Cancri) II, \textit{158}.

\LEnt Hipparcus (\textit{Ibbarkhos}, Abrachis) \textsc{xlvi} n. 3, \textit{5}, \textit{12}, \textit{40} bis (et n. 2), \textit{41} bis (et n. 2), \textit{42} ter (et n. 5), \textit{127} quater, 158, 160, 161, 205 quater, 208 bis, 209 ter, 210, 211, 213, 216, 218, 221, 264 n., 292 et n. 1, 300 plur., 301, 302, 304; eius catalogus fixarum II, 269; diametri planetarum ab eo observatae II, \textsc{xxvi}.

\LEnt Hirsch L. II, 50.

\LEnt \textit{ḥiṣṣat as-samt} 183.

\LEnt Hochheim A. 213 n. 1, em. 240 bis, em. 293 n.

\LEnt Hoffmann G. II, 46 n.

\LEnt Holetschek J. 215 n. 4.

\LEnt Hommel Fr. II, 313.

\LEnt hora aequinoctialis, quid \textit{21} ult.; hora temporalis seu obliqua ex arcu semidiurno (seminocturno) aut ex tabulis eruta \textit{29}, \textit{30} lin. 39-42; horarum aequinoctialium et temporalium mutua conversio \textit{29}, \textit{95} lin. 16 sqq.; horae diei elapsae ex altitudine Solis cognitae \textit{30} (adn. 189-191); horae noctis elapsae per quamlibet stellam supputatae \textit{33-34} (adn. 195-196); horae correctae (\textit{sā‘āt} \textit{at-taqwīm}) i. e. horae aequinoctiales ad tempus medium ar-Raqqah reductae \textit{72-73}; horae elapsae diei vel noctis ab ascendentis cognitione deductae \textit{74}; horarum lineae in sciotherico quomodo describendae \textit{135-136}; horae sciothericis melius quam aliis instrumentis cognoscuntur \textit{138} lin. 31-32; altitudines et azimuth (directiones) horarum Cancri et Capricorni \textit{138} lin. 20-22, et tabula II, \textit{188} (adn. 295-296).

\LEnt \Nal{390}horaria tempora [i. e. aequatoris gradus respondentes durationi horae aequinoctialis aut temporalis] \textit{29}, \textit{32-33}; II, 222; tabulae pro Mekkah, Ḥarrān, Baghdād II, \textit{67} (adn. 222); tabulae pro ar-Raqqah II, \textit{68-71} (adn. 222).

\LEnt horizontis plagae quatuor [i. e. puncta cardinalia] \textit{24-25}; sinus differentiae horizontis \textit{23} lin. 30 sqq. (adn. 183).

\LEnt Horovitz J. II, 287 n.

\LEnt Houtum-Schindler A. II, 53.

\LEnt Houzeau J. C. \textsc{xxxix} n. 3, \textsc{lx}, 160 n. 1.

\LEnt Huart C. \textsc{xv} n. 4; II, \textsc{xviii} n.

\LEnt Hubal deus II, 200.

\LEnt \textit{ḥudūd al-‘ālam} liber 172 n. 8.

\LEnt Hultsch F. 283 (ubi perperam Hultzsch).

\LEnt Humenus \textsc{xxxv} n. 5; cfr. \Name{Boncompagni}, \textit{Intorno alle tavole astronomiche d’ Humenus}, Roma 1871.

\LEnt Ḥunayn b. Isḥāq 310 et n. 3; — eius versio Tetrabibli II, \textsc{xv}, \textsc{xix}, 280, 289, 290, 322, 323, 353, 355; Latine reddita a Platone Tiburtino II, 289 n. 1-3 (cfr. 280), 290-291.

\LEnt al-Ḥusayn b. Muḥ. al-Adamī 303, 319 (= Ibn al-Adamī).

\LEnt Hyades v. Aldebaran.

\LEnt Hyconimus \textsc{xxxv}.

\LEnt Hyde Th. II, \textsc{xv}, 284 n.

\LEnt Hydrae stellae II, \textit{276-277} (ex Vh.); \Gr{α} Hydrae iuxta aṣ-Ṣūfī rubra II, 287 n.

\LEnt Hyginus 301.

\LEnt \Gr{ὑπόγειον} 74 n. 7, 248.

\LEnt \Gr{ὑπόκιῤῥος} II, 283-288.

\LEnt hypotenusa Lunae (\textit{quṭr al-qamar}) i. e. distantia geocentrica in syzygiis \textit{78-79}; hypotenusa Lunae aequata pro epicycli declivitate, i. e. distantia geocentrica extra syzygias \textit{78-79} (adn. 253-256; cfr. II, 224, 225).

\LEnt hypotenusa trianguli umbrae \textit{22} plur. (adn. 181, 182).

\LEnt \Gr{ὕψωμα} II, 313.

\LEnt Jacob G. 171 n. 1.

\LEnt Iacob ben Machir II, 334.

\LEnt Iacobus Bartelensis v. Severus bar Shakakō.

\LEnt Iacobus Edessenus 18 n. bis, 19 n., 165, 167-169, 177.

\LEnt Iahen v. Liber tabularum Iahen.

\LEnt Jarrett H. S. XIX n. 2, 243 n. 3; II, 51 bis.

\LEnt Ibn Abī ’r-Riǵāl (Albohazen) \textsc{xxiii}, \textsc{xxvi}, \textsc{xxix} n. 2, \textsc{lxxviii}, 165, 306; II, \textsc{xi}-\textsc{xii} (editiones), 50 ter, 51 n., 309-310, 311 plur., 312.

\LEnt Ibn Abī Uṣaybi‘ah \textsc{xxvi}, 310, 311; II, 309 n., 333.

\LEnt Ibn al-Adamī (al-Ḥusayn b. Muḥ.) 303, 319.

\LEnt Ibn al-Akfānī v. Hibat Allāh.

\LEnt Ibn al-A‘lam (‘Alī b. al-Ḥusayn) \textsc{xxxiii} n. 2, 158, 160, 293 et n. 2.

\LEnt Ibn al-Ālūsī II, 196 n.

\LEnt Ibn ‘Askar II, 323 n.

\LEnt Ibn al-Athīr II, \textsc{xxix}, 41, 191, 192 et n., 195, 196 n., 333 n.

\LEnt Ibn al-Bannā’ 326 bis; II, 345.

\LEnt Ibn al-Baṭrīq \textsc{xxiii}.

\LEnt Ibn ad-Dāyah v. Aḥmad b. Yūsuf.

\LEnt Ibn Durayd II, 331.

\LEnt Ibn ‘Ezrā v. Abrāhām ben ‘Ezrā.

\LEnt Ibn al-Faqīh II, \textsc{xii}, 40, 41.

\LEnt Ibn al-Fāriḍ 266 n.

\LEnt Ibn al-Farrukhān v. Muḥ. b. ‘Omar.

\LEnt Ibn al-Furāt (Abū ’l-ḥasan) \textsc{ix}, \textsc{xvii}, \textsc{xix}-\textsc{xx}.

\LEnt Ibn Ǵubayr II, \textsc{xvii}, \textsc{xxx}, 201, 325, 344.

\LEnt Ibn Ḥaǵar al-‘Asqalānī, \textsc{xiii} n.

\LEnt Ibn al-Hā’im 326 n.

\LEnt Ibn Ḥawqal II, \textsc{xii}, 40, 47, 53.

\LEnt Ibn al-Haytham (Alhazen) \textsc{xxiv}, 286 n. 1; II, 334.

\LEnt Ibn Hibintà \textsc{xxxiii}, \textsc{lxvi} (eius aetas), 218 ter, 288-289, 309 bis, 312 bis, 339, 343 n., 347.

\LEnt Ibn Hishām II, 200 n.

\LEnt Ibn ‘Irāq v. Abū Naṣr Manṣūr.

\LEnt Ibn Iyās (Pseudo -) II, 195.

\LEnt Ibn al-Kammād \textsc{xxxiii}.

\LEnt Ibn Khaldūn \textsc{xxvi} n. 2, \textsc{xxxiii}, 176 lin. 11; II, \textsc{xvi}, 192 n., 345 n.

\LEnt Ibn Khallikān \textsc{ix}, \textsc{x}, \textsc{xii}, \textsc{xiii}, \textsc{xv}, \textsc{xvi} n. 2, \textsc{xviii}, \textsc{xxxii} lin. 1; II, \textsc{xviii} n.

\LEnt Ibn al-Khaṣīb, al-Ḥasan (Albubater) \textsc{lvi}, 247 n. 8.

\LEnt Ibn Khordādhbeh \textsc{lxvi}, 18 n. 11, 170 n. 8; II, 40 bis, 41, 47.

\LEnt Ibn Kushāǵim v. Kushāǵim.

\LEnt Ibn Mu‘ādh (Aben Mohat) Muḥ. al-Ǵayyānī 310 et n. 8.

\LEnt \Nal{391}Ibn al-Muktafī v. Ǵa‘far.

\LEnt Ibn al-Musharraf v. Abū Bakr.

\LEnt Ibn al-Muthannà 216; ut videtur, est al-Bīrūnī II, 373 n.

\LEnt Ibn Nubātah \textsc{xxvi} n. 2.

\LEnt Ibn al-Qāḍī II, 323 n.

\LEnt Ibn al-Qifṭī \textsc{viii}-\textsc{ix} (add. \textsc{lxx}), \textsc{xxiv}, \textsc{xxvi}, \textsc{lxvi}, \textsc{lxxviii}, \textsc{lxxix}, 160, 299, 303 ter, 310 n. 1, 311; II, 196, 289.

\LEnt Ibn Qutaybah 297; II, 345.

\LEnt Ibn Rosteh \textsc{lxvi}, \textsc{lxxi} n. 2, \textsc{lxxv}, 16 n., 17 n. ter, 18 n. septies, 19 n. bis, 158, 166, 167-169, 170 bis, 172 bis, 176 (add. II, \textsc{xxiii}- \textsc{xxiv}), 218 bis, em. 286-287; II, \textsc{xxvii}, 40 bis, em. 50, em. 51 n., 52.

\LEnt Ibn Sa‘d II, 196 n., 200 n.

\LEnt Ibn Sa‘īd al-Maghrabī (Abū ’l-ḥasan Nūr ad-dīn ‘Alī b. Mūsà b. Muḥ. b. Sa‘īd) II, \textsc{xiv} et n. 5, 219, 220.

\LEnt Ibn as-Samḥ (Abū ’l-Qāsim Aṣbagh) \textsc{xxxii} n. 4, 214, 240 bis.

\LEnt Ibn Shādhān \textsc{xxvi} n. 2.

\LEnt Ibn ash-Shāṭir 160; II, 324.

\LEnt Ibn Sīdah II, 354.

\LEnt Ibn as-Subkī (Tāǵ ad-dīn) II, 392 n.

\LEnt Ibn Surayǵ 266.

\LEnt Ibn Taymiyyah II, \textsc{xxx}, 196 plur.; quando mortuus ibid. n. 1.

\LEnt Ibn Waḥshiyyah \textsc{xviii}.

\LEnt Ibn al-Wardī 319.

\LEnt Ibn Waṣīf Shāh \textsc{xliii} n. 6.

\LEnt Ibn Yūnus \textsc{xxxii} n. 3, \textsc{xl} n. 5, \textsc{lxvi} (et emend. II, \textsc{xvii}), 42 n., 44 n., 156, 157-158, 159 plur., 160 bis, 164, 182, 183, 184, 186, 192, 193, 209 n. 2, 210-211, 213, 214 plur. (em. n. 1), 216, 218, 219 plur., 221 ter, 222, 224, 226, 235 ter, em. 238 bis, 239, em. 241, 242, 243, 244, 245, 261, 283, 286 n., 292 n. bis, 293 bis, 298, 306, 307 n.; II, 48, 50 ter, 51 quater, 52, 215, 219 plur., 220, 323 bis.

\LEnt Ibn az-Zayyāt \textsc{xvii}.

\LEnt Ibrāhīm b. Sinān b. Thābit 301, 304.

\LEnt Ideler L. 67 n., 125 plur., 207, 244, 245, 285 bis, 297; II, \textsc{xxi}, 191, 194, 233, 324, 342, 346, 348.

\LEnt \Gr{ἴδιον, ἰδία κίνησις} II, 329.

\LEnt \Gr{ἰδιοπρόσωπος, ἰδιοπροσωπία} \textsc{xxi} n. 4; II, 356.

\LEnt \textit{iehuzar} 250.

\LEnt ieiunium Muslimorum mense ramaḍān 265-266 (add. \textsc{lxxv}).

\LEnt \textit{ieuzahar} \textsc{lxxvi}.

\LEnt Iezdegerdes v. Yazdaǵird.

\LEnt \textit{jīva} 155.

\LEnt Ikhwān aṣ-ṣafā’ 286; II, \textsc{xiii}.

\LEnt \textit{al-iklīl} \textit{125} (adn. 296).

\LEnt ‘Immānū’ēl ben Ya‘ăqōb \textsc{xxxiv}.

\LEnt \textit{al-inārah} \textsc{xxi} n. 4.

\LEnt inclinatio epicycli planetarum inferiorum v. epicyclus.

\LEnt index capitum \textit{1-4}; librorum per compendia indicatorum \textsc{lxv}-\textsc{lxix} et II, \textsc{xi}-\textsc{xv}.

\LEnt Indi \textsc{xli} paen.; eorum voces technicae apud Arabes \textsc{xlii}-\textsc{xliii}; proiectione orthographica utuntur \textsc{xlviii}; medius Terrae locus iuxta eos 165; gnomonem in 12 partes dividunt 182 bis; functionum trigonometricarum nomina 155, 156; obliquitas eclipticae 158, 161 ter; annus sidereus 206-207, 209; aequatio centri Solis 213; apogeum Solis 216, 217, 218; nodi lunares 251; novilunium 268 n. 3, 269; calculus coniunctionis apparentis Solis et Lunae 280; apparitiones planetarum 284; distantiae planetarum 287-288; praecessio aequinoctiorum 293; trepidatio fixarum 293, 299, 302, 303; stationes lunares 297; proiectio radiorum 312; astrologica II, 310, 311 ter, 313. — V. in indice geographico.

\LEnt indictiones Byzantinae 67 n. 1, 209.

\LEnt initia annorum et mensium v. signa.

\LEnt instrumenta astronomica Albatenii \textsc{xlv}-\textsc{xlvi}; errores ab iis provenientes \textit{138-139}.

\LEnt insula (\textit{ǵazīrah}) etiam paeninsulam significat II, 215 n.

\LEnt intercalatio diei in fine Decembris II, 302 (adn. 314-316).

\LEnt interpolatio mathematica (\textit{ta‘dīl}) \textit{11} (adn. 156), \textit{22} paen.; passim in commentario in tabulas.

\LEnt interpretes Latini aevi medii \textsc{xxx}-\textsc{xxxi}.

\LEnt Ioannes Anglicanus (Ashenton) \textsc{lxxiii}.

\LEnt Iohannes de Capua \textsc{xxvii}.

\LEnt \Nal{392}Iohannes Hispalensis \textsc{xxviii}, \textsc{xxx}-\textsc{xxxi}, \textsc{lvii}, \textsc{lxxx}, 158; II, 50 bis.

\LEnt Iohannes de Ianua \textsc{xxxvi}.

\LEnt Iohannes de Lineriis \textsc{xxxvi}.

\LEnt Iohannes de Monte Regio v. Regiomontanus.

\LEnt Iohannes de Saxonia \textsc{xxxvi} n. 6 et 7, 311 n., 312 n., 317.

\LEnt Iohannes de Scicilia \textsc{xxxvi}.

\LEnt Jones F. II, 42.

\LEnt Ioseph ben Eliezer v. Yōsēph ben Eli‘ezer.

\LEnt Jourdain \textsc{xlix} n. 1.

\LEnt \textit{iozahar} 250.

\LEnt \textit{īraqlās} v. Pollux.

\LEnt ‘Īsà b. al-Muṭahhar II, 355.

\LEnt Isaac Israelita \textsc{xxxiv}, 303 n. 8.

\LEnt Isḥāq b. Ḥunayn 298 et n. 4, 310 n. 3.

\LEnt \textit{ishu} 156.

\LEnt Isidorus Characenus \textsc{xiii}.

\LEnt \textit{ism} v. nomina virorum.

\LEnt al-Iṣṭakhrī II, \textsc{xii}, 40, 53.

\LEnt iter medium II, 203-204.

\LEnt \textit{Itinerarium Antonini}, liber II, 46 n. 204, 47 n. 208.

\LEnt \textit{ittiṣāl} apud astrologos « applicatio » \textsc{xix} n. 3, 305 n. 6; v. applicatio.

\LEnt Iudaei de novilunio 269 n. 2 (add. \textsc{lxxv}), \textsc{xli}; mathematici \textsc{xxxiii}-\textsc{xxxiv}, \textsc{lxxi}, \textsc{lxxx}.

\LEnt Iulianus Apostata II, \textit{2}, \textit{3} (adn. 192, 195).

\LEnt Iulianus Laodicensis \textsc{lxxi}, \textsc{lxxii}.

\LEnt Iunctinus Fr. II, 309.

\LEnt Iupiter planeta, longitudo eius apogei ab al-Battānī emendata \textit{66}.

\LEnt \textit{jyā} « chorda » et « sinus » apud Indos 155.

\LEnt \textit{jyārdha} 155.

\LEnt \textit{kadkhudāh} II, 355-356.

\LEnt Kaestner Abr. G. 155.

\LEnt \textit{al-kaff al-khaḍīb} II, \textit{182}.

\LEnt \textit{kalbā d-gabbārā} \RtoL{\Wd{SY}{ܟܠܒܐ} \Wd{SY}{ܕܓܢ̄ܒܪܐ}} (Sirius) II, 287 n.

\LEnt al-Kalçâdi v. al-Qalaṣādī.

\LEnt Kampers Fr. \textsc{lxxiv}.

\LEnt \textit{al-kātib}, Mercurii planetae nomen duobus locis spuriis, 291, 324 (add. \textsc{lxxvi}).

\LEnt al-Kattānī II, 323 n.

\LEnt Kay H. C. II, 37.

\LEnt Kaynūk II, 46 n. 205.

\LEnt \Gr{κέντρον, κέντρωσις} (paxillus) 248; arcus eclipticae II, 335.

\LEnt \textit{kephel} \RtoL{\Wd{HE}{כֶּפֶל}} \textsc{lxxi}.

\LEnt Keplerus Ioh. 214, 218.

\LEnt Kessler K. II, 396.

\LEnt Khālid b. ‘Abd al-Malik al-Marwarrūdhī 157, 211.

\LEnt khalifae, eorum chronologia II, \textit{4-6} (adn. 197-198).

\LEnt al-Kharaqī (Abū Muḥ. ‘Abd al-Ǵabbār), \textsc{xxxii} n. 4, \textsc{lxvi}-\textsc{lxvii}\PrNote{1}{392}{Quae ibi de eius nomine ac vita scripsi confirmantur libro nuper edito Tāǵ ad-dīn \Name{Ibn as-Subkī}, \textit{Ṭabaqāt ash-Shāfi‘iyyah al-kubrà}, Kahirae 1324 (1906), IV, 242-243, unde colligitur Abū Aḥmad (sic) ‘Abd al-Ǵabbār b. ‘Abd al-Ǵabbār b. Muḥ. b. Thābit b. Aḥmad ash-Shāshī al-Kharaqī natum esse in vico Kharaq prope Merw die 28 rabī‘ I 477 (4 Augusti 1084), studia iuris et mathesis et philosophiae excoluisse, obiisse in urbe Merw die dominica 1 shawwāl 553 26 Oct. 1158). – Eius patruus (\textit{‘amm}) ‘Abd ar-Raḥmān b. Muḥ. b. Thābit Abū ’l-Qāsim ath-Thābitī al-Kharaqī (m. 495) memoratur ab \Name{Ibn} \Name{as-Subkī} l. c. et III, 227-228. } (eius nomen), 17 n. 4, 18 quinquies, 19 bis, 159, 167-169, 169-175 (add. \textsc{lxxiii} et II, \textsc{xxiii}-\textsc{xxiv}), 176, 240 bis, 245, 292.

\LEnt al-Kharaqī (Muḥ. b. Aḥmad b. Abī Bishr) \textsc{lxvii}.

\LEnt al-Khayyāṭ, Abū ‘Alī Yaḥyà (Abohaly, Albohali) \textsc{lvi}, 247 n. 6.

\LEnt al-Khāzin v. Abū Ǵa‘far.

\LEnt al-Khāzinī \textsc{xxxi} n. 5, \textsc{xxxiii}, \textsc{lxviii} (aetas), \textsc{lxxii}, 159, 161, 245, 269-271, 279-281, 282, 292, 304 n., 323; II, 193, 194, 199, 322, 333 bis, 346, 350.

\LEnt Khosrov secundus, Armeniae rex II, 42.

\LEnt Khuwārizm regio, calendarium 207; v. in indice geographico.

\LEnt al-Khuwārizmī (Muḥ. b. Mūsà) \textsc{xiv} n. 4, \textsc{xxvi}, \textsc{xxxiii} lin. 5, \textsc{xxxiv} n. 1, \textsc{xxxv} (= Algorismus), \textsc{xlii}, \textsc{xlix} (= Alchoarismus), \textsc{lxxi}, 154, 157, 269, 312 et n. 4, 319; II, \textsc{xii}, \Nal{393}34, 35, 36, 37 ter, 38 plur., 39 plur., 40 plur., 41 plur., 42 plur., 43 plur., 44 plur., 45 plur., 46, 47 bis, 49, 50 plur., 51 plur., 52 plur., 53 plur., 54 plur., 210 plur., 211 plur., 212 plur., 213, 216, 217, 219 bis, 309 n., 333, 373 n.

\LEnt al-Khuwārizmī (Abū Bakr) II, 50 n.

\LEnt Kiepert H. II, 38.

\LEnt Kiepert R. \textsc{xiii}, \textsc{xiv} n. 4; II, 40 bis, 41 quater, 42 bis, 46 plur., 48.

\LEnt al-Kindī, Ya‘qūb b. Isḥāq (Alkindus) \textsc{lxxviii}, 166 bis, 168 n. 1 et 5, 310, 313; II, 196, 199 n., 211 n., 311-312 (liber aphorismorum, liber secretorum stellarum), 349 n.

\LEnt al-Kindī v. Abū ‘Umar Muḥ.

\LEnt al-Kindī v. ‘Umar b. Muḥ.

\LEnt \textit{Kitāb al-aghānī} liber II, 196 n. bis; \textit{tables} em. \textsc{xviii} n. 1.

\LEnt \textit{Kitāb al-fihrist} liber v. an-Nadīm.

\LEnt \textit{Kitāb al-manshūrāt} 288 bis, 289 (add. II, \textsc{xxv}-\textsc{xxvii}).

\LEnt \textit{Kitāb ṣūrat al-arḍ} v. Liber figurae Terrae.

\LEnt Klamroth M. \textsc{xliii} n. 3; II, 323, 348 bis.

\LEnt \Gr{κλῆρος τῆς τύχης} v. pars fortunae.

\LEnt Knobel Edw. B. \textsc{lxxii}; II, \textsc{x}, \textsc{xii} bis, 272 n. 1 et 2, 284 ter, 285 n. ter, 286.

\LEnt \Gr{κοίλωμα} II, 314.

\LEnt Koldewey II, 41.

\LEnt Koppe M. 155 bis, 156 bis.

\LEnt \textit{kramajyā} 156.

\LEnt von Kremer A. \textsc{lxxv} (add. II, \textsc{xvii}).

\LEnt Kroll W. 309 n.

\LEnt Krumbacher K. 159 n. 8.

\LEnt \textit{Ktābā da-nsīrē} liber, quid apud Barhebraeum II, \textsc{xxvi}-\textsc{xxvii}.

\LEnt \textit{Ktābā d-ḥārānāyē} liber \textsc{xliv}.

\LEnt Kugler F. X. 208 n. 5, em. 209, 218, 236 n. 2, 292 n. 1, 301.

\LEnt \textit{kunyah} v. nomina virorum.

\LEnt Kushāǵim II, \textsc{xviii} et n.

\LEnt Kūshiyār b. Labbān al-Ǵīlī \textsc{xxxiii}, \textsc{lxxii}, 67 n. 1, 243, 245, 269, 325; II, 194, 353.

\LEnt al-Kutubī \textsc{xi} n. 7.

\LEnt Lacaille N.-L. II, 175, 272.

\LEnt de Lagarde P. II, \textsc{xxx} n.

\LEnt La Lande J. \textsc{xvii} n. 1, \textsc{xxxix} n. 3, \textsc{xl}, 160 n. 1.

\LEnt \Gr{λαμπήνη} \textsc{xxi}-\textsc{xxii}; II, 355.

\LEnt de Landberg C. II, 37.

\LEnt Lane Edw. 14 n. 2; II, 321 ter, 322, 324 bis, 325 bis, 326 bis, 327, 329 plur., em. 330, 331 plur., 332 plur., 333 plur., 334, 336 plur., 337, 338 bis, em. 340, em. 342 plur., 344 bis, 345, 347, 351.

\LEnt Langlès L. II, 52.

\LEnt Lansbergius Ph. 214.

\LEnt latitudo aequata climatis vel urbis \textit{81} (adn. 258); stellae \textit{32} lin. 3.

\LEnt latitudo stellae e datis declinatione et longitudine eruta \textit{37} (adn. 199-200).

\LEnt latitudo urbium v. altitudo poli; \textit{20}, \textit{29} \textit{30}; tabulae II, \textit{33-54} (adn. 209-220).

\LEnt latus primum, secundum, tertium, quartum \textit{39-40} (adn. 202; cfr. \textsc{xlviii} n. 4), \textit{131} (adn. 307).

\LEnt Lazcano J. \textsc{lxiv}.

\LEnt Le Strange G. v. Strange.

\LEnt Legge J. 272 n.

\LEnt Lelewel J. \textsc{lxii}, em. 167, 319; II, \textsc{xiv} n. plur., 33 ter, 34, 36, 37 plur., 38 bis, 43 bis, 44 plur., 46, 47 bis, 48 ter, 49 bis, 50 bis, 51 bis, 52 plur., 53, 54, 209, 210, 215, 218 n. ter, 219 n., 365.

\LEnt Leo de Balneolis v. Lēwī ben Gersōm.

\LEnt Leonis stellae II, \textit{158-159} (add. 280-281).

\LEnt Leporis stellae II, \textit{171} (et add. 282).

\LEnt Lepsius R. 205, 244.

\LEnt Lerchundi J. II, 202.

\LEnt Letronne J. A. 205-206 (em.), 244, 298 n., 299-300, em. 300, 301 (et em. n. 4).

\LEnt Leverrier J. J. 213, 215, 241.

\LEnt Lēwī ben Gersōm (Leo de Balneolis) \textsc{xxxiv}, \textsc{xxxvi}, \textsc{lxvii}, 218 et n. 1, 293.

\LEnt liber causae causarum II, 312.

\LEnt liber figurae Terrae \textsc{xli}, \textsc{xlii}, \textit{1}, \textit{19}, \textit{20} bis; II, \textit{33}, \textit{37}, quid 209-213.

\LEnt liber Ḥarrānensis \textsc{xliv}.

\LEnt liber de horis planetarum \textsc{xxix}-\textsc{xxxi}.

\LEnt liber de instrumentis observatoriis qui in Almagesto ponuntur \textsc{xxiv}.

\LEnt liber introductionis in artem sphaericam, false Ptolemaeo adscriptus, v. Geminus.

\LEnt \Nal{394}liber introductorius [ad librum] iudiciorum Arabum 291 (emend. \textsc{lxxvi}-\textsc{lxxviii}).

\LEnt liber de motu octavae sphaerae, \textsc{xxxvi} n. 1 (emend. II, \textsc{xvi}-\textsc{xvii}). — Alter v. Thābit.

\LEnt liber novem iudicum II, \textsc{xi} n.

\LEnt liber de ortu triplicitatum \textsc{xxviii}-\textsc{xxxi}.

\LEnt liber de planetis et ascendente \textsc{xxv}-\textsc{xxvi}.

\LEnt liber tabularum Iahen 310; II, 220 et n.

\LEnt Librae stellae II, \textit{161} (et add. 281).

\LEnt Libri G. 297 n. 5.

\LEnt \textit{Libro del quadrante sennero} \textsc{lviii}; II, \textsc{viii} n.

\LEnt \textit{Libros del saber de astronomia} \textsc{lvii}-\textsc{lviii}, 158 bis, 160, 163, 240 bis, 248, 249, 308 plur., 309 plur., 310 plur., 313 n., 319 n.; II, 280, 315, 323, 337 n., 339, 340, 342, 347 n.

\LEnt Lidzbarski M. II, \textsc{xxix}.

\LEnt Liechtenstein P., editor Almagesti a Gherardo Cremonensi ex Arabico translati, II, 271, 272 plur., 273, 280, 283-287; — passim in notis II, 144-177, 274-283; — adductus II, \textsc{xi} n., 266, 267, 269, 271.

\LEnt limes borealis planetarum v. terminus.

\LEnt linea \textit{x} quid interdum significet 200.

\LEnt lineae horariae in sciotherico describendae II, 296; cfr. horae

\LEnt linea meridiana per stilum aut per calculos reperta \textit{24-25}.

\LEnt Lippert J. \textsc{lxx}, \textsc{lxxviii}, 299 n. 5; II, 194, 202.

\LEnt van der Lith P. A. 170 quater.

\LEnt litterae alphabeti Arabici valore numerali sumptae II, \textsc{v}-\textsc{vi}.

\LEnt locus stellae in ecliptica = longitudo.

\LEnt Loftus W. K. II, 42.

\LEnt longinquitas v. distantia.

\LEnt longitudo stellae cuiuscumque ex datis declinatione et gradu cum stella culminanti eruta \textit{36-37} (adn. 197-199); stellarum fixarum longitudines v. stellae.

\LEnt longitudo media Solis, Lunae, planetarum e tabulis eruenda \textit{71}.

\LEnt longitudo urbium, a quo meridiano numerata \textit{19-20} (cfr. II, 213); quomodo deducta \textit{20}; respectu ar-Raqqah \textit{73}; longitudines praecipuarum regionum et urbium II, \textit{33-54} (adn. 209-220).

\LEnt Longomontanus Chr. 214, 218.

\LEnt Loth O. \textsc{lxxvii}-\textsc{viii}; II, \textsc{xviii} n., 199 n., 200, 326.

\LEnt \Gr{λόξωσις}, obliquatio seu reflexio planetarum inferiorum II, 250.

\LEnt Luna, eius sphaerae seu doctrina generalis \textit{50-51} (adn. 223-224, cfr. II, 223 sqq.); eius lumen a Sole provenit \textit{61}; phases \textit{61-63}; diametrus apparens (angularis) ab al-Battānī ex eclipsibus eruta \textit{57-58} (adn. 236), \textit{60-61}, \textit{97} (cfr. \textit{123}, adn. 290-291); diametrus apparens in syzygiis duobus modis emendata \textit{97} lin. 13-17 et 21-23; diametri apparentis variatio in syzygiis 235 lin. 2-6; diametrus respectu Terrae \textit{60}; magnitudo respectu Terrae \textit{61}; semidiametrus excentrici \textit{52} lin. 28; semidiametrus epicycli (sinus aequationis simplicis) \textit{48}, \textit{51} paen., 220-221; excentricitas eius orbitae \textit{52} lin. 11-29; v. epicyclus Lunae.

\LEnt Luna, eius parallaxis quid \textit{76-77}; in quam partem parallaxis longitudinis eveniat 251-252; ratio parallaxis long. ad parall. latitudinis \textit{77} (adn. 251); ambarum ratio ad parall. altitudinis \textit{77}; parall. long. et latit. supputatae \textit{81-82}; tabulae Theonis pro septem climatibus \textit{82} (adn. 262) et II, \textit{95-101} (adn. 237); tabularum usus \textit{82-84} (adn. 262-263); parall. harum tabularum emendandae \textit{84} lin. 38-40 (adn. 264); determinatio parall. long. in calculo coniunctionum apparentium et eclipsium \textit{104-106} (adn. 277-281); — parallaxes altitudinis iuxta quatuor terminos \textit{78} (et II, 235-237); earum supputatio directa \textit{79}; supputatio per tabulas \textit{79-81}; ex observatione Lunae in nonagesimo cognitae \textit{85} (adn. 264); tabulae Ptolemaei II, \textit{93-94} (adn. 235-237).

\LEnt Luna, eius apogeum \textit{50}; apogeum verum et medium epicycli \textit{53-54} et II, 224.

\LEnt Luna, motus anomaliae 50 n. 4, \textit{54} (adn. 225-226); anomalia aequata \textit{75} (cfr. II, 225); anomaliae correctio in supputandis coniunctionibus veris \textit{93} lin. 38-40, \textit{95-96} (adn. 273-274); v. Lunae tabulae mediorum motuum.

\LEnt \Nal{395}Luna, eius maxima latitudo \textit{54}; tabulae latitudinis II, \textit{78-83} (adn. 227); latitudo tabulis deducta \textit{76}; argumentum latitudinis \textit{76} (adn. 250-251 et emend. \textsc{lxxiv}) et II, 227; motus latitudinis \textit{50} (cfr. II, 229 n.); motus lat. emendatus ab al-Battānī \textit{54} (adn. 225).

\LEnt Luna, eius nodi \textit{50} (adn. 250); motus nodi emendatus ab al-Battānī \textit{54} (adn. 225-226); motus nodi borealis \textit{75-76} (adn. 250, cfr. \textsc{xliii} lin. 5-6); quomodo in tabulis descriptus II, 204; v. Lunae tabulae mediorum motuum.

\LEnt Luna, motus longitudinis medius \textit{50} lin. 36; a Ptolemaico diversus \textit{54} (adn. 225-226); acceleratio saecularis \textsc{xxxix}-\textsc{xl}; adhuc incerta theoria motus 232-233; quomodo ab antiquis reperiebatur 225; in tabulis al-Battānī 18′ addidit \textit{49} (adn. 222); longitudo vera a tabulis deducta \textit{75} et II, 225; v. Lunae tabulae mediorum motuum.

\LEnt Luna, dupla elongatio a Sole medio [i. e. duplus motus synodicus vel relativus] 50 n. 3, \textit{53} lin. 3 (cfr. II, 225).

\LEnt Luna, praecessio (\textit{sabq}) inaequalis horaria respectu Solis [i. e. motus synodicus vel relativus horarius verus] \textit{94} lin. 3-12, 278; eius supputatio \textit{150} (adn. 273 et 327); tabella II, 88 (adn. 231).

\LEnt Luna, motus synodicus vel relativus v. Lunae dupla elongatio, Lunae praecessio.

\LEnt Luna, tabulae mediorum motuum longitudinis, anomaliae et nodi borealis, ad calendarium Arabicum II, \textit{19-23} (adn. 203-204); ad calendarium Romanum aerae Dhū ’l-qarnayn II, \textit{72-77} (adn. 222-223); annis tropicis II, \textit{187} (adn. 295); in motibus e tabulis eliciendis aequatio temporis negligi non potest \textit{49} lin. 1-3.

\LEnt Luna, inaequalitates eius motus et aequationes \textit{50-54} et II, 223-225; inaequalitas simplex seu prima \textit{50}, \textit{51} et II, 223; inaequalitas altera \textit{50}, \textit{51}, \textit{52} et II, 225; effectus ambarum inaequalitatum supputatus et tabulis descriptus \textit{52-54} et II, 223-225; aequatio simplex \textit{47-48}, \textit{51-52} (adn. 224) et II, 223-224; aeq. simplex tempore syzygiarum apparet \textit{51} lin. 33 sqq.; sinus aequationis simplicis est semidiametrus epicycli v. epicyclus; aequatio anomaliae [seu prosneusis epicycli Lunae] II, 224-225 (cfr. \textit{54}); aequatio composita seu tota \textit{75} et II, 225; evectio 224; evectionis duplum est secunda inaequalitas veterum II, 225; evectionis calculus in coniunctionibus 273-274; tertia inaequalitas seu variatio est duplum circiter aequationis anomaliae (seu prosneusis epicycli) 224 et II, 225 n.; tabulae aequationum II, \textit{78-83} (adn. 223-227).

\LEnt Luna, eius motus inaequalis horarius v. Lunae praecessio.

\LEnt Luna, eius vis luminis in applicationibus \textit{130} (adn. 305-306).

\LEnt Luna, v. altitudo; azimuth Lunae; distantia Lunae a centro Terrae; distantia zenithalis Lunae; eclipses; stationes; syzygiae.

\LEnt Luna nova, doctrina eius apparitionis \textit{85-92} (adn. 265-272); cur cognitio eius apparitionis difficilis \textit{85-86}; vulgares de eius apparitione errores \textit{86} lin. 2-8 (adn. 266); cur Arabibus et Muslimis eius cognitio necessaria \textit{85} (adn. 265-266 cum add. \textsc{lxxv} et II, \textsc{xvii}); Lunae novae nuncium apud Iudaeos \textsc{lxxv}; novilunii visio incerta apud Muslimos 265-266 (add. \textsc{lxxv} et II, \textsc{xvii}); cur ab antiquis novilunii doctrina neglecta \textit{86} lin. 8-11; veterum opinio \textit{86} lin. 11-13, \textit{88} lin. 1-3; Albatenii doctrina apparitionum vespertinarum Lunae novae \textit{86-87} (adn. 266-268); Albatenii doctrina ab al-Khāzinī exposita 269-270; aliorum doctrinae 268-269, 270-271; arcus medius apparitionis ab al-Battānī constitutus \textit{86} (adn. 266-267 nr. I et II); arcus apparitionis duplici ratione aequatus \textit{87} (adn. 267-268), \textit{88} (adn. 271); arcus aequatorialis apparitionis \textit{88} lin. 5-6; apparitio matutina in fine mensis \textit{89}; falx Lunae visibilis 266-267, 268, 271; fusus 271; imago Lunae novae delineata \textit{89-90} (adn. 271); cornuum directio in horizonte \textit{90}; ex quo horizontis puncto apparebit \textit{90-92} (adn. 271-272); quamdiu radii Solis post occasum impediant visionem \textit{90} lin. 32-33.

\LEnt \Nal{396}Lupi stellae II, \textit{174-175} (et add. 283).

\LEnt Lyrae stellae II, \textit{148-149} (et add. 278).

\LEnt Mādī, Mādāy, Mādhawī, cognomen Darii primi seu Nabonadii II, \textit{2} (adn. 193).

\LEnt von Mädler J. H. \textsc{xli} n. 1.

\LEnt \textit{Mafātīḥ al-‘ulūm} liber 284 et n. 2, 325 plur.; II, 194, 310, 313 bis, 325, 328, 339, 340 bis, 342, 347 n., 352 n.

\LEnt Maginus (Magini) G. A. 214, 313 n.; II, 258.

\LEnt Mahmoud Effendi (postea Maḥmūd bāshā al-Falakī) II, 200 bis.

\LEnt Mahometus v. Muḥammad.

\LEnt Maimonides M. \textsc{xxxiv}, \textsc{lxxv}.

\LEnt al-Makīn v. Elmacinus.

\LEnt \textit{al-malakī}, Regulus II, \textit{159} (et adn. 280), 353.

\LEnt al-Malik al-Kāmil II, 45 n. 194.

\LEnt Māmā, Māmāyā II, 194-195 (add. II, \textsc{xxix}).

\LEnt al-Ma’mūn khalifa, eius astronomi \textsc{xlii}, 157 ter, 158 ter, 165, 211 ter, 214 bis, 218-219, 221, 226, 239, 280 n. 2, 292, 302; II, \textsc{xxiv}- \textsc{xxv}; — eius geographia II, \textsc{xii}, 50 n. 235, 210, 213.

\LEnt Mandaei \textsc{xv}. — De eorum doctrina v. etiam K. \Name{Kessler}, \textit{Mandäer} (Realencyclopädie f. protestantische Theologie u. Kirche, 3. Aufl., t. XII, Leipzig 1903, p. 155-183).

\LEnt Manethon 301.

\LEnt Manilius 301.

\LEnt Manitius C. II, \textsc{xix} n.

\LEnt \textit{mankib al-faras}, \Gr{β} Pegasi, II, \textit{154}.

\LEnt \textit{mankib al-ǵawzā’}, Betelgeuze, \Gr{α} Orionis, II, \textit{168}, \textit{179}; eius color II, 283, 285-286, 287.

\LEnt Mannert K. \textsc{xiii} n. 8.

\LEnt Mansell II, 40.

\LEnt \textit{al-manshūrāt} v. \textit{Kitāb}.

\LEnt mansiones lunares v. stationes.

\LEnt al-Manṣūr 207 lin. 8.

\LEnt Manṣūr b. ‘Alī b. ‘Irāq v. Abū Naṣr.

\LEnt Mānūskīhar 218 n. 4.

\LEnt Manzoni R. II, 44.

\LEnt al-Maqdisī v. al-Muqaddasī.

\LEnt al-Maqqarī II, 335, 354.

\LEnt al-Maqrīzī 207 n. 3, 244 n. 1; II, 194 n.

\LEnt \textit{Marāṣid al-iṭṭilā‘} liber \textsc{xii}, n. 6; II, \textsc{xxiv}.

\LEnt Marçais G. II, \textsc{xxx}.

\LEnt Marçais W. II, 347.

\LEnt al-Marghītī v. Muḥ. b. Sa‘īd.

\LEnt Margoliouth D. S. II, \textsc{xii}, \textsc{xvii} ter.

\LEnt Mārī II, \textsc{xxviii}.

\LEnt Marquart J. II, \textsc{xxiii} n., \textsc{xxviii} ter, 193, 387.

\LEnt Marr N. II, 347.

\LEnt Marracci L. II, 196 n. (et \textsc{xxx}).

\LEnt Marre A. 326 n.

\LEnt Martianus Capella 67 n. 5.

\LEnt Martin Th.-H. \textsc{xxxvii} n. 2, \textsc{lxxiv}, em. 205-206, 244, 245, 292, 298 n., 299-300, em. 300, 301 (et em. n. 4), 303 n. bis; II, \textsc{xx} n.

\LEnt Martin v. Henry-Martin.

\LEnt Marty P. II, \textsc{xviii}.

\LEnt Mā-shā’-Allāh (Messahala, \Gr{Μασάλα}) \textsc{xliv}, 218 n. 4, 304 n., 313.

\LEnt Maslamah al-Maǵrīṭī \textsc{xxv}, \textsc{xxxiii}, \textsc{xlix} (et emend. II, \textsc{xvi}), \textsc{l} n. 3, 292; II, 198, 201, 300, 301, 308-309, 314 bis, 316.

\LEnt Maslem v. Maslamah.

\LEnt al-Mas‘ūdī, eius libri \textit{Prairies d’or} et \textit{at-Tanbīh} \textsc{xxxiii}, \textsc{lxvii}, 16 n. 1, 17 quater, 18 ter, 19 ter, 67 n. 1, 166 ter, 167, 168 plur., 169 plur., 171. — \textit{Prairies d’or} 165, 176, 244 n. 1; II, \textsc{xxiv}, 47, 49, 53, 193, 195, 197, 198 plur., 355 n.; — \textit{at-Tanbīh} \textsc{lxxviii} (emend. II, \textsc{xix}), 170, 207, 216, em. 217 bis, 218 bis, em. 219, em. 243 n. 2, 244 n. 1; II, 47, 48, 194, 195 bis, 197, 198, 213, 329, em. 339, em. 351 n.

\LEnt \textit{mathal} pl. \textit{amthāl} \textsc{lxxi} n. 2.

\LEnt \textit{māurviká} 155.

\LEnt \textit{mdabrānā} \RtoL{\Wd{SY}{ܡܕܒܪܢܐ}} II, 331.

\LEnt Medorum reges v. reges.

\LEnt medium (\textit{wasaṭ}) i. q. motus medius \textit{42} lin. 24.

\LEnt medium Caelum, intersectio eclipticae et meridiani superioris, meridianus superior, 248; v. culminatio, distantia Solis, distantia Terrae.

\LEnt Mehemet Ibim Iabet. . . . ., i. q. al-Battānī \textsc{lxi}.

\LEnt Me’īr al-Dabī II, 365.

\LEnt Meissner B. II, 42.

\LEnt Mekkah, eius calendarium vetus II, 200; eius azimuth v. azimuth qiblae; v. in indice geographico.

\LEnt Melgunof G. 172 n. 4.

\LEnt Menelaus, eius observationes fixarum \textit{124}, 292, \Nal{397}293-294 (cfr. II, 270 n.), 299; II, 161; catalogus fixarum false ei tributus II, 269-270; eius theorema 192 n. 2, 259.

\LEnt menses Arabum \textit{66}; — Romanorum \textit{67}; — Coptorum \textit{67} (duplici ratione Arabice designati 209 n. 3, 243, add. \textsc{lxxiv}); — Persarum \textit{67}; — nomina Latina mensium apud Arabes II, 201-203 (add. \textsc{xxx}); — nomina Syriaca II, 203.

\LEnt mensium initia v. signa.

\LEnt Mercurius nunquam Soli opponitur \textit{55} (adn. 226); eius sphaeram umbra Terrae in eclipsibus pertransit \textit{54} (adn. 226); eius anomalia emendata ab al-Battānī \textit{66} (adn. 242); eius parallaxis \textit{77} (adn. 252-253); bis in signorum ambitu perigeum pertransit \textit{113} lin. 36-37; vocatus a nonnullis \textit{al-kātib} 291, 324; peculiaritates in eius motus longitudinis doctrina II, 243-245; v. planetae.

\LEnt meridianus primus a quo longitudines urbium computantur \textit{19-20}; iuxta Indos 165; primus meridianus Africae Occidentalis primitus a Ptolemaico non differebat II, 213; longitudo et dimensio gradus meridiani \textit{19} (adn. 164-165).

\LEnt meridianus caelestis v. culminatio.

\LEnt meridies, qualis antiquis astronomis 228 n. 2. — V. linea meridiana.

\LEnt Meryem Čelebī, nomen a Sédillot ita false lectum pro Mīram Čelebī.

\LEnt Messahala v. Mā-shā’-allāh.

\LEnt Meton 41 n. 6, 300.

\LEnt Meyer P. C. II, 220 n.

\LEnt Mez A. II, 363.

\LEnt \textit{al-miǵlad} (?), \Gr{π}\textsuperscript{6} Orionis II, \textit{169}.

\LEnt \textit{miḥrāb} 318.

\LEnt \textit{al-mihraǵān} \textit{67}.

\LEnt milliaria (\textit{mīl}) Arabica \textit{19} (adn. 164-165).

\LEnt \textit{mimsāk} \RtoL{\Wd{HE}{מִמְסָךְ}} \textsc{lxxviii}.

\LEnt minuta unius gradus \textit{6}.

\LEnt \textit{mir’āh} \textsc{lxxv} (add. II, \textsc{xvii}-\textsc{xviii}).

\LEnt Miram Čelebī 154 ter, 183; II, 335 plur., 339, 352.

\LEnt \textit{al-mirzam} \textit{125}, \textit{126}, 295 plur.; — II, \textit{283} (ex Vh.; \Gr{β} Canis minoris).

\LEnt Mittwoch E. \textsc{xi}.

\LEnt \Gr{μῖξις} II, \textsc{xix}.

\LEnt \textit{mizāǵ} 297-298 (add. \textsc{lxxviii} et II, \textsc{xviii}-\textsc{xix}).

\LEnt molae motus \textit{16} lin. 22 et 23.

\LEnt Mommsen Th. 244.

\LEnt de Monteregio I., v. Regiomontanus.

\LEnt de Montfaucon B. \textsc{xxviii} n. 2.

\LEnt Montucla J. F. \textsc{xv} n. 4, \textsc{xvii} n. 1, \textsc{xxiv}, \textsc{xl}, \textsc{lxxiv}, 205.

\LEnt mora (\textit{makth}) in eclipsibus, quo sensu ab al-Battānī usurpata 275; II, 232.

\LEnt Mordtmann J. H. II, 47.

\LEnt Morelli Iac. II, 196.

\LEnt de Morgan J. II, 45, 53 bis.

\LEnt Moritz B. II, 41, 46, 47 bis, 49.

\LEnt Mouliéras Aug. II, \textsc{xxix} n.

\LEnt Mouravieff 172 n. 4.

\LEnt Mubārak-shāh b. Ibrāhīm \textsc{lxv}.

\LEnt \textit{al-mudīr} Mercurii II, 243.

\LEnt \textit{Mufīd al-‘ulūm} liber II, 50 et n. (ubi pro 1901 l. 1900).

\LEnt Mufliḥ b. Yūnus 219.

\LEnt Muḥammad, nomen Muslimicum \textsc{xv}.

\LEnt Muḥammad propheta (Mahometus) \textit{1}, \textit{4}, \textit{5}; II, \textit{1}, \textit{4}; legatio ad Heraclium II, 196 (add. \textsc{xxx}); « Arabicus Propheta » II, 199 n.

\LEnt Muḥ. b. ‘Abd al-Malik v. Ibn az-Zayyāt.

\LEnt Muḥ. b. Abī Bakr al-Fārisī II, 235 n.; eius aetas etc. II, \textsc{xxiv}-\textsc{xxv}.

\LEnt Muḥ. b. Abī ’sh-Shukr al-Maghrabī II, \textsc{xiii}- \textsc{xiv}.

\LEnt Muḥ. b. Aḥmad Abū ’l-Muṭahhar \textsc{xvii} n. 3.

\LEnt Muḥ. b. Aḥmad ibn Ghāzī II, 323 (et n., notitiae de eo).

\LEnt Muḥ. b. Aḥmad al-Ḥāzimī as-Sa‘īdī 269 n. 3.

\LEnt Muḥ. b. Aḥmad al-Khuwārizmī Abū ‘Abd Allāh 284 n. 2, 325.

\LEnt Muḥ. b. Aḥmad al-Mandā’ī \textsc{xvi}.

\LEnt Muḥ. b. Aḥmad b. Muḥ. aṣ-Ṣabbāgh II, 338.

\LEnt Muḥ. b. Aḥmad as-Samarqandī 211.

\LEnt Muḥ. al-Akhṣāṣī v. al-Akhṣāṣī.

\LEnt Muḥ. b. ‘Alī b. ‘Omar al-Aghzāwī (anno 1317 heg. scribens in ditione Maroccana) II, 287 n., 342, 353 n.

\LEnt Muḥ. Ḥaydar 172 n. 8.

\LEnt Muḥ. b. Ismā‘īl at-Tanūkhī 303.

\LEnt Muḥ. b. Maḥmūd ash-Shahrazūrī \textsc{xi}.

\LEnt \Nal{398}Muḥ. al-Moqri’ 297 n. 4.

\LEnt Muḥ. b. Mu‘ādh v. Ibn Mu‘ādh.

\LEnt Muḥ. b. Mūsà al-Khuwārizmī v. al-Khuwārizmī.

\LEnt Muḥ. b. Mūsà b. Shākir v. Banū Mūsà.

\LEnt Muḥ. b. ‘Omar b. al-Farrukhān (= Omar) 309, 319; II, 339.

\LEnt Muḥ. Rāghib bāshā \textsc{xviii} n. 2.

\LEnt Muḥ. b. Sa‘īd as-Sūsī al-Marghītī 205 n. 1 (cfr. \textsc{lxxvi}); II, 202 et n. 3, 203, 313 bis, 315.

\LEnt Muḥ. (Badr ad-dīn) Sibṭ al-Māridīnī II, \textsc{vi} n., 335. — Floruit posteriore medietate saec. IX heg. (\textsc{xv} Chr.); v. meum \textit{I manoscritti} \textit{arabi. . . . . della Bibl. Naz. di Torino}, p. 48 n. 2 (Memorie della R. Acc. delle Scienze di Torino 1900).

\LEnt Muḥ. b. aṭ-Ṭayyib al-‘Alamī II, \textsc{xxx}, 315.

\LEnt Muḥyī ad-dīn al-Maghrabī 243; v. Yaḥyà b. Muḥ.

\LEnt Müller Aug. II, 319 n.

\LEnt multiplicatio, quid \textit{6} (emend. \textsc{lxx}); graduum, minutorum etc. \textit{6-7}.

\LEnt \textit{al-mumaththal} v. pareclipticus circulus.

\LEnt Munk 155, 156 n. 1.

\LEnt \textit{muqaddam adh-dhirā‘ayn} \textit{125}.

\LEnt al-Muqaddasī \textsc{lxvii}, 172 n. 8; II, \textsc{xxviii}, 47, 49, 53, 387.

\LEnt Murdoch Smith R. II, 52.

\LEnt Murtaḍà az-Zabīdī v. Tāǵ al-‘arūs.

\LEnt Mūsà b. Shākir v. Banū Mūsà.

\LEnt Muscat \textsc{lxii}.

\LEnt \textit{al-mutaqaddim li ’l-qaṭāf}, \Gr{ε} Virginis, II, \textit{160}.

\LEnt al-Mu‘taṣim \textsc{x}, \textsc{xviii}.

\LEnt \textit{muwaqqit} 266.

\LEnt \textit{mūzāgā} \RtoL{\Wd{SY}{ܡܘܙܓܐ}} II, \textsc{xix}, 353.

\LEnt \textit{an-na‘ā’im} \textit{125} (adn. 296).

\LEnt Nabod V. 246, 247 ter, 248 ter, 314.

\LEnt Nabonassar (Bukhtanaṣṣar primus) \textit{71} lin. 1, 244, 299; II, \textit{1}, 205.

\LEnt an-Nabtītī (‘Alī) II, 356.

\LEnt \textit{nāḍikā} 268 n. 3.

\LEnt an-Nadīm, auctor libri kitāb al-Fihrist, \textsc{viii}-\textsc{ix}, \textsc{xiv}, \textsc{xx}, \textsc{xxvi} n. 1, \textsc{lxxviii}, \textsc{lxxix}, 218 n. 4, 299 n. 3, 320; II, 196, 211 n., 387.

\LEnt nadir \textsc{xxx} n. 8; est punctum alteri diametraliter oppositum \textit{74}.

\LEnt \textit{nakshatra} 297.

\LEnt Naram-Sin \textsc{lxxiv}.

\LEnt Narducci E. \textsc{li}.

\LEnt an-Nasawī, ‘Alī b. Aḥmad \textsc{xxxiii}.

\LEnt an-Nāṣir b. ‘Alnās II, 218.

\LEnt Naṣīr ad-dīn aṭ-Ṭūsī \textsc{lxvii} bis, \textsc{lxviii} lin. 3, 159, 160, 161-162, 171 n. 6, 181 bis, 272, 293 bis, 304 n.; II, \textsc{xii}, \textsc{xiv}, \textsc{xviii}, 233 n., 284-287, 323, 330.

\LEnt \textit{an-nasr aṭ-ṭā’ir}, Altair, \Gr{α} Aquilae II, \textit{152}, \textit{181}.

\LEnt \textit{an-nasr al-wāqi‘}, Wega, \Gr{α} Lyrae II, \textit{148}, \textit{178}.

\LEnt \textit{an-nathrah} \textit{125}.

\LEnt nativitates (\textit{mawālīd}) \textit{40} lin. 21; revolutio annorum nativitatum i. e. supputatio annorum tropicorum a nativitate elapsorum \textit{128-129} (adn. 304-305), \textit{148}; ascendens nativitatis supputatum \textit{129}, \textit{148}; radiationes seu aspectus errantium siderum in nativitatibus \textit{131} lin. 8, \textit{134} lin. 3 a f., \textit{148} his; tabulae II, \textit{187-188} (adn. 295).

\LEnt Nau F. 13 n. 2, 45 n. 3, 171 n. 7, 177, em. 321; II, \textsc{vii}, \textsc{xix}, em. \textsc{xxvi} et n., 287 n. bis, 288 n., 331.

\LEnt Navis stellae II, \textit{274-276} (suppletae ex Vh.).

\LEnt \textit{naw’} v. \textit{anwā’}.

\LEnt Nawbakht gens 310.

\LEnt \textit{nawrōz} 67 n. 3, 208 n. 2.

\LEnt an-Nayrīzī (Anaritius) \textsc{xxxi}, 159, em. 235, em. 261; II, \textsc{xxi}.

\LEnt \textit{an-nayrūz} \textit{67}, \textit{68}, \textit{69}, \textit{70}, 208 et n. 2.

\LEnt \textit{nayzĕkā} \RtoL{\Wd{SY}{ܢܝܙܟܐ}} II, 355.

\LEnt Nechepso II, 338.

\LEnt Nembroth astronomus \textsc{xxxv}.

\LEnt Neoplatonici 286.

\LEnt Neopythagorici 286.

\LEnt Nestle E. II, 342.

\LEnt Neubauer A. \textsc{lxvii}.

\LEnt Nicephorus Gregoras \textsc{xxxv} n. 5.

\LEnt Nicoll A. II, \textsc{xviii}, 331, 339.

\LEnt Niebuhr C. II, 42.

\LEnt \textit{nisbah} v. nomina virorum.

\LEnt \textit{nisbah} apud mathematicos nonnullos 326 (add. \textsc{lxxx}).

\LEnt \Nal{399}Nobbe C. Fr. A. II, \textsc{xxviii} bis, 215.

\LEnt Nocentini L. 272.

\LEnt nodi v. Luna.

\LEnt Nöldeke Th. \textsc{xviii} n. 2, em. 312 n. 4; II, 48, 194, 199 n., 200 n., 319, 321 n.

\LEnt nomina colorum II, 286.

\LEnt nomina virorum apud Muslimos \textsc{xi}-\textsc{xii}, \textsc{xv}-\textsc{xvi}, \textsc{xxix}-\textsc{xxxi}.

\LEnt nonagesimus 262 n.; observationes Lunae in eo factae 264.

\LEnt Nonnus II, 197.

\LEnt Nouet A. II, 43, 44, 45.

\LEnt novilunium v. Luna nova.

\LEnt nox v. dies.

\LEnt nychthemerum, medium et inaequale \textit{48}; nychthemeri in sexaginta minuta divisio \textit{96} lin. 18-31; variatio nychthemerōn [i. e. aequatio temporis] et aliorum in alia conversio \textit{49} (adn. 221-223); aequatio temporis haud negligenda in motibus Lunae supputandis \textit{49} lin. 1-3; aequatio temporis quomodo apud al-Battānī, quomodo apud alios sumpta 221-222 (add. II, \textsc{xxiv}-\textsc{xxv}), 233; lente cum motu apogei Solis variat \textit{49} (adn. 223); tabulae aequationis nychthemerōn II, \textit{61-64} (adn. 222).

\LEnt ‘Obadyāh ben Dāwid \textsc{xxxiv} n. 6.

\LEnt obliquatio, obliquitas epicycli planetarum inferiorum II, 250, 252-253.

\LEnt obliquitas eclipticae v. ecliptica.

\LEnt obliquitas aequata, loco spurio \textit{36-37} (adn. 197-198).

\LEnt observationes antiquae a recentioribus interdum discrepantes \textit{5}.

\LEnt occasus v. ortus.

\LEnt occultationes v. figurae novem; planetae.

\LEnt de Ochoa E. \textsc{lvii}, \textsc{lviii}; II, \textsc{viii} n.

\LEnt Oestrup J. II, 46, em. 325 (et n.).

\LEnt \Gr{οἶκοι} II, 313.

\LEnt Oloug Beg (Ulugh Beg) \textsc{lxvii}, 45 n., 67 n., 68 n., 116 n., 154, 156, 160 quater, 164, 182 bis, 183, 184, 190, 191 bis, 192, 193, 221, 248, 249, 284, 286, 293, 303 n., 312; II, \textsc{xiv} n., \textsc{xviii}, 201, 314, 316, 324 bis, 330, 335 plur., 337 n., 339, 343 n., 344, 354 et n.; — eius catalogus fixarum v. Ulugh Beg.

\LEnt Omar v. Muḥ. b. ‘Omar b. al-Farrukhān.

\LEnt ‘Omar primus II, 200.

\LEnt ‘Omar al-Khayyāmī \textsc{lxxix}, \textsc{lxxx}.

\LEnt ‘Omārah II, 37.

\LEnt Ophiuchi stellae II, \textit{151} (et add. 279).

\LEnt von Oppenheim M. \textsc{xiii}, \textsc{xviii}; II, 40, 42 plur., 43, 45.

\LEnt Oppolzer Th. 226, 228, 230, 231, 232, 233 plur., 234, 237 bis.

\LEnt oppositio quid \textit{129}; quando perficiatur \textit{131} lin. 10-15.

\LEnt oppositiones Solis et Lunae v. syzygiae.

\LEnt ordines declinationis in ascensu et descensu, Solis \textit{13} et n. 3; II, \textit{58} (adn. 221); — Solis, Lunae, planetarum \textsc{lxxi} (cfr. \textsc{lxxii}).

\LEnt origo (\textit{aṣl}) in chronologicis \textit{67} lin. 26, \textit{67-70}.

\LEnt Orionis stellae II, \textit{168-169} (et add. 282).

\LEnt ornithias (?) II, \textit{92} (adn. 234).

\LEnt Orosius 19 n. 5.

\LEnt ortus occasusque signorum aestivi et hiemales \textit{20} lin. 34-35; II, \textit{92} (adn. 232, 234-235); sphaera armillari deducti \textit{142}; v. amplitudo.

\LEnt ortus occasusque planetarum v. planetarum apparitiones et occultationes.

\LEnt ortus occasusque stellarum respectu Solis v. figurae novem.

\LEnt ortus occasusque cosmici stationum lunarium v. stationes Lunae.

\LEnt Pachymeres v. Georgius.

\LEnt Palchus II, \textsc{xix}.

\LEnt \textit{Pañcasiddhāntikā} liber v. Varāhamihira.

\LEnt Pappus 264 n.

\LEnt parallaxis v. Luna, Mercurius, Sol, Venus.

\LEnt paralleli terrestres, eorum proprietates \textit{14-16}.

\LEnt \textit{paramoccastha} II, 313 n.

\LEnt \Gr{παρανατέλλοντα} et \Gr{παρανατέλλοντες} II, 310 n. 5, 312.

\LEnt \textit{Parapegma} in calce Gemini 300 bis.

\LEnt \textit{Parāśara-siddhānta} liber 206.

\LEnt pareclipticus circulus Solis \textit{45} et n. 3; Lunae \textit{50} et n. 1; planetarum \textit{63}, \textit{64}.

\LEnt pars fortunae 314 n.; II, 338-339.

\LEnt \textit{parṣūphē} \RtoL{\Wd{SY}{ܦܪܨܘܦܐ}} II, 312.

\LEnt \Nal{400}partes scientiarum, quid \textsc{xi} n. 8.

\LEnt \Gr{Πατανῆς}, al-Battānī \textsc{xxx} n. 1, \textsc{xxxvii}; II, 223.

\LEnt \textit{Pauliśa-siddhānta} liber 206, 207 et n. 1.

\LEnt Paulus Alexandrinus 305, 314 n. 2; II, \textsc{xxvii}, 309 n., 311, 312, 335.

\LEnt Pauthier G. 272 n.

\LEnt paxillus (\textit{watad}), una e quatuor intersectionibus eclipticae cum horizonte et meridiano 248, 313; paxillus Terrae 74 n. 7, 248; paxillus quartus [i. e. Terrae], loco spurio \textit{149}; septimus [i. e. occidentis] et decimus [i. e. medii Caeli], loco spurio \textit{149}.

\LEnt Payne-Smith R. II, \textsc{xxix} bis, 192 n., 355 n., 384.

\LEnt Pegasi stellae II, \textit{153-154} (et add. 279).

\LEnt \Gr{περίπατος} apud astrologos II, 354 n.

\LEnt \textit{Periplus maris Erythraei} liber II, 37 n. 97.

\LEnt Persae, eorum annus civilis et sidereus 207-208, 209; quinque dies intercalares vario loco collocati II, 314; eorum observationes astronomicae 209 n. 2, 216, 219; proiectio radiorum 312; facies astrologicae II, 311; v. aera, annus, menses, signa, tabula ash-shāh.

\LEnt Persei stellae II, \textit{150} (et add. 279).

\LEnt pes, pars gnomonis 182.

\LEnt \textit{peshḥā} \RtoL{\Wd{SY}{ܦܫܚܐ}}, \textit{ōrganōn trayānāy peshḥā} 321; II, \textsc{xxvi} n.

\LEnt Petavius D. 244 n. 2.

\LEnt Petosiris II, 338.

\LEnt Petrus Cluniacensis \textsc{l} n. 2.

\LEnt Pharao 177.

\LEnt Philippus Aridaeus 242-243, v. aera; perperam Phil. pater Dhū ’l qarnayn vocatus II, \textit{2} (adn. 192, 194); false Ph. conditor II, 194.

\LEnt Philo Byzantinus II, 196.

\LEnt pinnulae alhidadae \textit{143-144}.

\LEnt Piscis australis stellae II, \textit{176-177} (et add. 283).

\LEnt Piscium stellae II, \textit{166-167} (et add. 281-282).

\LEnt Pizzi I. \textsc{x} n. 4, 250; II, \textsc{x}.

\LEnt planetae, ab al-Battānī observati \textit{65-66}; eorum sphaerae seu circuli \textit{63-65} (adn. 237-238) et II, 238-245, 247-255; cur eclipses non patiantur \textit{55} lin. 14-16; distantiae a Terra, diametri, magnitudines, magnitudines sphaerarum \textit{120-122} (adn. 286-290, add. \textsc{lxxv}-\textsc{lxxvi} et II, \textsc{xxv}-\textsc{xxvii}); arcus sphaerae caelestis quos diametri subtendunt in variis distantiis a Terra, loco spurio \textit{123-124} (adn. 290-292), \textit{130} lin. 14-16; arcus quos diametri apparentes epicyclorum subtendunt \textit{120-122} (adn. 290); digressiones inferiorum \textit{121} et II, 252, 253; inferiorum velox circa Solem cursus \textit{116} lin. 24 (adn. 287), \textit{117} lin. 11; v. epicyclus, excentricitas, excentricus.

\LEnt planetae, apogea excentricorum \textit{63} lin. 33, \textit{64} lin. 15; observata ab al-Battānī \textit{66} (adn. 239-242), \textit{114}; moventur motu fixarum \textit{114}; motus apogeorum proprii necessarie Albatenio ignoti \textsc{xl}; directiones respectu limitum borealium II, 239, 248-249 n., 254; mirae longitudines apogeorum apud Theonem II, 266 n.; apogea media et vera epicyclorum v. epicyclus planetarum.

\LEnt planetae, anomalia superiorum = long. media Solis — long. media planetae \textit{113} lin. 23, et II, 204, 239 n.; — longitudo media inferiorum aequatur longitudini mediae Solis \textit{113} lin. 23-25, \textit{121} lin. 19; II, 204; — longitudines mediae a tabulis deductae \textit{113}; — motus longitudinis ab al-Battānī emendati \textit{66} (adn. 239); motus anomaliae ab al-Battānī emendati \textit{66} (adn. 242); — tabulae mediorum motuum (long. et anomaliae) ad calendarium Arabicum II, \textit{24-28} (adn. 204); ad calendarium Romanum aerae Dhū ’l-qarnayn II, \textit{102-106} (adn. 238); annis tropicis II, \textit{187} (adn. 295).

\LEnt planetae, hypotheses ad explicandos motus veros longitudinis in superioribus et Venere II, 238-243; in Mercurio II, 243-245; — aequatio media (i. e. maxima aeq. centri in media distantia a Terra) \textit{47-48}, \textit{64} lin. 4-7, 220-221; eius sinus est semidiametrus epicycli \textit{48} lin. 1 et 18-20 (adn. 220-221), \textit{64} lin. 4 (emend. II, \textsc{xx}); — centrum (\textit{markaz}) verum i. e. elongatio vera ab apogeo excentrici \textit{65}, \textit{113-114} et II, 240; — centrum aequatum \textit{113} lin. 28-32; — anomalia vera et media geometrice delineata\Nal{401} \textit{64} et II, 241; — aequatio anomaliae et centri \textit{63}, \textit{64}, \textit{65}, et II, 239-243 (Mercurii 244); — supputatio verarum longitudinum \textit{113-114}; — tabulae aequationum Saturni II, \textit{108-113}; Iovis II, \textit{114-119}; Martis II, \textit{120-125}; Veneris II, \textit{126-131}; Mercurii II, \textit{132-137} (adn. in omnes 238-245).

\LEnt planetae, motus latitudinis \textit{66}; doctrina latit. superiorum II, 247-249; doctrina latit. inferiorum II, 249-254; maximae latit. inferiorum in coniunctionibus inferioribus eveniunt 116 n. 15; ascensus et descensus in latit. \textit{116} (add. \textsc{lxxi}); latitudines e tabulis elicitae \textit{115-116} (cfr. II, 254); quando superiorum latitudo borealis 282; tabulae latitudinum II, \textit{140-141} (adn. 247-255).

\LEnt planetae, regressus et stationes \textit{65} (adn. 238), et II, 245-247; supputatio per tabulas \textit{114} et loco spurio \textit{147} (adn. 324); tabulae stationum II, \textit{138-139} (adn. 245-247).

\LEnt planetae, apparitiones et occultationes \textit{117-118} (adn. 283-284 et emend. II, 261-262); earum doctrina II, 255-259; tabulae II, \textit{142-143} (adn. 255-269).

\LEnt planetae leves, graves, defluentes \textit{130} lin. 8-9.

\LEnt planetae v. Mercurius, Venus.

\LEnt Plato philosophus 283.

\LEnt Plato Tiburtinus \textsc{xxv}, \textsc{xxx}, \textsc{xxxii}, \textsc{xxxvii}; eius scripta \textsc{l}-\textsc{lvii}; versio Tetrabibli (ex Arabica Ḥunayn b. Isḥāq) \textsc{lvi}, 325 et II, \textsc{xv}, 280, 289 n. ter, 290-291, 341; falsa de eo 155, 156; versio Albatenii\PrNote{1}{401}{Omitto in sequentibus locos quibus varias eius lectiones nullius prorsus momenti adduxi. } \textsc{l}-\textsc{lvi}, \textsc{lx} (emend. II, \textsc{xvii}), \textsc{lxi}, \textsc{lxx}, \textsc{lxxi} ter, 1 n., 2 n. bis, 3 n., 4 n., 15 n., 17 n., 18 n. 1 et 5, 20 n. 1, 21 n., 23 n., 26 n. bis, 30 n., 32 n. ter, 34 n., 39 n. quater, 40 n., 45 n., 46 n. plur., 52 n. ter, 54 n. sexies, 55 n., 56 n. plur., 63 n. bis, 68 n. bis, 77 n., 80 n., 82 n., 83 n., 86 n., 92 n., 94 n., quater, 97 n. bis, 119 n., 120 n. quinquies, 133 n., 138-139 n., 144 n. bis, 164, 194 bis, 198 et n. 1, 199, 200 bis, 201 n. 2, 204 (cfr. \textsc{lxxiii}), 207, 213 n. 4, 219 bis, 221 bis, 223-224, 227 bis, 228 bis, 229, 230, 231, 232, 237, 238, 254, 259, 264, 271, 275, 276, 282 ter, 283, 289, 290 bis, 291, 316 n. 3, 322 quater; II, \textsc{v}, \textsc{vii}, \textsc{xxiv} n. 1, 161, 262, 289 n. 4, 329, 337 plur., 338 n., 342, 349; textum uberiorem Escurialensi sequitur 1 n. 2; additiones habet inutiles 21 n. 1, 30 n. 2; additiones 32 n. 2, 34 n. 1.

\LEnt Pleiades \textit{125}, 295 et n. 6; II, \textit{157}; medium Pleiadum, \Gr{η} Tauri II, \textit{182}.

\LEnt Plinius (Secundus) II, 46 n. 204, 313 bis (et em. n. 3).

\LEnt Plutarchus (Pseudo–) 209, 272.

\LEnt Pollux, \Gr{β} Geminorum, Caput Herculis vocatus II, \textit{182} (adn. 290-291); eius color II, 283, 285, 287.

\LEnt polus (axis) astrolabii \textit{141} lin. 34-37 (adn. 319), \textit{144} lin. 1 et 7.

\LEnt poli borealis altitudo v. altitudo.

\LEnt Polybius 272.

\LEnt Porphyrius 305 bis, 306; II, 312.

\LEnt praecessio aequinoctiorum v. stellae fixae.

\LEnt praecessio Lunae v. Luna.

\LEnt Praesepis medium, \Gr{ε} Cancri II, \textit{158}.

\LEnt principatus astrologicus II, 313 n. 1.

\LEnt Proclus Diadochus 216 n. 1, 218, 236 bis, 289 plur., 300, 320; II, \textsc{xxi}.

\LEnt Proclus (Pseudo–) seu anonymus scholiastes in Tetrabiblum Basileae 1559 Graece et Latine impressus \textsc{xxi} n. 4, 305; II, \textsc{xviii}, 312.

\LEnt Procopius II, 203.

\LEnt profectio astrologica quam Arabes et nostrates saepe a directione distinguunt 314, 325; a Graecis eodem modo quo directio vocata II, 354 n.

\LEnt proiectio orthographica, eius usus \textsc{xlvi}, \textsc{xlviii}; apud al-Battānī 183-184, 186, 190-191, 200-201; apud Indos 186; apud Ḥabash 178, 186-187; apud Oloug Beg 191.

\LEnt proiectio radiorum [i. e. supputatio puncti eclipticae in quod incidit radius 180°, 90°, 60°, 30° ex dato planeta ductus] supputata \Nal{402}\textit{131} (adn. 307-309); ante al-Battānī 309-313 (add. \textsc{lxxix}); ex quadrato semper 90° est \textit{131} lin. 15-19 (adn. 306-307); pro stellis fixis non adhibetur \textit{131} lin. 4-6.

\LEnt proiicere a ... [i. e. numerare a ...] 67 n. 7, \textit{67-70} (passim) etc.

\LEnt promissor (anaereta) 314.

\LEnt \textit{Propädeutik} liber II, \textsc{xiii}, 310, 311, 313 bis, 342.

\LEnt prorogatio v. directio astrologica.

\LEnt prorogator v. apheta et significator.

\LEnt prosneusis epicycli Lunae (Albatenio aequatio anomaliae) II, 224-225.

\LEnt prosneusis seu inclinatio in eclipsibus II, 231-232.

\LEnt \Gr{πρόσωπον} v. facies.

\LEnt prosthaphaeresis, calculi ratio false in formulis Albatenii inventa 191.

\LEnt prosthaphaeresis longitudinis planetarum est aequatio anomaliae II, 241; est etiam (\textit{Alm.} \textsc{xiii}, 4) digressio II, 253 n.

\LEnt Protomes II, \textit{153}.

\LEnt Ptolemaeus Claudius (Baṭlamyūs) \textsc{viii}, \textsc{ix}, \textsc{xxiv}- \textsc{xxv}, \textsc{xxxv} n. 3, \textsc{xl} lin. 4-5; eius libri ab al-Battānī adhibiti \textsc{xli}; discrepantiae ab al-Battānī \textsc{xlii}, \textsc{xliv}-\textsc{xlv}, \textsc{xlvi}; nimia Albatenii in eum reverentia \textsc{xliii} et passim \textsc{xlvii}- \textsc{xlviii}; mediocrem Almagesti versionem ex Syriaca factam al-Battānī cognovit \textsc{xli} (et n. 2) et II, \textsc{viii}; Almagestum Arabicum Musaei Britannici (nr. 390) II, 272 n., 284-286, 287; duo Almagesta Arabica Parisiensia II, 232-233; Almagestum Arabicum Bibliothecae Bodleianae II, 272 n. (cfr. 284 n. 2); Almagesti recensio a Naṣīr ad-dīn facta II, \textsc{xii}, 233 n., 284-287, 323; Almagestum versum a Georgio Trapezuntio II, 159, 271, 272; a Gherardo Cremonensi (ex Arabico al-Ḥaǵǵāǵ) 282, et II, 233 n , 266, 272 n., 273, v. Liechtenstein; Arabice ab al-Ḥaǵǵāǵ verso v. al-Ḥaǵǵāǵ; emendatum a Ǵābir b. Aflaḥ 252-253; haud versum a Rabban aṭ-Ṭabarī 310; excerpta dubia ex Almagesto \textsc{xxiv}; compendia, quae dicuntur, Almagesti \textsc{xxiv}-\textsc{xxv}.

\LEnt Ptolemaeus Claudius, eius laudes \textit{5}; diuturnam astrorum observationem iubet \textit{5}; qualem radium et qualem eius rationem ad circumferentiam delegerit \textit{9}; chordis utitur \textit{10}; obliquitatem eclipticae determinat \textit{12}; an aliquis ad aequatorem pervenerit \textit{15}; de longitudine anni tropici motuque Solis \textit{40-42}, \textit{43}, \textit{45}; de motibus Lunae \textit{51}, \textit{53} bis, \textit{54} ter; discrepantiae in condicionibus eclipsium statuendis \textit{55}, \textit{56}, \textit{57} ter, \textit{58} quater, \textit{59-61}; discrepantiae in motibus planetarum \textit{66} octies; eius aera \textit{70-71} et II, \textit{1}; parallaxis Solis \textit{77}; parallaxes altitudinis Lunae \textit{79}, \textit{82}; triquetrum seu regulae parallacticae \textit{85} (cfr. \textit{143-144} et adn. 321-322); minus opportune adductus \textit{96} (adn. 274-275); latitudines planetarum \textit{116}; distantiae geocentricae corporum caelestium ab eius continuatoribus supputatae \textit{120} bis; perperam, ut videtur, pro Theone adductus de trepidatione \textit{126} (adn. 298); anni longitudo et motus Solis emendati \textit{127} quinquies; praecessio emendata \textit{128}; catalogus fixarum \textit{124-125}; qua ratione stellae catalogi ab Albatenio delectae \textit{126} (adn. 297-298); tabulae quas ex Almagesto sumpsisse al-Battānī dicit II, \textit{1-2} (cfr. 191), \textit{93-94}.

\LEnt Ptolemaeus Claudius, eius \textit{Almagestum} \textsc{lxxvi}, 16 n. 2 et 3, 32 n. 2 (theorema Ptolemaei), 48 n., 49 n. plur., 50 n., 52 n. plur., 56 n. 1, 76 n. 3, 78 n. 7, 113 n., 114 n., 115 n. bis, 117 n. 9, 121 n., 139 n. bis, 142 n., 143 n., 153-154 (theoremata de chordis), 156 ter, 157 bis, 158 plur., 160, 161, 162 quater, 166, 182 n., 195, 204, 206 ter, 208, 209 ter, 210 ter, 211, 213 bis, 216 plur. (apogeum Solis ab eo fixum censetur), 217 bis, 219, 221 plur., 222-223, 224, 225 bis, 226 plur., 235 bis, 236 ter, 237, 238, 239 plur., 241 plur , 242 plur., 243, 244, 250, 252 plur., 253 plur., 258 plur., 259 bis, em. 260-262, 264 et n., 274, 279-280 (eius supputatio coniunctionis apparentis ab al-Khāzinī exposita), 283 plur., 284 plur., 285 (falsa de eo), 286 plur., 290 plur., 292 plur., 293, 294 plur., 295 plur., 296, 297, 298-300 (pro Theone, et 303), 301 (pro Gemino, cfr. II, \textsc{xix}), \Nal{403}320 bis, 322, 324 bis; — formulae mathematicae 162, 163, 177, 178, 179, 180, 188 bis, 215, 251, 254, 255, 256, 257, 258; — theoricae pro tabulis condendis II, \textsc{xxiv}, 196, 204 bis, 205 plur., 206 plur., 207-208, 209 bis, 220, 221 plur., 222 ter, 223, 224, 225, 226-227, 228, 231 plur., 232 plur., 232-234 (locus fortasse interpolatus), 235-237, 238, 238-245, 246-247, 247-255, 255-258, 259 plur., 328 n.; — catalogus fixarum, passim in notis II, 144-177, 184 bis, 185 ter, praeterea II, 269-270, 270-271, 272; — de stellis rubris II, 281-291; — II, 340, 341, 343 n., 349 n.

\LEnt Ptolemaeus Claudius, eius apocrypha: \textit{Centiloquium} seu \Gr{Καρπός} 312 n. et II, \textsc{xxvi}, 312, 354 n. bis, 355; duo commentaria Arabica \textsc{xxv}, \textsc{xxviii}, \textsc{lvii}, et II, \textsc{xii}-\textsc{xiii}, 235 n., 354 n.;— \textit{Introductio in artem sphaericam} 301 (add. \textsc{lxxviii}, emend. II, \textsc{xix}); — liber \textit{al-manshūrāt} de distantiis et magnitudinibus corporum caelestium 287, 288-289 et II, \textsc{xxv}-\textsc{xxvii}.

\LEnt Ptolemaeus Claudius, eius \textit{Canon} seu \textit{Chronologia Regum} II, 191-194 passim.

\LEnt Ptolemaeus Claudius, eius \textit{Geographia} \textit{17}, 18 n. quater, \textit{20}, 165, 166-169, 175, 176; II, \textsc{xxviii}, 33-54 n., 210, 211 plur., 212 plur., 213 plur., 215 bis, 217, 220 bis, 358; versiones Syriacae et Arabicae II, 211 n. 6.

\LEnt Ptolemaeus Claudius, eius \textit{Hypotheses} II, 243 n. bis, 245, 254-255; — \textit{Inscriptio Canopi} 244 n. 2 et II, 245, 255; — \textit{Phases} seu apparitiones fixarum 285; — \textit{Planisphaerium} \textsc{xlix} (emend. II, \textsc{xvi}); — \textit{Tabulae manuales} 242 et II, 194.

\LEnt Ptolemaeus Claudius, eius \textit{Tetrabiblus} seu \textit{Quadripartitum}, a Platone Tiburtino versum ex Arabica translatione Ḥunayn \textsc{lvi}, 325 n., et II, 280, 289 n. ter, 290-291, 341; versio Arabica Berolinensis \textsc{xx}-\textsc{xxiii}, et II, 331, 336, 350, 356; versio Arabica Ḥunayn a Thābit revisa II, \textsc{xv}, \textsc{xix}, 280, 289, 290, 322, 323, 353, 355; nonnullae Latinae editiones \textsc{xxviii}, 305 n. bis; versus a Rabban aṭ-Ṭabarī 310 n. 3; caput spurium de radiationibus 310-311; commentarius Albatenii \textsc{xx} sqq.; commentarius ‘Alī v. ‘Alī b. Riḍwān; ab Albatenio adductus \textit{134} et loco spurio \textit{149}; a me adductus 129 bis, 130 plur., 247-248, 248, 249, 251 n. 1, 305 plur., 306 plur., 310 plur., 311 plur., 312 plur., 314, 316 bis, 317 plur., 325; II, \textsc{xxv}, 280, 288-289, 290-291, 309 plur., 310 plur., 313 plur., 314, 322, 323, 326, 327, 330-331, 338 n., 340, 354 n.

\LEnt Ptolemaeus Arnabā (Lagus) II, \textit{2} (adn. 192, 194 et \textsc{xxix}).

\LEnt Ptolemaeus Cleopatra II, \textit{2} (adn. 194).

\LEnt Puchstein O. II, 40.

\LEnt \textit{Pulisa-siddhānta} liber 217 n. 3.

\LEnt puncta cardinalia v. horizontis plagae.

\LEnt Purbachius G. 205, 214, 241 n. 2, 322 n.; II, \textsc{xvi}-\textsc{xvii}, 258.

\LEnt Pusey E. B. II, \textsc{xviii} et n.

\LEnt al-Qabīṣī v. Alcabitius.

\LEnt Qāḍī-zādeh ar-Rūmī \textsc{lxvii} n. 1, \textsc{lxviii}, 154 n. 1, 161 ter, 174, 176, 293 n. 2, 304 n., II, \textsc{xxii} n., 51.

\LEnt al-Qalaṣādi 326 ter.

\LEnt \textit{qalb al-‘aqrab}, \Gr{α} Scorpii, Antares, \textit{125}; II, \textit{161}; eius color II, 283, 285, 287, 289.

\LEnt \textit{qalb al-asad} v. Regulus.

\LEnt \textit{al-Qāmūs} liber II, 195; v. al-Fīrūzābādī.

\LEnt al-Qazwīnī 283, 287 bis (add. II, \textsc{xxv}), 292, 297 bis; II, \textsc{xxiii} n., 323, 326, 329, 332, 333.

\LEnt al-Qazwīnī, Ǵamāl ad-dīn v. \textit{Mufīd al-‘ulūm}.

\LEnt \textit{qeṣeb} \RtoL{\Wd{HE}{קֶצֶב}} \textsc{lxxx}.

\LEnt \textit{qiblah}, quid 136 n. 2; v. azimuth qiblae.

\LEnt \textit{al-qilādah} (\Gr{ξ, ο, π}, \textit{d}, \Gr{ρ, υ} Sagittarii) 296.

\LEnt Qodāmah b. Ǵa‘far \textsc{lxviii}, 17 ter, 18 quater, 166, 167, 168, em. 172 n. 8, em. 176, em. 177 bis; II, \textsc{xxiii}-\textsc{xxiv}, 40 bis, 41, 47.

\LEnt \textit{Qorānus}, eius versiculi adducti \textit{4-5}.

\LEnt Qosṭā b. Lūqā 158, 285.

\LEnt quadrans muralis \textit{12}, \textit{29} lin. 40, \textit{30} lin. 27, \textit{85} lin. 2; eius constructio et usus \textit{142-143}\PrNote{1}{403}{Deceptus collocatione figurae, putaveram pag. 143, lin. 4 et 5, pro B codicis et Platonis legendum esse C. Minime, ut me \Name{Ph. Angelitti} monet. Servandae sunt litterae E et F, quas in figura quadrantis prope B et D codex habet (t. I, p. 143, n. 2); effingit enim EF lineam meridianam, in planitie terrestri descriptam, cui latus BD instrumenti aptatur. Ergo latus verticale AB austrum prospectat, latus verticale DC boream; facies in gradus divisa ortum prospicit, seu ad sinistram est observatoris cis tropicum collocati et Solem meridianum aspicientis. — Si latus AC verticale et austro obversum consisteret, facies in gradus divisa occasum prospiceret, et, qua est numeratione praedita, non distantias zenithales sed altitudines Solis indicaret; nec esset G terminus aestivus, K hiemalis. — Monendum est Arabes aevi medii, ut veteres Graecos, in mappis geographicis boream inferne, austrum superne collocare. }.

\LEnt \Nal{404}quadratura vel quadratus aspectus \textit{129}; eius radiatio semper 90° graduum \textit{131} lin. 15-19 (adn. 306-307).

\LEnt quadrilatera circulo inscripta \textit{37-38}.

\LEnt Quatremère Et. II, 45, 52.

\LEnt \textit{qubbat al-arḍ} v. fornix Terrae.

\LEnt al-Qummī v. Abū Naṣr.

\LEnt Quṭb ad-dīn ash-Shīrāzī, eius liber \textit{at-tuḥfah} \textsc{lxviii}, 161 n, 3, 162, 173, 174, 176, 293; eius liber \textit{an-nihāyah} \textsc{lxvi} et II, \textsc{xiii}, 50, 51 ter.

\LEnt \textit{quṭr}, hypotenusa et diametrus 181 n. 2.

\LEnt \textit{quwwah}, fortitudo seu vis astrologica \textsc{xix} n. 3.

\LEnt Rabban aṭ-Ṭabarī 310 et n. 3, 311.

\LEnt Rabiçag de Toledo \textsc{lxxix}, 158, 309; II, \textsc{viii} n., 315 (R. Aben Cayut).

\LEnt radiationes v. proiectio radiorum, vis radiorum.

\LEnt radius, in 60 partes divisus \textsc{xlvii}; v. diametri divisio.

\LEnt radix numeri, quid \textit{8}; partium sexagesimarum \textit{8}.

\LEnt radix ascensionum, apud Regiomontanum 193.

\LEnt Raimondi (Raymundus) G. B. \textsc{xxiv}.

\LEnt \textit{ra’s al-ghūl}, Algol, \Gr{β} Persei II, 279 (iuxta Vh.); eius color II, 287 n.

\LEnt \textit{Rasm} (\textit{ar-rub‘ al-ma‘mūr}) liber II, 43 n. 1.

\LEnt Rawlinson H. II, \textsc{xviii}.

\LEnt Reckendorf H. II, 321 bis, 325.

\LEnt reflexio epicycli planetarum inferiorum II, 250, 252-253.

\LEnt reges Assyriorum, Medorum, Persarum, Macedonum, Romanorum, Romanorum Christianorum II, \textit{1-3} (adn. 191-197 et add. \textsc{xxx}- \textsc{xxxi}).

\LEnt Regiomontanus I. (I. de Monteregio, Joh. Müller) \textsc{xxxvii}-\textsc{viii}, \textsc{xlv}, \textsc{l}, 40 n. 1, 155, 185 et n. 1, 193, 198 et n. 1 (emend. \textsc{lxxiii}), em. 200, em. 201 n. 1, 204 bis, 205, 247, 312, 322; II, 208, em. 209 bis, 240, 258.

\LEnt regula, instrumentum \textit{91} (lin. 1, 5, 9, 11, 33).

\LEnt regula alkata 192 n. 2.

\LEnt regulae parallacticae, regula Ptolemaica v. triquetrum.

\LEnt regula sex quantitatum 192 n. 2.

\LEnt Regulus (\textit{qalb al-asad} « Cor Leonis »), \Gr{α} Leonis, \textit{120}, \textit{124} bis (cfr. II, 270), \textit{125}; II, \textit{159}, \textit{178}, 270; comparatio distantiarum planetarum cum eius longitudine \textit{66} lin. 20; v. al-malakī.

\LEnt Reinaud J.-T. \textsc{xv} n. 4, \textsc{lxii}, 17 n. 1, 19 n. 5, 165, 166, em. 167, em. 175, 176 ter; II, 48 n., 387.

\LEnt Reiske J. J. \textsc{x} n. 4, \textsc{xv} n. 4.

\LEnt revolutiones annorum [i. e. conversio annorum civilium elapsorum in tropicos] \textit{128-129} (adn. 304-305); tabularum usus \textit{148}; tabulae II, \textit{187-188} (adn. 295).

\LEnt Rhazes (ar-Rāzī medicus) \textsc{xxx} n. 1.

\LEnt Rhetorius II, 351.

\LEnt Ricci Aug. v. Ricius.

\LEnt Riccioli G. B. \textsc{xvii} n. 1, \textsc{xxxviii}, \textsc{xl} lin. 22, 214 bis, 218, 223, 240, 264 n., 303 n. 9; II, 226, 258.

\LEnt Ricius Aug. 218 n. 1, 303 et n. 9, 304.

\LEnt Rico y Sinobas M. \textsc{lvii}, \textsc{lviii} ter.

\LEnt \textit{ar-ridf}, \Gr{α} Cygni II, 278 (iuxta Vh.).

\LEnt Riḍwān Efendī b. ‘Abd Allāh al-falakī ar-Razzāz II, 48, 50 n. 235, 287 n. — Mortuus feria septima 23 ǵumādà I 1122 i. e. 20 Iulii 1710.

\LEnt Riess E. 309 n. (ubi perperam Reiss).

\LEnt Rieu C. II, \textsc{xvi} em.

\LEnt Rigel, \Gr{β} Orionis, eius nomen \textsc{xxx} n. 7; v. riǵl al-ǵawzā’.

\LEnt \textit{riǵl al-faras}, ceteris \textit{riǵl qinṭawros}, \Gr{α} Centauri II, \textit{174}.

\LEnt \Nal{405}\textit{riǵl al-ǵawzā’}, \Gr{β} Orionis, Rigel \textsc{xxx} n. 7; II, \textit{169}, \textit{179}.

\LEnt \textit{ar-rishā’} \textit{125}.

\LEnt Ritter K. \textsc{xiii} n. 8, \textsc{xvi} n. 4; II, 35, 37, 39 ter, 40, 41 plur., 42 plur., 43 plur., 44, 45 bis, 46 plur., 47, 49 bis, 50 bis, 51, 52, 53 ter, 54.

\LEnt Robertus Anglicus \textsc{l} n. 1.

\LEnt Robertus Retinensis (Cataneus, Cestrensis, Ketenensis) \textsc{xxxiv}, \textsc{xlix}-\textsc{l}.

\LEnt \textit{Romaka-siddhānta} liber 206 bis, 218.

\LEnt Romani (ar-Rūm), quid II, 203; v. aera, annus, menses, reges, signa.

\LEnt Ronzevalle S. II, 355.

\LEnt rosa ventorum II, \textit{92} (adn. 232-235).

\LEnt de Rosen V. \textsc{xii}, \textsc{xliii} n. 6.

\LEnt de Rossi G. \textsc{xli} n. 1, \textsc{lxi} n. 1.

\LEnt rotae aquariae comparatio \textit{14} lin. 36, \textit{16} lin. 23.

\LEnt rotae putei comparatio \textit{14} lin. 36-37.

\LEnt Rouse Ball W. \textsc{xli} n. 1.

\LEnt Rudloff G. 213 n. 1, em. 240 bis, em. 293 n.

\LEnt Rudolphus Brugensis \textsc{xxv} (emend. II, \textsc{xvi}), \textsc{xxxv}, \textsc{xlix}, \textsc{l}.

\LEnt ar-Rūm v. Romani.

\LEnt Ruska J. 156.

\LEnt Sabii, quid \textsc{xiv}-\textsc{xv}.

\LEnt Sachau E. \textsc{xvii}, 170 n. 8, 208 n. 4, 213 n. 2, 215 n. 4, 323, 325; II, \textsc{xvi}, \textsc{xix}, 39 n. 129, 41, 42, 46 ter, 47, 48, 193, 200 n., 324, 353, 354 n., 355.

\LEnt \textit{sa‘d al-akhbiyah}, \textit{sa‘d bula‘}, \textit{sa‘d adh-dhābiḥ}, \textit{sa‘d as-su‘ūd} \textit{125}; II, \textsc{xxi}.

\LEnt Sadan v. Shādhān.

\LEnt Ṣādiq Bey (Muḥ.) II, 38 n. 104. — Mortuus anno 1902.

\LEnt sagitta, nomen Indicae originis 156.

\LEnt sagitta disci lunaris, circuli umbrae (in eclipsibus Lunae) \textit{99-100} (adn. 275-276); sagitta disci lunaris, disci Solis (in eclipsibus Solis) \textit{109}.

\LEnt Sagittae stellae II, \textit{152} (et add. 279).

\LEnt Sagittarii stellae II, \textit{162-163} (et add. 281).

\LEnt Sahl b. Bishr (Zahel) \textsc{lxxvi}-\textsc{viii}, 306 et n. 1; II, 310, 326.

\LEnt \textit{sahm as-sa‘ādah} 314 n. 1; II, 338-339.

\LEnt Saḥnūn b. ‘Othmān al-Wānsharīshī 204-205, 206, 208, 291 et n. 2; II, 202, 203, 315-316.

\LEnt Ṣā‘id b. al-Ḥasan al-Andalusī \textsc{ix}, \textsc{lxx} bis, 303, 304.

\LEnt as-Sa‘īdi 269.

\LEnt Saint-Martin J. II, 42 bis.

\LEnt as-Salāwī v. Aḥmad an-Nāṣirī.

\LEnt Ṣalībā II, \textsc{xxviii}.

\LEnt Salmasius Cl. \textsc{lxxi}, \textsc{lxxii}, 309 bis, 314; II, 233, 354 n.

\LEnt Salmon G. \textsc{lviii}.

\LEnt Salomon ibn Pater II, 334.

\LEnt as-Sam‘ānī \textsc{xii}.

\LEnt \textit{sammà} \textsc{lxxix}-\textsc{lxxx}; v. denominatio.

\LEnt Samps Puchares, Sampsuchares \textsc{xxxi} n. 5, \textsc{xxxvii}, \textsc{lxxiv}; II, 222-223, 329.

\LEnt Sanad b. ‘Alī (Abū ’ṭ-ṭayyib) 157 ter, 211 bis.

\LEnt \textit{sanah ‘aǵamiyyah} II, 202 n.

\LEnt Santritter I. L. \textsc{xxxvi}, \textsc{lxxv}.

\LEnt as-Sanūsī (Muḥ. b. Yūsuf) II, 329 n.

\LEnt \textit{śara} 156.

\LEnt \textit{aṣ-ṣarfah}, statio lunaris \textit{125}; \Gr{β} Leonis II, \textit{159}.

\LEnt Saturnus ab Arabibus Occidentis \textit{al-muqātil} vocatus 291 (add. \textsc{lxxvi}); II, 349.

\LEnt Sauvaire H. II, 333 n.

\LEnt Savasorda \textsc{lv}, \textsc{lvi}; II, 218 n.; v. Abrāhām bar Ḥiyyā.

\LEnt Schaffner F. X. II, 359.

\LEnt Schaton A. 305 n. 1 (add. II, \textsc{xxvii}).

\LEnt Scheden v. Shādhān.

\LEnt Schefer Ch. II, \textsc{xxviii}.

\LEnt \Gr{σχηματισμοί} v. figurae novem.

\LEnt Schiaparelli C. \textsc{x} n. 4, \textsc{lxiv}, 18 n. 12; II, \textsc{vii} n., 202.

\LEnt Schiaparelli G. \textsc{xxxix} n. 1, \textsc{li}, \textsc{lxiv}, 10 n., 16 n., 39 n., 43 n., 52 n., 53 n., 65 n. bis, 79 n., 81 n., 116 n., 153 n., 159 n., 164, 166, 186 bis, 192, 193, 195, 199, 201, 207, 209, 210, 212, 215, 217 n. 4, 218 n., 222 bis, 223 bis, 224 bis, 225 bis, 226 bis, 228 bis, 229, 231, 232, 234 ter, 235 ter, 237, 238 bis, 241, 242, 246, 248 n., 249 n., 250, 252, 253, 254 bis, 255, 256, 257, 258, 259, 260, 261 n. 1, 262, 263, 265, 268, 271 bis, 272 bis, 273, 274 bis, 275 ter, 276, 279, 281, 282, 284 n., 286, 289 ter, 290 bis, 291, 300 bis, \Nal{406}301 n., 306, 316 n., 319 bis, 321 bis, 327; II, \textsc{vi}, 153, 156, 164, 168, 170, 178, 185, 206, 221 bis, 223, 227, 230 bis, 231, 233, 234, 235, 237, 245 n., 262, 291, 294, 296; eius scripta 205 n., 209 n., 236, 283, 292; II, 285 n., 288-289.

\LEnt Schjellerup H. C. F. C. 125, 295 n. 2, em. 297 n. 1; II, \textsc{xxi}, 147, 151, 155, 159 bis, 164, 165, 170, 174 ter, 175, 184 bis, 185 quinquies, 186, 272 n. bis, 273 ter, 277, 286, 288 plur., 324, 346.

\LEnt Schonerus (Schöner) Joh. 247 bis, 282.

\LEnt Schrader Eb. \textsc{lxxiv}; II, 191.

\LEnt Schram R. 210, 212, 233, 244 n. 3.

\LEnt Schreiner M. II, 196 n.

\LEnt Schum W. \textsc{xxv}, \textsc{xxvii}, \textsc{li}, \textsc{lxxviii}.

\LEnt sciothericum stratum (horizontale) \textit{135-138}; eius imago \textit{137} (adn. 319); — sciothericum erectum (verticale) \textit{138}. V. horae (altitudines et azimuth).

\LEnt Scorpii stellae II, \textit{161-162} (et add. 281).

\LEnt secundae v. gradus.

\LEnt Sédillot iunior (L. P. E. A.) \textsc{viii}, \textsc{li}, \textsc{lx}, 45 n. 3, 154, 160 n., 221, em. 293 n. 6, 303 n. bis; II, 330 (em.).

\LEnt Sédillot senior (J. J.) II, 342.

\LEnt See T. J. J. II, 288.

\LEnt Selden J. \textsc{xxxiv} n. 6.

\LEnt Seleucus Babylonius 209.

\LEnt semidiametrus v. diametrus.

\LEnt semidifferentia duorum dierum, quid \textit{33}.

\LEnt \textit{semuz} \textsc{lxxvi}.

\LEnt Send v. Sanad b. ‘Alī.

\LEnt Serpentis stellae II, \textit{151-152} (et add. 279).

\LEnt Severus bar Shakakō (Shakkū) 14 n. 2, 171 n, 7; i. e. Iacobus Bartelensis.

\LEnt sexagesimae fractiones v. gradus.

\LEnt sextilis aspectus, quid \textit{129}; eius radius quantus \textit{131} lin. 17-18 (adn. 306); radiationis sextilis supputatio \textit{131} (adn. 307-312).

\LEnt Shādhān b. Baḥr \textsc{xxv}-\textsc{xxvi} (add. \textsc{lxx} et II, \textsc{xvi}).

\LEnt Shāfi‘itarum quorumdam doctrina de novilunio 266 (lin. 2-3) et n.

\LEnt \textit{ash-Shāh} v. tabulae.

\LEnt ash-Shahrastānī II, \textsc{xxx}.

\LEnt ash-Shahrazūrī v. Muḥ. b. Maḥmūd,

\LEnt \textit{ash-shakl al-qaṭṭā‘} 192 n. 2.

\LEnt \textit{shama‘ī} II, 284 n. 4, 285, 286, 287.

\LEnt ash-Shammākhī (Abū ’l-‘Abbās Aḥmad b. Sa‘īd b. ‘Abd al-Wāḥid) II, \textsc{xxx} n.

\LEnt Shams ad-dīn al-Bukhārī (Samps Puchares, Sampsuchares) \textsc{xxxi} n. 5, \textsc{xxxvii}, \textsc{lxxiv}; II, 222-223.

\LEnt \textit{ash-sharaṭāni} \textit{125}, 295.

\LEnt ash-Sharqī v. ‘Alī b. Aḥmad.

\LEnt \textit{ash-shawlah} \textit{125}.

\LEnt \textit{shibbūr} \RtoL{\Wd{HE}{שׁבור}} II, 351.

\LEnt \textit{ash-shi‘rà ash-sha’miyyah}, Procyon, \Gr{α} Canis minoris \textit{120}; II, \textit{172} (= al-ghumayṣā’ 295 ex Vh.), \textit{179}.

\LEnt \textit{ash-shi‘rà al-yamāniyyah} v. Sirius.

\LEnt \textit{Shû-king} liber 272.

\LEnt Shun rex 272.

\LEnt Shu‘ūbiyyah, quid sint \textsc{xliii}-\textsc{xliv}, 208 n. 1; fortasse al-Battānī ex iis \textsc{xliv}.

\LEnt Sībawayhi II, 326.

\LEnt Sibṭ al-Māridīnī v. Muḥ. Sibṭ. . . . .

\LEnt Sibylla II, 196 (add. II, \textsc{xxx}).

\LEnt \textit{Siddhānta-Śiromaṇi} liber (auctore Bhāskara) 206, 293 n. 7.

\LEnt signa [i. e. litterae alphabeti, valore numerali sumendae, significantes diem hebdomadae quo annus datus aut mensis incipit] annorum et mensium Arabicorum \textit{67-68}, \textit{145} (adn. 322-323) et II, \textit{7} (adn. 198-200); eorumdem iuxta Maslamah II, 300, 301 (adn. 314); — Coptorum aerae Alexandrinae \textit{68}; eorumdem iuxta aeram Diocletiani II, 303 (adn. 316); — Persarum \textit{68}; iuxta Maslamah II, 301 (adn. 314); — Romanorum, ad aeram Dhū ’l-qarnayn 1° septembris incipientem \textit{68}, \textit{145-146} (adn. 323) et II, \textit{8} (adn. 201-203 et add. \textsc{xxx}); — Romanorum vel Syrorum, aera a 1° Octobri computata, II, 302 (add. 314-316).

\LEnt signa zodiaci \textit{6}; signa communia seu bicorpora, fixa, mobilia \textsc{xxi} n. 2; signa cognata vel colligata (\textit{murtabiṭah}) \textit{129}.

\LEnt significator \textit{134} lin. 3 a f., 313-314.

\LEnt \textit{as-simāk al-a‘zal}, Spica, \Gr{α} Virginis \textit{120}, \textit{125}; II, \textit{160}, \textit{179}.

\LEnt \textit{as-simāk ar-rāmiḥ}, Arcturus, \Gr{α} Bootis \textit{120}; \Nal{407}II, \textit{147}, \textit{159}, \textit{178}; eius color II, 283, 284, 287 plur., 288, 289 bis et n. 3.

\LEnt Simeon Logotheta II, 47 n. 214.

\LEnt de Simoni C. \textsc{xxxvi} n. 6, \textsc{xxxvii} n. 1.

\LEnt Simplicius 289 ter.

\LEnt Sinān b. Thābit b. Qurrah \textsc{xi} n. 6, \textsc{xvi} lin. 15.

\LEnt \textit{as-Sindhind} liber 156, 207, 217 n., 218 et n. 3, 303 bis.

\LEnt sinus trigonometrici ab al-Battānī pro chordis integris Ptolemaicis adhibentur \textit{10-11}; breviter « chordae », et sinus versi « chordae versae » vocati 11 n. 1, 154 (apud Indos 155); vocis etymon 154-156 (et \textsc{xlvii}); sinus et sinus versi Indorum 156 bis; tabulae sinuum II, \textit{55-56} (adn. 220-221); theoremata de sinibus \textit{11} (adn. 156-157); sinuum arcuatio \textit{11} lin. 23; proportionalitas sinuum angulorum ad latera opposita in triangulis rectilineis \textsc{lxxiii} lin. 6-8, 181, 191; proportionalitas sinuum angulorum ad sinus oppositorum laterum in triangulis sphaericis \textsc{xlviii} lin. 1-4; valor sinus 1° apud Arabes 154.

\LEnt sinus diei, quid apud Ḥabash 190.

\LEnt Siouffi N. \textsc{xv} n. 3.

\LEnt \textit{Sīrat Banī Hilāl} liber II, 199 n.

\LEnt Sirius (\textit{ash-shi‘rà al-yamāniyyah}) \textit{120}, \textit{124} bis (cfr. II, 270), 295; II, \textit{171}, \textit{179}, 270; nomina eius Syriaca II, 287; eius color II, 283, 286-289.

\LEnt de Slane M.-G. \textsc{ix} n. 9, \textsc{x} n. 3, \textsc{xix} bis.

\LEnt Slonimski Ch. H. \textsc{xxxiii}.

\LEnt Snellius W. \textsc{lxxiv}, 214.

\LEnt Snouck Hurgronje C. II, 200 n.

\LEnt Sol, eius iter eiusque in Terram influxus \textit{6} lin. 11-23; quomodo umbras proiiciat \textit{14-16}; — eius diametrus apparens seu angularis iuxta Ptolemaeum invariabilis \textit{55}, iuxta al-Battānī variabilis \textit{56} lin 2-6, \textit{58}; diametri apparentis quantitates ab al-Battānī compertae \textit{58} (adn. 236); diametri apparentes sunt proportionales ad velocitatem motus zodiacalis horarii \textit{58} lin. 31 sqq. (adn. 282 lin. 3 sqq.); diametrus apparens duplici ratione quocumque tempore supputata \textit{106} lin, 27-33 (adn. 281-282); diametrus et magnitudo respectu Terrae iuxta Ptolemaeum et al-Battānī \textit{60}; diametrus, loco spurio \textit{123} (adn. 290-291); — parallaxis \textit{77-78}, \textit{79} lin. 21, \textit{80-81} (adn. 257-258); tabula parallaxium altitudinis II, \textit{93-94} (adn. 235); — v. distantia Solis.

\LEnt Sol, eius apogei longitudo \textit{44} (adn. 214-219 et add. II, \textsc{xxiv}), \textit{72}; movetur motu praecessionis \textit{72} (cfr. adn. 216-218); ratio qua supputatur \textit{43} (adn. 215 et add. \textsc{lxxiv}); eius motus proprius non poterat ab al-Battānī cognosci \textsc{xl}; fictus apogei motus apud Theonem Smyrnaeum \textsc{lxxiv}; long. iuxta Theonem Alexandrinum II, 266 n. 3.

\LEnt Sol, eius longitudo media tabulis supputata ad calendarium Arabicum et Romanum \textit{71}; long. media in veram conversa \textit{72}; tabulae medii motus ad calendarium Arabicum II, \textit{19-23} (adn. 203-204); ad calendarium Romanum aerae Dhū ’l-qarnayn II, \textit{72-77} (adn. 222-223); Solis motus medius iuxta al-Battānī \textit{40-42}, iuxta alios 211.

\LEnt Sol, inaequalitas eius motus ab al-Battānī observata \textit{43-44}; duplici hypothesi explicata, epicycli et excentrici \textit{45-47}; excentricitas orbitae in hypothesi excentrici \textit{44} lin. 12-13, \textit{47} lin. 5-6, 213; excentricitas est sinus maximae aequationis centri vel duplum excentricitatis ellipsis Keplerianae 213 n. 5; excentricitatis variatio ab az-Zarqālī cognita 214; in hypothesi epicycli, semidiametrus epicycli est sinus maximae aequationis centri \textit{48}, vel excentricitas in hypoth. excentrici \textit{61} lin. 14; — motus inaequalitatis vel anomaliae, quid \textit{45} lin. 8; idem quod arcus anomaliae, quantitas anomaliae \textit{46} (lin. 3, 9, 31), \textit{47} lin. 35; anomalia quomodo Arabice vocata 213 et II, 330; anomalia Solis = long. media {⊙} — long. apogei, \textit{72} lin. 1; aequatio motus Solis seu conversio mutua motus veri et medii \textit{45} lin. 1, \textit{72} lin. 8; — aequatio [centri] \textit{72}; aequationis quantitas apud astronomos ante al-Battānī 213-214; eius variatio ab az-Zarqālī affirmata 214; aequationis supputatio \textit{48} (adn. 219-220); tabulae aequationis II, \textit{78-83} (adn. 223); \Nal{408}tabula motus inaequalis horarii in syzygiis II, \textit{88} (adn. 231).

\LEnt Sol v. altitudo; amplitudo; azimuth; culminatio; declinatio; eclipses; ordines; syzygiae.

\LEnt Sol, eius configurationes cum stellis in ortibus occasibusque v. figurae novem.

\LEnt Sol, vis eius luminis in applicationibus \textit{130} (adn. 305-306).

\LEnt solarium v. sciothericum.

\LEnt solstitia \textit{6}; difficilius quam aequinoctia deprehenduntur \textit{41} lin. 2-8 et ult. (adn. 212); observata tempore Apseudis et a Ptolemaeo \textit{41}; observata ab al-Battānī \textit{43} (adn. 212-213); a quibusdam in 8° signorum collocata 300-301 (et add. II, \textsc{xix}-\textsc{xx}).

\LEnt Sosigenes 236.

\LEnt sphaera armillaris \textit{124}; v. globus caelestis.

\LEnt sphaerae caelestis motus diurnus qualis appareat diversis Terrae locis \textit{14-16}.

\LEnt sphaerae, quid II, 348; ordo et magnitudo sphaerarum \textit{120-122} (adn. 286-292 et add. II, \textsc{xxv}-\textsc{xxvii}); v. Luna, planetae.

\LEnt Spica (\textit{as-sunbulah}), \Gr{α} Virginis, v. as-simāk al-a‘zal.

\LEnt Spiegel F. 250.

\LEnt Spitta W. II, 323.

\LEnt Sprenger A. 297 (em. n. 1); II, 50, 200, 345, 387.

\LEnt stadia philetaeria 164.

\LEnt Stahl A. F. II, 43, 44, 45, 53 quater.

\LEnt stationes seu mansiones lunares \textit{125} (adn. 295-297, add. \textsc{lxxviii} et add. II, \textsc{xxi}).

\LEnt Steinschneider M. \textsc{vii}, \textsc{ix} n. 1, \textsc{xiv} n. 3, \textsc{xix} bis, \textsc{xx} n. 2, \textsc{xxiii} n. 1 et 4, \textsc{xxiv} pluries, \textsc{xxv} quater, \textsc{xxvi} bis, \textsc{xxviii}, \textsc{xxxi} n. 2, \textsc{xxxiii} n. 7 et 9, \textsc{xxxiv} plur., \textsc{xxxv} plur., \textsc{xxxvi} plur., \textsc{xxxvii} n. 2, \textsc{xlix}, \textsc{lvii}, \textsc{lx}, \textsc{lxxi}, \textsc{lxxii}, \textsc{lxxiii} n. 1, \textsc{lxxvi} plur., \textsc{lxxviii}, \textsc{lxxix}, \textsc{lxxx}, 157 n. 4, 158 n. 5, 216 n. 2, em. 216 n. 4, 250, 293 n. 5, 297, 306 n. 1, 308 n. 5, 309 n. 2, 310 n. ter, 311; II, em. \textsc{xii} n., \textsc{xviii} n., \textsc{xix}, \textsc{xxiv}-\textsc{v}, 196 bis, 218 n., 220 n., em. 231 n., 334 n. bis, 339 n., 349, 351 n., 373 bis, 376, 410 n.

\LEnt stellae fixae, nomina ex Arabico mutuata \textsc{xxx}; ordines magnitudinis \textit{123} et II, 272; cur fixae vocentur \textit{124}; quantae a Ptolemaeo memoratae \textit{125-126}; observatae ab al-Battānī \textit{124}; distantiae a Terra et magnitudines \textit{122-123} (adn. 286-289, \textsc{lxxv}-\textsc{lxxvi} et add. II, \textsc{xxv}-\textsc{xxvii}); quomodo moveri videantur diversis Terrae locis \textit{15}; arcus apparitionis et occultationis \textit{120} (adn. 285-286); earum usus in astrologicis \textit{131} lin. 3-7; nonnullarum color ruber II, 283-289; ortus, culminationes occasusque respectu Solis v. figurae novem.

\LEnt stellae fixae, earum latitudo invariabilis \textit{124} (adn. 294-295); motum [praecessionis seu longitudinis] continuum, non trepidatorium habent \textit{124} (adn. 292-293 et em. II, 270), \textit{126-128} (adn. 205, 298-304); praecessio ante Hipparchum ignota 205 n. 2; praecessio Ptolemaica \textit{127-128}; praecessio Albatenii \textit{128} lin. 1-4 (cfr. \textsc{xxxvi}, \textsc{xl}, \textsc{lxxviii}); tabula motus fixarum II, \textit{107}; epocha catalogi Ptolemaei \textit{124} (adn. 292); catalogus fixarum Menelao suppositus II, 269-270; quomodo catalogus Ptolemaicus ab al-Battānī reductus \textit{124} (adn. 293-294 et add. II, 269-270); qua ratione stellas delegerit \textit{126} (adn. 297-298); catalogus fixarum II, \textit{144-177} (adn. 269-289); catalogi epocha II, 269 et n. 1; praecipuarum fixarum declinationes, altitudines meridianae, arcus semidiurni etc. \textit{126}, tabulae II, \textit{178-186} (adn. 289-294).

\LEnt Stephanus philosophus \textsc{xxxv} n. 5; II, 196.

\LEnt Stern M. A. 207.

\LEnt Stiffe A. W. II, 43.

\LEnt Stöffler Joh. \textsc{xxix}.

\LEnt Strabo v. Valafridus.

\LEnt Le Strange G. 211 n. 1; II, \textsc{xxviii}, 40, 41, 42, 43, 47, 49 n., 52, 53, 359.

\LEnt Streck M. 211 n.; II, 42, 49, 360, 365, 369, 372.

\LEnt \textit{Ṣubbī} pl. \textit{Ṣubbah} \textsc{xv} n. 3.

\LEnt sublimitas astrologica II, 313.

\LEnt aṣ-Ṣūfī (‘Abd ar-Raḥmān) \textsc{xiv} n. 3, \textsc{xxxii} n. 3, \textsc{xxxv} n. 3 (Açophius), \textsc{lxviii}, \textsc{lxxviii}, 124, 125 bis, 158, 160, 288 n. 3, 292 ter, 294 ter, 295 bis, 296, 297 ter, 298; II, \textsc{viii} ter, \textsc{xxi}, 144-177 n. (potissimum 151 bis, 156, 159, 162, 163, 174 bis, 175), 269, \Nal{409}271 (eius catalogus fixarum), 272 plur., 273 plur., 274-277 n., 280, 284-288, 327, 329 bis, 334, 342, 344 n., 346, 352.

\LEnt \textit{as-suhà} stella 288.

\LEnt \textit{suhayl al-yamānī}, Canopus, \Gr{α} Navis II, \textit{179}, \textit{276}.

\LEnt Sulaymān b. Aḥmad al-Fishtālī II, 287.

\LEnt \textit{as-sunbulah}, Spica, \Gr{α} Virginis II, \textit{160}; v. \textit{as-simāk al-a‘zal}.

\LEnt \textit{Sūrya-Siddhānta} liber \textsc{xlviii}, \textsc{lxviii}, 155, 206 et n. 2 (duplex redactio), 217, 218 (dupl. red.), 268 n. 3, 284, 287 n. 11, 293 et n. 7, 303 n. 1.

\LEnt \textit{as-Suryān} II, 302, 304-305 (adn. 308).

\LEnt as-Sūsī v. Muḥ. b. Sa‘īd.

\LEnt Suter H.\PrNote{1}{409}{Omitto locos quibus liber de mathematicis et astronomis Arabum solummodo commodi lectorum causa adducitur.} \textsc{ix} n. 1, \textsc{xv} n. 4, \textsc{xix} bis, \textsc{xx} n. 2, \textsc{xxvi} n. 2, \textsc{xxviii}, \textsc{xxxi} n. 5, \textsc{xxxiii} n. 4, \textsc{xxxiv} n. 2, \textsc{xxxvi} n. 1, \textsc{l} n. 3, \textsc{lvi} ter, \textsc{lvii}, \textsc{lxiu} n. 1, \textsc{lxvi} bis, \textsc{lxix}, \textsc{lxxix}, \textsc{lxxx}, 154 n. 1, 181 n. 1 (cfr. \textsc{lxxiii}), em. 185, 215 n. 3, em. 266 n. 2, 269 n. 3, em. 297 n. 1, 306 n. 1, 310 n. 3 et 8, 320, 326 plur.; II, \textsc{x}, \textsc{xi}, \textsc{xii}, \textsc{xiv} bis, \textsc{xvi} bis, \textsc{xvii}, \textsc{xviii} (et em. n. 2), \textsc{xix}, \textsc{xxii} n., \textsc{xxiv} n., \textsc{xxvii}, 220 n., 323 n., 333, 373 n.

\LEnt \textit{Synaxarium} Arabico-Copticum et Aethiopicum II, 195.

\LEnt Syncellus G. II, 192 n. bis, 193 n.

\LEnt \Gr{σύγκρασις} II, \textsc{xviii}-\textsc{xix}.

\LEnt Syro-Arabici fontes Albatenii \textsc{xli}, \textsc{xlii}, \textsc{xlv}, 164, 165, 166 sqq., 177; II, \textsc{viii}, 192, 211, 234.

\LEnt syzygiae mediae iuxta annos vagos (Copticos, Aegyptios) aerae Dhū ’l-qarnayn et iuxta annos Romanos eiusdem \textit{92-93}; mediarum in veras conversio \textit{93-95} (adn. 273-274); tabula syzygiarum mediarum annis vagis II, \textit{29-32} (adn. 205-207), annis Romanis II, \textit{84-87} (adn. 227-230), annis Arabicis II, 306-307 (adn. 317); — supputatio coniunctionis apparentis {⊙} et {☾} \textit{104-106} (adn. 277-281), per tabulas \textit{110}; iuxta Ptolemaeum 279-280; iuxta Thābit, Tabulam Probatam, Indos 280; tabella inaequalium motuum horariorum {⊙} et {☾} in syzygiis II, \textit{88} (adn. 231).

\LEnt aṭ-Ṭabarī, em. 312 n. 4; II, 40, 191, em. 192 n., 193, 195 bis, 196 n. bis, 198, 199 n., 200 bis, 349, 350; — Glossarium \textsc{xv}; II, \textsc{xvi}, 322, 329, 333, 351.

\LEnt aṭ-Ṭabarī, versio Persica II, 313.

\LEnt \textit{ṭabī‘at al-mirrīkh}, Antares, \Gr{α} Scorpii II, 287.

\LEnt \textit{Tabulae Alphonsinae} \textsc{xxxvi}, \textsc{xxxviii} lin. 1, 28 n. 3, 160, 241 n. 2, 281 (et emend. \textsc{lxxv}), 304; II, 199, 226, 231, 262-266.

\LEnt \textit{Tabulae Iahen} v. Liber.

\LEnt \textit{Tabulae īlkhānicae} v. Naṣīr ad-dīn aṭ-Ṭūsī.

\LEnt \textit{Tabulae Pisanae}\PrNote{2}{409}{Exstant codice quodam Florentino; vide \Name{Björnbo}, \textit{Die mathematischen S. Marcohandschriften in Florenz}, Biblioth. Mathem. 3. Folge, VI, 1905, 232-233 (p. 232 n. 2: « Diese Pisanischen Tafeln sind mir sonst unbekannt »). } \textsc{xxxv} n. 3.

\LEnt \textit{Tabula Probata} (\textit{az-zīǵ al-mumtaḥan}) 157 et n. 3, 158 quinquies, 159, 160, 161, 214 n. 1, 219 n., 221 bis, 224, 226 bis, 239 bis, 241 quater, 242 bis, 280, 292, 323; II, \textsc{xxiv}, 174, 213, 353.

\LEnt \textit{Tabulae ash-Shāh} vel \textit{ash-shahriyār} vel \textit{shahriyārān ash-shāh} 218 et n. 4, 221.

\LEnt \textit{Tabulae Shatro-ayār} 218 n. 4.

\LEnt \textit{Tabulae Toletanae} v. az-Zarqālī.

\LEnt \textit{Tabulae Wintonienses} \textsc{xxxv} n. 3.

\LEnt \textit{Tāǵ al-‘arūs} liber \textsc{xiii}; II, 35, 41, 195, 219 n., 324, 336.

\LEnt \textit{Tāǵ al-azyāǵ} liber II, \textsc{xiii}-\textsc{xiv}, 48, 50, 51 bis, 52.

\LEnt at-Tahānawī I, \textsc{xi}; II, \textsc{xviii}, 324, 327, 328, 339 bis, 340, 341, 352, 353.

\LEnt \textit{Talmūd} 272.

\LEnt at-Tamīmī v. ‘Alī b. Ziyād.

\LEnt tangentes 181-182; v. trigonometria.

\LEnt Tannery P. \textsc{xxxv} n. 5, 161 n. 2, 205, 223, 224, 236, 261, 285, 292 n., 300 n. 5, 320 n.; II, \textsc{x}, 243 n., em. 245 n.

\LEnt \Gr{ταπείνωμα, ταπείνωσις} II, 314.

\LEnt \textit{at-taqwīm} in tabulis eclipsium II, 231.

\LEnt \Nal{410}\textit{aṭ-ṭarf} \textit{125}.

\LEnt \textit{Ta’rīkh-i-Rashīdī} liber 172 n. 8.

\LEnt \textit{tasmiyah} 326; v. sammà.

\LEnt \textit{Tasṭīḥ aṣ-ṣuwar} liber \textsc{xxxiii}; eius auctor II, \textsc{xvi}.

\LEnt Taun 299; v. Theon Alexandrinus.

\LEnt Tauri stellae II, \textit{155-157} (et add. 279-280).

\LEnt tempora ascensionum v. ascensionum; tempora aequinoctialia sunt gradus circuli aequinoctialis.

\LEnt tempora horaria v. horaria.

\LEnt tempus datae urbis quomodo ad tempus ar-Raqqah reducatur \textit{72-73}, \textit{95}; aequatio temporis v. nychthemera.

\LEnt termini quatuor parallaxium lunarium altitudinis \textit{78}; II, \textit{93-94} (adn. 235-236).

\LEnt termini astrologici II, 299 (adn. 309-310).

\LEnt termini ecliptici v. eclipses.

\LEnt terminus borealis Lunae 250-251; planetarum II, 248-249 n.

\LEnt Terrae habitatae descriptio iuxta veteres \textit{17-19} (adn. 165-177 et add. II, \textsc{xxii}-\textsc{xxiii}); sintne incolae locis Terrae ignotis \textit{19}; sintne incolae in aequatoris linea \textit{14-15}; v. fornix Terrae.

\LEnt Tertullianus 251 n. 1.

\LEnt Teucer (\Gr{Τεῦκρος}) Babylonius II, 291, 310 n., 312, 351.

\LEnt ath-Tha‘ālibī II, \textsc{xviii} n. (liber Yatīmat ad-dahr).

\LEnt Thābit b. Qurrah (Thebit) \textsc{xvii}, \textsc{xxxii} lin. 12 et 24, \textsc{xxxvi} n. 1\PrNote{1}{410}{Steinschneideri errores repetit \Name{Björnbo}, \textit{Die mathem. S. Marcohandschriften}, Bibl. Math. 3 Folge, VI, 1905, 231 n. 3. }, \textsc{xliv} n. 4, \textsc{lxviii} (codices), \textsc{lxxv}-\textsc{lxxvi} (duo libelli), 158 quater (emend. \textsc{lxxii}), 181 n. 1, 205, 208 et n. 4, 216, 266 (epistula de novilunio), 270-271 (doctrina de novilunio), 280 (calculus coniunctionis apparentis Solis et Lunae), 285, 297, 298, 301-302 (emend. \textsc{lxxviii}-\textsc{ix}), 303, 310, 319; II, \textsc{xv} (Tetrabibli a Ḥunayn versi revisio), \textsc{xvii}, 211, 280 (ad nr. 6 Leonis); cfr. Ḥunayn.

\LEnt ath-Tha‘labī II, 195.

\LEnt Thebit v. Thābit.

\LEnt Theodorus Meliteniota \textsc{xxxvii}; II, 329.

\LEnt Theodosius \textsc{lvi}.

\LEnt Theon Alexandrinus (Thāwun al-Iskandarānī) \textsc{xxvii} n. 1, \textsc{xl} lin. 5, \textsc{xli} (quid ex eo al-Battānī sumpserit), \textsc{xlv}, \textsc{lxviii}-\textsc{lxix}, 13 n. 2, 66 n. 3, \textit{69} et n. 7 (aera tabularum), 73 n., 77 n., \textit{82} bis, \textit{84}, \textit{105} bis, 116 n. quater, 117 n., 160 n., 161, 162-163 (et \textsc{lxxii}), 216, 218, 221, 222 bis, 242, 243 bis, 244 plur., 245, 250, 251, 262 ter (add. \textsc{lxxv}), 263 plur., 264 ter, 298-300; II, \textsc{viii}, \textsc{xvii}, 194, 196, 209, 221, em. 231 ter, 232 ter, 237 plur., 245 (et em. n. 2), 247 n., 259, 260, 262, 266 plur., em. 268, 269, 341, 353, 355.

\LEnt Theon Smyrnaeus \textsc{lxxiv}; II, \textsc{xxii}.

\LEnt Theophanes II, 203; eius continuator II, 47 n. 214.

\LEnt Thibaut G. 206, 217 bis, 218, 293 n. 7, 297.

\LEnt \Gr{ϑρόνος} astrologicus \textsc{xxi}-\textsc{xxii}.

\LEnt \textit{ath-thurayyā} v. Pleiades.

\LEnt Tiglath Pileser II, 35 n. 63.

\LEnt Timocharis 299.

\LEnt Tomaschek W. II, \textsc{xxviii} ter.

\LEnt \Gr{τόποι}, duodecim domus caelestes 247 n.; do micilia Solis, Lunae, planetarum II, 313.

\LEnt \textit{Transversalenfigur} 192 n. 2.

\LEnt Trapezuntius G., eius versio Almagesti II, 159, 271, 272.

\LEnt trepidatio fixarum v. stellae fixae.

\LEnt Trianguli stellae II, \textit{154} (et add. 279).

\LEnt trigonometria Albatenii \textsc{xlvi}-\textsc{xlviii} (emend. II, \textsc{xvii}).

\LEnt trigonum astrologicum v. triplicitas.

\LEnt trinus aspectus, quid \textit{129}; eius radius quantus \textit{131} lin. 18-19; eius radiationis supputatio \textit{131} (adn. 307 sqq.).

\LEnt triplicitas astrologica II, 299 (adn. 310).

\LEnt triquetrum, regulae parallacticae, regula Ptolemaica (« alhidada longa », « duae alhidadae longae ») \textit{12} lin. 17-19, \textit{85} lin. 1-2, \textit{143-144} (adn. 321-322); II, \textsc{xxvi}.

\LEnt \Gr{τροπή}, trepidatio fixarum 298.

\LEnt \Nal{411}Ts‘ai C‘in 272.

\LEnt tubus (\textit{unbūb muǵawwaf}) \textit{91} (lin. 1, 5, 9, 11, 34) et adn. 272 (add. \textsc{lxxv} et II, \textsc{xvii}- \textsc{xviii}).

\LEnt aṭ-Ṭūsī v. Naṣīr ad-dīn.

\LEnt \textit{‘ūbā} \RtoL{\Wd{SY}{ܥܘܒ݁ܐ}} 156.

\LEnt \textit{uccastha} II, 313 n.

\LEnt Ugolinus B. \textsc{xxxiv} n. 3 et 6.

\LEnt Ugolottus B. \textsc{l}.

\LEnt Ulugh Beg, eius \textit{Prolegomena} v. Oloug Beg; eius \textit{catalogus fixarum} II, \textsc{xv}, 153 bis, 174 bis, 175, 177, 272 n., 284-287, 347.

\LEnt ‘Umar b. Muḥ. al-Kindī II, 325 et n.

\LEnt umbra ad gnomonem duodecim partium relata \textit{22} (adn. 182); eius azimuth seu directio \textit{23}; umbrarum (tangentium et cotangentium) theoremata \textit{22} (adn. 180-182); — umbra erecta seu stans, quid \textit{22} (adn. 181, 182), ex tabula altitudinum Solis eruta \textit{23} lin. 9-12; — umbra extensa, quid \textit{22} (adn. 180-181, 182); ex ea altitudo Solis cognoscitur \textit{22} (adn. 180-181); elicita e tabula altitudinum Solis \textit{22} lin. 39-41; umbrae extensae tabula II, \textit{60} (adn. 221).

\LEnt umbra pinea Terrae in eclipsibus \textit{54}, \textit{55} lin. 2, cfr. \textit{79} lin. 12; semidiametrus iuxta al-Battānī \textit{57-61} (adn. 235); semidiametri correctio duplici ratione \textit{97} lin. 17-20 et lin. 21-24; longitudo umbrae in radiis terrestribus iuxta Ptolemaeum \textit{60}, iuxta al-Battānī \textit{61}. — V. hypotenusa trianguli umbrae.

\LEnt \textit{ūpīqurūs} \RtoL{\Wd{SY}{ܐܘܦܝܩܪܘܣ}} II, 287-288.

\LEnt \textit{‘urf al-asad}, 4 Comae II, \textit{159}.

\LEnt Uri J. II, \textsc{xii}.

\LEnt \textit{‘urqūb ar-rāmī}, \Gr{β} Sagittarii II, \textit{183} nr. 48; false nomen appositum \Gr{ω} Sagittarii II, \textit{163} (et 281 ,ad 16\textsuperscript{am} Sagitt.).

\LEnt Ursae maioris stellae II, \textit{144-145} (et add. 278).

\LEnt Ursae minoris stellae II, \textit{144} (et add. 278).

\LEnt Usener H. \textsc{xxxi} n. 5, \textsc{xxxvii} n. 4.

\LEnt \textit{utkramajyā} 156.

\LEnt Uzielli G. \textsc{xxxviii} n. 6.

\LEnt Valafridus Strabo 272 (emend. II, \textsc{xviii}).

\LEnt Valens v. Vettius Valens.

\LEnt Valentinelli I. \textsc{lii}.

\LEnt Vandyck C. \textsc{xviii} n. 3, \textsc{lx} n. 3.

\LEnt Varāhamihira (auctor librorum Laghu-Jātaka et Pañcasiddhāntikā) 206, 207 et n. 1, 217 n. 3, 218 plur., 268 n. 3, 293; II, 313.

\LEnt variatio Lunae seu tertia inaequalitas, est duplum circiter prosneusis epicycli seu aequationis anomaliae II, 225 n.

\LEnt variatio stellae, loco spurio \textit{36-37} (adn. 197-198).

\LEnt Varro II, 291.

\LEnt Veles, Vellix, Vellius v. Vettius Valens.

\LEnt venti v. rosa ventorum.

\LEnt Venus, eius anomalia emendata \textit{66}; nunquam Soli opponitur 55 n. 3; eius parallaxis \textit{77} (adn. 252-253); long. eius apogei est ipsa long. apogei Solis \textit{66}, \textit{114} (adn. 214, 240, 241, 242); easdem excentricitatem et aequationem centri quas Sol habet, iuxta al-Battānī 242. — V. planetae.

\LEnt Vernier D. II, 320 n., 346 n.

\LEnt Versio Hispanica operis Albatenii \textsc{lvii}-\textsc{lx} (et emend. II, \textsc{vii}-\textsc{viii}); II, \textsc{vi}, \textsc{xxiv} n. 1, 191 n., 198, 206 n., 207 n., 215-218, 221, 230 n., 262-266, 269, 270, 272, 273, 289, 290 et n. 7, 295 bis, 296, 308, 317, 337 bis; lacuna auxilio eius expleta II, 274-277; variae lectiones ad catalogum fixarum II, 278-283 et 294.

\LEnt Veteres \textit{6}, \textit{9}, \textit{13} lin. 20 (« quidam »), \textit{17-19} (geographjca, adn. 165, 166 sqq.), \textit{40} lin. 28, \textit{41} lin. 2, \textit{86} lin. 8, \textit{88} lin. 2, \textit{120} lin. 18; v. astrologi.

\LEnt Vettius Valens (\Gr{Οὐάλης} Wālīs, unde Veles, Vellix, Uellius etc.)\PrNote{1}{411}{Sententias Letronnii, Riess (Pauly-Wissowa I, col 1822), Kroll (\textit{Catal. Cod. astr.} II, 86 sqq.) de eius aetate comprobat \Name{Fr. Boll}, \textit{Sphaera}, p. 59: « ist jetzt soviel ziemlich ausgemacht, das Valens « dem II. Jahrhundert n. Chr., der Zeit der Antoninen, angehört hat: die späteste Zeitangabe in seinem Werk bezieht sich auf das 17. Regierungsjahr des Antoninus Pius ».} \textsc{lxxi}, \textsc{lxxii}, 249, 309 \Nal{412}et n. 5 (add. \textsc{lxxix}), 314 n.; II, \textsc{xix}, 309, 327, 339, 354 n.

\LEnt Via Lactea II, \textit{152} (nr. 5 Aquilae).

\LEnt Vignes II, 39 bis.

\LEnt Virginis stellae II, \textit{160} (et add. 281).

\LEnt vis luminum vel radiorum Solis, Lunae, planetarum in applicationibus \textit{130} (adn. 305-306, add. \textsc{lxxix}).

\LEnt \textit{Vocabulista in Arabico} liber II, \textsc{vii} n., 202.

\LEnt vulgus (\textit{al-‘awāmm}) \textit{48} lin. 28; cfr. \textit{86} lin. 3-8 (adn. 266).

\LEnt Walafried Strabo v. Valafridus.

\LEnt Wālīs v. Vettius Valens.

\LEnt al-Wānsharīshī v. Saḥnūn b. ‘Othmān.

\LEnt al-Wāqidī II, 196 n.

\LEnt Waṭwāṭ 297.

\LEnt Weber A. II, 313 n.

\LEnt Wellhausen J. II, 196 n., 200.

\LEnt Wenrich J. G. \textsc{xxiv} bis.

\LEnt West E. W. 207, 218.

\LEnt Whitney W. D. 155, 217, 293 n. 7, 303 n. 1.

\LEnt Wiedemann A. \textsc{lxxiv}.

\LEnt Wiedemann Eil. II, 341, 342 n.

\LEnt Wīǵan b. Rustam al-Kūhī 160.

\LEnt Winckler H. \textsc{xv} n. 2, \textsc{lxxiv}; II, 200, 312.

\LEnt Woepcke Fr. \textsc{lxxix}, 154 quater, 155, 319, 326 plur.; II, \textsc{vi} n., 201 n., 323, 335.

\LEnt Wolf R. \textsc{lxxi}, 154, 155, 160 n. 1, 203 n. 1, em. 213 n. 4, 272, em. 283 n., em. 322.

\LEnt Wright W. II, 320 n.

\LEnt Wüstenfeld F. \textsc{ix} n. 9, \textsc{xvi} n. 2, \textsc{xxiii} n. 5, \textsc{xlix} bis, \textsc{l} n. 2 et 3, 310 n.; II, 45, 52, 203, em. 325 n.

\LEnt Xerxes v. Akhashwīros.

\LEnt Yaḥyà b. Abī Manṣūr \textsc{xxxiii} n. 2, 157 plur. (unde elucet eum esse annis 830-831 Chr. mortuum), 211 ter, 221; II, \textsc{xxiv}-\textsc{xxv}.

\LEnt Yaḥyà b. Muḥ. b. Abī ’sh-Shukr al-Maghrabī II, \textsc{xiv}.

\LEnt Ya‘qūb b. Isḥāq v. al-Kindī.

\LEnt Ya‘qūb b. Ṭāriq 287-288.

\LEnt al-Ya‘qūbī 171 n. 3; II, 38, 40, 325, 344.

\LEnt Yāqūt \textsc{x}, \textsc{xii}, \textsc{xiii}, \textsc{lxviii}, 18 n. 11, 171 n., 174 n. 7, 319; II, 35, 39, 40 bis, 41 bis, 45, 46 bis, 47 bis, 48 bis, 49, 51 n., 53 bis, 219 n.

\LEnt Yate C. E. II, \textsc{xxviii}.

\LEnt \textit{yātēd} \RtoL{\Wd{HE}{יתד}} II, 356.

\LEnt \textit{Yatīmat ad-dahr} liber (cuius auctor ath-Tha‘ālibī) II, \textsc{xviii} n.

\LEnt Yazdaǵird \textit{68} lin. 15-16; false ab eo mortuo dicitur aera Persarum incipere \textit{69} lin. 27 et n. 9.

\LEnt Yazīd prior II, 47.

\LEnt Yĕhūdāh Moscono (Mosconi) \textsc{xxxiv} n. 6.

\LEnt Yĕhūdāh Shĕmū’ēl ben ‘Abbās \textsc{xxxiv} n. 6.

\LEnt Yhuda filius Moysis II, 315.

\LEnt Yōsēph ben Elī‘ezer 293.

\LEnt \textit{yuga}, annorum cyclus 206.

\LEnt Yūsuf b. Tāshufīn II, 218.

\LEnt Zachut (Zakūt \RtoL{\Wd{HE}{זכות}}) Abraham 303.

\LEnt Zadan v. Shādhān.

\LEnt Zafi v. Agnellini.

\LEnt Zahel v. Sahl b. Bishr.

\LEnt az-Zamakhsharī II, 195, 326.

\LEnt Zar’a Yā‘qōb II, 195.

\LEnt ar-Zarqālī (Arzachel) Abū Isḥāq \textsc{xxiii}, \textsc{xxiv}, \textsc{xxviii}, \textsc{xxxiii}, \textsc{xxxv} lin. 1 et n. 5, \textsc{lviii}, \textsc{lxxii}, \textsc{lxxiii}, \textsc{lxxiv}, \textsc{lxxvi}, \textsc{lxxviii} (falsus), \textsc{lxxix}; — eius Tabulae Toletanae 157 n. 4, 217; II, 199, 219 ter, 220, 314; — liber saphaeae 240, 249, 308, 309, 310, 312, 313 n. 2, 339; — saecularem Solaris excentricitatis et aequationis variationem agnovit 214; — motum proprium librationis tribuit apogeo Solis 217-218 (emend. II, \textsc{xxiv}); — falsa de eo 293 n. 6; — Arçachelis pro Zahelis 291 (add. \textsc{lxxviii}).

\LEnt \Nal{413}el Zarquiel v. az-Zarqālī.

\LEnt \textit{zawāyā} i. q. « paxilli » \textsc{xxi} n. 1, \textsc{xxiii}.

\LEnt \textit{zenith}, cur articulo careat \textsc{xxx} n. 8.

\LEnt \Gr{ζῆσι} \textsc{xxxi}.

\LEnt \textit{zeunzaar} 250.

\LEnt \textit{zīǵ}, quid \textsc{xxxi} et n. 3.

\LEnt \textit{az-zīǵ al-ma’mūnī al-mumtaḥan} II, 353.

\LEnt \textit{az-zīǵ al-mumtaḥan} v. Tabula Probata.

\LEnt Zimmern H. \textsc{lxxiv}.

\LEnt zodiacus v. ecliptica, signa zodiaci.

\LEnt Zonaras II, 203.

\LEnt Zottoli A. 272.

\LEnt \textit{az-zubānayāni} \textit{125} (adn. 296).

\LEnt \textit{az-zubrah} \textit{125}.

\LEnt Žukovsky V. II, \textsc{xxviii}.

\LEnt Zuretti C. O. \textsc{xxii}.
\end{multicols}\clearpage\PartOne\pagestyle{zij}\EnglishHyphens
\Enter{en}\thispagestyle{zijfirst}
\LangTitle{ENGLISH TRANSLATION}{The Sabian Zīj}{translated from the Arabic; Nallino's Latin was used as a check on the meaning}{English: the Sabian Zij}
\begin{center}\Ar{1}In the name of God, the Compassionate, the Merciful. May God bless the Prophet Muhammad, His noble messenger, and his family and companions, and grant them peace.\end{center}

A compendium of what Muhammad ibn Jābir ibn Sinān al-Ḥarrānī, known as al-Battānī, may God pardon him, set down on the tested reckoning of the stars and of the positions they occupy in their motion. It contains fifty-seven chapters in all, and here is what they cover.\footnote{The heading gives the author's name as “Muḥammad ibn Jābir ibn Sinān”; the title page that Nallino set above it has “ibn Sinān ibn Jābir”. “Tested” (\emph{al-mumtaḥan}) is the word al-Battānī uses for what has been verified by observation.}
\ChItem{01}{1}{On the opening of the book.}
\ChItem{02}{2}{On dividing the circle of the sphere, multiplying its parts by one another, taking their roots, and dividing them by one another.}
\ChItem{03}{3}{On finding the lengths of the chords of parts of the circle, entering the halved chords of the doubled arcs in the tables, and the computations with them that follow.\footnote{The halved chords of the doubled arcs are the sines; chapter 3 introduces them under this name.}}
\ChItem{04}{4}{On the amount of the inclination of the ecliptic to the equator, how this inclination is divided, and its directions and ranks as it rises and falls. This is the declination of the sun from the right sphere.\footnote{The print has “\AR{ونجزية}”; Nallino's corrigenda read “\AR{وتجزية}”, “the division”, which is translated.}}
\ChItem{05}{5}{On finding how much of the equator rises with given arcs of the ecliptic for places beneath the equator, which is called the line of equality. By these same amounts the signs also pass through and cross the meridian circle at every place on earth. That is why these amounts are called the ascensions of the signs in the right sphere.\footnote{Nallino suspects that the words “in the localities that are” have fallen out before “beneath the equator”; the words “for places” supply their sense. “The line of equality” (\emph{khaṭṭ al-istiwāʾ}) is the terrestrial equator.}}
\ChItem{06}{6}{\Ar{2}On finding the properties of each line parallel to the equator that lies to the north of it, and listing the places in the inhabited part of the earth whose longitude and latitude are known from the book \emph{The Image of the Earth}.}
\ChItem{07}{7}{On finding the amplitudes of the winter and summer risings and settings on the horizon circles of localities. These are the arcs between the equator and the positions of the ecliptic on the horizon circle. This is called the azimuth of the rising and setting points on the horizon circle.}
\ChItem{08}{8}{On finding the altitude of the north pole from the excess of the longest day, when that excess is given.}
\ChItem{09}{9}{On finding the excess of the longest day from a given altitude of the pole.}
\ChItem{10}{10}{On finding the altitude and the shadow, each from the other, when the shadow is horizontal, and on doing the same when the shadow is vertical.}
\ChItem{11}{11}{On finding the azimuth of the altitude and shadow on the horizon circle in every locality, at every time of day, and in all degrees of the ecliptic. It is what the arc through the zenith and the sun cuts off on the horizon circle, reckoned from the rising and setting points.}
\ChItem{12}{12}{On finding, in each locality, the meridian line, which is the direction of south, and the direction of the equinoctial rising point that becomes apparent along with it, and on finding the line in various ways.}
\ChItem{13}{13}{On finding how much of the equator rises from the horizon with given degrees of the ecliptic at every place on earth. This is called the ascensions of the signs in each locality. What follows from this is how to find the ascensions of whatever face you please, both in these ascensions and in those of the right sphere; how to find the degrees of the ecliptic from these ascensions; how to find the lengths of the arcs of the day and night, their equal hours, and the times of the seasonal hours of day and night; and how to convert one into another.\footnote{Nallino notes that Plato of Tivoli's copy seems to have had “degree” (\emph{daraja}) for “face” (\emph{wajh}), which may be the better reading.}}
\ChItem{14}{14}{On finding by observation the latitudes of localities, that is, the altitude of the north pole above the horizon at each.}
\ChItem{15}{15}{On finding the altitude of the sun at noon on any day.}
\ChItem{16}{16}{On finding how much of the day has passed, in hours, and what is rising, from a measurement of the sun and from knowing the altitude and the vertical shadow.}
\ChItem{17}{17}{On finding the altitude from the hours of the day that have passed.}
\ChItem{18}{18}{\Ar{3}On finding the distances of the fixed or wandering stars from the equator when they are inclined away from the belt of the signs in latitude, and the degrees of the ecliptic that culminate with them, from their positions relative to the ecliptic in longitude and latitude.\footnote{The number of this chapter is printed “\AR{يج}”, 13, a misprint for “\AR{يح}”, 18, which the corrigenda do not list.}}
\ChItem{19}{19}{On finding half the arc of the day for a star, which is half the time it stays above the earth; half the time it stays below the earth as well; and the times of its hours above and below the earth.\footnote{“Half” is supplied by Nallino; the codex and Plato have “the arc of the day”.}}
\ChItem{20}{20}{On finding the degree of the ecliptic with which a star rises and the degree with which it sets.}
\ChItem{21}{21}{On finding how much of the night has passed, in hours, by measuring certain stars.}
\ChItem{22}{22}{On finding the altitude of certain stars from the hours of the night that have passed.}
\ChItem{23}{23}{On finding the azimuth of a star from its altitude above the horizon.}
\ChItem{24}{24}{On finding the distance of a star from the equator and which degrees of the signs culminate with it, from the known azimuth of the point on the horizon circle where it rises or sets. This also gives the declination of a degree of the ecliptic from the equator.\footnote{Al-Battānī distinguishes the distance of a star from the equator, when the star lies off the ecliptic, from the declination (\emph{mayl}) of the degrees of the ecliptic and of the sun; so the last sentence of the title does not repeat the first.}}
\ChItem{25}{25}{On finding the degree of the ecliptic in which a star lies and the star’s latitude, from its distance from the equator and the degree that culminates with it, when that degree is known.}
\ChItem{26}{26}{On finding the distances between the stars from the arrangement of their positions on the sphere in longitude and latitude.}
\ChItem{27}{27}{On finding by observation the length of time of the solar year, and from that the mean motion of the sun in days, months, and years.}
\ChItem{28}{28}{On finding the anomaly in the sun’s motion and what this reveals of the positions of its apogee among the degrees of the signs.\footnote{The Arabic is as ambiguous as Plato's Latin. Nallino takes the sense to be the longitude of the sun reckoned from its apogee, as it comes out from the irregular motion of the sun.}}
\ChItem{29}{29}{On finding how much days with their nights differ when the daytime of one day together with its night is compared with the daytime of another together with its night, and how they are converted and transferred from one to another.}
\ChItem{30}{30}{\Ar{4}A description of the moon’s spheres and motions, the anomaly that appears in them at the times of conjunctions and oppositions with the sun, the second anomaly that combines with it and arises from the moon’s distances from the sun, the causes of both kinds of eclipse, the distances of the two luminaries from the earth, and how the moon’s light increases and decreases with its distance from the sun.}
\ChItem{31}{31}{A description of the spheres of the wandering stars and their states.}
\ChItem{32}{32}{On how to reckon by the eras of the Arabs, Romans, Persians, and Copts, and how to find one from another.}
\ChItem{33}{33}{On finding the position on the ecliptic at which the sun is seen, using the Roman or the Arab era, whichever you please.}
\ChItem{34}{34}{On finding the hours of computation in each locality—the mean equal hours counted from noon in the city of al-Raqqa, by which the motions are worked out at any moment so that the mean position of a star is known at that time of day or night—and on converting these hours to the hours of the localities.}
\ChItem{35}{35}{On setting up the ascendant and the twelve houses from the hours of day and night, and finding the hours from the ascendant.}
\ChItem{36}{36}{On finding the true position of the moon on the ecliptic on any day and at any time.}
\ChItem{37}{37}{On finding the positions of the northern and southern nodes, the head and the tail, through which the passage of the moon in latitude takes place.}
\ChItem{38}{38}{On finding the latitude of the moon, which is its distance from the belt of the signs to the south or north.}
\ChItem{39}{39}{On finding the parallax that affects the moon in longitude and latitude, its amounts in the different parts of the horizon, and the cause that makes it arise in the moon in various ways.}
\ChItem{40}{40}{On finding the moon’s distance from the earth by its parallax in the circle of altitude that runs between the zenith and the horizon and cuts through the moon’s position on the ecliptic.}
\ChItem{41}{41}{On finding when the crescent can be seen at the beginnings and ends of the months, the azimuth of the place in the sky where it is seen, its altitude above the horizon at that time, its shape according to how much light it has, and whether its two tips are upright or inclined.}
\ChItem{42}{42}{On finding the mean and true conjunctions and oppositions of the sun and the moon using the Roman or the Coptic era, whichever you please.}
\ChItem{43}{43}{On finding lunar eclipses, their magnitudes and times in the localities, the side of the moon’s circle where the eclipse begins and the side where the clearing occurs, what this looks like, and how to work it out by calculation and by the table.}
\ChItem{44}{44}{\Ar{5}On finding the eclipse of the sun, its differing magnitudes in each locality and its times there, and on finding from which side of the sun’s circle the eclipse begins and from which it clears, what this looks like, and how to work it out by calculation and by the table.}
\ChItem{45}{45}{On finding the positions of the five wandering stars on the ecliptic at any moment.}
\ChItem{46}{46}{On finding the stations and retrogradation of the five wandering stars.}
\ChItem{47}{47}{On finding the latitudes of the five wandering stars and their directions.}
\ChItem{48}{48}{On finding when the five wandering stars appear and when they disappear.}
\ChItem{49}{49}{On finding the nine configurations that the fixed stars and some of the wandering stars form with the sun.}
\ChItem{50}{50}{An account of the distances of the stars from the earth, their diameters, the sizes of their bodies, and the extent of their spheres.}
\ChItem{51}{51}{On finding the motion of the remaining stars by observation, and entering in the table the positions, in longitude and latitude, of those that are needed.\footnote{Where this list has “the remaining stars”, the heading of the chapter itself and Plato's Latin have “the fixed stars”.}}
\ChItem{52}{52}{On the statement of the masters of talismans that the sphere has a motion of displacement, advancing and retreating, and on the flaw that comes to light in it.\footnote{This is the theory later known as trepidation, an oscillation of the equinoxes. Nallino translates “the masters of talismans” (\emph{aṣḥāb al-ṭilasmāt}) as “the astrologers”.}}
\ChItem{53}{53}{On finding the times of the revolutions of the years, which occur when the sun returns to the position it was in at the start.}
\ChItem{54}{54}{On finding the exact magnitudes of the applications that occur according to the latitudes of the stars when they cast their rays on the ecliptic.\footnote{The applications (\emph{ittiṣālāt}) are the astrological aspects between stars.}}
\ChItem{55}{55}{On finding the ascensions of the signs between the quadrants of the sphere.}
\ChItem{56}{56}{On making the vertical and the horizontal sundial to find the seasonal hours of the day in every locality, setting it up correctly and finding the direction of south, and how to find the azimuth of the qibla on the sundial, which is the direction of Mecca, the protected city.\footnote{The sundial is \emph{al-rukhāma}, literally “the marble slab”.}}
\ChItem{57}{57}{On the close of the book, and a description of the making of the instrument that has the shape of the sphere and is called the egg, and of the making of the two instruments for observation.\footnote{Nallino suspects “making” (\emph{ṣanʿa}) where the codex has \emph{ḍaʿa}, “placing”; Plato has “making”. The translation follows him.}}

This sets out how the book is divided: fifty-seven sections in all. Praise be to God for His help, and may God bless Muhammad.
\UnitHead{Chapter 1}{01}{On the opening of the book}{\Ar{6}}{Chapter 1. On the opening of the book}

He said: What comes first in beginning any undertaking and opening any discourse is to praise God, exalted be His name, to extol Him for His favors, and to pray for blessings on the seal of His messengers and prophets. May peace and God’s mercy and blessings be upon them.\footnote{The Seal of the messengers and prophets is Muhammad (cf. Qurʾān 33:40).}

Praise be to God, who created all creatures by His power, ordered all affairs by His will, and perfected them by His wisdom. Thus He encompassed all things in knowledge and counted the number of all things. Not the weight of a speck in the heavens or on earth escapes Him, and nothing smaller or greater than that is left out of a clear book.\footnote{Qurʾān 65:12, 72:28 and 34:3. The “clear book” is the book that is with God.}

And I bear witness that there is no god but God alone, with no partner, and I bear witness that Muhammad is His servant and messenger. He sent him with guidance and the religion of truth, to make it prevail over all religion, even though those who ascribe partners to God detest it. Through him He guided the believers, and through him He cut off the last remnant of the unbelievers, and He made him a proof against all the worlds. May God bless him and his pure family and his chosen companions and those who follow his practice until the Day of Judgment.\footnote{Qurʾān 9:33 and 61:9 (Nallino's note has XLI, 9, a misprint for LXI, 9); for “cut off the last remnant of the unbelievers”, cf. 7:72 and 8:7.}

Now, among the sciences noblest in standing, highest in rank, finest in adornment, firmest in their hold on hearts, brightest in souls, and best at sharpening thought and inquiry, kindling understanding, and exercising the mind—after knowledge of what no one can afford to be ignorant of in the laws and practice of religion—is knowledge of the art of the stars. For there is great gain in it, and great benefit in knowing the lengths of years and months, the appointed times and the seasons, the lengthening and shortening of day and night, the positions of the two luminaries and their eclipses, the motion of the stars in direct motion and in retrogradation, their changing configurations, the ranks of their spheres, and all their other relations. Beyond that is what those who look closely and reflect steadily can reach through it: establishing the oneness of God and knowing the very nature of the Creator’s greatness, the breadth of His wisdom, the majesty of His power, and the subtlety of His workmanship.\footnote{The configurations of the stars are the nine configurations with the sun that chapter 49 explains (Nallino).}

He said, mighty is He who speaks: “In the creation of the heavens and the earth and the alternation of night and day there are indeed signs for those who have understanding.” And He said, blessed and exalted is He: “Blessed is He who set signs in the sky.” And He said, mighty and majestic: “He is the one who made the night and the day follow each other in turn.” And He said, glory be to Him: “He is the one who made the sun a radiance and the moon a light, and assigned it mansions so that you may know the number of the years and the reckoning.” And He said, exalted be His name: “The sun and the moon follow a reckoning.” There is \Ar{7}much more recounted in the book of God, mighty and majestic. It would take a long time to describe it, and there would be much to say in mentioning and citing it.\footnote{Qurʾān 3:190, 25:61, 25:62, 10:5 and 55:5. The signs (\emph{burūj}) of 25:61 are the word that al-Battānī uses for the signs of the zodiac throughout the book. In the third quotation the text prints “the night and the moon a light, in succession”, a slip that mixes this verse with the next quotation; the Qurʾān (25:62) has “the night and the day”, which Nallino translates and the translation follows.}

When I had studied this science at length and thought about it continually, I saw how the books written on the motions of the stars differed, and what flaws had crept into the procedures some of their authors had laid down in them and into the grounds on which they based them. I saw, too, what had accumulated in the motions of the stars over a long stretch of time when observations of them were compared with the ancient observations, how the inclination of the ecliptic to the equator was found to have narrowed, and what had changed as it changed: the various kinds of calculation, the lengths of the years, the times of the seasons, and the applications of the two luminaries, which are inferred from the time spans of eclipses and the times they occur. To correct all this and put it on a firm footing, I proceeded by the method of Ptolemy in the book known as the \emph{Almagest}, after close examination and long thought and consideration, following in his footsteps and keeping to what he laid down. For he had pursued the matter from every side and shown the reasons and causes that arise in it by geometrical and numerical proof, whose soundness cannot be denied and whose truth cannot be doubted. He therefore directed those who came after him to test and check, and said that over a long stretch of time his observations might be corrected, just as he himself had corrected Hipparchus and others like him, because of the high standing of the art and because it is a vast art of the heavens that can be grasped only by approximation.\footnote{“Was found to have narrowed” renders \emph{mā wujida … min al-taqārub}, literally “the drawing together that was found”: al-Battānī's observations gave a smaller obliquity of the ecliptic than the Greek value (chapter 4). Nallino stresses that the words do not show knowledge of a continuous decrease of the obliquity. For Ptolemy's remark see the Almagest, III 1 (in Heiberg's numbering; Nallino cites Halma's III, 2).}

I wrote a book on all this, in which I made plain what was obscure, opened what was shut, and explained what was puzzling in the roots of this science and what was exceptional in its branches. With it I made the path to guidance easier for anyone who takes it up and bases their work in the art of the stars on it. In it I corrected the motions of the stars and their positions on the belt of the ecliptic in keeping with what I found by observation and by the computation of both kinds of eclipse, along with all the other procedures that are needed, and I added to this other things that are needed. In it I arranged for the motions of the stars to be worked out from the tables for noon in the city of al-Raqqa on the day for which the calculation is made. It was there that the observations and tests were made to make all this precise, inshallah—exalted is He. And success is from God.
\UnitHead{Chapter 2}{02}{On dividing the circle of the sphere, multiplication, roots, and division}{\Ar{8}}{Chapter 2. On dividing the circle of the sphere, multiplication, roots, and division}

He said: The ancients divided the circle of the sphere into three hundred and sixty parts and gave more than one argument for doing so. One was that the number of these parts is close to the number of days in the year, which is complete when the sun, after passing a fixed point on the sphere, comes back to it. Another was that this number has a half, a third, a quarter, and other fractions that do not come out whole for many numbers. They set the sun at four points on the sphere, which give rise to two equinoxes and two solstices and divide the year into four distinct parts: spring, summer, autumn, and winter. They assigned each of these points to the season brought on by the sun’s passage through it.

Since everything with extent has a middle and two ends, each of these seasons divides into three parts, and so the circle of the sphere had to have twelve divisions. They found that the vernal point was the best of these points and the most fitting one to begin with, because from it the day begins to grow longer after the equinox and the sun is climbing into the northern half of its sphere, so the heat grows stronger. This season is moist by nature, tending toward heat, in keeping with the beginning of growth and the coming into being of things. So they began their reckoning of the sphere from that point.\footnote{Nallino notes the same account of the vernal point in Abū Maʿshar (d. 886), \emph{Introductorium} II 5, and, almost word for word, in Abraham bar Ḥiyya's \emph{Sphaera mundi} (1165), ch. 2.}

Then they found that there were twelve constellations adjoining these twelve divisions called signs. They named each sign after the constellation next to it, even though over a long span of time these constellations may move away from the positions of the signs named after them. So the first division of the sphere became Aries, then Taurus, then Gemini, then Cancer, then Leo, then Virgo, then Libra, then Scorpio, then Sagittarius, then Capricorn, then Aquarius, then Pisces.\footnote{The Arabic names are al-Ḥamal (the Ram), al-Thawr (the Bull), al-Jawzāʾ (Gemini), al-Saraṭān (the Crab), al-Asad (the Lion), al-Sunbula (the Ear of Grain), al-Mīzān (the Balance), al-ʿAqrab (the Scorpion), al-Qaws (the Bow), al-Jady (the Kid), al-Dalw (the Bucket) and al-Ḥūt (the Fish). The translation uses the Latin names by which the same signs are known in English.}

Each of these signs had to have thirty parts as its share of the three hundred and sixty parts of the circle of the sphere. These parts are also called degrees. Each degree is divided into sixty parts called minutes, and each minute is likewise divided into sixty parts called seconds. Each second is divided into sixty thirds. The division after that goes by the same rule, up to tenths and on into the distinct orders that follow.

Now multiplication means taking one of two numbers \Ar{9}as many times as there are units in the other. I mean multiplying units by units. As for multiplying fractions by units, you take the fractions as many times as there are units, or take the same proportion of the units as the fractions are of one. As for multiplying fractions by fractions, you take the same proportion of either of the two fractions, whichever you please, as the other is of one.

For when degrees are multiplied by degrees, the product is degrees; when they are multiplied by minutes, it is minutes; and when they are multiplied by seconds, it is seconds. So too when they are multiplied by thirds, fourths, and the orders that follow: the product is of the lower order, the one by which the degrees were multiplied. As for minutes and the other orders below degrees, when any of these orders is multiplied by itself, the product falls as far below that order as the order itself falls below degrees. For example, when minutes are multiplied by minutes, the product is seconds, and when they are multiplied by seconds, it is thirds. Likewise, multiplying them by thirds and fourths follows the same rule for stepping down. As for seconds, when they are multiplied by seconds, the product is fourths, and when they are multiplied by thirds, it is fifths. However far this goes beyond these orders, it runs the same course and follows the same rule.

Any number in one of these orders that comes from multiplication or addition, when divided by sixty—the limit it reaches and the number to which all the fractions are referred—gives a share that goes back into the order above it. When a number is made up of two or more of these orders and more has to be subtracted from one of them than it contains, one unit is broken off for it from the order above it and counted as sixty parts. These are then added to it, as much as is needed is subtracted from the sum, and what is left is counted with what remains in the higher order.

As for degrees, the sum that comes from adding the portions of the motions is reckoned in relation to revolutions. If the sum is more than one revolution or more than several revolutions—a revolution being three hundred and sixty parts—the revolutions are dropped and what remains is counted. If more has to be subtracted from the degrees than their number can cover, a revolution is added to that number, as much as is needed is subtracted from the sum, and what is left is counted.

So if you want to multiply an order of degrees or fractions by one of those orders and use this table to find what order your product falls into, take from one of the two lines AB the cell marked with the order you want to multiply by whichever order you please. Go straight from that cell until you are in line with the other order you chose. The order of fractions in the cell that lines up with it is the order into which the quantity you got by multiplying falls. Suppose, for example, that you want to multiply fourths by \Ar{10}thirds. From the row AB across the sheet, take either of the two orders you please; let it be thirds first. Go from there until you are in line with fourths in the column AB down the sheet, and you will find sevenths in the cell in line with it. That is the order the product falls into. Likewise, if you took fourths from the line AB and went out opposite the thirds in the other line AB, you would find sevenths there. Do the same with whatever orders you wish, inshallah.\footnote{The Arabic calls both lines of the table AB. The line that runs down the sheet is AD, as the end of this chapter names it.}
\begin{center}{\bfseries The orders of products}\footnote{The print reads from right to left; here the columns are set from left to right. The first row is the line AB across the width of the page, the first column the line AB along its length. The cell of the fourth row and second column is printed “\AR{ورابع}”, a misprint for “\AR{روابع}”, “fourths”.}\par\medskip{\footnotesize\setlength{\tabcolsep}{3pt}\adjustbox{max width=\linewidth}{\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|}\hline degrees & minutes & seconds & thirds & fourths & fifths & sixths & sevenths & eighths & ninths & tenths \\
\hline minutes & seconds & thirds & fourths & fifths & sixths & sevenths & eighths & ninths & tenths & elevenths \\
\hline seconds & thirds & fourths & fifths & sixths & sevenths & eighths & ninths & tenths & elevenths & twelfths \\
\hline thirds & fourths & fifths & sixths & sevenths & eighths & ninths & tenths & elevenths & twelfths & thirteenths \\
\hline fourths & fifths & sixths & sevenths & eighths & ninths & tenths & elevenths & twelfths & thirteenths & fourteenths \\
\hline fifths & sixths & sevenths & eighths & ninths & tenths & elevenths & twelfths & thirteenths & fourteenths & fifteenths \\
\hline sixths & sevenths & eighths & ninths & tenths & elevenths & twelfths & thirteenths & fourteenths & fifteenths & sixteenths \\
\hline sevenths & eighths & ninths & tenths & elevenths & twelfths & thirteenths & fourteenths & fifteenths & sixteenths & seventeenths \\
\hline eighths & ninths & tenths & elevenths & twelfths & thirteenths & fourteenths & fifteenths & sixteenths & seventeenths & eighteenths \\
\hline ninths & tenths & elevenths & twelfths & thirteenths & fourteenths & fifteenths & sixteenths & seventeenths & eighteenths & nineteenths \\
\hline tenths & elevenths & twelfths & thirteenths & fourteenths & fifteenths & sixteenths & seventeenths & eighteenths & nineteenths & twentieths \\\hline\end{tabular}}}\end{center}

As for the meaning of root, the root of any absolute number, whatever number it may be, is what gives that given number when multiplied by itself. But taking roots of these orders need not meet this condition \Ar{11}because, as we have also described, the results of multiplying some of these orders by others differ. Only the order of degrees is bound by it: the root of degrees is degrees too, since degrees multiplied by degrees give degrees. As for the fractions below degrees, in all the remaining orders, those in even orders, such as seconds, fourths, sixths, and the like, have their root in the higher order that has half their rank, as with seconds, whose root is minutes, and fourths, whose root is seconds. Those in odd orders, such as minutes, thirds, and the like, have no determinate root unless they are expanded into the order below them, so that they become even in order and come under this condition, as when minutes are expanded into seconds and thirds into fourths.\footnote{An absolute number (\emph{ʿadad muṭlaq}) is a number taken by itself, not counted in one of the sexagesimal orders.}\NoteComma \footnote{The print has “\AR{فتلرَمه}” (p. 11, line 7), a misprint for “\AR{فتلزَمه}”, “come under this condition”, which the corrigenda do not list.}

As for division, it means finding how many times the lesser number goes into the greater when the greater is counted by the lesser, and what part of the greater the lesser is when the lesser is the dividend. If we reverse what we did in multiplying and taking roots, keeping to that condition, and divide degrees by degrees, the share from the division is degrees. As for the other orders below degrees, if a lower order is divided by a higher one, whatever its rank and whether the two are next to each other or not, the share from the division is in the order that gives back the order of the dividend when multiplied by the order used as divisor. Take the division of seconds by minutes: when the seconds are divided, the share is minutes. Likewise, when sixths are divided by fourths, the share is seconds. But when a higher order is divided by a lower one, the way to do it is to expand the higher order into the lower one and then divide by it, so that the share is degrees. Take the division of minutes by sixths: when the minutes are expanded into sixths and then divided by those sixths, the share from that division is degrees, as we have described.

If you want to use the table mentioned above to find what you get by dividing lower orders of fractions by higher ones, look in the line AB or the line AD, whichever you please, for the order you want to divide by one of higher rank, whether they are next to each other or not. Go out in line with it until you come abreast of the higher order in the other line of the table. The order of fractions you reach is the one you get from the division. It is the one that gives back the order of the dividend if you multiply it by the higher order you divided by. Likewise, if you want \Ar{12}to divide a higher order by a lower one, expand the higher into the lower, look in one of the two lines for the order the expanded quantity now belongs to, and go out in line with it until you come abreast of the order you want to divide it by. You get degrees. Likewise, whenever you divide an order by the same order, you get degrees, inshallah—exalted is He. And success is from God.\footnote{“The table mentioned above”: the table is printed at the head of the next page.}
\begin{center}{\bfseries The orders of quotients}\footnote{The columns are set from left to right, as in the first table. The first row is the line AB, the first column the line AD. The cells of the second row and fourth column and of the fourth row and second column are printed “\AR{ثولنٍ}” and “\AR{توانٍ}”, misprints for “\AR{ثوانٍ}”, “seconds”.}\par\medskip{\footnotesize\setlength{\tabcolsep}{3pt}\adjustbox{max width=\linewidth}{\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|}\hline degrees & minutes & seconds & thirds & fourths & fifths & sixths & sevenths & eighths & ninths & tenths \\
\hline minutes & degrees & minutes & seconds & thirds & fourths & fifths & sixths & sevenths & eighths & ninths \\
\hline seconds & minutes & degrees & minutes & seconds & thirds & fourths & fifths & sixths & sevenths & eighths \\
\hline thirds & seconds & minutes & degrees & minutes & seconds & thirds & fourths & fifths & sixths & sevenths \\
\hline fourths & thirds & seconds & minutes & degrees & minutes & seconds & thirds & fourths & fifths & sixths \\
\hline fifths & fourths & thirds & seconds & minutes & degrees & minutes & seconds & thirds & fourths & fifths \\
\hline sixths & fifths & fourths & thirds & seconds & minutes & degrees & minutes & seconds & thirds & fourths \\
\hline sevenths & sixths & fifths & fourths & thirds & seconds & minutes & degrees & minutes & seconds & thirds \\
\hline eighths & sevenths & sixths & fifths & fourths & thirds & seconds & minutes & degrees & minutes & seconds \\
\hline ninths & eighths & sevenths & sixths & fifths & fourths & thirds & seconds & minutes & degrees & minutes \\
\hline tenths & ninths & eighths & sevenths & sixths & fifths & fourths & thirds & seconds & minutes & degrees \\\hline\end{tabular}}}\end{center}
\UnitHead{Chapter 3}{03}{On finding the lengths of the chords for the degrees of the circle, entering the halves of the chords of the doubled arcs in the tables, and all the work with them that follows from this}{\footnote{The translation follows Nallino's corrigenda in three places: “\AR{لتمام}” for “\AR{لنمام}” (p. 14, line 4), “\AR{وتر}” for “\AR{وثر}” (p. 14, line 18) and “\AR{حاجتنا}” for “\AR{جاجتنا}” (p. 15, line 19). It also reads “\AR{نحتاج}” for “\AR{نحناج}” (p. 15, line 11), “\AR{والوتر}” for “\AR{واوتر}” (p. 16, line 14), “\AR{يتلوه}” for “\AR{بتلوه}” and “\AR{فزدته}” for “\AR{فردته}” (p. 16, line 17) and “\AR{الوتر}” for “\AR{اوتر}” (p. 17, line 11), misprints that the corrigenda do not list.}\Ar{13}}{Chapter 3. On finding the lengths of the chords for the degrees of the circle, entering the halves of the chords of the doubled arcs in the tables, and all the work with them that follows from this}

He said: The ancients disagreed about the size of a circle’s diameter in relation to its circumference, but they did come close. Some said that the circumference of a circle is three times its diameter and a seventh of it. Others said that it is three times the diameter plus ten parts and a little more out of seventy-one. The value that the distinguished Ptolemy and the astronomers used lies between these two: three times the diameter, with a tenth of the diameter and a quarter of a sixth of one diameter. But we do not have to know the exact value to set out the chords, since arcs and chords have no known measure in terms of one another; that is known only from the chords of the arcs. It does us no harm here to assign the diameter whatever value we like. This is why Ptolemy set it at one hundred and twenty parts: the calculations come out easily with that choice, and we use it too in this book.\footnote{3 1/7 and 3 10/71 are the two bounds that Archimedes proved for this ratio in the \emph{Measurement of the Circle}. Ptolemy's value, 3 + 1/10 + 1/24 = 3 17/120, is 3;8,30 in sexagesimal fractions (\emph{Almagest} VI 7). The ratio that is known only from the chords is that of the chord of one arc to the chord of another (Nallino).}

It has been shown by proof that the chord of a sixth of any circle is equal to its radius. As for the size of a sixth of the circle of the sphere, it is clear that it is sixty degrees on the basis used in the calculation. That is on the scale on which the circle is three hundred and sixty degrees, while the chord of a sixth is also sixty parts on the scale on which the diameter is one hundred and twenty. If the chord of a sixth of the circle is multiplied by itself and the result is subtracted from the whole diameter multiplied by itself, the square root of what is left is the chord of a third of the circle. Likewise, for any arc of any circle whose chord is known, if the chord of that arc is multiplied by itself and the result is subtracted from the whole diameter multiplied by itself, the square root of what is left is the chord of the arc still needed to complete the semicircle. The chord of a quarter of the circle is the square root of twice what comes from multiplying its radius by itself. For the chord of a tenth of any circle, its radius is multiplied by itself, and a quarter of its diameter multiplied by itself is added to the result. Then the square root of the whole is taken, and a quarter of the diameter of the circle is subtracted from it. What is left is the chord of a tenth of \Ar{14}that circle. And the chord of a fifth of the circle comes from multiplying the chord of its tenth by itself, adding the radius multiplied by itself, and taking the square root of the sum. That is the fifth of that circle.\footnote{The Arabic says “the fifth”; what the calculation gives is the chord of a fifth of the circle.}

For any two arcs of a circle whose chords are known, the chord of the arc by which they differ is also known. Multiply the chord of each of the two arcs by the chord of what the other lacks of a semicircle. Then take the excess of one product over the other and divide it by the diameter. What you get is the chord of the arc by which the two arcs differ.

Whenever the chord of an arc of a circle is known, the chord of half that arc is known as well. Subtract from the whole diameter of the circle the chord of what is still needed to make up a semicircle with that arc. Then take half of what is left, multiply it by the whole diameter, and take the square root. What you get is the chord of half that arc.

If we join one of two arcs of a circle whose chords are known to the other and add them to make a single arc, the chord of that combined arc is also known. Multiply the chord of each arc by the chord of the other, and likewise multiply together the chords of what the two arcs lack of a semicircle. Then take the excess of one product over the other and divide it by the whole diameter. What you get is the chord of what is still needed to make up a semicircle with the combined arc. If that chord is multiplied by itself and the result is subtracted from the whole diameter multiplied by itself, the square root of what is left is the chord of the arc formed by adding the two arcs. Following this pattern and using the methods just described, all the remaining known chords in the semicircle can be found.

As for the chords that are not known by proof, such as the chord of one degree and those of its successive doubles, two, four, eight, and the like, they cannot be found by calculation on the basis of proof as those arcs and those chords can. But it is known by proof that the ratio of the chord of the smaller arc to its arc is greater than the ratio of the chord of the larger arc to its arc. Now the chord of one and a half degrees and the chord of half a degree and a quarter are known by proof. Two-thirds of the chord of one and a half degrees is equal to what comes from the chord of half a degree and a quarter when a third of it is added to it. There is no perceptible difference between them, and no harm comes of it in the calculation. So when the chord of three quarters is taken and a third of it added, the sum is the chord of one degree. Once the chord of one degree was known in this way, all the chords for the degrees of the semicircle became known as well.\footnote{This is Ptolemy's procedure for the chord of 1° (\emph{Almagest} I 10). By the inequality just stated, the chord of 1° lies between 2/3 of the chord of 1½° and 4/3 of the chord of ¾°, and these two bounds agree to the precision of the tables.}

Now what we need to know about the lengths of the arcs \Ar{15}that intersect the known arcs can be found only from the chords of twice the known arcs. Whenever a circle is divided by two lines crossing at its center at right angles, it is divided up into equal quarters about four angles. Each angle is bounded by ninety degrees of the circumference and by two lines that run from the center to the circumference, each as long as the radius. A straight line bounds both right angles under the two quarters taken together. It is the whole diameter, and it is obvious that it is twice either of the two lines that bound the single right angle under a single quarter. So the ratio of either line bounding the right angle to the diameter bounding the two right angles is the same as the ratio of a quarter of the circle to half of it. And so the diameter cuts the chords of the remaining arcs in the semicircle into two halves, and cuts the arcs along with them into halves on its two sides. The ratio of the chord of each of those arcs to the whole diameter is, then, the ratio of half that chord, which lies under half that arc, to the radius. This is half the chord of twice the arc on either side of the diameter, with half of the doubled arc in each of the two quarters. It is this that we mean and that we use in our various calculations, so that we do not have to double the arc in what we are trying to find. Ptolemy did that only to establish the proof.\footnote{The first sentence is obscure; Nallino, following Schiaparelli, takes it to mean that every computation that combines several arcs is made through the chords of the doubled arcs.}

As for us, we took half the chord of twice each arc in the quarter circle and entered it under the argument of that arc in the quarter. We made the arcs in the tables differ by half a degree, up to the full ninety degrees that bound the whole quarter. Thus half the chord of one degree fell under half a degree, half the chord of sixty under thirty degrees, half the chord of one hundred and twenty under sixty, and half the chord of one hundred and eighty degrees, which make up a semicircle whose chord is the whole diameter, under ninety, the number of degrees in the whole quarter. This last halved chord is the radius, and it measures sixty parts. It is to this that we reckon the ratios of all these halved chords mentioned and set down in this book. So that we need not repeat ourselves in what follows, let us make it clear that whenever we speak of chords in this book of ours, we mean only these halved chords, except when we single one out by name and call it a full chord. And for that we have very little need in most cases.\footnote{From here on the translation calls these halved chords “sines”, as Nallino does in his Latin; al-Battānī calls them “halved chords” (\emph{awtār munaṣṣafa}) or simply “chords”. Other Arabic authors call the sine \emph{jayb}. Since the radius is 60, al-Battānī's sine of an arc is 60 times its sine in modern terms. The full chords are needed in chapters 26, 50 and 54 (Nallino).}

So if you want to find from the tables any of these halved chords, for whatever degree you choose, look in the table of sines, in the column where the numbers differ by half a degree. Wherever you find the same number as the one you have, take the degrees, minutes, and seconds entered opposite it in the table of sines. What you get is the sine for the degrees you wanted. \Ar{16}If there are minutes with the degrees and they are more than thirty minutes or fewer than thirty minutes, take what stands opposite either the whole degrees or the degrees and halves, whichever lies closest below the degrees and minutes you have. Keep the value that comes out opposite it in the table of sines. Then subtract the number you found in the column from the number you have, and multiply the minutes left over by the excess between the sine you kept and the sine opposite the number that is half a degree greater. Divide what you get by thirty minutes, the step between the numbers in the two columns of arcs. Take the minutes and seconds that come out of the division and add them to the sine you kept if it is the smaller, or subtract them from it if it is the larger. What you get after adding or subtracting is the sine for the degrees and minutes you have.\footnote{The sines are given in degrees, minutes and seconds of a radius of 60 degrees.}

Or, if you like, find what share of thirty minutes the minutes you have left over amount to. If it is a half or a third or less than that or more, take the same share of the difference between the sines and follow the same course with it, adding or subtracting. What you get is the sine of the arc you wanted.

If you want to find the arcs from these sines, look for the sine in the table of sines. Wherever you find the same value or the nearest one below it, take what stands opposite it in the first of the two columns of numbers. That is the arc you want; keep it. Then subtract the sine you found in the tables from the sine you have. Multiply whatever you get by thirty minutes and divide the result by the excess of the following sine over the one you found. Add the minutes and seconds that come out to the arc you kept. What the arc now comes to is the arc of the sine you wanted. Or, if you like, see what share the minutes and seconds you have left over are of the excess of the following sine over the one you found. Take that same share of thirty minutes and add it to the arc you kept, as before. It comes to the same thing. This operation is called taking the arc of a sine.\footnote{“Taking the arc” is \emph{taqwīs}, Nallino's \emph{arcuatio}: finding the arc that belongs to a given chord or sine.}

If you want to find versed sines from arcs, look to see whether the number whose versed sine you want is less than ninety degrees. If it is, subtract it from ninety and find the sine of what is left by the rule given above. Subtract what you get from sixty degrees, which is the radius. What is left is the versed sine of that arc. If the number is greater than ninety, find how much it exceeds ninety and find the sine of that excess. Add the result to sixty degrees. What you get is the versed sine of the arc you wanted.\footnote{The versed sine is \emph{al-watar al-rājiʿ}, literally “the returning chord”. In modern terms the versed sine of an arc a is 60(1 − cos a); the two rules of the text are the cases a < 90° and a > 90°.}

\Ar{17}And if you want to find the arcs from these versed sines, look to see whether the versed sine in question is less than sixty degrees. If it is, subtract it from sixty and find the arc of what is left by the same rule. Subtract the value of the arc from ninety. What remains is the measure of the arc of the versed sine. If that versed sine is greater than sixty, take sixty away from it and find its arc. Add what you get to ninety degrees. The result is the measure of the arc of the versed sine.

You need no more than I have set down for you to find arcs and sines. For these halved chords it is enough to know the sines from one degree to ninety degrees, since the sines for what goes beyond ninety up to the full one hundred and eighty are the same as those for the first ninety in reverse order. Likewise, for full chords you need no more than the chords of a semicircle, that is, from one degree to one hundred and eighty, because the chords of the other half are the same as the chords of the first one hundred and eighty in reverse order.

As for finding full chords from arcs and arcs from these chords, if you want to find the full chord of any degree you choose, take half those degrees and find the halved chord of that half from the table. Whatever it comes to, double it, and you have the full chord for the degrees you wanted. And if you want to take the arcs of full chords from the tables as well, take half the chord in question and take its arc from the table in the way described above. Double the arc you get, and the result is the arc you wanted for that full chord.

Whenever one of these halved chords is multiplied by itself and the result is subtracted from the radius multiplied by itself, the square root of what is left is the sine of what that arc lacks of a quarter of the circle. And if the sine of any degree, chosen from these halved chords, is subtracted from the radius, what is left is multiplied by thirty parts, and the square root is taken, that root is the sine of half of what the arc lacks of a quarter of the circle, inshallah.\footnote{In modern terms, writing Sin a = 60 sin a for al-Battānī's sine of an arc a: Sin(90° − a) = √(60² − (Sin a)²), and Sin ½(90° − a) = √(30 (60 − Sin a)), because 60² sin² ½(90° − a) = 1800 (1 − cos(90° − a)) = 30 (60 − Sin a).}
\UnitHead{Chapter 4}{04}{On finding the measure of the inclination of the ecliptic to the equator, its divisions, and its directions and ranks in ascent and descent; this is the declination of the sun from the right sphere}{\ArRep{17}}{Chapter 4. On finding the measure of the inclination of the ecliptic to the equator, its divisions, and its directions and ranks in ascent and descent; this is the declination of the sun from the right sphere}

He said: The inclination of the ecliptic, marked out by the circuit on which the sun is seen, to the equator, along which the greatest sphere makes its circuit as it turns about the equator’s poles, is known only by observing the sun and tracking its passage through the two \Ar{18}solstitial points in the meridian circle. This is the circle of the middle of the sky, which passes through the two poles of the equator and the zenith point and cuts the horizon circle.

Hipparchus stated, and Ptolemy reported in his book, that the arc between the winter and summer solstitial points in the meridian circle measures forty-seven degrees and forty-two minutes, and that the inclination is half of that, twenty-three degrees and fifty-one minutes. We ourselves, in our own time, made observations many times with the long alidade and the brick whose construction and placement are described in the \emph{Almagest}, after making the graduations fine and setting up the instrument as accurately as we could. In the city of al-Raqqa we found that the sun’s nearest approach to the zenith point in the meridian circle was twelve degrees and twenty-six minutes, and that its farthest distance was fifty-nine degrees and thirty-six minutes. This made it clear to us that the true measure of the arc between the two solstitial points is forty-seven degrees and ten minutes, and that the inclination of the ecliptic to the equator is just half these degrees, twenty-three degrees and thirty-five minutes. This is the distance between the poles of the two circles, and it is the value we use in this book of ours: this one we saw for ourselves, and the first we have only by report.\footnote{Ptolemy (\emph{Almagest} I 12) found the arc between the solstices to be more than 47 2/3° and less than 47 3/4°, nearly the ratio of 11 to 83 parts of the meridian that he ascribes to Eratosthenes and says Hipparchus also used; his table of declinations (\emph{Almagest} I 15) uses an inclination of 23° 51′ 20″.}\NoteComma \footnote{The long alidade (\emph{al-ʿiḍāda al-ṭawīla}) is Ptolemy's parallactic instrument, the triquetrum (\emph{Almagest} V 12); the brick (\emph{al-libna}) is his plinth, a quadrant set up in the plane of the meridian (\emph{Almagest} I 12). Al-Battānī describes both in chapter 57 (Nallino).}

From this we learned that the distance of the city of al-Raqqa, where the observation was made, from the equator in the meridian circle is thirty-six degrees. That is the altitude of the north pole of the equator there above the horizon, and it is also how far the equator lies to the south of the zenith point.\footnote{The two observations give 36° 1′, as Delambre noted, since the equator lies midway between the two solstitial points: (12° 26′ + 59° 36′)/2 = 36° 1′. Nallino suggests that al-Battānī dropped the minute to keep his tables simple, 36° being also the latitude of Rhodes, for which Ptolemy computed several of his tables.}

So if you want to calculate this inclination and find the share of it for any degree you choose, up to the full ninety degrees that give the full inclination of 23° 35′, take the sine of one degree or two degrees or more, up to the full ninety degrees, from the beginning of Aries to the end of Gemini. Once you know the sine of the degrees you wanted, multiply it by the sine of the full inclination. Divide what you get by the radius, which is sixty, and take the arc of what comes out of the division. The measure of that arc is the declination of the degree you wanted from the equator in the meridian circle.\footnote{In modern terms, sin δ = sin λ · sin ε, where λ is the distance of the degree from the beginning of Aries, ε the inclination and δ the declination.}

If you want to enter this in the table degree by degree, find the declination of each degree you want up to ninety degrees and enter what belongs to each degree beneath it. When you have done this, you know the declination of all the degrees of the ecliptic. For the declinations beyond ninety up to the full one hundred and eighty are the same as those entered for the ninety, in reverse order. Beyond one hundred and eighty up to the full two hundred and seventy, the declinations are again the same as those for the ninety, in forward order, and beyond two hundred and seventy up to the full three hundred and sixty, they are the same as those for the ninety in reverse order. We have set this down in the table in steps of one degree and given the numbers \Ar{19}in it four columns. In the first column we entered the numbers of the ecliptic from one degree to ninety; in the second, what the numbers of the first column lack of one hundred and eighty; in the third, what the numbers of the first column come to when added to one hundred and eighty; and in the fourth, what the numbers of the first column lack of three hundred and sixty. That way, if the number falls in the first or second column, we know that the declination is toward the north from the equator, and if it falls in either of the remaining two columns, we know that it is toward the south.

If you want to find the declination of the sun or of another degree of the signs, count from the beginning of Aries to the degree of the sun or to whatever other degree you want to know the declination of. What you get is the argument of the declination. Look for that number in the four columns of numbers set out in the declination tables and take the degrees, minutes, and seconds entered opposite it. That is the declination of the degrees you wanted. If there are minutes with the degrees, take their share of the difference in the way I showed you for the differences between sines. See how much of sixty minutes, the step between the numbers, those minutes amount to, and take that share of the excess between the declination for the whole degrees and the declination for one degree more. Then look: if the declination for the degree you have is the smaller, add what you got to it; if it is the larger, subtract what you got from it. The declination you get after adding or subtracting is the declination from the equator for the degrees and minutes you wanted.\footnote{“The argument of the declination” is \emph{ḥiṣṣat al-mayl}, literally “the share of the declination”: the number with which the table is entered (Nallino's \emph{argumentum declinationis}).}

If the argument is from 0 to 90, the declination is increasing and the sun is on its ascent in the north. If it is from 90 to 180, the declination is decreasing and the sun is descending from the north. If it is from 180 to 270, the declination is increasing and the sun is descending toward the south. If it is from 270 to 360, the declination is decreasing and the sun is ascending in the south. In general, if the argument of the declination is from 0 to 180, the declination is northward, and whenever it is from 180 to 360, the declination is southward. With this calculation you know the declination of the sun, its direction, and its ascent and descent.\footnote{The text writes these numbers in abjad numerals, with the letters of the alphabet, and 0 with the zero sign of the codex.}

They divided declination into six ranks of ascent and descent, and made each fifteen degrees of the sun’s motion in each of these quarters a rank of ascent and descent, up to the full ninety degrees that complete the six ranks. When the sun is in the first fifteen degrees of one of the quarters, they say it is in the first rank, and when it is in the second fifteen degrees, they say it is in the second rank, and so on up to the sixth rank.\footnote{Theon of Alexandria describes the same ranks (Greek \emph{bathmoi}) of 15° as a usage of the astrologers; al-Battānī gives a table of them at the end of his table of the declination of the sun (Nallino).}
\UnitHead{Chapter 5}{05}{On finding the ascensions of the signs in the right sphere}{\footnote{The translation reads “\AR{تلك}”, “that”, for the misprint “\AR{نلك}” (p. 20, line 14), which the corrigenda do not list.}\Ar{20}}{Chapter 5. On finding the ascensions of the signs in the right sphere}

He said: If you want to know how many of the three hundred and sixty times of the equator rise with given degrees of the ecliptic, those are the ascensions of the signs at the line of equality. This is the place that has no latitude, and it is along it that the equator makes its circuit. So night and day are always equal there, on every day of the year. The passage of the signs through the middle of the sky in each locality is equal in measure to their rising on this line, and by that same measure they also pass through the middle of the sky there. That is why they are called the ascensions of the signs in the right sphere. Each group of three signs rises in the right sphere with ninety of the times of the equator.\footnote{A time (\emph{zamān}) is a degree of the equator, the measure of the daily turning of the sphere. The three signs are those of a quarter of the ecliptic that begins at an equinoctial or a solstitial point.}

So if you want to calculate the ascensions for any degree of the signs you choose in the right sphere, take the full inclination, which is 23° 35′, and find its sine, which is the sine of the full inclination. Then subtract the full inclination from ninety and find the sine of what is left, which is the sine of the complement of the full inclination. Then count from the beginning of Aries to the degree you want and find the declination of that degree. Whatever it comes to, find its sine, which is the sine of the declination of the degree. Then subtract the declination of the degree from ninety and find the sine of what is left, which is the sine of the complement of the declination of the degree. Then multiply the sine of the declination of the degree by the sine of the complement of the full inclination and divide what you get by the sine of the full inclination. Multiply what comes out by the radius, which is sixty, and divide the result by the sine of the complement of the declination of the degree. Take the arc of what comes out. The measure of that arc is how much rises on the equator from the beginning of Aries to the degree you wanted.\footnote{In modern terms, sin α = tan δ · cot ε, where α is the ascension of the degree in the right sphere, δ its declination and ε the inclination.}

If you calculated for thirty degrees, that gives the ascensions of the whole sign of Aries. If you calculated for sixty, it gives the ascensions of Aries and Taurus together. Take the ascensions of Aries away from that, and the ascensions of Taurus are left. Then subtract the ascensions of Aries and Taurus together from ninety; what is left gives the ascensions of Gemini. Once you know the ascensions of Aries, those of Virgo, Pisces, and Libra are the same; those of Leo, Aquarius, and Scorpio are the same as the ascensions of Taurus; and those of Sagittarius, Capricorn, and Cancer are the same as the ascensions of Gemini.

By this rule you work out the ascensions degree by degree and enter them \Ar{21}in the tables. Start at the beginning of Capricorn so that from there you can find the ascensions of the signs in the middle of the sky for each locality, and so that the number that tells you which degrees culminate and which rise in each locality is one and the same number. We will show how to tabulate the ascensions when we speak of the ascensions of the signs in the climes, so that we need not say the same thing twice.\footnote{Counted from the beginning of Capricorn, the ascension in the right sphere of the culminating degree is equal to the ascension at the locality of the rising degree, counted from the beginning of Aries; one number therefore gives both (Schiaparelli, in Nallino's commentary). Al-Battānī's table of ascensions in the right sphere is counted in this way. The ascensions in the climes are the subject of chapter 13.}
\UnitHead{Chapter 6}{06}{On the properties of the lines parallel to one another and to the equator, the places on the inhabited earth whose longitude and latitude are known, and what goes with that}{\footnote{The translation reads “\AR{الشمس}”, “the sun”, for “\AR{اشمس}” (p. 23, line 18) and “\AR{تنتهي}” for “\AR{ننتهي}” (p. 24, line 22), misprints that the corrigenda do not list. It follows the emendanda printed in Part II in reading “\AR{الأندلس}” for “\AR{الأنذلس}” (p. 26, line 18) and “\AR{اوقيانس}” for “\AR{ارقيانس}” (p. 28, line 12).}\ArRep{21}}{Chapter 6. On the properties of the lines parallel to one another and to the equator, the places on the inhabited earth whose longitude and latitude are known, and what goes with that}

He said: We should begin by speaking of the equator, then of the other circles that lie away from it toward the north, and of the places on the earth that lie directly under these circles.

So we say that the line on the earth below the equator is the line called the line of equality. It has no latitude, and the equator makes its circuit along it and above it from east to west. Day and night there are always equal, on every day of the year, as we said at the outset. It is only when the sun passes over this line that day and night come into balance and are equal to the senses throughout the earth. The sun then lies at the point common to the ecliptic and the equator, for that is where the two circles cross: the point at the head of [Aries and the head of] Libra. Only then, at noon, does the sun stand over the heads of those who live on this line, and no one standing there at that time has a shadow. When the sun’s course is in the northern half of the ecliptic, the shadows of people standing there at noon slant south; when its course is in the southern half of the ecliptic, the shadows at noon then slant north. This line, and this line alone, marks the southern limit of the whole inhabited quarter. All the stars rise and set there, too, because the two poles of the sphere lie on the horizon circle itself, and the sphere turns there like a water-wheel, that is, like a wheel for drawing water.\footnote{The words in brackets are supplied by Nallino; the codex lacks them.}\NoteComma \footnote{The print has “\AR{السَّنْويّ}”, “annual”, which gives no sense here; Nallino's emendanda, printed in Part II, read perhaps “\AR{السّانويّ}”, from \emph{sāniya}, the wheel that lifts water from a well. The sphere of the equator turns like a wheel standing upright, with its axis lying in the horizon.}

It is not known for certain that this line on the earth is \Ar{22}inhabited, for we have seen no one said to have reached it in our own time, nor did Ptolemy mention it in his book. But people who understand these things know that the climate on this line is temperate. The sun does not move excessively far from it, nor does it stay directly overhead for long, since it passes swiftly through its declination there. That is why both summer and winter are mild on this line. Something like what we have described can indeed be seen in places near it, such as the localities of Ṣanʿāʾ and Aden and other localities in Yemen that lie close to it.\footnote{\emph{Almagest} II 6 (Nallino).}

As for the other lines that lie away from this line toward the north, they are the lines parallel to one another and to the line just mentioned. On any one of them, none of the stars within the circle whose center is the north pole of the equator, drawn with the pole’s altitude above the horizon at that line as its radius, sets there at all. Of the stars outside this circle, those close to it can be seen twice in the night, once at the beginning of the night and again at its end, and are out of sight in between. Those among the stars that pass through the zenith are the ones that cut off, on the circle through the two poles of the equator, an arc from the star to the equator equal to the distance from the line to the equator. The stars that are always hidden are those within the circle whose center is the south pole of the equator, drawn with the distance by which the pole is below the horizon as its radius. All the other stars, outside what we have described, rise and set.

So if one of the stars within the circle whose center is the north pole of the equator, drawn with the pole’s altitude above the horizon as its radius, is observed, its altitude is taken when it is highest. That is when it crosses the meridian above the pole, between the zenith and the pole. Then one waits until it reaches the meridian below the pole, between the pole and the horizon, where it is lowest, and takes its altitude there. Once the excess of one altitude over the other is known, adding half of it to the smaller altitude gives the altitude of the north pole above the horizon there. Likewise, if the two altitudes are added together and half their sum is taken, that too gives the altitude of the pole, which is the north latitude of that place.

On every one of these lines whose distance from the equator is less than the inclination, the sun passes through the zenith twice a year. This can be found from the table of declinations, as can the degrees of the ecliptic in which it happens, I mean the degree the sun occupies on that day. For when it is at the beginning of Aries or Libra, its passage \Ar{23}at noon is through the zenith on the line of equality, as we have already said, and this happens there only once a year. When it is to the north of these two points, it meets the zenith of those who live directly under its path in declination. That is, the altitude of the pole there is equal to the declination of the degree the sun occupies that day, when the declination is to the north. And we know that the distance of the equator from the zenith is equal to the declination. People standing there at noon on that day have no shadow. Once the sun has gone past them, the shadows of people standing at noon fall to the south until it comes back to them and stands over their heads a second time. Again, people standing there then have no shadow, until the sun moves past them and their shadows slant north.\footnote{Once a year at each of the two points (Nallino); Plato of Tivoli has “twice”, perhaps a conjecture of his own, since the codex has “once”.}

As for the remaining lines whose distance from the equator is greater than the inclination, the sun never reaches the zenith of their inhabitants, nor do the shadows of people standing there slant south at noon. Night and day differ more and more in how long or short they are, up to the line whose distance from the equator is sixty-six degrees and twenty-five minutes, the amount left when the whole inclination is subtracted from ninety. On this line alone, when the sun reaches the summer solstitial point, called the head of Cancer, the excess of the day is twelve hours. So the day and night together make a single day that is all daylight. Night lasts just as long when the sun reaches the winter solstitial point, called the head of Capricorn. This line, and this line alone, is the first of the lines on which the shadows of people standing slant toward every point of the horizon, for noon is not defined beyond this line to the north. And on this line alone the ecliptic is the horizon itself when the point of the vernal equinox rises from it. For the head of Cancer rises at the north point, and at the same time the point at the head of Aries is on the eastern horizon, rising at the rising point of the equinox. So when the sun passes through the summer solstitial point, it does not set for a day and a night, but makes its way around the horizon at varying distances from it until it returns to the north point. That day has no night at all.

He said: As for the remaining lines that lie away from this line toward the north, on each of them the shadows of people standing go all the way around to every point of the horizon. The length of the day on each of these lines can be found from the table of declinations. For if the declinations of the degrees the sun reaches \Ar{24}on these lines, away from the solstitial point, are subtracted from ninety, what remains is the distance of the line parallel to the equator from the equator, I mean the altitude of the pole on that line. The degrees the sun crosses on either side of the solstitial point are either always visible or always hidden. So on some of these lines the day lasts a month, or two months, or three, or less or more, and the night at the opposite time lasts just as long. This goes on up to the line whose distance from the equator is all the degrees of a quadrant, the one where the altitude of the pole is ninety degrees. There the day lasts close to six months, and for that long the shadow of anyone standing there goes all the way around to every point of the horizon. For there the northern half of the ecliptic, from the beginning of Aries to the end of Virgo, is never hidden below the earth, nor is the other, southern half ever visible above the earth. The whole year is therefore a single day, half daylight and half night. Only there is the north pole overhead at the zenith, and the equator is in a place always visible and always hidden, for it lies exactly where the horizon does there. And it is obvious that the sphere turns there like a millstone. Between the line of equality and this line the circuits vary between those like a water-wheel and those like a millstone. They tilt as the place inclines away from the line of equality, according to how near or far it is from each of the two lines. God knows best.\footnote{Al-Farghānī makes the same comparison with the millstone at the end of his chapter 7, and Dante took it from him into the \emph{Convivio} (Schiaparelli, in Nallino's note).}

We will give an example of some lengths of day on some of these lines, to serve as a guide. We will take the line whose distance from the equator is sixty-nine degrees and forty-four minutes, which is the altitude of the pole as seen from that line. If we subtract this from ninety, twenty degrees and sixteen minutes remain. We find that the sun reaches this many degrees of north declination when it is thirty degrees from the summer solstitial point on either side. From the time it is at the beginning of Gemini, it stays visible above the earth, circling the horizon, until it reaches the beginning of the sign of Leo. So it does not set at all on this line as long as it is in those sixty degrees straddling the solstitial point. The day lasts, and the shadow of anyone standing there goes all the way around to every point of the horizon, until the sun crosses the degrees just mentioned, which takes close to two months. When its distance from the winter solstitial point falls anywhere between the two degrees opposite those two, it does not appear above the earth. That is from the time it reaches the beginning of Sagittarius until it reaches the beginning of Aquarius. So the night lasts close to two months as well.

As for the line whose distance from the \Ar{25}equator is 78° 28′, the sun does not set below the earth when it reaches a north declination equal to the amount by which these degrees fall short of ninety, nor does it appear above the earth when it reaches the same amount of south declination. The amount we have described is 11° 32′. We find that the sun reaches that much declination when its motion takes it to the beginning of Taurus and to the beginning of Virgo. At these two places it is sixty degrees from the summer solstitial point on either side, so the day and the turning of the shadows around those standing there last close to four months. Likewise, it is hidden below the earth when its motion takes it from the beginning of Scorpio to the beginning of Pisces, so the length of the night is the same as well.\footnote{The Arabic writes 78° 28′ and 11° 32′ in abjad numerals; Nallino's Latin prints 78° 23′ in the first place, a misprint. Ptolemy (\emph{Almagest} II 6) puts these two parallels at 69 1/2° and 78 1/3°, because his inclination is larger (Nallino).}

As for the known places on the earth and the inhabited localities in longitude and latitude, we have shown, by the argument that Ptolemy gave and that others among the ancients agreed with, that the earth is round, that its center is in the middle of the sphere and the air surrounds it on every side, and that it is as small as a point in comparison with the ecliptic.\footnote{The rest of the chapter was edited and translated into French by Reinaud (1848); much of it recurs, nearly word for word, in al-Masʿūdī, Ibn Rusta and Qudāma (Nallino).}

As for its inhabited land, they took its limits from the inhabited islands called the Eternal Islands in the western Sea of Oceanus, which are six inhabited islands, to the farthest inhabited land of China, and found the span to be twelve hours. From that they knew that when the sun sets at the farthest inhabited land of China, it is just beginning to rise over the first of the inhabited islands mentioned in the western Sea of Oceanus, and when it sets in these islands, it is just beginning to rise at the farthest inhabited land of China. That is half the earth’s circle, the extent in longitude found for the inhabited land. Its measure in miles is thirteen thousand five hundred miles, in the miles they used to measure the earth. Then they looked at the latitude and found that the inhabited land extends from the site of the line of equality northward as far as the island of Thule in Britain, where the longest day lasts twenty hours.\footnote{The codex has “the empty islands” (\emph{al-khāliyāt}); Nallino reads “the Eternal Islands” (\emph{al-khālidāt}), as Plato of Tivoli and the Arabic geographers have it. They are the Fortunate Islands of the Greek geographers, the Canaries.}\NoteComma \footnote{13,500 miles for 180° make 75 miles to the degree, a value that reached the Arabs through Syriac writers from Ptolemy (Nallino).}

They said that the line of equality on the earth, on its course from east to west, is cut between India and al-Ḥabash by an island there on the south side of the equator. The island lies crosswise there and marks the boundary between north and south. The line that crosses this line from north to south does so halfway between these islands we have said are in the Sea of Oceanus and the farthest inhabited land of China. This is the dome of the earth known from what we have described, and its site is where the two lines cross. The extent in latitude from the line of equality to the island of Thule is close to sixty degrees, which is a sixth of the earth’s circle. If you multiply \Ar{26}this sixth, the measure of the latitude, by the half that is the measure of the longitude, the inhabited land that is known to the north comes to half a sixth of the earth, which is one part out of twelve.\footnote{\emph{Al-Ḥabash} is Ethiopia; European books long called it Abyssinia, after this same word. Here, as in the Greek geographers, it is the whole south of Africa (Nallino).}\NoteComma \footnote{The dome of the earth (\emph{qubbat al-arḍ}) goes back to the Indian prime meridian through Ujjain and Laṅkā, misplaced by the Arabs on an island on the equator; it is the “Arin” of the medieval Latin astronomers (Nallino).}\NoteComma \footnote{The computation is wrong twice over (Schiaparelli, in Nallino's commentary). The area of a zone of the sphere is not the product of its extent in latitude and its extent in longitude. And even on that rule, 60° is a third of the 180° from pole to pole, which would give 1/6, not 1/12. In fact the half of the zone between the equator and latitude 60° is (sin 60°)/4 ≈ 0.2165 of the sphere.}

They took the measure of the Sea of India and said that its length, reckoned from west to east, from the farthest part of al-Ḥabash to the farthest part of India, is eight thousand miles. It is two thousand seven hundred miles wide, and extends one thousand nine hundred miles south of the island where night and day are equal. It has a gulf in the land of al-Ḥabash that extends toward al-Barbar and is called the Berber Gulf. It is five hundred miles long, and its passage is a hundred miles wide. Another gulf branches off toward the land of Ayla. This is the Sea of al-Qulzum, one thousand four hundred miles long. Its passage, which is called the Green Sea, is two hundred miles wide, and its width at its origin is seven hundred miles. Another gulf branches off toward the land of Fārs and is called the Persian Gulf. This is the Sea of Basra, one thousand four hundred miles long. It is five hundred miles wide at its origin, and its passage is a hundred and fifty miles wide. Between these two gulfs, I mean the Gulf of Ayla and the Gulf of Fārs, lie the lands of the Hejaz and Yemen, and it is one thousand five hundred miles from one gulf to the other. Yet another gulf branches off from the sea at its far end, toward the farthest part of the land of India. It is called the Green Gulf and is one thousand five hundred miles long.\footnote{The measures of the seas go back, through a Syriac source also used by Jacob of Edessa, to Ptolemy's map: at 75 miles to the degree they agree with it (Nallino). Al-Barbar is the country of Berbera, on the coast of Somalia. The Sea of al-Qulzum is the Red Sea: al-Qulzum is the Greek Clysma, near Suez, and Ayla is the present al-ʿAqaba. Nallino takes the Green Gulf to be Ptolemy's Prasōdēs Sea, the “leek-green sea” (\emph{Geography} VII 2, 1).}

In this whole sea, I mean the Sea of India and China, there are one thousand three hundred and seventy islands, inhabited and otherwise. Among these is an island at its far end, by the land of China, called Taprobane. It is Sarandīb, three thousand miles around, opposite India on the east. It has great mountains and many rivers, from which come rubies, red and the color of the sky. Around it are fifty-nine inhabited islands with many towns and villages.\footnote{Taprobane and Sarandīb are names of Sri Lanka. The word translated “rubies” is \emph{yāqūt}, which is corundum, red in the ruby and blue in the sapphire.}\NoteComma \footnote{Jacob of Edessa, Ibn Rusta and al-Kharaqī give 19 islands, the number that Ptolemy lists around Taprobane (\emph{Geography} VII 4, 11–13); Nallino concludes that al-Battānī's source had 19, written in letters (\AR{يط}), which he read as 59 (\AR{نط}).}

As for the western Sea of Oceanus, which is called the Encircling Sea, only its reaches to the west and north are known, from the farthest part of the land of al-Ḥabash to Britain. It is a sea that ships do not sail on, and the six islands in it opposite the land of al-Ḥabash are the inhabited islands, also called the Fortunate Islands. There is another island opposite al-Andalus, called Ghadīra, by the strait. This strait runs out of the sea, and at the point where it runs out it is seven miles wide. It lies between al-Andalus and Tangier, is called Sabṭā, and leads into the Sea of the Romans. In the ocean, to the north, there are also the islands of Britain, twelve islands. Beyond that the sea draws away from the inhabited land, and no one knows what it is like or what is in it.\footnote{Ghadīra is Cadiz, and Sabṭā is Ceuta; the strait is the Strait of Gibraltar. The Sea of the Romans (\emph{al-Rūm}, the Byzantines) is the Mediterranean.}

As for the Sea of the Romans and Egypt, it runs from the strait that comes out of the western Sea of Oceanus, by the island called \Ar{27}Ghadīra opposite al-Andalus, to Tyre and Sidon in the east. It is five thousand miles long, and its width is six hundred miles in one place, seven hundred miles in another, and eight hundred miles in another. One gulf branches off toward the north near Rome, is five hundred miles long, and is called Adrias. Another gulf branches off toward the land of Narbonne and is two hundred miles long. In this whole sea there are a hundred and sixty-two inhabited islands, five of them large. One is the island of Cyrnus, two hundred miles around; Sardinia is three hundred miles around, Cyprus three hundred and fifty miles around, Sicily five hundred miles around, and Crete three hundred miles around.\footnote{Adrias is the Adriatic. Cyrnus (\emph{Qurnus}, the Greek Kyrnos) is Corsica.}

The Sea of Pontus extends from Lādhiqa to Constantinople the Great. It is one thousand and sixty miles long and three hundred miles wide. The river called Tanais enters it, flowing from the north out of the lake called Maeotis. This is a large sea even though it is called a lake. It is three hundred miles long from east to west and a hundred miles wide. At Constantinople a strait bursts out of Pontus, flows like a river, and empties into the Sea of Egypt. It is about three miles wide at Constantinople, and Constantinople stands on it.\footnote{The Pontus is the Black Sea, the Tanais the Don and the Maeotis the Sea of Azov; the strait is the Bosporus. Lādhiqa, also written Lāziqa, is a city or region of the Caucasus (Nallino). For the length of the Pontus Nallino prefers 1300 miles, the figure of Jacob of Edessa, Ibn Rusta and others.}

The Sea of Jurjān, which is the Sea of the Gate, is eight hundred miles long from west to east and six hundred miles wide. There are two islands in it opposite Jurjān that were inhabited in times past. These are the inhabited places in the known part of the earth’s sea, and God knows best about that.\footnote{The Caspian Sea; the Gate (\emph{al-Bāb}) is Derbent. For its length Nallino prefers 1800 miles, the figure of Ibn Rusta and Jacob of Edessa.}

The earth has been divided into three parts. The first extends from the Green Sea on the north side, from the strait that runs out of Pontus into the greater sea, and from the stretch between Lake Maeotis and Pontus. So the boundaries of this region are the western sea, which is Oceanus, on the west and north; the Sea of Egypt and the Romans on the south; and Tanais and Lake Maeotis on the east. This land is thus like an island, and they called it Europe.\footnote{The Green Sea is here the Atlantic, as often in Arabic authors, and the greater sea the Mediterranean, the “Great Sea” of Orosius (Nallino, after Reinaud).}

The second part lies to the south, from the Sea of Egypt to the Sea of al-Ḥabash. The boundaries of this region are the Green Sea on the west, the Sea of Egypt and the Romans on the north, al-ʿArīsh on the east, and the Sea of al-Ḥabash on the south. This part is called Libya.

The third part is all the rest of the inhabited land on earth, to its farthest limit. Its boundaries are Tanais, the river, the strait, al-ʿArīsh, and Ayla on the west; the Sea of Yemen and India on the south; and the farthest inhabited land of China to the east and China itself on the east. This part is called Greater Asia. These \Ar{28}three parts thus take in the climes, the districts, and all the inhabited localities.\footnote{The river is the strait at Constantinople that flows like a river; the strait is here the Sea of the Romans, which reaches Tyre and Sidon (Nallino).}

As for the part we do not know to be inhabited or desolate, it is eleven parts out of twelve. As for the part containing the known inhabited land, starting from the site of the line of equality, it has seas and deserts. If someone asks whether there are plants, animals, and inhabited land in these eleven parts, the answer will come from analogy and judgment. The inhabited land of the earth on our side goes no farther than the limit and divisions we have mentioned. As for what lies beyond that, no one has brought us word of it. But by analogy, judgment and conjecture point to something no one with knowledge would deny: the sun, the moon, and the stars run their courses here, and from their motion and their nearness and distance come summer and winter, plants, animals, inhabited land, and what everyone knows. If the sun rises over every place on the rest of the earth’s circle, and the stars are as they are here, then there may be plants, animals, seas, and mountains there as there are here, and it ought to be so. The share of a single degree in the miles mentioned is close to sixty-five miles, about two days’ journey. God knows best.\footnote{The 13,500 miles of the half circumference give 75 miles to the degree. Nallino takes 65 for a slip for 75: the Arabic words for sixty and seventy are easily confused when their dots are left out. Plato of Tivoli has 85.}

As for the longitude and latitude of the cities as set out in the \emph{Book of the Image of the Earth}, for their positions in longitude, which is the distance between west and east, they started at the inhabited islands in the western Sea of Oceanus and went eastward. They followed what they found about how much earlier the times of lunar eclipses in particular were in some localities than in others. From this they knew that noon in any locality precedes noon in another locality to its west by as many times of the equator as lie between the times of the eclipse in the two localities. Some of this they reckoned approximately from reports by people who travel the roads.\footnote{The \emph{Book of the Image of the Earth} (\emph{Kitāb ṣūrat al-arḍ}) is not al-Khwārizmī's book of that title: Nallino shows that its author used both Ptolemy's \emph{Geography} and al-Khwārizmī's book, and suggests that it was the Arabic recension of the \emph{Geography} made by Thābit ibn Qurra. Plato of Tivoli's Latin adds “which is called Geography”.}

As for the latitudes of the cities, they took these from measurements of the sun at noon in the localities. They found how far it was from the point of the zenith, or how close to it, in the way we explained earlier in this book. That told them how far each locality was from the line of equality, which is the distance between south and north. Under each city they wrote, approximately, its distance from the Eternal Islands in longitude and from the line of equality in latitude. We have set this down in the form in which we found it in the well-known \emph{Book of the Image of the Earth}. We have also listed separately the central positions of the known localities and districts, as Ptolemy did. There are ninety-four localities. Flaws in the longitudes and latitudes can be found in that book, and we will return to what we need of this later in this book of ours.\footnote{Nallino could not find such a list in Ptolemy: the \emph{Geography} gives no coordinates for the middles of its provinces.}
\UnitHead{Chapter 7}{07}{On finding the winter and summer risings and settings on the horizon circles of localities from the excess of the longest day or from the altitude of the pole, when one of the two is known}{\Ar{29}}{Chapter 7. On finding the winter and summer risings and settings on the horizon circles of localities from the excess of the longest day or from the altitude of the pole, when one of the two is known}

He said: If you want to find the measures of the arcs of the horizon circle that lie between the equator and the ecliptic at the horizon in any locality, that is, the azimuth of the rising and setting points of whichever degree of the ecliptic you choose, take the given excess of the longest day and find how many degrees it comes to by multiplying each hour of it by fifteen degrees. Take half of what you get and add it to ninety. This gives half the arc of the longest day. Then take the whole inclination, which is the declination of the point at the beginning of Cancer, and subtract it from ninety. Find the sine of what remains, which is the sine of the complement of the declination of Cancer. Multiply it by the sine of half the arc of the longest day, divide what you get by the radius, and find the corresponding arc. Subtract that arc from ninety. What remains is the distance on the horizon circle from the equator to the rising and setting points of the beginning of Cancer, to the north of the equator.\footnote{The azimuth of a rising (\emph{samt al-maṭlaʿ}) is measured on the horizon from the point where the equator rises; in modern terms it is the amplitude of the rising. The excess of the longest day is its excess over 12 hours. In modern terms the rule is cos A = cos δ · sin H, where A is the amplitude, δ the declination and H half the arc of the day.}

Likewise, if you work with half the arc of the shortest day, which is the day of the beginning of Capricorn, the measure is the same, and the rising and setting points of Capricorn, as we know, are on the south side of the equator. It is obvious that the azimuth of the head of Cancer to the north is the same as that of the head of Capricorn to the south. These are the summer and winter risings and settings. Those to the north are called summer risings and settings, and those to the south are called winter risings and settings.

If you want to find the azimuth of the rising and setting points of a point on the ecliptic other than these two, take the declination of any degree you like and subtract it from ninety. Find the sine of what remains. Then find half the arc of the day for that degree, or assume it to be as much as you like, and take its sine. Multiply it by the sine of the complement of the declination of the degree. Divide what you get by the radius and find the corresponding arc. Subtract the arc you get from ninety. What remains is the azimuth of the rising and setting points of that degree on the horizon circle. If the declination is north, the azimuth is to the north of the equator; if it is south, it is to the \Ar{30}south.\footnote{“Half” is supplied by Nallino; the codex and Plato of Tivoli have “the arc of the day”.}

If the latitude of the locality is given and you want to find from it the azimuth of the rising and setting points of any degree you choose, subtract the latitude of the locality from ninety. What remains is the altitude of the beginning of Aries there. Find its sine. Then take the declination of the degree you want and find its sine. Multiply it by the radius and divide what you get by the sine of the altitude of the beginning of Aries. Find the corresponding arc. The arc gives the distance of the rising point of that degree from the rising point of the beginning of Aries, and of its setting point from the setting point of the beginning of Aries, on the horizon circle in the direction of the declination. That is the azimuth, inshallah.\footnote{In modern terms, sin A = sin δ / cos φ, where φ is the latitude; 90° − φ is the altitude of the beginning of Aries when it culminates.}
\UnitHead{Chapter 8}{08}{On finding the altitude of the pole from the excess of the longest day}{\ArRep{30}}{Chapter 8. On finding the altitude of the pole from the excess of the longest day}

He said: If you want to find the altitude of the north pole of the equator above the horizon, which is the latitude of the locality, from the excess of the longest day over the equinoctial day or from the shortfall of the shortest day, take half the excess of the longest day, the day of the first degree of Cancer. Add what it comes to in degrees to ninety. What you get is half the arc of the longest day. If you like, subtract that half from ninety instead. What remains is half the arc of the shortest day. Whichever of the two you work with, it comes to the same thing. Then subtract the whole inclination from ninety and find the sine of what remains. That is the sine of the complement of the whole inclination. Multiply the sine of half the arc of the day by the sine of the complement of the whole inclination. Divide what you get by the radius and find the corresponding arc. This arc is the distance from the rising point of the beginning of Cancer to the north point. Subtract it from 90. What remains is the distance from the rising point of the head of Cancer to the point of equinoctial rising. We explained that in the preceding chapter. Then multiply the sine of half the excess of the longest day by the sine of the distance from the rising point of the beginning of Cancer to the north point. Divide what you get by the sine of the distance from the rising point of the beginning of Cancer to the rising point of the beginning of Aries. Multiply what comes out by the radius, divide the product by the sine of half the arc of the longest day, and find the corresponding arc. The arc you get is the altitude of the pole where the excess of the longest day is the given amount you worked with.\footnote{The equinoctial day (\emph{al-nahār al-muʿtadil}) is the day of 12 hours. In modern terms the rule is sin φ = sin e · cos A / (sin A · sin H), where φ is the latitude, e half the excess of the longest day, H = 90° + e half the arc of the longest day, and A the amplitude of the rising of the beginning of Cancer. The rule is exact, since sin e = tan φ · tan ε, sin A = sin ε / cos φ and cos A = cos ε · sin H.}\NoteComma \footnote{Here the codex writes 90 in Indian figures, “\AR{٩٠}” (Nallino: “so the codex itself”); elsewhere the text writes numbers in words or in abjad letters.}
\UnitHead{Chapter 9}{09}{On finding the excess of the longest day and the smaller excesses of the day from the altitude of the pole}{\Ar{31}}{Chapter 9. On finding the excess of the longest day and the smaller excesses of the day from the altitude of the pole}

He said: If you want to find the excess of the longest day over the equinoctial day and the shortfall of the shortest day from it, given the altitude of the pole, take the latitude of the locality and find its sine. Then subtract the latitude of the locality from ninety and find the sine of what remains, which is the sine of the complement of the latitude of the locality. Then find the sine of the full inclination and the sine of what remains to bring the full inclination to ninety. Multiply the sine of the latitude of the locality by the sine of the full inclination, divide the result by the sine of the complement of the full inclination, multiply what you get by the radius, and divide the result by the sine of the complement of the latitude of the locality. Take the arc of what comes out. The arc you get is half the excess of the longest day. Half the shortfall of the shortest day is the same. So double it, and what you get is the whole excess of the longest day and the whole shortfall of the shortest day. Every fifteen degrees of this make one equal hour. Add the hours you get to the twelve hours that make up the length of the equinoctial day, and the result is the number of hours of the longest day. Subtract that excess from twelve, and what remains is the number of hours of the shortest day.\footnote{In modern terms, sin e = tan φ · tan ε, where e is half the excess of the longest day, φ the latitude and ε the inclination.}

If you want to find the excess of the day for a degree of the ecliptic other than these two, take the declination of whatever degree of the signs you want and use it in place of the full inclination. What you get at the end of the calculation by that method is the difference of the day at that degree. If the declination of the degree is north, it is the excess of the day; if it is south, it is the shortfall at that degree.
\UnitHead{Chapter 10}{10}{On finding the altitude and the shadow, either from the other, by calculation or from the table}{\ArRep{31}}{Chapter 10. On finding the altitude and the shadow, either from the other, by calculation or from the table}

He said: If you want to find the shadow from the altitude, find the sine of the altitude and the sine of what remains to bring the altitude to ninety. Then assign the gnomon as many parts as you like, multiply the sine of the complement of the altitude by the number of parts of the gnomon, and \Ar{32}divide the result by the sine of the altitude. What comes out is how far the shadow spreads and stretches along the surface of the earth, on the scale on which the gnomon has that many parts. The calculators have taken the length of the gnomon to be twelve parts, and that is what we have used to work out the lengths of the shadows in this book. But it can be divided into fewer parts or more, as the calculator wishes, because the parts of the shadow are reckoned only in relation to the parts of the gnomon. So we say that the shadow is so many parts long on the scale on which the gnomon is set at so many parts.\footnote{In modern terms the horizontal shadow is g · cot h, where g is the gnomon and h the altitude, and the vertical shadow, described below, is g · tan h.}

If you want to find the altitude from the horizontal shadow we mentioned, multiply the whole of it by itself and add to the result the parts of the gnomon multiplied by themselves. On the basis we have set for the calculation, this last product is one hundred and forty-four when the gnomon has twelve parts. Take the square root of the sum. What you get is the hypotenuse of the shadow triangle; keep it. Then multiply the parts of the gnomon by the radius. This always comes to seven hundred and twenty on the basis we have laid down. Divide this seven hundred and twenty by the hypotenuse of the shadow triangle you kept, and take the arc of the result. The arc you get is the altitude. If you want to calculate it another way, multiply the shadow by the radius, divide the result by the hypotenuse of the shadow triangle, and take the arc of what you get. This arc is the distance of the sun’s degree or any other degree from the zenith point along the circle of altitude. Subtract it from ninety, and what remains is the altitude.\footnote{“The whole” (\emph{al-kull}) is the whole length of the shadow; Nallino translates “the square of the shadow”. The hypotenuse of the shadow triangle is literally “the diameter of the triangle of the shadow” (\emph{quṭr muthallathat al-ẓill}): the line from the tip of the gnomon to the tip of the shadow.}

As for the erect shadow, I mean the vertical shadow, it is the reverse of the horizontal shadow: it is longest at noon and shortest at sunrise. If you want to find this shadow from the altitude, multiply the sine of the altitude by the number of parts of the gnomon and divide the result by the sine of what remains to bring the altitude to ninety. What you get is the length of the shadow in parts of the gnomon.

If you want to find the altitude from this vertical shadow, multiply the shadow by itself and add to it what you get by multiplying the parts of the gnomon by themselves. Take the square root of the sum, which is the hypotenuse of the shadow triangle. If you like, multiply the parts of the gnomon by the radius, divide the result by the hypotenuse of the shadow triangle, and take the arc of what you get. The result is the distance between the sun’s degree and the zenith point along the circle of altitude. Subtract it from ninety, and what remains is the altitude. Or, if you like, multiply the shadow by the radius, divide by the hypotenuse of the shadow triangle, and take the arc of the result. The arc you get is the altitude.

If you want to find each of the two shadows from the altitude using the table, and it is the horizontal shadow you want, look among the altitude entries in the table of altitude and shadow for the same altitude as you have. Take the entry opposite it in the shadow table. That is the length of the shadow at that altitude. If you want to \Ar{33}find the altitude from this shadow, look in the table of shadow digits for a shadow equal to the one you want. Wherever you find its equal, take the degrees of altitude entered opposite it in the altitude column. That is the altitude for that shadow.\footnote{The digit (\emph{iṣbaʿ}, literally “finger”) is a twelfth of the gnomon.}

If there are minutes with the degrees of altitude or with the shadow digits, find the value by interpolation as I set out for you in the chapter on declination. That is, if there are minutes with the altitude, see what fraction they are of sixty. Take that same fraction of the excess between the shadow at the whole degrees and the shadow at one degree more, and always subtract it from the full number of shadow digits, since the shadow at any greater altitude is less than the shadow at a lesser one. What remains is the shadow at that altitude. If there are minutes with the shadow whose altitude you want to find, look at the shadow you find in the table and subtract it from the shadow you have. Find what fraction the remainder is of the excess between that shadow and the shadow for one degree less of altitude, and take the same fraction of the sixty minutes by which successive altitude entries differ. Subtract the minutes you get from the altitude you found opposite the shadow you took from the table, the one nearest to the shadow you had among those less than it. What remains is the altitude.

If you want to find the erect shadow, which is the vertical shadow, from the altitude using the table given, subtract the altitude from ninety and take the shadow opposite what remains, interpolating according to that rule. What you get is the vertical shadow. If you want to find the altitude from this shadow, look in the table for a shadow equal to the one you want, and take the entry opposite it in the altitude column by interpolation. Subtract the result from ninety, and what remains is the altitude. Now the shadow is entered in this table on the basis that the gnomon measures twelve parts, so every shadow you work out with it is on the basis that the gnomon measures twelve digits.\footnote{The vertical shadow of an altitude is the horizontal shadow of its complement: g · tan h = g · cot(90° − h).}
\UnitHead{Chapter 11}{11}{On finding the azimuth of the altitude and the shadow on the horizon circle for any locality you want, at all times}{\ArRep{33}}{Chapter 11. On finding the azimuth of the altitude and the shadow on the horizon circle for any locality you want, at all times}

He said: If you want to find the azimuth of the altitude and the shadow for every degree of all the signs in any locality you want, take the declination of that degree and find its sine and the direction of the declination. Then subtract that declination from ninety and find the sine of what remains, which is the sine of the complement of the declination of the degree. Then find the sine of the latitude of the locality and the sine of what remains to bring the latitude of the locality to ninety. Then take \Ar{34}the altitude for any time of day you want and find its sine and the sine of what remains to bring the altitude to ninety. Multiply the sine of the declination of the degree by the radius and divide the result by the sine of the complement of the latitude of the locality. What you get is the sine of the amplitude of rising. Keep it and note its direction, which is the direction of the declination. Then multiply the sine of the altitude by the sine of the latitude of the locality and divide the result by the sine of the complement of the latitude of the locality. What you get is the sine of the difference of the horizon, which is always south. If the sine of the amplitude of rising and the sine of the difference of the horizon are in the same direction, add them. If they differ, subtract the lesser from the greater and note the direction of what remains. Multiply the result of the addition or subtraction by the radius, divide it by the sine of the complement of the altitude, and take the arc of what comes out. The result is the azimuth of the altitude.\footnote{In modern terms, sin Z = (sin δ / cos φ − sin h · tan φ) / cos h, where Z is the azimuth counted from the east or west point, positive towards the north, δ the declination, φ the latitude and h the altitude. sin δ / cos φ is the sine of the amplitude of the rising, and sin h · tan φ, always southern, is what al-Battānī calls the sine of the difference of the horizon.}

It is also the azimuth of the shadow at that time for the degree for which you made the calculation. If the degree is then between the ascendant and the middle of the sky, that azimuth is measured on the horizon circle from the rising point of the beginnings of Aries and Libra toward the direction you found.\footnote{The codex gives only the case of the eastern half of the sky. Plato of Tivoli's Latin shows that words are missing after “direction”; Nallino restores them in Arabic in his apparatus, and his translation includes them: “[the direction] in which you found the two sines, or the greater of them if they differ; and if the degree is between the middle of the sky and the setting point, this azimuth is counted from the setting point of the beginning of Aries and of Libra on the horizon circle, towards that direction”.}

You can also find the azimuth by another method, from the angles used to find parallax. We will explain those angles later in this book.
\UnitHead{Chapter 12}{12}{On finding the meridian line, which is the direction of south}{\ArRep{34}}{Chapter 12. On finding the meridian line, which is the direction of south}

He said: If you want to find the direction of south, which is the meridian line, in any locality you want and at any time of year you like, and you do not know the position of the sun, go to a place with an open horizon, a smooth face, and a level surface that does not slope. Draw a circle there of whatever size you like, and fix at the center of the circle a thin rod with a sharp tip, straight and without a bend. The best length for it is a quarter of the diameter of the circle. Measure from four sides of the circle to the tip of the rod to make sure it stands upright at the center. Then observe the shadow early in the day, when it is stretched out. It keeps growing shorter until it reaches the circumference of the circle and is about to enter. Put a point where it is on the \Ar{35}circumference of the circle to mark the tip of the shadow. Then give the shadow time until noon has passed and the shadow starts to lengthen. When it reaches the circumference of the circle and is about to go out, put a second point on the circumference of the circle where the tip falls, to serve as [a mark for the tip of the shadow].\footnote{The words in brackets at the end are Nallino's conjecture.}

Then divide the arc between the two points in half and mark a point halfway along the arc. Draw a straight line from this point through the center of the circle to the other side of the circumference, and extend it as far as you like. To do this, set the edge of the ruler against the point halfway along the arc and against the center, and draw a line through both the point and the center to the circumference on the other side. This line will always be the meridian line. Whenever the shadow of the rod at the center falls on this line, it is noon, whether the shadow is long or short. This line is the direction between south and north. Then quarter the circle with another line through the center of the circle at right angles to the first. The two lines divide the circle into equal quarters, and this last line is the direction between east and west. Then mark the directions of the horizon at the ends of the lines, I mean east, west, north, and south.\footnote{The word for “half”, in “halfway along the arc”, is lacking in the codex and supplied by Nallino.}

The nearer the sun is to a solstitial point, whichever of the two it is, the more accurate the observation, because the sun moves slowly in declination between the two observations, I mean the two observations of the shadow. It is known that the time of noon cannot in fact be fixed exactly because of the speed with which the sun passes in declination in the meridian circle. But the time of noon can be found, or the time nearest to it. Here is an illustration of the circle just mentioned, inshallah, exalted be He.\footnote{“In declination”, in the second sentence, is Nallino's conjecture (his emendanda, printed in Part II).}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.64pt] (124.10pt,116.26pt) circle[radius=95.09pt];
\draw[line width=1.32pt] (123.51pt,211.34pt) -- (124.82pt,21.18pt);
\draw[line width=1.32pt] (29.01pt,115.99pt) -- (219.18pt,116.70pt);
\draw[line width=1.32pt] (57.30pt,48.59pt) -- (191.91pt,49.61pt);
\draw[line width=1.31pt] (124.16pt,116.74pt) -- (57.89pt,48.01pt);
\draw[line width=1.40pt] (124.17pt,115.73pt) -- (192.00pt,49.70pt);
\node[inner sep=0pt] at (121.62pt,227.04pt) {\normalsize D};
\node[inner sep=0pt, rotate=-45.0] at (99.93pt,141.09pt) {\scriptsize indicating rod};
\node[inner sep=0pt] at (129.06pt,121.80pt) {\normalsize H};
\node[inner sep=0pt] at (248.64pt,111.18pt) {\scriptsize west};
\node[inner sep=0pt] at (227.16pt,115.32pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (23.58pt,113.34pt) {\normalsize Z};
\node[inner sep=0pt] at (0.00pt,111.48pt) {\scriptsize east};
\node[inner sep=0pt, rotate=-45.0] at (168.36pt,86.58pt) {\scriptsize decreasing shadow};
\node[inner sep=0pt, rotate=45.0] at (80.76pt,85.80pt) {\scriptsize increasing shadow};
\node[inner sep=0pt] at (195.30pt,43.98pt) {\normalsize A};
\node[inner sep=0pt] at (128.94pt,44.16pt) {\normalsize W};
\node[inner sep=0pt] at (48.72pt,44.46pt) {\normalsize B};
\node[inner sep=0pt] at (127.56pt,0.00pt) {\normalsize G};\end{tikzpicture}\footnote{As in the print, the south (D) is at the top, so that the east (Z) is on the left and the west (Ṭ) on the right. The letters of the figures are transliterated: \AR{ا} A, \AR{ب} B, \AR{ج} G, \AR{د} D, \AR{ه} H, \AR{و} W, \AR{ز} Z, \AR{ح} Ḥ, \AR{ط} Ṭ, \AR{ك} K, \AR{ل} L, \AR{م} M.}\end{center}

He said: Draw a circle with center H and fix the indicating rod at point H. Mark the place of the tip of the shadow before noon with point A, and the place of its tip after noon with mark B. Divide arc AB in half at mark G and draw a line from G to mark D. Line GHD is the meridian line. \Ar{36}Point D is the direction of south, and point G the direction of north. Then divide arc GAD in half at point Ṭ and draw a line through points Ṭ and H extending to point Z. Point Z is then the direction of east and point Ṭ the direction of west. Whenever the shadow of the indicating rod falls on line HG, it is always noon.\footnote{The indicating rod (\emph{al-ʿamūd al-mūrī}, “the rod that shows”) is the rod set up at the center.}

But if you know the position of the sun, find the azimuth of whatever altitude you choose at some time of day, and watch for the altitude you have chosen. When the altitude matches it, make a mark on the circumference of the circle where the shadow falls, midway across the width of the shadow of the indicating rod. Then divide the quarter of the circle in which this point lies into ninety parts. From that point count off the amount of the azimuth of the altitude, in the direction opposite that azimuth. The division you land on is the east or west point, according to the time you used for the altitude, whether before noon or after. Draw a line from that mark through the center of the circle, and quarter the circle with another line that passes through the center at right angles to it. This last line then gives you the meridian line, and the line before it gives you the east–west line.

Likewise, if the horizon is visible from this circle at sunrise or sunset, you can find the east or west point from the azimuth of the rising or setting of the sun’s degree on the horizon circle, which we have drawn as ABGD.

If you want to find the line between east and west another way and then use it to find the line between north and south, you can do it by finding the altitude whose azimuth has no inclination away from the equinoctial rising points or the equinoctial setting point. This is possible only when the sun is in the northern signs, which are just those from the beginning of Aries to the end of Virgo. To find this altitude, find the position of the sun on the ecliptic on the day you want and its altitude at noon on the day you are working with. Then find the sine of this altitude and the sine of what remains to bring it to 90. Then find the azimuth of the rising point or setting point of the sun from its position on the ecliptic at the noon you are working with. The azimuth is always north, under the condition we set. Then take the sine of this azimuth and multiply it by the sine of the altitude. Divide the result by the sine of the azimuth and the sine of the complement of the altitude added together, and take the arc of what you get. The arc you get is the altitude whose azimuth has no inclination. When you know this altitude, observe the sun until its altitude equals that altitude. Mark a point on the circumference of the circle halfway across the shadow of the indicating rod. This will be the east or west point \Ar{37}according to the time at which you measure, that is, the equinoctial east or west point. Use this point to quarter the circle with two lines crossing at the center at right angles, and from them you will know the directions of the horizon.\footnote{The altitude whose azimuth has no inclination is the altitude of the sun when it stands due east or due west; al-Battānī uses it again for the sundial in chapter 56 (Nallino). In modern terms the rule is sin h = sin A · sin H / (sin A + cos H), where A is the amplitude of the rising and H the altitude at noon; it is exact, and equal to sin δ / sin φ.}

Let us give an example of this and set it in the fourth clime, where the altitude of the pole is 36° 22′. Let us take the sun’s position to be at the beginning of Cancer. The sun’s altitude at noon is then 77° 13′, and its altitude at midnight from the northern horizon is 30° 03′. It is known that this equals the altitude of the opposite degree above the earth on the line of the middle of the sky, namely 30° 03′. We can also find this another way, by a different method: we double the altitude of the beginning of Aries in the clime mentioned and subtract from the result the altitude of the beginning of Cancer at the middle of the sky. It is obvious that the altitude of the beginning of Aries at the middle of the sky in this clime is 53° 38′, and twice that is 107° 16′. When 77° 13′ is subtracted from that, what is left for the sun’s altitude at the middle of the sky beneath the earth is 30° 03′. We show that the azimuth of the beginning of Cancer at rising in this clime is 30° 00′ to the north of the rising point of Aries.\footnote{For 30° 0′ the codex has 30° 3′; Nallino reads 30° 0′ with Plato of Tivoli, the value used at the end of the chapter, where the sine of this azimuth is taken as 30 parts.}

Since it is as we have described, let us draw a circle for the middle of the sky with ABL on it, with center H and diameter LB. Let diameter LB be half the horizon, and let point A be the position of the zenith. Join point A to point H, so that arc BA is the quarter of the circle between the zenith and the horizon. Point H is the position of the rising point of the beginning of Aries, and point G is the position of the rising point of the beginning of Cancer. For HB is the southern half of the horizon, line HL is the line of the northern half of the horizon, and line HA is the line of the quarter of the circle that passes through the zenith point and the rising point of the beginning of Aries. Mark point Z at the point of the beginning of Cancer on the circle of the middle of the sky. Arc BZ is the sun’s altitude at noon, and arc ZA is its distance from the zenith, which is what completes the altitude to a quarter of the circle. Mark point Ṭ at the sun’s midnight altitude, so that arc ṬL is the arc of the midnight altitude beneath the earth. Draw line ṬZ, which passes through point G, where the beginning of Cancer rises. The point common to line ṬZ and line HA is the position that, when the sun rises to it, brings the sun onto the azimuth of H, where the beginning of Aries rises. That is why the sun then has no inclination from the azimuth of the equinoctial rising points, since the line from the zenith passes through the position of the sun and through point H on the horizon. Mark the position of the sun on line HA with M.\footnote{The figure is the meridian circle, with the horizon, the vertical through the east point and the day circle of the sun seen edge on as the straight lines LB, HA and ṬZ. Here and below Nallino corrects several letters of the figure where the codex has others; the translation follows his text.}

It is obvious in this figure that line HG is the line of the azimuth of the \Ar{38}rising point of the beginning of Cancer, and it is the sine of the azimuth. Also draw from point Z a perpendicular to line HB, parallel to line HA. This is perpendicular ZK, the sine of the altitude at noon. So line KH remains as the sine of arc ZA, which is the complement of the altitude. We want to find line HM, which is the sine of the altitude whose azimuth has no inclination, since line HM equals perpendicular DḤ, which is seen to be the sine of arc BD, the measure of the altitude we are looking for, when circle ABL passes through the zenith and the point of the beginning of Cancer. Now the sides of the right triangle ZKG are known, and it is similar to the lesser triangle MHG, since angle MHG equals angle ZKH, angle GMH equals angle KZG, and angle KGZ is common to both triangles. So the ratio of line ZK to line KG is the same as that of line MH to line HG. Also, the ratio of line HG to line GK is as the ratio of HM to KZ, and it is also the ratio of line GM to line GZ. So if we take of line KZ the part given by the ratio of [line GM to line GZ], we are left with the ratio of line HM to line KZ. It is the same if we take from line KZ in the proportion of line GH to line GK: we get the ratio of HM to KZ.\footnote{The print names the small triangle “\AR{م ه ح}”, MHḤ; the angles that follow show that it is MHG, as in Nallino's translation. The words in brackets are Nallino's; the codex has “the line KG to the ratio of the line GM”.}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.42pt] (122.20pt,109.83pt) circle[radius=109.83pt];
\draw[line width=1.20pt] (121.18pt,219.65pt) -- (123.05pt,0.01pt);
\draw[line width=1.32pt] (12.37pt,109.23pt) -- (232.02pt,110.87pt);
\draw[line width=1.31pt] (69.36pt,206.11pt) -- (219.21pt,58.35pt);
\draw[line width=1.32pt] (69.31pt,206.08pt) -- (69.36pt,109.65pt);
\draw[line width=1.20pt] (21.68pt,154.07pt) -- (121.74pt,154.65pt);
\draw[line width=1.44pt] (21.50pt,153.67pt) -- (22.10pt,109.30pt);
\node[inner sep=0pt] at (123.60pt,236.26pt) {\normalsize A};
\node[inner sep=0pt] at (62.76pt,210.94pt) {\normalsize Z};
\node[inner sep=0pt] at (127.38pt,157.84pt) {\normalsize M};
\node[inner sep=0pt] at (16.26pt,155.14pt) {\normalsize D};
\node[inner sep=0pt] at (242.16pt,114.10pt) {\normalsize L};
\node[inner sep=0pt] at (161.88pt,102.16pt) {\normalsize G};
\node[inner sep=0pt] at (117.06pt,104.62pt) {\normalsize H};
\node[inner sep=0pt] at (68.82pt,101.68pt) {\normalsize K};
\node[inner sep=0pt] at (22.56pt,100.78pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (0.00pt,107.56pt) {\normalsize B};
\node[inner sep=0pt] at (225.60pt,58.06pt) {\normalsize Ṭ};\end{tikzpicture}\end{center}

Here is how to calculate it. Multiply line HG, which has been shown to be 30 parts, by line KZ, which is 58;31 and is the sine of arc BZ. This comes to one thousand seven hundred and fifty-five parts and half a part. Line KH, which is the sine of the complement of the altitude, is 13;17, so lines HG and HK taken together are 43;17, which is the whole of line KG. When we divide that product by line KG, we get 40;33, which is the length of the line HM we were looking for. Line DḤ is the same, so arc DB is forty-two degrees and thirty-two minutes, which is the altitude whose azimuth has no inclination. That is what we wanted to show, inshallah.\footnote{“And five”, in 1755, is supplied by Nallino; the codex has 1750. The quotient 1755;30 / 43;17 is 40;33,29 (Nallino).}\NoteComma \footnote{At latitude 36° 22′ the sine of the amplitude of the beginning of Cancer, HG, is 29;49 parts, not 30, and the rule then gives 42° 26′, the exact altitude of the sun on the prime vertical (sin h = sin δ / sin φ). The 42° 32′ of the text comes from taking HG as 30.}
\UnitHead{Chapter 13}{13}{On finding the ascensions of the signs in every locality in two ways, by calculation and by the table, and the further calculations that use them, inshallah}{\Ar{39}}{Chapter 13. On finding the ascensions of the signs in every locality in two ways, by calculation and by the table, and the further calculations that use them, inshallah}

He said: As for the ascensions of the signs at the equator, we mentioned them earlier and said that the signs pass through the middle of the sky there and through the horizon in the same number of equatorial times. In every locality they pass through the middle of the sky in that same number. But away from that place, in all the localities that lie to the north of it, their ascensions differ from one horizon to another. For when a locality has latitude, I mean when it lies away from the equator, the ascensions of the signs there vary. They exceed or fall short of their ascensions at the middle of the sky, which are their ascensions in the right sphere. For every sign that rises in a locality with more times of the equator than in the right sphere, the counterpart of that sign rises in that locality with fewer times than in the right sphere, by the amount of that excess. And the setting of every sign in each locality takes as much as the rising of its counterpart there.\footnote{The counterpart (\emph{naẓīr}) of a sign or a degree is the sign or degree opposite to it on the ecliptic.}

If you want to know how much of the equator rises with given degrees of the ecliptic in any locality you want, take the ascensions in the right sphere from the beginning of Aries to the degree you want on the ecliptic. Find the sine of that amount, multiply it by the sine of half the excess of the longest day in that locality, divide the result by the radius, and take the arc of what you get. The arc is the share of the difference of the day in a quarter of the circle that belongs to the interval from the first degree of Aries to that degree. Keep it. If you want to find it another way, multiply the sine of the latitude of the locality by the sine of the declination of the degree and divide the result by the sine of what remains to bring the latitude of the locality to ninety. Multiply what you get by the radius, divide it by the sine of what remains to bring the declination of the degree to ninety, and take the arc of the result. The arc is the difference of the day in a quarter of the circle of the sphere. Once you know this share by whichever of the two methods you like, look at the declination. If the declination of the degree is north, subtract the share you got from the times of the ascensions between the beginning of Aries and that degree in the right sphere. If the declination of the degree is south, add the share to those ascensions. What the ascensions come to after the addition or subtraction is the ascensions from the beginning of Aries to that degree in \Ar{40}that locality.\footnote{In modern terms the share is the ascensional difference Δ: sin Δ = sin α · sin e = tan φ · tan δ, where α is the ascension in the right sphere, e half the excess of the longest day, φ the latitude and δ the declination. The ascension at the locality is α − Δ for a northern declination and α + Δ for a southern one.}

Know that the ascensions of Pisces are the same as those of Aries, those of Virgo the same as those of Libra, those of Aquarius the same as those of Taurus, those of Capricorn the same as those of Gemini, those of Sagittarius the same as those of Cancer, and those of Leo the same as those of Scorpio. So to find the ascensions it is enough to know the shares from the beginning of Aries to the beginning of Cancer, that is, from one degree to ninety degrees.

If you want to tabulate the ascensions degree by degree or at larger intervals, find the share of the difference of the day for one degree, and the shares for two degrees, three, and four, up to the full ninety that exhaust the difference for the whole quarter of the circle. When you have done that, take the ascensions of the first degree of Aries in the right sphere and put them down in two places. Then subtract the share for the degree from one and add it to the other. With the subtraction you have the ascensions of the first degree of Aries, and with the addition you have the ascensions of the first degree of Libra. Add this last amount to one hundred and eighty, and the result is the ascensions from the beginning of Aries to the first degree of Libra. Subtract the same amount from one hundred and eighty, and what remains is the ascensions from the beginning of Aries to twenty-nine degrees of Virgo. Also subtract the ascensions of the degree of Aries from three hundred and sixty, and what remains is the ascensions from the beginning of Aries to twenty-nine degrees of Pisces. Do the same with the shares for two degrees, three, and four, up to the full ninety, until you have it divided up for the whole sphere at whatever intervals between the parts you want, inshallah.\footnote{“Subtract the same amount from one hundred and eighty”: the codex has “from 360”; Nallino corrects it.}

We have entered the ascensions of the signs for the city of al-Raqqa in full at intervals of one degree, and for the other climes at intervals of ten degrees, because so little variation occurs between the ascensions over an interval of this size. In the ascensions entered in the tables we have set the intervals for the excess of the day at a quarter of an equal hour, so that they are more accurate for the ascension calculations that are needed, and more exact than the ascensions worked out at intervals of half an hour.

If you want to find the ascensions of any degree from the table, look in the common column of numbers for the same number of degrees as those whose ascensions you want, in whatever sign you choose. Use the table of ascensions of the signs in the specified clime or the ascensions of the right sphere, whichever you want. Read off the times of the ascensions entered opposite it in the table for the sign to which that number belongs. If you are working with the ascensions of the climes, these are the ascensions from the beginning of Aries to that degree. If you are working with the ascensions of the right sphere, these are the ascensions from the beginning of Capricorn to that degree. If there are minutes with the degrees and the interval between the numbers is one degree, find what fraction those minutes are of sixty. Take that fraction of the excess \Ar{41}between those ascensions and the ascensions that follow them by one degree, and add what you get to the ascensions you found opposite the whole degrees. The result is the ascensions for the degree and minute you wanted. If the interval between the numbers is ten degrees, look at the degrees and minutes you have over and above what you find in the table and see what fraction they are of the ten degrees. Take that fraction of the excesses of the ascensions in the table, I mean between the ascensions you found and those for a number ten degrees greater. Add what you get to the ascensions under the tens, and the result is the ascensions for that degree.

If you want to find the degrees of the signs from the ascensions—this is called taking the arc of the ascensions and converting them to degrees of equality, which are the degrees of the signs—look for a number equal to the number of times of the ascensions you have in the table of ascensions of the right sphere or of the clime, whichever you want. Wherever you find an equal number or the nearest one less than it, take the degrees of the signs entered opposite it in the common column of numbers. What you get is the degree you want in the sign where you found the number of times. Then reduce the times you have by that entry and look at what remains. If the interval between the numbers is one degree, multiply the remainder by sixty minutes; if the interval is ten degrees, multiply it by six hundred minutes. Divide the result by the interval in ascensions between that entry and the one that follows it. Add the degrees and minutes you get after the division to the degrees you got at first. What you then have is how much of that sign rises or culminates, whichever you calculated for. Or, if you like, see what fraction the excess left with you is of the interval between ascensions, take that same fraction of the interval between numbers, and add the result to the degrees you had found.\footnote{Degrees of equality (\emph{daraj al-sawāʾ}) are degrees of the ecliptic, as against the times of the equator that rise or culminate with them; the Alfonsine Tables call them “equal degrees” (Nallino).}

If you want to find the arc of the day and the arc of the night from the table, that is, how much of the equator rises from sunrise to sunset or from sunset to sunrise the next day, find the degree in which the sun is on the day you want. Take the times of the ascensions entered opposite it in the specified clime, the one whose latitude is equal to that of the city or closer to it than the latitude of any other clime. Subtract it from the ascensions entered opposite the degree that is opposite the sun’s degree in that clime. What remains is the arc of the day. If the ascensions of the sun’s degree are greater than the ascensions of the opposite degree, which is the counterpart of the sun’s degree, add a revolution to the ascensions of the counterpart of the sun’s degree. Then subtract from the sum \Ar{42}the ascensions of the sun’s degree, and the remainder is the arc of the day. Once you know the arc of the day, subtract it from a revolution; the remainder is the arc of the night.

If you want the arc of the day another way, take the times of the ascensions opposite the sun’s degree in the clime, and also the times of the ascensions opposite the sun’s degree in the right sphere. Whatever these last come to, subtract ninety from them so that what remains is reckoned from the beginning of Aries. When you have done that, take the excess between those ascensions and the ascensions you found for the climes. Then see: if the times of the ascensions of the climes are greater, subtract that excess from ninety; if they are less, add that excess to ninety. What ninety comes to after the addition or subtraction is half the arc of the day. Double it for the whole arc of the day. Know that this excess between the ascensions is the share of the sun’s degree in the difference, I mean the difference of the day. Once you know it, look at the sun’s degree. If it is in the northern signs, add that share to ninety; if it is in the southern signs, subtract it from ninety. What comes out is half the arc of the day. That is the part of the equator that passes from sunrise until the sun culminates at noon. Twice that is the whole arc of the day. It comes to the same thing in the two calculations.

If you want to know the number of equal hours of the day and of the night, divide the arc of the day or the arc of the night by fifteen. What you get is the number of hours of whichever one you calculated for. Once you know the hours of one, subtract them from twenty-four; the remainder is the hours of the other.

If you want to find the times of the seasonal hours of day and night—there are always twelve hours of the day and as many of the night, and they are called crooked hours—divide the arc of whichever you want, day or night, by twelve. This gives you the times of its hours. Subtract the times of the hours of whichever you calculated for from thirty, and you are left with the times of the hours of the other. That is because these thirty are the times of two equal hours. Whatever the times of an hour of the night or of the day fall short by, the other gains.\footnote{The times of a seasonal hour are its length in degrees of the equator; an equal hour is 15 times. The translation follows Nallino's emendanda (Part II, p. XXX) in reading “\AR{المُعْوَجَّة}”, “the crooked”, at p. 42, line 15.}

If you want to find the times of the hours another way, take a sixth of the difference of the day mentioned earlier in this chapter. If the sun or the degree you want is in the northern half of the sphere, add that sixth to fifteen; if it is in the southern half, subtract it from fifteen. What you get after the addition or subtraction gives the times of the hours of the day. If you want to find the times of the hours of the day from the table, enter the sun’s degree or any other degree of the signs in the table of ascensions of the climes, in the part of it \Ar{43}specified for that city, in the common column of numbers. Take what stands opposite it among the times of the hours entered in the table of the sign to which that number belongs. This gives you the times of the hours of the day. If you want to find the times of the hours of the night, enter the counterpart of the sun’s degree, which is opposite it, or the counterpart of the degree you want, in those ascensions. Take the times of the hours opposite it in the same way. What you get is the times of the hours of the night. Either can be found from the other: when one is subtracted from thirty degrees, the times of the other remain.\footnote{The 12 seasonal hours of the day take 180° + 2Δ of the equator, where Δ is the difference of the day; one of them is therefore 15 + Δ/6 times.}

If you want to find the arc of the day from the times of the hours, or the arc of the night from them, whichever of the two you want to find from them, multiply the times for the one you want by six. The result is half the arc of the day or of the night, whichever you calculated for. Then double it, and you have the whole of its arc. If you multiply the parts of the times by twelve, you have the arc of the day or of the night for the degree you calculated for.

If you want to convert equal hours to seasonal hours, multiply the equal hours by fifteen and divide the result by the times of the hours of the day or of the night, whichever you want. This gives you seasonal hours of night or day, according as those equal hours were of one or the other. If you want to convert seasonal hours to equal hours, multiply what you have in hours of the day by the times of the hours of the day, and what you have in hours of the night by the times of the hours of the night. Divide the total by fifteen. What you get is equal hours and fractions of them if a fraction remains, inshallah.
\UnitHead{Chapter 14}{14}{On finding the latitudes of localities by observation}{\ArRep{43}}{Chapter 14. On finding the latitudes of localities by observation}

He said: If you want to find the latitude of any locality you choose, which is the altitude of the north pole there and also the locality’s distance from the equator, find the altitude of the sun at noon by whichever method you like. Do this when the sun crosses the meridian line, using a quadrant or finding the altitude from the shadow. Once you know the altitude, whichever of the two methods you used, find the declination of the sun’s degree at that time. If it is north, subtract it from the altitude, and if it is south, add it to the altitude. Whatever the altitude comes to \Ar{44}after the addition or subtraction is the altitude of the beginning of Aries or the beginning of Libra in that locality. Subtract it from ninety; what remains is the latitude of that locality. If you find the latitude of the locality from the table of latitudes of cities, it is approximate and not as exact as a latitude found by observation.
\UnitHead{Chapter 15}{15}{On finding the altitude of the sun at noon on any day you choose}{\ArRep{44}}{Chapter 15. On finding the altitude of the sun at noon on any day you choose}

He said: If you want to find the altitude of the sun at noon on any day you choose, find the declination of the degree the sun is in. If it is north, subtract it from the latitude of the locality, and if it is south, add it to the latitude. Whatever the latitude of the locality comes to after the addition or subtraction, subtract it from ninety; what remains is the altitude of the sun at noon. If the declination is greater than the latitude of the locality, you know that the sun is on the north side of the zenith. Add ninety to the latitude of the locality and subtract the declination of the degree from that sum. The altitude above the northern horizon is equal to what remains.

And if you want to find the sun’s noon altitude another way, subtract the latitude of the locality from ninety. What remains is the altitude of the beginning of Aries. If the declination is north, add it to the altitude of [the beginning of Aries], and if it is south, subtract it from that altitude. Whatever the altitude of the beginning of Aries comes to after the addition or subtraction is the sun’s altitude at noon. If it exceeds ninety, subtract it from one hundred and eighty; what remains is the altitude above the northern horizon.\footnote{The words in brackets are supplied by Nallino; the codex lacks them.}
\UnitHead{Chapter 16}{16}{On using a measurement of the sun to find how many hours of the day have passed, and on finding the ascendant}{\ArRep{44}}{Chapter 16. On using a measurement of the sun to find how many hours of the day have passed, and on finding the ascendant}

He said: If you want to use a measurement of the sun to find how many hours of the day have passed, find the altitude of the sun at noon on that day, then find half the arc of the day for that day. Then measure the altitude of the \Ar{45}sun with a quadrant or from the shadow. Once you know the altitude at whatever time of day you choose, find the versed sine of half the arc of the day by the method set out at the beginning of the book in the chapter on finding versed sines from arcs. Then take the sine of the sun’s altitude at the time of measurement and multiply it by the versed sine of half the arc of the day. Divide the result by the sine of the noon altitude, and subtract what comes out of the division from the versed sine of half the arc of the day. For what remains, find the arc of a versed sine as I set out for taking the arcs of versed sines, and keep the arc of a versed sine you get. If the measurement was before noon, subtract that arc from half the arc of the day, and if the measurement was after noon, add the arc of a versed sine to half the arc of the day. Whatever half the arc of the day comes to after the addition or subtraction is how much the sphere has turned from sunrise to the time of measurement. Divide it by the times of the hours of the day—I mean the times for that day, taken from the sun’s degree—and the result is how many seasonal hours of the day have passed. If you divide it by fifteen, you will have equal hours.\footnote{In modern terms vers t = vers H · (1 − sin h / sin h₀), where t is the distance of the sun from the meridian in times (the hour angle), H half the arc of the day, h the altitude and h₀ the altitude at noon. The rule is exact.}

So if you want to find the ascendant from how much the sphere has turned, add the amount the sphere has turned to the times of ascension corresponding to the sun’s degree in the clime. From the result you can find the ascendant by the method we showed how to use at the beginning of the book. If you prefer to take the arc of a versed sine you get, that is the sun’s distance from the line of the middle of the sky. Divide it by the times of the hours of the day. Subtract the result from six hours if the measurement was before noon, and add it to six hours if the measurement was after noon. The result is how many seasonal hours of the day have passed, and you can convert them to equal hours if you wish. If you want to find the ascendant from this arc of a versed sine, subtract it from the ascensions of the sun’s degree in the right sphere if the measurement was before noon, and add it to the ascensions if the measurement was after noon. From what the ascensions come to, you can find the ascendant and the middle of the sky. Do this by taking the arcs of these ascensions in the clime and in the right sphere and finding which degrees of the signs correspond to them, by the method given in the chapter on finding the degrees of the signs from times of ascension.\footnote{The ascension in the right sphere is counted from the beginning of Capricorn (chapter 5): taken in the table of the clime, it gives the ascendant; taken in the table of the right sphere, the degree in the middle of the sky.}
\UnitHead{Chapter 17}{17}{On finding the altitude from the hours}{\Ar{46}}{Chapter 17. On finding the altitude from the hours}

He said: If you want to find the altitude from how many hours of the day have passed, take the hours from sunrise to the given hour. If they are equal hours, multiply them by fifteen; if they are seasonal, multiply them by the times of the hours of that day. Now look at the result of either calculation. If it is less than half the arc of the day, subtract it from half the arc of the day, and if it is greater, take half the arc of the day away from it. What is left is the sun’s distance from the middle of the sky. Find its versed sine and subtract it from the versed sine of half the arc of the day. Multiply what remains by the sine of the sun’s altitude at noon on that day, then divide the result by the versed sine of half the arc of the day. Take the arc of what you get, as I showed you when I explained how to take the arcs of sines. The arc you get is the altitude above the horizon at that given hour. If the hour is before noon, the altitude is on the eastern side, and if it is after noon, the altitude is on the western side.\footnote{In modern terms sin h = sin h₀ · (vers H − vers t) / vers H, with the letters of the note to chapter 16: the same relation, solved for the altitude.}
\UnitHead{Chapter 18}{18}{On finding the distances of the stars from the equator and which degrees of the signs culminate with them}{\footnote{The translation reads “\AR{تجوز}” for “\AR{نجوز}” (p. 47, line 3), a misprint that the corrigenda do not list.}\ArRep{46}}{Chapter 18. On finding the distances of the stars from the equator and which degrees of the signs culminate with them}

He said: Suppose you want to find the distances of the stars from the equator and which degree of the signs culminates with them, according to their positions in longitude and latitude. As for any star on the circle of the signs—I mean, one that has no latitude—it follows the same course as the sun in its declination from the equator, which for the sun is its distance from the equator. But if one \Ar{47}of them has latitude in either direction, its distance from the equator comes out less than its latitude and the declination of the degree it is in when the two are added together or one is subtracted from the other, as appropriate. That is because the latitude of the star comes from an arc that passes through the poles of the ecliptic and the position of the star in longitude and latitude, while its distance from the equator comes from an arc that passes through the poles of the equator and the position of the star. That is why a star with latitude culminates with a degree of the signs other than its own, except for one that in its motion comes to the point at the beginning of Cancer or at the beginning of Capricorn. Only then do its distance from the equator and its latitude come from the same arc, so the distance is equal to the declination with the star’s latitude added to it or subtracted from it. That is why the star culminates with whichever of the two points it is at. Now for any star with latitude from the beginning of Cancer to the end of Sagittarius, if its latitude is north of the belt of the signs, it culminates after the degree it is in does, and if its latitude is south, it culminates before the degree it is in does. For any of them from the beginning of Capricorn to the end of Gemini, if its latitude is north, it culminates with degrees that precede the degree it is in—I mean before the degree it is in culminates. But if its latitude is south, it culminates with degrees that follow the degree it is in—I mean after the degree of the signs it is in culminates.\footnote{Schiaparelli, in Nallino's commentary, found the second sentence obscure. With “the declination of the degree” understood as its second declination (see the next note), it is a correct statement: the declination δ of a star is never greater than its latitude β and the second declination β′ of its degree taken together, since sin δ = sin(β ± β′) · cos ε / cos β′ and cos β′ ≥ cos ε; it is equal to them only when β′ = ε, at the beginnings of Cancer and Capricorn, as the following sentences say.}

So if you want to find the distance from the equator of a star with latitude and which degree of the signs it culminates with, find the star’s latitude and its direction, and the declination of the degree it happens to be in. If the latitude and the declination are in the same direction, add them together, and if they are in different directions, subtract the smaller from the larger. What you get is the adjusted latitude; find which direction it falls in. Then take the sine of this adjusted latitude and multiply it by the sine of what is needed to bring the full inclination up to ninety. Divide the result by the sine of what is needed to bring the degree up to ninety, which is the complement of its declination. Take the arc of what you get. The arc you arrive at is the star’s distance from the equator in the direction of the adjusted latitude. Keep it.\footnote{The “declination” of the degree here must be its second declination: the arc of the circle through the poles of the ecliptic between the degree of the star and the equator. With it the rule is exact, sin δ = sin(β ± β′) · cos ε / cos β′ (Nallino, after Schiaparelli, who derives it from Menelaus' theorem). Al-Battānī calls both declinations by the same name, and does not say here how the second is found.}

Then take the distance from the degree the star is in to the head of Cancer or the head of Capricorn, whichever of the two the degree is nearer to, whether it is ahead of that point or behind it. To do this, take from the right sphere the times of ascension corresponding to the degree the star is in. If they are less than ninety, take them as they stand, and if they are greater than two hundred and seventy, subtract them from \Ar{48}three hundred and sixty. The result in either case is the distance of the star from the head of Capricorn. If they are greater than ninety and up to one hundred and eighty, subtract them from one hundred and eighty and take what remains. If they are greater than one hundred and eighty and up to two hundred and seventy, take 180 away from them. The result in either case is the distance of the degree from the head of Cancer. Whichever it is, keep it and find its sine too. Then take the sine of the star’s latitude and multiply it by the sine of the full inclination. Divide the result by the sine of the complement to ninety of the star’s distance from the equator. Multiply what you get by the sine of the distance you kept, in the right sphere, from the degree the star is in to the head of Cancer or the head of Capricorn. Divide the result by the radius. Take the arc of what you get; the arc you arrive at is the difference of the passage of the star through the middle of the sky.\footnote{The translation keeps the reading of the codex and of Plato of Tivoli, “by the radius”. Nallino, following Schiaparelli, prints in its place “by the sine of what the declination of the degree in which the star is falls short of 90”, holding the rule to be false otherwise. The emendation is not needed. The distance of the star's degree from the solstitial point is taken here in the right sphere, as an arc of the equator, and the sine of that distance is cos α, where α is the right ascension of the degree; with it the rule of the codex is exact: sin Δ = sin β · sin ε · cos α / cos δ, where Δ is the difference of the passage. Schiaparelli's own derivation, sin Δ = sin β · sin ε · cos L / (cos D · cos δ), with L the longitude and D the declination of the degree, is the same rule, since cos L = cos α · cos D; his objection takes the distance to be measured on the ecliptic. With the emendation the result is too large by the factor 1/cos D: for a star at longitude 60° and latitude 10° north, the codex's rule gives 2.45°, the true value, and the emended one 2.61°.}

If the star is between the beginning of Cancer and the end of Sagittarius and its latitude is north, add the difference of its passage through the middle of the sky to the times of ascension in the right sphere corresponding to the degree the star is in. If its latitude is south, subtract the difference of its passage from these times and follow the first procedure. If the star is between the beginning of Capricorn and the end of Gemini and its latitude is north, subtract the difference of its passage from the stated times, and if its latitude is south, add the difference of its passage to the times. Whatever the times of ascension of the star’s degree in the right sphere come to after the addition or subtraction, take the degree of the signs corresponding to them in the ascensions of the right sphere. That is the degree that culminates with the star among the degrees of the signs—I mean, of the sign in which you found the number for the times—inshallah.
\UnitHead{Chapter 19}{19}{On finding a star’s arc of the day and the times of its hours in every locality}{\ArRep{48}}{Chapter 19. On finding a star\9040\031s arc of the day and the times of its hours in every locality}

He said: If you want to find the arc of the day of any star you choose, which is its stay above the earth from the time it rises until it sets, that is, how much of the equator rises from the star’s rising to its setting, multiply the sine of the star’s distance \Ar{49}from the equator by the sine of the latitude of the locality. Divide the result by the sine of what is needed to bring the latitude of the locality up to ninety. Multiply what you get by the radius, and divide the result by the sine of what is needed to bring the star’s distance from the equator up to ninety. Take the arc of what you get from a sphere; the arc you arrive at is the difference of the quarter of the circle of the star. If the star’s distance from the equator is north, add the difference of the quarter of its circle to ninety, and if it is south, subtract it from ninety. What you get after the addition or subtraction is half the star’s arc of the day. Keep it, then take a sixth of it; this gives the times of its hours above the earth. Then double half its arc of the day; what you get is the star’s whole arc of the day above the earth. Subtract it from three hundred and sixty; what remains is its whole arc of the night below the earth. Likewise, subtract the times of its daytime hours from thirty; what remains is the times of its nighttime hours below the earth. As for a star that has no latitude, its arc of the day is the arc of the day of the degree it is in, with no departure from it, because it follows exactly the same course as the sun.\footnote{The difference of the quarter of the circle of the star is its ascensional difference, the share of chapter 13: sin Δ = tan φ · tan δ, where δ is here the distance of the star from the equator.}\NoteComma \footnote{The words “from a sphere” have no meaning after a division and have come into the Arabic by mistake. The arc is taken of the quotient.}
\UnitHead{Chapter 20}{20}{On finding the degree of the ecliptic with which a star rises and the one with which it sets in every locality}{\footnote{The print has “\AR{الّني}” for “\AR{الّتي}” four times on p. 50 (lines 1, 6, 10 and 12), a dot missing.}\ArRep{49}}{Chapter 20. On finding the degree of the ecliptic with which a star rises and the one with which it sets in every locality}

He said: If you want to find which degree of the signs the star rises with and which it sets with, take half the star’s arc of the day and half the arc of the day of the degree that culminates with it, and find the excess of one over the other. That is half the difference of the two days; keep it. Now look: if half the star’s arc of the day is greater than half the arc of the day of the degree that culminates with it, subtract half the difference of the two days from the times of ascension in the specified clime corresponding to the degree that culminates with the star. If half the star’s arc of the day is the smaller, add half the difference of the two days to those times. The times for the degree that culminates with the star in the clime, after the addition or subtraction, are the times of ascension of the degree with which the star rises in that locality. Find what corresponds to them among the degrees of the signs in the ascensions of the clime. That is the degree with which the star rises in that locality, in the sign in which the number for the times falls.

And if you want to \Ar{50}find the degree with which that star sets, take the times in that clime corresponding to the counterpart of the degree that culminates with the star. Now look: if half the star’s arc of the day is greater than half the arc of the day of the degree that culminates with it, add half the difference of the two days to those times. If half the star’s arc of the day is the smaller, subtract half the difference of the two days from those times. Whatever the times come to after the addition or subtraction, these are the times of ascension of the degree opposite the degree with which the star sets. Take what corresponds to them among the degrees of the signs in the ascensions of the clime. The result is the degree opposite the degree with which the star sets. Find the counterpart of that degree: that is the degree of the ecliptic that sets when the star sets. It is known that if the star has no latitude, its passage through the middle of the sky does not differ [from that of its degree], and it rises and sets with the degree of the ecliptic that it is in.

And if you like, add the star’s whole arc of the day to the times of ascension in the clime of the degree with which it rises. The result is the ascensions of the counterpart of the degree with which it sets. Find the corresponding degree of the signs; the star sets with the counterpart of that degree. You can also find the degree with which the star rises and the one with which it sets another way. Take the times of ascension in the right sphere of the degree that culminates with the star. Add half the star’s arc of the day to them, and also subtract half its arc of the day from them. The times with the addition are the ascensions of the counterpart of the degree with which it sets, and the times with the subtraction are the ascensions of the degree with which it rises, in the clime. Take the degrees of the signs corresponding to the two results as set out.\footnote{The ascensions in the right sphere are counted from the beginning of Capricorn (chapter 5), so that they can be entered directly in the table of the clime.}
\UnitHead{Chapter 21}{21}{On using a measurement of a star to find how many hours of the night have passed, and on finding the ascendant}{\footnote{The print has “\AR{الّني}” for “\AR{الّتي}” on p. 52, line 1, a dot missing.}\ArRep{50}}{Chapter 21. On using a measurement of a star to find how many hours of the night have passed, and on finding the ascendant}

He said: If you want to use a measurement of a star to find how many hours of the night have passed, find the degree that culminates with the star, half the star’s arc of the day, and the degree with which the star rises, as has already been explained to you before this chapter. Find also the star’s altitude in the middle of the sky. To do this, take the star’s distance from the equator. If it is north, add it to the altitude of the beginning of Aries in that \Ar{51}locality, and if it is south, subtract it from that altitude. Whatever the altitude of Aries comes to after the addition or subtraction is the altitude of that star in the middle of the sky. Whenever it comes to more than ninety, subtract it from one hundred and eighty. What remains is its altitude above the northern horizon, and the star is then on the north side of the zenith. Next find the versed sine of half the star’s arc of the day and multiply it by the sine of the star’s altitude at the time of measurement. Divide the result by the sine of the star’s altitude in the middle of the sky. Subtract what you get from the versed sine of [half] the star’s arc of the day. For what remains, take the arc of a versed sine, and keep the arc of a versed sine you get. If the star is to the east of the middle of the sky at the time of measurement, subtract that arc of a versed sine from half the star’s arc of the day, and if the star is on the west side, add it to that half. Whatever half the star’s arc of the day comes to after the addition or subtraction is the amount the sphere has turned from the star’s rising to the time of measurement. Keep it.\footnote{This is the rule of chapter 16, applied to a star. “Half” is lacking in the Arabic at its second occurrence; Nallino's translation supplies it.}

Then look: if the degree with which the star rises lies in the interval from the sun’s degree to the degree of its counterpart, the star rose by day, and if it lies in the interval from the counterpart of the sun’s degree to the sun’s degree, it rose by night. If it rose by day, take the times of ascension in the specified clime of the degree with which that star rose. Subtract them from the times of ascension in that clime that correspond to the counterpart opposite the sun’s degree. Subtract what remains from the amount the sphere has turned since the star rose, which you kept. What remains is how much the sphere has turned from sunset to the time of measurement. Divide it by the times of the hours of the night; the result is how many seasonal hours of the night have passed. If the star rose by night, subtract the times of ascension corresponding to the counterpart of the sun’s degree from the times corresponding to the degree with which the star rose in that clime. Add what remains to the amount the sphere has turned since the star rose. The result is how much the sphere has turned from sunset to the time of measurement. Divide it by the times of the hours of the night in the same way; the result is how many seasonal hours of the night have passed. If you divide the amount the sphere has turned since sunset by fifteen, what you get is how many equal hours of the night have passed.

And if you want to find the ascendant from how much the sphere has turned since the star rose, add the amount the sphere has turned since the star rose to the times of ascension corresponding to the degree with which the star rises in the clime. From the result, find the ascendant and the \Ar{52}middle of the sky as set out earlier. If you want to find the ascendant another way, take the arc of a versed sine you got. Subtract it from the times of ascension in the right sphere [of the degree] that culminates with the star if the star is on the east side, and add it to these ascensions if it is on the west side. From whatever the times come to after the addition or subtraction, you can find the ascendant by that method, and the middle of the sky too.

But when it is the moon in particular that you measure, you need to find its parallax to get its apparent position right, I mean the position in which it is seen in longitude and latitude. From that, find its apparent distance from the equator, the apparent degree that culminates with it, half the arc of the day of its apparent position in the ecliptic, half the arc of the day of the apparent degree that culminates with it, and the apparent degree with which it rises. Once you know all that, take the altitude from the moon and work with it after finding the moon’s altitude in the middle of the sky from its apparent distance from the equator.
\UnitHead{Chapter 22}{22}{On finding the altitude of the stars from the hours of the night in every locality}{\footnote{The print has “\AR{الّني}” for “\AR{الّتي}” on p. 52, line 15, a dot missing.}\ArRep{52}}{Chapter 22. On finding the altitude of the stars from the hours of the night in every locality}

He said: If you want to find the altitude of any star you choose from the hours, take the degree that happens to be in the middle of the sky at that time and the degrees that are rising and setting. Then find the distance of the star you want from the line of the middle of the sky at that time. To do this, take the times in the right sphere between the degree of the middle of the sky and the degree that culminates with the star. If the degree that culminates with the star is to the east of the degree of the middle of the sky, subtract the times of ascension of the degree of the middle of the sky from the times of ascension of the degree that culminates with the star. If it is to the west, subtract the times of ascension of that degree from the times of ascension of the degree of the middle of the sky. What you get after the addition or subtraction is the distance of the degree that culminates with the star from the line of the middle of the sky.\footnote{Both cases that the text gives are subtractions; there is no addition.}

And if you wish to find that another way, take the times in the clime corresponding to the degree with which the star rises, and take the times corresponding to the counterpart of the degree with which the star sets. If the degree that culminates with the \Ar{53}star is to the east of the middle of the sky, subtract the times corresponding to the degree with which the star rises from the times corresponding to the rising degree. If the degree is to the west of the middle of the sky, subtract the times corresponding to the rising degree from the times corresponding to the counterpart of the degree with which the star sets. What you get, whichever of the two cases applies, is its distance from the horizon. Subtract that from half the star’s arc of the day; what remains is the star’s distance from the line of the middle of the sky.

Once you know the star’s distance from the line of the middle of the sky, whichever way you found it, find the versed sine of this distance and subtract it from the versed sine of half the arc of the day. Multiply what remains by the sine of the star’s altitude in the middle of the sky, then divide the result by the versed sine of half the star’s arc of the day. For what you get, take the arc of a direct sine just as you take the arcs of sines. The arc you get is the star’s altitude at that hour. It is known that if the degree with which the star rises follows the degree that is rising at that time, the star has not yet risen, and if it precedes the rising degree, the star has risen and is above the earth. If the degree with which the star sets follows the setting degree, the star has not yet set and is above the earth, and if it precedes it, the star has set. That is because the star does not rise until the degree with which it rises has risen, and does not set until the degree with which it sets has set. As for the moon, you find its apparent altitude from its distance from the equator, inshallah.\footnote{This is the rule of chapter 17, applied to a star: sin h = sin h₀ · (vers H − vers t) / vers H, where h₀ is the altitude of the star in the middle of the sky.}
\UnitHead{Chapter 23}{23}{On finding the azimuth of any star from its altitude and its position on the sphere}{\ArRep{53}}{Chapter 23. On finding the azimuth of any star from its altitude and its position on the sphere}

He said: If you want to find the azimuth of any star you choose on the circle of the horizon, find the star’s altitude at that time, the star’s distance from the equator, and the latitude of the locality. Then follow the course I described to you in the chapter on finding the azimuth of the altitude and of the shadow. Leave nothing out, except that you use the star’s distance from the equator in place of the declination of the sun’s degree. If you want to find the azimuth of the moon, do the calculation with its apparent distance from the \Ar{54}equator, so that you get the correct azimuth of the moon on the circle of altitude. The same goes for any star whose azimuth you want to find on the circle of the horizon, inshallah.
\UnitHead{Chapter 24}{24}{On finding a star’s distance from the equator and the degree that culminates with it from knowing which degree of the signs rises or sets and the amplitude of its rising and setting points on the circle of the horizon}{\ArRep{54}}{Chapter 24. On finding a star\9040\031s distance from the equator and the degree that culminates with it from knowing which degree of the signs rises or sets and the amplitude of its rising and setting points on the circle of the horizon}

He said: If you want to find which degree of the signs culminates with the star and the star’s distance from the equator, from the azimuth of its rising and setting points and the degree of the ecliptic that rises or sets with it, if this is known from some measurements, multiply the sine of the altitude of the beginning of Aries in that locality by the sine of the azimuth of the star’s rising or setting point. Divide the result by the radius and take the arc of what comes out of the division. The arc you arrive at is the star’s distance from the equator in the direction of the azimuth.\footnote{In modern terms sin δ = cos φ · sin A, where A is the amplitude; this is the rule of chapter 7 solved for the declination.}

From that, find half its arc of the day by the method given for finding half a star’s arc of the day from its distance from the equator. Now look: if it is on the eastern horizon, add half its arc of the day to the times of ascension in the clime of the degree that rises with it. If it is on the western horizon, subtract half its arc of the day from the ascensions of the very degree that sets with it. Enter the result from either case in the ascensions of the right sphere and take the corresponding degree of the signs. That is the degree that culminates with the star.\footnote{The rule for the eastern horizon is exact, with the ascensions in the right sphere counted from the beginning of Capricorn (Nallino). The rule for the western horizon is wrong as it stands: the ascension to be taken is that of the counterpart of the degree that sets with the star, as in chapter 20, since that counterpart rises when the star sets. With the setting degree itself the result is wrong by 180° plus twice the ascensional difference of that degree. Nallino's commentary states the rule as printed, without remark.}
\UnitHead{Chapter 25}{25}{On finding the degree in which a star lies and the latitude of the star from its distance from the equator and the degree of the zodiac that culminates with it}{\ArRep{54}}{Chapter 25. On finding the degree in which a star lies and the latitude of the star from its distance from the equator and the degree of the zodiac that culminates with it}

He said: Now suppose you want to find the degree in which the star lies and the star’s latitude from its distance from the equator and what culminates with it, when these are known by measuring the star’s altitude in the middle of the sky and the degree \Ar{55}that culminates with it, or by measuring the star at the horizon. When you take the star’s altitude in the middle of the sky and find the difference between it and the altitude of the first point of Aries in that locality, that difference is its distance from the equator in whichever direction it falls. For if the altitude is greater than that of the beginning of Aries, the distance is to the north, and whenever it is less than that of the first point of Aries, the distance is to the south. As for the degree that culminates with it then, it is known from whichever of the degrees of the zodiac culminates at that hour, by measuring another star whose position is known or by some other measurement from which you can take the degree in the middle of the sky. But if these are known only from the star’s rising or setting point on the circle of the horizon and the degree that rises or sets with it, it is as we have shown in the preceding chapter, in the account of how you can find the rising or setting degree of the ecliptic and its azimuth on the horizon.

Once you know this, whichever way you came to know it, take the declination of the degree that culminates with the star and the star’s distance from the equator. If both are in the same direction, subtract the lesser from the greater. What remains is the adjusted distance. Keep it, and find its sine and the sine of what remains to bring this distance up to ninety. Then find the sine of the whole inclination and the sine of what remains to bring the whole inclination up to ninety. Then subtract the sine of the complement of the whole inclination from one hundred and twenty. What remains is the longest chord. Next subtract the declination of the degree that culminates with the star from ninety, find the sine of what remains, and subtract it too from one hundred and twenty. What remains is the exceeding chord. Keep all these under their names. Then multiply the sine of the whole inclination by the radius and divide the product by the sine of what remains to bring the declination of the degree that culminates with the star up to ninety. The result is the sine of the adjusted inclination. Keep it with its name and direction, then find its arc. Subtract the arc you get from ninety and find the sine of what remains, which is the sine of the complement of the adjusted inclination. Then multiply the sine of the adjusted inclination you kept by the sine of the adjusted distance mentioned earlier in this chapter and divide the product by the sine of the complement of the adjusted distance. Multiply the result by the exceeding chord and divide the product by the longest chord. Multiply the result by the sine of the complement of the whole inclination and divide it by the sine of the complement of the adjusted inclination. Multiply the result by the sine of the distance of the degree that culminates with the star from the first point of Cancer or the first point of Capricorn, whichever is nearer to it on either side, I mean behind it or ahead of it, reckoning by ascensions of the right sphere. Divide the product by the radius and find the arc for the quotient. \Ar{56}The arc you get is the variation of the star. Keep it.

Then look: if the degree that culminates with the star is between the beginning of Cancer and the end of Sagittarius, and the star’s distance from the equator is northward, subtract the variation of the star from the times of ascension in the right sphere of the degree that culminates with the star. If the distance is southward, add it to them. If the star is between the beginning of Capricorn and the end of Gemini and its distance from the equator is northward, do the reverse and add the variation of the star to those times. If the distance is southward, subtract it from them. Whatever times you get after the addition or subtraction, find the corresponding degrees of the zodiac in the ascensions of the right sphere. The result is the degree and minute of the zodiac in which the star lies, inshallah.\footnote{The rule goes by the direction of the star’s distance from the equator. When that distance and the declination of the culminating degree are in the same direction and the distance is the smaller, the addition and the subtraction have to be exchanged.}

But if the star’s distance from the equator and the declination of the degree that culminates with the star are in different directions, the way to proceed is to add them together. Their sum is the adjusted distance. Multiply the sine of the whole inclination by the sine of the star’s distance from the equator and divide the product by the sine of what remains to bring the adjusted distance up to ninety. Multiply the result by the sine of what remains to bring the declination of the degree that culminates with the star up to ninety, and divide the product by the radius. The result is the sine of the adjusted inclination. Multiply it again by the sine of the star’s distance from the equator and divide the product by the sine of that distance’s complement to ninety. Multiply the result by the exceeding chord and divide the product by the longest chord. The quotient is the dividend. Keep it under that name. Then find the arc of the sine of the adjusted inclination you get, subtract that arc from ninety, and take the sine of what remains. Multiply it by the dividend you kept and divide the product by the sine of the complement of the whole inclination. Multiply the result by the sine of the distance of the degree that culminates with the star from the beginning of Cancer or the beginning of Capricorn, whichever is nearer, ahead of it or behind it, in the right sphere. Divide the product by the radius and find the arc for the quotient. The arc you get is the variation of the star. Follow the first rule for it until you find the degree of the ecliptic in which the star lies.\footnote{Schiaparelli, in Nallino's commentary, judges these rules for the longitude false. He suggests that they are not al-Battānī's, but were written to fill a leaf lost from the exemplar from which the Escorial codex and Plato of Tivoli's version both derive; al-Battānī could have found the longitude by inverting the rules of chapter 18. A numerical check bears out the judgment. When the star and its culminating degree are on the same side of the equator, the first rule comes close to the true variation without being exact: for a star at longitude 60° and latitude 10° north it gives 2.48°, against the true 2.45°, and for one at 150° and 25° north 10.63°, against 10.47°. When they are on opposite sides, the second rule is far off: for a star at longitude 200° and latitude 12° north it gives 0.07°, against the true 4.53°.}

If you want to find the star’s latitude and the direction of its latitude, multiply the sine of the star’s distance from the equator by the sine of what remains to bring the declination of the degree in which you found the star up to ninety. Divide the product by the sine of what remains to bring the whole inclination up to ninety and find the arc for the quotient. When you have the arc, look: if it is greater than the declination of the degree in which you found \Ar{57}the star, subtract the declination of that degree from it. If the arc is the lesser, subtract it from the declination of that degree. The result after addition or subtraction is the star’s latitude. If you want to know the direction of the latitude, look: if the arc is greater than the declination of the degree in which the star lies, the latitude is in the direction of that declination. If it is less, the latitude is in the opposite direction to the declination of the star’s degree.\footnote{The “declination” of the degree is here again its second declination β′ (chapter 18). With it the rule is exact (Nallino, after Schiaparelli): sin x = sin δ · cos β′ / cos ε, and the latitude is the difference between x and β′.}\NoteComma \footnote{The text gives only the two cases of subtraction. The case of addition is missing: when the star’s distance and the declination of its degree are in different directions, the arc and the declination are added, and the latitude is in the direction of the star’s distance.}
\UnitHead{Chapter 26}{26}{On finding the distances between stars as they are drawn on the sphere and their positions relative to one another, and thus finding the true distance of the moon from the sun, taking the moon’s latitude into account}{\footnote{The translation follows Nallino's corrigenda in reading “\AR{ضرب}”, “product”, for “\AR{صرب}” (p. 57, line 16).}\ArRep{57}}{Chapter 26. On finding the distances between stars as they are drawn on the sphere and their positions relative to one another, and thus finding the true distance of the moon from the sun, taking the moon\9040\031s latitude into account}

He said: We want to show how to find the measures of the distances between stars from the great circle between the poles of the ecliptic, which is the circle of the zodiac. It has been made clear by proof that in any quadrilateral inscribed in a circle, if you multiply the two sides in each opposite pair together and add the products, the sum is equal to the product of one diagonal by the other. In any quadrilateral inscribed in a circle, if two of its sides are parallel, the two remaining sides are opposite and, by what has already been said, equal. Likewise, if they are extended, they meet at a point. Its two diagonals are also equal, and the product of one by the other is equal to the sum of the product of one parallel side by the other and the product of one opposite side by the other.\footnote{The first theorem is Ptolemy's theorem on the quadrilateral inscribed in a circle (\emph{Almagest} I 10). For “inscribed in a circle”, in the second sentence, the codex has “on a sphere or on a plane”; the reading is Nallino's.}

Since this is so, we draw a line for a segment of the ecliptic and mark its endpoints A and B. From the points A and B we draw two lines that meet at Z. Let the point Z be a pole of the ecliptic, either of its two poles. Then each of the lines AZ and BZ is the line of a quarter of a circle that passes through the poles of the ecliptic and through the position of the corresponding star. We take one of the two stars to be at the point A on the ecliptic and the other to be inclined away from the ecliptic in latitude at the point Ṭ. Its position on the ecliptic is known to be the point B, so the arc BṬ is the latitude of the star. Draw the line AṬ, which measures the distance between the two stars. \Ar{58}To find the line AṬ and the arc AṬ, draw from the point Ṭ a line parallel to the line BA; this is the line ṬH. And from the point Z, which is the pole, draw a line to the midpoint of the line BA; this is the line ZG. Mark M on it where it cuts the line ṬH. This gives us the quadrilateral ṬBAH with its four sides: BA and ṬH are parallel, and ṬB and HA are equal and opposite and meet at the point Z if extended. It is clear in spherical geometry that each of the arcs ZA, ZB, and ZG is a quarter of a circle [and so the arcs ZṬ, ZM, and ZH are equal, and for that reason the arcs ṬB, MG, and HA are all equal]. It is likewise clear from what was said before that the line ṬM is half the line ṬH. Since the right triangle BGZ is similar to the small right triangle ṬMZ, the length of the line ṬM can be found from the line BG, which is already known. The two are in one triangle, and ṬM is to BG as ZṬ is to ZB and also as ZM is to ZG. And once the line ṬM is known, the whole line ṬH is known, because it is twice ṬM.\footnote{The passage from “and so the arcs ZṬ, ZM, and ZH” to “are all equal” is printed by Nallino in brackets as the addition of an unskilled reader. Its equalities hold if M lies on the circle of latitude through Ṭ and H; but the arc ṬH of the computation below is an arc of the great circle through Ṭ and H, whose middle is nearer to the pole. The computation does not depend on them: the ratio of ṬM to BG is that of ZṬ to ZB, and the sine of ZṬ is the 51;57,42 used below.}

Let the arc AB between the two stars in longitude be sixty degrees. The arc BG is therefore half that, which is thirty degrees. Let us take the latitude of the star whose position in longitude is the point B to be thirty degrees, which is the arc BṬ. Then, by what was said before in spherical geometry, the arc MG is also thirty degrees, so the arc MZ that remains is sixty degrees. Its halved chord, which is the line MZ, is approximately [fifty-one parts and] fifty-seven minutes and forty-two seconds. As for the arc BG, it is clear that it is thirty, and its halved chord, which is the line BG, is thirty parts as well. The whole arc ZG is a quarter of a circle, and the line ZG is its halved chord, which is sixty parts, that is, the radius. So if you take from the line BG the ratio of the line ZM to ZG, the ratio of the line ṬM to the line BG remains. That is what we wanted to show.\footnote{“Fifty-one parts and” is supplied by Nallino; the codex lacks it. Nallino takes the passage on the arcs MG and MZ to be corrupt, and reads “the arc ZṬ that remains is sixty degrees, and its halved chord, the line ZṬ, 51;57,42”; and in the last sentence he understands: if BG is reduced in the ratio of ZM to ZG, the result is ṬM.}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.44pt] (10.97pt,19.21pt) -- (99.33pt,19.88pt);
\draw[line width=1.47pt] (54.83pt,117.51pt) -- (10.97pt,19.21pt);
\draw[line width=1.42pt] (54.83pt,117.51pt) -- (99.33pt,19.88pt);
\draw[line width=1.44pt] (54.63pt,117.05pt) -- (55.29pt,19.55pt);
\draw[line width=1.38pt] (25.72pt,52.26pt) -- (84.35pt,52.76pt);
\draw[line width=1.49pt] (25.69pt,52.19pt) -- (99.57pt,19.89pt);
\draw[line width=1.54pt] (84.21pt,53.05pt) -- (12.37pt,19.22pt);
\node[inner sep=0pt] at (46.62pt,116.10pt) {\normalsize Z};
\node[inner sep=0pt] at (90.18pt,54.84pt) {\normalsize H};
\node[inner sep=0pt] at (59.88pt,59.76pt) {\normalsize M};
\node[inner sep=0pt] at (18.54pt,55.92pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (105.60pt,22.86pt) {\normalsize A};
\node[inner sep=0pt] at (0.00pt,16.80pt) {\normalsize B};
\node[inner sep=0pt] at (55.62pt,0.00pt) {\normalsize G};\end{tikzpicture}\end{center}

He said: To find this by calculation, multiply ZM by BG. This comes to one thousand five hundred and fifty-eight parts and fifty-one minutes, approximately. If you divide that by the line ZG, you get approximately 25;58,51, which is the length of the line ṬM. So the arc ṬM is twenty-five degrees and thirty-nine and a half minutes, and the whole arc ṬH is twice that, or 51° 19′. So the quadrilateral BṬHA now has known \Ar{59}sides, and the diagonal ṬA is also known from what was said before about finding the full chords that form these sides. Since the halved chord of ṬM was found to be 25;58,51, the line ṬH, which is the full chord of ṬH, is twice that, or 51;57,42. The full chord of the arc BA is also twice the halved chord BG, and is sixty parts. As for the full chord of the arc ṬB, it is 31;3,30, which is the full chord of the thirty degrees of the star’s latitude. The line ṬB is the same too: it is the halved chord of fifteen degrees doubled, and those fifteen degrees are half the arc ṬB. If you multiply the side BA by the side ṬH parallel to it, you get three thousand one hundred and seventeen parts and forty-two minutes. Multiplying ṬB by its equal HA gives approximately nine hundred and sixty-four parts and thirty-seven minutes. Added together, the two products equal the product of ṬA by itself, since ṬA is equal to HB. So ṬA times itself is four thousand and eighty-two parts and nineteen minutes, and the root of that is approximately sixty-three parts and fifty-four minutes, which is the length of the line ṬA. So the arc ṬA, the arc of the full chord, is 64° 19′. That is the true distance between the two stars; the distance between them at first in longitude was only sixty degrees.\footnote{Nallino reads ZṬ and ZB for ZM and ZG in the first sentence, with the same numbers. For 51° 19′ the codex has 51° 59′. The true distance is 64° 20′, since cos d = cos 30° · cos 60°.}

Again, if both stars are at the point B in longitude and one is at the point Ṭ in latitude, the distance between them is the latitude alone, which is the arc ṬB. If one is at the point Ṭ and the other at the point H, and the two have equal latitude in this figure, the distance between the stars is the arc ṬH. Likewise, if one were at the point H and the other at D, the distance between them would be known: draw the line DK parallel to the line BA and to the line ṬH, and find the length of DK as we have described. The quadrilateral DṬHK then has known sides, and the line HD between the stars, the diagonal of the quadrilateral, is therefore known too. And the distance of the star at the point D from the one at the point A is known from the quadrilateral DBAK.\footnote{The codex has no figure with the points D and K; Nallino adds one to his translation.}

So too, if you want to find the distance between two stars, look: if one has no latitude, like the sun or one of the other stars that lie on the belt of the signs, and the other has latitude, whichever of the two directions it is in, take the number of degrees of longitude between them. This is the first side. Then take half of it and find its halved chord. Multiply that by the sine of what remains to bring the star’s latitude up to ninety. Whatever it \Ar{60}comes to, divide it by the radius and keep the result as it is. Then take the arc of that and double the arc you get. This is the second side. Next find the full chord of the star’s latitude by the rule given to you at the beginning of the book: take the halved chord of half the latitude and double it. The result is the full chord of the latitude. Then find the full chord of the first side and the full chord of the second side as well. As for the fourth side, it is equal to the third, which is the full chord of the latitude. When you have done that, multiply the full chord of the first side by the full chord of the second side, and add the product of the full chord of the latitude by itself, which is the product of the third side by the fourth. Take the root of the sum and find its arc as you find the arcs of full chords: take half of it and find its arc, then double the arc. What you get is the distance between the two stars.\footnote{In modern terms, with chords in a circle of radius 1: crd² d = crd Δλ · crd s + crd² β, where Δλ is the difference in longitude, β the latitude and s the second side, sin ½s = cos β · sin ½Δλ. The rule is exact: it amounts to cos d = cos β · cos Δλ.}

If both stars have latitude, and it is in the same direction and each latitude is equal to the other, find the arc of the second side. This is the measure of the distance between them. If the latitudes differ but are in the same direction, subtract the lesser from the greater. What remains is the third side, and the fourth side is equal to it too. Keep it. Then subtract the latitude of each star from ninety, find the halved chord of what remains, and multiply it by the halved chord of half the number of degrees of longitude between them. Divide each product by the radius, find the arc for each quotient, and double the arc you get. This gives the measure of each of the two sides in longitude. The longer is the first side and the shorter is the second. Find their full chords, each twice what you get by division, and multiply the two chords together. Add to the product the third side multiplied by itself. Take the root of the sum, then take half of the root you get and find its arc. Double that arc. What you get is the distance between the two stars.\footnote{“The third side multiplied by itself” is its full chord multiplied by itself, as in the next paragraph.}

If the latitudes of the two stars are in different directions, add the two latitudes together. Their sum is the third side, and the fourth side is equal to it. Then subtract each latitude from ninety and find the halved chord for each, that is, the sine of what remains to bring each latitude up to ninety. Then multiply each by the halved chord of half the number of degrees of longitude between the two stars, divide each product by the radius, and double the quotient. The results are the full chord of the first side and the full chord of the second side. Multiply one by the other and add to the product the full chord of the third side multiplied by itself. Take the root of the sum, take half of the root you get, find its arc, and double the arc. What you get is the distance between the two stars.\footnote{The rules of these two paragraphs are exact as well: they amount to cos d = sin β₁ · sin β₂ + cos β₁ · cos β₂ · cos Δλ.}

It is known that whenever the two stars are both in the same degree, and only one has latitude or they both have latitude in the same direction or in different directions, the distance between them is just the number of degrees of latitude between them. If neither has latitude, the distance \Ar{61}between them is the number of degrees of longitude, whatever it may be. This chapter is needed chiefly for working out directions in nativities.\footnote{The directions (\emph{tasyīrāt}) are the astrological progressions of a nativity (Nallino's \emph{profectiones}).}
\UnitHead{Chapter 27}{27}{On finding the length of the year and the sun’s motion during it}{\ArRep{61}}{Chapter 27. On finding the length of the year and the sun\9040\031s motion during it}

He said: The ancients disagreed about the length of the year. Some of them, among the early people of Egypt and Babylon, said that it was three hundred and sixty-five days, a quarter of a day, and a hundred and twentieth of a day. Ptolemy said that they took it to run from the sun’s departure from one of the fixed stars until its return to it. He found fault with them for this and said it was utterly absurd, for if that view were allowed, we would not in the least be barred from saying, too, that the length of the year is the time from the sun’s departure from the star Saturn or any other of the wandering stars until its return to it. This is a false view, and very plainly false. The length of the year is nothing other than the time from the sun’s departure from a point of the sphere that does not move until its return to it, either from one of the two equinoctial points to the same point again or from one of the two solstitial points to the same point again. For no points on the ecliptic have a better claim to be starting points than these.\footnote{365 1/4 + 1/120 days is 365 days 6 hours 12 minutes, a year measured by the fixed stars (Nallino). Ptolemy discusses the length of the year in \emph{Almagest} III 1.}

As for Hipparchus, he worked on the basis that the length of the year was three hundred and sixty-five days and just a quarter of a day, although it had already become clear to him that it was less than this, as Ptolemy reports in bringing together Hipparchus’s views. Hipparchus said that the length of the year was three hundred and sixty-five days, and in truth less than a quarter of a day, because he found that the time of the summer solstice fell before the time set by the full quarter day added to the three hundred and sixty-five days. This made him doubt the sun’s motion, to the point of imagining that it had another sphere, eccentric to the centers of the two spheres.\footnote{Hipparchus found 365 1/4 − 1/300 days, that is 365 days 5 hours 55 minutes 12 seconds (Nallino).}

The ancients took this chiefly from the summer observations made as the sun passes through the summer solstitial point. These do not appear to be as accurate as the observations made when the sun passes through one of the two equinoctial points, especially the autumnal equinoctial point, because the air is clearer and purer then than it is at the time of the \Ar{62}vernal equinox. For when the sun passes through a solstitial point it moves slowly in declination, and when it passes through the equinoctial points its motion in declination is very fast. That is why Ptolemy relied only on the autumn observations and based his measurement on them. One of the observations Hipparchus used and whose truth he did not doubt was the one he mentions when he says that he found the sun to have passed through the autumnal equinoctial point in the year one hundred and seventy-eight from the death of Alexander, on the third day of the five added days, at midnight in Alexandria on the night whose morning was the fourth of the added days. It was established to his satisfaction.\footnote{Ptolemy does not say that Hipparchus made this observation at Alexandria; Hipparchus observed at Rhodes, which he took to lie on the meridian of Alexandria (Nallino). The added days, also called epagomenal, are the five days that follow the twelve months of 30 days of the Egyptian year.}

Ptolemy observed two hundred and eighty-five Egyptian years later. This is the observation that he says in his book he verified and made as precise as he could. He found that the sun passed through the autumnal equinoctial point in the third year of the reign of Antoninus, which is the year four hundred and sixty-three from the death of Alexander, on the ninth day of Athyr, one of the Coptic months, approximately one hour after sunrise in Alexandria. When he took the time between the two observations, he found it to be exactly two hundred and eighty-five Egyptian years and seventy days, a quarter of a day, and one twentieth of a day, instead of the seventy-one and a quarter days that should have added up from full quarters in those two hundred and eighty-five years. The ratio of this one day less one twentieth of a day, by which the time of the observation fell before the time set by the quarter day added to the three hundred and sixty-five days, to the two hundred and eighty-five years between the observations is as the ratio of one day to three hundred years. So the length of the year taken from these two observations was three hundred and sixty-five days and a quarter of a day less one three-hundredth of a day, which is one part and a fifth of a part out of three hundred and sixty parts.

He says that he also took the ancient summer observations from before Hipparchus. This was the observation made in the time of Apseudes, king of Athens, in which the sun passed through the summer solstitial point one hundred and eight Egyptian years before the death of Alexander, on the morning of the twenty-first day of Pharmouthi, one of the Coptic months, in that year. He also says that he observed the sun and found that it passed through the summer solstitial point in the year four hundred and sixty-three from the death of Alexander, on the eleventh day of Mesore, one of the Coptic months, about two hours after midnight on the night whose morning was the twelfth of that month. The time between these two observations was close to five hundred \Ar{63}seventy-one Egyptian years and one hundred and forty days and a half and a third of a day, instead of the one hundred and forty-two days and a half and a quarter of a day that would add up from the quarters of the years in question if the quarters in those years were full. He found, then, that the time of the summer solstice had fallen before the time set by the full quarter by one day, two thirds of a day, and a quarter of a day. The ratio of this day and the two thirds and the quarter of a day to the five hundred and seventy-one years in question is as the ratio of two full days to six hundred years. So this agreed with what he had used, since the observation fell one day earlier in every three hundred years than the time set by the full quarter day, even though these summer observations are not as trustworthy as the autumn ones, for the reason we have given. It is clear that the observation from before Hipparchus preceded Hipparchus’s observation by nearly the same time as that between the observation of Hipparchus and the observation of Ptolemy, for it was two hundred and eighty-six years before Hipparchus.\footnote{The observation in the time of Apseudes, archon of Athens, is the summer solstice observed by Meton and Euctemon, 27 June 432 BC (Nallino). For 108 years the codex has 168.}\NoteComma \footnote{The month should be Phamenoth, the month before Pharmouthi, as in Ptolemy (\emph{Almagest} III 1); only with it is the interval to the eleventh of Mesore 140 days and five sixths.}

Then we ourselves observed in the city of al-Raqqa. One of our autumn observations that we rely on and trust to be correct, from what the instrument showed us, was the one made seven hundred and forty-three years after the autumn observation of Ptolemy mentioned earlier. This was when we measured and found that the sun passed through the autumnal equinoctial point in the year one thousand one hundred and ninety-four of the years of Dhū l-Qarnayn, which is the year one thousand two hundred and six after the death of Alexander, about four hours and a half and a quarter of an hour before sunrise on the nineteenth day of Aylul, one of the Roman months, which is the eighth day of Pachon, one of the Coptic months. Since the meridian circle in Alexandria precedes the meridian circle in al-Raqqa by nearly two thirds of an equal hour, the time between the two observations, I mean our observation and Ptolemy’s autumn observation, is approximately seven hundred and forty-three Egyptian years and one hundred and seventy-eight days and a half and a quarter, less two fifths of an hour, instead of the one hundred and eighty-five days and a half and a quarter of a day that should have added up from the quarters in these years if the quarters between the two observations had been full. If we divide these seven days and two fifths of an hour, by which the time of the observation fell before the time set by the quarter day added to the three hundred and sixty-five days, by the seven hundred and forty-three years between the two observations, the share for one year is three parts and twenty-four minutes out of the three hundred and sixty parts that measure the revolution of a day and its night. If we subtract that from the time of the quarter day, which is ninety parts, what remains in excess of the full three hundred and sixty-five days is eighty-six parts and thirty-six minutes. So the true length of the year is approximately three hundred \Ar{64}sixty-five days, fourteen minutes, and twenty-six seconds.\footnote{The years of Dhū l-Qarnayn are those of the Seleucid era, which al-Battānī begins on 1 September; the observation fell before sunrise on 19 September 882 (Nallino). Two thirds of an hour is 10° of longitude; al-Battānī's own table of cities gives al-Raqqa 73° 15′ and Alexandria 60° 30′, a difference of 12° 45′ (Nallino).}\NoteComma \footnote{The minutes and seconds of the year are sixtieths of a day: 365;14,26 days is 365 days 5 hours 46 minutes 24 seconds. Hipparchus' and Ptolemy's year is 365;14,48 days, 2;12 parts of a day of 360 parts longer.}

If we divide the three hundred and sixty degrees of the circle of the sphere by the length of the year we have found, the mean motion of the sun is 0;59,8,20,46,56,14 in a day and its night, 29;34,10,23,28,6,47 in the thirty days that make up the Egyptian month, and three hundred and fifty-nine degrees, forty-five minutes, forty-six seconds, twenty-five thirds, thirty-two fourths, two fifths, and thirty-one sixths in the three hundred and sixty-five days that make up the Egyptian year, approximately. In the same way we added up these motions and entered them in the tables for collected and single years, months, days, and hours, in the era of the Arabs and the era of the Romans, so that it would be easy to work out where the sun is in its motion by its mean motion, which is called the mean of the sun, at any time we want, in either era we choose. It is clear, then, that the length of the year we found by observation is less than the time Ptolemy gave by two parts and a fifth of a part. The motion of the sun we found therefore exceeds that given by Ptolemy by 0;0,0,3,33,43,43 in a day. In the Egyptian year it exceeds it by 0;0,21,40,10,53,56, approximately, inshallah.\footnote{Sexagesimal numbers with many places are written here in the usual notation: 0;59,8,20,46,56,14 is 0 degrees, 59 minutes, 8 seconds, 20 thirds, 46 fourths, 56 fifths and 14 sixths. Ptolemy's daily motion is 0;59,8,17,13,12,31 and his yearly motion 359;45,24,45,21,8,35; the two differences given here are exact. In the yearly difference the text has 50 fifths; the difference is 53, as Nallino's translation has it.}\NoteComma \footnote{The collected years are the periods of years used as arguments of the tables, the single years the years within a period. The era of the Arabs is that of the Hijra; the era of the Romans (Rūm) is the Seleucid era of the Syrians.}
\UnitHead{Chapter 28}{28}{On finding the anomaly in the sun’s motion and, along with it, the position of its farthest distance from the center of the earth}{\footnote{The heading prints “\AR{الثامن العشرون}” without “\AR{و}”. The translation reads “\AR{مركزه}” for “\AR{مركره}” (p. 68, line 2) and “\AR{التي}” for “\AR{الني}” (p. 70, line 20), misprints that the corrigenda do not list.}\ArRep{64}}{Chapter 28. On finding the anomaly in the sun\9040\031s motion and, along with it, the position of its farthest distance from the center of the earth}

He said: Now that we have found the length of the year and the sun’s mean motion, we will try to show what anomaly appears in the sun’s motion, how great it gets, and what we learn along with it about the position on the ecliptic of the point of its farthest distance from the center of the earth. For this we follow the method Ptolemy used in his book, working from the sun’s passage through the quadrants of the ecliptic, with measurements we managed to make in successive years. We made fresh observations for those measurements as carefully as we could, until we found that the sun goes from the point of the autumnal equinox to the point of the vernal equinox in about one hundred and seventy-eight days and fourteen and a half hours, and that it goes from the point of the vernal equinox to the point of the autumnal equinox \Ar{65}in a longer time than that. What we found by observation, as carefully as we could, is that its true motion as seen by measurement takes about one hundred and eighty-six days and fourteen equal hours and a half and a quarter of an hour. From what we have said, it is clear that the point of its farthest distance lies in this half of the ecliptic that we have just described.\footnote{Al-Battānī has not shown before why the farthest distance lies in the half that takes longer; Nallino, after Schiaparelli, suspects that something has fallen out. Ptolemy's method is that of \emph{Almagest} III 4.}

Then we observed and found that the sun goes from the beginning of Aries to the beginning of Cancer, that is, from the point of the vernal equinox to the summer solstitial point, in about ninety-three days and fourteen equal hours, though it falls a little short of that. It is also clear that the sun takes longer to go from the point of the vernal equinox to the summer solstitial point than it does to go from the summer solstitial point to the point of the autumnal equinox. So we knew that the point of farthest distance and the center of the eccentric sphere, on which that point lies as it does on the ecliptic, are in this quadrant, which is slower to traverse than the remaining quadrant. We found that the sun’s mean motion in the one hundred and eighty-six days and fourteen hours and a half and a quarter of an hour was 183° 56′ 12″. In the ninety-three days and fourteen hours it was about 92° 14′ 10″.\footnote{Here and on p. 66 the text writes 183;56,2, but it gives 3;56,12 for the excess over 180 and 1;58,6 for its half; Nallino's translation has 183;56,12. With al-Battānī's daily motion the mean motion in 186 days 14¾ hours is 183;56,13. In 93 days 14 hours it is 92;14,26, as the tables give; Nallino keeps 92;14,10, which the computation below also uses, and takes the 16 seconds for the “little less” of the observed time.}

That being so, we draw a circle for the ecliptic, marked ABGD, with center H and diameters AG and BD at right angles. We take point A to be the point of the vernal equinox, so that B marks the summer solstitial point, G the point of the autumnal equinox, and D the winter solstitial point. In the quadrant of the circle marked AB, for the reason already given, we mark Z and take it as the center about which we draw the circle of the sun’s eccentric sphere, inside the first circle. On it we mark KLMN on the diameters KM and LN, which intersect at right angles at the center Z. We mark F at the point common to lines BD and KM, LA where diameter AG cuts circle KLMN on the side toward [point A], and Ḍ where diameter BD cuts circle KLMN on the side toward [point B]. We draw the perpendicular for arc LAK from point LA to the mark Y on diameter KM, and also the perpendicular ḌḤ. We draw line HZ, which passes through the two centers, and extend it to the ecliptic, the circle ABGD. We mark Ṭ where it meets that circle and ʿ where it cuts circle KLMN.\footnote{The words in brackets are supplied by Nallino. LA is the letter lām-alif, used here as a sign of the figure.}

It is now established that arc AB is ninety degrees and that arc KL on the circle of the eccentric sphere is also ninety degrees. On that circle point LA is the point at the beginning of Aries, and point Ḍ is the place of the beginning of Cancer. So arc \Ar{66}LAKLḌMS of the eccentric sphere measures how much of the circle of the eccentric sphere the sun advances through in its mean motion from the beginning of Aries to the beginning of Libra. As we have already said, it is 183° 56′ 12″. Arc KLḌM is half the circle of the eccentric sphere, or 180°. That leaves each of the two arcs KL and SM as half of these three degrees, fifty-six minutes, and twelve seconds by which the sun in its mean motion goes beyond one hundred and eighty. The half is one degree, fifty-eight minutes, and six seconds. Arc LAK is therefore this amount, and arc MS is the same. It is also known that arc LAKLḌ is the arc of the eccentric sphere that the sun traverses in its mean motion from the beginning of Aries to the beginning of Cancer. So arc LALḌ of the circle of the eccentric sphere comes to ninety-two degrees, fourteen minutes, and ten seconds. Since arc LAKL, a part of it, is known from what we have already said, and is ninety-one degrees, fifty-eight minutes, and six seconds, arc LḌ is sixteen minutes and four seconds. It is obvious that perpendicular LAY is half the chord of twice arc LAK and that perpendicular ḌḤ is half the chord of twice arc LḌ. So perpendicular LAY is about two parts, three minutes, and thirty-nine seconds, and perpendicular ḌḤ is about sixteen minutes and forty-five seconds, each being the halved chord of its arc, LAK or LḌ. Since line KM is parallel to line AG, line HF equals line LAY, and since line LN is parallel to line BD, line ZF equals line ḌḤ. So side HZ of the right triangle HFZ is known. Line HF times itself is about four parts, fourteen minutes, and forty-eight seconds, and line ZF times itself is four minutes and forty-one seconds. Line HZ, which subtends the right angle, times itself equals what you get by adding HF times itself and ZF times itself. So line HZ times itself is four parts, nineteen minutes, and twenty-nine seconds, and the root of that is two parts and four minutes and a half and a quarter. This is line HZ between the centers. On the scale on which a quarter of the circle around the right triangle HFZ is ninety degrees and its radius is sixty parts, arc HZ is about one degree and fifty-nine minutes. That is the full anomaly in the sun’s motion that these observations revealed.\footnote{“The two arcs KL and SM”: the arc meant is LA K, as the next words say and Nallino's translation has it. The greatest equation of the sun is 1;59,10 in al-Battānī's tables, and Ibn Yūnus gives the same value for him (Nallino).}

Next we set out to find the size of arc BṬ on the ecliptic, since once we know it, we know the size of the remaining arc ṬA. For point ʿ is the point of \Ar{67}farthest distance on the sun’s eccentric sphere: when we drew line HZ through the two centers and extended it to the ecliptic, it cut circle KLMN at point ʿ and the ecliptic at point Ṭ. We want to know the ratio of line HZ to line HṬ, which is the radius, and the size of arc BṬ on the ecliptic. We have already seen that line HZ is two parts and four minutes and a half and a quarter on the scale on which the radius is sixty parts. On the scale on which the radius is sixty parts, line HṬ is that same amount too, since it equals line HB. So line HṬ contains HZ about twenty-eight and a half and a third times. Again, since line FZ is as we found at first, if we make line HZ sixty parts, line FZ on that scale is about eight parts and four minutes. That is what it comes to when multiplied twenty-eight and a half and a third times. Or, if you like, multiply line FZ by line HṬ, the radius of the sphere. By the rule of multiplication the product comes to sixteen degrees and forty-five minutes. Divide that by line HZ, which we have seen is two parts and four minutes and a half and a quarter of a minute, and you get eight parts and four minutes. This is the sine of the measure of angle BHṬ, so arc BṬ is about seven degrees and forty-three minutes. It is clear, then, that the point of farthest distance on the eccentric sphere, point ʿ, lies seven degrees and forty-three minutes from the summer solstitial point toward the preceding signs along the ecliptic, at eighty-two degrees and seventeen minutes from the beginning of Aries. That is what we wanted to show.\footnote{The farthest distance (apogee) of the sun is thus at Gemini 22° 17′. Ptolemy (\emph{Almagest} III 4) put it at Gemini 5° 30′.}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.37pt] (100.39pt,111.20pt) circle[radius=91.75pt];
\draw[line width=1.33pt] (77.89pt,128.47pt) circle[radius=54.62pt];
\draw[line width=1.08pt] (100.60pt,202.94pt) -- (100.34pt,19.45pt);
\draw[line width=1.08pt] (8.64pt,110.97pt) -- (192.14pt,111.43pt);
\draw[line width=1.20pt] (78.29pt,183.09pt) -- (78.58pt,73.85pt);
\draw[line width=1.08pt] (23.27pt,128.28pt) -- (132.51pt,128.49pt);
\draw[line width=1.15pt] (27.15pt,166.46pt) -- (100.78pt,111.20pt);
\draw[line width=0.96pt] (78.31pt,177.45pt) -- (100.56pt,177.37pt);
\draw[line width=0.74pt] (26.64pt,128.29pt) -- (27.61pt,111.01pt);
\node[inner sep=0pt] at (99.24pt,216.90pt) {\normalsize A};
\node[inner sep=0pt] at (107.46pt,184.56pt) {\normalsize LA};
\node[inner sep=0pt] at (77.94pt,190.56pt) {\normalsize K};
\node[inner sep=0pt] at (71.34pt,173.34pt) {\normalsize Y};
\node[inner sep=0pt] at (20.46pt,170.94pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (35.94pt,151.50pt) {\LARGE ʿ};
\node[inner sep=0pt] at (139.38pt,128.82pt) {\normalsize N};
\node[inner sep=0pt] at (82.92pt,135.42pt) {\normalsize Z};
\node[inner sep=0pt] at (17.46pt,131.04pt) {\normalsize L};
\node[inner sep=0pt] at (199.44pt,114.42pt) {\normalsize D};
\node[inner sep=0pt] at (104.94pt,115.50pt) {\normalsize H};
\node[inner sep=0pt] at (70.08pt,118.50pt) {\normalsize F};
\node[inner sep=0pt] at (33.90pt,120.54pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (0.00pt,109.92pt) {\normalsize B};
\node[inner sep=0pt] at (19.44pt,102.96pt) {\normalsize Ḍ};
\node[inner sep=0pt] at (108.90pt,76.02pt) {\normalsize S};
\node[inner sep=0pt] at (78.72pt,65.94pt) {\normalsize M};
\node[inner sep=0pt] at (102.96pt,0.00pt) {\normalsize G};\end{tikzpicture}\end{center}

The observation we based this measurement on was made in the year one thousand one hundred and ninety-four of the era of Dhū l-Qarnayn. That was when we observed the sun’s motion from the beginning of Aries to the beginning of Cancer and to the beginning of Libra.\footnote{That year began on 1 September 882 (Nallino).}

What we still have to do is divide this anomaly among the degrees of the signs, find the share of it for each degree, one degree at a time, and enter it in the tables so that we can easily find the equation of the sun’s motion when we need it. Ptolemy has shown and made it clear that unequal motions can be seen \Ar{68}and conceived in two ways. One is to imagine that a planet has a sphere with the same center as the ecliptic, and that on this sphere another sphere is hung, whose center travels along the circle of the first sphere and goes around it. This second sphere is a lesser sphere that does not enclose the earth. It is the greater sphere that carries the center of the lesser sphere in the order of the signs, by the amount of the motion in longitude known for the planet in the direction in which the signs follow one another, whichever of these two directions it may be. The planet itself moves on the epicycle, which is the lesser sphere, either in the preceding direction or in the following direction; or it is this lesser sphere that carries the planet in one of the two directions, again whichever it may be. This motion is the motion of the planet’s own anomaly. The second of the two ways just mentioned is to imagine that a planet has a sphere with the same center as the ecliptic and another sphere of the same size whose center is not the center of the first sphere but is displaced from it. Its circle cuts the circle of the first sphere in two places, and the planet is on this eccentric sphere. Either the sphere carries the planet around or the planet goes around on it. Whichever of the two ways you imagine, it comes to the same thing for this anomaly and for what appears of it. We begin with the first way and draw a diagram for it.\footnote{\emph{Almagest} III 3. The “sphere” on which the epicycle is carried is the circle of the deferent.}\NoteComma \footnote{The greater sphere moves in the order of the signs only. The words about two directions belong to the motion on the epicycle, which is described next.}

We draw a diagram of the circle of the ecliptic, marked ABGD, with center H. To begin, we put the center of the epicycle at point A, draw a circle for the epicycle marked ṬZ, and draw diameter AG and extend it to point Ṭ, the point of farthest distance on the epicycle. We put the sun at point Z on the epicycle and draw from it a perpendicular to line AṬ, marking its end M. We also draw line AZ, which equals line AṬ, since each is a radius of the circle of the epicycle. What we said earlier in this chapter made it clear that the radius of the epicycle is line HZ as found in the first figure, and it is clear that it is two parts and four minutes and a half and a quarter. Now that what we have described is clear, take the sun to move on the epicycle against the order of the signs, that is, in the preceding direction, or take the epicycle to move the sun in that direction, by the same amount each day as the sun’s mean motion in a day, on the scale on which the circle of the epicycle is three hundred and sixty degrees. The sun’s mean motion as seen by measurement is the motion of the center of the epicycle in the following direction. This is also the motion set on the scale on which the circle \Ar{69}ABGD is three hundred and sixty degrees. Next we take arc ṬZ between the sun and the point of farthest distance on the epicycle to be thirty degrees on the scale on which the epicycle is 360°. We draw line HZ in this figure and set out to find the arc corresponding to line ZM, which is the anomaly in the sun’s motion there. We have already seen that line HA is the radius of the parecliptic sphere, the one made like the ecliptic, and that, on the scale we have used for the calculation, it measures sixty parts when diameter AG is one hundred and twenty. So line HṬ, from the center of the parecliptic sphere to the point of farthest distance on the epicycle, where the motion on the epicycle begins, is 62° 4′ 45″. Since triangle ZMA is right-angled, AZ times itself equals AM times itself and ZM times itself added together. Angle MAZ is known, so line ZM is known. Once line ZM is known, line AM, the remaining side of the triangle, is known. It is the sine of what angle ZAṬ and arc ZṬ lack of a quarter of the circle. So the length of line HM is known. Triangle ZMH is right-angled, and line HZ subtends its right angle and is therefore known. Thus the length of line ZM in relation to it is known, and the arc corresponding to ZM is the arc of the anomaly. If arc ZṬ is thirty degrees, as stipulated, its halved chord is also thirty parts on the scale on which line AZ, the radius, is sixty parts. But on the scale on which line AZ is two parts and four minutes and a half and a quarter, line ZM is one part, two minutes, and twenty-two and a half seconds. On that scale the remaining line AM is one part, forty-eight minutes, and two seconds, and on that scale too, line HM is sixty-one parts, forty-eight minutes, and two seconds. So it is clear [that line HZ] is about sixty-one degrees, forty-eight minutes, and thirty-five seconds. But on the scale on which line HZ is just sixty parts, line ZM is one part and thirty-three seconds, and the arc corresponding to it is about fifty-seven minutes and forty-nine seconds. That is the size of arc ṬZ, which is the anomaly in the sun’s motion. So arc ʿA on the ecliptic is twenty-nine degrees, two minutes, and eleven seconds. Arc ʿA on the ecliptic had been thirty degrees, because the center of the epicycle had moved from point ʿ to point A just as the sun had moved on the epicycle from point Ṭ to point Z.\footnote{The parecliptic sphere (\emph{al-falak al-mumaththal bi-falak al-burūj}, “the sphere made like the ecliptic”) is the sphere concentric with the ecliptic, in the plane of which the deferent lies (Nallino). “The arc corresponding to line ZM” is the arc of the circle about the right-angled triangle of which ZM is the sine. The words in brackets are supplied by Nallino.}\NoteComma \footnote{Arc ṬZ was set at thirty degrees. The anomaly of 57 minutes and 49 seconds is the arc that belongs to line ZM, seen from the center H.}\NoteComma \footnote{The letters ʿA stand for two arcs: for the mean motion, which is thirty degrees, and for the true motion, which is smaller by the anomaly.}

We also put the center of the epicycle at point B and draw about it a circle for the epicycle marked ḤYQ. We put the sun at point Ḥ on it and take arc QḤ, which the sun has traversed from point \Ar{70}Q, the farthest distance, to be one hundred and fifty degrees. That leaves arc YḤ, from the sun’s position to the point of nearest distance, at thirty degrees again. We draw line HḤ and perpendicular ḤK. It is again clear that triangle BKḤ and triangle ḤKH are both right-angled and that each of the sides BḤ and BH is known. BḤ is the radius of the epicycle, and BH is the radius of the ecliptic. Angle ḤY and arc ḤY are given, so perpendicular ḤK is also known. If arc ḤY is thirty degrees, as stipulated, its halved chord is thirty parts too. The arc corresponding to KB, which completes the quadrant, is sixty, and its sine is fifty-one parts, fifty-seven minutes, and forty-one seconds. So on the scale on which line BḤ is two parts and four minutes and a half and a quarter, perpendicular KḤ is one part, two minutes, and twenty-two and a half seconds. The remaining line BK on that scale is one part, forty-eight minutes, and two seconds. So line HK is about fifty-eight degrees, eleven minutes, and fifty-eight seconds.\footnote{The angle meant is ḤBY, the angle at the center of the epicycle that stands on arc ḤY.}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.46pt] (113.42pt,94.15pt) circle[radius=75.13pt];
\draw[line width=1.33pt] (113.43pt,169.38pt) circle[radius=31.40pt];
\draw[line width=1.33pt] (38.41pt,94.53pt) circle[radius=31.64pt];
\draw[line width=1.20pt] (113.68pt,200.78pt) -- (113.30pt,19.02pt);
\draw[line width=1.21pt] (113.67pt,194.35pt) -- (132.83pt,194.07pt);
\draw[line width=1.29pt] (113.62pt,169.32pt) -- (132.98pt,193.95pt);
\draw[line width=1.29pt] (132.78pt,194.11pt) -- (113.46pt,92.67pt);
\draw[line width=1.20pt] (6.77pt,94.19pt) -- (113.46pt,94.52pt);
\draw[line width=1.15pt] (38.38pt,94.29pt) -- (61.89pt,115.75pt);
\draw[line width=1.20pt] (62.06pt,115.56pt) -- (62.10pt,94.36pt);
\draw[line width=1.26pt] (61.63pt,116.03pt) -- (113.46pt,94.30pt);
\draw[line width=1.22pt, dash pattern=on 2.95pt off 0.55pt] (60.37pt,40.95pt) -- (166.46pt,147.36pt);
\node[inner sep=0pt] at (114.78pt,214.26pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (139.68pt,196.02pt) {\normalsize Z};
\node[inner sep=0pt] at (109.08pt,191.04pt) {\normalsize M};
\node[inner sep=0pt] at (109.56pt,162.12pt) {\normalsize A};
\node[inner sep=0pt] at (176.40pt,149.58pt) {\LARGE ʿ};
\node[inner sep=0pt] at (39.84pt,133.98pt) {\normalsize F};
\node[inner sep=0pt] at (68.22pt,122.16pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (0.00pt,96.54pt) {\normalsize Q};
\node[inner sep=0pt] at (30.18pt,87.54pt) {\normalsize B};
\node[inner sep=0pt] at (59.82pt,85.80pt) {\normalsize K};
\node[inner sep=0pt] at (76.44pt,86.28pt) {\normalsize Y};
\node[inner sep=0pt] at (119.94pt,93.96pt) {\normalsize H};
\node[inner sep=0pt] at (195.60pt,97.26pt) {\normalsize D};
\node[inner sep=0pt] at (56.64pt,35.88pt) {\normalsize N};
\node[inner sep=0pt] at (115.80pt,0.00pt) {\normalsize G};\end{tikzpicture}\footnote{In the figure the sun on the first epicycle is printed “\AR{ن}”, N; the text calls it Z (\AR{ز}). The dashed line Nʿ is the diameter of the ecliptic parallel to the line of the farthest and the nearest distance; F is not named in the text.}\end{center}

As for line HḤ, it therefore comes to nearly fifty-eight parts, twelve minutes, and thirty-four seconds. But on the scale on which line HḤ is sixty parts, perpendicular KḤ is one part, four minutes, and seventeen seconds, and the arc corresponding to it is one degree, one minute, and twenty-four seconds on the scale on which the circle around the right triangle BKḤ is 360°. This is the arc of the anomaly, which is arc ḤY. So arc NB on the ecliptic is thirty-one degrees, one minute, and twenty-four seconds. That is what we wanted to show.\footnote{For the arc NB the codex has FB; the reading NB is Nallino's.}\NoteComma \footnote{Nallino's Latin has 32 seconds, and the computation gives 58;12,31; the Arabic text has 34.}\NoteComma \footnote{The arc of the anomaly is the arc that belongs to KḤ in the circle around triangle ḤKH, whose side HḤ has just been made sixty parts. Arc ḤY was set at thirty degrees.}

He said: We also show it in the second way, as it is seen on the eccentric sphere. We draw a circle for the ecliptic marked ABG, with diameter AG and center H, and a circle for the eccentric sphere marked ZMḤ, with its center at point Ṭ. Diameter AG passes through both centers, so that point Z is the farthest distance from the parecliptic sphere, the one made like the signs, and point Ḥ the nearest distance from it. To begin, we take the position of the \Ar{71}sun on the eccentric sphere to be point M, and arc ZM, which the sun has traversed on the eccentric sphere, to be thirty degrees. Angle ZṬM is therefore thirty degrees too, and line HṬ between the centers has already been shown to be two parts and four minutes and a half and a quarter of a minute. With the figure as we have drawn it, we draw line ṬM, the radius of the eccentric sphere, and line HM, extend line ṬM straight to point L, and draw from point L a perpendicular to ML, the perpendicular LH. Triangle ṬLH is right-angled, and its angle LṬH equals the stipulated angle ZṬM. The arc corresponding to HL in the circle around triangle ṬLH is thirty degrees if the circle is three hundred and sixty, and its halved chord is thirty parts too, on the scale on which the distance between the centers, line ṬH, is sixty parts. Line LṬ, for what remains to complete the quadrant, is fifty-one degrees, fifty-seven minutes, and forty-one seconds, since arc LṬ is what remains to complete the quadrant, and that is sixty degrees. But on the scale on which line ṬH between the centers is two parts and four minutes and a half and a quarter, line HL is one part, two minutes, and twenty-two and a half seconds, and line LṬ, for what remains to complete the quadrant, is one part, forty-eight minutes, and two seconds. So the whole line LM is sixty-one parts, forty-eight minutes, and two seconds. Triangle MLH is right-angled, so line HM, which subtends its right angle, is known: it is 61° 48′ 35″. But on the scale on which line HM is sixty parts, HL is one part and thirty-three seconds, and the arc corresponding to it is 0° 57′ 49″ if the circle around triangle ṬLH is 360°. So the remaining arc AB on the ecliptic is about 29° 2′ 11″.\footnote{The translation reads “33 seconds” with the codex. Nallino prints “33 minutes”. The codex is right: HL is 1;2,22½ × 60 / 61;48,35 = 1;0,33 parts, the value found for the same line ZM in the first way, and only this gives the arc 0;57,49 that follows.}\NoteComma \footnote{The circle meant is the one around triangle MLH, since it is the side HM of that triangle that has just been made sixty parts.}

We also put the sun at point D on the sun’s eccentric sphere and take arc ZD to be one hundred and fifty. This leaves arc DḤ, from the sun’s position to the nearest distance, at thirty degrees again. We draw lines HK and ṬD, each a radius of its sphere, and also perpendicular HS. Since triangle ṬSH is right-angled and its side HṬ between the centers is known, as are side HS and angle DṬḤ, side ṬS and the remaining angle ṬHS are known. So the remaining line DS is known, and HD, which subtends the right angle of the right triangle HSD, is known. For arc DḤ and angle ḤṬD are given and known: the measure, as we have seen, is thirty degrees, and the halved chord is thirty parts too. Likewise, arc HS in the circle around the right triangle HSṬ is thirty if this circle is 360°, and its halved chord, \Ar{72}which is perpendicular HS, is thirty parts too on the scale on which line HṬ is sixty parts, the radius of this circle. But on the scale on which line ṬH is two parts and four minutes and a half and a quarter, perpendicular HS is one part, two minutes, and twenty-two and a half seconds. So line SṬ, the side that remains to complete the triangle, is one part, forty-eight minutes, and two seconds. Line ṬD is the radius of the eccentric sphere, and it is sixty. When SṬ is taken from it, line SD is left at fifty-eight parts, eleven minutes, and fifty-eight seconds. So line HD, which subtends the right angle of triangle HSD, comes to nearly fifty-eight parts, twelve minutes, and thirty-four seconds. But on the scale on which line HD is sixty parts, perpendicular HS is one part, four minutes, and seventeen seconds, and the arc corresponding to it is one degree, four minutes, and twenty-four seconds. That is the size of the anomaly. So arc KG on the ecliptic is about thirty-one degrees, one minute, and twenty-four seconds. This is enough for this anomaly. That is what we wanted to show.\footnote{The text has “one degree, four minutes, and twenty-four seconds” for the arc of the anomaly; the arc whose sine is 1;4,17 is 1;1,24, as in the first way, and the 31;1,24 that follows requires it (so Nallino's translation).}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.38pt] (79.48pt,71.89pt) circle[radius=71.62pt];
\draw[line width=1.35pt] (122.30pt,71.67pt) circle[radius=71.67pt];
\draw[line width=1.20pt] (7.86pt,72.56pt) -- (193.97pt,71.25pt);
\draw[line width=1.30pt] (12.66pt,46.11pt) -- (117.49pt,86.89pt);
\draw[line width=1.33pt] (117.49pt,86.89pt) -- (122.61pt,71.75pt);
\draw[line width=1.29pt] (12.67pt,46.09pt) -- (122.28pt,71.75pt);
\draw[line width=1.28pt] (79.67pt,72.05pt) -- (146.11pt,45.62pt);
\draw[line width=1.31pt] (122.25pt,71.75pt) -- (170.61pt,18.72pt);
\draw[line width=1.25pt] (123.04pt,71.75pt) -- (116.69pt,57.33pt);
\node[inner sep=0pt] at (115.86pt,96.02pt) {\normalsize L};
\node[inner sep=0pt] at (46.74pt,79.40pt) {\normalsize A};
\node[inner sep=0pt] at (79.02pt,81.32pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (126.36pt,75.74pt) {\normalsize H};
\node[inner sep=0pt] at (205.50pt,69.32pt) {\normalsize G};
\node[inner sep=0pt] at (0.00pt,69.14pt) {\normalsize Z};
\node[inner sep=0pt] at (159.06pt,63.86pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (61.38pt,50.84pt) {\normalsize B};
\node[inner sep=0pt] at (114.42pt,50.84pt) {\normalsize S};
\node[inner sep=0pt] at (151.74pt,48.38pt) {\normalsize D};
\node[inner sep=0pt] at (8.70pt,40.40pt) {\normalsize M};
\node[inner sep=0pt] at (176.46pt,15.62pt) {\normalsize K};\end{tikzpicture}\footnote{In the figure the point at the right end of the line of the centers is printed “\AR{ب}”, B, a second time; the text calls it G (\AR{ج}).}\end{center}

He said: This is how we worked it out degree by degree and entered it in the tables, starting at the point of farthest distance. The single equation of the moon and the mean equation of the planets are worked out by the same procedure. The mean equation, when its halved chord is taken, is the radius of each planet’s epicycle, and the same course is then followed in dividing it up. Whenever you want to do this by calculation, look at the degrees the planet, the sun, or the moon traverses on the epicycle from the point of farthest distance. This is the anomaly mentioned for the sun, the moon, and the other planets. If this anomaly is less than 180°, work with it; if it is greater than 180°, subtract it from 360° and work with what remains. Here is how to do it. Take the degrees that come out by one or the other of these two ways. If the number is less than 90°, take its sine and the sine of what remains to make 90°. Multiply each of the two sines by the radius of the planet’s epicycle, which is the halved chord of the full equation, and divide each product by the radius. Add the result for the sine of the complement of the degrees to \Ar{73}sixty, the radius. Multiply the sum by itself, and add the result for the sine of the degrees, also multiplied by itself. Take the root of the sum and keep it. Then go back again to the result for those degrees, multiply it by the radius, and divide it by the root you kept. If the degrees you are working with are more than ninety, take ninety away from them, then take the sine of what remains and the sine of what is needed to bring it up to ninety. Multiply each of the two sines by half the epicycle and divide each product by the radius. Subtract the result for the degrees from sixty. Multiply what is left by itself and add the result for the complement of the degrees, multiplied by itself. Take the root of the sum and keep it. Then go back again to the result for the complement of the degrees, multiply it by the radius, and divide it by the root you kept. Take the arc for the result. The arc you get by whichever of the two ways applies to you—I mean the first way, from dividing the first part, or the way from dividing this second part—is the share of the anomaly in the motion of whichever planet you chose, for the degrees of the anomaly you worked with. It is the planet’s equation. The radius of the sun’s epicycle is 2° 4′ 45″, the radius of the moon’s epicycle 5° 15′, the radius of Saturn’s epicycle 6° 29′ 50″, the radius of Jupiter’s epicycle 11° 30′ 0″, the radius of Mars’s epicycle 39° 27′ 22″, the radius of Venus’s epicycle 43° 9′ 0″, and the radius of Mercury’s epicycle 22° 30′ 30″. This is among what the observations have made clear and the calculation agrees with. It is the halved chord of the mean equation for all the planets, inshallah.\footnote{“Anomaly” renders al-Battānī's \emph{ḥāṣṣa}, the portion of motion that falls to the star on its epicycle; most other astronomers call it \emph{al-khāṣṣa}, “the proper [motion]” (Nallino's glossary). In modern terms, with r the radius of the epicycle and a the anomaly, the rule is sin q = r sin a / √((60 + r cos a)² + (r sin a)²), the radius being 60; it is exact, and its second form, for a > 90°, is the same rule written with a − 90°. The single equation of the moon is its first anomaly; the mean equation of a planet is the equation produced by its epicycle at its mean distance.}\NoteComma \footnote{Nallino corrects the codex in four of the radii: the sun (codex 2;5,45), the moon (6;15), Mars (19;25,22) and Mercury (29;30,30). For Mars the printed text has 39;25,22; the translation follows his emendanda, printed in Part II, and his translation, which read 39;27,22. Ptolemy's values, in the same parts, are: sun 2;30 (the eccentricity), moon 5;15, Saturn 6;30, Jupiter 11;30, Mars 39;30, Venus 43;10, Mercury 22;30.}\NoteComma \footnote{The radius of the epicycle is meant, as in the case of less than ninety degrees.}
\UnitHead{Chapter 29}{29}{On finding how days with their nights differ and converting one kind to the other}{\ArRep{73}}{Chapter 29. On finding how days with their nights differ and converting one kind to the other}

He said: Many people, and the public at large, suppose that days with their nights are equal in duration. I mean that to them each day with its night is twenty-four hours. But in fact this is not so, for one mean day with its night is the rising of all three hundred and sixty times of the equator from the horizon circle or the meridian circle, plus the times of the equator that also \Ar{74}rise with the fifty-nine minutes the sun travels by its mean motion over the day and night. One unequal day with its night is one in which all three hundred and sixty times of the equator rise, plus what rises with the sun’s unequal motion over the day and night, and that motion must be either more or less than fifty-nine minutes. A start from the horizon circle changes and varies in each place as the ascensions of the signs vary there, whereas a start at noon stays the same, without change or variation, since the signs rise in the same way at the meridian circle in every locality. So in calculations for the planets and in working out their positions, days are taken to begin not at sunrise or sunset but at noon or midnight. Moreover, all the motions entered for the planets in the tables were based only on mean days of equal duration. If the accumulated difference between unequal days with their nights and mean days with their nights is left out, it is not large enough in the motion of the sun and the other planets to cause a perceptible error, but for the moon it is very apparent, because the moon moves so quickly.

For the greatest difference that accumulates between unequal days and mean days is close to half an hour, and in that interval the moon sometimes moves eighteen minutes. As for the difference between days that exceed mean days and those that fall short of them, it is twice that. This difference has two sources: one is the anomaly of the sun’s motion, which is the equation, and the other is the anomaly in the passage of the signs through the middle of the sky, since they do not all rise there by the same amount. The most that accumulates from the anomaly of the sun’s motion is close to three degrees and a quarter and a tenth, and at that point the most that accumulates from the passage of the signs through the middle of the sky is close to four degrees and a quarter and a fifth. The two sources together give seven degrees and forty-eight minutes, or about half an hour and a fifth of a tenth of an equal hour. The range of decrease is from about two-thirds of the way through Aquarius to near the beginning of Scorpio, and the range of increase is from near the beginning of Scorpio to about two-thirds of the way through Aquarius.\footnote{This is the inequality that is now called the equation of time. Al-Battānī counts it from its least value: 7;48 times of the equator are 31 minutes of an hour, close to the range of about 31 minutes over which the equation of time varies.}

We have set down the mean motions in the tables in this book, taking the sun’s position to be at eighteen degrees and nineteen minutes by its mean motion and at twenty degrees of Aquarius by the true motion it is seen to follow. It is against this day with its night that you measure the remaining days of the year in \Ar{75}this book.

He said: If you want to convert unequal days into the mean days you use to find the mean motions from the tables, take the interval from the sun’s assumed first mean position to the second position it reaches by the same mean motion, and keep the number of degrees you find. Then also take the interval from the first true position it occupied to the second position it reaches, again by its true motion, measuring that interval in times of the ascensions of the signs in the right sphere. If the number of these times is greater than the number of degrees of mean motion you kept, find how much of an equal hour the excess between them comes to, and add that amount to the given unequal days. If the number of times is smaller, subtract the excess from those days. What the days come to after you add to them or subtract from them is the result of converting unequal days to mean days, whichever of the two intervals you are using—I mean from noon or from midnight, whichever time you take as the start of the days for the calculation. If you want to convert from the mean days that come from the tables to the actual unequal days, do the reverse: add that excess to the mean days when the number of times is smaller, and subtract it from them when the number of times is greater. What the mean days come to after the addition or subtraction is the result of converting mean days to actual unequal days.

With this root, which we have established in this book from the assumed position of the sun, the number of times is always the smaller until a long period has passed, during which the sun’s apogee shifts considerably from the position where we found it on the ecliptic, and so the contribution from the anomaly of the sun’s motion changes. Since things are as we have described them, we added 18′ to the moon’s mean position at the root of the calculation and took for each degree of the signs its share of the amount by which days with their nights differ. We entered it in the tables of ascensions in the right sphere, in the column that follows the ascensions for each sign. When we take from there the entry opposite the sun’s true degree, find how much of an equal hour it amounts to, and subtract it from the unequal days, what remains is the mean days we use to find the motions from the tables. When it is added to the mean days, the total is the unequal days found by measurement.\footnote{The root of the computation is the epoch of the tables.}
\UnitHead{Chapter 30}{30}{On the description of the moon’s spheres and the anomalies of its motions, the waxing and waning of its light, the causes of the two kinds of eclipse, and the distances of the two luminaries from the center of the earth, their diameters, and the size of their bodies when compared with the earth}{\footnote{The last words, “with the earth”, are Nallino's conjecture: only the tops of the letters can be read in the codex.}\Ar{76}}{Chapter 30. On the description of the moon\9040\031s spheres and the anomalies of its motions, the waxing and waning of its light, the causes of the two kinds of eclipse, and the distances of the two luminaries from the center of the earth, their diameters, and the size of their bodies when compared with the earth}

He said: When the moon’s motions were examined, it was found to have two anomalies. One is single in itself and shows itself on its own, according to the moon’s position on its epicycle, only at times of conjunction and opposition with the sun as given by the mean motions of the sun and moon. The second anomaly shows itself on account of the moon’s distances from the sun. It combines with the first anomaly, and the two act together. We can understand this fully through a proof using geometrical lines, by conceiving of the moon as having four spheres. One is the parecliptic sphere corresponding to the ecliptic, lying directly beneath it, moving with it without swerving from it, and having the same center as the ecliptic. The second sphere is inclined from it toward the north and south. It is as large as this parecliptic sphere corresponding to the ecliptic, and the two have the same center. Its greatest inclination to either side is about five degrees, which is how far the moon gets from the belt of the signs in latitude. The motion of this inclined sphere against the order of the signs is nearly three minutes a day. This is the motion of the two nodes. One is called the Head, from which the passage of the moon in latitude is toward the north. The other is called the Tail, from which the passage of the moon is toward the south. These two nodes are where the inclined sphere and the parecliptic sphere corresponding to the ecliptic intersect.

Inside this inclined sphere is a third sphere whose center lies apart from the centers of the two spheres. It is attached to the inclined sphere and touches it at a point, which is its highest point. That point is called the farthest distance from the earth. This third sphere moves inside the inclined sphere against the order of the signs by nearly eleven degrees and twelve minutes a day. There is a fourth sphere, called the moon’s own epicycle, whose center lies on the circle of the eccentric sphere. This center moves along the circle of the eccentric sphere in the order of the signs by nearly twenty-four degrees and twenty-three minutes. It begins its motion at the point of farthest distance of the eccentric sphere, taken to be at the mean position of the \Ar{77}sun. That is why the center of the epicycle falls on the point of farthest distance twice in a lunar month, once at mean conjunction and once at opposition. The moon moves along the circle of the epicycle by nearly thirteen degrees and four minutes a day, beginning at the point of farthest distance as seen from the center of the eccentric sphere and going against the order of the signs on the epicycle. Now since the center of the epicycle falls on the circle of the inclined sphere at these two times, as we have said, there is nothing in this arrangement to prevent the center of the epicycle from moving on the circle of the inclined sphere by about thirteen degrees and fourteen minutes a day. This is its motion in latitude. The node at the intersection of the two spheres takes it back against the order of the signs by the three minutes we said were the motion of the inclined sphere. That leaves its motion in longitude in the order of the signs at about thirteen degrees and eleven minutes a day, and the moon’s motion on the epicycle is the first motion mentioned.\footnote{The daily motions are Ptolemy's, rounded. The 24;23 is twice the daily excess of the moon's motion in longitude over the sun's, and the eccentric moves back by 24;23 − 13;14 + 0;3 = 11;12 (Nallino). The 13;4 is the daily motion in anomaly, 13;3,53,56,… in \emph{Almagest} IV 3.}

It is clear from what we have described that at these two times nothing enters into the moon’s motion from the eccentric sphere, since the moon is not then at a distance from the mean position of the sun or the point opposite it. So none of the second anomaly mixes with the single anomaly then, not until the moon draws away from the sun. At those distances the second anomaly, which comes from the eccentric sphere, combines with it according to the moon’s distances from the sun. Here is the figure of the moon’s four spheres. From a drawing of them like this, the proof will be clear to you.
\par\begin{center}\begin{tikzpicture}\draw[line width=1.41pt] (107.64pt,118.39pt) circle[radius=97.13pt];
\draw[line width=1.33pt] (107.48pt,137.62pt) circle[radius=77.67pt];
\draw[line width=1.31pt] (107.88pt,215.33pt) circle[radius=22.66pt];
\draw[line width=1.23pt] (50.56pt,84.92pt) circle[radius=23.26pt];
\draw[line width=1.21pt] (107.57pt,60.23pt) circle[radius=22.48pt];
\draw[line width=1.41pt, dash pattern=on 3.55pt off 0.46pt] (107.59pt,137.10pt) circle[radius=97.08pt];
\draw[line width=1.20pt] (107.97pt,237.99pt) -- (107.33pt,21.26pt);
\draw[line width=1.23pt] (107.62pt,117.74pt) -- (82.07pt,228.17pt);
\draw[line width=1.29pt] (107.67pt,136.04pt) -- (115.72pt,123.45pt);
\draw[line width=1.04pt] (115.72pt,123.45pt) -- (107.62pt,119.05pt);
\draw[line width=1.24pt] (107.67pt,137.43pt) -- (50.05pt,84.20pt);
\draw[line width=1.25pt] (107.62pt,118.63pt) -- (30.79pt,72.67pt);
\draw[line width=1.26pt] (107.62pt,118.49pt) -- (46.49pt,42.92pt);
\draw[line width=1.26pt] (107.62pt,118.86pt) -- (80.35pt,52.34pt);
\draw[line width=1.14pt] (107.45pt,60.49pt) -- (87.56pt,70.47pt);
\draw[line width=1.15pt] (107.90pt,214.90pt) -- (86.42pt,209.35pt);
\draw[line width=1.06pt] (50.82pt,84.65pt) -- (68.95pt,70.69pt);
\draw[line width=1.15pt, dash pattern=on 3.03pt off 0.70pt] (27.91pt,79.63pt) -- (107.56pt,99.44pt);
\node[inner sep=0pt] at (104.46pt,222.00pt) {\normalsize A};
\node[inner sep=0pt] at (81.96pt,201.66pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (116.82pt,184.44pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (112.86pt,141.78pt) {\normalsize Z};
\node[inner sep=0pt] at (0.00pt,125.58pt) {\normalsize B};
\node[inner sep=0pt] at (212.52pt,130.74pt) {\normalsize D};
\node[inner sep=0pt] at (122.52pt,125.70pt) {\normalsize L};
\node[inner sep=0pt] at (112.20pt,115.08pt) {\normalsize H};
\node[inner sep=0pt] at (68.34pt,112.86pt) {\normalsize Ḍ};
\node[inner sep=0pt] at (24.84pt,83.66pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (50.24pt,76.26pt) {\normalsize M};
\node[inner sep=0pt] at (28.24pt,69.31pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (81.72pt,74.28pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (114.36pt,73.02pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (68.59pt,61.16pt) {\normalsize K};
\node[inner sep=0pt] at (99.84pt,54.16pt) {\normalsize F};
\node[inner sep=0pt] at (41.58pt,38.04pt) {\normalsize N};
\node[inner sep=0pt] at (115.68pt,34.50pt) {\normalsize S};
\node[inner sep=0pt] at (108.84pt,0.00pt) {\normalsize G};\end{tikzpicture}\footnote{The dashed circle about Z, as large as the circle of the ecliptic, is not mentioned in the text; Schiaparelli found no use for it (Nallino's commentary). The point L and the lines ZL and LH belong to the computation on p. 80.}\end{center}

He said: I drew a circle for the parecliptic sphere corresponding to the ecliptic, with ABGD on it and H at its center. I drew a circle for the inclined sphere with ABGD on it too, and let point H be its center as well. That is how it lies in the globe that turns on its two poles. We draw diameter AS and mark on it the center of the eccentric sphere at point Z, between the center of the two spheres and the mark A. About center Z we draw a circle for the eccentric sphere, with AMF on it, traced at distance AZ. We take arc AM to be the \Ar{78}motion of the center of the epicycle from point A, which is the point of farthest distance and the position of the sun, to point M, as far as we please. We take point M as the center of the epicycle and draw around it a circle for the epicycle with ḤṬḌK on it. We draw the two lines HMṬ and ZMḤ. Point Ṭ on the epicycle is then the position of the farthest distance as seen from point H, which is the center of the earth and the center of the ecliptic. And Ḥ is the position of the true farthest distance as seen from center Z, I mean from the center of the eccentric sphere. It is clear that arc ṬḤ is the anomaly in the moon’s own motion on its epicycle. This is the anomaly entered in the third column of the tables for the moon’s equation. We take the moon’s motion on the epicycle to be from point Ḥ to point Ṭ and then to Ḍ, and put the position it has reached on the epicycle at the mark K. We draw line HKN tangent to the epicycle and draw line MK, which is the radius of the displaced epicycle, with its center displaced by its distance from point A on the eccentric sphere. Since the moon is on the tangent to the epicycle, the radius of the epicycle is the whole single anomaly together with as much of the second anomaly as combines with it according to the moon’s distance from the sun, which is point A. And it is clear in this figure that when the moon is in the first half of the epicycle, the half with ḤṬḌ on it, its true position on the ecliptic as seen from center H is less than its mean position in longitude, which is the position of the center of the epicycle. That is why the equation is subtracted from the moon’s mean position when the anomaly is less than one hundred and eighty degrees. When it is in the second half, the half with ḌKḤ on it, its true position is greater than its mean position on the ecliptic. So when its anomaly is greater than half a revolution, the equation is added to the moon’s mean position, inshallah.\footnote{In the printed figure the line from H through M ends at Ḥ, and Ṭ lies on the dashed line drawn through M from the point of the diameter that is as far from H as Z is, on the other side. The true farthest distance of the epicycle is seen from that point in Ptolemy's theory (\emph{Almagest} V 5), and al-Battānī himself uses it on p. 82. The text, with the codex and Plato of Tivoli, draws HMṬ and ZMḤ instead and has the true farthest distance seen from the center Z of the eccentric; Nallino's translation, following Schiaparelli, corrects the text to agree with the figure. The arc ṬḤ is the same in either reading.}\NoteComma \footnote{The “displaced” radius of the epicycle is its radius measured in parts of which the distance of its center from the earth, HM, is 60; it grows as the center moves from A towards F: 5;15 at A, 7;12 at the doubled distance of 120, about 8 at F, as is shown below.}

As for the single equation that appears at times of conjunction and opposition and is entered in this book of ours in the second column of the tables of the equation, we have explained how to calculate it, following the method we used to calculate the sun’s equation and divide it up in the tables. The greatest that this single anomaly of the moon we have mentioned comes to is five degrees and one minute. Its sine, which is then the radius of the epicycle, is about five and a quarter parts. This is the ratio of the sixty that make up the radius to the five and a quarter parts. This is what Ptolemy gave, and he showed it from eclipses of the moon, in which the true position of the moon must of necessity be opposite the true position of the sun \Ar{79}as seen on the ecliptic. The interval between the moon’s position as given by its mean motion and the degree opposite the sun’s true degree is then the single anomaly in the moon’s motion, according to the moon’s position on the epicycle. In this way the whole of this single anomaly becomes known. We too have observed many eclipses of the moon and ascertained their exact times and middles, and we found the amount of this single anomaly to be as we have described.\footnote{\emph{Almagest} IV 6. The single equation is computed as the equation of the sun is in chapter 28.}

As for the second anomaly, which comes from the moon’s distance from the sun, the greatest they found it to reach is about two and two-thirds degrees. When it combines with the five degrees and one minute of the single anomaly, the two anomalies together come to about seven degrees and forty minutes. This happens when the center of the epicycle is at point F, half a circle of the sphere away from point A. The radius of the displaced epicycle is then nearly eight parts, which is the sine of seven and two-thirds degrees. From what we have described it is clear that line HZ between the two centers is ten parts and nineteen minutes. The proof is as follows. About point A, the farthest distance on the eccentric sphere, we again draw a circle for the epicycle with ṬḤ on it. We draw line HṬ tangent to the epicycle and draw line AṬ. Since the moon is on the tangent, it reaches the full single anomaly, which has been shown to be 5° 1′ on the scale on which the four right angles are 360°. Its sine is 5;15 on the scale on which the radius is sixty parts, that radius being the radius of the inclined parecliptic sphere in this figure. Again, we make the mark F, the point of nearest distance on the eccentric sphere, the center of the epicycle. We draw a circle about it for the epicycle with ṬḤ on it again, and draw line HṬ tangent to the epicycle and line FṬ. Since the moon is on the tangent, I mean at Ṭ, it reaches the full amount of both anomalies, which is 7° 40′, with a sine of about 8 on the scale on which the four right angles are 360° and the radius is 60. That radius is line HA. Line FṬ is equal to line AṬ, and it has already been shown that line AṬ is five and a quarter parts on the scale on which line HA is sixty parts. Now the center of the epicycle has come to a position where the measurement changes because it is close to point H, the center of the earth and the point of true sight. So the radius as seen by measurement becomes nearly eight parts on the scale on which line HA is sixty. On the scale, then, on which the eight parts are sixty \Ar{80}parts, the five and a quarter parts are thirty-nine degrees and twenty-two minutes. That is the length of line HF, from the center of the earth to the point of nearest distance on the eccentric sphere. So too, taking this ratio the other way round, on the scale on which the eight parts are five and a quarter parts, the sixty parts are thirty-nine parts and twenty-two minutes. Now that it is clear that the length of line HF is 39;22 parts, if it is added to line HA, which is sixty, it comes to 99;22, the whole diameter of the eccentric sphere. Taking half of that gives 49;41 for the radius of the eccentric sphere.\footnote{The greatest second anomaly is Ptolemy's (\emph{Almagest} V 3), and so is the distance between the centers (V 4). His extreme equations of the moon, 5;1 at the syzygies and 7;40 at the quadratures, compare with the modern 5;2 and 7;34 (Schiaparelli, in Nallino's commentary); the second anomaly is the inequality now called the evection.}\NoteComma \footnote{“Half” is supplied by Nallino. After “the point F” Plato of Tivoli has “which is the nearest distance of the eccentric sphere”, words that Nallino takes to have fallen out of the codex. At the end of the paragraph Plato also has “so the distance between the two centers is 10;19 in the measure in which AH is 60 parts”, that is, 60 − 49;41.}

Now that we know the radius of the epicycle according to its displacement from the sun, as well as the distance between the centers and the radius of the eccentric sphere, what remains to complete our knowledge of the matter is to show how to calculate arc ṬḤ, entered in the third column, and to show how the single equation combines with the second between the two distances, in the way I set out in the tables. I have entered values for this in the fourth and fifth columns. As for what is in the fourth, if these two degrees and forty minutes, which are entered in the fifth, are taken as sixty, how much of them combines with the single equation, and what is its ratio to sixty? Here is how to find it. We extend line MH to the mark L and join point L to point Z. We then have triangle MLZ, with its sides in known proportion and its angles known. We take arc AM as Ptolemy took it in this chapter, namely 120°, which is the doubled distance of the moon from the sun. Since we have taken the ratio of the sines to the radius, angle LZH is thirty degrees, and angle ZHL is sixty degrees to complete the quadrant, on the scale on which the circle circumscribed about triangle ZHL is 360°. The sine of angle LZH is also thirty parts, and the sine of angle ZHL is about 51;58 on the scale on which line HZ is sixty. But on the scale on which line HZ is 10;19, line HL is about 5;10 and line ZL is 9;16. Again, when line HKN in the figure is tangent to the epicycle and the moon is at point K on the epicycle, the first anomaly and what combines with it from the second anomaly add up to their greatest amount. Now line MK is the radius of the epicycle and line ZM is the radius of the eccentric sphere, and from this you know these quantities. From the ratio of ZM to ZL the proportion for LM is known, so the whole of ML is 48;53. If we subtract line HL, which has been shown to be 5;10, \Ar{81}what remains is line HM from the center, 43;43. Line MK, the radius of the epicycle, has already been shown to be 5;15. But on the scale on which line HM from the center is sixty, line KM, the radius of the displaced epicycle, is about seven parts and twelve minutes. The arc over it is nearly six degrees and fifty-four minutes. This is the amount of arc MK. Subtract from it the five degrees and one minute that make up the whole single anomaly, and what remains to combine with it from the second anomaly is one degree and fifty-three minutes. If the two and two-thirds degrees are taken as sixty, approximately, this one degree and fifty-three minutes is 42;38 out of sixty, which is what is entered under 120° in the fourth column. It has thus been worked out as a ratio of minutes to one part, which is the ratio of 0;42,38 to sixty. And if these forty-two and thirty-eight are scaled up to make sixty, the one degree and fifty-three minutes then become two degrees and thirty-nine minutes, which is what is entered in the fifth column under 120°.\footnote{The text prints LHZ for the angle of 30 parts, in this sentence and the next (the codex has AHM); the angle of 30 parts is the angle at Z, LZH, as in Nallino's translation. Ptolemy (\emph{Almagest} V 7) makes the angle AHM, not the arc AM, 120 degrees, which is what gives the angle ZHL of 60 (Schiaparelli).}\NoteComma \footnote{On the base HZ = 10;19 the sine of 60 parts is 8;56 (10;19 × 51;58 / 60), and the line ML = 48;53 that follows agrees with it, not with the text's 9;16, which would give 48;49. Plato of Tivoli has 18;56.}\NoteComma \footnote{The 42;38 is reckoned with the greatest second anomaly 2;39, that is 7;40 − 5;1, rather than with the rounded 2⅔: 60 × 1;53 / 2;39 = 42;38, while 60 × 1;53 / 2;40 = 42;22,30. In al-Battānī's tables the 2;39 of the fifth column stands under 110, not 120 (Nallino). Schiaparelli, in Nallino's commentary, takes the last sentence for an interpolation by a reader who did not understand the computation.}

We also find the interval between the true farthest distance and the mean distance, which is arc ṬḤ in the figure set out, by taking the doubled distance of the moon from the sun according to their mean motions to be 90° 30′. This is what Ptolemy took it to be in the figure with which he concluded his demonstration of what we have described, so that the moon’s motion on its epicycle from point Ṭ is 333° 12′. We draw this circle as an example.\footnote{These are the values of Ptolemy's example in \emph{Almagest} V 6.}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.47pt] (95.09pt,91.25pt) circle[radius=71.70pt];
\draw[line width=1.37pt] (28.92pt,62.95pt) circle[radius=23.81pt];
\draw[line width=1.32pt] (95.01pt,162.95pt) -- (95.33pt,19.55pt);
\draw[line width=1.43pt] (95.17pt,90.94pt) -- (29.87pt,62.66pt);
\draw[line width=1.34pt] (102.65pt,74.84pt) -- (5.48pt,58.77pt);
\draw[line width=1.33pt] (5.20pt,64.98pt) -- (95.25pt,56.52pt);
\draw[line width=1.30pt] (95.17pt,89.78pt) -- (102.65pt,74.84pt);
\draw[line width=1.12pt] (89.10pt,72.60pt) -- (95.25pt,57.48pt);
\draw[line width=1.34pt] (29.49pt,62.69pt) -- (14.07pt,44.34pt);
\node[inner sep=0pt] at (94.62pt,178.80pt) {\normalsize A};
\node[inner sep=0pt] at (100.44pt,93.48pt) {\normalsize D};
\node[inner sep=0pt] at (108.54pt,79.44pt) {\normalsize K};
\node[inner sep=0pt] at (87.84pt,76.83pt) {\normalsize S};
\node[inner sep=0pt] at (99.12pt,70.68pt) {\normalsize H};
\node[inner sep=0pt] at (89.46pt,49.80pt) {\normalsize Z};
\node[inner sep=0pt] at (28.26pt,55.08pt) {\normalsize B};
\node[inner sep=0pt] at (0.00pt,72.42pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (1.08pt,52.44pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (12.36pt,35.94pt) {\normalsize M};
\node[inner sep=0pt] at (96.66pt,0.00pt) {\normalsize G};\end{tikzpicture}\end{center}

He said: Here is the circle of the eccentric sphere with ABG on it, with center D and diameter AG. On that diameter the center of the ecliptic lies at the mark H. The circle about point B is what is called the epicycle, with MḤṬ on it. We draw line BM and line HBḤ, extend line BH to point K, and join point K to point D. Angle KDH in the triangle is then the half degree in excess of 90°, and arc HK is half a degree on the scale on which the circle circumscribed about triangle DKH is 360°. Its sine is 0;31,25 on the scale on which line HD, which is the radius, is sixty. That leaves angle KHD at 89° 30′, and so arc KD is \Ar{82}89° 30′, with a sine of nearly sixty. But on the scale on which line DH between the two centers was 10;19, line HK is about five minutes and line KD is about 10;19. Again, to allow for the difference of centers in what we have described, we make line HZ equal to DH, line HS equal to HK, and line SZ equal to line DK. It has been shown that line DB from the center of the eccentric sphere to its circle is 49;41 on the scale on which line MB, the radius of the epicycle, is 5;15. From what we have described, the whole of line BK is 48;36. When HK, which has been shown to be five minutes, is subtracted from it, line HB is left at 48;31 on that scale. Since line HS is also five minutes, that leaves line SB at 48;26 on that scale. From the ratio of SZ to SB you know the proportion for line BZ. So it is about 49;31 on the scale on which line SZ was about 10;19. If line BZ is scaled up to sixty, line SZ on that scale is about 12;32, and the arc over it is nearly 12° 1′ on the scale on which one right angle is 90°. That is the amount of arc ṬḤ. So the moon’s true motion on the epicycle, as seen from the center of the sphere and reckoned from point Ḥ, is three hundred and forty-five degrees and thirteen minutes. That is why, when the doubled distance is less than 180°, arc ṬḤ is added to the moon’s anomaly found from the table, and when it is greater than 180°, arc ṬḤ is subtracted from that anomaly. For the center of the epicycle starts out between point A on the eccentric sphere and point F on the side toward M, and then passes to its other half, between F and A on the side toward D. These twelve degrees and one minute are what is entered in the third column under ninety and a half degrees.\footnote{Here Z is the point of the diameter that is as far from H as D is, on the other side; the true farthest distance Ṭ of the epicycle lies on the line from Z through B (Ptolemy, \emph{Almagest} V 5).}\NoteComma \footnote{The line SZ is 10;19 × 60 / 49;31 = 12;30, as Plato of Tivoli has it, and its arc 12;1; the 12;32 of the text would give 12;3.}\NoteComma \footnote{The letters A, F, M and D of the last sentences are those of the first figure (Nallino).}

He said: As for the moon’s motion in longitude, we find it as it stands in Ptolemy’s book once we add to it the correction we had made to the sun’s motion. That is how we have entered it in the tables. Its motion in anomaly, likewise, is the motion set down in Ptolemy’s book for the moon’s anomaly, with nothing added to it or subtracted from it. As for its motion in latitude, we found it 27′ too great in Ptolemy’s book. So we distributed these minutes over the time that elapsed between him and us, subtracted them from the motion in latitude, and entered in the tables what was left of it. We had no need to set out tables for the doubled distance between the sun and the moon, since we know how far apart they are by their mean motions at any time we want. We double that and use it in place of what comes from the tables, \Ar{83}without adding or subtracting anything. We also found that the moon’s latitude reaches about five degrees. This is what is entered in the seventh column of the tables of the equation, and we have entered it as it stands, except that its argument increases between our time and his by half and a quarter of a degree. So we have subtracted that from its own motion, and what remains is what you will find there, inshallah, exalted be He.\footnote{The correction of the motion of the sun is that of chapter 27; adding it to the moon as well keeps Ptolemy's mean distance of the moon from the sun. In 100 Roman years al-Battānī's mean motion of the moon in longitude exceeds whole revolutions by 307;57,46, Ptolemy's by 307;21,37; Hansen's tables of the nineteenth century give 307;53,40 (Schiaparelli, in Nallino's commentary).}\NoteComma \footnote{“Its argument” (\emph{ḥiṣṣa}, literally “share”) is the argument of latitude; Nallino reads it for the codex's \emph{ḥāṣṣa}, “its anomaly”. Schiaparelli explains the ¾ part as the correction of the motion in latitude accumulated over the roughly 1200 years from the epoch of the era of Dhū l-Qarnayn, at the rate of 27 minutes in the roughly 750 years between Ptolemy and al-Battānī (27′ × 1200 / 750 = 43′).}

Now the cause of an eclipse of the moon is that the sun is greater than the earth and the earth is greater than the moon. The sun’s rays go out along the sides of the earth until they come to an end in the air on the other side in the shape of the head of a pine cone. That is why the earth’s shadow is called the pine-cone shadow. Its end lies beyond the sphere of Mercury. When the passage of the moon is over one of the two nodes of its sphere at a time when it is opposite the sun, its center becomes the center of the ecliptic. So it falls on the belt of the signs and lines up with the sun along a diameter of the sphere, with no latitude to incline it away from the sun, and faces straight toward it. The earth then comes between the moon and the sun and screens the moon from it. So the moon falls into the earth’s pine-cone shadow just mentioned, its light goes dark, and it is eclipsed in proportion to how far its path lies from, or how close it comes to, the belt of the signs, which is the middle of the shadow. If the moon has no latitude at all and is at the node itself, its passage at the middle of the eclipse is along the line through the middle of the shadow. Its eclipse is then as complete as any eclipse can be, and has the longest stay. That is why the moon never has its full light. It is entitled to all the light only when the sun falls on the half of its circle that faces the sun, and this can happen only when it is on the sun’s diameter, with half the sphere between them. And it cannot be there except under darkness in the middle of the eclipse. If it inclines away from the sun’s path in latitude toward the north or toward the south, then there is less than half the circle of the sphere between them, and it is not directly opposite the sun on a diameter. So when it is opposite the sun but inclined away from the sun’s path in latitude, its eclipse varies with the amount of its latitude, up to the greatest latitude at which its circle can touch the circle of the shadow.\footnote{The reading “head” (\emph{jumjuma}) is uncertain (Nallino). \emph{Ṣanawbarī}, here “pine-cone”, is the Arabic word for conical.}\NoteComma \footnote{In this chapter (p. 92) the shadow reaches 254⅔ radii of the earth from the center of the earth; in chapter 50 the distances of Mercury run from 64⅙ to 166 radii of the earth and those of Venus from 166 to 1070, so that the shadow passes the sphere of Mercury and enters that of Venus (Nallino).}\NoteComma \footnote{The translation follows Nallino's emendanda (Part II, p. XXX), “its center becomes the center of the ecliptic”, for the printed “its center comes to be in the ecliptic”; the codex has “it becomes the center of the ecliptic”.}\NoteComma \footnote{At a node the moon’s center lies on the ecliptic, the middle line of the belt of the signs. It does not become the center of that circle.}

It is clear from what we have said that none of the stars can be eclipsed when they are opposite the sun, since the shadow does not reach their centers. As for Mercury, it does not get so far from the sun as to be in opposition and fall into the shadow then. The moon, though, can eclipse all the other stars and hide them from sight when its apparent path coincides with theirs in longitude and latitude. For it then falls on the line that goes out from the eye to the star in question. The stars can also eclipse one another when the lower of them passes beneath one of the \Ar{84}stars above it and comes onto its course in longitude and latitude. If the sun were the same size as the earth, the shadow would be of one width from bottom to top. It would have no end in the air, but would go on rising without end. So the eclipse of the moon would be of the same amount at the top of its epicycle or at the bottom, the moon would linger longer in eclipse than we find it does, and all the stars would be eclipsed when they were opposite the sun. If the sun were smaller than the earth, the top of the shadow would be wider than the bottom, but it would go on rising without end in the sky. The higher it rose, the wider the shadow would get, so that the moon and the stars would be eclipsed and linger in eclipse for differing numbers of days, according to how they move in relation to the sun’s motion.\footnote{Mercury and Venus are never in opposition; Nallino suggests that “upper” has fallen out after “all the stars”.}

As for the sun, the cause of its eclipse is the moon. For if at times of conjunction the moon’s center happens to be seen on the belt of the signs, it comes between the eyes of those looking at the sun and the sun itself. It falls on the line that goes out from the eye to the sun, since it is nearer to the earth than the sun is. In the same way, a lesser thing is always and without fail seen, and hides a greater thing, if it is closer to the eyes than the greater thing is. The magnitude of the eclipse depends on what apparent latitude the moon happens to have, up to the limit at which its circle cannot cover any part of the sun’s circle. That is why an eclipse of the sun varies in magnitude at places of different latitude, while an eclipse of the moon is seen to have one and the same magnitude everywhere.

As for the distances of the sun and moon, their diameters, and the sizes of their bodies in comparison with the earth, to find these Ptolemy first set out two eclipses of the moon. He made them the basis of his measurement and proceeded on the assumption that the moon hides the whole sun from sight when it is at its farthest distance from the earth at times of conjunction and is seen on the belt of the signs. Whether the sun was far from the earth or near it, he allowed no perceptible variation in its diameter relative to the moon, but made it the same size as the moon’s. He mentioned no observations of solar eclipses in his book and did not use them. We do not know what kept him from doing so. But in the magnitudes of the solar eclipses we have observed, we saw nothing to require the moon’s circle to fit exactly over the sun’s circle and hide it from sight at the ratio just mentioned. On the contrary, we found as well a plain and evident change in the sun’s diameter relative to the moon between its farthest and nearest distances, as the calculation based on proof requires, even though the change in the sun itself is slight and imperceptible.\footnote{\emph{Almagest} V 14.}\NoteComma \footnote{The translation reads “\AR{منعه}”, “what kept him from doing so”, with Plato of Tivoli and Nallino's translation, for the printed “\AR{صنعه}”, “what he did” (p. 84, line 18). Bailly and Delambre, cited by Nallino, explain that Ptolemy did not rely on solar eclipses because his lunar theory put the distance of the moon, and with it its parallax and apparent diameter, far from the truth.}

We take as our proof of what we have described two solar eclipses from among the well-known eclipses we observed in our time. In one, the sun and the moon were in the region of their farthest distances, \Ar{85}and in the second the sun was in the region of its nearest distance, with the moon near its mean distance. As we found by observation, the middle of the first eclipse was in the year one thousand two hundred and two of Dhū l-Qarnayn, which is the year 1214 from Alexander’s death, one seasonal hour after noon on the eighth day of Āb in the city of al-Raqqa. More than two-thirds of the sun appeared eclipsed. By our calculation the sun at the time of conjunction was at 20° 54′ of Leo by its mean motion and at 19° 14′ of that sign by its true motion. The moon by its mean motion was at 17° 7′ of Leo, and its true position was necessarily at the same degree as the sun. So its own motion on the epicycle from the position of true farthest distance was 333° 13′. Its mean motion in latitude was 174° 43′ and its true motion was 176° 51′. The apparent conjunction, which is the middle of the eclipse, was nearly an eighth of an hour after the time of true conjunction. So its motion in latitude at the middle of the eclipse came to 176° 55′, and its apparent latitude was six minutes to the south, while its true latitude was nearly sixteen minutes to the north. On Ptolemy’s calculation and on that ratio, more than half and a quarter of the sun should have been eclipsed, and the middle of the eclipse should have been nearly an hour before the time found by measurement.\footnote{8 August 891 (Nallino). Nallino's translation has “apogee” for “nearest distance” in the description of the second eclipse; the Arabic is right: the sun, at Aquarius 8;35, was 46 degrees from its nearest distance at Sagittarius 22;17.}\NoteComma \footnote{The translation reads 333;13 for the printed 333;17 (p. 85, line 7), a misprint that the corrigenda do not list: Nallino's apparatus and translation have 13 minutes (the codex has 332;57), and Schiaparelli's recomputation of the eclipse from al-Battānī's tables, in Nallino's commentary, gives 333;12,57. It also confirms Nallino's 17;7 for the mean position of the moon (the codex has 14;7), and puts the true conjunction 1 hour after noon in true time, 47 minutes after noon in mean time.}

The middle of the second eclipse, as we found by observation in the city of Antioch in the year one thousand two hundred and twelve of the years of Dhū l-Qarnayn, which is 1224 from Alexander’s death, was nearly three and two-thirds equal hours before noon on the twenty-third day of Kānūn II. A little more than half of the sun appeared eclipsed. At al-Raqqa, according to the time taken for us, the middle of the eclipse was three hours and less than half an equal hour before noon, and less than two-thirds of the sun appeared eclipsed. By our calculation the sun’s mean position at the time of true conjunction was 7° 9′ of Aquarius, and its true position was 8° 35′ of that sign. The moon by its mean motion was at 12° 49′ of Aquarius, and its true position was necessarily at the same degree as the sun. So its motion in anomaly from the point of true distance on the epicycle was 126° 37′, and its mean motion in latitude was 173° 25′, while its true motion was 169° 11′. The apparent middle of the eclipse was nearly half and a third of an equal hour before the time of conjunction, and the moon’s apparent latitude was nearly ten minutes. Its true latitude was about a degree less a minute, though its motion in latitude at the middle of the \Ar{86}eclipse was 168° 45′. On Ptolemy’s calculation and on those ratios, the whole sun should have been eclipsed, and the middle of the eclipse should have been nearly two hours later than the time we found. A discrepancy like this cannot be let pass in a calculation, on any account.\footnote{23 January 901, about 8:20 in the morning, true time (Nallino).}\NoteComma \footnote{Al-Battānī thus puts somewhat more than 10 minutes of time, 2½ degrees of longitude, between Antioch and al-Raqqa, and for the second lunar eclipse below about a quarter of an hour (Nallino); the difference of their longitudes is 2° 55′, 11⅔ minutes of time.}\NoteComma \footnote{Schiaparelli's recomputation from al-Battānī's tables (Nallino's commentary) confirms the numbers as Nallino prints them; the codex has 126;32, 199;11 and 198;45 for 126;37, 169;11 and 168;45.}

We will also mention two eclipses of the moon from among the eclipses of our time that can serve as a basis of measurement for what we have set out to do in this kind of inquiry. The first of them was in the year one thousand one hundred and ninety-four of the years of Dhū l-Qarnayn, which is the year 1206 from Alexander’s death, on the twenty-third day of Tammūz. We observed it, and the middle of the eclipse in the city of al-Raqqa came eight equal hours and a little more after noon on that day. A little more than half and a third of the moon’s diameter was eclipsed. By our calculation the sun by its mean motion was at 5° 21′ of Leo, and by its true motion at 4° 2′ of that sign. The moon’s mean position was 8° 45′ of Aquarius, and its true position was necessarily opposite the sun’s degree. So its motion in anomaly from the point of mean farthest distance on the epicycle was 113° 0′, and its true motion was 114° 9′. Its mean motion in latitude was 190° 49′ and its true motion was 186° 5′. Its latitude at opposition was therefore nearly 32′ to the south. On Ptolemy’s calculation, half and a third and an eighth of the moon’s diameter should have been eclipsed, and the time of the middle of the eclipse should have preceded the time we found for it by nearly half and a quarter of an equal hour.\footnote{23 July 883 (Nallino).}\NoteComma \footnote{113;0: for the minutes the text prints a sign that Nallino's translation and Schiaparelli read as the zero of the codex; Nallino's apparatus suggests 113;8, Halley's reading. Schiaparelli, recomputing the eclipse from al-Battānī's tables, finds 113;13 for the mean anomaly and 114;13 or 114;14 for the true anomaly, for the 114;9 of the text; Nallino's translation has 113;13 and 114;14.}\NoteComma \footnote{Oppolzer's canon of eclipses gives this eclipse a magnitude of 11.2 digits, against the 10 digits, ⅚ of the diameter, observed by al-Battānī; for the next, 12.6 digits against nearly 12 (Schiaparelli, in Nallino's commentary).}

The second eclipse was in the year one thousand two hundred and twelve of the years of Dhū l-Qarnayn, which is the year 1224 from Alexander’s death. We observed it ourselves. The middle of the eclipse in the city of Antioch was about fifteen and a third equal hours after noon on the second day of Āb, and in al-Raqqa about fifteen hours and a third and a quarter of an hour after noon. That is the time of opposition. A little less than the moon’s whole diameter was eclipsed. By our calculation the sun by its mean motion was at 14° 10′ of Leo, and by its true motion at 14° 36′ of that sign. The moon’s mean position was 19° 24′ of Aquarius, and its true position was necessarily opposite the sun’s true degree. So its motion in anomaly from the point of mean farthest distance on the epicycle was 110° 7′, and its true motion was 111° 5′. Its mean motion in latitude was 190° 10′ and its true motion was 185° 21′. Its true latitude in the middle of the eclipse, which is the time of opposition, was therefore nearly 28′. On Ptolemy’s calculation and on those ratios, \Ar{87}the part of the moon eclipsed should have been only half and a third of its diameter, and the time of the middle of the eclipse should have preceded the time found by observation by nearly half and a third of an equal hour.\footnote{2 August 901, 15⅓ hours after noon in true time at Antioch, that is, 3 August at about 3:20 in the morning (Nallino).}\NoteComma \footnote{The mean position of the sun must be Leo 16;10: with al-Battānī's equation of the sun this gives the true position 14;36 of the text, and his tables give 16;10 (Schiaparelli, in Nallino's commentary; Nallino's translation has 16;10). Schiaparelli also reads 110;11 for the mean anomaly (the text has 110;7, the codex 110;4) and 111;9 for the true anomaly (the text 111;5): in the Maghribi script of the codex the numerals 9 and 5 are easily confused.}

So the times and magnitudes of the eclipses and the positions of the two luminaries differed in all the cases we have described. We found differences like these, and smaller ones and greater ones, in many eclipses of the sun and moon whose times we observed and whose magnitudes we ascertained. We have been content to mention these two eclipses of the moon. In both, the sun was in the region of its farthest distance, and as to distance the moon was in the same position in both, about one and a half parts short of its mean distance. The moon’s latitude was on the same side in both, and the difference between its first latitude and its second was 0° 3′ 50″. The two eclipses happened to differ by one part out of eight and a half and a quarter parts of the moon’s diameter. If that is multiplied by these minutes between the two latitudes, the moon’s whole diameter in the two eclipses comes to nearly 0° 33′ 30″. If the ratio of the diameter of the shadow to that of the moon is the one Ptolemy gave, so that the shadow’s diameter is about twice and three-fifths the moon’s whole diameter, then the radius of the shadow at the place of the moon’s passage is nearly 0° 43′ 30″. Now on the scale on which the thirty-six minutes and ten seconds the moon travels in an hour at times of conjunction and opposition, its greatest motion at those times, are thirty-five and a third minutes, the amount of the moon’s diameter then, the thirty minutes and twelve seconds it travels in an hour at those times, its least motion then, are about twenty-nine and a half minutes. This happens when the moon is at its farthest distance, and that is its diameter then. Ptolemy, by contrast, proceeded on the assumption that it was 0° 31′ 20″, and on that basis made his calculations and worked out the distances and diameters.\footnote{The anomalies of the sun in the two eclipses were 42 and 52 degrees. The distances of the moon, in parts of which its mean distance is 60, were 58.04 and 58.32, that is, 1.96 and 1.68 parts less than the mean. The difference of the latitudes, 4 minutes by the rounded values given above, is 0;3,49 by an exact computation: al-Battānī computed the eclipses more precisely than he reports them (Schiaparelli, in Nallino's commentary).}\NoteComma \footnote{The magnitudes reported above, a little more than ⅚ of the diameter and a little less than the whole, differ by about ⅙, which would give 6 rather than 8¾, and a diameter of the moon of only 23 minutes. Schiaparelli, in Nallino's commentary, takes the passage as a check that the observations do not contradict a diameter of 33½ minutes, not as a measurement of it.}\NoteComma \footnote{Al-Battānī takes the apparent diameters of the moon to be in the ratio of its hourly motions. The hourly motions given here, 0;36,10 and 0;30,12, are not quite those of his tables, 0;36,4 and 0;30,18 (Schiaparelli). Ptolemy's 0;31,20 is in \emph{Almagest} V 14.}

Now what we wanted is clear, and the diameter of the moon according to its passage at each of the two distances has been established. We have set the ratio of the shadow’s diameter to the moon’s at the ratio already mentioned. By that ratio the radius of the shadow at the farthest passage of the moon is nearly 0° 38′ 30″ when the sun is at its farthest distance. When the sun is at its farthest distance and the moon at its nearest distance, the radius of the shadow is nearly 46′. So it is clear that the radius of the shadow at the moon’s farthest passage is nearly two and a sixth minutes less than the one Ptolemy used, because of the excess in the moon’s diameter on his calculation. At the nearest passage of the moon, however, the radius of the shadow has the same size on both calculations. There must also be a difference in the radius of the shadow between the sun’s \Ar{88}farthest and nearest distances, a difference required by the measurement and amounting to nearly fifty seconds. For the radius of the shadow when the sun is nearest must be less by this amount than when the sun is at its farthest distance.\footnote{Ibn Yūnus objected that al-Battānī and al-Nayrīzī make the radius of the shadow vary by only about 7 minutes between the farthest and the nearest passage of the moon, much less than the geometry of the shadow requires; he agreed that the nearness of the sun changes it by no more than a minute (Nallino's commentary).}

As for solar eclipses, Ptolemy proceeded as we have said. He made the moon’s diameter at its farthest distance subtend an arc of the ecliptic measuring 0° 31′ 20″, and held that it then hides the whole sun at times of apparent conjunction if it is seen on the belt of the signs. For this reason he made the sun’s diameter equal to the moon’s, since though the sun is greater than the moon many times over, the moon hides it. He allowed no change in the sun’s diameter relative to the moon between the sun’s two distances, as he did for the moon. But it had already become clear to us by measurement that the moon’s diameter at its farthest passage subtends an arc of the sphere measuring twenty-nine and a half minutes, and that the moon cannot hide the whole sun from sight when it is at its farthest distance. For the sun’s diameter, when it subtends 0° 31′ 20″, is greater than the moon’s. That is when the sun is at its farthest distance, and that is when its motion in an hour is 0° 2′ 23″. When it is at its nearest distance, however, its motion in an hour is 0° 2′ 33″. On the scale on which two minutes and twenty-three seconds are thirty-one and a third minutes, two minutes and thirty-three seconds are about thirty-three and two-thirds minutes. So we find that the sun’s diameter varies relative to the moon between its two distances by two and a third minutes. With that the magnitudes of the solar eclipses came out right for us, and it became clear that the radius of the shadow at the farthest passage of the moon subtends an arc of the circle of the sphere measuring 0° 38′ 30″, and that its radius at the nearest passage of the moon subtends an arc measuring nearly 46′.\footnote{The translation follows the corrigenda in reading “\AR{تَغْيِيرًا}”, “change”, for “\AR{تَعْيِيرًا}” (p. 88, line 6).}\NoteComma \footnote{From these values al-Battānī concludes that the moon at its farthest distance cannot hide the whole sun, so that an eclipse of the sun can leave a ring of the sun visible, which Ptolemy's equal diameters exclude (Delambre, cited by Nallino). The eclipse of 8 August 891 described above was annular along a band across Asia Minor and Mesopotamia, not far from al-Raqqa (Oppolzer's canon, cited by Schiaparelli). Al-Battānī's diameters of the sun, 0;31,20 at its farthest and 0;33,40 at its nearest distance, compare with the modern 31′ 32″ and 32′ 36″, and his diameter of the moon at its farthest distance, 0;29,30, with the modern 29′ 26″ (Nallino's commentary).}\NoteComma \footnote{The proportion gives 33;31 minutes, about thirty-three and a half. The text has thirty-three and two-thirds, and the difference of two and a third minutes below rests on that figure.}

Let us try, then, to show the distance of the sun and what comes to light with it. We can do this in a way that comes close to the view Ptolemy worked from only by drawing the figure again as it stands, with the ratios given in his book, and then dividing it up according to what we found from our observations. For whenever we work from what we found from our observations, the ratios do not come out right, and the distance grows many times over, to an outrageous extent. So we shall draw this figure and then go through it. Follow what is drawn for you in it, and follow how it is worked out, and you will get it right, inshallah.\footnote{Ptolemy's figure and numbers, which follow, are those of \emph{Almagest} V 15. The figure rests on the relation that the parallaxes of the sun and the moon together equal the apparent radii of the shadow and the sun together. With Ptolemy's values (radius of the shadow 0;40,40, of the sun 0;15,40, parallax of the moon at 64;10 radii of the earth about 53½ minutes) the parallax of the sun comes to about 2¾ minutes; with al-Battānī's radius of the shadow, 0;38,30, to about ⅗ of a minute, and the distance of the sun grows almost fivefold.}

I began, with God’s help, by drawing three circles, their centers on a straight line, facing one another and some greater than others. On the greatest of them, which is the circle of the earth, I marked ABG, with D at its center; on the next in size, which is the circle of the earth, I marked KLM, with N at its center; and on the least, the one in the middle, which is \Ar{89}the third circle, that of the moon, I marked HZḤ, with Ṭ at its center. I placed it between the circles of the sun and the earth. I drew the two lines of the rays from the ends of the sun’s diameter, the points A and G. They are tangent to the circle of the earth at K and M and meet on the other side at S. The triangle ASG is then the cone, and the line DS divides it in half, making two triangles, each right-angled. I also drew two lines from the center of the earth, marked N, tangent to the circle of the moon at Ḥ and H. They pass through A and G and are tangent to the circle of the sun there, to account for the solar eclipses in which the moon hides the whole sun from N. We draw the diameter AG and the diameter HḤ, extending the latter to Q, and we also draw the diameter KM. We take F to be the position of the moon when it is at its farthest distance from the earth at times of lunar eclipses, and make the line ṬN equal to the line FN. Since the line DS passes through all the centers, it is clear in this figure that the line DA is the radius of the sun, the line ṬḤ the radius of the moon, and the line MN the radius of the earth. We also draw the line ʿFḌ, which is the diameter of the shadow, so that the line FḌ is the radius of the shadow.\footnote{The text calls the greatest circle “the circle of the earth” as well; it is the circle of the sun.}\NoteComma \footnote{The lines from A and G touch the circles near the ends of the diameters drawn, not at them; the difference is imperceptible, and Ptolemy says that the lines through the points of contact are equal to the diameters to the senses (Nallino).}
\begin{figure}[tp]\centering\begin{tikzpicture}\draw[line width=1.44pt] (61.29pt,424.62pt) circle[radius=53.61pt];
\draw[line width=1.24pt] (61.93pt,307.27pt) circle[radius=20.04pt];
\draw[line width=1.23pt] (62.33pt,232.92pt) circle[radius=27.58pt];
\draw[line width=1.20pt] (60.94pt,478.23pt) -- (63.59pt,22.26pt);
\draw[line width=1.32pt] (7.69pt,424.13pt) -- (114.90pt,424.92pt);
\draw[line width=1.24pt] (7.29pt,424.13pt) -- (63.60pt,21.82pt);
\draw[line width=1.25pt] (115.09pt,424.92pt) -- (63.60pt,21.82pt);
\draw[line width=1.26pt] (8.24pt,424.13pt) -- (81.52pt,162.09pt);
\draw[line width=1.29pt] (114.59pt,424.92pt) -- (62.16pt,231.33pt);
\draw[line width=1.09pt] (41.90pt,306.88pt) -- (100.13pt,307.80pt);
\draw[line width=1.09pt] (34.75pt,232.14pt) -- (89.91pt,233.01pt);
\draw[line width=1.08pt] (44.55pt,157.93pt) -- (81.04pt,158.31pt);
\node[inner sep=0pt] at (65.64pt,429.18pt) {\normalsize D};
\node[inner sep=0pt] at (121.02pt,426.30pt) {\normalsize A};
\node[inner sep=0pt] at (0.00pt,418.56pt) {\normalsize G};
\node[inner sep=0pt] at (69.12pt,379.20pt) {\normalsize B};
\node[inner sep=0pt] at (67.92pt,314.46pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (106.56pt,309.72pt) {\normalsize Q};
\node[inner sep=0pt] at (37.56pt,305.46pt) {\normalsize H};
\node[inner sep=0pt] at (88.80pt,300.12pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (56.82pt,280.26pt) {\normalsize Z};
\node[inner sep=0pt] at (26.82pt,234.60pt) {\normalsize K};
\node[inner sep=0pt] at (96.36pt,229.50pt) {\normalsize M};
\node[inner sep=0pt] at (56.76pt,225.96pt) {\normalsize N};
\node[inner sep=0pt] at (57.06pt,196.38pt) {\normalsize L};
\node[inner sep=0pt] at (55.32pt,164.52pt) {\normalsize F};
\node[inner sep=0pt] at (90.18pt,159.84pt) {\normalsize Ḍ};
\node[inner sep=0pt] at (37.80pt,155.70pt) {\LARGE ʿ};
\node[inner sep=0pt] at (64.20pt,0.00pt) {\normalsize S};\end{tikzpicture}\par\smallskip{\footnotesize The line ḌN is not in the figure of the codex or in that of Plato of Tivoli; Nallino added it.}\end{figure}

What Ptolemy worked from, and what the calculation rests on, is that the line AS is sixty parts on the scale on which the diameter is 120 parts. The triangle ADS is right-angled, and the distance is great, so the line DS is also nearly sixty parts on that scale. The angle ḤNṬ is 0° 15′ 40″ on the scale on which the four right angles of the circle about the right triangle ADS are 360°, and the angle ḌNF is 0° 40′ 40″ on that scale. Now the halved chord ṬḤ that subtends the angle ḤNṬ is 0;16,24, and it is the line ṬḤ; as for the halved chord of the angle ḌNF, it is 0;42,35, and it is the line FḌ, on the scale on which \Ar{90}the line FN is sixty parts. But on the scale on which the line MN, the radius of the earth, is one part, and the line FN, the distance of the moon from the center of the earth, is 64;10, the line ṬḤ is 0;17,33 and the line FḌ is 0;45,38. So the ratio of FḌ to ṬḤ is approximately the ratio of two and three fifths to one. As for the line ṬN, it is equal to the line FN, so the lines FḌ and ṬQ together are twice the line MN. If we add the line FḌ, which we have shown to be 0;45,38, to the line ṬḤ, which we have shown to be 0;17,33, the sum is one part, three minutes, and eleven seconds out of the two equal parts. If we subtract from this the line MN, which is one of the two equal parts, the line ṬN remains, three minutes and eleven seconds; the line DL makes up the rest of the two equal parts and is fifty-six minutes and forty-nine seconds. Likewise, if the whole line DN is made one part, the line ṬN is 0;3,11 and the line DṬ is 0;56,49, so the line DN contains the line ṬN approximately eighteen and four fifths times. In the same way, the line DA contains the line ṬḤ approximately eighteen and four fifths times as well, which is the ratio of the line DN to the line ṬN. Now the line ṬN, as we have shown, is 64;10 on the scale on which the line MN is one part. So the line DN, the distance of the sun from the center of the earth, is approximately one thousand two hundred and ten times the line MN, the radius of the earth. As for the diameter of the sun, it is approximately eighteen and four fifths times the diameter of the moon. But the diameter of the earth is approximately three and two fifths times the diameter of the moon, so the diameter of the sun is five and a half times the diameter of the earth.\footnote{Nallino takes “that the line AS is sixty parts … nearly sixty parts on that scale” and “of the circle about the right triangle ADS” for interpolations, found also in Plato of Tivoli: neither AS nor DS is 60 parts, as what follows shows. The angles are the apparent radii of the moon and of the shadow at the moon's farthest distance (\emph{Almagest} V 14).}\NoteComma \footnote{“Twice” is supplied by Nallino. The line that completes the double, 2 − 1;3,11 = 0;56,49, is ḤQ; the text calls it DL. The words “the line ṬN remains, three minutes and eleven seconds” anticipate the next sentence, where DN is taken as one part; Nallino's translation leaves them out and reads ḤQ (they are in the codex and in Plato of Tivoli). DN is to DṬ as MN is to ḤQ (Nallino). Ptolemy finds the same 1210 radii of the earth in \emph{Almagest} V 15.}

The cube, with length, breadth, and depth, made by multiplying one by itself and then by one, is one. I mean the cube of the earth. The cube made by multiplying five and a half by itself and then by five and a half is one hundred and sixty-six and a quarter and an eighth. The cube made by multiplying eighteen and four fifths by itself and then by eighteen and four fifths is six thousand six hundred and forty-four and a half. The cube made by multiplying the diameter of the moon by itself and then by the diameter of the moon, which is the line HḤ, is one part out of thirty-nine and a quarter of the cube of one. So the bulk of the sun is one hundred and sixty-six and a quarter and an eighth times the bulk of the earth, but it is six thousand six hundred \Ar{91}forty-four and a half times the bulk of the moon. The bulk of the earth, though, is thirty-nine and a quarter times the bulk of the moon.\footnote{The translation reads “\AR{والعُمْق}”, “and depth”, for “\AR{والغَمْق}” (p. 90, line 15), a misprint that the corrigenda do not list.}\NoteComma \footnote{Ptolemy (\emph{Almagest} V 16) makes the sun about 170 times the size of the earth, the quotient of 6644½ by 39¼; al-Battānī cubes the rounded ratio 5½.}

Again, if the line MN is one part, the line FḌ is 0;45,38 and on that same scale the line FN is 64;10. If the whole line SN is made one part, the line FS is 0;45,38 of it, and the line FN is the remaining 0;14,22 that make up the one part. Since the ratio of the line SF [to the line FN] is the ratio of forty-five minutes and thirty-eight seconds to fourteen minutes and twenty-two seconds, the line SF is two hundred and three and a half and a third on the scale on which the line FN is sixty-four and a sixth. If the line FN is added to the line SF, the line SN from the tip of the shadow to the center of the earth is approximately two hundred and sixty-eight times the radius of the earth. But the line from the center of the sun to the tip of the shadow, the line DS, is one thousand four hundred and seventy-eight times the radius of the earth, which is the line MN. These, then, are the ratios and distances that Ptolemy worked out from the values he used for the diameter of the shadow and the diameters of the moon and the sun.\footnote{The words in brackets are supplied by Nallino. SN is to FS as MN is to FḌ. Ptolemy's values are in \emph{Almagest} V 15.}

We have now made clear the discrepancy that came to light in this. As for the diameter of the moon at its farthest passage, it is only 0° 29′ 30″, and the radius of the shadow at the farthest passage of the moon is 0° 38′ 30″. The diameter of the sun, as we said, was 0° 31′ 20″. On this construction we find that the diameter of the moon falls short of the diameter of the sun by one minute and a half and a third. If we measure that amount against the five minutes and a half and a third by which the moon varies between its far and near distances from the earth, we find that it is approximately a third of them less a fifth of a tenth. If we take that share of the ten and a third parts that make up the whole diameter of the epicycle, and by which the distance of the moon from the earth varies at conjunctions and oppositions, it comes to three parts and a fifth of a part, approximately. If we subtract that from 64;10, the farthest distance of the moon from the earth, we find that the distance of the moon from the center of the earth, at the place where its diameter is 0° 31′ 20″ and it can hide the whole sun from sight, is approximately sixty and a half and a third and a tenth and a third of a tenth times the radius of the earth. When the diameter of the moon is 0° 31′ 20″, the radius of the shadow at the place of the moon’s passage is close to 0° 40′ 40″. This is close to the value Ptolemy used. So if we multiply eighteen and four fifths by sixty and a half and a third and a tenth and a third of a tenth, the distance of the sun from the center of the earth when it is at its farthest distance is one thousand one hundred and forty-six times the radius of the earth. If we divide that \Ar{92}by the four and a half parts, approximately, by which the diameters of the earth and the sun differ, the distance from the center of the earth to the tip of the shadow is two hundred and fifty-four and two thirds times the radius of the earth. Now the whole diameter of the sun’s epicycle is twice the distance between the two centers, as was shown earlier in this book, and is close to four and a sixth parts. So the variation in the sun’s distance from the center of the earth is close to seventy-six times the radius of the earth. Half of that is thirty-eight, the share for the mean distance. The nearest distance of the sun from the center of the earth is therefore one thousand and seventy times the radius of the earth, its mean distance is one thousand one hundred and eight, and its farthest distance is one thousand one hundred and forty-six, as we have shown. The moon hides the sun from sight when the distance between them is approximately one thousand and eighty-five times the radius of the earth. This is the ratio that came to light for us through the solar eclipses.\footnote{The distance is 60 29/30 radii of the earth; 18⅘ × 60 29/30 = 1146, and 1146 − 60 29/30 = 1085 (Nallino).}\NoteComma \footnote{Al-Battānī's distances of the sun, 1070 to 1146 radii of the earth, are like Ptolemy's 1210 about twenty times too small: the mean distance of the sun is about 23,500 radii of the earth.}

As for the light the moon receives, it comes from the sun; the light increases and decreases as the moon is farther from or nearer to it. For when we look at any round solid, our sight falls only on the half that faces us. So the half of the moon’s globe that faces the earth is the half that faces the sun when we see the moon full of light, and this happens in the middle of the lunar month. If the half facing the earth is not the half facing the sun, and it is the other half that faces the sun, we see no light at all in the moon. That is the dark of the moon. Between those times we see light in it only to the extent that the light from the half facing the sun falls within the half that faces our eyes. The farther the moon moves from the sun after the dark of the moon, the more light there is in it. The light keeps increasing until the moon comes into opposition with the sun, almost along a diameter of the sphere, and fills with light. Then the light begins to decrease just as it increased, until it fades away at the end of the month.

To illustrate this we draw a circle for the sphere of the moon, with center Y and diameter ZN. We extend the diameter ZN to the point B, take B as a center, and draw a circle about it for the sun with diameter AG. Let the point Y be the center of the earth and let the line BY stand for the distance of the sun from the earth. We take the point N on the inclined sphere of the moon as a center and draw a circle about it for the moon at conjunction, when the center of its circle lies below the center of the sun’s circle in the same direction, I mean on the line that passes through the centers of the sun and the earth. The center of the moon’s circle then moves away from N on its sphere according to its motion in a day, or in more than a \Ar{93}day or less, until it reaches opposition, when the center of its circle is the point Z. We mark the centers of the circles of the moon between Z and N with D, one following another. We draw lines from the ends of the sun’s diameter, the points A and G, to all the circles of the moon. Two lines are tangent to each circle at the ends of a diameter of the moon’s circle. We mark those two points K and Ṭ on all the circles and join the points K and Ṭ of each circle by a line through the center D. In each circle we color the bright half that faces the sun red, and black out the other half, which the sun does not see. Then from the point Y, the center of the earth, we draw to each of the circles of the moon two lines tangent to the moon’s circle. We mark the points of tangency on each circle M and L, and join them by a line through the point D of each circle. So we find the half of that circle that our sight falls on, the half that faces the earth. The amount of light seen in the moon depends on how much of the bright half that faces the sun falls within this half that faces the earth and that our sight falls on. It is clear in this figure that, on the moon’s circle at the dark of the moon, the points M and L lie where K and Ṭ lie. When the moon moves away from the sun, a small piece of the half of its circle that faces the sun falls within the half that faces the earth. The farther it moves from the sun, the larger the piece grows, until the quarter of the month is complete, when it amounts to half of the half that faces the earth. The piece then keeps growing beyond that amount until the moon comes into opposition with the sun. The entire half that faces the sun is then the one that faces the earth, so the points M and L come to lie where K and Ṭ lie.\footnote{In the printed figure the dark halves are hatched and the bright halves left white. Its letters are Nallino's: the figure of the codex and that of Plato of Tivoli have none. He leaves out the lines from A and G that touch the circles of the moon at K and Ṭ, to keep the figure clear, and the lines from Y that touch them at M and L.}

We shall draw this figure and set ten circles for the moon in it, counting off twenty degrees of the half sphere for the moon’s distance from the sun at each of the nine circles after the circle of conjunction. The shape of the light in the circle of the moon will then correspond to the sizes of these distances from the direction of the sun’s position, which is the point B. That being so, this figure makes clear how the moon’s light increases and decreases as you see it on the flat surface of the circle. In the round solid, though, it is twice each piece, because its angle on the sphere differs from the one in this figure. We shall show it in a figure later, inshallah, exalted is He. And success comes from God.\footnote{That is, the circles stand 20 degrees apart: nine steps of 20 degrees lead from the conjunction to the opposition. For “later”, Nallino suggests chapter 43.}
\begin{figure}[tp]\centering
\par\smallskip{\footnotesize The words of the figure are “the sun”, “dark” in the first circle, at the conjunction, “bright” in the last, at the opposition, “the earth”, and, along the dashed arc on the right, “this half is like the other half”: the waning moon would repeat on the right the circles of the waxing moon.}\end{figure}

\Ar{94}\ArRep{94}What has come to light makes it clear that, on the scale on which the circle of the moon when its light is seen in full is fifteen, every twelve degrees of its distance from the sun count as one part, up to the full 180°, which complete all fifteen. If the circle of the moon is 12 parts, every fifteen degrees of distance count as one part of the light. These are the ratios on which we drew the two circles and showed them clearly, inshallah, exalted is He.\footnote{That is (Nallino): if the disc of the moon in the figure is made 15 degrees of its orbit, twelve discs fill the half orbit; if it is made 12 degrees, fifteen.}
\UnitHead{Chapter 31}{31}{On the form of the spheres of the five stars and their states}{\Ar{95}}{Chapter 31. On the form of the spheres of the five stars and their states}

He said: As for the form of the spheres of the five stars and the states established for them by proof from the variation in their motion, each star has four spheres arranged like those of the moon. One is the parecliptic sphere, modeled on the ecliptic: its center is the center of the ecliptic, it lies evenly beneath it, and it moves as it moves. The second is the inclined sphere. Its center is the center of the parecliptic sphere, and the two are the same size. Its inclination from the circle of the parecliptic sphere, at its greatest to the north and south, is the full latitude of the star. Inside this sphere, attached to it, is another sphere, eccentric to the center of the two spheres. It touches the inclined sphere at one point, the point of farthest distance. The distance between the two centers gives the equation of the anomaly and the center for each of these stars, as was shown for the moon. The fourth sphere is the star’s epicycle. Its center moves on this eccentric sphere from the point of farthest distance in the direction in which the signs follow one another, by the amount of the star’s mean motion in longitude in a day. The star moves on the epicycle from the point of farthest distance as seen from the center of the ecliptic, also in the direction in which the signs follow one another, by the amount of the star’s own motion each day. The radius of each of the stars’ epicycles is the amount of [the sine of] its mean equation. It deviates at the bottom of the circle and at the top: it grows at the bottom and exceeds the mean, and diminishes at the top and falls short of the mean. This mean equation is what is entered in the sixth column of the tables of the star’s equation. The amounts of the decrease are entered in the fifth column, and the amounts of the increase in the seventh. As for what is entered in the fourth column, it is the minutes that tell how much of the increase and decrease to take, in the way given for the increase in the case of the moon. What is entered in the third column, for its part, is the equation of the anomaly and the center, which comes from the distance between the two centers. And here are the figures of the spheres that we said we would draw.\footnote{The words in brackets, “the sine of”, are added by Nallino's emendanda (Part II, p. XXXI). The “center” is the distance of the center of the epicycle from the farthest distance of the eccentric, counted at the center of the eccentric; the “equation of the anomaly and the center”, which the eccentricity produces, is applied to both (Nallino).}
\par\begin{center}\Ar{96}\begin{tikzpicture}\draw[line width=1.35pt] (143.42pt,130.06pt) circle[radius=99.43pt];
\draw[line width=1.35pt] (143.38pt,115.04pt) circle[radius=99.32pt];
\draw[line width=1.35pt] (143.34pt,130.03pt) circle[radius=81.52pt];
\draw[line width=1.32pt] (44.29pt,118.68pt) circle[radius=39.31pt];
\draw[line width=1.35pt] (243.07pt,127.01pt) circle[radius=38.26pt];
\draw[line width=1.44pt] (142.90pt,229.49pt) -- (144.18pt,15.72pt);
\draw[line width=1.17pt] (8.68pt,135.32pt) -- (64.14pt,112.54pt);
\draw[line width=1.38pt] (12.84pt,95.10pt) -- (64.14pt,112.54pt);
\draw[line width=1.17pt] (50.37pt,78.92pt) -- (64.14pt,112.54pt);
\draw[line width=1.35pt] (64.14pt,112.54pt) -- (143.53pt,130.06pt);
\draw[line width=1.32pt] (64.14pt,112.54pt) -- (143.66pt,114.88pt);
\draw[line width=1.29pt] (11.99pt,64.22pt) -- (143.66pt,114.88pt);
\draw[line width=1.32pt] (143.53pt,130.06pt) -- (224.68pt,124.71pt);
\draw[line width=1.32pt] (143.66pt,114.88pt) -- (242.41pt,126.89pt);
\draw[line width=1.32pt] (242.41pt,126.89pt) -- (270.62pt,153.56pt);
\draw[line width=1.32pt] (242.41pt,126.89pt) -- (277.59pt,110.50pt);
\draw[line width=1.23pt] (143.66pt,114.88pt) -- (265.04pt,81.12pt);
\draw[line width=1.23pt] (223.95pt,124.88pt) -- (217.30pt,95.74pt);
\node[inner sep=0pt] at (144.00pt,246.84pt) {\normalsize A};
\node[inner sep=0pt] at (135.90pt,202.50pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (138.48pt,136.38pt) {\normalsize M};
\node[inner sep=0pt] at (139.20pt,108.78pt) {\normalsize H};
\node[inner sep=0pt] at (137.70pt,57.36pt) {\normalsize K};
\node[inner sep=0pt] at (137.34pt,38.46pt) {\normalsize G};
\node[inner sep=0pt] at (144.30pt,0.00pt) {\normalsize Z};
\node[inner sep=0pt] at (0.00pt,138.36pt) {\normalsize F};
\node[inner sep=0pt] at (38.52pt,128.28pt) {\normalsize B};
\node[inner sep=0pt] at (35.64pt,115.26pt) {\normalsize Ṣ};
\node[inner sep=0pt] at (69.12pt,121.08pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (75.72pt,106.92pt) {\normalsize S};
\node[inner sep=0pt] at (6.54pt,90.66pt) {\normalsize Q};
\node[inner sep=0pt] at (49.20pt,69.18pt) {\LARGE ʿ};
\node[inner sep=0pt] at (15.66pt,58.20pt) {\normalsize N};
\node[inner sep=0pt] at (274.02pt,161.10pt) {\normalsize LA};
\node[inner sep=0pt] at (217.08pt,149.58pt) {\normalsize W};
\node[inner sep=0pt] at (218.70pt,134.34pt) {\normalsize L};
\node[inner sep=0pt] at (246.78pt,136.98pt) {\normalsize D};
\node[inner sep=0pt] at (284.04pt,106.32pt) {\normalsize Y};
\node[inner sep=0pt] at (205.50pt,89.34pt) {\normalsize Sh};
\node[inner sep=0pt] at (265.56pt,73.62pt) {\normalsize Ḍ};\end{tikzpicture}\footnote{Nallino prints the figure as the codex gives it, “most ineptly” in his words. Schiaparelli, in his commentary, points out that the circle of the ecliptic and the inclined circle cannot be drawn in one plane as two circles about different centers, that the nodes B and D are put 90 degrees from the line of the apsides, which is true of no planet, and that the lines of sight need not touch the epicycles. He suspects that the circle drawn about M as large as the ecliptic was at first the equant of Ptolemy's theory, the circle about which the center of the epicycle moves uniformly.}\end{center}

\ArRep{96}He said: I first drew the circle of the parecliptic sphere, marked ABGD with its center at H; then another circle, for the inclined sphere, marked ḤBZD, with its center also at H, as they lie on the sphere; and a third circle, for the eccentric sphere, marked ḤṬKL with M at its center. It is clear that the point Ḥ is the farthest distance and the point K is the nearest distance of the eccentric sphere. We make the point Ṭ on the eccentric sphere the center of the circle of the epicycle and draw the circle of the epicycle about it, marked FQS. From it we draw the line MṬQ and the line HṬF. We take the star’s position on the epicycle to be the point ʿ and draw the line HʿN, along which the motion of the star is seen on the ecliptic. It is clear that the diameter AZ passes through the centers. We also take the point L on the eccentric sphere as a center and draw a circle about it for the epicycle, marked YLASh. We draw the lines MLY and HLLA, put the star at position Sh on the epicycle, and draw the line HShḌ, along which it is seen on the ecliptic.\footnote{The text has S for Sh, in the letters of the second epicycle (the codex has ʿ) and for the position of the star on it; the figure and what follows have Sh, as Nallino's translation reads.}

It is clear in these circles that if the point A is the direction of the farthest distance on the ecliptic, the star is at the point ʿ on the epicycle whose center is Ṭ, and the center of the epicycle is at the point Ḥ, the line drawn from H passes through the center M and the points A and Ḥ. We find the point of farthest distance on the epicycle at Q on the line MṬQ. For the line MṬQ then takes the position of the line HMA, and Q is then in the position of A. So the mean and true farthest distances are the same, with no difference, because the line HṬF, along which the point of true farthest distance is seen, then also takes the position of the line HA. But when the center of the epicycle comes to the position \Ar{97}Ṭ, between the points Ḥ and K on the eccentric sphere and less than halfway around its circle, the position of the true farthest distance on the epicycle is the point F and the position of the mean farthest distance is the point Q. The star’s motion on its own epicycle is reckoned from there, and is the arc Qʿ. So its motion in anomaly is greater than the arc Qʿ by the arc QF, which is the difference. Likewise, the position of the center of the epicycle as seen on the ecliptic from H is less than the position seen from the center M, again by the arc QF, for the point F is nearer to M than the point Q is. Likewise, if we put the center of the epicycle in the second half of the circle, at the point L, the position of the center of the epicycle as seen on the ecliptic from the center H is greater than the position seen from the center M by the arc LAY. So the true farthest distance as seen from the center H is less than the mean farthest distance as seen from the center M, again by the arc LAY. For the star is at the mark Sh on the epicycle, and its mean motion on its own epicycle is from the point Y to the point LA and then to the point Sh, while its true motion starts at the point LA. The arc LASh of the epicycle is thus smaller than the arc YLASh by the arc YLA. That is why the equation of the anomaly and the center is added to the center when the center of the epicycle moves between the point of farthest distance on the eccentric sphere and its point of nearest distance, on the side toward L, and is subtracted from the anomaly. When the center of the epicycle is on the other half of the eccentric sphere, the half toward Ṭ, the equation of the anomaly and the center, which is the arc YLA, is subtracted from the center and added to the anomaly. Once the position of the true center on the ecliptic is known, it gives the shares of the variation to take from the increase and decrease that the epicycle has when it deviates, for it is on the eccentric sphere.\footnote{The text has the center of the epicycle move uniformly about the center M of the eccentric, and so counts the “center” at M; in Ptolemy's theory the uniform motion is about the equant point, which lies as far from M as H does, on the other side (Schiaparelli, in Nallino's commentary). On the side of Ṭ the equation is the arc QF; the text names the arc Y LA of the other half (Nallino).}

Again, if the star is at ʿ on the epicycle, its distance from the point Q is less than half the circle of the epicycle. So the position at which it is seen on the ecliptic is greater than the position of the center Ṭ on the ecliptic by the arc on the perpendicular ʿṬ. If the star is at Sh, the arc LASh of the epicycle is greater than half its circle. So the position at which it is seen on the ecliptic is less than the position at which the center L is seen by the arc that falls on the perpendicular LSh. That is why the star’s mean equation, corrected for the deviation of the epicycle, is added to the \Ar{98}corrected center if the star’s corrected anomaly is less than 180°, and subtracted from it if the corrected anomaly is greater than 180°. What we get after that addition or subtraction is the distance of the star on the ecliptic from the point of farthest distance of the eccentric sphere, whose position on the ecliptic is specified.\footnote{“The arc on the perpendicular ʿṬ” is the arc whose sine is the perpendicular from Ṭ to the line of sight Hʿ, that is, the angle at H between the center of the epicycle and the star; in the figure the line of sight touches the epicycle at ʿ (Schiaparelli, in Nallino's commentary).}

As for the cause of retrogradation in the wandering stars, the change in the star’s equation, in increase and decrease, in a single day at some of its positions on the epicycle is greater than its mean motion, which is the motion of the center of the epicycle on the eccentric sphere in a day. So suppose the true position of the star is worked out for a day and its motion for another day is then added to its mean position. If we then subtract from this an equation greater than the first by more than its mean motion on that day, or add to it an equation smaller than the first by more than the star’s mean motion in a day, the star’s position on the ecliptic is less than where it was at first. This can happen only when the star is in the nearer half of its epicycle, which is necessarily smaller than the upper half, because the arc of the eccentric sphere bounds these two halves. The lower half is the arc ShW, while the upper half is the arc WLAYSh. So when the star’s motion from the point of farthest distance on the epicycle brings it to W, it is there as if standing planted in the circle, for it now lies on the tangent to the epicycle drawn from H. At that point the change in its equation for a day, in decrease and increase, is equal to its mean motion for a day. So no motion is seen until it passes W and enters the lower half. Its motion on the ecliptic continues to be seen toward the preceding signs until it reaches the mark Sh and lies on the tangent a second time, as if it stood poised to rise in the circle in that direction. Once it rises past Sh, its motion begins to be seen in the direction in which the signs follow one another, for as long as it is in the upper half of the epicycle. Yet there is no retrogradation in the motion of the star itself. This happens only as we see it, because the centers of its spheres differ and because of its position on the epicycle.\footnote{In modern terms, the motion in longitude in a day is the mean motion together with the change of the equation; when the change is negative and greater than the mean motion, the star goes backwards. The passage from “So suppose the true position” restates this obscurely (Schiaparelli, in Nallino's commentary).}\NoteComma \footnote{Delambre, cited by Nallino, points out that at the point of contact the star moves along the line of sight, so that its motion on the epicycle adds nothing to the motion of the center: the star is not stationary there, and the stations fall between the points of contact and the nearest point of the epicycle. The points of contact are not where the epicycle cuts the eccentric either, as the figure itself shows (Nallino).}

As for the sun and the moon, this does not happen with them as we see them, for the motion of each in a day is many times as great as the change in its equation in a day. So no state of retrogradation is apparent in either, even though each must in itself move in the nearer half of its epicycle. We perceive no such thing in them.

We have tested the motion of each of these \Ar{99}five wandering stars many times at positions on their epicycles: first when the star meets the point of farthest distance on its epicycle, second when it meets the point of mean distance, and third when it meets the point of nearest distance. We also tested it at other positions that the center of the epicycle takes on the eccentric sphere, as it is farther from or nearer to that sphere’s point of farthest distance. We went on until we could see by how much their mean motions in longitude proved greater than the motions set down in Ptolemy’s book, and could also tell what came to light about the variation in their motions and the positions on the ecliptic of the farthest distances in their eccentric spheres. We corrected this and set it down in the tables after adding to their motion in longitude the correction we found for each one. As for their equations, we found them close to what is in Ptolemy’s book, and the same was true of the positions of their farthest distances. So we left them as they were, except for the farthest distance of Jupiter. We measured it against the moon many times, taking the moon’s apparent position at the times of measurement, and found that it fell short of the value set down by close to eight degrees.\footnote{In the 740 years between the epochs of Ptolemy's tables (AD 137) and al-Battānī's (AD 880), al-Battānī's mean motions in longitude exceed Ptolemy's by 2° 54′ for Saturn, 3° 5′ for Jupiter and 4° 12′ for Mars, and are better than his (Nallino). Al-Battānī's farthest distances of Saturn and Mars are 20° 18′ greater than Ptolemy's (for Mars with Nallino's correction of the minutes), that of Jupiter only 12° 19′, the 8 degrees of the text. He had raised Ptolemy's longitudes of the fixed stars by 11° 10′; Nallino does not know why he used 20° 18′ for the farthest distances, and supposes that he relied on his own observations.}

The motions of the superior stars on their epicycles are what remains of the sun’s mean motion when the star’s mean motion in longitude is subtracted from it, while the mean motion of Venus and Mercury is the same as the sun’s mean motion. As for the anomalies of those two, then, they come from the tables. We find that the anomaly of Venus exceeds the value set down for it by about four and a half degrees, and that of Mercury by about two and a half degrees. We divided this by the time between us and Ptolemy and added the amount that fell to one day to the daily motion in anomaly of each of the two stars. We let nothing go that we thought might give rise to an error without setting it right as far as we could, even though their motions are not known exactly, nor can the motions of the two luminaries be ascertained. For the observations of them were made only when they came roughly into line with some of the fixed stars. And since their farthest distances also move with the motion of the sphere of the fixed stars, we had no need to draw up tables of motions for the anomaly of each of the superior stars or for the motion of the two inferior stars, or to measure their farthest distances against the Heart of the Lion or any other of the fixed stars. We also left out mention of the observations we had of them at the positions mentioned, for the sake of brevity and to keep what we are trying to show for each of the two stars from running too long.\footnote{Over the 740 years between the epochs of the two sets of tables, al-Battānī's anomalies exceed Ptolemy's by 4° 28′ for Venus and by 0° 57′ for Mercury; Nallino's translation therefore has 1 degree for Mercury, where the codex has 2½ and Plato of Tivoli 11½. Such tables, with the positions measured from the Heart of the Lion (Regulus), are in Theon's tables (Nallino).}\NoteComma \footnote{The text denies this of the sun and moon as well. The reason that follows, that the observations depended on the fixed stars, fits only the wandering stars; the sense must be that their motions are not known as exactly as those of the two luminaries.}

As for the latitudes of the three superior stars, I mean Saturn, Jupiter, and Mars, they are close to the values we found for them in Ptolemy’s book. So we kept those values as they were for finding their latitudes. As for Venus and Mercury, \Ar{100}we found a large discrepancy in their latitudes. It arose, we think, from the procedure used to find the latitude. So we changed the method we found for them in Ptolemy’s book to one we saw came close to and agreed with what we find of their latitudes by observation. It may be that what went wrong in the procedure in Ptolemy’s book came from the translator of his Greek words, or from an error in the copy from which they translated the book. God knows best.\footnote{Al-Battānī's procedure for the latitudes of the five stars is in chapter 47.}
\UnitHead{Chapter 32}{32}{On finding the eras of the Arabs, Romans, Copts, and Persians and converting from one to another}{\footnote{The translation reads “\AR{المستقبلة}” for “\AR{المستقباة}” (p. 105, line 4) and “\AR{بتأريخ}” for “\AR{يتأريخ}” (p. 105, line 9), misprints that the corrigenda do not list.}\ArRep{100}}{Chapter 32. On finding the eras of the Arabs, Romans, Copts, and Persians and converting from one to another}

He said: The names of the Arab months are al-Muḥarram, Ṣafar, Rabīʿ al-Awwal, Rabīʿ al-Ākhir, Jumādā al-Ūlā, Jumādā al-Ākhira, Rajab, Shaʿbān, Ramaḍān, Shawwāl, al-Qaʿda, and al-Ḥijja. They alternate, one month of thirty days and one of twenty-nine days, except for Dhū l-Ḥijja, which has twenty-nine days and a fifth and a sixth of a day.\footnote{A fifth and a sixth make 11/30 of a day: the lunar year has 354 11/30 days, which rest on the synodic month of 29;31,50 days (Nallino). Over thirty years Dhū l-Ḥijja gains 11 days, and the year in which it has 30 days is a leap year.}

The names of the Roman months, starting where the Greeks and the people of Egypt start, are Aylūl, 30 days; Tishrīn al-Awwal, 31 days; Tishrīn al-Thānī, 30 days; Kānūn al-Awwal, 31 days; Kānūn al-Ākhir, 31 days as well; Subāṭ, 28 days and a quarter of a day—the quarters are added one to the next for three successive years, and the fourth is made a leap year, so that Subāṭ then has 29 days; Ādhār, 31 days; Nīsān, 30 days; Ayyār, 31 days; Ḥazīrān, 30 days; Tammūz, 31 days; and Āb, 31 days. So the non-Arab year has a total of 365 days and a quarter of a day, and the leap year has 366. That is the year in which Subāṭ has a full twenty-nine days, inshallah.\footnote{These are the Syrian names of the Julian months, from September to August. Other Arabic writers begin the year with Tishrīn I, October, as was the custom of the Syrians; al-Battānī begins it with 1 September, as the Byzantine indiction did (Nallino).}\NoteComma \footnote{Nallino's Latin prints 21 days for Tammūz, a misprint; the Arabic text has 31.}

The names of the Persian months are Farwardīn Māh [its first day is Nayrūz], Ardibihisht Māh, Khurdādh Māh, Tīr Māh, Murdādh Māh, Shahrīwar Māh, Mihr Māh, Ābān Māh—the twenty-sixth day of Ābān Māh is Farwardajān, which lasts ten days, five of them the rest of Ābān Māh up to its due thirty, and five days set apart and not counted among the months; the sixteenth day of Mihr Māh is Mihrajān—Ādhar Māh, Day Māh, Bahman Māh, and Isfandārmadh Māh. Each month has thirty days, and the five after Ābān Māh are \Ar{101}extra days set apart. So the Persian year has a total of three hundred and sixty-five days, with no fraction, inshallah.\footnote{\emph{Māh} is Persian for “month”; \emph{Nayrūz}, “new day”, is the Persian new year. The words in brackets stand after Ardibihisht-māh in the codex; Nallino moves them here. The five added days stood after Ābān-māh in al-Battānī's time; the Farwardajān is the festival of the last ten days of the year.}

The names of the Coptic months are Tūt, Bāba, Atūr, Kiyahk, Ṭūba, Amshīr, Barmahāt, Barmūdha, Bashans, Baʾuna, Abīb, and Misrā. Each month has thirty days, and five days are set apart after the months, called the added days. So the Coptic year has a total of three hundred and sixty-five days and a quarter of a day, and in the fourth year it has 366 days. As for the eras of the Romans and the Copts, for the people of Egypt the reckoning is from the death of Alexander the Macedonian, and for the Romans it is from the years of Dhū l-Qarnayn, Alexander. The two are twelve Egyptian years apart.\footnote{The era of Dhū l-Qarnayn is the Seleucid era, which al-Battānī begins on Saturday 1 September 312 BC; the era from the death of Alexander is the era of Philip, which he takes from Theon's tables (Nallino). The Coptic era of this chapter, as the rules below show, is the Alexandrian era of Augustus, whose first day al-Battānī puts on Friday 29 August 25 BC, 287 Julian years less 3 days after the era of Dhū l-Qarnayn (Nallino).}

If you want to find, by the years of the Hijra, the first day of any month you choose in the Arab years, take the completed years of the Hijra and multiply them by three hundred and fifty-four days and a fifth and a sixth of a day. Look at the result: if there is a fraction and it is less than half a day, drop it and do not count it; if it is more than half a day, count it as a day and add it to the total number of days. The number of days you get is what has elapsed from the beginning of the Hijra to the end of that completed year. This is the root, so keep it. Then take this root, add five days to it, and subtract seven at a time from the sum. What remains, whether less than seven or seven, is the sign of the coming year. Count it from Sunday, and the reckoning will bring you to the day on which al-Muḥarram begins in the year you are in, the incomplete year. If you want another month, add to the sign of the year, for the completed months that have elapsed, two days for one month and one day for the next. That makes three days for every two completed lunar months. If there is only one month, or a single month is left over, take two days for it. Then subtract seven at a time and count what is left, whether less than seven or seven, from Sunday. The reckoning will stop at the day on which the month whose sign you wanted begins. This is the reckoning followed in astronomical handbooks and chronologies, so do not depart from it for another, whether it gives more or less.\footnote{In the count from Sunday, 1 is Sunday, 2 Monday, and 7 Saturday. With no complete years the sign is 5, a Thursday: the astronomers' first day of the Hijra, 15 July 622; in civil use the era began on Friday (Nallino). Months of 30 and 29 days leave 2 and 1 when the sevens are subtracted.}

If you want to find the first days of the Roman months by the era of Dhū l-Qarnayn, starting where the Egyptians do, take the completed years of Dhū l-Qarnayn and add a quarter of them. If there is a fraction in the result, do not count it, whether it is more than half or less. Then multiply the total by three hundred and sixty-five days and subtract seven at a time from the result. What remains, whether less than seven or seven, is the sign of the year. Count it as before, and you will come to the first day of Aylūl in the coming year, the one you are in. If the fraction is exactly half, the year coming in is a leap year—I mean the coming year. If it is more than half or less, it is not. \Ar{102}If you want a month other than Aylūl, add to the sign of the year, for the completed months of the year that have elapsed, two days for each month of thirty days and three days for each month of thirty-one days. Take nothing for Subāṭ unless the year is a leap year, in which case take one day for it. Subtract seven at a time from the result and follow the earlier rule for counting off what is left. You will come to the first day of the month you want, inshallah.\footnote{Since 365 is 52 weeks and 1 day, the multiplication by 365 does not change what remains when the sevens are subtracted. As stated, the rule leaves out the leap day in the year after a leap year: for 1 Aylūl 1192 of Dhū l-Qarnayn, 1 September 880, a Thursday, it gives Wednesday. Counting a fraction of three quarters as a whole day gives the right day in every year.}

If you want to find the first days of the Persian months from their known years, take the completed years of Yazdajird son of Shahryar son of Khosrow, king of the Persians. Always add three and multiply by three hundred and sixty-five. Subtract seven at a time from the result and count what is left, whether less than seven or seven, from Sunday. The day on which the count stops is the first day of Farwardīn Māh, which is the day of Nayrūz. If you want another of the Persian months, add to the sign of the year by which you found the day of Nayrūz two days for each completed month of the year that has elapsed, except for Ābān Māh, for which you take nothing. Then subtract seven at a time and follow the rule of counting off from Sunday. Take the day on which the count stops as the beginning of the month you wanted.\footnote{The era of Yazdajird began on Tuesday 16 June 632 (Nallino). Ābān-māh with the five added days has 35 days, a whole number of weeks (Nallino).}

Know that the Copts are three days ahead of the Greeks of Egypt at the beginning of Aylūl, and that in their era they gain a day on the Greeks every four years. If you want to find the first days of the Coptic months, take the completed years of Dhū l-Qarnayn, always add six to them, and multiply by the number of days in the year. Subtract seven at a time from the result and treat what is left, whether less than seven or seven, as before. The day the count brings you to is the first day of Aylūl, which is Tūt, in the coming year. If you want another month, add to the sign of the year, for the completed months of the year that have elapsed, two days for each completed month. Subtract seven at a time from the result and count what is left, whether less than seven or seven, from Sunday. The day you reach in the count is the first day of the month you want. If all the months have elapsed, count off five days after that. Then the coming year begins, because those days are the added days, which are not counted among the months, inshallah.\footnote{In the year before a Roman leap year the Copts begin their year only two days before Aylūl: the Alexandrians put their extra day at the end of that year (Nallino, after a chronological fragment ascribed to Heraclius). The six makes the count begin on a Friday, the first day of the Coptic era as al-Battānī reckons it; the codex has 7, Plato of Tivoli 5 (Nallino).}

If you want to find the date in the Roman era from the era of the Hijra—this is conversion—and so find what day you are on in the Roman months and how many years of Dhū l-Qarnayn there are, take the Arab root I told you to keep and add three hundred and seventeen to it. To the result add what has elapsed of the year in Arab months and days. Divide the sum by three hundred and sixty-five days and a quarter of a day. The quotient gives completed years; always add nine hundred and thirty-two years to them. The sum gives the \Ar{103}completed years of Dhū l-Qarnayn, so keep them. From the days left over, which fall short of a year, subtract the number of days in each month, starting with Aylūl. What you get is completed months; what does not make up a month is the number of days that have elapsed in the month you have reached, the coming month that you are in. If a fraction is left over, do not count it. If the fraction is exactly half, the year you are in—the coming year, which was not included in the count of the years you kept—is a leap year. So take a full twenty-nine days for Subāṭ in that year, inshallah.\footnote{The 317 days run from 1 Aylūl 933 of Dhū l-Qarnayn, 1 September 621, to the first day of the Hijra, 15 July 622; 932 years of the era were then complete (Nallino).}

If you want to find the date in the Coptic era exactly from the Roman era, take the years of Dhū l-Qarnayn including the year you are in, even if you are only on its first day. Then subtract two hundred and eighty-seven and take a quarter of what is left. If there is a fraction, do not count it; if there is no fraction, the year you are in is a leap year. When there is no fraction, subtract one day from the total you get from the quarters, unless Subāṭ has ended. Once Subāṭ has ended, add that day back to the quarters. To the result always add the three days by which the Copts are ahead of the Greeks at the beginning of Aylūl, which is Tūt. To that total add the days from the first of Aylūl to the day you are on. If it is greater than 365, subtract that number from it—I mean, subtract 365 from it—and add one completed year to the years of Dhū l-Qarnayn you have. If the year is a leap year and Subāṭ has ended, take 29 days for it and subtract 366 days from the total number of days. The days left after that are the Coptic days that have elapsed in the Coptic year you are in. Subtract thirty days for each month, starting with Tūt. What you get is completed months, and what is left under thirty is the number of days that have elapsed in the Coptic month you are in. It is by this era that you find the motions of the planets using Theon’s canon, after adding 12 years to the years so that they are reckoned from the death of Alexander the Macedonian. Do not include the first month shown in the tables in the count of the months.\footnote{287 is the number of years between the era of Dhū l-Qarnayn and the Coptic era of this chapter (Nallino). Theon's tables give the motions at the beginnings, not the ends, of the months, days and hours, so that their first month adds nothing (Nallino).}

If you want to calculate the date in the Persian era from the era of the Hijra, take the Arab root I told you to keep. Add to it, for the part of the year that has elapsed, thirty days for one month and twenty-nine days for the next. Add also the days that have elapsed in the Arab month you are in. The total is the number of days that have elapsed from the beginning of the Hijra to the day you wanted. Subtract from it three thousand six hundred and twenty-four days, the days between the Hijra and Yazdajird, and divide what is left by 365. The quotient gives completed years from the death of Yazdajird. For what remains under 365, take the number of days for each month, starting with Farwardīn Māh. The day you reach is the elapsed day of \Ar{104}the coming Persian month you wanted. When you count Ābān Māh, reckon thirty-five days for it on account of the five added days put with it—I mean, they are set apart after it and are not counted. The day that follows the one that completes the count of days in the Persian year is the day of Nayrūz in the Persian months. Know this and take care to understand it, and you will get it right, inshallah.\footnote{The 3624 days run from the first day of the Hijra, 15 July 622, to the first day of the era of Yazdajird, 16 June 632. “The death of Yazdajird” is a slip for his accession, which is not rare in Arabic writers (Nallino).}

If you want to find the date in the era of the Hijra from the Roman era, starting where the Egyptians do, subtract nine hundred and thirty-two years from the completed years of Dhū l-Qarnayn. Multiply what remains by three hundred and sixty-five days and a quarter of a day. If there is a fraction, keep it. Then subtract three hundred and seventeen days from your total. To what is left add the days that have elapsed in the year you are in, from the first of Aylūl to the day you are on. The result is the number of days that have elapsed from the beginning of the year of the Hijra to the day you wanted. Divide it by 354 days and a fifth and a sixth of a day. The quotient gives completed years that have elapsed since the beginning of the Hijra. If there is a fraction in the remainder and it is less than half, drop it and do not count it; if it is more than half, make it a full day and add it to the days. Then count off the days from al-Muḥarram, taking the number of days in each month, one month of 30 days and one of 29 days. What you get is the completed months that have elapsed in the next year, I mean the coming year of the Hijra, the one you are in, which was not included in the count of years. The days left over that do not make up a month are what has elapsed of the Arab month you are in.

If you are looking for the date in the era of the Hijra from the Persian era, take the completed years of Yazdajird and multiply them by 365 days. Add to the result the days from the first of Farwardīn Māh to the day you want, and add three thousand six hundred and twenty-four to the sum. The result is the number of days that have elapsed since the beginning of the Hijra. Turn that into Arab years by the earlier rule.

If you want to calculate how much of the Persian era has elapsed from the Roman era, take the completed years of Dhū l-Qarnayn and subtract nine hundred and forty-three years. The years left are the ones you want, so keep them. Then take a quarter of them and, if there is a fraction, do not count it. Whatever number of days the quarters add up to, always add seventy-seven days to them. Add to the result the days from the first of Aylūl to the day you want. If the sum is greater than 365 days, subtract 365 days from it and add another year to the years you kept. Count off the remaining days, taking the number of days in each month, starting with the first of Farwardīn Māh as before. If the fraction from taking the quarters is three quarters, that year is a leap year, so give \Ar{105}Subāṭ 29 days in that year. If you need to know on which day of the Roman months the coming year’s Nayrūz falls, take the sum of the quarters and the seventy-seven and always subtract it from 366. Count what remains from Aylūl, taking the number of days in each month. The day you reach in that Roman month is the day of Nayrūz, the first day of the coming Persian year you are in. As for the Persian days and months after Nayrūz, they follow what I have described.\footnote{943 years of Dhū l-Qarnayn were complete on 1 September 632, and the 77 days run from the beginning of the era of Yazdajird, 16 June 632, to that day (Nallino). The Persian year has no quarter day, so the days of the quarters are added.}

If you want to calculate how much of the Roman era has elapsed from the Persian era, take the completed Persian years, multiply them by 365 days, and add the days from the first of Farwardīn Māh to the day you want. Divide the total by 365 days and a quarter of a day. The quotient gives completed years; add nine hundred and forty-three years to them. The result gives the completed years of Dhū l-Qarnayn. Count off the days that remain from Aylūl, taking the number of days in each month, and do not count any fraction. If no fraction remains, the year is a leap year, so count off 29 days for Subāṭ in that year.\footnote{As stated, the rule counts the days of the Persian era from 1 Aylūl, although the era began on 16 Ḥazīrān, 16 June 632, 77 days earlier: the 77 days must first be taken from the days, as the converse rule above adds them.}\NoteComma \footnote{By the rules given before, the leap year is the one in which the days that remain have a fraction of a quarter of a day. When no fraction remains, the year is the one after a leap year.}

If you want to find the date in the Roman era from the Coptic era, take the Coptic years, which are the completed Egyptian years of Dhū l-Qarnayn. Subtract two hundred and eighty-seven from them and find a quarter of what remains. Subtract that amount from the days that have elapsed in the coming Coptic year, the one you are in, from the first of Tūt to the day you want. Subtract three days from what is left and count the remainder from the first of Aylūl. The day you reach is the elapsed day of the Roman month you are in. If the days from the quarters are more than the days counted from the first of Tūt, subtract one year from the Coptic years and add 365 days to the days you have. Subtract from them the days that come from the quarters and count off what is left from Aylūl by the earlier rule. If there is a fraction in the quarters, do not count it.

If you add 12 years to the completed Coptic years, they will be reckoned from the death of Alexander the Macedonian. If you then add four hundred and twenty-four Egyptian years, the total gives the years of Ptolemy’s book, which he used to find the motions. This reckoning runs from the beginning of the reign of Nabonassar to the year you reach among the Coptic years and their days in the coming year. We have made tables for the eras of the Arabs and Romans by which you can find either from the other, and tables by which you can find the first days of their months. We have explained how to use them where the tables appear, so that you can easily find what you need of this whenever you want, inshallah.\footnote{The Arabic calls Nabonassar “the first Bukhtanaṣṣar”; the era of Philip began 424 Egyptian years after the era of Nabonassar (Nallino).}
\UnitHead{Chapter 33}{33}{On finding the mean position of the sun and the true position at which it is seen on the ecliptic, by the Roman and Arab eras}{\Ar{106}}{Chapter 33. On finding the mean position of the sun and the true position at which it is seen on the ecliptic, by the Roman and Arab eras}

He said: If you want to find the position of the sun on the ecliptic by the Roman era, keep the completed years of Dhū l-Qarnayn. Do not include the incomplete year you are in until the last day of Subāṭ ends at noon. Then include it in the count. Next look for the number of years you have in the number column of the tables of collected Roman years, which go up twenty years at a time. Where you find the same number, or the nearest one below it, take the corresponding degrees, minutes, and seconds written in the column for the mean of the sun, and write them down. Then subtract the years you found in the table from the years you had. What remains is single years. Look for the same number in the number column of the tables of single Roman years, and again take the corresponding degrees, minutes, and seconds in the column for the mean of the sun. Write each kind beneath its own kind, below what you wrote down first. Then look in the table of the Roman months for the name of the completed Roman month before the month you are in. Take the corresponding entry in the column for the mean of the sun and write those degrees, minutes, and seconds below what you wrote before, each kind beneath its own kind. Now enter the number of days that have elapsed in the Roman month you are in in the table of days for the mean of the sun. Again take the corresponding degrees, minutes, and seconds, and write them down with what you wrote from the three sources already mentioned. Start by collecting the seconds and adding them up. Subtract sixty at a time, count one minute each time you subtract sixty, and carry that to the minutes. Write what remains under sixty beneath the seconds. Then add up the minutes with what was carried to them from dividing the seconds. Subtract sixty at a time from the total, count one degree each time you subtract sixty, and carry that to the degrees. Write the minutes remaining under sixty beneath the minutes. Then add up the degrees with what was carried to them from dividing the minutes. If the total is more than one revolution or amounts to several revolutions—and a \Ar{107}revolution is 360 degrees—subtract the revolutions and write what remains under 360 beneath the degrees. The resulting degrees, minutes, and seconds are the mean of the sun gathered from the four sections. That is the position of the sun in its mean motion on the ecliptic, from the beginning of Aries. Subtract thirty from the degrees for each sign. What is left under thirty is the degrees, minutes, and seconds the sun has traveled through in the sign for which the count did not reach thirty.\footnote{The collected years (\emph{al-sinūn al-majmūʿa}) are tabulated in steps of twenty years, the Arab ones in steps of thirty; the single years (\emph{al-mabsūṭa}, “spread out”) run from one upwards. The years of the tables begin on 1 Ādhār, March, so that the leap day is the last day of the year; the mean motions at the epochs are for noon on 1 Ādhār (Schiaparelli, in Nallino's commentary).}

If you want to find the mean of the sun by the Arab years, take the years of the Hijra including the year you are in. Enter them in the tables of the motion of the sun in the column of collected Arab years, which go up thirty at a time. Look for the same number or the nearest one below it, noting the number of single years, and follow the rule I set out before for the Roman years and their months. The sum of the sun’s motion in the four sections, after you subtract the revolutions, is the mean of the sun. It comes to the same thing whichever era you work with. Let this description be your model for finding the means of the remaining planets and the anomalies.

Once you know the mean of the sun, subtract its apogee from its mean. Its anomaly is what remains, so write it beneath the mean of the sun. Then look for the anomaly of the sun in the two number columns of the tables for the equation of the sun. Take the corresponding degrees, minutes, and seconds written in the first column after the two number columns, headed “Equation of the sun,” and write them beneath the anomaly. Now look: if the anomaly of the sun with which you took the equation is less than 180 degrees, subtract the equation from the mean itself. If this anomaly is greater than 180, add the equation to the mean. What you get after the addition or subtraction is the true position at which the sun is seen on the ecliptic. Count it from the beginning of Aries and give thirty degrees to each sign. The count will bring you to the second of the minute of the degree of the sign in which the sun is.

This equation is for noon in the city of al-Raqqa on the day for which you made the calculation. If there are minutes with the anomaly, take the equation for the whole degree and keep it. Find the difference between it and the equation for one degree more. Take as much of that difference as those minutes are of sixty. Subtract the result from the equation you kept if that is the greater, and add the result to it if it is the smaller. The equation you kept for the whole degrees, after the addition or subtraction, is the precise equation for that anomaly. Let this be your model for dealing with all the other minutes you find with the anomalies of the moon and the planets, inshallah.\footnote{Al-Battānī begins the day at noon, as the astronomers do (chapter 29), not at sunset (Nallino).}

In the year 1191 of Dhū l-Qarnayn, on the first day of Ādhār, the apogee of the sun was at about 22° 15′ in the sign of Gemini, which is 82° 15′ from the beginning of Aries. \Ar{108}If you want to compute the position of the sun for a time before or after the year just mentioned, find the difference between that year and the year for which you want to compute it, and take one degree for every sixty-six Roman years. Subtract the degrees and minutes you get from 82° 15′ if the time of computation is before the year mentioned, and add them to it if the time of computation is after that year. Whatever the sun’s distance comes to after the addition or subtraction is its apogee in the year for which you made the computation. For its apogee moves with the motion of the sphere of the fixed stars, which, as we found by observation, is a degree every 66 Roman years. That is also approximately one degree every 68 lunar years. If you are reckoning by the Arab era, proceed as I have described to you.\footnote{1 March 880 (Nallino). In chapter 28 al-Battānī found the farthest distance at Gemini 22;17 from his observations of the year 1194. One degree in 66 years is 54 seconds 33 thirds a year (chapter 51; the modern value is about 50 seconds), and 66 Roman years of 365¼ days are 68 lunar years of 354 11/30 days.}
\UnitHead{Chapter 34}{34}{On finding the hours of computation in any city; these are the equal hours, called mean hours, after noon in the city of al-Raqqa}{\ArRep{108}}{Chapter 34. On finding the hours of computation in any city; these are the equal hours, called mean hours, after noon in the city of al-Raqqa}

He said: Suppose you want to find the hours of computation for any city you choose. These are the hours by which the motions of the planets are found in this book, since we set the computation of the planets in it for noon in the city of al-Raqqa on the day for which you are reckoning, and that is noon the next day. So the seventh seasonal hour of daylight is the first hour of the day that follows it. The count goes on in the same way to sunset, at its sixth hour, then in the same way to the sixth hour of the night, which is its twelfth, and in the same way to sunrise the next day and on to noon of that day, when the following day in turn ends.\footnote{Al-Battānī's day begins at noon, whereas the civil day of the Muslims begins at sunset (Nallino, after chapter 29).}

Once you know the number of hours from noon to the given hour, whether in daylight or at night, multiply whatever hours fall in daylight by the times in degrees of the daylight hours, taken at the sun’s degree in the specified clime. Multiply whatever hours fall at night by the times of the night hours, taken at the counterpart of the sun’s degree. If the hours are equal hours, multiply all of them by 15. Whichever way you got the result, subtract from it the degrees and minutes written under the sun’s degree in the tables for the equation of the days with their nights, as entered in the ascensions of the right sphere for the sign the sun is in. Divide what remains by \Ar{109}fifteen. What you get is the equal mean hours after noon, converted from unequal days to mean days. If your reckoning is for the city of al-Raqqa, these are the hours of computation. If it is for another city, take the difference in longitude between al-Raqqa and that city as shown in the tables of the longitudes of cities. Divide that by fifteen. The result in hours and parts of an hour gives the hours of distance, so keep them. Now look: if the longitude of the city is greater than the longitude of al-Raqqa, which is 73° 15′, subtract the hours of distance from the equal mean hours you found after noon in that city. For that city is to the east of al-Raqqa. If the city’s distance is smaller, add the hours of distance to those hours. What you have after the addition or subtraction is the equal hours after noon at al-Raqqa, which are the hours of computation. Enter them in the tables of hours, take the corresponding motions of the sun, moon, and planets, and add them to their means found for noon on the day for which you are reckoning.\footnote{The times of a seasonal hour are the degrees of the equator that rise in it. The equation of the days with their nights is that of chapter 29. Plato of Tivoli has 75;15 for the longitude of al-Raqqa (Nallino). Theon's tables give similar rules for the mean equal hours of Alexandria (Nallino).}

If the given hours are before noon on the day for which you are reckoning, subtract one day from the days of the month that have elapsed up to that day. Then take the hours from noon of the preceding day to the given hour and do with them what you did at first.
\UnitHead{Chapter 35}{35}{On setting up the ascendant and the twelve houses from the hours, and finding the hours from the ascendant}{\ArRep{109}}{Chapter 35. On setting up the ascendant and the twelve houses from the hours, and finding the hours from the ascendant}

He said: If you want to find the ascendant and the rest of the twelve houses from the hours that have passed in the day or night—though this has already been mentioned in passing in this book, in the chapter on finding the hours from the altitude—see whether it is day or night. If it is day, take the hours from sunrise to the given hour; if it is night, take them from sunset. If they are equal hours, multiply them by 15, whichever of the two times they come from—I mean night or day. If they are seasonal and are daytime hours, multiply them by the times of the daytime hours; if they are nighttime hours, multiply them by the times of the nighttime hours. Whatever the times of the \Ar{110}daytime hours come to after multiplication, add it to the times of ascension entered under the sun’s degree for the specified clime. Whatever you get from multiplying the nighttime hours, add it to the times of ascension entered under the degree opposite the sun’s degree in the clime. If either total is more than a revolution, subtract a revolution from it. Use the result after that, or before it if it was less than a revolution, to find the ascendant and the middle of the sky in the way set out at the beginning of the book. That is, carry the number you get to the tables of ascensions for the clime and, in that way, take the corresponding value from the shared degrees of the signs. What you get is the rising degree of the sign in which you found the number. Likewise, enter that very number in the ascensions of the right sphere and take the corresponding value in degrees of the signs. What you get is the degree of the middle of the sky. Once you know the ascendant, the descendant is its counterpart, and the degree of the fourth is the counterpart of the cardine of the middle of the sky.\footnote{The chapter on knowing the hours from the altitude is chapter 16; the ascensions and the hours of the clime are those of chapter 13 (Nallino). Al-Battānī counts the right ascensions from the beginning of Capricorn (chapter 5), so that the ascension of the ascendant in the clime, counted from Aries, is the right ascension of the middle of the sky (Nallino). The cardines are the four principal points of the ecliptic: the ascendant, the descendant, the middle of the sky and the fourth, or lowest, point.}

And if you want to find the ascendant from hours counted from noon, take their number from noon to the given hour. If they are equal hours, multiply them by 15. If they are seasonal, multiply any daytime hours by the times of the daytime hours and any nighttime hours by the times of the nighttime hours. Whatever you get, whichever of the two times it comes from, add to it the ascensions of the sun’s own degree in the right sphere. Use the total to find the ascendant and the middle of the sky in the same way, inshallah.

And if you want to set up the rest of the twelve houses, take the times of the hours of the ascendant’s degree in that clime, double them, and add them to the ascensions you used to find the ascendant and the middle of the sky: these are the times of ascension of the ascendant’s degree in the clime. Look up the total in the ascensions of the right sphere and take the corresponding value in degrees of the signs. What you get is the cusp of the eleventh house, in the sign where the number falls. Then add these times you used to find the cusp of the eleventh house to the doubled times of ascension of the ascendant’s degree as well. For the total, take the corresponding value in degrees of the signs in the ascensions of the right sphere. What you get is the cusp of the twelfth house, in the sign where the number falls. Then add those very same doubled times again to the number you used to find the cusp of the twelfth house, and take the corresponding value in the ascensions of the right sphere. It matches the ascendant’s degree exactly. Then subtract the doubled times from sixty. What is left is the remaining times, doubled as well. Keep them and add them to the number you used to find the ascendant’s degree in the right sphere, the one I told you \Ar{111}matches the ascendant’s degree. For the total, again take the corresponding value in degrees of the signs in the ascensions of the right sphere. What you get is the cusp of the second house. Then add the remaining doubled times again to the number you used to find the cusp of the second house, and take the value in degrees of the signs that corresponds to that total in the ascensions of the right sphere. What you get is the cusp of the third house. Likewise, if you were to add the remaining times to this number you used to find the cusp of the third house, it would match the degree of the fourth. Once you know the cusps of these houses, the cusp of the fifth is the counterpart of the cusp of the eleventh, the cusp of the sixth is the counterpart of the cusp of the twelfth, the cusp of the eighth is the counterpart of the cusp of the second house, and the cusp of the ninth is the counterpart of the cusp of the third. “Counterpart” means the degree opposite it across a diameter of the sphere, a diameter that spans one hundred and eighty degrees of the sphere. Once you have done this, you have computed the cusps of the twelve houses in degrees of the signs.\footnote{The houses are divided as al-Qabīṣī (Alcabitius) and Ibn Ezra teach: the half arc of the day of the degree of the ascendant, which is six of its seasonal hours of the daytime, and its half arc of the night are each divided into three equal parts, and circles through the poles of the equator mark the cusps of the houses (Nallino). The “doubled times” are the times of two seasonal hours of the daytime of the ascendant; what they fall short of 60 is the times of two seasonal hours of its night, since the hours of the day and of the night of a degree together make 30 times. Nallino would add, among the counterparts, “the cusp of the seventh is the counterpart of the ascendant”.}\NoteComma \footnote{The text says times of ascension. What is added is again the doubled times of the hours of the ascendant’s degree, as in the step before and the step after.}

As for finding the hours from the ascendant, look at the given ascendant. If it lies between the sun’s degree and its counterpart, in the order of the signs, it is day. If it lies between the degree of the sun’s counterpart and the sun’s degree, it is night. If it is day, subtract the ascensions of the sun’s degree from the ascensions of the ascendant’s degree in the clime. What is left is how much of the sphere has turned from sunrise to the rising of that degree. If it is night, subtract the times of ascension of the counterpart of the sun’s degree from the times of ascension of the ascendant’s degree. What is left is how much of the sphere has turned from sunset to the rising of that degree. If it is day, divide what has turned of the sphere by the times of the daytime hours. The quotient gives the hours, and the remainder gives a fraction of an hour. If it is night, divide what has turned of the sphere by the times of the nighttime hours. What you get is how much of the night has passed in seasonal hours. If you divide that turn of the sphere by 15, the result is in equal hours.
\UnitHead{Chapter 36}{36}{On finding the true position of the moon on the ecliptic}{\ArRep{111}}{Chapter 36. On finding the true position of the moon on the ecliptic}

He said: If you want to find the true position on the ecliptic where the moon is seen at any time you choose, work out the mean of the moon and its anomaly for the day you want and the hour in question, following the procedure I showed you in the \Ar{112}four sections and using the hours of computation. Find the mean of the sun for that time as well. Then subtract the mean of the sun from the mean of the moon and double what remains. The result is the doubled distance. If it is more than a revolution, subtract a revolution from it. Enter the remainder in the two number columns of the tables for the equation of the moon and take the corresponding value in the third column, and also the minutes that correspond to it in the fourth column. Keep each separate, with its own name. I mean this: what you get in the third column is the equation of the anomaly, so write it down under the anomaly; what you get from the fourth column is the shares of the difference, so write them off to the side. Now check the doubled distance you used to find the equation. If it is less than 180°, add what you got for the equation of the anomaly to the anomaly; if it is more than 180°, subtract that equation from the anomaly. Whatever the moon’s anomaly comes to after the addition or subtraction is the corrected anomaly. Look for that value again in the number columns of the tables for the equation of the moon, and take the corresponding entry in the fifth column, headed Nearest Distance. Whatever it is, write it down beneath the minutes from the fourth column. Then also take the entry corresponding to that corrected anomaly in the second column, headed Single Equation. What you get is its single equation, so write it off to the side. Then see how much of sixty the minutes from the fourth column make, and name them by their ratio, whether it is a half, a quarter, a third, or less or more than that. Take that proportion of what you wrote down for the fifth column, and always add whatever you get to the single equation you wrote down. The total is the compound equation. Add this compound equation to the mean of the moon if its corrected anomaly exceeds one hundred and eighty degrees, even by a minute, and subtract it from the mean if the anomaly is less than 180°. Whatever the mean of the moon comes to after the addition or subtraction is the true position on the ecliptic at which the moon is seen. Count it off from the beginning of Aries as described earlier, and you will arrive at the degree and minute of the sign in which it lies, inshallah.\footnote{The rules are Ptolemy's (\emph{Almagest} V 8). The translation follows Nallino's emendanda (Part II, p. XXXI) in reading “\AR{حِدَته}”, “separate”, at p. 112, line 4. The four sections are those of chapter 33, the hours of the computation those of chapter 34. The columns are counted without the columns of numbers (Nallino). The third column holds the arc between the true and the mean farthest distance of the epicycle, the second the single equation, the fifth the increase of the equation at the nearest distance of the eccentric, and the fourth the sixtieths of that increase that apply at a given doubled distance (chapter 30).}

Then check the moon’s corrected anomaly. If it is less than 180, the moon is gaining speed, and if it is greater, it is losing speed. Whenever the anomaly is from 0 to 95, its motion is less than the mean motion; whenever it is from 95 to 180, its motion is greater than the mean motion. So too from 180 to 265: its motion is greater than its mean motion. From 265 to the end of the revolution it is less than the mean motion. The same rule applies to the sun as well.\footnote{The true motion equals the mean motion where the moon is on a line from the earth that touches the epicycle, at the anomaly of 90 degrees and the greatest equation, here 5 degrees: hence 95 and 265. For the sun, whose greatest equation is about 2 degrees, the numbers are 92 and 268; and at the quadratures, where the greatest equation of the moon reaches 7;40, they are 97;40 and 262;20 (Schiaparelli, in Nallino's commentary).}
\UnitHead{Chapter 37}{37}{On finding the position of the northern node, called the Dragon’s Head}{\footnote{The Arabic name of the Dragon’s Head is “the head of the \emph{jawzahar}”. \emph{Jawzahar}, from the Persian \emph{gawzahr}, means the orbit of the moon, its nodes, and above all its ascending node (Nallino).}\Ar{113}}{Chapter 37. On finding the position of the northern node, called the Dragon\9040\031s Head}

He said: If you want to find the position of the northern node, called the Head, work out its mean for the time in question by the procedure described for working out the means. Whatever it comes to, always subtract it from 360°. What is left is the position of the northern node on the ecliptic. Count it off from the beginning of Aries in the prescribed way. As for the position of the southern node, called the Tail, it lies across the diameter of its sphere. It is the degree opposite the Head’s degree, degree for degree, and never strays from that position.\footnote{The nodes move backwards, against the order of the signs, so the motion taken from the tables is subtracted from 360 (Nallino).}
\UnitHead{Chapter 38}{38}{On finding the moon’s latitude from the belt of the signs and the directions of that latitude}{\ArRep{113}}{Chapter 38. On finding the moon\9040\031s latitude from the belt of the signs and the directions of that latitude}

He said: If you want to find the moon’s latitude, which is its distance from the belt of the signs, subtract the computed position of the Head from the moon’s computed true position. What is left is the argument of latitude. Or, if you like, add the mean of the Head to the moon’s true position. If it comes to more than a revolution, subtract a revolution from it. What you get after that, or before it, is the argument of latitude. The two ways come to the same thing. Once you know the argument of latitude, whichever of the two ways you used, enter it in the two number columns of the tables for the equation of the moon and take the corresponding value in the sixth column, labeled Latitude of the moon. What you get is its latitude at that time. If you want to find it by calculation, take the sine of the argument of latitude and multiply it by five parts and thirteen minutes, which is the sine of the full latitude. Divide the product by the radius and find the arc that corresponds to the result. Whatever the arc comes to is the moon’s latitude. Once you know the moon’s latitude by either method, check its direction: if the \Ar{114}argument of latitude is from 0 to 180, the latitude is on the north side of the ecliptic; if it is from 180 to 360, the latitude is on the south side.\footnote{The mean position of the head is the motion taken from the tables, before it is subtracted from 360 (chapter 37). The columns are counted without the columns of numbers (Nallino). 5;13 parts are the sine of 5 degrees, the greatest latitude of the moon (5;13,46 in al-Battānī's table of sines; Nallino); Plato of Tivoli has 5;30. In modern terms the rule is sin β = sin 5° · sin u, with u the argument of the latitude.}

And if you want to know whether it is ascending or descending on that side, look at the argument of latitude. If it is from 0 to 90, the moon is increasing in latitude and ascending in the north. If it is from 90 to 180, it is decreasing in latitude and descending from the north; from 180 to 270 it is increasing in latitude and descending in the south; and from 270 to 360 it is decreasing in latitude and ascending from the south. In short, once the moon leaves the Head, it lies to the north until it reaches the Tail. Once it passes the Tail, it lies to the south until it reaches the Head. For it is from the node of the Head that it passes to the north, and from the node of the Tail that it passes to the south, inshallah.
\UnitHead{Chapter 39}{39}{On finding the parallax that occurs for the moon in longitude and latitude, the cause of its occurrence, and finding it by calculation and by table}{\ArRep{114}}{Chapter 39. On finding the parallax that occurs for the moon in longitude and latitude, the cause of its occurrence, and finding it by calculation and by table}

He said: The moon’s parallax is the amount by which the position in which it is seen differs, when compared with the position in which it really is, the one that calculation gives. This is because the earth is larger in relation to the moon’s sphere than it is in relation to the spheres of the other stars, since the moon’s sphere is close to it, until you come to the ecliptic, in relation to which the earth is the size of a point. And since the center of the earth is the center of the ecliptic, the point from which the true view is taken, the difference in view comes only from the difference between the earth’s center and its surface, where the eyes see from, and that difference is the radius of the earth. That is why parallax is greater in the moon than in the other bodies and more evident to the senses. It occurs, and varies as it occurs, for two different reasons. One is the variation in the moon’s distance from the earth, and the other is the variation in its distance from the zenith in different parts of the sphere, along the circle of altitude that passes through the pole of the horizon, which is the zenith, and through the moon and the horizon. When the place where this circle cuts [the ecliptic] lies halfway between the \Ar{115}setting degree of the ecliptic and [the ascendant], at a distance of 90° from the ascendant, which is half of the semicircle, half of one hundred and eighty, and the measure of a right angle among the four angles of the sphere, parallax occurs in latitude alone, not in longitude. This can happen on the line of the middle of the sky at only two points of the ecliptic, the two solstitial points, I mean the beginning of Cancer and the beginning of Capricorn. For whenever either one is on the line of the middle of the sky, one of the two equinoctial points, I mean the beginning of Aries and the beginning of Libra, is on the eastern horizon and the other is on the western horizon, everywhere on earth. That is why each of the four angles is a right angle, and a right angle measures ninety degrees.\footnote{The text has “where the point of this circle” and, before it, “until it passes” for “that passes”; the translation follows the readings that Nallino proposes.}

With the other degrees of the sphere, however, when they are on the line of the middle of the sky, their distances from the horizon vary, falling above or below ninety, and the angles vary, growing smaller or larger. When any degree of the ecliptic from the beginning of Cancer to the end of Sagittarius is on the line of the middle of the sky, the midpoint between the rising and setting degrees of the ecliptic appears in every clime shifted west of the line of the middle of the sky. When any of the degrees from the beginning of Capricorn to the end of Gemini is there, the midpoint between the ascendant and the setting degree there shifts toward the east. With these two shifts, parallax on the line of the middle of the sky occurs in longitude and latitude together. It is the same in other parts of the sphere when the distance of the degree in question from the ascendant is greater than 90° or less than 90°, because the angle then comes out less than a right angle.\footnote{The translation reads “appears” (\AR{يظهر}) with Nallino for “rises” (\AR{يطلع}); “all the climes” means our climes, north of the tropic (Nallino).}

The ratio of parallax in latitude to parallax in longitude is the same as the ratio of the sine of the angle to the sine of what it lacks of a right angle. So if you multiply each of the two parallaxes by itself and add the products, the sum is equal to the parallax between the zenith and the moon in the circle of altitude multiplied by itself. Parallax in latitude always slants, from the zenith, toward the degree that this circle cuts when it is the circle of the middle of the sky. Parallax in longitude slants toward the horizon toward which the moon’s degree leans, by which I mean the eastern or western horizon, whichever the moon is nearer to than to the other.\footnote{With A the angle between the ecliptic and the circle of altitude through the moon and p the parallax in altitude, the parallax in latitude is p sin A and that in longitude p cos A (Nallino, after \emph{Almagest} V 19). The parallax in latitude falls on the side to which the arc from the zenith through the moon points when it is continued beyond the ecliptic; the “middle of the sky” here is the zenith (Schiaparelli, in Nallino's commentary).}

It is the cause of solar eclipses that most often makes it necessary to know this parallax, for you cannot fully understand them without fully knowing the amount of this parallax at every position of the horizon. As for lunar eclipses, we have no need of it, \Ar{116}since the moon is not itself the cause of its own eclipse as it is the cause of the sun’s eclipse. Something else causes its eclipse. This parallax is also perceptible in Venus and Mercury, but it is greater in Mercury because Mercury is nearer to the moon, especially when Mercury is at its nearest distance. Its parallax then is like the moon’s at its farthest distance. In the sun, by contrast, it is not perceptible as it is in the other three mentioned. As Ptolemy set it down, it is in the ratio of one to one thousand two hundred and ten, the distance he assigned without qualification to the sun from the center of the earth. We find that the sun’s apparent position agrees with its true position, because the sun’s parallax has already entered into the calculation for the sun at the time of observation, since it was only by observing the sun that the limit of the ecliptic and its distance from the equator were known.\footnote{“Makes it necessary”: so Nallino's translation; the printed word, “\AR{يقطم}”, is obscure. Ptolemy (\emph{Almagest} IX 1) holds the parallaxes of the five stars imperceptible. Al-Battānī, like al-Farghānī, follows those who make the spheres touch, so that the nearest distance of Mercury is the farthest distance of the moon (chapter 50); hence their parallaxes there are equal (Nallino).}\NoteComma \footnote{The ratio of 1 to 1210 makes the greatest parallax of the sun 2′ 50½″, about 3 minutes, the value of Ptolemy, Theon and the Arabs (Nallino).}

It was shown earlier that the point of farthest distance on the lunar eccentric is sixty parts from the center of the earth. If the earth’s radius is one part, the moon’s distance from the earth’s surface is then 59 parts. On this scale the five and a quarter parts that are the radius of the epicycle become approximately five and a sixth parts, and the whole diameter of the epicycle is ten and a third parts. Thus, when the center of the epicycle is at the point of farthest distance of the eccentric, as can happen at the times of mean conjunctions and oppositions, and the moon is at the point of farthest distance of the epicycle, its farthest distance from the earth is 64;10, the first limit. When it is at the bottom of the epicycle, its distance from the earth is 53;50, the second limit. But when the center of the epicycle is at the point of nearest distance, already shown to be 39;22 from the center of the earth, or 38;43 on that scale, this can happen only at the two quadratures of the month on either side of the full moon. If the moon is then at the top of its epicycle, its distance from the earth is 43;53, the third limit, and if it is at its very nearest on the epicycle, its distance from the earth is 33;33, the fourth limit. Between these four limits there are limits at different distances.\footnote{These are Ptolemy's four limits (\emph{Almagest} V 13 and 17).}

If you want to find the moon’s distance from the earth, take the moon’s corrected anomaly. If it is less than 180°, work with it; if it is greater than 180°, subtract it from 360° and work with what remains. Here is how to work with it. If the number I told you to work with is less than ninety, take its sine and the sine of what it lacks of ninety. Multiply each of the two sines by 5;15, which is the radius of the epicycle, divide each product by the \Ar{117}radius, and keep the results. Add what you got from the sine of the complement of the number to sixty and multiply the sum by itself. Add to it what you got from the sine of the number, multiplied by itself, and take the root of the sum. If the number I told you to work with is greater than ninety, subtract ninety from it, and find the sine of what remains and the sine of its complement to ninety. Then multiply each of the two sines by 5;15 and divide by the radius. Subtract what you get for the sine of the number from sixty and multiply what remains by itself. Add to the product what you got for the sine of the complement of the number, multiplied by itself, and take the root of the sum. Whichever of the two roots you get is the moon’s hypotenuse, I mean its distance from the center of the earth at mean conjunction and opposition. Subtract one minute for each degree of this distance. What remains is the moon’s distance from the earth.\footnote{“Hypotenuse” renders \emph{quṭr}, literally “diameter”: the line from the center of the earth to the moon. In modern terms the distance is √((60 + r cos a)² + (r sin a)²), with r = 5;15 and a the anomaly. Taking a minute from each degree reduces the distance to the measure of the limits above, in which the 60 parts of the eccentric are 59; Ptolemy has no such rules (Schiaparelli, in Nallino's commentary).}

If the moon is between conjunction and opposition on either side, take what you get by multiplying the minutes of the fourth column of the tables for the equation of the moon by the entry in the fifth column of those tables. This is what I told you to add to the single equation of the moon when correcting the position. Always add it to the five degrees and one minute that make up the full single equation, and find the halved chord of the sum. This is the radius of the displaced epicycle. Use it in place of the five and a quarter parts in exactly the same way. The result is the moon’s hypotenuse corrected for the displacement of the epicycle. Keep it. Then take the doubled distance between the sun and the moon by their mean motion. If it is from 0° to 180°, work with it, and if it is from 180° to 360°, subtract it from 360° and work with what remains. Here is how to work with it. If the number you are working with is less than 90°, subtract it from 90°; if it is greater than ninety, subtract ninety from it. Find the sine of whichever of the two you have. This is the first sine; keep it under that name. Then subtract the number whose sine you found from ninety and find the sine of what remains. This is the second sine. Now take the radius of the eccentric, which was shown to be 49;41, and multiply it by itself. This comes to two thousand four hundred and sixty-eight degrees and twenty-six minutes. [Then multiply] the second sine by 10;19, which is the distance between the two centers, divide the product by the radius, multiply the result by itself, and subtract it from the two thousand four hundred and sixty-eight degrees and twenty-six minutes. Take the root of what remains. This is the corrected side; keep it. Then multiply the first sine by ten parts and nineteen minutes as well, divide the product by the radius, and keep the result. If the number you worked with was less than \Ar{118}ninety, add what you kept to the corrected side; if it was greater, subtract what you kept from the corrected side. Whatever the corrected side comes to after the addition or subtraction, always subtract it from sixty. What remains is the share of twice the distance between the centers. Subtract it from the moon’s hypotenuse corrected for the displacement of the epicycle, then subtract one minute for each degree of what remains. What is left is the moon’s distance from the earth.\footnote{Words are missing after “the radius of the displaced epicycle” (Nallino). His restoration: “[divide 5;15 by it and multiply the result by 60: the result is the distance of the center of the epicycle from the earth;] use it in place of [the farthest distance of that center at the syzygies]”, so that the hypotenuse is found as in the paragraph before. Schiaparelli reads what follows as a second way, without the tables: the hypotenuse found with the epicycle at the farthest distance of the eccentric, less the share of twice the distance between the centers, which is nothing at the farthest distance and twice that distance at the nearest.}\NoteComma \footnote{The words in brackets are supplied by Nallino; only their last letter can be read in the codex. The corrected side is √(49;41² − (10;19 · sin 2η)²), with 2η the doubled distance; together with 10;19 · cos 2η it gives the distance of the center of the epicycle from the earth (Schiaparelli, after \emph{Almagest} V 13).}

That first procedure in this chapter also gives the sun’s distance from the earth if you use the two parts and four minutes and a half and a quarter of a minute between the sun’s two centers in place of the five and a quarter parts that are the radius of the moon’s epicycle. Multiply the distance of the sun from the earth that you get by 18;46,24. The result is the sun’s distance from the earth according to its position, as found by the calculation mentioned earlier in the pinecone figure.\footnote{The pinecone figure is that of chapter 30. The factor turns parts of which the mean distance of the sun is 60 into radii of the earth. Nallino reads 18;46,24 after Plato of Tivoli's 18;46,50; the codex has 38;46,24. With the mean distance of 1108 radii of the earth the factor would be 18;28; 18;47 belongs to 1127, half way between the mean and the farthest distance (Schiaparelli).}

If you want to find the moon’s parallax in the circle of altitude, take the moon’s altitude at the time you want and find what it lacks of ninety, which is the moon’s distance from the zenith. Find the sine of each and multiply it by one minute, so that each degree of the sine becomes a minute and you come back to the one part that is the measure of the earth’s radius. Subtract the minutes you get for the sine of the altitude from the moon’s distance from the earth. What remains is the corrected distance; keep it. Then multiply the minutes of the sine of the moon’s distance from the zenith by sixty and divide the product by the corrected distance that you kept. The result is in minutes; find the corresponding arc. That arc is the moon’s parallax in the circle of altitude that passes through the zenith and the moon. Ptolemy set down the amount of this parallax in the tables at the four limits mentioned for the moon, and gave it for the sun at one distance.\footnote{The altitude here is that seen from the center of the earth (Schiaparelli). In modern terms the rule is sin p = sin z / (D − cos z), with z the distance from the zenith and D the distance of the moon in radii of the earth; the exact rule has tan p for sin p. Ptolemy's tables are those of \emph{Almagest} V 18.}

If you want to find the moon’s parallax in the circle of altitude with those tables that we have set down in this book of ours in that way, so as to find the position in which the moon is seen in longitude and latitude relative to the ecliptic from the arcs and angles formed where the ecliptic and the circle of altitude intersect, find the degree that happens to be in the middle of the sky and the degree that happens to be on the eastern horizon, I mean the ascendant among the degrees of the ecliptic, at the time when the moon happens to be above the earth in the specified clime. Then find the interval between the ascendant and the degree of the signs that comes to be in the middle of the sky, and also the interval between the degree in question, where the moon is, and the ascendant. Next find the altitude of the degree that happens to be in the middle of the sky, as I will describe, although \Ar{119}this has already been given at the beginning of the book. Look at the declination of the degree in the middle of the sky. If it is north, subtract it from the latitude of the clime, and if it is south, add it to that latitude. Subtract what the latitude of the clime comes to after the addition or subtraction from ninety. What remains is the altitude of the degree in the middle of the sky. If the declination of the degree in the middle of the sky is north, and when you go to subtract it from the latitude of the locality you find that the latitude of the locality is less than that declination, find the difference between them and subtract it from ninety. What remains is the altitude of the degree in the middle of the sky above the northern horizon; the calculation is then reversed. When you know what I have described to you, multiply the sine of the distance of the degree in question from the ascendant by the radius, and divide the product by the sine of the interval between the ascendant and the degree in the middle of the sky. Multiply the result by the sine of the altitude of the degree in the middle of the sky, divide the product by the radius, and find the corresponding arc. This arc is the altitude of the degree in question at that time, whichever side of the horizon it lies toward, I mean east or west. Keep it, and keep the sine by which you found it. Then subtract the altitude of the degree in question from ninety. What remains is the distance of the degree in question from the zenith. Keep it, for it is what lets you find the amount of parallax in the circle of altitude from these tables.\footnote{The altitude of the degree of the middle of the sky is found as in chapter 15. In modern terms the rule is sin h = sin d · sin h′ / sin d′, with d and d′ the distances of the degree in question and of the degree of the middle of the sky from the ascendant, and h′ the altitude of the latter.}

Next, if the distance of the degree in question from the ascendant is ninety degrees, the angle is a right angle, and parallax then occurs in latitude alone, not in longitude. The parallax you get in the circle of altitude is the parallax in latitude. If the distance of the degree in question from the ascendant is less than ninety, subtract it from ninety and work with what remains. If it is greater than ninety, subtract ninety from it and work with what remains. Here is how to work with it. Take the amount by which it is above or below ninety, find its sine, and multiply it by the sine of the altitude of the degree in question at that hour, the sine I told you to keep under its name. Divide the product by the sine of the distance of the degree in question from the ascendant. Multiply the result by the radius, divide the product by the sine of the distance of the degree in question from the zenith, and find the corresponding arc. That arc measures the part of the one whole right angle that is the angle of longitude. Subtract it from the ninety degrees that make up a right angle. What remains is the measure of the angle of latitude. Keep all of these in their proper places and under their own names, unless the altitude is above the northern horizon. Then the arrangement is reversed, and the arc you get from the table becomes the angle of latitude, and its complement to ninety becomes the angle of longitude. This cannot happen in any locality whose latitude is greater than the declination plus whatever latitude the moon happens to have when it is north.\footnote{The angle of latitude is the angle between the ecliptic and the circle of altitude through the moon, and the angle of longitude its complement. In modern terms the rule is cos(angle of latitude) = tan h · |cot d|. Schiaparelli, in Nallino's commentary, holds the words on the northern horizon to be a reader's interpolation, and false.}

Next enter the distance from the zenith of the degree in question, where the moon is, the distance I told you to keep, in the tables of the moon’s parallax in the circle of altitude, in the number column, which goes up by two degrees. Take what stands \Ar{120}opposite it in the four columns after the sun’s column headed “Parallax of the sun,” that is, the third, fourth, fifth, and sixth columns. Write down what you get from each of them in its proper place. Then take the moon’s corrected anomaly. If it is less than 180°, take half of it, and if it is greater than 180°, subtract it from 360° and take half of what remains. Whichever of the two halves you get, enter it in the two number columns of these tables, and take the minutes entered opposite it in the seventh and eighth columns, which are headed “Epicycle.” Multiply what you get from the seventh column by the minutes you took from the fourth column, and multiply what you get from the eighth column by the minutes you recorded from the sixth column. Divide each of the two products by sixty. Add the minutes you get from the seventh column to what you recorded from the third column, and add the minutes you get from the eighth column to what you recorded from the fifth column. If you want to work another way, see what fraction of sixty the minutes of the seventh column make up. Take that fraction of what you recorded from the fourth column and add it to what you recorded from the third. Then see what fraction of sixty the minutes you got from the eighth column make up, take that proportion of what you recorded from the sixth, and add it to what you recorded from the fifth. It comes to the same thing. Whichever way you work, you get it right. Keep what the third and fifth columns each come to after what you add to them. This is the amount of the moon’s parallax in the circle of altitude at the two limits of the epicycle’s farthest and nearest distances. Find the excess of one over the other, which is the parallax of the moon and sun together.\footnote{The excess is not itself the parallax. The next step takes from it the part that belongs to the moon’s distance from the sun; only what results there is the parallax of the moon and sun together.}

Then take the distance of the moon from the sun by their mean motion, counting either from the sun’s mean degree or from the degree opposite it, whichever the moon is nearer to, ahead of it or behind it, so that the greatest distance is 90°. Enter what you get in the number column of those tables as well, and take the minutes entered opposite it in the ninth column, headed “Eccentric.” See what fraction of sixty those minutes make up and take that fraction of the excess between the corrected third and fifth columns, which I told you to keep. Always add the minutes you get from that excess to the corrected third column that you kept. The result is the parallax of the sun and moon together in the circle of altitude, according to the moon’s position and its distance \Ar{121}from the earth. Keep it. Then take also the parallax of the sun entered in the second column opposite the arc of the distance of the degree in question from the zenith. Whatever minutes and seconds you get, always add an eighth of that amount to it because of the change that has occurred in the sun’s distance from the earth. Keep the result. Then enter the sun’s anomaly in the table for correcting its position and take the minutes of the shares opposite it in the third column. Find their amount and express it as a fraction of sixty, then take that fraction of the thirteen seconds by which the sun’s parallax varies between its farthest and nearest distances. Add what you get to what you kept. What the sun’s parallax comes to after these two steps is its parallax in the circle of altitude for its position at its distance from the earth. Subtract it from the parallax of the sun and moon in the circle of altitude that you kept at the end of the calculation. What remains is the moon’s parallax in the circle of altitude, the one that appears for the moon in relation to the sun’s true position. Keep it and work with it. Then take the angle of longitude, find its sine, and multiply it by this parallax of the moon in the circle of altitude that I have just described. Divide the product by sixty. What you get is the parallax of the moon’s degree in longitude. Keep it. Then take the sine of the angle of latitude, multiply it also by the moon’s parallax in the circle of altitude, and divide the product by sixty. What you get is the moon’s parallax in latitude.\footnote{“An eighth”: Plato of Tivoli has “an eighteenth”, which is right. Al-Battānī's farthest distance of the sun, 1146 radii of the earth, is 64 less than Ptolemy's 1210, so the parallaxes of the sun taken from Ptolemy must be increased by about an eighteenth; with al-Battānī's distances of 1146 and 1070 radii the parallax of the sun at the horizon is 3′ 0″ and 3′ 13″, which differ by the 13 seconds of the text (Schiaparelli, in Nallino's commentary).}

If you want to find it another way, look at the sine of the angle of longitude and the sine of the angle of latitude and see what fraction each is of the sixty that is the radius. Take the same fraction of the moon’s parallax in the circle of altitude in each case. What you get for the angle of longitude is the parallax in longitude, and what you get for the angle of latitude is the parallax in latitude. Whichever way you work, it comes to the same thing in both amounts. Once you know that, add the parallax in longitude to the moon’s true position on the ecliptic if the moon’s degree is less than ninety from the ascendant, for then the moon is nearer the eastern horizon. If the moon’s degree is more than ninety from the ascendant, subtract the parallax in longitude from the moon’s true position, for then the moon is nearer the western horizon. The moon’s position after the addition or subtraction is the position in which it is seen on the ecliptic in its motion in longitude. As for the moon’s parallax in latitude, see whether \Ar{122}the moon’s position is south of the zenith when the moon’s degree reaches the middle of the sky. If so, the parallax then is toward the south. If the moon’s position on the circle of the middle of the sky is north of the zenith, its parallax in latitude then is toward the north. It is always south in localities whose latitude is greater than the sun’s declination plus whatever northern latitude the moon happens to have, approximately. If the moon’s true latitude and the moon’s parallax in latitude are in the same direction, add them together. If they are in different directions, subtract the lesser from the greater and note the direction of what remains. What you get after addition or subtraction is the latitude in which the moon is seen, as measured.

If the moon’s degree in question is on either of the two horizons, we know that its distance then from the zenith is ninety degrees in the circle of altitude. If you want to find its angle on the eastern horizon, find the declination of the degree that then happens to be in the middle of the sky. If its declination is north, subtract it from the latitude of the clime, and if it is south, add it to that latitude. What the latitude of the clime comes to after the addition or subtraction is its corrected latitude. Keep it, and subtract it from ninety. Find the sine of what remains and multiply it by the radius. Divide the product by the sine of the interval between the degree in the middle of the sky and the degree of the ascendant, which is then the degree in question where the moon is, if the degree in question is on the eastern horizon. Find the corresponding arc. That arc is the measure of the angle of longitude. Subtract it from ninety, and what remains is the measure of the angle of latitude. Each of the two belongs to the degree in question on the eastern horizon, by which I mean the ascendant. If the latitude of the clime is less than the declination of the degree in the middle of the sky when the declination is north, take the excess of one over the other, find its sine, and multiply it by the radius. Divide the product by the sine of the interval between the ascendant and the middle of the sky and find the corresponding arc. That arc is the measure of the angle of latitude. We explained this earlier when we dealt with finding angles when the declination is greater than the latitude of the clime. If the degree in question is on the western horizon, find the angle of the degree opposite it, which is then the ascendant, in the way set down for finding the angle of a degree on the eastern horizon. The result is the angle of that degree on the western horizon.\footnote{The rule for a declination greater than the latitude is not exact: it agrees with the rule before only when the ascendant is 90 degrees from the degree of the middle of the sky. Where it applies, at latitudes less than the greatest declination, it errs by less than a degree; Schiaparelli, in Nallino's commentary, calls it false. The rule before serves in this case too, with the altitude of the degree of the middle of the sky counted from the northern horizon.}

When the degree in question is on the line of the middle of the sky, its distance from the zenith then is the amount by which the altitude of the degree in question in the middle of the sky falls short of ninety. Its angle comes out by the procedure \Ar{123}that we set down [in the first of these chapters], and its measure is the same everywhere on earth. If you want to find it another way, take the distance of the degree in question from the beginning of Aries or the beginning of Libra, whichever is nearer, ahead of it or behind it, so that the distance does not go beyond ninety. Then find the sine of this distance and the sine of what it lacks of ninety. Next take the declination of the degree in question and find its sine and the sine of what the declination of the degree in question lacks of ninety. Multiply the sine of the degree’s declination by the sine of the complement of the distance and divide the product by the sine of the complement of the degree’s declination. Multiply what comes out by the radius, divide the product by the sine of the degree’s distance, and find the corresponding arc. This arc is the measure of the angle of longitude. Subtract it from ninety, and what remains is the measure of the angle of latitude in the middle of the sky. This is also its angle at the horizon at the line of equality. The angles just mentioned measure the azimuth of the degree in question on the circle of the horizon if you reckon it from the azimuth of the ascendant or of the setting degree on that circle, toward the middle of the sky, according to the position of the degree in question. For the arc between the azimuth of the rising point of the ascendant and the azimuth of the degree in question on the circle of the horizon is equal in measure to the angle of latitude. Now these ways give the parallax we have described exactly only when the moon is on the belt of the signs. When it leans away in latitude from the belt of the ecliptic, the angles and arcs differ and change, so that what this brings about in the parallax is usually close to six minutes. At solar eclipses, on the other hand, the most that can occur from this cause is a minute and a half, and that at the extreme and in places far from the equator.\footnote{The words in brackets stand so in the codex for “at the beginning of this chapter” or “earlier in this chapter” (Nallino); Plato of Tivoli has “at the beginning of this chapter”. In modern terms the second rule is cos(angle of latitude) = tan δ · cot λ, with δ the declination of the degree and λ its distance from the equinoctial point. Schiaparelli finds the sentence on the azimuth corrupt or interpolated: the arc of the horizon between the ascendant and the azimuth of the degree is not the angle of latitude.}

If you want to make this exact so that no change at all comes from it, take the distance from the zenith of the degree where the moon is, and the angles of latitude and longitude that you get for that degree. Then find the moon’s true latitude, take its sine, multiply it by the sine of the angle of latitude and by the sine of the angle of longitude, and divide each of the two products by the radius. Find the arc corresponding to the result for the angle of latitude. Subtract that arc from the distance from the zenith of the degree where the moon is if the moon lies toward the zenith from the ecliptic, and add it to that distance if the ecliptic is nearer to the zenith than the moon. Whatever the arc of the distance from the zenith of the degree where the moon is comes to after the addition or subtraction, find its sine and multiply it by itself. Add to the product what you got for the angle of longitude by division, multiplied by itself. Take the root of the sum and find the corresponding arc. \Ar{124}The arc you get is the corrected arc of the moon’s distance from the zenith. Use it in place of the first arc, for the distance of the moon’s degree from the zenith. Then take again what you got for the angle of longitude from that division and find the corresponding arc. The result is the difference in the angle. If the corrected arc is less than the first arc, subtract that difference from the angle of latitude and add it to the angle of longitude. If the corrected arc is greater than the first, add the difference to the angle of latitude and subtract it from the angle of [longitude]. What each of them comes to after that is the corrected angle. Use these in place of the first two angles.\footnote{The words in brackets are supplied by Nallino. The corrected distance from the zenith is found as the hypotenuse of a small right triangle: Ptolemy (\emph{Almagest} V 19) adds the squares of the arcs, al-Battānī those of their sines; the exact rule is cos z = cos a · cos b, and both ways change the parallax by no more than 3 or 4 seconds (Schiaparelli, in Nallino's commentary). For the difference of the angle, the result must also be multiplied by the radius and divided by the sine of the corrected distance from the zenith, words that Nallino suggests have fallen out.}

If you want to find the amounts of the moon’s parallax from the tables drawn up by Theon the Alexandrian astronomer, we have set them down in this book as he drew them up. He gave the moon’s parallax in longitude and latitude for seven climes, with a step of half an hour in the length of the longest day. He set it down on the assumption that the moon is at the beginnings of the signs, after subtracting the sun’s parallax from the moon’s parallax in the way set down in Ptolemy’s book, according to the inclination he worked with. He arranged for it to be found by the equal hours of the distance of the moon’s degree from the meridian circle. So the reading for parallax in these tables varies near the meridian, which is the line of the middle of the sky by day and by night. These amounts are not the same as those that come out from working with the angles and arcs, for various reasons that come into play, though they are easier to find than those.\footnote{Theon's tables are computed with Ptolemy's inclination of 23;51, 16 minutes more than al-Battānī's; the greatest effect of the difference, at al-Raqqa, is about 16 seconds (Nallino's commentary).}

As for how to work with these tables, here is what to do. Find the distance of the degree where the moon is from the line of the middle of the sky, by night or by day, so as to know how many equal hours the moon’s degree is from noon or midnight toward the east or the west, whichever side the moon is on. To find this, do as I describe. Take the times of the ascensions in the right sphere opposite the degree in the middle of the sky, and also the times of the ascensions in the right sphere opposite the degree where the moon is. Subtract the ascension times of the degree in the middle of the sky from the ascension times of the moon’s degree if the moon is east of the line of the middle of the sky, and subtract the ascension times of the moon’s degree from the ascension times of the degree in the middle of the sky if the moon is west of the line of the middle of the sky. Divide what you get in either direction by 15. The result is the distance of the moon from the line of the middle of the sky in equal hours, in the direction where the moon is. Then see whether the moon is above the earth or below it. If \Ar{125}the moon’s degree is between the setting degree and the ascendant on the side toward the middle of the sky, it is above the earth. If it is otherwise, it is below the earth. Once you know that the moon is above the earth, enter the hours of the distance of the moon’s degree from the middle of the sky in the parallax tables for the specified clime to which the latitude of your locality comes closest. Look for the same number in the column of hours entered in the table for the sign where the moon is, on the appropriate side of the horizon. That is, if the moon is west of the line of the middle of the sky, look among the hours after noon, and if it is east, look among the hours before noon, once you have made sure that the hours you have are less than those entered at the two ends of the tables for the signs. They can be greater only if the moon’s degree is below the earth. Then take by interpolation the minutes of longitude and the minutes of latitude entered there opposite those hours, in the table for the sign where the moon is and in the table for the sign that follows the moon’s sign. That is, if the hours include a fraction, see what fraction of an hour it is and take that fraction of the difference between the entries for the whole hour and for the one an hour greater. Add what you get for longitude to the longitude opposite the hour if that entry is the smaller, and subtract it from it if that entry is the greater. Do the same with what you get for latitude as well. Then see how many degrees the moon has traveled in its sign and find what fraction that is of the degrees of the sign, which are thirty degrees. Take that fraction of the excess between the minutes of longitude you recorded for the moon’s sign and for the sign that follows it. Add the result to the minutes of longitude for the moon’s sign if they are the smaller, and subtract it from them if they are the greater. Do the same with the excess in the minutes of latitude. What the minutes of the moon’s sign in longitude and latitude come to after the addition or subtraction are the minutes of the moon’s degree. Keep them.\footnote{The Arabic has only “from the horizon”, which is obscure; Nallino translates “of the sign with which the moon is on the horizon”.}

Next enter the moon’s corrected anomaly at that time in the two number columns of the correction tables, which go up by six degrees, and take what stands opposite it in the fourth column. Find what fraction of sixty the minutes you get make up, and take that fraction of the minutes of longitude and of the minutes of latitude. Add what you get for longitude to the longitude and what you get for latitude to the latitude. What the minutes of longitude and the minutes of latitude come to after that are the minutes corrected by the fourth column. Keep them. Then enter the doubled distance between the sun and the moon by their mean motion, the doubled distance we mentioned when correcting the moon’s position, in the two number columns of the tables for correcting \Ar{126}parallax as well, and take what stands opposite it in the fifth column. Find what fraction of sixty the minutes you get make up, and take that fraction of the minutes of longitude and latitude corrected by the fourth column. Whatever each of them comes to, add it to itself, as you did at first. I mean, add what you get from what you took of the longitude to the longitude, and add what you get from what you took of the latitude to the latitude. What each of them comes to after that is the minutes corrected by the fourth and fifth columns. That is the moon’s parallax in longitude and latitude according to its distance from the earth. Keep it and work with it. Then find the moon’s true latitude and its direction as we set down in the chapter on finding the moon’s latitude, and find the direction of the parallax in latitude from the label in the line for latitude. If the moon’s latitude and its parallax in latitude are in the same direction, add them together. If they are in different directions, subtract the lesser from the greater and note the direction of what remains. What you get after the addition or subtraction is the moon’s apparent latitude as measured, in the direction in which it comes out.\footnote{The doubled distance is that of chapter 36; the chapter on the latitude of the moon is chapter 38.}

As for parallax in longitude, add it to the moon’s true position if the moon is less than ninety degrees from the ascendant, and subtract it from that position if the moon is more than ninety degrees from the ascendant. What the moon’s true position then comes to in longitude and latitude is the position in which the moon is seen relative to the ecliptic.

It can happen that the moon is close to the middle of the sky, an hour or less away or as much as an hour and a fraction, on the west side of the middle of the sky by the reckoning, yet inclines eastward in its distance from the ascendant. Or it can be just as far to the east of the middle of the sky and yet incline westward. So watch the parallax in longitude alone, not that in latitude, when you take it from these tables near the middle of the sky on the side where the parallax in longitude in the hour next to meridian passage is less than at meridian passage, or where in the second hour from meridian passage it is less than in the first hour next to it, on one side or the other. This is so that you know where the moon’s parallax in longitude should vanish and nothing of it remain. That is where the moon’s degree is exactly ninety degrees from the ascendant. If this happens and the distance in hours falls near the middle of the sky, on the side where the minutes of longitude vanish, here is what you do. Add the minutes of longitude for meridian passage and for the hour next to it, or those for that hour and the one next to it, and take as much of the sum as corresponds to \Ar{127}the fraction of an hour you have. If what you get is more or less than the first longitude, the one opposite the whole hour, find how much it exceeds it or falls short of it. This is the parallax for the sign the moon is in or for the sign that follows it, whichever the case we described applies to, or for both. Then take the difference between the longitude for the moon’s sign and that for the sign that follows it, multiply it by the degrees of the moon in the sign it is in, and divide the product by thirty. Add what you get to the minutes for the moon’s sign if they are the smaller, or subtract it from them if they are the larger. Correct the result by the fourth and fifth columns of the correction tables in the same way, and follow the same course with it in adding to or subtracting from the moon’s true position. It can also happen that the result for the moon’s sign inclines toward one horizon and the result for the sign that follows it toward the other. If it does, add what you get for the two signs, and take the same fraction of the sum as the moon has traveled of the thirty degrees in its sign. If the result is greater than the parallax for the moon’s sign, take the excess over it; if it is less, take the shortfall from it. Correct the excess or shortfall by the fourth and fifth columns in the same way, and follow the same course with it. Then you will know the moon’s parallax in longitude and latitude, with its direction, and this will be more nearly exact if the moon is on the belt of the signs, inshallah.\footnote{The point of the ecliptic 90 degrees from the ascendant is on the meridian only when the beginning of Cancer or of Capricorn culminates; otherwise it lies east or west of the meridian, at a distance that may exceed an hour, and there the parallax in longitude vanishes and changes its side. The parallaxes found from the tables may be wrong by 4 or 5 minutes when the moon is off the ecliptic (Schiaparelli, in Nallino's commentary).}
\UnitHead{Chapter 40}{40}{On finding the moon’s distance from the earth by its parallax in the circle of altitude, when that parallax is known}{\ArRep{127}}{Chapter 40. On finding the moon\9040\031s distance from the earth by its parallax in the circle of altitude, when that parallax is known}

He said: If you want to find the moon’s distance from the earth by its parallax in the circle of altitude, whether the parallax comes from observation or from the tables, add to each of the moon’s corrected parallaxes in longitude and latitude one eighteenth of its value if you took them from the tables of Theon. Multiply each of the resulting parallaxes by itself, add the two products, and take the square root of the sum. That is the parallax of the moon with the sun in the circle of altitude. If you took it from the tables of parallax in the circle of altitude, do not subtract the sun’s parallax from it, so that it will be the moon’s parallax with the sun in the circle of altitude.\footnote{Nallino reads one part in eighteen with Plato of Tivoli; the codex has one in thirty-eight. Theon's tables give the parallax of the moon less that of the sun, and Theon adds a twentieth for it; 3 minutes, the parallax of the sun, are an eighteenth of 54 minutes, about the parallax of the moon at the first limit (53′ 34″), so that the eighteenth is right (Nallino).}

If you want to find it by observation, here is how to go about it. Observe \Ar{128}the altitude of the moon when it is ninety degrees from the ascendant, with a large quadrant or with the two long alidades whose construction is described in Ptolemy’s book, so as to take the altitude more accurately and more precisely. Once you know its altitude there, keep it, and then find the moon’s true position relative to the ecliptic in longitude and latitude. From that you will know its distance from the equator, as we explained at the beginning of the book. If its distance from the equator is to the north, subtract it from the latitude of the locality found by observation; if it is to the south, add it to that latitude. Subtract what the latitude of the locality comes to after the addition or subtraction from ninety. What remains is what the moon’s altitude in the middle of the sky should be. Then find from its altitude in the middle of the sky what its altitude should be when it is ninety degrees from the ascendant, in the way we showed for the altitude of the moon’s degree. Compare that with the altitude you found by observing the moon when it was ninety degrees from the ascendant. The amount by which the observed altitude falls short of the altitude found by calculation is the parallax of the moon with the sun in the circle of altitude. The farther the moon is from the zenith, the greater this parallax is. That happens when it is in the southern signs, especially at the first point of Capricorn. For besides what we have described, if its latitude is south, its distance from the equator is the full inclination plus the latitude the moon has there. Likewise, if its latitude is north, its distance from the equator is the full inclination less the latitude the moon has, since only then do the inclination and the latitude come from one and the same arc. As for the first point of Cancer, which is like the first point of Capricorn in this respect, the parallax is small there because the moon is close to the zenith.\footnote{The two long alidades are Ptolemy's parallactic instrument, the long alidade of chapter 4 (\emph{Almagest} V 12), also described in chapter 57 (Nallino). At 90 degrees from the ascendant the circle of latitude through the moon is the circle of altitude, so that the whole parallax falls in latitude; Tycho Brahe sometimes observed the moon there for this reason, while Ptolemy (\emph{Almagest} V 13) observed it on the meridian near the beginning of Capricorn (Nallino). The altitude at 90 degrees from the ascendant is found as in chapter 39.}

Once you know the parallax of the moon with the sun in the circle of altitude, take its apparent distance from the point of the zenith, which is what remains to bring the moon’s altitude up to ninety. Find its chord and also the chord of the moon’s apparent altitude. Then find the chord of the parallax in the circle of altitude. If it is more than a degree, turn it all into minutes and keep it; if it is less than a degree, it is already in minutes. Then multiply the chord of the distance by the radius and divide the product by the chord of the moon’s parallax that I set out for you. The result is in parts. Add to them one minute for every degree in the chord of the altitude. What the parts come to after that is the moon’s distance from the earth on the scale on which the radius of the earth is one part.\footnote{Two rules run together here in the codex and in Plato of Tivoli. Nallino restores the missing words after “the result”: “[is the distance of the moon from the earth. If you wish, take the true distance of the moon from the zenith, which is what the true altitude of the moon falls short of 90, find its chord and the chord of the moon’s true altitude, multiply the chord of the distance by the radius, and divide the product by the chord of the moon’s parallax that I set out for you. The result] is in parts”. The chord here is the sine for a radius of 60. With the apparent distance from the zenith ζ and the parallax p, the distance of the moon is sin ζ / sin p radii of the earth; with the true distance from the zenith z, sin z / sin p is the distance from the observer, and the minute for each degree of the chord of the altitude adds the radius of the earth times cos z (Schiaparelli, in Nallino's commentary).}
\UnitHead{Chapter 41}{41}{On the seeing of the crescent at the beginnings and ends of the months, the azimuth of the position where it is seen, high or low, and the shape it presents, according to how much light it contains and to the uprightness of its two tips and their inclination from the belt of the signs}{\Ar{129}}{Chapter 41. On the seeing of the crescent at the beginnings and ends of the months, the azimuth of the position where it is seen, high or low, and the shape it presents, according to how much light it contains and to the uprightness of its two tips and their inclination from the belt of the signs}

He said: Among the most useful things to know in advance is the seeing of the crescent at the beginnings and ends of the months, since the era of the Arabs and the beginnings of their months go by the seeing of the crescents. Yet there is some difficulty in knowing this exactly, on several counts: how near or far the moon is from the sun, how far or near it is from the earth, and how its latitude varies north and south; then the parallax that occurs in the moon’s longitude and latitude in each locality, the shortness and length of the ascensions and settings of the signs in the climes, and how much or how little light the moon has. That is why some of our contemporaries who sought this knowledge went wrong about the seeing of the crescents. They fell short of reaching the truth of things, going so far as to imagine that the distance of a star from the equator and the latitude of the star both come from a single arc. They worked on the assumption that the moon’s parallax does not come from its parallax in the circle of altitude but arises from its distance from the middle of the sky in degrees of the signs. And they multiplied arcs by chords, using principles they had already laid down, which reasoning does not warrant and proof does not bear out.\footnote{The Muslim months begin with the first sighting of the crescent after the conjunction, attested by witnesses; computation was admitted only by a few jurists of the Shāfiʿite school (Nallino). Nallino supposes that those who erred were jurists or the timekeepers of the mosques.}

As for the ancients, they had no need to know this, because they reckoned their era in years of the sun and went by those years, and because they knew the beginnings of their lunar months from the times of the conjunctions, which calculation gives exactly. That is why, for all the many things we have mentioned that come into the matter, they spoke of it only in a general statement. They said that the crescent cannot be seen in less than a day and a night. When you look into all the conditions for seeing it, you find that this statement is the root to work from. For although the measure of seeing that observations give is close to the measure that comes out in the way just mentioned, if you examine the matter closely you see that it cannot be known with full exactness, and that what can be known of it can be known only by approximation.

What observation tells us about the seeing of the crescent can be established only from \Ar{130}the measures of the arcs of the equator between the sun and moon at sunrise or sunset. So when these arcs are observed in one of the climes, the measure found in that one clime—and once it is known in one clime it is known in all the others—is what people agree on as the measure of the arc of seeing. As we found by observation, it is about twelve degrees in times of the equator. It has already been made clear that when the moon leaves the sun, its motion in a day and a night, after the mean motion of the sun in a day and a night is subtracted from it, is twelve degrees and eleven minutes. That is the distance that comes to lie between the sun and moon in degrees of the signs, and it agrees approximately with what observation gives if these degrees are taken on the equator. It is obvious that these times amount to nearly four fifths of an hour, and we find that the gain of the moon on the sun in this much of an equal hour is nearly two fifths of a degree. So if the sun sets with about eleven and a half and a quarter in times of the equator between it and the moon, the moon will not set until the full twelve degrees and eleven minutes have been reached. On this reckoning, then, the mean arc of seeing is eleven degrees, a half and a quarter of a degree, in the times of the equator that are the ascensions and settings of the signs in the localities. What shines of the moon’s disk when the moon is that many degrees of the ecliptic from the sun [is] nearly four fifths of a part, if the whole of the moon’s disk is twelve parts. At the times of seeing, the moon can be farther from the sun than this or nearer. The light in it grows or diminishes according to the distance, and it is seen with a smaller or greater arc. At those times it can also be nearer to the earth or farther away because of its position on the epicycle, which adds to these measures or takes from them. The crescent, then, cannot be seen with one and the same arc: it is seen with different arcs.\footnote{The times of the equator are degrees of the equator, 15 to the hour. 12;11 is the mean daily gain of the moon on the sun (chapter 30): the moon gains about two fifths of a degree in the four fifths of an hour that 12 times take to set, so that 11;47, which al-Battānī rounds to 11;45, is the mean arc of seeing (Schiaparelli, in Nallino's commentary). Four fifths of a part of light follows the rule of chapter 30, one part for each 15 parts of distance. The bracketed word is supplied by Nallino, who also restores the order of the words of the codex.}

If you want to find out this way whether the crescent is seen or not, calculate the positions of the sun and moon for sunset on the second day from conjunction, that is, the twenty-ninth day of the Arab month. Find their true positions relative to the ecliptic for the locality you want, and find the moon’s true latitude as well, and its direction. Then work out the moon’s parallax at sunset in longitude and latitude in the ways described, so that you have the moon’s correct apparent position in longitude and latitude relative to the ecliptic and the direction of its latitude. Once you know that, find its apparent distance from \Ar{131}the equator and the degree that culminates with it. From this find half the moon’s diurnal arc, which is half the time it spends above the earth, in the way explained at the beginning of the book in the chapter on finding the distance of a star from the equator and the degree that culminates with it from the star’s latitude and the declination of the degree it is in, and in the chapter on finding half the diurnal arc of a star from its distance from the equator. Add the moon’s half diurnal arc to the times of ascension in the right sphere of the degree that culminates with it. The sum is the times of ascension of the counterpart of the degree with which the moon sets in that clime. Subtract from these the times of ascension opposite the degree opposite the sun’s degree in that clime. What remains is the distance between the sun and moon in degrees of the settings. Keep it. Then find the true degree the moon was in and its true latitude. Take the difference between the true degrees of the sun and moon, multiply it by itself, add the moon’s latitude multiplied by itself, and take the square root of the sum. The result is the moon’s distance from the sun, approximately.\footnote{The crescent is looked for at the sunset that ends the 29th day, which begins the night of the 30th, the Muslim day beginning at sunset; Nallino translates “[after] the 29th day”. The chapters cited are 18 and 19. The distance between the sun and the moon in degrees of the settings is counted with the oblique ascensions of the opposite degrees, since a degree sets with the rising of its counterpart.}

If you prefer to find it by the method we described at the beginning of the book, in the chapter on finding the distances between stars as they are laid out on the sphere, that will be more accurate and more reliable. If the moon’s distance from the sun is [more than] 12° 11′, take the excess over 12° 11′; if it is less, find the shortfall. Give the amount of the excess or shortfall its mark. Then see what fraction that excess or shortfall is of 12° 11′, which is the measure of the light in the moon for it to be seen. Take that same fraction of the excess or shortfall. This is the part, which is how much the arc of seeing is to increase or decrease. Next enter the moon’s corrected anomaly in the table of correction and take the minutes opposite it in the third column, where the shares of the distances of the moon are entered. If there are exactly thirty minutes, the moon is at its mean distance from the earth. If the part then comes with the mark of the shortfall, add it to 11° 45′, the measure of the arc of seeing; if it comes with the mark of the excess, subtract it from 11° 45′. If the minutes are more or less than thirty, see by how much they exceed or fall short of thirty, and find what fraction that is of thirty minutes. Take that fraction of the part, then take half a sixth of what you get, in keeping with the way the moon’s diameter varies: its excess over or shortfall from its mean diameter is about half a sixth of the mean diameter. Add the half sixth you get from this to the part if the part comes \Ar{132}with the mark of the excess and the minutes in the third column are more than thirty. If the minutes in the third column are less than thirty, subtract that half sixth from the part. But if the part comes with the mark of the shortfall and the minutes are more than thirty, subtract the half sixth you got from that part; if the minutes are less than thirty, add it to the part. Now see what the part comes to after the addition or subtraction. If it comes with the mark of the excess over 12° 11′, subtract it from 11° 45′; if it comes with the mark of the shortfall, add it to 11° 45′. The result is the measure of the corrected arc of seeing, with allowance for the increase or decrease in the moon’s light at its distance from the earth at that time. If the distance you kept between the sun and moon in degrees of the settings is equal to the corrected arc of seeing or greater than it, the crescent is seen. If it is less than the corrected arc of seeing, the crescent is not seen in that locality.\footnote{The chapter on the distances between the stars is chapter 26. The words in brackets are supplied by Nallino; the codex has 41;45 for 11;45 here and below. As the text stands, the fraction found is taken of the excess or the shortfall itself. In Schiaparelli's account of the rule (Nallino's commentary) the arc of seeing, 11;45, is reduced in the inverse ratio of the elongation to 12;11, a greater elongation giving a broader crescent, so that to first order the part is that fraction of 11;45; in the parallel rule below Nallino supplies “of those 10;50”. The arc is then corrected for the distance of the moon: the third column, counted with the two columns of numbers, has 30 at the mean distance, 0 at the farthest and 60 at the nearest, and the apparent diameter of the moon, 0;29,30 to 0;35,20 (chapter 30), varies by about a twelfth on either side of its mean.}

Clear, clean air can help with the seeing of the crescent, and thick, murky air can hinder it. There is also the difference that stronger or weaker eyesight makes when people look. The twilight can be thick and then thin out before the moon sinks at the horizon and reaches the point of setting. The crescent is then seen later than the time of seeing we go by. So if the crescent is in a position to be seen, you should not give up hope of seeing it until you know it has set and are sure it has dropped below the horizon. Only then give up on it. For these reasons it can be seen in one place and not in another. The same thing can also happen because the ascensions and settings of the signs are longer in some localities and shorter in others.

As for the view that judgment inclines toward and whose truth is not in doubt, it follows the rule the ancients laid down for the seeing of the crescent when they set out and explained that it is not seen in less than a day and a night. If we take the moon’s distance from the sun when the moon moves with its least motion and the sun with its greatest—that is, when the moon is at its farthest distance on the epicycle and the sun is at its nearest distance—we find that in a day and a night the moon’s distance from the sun is ten degrees, a half and a third of a degree. That is the measure of the arc of seeing on the equator on this reckoning. But if the moon moves with its greatest motion and the sun with its least, which is when the moon is at its nearest distance and the sun is at its farthest distance on the epicycle, we find that in a day and a night the moon’s distance from the sun is about thirteen degrees and two thirds of a degree. We use this \Ar{133}measure of the ecliptic for the light in the moon at the time of seeing. So we say that if there are ten degrees, a half and a third in times of the equator between the sun and moon, and the moon’s distance from the sun in degrees of the signs is thirteen degrees and two thirds of a degree, it is in a position to be seen unless something in the state of the air that we have mentioned prevents it. We have no doubt about that. And since the moon can be farther from or nearer to the sun than these degrees of the ecliptic and can move away on the epicycle from the point of farthest distance toward its nearest distance, the measure of seeing changes accordingly, as we said a little earlier.\footnote{Schiaparelli calls this explanation of the two numbers a rather strange one (Nallino's commentary). With them the rule that follows takes the moon at its farthest distance, with an arc of seeing of 10;50 at an elongation of 13;40, where the first rule gives 11;45 × 13/12 × 12;11/13;40 = 11;21; so the second rule sometimes finds the crescent visible where the first does not. With the hourly motions of chapter 30 (the moon 0;30,12 and 0;36,10, the sun 0;2,33 and 0;2,23) the least and the greatest gain in a day and a night come to about 11;4 and 13;31. Plato of Tivoli has 13;30.}

If you want to find out for certain this way whether the crescent is seen, calculate the positions of the sun and moon for the time mentioned in the ways described, so that you know the moon’s distance from the sun in degrees of the settings for the locality. Then find the moon’s distance from the sun in degrees of the signs, taking account of the moon’s latitude in the way described. If it exceeds 13° 40′, find the amount of the excess; if it falls short, find the amount of the shortfall. See what fraction either of these is of 13° 40′ and take that fraction of the excess or shortfall. That is the part. If the moon is at the farthest distance it was at for the assumed measure of the arc of seeing—and this happens when the moon’s corrected anomaly is near 360°, with no appreciable excess or shortfall—subtract that part from 10° 50′ if it comes with the mark of the excess, and add it to 10° 50′ if it comes with the mark of the shortfall. The result is the corrected arc of seeing. If the moon has left its farthest distance, enter its corrected anomaly in the tables of correction and take the minutes in the third column. Find what fraction they are of sixty and take that fraction of the part. Take a fifth of what you get, just as the excess of the moon’s greatest diameter over its least diameter is a fifth of its least diameter. Subtract the fifth you get from the part you found if the part comes with the mark of the shortfall, and add it to the part if it comes with the mark of the excess. See what the part comes to in times of the equator after the addition or subtraction. Add that to 10° 50′ if the part comes with the mark of the shortfall from 13° 40′, and subtract it from that if it comes with the mark of the excess. The result is the measure of the corrected arc of seeing. If it equals the distance between the sun and moon in times of the settings or is less than it, you know without a doubt that the moon is in a position to be seen, whether something we have mentioned prevents it or not. If the corrected arc is greater than the times of the settings, you know that the crescent cannot be seen in that locality. We find \Ar{134}what the resulting part amounts to in times of the equator by using as our entry the times we said were the times of ascension of the degree opposite the moon’s degree in the clime, and finding the degrees of the signs opposite them. This gives the degree opposite the degree with which the moon sets. We add the resulting part to it and keep the sum. This is what we do when the part comes with the mark of the excess. When the part comes with the mark of the shortfall, we subtract the resulting part from the degrees of the signs we found, and keep what remains. Whichever of the two cases occurs, we find the times of ascension opposite the value we kept, and see by how much they exceed or fall short of the first times, which are the times of ascension of the degree opposite the moon’s degree. What we get is the measure of the resulting part in times of the equator, so we subtract it from the arc of seeing or add it to it, as called for, inshallah.\footnote{Where the translation has “of the excess or shortfall”, the Arabic has only “of it”; Nallino understands this as of the 10;50 (compare the note on the first rule). The codex has 64;50 for 10;50 here and below, the Maghribi \AR{ص} being 60 (Nallino). The greatest diameter of the moon, 0;35,20, exceeds the least, 0;29,30, by about a fifth of the least (chapter 30).}

As for seeing the moon in the mornings at the ends of the months, the procedure is the same, except that you use the times of ascension of the sun’s degree itself and those of the moon’s degree itself. To find the times of ascension of the moon’s degree, subtract half the moon’s diurnal arc from the times of ascension in the right sphere of the degree that culminates with it. What remains is the times of ascension of the degree with which the moon rises in the clime. Subtract from that the times of ascension of the sun’s degree. What remains is the measure of the distance between the sun and moon in times of ascension when the moon is in the east. If the arc of seeing you get is equal to the distance between the sun and moon in times of ascension or is less than it, the moon is seen in the morning before sunrise. If the arc is greater, the moon is already hidden in the rays and is not seen. You should calculate the positions of the sun and moon for sunrise on the twenty-eighth day of the Arab month, one day before conjunction.\footnote{The order of the subtraction is reversed. The moon rises before the sun here, so its times of ascension are the smaller and must be subtracted from those of the sun’s degree.}

If you want to draw the crescent as it appears, showing whether its two tips are upright or inclined and how much light it contains, divide the distance between the sun and moon in degrees of the signs, taking account of the moon’s latitude, by 15, so that what you get is a part of the moon’s disk, the whole being twelve parts. This gives the digits of light. Then draw a circle of any size you like, quarter it with two lines crossing at right angles at the center, and mark at the ends of the lines their directions on the horizon. Divide each quadrant of the circle into ninety degrees. Then mark off the moon’s true latitude from the east point and from the west point, in the direction of the moon’s latitude, making two marks so that each of the two arcs equals the moon’s latitude. \Ar{135}Then lay the edge of the ruler on the two marks and draw along it a straight line that passes through both marks and is parallel to the diameter of the circle. Extend it eastward from the circumference by the radius of the circle. The passage of the moon in longitude lies on this line at that time, and at other times according to whatever latitude it happens to have, from its first appearance as a crescent until it is half lit. For then the center of its circle lies at the point where the circumference meets this line. From the time when the moon is half lit until it is full, the center of its circle lies on the line beyond the circumference that extends eastward, until it reaches the end of the line between its circle and the sun’s circle. So that first circle, marked as the sun, is the circle of the moon when it is full. Then count along the circumference from the north point toward the east as many degrees as there are between the sun and moon, and do the same from the south toward the east. Make a mark at each point and join one mark to the other with a straight line. The center of the moon’s circle is where the two lines cross. Draw a circle there as large as the first circle. The crescent between the two arcs has the shape and appearance of the crescent. Then join the two points where the circles intersect with a straight line that is a second diameter of the circle. Draw another straight line through the centers of the two circles and through the two arcs, so that it divides the crescent in half. From this you can tell how far each of the crescent’s two tips inclines from the middle of the belt of the signs, by the degrees you marked out on the circumference. For you know where the ecliptic meets the horizon at that time from the azimuth, on the circle of the horizon, of what is then rising and setting with it.\footnote{Twelve digits are the whole visible half of the moon at the full, each 15 degrees of the semicircle of its disc (Nallino); Plato of Tivoli has 15 for these 12 parts. The construction gives the inclination of the line of the horns to the ecliptic quite exactly, as long as the elongation is not much greater than on the first evening of visibility. The figure between the two arcs is the visible lune; the crescent actually seen is much thinner, since that part of the moon's surface is seen very obliquely (Schiaparelli, in Nallino's commentary).}\NoteComma \footnote{The text calls this line a diameter, but it is only the common chord of the two circles; it does not pass through the center of either.}

Let the circle of the sun be ABGD, with center H and diameters AG and BD. We take A as the direction of south, G of north, B of east, and point D of west. We suppose the moon’s latitude is five degrees north and its true distance from the sun twelve degrees. From points B and D we cut off arcs of the circle equal to the moon’s latitude toward the north, which is point G, and mark Ṭ and K there. We join them with a straight line, the line ṬK, and extend it to the mark L. Let the line KL equal the line HB. We cut off from points A and G toward B two arcs, each equal to the distance between the sun and moon. We make the marks M and S at the ends of the two arcs and join them with the straight line MS. We mark Z where it cuts the line ṬK, take that point as center, and draw around it a circle for the moon as large as the \Ar{136}first circle. We mark F and Q at the intersections of the two circles. We also draw the line HZ and extend it to the mark ʿ on the first circle. The mark ʿ falls halfway along arc FQ. On the circumference of the moon’s circle, where the line ZHʿ cuts it, we make the mark Ḥ. The line ʿḤ lies midway along the curve of the crescent, in the middle of the light, and it measures the digits of light in the moon. The marks F and Q are the two tips of the crescent, and their inclination to the upright line that stands at right angles to the ecliptic is known from arc AF and arc GQ. For point D then lies in the azimuth of the setting degree, and point B in the azimuth of the rising degree on the circle of the horizon, so that the line BD is the line of half the ecliptic. By this drawing you can tell the shape of the light of the crescent at every time of the month, according to its distance from the sun and the amount of latitude it has. Whenever the moon is at its nearest distance, its two tips are sharper, because its circle is larger than the sun’s. That is what we wanted to show, inshallah.\footnote{The translation reads D (\AR{د}) for the text's A (\AR{ا}), with Nallino's translation, which corrects his Arabic text here (p. 136, line 5); the codex and Plato of Tivoli have A. The line ʿḤ is the breadth of the visible lune, not of the thinner crescent actually seen (Schiaparelli, in Nallino's commentary). Plato of Tivoli has “the tips will be less sharp”.}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.17pt] (175.15pt,108.82pt) circle[radius=76.74pt];
\draw[line width=1.14pt] (153.62pt,96.08pt) circle[radius=76.85pt];
\draw[line width=0.96pt] (175.27pt,185.56pt) -- (174.67pt,32.08pt);
\draw[line width=1.08pt] (98.41pt,108.26pt) -- (251.89pt,109.12pt);
\draw[line width=1.08pt] (0.00pt,95.14pt) -- (250.88pt,96.40pt);
\draw[line width=0.96pt] (154.25pt,182.65pt) -- (153.79pt,35.11pt);
\draw[line width=1.09pt] (126.18pt,167.90pt) -- (202.27pt,37.03pt);
\draw[line width=1.03pt] (87.20pt,57.43pt) -- (241.59pt,147.21pt);
\node[inner sep=0pt] at (175.02pt,220.14pt) {\scriptsize South};
\node[inner sep=0pt] at (175.08pt,198.72pt) {\normalsize A};
\node[inner sep=0pt] at (157.44pt,191.34pt) {\normalsize M};
\node[inner sep=0pt] at (122.10pt,175.32pt) {\normalsize F};
\node[inner sep=0pt] at (246.06pt,155.10pt) {\LARGE ʿ};
\node[inner sep=0pt] at (217.86pt,123.06pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (285.00pt,111.24pt) {\scriptsize West};
\node[inner sep=0pt] at (256.50pt,111.90pt) {\normalsize D};
\node[inner sep=0pt] at (179.16pt,116.22pt) {\normalsize H};
\node[inner sep=0pt] at (90.36pt,110.04pt) {\normalsize B};
\node[inner sep=0pt] at (56.64pt,112.02pt) {\scriptsize East};
\node[inner sep=0pt] at (257.04pt,95.28pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (147.48pt,85.26pt) {\normalsize Z};
\node[inner sep=0pt] at (93.06pt,87.78pt) {\normalsize K};
\node[inner sep=0pt] at (4.38pt,85.20pt) {\normalsize L};
\node[inner sep=0pt] at (202.86pt,29.34pt) {\normalsize Q};
\node[inner sep=0pt] at (174.60pt,27.36pt) {\normalsize G};
\node[inner sep=0pt] at (149.88pt,28.92pt) {\normalsize S};
\node[inner sep=0pt] at (176.22pt,0.00pt) {\scriptsize North};\end{tikzpicture}\footnote{In the codex the figure, as usual, is carelessly drawn; its quadrant BG is divided into degrees, and under it stands “and the whole circle is divided like this quarter, if God wills” (Nallino).}\end{center}

If you want to find the position on the sphere where the crescent is seen from its altitude above the western horizon at the beginnings of the months, and the azimuth of the position where it is seen on the circle of altitude that passes through the zenith, the moon, and the horizon, using a pointer along which the line of sight runs to the position of the crescent, add four minutes to the degree that culminates with the moon. That gives the degree that culminates with it at the time of seeing, for the sun’s rays prevent it from being seen at sunset until the sun has sunk about an eighth of an hour below the horizon. Then find the moon’s apparent altitude about an eighth of an equal hour after sunset, and find \Ar{137}the moon’s azimuth on the circle of the horizon at that time in the ways we laid down. Next go to a place with an open horizon and set up a post or something like one that rises a man’s height above the horizon, so that the observer can look from it toward the moon. Let its surface be flat, leveled with a plumb line, and parallel to the plane of the horizon. Choose a center on it, draw a circle of any size you like around that center, and mark the directions of east, west, south, and north in the way described for finding the meridian line. Divide the quadrant of the circle toward the crescent into ninety degrees. Then take a straight ruler or a hollow tube. Place the edge of the ruler or the midline of the tube on the center of the circle and on the graduation for the distance of the crescent’s azimuth from the east point or the west point, whichever is on the crescent’s side, in the direction of the azimuth. Then hold the astrolabe suspended in your hand after setting the tip of the alidade to the value you found for the moon’s apparent altitude. Raise the end of the ruler or tube that faces the crescent above the surface of the circle with something to support it, without letting it turn away from the moon’s azimuth or shift away from the center of the circle. The end toward the crescent will rise and the end toward the observer will drop, and the sight will pass through the two holes of the alidade along the edge of the ruler or through the middle of the tube. This makes a straight line from the eye to the position of the crescent in that direction. When the observer looks at the time of seeing, they will see the crescent in the direction of the ruler’s edge or through the tube. Here is the figure for what we have described, inshallah.\footnote{The translation follows Nallino's emendanda (Part II, p. XXXI) in reading “\AR{سمت القمر}”, “the azimuth of the moon”, for “\AR{القمر}” at p. 137, line 1. In an eighth of an hour the moon moves about 4 minutes, its mean motion in an equal hour being 0;32,56 (Nallino). “Look” is added after Nallino's suggestion. The meridian line is found as in chapter 12. The translation follows the corrigenda in reading “\AR{الدائرة}”, “the circle”, for “\AR{الدئراة}” (p. 137, line 10). This is the earliest mention of sighting tubes among the Arabs; a tube keeps off much of the diffuse light of the sky, which hinders seeing (Nallino's commentary).}
\par\begin{center}\begin{tikzpicture}\draw[line width=1.41pt] (153.60pt,115.06pt) circle[radius=76.43pt];
\draw[line width=1.41pt] (41.79pt,42.36pt) circle[radius=41.79pt];
\draw[line width=1.20pt] (153.03pt,191.49pt) -- (153.30pt,38.63pt);
\draw[line width=1.20pt] (77.17pt,114.49pt) -- (230.03pt,114.93pt);
\draw[line width=1.32pt] (217.97pt,156.28pt) -- (6.86pt,19.41pt);
\draw[line width=1.35pt] (18.67pt,77.17pt) -- (65.10pt,7.67pt);
\draw[line width=1.29pt] (230.02pt,113.96pt) arc[start angle=16.52, end angle=162.29, radius=79.97pt];
\node[inner sep=0pt] at (150.71pt,226.44pt) {\scriptsize South};
\node[inner sep=0pt] at (150.23pt,204.96pt) {\normalsize A};
\node[inner sep=0pt] at (224.33pt,163.38pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (208.67pt,158.46pt) {\normalsize Z};
\node[inner sep=0pt] at (147.17pt,162.24pt) {\normalsize L};
\node[inner sep=0pt] at (208.49pt,142.38pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (263.93pt,118.44pt) {\scriptsize West};
\node[inner sep=0pt] at (235.25pt,119.58pt) {\normalsize D};
\node[inner sep=0pt] at (66.29pt,115.62pt) {\normalsize B};
\node[inner sep=0pt] at (34.37pt,119.76pt) {\scriptsize East};
\node[inner sep=0pt] at (149.09pt,106.92pt) {\normalsize H};
\node[inner sep=0pt] at (78.17pt,77.16pt) {\normalsize K};
\node[inner sep=0pt] at (18.83pt,65.70pt) {\LARGE ʿ};
\node[inner sep=0pt] at (156.23pt,18.30pt) {\normalsize G};
\node[inner sep=0pt] at (2.99pt,13.44pt) {\normalsize M};
\node[inner sep=0pt] at (66.29pt,1.98pt) {\normalsize S};
\node[inner sep=0pt] at (154.91pt,0.00pt) {\scriptsize North};\end{tikzpicture}\footnote{Nallino prints the codex's figure, which he calls rather inept; in the commentary Schiaparelli draws the figure that he takes to be al-Battānī's own.}\end{center}

He said: We draw the circle of the horizon just mentioned, ABGD, about center H. Let point H be the position of the center of the circle of the horizon in the plane, which is the zenith, point A the south point, point B the east point, point G the north point, and point D the west point. We draw the lines AG and BD, and suppose the moon to be in the \Ar{138}western region, which is quadrant AD. We make point B of the ecliptic the first point of Aries, so point D becomes the first point of Libra. These are the ascendant and descendant of the ecliptic. We take the southern half of the ecliptic to be arc DLB. It is obvious that the line GL gives the position of the first point of Capricorn, which is on the line of the middle of the sky. Let the degree that culminates with the moon be point Ṭ of the ecliptic, the first point of Scorpio. We put the mark Z at the moon’s position in its southern latitude and take the line KHṬZḤ as the position of the edge of the ruler or the midline of the tube, passing through the center of the circle, the moon’s position, and the degree that culminates with it. We find arc DḤ on the horizon. It is obvious that arc ṬḤ is the altitude above the horizon of the degree that culminates with the moon, and arc ZḤ the altitude of the moon above it. Likewise arc AL is the altitude of the first point of Capricorn in the middle of the sky, and arc DṬ is the arc of the ecliptic from the first point of Libra to the degree that culminates with the moon. Point Ḥ is the moon’s azimuth. So arc DḤ on the horizon is the distance of the moon’s azimuth from the equinoctial west point. When the line KḤ is raised from point H and point Ḥ up into the air by the moon’s altitude marked on the astrolabe, its point K drops toward the earth. The sight passes through the two holes of the astrolabe’s alidade, which are points M and K, and the whole line joins up so that all of line MḤ forms one straight line. If the observer looks from K or from M, they see the crescent with that pointer in the direction of the line KḤ, if the air is clear and thin. There is no doubt about that. If the air has changed and grown murky, it prevents the crescent from being seen in that locality, yet the crescent is seen in other localities that are as far from the equator as that locality is, since the change in the air does not have to extend to every locality. That is also why it may go unseen in the nearby villages and dwellings.\footnote{The words “the first point of Scorpio”, “and the degree that culminates with it”, “arc ṬḤ is the altitude above the horizon of the degree that culminates with the moon, and” and “arc DṬ is the arc of the ecliptic from the first point of Libra to the degree that culminates with the moon”, though they are in the codex and in Plato of Tivoli, should be struck out (Nallino, after Schiaparelli): the degree that culminates with the moon lies on the great circle through the moon and the pole of the equator, not on the line of sight, and serves no purpose here. Nallino's translation accordingly names the line KHZḤ. In the last sentence Nallino translates “it may be seen in the villages near it”.}
\UnitHead{Chapter 42}{42}{On calculating the conjunctions and oppositions of the sun and the moon by the Roman and Coptic eras and finding their times in every locality}{\ArRep{138}}{Chapter 42. On calculating the conjunctions and oppositions of the sun and the moon by the Roman and Coptic eras and finding their times in every locality}

He said: If you want to calculate the conjunctions or oppositions in any Roman month you choose, take the years of Dhū l-Qarnayn, but do not count the year you are in until Subāṭ has ended. Look for the number of \Ar{139}years you get in the column of collected years in the tables for conjunction or opposition, whichever you want. Where you find a match—I mean that very number, or the nearest number smaller than it—take what stands opposite it in the four columns for the days, the mean of the sun and moon, the moon’s anomaly, and the motion in latitude. Then see how many years are left over after those you found in the table, enter that number in the column of single years, and take what stands opposite it in those four columns. Set down what you find in each column with its counterpart, that is, each kind under its own kind. Next, from the days of the lunar months marked in the first of the four columns, take the entry opposite the complete month before the month you want to calculate for, and add it to the total of the days you got from the collected and single years you wrote down. If the sum of all this is greater than the number of days of the Roman months marked under that complete month and less than the days under the month you are in, which is the month you want to calculate for, write down the days you found opposite the complete month and what stands below them in the other three columns. But if the sum of the days is greater than the Roman days marked under the month you want to calculate for, take the days opposite the month before the complete month and what stands below them in the other three columns, and set them down with what you wrote down from the tables of collected and single years. Add up each of the four columns and write down its total as described before. Then subtract the Roman days opposite the complete month before the month you want to calculate for from the days you got by adding up the entries in the three tables for collected years, single years, and months. The days and minutes left are the days elapsed in the month you wanted to calculate for and the equal hours from noon on that elapsed day of the month to the time of the conjunction or opposition of the sun and the moon according to their mean motions. [And from the other three columns you get the positions of the sun and moon at that time according to their mean motions], along with the moon’s anomaly and the motion in latitude. [The mean of the moon] is the mean of the sun at the time of [conjunction; at the time of] opposition, the mean of the moon is necessarily opposite the mean of the sun.\footnote{The years of the tables begin on 1 Ādhār, March, six months before the year of Dhū l-Qarnayn with the same number, which begins on 1 Aylūl, September; so the year that you are in is counted only when Subāṭ, February, is over (Nallino; see chapter 33). The first bracketed words are supplied by Nallino after Plato of Tivoli. The printed text then reads “and this is the mean of the sun at the time of opposition, and the mean of the moon is then necessarily opposite the mean of the sun”; the other bracketed words follow the correction that Nallino proposes and translates.}

If you want to calculate conjunction and opposition by the Coptic era, take the years of Dhū l-Qarnayn including the year you are in, even if it is only the first day of Aylūl. Then subtract two hundred and eighty-seven from the number of years and take a quarter of what is left. \Ar{140}That gives the days of the quarters. If there is a fraction, do not count it; if there is none, that year is a leap year. If the year is a leap year, take one day away from the days of the quarters unless Subāṭ has ended and its twenty-nine days have passed. Once Subāṭ has ended, add back to the days the day you subtracted. Always add to the days of the quarters you get the three days by which the Copts are ahead of the Greeks in Tūt. Then add to that total the days from the beginning of Aylūl to the end of the Roman month before the month you want or are calculating for. If the days add up to more than 365 days, cast out 365 and add one year to the years of Dhū l-Qarnayn from which you have subtracted nothing. But if the year is a leap year and Subāṭ has already ended, take out 366 days for the year. The days left after you cast out the year, if they came to more than a year, or the days themselves if they came to less than a year, are the Coptic days. Write them down separately. Then take the number of years of Dhū l-Qarnayn you have, including the extra year on account of the days if there was one, and enter it in the table of collected Egyptian years, which go up in steps of twenty-five. Enter it in the column of collected years in the tables for conjunction or opposition, whichever you want. Where you find that number of years, or the nearest number smaller than it, take what stands opposite it in the four columns in the same way. For the years still left, look for the same number in the column of single years and take what stands opposite it in the four columns as well. Then look at the Coptic days and cast out thirties from them. Enter the number of complete months you get in the number column of the tables of Coptic months, take what stands opposite it in the column of days, and add it to the days you got from the two tables of collected and single years. If the sum equals the number of Coptic days or exceeds it by less than a lunar month, write down those days and what stands below them in the other three columns. If the sum exceeds the Coptic days by more than a lunar month, subtract one month from the number of complete Coptic months you entered in the table. Take what stands opposite the remaining number of complete Coptic months in the four columns and write it down. Then add up the entries as described and subtract the Coptic days from the number of days you get. The days and minutes left give the days and hours elapsed in the month you wanted to calculate for at conjunction or opposition, and what you get from the three columns is the mean of the sun and moon, the moon’s anomaly, and the motion in latitude.\footnote{The days of the Copts, the days that have passed of the Coptic year, are found as in chapter 32.}

Once you have found this by whichever of the two eras you choose, look at the minutes you get from adding up the days, and count \Ar{141}every two and a half of them as one equal hour. Whatever falls short of two and a half minutes gives parts of an hour. The days and hours you get are the days of mean conjunction or opposition and its hours after noon in the city of al-Raqqa. Keep them.\footnote{A day is 60 minutes, so that 2½ minutes are an hour. The translation reads “\AR{الأيّام}”, “the days”, for “\AR{الأبّام}” (p. 141, line 2), a misprint that the corrigenda do not list.}

Then write down the mean of the sun and moon in another place, making one of the two places the sun’s and the other the moon’s. Then find the true positions of the sun and moon as usual, except that for the moon you need only the single equation at this point. For the distance between the sun and the moon is not great enough for any appreciable error to arise on account of the second equation. If the sun and moon agree to the minute, that is the time of true conjunction or opposition. Do to the motion in latitude what you did to the mean of the moon: add the single equation to the motion in latitude if you added it to the mean of the moon, and subtract it from the motion in latitude if you subtracted it from the mean of the moon.

If the positions of the sun and moon differ, take the excess between them in degrees and minutes and find a sixth and an eighth of it. If the excess is the sun’s, add that sixth and eighth to the moon’s anomaly; if the excess is the moon’s, subtract them from it. What the anomaly comes to after the addition or subtraction is the corrected anomaly. Enter it in the two number columns of the tables of the moon’s equation, and again take the entry opposite it for the single equation marked in the second column. If this anomaly is less than 180, subtract this equation from the mean of the moon itself and from the motion in latitude itself. If the number for the anomaly is greater than 180, add the equation to the mean of the moon and to the motion in latitude. The mean of the moon after this addition or subtraction is the true position of the moon.\footnote{The excess is the sun's when the true sun is ahead of the true moon, so that the true conjunction comes after the mean one. The reason for adding a sixth and an eighth, 7/24, of the excess to the anomaly is given below. The second column is counted without the two columns of numbers (Nallino).}

Then take the excess between the sun and the moon again and find its value. Next take the motion of the sun and of the moon in an hour. To do this, enter the tables of the unequal course of the sun and the moon with the corrected anomaly of the moon you used to find the moon’s equation and the anomaly of the sun you used to find the sun’s equation. Enter them in the two number columns, whose entries are six degrees apart, and take by interpolation what stands below them in the table of each one’s motion, after adding to the moon’s motion or subtracting from it the seconds you find marked under the excess between the sun and the moon, in the way we explained in that chapter alongside those tables. Then subtract the sun’s motion from the moon’s motion. What is left is the moon’s unequal gain on the sun in an hour. Divide the excess between the sun and the moon by the moon’s gain. The hours and part of an hour you get are the hours of the excess. Keep them. If the excess is the sun’s, add the hours of the excess \Ar{142}to the hours of mean conjunction you got from the tables; if the excess is the moon’s, subtract them from those hours. The hours of mean conjunction after the addition or subtraction are the plain hours of true conjunction. If they are more than 24 hours, subtract twenty-four hours from them and add one day to the days elapsed in the month. If you need to subtract the hours of the excess from the hours of mean conjunction, and the hours of the excess are greater than the hours of mean conjunction, subtract one day from the days elapsed in the month, count it as 24 hours, and add them to the hours of mean conjunction. Then subtract what that adds up to from the hours of the excess. The hours of mean conjunction after the addition or subtraction are the equal hours elapsed since noon in the city of al-Raqqa on the day you reached in your count of the days elapsed in the month.\footnote{That chapter is a short unnumbered chapter on the hourly motion of the moon, which stands with the tables in the Escorial codex alone and which Nallino prints after chapter 57 as chapter H. The seconds correct the hourly motion of the moon for its elongation from the sun: about one second an hour for each degree of elongation, taken from it in the upper part of the epicycle and added in the lower (Schiaparelli, in Nallino's commentary). The plain hours are mean hours; they are converted into hours of the unequal days below.}\NoteComma \footnote{The order of the subtraction is reversed. The hours of the excess, which are the smaller, must be subtracted from the sum that is reached after a day has been borrowed.}

Multiply the hours of the excess by the motion of the sun and the motion of the moon in an hour, and keep what you get. If the excess is the sun’s, add what you get for the sun to the position of the sun, and what you get for the moon to the position of the moon and to the motion in latitude. Add also to the motion in latitude, along with this, the motion of the northern node over those hours. If the excess is the moon’s, subtract instead of adding in all of this, so as to correct the positions of the sun and moon at that time.\footnote{The motion in latitude is counted from the northern node, which moves backwards; so the node's motion in those hours is added to it as well.}

If you want to work by another method, as an approximation, find half a sixth of the excess between the sun and the moon. If the excess is the sun’s, add half a sixth of the excess to the sun, and the whole excess together with half a sixth of it to the moon and to the motion in latitude. If the excess is the moon’s, subtract half a sixth of the excess from the sun, and the whole excess together with half a sixth of it from the moon [and from the motion in latitude]. The two will then agree to the minute. Then divide [the whole excess] and half a sixth of it by the moon’s unequal motion in an hour. The result is the hours of the excess. Subtract them from the hours of mean conjunction if the excess is the moon’s and add them if the excess is the sun’s, as described. But the first procedure is more accurate.\footnote{The bracketed words are supplied by Nallino after Plato of Tivoli. Half a sixth, a twelfth, of the excess is the motion of the sun while the moon gains the excess on it: the moon moves about 13 times as fast as the sun, so that in that time the sun moves about a twelfth of the excess (Nallino). This is Ptolemy's method in \emph{Almagest} VI 4 (Nallino).}

You should also find the moon’s anomaly for the time of [conjunction and opposition]. To do this, enter the hours of the excess in the table of hours and take the motion of the moon’s anomaly over those hours. Add it to the moon’s corrected anomaly if the excess is the sun’s, and subtract it from the corrected anomaly if the excess is the moon’s. What it comes to after that is the moon’s corrected anomaly for the time of conjunction if your calculation is for conjunction. If your calculation is for opposition, it is the moon’s corrected anomaly for the time of opposition. Add, \Ar{143}in that case, one hundred and eighty degrees to the position of the moon that you had worked out using a mean equal to the mean of the sun, so that the true position of the moon is opposite the true position in which the sun is seen.\footnote{The bracketed words are supplied by Nallino after Plato of Tivoli.}

Once you know the plain equal hours of conjunction, which are the mean hours, convert them to hours of unequal days. To do this, enter the tables of the right sphere with the sun’s degree and take the degrees and minutes opposite it in the column of the equation of days marked in the sun’s sign. Whatever you get, divide it by 15. The result is hours, and what remains is part of an hour. Always add that amount to the mean hours of true conjunction. What they come to after that is the equal hours of true conjunction, converted to the unequal days found by measurement and counted after noon in the city of al-Raqqa. Convert these to the hours of the locality you want. To find those, take the excess between the longitude of the city you want and the longitude of the city of al-Raqqa, which is 73° 15′, and divide it by 15. Add whatever hours or part of an hour you get to the true hours of conjunction you found if the longitude of the city is greater than that of al-Raqqa, and subtract it from them if the longitude of the city is less than that of al-Raqqa. After the addition or subtraction, the hours you get are the true equal hours after noon in that city.\footnote{The equation of the days with their nights is that of chapter 29. Here it is added, since the hours are converted from mean days into unequal days; chapter 34 subtracts it for the opposite conversion.}

If you want to find the ascendant of the conjunction, multiply all these hours by 15 and add the result to the ascensions of the sun’s degree in the right sphere. From that total you find the ascendant and the middle of the sky as usual.\footnote{At noon the sun is in the middle of the sky, and 15 times of the right sphere pass the meridian in each equal hour; the ascendant and the middle of the sky are then found as in chapters 16 and 35.}

If you want to convert these equal hours just mentioned to seasonal hours, multiply them by fifteen degrees and keep what comes out. Then find the hours of night and day from the sun’s degree in that clime. From the product you kept, take out the times of daytime hours, up to a full six hours. If you get fewer than six, add six seasonal hours to what you get. These are the hours from sunrise to noon, and the total is the number of seasonal hours of daylight that have elapsed from sunrise to the time of conjunction. If you took out a full six hours and have a remainder, take out of it the times of nighttime hours, up to a full twelve hours. If you still have another remainder, take out of it the times of daytime hours again. What that gives is the number of daytime hours elapsed since sunrise the next day. If you want to find the ascendant from these hours, you can find it as usual.

It is clear that if the hours of conjunction are greater than half the equal hours of daylight on that day, and you subtract them from \Ar{144}twelve hours if they are less than twelve, what is left is the number of equal hours by which conjunction precedes midnight. If the hours exceed 12 by up to half the equal hours of that night, and you subtract twelve hours from them, the remainder is the number of equal hours by which conjunction follows midnight. And if they are more than twelve plus half the hours of the night, subtract them from 24 hours. What is left is the number of equal hours by which conjunction precedes noon the next day. From what we have described, you can find the time of conjunction or opposition and the positions of the sun and moon, the moon’s anomaly, and the motion in latitude at those times.

The reason you have to correct the moon’s anomaly by a sixth and an eighth of the excess is that the time of mean conjunction does not always coincide with the time of true conjunction, nor is there any necessity that it should. If we overlook what happens to the anomaly on account of the doubled distance between the sun and the moon, there can be a discrepancy in the time of conjunction or opposition, and it can reach as much as about a quarter of an hour. For if the sun’s equation amounts to two degrees and the moon’s to three degrees, then when one equation is added to the mean motion and the other is subtracted from it, they add up to five degrees. Twice that is ten degrees, which is the doubled distance. You find that the equation of the anomaly at such a distance, whether added or subtracted, is close to a degree and a half. That is about the amount of a sixth and an eighth of the excess. When the moon is at a point on the epicycle where the equation for its true position has to be three degrees, the share of that due to the degree and a half is close to an eighth of a degree. At the moon’s gain, that comes to about a quarter of an hour.\footnote{The doubled distance is twice the elongation of the moon from the sun; away from the mean conjunctions the anomaly needs a correction that depends on it. Schiaparelli (Nallino's commentary) derives the correction from Ptolemy's lunar model, with the distance 10;19 between the earth and the center of the eccentric in parts of which the center of the epicycle is 60 from the earth at the conjunctions: it is 20;38/70;19 = 0.2934 of the elongation, against al-Battānī's 1/6 + 1/8 = 0.2917, and for an elongation of 5 degrees it is 1;28. At the mean hourly gain of the moon, 0;30,28, an eighth of a degree takes about a quarter of an hour.}

As for Ptolemy, he based his reckoning on the greatest values of the two equations, where the moon’s equation is five degrees and the sun’s is two degrees and twenty-three minutes in the calculation he used. So the excess between the sun and the moon comes to seven degrees and 23 minutes, and twice that is about 14° 46′. On that reckoning, no more than an eighth of an hour need result, as was stated. But when the moon’s equation is five degrees, the share for the one or two degrees then added to or subtracted from the moon’s anomaly is a trifle of no account. The variation is greater at three degrees than at five degrees. That is why it can turn out as we said.\footnote{Ptolemy's values are those of \emph{Almagest} VI 5, where he finds the limits of the eclipses; there he takes 5;1 for the moon, so that the excess is 7;24 (Nallino). Schiaparelli remarks that that problem has nothing to do with this correction, and would read “an eighth of a degree” for “an eighth of an hour”, as in the preceding paragraph (Nallino's commentary). The neglected correction matters most where the equation of the moon is about 3 degrees: at the greatest equation the equation hardly changes, and near the farthest and the nearest distance on the epicycle the elongation is only the equation of the sun (Schiaparelli). With a greatest equation of 5;1 and an equation of the sun of 2 degrees, it changes the equation of the moon by at most about 0;7, where the equation is about 3 degrees.}

It is also obvious that if we divide the excess between \Ar{145}the sun and the moon by the moon’s gain found from the anomaly between mean and true conjunction, we get a more accurate and more reliable result. To find that anomaly, take half the excess between the sun and the moon and add to it half a sixth of that half. Then subtract the sum from the corrected anomaly if the excess is the moon’s, and add it to the corrected anomaly if the excess is the sun’s. That gives us the moon’s anomaly for the midpoint between true and mean conjunction. Take the moon’s motion in an hour from that anomaly, subtract the sun’s motion from it, and use the moon’s remaining gain only to divide the excess.\footnote{Half the excess with a twelfth of that half is the motion of the moon, and so nearly of its anomaly, in half the time between the mean and the true conjunction; the twelfth comes from the motion of the sun (Nallino).}

If you want to calculate the times another way, by the method of minutes, which makes the day and night together sixty minutes, take the true equal hours of conjunction after noon in the city and multiply them by two and a half minutes. If that comes to thirty minutes, conjunction is at midnight; if it is less, conjunction is before midnight, and if it is more, conjunction is after midnight. Treat the minutes you get as degrees, so that a degree takes the place of each minute and a minute the place of each second. Then find the times of a daytime hour and those of a nighttime hour. If those degrees are fewer than the times of a daytime hour, conjunction is during the day. Divide them by a sixth of the times of a daytime hour, and the result is seasonal hours after noon. If those degrees are more than the times of a daytime hour but no more than thirty, subtract the times of a daytime hour from them. Divide what is left by a sixth of the times of a nighttime hour; the result is the seasonal hours elapsed since the beginning of the night, up to midnight. If the degrees are more than thirty, cast out thirty, and if what is left is less than the times of a nighttime hour, divide it by a sixth of the times of a nighttime hour. The result is seasonal hours after midnight. If the degrees left are more than the times of a nighttime hour, subtract the times of a nighttime hour from them and divide what is left by a sixth of the times of a daytime hour. The result is seasonal hours elapsed since sunrise on the following day, inshallah.\footnote{Taken as degrees, the minutes from noon to sunset equal the times of a seasonal hour of the daytime, each being 1¼ times the length of the daytime in equal hours; so the degrees can be compared with those times directly, and a sixth of them is one seasonal hour. The same holds for the night.}
\UnitHead{Chapter 43}{43}{On finding the eclipse of the moon by calculation and by table, and finding the magnitudes and times of the eclipse and the direction of the darkening and clearing on the different horizon circles of the localities}{\Ar{146}}{Chapter 43. On finding the eclipse of the moon by calculation and by table, and finding the magnitudes and times of the eclipse and the direction of the darkening and clearing on the different horizon circles of the localities}

He said: If you want to find an eclipse of the moon, check the mean motion in latitude at oppositions. If it lies between the eclipse limits marked on the page for the months of conjunctions and oppositions, the moon may indeed be eclipsed. If it is above or below those limits, the moon cannot be eclipsed. If an eclipse is possible, look at the corrected motion in latitude at the time of opposition. If it is exactly 360°, the moon is at the head node itself; if it is exactly 180°, the moon is at the tail node itself. If the number exceeds one of these two numbers, the moon has passed the node by the excess; if it is less, the moon falls short of the node by the amount of the shortfall. When the moon is at the node itself, the eclipse is as complete as it can be. If the moon is more than 12° from one of the two nodes, ahead of it or behind it, it cannot be eclipsed. If it is less than that, it is eclipsed, and the extent of the eclipse depends on how far from or how near to the node it is. If opposition is at night or near sunrise or sunset, all or part of the eclipse is visible, depending on the time.\footnote{In the codex the eclipse limits stand on the page of the single Egyptian years and on that of the hourly motions (Nallino). At 12 degrees from a node the latitude of the moon is 1;2, about the greatest sum of the radii of the moon and the shadow, 0;17,40 + 0;46 = 1;3,40 (chapter 30).}

Once you know that the moon is eclipsed and that all or part of the eclipse is visible, enter the corrected motion in latitude at opposition in the tables of the equation. Take the moon’s latitude and find its direction. If you like, find the latitude from the moon’s distance from the node: it comes to the same thing either way. Keep the resulting latitude of the moon [the true one at mid-eclipse]. Then enter the moon’s corrected anomaly at opposition in the correction tables, and take what stands below it in the third column, the one containing the distance shares. Find what share of sixty those minutes make up, and take the same share of the five minutes and a half and a quarter by which the moon’s diameter varies. Always add the result to twenty-nine minutes and thirty seconds, which is the moon’s diameter at its highest \Ar{147}distance. The sum is the moon’s corrected diameter; keep it. Likewise, take from the seven and a half minutes by which the radius of the shadow varies the share that the minutes in the third column make up of sixty. Add the result to thirty-eight and a half minutes, which is the measure of [half] the diameter of the shadow at the moon’s farthest distance. The sum is the corrected diameter of the shadow.\footnote{The words in brackets are supplied by Nallino, the first after Plato of Tivoli. The diameter of the moon varies from 0;29,30 to 0;35,20 (chapter 30), by 5⅚ minutes; the codex and Plato have 5¾, and the codex has 0;29,40 for 0;29,30 (Nallino). The radius of the shadow grows from 0;38,30 to 0;46 (chapter 30). The text has “the corrected diameter of the shadow”; Nallino translates “radius”, as the numbers require.}

If you want to find this by calculation in another way, take the moon’s variable hourly motion and multiply it by six less an eighth. Take a sixth of the minutes that result. That is the measure of the moon’s corrected diameter. To find the corrected radius of the shadow, multiply the moon’s [corrected] radius by two and three fifths. The result is the measure of the corrected radius of the shadow.\footnote{Six less an eighth, divided by six, is 0.979, about the ratio of the diameter of the moon to its hourly motion, 0;29,30 to 0;30,12 and 0;35,20 to 0;36,10 (chapter 30). Two and three fifths is the ratio of the diameter of the shadow to that of the moon, 92 to 35⅓ minutes at the nearest distance and 77 to 29½ at the farthest (Nallino, from chapter 30). “Corrected” is supplied by Nallino.}

Once you know the moon’s diameter and the radius of the shadow, whichever way you choose, add the moon’s corrected radius to the corrected radius of the shadow. The sum is half the two diameters; keep it. Then look: if the moon’s true latitude equals half the two diameters, the moon is tangent to the outermost line of the shadow, and none of it is eclipsed. If the latitude is less than half the two diameters, subtract it from half the two diameters and look at what is left. If the remainder equals the moon’s diameter, the moon is entirely eclipsed and has no stay. If it is greater than the moon’s diameter, the moon is entirely eclipsed and has a stay. If it is less, the moon is not entirely eclipsed. In that case multiply the minutes left when you subtracted the moon’s latitude from half the two diameters by twelve, and divide the result by the moon’s corrected diameter. This gives the amount of the moon’s diameter that is eclipsed, on the scale on which its diameter is 12 parts. These are called the digits of the eclipse; keep them. If the moon has a stay, subtract the moon’s corrected diameter from those remaining minutes. What is left is the minutes of stay. Multiply these too by 12 and divide the result by the moon’s diameter. Add the digits you get to the twelve digits that make up the moon’s whole diameter. This gives the digits of the eclipse from the beginning of the eclipse to its middle; keep them. Or, if you like, multiply the minutes left from half the two diameters, whether less or greater than the moon’s diameter, by 12 and divide the result by the moon’s diameter. What you get is the digits of the eclipse.\footnote{Half the two diameters is the sum of the radii of the moon and the shadow. Here the minutes of the stay are the amount by which the eclipse exceeds the diameter of the moon; below they are half the path of the moon in the shadow during the total eclipse, and “the whole stay” is their greatest value, for a central eclipse, half the difference of the diameters of the shadow and the moon (Schiaparelli, in Nallino's commentary).}

Then multiply half the two diameters by itself, and subtract from the result the moon’s latitude multiplied by itself. Take the square root of what is left. If the moon has a stay, this gives the minutes of fall and stay together; if it has no stay, it gives the minutes of fall. Whichever of these occurs, divide it by the moon’s gain. The result is the hours of fall or the hours of fall and stay, as \Ar{148}the case may be. Subtract them from the hours of opposition, which are the hours of mid-eclipse, and the remainder is the hours for the beginning of the eclipse. Add them also to the hours of mid-eclipse, and the sum is the equal hours for the end of clearing. If the moon has a stay, subtract the moon’s corrected diameter from half the two diameters. The remainder is the measure of the whole stay in minutes. Multiply those minutes by themselves and subtract from the result the moon’s latitude multiplied by itself. Take the square root of what is left and divide it by the moon’s gain. This gives the hours of stay. Subtract them from mid-eclipse, and what is left is the hours for the beginning of the stay. Add them also to the hours of mid-eclipse, and the sum is the hours for the beginning of clearing.\footnote{The root is the path of the moon relative to the shadow from the contact to the middle of the eclipse, the latitude being taken as constant; the contact is where the distance of the centers is half the two diameters, or, for the stay, the whole stay.}

If the moon is not entirely eclipsed, it has three times in the eclipse, and it has three as well if it is entirely eclipsed but has no stay. But if it has a stay, it has five times. These are the plain times, not the most exact ones in the calculation. For the moon’s latitude changes from the beginning of the eclipse to its middle and from its middle to the end of clearing, so the lengths of the times on either side of mid-eclipse change as the moon’s latitude changes. But it is obvious that mid-eclipse itself does not change.

If you want to make this precise so that it introduces no error into the calculation, take the minutes of fall and stay or the minutes of fall, whichever you have, the ones I told you to divide by the moon’s gain. Increase them by half of a sixth of their value, and subtract the result from the corrected motion in latitude at opposition. What is left is the motion in latitude for the plain beginning of the eclipse; keep it. Then add those same minutes, together with half of a sixth of them, to the corrected motion in latitude at opposition. The sum is the motion in latitude for the plain end of clearing. Find the moon’s latitude at each of the two times from its motion in latitude then. Next multiply the moon’s latitude at the beginning of the eclipse by itself, and subtract the result from half the two diameters multiplied by itself. To what is left add the difference between the moon’s latitude at the beginning of the eclipse and its latitude at mid-eclipse, multiplied by itself, and take the square root of the sum. This gives the minutes of fall from the beginning of the eclipse to its middle. Divide them by the moon’s gain and subtract the resulting hours from the hours of opposition. The remainder gives the precise hours for the beginning of the eclipse. Then multiply the moon’s latitude at the end of clearing by itself and subtract the result from half the two diameters multiplied by itself. To what is left add the difference between the moon’s latitude at mid-eclipse and its latitude at the end of clearing, multiplied by itself, and take the square root of the sum. This gives the minutes of fall and stay. Divide them by the moon’s gain and add the result to the hours of opposition. The sum gives the precise hours for the end of clearing.\footnote{The plain times are those of the general rule above. Half a sixth is added because the moon moves in latitude about 13/12 as fast as it gains on the shadow, the node also moving backwards. At the contact the moon is the root of D² − b² from the middle in longitude, D being half the two diameters and b the latitude at the contact; with the change of the latitude as the other side, the root gives its path to the middle.}

Likewise, if you want to find the time of the beginning of the stay and the time of the beginning of clearing precisely, subtract the minutes of stay that I told you \Ar{149}to divide by the moon’s gain, together with half of a sixth of them, from the motion in latitude at opposition. Add them also to the motion in latitude at opposition, so that you know the motion in latitude at the two times. From it find the moon’s latitude in the same way at each of the two times. Subtract it from half the two diameters, take the excess of the remainder over the moon’s diameter, and multiply that excess by itself. Subtract the product from the total minutes of stay multiplied by themselves, and keep what is left in each case. Then add to each remainder the difference between the moon’s latitude at mid-eclipse and its latitude at that time, take the square root of the sum, and divide it by the moon’s gain. Subtract the result for the time of the beginning from the hours of opposition, and add the result for the time of clearing to the hours of opposition. The two results give the hours for the beginning of the stay and for the beginning of clearing.\footnote{The passage is corrupt in the codex and in Plato of Tivoli. As Schiaparelli restores it (Nallino's commentary), the latitude of the moon at each of the two times is squared and subtracted from the square of the minutes of the whole stay, half the difference of the diameters of the shadow and the moon; the square of the difference between that latitude and the latitude at the middle of the eclipse is added, and the root of the sum is divided by the gain of the moon.}

If the moon is not entirely eclipsed and you want to find the number of digits of the eclipse by calculation, so as to know the area of the part of the moon’s circle that lies inside the circle of the shadow on the scale on which the area of the moon’s circle is 12 parts, the parts called digits, take the moon’s corrected radius. Subtract from it 0° 14′ 50″, which is its radius at the farthest distance. Multiply what is left by six and divide it by that same radius at the farthest distance. Add what you get, a digit or part of a digit, to the six digits that are the moon’s radius at the farthest distance. The result is the corrected digits of the moon’s radius; keep them. Double that number to get the digits of the moon’s whole diameter. Multiply them by three parts and eight and a half minutes, which is the measure of the moon’s circumference. Take half the result and multiply it by the digits of the moon’s radius. This gives the area of the moon’s circle; keep it. Then take the amount by which the corrected radius of the shadow exceeds 0° 38′ 30″. Double it, multiply the result by 12, and divide it by seventy-seven, the whole diameter of the shadow at the farthest distance. Add the digits you get to thirty-one digits and a fifth of a digit, the least diameter of the shadow, at the moon’s farthest distance. The result is the digits of the diameter of the shadow. Multiply them by three parts and eight and a half minutes, and you have the circumference of the circle of the shadow. Take half of it and multiply it by the digits of the radius of the shadow. The result is the area of the circle of the shadow. Then add the digits of the diameter of the shadow and the digits of the moon’s diameter. This gives the digits of the two diameters; keep them. Then multiply the digits of the eclipse by the digits of the moon’s diameter \Ar{150}and divide the result by 12. This gives the corrected digits of the eclipse. Double them and subtract the result from the digits of the two diameters. What is left is twice the distance between the centers. Then subtract the corrected digits of the eclipse from the digits of the moon’s diameter, multiply what is left by the corrected digits of the eclipse, and divide the result by twice the distance between the centers. This gives the sagitta of the circle of the shadow. Subtract it from the corrected digits of the eclipse, and what is left is the sagitta of the moon’s circle. Subtract this from the digits of the moon’s diameter, multiply what is left by the sagitta of the moon’s circle, and take the square root of the product. That is half the common chord; keep it.\footnote{0;14,50 is half of 0;29,40, the codex's reading above for the farthest diameter of the moon. With that diameter as 12 digits the 77 minutes of the diameter of the shadow are 31.15 digits, with 0;29,30 they are 31.32; the text has 31⅕. 3;8,30 is Ptolemy's ratio of the circumference to the diameter (\emph{Almagest} VI 7; chapter 3). The corrected digits of the eclipse are the digits on the moon's actual diameter turned into these digits, in which its farthest diameter is 12. With a and c the radii of the shadow and the moon, b the distance of their centers and e the corrected digits, e = a + c − b, the sagitta of the shadow is e(2c − e)/2b, the sagitta of the moon is e less that, and half the common chord is the root of the sagitta of the moon times the diameter of the moon less that sagitta. Schiaparelli, who proves these rules in Nallino's commentary, did not remember finding them in other writers and calls the solution most elegant. The translation reads “\AR{التي}” for “\AR{الني}” (p. 149, line 12), a misprint that the corrigenda do not list, and follows the corrigenda in reading “\AR{وخُمْس}”, “and a fifth”, for “\AR{وحُمْس}” (p. 149, line 17).}\NoteComma \footnote{The multiplier 12 is wrong. The 77 minutes of the shadow’s diameter are thirty-one digits and a fifth, so the doubled excess must be multiplied by 31⅕, not by 12, before it is divided by 77.}

Then take the corrected digits of the eclipse. If they are less than the digits of the moon’s radius, subtract them from the digits of the moon’s radius; if they are greater, subtract the digits of the moon’s radius from them. Add a shortfall to the sagitta of the shadow; for an excess, take the difference between it and the sagitta of the shadow. Multiply whichever result you get by half the common chord. That is the area of the triangle of the moon; keep it. Then take the digits of the radius of the shadow, subtract the sagitta of the shadow, and multiply what is left by half the common chord. That is the area of the triangle of the shadow; keep it. Then multiply half the common chord by six and divide the result by the digits of the moon’s radius. Multiply the result by ten parts to bring it to its share of the radius, and find its arc in the table of sines. Multiply the arc you find by the digits in a quarter of the circumference of the moon’s circle. This gives the share of the arc. Divide it by ninety to get the arc of the moon. Multiply it by the digits of the moon’s radius, and note the result, which is the area of the arc of the moon. Then take half the common chord again and multiply it by 15 parts and three fifths of a part, which is the number of digits in the least radius of the shadow. Divide the result by the digits of the radius of the shadow. Multiply the result by three parts and fifty minutes, a half and a quarter of a minute, and a fifth of a tenth of a minute to bring it to its share of the radius, and find its arc in the tables of sines. Multiply the arc you find by a quarter of the circumference of the circle of the shadow and divide it by ninety. That gives the arc of the shadow. Multiply it by the digits of the radius of the shadow, and the result is the area of the arc of the shadow. Add it to the area of the arc of the moon, and subtract from the sum the area of the triangle of the moon and the area of the triangle of the shadow together. What is left is the area of the eclipsed portion of the moon’s circle. Multiply it by 12 and divide it by the area of the moon’s circle that you kept at the beginning. The number of digits you get is the amount of the moon’s circle that is eclipsed, on the scale on which its whole area is 12.\footnote{Where the text has “the sagitta of the shadow” in this paragraph, the codex and Plato of Tivoli have “the circle of the moon”; Nallino corrects them, and Schiaparelli's proof confirms the correction. “Quarter” is supplied by Nallino after Plato, and “fifth” is his conjecture for a word eaten by worms: 60/15⅗ = 3;50,46 (Nallino). Half the common chord over the radius, in a radius of 60, is the sine of half the angle of the eclipsed arc at the center; the arc so found, as a length, times the radius is the area of the whole sector, and the sector less the triangle is the segment, for the moon and for the shadow alike (Schiaparelli, in Nallino's commentary). As given, the rule is exact while the common chord lies between the centers of the moon and the shadow. In a deeper eclipse, where the excess of the corrected digits over the radius of the moon is greater than the sagitta of the shadow, the eclipsed segment of the moon is more than half its disc: the table of sines then gives the smaller arc where the larger is needed, and the triangle of the moon has to be added, not subtracted, so that the rule gives too little.}

If you \Ar{151}want to know, on the horizon circle, the azimuth of the direction from which darkening begins on the moon’s circle and of the direction from which it clears, and you want the diagram of the eclipse, calculate the ascendant at each of the times of the eclipse. Find the azimuth of the ascendant at each time on the horizon circle by the procedure set out at the beginning of the book. Then take the moon’s latitude at the beginning of the eclipse and at the end of clearing if the moon is not entirely eclipsed. But if the moon is entirely eclipsed and has a stay, take its latitude at the beginning of clearing too. Multiply each of these latitudes by the radius and keep the result. Divide what you get for the beginning of the stay and the beginning of clearing by all the minutes of the whole stay, and what you get for the beginning of the eclipse and the end of clearing by half the two diameters. The results are in degrees; find their arcs in the table of sines. The arc for each time measures the deviation of the darkening of the eclipse at that time. Keep each with its direction. If the moon’s true center is on the belt of the signs, I mean that it has no latitude at one of the times, then, if this is at the beginning of the eclipse or at the beginning of clearing, the very beginning of the darkening and the beginning of clearing are in the direction of the azimuth of the ascendant at each of the two times. But if it is at the beginning of the stay or at the end of clearing, they are in the direction of the azimuth of the setting degree at each of the two times.\footnote{The azimuth of the ascendant is found as in chapter 7; such azimuths are amplitudes, counted from the east and the west points (Nallino). The latitude times the radius, divided by the distance of the centers at the contact, is the sine of the angle that the line of the centers makes with the ecliptic; the darkening begins, or the clearing ends, where that line meets the edge of the moon.}\NoteComma \footnote{The latitude at the beginning of the stay is needed as well; the text leaves it out here but uses it in the division that follows.}

But if the moon is not on the belt of the signs and has latitude in either direction, lay off the deviation of the eclipse at the beginning of the eclipse and at the end of clearing. For the beginning of the eclipse, start on the horizon circle at the azimuth of the ascendant at that time and go in the direction opposite to the moon’s latitude. For the end of clearing, start at the azimuth of its descendant, again in the direction opposite to the moon’s latitude. As for the beginning of clearing and the beginning of the stay, lay off the deviation of the darkening of the eclipse at the beginning of clearing from the azimuth of the degree rising then, in the direction of the moon’s latitude. Likewise, lay off the deviation for the beginning of the stay from the azimuth of the degree setting then, in the direction of the moon’s latitude. For each of the times, wherever the count takes you on the horizon circle, the darkening and clearing on the moon’s circle deviate toward the azimuth of that degree of the horizon circle.

If the moon is not entirely eclipsed, the deviation of the darkening at mid-eclipse is always at a right angle to the ecliptic, where the arc passing through the poles of the ecliptic and the moon’s position meets the horizon circle. To find it, take the angle of longitude known for the time of \Ar{152}mid-eclipse, by the method we described for finding that angle when working out the moon’s parallax. If the moon is toward the east, lay the angle off from the azimuth of the ascendant at mid-eclipse, in the direction opposite to the moon’s latitude. If it is toward the west, lay it off from the azimuth of the descendant at mid-eclipse, again in the direction opposite to the moon’s latitude. Wherever the count takes you on the horizon circle, the azimuth of the darkening at mid-eclipse inclines toward that degree. This is when the moon’s latitude is north. But if it is south and the moon is in the east, lay off the angle from the azimuth of the descendant; if the moon is in the west, lay it off from the azimuth of the ascendant, in the direction opposite to the moon’s latitude.\footnote{The angle of longitude is the one found for the parallax in chapter 39. At the middle of the eclipse the centers of the moon and the shadow differ only in latitude, so that the line of the centers is at right angles to the ecliptic.}

If you want to find an eclipse of the moon approximately by table, enter the moon’s true latitude at opposition in the two tables for the eclipse of the moon, the ones for the farthest distance and the nearest distance. If you find it only in the table for the nearest distance and not in the one for the farthest distance, take the digits and the minutes of fall opposite it. The minutes of the distance shares entered in the third column of the correction tables, opposite the moon’s corrected anomaly at opposition, are a certain fraction of sixty minutes. Take that fraction of each. The two results are the digits of the eclipse and the amount of fall. If the moon’s latitude occurs in both tables, take the digits, the fall, and the stay, if the moon has a stay, opposite it in each. Write down what you get from each table separately, and take the differences between the two tables in digits, fall, and stay. Find what fraction of sixty minutes the minutes in the third column of the correction tables opposite the moon’s anomaly make up, and take that fraction of each difference. Always add each result to its counterpart from the first table, the one for the farthest distance. After the additions, the digits of the first table and its minutes of fall and stay give the digits of the eclipse measured on the moon’s diameter, the amount of fall, and the amount of stay if you find that the moon has a stay. If these digits are less than 12, the moon is not entirely eclipsed, and you will find no stay in that case. If they are more than 12, the moon is entirely eclipsed and has a stay in proportion to how far it goes into the dark. If the digits are exactly 12, the moon is entirely eclipsed, and that is all.

Then divide the minutes of fall by the moon’s gain, and do the same with the minutes of stay if the moon has a stay. This gives the hours of fall and, if the moon has a stay, the hours of stay. If you find no stay, subtract the hours of fall \Ar{153}from the hours of opposition. What is left is the hours for the beginning of the eclipse. Add them also to the hours of opposition, and the sum is the hours for the end of clearing. As for the hours of mid-eclipse, they are the hours of opposition. If the moon has a stay, add the hours of fall and stay together and subtract them from the hours of opposition. What is left is the hours for the beginning of the eclipse. Add the same sum to the hours of opposition, and the result is the hours for the end of clearing. Then subtract the hours of stay alone from the hours of opposition. What is left is the hours for the beginning of the stay. Add them also to the hours of opposition, and the result is the hours for the beginning of clearing, approximately. If the digits of the eclipse are less than 12, enter them in the column of numbers in the table of eclipse magnitudes. Take what stands below them in the second column, headed “Magnitudes of the Eclipse of the Moon.” This gives the amount of the moon’s circle that is eclipsed, on the scale on which its area is 12.

If you want to know the direction from which the darkening of the eclipse begins and the direction from which clearing is completed, enter the digits of the eclipse measured on the moon’s diameter in the column for the number of digits in the tables of the deviations of the darkening. Take what stands opposite them in the third column and also, if the moon has a stay, in the fourth. The third column gives the deviation at the beginning of the eclipse and at the end of clearing, and the fourth gives the deviation at the time of the stay and at the beginning of clearing. Keep what you find. Then look in the circle of the azimuths, in which the seven circles for the seven climes are drawn. For the specified clime, take the azimuth marked under the rising or setting sign and the one under the sign that follows it. Take the difference between the azimuths of the two signs, multiply it by the degrees of the ascendant, and divide the result by thirty. Add what you get to the azimuth of the sign of the ascendant if that azimuth is the smaller, or subtract it if that azimuth is the greater. After the addition or subtraction, the azimuth of the ascendant or descendant is the azimuth of the degree of the ascendant or descendant at each time. Know that the azimuth of the descendant is the same as that of the ascendant, but in the opposite direction. If the azimuth of the ascendant is north, that of the descendant is south. So whichever of the two azimuths you find, you know the other from it. You can tell the direction of the azimuth from the markings on the circle in the directions where the summer and winter risings and settings fall: the summer ones are north and the winter ones south.\footnote{The circle of the azimuths, with seven circles for the seven climes, is a diagram in the codex (Nallino); its azimuths are amplitudes, counted from the east and the west points (chapter 7). The azimuth of a degree between the tabulated signs is found by proportion.}

Once you know that, lay off the degrees from the third column from the azimuth of the ascendant at the beginning of the eclipse, in the direction opposite to the latitude, I mean the moon’s latitude. Lay them off also from the azimuth of the descendant at the end of clearing, in the direction opposite to the moon’s latitude. But if \Ar{154}the moon has a stay, lay off the degrees from the fourth column from the azimuth of the descendant at the beginning of the stay and from the azimuth of the rising degree at the beginning of clearing, in the direction of the moon’s latitude. Wherever the count takes you on the horizon circle, that is the azimuth of the darkening and clearing that occur on the moon’s circle. Here is the diagram of the eclipse in its orientation, with the directions of the darkening and clearing in it, inshallah.
\par\begin{center}\begin{tikzpicture}\draw[line width=1.27pt] (130.37pt,128.70pt) circle[radius=110.62pt];
\draw[line width=1.26pt] (130.45pt,128.50pt) circle[radius=83.69pt];
\draw[line width=1.19pt] (130.54pt,128.43pt) circle[radius=61.71pt];
\draw[line width=1.23pt] (54.03pt,162.20pt) circle[radius=22.08pt];
\draw[line width=1.22pt] (130.63pt,150.14pt) circle[radius=21.78pt];
\draw[line width=1.23pt] (213.65pt,137.94pt) circle[radius=21.99pt];
\draw[line width=1.08pt] (130.30pt,239.32pt) -- (130.38pt,18.07pt);
\draw[line width=1.08pt] (19.74pt,128.82pt) -- (240.98pt,128.02pt);
\draw[line width=1.08pt] (53.28pt,162.52pt) -- (130.33pt,162.33pt);
\draw[line width=1.21pt] (53.30pt,162.29pt) -- (214.74pt,137.81pt);
\draw[line width=1.19pt] (53.74pt,162.85pt) -- (231.18pt,83.17pt);
\draw[line width=1.08pt] (130.34pt,136.94pt) -- (214.44pt,138.00pt);
\draw[line width=1.11pt] (20.49pt,115.88pt) -- (214.41pt,138.21pt);
\node[inner sep=0pt] at (130.74pt,252.30pt) {\scriptsize South};
\node[inner sep=0pt] at (133.38pt,232.50pt) {\normalsize A};
\node[inner sep=0pt] at (138.78pt,202.44pt) {\normalsize Ḍ};
\node[inner sep=0pt] at (48.66pt,160.50pt) {\normalsize M};
\node[inner sep=0pt] at (135.60pt,162.78pt) {\normalsize L};
\node[inner sep=0pt] at (134.70pt,146.64pt) {\normalsize H};
\node[inner sep=0pt] at (78.18pt,143.52pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (135.84pt,137.04pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (220.32pt,141.12pt) {\normalsize K};
\node[inner sep=0pt] at (185.46pt,131.88pt) {\normalsize S};
\node[inner sep=0pt] at (0.00pt,125.70pt) {\scriptsize East};
\node[inner sep=0pt] at (28.20pt,135.66pt) {\normalsize B};
\node[inner sep=0pt] at (237.00pt,123.60pt) {\normalsize D};
\node[inner sep=0pt] at (260.82pt,124.26pt) {\scriptsize West};
\node[inner sep=0pt] at (134.64pt,119.52pt) {\normalsize Z};
\node[inner sep=0pt] at (29.76pt,108.96pt) {\normalsize Q};
\node[inner sep=0pt] at (226.08pt,92.82pt) {\normalsize LA};
\node[inner sep=0pt] at (123.18pt,26.46pt) {\normalsize G};
\node[inner sep=0pt] at (130.26pt,0.00pt) {\scriptsize North};\end{tikzpicture}\end{center}

He said: We begin with God’s help by drawing a straight line and dividing it into as many equal parts as you like, provided their number equals or exceeds the number for half the two diameters. Then take from this line a length equal to half the two diameters and draw a circle with it. This is the circle of half the two diameters, on which the moon’s center falls at the beginning of the eclipse and at the end of clearing. Then take a length equal to the radius of the shadow and use it to draw a circle about the center of the first circle, inside it. This is the circle of the shadow. Divide both circles into equal quarters, and write the directions east, west, north, and south at the ends of the lines. Then use the compasses to take from the divided line a length equal to the moon’s latitude at mid-eclipse. Set one point on the center of the two circles and swing the other in the direction of the moon’s latitude. Mark where it falls on the north or south line; this is to be the center of the moon at mid-eclipse. Then take from that line a length equal to the moon’s latitude at the beginning of the eclipse and do the same with it, making a second mark at its place on the line in the direction of the moon’s latitude. Do the same with the moon’s latitude at the end of clearing and make another mark at its place on the line in the direction of the latitude. Then from each of \Ar{155}the two marks for the moon’s latitude at the beginning of the eclipse and at the end of clearing, draw a line parallel to the line between east and west. Draw the one for the beginning of the eclipse toward the west of the center of the circle, and let the one for the end of clearing run toward the east of the center of the circle. Make two marks where the lines meet the circumference of the circle of half the two diameters, and join them with a straight line that passes through the moon’s center at mid-eclipse. Along this line is the passage of the moon from the beginning of the eclipse to the end of clearing. The line from the western circumference of the circle to the mark for the moon’s latitude at mid-eclipse measures the minutes of fall and stay from the beginning of the eclipse to its middle. The line left from that mark to the eastern point of the circle measures the minutes of fall and stay from mid-eclipse to the end of clearing. The two lines necessarily differ in length.\footnote{The translation follows the corrigenda in reading “\AR{القطرَيْن}”, “the two diameters”, for “\AR{القطربْن}” (p. 154, line 10).}

Then take the moon’s radius from the divided line as well and draw three circles with it. Let the center of one be the western point of the circle of half the two diameters marked out by the parallel line, and let the center of the second be the eastern point of that circle. Each of these two circles is necessarily tangent to the circle of the shadow. The one with the western center is the moon’s circle at the beginning of the eclipse, and the one with the eastern center is its circle at the end of clearing. As for the circle whose center is the mark for the moon’s latitude at mid-eclipse, if it lies entirely within the circle of the shadow, the moon is entirely eclipsed and stays in the dark according to the distance between its circle and the circle of the shadow. If the moon’s circle is inside the circle of the shadow and tangent to it, the moon is entirely eclipsed and has no stay. If the moon’s circle does not lie entirely inside the circle of the shadow, as much of the moon’s circle is eclipsed as the circle of the shadow cuts off from it. This is the portion that lies within the circle of the shadow, and its diameter and area are known.

For an example, let the circle of the two diameters, with center Z, be marked KM, and let SḤ be marked on the circle of the shadow inside it, which also has point Z for its center. Now, to show the azimuth of the deviation of the darkening and clearing on the horizon circle, we draw a third, large circle about center Z, with the circle of half the two diameters inside it. This is the circle for the horizon, and we mark it ABGD. We divide the three circles into quarters with two lines intersecting at right angles at center Z. They are the diameters AG and BD. Let mark A be the south point, mark G the north point, mark B the east point, and mark D the west point. We take the moon’s latitude to be south and mark point Ṭ at its latitude at the beginning of the eclipse, point H at its latitude at mid-eclipse, and point L at its latitude at the end of clearing. We draw the two lines ṬK and LM parallel to the diameter BD, and join point K to point M with a line that passes through point \Ar{156}H. Point K is the center of the moon’s circle at the beginning of the eclipse, and point M is the center of its circle at the end of clearing. Line KHM passes through the three centers of the moon’s circles, and along it is the passage of the moon from the beginning of the eclipse to the end of clearing. It is now clear that the circle with center K is tangent to the circle of the shadow at mark S, and that the circle with center M is tangent to the circle of the shadow at point Ḥ. So if lines MḤZLA and KSZQ are drawn, line KSZQ gives the azimuth of the beginning of the eclipse on circle ABGD, marked off by arc BQ, and line MḤZLA gives the azimuth of the end of clearing on circle ABGD, marked off by arc DLA. It is known that point D is the azimuth of the setting degree and point B the azimuth of the rising degree at each time. Each of the triangles ZṬK and ZLM is right-angled, each of the lines ZK and ZM has the known length of half the two diameters, and each of the lines ZṬ and ZL is known too. Therefore each of the lines ṬK and LM is also known: they are the lines that remain, one in each triangle. Again, since the angle in each of the triangles MLH and KṬH is a right angle, and each of the lines LH and ṬH is also known in length, each of the lines KH and HM is known in length. They measure the fall and stay, line KH from the beginning of the eclipse to its middle, and line HM from mid-eclipse to the end of clearing. It is obvious in the figure just described that line KH is greater than line HM. That is what we wanted to show.\footnote{The translation reads “at the beginning of the eclipse” for K with Nallino's translation, as the construction requires; the text has “at the middle of the eclipse”.}\NoteComma \footnote{The circle of half the two diameters is meant, the one constructed above; its radius is the sum of the radii of the moon and the shadow.}

It is also obvious that if the moon’s circle with center H at mid-eclipse goes inside the circle of the shadow without touching it on any side, the moon is entirely eclipsed and goes into the dark by the amount of the stay given by the distance between the two circles. And if the moon is not entirely eclipsed, the azimuth of the darkening at mid-eclipse always lies on line ZḌ, which is at a right angle to the ecliptic. For line BD is always the line of half the ecliptic, since point B is the east point from which the rising degree rises, and point D is the west point from which the setting degree is known on the horizon circle. So wherever [line ZḌ] meets that circle, at its distance from the east or west point, that is the point toward which the azimuth of the darkening at mid-eclipse inclines.\footnote{The bracketed words follow Nallino's translation.}
\UnitHead{Chapter 44}{44}{On finding the eclipse of the sun, its magnitudes and times in each locality, and the directions of its darkening and clearing, by calculation and by table}{\Ar{157}}{Chapter 44. On finding the eclipse of the sun, its magnitudes and times in each locality, and the directions of its darkening and clearing, by calculation and by table}

He said: If you want to calculate an eclipse of the sun, check the conjunctions of the sun and moon. If the mean motion in latitude at a conjunction falls between the eclipse limits entered for the sun at the top of the page for the months of conjunction and full moon, the sun can be eclipsed. If it is above or below those limits, the sun cannot be eclipsed in any of the climes. If you know that the sun can be eclipsed, check whether the time of conjunction falls in the daytime or near sunrise or sunset, so that, if an eclipse does occur, you know whether all or part of it can be seen.\footnote{In the codex the limits stand on the same pages as those of the moon (Nallino; chapter 43).}

Once you know that any of this is possible, find the true equal hours of conjunction counted from noon in the locality you want, and set up the ascendant and the middle of the sky on the ecliptic at that time. Then find the moon’s parallax in longitude alone by calculating the angles and the arcs of distance from the zenith in the circle of altitude, as I explained at the beginning of the book, using the parallax in the circle of altitude after subtracting from it the sun’s parallax calculated by that procedure. Divide what you get by the moon’s varying motion in an hour. This gives the hours of the first parallax. If the distance of the degree of conjunction from the ascendant is less than ninety degrees, the moon is in the eastern quarter of the sphere. Subtract the hours of the first parallax from the hours of conjunction, and the minutes of parallax from the moon’s position and anomaly at the time of conjunction. If the distance of the degree of conjunction from the ascendant is greater than ninety degrees, the moon is in the western quarter. Add the hours of the first parallax to the hours of conjunction, and the minutes of parallax to the moon’s position and anomaly. Use the hours of conjunction after addition or subtraction to find the ascendant a second time, and work out the moon’s parallax in longitude a second time as well, in the same way, from the moon’s second position and its anomaly. Divide what you get for this second parallax by the gain of the moon on the sun in that hour. The hour or part of an hour you get gives the hours of the second parallax. Subtract them from the hours of true conjunction if the moon’s distance \Ar{158}from this second ascendant is less than ninety degrees, and subtract the minutes of the second parallax from the moon’s position and anomaly. If the moon’s distance from this second ascendant is greater than 90°, add the hours of the second parallax to the hours of true conjunction and the minutes of the second parallax to the moon’s position and anomaly. By the moon’s position and anomaly I mean only its position at the time of true conjunction, so discard what you recorded from the first parallax.\footnote{The parallax in longitude is found as in chapter 39. Between the ascendant and the point 90 degrees from it the parallax increases the longitude of the moon, so that the apparent conjunction comes before the true one; beyond that point it comes after.}

Once you have the hours of the second conjunction—I mean these last hours—use them to find the ascendant and the middle of the sky as usual. From that, and from the moon’s position and anomaly, work out the parallax in longitude a third time in exactly the same way. If this third parallax is exactly equal to the second, the hours you got by applying the hours of the second parallax to the hours of conjunction are the hours of the middle of the eclipse. That is because the parallax in longitude comes to the same number of minutes as there are between the sun and moon at that time, no more and no less. If the third parallax is greater than the second, the parallax at that time is greater than the minutes between the sun and moon by the excess of the third parallax over the second. If the third parallax is less than the second, you know that the parallax at that time is less than the minutes between the sun and moon by as much as the third parallax falls short of the second. So you must find the time at which the distance between the sun and moon is to equal the moon’s parallax in longitude, for that time is to be the middle of the visible eclipse. To pick it out and find it, proceed as I describe.\footnote{Nallino prints the two sentences on the third parallax being more or less than the second in italics, and Schiaparelli calls them false: that the difference of the two parallaxes and the difference of the visible longitudes agree when both are nothing does not make them agree when they are something (Nallino's commentary). The sentences are correct. The hours of the second parallax are the second parallax divided by the gain of the moon, so at the new time the true moon is exactly the second parallax away from the sun; the parallax at that time is the third, and it exceeds the minutes between the sun and the moon by the excess of the third over the second, the gain being taken as uniform over those hours. Schiaparelli's objection therefore fails, and with it his claim that al-Battānī divides the wrong quantity by the corrected motion below. In a numerical test with a smoothly changing parallax, the rules bring the time within about a second of the apparent conjunction, where the second parallax alone leaves an error of minutes.}

Look to see whether the parallax is greater than the second parallax. If it is, subtract from the hours you got an amount that does not take you past a whole-hour boundary. To do this, see whether the hours you got and used to find the third parallax include a fraction. If it is greater than a sixth of an hour, subtract a sixth of an hour. If it is less than a sixth of an hour, subtract an eighth or a tenth of an hour, whichever you can without having to break up one of the whole hours. Use this subtraction when the moon’s distance from the ascendant is then less than ninety degrees. If the moon’s distance from the ascendant is greater than ninety degrees, add instead of subtracting, on the same condition: do not add enough to make up a whole hour. That is, if the fraction is less than a half and a third, add a sixth of an hour to it, and if \Ar{159}it is greater than a half and a third, add an eighth of an hour without making up a whole hour. I told you to do this only so that you can find it from the tables of Theon drawn up for the climes, without the change in parallax extending beyond that hour. But if you work it out by arcs and angles, use only a sixth of an hour for the addition or subtraction. Then find the parallax in longitude from the hours you get after adding or subtracting the sixth. For the parallax you get at whichever of the two times you use, see by how much it exceeds the third parallax. Multiply that by six if you worked it out by angles, and likewise by the tables of Theon if you added or subtracted a sixth of an hour. If you used an eighth of an hour, multiply it by eight, and likewise if you used a tenth of an hour, multiply it by ten, so that the change in parallax you get is for one equal hour. When you have done that, subtract it from the gain of the moon on the sun in that hour. What is left is the corrected motion. Divide the excess of the third parallax over the second by it. What you get is part of an hour. Add it to the hours of the parallax found from the moon’s gain, and the sum is the corrected hours of the second parallax. Keep them.\footnote{Theon's tables give the parallax for whole hours from noon in each clime; with them a fraction below a sixth is taken off, an eighth or a tenth, so that the second time falls on a whole hour of the table (Schiaparelli, in Nallino's commentary). Over so short a time the change of the parallax can be taken as uniform; the corrected motion, the gain less the change of the parallax in an hour, is the gain of the visible moon on the sun (Schiaparelli).}

If the third parallax is less than the second, do the reverse of what you did before. Add a sixth of an hour to the hours you got if the moon’s distance from the ascendant is less than ninety degrees, and subtract a sixth of an hour if the moon’s distance from the ascendant is greater than ninety degrees. Use the hours you get to work out the parallax in longitude in that way for whichever of the two times you arrive at. Then see how far it falls short of the third parallax and multiply that by six. If you used less than a sixth, such as an eighth or a tenth, make your multiplier match, so that the result is for a full hour. Add what you get from the multiplication to the gain of the moon on the sun at that time. The sum is the corrected motion. Divide the amount by which the third parallax falls short of the second by it. What you get is part of an hour. Subtract it from the hours of the second parallax. This rarely happens unless the moon is near the horizon, and the difference between the two parallaxes is then small. What is left is the corrected hours of the second parallax.

When you know the corrected hours of the second parallax, multiply them by the varying hourly motion of the moon and by the varying hourly motion of the sun, and find how much you get for each. If the moon’s distance from the ascendant is less than ninety degrees, subtract the corrected hours \Ar{160}of the second parallax from the hours of true conjunction. Subtract what you got for the moon’s motion from the moon’s position at the time of true conjunction, from the moon’s anomaly, and from the motion in latitude as well. Also subtract from the motion in latitude the motion of the northern node during the corrected hours of the second parallax, and subtract what you got for the sun from the sun’s position. The position of the sun and moon is, of course, the position of conjunction. If the moon’s distance from the ascendant is greater than ninety degrees, use addition instead of subtraction in everything I set out for you. The hours of true conjunction after addition or subtraction are the hours of the middle of the visible eclipse, and you have the positions of the sun and moon, the moon’s anomaly, and the motion in latitude at that time. Likewise, if the third parallax is exactly equal to the second, multiply the hours of the second parallax, which by then are the corrected hours, by the hourly motions of the moon, the sun, and the northern node. Add what you get to the position of the sun and moon, the moon’s anomaly, and the motion in latitude if you added the hours to the hours of conjunction, and subtract it from these positions if you subtracted those hours from the hours of conjunction. Use the motion of the node for the motion in latitude alone and for nothing else, so that you have the true position of each. The parallax in longitude you get at that time must be equal to the distance between the sun and moon. It is also known that if the moon’s distance from the ascendant at the time of true conjunction is ninety degrees, the hours of true conjunction are the hours of the middle of the eclipse, with no difference. Likewise, the position of conjunction is both the apparent position of the moon and the position of the sun.\footnote{The motion of the node goes with the moon's in the motion in latitude, because that is counted from the northern node, which moves backwards.}

Then set up the ascendant for the middle of the eclipse, and from it and the moon’s position then find the moon’s parallax in latitude in the same way, by the procedure given above. Then find the moon’s true latitude from the motion in latitude corrected for the middle of the eclipse, in that way, either by table or by calculation. Find the direction of this true latitude and the direction of the parallax in latitude. If the moon’s true latitude and its parallax in latitude are in the same direction, add them. If they are in different directions, subtract the smaller from the larger and find the direction of what is left. What you get after adding or subtracting is the moon’s apparent latitude at the middle of the eclipse, in whichever direction it comes out. If it is greater than 0° 34′ 30″, the sun is not eclipsed; if it is less, the sun is eclipsed. Yet it may not be eclipsed until the moon’s apparent latitude reaches 0° 30′ 25″. If it is less than that, \Ar{161}there must be an eclipse. There is doubt only from 0° 34′ 30″ to 0° 30′ 25″, because of what the radii of the sun and moon can add up to at their distances from the center of the earth.\footnote{The translation reads “in latitude” with Nallino's translation, as the sense requires; the text has “in longitude” (p. 160, line 19). 0;34,30 and 0;30,25 are the greatest and the least sum of the radii of the sun and the moon, half of 0;33,40 + 0;35,20 and of 0;31,20 + 0;29,30 (Schiaparelli, in Nallino's commentary); the codex has 0;36,39 and 0;34,36.}

Once you know that the sun is eclipsed or can be eclipsed, take the moon’s anomaly at the middle of the eclipse and enter it in the two number columns of the correction tables. Find the minutes under it in the third column. Find what share of sixty those minutes are and take that share of the two and a quarter minutes by which the sun’s diameter at the moon varies between the sun’s farthest and nearest distances. Add what you get to 0° 31′ 20″, which is the sun’s diameter at its farthest distance. The result is the corrected diameter of the sun. [If you wish to find that by calculation, you should use the moon’s latitude to correct the arcs from the zenith to the moon’s degree, and the angles as well, in that same way, for that makes the calculation more accurate.] Once you know the sun’s diameter by whichever of the two methods you choose, find the moon’s diameter by the method set out for the eclipse of the moon. Then add the corrected diameter of the sun and the corrected diameter of the moon, and take half the sum. What you get is half the two diameters. Keep it. If the moon’s apparent latitude is equal to half the two diameters or greater, the sun is not eclipsed; if it is less than half the two diameters, the sun is eclipsed. Once you know that the sun must be eclipsed, subtract the moon’s apparent latitude from half the two diameters. What is left is the amount of the sun’s diameter that is eclipsed. Multiply it by 12 and divide the result by the corrected diameter of the sun. What you get is the digits of the eclipse, the amount of the sun that is eclipsed on the scale on which its whole diameter is 12 parts, called digits.\footnote{The translation follows Nallino's emendanda (Part II, p. XXXI), with Plato of Tivoli, in reading “\AR{القمر}”, “the moon”, for “\AR{الشمس}”, “the sun” (p. 161, line 3). The diameter of the sun varies from 0;31,20 to 0;33,40 (chapter 30), by 2⅓ minutes; “a quarter” is perhaps an error of the archetype for “a third” (Nallino). The bracketed passage, which Nallino prints in brackets, has nothing to do with the diameter of the sun; Schiaparelli takes it for an unskilled substitute for a lost rule, perhaps one finding the diameter of the sun from its hourly motion, since al-Battānī makes the two proportional in chapter 30 (Nallino's commentary).}\NoteComma \footnote{The text has the moon’s anomaly, but the variation found here is the one between the sun’s farthest and nearest distances, and that depends on the sun’s anomaly.}

Then multiply the moon’s apparent latitude by itself and subtract the result from half the two diameters, also multiplied by itself. Take the square root of what is left. What you get is the plain minutes of the fall. Divide them by the moon’s gain in an hour, and what you get is the hours of the fall. Subtract them from the hours of the middle of the eclipse. What is left is the hours of the plain beginning of the eclipse. Add them also to the hours of the plain middle of the eclipse, and what you reach is the hours of the plain completion of clearing. Then find the motion of the sun and moon during the hours of the fall by multiplying the hours of the fall by the hourly motion of the sun and of the moon, as usual. Keep what you get for each. Then subtract what you got for the sun from the sun’s true position at the middle of the eclipse, and what you got for the moon from the moon’s true position at the middle of the eclipse, from the moon’s anomaly, and from the motion in latitude. Add those amounts also to these same positions at the middle of the \Ar{162}eclipse. For the motion in latitude alone, add and subtract the motion of the node during the hours of the fall as well. The positions after subtraction are their positions for the plain beginning, and the positions after addition are their positions at the plain clearing. Then find the moon’s true latitude at each of the two times from the motion in latitude then, and find the direction of the latitude. Then set up the ascendant for each of the two times and find the moon’s parallax then in longitude and latitude in those very same ways, so that you get the correct apparent position of the moon in longitude and latitude, as usual. Then multiply the moon’s apparent latitude at each of the two times by itself, subtract that from half the two diameters multiplied by itself, and take the square root of what is left. This gives the minutes of the fall for each of the two times. Record the minutes of the fall for each time separately, with its direction, and find the excess between the sun and moon from the apparent position of the moon and the true position of the sun at each of the two times.

If the minutes of the fall you get for the time of the plain beginning are equal to the minutes between the sun and moon at that time, the time of the plain beginning is the time of the actual visible beginning. If the minutes of the fall for the plain clearing are also equal to the minutes between the sun and moon at that time, the same holds for it, with no difference. If they differ at one of the two times or at both, the time of the actual visible beginning is not the same as the time of the plain beginning, and the time of clearing is just the same in this respect. This happens only because of the moon’s parallax in longitude and how it changes at those times. To correct the calculation, do as I describe. Look at the plain beginning and plain clearing that you found above, at the moon’s positions at those times corrected by its parallax in longitude, which are its apparent positions, and at the moon’s parallax in longitude that you got at those two times. Record all of it just as it stands.

After that, look at the time of the plain beginning. If the minutes between the sun and moon then are fewer than the minutes of the fall for the plain beginning, you know that the moon began to cover the sun before the time of the plain beginning. Subtract a sixth of an hour from the hours of the plain beginning, then set up the ascendant and work out the moon’s parallax in longitude in the same way. If this parallax is greater than the parallax at the plain beginning, take the excess and multiply it by six to make it for a whole hour, then subtract it from the moon’s gain. If it is less \Ar{163}than that parallax, multiply the amount by which it falls short by six and add it to the moon’s gain. The gain of the moon you get is the corrected motion. Divide the excess between the minutes separating the sun and moon at the time of the plain beginning and the minutes of its fall by this corrected motion. What you get is part of an hour. Subtract it from the hours of the plain beginning. If the minutes between the sun and moon are more than the minutes of the fall, the moon has not reached the position where it can cover any of the sun. Add a sixth of an hour to the hours of the plain beginning, then find the moon’s parallax in longitude by that procedure. If this parallax is greater than the parallax at the plain beginning, take the excess, multiply it by six, and add it to the moon’s gain. If it is less, multiply the amount by which it falls short by six and subtract the result from the moon’s gain. The moon’s gain after that is the corrected motion. Divide the excess between the minutes separating the sun and moon and the minutes of the fall by this corrected motion. What you get is part of an hour. Add it to the hours of the plain beginning. The hours you reach after addition or subtraction are the hours of the visible beginning.

As for the time of the plain clearing, if the minutes between the sun and moon then are more than the minutes of its fall, you know that the moon has passed the position where it covers the sun. Subtract a sixth of an hour from the hours of the plain clearing, then find the moon’s parallax in longitude by that procedure. If this parallax is greater than the parallax at the time of the plain clearing, take the excess, multiply it by six, and add it to the moon’s gain. If it is less, take the amount by which it falls short, multiply it by six, and subtract it from the moon’s gain. What you get after that is the corrected motion. Divide the excess between the minutes separating the sun and moon and the minutes of the fall for the plain clearing by this corrected motion. What you get is part of an hour. Subtract it from the hours of the plain clearing. If the minutes between the sun and moon then are fewer than the minutes of the fall, you know that the moon has not reached the position where it parts from the sun and can no longer cover it. Then add a sixth of an hour to the hours of the plain clearing and use that to find the moon’s parallax in longitude by the procedure given above. If this parallax is greater than the parallax at the plain clearing, take the excess, multiply it by six, and subtract it from the moon’s gain. If it is less, take the amount by which it falls short, multiply it by six, and add it to the moon’s gain. What you get after addition or subtraction is the corrected motion. Divide the excess between the minutes separating the sun and moon and the minutes of the fall by this corrected motion. What you get is part of an hour. Add it to the hours of the plain clearing. The hours you reach after \Ar{164}addition or subtraction are the hours of the actual visible clearing.

Once you know these two visible times, I mean the time of beginning and the time of clearing, multiply the part of an hour you got for the corrected time of the beginning by the moon’s varying hourly motion. Add what you get to the moon’s position at the time of the plain beginning if the time of the visible beginning is later than the plain time, and subtract it if it is earlier. Do the same for the motion in latitude. Likewise, multiply the part of an hour you got for the clearing by the moon’s motion, and add it to the moon’s position and to the motion in latitude at the time of the plain clearing if the time of the visible clearing is later than the time of the plain clearing, and subtract it from them if it is earlier. What the moon’s position and motion in latitude come to after addition or subtraction at each of the two times gives its position then. Set up the ascendant and find the moon’s parallax in latitude then in that way. Find also the moon’s latitude at each of the two times and its direction, so that you know the moon’s apparent latitude at each of the two times by that procedure. Keep it.

If you want to correct the digits of the eclipse, so that you know how much of the circle of the sun is visibly eclipsed when its whole area is 12, the way to do it is always to make the sun’s diameter twelve digits, whether its diameter is small or large. Multiply it by three parts and eight and a half minutes. What you get is the circumference of the circle of the sun, which is 37 digits and 42 minutes of a digit. Take half these digits, which is 18;51, and multiply it by the digits of the sun’s radius, which is six. The area of the circle of the sun comes to 113;6. Then take the moon’s corrected radius, multiply it by six, and divide it by the sun’s corrected radius. What you get is the digits of the moon’s radius. Keep them. Then double them, and what you get is the digits of the whole diameter of the moon. Multiply them by three parts and eight and a half minutes. What you get is the circumference of the circle of the moon. Keep it. Then add to the digits of the moon’s radius the six digits that are the sun’s radius. Subtract the digits of the eclipse from the result, and what is left is the distance between the centers. Double it, and what you get is twice the distance between the centers. Then subtract the digits of the eclipse from twelve, multiply what is left by the digits of the eclipse, and divide the result by twice the distance between the centers. What you get is the sagitta of the circle of the moon. Subtract it from the digits of the eclipse, and what is left is the sagitta of the circle of the sun. Subtract it from twelve and multiply what is left by the sagitta of the circle of the sun. Take the square root of the result. What you get is half the common chord. Keep it.\footnote{12 × 3;8,30 = 37;42, its half 18;51, and 18;51 × 6 = 113;6. The rules are those of chapter 43, with the sun as the eclipsed circle.}

Then look: if \Ar{165}the digits of the eclipse are fewer than six, subtract them from six; if they are more than six, take their excess over six. Add what you get by subtraction to the sagitta of the circle of the moon, and subtract what you get as an excess from the sagitta of the circle of the moon. Multiply what the sagitta of the circle of the moon then comes to by half the common chord. What you get is the area of the triangle of the sun. Keep it. Then multiply half the common chord by ten to put it in its proper proportion to the radius. Find the arc for the result in the tables of halved chords, multiply what you get by a quarter of the circumference of the circle of the sun, which is 9;25,30, and divide the result by ninety. What you get is the arc of the sun. Multiply it by six digits, and what you get is the area of the arc of the sun. Keep it. Then take the sagitta of the circle of the moon that you got after adding the shortfall of the digits of the eclipse from six or subtracting their excess over six, and subtract it from the distance between the centers that you kept. Multiply what is left by half the common chord. What you get is the area of the triangle of the moon. Keep it. Then multiply half the common chord by six and divide it by the digits of the moon’s radius. Multiply what you get by ten parts and find the arc for the result. Multiply the arc you get by a quarter of the circumference of the circle of the moon and divide it by ninety. What you get is the arc of the moon. Multiply it by the digits of the moon’s [radius], and what you get is the area of the arc of the moon. Add it to the area of the arc of the sun, then subtract from their sum the area of the triangle of the sun and the area of the triangle of the moon together. What is left is the area of the part of the circle of the sun that is eclipsed. Multiply it by twelve and divide it by 113;6, which has been shown to be the area of the surface of the circle of the sun. What you get is how much of the circle of the sun is eclipsed on the scale on which its whole area is 12.\footnote{The radius of the sun, 6 digits, times ten is the radius 60 of the table of the halved chords (Nallino); the codex has six. The text has “the diameter of the moon” for the area of its arc; Nallino translates “radius”, as the rule requires. As in chapter 43, the rule is exact while the common chord lies between the two centers. In a deeper eclipse the chord passes the center of the sun, which happens when the excess of the digits over six is greater than the sagitta of the circle of the moon, or, when the moon is the smaller, its own center; one of the two segments is then more than half its circle, the table of the halved chords gives only the smaller arc, and the rule gives too little.}

If you want to find the directions of the darkening of the eclipse and of clearing on the horizon circle, look to see whether the apparent center of the moon happens to be on the belt of the signs at any of the times of the eclipse. If it is, the beginning of the eclipse is from the direction of the azimuth of the degree of the ecliptic then setting, and at the completion of clearing, if that is when it happens, it is from the direction of the azimuth of the ascendant at that time. As for the middle of the eclipse, it has no direction if the darkening takes in the whole circle of the sun. If the apparent center of the moon is off the belt of the signs, take the moon’s apparent latitude at each of the two times, I mean the time of the visible beginning and the time of the visible clearing, the latitude I told you to calculate, find, and keep. Multiply it by sixty and divide it by half the two diameters together. What you get is in degrees. Find the corresponding arc in the table \Ar{166}of sines. The arc you get is the amount of the deviation of the darkening or of the clearing at each of the two times. For the beginning of the eclipse, lay off the deviation of the darkening on the horizon circle from the mark for the azimuth of the degree then setting, toward the moon’s apparent latitude at that time. For the completion of clearing, lay off the arc you get from the mark for the azimuth of the degree then rising, toward the moon’s apparent latitude at the time of clearing. As for the middle of the eclipse, the direction of the darkening then is at a right angle to the ecliptic. Its azimuth on the horizon circle is marked by the arc that passes through the poles of the ecliptic and through the center of the moon and meets the horizon, according to the distance of the sun and moon from the equator.\footnote{The moon passes the sun from west to east, so that the eclipse begins on the western side of the sun and ends on its eastern side.}

If you want to find the direction of the darkening at the middle of the eclipse, find the angle of longitude then in the way you work it out when finding the moon’s parallax. Then lay it off on the horizon circle from the mark for the azimuth of the ascendant or descendant at the middle of the eclipse, according to the eclipse’s position relative to the two horizons, toward the moon’s latitude. Wherever it ends on the horizon circle, the darkening at the middle of the eclipse inclines toward the azimuth of that part of the horizon. I mean that if the sun is toward the west, you count from the direction of the azimuth of the setting degree; if it is toward the east, from the direction of the azimuth of the rising degree.

If you want to find the eclipse of the sun approximately by the tables, then once you know that the sun is eclipsed or can be eclipsed, take the distance of the true equal hours of conjunction from noon in the locality you want. Find this by converting the hours of conjunction to the hours of that locality. Then, if the conjunction is before noon, subtract the hours from twenty-four hours; if it is after noon up to sunset, take the hours just as they are. What you get either way is the distance of the hours of conjunction from the meridian line. Use these hours to find the moon’s parallax in longitude from the tables set out for the moon’s parallax in the climes, so as to find the parallax for the degree the moon is in, corrected by the fourth column of the correction tables, by that procedure. Once you know that, divide it by the moon’s motion in an hour. What you get is the hours of the first parallax. If the moon’s distance from the ascendant is less than ninety degrees, subtract the hours of the first parallax from the hours of true conjunction; if the distance is greater than 90°, add them to the hours of conjunction. Then take the distance of these hours from noon a second time, and use it to find the parallax in longitude of the moon’s degree, corrected by the fourth column \Ar{167}of the correction tables in that same way. What you get is the second parallax. Divide it by the moon’s gain, and what you get is the hours of the second parallax. If the distance of the conjunction, I mean the moon’s degree, from the ascendant is less than ninety degrees, subtract them from the hours of true conjunction; if it is greater than ninety degrees, add them to the hours of true conjunction. Take the distance of these hours from noon a third time as well, and use it to find the corrected parallax in longitude of the moon’s degree a third time. If it is equal to the second parallax, the hours you got by adding the hours of the second parallax to the hours of true conjunction or subtracting them from those hours are the hours of the middle of the eclipse.\footnote{With the parallax corrected by the fourth column “and the fifth” must be added, here and below, as the rules of chapter 39 show; the words seem to have dropped out already in the archetype, since Plato of Tivoli also lacks them (Nallino). The tables of the parallax in the climes are Theon's.}

If the third parallax exceeds the second, find by how much. Then add a sixth of an hour to the hours of distance of the conjunction from noon that you got with the second parallax, and use that to find the corrected parallax in longitude of the moon’s degree in the same way. Take its excess over the second parallax, multiply it by six, and subtract it from the moon’s gain in an hour. What is left is the corrected motion. Divide by it the excess of the third parallax over the second that I told you to keep. What you get is part of an hour. Add it to the hours of the second parallax, and what you reach is the exact hours. If the third parallax is less than the second, take the amount by which it falls short and multiply it by six. Add what you get to the moon’s gain, and the sum is the corrected motion. Divide the shortfall of the third parallax from the second by it. What you get is part of an hour. Subtract it from the hours of the second parallax. What the hours of the second parallax come to after that is the exact hours.\footnote{Here the new parallax is compared with the second, where the rule at the beginning of the chapter compares it with the third, the parallax of the time from which the sixth of an hour is counted. On the excess of the third parallax over the second, see the note on the third parallax above.}\NoteComma \footnote{The text leaves out a step here. The rule at the beginning of the chapter first finds the parallax again for a time a sixth of an hour away, and it is the change over that sixth of an hour that is multiplied by six.}

Once you know the exact hours of the parallax, whichever way you found them, multiply them by the varying motions of the moon and of the sun in that hour, and keep what you get for each. If the moon’s distance from the ascendant at that time is less than ninety degrees, subtract the exact hours of the second parallax from the hours of true conjunction and the sun’s motion in that interval from the position of conjunction. Likewise, subtract the moon’s motion from the position of conjunction, from the moon’s anomaly, and from the motion in latitude. Subtract also from the motion in latitude the motion of the node during the hours of the second parallax. If the moon’s distance from the ascendant is greater than ninety degrees, add instead of subtracting in all of this. The hours of true conjunction after the addition or subtraction are the hours of the middle of the eclipse. Likewise, you have the position of the sun and moon, the motion in latitude, and the moon’s anomaly corrected for the middle of the eclipse. Then find the moon’s latitude and its direction from the motion in latitude at the middle of the eclipse, and keep what you find.

Then take the distance of the hours of the middle of the eclipse from noon. Use it to find the moon’s parallax in latitude by that procedure, after you \Ar{168}correct it by the fourth column of the correction tables, and find the direction of the parallax. If the moon’s latitude and its parallax in latitude are in the same direction, add them together. If they differ, subtract the smaller from the larger and find what is left and its direction. What you get after addition or subtraction is the moon’s apparent latitude at the middle of the eclipse. Look for the same value in the column of the moon’s latitude set out in the two tables for the eclipse of the sun. If you find it in the second table, for the smaller distance, and do not find it in the larger table, take the digits and minutes of the fall under it in the smaller table. Then enter the moon’s anomaly in the correction tables and take the proportional minutes entered under it in the third column. Find what share of sixty they are, and take that same share of those digits and minutes of the fall. The digits you get give the amount of the sun’s diameter that is eclipsed, and the minutes of the fall are the measure of the eclipse in its duration from its beginning to its middle. If the moon’s latitude falls in both tables, take the digits and minutes of the fall under it in the first, larger table and in the second, smaller one. Then find the excess between the two tables in the digits and in the minutes of the fall. Of each excess take the share given out of sixty by the minutes in the third column opposite the moon’s anomaly in the correction tables. Add the digits you get to the digits you got from the first table, for the larger distance, and likewise add what you get for the fall to the minutes of the fall from the larger table. The two results give the digits of the eclipse and the minutes of the fall. It is known that if you do not find the moon’s latitude in either table, the sun is not eclipsed.

Then take the minutes of the fall and divide them by the moon’s gain. What you get is the hours of the fall. Subtract them from the hours of the middle of the eclipse, and what is left is the hours of the plain beginning. Add them to the hours of the middle of the eclipse, and what you reach is the hours of the plain clearing.

If you wish, follow what I set out at the beginning of the chapter to correct the time of the visible beginning or the time of the visible clearing, setting it out clearly in that way. If you wish to find it approximately, enter the hours of distance from noon for each of these three times in the tables of parallax set out for the climes. Take what is under each time in the table of parallax in longitude alone, in the moon’s sign and in the sign that follows it, in that same way, so as to find the parallax in longitude of the moon’s degree without correcting it \Ar{169}by the fourth column of the correction tables, to make the calculation easier. Then find the excess between the parallax at the middle time and that at each of the other two times. Divide each excess by the moon’s gain, and what you get is part of an hour. Set down the hours of the fall that you found in two places. Add one of the two quotients you got from the parallax to one place and the other quotient to the other place. Then see which of the two sums of the hours of the fall and what you added to them is larger. Subtract it from the hours of the middle of the eclipse if the eclipse inclines west of the middle of the sky between the ascendant and the descendant, that is, if the distance of the middle of the eclipse from the ascendant is greater than ninety degrees, and add the smaller amount to the hours of the middle of the eclipse. If the eclipse is toward the east, that is, if the distance of the middle of the eclipse from the ascendant is less than ninety degrees, subtract the smaller of the two amounts from the hours of the middle of the eclipse and add the larger amount to the hours of the middle of the eclipse. The reason is that the longer of the two times always falls near the middle of the sphere, which is midway between the ascendant and the descendant. Whichever of the two times inclines toward the middle of the sphere is the longer. Note what the hours of the middle of the eclipse come to after addition or subtraction. The hours after subtraction are the hours of the beginning of the eclipse, and the hours after addition are the hours of the completion of clearing.\footnote{Near the point 90 degrees from the ascendant the parallax in longitude changes fastest and slows the visible moon most, so that the half of the eclipse nearer that point is the longer.}

If you want to correct the digits of the eclipse by the table, enter these dig[its] you get in the number columns in the tables of eclipse magnitudes, and take the entry below them in the second column, headed “Magnitudes of the Eclipse of the sun.” What you get is the magnitude of the eclipse as seen. Likewise, if you want to know the directions of the darkening on the circle of the eclipse, enter the digits of the eclipse that are eclipsed along the sun’s diameter—the digits that come out of the table before you correct them—in the table of deviations of the darkenings. Take the corresponding entry in the second column, headed “Start of the Eclipse of the sun and End of Its Clearing.” What you get is the degrees of deviation. Keep them, then find the azimuths of the rising and setting degrees at the times of the start and the clearing, following the stated procedure, from the circles drawn for the climes, as I explained in the chapter on the eclipse of the moon. Lay off those very degrees of deviation from the point marking the azimuth of the rising degree for complete clearing, toward the moon’s latitude, and from the point marking the azimuth of the setting degree for the start of the eclipse, toward the moon’s latitude. Where you come to on the horizon circle, there are the azimuths of the darkening and the clearing on the horizon circle.\footnote{Part of the word “digits” is supplied by Nallino.}

If you want to \Ar{170}draw the eclipse of the sun the way you drew the eclipse of the moon, take from the graduated line a length equal to half the two diameters and draw a circle with it. Divide it into quarters with two lines that cross at the center at right angles. Then take from the line again a length equal to the sun’s radius, and draw a second circle with it about that first center. It falls inside the circle of half the two diameters. Mark the directions of the horizons at the ends of the lines on the larger circle. Then take from the line again, with the compasses, a length equal to the moon’s apparent latitude at the start of the eclipse. Put one point of the compasses at the center of the two circles, swing the other point in the direction of the moon’s apparent latitude, and make a mark where it falls on the line, for the start of the eclipse. Then take lengths equal to its latitude at mid-eclipse and its latitude at complete clearing, and do the same until you have made all three marks. From the latitude mark for the start of the eclipse draw a line westward parallel to the diameter, and from the mark for complete clearing draw a line eastward, also parallel to the diameter. Put two marks at the ends of the lines on the circumference of the larger circle. Then take from the graduated line again a length equal to the moon’s radius, and draw a circle with it about the mark for the moon’s latitude at mid-eclipse. The part of the circle of the sun that falls inside this circle is what is eclipsed of the sun. Draw another circle about the mark that fell on the western part of the circumference. It touches the circle of the sun and is the circle for the start of the eclipse. In the same way draw a third circle about the eastern mark on the circumference of the circle. This is the circle for complete clearing.\footnote{The translation reads “\AR{يتقاطعان}”, “intersect”, for “\AR{بتقاطعان}” (p. 170, line 2), a misprint that the corrigenda do not list.}

As an example, we draw the circle ABGD of half the two diameters about center H. Let mark A be the west point, mark B the south point, mark G the east point, and mark D the north point. We draw the diameters AG and BD, and about center H we draw the circle of the sun, marked ZKḌL. We suppose the moon’s apparent latitude is toward the north. We put point ʿ at the mark for its latitude at the start of the eclipse, mark Ḥ at its latitude at mid-eclipse, and mark M at its latitude at complete clearing. We draw line MS and line ʿQ parallel to diameter AG. About mark Q we draw a circle for the moon at the start of the eclipse; it touches the circle of the sun at point Ṭ. We also draw another circle about mark S for complete clearing; it touches the circle of the sun at mark N. Likewise, we draw another circle about mark Ḥ for mid-eclipse, and the segment KḌL of the circle of the sun falls inside it. We draw the lines HQ and HS for the azimuths of darkening and clearing. It is clear, then, that the eclipse starts at point Ṭ, whose azimuth on the horizon circle is AQ.\footnote{Nallino corrects the codex, which has M for ʿ and ʿ for M, and BKḌ for KḌL.}
\par\begin{center}\Ar{171}\begin{tikzpicture}\draw[line width=1.22pt] (124.26pt,120.70pt) circle[radius=106.33pt];
\draw[line width=1.25pt] (124.13pt,120.67pt) circle[radius=67.21pt];
\draw[line width=1.29pt] (228.82pt,101.25pt) circle[radius=39.31pt];
\draw[line width=1.15pt] (46.85pt,47.86pt) circle[radius=39.26pt];
\draw[line width=1.21pt] (124.25pt,76.10pt) circle[radius=39.24pt];
\draw[line width=1.20pt] (123.64pt,227.03pt) -- (124.28pt,14.37pt);
\draw[line width=1.20pt] (17.93pt,120.04pt) -- (230.59pt,121.27pt);
\draw[line width=1.15pt] (123.96pt,120.87pt) -- (229.44pt,101.47pt);
\draw[line width=1.07pt] (123.96pt,120.79pt) -- (46.59pt,47.81pt);
\draw[line width=1.08pt] (124.02pt,101.09pt) -- (229.45pt,101.66pt);
\draw[line width=1.08pt] (46.75pt,47.96pt) -- (124.18pt,48.74pt);
\fill (123.84pt,76.65pt) circle[radius=1.75pt];
\node[inner sep=0pt] at (123.24pt,241.20pt) {\scriptsize South};
\node[inner sep=0pt] at (132.06pt,218.16pt) {\normalsize B};
\node[inner sep=0pt] at (128.64pt,180.12pt) {\normalsize Z};
\node[inner sep=0pt] at (226.14pt,128.82pt) {\normalsize A};
\node[inner sep=0pt] at (25.62pt,128.10pt) {\normalsize G};
\node[inner sep=0pt] at (128.88pt,124.80pt) {\normalsize H};
\node[inner sep=0pt] at (244.74pt,122.58pt) {\scriptsize West};
\node[inner sep=0pt] at (0.00pt,120.84pt) {\scriptsize East};
\node[inner sep=0pt] at (185.76pt,115.50pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (233.64pt,97.32pt) {\normalsize Q};
\node[inner sep=0pt] at (131.28pt,92.22pt) {\LARGE ʿ};
\node[inner sep=0pt] at (131.82pt,75.36pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (66.96pt,75.42pt) {\normalsize N};
\node[inner sep=0pt] at (93.72pt,71.10pt) {\normalsize K};
\node[inner sep=0pt] at (132.72pt,61.26pt) {\normalsize Ḍ};
\node[inner sep=0pt] at (164.58pt,58.80pt) {\normalsize L};
\node[inner sep=0pt] at (129.54pt,46.62pt) {\normalsize M};
\node[inner sep=0pt] at (37.98pt,45.96pt) {\normalsize S};
\node[inner sep=0pt] at (129.42pt,19.62pt) {\normalsize D};
\node[inner sep=0pt] at (124.26pt,0.00pt) {\scriptsize North};\end{tikzpicture}\end{center}

\ArRep{171}Likewise, the clearing is complete at point N, whose azimuth on the horizon circle is the arc SG. It is known that point A is the azimuth of the setting degree and mark G is the mark for the azimuth of the rising degree. Likewise, the azimuth at mid-eclipse is at a right angle, where line HD and the horizon circle cross, according to its distance from the middle of the sphere and its nearness to the horizon, as we showed for the moon and the sun. What is covered here is enough, and that is what we wanted to show, inshallah.
\UnitHead{Chapter 45}{45}{On finding the positions of the wandering stars in the ecliptic by the eras of the Arabs and the Romans}{\ArRep{171}}{Chapter 45. On finding the positions of the wandering stars in the ecliptic by the eras of the Arabs and the Romans}

He said: If you want to know the position of any of the wandering stars, find the mean of the star on the day you want and at the given hour, in the hours of al-Raqqa, by whichever of the two eras you choose, as I described for finding the mean of the sun. Find the mean of the sun too, for the same time for which you find the mean of the star. If you are calculating for Saturn, Jupiter, or Mars, subtract the mean of whichever one you calculated for from the mean of the sun. What is left is the star’s anomaly. If you are calculating for Venus or Mercury, what comes out of the table is the star’s anomaly, and the mean of the sun \Ar{172}is what is used in place of their two means, since it is what drives their positions.\footnote{The mean positions are found as in chapter 33.}

Once you know the mean of the star and its anomaly, subtract the star’s farthest distance from the mean of the star. What is left is the center. Look for that number in the two number columns in the tables of the star’s equation, and take the corresponding entry in the third column, headed “Equation of the Anomaly and the Center.” Set it down under both the anomaly and the center. If the center is less than 180°, subtract the equation from the center and add it to the anomaly. If the center is greater than 180°, add the equation to the center and subtract it from the anomaly. What each comes to after the addition or subtraction is the corrected center and the corrected anomaly. Enter the corrected center in the two number columns and take the corresponding minutes of the difference of the two distances, given in the fourth column. Find whether they are to be added or subtracted. You can tell from the sign at the head of the line or from whether the entry increases or decreases as the numbers increase in order, except for Mercury, for which you can tell the increase or decrease only from the sign. For owing to the speed of its motion in its epicycle, it comes on the side of its nearest distance twice in a revolution of the signs. If these minutes are to be subtracted, enter the star’s corrected anomaly in the two number columns in the tables of the star’s equation, and take the corresponding entry in the fifth column, headed “Farthest Distance,” and also in the sixth column, headed “Middle Distance.” If the minutes are to be added, take the entries corresponding to the corrected anomaly in the sixth column and in the seventh column, headed “Nearest Distance.” Multiply what you get from the fifth column by the minutes you got from the fourth column and divide it by sixty. Subtract what comes out from what you set down from the sixth column. Multiply what you get from the seventh column by the minutes from the fourth column and divide it by sixty. Add what comes out to what you set down from the sixth column. What the sixth column gives after the addition or subtraction, subtract from the center as corrected by the third column if the number for the corrected anomaly is greater than 180°, and add it to the center if the corrected anomaly is less than 180°. What the center comes to after the addition or subtraction is the position of the star from the point of its farthest distance. Add to it the star’s farthest distance, which you subtracted from its mean at the start. What it comes to is the computed position of the star. Count it off from the beginning of Aries, thirty to each sign, as set out. Where you come to, there is the star’s position in the ecliptic.\footnote{The rules are Ptolemy's. The columns are counted without the two columns of numbers. In Ptolemy's model it is the moving center of Mercury's eccentric that brings the center of its epicycle twice in a revolution to a nearest distance (\emph{Almagest} IX 8, cited by Nallino).}

If there are minutes with the center or the anomaly, take for them their share of the difference between one equation and the next, following the procedure I showed you at the beginning of the book for the equation of the sun and the moon.

The farthest distances of the stars from the earth in their epicycles in the year one thousand one hundred and ninety-one of the years of Dhū l-Qarnayn, \Ar{173}Alexander son of Philip, were: Saturn 244° 28′; Jupiter 164° 28′; Mars 126° 18′; Venus 82° 14′, and the sun the same as Venus; Mercury 201° 28′. We have gone over this again, checked it, and set it down for each one at the beginning of the tables of its equation. These distances that we have set out also move with the motion of the sphere of the fixed stars, one degree every sixty-six solar years and one degree likewise every sixty-eight lunar years. Take the amount of the motion in the years between the year mentioned and the year you want. If the year you want is after the year 1191, add the motion to these distances, and if it is before the year 1191, subtract it from these distances. Then use them as set out.\footnote{He means the farthest distances of the eccentrics: on the epicycle the farthest distance comes wherever the anomaly is nothing (Nallino). The year 1191 began on 1 September 879 (Nallino). Nallino would read 126;58 for Mars, “\AR{نح}” for “\AR{يح}”, so that the farthest distances of Saturn and Mars lie equally beyond Ptolemy's (chapter 31). One degree in 66 solar years is one in 68 lunar years (chapter 33).}
\UnitHead{Chapter 46}{46}{On finding the retrogradation of the wandering stars}{\ArRep{173}}{Chapter 46. On finding the retrogradation of the wandering stars}

He said: If you want to know whether one of the wandering stars is in retrogradation or in direct motion, enter the star’s center as corrected by the third column in the two number columns, which go by six degrees at a time, in the tables of the retrogradation of the stars. Take the corresponding entries in the table of the star you want, and set down the first station from the first column and the second station from the second column. Once you know the first and second stations, see whether the star’s corrected anomaly is less than the second station and greater than the first. If it is, the star is retrograde. If it is greater than the second station or less than the first, the star is in direct motion. If the star is retrograde and you want to know how long ago it turned retrograde, subtract the first station from the corrected anomaly and divide what is left by the star’s motion in anomaly for one day, which is 0° 57′ for Saturn, 0° 54′ for Jupiter, 0° 28′ for Mars, 0° 37′ for Venus, and 3° 6′ for Mercury. That is how many days ago it turned retrograde. If you want to know in how many days it will go direct, subtract that corrected anomaly from the second station and follow the same procedure with what is left. Likewise, if it is direct and you want to know when it will turn retrograde, subtract its corrected anomaly from the first station and use the same method on what is left.\footnote{The daily motions in anomaly are Ptolemy's, rounded to the minute (\emph{Almagest} IX 3; Nallino); the codex has 0;36 for Venus.}
\UnitHead{Chapter 47}{47}{On finding the latitudes of the five wandering stars}{\Ar{174}}{Chapter 47. On finding the latitudes of the five wandering stars}

He said: If you want to know the latitudes of the five wandering stars and their directions, and you are calculating for Saturn, Jupiter, or Mars, take the center of the one in question as corrected by the third column, adding fifty for Saturn, subtracting twenty for Jupiter, and leaving it as it is for Mars, with nothing added or subtracted. Enter it in the two number columns, which go by six degrees at a time, in the tables of latitudes of the five wandering stars. Take the corresponding minutes of the shares of the latitude for all the stars, given in the last of those columns, the ninth, and set down what you get. If the number you entered falls in the upper half, which is the half of the numbers from 0° to 90° and from 270° to 360°, enter the star’s corrected anomaly in the two number columns in those tables. Take the corresponding entry in the column for the star’s northern latitude, called the afījiyūn of the north. Take the same proportion of it as the minutes of the shares of the latitude bear to sixty. If the number falls in the lower half, which is from 90° to 180° and from 180° to 270°, take the entry corresponding to that corrected anomaly in the column for the star’s southern latitude, called the farījiyūn of the south. Take the same proportion of it as the minutes of the shares bear to sixty. What you get, whichever of the two directions you come to, is the latitude of the star in the direction in which you find it.\footnote{The rules of this chapter are Ptolemy's (\emph{Almagest} XIII 6; Nallino). Adding 50 for Saturn and subtracting 20 for Jupiter counts their centers from the northern limits of their latitudes instead of from their farthest distances. In the codex the column of the shares is the seventh; it would be the ninth in the table of the three upper planets (Nallino). \emph{Afījiyūn} and \emph{farījiyūn} are the Greek \emph{apogeion} and \emph{perigeion}, which al-Battānī took from the Arabic copies of the \emph{Almagest}: in Ptolemy's account the latitude of the three upper planets is northern while the center of the epicycle is in the half of the eccentric that holds its farthest distance, and southern in the other half (Nallino's commentary).}

If you are calculating for Venus or Mercury, enter their corrected anomaly in those tables, take the corresponding entries in the column of inclination and the column of slant, and set each down as it stands. If you are calculating for Venus, leave the entries as they stand. If you are calculating for Mercury in particular, and the center as corrected by the third column falls in the upper half just mentioned, subtract from the slant alone a tenth of it, I mean one part out of ten parts of it. If the center falls in the lower half, add to the slant alone one part out of ten parts of it. What it comes to after the addition or subtraction is Mercury’s corrected slant. Set it down in place of the one you got from the column, and discard the first. Then to the center as corrected \Ar{175}by the third column add 90° for Venus and 270° for Mercury. Enter what you have, after casting out a revolution if it is more than a revolution, in those tables, and take the corresponding entry in the ninth column, headed “Shares of the Latitude for All.” Find how much the minutes you get are of sixty, and take that proportion of the inclination you set down. What you get is the first latitude. Keep it. If the number of the corrected center with the addition for the star, the number by which you found the minutes of the ninth column, and the star’s corrected anomaly both fall in the same half, whichever half it is, upper or lower, then the latitude you set down is southern. If they differ, one falling in one half and the other in the other half, then that latitude is northern. Note it along with its direction.\footnote{The inclination and the slant are Ptolemy's \emph{enklisis} and \emph{loxōsis}, the two tilts of the epicycles of Venus and Mercury (Nallino).}

Then take the center as corrected by the third column, as it stands for Venus and with 180° added for Mercury. Enter the center you get, after casting out a revolution if it exceeds one, in those tables again. Take the corresponding minutes of the shares recorded in the ninth column and set them down in two places. Find how much the number in one place is of sixty, and take that proportion of the slant. What it comes to is the second latitude. Set it down. If the number by which you found these minutes fell in the upper half and the corrected anomaly is less than 180°, the second latitude you found is northern. If the anomaly is greater than 180°, the latitude is southern. If the number fell in the lower half and the anomaly is less than 180°, the latitude is southern, and if the anomaly is greater than 180°, it is northern. Then take from the minutes you set down in the other place a sixth of them if you are calculating for Venus, which is always northern, or half and a quarter of them if you are calculating for Mercury, which is always southern. Add together any of these three latitudes that are in the same direction. If they differ, subtract the smaller from the larger and find the direction of what is left. That is the latitude you get for the star, in the direction in which it falls.\footnote{The four sides of the second latitude are Nallino's correction; the codex has them the other way round (\emph{Almagest} XIII 6). A sixth and three quarters of the sixty minutes are 0;10 and 0;45, Ptolemy's greatest deviations of Venus to the north and of Mercury to the south. Ibn Yūnus counts an error in the side of the latitude of Mercury among al-Battānī's mistakes; Nallino finds none in the rules or the tables, which agree with Ptolemy's, and suggests that Ibn Yūnus had a faulty copy, like the codex here (Nallino's commentary).}

Know that Saturn’s maximum latitude in the north, as Ptolemy found it, is 3° 2′, and in the south 3° 5′. Jupiter’s maximum latitude in the north is 2° 4′, and in the south 2° 8′. Mars’s maximum latitude in the north is 4° 21′, and in the south 7° 7′. Venus’s maximum latitude in the north and the south is the same, 8° 56′. Mercury’s maximum latitude in the north and the south is likewise the same, 4° 18′.\footnote{Nallino restores these values from Ptolemy's tables (\emph{Almagest} XIII 5) and from Theon's canon; the codex has several of them wrong, among them 8;2 and 33;5 for Saturn and 6 for both latitudes of Mars, and writes the last two without dots.}

If you want to know whether the star is ascending or descending in the direction it is in, compute its latitude ten days later. \Ar{176}If it is in the north and you find that its latitude has increased, it is ascending; if you find it has decreased, it is descending. If its latitude is in the south and you find its latitude greater, it is descending; if you find that its latitude has decreased, it is ascending. If it is in the north and you find that it has passed into the south, you know that it was descending in the north. If it is in the south and you find that it has passed into the north, you know that it was ascending in the south.\footnote{Theon's canon has similar rules (Nallino).}

But there is another way to tell this for Saturn, Jupiter, and Mars. If the latitude of any of them is in the north and its anomaly is less than 180°, it is ascending, and if its anomaly is greater than 180°, it is descending. If its latitude is in the south and its anomaly is less than 180°, it is descending, and if its anomaly is greater than 180°, it is ascending. As for Venus and Mercury, because they move quickly around the sun, although their greatest latitude occurs at their conjunction with it, it is hard to tell their state except by the preceding method.\footnote{“Although” follows Nallino's translation; the text is faulty here (Nallino). “Around the sun” describes the apparent motion of Venus and Mercury to either side of the sun, as in the like phrases of the Greek and Latin writers (Nallino's commentary, after Schiaparelli). Their greatest latitudes come at their conjunctions below the sun (Schiaparelli, in Nallino's note).}
\UnitHead{Chapter 48}{48}{On finding the rising and setting of the five wandering stars, that is, their appearance and disappearance}{\ArRep{176}}{Chapter 48. On finding the rising and setting of the five wandering stars, that is, their appearance and disappearance}

He said: If you want to know how the stars come out in the east and go down in the west, that is, how they rise and disappear, then for Saturn, Jupiter, and Mars, when the anomaly of any one of them is from 0° to 180°, it is in morning rising, and from 180° to 360° it is in evening setting. As for Venus and Mercury, because they circle around the sun and their motion quickens and slows, they have four configurations with the sun. When the corrected anomaly of Venus is from 0° to 137°, it is in evening rising. That is when it is seen on the western horizon, and it then moves faster than the sun. From 137° to 180° it is in evening setting, when it slows down and turns retrograde and the sun overtakes it. From 180° to 223° it is in morning rising, and it then moves more slowly than the sun. From 223° to 360° it sets in the mornings until it overtakes the sun and disappears in the rays, and it then moves faster than the sun. As for Mercury, when its corrected anomaly is from 0° to 112°, it rises in the evenings; from 112° to 180° it sets in the evenings; from 180° to \Ar{177}248° it rises in the mornings; and from 248° to 360° it sets in the mornings. As for its speed and slowness, it behaves as we specified for Venus.\footnote{The translation follows the corrigenda in reading “\AR{غُروبها}”, “their setting”, for “\AR{عُروبها}” in the title (p. 176). Rising and setting mean here the growing and the shrinking distance of the star from the sun. For Venus and Mercury it grows from the conjunction beyond the sun, at the anomaly 0, to the greatest elongation, where the line of sight touches the epicycle, and shrinks to the conjunction below the sun, at 180. At the mean distance, with Ptolemy's radii of the epicycles, 43;10 and 22;30 in parts of which the eccentric is 60, the greatest elongation comes at the anomalies 136 and 112. For Venus the codex has 136; Nallino prints 137.}

If you want to know the first appearance of Saturn, Jupiter, and Mars in the mornings in the east, that is, when they first come out from under the rays to the limit of visibility after the sun has passed them, calculate for one of them. If its corrected anomaly is about 20°, say that it is visible. As for its setting in the evenings, when the sun overtakes it, hides it, and covers it with its rays, calculate for that when the corrected anomaly is about 340°. As for Venus and Mercury, when the anomaly of either is about 20°, that is its first appearance in the evenings in the west. When it is about 340°, that is its first disappearance in the mornings in the east. When it is about 160°, that is its first disappearance in the evenings in the west. When it is about 200°, that is its first appearance in the mornings in the east.\footnote{Nallino takes these numbers from Plato of Tivoli and Theon's canon; the codex has 26 for 20, 348 for 340 and 170 for 200.}

If you want to find by calculation the first rising and disappearance of one of them, find the arc of seeing on the equator for each one. The arc of seeing is 14° for Saturn, 12° 45′ for Jupiter, 14° 30′ for Mars, 5° 40′ for Venus, and 11° 30′ for Mercury. Then find the star’s distance from the equator and the degree that culminates with it, according to whatever latitude it happens to have. From that, find half its diurnal arc, which is half the time it stays above the earth, and the times of ascension of the degree with which it rises or sets in the ways mentioned. If the degrees of the ascensions or the degrees of the settings between the star and the sun amount to the arc of seeing given for that star, then the star is seen or disappears on that day. If you are calculating for seeing it and for its appearance from under the rays, and what lies between it and the sun is less than the arc of seeing, it has not appeared; if it is greater, it has appeared. If you are calculating for disappearance, and its distance from the sun in times of the settings and times of the ascensions, according to the horizon it is at, is less than the arc of seeing, it has disappeared; if it is greater, it has not disappeared.\footnote{The arcs are Ptolemy's (\emph{Almagest} XIII 7), which he gives as arcs of the ecliptic near the beginning of Cancer; al-Battānī takes them as arcs of the equator, to be compared with the ascensions (Nallino's commentary). The codex has 16, 16;30 and 6;40 for the arcs of Saturn, Mars and Venus (Nallino). The translation reads “\AR{والمطالع}”, “and the ascensions”, for “\AR{والمطالم}” (p. 177, line 16), a misprint that the corrigenda do not list.}

You should compute the position of the star for sunrise or sunset at a time when its corrected anomaly may be about what we described.

If you want to know how long ago it rose or how long until it rises, or how long ago it disappeared or how long until it disappears, find the difference between the arc of seeing and the star’s distance from the sun, and keep it. Then divide it by the star’s corrected true motion. Here is how to find that: compute the position of the star either for one day after that day or for one day before, as needed. The difference between the two positions is the star’s true motion. Subtract it from \Ar{178}the sun’s true motion in a day. What is left is the corrected true motion. This is for the three superior stars. As for Venus and Mercury, when they are retrograde you add the motion of either one to the motion of the sun, and when they are direct you take the difference between the two motions. What you get is the corrected motion of the one in question. What comes out of the division is the number of days and hours until it rises or sets, or that same number of days and hours ago it rose or set.

I have worked out for them the amounts for seeing, in degrees of the signs, in each clime, according to what has been observed of their appearance in each sign. This was set down at the heads of the signs, though it is not exact because of the differences that arise in their latitudes. That is why we have limited ourselves to recording these amounts for one clime, so that it is easy to find them approximately from this table, and we made it for the fourth clime. If you want to know when the star is seen or disappears, take the amounts for seeing and disappearance under the sign the star is in, given in the table of morning rising and evening disappearance for the three superior stars, and the amounts under the sign after it. Then take the difference between the two signs’ entries and multiply it by the degrees of the star in the sign it is in. Divide what it comes to by thirty. Add the result to the amount for seeing or disappearance, whichever you were calculating, that you get under the sign the star is in, if that amount is the smaller; subtract the result from it if that amount is the larger. What is left is the arc of seeing at that place in parts of the ecliptic, or the arc of disappearance. If it equals the interval between the sun and the star in degrees of the signs, then it rose or disappeared on that day. If the two differ, follow what I have laid out and explained in this chapter. It is clear that calculating visibility in the way I first set out is more accurate and more reliable than what comes out of these tables. As for Venus and Mercury, take their four configurations already mentioned in the way we described for the superior stars.
\UnitHead{Chapter 49}{49}{On finding the nine configurations that the fixed stars and some of the wandering stars have with the sun}{\Ar{179}}{Chapter 49. On finding the nine configurations that the fixed stars and some of the wandering stars have with the sun}

He said: Because the fixed stars and the wandering stars circle about the two poles of the ecliptic in their motion [since their motion in longitude and latitude became known], and the right sphere circles about the two poles of the equator, their rising and setting on the two sides of the meridian line are always equal in measure at the place of the equator. No change in their motion is known there. In spheres inclined away from the equator, though, their rising and setting on the two sides of the meridian line are not equal. They differ: the southern ones rise later than the northern ones, and likewise set ahead of them. That is why none of them that is off the belt of the signs rises, sets, and culminates with a single degree of the signs, but with different degrees. So their configurations with some of the moving stars, the traveling, wandering stars, vary in the regions of the ecliptic and the regions of the horizon, and likewise with the sun and the moon. The ones that show their force most clearly are those they have with the sun, and these fall into nine kinds.\footnote{Nallino brackets these words as inept; Plato of Tivoli lacks them. The nine configurations are Ptolemy's (\emph{Almagest} VIII 4; Nallino's commentary). \emph{Tashrīq} and \emph{taghrīb}, rendered “easting” and “westing”, commonly mean the heliacal rising and setting, the appearance of a star in the east before sunrise and its disappearance in the west after sunset; al-Battānī uses them more widely in this chapter (Nallino's commentary).}

1. The first of these kinds is morning easting, when the star is with the sun on the eastern horizon. It has two forms. One is called the morning form: the star is not visible in the east, and then it rises later, after sunrise. The other is called the eastern morning form: the star rises with the sun out of the east. The term easting is also used when the star rises before the sun.

2. The second kind is called the midheaven of easting. This is when the star at sunrise is in the middle of the sky, above or below the earth. This too has two forms. One is called the morning form, when it culminates after sunrise. The other is called the culminating morning form, when the star is in the middle of the sky and the sun is in the east.

3. The third kind is called morning westing. This is when the sun is at its rising point and the star is near the western horizon. This too has various forms. One is when the star is \Ar{180}in the west at sunrise. It is called the morning form of westing, and this is when it sets after sunrise. Another is when the star sets as the sun rises, and another when the star sets before the sun rises.

4. The fourth kind is called southern easting. This is when the sun is on the meridian line and the star is in the east. It has various forms. One is when this happens by day, with the sun in the middle of the sky [so the star is not seen]. Another is when it happens at night, with the sun at the cardine of the earth. Then the star is seen on the eastern horizon in those ways: it either precedes the sun, coincides with it, or follows it and rises after the sun culminates.\footnote{The bracketed words are supplied by Nallino after Plato of Tivoli. The cardine of the earth is the lowest point of the ecliptic, below the earth (chapter 35).}

5. The fifth kind is called southern midheaven, when the sun and the star are in the middle of the sky. This has two forms. One is when it is daytime and the sun is above the earth, so the star is not seen, or when it is night and the sun is with the star at the cardine of the earth, so it is not seen either. The other is when the sun is at the cardine of the earth and the star is in the middle of the sky above the earth. Then the star is seen in those ways, ahead of the sun, at the same time, or after it.

6. The sixth kind is called southern setting, when the sun is in the middle of the sky and the star is in the west. This too has several forms. One is when this happens by day, with the sun in the middle of the sky, so the star is not seen. Another is when it happens at night, with the sun at the cardine of the earth, so the star is seen in the ways mentioned, ahead of the sun, at the same time, or after it.

7. The seventh kind is called evening rising, when the sun is in the west and the star is on the eastern horizon. It has several forms. One is when the sun sets and the star is seen in the east because it rose before then. Another is when it rises as the sun sets, and this is called the evening form. Another is when it is on the point of rising at sunset, so it is not seen until it rises after sunset.\footnote{Nallino's translation adds “not” to the first sort, which Ptolemy calls the earlier evening rising, not visible.}

8. The eighth kind is called evening midheaven. This is when the sun is on the western horizon and the star is in the middle of the sky, above or below the earth. It has several forms. One is when the star is above the earth at sunset and is seen, or when it is below the earth and is not seen. Another is when it culminates before sunset, at the same time, or after it.

9. The ninth kind is called evening westing, when the star is with the sun on the western horizon. This happens in several ways. One is when the star is seen in the west before entering the rays, so it sets after the sun sets. Another is when the star and the sun are both on the horizon and set together. Another is when the star sets ahead of the sun and stands clear of it in setting until it appears in the east before the sun.

We have made clear \Ar{181}how to find the distances between the stars as they are laid out in the sphere, and we have shown how to find the degrees of the ecliptic with which they rise, set, and culminate, earlier in this book.\footnote{Chapters 18, 20 and 26 (Nallino).}

As for seeing the stars that are called fixed and their disappearance on account of the sun, once you know the amount at which each of their six classes of magnitude mentioned before appears and disappears, you calculate it as we described for seeing. It is said that for stars of the first magnitude, like al-Shiʿrā al-Yamāniya and al-Shiʿrā al-Shāmiya, the Heart of the Lion, the two Simāks, the end of the River, and those like them in magnitude, the measure of the arc at which they appear and disappear is fifteen parts. I mean the arc at which they appear and disappear, and these parts are in times of the equator. For the remaining classes, which are below that magnitude, the increase of the arc over fifteen parts follows the order of magnitude, until it comes to the smallest of them in magnitude, which is seen and disappears at about the measure of a sign.\footnote{The stars are Sirius, Procyon, Regulus, Spica and Arcturus, and Achernar (Nallino). Plato of Tivoli has 12. Ptolemy gives no such arcs. The 15 parts may come from Autolycus, who gives 15 parts of the ecliptic for all the fixed stars, a book known to the Arabs in Qusṭā ibn Lūqā's translation, corrected by Thābit ibn Qurra (Nallino's commentary). Schiaparelli supposes that earlier Arab astronomers had found by rough observation that stars of the first magnitude appear an hour from the sun, 15 times of the equator, and those of the sixth two hours, 30 times, and set the other magnitudes between (Nallino's commentary). A sign is 30 parts.}
\UnitHead{Chapter 50}{50}{On finding the distances of the stars, their diameters, the sizes of their bodies, and the spans of their spheres, with a plain account of them in the manner of the ancients and the earliest writers}{\ArRep{181}}{Chapter 50. On finding the distances of the stars, their diameters, the sizes of their bodies, and the spans of their spheres, with a plain account of them in the manner of the ancients and the earliest writers}

He said: As for the distances of the sun and the moon, their diameters, and the sizes of their bodies, we have already explained them in keeping with what is said in the \emph{Almagest} and what we found by measuring eclipses. Let us begin, then, with the other spheres, up through the sphere of Saturn and the sphere of the fixed stars, following the work undertaken by the distinguished philosophers who came after Ptolemy. This is what they said. It has been shown that the moon’s farthest distance from the earth is 64;10 in units in which the earth’s radius is one unit, and this is Mercury’s closest approach. The spheres of Mercury and Venus lie between the moon’s farthest distance and the sun’s closest approach. The limit of air and fire is the moon’s closest approach to the earth, which occurs on either side of the full moon, I mean at mean quadrature with the sun. It has been shown that the moon’s distance from the earth then amounts, \Ar{182}in those units, to 33;33. Above that is the ether, in which the stars run their courses. As for the two remaining elements, water and earth, their limit is the length of the earth’s radius. These four elements, earth, water, air, and fire, are the roots of earthly natures and the cause of coming to be and passing away. Things differ as the elements differ, in proportion to what is above them of the sun, the moon, and the stars, and they change within the space between the earth and the moon at its closest. That is how every animal and plant changes. The boundary between the center of the earth and the ether is, as we said, at a distance of 33;33 from the earth in units in which the earth’s radius is one unit. That is as far as earth, air, water, and fire extend. Above that is a fifth nature about which nothing certain can be said, which the senses cannot reach, and whose character the intellect cannot grasp.\footnote{The translation reads “after Ptolemy” with Plato of Tivoli and Nallino's translation; the text has “before”, which does not fit its own word for these philosophers, “\AR{المتأخّرون}”, “the later ones”. The distances of this chapter rest on Ptolemy's eccentricities and epicycles, with the spheres taken to touch one another without a gap, so that the least distance of each planet is the greatest distance of the one below it. Al-Farghānī gives the same scheme with somewhat different numbers, and Proclus reports it in his \emph{Hypotyposes} (Nallino's commentary). 64;10 and 33;33 are the greatest and the least distance of the moon (chapter 39); the codex has 38;38 for 33;33.}

Next comes the sphere of Mercury, above the sphere of the moon, and here is what they were able to find out about its distance and size. They are said to have measured its size at its farthest distance and at its closest approach to the earth and to have found that its size varied in the ratio of two and a third and a quarter to one. Now if Mercury’s nearest distance is the same as the moon’s farthest distance, which has been shown to be 64;10, multiplying that by two and a third and a quarter, the ratio in which the size of its diameter varies, gives a farthest distance of one hundred and sixty-six times the earth’s radius. If half the difference between its farthest and nearest distances is added to its nearest distance, its mean distance is 115. They then compared its size at its mean distance with the sun at its mean distance and found its diameter to be one fifteenth of the sun’s diameter. If one hundred and fifteen is divided by fifteen, it comes to seven units and two thirds of a unit. Since the sun’s diameter is five and a half times the earth’s, if the sun’s mean diameter is set at 1108, as we ourselves showed by measurement, the earth’s diameter in those units is two hundred and one and a half. Comparing those seven units and two thirds of a unit with two hundred and one and a half gives about one part in twenty-six and a quarter. Now the earth’s diameter subtends one degree and fifty-seven minutes on the circle of the sphere, so Mercury’s diameter subtends about four minutes and a half and a sixth of a minute. Multiplying that in length, breadth, and depth makes the size of Mercury’s body about one [eighteen-thousandth] of the earth’s body.\footnote{64;10 × 2 7/12 = 165;46, and (64;10 + 166)/2 = 115. Making the diameter of the sun 1108, the number of its mean distance in radii of the earth (chapter 30), puts the diameter of each planet, its mean distance divided by the ratio of its apparent diameter to the sun's, in the same measure, in which the diameter of the earth is 1108/5½ (Schiaparelli, in Nallino's commentary); 1108/5½ is 201 5/11 (Nallino). 1;57 divided by 26¼ is 0;4,27. The text has “seventeen”; Nallino takes it for an error of the codex for “eighteen thousand”, since (26¼)³ = 18,088.}

Then they examined the size of Venus and its distance and found that its sizes at its farthest and nearest distances were as two to thirteen. If one hundred and \Ar{183}sixty-six, Mercury’s farthest distance and Venus’s closest approach, is multiplied by six and a half, the ratio in which Venus’s size varies against one, Venus’s farthest distance is one thousand and seventy, which is the sun’s closest approach. Its mean distance on that basis is six hundred and eighteen. They compared Venus’s diameter with the sun’s when Venus was at its mean distance and found it to be one tenth of the sun’s diameter. If a tenth is taken of the six hundred and eighteen units, it comes to sixty-one units and four fifths. Dividing that by two hundred and one and a half makes it a quarter and half a tenth of the earth’s diameter, with a little more that cannot be specified. Thus its diameter subtends thirty-two minutes and twenty-seven seconds on the circle of the sphere. If that is multiplied in length, breadth, and depth, Venus is about one thirty-sixth the size of the earth.\footnote{166 × 6½ is 1079; Nallino keeps the text's 1070, the nearest distance of the sun in chapter 30, since the mean distance 618 is half of 166 + 1070. 61⅘ divided by 201½ is 0.307 (Nallino).}\NoteComma \footnote{The numbers do not agree: a little over three tenths of the 1° 57′ that the earth’s diameter subtends is nearly 36 minutes, not 32 minutes and 27 seconds.}

As for the centers of the epicycles of Mercury and Venus, their motion around the circle of the eccentric sphere is like the motion of the center of the sun’s epicycle. The size of the diameter of each epicycle can be found from the farthest distance to the first station, where the star is at its greatest distance from the sun in the direction of the preceding signs. Mercury’s greatest distance from the sun is twenty-six degrees when the sun is opposite the center of the epicycle and the center of the epicycle is at the farthest distance of the eccentric sphere. Mercury is sometimes in front of the sun and sometimes behind it. As for Venus, its greatest distance from the sun is 46° when the sun is opposite the center of the epicycle and the center of the epicycle is at the point of farthest distance on the eccentric sphere. Venus is sometimes ahead of the sun, sometimes in front of the sun, and sometimes behind it. The least distance of Venus from the sun from the first station to the second is 41°, and the least distance of Mercury from the sun, the measure between the two stations, is 21°. From this it is clear that the diameter of Mercury’s epicycle subtends 47° and the diameter of Venus’s epicycle subtends 87°.\footnote{The apparent diameter of the epicycle is the sum of the greatest and the least elongation: 26 + 21 = 47 and 46 + 41 = 87 (Schiaparelli, in Nallino's commentary). The numbers are Ptolemy's (Nallino).}

As for Mars, its distance and the size of its body follow from what was said when they measured the change in its size. They also reported finding it seven times as large at its nearest distance as at its farthest. Its nearest distance is the sun’s farthest distance, which we found by measurement to be 1146. Multiplying that by seven gives eight thousand and twenty-two, and its mean distance is four thousand five hundred and eighty-four. They measured it at its mean distance and found its diameter to be one part in \Ar{184}twenty of the sun’s diameter. If its mean distance is divided by twenty, it comes to 229 and a fifth. If that is divided by 201;30, the earth’s diameter, Mars’s diameter comes to about one earth diameter and less than a seventh more. So the diameter of Mars subtends about two degrees, one minute, and thirty-seven seconds on the circle of the sphere. If that is multiplied in length, breadth, and depth, Mars comes to one and a third times the size of the earth, less a small amount that cannot be specified. As for the size and span of its epicycle, that can be found from the motion of Mars from its first station to its second. The epicycle moves 0° 31′ a day, and Mars moves 0° 28′ a day on the epicycle, leaving it with a motion of 3′. This shows why it stays in a sign for five or six months: its motion varies in appearance. In truth it neither increases nor decreases. There is only one motion for all time, for Mars as for the other stars. So the diameter of Mars’s epicycle subtends 82° 28′.\footnote{1146 × 7 = 8022, and (1146 + 8022)/2 = 4584; 4584/20 = 229⅕, and 229⅕/201½ = 1.14. Nallino would read 82;21, which Ptolemy's ratio of the radius of the epicycle of Mars to that of its eccentric, 39;30 to 60, gives (Schiaparelli, in Nallino's commentary).}\NoteComma \footnote{The numbers do not agree: 229⅕ divided by 201½, taken of the 1° 57′ that the earth’s diameter subtends, gives about 2° 13′.}\NoteComma \footnote{The cube of the ratio just found, 229⅕ to 201½, is about 1.47, so that Mars would be nearly one and a half times the size of the earth.}

Jupiter. As for Jupiter’s distance and size, they found that its size at its nearest distance was to its size at its farthest as thirty-seven to twenty-three, which is one and a half and a ninth. Multiplying that by Mars’s farthest distance, which is eight thousand and twenty-two, gives Jupiter’s farthest distance as about twelve thousand nine hundred and twenty-four. Its mean distance on that basis is ten thousand four hundred and seventy-three. They found that Jupiter’s size at its mean distance was one twelfth of the sun’s diameter. Dividing its mean distance accordingly gives a diameter of about eight hundred and seventy-two and a half and a quarter. Compared with two hundred and one and a half, it is four and a third times the earth’s diameter, less a little. If that is multiplied in length, breadth, and depth, Jupiter is nearly eighty-one times the size of the earth. Its diameter subtends about 8° 18′ on the circle of the sphere. From [its motion from] its first station to its second, from the motion of its epicycle, which is five minutes a day in the order of the signs, and from its motion at the bottom of its epicycle, which is 54′ each day and appears to be westward, it is clear that the diameter of its epicycle subtends 22°.\footnote{37/23 is 1.609, one and a half and a ninth 1.611; 8022 × 1 11/18 = 12,924 and (8022 + 12,924)/2 = 10,473. The translation reads 872 with Nallino's translation, as the division gives (10,473/12 = 872¾); the text has 892. The bracketed words are Nallino's conjecture. From Ptolemy's ratio of the epicycle, 11;30 to 60, the diameter of the epicycle comes to 22;6 (Schiaparelli, in Nallino's commentary).}

As for Saturn’s distance, they found that the variation in its apparent size between its closest approach and its farthest distance was in the ratio of one and two fifths to one, or seven to five. Multiplying Jupiter’s farthest distance by that gives Saturn’s farthest distance as eighteen thousand and ninety-four, \Ar{185}and so its mean distance is fifteen thousand five hundred and nine. They found that Saturn’s diameter at its mean distance was one eighteenth of the sun’s diameter. Dividing its mean distance on that basis gives Saturn a diameter of about eight hundred and sixty-one and a half and an eighth. Compared with two hundred and one and a half, the earth’s diameter, Saturn’s diameter is about four and a sixth and an eighth times the earth’s. Multiplying that in length, breadth, and depth makes Saturn nearly seventy-nine times the size of the earth. Saturn’s diameter subtends 8° 12′ on the circle of the sphere. As for the span of its epicycle, it is known [from its motion] from its first station to its second, from the motion of its epicycle, which is two minutes a day, and from its motion at the bottom of the epicycle, which is 0° 57′ a day and appears to be westward. So the diameter of its epicycle subtends 12° 26′. The sun’s diameter should subtend 39′ 48″ on the circle of the [sphere].\footnote{12,924 × 7/5 = 18,094 (the codex has 18,074) and (12,924 + 18,094)/2 = 15,509; 15,509/18 is 861 11/18 (Nallino). The bracketed words are Nallino's. From Ptolemy's ratio of the epicycle, 6;30 to 60, its diameter comes to 12;26 (Schiaparelli, in Nallino's commentary). The last sentence makes no sense here: al-Battānī's mean apparent diameter of the sun is 0;32,30 (chapter 30), and Schiaparelli takes the sentence for a senseless interpolation (Nallino's commentary).}

As for the distance and size of the fixed stars, they mentioned 15 stars of the first magnitude and said that their distance was, on the lines we have described, close to nineteen thousand times the earth’s radius. They compared their size with the sun’s and found it to be one twentieth of the sun’s. Dividing their distance accordingly gives a diameter of nine hundred and fifty for each of them. Compared with the earth’s diameter, this is about four and two thirds and half a tenth times as large. If that is multiplied in length, breadth, and depth, each of these stars is nearly one hundred and five times the size of the earth. We have divided the fixed stars in the constellations into six magnitudes. The stars in each class below these fifteen grow smaller, down to the sixth magnitude, where a star is sixteen times the size of the earth. Thus the greatest of the created bodies of the world is the sun. Second come the fifteen stars mentioned in the first class, those of the first magnitude; third, Jupiter; fourth, Saturn; fifth, all the other fixed stars, of the second [through the sixth] magnitude; sixth, Mars; seventh, the earth; eighth, the moon; ninth, Venus; and tenth, Mercury, which is the smallest body in the world.\footnote{950/201½ is 4.71, and (4.71)³ = 105. The bracketed words are supplied by Nallino.}

Anyone who wants to repeat the test of any of these diameters should take an alidade and fit it with two pierced sighting vanes, with their holes opposite each other. Let them make the hole next to the eye small and the one toward the star large enough to take in the whole body of the star, no more \Ar{186}and no less. Let them measure the sun in the same way with another alidade, so that they know the diameter of the hole with which they measured the sun and can compare with it the hole with which they measured the star. Let the measurement be made at one and the same place on the horizon.

Of the measures of the stars we have described, what remains are the arcs their diameters subtend on the circle of the sphere at their mean distance. We will also show the arcs they should subtend when measured at their farthest and nearest distances. The sun. As for the sun’s diameter, we have already shown that it is 39′ 48″, and we leave it as it stands at every rank of its distance, since its change amounts to nothing perceptible. The Warrior. As for the diameter of Saturn, it subtends 16° 22′ at its farthest distance, 36° 39′ at its mean, and 33° 36′ at its nearest. Jupiter. As for Jupiter, its diameter subtends 35° 36′ at its farthest distance, 14° 45′ at its mean, and 29° 36′ at its nearest. Mars. As for Mars, its diameter subtends on the circle of the sphere 36° 10′ at its farthest distance, 16° 14′ at its mean, and 33° 36′ at its nearest. Venus. As for Venus, its diameter subtends on the sphere 0° 10′ at its farthest distance, 0° 39′ at its mean, and 0° 36′ at its nearest. The Scribe. As for Mercury’s diameter, it subtends on the circle of the sphere 0° 33′ at its farthest distance, 0° 6′ at its mean, and 0° 14′ at its nearest. The moon. As for the moon’s diameter, it has been shown to subtend on the circle of the sphere 0° 29′ 40″ at its farthest distance, 0° 39′ 36″ at its mean, and 0° 36′ 22″ at its nearest.\footnote{Schiaparelli and Nallino take this passage for an interpolation. Its numbers are wrong past repair in the codex and in Plato of Tivoli alike; the mean diameters are mostly smaller than the extreme ones; the sun is again given 39;48; and only here are Saturn and Mercury called al-Muqātil, “the Warrior”, and al-Kātib, “the Scribe”, names used by the Arabs of north-west Africa and Spain. From al-Battānī's distances and the mean diameter of the sun, 0;32,30, Schiaparelli computes what the passage should have given at the farthest, the mean and the nearest distance: Saturn 0;1,33, 0;1,48, 0;2,10; Jupiter 0;2,12, 0;2,42, 0;3,32; Mars 0;0,56, 0;1,37, 0;6,30; Venus 0;1,53, 0;3,15, 0;12,6; Mercury 0;1,30, 0;2,10, 0;3,54; the moon 0;29,30, 0;32,25, 0;35,20 (Nallino's commentary).}

These measures vary between the distances just given according to the ranks of the stars in their distances, and this is known from their equations. The distance of a star from the point of farthest distance on the epicycle and from the point of nearest distance can be found from the mean equation, corrected by the fifth or seventh column. The distance of the center of the epicycle from the point of farthest distance on the eccentric sphere can be found from the equation of the anomaly. From these two equations we can find the star’s rank in distance and nearness to the earth by comparing that with the sixty taken as the radius, as we explained when finding the distances of the moon from the variation in its motions.\footnote{The chapter on the distances of the moon is chapter 39 (Nallino).}
\UnitHead{Chapter 51}{51}{On finding by testing the motion of the fixed stars, whether they move in their sphere or their sphere moves with them, and on finding from the tables the positions of those that are needed}{\Ar{187}}{Chapter 51. On finding by testing the motion of the fixed stars, whether they move in their sphere or their sphere moves with them, and on finding from the tables the positions of those that are needed}

He said: We have already described in this book how the fixed stars rise, set, and culminate, how long they stay above and below the earth, and how those near the pole and those far from it behave in each locality. The fixed stars turn about the two poles of the ecliptic and have never departed from this course since they were first known to have a motion. Likewise, each keeps to the same latitude and does not depart from it. So they remain as long as no change in their motion is known. The distances between them, too, have stayed fixed ever since they were observed. That is why they were called the fixed stars: all that was meant was that their distances were fixed. For the motion of them all together is one motion, as if they were in one sphere. Either they move together in it, or it moves them by its own motion, carrying them from the direction of one place on the sphere to that of another place on the sphere, likewise from west to east, as with the other motions of the moving stars, the seven planets.

We found their positions in longitude and latitude in Ptolemy’s book for the first year of Antoninus’s reign, year eight hundred and eighty-six from the reign of Nabonassar. One of the observations of these stars that Ptolemy used was the one Menelaus reported for year eight hundred and forty-five from the reign of the same Nabonassar. He reported that in that year, when he checked it against the moon with the armillary sphere, the northern star of those between the Scorpion’s eyes was at five degrees and fifty-five minutes of Scorpio. According to what Ptolemy entered in his book, the Heart of the Lion should have been at two degrees and a sixth of a degree of Leo in that same year, and al-Shiʿrā al-Yamāniya at seventeen degrees of Gemini.\footnote{Ptolemy (\emph{Almagest} VII 4) gives the year 885 of Nabonassar for the first year of Antoninus, 137-138; aṣ-Ṣūfī also has 886 (Nallino). Menelaus observed the star, β Scorpii, at Rome in 98 (\emph{Almagest} VII 3; Nallino's commentary). The Heart of the Lion is Regulus, al-Shiʿrā al-Yamāniya is Sirius.}

We ourselves observed these stars we have mentioned, and other fixed stars, many times in successive years. One of the observations we rely on was in year one thousand one hundred and ninety-one of the era of Dhū l-Qarnayn. We observed by means of the moon and by the motion of the stars at culmination, and so found their distances \Ar{188}from the equator and the degrees of the signs that culminate with them. From that we learned which degrees of the signs corresponded to their positions in longitude and in latitude from the circle of the ecliptic, on the side where we found them. We found the northern star of those between the Scorpion’s eyes at 17° 45′ of Scorpio, al-Shiʿrā al-Yamāniya at 28° 50′ of Gemini, and the Heart of the Lion at 14° of Leo. The year in which we made this observation was year one thousand six hundred and twenty-seven from the reign of the same Nabonassar. If we divide the eleven degrees and fifty minutes between their first positions and the positions they had reached at the time of our observation by the seven hundred and eighty-two years between the two observations, we find that they move one degree every sixty-six solar years. That is how we entered their motion in the table of motions of the fixed stars, from which their motions are found by collected years, single years, and months. We likewise added these eleven degrees and half of a third to the positions we found entered in Ptolemy’s book and set down their positions for year 1191 of the era of Dhū l-Qarnayn. In our observations of many of the stars we found no clear difference in latitude, only differences of no consequence that may be left aside. So we made tables for them in which we entered their positions in longitude and latitude, their side, and their magnitude. The positions they reach after this year can thus be found from their motions taken from the tables, if these are added to their positions in year 1191. Likewise, their positions before this year can be found from what we have said.\footnote{The year 1191 began on 1 September 879 (Nallino). 17;45 − 5;55, 28;50 − 17 and 14 − 2;10 are each 11;50. 11;50 in 782 years is 54.48″ a year, and one degree in 66 years 54″ 33‴ (Nallino's commentary). “Half a third”, 11;10, is Nallino's reading; the codex and Plato of Tivoli have “a half and a third”, 11;50. Al-Battānī took 37′ from his 11;50 for the 41 years between Menelaus and Ptolemy's catalogue, at his own rate; but Ptolemy, at his rate of 36″ a year, had added only 25′ to the longitudes of Menelaus, so that 11;25, not 11;10, should have been added to Ptolemy's longitudes; aṣ-Ṣūfī avoided the error (Nallino's commentary).}

The stars Ptolemy lists in the \emph{Almagest} number one thousand and twenty-two, apart from the stars of the Lock, the Solitary One, and al-Mirzam. He assigned their magnitudes to six grades, the greatest being the first magnitude and the least the sixth. He says that these stars are arranged in forty-five figures. Of these, fifteen constellations are in the south, together with six constellations of the southern signs, which are Libra, Scorpio, Sagittarius, Capricorn, Aquarius, and Pisces. In the north are eighteen constellations and the remaining six constellations of the signs. Their sides may change over a long time, so that the northern ones become southern and the southern ones northern.\footnote{Ptolemy has forty-eight constellations, twenty-one of them north of the zodiac; Nallino takes the forty-five and the eighteen of the text for errors. The Lock is Coma Berenices, which Ptolemy leaves out of his count of 1022; the Solitary One is α Hydrae; al-Mirzam is a name the Arabs give to several stars that precede a bright one (Nallino, after aṣ-Ṣūfī).}

Among these northern stars, in the constellations of the signs and in other constellations, are the stars of Aries, 13 stars. In it are al-Sharṭān, the two on its horns, and al-Buṭayn, on its fat tail. Then come the stars of Taurus, 33 stars. The Pleiades are on its horn and al-Dabarān is on its back. Then Gemini, with 18 stars, among them the leading one of the two Forelegs, al-Haqʿa, and al-Hanʿa. Then \Ar{189}Cancer, with 9 stars, including al-Nathra. Then Leo, with 27 stars, including the Lock, al-Ṭarf, al-Jabha, which is the Heart of the Lion, al-Zubra, and al-Ṣarfa. Then Virgo, with 26 stars, including al-ʿAwwāʾ and the Unarmed Simāk. That is what is in the northern half of the constellations of the signs.\footnote{The named stars, apart from the Lock, are lunar mansions of the Arabs, the twenty-eight stations of the moon that divide the zodiac (Nallino's commentary). Aṣ-Ṣūfī finds several of the placements wrong: al-Buṭayn is three stars in a triangle on the belly of the Ram, and al-Dabarān is the bright red star in the southern eye of the Bull (Nallino's commentary).}

As for those on the southern side, I mean of the constellations of the signs, there is Libra, with 8 stars, including al-Ghafr; then Scorpio, with 21 stars, including al-Zubānayān, al-Iklīl, the Heart, and al-Shawla; then Sagittarius, with 31 stars, including al-Naʿāʾim and al-Balda; then Capricorn, with 28 stars, including Saʿd al-Dhābiḥ and Saʿd Bulaʿ; then Aquarius, with 42 stars, including Saʿd al-Suʿūd and Saʿd al-Akhbiya; and then Pisces, with 34 stars, including the front Spout, the rear Spout, and al-Rishāʾ. In all there are three hundred and forty-six stars in the constellations of the signs. In the eighteen northern constellations named and set down in the table there are three hundred and sixty stars in all, and in these fifteen southern constellations there are three hundred and sixteen stars in all. This makes one thousand and twenty-two stars counted in all. Of these, fifteen are of the first magnitude, 45 stars of the second, 208 of the third, 474 of the fourth, 217 of the fifth, and 49 stars of the sixth. Five are nebulous, like clouds, and 9 stars are faint. And there are the stars of the Lock, the Solitary One, and al-Mirzam. Of these stars, the ones we entered from the constellations outside the ecliptic are those for which we found a known temperament in Ptolemy’s book, especially the larger ones. As for the stars in the constellations of the signs, we have already given their temperament and power by likening them to the power of the two luminaries and the wandering stars.\footnote{Al-Rishāʾ follows Nallino's emendanda (Part II, p. XXXI), which add “\AR{والرِّشَاء}”, “and al-Rishāʾ”, after “the rear Spout” (p. 189, line 7). With them the stars named in the twelve signs, apart from the Lock, are the twenty-eight lunar mansions of the Arabs; al-Rishāʾ, the Rope, is the last. The stars counted in the twelve signs come to 290, not 346, since the stars outside the figures are not counted among them (Nallino). 346 + 360 + 316 = 1022, and 15 + 45 + 208 + 474 + 217 + 49 + 5 + 9 = 1022. Nallino takes “temperament” here for the data that fix a star's place, so that al-Battānī listed the stars whose places were not in doubt in the Arabic copies of the \emph{Almagest} (Nallino's commentary).}

After that we drew up separate tables for the stars of the first and second magnitudes and some of the third. In them we gave their distances from the equator, half the time they stay above the earth, their altitude at culmination, and the degrees of the signs with which they rise, culminate, and set where the altitude of the north pole above the horizon is thirty-six degrees, which is the latitude of the city of al-Raqqa. We set the circumstances we have described for year 1211 of the era of Dhū l-Qarnayn. In the preceding tables we entered their positions in longitude from the beginning of Aries. If you want to know the position of any of these fixed stars we entered in the tables, take their motion in the years elapsed since year 1191 of the era of Dhū l-Qarnayn, add it to their positions entered in the tables, and count that off from the beginning of Aries. Wherever the count takes you, there is the star’s position in the sign you have reached. Its latitude \Ar{190}is the one entered in the table, on the side entered there, and so too is its magnitude among the six. In the same way you can find the degrees with which they rise, set, and culminate from the later tables, by taking what is in each of the three columns and counting it off from the beginning of Aries. After the year for which we drew up these tables with these circumstances, add to what is in the tables as much as the case calls for. Since it changes a great deal, it has to be reckoned in full each time. We entered it only for our own time, so that it would be known approximately in that time. The way to find all this was explained earlier in this book. From these tables we can find, for our time, the nine configurations already mentioned that the stars form with the sun, especially the larger stars, the ones entered in the tables.\footnote{The year 1211 began on 1 September 899; the codex has 1251 (Nallino).}
\UnitHead{Chapter 52}{52}{On what the masters of talismans said when they claimed that the sphere has a motion of displacement, advancing and retreating, and where their claim proves unsound}{\ArRep{190}}{Chapter 52. On what the masters of talismans said when they claimed that the sphere has a motion of displacement, advancing and retreating, and where their claim proves unsound}

He said: Ptolemy mentioned in his book that the masters of talismans claimed that the sphere has a slow motion of displacement, one degree every eighty years. They said that this motion reaches a limit of eight degrees: it advances, then retreats. What they mean is that the ecliptic moves eight degrees from west to east, together with the motion of the sphere of the fixed stars, which is also in that direction. Then it moves eight degrees from east to west, opposite to the first motion. Even so, it must move with the motion of the fixed stars in the first motion, from west to east. That cannot happen and is not possible unless something else moves it or it is the fixed stars that move on it. For one and the same body cannot move with two motions in different directions at once.\footnote{Not Ptolemy but Theon of Alexandria, in the fourth century, reports this doctrine of “some of the ancient astrologers” in his work on Ptolemy's Handy Tables, adding that Ptolemy does not hold it, since without it the equinoxes computed from the tables agree with those found with instruments. Theon's remark probably means that Ptolemy passed over the doctrine in silence; al-Battānī took it to mean that Ptolemy had mentioned and refuted it (Nallino's commentary). “The masters of talismans” renders “aṣḥāb al-ṭilsamāt”, which here stands for the Greek apotelesmatikoi, the astrologers (Nallino). The doctrine is known as the trepidation of the fixed stars.}

They said that the advance reached its limit one hundred and twenty-eight Egyptian years before the reign of Augustus, which is year one hundred and sixty-six of Alexander the Macedonian. The years after that are to be taken, reckoning one degree for every eighty years. What comes out of that [is subtracted] until it reaches eight degrees, and what is left is added to the motions \Ar{191}of the stars given earlier. Once the eight is complete, it is dropped, and whatever exceeds eight is taken as it stands and added to the positions of the stars until eight is complete. Then the first procedure is repeated.\footnote{The era of Alexander the Macedonian is the era from his death, the era of Philip (chapter 32). In Ptolemy's canon of kings the reign of Augustus begins when 294 years of this era are complete, and 294 − 128 = 166. The bracketed words are supplied by Nallino. In Theon's account the degrees found are subtracted from 8, and the remainder is added to the positions of the sun, the moon and the five planets computed from the tables (Nallino's commentary). “Given earlier” renders “al-mutaqaddima”, Nallino's reading for the codex's “al-muqaddama”; his translation renders the words as “the direct motion of the stars”.}

The length of the year used by those who held this view was greater than 365 days and a quarter of a day by a fifth of an hour or so. That gives a mean motion of the sun in the Egyptian year of 359° 44′ 43″. Hipparchus, who came after them, reckoned with a year of just 365 days and a quarter of a day. That gives a motion of the sun in the length of the Egyptian year of 359° 45′ 13″. He claimed, though, to have found that the fraction was less than a quarter of a day. Then, two hundred and eighty-five years after Hipparchus, Ptolemy made observations and found, for the reckoning he used, that the length of the year was 365 days and less than a quarter of a day by one part in three hundred. This gave a motion of the sun in the Egyptian year of 359° 45′ 25″. We ourselves made observations seven hundred and forty-three years after Ptolemy and found the length of the year to be 365 days and less than a quarter of a day by three parts and two fifths of a part out of three hundred and sixty. So the sun’s motion in the Egyptian year came to 359° 45′ 46″.\footnote{The translation follows Nallino's emendanda (Part II, p. XXXI) in reading “\AR{او نحوه}”, “or so”, for “\AR{ونحوه}” (p. 191, line 3). The year of the astrologers, 365 days 6 hours 12 minutes, is the year that chapter 27 ascribes to some of the ancient people of Egypt and Babylon; Letronne and Martin show that these astrologers lived after Hipparchus, perhaps before Ptolemy (Nallino's commentary). Ptolemy's year is 365 days 5 hours 55 minutes 12 seconds, al-Battānī's 365 days 5 hours 46 minutes 24 seconds (Nallino). The 285 and the 743 years are the intervals between the autumnal equinoxes observed by Hipparchus, Ptolemy and al-Battānī (chapter 27; the codex has 943 for 743). The four motions are 360 parts multiplied by 365 days and divided by the four years; for the first three the codex has 359;44,48, 359;41,53 and 359;44,25, which Nallino corrects.}

All these motions, then, have been increasing since about the time of Nabonassar. So what has been described cannot agree with any part of their claim: not in the number of degrees, not in the amount of motion, and not in the increase and decrease. But we see no regular order in how slowly or quickly this increase takes place. Ptolemy corrected Hipparchus by nearly a day over some three hundred years, and we ourselves corrected Ptolemy by four and a quarter days over some seven hundred and fifty years, apart from the day by which he had already corrected Hipparchus.\footnote{“What has been described” renders “what they described”; Nallino's translation takes the sentence to say that what the astrologers held about the number of degrees, the amount of the motion and the increase and decrease is void. Nallino's translation has “about 4½ days”; neither his notes nor his corrigenda mention the difference from the Arabic. By chapter 27, al-Battānī's year is shorter than Ptolemy's by 2;12 parts of a day of 360 parts, which in 743 years make 4.54 days; Ptolemy's year is shorter than 365 days and a quarter by 1/300 of a day, which in 285 years make 0.95 of a day.}

If this increase has come only from an error in the instruments used to observe, either because of the way they were graduated or because they changed over a long time, then it must of necessity occur in our own observations after a time, since in our observations we measure only by comparison with those observations. And if it comes from a motion in the sphere whose true nature has not become clear to us, and which neither we nor any of our predecessors have fully understood, then to seek the truth and follow it means making observations in every age. Whatever is found and calls for a correction is to be put right, as it was put right in the time before.\footnote{Nallino suggests that “\AR{خطأٌ}”, “an error”, may be missing after “occur”; his translation has “errors will of necessity befall our observations”.}

As for what we may suppose and what reasoning requires, since this increase extends to all the motions of the stars without exception, it must come from the motion of the sphere of the fixed stars alone. For Ptolemy said that, from what he found in his observations and in \Ar{192}keeping with what had also been used before him, this motion was one degree every hundred years. But the time between Ptolemy’s observations and the observations he measured them against was not long enough for a clear change to show itself in a motion like this. The observation he himself made and the one he compared it with were only about two hundred years apart. As the time between us and him grew long, the increase in this motion became clear, and the motion was found to be one degree every sixty-six solar years. It is the difference between these two motions that accounts for the increase in them all.\footnote{“Require” follows Nallino's reading “\AR{يوجبه}”; the codex has “\AR{يوحيه}”, “suggests”. Nallino suggests reading 280, the interval between Hipparchus and Ptolemy, for the 200 years of the codex and of Plato of Tivoli. The rates of one degree in 100 years and one degree in 66 years differ by 18.5″ a year, against the 21.7″ by which al-Battānī's motion of the sun in an Egyptian year exceeds Ptolemy's (chapter 27).}
\UnitHead{Chapter 53}{53}{On finding the times of the revolutions of the years, their ascendants, and the positions of the stars when [the sun] returns to the degree it was in at the root}{\ArRep{192}}{Chapter 53. On finding the times of the revolutions of the years, their ascendants, and the positions of the stars when [the sun] returns to the degree it was in at the root}

He said: If you want to find the revolution of any year you choose, whether for a nativity or for anything else reckoned from a definite beginning, the time you seek is when the sun returns to the degree it occupied at the time of that beginning. Find, in the years of Dhū l-Qarnayn, the year in which the beginning fell and also the year whose revolution you want to find. Then subtract the smaller from the larger. What remains is the number of complete years that have elapsed for the nativity or beginning you chose, up to the same day of the Roman month as the day of the nativity or beginning. Multiply these complete years by eighty-six degrees and thirty-six minutes, the excess of the length of the year over the whole days. Cast out the revolutions from the result and divide whatever remains, less than a revolution, by 15. This gives equal hours. Add them to the hours of computation at the root. If the total comes to less than twenty-four, take the hours as they stand, with the elapsed day of the month. If it exceeds 24, cast out 24 and add one day to the elapsed days of the month. Keep the days and hours you now have. If the year is a leap year and Subāṭ has passed, subtract one day from the elapsed days of the month. What you get is the day of computation. If the year is not a leap year, leave the days as they are. The elapsed days of the month and the hours that \Ar{193}result are the days and hours of computation. Use them to find the mean of the sun for the year you chose, in the way described before. The mean of the sun will come out exactly the same as the mean at the root.\footnote{The revolution of a year is the moment at which the sun returns to the longitude it had at a birth, or at another beginning such as that of a city or a people; astrologers draw their predictions from it (Nallino's commentary). The root is the moment of that beginning. The heading says only “when it returns”; the text shows that the sun is meant, while Nallino's translation has the planets return to the degree they held at the beginning. 86;36 is the 5 hours 46 minutes 24 seconds by which al-Battānī's year exceeds 365 days, at 15 parts to the hour (Nallino). The rule takes the whole days cast off with the circles to be the leap days that have passed since the root, but they can be fewer, and the day then comes out one too late: after 4 years nothing is cast off, since 4 × 86;36 is 346;24, while one leap day always passes, and the rule subtracts it only when the root falls in a leap year after Subāṭ. A day's error makes the mean sun differ from that of the root by 0;59,8, the sun's motion in a day (chapter 27), and the comparison of the true sun below turns this difference into the missing 24 hours.}

Or, if you like, multiply the number of years you have by three degrees and twenty-four minutes, the amount by which the length of the year falls short of the full quarter day in excess of 365. Keep the result. Then cast out the years you have four at a time. If one remains, take ninety degrees for it; if two remain, take 180 for them; if three remain, take 270 for them; and if four remain, take 360 for them. Whichever of these you get, subtract from it what you kept. For what remains, count an hour for every 15 degrees and add the hours to the hours of computation in exactly the same way. The two procedures amount to the same thing.\footnote{3;24 is the quarter of a day, 90 parts, less 86;36 (Nallino). The two ways agree: the years times 86;36 are the years times 90 less the years times 3;24, and the years times 90 leave 90, 180, 270 or 360 when the circles are cast off. From 29 years on, the product can exceed the parts taken, and 360 must then be added to them first.}

What comes out by whichever of the two ways you use is the date. Calculate the mean of the sun for it by the first procedure, as usual, and then correct it. If the true position of the sun comes out the same as the first position, that is the time of the revolution. If it is greater than the true position of the sun at the root, see how much time the excess comes to at the sun’s hourly motion, and subtract it from the hours of computation. If it is less, see how much time the shortfall comes to at the sun’s hourly motion, and add it to the hours of computation, until you have corrected the hours of computation that bring the sun to the true position it occupied at the root. Use those hours also to calculate the position of the moon and the rest of the wandering stars. Then convert the hours to the hours of the actual unequal days by subtracting the equation of the days corresponding to the sun’s degree in the ascensions of the right sphere, once you know how much of an equal hour it amounts to. What you get is equal hours after noon. From these you can find the ascendant and the cardines as usual.\footnote{Converting the hours turns mean time into true time (Nallino). The equation of the days is that of chapter 29; chapter 34 subtracts it to turn true hours into mean, so that it must be added here, as the short chapter E after chapter 57 does; the text has “subtract”. The cardines are those of chapter 35.}

This difference in the true position of the sun comes only from the motion of its farthest distance in the years between the year of the root and the year of the revolution. So when the sun is near its farthest distance, the change is slight, too small to notice. The same is true near its nearest distance. The farther it is from these two points, the greater the difference in its position. And it is known that whenever a hundred and six years have elapsed, the times of the revolutions of the years fall one day earlier than the day of the month on which they fell at the root.\footnote{The rule about the apogee is the wrong way round. At the revolution the mean sun is the same as at the root, so the motion of the apogee changes the sun's anomaly by the same arc, and the true sun moves by that arc times the rate at which the equation changes with the anomaly. That rate is greatest at the apogee and the perigee, where the equation is nothing, and nothing where the equation is greatest. With the radius 2;4,45 of the sun's epicycle (chapter 28), one degree of the apogee's motion, 66 years at al-Battānī's rate (chapter 45), moves the true sun by 2.0′ at the apogee, by 2.2′ at the perigee and by about 5″ at 90° from the apogee. The Roman year of 365 days and a quarter exceeds al-Battānī's year by 13 minutes 36 seconds, which in 106 years make 24 hours 1 minute 36 seconds (Nallino).}

We have drawn up a new set of tables for the mean times of the revolutions of the years and for the mean positions of the stars at those times. We have explained how to use them in the last chapter, at the end of the book, so that they are easy to use when needed.\footnote{The tables are on ff. 239v–240r of the codex; their use is explained in the fifth of the short chapters after chapter 57 (Nallino).}
\UnitHead{Chapter 54}{54}{On finding the exact measures of the applications that depend on the latitudes of the stars}{\Ar{194}}{Chapter 54. On finding the exact measures of the applications that depend on the latitudes of the stars}

He said: Since the circle of the signs is divided into twelve signs, and no number measures twelve as an aliquot part of it—I mean in an exact ratio—except six taken twice, four three times, three four times, and two six times, these measures and no others are used. They give four configurations besides conjunction. One is opposition, which spans six signs and covers two right angles and one hundred and eighty degrees. The reason for its force is obvious in itself. After it comes the configuration of quadrature, which is half the opposition and covers three signs, a right angle, and ninety degrees. Then comes the trine, which covers four signs, a right angle and a third, and one hundred and twenty degrees. Then comes the sextile, which is half the trine and covers two signs, two thirds of a right angle, and sixty degrees. As for the reason for conjunction, it is not of the same kind. So these portions of the ecliptic, and no others, share configurations with one another. Signs that stand in this relation to one another are called connected signs. The rest, which are not connected to one another and share no configurations, are those that are one sign, five signs, or seven signs apart.\footnote{These are Ptolemy's aspects (\emph{Tetrabiblos} I 14; Nallino). Plato of Tivoli adds signs eleven apart, which are as unconnected as those one sign apart.}

Since the rays of the stars, when they share in the four configurations, come together only at the center of the earth and meet there, it is superfluous then to consider their latitudes. The main need to consider their latitudes arises at conjunction alone. For if two stars meet bodily and their latitudes are not both in the same direction and of the same amount, their conjunction is not a true conjunction and the lower will not hide the higher. When their conjunction is as we have described, it takes place in longitude and latitude. If their latitudes do not match in direction and amount, their conjunction is in longitude but not in latitude. That conjunction is not called a true bodily union, especially when the two are in different directions, for then they are not counted as meeting. Once they are in bodily union in longitude, latitude, and direction, they remain in conjunction until one is distant from the other by half the combined size of their bodies.\footnote{That is, until their centers are apart by half the sum of their diameters. Ptolemy (\emph{Tetrabiblos} I 24) leaves the interval unstated; the two Latin versions of the \emph{Tetrabiblos} made from the Arabic give half the two bodies, as here (Nallino's commentary).}

\Ar{195}It is also said about applications that when stars are moving toward a sextile, quadrature, or opposition with other stars, they are applying to them. When they match the others in the number [of degrees], the application is complete. When the light stars pass the heavy ones, they are separating from the heavy ones until they apply to other stars. If they do not apply to any others, they are called separating.\footnote{The bracketed words are supplied by Nallino. The light stars are the faster ones, the heavy the slower.}

Likewise, as for the lights of the stars and their force in applications, it is said that the sun’s force in applications reaches fifteen degrees in front of it and just as far behind it, and that the moon’s force reaches twelve degrees in front of it and behind it. Jupiter’s force likewise reaches twelve degrees in front of it and behind it. Venus’s force is eight degrees in front of it and behind it; Mars’s force is seven degrees in front of it and behind it; Mercury’s force is likewise seven degrees in front of it and behind it; and Saturn’s force, too, is seven degrees in front of it and behind it. As for the force of the strong measures, it is given by the very measures we mentioned in the chapter on the size of the bodies and how much of the circle of the sphere their diameters subtend, especially for the superior ones. We have already explained that fully.\footnote{Ptolemy gives Jupiter 12 degrees and Venus 8 (\emph{Tetrabiblos} III 10); Porphyry gives the sun 15 degrees on each side, the moon 12, Saturn and Jupiter 9, Mars 8, Venus and Mercury 7 (Nallino's commentary). The chapter on the size of the bodies is chapter 50 (Nallino).}

It has also been said that degrees of the signs at equal distances from either of the two solstitial points, which are the head of Cancer and the head of Capricorn, on the preceding side and on the later side that follows, look at one another and are equal in force. For the daylight at each of the two degrees is as long as at the other. For example, ten degrees of Cancer is equal in force to twenty degrees of Gemini, because the two degrees are the same distance from the beginning of Cancer and the daylight at one is as long as at the other. This is why those of these degrees that look at one another are called equal in force. Likewise, degrees at equal distances from the head of Capricorn are also equal in force. An example is a star at five degrees of Sagittarius and another star at twenty-five degrees of Capricorn. At these two distances they are equal in force.\footnote{The parts that look at one another and are equal in force are Ptolemy's (\emph{Tetrabiblos} I 16; Nallino).}

Likewise, degrees that are at equal distances from either of the two equinoctial points, in the preceding direction of the signs and in the direction that follows, are called the commanding and the obeying. They are also said to be the higher and the lower. The ones that listen to and obey the others are the lower, and those that are obeyed are the higher. So the degrees in the southern half of the sphere, from the beginning of Libra to the end of Pisces, are the lower ones, and the degrees in the northern half of the sphere, from the beginning of Aries to the end of Virgo, are higher than those degrees. For the amount by which daylight increases at these northern degrees is the amount by which it decreases at those southern ones, when they are equally distant from \Ar{196}one of these two points. For example, twenty degrees of Pisces listens to and obeys ten degrees of Aries, since the increase in daylight at ten of Aries is the same as the decrease at twenty of Pisces.\footnote{The commanding and obeying parts are Ptolemy's (\emph{Tetrabiblos} I 15; Nallino).}

The measures we mentioned in these two classes may happen to coincide with one of the configurations. It can happen, for instance, that the beginning of Sagittarius applies to the beginning of Aquarius and shares the configuration of sextile with it. The two are equally distant from the beginning of Capricorn, so both relations hold at once. Likewise, the beginning of Pisces shares a configuration with the beginning of Taurus, and the beginning of Pisces listens to the beginning of Taurus, so again both relations hold. This can happen in trine, quadrature, and opposition as well. The midpoint of Taurus can be in quadrature with the midpoint of Leo, the midpoint of Aquarius in quadrature with the midpoint of Taurus, the beginning of Taurus in trine with the beginning of Virgo, the beginning of Capricorn in trine with the beginning of Taurus, and the head of Cancer in opposition to the head of Capricorn. The degrees in these pairs are equally distant from the solstitial point or the equinoctial point. Likewise, the beginning of Aries is opposite the beginning of Libra.\footnote{The beginnings of Capricorn and of Taurus are in trine, but they are not equally distant from a solstice or an equinox; the pairs in trine that are equally distant are the beginnings of Taurus and Virgo, of Leo and Sagittarius, of Scorpio and Pisces, and of Aquarius and Gemini. Nallino's translation has the same example. The other examples hold.}

The wandering stars can apply to the fixed stars when the distance between them is a sextile, a trine, a quadrature, or an opposition. Likewise, the wandering stars and the fixed stars cast rays on the circle of the ecliptic at different distances, which increase or decrease according to the difference in latitudes. Once the distance between the two stars is known, you know whether they are in one of the configurations of applications. As for the fixed stars, because their motion is slow, one does not use the applications of the wandering stars to them or the rays they cast on the circle of the signs when their distance from the circle of the signs is one and the same in these configurations. Instead one looks at the configurations they have with the wandering stars at the cardines and in bodily union, especially with the sun. As for the wandering stars, for nativities and for direction from one to another you need to know their distances from one another and the distances at which they cast their rays on the circle of the signs according to their latitudes.\footnote{“When their distance from the circle of the signs is one and the same” seems to mean that this distance is always the same; Nallino's translation has “when they are distant from it by some aspect”. The directions are the astrologers' way of timing events by the arc through which a point of the horoscope is carried to the place or the ray of another star.}

As for opposition, it is obvious that it can be exact only if the two stars are both on the circle of the signs or if the latitude of each is equal to that of the other and they are in different directions. If one star is on the circle of the signs and the other inclines away from it in latitude, the distance between them is less than the distance of opposition by the latitude of the star. If the two stars have one and the same latitude in the same direction, the distance between them is less than opposition by both latitudes together. As for the quadrature that falls from any of the stars on the circle of the signs, it always stays the same, neither greater nor less than ninety, whether the latitude is large or small. This is obvious on the sphere where the circles pass through its two poles. As for the sextile, if a star has latitude, its ray is cast onto the circle of the signs less than sixty degrees from the degree it occupies. Its ray in \Ar{197}trine is cast at more than one hundred and twenty, by just as much as the sextile falls short.\footnote{The quadrature stays 90° because the two points of the ecliptic 90° from the star are the poles of the great circle drawn through the star at right angles to the ecliptic, and so are 90° from its foot on the ecliptic as well; the rays of 60° and 120° lie on one great circle and meet the ecliptic at two opposite points, so that the sextile and the trine on the ecliptic together make 180° (Schiaparelli, in Nallino's commentary). Ibn Yūnus objects that by al-Battānī's principles a star with a latitude of 60° has no sextile at all; the astrologers, however, use the rays of the planets only, whose latitudes are far smaller (Nallino's commentary).}

If you want to know at how many degrees a star with latitude casts its ray in sextile and trine onto the circle of the signs, subtract the star’s latitude from ninety and find the halved chord of what remains in the tables of halved chords. This always gives the full chord of the second side. We mentioned it earlier in this book, in the chapter on the diagonals of quadrilaterals, and in the chapter we are now in it comes up only at this point. Keep it: it is the chord of the second side. Then find the full chord of the star’s latitude. Take half its latitude, find its halved chord, and double it. What you get is the full chord of the star’s latitude. Multiply it by itself and keep the result as it stands. Then take the full chord of the second side that you kept and multiply it by sixty. To the result add the product of the chord by itself that you kept as it stood, and take the root of the sum. Take the excess of the root over sixty and multiply it by itself. Divide the result by the full chord of the second side that you kept, and subtract the quotient from sixty. What remains is the corrected chord. Keep it. Then take the excess of the root over sixty a second time and multiply it by the full chord of the second side that you kept. Divide the result by the corrected chord. This gives the share of the correction. Keep it. Then take the full chord of the star’s latitude multiplied by itself and subtract it from three thousand six hundred, which is the full chord of the sextile multiplied by itself. Take the root of what remains, and subtract from the root the share of the correction that you kept. What remains is the corrected second side. Note it. Then subtract the full chord of the latitude multiplied by itself from three thousand six hundred again and divide what remains by the corrected second side. This gives the chord you want. Find its arc as you do for full chords: take half of it and find its arc in the table, then double the arc that comes out. The resulting arc is the measure of the star’s sextile, whichever direction its latitude is in. Subtract it from 180, and what remains is the measure of the star’s trine. Subtract each of these two measures from the degree of the star and also add each to the degree of the star. Note the degree of the star that results after the addition or subtraction. The position reached by subtraction is the position of its first sextile and trine, and the position reached by addition is the position of its second trine and sextile, which fall from it onto the circle of the signs, inshallah.\footnote{The translation reads “\AR{التي}” for “\AR{الني}” (p. 197, line 13), a misprint that the corrigenda do not list. The chapter on the diagonals of quadrilaterals is chapter 26 (Nallino). The exact amount x of the sextile for a latitude β follows from the right spherical triangle whose hypotenuse is the ray of 60° and whose legs are the latitude and x: cos x = cos 60° / cos β. In the terms of chapter 26, with chords in a circle of radius 1, crd² x = (crd² 60° − crd² β) / cos β. Nallino takes the long rule of the text for the work of an interpolator and restores this one as al-Battānī's; the Alfonsine \emph{Libro de las taulas} gives it as al-Battānī's method (Nallino's commentary). The rule of the text begins with the chord of the second side that an arc of 60° would give, 60 cos β, and ends with the theorem of chapter 26, dividing 3600 − crd² β by a corrected second side. Read as the Arabic has it, the rule is not exact but close: it falls short of the exact amount by less than 1″ at a latitude of 5°, by 13″ at 10° and by 3′ at 20°. Nallino's translation squares the excess of the root over 60 a second time in finding the share of the correction, where the Arabic takes the excess itself; with the square the rule falls short by 7′ at 5° and by 17′ at 10°.}
\UnitHead{Chapter 55}{55}{On finding the ascensions of the signs between the cardines in the quarters of the sphere}{\Ar{198}}{Chapter 55. On finding the ascensions of the signs between the cardines in the quarters of the sphere}

He said: What must follow our account of the measures of the rays on the circle of the signs is how to find the ascensions of the signs between the cardines. Until now their ascensions have been known only in the right sphere, which gives their ascensions at the cardine of the middle of the sky and the cardine of the earth, and in the climes, which give their ascensions and descensions at the two horizons, the cardine of the ascendant and the cardine of the setting point on the horizon circle of each place. Since the measures we have described differ, what remains to be found among the kinds of ascension is the ascensions of the signs between these cardines in the regions of the sphere. This lets you know in how many times of the equator one of the signs rises at each place in the sphere, and so how many times of the equator lie between the preceding degree of the ecliptic and the following degree, in terms of the times of passage of the preceding degree at that place.\footnote{The translation follows Nallino's emendanda (Part II, p. XXXI) in reading “\AR{وفي الاقاليم}”, “and in the climes”, for “\AR{في الأقاليم}” (p. 198, line 5). The cardines are the four points of the ecliptic on the horizon and the meridian (chapter 35). The ascensions between the cardines are what the astrologers need for their directions: to direct one point to another is to find the arc of the equator after which the first reaches the circle of position drawn through the second (Nallino's commentary).}

For example, the whole sign of Aries rises at the middle of the sky with 27° 53′ of the times of the equator and passes the cardine of the earth in the same amount of time. It rises in the fourth clime with 19° 12′ of the times of the equator, and it sets in that clime in as much time as Libra takes to rise there, which is 36° 34′. Between each of these cardines and the next are six seasonal hours, the hours of one quarter of the day and night. In the two quarters above the earth the hours are daytime hours, and in the remaining two quarters below the earth they are nighttime hours. When Aries is displaced from one of these cardines, the measures of its ascensions change. They exceed the measures we mentioned or fall short of them according to how many seasonal hours the beginning of Aries happens to be from the cardine you measure from. First let us suppose the beginning of Aries is two seasonal hours east of the middle of the sky. Its ascensions there are less than its ascensions at the middle of the sky by 2° 54′, a third of the difference between its ascensions at the middle of the sky and its ascensions from the eastern horizon in the clime, just as the two hours it is distant from the middle of the sky are a third of the six hours between the middle of the sky and the ascendant. If the beginning of Aries is three seasonal hours from the middle of the sky in this direction, its rising there is less than its rising in the right sphere by \Ar{199}4° 20′, which is half the difference between its rising in the right sphere and its rising from the horizon of the clime. This goes on until it reaches the ascendant, where its rising is less than its rising in the right sphere by 8° 41′, the whole difference between the two ascensions. Now let us also suppose that the beginning of Aries is two seasonal hours west of the middle of the sky. Since its descensions in this western half are like the ascensions of Libra, its descensions at this distance are greater than its ascensions in the right sphere by a third of this difference, which is 2° 54′. If it is three hours distant in this direction, its passage there takes more than its passage in the right sphere by half the difference, which is 4° 20′. This goes on until it reaches the western horizon, where its passage and transit as it sets take more than its rising in the right sphere by the whole difference, which is 8° 41′. Likewise, when it is away from the cardine of the earth toward the ascendant, it follows the same course as between the middle of the sky and the ascendant. When it is away from the cardine of the earth toward the setting point, it is as it was between the middle of the sky and the west.\footnote{The translation follows the corrigenda in reading “\AR{الباقِيَيْن}”, “remaining”, for the misprint “\AR{البافِيَيْن}” (p. 198; the corrigenda give line 15 for line 17). 27;53 is the right ascension of Aries with al-Battānī's obliquity of 23;35; 19;12 is its ascension at a latitude of 36° with Ptolemy's obliquity of 23;51, which with al-Battānī's own gives 19;21. The rule makes the ascension change in proportion to the seasonal hours from the meridian: 27;53 − 19;12 = 8;41, of which a third is 2;53,40 and a half 4;20,30, and 27;53 + 8;41 = 36;34.}

If you want to find the ascensions of any degree you choose anywhere you like in the sphere, start by finding the distance of the degree you want, or the star you want, from one of the cardines. To find it, look at the degree or star you want. If it has no latitude, it follows the same course as the degree of the signs it occupies. Find the times of the daytime and nighttime hours of the degree, whichever degree of the sphere you choose, whether it is the degree the star occupies or some other degree of the signs. If the star has latitude, find the degree that reaches the middle of the sky with it, and the times of its hours above and below the earth. To do that, find half its stay above the earth and take a sixth of it. This gives the times of an hour above the earth. Subtract that from thirty, and what remains gives the times of its hours below the earth, as we explained at the beginning of the book. Use the degree that reaches the middle of the sky with it in place of the degree it occupies [if it has latitude, and use the degree it occupies] if it has no latitude. Likewise, use the times of the hours of the star in place of the times of the hours of its degree that [reaches the middle of the sky with it]. If whichever of the two degrees you use is above the earth, take its distance from the degree of the middle of the sky in ascensions of the right sphere. If it is below the earth, take its distance from the degree at the cardine of the earth, also in ascensions of the right sphere. That is, subtract the ascensions of the degree of the middle of the sky from the ascensions of the degree you are using \Ar{200}if it is east of the middle of the sky, and subtract the ascensions of that degree from the ascensions of the degree of the middle of the sky if it is to the west. Do the same with its ascensions and those of the degree at the cardine of the earth in the right sphere, to find the distance in the right sphere between the degree you want and the degree at the middle of the sky or at the cardine of the earth. Divide the times you get for the distance by the times of the daytime hours if the degree you are using is above the earth, or by the times of the nighttime hours if it is below the earth. The hours you get are the distance of the star or the degree from one of the two cardines, either the cardine of the middle of the sky or the cardine of the earth. To find whether the star or degree is below or above the earth, do as I describe. Look at whichever of the two degrees you want to use. If it is between the degree of the ascendant and the degree of the setting point in the order of the signs, that degree is below the earth. If it is between the degree of the setting point and the degree of the ascendant in the order of the signs, it is above the earth. You can also find this another way. Look at half the star’s stay above the earth. If it is greater than the times in the right sphere between the degree of the middle of the sky and the degree that reaches the middle of the sky with the star, you know that the star is above the earth. If half its stay above the earth is the smaller, you know that it is below the earth. Once you know how many seasonal hours the star, or the degree it occupies, is from the middle of the sky or the cardine of the earth, if you want to know its distance from the ascendant or the setting point, subtract those hours from six. What remains is its distance from one of these two cardines, I mean the cardine of the east or the cardine of the west.\footnote{The words in the first brackets are supplied by Nallino after Plato of Tivoli; for the words in the second the codex has “in which it is”, and Nallino follows Plato. For a star with latitude al-Battānī takes the degree that culminates with it for the right ascensions and the degree that rises with it for the oblique ones, where Ptolemy, like Alcabitius and others, treats the points as if they had no latitude (Nallino's commentary). The hours above and below the earth together make 30 times, a twelfth of the circle, since the arcs of the day and of the night make 360.}

Whenever you want to find the ascensions of any degree you choose at whatever place in the sphere it happens to occupy, it is obvious from what we have described that you can find in this way the number of times of the equator between the preceding degree of the ecliptic and the degree that follows it, just as you can find the interval between the two degrees from the ascensions of the clime and the ascensions of the right sphere. That is, you find in how many times of the equator the following degree of the ecliptic moves to the place where the preceding degree was. Now look at the given preceding degree. If it is between the middle of the sky and the cardine of the earth on the eastern side, it is in the eastern half of the sphere. If it is between the middle of the sky and the cardine of the earth on the western side, it is in the western half. If it is in the eastern half of the sphere, find how far it is in seasonal hours from the middle of the sky \Ar{201}or the cardine of the earth or the ascendant, whichever you choose, and keep those hours. Then look at the following degree. If it is in the eastern half of the sphere with the other, take the distance between the two degrees in ascensions of the right sphere and their distance in ascensions of the specified clime. If the two numbers are equal, that is the distance of the preceding degree from the following degree in times of the equator. If they differ, subtract the smaller from the larger and take a sixth of what remains. This is the share of the difference for one hour. Multiply it by the hours of the preceding degree’s distance from whichever of the cardines you wish to measure from, I mean the middle of the sky, the cardine of the ascendant, or the cardine of the earth. If you multiplied it by the hours of the degree’s distance from the middle of the sky or the cardine of the earth, add the result to the times of ascension you found between the two degrees in the right sphere if those times are less than the times between them in ascensions of the clime, and subtract it from them if they are greater. If you multiplied it by the hours of the degree’s distance from the ascendant, add the result to the times between the two degrees in ascensions of the clime if those times are the smaller, and subtract it from them if they are the greater. The times of ascension for the cardine you measured from, after the addition or subtraction, give the distance between those two degrees in ascensions of the place the preceding degree occupies in the eastern half of the sphere.\footnote{Nallino's commentary works out the rule as: arc = α + (β − α) × the seasonal hours of the preceding degree from the meridian ÷ 6, where α is the difference of the right ascensions of the two degrees and β the difference of their ascensions in the clime.}

If the given preceding degree is in the western half of the sphere and the following degree is there with it, take the times of ascension between them in the right sphere and the times of ascension in that clime between the two degrees opposite those two degrees. The latter is the measure of the interval between the two degrees in times of descension of the clime. Then take a sixth of the excess of one number over the other and multiply it by the hours of the degree’s distance from whichever cardine you choose, the cardine of the earth, the cardine of the west, or the cardine of the middle of the sky. Add the result to the times of ascension or descension you got for the cardine you measured from if they are the smaller, and subtract it from them if they are the greater, as in the preceding procedure. I mean that if you measured from the cardine of the west, you add it to the descensions between the two degrees in the clime if those are less than the interval between them in the right sphere, and subtract it from them if they are greater. If you measured from the cardine of the earth or the middle of the sky, add it to the interval between the two degrees in ascensions of the right sphere if those are the smaller, and subtract it from them if those are the greater. What you get is the distance between the two degrees in descensions at the place in the sphere occupied by \Ar{202}the preceding degree.\footnote{In every clime a sign sets with as much as its counterpart, the opposite sign, rises with (chapter 13).}

If the place of the given preceding degree is in one half of the sphere and the following degree is in the other half, find the interval between the preceding degree and the middle of the sky if it is in the western half, or between it and the cardine of the earth if it is in the eastern half, using the procedure I described to you. Add to the result the interval in ascensions of the right sphere between the degree of the middle of the sky or of the cardine of the earth and the following degree. The sum is the measure of the interval between those two degrees.\footnote{Beyond the meridian the following degree must go on, along its own parallel, as many of its own seasonal hours as the preceding degree is from the meridian; Nallino notes that the codex and Plato of Tivoli do not say that the hours of the preceding degree are to be multiplied by the times of the hours of the following one, and that without this the rule is not right (Nallino's commentary).}

If you want to find this another way, find the hours of the given preceding degree’s distance from the cardine as I described to you. Then look: if the preceding and following degrees are between the middle of the sky and the ascendant, or the preceding degree is there and the following degree is between the ascendant and the cardine of the earth, so that both are in the eastern half, multiply the times of the daytime hours of the following degree, which are the times of the hours of the degree itself, by the hours of the preceding degree’s distance from the middle of the sky. Subtract the result from the times between the degree of the middle of the sky and the following degree in ascensions of the right sphere. If the preceding and following degrees are in the western half of the sphere, running from the cardine of the earth to the middle of the sky on the side toward the west, multiply the times of [the nighttime hours of the following degree by] the hours of the preceding degree’s distance from the cardine of the earth. Subtract the result from the times of ascension in the right sphere between the degree of the cardine of the earth and the following degree. If the preceding degree is in one half and the following degree in the other, with the preceding degree between the ascendant and the cardine of the earth and the following degree between the cardine of the earth and the setting point, multiply the times of the nighttime hours of the following degree, taken from the counterpart, by the hours of the preceding degree’s distance from the cardine of the ascendant. Subtract the result from the times of ascension between the ascending degree and the following degree in ascensions of the clime. If the preceding degree is between the west and the middle of the sky and the following degree is between the middle of the sky and the ascendant, so that they are in different halves, multiply the times of the daytime hours of the following degree by the hours of the preceding degree’s distance from the cardine of the west. Subtract the result from the times of ascension in the specified clime between the degree opposite the degree of the setting point and the degree opposite the following degree. Whatever remains from whichever of these numbers applies is the distance between the two degrees in times of ascension or descension of the first degree. In the same way, working in reverse, you can also find how many times of the equator have passed since the preceding degree left the place of the following degree. It is chiefly in nativities that you \Ar{203}need to know these measures, for the directing of the significators in their places. This is what Ptolemy mentioned in the book of the Four Treatises, which he composed on knowing beforehand, by means of the science of the stars, what comes to pass. It was in much the same way that the haylājs were directed for lengths of life.\footnote{The bracketed words are supplied by Nallino after Plato of Tivoli. This rule is Ptolemy's, who sets it out with a worked example in the \emph{Tetrabiblos} III 10 (Nallino's commentary). Ptolemy counts as the same place of a point the place that has the same position with respect to the horizon and to the meridian, that is, the same number of seasonal hours from the meridian; on that definition both rules of this chapter are exact and give the same arc. Schiaparelli, in Nallino's commentary, takes the circle of position to be the great circle through the north and south points of the horizon, on which Ptolemy says such places lie only nearly, and holds the error of the rules small for the declinations of the planets in the latitudes of al-Raqqa, Antioch and Baghdad. At a latitude of 36°, three hours from the meridian, that circle departs from the seasonal hours by 3.8° of the equator for a point on the equator and one 24° north, and by almost 10° for points 24° south and 24° north; in a direction for a nativity a degree of the equator counts as a year (Nallino's commentary). The significator is the star or point that governs a life, which the Arabs also call by the Persian name haylāj; Nallino takes the last words, on the haylājs, to be probably an interpolation.}
\UnitHead{Chapter 56}{56}{On making a horizontal instrument and a vertical instrument, with either of which you can tell, in any locality, how much of the day has passed in seasonal hours; each is also called a sundial}{\ArRep{203}}{Chapter 56. On making a horizontal instrument and a vertical instrument, with either of which you can tell, in any locality, how much of the day has passed in seasonal hours; each is also called a sundial}

He said: If you want to tell how much of the day has passed in seasonal hours, from sunrise to sunset, with the horizontal instrument, using the sun’s shadow on a plane, take a slab of marble or a sheet of copper with a flat surface and a smooth face, of whatever size you like. It is best to make the width two-thirds of the length. Mark a point two-thirds of the way across the width, halfway along the length, take it as the center, and draw a circle around it, of whatever size you like. Then divide the circle into quadrants with two lines that cross at right angles at its center and divide it into four equal quarters. Graduate each quadrant accurately on a scale of ninety parts, at intervals of a degree or more, as you can manage and as the circle, large or small, allows. Then find the shadows at the beginning of Cancer and the first point of Capricorn for one, two, three, four, five, and six seasonal hours, and the azimuth of the shadow on the circle of the horizon at each of these hours, by the methods set out for you at the beginning of the book, in the chapter on finding the azimuth of the shadow and the altitude for the degrees of the zodiacal signs in any locality. That is, find the altitude at each of these hours, then use it to find the shadow and its azimuth, following the procedure given earlier, for any locality you like.\footnote{“Sundial” renders “al-rukhāma”, literally “the marble slab”. The chapter on the azimuth of the shadow and of the altitude is chapter 11 (Nallino).}

Then take a ruler with straight edges and with one face divided into as many equal parts as you like, so long as their number equals or exceeds the number for the shadow at the first point of Capricorn. Put the first point on the edge of the ruler, where you began, on the center point of the circle. Set the edge of the ruler along the azimuth of the one-hour shadow for Capricorn, toward the wide side of the sundial, starting the count of the azimuth at the east point on the circumference of the circle. Then count off from the center point as many \Ar{204}parts of the ruler as the one-hour shadow measures, and mark a point there along the edge of the ruler to indicate the one-hour shadow. Do the same for the shadow and azimuth at two hours, then at three, four, and five, until you come to six hours. Mark where the shadow falls then on the line that runs between north and south, toward the wide side. This is the meridian line. Then swing the ruler around to the other quadrant next to the meridian line and do just what you did in the preceding quadrant, so that the shadows at one hour, two hours, three, four, and five at the beginning of Capricorn fall on both sides of the meridian line, east and west, on the wide side of the sundial. Mark a point for the shadow of each hour. Then do the same with the azimuths for the hours at the first point of Cancer, laying out their shadows on the other, narrow side of the sundial, on both sides of the meridian line as you did for the hours of Capricorn, until the shadow at the end of the sixth hour falls on the meridian line.\footnote{In Cancer the shadows fall on the narrow side only early and late in the day, while the sun stands north of the line between east and west; at a latitude of 36° these are about the first three hours and the last three. Nearer noon they fall to the north, on the wide side, as the rule in the next paragraph requires.}

It is clear that when the azimuth is northerly, it is taken from the line between east and west toward the narrow side of the sundial, and when it is southerly, from that line toward the wide side. Then join the points marked for the hours at the first points of Cancer and Capricorn with straight lines, from the one-hour point of Cancer to the one-hour point of Capricorn, and likewise from the two-hour point to the two-hour point, through all five hours on each side of the meridian line. Also join all the hour points for Capricorn to one another in turn, and do the same for the hour points of Cancer, with lines running across the sundial, on each side from the one-hour point to the sixth-hour point marked on the meridian line. Let the place for the shadow be a definite stretch of the sundial that it does not go beyond.\footnote{“Narrow” is Nallino's reading here and below; the codex has “\AR{الصيفية}”, “summer”, for “\AR{الضيّقة}” in several places.}

Then set up at the center of the circle on the sundial a round style of copper or iron, turned on the lathe and pointed at the tip. Make the part that projects above the surface of the sundial twelve parts of the ruler you used to measure the lengths of the shadows. Check this style with the compasses from different points on the circle to its pointed tip, to make sure it stands straight over the center. Bore the hole for the style at the center all the way through to the other side of the sundial, so that the end of the style that goes into the hole can be fastened firmly from the other side and will not wobble or shift. Then make the wide side of the sundial its north side and the narrow side its south side, so that the north point lies on the meridian line \Ar{205}toward the wide side and the south point on the meridian line toward the narrow side. The east and west points lie in their places on the line that crosses the meridian line at right angles, the line between east and west. Start the hours from the west on the wide side of the sundial and write the first hour, the second, and the third under the hour points for Capricorn, one to each point, through the eleventh. With the sundial you can tell the time only from when one hour of the day has passed through the end of eleven hours: at both ends of the day the shadow is long and stretches far, and it takes a large instrument to receive the spread of the shadow. If you want to divide the intervals between the hours into halves or thirds, or more or fewer parts, find the azimuth and shadow for each fraction that falls between those hours and mark it as you wish. That is not difficult.

Once you have finished making the sundial, go to a place with an open horizon from one hour into the day through the end of eleven hours. Draw a circle there and find the meridian line in it by the method described at the beginning of this book. Then set the meridian line marked on the sundial over the meridian line you found on the surface with the circle. Make the two coincide, without any tilt or turn, so that the south direction of the sundial, on its narrow side, points south along the line. The wide north side will then lie in the direction of the meridian line toward the north. Let the upper surface of the sundial be parallel to the plane of the horizon, leveled with the plumb line and not tilting in any direction. From where the tip of the style’s shadow falls on the hour lines, you can tell how many seasonal hours of the day have passed in any locality whose latitude is the same as the one for which you made the sundial.\footnote{The meridian line is found in chapter 12 (Nallino).}

You can also align the sundial another way. Find the altitude whose azimuth has no inclination by the method I explained to you at the beginning of the book. Then observe the altitude, and when it reaches the value of the altitude you based your work [on], turn the sundial until the style’s shadow falls on the line between east and west. Once it lines up, the sundial is properly set, provided its face is level and does not tilt. If you want to find the altitude at one hour, two hours, or three, calculate it and then observe the shadow. When the shadow corresponds to the altitude you wanted, turn the sundial until the style’s shadow falls on the line for the hour at which you found the altitude. You can also find the azimuth of the altitude you want, and then observe the altitude. When it equals the altitude whose azimuth you found, turn the sundial until the style’s shadow falls \Ar{206}at that azimuth on the circle you drew. If the shadow does not reach the circumference of the circle, tie a fine thread to the foot of the style and stretch it out to the azimuth, counted from the east or west point, on whichever side it lies at the time of observation. Then turn the sundial until the middle of the style’s shadow falls on that thread. The sundial will then be set straight, and the sixth-hour line will line up with the meridian line in its direction, inshallah.\footnote{The altitude whose azimuth has no inclination is the altitude of the sun when it stands due east or due west, where its azimuth, counted from the east and west points, is nothing (chapter 12; Nallino). The bracketed word is Nallino's conjecture.}

If you want to use the method in this chapter to find the azimuth of Mecca, which is the azimuth of the qibla for prayer, and to draw a line out from the center of the circle along it so that the line is the azimuth of the qibla in that locality, find the latitude of the locality you are in and the latitude of Mecca. Find which way Mecca the Protected lies from that locality, whether to the north or to the south. Find the longitude of Mecca and the longitude of the town, and subtract the smaller from the larger to find the difference in longitude between them and where Mecca lies from that town, whether to the east or to the west. For if the longitude of Mecca is greater than the longitude of the town recorded in the tables of the latitudes and longitudes of the towns, then Mecca is east of the town; if it is smaller, then Mecca is west of the town. Then put the end of the ruler at the number for the difference in latitude between them. Count it on the circumference of the circle from the east line toward the side where Mecca lies in latitude, and likewise from the west line toward that same side, so that the edge of the ruler passes through the points for the difference in latitude between them. Draw a line along the edge of the ruler joining the eastern and western marks. Take the difference in longitude between them as well, and count off that much from the meridian line toward the side where Mecca lies in longitude, on the southern part of the circumference of the circle. Count off the same amount on the circumference toward the north. Set the edge of the ruler on the two marks and draw a straight line along it. Where these two lines cross is the position of Mecca in its direction from that locality. Set the edge of the ruler on the center of the circle and on the crossing point, and draw a straight line along it, extending it on the sundial toward the southern part of the circle’s circumference. That line is the azimuth of the qibla in that locality.\footnote{The qibla is the direction of the Kaʿba at Mecca, towards which Muslims turn in prayer (Nallino).}\NoteComma \footnote{This holds where Mecca lies to the south, as it does from al-Raqqa. Where it lies to the north, the line has to be extended toward the northern part of the circumference.}

If you want to find the measure of the azimuth of the qibla by calculation, take the sine of the difference in longitude between the two localities and the sine of the difference in latitude between them. Multiply each by itself, add the products, and take the square root of the sum. What comes out is the hypotenuse of the triangle, which subtends the right angle. It is the distance between the center of the circle and the point where the two lines for longitude and latitude, laid out on the circumference of the circle, cross. Keep it. Then go back to the sine of the difference in latitude between the two localities, multiply it by the radius, and divide by the hypotenuse of the triangle. Take the arc corresponding to the result. The measure of the arc is the azimuth of Mecca. Count off that much on the circumference of the circle from the point due east or due west, according to where Mecca lies in longitude from \Ar{207}that locality, toward the side where Mecca lies in latitude. Make a mark where you reach on the circumference of the circle and draw a straight line out from the center of the circle to that mark. That line is the azimuth of Mecca from that locality.\footnote{The Arabic has “chord” for our “sine”; halved chords, that is sines, must be meant, as in the construction, where the two lines stand at the sines of the two differences from the line of east and west and from the meridian line; Nallino's translation has sines. With a the azimuth from the east or the west point, the rule is sin a = sin Δφ / √(sin² Δφ + sin² Δλ), Δφ and Δλ being the differences of latitude and longitude; the construction gives the same line. This is not the azimuth of the great circle to Mecca. Nallino explains the simplification as meant for the builders of mosques, for whom an error of a few degrees did not matter (Nallino's commentary). With al-Battānī's coordinates, al-Raqqa at 73;15 of longitude and 36;0 of latitude and Mecca at 77;53 and 21;40, the rule gives 71;56 from the east towards the south and the great circle 73;1. Nallino puts the error at 3° or 4° in Syria and Mesopotamia; with the positions of the towns as now known it is about 1° there, and less than 1½° at every place between 30° and 37° north within 12° of longitude of Mecca.}
\par\begin{center}
\end{center}

Divide the two remaining quadrants in the same way as these two, inshallah.\footnote{In the figure the south is at the top and the east at the left; the tens of its scale, in letters in the Arabic, are given in figures. The codex adds that the picture of the dial is drawn on the other side of the leaf; its drawing is very poor, and Nallino's translation has one drawn again by Schiaparelli from the rules of the chapter for a latitude of 36° (Nallino's commentary).}

He said: Take a wide, oblong rectangular slab of marble and mark its corners A, B, G, D. Take a center two-thirds of the way across its width at the middle of its length, mark it H, and draw a circle around it. Divide it into quadrants with two lines that cross at right angles, and extend them to the edges of the sundial. Make the longer line, which runs along the length of the sundial, the line between \Ar{208}east and west, and the shorter line, which runs across its width, the line between north and south. Write “meridian line” on the latter, and write the directions of the horizon at the ends of the lines. On the circumference of the circle, start the azimuth at the east and west points of the longer line. A southerly azimuth we count toward the north, and a northerly one toward the south, once we have divided each quadrant of the circle into ninety parts in black or red so as not to leave a permanent trace on the face of the sundial. We draw the circle itself the same way. As for the two diameters of the circle, the two lines just mentioned, we engrave them so that the trace remains on the surface of the sundial. We put the mark M on each azimuth for the hours of Cancer and the mark L on the azimuth of each hour of Capricorn. At the place of the shadow for each hour we put a mark to tell its number, starting from the west. We join the points along the length and across the width of the sundial with the lines that link the pattern of the hours with their shadows on it. We put Mecca toward the east and south and mark MK on the arc for the difference in latitude between the two localities. We take the same amount on the west side and draw through the two K marks a line parallel to the line between east and west. We mark NḌ on the arc for the difference between the two localities, and LA where the two lines cross. We draw the line HLAʿ, which is the azimuth of Mecca. We take the length of the style from the mark H: it is the exposed line HS. We set it upright at the center H. That is what we wanted to show. We have made tables for the azimuths, shadows, and altitudes of the hours of Capricorn and Cancer where the latitude is 36°.\footnote{The text is defective after “N Ḍ”: the codex and Plato of Tivoli lack the marking of the difference in longitude and the line through it parallel to the meridian line, which Nallino's translation supplies from the rule above (Nallino). The tables are on f. 240r of the codex; the tables for latitudes of 36° and 38° that Plato of Tivoli has here seem to be the work of one of his readers, and do not agree with al-Battānī's (Nallino).}

As for making the vertical sundial, whose upright surface faces south, the procedure for the azimuth is the same. Only the shadows change, as we described in finding the vertical shadow. When you have finished the sundial using the lengths of the vertical shadow and set its face upright along the line between east and west, the face will turn toward the south, stretching across between east and west. The wide side will be down toward the ground, and the narrow side up. It is clear that on this sundial the shadow is longest at the first point of Cancer and shortest at the first point of Capricorn. Let the style again be twelve parts of the ruler by which the shadow is measured. From where the tip of the shadow falls on the hour lines, you can tell all the seasonal hours of the day that have passed. The hours can also be found in many ways and with different instruments. Of the ones I have worked with, these two are the most accurate and the surest for telling the hours, inshallah.\footnote{The vertical shadow is that of chapter 10. Taken as written, the rule for the vertical dial is not right. On a wall facing south, a style 12 parts long at right angles to the wall casts the end of its shadow 12 tan A parts sideways and 12 tan h / cos A parts down from its foot, for the sun at altitude h and at azimuth A from the south; the rule puts it 12 tan h parts from the foot, in the direction of the azimuth. The two agree only when the sun is on the meridian: with the sun at 30° of altitude and 45° from the south, the rule gives a shadow of 6.9 parts at 45° below the level, the wall one of 15.5 parts at 39° below it. “The surest” renders Nallino's reading “\AR{أسلمه}”; he also considers “\AR{أسهله}”, “the easiest”, for the codex's “\AR{اسلهه}”. Plato of Tivoli lacks the passage (Nallino).}
\UnitHead{Chapter 57}{57}{On concluding the book and making the egg, the brick, and the alidade for observation}{\Ar{209}}{Chapter 57. On concluding the book and making the egg, the brick, and the alidade for observation}

He said: As for what we have stated and set down in our book of the reasons for things and the derivations of the principles of calculation that proceeds by geometrical proof, it stands unchanged. Under no circumstances, in any age, will doubt arise about it. But in what has been ascertained by measurements, observations, trials, and checks, it may be possible to detect an excess or a shortfall. Where this comes of trying to ascertain the exact truth of a thing and falling short of it, the discrepancy is small when divided by a long time, even if it was perceptible to begin with. What is divided by a short time is large, even if it was small to begin with. As for error that comes from the instrument, from the way it is divided, set up, and adjusted, if the test is made with that very instrument still in its original condition, the error will be the same on both occasions. If the error comes only from the divisions, it may be possible to get the setup and adjustment right by changing them, while the error from the divisions stays as it was. When the observation is made with another instrument, the difference will show. The instrument may also change over a long time from the condition it is in, by expanding, contracting, bending out of shape, or the like. The error that comes from this can increase or decrease according as the changes are greater or smaller. If a sound measurement beyond doubt is made after that, an error like the first is bound to build up again in a span equal to that between the two times, if it follows a single pattern without departing from it. Things of this sort can be ascertained correctly only if the measurement is made with two instruments that are exact in every respect, or with one sound instrument that has not changed from its original condition in any respect. What comes of a person's natural inability to reach the exact truth of things in practice as they can in potentiality is slight and imperceptible when they take pains and guard against error, especially over long spans of time. Natural ability can help, and so can resolve, sound inquiry, putting thought to work, and patience with things, even when they are hard to grasp. But much of this can be held back by impatience and the desire to boast and to win favor with the kings of \Ar{210}nations by grasping what cannot truly be grasped in a hurry, or grasping what by its nature no one can grasp.\footnote{Ptolemy makes the same points on the errors of instruments and on long intervals (\emph{Almagest} III 1; Nallino).}

Now that we have come to this point in the book [and have dealt, as far as we could, with everything that had to be mentioned first, we think it right to close here with a description of] the instrument that has the shape of the celestial sphere and is called the egg, and of the two instruments specified for observation, inshallah.\footnote{The bracketed words are restored by Nallino in his commentary, in place of “\AR{فوصفنا}”, “we have described”, where the printing left them out (Part III, p. 210, line 2).}

Making the instrument shaped like the celestial sphere, with the stars of the ether marked on it, called the egg. He said: We take a copper sphere, perfectly round, true on all sides, and smooth on the surface, turned on a lathe to whatever size you want. We mark two opposite poles on a diameter and divide the distance between the poles on the surface of the sphere into two halves. About one of the poles we describe a circle that cuts the sphere in half. We divide it into equal quarters and mark a point at each quarter. Taking one of these points as center, we describe about it a circle as large as the first, passing through the first two poles of the sphere and cutting the first circle into two opposite halves. We divide one quarter of the first circle into ninety and take from it the full inclination, which is twenty-three degrees and thirty-five minutes. With the compasses we take that number of degrees from the divisions of the quarter, set one point on one of the poles, and swing the other to the second circle, whose pole is one of the marked points. We mark a point on that circle. We do the same at the other pole, putting the point of the compasses in the direction opposite to the first, so that one of these two points is again opposite the other across a diameter of the circle. We take one of them as pole and describe about it a circle halfway between the two points. We will then have drawn two circles that intersect at two opposite points. We make one of the circles the equator and the other the circle of the ecliptic. It is clear that the pole of the circle of the ecliptic lies below the pole of the equator on the north side, and that the circle passing through the poles is the circle of Cancer and Capricorn. The point on the circle of the ecliptic above the equator is the point at the head of Cancer, and the point below the equator is the point at the head of Capricorn. Of the two points where the circle of the ecliptic and the equator intersect, one is the point at the head of Aries and the other is the point at the head of Libra.\footnote{The instrument joins the uses of Ptolemy's spherical astrolabe (\emph{Almagest} V 1) and of his solid sphere (\emph{Almagest} VIII 3); al-Battānī may have been the first to devise it (Nallino's commentary). 23;35 is al-Battānī's obliquity of the ecliptic.}

We mark the signs in succession, dividing each quarter equally into three signs, each sign into six cells, and each cell into five degrees. We mark the totals on the cells with the letters of the abjad, up to the full thirty degrees. We complete the division of the equator into three hundred and sixty degrees, with seventy-two cells in it, and mark each cell with its number in letters of the abjad, up to the full three hundred and sixty degrees. We begin the marking at the point where the equator crosses the head of Aries, so that the full \Ar{211}three hundred and sixty are reached back at this same starting point, which is the end of the twelfth sign in the circuit.\footnote{The letters of the abjad have the values of numbers.}

We mark the positions of the fixed stars in the constellations, all of them or as many as we want, as I shall describe. With the compasses we take from the equator a span equal to the latitude of the star. Then we set one point of the compasses on the degree in which the star is and swing the other point in the direction of the latitude. We draw a faint line that will leave no lasting mark on the sphere. Then we take another pair of compasses and open their points to the measure of a quarter of the circle that goes around the sphere. We set one point at the quadrature of the star's degree on the circle of the signs, that is, ninety degrees away from the degree of the star. The other point must fall on the degree in which the star is. We then swing it toward the line we drew with the other compasses for the latitude. Where the two lines cross is the center of the star, and there we mark it. We go on in this way until we are done with all the stars we want, according to the longitude and latitude of each. Before doing this, if we wish, we can draw through each sign a circle that goes around it and through the poles of the ecliptic, to show the divisions between the signs more clearly. There will then be twelve circles on the surface of the sphere that pass through the poles of the ecliptic and separate the signs.\footnote{The second compasses, opened to a quarter of a great circle with one point 90 parts from the star's longitude, draw the circle through the poles of the ecliptic and the star's degree; on it the star lies at its latitude from the ecliptic.}\NoteComma \footnote{The twelve are half circles from one pole of the ecliptic to the other. Whole circles through both poles each serve two opposite signs, so that there are only six of them.}

Then you make a copper ring with its faces at right angles, true in its roundness and at its edges. Give it a depth equal to the breadth of a thumb, and whatever thickness it needs to be strong enough not to wobble. Make another ring just like it on the same pattern, striking its inner edge with the compasses set to the inside of the first ring and its outer edge with the compasses set to the outside of the first. File it until it is even all around and truly round. Give each of these two rings an opening equal to the diameter of the sphere, so that the sphere can turn inside the two rings, fitting closely into them. Make two more rings. Give one a third of the depth of one of the first two rings, and the other two-thirds of that depth, so that when the smaller of the two sits inside the larger, together they are like a single one of the first two rings. To do this, strike the inside of the smaller ring with the compasses set to the inside of the first two rings, and its outside as it should be. Strike the inside of the larger ring with the compasses set to the outside of the smaller, and its outside with the compasses set to the outside of the first two rings. Make yet another ring, a fifth, striking its inside with the compasses set to the outside of the large rings we have just mentioned, and its outside as it should be. Then these rings can sit inside this ring as they turn, with no play or wobble in any of them, and with their surfaces even.\footnote{The text passes from “we” to “you” here and back to “we” below, as the codex does (Nallino).}

Then take one of the first two rings as the ring of the horizon and divide it and all the remaining rings into equal quarters. Divide each quarter into eighteen cells and each of \Ar{212}these cells into five degrees, so that there are ninety degrees in each quarter, and write in the cells what belongs in each in letters of the abjad. Start counting at one of the quarter points and go up to ninety on both sides. Divide from the opposite quarter point in the same way and write the numbers there in letters of the abjad too, so that ninety is set down four times on the ring, twice at each of two fixed positions where the quarters end. At one of the two positions where the nineties meet, write “north point,” and at the opposite position, “south point.” Cut a mark at one of the quarter points of the small ring and make it the north pole. Make the point opposite it, half a ring away, the south pole. Drill a hole in this ring at each of these two opposite positions, in the middle of its width and depth. Likewise drill into the poles of the equator on the sphere, and secure the sphere in the small ring at these two positions. We fasten it with two nails filed flush with the outside of the ring, so that the sphere turns about the poles of the equator, which are these two poles. Then we fit over it the ring that this one sits inside, after dividing it into three hundred and sixty degrees and seventy-two cells and writing on it in letters of the abjad as we did before. The difference is that the writing in the cells runs all the way to the edge of the ring, while on the horizon circle it goes only two-thirds of the way across. We set out the writing on the earlier pattern, so that the nineties meet at two opposite positions, twice at each.

Then, starting at the point where the count began and going toward the underside of the ring, we cut a recess to half the depth of this ring. We make the notch as wide as the thickness of the ring of the horizon, cutting it from the outside of this ring. We cut another notch like it at the opposite position. Then we cut a notch on the inside of the ring of the horizon to the depth of the notch in the other ring plus the depth of the small ring. We make the notch extend equally on both sides of the north–south line and make it as wide as the thickness of the ring in which we cut the first notch. Then we fit the two rings into one another on the sphere. The face of the horizon circle cuts off the upper half of the sphere, and the thickness of the ring lies toward the lower half. This leaves us a clear ninety degrees on every side from the face of the ring of the horizon to the top of the dome. Then we cut two equal, opposite grooves on the outside of the ring of the horizon, on both sides of the east–west line, to half the depth of the ring. On the inside of the other ring that remains, we cut a notch on both sides of each of its two opposite quarter points, to the measure of the notch in the other ring. We fit it onto the ring of the horizon after also cutting a notch on the \Ar{213}outside of the ring of the middle of the sky, on either side of the line of the dome and the cardine of the earth opposite the dome, to half the depth of the upper ring. On the inside of this ring, on either side of each of the two remaining quarter points, we cut a notch to the depth of that notch plus the depth of the small ring that carries the poles. When we have done this, the ring that stands upright on the ring of the horizon and cuts between north and south is the ring of the middle of the sky, with the line of the middle of the sky halfway through its thickness. The other ring, which cuts between east and west, marks off north from south on the sphere, with the east–west line in the middle of its thickness.\footnote{The top of the dome is the zenith, 90 parts from the horizon all round, and the line of the dome the upper end of the meridian, opposite the cardine of the earth below; Nallino compares the dome of the earth of chapter 6.}

Then you divide each quarter of the great ring, in which these rings turn, into ninety degrees and eighteen cells. We put the number of each cell in it in letters of the abjad up to the full ninety, as we did just now. We drill a hole right through the middle of the thickness of this ring, straddling the line of the quarter point from which we began dividing. Above it, at the top of the ring, we cut a notch on both sides of the line, to the measure of a quarter of the ring. We make a square piece of copper to match the thickness of the ring and the width of the notch. We score a straight line down the middle of the piece, dividing it into two equal halves. We use a file on both sides of this line, filing the piece round and thinning it down toward the bottom, and make its lower end sharp like a nail. We make it long enough to go into the edge of the ring and for its pointed lower end to touch the surface of the sphere. We notch the square part that remains where it sits in the notch, to the depth of the notch. What shows above the ring is to be the size of a thumb, or whatever seems right, so that this projecting part serves as the indicator of the ray and of the altitude. We set it in place whenever we wish. Then we mount this ring in two clamps like the pivot of an astrolabe, with two pointed ends, for which we drill a hole in the middle of the thickness of the ring of the middle of the sky and in the middle of the thickness of the ring between east and west. The ring runs toward north and south in the slots of these two pivots, like the horse in the pivot of an astrolabe. We make the upper one with an eye and a ring to hang the sphere by, as an astrolabe is hung. We contrive to fasten the ends of the two pivots so that the ring stays in place and turns with the turning of the two pivots toward east and west. We do this by cutting a notch in the great ring as long as the end of the pivot that goes into the hole. Once it sits right in its place, we fasten it with a piece of copper that fills the notch, and it will not come out of place, inshallah.\footnote{The horse is the wedge through the pin of the astrolabe that holds its parts together (Nallino's commentary). Schiaparelli, in Nallino's commentary, explains the instrument with a drawing: the globe turns on the poles of the equator in the smallest ring, a movable meridian, which turns in its own plane inside a fixed meridian joined to the horizon and the prime vertical; this frame turns about the vertical line inside the great ring, a vertical circle that carries the indicator of the sun's rays.}

When we want to take the altitude in any locality we please, we raise the north pole of the equator marked on the small ring above the northern horizon by the latitude of the locality, and fix it in that position. Then we fit the indicator of the ray and of the altitude in its place and hold the sphere suspended in our hands, as an astrolabe hangs from its suspension ring. We point the indicator toward the sun in the quarter of the horizon it is in, and turn the ring toward north and south until the indicator shades itself. This happens \Ar{214}only when it is in line with the sun. Then we find which degree of the signs the sun is in, turn that degree into the quarter the sun is in, and leave the ring as it is. The degrees of the quarter that stand above the horizon circle give the measure of the altitude. When we move the ring toward the sun's degree, we keep moving it and moving the sun's degree until the pointed end of the indicator that touches the sphere falls on the sun's degree marked on the line of the ecliptic. This can happen as we have described only at the place in the celestial sphere where the sun is at that time, according to its altitude above the horizon. When it happens that way, the celestial sphere stands before us as it is at that time. The degree of the ecliptic that the ring of the horizon crosses on the east is the ascendant degree at that time, and the one it crosses in the western part is the setting degree. The degree of the ecliptic that the middle of the thickness of the ring of the middle of the sky crosses is the degree in the middle of the sky, and likewise the cardine of the earth opposite it.

When we want to know how many hours of the day have passed, we look at what the ring of the horizon cuts off from the equator between the rising of the sun's degree on the sphere and the rising of the degree that is the ascendant at that time. This is how far the celestial sphere has turned from sunrise to the hour of measurement. Every fifteen degrees of it make one equal hour, and if it is divided by the times of the hours of the sun's degree, it gives the seasonal hours. Each time we raise the pole, we can see the revolution of the signs and the increases in the length of the day, until we raise it to ninety degrees. The ascensions of the signs in every locality also become clear in the usual way, and other things besides. We should write on the remaining third of the ring of the horizon the summer risings toward the north and the winter risings south of the east line. Likewise, from the west line, we write the summer settings toward the north and the winter settings toward the south. In this way we will have shown everything needed about the azimuths of the risings and settings. And when we turn the sun's degree, with the indicator still in place on it, so that it is in line with the sun, the ring of the middle of the sky comes into line with the meridian line.\footnote{Nallino takes “the third” for an error for “the quarter”.}

Here is the figure of the brick for observation, so that the account can refer to it.\footnote{The brick is Ptolemy's plinth (\emph{Almagest} I 12; Nallino). In the figure the quarter of the circle is divided from the side A B, 5 to 90; the letters of these numbers are given in figures.}
\par\begin{center}\Ar{215}\begin{tikzpicture}[scale=0.9769]\draw[line width=0.96pt] (7.35pt,232.10pt) -- (220.37pt,232.22pt);
\draw[line width=0.96pt] (220.37pt,232.22pt) -- (220.43pt,20.55pt);
\draw[line width=1.20pt] (7.25pt,20.78pt) -- (220.43pt,20.55pt);
\draw[line width=1.20pt] (7.35pt,232.10pt) -- (7.25pt,20.78pt);
\draw[line width=1.02pt] (220.37pt,232.45pt) -- (90.08pt,103.15pt);
\draw[line width=0.80pt] (33.83pt,215.95pt) -- (16.75pt,214.39pt);
\draw[line width=0.80pt] (35.93pt,200.06pt) -- (19.09pt,197.05pt);
\draw[line width=0.80pt] (39.49pt,183.99pt) -- (23.02pt,179.53pt);
\draw[line width=0.80pt] (44.38pt,168.48pt) -- (28.40pt,162.62pt);
\draw[line width=0.80pt] (50.66pt,153.33pt) -- (35.28pt,146.12pt);
\draw[line width=0.80pt] (58.16pt,138.93pt) -- (43.48pt,130.43pt);
\draw[line width=0.80pt] (66.81pt,125.34pt) -- (52.93pt,115.62pt);
\draw[line width=0.80pt] (76.70pt,112.42pt) -- (63.73pt,101.54pt);
\draw[line width=0.80pt] (87.51pt,100.56pt) -- (75.52pt,88.63pt);
\draw[line width=0.80pt] (99.70pt,89.34pt) -- (88.82pt,76.40pt);
\draw[line width=0.80pt] (112.86pt,79.22pt) -- (103.16pt,65.37pt);
\draw[line width=0.80pt] (126.73pt,70.39pt) -- (118.28pt,55.73pt);
\draw[line width=0.80pt] (141.14pt,62.89pt) -- (133.98pt,47.55pt);
\draw[line width=0.80pt] (156.15pt,56.68pt) -- (150.33pt,40.75pt);
\draw[line width=0.80pt] (171.95pt,51.70pt) -- (167.55pt,35.30pt);
\draw[line width=0.80pt] (187.90pt,48.18pt) -- (184.95pt,31.43pt);
\draw[line width=0.80pt] (203.94pt,46.08pt) -- (202.43pt,29.10pt);
\draw[line width=0.70pt] (15.95pt,228.26pt) -- (11.76pt,228.16pt);
\draw[line width=0.70pt] (16.06pt,224.72pt) -- (11.88pt,224.55pt);
\draw[line width=0.70pt] (16.26pt,220.87pt) -- (12.09pt,220.62pt);
\draw[line width=0.70pt] (16.48pt,217.52pt) -- (12.33pt,217.21pt);
\draw[line width=0.70pt] (16.75pt,214.39pt) -- (12.60pt,214.01pt);
\draw[line width=0.70pt] (17.07pt,211.12pt) -- (12.94pt,210.68pt);
\draw[line width=0.70pt] (17.52pt,207.29pt) -- (13.41pt,206.77pt);
\draw[line width=0.70pt] (18.02pt,203.64pt) -- (13.92pt,203.05pt);
\draw[line width=0.70pt] (18.56pt,200.15pt) -- (14.48pt,199.49pt);
\draw[line width=0.70pt] (19.10pt,196.98pt) -- (15.03pt,196.26pt);
\draw[line width=0.70pt] (19.73pt,193.61pt) -- (15.69pt,192.82pt);
\draw[line width=0.70pt] (20.51pt,189.84pt) -- (16.49pt,188.97pt);
\draw[line width=0.70pt] (21.35pt,186.14pt) -- (17.35pt,185.20pt);
\draw[line width=0.70pt] (22.18pt,182.74pt) -- (18.20pt,181.74pt);
\draw[line width=0.70pt] (23.03pt,179.50pt) -- (19.07pt,178.43pt);
\draw[line width=0.70pt] (24.01pt,175.99pt) -- (20.09pt,174.85pt);
\draw[line width=0.70pt] (24.88pt,173.08pt) -- (20.98pt,171.89pt);
\draw[line width=0.70pt] (26.08pt,169.30pt) -- (22.20pt,168.04pt);
\draw[line width=0.70pt] (27.21pt,165.95pt) -- (23.36pt,164.62pt);
\draw[line width=0.70pt] (28.43pt,162.52pt) -- (24.62pt,161.12pt);
\draw[line width=0.70pt] (29.65pt,159.28pt) -- (25.87pt,157.82pt);
\draw[line width=0.70pt] (30.88pt,156.19pt) -- (27.12pt,154.67pt);
\draw[line width=0.70pt] (32.33pt,152.70pt) -- (28.61pt,151.11pt);
\draw[line width=0.70pt] (33.82pt,149.30pt) -- (30.13pt,147.65pt);
\draw[line width=0.70pt] (35.31pt,146.05pt) -- (31.66pt,144.34pt);
\draw[line width=0.70pt] (36.87pt,142.80pt) -- (33.25pt,141.03pt);
\draw[line width=0.70pt] (38.28pt,139.99pt) -- (34.69pt,138.16pt);
\draw[line width=0.70pt] (39.93pt,136.83pt) -- (36.38pt,134.94pt);
\draw[line width=0.70pt] (41.62pt,133.72pt) -- (38.11pt,131.77pt);
\draw[line width=0.70pt] (43.48pt,130.43pt) -- (40.01pt,128.42pt);
\draw[line width=0.70pt] (45.15pt,127.60pt) -- (41.72pt,125.54pt);
\draw[line width=0.70pt] (46.89pt,124.77pt) -- (43.49pt,122.65pt);
\draw[line width=0.70pt] (48.72pt,121.87pt) -- (45.37pt,119.70pt);
\draw[line width=0.70pt] (50.81pt,118.71pt) -- (47.50pt,116.49pt);
\draw[line width=0.70pt] (52.93pt,115.62pt) -- (49.67pt,113.34pt);
\draw[line width=0.70pt] (54.84pt,112.95pt) -- (51.61pt,110.61pt);
\draw[line width=0.70pt] (56.87pt,110.19pt) -- (53.69pt,107.80pt);
\draw[line width=0.70pt] (59.30pt,107.01pt) -- (56.17pt,104.57pt);
\draw[line width=0.70pt] (61.37pt,104.41pt) -- (58.28pt,101.92pt);
\draw[line width=0.70pt] (63.73pt,101.54pt) -- (60.69pt,99.00pt);
\draw[line width=0.70pt] (65.93pt,98.96pt) -- (62.94pt,96.37pt);
\draw[line width=0.70pt] (68.48pt,96.07pt) -- (65.54pt,93.43pt);
\draw[line width=0.70pt] (70.77pt,93.57pt) -- (67.88pt,90.88pt);
\draw[line width=0.70pt] (73.17pt,91.03pt) -- (70.33pt,88.29pt);
\draw[line width=0.70pt] (75.47pt,88.68pt) -- (72.68pt,85.90pt);
\draw[line width=0.70pt] (78.17pt,86.02pt) -- (75.43pt,83.19pt);
\draw[line width=0.70pt] (80.60pt,83.70pt) -- (77.91pt,80.84pt);
\draw[line width=0.70pt] (83.38pt,81.14pt) -- (80.75pt,78.23pt);
\draw[line width=0.70pt] (86.08pt,78.75pt) -- (83.50pt,75.79pt);
\draw[line width=0.70pt] (88.82pt,76.40pt) -- (86.29pt,73.40pt);
\draw[line width=0.70pt] (91.54pt,74.15pt) -- (89.07pt,71.10pt);
\draw[line width=0.70pt] (94.27pt,71.96pt) -- (91.86pt,68.88pt);
\draw[line width=0.70pt] (97.42pt,69.55pt) -- (95.06pt,66.42pt);
\draw[line width=0.70pt] (100.26pt,67.44pt) -- (97.96pt,64.28pt);
\draw[line width=0.70pt] (103.19pt,65.35pt) -- (100.95pt,62.15pt);
\draw[line width=0.70pt] (106.02pt,63.40pt) -- (103.83pt,60.17pt);
\draw[line width=0.70pt] (109.05pt,61.39pt) -- (106.93pt,58.12pt);
\draw[line width=0.70pt] (112.21pt,59.38pt) -- (110.15pt,56.07pt);
\draw[line width=0.70pt] (115.14pt,57.58pt) -- (113.13pt,54.24pt);
\draw[line width=0.70pt] (118.34pt,55.70pt) -- (116.39pt,52.32pt);
\draw[line width=0.70pt] (120.95pt,54.22pt) -- (119.05pt,50.82pt);
\draw[line width=0.70pt] (124.33pt,52.37pt) -- (122.50pt,48.94pt);
\draw[line width=0.70pt] (127.78pt,50.57pt) -- (126.02pt,47.11pt);
\draw[line width=0.70pt] (131.01pt,48.96pt) -- (129.31pt,45.47pt);
\draw[line width=0.70pt] (134.04pt,47.52pt) -- (132.40pt,44.00pt);
\draw[line width=0.70pt] (137.13pt,46.11pt) -- (135.55pt,42.56pt);
\draw[line width=0.70pt] (140.37pt,44.69pt) -- (138.85pt,41.12pt);
\draw[line width=0.70pt] (143.86pt,43.24pt) -- (142.41pt,39.64pt);
\draw[line width=0.70pt] (147.02pt,42.00pt) -- (145.63pt,38.37pt);
\draw[line width=0.70pt] (150.33pt,40.75pt) -- (149.00pt,37.11pt);
\draw[line width=0.70pt] (153.42pt,39.65pt) -- (152.15pt,35.98pt);
\draw[line width=0.70pt] (156.74pt,38.53pt) -- (155.53pt,34.84pt);
\draw[line width=0.70pt] (160.62pt,37.29pt) -- (159.49pt,33.58pt);
\draw[line width=0.70pt] (164.15pt,36.25pt) -- (163.08pt,32.52pt);
\draw[line width=0.70pt] (167.55pt,35.30pt) -- (166.55pt,31.55pt);
\draw[line width=0.70pt] (170.49pt,34.53pt) -- (169.54pt,30.77pt);
\draw[line width=0.70pt] (174.10pt,33.65pt) -- (173.22pt,29.88pt);
\draw[line width=0.70pt] (177.87pt,32.81pt) -- (177.06pt,29.02pt);
\draw[line width=0.70pt] (181.26pt,32.12pt) -- (180.52pt,28.31pt);
\draw[line width=0.70pt] (184.95pt,31.43pt) -- (184.27pt,27.61pt);
\draw[line width=0.70pt] (188.40pt,30.84pt) -- (187.79pt,27.01pt);
\draw[line width=0.70pt] (192.18pt,30.28pt) -- (191.64pt,26.43pt);
\draw[line width=0.70pt] (195.79pt,29.80pt) -- (195.32pt,25.95pt);
\draw[line width=0.70pt] (199.20pt,29.41pt) -- (198.79pt,25.55pt);
\draw[line width=0.70pt] (202.50pt,29.09pt) -- (202.16pt,25.22pt);
\draw[line width=0.70pt] (205.78pt,28.82pt) -- (205.50pt,24.95pt);
\draw[line width=0.70pt] (209.52pt,28.59pt) -- (209.31pt,24.71pt);
\draw[line width=0.70pt] (213.31pt,28.41pt) -- (213.17pt,24.53pt);
\draw[line width=0.70pt] (216.95pt,28.31pt) -- (216.88pt,24.43pt);
\draw[line width=1.02pt] (64.41pt,94.69pt) -- (57.43pt,87.60pt);
\draw[line width=1.02pt] (57.43pt,87.60pt) -- (74.61pt,70.58pt);
\draw[line width=0.93pt] (74.61pt,70.58pt) -- (81.14pt,77.87pt);
\draw[line width=0.90pt] (72.61pt,85.97pt) -- (66.12pt,78.98pt);
\draw[line width=2.34pt] (36.54pt,232.15pt) arc[start angle=180.21, end angle=270.02, radius=183.81pt];
\draw[line width=0.81pt] (33.10pt,232.18pt) arc[start angle=180.09, end angle=270.06, radius=187.10pt];
\draw[line width=0.81pt] (15.89pt,232.17pt) arc[start angle=180.26, end angle=269.91, radius=204.82pt];
\draw[line width=0.84pt] (11.69pt,232.16pt) arc[start angle=180.37, end angle=269.89, radius=209.12pt];
\node[inner sep=0pt] at (8.65pt,239.45pt) {\normalsize B};
\node[inner sep=0pt] at (220.05pt,246.60pt) {\normalsize A};
\node[inner sep=0pt] at (0.00pt,225.15pt) {\normalsize H};
\node[inner sep=0pt, rotate=92.6] at (23.63pt,223.66pt) {\normalsize 5};
\node[inner sep=0pt, rotate=97.7] at (26.03pt,206.90pt) {\normalsize 10};
\node[inner sep=0pt, rotate=102.6] at (29.38pt,189.77pt) {\normalsize 15};
\node[inner sep=0pt, rotate=107.6] at (33.19pt,173.79pt) {\normalsize 20};
\node[inner sep=0pt, rotate=112.6] at (39.17pt,157.95pt) {\normalsize 25};
\node[inner sep=0pt, rotate=117.6] at (46.77pt,141.94pt) {\normalsize 30};
\node[inner sep=0pt, rotate=122.5] at (55.23pt,127.40pt) {\normalsize 35};
\node[inner sep=0pt, rotate=127.5] at (64.21pt,113.71pt) {\normalsize 40};
\node[inner sep=0pt, rotate=132.4] at (75.45pt,100.92pt) {\normalsize 45};
\node[inner sep=0pt, rotate=137.4] at (87.01pt,88.02pt) {\normalsize 50};
\node[inner sep=0pt, rotate=142.5] at (100.75pt,76.91pt) {\normalsize 55};
\node[inner sep=0pt, rotate=147.5] at (114.94pt,67.65pt) {\normalsize 60};
\node[inner sep=0pt, rotate=152.5] at (129.64pt,58.53pt) {\normalsize 65};
\node[inner sep=0pt, rotate=157.5] at (145.08pt,51.69pt) {\normalsize 70};
\node[inner sep=0pt, rotate=162.5] at (161.73pt,45.58pt) {\normalsize 75};
\node[inner sep=0pt, rotate=167.5] at (177.59pt,40.72pt) {\normalsize 80};
\node[inner sep=0pt, rotate=172.5] at (194.73pt,38.02pt) {\normalsize 85};
\node[inner sep=0pt, rotate=177.5] at (211.84pt,37.31pt) {\normalsize 90};
\node[inner sep=0pt] at (26.35pt,138.85pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (61.10pt,75.10pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (74.05pt,78.25pt) {\normalsize L};
\node[inner sep=0pt] at (130.90pt,35.20pt) {\normalsize K};
\node[inner sep=0pt] at (13.00pt,29.10pt) {\normalsize Z};
\node[inner sep=0pt] at (6.45pt,4.25pt) {\normalsize D};
\node[inner sep=0pt] at (220.50pt,0.00pt) {\normalsize G};\end{tikzpicture}\end{center}

\ArRep{215}He said: Make a square brick of copper, stone, or wood, two cubits on a side. The larger it is, the more accurate it is. This is the brick ABGD. We take point A as center and describe about it the arc BG to the measure of AB, AG. We divide the arc into ninety divisions to match the degrees of the quarter circle, with lines passing through the center and through the divisions marked on the arc. Between the degrees we mark as many minutes as we can. The face of the brick must be smooth and exactly flat, neither sloping nor uneven, so that the divisions on it are true.

Then we take two copper pegs of equal size, turned on the lathe and pointed at the ends. We fix one at the center of point A and the other at the center of point G. We will already have found the meridian line, which is line HZ. We drop the plumb line from the tip of the rod at center A to the tip of the peg at center G, so that neither the face of the brick nor its mounting tilts. The face with the marks and divisions will then face east, and the side with AB will point south. We observe the shadow at noon and find each day where the shadow of the peg at center A falls among the divisions of the quarter circle. We make a piece of copper that follows the curve of arc BG, the piece Ṭ. We put a line down its middle, the line at Ṭ. The piece is to go under the shadow to show where it falls among the degrees, so that we have no trouble making it out. Line Ṭ lies midway across the width of the peg's shadow, so that we can tell on which line of the divisions, in degrees or minutes, it falls. From this we can find the limits of the sun's distance from our zenith in summer and winter. Let point Ḥ be the summer limit and point K the winter limit. Then arc KḤ is the arc between the two solstices, and its midpoint is the mark L. Whenever the sun passes through the point of the vernal or autumnal equinox, the shadow of the peg at A falls on point L of the curve BG. \Ar{216}From this we can always find the sun's distance from the zenith point each day and its altitude above the horizon, inshallah, exalted be He, and success comes from God. The brick must also be made evenly square, and its count must agree with that of a right angle, inshallah, exalted be He.\footnote{For G the codex has B, here and below; “the rod” is, Nallino thinks, the peg; for “the south” the codex has “the qibla”, and for “autumnal” “winter” (Nallino). Nallino takes “which is the line H Z” for a wrong addition of the codex, which Plato of Tivoli has too: in the codex's figure H and Z stand near B and D, and the meridian line, along which the brick stands, can only be A B. The noon zenith distances of the two solstices are the latitude less and more the obliquity, so that the arc K Ḥ is twice the obliquity and L stands at the latitude of the place; Ptolemy found the arc between the solstices with this instrument (\emph{Almagest} I 12).}

Here is the figure of the long alidade.\footnote{The long alidade is Ptolemy's parallactic instrument (\emph{Almagest} V 12); other Arabs call it “the one with two branches” (Nallino's commentary).}
\par\begin{center}\begin{tikzpicture}\draw[line width=2.19pt] (21.77pt,234.33pt) circle[radius=3.87pt];
\draw[line width=1.41pt] (22.07pt,65.60pt) circle[radius=2.94pt];
\draw[line width=1.26pt] (21.55pt,234.20pt) -- (107.71pt,86.96pt);
\draw[line width=1.23pt] (24.19pt,65.40pt) -- (212.81pt,114.09pt);
\draw[line width=0.99pt] (27.58pt,66.28pt) -- (26.89pt,68.95pt);
\draw[line width=1.14pt] (33.04pt,67.69pt) -- (32.31pt,70.50pt);
\draw[line width=0.99pt] (38.81pt,69.18pt) -- (38.04pt,72.14pt);
\draw[line width=1.11pt] (44.35pt,70.61pt) -- (43.61pt,73.45pt);
\draw[line width=0.99pt] (49.37pt,71.90pt) -- (48.23pt,76.32pt);
\draw[line width=0.99pt] (54.84pt,73.32pt) -- (54.12pt,76.13pt);
\draw[line width=0.99pt] (60.12pt,74.68pt) -- (59.37pt,77.58pt);
\draw[line width=0.99pt] (65.78pt,76.14pt) -- (65.04pt,79.02pt);
\draw[line width=0.99pt] (71.63pt,77.65pt) -- (70.89pt,80.53pt);
\draw[line width=0.99pt] (77.20pt,79.09pt) -- (76.08pt,83.42pt);
\draw[line width=1.11pt] (82.96pt,80.57pt) -- (82.21pt,83.48pt);
\draw[line width=1.11pt] (88.06pt,81.89pt) -- (87.31pt,84.80pt);
\draw[line width=1.11pt] (93.85pt,83.38pt) -- (93.10pt,86.29pt);
\draw[line width=1.11pt] (99.39pt,84.82pt) -- (98.64pt,87.75pt);
\draw[line width=1.05pt] (103.99pt,86.00pt) -- (102.91pt,90.19pt);
\draw[line width=0.87pt] (110.08pt,87.57pt) -- (109.41pt,90.19pt);
\draw[line width=1.11pt] (115.65pt,89.01pt) -- (114.95pt,91.74pt);
\draw[line width=0.99pt] (121.09pt,90.42pt) -- (120.38pt,93.18pt);
\draw[line width=1.02pt] (127.00pt,91.94pt) -- (126.27pt,94.76pt);
\draw[line width=0.99pt] (131.80pt,93.18pt) -- (130.68pt,97.51pt);
\draw[line width=0.87pt] (137.68pt,94.70pt) -- (136.95pt,97.52pt);
\draw[line width=1.11pt] (143.24pt,96.13pt) -- (142.49pt,99.01pt);
\draw[line width=1.11pt] (149.13pt,97.66pt) -- (148.37pt,100.62pt);
\draw[line width=0.87pt] (154.15pt,98.95pt) -- (153.42pt,101.77pt);
\draw[line width=1.11pt] (159.81pt,100.41pt) -- (158.70pt,104.71pt);
\draw[line width=0.99pt] (165.33pt,101.84pt) -- (164.64pt,104.51pt);
\draw[line width=1.11pt] (170.44pt,103.16pt) -- (169.70pt,106.03pt);
\draw[line width=1.11pt] (175.88pt,104.56pt) -- (175.10pt,107.55pt);
\draw[line width=1.23pt] (181.31pt,105.96pt) -- (180.57pt,108.84pt);
\draw[line width=1.23pt] (187.33pt,107.52pt) -- (186.20pt,111.90pt);
\draw[line width=0.98pt] (50.94pt,183.97pt) -- (54.71pt,186.17pt);
\draw[line width=1.12pt] (52.09pt,182.01pt) -- (55.85pt,184.21pt);
\draw[line width=1.28pt] (54.46pt,186.59pt) -- (56.14pt,183.73pt);
\draw[line width=1.10pt] (82.00pt,130.89pt) -- (85.54pt,132.96pt);
\draw[line width=1.08pt] (83.08pt,129.05pt) -- (86.62pt,131.12pt);
\draw[line width=1.16pt] (85.27pt,133.43pt) -- (86.89pt,130.65pt);
\draw[line width=1.32pt] (21.96pt,244.58pt) -- (21.96pt,239.70pt) -- (21.78pt,236.30pt) -- (21.78pt,227.70pt) -- (21.90pt,207.70pt) -- (21.96pt,187.70pt) -- (22.02pt,167.70pt) -- (22.14pt,147.70pt) -- (22.14pt,127.70pt) -- (22.14pt,107.70pt) -- (22.08pt,87.70pt) -- (22.08pt,73.70pt) -- (22.27pt,67.40pt) -- (22.01pt,61.20pt) -- (22.13pt,57.70pt) -- (22.25pt,53.70pt) -- (22.25pt,49.70pt) -- (22.31pt,45.70pt) -- (22.31pt,39.70pt) -- (22.37pt,35.70pt) -- (22.37pt,32.23pt);
\draw[line width=1.14pt] (5.14pt,42.24pt) -- (39.59pt,42.43pt) -- (39.66pt,21.14pt) -- (5.39pt,20.92pt) -- (5.14pt,42.24pt) -- (39.59pt,42.43pt);
\fill (21.61pt,234.41pt) circle[radius=1.75pt];
\fill (22.33pt,65.42pt) circle[radius=1.43pt];
\fill (22.16pt,32.23pt) circle[radius=1.59pt];
\node[inner sep=0pt] at (16.50pt,223.85pt) {\normalsize Z};
\node[inner sep=0pt] at (15.70pt,75.15pt) {\normalsize Ṭ};
\node[inner sep=0pt] at (108.60pt,78.15pt) {\normalsize L};
\node[inner sep=0pt] at (187.00pt,99.85pt) {\normalsize K};
\node[inner sep=0pt] at (209.90pt,104.90pt) {\normalsize M};
\node[inner sep=0pt] at (0.00pt,46.95pt) {\normalsize A};
\node[inner sep=0pt] at (45.05pt,45.45pt) {\normalsize D};
\node[inner sep=0pt] at (30.80pt,31.40pt) {\normalsize Ḥ};
\node[inner sep=0pt] at (8.20pt,0.10pt) {\normalsize B};
\node[inner sep=0pt] at (43.10pt,0.00pt) {\normalsize G};\end{tikzpicture}\end{center}

He said: We take three straight wooden rulers with squared faces and draw a line down the middle of the face of each, running its length. We show the lines that run down the middles of the rulers in this figure: ruler ZḤ, ruler ZL, and ruler ṬM. We mark Ṭ on the line of ruler ZḤ, make line ZṬ five cubits, and fasten the remaining length ṬḤ of the ruler firmly into a stone or column, so that it will not shift, change, or work loose. Then we take the second ruler, which is smaller than the third, and make its line ZL equal to line ZṬ. Across its width where it passes over the face of ruler ZṬ we put two copper sights of equal size, like the sight of an astrolabe. We mount them firmly on the face of the ruler and make two holes at their centers, one opposite the other. We mount one of the sights near point Z and the other near point L. We drill through these two rulers at mark Z, pass a pivot through them, and fasten it as we fasten the pivot of an astrolabe, so that we can move ruler ZL north and south as we wish, without wobble, play, or twisting. Then we take ruler ṬM and make its line ṬK equal to each of the lines ZṬ and ZL. We divide line ṬK into thirty parts and divide between the parts into as many minutes as we can, making the divisions true and equal in size. We divide line KM, \Ar{217}the rest of the ruler, to the same measure, making as few or as many divisions as we wish, up to the full halved chord of forty-five degrees, so that the greatest extent of the divisions on line ṬM is about forty-two and a half parts. We cut away what remains of the ruler. Then we drill two round holes through rulers ZṬ and ṬM at point Ṭ, as we drilled the first two. We pass a pivot through them and fasten it as we fit the pivot of an astrolabe, so that we can move ruler ṬM wherever we wish to the north or south, and it neither works loose nor wobbles.\footnote{Nallino expects “the smallest of the three”, as Plato of Tivoli has; for “these two rulers” the codex has “these two sights”. The cubit of the astronomers is the common cubit of 24 digits, about half a meter (Nallino).}

In ruler ṬM, starting from line ṬM, we cut a notch across half its width, in its upper, outer half, to half the thickness of the ruler along the whole length. Likewise we notch the end of ruler ZL to the measure of half the thickness of ruler ṬM and its width. We trim the corners of the squared end of ruler ZL a little at a time on both sides so that it can turn and move easily and smoothly along line ṬM, and so that the faces of the two rulers on the side where we cut the notches lie in one plane, neither rising above the other nor jutting out over it. Then we turn column ABGD, in which we have fastened ruler ZṬḤ, until it stands with line BG of its square base on the meridian line and the plumb line when lowered from point Z falls on point Ṭ, so that the ruler stands at right angles. The face of the ruler stands upright on the meridian line, set true to it and facing east, and so do the two sights mounted on the second ruler. The divisions on ruler ṬM also face east. They are marked along the length of one half of the ruler, the notch having been cut in the other half.\footnote{For Z the codex has D (Nallino).}

When the sun passes over the meridian line, we move the ruler with the two sights toward north and south until the upper sight shades the whole of [the lower sight] and the sun's ray passes from the hole in the upper sight into the hole in the lower sight. At the same time we extend ruler ṬM and move it toward north and south until we bring line ṬM across the width of the notched ruler into contact with point L of ruler ZL, which we can do because of the two notches we have cut. We see which number on the divided ruler ṬM point L falls on. We enter that in the table of halved chords and take its arc. We double whatever arc comes out, and what it comes to is the sun's distance from the zenith point, if the numbering of the ruler begins at point Ṭ. Likewise, if we divided line ṬK into sixty parts to match the radius, and divided line KM up to the full eighty-five parts, then took the number on which point L falls, found its half, took the arc of that, and doubled whatever arc came out, it would come to the same thing.\footnote{The bracketed words are supplied by Nallino. Ṭ L is the chord of the sun's zenith distance in a circle whose radius Z Ṭ is 30 parts, so that its length is the halved chord, in the table of radius 60, of half the zenith distance; at 90° from the zenith it is 42.4 parts, and with Z Ṭ of 60 parts 84.9, whose half is entered in the table. Ptolemy marks the scale on the upright ruler and refers the third ruler to it; al-Battānī marks it on the third ruler itself, as Regiomontanus was later to do (Nallino's commentary).}

An observation with this \Ar{218}ruler comes out more accurate because it is made from a circle ten cubits in diameter. Likewise, if we made ruler ZL twice as long, or less, extending it to mark ʿ, and mounted the sight near Z at ʿ, the distance between the two sights would be greater, and for that reason it would be more accurate. With these rulers the altitude can be taken at any time if ruler ZḤ is fitted firmly into column ABGD, so that we can turn it toward the different parts of the horizon, wherever on the horizon the sun is. Likewise, if we need to take with them the altitude of the moon and of other stars, we know how great the altitude is when we subtract the arc of distance from the zenith from ninety. It is what remains from the zenith to ninety once the arc of distance is subtracted from it, inshallah.
\UnitHead{Chapter A}{57A}{On finding from the tables the beginnings of the years and months of the Arabs used for dating}{\footnote{Eight short chapters without numbers follow chapter 57 in the Escorial codex; Nallino marks them A to H. Plato of Tivoli has none of them. Nallino holds them genuine except D and probably F: A, B and C complete chapter 32, at whose end al-Battānī promised them, E is announced at the end of chapter 53 and H in chapter 42, and they explain al-Battānī's own tables, beside which some of them probably once stood (Nallino's commentary).}}{A. On finding from the tables the beginnings of the years and months of the Arabs used for dating}

He said: If you want to know the sign of the year you are in among the years of the Arabs, which are the years of the Hijra, see how far the years of the Hijra exceed two hundred and ten years. Subtract two hundred and ten at a time and work with what remains below that, for every two hundred and ten years they return to their original pattern, always and forever. Once you know the number of years you have, counting the year you are in even if only one day of it has begun, look for the same number in the number columns of the tables of collected years and take the sign of the year opposite it. If you do not find the number you have among the collected years, look for the nearest number below it. Wherever you find that number, take the sign of the year beneath it. Then see how many years are left up to the year you are in. Enter that number in the column of single years, take the sign of the year beneath it, and add it to the first sign you kept from opposite the collected years. If the sum is greater than seven, subtract seven from it. What you have left is the sign of the year you want. If the number you entered was in the collected years and you have nothing left to enter in the single years, always add one to the number you find under the collected years. Or, if you like, take from the collected years the number thirty below the total you had, take what is opposite thirty in the single years, and add the two. Either way you will get the right result, which is the \Ar{219}sign of the year you are in. Count that number starting with Sunday. The day your count falls on is the day the year begins, the first day of Muḥarram of that year. If you want another of the months, take the sign of the month you want from the table of months and add it to the sign of the year. If the sum is greater than seven, subtract seven from it. Count what remains, or what you had if it came to less than seven, starting with Sunday. When the count is complete, it will stop at the name of the day with which the month you want begins. Follow this reckoning in finding the motions of the planets in the tables drawn up for the era of the Arabs, and pay no attention to any other reckoning, whether it gives more or less.\footnote{The sign of a year is the day of the week of its first day, counted from Sunday as 1. A common Arab year of 354 days moves it on by 4, a leap year of 355 days by 5, thirty years by 5, and so 210 years by 35, a whole number of weeks; for the astronomers the epoch of the Hijra was a Thursday, so that the sign of the first year is 5. The signs of the collected years are one less, since they count from a year before the Hijra, and so one is added when they are used alone (Nallino's commentary). The words “your count falls on” are partly eaten by worms in the codex (Nallino).}

If you want to know the leap years of the Arabs, subtract thirty at a time from the years of the Hijra and compare what remains with these letters. Any year that matches one of these letters is a leap year, and any that does not is not a leap year. The letters are 2, 5, 7, 10, 13, 16, 18, 21, 24, 26, and 29. I will show this in the single years of the Arabs in the table for finding the signs, inshallah, exalted be He. Success comes from God and from no other.\footnote{The letters are numerals. Nallino restores 7, 18 and 26, the leap years of almost all the Arab astronomers and of civil use, for the codex's 8, 19 and 27, which contradict the signs of the years in al-Battānī's own tables and may come from Ḥabash (Nallino's commentary). Eleven leap years in thirty make 10631 days.}
\UnitHead{Chapter B}{57B}{On finding the beginnings of the Roman months from the era of Dhū l-Qarnayn, divided by 28 with a year added}{}{B. On finding the beginnings of the Roman months from the era of Dh\81\153 l-Qarnayn, divided by 28 with a year added}

He said: If you want to find the beginning of any Roman month and on which day of the week it falls, take the years of Dhū l-Qarnayn, including the year you are in from the beginning of Aylūl, even if only one day of it has begun. Add one year to that, as a rule that always holds. From the resulting number subtract twenty-eight at a time. What remains is less than twenty-eight or is twenty-eight. Look for the same number in the tables of single Roman years and take what stands opposite it in the row for the Roman month you want. What you get is the sign of the month you want. Count it off from Sunday. At that number you will reach the name of the day with which that month begins. The first of Aylūl is the first day of the year. You can tell a leap year from the mark you find opposite the month of Subāṭ, for you will find a leap year marked there every four years, inshallah.\footnote{“That always holds” renders Nallino's conjecture “\AR{ماضيًا}” for the codex's meaningless “\AR{ماصلا}”, here and in C. A common Roman year of 365 days moves the day of the week on by 1 and a leap year by 2, so that after 28 years, 10227 days or 1461 weeks, the signs of the months return in the same order. Nallino holds the rule false: adding a year to the given years would be right if every Roman year were common, but after a leap year the sign grows by two, so that the rule fails whenever the given year is a leap year; one should enter the table with the given year and add one to its sign (Nallino's commentary).}
\UnitHead{Chapter C}{57C}{On finding dates in the eras of the Arabs and the Romans, and finding each from the other, from these tables}{\Ar{220}}{C. On finding dates in the eras of the Arabs and the Romans, and finding each from the other, from these tables}

He said: If you want to find the date in the Roman era from the date in the era of the Hijra, look among the years of the Hijra marked in the first columns for the number of years you have. Wherever you find the same number, take what is beneath it: the number of Roman years in the table in which the years of Dhū l-Qarnayn are marked, and the number of days elapsed in the month marked below the years. Note the years, the complete months, and the elapsed days of the Roman month that this gives you. These are the years of Dhū l-Qarnayn that have passed, counting the year you are in, and the day reached in the Roman month as of the first day of Muḥarram of the Hijra year you are in. Find which day of the week it falls on by taking from beneath that Hijra year the number of the weekday in the table labeled “First of Muḥarram.” This is the day reached in the Roman month you found in the table, and it agrees with the era we set out at the beginning of the book. If you want a Roman month other than that one, starting from the Arab month you are in, find on which day of the week the first of the Arab month you want falls. To do this, take the number of days by which you found the first of Muḥarram and add to it the sign of the Arab month you want, as marked in the table of signs of the Arab months. If it is greater than seven, subtract seven from it, and count what falls short of seven starting with Sunday. The day you reach is the first day of the Arab month you wanted. Find how many days of that month have passed from its beginning. Then take the days from the first of Muḥarram up to the day you want in that month, counting for each month of the year that has passed the number of its days, one month of thirty days and one of twenty-nine. From the total of these days, including the days that have passed of the month you wanted, subtract one day. To what remains add the days elapsed in the Roman month you found in the table. Count the result off from the first of that Roman month, subtracting for each month the number of its days. The day at which the count ends, in the month in which that number falls, is the day you are in of the Roman month of the year you found in the table \Ar{221}among the years of Dhū l-Qarnayn, until you come to Aylūl. If as much as one day of Aylūl has begun, add another year to the years of Dhū l-Qarnayn. If the year is a leap year and the count reaches Subāṭ, allow twenty-nine days for it in that year. You can tell a leap year from the mark set down in the table for the signs of the Roman months.\footnote{The era set down at the beginning of the book is that of chapter 32.}

Likewise, from the date in the Roman era you can find the day of the Arab month you are in, in the Hijra year you are in. Look in this table in the column of the years of Dhū l-Qarnayn and take what stands opposite the year of Dhū l-Qarnayn you are in for the days elapsed in the Roman month. The first of Muḥarram of the Hijra year you are in falls on that day of the month. Keep it in mind. Then take the days remaining in that Roman month and add the months and days you have after that month up to the day you want, taking the number of days in each month. Add one day to the total, as a rule that always holds. Then count off the sum from Muḥarram, subtracting for each month the number of its days. The day you reach is the day of the Arab month you are in, in the Hijra year you found, until you reach Muḥarram. When you reach it and one day of it begins, add another year to the years of the Hijra you have. This is how you are to reckon dates, inshallah.
\UnitHead{Chapter D}{57D}{On finding the direct motion, stations, and retrogradation of the planets, and how they traverse their epicycles}{}{D. On finding the direct motion, stations, and retrogradation of the planets, and how they traverse their epicycles}

He said: Of the planets, Saturn travels in direct motion from the highest point of its epicycle for one hundred and eighteen days and a half. Then it is stationary for two days and a half and a quarter and an eighth, then goes backward in its motion for one hundred and thirty-five days and a third and a quarter. It is then stationary a second time for as long as at its first station and then travels in direct motion as it did at first, until it returns to the highest point of its epicycle. So it takes a total of three hundred and seventy-eight days and two hours to traverse the epicycle, approximately. When its corrected anomaly is from 0 to 112° 45′, it is in direct motion. When it goes beyond that, up through 115° 29′, it is stationary. When it goes beyond that, up through 244° 31′, it is retrograde. When it goes beyond that, up through 247° 15′, it is stationary, and up to the end of the revolution it is in direct motion, inshallah. \Ar{222}Jupiter travels in direct motion from the highest point of its epicycle for one hundred and thirty-seven days and a half. Then it is stationary for three days and a quarter and a fifth, then goes backward in its motion for one hundred and seventeen days. It is then stationary a second time, as at the first station, and then travels in direct motion as it did at first. So it takes a total of three hundred and ninety-nine days less two hours to traverse its epicycle, approximately. When its corrected anomaly is from 0 to 124° 5′, it is in direct motion; up through 127° 11′ it is stationary; up through 232° 49′ it is retrograde; up through 235° 55′ it is stationary; and up to the end of the revolution it is in direct motion.\footnote{The stretches given here add up to 378 days and 8 hours, because each of them is rounded. The whole period is 378 days and 2 hours, as the text says.}

Mars moves in direct motion from the highest point of its epicycle for three hundred and forty-one days and a fifth, then is stationary for twenty-five days and a third, then moves retrograde for forty-six days and two thirds of a day, then is stationary a second time for as long as at its first station, and then again moves in direct motion for as long as at first. So the total time it takes to go around its epicycle is seven hundred and eighty days less a tenth of a day, approximately. When its corrected anomaly is from 0 to 157° 33′, it is in direct motion; up to 169° 14′ it is stationary; up to 190° 46′ it moves retrograde; up to 202° 27′ it is stationary; and up to the end of the revolution it is in direct motion. Venus moves from the highest point of its epicycle in direct motion for two hundred and sixty-nine days and half a sixth of a day, then is stationary for four days, then moves retrograde for thirty-seven days and four fifths of a day, then is stationary a second time for as long as at its first station, and then resumes direct motion for as long as at first. So the total time it takes to go around its epicycle is five hundred and eighty-three days, two thirds of a day, and a quarter of a day, approximately. When its corrected anomaly is from 0 to 165° 53′, it is in direct motion; up to 168° 21′ it is stationary; up to 191° 39′ it moves retrograde; up to 194° 7′ it is stationary; and up to the end of the revolution it is in direct motion.

The Scribe moves in direct motion from the highest point of its epicycle for forty-six days, a third, and a quarter of a day, then is stationary for close to twenty hours, then moves retrograde for twenty-one days and a tenth of a day, then is stationary a second time for as long as at its first station, and then resumes direct motion for as long as at first. So the total time it takes to go around its epicycle is one hundred and fifteen days, a half, a quarter, and an eighth of a day, approximately. When its corrected anomaly is from 0 to 144° 40′, it is in direct motion; up to 147° 13′ it is stationary; up to 212° 47′ it moves retrograde; up to 215° 20′ it is stationary; and up to the end of the revolution it is in direct motion. And God knows best.\footnote{The Scribe is Mercury, a name used by the western Arabs, as in the passage interpolated into chapter 50. Schiaparelli, in Nallino's commentary, takes the chapter for an interpolation that misreads the tables of the stations of the planets, Ptolemy's in \emph{Almagest} XII and al-Battānī's own: the anomaly of the first station changes with the place of the epicycle on the eccentric, from 112;45 for Saturn when the epicycle is at the apogee to 115;29 at the perigee, and the chapter makes that range a stay, which for Mars becomes 25⅓ days. Ptolemy's and al-Battānī's own rule for the stations is that of chapter 46. Nallino corrects the numbers only to the interpolator's meaning, taking the anomalies from al-Battānī's tables of the stations and dividing them by the mean daily motion in anomaly; the codex has 112;44 and 247;14 for Saturn, 116 days, 369 days and 235;0 for Jupiter, 24⅓ days, 700 in words (with 780 in numerals above), 167;32 and 202;26 for Mars, 3 days and 483 days for Venus, and 215;0 for Mercury. Each count of days is the arc of anomaly divided by 360 parts in the days of the whole period, to within about a tenth of a day, and the periods are the synodic periods of the planets.}
\UnitHead{Chapter E}{57E}{On finding the times and ascendants of the revolutions of the years, and how much the planets’ means at those revolutions exceed their means at the root, using the tables set out for that purpose at the end of the book}{\Ar{223}}{E. On finding the times and ascendants of the revolutions of the years, and how much the planets\9040\031 means at those revolutions exceed their means at the root, using the tables set out for that purpose at the end of the book}

He said: Whenever you want to find the times and ascendants of the revolutions of the years, and how much the means at those revolutions exceed the planets’ means at the root, take the whole years that have elapsed since the nativity, from the year of the root to the year of the revolution. You should already know the sun’s mean and true positions at the root. Then look for that number of whole years in the table of collected Roman years. Take the times of ascension you find beneath that number, or beneath the nearest smaller number, and keep them. Then enter the table of single years with the number of years you have left, take the corresponding times there too, and add them to the first. Subtract a full circle if the sum exceeds a full circle, then keep what you have and divide it by 15. The result is in equal hours; add these to the hours of computation at the root. If the hours come to more than twenty-four, subtract twenty-four and add one day to the days elapsed in the month at the root; if they come to less than twenty-four, use them as they are. Once you have the days elapsed in the month and the hours, check: if the year is a leap year and Subāṭ has already passed, subtract one day from the days elapsed in the month; if it is not a leap year, subtract nothing. Then compute the sun’s position for that date in that year: the mean of the sun will come out the same as the first mean at the root. Correct it with the equation, according to the position of its apogee in the year of the revolution. If the sun’s true position comes out the same as the first, that is enough; otherwise find how much it exceeds the first or falls short of it, and divide that excess or shortfall by the sun’s variable hourly motion. Add the hours you get to the hours of computation if the second position of the sun is less than the first, and subtract them if it is greater. Then convert the hours of computation you now have to hours of irregular days. To do that, look at the entry opposite the sun’s degree in the equation of the days set out for the right sphere, find its value in equal hours, and add it to the hours of computation. The total gives the hours for the time of the revolution. Multiply these by fifteen, add to the result the ascensions of the sun’s degree in the right sphere, and use that to find the ascendant and the middle of the sky as usual. Then enter the tables of the motion of the moon and the planets in the years of revolution with the number of whole years, and take the corresponding entries.\footnote{The words “that is enough” are added for the sense. The equation of the days is added here to turn the mean hours into true ones, as the rule of chapter 34 requires, which subtracts it to turn true hours into mean; chapter 53 has “subtract”. To be added to the ascensions the hours must be multiplied by fifteen; the text, and Nallino's translation, have “divide”. These tables are on ff. 239v–240r of the codex (chapter 53).}

Now for what you get \Ar{224}as increases in the means of the planets and the node. For the moon, its anomaly, and the node, add what you get for each to its mean at the root. For each of the three superior planets, add the increase to its mean at the root and subtract it from its anomaly at the root. For Venus and Mercury, add what you get for each to its anomaly at the root. As for their means, they are the same as the mean of the sun. Once you have done this, compute their positions as usual. Know that the times of the revolutions decrease by one day every one hundred and six years. So whenever you go past one hundred and six years, always subtract one day from the days elapsed in the month at the root, inshallah. This does not come up for nativities. It comes up only in the lifetimes of cities, dynasties, and religions, when their revolutions are needed, inshallah, exalted is He.\footnote{For 106 the codex has “a hundred and sixty”, twice (Nallino's notes to the Arabic; his Latin notes give 166). The year of the revolution, 365 days 5 hours 46 minutes 24 seconds, is 13 minutes 36 seconds shorter than the Roman year, which in 106 years make a day (chapter 53).}
\UnitHead{Chapter F}{57F}{On directing degrees from wherever you wish to wherever you like, approximately}{}{F. On directing degrees from wherever you wish to wherever you like, approximately}

Know that this is the direction Ptolemy explained in his account of the direction of the haylāj. He called the ascensions in it al-jūy-rāst, saying ‘al-jūy-rāst of Capricorn’ for the ascensions in the right sphere and ‘al-jūy-rāst of the locality’ for the ascensions of the locality. This is the correction for the degrees’ distance from the cardines, inshallah, exalted is He.\footnote{Nallino takes this chapter for spurious: it repeats chapter 55 more briefly, leaves out the planets with latitude and uses words and turns foreign to al-Battānī, found otherwise among the arithmeticians of western Africa and Spain. \emph{Jūy-rāst} is Persian, “right ascension”: rāst is “right”; the codex always has “\AR{جواراسب}”. The one printed Arabic text in which Nallino found the word gives it for the ascensions of the right sphere, and Kūshyār's tables “by the jūy-rāst” are right ascensions counted from the beginning of Capricorn, so that its use here for the ascensions of a town seems false. “The direction” of the haylāj follows Nallino's later reading “\AR{تسيير}” for “\AR{تسيُّر}” (Nallino's commentary).}

He said: If you want to direct a degree to some position, look at the degree you want to start from, which is the first degree, and at the second degree you want to reach, which is the other. Then subtract the ascensions of the first degree in the right sphere from the ascensions of the second degree in the right sphere. What is left is the first residue; keep it. Then subtract the ascensions of the first degree in the clime from the ascensions of the second degree in that clime, just as you did at first with the ascensions in the right sphere. What is left is the second residue; keep it too. Then take the excess of one residue over the other and see which of the two has the excess, the first residue or the second. Keep it and mark it with its name: it is the difference of the two residues. Then take the distance of the first degree from the degree of the cardine before it. If the cardine before it is the tenth, express this distance as a fraction of half the arc of the day, and take that fraction of the difference of the two residues. What you get is the share. Then see: if the excess belongs to the first residue, subtract the share from the first residue; if the excess belongs to the second residue, add the share to the first residue. What you get for the first residue after adding \Ar{225}to it or subtracting from it is the number of degrees of the direction, inshallah. If the cardine before it is the fourth, take the distance between the degree you start from and the degree of the fourth, express it as a fraction of half the arc of the night, and take that fraction of the difference of the two residues. What you get is the share. Then see: if the excess belongs to the first residue, subtract the share from the first residue; if the excess belongs to the second residue, add the share to it—I mean, to the first residue. What you get for the first residue after adding to it or subtracting from it is the number of degrees of the direction.\footnote{“Express as a fraction of” and “that fraction” render “name from” and “that name”, technical words of the arithmeticians of western Africa and Spain for dividing a smaller number by a greater: the rule takes the difference of the residues times the distance divided by half the arc of the day, that is, times the seasonal hours of the distance divided by 6, as in chapter 55 (Nallino's commentary). The tenth and the fourth are the cardines of the middle of the sky and of the earth, the beginnings of the tenth and the fourth house.}

If the cardine before it is the ascendant, take the interval between the rising degree and the degree you start from. Find the ratio of what you get to half the arc of the night, and take that proportion of the difference of the two residues. What you get is the share; keep it. Then see: if the second residue is greater than the first residue, subtract the share from the second residue; if it is the smaller, add the share to the second residue. What you get for the second residue after the addition or subtraction is the number of degrees of the direction. If the cardine before it is the seventh, take the distance between the degree you start from and the degree of the seventh cardine. Find its ratio to half the arc of the day, and take that proportion of the difference of the two residues. What you get is the share; keep it. Then see: if the second residue is greater than the first residue, subtract the share from the second residue; if the second residue is less than the first residue, add the share to it. What you get for the second residue after adding to it or subtracting from it is the number of degrees of the direction. These are the corrected degrees, blended from the ascensions of the locality and of the right sphere.
\UnitHead{Chapter G}{57G}{On finding the ascensions of the signs in the right sphere in steps of ten degrees, and the halved chords of these ascensions, to make it easy to find the ascensions of the signs for any locality you want}{}{G. On finding the ascensions of the signs in the right sphere in steps of ten degrees, and the halved chords of these ascensions, to make it easy to find the ascensions of the signs for any locality you want}

We have set down the ascensions in the right sphere for each ten degrees, adding each to the total before it, up to ninety, and written the halved chords of the ascensions beneath them. When we want to find the ascensions, we follow the rule given earlier at the beginning of the book. We take the halved chord of half the excess of the longest day in that locality and multiply it by each of the halved chords written beneath these tens. We take the arc of what we get. \Ar{226}The arc we get is the share of the tens taken together in the difference of the day. We go on like this until we have tabulated it for all the signs in steps of ten degrees. These entries are enough for what you need to know of the individual ascensions for the locality and for any place at the same latitude. We do this with the little table set out beneath the square table of declination steps.\footnote{The halved chords here are sines. The rule is exact: since the tangent of the declination of a degree is the tangent of the obliquity times the sine of its right ascension, the sine of the difference of the day at that degree is the sine of half the excess of the longest day times the sine of the right ascension. The difference of the day, subtracted from the right ascension, gives the ascension in the town (chapters 13 and 19).}
\UnitHead{Chapter H}{57H}{Chapter}{}{H. Chapter}

If you want to find the moon’s variable hourly motion for calculating conjunction and opposition, take the refined difference between the sun and the moon and find the corresponding entry in the tables of increase and decrease in the moon’s hourly motion. There is a separate value for each degree. Subtract the minutes you get from the moon’s variable hourly motion if the moon’s corrected anomaly, for which you found the hourly motion, is from 0 to 95° or from 265° to 360°; add them to that motion if the anomaly is from 95° to 265°. What you get after adding or subtracting is the refined motion. Subtract the sun’s hourly motion from it; what is left is the moon’s gain.\footnote{This is the short chapter announced in chapter 42, where Schiaparelli's explanation is given: the correction is about one second an hour for each degree of the elongation from the sun, taken off in the upper part of the epicycle and added in the lower (Nallino's commentary).}

\PartTitle{tab}{The tables of Part III}{The tables of Part III}
In the Escorial codex the tables follow the chapters. Of them Nallino printed in Part III only those that contain words, the chronological and the geographical tables and the names of the fixed stars, as the codex has them; the tables of numbers only are in his Latin version (Part II). The English below translates the words of these tables and gives their numbers in figures, read from the abjad letters with their Western values. Where Nallino corrects a number of the codex in Part II, the English gives his value, marked *, and the codex's reading in the notes; where Part II differs from Part III without a note of his, the English keeps the value of Part III, marked †, and gives that of Part II in the notes. In the star catalogue the longitudes are counted in degrees from the beginning of the Ram through the whole circle of the signs, and N or S gives the side of the ecliptic on which the latitude lies; a magnitude “greater” or “lesser” is a little brighter or fainter than its number. In the geographical tables the column “The place” gives Ptolemy's name of the region or the usual modern name of the city, after Nallino's notes in Part II; where he could not identify a place it is left empty. The column “Star” gives Nallino's identification in the modern designation. Where his translation corrects the wording of the Arabic, the English follows it and the notes give the Arabic. The tables of the stars for the year 1211 give, for the latitude of al-Raqqa, each star's distance from the equator, its altitude when it culminates, half the time it stays above the earth in degrees of the equator, and the degrees of the ecliptic that culminate, rise and set with it; their stars are numbered as in Nallino's translation. The codex draws the two figures of pp. 243 and 244 as circles, and the English sets out what they contain as tables: in the figure of the seven climes each line of the circle becomes a row, with the climes as columns; in the astrological figure each sign becomes a column, with its circles as rows. The numbers of the figures are those of the codex; where Nallino's Latin figure differs, the English marks the codex's number † and gives his in the notes. Names of persons and places are transliterated as they are written, with Nallino's reading of them beside them. The pages of Part III are given in the margin.

In the table of the kings Julian is \emph{al-ḥanīf}. Nallino translates “the pagan”, which is what the Christians of Syria meant by the word (Syriac \emph{ḥanpā}). In the Qurʾān Abraham is a \emph{ḥanīf}, one who turned to God alone (3:67); and al-Bīrūnī reports that the books called the people of Ḥarrān, al-Battānī's home, \emph{ḥunafāʾ}, where his English translator has “Heathens” (\emph{Chronology}, tr. Sachau, p. 188). So the English keeps the word. Heraclius is \emph{ṣāḥib al-ʿarab}, “the one of the Arabs”, as the Spanish version of the thirteenth century has it (“el de los Alaraues”); Nallino could not explain the name.
\par\needspace{8\baselineskip}\bigskip\TabHead{tab-notice}{Notice}{Notice}\Ar{227}\nobreak\medskip
Carlo Nallino, who has taken care of establishing and correcting the text of this book, says: All the chapters are complete, and in the Escorial copy the tables follow them. We, however, have taken from them only what concerns chronology, geography and the names of the fixed stars, and have printed it without correcting the errors and the corruptions in the abjad letters — and, by God, how many these mistakes are! Whoever wishes to correct them should consult our Latin translation of this book, in which we have also printed the rest of the tables, which contain numbers only. The reader must also be told that the abjad letters have the same values in the tables as in the Escorial copy, that is, by the usage of the people of the West: so Ṣ stands for 60, Ḍ for 90, S for 300 and Ẓ for 800.\par{\centering End, end.\par}\par{\centering End.\par}

\par\needspace{8\baselineskip}\bigskip\TabHead{tab-chronology}{The chronological tables}{The chronological tables}\nobreak\medskip

\par\needspace{11\baselineskip}\smallskip{\centering\bfseries In the name of God, the Compassionate, the Merciful. May God bless our lord Muhammad, His noble messenger, and his family and companions, and grant them peace.\par}\nopagebreak\Ar{228}
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries Table of the dates of the Greek kings from Nabonassar the First, and from him by the dating of the Almagest\par}\nopagebreak
{\small\setlength{\tabcolsep}{3pt}
}
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries Table of what lies between the eras\par}\nopagebreak\Ar{231}
{\small\setlength{\tabcolsep}{3pt}%
}
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries Table of the dates of the caliphs from the Hijra, the Hijra of the Prophet, God bless him and give him peace\par}\nopagebreak
{\small\setlength{\tabcolsep}{3pt}%
}

\par\needspace{8\baselineskip}\bigskip\TabHead{tab-geography}{The geographical tables}{The geographical tables}\nobreak\medskip

\par\needspace{11\baselineskip}\smallskip{\centering\bfseries Table of the middles of the countries, which are ninety-four countries, as in the Book of the Figure of the Earth\par}\nopagebreak\Ar{234}
{\small\setlength{\tabcolsep}{3pt}%
}
\par\needspace{11\baselineskip}\smallskip{\centering\footnotesize Folio 176 recto of the codex\par}\nopagebreak
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries The longitudes of known cities and fortresses, tested, and their latitudes, in al-Andalus and the Maghrib\par}\nopagebreak
{\small\setlength{\tabcolsep}{3pt}%
}

\begin{landscape}
\par\needspace{8\baselineskip}\bigskip\TabHead{tab-climes}{The figure of the seven climes}{The figure of the seven climes}\NalAt{92}\Ar{243}\nobreak\medskip

{\centering\footnotesize Folio 196 verso of the codex\par}\smallskip
{\centering\bfseries The circuit of the seven climes, represented by the circles of the horizons, and the degrees of the azimuth of the risings and settings of the signs on the horizon of each clime: that is, the amount of their distance from the rising and setting points of the equinox, in the north and in the south\par}\medskip
{\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}{L{34mm}L{24mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}R{6mm}L{48mm}}
\multicolumn{2}{l}{\bfseries The azimuth of the south, 90} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{The first clime} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{2, 25} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{3, 30} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{The fourth clime} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{5, 41} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{6, 45} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{The seventh clime} & \\
\multicolumn{2}{l}{\bfseries The azimuth of the north, 90, its hours} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{13 h} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{13 h 30 m} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{14 h} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{14 h 30 m} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{15 h} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{15 h 30 m} & \multicolumn{2}{>{\centering\arraybackslash}p{15mm}}{16 h} & \\
\textbf{Signs} & \textbf{Line} & ° & ′ & ° & ′ & ° & ′ & ° & ′ & ° & ′ & ° & ′ & ° & ′ & \textbf{Notes}\\\hline\endhead
{}Aries, Libra & rising & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & \\
{}[Libra, Aries] & setting & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & \\
{}Scorpio, Pisces & rising, south & 12 & 3 & 12 & 39 & 13 & 27 & 14 & 23 & 15 & 26 & 16 & 33 & 17 & 43 & \\
{}[Scorpio, Pisces] & setting, south & 12 & 3 & 12 & 19† & 13 & 27 & 14 & 23 & 15 & 26 & 16 & 33 & 17 & 43 & clime 2, minutes: Part II 39\\
{}Aquarius, Sagittarius & rising, south & 21 & 11 & 22 & 38† & 23 & 45 & 25 & 49† & 27 & 26 & 29 & 33 & 31 & 46 & clime 2, minutes: Part II 18; clime 4, minutes: Part II 29\\
{}Aquarius, Sagittarius & setting, south & 21 & 11 & 22 & 18 & 23 & 25† & 25 & 29 & 27 & 26 & 29 & 33 & 31 & 46 & clime 3, minutes: Part II 45\\
{}Capricorn & rising, south & 24 & 39† & 26 & 0 & 27 & 42 & 29 & 48 & 32 & 8 & 34 & 57† & 37 & 28 & clime 1, minutes: Part II 41; clime 6, minutes: Part II 43\\
{}Capricorn & setting, south & 24 & 39† & 26 & 0 & 27 & 52† & 29 & 48 & 32 & 38† & 36† & 37† & 37 & 28 & clime 1, minutes: Part II 41; clime 3, minutes: Part II 42; clime 5, minutes: Part II 8; clime 6, degrees: Part II 34; clime 6, minutes: Part II 43\\
{}Virgo, Taurus & rising, north & 12 & 3 & 12 & 39 & 403† & 27 & 14 & 23 & 15 & 26 & 16 & 33 & 17 & 43 & clime 3, degrees: Part II 13\\
{}[Virgo, Taurus] & setting, north & 12 & 3 & 12 & 19† & 13 & 27 & 14 & 23 & 15 & 26 & 16 & 33 & 17 & 23† & clime 2, minutes: Part II 39; clime 7, minutes: Part II 43\\
{}Gemini, Leo & rising, north & 21 & 11 & 22 & 18 & 23 & 45 & 25 & 49† & 27 & 26 & 29 & 33 & 31 & 46 & clime 4, minutes: Part II 29\\
{}Gemini, Leo & setting, north & 21 & 11 & 22 & 18 & 23 & 25† & 25 & 29 & 27 & 26 & 29 & 33 & 31 & 16† & clime 3, minutes: Part II 45; clime 7, minutes: Part II 46\\
{}Cancer & rising, north & 24 & 19† & 26 & 0 & 27 & 12† & 29 & 48 & 32 & 8 & 34 & 17† & 37 & 28 & clime 1, minutes: Part II 41; clime 3, minutes: Part II 42; clime 6, minutes: Part II 43\\
{}Cancer & setting, north & 24 & 39† & 26 & 0 & 27 & 12† & 29 & 18† & 32 & 8 & 34 & 57† & 37 & 28 & clime 1, minutes: Part II 41; clime 3, minutes: Part II 42; clime 4, minutes: Part II 48; clime 6, minutes: Part II 43\\
\end{longtable}}
\par\needspace{8\baselineskip}\medskip{\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}{L{62mm}L{30mm}L{60mm}L{35mm}}
\textbf{Place in the figure} & \textbf{Name as written} & \textbf{Nallino's reading} & \textbf{Name}\\\hline\endhead
upper left corner: The winter risings & \AR{اورى نطس} &  & Euronotos\\
upper right corner: The winter settings & \AR{قاطرغربا} &  & Karbas (?)\\
lower left corner: The summer risings & \AR{اريقنفوس} &  & Ornithias (?)\\
lower right corner: The summer settings & \AR{ارقطوس} &  & Argestes (?)\\
inner circle, 0° from the south (S) & \AR{ىوطس} & \AR{نوطس} νότος & Notos\\
inner circle, 22½° from the south (SSE) & \AR{بوبوطس} & \AR{اورونوطس} εὐρόνοτος (= φοινικίας) & Euronotos\\
inner circle, 45° from the south (SE) & \AR{هوىعس} & \AR{فونقيس} φοινικίας & Phoinikias\\
inner circle, 67½° from the south (ESE) & \AR{صدوس} & \AR{اوروس} εὖρος & Euros\\
inner circle, 90° from the south (E) & \AR{اڡلىطس} & \AR{افليوطس} ἀπηλιώτης & Apeliotes\\
inner circle, 112½° from the south (ENE) & \AR{سعانس} & \AR{ثيبانس} θηβάνας (= καικίας) & Thebanas\\
inner circle, 135° from the south (NE) & \AR{بورىوٮ} & \AR{بورياس} βορέας & Boreas\\
inner circle, 157½° from the south (NNE) & \AR{افر}…\AR{ىطس} & \AR{افرقطيس} ἀπαρκτίας (= ὀρνιθίας) & Aparktias\\
inner circle, 180° from the south (N) & \AR{بعدىاس} & \AR{ارنثياس} ὀρνιθίας & Ornithias\\
inner circle, 202½° from the south (NNW) & \AR{افريقس} & \AR{قرقيس} κερκίας (= θρασκίας) & Kerkias\\
inner circle, 225° from the south (NW) & \AR{برقسىس} & \AR{ثرسقيس} θρασκίας & Thraskias\\
inner circle, 247½° from the south (WNW) & \AR{اىاقونس} & \AR{يافوقس} ἰάπυξ & Iapyx\\
inner circle, 270° from the south (W) & \AR{رهفرس} & \AR{زهفرس} ζέφυρος & Zephyros\\
inner circle, 292½° from the south (WSW) & \AR{لبعوس} & \AR{ليبوس} λίψ (from the genitive λιβός) & Lips\\
inner circle, 315° from the south (SW) & \AR{ليبونطس} & \AR{ليبونطس} λιβόνοτος & Libonotos\\
inner circle, 337½° from the south (SSW) & \AR{بونطس} & \AR{لوقونطس} λευκόνοτος (= λιβόνοτος) & Leukonotos\\
\end{longtable}}
\clearpage\par\needspace{8\baselineskip}\bigskip\TabHead{tab-astrological}{The astrological figure}{The astrological figure}\Ar{244}\nobreak\medskip

{\centering\footnotesize Folio 197 recto of the codex\par}\smallskip
{\centering\bfseries This circle contains the lords of the terms of the twelve signs, the lords of their triplicities by day and by night, the lords of the faces, the lords of the houses and the lords of the exaltations, God willing.\par}\medskip
{\footnotesize\renewcommand{\arraystretch}{0.88}\setlength{\tabcolsep}{2.5pt}\begin{longtable}{L{30mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}L{15.5mm}}
& {\scriptsize\textbf{Aries}} & {\scriptsize\textbf{Taurus}} & {\scriptsize\textbf{Gemini}} & {\scriptsize\textbf{Cancer}} & {\scriptsize\textbf{Leo}} & {\scriptsize\textbf{Virgo}} & {\scriptsize\textbf{Libra}} & {\scriptsize\textbf{Scorpio}} & {\scriptsize\textbf{Sagittarius}} & {\scriptsize\textbf{Capricorn}} & {\scriptsize\textbf{Aquarius}} & {\scriptsize\textbf{Pisces}}\\\hline\endhead
Terms & Jupiter 5† & Venus 8 & Mercury 8† & Mars 7† & Mercury 6† & Mercury 7 & Saturn 6 & Mars 6 & Jupiter 8 & Venus 6 & Saturn 6 & Venus 8\\
 & Venus 8 & Mercury 7 & Jupiter 6† & Jupiter 6† & Venus 7† & Venus 5† & Venus 5 & Jupiter 8 & Venus 6 & Mercury 8† & Mercury 6 & Jupiter 6\\
 & Mercury 6† & Jupiter 6† & Venus 7 & Venus 7 & Jupiter 6 & Jupiter 6† & Jupiter 8 & Venus 7 & Mercury 5 & Jupiter 7 & Venus 8 & Mercury 7†\\
 & Mars 5 & Saturn 3† & Mars 3† & Mercury 7 & Saturn 7† & Mars 6 & Mercury 6† & Mercury 7† & Saturn 6 & Mars 3† & Jupiter 5 & Mars 5†\\
 & Saturn 5† & Mars 6† & Saturn 4 & Saturn 3 & Mars 4† & Saturn 5† & Mars 5† & Saturn 6† & Mars 5 & Saturn 6† & Mars 5 & Saturn 4\\
\emph{Nallino's degrees} & \emph{6 8 7 5 4} & \emph{8 7 7 4 4} & \emph{7 7 7 5 4} & \emph{6 7 7 7 3} & \emph{7 6 6 6 5} & \emph{7 6 5 6 6} & \emph{6 5 8 5 6} & \emph{6 8 7 6 3} & \emph{8 6 5 6 5} & \emph{6 6 7 6 5} & \emph{6 6 8 5 5} & \emph{8 6 6 6 4}\\
Triplicities, outer circle & Sun, Jupiter, Saturn & Venus, Moon, Mars & Saturn, Mercury, Jupiter & Venus, Mars, Moon & Sun, Jupiter, Saturn & Venus, Moon, Mars & Saturn, Mercury, Jupiter & Venus, Mars, Moon & Sun, Jupiter, Saturn & Venus, Moon, Mars & Saturn, Mercury, Jupiter & Venus, Mars, Moon\\
Triplicities, inner circle & Jupiter, Sun, Saturn & Moon, Venus, Mars & Mercury, Saturn, Jupiter & Mars, Venus, Moon & Jupiter, Sun, Saturn & Moon, Venus, Mars & Mercury, Saturn, Jupiter & Mars, Venus, Moon & Jupiter, Sun, Saturn & Moon, Venus, Mars & Mercury, Saturn, Jupiter & Mars, Venus, Moon\\
Faces & Mars & Mercury & Jupiter & Venus & Saturn & Sun & Moon & Mars & Mercury & Jupiter & Venus & Saturn\\
 & Sun & Moon & Mars & Mercury & Jupiter & Venus & Saturn & Sun & Moon & Mars & Mercury & Jupiter\\
 & Venus & Saturn & Sun & Moon & Mars & Mercury & Jupiter & Venus & Saturn & Sun & Moon & Mars\\
Houses & Bahrām (Mars) & Venus & Mercury & Moon & Sun & Mercury & Venus & Mars & Jupiter & Saturn & Saturn & Jupiter\\
Exaltations & Sun 19 & Moon 3 & the Head 3 & Jupiter 14† & 0 & Mercury 15 & Saturn 21 & 0 & the Tail 3 & Mars 28 & 0 & Venus 27\\
\end{longtable}}
{\centering The first circle is for the terms, the one next to it for the triplicities, the one next to these two for the faces, the one next to it after the three for the houses, and the one next to all of them, which is inside it, for the exaltations. It is not from the original copy.\par}\smallskip
{\scriptsize In the codex the houses and the exaltations change places in this sentence; Nallino keeps the codex's errors in the drawing of the circles (Nallino).\par In the codex the circles of the houses and of the exaltations are drawn as one, and the circle of the triplicities is split in two (Nallino); its outer half names the lord by day first, its inner half the lord by night.\par In 4 signs the codex's terms do not add up to 30 degrees: Aries 29, Gemini 28, Virgo 29, Scorpio 34. Nallino's figure gives Ptolemy's terms, after the Frankfurt version of the Tetrabiblos; the row «Nallino's degrees» lists them, planet by planet.\par 0 is the codex's zero sign: these signs have no exaltation. Nallino reads 15 for the 14 of Jupiter in Cancer.\par Nallino holds that the figure is not al-Battānī's: al-Battānī never mentions it, and it concerns judicial astrology only (Part II pp. 308–313).\par}
\end{landscape}

\par\needspace{8\baselineskip}\bigskip\TabHead{tab-stars}{The star catalogue}{The star catalogue}\nobreak\medskip

\par\needspace{11\baselineskip}\smallskip{\centering\footnotesize Folios 226 recto to 237 recto of the codex\par}\nopagebreak\Ar{245}
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries The beginning of the tables of the names of the fixed stars and of their positions for the year 1191 of Dhū l-Qarnayn\par}\nopagebreak
{\small\setlength{\tabcolsep}{3pt}\begin{longtable}{L{44mm}L{12mm}R{7mm}R{5mm}R{6mm}R{5mm}L{4.7mm}L{18mm}L{29.3mm}}
\textbf{Description} & \textbf{Star} & \multicolumn{2}{c}{\footnotesize\bfseries Longitude} & \multicolumn{3}{c}{\footnotesize\bfseries Latitude} & {\footnotesize\bfseries Magnitude} & \textbf{Notes}\\
 & & ° & ′ & ° & ′ & & & \\\hline\endhead
\multicolumn{9}{>{\raggedright\arraybackslash}p{140mm}}{\bfseries Of the names of the fixed stars in the constellations north of the belt of the signs}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the Little Bear}} & The heading is not in the codex (Nallino)\\*
\NalAt{144}\TnStar{UrsaMinor-1}{1}The star on the tip of the tail of the Little Bear & α UMi & 71 & 20 & 66 & 0 & N & 3 & \\
\TnStar{UrsaMinor-2}{2}The one on the root of the tail of this Little Bear & ε UMi & 87* & 10* & 74 & 20 & N & 4 & longitude °: codex 101; longitude ′: codex 20\\
\TnStar{UrsaMinor-3}{3}The southern one of the following side of the quadrilateral & β UMi & 118* & 20 & 72 & 50* & N & 2 & The Arabic has “second” for “following”, as the codex does (Nallino); longitude °: codex 153; latitude ′: codex 10\\
\TnStar{UrsaMinor-4}{4}The northern one of this following side of the quadrilateral & γ UMi & 127* & 20 & 74 & 50 & N & 2 & The Arabic has “second” for “following”, as the codex does (Nallino); longitude °: codex 157\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the Great Bear}} & The heading is not in the codex (Nallino)\\*
\TnStar{UrsaMajor-1}{1}The star on the muzzle of the Great Bear & ο UMa & 96* & 30 & 39 & 50* & N & 4 & longitude °: codex 176; latitude ′: codex 22\\
\TnPlain{2}The one on the left knee of this Bear & θ UMa & 111 & 50 & 35 & 0 & N & 3 & \\
\TnPlain{3}The northern one on the tip of its left fore foot & ι UMa & 106 & 40 & 29 & 20 & N & 3 & \\
\TnPlain{4}The star south of it & κ UMa & 107 & 30 & 28 & 20 & N & 3 & \\
\TnPlain{5}The star on its back, in the quadrilateral & α UMa & 118 & 50 & 49 & 0 & N & 2 & \\
\NalAt{145}\TnStar{UrsaMajor-6}{6}The one on the soft part of the belly of this Great Bear & β UMa & 123* & 20 & 44 & 30* & N & 2 & longitude °: codex 133; latitude ′: codex 10\\
\TnStar{UrsaMajor-7}{7}The star at the root of its tail & δ UMa & 134 & 20* & 51 & 0 & N & 3 & longitude ′: codex 0\\
\TnStar{UrsaMajor-8}{8}The one on the root of its left hind thigh & γ UMa & 134* & 10* & 46 & 30 & N & 2 & longitude °: codex 133; longitude ′: codex 30\\
\TnStar{UrsaMajor-9}{9}The leading one on the tip of its left hind foot & λ UMa & 123 & 50* & 29* & 20 & N & 3 & longitude ′: codex 30; latitude °: codex 49\\
\TnStar{UrsaMajor-10}{10}The star that follows this & μ UMa & 125 & 20 & 28 & 15* & N & 3 & latitude ′: codex 55\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{246}}\\*
\TnStar{UrsaMajor-11}{11}The northern one of those on the tip of its right hind foot & ν UMa & 141 & 20† & 25* & 47† & N & 3 & The Arabic has “southern”, as the codex does (Nallino); longitude ′: Part II 0; latitude °: codex 45; latitude ′: Part II 50\\
\TnStar{UrsaMajor-12}{12}The star south of these & ξ UMa & 141 & 30 & 25* & 0 & N & 3 & latitude °: codex 28\\
\TnStar{UrsaMajor-13}{13}The leading one of the three on its tail & ε UMa & 143* & 20 & 53 & 30 & N & 2 & longitude °: codex 173\\
\TnPlain{14}The middle one of these three & ζ UMa & 149 & 10 & 55 & 40 & N & 2 & \\
\TnPlain{15}The third, on the tip of its tail & η UMa & 161 & 0 & 54 & 31† & N & 2 & latitude ′: Part II 0\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of those that are not part of the figure of the Bear}} & \\*
\TnStar{UrsaMajor-16}{16}The one under the tail, on the south & 12 CVn & 159 & 0 & 39* & 45 & N & 3 & latitude °: codex 59\\
\TnStar{UrsaMajor-17}{17}The one between the fore foot of the Bear and the head of the Lion & 40 Lyn & 116 & 10 & 17* & 15 & N & 4 & latitude °: codex 57\\
\TnPlain{18}The faint one that follows the three remaining faint ones & 10 LMi & 117 & 20 & 20 & 0 & N & faint & \\
\TnStar{UrsaMajor-19}{19}The faint one that precedes this star &  & 113 & 20 & 22* & 50 & N & faint & latitude °: codex 24\\
\TnStar{UrsaMajor-20}{20}The one of the faint ones ahead of this star &  & 112 & 20 & 20 & 20 & N & faint & \\
\TnPlain{21}The one ahead of it, between it and the Twins & 31 Lyn & 101 & 10 & 22 & 15 & N & faint & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Dragon}} & \\*
\NalAt{146}\TnStar{Draco-1}{1}The star on the tip of the tongue of the Dragon & μ Dra & 217 & 50* & 76 & 30 & N & 4 & longitude ′: codex 30\\
\TnStar{Draco-2}{2}The star above its head & γ Dra & 250* & 50* & 75 & 30* & N & 3 & longitude °: codex 251; longitude ′: codex 10; latitude ′: codex 10\\
\TnStar{Draco-3}{3}The star above the eye of the Dragon & β Dra & 234 & 20 & 75* & 40 & N & 3 & latitude °: codex 74\\
\TnStar{Draco-4}{4}The one of the triangle on the west & ζ Dra & 169 & 30 & 84* & 50 & N & 3 & latitude °: codex 85\\
\TnPlain{5}The northern one of the two towards the west & η Dra & 171 & 10 & 78 & 0 & N & 3 & \\
\TnPlain{6}The one that follows the leading, distant one of the two & α Dra & 142 & 20 & 65 & 30 & N & 3 & \\
\TnStar{Draco-7}{7}The one that follows this star & κ Dra & 104† & 20 & 61 & 15* & N & 3 & longitude °: Part II 120; latitude ′: codex 45\\
\TnStar{Draco-8}{8}The star on the tip of the tail of the Dragon & λ Dra & 104† & 20* & 56 & 15 & N & 3 & longitude °: Part II 114; longitude ′: codex 40\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{247}}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Inflamed, which is Qīfāwus}} & \\*
\TnPlain{1}The adjoining star on its right shoulder & α Cep & 307† & 50 & 69 & 0 & N & 3 & longitude °: Part II 357\\
\TnStar{Cepheus-2}{2}The adjoining one on its right elbow & η Cep & 350 & 30 & 72 & 0* & N & 4* & latitude ′: codex 15; magnitude: codex 4 greater\\
\TnStar{Cepheus-3}{3}The star on its left forearm & ι Cep & 18* & 40* & 62 & 30 & N & 4 greater* & longitude °: codex 68; longitude ′: codex 13; magnitude: codex 4\\
\TnStar{Cepheus-4}{4}The southern one of the three on its cap & ε Cep & 500† & 30* & 60 & 15 & N & 5* & The Arabic has “middle”, as the codex does; the numbers are those of the southern one (Nallino); longitude °: Part II 357; longitude ′: codex 13; magnitude: codex 4\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Ghoul, the Guardian of the North, which is the Herdsman}} & \\*
\NalAt{147}\TnPlain{1}The one on its left shoulder & γ Boo & 180 & 50 & 49 & 0 & N & 3 & \\
\TnStar{Bootes-2}{2}The star on its head & β Boo & 187 & 50 & 53 & 50 & N & 4 greater & \\
\TnStar{Bootes-3}{3}The star on its right shoulder & δ Boo & 196 & 50 & 48 & 40 & N & 4 greater & \\
\TnStar{Bootes-4}{4}The star under its northern shoulder &  & 198 & 50 & 46 & 30 & N & 4 greater & \\
\TnStar{Bootes-5}{5}The one on its right thigh, in the belt and the band & ε Boo & 191 & 10 & 40 & 15 & N & 3 & \\
\TnStar{Bootes-6}{6}The leading one of the two in its belt & ρ Boo & 186 & 10 & 42 & 10* & N & 4 greater & latitude ′: codex 30\\
\TnStar{Bootes-7}{7}The star on its right hock & ζ Boo & 196* & 30 & 28 & 0 & N & 3 & longitude °: codex 166\\
\TnStar{Bootes-8}{8}The northern one of the three on its left shank & η Boo & 182* & 20† & 28 & 0 & N & 3 & longitude °: codex 172; longitude ′: Part II 30\\
\TnPlain{9}The middle star of these three & τ Boo & 171† & 40 & 26 & 30 & N & 4 & longitude °: Part II 181\\
\TnStar{Bootes-10}{10}The southern one of these three & υ Boo & 172† & 30* & 25 & 0 & N & 4* & longitude °: Part II 182; longitude ′: codex 10; magnitude: codex 3\\
\TnPlain{11}The Lance-bearing Simāk, which is between the thighs of the Ghoul and not in its figure & α Boo & 188 & 10 & 31 & 30 & N & 1 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{248}}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of al-Fakka}} & \\*
\TnStar{CoronaBorealis-1}{1}The bright one of the stars of al-Fakka & α CrB & 205 & 50 & 44 & 30 & N & 2 greater & \\
\TnStar{CoronaBorealis-2}{2}The leading one of the stars of al-Fakka & β CrB & 202 & 50 & 46 & 30 & N & 4 greater & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Kneeler}} & \\*
\NalAt{148}\TnPlain{1}The one on the head of the Kneeler & α Her & 238 & 50 & 37 & 30 & N & 3 & \\
\TnPlain{2}The one on its right shoulder, by the armpit & β Her & 224 & 50 & 43 & 0 & N & 3 & \\
\TnPlain{3}The one on its right arm & γ Her & 222 & 50 & 40 & 10 & N & 3 & \\
\TnPlain{4}The one on its left shoulder & δ Her & 237 & 50 & 48 & 0 & N & 3 & \\
\TnStar{Hercules-5}{5}The one on its left arm & λ Her & 243 & 10 & 49 & 30 & N & 4 greater & \\
\TnStar{Hercules-6}{6}The one on its left elbow & μ Her & 248 & 50 & 52 & 0 & N & 4 greater & \\
\TnStar{Hercules-7}{7}The southern one of the three on its left forearm & ξ Her & 252 & 40 & 53 & 0 & N & 3 & \\
\TnStar{Hercules-8}{8}The star on the right side & ζ Her & 224* & 50 & 50 & 40 & N & 3 greater & longitude °: codex 227\\
\TnStar{Hercules-9}{9}The one on the root of its left thigh & c Her & 232* & 22† & 58 & 30 & N & 3 & longitude °: codex 235; longitude ′: Part II 20\\
\TnStar{Hercules-10}{10}The one of the three in its left thigh that follows this & ρ Her & 237 & 30 & 61 & 15 & N & 4 greater & \\
\TnStar{Hercules-11}{11}The one on the root of its right thigh & η Her & 221* & 50* & 64 & 0 & N & 4 greater & longitude °: codex 223; longitude ′: codex 10\\
\TnPlain{12}The one on its right knee & τ Her & 206 & 50 & 65 & 30 & N & 4 greater & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The Falling Eagle}} & \\*
\TnStar{Lyra-1}{1}The bright one on the cap of the holder of the lyre, which is the Eagle & α Lyr & 268 & 30 & 62 & 0 & N & 1 & \\
\TnStar{Lyra-2}{2}The northern one of the two near it & ε Lyr & 271 & 30 & 62 & 40 & N & 4 greater & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{249}}\\*
\TnStar{Lyra-3}{3}The southern star of the two & ζ Lyr & 271 & 30 & 61 & 0 & N & 4 greater & \\
\TnStar{Lyra-4}{4}The southern one of the two at the front of the leading pan of the balance & ν¹ Lyr & 272 & 0 & 55 & 0 & N & 4 lesser & \\
\NalAt{149}\TnStar{Lyra-5}{5}The southern one of the two at the front of the trailing pan of the balance & λ Lyr & 272 & 10 & 54 & 45 & N & 4 lesser & \\
\TnStar{Lyra-6}{6}The first northern one of the two in the trailing pan of the balance & β Lyr & 272 & 10 & 56 & 10* & N & 3 & latitude ′: codex 40\\
\TnStar{Lyra-7}{7}The second northern one of the two in the trailing pan of the balance & γ Lyr & 276 & 20 & 55 & 20 & N & 3 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Hen}} & \\*
\TnStar{Cygnus-1}{1}The one on the beak of the Hen & β Cyg & 284* & 50* & 49 & 20 & N & 3 & longitude °: codex 287; longitude ′: codex 20\\
\TnStar{Cygnus-2}{2}The one in the middle of the neck of the Hen & η Cyg & 297 & 30 & 54 & 30 & N & 4* & magnitude: codex 3\\
\TnPlain{3}The one in the breast of the Hen & γ Cyg & 309 & 40 & 57 & 20 & N & 3 & \\
\TnPlain{4}The bright star on the tail of the Hen & α Cyg & 320 & 20 & 60 & 0 & N & 2 & \\
\TnPlain{5}The star on the elbow of its right wing & δ Cyg & 300 & 30 & 64 & 40 & N & 3 & \\
\TnStar{Cygnus-6}{6}The middle one of the three in the right wing & ι² Cyg & 302 & 20 & 71* & 30* & N & 4 greater & The Arabic has “left”, an error of the codex (Nallino); latitude °: codex 74; latitude ′: codex 10\\
\TnPlain{7}The star north of this, which is on the tip of the wing & κ Cyg & 297 & 50 & 74 & 0 & N & 4 greater & \\
\TnStar{Cygnus-8}{8}The one on the elbow of the left wing & ε Cyg & 312 & 0 & 49 & 30 & N & 3 & The Arabic has “tip” for “elbow”, as the codex does (Nallino)\\
\TnStar{Cygnus-9}{9}The one on its left foot & ν Cyg & 321 & 10 & 55 & 10 & N & 4 greater & \\
\TnStar{Cygnus-10}{10}The one on its left knee & ξ Cyg & 325* & 40* & 57 & 0 & N & 4 greater & longitude °: codex 326; longitude ′: codex 20\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{250}}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Lady of the Chair}} & \\*
\TnStar{Cassiopea-1}{1}The star on the head of the Lady of the Chair & ζ Cas & 19 & 0 & 45 & 20 & N & 3 & \\
\TnStar{Cassiopea-2}{2}The star in her breast & α Cas & 22* & 0 & 46 & 45 & N & 3 & longitude °: codex 52\\
\NalAt{150}\TnStar{Cassiopea-3}{3}The northern one of these, on her girdle & η Cas & 24* & 10* & 47 & 50 & N & 4 greater & longitude °: codex 23; longitude ′: codex 50\\
\TnPlain{4}The star on her knee & δ Cas & 31 & 50 & 45 & 30 & N & 3 & \\
\TnStar{Cassiopea-5}{5}The star in the middle of the chair & β Cas & 19 & 0 & 51 & 40 & N & 3* & magnitude: codex 4 lesser\\
\TnStar{Cassiopea-6}{6}The one above the foot of the chair & κ Cas & 26 & 10 & 52 & 40 & N & 4 lesser* & magnitude: codex nebulous\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of Farsāwus, the Horseman holding the head of the Ghoul}} & \\*
\TnStar{Perseus-1}{1}The one on the tip of the right hand of the Horseman, who holds the head of the Ghoul & χ Per & 37 & 50 & 40 & 30 & N & nebulous* & magnitude: codex 4 lesser\\
\TnStar{Perseus-2}{2}The bright one in his right side & α Per & 46 & 0 & 30 & 0 & N & 2* & magnitude: codex 3\\
\TnStar{Perseus-3}{3}The one on his right shoulder & γ Per & 43 & 50 & 34 & 30 & N & 3* & magnitude: codex 2\\
\TnStar{Perseus-4}{4}The trailing one of the three in his right side & δ Per & 48 & 50 & 27 & 20 & N & 4 greater & \\
\TnStar{Perseus-5}{5}The one on his left thigh & ν Per & 43† & 0 & 21 & 50 & N & 4† & longitude °: Part II 48; magnitude: Part II 4\\
\TnPlain{6}The bright one of those in the head of the Ghoul & β Per & 40 & 50 & 23 & 0 & N & 2 & \\
\TnStar{Perseus-7}{7}The star on his left hock & ο Per & 45 & 20* & 12 & 0 & N & 3 lesser & longitude ′: codex 0\\
\TnStar{Perseus-8}{8}The one that follows this, on his left foot & ζ Per & 47 & 30 & 11 & 0 & N & 3 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{251}}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Holder of the Reins, the southern Goatherd}} & \\*
\TnStar{Auriga-1}{1}The star on the head of the Holder of the Reins & δ Aur & 73 & 40 & 30 & 0 & N & 4* & magnitude: codex 3\\
\TnStar{Auriga-2}{2}The star on his left shoulder, which is al-ʿAnz, the She-goat & α Aur & 66 & 10 & 22 & 30 & N & 1 & The Arabic has al-ʿAyyūq, Nallino's emendation of the codex's al-ʿayr; in Part II he reads al-ʿanz, as the codex has it in the tables of 1211\\
\NalAt{151}\TnPlain{3}The one on his right shoulder & β Aur & 74 & 0 & 20 & 0 & N & 2 & \\
\TnPlain{4}The star on his left hock & ι Aur & 61 & 0 & 10 & 10 & N & 3 lesser & \\
\TnStar{Auriga-5}{5}The one on his right hock & γ Aur & 260† & 50* & 5 & 0 & N & 3 greater & longitude °: Part II 66; longitude ′: codex 10\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Serpent-charmer who holds the Serpent}} & \\*
\TnStar{Ophiuchus-1}{1}The star on the head of the Serpent-charmer, who holds the Serpent & α Oph & 246 & 0 & 36 & 0 & N & 3 greater & \\
\TnStar{Ophiuchus-2}{2}The leading one of the two in his right shoulder & β Oph & 249 & 10 & 27 & 15 & N & 4 & \\
\TnPlain{3}The first of the two on the tip of his left hand & δ Oph & 226 & 10 & 17 & 0 & N & 3 & \\
\TnStar{Ophiuchus-4}{4}The star that follows this, on the tip of the hand & ε Oph & 227 & 10 & 16 & 30 & N & 3 & \\
\TnStar{Ophiuchus-5}{5}The star on his right knee & η Oph & 242 & 20* & 7 & 30 & N & 3 & longitude ′: codex 40\\
\TnStar{Ophiuchus-6}{6}The star on his right shank & 40 Oph & 244 & 50 & 2 & 15 & N & 3 greater & \\
\TnStar{Ophiuchus-7}{7}The second of the four on his foot &  & 245 & 30 & 1 & 30* & N & 4 greater & latitude ′: codex 35\\
\TnStar{Ophiuchus-8}{8}The northern one in the line of the three northern ones & ζ Oph & 233* & 20 & 11 & 50 & N & 3 greater & longitude °: codex 253\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Serpent that the Serpent-charmer holds}} & \\*
\TnStar{Serpens-1}{1}The star in the temple of the Serpent that the Serpent-charmer holds & γ Ser & 255† & 30 & 36 & 0 & N & 3 & longitude °: Part II 215\\
\TnPlain{2}The adjoining one in the nostrils of the Serpent & ρ Ser & 252† & 50 & 40 & 0 & N & 4 & longitude °: Part II 212\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{252}}\\*
\NalAt{152}\TnStar{Serpens-3}{3}The one where the neck of the Serpent comes out & β Ser & 253† & 10 & 34 & 15* & N & 3 & longitude °: Part II 213; latitude ′: codex 10\\
\TnStar{Serpens-4}{4}The one after the leading vertebra in the neck of the Serpent & δ Ser & 252† & 50 & 29* & 15 & N & 3 & longitude °: Part II 212; latitude °: codex 59\\
\TnPlain{5}The middle one of the three after it & α Ser & 255† & 30 & 25 & 20 & N & 3 & longitude °: Part II 215\\
\TnStar{Serpens-6}{6}The southern star of them & ε Ser & 257† & 30 & 24 & 0 & N & 3 greater & longitude °: Part II 217\\
\TnStar{Serpens-7}{7}The southern star behind the thigh of the Serpent-charmer & ν Ser & 258† & 50* & 10* & 30 & N & 4 greater & longitude °: Part II 244; longitude ′: codex 10; latitude °: codex 17\\
\TnStar{Serpens-8}{8}The one next to the first of the three on the tail of the Serpent & η Ser & 259 & 50 & 21 & 15 & N & 4 greater & \\
\TnPlain{9}The one on the tip of the tail of the Serpent & θ Ser & 269 & 30 & 27 & 0 & N & 4 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the stars of Ūyisṭus, which is the Arrowhead}} & “The Arrowhead” is Nallino's conjecture for the codex's “al-nawl”\\*
\TnStar{Sagitta-1}{1}The single star on its shaft & γ Sge & 291 & 20 & 39 & 20 & N & 4 & \\
\TnStar{Sagitta-2}{2}The star at the end of the arrow & β Sge & 284 & 30 & 38 & 40 & N & 5* & magnitude: codex 4\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Flying Eagle}} & \\*
\TnStar{Aquila-1}{1}The leading one of the two in its left shoulder & γ Aql & 284* & 20 & 31 & 30 & N & 3 & longitude °: codex 294\\
\TnStar{Aquila-2}{2}The one that follows the one in the middle of its head, which is on its neck & β Aql & 286* & 0* & 27 & 10 & N & 3 & longitude °: codex 284; longitude ′: codex 20\\
\TnStar{Aquila-3}{3}The Flying Eagle, which is the bright one between its shoulders & α Aql & 285 & 0 & 29 & 10 & N & 2 greater* & magnitude: codex 3 greater\\
\TnStar{Aquila-4}{4}The northern star near the Flying Eagle & ο Aql & 285* & 50* & 30 & 0 & N & 3 lesser & longitude °: codex 286; longitude ′: codex 10\\
\TnPlain{5}The one under the Eagle and far from it, at the edge of the Milky Way & ζ Aql & 273 & 20 & 36 & 20 & N & 3 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{253}}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Dolphin, which is the Cross}} & \\*
\NalAt{153}\TnPlain{1}The leading one of the three on the tail of the Dolphin, which is the Cross & ε Del & 298 & 50 & 29 & 10 & N & 3 lesser & \\
\TnPlain{2}The southern, leading one of the first side & β Del & 299 & 40 & 32 & 0 & N & 3 lesser & \\
\TnStar{Delphinus-3}{3}The adjoining southern one in the line of the support of the beak & δ Del & 302 & 30* & 32* & 0 & N & 3 lesser & longitude ′: codex 10; latitude °: codex 33\\
\TnStar{Delphinus-4}{4}The northern one of the trailing side & γ Del & 304 & 40 & 33 & 10 & N & 3 lesser & \\
\TnStar{Delphinus-5}{5}The northern one of the first side & α Del & 301 & 20 & 33 & 50 & N & 3 lesser & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of Burṭūmus, which is the Horse}} & \\*
\TnStar{Equuleus-1}{1}The first, leading one of the two in the head of Burṭūmus, which is the Horse & α Equ & 307 & 30 & 20 & 30 & N & faint & \\
\TnStar{Equuleus-2}{2}The second, which is the trailing one of them & β Equ & 309 & 10 & 20* & 40 & N & faint & latitude °: codex 25\\
\TnPlain{3}The leading one of the two in its mouth & γ Equ & 307 & 30 & 25 & 30 & N & faint & \\
\TnStar{Equuleus-4}{4}The trailing star of them & δ Equ & 308 & 50* & 25 & 0* & N & faint & longitude ′: codex 0; latitude ′: codex 30\\
\TnStar{Pegasus-1}{1}The middle one of those in the head of Andrūmīdhus, who is the Woman without a husband & α And & 358 & 30 & 26 & 0 & N & 2 lesser & \\
\TnStar{Pegasus-2}{2}The star on the back of the Horse, at the top of its shoulder & γ Peg & 353 & 20 & 12 & 30 & N & 2 lesser & \\
\NalAt{154}\TnPlain{3}The Shoulder of the Horse, which is on its right shoulder, where the foot of the Horse comes out & β Peg & 333† & 20 & 31 & 0 & N & 2 lesser & longitude °: Part II 343\\
\TnPlain{4}The one between its shoulders, in the shoulder of the wing of the Horse & α Peg & 337 & 50 & 19 & 40 & N & 2 lesser & \\
\TnPlain{5}The northern one of the two in its right knee & η Peg & 340 & 10 & 35 & 0 & N & 3 & \\
\TnPlain{6}The leading one of the two in its neck & ζ Peg & 330 & 0 & 18 & 0 & N & 3 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{254}}\\*
\TnStar{Pegasus-7}{7}The northern one of the two in its head & θ Peg & 320 & 20 & 16* & 50 & N & 3 & latitude °: codex 56\\
\TnStar{Pegasus-8}{8}The star on its throat & ε Peg & 316* & 30* & 22 & 30 & N & 3 greater & longitude °: codex 346; longitude ′: codex 33\\
\TnStar{Pegasus-9}{9}The one on its right hock & π² Peg & 334 & 50 & 41* & 10 & N & 4 greater & latitude °: codex 21\\
\TnStar{Pegasus-10}{10}The star on its left knee & ι Peg & 328 & 50* & 34 & 15 & N & 4 greater & longitude ′: codex 30\\
\TnStar{Pegasus-11}{11}The star on its left hock & κ Peg & 323 & 30 & 36 & 50 & N & 4 greater & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of Andrūmīdhus, who is the Woman who has not seen a husband}} & \\*
\TnPlain{1}The one between the shoulders of Andrūmīdhus & δ And & 6 & 30 & 24 & 30 & N & 3 & \\
\TnStar{Andromeda-2}{2}The southern one of the three above her girdle & β And & 15 & 0 & 26 & 20 & N & 3 & \\
\TnStar{Andromeda-3}{3}The leading one outside the three in her right hand & ο And & 352* & 50 & 44 & 0 & N & 3 & The Arabic has “in her head”, an error for “in her right hand” (Nallino); longitude °: codex 335\\
\TnPlain{4}The star above her left foot & γ And & 28 & 0 & 28 & 0 & N & 3 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of Ṭarīghānus, which is the Triangle}} & \\*
\TnStar{Triangulum-1}{1}The star at the top of the Triangle & α Tri & 22* & 10 & 16 & 30 & N & 3 & longitude °: codex 82\\
\TnStar{Triangulum-2}{2}The leading one of the three at its base & β Tri & 27* & 10 & 20 & 40 & N & 3 & longitude °: codex 23\\
\TnPlain{3}The star at the end of these three & γ Tri & 28 & 0 & 19 & 0 & N & 3 & \\
\end{longtable}}
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries The beginning of the names of the fixed stars in the constellations that are seen in the belt of the signs, for the year 1191 of Dhū l-Qarnayn, which is the year 271 of the Hijra\par{\normalfont\footnotesize\itshape The year 1191 of Dhū l-Qarnayn began on 1 September 879, in the year 266 of the Hijra; the year 271 of the Hijra began in June 884\par}\par}\nopagebreak
{\small\setlength{\tabcolsep}{3pt}\begin{longtable}{L{44mm}L{12mm}R{7mm}R{5mm}R{6mm}R{5mm}L{4.7mm}L{18mm}L{29.3mm}}
\textbf{Description} & \textbf{Star} & \multicolumn{2}{c}{\footnotesize\bfseries Longitude} & \multicolumn{3}{c}{\footnotesize\bfseries Latitude} & {\footnotesize\bfseries Magnitude} & \textbf{Notes}\\
 & & ° & ′ & ° & ′ & & & \\\hline\endhead
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Ram}} & \\*
\NalAt{155}\TnStar{Aries-1}{1}The leading star of the two in the horn of the Ram & γ Ari & 17* & 50* & 7 & 20 & N & 3 lesser & longitude °: codex 14; longitude ′: codex 40\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{255}}\\*
\TnStar{Aries-2}{2}The trailing star of them & β Ari & 18 & 50* & 8 & 20 & N & 3 & longitude ′: codex 40\\
\TnPlain{3}The northern one of the two in the mouth of the Ram & η Ari & 22 & 10 & 7 & 40 & N & 5 & \\
\TnStar{Aries-4}{4}The southern star of them & θ Ari & 22 & 40* & 6 & 0 & N & 5 & longitude ′: codex 20\\
\TnPlain{5}The star on the neck of the Ram & ι Ari & 17 & 40 & 5 & 30 & N & 5 & \\
\TnStar{Aries-6}{6}The one on the back of the Ram & ν Ari & 28 & 40 & 6 & 0 & N & 6 & \\
\TnStar{Aries-7}{7}The one where its rump comes out & ε Ari & 32 & 30 & 4 & 50* & N & 5 & latitude ′: codex 40\\
\TnStar{Aries-8}{8}The leading one of the three on its rump & δ Ari & 35 & 0 & 1 & 40* & N & 4 & latitude ′: codex 50\\
\TnPlain{9}The middle star of them & ζ Ari & 36 & 30 & 2 & 30 & N & 4 & \\
\TnPlain{10}The trailing one of these three & τ² Ari & 38 & 10 & 1 & 50 & N & 4 & \\
\TnStar{Aries-11}{11}The star behind the thigh of the Ram & ρ¹ Ari & 30 & 50* & 1 & 10 & N & 5 & longitude ′: codex 30\\
\TnStar{Aries-12}{12}The one above the middle of its thigh & σ Ari & 29 & 10 & 1 & 30* & S & 5 & latitude ′: codex 10\\
\TnStar{Aries-13}{13}The one on the back of its hind foot &  & 26† & 10 & 5 & 15 & S & 4 greater & longitude °: Part II 28\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of those that are not in its figure}} & \\*
\TnStar{Aries-14}{14}The one above its head & α Ari & 21 & 30 & 10 & 0 & N & 3 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the names of the stars in the figure of the Bull}} & \\*
\TnStar{Taurus-1}{1}The northern one of the four on the cut-off part of the Bull & \emph{f} Tau & 37* & 30 & 6 & 0 & S & 4 & longitude °: codex 36\\
\NalAt{156}\TnStar{Taurus-2}{2}The second of these four, which follows it & \emph{s} Tau & 37* & 10* & 7 & 15 & S & 4 & longitude °: codex 36; longitude ′: codex 50\\
\TnPlain{3}The southern one of these four on its cut-off part & ο Tau & 35 & 30 & 9 & 15 & S & 4 & \\
\TnStar{Taurus-4}{4}The star on the breast of the Bull & λ Tau & 44* & 50* & 8 & 0 & S & 3 & longitude °: codex 46; longitude ′: codex 30\\
\TnStar{Taurus-5}{5}The one on its right shoulder & \emph{e} Tau & 40 & 50* & 9 & 50† & S & 5* & longitude ′: codex 30; latitude ′: Part II 30; magnitude: codex 4\\
\TnStar{Taurus-6}{6}The one in the face of the Bull, on its nose, one of the stars of al-Dabarān & γ Tau & 50 & 10* & 5 & 45 & S & 3 lesser & longitude ′: codex 0\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{256}}\\*
\TnStar{Taurus-7}{7}The one between this star and its northern eye & δ¹ Tau & 51 & 30 & 4* & 15 & S & 3 lesser & latitude °: codex 1\\
\TnStar{Taurus-8}{8}al-Dabarān, which is on its eye and under its southern horn & α Tau & 53 & 50 & 5 & 10 & S & 1 & \\
\TnStar{Taurus-9}{9}The one between the first and its other, southern eye & θ¹ Tau & 52 & 0 & 5 & 50 & S & 3 lesser & \\
\TnStar{Taurus-10}{10}The one that follows this, on its northern eye & ε Tau & 53 & 0 & 3 & 0 & S & 3* & magnitude: codex 4\\
\TnStar{Taurus-11}{11}The one on the root of its horn, by its southern ear & \emph{i} Tau & 58* & 40 & 4 & 0 & S & 5 & longitude °: codex 57\\
\TnPlain{12}The one on the middle of its southern horn, of the two & \emph{m} Tau & 61 & 30 & 5 & 0 & S & 5 & \\
\TnStar{Taurus-13}{13}The one on the root of its northern horn & τ Tau & 56 & 50 & 4 & 0 & S & 4 & \\
\TnStar{Taurus-14}{14}The one on the tip of its southern horn & ζ Tau & 68 & 50 & 2 & 30* & S & 3 & latitude ′: codex 50\\
\TnStar{Taurus-15}{15}The one on the tip of its northern horn, which is on the foot of the Holder of the Reins & β Tau & 66 & 50 & 5 & 0 & N & 3 & \\
\NalAt{157}\TnStar{Taurus-16}{16}The northern one in the leading row of the Pleiades &  & 43 & 20 & 4* & 30 & N & 5* & latitude °: codex 5; magnitude: codex 3\\
\TnStar{Taurus-17}{17}The northern one at the end of the leading side of the Pleiades &  & 43 & 30 & 3 & 40 & N & 4 & Nallino's translation has “southern”\\
\TnStar{Taurus-18}{18}The small trailing one at the rear of the Pleiades &  & 44 & 50 & 3 & 20 & N & 5* & magnitude: codex 3\\
\TnStar{Taurus-19}{19}The small one outside the Pleiades on the north &  & 44 & 50 & 5 & 0 & N & 4 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars in the figures of the Twins}} & \\*
\TnStar{Gemini-1}{1}The one on the head of the leading Twin & α Gem & 94 & 30 & 9 & 30* & N & 2 & latitude ′: codex 20\\
\TnPlain{2}The one on the head of the trailing Twin & β Gem & 97 & 50 & 6 & 15 & N & 2 & \\
\TnPlain{3}The one ahead of the foot of the leading Twin & η Gem & 77 & 40 & 1 & 30 & S & 4 greater & \\
\TnStar{Gemini-4}{4}The one on the tip of the foot of the leading Twin & ν Gem & 81* & 20 & 3 & 30 & S & 4 greater & longitude °: codex 101\\
\TnStar{Gemini-5}{5}The one on the tip of the left foot of the trailing Twin & γ Gem & 83* & 10 & 7 & 30 & S & 3 & longitude °: codex 103\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{257}}\\*
\TnStar{Gemini-6}{6}The one on the tip of the right foot of the trailing Twin & ξ Gem & 85* & 50 & 10 & 30 & S & 4 & longitude °: codex 105\\
\TnStar{Gemini-7}{7}The one on the left knee of the trailing Twin & ζ Gem & 89* & 40 & 2 & 30 & S & 3 & longitude °: codex 109\\
\TnStar{Gemini-8}{8}The one on the middle of the right flank of this Twin & λ Gem & 92 & 50 & 6 & 0 & S & 3 & \\
\TnStar{Gemini-9}{9}The one on the left side of this Twin & δ Gem & 92 & 50 & 0 & 30 & S & 3 & \\
\TnStar{Gemini-10}{10}The one on the left knee of the leading Twin & ε Gem & 84* & 10 & 1 & 30* & S & 4 greater & longitude °: codex 104; latitude ′: codex 10\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars in the figure of the Crab}} & \\*
\NalAt{158}\TnStar{Cancer-1}{1}The middle of the Manger, which is the nebulous one in the breast of the Crab & ε Cnc & 111 & 30 & 0 & 40 & N & nebulous & \\
\TnStar{Cancer-2}{2}The northern one of the two by the nebulous square, in the darkness & η Cnc & 108* & 50 & 1 & 15 & N & 4 lesser & longitude °: codex 111\\
\TnStar{Cancer-3}{3}The southern star of them; the two are called the Square & θ Cnc & 109* & 10 & 11† & 10 & S & 4 lesser & longitude °: codex 112; latitude °: Part II 1\\
\TnStar{Cancer-4}{4}The one on the northern claw of the Crab & ι Cnc & 109 & 30 & 11 & 50 & N & 4 greater & \\
\TnStar{Cancer-5}{5}The one on the southern claw of the Crab & α Cnc & 117* & 40 & 5 & 30 & S & 4 & longitude °: codex 111\\
\TnStar{Cancer-6}{6}The one on the tip of its southern hind foot & β Cnc & 108 & 20 & 7 & 30 & S* & 4* & side: codex N; magnitude: codex 5\\
\TnStar{Cancer-7}{7}The one on the tip of its northern hind foot & μ² Cnc & 103 & 50 & 1 & 0 & N & 5* & magnitude: codex 4\\
\TnStar{Cancer-8}{8}The southern one of the two that we have mentioned & β Cnc & 108 & 20 & 7 & 30 & S & 4 greater & \\
\TnStar{Cancer-9}{9}The northern one of the two by the nebulous one, which are the Two Asses & γ Cnc & 111 & 30 & 2 & 40 & N & 4 greater & \\
\TnPlain{10}The southern star of them & δ Cnc & 112 & 30 & 5† & 10 & S & 4 & latitude °: Part II 0\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{258}}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Lion}} & \\*
\TnPlain{1}The star on the tip of the nostril of the Lion & κ Leo & 119 & 30 & 10 & 0 & N & 4 & \\
\TnStar{Leo-2}{2}The northern one of the two in the head of the Lion & μ Leo & 125 & 30* & 12 & 0 & N & 3 & longitude ′: codex 0\\
\TnPlain{3}The middle one of the three in its neck & γ Leo & 133 & 20 & 8 & 30 & N & 2 & \\
\TnStar{Leo-4}{4}The leading one of the three in its neck, which is the northern one & ζ Leo & 131* & 20 & 11 & 0 & N & 3* & longitude °: codex 135; magnitude: codex 4\\
\NalAt{159}\TnPlain{5}The southern one of these three in the neck of the Lion & η Leo & 101† & 50 & 4 & 30 & N & 3 & longitude °: Part II 131\\
\TnStar{Leo-6}{6}The Heart of the Lion, which is called al-Mākin & α Leo & 134 & 0 & 0 & 10 & N & 1 & Nallino takes “al-Mākin” for an error for “al-Malakī”, “the royal”\\
\TnStar{Leo-7}{7}The leading one of the two on its back & \emph{b} Leo & 142 & 30 & 12 & 15 & N & 5 & \\
\TnStar{Leo-8}{8}The star that follows this & δ Leo & 145* & 20 & 13 & 40 & N & 2 lesser* & longitude °: codex 144; magnitude: codex 4 lesser\\
\TnStar{Leo-9}{9}The one in the hind thigh of the Lion & ι Leo & 151* & 30 & 5* & 50 & N & 3 & longitude °: codex 152; latitude °: codex 4\\
\TnPlain{10}The second, also in its hind thigh & σ Leo & 152 & 50 & 1 & 15 & N & 4 & \\
\TnStar{Leo-11}{11}The one in the middle of its hind thigh too & υ Leo & 158 & 40 & 3 & 0 & S & 5 & \\
\TnStar{Leo-12}{12}al-Ṣarfa, which is the star on the tip of its tail & β Leo & 154† & 40 & 11 & 50* & N & 1 & longitude °: Part II 155; latitude ′: codex 30\\
\TnStar{Leo-13}{13}The northern one of the two in the rear of the Lion & 71 Leo & 145 & 30 & 11 & 30 & N & 5 & \\
\TnPlain{14}The southern star of them & θ Leo & 147 & 30 & 9 & 40 & N & 3 & \\
\TnStar{Leo-15}{15}The star on the right knee of the Lion & ψ Leo & 128 & 30* & 0 & 0 & – & 5 & longitude ′: codex 20\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the stars of the Lock, which are not of the figure of the Lion}} & \\*
\TnStar{Leo-16}{16}The first of them, Bulūqāmus, which is the star between the tail of the Lion and the Lance-bearing Simāk &  & 156 & 0 & 30 & 15 & N & conspicuous & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{259}}\\*
\TnPlain{17}The large leading one on the braid, which is called the Mane of the Lion & 4 Com & 155 & 30 & 25 & 0 & N & faint & \\
\TnPlain{18}The star that follows it on the braid & 21 Com & 159 & 40 & 25 & 30 & N & faint & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{These three are called the Locks}} & \\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Virgin and the Ear of Grain}} & \\*
\NalAt{160}\TnStar{Virgo-1}{1}The southern one of the two in the head of the Virgin & ν Vir & 157 & 30 & 4 & 15 & N & 5 & \\
\TnStar{Virgo-2}{2}The star north of it & ξ Vir & 158 & 10 & 5 & 40* & N & 5 & latitude ′: codex 10\\
\TnStar{Virgo-3}{3}The one on her back, by the left wing & β Vir & 160 & 10 & 0* & 10 & N & 3 & latitude °: codex 1\\
\TnStar{Virgo-4}{4}The leading one of the four in the left wing & η Vir & 169* & 25 & 1* & 10 & N & 3* & longitude °: codex 161; latitude °: codex 0; magnitude: codex 4\\
\TnStar{Virgo-5}{5}The star that follows this & γ Vir & 174* & 20 & 2 & 50 & N & 3 & longitude °: codex 172\\
\TnStar{Virgo-6}{6}The one in the right side, under the breast & δ Vir & 175* & 30 & 8 & 30 & N & 3 & longitude °: codex 172\\
\TnStar{Virgo-7}{7}The trailing one of these four that were mentioned & θ Vir & 182* & 10 & 1 & 40 & N & 4 & longitude °: codex 172\\
\TnPlain{8}The one on the tip of the left foot & λ Vir & 201 & 10 & 0 & 30 & N & 4 & \\
\TnStar{Virgo-9}{9}The one on the tip of the right, northern foot & μ Vir & 203 & 50 & 9 & 50 & N & 4 & The Arabic has “the northern one on the tip of the right foot”, as the codex does (Nallino)\\
\TnStar{Virgo-10}{10}The one along the train of the Ear of Grain & ι Vir & 197 & 50 & 7 & 30 & N & 4 & \\
\TnStar{Virgo-11}{11}The one of the three in the northern wing, the Forerunner of the Vintage & ε Vir & 173* & 20 & 15 & 10* & N & 3 & longitude °: codex 203; latitude ′: codex 30\\
\TnStar{Virgo-12}{12}The bright one on the tip of her left hand, which is the Ear of Grain and is called the Unarmed Simāk & α Vir & 187* & 50* & 2 & 0 & S* & 1 & longitude °: codex 207; longitude ′: codex 30; side: codex N\\
\TnStar{Virgo-13}{13}The star on her girdle and on her right buttock & ζ Vir & 186* & 0 & 8 & 40 & N* & 3 & longitude °: codex 206; side: codex S\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{260}}\\*
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Balance}} & \\*
\NalAt{161}\TnStar{Libra-1}{1}The bright star of the stars of the southern pan & α Lib & 209 & 10 & 2 & 0 & N & 2 & \\
\TnPlain{2}The faint one north of this star & μ Lib & 208 & 10 & 2 & 30 & N & 5 & \\
\TnStar{Libra-3}{3}The bright one of the stars at the end of the northern pan & β Lib & 213 & 20* & 8 & 20 & N & 2 & longitude ′: codex 5\\
\TnStar{Libra-4}{4}The middle one of those in the southern pan & ι¹ Lib & 215 & 10 & 1 & 40 & S* & 4 & side: codex N\\
\TnStar{Libra-5}{5}The star that precedes this star & ν¹ Lib & 212 & 30 & 1 & 15 & N & 4 & The Arabic has “follows”, as the codex does (Nallino)\\
\TnPlain{6}The middle star of the northern pan & γ Lib & 219 & 0 & 4 & 45 & N & 4 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Scorpion}} & \\*
\TnStar{Scorpius-1}{1}The northern one of the three between the eyes of the Scorpion & β Sco & 227 & 40 & 1 & 20 & N & 3 & \\
\TnStar{Scorpius-2}{2}The middle one of these three & δ Sco & 226 & 50* & 1 & 40* & S & 3 & longitude ′: codex 30; latitude ′: codex 20\\
\TnStar{Scorpius-3}{3}The southern star of these three & π Sco & 226 & 50* & 5 & 0 & S & 3 & longitude ′: codex 30\\
\TnPlain{4}The leading one of the three bright ones in the breast of the Scorpion & σ Sco & 231 & 30 & 3 & 45 & S & 3 & \\
\TnStar{Scorpius-5}{5}The Heart of the Scorpion, which is the red middle one of them & α Sco & 233 & 50* & 4 & 0 & S & 2 & longitude ′: codex 30\\
\TnStar{Scorpius-6}{6}The trailing star of these three & τ Sco & 235 & 40* & 5 & 30 & S & 3 & longitude ′: codex 30\\
\TnPlain{7}The star that follows this, on the first vertebra & ε Sco & 239 & 40 & 11 & 0 & S & 3 & \\
\TnPlain{8}The one on the second vertebra & μ Sco & 240 & 0 & 15 & 0 & S & 3 & \\
\TnStar{Scorpius-9}{9}The northern one of the double star on the third vertebra & ζ¹ Sco & 241 & 10 & 18 & 40 & S & 4 & The Arabic has “the double northern one”, as the codex does; Nallino follows Ptolemy\\
\TnStar{Scorpius-10}{10}The one that follows it, on the fourth vertebra & η Sco & 244* & 20 & 19 & 30 & S & 3* & longitude °: codex 245; magnitude: codex 4\\
\TnPlain{11}The one following it, on the fifth vertebra & θ Sco & 249 & 20 & 18 & 50 & S & 3 & \\
\NalAt{162}\TnPlain{12}The one that follows it, on the sixth vertebra & ι Sco & 251 & 40 & 16 & 40 & S & 3 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{261}}\\*
\TnPlain{13}The one on the seventh vertebra, by the sting, which is al-Shawla & κ Sco & 250 & 10 & 15 & 10 & S & 3 & \\
\TnPlain{14}The trailing one of the two in al-Shawla & λ Sco & 248 & 40 & 13 & 20 & S & 3 & \\
\TnStar{Scorpius-15}{15}The leading one of them & υ Sco & 248 & 10 & 13 & 30 & S & 4* & magnitude: codex 3\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of those not in a figure}} & \\*
\TnStar{Scorpius-16}{16}The northern nebulous one that follows al-Shawla &  & 252 & 20* & 13 & 15* & S & nebulous & longitude ′: codex 0; latitude ′: codex 20\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Archer, the Bow and the Arrow together}} & \\*
\TnStar{Sagittarius-1}{1}The star on the point of the arrow & γ Sgr & 255 & 40 & 6 & 20 & S & 3 & \\
\TnStar{Sagittarius-2}{2}The one on the grip of his left hand & δ Sgr & 258 & 50* & 6 & 30 & S & 3 & longitude ′: codex 30\\
\TnStar{Sagittarius-3}{3}The star in the southern part of the bow & ε Sgr & 259 & 10 & 10 & 50 & S & 3* & magnitude: codex 4\\
\TnPlain{4}The southern one of the two in the northern part of the bow & λ Sgr & 260 & 10 & 1 & 30 & S & 3 & \\
\TnPlain{5}The northern one of them, which is at the end of the bow & μ Sgr & 257 & 50 & 2 & 50 & N & 3 & \\
\TnStar{Sagittarius-6}{6}The star on the shoulder of the Archer & σ Sgr & 266 & 30 & 3 & 10 & S* & 3* & side: codex N; magnitude: codex nebulous\\
\TnStar{Sagittarius-7}{7}The one ahead of this, which is on the arrow & φ Sgr & 264 & 10 & 4† & 45 & S* & 4 lesser & latitude °: Part II 3; side: codex N\\
\TnStar{Sagittarius-8}{8}The nebulous double star on the eye of the Archer & ν² Sgr & 266 & 20 & 0 & 45 & N & nebulous* & magnitude: codex 3\\
\TnStar{Sagittarius-9}{9}The one on the left fore hock of the Archer & β Sgr & 268 & 50* & 23 & 0 & S & 3 & Nallino is unsure of his correction of the longitude, since the copy of the catalogue that al-Ṣūfī used also had 30′; the magnitude 3, where Ptolemy has 2, may be al-Battānī's own correction (Nallino); longitude ′: codex 30\\
\NalAt{163}\TnStar{Sagittarius-10}{10}The middle one of the three on the back of the Archer, which is on his shoulder & τ Sgr & 268 & 50* & 4 & 30 & S & 4* & The codex's magnitude 3 may be al-Battānī's own correction (Nallino); longitude ′: codex 30; magnitude: codex 3\\
\TnPlain{11}The following one, which is under his armpit and next to the middle one of those on his back & ζ Sgr & 267 & 30 & 6 & 45 & S & 3 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{262}}\\*
\TnStar{Sagittarius-12}{12}The one on the knee of the Archer's left leg & α Sgr & 268 & 10 & 18 & 0 & S & 3 & The magnitude 3, where Ptolemy has 2, seems to be al-Battānī's own (Nallino)\\
\TnStar{Sagittarius-13}{13}The one on the hock of his fore leg & η Sgr & 257 & 50* & 13 & 0 & S & 3 & longitude ′: codex 30\\
\TnPlain{14}The one in his left thigh & θ Sgr & 278 & 30 & 13 & 30 & S & 3 & \\
\TnStar{Sagittarius-15}{15}The one on the right hind shank of the Archer & ι Sgr & 277 & 30 & 20 & 10 & S & 3 & \\
\TnStar{Sagittarius-16}{16}The northern one of the four at the root of his rump, which is the Hock of the Archer & ω Sgr & 274 & 0 & 6 & 30 & S & 1 & Among other Arabic authors the Hock of the Archer is the ninth star; the numbers differ widely from Ptolemy's, but al-Battānī computed the tables of 1211 from them (Nallino)\\
\TnStar{Sagittarius-17}{17}The one that follows it in the northern line & A Sgr & 280 & 0* & 4 & 50 & S & 5 & longitude ′: codex 20\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the names of the stars of the figure of the Kid}} & \\*
\TnStar{Capricornus-1}{1}The leading one of the three in its trailing horn & α¹ Cap & 288 & 30 & 7 & 20 & N & 3 & Nallino: more correctly “the northern one”\\
\NalAt{164}\TnStar{Capricornus-2}{2}The middle one of these three & ν Cap & 288 & 50* & 6 & 40 & N & 6 & longitude ′: codex 30\\
\TnPlain{3}The southern one of these three that were mentioned & β Cap & 288 & 30 & 5 & 0 & N & 3 & \\
\TnStar{Capricornus-4}{4}The southern one of the three in the mouth of the Kid & ο Cap & 290 & 10 & 0* & 45 & N & 6 & latitude °: codex 45\\
\TnPlain{5}The leading one of the two that remain of the three in the mouth of the Kid & π Cap & 289 & 50 & 1 & 45 & N & 6 & \\
\TnPlain{6}The third star, which follows it in its mouth & ρ Cap & 290 & 0 & 1 & 30 & N & 6 & \\
\TnStar{Capricornus-7}{7}The one under the right knee of the Kid & ψ Cap & 292 & 0 & 6 & 30 & S* & 4 & side: codex N\\
\TnPlain{8}The one on its left knee & ω Cap & 292 & 50 & 8 & 40 & S & 4 & \\
\TnPlain{9}The leading one of the two close together in the belly of the Kid & ζ Cap & 301 & 20 & 6 & 50 & S & 4 & \\
\TnStar{Capricornus-10}{10}The star that follows this in its belly &  & 301 & 30 & 6 & 0 & S & 5 & \\
\TnStar{Capricornus-11}{11}The leading one of the two by the tail of the Kid & γ Cap & 305* & 0 & 2 & 10* & S & 3 & longitude °: codex 309; latitude ′: codex 30\\
\TnStar{Capricornus-12}{12}The star that follows it & δ Cap & 307 & 30 & 2 & 0 & S & 3 & The Arabic has “the leading one of the four in the north of its tail”, the name of a star the catalogue leaves out: the codex displaces the names of the twelfth to fifteenth stars (Nallino)\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{263}}\\*
\TnStar{Capricornus-13}{13}The southern one of these three that remain & μ Cap & 309 & 50 & 0 & 0 & – & 5 & The Arabic has “the middle one of these three that remain”, the name of the next star (Nallino)\\
\TnStar{Capricornus-14}{14}The middle one of these three & λ Cap & 308 & 50 & 2 & 50 & N & 5 & The Arabic has “the northern one of those on the tip of its tail”, the name of the next star (Nallino)\\
\TnPlain{15}The northern one of those on the tip of its tail & \emph{c}¹ Cap & 309 & 50 & 4 & 20 & N & 5 & The Arabic has “the star that follows it”, the name of the twelfth star (Nallino)\\
\TnPlain{16}The leading one of the two in the spine of the Kid & ε Cap & 304 & 30 & 4 & 45 & S & 4 & The Arabic has “of the one in the back of the Kid”, an error for “of the two in the spine” (Nallino)\\
\TnPlain{17}The leading one of the two stars in its back & θ Cap & 297 & 50 & 0 & 0 & S & 4 & \\
\TnStar{Capricornus-18}{18}The southern one of the four in the north of its tail & μ Cap & 303 & 0 & 0* & 0 & S & 5* & The thirteenth star repeated, with its longitude from a misreading (Nallino); latitude °: codex 3; magnitude: codex 4\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the names of the stars of the Bucket and the Water-pourer}} & \\*
\TnStar{Aquarius-1}{1}The star on the head of the Bucket & \emph{d} Aqr & 311 & 30 & 15* & 45 & N & 5 & latitude °: codex 5\\
\TnPlain{2}The bright one of the two on the right shoulder of the Water-pourer & α Aqr & 317 & 30 & 11 & 0 & N & 3 & \\
\NalAt{165}\TnStar{Aquarius-3}{3}The faint star under it & ο Aqr & 316 & 20 & 9 & 40* & N & 5 & latitude ′: codex 50\\
\TnStar{Aquarius-4}{4}The one on the left shoulder of the Water-pourer & β Aqr & 307 & 40* & 8 & 50 & N & 3 & longitude ′: codex 20\\
\TnStar{Aquarius-5}{5}The following one of the three in his left hand & ν Aqr & 298 & 50 & 5 & 30 & N & 3 & The Arabic has “the one that follows the three”: the codex omits “of” (Nallino)\\
\TnPlain{6}The middle one of these three & μ Aqr & 297 & 20 & 8 & 0 & N & 4 & \\
\TnStar{Aquarius-7}{7}The leading star of these three & ε Aqr & 295 & 50 & 8 & 40* & N & 3 & latitude ′: codex 20\\
\TnStar{Aquarius-8}{8}The one on the right arm of the Water-pourer & γ Aqr & 320 & 40 & 8 & 45* & N & 3 & The Arabic has “in the thigh of the right shank”, an error for “the arm of the Water-pourer” (Nallino); latitude ′: codex 7\\
\TnStar{Aquarius-9}{9}The northern one of the three on the tip of his hand & π Aqr & 322 & 50 & 10 & 45 & N & 3 & The Arabic has “on the tip of its tail”, an error for “his hand” (Nallino)\\
\TnPlain{10}The leading one of the two southern ones that remain & ζ Aqr & 323 & 10 & 9 & 0 & N & 3 & \\
\TnPlain{11}The star that follows this & η Aqr & 324 & 30 & 8 & 30 & N & 3 & \\
\TnStar{Aquarius-12}{12}The southern one of the two in his right shank & δ Aqr & 322 & 50 & 7 & 30 & S* & 3 & side: codex N\\
\TnStar{Aquarius-13}{13}The leading one of the five in the outflow of the water &  & 326 & 10 & 2 & 0 & N & 4 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{264}}\\*
\TnPlain{14}The one that follows it on the south & λ Aqr & 326 & 0 & 0 & 10 & N & 4 & \\
\TnStar{Aquarius-15}{15}The one that follows this, after the handle & \emph{h}¹ Aqr & 328 & 50 & 1 & 10 & S & 4 & \\
\TnStar{Aquarius-16}{16}The one that follows it too & φ Aqr & 321† & 10* & 0* & 30* & S & 4 & longitude °: Part II 331; longitude ′: codex 40; latitude °: codex 3; latitude ′: codex 0\\
\TnPlain{17}The southern one of those in the handle & χ Aqr & 331 & 30† & 1 & 40 & S & 4 & longitude ′: Part II 40\\
\TnStar{Aquarius-18}{18}The trailing one of those in the outflow of the water, which is the Mouth of the Southern Fish & α PsA & 318 & 10 & 20 & 20 & S & 1 & \\
\TnPlain{19}The northern one of the two to the south of those in the handle & ψ¹ Aqr & 330 & 10 & 3 & 30 & S & 4 & \\
\TnStar{Aquarius-20}{20}The leading one of the two close together in the shank of the Water-pourer & θ Aqr & 322 & 50 & 4† & 30 & N & 3 & Nallino: all the numbers but the side are those of the twelfth star; the true ones are 317° 20′, 3° 0′ north, magnitude 4; latitude °: Part II 7\\
\TnNone{}The northern one of the two on the southern side of the handle &  & 330 & 10 & 3 & 30 & N & 5 & The nineteenth star repeated in the codex; Nallino leaves the row out of his translation\\
\NalAt{166}\TnStar{Aquarius-21}{21}The one on the right buttock of the Water-pourer & σ Aqr & 319 & 50 & 0* & 50* & S & 5 & latitude °: codex 3; latitude ′: codex 20\\
\TnStar{Aquarius-22}{22}The middle one of the three in the first bend of the handle & A² Aqr & 333 & 20* & 14 & 45 & S* & 5* & longitude ′: codex 0; side: codex N; magnitude: codex 4\\
\TnStar{Aquarius-23}{23}The first of the three in the second bend of the handle & \emph{c}¹ Aqr & 323* & 0 & 14 & 45 & S & 4 & longitude °: codex 328\\
\TnStar{Aquarius-24}{24}The southern one of the two in his left buttock & ι Aqr & 312* & 50 & 1* & 40 & S & 4 & longitude °: codex 317; latitude °: codex 11\\
\TnPlain{25}The middle one of the other three in the second bend of the handle & \emph{b}² Aqr & 328 & 40 & 15 & 0 & S & 4 & Nallino's translation has “first”, as the codex does\\
\TnStar{Aquarius-26}{26}The northern one of the two in his left shank, under the knee & \emph{g}¹ Aqr & 319 & 0 & 9 & 0 & S* & 5 & side: codex N\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of those not in his figure}} & \\*
\TnStar{Aquarius-27}{27}The leading one of the three that follow the handle of the jar & 2 Cet & 337 & 50* & 15 & 30 & S & 4 greater* & longitude ′: codex 30; magnitude: codex 2 greater\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{265}}\\*
\TnStar{Aquarius-28}{28}The northern one of the two that remain & 6 Cet & 340 & 50 & 14 & 40 & S & 4 greater & \\
\TnStar{Aquarius-29}{29}The star that follows them, just after the handle of the jar & 7 Cet & 340 & 10 & 18 & 15 & S & 4 greater & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the names of the stars of the figures of the two Fishes}} & \\*
\TnStar{Pisces-1}{1}The one in the mouth of the leading Fish, the southern one & β Psc & 332 & 50 & 9 & 15 & N & 4 greater & \\
\TnStar{Pisces-2}{2}The southern one of the two in the head of this Fish & γ Psc & 335* & 20 & 7 & 30 & N & 4* & longitude °: codex 334; magnitude: codex 3\\
\TnPlain{3}And the northern one of these two stars in its head & \emph{b} Psc & 337 & 10 & 9 & 20 & N & 4 & \\
\TnPlain{4}The leading one of the two in its back & θ Psc & 339 & 20 & 9 & 30 & N & 4 & \\
\TnStar{Pisces-5}{5}The second star of the two in its back & ι Psc & 341 & 50 & 7* & 30 & N & 4 & latitude °: codex 20\\
\TnStar{Pisces-6}{6}The leading one of the two in the belly of the southern Fish & κ Psc & 337* & 10 & 4* & 30 & N & 4 & longitude °: codex 340; latitude °: codex 3\\
\TnStar{Pisces-7}{7}The trailing star of them & λ Psc & 340* & 50 & 3 & 30 & N & 4 & longitude °: codex 342|347\\
\NalAt{167}\TnPlain{8}The star in the tail of this Fish & ω Psc & 347 & 10 & 6 & 20 & N & 4 & \\
\TnStar{Pisces-9}{9}The leading one of those in its tail, on the flaxen cord & \emph{d} Psc & 352 & 10 & 5 & 45 & N & 6 & Ptolemy has “the first of those on the cord, counting from the tail”; the translators read “on” for “from” (Nallino)\\
\TnStar{Pisces-10}{10}The one that follows this star & 51 Psc & 354* & 10 & 3 & 45 & N & 6* & longitude °: codex 355; magnitude: codex 5\\
\TnPlain{11}The leading one of the three bright ones after those mentioned before & δ Psc & 358 & 20 & 2 & 15 & N & 4 & \\
\TnStar{Pisces-12}{12}The middle one of them & ε Psc & 1 & 40 & 1 & 10 & N & 4 & \\
\TnStar{Pisces-13}{13}The one that follows this, of the three & ζ Psc & 4 & 10 & 6 & 0 & S* & 4 & side: codex N\\
\TnStar{Pisces-14}{14}The northern one of the two close together in the handle & \emph{e} Psc & 3 & 30 & 2 & 0 & S* & 6 & “The handle” is an error, here and at the sixteenth star, for “the bend” of the cord (Nallino); side: codex N\\
\TnStar{Pisces-15}{15}The southern star of them & \emph{f} Psc & 4 & 30 & 5 & 0 & S* & 6 & side: codex N\\
\TnStar{Pisces-16}{16}The middle one of the three after the handle & ν Psc & 9 & 30 & 4 & 40 & S† & 4 & side: Part II S\\
\TnPlain{17}The one on the knot of the two flaxen cords & α Psc & 13 & 40 & 8 & 30 & N† & 3 & side: Part II S\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{266}}\\*
\TnStar{Pisces-18}{18}The leading one north of the knot of the flaxen cord & ο Psc & 11 & 40 & 1 & 20 & N & 5† & magnitude: Part II 4\\
\TnPlain{19}The middle one of the three in the knot & η Psc & 11 & 50 & 5 & 20 & N & 3 & \\
\TnPlain{20}The northern one of the two in the mouth of the northern Fish & \emph{g} Psc & 13 & 10 & 21 & 45 & N & 5 & \\
\TnPlain{21}The northern one of the three on the tip of the tail & ρ Psc & 11 & 40 & 9 & 0 & N & 4 & \\
\TnPlain{22}The leading one of the three on the spine of this Fish & ψ¹ Psc & 6 & 50 & 14 & 20 & N & 4 & \\
\TnStar{Pisces-23}{23}The middle one of them & ψ² Psc & 7 & 50 & 13 & 0 & N & 4* & magnitude: codex 3\\
\TnPlain{24}The trailing one of these three & ψ³ Psc & 8 & 50 & 12 & 0 & N & 4 & \\
\TnStar{Pisces-25}{25}The northern one of the two in its belly & υ Psc & 13 & 20 & 17 & 0 & N & 4* & magnitude: codex 6\\
\TnPlain{26}The southern star of them & φ Psc & 11 & 0 & 15 & 20 & N & 4 & \\
\TnPlain{27}The one on its trailing spine, by its tail & χ Psc & 11 & 10 & 11 & 45 & N & 4 & \\
\NalAt{168}\TnStar{Pisces-28}{28}And of those not in their figures, the one just under the quadrilateral & 27 Psc & 342* & 20* & 2 & 40 & S & 4 & longitude °: codex 352; longitude ′: codex 46\\
\end{longtable}}
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries Of the names of the fixed stars in the constellations south of the belt of the signs, for the year 1191 of Dhū l-Qarnayn\par}\nopagebreak
{\small\setlength{\tabcolsep}{3pt}\begin{longtable}{L{44mm}L{12mm}R{7mm}R{5mm}R{6mm}R{5mm}L{4.7mm}L{18mm}L{29.3mm}}
\textbf{Description} & \textbf{Star} & \multicolumn{2}{c}{\footnotesize\bfseries Longitude} & \multicolumn{3}{c}{\footnotesize\bfseries Latitude} & {\footnotesize\bfseries Magnitude} & \textbf{Notes}\\
 & & ° & ′ & ° & ′ & & & \\\hline\endhead
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the stars of Qīṭus, which is the Beast of the Sea}} & \\*
\TnStar{Cetus-1}{1}The one on the tip of the nose of the Beast of the Sea, which is Qīṭus & λ Cet & 28 & 50 & 7 & 45 & S & 4* & magnitude: codex 3\\
\TnPlain{2}The trailing one of the three in its throat, on the tip of its jaw & α Cet & 28 & 50 & 12 & 20 & S & 3 & \\
\TnPlain{3}The middle one of them, which is in the middle of its mouth & γ Cet & 23 & 50 & 11 & 30 & S & 3 & \\
\TnStar{Cetus-4}{4}The leading one of the three on its chin & δ Cet & 21 & 40 & 14 & 0 & S & 3 & \\
\TnStar{Cetus-5}{5}The one on its forehead, above its eye & ν Cet & 21 & 20 & 8 & 10* & S & 4 & latitude ′: codex 45\\
\TnPlain{6}The southern one of its trailing side & π Cet & 18 & 10 & 27 & 30 & S & 3 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{267}}\\*
\TnPlain{7}The middle one of the three in its body & τ Cet & 3 & 10 & 25 & 20 & S & 3 & \\
\TnPlain{8}The northern one of these three & ζ Cet & 6 & 10 & 20 & 0 & S & 3 & \\
\TnStar{Cetus-9}{9}The trailing one of the two stars in its tail & θ Cet & 0 & 50 & 15 & 20 & S & 3 & \\
\TnStar{Cetus-10}{10}The leading one of them & η Cet & 356* & 10 & 15 & 40* & S & 3 & longitude °: codex 346; latitude ′: codex 30\\
\TnStar{Cetus-11}{11}The northern one in its leading side &  & 350 & 30 & 13 & 0 & S & 5 greater & \\
\TnStar{Cetus-12}{12}The northern one by the two on the tip of its tail & ι Cet & 345 & 50 & 9 & 40 & S & 3 lesser* & magnitude: codex 3 greater\\
\TnStar{Cetus-13}{13}The southern star on the tip of its tail & β Cet & 346* & 50 & 20 & 20* & S & 3 greater* & longitude °: codex 345; latitude ′: codex 40; magnitude: codex 4 lesser\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Giant}} & \\*
\TnPlain{1}The nebulous one in his head & λ Ori & 68 & 10 & 16 & 30 & S & nebulous & \\
\NalAt{169}\TnPlain{2}The bright one on his right shoulder, which is the Shoulder of al-Jawzāʾ & α Ori & 73 & 10 & 17 & 0 & S & 1 lesser & \\
\TnPlain{3}The one on his left shoulder & γ Ori & 65 & 10 & 17 & 30 & S & 2 greater† & magnitude: Part II 2 lesser\\
\TnStar{Orion-4}{4}And the one under this one on his left shoulder & A Ori & 66 & 10* & 18* & 0 & S & 4 lesser & This row is written in the margin of the codex (Nallino); longitude ′: codex 20; latitude °: codex 8\\
\TnPlain{6}The northern one of the nine on the pelt in his left hand & 15 Ori & 61 & 40 & 8 & 0 & S & 4 & \\
\TnStar{Orion-5}{5}The star on his right elbow & μ Ori & 75 & 30 & 14 & 30 & S & 4 & \\
\TnPlain{7}The sixth of them, in the north & π¹ Ori & 56 & 0 & 15 & 50 & S & 3 & \\
\TnPlain{8}The seventh, after this one in the north & π³ Ori & 56 & 0 & 17 & 10 & S & 3 & \\
\TnStar{Orion-9}{9}The eighth, after it in the north & π⁵ Ori & 56 & 30 & 20* & 20 & S & 3 & latitude °: codex 21\\
\TnStar{Orion-10}{10}The ninth, which is in the south of those on the pelt and is called al-Mijlad, the Whip & π⁶ Ori & 57 & 30 & 21* & 30 & S & 3 & “Al-Mijlad” is Nallino's conjecture for the codex's “\AR{المحله}”; he knows the name from nowhere else; latitude °: codex 29\\
\TnPlain{11}The leading one of the three in the belt & δ Ori & 66 & 30 & 24 & 10 & S & 2 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{268}}\\*
\TnStar{Orion-12}{12}The middle one of them & ε Ori & 68 & 30 & 24 & 50* & S & 2 & latitude ′: codex 30\\
\TnStar{Orion-13}{13}The trailing one of the three in the belt & ζ Ori & 69 & 20 & 25 & 40 & S & 2 & \\
\TnPlain{14}The one by the hilt of his sword & η Ori & 65 & 0 & 25 & 50 & S & 3 & \\
\TnStar{Orion-15}{15}The northern one of the three adjoining ones by the tip of the sword & \emph{c} Ori & 67 & 40* & 28* & 40 & S & 4 & longitude ′: codex 50; latitude °: codex 20\\
\TnStar{Orion-16}{16}The middle one of these three & θ² Ori & 67 & 50 & 29 & 10 & S & 3 lesser & \\
\TnStar{Orion-17}{17}The leading one of these three, which is the southern one of them & ι Ori & 67 & 50 & 29 & 20† & S & 3 & latitude ′: Part II 50\\
\TnStar{Orion-18}{18}The bright one on the tip of his left foot, which is the Foot of al-Jawzāʾ & β Ori & 61 & 0 & 31 & 30 & S & 1 & \\
\TnStar{Orion-19}{19}The star north of this, which is above his ankle & τ Ori & 62 & 10 & 30 & 15 & S & 4 & \\
\TnPlain{20}The outlying one under his left heel & \emph{e} Ori & 64 & 30 & 31 & 10 & S & 4 & \\
\NalAt{170}\TnStar{Orion-21}{21}The one under his trailing right knee & κ Ori & 71 & 20 & 33 & 30 & S & 3 greater & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the River}} & \\*
\TnStar{Eridanus-1}{1}The one on the tip of the foot of the Giant, which is at the head of the River & λ Eri & 59* & 30 & 31* & 50 & S & 4 greater & longitude °: codex 69; latitude °: codex 30\\
\TnStar{Eridanus-2}{2}The large bright one, which is the last of the stars of the River & θ Eri & 11 & 20 & 53* & 30 & S & 1 & latitude °: codex 33\\
\TnStar{Eridanus-3}{3}The following one of the four in the stretch & γ Eri & 38 & 10 & 32 & 50 & S & 3 & The Arabic has “the one that follows the four”: the codex omits “of” (Nallino)\\
\TnPlain{4}The third, ahead of the middle one & δ Eri & 35 & 20 & 28 & 50 & S & 3 & \\
\TnPlain{5}The leading one of the four & ε Eri & 33 & 10 & 28 & 0 & S & 3 & \\
\TnStar{Eridanus-6}{6}The trailing one of the four & ζ Eri & 28 & 20* & 25 & 30 & S & 3 & longitude ′: codex 30\\
\TnStar{Eridanus-7}{7}The third star, which is before this fourth one & η Eri & 23 & 20 & 23 & 30 & S & 3 & \\
\TnPlain{8}The one in the bend of the River, which is at the end of the breast of Qīṭus & τ¹ Eri & 16 & 20 & 32 & 10 & S & 4 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{269}}\\*
\TnStar{Eridanus-9}{9}The northern one in the leading side of the four in the Ford & τ⁶ Eri & 32 & 30 & 41 & 20 & S & 4 & “The Ford” is Nallino's tentative conjecture for the codex's “\AR{الجوزا}”, which he does not understand; Ptolemy has “in the trapezium”\\
\TnPlain{10}The trailing one of these four & τ⁹ Eri & 35 & 50 & 43 & 20 & S & 4 & \\
\TnStar{Eridanus-11}{11}The trailing one of the two after the bend, which is called al-Turba & υ⁵ Eri & 39 & 20 & 53 & 50 & S & 4 & “The bend” is Nallino's conjecture for the codex's “the desert”; the name al-Turba, “the grave”, is certainly a false reading (Nallino)\\
\TnStar{Eridanus-12}{12}The trailing one of the three after the two & υ³ Eri & 29 & 0 & 53 & 0 & S & 4 & \\
\TnStar{Eridanus-13}{13}The northern one of the two facing each other & υ⁶ Eri & 45 & 20 & 53* & 20 & S & 4 & latitude °: codex 63\\
\NalAt{171}\TnStar{Eridanus-14}{14}The southern one of them & υ Eri & 46 & 10 & 51 & 45* & S & 4 & latitude ′: codex 50\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of the stars of the Hare}} & \\*
\TnStar{Lepus-1}{1}The northern one of the four on its back, in the leading side & ι Lep & 60 & 30 & 35 & 0 & S & 5 & “On its back” is wrong: Ptolemy and the others have “on its ears” (Nallino)\\
\TnPlain{2}The northern one of the trailing side of them & ν Lep & 62 & 30 & 35 & 40 & S & 5 & \\
\TnStar{Lepus-3}{3}The southern one of those in the leading side & κ Lep & 61 & 0 & 36 & 30 & S & 5 & The codex leaves out the name of this star but keeps its numbers, so that the names down to the fifth star of the Dog stand one row too high, until the scribe inserts a false name. Nallino's translation, like the English, gives each row its genuine name. The Arabic has “the star on the chin of the Hare”\\
\TnPlain{4}The star on the chin of the Hare & μ Lep & 60 & 20 & 39 & 15 & S & 4 greater & The Arabic has “the one ahead of the tip of its left fore foot”\\
\TnPlain{5}The one ahead of the tip of its left fore foot & ε Lep & 57 & 20 & 45 & 15 & S & 4 greater & The Arabic has “the one on the middle of its body”\\
\TnStar{Lepus-6}{6}The one on the middle of its body & α Lep & 67* & 0 & 41 & 30 & S & 3 & The Arabic has “the star under its belly”; longitude °: codex 61\\
\TnStar{Lepus-7}{7}The star under its belly & β Lep & 65 & 30 & 44 & 20* & S & 3 & The Arabic has “the northern one of the two in the hind feet”; latitude ′: codex 50\\
\TnPlain{8}The northern one of the two in the hind feet & δ Lep & 72 & 10 & 44 & 0 & S & 4 greater & The Arabic has “the southern star of them”\\
\TnStar{Lepus-9}{9}The southern star of them & γ Lep & 70 & 10 & 45 & 50* & S & 4 greater & The Arabic has “the star on its back”; latitude ′: codex 45\\
\TnStar{Lepus-10}{10}The star on its back & ζ Lep & 71 & 10 & 38 & 20* & S & 4 greater & The Arabic has “the star on the tip of its rump”; latitude ′: codex 40\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{270}}\\*
\TnPlain{11}The star on the tip of its rump & η Lep & 73 & 50 & 38 & 10 & S & 4 greater & The Arabic has “the star on its ears”, and puts the row under the heading of the Dog\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Dog}} & \\*
\TnStar{CanisMaior-1}{1}The star on its ears & θ CMa & 90 & 50* & 35 & 0 & S & 4 & The Arabic has “the star in its head”; longitude ′: codex 30\\
\TnPlain{2}The star in its head & μ CMa & 92 & 30 & 36 & 30 & S & 5 & The Arabic has “the bright one in the mouth of the Dog, which is al-Shiʿrā al-Yamāniya”\\
\TnStar{CanisMaior-3}{3}The bright one in the mouth of the Dog, which is al-Shiʿrā al-Yamāniya & α CMa & 88* & 50 & 39* & 10 & S & 1 & The Arabic has “the one on the tip of its fore foot”; longitude °: codex 108; latitude °: codex 59\\
\NalAt{172}\TnStar{CanisMaior-4}{4}The one on the tip of its fore foot & β CMa & 82* & 10 & 41 & 20 & S & 3 & The Arabic has “the one at the root of its left thigh”; longitude °: codex 102\\
\TnStar{CanisMaior-5}{5}The one at the root of its left thigh & δ CMa & 97 & 50 & 48 & 45 & S & 3 lesser & The Arabic has “the one at the root of its right thigh”, the name that the scribe inserts to restore the order (Nallino)\\
\TnPlain{6}The one under its belly, between its thighs & ε CMa & 94 & 50 & 51 & 30 & S & 3 & \\
\TnStar{CanisMaior-7}{7}The one on its right foot & ζ CMa & 80* & 50 & 53 & 45 & S & 3 & longitude °: codex 100\\
\TnStar{CanisMaior-8}{8}The star in its tail & η CMa & 103 & 20 & 50* & 40 & S & 3 lesser* & latitude °: codex 30; magnitude: codex nebulous lesser\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And of those not in its figure}} & \\*
\TnPlain{9}The trailing one of the two bright ones & β Col & 70 & 10 & 59 & 40 & S & 2 & \\
\TnPlain{10}The leading one of them & α Col & 67 & 10 & 57 & 40 & S & 2 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the stars of the Forerunner of the Dog}} & \\*
\TnStar{CanisMinor-1}{1}The one in the Forerunner of the Dog, which is on its neck & β CMi & 96 & 10 & 14* & 0 & S & 4 & latitude °: codex 54\\
\TnStar{CanisMinor-2}{2}The bright following one, in its loins, which is al-Shiʿrā al-Shāmiya & α CMi & 100 & 20 & 16* & 10 & S & 1 & The word printed “\AR{حقه}” is read here as “\AR{حقوه}”, “its loins”; Nallino's translation leaves it out; latitude °: codex 56\\
\end{longtable}}
\par\needspace{11\baselineskip}\smallskip{\centering\bfseries The rest of the stars of the figure of Aqrāṭīr, which is the Cup\par{\normalfont\footnotesize\itshape A folio of the codex is lost here: it held the stars of the Ship and of the Water-snake and the first stars of the Cup (Nallino)\par}\par}\nopagebreak
{\small\setlength{\tabcolsep}{3pt}\begin{longtable}{L{44mm}L{12mm}R{7mm}R{5mm}R{6mm}R{5mm}L{4.7mm}L{18mm}L{29.3mm}}
\textbf{Description} & \textbf{Star} & \multicolumn{2}{c}{\footnotesize\bfseries Longitude} & \multicolumn{3}{c}{\footnotesize\bfseries Latitude} & {\footnotesize\bfseries Magnitude} & \textbf{Notes}\\
 & & ° & ′ & ° & ′ & & & \\\hline\endhead
\TnPlain{1}The star on the northern rim of the mouth of the Cup & ε Crt & 160 & 30 & 13 & 40 & S & 4 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{271}}\\*
\TnStar{Crater-2}{2}The star on the southern handle of the Cup & η Crt & 170* & 20 & 16 & 10 & S & 4 & longitude °: codex 171\\
\TnStar{Crater-3}{3}The one on the northern handle of the Cup & θ Crt & 162 & 50 & 11 & 50* & S & 4* & latitude ′: codex 30; magnitude: codex 5\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Crow}} & \\*
\NalAt{173}\TnStar{Corvus-1}{1}The one on the beak of the Crow, by the Water-snake & α Crv & 176* & 30 & 21 & 40 & S & 3 & longitude °: codex 186\\
\TnStar{Corvus-2}{2}The one on its neck, near its head & ε Crv & 175* & 30 & 19 & 40 & S & 3 & longitude °: codex 188\\
\TnPlain{3}The one in the right, leading wing & γ Crv & 174 & 40 & 14 & 50 & S & 3 & \\
\TnStar{Corvus-4}{4}The leading one of the two in the trailing wing & δ Crv & 177 & 50* & 12 & 30 & S & 3 & longitude ′: codex 30\\
\TnStar{Corvus-5}{5}The trailing star of them & η Crv & 178 & 10 & 11 & 45† & S & 4 & latitude ′: Part II 45\\
\TnPlain{6}The one on the tip of its foot, by the Water-snake & β Crv & 181 & 40 & 18 & 50† & S & 4† & latitude ′: Part II 10; magnitude: Part II 3\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the names of the stars of Qanṭāwurus, which is the figure of a man and a horse and is called al-Ẓulmān, the Male Ostriches}} & \\*
\TnStar{Centaurus-1}{1}The southern one of the four in the head of Qanṭāwurus & \emph{g} Cen & 201 & 40* & 21 & 40 & S & 5 greater & longitude ′: codex 20\\
\TnStar{Centaurus-2}{2}The northern star of them & \emph{h} Cen & 201 & 10 & 18 & 50 & S & 5 greater & \\
\TnStar{Centaurus-3}{3}The leading one of the two middle ones that remain & \emph{i} Cen & 200 & 20 & 20 & 30 & S & 4 greater & \\
\TnStar{Centaurus-4}{4}The trailing one of these two, which is the remaining one of the four & \emph{k} Cen & 201 & 10 & 20 & 0 & S & 5 greater & The Arabic has “the second of the four”, an error for “the remaining one” (Nallino)\\
\TnPlain{5}The one on his left, leading shoulder & ι Cen & 197 & 20 & 25 & 40 & S & 3 & \\
\TnStar{Centaurus-6}{6}The one on his right, trailing shoulder & θ Cen & 206 & 50* & 22 & 30 & S & 3 & longitude ′: codex 30\\
\TnStar{Centaurus-7}{7}The one of the two that remain, on the top of the shoot & π Cen & 213 & 10 & 18 & 15 & S & 4 greater & \\
\TnPlain{8}The leading one of the three on his right side & τ Cen & 204 & 30 & 28 & 20 & S & 4 greater & \\
\TnPlain{9}The middle one of them & υ Cen & 205 & 10 & 29 & 20 & S & 4 greater & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{272}}\\*
\TnStar{Centaurus-10}{10}The trailing one of these three & φ Cen & 206 & 20 & 28 & 0 & S & 4 greater & \\
\TnPlain{11}The one on his right arm & \emph{m} Cen & 207 & 30 & 26 & 30 & S & ? greater† & magnitude: Part II 4 greater\\
\TnPlain{12}The one on his right forearm & κ Cen & 214 & 0 & 25 & 15 & S & 3 & \\
\TnStar{Centaurus-13}{13}The bright one at the root of his left side & λ Cen & 209 & 10 & 33 & 30 & S & 3 & \\
\TnStar{Centaurus-14}{14}The trailing one of the faint stars north of it & \emph{n} Cen & 208 & 50 & 31 & 0 & S & 5* & magnitude: codex 4\\
\NalAt{174}\TnStar{Centaurus-15}{15}The leading one of the faint stars north of it & χ Cen & 208 & 0 & 30 & 20 & S & 5 & \\
\TnStar{Centaurus-16}{16}The trailing one of the three on his flank, on his right & μ Cen & 197* & 0 & 40 & 0 & S & 3 & longitude °: codex 193\\
\TnStar{Centaurus-17}{17}The leading one of the two close together in the right thigh of the horse & β Cen & 193 & 50* & 46 & 10 & S & 3 & longitude ′: codex 30\\
\TnStar{Centaurus-18}{18}The leading one of the two under the belly of the horse &  & 207 & 30* & 43 & 0 & S & 2 & longitude ′: codex 20\\
\TnStar{Centaurus-19}{19}The trailing star of them &  & 208 & 50 & 43 & 45 & S & 3 & Al-Ṣūfī says that there is no star at this place (Nallino)\\
\TnPlain{20}The one in his right thigh, near the foot & ν Cen & 201 & 10 & 51 & 10 & S & 2 & \\
\TnPlain{21}The one on his left foot, on the hoof & ζ Cen & 202 & 20 & 55 & 20 & S & 2 & \\
\TnStar{Centaurus-22}{22}The bright one on the tip of his right fore foot, which is the Foot of the Horse & α Cen & 199 & 30 & 41 & 10 & S & 1 & Perhaps “the Horse” is an error for “Qanṭāwurus”; compare the last line of p. 275. Other Arabic authors call the star the Foot of Qanṭāwurus. The longitude comes from a mistake in the sign, 19° 30′ of Libra for 19° 30′ of Scorpio; al-Ṣūfī notes the same error in al-Battānī, in many copies of the Almagest and in the Verified Tables (Nallino)\\
\TnStar{Centaurus-23}{23}The star on the left knee of his leg & γ Cen & 215* & 20* & 45 & 20 & S & 2 & longitude °: codex 216; longitude ′: codex 0\\
\TnStar{Centaurus-24}{24}The one on his right hock & ξ Cen & 206* & 30 & 51 & 40 & S & 2 & longitude °: codex 207\\
\TnStar{Centaurus-25}{25}The sixth of those on the right hind leg & ε Cen & 205 & 50 & 49 & 10 & S & 4† & Ptolemy has “the outlying one under the right hind foot”: the translation that al-Battānī used read “sixth” (ἕκτος) for “outside” (ἐκτός) (Nallino); magnitude: Part II 4\\
\TnStar{Centaurus-26}{26}The one under the middle of his left thigh & \emph{f} Cen & 197 & 30 & 55 & 10 & S & 4 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Beast}} & \\*
\NalAt{175}\TnStar{Lupus-1}{1}The star on the tip of the hind foot of the Beast & ο Lup & 219 & 10 & 24 & 50 & S & 3 & Baily reads “fore” for “hind”, more correctly (Nallino)\\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{273}}\\*
\TnStar{Lupus-2}{2}The one on the middle of its hind thigh & α Lup & 217* & 0* & 29 & 10 & S & 3 & longitude °: codex 216; longitude ′: codex 40\\
\TnPlain{3}The northern one of the three on the tip of its tail & κ Lup & 214 & 10 & 29 & 20 & S & 4 greater & \\
\TnStar{Lupus-4}{4}The southern one of the two in its fore foot & ε Lup & 218 & 20 & 11 & 30 & S & 4 greater & \\
\TnPlain{5}The northern one of the two in its neck & μ Lup & 230 & 30 & 15 & 20 & S & 4 greater & \\
\TnStar{Lupus-6}{6}The northern one of the two in its fore foot & δ Lup & 217 & 40 & 10 & 0 & S & 4 greater & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{Of the names of the stars of the figure of the Censer, which is called the Spreader of Scent}} & \\*
\TnPlain{1}The northern one of the two at the bottom of the Censer & γ Ara & 248 & 50 & 22 & 40 & S & 5 & \\
\TnStar{Ara-2}{2}The one in the middle of its top, which is the place of the fire & α Ara & 247 & 20 & 26 & 30 & S & 4 greater & \\
\TnPlain{3}The southern one of the two close together in the flame of the fire & ζ Ara & 246 & 20 & 34 & 10 & S & 4 greater & \\
\TnStar{Ara-4}{4}The one on the tip of the flame, of the tongue of fire &  & 242 & 0 & 34 & 0 & S & 4 & \\
\TnStar{Ara-5}{5}{}[The southern one of the two at the bottom of the Censer] &  & 254 & 10 & 25* & 45 & S & 4 & The scribe leaves out the name of this star; Nallino supplies it; latitude °: codex 21\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Southern Crown}} & \\*
\NalAt{176}\TnStar{CoronaAustralis-1}{1}The leading one of the six in the arc of the Southern Crown & α CrA & 260 & 20 & 21 & 30 & S & 4 & \\
\TnPlain{2}The fourth star of these six & β CrA & 266 & 0 & 20 & 0 & S & 4 & \\
\TnPlain{3}The one that follows it, which is ahead of the knee of the Archer & η CrA & 267 & 20 & 18 & 30 & S & 5 & \\
\TnStar{CoronaAustralis-4}{4}The bright one that follows this on the north & θ CrA & 268 & 10 & 17 & 10 & S & 2 & \\
\TnStar{CoronaAustralis-5}{5}The one north of this bright one & γ CrA & 268* & 0 & 16 & 0 & S & 4 & longitude °: codex 272\\
\TnPlain{6}The leading one of the two faint ones & ν CrA & 265 & 50 & 14 & 50 & S & 6 & \\
\TnStar{CoronaAustralis-7}{7}The remaining star of the faint ones & ι CrA & 263 & 0 & 14 & 40 & S & 5 & \\
\multicolumn{9}{l}{\footnotesize\sffamily\ArAlso{274}}\\*
\TnStar{CoronaAustralis-8}{8}The one preceding this, too & κ CrA & 260 & 50* & 15 & 50 & S & 5 & longitude ′: codex 30\\
\TnStar{CoronaAustralis-9}{9}The remaining star, south of this & λ CrA & 260 & 20 & 18 & 30* & S & 5 & latitude ′: codex 50\\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{The names of the stars of the figure of the Southern Fish}} & \\*
\TnStar{PiscisAustralis-1}{1}{}[The leading one of the three in the southern curve of the head] & β PsA & 311 & 50 & 20 & 20 & S & 4 & The Arabic has the name of the first star, “the star in the mouth of the Southern Fish, at the end of the water”. Al-Battānī leaves out the numbers of that star, which is the eighteenth of the Water-pourer; the scribe gave it the numbers of this star and left out this star's name (Nallino)\\
\TnPlain{3}The one that follows this star & γ PsA & 315 & 20 & 22 & 15† & S & 4 & latitude ′: Part II 15\\
\TnStar{PiscisAustralis-4}{4}The third, trailing one of these three preceding ones & δ PsA & 316 & 30 & 22 & 10† & S & 4 & latitude ′: Part II 30\\
\TnStar{PiscisAustralis-5}{5}The star in the throat of the Fish & ε PsA & 315 & 30 & 16 & 15* & S & 4 greater & latitude ′: codex 10\\
\TnStar{PiscisAustralis-6}{6}The southern one on the southern spine & μ PsA & 306 & 20 & 19* & 30 & S & 5 & latitude °: codex 9\\
\TnStar{PiscisAustralis-7}{7}The trailing one of the two in its belly & ζ PsA & 312 & 20 & 15 & 10 & S & 5* & magnitude: codex 4\\
\TnStar{PiscisAustralis-8}{8}The leading one of them & λ PsA & 310 & 0 & 14 & 40 & S & 4* & magnitude: codex 3\\
\TnStar{PiscisAustralis-9}{9}The trailing one of the three on the northern spine & η PsA & 306 & 20 & 15* & 0 & S & 4 & latitude °: codex 12\\
\TnPlain{10}The middle one of these three & θ PsA & 303 & 0 & 16 & 30 & S & 4 & \\
\TnPlain{11}The leading one of these three & ι PsA & 302 & 10 & 18 & 10 & S & 4 & \\
\TnPlain{12}The one on the tip of its tail & κ PsA & 301 & 20 & 22 & 15 & S & 4 & \\
\multicolumn{8}{>{\raggedright\arraybackslash}p{98mm}}{\emph{And near it, of those not in its figure}} & \\*
\NalAt{177}\TnStar{PiscisAustralis-13}{13}The leading one of the three bright ones &  & 289 & 10 & 22 & 20 & S & 3 lesser & \\
\TnStar{PiscisAustralis-14}{14}The middle one of these three &  & 292* & 20* & 22 & 10 & S & 3 lesser & longitude °: codex 262; longitude ′: codex 10\\
\TnStar{PiscisAustralis-15}{15}The trailing one of these three &  & 295 & 10 & 21 & 0 & S & 3 lesser† & magnitude: Part II 3 lesser\\
\TnStar{PiscisAustralis-16}{16}The faint star ahead of it &  & 293 & 10 & 20 & 50 & S & 5* & magnitude: codex 4\\
\end{longtable}}

\begin{landscape}
\par\needspace{8\baselineskip}\bigskip\TabHead{tab-status1211}{The tables of the stars for the year 1211}{The tables of the stars for the year 1211}\nobreak\medskip

\par\needspace{7\baselineskip}\smallskip{\centering\footnotesize Folio 237 verso of the codex\par}\nopagebreak\Ar{275}
\par\needspace{7\baselineskip}\smallskip{\centering\bfseries The states of the well-known fixed stars of the first magnitude for the year 1211 of Dhū l-Qarnayn\par{\normalfont\footnotesize\itshape The Arabic has 1251, here and in the following titles, clearly an error for 1211 (Nallino)\par}\par}\nopagebreak
{\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}{R{5mm}L{40mm}L{12mm}R{6.5mm}R{5.5mm}L{3.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{7.8mm}R{5.5mm}L{13mm}L{53.7mm}}
\textbf{No.} & \textbf{The names of the fixed stars of the first magnitude and some of the second} & \textbf{Star} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their distances from the equator} & \rotatebox{90}{\scriptsize\bfseries Direction} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their altitude in the middle of the sky} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Half their stay above the earth} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees that culminate with them} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they rise} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they set} & {\scriptsize\bfseries Ranks of magnitude} & \textbf{Notes}\\
 & & & ° & ′ & & ° & ′ & ° & ′ & ° & ′ & ° & ′ & ° & ′ & & \\\hline\endhead
\NalAt{178}\TnRow{q1}{1} & The Lance-bearing Simāk & α Boo & 25 & 39 & N & 79 & 39 & 100† & 25 & 202 & 58† & 180 & 31 & 239 & 7 & 1 & half stay °: Part II 110; culminating ′: Part II 48\\
\TnRow{q2}{2} & The Falling Eagle & α Lyr & 38 & 25 & N & 92* & 25 & 125 & 8 & 269 & 20 & 224* & 25 & 314 & 25 & 1 & altitude °: codex 96; rising °: codex 124\\
\TnRow{q3}{3} & al-ʿAnz, which is al-ʿAyyūq & α Aur & 43 & 10 & N & 97* & 10 & 132 & 58 & 61 & 34 & 25 & 45 & 84* & 28 & 1 & altitude °: codex 67; setting °: codex 107\\
\TnRow{q4}{4} & al-Dabarān & α Tau & 13 & 19 & N & 67 & 19 & 99 & 54 & 55* & 25 & 61 & 4* & 51* & 32 & 1 & culminating °: codex 35; rising ′: codex 10; setting °: codex 251\\
\TnRow{q5}{5} & The Heart of the Lion & α Leo & 16 & 47 & N & 70 & 47 & 102 & 50 & 134 & 20 & 134 & 5 & 134 & 43 & 1 & \\
\TnRow{q6}{6} & The Tail of the Lion & β Leo & 19 & 36 & N & 73 & 36 & 105 & 1 & 160 & 52 & 153 & 5 & 175 & 48 & 1 & \\
\TnRow{q7}{7} & The trailing one of the outflow of the water & α PsA & 33 & 45 & S* & 20 & 15 & 63* & 50 & 325 & 25 & 350* & 15* & 312 & 6 & 1 & direction: codex N; half stay °: codex 303; rising °: codex 307; rising ′: codex 40\\
\NalAt{179}\TnRow{q8}{8} & The Unarmed Simāk & α Vir & 4 & 49 & S* & 49 & 11* & 86* & 31 & 186 & 43 & 188* & 0 & 184* & 20 & 1 & direction: codex N; altitude ′: codex 41; half stay °: codex 106; rising °: codex 173; setting °: codex 174\\
\TnRow{q9}{9} & The root of the tail of the Archer & ω Sgr & 30 & 0 & S* & 24 & 0 & 65 & 12 & 274 & 30 & 280 & 40 & 268 & 43 & 1 & Al-Battānī computed it from the numbers that the catalogue gives to the sixteenth star of the Archer (Nallino); direction: codex N\\
\TnRow{q10}{10} & The Shoulder of al-Jawzāʾ & α Ori & 5 & 30 & N & 59 & 30 & 94 & 0 & 76 & 25 & 89* & 45 & 64 & 50 & 1 & rising °: codex 109\\
\TnRow{q11}{11} & The Foot of al-Jawzāʾ & β Ori & 10 & 20 & S* & 43 & 40 & 82* & 21 & 69 & 56 & 94 & 0 & 49* & 40* & 1 & direction: codex N; half stay °: codex 102; setting °: codex 44; setting ′: codex 0\\
\TnRow{q12}{12} & The trailing one of the stars of the River & θ Eri & 43 & 45 & S* & 10 & 15 & 45 & 48 & 39 & 3 & 98 & 20 & 353 & 43 & 1 & direction: codex N\\
\TnRow{q13}{13} & al-Shiʿrā al-Yamāniya & α CMa & 15 & 51 & S* & 38 & 9 & 78 & 5* & 89* & 22 & 115 & 33 & 63* & 18 & 1 & direction: codex N; half stay ′: codex 50; culminating °: codex 109; setting °: codex 353\\
\TnRow{q14}{14} & al-Shiʿrā al-Shāmiya & α CMi & 6 & 25 & N & 60 & 25 & 94 & 41 & 99 & 25 & 110 & 53 & 86* & 46 & 1 & setting °: codex 106\\
\TnRow{q15}{15} & Suhayl al-Yamānī & α Car & 51 & 25 & S & 2 & 35 & 24 & 26 & 89* & 30 & 159* & 20 & 19* & 44 & 1 & culminating °: codex 109; rising °: codex 119; setting °: codex 59\\
\TnRow{q16}{16} & The Foot of Qanṭāwurus & β Col & 37 & 3 & S & 16 & 57 & 56 & 44 & 78 & 50 & 123 & 36 & 36 & 39* & 2* & The name is wrong: the numbers are those of β Col, the ninth star of the Dog in the catalogue, which returns under its own name as the sixtieth star here; the numbers of α Cen stand at the seventieth (Nallino); setting ′: codex 19; magnitude: codex 1\\
\multicolumn{18}{l}{\footnotesize\sffamily\ArAlso{276}}\\*
\NalAt{180}\TnRow{q17}{17} & The side of the Little Bear & β UMi & 91 & 17 & N & 145 & 17 &  &  & 130 & 0 &  &  &  &  & 2 & \\
\TnRow{q18}{18} & Its side too & γ UMi & 91 & 15 & N & 145 & 15 &  &  & 142 & 24 &  &  &  &  & 2 & \\
\TnRow{q19}{19} & The back of the Great Bear & α UMa & 306† & 20 & N & 120 & 20 &  &  & 142 & 0 &  &  &  &  & 2 & The degrees of the distance are written “\AR{سو}”, 66 in the Eastern values of the letters and 306 in the Western ones; distance °: Part II 66\\
\NalAt{181}\TnRow{q20}{20} & The soft part of its belly & β UMa & 60 & 30 & N & 114 & 30 &  &  & 143 & 10 &  &  &  &  & 2 & \\
\TnRow{q21}{21} & Its thigh & γ UMa & 57 & 45 & N & 111 & 45 &  &  & 178 & 35 &  &  &  &  & 2 & \\
\TnRow{q22}{22} & Its tail & ε UMa & 60 & 27 & N & 114 & 26 &  &  & 168 & 10 &  &  &  &  & 2 & \\
\TnRow{q23}{23} & Its tail too & ζ UMa & 59 & 40 & N & 113 & 40 &  &  & 187 & 20 &  &  &  &  & 2 & \\
\TnRow{q24}{24} & Its tail too & η UMa & 54 & 15 & N & 108 & 15 &  &  & 196 & 0 &  &  &  &  & 2 & \\
\multicolumn{17}{>{\raggedright\arraybackslash}p{185mm}}{\emph{These eight stars are always visible above the earth: they do not rise and do not set, but cross the line of the middle of the sky twice in each revolution, once above the pole, with the degrees set against them in this table, and once below the pole}} & Compared with the catalogue, the numbers of these eight stars show some very serious errors whose cause Nallino could not find\\
\end{longtable}}
\par\needspace{7\baselineskip}\smallskip{\centering\footnotesize Folio 238 recto of the codex\par}\nopagebreak
\par\needspace{7\baselineskip}\smallskip{\centering\bfseries The states of the well-known fixed stars of the second magnitude for the year 1211 of Dhū l-Qarnayn\par{\normalfont\footnotesize\itshape The Arabic has 1251, as in the first title (Nallino)\par}\par}\nopagebreak
{\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}{R{5mm}L{40mm}L{12mm}R{6.5mm}R{5.5mm}L{3.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{7.8mm}R{5.5mm}L{13mm}L{53.7mm}}
\textbf{No.} & \textbf{The names of these stars mentioned, of the second magnitude and some of the third} & \textbf{Star} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their distances from the equator} & \rotatebox{90}{\scriptsize\bfseries Direction} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their altitude in the middle of the sky} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Half their stay above the earth} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees that culminate with them} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they rise} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they set} & {\scriptsize\bfseries Ranks of magnitude} & \textbf{Notes}\\
 & & & ° & ′ & & ° & ′ & ° & ′ & ° & ′ & ° & ′ & ° & ′ & & \\\hline\endhead
\TnRow{q25}{25} & The bright one of al-Fakka & α CrB & 31 & 46 & N & 85* & 46 & 134 & 18 & 224 & 11* & 192 & 32 & 267 & 6 & 2 & altitude °: codex 105; culminating ′: codex 51\\
\TnRow{q26}{26} & The tail of the Hen & α Cyg & 42 & 21 & N & 96 & 21 & 131 & 27 & 298 & 54 & 245 & 7 & 345* & 31 & 2 & setting °: codex 344\\
\TnRow{q27}{27} & The beak of the Hen & β Cyg & 26 & 19 & N & 80 & 19 & 111 & 2 & 279 & 4 & 244 & 24 & 311 & 4 & 3* & magnitude: codex 2\\
\TnRow{q28}{28} & The side of Farsāwus, the bearer of the head of the Ghoul & α Per & 44 & 9 & N & 98 & 9 & 134 & 52 & 34 & 30 & 340 & 0 & 63* & 0 & 2 & setting °: codex 303\\
\TnRow{q29}{29} & The head of the Ghoul in the hand of Farsāwus & β Per & 36 & 2 & N & 90 & 2 & 121 & 55 & 32 & 12 & 356* & 53* & 50 & 43 & 2 & rising °: codex 353; rising ′: codex 3\\
\multicolumn{18}{l}{\footnotesize\sffamily\ArAlso{277}}\\*
\NalAt{182}\TnRow{q30}{30} & The hilt of the knife & χ Per & 50 & 39 & N & 104 & 39 & 152* & 26 & 17 & 40 & 264† & 30 & 64 & 20 & nebulous* & half stay °: codex 112; rising °: Part II 295; magnitude: codex 2\\
\TnRow{q31}{31} & The shoulder of the Holder of the Reins & β Aur & 42 & 17 & N & 96 & 17 & 131 & 20 & 69 & 46 & 40 & 28 & 90 & 53 & 2 & \\
\TnRow{q32}{32} & The Flying Eagle & α Aql & 6 & 22 & N & 60 & 22 & 94 & 44 & 282 & 18 & 261 & 12 & 301 & 10 & 2 & \\
\TnRow{q33}{33} & The head of Andrūmīdhus, which is the head of the Woman & ο And & 37 & 14 & N & 91* & 14 & 122 & 27 & 331 & 22 & 281 & 54 & 4 & 52 & 3* & The name is wrong, as in the catalogue, where the Arabic has “in her head” for “in her right hand” (Nallino); altitude °: codex 94; magnitude: codex 2\\
\TnRow{q34}{34} & The wing of the Horse & α Peg & 10 & 16 & N & 64 & 16 & 97 & 35 & 330 & 45 & 309* & 0 & 343 & 48* & 2 & rising °: codex 69; setting ′: codex 40\\
\TnRow{q35}{35} & The Shoulder of the Horse & β Peg & 22 & 31 & N & 76 & 31 & 107 & 32 & 330 & 24 & 296 & 46 & 351* & 44* & 2 & setting °: codex 354; setting ′: codex 4\\
\TnRow{q36}{36} & The back of the Horse & γ Peg & 9 & 7 & N & 63 & 7 & 96 & 42 & 348 & 18* & 332 & 48 & 356 & 43 & 2 & culminating ′: codex 38\\
\NalAt{183}\TnRow{q37}{37} & Where the neck of the Serpent comes out & β Ser & 20 & 5 & N & 74 & 5 & 105 & 24* & 225 & 27 & 202 & 42 & 257 & 20 & 3* & half stay ′: codex 46; magnitude: codex 2\\
\TnRow{q38}{38} & The head of Afullun & α Gem & 32 & 49 & N & 106 & 49 & 117 & 57* & 95 & 10 & 86* & 28 & 104 & 32 & 2 & Apollo, the leading Twin; the name is not in the catalogue (Nallino). The altitude should be 86° 49′, 54° plus the distance from the equator: “\AR{قو}”, 106, stands for “\AR{فو}”, 86, a slip that Nallino corrects elsewhere in these tables but not here; half stay ′: codex 17; rising °: codex 106\\
\TnRow{q39}{39} & The head of Īraqlās & β Gem & 29 & 32 & N & 103 & 32 & 114 & 18 & 98 & 33 & 93 & 12 & 104 & 35* & 2 & Heracles, the trailing Twin; the name is not in the catalogue (Nallino). The altitude should be 83° 32′, 54° plus the distance from the equator: “\AR{قج}”, 103, stands for “\AR{فج}”, 83, a slip that Nallino corrects elsewhere in these tables but not here; setting ′: codex 30\\
\TnRow{q40}{40} & The middle of the Pleiades, nebulous & η Tau & 19 & 18* & N & 73 & 18* & 104 & 45 & 43 & 13 & 39* & 22 & 44* & 17* & 4* & distance ′: codex 38; altitude ′: codex 38; rising °: codex 59; setting °: codex 144; setting ′: codex 30; magnitude: codex 3\\
\TnRow{q41}{41} & The breast of the Crab, nebulous & Praesepe & 22 & 10 & N & 76 & 10 & 107 & 15* & 111 & 54 & 111 & 36 & 112 & 16 & nebulous* & half stay ′: codex 45; magnitude: codex 3\\
\TnRow{q42}{42} & The back of the Lion & δ Leo & 25 & 2 & N & 79 & 2 & 109 & 51 & 151* & 0 & 141 & 34* & 168 & 44* & 3† & culminating °: codex 111; rising ′: codex 30; setting ′: codex 40; magnitude: Part II 2\\
\TnRow{q43}{43} & The head of al-Jawzāʾ & α And & 19 & 38 & N & 73 & 38 & 105 & 2 & 347 & 15 & 319 & 30 & 2* & 44 & 3 & The name is wrong: the head of the Giant is the fifty-fourth star here. The numbers fit the head of the Woman, α And, whose name stands wrongly at the thirty-third (Nallino); setting °: codex 202\\
\TnRow{q44}{44} & The Woman, which is the Dyed Hand & α Oph & 14 & 18 & N & 68 & 18 & 100 & 38 & 251 & 56 & 228 & 58* & 278 & 34 & 3 & The name is wrong: the numbers are those of the first star of the Serpent-charmer, α Oph (Nallino); rising ′: codex 50\\
\end{longtable}}
\par\needspace{7\baselineskip}\smallskip{\centering\footnotesize Folio 238 verso of the codex\par}\nopagebreak\Ar{278}
\par\needspace{7\baselineskip}\smallskip{\centering\bfseries The states of the well-known fixed stars of the third magnitude for the year 1211 of Dhū l-Qarnayn\par{\normalfont\footnotesize\itshape The Arabic has 1251, as in the first title (Nallino). From here on the codex gives no magnitudes, and the title calls all the stars of the third magnitude; Nallino's translation supplies the magnitudes from the catalogue\par}\par}\nopagebreak
{\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}{R{5mm}L{40mm}L{12mm}R{6.5mm}R{5.5mm}L{3.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{7.8mm}R{5.5mm}L{13mm}L{53.7mm}}
\textbf{No.} & \textbf{Of their names, explained in Arabic} & \textbf{Star} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their distances from the equator} & \rotatebox{90}{\scriptsize\bfseries Direction} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their altitude in the middle of the sky} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Half their stay above the earth} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees that culminate with them} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they rise} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they set} & {\scriptsize\bfseries Ranks of magnitude} & \textbf{Notes}\\
 & & & ° & ′ & & ° & ′ & ° & ′ & ° & ′ & ° & ′ & ° & ′ & & \\\hline\endhead
\NalAt{184}\TnRow{q45}{45} & The southern pan of the Balance & α Lib & 8 & 42 & S & 45 & 18 & 83* & 38 & 210 & 14 & 208 & 25* & 213 & 27 &  & half stay °: codex 103; rising ′: codex 35\\
\TnRow{q46}{46} & The northern pan of the Balance & β Lib & 3* & 43* & S & 50 & 17* & 87* & 18 & 216 & 35 & 210 & 32 & 227 & 0 &  & distance °: codex 8; distance ′: codex 47; altitude ′: codex 37; half stay °: codex 107\\
\TnRow{q47}{47} & The Heart of the Scorpion & α Sco & 22 & 10 & S & 31 & 50 & 72 & 40 & 229 & 15* & 232 & 27 & 224 & 5* &  & The author computed from a false longitude, 230° 0′ for 233° 50′ (Nallino); culminating ′: codex 55; setting ′: codex 15\\
\TnRow{q48}{48} & The hock of the Archer & β Sgr & 46 & 34 & S & 7 & 26 & 39 & 52 & 268 & 28 & 300 & 52 & 235 & 18 &  & \\
\TnRow{q49}{49} & The one following the Shawla of the Scorpion, nebulous &  & 35 & 23 & S & 18* & 37 & 58* & 56 & 250 & 40 & 262 & 27 & 235 & 0 &  & altitude °: codex 13; half stay °: codex 18\\
\TnRow{q50}{50} & The eye of the Archer, nebulous & ν² Sgr & 22 & 46 & S & 31 & 14* & 72 & 16 & 266 & 39 & 266* & 0 & 267 & 20 &  & altitude ′: codex 54; rising °: codex 267\\
\TnRow{q51}{51} & The point of the arrow of the Archer & γ Sgr & 29 & 8* & S & 24* & 52* & 66 & 8 & 255 & 17* & 260 & 31 & 248 & 52 &  & distance ′: codex 0; altitude °: codex 25; altitude ′: codex 0; culminating ′: codex 47\\
\TnRow{q52}{52} & The lock of the Lion, the braid & Com, first & 36 & 10 & N & 90 & 10 & 121 & 58* & 170 & 43 & 146 & 40 & 215* & 50 &  & half stay ′: codex 18; setting °: codex 255\\
\TnRow{q53}{53} & One of the two faint ones in the Scorpion & Com, second & 31 & 40 & N & 85 & 40 & 116 & 41 & 167 & 14* & 148 & 22 & 203 & 29 &  & Perhaps “the Scorpion” is corrupted from “the braid”: the star is the second of the Lock (Nallino); culminating ′: codex 54\\
\TnRow{q54}{54} & The head of the Giant & λ Ori & 5 & 16 & N & 59 & 16* & 93 & 46 & 71 & 0 & 84* & 30 & 59 & 45 &  & altitude ′: codex 56; rising °: codex 85\\
\NalAt{185}\TnRow{q55}{55} & The left shoulder of the Giant & γ Ori & 3 & 47 & N & 57 & 47 & 92 & 44 & 68 & 22 & 82 & 50 & 56 & 42 &  & \\
\TnRow{q56}{56} & The first of those in his belt & δ Ori & 2 & 32 & S & 51 & 28 & 88 & 11* & 70 & 33 & 89 & 18 & 54 & 54 &  & half stay ′: codex 51\\
\TnRow{q57}{57} & The middle one of them & ε Ori & 2 & 54 & S & 51 & 6 & 87* & 55 & 72 & 20 & 91 & 40 & 55 & 53 &  & half stay °: codex 107\\
\TnRow{q58}{58} & The third of them & ζ Ori & 3 & 35 & S & 50 & 25 & 87* & 24 & 73 & 10 & 92 & 33 & 56 & 33* &  & half stay °: codex 107; setting ′: codex 30\\
\TnRow{q59}{59} & The bright one following the Dog & α Col & 35 & 25* & S & 18* & 35 & 58 & 55 & 76 & 38 & 120 & 0 & 36 & 34 &  & distance ′: codex 20; altitude °: codex 58\\
\TnRow{q60}{60} & The second from it & β Col & 37 & 3 & S & 16* & 57 & 56 & 44 & 78 & 50 & 123 & 36 & 36 & 39 &  & The sixteenth star repeated (Nallino); altitude °: codex 56\\
\TnRow{q61}{61} & The curve of the Ship & ε Car & 38 & 30 & S & 15* & 30 & 54 & 58 & 124 & 55 & 165 & 23 & 75 & 43 &  & Not in the catalogue, whose folio with the Ship is lost; Ptolemy's thirty-first star of the Ship (Nallino); altitude °: codex 55\\
\TnRow{q62}{62} & The cut of its deck & ? (Argo) & 36 & 19 & S & 17* & 41 & 57 & 40 & 128 & 30 & 166 & 10 & 81 & 10 &  & Ptolemy's thirty-second star of the Ship, “the one on the cut of the deck” (Nallino); altitude °: codex 57\\
\end{longtable}}
\par\needspace{7\baselineskip}\smallskip{\centering\bfseries The states of the well-known fixed stars of the third magnitude for the year 1211 of Dhū l-Qarnayn\par{\normalfont\footnotesize\itshape The Arabic has 1251, as in the first title (Nallino)\par}\par}\nopagebreak\Ar{279}
{\footnotesize\setlength{\tabcolsep}{3pt}\begin{longtable}{R{5mm}L{40mm}L{12mm}R{6.5mm}R{5.5mm}L{3.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{6.5mm}R{5.5mm}R{7.8mm}R{5.5mm}L{13mm}L{53.7mm}}
\textbf{No.} & \textbf{Of their names, explained in Arabic} & \textbf{Star} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their distances from the equator} & \rotatebox{90}{\scriptsize\bfseries Direction} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Their altitude in the middle of the sky} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries Half their stay above the earth} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees that culminate with them} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they rise} & \multicolumn{2}{>{\centering\arraybackslash}p{14mm}}{\scriptsize\bfseries The degrees with which they set} & {\scriptsize\bfseries Ranks of magnitude} & \textbf{Notes}\\
 & & & ° & ′ & & ° & ′ & ° & ′ & ° & ′ & ° & ′ & ° & ′ & & \\\hline\endhead
\NalAt{186}\TnRow{q63}{63} & The one under the deck & ζ Pup & 37 & 45 & S & 59 & 55 & 52 & 14* & 118 & 20 & 162 & 0 & 67* & 40 &  & Ptolemy's thirty-fifth star of the Ship (Nallino); half stay ′: codex 54; setting °: codex 307\\
\TnRow{q64}{64} & The one under its breast & ? (Argo) & 50 & 42* & S & 3 & 18* & 27 & 25* & 112 & 30 & 177 & 24 & 42 & 27 &  & Ptolemy's thirty-sixth star of the Ship, “the bright one below, on the keel” (Nallino); distance ′: codex 52; altitude ′: codex 8; half stay ′: codex 0\\
\TnRow{q65}{65} & The leading one of its three & ? (Argo) & 52 & 8* & S & 1 & 52 & 20 & 56 & 122* & 43 & 191 & 40 & 45 & 53 &  & Ptolemy's thirty-seventh star of the Ship (Nallino); distance ′: codex 2; culminating °: codex 132\\
\TnRow{q66}{66} & The bright one of the Water-snake & α Hya & 2 & 55 & S & 51 & 5 & 107† & 53* & 125 & 58 & 139 & 20 & 107 & 20 &  & Not in the catalogue, whose folio with the Water-snake is lost (Nallino); half stay °: Part II 87; half stay ′: codex 13\\
\TnRow{q67}{67} & The belly of the horse of Qanṭāwurus & ? (Cen) & 48 & 45 & S & 5 & 15 & 35 & 10 & 192 & 30 & 239 & 0 & 118 & 10 &  & Schiaparelli could not correct the numbers of this star (Nallino)\\
\TnRow{q68}{68} & The middle of the thigh of the horse & ν Cen & 53* & 3 & S & 0 & 57 & 30 & 0 & 169 & 52 & 221 & 35 & 92 & 0 &  & The twentieth star of the Centaur in the catalogue; for the degrees of rising and setting the author took the arc of the day for half of it (Nallino); distance °: codex 13\\
\TnRow{q69}{69} & The hoof of this horse & ζ Cen & 56* & 37 & S &  &  &  &  & 165 & 7 &  &  &  &  &  & Not seen at al-Raqqa (Nallino); distance °: codex 16\\
\multicolumn{17}{>{\raggedright\arraybackslash}p{185mm}}{\emph{The star of this line is always hidden under the southern horizon and does not rise; for this reason it has no stay above the earth and no culmination}} & \\
\TnRow{q70}{70} & The foot of this horse & α Cen & 44 & 38 & S & 9 & 22 & 44 & 10* & 177 & 30 & 215 & 46 & 113 & 20 &  & The codex's minutes of the half stay go back to the author, who read 45° 7′ for 45° 50′ (Nallino); half stay ′: codex 53\\
\TnRow{q71}{71} & The knee of this horse & γ Cen & 53 & 57 & S & 0 & 3 & 2 & 0 & 191 & 53 & 261 & 30* & 85* & 3 &  & rising ′: codex 0; setting °: codex 125\\
\TnRow{q72}{72} & The bright one of the stars of the Crown & θ CrA & 40 & 44 & S & 13 & 16* & 51* & 14* & 268 & 27 & 288 & 10 & 248 & 11* &  & altitude ′: codex 36; half stay °: codex 11; half stay ′: codex 54; setting ′: codex 4\\
\TnRow{q73}{73} & The beginning of the outflow of the water from the handle of the Bucket & ? (Aqr) & 16 & 21 & S & 37 & 39 & 77 & 39 & 323 & 0 & 325 & 45 & 321 & 30 &  & The numbers belong to a place in the Water-pourer where the catalogue has no star (Nallino)\\
\TnRow{q74}{74} & The middle of the outflow of the water from the handle & ? (Aqr) & 10 & 7 & S & 43 & 53 & 82* & 33* & 325 & 46 & 322 & 45 & 327* & 30 &  & The thirteenth star of the Water-pourer in the catalogue (Nallino); half stay °: codex 111; half stay ′: codex 53; setting °: codex 337\\
\TnRow{q75}{75} & The end of the outflow of the water from the handle & χ Aqr & 12 & 25 & S & 41 & 35 & 80* & 48 & 332 & 26 & 333* & 0* & 1030† & 33 &  & The seventeenth star of the Water-pourer in the catalogue (Nallino). The degrees of setting are written “\AR{شل}”, 330 in the Eastern values of the letters and 1030 in the Western ones; half stay °: codex 102; rising °: codex 332; rising ′: codex 20; setting °: Part II 330\\
\end{longtable}}
\end{landscape}

\WidePages\marks\UnMarks{Number tables}\TabKey{tf-signs}{Weekday signs of the years and months}
\begin{NTab}{7}{186mm}{S}{000}
\begin{center}{\small f. 157,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}
\begin{tabular}{|>{\centering\arraybackslash}p{33mm}|>{\centering\arraybackslash}p{7.5mm}||>{\centering\arraybackslash}p{7mm}|>{\centering\arraybackslash}p{7.5mm}||>{\centering\arraybackslash}p{13mm}||>{\centering\arraybackslash}p{33mm}|>{\centering\arraybackslash}p{7.5mm}||>{\centering\arraybackslash}p{7mm}|>{\centering\arraybackslash}p{7.5mm}|>{\centering\arraybackslash}p{7.5mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول استخراج اوائل سني العرب وشهورهم بعلامات مختلفة ومعنى واحد}}\\\textbf{Table for finding the beginnings of the Arab years and months}\\\textbf{by different signs, which [nevertheless] indicate one and the same thing.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{c||}{\small\begin{tabular}{@{}c@{}}\AR{المجموعة}\\Collected years [from the era].\end{tabular}} & \multicolumn{2}{c||}{\small\begin{tabular}{@{}c@{}}\AR{المبسوطة}\\Single years.\end{tabular}} &  & \multicolumn{2}{c||}{\small\begin{tabular}{@{}c@{}}\AR{المجموعة}\\Collected years [from the era].\end{tabular}} & \multicolumn{3}{c|}{\small\begin{tabular}{@{}c@{}}\AR{المبسوطة}\\Single years.\end{tabular}} \\ \cline{1-4}\cline{6-10}
\small\begin{tabular}{@{}c@{}}\AR{عدد السنين}\\Number of the years.\end{tabular} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{العلامات}\\Signs.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد السنين}\\No. of years.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{العلامات}\\Signs.\end{tabular}} &  & \small\begin{tabular}{@{}c@{}}\AR{عدد السنين}\\Number of the years.\end{tabular} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{العلامات}\\Signs.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد السنين}\\No. of years.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{العلامات}\\Signs.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{الكبائس}\\Leap years.\end{tabular}} \\ \hline\hline
30 & 5 & 1 & 5 &  & 30 & 5 & 1 & 7 &  \\
60 & 3 & 2 & 2 &  & 60 & 3 & 2 & 4 & B \\
90 & 1 & 3 & 7 &  & 90 & 1 & 3 & 2 &  \\
120 & 6 & 4 & 4 &  & 120 & 6 & 4 & 6 &  \\
150 & 4 & 5 & 1 &  & 150 & 4 & 5 & 3 & B \\
180 & 2 & 6 & 6 &  & 180 & 2 & 6 & 1 &  \\
210 & 7 & 7 & 3 &  & 210 & 7 & 7 & 5 & B \\ \cline{1-2}\cline{6-7}
 &  & 8 & 1 &  &  &  & 8 & 3 &  \\
\multicolumn{2}{c||}{} & 9 & 5 &  & \multicolumn{2}{c||}{} & 9 & 7 &  \\
\multicolumn{2}{c||}{} & 10 & 2 &  & \multicolumn{2}{c||}{} & 10 & 4 & B \\
\multicolumn{2}{c||}{\small\begin{tabular}{@{}c@{}}\AR{الشهور العربية}\\Months of the Arabs.\end{tabular}} & 11 & 7 &  & \multicolumn{2}{c||}{\small\begin{tabular}{@{}c@{}}\AR{الشهور العربية}\\Months of the Arabs.\end{tabular}} & 11 & 2 &  \\
\multicolumn{2}{c||}{} & 12 & 4 &  & \multicolumn{2}{c||}{} & 12 & 6 &  \\
\multicolumn{2}{c||}{} & 13 & 1 &  & \multicolumn{2}{c||}{} & 13 & 3 & B \\ \cline{1-2}\cline{6-7}
 &  & 14 & 6 &  &  &  & 14 & 1 &  \\
 &  & 15 & 3 &  &  &  & 15 & 5 &  \\
\small\begin{tabular}{@{}c@{}}\AR{اسماء الشهور}\\Names of the months.\end{tabular} & \multirow{-3}{*}{\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{علاماتها}\\Their signs.\end{tabular}}} & 16 & 7 &  & \small\begin{tabular}{@{}c@{}}\AR{اسماء الشهور}\\Names of the months.\end{tabular} & \multirow{-3}{*}{\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{علاماتها}\\Their signs.\end{tabular}}} & 16 & 2 & B \\
 &  & 17 & 5 &  &  &  & 17 & 7 &  \\
 &  & 18 & 2 & \multirow{-9}{*}{\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد ايام الشهور}\\Number of the days of the month.\end{tabular}}} &  &  & 18 & 4 & B \\ \cline{1-2}\cline{6-7}
\raggedright al–muḥarram & 0 & 19 & 7 & 30 & \raggedright al–muḥarram & 5 & 19 & 2 &  \\
\raggedright ṣafar & 2 & 20 & 4 & 29 & \raggedright ṣafar & 7 & 20 & 6 &  \\
\raggedright rabī‘ I & 3 & 21 & 1 & 30 & \raggedright rabī‘ I & 1 & 21 & 3 & B \\
\raggedright rabī‘ II & 5 & 22 & 6 & 29 & \raggedright rabī‘ II & 3 & 22 & 1 &  \\
\raggedright ǵumādà I & 6 & 23 & 3 & 30 & \raggedright ǵumādà I & 4 & 23 & 5 &  \\
\raggedright ǵumādà II & 1 & 24 & 7 & 29 & \raggedright ǵumādà II & 6 & 24 & 2 & B \\
\raggedright raǵab & 2 & 25 & 5 & 30 & \raggedright raǵab & 7 & 25 & 7 &  \\
\raggedright sha‘bān & 4 & 26 & 2 & 29 & \raggedright sha‘bān & 2 & 26 & 4 & B \\
\raggedright ramaḍān & 5 & 27 & 7 & 30 & \raggedright ramaḍān & 3 & 27 & 2 &  \\
\raggedright shawwāl & 0 & 28 & 4 & 29 & \raggedright shawwāl & 5 & 28 & 6 &  \\
\raggedright dhū ’l–qa‘dah & 1 & 29 & 1 & 30 & \raggedright dhū ’l–qa‘dah & 6 & 29 & 3 & B \\
\raggedright dhū ’l–ḥiǵǵah & 3 & 30 & 6 & 29 & \raggedright dhū ’l–ḥiǵǵah & 1 & 30 & 1 &  \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{8}{186mm}{S}{000}
\begin{center}{\small f. 158,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2pt}\renewcommand{\arraystretch}{1.05}
\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}||>{\centering\arraybackslash}p{11mm}||>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{11mm}|}\hline\hline
\multicolumn{14}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{علامات شهور الروم بتاريخ ذي القرنين المقسوم على كح كح بزيادة سنة}}\\\textbf{The signs of the Roman months according to the era of Dhū ’l-qarnayn,}\\\textbf{which is to be divided by 28 and increased by one year.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو الروم المبسوطة}\\Single years of the Romans.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{ستنبر}\\September.\\Aylūl.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{اكتوبر}\\October.\\Tishrīn I.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{نونبر}\\November.\\Tishrīn II.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{دجنبر}\\December.\\Kānūn I.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{ينير}\\January.\\Kānūn II.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{فبرير}\\February.\\Subāṭ.\\28 d.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سطور الكبائس}\\Leap years.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{مارس}\\March.\\Ādhār.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{ابريل}\\April.\\Nīsān.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{مايه}\\May.\\Ayyār.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{يونيه}\\June.\\Ḥazīrān.\\30 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{يليه}\\July.\\Tammūz.\\31 d.\end{tabular}} & \rotatebox{90}{\tiny\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{اغشت}\\August.\\Āb.\\31 d.\end{tabular}} \\ \hline\hline
1 & 6 & 1 & 4 & 6 & 2 & 5 & 15 & 5 & 1 & 3 & 6 & 1 & 4 \\
2 & 7 & 2 & 5 & 7 & 3 & 6 & 30 & 6 & 2 & 4 & 7 & 2 & 5 \\
3 & 1 & 3 & 6 & 1 & 4 & 7 & 45 & 7 & 3 & 5 & 1 & 3 & 6 \\
4 & 2 & 4 & 7 & 2 & 5 & 1 & B & 2 & 5 & 7 & 3 & 5 & 1 \\
5 & 4 & 6 & 2 & 4 & 7 & 3 & 15 & 3 & 6 & 1 & 4 & 6 & 2 \\
6 & 5 & 7 & 3 & 5 & 1 & 4 & 30 & 4 & 7 & 2 & 5 & 7 & 3 \\
7 & 6 & 1 & 4 & 6 & 2 & 5 & 45 & 5 & 1 & 3 & 6 & 1 & 4 \\
8 & 7 & 2 & 5 & 7 & 3 & 6 & B & 7 & 3 & 5 & 1 & 3 & 6 \\
9 & 2 & 4 & 7 & 2 & 5 & 1 & 15 & 1 & 4 & 6 & 2 & 4 & 7 \\
10 & 3 & 5 & 1 & 3 & 6 & 2 & 30 & 2 & 5 & 7 & 3 & 5 & 1 \\
11 & 4 & 6 & 2 & 4 & 7 & 3 & 45 & 3 & 6 & 1 & 4 & 6 & 2 \\
12 & 5 & 7 & 3 & 5 & 1 & 4 & B & 5 & 1 & 3 & 6 & 1 & 4 \\
13 & 7 & 2 & 5 & 7 & 3 & 6 & 15 & 6 & 2 & 4 & 7 & 2 & 5 \\
14 & 1 & 3 & 6 & 1 & 4 & 7 & 30 & 7 & 3 & 5 & 1 & 3 & 6 \\
15 & 2 & 4 & 7 & 2 & 5 & 1 & 45 & 1 & 4 & 6 & 2 & 4 & 7 \\
16 & 3 & 5 & 1 & 3 & 6 & 2 & B & 3 & 6 & 1 & 4 & 6 & 2 \\
17 & 5 & 7 & 3 & 5 & 1 & 4 & 15 & 4 & 7 & 2 & 5 & 7 & 3 \\
18 & 6 & 1 & 4 & 6 & 2 & 5 & 30 & 5 & 1 & 3 & 6 & 1 & 4 \\
19 & 7 & 2 & 5 & 7 & 3 & 6 & 45 & 6 & 2 & 4 & 7 & 2 & 5 \\
20 & 1 & 3 & 6 & 1 & 4 & 7 & B & 1 & 4 & 6 & 2 & 4 & 7 \\
21 & 3 & 5 & 1 & 3 & 6 & 2 & 15 & 2 & 5 & 7 & 3 & 5 & 1 \\
22 & 4 & 6 & 2 & 4 & 7 & 3 & 30 & 3 & 6 & 1 & 4 & 6 & 2 \\
23 & 5 & 7 & 3 & 5 & 1 & 4 & 45 & 4 & 7 & 2 & 5 & 7 & 3 \\
24 & 6 & 1 & 4 & 6 & 2 & 5 & B & 6 & 2 & 4 & 7 & 2 & 5 \\
25 & 1 & 3 & 6 & 1 & 4 & 7 & 15 & 7 & 3 & 5 & 1 & 3 & 6 \\
26 & 2 & 4 & 7 & 2 & 5 & 1 & 30 & 1 & 4 & 6 & 2 & 4 & 7 \\
27 & 3 & 5 & 1 & 3 & 6 & 2 & 45 & 2 & 5 & 7 & 3 & 5 & 1 \\
28 & 4 & 6 & 2 & 4 & 7 & 3 & B & 4 & 7 & 2 & 5 & 7 & 3 \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-concordance}{The years of the Hijra and of the Romans}
\begin{NTab}{9}{182mm}{S}{000}
\begin{center}{\small f. 158,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الاول من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table I for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو الهجرة}\\Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{اسم اول يوم من محرم}\\Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو ذي القرنين}\\Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الايام الماضية من الشهر\\الرومي الذي بقع اول\\المحرم فيه}\\Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
1 & 5 & 933 & 15 & tammūz & 31 & 3 & 962 & 23 & āb \\
2 & 2 & 934 & 4 & \hspace{3mm}» & 32 & 7 & 963 & 11 & \hspace{3mm}» \\
3 & 7 & 935 & 23 & ḥazīrān & 33 & 5 & 964 & 1 & \hspace{3mm}» \\
4 & 4 & 936 & 12 & \hspace{3mm}» & 34 & 2 & 965 & 21 & tammūz \\
5 & 1 & 937 & 1 & \hspace{3mm}» & 35 & 6 & 966 & 10 & \hspace{3mm}» \\[1.2mm]
6 & 6 & 938 & 22 & ayyār & 36 & 4 & 967 & 29 & ḥazīrān \\
7 & 3 & 939 & 10 & \hspace{3mm}» & 37 & 1 & 968 & 18 & \hspace{3mm}» \\
8 & 1 & 940 & 30 & nīsān & 38 & 6 & 969 & 8 & \hspace{3mm}» \\
9 & 5 & 941 & 19 & \hspace{3mm}» & 39 & 3 & 970 & 28 & ayyār \\
10 & 2 & 942 & 8 & \hspace{3mm}» & 40 & 7 & 971 & 16 & \hspace{3mm}» \\[1.2mm]
11 & 7 & 943 & 28 & ādhār & 41 & 5 & 972 & 6 & \hspace{3mm}» \\
12 & 4 & 944 & 17 & \hspace{3mm}» & 42 & 2 & 973 & 25 & nīsān \\
13 & 1 & 945 & 6 & \hspace{3mm}» & 43 & 6 & 974 & 14 & \hspace{3mm}» \\
14 & 6 & 946 & 24 & subāṭ & 44 & 4 & 975 & 3 & \hspace{3mm}» \\
15 & 3 & 947 & 13 & \hspace{3mm}» & 45 & 1 & 976 & 23 & ādhār \\[1.2mm]
16 & 7 & 948 & 1 & \hspace{3mm}» & 46 & 5 & 977 & 12 & \hspace{3mm}» \\
17 & 5 & 949 & 22 & kānūn II & 47 & 3 & 978 & 2 & \hspace{3mm}» \\
18 & 2 & 950 & 11 & \hspace{3mm}» & 48 & 7 & 979 & 19 & subāṭ \\
19 & 7 & 951 & 1 & \hspace{3mm}» & 49 & 5 & 980 & 8 & \hspace{3mm}» \\
20 & 4 & 952 & 20 & kānūn I & 50 & 2 & 981 & 28 & kānūn II \\[1.2mm]
21 & 1 & 953 & 9 & \hspace{3mm}» & 51 & 6 & 982 & 17 & \hspace{3mm}» \\
22 & 6 & 954 & 29 & tishrīn II & 52 & 4 & 983 & 7 & \hspace{3mm}» \\
23 & 3 & 955 & 18 & \hspace{3mm}» & 53 & 1 & 984 & 26 & kānūn I \\
24 & 7 & 956 & 6 & \hspace{3mm}» & 54 & 5 & 985 & 15 & \hspace{3mm}» \\
25 & 5 & 957 & 27 & tishrīn I & 55 & 3 & 986 & 5 & \hspace{3mm}» \\[1.2mm]
26 & 2 & 958 & 16 & \hspace{3mm}» & 56 & 7 & 987 & 24 & tishrīn II \\
27 & 7 & 959 & 6 & \hspace{3mm}» & 57 & 5 & 988 & 13 & \hspace{3mm}» \\
28 & 4 & 960 & 24 & aylūl & 58 & 2 & 989 & 2 & \hspace{3mm}» \\
29 & 1 & 961 & 13 & \hspace{3mm}» & 59 & 6 & 990 & 22 & tishrīn I \\
30 & 6 & 962 & 3 & \hspace{3mm}» & 60 & 4 & 991 & 12 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{10}{182mm}{S}{000}
\begin{center}{\small f. 159,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الثاني من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table II for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls}} \\ \hline\hline
61 & 1 & 992 & 31 & aylūl & 91 & 6 & 1021 & 8 & tishrīn II \\
62 & 5 & 993 & 19 & \hspace{3mm}» & 92 & 3 & 1022 & 28 & tishrīn I \\
63 & 3 & 994 & 9 & \hspace{3mm}» & 93 & 1 & 1023 & 18 & \hspace{3mm}» \\
64 & 7 & 994 & 29 & āb & 94 & 5 & 1024 & 6 & \hspace{3mm}» \\
65 & 4 & 995 & 17 & \hspace{3mm}» & 95 & 2 & 1025 & 25 & aylūl \\[1.2mm]
66 & 2 & 996 & 7 & \hspace{3mm}» & 96 & 7 & 1026 & 15 & \hspace{3mm}» \\
67 & 6 & 997 & 27 & tammūz & 97 & 4 & 1027 & 4 & \hspace{3mm}» \\
68 & 4 & 998 & 17 & \hspace{3mm}» & 98 & 2 & 1027 & 24 & āb \\
69 & 1 & 999 & 5 & \hspace{3mm}» & 99 & 6 & 1028 & 13 & \hspace{3mm}» \\
70 & 5 & 1000 & 24 & ḥazīrān & 100 & 3 & 1029 & 2 & \hspace{3mm}» \\[1.2mm]
71 & 3 & 1001 & 14 & \hspace{3mm}» & 101 & 1 & 1030 & 23 & tammūz \\
72 & 7 & 1002 & 3 & \hspace{3mm}» & 102 & 5 & 1031 & 11 & \hspace{3mm}» \\
73 & 4 & 1003 & 22 & ayyār & 103 & 2 & 1032 & 30 & ḥazīrān \\
74 & 2 & 1004 & 12 & \hspace{3mm}» & 104 & 7 & 1033 & 20 & \hspace{3mm}» \\
75 & 6 & 1005 & 1 & \hspace{3mm}» & 105 & 4 & 1034 & 9 & \hspace{3mm}» \\[1.2mm]
76 & 3 & 1006 & 20 & nīsān & 106 & 1 & 1035 & 28 & ayyār \\
77 & 1 & 1007 & 9 & \hspace{3mm}» & 107 & 6 & 1036 & 18 & \hspace{3mm}» \\
78 & 5 & 1008 & 29 & ādhār & 108 & 3 & 1037 & 7 & \hspace{3mm}» \\
79 & 3 & 1009 & 19 & \hspace{3mm}» & 109 & 1 & 1038 & 27 & nīsān \\
80 & 7 & 1010 & 8 & \hspace{3mm}» & 110 & 5 & 1039 & 15 & \hspace{3mm}» \\[1.2mm]
81 & 4 & 1011 & 25 & subāṭ & 111 & 2 & 1040 & 4 & \hspace{3mm}» \\
82 & 2 & 1012 & 14 & \hspace{3mm}» & 112 & 7 & 1041 & 25 & ādhār \\
83 & 6 & 1013 & 3 & \hspace{3mm}» & 113 & 4 & 1042 & 14 & \hspace{3mm}» \\
84 & 3 & 1014 & 23 & kānūn II & 114 & 1 & 1043 & 2 & \hspace{3mm}» \\
85 & 1 & 1015 & 13 & \hspace{3mm}» & 115 & 6 & 1044 & 20 & subāṭ \\[1.2mm]
86 & 5 & 1016 & 1 & \hspace{3mm}» & 116 & 3 & 1045 & 9 & \hspace{3mm}» \\
87 & 3 & 1017 & 22 & kānūn I & 117 & 1 & 1046 & 30 & kānūn II \\
88 & 7 & 1018 & 11 & \hspace{3mm}» & 118 & 5 & 1047 & 19 & \hspace{3mm}» \\
89 & 4 & 1019 & 30 & tishrīn II & 119 & 2 & 1048 & 7 & \hspace{3mm}» \\
90 & 2 & 1020 & 19 & \hspace{3mm}» & 120 & 7 & 1049 & 28 & kānūn I \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{11}{182mm}{S}{000}
\begin{center}{\small f. 159,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الثالث من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table III for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
121 & 4 & 1050 & 17 & kānūn I & 151 & 2 & 1079 & 25 & kānūn II \\
122 & 1 & 1051 & 6 & \hspace{3mm}» & 152 & 6 & 1080 & 13 & \hspace{3mm}» \\
123 & 6 & 1052 & 25 & tishrīn II & 153 & 4 & 1081 & 3 & \hspace{3mm}» \\
124 & 3 & 1053 & 14 & \hspace{3mm}» & 154 & 1 & 1082 & 23 & kānūn I \\
125 & 7 & 1054 & 3 & \hspace{3mm}» & 155 & 5 & 1083 & 12 & \hspace{3mm}» \\[1.2mm]
126 & 5 & 1055 & 24 & tishrīn I & 156 & 3 & 1084 & 1 & \hspace{3mm}» \\
127 & 2 & 1056 & 12 & \hspace{3mm}» & 157 & 7 & 1085 & 20 & tishrīn II \\
128 & 7 & 1057 & 2 & \hspace{3mm}» & 158 & 5 & 1086 & 10 & \hspace{3mm}» \\
129 & 4 & 1058 & 21 & aylūl & 159 & 2 & 1087 & 30 & tishrīn I \\
130 & 1 & 1059 & 10 & \hspace{3mm}» & 160 & 6 & 1088 & 18 & \hspace{3mm}» \\[1.2mm]
131 & 6 & 1059 & 30 & āb & 161 & 4 & 1089 & 8 & \hspace{3mm}» \\
132 & 3 & 1060 & 19 & \hspace{3mm}» & 162 & 1 & 1090 & 27 & aylūl \\
133 & 7 & 1061 & 8 & \hspace{3mm}» & 163 & 5 & 1091 & 16 & \hspace{3mm}» \\
134 & 5 & 1062 & 29 & tammūz & 164 & 3 & 1092 & 5 & \hspace{3mm}» \\
135 & 2 & 1063 & 17 & \hspace{3mm}» & 165 & 7 & 1092 & 25 & āb \\[1.2mm]
136 & 6 & 1064 & 6 & \hspace{3mm}» & 166 & 4 & 1093 & 14 & \hspace{3mm}» \\
137 & 4 & 1065 & 26 & ḥazīrān & 167 & 2 & 1094 & 4 & \hspace{3mm}» \\
138 & 1 & 1066 & 15 & \hspace{3mm}» & 168 & 6 & 1095 & 23 & tammūz \\
139 & 6 & 1067 & 4 & \hspace{3mm}» & 169 & 4 & 1096 & 13 & \hspace{3mm}» \\
140 & 3 & 1068 & 24 & ayyār & 170 & 1 & 1097 & 2 & \hspace{3mm}» \\[1.2mm]
141 & 7 & 1069 & 13 & \hspace{3mm}» & 171 & 5 & 1098 & 21 & ḥazīrān \\
142 & 5 & 1070 & 3 & \hspace{3mm}» & 172 & 3 & 1099 & 10 & \hspace{3mm}» \\
143 & 2 & 1071 & 21 & nīsān & 173 & 7 & 1100 & 30 & ayyār \\
144 & 6 & 1072 & 10 & \hspace{3mm}» & 174 & 4 & 1101 & 19 & \hspace{3mm}» \\
145 & 5 & 1073 & 31 & ādhār & 175 & 2 & 1102 & 9 & \hspace{3mm}» \\[1.2mm]
146 & 1 & 1074 & 20 & \hspace{3mm}» & 176 & 6 & 1103 & 27 & nīsān \\
147 & 6 & 1075 & 9 & \hspace{3mm}» & 177 & 4 & 1104 & 17 & \hspace{3mm}» \\
148 & 3 & 1076 & 26 & subāṭ & 178 & 1 & 1105 & 6 & \hspace{3mm}» \\
149 & 7 & 1077 & 15 & \hspace{3mm}» & 179 & 5 & 1106 & 26 & ādhār \\
150 & 5 & 1078 & 5 & \hspace{3mm}» & 180 & 3 & 1107 & 15 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{12}{182mm}{S}{000}
\begin{center}{\small f. 160,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الرابع من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table IV for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
181 & 7 & 1108 & 4 & ādhār & 211 & 5 & 1137 & 12 & nīsān \\
182 & 4 & 1109 & 21 & subāṭ & 212 & 2 & 1138 & 1 & \hspace{3mm}» \\
183 & 2 & 1110 & 11 & \hspace{3mm}» & 213 & 7 & 1139 & 21 & ādhār \\
184 & 6 & 1111 & 31 & kānūn II & 214 & 4 & 1140 & 10 & \hspace{3mm}» \\
185 & 3 & 1112 & 19 & \hspace{3mm}» & 215 & 1 & 1141 & 27 & subāṭ \\[1.2mm]
186 & 1 & 1113 & 9 & \hspace{3mm}» & 216 & 6 & 1142 & 17 & \hspace{3mm}» \\
187 & 5 & 1114 & 29 & kānūn I & 217 & 3 & 1143 & 6 & \hspace{3mm}» \\
188 & 3 & 1115 & 19 & \hspace{3mm}» & 218 & 1 & 1144 & 26 & kānūn II \\
189 & 7 & 1116 & 7 & \hspace{3mm}» & 219 & 5 & 1145 & 15 & \hspace{3mm}» \\
190 & 4 & 1117 & 26 & tishrīn II & 220 & 2 & 1146 & 4 & \hspace{3mm}» \\[1.2mm]
191 & 2 & 1118 & 16 & \hspace{3mm}» & 221 & 7 & 1147 & 25 & kānūn I \\
192 & 6 & 1119 & 5 & \hspace{3mm}» & 222 & 4 & 1148 & 13 & \hspace{3mm}» \\
193 & 3 & 1120 & 24 & tishrīn I & 223 & 1 & 1149 & 2 & \hspace{3mm}» \\
194 & 1 & 1121 & 14 & \hspace{3mm}» & 224 & 6 & 1150 & 22 & tishrīn II \\
195 & 5 & 1122 & 3 & \hspace{3mm}» & 225 & 3 & 1151 & 11 & \hspace{3mm}» \\[1.2mm]
196 & 2 & 1123 & 22 & aylūl & 226 & 7 & 1152 & 30 & tishrīn I \\
197 & 7 & 1124 & 11 & \hspace{3mm}» & 227 & 5 & 1153 & 20 & \hspace{3mm}» \\
198 & 4 & 1125 & 31 & āb & 228 & 2 & 1154 & 9 & \hspace{3mm}» \\
199 & 2 & 1125 & 21 & \hspace{3mm}» & 229 & 7 & 1155 & 29 & aylūl \\
200 & 6 & 1126 & 10 & \hspace{3mm}» & 230 & 4 & 1156 & 17 & \hspace{3mm}» \\[1.2mm]
201 & 3 & 1127 & 29 & tammūz & 231 & 1 & 1157 & 6 & \hspace{3mm}» \\
202 & 1 & 1128 & 19 & \hspace{3mm}» & 232 & 6 & 1157 & 27 & āb \\
203 & 5 & 1129 & 8 & \hspace{3mm}» & 233 & 3 & 1158 & 16 & \hspace{3mm}» \\
204 & 2 & 1130 & 27 & ḥazīrān & 234 & 7 & 1159 & 4 & \hspace{3mm}» \\
205 & 7 & 1131 & 16 & \hspace{3mm}» & 235 & 5 & 1160 & 25 & tammūz \\[1.2mm]
206 & 4 & 1132 & 5 & \hspace{3mm}» & 236 & 2 & 1161 & 14 & \hspace{3mm}» \\
207 & 2 & 1133 & 26 & ayyār & 237 & 7 & 1162 & 4 & \hspace{3mm}» \\
208 & 6 & 1134 & 15 & \hspace{3mm}» & 238 & 4 & 1163 & 22 & ḥazīrān \\
209 & 3 & 1135 & 3 & \hspace{3mm}» & 239 & 1 & 1164 & 11 & \hspace{3mm}» \\
210 & 1 & 1136 & 23 & nīsān & 240 & 6 & 1165 & 1 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{13}{182mm}{S}{000}
\begin{center}{\small f. 160,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الخامس من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table V for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls}} \\ \hline\hline
241 & 3 & 1166 & 21 & ayyār & 271 & 1 & 1195 & 28 & ḥazīrān \\
242 & 7 & 1167 & 9 & \hspace{3mm}» & 272 & 5 & 1196 & 17 & \hspace{3mm}» \\
243 & 5 & 1168 & 29 & nīsān & 273 & 3 & 1197 & 7 & \hspace{3mm}» \\
244 & 2 & 1169 & 18 & \hspace{3mm}» & 274 & 7 & 1198 & 27 & ayyār \\
245 & 6 & 1170 & 7 & \hspace{3mm}» & 275 & 4 & 1199 & 15 & \hspace{3mm}» \\[1.2mm]
246 & 4 & 1171 & 27 & ādhār & 276 & 2 & 1200 & 5 & \hspace{3mm}» \\
247 & 1 & 1172 & 16 & \hspace{3mm}» & 277 & 6 & 1201 & 24 & nīsān \\
248 & 6 & 1173 & 6 & \hspace{3mm}» & 278 & 4 & 1202 & 14 & \hspace{3mm}» \\
249 & 3 & 1174 & 23 & subāṭ & 279 & 1 & 1203 & 2 & \hspace{3mm}» \\
250 & 7 & 1175 & 12 & \hspace{3mm}» & 280 & 5 & 1204 & 22 & ādhār \\[1.2mm]
251 & 5 & 1176 & 1 & \hspace{3mm}» & 281 & 3 & 1205 & 12 & \hspace{3mm}» \\
252 & 2 & 1177 & 21 & kānūn II & 282 & 7 & 1206 & 1 & \hspace{3mm}» \\
253 & 6 & 1178 & 10 & \hspace{3mm}» & 283 & 4 & 1207 & 18 & subāṭ \\
254 & 4 & 1179 & 31 & kānūn I & 284 & 2 & 1208 & 7 & \hspace{3mm}» \\
255 & 1 & 1180 & 19 & \hspace{3mm}» & 285 & 6 & 1209 & 27 & kānūn II \\[1.2mm]
256 & 5 & 1181 & 8 & \hspace{3mm}» & 286 & 3 & 1210 & 16 & \hspace{3mm}» \\
257 & 3 & 1182 & 28 & tishrīn II & 287 & 1 & 1211 & 6 & \hspace{3mm}» \\
258 & 7 & 1183 & 17 & \hspace{3mm}» & 288 & 5 & 1212 & 25 & kānūn I \\
259 & 5 & 1184 & 6 & \hspace{3mm}» & 289 & 3 & 1213 & 15 & \hspace{3mm}» \\
260 & 2 & 1185 & 26 & tishrīn I & 290 & 7 & 1214 & 4 & \hspace{3mm}» \\[1.2mm]
261 & 6 & 1186 & 15 & \hspace{3mm}» & 291 & 4 & 1215 & 23 & tishrīn II \\
262 & 4 & 1187 & 5 & \hspace{3mm}» & 292 & 2 & 1216 & 12 & \hspace{3mm}» \\
263 & 1 & 1188 & 23 & aylūl & 293 & 6 & 1217 & 1 & \hspace{3mm}» \\
264 & 5 & 1189 & 12 & \hspace{3mm}» & 294 & 3 & 1218 & 21 & tishrīn I \\
265 & 3 & 1190 & 2 & \hspace{3mm}» & 295 & 1 & 1219 & 11 & \hspace{3mm}» \\[1.2mm]
266 & 7 & 1190 & 22 & āb & 296 & 5 & 1220 & 29 & aylūl \\
267 & 5 & 1191 & 11 & \hspace{3mm}» & 297 & 3 & 1221 & 19 & \hspace{3mm}» \\
268 & 2 & 1192 & 31 & tammūz & 298 & 7 & 1222 & 8 & \hspace{3mm}» \\
269 & 6 & 1193 & 20 & \hspace{3mm}» & 299 & 4 & 1222 & 28 & āb \\
270 & 4 & 1194 & 10 & \hspace{3mm}» & 300 & 2 & 1223 & 17 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{14}{182mm}{S}{000}
\begin{center}{\small f. 161,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول السادس من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table VI for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
301 & 6 & 1224 & 6 & āb & 331 & 4 & 1254 & 14 & aylūl \\
302 & 3 & 1225 & 26 & tammūz & 332 & 1 & 1255 & 3 & \hspace{3mm}» \\
303 & 1 & 1226 & 16 & \hspace{3mm}» & 333 & 6 & 1255 & 23 & āb \\
304 & 5 & 1227 & 4 & \hspace{3mm}» & 334 & 3 & 1256 & 12 & \hspace{3mm}» \\
305 & 2 & 1228 & 23 & ḥazīrān & 335 & 7 & 1257 & 1 & \hspace{3mm}» \\[1.2mm]
306 & 7 & 1229 & 13 & \hspace{3mm}» & 336 & 5 & 1258 & 22 & tammūz \\
307 & 4 & 1230 & 2 & \hspace{3mm}» & 337 & 2 & 1259 & 10 & \hspace{3mm}» \\
308 & 2 & 1231 & 22 & ayyār & 338 & 7 & 1260 & 30 & ḥazīrān \\
309 & 6 & 1232 & 11 & \hspace{3mm}» & 339 & 4 & 1261 & 19 & \hspace{3mm}» \\
310 & 3 & 1233 & 30 & nīsān & 340 & 1 & 1262 & 8 & \hspace{3mm}» \\[1.2mm]
311 & 1 & 1234 & 20 & \hspace{3mm}» & 341 & 6 & 1263 & 28 & ayyār \\
312 & 5 & 1235 & 8 & \hspace{3mm}» & 342 & 3 & 1264 & 17 & \hspace{3mm}» \\
313 & 2 & 1236 & 28 & ādhār & 343 & 7 & 1265 & 6 & \hspace{3mm}» \\
314 & 7 & 1237 & 18 & \hspace{3mm}» & 344 & 5 & 1266 & 26 & nīsān \\
315 & 4 & 1238 & 7 & \hspace{3mm}» & 345 & 2 & 1267 & 14 & \hspace{3mm}» \\[1.2mm]
316 & 1 & 1239 & 24 & subāṭ & 346 & 6 & 1268 & 3 & \hspace{3mm}» \\
317 & 6 & 1240 & 13 & \hspace{3mm}» & 347 & 4 & 1269 & 24 & ādhār \\
318 & 3 & 1241 & 3 & \hspace{3mm}» & 348 & 1 & 1270 & 13 & \hspace{3mm}» \\
319 & 1 & 1242 & 23 & kānūn II & 349 & 6 & 1271 & 2 & \hspace{3mm}» \\
320 & 5 & 1243 & 12 & \hspace{3mm}» & 350 & 3 & 1272 & 19 & subāṭ \\[1.2mm]
321 & 2 & 1244 & 31 & kānūn I & 351 & 7 & 1273 & 8 & \hspace{3mm}» \\
322 & 7 & 1245 & 21 & \hspace{3mm}» & 352 & 5 & 1274 & 29 & kānūn II \\
323 & 4 & 1246 & 10 & \hspace{3mm}» & 353 & 2 & 1275 & 18 & \hspace{3mm}» \\
324 & 1 & 1247 & 29 & tishrīn II & 354 & 6 & 1276 & 6 & \hspace{3mm}» \\
325 & 6 & 1248 & 18 & \hspace{3mm}» & 355 & 4 & 1277 & 27 & kānūn I \\[1.2mm]
326 & 3 & 1249 & 7 & \hspace{3mm}» & 356 & 1 & 1278 & 16 & \hspace{3mm}» \\
327 & 1 & 1250 & 28 & tishrīn I & 357 & 6 & 1279 & 6 & \hspace{3mm}» \\
328 & 5 & 1251 & 17 & \hspace{3mm}» & 358 & 3 & 1280 & 24 & tishrīn II \\
329 & 2 & 1252 & 5 & \hspace{3mm}» & 359 & 7 & 1281 & 13 & \hspace{3mm}» \\
330 & 7 & 1253 & 25 & aylūl & 360 & 5 & 1282 & 3 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{15}{182mm}{S}{000}
\begin{center}{\small f. 161,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول السابع من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table VII for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
361 & 2 & 1283 & 23 & tishrīn I & 391 & 7 & 1312 & 30 & tishrīn II \\
362 & 6 & 1284 & 11 & \hspace{3mm}» & 392 & 4 & 1313 & 19 & \hspace{3mm}» \\
363 & 4 & 1285 & 1 & \hspace{3mm}» & 393 & 2 & 1314 & 9 & \hspace{3mm}» \\
364 & 1 & 1286 & 20 & aylūl & 394 & 6 & 1315 & 29 & tishrīn I \\
365 & 5 & 1287 & 9 & \hspace{3mm}» & 395 & 3 & 1316 & 17 & \hspace{3mm}» \\[1.2mm]
366 & 3 & 1287 & 29 & āb & 396 & 1 & 1317 & 7 & \hspace{3mm}» \\
367 & 7 & 1288 & 18 & \hspace{3mm}» & 397 & 5 & 1318 & 26 & aylūl \\
368 & 5 & 1289 & 8 & \hspace{3mm}» & 398 & 3 & 1319 & 16 & \hspace{3mm}» \\
369 & 2 & 1290 & 28 & tammūz & 399 & 7 & 1320 & 4 & \hspace{3mm}» \\
370 & 6 & 1291 & 16 & \hspace{3mm}» & 400 & 4 & 1320 & 24 & āb \\[1.2mm]
371 & 4 & 1292 & 6 & \hspace{3mm}» & 401 & 2 & 1321 & 14 & \hspace{3mm}» \\
372 & 1 & 1293 & 25 & ḥazīrān & 402 & 6 & 1322 & 3 & \hspace{3mm}» \\
373 & 5 & 1294 & 14 & \hspace{3mm}» & 403 & 3 & 1323 & 22 & tammūz \\
374 & 3 & 1295 & 3 & \hspace{3mm}» & 404 & 1 & 1324 & 12 & \hspace{3mm}» \\
375 & 7 & 1296 & 23 & ayyār & 405 & 5 & 1325 & 1 & \hspace{3mm}» \\[1.2mm]
376 & 4 & 1297 & 12 & \hspace{3mm}» & 406 & 2 & 1326 & 20 & ḥazīrān \\
377 & 2 & 4298 & 2 & \hspace{3mm}» & 407 & 7 & 1327 & 9 & \hspace{3mm}» \\
378 & 6 & 1299 & 20 & nīsān & 408 & 4 & 1328 & 29 & ayyār \\
379 & 4 & 1300 & 10 & \hspace{3mm}» & 409 & 2 & 1329 & 19 & \hspace{3mm}» \\
380 & 1 & 1301 & 30 & ādhār & 410 & 6 & 1330 & 8 & \hspace{3mm}» \\[1.2mm]
381 & 5 & 1302 & 19 & \hspace{3mm}» & 411 & 3 & 1331 & 26 & nīsān \\
382 & 3 & 1303 & 8 & \hspace{3mm}» & 412 & 1 & 1332 & 16 & \hspace{3mm}» \\
383 & 7 & 1304 & 25 & subāṭ & 413 & 5 & 1333 & 5 & \hspace{3mm}» \\
384 & 4 & 1305 & 14 & \hspace{3mm}» & 414 & 2 & 1334 & 25 & ādhār \\
385 & 2 & 1306 & 4 & \hspace{3mm}» & 415 & 7 & 1335 & 14 & \hspace{3mm}» \\[1.2mm]
386 & 6 & 1307 & 24 & kānūn II & 416 & 4 & 1336 & 3 & \hspace{3mm}» \\
387 & 4 & 1308 & 13 & \hspace{3mm}» & 417 & 2 & 1337 & 21 & subāṭ \\
388 & 1 & 1309 & 2 & \hspace{3mm}» & 418 & 6 & 1338 & 10 & \hspace{3mm}» \\
389 & 5 & 1310 & 22 & kānūn I & 419 & 3 & 1339 & 30 & kānūn II \\
390 & 3 & 1311 & 12 & \hspace{3mm}» & 420 & 1 & 1340 & 19 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{16}{182mm}{S}{000}
\begin{center}{\small f. 162,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول الثامن من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table VIII for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
421 & 5 & 1341 & 8 & kānūn II & 451 & 3 & 1370 & 16 & subāṭ \\
422 & 2 & 1342 & 28 & kānūn I & 452 & 7 & 1371 & 5 & \hspace{3mm}» \\
423 & 7 & 1343 & 18 & \hspace{3mm}» & 453 & 5 & 1372 & 25 & kānūn II \\
424 & 4 & 1344 & 6 & \hspace{3mm}» & 454 & 2 & 1373 & 14 & \hspace{3mm}» \\
425 & 1 & 1345 & 25 & tishrīn II & 455 & 6 & 1374 & 4 & \hspace{3mm}» \\[1.2mm]
426 & 6 & 1346 & 15 & \hspace{3mm}» & 456 & 4 & 1375 & 24 & kānūn I \\
427 & 3 & 1347 & 4 & \hspace{3mm}» & 457 & 1 & 1376 & 12 & \hspace{3mm}» \\
428 & 1 & 1348 & 24 & tishrīn I & 458 & 6 & 1377 & 2 & \hspace{3mm}» \\
429 & 5 & 1349 & 13 & \hspace{3mm}» & 459 & 3 & 1278 & 21 & tishrīn II \\
430 & 2 & 1350 & 2 & \hspace{3mm}» & 460 & 7 & 1379 & 10 & \hspace{3mm}» \\[1.2mm]
431 & 7 & 1351 & 22 & aylūl & 461 & 5 & 1380 & 30 & tishrīn I \\
432 & 4 & 1352 & 10 & \hspace{3mm}» & 462 & 2 & 1381 & 19 & \hspace{3mm}» \\
433 & 1 & 1352 & 30 & āb & 463 & 6 & 1382 & 8 & \hspace{3mm}» \\
434 & 6 & 1353 & 20 & \hspace{3mm}» & 464 & 4 & 1383 & 28 & aylūl \\
435 & 3 & 1354 & 9 & \hspace{3mm}» & 465 & 1 & 1384 & 16 & \hspace{3mm}» \\[1.2mm]
436 & 7 & 1355 & 28 & tammūz & 466 & 5 & 1385 & 5 & \hspace{3mm}» \\
437 & 5 & 1356 & 18 & \hspace{3mm}» & 467 & 3 & 1385 & 26 & āb \\
438 & 2 & 1357 & 7 & \hspace{3mm}» & 468 & 7 & 1386 & 15 & \hspace{3mm}» \\
439 & 7 & 1358 & 27 & ḥazīrān & 469 & 5 & 1387 & 4 & \hspace{3mm}» \\
440 & 4 & 1359 & 15 & \hspace{3mm}» & 470 & 2 & 1388 & 24 & tammūz \\[1.2mm]
441 & 1 & 1360 & 4 & \hspace{3mm}» & 471 & 6 & 1389 & 13 & \hspace{3mm}» \\
442 & 6 & 1361 & 25 & ayyār & 472 & 4 & 1390 & 3 & \hspace{3mm}» \\
443 & 3 & 1362 & 14 & \hspace{3mm}» & 473 & 1 & 1391 & 21 & ḥazīrān \\
444 & 7 & 1363 & 2 & \hspace{3mm}» & 474 & 5 & 1392 & 10 & \hspace{3mm}» \\
445 & 5 & 1364 & 22 & nīsān & 475 & 3 & 1393 & 31 & ayyār \\[1.2mm]
446 & 2 & 1365 & 11 & \hspace{3mm}» & 476 & 7 & 1394 & 20 & \hspace{3mm}» \\
447 & 7 & 1366 & 1 & \hspace{3mm}» & 477 & 5 & 1395 & 9 & \hspace{3mm}» \\
448 & 4 & 1367 & 20 & ādhār & 478 & 2 & 1396 & 28 & nīsān \\
449 & 1 & 1368 & 9 & \hspace{3mm}» & 479 & 6 & 1397 & 17 & \hspace{3mm}» \\
450 & 6 & 1369 & 27 & subāṭ & 480 & 4 & 1398 & 7 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{17}{182mm}{S}{000}
\begin{center}{\small f. 162,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول التاسع من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table IX for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
481 & 1 & 1399 & 26 & ādhār & 511 & 6 & 1428 & 4 & ayyār \\
482 & 5 & 1400 & 15 & \hspace{3mm}» & 512 & 3 & 1429 & 23 & nīsān \\
483 & 3 & 1401 & 5 & \hspace{3mm}» & 513 & 1 & 1430 & 13 & \hspace{3mm}» \\
484 & 7 & 1402 & 22 & subāṭ & 514 & 5 & 1431 & 1 & \hspace{3mm}» \\
485 & 4 & 1403 & 11 & \hspace{3mm}» & 515 & 2 & 1432 & 21 & ādhār \\[1.2mm]
486 & 2 & 1404 & 31 & kānūn II & 516 & 7 & 1433 & 11 & \hspace{3mm}» \\
487 & 6 & 1405 & 20 & \hspace{3mm}» & 517 & 4 & 1434 & 28 & subāṭ \\
488 & 4 & 1406 & 10 & \hspace{3mm}» & 518 & 2 & 1435 & 18 & \hspace{3mm}» \\
489 & 1 & 1407 & 30 & kānūn I & 519 & 6 & 1436 & 6 & \hspace{3mm}» \\
490 & 5 & 1408 & 18 & \hspace{3mm}» & 520 & 3 & 1437 & 26 & kānūn II \\[1.2mm]
491 & 3 & 1409 & 8 & \hspace{3mm}» & 521 & 1 & 1438 & 16 & \hspace{3mm}» \\
492 & 7 & 1410 & 27 & tishrīn II & 522 & 5 & 1439 & 5 & \hspace{3mm}» \\
493 & 4 & 1411 & 16 & \hspace{3mm}» & 523 & 2 & 1440 & 24 & kānūn I \\
494 & 2 & 1412 & 5 & \hspace{3mm}» & 524 & 7 & 1441 & 14 & \hspace{3mm}» \\
495 & 6 & 1413 & 25 & tishrīn I & 525 & 4 & 1442 & 3 & \hspace{3mm}» \\[1.2mm]
496 & 3 & 1414 & 14 & \hspace{3mm}» & 526 & 1 & 1443 & 22 & tishrīn II \\
497 & 1 & 1415 & 4 & \hspace{3mm}» & 527 & 6 & 1444 & 11 & \hspace{3mm}» \\
498 & 5 & 1416 & 22 & aylūl & 528 & 3 & 1445 & 31 & tishrīn I \\
499 & 3 & 1417 & 12 & \hspace{3mm}» & 529 & 1 & 1446 & 21 & \hspace{3mm}» \\
500 & 7 & 1418 & 1 & \hspace{3mm}» & 530 & 5 & 1447 & 10 & \hspace{3mm}» \\[1.2mm]
501 & 4 & 1418 & 21 & āb & 531 & 2 & 1448 & 28 & aylūl \\
502 & 2 & 1419 & 10 & \hspace{3mm}» & 532 & 7 & 1449 & 18 & \hspace{3mm}» \\
503 & 6 & 1420 & 30 & tammūz & 533 & 4 & 1450 & 7 & \hspace{3mm}» \\
504 & 3 & 1421 & 19 & \hspace{3mm}» & 534 & 1 & 1450 & 26 & āb \\
505 & 1 & 1422 & 9 & \hspace{3mm}» & 535 & 6 & 1451 & 16 & \hspace{3mm}» \\[1.2mm]
506 & 5 & 1423 & 27 & ḥazīrān & 536 & 3 & 1452 & 5 & \hspace{3mm}» \\
507 & 3 & 1424 & 17 & \hspace{3mm}» & 537 & 1 & 1453 & 26 & tammūz \\
508 & 7 & 1425 & 6 & \hspace{3mm}» & 538 & 5 & 1454 & 15 & \hspace{3mm}» \\
509 & 4 & 1426 & 26 & ayyār & 539 & 2 & 1455 & 3 & \hspace{3mm}» \\
510 & 2 & 1427 & 15 & \hspace{3mm}» & 540 & 7 & 1456 & 23 & ḥazīrān \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{18}{182mm}{S}{000}
\begin{center}{\small f. 163,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}||>{\centering\arraybackslash}p{10.18mm}|>{\centering\arraybackslash}p{12.44mm}|>{\centering\arraybackslash}p{13.57mm}|r@{\hspace{2mm}}p{19.23mm}|}\hline\hline
\multicolumn{10}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large\AR{الجدول العاشر من استخراج تاريخ العرب من تاريخ الروم وتاريخ الروم من تاريخ العرب}}\\\textbf{Table X for finding the era of the Arabs from the era of the Romans}\\\textbf{and that of the Romans from that of the Arabs.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the Hijra.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Name of the first day\\of the month muḥarram.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Years of the era\\of Dhū ’l-qarnayn.\end{tabular}} & \multicolumn{2}{c|}{\parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}Days elapsed\\of the Roman month\\in which\\the beginning\\of muḥarram falls.}} \\ \hline\hline
541 & 4 & 1457 & 12 & ḥazīrān & 571 & 2 & 1486 & 21 & tammūz \\
542 & 1 & 1458 & 1 & \hspace{3mm}» & 572 & 6 & 1487 & 9 & \hspace{3mm}» \\
543 & 6 & 1459 & 21 & ayyār & 573 & 4 & 1488 & 29 & ḥazīrān \\
544 & 3 & 1460 & 10 & \hspace{3mm}» & 574 & 1 & 1489 & 18 & \hspace{3mm}» \\
545 & 7 & 1461 & 29 & nīsān & 575 & 5 & 1490 & 7 & \hspace{3mm}» \\[1.2mm]
546 & 5 & 1462 & 19 & \hspace{3mm}» & 576 & 3 & 1491 & 27 & ayyār \\
547 & 2 & 1463 & 7 & \hspace{3mm}» & 577 & 7 & 1492 & 16 & \hspace{3mm}» \\
548 & 7 & 1464 & 28 & ādhār & 578 & 5 & 1493 & 6 & \hspace{3mm}» \\
549 & 4 & 1465 & 17 & \hspace{3mm}» & 579 & 2 & 1494 & 25 & nīsān \\
550 & 1 & 1466 & 6 & \hspace{3mm}» & 580 & 6 & 1495 & 13 & \hspace{3mm}» \\[1.2mm]
551 & 6 & 1467 & 24 & subāṭ & 581 & 4 & 1496 & 3 & \hspace{3mm}» \\
552 & 3 & 1468 & 12 & \hspace{3mm}» & 582 & 1 & 1497 & 23 & ādhār \\
553 & 7 & 1469 & 1 & \hspace{3mm}» & 583 & 5 & 1498 & 12 & \hspace{3mm}» \\
554 & 5 & 1470 & 22 & kānūn II & 584 & 3 & 1499 & 1 & \hspace{3mm}» \\
555 & 2 & 1471 & 11 & \hspace{3mm}» & 585 & 7 & 1500 & 18 & subāṭ \\[1.2mm]
556 & 6 & 1472 & 30 & kānūn I & 586 & 4 & 1501 & 7 & \hspace{3mm}» \\
557 & 4 & 1473 & 20 & \hspace{3mm}» & 587 & 2 & 1502 & 28 & kānūn II \\
558 & 1 & 1474 & 9 & \hspace{3mm}» & 588 & 6 & 1503 & 17 & \hspace{3mm}» \\
559 & 6 & 1475 & 29 & tishrīn II & 589 & 4 & 1504 & 6 & \hspace{3mm}» \\
560 & 3 & 1476 & 17 & \hspace{3mm}» & 590 & 1 & 1505 & 26 & kānūn I \\[1.2mm]
561 & 7 & 1477 & 6 & \hspace{3mm}» & 591 & 5 & 1506 & 15 & \hspace{3mm}» \\
562 & 5 & 1478 & 27 & tishrīn I & 592 & 3 & 1507 & 5 & \hspace{3mm}» \\
563 & 2 & 1479 & 16 & \hspace{3mm}» & 593 & 7 & 1508 & 23 & tishrīn II \\
564 & 6 & 1480 & 4 & \hspace{3mm}» & 594 & 4 & 1509 & 12 & \hspace{3mm}» \\
565 & 4 & 1481 & 24 & aylūl & 595 & 2 & 1510 & 2 & \hspace{3mm}» \\[1.2mm]
566 & 1 & 1482 & 13 & \hspace{3mm}» & 596 & 6 & 1511 & 22 & tishrīn I \\
567 & 6 & 1483 & 3 & \hspace{3mm}» & 597 & 4 & 1512 & 11 & \hspace{3mm}» \\
568 & 3 & 1483 & 22 & āb & 598 & 1 & 1513 & 30 & aylūl \\
569 & 7 & 1484 & 11 & \hspace{3mm}» & 599 & 5 & 1514 & 19 & \hspace{3mm}» \\
570 & 5 & 1485 & 1 & \hspace{3mm}» & 600 & 3 & 1515 & 9 & \hspace{3mm}» \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-motions1}{Mean motions in Roman years}
\begin{NTab}{19}{182mm}{S}{000}
\begin{center}{\small f. 164,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصّة القمر والعقد الشمالي في السنين العربية المجموعة}}\\\textbf{Table of the motions of the sun, the moon, the anomaly of the moon and the northern node}\\\textbf{in collected Arab years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو العرب المجموعة}\\Collected Arab\\years [from the beginning of the Hijra].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير الشمس الاوسط}\\{}Mean longitude of the sun.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير القمر الاوسط}\\{}Mean longitude of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة حاصّة القمر}\\{}Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العقد الشمالي}\\{}Longitude of\\the northern node.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{113\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{58\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{4\rlap{″}} & \makebox[\Dw][r]{119\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{46\rlap{″}} & \makebox[\Dw][r]{106\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{″}} & \makebox[\Dw][r]{233\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{45\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{″}} \\
31 & \makebox[\Dw][r]{152}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
61 & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
91 & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
121 & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{325}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{26} \\[1.2mm]
151 & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{168}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
181 & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
211 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
241 & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{66}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{297}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
271 & \makebox[\Dw][r]{100}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{231}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
301 & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{164}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
331 & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{98}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
361 & \makebox[\Dw][r]{215}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{219}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
391 & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
421 & \makebox[\Dw][r]{292}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{15} \\[1.2mm]
451 & \makebox[\Dw][r]{330}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
481 & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{240}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
511 & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
541 & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{286}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
571 & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
601 & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
631 & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{175}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
661 & \makebox[\Dw][r]{240}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
691 & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
721 & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{63}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[1.2mm]
751 & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{252}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{266}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{22} \\
781 & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
811 & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
841 & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
871 & \makebox[\Dw][r]{149}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{150}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{20}{182mm}{S}{000}
\begin{center}{\small f. 165,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصة القمر والعقد الشمالي في السنين العربية المبسوطة}}\\\textbf{Table of the motions of the sun, the moon, the anomaly of the moon and the northern node}\\\textbf{in single Arab years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو العرب المبسوطة}\\Single Arab\\years.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير الشمس الاوسط}\\{}Mean course of the sun.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير القمر الاوسط}\\{}Mean course of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة حاصة القمر}\\{}Motion of the\\anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العقد الشمالي}\\{}Motion of the northern node.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{348\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{55\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{″}} & \makebox[\Dw][r]{344\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{″}} & \makebox[\Dw][r]{305\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{″}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{44\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{41\rlap{″}} \\
2 & \makebox[\Dw][r]{338}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
3 & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
4 & \makebox[\Dw][r]{316}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{310}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
5 & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{43} \\[1.2mm]
6 & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
7 & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
8 & \makebox[\Dw][r]{274}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{319}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{150}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
9 & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{259}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{168}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
10 & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
11 & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
12 & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
13 & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{243}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
14 & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{262}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
15 & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{281}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
16 & \makebox[\Dw][r]{188}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
17 & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
18 & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{181}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{337}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
19 & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{126}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
20 & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{141}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
21 & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
22 & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
23 & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
24 & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
25 & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{28} \\[1.2mm]
26 & \makebox[\Dw][r]{81}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
27 & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{146}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
28 & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
29 & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
30 & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{202}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{21}{182mm}{S}{000}
\begin{center}{\small f. 165,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{32mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركة الشمس والقمر وحاصة القمر والعقد الشمالي في الشهور العربية}}\\\textbf{Table of the motions of the sun, the moon, the anomaly of the moon and the northern node}\\\textbf{in the Arab months.}\vspace{1mm}}} \\ \hline
\parbox[c]{32mm}{\centering\scriptsize\vspace*{0.7mm}\AR{اسماء شهور العرب}\\Names of\\the Arab months.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير الشمس الاوسط}\\{}Mean course\\of the sun.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير القمر الاوسط}\\{}Mean course\\of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة حاصة القمر}\\{}Motion of the\\anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العقد الشمالي}\\{}Motion of the northern node.\par\vspace{0.7mm}} \\ \hline\hline
al–muḥarram. & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{34\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{″}} & \makebox[\Dw][r]{35\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{17\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{″}} & \makebox[\Dw][r]{31\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{58\rlap{″}} & \makebox[\Dw][r]{1\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{19\rlap{″}} \\[2.2mm]
ṣafar. & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{27} \\[2.2mm]
rabī‘ I. & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{45} \\[2.2mm]
rabī‘ II. & \makebox[\Dw][r]{116}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{54} \\[2.2mm]
ǵumādà I. & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{150}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{133}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{13} \\[2.2mm]
ǵumādà II. & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{152}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{21} \\[2.2mm]
raǵab. & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{207}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[2.2mm]
sha‘bān. & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{48} \\[2.2mm]
ramaḍān. & \makebox[\Dw][r]{262}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{7} \\[2.2mm]
shawwāl. & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{254}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{15} \\[2.2mm]
dhū ’l-qa‘dah. & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{286}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{33} \\[2.2mm]
dhū ’l–ḥiǵǵah\\common. & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
leap. & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{22}{182mm}{S}{000}
\begin{center}{\small f. 166,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركة الشمس والقمر وحاصة القمر والعقد الشمالي في ايام الشهر القمري}}\\\textbf{Table of the motions of the sun, the moon, the anomaly of the moon and the northern node}\\\textbf{in the days of the lunar month.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد ايام الشهر}\\Number of days.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير الشمس الاوسط}\\{}Mean course of the sun.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير القمر الاوسط}\\{}Mean course of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة حاصة القمر}\\{}Motion of the\\anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العقد الشمالي}\\{}Motion of the northern node.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{54\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{″}} \\
2 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
3 & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
4 & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
5 & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
6 & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{79}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{78}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
7 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
8 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
9 & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{117}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
10 & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
11 & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
12 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
13 & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
14 & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
15 & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
16 & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
17 & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{223}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
18 & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
19 & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{250}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{248}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
20 & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{34} \\[1.2mm]
21 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{274}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
22 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
23 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
24 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{316}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{313}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
25 & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{26} \\[1.2mm]
26 & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{339}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
27 & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
28 & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
29 & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
30 & \makebox[\Dw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{23}{182mm}{S}{000}
\begin{center}{\small f 166,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الشمس والقمر وحاصة القمر والعقد الشمالي في الساعات المعتدلة}}\\\textbf{Table of the motions of the sun, the moon, the anomaly of the moon and the northern node}\\\textbf{in equal hours.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد الساعات المعتدلة}\\Number of\\equal hours.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير الشمس الاوسط}\\{}Mean course of the sun.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير القمر الاوسط}\\{}Mean course of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة حاصة القمر}\\{}Motion of the\\anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العقد الشمالي}\\{}Motion of the northern node.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{32\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{32\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{″}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{7} \\[1.2mm]
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{24}{182mm}{S}{000}
\begin{center}{\small f. 168,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في السنين العربية المجموعة}}\\\textbf{Table of the motions of the five planets in collected Arab years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{لسنون العربية المجموعة}\\Collected Arab\\years [from the beginning of the Hijra].\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط زحل}\\{}Mean longitude\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المشتري}\\{}Mean longitude\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المريخ}\\{}Mean longitude\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة الزهرة}\\{}Anomaly of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة عطارد}\\{}Anomaly of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{116\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{332\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{211\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{48\rlap{′}} & \makebox[\Dw][r]{45\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{′}} & \makebox[\Dw][r]{73\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}} \\
31 & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{340}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
61 & \makebox[\Dw][r]{108}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{299}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{193}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{248}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
91 & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
121 & \makebox[\Dw][r]{100}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
151 & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{330}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
181 & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
211 & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
241 & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{202}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
271 & \makebox[\Dw][r]{81}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{314}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{319}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
301 & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{126}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
331 & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{333}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{297}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
361 & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
391 & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{301}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
421 & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{17} \\[1.2mm]
451 & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{79}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
481 & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
511 & \makebox[\Dw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{227}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{298}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
541 & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{302}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
571 & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
601 & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
631 & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
661 & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{239}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
691 & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{139}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{194}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{313}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
721 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
751 & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{277}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
781 & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{270}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{176}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
811 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{250}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
841 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{324}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
871 & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{266}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{25}{182mm}{S}{000}
\begin{center}{\small f. 168,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في السنين العربية المبسوطة}}\\\textbf{Table of the motions of the five planets in single Arab years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو العرب المبسوطة}\\Single Arab\\years.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط زحل}\\{}Mean motion\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المشتري}\\{}Mean motion\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المريخ}\\{}Mean motion\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة الزهرة}\\{}Motion of the anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة عطارد}\\{}Motion of the anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{11\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{52\rlap{′}} & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{185\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}} & \makebox[\Dw][r]{218\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{19\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{46\rlap{′}} \\
2 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
3 & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
4 & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{117}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
5 & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[1.2mm]
6 & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{176}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
7 & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{89}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{147}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
8 & \makebox[\Dw][r]{94}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{307}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
9 & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{231}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{166}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
10 & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{294}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{10} \\[1.2mm]
11 & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{324}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{243}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
12 & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
13 & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{254}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
14 & \makebox[\Dw][r]{166}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{79}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{178}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{292}\hspace{2.6mm}\makebox[\Mw][r]{22} \\
15 & \makebox[\Dw][r]{178}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{81}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{9} \\[1.2mm]
16 & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{255}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
17 & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{277}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{354}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
18 & \makebox[\Dw][r]{213}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
19 & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{199}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{288}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
20 & \makebox[\Dw][r]{237}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{12} \\[1.2mm]
21 & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
22 & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{288}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{125}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{126}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
23 & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
24 & \makebox[\Dw][r]{284}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{142}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
25 & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{162}\hspace{2.6mm}\makebox[\Mw][r]{17} \\[1.2mm]
26 & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{185}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
27 & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
28 & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{104}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{159}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
29 & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{345}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
30 & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{267}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{26}{182mm}{S}{000}
\begin{center}{\small f. 169,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{32mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في الشهور العربية}}\\\textbf{Table of the motions of the five planets in the Arab months.}\vspace{1mm}}} \\ \hline
\parbox[c]{32mm}{\centering\scriptsize\vspace*{0.7mm}\AR{اسماء الشهور العربية}\\Names of\\the Arab months.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط زحل}\\{}Mean motion\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المشتري}\\{}Mean motion\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المريخ}\\{}Mean motion\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة الزهرة}\\{}Motion\\of the anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة عطارد}\\{}Motion\\of the anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
al–muḥarram. & \makebox[\Dw][r]{1\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{93\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{12\rlap{′}} \\[2.2mm]
ṣafar. & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{18} \\[2.2mm]
rabī‘ I. & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{30} \\[2.2mm]
rabī‘ II. & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[2.2mm]
ǵumādà I. & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[2.2mm]
ǵumādà II. & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[2.2mm]
raǵab. & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{108}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[2.2mm]
sha‘bān. & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{10} \\[2.2mm]
ramaḍān. & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{139}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{22} \\[2.2mm]
shawwāl. & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{181}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{27} \\[2.2mm]
dhū ’l–qa‘dah. & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[2.2mm]
dhū ’l–ḥiǵǵah. & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{185}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{27}{182mm}{S}{000}
\begin{center}{\small f. 169,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{حركات الكواكب الخمسة المتحيرة في ايام الشهر القمري}}\\\textbf{Motions of the five planets in the days of the lunar month.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد ايام الشهر}\\Number of the days\\of the month.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير زحل}\\{}Course of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير المشتري}\\{}Course of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير المريخ}\\{}Course of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة الزهرة}\\{}Motion of the anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة عطارد}\\{}Motion of the anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{36} \\[1.2mm]
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{8} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
25 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
26 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
27 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
28 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
29 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
30 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{28}{182mm}{S}{000}
\begin{center}{\small f. 170,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في الساعات المعتدلة}}\\\textbf{Table of the motions of the five planets in equal hours.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد الساعات المعتدلة}\\Number of the hours\\of the day.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير زحل}\\{}Course of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير المشتري}\\{}Course of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مسير المريخ}\\{}Course of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة حاصة الزهرة}\\{}Motion of the anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة حاصة عطارد}\\{}Motion of the anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{1\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} \\[1.2mm]
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{33} \\[1.2mm]
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-syzygies1}{Mean syzygies in Roman years}
\begin{NTab}{29}{182mm}{S}{000}
\begin{center}{\small f. 170,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول اجتماعات الشمس والقمر الوسطى في السنين المصرية المجموعة}}\\\textbf{Table of the mean conjunctions of the sun and the moon in collected Egyptian years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{السنون المجموعة}\\Collected years\\{}[from the era].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ايام توت}\\Days of the month Tōt.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسطَيِ النيّرين}\\Mean motions\\of both luminaries.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركته في العرض}\\Motion in latitude\\of the moon.\par\vspace{0.7mm}} \\ \hline\hline
915 & \makebox[\Dw][r]{22\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{44\rlap{″}} & \makebox[\Dw][r]{26\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{27\rlap{″}} & \makebox[\Dw][r]{75\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{50\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{33\rlap{″}} & \makebox[\Dw][r]{247\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{38\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{″}} \\
940 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{133}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
965 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
990 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{239}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{29} \\[1.2mm]
1015 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
1040 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1065 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
1090 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{117}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
1115 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{338}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
1140 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{332}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
1165 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{339}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
1190 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{16} \\[1.2mm]
1215 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{314}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{22} \\
1240 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{308}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1265 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{302}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
1290 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
1315 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
1340 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{284}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
1365 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
1390 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{314}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{3} \\[1.2mm]
1415 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{266}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
1440 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{188}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
1465 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{254}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
1490 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{248}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{63}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{26} \\[1.2mm]
1515 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
1540 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{297}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1565 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
1590 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
1615 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
1640 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{299}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
1665 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
1690 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{280}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{30}{182mm}{S}{000}
\begin{center}{\small f. 171,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول مقابلات الشمس والقمر الوسطى في السنين المصرية المجموعة}}\\\textbf{Table of the mean oppositions of the sun and the moon in collected Egyptian years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{السنون المجموعة}\\Collected years\\{}[from the era].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ايام توت}\\Days of the month Tōt.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط الشمس والقمر قبالته}\\Mean motion\\of the sun, and of the moon\\at the opposite point.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركته في العرض}\\Motion in latitude\\of the moon.\par\vspace{0.7mm}} \\ \hline\hline
915 & \makebox[\Dw][r]{7\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{49\rlap{″}} & \makebox[\Dw][r]{11\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{″}} & \makebox[\Dw][r]{242\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{56\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} & \makebox[\Dw][r]{52\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{4\rlap{″}} \\
940 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
965 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{286}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
990 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{22} \\[1.2mm]
1015 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{161}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1040 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{341}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
1065 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{227}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
1090 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{284}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{152}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
1115 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{323}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{341}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
1140 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
1165 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
1190 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{9} \\[1.2mm]
1215 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{299}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{211}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
1240 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
1265 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
1290 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{281}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
1315 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{127}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1340 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{244}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{44} \\
1365 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
1390 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{252}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
1415 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{252}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{310}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
1440 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
1465 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{64}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1490 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{227}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{19} \\[1.2mm]
1515 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{179}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{345}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
1540 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{222}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
1565 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{294}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{219}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
1590 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{336}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{43} \\[1.2mm]
1615 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
1640 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
1665 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{328}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
1690 & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{221}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{31}{182mm}{S}{000}
\begin{center}{\small f. 171,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{32mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول تجزئة ايام الشهور وشهور القبط وجملة سنين مفردة للزيادة او النقصان}}\\\textbf{Table of the division of the days and months of the Copts, and the intervals of years}\\\textbf{to be added or subtracted.}\vspace{1mm}}} \\ \hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\normalsize \AR{جدول ما يحتاج اليه من تجزئة ايام الشهر القبطي}}\\{Table of the division of the days of the Coptic month, which is to be used.}\vspace{1mm}}} \\ \hline
\raggedright A sixth of the month. & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{64}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
\raggedright A quarter of the month. & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\raggedright A third of the month. & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
\raggedright Half of the month. & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول الاجتماعات والمقابلات في الشهور القبطية}}\\\textbf{Table of the conjunctions and oppositions in the months of the Copts.}\vspace{1mm}}} \\ \hline
\parbox[c]{32mm}{\centering\scriptsize\vspace*{0.7mm}\AR{عدد الشهور}\\Number of the months.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الايام القمرية}\\Lunar days.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسطي النيّرين}\\Mean motions of\\both luminaries.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العرض}\\Motion in latitude\\of the moon.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{29\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{50\rlap{″}} & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{25\rlap{″}} & \makebox[\Dw][r]{25\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{49\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{″}} & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{″}} \\
2 & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
3 & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
4 & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{116}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{57} \\[1.2mm]
5 & \makebox[\Dw][r]{147}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
6 & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
7 & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
8 & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{245}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
9 & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
10 & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{291}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
11 & \makebox[\Dw][r]{324}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{337}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
12 & \makebox[\Dw][r]{354}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{309}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
\hline\hline
\parbox[c]{32mm}{\centering\scriptsize\vspace*{0.7mm}\AR{جملة سنين مفردة تزاد او}\\\AR{تنقص}\\Intervals of years\\that are added or\\subtracted.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{تنقص مما يستانف وتزاد}\\\AR{على ما تقدم}\\It is subtracted from\\what is to come,\\and added to what\\has gone before.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{تزاد على ما يستانف}\\\AR{وتنقص مما تقدم}\\It is added to what\\is to come, and\\subtracted from what\\has gone before.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{تزاد على ما يستانف}\\\AR{وتنقص مما تقدم}\\It is added to what\\is to come, and\\subtracted from what\\has gone before.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{تزاد على ما يستانف}\\\AR{وتنقص مما تقدم}\\It is added to what\\is to come, and\\subtracted from what\\has gone before.\par\vspace{0.7mm}} \\ \hline\hline
50 & \makebox[\Dw][r]{5\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{34\rlap{″}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{‴}} & \makebox[\Dw][r]{348\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{″}} & \makebox[\Dw][r]{114\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{28\rlap{″}} & \makebox[\Dw][r]{234\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{24\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{12\rlap{″}} \\
100 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{336}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{108}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
200 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{98}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{217}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
300 & \makebox[\Dw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{288}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{328}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
400 & \makebox[\Dw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
500 & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{240}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
600 & \makebox[\Dw][r]{66}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{292}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{32}{182mm}{S}{000}
\begin{center}{\small f. 172,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جدول الاجتماعات والاستقبالات الوسطى في السنين المصرية المبسوطة}}\\\textbf{Table of the mean conjunctions and oppositions in single Egyptian years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{السنون المبسوطة}\\Single years.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{زيادات الايام}\\Increments of days.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسطي النيّرين}\\Mean motions\\of both luminaries.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العرض}\\Motion in latitude\\of the moon.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{18\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{53\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{52\rlap{″}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{335\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{″}} & \makebox[\Dw][r]{38\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} \\
2 & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
3 & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
4 & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
5 & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
6 & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
7 & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
8 & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{6} \\[1.2mm]
9 & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
10 & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{321}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
11 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{271}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{211}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
12 & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
13 & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
14 & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
15 & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{304}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
16 & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{11} \\[1.2mm]
17 & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
18 & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
19 & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
20 & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
21 & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
22 & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
23 & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
24 & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
\hline\hline\end{tabular}\end{center}
\vspace{-1mm}\begin{center}\setlength{\tabcolsep}{4pt}\begin{tabular}{>{\centering\arraybackslash}p{13mm}>{\centering\arraybackslash}p{30mm}>{\centering\arraybackslash}p{30mm}>{\centering\arraybackslash}p{30mm}>{\centering\arraybackslash}p{30mm}}
25 & 0\textsuperscript{d} 57′ 13″ 5\textsuperscript{\textsc{iii}} 0\textsuperscript{\textsc{iv}} & 354° 1′ 35″ 6\textsuperscript{\textsc{iii}} 26\textsuperscript{\textsc{iv}} & 57° 21′ 44″ 0\textsuperscript{\textsc{iii}} & 117° 12′ 5″ 51\textsuperscript{\textsc{iii}} \\
\end{tabular}\end{center}\vspace{2mm}
\noindent\hspace*{6mm}\parbox{\dimexpr\textwidth-12mm}{\setlength{\parindent}{6mm}\indent \textit{The limits of an eclipse of the sun} (\AR{حدود كسوف الشمس}). — If the mean motion of latitude is from 159° 44′ to 191° 16′, from 0° to 20° 16′, and from 348° 44′ to 360°, the sun can be eclipsed; otherwise it cannot.}\par\vspace{1mm}
\noindent\hspace*{6mm}\parbox{\dimexpr\textwidth-12mm}{\setlength{\parindent}{6mm}\indent \textit{The limits of an eclipse of the moon} (\AR{وحدود كسوف القمر}). — If the mean motion of latitude is from 165° 13′ to 194° 47′, from 0° to 14° 47′, and from 345° 13′ to 360°, the moon can be eclipsed; otherwise it cannot.}\par\vspace{1mm}
\end{NTab}
\TabKey{tf-spherical}{Sines, declinations, shadows and ascensions}
\begin{NTab}{55}{186mm}{S}{000}
\begin{center}{\small f. 176,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}
} \\ \hline\hline
\makebox[\Dw][r]{0\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{24\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{0\rlap{″}} & 1\rlap{°} & 179\rlap{°} & 181\rlap{°} & 359\rlap{°} & \makebox[\Dw][r]{11\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{53\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{29\rlap{″}} & 31\rlap{°} & 149\rlap{°} & 211\rlap{°} & 329\rlap{°} \\
\makebox[\Dw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{48}\hspace{2.2mm}\makebox[\Mw][r]{0} & 2 & 178 & 182 & 358 & \makebox[\Dw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{25} & 32 & 148 & 212 & 328 \\
\makebox[\Dw][r]{1}\hspace{2.2mm}\makebox[\Mw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{59} & 3 & 177 & 183 & 357 & \makebox[\Dw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{10} & 33 & 147 & 213 & 327 \\
\makebox[\Dw][r]{1}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{57} & 4 & 176 & 184 & 356 & \makebox[\Dw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{40} & 34 & 146 & 214 & 326 \\
\makebox[\Dw][r]{1}\hspace{2.2mm}\makebox[\Mw][r]{59}\hspace{2.2mm}\makebox[\Mw][r]{54} & 5 & 175 & 185 & 355 & \makebox[\Dw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{59} & 35 & 145 & 215 & 325 \\[1.2mm]
\makebox[\Dw][r]{2}\hspace{2.2mm}\makebox[\Mw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{49} & 6 & 174 & 186 & 354 & \makebox[\Dw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{4} & 36 & 144 & 216 & 324 \\
\makebox[\Dw][r]{2}\hspace{2.2mm}\makebox[\Mw][r]{47}\hspace{2.2mm}\makebox[\Mw][r]{41} & 7 & 173 & 187 & 353 & \makebox[\Dw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{56} & 37 & 143 & 217 & 323 \\
\makebox[\Dw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{31} & 8 & 172 & 188 & 352 & \makebox[\Dw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{35} & 38 & 142 & 218 & 322 \\
\makebox[\Dw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{17} & 9 & 171 & 189 & 351 & \makebox[\Dw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{58} & 39 & 141 & 219 & 321 \\
\makebox[\Dw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{59}\hspace{2.2mm}\makebox[\Mw][r]{1} & 10 & 170 & 190 & 350 & \makebox[\Dw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{54}\hspace{2.2mm}\makebox[\Mw][r]{8} & 40 & 140 & 220 & 320 \\[1.2mm]
\makebox[\Dw][r]{4}\hspace{2.2mm}\makebox[\Mw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{42} & 11 & 169 & 191 & 349 & \makebox[\Dw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{2} & 41 & 139 & 221 & 319 \\
\makebox[\Dw][r]{4}\hspace{2.2mm}\makebox[\Mw][r]{46}\hspace{2.2mm}\makebox[\Mw][r]{17} & 12 & 168 & 192 & 348 & \makebox[\Dw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{31}\hspace{2.2mm}\makebox[\Mw][r]{41} & 42 & 138 & 222 & 318 \\
\makebox[\Dw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{9}\hspace{2.2mm}\makebox[\Mw][r]{49} & 13 & 167 & 193 & 347 & \makebox[\Dw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{3} & 43 & 137 & 223 & 317 \\
\makebox[\Dw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{33}\hspace{2.2mm}\makebox[\Mw][r]{16} & 14 & 166 & 194 & 346 & \makebox[\Dw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{9} & 44 & 136 & 224 & 316 \\
\makebox[\Dw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{56}\hspace{2.2mm}\makebox[\Mw][r]{37} & 15 & 165 & 195 & 345 & \makebox[\Dw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{0} & 45 & 135 & 225 & 315 \\[1.2mm]
\makebox[\Dw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{53} & 16 & 164 & 196 & 344 & \makebox[\Dw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{43}\hspace{2.2mm}\makebox[\Mw][r]{33} & 46 & 134 & 226 & 314 \\
\makebox[\Dw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{43}\hspace{2.2mm}\makebox[\Mw][r]{4} & 17 & 163 & 197 & 343 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{50} & 47 & 133 & 227 & 313 \\
\makebox[\Dw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{7} & 18 & 162 & 198 & 342 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{48} & 48 & 132 & 228 & 312 \\
\makebox[\Dw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{29}\hspace{2.2mm}\makebox[\Mw][r]{3} & 19 & 161 & 199 & 341 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{29} & 49 & 131 & 229 & 311 \\
\makebox[\Dw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{51}\hspace{2.2mm}\makebox[\Mw][r]{53} & 20 & 160 & 200 & 340 & \makebox[\Dw][r]{17}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{51} & 50 & 130 & 230 & 310 \\[1.2mm]
\makebox[\Dw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{14}\hspace{2.2mm}\makebox[\Mw][r]{36} & 21 & 159 & 201 & 339 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{55} & 51 & 129 & 231 & 309 \\
\makebox[\Dw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{37}\hspace{2.2mm}\makebox[\Mw][r]{12} & 22 & 158 & 202 & 338 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{36} & 52 & 128 & 232 & 308 \\
\makebox[\Dw][r]{8}\hspace{2.2mm}\makebox[\Mw][r]{59}\hspace{2.2mm}\makebox[\Mw][r]{37} & 23 & 157 & 203 & 337 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{38}\hspace{2.2mm}\makebox[\Mw][r]{2} & 53 & 127 & 233 & 307 \\
\makebox[\Dw][r]{9}\hspace{2.2mm}\makebox[\Mw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{56} & 24 & 156 & 204 & 336 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{53}\hspace{2.2mm}\makebox[\Mw][r]{7} & 54 & 126 & 234 & 306 \\
\makebox[\Dw][r]{9}\hspace{2.2mm}\makebox[\Mw][r]{44}\hspace{2.2mm}\makebox[\Mw][r]{5} & 25 & 155 & 205 & 335 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{52} & 55 & 125 & 235 & 305 \\[1.2mm]
\makebox[\Dw][r]{10}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{5} & 26 & 154 & 206 & 334 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{16} & 56 & 124 & 236 & 304 \\
\makebox[\Dw][r]{10}\hspace{2.2mm}\makebox[\Mw][r]{27}\hspace{2.2mm}\makebox[\Mw][r]{54} & 27 & 153 & 207 & 333 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{19} & 57 & 123 & 237 & 303 \\
\makebox[\Dw][r]{10}\hspace{2.2mm}\makebox[\Mw][r]{49}\hspace{2.2mm}\makebox[\Mw][r]{34} & 28 & 152 & 208 & 332 & \makebox[\Dw][r]{19}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{1} & 58 & 122 & 238 & 302 \\
\makebox[\Dw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{3} & 29 & 151 & 209 & 331 & \makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{21} & 59 & 121 & 239 & 301 \\
\makebox[\Dw][r]{11}\hspace{2.2mm}\makebox[\Mw][r]{32}\hspace{2.2mm}\makebox[\Mw][r]{22} & 30 & 150 & 210 & 330 & \makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{20} & 60 & 120 & 240 & 300 \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{58}{186mm}{S}{000}
\begin{center}{\small f. 178,r.}\end{center}\vspace{-3mm}
\noindent\begin{minipage}[t]{0.52\textwidth}\vspace{0pt}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}|>{\centering\arraybackslash}p{9mm}||}\hline
\multicolumn{5}{||c||}{\parbox{75mm}{\centering\vspace{1mm}{\large \AR{تمام جداول ميل الشمس ونطاق البروج}}\\\textbf{End of the tables of the declination of the sun}\\\textbf{and of the [arcs] of the zodiac.}\vspace{1mm}}} \\ \hline
\multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}Declination.\par\vspace{0.7mm}}}} & \multicolumn{4}{c||}{\parbox[c]{42mm}{\centering\scriptsize\vspace*{0.7mm}The fourfold numbers of the zodiac.\par\vspace{0.7mm}}} \\ \cline{2-5}
 & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{جوزاء}\\Gemini.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سرطان}\\Cancer.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{قوس}\\Sagittarius.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{جدي}\\Capricorn.\end{tabular}} \\ \hline\hline
\makebox[\Dw][r]{20\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{28\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{57\rlap{″}} & 61\rlap{°} & 119\rlap{°} & 241\rlap{°} & 299\rlap{°} \\
\makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{41}\hspace{2.2mm}\makebox[\Mw][r]{11} & 62 & 118 & 242 & 298 \\
\makebox[\Dw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{53}\hspace{2.2mm}\makebox[\Mw][r]{2} & 63 & 117 & 243 & 297 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{4}\hspace{2.2mm}\makebox[\Mw][r]{30} & 64 & 116 & 244 & 296 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{36} & 65 & 115 & 245 & 295 \\[1.2mm]
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{17} & 66 & 114 & 246 & 294 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{34} & 67 & 113 & 247 & 293 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{46}\hspace{2.2mm}\makebox[\Mw][r]{28} & 68 & 112 & 248 & 292 \\
\makebox[\Dw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{56} & 69 & 111 & 249 & 291 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{5}\hspace{2.2mm}\makebox[\Mw][r]{0} & 70 & 110 & 250 & 290 \\[1.2mm]
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{13}\hspace{2.2mm}\makebox[\Mw][r]{39} & 71 & 109 & 251 & 289 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{21}\hspace{2.2mm}\makebox[\Mw][r]{52} & 72 & 108 & 252 & 288 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{29}\hspace{2.2mm}\makebox[\Mw][r]{42} & 73 & 107 & 253 & 287 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{37}\hspace{2.2mm}\makebox[\Mw][r]{5} & 74 & 106 & 254 & 286 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{44}\hspace{2.2mm}\makebox[\Mw][r]{2} & 75 & 105 & 255 & 285 \\[1.2mm]
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{33} & 76 & 104 & 256 & 284 \\
\makebox[\Dw][r]{22}\hspace{2.2mm}\makebox[\Mw][r]{56}\hspace{2.2mm}\makebox[\Mw][r]{38} & 77 & 103 & 257 & 283 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{2}\hspace{2.2mm}\makebox[\Mw][r]{16} & 78 & 102 & 258 & 282 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{7}\hspace{2.2mm}\makebox[\Mw][r]{29} & 79 & 101 & 259 & 281 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{12}\hspace{2.2mm}\makebox[\Mw][r]{15} & 80 & 100 & 260 & 280 \\[1.2mm]
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{16}\hspace{2.2mm}\makebox[\Mw][r]{34} & 81 & 99 & 261 & 279 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{24} & 82 & 98 & 262 & 278 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{50} & 83 & 97 & 263 & 277 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{48} & 84 & 96 & 264 & 276 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{29}\hspace{2.2mm}\makebox[\Mw][r]{18} & 85 & 95 & 265 & 275 \\[1.2mm]
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{31}\hspace{2.2mm}\makebox[\Mw][r]{21} & 86 & 94 & 266 & 274 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{32}\hspace{2.2mm}\makebox[\Mw][r]{56} & 87 & 93 & 267 & 273 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{5} & 88 & 92 & 268 & 272 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{46} & 89 & 91 & 269 & 271 \\
\makebox[\Dw][r]{23}\hspace{2.2mm}\makebox[\Mw][r]{35}\hspace{2.2mm}\makebox[\Mw][r]{0} & 90 & 90 & 270 & 270 \\
\hline\end{tabular}\end{minipage}\hfill\begin{minipage}[t]{0.46\textwidth}\vspace{0pt}\begin{center}{\large\AR{مراتب الميل في الصعود والهبوط وشكلها}}\\\textbf{The orders of the declination in ascent}\\\textbf{and descent, and their figure.}\end{center}\vspace{-2mm}
\begin{center}\begin{tikzpicture}[x=1mm,y=1mm,font=\itshape\scriptsize]
\draw (0,0) circle (34.0);
\draw (-34.0,0)--(0,34.0)--(34.0,0)--(0,-34.0)--cycle;
\draw (-25.515,0)--(0,25.515)--(25.515,0)--(0,-25.515)--cycle;
\draw (-29.143,4.857)--(-21.870,3.645);
\draw (-24.286,9.714)--(-18.225,7.290);
\draw (-19.429,14.571)--(-14.580,10.935);
\draw (-14.571,19.429)--(-10.935,14.580);
\draw (-9.714,24.286)--(-7.290,18.225);
\draw (-4.857,29.143)--(-3.645,21.870);
\draw (4.857,29.143)--(3.645,21.870);
\draw (9.714,24.286)--(7.290,18.225);
\draw (14.571,19.429)--(10.935,14.580);
\draw (19.429,14.571)--(14.580,10.935);
\draw (24.286,9.714)--(18.225,7.290);
\draw (29.143,4.857)--(21.870,3.645);
\draw (29.143,-4.857)--(21.870,-3.645);
\draw (24.286,-9.714)--(18.225,-7.290);
\draw (19.429,-14.571)--(14.580,-10.935);
\draw (14.571,-19.429)--(10.935,-14.580);
\draw (9.714,-24.286)--(7.290,-18.225);
\draw (4.857,-29.143)--(3.645,-21.870);
\draw (-4.857,-29.143)--(-3.645,-21.870);
\draw (-9.714,-24.286)--(-7.290,-18.225);
\draw (-14.571,-19.429)--(-10.935,-14.580);
\draw (-19.429,-14.571)--(-14.580,-10.935);
\draw (-24.286,-9.714)--(-18.225,-7.290);
\draw (-29.143,-4.857)--(-21.870,-3.645);
\node[align=center] at (0,39.0) {\AR{الجنوب}\\South};
\node[align=center] at (0,-39.0) {North\\\AR{الشمال}};
\node[rotate=90,align=center] at (-39.0,0) {\AR{المشرق}\\East};
\node[rotate=-90,align=center] at (38.0,0) {[West]};
\node[rotate=90,align=center] at (0.00,11.48) {Capricorn\\\AR{الجدي}};
\node[rotate=0,align=center] at (-12.76,0.00) {Libra\\\AR{الميزان}};
\node[rotate=0,align=center] at (12.76,0.00) {Aries\\\AR{الحمل}};
\node[rotate=90,align=center] at (0.00,-11.48) {Cancer\\\AR{السرطان}};
\node[rotate=45,align=center,font=\itshape\tiny] at (-20.73,20.73) {Orders of the\\southern descent\\\AR{مراتب هبوط الجنوب}};
\node[rotate=-45,align=center,font=\itshape\tiny] at (20.73,20.73) {Orders of the\\southern ascent\\\AR{مراتب صعود الجنوب}};
\node[rotate=135,align=center,font=\itshape\tiny] at (-20.73,-20.73) {Orders of the\\northern descent\\\AR{مراتب هبوط الشمال}};
\node[rotate=225,align=center,font=\itshape\tiny] at (20.73,-20.73) {Orders of the\\northern ascent\\\AR{مراتب صعود الشمال}};
\node[rotate=45,font=\itshape\footnotesize] at (-23.38,6.38) {15°};
\node[rotate=45,font=\itshape\footnotesize] at (-19.13,10.63) {30°};
\node[rotate=45,font=\itshape\footnotesize] at (-14.88,14.88) {45°};
\node[rotate=45,font=\itshape\footnotesize] at (-10.63,19.13) {60°};
\node[rotate=45,font=\itshape\footnotesize] at (-6.38,23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (6.38,23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (10.63,19.13) {60°};
\node[rotate=-45,font=\itshape\footnotesize] at (14.88,14.88) {45°};
\node[rotate=-45,font=\itshape\footnotesize] at (19.13,10.63) {30°};
\node[rotate=-45,font=\itshape\footnotesize] at (23.38,6.38) {15°};
\node[rotate=45,font=\itshape\footnotesize] at (23.38,-6.38) {15°};
\node[rotate=45,font=\itshape\footnotesize] at (19.13,-10.63) {30°};
\node[rotate=45,font=\itshape\footnotesize] at (14.88,-14.88) {45°};
\node[rotate=45,font=\itshape\footnotesize] at (10.63,-19.13) {60°};
\node[rotate=45,font=\itshape\footnotesize] at (6.38,-23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (-6.38,-23.38) {75°};
\node[rotate=-45,font=\itshape\footnotesize] at (-10.63,-19.13) {60°};
\node[rotate=-45,font=\itshape\footnotesize] at (-14.88,-14.88) {45°};
\node[rotate=-45,font=\itshape\footnotesize] at (-19.13,-10.63) {30°};
\node[rotate=-45,font=\itshape\footnotesize] at (-23.38,-6.38) {15°};
\node[rotate=0,font=\itshape\footnotesize] at (-27.67,0.00) {0°};
\node[rotate=0,font=\itshape\footnotesize] at (0.00,27.67) {90°};
\node[rotate=0,font=\itshape\footnotesize] at (27.67,0.00) {0°};
\node[rotate=0,font=\itshape\footnotesize] at (0.00,-27.67) {90°};
\end{tikzpicture}\end{center}\vspace{2mm}
\begin{center}\setlength{\tabcolsep}{4pt}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{24mm}||}\hline\hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عشرات العدد}\\Tens of\\the numbers.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مطالع العشرات في}\\\AR{الفلك المستقيم}\\Ascensions\\of the tens\\in the right sphere.\par\vspace{0.7mm}} & \parbox[c]{24mm}{\centering\scriptsize\vspace*{0.7mm}\AR{واوتار المطالع المنصفة}\\Sines of\\the ascensions.\par\vspace{0.7mm}} \\ \hline\hline
10\rlap{°} & \makebox[\Dw][r]{9\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{10\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{46\rlap{″}} & \bfseries \makebox[\Dw][r]{9\rlap{°}}\hspace{2.2mm}\makebox[\Mw][r]{34\rlap{′}}\hspace{2.2mm}\makebox[\Mw][r]{17\rlap{″}} \\
20 & \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{26}\hspace{2.2mm}\makebox[\Mw][r]{51} & \bfseries \makebox[\Dw][r]{18}\hspace{2.2mm}\makebox[\Mw][r]{57}\hspace{2.2mm}\makebox[\Mw][r]{10} \\
30 & \makebox[\Dw][r]{27}\hspace{2.2mm}\makebox[\Mw][r]{53}\hspace{2.2mm}\makebox[\Mw][r]{4} & \bfseries \makebox[\Dw][r]{28}\hspace{2.2mm}\makebox[\Mw][r]{3}\hspace{2.2mm}\makebox[\Mw][r]{41} \\
40 & \makebox[\Dw][r]{37}\hspace{2.2mm}\makebox[\Mw][r]{33}\hspace{2.2mm}\makebox[\Mw][r]{40} & \bfseries \makebox[\Dw][r]{36}\hspace{2.2mm}\makebox[\Mw][r]{34}\hspace{2.2mm}\makebox[\Mw][r]{36} \\
50 & \makebox[\Dw][r]{47}\hspace{2.2mm}\makebox[\Mw][r]{31}\hspace{2.2mm}\makebox[\Mw][r]{25} & \bfseries \makebox[\Dw][r]{44}\hspace{2.2mm}\makebox[\Mw][r]{15}\hspace{2.2mm}\makebox[\Mw][r]{12} \\
60 & \makebox[\Dw][r]{57}\hspace{2.2mm}\makebox[\Mw][r]{47}\hspace{2.2mm}\makebox[\Mw][r]{26} & \bfseries \makebox[\Dw][r]{50}\hspace{2.2mm}\makebox[\Mw][r]{45}\hspace{2.2mm}\makebox[\Mw][r]{56} \\
70 & \makebox[\Dw][r]{68}\hspace{2.2mm}\makebox[\Mw][r]{20}\hspace{2.2mm}\makebox[\Mw][r]{24} & \bfseries \makebox[\Dw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{45}\hspace{2.2mm}\makebox[\Mw][r]{50} \\
80 & \makebox[\Dw][r]{79}\hspace{2.2mm}\makebox[\Mw][r]{6}\hspace{2.2mm}\makebox[\Mw][r]{35} & \bfseries \makebox[\Dw][r]{58}\hspace{2.2mm}\makebox[\Mw][r]{55}\hspace{2.2mm}\makebox[\Mw][r]{12} \\
90 & \makebox[\Dw][r]{90}\hspace{2.2mm}\makebox[\Mw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{0} & \bfseries \makebox[\Dw][r]{60}\hspace{2.2mm}\makebox[\Mw][r]{0}\hspace{2.2mm}\makebox[\Mw][r]{0} \\
\hline\hline\end{tabular}\end{center}\end{minipage}
\end{NTab}
\begin{NTab}{59}{186mm}{S}{000}
\begin{center}{\small f. 178,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||}\hline
\multicolumn{6}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{جدول لمعرفة نصف زيادة النهار الاطول من قبل ارتفاع القطب في كل بلد ومعرفة ارتفاع القطب}\\\AR{من قبل زيادة النهار الاطول ان شاء اللّٰه}}\\\textbf{Table by which are known half the excess of the longest day in any}\\\textbf{place of the earth from the altitude of the pole, and the altitude of the pole from the excess of the long-}\\\textbf{est day, God willing.}\vspace{1mm}}} \\ \hline
\parbox[c]{22mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ارتفاع القطب}\\Altitude of the pole.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{نصف زيادة النهار}\\\AR{الاطول}\\Half the excess of\\the longest day.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ارتفاع القطب}\\Altitude of the pole.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{نصف زيادة النهار}\\\AR{الاطول}\\Half the excess of\\the longest day.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ارتفاع القطب}\\Altitude of the pole.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{نصف زيادة النهار}\\\AR{الاطول}\\Half the excess of\\the longest day.\par\vspace{0.7mm}} \\ \hline\hline
\makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{13\rlap{′}} & \makebox[\Dw][r]{20\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{9\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{23\rlap{′}} & \makebox[\Dw][r]{40\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{21\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{53\rlap{′}} \\
\makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
\makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
\makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
\makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{2} \\
\makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
\makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
\makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{24} \\
\makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
\makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
\makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
\makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
\makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{55} \\
\makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
\makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{32} \\
\makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{6} \\
\makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{22} \\[1.2mm]
\makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
\makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
\makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{57} \\
\makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
\makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{24} \\
\makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
\makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{53} \\
\makebox[\Dw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{34} \\[1.2mm]
\makebox[\Dw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{26} \\
\makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
\makebox[\Dw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
\makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{14} \\
\makebox[\Dw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{15} \\[1.2mm]
\makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{19} \\
\makebox[\Dw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
\makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
\makebox[\Dw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
\makebox[\Dw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{60}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{7} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{60}{186mm}{S}{000}
\begin{center}{\small f. 179,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||>{\centering\arraybackslash}p{22mm}|>{\centering\arraybackslash}p{30mm}||}\hline
\multicolumn{6}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{جدول لمعرفة الظل من قبل الارتفاع بالمقدار الذي تكون به اجزاء المقياس يب جزءً ومعرفة الارتفاع}\\\AR{من قبل هذا الظل المبسوط وبهذه الجداول وعرف احدهما من قبل الآخر}}\\\textbf{Table by which the shadow is known from the altitude, on the reckoning by which the gno-}\\\textbf{mon is divided into 12 parts, and the altitude from this horizontal shadow.}\\\textbf{In these tables each is found from the other.}\vspace{1mm}}} \\ \hline
\parbox[c]{22mm}{\centering\scriptsize\vspace*{0.7mm}\AR{قوس الارتفاع}\\Arc of\\the altitude.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{اصابع الظل}\\Digits of the shadow.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize\vspace*{0.7mm}\AR{قوس الارتفاع}\\Arc of\\the altitude.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{اصابع الظل}\\Digits of the shadow.\par\vspace{0.7mm}} & \parbox[c]{22mm}{\centering\scriptsize\vspace*{0.7mm}\AR{قوس الارتفاع}\\Arc of\\the altitude.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{اصابع الظل}\\Digits of the shadow.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{687\rlap{\textsuperscript{\,dig.}}}\hspace{7mm}\makebox[\Mw][r]{29\rlap{′}} & 31 & \makebox[\Dw][r]{19\rlap{\textsuperscript{\,dig.}}}\hspace{7mm}\makebox[\Mw][r]{58\rlap{′}} & 61 & \makebox[\Dw][r]{6\rlap{\textsuperscript{\,dig.}}}\hspace{7mm}\makebox[\Mw][r]{39\rlap{′}} \\
2 & \makebox[\Dw][r]{343}\hspace{7mm}\makebox[\Mw][r]{38} & 32 & \makebox[\Dw][r]{19}\hspace{7mm}\makebox[\Mw][r]{12} & 62 & \makebox[\Dw][r]{6}\hspace{7mm}\makebox[\Mw][r]{23} \\
3 & \makebox[\Dw][r]{228}\hspace{7mm}\makebox[\Mw][r]{58} & 33 & \makebox[\Dw][r]{18}\hspace{7mm}\makebox[\Mw][r]{29} & 63 & \makebox[\Dw][r]{6}\hspace{7mm}\makebox[\Mw][r]{7} \\
4 & \makebox[\Dw][r]{171}\hspace{7mm}\makebox[\Mw][r]{36} & 34 & \makebox[\Dw][r]{17}\hspace{7mm}\makebox[\Mw][r]{47} & 64 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{51} \\
5 & \makebox[\Dw][r]{137}\hspace{7mm}\makebox[\Mw][r]{10} & 35 & \makebox[\Dw][r]{17}\hspace{7mm}\makebox[\Mw][r]{8} & 65 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{36} \\[1.2mm]
6 & \makebox[\Dw][r]{114}\hspace{7mm}\makebox[\Mw][r]{10} & 36 & \makebox[\Dw][r]{16}\hspace{7mm}\makebox[\Mw][r]{31} & 66 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{21} \\
7 & \makebox[\Dw][r]{97}\hspace{7mm}\makebox[\Mw][r]{44} & 37 & \makebox[\Dw][r]{15}\hspace{7mm}\makebox[\Mw][r]{55} & 67 & \makebox[\Dw][r]{5}\hspace{7mm}\makebox[\Mw][r]{6} \\
8 & \makebox[\Dw][r]{85}\hspace{7mm}\makebox[\Mw][r]{23} & 38 & \makebox[\Dw][r]{15}\hspace{7mm}\makebox[\Mw][r]{21} & 68 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{51} \\
9 & \makebox[\Dw][r]{75}\hspace{7mm}\makebox[\Mw][r]{46} & 39 & \makebox[\Dw][r]{14}\hspace{7mm}\makebox[\Mw][r]{49} & 69 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{36} \\
10 & \makebox[\Dw][r]{68}\hspace{7mm}\makebox[\Mw][r]{3} & 40 & \makebox[\Dw][r]{14}\hspace{7mm}\makebox[\Mw][r]{18} & 70 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{22} \\[1.2mm]
11 & \makebox[\Dw][r]{61}\hspace{7mm}\makebox[\Mw][r]{44} & 41 & \makebox[\Dw][r]{13}\hspace{7mm}\makebox[\Mw][r]{48} & 71 & \makebox[\Dw][r]{4}\hspace{7mm}\makebox[\Mw][r]{8} \\
12 & \makebox[\Dw][r]{56}\hspace{7mm}\makebox[\Mw][r]{27} & 42 & \makebox[\Dw][r]{13}\hspace{7mm}\makebox[\Mw][r]{20} & 72 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{54} \\
13 & \makebox[\Dw][r]{51}\hspace{7mm}\makebox[\Mw][r]{59} & 43 & \makebox[\Dw][r]{12}\hspace{7mm}\makebox[\Mw][r]{52} & 73 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{40} \\
14 & \makebox[\Dw][r]{48}\hspace{7mm}\makebox[\Mw][r]{8} & 44 & \makebox[\Dw][r]{12}\hspace{7mm}\makebox[\Mw][r]{26} & 74 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{26} \\
15 & \makebox[\Dw][r]{44}\hspace{7mm}\makebox[\Mw][r]{47} & 45 & \makebox[\Dw][r]{12}\hspace{7mm}\makebox[\Mw][r]{0} & 75 & \makebox[\Dw][r]{3}\hspace{7mm}\makebox[\Mw][r]{13} \\[1.2mm]
16 & \makebox[\Dw][r]{41}\hspace{7mm}\makebox[\Mw][r]{51} & 46 & \makebox[\Dw][r]{11}\hspace{7mm}\makebox[\Mw][r]{35} & 76 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{59} \\
17 & \makebox[\Dw][r]{39}\hspace{7mm}\makebox[\Mw][r]{15} & 47 & \makebox[\Dw][r]{11}\hspace{7mm}\makebox[\Mw][r]{11} & 77 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{46} \\
18 & \makebox[\Dw][r]{36}\hspace{7mm}\makebox[\Mw][r]{56} & 48 & \makebox[\Dw][r]{10}\hspace{7mm}\makebox[\Mw][r]{48} & 78 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{32} \\
19 & \makebox[\Dw][r]{34}\hspace{7mm}\makebox[\Mw][r]{51} & 49 & \makebox[\Dw][r]{10}\hspace{7mm}\makebox[\Mw][r]{26} & 79 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{19} \\
20 & \makebox[\Dw][r]{32}\hspace{7mm}\makebox[\Mw][r]{58} & 50 & \makebox[\Dw][r]{10}\hspace{7mm}\makebox[\Mw][r]{4} & 80 & \makebox[\Dw][r]{2}\hspace{7mm}\makebox[\Mw][r]{6} \\[1.2mm]
21 & \makebox[\Dw][r]{31}\hspace{7mm}\makebox[\Mw][r]{16} & 51 & \makebox[\Dw][r]{9}\hspace{7mm}\makebox[\Mw][r]{43} & 81 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{54} \\
22 & \makebox[\Dw][r]{29}\hspace{7mm}\makebox[\Mw][r]{42} & 52 & \makebox[\Dw][r]{9}\hspace{7mm}\makebox[\Mw][r]{22} & 82 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{41} \\
23 & \makebox[\Dw][r]{28}\hspace{7mm}\makebox[\Mw][r]{16} & 53 & \makebox[\Dw][r]{9}\hspace{7mm}\makebox[\Mw][r]{3} & 83 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{28} \\
24 & \makebox[\Dw][r]{26}\hspace{7mm}\makebox[\Mw][r]{57} & 54 & \makebox[\Dw][r]{8}\hspace{7mm}\makebox[\Mw][r]{43} & 84 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{15} \\
25 & \makebox[\Dw][r]{25}\hspace{7mm}\makebox[\Mw][r]{44} & 55 & \makebox[\Dw][r]{8}\hspace{7mm}\makebox[\Mw][r]{24} & 85 & \makebox[\Dw][r]{1}\hspace{7mm}\makebox[\Mw][r]{2} \\[1.2mm]
26 & \makebox[\Dw][r]{24}\hspace{7mm}\makebox[\Mw][r]{36} & 56 & \makebox[\Dw][r]{8}\hspace{7mm}\makebox[\Mw][r]{6} & 86 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{50} \\
27 & \makebox[\Dw][r]{23}\hspace{7mm}\makebox[\Mw][r]{33} & 57 & \makebox[\Dw][r]{7}\hspace{7mm}\makebox[\Mw][r]{48} & 87 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{37} \\
28 & \makebox[\Dw][r]{22}\hspace{7mm}\makebox[\Mw][r]{34} & 58 & \makebox[\Dw][r]{7}\hspace{7mm}\makebox[\Mw][r]{30} & 88 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{25} \\
29 & \makebox[\Dw][r]{21}\hspace{7mm}\makebox[\Mw][r]{40} & 59 & \makebox[\Dw][r]{7}\hspace{7mm}\makebox[\Mw][r]{13} & 89 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{12} \\
30 & \makebox[\Dw][r]{20}\hspace{7mm}\makebox[\Mw][r]{47} & 60 & \makebox[\Dw][r]{6}\hspace{7mm}\makebox[\Mw][r]{56} & 90 & \makebox[\Dw][r]{0}\hspace{7mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{61}{186mm}{S}{000}
\begin{center}{\small f. 179,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{ابتداء جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{Beginning of the tables of the ascensions of the signs in the right sphere and of the equation of the}\\\textbf{days with their nights.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{العدد المشترك}\\Numbers\\common [to all].\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الجدي}\\\AR{درج المطالع}\\Capricorn.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}\AR{تعديل الايام بلياليها}\\Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الدلو}\\\AR{درج المطالع}\\Aquarius.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الحوت}\\\AR{درج المطالع}\\Pisces.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{1\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{41\rlap{′}} & \makebox[\Dw][r]{33\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{63\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{12\rlap{′}} \\
2 & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{34}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{15} \\
3 & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{17} \\
4 & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{36}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{65}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{20} \\
5 & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{66}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{22} \\[1.2mm]
6 & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{67}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{25} \\
7 & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{39}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{68}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{28} \\
8 & \makebox[\Dw][r]{8}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{32} \\
9 & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{41}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{70}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{35} \\
10 & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{38} \\[1.2mm]
11 & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{72}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{42} \\
12 & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{44}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{45} \\
13 & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{74}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{49} \\
14 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{46}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{54} \\
15 & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{47}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{76}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{58} \\[1.2mm]
16 & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{48}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{77}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{3} \\
17 & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{7} \\
18 & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{12} \\
19 & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{79}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{16} \\
20 & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{21} \\[1.2mm]
21 & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{53}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{81}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{25} \\
22 & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{54}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{30} \\
23 & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{83}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{34} \\
24 & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{56}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{84}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{39} \\
25 & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{85}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{44} \\[1.2mm]
26 & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{58}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{86}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{49} \\
27 & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{87}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{54} \\
28 & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{88}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{0} \\
29 & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{5} \\
30 & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{62}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{90}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{10} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{62}{186mm}{S}{000}
\begin{center}{\small f. 180,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{From the tables of the ascensions of the signs in the right sphere and of the equation of the}\\\textbf{days with their nights.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Numbers\\common [to all].\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الحمل}\\\AR{درج المطالع}\\Aries.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الثور}\\\AR{درج المطالع}\\Taurus.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الجوزاء}\\\AR{درج المطالع}\\Gemini.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{90\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{55\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{118\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{41\rlap{′}} & \makebox[\Dw][r]{148\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{33\rlap{′}} \\
2 & \makebox[\Dw][r]{91}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{119}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{149}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\
3 & \makebox[\Dw][r]{92}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{150}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\
4 & \makebox[\Dw][r]{93}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{121}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{151}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\
5 & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{122}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{153}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} \\[1.2mm]
6 & \makebox[\Dw][r]{95}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{123}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} \\
7 & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{124}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{29} \\
8 & \makebox[\Dw][r]{97}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{26} \\
9 & \makebox[\Dw][r]{98}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{126}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{157}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{23} \\
10 & \makebox[\Dw][r]{99}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{20} \\[1.2mm]
11 & \makebox[\Dw][r]{100}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{128}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{159}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{17} \\
12 & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{129}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{160}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{15} \\
13 & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{161}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{12} \\
14 & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{131}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{162}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{10} \\
15 & \makebox[\Dw][r]{103}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{163}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{8} \\[1.2mm]
16 & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{133}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{164}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{5} \\
17 & \makebox[\Dw][r]{105}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{134}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{165}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{0} \\
18 & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{135}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{58} \\
19 & \makebox[\Dw][r]{107}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{56} \\
20 & \makebox[\Dw][r]{108}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{137}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{53} \\[1.2mm]
21 & \makebox[\Dw][r]{109}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{138}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{170}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{49} \\
22 & \makebox[\Dw][r]{110}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{139}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{171}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{46} \\
23 & \makebox[\Dw][r]{111}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{140}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{172}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{43} \\
24 & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{141}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{173}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{40} \\
25 & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{142}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{174}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{36} \\[1.2mm]
26 & \makebox[\Dw][r]{114}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{175}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{33} \\
27 & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{144}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{176}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{30} \\
28 & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{145}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{177}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{27} \\
29 & \makebox[\Dw][r]{116}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{178}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{24} \\
30 & \makebox[\Dw][r]{117}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{20} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{63}{186mm}{S}{000}
\begin{center}{\small f. 180,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{From the tables of the ascensions of the signs in the right sphere, and of the equation of the}\\\textbf{days with their nights.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Numbers\\common [to all].\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{السرطان}\\\AR{درج المطالع}\\Cancer.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الاسد}\\\AR{درج المطالع}\\Leo.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{السنبلة}\\\AR{درج المطالع}\\Virgo.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{181\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{17\rlap{′}} & \makebox[\Dw][r]{213\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{243\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{48\rlap{′}} \\
2 & \makebox[\Dw][r]{182}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{214}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{51} \\
3 & \makebox[\Dw][r]{183}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{54} \\
4 & \makebox[\Dw][r]{184}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{245}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{57} \\
5 & \makebox[\Dw][r]{185}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{217}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{1} \\[1.2mm]
6 & \makebox[\Dw][r]{186}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{218}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{6} \\
7 & \makebox[\Dw][r]{187}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{219}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{248}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{11} \\
8 & \makebox[\Dw][r]{188}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{220}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{249}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{16} \\
9 & \makebox[\Dw][r]{189}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{221}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{250}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{21} \\
10 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{222}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{251}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{26} \\[1.2mm]
11 & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{252}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{31} \\
12 & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{224}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{36} \\
13 & \makebox[\Dw][r]{194}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{225}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{254}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{41} \\
14 & \makebox[\Dw][r]{195}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{226}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{46} \\
15 & \makebox[\Dw][r]{196}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{256}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{51} \\[1.2mm]
16 & \makebox[\Dw][r]{197}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{228}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{56} \\
17 & \makebox[\Dw][r]{198}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{1} \\
18 & \makebox[\Dw][r]{199}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{230}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{6} \\
19 & \makebox[\Dw][r]{200}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{231}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{259}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{11} \\
20 & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{232}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{260}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{16} \\[1.2mm]
21 & \makebox[\Dw][r]{202}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{261}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{21} \\
22 & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{262}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{26} \\
23 & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{235}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{263}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{31} \\
24 & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{236}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{264}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{36} \\
25 & \makebox[\Dw][r]{206}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{237}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{41} \\[1.2mm]
26 & \makebox[\Dw][r]{208}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{238}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{266}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{45} \\
27 & \makebox[\Dw][r]{209}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{50} \\
28 & \makebox[\Dw][r]{210}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{240}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{268}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{55} \\
29 & \makebox[\Dw][r]{211}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{269}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{59} \\
30 & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{242}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{4} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{64}{186mm}{S}{000}
\begin{center}{\small f. 181,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج في الفلك المستقيم وتعديل الايام بلياليها}}\\\textbf{End of the tables of the ascensions of the signs in the right sphere, and of the equation of the}\\\textbf{days with their nights.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Numbers\\common [to all].\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الميزان}\\\AR{درج المطالع}\\Libra.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{العقرب}\\\AR{درج المطالع}\\Scorpio.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{القوس}\\\AR{درج المطالع}\\Sagittarius.\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the days with\\their nights.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{270\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{55\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{9\rlap{′}} & \makebox[\Dw][r]{298\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{49\rlap{′}} & \makebox[\Dw][r]{328\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{50\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{59\rlap{′}} \\
2 & \makebox[\Dw][r]{271}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{55} \\
3 & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{50} \\
4 & \makebox[\Dw][r]{273}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{301}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{43} \\
5 & \makebox[\Dw][r]{274}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{38} \\[1.2mm]
6 & \makebox[\Dw][r]{275}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{303}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{32} \\
7 & \makebox[\Dw][r]{276}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{304}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{27} \\
8 & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{22} \\
9 & \makebox[\Dw][r]{278}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{306}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{17} \\
10 & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{12} \\[1.2mm]
11 & \makebox[\Dw][r]{280}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{6} \\
12 & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{59} \\
13 & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{341}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{53} \\
14 & \makebox[\Dw][r]{282}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{311}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{46} \\
15 & \makebox[\Dw][r]{283}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{312}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{39} \\[1.2mm]
16 & \makebox[\Dw][r]{284}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{313}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{32} \\
17 & \makebox[\Dw][r]{285}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{25} \\
18 & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{315}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{18} \\
19 & \makebox[\Dw][r]{287}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{348}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{11} \\
20 & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{4} \\[1.2mm]
21 & \makebox[\Dw][r]{289}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{318}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{57} \\
22 & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{351}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{49} \\
23 & \makebox[\Dw][r]{291}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{320}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{42} \\
24 & \makebox[\Dw][r]{292}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{321}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{34} \\
25 & \makebox[\Dw][r]{293}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{27} \\[1.2mm]
26 & \makebox[\Dw][r]{294}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{323}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{19} \\
27 & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{356}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{12} \\
28 & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{325}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{357}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{4} \\
29 & \makebox[\Dw][r]{296}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{358}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{56} \\
30 & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{49} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{65}{186mm}{S}{000}
\begin{center}{\small f. 181,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||c|c|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}|>{\centering\arraybackslash}p{24.70mm}||}\hline
\multicolumn{8}{||c||}{\parbox{175mm}{\centering\vspace{1mm}{\large \AR{جدول مطالع البروج في الاقاليم بتفاضل ربع ساعة وعشرة اجزاء في العدد}}\\\textbf{Tables of the ascensions of the signs, by tens of degrees, in the climes set out at intervals}\\\textbf{of a quarter of an hour.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{اسماء البروج}\\Names of the signs.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد الاجزاء}\\Tens of degrees.\end{tabular}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}Clime I,\\lat. 16° 39′.\\Hours 13\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\\AR{المطالع}\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}Lat. 20° 28′.\\Hours 13\textsuperscript{h} 15\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}Clime II,\\lat. 24° 5′.\\Hours 13\textsuperscript{h} 30\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}Lat. 27° 28′.\\Hours 13\textsuperscript{h} 45\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}Clime III,\\lat. 30° 40′.\\Hours 14\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascensions.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}Lat. 33° 37′.\\Hours 14\textsuperscript{h} 15\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascensions.\par\vspace{0.7mm}} \\ \hline\hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aries.}} & 10 & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{59\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{42\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{24\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{6\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{49\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{32\rlap{′}} \\
 & 20 & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{11} \\
 & 30 & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{5} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Taurus.}} & 40 & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{22} \\
 & 50 & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{39}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{36}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{10} \\
 & 60 & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{48}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{46}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{35} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Gemini.}} & 70 & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{56}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{54}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{42} \\
 & 80 & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{68}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{66}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{62}\hspace{2mm}\makebox[\Mw][r]{34} \\
 & 90 & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{76}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{7} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Cancer.}} & 100 & \makebox[\Dw][r]{93}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{91}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{88}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{86}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{84}\hspace{2mm}\makebox[\Mw][r]{19} \\
 & 110 & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{99}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{97}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{0} \\
 & 120 & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{114}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{111}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{109}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{108}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Leo.}} & 130 & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{124}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{122}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{121}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 140 & \makebox[\Dw][r]{137}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{135}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{134}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{133}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{15} \\
 & 150 & \makebox[\Dw][r]{148}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{145}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{144}\hspace{2mm}\makebox[\Mw][r]{19} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Virgo.}} & 160 & \makebox[\Dw][r]{159}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{157}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{17} \\
 & 170 & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{10} \\
 & 180 & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Libra.}} & 190 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{50} \\
 & 200 & \makebox[\Dw][r]{200}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{202}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{43} \\
 & 210 & \makebox[\Dw][r]{211}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{213}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{213}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{214}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{41} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Scorpio.}} & 220 & \makebox[\Dw][r]{222}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{224}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{225}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{226}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{45} \\
 & 230 & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{235}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{237}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{238}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 240 & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{245}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{248}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{250}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{252}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Sagittarius.}} & 250 & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{260}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{264}\hspace{2mm}\makebox[\Mw][r]{0} \\
 & 260 & \makebox[\Dw][r]{266}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{268}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{273}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{275}\hspace{2mm}\makebox[\Mw][r]{41} \\
 & 270 & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{283}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{285}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{52} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Capricorn.}} & 280 & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{291}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{293}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{27} \\
 & 290 & \makebox[\Dw][r]{298}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{303}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{18} \\
 & 300 & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{311}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{313}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{25} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aquarius.}} & 310 & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{320}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{323}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{50} \\
 & 320 & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{38} \\
 & 330 & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{55} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Pisces.}} & 340 & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{49} \\
 & 350 & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{28} \\
 & 360 & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{66}{186mm}{S}{000}
\begin{center}{\small f. 182,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||c|c|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}|>{\centering\arraybackslash}p{21.56mm}||}\hline
\multicolumn{9}{||c||}{\parbox{175mm}{\centering\vspace{1mm}{\large \AR{جدول مطالع البروج في الاقاليم بتفاضل ربع ساعة وعشرة اجزاء في العدد}}\\\textbf{Tables of the ascensions of the signs, by tens of degrees, in the climes set out at intervals}\\\textbf{of a quarter of an hour.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Names of the signs.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Tens of degrees.\end{tabular}} & \parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Clime IV,\\lat. 36° 22′.\\Hours 14\textsuperscript{h} 30\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascens.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Lat. 38° 54′.\\Hours 14\textsuperscript{h} 45\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascens.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Clime V,\\lat. 41° 15′.\\Hours 15\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascens.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Lat. 43° 25′.\\Hours 15\textsuperscript{h} 15\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascens.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Clime VI,\\lat. 45° 22′.\\Hours 15\textsuperscript{h} 30\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascens.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Lat. 47° 12′.\\Hours 15\textsuperscript{h} 45\textsuperscript{m}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascens.\par\vspace{0.7mm}} & \parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Clime VII,\\lat. 48° 53′.\\Hours 16\textsuperscript{h}.\\[-0.6ex]\rule{0.8\linewidth}{0.3pt}\\Degrees of\\the ascens.\par\vspace{0.7mm}} \\ \hline\hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aries.}} & 10 & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{14\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{57\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{40\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{24\rlap{′}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{8\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{52\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{36\rlap{′}} \\
 & 20 & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{21} \\
 & 30 & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{22} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Taurus.}} & 40 & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{49} \\
 & 50 & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 60 & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{34}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{46} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Gemini.}} & 70 & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{47}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{44}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{39} \\
 & 80 & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{58}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{53}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{42} \\
 & 90 & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{67}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{65}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{63}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Cancer.}} & 100 & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{76}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{29} \\
 & 110 & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{92}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{90}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{87}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{85}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{83}\hspace{2mm}\makebox[\Mw][r]{58} \\
 & 120 & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{103}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{100}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{98}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{97}\hspace{2mm}\makebox[\Mw][r]{11} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Leo.}} & 130 & \makebox[\Dw][r]{118}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{117}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{116}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{114}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{110}\hspace{2mm}\makebox[\Mw][r]{50} \\
 & 140 & \makebox[\Dw][r]{131}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{128}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{126}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{124}\hspace{2mm}\makebox[\Mw][r]{42} \\
 & 150 & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{142}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{141}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{140}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{140}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{139}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{138}\hspace{2mm}\makebox[\Mw][r]{36} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Virgo.}} & 160 & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{153}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{152}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{152}\hspace{2mm}\makebox[\Mw][r]{26} \\
 & 170 & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{15} \\
 & 180 & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Libra.}} & 190 & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{45} \\
 & 200 & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{206}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{207}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{207}\hspace{2mm}\makebox[\Mw][r]{36} \\
 & 210 & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{217}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{218}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{219}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{219}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{220}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{221}\hspace{2mm}\makebox[\Mw][r]{24} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Scorpio.}} & 220 & \makebox[\Dw][r]{228}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{231}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{232}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{235}\hspace{2mm}\makebox[\Mw][r]{18} \\
 & 230 & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{242}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{243}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{245}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{249}\hspace{2mm}\makebox[\Mw][r]{10} \\
 & 240 & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{256}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{259}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{261}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{262}\hspace{2mm}\makebox[\Mw][r]{49} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Sagittarius.}} & 250 & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{269}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{274}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{276}\hspace{2mm}\makebox[\Mw][r]{2} \\
 & 260 & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{283}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{284}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{31} \\
 & 270 & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{292}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{294}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{296}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{298}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Capricorn.}} & 280 & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{301}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{304}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{306}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{18} \\
 & 290 & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{312}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{315}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{21} \\
 & 300 & \makebox[\Dw][r]{318}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{321}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{325}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{14} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aquarius.}} & 310 & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 320 & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{11} \\
 & 330 & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{341}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{38} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Pisces.}} & 340 & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{348}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{39} \\
 & 350 & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{24} \\
 & 360 & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{67}{186mm}{S}{000}
\begin{center}{\small f. 182,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||c|c|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}|>{\centering\arraybackslash}p{25.46mm}||}\hline
\multicolumn{8}{||c||}{\parbox{175mm}{\centering\vspace{1mm}{\large \AR{جدول مطالع البروج وازمان الساعات بمكة وبغداد وحران}}\\\textbf{The ascensions of the signs and the times of the hours in the cities of Mekkah, Baghdād}\\\textbf{and Ḥarrān.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Names of the signs.\end{tabular}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Tens of degrees.\end{tabular}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{درج المطالع مكة}\\Ascensions\\Mekkah,\\lat. 21° 40′.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ازمان الساعات}\\Times of\\the hours\\13\textsuperscript{h} 20\textsuperscript{m}.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{درج المطالع بغداد}\\Ascensions\\Baghdād,\\lat. 33° 9′.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ازمان الساعات}\\Times of\\the hours\\14\textsuperscript{h} 12\textsuperscript{m} 32\textsuperscript{s}.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{درج المطالع حران}\\Ascensions\\Ḥarrān,\\lat. 36° 40′.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ازمان الساعات}\\Times of\\the hours\\14\textsuperscript{h} 32\textsuperscript{m}.\par\vspace{0.7mm}} \\ \hline\hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aries.}} & 10 & \makebox[\Dw][r]{7\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{36\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{16\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{34\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{6\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{12\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{30\rlap{′}} \\
 & 20 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{59} \\
 & 30 & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{26} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Taurus.}} & 40 & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{55} \\
 & 50 & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{19} \\
 & 60 & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{41}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Gemini.}} & 70 & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} \\
 & 80 & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{62}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 90 & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{70}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{10} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Cancer.}} & 100 & \makebox[\Dw][r]{91}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{84}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{7} \\
 & 110 & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} \\
 & 120 & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{108}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Leo.}} & 130 & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{118}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{19} \\
 & 140 & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{55} \\
 & 150 & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{144}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{26} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Virgo.}} & 160 & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{156}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{59} \\
 & 170 & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{168}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{30} \\
 & 180 & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Libra.}} & 190 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{191}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{30} \\
 & 200 & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{1} \\
 & 210 & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{34} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Scorpio.}} & 220 & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{5} \\
 & 230 & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{41} \\
 & 240 & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{251}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Sagittarius.}} & 250 & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{263}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} \\
 & 260 & \makebox[\Dw][r]{268}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{275}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 270 & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{289}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{50} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Capricorn.}} & 280 & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{53} \\
 & 290 & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} \\
 & 300 & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{318}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Aquarius.}} & 310 & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{41} \\
 & 320 & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{5} \\
 & 330 & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{34} \\ \hline
\multirow{3}{*}{\rotatebox{90}{\tiny Pisces.}} & 340 & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{1} \\
 & 350 & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{30} \\
 & 360 & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{68}{186mm}{S}{000}
\begin{center}{\small f. 183,v.-184,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{اول جداول مطالع البروج بمدينة الرقة والعرض لو والساعات يد كح}}\\\textbf{Beginning of the tables of the ascensions of the signs in the city of ar-Raqqah, whose latitude is}\\\textbf{36° 0′ and whose hours are 14\textsuperscript{h} 28\textsuperscript{m}.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{العدد المشترك}\\Common numbers.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الحمل — المطالع}\\Ascensions\\of Aries.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ازمان الساعات}\\Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الثور — المطالع}\\Ascensions\\of Taurus.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الجوزاء — المطالع}\\Ascensions\\of Gemini.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{15\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{20\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{16\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{28\rlap{′}} & \makebox[\Dw][r]{43\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{17\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{38\rlap{′}} \\
2 & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{20}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{43}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} \\
3 & \makebox[\Dw][r]{1}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{21}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{44}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{41} \\
4 & \makebox[\Dw][r]{2}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{45}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} \\
5 & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{22}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{46}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{44} \\[1.2mm]
6 & \makebox[\Dw][r]{3}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{23}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{47}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{46} \\
7 & \makebox[\Dw][r]{4}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{48}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{47} \\
8 & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{24}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{49}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{49} \\
9 & \makebox[\Dw][r]{5}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{25}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{50}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{50} \\
10 & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{26}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{51}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{52} \\[1.2mm]
11 & \makebox[\Dw][r]{6}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{52}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{53} \\
12 & \makebox[\Dw][r]{7}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{27}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{53}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{54} \\
13 & \makebox[\Dw][r]{8}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{28}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{54}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{55} \\
14 & \makebox[\Dw][r]{8}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{29}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} \\
15 & \makebox[\Dw][r]{9}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{55}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{57} \\[1.2mm]
16 & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{30}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{56}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{58} \\
17 & \makebox[\Dw][r]{10}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{31}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{57}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{59} \\
18 & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{32}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{58}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{0} \\
19 & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{59}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{1} \\
20 & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{33}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{60}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} \\[1.2mm]
21 & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{34}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{61}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} \\
22 & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{35}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{63}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} \\
23 & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{36}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{64}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} \\
24 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{37}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{65}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} \\
25 & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{66}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} \\[1.2mm]
26 & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{38}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{67}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} \\
27 & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{39}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{68}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
28 & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{40}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{69}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
29 & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{41}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{70}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
30 & \makebox[\Dw][r]{19}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{42}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{71}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{69}{186mm}{S}{000}
\begin{center}{\small f. 184,r.-v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج بمدينة الرقة}}\\\textbf{From the tables of the ascensions of the signs in the city of ar-Raqqah.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Common numbers.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{السرطان — المطالع}\\Ascensions\\of Cancer.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الاسد — المطالع}\\Ascensions\\of Leo.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{السنبلة — المطالع}\\Ascensions\\of Virgo.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{72\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{36\rlap{′}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{107\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{51\rlap{′}} & \makebox[\Dw][r]{17\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{34\rlap{′}} & \makebox[\Dw][r]{144\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{48\rlap{′}} & \makebox[\Dw][r]{16\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{23\rlap{′}} \\
2 & \makebox[\Dw][r]{73}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{109}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{146}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{20} \\
3 & \makebox[\Dw][r]{74}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{110}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{147}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{17} \\
4 & \makebox[\Dw][r]{75}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{111}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{148}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{15} \\
5 & \makebox[\Dw][r]{77}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{112}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{149}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{12} \\[1.2mm]
6 & \makebox[\Dw][r]{78}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{113}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{150}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{9} \\
7 & \makebox[\Dw][r]{79}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{115}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{152}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{6} \\
8 & \makebox[\Dw][r]{80}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{116}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{153}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{3} \\
9 & \makebox[\Dw][r]{81}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{117}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{154}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{1} \\
10 & \makebox[\Dw][r]{82}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{118}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{155}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{58} \\[1.2mm]
11 & \makebox[\Dw][r]{83}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{120}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{157}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{55} \\
12 & \makebox[\Dw][r]{85}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{18}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{121}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{158}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{52} \\
13 & \makebox[\Dw][r]{86}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{122}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{159}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{49} \\
14 & \makebox[\Dw][r]{87}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{123}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{160}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{46} \\
15 & \makebox[\Dw][r]{88}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{125}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{161}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{43} \\[1.2mm]
16 & \makebox[\Dw][r]{89}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{126}\hspace{2mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{163}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{40} \\
17 & \makebox[\Dw][r]{90}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{127}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{164}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{37} \\
18 & \makebox[\Dw][r]{92}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{128}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{165}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{34} \\
19 & \makebox[\Dw][r]{93}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{130}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{166}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{32} \\
20 & \makebox[\Dw][r]{94}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{131}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{167}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{29} \\[1.2mm]
21 & \makebox[\Dw][r]{95}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{132}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{169}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{26} \\
22 & \makebox[\Dw][r]{96}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{133}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{170}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{23} \\
23 & \makebox[\Dw][r]{98}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{135}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{171}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{20} \\
24 & \makebox[\Dw][r]{99}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{136}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{172}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{17} \\
25 & \makebox[\Dw][r]{100}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{137}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{173}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{15} \\[1.2mm]
26 & \makebox[\Dw][r]{101}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{138}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{175}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{12} \\
27 & \makebox[\Dw][r]{102}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{139}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{176}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{9} \\
28 & \makebox[\Dw][r]{104}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{141}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{177}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{6} \\
29 & \makebox[\Dw][r]{105}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{142}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{178}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{3} \\
30 & \makebox[\Dw][r]{106}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{17}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{143}\hspace{2mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{16}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{180}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{70}{186mm}{S}{000}
\begin{center}{\small f. 185,r.-v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{من جداول مطالع البروج بمدينة الرقة}}\\\textbf{From the tables of the ascensions of the signs in the city of ar-Raqqah.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Common numbers.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الميزان — المطالع}\\Ascensions\\of Libra.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{العقرب — المطالع}\\Ascensions\\of Scorpio.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{القوس — المطالع}\\Ascensions\\of Sagittarius.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{181\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{13\rlap{′}} & \makebox[\Dw][r]{14\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{57\rlap{′}} & \makebox[\Dw][r]{217\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{38\rlap{′}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{32\rlap{′}} & \makebox[\Dw][r]{254\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{12\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{22\rlap{′}} \\
2 & \makebox[\Dw][r]{182}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{218}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{255}\hspace{2mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} \\
3 & \makebox[\Dw][r]{183}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{220}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{257}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{19} \\
4 & \makebox[\Dw][r]{184}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{221}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{258}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} \\
5 & \makebox[\Dw][r]{186}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{222}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{259}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{16} \\[1.2mm]
6 & \makebox[\Dw][r]{187}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{223}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{260}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{14} \\
7 & \makebox[\Dw][r]{188}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{224}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{261}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{13} \\
8 & \makebox[\Dw][r]{189}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{226}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{263}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{11} \\
9 & \makebox[\Dw][r]{190}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{227}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{264}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{10} \\
10 & \makebox[\Dw][r]{192}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{228}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{265}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{8} \\[1.2mm]
11 & \makebox[\Dw][r]{193}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{229}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{266}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{7} \\
12 & \makebox[\Dw][r]{194}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{231}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{267}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{6} \\
13 & \makebox[\Dw][r]{195}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{232}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{269}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{5} \\
14 & \makebox[\Dw][r]{196}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{233}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{270}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{4} \\
15 & \makebox[\Dw][r]{198}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{234}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{271}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} \\[1.2mm]
16 & \makebox[\Dw][r]{199}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{236}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{272}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{2} \\
17 & \makebox[\Dw][r]{200}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{237}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{273}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{1} \\
18 & \makebox[\Dw][r]{201}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{238}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{274}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{0} \\
19 & \makebox[\Dw][r]{203}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{239}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{276}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{59} \\
20 & \makebox[\Dw][r]{204}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{241}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{277}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} \\[1.2mm]
21 & \makebox[\Dw][r]{205}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{242}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{278}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} \\
22 & \makebox[\Dw][r]{206}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{243}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{279}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} \\
23 & \makebox[\Dw][r]{207}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{244}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{280}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} \\
24 & \makebox[\Dw][r]{209}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{246}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{281}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} \\
25 & \makebox[\Dw][r]{210}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{247}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{282}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} \\[1.2mm]
26 & \makebox[\Dw][r]{211}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{248}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{284}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} \\
27 & \makebox[\Dw][r]{212}\hspace{2mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{249}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{285}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
28 & \makebox[\Dw][r]{213}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{250}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{286}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
29 & \makebox[\Dw][r]{215}\hspace{2mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{252}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{287}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
30 & \makebox[\Dw][r]{216}\hspace{2mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{253}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{288}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{71}{186mm}{S}{000}
\begin{center}{\small f. 185,v.-186,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.02}\begin{tabular}{||c|>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||>{\centering\arraybackslash}p{27mm}|>{\centering\arraybackslash}p{25mm}||}\hline
\multicolumn{7}{||c||}{\parbox{170mm}{\centering\vspace{1mm}{\large \AR{تمام جداول مطالع البروج بمدينة الرقة ولعرض لو وساعات يد كح}}\\\textbf{End of the tables of the ascensions of the signs in the city of ar-Raqqah, whose latitude is}\\\textbf{36° 0′ and whose hours are 14\textsuperscript{h} 28\textsuperscript{m}.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Common numbers.\end{tabular}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الجدي — المطالع}\\Ascensions\\of Capricorn.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الدلو — المطالع}\\Ascensions\\of Aquarius.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} & \parbox[c]{27mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الحوت — المطالع}\\Ascensions\\of Pisces.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}Times of\\the hours.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{289\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{35\rlap{′}} & \makebox[\Dw][r]{11\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{55\rlap{′}} & \makebox[\Dw][r]{318\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{38\rlap{′}} & \makebox[\Dw][r]{12\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{341\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{20\rlap{′}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{2mm}\makebox[\Mw][r]{37\rlap{′}} \\
2 & \makebox[\Dw][r]{290}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{319}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{40} \\
3 & \makebox[\Dw][r]{291}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{320}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{342}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{43} \\
4 & \makebox[\Dw][r]{292}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{321}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{343}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{45} \\
5 & \makebox[\Dw][r]{293}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{48} \\[1.2mm]
6 & \makebox[\Dw][r]{294}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{322}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{344}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{51} \\
7 & \makebox[\Dw][r]{295}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{323}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{345}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{54} \\
8 & \makebox[\Dw][r]{297}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{324}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{57} \\
9 & \makebox[\Dw][r]{298}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{325}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{346}\hspace{2mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{59} \\
10 & \makebox[\Dw][r]{299}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{2} \\[1.2mm]
11 & \makebox[\Dw][r]{300}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{11}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{326}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{347}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{5} \\
12 & \makebox[\Dw][r]{301}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{327}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{348}\hspace{2mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{8} \\
13 & \makebox[\Dw][r]{302}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{328}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{11} \\
14 & \makebox[\Dw][r]{303}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{349}\hspace{2mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{14} \\
15 & \makebox[\Dw][r]{304}\hspace{2mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{329}\hspace{2mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{350}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{17} \\[1.2mm]
16 & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{330}\hspace{2mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{351}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{20} \\
17 & \makebox[\Dw][r]{305}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{331}\hspace{2mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{351}\hspace{2mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{23} \\
18 & \makebox[\Dw][r]{306}\hspace{2mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{352}\hspace{2mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{26} \\
19 & \makebox[\Dw][r]{307}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{332}\hspace{2mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{28} \\
20 & \makebox[\Dw][r]{308}\hspace{2mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{333}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{353}\hspace{2mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{31} \\[1.2mm]
21 & \makebox[\Dw][r]{309}\hspace{2mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{334}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{34} \\
22 & \makebox[\Dw][r]{310}\hspace{2mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{354}\hspace{2mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{37} \\
23 & \makebox[\Dw][r]{311}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{335}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{355}\hspace{2mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{40} \\
24 & \makebox[\Dw][r]{312}\hspace{2mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{336}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{356}\hspace{2mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{43} \\
25 & \makebox[\Dw][r]{313}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{356}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{45} \\[1.2mm]
26 & \makebox[\Dw][r]{314}\hspace{2mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{337}\hspace{2mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{357}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{48} \\
27 & \makebox[\Dw][r]{315}\hspace{2mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{338}\hspace{2mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{358}\hspace{2mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{51} \\
28 & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{358}\hspace{2mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{54} \\
29 & \makebox[\Dw][r]{316}\hspace{2mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{339}\hspace{2mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{359}\hspace{2mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{14}\hspace{2mm}\makebox[\Mw][r]{57} \\
30 & \makebox[\Dw][r]{317}\hspace{2mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{12}\hspace{2mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{340}\hspace{2mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{13}\hspace{2mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{360}\hspace{2mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{15}\hspace{2mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-motions2}{Mean motions in Arabic years}
\begin{NTab}{72}{182mm}{S}{000}
\begin{center}{\small f. 186,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}
\end{center}
\end{NTab}
\TabKey{tf-equations}{Equations of the Sun and the Moon}
\begin{NTab}{78}{186mm}{S}{000}
\begin{center}{\small f. 189,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}%
} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}\AR{البعد الاقرب}\\At the nearest\\distance.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}\AR{عرض القمر}\\Latitude of the moon.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}\AR{مستوي}\\Direct\\order.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}\AR{منكوس}\\Inverse\\order.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}\AR{دقائق تزيد}\\Minutes\\to be added.\par\vspace{0.5mm}} & & \\ \hline\hline
1 & 359 & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{2\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{1\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{4\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{50\rlap{″}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{9\rlap{′}} & 0\rlap{′} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{3\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{5\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{13\rlap{″}} \\
2 & 358 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{18} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
3 & 357 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{27} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{40} \\
4 & 356 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{53} \\
5 & 355 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{7} \\[1.2mm]
6 & 354 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{53} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{19} \\
7 & 353 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
8 & 352 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{11} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{42} \\
9 & 351 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{20} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
10 & 350 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{1} \\[1.2mm]
11 & 349 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{38} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
12 & 348 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
13 & 347 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55} & 0 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
14 & 346 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{4} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
15 & 345 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{13} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{33} \\[1.2mm]
16 & 344 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{22} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
17 & 343 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{31} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{33} \\
18 & 342 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
19 & 341 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{48} & 1 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
20 & 340 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{57} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
21 & 339 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{5} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
22 & 338 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{14} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
23 & 337 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{23} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{8} \\
24 & 336 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{31} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
25 & 335 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{40} & 2 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{37} \\[1.2mm]
26 & 334 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
27 & 333 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{57} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{2} \\
28 & 332 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{6} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
29 & 331 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{15} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
30 & 330 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{23} & 3 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{79}{186mm}{S}{000}
\begin{center}{\small f. 190,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{From the tables of the equation of the sun, of the equation of the moon (to which are always added}\\\textbf{the shares of both distances) and of the latitude of the moon.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Columns\\of numbers.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Equation of the sun.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Single equation\\of the moon.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the anomaly.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Shares of the\\distances.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}At the nearest\\distance.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Latitude of the moon.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Direct\\order.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Inverse\\order.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Minutes\\to be added.\par\vspace{0.5mm}} & & \\ \hline\hline
31 & 329 & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{35\rlap{″}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{24\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{3\rlap{″}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{32\rlap{′}} & 3\rlap{′} & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{12\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{34\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{24\rlap{″}} \\
32 & 328 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
33 & 327 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
34 & 326 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
35 & 325 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{7} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
36 & 324 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{15} & 4 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{11} \\
37 & 323 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{24} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
38 & 322 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{33} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
39 & 321 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{41} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
40 & 320 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{50} & 5 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
41 & 319 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{59} & 6 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
42 & 318 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{7} & 6 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
43 & 317 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{16} & 6 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
44 & 316 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{25} & 7 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{15} \\
45 & 315 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{33} & 7 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{0} \\[1.2mm]
46 & 314 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{42} & 7 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{41} \\
47 & 313 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{50} & 8 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
48 & 312 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{58} & 8 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
49 & 311 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{7} & 8 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
50 & 310 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{15} & 9 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
51 & 309 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{23} & 9 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
52 & 308 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{32} & 9 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
53 & 307 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{40} & 10 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{28} \\
54 & 306 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{48} & 10 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
55 & 305 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{56} & 10 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{38} \\[1.2mm]
56 & 304 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{4} & 11 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{37} \\
57 & 303 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{12} & 11 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
58 & 302 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{20} & 11 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
59 & 301 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{28} & 12 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{7} \\
60 & 300 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{36} & 12 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{80}{186mm}{S}{000}
\begin{center}{\small f. 190,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{From the tables of the equation of the sun, of the equation of the moon (to which are always added}\\\textbf{the shares of both distances) and of the latitude of the moon.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Columns\\of numbers.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Equation of the sun.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Single equation\\of the moon.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the anomaly.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Shares of the\\distances.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}At the nearest\\distance.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Latitude of the moon.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Direct\\order.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Inverse\\order.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Minutes\\to be added.\par\vspace{0.5mm}} & & \\ \hline\hline
61 & 299 & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{42\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{18\rlap{″}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{11\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{33\rlap{″}} & \makebox[\Dw][r]{8\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{44\rlap{′}} & 12\rlap{′} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{22\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{20\rlap{″}} \\
62 & 298 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{52} & 13 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
63 & 297 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{59} & 13 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{14} \\
64 & 296 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{7} & 14 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{34} \\
65 & 295 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{15} & 14 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
66 & 294 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{22} & 15 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{59} \\
67 & 293 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{30} & 15 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
68 & 292 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{37} & 16 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
69 & 291 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{44} & 16 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
70 & 290 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{52} & 17 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{52} \\[1.2mm]
71 & 289 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{59} & 17 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{38} \\
72 & 288 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{6} & 18 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
73 & 287 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{13} & 18 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
74 & 286 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{20} & 19 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
75 & 285 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} & 19 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{44} \\[1.2mm]
76 & 284 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{34} & 20 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{3} \\
77 & 283 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{41} & 20 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
78 & 282 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{48} & 21 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
79 & 281 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{55} & 21 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{28} \\
80 & 280 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{2} & 22 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{25} \\[1.2mm]
81 & 279 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{8} & 22 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
82 & 278 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{15} & 22 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
83 & 277 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{21} & 23 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{45} \\
84 & 276 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{27} & 23 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
85 & 275 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{33} & 23 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
86 & 274 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{39} & 24 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{15} \\
87 & 273 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{44} & 24 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
88 & 272 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{50} & 25 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
89 & 271 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{55} & 25 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
90 & 270 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{0} & 26 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{81}{186mm}{S}{000}
\begin{center}{\small f. 191,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{From the tables of the equation of the sun, of the equation of the moon (to which are always added}\\\textbf{the shares of both distances), and of the latitude of the moon.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Columns\\of numbers.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Equation of the sun.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Single equation\\of the moon.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the anomaly.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Shares of the\\distances.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}At the nearest\\distance.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Latitude of the moon.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Direct\\order.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Inverse\\order.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Minutes\\to be added.\par\vspace{0.5mm}} & & \\ \hline\hline
91 & 269 & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{8\rlap{″}} & \makebox[\Dw][r]{5\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{0\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{26\rlap{″}} & \makebox[\Dw][r]{12\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{5\rlap{′}} & 26\rlap{′} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{56\rlap{″}} \\
92 & 268 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{10} & 27 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
93 & 267 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{15} & 27 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
94 & 266 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{20} & 28 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{15} \\
95 & 265 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{24} & 29 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
96 & 264 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{28} & 30 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
97 & 263 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{32} & 30 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{45} \\
98 & 262 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{36} & 31 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
99 & 261 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{39} & 31 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
100 & 260 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{42} & 32 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{25} \\[1.2mm]
101 & 259 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{45} & 32 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
102 & 258 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{48} & 33 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
103 & 257 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{58}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{51} & 33 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
104 & 256 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{54} & 34 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{3} \\
105 & 255 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{56} & 34 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{44} \\[1.2mm]
106 & 254 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{58} & 35 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
107 & 253 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{0} & 35 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
108 & 252 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{2} & 36 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{18} \\
109 & 251 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{4} & 37 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{38} \\
110 & 250 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{5} & 37 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{52} \\[1.2mm]
111 & 249 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{6} & 38 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
112 & 248 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{7} & 38 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
113 & 247 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{8} & 39 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{4} \\
114 & 246 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{9} & 39 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{59} \\
115 & 245 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{9} & 40 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
116 & 244 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{48}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{8} & 40 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{34} \\
117 & 243 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{7} & 41 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{14} \\
118 & 242 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{6} & 41 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{49} \\
119 & 241 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{5} & 42 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
120 & 240 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{44}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{4} & 43 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{46} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{82}{186mm}{S}{000}
\begin{center}{\small f. 191,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{من جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{From the tables of the equation of the sun, of the equation of the moon (to which are always added}\\\textbf{the shares of both distances) and of the latitude of the moon.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Columns\\of numbers.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Equation of the sun.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Single equation\\of the moon.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the anomaly.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Shares of the\\distances.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}At the nearest\\distance.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Latitude of the moon.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Direct\\order.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Inverse\\order.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Minutes\\to be added.\par\vspace{0.5mm}} & & \\ \hline\hline
121 & 239 & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{53\rlap{″}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{29\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{26\rlap{″}} & \makebox[\Dw][r]{13\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{3\rlap{′}} & 43\rlap{′} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{30\rlap{′}} & \makebox[\Dw][r]{4\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{17\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{7\rlap{″}} \\
122 & 238 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{1} & 44 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
123 & 237 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{59} & 44 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
124 & 236 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{56} & 45 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{36} \\
125 & 235 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{53} & 45 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{38} \\[1.2mm]
126 & 234 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{50} & 46 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
127 & 233 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{46} & 46 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{59}\hspace{1.6mm}\makebox[\Mw][r]{28} \\
128 & 232 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{41} & 47 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
129 & 231 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{36} & 47 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
130 & 230 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} & 48 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
131 & 229 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{23} & 48 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
132 & 228 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{16} & 48 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{51} \\
133 & 227 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{9} & 49 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{20} \\
134 & 226 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{50}\hspace{1.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{2} & 49 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{51} \\
135 & 225 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{54} & 50 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{10} \\[1.2mm]
136 & 224 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{46} & 50 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
137 & 223 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{38} & 51 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{24}\hspace{1.6mm}\makebox[\Mw][r]{47} \\
138 & 222 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{29} & 51 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{55} \\
139 & 221 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{20} & 52 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
140 & 220 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{11} & 52 & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{39} \\[1.2mm]
141 & 219 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{2} & 52 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{35} \\
142 & 218 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{53} & 53 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
143 & 217 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{14}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{43} & 53 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} \\
144 & 216 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{33} & 53 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{10} \\
145 & 215 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{22} & 54 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
146 & 214 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{11} & 54 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{39} \\
147 & 213 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{56}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{0} & 54 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
148 & 212 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{48} & 55 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{38}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
149 & 211 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{35} & 55 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{25} \\
150 & 210 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{9}\hspace{1.6mm}\makebox[\Mw][r]{22} & 55 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{83}{186mm}{S}{000}
\begin{center}{\small f. 192,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.0}\begin{tabular}{||>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{26.30mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{14.46mm}|>{\centering\arraybackslash}p{19.72mm}|>{\centering\arraybackslash}p{26.30mm}||}\hline
\multicolumn{8}{||c||}{\parbox{176mm}{\centering\vspace{1mm}{\large \AR{تمام جداول تعديل الشمس وتعديل القمر المجموع الكلي بحصص البعدين وعرضه}}\\\textbf{End of the tables of the equation of the sun, of the equation of the moon (to which are always added}\\\textbf{the shares of both distances) and of the latitude of the moon.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{||c|}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Columns\\of numbers.\par\vspace{0.5mm}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Equation of the sun.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Single equation\\of the moon.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}Equation of\\the anomaly.\par\vspace{0.5mm}}}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Shares of the\\distances.\end{tabular}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{15mm}{\centering\scriptsize\vspace*{0.7mm}At the nearest\\distance.\par\vspace{0.5mm}}}} & \multirow{2}{*}{\adjustbox{max totalheight=17.6mm}{\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}Latitude of the moon.\par\vspace{0.5mm}}}} \\ \cline{1-2}\cline{6-6}
\parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Direct\\order.\par\vspace{0.5mm}} & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Inverse\\order.\par\vspace{0.5mm}} & & & & \parbox[c]{11mm}{\centering\scriptsize\vspace*{0.7mm}Minutes\\to be added.\par\vspace{0.5mm}} & & \\ \hline\hline
151 & 209 & \makebox[\Dw][r]{0\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{59\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{29\rlap{″}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{49\rlap{″}} & \makebox[\Dw][r]{9\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{8\rlap{′}} & 55\rlap{′} & \makebox[\Dw][r]{1\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{32\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{1.6mm}\makebox[\Mw][r]{25\rlap{′}}\hspace{1.6mm}\makebox[\Mw][r]{17\rlap{″}} \\
152 & 208 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{53} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{40} \\
153 & 207 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{55}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{38} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16}\hspace{1.6mm}\makebox[\Mw][r]{2} \\
154 & 206 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{53}\hspace{1.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{22} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{22} \\
155 & 205 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{18}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{5} & 56 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
156 & 204 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{49}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{48} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{56} \\
157 & 203 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{32} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{8} \\
158 & 202 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{14} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{17} \\
159 & 201 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{43}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{56} & 57 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{47}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
160 & 200 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{39} & 58 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{42}\hspace{1.6mm}\makebox[\Mw][r]{27} \\[1.2mm]
161 & 199 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{21} & 58 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{29} \\
162 & 198 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{37}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{3} & 58 & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{32}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
163 & 197 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{35}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{45} & 58 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{33} \\
164 & 196 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{33}\hspace{1.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{30}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{27} & 58 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{34} \\
165 & 195 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{8} & 58 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{34} \\[1.2mm]
166 & 194 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{29}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{49} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{30} \\
167 & 193 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{27}\hspace{1.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{13}\hspace{1.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{30} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7}\hspace{1.6mm}\makebox[\Mw][r]{23} \\
168 & 192 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25}\hspace{1.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{11} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{16} \\
169 & 191 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{23}\hspace{1.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{52} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{9} \\
170 & 190 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21}\hspace{1.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{57}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{32} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{52}\hspace{1.6mm}\makebox[\Mw][r]{1} \\[1.2mm]
171 & 189 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{19}\hspace{1.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{51}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{3}\hspace{1.6mm}\makebox[\Mw][r]{12} & 59 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{46}\hspace{1.6mm}\makebox[\Mw][r]{52} \\
172 & 188 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45}\hspace{1.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{52} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{41}\hspace{1.6mm}\makebox[\Mw][r]{42} \\
173 & 187 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{40}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{32} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{36}\hspace{1.6mm}\makebox[\Mw][r]{31} \\
174 & 186 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{12}\hspace{1.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{34}\hspace{1.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{11} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{31}\hspace{1.6mm}\makebox[\Mw][r]{19} \\
175 & 185 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{28}\hspace{1.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{50} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{26}\hspace{1.6mm}\makebox[\Mw][r]{7} \\[1.2mm]
176 & 184 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{8}\hspace{1.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{22}\hspace{1.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{29} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{20}\hspace{1.6mm}\makebox[\Mw][r]{53} \\
177 & 183 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{6}\hspace{1.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{17}\hspace{1.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{1}\hspace{1.6mm}\makebox[\Mw][r]{7} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{15}\hspace{1.6mm}\makebox[\Mw][r]{40} \\
178 & 182 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{4}\hspace{1.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{11}\hspace{1.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{45} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{10}\hspace{1.6mm}\makebox[\Mw][r]{27} \\
179 & 181 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{2}\hspace{1.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{23} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{5}\hspace{1.6mm}\makebox[\Mw][r]{13} \\
180 & 180 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & 60 & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0}\hspace{1.6mm}\makebox[\Mw][r]{0} \\
\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-syzygies2}{Mean syzygies in Arabic years}
\begin{NTab}{84}{182mm}{S}{000}
\begin{center}{\small f. 192,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول اجتماعات الشمس والقمر الوسطى في السنين الرومية المجموعة}}\\\textbf{Tables of the mean conjunctions of the sun and the moon in collected Roman}\\\textbf{years [from the era].}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو الروم المجموعة}\\Collected years\\of the Romans [from the era].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ايام اذار للاجتماعات}\\Days of the month ādhār\\{}[March] up to\\the conjunctions.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسطي النيرين}\\Mean motion\\of both luminaries.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة العرض}\\Motion in latitude\\of the moon.\par\vspace{0.7mm}} \\ \hline\hline
879 & \makebox[\Dw][r]{13\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape days}}}\hspace{4.6mm}\makebox[\Mw][r]{58\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{4\rlap{″}} & \makebox[\Dw][r]{353\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{″}} & \makebox[\Dw][r]{31\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{256\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} \\
903 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{33}\hspace{4.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{138}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
927 & \makebox[\Dw][r]{23}\hspace{4.6mm}\makebox[\Mw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
951 & \makebox[\Dw][r]{27}\hspace{4.6mm}\makebox[\Mw][r]{43}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{354}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{55} \\[1.2mm]
975 & \makebox[\Dw][r]{2}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{302}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
999 & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
1023 & \makebox[\Dw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1047 & \makebox[\Dw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{32}\hspace{4.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{270}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
1071 & \makebox[\Dw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{146}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
1095 & \makebox[\Dw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
1119 & \makebox[\Dw][r]{0}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
1143 & \makebox[\Dw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{47} \\[1.2mm]
1167 & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{56}\hspace{4.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{190}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
1191 & \makebox[\Dw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{298}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
1215 & \makebox[\Dw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1239 & \makebox[\Dw][r]{23}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{56} \\[1.2mm]
1263 & \makebox[\Dw][r]{28}\hspace{4.6mm}\makebox[\Mw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{141}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1287 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
1311 & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1335 & \makebox[\Dw][r]{12}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{78}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
1359 & \makebox[\Dw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
1383 & \makebox[\Dw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
1407 & \makebox[\Dw][r]{26}\hspace{4.6mm}\makebox[\Mw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
1431 & \makebox[\Dw][r]{1}\hspace{4.6mm}\makebox[\Mw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{124}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
1455 & \makebox[\Dw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{233}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
1479 & \makebox[\Dw][r]{10}\hspace{4.6mm}\makebox[\Mw][r]{30}\hspace{4.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
1503 & \makebox[\Dw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{204}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
1527 & \makebox[\Dw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{40}\hspace{4.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{201}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{55} \\[1.2mm]
1551 & \makebox[\Dw][r]{24}\hspace{4.6mm}\makebox[\Mw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{310}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1575 & \makebox[\Dw][r]{28}\hspace{4.6mm}\makebox[\Mw][r]{51}\hspace{4.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{167}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
1599 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{54}\hspace{4.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1623 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{29}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{85}{182mm}{S}{000}
\begin{center}{\small f. 193,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول مقابلات الشمس والقمر الوسطى في السنين الرومية المجموعة}}\\\textbf{Tables of the mean oppositions of the sun and the moon in collected Roman}\\\textbf{years [from the era].}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}Collected years\\of the Romans [from the era].\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ايام اذار لمعرفة الاستقبالات}\\Days of the month ādhār\\for finding\\the oppositions.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط الشمس قبالة القمر}\\Mean motion of the sun\\at the point opposite\\the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركته في العرض}\\Motion in latitude\\of the moon.\par\vspace{0.7mm}} \\ \hline\hline
879 & \makebox[\Dw][r]{28\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape days}}}\hspace{4.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{59\rlap{″}} & \makebox[\Dw][r]{8\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{13\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{27\rlap{″}} & \makebox[\Dw][r]{224\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{17\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{52\rlap{″}} & \makebox[\Dw][r]{91\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{57\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{″}} \\
903 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{47}\hspace{4.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{170}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
927 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{348}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
951 & \makebox[\Dw][r]{12}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{353}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{161}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
975 & \makebox[\Dw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{32}\hspace{4.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
999 & \makebox[\Dw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1023 & \makebox[\Dw][r]{26}\hspace{4.6mm}\makebox[\Mw][r]{43}\hspace{4.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1047 & \makebox[\Dw][r]{1}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{44} \\[1.2mm]
1071 & \makebox[\Dw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{313}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
1095 & \makebox[\Dw][r]{10}\hspace{4.6mm}\makebox[\Mw][r]{56}\hspace{4.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1119 & \makebox[\Dw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{32}\hspace{4.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{168}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
1143 & \makebox[\Dw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
1167 & \makebox[\Dw][r]{24}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
1191 & \makebox[\Dw][r]{29}\hspace{4.6mm}\makebox[\Mw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1215 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{88}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
1239 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{56}\hspace{4.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{197}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
1263 & \makebox[\Dw][r]{13}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
1287 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{175}\hspace{2.6mm}\makebox[\Mw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1311 & \makebox[\Dw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{164}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{40} \\
1335 & \makebox[\Dw][r]{27}\hspace{4.6mm}\makebox[\Mw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{58} \\[1.2mm]
1359 & \makebox[\Dw][r]{2}\hspace{4.6mm}\makebox[\Mw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{352}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
1383 & \makebox[\Dw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{219}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1407 & \makebox[\Dw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{30}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{356}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
1431 & \makebox[\Dw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{319}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{54} \\[1.2mm]
1455 & \makebox[\Dw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{39}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
1479 & \makebox[\Dw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{178}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1503 & \makebox[\Dw][r]{0}\hspace{4.6mm}\makebox[\Mw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{256}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
1527 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{54}\hspace{4.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
1551 & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{30}\hspace{4.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{355}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
1575 & \makebox[\Dw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{5}\hspace{4.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{334}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{224}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
1599 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{40}\hspace{4.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{333}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1623 & \makebox[\Dw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{82}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{86}{182mm}{S}{000}
\begin{center}{\small f. 193,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{14.65mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|>{\centering\arraybackslash}p{33.81mm}|}\hline\hline
\multicolumn{5}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول الاجتماعات والاستقبالات في السنين الرومية المبسوطة}}\\\textbf{Tables of the conjunctions and oppositions in single years of the Romans.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو الروم المبسوطة}\\Years of the Romans\\one by one.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ايام اذار للاجتماعات}\\\AR{والاستقبالات}\\Days of the month ādhār\\to the syzygies.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسطي الشمس والقمر}\\Mean motion\\of the sun and the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركته في العرض}\\Motion of the moon\\in latitude.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{18\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape days}}}\hspace{4.6mm}\makebox[\Mw][r]{53\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{52\rlap{″}} & \makebox[\Dw][r]{18\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{23\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{335\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{″}} & \makebox[\Dw][r]{38\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{43\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{3\rlap{″}} \\
2 & \makebox[\Dw][r]{8}\hspace{4.6mm}\makebox[\Mw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
3 & \makebox[\Dw][r]{27}\hspace{4.6mm}\makebox[\Mw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
4 & \makebox[\Dw][r]{15}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{210}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
5 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{53}\hspace{4.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
6 & \makebox[\Dw][r]{23}\hspace{4.6mm}\makebox[\Mw][r]{47}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
7 & \makebox[\Dw][r]{13}\hspace{4.6mm}\makebox[\Mw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
8 & \makebox[\Dw][r]{1}\hspace{4.6mm}\makebox[\Mw][r]{31}\hspace{4.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{6} \\[1.2mm]
9 & \makebox[\Dw][r]{20}\hspace{4.6mm}\makebox[\Mw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
10 & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{47}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{321}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
11 & \makebox[\Dw][r]{28}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
12 & \makebox[\Dw][r]{17}\hspace{4.6mm}\makebox[\Mw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{249}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
13 & \makebox[\Dw][r]{6}\hspace{4.6mm}\makebox[\Mw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{196}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{257}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
14 & \makebox[\Dw][r]{25}\hspace{4.6mm}\makebox[\Mw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
15 & \makebox[\Dw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{304}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
16 & \makebox[\Dw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{11} \\[1.2mm]
17 & \makebox[\Dw][r]{21}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{29}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
18 & \makebox[\Dw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{19}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{359}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
19 & \makebox[\Dw][r]{0}\hspace{4.6mm}\makebox[\Mw][r]{41}\hspace{4.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{48} \\
20 & \makebox[\Dw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{35}\hspace{4.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
21 & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{57}\hspace{4.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
22 & \makebox[\Dw][r]{26}\hspace{4.6mm}\makebox[\Mw][r]{51}\hspace{4.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{26}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{207}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{38} \\
23 & \makebox[\Dw][r]{16}\hspace{4.6mm}\makebox[\Mw][r]{13}\hspace{4.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
24 & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{35}\hspace{4.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{109}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{87}{182mm}{S}{000}
\begin{center}{\small f. 194,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{21mm}|>{\centering\arraybackslash}p{11mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول تجزئة ايام الشهر للاجتماعات والاستقبالات الاوسطين}}\\\textbf{Tables of the division of the month for [finding] the mean conjunctions and oppositions.}\vspace{1mm}}} \\ \hline
\multicolumn{2}{|l|}{Half of the month.} & \makebox[\Dw][r]{14\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape days}}}\hspace{4.6mm}\makebox[\Mw][r]{45\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{55\rlap{″}} & \makebox[\Dw][r]{14\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{33\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{12\rlap{″}} & \makebox[\Dw][r]{192\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{54\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{30\rlap{″}} & \makebox[\Dw][r]{195\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{20\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{″}} \\
\multicolumn{2}{|l|}{A third of the month.} & \makebox[\Dw][r]{9}\hspace{4.6mm}\makebox[\Mw][r]{50}\hspace{4.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{130}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
\multicolumn{2}{|l|}{A quarter of the month.} & \makebox[\Dw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\multicolumn{2}{|l|}{A sixth of the month.} & \makebox[\Dw][r]{4}\hspace{4.6mm}\makebox[\Mw][r]{55}\hspace{4.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{64}\hspace{2.6mm}\makebox[\Mw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
\hline\hline
\multicolumn{6}{||c||}{\parbox{160mm}{\centering\vspace{1mm}{\large \AR{جداول الشهور الرومية للاجتماعات والاستقبالات الاوسطين}}\\\textbf{Tables of the Roman months for [finding] the mean conjunctions}\\\textbf{and oppositions.}\vspace{1mm}}} \\ \hline
\parbox[c]{21mm}{\centering\scriptsize\vspace*{0.7mm}\AR{شهور الروم}\\Months\\of the Romans.\par\vspace{0.7mm}} & \rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{جملة ايام مدة الشهور}\\Sum of the days\\of the months.\end{tabular}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{ايام الشهور القمرية}\\Days of the\\lunar months.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسطي النيرين}\\Mean motion of\\both luminaries.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة القمر}\\Anomaly of the moon.\par\vspace{0.7mm}} & \parbox[c]{30mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركته في العرض}\\Motion of the moon\\in latitude.\par\vspace{0.7mm}} \\ \hline\hline
ādhār. & 31 & \makebox[\Dw][r]{29\rlap{\raisebox{0.75ex}{\fontsize{5.5}{6}\selectfont\itshape days}}}\hspace{4.6mm}\makebox[\Mw][r]{31\rlap{′}}\hspace{4.6mm}\makebox[\Mw][r]{50\rlap{″}} & \makebox[\Dw][r]{29\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{25\rlap{″}} & \makebox[\Dw][r]{25\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{49\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{″}} & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{40\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{″}} \\
nīsān. & 61 & \makebox[\Dw][r]{59}\hspace{4.6mm}\makebox[\Mw][r]{3}\hspace{4.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
ayyār. & 92 & \makebox[\Dw][r]{88}\hspace{4.6mm}\makebox[\Mw][r]{35}\hspace{4.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{87}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
ḥazīrān. & 122 & \makebox[\Dw][r]{118}\hspace{4.6mm}\makebox[\Mw][r]{7}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{116}\hspace{2.6mm}\makebox[\Mw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{103}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{57} \\[1.2mm]
tammūz. & 153 & \makebox[\Dw][r]{147}\hspace{4.6mm}\makebox[\Mw][r]{39}\hspace{4.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{145}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
āb. & 184 & \makebox[\Dw][r]{177}\hspace{4.6mm}\makebox[\Mw][r]{11}\hspace{4.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{174}\hspace{2.6mm}\makebox[\Mw][r]{38}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{154}\hspace{2.6mm}\makebox[\Mw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{184}\hspace{2.6mm}\makebox[\Mw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
aylūl. & 214 & \makebox[\Dw][r]{206}\hspace{4.6mm}\makebox[\Mw][r]{42}\hspace{4.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{203}\hspace{2.6mm}\makebox[\Mw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
tishrīn I. & 245 & \makebox[\Dw][r]{236}\hspace{4.6mm}\makebox[\Mw][r]{14}\hspace{4.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{51}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{245}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} \\[1.2mm]
tishrīn II. & 275 & \makebox[\Dw][r]{265}\hspace{4.6mm}\makebox[\Mw][r]{46}\hspace{4.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{261}\hspace{2.6mm}\makebox[\Mw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
kānūn I. & 306 & \makebox[\Dw][r]{295}\hspace{4.6mm}\makebox[\Mw][r]{18}\hspace{4.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{291}\hspace{2.6mm}\makebox[\Mw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
kānūn II. & 337 & \makebox[\Dw][r]{324}\hspace{4.6mm}\makebox[\Mw][r]{50}\hspace{4.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{337}\hspace{2.6mm}\makebox[\Mw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
subāṭ. & 365 & \makebox[\Dw][r]{354}\hspace{4.6mm}\makebox[\Mw][r]{22}\hspace{4.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{309}\hspace{2.6mm}\makebox[\Mw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
\hline\hline
\multicolumn{6}{||c||}{\rule{0pt}{5mm}\textbf{Intervals of years} (\AR{سنون مفردة}).} \\[1mm] \hline
\multicolumn{2}{|c|}{48} & \makebox[\Dw][r]{9\rlap{\textsuperscript{d}}}\hspace{2.6mm}\makebox[\Mw][r]{10\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{22\rlap{″}} & \makebox[\Dw][r]{9\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{29\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{16\rlap{″}} & \makebox[\Dw][r]{215\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{″}} & \makebox[\Dw][r]{218\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{′}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{″}} \\
\multicolumn{2}{|c|}{72} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
\multicolumn{2}{|c|}{96} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{58}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
\multicolumn{2}{|c|}{192} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{50}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{153}\hspace{2.6mm}\makebox[\Mw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
\multicolumn{2}{|c|}{288} & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
\multicolumn{2}{|c|}{384} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{229}\hspace{2.6mm}\makebox[\Mw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
\multicolumn{2}{|c|}{480} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{23}\hspace{2.6mm}\makebox[\Mw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\TabKey{tf-eclipses}{Eclipses}
\begin{NTab}{88}{184mm}{S}{000}
\begin{center}{\small f. 194,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{||c||c||}\hline\hline
\multicolumn{2}{||c||}{\parbox{165mm}{\centering\vspace{1mm}{\large \AR{جدول حركتي الشمس والقمر المختلفة في الساعة المعتدلة في اوقات الاجتماعات والمقابلات}}\\\textbf{Table of the unequal motions of the sun and the moon in an equal hour}\\\textbf{at the times of the conjunctions and oppositions.}\vspace{1mm}}} \\ \hline
\begin{tabular}[t]{>{\centering\arraybackslash}p{21mm}|>{\centering\arraybackslash}p{24mm}|>{\centering\arraybackslash}p{24mm}}
\parbox[c]{20mm}{\centering\scriptsize\vspace*{0.7mm}\AR{سطري العدد}\\\AR{المتفاضلين و و}\\Columns of\\numbers at intervals\\of 6 degrees.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة الشمس}\\\AR{المختلفة في الساعة}\\Unequal hourly\\motion of the sun.\par\vspace{0.7mm}} & \parbox[c]{23mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حركة القمر المختلفة}\\\AR{في الساعة}\\Unequal hourly\\motion of the moon.\par\vspace{0.7mm}} \\ \hline
\makebox[\Dw][r]{0}\hspace{3.5mm}\makebox[\Mw][r]{360} & \makebox[\Mw][r]{2}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{23}\rlap{″} & \makebox[\Mw][r]{30}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{18}\rlap{″} \\
\makebox[\Dw][r]{6}\hspace{3.5mm}\makebox[\Mw][r]{354} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
\makebox[\Dw][r]{12}\hspace{3.5mm}\makebox[\Mw][r]{348} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
\makebox[\Dw][r]{18}\hspace{3.5mm}\makebox[\Mw][r]{342} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{24} \\[1.2mm]
\makebox[\Dw][r]{24}\hspace{3.5mm}\makebox[\Mw][r]{336} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
\makebox[\Dw][r]{30}\hspace{3.5mm}\makebox[\Mw][r]{330} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{35} \\
\makebox[\Dw][r]{36}\hspace{3.5mm}\makebox[\Mw][r]{324} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{42}\hspace{3.5mm}\makebox[\Mw][r]{318} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Mw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{51} \\[1.2mm]
\makebox[\Dw][r]{48}\hspace{3.5mm}\makebox[\Mw][r]{312} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{1} \\
\makebox[\Dw][r]{54}\hspace{3.5mm}\makebox[\Mw][r]{306} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
\makebox[\Dw][r]{60}\hspace{3.5mm}\makebox[\Mw][r]{300} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
\makebox[\Dw][r]{66}\hspace{3.5mm}\makebox[\Mw][r]{294} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{38} \\[1.2mm]
\makebox[\Dw][r]{72}\hspace{3.5mm}\makebox[\Mw][r]{288} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Mw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
\makebox[\Dw][r]{78}\hspace{3.5mm}\makebox[\Mw][r]{282} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{8} \\
\makebox[\Dw][r]{84}\hspace{3.5mm}\makebox[\Mw][r]{276} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{24} \\
\makebox[\Dw][r]{90}\hspace{3.5mm}\makebox[\Mw][r]{270} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{41} \\[1.2mm]
\makebox[\Dw][r]{96}\hspace{3.5mm}\makebox[\Mw][r]{264} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Mw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
\makebox[\Dw][r]{102}\hspace{3.5mm}\makebox[\Mw][r]{258} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
\makebox[\Dw][r]{108}\hspace{3.5mm}\makebox[\Mw][r]{252} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
\makebox[\Dw][r]{114}\hspace{3.5mm}\makebox[\Mw][r]{246} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Mw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{55} \\[1.2mm]
\makebox[\Dw][r]{120}\hspace{3.5mm}\makebox[\Mw][r]{240} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\makebox[\Dw][r]{126}\hspace{3.5mm}\makebox[\Mw][r]{234} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
\makebox[\Dw][r]{132}\hspace{3.5mm}\makebox[\Mw][r]{228} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Mw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
\makebox[\Dw][r]{138}\hspace{3.5mm}\makebox[\Mw][r]{222} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
\makebox[\Dw][r]{144}\hspace{3.5mm}\makebox[\Mw][r]{216} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
\makebox[\Dw][r]{150}\hspace{3.5mm}\makebox[\Mw][r]{210} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
\makebox[\Dw][r]{156}\hspace{3.5mm}\makebox[\Mw][r]{204} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
\makebox[\Dw][r]{162}\hspace{3.5mm}\makebox[\Mw][r]{198} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{52} \\[1.2mm]
\makebox[\Dw][r]{168}\hspace{3.5mm}\makebox[\Mw][r]{192} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{35}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
\makebox[\Dw][r]{174}\hspace{3.5mm}\makebox[\Mw][r]{186} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
\makebox[\Dw][r]{180}\hspace{3.5mm}\makebox[\Mw][r]{180} & \makebox[\Mw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Mw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
\end{tabular}
&
\begin{minipage}[t]{76mm}\vspace{0pt}\centering\begin{tabular}{||>{\centering\arraybackslash}p{30mm}|>{\centering\arraybackslash}p{30mm}||}
\parbox[c]{29mm}{\centering\scriptsize\vspace*{0.7mm}\AR{فضل ما بين الشمس}\\\AR{والقمر الاوسط}\\Mean difference\\{}[in longitude] between\\the sun and the moon.\par\vspace{0.7mm}} & \parbox[c]{29mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الزيادة والنقصان في}\\\AR{حركة الشمس والقمر}\\\AR{في الساعة}\\Increase and\\decrease of the\\hourly motions of\\the sun and the moon.\par\vspace{0.7mm}} \\ \hline
\makebox[\Mw][r]{1}\rlap{°} & \makebox[\Mw][r]{0}\rlap{′}\hspace{2.6mm}\makebox[\Mw][r]{1}\rlap{″} \\
\makebox[\Mw][r]{2} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
\makebox[\Mw][r]{3} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\makebox[\Mw][r]{4} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
\makebox[\Mw][r]{5} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} \\
\makebox[\Mw][r]{6} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\makebox[\Mw][r]{7} & \makebox[\Mw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7} \\
\hline\hline\end{tabular}\par\vspace{8mm}
\begin{RightToLeft}{AR}\noindent\hangindent=-6mm\hangafter=1 اما حدود كسوف الشمس اذا كانت حركة العرض الوسطى من قنط مد الى قضا يو ومن \AbjadZero{} الى ك يو ومن سمح مد الى تمام سص فانه يمكن ان تنكسف الشمس والا فلا تنكسف\par\end{RightToLeft}\vspace{3mm}
\begin{RightToLeft}{AR}\noindent\hangindent=-6mm\hangafter=1 واما حدود كسوف القمر اذا كانت حركة العرض الوسطى من قصه يج الى قضد مز ومن \AbjadZero{} الى يد مز ومن سمه يج الى تمام سص فانه يمكن ان ينكسف القمر والا فلا تنكسف\par\end{RightToLeft}\vspace{3mm}
\vspace{6mm}
{\small\noindent\hangindent=6mm\hangafter=1 \textit{The limits of an eclipse of the sun.} — If the mean motion of latitude is from 159° 44′ to 191° 16′, and from 0° to 20° 16′, and from 348° 44′ to 360°, the sun can be eclipsed; otherwise it cannot.\par}\vspace{3mm}
{\small\noindent\hangindent=6mm\hangafter=1 \textit{The limits of an eclipse of the moon.} — If the mean motion of latitude is from 165° 13′ to 194° 47′, and from 0° to 14° 47′, and from 345° 13′ to 360°, the moon can be eclipsed, otherwise it cannot.\par}\vspace{3mm}
\end{minipage} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{89}{184mm}{S}{000}
\begin{center}{\small f. 195,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}
\end{center}
\end{NTab}
\TabKey{tf-motions3}{Mean motions of the planets in Arabic years}
\begin{NTab}{102}{182mm}{S}{000}
\begin{center}{\small f. 205,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}%
} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط زحل}\\{}Mean longitude\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المشتري}\\{}Mean longitude\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المريخ}\\{}Mean longitude\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة الزهرة}\\{}Anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة عطارد}\\{}Anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
931 & \makebox[\Dw][r]{87\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{260\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{4\rlap{′}} & \makebox[\Dw][r]{117\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{58\rlap{′}} & \makebox[\Dw][r]{231\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{11\rlap{′}} & \makebox[\Dw][r]{263\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} \\
951 & \makebox[\Dw][r]{331}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{147}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{54}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{277}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
971 & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{238}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{291}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
991 & \makebox[\Dw][r]{101}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{281}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{306}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1011 & \makebox[\Dw][r]{346}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{311}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{246}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[1.2mm]
1031 & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{179}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{69}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
1051 & \makebox[\Dw][r]{115}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{349}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
1071 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{276}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
1091 & \makebox[\Dw][r]{244}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{78}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
1111 & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{325}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{84}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{33}\hspace{2.6mm}\makebox[\Mw][r]{8} \\[1.2mm]
1131 & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{241}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{36} \\
1151 & \makebox[\Dw][r]{259}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{100}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{92}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{4} \\
1171 & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{347}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{338}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{275}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{76}\hspace{2.6mm}\makebox[\Mw][r]{32} \\
1191 & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{234}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
1211 & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{283}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{105}\hspace{2.6mm}\makebox[\Mw][r]{28} \\[1.2mm]
1231 & \makebox[\Dw][r]{157}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{106}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{119}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
1251 & \makebox[\Dw][r]{42}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{256}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{290}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
1271 & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{114}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{148}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
1291 & \makebox[\Dw][r]{172}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{268}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{298}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1311 & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{278}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{177}\hspace{2.6mm}\makebox[\Mw][r]{46} \\[1.2mm]
1331 & \makebox[\Dw][r]{301}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{165}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{192}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
1351 & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{233}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{206}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
1371 & \makebox[\Dw][r]{70}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{300}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{102}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{221}\hspace{2.6mm}\makebox[\Mw][r]{9} \\
1391 & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{187}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{330}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{136}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{235}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
1411 & \makebox[\Dw][r]{200}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{320}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{250}\hspace{2.6mm}\makebox[\Mw][r]{5} \\[1.2mm]
1431 & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{67}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{264}\hspace{2.6mm}\makebox[\Mw][r]{33} \\
1451 & \makebox[\Dw][r]{329}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{295}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{327}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{279}\hspace{2.6mm}\makebox[\Mw][r]{0} \\
1471 & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{163}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{293}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
1491 & \makebox[\Dw][r]{99}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{344}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{32}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{335}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{307}\hspace{2.6mm}\makebox[\Mw][r]{56} \\
1511 & \makebox[\Dw][r]{343}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{231}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{260}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{158}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{322}\hspace{2.6mm}\makebox[\Mw][r]{24} \\[1.2mm]
1531 & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{118}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{129}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{342}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{336}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
1551 & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{357}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{166}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{351}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
1571 & \makebox[\Dw][r]{358}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{253}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
1591 & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{140}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{94}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{173}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{15} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{103}{182mm}{S}{000}
\begin{center}{\small f. 206,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جدول حركات الكواكب الخمسة المتحيرة في السنين الرومية المبسوطة}}\\\textbf{Table of the motions of the five planets in single Roman years.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{سنو الروم المبسوطة}\\Roman years\\one by one.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط زحل}\\{}Mean motion\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المشتري}\\{}Mean motion\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{وسط المريخ}\\{}Mean motion\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة الزهرة}\\{}Motion of the anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة عطارد}\\{}Motion of the anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{12\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{14\rlap{′}} & \makebox[\Dw][r]{30\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{21\rlap{′}} & \makebox[\Dw][r]{191\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{17\rlap{′}} & \makebox[\Dw][r]{225\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{53\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{57\rlap{′}} \\
2 & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{60}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{107}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
3 & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{213}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{315}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{161}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
4 & \makebox[\Dw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{121}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{180}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
5 & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{236}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{45}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[1.2mm]
6 & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{270}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
7 & \makebox[\Dw][r]{85}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{212}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{259}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{135}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
8 & \makebox[\Dw][r]{97}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{242}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
9 & \makebox[\Dw][r]{110}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{273}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{282}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{226}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
10 & \makebox[\Dw][r]{122}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{303}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{91}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{185}\hspace{2.6mm}\makebox[\Mw][r]{37} \\[1.2mm]
11 & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{333}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{305}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{316}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{239}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
12 & \makebox[\Dw][r]{146}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{296}\hspace{2.6mm}\makebox[\Mw][r]{37} \\
13 & \makebox[\Dw][r]{159}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{328}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{47}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
14 & \makebox[\Dw][r]{171}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{159}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{272}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{44}\hspace{2.6mm}\makebox[\Mw][r]{31} \\
15 & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{95}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{350}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{137}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{98}\hspace{2.6mm}\makebox[\Mw][r]{28} \\[1.2mm]
16 & \makebox[\Dw][r]{195}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{125}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{182}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{155}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
17 & \makebox[\Dw][r]{208}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{59} & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{209}\hspace{2.6mm}\makebox[\Mw][r]{29} \\
18 & \makebox[\Dw][r]{220}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{186}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{205}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{263}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
19 & \makebox[\Dw][r]{232}\hspace{2.6mm}\makebox[\Mw][r]{27} & \makebox[\Dw][r]{216}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{36}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{318}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{317}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
20 & \makebox[\Dw][r]{244}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{228}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{183}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
\cline{2-6}
\multicolumn{1}{|c}{} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 244° 42′ 44″\\20\textsuperscript{\textsc{iii}}}} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 247° 17′ 34″\\26\textsuperscript{\textsc{iii}}}} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 228° 22′ 10″\\49\textsuperscript{\textsc{iii}}}} & \multicolumn{1}{c}{\parbox[t]{26mm}{\centering 183° 43′ 2″}} & \multicolumn{1}{c|}{\parbox[t]{26mm}{\centering 14° 27′ 43″\\20\textsuperscript{\textsc{iii}}}} \\[1mm] \hline\hline
\multicolumn{6}{||c||}{\rule{0pt}{6mm}\textit{Sums of years} (\AR{سنون مجموعة}).} \\[2mm] \hline\hline
\textit{40} & \makebox[\Dw][r]{129\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{25\rlap{′}} & \makebox[\Dw][r]{134\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{′}} & \makebox[\Dw][r]{96\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{44\rlap{′}} & \makebox[\Dw][r]{7\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{26\rlap{′}} & \makebox[\Dw][r]{28\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{55\rlap{′}} \\
\textit{60} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{325}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
\textit{80} & \makebox[\Dw][r]{258}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{269}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{193}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
\textit{100} & \makebox[\Dw][r]{143}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{156}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{61}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{198}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{72}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
\textit{200} & \makebox[\Dw][r]{287}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{312}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{123}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{37} \\[1.2mm]
\textit{400} & \makebox[\Dw][r]{214}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{265}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{247}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{289}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
\textit{600} & \makebox[\Dw][r]{141}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{218}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{111}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{73}\hspace{2.6mm}\makebox[\Mw][r]{52} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{104}{182mm}{S}{000}
\begin{center}{\small f. 206,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\raggedright\arraybackslash}p{38mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|>{\centering\arraybackslash}p{25mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جداول حركات الكواكب الخمسة المتحيرة في الشهور الرومية}}\\\textbf{Tables of the motions of the five planets in the Roman months.}\vspace{1mm}}} \\ \hline
\parbox[c]{38mm}{\centering\scriptsize\vspace*{0.7mm}\AR{اسماء الشهور الرومية}\\Names of the\\Roman months.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}\AR{زحل}\\{}[Mean motion]\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}\AR{المشتري}\\{}[Mean motion]\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}\AR{المريخ}\\{}[Mean motion]\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}\AR{الزهرة}\\{}[Motion of the\\anomaly] of Venus.\par\vspace{0.7mm}} & \parbox[c]{25mm}{\centering\scriptsize\vspace*{0.7mm}\AR{عطارد}\\{}[Motion of the\\anomaly] of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
ādhār [March]. & \makebox[\Dw][r]{1\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{2\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{35\rlap{′}} & \makebox[\Dw][r]{16\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{15\rlap{′}} & \makebox[\Dw][r]{19\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{7\rlap{′}} & \makebox[\Dw][r]{96\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{18\rlap{′}} \\[2.2mm]
nīsān [April]. & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{189}\hspace{2.6mm}\makebox[\Mw][r]{30} \\[2.2mm]
ayyār [May]. & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{48}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{56}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{285}\hspace{2.6mm}\makebox[\Mw][r]{49} \\[2.2mm]
ḥazīrān [June]. & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{63}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{75}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{19}\hspace{2.6mm}\makebox[\Mw][r]{1} \\[2.2mm]
tammūz [July]. & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{94}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{115}\hspace{2.6mm}\makebox[\Mw][r]{19} \\[2.2mm]
āb [August]. & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{96}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{113}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{211}\hspace{2.6mm}\makebox[\Mw][r]{38} \\[2.2mm]
aylūl [September]. & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{112}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{131}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{304}\hspace{2.6mm}\makebox[\Mw][r]{50} \\[2.2mm]
tishrīn I [October]. & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{20}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{128}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{151}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{41}\hspace{2.6mm}\makebox[\Mw][r]{9} \\[2.2mm]
tishrīn II [November]. & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{22}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{144}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{169}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{134}\hspace{2.6mm}\makebox[\Mw][r]{21} \\[2.2mm]
kānūn I [December]. & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{25}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{160}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{188}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{230}\hspace{2.6mm}\makebox[\Mw][r]{39} \\[2.2mm]
kānūn II [January]. & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{28}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{176}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{207}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{326}\hspace{2.6mm}\makebox[\Mw][r]{57} \\[2.2mm]
subāṭ [February].\\common. & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{53}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
leap. & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{30}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{191}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{225}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{57}\hspace{2.6mm}\makebox[\Mw][r]{3} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{105}{182mm}{S}{000}
\begin{center}{\small f. 207,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جداول حركات الكواكب الخمسة المتحيرة في الساعات المعتدلة}}\\\textbf{Tables of the motions of the five planets in equal hours.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{الساعات المستوية}\\Equal\\hours.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{زحل}\\{}[Mean motion]\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{المشتري}\\{}[Mean motion]\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{المريخ}\\{}[Mean motion]\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة الزهرة}\\{}Motion of the anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}\AR{حاصة عطارد}\\{}Motion of the anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{0\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{1\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{8\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} \\[1.2mm]
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{7} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{47} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{2} \\[1.2mm]
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{13} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{18} \\
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{33} \\[1.2mm]
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{17} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{41} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{57} \\
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{21} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{35} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{43} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{50} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{31} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
\hline\hline\end{tabular}\end{center}
\vspace{-2mm}\noindent\hfill{\small 14}\hspace*{14mm}
\end{NTab}
\begin{NTab}{106}{182mm}{S}{000}
\begin{center}{\small f. 207,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.05}\begin{tabular}{|>{\centering\arraybackslash}p{13mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|>{\centering\arraybackslash}p{26mm}|}\hline\hline
\multicolumn{6}{||c||}{\parbox{150mm}{\centering\vspace{1mm}{\large \AR{جداول حركات الكواكب الخمسة المتحيرة في الايام للشهر الرومي}}\\\textbf{Tables of the motions of the five planets in the days of the Roman month.}\vspace{1mm}}} \\ \hline
\rotatebox{90}{\scriptsize\begin{tabular}{@{\hspace{0.7mm}}c@{\hspace{0.7mm}}}\AR{عدد الايام}\\Number of days.\end{tabular}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}[Mean motion]\\of Saturn.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}[Mean motion]\\of Jupiter.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}[Mean motion]\\of Mars.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}Motion of the anomaly\\of Venus.\par\vspace{0.7mm}} & \parbox[c]{26mm}{\centering\scriptsize\vspace*{0.7mm}Motion of the anomaly\\of Mercury.\par\vspace{0.7mm}} \\ \hline\hline
1 & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{2\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{5\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{31\rlap{′}} & \makebox[\Dw][r]{0\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{37\rlap{′}} & \makebox[\Dw][r]{3\rlap{°}}\hspace{2.6mm}\makebox[\Mw][r]{6\rlap{′}} \\
2 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{4} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{13} \\
3 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{51} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{19} \\
4 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{8} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{26} \\
5 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{37} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{32} \\[1.2mm]
6 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{39} \\
7 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{14} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{3}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{19} & \makebox[\Dw][r]{21}\hspace{2.6mm}\makebox[\Mw][r]{45} \\
8 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{24}\hspace{2.6mm}\makebox[\Mw][r]{51} \\
9 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{4}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{33} & \makebox[\Dw][r]{27}\hspace{2.6mm}\makebox[\Mw][r]{58} \\
10 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{31}\hspace{2.6mm}\makebox[\Mw][r]{4} \\[1.2mm]
11 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{22} & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{5}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{47} & \makebox[\Dw][r]{34}\hspace{2.6mm}\makebox[\Mw][r]{11} \\
12 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{18} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{24} & \makebox[\Dw][r]{37}\hspace{2.6mm}\makebox[\Mw][r]{17} \\
13 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{6}\hspace{2.6mm}\makebox[\Mw][r]{49} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{1} & \makebox[\Dw][r]{40}\hspace{2.6mm}\makebox[\Mw][r]{23} \\
14 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{28} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{43}\hspace{2.6mm}\makebox[\Mw][r]{30} \\
15 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{7}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{46}\hspace{2.6mm}\makebox[\Mw][r]{36} \\[1.2mm]
16 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{23} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{49}\hspace{2.6mm}\makebox[\Mw][r]{42} \\
17 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{8}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{52}\hspace{2.6mm}\makebox[\Mw][r]{49} \\
18 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{36} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{26} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{55}\hspace{2.6mm}\makebox[\Mw][r]{55} \\
19 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{9}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{59}\hspace{2.6mm}\makebox[\Mw][r]{2} \\
20 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{40} & \makebox[\Dw][r]{10}\hspace{2.6mm}\makebox[\Mw][r]{29} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{62}\hspace{2.6mm}\makebox[\Mw][r]{8} \\[1.2mm]
21 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{42} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{45} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{57} & \makebox[\Dw][r]{65}\hspace{2.6mm}\makebox[\Mw][r]{14} \\
22 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{44} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{11}\hspace{2.6mm}\makebox[\Mw][r]{32} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{34} & \makebox[\Dw][r]{68}\hspace{2.6mm}\makebox[\Mw][r]{21} \\
23 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{46} & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{55} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{3} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{11} & \makebox[\Dw][r]{71}\hspace{2.6mm}\makebox[\Mw][r]{27} \\
24 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{12}\hspace{2.6mm}\makebox[\Mw][r]{35} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{48} & \makebox[\Dw][r]{74}\hspace{2.6mm}\makebox[\Mw][r]{34} \\
25 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{50} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{5} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{6} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{77}\hspace{2.6mm}\makebox[\Mw][r]{40} \\[1.2mm]
26 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{52} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{10} & \makebox[\Dw][r]{13}\hspace{2.6mm}\makebox[\Mw][r]{38} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{2} & \makebox[\Dw][r]{80}\hspace{2.6mm}\makebox[\Mw][r]{46} \\
27 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{54} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{15} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{9} & \makebox[\Dw][r]{16}\hspace{2.6mm}\makebox[\Mw][r]{39} & \makebox[\Dw][r]{83}\hspace{2.6mm}\makebox[\Mw][r]{53} \\
28 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{56} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{20} & \makebox[\Dw][r]{14}\hspace{2.6mm}\makebox[\Mw][r]{41} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{16} & \makebox[\Dw][r]{86}\hspace{2.6mm}\makebox[\Mw][r]{59} \\
29 & \makebox[\Dw][r]{0}\hspace{2.6mm}\makebox[\Mw][r]{58} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{25} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{12} & \makebox[\Dw][r]{17}\hspace{2.6mm}\makebox[\Mw][r]{53} & \makebox[\Dw][r]{90}\hspace{2.6mm}\makebox[\Mw][r]{6} \\
30 & \makebox[\Dw][r]{1}\hspace{2.6mm}\makebox[\Mw][r]{0} & \makebox[\Dw][r]{2}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{15}\hspace{2.6mm}\makebox[\Mw][r]{43} & \makebox[\Dw][r]{18}\hspace{2.6mm}\makebox[\Mw][r]{30} & \makebox[\Dw][r]{93}\hspace{2.6mm}\makebox[\Mw][r]{12} \\
\hline\hline\end{tabular}\end{center}
\end{NTab}
\begin{NTab}{107}{182mm}{S}{000}
\begin{center}{\small f. 208,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3pt}
\end{center}
\end{NTab}
\TabKey{tf-planets}{Equations of the five planets}
\begin{NTab}{108}{184mm}{S}{000}
\begin{center}{\small f. 208,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد زحل الابعد سنة اقضا لذي القرنين رمد كح مسير حاصة زحل ليوم \AbjadZero{} نز}\\[1mm]{\small [Longitude] of the apogee of Saturn in the year 1191 of Dhū ’l-Qarnayn 244° 28′; daily motion of the anomaly of Saturn 0° 57′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\vspace{-2mm}\noindent\hfill{\small 15}\hspace*{14mm}
\end{NTab}
\begin{NTab}{114}{184mm}{S}{000}
\begin{center}{\small f. 211,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد المشتري الابعد لسنة اقضا لذي القرنين قصد كح مسير حاصة المشتري ليوم \AbjadZero{} ند}\\[1mm]{\small [Longitude] of the apogee of Jupiter in the year 1191 of Dhū ’l-qarnayn 164° 28′; daily motion of the anomaly of Jupiter 0° 54′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\end{NTab}
\begin{NTab}{120}{184mm}{S}{000}
\begin{center}{\small f. 214,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد المريخ الابعد لسنة اقضا لذي القرنين قكو نح مسير حاصة المريخ ليوم \AbjadZero{} كح}\\[1mm]{\small [Longitude] of the apogee of Mars in the year 1191 of Dhū ’l-qarnayn 126° 58′; daily motion of the anomaly of Mars 0° 28′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\end{NTab}
\begin{NTab}{126}{184mm}{S}{000}
\begin{center}{\small f. 217,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد الزهرة الابعد لسنة اقضا لذي القرنين قب يد}\\[1mm]{\small [Longitude] of the apogee of Venus in the year 1191 of Dhū ’l-Qarnayn 82° 14′; [daily motion of the anomaly of Venus 0° 37′.]}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\end{NTab}
\begin{NTab}{132}{184mm}{S}{000}
\begin{center}{\small f. 220,v.}\end{center}\vspace{-3mm}
\begin{center}\AR{بعد عطارد الابعد لسنة اقضا لذي القرنين را كح مسير حاصة عطارد ليوم ج و}\\[1mm]{\small [Longitude] of the apogee of Mercury in the year 1191 of Dhū ’l-qarnayn 201° 28′; daily motion of the anomaly of Mercury 3° 6′.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.05}%
\end{center}
\vspace{-2mm}\noindent\hfill{\small 18}\hspace*{14mm}
\end{NTab}
\TabKey{tf-stations}{Stations of the planets}
\begin{NTab}{138}{184mm}{S}{000}
\begin{center}{\small f. 223,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}%
\end{center}
\end{NTab}
\TabKey{tf-latitudes}{Latitudes of the planets}
\begin{NTab}{140}{184mm}{S}{00}
\begin{center}{\small f. 224,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}\makebox[\textwidth]{%
\rlap{\hspace{1.5mm}\raisebox{3.2cm}[0pt][0pt]{\rotatebox{-90}{\small \AR{افيثخون هو الشمال فرنجيون هو الجنوب}\quad « \Gr{ἀπόγειον} is the north, \Gr{περίγειον} the south ».}}}
}\end{center}
\end{NTab}
\begin{NTab}{141}{184mm}{S}{00}
\begin{center}{\small f. 225,r.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}\makebox[\textwidth]{%
}\end{center}
\end{NTab}
\TabKey{tf-apparitions}{Appearances and disappearances of the planets}
\begin{NTab}{142}{184mm}{S}{00}
\begin{center}{\small f. 225,v.}\end{center}\vspace{-2mm}
\begin{center}\setlength{\tabcolsep}{2.5pt}\renewcommand{\arraystretch}{1.1}%
\end{center}
\end{NTab}
\TabKey{tf-revolutions}{Revolutions of the years; altitudes and azimuths of the hours}
\begin{NTab}{187}{184mm}{S}{000}
\begin{center}{\small f. 239,v.}\end{center}\vspace{-3mm}
\begin{center}\setlength{\tabcolsep}{3.2pt}\renewcommand{\arraystretch}{1.1}%
\end{center}
\end{NTab}
\NormalPages\PartOne\pagestyle{zij}
\clearpage\pagestyle{nal}\renewcommand{\thefootnote}{\TNote{footnote}}
\clearpage\PartOne\NalPart{pre}{Nallino’s preface}{Nallino\9040\031s preface}\Nal{I}\LCenter{\Nal{III}Pubblicazioni del Reale Osservatorio di Brera in Milano. N. XL. Parte I. (Publications of the Royal Observatory of Brera in Milan, no. XL, part I.)}

\LCenter{\textbf{The Astronomical Work of al-Battānī, or Albatenius, edited in Arabic on the authority of the Escorial codex, translated into Latin and furnished with notes by Carlo Alfonso Nallino.}}

\LCenter{Part One. The translation of the chapters, with a commentary.}

\LCenter{Milan: on sale at Ulrico Hoepli's, bookseller to the King, in the Galleria De Cristoforis, nos. 58–63. 1903.}

\LCenter{\Nal{IV}Rome 1903. — Printed by C. De Luigi.}

\LCenter{\Nal{V}To my excellent parents, never mindful and grateful enough, I give and dedicate this.}

\setcounter{footnote}{0}\NHead{P01}{Preface}{Preface}

\Nal{VII}§ 1, \emph{The life of al-Battānī}: I. the Arabic witnesses to al-Battānī's life; II. observations on the Arabic witnesses. — § 2, \emph{The minor writings of al-Battānī}: I. on the ascensions between the cardines; II. on the amounts of the applications; III. the commentary on the Tetrabiblos. — § 3, \emph{Spurious writings}: I. a compendium of Archimedes; II. on the instruments of observation; III. a compendium of the Almagest; IV. a commentary on the Centiloquium; V. on the planets and the ascendant; VI. the little Almagest; VII. three small astrological works. — § 4, \emph{The astronomical work}: I. the name and the date of the work; II. what posterity thought of al-Battānī; III. our own judgment of the astronomical work; IV. al-Battānī's trigonometry; V. the translations of the astronomical work (the Latin of Robert of Chester, the Latin of Plato of Tivoli, the Spanish of an unknown author); VI. the Arabic codices; VII. how I have edited al-Battānī's work and translated it into Latin. Conclusion.

\LCenter{\textbf{§ 1. The life of al-Battānī.}}

I. \emph{The Arabic witnesses to al-Battānī's life.} — Whoever would tell the life of al-Battānī has, even today, hardly any other Arabic sources to help him than those that D. Chwolsohn\PrNote{1}{VII}{\emph{Die Ssabier und der Ssabismus}, St. Petersburg 1856, vol. I, pp. 611–15.} and M. Steinschneider\PrNote{2}{VII}{\emph{Vite di matematici arabi tratte da un'opera inedita di} B. Baldi, \emph{con note di} M. Steinschneider, in Bullettino di bibliografia e di storia delle scienze matematiche e fisiche, vol. V, Rome 1872, notes pp. 450–458. The book was also published twice separately: first in 1873 (108 pp.), without any change; then in 1874 (100 pp.), in which edition some things were corrected and some left out, others added, and very few printed wrongly. I shall indicate this second edition by the siglum \emph{extr.}; Steinschneider's notes concerning al-Battānī are on pp. 26–31. Moreover, Steinschneider meant only to illustrate Baldi's text; therefore he did not set out everything that the Arabs related about al-Battānī. — The life and writings of our author are told very briefly by C. Brockelmann, \emph{Geschichte der Arabischen Litteratur}, Berlin 1898–1902, vol. I, p. 222, and by H. Suter, \emph{Die Mathematiker und Astronomen der Araber und ihre Werke}, Leipzig 1900, pp. 45–47, no. 89 (cf. his \emph{Nachträge und Berichtigungen}, in Abhandlungen zur Geschichte der mathematischen Wissenschaften, fasc. XIV, Leipzig 1902, p. 164).} used; but with new aids gathered, some of what the Arabs have handed down can be understood, or even emended, more correctly than those two most distinguished men managed to do. And al-Battānī's writings are now known to us far better and more surely.

\Nal{VIII}Two Arab writers above all have handed down information about al-Battānī to us, namely al-Nadīm\PrNote{1}{VIII}{\emph{Kitāb al-Fihrist mit Anmerkungen herausgegeben von} G. Flügel, Leipzig 1871–1872, vol. I, p. 279; \emph{Das Mathematiker-Verzeichniss im Fihrist des} an-Nadīm \emph{übersetzt von H. Suter}, in Abhandl. z. Gesch. der Mathematik, fasc. VI, Leipzig 1892, p. 35. — He wrote towards the end of the fourth century of the Hijra.} and Ibn al-Qifṭī\PrNote{2}{VIII}{In the unpublished «\emph{History of the learned}»; the passage on al-Battānī in Arabic and Latin in M. Casiri, \emph{Bibliotheca Arabico-Hispana Escurialensis}, Madrid 1760–70, vol. I, p. 344, and, with some additions from the Paris codices of the work, in Sédillot, in the preface to the text of Ulugh Beg, pp. xxxi–ii. I have also collated the codex kept at Rome in the Library of the Royal Academy of the Lincei. — The author died on 13 Ramaḍān 646 (30 Dec. 1248).}. They relate this\PrNote{3}{VIII}{What Ibn al-Qifṭī alone has is printed in italic, or sloping, letters; what al-Nadīm alone has is enclosed in angle brackets < >; what I add to make the sense clearer is contained in square brackets [ ].}:

«Abū ʿAbd Allāh Muḥammad ibn Jābir ibn Sinān <al-Raqqī> al-Ḥarrānī, known [by the surname] al-Battānī, \emph{one of the illustrious [men] in observing the stars, and of the leaders in the science of geometry and of astronomy, in the knowledge of the stars, in the art of astrology. He has a famous astronomical work}\PrNote{4}{VIII}{In Arabic \emph{zīj}; cf. what I shall say in § 4, no. I, dealing with this work.}, \emph{in which are contained the observations of the sun and the moon made by him and the correction of their motions as laid down in the book of Ptolemy entitled the Almagest. In this [work] he sets out the motions of the five wandering stars, according to the corrections he was able to make, together with the other computations of the celestial sphere that are needed.}

«\emph{Part of his observations, which he mentions in the astronomical work, were in the year 267 of the Hijra}\PrNote{5}{VIII}{Ibn al-Qifṭī wrongly has 269, because in his source he had found \AR{تسعة} «nine» in place of \AR{سبعة} «seven»: an error very easy and very frequent in Arabic writing. — The year 267 of the Hijra began on 11 Aug. AD 880, according to the usage of the \emph{Arab astronomers}, which I always follow in giving the beginning of the years of the Hijra; according to the civil usage, on 12 August.}, \emph{part in the year 287}\PrNote{6}{VIII}{Beginning 6 Jan. 900.}. \emph{No one is known in Islam who equalled him in observing the stars exactly and in investigating their motions.} A Sabian by origin, from [the city of] Ḥarrān. He began to observe, according to what Jaʿfar ibn al-Muktafī relates\PrNote{7}{VIII}{Abū l-Faḍl Jaʿfar Ibn al-Muktafī, son of the caliph al-Muktafī (289–295 H), very learned in many sciences and in the history of the ancient and the more recent sages. Born in the year 294 (beginning 21 Oct. 906), he died in the month of Ṣafar 377 (June 987); so he was quite young when he questioned al-Battānī. One of al-Nadīm's sources (\emph{Kitāb al-Fihrist}, pp. 16, 275, 269). On him Suter, \emph{Die Mathematiker}, pp. 64–65, no. 142; Ibn al-Qifṭī in Casiri I, 422 and Sédillot pp. xiv and xlvi–vii; Abū l-Faraj, \emph{Taʾrīkh al-duwal}, ed. Ṣālḥānī, Beirut 1890, pp. 306–307.}\footnote{Nallino's Addenda et emendanda (Part I, p. LXX) add that the passage is on pp. 155–56 of J. Lippert's edition of Ibn al-Qifṭī, where Ibn al-Muktafī is said to have died on Tuesday 4 Ṣafar 377; but by the civil reckoning 4 Ṣafar of that year was a Sunday, 5 June 987.}, \emph{[having it] from [al-Battānī] himself}\PrNote{8}{VIII}{\AR{عن لسانه}. In place of these al-Nadīm: «saying that he had asked him, and that he had answered that he had begun.....».}, in the year 264\PrNote{9}{VIII}{Beginning 12 Sept. 877.}, [continuing] until the year 306\PrNote{10}{VIII}{Beginning 13 June 918.}; he set the fixed stars in his astronomical work for the year 299\PrNote{11}{VIII}{Wrong for 267, as I shall show in the notes to vol. II. An error not hard in Arabic writing: \AR{تسعة وتسعين} for \AR{سبعة وستين}.}. He came to Baghdad with [the people called] Banū l-Zayyāt, of the inhabitants of [the city of] al-Raqqa, to seek the return of the taxes exacted from them\PrNote{12}{VIII}{Whether al-Battānī too is denoted by this pronoun is not clear from the Arabic text (\AR{لهم}).} unjustly\PrNote{13}{VIII}{In Arabic \AR{وورد الى بغداد..... في ظلامات كانت لهم}, not rightly understood by our scholars (Casiri: «carried in a litter»!). Cf. Dozy, \emph{Supplément aux dictionn. arabes} II, 291, s. v. \AR{في}; on the particular sense of the word \AR{مَظْلَمَة} or \AR{ظُلَامَة} see the \emph{Glossarium ad Annales} of al-Ṭabarī, p. cccxlii, s. v. \AR{ظلم}.}. Returning from there, he died on the way at Qaṣr al-Jiṣṣ, in the year 317\PrNote{14}{VIII}{Beginning 13 Febr. 929.}. His works are these: \Nal{IX}The astronomical work, in two editions, <the first and the second; the second better than the first>. — The book <of knowing> the ascensions of the signs <in the spaces between the quarters of the celestial sphere>. — \emph{The book}\PrNote{1}{IX}{Al-Nadīm: «And his well-known epistle...». But afterwards, strangely, \AR{عمله} «he composed it (\emph{eum})», as in Ibn al-Qifṭī, in place of \AR{عملها} «he composed it (\emph{eam})»: an error that arose from negligence in transcribing the source, whose \AR{كتاب} «book» he had earlier changed into \AR{رسالة} «epistle». So what Steinschneider and Suter conjectured must be rejected, as I shall show in § 2, no. II.} <of the verification> of the amounts of the applications; he composed it for Abū l-Ḥasan Ibn al-Furāt\PrNote{2}{IX}{The words «he composed it for etc.» are missing in the text of Ibn al-Qifṭī in Casiri, but they are found in the Paris codices (in Sédillot) and in that of the Lincei.}. — \emph{The book of the commentary on the Tetrabiblos of Ptolemy}»\PrNote{3}{IX}{Missing in al-Nadīm, who, however, in another place (p. 268, in Suter's translation p. 20) counts al-Battānī among those who explained the Tetrabiblos.}\footnote{Nallino's Addenda et emendanda (Part I, p. LXX) give the readings of J. Lippert's edition of Ibn al-Qifṭī's \emph{Taʾrīkh al-ḥukamāʾ} (Leipzig 1903), which came out when half of this preface had already been printed: after «known [by the surname] al-Battānī» it adds that in the book of the judge Ṣāʿid al-Andalusī he is called Abū Jaʿfar Muḥammad ibn Sinān ibn Jābir al-Ḥarrānī, a name that Nallino holds to be wrong both in the kunya and in the order of Sinān and Jābir; after «investigating their motions» it adds that he also applied himself to judicial astrology and wrote on it, among other things a book explaining Ptolemy's Tetrabiblos; and it follows the reading of the \emph{Fihrist} given in n. 8. The Addenda are translated with Part I's front matter.}.

What Ibn al-Qifṭī alone has comes, I think, from the universal history entitled \emph{al-Taʿrīf bi-ṭabaqāt al-umam}, whose author is Ṣāʿid al-Andalusī\PrNote{4}{IX}{Born at Almería, in Spain, in the year 420 H (beginning 19 Jan. 1029); a judge at Toledo, in which city he died on 4 Shawwāl 462 (16 July 1070). Very few fragments of that work survive.}; for Ḥājjī Khalīfa quotes from that work of Ṣāʿid the words from «a famous astronomical work» down to «computations of the celestial sphere»\PrNote{5}{IX}{Ḥājī Khalfa, \emph{Lexicon bibliographicum et encyclopaedicum, primum edidit, Latine vertit et commentario indicibusque instruxit G. Flügel}, Leipzig–London 1835–58, vol. III, p. 568, no. 6961. There, in place of \AR{المثبتة} «laid down», less well \AR{المبينة} «explained»; and wrongly \AR{واصلاحه لحركاته} in place of \AR{واصلاحه لحركاتهما} (Ibn al-Qifṭī \AR{واصلاح حركاتها}). — That Ṣāʿid mentioned al-Battānī in his work is attested also by a note to one of the Vienna codices of Ibn al-Qifṭī, in Chwolsohn I, 611, n. 1.}.

From the book of that al-Nadīm derives the life of al-Battānī that Ibn Khallikān took into his biographical lexicon\PrNote{6}{IX}{Ibn Challikan, \emph{Vitae illustrium virorum, edidit F. Wüstenfeld}, Göttingen 1835–42, no. 719; \emph{Wafayāt al-aʿyān}, Cairo, al-Waṭan press, 1299 H, vol. II, pp. 506–508; Ibn Khallikan's \emph{biographical dictionary translated by Mac Guckin de Slane}, Paris–London 1843–71, vol. IV, pp. 317–20. — The author died at Damascus on 26 Rajab 681 (30 Oct. 1282).}: «Abū ʿAbd Allāh Muḥammad ibn Jābir ibn Sinān, of Ḥarrānian origin, \emph{an inhabitant of al-Raqqa}\PrNote{7}{IX}{These words are only in Wüstenfeld's edition.}, al-Battānī, the famous calculator and astronomer, author of the astronomical work [called] the Sabian. He has admirable operations, and observations carried out most accurately. He began to observe in the year 264, [continuing] until the year 306; he set the fixed stars in his astronomical work for the year 299. He was unique in his age in his art; his operations show his great excellence and his vast learning. He died in the year 317, returning from Baghdad, at a place called Qaṣr al-Ḥaḍr\PrNote{8}{IX}{That al-Ḥaḍr \AR{الحضر} is a corruption, in the copy that Ibn Khallikān used, of the true name \AR{الجص} al-Jiṣṣ, I shall show at the end of § 1.}. I have not found that he embraced the Islamic faith; but his name [Muḥammad] shows that he became a Muslim. His writings are these: The astronomical work, in two editions, the first and the second; the second better. — The book of knowing the ascensions of the signs in the spaces between the quarters of the celestial sphere. — The epistle on \emph{the amount of the applications. — The book in which he explained}\PrNote{9}{IX}{So Wüstenfeld's edition and De Slane's English translation. The editions printed in Egypt leave out \AR{فيه}, so that the sense becomes: «The book of the commentary on the four quarters .....».} \emph{the four quarters of the celestial sphere. — The epistle on}\PrNote{10}{IX}{The words printed in italic or sloping letters are found in all the editions; but they plainly arose from a dittography in the codex that Ibn Khallikān had in his hands. This appears more clearly from the Arabic text, in which I enclose in brackets the words to be deleted: \AR{وكتاب معرفة مطالع البروج فيما بين ارباع الفلك ورسالة في ]مقدار الاتصالات وكتاب شرح فيه اربعة ارباع الفلك ورسالة في[ تحقيق اقدار الاتصالات وشرح اربع مقالات بطلميوس.}} the verification of the amounts of the applications. — The commentary on the Tetrabiblos of Ptolemy. \Nal{X}— And other [writings]. [The name] al-Battānī has the vowel \emph{a} after the letter \emph{B}; [but] Abū Muḥammad Hibat Allāh Ibn al-Akfānī\PrNote{1}{X}{Whom De Slane, on the authority of the author of the book \emph{al-Nujūm}, says died in the year 523 (beginning 24 Dec. 1128).} asserts that the vowel is \emph{i}. It is a name derived from B..ttān, a rural district (\AR{ناحية}) of the territory (\AR{من اعمال}) of Ḥarrān\PrNote{2}{X}{There follow some remarks on the history of the very ancient town of al-Ḥaḍr.} ..... In another history I have read that he entered Baghdad, then set out from it, and died on the way, in the year mentioned above, at Qaṣr al-Jiṣṣ\PrNote{3}{X}{All the editions and De Slane's translation have Qaṣr al-Ḥaḍr here and below, as before. But by the words «\emph{in another history I have read} .....» the author plainly meant that he had also found recorded information about al-Battānī differing from what precedes; which certainly does not happen if Qaṣr al-Ḥaḍr is read again. All doubt is removed by the passage of Yāqūt that the author quotes immediately below, which is in fact found in the work: Jacut's \emph{Moschtarik, das ist Lexicon geographischer Homonyme, herausgegeben von F. Wüstenfeld}, Göttingen 1846, p. 348. — The celebrated geographer Yāqūt died on 20 Ramaḍān 626 (12 Aug. 1229).}. Yāqūt al-Ḥamawī says in his book entitled \emph{al-Mushtarik}: Qaṣr al-Jiṣṣ, near Sāmarrā, one of the palaces built by al-Muʿtaṣim. — God most high knows [all things] better».

Abū l-Fidāʾ, the famous writer of history and geography, who met his last day on 23 al-Muḥarram 732 (26 Oct. 1331), follows Ibn Khallikān in the \emph{Annals}, under the year 317, but he seems to have had the astronomical work in his own hands\PrNote{4}{X}{Of the Constantinople edition, printed in 1286 H, vol. II, p. 79, which C. Schiaparelli most kindly supplied to me. In Reiske's edition (Abulfedae \emph{Annales Muslemici, Arabice et Latine opera et studiis J. J. Reiskii}, Copenhagen 1784–94, vol. II, p. 358) the words printed in italics (\AR{واسمه يدلّ على اسلامه وكذلك خطبته في زيجه قال ابن خلكان ولم اعلم انه اسلم و}) are missing; but they are found also in the codex of the Annals kept in the National Library of Turin (no. 57 of my Catalogue), which I. Pizzi very kindly examined at my request.}: «In this year [317] died Muḥammad ibn Jābir ibn Sinān, of Ḥarrānian origin, al-Battānī, the famous calculator and astronomer, author of the astronomical work [called] the Sabian. \emph{His name shows that he became a Muslim; so does his preface to the astronomical work. Ibn Khallikān says: I have not found that he embraced the Islamic faith.} He has observations carried out most accurately. He began to observe in the year 264, [continuing] until the year 306; he set the fixed stars in his astronomical work for the year 299. His astronomical work is in two editions, the first and the second; the second better. Al-Battānī, with \emph{a} after \emph{B} (or with \emph{i}, as others say), is a name derived from B..ttān, which is a rural district of the territory of Ḥarrān».

Of no importance, and drawn from Ibn al-Qifṭī, is what Abū l-Faraj (Barhebraeus) relates in the \emph{History of the Dynasties}\PrNote{5}{X}{Ed. Ṣālḥānī p. 274. — The author died in the city of Marāgha, near the lake of Urmia, on 6 Jumādā II 685 (30 July 1286).}: «In the year 317 died Muḥammad ibn Jābir ibn Sinān Abū ʿAbd Allāh al-Battānī, one of the famous men in the observation of the stars. No one is known in Islam who attained his excellence in observing the stars exactly and in investigating their motions. A Sabian by origin, from [the city of] Ḥarrān».

Lastly al-ʿAynī, who died at Cairo on 4 Dhū l-Ḥijja 855 (28 Dec. 1451), copied almost all Ibn Khallikān's words into his unpublished chronicle \emph{ʿIqd al-jumān}, according to Chwolsohn I, 615.

All the authors mentioned so far seem to flow from a single old source. Two others, who however say almost nothing new, perhaps have a different origin: \Nal{XI}namely Ẓahīr al-Dīn ʿAlī ibn Abī l-Qāsim al-Bayhaqī, in the \emph{Taʾrīkh ḥukamāʾ al-islām}, «history of the sages of Islam»\PrNote{1}{XI}{Fol. 9v–10r of the Berlin codex (Ahlwardt, \emph{Verzeichniss}, vol. IX, p. 457, no. 10052).}, written a little after 553 H (beginning 1 Febr. 1158), and, in the seventh century of the Hijra (the thirteenth AD), Muḥammad ibn Maḥmūd al-Shahrazūrī in the \emph{Nuzhat al-arwāḥ wa rawḍat al-ifrāḥ}, «the delight of the souls and the gardens of joy»\PrNote{2}{XI}{Fol. 146r–v of the Berlin codex (Ahlwardt IX, 459, no. 10055).}. Both are unpublished; the passages on al-Battānī, which I had found to be in them from Ahlwardt's great catalogue of the Arabic codices of Berlin, Dr. Eugen Mittwoch very kindly transcribed for my use. What ʿAlī al-Bayhaqī alone has I enclose in the text in angle brackets < > and print in italics in the translation; the vowels come from me, not from the codices:

\LArab{محمد بن جابر البتاني <هو محمد بن جابر بن سنان بن ثابت بن قرة الحراني> صاحب الرصد المشهور بعد ايّام المأمون وكان <حكيماً> عارفاً بتفاصيل أَجْزاء علوم الحكمة وقد انفق اموالاً في الرصد وبتان قرية <في حدود > حرّان واليها يُنْسَب <محمد بن جابر ومما نُقلَ عنه كُدُورة العمر في جار السَّوْء والولد العاقّ والمرأَة السَّيِّئة الأخلاق وقال اشياءُ لا يُسْتَقَلّ قليلُها الدَّيْن والعداوة والمرض>}

«Muḥammad Ibn Jābir al-Battānī, \emph{that is, Muḥammad ibn Jābir ibn Sinān ibn Thābit ibn Qurra al-Ḥarrānī}\PrNote{6}{XI}{Al-Bayhaqī plainly confuses Sinān, al-Battānī's grandfather, with Sinān the son of Thābit ibn Qurra, physician, astronomer and mathematician, who died 14 years after al-Battānī!}, master of the most famous observatory\PrNote{7}{XI}{That \AR{رَصَد} is used in this sense is gathered well enough from the passages cited by Dozy, \emph{Supplément aux dictionn. arabes}, I, 533a, from al-Kutubī, \emph{Fawāt al-wafayāt}, 2nd ed., Būlāq 1299 H, vol. II, p. 151 (in the life of Naṣīr al-Dīn, where for \AR{برجيس} and \AR{البيناني} restore \AR{ابرخس} and \AR{البتاني}), and from Ḥājjī Khalīfa III, pp. 465–70, nos. 6460 ff.}, after the age of al-Maʾmūn. He was \emph{a sage}, versed in distinguishing finely the parts\PrNote{3}{XI}{Al-Bayhaqī \AR{اجراء}.} of the disciplines of philosophy\PrNote{8}{XI}{\emph{Al-ḥikma} is philosophy in the widest sense, namely speculative and natural; cf. Ali Dschordschani, \emph{Definitiones, ed. G. Flügel}, Leipzig 1845, p. 96; al-Tahānawī, \emph{Kashf iṣṭilāḥāt al-funūn}, Constantinople 1317 H ff., introduction pp. 41–47. The \emph{parts} of the sciences are their object (\emph{mawḍūʿ}), the single questions (\emph{masāʾil}) and the fundamental principles (\emph{mabādiʾ}); see al-Tahānawī, introd. pp. 8–14.}. He spent riches on the observatory. Battān is a village \emph{in the territory}\PrNote{4}{XI}{In place of these al-Shahrazūrī \AR{من قرى}.}\PrNote{9}{XI}{Al-Shahrazūrī: «among the villages».} of Ḥarrān; from it \emph{Muḥammad ibn Jābir}\PrNote{5}{XI}{In place of these al-Shahr. \AR{الشيخ الفاضل}; he does not have the rest.}\PrNote{10}{XI}{Al-Shahrazūrī: «the distinguished man». He does not have what follows.} took his relative name. \emph{Among the things that are reported [as said] by him: The affliction of life lies in a disobedient son, a bad neighbor and a woman of harsh nature.}\footnote{The print has «a woman of evil character»; Nallino's Addenda et emendanda (Part II, p. XVI) prefer «a woman of harsh nature», after the Glossarium to al-Ṭabarī, p. CCXXXI.} \emph{He said [also]: There are things whose small quantity is never reckoned little: debt, enmity, disease}».

Whether these sayings come from al-Battānī, or whether ʿAlī al-Bayhaqī rather, as at the beginning of the life, confused our author with another man, I do not venture to judge.

II. \emph{Observations on the Arabic witnesses.} — It remains for us to illustrate these Arabic testimonies, sometimes also bringing emendations and additions to them.

A few remarks on Arabic proper names must be made first\PrNote{11}{XI}{The matter is neither small nor easy; I set out only what we need. See Garcin de Tassy, \emph{Mémoires sur les noms propres et les titres musulmans}, in Journal Asiatique, ser. V, vol. 3, 1854, pp. 422–510 (printed again at Paris in 1878, much enlarged); T. E. Colebrooke, \emph{On the proper names of the Muhammadans}, in Journal of the R. Asiatic Society, New Series, vol. XI, 1879, pp. 171–237; likewise the Arabic commentaries on the grammatical book \emph{Alfiyya}, chapter \AR{العَلَم}.}. Among the Muslims parents give their children \emph{names}, or \emph{first names (ism)}, of which the number is small; those in more frequent use hardly reach a hundred. \Nal{XII}Surnames, or family names, are almost entirely lacking; in their place the \emph{father's name}, often also that of the grandfather, the great-grandfather, the great-great-grandfather, etc., is usually given. So in our astronomer's case: Muḥammad (which is the first name), son (\emph{ibn}) of Jābir, son of Sinān. Moreover, what the Arabs call the \emph{kunya}, a name compounded with the word \emph{Abū} «father»\PrNote{1}{XII}{Far more rarely with the word \emph{ibn} «son».}, is not rarely added for adults; so in our author's case: Abū ʿAbd Allāh «father of ʿAbd Allāh», probably because his first son was named ʿAbd Allāh\PrNote{2}{XII}{Sometimes the kunya is given only as an honor: \emph{Abū l-Makārim} «father of noble deeds», \emph{Abū l-Faḍl} «father of liberality», \emph{Abū l-Futūḥ} «father of victories», etc.}. Finally, \emph{relative names (nisba)} are also used, derived from the names of regions, cities, tribes, crafts, etc., as gentile, patronymic or possessive names; they are formed with the suffix \emph{-ī}, more rarely \emph{-ānī}, \emph{-āwī}. So in our author's case al-Ḥarrānī indicates a man who came from the city of Ḥarrān, or was born in it, or lived in it; similarly al-Raqqī designates a man connected in any way with the city of al-Raqqa. One man can take several \emph{nisbas}, as happened with our author (al-Ḥarrānī, al-Raqqī, al-Battānī, al-Ṣābiʾ). Sometimes a son also takes his father's nisba, even when it does not well suit him.

The relative name, or nisba, al-Battānī I do not find explained by the writers of the first five centuries of the Hijra. In the sixth century Ibn al-Akfānī, a man most eminent in the knowledge of the sacred traditions (\emph{muḥaddith}), asserts that the name is to be pronounced al-Bittānī, against the common reading\PrNote{3}{XII}{On the testimony of Ibn Khallikān, already quoted, of Yāqūt, whom I shall cite in n. 5, and of the lexicon \emph{Tāj al-ʿarūs}, vol. IX, p. 134. Cf. also the life of al-Battānī in Abū l-Fidāʾ.}; but I do not know whether he also taught where it came from. — In the same century al-Samʿānī\PrNote{4}{XII}{He died in the month of Rabīʿ I 562 (January 1167).}, in his very famous but still unpublished lexicon of relative names, does not mention al-Battānī, as I am told by the distinguished scholar de Rosen, who at my request most kindly went through the St. Petersburg codex of the lexicon.

But from the middle of the same sixth century of the Hijra there are some who think that the name Battānī is derived from a certain rural district \emph{Battān}, in the region of Ḥarrān. The first is ʿAlī al-Bayhaqī, as we have seen on p. xi. Afterwards Yāqūt, in his great geographical lexicon\PrNote{5}{XII}{Jacut's \emph{geographisches Wörterbuch herausgegeben von F. Wüstenfeld}, Leipzig 1866–73, vol. I, p. 487. — On the author's date see above, p. x, n. 3.}, writes: «Battān, one of the rural districts (\AR{نواحي}) of Ḥarrān. From it took his name Muḥammad ibn Jābir al-Battānī, author of the astronomical work, whom Ibn al-Akfānī records with the vowel \emph{i} after the \emph{b}\PrNote{6}{XII}{In the compendium of this geographical lexicon entitled \emph{Marāṣid al-iṭṭilāʿ}, made by Ṣafī al-Dīn ʿAbd al-Muʾmin ibn ʿAbd al-Ḥaqq (d. 739, beginning 19 July 1338): «B..ttān, one of the rural districts of Ḥarrān» (\emph{Lexicon geographicum cui titulus est} \AR{مراصد الاطّلاع} \emph{Arabice ed. T. G. J. Juynboll}, Leiden 1850–64, vol. I, p. 125).}».

Al-Shahrazūrī, Ibn Khallikān and Abū l-Fidāʾ I have already quoted; al-Dhahabī, in his lexicon of the proper names that are easily confused with one another in writing\PrNote{7}{XII}{\emph{Al-Moschtabih, auctore Schamso 'd-din Abu Abdallah Mohammed} ad-Dhahabī, \emph{editus a P. de Jong}, Leiden 1881, p. 56. — The author died on 3 Dhū l-Qaʿda 748, or 4 Febr. 1348.}, says: «Al-Bittānī\PrNote{8}{XII}{Whether the vowel \emph{i} in the printed Arabic text was put by the editor on the authority of the codices I do not know.}. Muḥammad ibn Jābir ibn Sinān al-Ḥarrānī al-Bittānī al-Ṣābiʾ, author of the astronomical work; he died after [the year] 300. Bittān\PrNote{9}{XII}{In the text the letter \emph{B} is furnished with both vowels.} is one of the villages (\AR{قرى}) of Ḥarrān».

Lastly al-Fīrūzābādī, who died on 12 Shawwāl 817 (25 Dec. 1414), has this in his very famous lexicon, the \emph{Qāmūs}, to which I add, within the signs < >, the explanations of the commentary that Murtaḍā al-Zabīdī composed on that lexicon\PrNote{1}{XIII}{\emph{Tāj al-ʿarūs}, Cairo 1307 H, vol. IX, p. 134.}: \Nal{XIII}«B..ttān, with \emph{i} <according to Ibn al-Akfānī> or with \emph{a} <which is the common reading> and a double \emph{t} <in both readings>, a village in Ḥarrān, whence Aḥmad <so in the codices, but rather, according to what is in the \emph{Tabṣīr}\PrNote{2}{XIII}{The title of a lexicon of proper names easily confused with one another, by Ibn Ḥajar al-ʿAsqalānī, d. 28 Dhū l-Ḥijja 852, or 23 February 1449. An unpublished work.} and in the \emph{Muʿjam}\PrNote{3}{XIII}{The title of Yāqūt's great geographical lexicon.}, Muḥammad> ibn Jābir <ibn Sinān al-Ḥarrānī> al-Battānī <al-Ṣābiʾ>, the astronomer <author of the astronomical work; he died after [the year] 800>\PrNote{4}{XIII}{An error of writing (\AR{ثمانمائة}) in place of \AR{ثلاثمائة}, 300, which al-Dhahabī rightly has.}».

But I have questioned the historical and geographical writers of the Arabs in vain about the village or rural district of Battān (Bittān), apart from Yāqūt, just quoted; in vain I have turned over maps and books written by the travelers of our time. The very few things that Yāqūt and the biographers relate about Battān are such as to give room for a strong suspicion that they derived the name of the village, otherwise wholly unknown to them, from the nisba al-Battānī itself; which plainly happened more than once in Yāqūt's lexicon. And because there is no disagreement about al-Battānī's origin from Ḥarrān, they could, by an easy conjecture, place the invented village in the neighborhood of that very famous city. — Besides, nothing prevents us from thinking that Battān was rather a street or a quarter of the city of Ḥarrān, or that the name al-Battānī was taken from the dialect of Ḥarrān. Nor need the nisba Battānī be derived from \emph{Battān}, since it can also be formed from other names, such as \emph{Batt}, \emph{Battā}, \emph{Battāʾ}. I think it wiser to confess our ignorance than to indulge in vain conjectures; it is enough for us that it is quite certain that al-Battānī and his family came from the \emph{region of Ḥarrān}.

Chwolsohn I, 611 put forward another opinion: «According to al-Nadīm and [Ibn] al-Qifṭī he derived his origin from Ḥarrān; but, by the plain testimony of Ibn Khallikān, he lived in al-Raqqa. We, on the contrary, think that he was born in Battān (Batne), lived in al-Raqqa, and was called al-Ḥarrānī only because he was a Sabian; for they [i.e. the Sabians] almost all had that name». Whether our author was a Sabian we shall see below; the rest I consider to rest on error. For Chwolsohn I, 480 thinks that \emph{Battân} is the \emph{Bathnae} or \emph{Batnae} (\Gr{Βάτναι}) of the ancients, a city of Osrhoene, lying about halfway between Edessa (today Ūrfa) and Birejik \AR{بيره‌جك} (on the Euphrates)\PrNote{5}{XIII}{In R. Kiepert's map \emph{Syrien und Mesopotamien} 1 : 850000, sheet I (attached to M. von Oppenheim's work \emph{Vom Mittelmeer zum Persischen Golf}, Berlin 1899–1900), it is at 38° 27′ E of Greenwich, 36° 58′ N. Its position was given wrongly before, on Černík's map.}; founded by the Macedonians, taken by Trajan in AD 116. It was very famous among the Syrians under the name \RtoL{\Wd{SY}{ܒܰܛܢܳܢ}} \emph{Baṭnān}\PrNote{6}{XIII}{The Syrians called the territory of the city \emph{Srūg}, whence we often find mentioned among them \emph{Baṭnān d-ba-Srūg} «B. which is in Sarūj», or \emph{Baṭnān da-Srūg} «B. [of the region called] Sarūj»; many examples in J. S. Assemani, \emph{Bibliotheca Orientalis Clementino-Vaticana}, Rome 1719–28, passim. The Arabs gave the name of the territory to the city itself and at the same time to the very wide plain that opens to the south of it.}, called \emph{Sarūj} by the Arabs, today \emph{Eskī Sarūj}. In Isidore of Charax, \emph{Mansiones Parthicae}, ch. III\PrNote{7}{XIII}{\emph{Geographi Graeci minores ed. Miller}, Paris 1849, vol. I, p. 246.}, the fort \Gr{Κοραία ἡ ἐν Βατάνῃ} is mentioned, where \Gr{Βατάνη}, the name of the town, seems to have been transferred to its territory\PrNote{8}{XIII}{What the fort \Gr{Κοραία} was is unknown. Mannert thought it was \Gr{Κάρραι}, i.e. Ḥarrān; Ritter, \emph{Erdkunde} vol. X, pp. 1118–19, puts it near Sarūj, without determining its position exactly.}; one of the codices has \Gr{Βιτάνῃ}. This was the reason why Chwolsohn took Battān to be Batnae. \Nal{XIV}But on how slippery a foundation such an opinion rests appears at once from this, that the genuine form of the name, used by the Syrians, was \emph{Baṭnān}, from which the Arabic \emph{Battān} could in no way arise; for the Syriac \emph{ṭ} \RtoL{\Wd{SY}{ܛ}} was never turned by the Arabs into \emph{t} \AR{ت}, whether Syriac words were taken into Arabic through common speech or through the writings of learned men\PrNote{1}{XIV}{There is also a difficulty in the first \emph{n}, which is lost. — Another argument against Chwolsohn's opinion, of far less weight yet not useless, is that the town of Sarūj is said to have been very flourishing in al-Battānī's time too; he would hardly, then, have passed it over in the geographical table, vol. II, pp. 37–54, in which many cities no bigger than Sarūj are listed, if he had been born there. Ḥarrān, on the other hand, from which he at least undoubtedly derived his origin, he not only did not pass over (vol. II, p. 41, no. 152), but he chose to construct a special table of oblique ascensions for its latitude (vol. II, p. 67).}.

Nothing certain is known of al-Battānī's boyhood or of his domestic affairs. I do not doubt that he was born before the year 244 H (beginning 18 Apr. 858), since he had already begun to observe in the year 264 and three years later had completed some of his chief observations. His father seems to have been the Jābir ibn Sinān al-Ḥarrānī\PrNote{2}{XIV}{Which Flügel first happily conjectured, in his note to al-Nadīm (vol. II, p. 135). Bailly is altogether wrong, \emph{Histoire de l'astronomie moderne}, Paris 1779, vol. I, p. 592: «On imagine que ce Geber, de qui il est fils, est le fameux Geber, le pere des Alchimistes... Si le pere eut une certaine célébrité, le fils en a une plus réelle et plus solide» (one imagines that this Geber, whose son he is, is the famous Geber, the father of the alchemists... If the father had a certain celebrity, the son has a more real and more solid one).} who is mentioned by al-Nadīm, p. 284 (Suter's translation p. 42), among the famous makers of astronomical instruments\PrNote{3}{XIV}{Al-Nadīm I, 284 (Suter's translation 41–42) lists nine of them who were from Ḥarrān; for al-Ṣūfī, ed. Schjellerup, p. 31, shows that ʿAlī ibn ʿĪsā al-Asṭurlābī too must be counted among them. — Steinschneider, \emph{Arabische Mathematiker und Astronomen}, in Orient. Litteratur-Zeit., vol. V, 1902, cols. 3–5, mentions only eight, leaving out ʿAlī ibn ʿĪsā.}. It is therefore no wonder that al-Battānī, perhaps taught the rudiments of the science by his father himself, not only attained the greatest excellence in observing the stars but also devised a new and very convenient armillary sphere.

Ḥarrān\PrNote{4}{XIV}{On the right bank of the river Belīkh (the citadel, however, on the left). On R. Kiepert's map, 39° 8′ E of Greenwich, 36° 53′ N; al-Battānī's latitude (36° 40′) is already in al-Khwārizmī, and the same in the later geographers of the Arabs. On the city as it exists today, having lost its old size and glory, see Ritter, \emph{Erdkunde}, vols. X (1843) and XI (1844) passim; G. P. Badger, \emph{The Nestorian and their rituals}, London 1852, vol. I, p. 340 ff.; E. Sachau, \emph{Reise in Syrien und Mesopotamien}, Leipzig 1883.}, \emph{Ḫarrān} in the Assyro-Babylonian cuneiform inscriptions, \emph{Ḥārān} in the Old Testament and in the books of the Syrians, called \emph{Carrhae} (\Gr{Κάρραι}) by the Romans, was once a very famous city, from the most ancient times the chief seat of the cult of the god \emph{Sīn}, that is, the moon\PrNote{5}{XIV}{As now appears from the cuneiform inscriptions, his wife Ningal, his daughter Ištar (or Malkatu), his son Nusku and other minor gods were also worshipped at Ḥarrān in the most ancient times.}; it stubbornly resisted the Christian religion, and for this reason it was often called by the Syrians \emph{mdītta d-ḥanpāyē} or \emph{d-ḥanpē}, «the city of the pagans». Full of Greek learning and abounding in very learned men and in the most liberal studies, it kept the cult of the pagan gods even in the first four centuries after the Hijra\PrNote{6}{XIV}{See Chwolsohn's work, already cited, in which the Greek, Latin, Syriac, Arabic and Jewish testimonies on the religion of the people of Ḥarrān are collected with the greatest care. It is no wonder that some things must now be judged otherwise, since our age has made great progress in oriental studies since Chwolsohn's book was published; yet that most distinguished man was the first to remove the altogether incredible confusion in which learned men were entangled concerning the Sabians, the Sabaeans and the Mandaeans.}, while its learned men professed metaphysical doctrines in which Oriental and Greek elements were mixed together, as among the Gnostics and the Alexandrian philosophers\PrNote{7}{XIV}{Cf. also Dozy, \emph{Nouveaux documents pour l'étude de la religion des Harraniens, mémoire posthume achevé par} De Goeje, in Actes du 6$^{\text{me}}$ Congrès international des Orientalistes, 2$^{\text{e}}$ partie, section sémitique, Leiden 1885.}; \Nal{XV}the people of Ḥarrān, however, from the year 215 H, AD 830, so that they might profess their religion freely on paying only the yearly tribute (\emph{jizya}) that Muslim law imposes on the «people of the book»\PrNote{1}{XV}{So the Christians, the Jews and the Ṣābiʾūn are called in the Qurʾān, because they possessed books revealed by God. If they pay tribute to the Muslims, they cannot be forced to embrace the Islamic faith.}, declared by a most audacious fraud that they were \emph{Sabians}, not pagans. For the Sabians (\emph{Ṣābiʾ}, pl. \emph{Ṣābiʾūn}), who are counted in the Qurʾān among the «people of the book», differed entirely from the people of Ḥarrān\PrNote{2}{XV}{Even now H. Winckler wrongly confuses the Sabians of the Qurʾān with the ancient people of Ḥarrān, \emph{Arabisch-semitisch-orientalisch, kulturgeschichtlich-mythologische Untersuchung}, Berlin 1901–02, p. 90 (= Mitteilungen der vorderasiatischen Gesellschaft, VI Jahrg., 1901, fasc. IV and V).}: they were Elkesaites and Mandaeans, both sects of Gnostics who lived mainly in Babylonia and had taken over many pagan, Jewish, Christian and Persian rites together\PrNote{3}{XV}{The doctrines of the books of the Mandaeans were collected by W. Brandt, \emph{Die Mandäische Religion, ihre Entwickelung und geschichtliche Bedeutung}, Leipzig 1889, and \emph{Mandaeische Schriften übersetzt und erläutert}, Göttingen 1893; the name \emph{Mandāyī} (pl. \emph{Mandāyē}) means the followers of the «knowledge of life» (\emph{mandā d-hayyē}, \Gr{γνῶσις ζωῆς}). Today they are called in Arabic \emph{Ṣubbī}, pl. \emph{Ṣubba} (cf. the plurals \AR{الصبَاء} and \AR{الصُّبَاة} already in the Glossary to the \emph{Annales} of al-Ṭabarī, p. cccxxi, s. v. \AR{صبأ}), or \emph{Yaḥyāwī}, pl. \emph{Yaḥyāwiyya}; they live in some villages of southern Mesopotamia (al-ʿImāra, al-Qurna, al-Baṣra, Sūq al-Shiyūkh, al-Nāṣiriyya, etc.), hardly reaching the number of 2000, and a few also in the cities of al-Muḥammara and al-Ḥuwayza in Khūzistān. Those who were in the cities of Dizfūl and Shushtar migrated to Mesopotamia 14 years ago, harassed by the Persians. The best account of their present sacred institutions and customs (not, however, of their history) is given by Father Anastās al-Karmalī, \emph{al-Ṣābiʾa aw al-Mandāʾiyya}, in the Arabic periodical al-Mashriq, vol. III, 1900, pp. 486–89, 680–85, 777–85, vol. IV, 1901, pp. 400–06, 550–54, 684–89, 779–84, 924–30, 1121–1126, vol. V, 1902, pp. 307–11, 392–96, 488–97, who corrects many errors into which N. Siouffi had fallen, \emph{Etudes sur la religion des Soubbas ou Sabéens, leurs dogmes, leurs moeurs}, Paris 1880.}. That even the oldest commentators of the Qurʾān did not know what these Sabians really were is very clear from al-Ṭabarī, \emph{Jāmiʿ al-bayān fī tafsīr al-Qurʾān}, Cairo (al-Maymaniyya press), 1319 H ff., vol. I, pp. 242–243; which made it less difficult for the people of Ḥarrān to lead the caliph himself into error.

Because among the names given to al-Battānī there is also the epithet Sabian (\emph{al-Ṣābiʾ}), some, both Arabs and our own scholars\PrNote{4}{XV}{Reiske, in the additions to the German translation of D'Herbelot's book, \emph{Orientalische Bibliothek}, Halle 1785–90, part I, s. v. Albattani: «Dieser war ein Sabier von Religion, d. h. einer von denjenigen, welche man Johannischristen zu nennen pflegt» (he was a Sabian by religion, that is, one of those whom one usually calls Christians of St John), where he also confuses the Mandaeans (sometimes wrongly called Christians of St John) with the Sabians of Ḥarrān. — J. F. Montucla, \emph{Histoire des mathématiques}, new ed., Paris year VII–X, vol. I, p. 363: «Albatenius n'étoit point un musulman, mais de la religion des Sabéens» (Albatenius was not a Muslim, but of the religion of the Sabians). Reinaud, \emph{La Géographie} d'Aboulféda \emph{traduite}, Paris 1848–83, vol. I (general introduction), p. lxii, asserts with no foundation at all: «Albateny était Sabéen, et malgré son nom de Mohammed, il mourut dans cette religion» (Albateny was a Sabian, and in spite of his name Mohammed he died in that religion). Steinschneider is silent; Chwolsohn I, 611 and 615 inclines to the opinion that he never embraced Islam; Brockelmann I, 222: «war als Ṣābier in Ḥarrān geboren» (was born a Sabian in Ḥarrān); C. Huart, \emph{Littérature arabe}, Paris 1902, p. 294: «était un sabien de Harran» (was a Sabian of Harran); Suter, p. 46, does not venture to assert anything about al-Battānī's religion (but his note \emph{b} rests on a wrong interpretation of the passage of which I spoke on p. viii, n. 13). No one, however, doubts that al-Battānī was born a Sabian.}, have thought him an adherent of the sect of the \emph{Sabians}, although, as we have seen, it had not escaped Ibn Khallikān and Abū l-Fidāʾ that this could hardly be reconciled with the name Muḥammad, which is used only by Muslims\PrNote{5}{XV}{That Christians belonging to the Bogos peoples, in the northern part of the Colony of Eritrea, sometimes use the names Muḥammad and Maḥmūd is indeed attested by C. Conti Rossini, \emph{Tradizioni storiche dei Mensa}, in Giornale della Società Asiatica Italiana, vol. XIV, 1901, p. 86, n. This happens for two altogether peculiar reasons: one, that a few years ago the greatest part of that people embraced the Islamic faith; the other, that they are all so uncivilized that they have only a very slight, and not always correct, notion of their religion, Christian or Muslim.}. \Nal{XVI}The difficulty is resolved if we consider that relative names (\emph{nisba}), as I noted above, are sometimes passed on from father to son\PrNote{1}{XVI}{In the first centuries of the Hijra, names derived from the very ancient Arab tribe from which the forefathers had their first origin were very often handed down.}; al-Battānī, then, could have been called a Sabian not from his own religion but from that of his father and forefathers. There is no lack of examples of men who, though born Muslims, took for this reason the name \emph{al-Naṣrānī} «the Christian», \emph{al-Majūsī} «the Zoroastrian», \emph{al-Isrāʾīlī} «the Israelite». Likewise, in the sixth century H, mention is made of a qāḍī, or Muslim judge, Muḥammad ibn Aḥmad ibn Bakhtiyār ibn ʿAlī ibn Muḥammad ibn Ibrāhīm ibn Jaʿfar al-Mandāʾī\PrNote{2}{XVI}{On him Ibn Khallikān, in the life of al-Ḥarīrī (ed. Wüstenfeld, no. 546, where \AR{المنداني}, and De Slane's translation II, 491–93); cf. Chwolsohn I, 136–37, n. Born in the city of Wāsiṭ on 8 Rabīʿ II 517 (5 May 1123), he died towards the end of the month of Shaʿbān 605 (the beginning of March 1209).}, whose forefathers had already left the religion of the Mandaeans in the fourth century. Lastly, it is not impossible that the name Sabian was given him by later writers for no other reason than that he came from Ḥarrān, whose learned men had for the most part been Sabians until the end of the fourth century of the Hijra.

Someone may perhaps suspect that al-Battānī embraced the Islamic faith late, and so took the name Muḥammad in place of the name given him by his parents. But in that age, as far as we can judge from very many examples, those who embraced Islam did not change their name unless it was wholly repugnant to the Arabic language or to the Muslim religion. That certainly did not happen with the proper names of the people of Ḥarrān; therefore neither Thābit ibn Qurra, nor his son Sinān, nor other Sabians who became Muslims at an advanced age changed their names.

However that may be, the most certain testimony to al-Battānī's Muslim faith is the preface of the astronomical work itself, in which many verses of the Qurʾān are quoted, and the Muhammadan phrases scattered throughout the book, especially at the end of every chapter.

It is known that in the third century of the Hijra, the eighth AD\footnote{The third century of the Hijra (AD 816–913) is the ninth century AD.}, several people of Ḥarrān settled in the city of \emph{al-Raqqa}, and that many of them kept the Sabian religion. Al-Raqqa\PrNote{3}{XVI}{A very ancient city, it seems; at the beginning of the fourth century BC or at the end of the third a Macedonian colony called \Gr{Νικηφόριον}; from the fourth century AD on, until the Muslim empire, it had the name \Gr{Καλλίνικον}. A little to the west of the place where the river Balīkh flows into the Euphrates. — In his translation Plato of Tivoli had written the name correctly, \emph{Aracca}; in the printed editions it is corrupted into \emph{Aracta}.} was at that time a most flourishing city on the left bank of the Euphrates, to which three other towns were so close — \emph{al-Raqqa al-sawdāʾ}, that is, «the black» (on the right bank of the Euphrates), \emph{Wāsiṭ al-Raqqa} and \emph{al-Rāfiqa} — that the aggregate of these four cities was very often designated by the name al-Raqqa. It is mentioned hundreds of times by the historical writers of the eighth, ninth and tenth centuries AD; the caliph Hārūn al-Rashīd (AD 786–809) had built himself a palace there, so as to be able to stay in the city more often, and Chesney saw its ruins in 1836\PrNote{4}{XVI}{Not 1835, as was wrongly printed on p. 226, n. 2, and in vol. II, p. 41, n. 150. A description of the ruins and the history of the city in Ritter, \emph{Erdkunde}, vol. X (Berlin 1843), pp. 1125–48, who also had an unpublished part of Chesney's work in his hands. Very little, but with a picture of the ruins, in Fr. R. Chesney, \emph{Narrative of the Euphrates expedition carried on by order of the British Government during the years 1835, 1836 and 1837}, London 1868, pp. 243–44. On map III attached to Chesney's great but never completed work, \emph{The expedition for the survey of the rivers Euphrates and Tigris}, London 1850, the old rampart of the city appears drawn roughly as a circle, whose circumference at its northernmost point is about 1½ km from the bank of the river. In the eastern part of the city, 0.740 km from the bank, are the ruins of the palace of Hārūn al-Rashīd, 39° 3′ 58.5″ E of Greenwich, 35° 55′ 35″ N. An astronomical observation was made there for one day or two in the month of May 1836 by Murphy (Chesney, \emph{Narrative}, p. 244). — The city, almost deserted around the middle of the nineteenth century, began to flourish again after 1880, so that today it comprises 200 houses and a market, according to Sachau, \emph{Am Euphrat und Tigris, Reisenotizen aus dem Winter 1897–98}, Leipzig 1900, p. 141.}.

\Nal{XVII}That the father of our astronomer too was among those who moved from Ḥarrān to al-Raqqa is not improbable. From the astronomical work itself it is very clear that al-Battānī spent the greatest part of his life in that city. There he observed the heavens over a very long span of years so as to establish the elements of the tables (p. 6, ll. 2–3), adapted to the meridian and the latitude of that city; for many years after he measured the course of the sun most diligently (p. 43), determining the solstices and the equinoxes often, but especially in the years 882 and 883 (pp. 42, 44); in 879–880 he fixed the longitudes of certain fixed stars (p. 124); and lastly, in the years 883 and 891, he observed eclipses of the sun and the moon (pp. 56, 57). — In the year 901, however, he stayed for no short time at \emph{Antioch}, for there, with astronomical instruments too, he was able to observe an eclipse of the sun (23 January) and one of the moon (2 August) (pp. 56, 57).

Where the false report was taken from, which is not rarely spread about by our scholars\PrNote{1}{XVII}{Riccioli, \emph{Almagestum Novum}, Bologna 1651, vol. II, p. xxix: «a ruler of Syria»; Halley, in \emph{Philosophical Transactions}, 1693, vol. XVII, no. 204, p. 915: «he is believed to have been a nobleman, and by some even the prince of his country»; J. F. Montucla, \emph{Histoire des mathématiques}, new ed., Paris year VII–X, vol. I, p. 363: «il fut commandant pour les califes en Syrie» (he was commander for the caliphs in Syria); J. La Lande, \emph{Astronomie}, 3rd ed., Paris 1792, vol. I, p. 123, § 355: «Albategnius, prince arabe, vivoit en 879 et 912» (Albategnius, an Arab prince, lived in 879 and 912); Delambre, \emph{Astron. du moyen âge}, p. 4: «C'était un prince de Syrie dont la résidence était à Aracte ou Racha en Mésopotamie» (he was a prince of Syria whose residence was at Aracte or Racha in Mesopotamia); likewise Fr. Baily, \emph{The catalogues of Ptolemy, Ulugh Beigh etc.}, in Memoirs of the R. Astronomical Society, vol. XIII, London 1843, preface p. 20: «Albategnius was a prince of Syria residing at Aracte in Mesopotamia, about the close of the ninth century; but D'Herbelot considers his origin somewhat low».}\footnote{In the note the print has vol. XIV; Nallino's Addenda et emendanda (Part II, p. XVI) correct it to XIII.}, that al-Battānī was a prince or king of Syria, I do not know; I have never found anything of the kind in the Arabic writers.

That, wholly intent on his studies, he shrank from vain praise and did not pursue the favors of princes may be inferred from what he prescribes on p. 139 for good observers to do; it appears still more from his very great modesty, of which I shall speak in § 4, no. III. Yet that the learned men of his age already held him in high esteem is shown with certainty by the epistle that Ibn al-Furāt had asked of him, by his conversations with Jaʿfar ibn al-Muktafī, and by his observations, already mentioned by Thābit ibn Qurra (see p. 302).

About those Banū l-Zayyāt\PrNote{2}{XVII}{That is, the sons or descendants of a man called al-Zayyāt.} with whom al-Battānī went to Baghdad the authors relate nothing. I think it most probable that they were the family of the very famous Abū Jaʿfar Muḥammad ibn ʿAbd al-Malik ibn Abān al-Zayyāt, often called briefly Ibn al-Zayyāt, who, born of a humble family, but a good poet and a man most eminent in literary studies, was the minister (wazīr) of the caliphs al-Muʿtaṣim (AD 833–842) and al-Wāthiq (842–847), and was put to death by order of al-Mutawakkil on 19 Rabīʿ I 233 H, i.e. 2 Nov. 847\PrNote{3}{XVII}{Besides the historians, cf. \emph{Kitāb al-Fihrist} p. 122; \emph{Aghānī} XX, 46–56 and passim; Ibn Khallikān, ed. Wüstenfeld, no. 706 (Cairo ed., al-Waṭan press, 1299 H, vol. II, pp. 458–63; De Slane's translation vol. III, pp. 249–56); al-Yaʿqūbī, \emph{Kitāb al-buldān}, ed. de Goeje, pp. 257, 262; al-Bīrūnī, \emph{Chronol.} p. 273 (= 265 of the translation); al-ʿĀmilī, \emph{al-Kashkūl}, Cairo 1305, p. 213; Aḥmad b. Yaḥyā b. al-Murtaḍā, \emph{al-Muʿtazilah ed. by T. W. Arnold}, Leipzig 1902 ff., part I, pp. 38–39. In the book \emph{Abulḳâsim ein bagdâder Sittenbild von} Muḥammad ibn Aḥmad Abulmuṭahhar \emph{hrsg. von A. Mez}, Heidelberg 1902, p. 74, written in the first half of the fifth century H, they say to a man who boasts too much: «Do you think you are Ibn al-Zayyāt the vizier?». — His poems (\emph{dīwān}) survive in a codex that once belonged to C. de Landberg and now belongs to \emph{Yale University} in New Haven (North America) (it is missing in Brockelmann).}\footnote{In the note the print has «Princeton»; Nallino's Addenda et emendanda (Part II, p. XVI) correct it to New Haven.}. \Nal{XVIII}His son Abū Mūsā Hārūn ibn Muḥammad ibn ʿAbd al-Malik al-Zayyāt collected poems and narratives with the greatest zeal\PrNote{1}{XVIII}{\emph{Kitāb al-Fihrist} p. 123; \emph{Aghānī} V, 22 (a passage missing in the \emph{Tables alphabétiques}) and IX, 32–33.}; and his great-great-grandson Abū Ṭālib Aḥmad ibn al-Ḥusayn ibn ʿAlī ibn Aḥmad ibn Muḥammad ibn ʿAbd al-Malik al-Zayyāt was a friend of the writer Ibn Waḥshiyya, whose books he handed down\PrNote{2}{XVIII}{Of which the most famous is the \emph{Nabataean Agriculture}, in which, to belittle the Arab race, fabulous things are told of the supreme glory of the «Nabataeans», that is, of the ancient Babylonians. If any credit can be given to the preface, Ibn Waḥshiyya had translated the book from the Syriac language in the year 291 H (beginning 23 Nov. 903) and in the year 318 (beginning 2 Febr. 930) had dictated it to that Abū Ṭālib Aḥmad ibn al-Zayyāt. But Nöldeke, \emph{Noch Einiges über die nabatäische Landwirthschaft}, in Zeitschr. d. deutsch. morgenländischen Gesellschaft, vol. XXIX, 1875, pp. 453–55, thinks it not improbable that the book is pseudepigraphic and that its author is Abū Ṭālib himself. — Long fragments of the work are also in Muḥammad Rāghib Pasha, \emph{Safīnat al-rāghib}, Būlāq 1282, pp. 670–75 (on p. 671 the year is wrongly 271 for 291, i.e. \AR{سبعين} «seventy» in place of \AR{تسعين} «ninety»).}, and a few years younger than al-Battānī.

Already far advanced in age, when 55 lunar years, about 54 solar years, had passed since the time he began to observe, al-Battānī died at a place called \emph{Qaṣr al-Jiṣṣ} or \emph{Qaṣr al-Jaṣṣ}, that is, «Palace of gypsum»\PrNote{3}{XVIII}{G. Le Strange, \emph{Description of Mesopotamia and Baghdad written about the year 900 A. D. by} Ibn Serapion, in Journal of the R. Asiatic Society, 1895, pp. 265 and 266; M. Streck, \emph{Die alte Landschaft Babyloniens nach den arabischen Geographen}, Leiden 1900 ff., p. 211; al-Muqaddasī, ed. de Goeje, pp. 28, 54, 115; Yāqūt, \emph{Muʿjam}, ed. Wüstenfeld, IV, 110; Yāqūt, \emph{al-Mushtarik}, ed. Wüstenfeld, p. 348; \emph{Marāṣid al-iṭṭilāʿ} II, 419. — In Ed. Corn. Vandyck, \emph{Iktifāʾ al-qunūʿ bi-mā huwa maṭbūʿ}, Cairo 1897, p. 243, in a life of al-Battānī drawn from European sources, the name is corrupted into \AR{قلعة جاص}! But how Vandyck disfigures Arabic names in his Arabic books I have shown well enough in the periodical \emph{al-Mashriq}, vol. I, Beirut 1898, pp. 811–12; another error of his about al-Battānī I shall mention below, § 4, no. VI.}. This was one of the palaces that the caliph al-Muʿtaṣim (AD 833–842) had built in the neighborhood of the city of Sāmarrā: a little to the west of the Tigris, on the canal called Nahr al-Isḥāqī, and to the north of the palace called al-Maʿshūq (or, as they say today, al-Maʿshūqa), whose ruins von Oppenheim mentions, \emph{Vom Mittelmeer zum Persischen Golf}, Berlin 1899–1900, vol. II, p. 221. In it, according to certain authors, on 8 Shawwāl 372 (26 March 983), ʿAḍud al-Dawla, the ruler of Persia, was killed by his cousin Bakhtiyār ibn Muʿizz al-Dawla\footnote{In the usual account the roles are the other way round: it was Bakhtiyār (ʿIzz al-Dawla) who was defeated and killed at Qaṣr al-Jiṣṣ by the forces of his cousin ʿAḍud al-Dawla, in Shawwāl 367 (May 978); ʿAḍud al-Dawla died at Baghdad on 8 Shawwāl 372 (26 March 983).}; after that time no mention of the palace, which was probably destroyed, is made by the Arabic writers. — The name \emph{Qaṣr al-Ḥaḍr} in the life written by Ibn Khallikān is nothing but a \emph{taṣḥīf}, as the Arabs say, that is, a corruption in the writing of the source that the famous author had used, in place of Qaṣr al-Jiṣṣ; it arose the more easily because the very ancient town of al-Ḥaḍr\PrNote{4}{XVIII}{\emph{Hatra} in the Roman writers, in the almost desert plain that stretches south of Sinjār and west of the Tigris, on the river Tharthār. Already largely destroyed in the fourth century AD; its notable ruins were described by Ross (1836) and Ainsworth (1840). On the city: Ritter, vol. XI (1844), pp. 466–92; M. Amari in the notes to \emph{Solwan el Mota' ossiano conforti politici di} Ibn Zafer, \emph{versione italiana}, Florence 1851, pp. 324–41; Tabari, \emph{Gesch. der Perser und der Araber übers. v. Th. Nöldeke}, Leiden 1879, pp. 33–34, n.}, though largely destroyed after the coming of Islam, held a notable place in the old histories of the Arabs and was known to everyone, while the other place was, on the contrary, unknown to most. Yet Ibn Khallikān himself admits that he found \emph{Qaṣr al-Jiṣṣ} written in another book\PrNote{5}{XVIII}{Of the error in the editions and in the English translation I have spoken on p. x, n. 3.}; and that this is the true reading is shown, besides the most certain testimony of Ibn al-Nadīm, Ibn al-Qifṭī and Abū l-Fidāʾ, by this very fact, that the word Qaṣr is never found put before the name al-Ḥaḍr, mentioned hundreds of times by the Arabs, and that it is not likely that a man traveling from Baghdad to al-Raqqa, \Nal{XIX}and one far advanced in age, made his way through the ruins of al-Ḥaḍr, which would have been out of the way and, because of the deserts that lie between al-Ḥaḍr and al-Raqqa, extremely difficult.

\LCenter{\textbf{§ 2. The minor writings of al-Battānī.}}

I. \emph{Kitāb maʿrifat maṭāliʿ al-burūj fī mā bayna arbāʿ al-falak} «The book of knowing the ascensions of the signs in the spaces between the quarters of the celestial sphere».

That the scholars of our countries who have written about al-Battānī did not understand what this title meant\PrNote{1}{XIX}{Chwolsohn must be excepted, who does not mention al-Battānī's minor writings.} is no wonder, since in the Arab and Persian astronomers so far published in their own language the same things are designated by another name. De Slane, in his translation of Ibn Khallikān IV, 317, rendered it «knowledge of the rising-places of the zodiacal signs in the interval between the quarters of the sphere», and added this note: «This is perhaps a treatise on the mode of calculating the amplitude of the signs of the Zodiac for every latitude. Such a work would be useful for the history of spherical astronomy»\PrNote{2}{XIX}{Which Jarrett afterwards copied: «Among other works he [i.e. al-Battānī] wrote a treatise on the mode of calculating the amplitude of the Zodiacal signs for every latitude, which would be of use in the history of spherical trigonometry» (Abul Fazl Mubárak i 'Allámí, \emph{The Áín i Akbarí translated from the original Persian by H. Blochmann and H. S. Jarrett}, Calcutta 1873–94, vol. II, p. 4, n. 3).}. — Steinschneider on Baldi, p. 457, n. 17 (Extr. p. 30): «Libro della scienza delle ascensioni dei segni del Zodiaco secondo che sono (?) nei quattro quarti della sfera» (book of the science of the ascensions of the signs of the zodiac according as they are (?) in the four quarters of the sphere); but he plainly did not know what this was, since he had thought that al-Battānī's writing on the applications and the little book on the rising of the triplicities were parts of this book. — Suter, \emph{Die Mathematiker}, p. 46: «Ueber die Kenntniss der Aufgänge der Häuser nach den vier Quadranten der Sphäre» (on the knowledge of the risings of the houses according to the four quadrants of the sphere).

From the title itself it appears most clearly that this little book treats the same subject as chapter LV of the astronomical work (vol. I, pp. 131–34) and the spurious appendix F (p. 149), namely the computation of the astrological \emph{directions}, which I have explained sufficiently on pp. 313–17. Whether he proposed in it a new solution, more in accord with exact geometrical rules than the Ptolemaic one (which is nevertheless sufficient), I do not know; for the little book has not come down to our time. The same problem must also have had a place in al-Battānī's commentary on the Tetrabiblos.

II. \emph{Risāla fī taḥqīq aqdār al-ittiṣālāt} «Epistle on the verification of the amounts of the applications»\PrNote{3}{XIX}{For «amounts», Steinschneider on Baldi, p. 457 (extr. p. 30): «della potenza» (of the power); Suter: «Wirkungen» (effects). But astrological strength or force (\Gr{ἐνέργεια}) is always called \emph{quwwa} by al-Battānī (vol. III, p. 195, ll. 3–15 and passim = vol. I, p. 130); therefore in vol. III, p. 195, l. 8, \emph{qadr} is very plainly distinguished from \emph{quwwa}: \AR{وقوّة الاقدار القويّة} «the force of the stronger amounts». — That \emph{ittiṣālāt} in the astrological sense are not «conjunctions» (as De Slane, Steinschneider and Suter translated) but «applications» (\Gr{συναφαί}) is deduced from chapter LIV itself.}.

This writing too has not come down to us; the title is the same as that of chapter LIV (vol. I, pp. 129–131), which I rendered less barbarously in vol. I, pp. 4 and 129, «on the true amounts of the applications». In it he had perhaps for the first time brought the doctrine of the projection of the rays back to true geometrical principles; for the rest, on the subject of the epistle, cf. my notes, pp. 305–13.

He composed the epistle for Abū l-Ḥasan ʿAlī ibn Muḥammad ibn Mūsā ibn al-Ḥasan Ibn al-Furāt, who, born on 22 Rabīʿ II 241 (9 Sept. \Nal{XX}855), was three times minister of the caliph al-Muqtadir\PrNote{1}{XX}{According to ʿArīb, he held the office of minister from 21 Rabīʿ I 296 to 4 Dhū l-Ḥijja 299, then from 8 Dhū l-Ḥijja 304 to 26 Rabīʿ II 306, and lastly from 20 Rabīʿ I 311 to 9 Rabīʿ I 312. There are small discrepancies in other writers.}, by whose order he was put to death on 13 Rabīʿ II 312 (19 July 924); he greatly favored poets and those who cultivated literary studies. On him especially Weil, \emph{Geschichte der Chalifen}, Mannheim 1846–51, vol. II, pp. 543–56; Ibn Khallikān, ed. Wüstenfeld, no. 498 (Cairo ed., al-Waṭan 1299, vol. II, pp. 79–85); ʿArīb, \emph{Tabari continuatus}, ed. de Goeje, passim between pp. 28 and 121; Ibn al-Athīr, \emph{Annales}, Cairo ed. 1301–02, vol. VIII, passim between pp. 3 and 57; al-Masʿūdī, \emph{Prairies}, vol. VIII, pp. 251, 266, 272–73; al-Nadīm, \emph{Kitāb al-Fihrist}, p. 128, l. 23, 151.

Some\PrNote{2}{XX}{Steinschneider on Baldi, p. 457, n. 17 (extr. p. 30); Suter in his translation of the Fihrist, p. 35 (but on p. 68, n. 211, he did not keep his doubts silent, and in \emph{Mathemat.} p. 46 he distinguished the two little books very well).} have thought that this epistle does not differ from the book of the ascensions of the signs, translating the passage of Ibn al-Nadīm of which I spoke on p. ix, n. 1, thus: «The book of knowing the ascensions of the signs in the spaces between the quarters of the celestial sphere, and it is known [also by the title] his epistle on the verification of the amounts of the applications; he composed it for Abū l-Ḥasan Ibn al-Furāt». They interpreted it so to avoid the difficulty that arises from the masculine pronoun («he composed \emph{it} (\emph{eum})»); but in avoiding Charybdis they fell into Scylla. For to save the reading \AR{عمله} «he composed \emph{it} (\emph{eum})» one would have to change both \AR{تعرف} «is known» (\emph{nota}, feminine) into \AR{يعرف} «is known» (\emph{notus}, masculine), and \AR{رسالته} «his epistle» into \AR{بالرسالة}, as the rules of Arabic grammar would require. My emendation is far more likely; for al-Nadīm had listed al-Battānī's \emph{books} before, and now he adds: «And his \emph{epistle} is also famous, etc.». Ibn al-Qifṭī and Ibn Khallikān confirm my interpretation; and it becomes quite certain if we consider that the book of the ascensions of the signs deals with a question wholly different from the problem of the applications.

III. \emph{Sharḥ al-maqālāt al-arbaʿ li-Baṭlamyūs} «Commentary on the Tetrabiblos of Ptolemy».

That it once existed in the Escorial Library we know from the \emph{Bibliotheca Arabico-Hispana} of Casiri, who described the codex thus, vol. I, p. 399: «Cod. CMLXVI, no. 2: A commentary on the Quadripartitum of Ptolemy, on the judgments of the stars, with tables added. The author is the most distinguished man Mohammad Ben Geber Albategnius». But H. Derenbourg has already noted that the codex is now lost with others, \emph{Les manuscrits arabes de l'Escurial}, Paris 1884, vol. I, p. xxiv; nor could it be found in October 1894, when I was staying at the Escorial. In September 1901, when the Arabic codices were examined again by the librarians, no trace of the book appeared, as Father Pedro Blanco Soto most kindly wrote to me.

It is likely that in this commentary al-Battānī explained above all the mathematical principles of astrology; for the «\emph{tables added}» could have served only for these, and our author seems to have indulged a little in the ravings of judicial astrology.

In the Royal Library of Berlin an Arabic codex is kept, comprising 124 pages and mutilated by the loss of its first leaf, which has this subscription at the end\PrNote{3}{XX}{W. Ahlwardt, \emph{Verzeichniss der arabischen Handschriften der k. Bibliothek zu Berlin}, Berlin 1887–99, vol. V, pp. 273–74, no. 5875. Ahlwardt thinks the codex was written about the year 800 H (AD 1397).}: «Here ends the \emph{book of the Tetrabiblos, the commentary} of al-Battānī\PrNote{4}{XX}{\AR{تم كتاب الاربعا )\LR{sic}( شرح البتاني}.}, by the grace of God. Aḥmad ibn Tamīm wrote it\PrNote{5}{XX}{\AR{علّقه}; on this word Dozy, \emph{Supplément}, vol. II, p. 161.}, giving thanks to God for His benefits and praying for Muḥammad the Prophet», etc. \Nal{XXI}The author of the catalogue judges the book thus: «That this is a commentary on the book of Ptolemy so entitled [i.e. the Tetrabiblos] in no way appears; it seems to be a work standing by itself (\emph{ein selbstständiges Werk}), and is undoubtedly to be regarded only as a new recension (\emph{Bearbeitung}) of the original book, which is difficult to understand. This, as the name itself shows, is divided into four books, of which there is no trace in the codex..... The work comprises many chapters (which, however, lack the name «\emph{chapter}»), marked with no number». So that the book may be judged better, I translate the Arabic headings of the chapters as they are given in Ahlwardt's catalogue, adding the numbers of the corresponding chapters of the \emph{Tetrabiblos} according to the vulgate and according to the Frankfurt edition (cf. p. 305, n. 2):

\Nal{XXII}{\small\LTab{>{\raggedright\arraybackslash}p{106mm}l}{On the strengths (\emph{quwā}) of the planets according to the configurations (\emph{ashkāl}) that they have with the sun & I, 8 = Franc. 6 \\
On the strengths of the four seasons of the year, and on the ages (\emph{asnān}) of living beings & I, 10 = Franc. 8 \\
On the strengths of the four angles\PrMark{1} and of the four places of the horizon & I, 11 = Franc. 8 \\
On the fixed, movable and bicorporal signs\PrMark{2} & I, 12 = Franc. 9 \\
On the association (\emph{ishtirāk}) of the signs in the aspects (\emph{ashkāl}) & I, 14 = Franc. 11 \\
On the masculine and feminine signs, and on their other states & I, 13 = Franc. 11 \\
On the masculine (\emph{tadhkīr}) and feminine sex of the planets according to their position with respect to the sun and also with respect to the horizon\PrMark{3} &  \\
On the almugea, the splendour and the like\PrMark{4} & I, 23 = Franc. 20 \\
On the correspondence (\emph{mushākala}) of the triplicities with the regions of the earth and with the planets & II, 3 = Franc. II, 2 \\
On knowing from the eclipses the things that will happen in the regions of the earth & II, 7 = Franc. 6 \\
On the colors of the eclipses, and on comets & II, 9 = Franc. 8 \\
On knowing the vicissitudes (\emph{aḥwāl}) of the year\PrMark{1} & II, 10–12 = Franc. 9–11 \\
On the significations (\emph{dalāʾil}) that are taken from the meteors (\emph{al-āthār al-ʿalawiyya}) & II, 13 = Franc. 12 \\
The knowledge of the matters of nativities, and the significations to be taken from them & III, 1 \\
The knowledge of the ascending degree for the native & III, 2 \\
On the division of the discourse on nativities (\emph{fī qismat al-qawl ʿalā l-mawālīd}, \Gr{διαίρεσις γενεθλιαλογική}) & III, 3 \\
On both parents & III, 4 \\
On brothers & III, 5 \\
On males and females & III, 6 \\
On the birth of twins & III, 7 \\
On monsters (\emph{fī mushawwahī l-khilaq}) & III, 8 \\
On those who will not be nursed, on those who will not be reared, on those who will be reared & III, 9 \\
On the length of life (\emph{al-ʿumr}, \Gr{περὶ χρόνων ζωῆς}) & III, 10 = Franc. 10–15 \\
On the figure, the form (\emph{ḥilya}) and the temperament of the body of the native & III, 11 = Franc. 16 \\
On the injuries (\emph{ʿilal}) and the diseases (\emph{amrāḍ}) befalling the body of the native\PrMark{2} & III, 12 = Franc. 17 \\
On the quality of the soul in the native & III, 13 = Franc. 18 \\
On the diseases of the soul (\emph{fī l-āfāt al-nafsāniyya}) & III, 14 = Franc. 19 \\
On the fortune (\emph{bakht}) of the native as to riches & IV, 1 = Franc. IV, 2 \\
On the fortune of the native as to rank (\emph{ḥiẓwa}) & IV, 2 = Franc. 3 \\
On the quality of the profession and the craft of the native (\emph{fī ḥāl ṣināʿat al-mawlūd wa-ʿamalihī}) & IV, 3 = Franc. 4 \\
On children & IV, 5 = Franc. 6 \\
On friends, enemies and slaves & IV, 6 = Franc. 7–8 \\
On living abroad (\emph{ghurba}) and on journeys & IV, 7 = Franc. 9 \\
On the kind of death of the native (\emph{fī maniyyat al-mawlūd}) & IV, 8 = Franc. 10 \\
On the division of the times that belong to [the life of] the native (\Gr{περὶ χρόνων διαιρέσεως}) & IV, 9 = Franc. 11 \\}}\PrText{1}{XXI}{\emph{Zawāyā}; but in al-Battānī's astronomical work they are only called \emph{awtād} «pegs».}\PrText{2}{XXI}{The fixed signs, \Gr{ζώδια στερεά}, \emph{burūj thābita}, are Taurus, Leo, Scorpio, Aquarius; the movable, \Gr{τροπικά}, \emph{munqaliba}, Aries, Cancer, Libra, Capricorn; the bicorporal or common, \Gr{δίσωμα}, \emph{dhawāt al-jasadayn}, Gemini, Virgo, Sagittarius, Pisces.}\PrText{3}{XXI}{Perhaps the second part of the preceding chapter.}\PrText{4}{XXI}{In the Greek \Gr{περὶ ἰδιοπροσώπων καὶ λαμπηνῶν καὶ θρόνων} (var.: \Gr{τῶν τοιούτων}) «on [planets] having their own peculiar face, on royal chariots and thrones (var.: and the like)». According to Ptolemy, a planet has its own peculiar face, that is, is \Gr{ἰδιοπρόσωπος}, when it keeps towards the sun or the moon the same configuration (\Gr{σχηματισμός}) that its domicile (\Gr{οἶκος}) has towards their domiciles; as, for example, Venus when it is distant from the luminaries by a sextile aspect, an evening star from the sun, a morning star from the moon, for so their domiciles are placed. The Arabs rendered this \Gr{ἰδιοπροσωπία} \emph{al-muwājaha}, «to be face to face with someone», whence among the astrologers of the Middle Ages «\emph{almugea, the seeing of each other face to face, to see face to face}». — The brightness or splendour (\emph{al-ināra}, whence in the Latin translation of the Tetrabiblos from the Arabic «\emph{alchinara}») stands for the Greek \Gr{λαμπήνη}, that is, a chariot or royal carriage. «\emph{And} [the planets] \emph{are said to be in their royal chariots and thrones and the like} [excellences] when they are joined in fellowship, in two or more of the ways set out above, with the places in which they are found. For because then their efficacy is most increased, by the likeness and the help of the homogeneous familiarity of the signs, therefore they are said \emph{to sit on their thrones} and \emph{to shine}» \Gr{ἐν λαμπήναις δὲ ἰδίαις λέγονται εἶναι καὶ θρόνοις καὶ τοῖς τοιούτοις, ὅταν κατὰ δύο ἢ κατὰ πλείους τῶν προεκτεθειμένων τρόπων συνῳκειωμένοι τυγχάνωσι τοῖς τόποις ἐν οἷς καταλαμβάνονται. τότε γὰρ μάλιστα τῆς δυνάμεως αὐτῶν αὐξανομένης πρὸς ἐνέργειαν διὰ τὸ ὅμοιον καὶ συμπρακτικὸν τῆς τῶν δωδεκατημορίων ὁμοφυοῦς οἰκειώσεως, ἰδιοθρονεῖν καὶ λάμπειν λέγονται}. So Ptolemy, with whom Hephaestion of Thebes agrees. In translating the title of the chapter the Arabic translator plainly derived the word \Gr{λαμπήνη} from the verb \Gr{λάμπειν} «to shine», which occurs at the end of the passage quoted; that he interpreted the words \Gr{ἐν λαμπήναις δὲ ἰδίαις λέγονται εἶναι καὶ θρόνοις} otherwise appears from both Latin translations from the Arabic: «in the place \emph{of its joy and honor}». The word seems to have been obscure even to the ancients; a certain scholiast on the Tetrabiblos: \Gr{λαμπήνη λέγεται ἡ ἕδρα ἡ ἀργυρᾶ ὑψηλή, ἐν ᾗ ὁ ἄρχων ἱδρυνθεὶς λαμπρότερος φαίνεται. ϑρόνος δὲ ὁ τούτου κατώτερος καὶ ἐκ ξύλων ἀποτελεσθείς} «\Gr{λαμπήνη} is the name of the high silver seat, sitting in which a ruler appears more splendid; \Gr{ϑρόνος} that which is lower than it and made of wood» (in H. van Herwerden, \emph{Lexicon Graecum suppletorium et dialecticum}, Leiden 1902, p. 489, a passage that I owe to my very dear friend C. O. Zuretti).}\PrText{1}{XXII}{That is, on the things that will happen in the single seasons of the year.}\PrText{2}{XXII}{\Gr{Περὶ σινῶν καὶ παθῶν σωματικῶν}. Ptolemy explains the difference between \Gr{τὸ σῖνος} and \Gr{τὸ πάθος} thus: «An injury damages some limb once only, and brings no increase of suffering afterwards; but a disease torments those whom it has seized either continually or at intervals».}

So, unless some leaves have fallen out or some headings have escaped Ahlwardt, only these chapters of the Tetrabiblos seem to be left out, besides the first seven, which were certainly contained in the lost leaf or leaves: I, 9, 15–22; II, 1, 2, 4, 5, 6, 8; IV, 4. According to Ahlwardt's catalogue, chapter I, 8 begins: \Nal{XXIII}«The moon and the three superior planets receive an increase», which certainly agrees with the Greek text and with both Latin translations from the Arabic. — The first words of the chapter on children (IV, 5) are: «as to children we must inspect the planets that are in the place»; in Ptolemy: «Since, after marriage, children must be dealt with, we must inspect the planets that are in the place». So the codex does not have Ptolemy's first words; but it does not have the preceding chapter (IV, 4) either, which dealt with marriage. — The last words of the codex I do not find in the Tetrabiblos: «So too we must work in the years through the twelve signs of the zodiac. Others say: You will take every day [the interval] from the sun to the moon, and cast it off from the ascendant of the native's birth, [which?] you will determine for the native on that day in place of the Part of Fortune». One would have to investigate whether this belongs to some appendix. — Lastly, there is no trace of the \emph{tables} that Casiri had seen in the Escorial codex of al-Battānī's commentary. The word \emph{zawāyā} also gives room for suspicion, since it never occurs in that sense in the astronomical work, as I noted on p. xxi, n. 1.

Having weighed Ahlwardt's description, then, and all these things, I hold it likely that the Berlin codex contains only very long excerpts from the Tetrabiblos, and that nothing in it belongs to al-Battānī. Perhaps the compiler had taken all of it from a copy of the Tetrabiblos that also contained al-Battānī's commentary; hence the strange subscription of the Berlin codex.

Al-Battānī's commentary was unknown to ʿAlī ibn Riḍwān (Haly Heben Rodan), who openly testifies that he had never seen any «gloss» on the Tetrabiblos\PrNote{1}{XXIII}{The passages were collected by Steinschneider on Baldi, pp. 471–72 (extr. p. 42, but much more briefly). ʿAlī ibn Riḍwān, an Egyptian, died in the year 453 (beginning 25 Jan. 1061).}. Not so, however, Abū l-Ḥasan ʿAlī Ibn Abī l-Rijāl; for he relates\PrNote{2}{XXIII}{Albohazen Haly filii Abenragel \emph{de iudiciis astrorum libri octo, doctorum aliquot virorum opera in Latinum sermonem conversi, postremo a barbarie vindicati et puritati linguae donati per A. Stupam}, Basel 1571, book VIII, ch. I, p. 352. He wrote about the middle of the eleventh century AD.}: «There are also some of the first sages who take all these significations\PrNote{3}{XXIII}{That is, the prognostications of the greater events or «accidents», such as epidemics, rains, abundance or dearth of corn, earthquakes, etc.} from the eclipses that happen in the years of the conjunctions of the planets, mixing them with the revolutions of the years: Ptolemy is of this opinion, and his greater confidence in all those judgments rests on it; and Mahomet son of Geber Albategni subscribes to it, and all those who follow the way of Ptolemy».

\LCenter{\textbf{§ 3. Spurious writings.}}

There exist some writings in Latin, never mentioned by the Arabic writers, that have been wrongly attributed to al-Battānī either by the codices themselves or by learned men of our time. It is well known that the Arabic names were corrupted by the Latins of the Middle Ages in an altogether incredible way, so that very different authors are often confused with one another. Thus the physician Ibn al-Baṭrīq became \emph{Albaterich}, \emph{Albaterius}, and from that sometimes \emph{Albatenius}\PrNote{4}{XXIII}{So in Baldi and others; see Steinschneider pp. 451–52 (extr. 26–27).}. Nor does the confusion always come from errors of writing alone. The Latin codex no. 16658 of the Bibliothèque Nationale in Paris, written in the thirteenth century and containing the Toledan Tables of Arzachel (al-Zarqālī), is entitled: \Nal{XXIV}«\emph{The teaching of the tables according to} Arzerchel the Spaniard, \emph{who is called} Albaitegni»\PrNote{5}{XXIII}{L. Delisle, \emph{Inventaire des manuscrits latins de la Sorbonne}, in Bibliothèque de l'École des Chartes, 31$^{\text{me}}$ année, 1870, p. 157. The error had already been noticed by F. Wüstenfeld, \emph{Die Uebersetzungen arabischer Werke in das Lateinische seit dem XI Jahrhundert}, in Abhandlungen der k. Gesellschaft der Wissenschaften zu Göttingen, hist.-philol. Classe, vol. XXII, 1877, p. 79.}; and the same tables in a codex of the Vatican Library, Ottob. 309, bear this title: «\emph{Astronomical canons} of Albategni»\PrNote{1}{XXIV}{In M. Steinschneider, \emph{Études sur Zarkali et ses ouvrages}, § 21, in Bullettino di bibliografia e di storia delle scienze matematiche e fisiche, vol. XX, Rome 1887–88, p. 13.}. Albertus Magnus, conversely, in his \emph{Speculum Astronomicum}, while quite certainly meaning al-Battānī, speaks of «Azarchel the Spaniard, \emph{who is called} Albategni»\PrNote{2}{XXIV}{Alberti Magni Ratisbonensis Episcopi \emph{Opera, recognita per P. Jammy}, Lyon 1651, vol. V, p. 657 (\emph{Speculum}, ch. II).}.

Besides, the following have sometimes been falsely attributed to al-Battānī:

I. \emph{A compendium of the works of Archimedes.} In the catalogue entitled \emph{Libri imprimendi in lingua Arabica Romae in typographia Serenissimi Magni Ducis Hetruriae cui praeest Io. Bapt. Raymundus} are mentioned «\emph{the geometrical works of Archimedes reduced to a compendium by} Albettam»\PrNote{3}{XXIV}{In Ph. Labbe, \emph{Nova Bibliotheca manuscriptorum librorum}, Paris 1653, p. 256; again in G. Libri, \emph{Histoire des sciences mathématiques en Italie}, Paris 1838–41, vol. I, p. 245. — I. B. Raymundus (Raimondi), born at Cremona about 1540, died after 1610.}, a name corrupted from Alheitam = [Ibn] al-Heytham\PrNote{4}{XXIV}{On him, who died at the end of the year 430 H (AD 1039), Suter, \emph{Mathematiker}, pp. 91–95, no. 204, and \emph{Nachträge und Berichtigungen}, pp. 169–170.}. Yet Baldi (b. 1553, d. 1617), Montucla\PrNote{5}{XXIV}{\emph{Histoire des mathématiques}, new edition, Paris year VII–X, vol. I, p. 409.}, Wenrich\PrNote{6}{XXIV}{\emph{De auctorum graecorum versionibus et commentariis Syriacis, Arabicis, Armeniacis, Persicisque commentatio}, Leipzig 1842, p. 195.}, Chwolsohn (vol. I, p. 613) and Steinschneider on Baldi, p. 458 (extr. 31), thought that \emph{Albettani} should be read, and made our astronomer the author of that compendium. Steinschneider himself, however, later\PrNote{7}{XXIV}{\emph{Die arabischen Uebersetzungen aus dem Griechischen}, in Zeitschr. d. deutsch. morgenl. Gesellsch., vol. L, 1896, pp. 178–79, § 100, no. 12.} called the matter into question, and rightly suspected that the name Ibn al-Haytham lay hidden in that \emph{Albettani} (or rather \emph{Albettam}, as it is in the catalogue).

II. At Vienna there is a miscellaneous Latin codex in which, among other writings, the \emph{Tabulae codicum manu scriptorum praeter graecos et orientales in Bibliotheca Palatina Vindobonensi asservatorum}, Vienna 1864–75, vol. IV, p. 77, list this: «No. 2528 ..... 12) f. 75a–76b Albategnius, \emph{Treatise on the instruments of observation that are set out in the Almagest.} Begins: \emph{Almagesti abbreviato libro primo.} — Ends: \emph{usque ad medium lunam quae relinquitur}».

This little book, of only three pages, Steinschneider already mentioned on Baldi (only in extr. p. 31), judging: «Dubito molto, che questo trattato sia d'Albattani» (I much doubt that this treatise is al-Battānī's)\PrNote{8}{XXIV}{And \emph{Die arabischen Uebersetzungen}, p. 206, § 114: «Das lateinische ms. Wien 5258..... ist noch zu untersuchen» (the Latin ms. Vienna 5258..... is still to be examined). In both places Steinschneider wrongly printed «abbreviatio» in place of «abbreviato».}. To this opinion I gladly subscribe; I think the little work gives excerpts from the Almagest, or at most from al-Battānī's last chapter.

III. \emph{A compendium of the Almagest.} — Speaking of Ptolemy, Ibn al-Qifṭī (in Casiri I, 384) counts al-Battānī among those who reduced the Almagest to an epitome\footnote{Nallino's Addenda et emendanda (Part I, p. LXX) add that, according to Ibn al-Qifṭī (ed. Lippert, p. 97), al-Bīrūnī too reduced the Almagest to a compendium in his great \emph{Canon}.}; and so it came about that Ḥājjī Khalīfa\PrNote{9}{XXIV}{Haji Khalfae \emph{Lexicon bibliogr. et encyclopaedicum}, vol. V, p. 386, no. 11413.}, Wenrich\PrNote{10}{XXIV}{\emph{De auctorum Graecor. versionibus}, p. 234.} and Chwolsohn I, 613 also attributed to al-Battānī a compendium of the Almagest. \Nal{XXV}But Steinschneider very well observed\PrNote{1}{XXV}{\emph{Die arab. Uebersetzungen}, pp. 205–06, § 114.} that by those words Ibn al-Qifṭī was referring only to the astronomical work, which comprises the doctrines of Ptolemy. Plato of Tivoli himself, in the preface to his translation of al-Battānī, says: «and since I found that Albategnius too was a perfect imitator of him [namely of Ptolemy] among the Arabs, one who compresses the prolixity of Ptolemy (\emph{compendiosae} [sic]) and, emending his errors, which (\emph{quae} [sic]) are indeed very rare, imputes them not to him but to the radix of Abrachis [i.e. Hipparchus].....». Similarly Rudolf of Bruges, in the preface with which he furnished Maslama's recension of the Planisphaerium of Ptolemy, translated by him from the Arabic into Latin in 1144\footnote{Nallino's Addenda et emendanda (Part II, p. XVI) report that A. A. Björnbo, \emph{Hermannus Dalmata als Uebersetzer astronomischer Arbeiten} (Bibliotheca Mathematica, 3rd series, vol. 4, 1903, pp. 130–33), has settled the question of the author and the year of this version, which was still open when Nallino wrote: the author of the preface is the translator of the book himself, Hermann of Dalmatia, or Secundus, and the version was made in 1143.}: «Albeten very conveniently abridges the \emph{Almagest}»\PrNote{2}{XXV}{The preface is in the edition of the Planisphaerium contained in the miscellaneous book entitled \emph{Sphaerae atque astrorum coelestium ratio, natura et motus, ad totius mundi fabricationis cognitionem}, [Basel] 1536 (it also contains writings of Jac. Ziegler, of Proclus Diadochus, of Berosus and of Aratus). The passage I have quoted is there on p. 229; it was already known from Steinschneider on Baldi, p. 452 (in extr. p. 27 less accurately), and in the \emph{Zeitschrift für Mathematik und Physik}, vol. XVI, 1871, p. 382, n. *).}, alluding to the astronomical work. So too, lastly, Albertus Magnus, in the passage mentioned above: «What, however, was said at length in it [i.e. in the Almagest] for the sake of diligence is conveniently abridged by Azarchel the Spaniard, who is called Albategni, in his book that begins thus: \emph{Universa}, etc.; and there some things are corrected which he said happened not through Ptolemy's error but from the supposition of the radix of Abrachis, which, however, do not seem to fight against the faith»\PrNote{3}{XXV}{So in Jammy's edition, loc. cit. The readings given by M. Steinschneider, \emph{Zum Speculum Astronomicum des Albertus Magnus}, in Zeit. f. Math. u. Phys., XVI, 1871, p. 359, seem to me for the most part less good: «Quod autem in almagesti obligetur et in Commentario Geber tam prolixe dictum commode.....» (what, however, in the almagest \emph{obligetur}, and was said at such length in the Commentary of Geber, conveniently .....). Better, however, afterwards: «qui sic incipit: \emph{Item universa} etc......» (which begins thus: \emph{Item universa} etc.). Albertus thought that the preface of Plato of Tivoli came from al-Battānī; it actually begins: «\emph{Inter universa liberalium artium studia}» (among all the studies of the liberal arts).}.

Into a very serious error, as Steinschneider, \emph{Die arab. Uebersetzungen}, p. 206, § 114, pointed out, fell Ahlwardt\PrNote{4}{XXV}{\emph{Verzeichniss der arabischen Handschriften}, vol. V, p. 141, no. 5653.}, who thought that the «reformation of the Almagest» (\emph{iṣlāḥ al-majisṭī}), rightly ascribed in the Berlin codex to the well-known Jābir ibn Aflaḥ, should be attributed to al-Battānī; an error that Brockelmann repeated, \emph{Gesch. d. arab. Litteratur}, Weimar 1898–1902, vol. I, p. 222.

IV. \emph{A commentary on the Centiloquium, or} \Gr{Καρπός}, of Pseudo-Ptolemy. — It is mentioned by Steinschneider, \emph{Die arabischen Uebersetzungen}, p. 212, § 118, no. 4, who misinterpreted this entry of Casiri's catalogue, I, p. 399, cod. CMLXVI: «2. A commentary on the Quadripartitum of Ptolemy..... The author is..... Albategnius. 3. A treatise of the same on the fruit of astrology, with commentaries, in which a hundred astrological aphorisms occur». That \emph{of the same} refers to Ptolemy, not to al-Battānī, is very plain.

V. In W. Schum, \emph{Beschreibendes Verzeichniss der Amplonianischen Handschriften-Sammlung zu Erfurt}, Berlin 1887, p. 591 (Quart no. 352, III, fol. 11v–17r), a small Latin work is mentioned, inscribed by a later hand: Albategni \emph{tractatus de planetis et ascendente} (Albategni's treatise on the planets and the ascendant). It begins: «Dixit Sadan: audivi Albumazar dicentem» (Sadan said: I heard Albumazar saying). It ends: «pronunciare de qua est interrogacio. Expl.» (to pronounce on that about which the question is. The end).

From the first words it appears that the title is false. For the little work also occurs in Latin in other libraries; three codices are listed by Steinschneider, \emph{Zur Geschichte der Uebersetzungen aus dem Indischen ins Arabische} (Zeitschr. d. deutsch. morgenl. \Nal{XXVI}Gesellsch., XXV, 1871, pp. 415–16), with various titles: \emph{Liber Sadan, sive Albumasar in Sadan}; — \emph{Liber Albumasaris qui Adan dicitur}; — \emph{Albumasar et Zadan de astrologia}. In the book of Abraham the Jew (i.e. Ibn Ezra, Avenezra) \emph{de nativitatibus}, \emph{Scheden, Albumasaris discipulus} (Scheden, the pupil of Albumasar) is mentioned twice, as Steinschneider reports, loc. cit., who (p. 415) also published the passage of Ibn al-Qifṭī on ʿUmar Ibn al-Farrukhān, unpublished before\footnote{Nallino's Addenda et emendanda (Part I, p. LXX): in J. Lippert's edition, p. 242.}, in which this occurs: «Abū Maʿshar [i.e. Albumasar] also relates, in the book of the \emph{Colloquies} (\emph{al-Mudhākarāt}) [whose author is] Shādhān ibn Baḥr, that...\PrNote{1}{XXVI}{At almost the same time this passage appeared in Flügel's notes to the \emph{Kitāb al-Fihrist}, vol. II, p. 111, where wrongly \AR{بن بحران} for \AR{بن بحر أنّ} (so that in the index: Shādhān ibn Baḥrān).}». The book exists in Arabic in the Cambridge Library, beginning, after brief praises of God, thus: «These are the \emph{colloquies} of Abū Maʿshar \emph{on the secrets of the science of the stars}, and the \emph{questions} (\emph{suʾāl}) of Abū Saʿīd Shādhān ibn Baḥr to (\AR{عن}) Abū Maʿshar, and the \emph{answers} (\emph{jawābāt}) of Abū Maʿshar to him in what he answered (\AR{بما اجابه}). Shādhān says: I heard Abū Maʿshar saying.....\PrNote{2}{XXVI}{Ed. Browne, \emph{A handlist of the muhammadan manuscripts of Cambridge}, Cambridge 1900, pp. 200–01, no. 1028. A mention of that \emph{Kitāb al-mudhākarāt} is missing in Suter; it is in the additions to Brockelmann, \emph{Gesch. d. arab. Litteratur}, vol. II, p. 694. — Steinschneider on Baldi, p. 440 (extr. p. 15), notes that the book is mentioned by Ibn Nubāta, on the testimony of Reiske in his additions to d'Herbelot, and he thinks that our Shādhān is the same man as Shādhān al-Balkhī (i.e. born at, or originating from, or living in the city of Balkh), whose words Ibn Khaldūn quotes in the \emph{Prolegomena}, De Slane's translation, II, p. 220. But in the supplement to Baldi, extr. p. 94, he wrongly also adduces Ibn Shādhān, mentioned in the \emph{Fihrist}, a man altogether different from ours.}\footnote{In the note the print has «hundlist».}». — From the same book, I think, was excerpted what Ḥamza al-Iṣfahānī has on the prognostications to be taken from the stars concerning the victory of the Islamic sect over the other religions: «Shādhān ibn Baḥr al-Kirmānī relates that Abū Maʿshar informed him that Muḥammad ibn Mūsā al-Khwārizmī.....\PrNote{3}{XXVI}{Hamzae Ispahanensis \emph{Annalium libri X, edidit I. M. E. Gottwaldt}, St. Petersburg and Leipzig 1844–48, book X, ch. IV, pp. 153–55 of the text.}». — In Ibn Abī Uṣaybiʿa, ed. Müller, Cairo–Königsberg 1884, vol. I, p. 207, there is this: «Abū Maʿshar says in the book of the \emph{Colloquies} [whose author is] Shādhān (\AR{في كتاب المذاكرات لشاذان}): The most acute of the translators in Islam are four: Ḥunayn ibn Isḥāq.....». — Al-Bīrūnī, \emph{Chron.} pp. 81–82 (= 94–96 of the translation), introduces long excerpts thus: «Abū Saʿīd Shādhān reports this of Abū Maʿshar al-Balkhī in the book of his \emph{colloquy} with him (\AR{مذاكرته}) on the secrets (\AR{بالاسرار}), that he .....». — Albohazen Haly, book II, ch. II, p. 54: «Albumasar too followed Dorotheus in this error, and stated this same principle in the 3rd part of his book, which he calls \emph{the book of recollections}» (so the Latin translator, for \emph{colloquies}).\footnote{Nallino's Addenda et emendanda (Part II, p. XVI) add that, according to Fr. Boll, \emph{Sphaera}, p. 421, the Latin version of Shādhān's book also survives in the very fine Munich codex Clm. 826 (fols. 24v–33r) and in Brussels no. 1464; that a book on astrology by an unknown author in the British Museum (Rieu's catalogue, p. 624 a, no. 1348) names among its sources Abū Maʿshar al-Balkhī's \emph{Great Introduction} and his \emph{Colloquy} with Shādhān ibn Baḥr; and that the passage of Ibn Khaldūn is on p. 293 of the Beirut edition of 1879 (faṣl III, ch. LIV). The Addenda are translated with Part II's front matter.}

From these it is clear enough that the Erfurt codex in no way belongs to al-Battānī.

VI. In the Laurentian Library in Florence a parchment codex is kept, marked \emph{Conventi soppressi 414}, of 63 leaves, 194 mm high, 140 mm wide, which contains on f. 1r–45r the work of an unknown author, to which, however, a later hand added this inscription: «\emph{Here begins the book} of Albategni \emph{that is called the little Almagest}». After a brief introduction, whose opening is «Omnium recte philosophantium non solum visibilibus et credibilibus argumentis sed etiam firmis rationibus deprehensum est formam celi spericam esse motumque ipsius orbicularem circa terram.....» (by all who philosophize rightly it has been established, not only by visible and credible arguments but also by firm reasons, that the form of the heaven is spherical and its motion circular about the earth.....), it continues thus: «Que cum ita sint superest ut proposita aggrediamur. — Data circuli diametro. latera decagoni. pentagoni. exagoni. tetragoni atque trianguli omnium ab eodem circulo circumscriptorum reperire» (this being so, it remains for us to take up what is proposed. \Nal{XXVII}— Given the diameter of a circle, to find the sides of the decagon, the pentagon, the hexagon, the square and the triangle, all circumscribed by the same circle). It comprises six books, whose subjects agree with those of the first six of the Almagest: in the \emph{first}, f. 1r–3v, there are propositions on chords, on the measurement of the obliquity of the ecliptic, on the declinations of the sun and on the right ascensions; in the \emph{second}, f. 4r–8v, on the oblique ascensions, the semidiurnal arcs, the seasonal and the equinoctial hours, the length of the day, the angles contained by the ecliptic and the horizon, the altitudes, etc.; in the \emph{third}, f. 9v–14v, the whole doctrine of the motion of the sun; in the \emph{fourth}, f. 14v–20r, on the mean motions of the moon and its first inequality; in the \emph{fifth}, f. 20v–33v, on the inequalities of the lunar motions, the distances of the moon from the earth, the parallaxes and the sizes of the luminaries; in the \emph{sixth}, lastly, f. 34r–45r, on the conjunctions, the oppositions and the eclipses of the sun and the moon. The last chapter of the sixth book is: «Flexus tenebrarum sive in solis sive in lune defectu patentes assignare» (to assign the inclinations of the darkness that appear in an eclipse of the sun or of the moon).

In each book the necessary definitions are set out first; then the propositions, always with geometrical demonstrations added, not mixed with numerical ones, as is done in the Almagest. How astronomical observations are to be made is taught from time to time; thus f. 3r: «maximam declinationem per instrumenti artificium et considerationem reperire» (to find the greatest declination by the skill of an instrument and by observation), and f. 9v: «Anni quantitatem per considerationes instrumentis deprehendere» (to determine the length of the year by observations with instruments).

The book does not seem at all to have been translated from the Arabic; it has no smell of the Arabic language. The unknown author always adduces al-Battānī's astronomical elements and methods where they differ from the Ptolemaic ones; and they agree very well with Plato's translation\PrNote{1}{XXVII}{So the $\tfrac{1}{130}$ in the length of the year of the ancient Egyptians and Babylonians, f. 10r; cf. what I said on p. 204 and in the Addenda. «Albategni» is also quoted on f. 3v, 10r (the equinoxes and the length of the year), 12r (the eccentricity and the apogee of the sun), 19v (the motion of the lunar anomaly), 20r (the motion of the latitude of the moon), 29v–30v (the sizes of the sun and the moon deduced from eclipses), f. 36r–v (the computation of apparent conjunctions), 37r–38r (the limits of the eclipses of the sun and the moon), 39r–v (the magnitudes of eclipses). What is related on f. 32v about Theon's («Theun») tables of the parallaxes undoubtedly comes from al-Battānī.}. Sometimes he also mentions the \emph{Toledan Tables} of Arzachel (al-Zarqālī). There is no doubt that this book is the same that Albertus Magnus, loc. cit., after mentioning Ptolemy and al-Battānī, describes thus: «From these two books too a certain man compiled a book in the style of Euclid, whose commentary contains the view of both, namely of Ptolemy and of Albategni, which begins thus: \emph{Omnium recte philosophantium} etc.». — I find the same «\emph{Almagesti minus}» quoted by John of Capua at the end of his \emph{Canones eclipsium} (of the year 1332), which I shall report in § 4, no. II.

When this is weighed, the time at which the author flourished can be determined roughly; for he must be later than the year 1175, in which Gerard of Cremona translated the Almagest into Latin, and earlier than Albertus Magnus, who died in 1280.

I find the same work, with no author's name, in L. Delisle, \emph{Inventaire des manuscrits de la Sorbonne}, in Bibliothèque de l'École des Chartes, 31$^{\text{me}}$ année, 1871, p. 157, no. 16657, in which codex, after al-Battānī's book, are contained (f. 82v–132v) «\emph{Almagesti minoris libri VI}» (six books of the little Almagest)\footnote{On p. xxiii, n. 5, the same volume of the Bibliothèque de l'École des Chartes is dated 1870.}. — Nor is it another work, as appears from the first and last words quoted in the catalogue, that «Geber \emph{astronomi commentarius in Ptolemaei librum cui Almagest inscribitur}» (the commentary of Geber the astronomer on the book of Ptolemy entitled Almagest) which is found in two codices in W. Schum, \emph{Beschreibendes Verzeichniss der Amplonianischen Handschriften-Sammlung zu Erfurt}, p. 269 (Fol. no. 383, I) and 597 (Quart no. 356, I). That the name of Geber (Jābir ibn Aflaḥ) is false appears very plainly from a comparison of the work with the astronomy of Geber printed at Nuremberg in 1534.

\Nal{XXVIII}VII. Three small astrological works, written in Latin, whose author is called Bethem. They have been printed five times, as far as I know:

1. \emph{Liber Quadripartiti} Ptholemei. \emph{Centiloquium eiusdem. Centiloquium} Hermetis. \emph{Eiusdem de stellis beibenijs. Centiloquium} Bethem. \emph{et de horis planetarum. Eiusdem de significatione triplicitatum ortus.} etc. Venice 1493.

2. \emph{Quadriparti.} Ptolo. \emph{Que in hoc volumine continentur hec sunt. Libri Quadripartiti} Ptolomei. \emph{Centiloquium eiusdem. Centiloquium} Hermetis. \emph{Eiusdem de stellis beibenijs. Centiloquium} Bethem. \emph{et de horis planetarum. Eiusdem de significatione triplicitatum ortus.} etc. Venice 1519. — The small works are on pp. 108v–109v\PrNote{1}{XXVIII}{In both these editions the Tetrabiblos is furnished with the «glosa Haly Heben Rodan», namely the commentary of ʿAlī ibn Riḍwān (d. 453 H, AD 1061); the Centiloquium of Pseudo-Ptolemy with the commentary of Aḥmad ibn Yūsuf Ibn al-Dāya, who died after 300 H.}.

3. Abrahe Avenaris Iudei \emph{astrologi peritissimi in re iudiciali opera a Petro de Abano in Latinum traducta}, Venice 1507. Those small works are added on f. 93r–96r; the author is written Bethen. — I took the information about this edition from Steinschneider on Baldi, p. 456, n. 17 (more briefly in extr. p. 30).

4 and 5. In the astrological collections added to the book Iulii Firmici Materni \emph{iunioris Astronomicōn libri VIII, per Nicolaum Prucknerum nuper ab innumeris mendis vindicati}, Basel 1533 and again 1551. — Both editions keep the same numbering of the pages and the same errors; the small works are on pp. 89–93 (the Centiloquium) and 100–102 (wrongly 110–112 in the editions!).

Nor are manuscript codices that give those small works infrequent, the author's name being corrupted in many ways: \emph{Bereni}, \emph{Bareni}, etc., as Steinschneider noted on Baldi, 456–57 (extr. 29–30); in a parchment codex of the National Library of Florence (\emph{Conventi soppressi I, III, 28}), f. 103r–104r, «\emph{Centiloquium Boetem}»\PrNote{2}{XXVIII}{This is the codex that is mentioned by B. de Montfaucon, \emph{Bibliotheca Bibliothecarum manuscriptorum nova}, Paris 1739, vol. I, p. 429; it then belonged to the Library of St Mark.}. — According to a certain Paris codex, the small works were translated by John of Seville in the twelfth century.

Baldi, Steinschneider (on Baldi, 458 = extr. 31) and Suter\PrNote{3}{XXVIII}{\emph{Das Mathematiker-Verzeichniss im Fihrist}, pp. 67–68, n. 211; \emph{Die Mathematiker}, p. 47.} thought that \emph{Bethem} or \emph{Bethen} was corrupted from al-Battānī, and that the little book on the rising of the triplicities (Steinschneider), or all three (Suter), were probably excerpted from the book \emph{on the ascensions of the signs}\PrNote{4}{XXVIII}{Steinschneider, loc. cit.: «Mi pare che il trattato latino o appendice 'de ortu triplicitatum' sia preso dal libro 'delle ascensioni dei quarti', il zodiaco essendo diviso presso gli astrologi in quattro triplicità o trigoni, e così è accertato che 'Bethen' non è altro che al-Battani» (it seems to me that the Latin treatise or appendix 'de ortu triplicitatum' is taken from the book 'of the ascensions of the quarters', the zodiac being divided by the astrologers into four triplicities or trigons, and so it is established that 'Bethen' is none other than al-Battani).}. To judge this conjecture we must examine those three small works at greater length. I give the text of the editions of 1493 and 1519; by the letter V I indicate the edition of 1507, by B both the Basel editions, by F the Florence codex (of the Centiloquium)\PrNote{5}{XXVIII}{In the editions of 1493 and 1519, and in both the Basel editions, no. 1 is wrongly put to the first words and no. 2 to the first aphorism; so the hundredth aphorism has no number.}.

\emph{Centiloquium.} — It opens thus: «Incipit centiloquium Bethem\PrNote{6}{XXVIII}{In V: «Incipit liber de consuetudinibus in iudiciis astrorum: et est centiloquium Bethen. breve admodum» (here begins the book on the customs in the judgments of the stars: and it is the centiloquium of Bethen, very short).}. Hunc (V nunc) inchoabo librum de consuetudinibus in (F et) iudiciis (B iudicio) stellarum (V astrorum). 1. Scias quod quando planetae sunt retrogradi sunt ut vir infirmus, stupefactus, sollicitus. 2. Cadens vero est quasi mortuus cui non est motus» (here begins the centiloquium of Bethem. This book I shall begin on the customs in the judgments of the stars. 1. \Nal{XXIX}Know that when the planets are retrograde they are like a man who is sick, stunned, anxious. 2. And one that is cadent is like a dead man, who has no motion). There follow the other aphorisms of astrology, of which the last is: «100. Quando planeta infortuna erit (V infortunatus fuerit) in angulis receptus (V et receptus), dabit et applicabit quaerentis negocium: tamen accipiet ab eo quod dedit sibi: scientia receptionis est, quando fuerit planeta in domo sui (V sua), aut domo exaltationis suae salvus (F salutis) ab infortuna» (100. When a malefic planet is received in the angles, it will give and bring about the querent's business: yet it will take from him what it gave him: the knowledge of reception is when a planet is in its own house, or in the house of its exaltation, safe from misfortune).

The \emph{little book on the hours of the planets} begins thus: «De horis planetarum et primo de hora Saturni. Cum fuerit hora Saturni bonum est emere res gravis naturae. ut ferrum, stamnum, plumbum, et omnia metalla, et lapidem, et pannos nigros, et incipere hortos fodere, et aliquas fraudes excogitare contra inimicos.....» (on the hours of the planets, and first on the hour of Saturn. When it is the hour of Saturn it is good to buy things of a heavy nature, such as iron, tin, lead and all metals, and stone, and black cloths, and to begin digging gardens, and to devise some frauds against enemies.....). In the same way the hours of all seven planets, of which the last is the moon, are reviewed; and when these are finished there follows: «\emph{De ortu triplicitatum} et primo de ortu primae triplicitatis. Si fuerit in ortu Aries, Leo vel Sagittarius, quia ista signa sunt ignea, bonum est sub eorum ortu incipere ea quae pertinent ad ignem, sicut fornacem incendere, aurum, argentum, plumbum, stamnum, auricalcum colorare.....» (\emph{on the rising of the triplicities}, and first on the rising of the first triplicity. If Aries, Leo or Sagittarius is rising, since those signs are fiery, it is good to begin under their rising the things that belong to fire, such as to light a furnace, to color gold, silver, lead, tin, brass.....). When all four triplicities have been reviewed in this way, a very short appendix follows: «De hora Saturni et signo eius ascendente. Haec [sic] tantum diligentius est attendendum quod si fuerit hora Saturni, et signum Saturni ascendat, mirabile est facere omnia quae dicta sunt de horis Saturni: et idem intellige de omnibus aliis horis et signis, et si potes, concordes horas cum signis, quia optimum est. et quod diximus de Saturno, sic intellige de omnibus aliis planetis. Explicit de horis planetarum Bethem\PrNote{1}{XXIX}{B end with the word «planetis»; V Bethen.}» (on the hour of Saturn and its sign ascending. This only must be attended to more carefully: that if it is the hour of Saturn and the sign of Saturn is ascending, it is wonderful to do all that has been said of the hours of Saturn; and understand the same of all the other hours and signs; and if you can, make the hours agree with the signs, for that is best. And what we have said of Saturn, so understand of all the other planets. Here ends Bethem's on the hours of the planets).

There is no one who does not see that all this differs entirely from al-Battānī's other writings, those that are certain; nor can those propositions of judicial astrology have been excerpted from the book of the ascensions of the signs between the quarters of the heaven, which deals with directing the aphetae, nor can they be deemed consonant with al-Battānī's character and mind as it appears from elsewhere. Moreover Johannes Stöffler (d. 1531), a judge expert in these matters, thinks thus of the little book: «Many astrologers, most learned men, followed the Babylonians (\emph{Babilonios} [sic]): and especially Bethen, who composed a treatise of his own on the hours of the planets, whose beginning is: \emph{Cum fuerit hora Saturni} etc.»\PrNote{2}{XXIX}{Ioh. Stoeflerini \emph{variorum astrolabiorum compositio seu fabrica, necnon eorundem usuum ac variarum utilitatum explanatio}, [Mainz] 1535, f. 43r. It became known to me from B. Boncompagni's addition to Steinschneider, Baldi, p. 457 (missing in extr.). — On the significations of the hours of the planets according to Albumasar and others (not, however, Ptolemy) see Albohazen Haly VII, ch. C, pp. 341–42.}. So the little book does not seem to agree with the astrological principles of Ptolemy, which, however, we find that al-Battānī followed\PrNote{3}{XXIX}{Besides much else said here and there in this preface, cf. p. xxiii, at the end of § 2.}.

So there is no reason to attribute those small works to our astronomer except the likeness of the author's name. That this is a most deceptive argument no one who knows how altogether incredibly Arabic words were disfigured by our people of the Middle Ages will dare to deny. But I think the most certain indication that Bethem or Bethen has nothing to do with al-Battānī is to be taken from the name itself, as I shall show in what follows.

There are two kinds of Arabic proper names: one always provided with the article \emph{al}\PrNote{4}{XXIX}{The letter \emph{l} before \emph{d, ḍ, dh, n, r, s, ṣ, sh, t, ṭ, th, z, ẓ} is assimilated in pronunciation to these letters; hence \emph{aṣ-Ṣūfī} for \emph{al-Ṣūfī}.}, the other constantly without the article. The proper names of one kind can never be transferred to the other. \Nal{XXX}And it was a most firm rule for those who in the Middle Ages translated Arabic books into Hebrew, Latin and Spanish, and therefore also for our John of Seville, to keep the article of proper names whenever it was found in the Arabic; most certain testimony to this are \emph{Albategnius, Albenait, Alcabitius, Alchindus, Alcharsi, Alchasibi, Alchorismus, Alfraganus, Algazelus, Alhazen, Alkasem, Almansor, Almeon, Alpetragius, Alpharabius, Anaritius, Asaphar, Azarchel} or \emph{Arzachel, Azophi}, and many other names of men\PrNote{1}{XXX}{The only exception is the physician \emph{Rhāzes} (\emph{al-Rāzī}), who seems to have become known to the West first by way of the Greeks; for the Greeks always leave out the Arabic article. So \Gr{Πατανῆς} for al-Battānī.}. Indeed, names compounded with the word \emph{Abū} (i.e. father) were sometimes wrongly provided with the article by the translators, such as \emph{Albohali, Albohazen, Albubather, Albucasis, Albumasar}. Nor did they act otherwise in \emph{geographical} names, of which very abundant examples are given by John of Seville in his translations of Alfraganus\PrNote{2}{XXX}{\emph{Brevis ac perutilis compilatio} Alfragani \emph{astronomi, peritissimi, totum id continens, quod ad rudimenta astronomica est opportunum}, Nuremberg 1537, ch. IX, f. 9r–10r.} and of Alcabitius\PrNote{3}{XXX}{\emph{Libellus ysagogicus} Abdilazi. \emph{id est servi gloriosi Dei: qui dicitur} Alchabitius \emph{ad magisterium iuditiorum astrorum, interpretatus a Iohanne Hispalensi}, Venice 1485, diff. I, the chapter on the significations of the signs, f. aa7r–v, and diff. II, ch. I, f. bb5r–cc r. — Printed several times afterwards.}, by Plato of Tivoli in his translations of the Tetrabiblos\PrNote{4}{XXX}{Book II, ch. 3: \emph{Ascade} and \emph{Asaede} = \emph{aṣ-Ṣoghd} (Sogdiana), \emph{Alhabei} and \emph{Alhabas} = al-Ḥabash (Ethiopia), \emph{Algizira} = al-Jazīra (Mesopotamia).} and of al-Battānī\PrNote{5}{XXX}{Ch. VI, Nuremberg ed. f. 11r–12v.}, by the translators of the astrology of Ibn Abī l-Rijāl\PrNote{6}{XXX}{Albohazen Haly etc., Basel 1571, book VIII, ch. 37, pp. 406–08.}, and by others. Likewise in the names of the \emph{stars}, which it would take too long to list now\PrNote{7}{XXX}{Especially in the Catalogue of the \emph{Almagest} and in the \emph{Libros del saber de astronomia}. — \emph{Rigel} (\Gr{β} Orionis) lacks the article in Arabic too (\emph{rijl al-jawzāʾ}). — The names without the article (\emph{Arneb, Deneb, Dubhe, Gemma, Hamel, Markab, Menkar, Thuban}, etc.) were taken not from books but from astrolabes, at a later age than that of those translators. Moreover, on astrolabes the Arabs themselves often left out the articles for brevity's sake.}. Lastly, in the very \emph{technical terms} of the sciences the Latin and Spanish translators kept the article, although in Arabic it is put in or left out in them as the occasion requires, as happens in our languages: \emph{Alchata, alcoranum, regula alchatain, alhigera, alkali, alkekengi, alchimia, alambicus, alchermes, alkohol, algebra}, etc., and, as regards astronomy and astrology, \emph{almagesti} or \emph{almagestum, almanach, almanar, almuri, alhidada, alcora, alchitoth, alferath, almehuar, asaphaea, almucantarat, azimuth}\PrNote{8}{XXX}{\emph{Zenith} and \emph{nadir}, since in the astronomical books of the Arabs they always have another word after them in the genitive case (the zenith of the head, the nadir of some degree), lack the article according to the laws of Arabic grammar. — In \emph{stellis beibeniis}, \emph{beibeniae} is an adjective; cf. in the translation of Anaritius, ed. Curtze, p. 6, \emph{leulavie} (\emph{lawlabiyya}, spiral) and on p. 165 «\emph{mutasicha}» (\Gr{ὁμόλογα}). But in the translation of the \emph{Centiloquium}, no. 36: «vel aliqua stella ex \emph{albemenia}» (or some star of the \emph{albemenia}) (read \emph{albeibeniis}), because here it is used as a substantive.}, \emph{almunchariff, alchinchirefet, attacium} (for \emph{attacuim}), \emph{athazir, alcobol, almenen, alichorad, alfazim, alhylech, alcochoden, algebugthar, azemena}, besides very many others scattered in the books of astrology and medicine. They translated so slavishly that they not rarely put in or left out the Arabic article according to the rules of Arabic grammar; besides what I said in n. 8, two examples from Alcabitius as translated by John of Seville may suffice: diff. IV, ch. 10 (ed. 1485, f. dd5v–dd6r): «et ex hoc \emph{amanbaharat} [corr. \emph{anaubaharat} = \emph{an-nawbahrāt}] que sunt novenarie» (and from this the \emph{amanbaharat} [read \emph{anaubaharat} = \emph{an-nawbahrāt}], which are the novenaries), but afterwards: «eritque \emph{nauhahar} i. novenarium 19. gradus Aquarii Iovis» (and the \emph{nauhahar}, i.e. the novenary, of the 19th degree of Aquarius will be Jupiter's); likewise diff. IV, ch. 11 (f. dd6r): «et ex hoc \emph{adorogen} [\emph{ad-darījān}].....» \Nal{XXXI}(and from this the \emph{adorogen} [\emph{ad-darījān}].....)\footnote{The print has \emph{ad-darījan}; Nallino's Addenda et emendanda (Part II, p. XVI) correct it to \emph{ad-darījān}.}, but below: «erit eius \emph{dorongen} Sol.....» (its \emph{dorongen} will be the sun.....)\PrNote{1}{XXXI}{M. Curtze, in the preface to Anaritii \emph{in decem libros priores Elementorum Euclidis Commentarii, ex interpretatione Gherardi Cremonensis}, Leipzig 1899, pp. xiii–xiv, notes: «In his translation Gerard almost never uses the superlative, but only the comparative with the sense of the superlative. For example, on p. 5, l. 22 we read \emph{brevior dimensio} for \emph{brevissima dimensio}, and ibid. 1, 34 \emph{cum breviori linea} for \emph{cum brevissima linea}. Almost all the mathematical writers of the Middle Ages use the same manner, and whoever devotes himself to their study must be mindful of this usage». This perhaps comes from the fact that the Arabs denote both the comparative and the superlative by the same form of the adjective, \emph{afʿal}; but with them the construction of the phrase does not produce the confusion that the Latin translators cannot avoid.}. For the same reason, in the translation of the \emph{Commentary} of Anaritius \emph{on Euclid}, ed. Curtze, p. 7: «sicut \emph{meguar}» (i.e. like an axis, \emph{miḥwar}), because it is indeterminate in the text.

Therefore I cannot believe that the translators of the Middle Ages, and especially John of Seville, turned al-Battānī into \emph{Bethem} without the article; so the name itself confirms what I had deduced before from the very matter of the small works, namely that those three little books are by no means to be counted among al-Battānī's writings.

That this \emph{Bethem}, \emph{Bethen}, \emph{Bereni}, etc. is the same man as \emph{Beleni}, \emph{Belini} (i.e. Apollonius of Tyana), to whom astrological and magical little books translated from the Arabic into Latin are attributed\PrNote{2}{XXXI}{They are listed by M. Steinschneider, \emph{Zum Speculum astronomicum}, in Zeitschr. f. Mathem. u. Physik, vol. XVI, 1871, pp. 369 and 395.}, I do not venture to affirm; indeed I think it hardly likely.\footnote{Nallino's Addenda et emendanda (Part II, p. XVI, where the page is misprinted XXX) report that Suter (Bibliotheca Mathematica, 3rd series, vol. 5, 1904, p. 80) thinks it probable that \emph{Bethen}, \emph{Bereni}, etc. designate Apollonius of Tyana; Nallino finds this very uncertain, because the writings of Apollonius mentioned by the Arabs, or still extant in Arabic and Latin, deal with quite different matters.}

\LCenter{\textbf{§ 4. The astronomical work.}}

I. \emph{The name and the date of the work.} — It has no title in the Escorial codex; and the titles found in the editions of Plato's translation, «\emph{de motu stellarum}» (on the motion of the stars), «\emph{de scientia stellarum}» (on the science of the stars), «\emph{de numeris stellarum}» (on the numbers of the stars), were taken from the very beginning of the book (p. 1). Undoubtedly the author had called his book simply \emph{zīj}, the name\PrNote{3}{XXXI}{From the Pahlavi \emph{zīk}, Neo-Persian \AR{زيگ} \emph{zīg}, that is, the threads by which weavers set up the warp, or the beginning of the web, so as to have a rule from them in weaving variegated garments. From the likeness of the lines, the Persians had already called the astronomical tables \emph{zīk} in the seventh century AD.} — wrongly rendered \emph{Tables} by our scholars\PrNote{4}{XXXI}{Tables are always called \emph{jadwal}, from the likeness of the columns to rivulets (\emph{jadwal}).} — by which the Arabs designate books that, mostly leaving out the rudiments of cosmography, set out the higher doctrines of spherical astronomy and the methods of the celestial computations, and comprise all the necessary tables\PrNote{5}{XXXI}{Rightly, then, the \Gr{Περσικὴ σύνταξις ἀστρονομίας}, made in Greek in 1323 by an unknown man from the lectures of the Persian \Gr{Σὰμψ μπουχαρής} (Shams al-Dīn al-Bukhārī) (on which Suter, \emph{Mathematiker}, pp. 219–20, correcting Usener's opinion), begins thus: \Gr{Τὸ βίβλιον τόδε καϑ' Ἕλληνας μὲν σύνταξις λέγεται, κατὰ δὲ τὴν τῶν Περσῶν διάλεκτον ζῆσι} «this book is called \emph{Syntaxis} by the Greeks [which is the true name of the Almagest], but \emph{zīj} in the language of the Persians» (\emph{Catalogus codicum astrologorum Graecorum}, Brussels 1898 ff., vol. I, p. 3); and he always calls the astronomical works (\emph{zīj}) of al-Battānī, al-Khāzinī and others \Gr{σύνταξις} (\emph{Cat. codd. astrol.}, vol. I, pp. 88 and 89). The same Greek writer explains much about the meaning of the word \Gr{ζῆσι} in Usener, \emph{Ad historiam astronomiae symbola}, Bonn 1876 (Universitäts-Progr.), p. 22 (cf. 15, n.). — G. Chrysococces, in the \emph{Exposition of the composition of the Persians} (\Gr{Ἐξήγησις εἰς τὴν σύνταξιν τῶν Περσῶν}), written in 1346: \Gr{τὸ ζῆσι τόδε ἤτοι ἡ σύνταξις} «this \emph{zīj}, that is, the Syntaxis» (at the end of Ism. Bullialdus, \emph{Astronomia philolaica}, Paris 1545, part II, p. 213).}\footnote{Bullialdus's \emph{Astronomia philolaica} appeared at Paris in 1645.}. Nor was the book known by any name other than «\emph{zīj al-Battānī}» to the older witnesses to al-Battānī's life, as we have seen, and to the Arab astronomers. \Nal{XXXII}But because they had thought our author a Sabian, the later bibliographers not rarely called this book \emph{al-zīj al-ṣābiʾ}, «the Sabian astronomical work»; so Ibn Khallikān and Abū l-Fidāʾ, mentioned in § 1, and Ḥājjī Khalīfa\PrNote{1}{XXXII}{Haji Khalfae \emph{Lexicon bibliogr. et encyclop.}, vol. III, p. 564, no. 6946, from the Persian book \emph{majmūʿeh i sī faṣl}. But in III, 568, no. 6961, from another source, \emph{zīj al-Battānī}, as though it were another work!}.

Al-Battānī is said to have put out two editions of the work, or rather, which is what \emph{nuskha} properly means, two copies, the later one excelling the earlier. That is no wonder; for in books of this kind the author himself may judge, some years later, that some things should be added or corrected. Yet I think it hardly probable that he made changes of great weight in the first edition, especially if, as we have learned that Ibn al-Muktafī related, he began his observations in the year 264 H (beginning 12 Sept. AD 877); for the radices of the mean motions and the great catalogue of the fixed stars, established for 1 Ādhār 1191 of Dhū l-Qarnayn, or 1 March AD 880, must necessarily be thought to have had their place already in the first edition of the book.

In what year the book first came out I do not know; undoubtedly before 288 H (beginning 25 Dec. 900), for chapter LII is already mentioned by Thābit ibn Qurra, who died in the month of February 901 (see pp. 301–02, and the Addenda). From this it also follows that the edition that the Escorial codex and Plato's translation give is the \emph{second}; for two fundamental observations made at Antioch in the months of January and August AD 901 (1211 of Dhū l-Qarnayn) are mentioned in it\PrNote{2}{XXXII}{Pp. 56 and 57. Perhaps he had also established the epoch of the mean motion of the sun in the year 1211 of Dh.; cf. p. 246.}. It is certain that all that Ibn Hibintā, al-Masʿūdī, al-Ṣūfī, al-Bīrūnī, Ibn Yūnus, al-Zarqālī, al-Khāzinī, Alpetragius, Abraham bar Ḥiyya and others have from al-Battānī — and it is not little — which I have cited in my notes in their places, is found in our edition.

II. \emph{What posterity thought of al-Battānī.} — The Arabs extol al-Battānī's work with praise with one voice, not excepting al-Ṣūfī and Ibn Yūnus, who nevertheless blame small errors in it, and not always rightly\PrNote{3}{XXXII}{I have reported al-Ṣūfī's criticisms on pp. 295–96 and 297, and in vol. II, p. 162 (no. 9 of Sagittarius) and 163 (no. 12 of the same), and in the general observations on the catalogue of the fixed stars. — To the passages of Ibn Yūnus reported on pp. 235, 261, 283 and 306, in which our author is rebuked, this one must be added (Caussin's introduction, p. 75): \AR{ومن ذلك رسالة محمد بن جابر بن سنان البتاني في بعد الكوكب اذا كان له عرض عن معدل النهار فانها خطا واضح} «Among these [things that depart from the truth] are the precepts of Muḥammad ibn Jābir ibn Sinān al-Battānī on the distance of a star when it has a latitude from the equator; for they are a plain error». He means chapter XXVI, of which I have treated on pp. 200–01 and 203–04; Ibn Yūnus did not understand al-Battānī's rather obscure text. «\emph{From the equator}» I think is an error of the codex for «\emph{from the ecliptic}». Caussin had translated otherwise, connecting «\emph{distance}» with «\emph{from the equator}» and understanding chapter XVIII of al-Battānī: «ce que dit.... Albattani sur la déclinaison d'une étoile qui a une latitude, renferme une erreur évidente» (what Albattani says.... on the declination of a star that has a latitude contains an evident error). Which is certainly not impossible, though it hardly agrees with the Arabic construction. Another quite certain example of the word \AR{رسالة} in the sense of «\emph{precepts, procedure of computation}» is given by Ibn Yūnus on the same page, l. 11: \AR{وانما ثبتُّ اماكن الغلط لئلّا يجد واحد في عمل واحد رسالتين في زيجي هذا وفي غيره من الازياج فلا يعلم اين الصواب فيبقى حائراً فاذا قرأ هذه الرسالة علم ان الخلاف التي )\LR{sic}( فيه لغيره من الازياج وقع عن علم بالصواب}, where the first \emph{risālatayn} is rightly rendered by Caussin «deux procédés» (two procedures). A third example in Ḥabash, f. 168r: «likewise according to the \emph{precepts} that preceded these (\AR{الرسالة التي قبل هذه})», where two methods of computation set out in the same chapter are dealt with.}. From the notes added to this volume and to the next it is gathered well enough how often his observations and computations are both mentioned by later writers and used in constructing tables; and likewise that al-Battānī's elements also occur in books in which there is no mention of our astronomer\PrNote{4}{XXXII}{Examples in the apogees of the planets adopted by Ibn al-Samḥ, al-Kharaqī and al-Jaghmīnī, which I have reported on p. 240.}. \Nal{XXXIII}To the writers cited by me here and there, such as Thābit ibn Qurra, al-Masʿūdī, Ibn Hibintā, al-Bīrūnī, al-Zarqālī, al-Khāzinī, the Indo-Persian Abū l-Faẓl ʿAllāmī, and those who, as we have seen, wrote al-Battānī's life, others can easily be added. Maslama al-Majrīṭī, who died in the year 398 H (beginning 16 Sept. 1007), reduced to a compendium al-Battānī's tables of the equations of the sun, the moon and the five planets\PrNote{1}{XXXIII}{On the testimony of Ibn Abī Uṣaybiʿa II, 39, and of Ibn al-Qifṭī in Casiri I, 378, or Sédillot p. lxxix.}\footnote{Nallino's Addenda et emendanda (Part I, p. LXX) add for Ibn al-Qifṭī: ed. Lippert, p. 326.}, perhaps also adapting them to the era of the Arabs, as he had done in the tables of al-Khwārizmī; and Kūshyār ibn Labbān, who flourished about the years 360–420 H (AD 971–1029), took the tables of the equation of the sun into his \emph{al-Zīj al-jāmiʿ}\PrNote{2}{XXXIII}{«On determining the places of the [fixed] stars according to the astronomical works of Ḥabash, al-Battānī, Ibn al-Aʿlam and Yaḥyā ibn Abī Manṣūr, and on the nature of the discrepancy between each of them», in the table of chapters of the book in Ahlwardt, \emph{Verzeichniss der arab Handschriften}, vol. V, no. 5751, p. 205b; likewise «the table of the equation of the sun according to al-Battānī and Ḥabash», ibid. p. 206a.}. In the first half of the fifth century H (the eleventh AD), ʿAlī ibn Aḥmad al-Nasawī gave this judgment, reported to us by Ḥājjī Khalīfa III, 564, no. 6946: «Of the astronomical works that serve for observations the most perfect indeed is (\AR{انّ اصحّ الزيجات الرصدية}) the \emph{zīj al-Battānī}, because it is the nearest to the truth [of all]; but it is constructed for the eras of the Romans and of the Hijra, whose use, because of the leap years and the fractions, makes its adaptation to the era of the Persians difficult\PrNote{3}{XXXIII}{Many used the era of the Persians, or of Yazdajird, because its years, like those of the Egyptians in the Almagest, consisted of 365 days without intercalation.}». In the same fifth century the \emph{zīj al-Battānī} is mentioned by an anonymous pupil of the famous Aḥmad al-Sijzī in his book \emph{Tasṭīḥ al-ṣuwar wa tabṭīḥ al-kuwar}, on the doctrine of making the astrolabe\PrNote{4}{XXXIII}{See the \emph{Catalogus codd. Orientalium Bibliothecae Academiae Lugduno-Batavae}, Leiden 1851–77, vol. III, pp. 95–96, no. 1078. — A mention of the book is missing in Brockelmann and Suter.}\footnote{Nallino's Addenda et emendanda (Part II, p. XVI) report, on Suter's information, that the author of this book is al-Bīrūnī himself, who lists it among the books he had written up to the year 427 H; it is dedicated to the Khwārizmshāh al-Maʾmūn ibn al-Maʾmūn ibn Muḥammad (d. 407 H), whom al-Bīrūnī served for seven years.}; and al-Bīrūnī, whom we have seen mentioning al-Battānī with praise in his works, also testifies that he wrote a book entitled \emph{Jalāʾ al-adhhān fī zīj al-Battānī}, «the brightening of the minds on the astronomical work of al-Battānī»\PrNote{5}{XXXIII}{In the list of the works composed by himself, in Sachau, in the introduction to the text of the \emph{Chronol.}, p. xlvi, last line.}. Lastly, in the second half of the fourteenth century AD, the famous historian Ibn Khaldūn\PrNote{6}{XXXIII}{\emph{Kitāb al-ʿibar wa dīwān al-mubtadaʾ wa l-khabar}, Būlāq 1284 H, vol. I, p. 408; \emph{Les Prolégomènes d'} Ibn Khaldoun \emph{traduits par de Slane}, Paris 1863–68, vol. III, p. 148.} counts the works of al-Battānī and of Ibn al-Kammād among the most excellent books of astronomy.

What Ch. H. Slonimski\PrNote{7}{XXXIII}{In the book written in Hebrew \emph{Yĕsōdē hā ʿibbūr}, «Foundations of the calendar», 2nd ed., Zhitomir 1865, pp. 53 and 57; 3rd ed., Warsaw 1889, pp. 47 and 64 (mentioned in several writings by Steinschneider, from whom I take the information).} asserted is false, that the year of the Jews, whose invention is attributed to Rabbi Addā bar Ahăbā, is al-Battānī's solar year and was first brought into Spain in the tenth century AD; for that year is of 365 days, 5\textsuperscript{\itshape h} 55\textsuperscript{\itshape m} 23\textsuperscript{\itshape s} 20\textsuperscript{\itshape t} $\tfrac{6}{19}$\PrNote{8}{XXXIII}{Often called the year of Rabbi Addā; already in the tenth century AD very well known in the far eastern part of the Muslim empire, and mentioned here and there by al-Bīrūnī, \emph{Chron.}, who sets out the rules of the Jewish calendar.}\footnote{235 synodic months of 29\textsuperscript{\itshape d} 12\textsuperscript{\itshape h} 44\textsuperscript{\itshape m} 3⅓\textsuperscript{\itshape s} divided by 19 give 365\textsuperscript{\itshape d} 5\textsuperscript{\itshape h} 55\textsuperscript{\itshape m} 25\textsuperscript{\itshape s} 26\textsuperscript{\itshape t} $\tfrac{6}{19}$, that is, 25 25/57 seconds; the print has 23\textsuperscript{\itshape s} 20\textsuperscript{\itshape t}.}, which is found by dividing the enneadecaeteris of Meton (comprising 235 synodic months of Hipparchus) by 19, while al-Battānī's tropical year is of 365 days 5\textsuperscript{\itshape h} 46\textsuperscript{\itshape m} 24\textsuperscript{\itshape s}.

That al-Battānī's work was translated into Hebrew is not established\PrNote{9}{XXXIII}{Cf. M. Steinschneider, \emph{Die hebräischen Uebersetzungen des Mittelalters}, Berlin 1893, p. 549, § 340b.}; yet the Jews writing in the Hebrew language in the twelfth century AD and after did not lack knowledge of it. That Abraham bar Ḥiyya had it at hand and quoted it is plain from my notes on pp. 6, 287, 298, 302–03; \Nal{XXXIV}and in the same age Abraham Ibn Ezra mentions al-Battānī and commends his tables\PrNote{1}{XXXIV}{In the preface to the \emph{Ṭaʿamē lūḥōt al-Khwārizmī}, in Hebrew and German in M. Steinschneider, \emph{Zur Geschichte der Uebersetzungen aus dem Indischen ins Arabische}, in Zeitschr. d. deutsch. morgenl. Gesellschaft, vol. XXIV, 1870, p. 356; likewise in other books, Steinschneider, loc. cit., p. 351. In the book \emph{de mundo}, to find the lunar mansions, he bids one first determine the equated place (i.e. the true longitude) of the moon «secundum viam tab. Albategni» (by the method of the tables of Albategni); see Steinschneider, \emph{Ueber die Mondstationen}, in Zeit. d. d. morg. Ges., vol. XVIII, 1864, p. 161.}. The famous Maimonides\PrNote{2}{XXXIV}{Born at Córdoba on 30 March 1135; he died at Cairo on 13 Dec. 1204; see H. Graetz, \emph{Geschichte der Juden}, 2nd ed., Leipzig 1870 ff., vol. VI. — The years in Suter, \emph{Die Mathematiker}, p. 132, are to be corrected.} tacitly follows our astronomer in the eighth treatise of the work \emph{Mishnēh Tōrāh}, «Repetition of the Law», which is entitled \emph{hilkōt qiddūsh hā ḥōdesh}, «rules on the sanctification of the new moon», ch. XII; for there he puts the mean motion of the sun at 28° 35′ 1″ in 29 days, or 348° 55′ 15″ in the «ordinary», or lunar, year, which agree exactly with al-Battānī's tables (vol. II, pp. 22 and 20), and the motion of the solar apogee at 54″ a year\PrNote{3}{XXXIV}{Col. 312 of the edition of that eighth treatise, with the Latin translation of L. Compiègne de Veil, given by Bl. Ugolinus, \emph{Thesaurus antiquitatum sacrarum}, Venice 1744–69, vol. XVII. That al-Battānī is mentioned in it, as Steinschneider, \emph{Die hebr. Uebers.} p. 550, asserts, is not true.}. In computing the arc of visibility of the new moon, however, he follows an easier method, but less exact, than al-Battānī's\PrNote{4}{XXXIV}{Ch. XVII of the same eighth treatise (Ugolinus, col. 354). He lays down that the new moon certainly appears when the arc of vision is between 11° and 12° and the elongation from the sun 11° or more; or when the arc is from 12° to 13° and the elongation 10° and more; or when the arc is from 9° to 10° and the elongation 13° or more. On Maimonides' principles in this computation E. Baneth has treated, \emph{Maimuni's Neumondsberechnung}, Berlin 1898–1902, 3 parts (Beigaben zu den Berichten über die Lehranstalt für die Wissenschaft des Judentums in Berlin), a book that I have not had the chance to see.}. — That the name of al-Battānī occurs more than once in the \emph{yĕsōd ʿōlām}, «Foundation of the World», composed by Isaac Israeli in 1310, is attested by Steinschneider on Baldi, pp. 450 and 455 (extr. pp. 26 and 29). What Lēwī ben Gersōn (Leo de Balneolis) took from our astronomer we shall see below. It is worth mentioning, unless there is an error in Steinschneider's notice\PrNote{5}{XXXIV}{Steinschneider, \emph{Mondstationen}, p. 174, n. 79.}, that in the unpublished \emph{ʿērek hā ḥălōph}, written at Tarascon in 1365, ʿImmānūʾēl ben Yaʿăqōb (Bonfils) constructed astronomical tables according to al-Battānī's. Lastly, Ēliyyāh ben Mōsheh Bashyaṣī, an adherent of the sect of the Karaites, who died in 1490, constructed tables of the lunar and solar motions «for the latitude of Constantinople [41½°] according to the doctrine of al-Battānī and the doctrine of the sage ʿImmānūʾēl, author of the book of the [six] wings», \emph{bĕ ōphaq Qōsṭandūnā lĕ daʿat al-Battānī wĕ lĕ daʿat hā ḥākām ʿImmānūʾēl baʿal hak-kĕnāphīm}\PrNote{6}{XXXIV}{The passage is quoted by J. Selden, \emph{De anno civili veteris ecclesiae seu reipublicae Iudaicae dissertatio}, published again in Ugolinus's \emph{Thesaurus}, vol. XVII, col. 202. Selden had wrongly translated: «Emanuelis geographi» (of Emanuel the geographer). It is that same ʿImmānūʾēl ben Yaʿăqōb mentioned above; the book «\emph{of the six wings}», also written in 1365, deals with celestial matters. — Among the Jews who knew or used al-Battānī's computations Steinschneider, \emph{Die hebr. Uebers.}, p. 550, counts ʿObadyāh ben Dāwid (about AD 1341), Yĕhūdāh Shĕmūʾēl ben ʿAbbās and Yĕhūdāh Moscono of Ochrid (fourteenth century); but we have seen that in these matters one cannot always rely on Steinschneider.}.

Nor was its fame content with the bounds of the East alone; for, after the translations of Robert of Chester (or of Ketton) and of Plato of Tivoli, the name of al-Battānī traveled through the lands of Europe too. That Robert had already composed «\emph{Canones in motibus caelestium corporum ad meridiem urbis Londoniarum}» \Nal{XXXV}(canons on the motions of the celestial bodies for the meridian of the city of London), divided into two parts, of which the first is computed for the year 1169 on the authority of the Toledan Tables of Arzachel, the second for the year 1150 «\emph{iuxta Albaten} (var. \emph{Albategnium}) \emph{Harecensis}» (according to Albaten of Harec), i.e. al-Battānī al-Raqqī\PrNote{1}{XXXV}{Steinschneider mentions two codices, \emph{Zum Speculum Astronomicum}, p. 392.}. That the Arab astronomer conveniently reduced the doctrines of the Almagest to a compendium is asserted by Rudolf of Bruges, writing at Toulouse in 1143 or 1144, as I noted above (p. xxv); and the unknown man who at the end of the twelfth century or the beginning of the thirteenth composed his \emph{Almagestum parvum}, of which I have treated sufficiently in § 3, no. III, pp. xxvi–xxvii, always had him at hand. William of Auvergne, who died in 1249, praises him as a noble philosopher who had only his name (Muḥammad, or Mahometus) in common with the accursed prophet of the Arabs\PrNote{2}{XXXV}{«And do not suppose that he was Macometus the philosopher, who was called Albategin: for of this man Plato of Tivoli translated the book on astrology from the Arabic tongue into Latin; and the philosophical and profound nobility of his books evidently proves that he had only the name of Macometus in common with that man — I will not say a rustic, but, as someone says most truly, a cattle-like and swinish man. For far be it that so great a philosopher should be so foolish and hold such peculiar views» (Guilielmi Alverni \emph{opera omnia}, Orléans 1674, vol. I, p. 50; in Boncompagni, \emph{Delle versioni fatte da Platone Tiburtino}, Atti dell'Accad. Pont. de' Nuovi Lincei, vol. IV, Rome 1851, pp. 247–48).}; Henry Bate, in his \emph{Magistralis compositio astrolabii}, written in 1274, plainly shows how much of al-Battānī he had read and how much he valued him\PrNote{3}{XXXV}{Besides the passage that I adduced on pp. 308–09, f. c8r (speaking of the seasonal and the equinoctial hours): «the cause of this difference between these two kinds of hours is set out well enough by Ptholemeus, Geber, Albategni, Abraham and the other masters of observations». Elsewhere, after saying that his instrument was adapted to the theory of the trepidation of the fixed stars, or the motion of the eighth sphere, he goes on thus (f. d4r–v): «But Ptholemeus and Geber, Albategni, Abraham the Jew [Ibn Ezra] and Açophius [al-Ṣūfī], and the other masters of proofs too, and above all the eastern astronomers, considering the motions of the planets according to the ninth sphere, founded their radices on this: and this is plain in the tables of Ptholomeus, Albategni and Abraham, in the \emph{Pisan} and \emph{Winchester} tables, and in others». From this passage, however, one may not infer that Henry Bate knew al-Battānī's \emph{tables} besides his chapters.}. — Gerard of Sabloneta (Sabbioneta), an astronomer of the thirteenth century who is not rarely confused with Gerard of Cremona (twelfth century), knew al-Battānī's work by hearsay, not by sight; for in his \emph{Theorica planetarum}, Bologna 1480 (at the end of the \emph{Spera mundi} of John of Sacrobosco the Englishman), f. 35v, dealing very briefly with the determination of the apogee and the eccentricity of the sun, he goes on thus: «and in this way Albategni \emph{is said} to have found how much the apogees of the planets move in a year, a month and a day: and he composed tables for this: and he had a great astrolabe [sic!], namely of three cubits or of greater size». Elsewhere, however, he tells things altogether false; f. 34v: «The composers of the tables on Arim, which is a city in India, are said to have been Nembroth\PrNote{4}{XXXV}{Nembroth the giant is counted among the most ancient astronomers by other writers of the Middle Ages too; see Steinschneider, \emph{Zum Speculum Astronomicum des Albertus Magnus}, pp. 380–81.}: \Nal{XXXVI}Hermes: Hyconimus\PrNote{5}{XXXV}{Steinschneider, \emph{Zum Speculum}, p. 381, suspects that he is Armanus or Humenus, the author of astronomical tables, on whom Steinschneider pp. 365–66. This Humenus, however, whose tables al-Zarqālī had edited anew, I think is Ammonius of Alexandria, mathematician, rhetorician and philosopher at the end of the fifth century, who, as the philosopher Stephanus (first half of the eighth century) attests in his book \Gr{περὶ τῆς μαθηματικῆς τέχνης}, «\emph{on the mathematical art}», constructed tables for the era of Philip Arrhidaeus: \Gr{ὁ δέ γε Θέων καὶ Ἡράκλειος καὶ ὁ Ἀμμώνιος τοῖς τοῦ Φιλίππου} [\Gr{ἔτεσιν ἐχρήσατο}] \Gr{καὶ μησὶν Αἰγυπτιακοῖς} (the passage was edited by Fr. Cumont in the \emph{Catalogus codicum astrologorum graecorum}, Brussels 1899 ff., vol. II, p. 182). The treatise on the astrolabe that is often attributed to Ammonius in the codices has as its author Nicephorus Gregoras (\Gr{Νικηφόρος ὁ Γρηγορᾶς}), as P. Tannery showed in the \emph{Revue de philologie}, vol. XII, 1888, p. 61.}: Ptholomaeus: Albategni: Albumazar: Algorismus»; and f. 35r, on the apogees of the planets: «Likewise they are said by Albategni to be moved one degree in 60 years and four months, always to the east»\PrNote{1}{XXXVI}{The same things, with others, in almost the same words, are in the anonymous little book \emph{de motu octave spere}, printed at the end of the \emph{Theorica planetarum} (Bologna 1480), f. 39r. I suspect that the author of that little book is Gerard of Sabloneta himself. — Steinschneider errs greatly, in several of his writings, in confusing it with the unpublished book of the same title written by Thābit ibn Qurra; moreover Steinschneider asserts that Thābit's book also came out at Venice in 1518 (at the expense of the heirs of Octavianus Scotus), whereas this edition gives Tebith's \emph{de imaginatione Sphere} (cf. Boncompagni, \emph{Delle versioni fatte da Platone Tiburtino}, pp. 261 and 269–70). Steinschneider's authority led Suter into error, \emph{Nachträge und Berichtigungen zu «Die Mathematiker und Astronomen der Araber»}, in Abhandlungen zur Gesch. der mathematischen Wissenschaften, vol. XIV, 1902, p. 163.}\footnote{Nallino's Addenda et emendanda (Part II, pp. XVI–XVII) report that, following indications from Phil. Angelitti, Nallino found the little book \emph{de motu octave spere} (Bologna 1480) to agree entirely with the first part of the last chapter («on the motion of the eighth sphere») of Georg Peurbach's \emph{Theoricae novae planetarum}, from which it must therefore have been excerpted; Peurbach plainly took his information about al-Battānī from Gerard's \emph{Theorica}.}. Albertus Magnus, in the passage cited on pp. xxiv and xxv, commends al-Battānī's work, which he knew from Plato's translation; Alfonso X of Castile collected writings into the \emph{Libros del saber de astronomia}, which not rarely rest on our author's authority, as I have shown in my notes. John of Lignères\PrNote{2}{XXXVI}{Jean de Lignères, born near Amiens and living at Paris in 1322. On him Steinschneider, \emph{Intorno a Iohannes de Lineriis e Iohannes Siculus}, in Bullettino di Bibliografia e di storia delle scienze matematiche, vol. XII, 1879, pp. 345–351 (and Boncompagni's additions, pp. 375–77); \emph{Notice sur les tables astronomiques attribuées à Pierre III d'Aragon}, in Bullett. XIII, 1880, pp. 422–26; M. Curtze, \emph{War Johannes de Lineriis ein Deutscher, ein Italiener oder ein Franzose?}, in Bibliotheca Mathematica hrsg. von G. Eneström, Neue Folge, vol. IX, 1895, pp. 105–06; von Braunmühl, \emph{Vorlesungen über die Geschichte der Trigonometrie}, Leipzig 1900, vol. I, p. 107.}, in chapter XXVIII of the \emph{Canones ad Tabulas Alphonsinas}, mentions our author and the eccentricity of the solar orbit determined by him\PrNote{3}{XXXVI}{Steinschneider gave this passage from a Vatican codex, \emph{Études sur Zarkali}, § 14, in Bullet. XVII, 1884–85, p. 782, n. 1.}; perhaps too, if I may propose a conjecture, it was after reading the astronomical work that he first formed the plan of constructing his \emph{table of sines}\PrNote{4}{XXXVI}{It is still unpublished, as is his treatise on trigonometry.}. In the same age John of Genoa ends his still unpublished \emph{Canones eclipsium} (of the year 1332) with these words: «But see the way of correcting [the times of the eclipses] in Albategni and in the canons of master Io. de Lineriis..... Here end the canons of eclipses that master John of Genoa compiled, extracting them partly from the common canons, partly from Albategni, partly from the lesser Almagest\PrNote{5}{XXXVI}{Of which I have spoken in § 3, no. VI, pp. xxvi–xxvii.}, partly from master John of Sicily.....»\PrNote{6}{XXXVI}{In C. de Simoni, \emph{Intorno alla vita ed ai lavori di Andalò di Negro}, in Bullett. VII, 1874, pp. 330–31. — Steinschneider, \emph{Zarkali}, p. 780, thinks he is perhaps the same man as Joh. de Saxonia.}. The famous Lēwī ben Gersōn, or Leo de Balneolis, the Jew, in the Latin version of his astronomy, cod. Vatic. Lat. 3098, more than once adduces observations of \emph{Albetem}, that is, of al-Battānī. Nor should it be passed over that even in the second half of the fifteenth century Johannes Lucilius Santritter of Heilbronn, \emph{In tabulas Alfonsi canones seu propositiones}, prop. XXXII, sets out al-Battānī's precepts on the limits of the eclipses of the sun\PrNote{7}{XXXVI}{I reported the passage on p. 281, wrongly attributing it to the Alfonsine Tables themselves; for in the edition printed at Venice at the expense of P. Liechtenstein, 1518 (so on the front of the book, but at the end, f. 120v, 1521), those Canons are put before the Tables without any distinction or title. Only at the beginning of f. 28v, before the list of errata, is found written: «Here end the canons or propositions on the tables of Alfonsus, of the famous Germans Ioannes Saxoniensis and Ioannes Lucilius Santritter of Heilbronn». — That what is related from al-Battānī belongs to Santritter, not to John of Saxony, appears from a comparison of the editions of 1492 (Venice, by Iohannes Hamman de Landoia) and of 1518 (or 1521) with the edition of 1483 (Venice, by Erhard Ratdolt of Augsburg), which contains only the «\emph{in tabulas Alfontij canones}» of «Iohannes Saxoniensis».} and on computing the apparent conjunction of the luminaries\PrNote{8}{XXXVI}{Ed. 1518, f. 19r–22r, teaches the computation of the «diversities of aspects», i.e. of the parallaxes, in eclipses of the sun in a way similar to al-Battānī's precepts (pp. 104–105), concluding: «But this rarely happens, namely that the second [parallax] exceeds the third, that is, that the third is less than the second, unless the moon is then near the horizon; and then the difference between the two diversities [i.e. parallaxes] will appear very small. And this is the opinion of Albategni on the diversity of aspect of the moon for finding an eclipse of the sun, when the third diversity of aspect is greater or less than the second» (cf. al-Battānī p. 105, ll. 35–37). — Plainly from al-Battānī too comes what is in proposition XXVII (f. 14v of the ed. of 1518) on the latitudes of the three superior planets: «take the northern latitude, which is called \emph{Effregion septentrionalis} [sic].....: take from the lower half the southern latitude, which is called \emph{Effregion meridionale} [sic]». Let this passage be added to those that I reported on p. 282.}.

\Nal{XXXVII}Others too will easily be added to these writers by anyone who is able to go through the many mathematical and astronomical small works of the Middle Ages, buried today in oblivion in our libraries, and to judge what they owe to al-Battānī, even when they are silent about his name\PrNote{1}{XXXVII}{C. de Simoni, \emph{Intorno ad Andalò di Negro}, p. 322, thinks that the table of the culminations and declinations of the chief fixed stars placed by Andalò (fourteenth century) at the end of his treatise on the astrolabe was taken from al-Battānī, for the reason that, together with other chief stars (such as \Gr{α} Cor. borealis), \Gr{α} Hydrae or Alphard is left out, «della quale ultima omissione in specie Albategnio viene accusato dall'Arabo es-Sufi» (for which last omission in particular Albategnius is accused by the Arab es-Sufi). But al-Ṣūfī (whose words I adduced on p. 295) by no means says that al-Battānī left out that star; in fact \Gr{α} Hydrae is given in al-Battānī's table, vol. II, p. 185, no. 66.}.

The astronomical work, on the other hand, seems to have been unknown to the Byzantine writers\PrNote{2}{XXXVII}{The third fragment of the book \emph{de astronomia} of George Pachymeres (\Gr{Γεώργιος ὁ Παχυμήρης}, thirteenth century), which Th. H. Martin edited in Greek and Latin at the end of the work of Theon of Smyrna, \emph{Liber de astronomia}, Paris 1849, p. 402 ff., Martin himself entitled «on the motion of the fixed stars, from the different observations of Ptolemy and Albatenius....», because Pachymeres, p. 404 of the text, 405 of the translation, says «that the eighth sphere has a motion of its own from west to east, and moves one degree, in the same direction as the universe, in 100 years, or, \emph{according to others}, in 66 years». But I have shown on pp. 292–93 that the motion of 1 degree in 66 years was adopted by many writers; therefore one may not attribute to Pachymeres a knowledge of al-Battānī's work. Steinschneider wrongly deduced from Martin's title, on Baldi p. 454 (extr. p. 28): «L'autore Greco Gr. Pachymeres ne [i.e. of al-Battānī's book] ha fatto uso» (the Greek author G. Pachymeres made use of it).}, although its fame reached them through the Greek recension of the astronomical lectures of the Persian \Gr{Σὰμψ μπουχαρής} (cf. above, p. xxxi, n. 5), in which a \Gr{Σύνταξις} whose author is \Gr{ὁ Πατανῆς} is mentioned\PrNote{3}{XXXVII}{I shall give the passage (\emph{Catal. codd. astrol. graec.} I, 88) in the notes on the tables of the mean motions of the sun and the moon, vol. II, pp. 72–77.}; from this, undoubtedly, Theodore Meliteniotes took his information about al-Battānī in his \Gr{Ἀστρονομικὴ Τρίβιβλος}, written about 1361\PrNote{4}{XXXVII}{In the third book, after the list of chapters, \Gr{Πατανῆς μὲν γάρ τις τῶν παρ' αὐτοῖς} [i.e. \Gr{Πέρσαις καὶ Ἄραψι}] \Gr{ἀστρολόγων}; in Usener, \emph{Ad historiam astronomiae symbola}, Bonn 1876 (Universitäts-Programm), p. 15.}.

But at the beginning, among us, of that very great renewal of the arts and of studies which closes the Middle Ages and is the beginning of the modern age, the great weight of al-Battānī's book became apparent, perhaps even more than it had before. Regiomontanus (6 June 1436 – 6 July 1476), the prince of the mathematicians and astronomers of that age, gave the greatest care to gaining an exact knowledge of al-Battānī's work, of which several traces survive. Plato of Tivoli's translation first came out in print at Nuremberg in 1537, from a copy that Regiomontanus had furnished here and there with notes in his own hand\PrNote{5}{XXXVII}{Six of them, entitled «additiones Ioh. de Monteregio» (additions of Joh. de Monteregio), occur in the printed editions: in the middle of ch. III, f. 6v of the Nuremberg edition; at the end of the same, f. 8r; in ch. XI (wrongly inserted in the twelfth), f. 16r (on which I spoke on p. 185); in XXVI, f. 25r–v (on which p. 200); in XXX, f. 37v; and in L, f. 77v. — Perhaps the small note mentioned by me on p. 204 is also Regiomontanus's.}. \Nal{XXXVIII}In his letters, to refute the doctrines of the Alfonsine Tables on the motion of the eighth sphere, or the trepidation, he relies on his own observations and on those of Ptolemy and al-Battānī\PrNote{1}{XXXVIII}{The letters have now been edited by M. Curtze, \emph{Urkunden zur Geschichte der Mathematik im Mittelalter und der Renaissance}, fasc. I, Leipzig 1902, pp. 192–336 (= Abhandlungen zur Gesch. der mathematischen Wissenschaften, vol. XII). — On the passage adduced by me on p. 198 on Delambre's authority, see the \emph{Addenda}.}; and in the \emph{Epitome of the Almagest}\PrNote{2}{XXXVIII}{Iohannis de Monteregio \emph{et} Georgii Purbachii \emph{Epitome, continens propositiones et annotationes, quibus totum Almagestum..... dilucida et brevi doctrina..... declaratur et exponitur}, Basel 1543.} he often adduces the authority of our astronomer, as in book III, prop. 2, pp. 47–48, on the length of the tropical year; III, 13, pp. 56–57, on the length of the four parts of the year, the eccentricity of the solar orbit and the greatest equation of the sun; IV, 12, p. 78, on the corrections that al-Battānī had made to Ptolemy's mean lunar motions; V, 21, pp. 100–103, on the eclipses, the distances and the diameters of the sun; V, 35, p. 107, reporting al-Battānī's precepts (p. 80, l. 37 to 81, l. 3) for deriving the parallaxes of altitude from the tables\PrNote{3}{XXXVIII}{Where he rightly interpreted al-Battānī: «Therefore», i.e. because of the geocentric distances of the sun, which differ from the single one taken by Ptolemy, «if you seek, wishing to correct the diversity of aspect of the sun from the tables of Ptolemy, add to it its \emph{nineteenth} part» (cf. my notes, pp. 257–58). «... Therefore for the other places of the eccentric of the sun [i.e. away from the apogee] Albategni bids one enter the table of the equations of the moon with the argument [i.e. the anomaly] of the sun, for the proportional minutes.....».}; VI, 7, p. 118, on the limits of the solar eclipses, and VI, 8, p. 119, on the limits of the eclipses of the moon (passages that you may see in my notes on vol. II, p. 32 of the tables); VII, 6, p. 145, on the motion of the fixed stars and the doctrine of trepidation; and lastly IX, 1, 163. — But what profit Regiomontanus took from our astronomer appears also from other places in his works in which the name of al-Battānī is not mentioned. I have reported two examples in my notes, pp. 193 and 322; but of far greater weight is what von Braunmühl, \emph{Vorlesungen über die Gesch. der Trigonometrie}, vol. I, pp. 130–31, was the first to notice, namely that Regiomontanus\PrNote{4}{XXXVIII}{Ioh. de Monte Regio, \emph{De triangulis omnimodis libri quinque}, Nuremberg 1533, book V.} learned from al-Battānī the use of \emph{versed sines} and of the \emph{orthographic projection} in the problems of spherical trigonometry\PrNote{5}{XXXVIII}{Yet I do not think true what von Braunmühl asserts on p. 131, that Regiomontanus, in the second proposition of book V, uses the same figure and solution as in the addition to chapter XI of al-Battānī; there is some likeness, not identity.}.

The other astronomers of the same and of a later age valued al-Battānī's observations highly for correcting the tables of the celestial motions, and very often reported them in their writings. Nicholas of Cusa (1401–64) adduces them in the \emph{Reparatio calendarii} and in the \emph{Correctio tabularum Alphonsi}\PrNote{6}{XXXVIII}{So G. Uzielli, \emph{La vita e i tempi di Paolo dal Pozzo Toscanelli}, in Raccolta di documenti e studi pubblicati dalla R. Commissione Colombiana, Rome 1892–94, part V, vol. I, pp. 269 and 270. — On the knowledge of al-Battānī in Joh. Bianchini, see the \emph{Addenda} (on p. 198).}; and so do Copernicus (1473–1543), who calls our author «Mahometus Aractensis», Tycho Brahe\PrNote{7}{XXXVIII}{He lived 1546–1601. Besides the passages that I reported on pp. 290 and 294, cf. his \emph{Progymnasmata}, vol. I, pp. 37–39 (on the length of the tropical year), 52 (on the apogee of the sun), 138–39 and 253–55 (on the longitudes and the motion of the fixed stars).} and Riccioli (1598–1671).

The famous Halley (1656–1742) too, thinking that great profit could be drawn from his so accurate observations, tried with no small labor to emend in many places the numbers corrupted in both editions of Plato's translation\PrNote{8}{XXXVIII}{Edm. Halley, \emph{Emendationes ac notae in vetustas Albatenii Observationes Astronomicas, cum restitutione tabularum lunisolarium eiusdem Authoris}, in Philosophical Transactions [of the R. Society], London 1693, vol. XVIII, no. 204, pp. 913–21. — I have reported part of his corrections in the notes, pp. 56–57. In restoring the radices of the mean motion of the sun for the years AD 881–901 he made an error of only 42″; a greater one in the radices of the motion in longitude of the moon. For in the years 881, 891 and 901 his numbers (p. 920) are 237° 29′, 117° 42′, 11° 4′ in place of 237° 38′ 58″, 117° 51′ 27″, 11° 14′ 33″, that is, with an error oscillating between −9′ 27″ and −10′ 33″. The motion of the ascending node is exact, the seconds left out.}, though not always with complete success; \Nal{XXXIX}and he judged al-Battānī thus (loc. cit., pp. 913–14): «This author was certainly of admirable acuteness for his age, and most practiced in conducting observations, as appears from this, that, having taken the moments of the equinoxes, he would seem to have restored the motion of the sun entirely, if, departing further from Ptolemy's footsteps, he had seen that the eccentricity of the sun must be bisected.....\PrNote{1}{XXXIX}{[Ptolemy had bisected the eccentricity in the other planets (the moon and Mercury excepted), using the circle that later writers called the \emph{equant}. — Schiaparelli.]}. But his observations, the only ones we have through so many centuries that elapsed between Ptolemy and Regiomontanus, deserve by right to be preserved and placed among the most precious \Gr{κειμήλια} of Urania; especially as they afford excellent uses in demonstrating the inequality of the annual time, as I am trying to prove on another occasion». Two years later, noting that certain English merchants had come as far as al-Raqqa, called Yarecca by them, he wrote\PrNote{2}{XXXIX}{\emph{Some account of the ancient state of the city of Palmyra, with short remarks upon the inscriptions found there}, in Philosophical Transactions, no. 218, 1695, p. 174.}: «The Latitude thereof was observed by that \emph{Albatāni} with great accurateness, about eight hundred years since; and therefore I recommend it to all that are curious of such Matters, to endeavour to get some good Observation made at this Place, to determin the Height of the \emph{Pole} there, thereby to decide the Controversie, whether there hath really been any Change in the \emph{Axis} of the earth, in so long an Interval». Afterwards he urges travelers or merchants living there to observe accurately the phases of lunar eclipses in the cities of \emph{Baghdad}, \emph{Aleppo} and \emph{Alexandria}, and in this way to determine their longitudes, which would serve astronomical science not a little; «for in and near these Places were made all the Observations whereby the Middle Motions of the \emph{Sun} and the \emph{Moon} are limited: And I could then pronounce in what Proportion the moon's Motion does Accelerate; which that it does, I think I can demonstrate, and shall (God willing) one day, make it appear to the Publick». I have chosen to report this in his own words, so that the error that is still always repeated today, that Halley deduced the secular acceleration of the lunar motion from al-Battānī's observations, may not be repeated\PrNote{3}{XXXIX}{J. C. Houzeau sets the matter out wrongly thus, \emph{Vade Mecum de l'astronome}, Brussels 1882, p. 539: «\emph{Halley} ayant examiné, en 1693, les observations de la lune d'\emph{Albategnius}, crut qu'il serait nécessaire, pour les représenter, d'ajouter à l'expression de la longitude de l'astre, un terme dépendant du carré du temps (London, P Tr. 1693, 193 [sic, read 913]; 1695, 174). Cette opinion fut confirmée par \emph{Dunthorne} (London, P Tr., 1747, 412 [sic!]), et bientôt ne laissa pas de doute» (Halley, having examined in 1693 the observations of the moon by Albategnius, thought that to represent them it would be necessary to add to the expression of the longitude of the body a term depending on the square of the time .... This opinion was confirmed by Dunthorne ...., and soon left no doubt). In the earlier dissertation Halley had not said a word about the lunar acceleration. — The error was already in La Lande, \emph{Astronomie}, 1st ed., Paris 1764, vol. I, p. 583, § 1163.}. The most distinguished English astronomer had indeed suspected it, considering the ancient eclipses; but he did not determine its amount in his writings.

Al-Battānī's observations were used in the study of the motion of the moon by Rich. Dunthorne, \emph{A Letter to the Rev. Mr. Richard Mason, concerning the Acceleration of the moon}\footnote{The print has «Lune».} (Philosophical Transactions, no. 492, 1749, pp. 162–72). For he says on p. 163: «Then I compared the four well-known Eclipses observed by \emph{Albategnius} with the Tables, and found the computed Places of the moon in three of them considerably too forward: \Nal{XL}This, if I could have depended upon the Longitude of \emph{Aracla}, would very much have confirmed me in the Opinion, that the moon's mean motion must have been swifter, in some of the last Centuries than the Tables make it; though the Differences between these Observations, and the Tables, are not uniform enough to be taken for a certain Proof thereof»\PrNote{1}{XL}{Nor must it be forgotten that Halley could not always emend the numbers of Plato's translation correctly.}. Afterwards, comparing the eclipses of Ptolemy and of Theon (16 June AD 364), and two observed at Cairo by Ibn Yūnus, with the tables of recent writers, he deduced (p. 171) that the variation is 10″ in 100 years and that it increases in proportion to the square of the centuries.

In the second half of the eighteenth century too, several astronomers celebrated al-Battānī with much praise, but rather often mixing false things about him with true ones. La Lande, in the first edition of his Astronomy, Paris 1764, adduces his observations to prove that the obliquity of the ecliptic constantly diminishes (vol. II, p. 1027, § 2179; cf. the 3rd ed., Paris 1792, vol. III, pp. 57–58, § 2743), to determine the motion of the solar apogee (vol. I, 486, § 982; cf. 3rd ed., II, 74, § 1313), and the true amount of the precession (3rd ed., I, 314, § 917); but he is in error when he asserts that al-Battānī fixed that motion of precession at one degree in 70 years (vol. I, 106, § 245; 3rd ed., I, 123, § 355), and the apparent diameter of the stars of the first magnitude at 45″ (vol. II, 1052, § 2226). Bailly too deals with al-Battānī\PrNote{2}{XL}{\emph{Histoire de l'astronomie moderne depuis la fondation de l'école d'Alexandrie jusqu'à l'époque de MDCCXXX}, Paris 1779, vol. I, pp. 228–32, 592–96.}; but, besides the errors in his life already mentioned, he says on p. 596 nothing but the falsest things about his trigonometry, drawn from Regiomontanus's very faulty observations on chapter XXVI\PrNote{3}{XL}{Cf. what I said in the notes, pp. 200–04; Bailly refers Regiomontanus's inept censures of this chapter to the whole of al-Battānī's work.}, and he wrongly relates that al-Battānī determined the \emph{proper} motion of the apogee of the sun, 4″ 32‴ a year\PrNote{4}{XL}{Bailly, vol. I, pp. 229–30 and 593–94. — From supposed computations, which al-Battānī never made, R. Wolf derives a yearly proper motion of 21″, \emph{Geschichte der Astronomie}, Munich 1877, p. 47; \emph{Handbuch der Astronomie}, Zürich 1890–93, vol. I, p. 447, § 206.}. J. F. Montucla increases this error, asserting that he not only knew the proper motion of the apogee of the sun but also suspected a motion of the apogees of the planets distinct from the precession\PrNote{5}{XL}{\emph{Hist. des mathématiques}, new ed., Paris, year VII–X, vol. I, p. 364; on al-Battānī I, 362–64 and 409.}. All those men plainly borrowed their information from the writings of Riccioli and others rather than from the astronomical work itself.

Delambre, \emph{Histoire de l'astronomie au moyen âge}, Paris 1819, pp. 16–62, tried to draw out al-Battānī's doctrines from Plato's translation as far as could be done; but the obscure and unskilled translator often led so great a man into serious errors. And Delambre, solving many problems according to his own mind rather than the author's, and sometimes mixing his own formulas with al-Battānī's, was the reason why later Hankel\PrNote{6}{XL}{\emph{Zur Geschichte der Mathematik im Altertum und Mittelalter}, Leipzig 1874, p. 281; \emph{Storia delle matematiche presso gli Arabi}, in Bullettino di bibliografia e di storia delle scienze matematiche, vol. V, 1872, p. 392.} and Cantor\PrNote{7}{XL}{\emph{Vorlesungen über Geschichte der Mathematik}, vol. I, pp. 632–33 of the first edition (1880), or I, 694 of the second (1894).}, following in his footsteps, held false opinions about al-Battānī. For of the many who after Delambre have written the history of mathematics or of astronomy, only von Braunmühl, \emph{Vorlesungen über Geschichte der Trigonometrie}, Leipzig 1900 f., vol. I, pp. 50–54, has ventured to turn over Plato's translation again, treating al-Battānī's trigonometry far better than all his predecessors, as I shall say in no. IV.

\Nal{XLI}What false things others ignorant of astronomy and mathematics have said about al-Battānī\PrNote{1}{XLI}{Such as G. Andres, \emph{Dell'origine e progressi d'ogni letteratura}, Parma 1782–1822, vol. IV, p. 337; S. Assemani, \emph{Globus caelestis Cufico-Arabicus Musaei Borgiani illustratus}, Padua 1790, pp. xxv–xxvi; G. de Rossi, \emph{Dizionario storico degli autori arabi più celebri}, Parma 1807, pp. 46–47; etc. — How many absurdities even astronomers have asserted about our author appears well enough from J. H. von Mädler, \emph{Geschichte der Himmelskunde}, Braunschweig 1873, vol. I, pp. 92–93. W. Rouse Ball, \emph{Breve compendio di storia delle matematiche, versione dall'inglese}, Bologna 1903, vol. I, p. 170, says that al-Battānī was «nato a Batan nella Mesopotamia nell'877» (born at Batan in Mesopotamia in 877) (so he would have made astronomical observations as a babe at the breast!).} it is useless to recall here.

III. \emph{Our own judgment of the astronomical work.} — Having briefly reviewed the judgments of others, let us now see what al-Battānī's work looks like from the complete Arabic text.

The author modestly admits that he follows in Ptolemy's footsteps, though he has changed some of his elements on the authority of new observations (p. 5, ll. 23–34), and that he wished to make the way plain for those who had given themselves to astronomical studies (ibid., ll. 36–38). He knew the \emph{Almagest} only from Arabic translations\PrNote{2}{XLI}{From the \emph{Syriac}, it seems; cf. vol. II, the observations on the chronological and geographical matters and on the rose of the winds.} (p. 66, ll. 27–29, and cf. p. 282, n. \emph{a}), but he had carefully collated copies that sometimes differed in the numbers (p. 126, l. 7, and the note, pp. 297–98). The passages of the Almagest that he adduces here and there agree very well with the Greek text, though it appears from the catalogue of the fixed stars (vol. II, pp. 153, 154, 156) that the translators did not always understand the Greek rightly; moreover on pp. 40 (l. 29 ff.), 96 (l. 3) and 126 (l. 35) al-Battānī attributes some things to Ptolemy not altogether correctly, as I have noted in my notes\PrNote{3}{XLI}{The corruptions in the names of the winds, vol. II, p. 92, were already in the Greek copies.}. The \emph{Tetrabiblos}, whose doctrines he tacitly sets out on pp. 129–30, he mentions on p. 134, ll. 40–41, after describing its method of directing the aphetae; the passage on p. 149, however, in which the same book is quoted, seems to me spurious. Whether he had the \emph{Geography} in his hands is uncertain; cf. p. 20, l. 11, and my observations on the geographical tables, vol. II.

The \emph{Canones}, or \emph{Handy Tables}, of Theon of Alexandria he mentions on pp. 69, 82, 84 and 105, and from them he took the tables of the parallaxes for all the climes, vol. II, pp. 95–101; from Theon too undoubtedly come the things related at the beginning of chapter LII (up to p. 127, l. 10), and perhaps the «orders of the declination», p. 13, ll. 22–26.

On pp. 19–20, and in the heading of the geographical tables, vol. II, pp. 33–54, there occurs the \emph{kitāb ṣūrat al-arḍ}, «book of the figure of the Earth», of an unknown author, of which I shall speak in the observations in vol. II. Besides this book, Ptolemy and Theon, he mentions no author's name. Yet it is certain that al-Battānī drew from other sources too. For on pp. 17–19 he relates geographical matters on the authority of «\emph{certain ancients}», who, as I have shown in the notes, pp. 165–77, were Syrians following the Ptolemaic geography; nor does he correct their serious error on p. 17. Likewise on pp. 120–23 he sets out the distances and the sizes of the heavenly bodies as they were found «\emph{by the more recent sages after Ptolemy}»; on p. 40 he relates new things about the sidereal year of the ancient Egyptians and Babylonians, and about the astrologers who professed the trepidation of the fixed stars (p. 127); he indicates, not without errors, the lunar mansions that the \emph{Arabs} (who are not, however, mentioned in that place) distinguished in the heavens (p. 125 and the note, pp. 295–97); he asserts on p. 5 that he has seen astronomical books that disagreed with one another; he mentions unskilled men of his age who held altogether false opinions about the new moon, and the opinions of the ancients (Hebrews and Indians?) (pp. 86, 88); he divides the gnomon into 12 parts, following the example «\emph{of the calculators}», p. 22; \Nal{XLII}and about the arc of visibility of the fixed stars he reports what some «say» (p. 120, ll. 2–7). The information on calendars comes from a source other than Ptolemy and Theon, as do some other things that will be mentioned below.

The corrections that he makes to Ptolemy he sometimes mentions, but without any boasting. So on p. 12 on the obliquity of the ecliptic; 41–47 on the length of the four seasons of the year, on the motions of the sun and on the eccentricity of its orbit; 55–59 and 60–61 on the computation of the angular diameters of the sun, the moon and the shadow, by which he found that the diameter of the sun varies and gives occasion to annular eclipses (p. 58); 54 on the tables of the moon; 66 on the motions and the apogees of the planets; 10–11 on the sines taken in place of Ptolemy's chords. On pp. 127–28 he excuses Ptolemy, who, because of the fewer observations of the more ancient astronomers, had not determined the motion of the precession well.

But in other matters, and not small ones, in which he departs from Ptolemy, he buries the disagreement in silence, as though fearing to be reproached for little reverence towards the supreme Greek astronomer. So in the different doctrine of the equation of time, p. 49; in the parallax of the inferior planets, p. 77; in the new and most elegant computation of the magnitudes of the lunar eclipses, pp. 99–100; in the more exact computation of the parallax in the conjunctions of the sun and the moon, pp. 104–06; in the correction of the zenith distance of the moon and of the angles by which the parallaxes are computed, p. 82; in the opportune choice of the nonagesimal for making certain observations that Ptolemy made in the meridian, p. 85; in the mathematical doctrine of the astrological projection of the rays, p. 131; in counting the arcs of visibility of the planets on the equator rather than on the ecliptic, p. 117; in the last part of the computation of the directions (cf. the note, p. 317); in the construction of a new and most convenient astronomical instrument, pp. 138–43; in the more suitable arrangement of the triquetrum, p. 144. He tacitly corrects Ptolemy's very serious error of the immobile solar apogee (cf. the notes, 216–18), and he never mentions that he computed some tables of the Almagest better, vol. II, pp. 93–94 and 138–39.

It is strange, on the other hand, that al-Battānī says nothing at all of the \emph{Arab astronomers}, although he has some things in common with the observers of the caliph al-Maʾmūn and with the Banū Mūsā ibn Shākir: the obliquity of the ecliptic, the amount of the precession of the equinoxes, the apogee of the sun affected by the motion of the precession, the apogee and the equation of the center of Venus equal to those of the sun (note, p. 242), the motion of the latitude of the moon computed from the northern node (notes, pp. 250–52). He takes the length of the degree of the meridian from the Greek-Syrian tradition, not from the very famous measurement of the caliph al-Maʾmūn, p. 19; he counts the terrestrial longitudes from the Fortunate Isles, in the Ptolemaic manner, on pp. 19 and 20 and in the geographical tables (cf. the notes on vol. II), not from the meridian of the western coast of Africa that the astronomers and geographers of the school of Baghdad used; the book \emph{of the figure of the Earth}, from which he takes the geographical coordinates, though teaching that they are not certain, is not the one that Muḥammad ibn Mūsā al-Khwārizmī had written by order of al-Maʾmūn, but a compendium or recension of Ptolemy's geography, translated into Arabic from the Syriac language and adapted in part, and not always happily, to the new knowledge of the Arabs. — Technical words of Persian and Indian origin, already adopted by the astronomers of Baghdad, such as \emph{awj} «the apogee of the eccentric»\PrNote{1}{XLII}{Al-Battānī and the old Arabic translations of the Almagest call both the apogee of the \emph{eccentric} and that of the \emph{epicycle} «\emph{the greatest distance}». Not so, however, the other Arabs, whose usage our people of the Middle Ages too followed. Guido Bonatti, the famous Italian astrologer who lived in the second half of the thirteenth century, says: «Some have thought that the aux [\emph{awj}] was the remoter place of the epicycle, laying no stress on the aux, but perhaps speaking of it equivocally, in a broad sense. But the true aux is only the remoter place of the eccentric and not of the epicycle. In the epicycle only the longer distance and the nearer distance are considered..... Moreover, that the aux is not considered in the epicycle is plain from this, that the epicycle goes round the whole eccentric. Hence it is sometimes in the aux, namely in the remoter part of the eccentric, sometimes opposite the aux, namely in the nearer part of the eccentric, sometimes between these places» (Guidonis Bonati Foroliviensis \emph{de astronomia tractatus X, universum quod ad iudiciariam rationem nativitatum, aëris, tempestatum attinet, comprehendentes}, Basel 1550, tract. III, part II, ch. I, cols. 127–28).}, \Nal{XLIII}\emph{jayb} «the sine»\PrNote{1}{XLIII}{Which al-Battānī calls «the halved chord» or «the chord».}, \emph{buht} «the unequal motion of the seven planets in a day»\PrNote{2}{XLIII}{A word not unknown to our people: \emph{buth planetarum} in the translation of the Tables of Arzachel (Bullett. di bibl. delle sc. matem., XX, 1887, 591); in proposition XXIV of Johannes Santritter on the Alfonsine Tables (cf. above, p. xxxvi, n. 7): «To find by the table made for this the \emph{Buth} of the sun and the moon and of any of the planets, that is, its unequal motion, equated, in one day». The Arabic plural is \emph{abhāt}, which occurs in the astronomical tables of an unknown author kept at Leiden (\emph{Catal. codd. oriental.}, vol. III, p. 139, no. 1156).}, al-Battānī rejected altogether, not indeed from zeal for a purer Arabic speech, but because they were not found in the translations of the Almagest\PrNote{3}{XLIII}{As appears from the index of the chief technical words in the Arabic translations of the Almagest that Klamroth gave in the \emph{Zeitschr. d. deutsch. morgenl. Gesellsch.}, vol. XLII, 1888. — \emph{Chord}, \emph{sagitta}, \emph{radix}, \emph{head} (of the Dragon) and \emph{tail}, which al-Battānī uses, are indeed translations of Indian words; but they were already in the translations of the Almagest.}. On the other hand, twice he took from certain copies of the Almagest those foolish Greek words \emph{afījiyūn} and \emph{ferījiyūn}, of which I have treated on p. 282 (cf. p. xxxvii, n.), and the Greek names of the winds, vol. II, p. 92. The well-known Persian word \emph{jawzahar} occurs on p. 75, in the title of chapter XXXVII, where, however, it seems interpolated (it is missing in the list of chapters, p. 3, and in Plato's translation); and both the passages in which \emph{haylāj} is mentioned are spurious\PrNote{4}{XLIII}{The first passage is on p. 134, last line; there the words «in this way the hilegia, set for the lives, are directed» seem to me interpolated by a reader who had not understood that \emph{haylāj} is the same as the \emph{adillāʾ} «significators» mentioned just before. Nor do they occur in Plato, who ends that chapter (LV) with the preceding words of the Arabic text: «But we consider the knowledge of these most necessary in nativities, for the directions of the significators in their places, of which Ptolemy made mention in the 4th book, which he assigned to the prognostication [sic] that he took from the science of the stars». — The other passage is p. 149, in appendix F, which seems spurious; cf. the notes, pp. 325–27.}.

That al-Battānī did this because he envied the astronomers of his own time I think hardly credible, since he was a man of such modesty that he not only did not proclaim his merits but hid them almost entirely, and avoided occasions of speaking of himself. I think it was rather from an excessive reverence for Ptolemy, compared with whom he did not judge the observers of his age worth mentioning. Nor perhaps did al-Battānī lack a particular reason for praising Ptolemy beyond measure. For in the second, third and fourth centuries after the Hijra many Muslims of different nations, in order to weaken the supreme authority of the genuine Arabs in public affairs, had begun to extol to the skies the glory of the ancient nations, and to set the barbarism of the wandering Arabs against it. They were called \emph{Shuʿūbī}, pl. \emph{shuʿūbiyya}\PrNote{5}{XLIII}{I. Goldziher has discussed them, \emph{Muhammedanische Studien}, Leipzig 1888–90, vol. I, pp. 147–216.}. Those who were of Persian stock argued that the sciences, literature, institutions, customs and history of the Persians had far surpassed those of the Arabs even in the most ancient time; and they tried to disparage the Arabic language itself in every way, with arguments not rarely foolish. Others, born of the Coptic nation, boastfully celebrated the monuments of the ancient Egyptians and with invented fables composed wonderful annals of the ancient kings\PrNote{6}{XLIII}{A very fine example in V. Rosen, \emph{Notices sommaires des manuscrits du Musée Asiatique}, St. Petersburg 1881, pp. 169–73: the book whose author is Ibn Waṣīf Shāh, translated into French by Carra de Vaux, \emph{L'abrégé des merveilles}, Paris 1898.}; others, lastly, born especially in Mesopotamia and belonging to the Aramaean people, fraudulently proclaimed in pseudepigraphic books the greatness of the Chaldaeans, or, as they also said, of the Nabataeans. \Nal{XLIV}Among these was that Abū Ṭālib Aḥmad ibn al-Zayyāt, \emph{perhaps not unknown to al-Battānī}, whom I mentioned above, p. xviii (and n. 2). It is no wonder that the learned men of \emph{Ḥarrān} too, who had vigorously defended the sciences and the philosophy of the Greeks against the Christian and the Muslim doctrines, unjustly despised the new men, so that the glory of Hellenism might shine the brighter by contempt for them\PrNote{1}{XLIV}{Cf. Goldziher, I, 157 and 159, who mentions some people of Ḥarrān.}. Nor should it be passed over that particular traditions on \emph{astrology} also flourished among the people of Ḥarrān; for in the astrological collections of an unknown Byzantine author, in which the Arabs \Gr{Ἀπομάσαρ} (Abū Maʿshar) and \Gr{Μασάλα} [Mā shāʾ Allāh] are also quoted, a short chapter CCCLXXXIII, excerpted from Abū Maʿshar, is entitled \Gr{περὶ τῆς μεθόδου τῶν Χαρανιτῶν ἤτοι ἐναλλαγῆς τοῦ κοσμικοῦ ἔτους}, «on the method of the \emph{people of Ḥarrān}, or on the revolution of the year of the world»\PrNote{2}{XLIV}{\emph{Catalogus codicum astrologorum Graecorum}, Brussels 1898 ff., vol. I, p. 40, and vol. II, p. 57; the chapter is edited in vol. IV (1903), p. 124.}; and among the forbidden astrological books kept in the Library of the imperial palace of Constantinople is counted \Gr{καὶ ἡ βίβλος τοῦ Χαρανιώτ}[\Gr{ου}], \Gr{ἥτις εὑρίσκεται παρ' Ἑβραίοις}, «and the book of the \emph{Ḥarrānian}, which is found among the Hebrews», perhaps, as the editor of the catalogue notes, the same \emph{ktābā d-ḥārānāyē}, «book of the people of Ḥarrān», that is mentioned by Syriac writers\PrNote{3}{XLIV}{\emph{Catal. codd. astr.} I, 84.}.

There is no one who does not see at once that there is a great difference between the Almagest and al-Battānī's work. The former seeks to comprise the whole astronomy of the ancients, so that one who wishes to learn about the heavens should need no other books; which it would achieve if many things said obscurely, and most tedious demonstrations always very inopportunely mixed with numerical examples, did not deter the reader rather than help him. Al-Battānī's book, on the contrary, like all those that the Arabs call \emph{zīj}, was not written for the use of beginners too\PrNote{4}{XLIV}{In al-Battānī's time beginners were served (to mention only books that have come down to us) by the very well-known compendium of Alfraganus (al-Farghānī), and by the small work of Thābit ibn Qurra entitled \emph{tas-hīl al-majisṭī}, «explanation of the Almagest», which, translated into Latin by Gerard of Cremona, survives in many codices under various titles (\emph{In expositione Almagesti}, \emph{De iis quae indigent expositione ante quam legatur Almagestum}, etc.).}, but for those who already know the elements of cosmography well and wish to give themselves to celestial observations and computations. Therefore it mostly leaves out the definitions; it gives the rules of computation almost everywhere without demonstrations; it often also neglects to teach how the tables are constructed, so that the chapters of the book are for the most part nothing but an account of the use of the tables. Al-Battānī, however, did not manage to pursue this purpose of his in an even way; and so it came about that his work does not appear polished and perfect in every part. Such unevenness sometimes arises for just reasons; for, to give a few examples, in chapters XII and XXVI he probably demonstrates formulas geometrically, contrary to his custom, because he himself had been the first to find those rules; and in chapters XXVIII and XXX he sets out Ptolemy's constructions at length to show in what way he had changed the Ptolemaic numbers. But elsewhere he gives notions superfluous for a man already instructed in the rudiments; and elsewhere, from an excessive zeal for brevity, he leaves out things that would not have been useless, such as the theory of the five planets, which is very intricate in Ptolemy. Al-Battānī's rules and tables are indeed quite sufficient for computing the motions of the five planets; but in setting out the theory of their motions it lacks a balanced proportion with the doctrine of the sun and the moon\PrNote{5}{XLIV}{Another omission on p. 75, on which see the notes, pp. 249–50.}.

In this too he departs from the \emph{Almagest}, that, like all the other Arab astronomers, \Nal{XLV}al-Battānī also sets out problems of spherical astronomy that serve only for astrological computations, which Ptolemy and Theon always leave out: so chapter XXXV, on setting up the celestial houses, and LIII–LV, on computing the revolutions of the years, the radiations of the planets and the ascensions between the cardines. I would certainly not count this a fault in the Arabs; for in this way they fostered the study of mathematical and celestial matters, which seems to have been quite small among the Greek astrologers, though these perhaps founded the art of divination on fixed philosophical principles much more than the Arabs.

Al-Battānī's Arabic style, at first sight very easy to understand, not rarely appears extremely obscure and intricate when it is looked at more closely. The sense is sometimes made out only with difficulty, as I have shown more than once in the notes; the circuit of the words, or \emph{period}, as the Greeks say, becomes too long and intricate in some places, and the lack of short vowels and of punctuation in the Arabic codices makes it still more obscure. It is enough to mention here a great part of the preface and the beginning of chapter LV. Ḥabash, al-Battānī's contemporary, is much clearer. Some obscurity may arise from certain technical terms not always used in one and the same sense, as I noted of the word \emph{ikhtilāf} in the doctrine of the sun (note, p. 213) and of \emph{mora} in the eclipses (note, p. 275); words which, for the rest, the Greeks too already often used confusedly. On p. 56, l. 9, the mean distance is called \emph{al-buʿd al-awsaṭ}, which also designates the mean apogee of the epicycle. If the demonstration of chapter XXVI (the interpolations removed) had been set out in a more exact wording, it would undoubtedly not have been censured by Regiomontanus and Delambre as false and wholly unworthy of a mathematician.

Nor can some errors be passed over in silence. He reduces Ptolemy's distance of the sun from the earth incorrectly, relying on better observations than those of the ancients but inopportunely following the Greek method of computation (ch. XXX); he removes Ptolemy's error in the correction of the angles by which the parallaxes are determined in part, not altogether, an error which, however, was of no weight at that time (p. 82, and the notes, pp. 259–62); on p. 104 (and 105, 110, note p. 278) he draws some false conclusions from good premises; he does not always explain the lunar mansions of the Arabs correctly (p. 125, notes pp. 295–296); in the increment of the longitudes of the fixed stars over the catalogue of the Almagest he falls into a small slip, of no moment at all for his purpose (p. 124, notes pp. 293–94); he also says other things not well enough on p. 58, ll. 16–18 (n. p. 235), p. 78, ll. 25–26 (n. 254), and pp. 145–46 (n. 323). It grieves us most that the eminent astronomer acquiesced in what had been wrongly handed down by the old Greek-Syrian geographers, and did not refute their very serious error of geometry, p. 17 (notes 165–66).

But if the chapters that are put before the tables are not free from such errors, they are nevertheless far more convenient than the Almagest. That the tables far excel the Ptolemaic ones I shall show here and there in vol. II.

The author testifies that he gave constant care to celestial observations, and that he measured the courses of the sun, the moon and the five planets, and also the places of certain fixed stars, with the greatest diligence over many years\PrNote{1}{XLV}{Pp. 42, 43, 44, 52, 54, 56, 57, 65–66, 114, 124.}; and that he knew of no error that he had not emended (p. 66). That he made his fundamental observations in the city of al-Raqqa I have said on p. xvii of this preface. He mentions here and there the instruments that he used. The \emph{astrolabe} occurs on p. 91, ll. 4–5 and 40, in a problem that does not require a very exact measurement; on the same p. 91 the use of \emph{tubes} is recommended. \Nal{XLVI}For exact observations there serve a very tall \emph{gnomon}, divided into twelve parts (pp. 22–23); a most ingenious \emph{celestial globe}, devised, it seems, by al-Battānī himself, furnished with five armillae (pp. 138–42); the \emph{triquetrum}, or \emph{parallactic rules}, of such length that the measurements taken with them come from a circle whose diameter comprises 10 cubits, or about 5 meters\PrNote{1}{XLVI}{Pp. 143–44, and p. 12, ll. 17–19, p. 85, l. 2.}; a \emph{mural quadrant} whose side is not less than a meter\PrNote{2}{XLVI}{Pp. 142–43, and p. 12, ll. 17–19, p. 85, l. 2.}; and lastly the \emph{sciothericum}, or \emph{sundial}, both horizontal and vertical, for measuring the seasonal hours (pp. 135–38). He notes that the hours are also found with other instruments, but not so exactly as with the sciothericum (p. 138, ll. 31–32).

What the duties of a good astronomer are, and with what method, diligence and perseverance observations are to be made, al-Battānī teaches on pp. 5, 127, 139, observing very well that in celestial matters the truth is not reached except by the constant labors of many generations of men. He therefore always most prudently refrains from asserting things that are not established with sufficient certainty; nor does he put so much faith in the old observations as to venture to conjecture new theories from comparing them with the more recent ones. He found the obliquity of the ecliptic smaller than the Ptolemaic and the yearly precession greater, and he uses the newly found values, but he never asserts that those variations answer to the truth and are continuous; therefore he rightly will not use the doctrine of the trepidation of the fixed stars to save the discrepancies that could have arisen from the inaccurate observations of the ancients. He thought it better to profess his ignorance candidly than to infer something fictitious from uncertain observations. Philosophical inquiries on the system of the world, on the nature of the celestial spheres and the like he leaves out entirely, as though he did not think that they belong to astronomy. But how far al-Battānī surpassed Ptolemy in making exact observations is shown most certainly by the elements that he established, such as the obliquity of the ecliptic, the apogees of the sun and the five planets, the length of the tropical year\PrNote{3}{XLVI}{He would have found an even better one had he relied on Hipparchus rather than on Ptolemy's fictitious observations.}, the measurements of the equinoxes, the solstices and the eclipses, and others worthy of the highest praise and perhaps not useless even to the astronomers of today. Likewise the doctrine of the visibility of the new moon, which al-Battānī was the first to establish, and the very wise use of approximations in certain problems (though at first sight they depart from mathematical truth)\PrNote{4}{XLVI}{Examples p. 58 (notes p. 234–35), 65 (note 238), 94 (note 273), 95 (notes 273–74), 137 (note 318).}, show him to be a man most expert in astronomical operations. The author knows very well how much perfection is to be expected of the instruments, and therefore how much deception lies in certain arithmetical computations carried out with the greatest exactness; and so he gives the celestial motions in the tables only to minutes or to seconds, as was necessary for the observers of that time, and does not fall into Ptolemy's ridiculous error of giving the motions of the planets even in sixths. That he not rarely carried out the computations more precisely and afterwards rounded the numbers is plain from an inspection of the tables and from the example given on p. 234, n. \emph{l}.

IV. \emph{Al-Battānī's trigonometry.} — Since none of the Arab writers older than al-Battānī who deal with trigonometric problems has yet been printed, it is worth drawing out, as far as can be done from the very formulas of spherical astronomy, what our author knew of this science, and setting it out in summary; especially as so many false things are told by the writers on the history of mathematics. Only von Braunmühl, as I said above, p. xl, avoided almost all the errors of his predecessors and rightly recognized the frequent use of the orthographic projection in al-Battānī's trigonometry; he would have added some other things had he known the Arabic text.

\Nal{XLVII}The trigonometric functions that al-Battānī uses are the \emph{sine}, the \emph{sine of the complement} or \emph{cosine}, and the \emph{versed sine}\PrNote{1}{XLVII}{Of Indian origin; it is defined on p. 11 (note p. 156): $\operatorname{vers} a = R - \cos a$.}; in the Greek manner they are referred to a radius of 60 parts, which I shall denote by the letter $R$. That in all these al-Battānī followed the older Arabs, who had fused the Greek and the Indian notions into one, I have shown on pp. 154–56. As he himself acknowledges, p. 10, l. 33 ff., he constructed the table of sines (vol. II, pp. 55–56) by halving Ptolemy's chords of the double arcs.

\emph{Tangents} and \emph{cotangents} he uses only for the purposes of gnomonics, not as true trigonometric functions; he therefore refers them, in the Indian manner, to a radius, or gnomon, of 12 parts. I have collected the author's formulas (p. 22) in the notes, pp. 180–82; the table of shadows, or of cotangents for $R = 12^{p}$, is in vol. II, p. 60.

Ptolemy's formulas, from which the properties of the sines are at once deduced and the sine of the sum or of the difference of two arcs can be found, are set out on pp. 9–10 (notes 153–54); the formula for computing the sine of half an arc also on p. 10 (note 157). Besides these rules the author teaches, p. 11, ll. 32–34 (cf. the table of sines itself and p. 78, note p. 255): \LDisp{}{$\displaystyle \sin(180^\circ - a) = \sin a,$}\noindent{}and, p. 11 (note p. 156): \LDisp{}{$\displaystyle \cos a = \sqrt{R^2 - \sin^2 a}.$}

Whether our author knew the theorem «in any \emph{plane triangle} the sides are to one another in the same ratio as the sines of the angles opposite them», I do not know. It is, however, contained in both the formulas of p. 85 (note p. 265); for one is\PrNote{2}{XLVII}{I denote the angles by capital letters, the sides opposite them by small letters. In right triangles $b$ is the hypotenuse, $B$ the right angle.} \LDisp{}{$\displaystyle c = a\,\frac{\sin(180^\circ - C)}{\sin A} = a\,\frac{\sin C}{\sin A} \qquad\text{i.e.}\qquad c : a = \sin C : \sin A;$}\noindent{}the other, likewise, \LDisp{}{$\displaystyle b = a\,\frac{\sin B}{\sin A} \qquad\text{i.e.}\qquad b : a = \sin B : \sin A.$}\noindent{}The same follows from the rule of p. 22 (note 180, \Gr{α}), which concerns the right triangle.

For any plane triangle, however, the formula \LDisp{}{$\displaystyle a = \frac{b\cos C}{R} + \sqrt{c^2 - \frac{b^2\sin^2 C}{R^2}}$}\noindent{}was easily deduced by al-Battānī, pp. 78–79 (notes 255–56), from Ptolemy's geometrical constructions.

For \emph{right spherical triangles} he derived, from the tedious precepts of the Almagest themselves, by putting sines in place of chords: \LDisp{}{$\displaystyle \cos b = \frac{\cos a\cos c}{R}\mbox{\PrMark{3}} \qquad\qquad \sin b = R\,\frac{\sin c}{\sin C}\mbox{\PrMark{4}}$}\PrText{3}{XLVII}{P. 20 (notes 177–78), 21 (note 179, \Gr{α}).}\PrText{4}{XLVII}{P. 21 (note 178); and, with no model in Ptolemy, p. 35 (note 196), 37 (note 199), 81 (note 258), 82 (note 259, \Gr{α}). Likewise $\sin a = \frac{\sin b\sin A}{R}$, p. 12 (note 162), 76 (note 251).} \LDisp{}{$\displaystyle \sin a = R\,\frac{\sin c}{\cos c} \times \frac{\cos C}{\sin C}\mbox{\PrMark{5}} \qquad\qquad \cos A = R\,\frac{\sin c}{\cos c} \times \frac{\cos b}{\sin b}\mbox{\PrMark{6}}.$}\PrText{5}{XLVII}{P. 13–14 (note 163), 21–22 (note 180), 27 (notes 188–89, \Gr{β}), 32 (note 195).}\PrText{6}{XLVII}{P. 21 (note 179, \Gr{β}), 79–80 (note 257), 81–82 (notes 258–59).}

\Nal{XLVIII}The theorem «the sines of the sides of any spherical triangle are to one another as the sines of the angles opposite them» seems not to have been unknown to al-Battānī as far as \emph{right spherical triangles} are concerned; cf. what I said in the notes, pp. 181, 258, 259.\footnote{The print has «pp. 181, 194, 258, 259, and the formula \Gr{α} on p. 183, deduced by the orthographic projection, which puts that theorem before one's eyes, so to speak»; Nallino's Addenda et emendanda (Part II, p. XVII) delete, on Suter's advice, the reference to p. 194, where an oblique triangle is treated, and also the words on the formula \Gr{α}.}

In solving \emph{oblique spherical triangles} he seems to have used Menelaus's theorem, in the Ptolemaic manner, only once, namely in the rule of pp. 31–32 (notes pp. 192–93). Elsewhere he uses the analemma, or \emph{orthographic projection}\PrNote{1}{XLVIII}{That the Arabs learned its use chiefly from the Indians is shown by von Braunmühl, I, 38–42.}, so that he has no need to divide oblique triangles into two right ones. From this come formulas that for that age were even more convenient than those deduced by present-day trigonometry; for, to give an example, the hour angle $t$ is computed in chapter XVI (notes pp. 189–91) as \LDisp{}{$\displaystyle \operatorname{vers} t = \operatorname{vers} P - \frac{\sin h\,\operatorname{vers} P}{\sin(\text{merid. alt.})},$}\noindent{}where $P$ can be taken directly from al-Battānī's tables\PrNote{2}{XLVIII}{The same in chapter XXI, pp. 33–34 (note p. 196, \Gr{β}). The converse problem, to find $\sin h$, in chapters XVII and XXII (notes pp. 192 and 196).}\footnote{In the note the print has «p. 96»; the notes on chapter XXI, with the formula \Gr{β}, are on p. 196.}; whereas our formula, with $R = 60^{p}$, is \LDisp{}{$\displaystyle \cos t = \frac{R^2\sin h - R\sin\varphi\sin\delta}{\cos\varphi\cos\delta}.$}\noindent{}Likewise the problem of chapter XI, p. 23 (notes pp. 183–85), solved by the orthographic projection, requires two formulas: \LDisp{}{$\displaystyle \sin(\text{diff. horiz.}) = \frac{\sin h\sin\varphi}{\cos\varphi}, \qquad \cos(\text{azimuth}) = R\,\frac{\sin(\text{rising ampl.}) - \sin(\text{diff. horiz.})}{\cos h},$}\noindent{}which are in no way more involved than ours: \LDisp{}{$\displaystyle \cos(\text{azimuth}) = \frac{R^2\sin\delta - R\sin h\sin\varphi}{\cos h\cos\varphi}.$}\noindent{}That both these rules occur also in Ḥabash, our author's contemporary, and were probably found by Arabs older than al-Battānī, I have already said in the notes; let it be added that von Braunmühl, pp. 52–53, very well observed that the way of deducing the first formula (ch. XVI) is not unlike the way by which the author of the Indian book \emph{Sūrya-Siddhānta} (ch. III, verses 37–39, Burgess–Whitney's translation, p. 261) had found the rule\PrNote{3}{XLVIII}{Likewise \emph{Sūrya-Siddhānta} III, 34–36, pp. 259–260: $\sin h = \bigl\{(R \pm \sin(\text{asc. diff.})) - \operatorname{vers} t\bigr\} \times \frac{\operatorname{vers} P}{R} \times \frac{\cos\varphi}{R}$.} \LDisp{}{$\displaystyle \operatorname{vers} t = (R \pm \sin(\text{asc. diff.})) - R\,\frac{\sin h}{\cos\varphi} \times \frac{R}{\operatorname{vers} P},$}\noindent{}where $R + \sin(\text{asc. diff.}) = \operatorname{vers} P$.\footnote{Here and in n. 3 the print has $\operatorname{vers} P$ where the formula needs the day-radius $\cos\delta$, the radius of the diurnal circle: only with $R/\cos\delta$ does it agree with al-Battānī's rule above, since $\operatorname{vers} P / \sin(\text{merid. alt.}) = R^2/(\cos\varphi\cos\delta)$. For $\varphi = 36^\circ$, $\delta = 20^\circ$, $h = 30^\circ$ the formula as printed gives $\operatorname{vers} t = 0.776\,R$; with $\cos\delta$ it gives $0.607\,R$, as al-Battānī's rule does.}

With the help of the orthographic projection al-Battānī also found \emph{new} and elegant solutions, such as that of chapter XII (pp. 25–26, notes pp. 186–87), by which, given the rising amplitude and the meridian altitude, he obtains the altitude of the sun on the prime vertical; a problem that could not otherwise be solved except by long computations.

But of the greatest weight are the precepts of chapter XXVI, which the author uses here and there\PrNote{4}{XLVIII}{Ch. XXVI, pp. 38–40 (notes pp. 200–04); ch. XLI, p. 87, ll. 11–13; and ch. LIV, p. 131, ll. 20–38 (with the notes, pp. 307–09, where the true reading is restored).} as a \emph{general rule} for solving \emph{any spherical triangles whatever}, when two sides and the angle included between them are known.

\Nal{XLIX}V. \emph{The translations of the astronomical work.} — There are three: two Latin, the third Spanish.

\emph{a) The Latin of Robert of Ketton.}\footnote{In Nallino \emph{Robertus Retinensis}, that is, of Ketton. He takes him and Robert of Chester (\emph{Cestrensis}, \emph{Castrensis}) for one man; the two are now usually kept apart: see C. Burnett, «Ketton, Robert of», \emph{Oxford Dictionary of National Biography}, 2004.} — It is well known that Ptolemy's Planisphaerium has come down to us complete only in the Latin translation of Rudolf of Bruges\PrNote{1}{XLIX}{Completed at Toulouse on 1 June 1143. Jourdain, relying on two codices, attributes the preface to Rudolf and the version to Hermann the Second (or the Dalmatian); but Wüstenfeld defends the common tradition. Cf. also M. Steinschneider, \emph{Die hebräischen Uebersetzungen des Mittelalters}, Berlin 1893, pp. 534–35, § 330.}\footnote{Nallino's Addenda et emendanda (Part II, p. XVI) report that A. A. Björnbo, \emph{Hermannus Dalmata als Uebersetzer astronomischer Arbeiten} (Bibliotheca Mathematica, 3rd series, vol. 4, 1903, pp. 130–33), has settled the question of the author and the year of this version, which was still open when Nallino wrote: the author of the preface is the translator of the book himself, Hermann of Dalmatia, or Secundus, and the version was made in 1143.}, into which the translator here and there inserted observations both of his own and of the Arab Maslem (i.e. Maslama al-Majrīṭī).

At the beginning of the book Ptolemy teaches how the meridian, the colures and the tropic circles are to be drawn in the plane of the equator (that is, in stereographic projection), and how afterwards the ecliptic is to be drawn, which, without a suitable demonstration, he also takes to be represented by a circle. Then the Latin translator adds this: «Metitur itaque (ait Ptolemaeus) descriptio nostra utrumque arcum \emph{NG}, et \emph{GH} partibus XXIII. punctis fere LI. ex eis quae CCCLX. totum \emph{ABGD} circulum metiuntur, quae par est distantia [sic] utriusque tropici a circulo aequinoctiali. Quem locum a Ptolemaeo minus diligenter perspectum cum Albatene miratur et Alchoarismus: quorum hunc quidem ope \emph{nostra} Latium habet, illius vero commodissima translatio Roberti mei industria, Latinae orationis thesaurum accumulat: Nos discutiendi verbi rationem in libro nostro de circulis damus» (our drawing, then (says Ptolemy), measures each of the arcs \emph{NG} and \emph{GH} at about 23 parts 51 points, of those of which 360 measure the whole circle \emph{ABGD}, which is the equal distance [sic] of each tropic from the equinoctial circle. This passage, examined by Ptolemy less carefully than it should have been, both Albatene and Alchoarismus wonder at: of whom Latium has the latter by \emph{our} help, while the most convenient translation of the former, by the industry of my Robert, adds to the treasury of the Latin language. We give the account of how the statement is to be examined in our book on circles)\PrNote{2}{XLIX}{P. 234 of the edition of 1536 described above, p. xxv, n. 2, in which the Planisphaerium takes up pp. 227–274. Maslem's additions are on pp. 235, 238–39, 243, 262, 269, 270, 271; the Latin translator's on pp. 234 and 270. The passage quoted is left out in the edition: Ptolemaei \emph{Planisphaerium}. Iordani \emph{Planisphaerium}. Fed. Commandini \emph{in Ptolemaei planisphaerium Commentarius}, Venice 1558.}.

Delambre, \emph{Histoire de l'astronomie ancienne}, Paris 1817, vol. II, p. 434, confusing the Latin translator with Maslem, explains the passage thus: «Albategnius, dit le traducteur arabe Maslem, a remarqué que cette démonstration de Ptolémée laissait beaucoup à désirer: Alchoarism a été du même avis. Le traducteur latin partage ce sentiment; et pour compléter la démonstration, il renvoye à un ouvrage que nous n'avons pas» (Albategnius, says the Arab translator Maslem, remarked that this demonstration of Ptolemy left much to be desired; Alchoarism was of the same opinion. The Latin translator shares this view, and to complete the demonstration he refers to a work that we do not have). That \emph{Albatene} is al-Battānī was not called into doubt by Steinschneider either, on Baldi, p. 452 (extr. p. 27), nor by Wüstenfeld\PrNote{3}{XLIX}{\emph{Die Uebersetzungen arabischer Werke in das Lateinische seit dem XI. Jahrhundert}, in Abhandlungen der k. Gesellschaft der Wissenschaften zu Göttingen, hist.-philol. Cl., vol. XXII, 1877, p. 52.}\footnote{In the note the print has «Gottingen».}.

But in none of his books did al-Battānī have occasion to mention this construction of the planisphere, not to say to censure it. Al-Khwārizmī had such an opportunity in his lost book on constructing the astrolabe, which, however, we do not know that the Latins of the Middle Ages knew and translated\PrNote{4}{XLIX}{Of his works the \emph{Algebra}, the \emph{Book on the Indian way of reckoning} and the \emph{Astronomical work} were rendered into Latin; the first two have also been printed.}; in the astronomical work (\emph{zīj}) it seems to me hardly likely. But perhaps for «\emph{miratur}» (wonders at) of the printed edition we should read «\emph{miraretur}» (would wonder at); as though the Latin translator and glossator, to show off his learning, had said: both those famous astronomers would undoubtedly have censured Ptolemy's error, had they had occasion to deal with this matter.

I do not think that the name \emph{Albatene} is corrupt and designates a man other than al-Battānī. For the Robert who is here said to have translated him into Latin is plainly Robertus Cataneus, mentioned in the preface of Rudolf of Bruges to the Planisphaerium (p. 232), whose purpose it was to render Arabic books into Latin. He is usually called Robertus Retinensis, Ketenensis, Cestrensis, Castrensis, etc.; \Nal{L}English by nation\PrNote{1}{L}{But he must not be confused with Robertus Anglicus (thirteenth century), on whom see \emph{Le traité du quadrant de maître} Robert Anglais \emph{(Montpellier, XIII siècle), texte latin et ancienne traduction grecque publiée par P. Tannery}, in Notices et extraits des mss. de la Biblioth. Nationale, vol. XXXV, Paris 1896, pp. 561–640.}; alive in the years 1141 and 1143; he died at Pamplona in Spain\PrNote{2}{L}{On him Wüstenfeld, op. cit., pp. 44–47. Information on the translation of the Qurʾān that he made in 1143 at the request of Peter of Cluny is given by M. Devic, \emph{Une traduction inédite du Coran} [of Dominicus Germanus of Silesia], in Journal Asiatique, 8th series, vol. I, 1883, pp. 368–75.}. That this same Robert composed astronomical canons for the city of London according to al-Battānī's tables I have already said on pp. xxxiv–xxxv; from this it is gathered that Robert had al-Battānī's whole work, chapters and tables, in his hands, and what had been inferred from the words of Rudolf of Bruges is confirmed. Of the version of Robert of Ketton nothing survives today, so that we do not know whether it comprised the whole work or only a part\PrNote{3}{L}{With no foundation at all Wüstenfeld asserts, p. 46 (and Suter, \emph{Die Mathematiker}, p. 46, agrees with him), that Robert translated al-Battānī's work in the recension of Maslama al-Majrīṭī. Maslama had reduced to a compendium only al-Battānī's tables of the equations of the luminaries and the planets; Robert, on the contrary, we know to have adapted also the tables of all the mean motions to the meridian of London (the equations remain unchanged everywhere on earth). Wüstenfeld was undoubtedly led into error by Maslama's observations on the Planisphaerium, reported here and there by Rudolf of Bruges.}.

\emph{b) The Latin of Plato of Tivoli.} — It has been printed twice. The first edition is entitled \emph{Rudimenta astronomica} Alfragrani. \emph{Item} Albategnius \emph{astronomus peritissimus de motu stellarum ex observationibus tum propriis, tum Ptolemaei, omnia cum demonstrationibus geometricis et additionibus} Ioannis de Regiomonte, Nuremberg 1537. Alfraganus takes up 26 leaves, Albatenius 90, numbered separately. This second part is preceded by the \emph{Praefatio Platonis Tiburtini in Albategnium}, which begins: «Inter universa liberalium artium studia, quae Graecos, quaeque etiam prius invenisse constat Aegyptios, quae stellarum scientiam profitetur disciplina, et est et habetur iure princeps» (among all the studies of the liberal arts that, as is agreed, the Greeks, and still earlier the Egyptians, discovered, the discipline that professes the science of the stars both is and is held by right to be the first). The version begins on f. 1v with these words: «In nomine Domini incipit liber Mahometi filii Gebir filii Crueni [read Cineni], qui vocatur Albategni, in numeris stellarum, et in locis motuum earum, experimenti ratione conceptorum, in quo LVII. capitula continuantur» (in the name of the Lord here begins the book of Mahometus son of Gebir son of Crueni [read Cineni], who is called Albategni, on the numbers of the stars and the places of their motions, established by way of experiment, in which 57 chapters are contained). There follows the list of the chapters, after which comes this (f. 3v): «Machometus Tinen filius Acharrani, qui et Albategni dictus, inquit: in cunctorum operum initiis omniumque rerum exordiis, principatus, et excellentia Dei laudi nomine, cuius exaltetur ac ipsius gloriae deputetur.....» (Machometus Tinen son of Acharrani, who is also called Albategni, says: at the beginnings of all works and the openings of all things, primacy and excellence to the praise of the name of God, whose [name] be exalted and be ascribed to his glory.....). It ends on fol. 90r: «Simili quoque modo si necesse fuerit, ut per eas altitudo Lunae, vel aliarum stellarum accipiatur, cum longitudinis arcum a zenith capitis de 60 minueris, reliquum erit altitudinis arcus» (in the same way too, if it is necessary that the altitude of the moon or of other stars be taken with them, when you subtract the arc of the distance from the zenith of the head from 60, the remainder will be the arc of the altitude)\footnote{So the print; the arc of the altitude is the complement of the zenith distance, and the two codices quoted on p. lii read «de 90».}.

The second edition is entitled Mahometis Albatenii \emph{de scientia stellarum liber cum aliquot additionibus} Ioannis Regiomontani. \emph{Ex Bibliotheca Vaticana transcriptus}, Bologna 1645; it has 228 pages, besides 8 unnumbered leaves at the beginning. The editor is Bernardinus Ugolottus, who dedicates the book to Ferdinand II, Grand Duke of Tuscany, and says this in the preface: «We present Albategnius to you, friendly reader, exactly as we received him, transcribed from the Vatican Library by order of Luca Valerio, the distinguished mathematician and once public professor at Rome; that is, lacking the tables and a few figures, and translated from the Arabic idiom into Latin by Plato of Tivoli in a half-barbarous style». From this and from the title of the edition you would think that the book was printed from a manuscript codex of the Vatican. \Nal{LI}Not at all; for, as Halley had already noticed, it differs from the earlier edition only in adding many other misprints to its misprints and, at the beginning of chapter XXVII, in putting a marginal gloss (mentioned by me on p. 204) in place of Plato's words. The copy of the Vatican Library was therefore nothing but the Nuremberg edition itself.

Manuscript codices are not lacking. One is described by W. Schum, \emph{Beschreibendes Verzeichniss der Amplonianischen Handschriften-Sammlung zu Erfurt}, Berlin 1887, p. 587, Quart no. 350: \emph{Geber seu Albategni seu primum Almagesti de numeris et motibus stellarum}\PrNote{1}{LI}{The writer of the title confuses Muḥammad ibn Jābir al-Battānī with Jābir ibn Aflaḥ; but it is strange that Schum fell into the same error in the index, p. 873. On another Pseudo-Jābir see § 3, no. VI, p. xxvii.}. Plato's preface comes first; it breaks off abruptly in chapter LV: «duos gradus per occasum loci celi in quo» (two degrees through the setting of the place of the heaven in which), which are in the Nuremberg ed. f. 85r, l. 24 = my version p. 134, l. 15. — In another codex of the same library (Schum p. 609, Quart no. 364, I, f. 1r–v) there are «\emph{Tabule multiplicationis et divisionis et note ex libro Albategni extracte.} Iste due tabule extracte sunt de libro Albategni filii Gebir..... cuius titulus est de divisione circuli celestis» (tables of multiplication and division, and notes, extracted from the book of Albategni. These two tables are extracted from the book of Albategni son of Gebir..... whose title is on the division of the celestial circle). The end: «gradus exibunt si Deus voluerit» (the degrees will come out, if God will). They are therefore taken from chapter II (on the division of the celestial circle), i.e. f. 4v–5v of the Nuremberg ed., pp. 7–9 of my version\PrNote{2}{LI}{On a codex of the same library falsely attributed to al-Battānī see § 3, no. V, p. xxv.}.

Another copy is in E. Narducci, \emph{Catalogo dei manoscritti ora posseduti da Don B. Boncompagni}, 2nd ed., Rome 1892, p. 70, no. 107, item 13; where it is now, after Boncompagni's death, I do not know.

It also survives in two codices of the Bibliothèque Nationale in Paris. The first, a parchment codex of the fourteenth century marked no. 7266, contains Plato's version on f. 47r–112v; Sédillot already asserted, in the introduction to the text of Oloug Beg, p. xxxii, that it differs from the editions only in very small matters. His opinion seemed right to me when I went through the codex in passing in 1897. The other, no. 16657, f. 1r–82r, I thought it useless to examine\PrNote{3}{LI}{On no. 16658, to which al-Battānī's name has been wrongly attached, see § 3, p. xxiii.}.

The copy of the Ambrosian Library in Milan was described to me by I. Schiaparelli as follows. It is marked «\emph{H. 109. piano superiore}» and contains several astronomical treatises. It is written by two different hands: the first, as far as the end of ch. XLVI, is clear enough and elegant; the second, to the end of the work, is very hard to read even for those practiced in reading medieval documents. The figures are missing, though a blank space is always left for them. Some blank spaces show that the codex from which the Ambrosian copy derives was already defective or very badly written. In the first 56 chapters there are only small discrepancies, of no importance, from the printed editions; but in chapter LVII, the last of the book, there is great diversity. Its title is indeed «\emph{in perfectione operis}» (on the completion of the work), as in the editions; but the opening is entirely different. Then comes an appendix entitled «\emph{De opere isto quod ad caeli similitudinem formatur}» (on the making of this instrument that is formed in the likeness of the heaven), which deals with the construction of a celestial globe and whose first words are: «Sphaeram aeneam ex omni parte tornatam in rotunditatem..... politae superficiei et in tornatorio instrumento ut ita dicam tornatam» (a bronze sphere turned round on every side..... of polished surface and turned, so to speak, on a turning instrument); it breaks off abruptly: «qui per polos transiens duos..... ad duo aequalia..... et sibimet nostra [?] parare non ambigimus. Ex quatuor» (which, passing through the two poles..... into two equal..... and we do not hesitate to prepare ours [?] for itself. From four). After a blank space it goes on thus: «et uniuscuiusque similitudinem imprime. Cumque postmodum omnes stellas posueris, duos clavos ad duos polos» (and impress the likeness of each one. \Nal{LII}And when you have afterwards set all the stars, two nails at the two poles) etc. — There follows a second appendix, \emph{De compositione lateris in aspiciendo} (on the construction of the brick for observing), which is the description of the quadrant, and in the editions the first part of the chapter. Lastly a third heading, \emph{De compositione alhidadae per quam fiunt observationes} (on the construction of the alidade by which observations are made); but the corresponding exposition, which is in the editions and ends the book, is missing.

What the Ambrosian codex has imperfectly is far better in two other copies, the Marcian\PrNote{1}{LII}{It is marked «\emph{Classe VIII, cod. XIV}»; very briefly described by I. Valentinelli, \emph{Bibliotheca manuscripta ad S. Marci Venetiarum, codices mss. Latini}, Venice 1863–73, vol. IV, pp. 245–246. Parchment, of the fourteenth century, in two columns; not easy to read because of the many abbreviations. Albatenius is on f. 47r–85v; the figures, which were to be drawn in the lower margin, are entirely missing; the titles, which are put before the single chapters as in the Arabic text, are written in red ink. Plato's preface comes first; but the list of the chapters is left out.} and the Vatican\PrNote{2}{LII}{\emph{Cod. Vatic. Lat. n. 3098}; paper. F. 1r–108v is the astronomy of Leo de Balneolis; f. 109 the \emph{Expositio Magistri Campani de figura sectore}; f. 110r–144v Albatenius, with Plato's preface. The list of the chapters is missing; but titles are put before the single chapters.}. For in both the last chapter is entitled thus: \emph{Capitulum 57.}\textsuperscript{\itshape m} \emph{in libri perfectione et in faciendo instrumentum ad celi similitudinem quod ovum} [M: \emph{omni}] \emph{appellatur nec non in constitutione duorum instrumentorum aspectus per que} [M omittit] \emph{fiunt observationes} (chapter 57, on the completion of the book and on making the instrument in the likeness of the heaven that is called the egg [M: \emph{omni}], and also on setting up the two instruments of sight by which [M omits] observations are made). It begins: «Quoddam ergo [V: igitur] eneum aut lapideum aut ligneum quadratum cuius quadratura.....» (a certain square, then, of bronze or stone or wood, whose squareness.....). It is the description of the mural quadrant, which is also in the editions, and that of the alidade (or triquetrum) follows it; this part ends: «çenit capitum de 90. minueris reliquum erit altitudinis arcus» (when you subtract [the distance from] the zenith of the heads from 90, the remainder will be the arc of the altitude), which are the last words in the printed editions. But both codices then go on thus\PrNote{3}{LII}{M fol. 83ra; V f. 142ra. — I add the punctuation, which the codices leave out.}: «Rerum quidem occasiones originesque radicum numeri geometricalis demonstratorium inmitantes [sic], quas occasiones et origines in hoc libro scripsimus et monstravimus, semper invariabiliter permanebunt, si ullus [V: nullus] unquam in eis scrupulus remanebit. In eo autem quod observationibus et instrumentis deprehenditur, in augmento aut [V: vel] diminutione falsitas reperiri poterit [M: potest]. Illud quod quidem evenit [M: illud etiam quod evenerit] quia rei veritas sciri non potest, cum per longum tempus dimissum fuerit, si quid in illo [?] quod sentiri vel deprehendi possit apparuerit illud erit perparvum; si vero per brevis temporis spacium fuerit dimissum, licet sit paucillum, nil tum tamen videbitur. Ac vero falsitatis illud quod propter instrumenti divisionem seu propter situm aut tortuositatem contingit si per idem instrumentum.....» (the causes of things and the origins of the radices, imitating [sic] the demonstrations of geometrical number, which causes and origins we have written down and shown in this book, will always remain unchanged, if any [V: no] doubt about them ever remains. But in what is found by observations and instruments an error by excess or by defect may be found [M: can be found]. That which happens [M: that also which may happen] because the truth of the matter cannot be known: when it has been left for a long time, if anything in it [?] appears that can be perceived or detected, it will be very small; but if it has been left for a short space of time, though it be very little, nothing will then be seen. And that part of the error which arises from the division of the instrument, or from its position or its crookedness, if by the same instrument.....). These are the general considerations with which, in the Ambrosian codex and in the Arabic text (my version, pp. 138–39), the last chapter rightly begins.

When these are finished, M f. 83rb, V f. 142r, there follows: «Ac postquam ad istud in hoc nostro libro Deo opitulante pervenimus et quidquid necessarium fuit secundum posse nostrum diximus, ut ei finem imponamus nobis visum est ydoneum ut, priusquam tabularum constitutiones incipiantur, opus instrumenti quod ad celi similitudinem formatur [M: formabitur] et ovum [M: omni] nuncupatur [M: nuncupabitur], nec non 2. instrumentorum opera que in Almagesto representantur, quorum alterum laterem alterum alhidadam nominamus, ostendemus; quibus plane monstratis tabulas Deo volente constituemus\PrNote{4}{LII}{The Arabic text is shorter; cf. my version, p. 139, and the corrections, p. 321.}. — \emph{De opere instrumenti quod ad celi similitudinem formatur} [M: \emph{informatur}] \emph{et ovum} [M: \emph{omni}] \emph{nuncupatur.} Speram eneam ex omni parte in rotunditate fortiter verificatam, polite superficiei et [M omitt.] in tornatoris instrumento ut ita dicam intornatam, cuiuslibet quantitatis accipe; in quam 2. poli per oppositionem secundum dyametrum insignentur, spatiumque quod inter 2. polos extitit in 2. dividens equalia signabis, super quod punctum circulum qui speram per 2. equalia partiatur circinabis. Hunc autem in 4. equa diligenter dividens, quemlibet illorum 4. punctorum centrum constituas, supra quod circulum primo circulo equalem circumducito, qui per 2. spere polos transiens primum circulum secundum rectum angulum in 2. dividat equa. Post hec quemlibet primi circuli quadrantem in 90. partes dividens, ex eis secundum quantitatem declinationis que est 23. g. et 35. \Nal{LIII}sume; et si volueris totum circulum in 360. partes ad circulum directum partire, ita ut sit circulus directus, de quibus cum circino secundum declinationis quantitatem accipiens, alterum circini pedem in altero 2. polorum pone, alterum vero ad secundum circulum vertens, locum circuli quem tetigerit puncto signabis. Similiter ad alterum polum faciens circulum imprime, positionis [?] contrarium vertens, et ita 2. circulos super 2. punctos se se in opposito secantes circumduces, quorum alter equinoctialis, alter vero signorum circulus nuncupatur» (and after we have reached this point in this our book with God's help and have said, as far as we could, whatever was necessary, it seemed fitting to us, in order to put an end to it, that before the construction of the tables is begun we should show the making of the instrument that is formed [M: will be formed] in the likeness of the heaven and is called [M: will be called] the egg [M: \emph{omni}], and also the making of the two instruments represented in the Almagest, one of which we call the brick, the other the alidade; and when these have been plainly shown, we shall, God willing, construct the tables. — \emph{On the making of the instrument that is formed} [M: \emph{informed}] \emph{in the likeness of the heaven and is called the egg} [M: \emph{omni}]. Take a bronze sphere of any size, made truly round on every side, of polished surface, and [M omits] turned, so to speak, on a turner's instrument; on it let two poles be marked opposite each other along a diameter; dividing the space that lies between the two poles into two equal parts you will mark it, and about that point you will describe with the compasses a circle that divides the sphere into two equal parts. Dividing this circle carefully into four equal parts, make any one of those four points a center, about which draw a circle equal to the first circle, which, passing through the two poles of the sphere, divides the first circle at a right angle into two equal parts. After this, dividing each quadrant of the first circle into 90 parts, take of them according to the amount of the declination, which is 23 d. and 35; and if you wish to divide the whole circle into 360 parts towards the straight circle, so that it is the straight circle, taking of them with the compasses according to the amount of the declination, put one foot of the compasses on one of the two poles and, turning the other to the second circle, you will mark with a point the place of the circle that it touches. In the same way, doing this at the other pole, impress the circle, turning it contrary to the position [?]; and so you will describe two circles that cut each other at two opposite points, of which one is called the equinoctial circle, the other the circle of the signs).

Up to here everything agrees with the \emph{Arabic} text and my version (as far as p. 139, l. 37); but the Marcian and Vatican codices \emph{go on thus}: «Ac illa eius puncta 2. circuli signorum poli dicuntur. Quapropter signorum circulus a circulo directo secundum quantitatem inter 2. polos positam declinabit, eruntque in spera 4. poli, quorum bini et bini super spere dyametrum in opposito continentur. Erunt etiam in ea 2. circuli qui speram in 2. equalia et se se super 2. punctos sibimet oppositos secabunt; qui circuli sunt primus et secundus circulorum» (and those two points of it are called the poles of the circle of the signs. Therefore the circle of the signs will decline from the straight circle by the amount set between the two poles, and there will be four poles on the sphere, held two by two opposite each other on a diameter of the sphere. There will also be on it two circles that will cut the sphere into two equal parts and each other at two points opposite each other; these circles are the first and the second of the circles). In this way their discrepancy from the Arabic text of al-Battānī, which they far exceed in length, keeps growing. When the description of the \emph{globe} is finished (cf. p. 140, l. 7 of my version), those codices (M f. 83va, towards the end) have\PrNote{1}{LIII}{What follows I have collated with the Vatican codex only here and there.}: «Hijs omnibus itaque peractis, eneum circulum plane superficiei, cuius latitudo sit unius digiti, grossitudo vero sit mediocris, ita tamen quod nusquam curvari aut alterari possit constituas; intra quem supradictam speram, ita quod spere superficies interiori circuli superficiei quasi adhereat et sine difficultate circumvolvatur eumque in omni parte contingat, adaptabis. Idem vero circulus ab exteriori parte cum circino rotundetur; cuius superficiem in 4. equales partes, et unamquamque quartarum in 90., partiaris, numerumque partium in tertia circuli parte interiori scribas; et intervallorum divisiones ad exteriora protrahens, in unaquaque quarta 18. intervalla reperies. Postea ex 4. punctis quartarum 2. sibimet opposita puncta polos constituas; a quibus numerare incipiens, numerorum litteras que sunt 5., 10., etc. in singulis intervallis inscribas...» (when all these things have been done, then, set up a bronze circle of flat surface, whose breadth is one finger and whose thickness is moderate, yet such that it can nowhere be bent or altered; inside it you will fit the sphere described above, so that the surface of the sphere almost touches the inner surface of the circle, turns round without difficulty and touches it on every side. Let the same circle be rounded off on the outside with the compasses; divide its surface into four equal parts, and each of the quarters into 90, and write the number of the parts on the inner third of the circle; and drawing the divisions of the intervals out to the outside, you will find 18 intervals in each quarter. Then of the four points of the quarters make two points opposite each other the poles; beginning to count from them, write the letters of the numbers, which are 5, 10, etc., in the single intervals...). This first ring is to be joined to the globe by two nails to be fixed in the poles of the ecliptic, so that it can turn lightly about those nails; it is plainly the \emph{ring of the solstitial colure}, on which the latitudes of the fixed stars are counted.

Then both codices (M f. 83vb; V f. 143ra) teach how the fixed stars are to be marked on the globe: «Si autem in spera stellarum fixarum loca, in signorum figuris stabilita alijsque ymaginibus in meridie ac septentrione locatis assignata, designare volueris, perfectum circulum eneum versus orientem vel occidentem circumvolvas, donec orientalis eiusdem circuli quarta, cui partitiones impresse sunt, signorum partem vel gradum, in qua vel in quo illo in tempore quo spera designabitur stella fuerit, cadat. Dehinc latitudinem stelle diligenter observans, secundum eius latitudinis quantitatem in enei circuli parte a loco stelle versus latitudinis partem numera, et ubi numeris terminabitur in spera punctum signabis, quia ipsum erit eius stellae centrum. Circa quod parvum circulum circinabis; quem\PrNote{1}{LIV}{Something has perhaps dropped out; cf. the Spanish version.} inter stellas 6. quantitatum, ut circuli stellarum qui sunt eiusdem quantitatis equales existant, constituas; \Nal{LIV}quedam enim stellarum quibusdam alijs sunt maiores stellis. At si volueris stellas in \emph{hoc libro} scriptas ac in spera designare, sufficit; si autem omnes 1022. stellas, quibus omnes [V: 56] figure circuli signorum et que extra erunt representantur, in ea locare volueris, ipsarum loca ex libro \emph{almagesti} eo in tempore quo istud facere cupis quemadmodum per aspectum invenimus subtrahas, et uniuscuiusque figure similitudinem ut proprio nomini contingat imprime. Cumque positionem omnium stellarum perfeceris, 2. predictos clavos ad alios 2. polos transmutans super equinoctialis circuli polos, super quos spera volvitur, circumrotatos constituas, ipsosque 2. clavos firmiter affigens eos usque ad enei circuli planitiem abscindas; spereque circumrotatio suavis et sine ullo multo [V omitt.] labore, et super 2. polos existat» (but if you wish to mark on the sphere the places of the fixed stars, set in the figures of the signs and assigned to the other images placed in the south and in the north, turn the finished bronze circle towards the east or the west until the eastern quarter of that circle, on which the divisions are impressed, falls on the part or degree of the signs in which the star will be at the time when the sphere is marked. Then, observing the latitude of the star carefully, count according to the amount of its latitude on the part of the bronze circle from the place of the star towards the side of the latitude, and where the counting ends you will mark a point on the sphere, for it will be the center of that star. About it you will describe a small circle with the compasses; this you are to set out among the stars of the six magnitudes, so that the circles of the stars of the same magnitude are equal; for some of the stars are greater than certain other stars. And if you wish to mark on the sphere the stars written in \emph{this book}, that is enough; but if you wish to place on it all the 1022 stars by which all the [V: 56] figures of the circle of the signs and those outside it are represented, take out their places from the book of the \emph{Almagest} for the time at which you wish to do this, as we have found by observation, and impress the likeness of each figure so that it agrees with its own name. And when you have completed the setting of all the stars, move the two nails mentioned to the other two poles and set them, turned round, on the poles of the equinoctial circle, about which the sphere turns; and fixing the two nails firmly, cut them off down to the flat of the bronze circle; and let the sphere turn smoothly, without much [V omits] effort, and on the two poles).

«Postea alium circulum eneum secundum alterius circuli quantitatem in interiori sui parte componens, ipsius latitudo alterius circuli latitudinem sesqui constituatur. Quandam etiam tabulam eneam cuius longitudo dyametro huius secundi circuli, cum eiusdem circuli latitudine, tripla sesquiseptima sit constituas, ipsiusque latitudo eiusdem spere dyametro fere sequialtera ponatur fieri [?] dicit, quia aliquantulum plus debet continere. Dehinc predicte tabule 2. extremitates vel capita in unum tenaci soliditate coniungens, eam veraciter rotundabis ut rotunde sedili assilientur [l. assimiletur?], et super ipsius sedili libra circulum adaptans et ei diligenter consolidans, eius circuli superiorem superficiem ad unguem lineabis [l. limabis]» (then, making another bronze circle according to the size of the other circle on its inner side, let its breadth be made one and a half times the breadth of the other circle. Set up also a bronze plate whose length is three and one seventh times the diameter of this second circle together with the breadth of the same circle, and let its breadth be put at about one and a half times [?] the diameter of the same sphere, he says, because it must hold somewhat more. Then, joining the two ends or heads of the said plate together with firm solidity, you will make it truly round so that it is made like [read assimiletur?] a round seat; and fitting the circle on the level of the seat itself and making it carefully fast to it, you will rule [read: file] the upper surface of that circle to a nicety). They bid that degrees be inscribed on this second ring too, and on the south-eastern quarter the winter risings, on the north-eastern the summer risings, etc. (cf. p. 142). For it is the \emph{ring of the horizon}, within which the globe with the first ring turns towards the north and the south. When all this has been done, the risings and settings of the signs, the arc of the day, etc. will easily be found, as the codices teach at length; this part of the description of the instrument ends with these words: «illud vero quod ad circuli perfectionem restat, arcum noctis esse non dubites. Post hoc autem et alia multa que hic recitenda [l. reticenda] facere decrevimus in spera deprehendentur» (and do not doubt that what remains to complete the circle is the arc of the night. After this, many other things too, which we have decided to recite [read: to pass over in silence] here, will be found on the sphere).

It is clear, therefore, that the instrument is not al-Battānī's \emph{egg} but Ptolemy's \emph{solid sphere} (\Gr{στερεὰ σφαῖρα}) (cf. p. 320, n. 2). The codices then go on thus (M f. 84va): «Hanc autem eandem speram si aliter operari volueris ut per eam altitudines et horas aliaque quam plurima cognoscere valeas, super dictum circulum eneum quem per 2. polos transire diximus facies 2. foramina 2. polorum.....» (but if you wish to make this same sphere otherwise, so that by it you may know the altitudes, the hours and very many other things, you will make on the said bronze circle, which we said passes through the two poles, two holes for the two poles.....). With a very great circuit of words they teach how \emph{other rings} are constructed and fitted to the globe; from which arises something like Ptolemy's \emph{spherical astrolabe} (\Gr{ὄργανον ἀστρολάβον}), on which p. 320, n. 1. The description seems to have been put together from \emph{different sources}, for where the suspension of the instrument is dealt with there is this (M f. 85ra; V f. 144ra): «in huius autem una foraminis extremitate ex utraque parte quoddam signum imprimas. \emph{In alio libro} inveni: quandam abscisionem facias in qua quemdam perpendicularem anulum anulo abstrolapsus [l. astrolabii] similem adaptabis, cui alterum iterum anulum aliquantulum maiorem, ad eius similem a quo pendes abstrolapsus, concatenabis; perpendicularis autem anuli summitatem polique dimidium perforando cum quodam rotundo clavo, ipsum anulum eidem polo similiter alligabis, ut cum speram manu volveris ad similitudinem abstrolapsus ab ipso pendeat.....» \Nal{LV}(and at one end of its hole impress a mark on both sides. \emph{In another book} I have found: make a cut in which you will fit a perpendicular ring like the ring of the astrolabe [read astrolabii], to which you will link again another ring somewhat larger, like the one by which you hang the astrolabe; and piercing the top of the perpendicular ring and half of the pole with a round nail, you will likewise bind the ring itself to the same pole, so that when you turn the sphere with your hand it hangs from it like an astrolabe.....). They also show how the rising, setting and culminating degrees of the zodiac are found, and how the elapsed hours of the day, and the azimuth («cenit»), rising and setting of the sun. This part, on the use of the instrument, ends: «Istorum circulorum grossitudines eiusdem quantitatis esse necesse est, ut unus alium non excedat; spera quoque tam caute stabiliri debet ut, cum per suspendiculares anulos suspensa fuerit, nusquam declinet, sed perpendiculariter pendere dicatur» (the thicknesses of these circles must be of the same amount, so that one does not exceed another; the sphere too must be set up so carefully that, when it has been hung by the suspending rings, it nowhere leans but may be said to hang perpendicularly). There follows a short description of the figure of the instrument: «Sit igitur ad spere similitudinem circulus \emph{m n}, cuius polus in plano centrum ipsius est punctus \emph{a}.....» (let there be, then, in the likeness of the sphere, the circle \emph{m n}, whose pole in the plane, its center, is the point \emph{a}.....); the end is this: «Rotundus clavus qui perfecte [V: profunde] ingrediatur ut polus a suo loco non recedat infigatur. Et si volueris quoddam punctum alio in loco sub orizonte secundum libitum facias, hoc autem manifestum est quod perpendicularis loco [V: locus] cenit capitum designat, a quo circulus equinoctialis secundum poli septentrionalis elevationem ab orizonte versus meridiem elongabitur. et hec est figura subscripta» (let a round nail be fixed that goes in perfectly [V: deeply], so that the pole does not leave its place. And if you wish, make a point at another place below the horizon as you please; but this is plain, that the place of the perpendicular [V: the perpendicular place] marks the zenith of the heads, from which the equinoctial circle will be distant towards the south by the elevation of the north pole above the horizon. And this is the figure set below). The figure is missing in both codices; M adds: «Explicit liber Albateni. Deo gratias. Amen» (here ends the book of Albatenus. Thanks be to God. Amen).

When the codices and the editions are compared with one another and with the Arabic text, the following is gathered. Plato of Tivoli \emph{translated all the chapters}\PrNote{1}{LV}{In the first chapter he deliberately left out the profession of the Muslim faith and the verses of the Qurʾān, which in my version are p. 4, l. 38–p. 5, l. 6, and p. 5, ll. 16–22.}, \emph{but probably left out the tables and the appendices}, which perhaps were mixed with the tables (cf. the notes, p. 322). The first part of the last chapter, in which the general considerations are set out, was translated by Plato and stands in its place in the Ambrosian codex; but in the Marcian and Vatican codices it is moved after the description of the quadrant and the triquetrum, and in the editions and other codices it is left out. The description of the armillary sphere, however, hard to understand and perhaps already much corrupted in Plato's Arabic copy, was restored most unhappily with the help of other books\PrNote{2}{LV}{Many Arabs had already written special treatises on celestial globes and armillary spheres before Plato's time.}, and does not answer to al-Battānī's meaning; it is left out in some codices and in the editions, and moved to the end of the book in the Ambrosian, Marcian and Vatican codices. — For the rest, the codices and the editions of Plato of Tivoli agree very well with one another, apart from small but not infrequent errors of the copyists and the compositors. The apogees of the planets, however, which, as I said on p. 114, n. 1, are set out in the editions rather inopportunely at the end of chapter XLVII, rightly end chapter XLV, as in the Arabic text, in the Marcian and Vatican codices (and perhaps in others).

Plainly Plato used tables \emph{other} than al-Battānī's when he subscribed his version of the \emph{Liber embadorum} of Savasorda (ed. Curtze, p. 182) thus: «Finit..... in latinum sermonem translatus anno Arabum DX mense saphar, die XV eiusdem mensis, hora tertia, Sole in XX gradu et XV minuto Leonis, Luna in XII gradu et XX minuto Piscium, Saturno in VIII gradu et LVII minuto Tauri, Iove in Arietis XXVI gradu [Curtze in versione Germanica 27°] et LII minuto, Marte in Libra XXVII . XV, Venere in Libra II . XXVIIII, Mercurio in Leone XIIII . XLV, Capite in Cancro 0 . I, Cauda in Capricorno 0 . I» (here ends..... translated into the Latin language in the year of the Arabs 510, in the month of Ṣafar, on the 15th day of that month, at the third hour, the sun being in the 20th degree and 15th minute of Leo, the moon in the 12th degree and 20th minute of Pisces, Saturn in the 8th degree and 57th minute of Taurus, Jupiter in the 26th degree [Curtze in the German version 27°] and 52nd minute of Aries, Mars in Libra 27° 15′, Venus in Libra 2° 29′, Mercury in Leo 14° 45′, the Head in Cancer 0° 1′, the Tail in Capricorn 0° 1′).

That the copy of al-Battānī from which Plato made his version derives from the same archetype as the Arabic codex of the Escorial I shall show below, no. VI. \Nal{LVI}Halley, loc. cit., p. 913, rightly judged Plato to be neither sufficiently skilled in the languages nor trained in astronomy; his version, therefore, always obscure and written in a barbarous style, gives no sense at all in many places\PrNote{1}{LVI}{He ends his preface thus: «If any difficulty should perhaps trouble the reader in this work, let him not think that it arose from a fault of the translator, but from the weight of the matter. For the book is very weighty even in Arabic, both because the science is most subtle and its reasonings intricate, and because in very many places the geometrical demonstrations are deliberately withheld, as in a business meant not for the unskilled but for the expert. I therefore call on God, the author of knowledge, as my helper».}. This, indeed, can be said of almost all the other versions of the Middle Ages too. The most outstanding example is at the beginning of chapter LV.

In what year he finished his translation we do not know; undoubtedly in the first half of the twelfth century, in which Plato flourished in the city of Barcinona (today Barcelona). B. Boncompagni\PrNote{2}{LVI}{\emph{Delle versioni fatte da Platone Tiburtino traduttore del secolo duodecimo}, in Atti dell'Accademia Pontificia de' Nuovi Lincei, vol. IV, 1851, pp. 247–286. A shameless plagiarism of it is L. Béziat, *Notice sur Platon de Tivoli, traducteur du XII$^{\text{e}}$ siècle*, in Nouvelles Annales de mathématiques, rédigé par Gerono et Bourget, 2nd series, vol. IX, Paris 1870, pp. 145–162 (cf. Boncompagni in the same Nouvelles Annales, pp. 286–287).} says that he also translated these books into Latin:

The \emph{Sphaerica} of Theodosius, from the Arabic; printed twice at Venice in 1518.

The \emph{Propositiones} of Almansor, or \emph{Capitula stellarum oblata Regi magno Saracenorum ab} Almansore \emph{astrologo}, from the Arabic; printed at Venice in 1492, 1493, 1501, 1519, etc. He says that he finished this version «in civitate Barchinona [edd.: Bardonia] anno Arabum 530 [edd.: 1530!], 18. die mensis dullugida» (in the city of Barcinona [the editions: Bardonia], in the year of the Arabs 530 [the editions: 1530!], on the 18th day of the month dullugida), i.e. 18 Dhū l-Ḥijja 530 H, or 15 September 1136 by the astronomical usage, 16 Sept. by the civil usage of the Muslims\footnote{By the tabular calendar that gives the dates of the next page, 12 Jumādā II 530 = 17 March 1136 and 24 Jumādā I 529 = 11 March 1135 (both by the astronomical usage), 18 Dhū l-Ḥijja 530 is 16 September 1136 by the astronomical usage and 17 September by the civil.}.

Abualcasim filii Asaphar \emph{liber in operibus Astrolabii}, from the Arabic. The author, Abū l-Qāsim Aḥmad Ibn al-Ṣaffār, died in 426 H (beginning 15 Nov. 1034); see Suter, \emph{Die Mathematiker}, p. 86 (no. 196) and 225; \emph{Nachträge}, p. 169.

Savasordae \emph{liber embadorum}, from the Hebrew. Edited and translated into German by M. Curtze, \emph{Urkunden zur Geschichte der Mathematik im Mittelalter und der Renaissance}, vol. I, Leipzig 1902, pp. 10–183 (= Abhandlungen zur Geschichte der mathematischen Wissenschaften, vol. XII). — The version was finished «anno Arabum DX mense saphar» (in the year of the Arabs 510, in the month of Ṣafar), i.e. 14 June–12 July 1116.

Alkasem filius Achasith \emph{de nativitatum revolutionibus}, from the Arabic. The author, al-Ḥasan ibn al-Khaṣīb, lived in the tenth century AD; Suter, \emph{Die Mathematiker}, p. 32, no. 62; \emph{Nachträge}, p. 162.

Ptolemaei \emph{Quadripartitum}, or Tetrabiblos, from the Arabic. From a comparison of some codices with the editions I gather with full certainty that this is the version, smelling of a barbarous style, that has very often been printed without the translator's name: the first of the two that are put before the commentary of ʿAlī ibn Riḍwān (Haly Heben Rodan), printed at Venice in 1493 and 1519. It was plainly added by the editors; for the other came from the Spanish, as the Commentary did.

Abohaly \emph{de revolutionibus nativitatum}, from the Arabic. The book was also translated by John of Seville, whose version survives in print. The author is Abū ʿAlī al-Khayyāṭ, of the ninth century AD; on him Suter, \emph{Die Mathematiker}, p. 10, no. 17.

Perhaps also Aeneas \emph{de pulsibus et urinis}, from the Greek; Boncompagni p. 285.

\Nal{LVII}For this reason M. Steinschneider\PrNote{1}{LVII}{\emph{Jusuf ben Ibrahim und Ahmed ben Jusuf}, in Bibliotheca Mathematica hrsg. von G. Eneström, 1888, p. 113.}, with whom Suter\PrNote{2}{LVII}{\emph{Die Mathematiker}, p. 43, no. 78; \emph{Nachträge}, pp. 163–64.} agrees, thinks that the version of the \emph{commentary} of Aḥmad ibn Yūsuf ibn al-Dāya on the \emph{Centiloquium} (\Gr{Καρπός}) \emph{of Pseudo-Ptolemy}\PrNote{3}{LVII}{Printed after the Commentary of ʿAlī ibn Riḍwān on the Quadripartitum, Venice 1493 and 1519.} must also be attributed to Plato of Tivoli, because at its end there is this: «Perfecta est huius libri translatio 17. die mensis martij. 12. die mensis gumedi secundi: anno arabum 530» (the translation of this book was completed on the 17th day of the month of March, the 12th day of the month of Jumādā II, in the year of the Arabs 530), i.e. 12 Jumādā II 530, or 17 March 1136 by the astronomical usage. For Steinschneider asserts that John of Seville, \emph{to whom the codices attribute that version}, never used the Arabic chronology. But he is badly mistaken; for, to give an example, the version of Alfraganus, which we know with full certainty to have been made by John, is said in some codices\PrNote{4}{LVII}{Two in W. Schum, \emph{Beschreibendes Verzeichniss der amplonianischen Sammlung}, Fol. no. 378, and Quart no. 351, item 28.} to have been finished «XXIV die quinti mensis lunaris anno Arabum DXXIX existente XI die mensis Martii ere MCLXXIII» (on the 24th day of the fifth lunar month, in the year of the Arabs 529, it being the 11th day of the month of March of the era 1173); and in fact, by the astronomical usage of the Muslims, 24 Jumādā I 529 H is 11 March 1173 of the Spanish era, or 11 March AD 1135. Let this version of the Commentary on the Centiloquium, then, be restored to John of Seville, the friend of Plato of Tivoli.

\emph{c) The Spanish version.} We know that it existed in two codices. One, lost today, belonged in the seventeenth century to the library of D. Juan Cortés; it was described by Nicolás Antonio\PrNote{5}{LVII}{\emph{Bibliotheca Hispana vetus autore} D. Nicolao Antonio Hispalensi, \emph{curante} Francisco Perezio Bayero, vol. II, Madrid 1788, p. 82, col. 2.}, whose words Rico y Sinobas reports\PrNote{6}{LVII}{\emph{Libros del saber de astronomia del Rey} D. Alfonso X \emph{de Castilla}, vol. V, part 1, pp. 19–20.}. The other is kept in the Bibliothèque de l'Arsenal in Paris\PrNote{7}{LVII}{Eug. de Ochoa, \emph{Catálogo razonado de los manuscritos españoles existentes en la biblioteca real de Paris, seguido de un suplemento que contiene los de las otras tres bibliotecas públicas (del Arsenal, de Santa Genoveva y Mazarina)}, Paris 1844, pp. 663–64, no. 11 of the Bibliothèque de l'Arsenal. In the catalogue of that library made by H. Martin it bears no. 8322.}. It begins: «\emph{Aquì se comienza el libro de los canones de Albateni que mandò escrevir el muy noble Rey Don Alfonso, à quien Dios dé vida e salud por mucho tiempo}» (here begins the book of the canons of Albateni that the very noble King Don Alfonso, to whom may God give life and health for a long time, ordered to be written). In the Paris codex (f. 1–3) there follows a list of the chapters, of which Nicolás Antonio makes no mention. Then in both: «Capítulo I del prólogo de este libro. Dixo Mohamad [P: Mahomat] fijo de Geber Albateni [P: Albatheni], que la primera cosa en que debe home comenzar en cada libro, es de loar à Dios e alabarlo, que dió entendimiento all home con que se pueda [P: puede] allegar à estas sciencias preciosas. E [P: Et] yo Mahomad [P: Mahomat] el sobredicho, despues que estudié [P: studié] mucho en esta sciencia, \emph{que es la sciencia} [P omittit] de la astrología, y aturé de pensar en ella.....» (chapter I, of the prologue of this book. Mohamad son of Geber Albateni said that the first thing with which a man ought to begin in every book is to praise God and extol him, who gave man the understanding by which he can attain these precious sciences. And I, the said Mahomad, after I had studied much in this science, \emph{which is the science} [P omits] of astrology, and persevered in thinking about it.....). Many things of the Arabic text and of Plato's, then, which concern the art of rhetoric rather than astronomy, are left out. The book ends like Plato's version and the Arabic text: «Et otrosí si ovieres mester de tommar con ellas su altura de la luna o de qual estrella quier en que mengües el cerco del arredramiento que es del zonte de la cabeza de XC. e lo que fincare serà ell arco de la altura» (and likewise, if you need to take with them the altitude of the moon or of any star you will, subtract the arc of the distance from the zenith of the head from 90, and what remains will be the arc of the altitude)\PrNote{8}{LVII}{According to P; Nicolás Antonio did not give the end of the other codex.}.

Rico y Sinobas holds that King Alfonso's name has been falsely attached to this version, for the reason that both codices contain other writings that are wrongly presented as translated by Alfonso's order\PrNote{9}{LVII}{But cf. nn. 2 and 3 of the next page.}. \Nal{LVIII}Then, on a most slippery foundation, he asserts that the work can belong only to the fifteenth century\PrNote{1}{LVIII}{\emph{Libros del saber}, loc. cit., p. 20: «Pero sobre este primer tratado, por la redaccion castellana de las lineas anteriores, se puede asegurar casi con certeza que están escritas ó arregladas en el siglo XVI, no pudiéndolas conceder mas antigüedad que la del siglo XV, época de la cual hemos visto en la Biblioteca del Museo Británico, un Códice latino con el título de Cánones y tablas astronómicas de Albateni» (but as to this first treatise, from the Castilian wording of the lines above it can be asserted almost with certainty that they were written or arranged in the sixteenth century, and no greater antiquity can be granted them than that of the fifteenth century, a period from which we have seen in the Library of the British Museum a Latin codex with the title Canons and astronomical tables of Albateni).}, forgetting that the Paris codex is, on Ochoa's testimony, of the fourteenth century. Both are illustrated with figures.

Since the descriptions of the work made by Antonio and Ochoa were not enough for a sure judgment, I had not a few parts of the Paris codex copied for my use, with the very kind help of Georges Salmon. From these it became clear that the codex is \emph{mutilated} (for chapters XXVI–LIII are all missing), that the Gothic script belongs to the \emph{end of the thirteenth century}, and that the Spanish language agrees very well with the \emph{age of Alfonso X} (1252–82); so that there is no reason for us to subscribe to the judgment of Rico y Sinobas. The codex, of parchment, in folio, of 142 leaves, contains on f. 1–27 the \emph{Canones de Albateni} (mutilated, as I said), on f. 28–93 the \emph{Tablas de Albatheni}, on f. 94r–135r \emph{De las Tablas de Zarquiel}\PrNote{2}{LVIII}{I.e. Arzachel, al-Zarqālī. The first of the tables is the \emph{Tabla de las sennales de los annos arauigos}. With no foundation at all Rico y Sinobas, loc. cit., p. 20, also adds this about the codex described by Nicolás Antonio: «Este contenia además unas tablas astronómicas, adicionadas con algunas dichas de Azarquiel, que por nuestra parte no las creemos Alfonsíes, sino copia de un Códice tabular y canonicio anónimo, redactado en el siglo XV ó tal vez á ultimos del XIV en Italia, con la ficcion de haber escrito á su cabeza el nombre respectado de aquel sábio astrolomiano de Toledo en el siglo XI, y de cuyos manuscritos apócrifos hemos vistos en Londres y París algunas copias antiguas» (this further contained some astronomical tables, with additions of some called Azarquiel's, which for our part we do not believe to be Alfonsine, but a copy of an anonymous codex of tables and canons, drawn up in Italy in the fifteenth century or perhaps at the end of the fourteenth, with the fiction of having written at its head the respected name of that learned astrologer of Toledo of the eleventh century; of his apocryphal manuscripts we have seen some old copies in London and Paris).}, on f. 136–42 the \emph{Libro del quadrante sennero}\PrNote{3}{LVIII}{Rico y Sinobas wrote not a few false things about this little book, loc. cit., pp. 20–22 and 36–38; cf. the description in Ochoa's catalogue, p. 663.}. Al-Battānī's tables agree almost exactly with the Arabic text of the Escorial, as I shall show better in vol. II. That the chapters derive from a codex of the same family as that from which Plato's version derives is certain; for chapter XXV shows the very same corruptions as the Escorial text and Plato; the last chapter describes, together with the quadrant and the triquetrum, an armillary sphere such as we saw earlier in the codices of Plato; the appendices of the Escorial codex are missing.

The last chapter is entitled \emph{De encerrar este libro y como se deue fazer ell estrumente el que es en figura del cielo a que dizen la spera} [\emph{y}] \emph{los dos estrumentes para rectificar} (on closing this book, and how the instrument is to be made that is in the figure of the heaven, which they call the sphere, [and] the two instruments for verifying); it begins: «Quanto auemos dicho en este libro de las causas y de las rayzes de los cuentos quanto fue dello por la carrera geometriana y la prueva. sepas que fincara todauia y non se mudara. Et quanto auemos dicho por los rectificamientos.....» (as much as we have said in this book of the causes and the roots of the computations, as much of it as was by the geometrical way and the proof, know that it will remain always and will not change. And as much as we have said by the verifications.....). These are the general considerations of the Arabic text, which we have seen to be found in some codices of Plato too. When they are finished, the codex goes on thus (f. 23r): «De como deuen fazer la spera. Toma spera de arambre bien redonda y bien fecha y bien certa de qual tamano quisieres y faz en ella dos polos ell uno en so opposito dell otro sobre el diametro de la spera. Et parte lo que es entre estos dos polos en la sobrefaz de la spera por dos medios eguales y rebuelue sobre cada uno dellos una linna que taje la spera por dos medios. Et desi parte la por quatro quartos eguales y pon sennos puntos sobre cada quarto y faz ell un punto dellos centro y rebuelue sobrell un cerco que sea tamanno como el cerco primero y que passe sobre los dos polos de la spera y que taje el primero cerco por dos medios en dos logares oppositos sobre angulos derechos. Et parte un quarto del cerco primero por XC partes y toma dello tanto como toda la declinacion la que es XXIII grados y XXXV menudos. Et si quisieres parte el cerco por CCC y LX partes que son del cielo derecho. Et toma dellas tanto como los grados de la declinacion con el compas y pon la una de sus piernas sobrell un polo y rebuelue la otra pierna sobrel segundo cerco y faz y sennal y pon y un punto et assi faraz con ell otro polo. Et que sea la buelta del compas al contrario de la parte primera la que es opposita con estos dos puntos. Et con esto auras sennalado dos cercos que se tajen sobre dos puntos oppositos y pon ell un cerco de los dos que sea cerco dell eguador del dia. Et ell otro cerco de los signos» (how the sphere must be made. Take a sphere of copper, well rounded, well made and very exact, of whatever size you wish, and make on it two poles, the one opposite the other on the diameter of the sphere. \Nal{LIX}And divide what lies between these two poles on the surface of the sphere into two equal halves, and turn about each of them a line that cuts the sphere into two halves. And then divide it into four equal quarters and put a point on each quarter, and make one of these points a center and turn about it a circle as large as the first circle, which passes over the two poles of the sphere and cuts the first circle into two halves at two opposite places at right angles. And divide a quarter of the first circle into 90 parts and take of it as much as the whole declination, which is 23 degrees and 35 minutes. And if you wish, divide the circle into 360 parts, which are of the straight heaven. And take of them with the compasses as much as the degrees of the declination, and put one of its legs on the one pole, and turn the other leg on the second circle, and make a mark there and put a point there; and so you will do with the other pole. And let the turn of the compasses be contrary to the first side, the one that is opposite, with these two points. And with this you will have marked two circles that cut each other at two opposite points; and let one of the two circles be the circle of the equator of the day, and the other the circle of the signs).

Up to here everything agrees both with the Arabic text and with Plato's version; what follows agrees exactly with Plato (cf. p. LIII): «Que sean estos dos puntos los dos polos de los signos\PrNote{1}{LIX}{Some words have dropped out; cf. Plato's version given above.} del cerco del cielo derecho tanto como a entre los dos polos y auras fecho en la spera quatro polos. Cada dos polos ell uno en opposito dell otro sobrel diametro de la spera. Et auras fecho otrossi dos cercos que taje cada uno dellos la spera por dos medios y tajan se ellos mismos sobre dos puntos oppositarios los que son en el cerco primero y el segundo» (let these two points be the two poles of the signs, of the circle of the straight heaven as much as there is between the two poles, and you will have made four poles on the sphere, each two poles the one opposite the other on the diameter of the sphere. And you will also have made two circles, each of which cuts the sphere into two halves, and they cut each other at two opposite points, those that are on the first circle and the second). When the description of the globe is finished, f. 23v goes on thus, always agreeing with the codices of Plato: «Et desi toma una armella de arambre que aya quatro fazes y que aya en su anchura tanto como un dedo y que sea su gordura deguisa que non se ajetra y faz en la faz que es de dentro con un compas cerco que sea tamano como un cerco de los que ouiste fecho en la sobrefaz de la spera enguisa que se rebuelua la spera de dentro desta armella sin quexedumbre ninguna y que tanga la armella ala spera en cada parte. Et desi faz otro cerco de parte defuera y parte la una faz dellas por quatro partes eguales y desi parte cada un quarto dellos por XC partes y pon el cuento de las partes en la tercia parte de la altura de la armella, la que es faza de dentro y que passen los partimientos de los cuentos en los tercios que fincaro et caera en cada quarto XVIII logares por el cuento. Et pon dos puntos de los puntos de los quartos de los que son oppositos dos puntos de los polos. Et comiença de contar de cada uno dellos desde V fata XC y que vaya de V en V.....» (and then take a ring of copper that has four faces and has in its breadth as much as a finger, and let its thickness be such that it does not bend [?]; and make on the face that is inside, with the compasses, a circle as large as one of the circles that you made on the surface of the sphere, so that the sphere turns inside this ring without any hindrance and the ring touches the sphere on every side. And then make another circle on the outside, and divide one of the faces into four equal parts, and then divide each quarter of them into 90 parts, and put the number of the parts on the third part of the height of the ring, the one towards the inside, and let the divisions of the numbers pass into the thirds that remain; and in each quarter there will fall 18 places for the numbering. And of the points of the quarters make two that are opposite the two points of the poles. And begin to count from each of them from 5 up to 90, going from 5 to 5.....).

The placing of the stars on the globe f. 23v teaches thus: «Et quando quisieres poner en la spera los logares de las estrellas fixas las que son en las figuras de los signos o de las otras figuras, quier las que son dellas en la parte septentrional o en la meridional, reuolueras la armella faza oriente o a occidente fata que caya el quarto oriental dell armella do son las partes sobrel grado del signo do es la estrella en aquel tiempo que tu fazes la spera. Et desi cata ala ladeza de la estrella y cuenta tanto como ella en la armella començando del logar de la estrella en ella faza la parte de la ladeza y do cayere en la spera faz y un punto et esse sera el centro de la estrella. rebuelue sobrell un cerco pequenno y esse sera la estrella y faz los cercos de las estrellas de VI medidas diuerssas y que sea el primero el mas menor. Et el segundo mayor que el primero. Et el tercero mayor que el segundo. y assi los faraz por orden fatal seseno deguisa que vengan las estrellas que son de una grandeza de un [tamanno] egual. Et que vengan en la spera assi como son enel cielo. Et si tu quisieres poner dellas en la spera las que nos auemos scriptas eneste libro o una pieça dellas o todas quantas que son escriptas en ell almageste faz como quisieres solamientre que las pongas en sos logares do an de seer en aquel tiempo en que tu fazes la spera. Et quando pusieres las estrellas que quisieres poner pon los dos clavos en los dos polos. Et desi ayunta los dos polos de la armella con los dos polos dell eguador del dia sobre los que se rebuelue la spera y aprieta bien los clauos et affirma los y lima lo que subere dellos sobre la faz de la spera y que sea el reboluimiento de la spera sobre los dos polos ligero sin quexedumbre ninguna» (and when you wish to put on the sphere the places of the fixed stars, those that are in the figures of the signs or of the other figures, whether those of them that are in the northern part or in the southern, you will turn the ring towards the east or the west until the eastern quarter of the ring, where the parts are, falls on the degree of the sign in which the star is at the time when you make the sphere. And then look at the latitude of the star and count as much as it is on the ring, beginning from the place of the star on it towards the side of the latitude, and where it falls on the sphere make a point there, and that will be the center of the star. \Nal{LX}Turn about it a small circle, and that will be the star; and make the circles of the stars of six different sizes, and let the first be the smallest, and the second greater than the first, and the third greater than the second, and so you will make them in order up to the sixth, so that the stars that are of one magnitude come out of an equal [size]. And let them come out on the sphere as they are in the heaven. And if you wish to put on the sphere those of them that we have written in this book, or a part of them, or all that are written in the Almagest, do as you wish, only put them in their places, where they are to be at the time when you make the sphere. And when you have put the stars that you wish to put, put the two nails in the two poles. And then join the two poles of the ring with the two poles of the equator of the day, on which the sphere turns, and tighten the nails well and fix them, and file off what of them rises above the face of the sphere; and let the turning of the sphere on the two poles be light, without any hindrance).

Then it describes another ring (f. 24r): «Et desi faz una lamina de arambre que aya en su longura tres tanto del diametro desta segunda armella y la sesena parte demas. Et que aya en la anchura daquella lamina tanto como los dos tercios del diametro de la spera mas. Et desi lima las dos cabeças de la pieça y faz las redondas semeiante de sella redonda et pon la segunda armella sobre la cabeça de la siella y lima la faz dessuso et desi suelda la armella sobre la siella ....» (and then make a plate of copper that has in its length three times the diameter of this second ring and a sixth part more; and let the breadth of that plate be as much as two thirds of the diameter of the sphere, and more. And then file the two heads of the piece and make them round, like a round seat, and put the second ring on the head of the seat, and file the upper face, and then solder the ring on the seat ....). The description of this ring and of the use of the instrument always agrees with Plato; it ends on f. 24v: «y ell arco que finca a cumplimiento de CCC et LX grados esso sera ell arco de la noche. Et de lo que auemos dicho eneste capitulo podras entender por ti muchas maestrias enesta spera de que nos non auemos dicho» (and the arc that remains to complete 360 degrees, that will be the arc of the night. And from what we have said in this chapter you will be able to understand by yourself many devices on this sphere of which we have not spoken). There follows, f. 25r, the description of the \emph{mural quadrant} (\emph{de como se deue fazer el quadrante}, how the quadrant is to be made); the mention of the other armillary instrument, of which we spoke above, pp. LIV–LV, is therefore left out.

All this well weighed, I think it highly probable that this Spanish version of the chapters derives \emph{from Plato's Latin}, with which everything agrees. Whether the tables were taken from an Arabic copy or from a Latin one (from the version of Robert of Ketton?) I cannot judge.\footnote{Nallino's Addenda et emendanda (Part II, p. XVII) refer, for the origin of the Spanish version, to Part II, p. VII.}

VI. \emph{The Arabic codices.} — None is known today except that of the Escorial, on which I have based my edition\PrNote{1}{LX}{In vain I have carefully gone through not only all the catalogues of Arabic codices that Brockelmann and Suter used, but also those of the public libraries of Tunis and Damascus, and of the astronomical codices kept at Beirut in the Université Saint-Joseph.}. The copy of the Ambrosian Library in Milan, of which there is an uncertain mention in Delambre\PrNote{2}{LX}{\emph{Astronomie du moyen âge}, p. 10: «l'original n'existe plus, à moins qu'il ne se trouve à la Bibliothèque de l'Escurial (on croit qu'il en existe encore un exemplaire à la Bibliothèque Ambrosienne de Milan)» (the original no longer exists, unless it is in the Library of the Escorial (it is believed that a copy of it still exists in the Ambrosian Library in Milan)).}, contains, as we have seen, not the Arabic text but Plato's version. Sédillot, introd. to Oloug Beg, p. XXXII, asserts: «Nous avons cependant de fortes raisons de croire que l'original existe dans la Bibliothèque du Vatican et même à l'Escurial» (we have, however, strong reasons to believe that the original exists in the Vatican Library and even at the Escorial); but nothing except Plato's version is found in the Vatican. Sédillot was undoubtedly led into error by the false title of Plato's Bologna edition, quoted above, p. L; and the error was afterwards increased by the most diligent Houzeau, \emph{Bibliographie générale de l'astronomie}, Brussels 1882–87, vol. I, col. 467, who distinguishes a text of the astronomical work (\emph{zīj}) kept in the Vatican Library from the «tables» of the Escorial codex\PrNote{3}{LX}{Ed. Corn. Vandyck, \emph{Iktifāʾ al-qunūʿ}, p. 244: «and this book is still kept in the Vatican palace in Rome, in its author's hand» \AR{ولا يزال هذا الكتاب محفوظا في سراي الفاتيكان في رومة بخط مؤلّفه}. On Vandyck's gross errors see p. XVIII, n. 3.}.

Steinschneider, on Baldi, p. 454 (extr. p. 28), rightly conjectured that two codices which G. B. \Nal{LXI}Donado\PrNote{4}{LX}{\emph{Della letteratura de' Turchi. Osservationi fatte da} Gio. Battista Donado, Venice 1688, pp. 58 and 59.} mentions among the Arabic, Persian and Turkish books belonging to himself, to Pietro Duodo and to Timoteo Agnellini, «vescovo di Mahardì\PrNote{1}{LXI}{I.e. Mārdīn in Mesopotamia. Agnellini, an Arab by nation, had had some books printed in Arabic, Persian and Turkish at the press of the Seminary of Padua in the second half of the seventeenth century; cf. G. B. de Rossi, \emph{Dizionario storico degli autori arabi e delle loro opere}, Parma 1807, p. 191 (s.v. «Zafi»). His Arabic name, printed in Arabic and Syriac letters in the titles of his books, was Ṭīmāṭāwus Ḍaʿfī (\RtoL{\Wd{SY}{ܨ̇ܥܦܝ}}); De Rossi, perhaps not noticing the point of the letters \AR{ض} and \RtoL{\Wd{SY}{ܨ̇}}, wrongly wrote Zafi, or else thought that the Turkish pronunciation should be followed.}, che ne tiene al presente gran parte» (bishop of Mahardì, who at present holds a great part of them), were parts of al-Battānī's tables. For one was: \emph{Effemeridi del movimento del Sole, Luna e Pianeti; Autore Mehemet Ibim} [sic] \emph{Iabet Ibim Sinan Algiorgiami} [sic] \emph{Almaruff Bilaabeti}, in which Algiorgiami, or al-Jurjānī, seems to be corrupted from al-Ḥarrānī (which happens far more easily in Arabic writing than in ours), while the rest is to be restored as \emph{al-maʿrūf bi-l-Battānī}, «known [by the name of] al-Battānī». The other: \emph{Effemeridi et il modo di calcolare, e cavare il millesimo degli anni Arabi dalli Greci, et al contrario, Autore Mehemet Ibin} [sic] \emph{Iabir Ibin Sinan Algiorgiani} [sic]; that is, the tables of vol. II, pp. 9–18. — Where these codices are now I do not know.

The copy of the Escorial Library, formerly no. 903 (Casiri, vol. I, pp. 342–43), today marked no. 908, is $26\tfrac{1}{2}$ cm high and 19 cm wide; it has 245 leaves\PrNote{2}{LXI}{Numbered by me in the codex in red chalk; a leaf has dropped out between 235 and 236. Casiri had indicated only 225 leaves, relying on a numbering by a European hand, which follows our order but after 152 wrongly puts 133 again.}, and 19 lines on each page (apart from the tables); thick cotton paper; written in the Maghribī, or western Arabic, script, which tends more to \emph{naskhī} than to Kufic; the headings of the chapters in red ink. The letters that in the text denote numbers or the parts of a geometrical figure have small lines written over them. There is neither title nor colophon; f. 244v and 245, written by another hand, give sacred traditions (\emph{ḥadīth}). From the script the codex seems to me to belong to the end of the eleventh or the beginning of the twelfth century AD.

Almost all the vowels are missing; sometimes, in the more frequent words, some of the diacritical points too; of the other signs only \AR{اً} and \emph{hamza} are found. Hamza is almost always written in the middle and at the end of a word, rarely at the beginning; yet \AR{بدء} and \AR{جزء} always become \AR{بدو} and \AR{جزو} (in the accusative \AR{جزوءًا}), \AR{ابطأُ} always \AR{ابطى}, just as, the radical hamza being left out, \AR{بدت} and \AR{تهى} are constantly written for \AR{بدأَتْ} and \AR{تَهَيَّأَ}, \AR{ماتين} for \AR{مائتين}, and \AR{اختفايه} for \AR{اختفائه}, \AR{اختفاؤُه} and \AR{اختفاءَه. ي} and \AR{ى} occur indiscriminately, at the copyist's pleasure; \emph{yāʾ} in the sense of \emph{alif maqṣūra} is \AR{ى} in the prepositions, \AR{ا} in the rest (very rarely \AR{ى} with \AR{ا} written above it). Sometimes \AR{ى} is written for \AR{ا} at the end of words, as \AR{ابدى} for \AR{ابداً}, and \AR{سوى} for \AR{سواءً}. So \AR{تلقا} is found for \AR{تَلْقَى} and for \AR{تِلْقَاءَ}. Often, in verbs whose last radical is \AR{ي}, the short final vowel is marked by the letter \emph{yāʾ}, as \AR{سمى} for \AR{سَمِّ}, \AR{تليه} for \AR{تَلِهِ}; likewise always \AR{ثواني} for \AR{ثوان}, etc. In the imperfect of verbs whose last radical is \AR{و}, a redundant \AR{ا} is always added at the end, in the Maghribī manner. The ending of the regular masculine plural is \AR{ين} for \AR{ون} always in the numerals and often in the rest; so too the ending of the nominative dual. The agreement of the numerals with the gender of the nouns is very often faulty.

The codex comes from an archetype corrupted and interpolated here and there, whose writer, having a depraved copy before his eyes, had tried with his small powers to fill the gaps and to restore plainly faulty passages to the true reading. By the happiest chance he was a man very unskilled in the mathematical disciplines, so that his emendations and additions can always be distinguished from al-Battānī's true text. \Nal{LXII}The chief corruptions, which arose not from the negligence of the copyists alone but also from rash emendations, are p. 26 (notes p. 186), 31 (note 192), 32 (note 194), almost the whole of chapter XXV (notes 197–99), 77 (notes 251–52), 82 (note 259), 98–99 (note 275), 131 (notes 307–08); interpolations or false restorations of gaps, p. 53 (notes 224–225), 65 (note 238), 80 and 81 (note 257), 106 (notes 281–82), 122–23 (notes 290–92), and the appendices D and F (notes 324–26). Elsewhere the writer of the archetype tried to fit the text of a geometrical demonstration to a badly drawn figure, as on pp. 50–51 (notes 223–24), 64 (notes 237–38), 91 (notes 271–72). Gaps, perhaps not small, on p. 78 (notes 254–55) and 85 (note 265). All these are common to the Escorial codex and to Plato of Tivoli, except the appendices D and F, which, as they belong to the tables, are missing in Plato; it is therefore abundantly clear that the copy that he used and the Escorial codex derive from the same archetype. I should even have suspected that Plato had the Escorial copy itself in his hands, had I not found in Plato a few words wrongly left out in the Escorial text. Other errors, however, of less moment, especially in the numbers, which come from the carelessness of copyists, are far more frequent in the old Latin version\PrNote{1}{LXII}{The very frequent confusion in the editions of the figure 2 with 5 is to be attributed to the compositor, not to Plato.}, in which many things have also dropped out here and there, perhaps not always through the translator's fault. Interpolations later than the common archetype exist in the Escorial codex, I think, two at most, and those of very small weight; see above, p. XLIII, and n. 4 there.

Of the corruptions and interpolations in the \emph{tables} I shall have to speak in vol. II.

A few things (the chronological tables of the kings and the caliphs, it seems) were transcribed from the Escorial codex by D. Faustin Juan Nepomuceno de Borbon, «commonly called Muscat», in his unpublished \emph{Polygrafía Aràbigo Española}, Madrid 1790 ff., vol. IV, pp. 164–66, as appears from the catalogue of the Arabic codices of the Royal Library of Berlin\PrNote{2}{LXII}{Ahlwardt, \emph{Verzeichniss}, vol. IX, p. 247, no. 9734.}. Half of chapter VI, or a little more, was edited in Arabic and Latin by Reinaud; the geographical tables in Arabic and French by Lelewel, as I have always noted in their places. That other scholars examined the Escorial codex carefully is not established.

VII. It remains for me to say briefly \emph{how I have edited al-Battānī's work and translated it into Latin}.

In editing the Arabic text I have brought the Maghribī spelling of the codex, which departs not a little from the author's (who most certainly used the \emph{naskhī} script), back to the true rules of orthography; I have therefore removed all the peculiar usages listed above. I have often added the vowels and other auxiliary signs, to make the interpretation easier; I have also tacitly corrected the errors in the agreement of the numerals with the gender of the nouns, since there was no reason to attribute them to the author himself. Everything else in which I thought I must depart from the authority of the codex I have always indicated in the notes\PrNote{3}{LXII}{After the word \AR{بعد}, or the adjectives derived from it, the codex uses \AR{من} and \AR{عن} indiscriminately. In the edition I have always used \AR{عن}, as is the usage of purer speech.}. It is well known that some letters have one numerical value in the \emph{naskhī} script, which al-Battānī used, and another in the Maghribī script in which the codex is written. In the text of the chapters, in which few numbers expressed by such letters occur, I have always changed the usage of the codex to the author's; not so, however, in the tables that I chose to print in Arabic too (vol. III, pp. 228–79): \Nal{LXIII}for, since I had decided to correct their numbers only in the translation, had I changed the numerical usage of the codex the reader would not have had a faithful image of the Escorial manuscript, nor would the causes of the corruptions have readily appeared.

In my version I have followed the Arabic text closely, as far as could be done without excessive obscurity arising. What I thought should be added, either because it had plainly dropped out of the codex or because it helped to explain the sense, I have always enclosed in square brackets [~]. Sometimes, however, but only in setting out \emph{mathematical formulas}, I judged that things should be told in fewer words, so as not to weary the reader excessively. For, to give an example of the most compressed passages, had I translated those formulas too word for word, the last three lines of p. 13 and the first of p. 14 would have run thus: «If you wish to know the ascensions of any degree of the signs in the right sphere, take the whole declination, namely 23° 35′, and find its sine, that is, the sine of the whole declination; then subtract the whole declination from 90° and find the sine of what remains, which will be the sine of the complement of the whole declination. Then take [the interval] from the beginning of Aries to the degree that you wish, and find the declination of that degree; find the sine of what it is, which will be the sine of the declination of the degree. Then subtract the declination of the degree from 90, and find the sine of what remains, which will be the sine of the complement of the declination of the degree. Then multiply the sine of the declination of the degree by the sine of the complement of the whole declination; divide what results by the sine of the whole declination, and multiply what comes out by half the diameter, that is, by 60; divide what results by the sine of the complement of the declination of the degree. Find the arc of what comes out; what the arc is will be the amount of what rises in the right sphere from the beginning of Aries to the degree that you wanted».

Except in very few places, and those small ones, no help, as I have said, could be taken from the printed version of Plato, which is far more corrupt than the Escorial text and derives from the same archetype. I was therefore unwilling to furnish the version or the text with its most obvious errors by way of a critical apparatus. Plato's numbers, however, I have always reported in the notes, because Halley, Delambre and others had used those numbers in their dissertations; nor have I ever passed over the places in which Plato's version could bring any profit.

In my notes some things will be superfluous to some readers, others to others. I preferred to say too much rather than too little, knowing that this book will perhaps be read by men devoted to studies very different from one another, and that things most familiar to an astronomer are extremely hard and difficult to understand for those who give themselves to Arabic letters. So that my formulas should not be confused with the author's, I have always marked al-Battānī's formulas with Greek letters, except on p. 219, where space was lacking.

To render Arabic in our letters I have followed this system:\footnote{This English translation follows Nallino's system with these changes: it writes ʾ and ʿ for his ’ and ‘ and j for his ǵ, keeps the article al- unassimilated (al-Raqqa for ar-Raqqah) except where the assimilated form is itself the matter in hand, and leaves out the h of the feminine ending (-a for -ah).}

ʾ (\emph{hamza}), in the middle and at the end of words, marks a harsh interruption of the voice.

ʿ (\AR{ع}) is a voiceless guttural, unknown to our languages.

\emph{dh} (\AR{ذ}) is the English \emph{th} in \emph{the}, or the \Gr{δ} of the Greeks of our time\PrNote{1}{LXIII}{This and the five following are rendered thus by Suter, \emph{Die Mathematiker}: ḏ, ǧ, ġ, ch, š, ṯ. Suter sometimes writes \emph{e} for \emph{a} and \emph{o} for \emph{u}, because these short vowels are often pronounced both ways.}.

\emph{ǵ} (\AR{ج}) is always palatal, like the Italian \emph{g} before \emph{i} and \emph{e}, or the English in \emph{gentleman}.

\emph{gh} (\AR{غ}) is a voiced guttural spirant, a little harsher than the \Gr{γ} of the Greeks of our time.

\emph{kh} (\AR{خ}) is a little harsher than the German \emph{ch} in \emph{ach}, or the Spanish \emph{j}.

\Nal{LXIV}\emph{sh} (\AR{ش}) as in English.

\emph{th} (\AR{ث}) like the English \emph{th} in \emph{thank}, the Spanish \emph{z}, the Greek \Gr{ϑ}.

\emph{w} (\AR{و}) as in English.

\emph{ḍ, ḥ, q, ṣ, ṭ, ẓ} are the emphatics, as they are commonly called, of the simpler \emph{d, h, k, s, t, z}.

The long vowels are marked by a small line above them (\emph{ā, ī, ū}).

\LCenter{⁂}

It is now a pleasant duty to give public thanks to those who have favored my work: namely to the Augustinian Fathers in charge of the Escorial Library, who in the autumn of 1894, with the greatest liberality, made easier for me the task of partly copying and partly photographing the codex; likewise to Father Juan Lazcano, carried off by an untimely death on 17 December 1899, who always most willingly collated with the codex again everything that, after I had left the Escorial, seemed doubtful to me in my copy.

But above all I must, with my whole heart, give the greatest thanks again and again to the most distinguished brothers Celestino and Giovanni Schiaparelli. For the former, Professor of Arabic letters in the University of Rome, a man in whom uprightness of mind, the greatest modesty and the widest learning admirably vie with one another, chose to propose me, known to him only through a few writings, as translator and editor of al-Battānī's work. The latter, gladly complying with his brother's wish, not only most kindly provided the means for me to go to Spain and to have the book printed at the expense of the \emph{Observatory of Milan}, of which he was the director, but also showed himself ready to resolve the doubts in which I had been caught in composing my work. For, trained in philological studies, I should not have dared to undertake that work had I not known that I could enjoy the help of so great an astronomer. Indeed, that man, the glory of Italy, with the great kindness that is his, read through my version and the commentary written by me attentively, and added other things to them, which, enclosed in heavy brackets [~] and marked with his name, are the finest ornament of this book. He also undertook the most tedious task of examining once more the numerical tables, first corrected by me, as I shall say better in vol. II, although he had to attend to many and far weightier affairs. If, then, scholars gain any profit from al-Battānī brought to light again, let them know that it is owed above all to those two eminent brothers.

Palermo, January 1903.

\LCenter{CAROLUS ALPHONSUS NALLINO}

\LCenter{Professor of the Arabic language and literature in the Royal University of Palermo.}

\setcounter{footnote}{0}\NHead{P25}{\Nal{LXV}List of the oriental or manuscript books always cited in this volume by abbreviations}{List of the oriental or manuscript books always cited in this volume by abbreviations}

Aboulféda [Abū l-Fidāʾ], \emph{La géographie, texte arabe publié par Reinaud et Mac Guckin de Slane}, Paris 1840. — \emph{La géographie, traduite par Reinaud [et Guyard]}, Paris 1848–83, 3 vols. — The author died on 23 al-Muḥarram 732 (26 Oct. 1331).

Aboul Hhassan, \emph{Traité des instruments astronomiques des Arabes par — Ali de Maroc, traduit par J. J. Sédillot}, Paris 1834–35. — The author, whose true name is Abū ʿAlī al-Ḥasan al-Marrākushī, wrote about the middle of the seventh century of the Hijra (the thirteenth AD).

Barhebraeus, \emph{Astronomia} = \emph{Le livre de l'ascension de l'esprit sur la forme du ciel et de la terre, cours d'astronomie rédigé en 1279 par} Grégoire Aboulfarag, \emph{dit} Bar-Hebraeus, \emph{publié par F. Nau}. Première partie: texte syriaque, Paris 1899; Seconde partie: Traduction française, Paris 1900. — They form fascicle 121 of the series Bibliothèque de l'École des Hautes Études.

Al-Bīrūnī, \emph{Elementa astronomiae}. A small work without a title, no. 2497 of the Arabic codices of the Bibliothèque Nationale in Paris, according to the printed catalogue. From f. 28v it appears that the author himself translated it from the Persian in the year 420 H (beginning 19 Jan. 1029). It sets out briefly, by questions and answers, the rudiments of astronomy and of mathematical astrology, and also the chief feast days of several nations. In the codex there are some gaps, and the spaces of some small tables are empty. — The author seems to have died in the month of Rajab 440 (December 1048).

Al-Bīrūnī, \emph{Chron.} = \emph{Chronologie orientalischer Völker von} Albêrûnî, \emph{herausgegeben von Ed. Sachau}, Leipzig 1876–78. — \emph{The Chronology of the oriental nations, an english version of the arabic text of the Âthâr-ul-Bâḳiya of} Albîrûnî, \emph{translated with notes by C. Edw. Sachau}, London 1879.

Al-Bīrūnī, \emph{India} = Albêrûnî's \emph{India, an account of the religion, philosophy, literature, chronology, astronomy, customs, laws and astrology of India about A. D. 1030; arabic text edited by Ed. Sachau}, London 1887. — \emph{An english edition with notes and indices by Ed. C. Sachau}, London 1888, 2 vols.

Al-Farghānī. — Besides the edition with Golius's translation (Amsterdam 1669) and the version of John of Seville (Nuremberg 1537), I have used the Arabic codex no. 2504, III, of the Bibliothèque Nationale in Paris. — The author, commonly called Alfraganus, wrote about the middle of the third century of the Hijra, the ninth AD.

Al-Jaghmīnī. — \emph{Die Astronomie des Maḥmūd ibn Muḥammad ibn ʿOmar} al-Ǵâgminî, [\emph{übersetzt}] \emph{von G. Rudloff und Ad. Hochheim}, in Zeitschrift der deutschen morgenländischen Gesellschaft, vol. XLVII, 1893, pp. 213–275. — I have collated everything with the Arabic text kept in the National Library at Naples, no. 100, II, in the catalogue made by L. Buonazia (\emph{Catalogo dei codici orientali di alcune biblioteche d'Italia}, fasc. II, p. 240); it is furnished with the commentary of an unknown author, which is dedicated to the sultan Mubārak-shāh son of Ibrāhīm and begins: \AR{اما بعد حمد الله المنير في ارضه وسمائه والصلاة على محمد خاتم انبيائه}\footnote{The Arabic reads: «Now, after the praise of God, who is alone in His earth and His heaven, and the blessing upon Muḥammad, the seal of His prophets».}. \Nal{LXVI}The \emph{naskhī} script is fine and correct enough; but the numbers are often faulty. — Al-Jaghmīnī, as Suter has shown, died in the year 745 H (beginning 14 May 1344).

Ḥabash, the astronomical work (\emph{zīj}) contained in the Arabic codex of the Royal Library of Berlin described by Ahlwardt, \emph{Verzeichniss}, vol. V, pp. 200–03, no. 5750. It was composed by the author in the city of Baghdad in the years immediately following 300 H (beginning 17 Aug. 912), and so a very little later than al-Battānī's work. The information in Suter, pp. 12–13, no. 22, and in Brockelmann, \emph{Gesch. der arab. Litteratur}, vol. I, p. 221, must be corrected accordingly.

Ibn Hibintā, \emph{al-mughnī fī l-nujūm}, «the sufficient [book] on [the knowledge of] the stars», an Arabic codex of the Royal Library of Munich (in Aumer, no. 852). From the work itself it is clear that the book was written after the year 329 H (beginning 5 Oct. 940); the year 214 H, which is commonly given on the authority of a \emph{false} inscription on the first leaf of the codex, must be rejected.

Ibn Khurradādhbih = \emph{Kitâb al-Masâlik wa 'l-mamâlik auctore} Ibn Khordâdhbeh. \emph{Accedunt excerpta e Kitâb al-Kharâdj auctore} Kodâmah ibn Dja'far. \emph{Una cum versione Gallica ed. a} M. J. de Goeje, Leiden 1889 (Bibliotheca Geographorum Arabicorum, vol. VI). — Written a very little before 272 H (beginning 17 June 885).

Ibn al-Qifṭī, \emph{Taʾrīkh al-ḥukamāʾ}, «history of the sages». Besides the excerpts in Casiri and Sédillot, I have used the codex kept at Rome in the Royal Academy of the Lincei (formerly Michele Amari's); cf. also the \emph{Addenda} to the preface.

Ibn Rusta = \emph{Kitâb al-A'lâk an-Nafîsah VII auctore} Ibn Rosteh, \emph{et Kitâb al-Boldân auctore} al-Ja'kûbî, \emph{ed. M. J. de Goeje}, Leiden 1892 (Bibl. Geogr. Arab., vol. VII). — He wrote a very little before 301 H (beginning 6 Aug. 913).

Ibn Yūnus, \emph{al-zīj al-ḥākimī}, «the Ḥākimite astronomical work». When «in Caussin» is added, the work meant is \emph{Le livre de la Grande Table Hakémite observée par..... Aboulhassan Ali..... ebn Iounis, [publié et] traduit par Caussin}, in Notices et extraits des manuscrits de la Bibliothèque Nationale, vol. VII, 1804, pp. 16–240. Caussin's book was also published separately, without the Arabic title, which took up p. 49 of the Notices; in that edition, therefore, the page numbers are always 15 less than mine for pp. 16–48 of the Notices (= 1–33 of the offprint), 16 less for the rest\footnote{The print has «Caussin's book was also published separately; in it the numbers of the single pages are always 15 less than mine»; the wording here is that of Nallino's Addenda et emendanda (Part II, p. XVII).}; moreover, the text is given on the odd pages, the translation on the even ones. — What is not among Caussin's excerpts I have taken from the Leiden codex no. 1057 (Catal., vol. III, p. 88), which contains the first 22 chapters (a most careful copy of it, keeping the same numbering of the pages, is Paris no. 2495), and from the Paris codex no. 2496, which contains other chapters. — Ibn Yūnus died in the month of Shawwāl 399 (June 1009).

Al-Kharaqī, \emph{muntahā l-idrāk fī taqāsīm al-aflāk}, «the utmost that can be attained in the divisions of the celestial spheres». I use two codices: Paris no. 2499, and that of the Laurentian Library (Florence), cod. orient.-palat. no. 110 (it bears no. 290 in Assemani's \emph{Catalogue}, where it is falsely said to be the \emph{Nihāyat al-idrāk} written by Quṭb al-Dīn al-Shīrāzī). In the Laurentian codex the last leaf is missing, which held the end of the eleventh \emph{bāb} of the third treatise. — About the author's other names there is the greatest disagreement. Some codices have: Abū Muḥammad ʿAbd al-Jabbār ibn ʿAbd al-Jabbār ibn Muḥammad al-Thābitī al-Kharaqī; and these are confirmed by the old authority of al-Būnī (d. 622 H), \emph{Shams al-maʿārif al-kubrā}, [Cairo] 1291 H, vol. I, p. 27, who says that the stars of the Little Bear «are mentioned, among the fixed stars, by Abū Muḥammad ʿAbd al-Jabbār, known [by the name of al-Kharaqī], in the book entitled \emph{al-Tabṣira}»\PrNote{1}{LXVI}{A book by the same author, almost a compendium of the work \emph{al-muntahā}.} \AR{ذكرها ابو محمد عبد الجبار المعروف في كتابه المسمى بالبصرة )\LR{sic}( في الكواكب الثابتة}. Other codices, however, have: Bihāʾ al-Dīn Abū Bakr Muḥammad ibn Aḥmad ibn Abī Bishr al-Kharaqī; \Nal{LXVII}and with these the much later Ḥājjī Khalīfa agrees (vol. II, p. 180, no. 2379, and vol. VI, p. 170, no. 13124), writing Muḥammad ibn Aḥmad al-Ḥusaynī al-Khiraqī. I think the former should be followed; the others have confused the astronomer with the more famous Abū Bakr Muḥammad ibn Aḥmad ibn Abī Bishr al-Kharaqī, a great expert in law and dogmatic theology, who died in 533 H (beginning 7 September 1138). — The book was composed about AD 1132, for in the first treatise the longitudes and latitudes of 83 fixed stars (cod. Laurent. f. 36r–37v) and the places of the apogees of the planets (f. 45v) are given for the year 1444 of Dhū l-Qarnayn (beginning 1 October 1132).

Al-Khāzinī, \emph{al-zīj al-sanjarī}, «the Sanjarī astronomical work», in the codex of the Vatican Library marked cod. Vat. Arab. 761. — From fol. 121v it is gathered that the book was composed in the reign of the caliph al-Mustarshid bi-llāh (16 Rabīʿ II 512 – the month of Dhū l-Qaʿda 529, that is, 6 Aug. 1118 – Aug. 1135); the longitudes and latitudes of 43 fixed stars are given for the year 509 H (beginning 26 May 1115) on f. 191v–192r. The tables of the oblique ascensions (f. 160v–161r) and of the equation of time (f. 161v) are computed for the latitude of the city of Merw, 37° 40′.

Leo de Balneolis, \emph{Astronomia}, contained on f. 1r–108v of the codex Vatic. Lat. 3098, which also contains the version of al-Battānī (cf. p. LII). It was written originally in Hebrew and forms the fifth treatise of the work \emph{Milḥamōt hash-shēm}, «the wars of God»; being a single and great book that had to be presented on its own, it is left out in many codices and in the editions of the whole philosophical-theological work. The treatise is divided into three parts, comprising 136, 9 and 14 chapters; their list in Hebrew and Latin is in Neubauer, in the great work \emph{Histoire littéraire de la France}, vol. XXXI, 1893, p. 624 ff. The author reports several astronomical observations of his own. Writing in Hebrew he called himself Lēwī ben Gersōn; he died at Avignon in 1344.

Al-Masʿūdī, \emph{Prairies} = Maçoudi, \emph{Les Prairies d'or, texte et traduction par C. Barbier de Meynard}, Paris 1861–77, 9 vols. — He died in 346 H (beginning 3 Apr. 957).

Al-Masʿūdī, \emph{Tanbīh} = \emph{Kitâb at-tanbîh wa 'l-ischrâf auctore} al-Masûdî, \emph{edidit M. J. de Goeje}, Leiden 1894 (Bibl. Geogr. Arab., vol. VIII).

Al-Muqaddasī = \emph{Descriptio imperii Moslemici auctore} al-Mokaddasi, \emph{edidit M. J. de Goeje}, Leiden 1876–77 (Bibl. Geogr. Arab., vol. III). — He wrote between the years 375 and 378 H, that is, 985–989.

Naṣīr al-Dīn al-Ṭūsī, \emph{al-tadhkira fī ʿilm al-hayʾa}, «memorial on astronomy». I use the Vatican codex Arab. no. 319, of which it fills f. 1v–64r (in Assemani's \emph{Catalogue}, p. 465: «an anonymous epitome of the science of the form and figure of the heaven and the earth»), and also the commentary of Qāḍīzāde, mentioned below. — The famous astronomer and mathematician died in the month of Dhū l-Ḥijja 672 (June 1274). Two editions of the book came out\PrNote{1}{LXVII}{They are mentioned in Qāḍīzāde's \emph{commentary} (f. 39v) on the passage quoted by me on pp. 161–62, where Naṣīr al-Dīn sets out eight cases that could occur if the ecliptic approached the equator: \AR{وهذه النسخة المشتملة على الاقسام الثمانية هي الجديدة المعوّل عليها التي غيّر اليها القديمة التي جعل فيها الاقسام اربعة بعد مدة مديدة}}\footnote{The Arabic in the note reads: «and this recension, which contains the eight divisions, is the new one, on which one is to rely, into which he changed, after a long time, the old one, in which he had made the divisions four».}, both earlier than his greater \emph{al-zīj al-īlkhānī}.

Naṣīr al-Dīn al-Ṭūsī, \emph{al-zīj al-īlkhānī}, written in Persian, codex of the Laurentian, orient.-palat. no. 24 (no. 269 in Assemani's \emph{Catalogue}). — Composed for the king Ābāqā Khān, who obtained the supreme power in the year 664 H (beginning 12 Oct. 1265).

Oloug Beg [Ulugh, or Ulūgh, Beg] = \emph{Prolégomènes des tables astronomiques d'Oloug Beg publiés [en persan] avec notes par L. P. E. A. Sédillot}, Paris 1847. \Nal{LXVIII}— \emph{Prolégomènes etc., traduction et commentaire par L. P. E. A. Sédillot}, Paris 1853\PrNote{1}{LXVIII}{The text also forms the introduction and pp. 285–450 of vol. I of the work \emph{Chrestomathie persane publiée sous les auspices de M. le Ministre de l'Instruction publique}; 284 must be added to the pages I cite to obtain the numbering of the Chrestomathie. The translation is vol. II itself of the same Chrestomathie.}. — He died in the year 853 H (beginning 23 Febr. 1449).

Qāḍīzāde, \emph{Commentary} (\emph{sharḥ}) on the \emph{Tadhkira} of Naṣīr al-Dīn, codex of the Laurentian Library, orient.-palat. no. 271 (no. 311 in Assemani's \emph{Catalogue}). — The book was finished in the city of Shīrāz on Tuesday 14 Dhū l-Ḥijja 811, that is, 30 April 1409.

Qudāma, see Ibn Khurradādhbih; he died in the year 337 H (beginning 10 July 948).

Quṭb al-Dīn al-Shīrāzī, \emph{al-tuḥfa al-shāhiyya}, «the royal gift», codex of the Laurentian Library, orient.-palat. 215 (no. 306 in Assemani's \emph{Catalogue}); a copy without its beginning, lacking the first 22 leaves of the old Arabic numbering. I cite the leaves by the more recent European numbering. — He died in the month of Ramaḍān 710 (Jan.–Febr. 1311).

Al-Ṣūfī = \emph{Description des étoiles fixes composée au milieu du dixième siècle de notre ère par Abd-al-Rahman} al-Sûfi; \emph{traduction littérale avec des notes par H. C. F. C. Schjellerup}, St. Petersburg 1874. — He died in the month of al-Muḥarram 376 (beginning 12 May 986).

Sūrya-Siddhānta = \emph{Translation of the Sūrya-Siddhânta, a text-book of hindu astronomy with notes and an appendix by E. Burgess [and W. Whitney]}, in Journal of the American Oriental Society, vol. VI, New Haven 1860, pp. 142–498. The work also came out separately; its pages are found by subtracting 144 from the numbers that I give.

Thābit ibn Qurra, \emph{De motu octavae sphaerae}. The little book survives in two different Latin versions. One, in the Vatican Library (cod. Vatic. Lat. 4275, f. 83vb–85ra), is entitled \emph{Liber thebit filii chore de motu spere octaue} and begins: «Ymaginabor speram equatoris diei et tres circulos in eo signatos, qui sunt circuli orizontis et circulus linee medii celi.....» (I shall imagine the sphere of the equator of the day and three circles marked on it, which are the circles of the horizon and the circle of the line of the midheaven.....). The other (cod. Vatic. Lat. 4083, f. 56v–57r) opens thus: «Incipit \emph{liber tebit de motu 8. spere seu accessionis et recessionis}. Tractatus in quo continetur doctrina motus accessionis et designationis figure ipsius sicut est in celo. Speram equinoctialem tum et tres circulos in ea signatos. orizontis videlicet circulum. et meridiei circulum..... sola mentis intuitione concipe» (here begins \emph{the book of Thebit on the motion of the eighth sphere, or of access and recess}. A treatise that contains the doctrine of the motion of access and of the drawing of its figure as it is in the heaven. Conceive by the mind's eye alone the equinoctial sphere, and then three circles marked on it, namely the circle of the horizon and the circle of the meridian.....). After all the notes had already been printed, I was able to examine three other codices of the first version\PrNote{2}{LXVIII}{The one that Albertus Magnus mentions in the \emph{Speculum astron.}, in the passage indicated by me on p. XXIV, n. 2.}, which I use in the \emph{Addenda}: of the Marcian Library (Venice), cod. Lat. class. VIII, cod. LXIX, f. 22r–26r, entitled \emph{Thebit de motu octavae sphaerae}; of the same library cod. Lat. class. XIV, cod. CLXV, f. 46rb–49va («*Incipit liber tebith ben chorath de motu 8$^{\text{e}}$ spere\emph{»); lastly, of the Laurentian Library (Florence), S. Marco 194. I shall denote them by the letters }A\emph{, }B\emph{, }F*. Of the error of those who think that the little book has been printed I have spoken on p. XXXVI, n. 1. — The author died in the month of Ṣafar 288 H (Febr. 901).

Yāqūt = Jacût's \emph{Geographisches Wörterbuch herausgegeben von F. Wüstenfeld}, Leipzig 1866–73, 6 vols. in 11 parts. — He died on 20 Ramaḍān 626 (12 Aug. 1229).

Of the canons, or handy tables, of Theon of Alexandria I use the edition prepared by Halma, entitled: \emph{Commentaire de} Théon \emph{d'Alexandrie sur les tables manuelles astronomiques de Ptolémée, [publiées et] traduites par Halma}; vol. I: Les prolégomènes de Ptolémée; les commentaires [sic!] de Théon et les tables préliminaires, Paris 1822; \Nal{LXIX}vols. II and III: Tables manuelles de Ptolémée [sic!] et de Théon, Paris 1823. Would that there were another edition, less confused and not so full of errors!

Delambre, with no other title of a book, denotes his \emph{Histoire de l'astronomie du moyen âge}, Paris 1819.

Suter, or Suter, \emph{Die Mathematiker}, denotes the excellent book \emph{Die Mathematiker und Astronomen der Araber und ihre Werke}, Leipzig 1900 (Abhandlungen zur Geschichte der mathematischen Wissenschaften, fasc. X), to which the author himself has now added: \emph{Nachträge und Berichtigungen zu «Die Mathematiker und Astronomen der Araber und ihre Werke»}, in Abhandl. zur Gesch. der mathem. Wiss., fasc. XIV, 1902, pp. 157–85.

\setcounter{footnote}{0}\NHead{P27}{\Nal{LXX}Addenda et emendanda (additions and corrections)}{Addenda et emendanda (additions and corrections)}

P. VIII: Almost half of the preface had already been printed when \emph{Ibn al-Qifṭī's Taʾrīḫ al-ḥukamāʾ herausgegeben von J. Lippert}, Leipzig 1903, came out; it is to be regretted that the editor often fails to indicate the variant readings and the additions of the codices. In the life of al-Battānī, pp. 280–281, after the words «known [by the surname] al-Battānī» these are added, undoubtedly found in very few codices (cf. Chwolsohn, I, 611, n. 1): «and in the book of the judge Ṣāʿid al-Andalusī he is Abū Jaʿfar Muḥammad ibn Sinān ibn Jābir al-Ḥarrānī, known [by the surname] al-Battānī». After the words «who equalled him in investigating their motions» Lippert's edition also gives: «He had moreover devoted his study to the judgments of the stars, which led him to write [books] on this matter; among his writings on those [judgments] is a book explaining Ptolemy's Tetrabiblos». Lastly, Lippert's edition follows the reading of the book \emph{al-Fihrist} that I mentioned on p. VIII, n. 8.

The name Abū Jaʿfar in place of Abū ʿAbd Allāh occurs also in the life of Abū Maʿshar (Ibn al-Qifṭī, ed. Lippert, p. 153), probably on the authority of the same Ṣāʿid al-Andalusī (of whom I spoke on p. IX, n. 4). Wrongly, it seems; for Abū ʿAbd Allāh is confirmed not only by the other biographers but also by al-Masʿūdī, \emph{Prairies}, IX, 49, and by Ibn Yūnus, introd. (in Caussin, p. 72). That the names Sinān and Jābir are also wrongly transposed in Ṣāʿid is abundantly clear from the agreeing tradition of so many Arabic writers.

VIII, n. 7: In Lippert's edition, pp. 155–56. Ibn al-Muktafī is said to have died on Tuesday 4 Ṣafar 377; but 4 Ṣafar of that year was Sunday 5 June 987 AD, by the civil usage.

XV, n. 3: in some copies \emph{Subbī} and \AR{الصبَاء} were printed for \emph{Ṣubbī} and \AR{الصُّبَاء}.

XXIV–XXV: Ibn al-Qifṭī, loc. cit. (ed. Lippert, p. 97), asserts that not only al-Battānī but also al-Bīrūnī reduced the Almagest to a compendium, in his great \emph{Canon}.

XXVI, l. 5: ed. Lippert, p. 242.

XXXIII, n. 1: ed. Lippert, p. 326.

P. 3, l. 14, for \emph{longiquitate} read \emph{longinquitate}.

6, 11, for \emph{his causis antiqui diviserunt: quia.....} (the ancients divided it for these reasons: because.....) read \emph{antiqui diviserunt, pluribus innitentes causis: quia scilicet.....} (the ancients divided it, relying on several reasons: namely because.....).

6, 32–36, to be rendered word for word thus: \emph{Significatio multiplicationis est quod sibi ipsi adiicias alterum numerorum iuxta quantitatem unitatum alterius; intelligo multiplicationem unitatum in unitates. Multiplicatio fractionum in unitates est quod sibi ipsi adiicias fractiones iuxta quantitatem unitatum, vel quod dividas unitates iuxta quantitatem fractionum ex uno. Multiplicatio fractionum in fractiones est quod dividas alteram fractionum, quamcumque volueris, iuxta quantitatem alterius fractionis ex uno} (the meaning of multiplication is that you add one of the numbers to itself according to the number of the units of the other; I mean the multiplication of units by units. The multiplication of fractions by units is that you add the fractions to themselves according to the number of the units, or that you divide the units according to the amount of the fractions of one. The multiplication of fractions by fractions is that you divide one of the fractions, whichever you wish, according to the amount of the other fraction of one).

What I have rendered \emph{sibi ipsi adiicere} (to add to itself) is in Arabic \emph{ḍāʿafa}, which means both to double and to take a given quantity several times so that its multiple results; cf. the definitions of the Arab lexicographers in Lane, \emph{Arabic–english Lexicon}, s.v. Plato rightly: \emph{coacervatio et aggregatio} (heaping up and gathering). But other Latin translators of the Middle Ages always render it \emph{duplicare} (to double); \Nal{LXXI}so Algoritmi [i.e. al-Khwārizmī] \emph{de numero Indorum}: «necesse est omni numero qui multiplicatur in aliquo quolibet numero, ut \emph{duplicetur} unus ex eis secundum unitates alterius» (for every number that is multiplied by any number whatever, it is necessary that one of them be \emph{doubled} according to the units of the other) (\emph{Trattati d'aritmetica pubblicati da B. Boncompagni}, Rome 1857, p. 10). Likewise, from the Arabic word badly translated, it came about that the Jewish mathematicians of the twelfth century, such as Abraham bar Ḥiyya and Abraham ibn Ezra, said in Hebrew \emph{kāphal} (i.e. to double) for «to multiply», and \emph{kephel} (i.e. doubling) for «multiplication»; examples in Steinschneider, \emph{Abraham ibn Esra}, in the periodical Abhandlungen zur Geschichte der Mathematik, vol. III, 1880, p. 106 (n. 179) and 113. Likewise the use of the word \emph{kephel} to express multiplicative adverbs (like \emph{volta} in Italian, \emph{mal} in German) is to be derived not from the verb \emph{kāphal} itself, as Steinschneider\PrNote{1}{LXXI}{Loc. cit., p. 106, and \emph{Intorno ad alcuni matematici del medio evo, lettere a B. Boncompagni}, Rome 1863–67, Letter IV (Brani dell'aritmetica di Elia Misrachi), p. 54, n. 1, and p. 65, n. 1.} thinks, but from the Arabic \emph{ḍiʿf}, «the double of a thing, or a quantity equal to another given one», which is used in the same sense; cf. in al-Battānī himself, vol. III, p. 88: \AR{وتَضَاعَفَ البُعْدُ اضعافًا كثيرة} and \AR{اعظم منه بأضعاف مُضْعَفَة}\PrNote{2}{LXXI}{He mostly uses \AR{مرة} (vol. III, pp. 88–92, 182–185); vol. III, p. 183 also \AR{مَثَل}, pl. \AR{اَمْثال}. In the parallel passages Ibn Rusta, pp. 18–21, and al-Farghānī, ed. Golius, pp. 81–82, have \AR{مثل} and \AR{مرّة} indiscriminately.}\footnote{The two Arabic phrases mean «and the distance grew many times over» and «greater than it by manifold multiples».}.

6, last line, for \emph{1165} read \emph{1135}.

9, 39, for \emph{supplementaris} (of the supplement) read \emph{supplementaris alterius} (of the supplement of the other).

11, 3rd line from the foot, for \emph{complementi} (of the complement) read \emph{dupli complementi} (of the double of the complement).

13, n. 2: That the «orders» of the moon are given by Vettius Valens (on whom p. 309, n. 5) in the first book of the \emph{Astrology}, in the chapter \Gr{περὶ εὑρέσεως βαθμῶν καὶ ἀνέμων τῆς σελήνης}, is attested by Cl. Salmasius, \emph{De annis climactericis et antiqua astrologia diatribae}, Leiden 1648, p. 61, who says, not clearly enough: «The \Gr{βαθμοί} of the moon are those that are counted across the latitude of the zodiac, while it goes from the north to the south, or again from the south to the north, ascending and descending, now to the south, now to the north». — In Julian of Laodicea (\Gr{Ἰουλιανὸς Λαοδικεύς}), of an age uncertain between the fourth and the sixth century AD, \Gr{βαθμοί} of the sun, the moon and the five planets occur too; how they are computed is not clear. See the excerpts in \emph{Catal. codd. astrolog. Graecorum}, IV (1903), pp. 106–108.

29, 36, for \emph{terrestri·um} read \emph{terrestrium}.

41, n. 2: The same error of al-Battānī is found in some writers of our own age too, among them R. Wolf, \emph{Handbuch der Astronomie}, vol. I, p. 443, § 202 e.

54, 26, for \emph{utemus} read \emph{utemur}.

54, 28, for \emph{quantitas} (amount) read \emph{argumentum} (argument).

54, n. 10, for \emph{quantitate} read \emph{argumento}.

68, 23, for \emph{qu} read \emph{qui}.

71, 4–5, to be corrected according to what I said on p. 322, n. 2.

75: on the word \emph{jawzahar} in the title of chapter XXXVII, perhaps interpolated, see p. XLIII of the preface.

80, 38, for \emph{octavam} (eighth) read \emph{decimam octavam} (eighteenth), as Plato has; cf. pp. 257–58, and XXXVIII, n. 3.

80, n. 4, for \emph{sequenttnus} read \emph{sequentibus}.

85, 23–24, the words \emph{in semidiametrum multiplica, et productum} (multiply by the radius, and the product) are to be deleted; cf. p. 265.

96, 6, for \emph{horae} (hours), which the codex and Plato have, \emph{gradus} (degrees) seems to be the reading; cf. p. 275, n. 1.

107, 10, for \emph{consuemus} read \emph{consuescimus}.

114, 11, in the minutes of the apogee of Mars, for 18′ read 58′.

114, n. 1: The transposition is only in the editions of Plato; cf. the preface, p. LV.

\Nal{LXXII}124, 2, for \emph{referta} read \emph{relata}.

129, margin: the number of the page of the text, badly printed, is 194.

132, 6, for \emph{interiectos} read \emph{interiectis}.

133, 29, for \emph{cognoscuntur. Idest} read \emph{cognoscuntur; idest.}

133, 31, for \emph{deprehende; si} read \emph{deprehendes. — Si.}

134, 18, after \emph{consistit} insert: [\emph{distantiam multiplica in tempora horaria gradus sequentis}] ([multiply the distance by the times of the hours of the following degree]). Cf. p. 316, n. 3.

134, last line: the words \emph{hoc modo hilegia} etc. are perhaps spurious; cf. the preface, p. XLIII.

138–139, n. 5: The additions of some codices of Plato may be read in the preface, pp. LII–LV.

139, 10, to be corrected as I showed on p. 321.

148, 1, add in the margin \emph{p. 223} of the Arabic text.

149, 21 and 26–27, to be corrected as I set out on p. 326.

158, 6th line from the foot (not counting the notes), for \emph{quos} read \emph{quoque}.

158, 5th line from the foot (not counting the notes), for \emph{tempore} read \emph{partem}.

162–163: Theon's strange definitions are also in the unpublished \emph{Astrology} of Vettius Valens, book II, in the chapter on the winds of the stars (\Gr{περὶ ἀνέμων τῶν ἀστέρων}). For, on the testimony of Salmasius (\emph{de annis climactericis}, pp. 421–22), Valens, putting with the other astrologers the exaltation (\Gr{ὑψοῦσθαι}) of the sun in 19° of Aries, and thence considering a square whose vertices are 19° of Aries, 19° of Cancer, 19° of Libra and 19° of Capricorn, says that from 19° of Aries to the same degree of Cancer the sun \Gr{καταβαίνειν τὸν βοῤῥᾶν} (descends the north), from 19° of Cancer to the like degree of Libra \Gr{καταβαίνειν τὸν νότον} (descends the south), from 19° of Libra to 19° of Capricorn \Gr{ἀναβαίνειν τὸν νότον} (ascends the south), and from 19° of Capricorn to the same degree of Aries \Gr{βοῤῥᾶν ἀναβαίνειν} (ascends the north). And similarly of the other planets. Of the moon he had already said, in book I, in the chapter \Gr{περὶ εὑρέσεως βαθμῶν καὶ ἀνέμων τῆς σελήνης} (on the testimony of Salmasius, p. 422): from Leo to Libra \Gr{καταβαίνειν τὰ βόρεια} (to descend the northern parts), from Scorpio to Cancer\footnote{So the print; the quarter that the square of Taurus, Leo, Scorpio and Aquarius gives, like the other three, runs from Scorpio to Capricorn, up to Aquarius.} \Gr{καταβαίνειν τὰ νότια} (to descend the southern parts), from Aquarius to Aries \Gr{ἀναβαίνειν τὰ νότια} (to ascend the southern parts), from Taurus to Cancer \Gr{ἀναβαίνειν τὰ βόρεια} (to ascend the northern parts); which I think Valens said because, according to the astrologers, the moon has its exaltation in 3° of Taurus; the vertices of the square are therefore Taurus, Leo, Scorpio and Aquarius. — Julian of Laodicea agrees with al-Battānī's usage, asserting in the passage mentioned before (p. LXXI) that the sun, Venus and Mercury, standing at the longitudes 214° 8′ 50″, 231° 28′ and 224° 32′, «descend to the south» (\Gr{κατέρχεται νότον}), and the moon and Saturn, at 48° 10′ and 24° 28′, «ascend to the north» (\Gr{ἀνέρχεται βοῤῥᾶν}). I think there is a copyist's corruption in Jupiter (154° 12′) and Mars (137° 35′), which are also said \Gr{ἀνέρχεται βοῤῥᾶν}.

163–164, n. \emph{b}: Likewise al-Khāzinī, f. 151r–v, and Kūshyār ibn Labbān (in the passage that I mentioned on p. 325) give a table of right ascensions computed from the beginning of Capricorn. One of the problems of the book \emph{de saphaea}, whose author is al-Zarqālī, is: to find the longitude of a star from its right ascension computed from the beginning of Capricorn (i.e. from the degree with which the star culminates) and its declination; Steinschneider translated this badly, \emph{Études sur Zarkali}, Bullett. di bibliografia, vol. XVIII, 1885–86, p. 345 (= p. 57 of the offprint). Tables of right ascensions for every minute of the zodiac, from the beginning of Capricorn, were also computed by Abū Bakr ibn al-Musharraf, in the ninth century of the Hijra (the fifteenth AD), it seems (\emph{Catal. of the Library of Cairo}, vol. V, p. 238, mīqāt no. 209). And from the same point of Capricorn the Egyptian Muḥammad al-Akhṣāṣī counted the ascensions of 112 fixed stars, for about the year AD 1650, in the small book \emph{al-durra al-muḍīʾa fī l-aʿmāl al-shamsiyya}, of which there are two copies also in the \emph{Cairo Catal.} V, 245, mīqāt nos. 60 and 81; see the tables published by Edw. Knobel, \emph{On a catalogue of stars in the Calendarium of Mohammad Al Achsasi Al Mouakket}, in Monthly Notices of the R. Astronomical Society, vol. LV, no. 8, 1895, p. 429.\footnote{Nallino's Addenda et emendanda (Part II, p. XVII) add that Theon's tables (I, 148–155) also count the right ascensions of the signs from the beginning of Capricorn, which explains their heading \Gr{ὀρϑὴ σφαῖρα μεσουράνησις πανταχῇ}, so that al-Battānī had a Greek model before his eyes; that such tables survive in several Arabic manuscripts (Ahlwardt, \emph{Verzeichniss}, vol. V, nos. 5710, 5758, 5771, 5772, 5798, 5808), some later writers calling them \emph{maṭāliʿ al-zawāl}, «the ascensions of the culmination», or \emph{maṭāliʿ al-qubba}, «the ascensions of the Dome [of the earth]»; and they refer to Barhebraeus, \emph{Astron.}, p. 170 of the text, 150 of the translation. The Addenda are translated with Part II's front matter.}

\Nal{LXXIII}169, 3rd line from the foot (not counting the notes), for \emph{extensione} read \emph{extensionis}.

171, n. 3: See moreover J. Canal, \emph{Tiaret, monographie ancienne et moderne} (Bulletin trimestral de géographie et d'archéologie d'Oran, vol. XX, 1900, pp. 1–44).

175, 13, the numbers 10 and 9 are to be exchanged.

175, n. 9, for \AR{ولسلول} read \AR{والسلول}.

181, 1–4: The theorem of the proportionality of the sines of the angles to the opposite sides in a plane triangle is already mentioned, as a thing known to all, by al-Bīrūnī, \emph{Chron.}, p. 184 of the text, 166 of the translation.

191, 16, for \emph{ortographicam} read \emph{orthographicam}.

194, 26, the bar has dropped out in the fraction $\frac{\cos L}{\cos\delta}$.

194, in the last formula but one, for «$\sin\omega$» read «$\sin\varepsilon$».

198, 16–22, and n. 1: That letter is not from Regiomontanus to Bianchini, as Delambre asserts, but from Bianchini to Regiomontanus; it has now been better edited by M. Curtze, \emph{Urkunden zur Geschichte der Mathematik im Mittelalter und der Renaissance}, Leipzig 1902, vol. I, pp. 240–41: «I have seen that some authors give a teaching for finding the declination of stars that have latitude. Their teaching is to take the latitude of the star and the declination of the degree of the ecliptic in which the star appears to be, and, if both are on the same side, namely the northern or the southern, to add them together, but if one is southern and the other northern, to subtract the smaller from the greater; and what results after the addition or the subtraction they call the distance of the star from the equinoctial, of which they say the sine must be taken. Now at first sight this teaching seems false, because the arc of the latitude and the arc of the declination each proceed from their own pole, and they are two different arcs cutting each other at the center of the star, nor can the sine [\emph{solam sinus}, sic] or the chord alone be taken from them. They also say that this sine must be multiplied by the sine or the chord of the remainder of the greatest declination, and the product divided by the sine of the remainder of the known complement of the declination of the ecliptic; and in this way, they say, the true declination of the star with its latitude is found. Certainly I do not know how to draw this demonstration, nor do I find that Albategni demonstrated it; but in telling the rule he concludes it without more ado. I wonder also at John the Englishman\PrNote{1}{LXXIII}{Curtze points out that he is John Ashenton, alive in the year 1348. The name is missing in Steinschneider's dissertations on al-Zarqālī.}, a most skilled and learned man, who in his commentary on the Toledan Tables constructed by Arzachel asserts this without demonstration».

199, 12, add: \emph{ut cap. XXXIX, p. 78–79} (as in ch. XXXIX, pp. 78–79).

202: $\frac{\cos\beta}{2R}$ occurs three times in the formulas; it is to be corrected to $\frac{\cos\beta}{R}$.

204, n. \emph{a}: That Plato wrote the fraction of a day $\tfrac{1}{130}$, not $\tfrac{1}{131}$ as the editions have, is clear from the agreement of the Vatican, Paris and Venice codices (I did not consult others on this point) and of the book entitled \emph{Almagesti parvum} (on which see the preface, pp. XXVI–XXVII). This book asserts on f. 10r: «Egiptiorum antiquissimi ex babilonia sicut per suas considerationes deprehenderunt ipsum [anni tempus] ex .CCCLXV. diebus et quarta diei et una parte ex .CXXX. diei partibus constare dixerunt» (the most ancient of the Egyptians, from Babylon, as they found by their observations, said that it [the length of the year] consists of 365 days and a quarter of a day and one part of 130 parts of a day). In his Arabic copy Plato seems to have found \AR{قل}, 130, in place of \AR{قك}, 120.

205, n. 1, for \emph{al-Mumtiʿ} and \emph{al-muqniʿ} read \emph{al-Mumtaʿ} and \emph{al-Maqnaʿ}.

\Nal{LXXIV}215: On the authority of Snellius, Montucla relates (\emph{Hist. des mathématiques}, nouvelle édition, Paris, year VII–X, vol. I, p. 366) that al-Zarqālī, who flourished about the years 1070–80, in order to avoid the uncertain observation of the solstices, used in computing the longitude of the solar apogee observations of the sun at both equinoxes and at any third point of the ecliptic, or even at any three points whatever. This, then, is the method of which al-Bīrūnī treats, loc. cit. From which of al-Zarqālī's works (of which only the book \emph{de saphaea}, in the Spanish version, has been printed) Snellius learned such things I do not know.

216: In the first half of the second century AD, Theon of Smyrna (by no means to be confused with Theon of Alexandria) puts the sidereal year, which he does not distinguish from the tropical, at $365\tfrac{1}{4}$ days, and the anomalistic year, in which the sun returns to the apogee, at $365\tfrac{1}{2}$. Denying, then, the motion of precession, he plainly thinks that the solar apogee runs through the whole zodiac in 1461 years, that is, that it moves $27'\,6\tfrac{1}{2}''$ a year\footnote{The whole zodiac in 1461 years is 360°/1461 = 14′ 47″ a year, which is also the sun's motion in the quarter of a day by which Theon's anomalistic year exceeds his sidereal year; at 27′ 6½″ a year the apogee would go round in about 797 years.}! Where he took these absurdities from we do not know; an error in the Greek text cannot be supposed, for, as Martin observes, p. 110, the author himself adds that the sun returns to the same point of height, that is, to the same distance from the earth, at the same hour of the day every \emph{two years}\PrNote{1}{LXXIV}{Theonis Smyrnaei \emph{Liber de astronomia, textum edidit, Latine vertit,..... notis illustravit Th. H. Martin}, Paris 1849, p. 261; Theonis Smyrnaei \emph{Expositio rerum mathematicarum ad legendum Platonem utilium, recensuit Ed. Hiller}, Leipzig 1878, pp. 172–73.}. Martin, loc. cit., therefore judges rightly: «But see, Theon of Smyrna had already asserted a motion of the solar apogee in the zodiac with respect to the equinoxes and the stars, and had indeed made it so much faster than it should be that it would have been better for him to ignore it or deny it than to believe such a thing».

218, n. 1, for \emph{Riccii} read \emph{Ricii}.

226, n. 2, for \emph{1835} read \emph{1836}.

237, n. 1, for \emph{al-mumaththil} read \emph{al-muʿaddil}.

242, n. 2: I had explained the origin of the name \emph{Dhū l-Qarnayn} on the authority of several very learned men, especially since Clement of Alexandria complains bitterly that Alexander had himself portrayed in the image of a god, furnished with horns. The true origin of the name is now made clear by Fr. Kampers, \emph{Alexander der Grosse und die Idee des Weltimperiums in Prophetie und Sage}, Freiburg i. Br. 1901, pp. 71–85 (= Studien und Darstellungen aus dem Gebiete der Geschichte hrsg. von H. Grauert, fasc. II–III). In the fabulous stories about Alexander that circulated among the Orientals, especially the Syrians, in the first centuries of the Christian era, Alexander is presented as the restorer of a new age and the saviour of the world, like the Messiah of the Hebrews; and so two horns were attributed to him, which in the Jewish writings are called the badge of the Messiah. Everything flows from very ancient Babylonian beliefs, which may be read, briefly set out, in the book of E. Schrader, \emph{Die Keilinschriften und das Alte Testament, 3. Auflage neu bearbeitet von} H. Zimmern \emph{und} H. Winckler, Berlin 1902, pp. 380–82; for the same reason, 25 centuries before Alexander, Naram-Sin, king of Babylonia, had been portrayed furnished with two horns.

243: On the origin of the names of several Coptic months A. Wiedemann has written very well, \emph{Zu den ägyptischen Monatsnamen}, in Orientalistische Litteratur-Zeitung, vol. VI, 1903, cols. 5–7.

246, n. \emph{a}: Cf. also Samps Puchares, quoted in the observations on the tables, vol. II, pp. 72–77.

250, on ch. XXXVII: cf. the preface, p. XLIII.

251, 9: It is false that the rule is not found in Ptolemy; for on computing the table of the latitude of the moon he says, V, 7 (ed. Halma I, 315): «in this we have used the same demonstration (\Gr{δείξει}) by which we computed before the arcs of the circle passing through the poles of the equator, intercepted between the equator and the ecliptic», that is, the declinations of the sun.

\Nal{LXXV}262, n. \emph{s}: Al-Battānī removed the discrepancies arising from the different obliquity of the ecliptic by assigning, in the tables (vol. II, pp. 95–101), to each of Theon's climes another latitude, agreeing with the new obliquity.

265, n. 2: On the messengers of the new moon among the Hebrews, who did not accept the testimony of women, slaves and wicked men, cf. Maimonides' book \emph{de novilunio}, ch. II, cols. 240–244 of the edition cited in the preface, p. XXXIV, n. 3.

266, n. 1: A very fine example of an uncertain case is in Aḥmad ibn Khālid al-Nāṣirī al-Salāwī, \emph{Al-istiqṣāʾ li-akhbār duwal al-Maghrib al-aqṣā}, Cairo 1312 H, vol. IV, p. 245. In the night between the 28th and the 29th day of the month of Ramaḍān 1292 (28–29 Oct. 1875), twelve men in the city of Rabat in the empire of Morocco say that they have seen the new moon after sunset with complete certainty. The qāḍī of the city accepts their testimony and at once writes to the sultan of Morocco, who was then staying near the city. At the beginning of the 29th day everyone stops fasting. The astronomers (\emph{falakiyyūn}) of the court, however, assert that that day can in no way be a feast; and so doubt arises among the people. In fact, after sunset on the 29th day everyone looks for the new moon in the sky in vain, though the air is very clear; so they fast again until the night of the 30th day (by our way of reckoning), when the new moon is at last seen. The fraud of those witnesses becomes clear from this, and they are thrown into prison.\footnote{Nallino's Addenda et emendanda (Part II, p. XVII) add further examples of the confusion of the Muslims in seeing the new moon and fixing the beginning of the month, in Ibn Jubayr (\emph{The travels of ibn Jubair edited by W. Wright}, Leiden 1852, pp. 163, 168–70, 172), and jesting verses of Abū Nuwās on the «day of doubt» (\AR{يوم الشك}), Cairo 1316 H, p. 114.}

272: In the same book V, 1, a little before the passage quoted, Aristotle relates: «He who shades his eyes with his hand, or looks through a tube, distinguishes the differences of the colors neither more nor less, but sees farther; so too those who sometimes look at the stars from pits and wells». The instrument of the Chinese should perhaps be compared with the armillary sphere and celestial globe of Gerbert, whose poles were pierced by a tube directed at the constellation of the Little Bear; Günther describes it, loc. cit., pp. 16–17.

I do not know whether by the word \emph{mirʾāh} Abū l-ʿAlāʾ al-Maʿarrī, the very famous poet who died in the year 449 (beginning 9 March 1057), meant \emph{tubes}, in two passages that von Kremer adduces, \emph{Culturgeschichte des Orients unter den Chalifen}, Vienna 1875–77, vol. II, p. 448. One is (= \emph{Luzūm mā lā yalzam}, Bombay 1303 H, p. 155):

\LCenter{\AR{خـذ المرآة واختبِرْ نجوماً  تُمِرُّ بمَطْعَم الأَرْي المَشُورِ}}

\LCenter{\AR{تَدُلّ على الحِمام بلا ارتيابٍ  ولكـن لا تدُلّ على النُّشُورِ}}

«take the \emph{mirʾāh}, and know well the stars that make bitter the taste of the honey gathered from the hive, [for] undoubtedly they portend death, not resurrection». In the other passage he says that the astronomer's \emph{mirʾāh}, small as it is, shows him the universe. The word mostly means \emph{mirror}; and so Kremer counts «Spiegel von polirtem Metall» (mirrors of polished metal) among the astronomical instruments of the Arabs. Hardly rightly. In these passages, it seems to me, the genuine sense of the word must be restored, namely \emph{an instrument by which things are seen}.\footnote{Nallino's Addenda et emendanda (Part II, pp. XVII–XVIII) give the other passage of Abū l-ʿAlāʾ (\emph{Luzūm}, p. 154, l. 17, ed. Bombay = vol. I, p. 390, ed. Cairo): «and the astronomer's \emph{mirʾāh}, though very small, showed him every cultivated land and every desert», and a third from his second epistle; they conclude that the \emph{mirʾāh} is undoubtedly the astrolabe, as Ḥājjī Khalīfa's account of the word \emph{aṣṭurlāb} and a poem of seven verses by Kushājim (d. 350 H) describing the astrolabe confirm. The Addenda are translated with Part II's front matter.}

281, n. \emph{b}: The passage belongs not to the \emph{Alfonsine Tables} but to the canons on them written by Santritter; cf. my preface, p. XXXVI, n. 7.

286–287: I find the same numbers as Ibn Rusta's in Thābit ibn Qurra, his contemporary, in the little book \emph{in expositione Almagesti}, which survives only in Latin and is unpublished\PrNote{1}{LXXV}{I use two Venetian codices, which I have denoted by the letters A and B in the preface, p. LXVIII. In A the little book fills f. 14v–21v of the codex, the distances and the volumes f. 20r–v; in B the little book, entitled \emph{Thebith ben chorath de hijs quae indigent expositione ante quam legatur Almagester}, is contained in f. 49vb–53rb, the distances and the volumes f. 52r–v.}. For the least distances are: of the moon 33 terrestrial radii, of Mercury 64, of Venus 167, of the sun 1079, of Mars 1260, of Jupiter 8820, of Saturn 14187; but the greatest of Saturn and the least of the fixed stars 17865 (for Ibn Rusta's 19880 and 20000). \Nal{LXXVI}The volumes: of the sun 166, of the fixed stars of the first magnitude 94, of Saturn and Jupiter «about» 79, of Mars «about» $1\tfrac{1}{2}$, of Venus «about» $\tfrac{1}{87}$, of the moon $\tfrac{1}{40}$ (A $\tfrac{1}{10}$), of Mercury $\tfrac{1}{29680}$ (A $\tfrac{1}{29683}$). Where he took all this from he does not say.

In the same codex B, f. 54vb–56va, there is also another little book: «\emph{Incipit liber Thebith de quantitatibus stellarum et planetarum et proportio terre.} Ptholomeus et alij sapientes posuerunt corpus terre communem mensuram qua metiebantur stellarum corpora, et posuerunt medietatem diametri terre communem mensuram qua stellarum a centro terre longitudines mensurabant.....» (here begins the book of Thebith on the sizes of the stars and the planets and the proportion of the earth. Ptolemy and other sages made the body of the earth the common measure by which they measured the bodies of the stars, and made half the diameter of the earth the common measure by which they measured the distances of the stars from the center of the earth.....). It sets out briefly the distances of the sun and the moon found by Ptolemy from the eclipses; after which it adds (f. 55ra and b): «Dicit ergo Geber ostensum est per hoc proportio [sic] cuiuscumque 2. diametrorum luminarium ad diametrum terre» (Geber therefore says: by this has been shown the proportion [sic] of each of the two diameters of the luminaries to the diameter of the earth). There follow the diameters of the heavenly bodies, their volumes («bodies»), and also their distances from the center of the earth in terrestrial radii and in miles (a degree of the equator being taken as $56\tfrac{2}{3}$ miles). The method of the computation does not differ from the one that Albatenius reports, but the numbers agree with al-Farghānī. — Lastly it sets out the latitudes of the seven climes of the earth on the authority of al-Farghānī («Alfragano», f. 56ra); the last words are: «Latitudo 7.$^{\text{i}}$ climatis est trium graduum et 4.$^{\text{e}}$ unius in celo, qui valent in terra 184. sed iste non est in terra, sed proximus ei maior scilicet ille 185. quia quoddam modicum remansit. Explicit tebith de quantitatibus stellarum» (the latitude of the seventh clime is three degrees and a quarter of one in the heaven, which are worth 184 on earth; but this is not on earth, but the next greater, namely 185, because a certain small amount remained. Here ends Thebith on the sizes of the stars). Because of the names of Alfraganus and above all of Geber (Jābir ibn Aflaḥ), and because of the discrepancies from the numbers of the other small work, a very strong suspicion arises that the little book is spurious. Other codices are indicated by Steinschneider, \emph{Thabit ben Korra}, in Zeitschrift für Mathematik und Physik, XVIII, 1873, p. 337.

291, 7th line from the foot (not counting the notes): Other examples of the words \emph{al-kātib} and \emph{al-mukātib} for Mercury, and \emph{al-muqātil} for Saturn, occur here and there in the Moroccan Muḥammad al-Sūsī al-Marghītī, \emph{al-Mumtaʿ fī sharḥ al-Maqnaʿ} and \emph{al-Maṭlaʿ ʿalā masāʾil al-Maqnaʿ} (both printed in the same volume, Fez 1313 H; cf. p. 205, n. 1).

291, n. 3: Relying on the Paris codex, I had attributed the little book to al-Zarqālī. But afterwards I found some excerpts from the same codex (formerly cod. Sorb. 980) in Steinschneider, \emph{Zum Speculum astronomicum}, in Zeitschr. f. Mathem. XVI, 1871, p. 390, who shows that Arçachel is corrupted from Zahel, i.e. Sahl ibn Bishr\PrNote{1}{LXXVI}{On whom Suter, \emph{Die Mathematiker}, p. 15, no. 26; Steinschneider, \emph{Die arabische Litteratur der Juden}, Frankfurt a. M. 1902, pp. 23–32.}. Some things that do not belong to this small work at all have crept into the Paris copy; I therefore think it worth while to add to Steinschneider's information\PrNote{2}{LXXVI}{Steinschneider gives the number of the Paris codex, 16208, correctly on Baldi, p. 510, but wrongly 16008 in the offprint, p. 70; whence the error has also crept into the \emph{Études sur Zarkali}, Bullett. XX, 36 (= 108 of the offprint).} some notes from an excellent codex of the Laurentian Library (Florence), marked «S. Marco 194» (f. 69r–87v). The beginning is: «Incipit \emph{liber arçachelis introductorium ad librum iudiciorum arabum.} [Omnibus] planetis erraticis qui feruntur in signis. non quod sint in eis. sed quia feruntur sub eis. hoc est in directo eorum. altior et propior circulo signorum et cursu tardior est almicatil [\emph{al-muqātil}] .i. saturnus. Deinde almustaim [\emph{al-mushtarī}] .i. iupiter. Deinde almereg [\emph{al-mirrīkh}] .i. mars. Deinde semuz [\emph{ash-shams}] .i. sol. Deinde azara [\emph{az-zuhara}] .i. venus. Deinde aiotarit [\emph{ʿuṭārid}] .i. mercurius. quem sequitur alamar [\emph{al-qamar}] .i. luna. que est terre propior et cursu omnibus velocior. — Significantur etiam per caput et caudam draconis quod arabes dicunt ieuzahar [\emph{jawzahar}].....» (here begins the book of Arçachel, an introduction to the book of the judgments of the Arabs. Of all the wandering planets, which are carried in the signs, not because they are in them but because they are carried beneath them, that is, in a line with them, the highest and nearest to the circle of the signs and the slowest in its course is almicatil, i.e. Saturn. Then almustaim, i.e. Jupiter. Then almereg, i.e. Mars. Then semuz, i.e. the sun. Then azara, i.e. Venus. Then aiotarit, i.e. Mercury, which is followed by alamar, i.e. the moon, which is nearest to the earth and the swiftest of all in its course. \Nal{LXXVII}— There are also signified, by the head and the tail of the dragon, what the Arabs call ieuzahar.....). Then come these chapters: \emph{De domibus; De gaudiis planetarum; De exaltationibus et casibus eorumdem; De distinctione signorum fixorum, mobilium et communium}\PrNote{1}{LXXVII}{This chapter is perhaps the first part of the \emph{Introductorium de principijs iudiciorum} of Zahel Ismaelita (or \emph{de interrogationibus}), printed with Ptolemy's Quadripartitum, Venice 1519, f. 111va. For this edition begins: «Scito quod signa sunt 12, ex eis 6 sunt masculina» (know that the signs are 12, of which 6 are masculine); and three Arabic codices of Sahl ibn Bishr, with various titles, also begin with these words: \emph{masāʾil al-aḥkām fī l-tanjīm} (Cairo Catal., vol. VII, p. 238, miscellan. 185, I), \emph{kitāb fī l-aḥkām fī ʿilm al-mīqāt} (ibid., vol. V, p. 268, mīqāt no. 9), \emph{kitāb al-aḥkām ʿalā l-naṣaba} (?) \emph{al-falakiyya} (Leipzig, Rifāʿiyya no. 116).}\footnote{Nallino's Addenda et emendanda (Part II, p. XVIII) add that, as its opening words show (\AR{اعلم ان البروج الاثني عشر منها ست ذكور وست اناث}, «know that of the twelve signs six are male and six female»), this little work of Sahl ibn Bishr is kept in the British Museum, without the author's name and falsely entitled \emph{nawādir al-qaḍāʾ} (\emph{Catal.}, p. 197, no. 415 III).}; \emph{De faciebus signorum} (with a table below it); \emph{De signorum complexionibus; De ascensionibus} (whose table is left empty); \emph{De planetarum aspectibus; De planetarum fortitudine; De planetarum debilitate}\PrNote{2}{LXXVII}{These last two chapters are perhaps those found in the edition, f. 113vb, with the same headings.}.

There follows: «\emph{De planetarum profectu:} Expositio quoque eorum que dicuntur de planetis qui habeant testimonium aut [?] partem seu dignitatem. Si fuerit planeta in domo sua.....» (on the profit of the planets: also an exposition of what is said of the planets that have testimony or [?] a share or dignity. If a planet is in its own house.....). This and what follows agrees with the printed edition, f. 114rb, up to the end of the chapter on the joys of the planets («.....et eorum domorum»). Then: «Explicit \emph{liber primus.} Incipit \emph{secundus} in quo distinguuntur 50 capitula. et de principalitate significationis lune ad ceteros planetas. \emph{Primum capitulum.} Scito quod significatrix .i. luna cuius circulus est omnium planetarum circulis propior terre.....» (here ends the first book. Here begins the second, in which 50 chapters are distinguished, and on the primacy of the signification of the moon over the other planets. The first chapter. Know that the significatrix, i.e. the moon, whose circle is the nearest to the earth of all the circles of the planets.....). The second book ends with the words «scito hoc totum» (know all this); it agrees entirely with the edition, f. 114rb–115va, in which this part is entitled: \emph{Incipiunt} precipua \emph{iudicia et sunt 50} (here begin the principal judgments, and they are 50).

The codex (f. 72r) goes on thus: «Explicit \emph{secundus.} Sequitur \emph{de planetarum obsidionibus.} Obsessus dicitur planeta cum fuerit .s. inter duos malos separatus ab uno eorum et vinctus alteri absque prohiectione radiorum.....» (here ends the second. There follows: on the besieging of the planets. A planet is said to be besieged when it is, namely, between two malefics, separated from one of them and joined to the other without a projection of rays.....). It is the chapter on besieged planets in the edition, f. 114ra. Then \emph{De planetarum significationibus; De expositionibus modorum; De planetarum orbibus}, etc., up to the end of f. 72v; all these chapters are in the edition, f. 112rb–113vb, though the headings of the earlier ones sometimes differ (edition: \emph{de effectu et detrimento planetarum; expositio alicbel; scientia luminum vel orbium planetarum}).

When these are finished, the codex gives on f. 73r–v the \emph{significations} of each house and the \emph{loca digniora circuli et laudabiliora} (the worthier and more praiseworthy places of the circle), which are set out in the edition, f. 111vb–112rb. Then two chapters, \emph{De 10 modis quibus luna impeditur} (on the ten ways in which the moon is impeded) and \emph{De lune alteratione ex aliorum planetarum coniunctione et separatione} (on the alteration of the moon by the conjunction and separation of the other planets), which in the edition, f. 114ra, are fused into one, entitled \emph{De vitijs lune et eius malo esse} (on the faults of the moon and its bad state). But what the codex has after this, f. 74r–v, is missing in the edition: \emph{De dierum distinctione per lune et capitis draconis sive caude coniunctionem} (on distinguishing the days by the conjunction of the moon with the head or the tail of the dragon) (it ends: «cauda vero eius mala est naturaque illius est composita ex natura saturni et martis. significat deiectionem et casum atque paupertatem», but its tail is bad, and its nature is composed of the nature of Saturn and of Mars; it signifies dejection, fall and poverty), which is followed by a small table \emph{dierum fortunatorum, laudabilium} (of the fortunate, praiseworthy days) etc., according to the aspects of the moon with the other six planets.

On f. 75r of the codex there is this: «\emph{Iudiciorum arabum liber} incipit et primum de modo questionis docet. Cum interrogatus fueris de aliqua interrogatione. incipies aspicere sicut predixi tibi» (here begins the book of the judgments of the Arabs, and first it teaches the manner of the question. When you are asked some question, you will begin to look as I have told you before). It ends on f. 87v: «quod pertinet ad eamdem domum et omnes res illius» (which belongs to the same house and all its matters). It is therefore the part of the book that fills f. 115va–125va in the edition and has the title «Sequitur \emph{de interrogationibus}» (there follows: on questions). The edition adds, to complete the book, a short chapter on the significations of the hours of the planets in questions.

From a comparison of the passages that O. Loth gave here and there in Arabic in the paper \emph{Al-Kindî als Astrolog} (Morgenländische Forschungen, Festschrift Herrn Prof. \Nal{LXXVIII}Fleischer gewidmet, Leipzig 1875, pp. 263–309), from the Leipzig codex entitled «Book of judgments» (\emph{kitāb al-aḥkām}), it is clear that the printed Latin edition agrees entirely with the Arabic text; so that it is not impossible that the beginning of the Laurentian and Paris codices, in which the word \emph{almicatil} occurs, was interpolated by men living in Spain. — It is certain that this beginning is not found in another codex (in Schum, \emph{Amplonianische Handschriften-Sammlung zu Erfurt}, p. 775, Duodez no. 18, III), also falsely entitled «Azarchelis \emph{lib. introductorius}», whose first words are «Scito quod signa sunt 12» (know that the signs are 12), as in the printed edition of Zahel.

292–293: I do not know where Gerard of Sabloneta took the information (see the passage in my preface, pp. XXXV–VI) that Albatenius said that the fixed stars move one degree in 60 years and 4 months. The error is also in Baldi, p. 440 (extr. p. 20).

293, n. 5, for \emph{p. 97} read \emph{p. 25 (or 97 of the offprint)}.

297, 18: The use of the lunar mansions in astrological prognostications is set out by Albohazen Haly, \emph{De iudiciis astrorum}, Basel 1571, part VII, ch. 101, pp. 342–46 («on elections according to the motion of the moon through the mansions»), and by al-Būnī, \emph{Shams al-maʿārif} (on the magical sciences), [Cairo] 1291 H, vol. I, pp. 16–24, who also gives (pp. 23–24) excerpts from the sayings of the ancient Arabs (\emph{asjāʿ al-ʿarab}), on the authority of a certain al-Kindī: \AR{قال بعضهم قرأت على شيخنا الكندي رحمه الله تعالى قال قرأت على ابي منصور الخوالة قال بلغني عن ابي محمد المناوي انه قال تقول العرب الخ}\footnote{The Arabic reads: «One of them said: I read with our master al-Kindī, God most high have mercy on him; he said: I read with Abū Manṣūr al-Ḥawāla; he said: it has reached me from Abū Muḥammad al-Manāwī that he said: the Arabs say, etc.».}. — Abū Maʿshar had written a special little book on elections according to the lunar mansions (\emph{al-ikhtiyārāt ʿalā manāzil al-qamar}).

297, \emph{e}: Two examples of the word \emph{mizāj} used in this sense are in Steinschneider, \emph{Zur Gesch. der Uebersetzungen aus dem Indischen}, in Zeitschr. d. deutschen morgenländ. Gesellschaft, vol. XXV, 1871, p. 400; he also mentions that \emph{mimsāk kōl kōkāb}, «the mixture of each star», that is, its position, occurs in the Hebrew writings of Abraham ibn Ezra (d. February 1167). But he wrongly compares \emph{al-mumāzajāt} (the title of a book of Abū Maʿshar according to Ibn al-Qifṭī) and \emph{al-mumāzajāt bi-l-ittiṣālāt}; for these are «the mixtures [of the planets arising] from the applications», that is, the \emph{aspects} of the planets to one another (opposition, quartile, trine, sextile), on which al-Battānī, ch. LIV, p. 129 ff. — In Lippert's edition, p. 154, perhaps on the authority of other codices, the title of that book of Abū Maʿshar is \emph{al-mizājāt}, as in al-Nadīm, p. 277, l. 17 (in Suter's translation, p. 32: «Das Buch der Temperamente», the book of the temperaments). If this reading is true, \emph{mizāj} is to be taken in the same sense as \emph{mumāzaja}, that is, as the verbal noun of the third form. — The first chapter (\emph{faṣl}) of the fifth treatise of the unpublished Introduction to the judgments (\emph{al-madkhal fī l-aḥkām}), whose author is al-Ṣūfī, is «on the mixtures of the planets and the exposition of the methods of the judgments» (\emph{fī mumāzajāt al-kawākib wa-dhikr ṭuruq al-aḥkām}).\footnote{Nallino's Addenda et emendanda (Part II, pp. XVIII–XIX) give further examples of the astrological use of \emph{mumāzaja} and \emph{mizāj}, in Abū Maʿshar, Abū Naṣr al-Qummī, al-Tahānawī, Naṣīr al-Dīn al-Ṭūsī and Ulugh Beg, and of the Greek \Gr{σύγκρασις} and \Gr{μῖξις}, Firmicus Maternus's \emph{mixtura} and the Syriac \emph{mūzāgā}; they conclude that \emph{mumāzaja}, and more rarely \emph{mizāj}, are the applications of the planets to one another or to the moon, and that \emph{mizāj} also means the temperament, or nature, of each heavenly body. The Addenda are translated with Part II's front matter.}

301, 16: The title of the book of Ptolemy mentioned by al-Bīrūnī agrees with no. 24 of the works translated from the Arabic by Gerard of Cremona, in the catalogue published by Boncompagni\PrNote{1}{LXXVIII}{\emph{Della vita e delle opere di Gherardo Cremonese}, Rome 1851, p. 5 (from vol. IV of the Atti dell'Accademia Pontificia de' Nuovi Lincei).}: «\emph{Liber introductorius ptolomei ad artem spericam}» (Ptolemy's introductory book to the art of the sphere). Al-Masʿūdī, \emph{Tanbīh}, pp. 69–70, quotes a passage from the same book of Ptolemy (\emph{al-madkhal ilā l-ṣināʿa al-kuriyya}).\footnote{Nallino's Addenda et emendanda (Part II, pp. XIX–XX) report, after Suter (Bibl. Math., 1904, pp. 84–85) and Steinschneider, that this \emph{Introductorium Ptolemaei ad artem sphaericam} is the Arabic version of the \emph{Elements of Astronomy} (\Gr{Εἰσαγωγὴ εἰς τὰ φαινόμενα}) commonly attributed to Geminus: the passage quoted by al-Bīrūnī is on p. 286 of Manitius's edition, in the Latin version that fills the gap of the Greek text at I, 9, so that in al-Bīrūnī's text \AR{وحَكَى}, «and [Ptolemy] relates», must be read for \AR{وحُكي}, «and [the Chaldaeans] are said»; the passage of al-Masʿūdī is put together from Geminus XVI, 19 and 21–24. The Addenda are translated with Part II's front matter.}

301–302: Having collated three other codices, which I listed on p. LXVIII, I can give better readings of that passage of Thābit ibn Qurra; I pass over the obvious errors of the copyists. After reporting the amounts of the obliquity of the ecliptic according to the Indians, Ptolemy and the astronomers of the caliph al-Maʾmūn, the author goes on thus: «Huic verò motui praedicto accidit ut inveniatur tardae diversitatis et velocis diversitatis; \Nal{LXXIX}et est illud quoniam quum caput Arietis fuerit super 90 gradus sui circuli parvi ab aequatore diei in duabus partibus septentrionis et meridiei, erit accessio tunc velocis motus. Et similiter invenerunt consideratores; et illud est quod.....» (to this motion mentioned before it happens that it is found to be of slow difference and of quick difference; and that is because when the head of Aries is at 90 degrees of its small circle from the equator of the day, in the two parts of the north and of the south, the access is then of quick motion. And the observers found it so too; and that is what.....). There follows what is printed on pp. 301–302. In it, p. 301, last line, A, B, F have «\emph{reperit}» for «\emph{recepit}»; p. 302, l. 1, «\emph{quoniam}» for «\emph{quatenus}»; ll. 2–3, «\emph{moverentur}» for «\emph{moventur}». What I left out at the place marked by dots is: «et excepit secundum [om. A, V] Abrachis in 300 fere annis fere diem unum in tempore anni» (and he excepted, according to [om. A, V] Abrachis, in about 300 years about one day in the length of the year). L. 6, A, B rightly have «\emph{aequatori}»; ll. 7–8, the true reading is «\emph{necessario igitur facta est}»; l. 9, A, B, F better «\emph{non procedere secundum}», and after that the true reading is «\emph{proportionem}»; l. 10 «\emph{si ergo fuerit}», and at the end of the line A, B, F rightly «\emph{tunc}» for «\emph{et}»; l. 13, A, B, F have «\emph{operatio}» and confirm the reading «\emph{perfecisset}».

305–306: Al-Būnī, I, 28, after giving the volumes of the seven planets, relates: «One of our sages said that the body (\emph{jirm}) of the sun is of 15 degrees before and as many behind, the body of the moon of 12 before and as many behind, of Mars 8 before and as many behind, of Venus 7 before and as many behind, and so also of Mercury. God most high knows these things better». Saturn and Jupiter seem to have been left out through the editor's carelessness; but al-Būnī plainly did not understand his source, which was setting out the strength of the rays in the applications.

309, n. 2: That the title of the book of Hermes is \emph{al-ʿarḍ}, «the book of latitude», is clear from al-Nadīm, \emph{al-Fihrist}, p. 267, who mentions among Hermes' books \AR{كتاب عرض مفتاح النجوم الاول}, «the first book of the latitude of the key of the stars», and \AR{كتاب طول مفتاح النجوم الثاني}, «the second book of the longitude of the key of the stars»\PrNote{1}{LXXIX}{In Suter's translation, p. 19: «Ueber die Breite, erster Schlüssel der Gestirne; Ueber die Länge, zweiter Schlüssel der Gestirne» (on latitude, the first key of the stars; on longitude, the second key of the stars). But then the words \emph{ʿarḍ} and \emph{ṭūl} would have to have the article.}. In the title of the second book in Ibn al-Qifṭī, ed. Lippert, p. 349, the word \AR{طول}, «of longitude», is left out. — In the version of the commentary of ʿAlī ibn Riḍwān on the Tetrabiblos it is \emph{liber accidentium, l. accidentis, l. de accidentibus, l. latitudinis}; Steinschneider collected the passages on Baldi, p. 473 (less well in the offprint, p. 43).\footnote{Nallino's Addenda et emendanda (Part II, p. XX) report that the book of Hermes, of which no copy had been known, survives in a codex belonging to Dr. Griffini, and give its opening and closing words; it deals with the revolutions of the years of the world and is different from the \emph{Hermetis philosophi de revolutionibus nativitatum} printed with Pseudo-Proclus' exposition of the Tetrabiblos. The Addenda are translated with Part II's front matter.}

309, n. 5, for \emph{Reiss} read \emph{Riess}.

309–310: That Valens's method in the radiations does not differ from Ptolemy's is attested by al-Zarqālī, loc. cit.: «et por esta obra obraua Uuelius el egiptiano en los echamientos de los rayos. et es la oppinion de Ptolomeo» (and by this work Uuelius the Egyptian worked in the casting of the rays, and it is Ptolemy's opinion), and by Rabiçag, loc. cit.: «et segund esto obraua en echamiento de los rayos Vellix ell egipciano. que es opinion de Ptolomeo. Et esto es lo que dixo Abumassal [Abū Maʿshar] et Abuzac Azarquiel [Abū Isḥāq al-Zarqālī]» (and according to this Vellix the Egyptian worked in the casting of the rays, which is Ptolemy's opinion; and this is what Abumassal and Abuzac Azarquiel said). But in the list of chapters of the book \emph{al-bāriʿ}, whose author is Abū Naṣr al-Qummī (about 360 H, AD 971), in Ahlwardt, \emph{Verzeichniss}, vol. V, p. 148 b, no. 5661, there are two chapters, one «on the projection of the rays according to the method of Ptolemy», the other «on the casting of the rays according to Valens».

322, at the end of n. \emph{a}: In fact, in the Spanish version (which also lacks these appendices), f. 63v, between the tables of the parallaxes of the moon in the climes and the tables of the mean motions of the planets, there occurs a \emph{Capitulo de saber quando es la planeta endereçada y quando es estacionaria y quando es retrograda} (chapter on knowing when the planet is direct, when it is stationary and when it is retrograde), probably the spurious appendix D of the Arabic codex.

326: Among the eastern Arabs the verb «to denominate» seems to be used only of fractions; so in the Algebra of ʿOmar al-Khayyāmī\PrNote{2}{LXXIX}{\emph{L'Algèbre d'}Omar Alkhayyâmî \emph{publiée, traduite et accompagnée d'extraits de manuscrits inédits par F. Woepcke}, Paris 1851.}, p. 42, l. 6 of the text: \AR{فان جزء كل عدد هو الجزء المسمى لذلك العدد كالثُّلْث من الثلاثة} (p. 69 of the translation: \Nal{LXXX}«la partie d'un nombre est la partie dénommée d'après ce nombre, comme le tiers d'après trois», the part of a number is the part named after that number, as the third after three); ibid., l. 8: \AR{وكذلك جزء المال هو الجزء المسمى لعدده} («pareillement la partie du carré est la partie dénommée d'après le nombre égal à ce carré», likewise the part of the square is the part named after the number equal to that square).

In the \emph{Liber algorismi de pratica arismetrice} of John of Seville (twelfth century) (Trattati d'aritmetica pubblicati da B. Boncompagni, Rome 1857, fasc. II), which is drawn from Arabic writings, p. 49: «Licet cuiuslibet numeri partium denominatio possit fieri infinitis modis, secundum infinitos numeros, placuit tamen Indis, denominationem suarum fractionum facere a sexaginta» (although the denomination of the parts of any number can be made in infinitely many ways, according to infinitely many numbers, the Indians nevertheless chose to make the denomination of their fractions from sixty); many other examples on pp. 55–70.

Of the word \emph{nisba}, «ratio», used in the same sense as \emph{tasmiya}, I spoke briefly on pp. 326–27. Likewise in Hebrew, in the arithmetic composed by Abraham bar Ḥiyya in the first half of the twelfth century, the chapter \emph{ḥălōq minyān ʿal minyān}, «on the division of a [greater] number by a [smaller] number», is distinguished from the chapter \emph{lĕ daʿat qeṣeb minyān mim-minyān}, «on knowing the ratio of a number to a number», that is, on dividing the smaller by the greater\PrNote{1}{LXXX}{In Steinschneider, \emph{Abraham ibn Esra}, in Abhandlungen zur Gesch. der Mathematik, vol. III, 1880, p. 108, who did not understand the sense of the word.}. In the same sense Abraham ibn Ezra (twelfth century) uses the word \emph{ʿērek}, «ratio»\PrNote{2}{LXXX}{Ibid., p. 101, n. 157, and p. 108, n. 184; wrongly rendered «Proportion» by Steinschneider.}.

\clearpage\PartOne\NalPart{nte}{Nallino’s notes to his translation}{Nallino\9040\031s notes to his translation}\setcounter{footnote}{0}\NHead{N01}{The list of chapters}{The list of chapters}

\Nal{1}p. 1, n. 1 (\emph{de chordis dimidiatis duplorum arcuum}): That is, on the sines.\footnote{Nallino's Latin translation of the canons is not repeated here: the canons are translated from the Arabic in the English \emph{Zīj}, chapter by chapter. Each of his notes to the translation is given with the page of Part I, its number on that page and, in italics, the words of his translation to which it is attached.}

p. 1, n. 2 (\emph{ac de earum usu}): Plato of Tivoli seems to have had a fuller text before his eyes; for he writes: «in cognitione quantitatum chordarum partium circuli et in positione medietatum cordarum duplicitatis arcus in tabulis, ut usu exercitentur in omnibus numerorum manerijs loco cordarum, et in his quae secuntur ad cordarum notitiam, nec non in scientia cordarum convenientium per arcus, et arcuum convenientium per cordas, cordarum quoque perfectarum per arcus et arcuum per cordas» (on knowing the sizes of the chords of the parts of the circle, and on setting the halves of the chords of the double arc in tables, so that they may be practiced in use in every kind of number in place of the chords; and on what follows for the knowledge of the chords, and also on the science of the chords that answer to the arcs and of the arcs that answer to the chords, and of the whole chords from the arcs and of the arcs from the chords).

\Nal{2}p. 2, n. 1 (\emph{azimuth}): Or: direction.

p. 2, n. 2 (\emph{cum ea apparet}): That is, on the direction of the east, which is known at once when the meridian line is known.

p. 2, n. 3 (\emph{ascensiones in regionibus}): That is, the oblique ascension.

p. 2, n. 4 (\emph{cuiuslibet generis}): For \AR{وجه} the exemplar of Plato seems to have had \AR{درجة}, which may be a good reading; for Plato translates: «et eorum quae sequuntur in cognitione ascensionum, cuiuslibet gradus in his ascensionibus, et in ascensionibus circuli directi» (and of what follows in the knowledge of the ascensions, of any degree in these ascensions, and in the ascensions of the right circle).\footnote{\emph{Wajh}, «kind»; \emph{daraja}, «degree».}

p. 2, n. 5 (\emph{De arcu semidiurno}): The codex and Plato: «diurnal».

p. 2, n. 6 (\emph{a circulo aequinoctiali}): This part of the title is not a mere repetition of the preceding one; for in Arabic the author always distinguishes the declination of a star placed outside the ecliptic (which he calls its distance from the equator) from the declination of the degrees of the ecliptic or of the sun (which he calls \emph{mayl} \AR{ميل}).

\Nal{3}p. 3, n. 1 (\emph{locis eius apogei cum eo apparentibus}): The text, like Plato, is rather ambiguous: «et de eo quod apparet cum eo ex (vel ab) locis distantiae Solis maximae ex (vel ab) gradibus signorum» (and on what appears with it from the places of the greatest distance of the sun from the degrees of the signs). The author means: what the longitude of the sun, counted from the apogee, becomes because of the unequal motion of the sun.\footnote{Nallino's Addenda (Part II, p. XX) correct the passage: read «et de longitudine apogei Solis quae simul cum hac [inaequalitate motus] eruitur» (and on the longitude of the apogee of the sun, which is found together with this [inequality of motion]); cf. vol. II, p. 358, s.v. \AR{وضع}.}

p. 3, n. 2 (\emph{De loco vero Lunae}): That is, on the true longitude of the moon.

\Nal{4}p. 4, n. 1 (\emph{de conficiendo}): For \AR{ضعة}, «placing», of the codex I suspect that \AR{صنعة}, «making», must be read; Plato: «faciendo» (making).

\setcounter{footnote}{0}\NHead{N01a}{Chapter 1}{Chapter 1}

p. 4, n. 2 (\emph{pro sigillo legatorum et prophetarum}): That is, Muḥammad; cf. the Qurʾān XXXIII, 40.\footnote{Nallino cites the Qurʾān by the verses of Flügel's edition. In the standard (Cairo) numbering the verses cited on pp. 4–5 are 33:40, 65:12, 72:28, 34:3, 9:33 and 61:9 (XLI, 9 is a misprint for LXI, 9), 7:72 and 8:7, 3:190, 25:61, 25:62, 10:5 and 55:5.}

p. 4, n. 3 (\emph{qui omnia suā scientiā amplectitur}): Qur. LXV, 12.

p. 4, n. 4 (\emph{ac numerat}): Qur. LXXII, 28.

p. 4, n. 5 (\emph{libro perspicuo}): Which the Muslims believe to be with God.

p. 4, n. 6 (\emph{contineatur}): Qur. XXXIV, 3.

\Nal{5}p. 5, n. 1 (\emph{victricem ostenderet}): Qur. IX, 33 and XLI, 9.

p. 5, n. 2 (\emph{usque ad ultimum infidelium cecīdit}): Cf. Qur. VII, 70 and VIII, 7.

p. 5, n. 3 (\emph{mutabilibus figuris}): They are the nine figures explained in ch. XLIX.

p. 5, n. 4 (\emph{pro intelligentibus signa sunt}): Qur. III, 187.

p. 5, n. 5 (\emph{qui zodiaci signa in Caelo posuit}): Qur. XXV, 62.

p. 5, n. 6 (\emph{alterna vice noctem et diem posuit}): Qur. XXV, 63.

p. 5, n. 7 (\emph{annorum numerum atque calculum cognosceretis}): Qur. X, 5.

p. 5, n. 8 (\emph{secundum rationem certam sunt}): Qur. LV, 4.

p. 5, n. 9 (\emph{ob imminutam eclipticae obliquitatem}): For it came out smaller from al-Battānī's observations than the Greeks had given it; cf. ch. IV. It must by no means be inferred from the author's words that the Arabs of that age knew of a continuous decrease of the obliquity, which could have been conjectured only from accurate observations kept up without a break through the centuries.

p. 5, n. 10 (\emph{nonnulla adiecisset}): Cf. \emph{Almag.} III, 2 (ed. Halma, vol. I, p. 160).

\setcounter{footnote}{0}\NHead{N01b}{Chapter 2}{Chapter 2}

\Nal{6}p. 6, n. 1 (\emph{quam maxime omnia virescunt vivuntque}): Similar things about the vernal point are read already in Abū Maʿshar (d. AD 885): \emph{Introductorium in Astronomiam} Albumasaris Abalachi \emph{octo continens libros partiales}\footnote{The print has \emph{libri partiales}.}, Venice 1506, book II, ch. 5. — From the beginning of the chapter up to here the same things are found, in almost the same words, in the book written in Hebrew in AD 1165 by the Spanish Jew Abraham bar Ḥiyya (\emph{Sphaera mundi auctore Rabbi} Abrahamo Hispano filio R. Haijae. \emph{Osw. Schreckenfuchsius vertit in linguam Latinam, Seb. Munsterus illustravit annotationibus.} Basel 1546, ch. II, pp. 18–19 of the translation).

\setcounter{footnote}{0}\NHead{N01c}{Chapter 3}{Chapter 3}

\NalHid{7}\NalHid{8}\Nal{9}p. 9, n. 1 (\emph{alii paulo amplius quam} $3\frac{10}{71}$): $3\frac{10}{71} < \pi < 3\frac{10}{70}$ is the value found by Archimedes.

p. 9, n. 2 ($3\frac{1}{10}$ \emph{addita quarta parte unius sextae}): That is, $3\frac{1}{10}+\frac{1}{24}=3\frac{17}{120}$, or, as Ptolemy writes in sexagesimal parts, $3^{p}\,8^{m}\,30^{s}$ (\emph{Almag.} VI, 7; ed. Halma, vol. I, p. 421). — Plato wrongly has: «triplam, decima parte unius tertiae, et quarta unius sextae eiusdem tertiae superadiectis» (triple, with a tenth part of one third and a quarter of one sixth of the same third added).

p. 9, n. 3 (\emph{chordas ad invicem proportio, et hoc}): Namely the ratio of the chord of a given arc to the chord of another.

\Nal{10}p. 10, n. 1 (\emph{quae cognosci}): That is, which can be computed by these rules.

p. 10, n. 2 (\emph{per chordas duplorum arcuum}): A rather obscure passage; Plato: «et quia quod ex quantitatibus arcuum se invicem ignotis arcubus intersectantium scire necesse est per cordas duplicitatum arcuum notas depraehenditur» (and because what must be known from the sizes of arcs that intersect one another in unknown arcs is found through the known chords of the doubles of the arcs). Following Schiaparelli, it is to be understood that all computations that involve combinations of several arcs are made through the chords of the doubled arcs.\footnote{The print marks the call of this note in the text with (1).}

\Nal{11}p. 11, n. 1 (\emph{has chordas dimidiatas}): In translating what follows I shall call, to avoid ambiguity, the half chords of the double arcs \emph{sines}, as is our usage, the half chords of the complement \emph{cosines}, and the versed chords \emph{versed sines}.

p. 11, n. 2 (\emph{quibus perraro utimur}): In chapters XXVI, L and LIV.

\setcounter{footnote}{0}\NHead{N01d}{Chapter 4}{Chapter 4}

\Nal{12}p. 12, n. 1 (\emph{ut Ptolemaeus in libro suo}): \emph{Almag.} I, 10 (ed. Halma, vol. I, p. 49), $47^\circ\,\frac{2}{3}<2\varepsilon<47^\circ\,\frac{3}{4}$; in the table I, 12 (Halma, vol. I, p. 59), $\varepsilon=23^\circ\,51'\,20''$.

p. 12, n. 2 (\emph{observavimus triquetro}): The triquetrum, or Ptolemy's rule, is described in ch. LVII; al-Battānī calls it \emph{alhidada longa} (the long alidade).

p. 12, n. 3 (\emph{cuius constructio et usus in Almagesto}): I, 11 (ed. Halma, vol. I, pp. 47–49). — Cf. ch. LVII.

p. 12, n. 4 (\emph{a circulo aequinoctiali 36 gradibus}): Better, as Delambre already noted, p. 14, 36° 1′; for \LDisp{}{$\displaystyle \frac{12^\circ\,26' + 59^\circ\,36'}{2} = \frac{72^\circ\,2'}{2} = 36^\circ\,1'.\mbox{\footnotemark{}}$}\footnotetext{The print has the last figure of 59° 36′ broken; the sum 72° 2′ requires 36′.}\noindent{}Perhaps al-Battānī left out the minute to make the use of his tables easier, and to have the same latitude as the island of Rhodes, for which several of Ptolemy's tables are made.

\Nal{13}p. 13, n. 1 (\emph{ut, de augmento sinuum loquentes, ostendimus}): Ch. III, p. 11.

p. 13, n. 2 (\emph{et similiter usque ad sextum ordinem}): In the \emph{Canon} of Theon of Alexandria (ed. Halma, vol. I, p. 54) one reads: «It is also said, as the astrologers (\Gr{ἀποτελεσματικοί}) do, that the sun is in the first or the second step (\Gr{βαϑμός}), up to the sixth inclusive; for each quadrant is divided into sixths containing 15°, and the first sixth (\Gr{ἑκτημόριον}) is called the first step, the second the second step, and the others likewise». — Al-Battānī gives a table of these steps at the end of the table of the declination of the sun (fol. 178r).\footnote{Nallino adds to this note in the Addenda (Part I, p. LXXI) that Vettius Valens gave the «steps» of the moon (on the testimony of Salmasius), and that steps of the sun, the moon and the planets occur in Julian of Laodicea.}

\setcounter{footnote}{0}\NHead{N01e}{Chapter 5}{Chapter 5}

p. 13, n. 3 (\emph{eiusque sinum}): Wrongly in the codex: «cosine».

\Nal{14}p. 14, n. 1 (\emph{de ascensionibus signorum in climatibus docebimus}): Ch. XIII.

\setcounter{footnote}{0}\NHead{N01f}{Chapter 6}{Chapter 6}

p. 14, n. 2 (\emph{rotae aquariae [cuius ope agri irrigantur]}): Cf. al-Jaghmīnī, p. 262: «Es erscheint dort [in linea aequinoctiali] die Rotation der Weltkugel wie die eines Schöpfrades, bei dem die am Rande befindlichen Schöpfgefässe in rechten Winkeln aus der Wasserfläche hervorkommen» (there [on the equator] the rotation of the celestial sphere appears like that of a water wheel, whose buckets on the rim come up out of the surface of the water at right angles). Likewise the Syriac writer Severus bar Shakko (who is also called Jacob of Bartella and died in AD 1241) compares this motion «to the motion with which a machine that raises water turns»; see Nau, \emph{Notice sur le livre des Trésors de Jacques de Bartela}, in \emph{Journal Asiatique}, ser. IX, vol. VII, 1896, p. 293. — The device is described in Lane, \emph{Manners and customs of the modern Egyptians}, London 1890 (Minerva edition), p. 301.

p. 14, n. 3 (\emph{vel rotae putei}): A picture of an Arab well is in Euting, \emph{Tagbuch einer Reise in Inner-Arabien}, Leiden 1896, p. 89.

\Nal{15}p. 15, n. 1 (\emph{id evenisse Ptolemaeus in libro suo}): \emph{Almag.} II, 6 (ed. Halma, vol. I, p. 78).

p. 15, n. 2 (\emph{inter lineam parallelam}): Namely the terrestrial parallel passing through the place of observation; that arc, then, is the geographical latitude, or the altitude of the pole.

p. 15, n. 3 (\emph{quod semel}): For he considers the equinoctial points one at a time. Plato «bis» (twice), but perhaps by his own conjecture, for the codex has \AR{مرة واحدة}.\footnote{\emph{Marra wāḥida}, «once».}

\Nal{16}p. 16, n. 1 (\emph{sphaeram eo loco ut molam}): The same comparison is in al-Farghānī at the end of chapter VII (whence, as Schiaparelli informs me, Dante Alighieri took it into the \emph{Convivium}); Ibn Rusta, p. 8; al-Masʿūdī, \emph{Tanbīh}, p. 10, and \emph{Prairies}, vol. I, p. 191; al-Jaghmīnī, p. 267.

p. 16, n. 2 (\emph{altitudo poli 69° 44′}): In the \emph{Almag.} II, 6 (ed. Halma, vol. I, p. 88) $69^\circ\frac12$, for he has a greater obliquity of the ecliptic.

p. 16, n. 3 (\emph{in linea quae ab aequatore 78° 28′}): Plato wrongly has the minutes as 38′. — In the \emph{Almag.} II, 6 (ed. Halma, vol. I, p. 89) $78^\circ\frac13$, because of the different obliquity of the ecliptic.

p. 16, n. 4 (\emph{complementum, est 11° 32′}): The minutes in Plato, wrongly, 33′.

\Nal{17}p. 17, n. 1 (\emph{veluti punctum respectu eclipticae censeri}): What is read from here to the end of the chapter has already been edited and translated into French by Reinaud: \emph{La Géographie d'Aboulféda traduite par M. Reinaud}, vol. I, Introduction générale, Paris 1848, pp. CCLXXXIII–CCXC (translation) and CDLXI–CDLXIV. — The first part is also found, in the same words, in al-Masʿūdī (\emph{Prairies}, vol. I, pp. 179–181).

p. 17, n. 2 (\emph{et Aeternae}): Here and at the end of the chapter the codex has \AR{الخاليات}, «empty, deserted», for \AR{الخالدات}; but the true reading, which I have adopted, is confirmed by Plato's «Alchalidec» and by the agreement of all the Arabic writers.

p. 17, n. 3 (\emph{duodecimam partem Terrae esse}): Here al-Masʿūdī, loc. cit., ends. — What follows, on the description of the seas, is found in the same words in Ibn Rusta, pp. 83–86; a very few fragments in Qudāma, pp. 230 and 231.

p. 17, n. 4 (\emph{in meridiem versus protendi}): Ibn Rusta and Qudāma do not have «towards the south». The same numbers are in al-Masʿūdī, \emph{Prairies}, I, 231, \emph{Tanbīh}, p. 51; cf. also al-Kharaqī.

p. 17, n. 5 (\emph{latitudinem directo cursu 100}): Plato 700; but Ibn Rusta, Qudāma, al-Masʿūdī, \emph{Prairies}, I, 231, and al-Kharaqī confirm the reading of the codex.

p. 17, n. 6 (\emph{mare al-Qulzum}): It is the Arabian Gulf of the ancients, today the Red Sea. Al-Qulzum is the Clysma of the Greeks, whose ruins exist near Suez; Ayla is the \emph{ēlath} of the Hebrews, the Aelana of the Romans, today al-ʿAqaba.

\Nal{18}p. 18, n. 1 (\emph{prope maris terminum}): By a small change of one letter Plato reads for \AR{تمامه} the name of the region of Arabia \AR{تهامة} \emph{Tihāma}, and translates: «ad extremiorem locum Indorum terrae, in quo est Thiema (!!), discurrit» (it runs to the furthest place of the land of the Indians, in which is Thiema (!!)).\footnote{\emph{Tamāmuhu}, «its end».}

p. 18, n. 2 (\emph{et Sinum Viridem}): It seems to me to be Ptolemy's \Gr{ἡ Πρασώδης ϑάλασσα}, «the Sea like a leek [in color]» (\emph{Geographia}, VII, 2, 1: \Gr{ἥτις ἀπὸ τῆς Μενουθιάδος νήσου διατείνει κατὰ παράλληλον γραμμὴν μέχρι τῶν ἀντικειμένων τῷ Μεγάλῳ Κόλπῳ}).\footnote{«which stretches from the island of Menuthias along a parallel line as far as the parts facing the Great Gulf».}

p. 18, n. 3 (\emph{mari scilicet Indorum Sinarumque, 1370}): The same number in Ibn Rusta 84 and in al-Kharaqī; Plato wrongly 1360. Ptolemy (\emph{Geogr.} VII, 4, 11) 1378.

p. 18, n. 4 (\emph{e quibus rubini atque sapphiri}): Cf. Ptolemy, \emph{Geogr.} VII, 4, 1: \Gr{βήρυλλος, ὑάκινϑος} (beryl, jacinth).

p. 18, n. 5 (\emph{Circa eam 59}): So the codex, in words, not in letters; and so also Plato. But Jacob of Edessa, Ibn Rusta and al-Kharaqī write, better, 19, which is the number of the islands mentioned by Ptolemy, \emph{Geogr.} VII, 4, 11–13. Undoubtedly the archetype had \AR{يط} 19, which al-Battānī read as \AR{نط} 59.

p. 18, n. 6 (\emph{a terra Aethiopum}): The land of the Ethiopians (\emph{al-Ḥabash}) is the whole southern part of Africa.

p. 18, n. 7 (\emph{Septa}): The name, corrupted in many ways among the Arabs, was first restored by de Goeje, on Qudāma, p. 231.

p. 18, n. 8 (\emph{versus terram Narbonensem exire; longitudinem 200}): Plato 500; but Ibn Rusta 85, Qudāma 231 and al-Kharaqī confirm the reading of the codex.

p. 18, n. 9 (\emph{Toto hoc Romanorum mari esse 162}): So also Ibn Rusta and al-Kharaqī; Qudāma has 172; Plato 262.

p. 18, n. 10 (\emph{Cyprum 350}): Ibn Rusta, p. 85, has 300.

p. 18, n. 11 (\emph{Ponticum mare a Lādhiqah}): It is a city or region of the Caucasus; the name is written \emph{Lādhiqa} \AR{لاذقة}, as in Ibn Khurradādhbih, p. 123 (Bāb Lādhiqa); al-Balādhurī, \emph{Liber expugnationum regionum}, ed. de Goeje, p. 195 (Bāb Lādhiqa); al-Masʿūdī, \emph{Prairies}, I, 260; or \emph{Lāziqa} \AR{لازقة}, as in Ibn Rusta, p. 85; Qudāma, p. 231; al-Masʿūdī, \emph{Tanbīh}, pp. 66 and 157; Yāqūt I, 222 and 439. In al-Kharaqī it is corrupted to \AR{لادقيه}.

p. 18, n. 12 (\emph{ad Constantinopolim magnam pervenire, longitudinem 1060}): The true reading seems to be 1300, as Jacob of Edessa has; Ibn Rusta, p. 85; al-Masʿūdī, \emph{Tanbīh}, p. 66; al-Idrīsī, \emph{L'Italia descritta nel libro di Re Ruggero, testo arabo con versione e note di M. Amari e C. Schiaparelli}, Rome 1883, p. 13 of the translation; and al-Kharaqī. — Al-Masʿūdī, \emph{Prairies}, I, 260, has 1100.

\Nal{19}p. 19, n. 1 (\emph{sive mare [Caucasicae] Portae}): It is the Caspian Sea.

p. 19, n. 2 (\emph{longitudinem ab occasu ad ortum 800}): So also al-Masʿūdī, \emph{Prairies}, I, 263, \emph{Tanbīh}, p. 60; al-Kharaqī; but Ibn Rusta, p. 86, better 1800, as Jacob of Edessa.

p. 19, n. 3 (\emph{quae temporibus actis habitarentur}): Here Ibn Rusta ends.

p. 19, n. 4 (\emph{quarum prima a mare Viridi}): Here it undoubtedly denotes the Atlantic Ocean, as not seldom among the Arabs.

p. 19, n. 5 (\emph{e Ponto exiens in mare Magnum}): Reinaud, p. CCLXXXVIII, notes that Orosius designates the Mediterranean by the name of the Great Sea.

p. 19, n. 6 (\emph{cuius termini Tanais, amnis}): It is the river-like gulf near Constantinople, of which [he spoke] a little above.

p. 19, n. 7 (\emph{sinus}): The one that stretches towards Tyre and Sidon; cf. p. 18.

p. 19, n. 8 (\emph{Unius gradus portio est 65}): Plato, undoubtedly wrongly, 85; but perhaps 65 in the codex itself is an error for 75; cf. the note (\emph{a}) on this chapter. The word sixty, \AR{ستين}, can be confused with seventy, \AR{سبعين}, in Arabic writing without points.

p. 19, n. 9 (\emph{id quod in Libro figurae Terrae}): See what I have noted on the geographical tables in the second part.

\Nal{20}p. 20, n. 1 (\emph{quam in noto libro Figurae Terrae}): Plato, perhaps better, has: «in libro Figurae Terrae, qui vocatur Geographia» (in the book of the Figure of the Earth, which is called Geography).

p. 20, n. 2 (\emph{separatim notavimus, ut iam Ptolemaeus}): Where he did so I do not know. In the \emph{Almag.} II, 12 (ed. Halma, vol. I, p. 148) he says that he has left out the geographical tables, since he intended to publish them in a separate book. In the \emph{Geographia} I do not find the longitudes and latitudes of the middle places of the regions (\Gr{ἐπαρχίαι}).

\setcounter{footnote}{0}\NHead{N02}{Chapter 7}{Chapter 7}

p. 20, n. 3 (\emph{Deinde sinum arcus semidiurni}): The codex and Plato: «diurnal».

\setcounter{footnote}{0}\NHead{N02a}{Chapter 8}{Chapter 8}

\Nal{21}p. 21, n. 1 (\emph{longissimus quantitate data diem medium superat}): Plato adds this: «Si autem haec per aliquam stellarum fixarum circa polum positarum, et ipsae sunt, quae in ipsa regione nunquam occultantur, inspicere volueris, ipsius altitudines cum altius et inferius fuerit, quod contingit cum per circulum medii caeli semel supra polum et semel subtus polum transierit accipe, scilicet altitudines, aut eas in unum collige, et collecti dimidium accipe, quodque fuerit, erit altitudo poli in regione illa» (but if you wish to examine this by one of the fixed stars placed about the pole, which are those that never set in that region, take its altitudes when it is highest and when lowest, which happens when it passes the circle of the midheaven once above the pole and once below the pole — take, that is, the altitudes — or gather them into one and take half of the sum, and what it comes to will be the altitude of the pole in that region). — But this does not fit the title of the chapter at all, and has already been explained in chapter VI (p. 15).

\setcounter{footnote}{0}\NHead{N02b}{Chapter 10}{Chapter 10}

\Nal{22}p. 22, n. 1 (\emph{productum, iuxta ea quae statuimus}): Gnomon $=12^p$, R $=60^p$.

p. 22, n. 2 (\emph{ex altitudine umbram extensam per tabulas}): The tables are on fol. 179r.

\setcounter{footnote}{0}\NHead{N02c}{Chapter 11}{Chapter 11}

\Nal{23}p. 23, n. 1 (\emph{Arietis et Librae, versus Caeli plagam]}): The words in brackets I have supplied from Plato's version.

\setcounter{footnote}{0}\NHead{N02d}{Chapter 12}{Chapter 12}

\NalHid{24}\Nal{25}p. 25, n. 1 (\emph{ortu vel occasu aequinoctii declinationem habet}): It is the altitude found on the vertical circle that passes through the point of the horizon from which the beginning of Aries rises. Al-Battānī uses it for constructing the sundial; see ch. LVI. — Others call it the altitude that has no azimuth.

p. 25, n. 2 (\emph{boreale est, ut supra diximus}): Cf. ch. VII, p. 20.

p. 25, n. 3 (\emph{erit altitudo cuius azimuth declinatione caret}): The geometrical demonstration is found a little below.

p. 25, n. 4 (\emph{videbimus in septentriones versus 30° 0′}): Plato, as I have adopted; the codex 30° 3′. Cf. the end of the chapter.

\Nal{26}p. 26, n. 1 (\emph{atque ut CM ad CF}): What follows, up to «EM to GF», is lacking in Plato.

p. 26, n. 2 (\emph{ratio CM ad CF}): The codex: «GC to CM».

p. 26, n. 3 (\emph{multiplica; exibunt} $1755^p\,30'$): The parts in the codex 1750.

p. 26, n. 4 (\emph{quae est cosinus altitudinis,} $13^p\,17'$ \emph{complectitur}): Plato adds: «eo quod est chorda arcus FA» (because it is the chord of the arc FA).

p. 26, n. 5 (\emph{exibunt} $40^p\,33'$): \LDisp{}{$\displaystyle \text{EM}=\frac{30^p\times 58^p\,31'}{43^p\,17'}=\frac{1755^p\,30'}{43^p\,17'}=\frac{105330'}{2597'}=40^p\,33'\,29''.\mbox{\footnotemark{}}$}\footnotetext{The quotient is 40\textsuperscript{\itshape p} 33′ 30″.}

\setcounter{footnote}{0}\NHead{N02e}{Chapter 13}{Chapter 13}

\Nal{27}p. 27, n. 1 (\emph{ad initium Librae; aut de 180°}): The codex 360°.

p. 27, n. 2 (\emph{ascensiones ab Arietis initio ad 29°}): Plato 59.

\Nal{28}p. 28, n. 1 (\emph{ascensionibus cum intervallo dimidiae horae descriptis}): The tables are on fol. 181v ff.

p. 28, n. 2 (\emph{si ascensionibus rectis usus es}): The author puts the beginning of the right ascensions at the first point of Capricorn; cf. ch. V, p. 14.

p. 28, n. 3 (\emph{arcuatio et conversio ad gradus aequalitatis}): If a circle of declination cuts the ecliptic and the equator, the degrees of the ecliptic from the equinox to that circle are called the \emph{degrees of equality} with respect to the arc of the equator between the beginning of Aries and the circle of declination, that is, with respect to the right ascension. See al-Jaghmīnī, p. 238; Aboul Hhassan, ch. XXXII, p. 218. In the Alfonsine Tables they are called \emph{gradus aequales} (equal degrees).

\Nal{29}p. 29, n. 1 (\emph{tempora illius quem vis in 6}): Plato: 60.

p. 29, n. 2 (\emph{Si gradus}): By a small change of the Arabic letters Plato reads \AR{احد}, «one», for \AR{اجزا}. Both readings are good.\footnote{\emph{Ajzāʾ}, «parts» (degrees).}

\setcounter{footnote}{0}\NHead{N03}{Chapter 14}{Chapter 14}

\Nal{30}p. 30, n. 1 (\emph{quae e tabula latitudinum urbium}): See the tables on fol. 172v–175v.

p. 30, n. 2 (\emph{ita certa ut latitudo observationibus cognita}): Plato adds: «Est iterum alius modus id addiscendi per stellas scilicet fixas, quod veritati fere appropinquat, si Deus voluerit» (there is yet another way of learning it, namely by the fixed stars, which comes near to the truth, if God wills). But perhaps it is an interpolation.

\setcounter{footnote}{0}\NHead{N03a}{Chapter 16}{Chapter 16}

p. 30, n. 3 (\emph{ascendens cognosces. Si vis}): Namely, to know the seasonal hours.

\setcounter{footnote}{0}\NHead{N03b}{Chapter 18}{Chapter 18}

\Nal{31}p. 31, n. 1 (\emph{declinatione gradus in quo ipsae sunt}): That is, of the degree of the ecliptic that has the same longitude as the star.

\Nal{32}p. 32, n. 1 (\emph{eadem longitudine positi}): The text, like Plato, has: «the declination of the degree in which the star is». But undoubtedly the \emph{second declination} of the Arabs is meant, which al-Battānī always calls \emph{mayl} \AR{ميل}, «declination», like the first declination.

p. 32, n. 2 (\emph{ab eadem parte a qua est latitudo aequata}): Plato adds: «de hinc elongationem ab aequinoctiali circulo de 90 minue, et residui chordam addisce, et ipsa est chorda perfectionis elongationis stellae aequidiei circulo» (then subtract the distance from the equinoctial circle from 90, and find the chord of the remainder; it is the chord of the complement of the distance of the star from the equator), that is, $\cos\delta$.

p. 32, n. 3 (\emph{[cosinum declinationis eius eclipticae gradus quem stella occupat]}): For these words the codex and Plato have: «the semidiameter». Cf. also the note on the Arabic text.

\setcounter{footnote}{0}\NHead{N03c}{Chapter 20}{Chapter 20}

\Nal{33}p. 33, n. 1 (\emph{ea enim est semidifferentia duorum dierum}): The codex: «of the day».

\setcounter{footnote}{0}\NHead{N03d}{Chapter 21}{Chapter 21}

\Nal{34}p. 34, n. 1 (\emph{Eum per tempora horaria noctis}): Plato adds: «cum nadahir gradus solis accepta» (taken with the nadir of the degree of the sun), that is, found through the nadir of the sun (cf. ch. XIII).

\setcounter{footnote}{0}\NHead{N03e}{Chapter 24}{Chapter 24}

\Nal{35}p. 35, n. 1 (\emph{per azimuth eius ortus occasusque}): That is, through the ortive and occiduous amplitude.

\setcounter{footnote}{0}\NHead{N03f}{Chapter 25}{Chapter 25}

\Nal{36}p. 36, n. 1 (\emph{Gradum in quo stella est}): That is, the longitude of the star.

p. 36, n. 2 (\emph{et declinationem eius}): That is, of the star.

\Nal{37}p. 37, n. 1 (\emph{qui eandem longitudinem ac stella habet}): The text, like Plato, here and below always has «the cosine of the declination of the degree in which you have found the star»; for the author calls the first and the second declination alike simply \emph{mayl}.

\setcounter{footnote}{0}\NHead{N03g}{Chapter 26}{Chapter 26}

p. 37, n. 2 (\emph{productorum summa est aequalis producto diagonalium}): It is Ptolemy's well-known theorem, \emph{Almag.} I, 9 (ed. Halma, vol. I, pp. 29–30).

p. 37, n. 3 (\emph{quocumque quadrilatero [plano], in circulo inscripto}): The codex: «which falls on a sphere or on a plane surface»; Plato: «omnis vero quadrilaterae figurae sphaeralis seu superficialis, cuius duo latera» etc. (but of every four-sided figure, spherical or plane, two of whose sides ...).

p. 37, n. 4 (\emph{duo reliqua erunt opposita et}): The codex adds, not well: «because of what was said before».

\Nal{38}p. 38, n. 1 (\emph{productorum laterum parallelorum et laterum oppositorum}): It follows from Euclid's \emph{Elements} I, 5 and 4.

p. 38, n. 2 (\emph{inter se arcus GB, MC, EA}): What I have had printed in italics is entirely false; for GME is an arc of a great circle, not of a small circle parallel to the arc BCA. Nor does al-Battānī use these equalities afterwards in his computation; they must therefore be judged a most inept interpolation by the scribe of the archetype from which the Escorial codex and Plato's codex derive.

p. 38, n. 3 (\emph{eiusque sinus, idest linea MF,} $51^p\,57'\,42''$): The codex $57^p\,42'$; Plato leaves out the seconds.

p. 38, n. 4 (\emph{fere}): An inept correction and interpolation, as above. Read: «the remaining arc GF will contain $60^\circ$, and its sine, that is, the straight line GF, $51^p\,57'\,42''$». — I keep the figure of the codex; Plato uses curves instead of straight lines in the figure.

p. 38, n. 5 (\emph{eius sinus, scilicet linea FC}): False in the orthographic projection that al-Battānī uses. But the whole sentence is entirely useless.

p. 38, n. 6 (\emph{remanet ratio lineae GM ad BC}): A passage corrupted by some reader, as in chapter XII, p. 26, note \emph{b}. He had found above $\mathrm{GM:BC}=\mathrm{FG:FB}=\mathrm{FM:FC}$; whence \LDisp{}{$\displaystyle \mathrm{GM}=\frac{\mathrm{BC}\times\mathrm{FG}}{\mathrm{FB}}=\frac{\mathrm{BC}\times\mathrm{FM}}{\mathrm{FC}}.$}\noindent{}Read therefore: «if the straight line BC is diminished in the ratio of the straight line FM to FC [or of the straight line FG to FB], the straight line GM remains».

p. 38, n. 7 (\emph{Multiplica FM}): Read FG.

p. 38, n. 8 (\emph{quae, per lineam FC}): Read FB.

p. 38, n. 9 (\emph{arcus igitur GM est} $25^\circ\,39'\,{}^1\!/_2$): Plato wrongly $8''$ for ${}^1\!/_2$.

p. 38, n. 10 (\emph{totus arcus GE, eius duplum,} $51^\circ\,19'$): The codex 59′.

\Nal{39}p. 39, n. 1 (\emph{ergo quadratum AG complectitur} $4082^p\,19'$): The degrees in Plato wrongly 4085.

p. 39, n. 2 (\emph{qui est arcus chordae integrae,} $64^\circ\,19'$): Plato wrongly $54^\circ\,19'$.

p. 39, n. 3 (\emph{Si altera}): The codex has no figure; Plato has the one that I give a little below. At Schiaparelli's suggestion I draw here a figure in polar orthographic projection, whose center is F; all the arcs are of great circles.

p. 39, n. 4 (\emph{quae erit primum latus}): The figure that Plato had a little above I put here.

\setcounter{footnote}{0}\NHead{N03h}{Chapter 27}{Chapter 27}

\Nal{40}p. 40, n. 1 (\emph{et Babylonii annum ex} $365\,{}^1\!/_4+{}^1\!/_{120}$ \emph{diebus}): That is, $365^d\,6^h\,12^m$. — Plato, in the Nuremberg edition: «ex 365 diebus et quarta ultraque parte ex 131 diei partibus» (of 365 days and a quarter, and beyond that one part of 131 parts of a day), which seems to mean $365\,{}^1\!/_4+{}^1\!/_{131}$, that is, $365^d\,6^h\,10^m\,59^s{,}6$\footnote{86400/131 seconds = 10\textsuperscript{\itshape m} 59.54\textsuperscript{\itshape s}.}. For these words the Bologna edition took into the text a note, Regiomontanus's as it seems, which is read in the margin of the Nuremberg edition: «ex 365 diebus 15 minut. et 27 secun. et 30 ter. fere» (of 365 days 15 minutes and 27 seconds and 30 thirds approximately), that is, $365^d\,6^h\,11^m$.

p. 40, n. 2 (\emph{quartam diei partem veraciter continere}): For Hipparchus had found $365^d\,{}^1\!/_4-{}^1\!/_{300}$ ($365^d\,5^h\,55^m\,12^s$); \emph{Alm.} III, 2 (ed. Halma, vol. I, p. 64)\footnote{So the print; n. 5 on p. 42 cites the same value from p. 165.}.

\Nal{41}p. 41, n. 1 (\emph{ea est, qua, ut narrat}): \emph{Almag.} III, 2 (ed. Halma, vol. I, p. 161).

p. 41, n. 2 (\emph{quarta epagomenorum dies, Alexandria in urbe}): A conjecture of al-Battānī's; Ptolemy by no means says that Hipparchus observed this at Alexandria. And indeed it is now held for certain that Hipparchus made his observations only at Rhodes, which he wrongly believed to lie on the same meridian as Alexandria.\footnote{Nallino adds in the Addenda (Part I, p. LXXI) that the same error of al-Battānī's is found in some writers of his own time too, among them R. Wolf, \emph{Handbuch der Astronomie}, vol. I, p. 443, § 202 e.}

p. 41, n. 3 (\emph{Antonini regis, id est anno 463}): The codex wrongly 563.

p. 41, n. 4 (\emph{pars et quinta e 360 partibus}): $\dfrac{1+1/5}{360}=\dfrac{6/5}{360}=\dfrac{6}{1800}=\dfrac{1}{300}$.

p. 41, n. 5 (\emph{punctum solstitiale aestivum transivisset anno 108}): The codex wrongly 168.

p. 41, n. 6 (\emph{matutino XXI diei mensis Coptici Pharmouthi}): It is the observation of Meton and Euctemon (27 June 432 BC); \emph{Almag.} III, 2 (ed. Halma, vol. I, p. 162).

p. 41, n. 7 (\emph{punctum solstitii aestivi observasse anno 463}): Plato wrongly 36.

p. 41, n. 8 (\emph{noctem cuius crastinum dies XII fuit}): \emph{Almag.} loc. cit.

p. 41, n. 9 (\emph{ratio duorum integrorum dierum ad 600}): Plato wrongly 60.

\Nal{42}p. 42, n. 1 (\emph{fuit enim observatio 286}): The codex 280, Plato 186.

p. 42, n. 2 (\emph{ortum diei XIX mensis Romani Aylūl}): That is, before sunrise on 19 Sept. 882; for al-Battānī wants the years of this era to begin on the first day of September, cf. ch. XXXII. — This passage is cited by Ibn Yūnus in Caussin, \emph{Le livre de la grande table Hakémite} (Notices et extraits des mss. de la Bibl. Nation., vol. VII, Paris 1804, p. 149).

p. 42, n. 3 (\emph{ar-Raqqah} ⅔ \emph{horae aequinoctialis circiter praecedit}): In his geographical tables, which are taken from the common Arabic tradition, al-Battānī gives the city of al-Raqqa 73° 15′ of longitude, and Alexandria, following Ptolemy, 60° 30′. From these a difference of longitude of 12° 45′ would follow, not 10°.

p. 42, n. 4 (½ + ¼ \emph{diei, detractis} ⅖ \emph{horae circiter}): That is, 743 years, $178^d\,17^h\,36^m$.

p. 42, n. 5 (\emph{est igitur verum anni tempus} $365^d\,14'\,26''$): That is, $365^d\,5^h\,46^m\,24^s$. — Ptolemy, \emph{Almag.} III, 2 (Halma, vol. I, p. 165), or rather Hipparchus, had found $365^d\,14'\,48''=365^d\,5^h\,55^m\,12^s$; the astronomers of our time put $365^d\,5^h\,48^m\,47^s{,}33$\footnote{Newcomb's value of 1895, for 1900, is 365\textsuperscript{\itshape d} 5\textsuperscript{\itshape h} 48\textsuperscript{\itshape m} 45.98\textsuperscript{\itshape s}.}.

p. 42, n. 6 (\emph{in 365 diebus anni Aegyptii} $359^\circ\,45'\,46''\,25'''\,32^{\mathrm{IV}}\,2^{\mathrm{V}}\,31^{\mathrm{VI}}$): The fourths wrongly $31^{\mathrm{IV}}$ in the codex and in Plato. Ed. Halley has already corrected this, \emph{Emendationes ac notae in vetustas Albatênii observationes} (Philosophical Transactions of the Royal Society, 1693, vol. XVII, no. 204, p. 916).

p. 42, n. 7 (\emph{iuxta aeram Arabum aeramque Romanorum descripsimus}): See the tables on fol. 164v–166v and 186v–189r.

p. 42, n. 8 (\emph{esse quam tempus a Ptolemaeo memorato}): For $8^m\,48^s\times15=528^s\times15=7920''=2^\circ\,12'=2^\circ\,{}^1\!/_5$.

p. 42, n. 9 (\emph{inventum in die} $0^\circ\,0'\,0''\,3'''\,33^{\mathrm{IV}}\,43^{\mathrm{V}}\,43^{\mathrm{VI}}$): The codex wrongly $30^{\mathrm{IV}}$ and $42^{\mathrm{VI}}$; for Ptolemy III, 2 (ed. Halma, vol. I, p. 166) has $0^\circ\,59'\,8''\,17'''\,13^{\mathrm{IV}}\,12^{\mathrm{V}}\,31^{\mathrm{VI}}$.

p. 42, n. 10 (\emph{in anno Aegyptio, Deo volente,} $0^\circ\,0'\,21''\,40'''\,10^{\mathrm{IV}}\,53^{\mathrm{V}}\,56^{\mathrm{VI}}$ \emph{fere}): The fifths wrongly $55^{\mathrm{V}}$ in Plato and $50^{\mathrm{V}}$ in the codex; Ptolemy $359^\circ\,45'\,24''\,45'''\,21^{\mathrm{IV}}\,8^{\mathrm{V}}\,35^{\mathrm{VI}}$.

\setcounter{footnote}{0}\NHead{N04}{Chapter 28}{Chapter 28}

\Nal{43}p. 43, n. 1 (\emph{eius apogei loco cum illa apparet}): That is, on computing the anomaly for each degree of the mean motion of the sun from the apogee.

p. 43, n. 2 (\emph{Rationem qua Ptolemaeus in libro suo}): \emph{Almag.} III, 4 (ed. Halma, vol. I, pp. 184–185).

p. 43, n. 3 (\emph{Et ex iis quae memoravimus}): But, as Schiaparelli points out to me, he has said nothing of these matters before. Perhaps something has dropped out where it was shown that the apogee must be looked for in the part to which the longer interval of time corresponds.

p. 43, n. 4 (\emph{diebus et 14 horis} $92^\circ\,14'\,10''$ \emph{fere}): So also in the computations below, for which reason I do not dare to correct it; from the tables $92^\circ\,14'\,26''$ is deduced. But before he had said «93 days and 14 equinoctial hours, \emph{which incline a little towards a diminution}»; perhaps these 16 seconds, which seem to be missing from the author's computation, answer to this «a little less».

\Nal{44}p. 44, n. 1 (\emph{Manifestum etiam est arcum PKLR}): The codex wrongly PKL.

p. 44, n. 2 (\emph{summa igitur} $4^p\,19'\,29''$): The seconds in Plato wrongly $59''$.

p. 44, n. 3 (\emph{erit arcus EF circiter} $1^\circ\,59'$): Plato wrongly $1^\circ\,58'$; Ibn Yūnus (in Caussin, \emph{Le livre de la grande table Hakémite}, in Notices et extraits des mss. de la Bibl. Nation., vol. VII, Paris 1804, p. 155) writes: «al-Battānī computed the whole equation of the sun, and found it to be $1^\circ\,59'\,10''$». Halley, p. 917, and Delambre, \emph{Astr. moyen âge}, p. 36, who used modern trigonometric tables, also found $1^\circ\,59'\,10''$. The reading of the codex is therefore good; in the tables of the equation of the sun (fol. 191r) the greatest equation is in fact $1^\circ\,59'\,10''$.

p. 44, n. 4 (\emph{anno 1194 aerae Dhū ’l-qarnayn}): It begins, according to our author's usage, on 1 September AD 882.

\Nal{45}p. 45, n. 1 (\emph{Ostendit Ptolemaeus}): \emph{Almag.} III, 3, 4 and 5 (ed. Halma, vol. I, pp. 170–183, 183–190, 190–199); as regards the sun, however, he judges the hypothesis of the eccentric the more convenient.

p. 45, n. 2 (\emph{centrum epicycli HF}): The codex and Plato HFT; for in their figure the point T is put in the place of the intersection of the epicycle and the great circle, between A and D. But from what follows it is clear that T is the point of the great circle that indicates the direction of the apogee.

p. 45, n. 3 (\emph{quae centrum circuli parecliptici}): That is, parallel or concentric to the ecliptic. Since it has no name in our writers, I so translate the Arabic \emph{al-mumaththal bi-falak al-burūj}, «made like the ecliptic», or simply \emph{al-mumaththal}, which in Ptolemy is sometimes called \Gr{ὁ ὁμόκεντρος τῷ κόσμῳ κύκλος}, «the circle concentric with the world», or \Gr{ὁ ὁμόκεντρος τῷ διὰ μέσων τῶν ζωδίων κύκλος}, «the circle concentric with the circle through the middle of the signs» (that is, with the ecliptic). In translating the Syriac astronomy of Barhebraeus, Nau calls it \emph{intersphère de la similitude}; Golius, in his version of al-Farghānī, and Sédillot, in his version of Ulugh Beg, \emph{sphaera} or \emph{circulus homocentricus}. — It is a circle concentric with the ecliptic, in whose plane it lies; it is described on the surface of the sphere of the sun or of the planets that is also called \emph{al-mumaththal}, which is a solid body, concentric with the ecliptic and contained by two parallel surfaces, of which the outer touches the outer surface of the sphere of the eccentric circle (the deferent) at the apogee of the eccentric, the inner the inner surface of the sphere of the eccentric at the perigee. — It moves as the signs of the zodiac move because of the precession, from east to west.

p. 45, n. 4 (\emph{angulus autem MAF}): The codex HEF.

\Nal{46}p. 46, n. 1 (\emph{[cosinus] arcus FH et anguli FAH}): The codex: «which is what is lacking to the angle FAH and to the arc FH to complete a quadrant».

p. 46, n. 2 (\emph{erit linea FM} $1^p\,2'\,22''\,\frac{1}{2}$): For $22''$ Plato has $55''$. Very often in Plato's edition 5 is read for 2, an error to be put down to the Latin manuscripts or to the carelessness of the editor.

p. 46, n. 3 (\emph{et linea EM}): The codex EF.

p. 46, n. 4 (\emph{et linea EM} $61^p\,48'\,2''$): Plato leaves out the following words and has $35''$ for $2''$.

p. 46, n. 5 (\emph{linea FM} $1^p\,0'\,33''$): Plato $1^\circ\,33'$.

p. 46, n. 6 (\emph{sitque arcus QG}): The codex QM.

p. 46, n. 7 (\emph{a puncto Q apogei percurrit,} $150^\circ$): Plato wrongly 120.

p. 46, n. 8 (\emph{nam BG est semidiametrus epicycli}): The codex: of the ecliptic.

p. 46, n. 9 (\emph{etiam lineae KE et EG cognoscuntur]}): I have added this following Plato; but the addition is not necessary.

p. 46, n. 10 (\emph{sinum habebit} $51^p\,57'\,41''$): The parts in Plato $59^p$.

p. 46, n. 11 (\emph{perpendicularis KG} $1^p\,2'\,22''\,\frac{1}{2}$): The ½ is missing in the codex; Plato has $55''$ for $22''$ (cf. n. 2).

p. 46, n. 12 (\emph{et EG fere} $58^p\,12'\,34''$): Plato $58^p\,7'\,34''$.

p. 46, n. 13 (\emph{cathetus KG} $1^p\,4'\,17''$): The seconds in Plato $13''$.

p. 46, n. 14 (\emph{et arcus super eam positus} $1^\circ\,1'\,24''$): Plato $1^p\,4'\,54''$.

p. 46, n. 15 (\emph{Qua re arcus NB}): The codex IB (\AR{ى} I for \AR{ن} N); Plato GB. In the figure of the codex and of Plato the point N and the line NT are lacking; the point T, as I noted above, is wrongly placed near the place of the intersection of the epicycle HF and the ecliptic.

p. 46, n. 16 (\emph{quem cognoscere volebamus,} $31^\circ\,1'\,24''$): The minutes in the codex $4'$; Plato $1^\circ\,4'\,54''$.

\Nal{47}p. 47, n. 1 (\emph{linea EL} $1^p\,2'\,22''\,\frac{1}{2}$): The seconds in Plato $55''$.

p. 47, n. 2 (\emph{EL est} $1^p\,33'$): The codex: «of one part and thirty-three seconds».

p. 47, n. 3 (\emph{arcumque FD}): The codex AD. Afterwards Plato 120.

p. 47, n. 4 (\emph{angulus DHG}): The codex HDG.

p. 47, n. 5 (\emph{latus HS et angulus HES}): The codex HS.

p. 47, n. 6 (\emph{cathetus ES erit} $1^p\,2'\,22''\,\frac{1}{2}$): The seconds in Plato $55''$.

p. 47, n. 7 (\emph{trianguli rectanguli ESD erit circiter} $58^p\,12'\,32''$): Plato $58^p\,15'\,34''$. Cf. note \emph{e} on this chapter.

p. 47, n. 8 (\emph{qui est quantitas anomaliae,} $1^\circ\,1'\,24''$): The codex $1^\circ\,4'\,24''$; Plato $1^\circ\,4'\,54''$.

p. 47, n. 9 (\emph{arcus igitur KC eclipticae,} $31^\circ\,1'\,24''$): The codex $1^\circ\,1'\,24''$; Plato $31^\circ\,4'\,54''$.

\Nal{48}p. 48, n. 1 (\emph{Semidiametrus epicycli Solis est} $2^p\,4'\,45''$): The codex $5'$ for $4'$.

p. 48, n. 2 (\emph{semidiametrus epicycli Lunae} $5^p\,15'$): The degrees in the codex $6^\circ$.

p. 48, n. 3 (\emph{Saturni} $6^p\,29'\,50''$): The seconds in Plato $7''$.

p. 48, n. 4 (\emph{Iovis} $11^p\,30'\,0''$): The seconds in Plato $5''$.

p. 48, n. 5 (\emph{Martis} $39^p\,27'\,22''$): The codex $19^\circ\,25'\,22''$; the minutes in Plato $55'$.

p. 48, n. 6 (\emph{Veneris} $43^p\,9'\,0''$): Plato $44^\circ\,9'\,5''$.

p. 48, n. 7 (\emph{Mercurii} $22^p\,30'\,30''$): The degrees in the codex $29^\circ$.

\setcounter{footnote}{0}\NHead{N04a}{Chapter 29}{Chapter 29}

p. 48, n. 8 (\emph{a tempore meridiei aut mediae noctis}): \emph{Almag.} III, 8 (ed. Halma, vol. I, p. 208).

\Nal{49}p. 49, n. 1 (\emph{est fere} $3^\circ\,\frac{1}{4}+\frac{1}{10}$): Plato wrongly $3^\circ\,\frac{1}{5}+\frac{1}{10}$, which would make $3^\circ\,18'$. — In the \emph{Almag.} III, 8 (ed. Halma, vol. I, p. 209) it is $3^\circ\,\frac{2}{3}$; for there the eccentricity of the solar orbit is greater than in al-Battānī.

p. 49, n. 2 (\emph{quod e culminatione signorum} $4^\circ\,\frac{1}{4}+\frac{1}{5}$): \emph{Almag.} $4^\circ\,\frac{2}{3}$; the difference comes from the different obliquity of the ecliptic.

p. 49, n. 3 (\emph{summa igitur est} $7^\circ\,48'$): \emph{Almag.} $8^\circ\,\frac{1}{3}$, that is, $\frac{1}{2}+\frac{1}{18}$ of an hour.

p. 49, n. 4 (\emph{Locus deminutionis fere a} $\frac{2}{3}$): \emph{Almag.} $\frac{1}{2}$.

p. 49, n. 5 (\emph{augmenti ab initio Scorpionis ad} $\frac{2}{3}$): \emph{Almag.} $\frac{1}{2}$.

p. 49, n. 6 (\emph{medio Lunae in initio calculi 18}): Plato 58. — Why he did this is explained in note \emph{b} on this chapter.

p. 49, n. 7 (\emph{in tabulis ascensionum rectarum}): Fol. 179r–181v.

\setcounter{footnote}{0}\NHead{N05}{Chapter 30}{Chapter 30}

\Nal{50}p. 50, n. 1 (\emph{sub ea absque ulla deviatione moveatur}): Below I call it the \emph{parecliptic}; cf. p. 45, n. 3.

p. 50, n. 2 (\emph{in partem contrariam successioni signorum} $11^\circ\,12'$ \emph{circiter}): For the motion of the apogee = twice the synodic motion − the motion in latitude + the motion of the nodes $=24^\circ\,23'-13^\circ\,14'+0^\circ\,3'=11^\circ\,12'$.

p. 50, n. 3 (\emph{in circumferentia excentrici quotidie} $24^\circ\,23'$ \emph{fere}): It is twice the synodic (or relative) motion, that is, twice the elongation.

p. 50, n. 4 (\emph{quotidie in circumferentia epicycli fere} $13^\circ\,4'$): It is the daily motion of the anomaly, which Ptolemy, IV, 3 (ed. Halma, vol. I, p. 223), found to be $13^\circ\,3'\,53''\,56'''\,29^{\mathrm{IV}}\,38^{\mathrm{V}}\,38^{\mathrm{VI}}$.

\Nal{51}p. 51, n. 1 (\emph{Circa centrum E sit circulus pareclipticus}): See above, p. 50, n. 1.

p. 51, n. 2 (\emph{Lineas EMG, F′MH}): The codex and Plato: EMH, FMG.

p. 51, n. 3 (\emph{ducamus; erit G}): The codex and Plato H.

p. 51, n. 4 (\emph{Terrae et eclipticae apparet; H}): The codex and Plato G.

p. 51, n. 5 (\emph{veri apogei qui ex puncto F′}): The codex and Plato: «from the center F, that is, from the center of the eccentric». The point F′ is lacking in them.

p. 51, n. 6 (\emph{in tertia columna tabularum aequationis Lunae}): Fol. 189v ff.; but it is the third column only if the column of the equation of the sun is not counted.

p. 51, n. 7 (\emph{in secunda columna tabularum aequationis}): Fol. 189v ff.; but it is the second column only if the column of the equation of the sun, or the column of the numbers, is not counted.

p. 51, n. 8 (\emph{et in tabulis describenda aequatione Solis}): Ch. XXVIII.

p. 51, n. 9 (\emph{inaequalitas Lunae attingere potest, est} $5^\circ\,1'$): They are Ptolemy's numbers.

p. 51, n. 10 (\emph{ad} $5^p\,\frac{1}{4}$\emph{. Id Ptolemaeus}): \emph{Almag.} IV, 5 (ed. Halma, vol. I, pp. 244–260).

\Nal{52}p. 52, n. 1 (\emph{fere} $2^\circ\,\frac{2}{3}$ \emph{attingere invenerunt}): So \emph{Almag.} V, 3 (ed. Halma, vol. I, pp. 293–296)\footnote{The print has 293–206.}.

p. 52, n. 2 (\emph{ab A quantitate [dimidii] excentrici distat}): Plato: «punctum P, quod est egressi circuli longitudinis propior» (the point P, which is the nearer distance of the eccentric circle), that is, the perigee of the eccentric. The sense agrees very well with the words of the codex.

p. 52, n. 3 (\emph{lineam EF, ambo centra coniungentem,} $10^p\,19'$): Plato $10^\circ\,18'$; the demonstration and the numbers that follow are found in the \emph{Almag.} V, 4 (ed. Halma, vol. I, pp. 296–297).

p. 52, n. 4 (\emph{eius sinus igitur} $5^p\,15'$): The minutes in the codex $25'$.

p. 52, n. 5 (\emph{ex partibus quarum AE} $60^p$ \emph{continet]}): I have added this, following Plato and Ptolemy.

p. 52, n. 6 (\emph{iuxta eius declivitatem}): That is, according to the elongation of the center of the epicycle from the place of the sun.

p. 52, n. 7 (\emph{ut arcum HG, in tertia}): If the column of the single numbers, or the column of the sun, is not counted.

p. 52, n. 8 (\emph{descriptus est in quarta et quinta}): The fifth and the sixth.

p. 52, n. 9 (\emph{quae sit eius ratio ad 60}): Following Schiaparelli, it seems it must be understood: «and as for the fourth column, it gives the proportional part, to 60, to be taken of the numbers that are entered in the fifth column».

\Nal{53}p. 53, n. 1 (\emph{Lineam ME}): See the figure on p. 51. — The demonstration is read, with the same numbers, in the \emph{Almag.} V, 7 (= ed. Halma, vol. I, pp. 313–314).

p. 53, n. 2 (\emph{et L cum F coniungamus}): FL is perpendicular to KL.

p. 53, n. 3 (\emph{in triangulo MLF latera proportionalia}): It seems it must be understood: «the ratios of the sides are known».

p. 53, n. 4 (\emph{AM, ut Ptolemaeus statuit,} $120^\circ$ \emph{ponamus}): Ptolemy laid down that not the arc AM but the angle AEM contains $120^\circ$; the arc AM subtends the angle AFM, which is greater than AEM (Schiaparelli).

p. 53, n. 5 (\emph{Quoniam rationem sinuum ad semidiametrum}): Plato adds: «et ad quadrantem circuli» (and to the quadrant of the circle).

p. 53, n. 6 (\emph{referimus, angulus EFL}): The codex and Plato, as a little below, AEM.

p. 53, n. 7 (\emph{Sinus anguli EFL}): The codex and Plato, as above, AEM.

p. 53, n. 8 (\emph{et sinus anguli FEL circiter} $51^p\,58'$): The codex $11^p\,18'$.

p. 53, n. 9 (\emph{sed si huic lineae} $10^p\,19'$ \emph{tantum}): It is the eccentricity found a little before.

p. 53, n. 10 (\emph{linea FL} $9^p\,16'$): Plato $18^p\,56'$.

p. 53, n. 11 (\emph{arcus MK super eam insistens} $6^\circ\,54'$): The degrees in the codex $5^\circ$.

p. 53, n. 12 (\emph{et si illi} $2^\circ\,\frac{2}{3}$): Of the greatest second inequality; cf. above, p. 52.

p. 53, n. 13 (\emph{in partes sexagesimas} $0^\circ\,42'\,38''$): For $42'$ Plato always 45.

p. 53, n. 14 (\emph{quae sub numero 120 in quarta}): Or rather the fifth; cf. above, p. 51, nn. 6 and 7; p. 52, nn. 7 and 8.

p. 53, n. 15 (\emph{fiunt} $2^\circ\,39'$\emph{, quae in quinta}): Or rather the sixth.

p. 53, n. 16 (\emph{columna sub numero 120}): But in the tables they are found under the number 110.

p. 53, n. 17 (\emph{apogeum verum et apogeum medium}): In the tables it is called the \emph{equation of the anomaly}.

p. 53, n. 18 (\emph{duplicatum, sit} $90^\circ\,30'$\emph{, ut Ptolemaeus}): \emph{Almag.} V, 6 (ed. Halma, vol. I, pp. 308–311).

\Nal{54}p. 54, n. 1 (\emph{eius sinus} $0^p\,31'\,25''$): Plato 30.55.

p. 54, n. 2 (\emph{arcus KD 89° 30′}): Plato always 88° 30′.

p. 54, n. 3 (\emph{eiusque sinus} $60^p$): In the tables of sines $59^p\,59'\,52''$.

p. 54, n. 4 (\emph{erit SB} $48^p\,26'$): Plato $48^p\,56'$.

p. 54, n. 5 (\emph{si SF circiter} $10^p\,19'$): Plato $10^p\,18'$.

p. 54, n. 6 (\emph{fiet SF circiter} $12^p\,32'$): Plato $12^p\,30'$.

p. 54, n. 7 (\emph{qui a parte puncti D reperitur}): These letters refer to the figure on p. 51, not on p. 53.

p. 54, n. 8 (\emph{Haec 12° 1′ in tertia}): Or rather the fourth.

p. 54, n. 9 (\emph{eaque in septima}): So also in the tables.

p. 54, n. 10 (\emph{sed cum eius quantitas}): The codex «its anomaly» (\AR{حاصته}) for «its amount» (\AR{حصته}).

p. 54, n. 11 (\emph{de diametro sphaerae caelestis prospicit}): The codex: «at the time of its opposition to the sun it becomes the center of the ecliptic, and therefore it falls on the zodiac»; Plato: «cumque per alterum nodorum sui caeli praeventionis hora Luna transgreditur, eius centrum est centrum circuli signorum, et ipsa tunc in ipso eodem signorum cingulo consistit» (and when at the hour of the opposition the moon passes through one of the nodes of its sphere, its center is the center of the circle of the signs, and it then stands in that same belt of the signs). The text, p. 83, l. 7, should be restored thus: \AR{صار مركزه مركز فلك البروج}.\footnote{«Its center has come to be the center of the ecliptic».}

\Nal{55}p. 55, n. 1 (\emph{quod fieri non potest nisi}): Plato: «nam totum lumen non amittet, nisi cum super illam sui circuli partem qui in ipsius directo fuerit, ceciderit, quod esse non potest, nisi .....» (for it will not lose all its light except when it has fallen on that part of its circle which is directly opposite it, which cannot be, except .....).

p. 55, n. 2 (\emph{sed ad infinitum procederet; eclipsis lunaris}): «Total» must be added; otherwise it is not true.

p. 55, n. 3 (\emph{planetae autem omnes}): Except, however, Mercury and Venus, which, as the author said above of Mercury, are never in opposition to the sun. «Superior» therefore seems to need adding.

p. 55, n. 4 (\emph{eorum corporum respectu Terrae magnitudines, Ptolemaeus}): \emph{Almag.} V, 14 (ed. Halma, vol. I, pp. 339–343). On them cf. Ginzel, \emph{Spezieller Kanon der Sonnen- und Mondfinsternisse}, Berlin 1899, section V.

\Nal{56}p. 56, n. 1 (\emph{quid eum ab hoc prohibuerit nescimus}): In the text (p. 84, l. 18) \AR{منعه} must be read for \AR{صنعه} of the codex, as is also clear from Plato's «prohibuit» (prevented).\footnote{\emph{Manaʿahu}, «prevented him»; \emph{ṣanaʿahu}, «made it».} — As Bailly and Delambre have already rightly observed, Ptolemy did not rely on solar eclipses because of the very great error that arose from the theory of the evection in determining the distance of the moon from the earth; the parallax and the apparent diameter of the moon were therefore found to be not a little removed from the truth.

p. 56, n. 2 (\emph{Alexandro mortuo, octava die mensis āb}): That is, 8 August AD 891. — The numbers that concern these observations of eclipses were already verified by Edm. Halley, pp. 917–918 of his dissertation entitled \emph{Emendationes ac notae in vetustas Albatênii observationes astronomicas} (Philosophical Transactions, vol. XVII, no. 204, London 1693); but he does not explain well enough how he found his corrections. It will be clear from what follows that so great a man sometimes erred in his conjectures. — As to the hour of this eclipse, Halley writes: «one seasonal hour after noon, that is (the sun setting at 6\textsuperscript{\itshape h} 45′), 1\textsuperscript{\itshape h} 7½′ p.m.»; but this is the \emph{true} time, not the \emph{mean}, which was 0\textsuperscript{\itshape h} 54\textsuperscript{\itshape m} 26\textsuperscript{\itshape s}. Cf. note \emph{g}.

p. 56, n. 3 (\emph{Luna autem, motu medio, in 17° 7′}): The codex 14° 7′, Plato 17° 50′ (that is, \AR{ن} for \AR{ز}); Halley 17° 6′.

p. 56, n. 4 (\emph{a puncto apogei veri erat 333° 13′}): The codex and Plato 332° 57′ (in the minutes \AR{نز} for \AR{يج}); Halley 333° 7′.

p. 56, n. 5 (\emph{et motus verus 176° 51′}): Plato wrongly 176° 11′.

p. 56, n. 6 (\emph{tempore medii eclipsis 176° 55′}): Plato wrongly 177° 11′.

p. 56, n. 7 (\emph{et secundum illam rationem}): The one mentioned at the end of p. 55.

p. 56, n. 8 (\emph{in urbe deprehendimus, fuit anno 1212}): Plato 1205, already corrected by Halley.

p. 56, n. 9 (\emph{aerae Dhū ’l-qarnayn, sive 1224}): Plato 1554.

p. 56, n. 10 (\emph{meridiem XXIII diei mensis kānūn posterioris}): It was therefore on 22 January 901 at $20^h\,\frac{1}{3}$ (\emph{true} time) by the astronomical usage, or on 23 January at $8^h\,\frac{1}{3}$ a.m. by the civil usage.

p. 56, n. 11 (\emph{eclipsis igitur minus quam} $3\,\frac{1}{2}$): He supposes, then, from his observations, more than $10^m$ ($=2^\circ\,\frac{1}{2}$) between Antioch and al-Raqqa. A little below, where he speaks of the other lunar eclipse, he puts a difference of about ¼ hour ($=3^\circ\,45'$).

\Nal{57}p. 57, n. 1 (\emph{veri apogei in epicyclo 126° 37′}): The codex 126° 32′, Plato 156° 55′, Halley 126° 35′.

p. 57, n. 2 (\emph{motus medius latitudinis 173° 25′}): The minutes in Plato wrongly 55′.

p. 57, n. 3 (\emph{motusque verus 169° 11′}): The codex 199° 11′, Plato 169° 41′.

p. 57, n. 4 (\emph{ut apparuit, fere} $\frac{1}{2}+\frac{1}{3}$): Plato ½.

p. 57, n. 5 (\emph{latitudinis in medio eclipsis 168° 45′}): The codex 198° 45′.

p. 57, n. 6 (\emph{Alexandro mortuo, XXIII die mensis tammūz}): That is, 23 July AD 883. Plato 53 for 23.

p. 57, n. 7 (\emph{Sol medio suo itinere 5° 21′}): The minutes in Plato 51′.

p. 57, n. 8 (\emph{itinere vero 4° 2′}): The minutes in Plato 5′, Halley 1′.

p. 57, n. 9 (\emph{medii apogei in epicyclo 113° 13′}): The codex 113° 0′, Plato 93° 0′, Halley 113° 8′.

p. 57, n. 10 (\emph{anomalia vera 114° 14′}): The codex 114° 9′, Plato 94° 10′, Halley 114° 10′.

p. 57, n. 11 (\emph{post meridiem, II die mensis āb}): That is, 2 August 901 at $15^h\,\frac{1}{3}$ (\emph{true} time) by the astronomical usage, or 3 August at $3^h\,\frac{1}{3}$ a.m. by the civil usage.

p. 57, n. 12 (\emph{horis aequinoctialibus fere post meridiem}): Cf. p. 56, n. 11.

p. 57, n. 13 (\emph{Sol medio suo itinere 16° 10′}): The codex 14° 10′.

p. 57, n. 14 (\emph{locus Lunae medius in 19° 24′}): The minutes in Plato 54′.

p. 57, n. 15 (\emph{medii apogei in epicyclo 110° 11′}): The minutes in the codex 4′, in Plato 7′, Halley 7′.

p. 57, n. 16 (\emph{a puncto vero 111° 9′}): The codex 111° 5′, Plato 91° 5′, Halley 111° 5′.

p. 57, n. 17 (\emph{motus medius latitudinis 190° 10′}): Plato 109° 10′. The minutes would be more correctly 11′.

p. 57, n. 18 (\emph{verus 185° 21′}): Plato 185° 51′. The minutes would be more correctly 22′. — Here Halley's corrections end.

\Nal{58}p. 58, n. 1 (\emph{diametrus tota Lunae in his duabus eclipsibus 0° 33′ 30″}): The seconds in Plato wrongly 20″; for $8\,\frac{3}{4}\times 0^\circ\,3'\,50''=0^\circ\,33'\,30''\,\frac{5}{12}$.\footnote{8¾ × 3′ 50″ = 33′ 32½″.}

p. 58, n. 2 (\emph{ut ratio a Ptolemaeo}): \emph{Almag.} V, 14 (ed. Halma, vol. I, p. 343).

p. 58, n. 3 (\emph{semidiametrus umbrae in transitu Lunae circiter 0° 43′ 30″ fuisset}): For \LDisp{}{$\displaystyle 2\,\tfrac{3}{5}\times\frac{0^\circ\,33'\,30''}{2}=\frac{1^\circ\,27'\,6''}{2}=0^\circ\,43'\,33''.$}

p. 58, n. 4 (\emph{iter horarium Lunae 0° 30′ 12″}): The seconds in Plato wrongly 15″.

p. 58, n. 5 (\emph{Ptolemaeus contra 0° 31′ 20″}): \emph{Almag.} loc. cit. — The codex wrongly has 33″ for 20″, but a little below rightly; Plato 50″.

p. 58, n. 6 (\emph{longinquiore Lunae transitu 0° 38′ 30″}): The seconds in Plato wrongly 20″.

p. 58, n. 7 (\emph{Lunae transitu} $2\,\frac{1}{6}$ \emph{minutis}): Plato wrongly $2\,\frac{1}{3}$; for 0° 40′ 40″ of Ptolemy − 0° 38′ 30″ of al-Battānī = 0° 2′ 10″.

p. 58, n. 8 (\emph{subtendi qui 0° 31′ 20″ complectatur}): \emph{Almag.} V, 14 (ed. Halma, vol. I, p. 343).

p. 58, n. 9 (\emph{diametrum Solis aequare diametrum Lunae posuit}): The codex «did not lay down».

p. 58, n. 10 (\emph{una hora 0° 2′ 23″ moveatur}): The seconds in Plato wrongly 22″.

p. 58, n. 11 (\emph{subtendi arcui sphaerae 0° 38′ 30″}): Plato, who leaves out what follows, wrongly: «fore chordam arcus 28 minutorum probatum est» (it has been proved to be the chord of an arc of 28 minutes).

\Nal{59}p. 59, n. 1 (\emph{proportiones in eius libro positas}): \emph{Almag.} V, 15 (ed. Halma, vol. I, pp. 343–346).

p. 59, n. 2 (\emph{proportiones et distantiae duplicatae}): Cf. the demonstration that follows.

p. 59, n. 3 (\emph{Terrae in K et M tangant}): The ends of the diameters AC, KM, EG are not the points of contact of the tangents; for these cannot be perpendicular to the diameters. In fact, however, the difference becomes insensible because of the smallness of the angles ENG, MSK. Ptolemy, \emph{Almag.} V, 15 (ed. Halma, vol. I, p. 344), therefore says more accurately that the straight lines passing through the points of contact are «equal to the diameters \emph{to the senses} (\Gr{πρὸς αἴσϑησιν})».

p. 59, n. 4 (\emph{Lunae in G et E tangentes}): Cf. n. 3.

p. 59, n. 5 (\emph{locus apogeus Lunae in eclipsibus lunaribus}): He now reports Ptolemy's computation, who thought that the moon standing at its apogee covers the sun. But al-Battānī thinks otherwise, as will be clear below.

p. 59, n. 6 (\emph{DS igitur} $60^p$ \emph{fere complecti; denique}): A most inept interpolation, although it is found in Plato too. It is false that AS or DS contains sixty parts, as is clear from what follows; the remark that the triangle ADS is right-angled is entirely superfluous.

p. 59, n. 7 (\emph{angulum GNH}): The codex GHN, Plato GNF; the following number in Plato «0,515 et 40».

p. 59, n. 8 (\emph{0° 15′ 40″, et angulum QNP}): The codex QSP; Plato leaves out this clause. In the figure I have added the line NQ, which is lacking in the diagram of the codex and of Plato.

\Nal{60}p. 60, n. 1 (\emph{triangulum rectangulum ADS circumdantis efficiunt}): A most inept interpolation, unless perhaps QNP must be read for the ADS of the codex and of Plato.

p. 60, n. 2 (\emph{sinus anguli GNH,} $0^p\,16'\,24''$): The seconds in Plato 54″.

p. 60, n. 3 (\emph{et linea PQ, sinus anguli QNP}): The codex and Plato QSP.

p. 60, n. 4 ($0^p\,42'\,35''$): The minutes in Plato 45′.

p. 60, n. 5 (\emph{e partibus quarum 60 linea PN}): The codex and Plato DS.

p. 60, n. 6 (\emph{linea HG fiet} $0^p\,17'\,33''$): The minutes in the codex 16′.

p. 60, n. 7 (\emph{autem HN aequalis sit lineae PN}): The codex PL.

p. 60, n. 8 (\emph{summa linearum PQ, HT}): The codex HN.

p. 60, n. 9 (\emph{[duplum] lineae MN efficiet}): That is, 2°.

p. 60, n. 10 (\emph{quae est unius partis, dematur, remanebit}): Here the codex and Plato add: «the line HN $0^p\,3'\,11''$ and».

p. 60, n. 11 (\emph{remanebit linea GT}): The codex DL, Plato DH.

p. 60, n. 12 (\emph{Item erit HN}): The codex and Plato HG.

p. 60, n. 13 ($0^p\,3'\,11''$\emph{, et DH}): The codex DA; for these words Plato: «cum linea DA erit unius partis» (when the line DA is of one part).

p. 60, n. 14 (\emph{si tota DN} $1^p$ \emph{ponatur}): For DN : DH = MN : GT.

p. 60, n. 15 ($18\,\frac{4}{5}$ \emph{vicibus circiter DA}): Plato DH.

p. 60, n. 16 (\emph{HG numerabit, quae est ratio DN}): The codex HT, Plato NH.

p. 60, n. 17 (\emph{ad HN}): The codex HG, Plato DN.

p. 60, n. 18 (\emph{semidiametrum MN Terrae fere 1210 vicibus}): Plato 121.

p. 60, n. 19 (\emph{et hic est cubus}): In the \emph{Almag.} \Gr{τὸ στερεὸν μέγεϑος}, «solid magnitude, volume».

p. 60, n. 20 (\emph{Cubus} $18\,\frac{4}{5}$ \emph{est} $6644\,\frac{1}{2}$): Plato $6655\,\frac{1}{2}$.

p. 60, n. 21 (\emph{EG, cubo unitatis} $39\,\frac{1}{4}$ \emph{vicibus}): The codex $49\,\frac{1}{4}$; Plato: «est una pars de 495 18 et quarta cubici unius» (is one part of 495 18 and a quarter of one cube).

p. 60, n. 22 (\emph{Terra autem} $39\,\frac{1}{4}$): Plato $49\,\frac{1}{4}$.

p. 60, n. 23 (\emph{eius pars PS} $0^p\,45'\,38''$): The parts in Plato $8^p$.

p. 60, n. 24 (\emph{complendum gradum restat,} $0^p\,14'\,22''$): The seconds in Plato 55″. — It is SN : PS = MN : PQ.

p. 60, n. 25 (\emph{erit linea SP} $203\,\frac{5}{6}$): Plato $503\,\frac{5}{6}$.

p. 60, n. 26 (\emph{cum centro Terrae coniungens, erit 268}): Plato 568.

p. 60, n. 27 (\emph{linea autem DS, centrum Solis}): The codex «of the earth».

p. 60, n. 28 (\emph{semidiametrum umbrae in longinquiore Lunae}): The codex «of the sun».

\Nal{61}p. 61, n. 1 (\emph{quae differentia est fere} $\frac{47}{150}$): Or, as the author says, $\dfrac{1}{3}-\dfrac{1}{10\times 5}$.

p. 61, n. 2 (\emph{longinquitatem geocentricam Lunae fere} $60\,\frac{29}{30}$): Or, as the author says, $60^p\,\dfrac{1}{2}+\dfrac{1}{3}+\dfrac{1}{10}+\dfrac{1}{10\times 3}$; Plato wrongly «60 duasque unius tertias, ac quintam et fere decenam» (60 and two thirds of one, and a fifth and about a tenth).

p. 61, n. 3 (\emph{Solis in apogeo proveniet fere 1146}): Plato 1156.

p. 61, n. 4 (\emph{quod cum per} $4^\circ\,\frac{1}{2}$): Plato «402 et dimidium» (402 and a half); see p. 60, l. 15.

p. 61, n. 5 (\emph{Terrae ab extrema umbra} $254\,\frac{2}{3}$): Plato $555\,\frac{2}{3}$.

p. 61, n. 6 (\emph{a Sole 1085 semidiametris Terrae distat}): He had found a little before that the sun at the apogee is covered by the moon when the moon is $60\,\frac{29}{30}$ terrestrial semidiameters distant from us; he now finds that the greatest geocentric distance of the sun contains 1146 terrestrial semidiameters; therefore the distance of the sun from the moon is then $1146-60\,\frac{29}{30}=1085\,\frac{1}{30}$.

p. 61, n. 7 (\emph{donec Sol Lunae fere diametraliter}): The codex «from the semidiameter».

\Nal{62}p. 62, n. 1 (\emph{de diametro opposita}): I have left out drawing these tangents in the figure, since they would have caused too much confusion; I have been content to mark the points of contact H, K. In the figure of the codex and of Plato the letters are entirely lacking.

p. 62, n. 2 (\emph{lineas tangentes ducamus}): These tangents too I did not wish to draw in the figure, though the points M and L are duly marked everywhere.

\Nal{63}p. 63, n. 1 (\emph{se 20 gradibus orbis lunaris distent}): The codex, less clearly: «the distance of the moon from the sun, in each of the nine discs that come after the disc of the conjunction, will be 20 degrees of the degrees of the half orbit»; cf. the end of the chapter. — Plato: «hanc autem figuram in qua decem lunares circuli ceciderint, quorum a se invicem remotio 50 partium existit, iam figuravimus» (but we have already drawn this figure, in which ten lunar circles fall, whose distance from one another is 50 parts).

p. 63, n. 2 (\emph{quod in sequentibus demonstrabimus}): Perhaps he means ch. XLIII.

p. 63, n. 3 (\emph{qui omnes eos 15 perficiunt}): That is, if we lay down that in the figure the disc of the moon covers 15° of the lunar orbit, the semicircumference, or half orbit, will be divided into 12 parts, each of which will be the size of one lunar disc; if on the other hand 12° of the orbit are given to the lunar disc, the semicircumference in the figure will hold 15 discs. By the words «distance from the sun» he means the angular distance, measured on the lunar orbit, from the direction of the sun, that is, from the line that joins the center of the earth with the center of the sun; cf. ll. 10–11.

p. 63, n. 4 (\emph{15 partes distantiae unam partem luminis}): Plato perhaps reads better \AR{الصور}, «the images», for \AR{الضو}, «the light», of the codex; he therefore translates: «unam partem ex figurarum partibus» (one part of the parts of the figures).

\setcounter{footnote}{0}\NHead{N07}{Chapter 31}{Chapter 31}

p. 63, n. 5 (\emph{centrum et amplitudinem circuli parecliptici}): Cf. p. 45, n. 3.

\Nal{64}p. 64, n. 1 (\emph{motu planetae contingenti}): It is the anomaly.

p. 64, n. 2 (\emph{est ipsa quantitas mediae aequationis planetae}): It is the equation of the center.

p. 64, n. 3 (\emph{et declivitatem}): It is the elongation of its center from the apogee of the eccentric.

p. 64, n. 4 (\emph{sexta columna tabularum aequationis planetae}): Fol. 208v–223r.

p. 64, n. 5 (\emph{epicycli, cuius centrum H, fuerit et}): The words printed in italics are entirely superfluous, and seem to be interpolated.

\Nal{65}p. 65, n. 1 (\emph{anomaliae et centri addendam esse centro}): So he calls the mean anomaly in the eccentric, as GMH is when the center of the epicycle is at H. But according to Ptolemy's doctrine it must be GE′H, as is clear from the figure of note \emph{\textbf{a}} (Schiaparelli).

p. 65, n. 2 (\emph{scilicet arcum RV}): Or rather PQ.

p. 65, n. 3 (\emph{epicyclus iuxta suam declivitatem in excentrico}): That is, the elongation from the place of the apogee on the eccentric.

p. 65, n. 4 (\emph{quantitate arcus qui super perpendicularem TH}): Plato: «katheto Q» (by the perpendicular Q). — The reading of the codex is uncertain. — He means the arc that measures the angle HET$_1$ in the figure of note \emph{\textbf{a}}; that is, the arc whose sine is the perpendicular T$_1$H. In the figure of the codex T$_1$ coincides with T, for the line of sight is tangent to the epicycle (Schiaparelli).

p. 65, n. 5 (\emph{quantitate arcus super perpendicularem LX}): Or rather LX$_1$; cf. the preceding note.

\Nal{66}p. 66, n. 1 (\emph{Anomaliam Veneris fere} $4^\circ\,\frac{1}{2}$): Plato 4°.

p. 66, n. 2 (\emph{anomaliam Mercurii fere 1°}): The codex $2^\circ\,\frac{1}{2}$, Plato $11^\circ\,\frac{1}{2}$.

p. 66, n. 3 (\emph{cum Corde Leonis [= \Gr{α} Leonis]}): Such a comparison is in Theon's tables.

p. 66, n. 4 (\emph{observationum planetarum quas locis memoratis}): That is, at the apogee, the perigee, the mean distance and other places of the eccentric; cf. a little above.

p. 66, n. 5 (\emph{Latitudines trium planetarum}): Cf. ch. XLVII.

p. 66, n. 6 (\emph{aut exemplari quo interpres usus est}): The matter is as the author now says; for the table on fol. 225r agrees entirely with the \emph{Almag.} XIII, 6 (ed. Halma, vol. II, pp. 412–413).

\setcounter{footnote}{0}\NHead{N08}{Chapter 32}{Chapter 32}

p. 66, n. 7 (\emph{excepto, qui} $29\,\frac{11}{30}$ \emph{dies habet}): The year of the Muslims contains $354\,\frac{11}{30}$ days; its basis is the synodic lunar month of $29^d\,31'\,50''$, already known to the most ancient Chaldaeans.\footnote{The print marks the call of this note in the text with (6).}

\Nal{67}p. 67, n. 1 (\emph{sunt: aylūl [= September]}): The other Arab writers, such as al-Farghānī, Ḥabash, al-Masʿūdī, al-Bīrūnī, Kūshyār al-Jīlī, Abū l-Ḥasan al-Marrākushī, Ulugh Beg, etc., make tishrīn I, or October, the first month of the Roman (that is, Byzantine) year, as was the common custom among the Syrians. Our author on the other hand begins with 1 September, following the usage of the \emph{indictions}, as was the custom in the Byzantine empire, especially at Constantinople and Antioch. Cf. Abū l-Faraj, \emph{Historia dynastiarum}, ed. Ṣālḥānī, Beirut 1890, p. 98; and Ideler, \emph{Handbuch der mathem. u. techn. Chronologie}, Berlin 1825–26, vol. I, pp. 434, 453–454; vol. II, p. 359 f.

p. 67, n. 2 (\emph{Nomina mensium Persarum sunt: farwardīn-māh}): The word \emph{māh} means «month» in Persian.

p. 67, n. 3 (\emph{cuius primus dies an-nayrūz}): An Arabic corruption of the Persian word \emph{nawrōz}, that is, «new day», the name by which the most ancient Persians denoted the day of the vernal equinox.

p. 67, n. 4 (\emph{quinque extra menses computantur; decimus}): The codex «twentieth».

p. 67, n. 5 (\emph{sed quarto quoque}): «Every fifth year», in the way of speaking of the ancient Romans; but the chronological writers, such as Censorinus, Martianus Capella and the others, already write as I have adopted.

p. 67, n. 6 (\emph{hic numerus origo vocatur. Quinque}): For the first day of the era of the Hijra was, by the astronomers' usage, a Thursday; by the civil usage, on the other hand, a Friday.

p. 67, n. 7 (\emph{de die dominica proiice}): That is, count beginning from Sunday.

\Nal{68}p. 68, n. 1 (\emph{calculo tabulae astronomicae et chronologicae supputantur}): The same rule in al-Bīrūnī, \emph{Chron.}, 196 (= 176 of the translation). — Differently Aboul Hhassan, ch. VI, pp. 85–87, and Oloug-Beg, pp. 11–12.

p. 68, n. 2 (\emph{Dhū ’l-qarnayn quartam ipsorum partem}): For if the days of this year, namely $365\,\frac{1}{4}$, are divided by 7, the remainder is $1\,\frac{1}{4}$.

p. 68, n. 3 (\emph{aylūl anni incepti in quo es}): As we saw above, the author begins the era of the Seleucids with the first day of the month aylūl (September). The beginning of this era (in 312 BC) was therefore a Saturday, not a Monday, as it must be if the year begins with tishrīn I (October).

p. 68, n. 4 (\emph{Persarum cognoscere vis, semper tres adde}): For the beginning of the era of Yazdajird was a Tuesday (16 June AD 632).

p. 68, n. 5 (\emph{excepto pro quo nihil est sumendum}): For after ābān-māh the Muslim writers put the five additional days, or epagomenae; 2 + 5 = 7, so that the following month, ādhar-māh, begins on the same weekday as ābān-māh.

p. 68, n. 6 (\emph{quarto quoque anno in chronologia praecurrunt}): In that year, then, the Copts are ahead of the Greeks by only two days.

p. 68, n. 7 (\emph{annis integris Dhū ’l-qarnayn semper 6}): For the first day of the era of Dhū l-Qarnayn was a Saturday, the first of the era of the Copts a Friday. — The codex has 7, Plato 5.

p. 68, n. 8 (\emph{ut supra diximus operans cum residuo}): With this agrees what Plato has: «quodque minus 7 remanserit a dominica die proiice» (and what remains less than 7, cast off beginning from Sunday).

\Nal{69}p. 69, n. 1 (\emph{explicavimus, 317}): These are the days of the year 933 of Dhū l-Qarnayn, or of the Seleucids, that had passed when the day of the Hijra came. For al-Battānī makes the beginning of the Roman year 1 Sept., and the day of the Hijra 15 July.

p. 69, n. 2 (\emph{provenient anni integri, quibus 932}): Plato wrongly 933; for before the year of the Hijra only 932 years of the Seleucids had been completed.

p. 69, n. 3 (\emph{de iis 287}): Plato wrongly 387. — They are the years between the era of Dhū l-Qarnayn (or of the Seleucids, which according to al-Battānī begins on 1 Sept. 312 BC) and the era of the Copts (that is, of Augustus, whose beginning according to al-Battānī is 29 Aug. 25 BC).

p. 69, n. 4 (\emph{unum diem eo usque quo}): For \AR{الى} the codex has \AR{الا}, «except that».

p. 69, n. 5 (\emph{subāṭ autem praeterito}): The codex «if subāṭ has not passed».

p. 69, n. 6 (\emph{cum iis annis 12}): Plato wrongly 15.

p. 69, n. 7 (\emph{in numero mensium ne ponas}): In Theon's tables the motions of the sun, the moon and the five planets are given for the beginning, not for the end, of the months, days and hours; under the first month, day or hour, then, there are none.

p. 69, n. 8 (\emph{De quibus 3624}): Plato wrongly 3655.

p. 69, n. 9 (\emph{exibunt anni integri a Yazdajird mortuo}): Sic! For «from King Yazdajird». An error not rare among the Arabs.

p. 69, n. 10 (\emph{de annis perfectis Dhū ’l-qarnayn 932}): Plato 935.

\Nal{70}p. 70, n. 1 (\emph{Eos per 354}): Plato 365.

p. 70, n. 2 (\emph{hanc summam et 3624}): Plato 3655.

p. 70, n. 3 (\emph{annis integris Dhū ’l-qarnayn deme 943}): Plato 953. — They are the years from the era of the Seleucids to the era of Yazdajird.

p. 70, n. 4 (\emph{Diebus illius quartae partis semper 77}): They are the days between the beginning of the era of Yazdajird (16 June) and the beginning of each year of Dhū l-Qarnayn (according to al-Battānī 1 Sept.). — As many days must be added as there are years in that quarter, because the year of the Romans contains $365\,\frac{1}{4}$ days, that of the Persians only 365.

p. 70, n. 5 (\emph{exibunt anni perfecti, quibus 943}): Plato 953.

p. 70, n. 6 (\emph{anni Aegyptii a Dhū ’l-qarnayn, 287}): Plato 387, as above.

p. 70, n. 7 (\emph{ex eo quod remanet deme 3}): They are the days by which the Copts precede the Romans in beginning the year (29 Aug.–1 Sept.). Plato 30.

p. 70, n. 8 (\emph{eam neglige. Si 12}): Plato 15.

p. 70, n. 9 (\emph{Alexandro Macedone mortuo; quibus si 424}): For the era of Philip Arrhidaeus (that is, from the death of Alexander of Macedon) began 424 Egyptian years (of 365 days) after the beginning of the era of Nabonassar. — Plato 535.

\Nal{71}p. 71, n. 1 (\emph{ab initio regni Bukhtanaṣṣar primi}): By this name the Arabs call Nabonassar.

p. 71, n. 2 (\emph{aerarum Arabicae et Romanae descripsimus}): Fol. 158r ff.

\setcounter{footnote}{0}\NHead{N08a}{Chapter 33}{Chapter 33}

p. 71, n. 3 (\emph{mediis et veris Solis in ecliptica}): That is, on the mean and the true longitude of the sun.

p. 71, n. 4 (\emph{In tabula annorum Romanorum collectorum}): Fol. 186v.

p. 71, n. 5 (\emph{in tabula annorum singulorum}): Fol. 187r.

p. 71, n. 6 (\emph{in tabula mensium Romanorum}): Fol. 187v.

p. 71, n. 7 (\emph{idemque, in tabula dierum}): Fol. 188r.

p. 71, n. 8 (\emph{in tabula motus medii Solis}): Fol. 164v.

p. 71, n. 9 (\emph{post reiectionem circulorum}): As \Gr{κύκλος} in the Almagest, so «circle» in al-Battānī means 360°. See above, l. 28 of this page.

\Nal{72}p. 72, n. 1 (\emph{columnis numerorum in tabulis aequationis Solis}): Fol. 189v ff.

p. 72, n. 2 (\emph{ādhār anni 1191 a Dhū ’l-qarnayn}): 1 March AD 880.

p. 72, n. 3 (\emph{22° 15′ Geminorum sive 82° 15′}): Plato 85° 15′. — Cf. note \emph{\textbf{c}} on ch. XXVII.

p. 72, n. 4 (\emph{66 annis Romanis unum gradum tribue}): The annual precession, then, is 54″ 33‴; cf. ch. LI.

p. 72, n. 5 (\emph{hoc modo inventa de 82° 15′}): Plato 63° 15′.

\setcounter{footnote}{0}\NHead{N09}{Chapter 34}{Chapter 34}

p. 72, n. 6 (\emph{Hic est meridies crastini diei}): For, as we saw in ch. XXIX, al-Battānī begins the day at noon, not at sunset, as the Muslims (other than the astronomers) are wont to do.

p. 72, n. 7 (\emph{aequationis nychthemerōn, in tabulis ascensionum rectarum}): Fol. 179v ff.

\Nal{73}p. 73, n. 1 (\emph{ex tabula longitudinum urbium}): Fol. 172v ff.

p. 73, n. 2 (\emph{longitudinem ar-Raqqah, quae 73° 15′}): Plato wrongly 75° 15′. Cf. also ch. XLII.

p. 73, n. 3 (\emph{tempus meridianum diei quo calculus ducitur}): Similar precepts for computing the equinoctial hours of the mean time of Alexandria are read in Theon's \emph{Canon}, ed. Halma, vol. I, pp. 37–39.

\setcounter{footnote}{0}\NHead{N09a}{Chapter 35}{Chapter 35}

p. 73, n. 4 (\emph{via quam in anteriore libri parte}): Ch. XIII and XVI.

\Nal{74}p. 74, n. 1 (\emph{temporibus ascensionum obliquarum gradus ascendentis}): These are the right ascension of the midheaven, as he said on p. 73, ll. 31–35; for he counts the right ascensions from the beginning of Capricorn (ch. V, p. 14, ll. 10–12, and note \emph{\textbf{b}} there). The precept, then, is: add twice the times of the hours (that is, the length of the seasonal hour) of the ascendant to the right ascension of the midheaven.

p. 74, n. 2 (\emph{adde temporibus duplicatis quoque gradus ascendentis}): That is, add the right ascension that answers to the beginning of the eleventh house to the same doubled times of the hours of the ascendant.

p. 74, n. 3 (\emph{per quem initium duodecimae domus}): That is, to the right ascension of the beginning of the twelfth house.

p. 74, n. 4 (\emph{quod remanet, — et etiam est}): Namely, is called.

p. 74, n. 5 (\emph{duplorum temporum residuum}): It is the length of the seasonal hour of the night.

p. 74, n. 6 (\emph{te docui gradui ascendentis aequalem esse}): Lacking in Plato. It must be understood: and which we saw to be equal to the right ascension of the ascendant.

p. 74, n. 7 (\emph{ad gradum IV [domus]}): Plato: «ad angulum Terrae» (to the angle of the earth). For among the Arabs the beginning of the fourth house is called the «peg of the earth» (\Gr{ὑπόγειον}).

p. 74, n. 8 (\emph{[initium VII nadir initii I]}): This too is lacking in Plato.

p. 74, n. 9 (\emph{Vox autem nadir}): In Arabic \emph{naẓīr}; in many Arab regions the common people pronounced, and pronounce, the letter \emph{ẓ} like \emph{ḍ}.

\setcounter{footnote}{0}\NHead{N09b}{Chapter 36}{Chapter 36}

\Nal{75}p. 75, n. 1 (\emph{verum Lunae, ut in ecliptica apparet}): That is, the true longitude.

p. 75, n. 2 (\emph{datis eo modo quem tibi ostendi}): Ch. XXXIII, pp. 71–72, where the precepts serve for computing the sun, the moon and the five planets.

p. 75, n. 3 (\emph{item horas correctas}): These are the equinoctial hours of the mean time of al-Raqqa; cf. ch. XXXIV, pp. 72–73.

p. 75, n. 4 (\emph{columnis numerorum ex tabulis aequationis Lunae}): Fol. 189v ff.

p. 75, n. 5 (\emph{quod ei respondet in tertia}): The column of the numbers, or the column of the equation of the sun, is not counted.

p. 75, n. 6 (\emph{quod, Deo volente, locus ille incidit}): These are Ptolemy's precepts, \emph{Almag.} V, 8 (ed. Halma, vol. I, pp. 318–319).

\setcounter{footnote}{0}\NHead{N09c}{Chapter 37}{Chapter 37}

p. 75, n. 7 (\emph{qui et caput al-jawzahar}): The word is corrupted from the Persian \emph{gawzahr} \AR{ڭوزهر}; it means the orbit of the moon as well as its two nodes.

p. 75, n. 8 (\emph{via qua motus medios deprehendi diximus}): Ch. XXXIII, pp. 71–72.

\setcounter{footnote}{0}\NHead{N09d}{Chapter 38}{Chapter 38}

\Nal{76}p. 76, n. 1 (\emph{numerorum e tabulis aequationis Lunae}): Fol. 189v ff.

p. 76, n. 2 (\emph{quod ei in sexta columna}): For the column of the numbers, or of the equation of the sun, is not counted. In other places, on the other hand, the two series of numbers are taken as two columns.

p. 76, n. 3 (\emph{sinum argumenti latitudinis in} $5^p\,13'$): Plato wrongly $5^p\,30'$; for in the tables $5^p\,13'\,46''$ is the sine of 5° 0′, that is, of the greatest latitude of the moon (cf. the beginning of ch. XXX, p. 50, and Ptolemy).

p. 76, n. 4 (\emph{si a 180° ad 270°}): Plato 570°.

p. 76, n. 5 (\emph{in latitudinem et in meridiem versus}): The codex: «from the south».

p. 76, n. 6 (\emph{descendet; denique si a 270°}): Plato: «a 500 et septimo» (from 500 and the seventh).

\setcounter{footnote}{0}\NHead{N09e}{Chapter 39}{Chapter 39}

\Nal{77}p. 77, n. 1 (\emph{zenith est, per Lunam et per}): One would rather have expected «up to»; but the author always writes so. Cf. p. 12, ll. 12–13, and ch. XLI, XLIII and XLIV.

p. 77, n. 2 (\emph{et gradum occidentem eclipticae in ceteris}): It seems to be understood: «in our climes».

p. 77, n. 3 (\emph{climatibus apparet}): So (\AR{يظهر}) I think must be read for \AR{يطلع}, «rises», of the codex. Plato: «erit» (will be).

p. 77, n. 4 (\emph{secundum Ptolemaeum}): \emph{Almag.} V, 17 (ed. Halma, vol. I, p. 349), neglecting the variations of the distance of the sun from the earth as very small, lays down that the geocentric distance of the sun contains 1210 terrestrial semidiameters; since the semidiameter is taken as 60 parts, $60^p$ divided by 1210 make $0^p\,2'\,58''{,}51$, which is the sine of the parallax of the sun. The parallax itself, then, is $0^p\,2'\,51''$, or about 3′; the number that Ptolemy, Theon and the Arabs use.

p. 77, n. 5 (\emph{Qua re locum apparentem Solis}): The codex: of the moon.

\Nal{78}p. 78, n. 1 (\emph{tantum per observationes Solis cogniti sint}): That is, since the parallax of the sun is neglected in determining the solstitial meridian altitudes and the obliquity of the ecliptic, it is allowed, indeed almost necessary, to neglect the solar parallax on certain other occasions too.

p. 78, n. 2 (\emph{inferiore epicycli, distantia fit} $53^p\,50'$): The codex $33^p\,50'$.

p. 78, n. 3 (\emph{vidimus a centro Terrae} $39^p\,22'$): The codex $59^p\,22'$; Plato $39^p\,55'$. — Ch. XXX, p. 52.

p. 78, n. 4 (\emph{quae, secundum illam rationem,} $38^p\,43'$): The codex $48^p\,43'$.

p. 78, n. 5 (\emph{quadraturis mensis quae ab utroque plenilunii}): That is, of the place of the opposition.

p. 78, n. 6 (\emph{partem tenet, a Terra} $43^p\,53'$): The codex $53^p\,53'$.

p. 78, n. 7 (\emph{epicycli occupat, a Terra} $33^p\,33'$): The codex $58^p\,53'$. — All these terms of the computation are as in the \emph{Almag.} V, 17 (ed. Halma, vol. I, p. 349).\footnote{The print has «Omnes in terminorum calculi».}

p. 78, n. 8 (\emph{aequationi simplici Lunae addere tempore correctionis}): That is, in order to find the true place; cf. ch. XXXVI, p. 75.

p. 78, n. 9 (\emph{summae est semidiametrus epicycli declivis}): That is, of the epicycle whose center is not at the apogee of the eccentric; cf. ch. XXX, p. 51, and passim.

p. 78, n. 10 (\emph{in se ipsam multiplica;} $2468^p\,26'$): Plato wrongly 56′ for 26′, as also below.

p. 78, n. 11 (\emph{Secundum sinum multiplica in} $10^p\,19'$): The codex $5^p\,14'$.

\Nal{79}p. 79, n. 1 (\emph{Primo modo in hoc capite descripto}): It is the rule to be used when the center of the epicycle is at the apogee of the eccentric; p. 78, ll. 15–26.

p. 79, n. 2 (\emph{repertam multiplica in} $38^p\,46'\,24''$): So, wrongly, the codex; Plato $18^p\,46'\,50''$.

p. 79, n. 3 (\emph{locum notum calculo in figura pinea}): Ch. XXX, pp. 54 and 59–61.

p. 79, n. 4 (\emph{circulo altitudinis scire vis, altitudinem Lunae}): Here the altitude of the moon is the one seen from the center of the earth, not the one found with instruments (Schiaparelli).

p. 79, n. 5 (\emph{Hanc parallaxim Ptolemaeus}): \emph{Almag.} V, 18 (ed. Halma, vol. I, pp. 358–359).

p. 79, n. 6 (\emph{Solis secundum unam tantum distantiam notavit}): \emph{Almag.} V, 17 (ed. Halma, vol. I, pp. 348–349).

p. 79, n. 7 (\emph{similiter in hoc nostro libro descriptis}): Fol. 197v–198r.

\Nal{80}p. 80, n. 1 (\emph{declinationis [Solis] et latitudinis borealis Lunae}): Cf. below, p. 81, ll. 17–18.

p. 80, n. 2 (\emph{in tabulis parallaxium Lunae in circulo altitudinis}): Fol. 197v–198r.

p. 80, n. 3 (\emph{semper adde ipsorum octavam partem}): Plato: «decimae octavae partis quantitatem» (the amount of an eighteenth part).

p. 80, n. 4 (\emph{portionum quae ei in tertia columna}): Fol. 195r; but it is the third column if the series of numbers are counted as two columns, as is also done in what follows and on p. 64. Otherwise, however, on pp. 51–54 and 75–76.

\Nal{81}p. 81, n. 1 (\emph{productum per} $60^p$): It is the semidiameter.

p. 81, n. 2 (\emph{Solis et latitudinis borealis Lunae superat}): A precept very near to the truth (Schiaparelli).

p. 81, n. 3 (\emph{latitudo Lunae quae ex observationibus apparet}): Cf. \emph{Almag.} V, 19 (ed. Halma, vol. I, p. 363).

p. 81, n. 4 (\emph{in anteriore huius capitis parte docuimus}): See p. 79.

\Nal{82}p. 82, n. 1 (\emph{aequinoctiali circulo distantibus,} $1'\,\frac{1}{2}$ \emph{complectitur}): The same numbers that are read in the \emph{Almag.} V, 19 (ed. Halma, vol. I, p. 369).

p. 82, n. 2 (\emph{anguli longitudinis provenerat rursus sume et}): Perhaps something must be added; see note \emph{\textbf{r}}.

p. 82, n. 3 (\emph{Parallaxes lunares e tabulis quas Theon}): \emph{Commentaire de} Théon \emph{et Tables manuelles, publiées et traduites par Halma}, Paris 1822–23, vol. II, pp. 98–111; on the use of the tables vol. I, pp. 67–69.

p. 82, n. 4 (\emph{eum sequentes, in hoc nostro libro}): Fol. 198v ff.

p. 82, n. 5 (\emph{signorum secundum declinationem qua operatus est}): The obliquity of the ecliptic in Theon is as in Ptolemy, that is, 23° 51′; cf. the table of the declinations of the sun in Theon, ed. Halma, vol. I, p. 144.

p. 82, n. 6 (\emph{in spatiis proximis [circulo] meridiei}): Cf. the precepts that follow.

p. 82, n. 7 (\emph{nec hae quantitates sunt}): Plato adds: «ita verae» (so true).

\Nal{83}p. 83, n. 1 (\emph{intervallo 6 graduum in tabula correctionis}): Fol. 195r. The double series of numbers is counted as two columns.

p. 83, n. 2 (\emph{in quinta columna, [quae excentricus inscribitur]}): I have added this, following Plato: «qui circulus egressus intitulatur» (which is headed the eccentric circle).

p. 83, n. 3 (\emph{et utramque partem proportionalem suis minutis}): They are the minutes of the two parallaxes given in the tables of fol. 198v–205r.

p. 83, n. 4 (\emph{capite de cognoscenda latitudine Lunae}): Ch. XXXVIII, p. 76.

\setcounter{footnote}{0}\NHead{N10}{Chapter 40}{Chapter 40}

\Nal{84}p. 84, n. 1 (\emph{e tabulis Theonis accipis,} $\frac{1}{18}$ \emph{ipsius}): The codex $\frac{1}{38}$.

p. 84, n. 2 (\emph{cum Sole in circulo altitudinis}): Cf. p. 77, ll. 24–25.

\Nal{85}p. 85, n. 1 (\emph{triquetro, cuius constructio in libro Ptolemaei}): \emph{Almag.} V, 12 (ed. Halma, I, 328–332). It is also described in ch. LVII.

p. 85, n. 2 (\emph{sicut in altitudine gradus Lunae}): Ch. XXXIX, pp. 79 and 81–82.

p. 85, n. 3 (\emph{et latitudo ab eodem arcu proveniunt}): That is, they are on the same arc of a great circle.

p. 85, n. 4 (\emph{in minuta converteris, si gradum superaverit]}): The whole sentence, which is like the preceding one, is lacking in the codex and in Plato.

\setcounter{footnote}{0}\NHead{N10a}{Chapter 41}{Chapter 41}

\Nal{86}p. 86, n. 1 (\emph{stellae ab uno eodemque arcu provenire}): That is, to be counted on the same arc of a great circle. — The same way of speaking in ch. XL, p. 85.

p. 86, n. 2 (\emph{in nychthemero 12° 11′ esse}): It is the synodic motion of the moon; cf. ch. XXX.

p. 86, n. 3 (\emph{non occidet nisi ea 12° 11′}): Plato 15° 11′.

\Nal{87}p. 87, n. 1 (\emph{ascensionum nadir gradus cum quo Luna}): The codex «the sun».

p. 87, n. 2 (\emph{Lunae aequatam quaere in tabula correctionis}): Fol. 195r. — The two series of numbers, which are the arguments of the table, are counted as two columns.

p. 87, n. 3 (\emph{tunc, si portio illa}): That is, the portion just found, by which the arc of visibility increases or decreases.

p. 87, n. 4 (\emph{est crescens, ipsam de 11° 45′}): The codex here and below: 41° 45′ (\AR{ما} 41 for \AR{ٮا} or \AR{يا} 11).

\Nal{88}p. 88, n. 1 (\emph{elongationem in nychthemero} $13^\circ\,\frac{2}{3}$): Plato 13° 30′.

p. 88, n. 2 (\emph{elongatione Lunae a Sole} $13^\circ\,\frac{2}{3}$): Plato 13° 30′.

p. 88, n. 3 (\emph{Portionem illam de 10° 50′}): The codex here and below always 64° 50′.

p. 88, n. 4 (\emph{eius anomaliam aequatam in tabula correctionis}): Fol. 195r; the series of the numbers of the anomaly are, as I have often pointed out, to be counted as two columns.

p. 88, n. 5 (\emph{quia} $\frac{1}{5}$ \emph{minimae diametri lunaris}): The codex «of the sun».

\Nal{89}p. 89, n. 1 (\emph{tempus ortus Solis vicesimo octavo}): Plato 18.

p. 89, n. 2 (\emph{divide per 15°, ut proveniant duodecimae}): Plato 15. — He supposes that the visible hemisphere of the moon, which at the time of the full moon is wholly lit, contains 12 digits, each of which is 15 degrees of the semicircumference of the lunar disc.

p. 89, n. 3 (\emph{eius vera elongatio a Sole 12°}): Plato 15.

\Nal{90}p. 90, n. 1 (\emph{Nam tunc D}): The codex and Plato A; in the text, p. 136, l. 5, correct to \AR{د}.

p. 90, n. 2 (\emph{erit linea dimidiae eclipticae. Hac figura}): In the figure of the codex the arc of the quadrant BC is divided into degrees, and so under the diagram one reads: «the whole circumference is to be divided in the likeness of this quadrant».

p. 90, n. 3 (\emph{exstante Luna in perigeo, cornua acutiora}): Plato: «erunt summitates minus acutae» (the tips will be less sharp).

p. 90, n. 4 (\emph{zenith, per Lunam et per horizontem}): Cf. p. 77, n. 1.

p. 90, n. 5 (\emph{circiter horae Sol sub horizonte descendat}): The mean motion of the moon in one equinoctial hour is 0° 32′ 56″ (see the table on fol. 188v); in an eighth of an hour, then, 0° 4′ 7″.

\Nal{91}p. 91, n. 1 (\emph{quod in linea medii Caeli reperitur}): L is the beginning of Capricorn.

p. 91, n. 2 (\emph{punctum H eclipticae, scilicet initium Scorpionis}): What is printed in italics must undoubtedly be deleted, although it is found in the codex and in Plato; cf. note \emph{\textbf{f}}.

p. 91, n. 3 (\emph{Ponamus denique lineam KEFG}): The codex and Plato KEHFG.

p. 91, n. 4 (\emph{elongatio directionis Lunae a puncto occidentis}): That is, the azimuth of the moon.

\setcounter{footnote}{0}\NHead{N11}{Chapter 42}{Chapter 42}

\Nal{92}p. 92, n. 1 (\emph{nisi subāṭ [i. e. Februarius] praeterierit}): To avoid the inconvenience that the distinction between common and leap years brings into the computations, the epochs of the motions of the sun, the moon and the planets are referred to a fictitious year, which begins on 1 ādhār (March) before the month aylūl (September) of the given year. See note \emph{\textbf{a}} on ch. XXXIII.

p. 92, n. 2 (\emph{in tabulis coniunctionum aut oppositionum}): Fol. 192v ff.

p. 92, n. 3 (\emph{et Lunae, iuxta ipsorum motus medios]}): I have added this, following Plato. What I have supplied immediately below Plato does not have either.

p. 92, n. 4 (\emph{et oppositiones vis ad aeram Coptorum}): It is the era of Augustus, or the Alexandrian era, which al-Battānī begins on 29 Aug. of the year 25 BC; cf. note \emph{\textbf{b}} on ch. XXXII, and p. 69 (n. 3).\footnote{Nallino corrects this note in the Addenda (Part II, p. XX): in this chapter the era and the years of the Copts are the Egyptian, or vague, years counted from the era of Dhū l-Qarnayn, as he sets out in vol. II, p. 205.}

\Nal{93}p. 93, n. 1 (\emph{de annis detrahe 287}): Plato wrongly 587; cf. the same ch. XXXII, p. 69 (n. 3) and p. 70.

p. 93, n. 2 (\emph{si subāṭ, tunc 29}): Plato 59.

p. 93, n. 3 (\emph{collecti sunt et cum intervallo 25}): Plato 50. — Tables, fol. 170v–172r.

p. 93, n. 4 ($\frac{1}{6}+\frac{1}{8}$ \emph{[=} $\frac{7}{24}$\emph{] differentiae}): Why one must work in this way the author explains on p. 95.

p. 93, n. 5 (\emph{columna numerorum in tabulis aequationis Lunae}): Fol. 189v ff. — The double series of numbers of the anomaly is not counted among the columns. Cf. p. 80, n. 4.

\Nal{94}p. 94, n. 1 (\emph{tabula motuum inaequalium Solis et Lunae}): Fol. 194v.

p. 94, n. 2 (\emph{in illo capite prope illas tabulas}): See chapter H (at the end of the chapters) and the table on fol. 194v.

p. 94, n. 3 (\emph{inaequalis horaria Lunae respectu Solis}): That is, the synodic or relative motion of the moon.

p. 94, n. 4 (\emph{coniunctionis verae; de quibus, si 24}): Plato here and below: 54.

p. 94, n. 5 (\emph{inter Solem et Lunam cognosce}): This twelfth part comes from the motion of the sun.

p. 94, n. 6 (\emph{de Luna [atque de motu latitudinis]}): I have added this, following Plato.

p. 94, n. 7 (\emph{Postea [differentiam totam]}): I have added this, following Plato.

p. 94, n. 8 (\emph{Lunae aut Solis longitudinem differentia exstiterit}): It is the method described in the \emph{Almag.} VI, 4 (ed. Halma, vol. I, p. 386).

p. 94, n. 9 (\emph{aut anomalia lunaris aequata}): The codex and Plato add: «and the motion of latitude».

\Nal{95}p. 95, n. 1 (\emph{quem fecisti ut motum medium}): That is, which you found as the mean longitude of the sun.

p. 95, n. 2 (\emph{Gradum Solis in tabulis sphaerae rectae}): Fol. 179v ff.

p. 95, n. 3 (\emph{semper horis mediis verae coniunctionis}): The codex: «at the hours of the true mean conjunction».

p. 95, n. 4 (\emph{horaria noctis, usque ad finem 12}): Plato 15, as also always below.

p. 95, n. 5 (\emph{horarum noctis, si ab iis 24}): Plato 54.

\Nal{96}p. 96, n. 1 (\emph{erit circiter} $\frac{1}{8}$ \emph{gradus, ob praecessionem}): That is, the synodic motion.

p. 96, n. 2 (\emph{In hoc Ptolemaeus}): \emph{Almag.} VI, 5 (Halma, vol. I, p. 394); there he puts 5° 1′, and so afterwards $\SunSym-\MoonSym=7^\circ\,24'$.

p. 96, n. 3 (\emph{inter Solem et Lunam 7° 23′}): Plato 7° 53′.

p. 96, n. 4 (\emph{[eadem anomalia] sit horum 5 graduum}): The text, like Plato, rather obscurely: «so that it is of a greater difference with respect to 3° than with respect to those 5°».

p. 96, n. 5 (\emph{et Lunam adde ipsius duodecimam partem}): About a twelfth part of the elongation comes from the motion of the sun.

p. 96, n. 6 (\emph{pro minutis gradus}): The codex here and below: «signs (of the zodiac)».

\setcounter{footnote}{0}\NHead{N11a}{Chapter 43}{Chapter 43}

p. 96, n. 7 (\emph{in pagina mensium syzygiarum descriptos}): The codex puts the ecliptic limits on the page of the single Egyptian years (fol. 172r) and on the page of the hourly motions (fol. 194v).

\Nal{97}p. 97, n. 1 (\emph{tempus coniunctionis quaere in tabula aequationis}): Fol. 189v ff.

p. 97, n. 2 (\emph{Lunae latitudo [vera ad medium eclipsis]}): I have added this, following Plato.

p. 97, n. 3 (\emph{tempore oppositionis quaere in tabulis correctionis}): Fol. 195r, where the two series of numbers of the argument are counted as two columns.

p. 97, n. 4 (\emph{proportionalem sume ex iis} $5\,\frac{3}{4}$): So the codex and Plato ($5\,\frac{1}{2}+\frac{1}{4}$); but it ought to be $5\,\frac{1}{2}+\frac{1}{4}+\frac{1}{12}$ ($=5\,\frac{5}{6}$). Cf. ch. XXX, where the lunar diameter is laid down as 29′ 30″ at the apogee, 35′ 20″ at the perigee.

p. 97, n. 5 (\emph{partem semper adde 0° 29′ 30″}): The seconds in the codex 40″.

p. 97, n. 6 (\emph{maxima distantia [geocentrica] Lunae; exibit semidiametrus}): The codex «diameter».

p. 97, n. 7 ($\frac{1}{8}$ \emph{[i. e. in} $5\,\frac{7}{8}$\emph{]}): They are approximately the variation of the lunar diameter from apogee to perigee; cf. what I said a little above, in n. 4 of this page. More correctly, on p. 61, l. 2, the author had written 5′ 50″ (that is, $5'\,\frac{5}{6}$).

p. 97, n. 8 (\emph{[aequatam] Lunae multiplica in} $2\,\frac{3}{5}$): It is the mean ratio of the lunar diameter to the diameter of the shadow; from ch. XXX, pp. 58 and 60–61, it follows that at the least distance of the moon \LDisp{}{$\displaystyle \text{diam. moon} : \text{diam. shadow} = 35\,\tfrac{1}{3} : 92 = 2\,\tfrac{3}{5};$}\noindent{}at the greatest distance, however, \LDisp{}{$\displaystyle \text{diam. moon} : \text{diam. shadow} = 29\,\tfrac{1}{2} : 77 = 2\,\tfrac{36}{58}.\mbox{\footnotemark{}}$}\footnotetext{The quotients are of the diameter of the shadow to that of the moon: 92 ÷ 35⅓ = 2.60, and 77 ÷ 29½ = 2 36/59.}

p. 97, n. 9 (\emph{minuta igitur residui in 12}): Plato here and below always 15, which Delambre, p. 49, rightly thought unusual.

\Nal{98}p. 98, n. 1 (\emph{Minuta per praecessionem Lunae}): The gain of the moon on the sun is the hourly synodic motion.

p. 98, n. 2 (\emph{remanent minuta totius morae}): He calls the whole duration the greatest amount of the duration, which answers to a central eclipse; it is the same as the difference of the semidiameters of the shadow and of the moon.

p. 98, n. 3 (\emph{Ea per praecessionem Lunae}): That is, by the hourly synodic motion of the moon.

\Nal{99}p. 99, n. 1 (\emph{perficientes, multiplica in} $3^\circ\,8'\,\frac{1}{2}$): That is, $3\,\frac{17}{120}$; cf. ch. III, p. 9, and \emph{Almag.} VI, 7 (ed. Halma, vol. I, p. 421).

p. 99, n. 2 (\emph{aequata umbrae excedit 0° 38′ 30″}): The codex 0° 18′ 39″; it is the semidiameter of the shadow at the apogee.

p. 99, n. 3 (\emph{a decrescentia provenit, adde sagittae umbrae}): The codex and Plato: «of the lunar disc».

p. 99, n. 4 (\emph{ab excrescentia oritur, cum sagitta umbrae}): The codex and Plato: «of the lunar disc».

p. 99, n. 5 (\emph{a digitis semidiametri umbrae sagittam umbrae}): The codex and Plato: «of the lunar disc».

p. 99, n. 6 (\emph{ut eius portionem e semidiametro habeas}): For $R=60^p$.

p. 99, n. 7 (\emph{erit in arcum per tabulam sinuum}): Fol. 176v.

p. 99, n. 8 (\emph{habebis portionem arcus, quae, per 90}): Plato 40.

\Nal{100}p. 100, n. 1 ($+\frac{1}{5\times 10}$): Plato has only $\frac{1}{2}+\frac{1}{4}$; the codex: «half and a quarter of a minute and ..... of a tenth part of a minute». The word is eaten by worms; from faint traces it is clear that it was $\frac{1}{5}$ or $\frac{1}{6}$. I have chosen the first fraction, for $60^p : 15\,\frac{3}{5}=3^p\,50'\,\frac{120}{156}=3^p\,50'\,\frac{1}{2}+\frac{1}{4}+\frac{1}{52}$.

p. 100, n. 2 (\emph{Si azimuth}): Or amplitudes; for the Arabs count the azimuth beginning from the E–W line.

p. 100, n. 3 (\emph{proveniunt divide per minuta totius morae}): Cf. p. 98, n. 2.

p. 100, n. 4 (\emph{in initio immersionis et fine}): The codex «beginning»; Plato has nothing.

p. 100, n. 5 (\emph{locum Lunae et circulum horizontis transiens}): The same way of speaking is found elsewhere too; cf. p. 77, n. 1.

\Nal{101}p. 101, n. 1 (\emph{quaere in duabus eclipsium lunarium tabellis}): Fol. 195v.

p. 101, n. 2 (\emph{descripta in tertia columna tabulae correctionis}): Fol. 195r; the numbers of the anomaly (which are the argument of the table) make two columns.

p. 101, n. 3 (\emph{provenit est quantitas digitorum eclipsis}): That is, of the digits of the lunar diameter that are hidden.

p. 101, n. 4 (\emph{et quantitas incidentiae}): That is, the arc that the moon describes while the darkening increases.

p. 101, n. 5 (\emph{Postea minuta incidentiae per praecessionem Lunae}): That is, the hourly synodic (or relative) motion of the moon.

p. 101, n. 6 (\emph{columna numerorum in tabula quantitatum eclipsium}): Fol. 195r.

p. 101, n. 7 (\emph{in tabula inclinationis obscuritatis}): Fol. 195r.

p. 101, n. 8 (\emph{Considera postea azimuthorum imaginem}): Fol. 196v. — They are azimuths that may also be called amplitudes, for they begin from the E–W line, as is the custom of the Arabs.

\Nal{102}p. 102, n. 1 (\emph{enim boreales, hiemales australes sunt}): Cf. ch. VII, p. 20.

p. 102, n. 2 (\emph{His cognitis, gradus}): The codex here and below: «end» (\AR{اخر} for \AR{اجزا}).

\setcounter{footnote}{0}\NHead{N12}{Chapter 44}{Chapter 44}

\NalHid{103}\Nal{104}p. 104, n. 1 (\emph{quos in pagina mensium syzygiarum descripsimus}): In the codex they are read on fol. 172r and 194v.

p. 104, n. 2 (\emph{parallaxe Solis detracta, explicavimus}): What follows, up to p. 106, l. 22, the author sets out again more clearly and briefly on p. 110, l. 11, to p. 111, l. 6, where he teaches the computation of eclipses by the tables.

p. 104, n. 3 (\emph{per praecessionem Lunae respectu Solis}): The synodic or relative motion of the moon.

\Nal{105}p. 105, n. 1 (\emph{qua ex hora integra non exeas}): That is, you must keep the whole hours found untouched; only the fractions found together with the whole hours may be subtracted.

p. 105, n. 2 (\emph{cum parallaxim e tabulis Theonis}): Fol. 198v ff.

p. 105, n. 3 (\emph{deme de praecessione Lunae respectu Solis}): That is, from the hourly synodic (or relative) motion of the moon.

\Nal{106}p. 106, n. 1 (\emph{medii eclipsis; si 0° 34′ 30″}): The codex 0° 36′ 39″, Plato 0° 54′ 30″.

p. 106, n. 2 (\emph{usque quo ad 0° 30′ 25″}): The codex 0° 34′ 36″, Plato 0° 30′ 35″.

p. 106, n. 3 (\emph{Inter 0° 34′ 30″}): The codex 0° 36′ 39″, Plato 0° 54′ 53″.

p. 106, n. 4 (\emph{et 0° 30′ 25″}): The codex 0° 34′ 36″, Plato 0° 30′ 35″.

p. 106, n. 5 (\emph{vel saltem deficere posse, anomaliam Lunae}): Plato: «aequatam Lunae portionem» (the equated portion of the moon) [= the anomaly]; the codex «the anomaly of the sun». Cf. the parallel passage, p. 111, l. 9, and \emph{Almag.} VI, 10 (ed. Halma, vol. I, 438–439); in the Arabic text, p. 161, l. 3, \AR{القمر} must therefore be read for \AR{الشمس}.

p. 106, n. 6 (\emph{quaere in columnis numerorum tabulae correctionis}): Fol. 195r; it is the third column if the double series of the numbers of the argument is counted as two columns, as the author not seldom does. Cf. especially p. 80, n. 4.

p. 106, n. 7 (\emph{partem proportionalem sume ex} $2\,\frac{1}{3}$): The codex and Plato $2\,\frac{1}{4}$; but in ch. XXX, p. 58, the diameter of the sun is put at 0° 31′ 20″ at the apogee and 0° 33′ 40″ at the perigee; the difference is therefore $2\,\frac{1}{3}$, as we rightly read on p. 58, l. 34.

p. 106, n. 8 (\emph{eam adde 0° 31′ 20″}): The codex 31′ 28″; Plato 3′ 58″.

\Nal{107}p. 107, n. 1 (\emph{diametri Solis deficiens. Eam in 12}): Plato here and always 15.

p. 107, n. 2 (\emph{quae per praecessionem}): That is, by the synodic or relative motion of the moon.\footnote{The print marks the call of this note in the text with (3).}

p. 107, n. 3 (\emph{Solem et Lunam minora sunt quam minuta}): Plato: «minus 5 minutis» (less than 5 minutes).

p. 107, n. 4 (\emph{scias Lunam occultare Solem}): The codex wrongly adds «by a sixth of an hour».

p. 107, n. 5 (\emph{ante tempus initii adproximati. Tunc}): The codex: «for».

\Nal{108}p. 108, n. 1 (\emph{productum adde praecessioni Lunae [respectu Solis]}): That is, to the synodic motion of the moon.

p. 108, n. 2 (\emph{nempe 37 dig. 42′}): The codex 37 dig. 22′; Plato 37 dig. 45′.

p. 108, n. 3 (\emph{Eius dimidiam partem, scilicet 18 dig. 51′}): The minutes in the codex 11′.

p. 108, n. 4 (\emph{igitur disci Solis est 113 dig. 6′}): Plato 93 dig. 6′.

\Nal{109}p. 109, n. 1 (\emph{Postea dimidium sinum communem in 10}): The codex 6.

p. 109, n. 2 (\emph{ut fiat proportionalis ad semidiametrum}): For $R=60^p=6$ dig.

p. 109, n. 3 (\emph{solaris, scilicet in 9 dig. 25′ 30″}): The codex 29. 26. 34; Plato: «8 graduum, 54 minutorum, ac 30 secundarum» (of 8 degrees, 54 minutes and 30 seconds).

p. 109, n. 4 (\emph{12 multiplica, et per 113 dig. 6′}): Plato 93. 6.

p. 109, n. 5 (\emph{polos eclipticae, centrum Lunae et horizontem}): On this way of speaking cf. what I wrote on p. 77, n. 1; it is also found on p. 12, ll. 12–13; p. 90, l. 29; p. 100, l. 34.

\Nal{110}p. 110, n. 1 (\emph{in tabulis parallaxium Lunae in climatibus}): Fol. 198v ff.

p. 110, n. 2 (\emph{quo Luna reperitur per quartam}): So the codex and Plato, but «and the fifth» must be added, as is clear from the rules of ch. XXXIX, p. 83.

p. 110, n. 3 (\emph{columnam tabulae correctionis}): Fol. 195r. — What follows, up to p. 111, l. 6, has already been set out more fully on p. 104, l. 21 – p. 106, l. 22. But the author now wishes to explain the use of the tables.

p. 110, n. 4 (\emph{parallaxim Lunae in longitudine, correctam quarta}): Add, as I said above, «and the fifth».

p. 110, n. 5 (\emph{de praecessione horaria Lunae [respectu Solis]}): That is, from the hourly synodic (or relative) motion of the moon.

p. 110, n. 6 (\emph{secundam parallaxim, quam te servare iussi}): See what is said about the parallel passages, p. 105, ll. 24 and 34, in note \emph{\textbf{a}}.

p. 110, n. 7 (\emph{secundae parallaxis, et habebis horas praecisas}): Or equated, as is read in the parallel passage, p. 105, l. 37 ff.

\Nal{111}p. 111, n. 1 (\emph{postquam eam per quartam}): «And the fifth» must be added; cf. p. 110.

p. 111, n. 2 (\emph{et minuta ei in tertia columna}): The column of the numbers is counted as two.

p. 111, n. 3 (\emph{absque eo quod ipsam quarta}): «And the fifth» must be added; cf. n. 1.

p. 111, n. 4 (\emph{columna numerorum in tabula quantitatum eclipsium}): Fol. 195r.

\Nal{112}p. 112, n. 1 (\emph{nondum aequatos in tabula inclinationum obscurationis}): On the same fol. 195r.

p. 112, n. 2 (\emph{et emersionis deprehende ex circulis climatum}): Fol. 196v. He explains their use on pp. 196–7.

p. 112, n. 3 (\emph{effingere vis, ex linea divisa}): Cf. ch. XLIII, p. 102.

\Nal{113}p. 113, n. 1 (\emph{sit borealis; punctum P}): The codex M.

p. 113, n. 2 (\emph{latitudinem in medio eclipsis, M}): The codex P.

p. 113, n. 3 (\emph{ad horizontem appropinquat, quemadmodum de Luna}): The codex and Plato: «of the moon and the sun».

\setcounter{footnote}{0}\NHead{N13}{Chapter 45}{Chapter 45}

p. 113, n. 4 (\emph{columnis numerorum in tabulis aequationis planetae}): Fol. 208v–223r.

p. 113, n. 5 (\emph{in signorum ambitu ad perigeum pervenit}): \emph{Almag.} IX, 8 (Halma, vol. II, pp. 172–176).

\Nal{114}p. 114, n. 1 (\emph{Solis et Lunae docuimus. Maximae distantiae}): What follows Plato puts, not well, at the end of chapter XLVII.\footnote{Nallino adds in the Addenda (Part I, p. LXXI): the transposition is only in the editions of Plato; cf. the preface, p. LV.}

p. 114, n. 2 (\emph{planetarum in epicyclo}): So the codex and Plato; but he undoubtedly means the apogees of the planets on the eccentric. The apogee of a planet on the epicycle occurs whenever the anomaly becomes zero, and that can happen at any place of the ecliptic. The greatest distance on the epicycle must therefore be understood as that of the apogee, that is, the longitude of that apogee of the epicycle which is had when the center of the epicycle is at the apogee of the eccentric.

p. 114, n. 3 (\emph{Dhū ’l-qarnayn [i. e. Bicornis] filii Philippi}): It begins, by the author's custom, on 1 Sept. AD 879. — Plato 1161.

p. 114, n. 4 (\emph{Solis ut Veneris, Mercurii 201° 28′}): The same in the tables of the equations of the planets; but I have corrected the minutes of Mars (58, \AR{نح}, for 18, \AR{يح}, of the text). Plato has: {♄} 114° 58′, {♃} 164° 58′, {♂} 156° 18′, {♀} 85° 14′, {☿} 501° 58′. — Cf. note \emph{\textbf{d}} on ch. XXXI.

\setcounter{footnote}{0}\NHead{N13a}{Chapter 46}{Chapter 46}

p. 114, n. 5 (\emph{columnis numerorum, qui in tabulis regressuum}): Fol. 223v f.

p. 114, n. 6 (\emph{Marti 0° 28′, Veneri 0° 37′}): The codex 0° 36′, but cf. the table on fol. 207v. — The same numbers in the \emph{Almag.} IX, 3 (ed. Halma, vol. II, p. 123).

\setcounter{footnote}{0}\NHead{N13b}{Chapter 47}{Chapter 47}

\Nal{115}p. 115, n. 1 (\emph{eorum centra, ad tertiam columnam aequata}): Cf. ch. XLV, p. 113.

p. 115, n. 2 (\emph{sume, sed cum additione 50°}): Plato 20.

p. 115, n. 3 (\emph{respondentia in ultima, scilicet nona columna}): So the codex and Plato, as also twice below. Perhaps the author had put it in the table of the three superior planets (fol. 224v), where it would be the ninth; but it is now read on fol. 225r, and it is the seventh.

p. 115, n. 4 (\emph{90° vel a 270° ad 360°}): Plato 40° for 90°, and 370° for 270°.

p. 115, n. 5 (\emph{proportionalem ad partem quae ex 60}): Plato 80.

p. 115, n. 6 (\emph{quod in columna inclinationis}): Ptolemy's \Gr{ἔγκλισις}.

p. 115, n. 7 (\emph{et in columna obliquitatis}): Ptolemy's \Gr{λόξωσις}.

p. 115, n. 8 (\emph{ad tertiam columnam aequato adde 90°}): Plato 60°.

p. 115, n. 9 (\emph{et minuta respondentia in nona}): Cf. what I said in n. 3.

p. 115, n. 10 (\emph{Postea centrum ad tertiam}): The codex «sixth».

\Nal{116}p. 116, n. 1 (\emph{secunda latitudo est borealis}): The codex «southern»; cf. \emph{Almag.} XIII, 6 (ed. Halma, vol. II, pp. 415–416).

p. 116, n. 2 (\emph{anomalia 180° superat, latitudo est australis}): The codex «northern».

p. 116, n. 3 (\emph{aequata minor 180° est, latitudinem australem}): The codex «northern».

p. 116, n. 4 (\emph{superat 180°, latitudo secunda est borealis}): The codex «southern».

p. 116, n. 5 (\emph{ipsum enim est latitudo planetae}): All these precepts on the use of the tables are in the \emph{Almag.} XIII, 6 (ed. Halma, vol. II, pp. 414–416).

p. 116, n. 6 (\emph{Scias autem Ptolemaeum}): See the latitudes of the three superior planets in the table of the \emph{Almag.} XIII, 5 (ed. Halma, vol. I, pp. 412–413)\footnote{So the print; n. 6 on p. 66 cites the same table as \emph{Almag.} XIII, 6, ed. Halma, vol. II, pp. 412–413.}.

p. 116, n. 7 (\emph{Saturni in septentriones versus 3° 2′}): The codex 8° 2′.

p. 116, n. 8 (\emph{et in meridiem 3° 5′}): The codex 33° 5′. In the table on fol. 224v, 3° 5′, as in the Latin \emph{Almagest} (from the Arabic) edited by Liechtenstein at Venice in 1515; Halma's edition has 3° 4′ (in the French translation wrongly 2° 4′). In Theon's \emph{Canon}, ed. Halma, vol. I, p. 59 and III, 2, 3° 6′ is read.

p. 116, n. 9 (\emph{Iovis in septentriones versus 2° 4′}): Plato 2° 8′.

p. 116, n. 10 (\emph{Martis in septentriones 4° 21′}): The codex 6°, Plato 4°.

p. 116, n. 11 (\emph{et in meridiem 7° 7′}): The codex and Plato 6°.

p. 116, n. 12 (\emph{Veneris ab utraque parte 8° 56′}): The codex without points; Plato 8° 26′; Theon, vol. I, p. 59, as I have adopted.

p. 116, n. 13 (\emph{Mercurii ab utraque parte 4° 18′}): The codex without points, and so it is uncertain whether \AR{يج} 13′ or \AR{يح} 18′; Plato and Theon, loc. cit., as I have adopted.

p. 116, n. 14 (\emph{scias eum in ascensu Austri esse}): Similar things in Theon's \emph{Canon}, vol. I, p. 58 (\Gr{βοῤῥᾶν ἀνιέναι} and \Gr{βοῤῥᾶν καταβαίνειν}; \Gr{νότον κατιέναι} and \Gr{νότον ἀνιέναι}).\footnote{«To go up in the north» and «to go down in the north»; «to go down in the south» and «to go up in the south».} Cf. Oloug Beg, p. 155 of the translation.

p. 116, n. 15 (\emph{latitudo maior est cum Soli coniunguntur}): «Inferior conjunction» must be understood; the greatest latitudes of Venus and Mercury occur in the inferior conjunctions, that is, below the sun (Schiaparelli).

p. 116, n. 16 (\emph{nisi via quam supra indicavimus}): Here Plato puts what the codex rightly has at the end of ch. XLV on the apogees of the planets.

\setcounter{footnote}{0}\NHead{N13c}{Chapter 48}{Chapter 48}

\Nal{117}p. 117, n. 1 (\emph{et Mercurius autem, eo quod circa}): Cf. note \emph{\textbf{b}} on ch. XLVII.

p. 117, n. 2 (\emph{anomalia aequata a 0° ad 137°}): The codex 136°.

p. 117, n. 3 (\emph{nam si est prope 20°}): The codex 26°. — The numbers of the equated anomaly for the appearances and disappearances are read as I have adopted them in Plato and in Theon's \emph{Canon}, ed. Halma, vol. I, pp. 62–63.

p. 117, n. 4 (\emph{si anomalia aequata circiter 340°}): The codex 348°.

p. 117, n. 5 (\emph{si anomalia [aequata] prope 20°}): The codex 26°.

p. 117, n. 6 (\emph{si prope 340°}): The codex 348°.

p. 117, n. 7 (\emph{si fere 160°}): Plato 360°.

p. 117, n. 8 (\emph{si denique fere 200°}): The codex 170°.

p. 117, n. 9 (\emph{hic arcus Saturno est 14°}): The codex 16°. — They are the numbers of the \emph{Almag.} XIII, 7 (ed. Halma, vol. II, p. 419).

p. 117, n. 10 (\emph{Iovi 12° 45′}): Plato 12° 40′.

p. 117, n. 11 (\emph{Marti 14° 30′}): The codex 16° 30′.

p. 117, n. 12 (\emph{Veneri 5° 40′}): The codex 6° 40′; Plato 2° 40′.

\Nal{118}p. 118, n. 1 (\emph{tantum notavimus, ut ex hac tabula}): Fol. 225v and 226r.

\setcounter{footnote}{0}\NHead{N14}{Chapter 49}{Chapter 49}

\Nal{119}p. 119, n. 1 (\emph{[qua re stella tunc non apparet]}): I have added this, following Plato.

p. 119, n. 2 (\emph{aut nocte Sol paxillum Terrae occupat}): That is, culminates below the earth.

p. 119, n. 3 (\emph{iam in hoc libro explicavimus}): Ch. XVIII, XX and XXVI.

\Nal{120}p. 120, n. 1 (\emph{ut sunt al-Shiʿrā al-yamāniyya}): Sirius, \Gr{α} Canis Majoris.

p. 120, n. 2 (\emph{al-Shiʿrā al-shaʾmiyya}): \Gr{α} Canis Minoris.

p. 120, n. 3 (\emph{Cor Leonis}): \Gr{α} Leonis.

p. 120, n. 4 (\emph{ambo Simāk}): \Gr{α} Virginis and \Gr{α} Bootis.

p. 120, n. 5 (\emph{ultima Fluvii}): \Gr{α} Eridani.

p. 120, n. 6 (\emph{aliaeque, complecti 15 gradus}): Plato 12°.

\setcounter{footnote}{0}\NHead{N14a}{Chapter 50}{Chapter 50}

p. 120, n. 7 (\emph{secundum id quod observatione eclipsium reperimus}): Ch. XXX.

p. 120, n. 8 (\emph{iuxta ea quae recentiores sapientes post}): The codex: «before»; Plato: «sicut quam plurimum sapientes post Ptolemaei tempus facere voluerunt» (as the sages after the time of Ptolemy have very often wished to do).

p. 120, n. 9 (\emph{Lunam a Terra manifeste} $33^p\,33'$): The codex $38^p\,33'$; Plato $18^p\,38'$. Cf. ch. XXXIX, p. 78.

p. 120, n. 10 (\emph{Terrae ad aethera protendatur,} $33^p\,33'$): The codex $38^p\,33'$; Plato $18^p\,38'$.

p. 120, n. 11 (\emph{mediam distantiam Mercurii} $115^p$): Plato 112.

\Nal{121}p. 121, n. 1 (\emph{inveneruntque diametrum Mercurii} $\frac{1}{15}$): Plato here and below $\frac{1}{12}$.

p. 121, n. 2 (\emph{diametri Solis esse. Cum 115}): Plato 112.

p. 121, n. 3 (\emph{media Solis, ut calculo ostendimus, 1108}): The codex 248.

p. 121, n. 4 (\emph{hac ratione diametrus Terrae} $201\,\frac{1}{2}$): Better $201\,\frac{5}{11}$. Delambre, p. 51, wrongly found $201\,\frac{11}{16}$.

p. 121, n. 5 (\emph{esse ut 1 ad} $26\,\frac{1}{4}$): Plato: «erit unius partis et 36 minutorum ac quartae fere» (it will be of one part and 36 minutes and about a quarter).

p. 121, n. 6 (\emph{subtendatur arcui sphaerae caelestis 1° 57′}): The codex 1° 47′; Plato 1° 17′.

p. 121, n. 7 (\emph{invenietur magnitudinem corporis Mercurii esse} $\frac{1}{18087}$): For $(26\,\frac{1}{4})^3=18087{,}890625$. — The codex $\frac{1}{17}$; Plato $\frac{1}{19000}$.

p. 121, n. 8 (\emph{a distantia apogea ad perigeam} $\frac{2}{13}$): The codex $\frac{2}{16}$.

p. 121, n. 9 (\emph{variare; et si 166}): The codex 177.

p. 121, n. 10 (\emph{invenis distantiam apogeam Veneris esse 1070}): Better 1079; but nothing must be changed, for the author puts the mean distance at $618=\dfrac{166+1070}{2}$. In ch. XXX too, p. 61, l. 17, the least distance of the sun is said to be 1070.

p. 121, n. 11 (\emph{praeter modicam quantitatem haud computandam}): For $61\,\frac{4}{5} : 201\,\frac{1}{2}=\frac{307}{1000}$.

p. 121, n. 12 (\emph{Veneris digressio 46°}): Plato 16°. — The same numbers are read in Ptolemy.

p. 121, n. 13 (\emph{diametrum epicycli Mercurii subtendi arcui 47°}): Plato 17°.

p. 121, n. 14 (\emph{est ut apogea Solis, quam 1146}): The codex 146; Plato 1176.

p. 121, n. 15 (\emph{qua re media Martis longinquitas 4584}): Plato 4284.

p. 121, n. 16 (\emph{igitur, per 20 divisa,} $229\,\frac{1}{5}$): The codex $129\,\frac{1}{5}$.

p. 121, n. 17 (\emph{perpaulo minor erit quam} $1\,\frac{1}{7}$): Plato $1\,\frac{1}{9}$.

\Nal{122}p. 122, n. 1 (\emph{Martis subtendit arcum 82° 21′}): The codex 82° 28′, Plato 62° 28′.

p. 122, n. 2 (\emph{in distantia apogea invenerunt ut 37}): The codex 89.

p. 122, n. 3 (\emph{ad 23}): The codex 26.

p. 122, n. 4 (\emph{efficit Iovis longinquitatem apogeam 12924}): Plato 1292.

p. 122, n. 5 (\emph{qua re longinquitas media 10473}): Plato 10423.

p. 122, n. 6 (\emph{eius diametrus subtendetur arcui 8° 18′}): The codex 100° 63′; Plato 9° 18′. Better 8° 17′.

p. 122, n. 7 (\emph{a motu epicycli, qui 0° 5′}): Plato 0° 3′.

p. 122, n. 8 (\emph{in inferiore epicycli parte 0° 54′}): This is the motion of the anomaly. — The codex 0° 44′; Plato 0° 27′.

p. 122, n. 9 (\emph{cognoscitur diametrum epicycli Iovis arcum 22°}): Better 22° 6′.

p. 122, n. 10 (\emph{ad 1, scilicet 7 ad 5}): Plato 2.

p. 122, n. 11 (\emph{proveniet igitur distantia apogea Saturni 18094}): The codex 18074.

p. 122, n. 12 (\emph{Longinquitas media erit 15509}): The codex 15507; Plato 12209.

p. 122, n. 13 (\emph{diametrus Saturni} $861\,\frac{1}{2}+\frac{1}{8}$): That is, $861\,\frac{5}{8}$; but better $861\,\frac{1}{2}+\frac{1}{9}=861\,\frac{11}{18}$.

p. 122, n. 14 (\emph{invenietur magnitudinem Saturni fere 79}): The codex 99.

p. 122, n. 15 (\emph{Saturni autem subtendit arcum 8° 12′}): The codex 6° 39′; Plato 7° 39′.

p. 122, n. 16 (\emph{stationem cognoscitur; epicyclus 0° 2′}): Plato 0° 27′.

p. 122, n. 17 (\emph{in inferiore parte epicycli 0° 57′}): The codex 0° 40′; Plato has nothing.

p. 122, n. 18 (\emph{igitur subtendit arcum 12° 26′}): So also Plato; the codex 32° 26′.

p. 122, n. 19 (\emph{Diametrus Solis subtendit arcum 39° 48′}): Plato 49° 48′; but both readings seem to be errors.

p. 122, n. 20 (\emph{E stellis fixis 15}): Plato 12.

\Nal{123}p. 123, n. 1 (\emph{efficiet diametrum eorum siderum 950}): Plato 920.

p. 123, n. 2 (\emph{harum quindecim stellarum erit fere 105}): Plato 102.

p. 123, n. 3 (\emph{ab ordine quindecim}): Plato 12.

p. 123, n. 4 (\emph{Solis diametrum iam invenimus 39° 48′}): An error as on p. 122, l. 33; Plato 9° 48′. — I keep the numbers of the codex up to the end of the chapter, being unable to correct them. Cf. note \emph{\textbf{d}}.

p. 123, n. 5 (\emph{distantia apogea subtendit arcum 16° 22′}): Plato 6° 22′.

p. 123, n. 6 (\emph{in media distantia arcum 36° 39′}): Plato 7° 48′.

p. 123, n. 7 (\emph{in minima arcum 33° 36′}): Plato 8° 26′.

p. 123, n. 8 (\emph{distantia apogea subtendit arcum 35° 36′}): Plato 6° 0′.

p. 123, n. 9 (\emph{in media arcum 14° 45′}): Plato 248.

p. 123, n. 10 (\emph{in perigea arcum 29° 36′}): Plato 9° 34′.

p. 123, n. 11 (\emph{longinquitate apogea subtendit arcum 36° 10′}): Plato 2° 38′.

p. 123, n. 12 (\emph{in media arcum 16° 14′}): Plato ..... 22′.

p. 123, n. 13 (\emph{in perigea arcum 33° 36′}): Plato 8° 30′.

p. 123, n. 14 (\emph{in distantia apogea; arcum 0° 39′}): Plato $0^\circ\,32'\,\frac{1}{2}$.

p. 123, n. 15 (\emph{in media distantia; arcum 0° 36′}): Plato 0° 22′.

p. 123, n. 16 (\emph{in media, arcum 0° 14′}): In the codex it is uncertain whether 14′ or 16′. — Plato leaves out Mercury.

p. 123, n. 17 (\emph{Lunae diametrum vidimus}): But in ch. XXX, p. 58, other numbers are read.

p. 123, n. 18 (\emph{longinquitate subtendi arcui 0° 29′ 40″}): Plato 0° 29′ 30″.

p. 123, n. 19 (\emph{in media arcui 0° 39′ 36″}): Plato has nothing.

p. 123, n. 20 (\emph{in perigea arcui 0° 36′ 22″}): Plato $0^\circ\,23'\,\frac{1}{2}$.

\setcounter{footnote}{0}\NHead{N15}{Chapter 51}{Chapter 51}

\Nal{124}p. 124, n. 1 (\emph{Antonini regis, qui est annus 886}): So the codex, Plato and al-Ṣūfī; but it ought to be 885.

p. 124, n. 2 (\emph{Una ex observationibus stellarum qua Ptolemaeus}): \emph{Almag.} VII, 3 (ed. Halma, vol. II, p. 27).

p. 124, n. 3 (\emph{fuit observatio Menelai anno 845}): Plato 842.

p. 124, n. 4 (\emph{Lunam metitus est, in 5° 55′}): Plato 2° 22′.

p. 124, n. 5 (\emph{anno 1191 a Dhū ’l-qarnayn}): It begins on 1 Sept. AD 879.

p. 124, n. 6 (\emph{inter oculos Scorpii occupare 17° 45′}): So the codex, rightly as it seems; for 5° 55′ of Menelaus + 11° 50′ (cf. below, l. 31) = 17° 45′. Plato has 17° 20′, which Halley, \emph{Emendationes ac notae} etc., p. 920, wished to emend to 17° 50′. — Our author's catalogue, fol. 232r, gives 17° 40′.

p. 124, n. 7 (\emph{loca nostri temporis dividantur per 782}): Plato 783.

p. 124, n. 8 (\emph{et sexaginta annis solaribus 1° attingere}): That is, 54″ 33‴ a year; see the table of the precession on fol. 208r. — But $\dfrac{11^\circ\,50'}{782}=54''{,}4757=54''\,28'''$.

p. 124, n. 9 (\emph{libro Ptolemaei signatis nos 11° 10′}): The codex and Plato $11^\circ\,\frac{1}{2}+\frac{1}{3}$ for $11^\circ\,\dfrac{1}{2\times 3}$.

p. 124, n. 10 (\emph{Tabulas igitur confecimus}): Fol. 226v ff.

\Nal{125}p. 125, n. 1 (\emph{sunt 1022, praeter al-dhuʾāba}): That is, the Coma. — In the \emph{Almag.}, after the end of the catalogue (ed. Halma, vol. II, p. 83), the stars are said to be 1022, and to them must be added \Gr{ὁ πλόκαμος}, «the Lock» (comprising three stars).\footnote{The print has \Gr{ἡ πλόκαμος}; Nallino corrects it in the Addenda (Part II, p. XX).}

p. 125, n. 2 (\emph{al-fard}): So the Arabs call \Gr{α} Hydrae.

p. 125, n. 3 (\emph{et al-mirzam}): Various stars are so called; see al-Ṣūfī, pp. 38, 95, 143, 221, 224.

p. 125, n. 4 (\emph{Dicit quoque Ptolemaeus hasce stellas 48}): The codex 45; Plato 12.

p. 125, n. 5 (\emph{constellationes conficere, quarum 15}): Plato 12.

p. 125, n. 6 (\emph{Aquarium, Pisces, — 21}): The codex and Plato 18; but the catalogue 21, as in Ptolemy.

p. 125, n. 7 (\emph{[i. e. duo sharaṭ] in cornubus}): That is, \Gr{β} and \Gr{γ} Arietis. In what follows the author describes the lunar mansions of the Arabs, but not always correctly, as is clear from the remarks of al-Ṣūfī, pp. 37–38 (which I report in note \emph{\textbf{d}}). I have given the present-day names of the stars that make up these mansions as they are in Schjellerup's index to al-Ṣūfī; the differences from Ideler, \emph{Untersuchungen über den Ursprung und die Bedeutung der Sternnamen}, Berlin 1809, are indicated in their places.

p. 125, n. 8 (\emph{et al-buṭayn}): \Gr{ε, δ, ρ} Arietis; Ideler \Gr{ε, δ, π} Arietis.\footnote{Nallino's Addenda (Part II, p. XXI), after al-Bīrūnī and al-Ṣūfī: Ptolemy's 7th, 8th and 11th of Aries, that is, \Gr{ε, δ, ρ}′ Arietis.}

p. 125, n. 9 (\emph{al-dhirāʿayn «anterior brachiorum»}): \Gr{α} Geminorum.

p. 125, n. 10 (\emph{al-haqʿa}): \Gr{λ} Orionis; Ideler \Gr{λ, φ}′, \Gr{φ}″ Orionis.\footnote{The Addenda (Part II, p. XXI): Ptolemy's 1st of Orion, that is, \Gr{λ} Orionis.}

p. 125, n. 11 (\emph{et al-hanʿa}): \Gr{γ} and \Gr{ξ} Geminorum.

p. 125, n. 12 (\emph{e quibus al-nathra}): \Gr{ε} Cancri.

p. 125, n. 13 (\emph{Leonis, e quibus al-dhuʾāba}): The Coma, \Gr{πλόκαμος}. It is not one of the mansions.

p. 125, n. 14 (\emph{al-ṭarf}): \Gr{κ} Cancri and \Gr{λ} Leonis.

p. 125, n. 15 (\emph{al-jabha}): \Gr{ζ, γ, η} and \Gr{α} Leonis.

p. 125, n. 16 (\emph{quae est Cor Leonis}): Regulus (\Gr{βασιλίσκος}), \Gr{α} Leonis. It is not one of the mansions.

p. 125, n. 17 (\emph{al-zubra}): \Gr{δ} and \Gr{ϑ} Leonis.

p. 125, n. 18 (\emph{et al-ṣarfa}): \Gr{β} Leonis.

p. 125, n. 19 (\emph{stellae Virginis e quibus sunt al-ʿawwāʾ}): \Gr{β, η, γ, δ} and \Gr{ε} Virginis.

p. 125, n. 20 (\emph{et al-simāk al-aʿzal}): \Gr{α} Virginis.

p. 125, n. 21 (\emph{In constellationibus australibus zodiaci sunt: 8}): The codex and Plato 18.

p. 125, n. 22 (\emph{stellae Librae, e quibus al-ghafr}): \Gr{ι, κ, λ} Virginis.

p. 125, n. 23 (\emph{Scorpii, e quibus al-zubānayāni}): \Gr{α} and \Gr{β} Librae.

p. 125, n. 24 (\emph{al-iklīl}): \Gr{β, δ} and \Gr{π} Scorpii.

p. 125, n. 25 (\emph{al-qalb}): \Gr{α} Scorpii.

p. 125, n. 26 (\emph{al-shawla}): \Gr{λ} and \Gr{υ} Scorpii.

p. 125, n. 27 (\emph{— 31}): Plato 11.

p. 125, n. 28 (\emph{Sagittarii, e quibus al-naʿāʾim}): The space of the sky between \Gr{σ, φ, τ, ζ} Sagittarii and \Gr{γ, δ, ε, η} of the same.

p. 125, n. 29 (\emph{et al-balda}): A small region of the sky without stars, below \Gr{ξ, ο, π}, \emph{d}, \Gr{ρ, υ} Sagittarii.

p. 125, n. 30 (\emph{Capricorni, e quibus saʿd al-dhābiḥ}): \Gr{α} and \Gr{β} Capricorni.

p. 125, n. 31 (\emph{et saʿd bulaʿ}): Fl. 7, \Gr{μ} and \Gr{ε} Aquarii; Ideler \Gr{μ, ν, ε} of the same.\footnote{The Addenda (Part II, p. XXI): Ptolemy's 6th, 7th and 8th of Aquarius, that is, \Gr{ν} or Fl. 13, \Gr{μ, ε} Aquarii.}

p. 125, n. 32 (\emph{stellae Aquarii, e quibus saʿd al-suʿūd}): \Gr{β} and \Gr{ξ} Aquarii, and \emph{c} Capricorni; Ideler \Gr{β} and \Gr{ξ} Aquarii.\footnote{The Addenda (Part II, p. XXI): Ptolemy's 4th and 5th of Aquarius and 28th of Capricorn, that is, \Gr{β, ξ} Aquarii and \emph{c′} Capricorni.}

p. 125, n. 33 (\emph{et saʿd al-akhbiya}): \Gr{γ, π, ζ, η} Aquarii.

p. 125, n. 34 (\emph{stellae Piscium, e quibus al-fargh al-muqaddam}): \Gr{α} and \Gr{β} Pegasi.

p. 125, n. 35 (\emph{al-fargh al-muʾakhkhar}): \Gr{γ} and \Gr{δ} Pegasi; Ideler \Gr{γ} Pegasi and \Gr{α} Andromedae.\footnote{The Addenda (Part II, p. XXI): Ptolemy's 1st and 2nd of Pegasus, that is, Fl. 21 Andromedae and \Gr{γ} Pegasi.}

p. 125, n. 36 (\emph{et al-rishāʾ}): \Gr{β} Andromedae.

\Nal{126}p. 126, n. 1 (\emph{Stellae igitur constellationum zodiacalium sunt 346}): In the preceding enumeration there are only 290, because the stars outside the figures are not counted.

p. 126, n. 2 (\emph{stellae 21}): The codex 18, as above; Plato 8.

p. 126, n. 3 (\emph{quae demum in 15}): Plato 12, as immediately below.

p. 126, n. 4 (\emph{constellationibus australibus reperiuntur, 316}): The codex 312.

p. 126, n. 5 (\emph{quarum 15 primae magnitudinis, 45}): Plato 42.

p. 126, n. 6 (\emph{208 tertiae, 474}): The codex 174, Plato 414.

p. 126, n. 7 (\emph{quartae, 217}): The codex 214.

p. 126, n. 8 (\emph{quintae, 49}): The codex 349.

p. 126, n. 9 (\emph{sextae, 5 nebulosae et 9}): The codex 8.

p. 126, n. 10 (\emph{al-fard et al-mirzam}): Cf. n. 1 of the preceding page.

p. 126, n. 11 (\emph{atque nonnullas tertiae, peculiares tabulas}): Fol. 237v ff.

p. 126, n. 12 (\emph{Hi status stellarum ad annum 1211}): It begins, by the author's custom, on 1 September AD 899. — The codex 1251; Plato 1191; see, in the second part of this work, the notes on the tables of fol. 237v ff.

p. 126, n. 13 (\emph{nostro tempore cognoscuntur novem figurae memoratae}): Ch. XLIX, pp. 118–120.

\setcounter{footnote}{0}\NHead{N16}{Chapter 52}{Chapter 52}

p. 126, n. 14 (\emph{in libro suo, astrologos}): \emph{Aṣḥāb al-ṭilsamāt}, \Gr{ἀποτελεσματικοί}.\footnote{«The masters of the talismans».}

\Nal{127}p. 127, n. 1 (\emph{ante Augustum regem, scilicet anno 166}): Plato 666. — The era of Alexander of Macedon, or from the death of Alexander, is the era of Philip Arrhidaeus, which our author begins on 29 Aug. 324 BC (cf. note \emph{\textbf{a}} on ch. XXXII).

p. 127, n. 2 (\emph{post eum annum, singulis 80}): Plato 84.

p. 127, n. 3 (\emph{quintae horae partis, vel quintae fere}): In the Arabic text, p. 191, l. 3, I read \AR{او نحوه} for \AR{ونحوه} of the codex, which is undoubtedly an error. Plato seems to have had only \AR{نحوه}, for he translates: «quantitate quintae fere partis unius horae» (by the amount of about a fifth part of one hour).\footnote{\emph{Aw naḥwahu}, «or thereabouts»; \emph{wa-naḥwahu}, «and thereabouts».}

p. 127, n. 4 ($365\,\frac{1}{4}$ \emph{dies superabat}): Therefore $365^d\,6^h\,12^m$, or about this amount.

p. 127, n. 5 (\emph{in anno Aegyptio 359° 44′ 43″}): The seconds in the codex and in Plato 48″.

p. 127, n. 6 (\emph{in anno Aegyptio esset 359° 45′ 13″}): The codex 359° 41′ 53″; Plato 329° 42′ 33″.

p. 127, n. 7 (\emph{illam quartam diei partem. — Ptolemaeus}): \emph{Almag.} III, 2 (ed. Halma, vol. I, p. 165).

p. 127, n. 8 (\emph{Ptolemaeus, 285}): Plato 282.

p. 127, n. 9 (\emph{in anno Aegyptio 359° 45′ 25″}): The minutes in the codex 44′; Plato 329° 42′ 22″.

p. 127, n. 10 (\emph{Nos autem 743}): The codex 943.

p. 127, n. 11 (\emph{in anno Aegyptio 359° 45′ 46″}): Plato 329° 12′ 16″.

p. 127, n. 12 (\emph{nos autem, 750}): Plato 724.

\Nal{128}p. 128, n. 1 (\emph{et antecessorum nimis breve spatium, 200}): So the codex and Plato; but perhaps 280 should be read, which is the interval between Hipparchus and Ptolemy.

p. 128, n. 2 (\emph{66 annis solaribus unum gradum perficiat}): See ch. LI, p. 124, l. 33.

\setcounter{footnote}{0}\NHead{N16a}{Chapter 53}{Chapter 53}

p. 128, n. 3 (\emph{quibus spatium anni dies perfectos excedit}): The author found the tropical year to be $365^d\,5^h\,46^m\,24^s$; multiply, then, $5^h\,46^m\,24^s$ by 15°, which make an equinoctial hour; 86° 36′ will come out.

p. 128, n. 4 (\emph{residuum per 15}): Plato 12.

p. 128, n. 5 (\emph{quartam diei partem excedentem 365 dies}): Our author's tropical year contains $365\,\frac{1}{4}-\dfrac{3\,\frac{2}{5}}{360}$; to complete the quarter of a day, then, $3^\circ\,\frac{2}{5}$, that is, 3° 24′, are lacking.

p. 128, n. 6 (\emph{si unus remanet, eum 90°}): Plato 60°.

p. 128, n. 7 (\emph{si duo 180°}): Plato 184.

p. 128, n. 8 (\emph{si tres 270°}): Plato 274.

p. 128, n. 9 (\emph{si quatuor 360°}): Plato 364.

\Nal{129}p. 129, n. 1 (\emph{nychthemerōn inaequalium hoc modo converte}): That is, convert the mean time into true time.

p. 129, n. 2 (\emph{diem originis una die antecedere}): For the Roman year contains $365\,\frac{1}{4}$ days, our author's tropical year $365^d\,5^h\,46^m\,24^s$; and if the difference $13^m\,36^s$ is multiplied by 106 years, $24^h\,1^m\,36^s$ result.

p. 129, n. 3 (\emph{medium planetarum in iis, tabulas confecimus}): Fol. 239v–240r.

p. 129, n. 4 (\emph{ultimo capitum post finem libri explicavimus}): Ch. E.

\setcounter{footnote}{0}\NHead{N16b}{Chapter 54}{Chapter 54}

p. 129, n. 5 (\emph{quae quatuor aspectus}): Among the Greeks \Gr{σχήματα, σχηματισμοί, συσχηματισμοί}, that is, configurations; but sometimes also \Gr{ὄψεις}, that is, aspects.

p. 129, n. 6 (\emph{Ex his aspectibus oppositio}): In Greek \Gr{διάμετρος}.

p. 129, n. 7 (\emph{Secundus aspectus quadratura}): \Gr{Τετράγωνον}; among the old Latin writers \emph{quadratum}.

p. 129, n. 8 (\emph{Postea aspectus trinus}): \Gr{Τρίγωνον}; in Latin \emph{trigonum, triangulum, triquetrum}.

p. 129, n. 9 (\emph{demum aspectus sextilis}): \Gr{Ἑξάγωνον}, \emph{hexagonum, sexangulum}.

p. 129, n. 10 (\emph{Coniunctionis casui autem nulla est figura}): The conjunction is not counted among the aspects; cf. a little above, l. 22, and A. Bouché-Leclercq, \emph{L'astrologie grecque}, Paris 1899, pp. 165–166.

p. 129, n. 11 (\emph{signa quae tunc consociantur cognata}): In Arabic «bound together».

p. 129, n. 12 (\emph{inter se uno signo, aut quinque}): Plato 2.

p. 129, n. 13 (\emph{aut septem signis}): Plato adds 11. — Up to here cf. Ptolemy's \emph{Tetrabiblos} or \emph{Quadripartitum}, book I, ch. 14 of the common editions (= I, 11 of the version printed at Frankfurt in 1622).

p. 129, n. 14 (\emph{contra latitudines in coniunctione observare}): Cf. \emph{Tetrab.} I, 24 (Frankfurt I, 21).

\Nal{130}p. 130, n. 1 (\emph{nec congressus corporeus}): \Gr{Ἡ τῶν σωμάτων συναφή, σωματικῶς συνάπτειν} (\emph{Tetrab.}).\footnote{«The joining of the bodies», «to join bodily».}

p. 130, n. 2 (\emph{illis applicaturae}): \Gr{Συνάπτειν}; \Gr{συναφή}, \emph{applicatio, coniunctio, contactus, glutinatio} (application, conjunction, contact, gluing). Bouché-Leclercq, pp. 245–247.

p. 130, n. 3 (\emph{a gravibus defluentes}): \Gr{Ἀποῤῥέοντες}; in Arabic «departing».

p. 130, n. 4 (\emph{defluentes vocantur}): \emph{Tetrabibl.} I, 24 (Frankfurt I, 21).

p. 130, n. 5 (\emph{Quod vim}): \Gr{Ἐνέργεια}; cf. \emph{Tetrab.} III, 10 (Frankfurt III, 14).

p. 130, n. 6 (\emph{ante et retro usque ad 15}): Plato 12.

p. 130, n. 7 (\emph{sphaerae caelestis quibus earum diametri subtenduntur}): Ch. L, pp. 120–123.

p. 130, n. 8 (\emph{diximus se mutuo intueri idemque valere}): \Gr{Ἄλληλα βλέποντα καὶ ἰσοδυναμοῦντα μέρη}, \emph{Tetrabibl.} I, 16 (Frankfurt I, 13); cf. Bouché-Leclercq, pp. 159 and 161.\footnote{«Parts that behold one another and are of equal power».}

p. 130, n. 9 (\emph{aeque distant, imperantes et obedientes}): \Gr{Προστάσσοντα καὶ ἀκούοντα μέρη}, \emph{Tetrabibl.} I, 15 (Frankfurt I, 12); Bouché-Leclercq, p. 163.\footnote{«Commanding and obeying parts».}

\setcounter{footnote}{0}\NHead{N17}{Chapter 55}{Chapter 55}

\NalHid{131}\Nal{132}p. 132, n. 1 (\emph{cognoscantur eorum ascensiones in sphaera recta}): On which chapter V treats.

p. 132, n. 2 (\emph{medii Caeli et in paxillo Terrae}): For the signs pass through the meridian circle of every place on the earth with the same amount of the equinoctial circle that is their right ascension; see p. 13, ll. 36–37, and p. 27, ll. 9–10.

p. 132, n. 3 (\emph{[itemque cognoscantur ascensiones]}): In the Arabic text, which is not a little obscure, p. 198, l. 5, \AR{وفي الاقاليم} must be read for \AR{في الاقاليم} of the codex. Plato's version gives no sense. — The author has already discussed the oblique ascensions in ch. XIII, pp. 27–29.\footnote{«And in the climes» for «in the climes».}

p. 132, n. 4 (\emph{ascendentis et paxillus occidentis, et rerum}): That is, of the oblique ascensions.

p. 132, n. 5 (\emph{paxillo medii Caeli cum 27° 53′}): Plato 27° 23′.

p. 132, n. 6 (\emph{in medio Caeli quantitate 2° 54′}): Plato 2° 24′.

p. 132, n. 7 (\emph{quam ascensio recta erit 8° 41′}): Plato 8° 11′.

p. 132, n. 8 (\emph{parte huius differentiae, scilicet 2° 54′}): Plato 2° 24′.

p. 132, n. 9 (\emph{differentia tota, idest 8° 41′}): Plato 8° 11′.

\Nal{133}p. 133, n. 1 (\emph{ut exeant horae sub Terra}): The codex: «above the earth and below the earth».

p. 133, n. 2 (\emph{sicut in anteriore parte libri}): Ch. XIX, p. 32.

p. 133, n. 3 (\emph{temporibus horariis gradus cum ea culminantis}): The codex: «of the degree in which it is». The whole passage, which is corrupt in the codex, I have restored with Plato as guide.

\setcounter{footnote}{0}\NHead{N17a}{Chapter 56}{Chapter 56}

\NalHid{134}\Nal{135}p. 135, n. 1 (\emph{umbras atque azimuth modo memorato deprehende}): The lengths and the azimuths of these shadows, already computed for the latitude of the city of al-Raqqa, are given in the table on fol. 240r. — At the end of the chapter Plato has: «Tabulam etiam ad zenith [i. e. azimuth] horarum Capricorni et Cancri, et ad earum umbras in latitudine triginta sex graduum facimus» (we also make a table for the zenith [that is, the azimuth] of the hours of Capricorn and Cancer, and for their shadows, at the latitude of thirty-six degrees); there follow two small tables, for the latitude of 36° and for the latitude of 38°, which seem to have been computed by some reader of Plato, and which do not agree at all with al-Battānī's table.

\Nal{136}p. 136, n. 1 (\emph{Altitudinem cuius azimuth declinatione caret}): It is the altitude on the prime vertical, which passes through the E–W line; its azimuth is then 0°, for it does not decline from the place from which all the azimuths are counted. — Delambre, p. 57, wrongly explains «c'est-à-dire sans doute l'ombre méridienne» (that is, no doubt, the meridian shadow).

p. 136, n. 2 (\emph{directionem urbis Mekkah, idest azimuth qiblae}): \emph{Qibla} is «the tract of the horizon that stands before the eyes», hence «the place of the horizon in whose direction the temple of Mecca is»; for the Muslims at prayer must turn their faces towards this place (\emph{Qurʾān} II, 139–145).

\NalHid{137}\Nal{138}p. 138, n. 1 (\emph{et per utrumque punctum K}): The codex K, M.

p. 138, n. 2 (\emph{N duc lineam lineae meridianae parallelam;]}): For these words, which I have put in brackets, the codex and Plato have only: «super arcum qui inter eas est NH signa, et super ....» (on the arc that is between them mark NH, and on ....).

p. 138, n. 3 (\emph{ad latitudinem 36° 0′ describuntur}): Fol. 240r. — Cf. p. 135, n. 1.

p. 138, n. 4 (\emph{capite de cognitione umbrae erectae}): Ch. X, pp. 22–23.

\setcounter{footnote}{0}\NHead{N17b}{Chapter 57}{Chapter 57}

p. 138, n. 5 (\emph{triquetri, quae ad perficiendas observationes inserviunt}): Plato's version, as printed and as it stands in the Paris codex 7266, leaves out everything that precedes the description of the quadrant (p. 142); the title of the chapter is: «Cap. LVII et ultimum huius libri, De compositione duorum instrumentorum, videlicet quadrati, et alhidadae sive regularum etc. pro observationibus etc. utilium» (chapter LVII and the last of this book, on the construction of two instruments, namely the quadrant and the alidade or rules, etc., useful for observations, etc.). But Plato's Milan codex, in which this chapter is written in another hand, and that a very bad and scarcely legible one, gives the general considerations and the description of the celestial globe, though with many gaps, as it seems; the title of the chapter is «In perfectione libri» (on the completion of the book).\footnote{Nallino adds in the Addenda (Part I, p. LXXII): the additions of some codices of Plato may be read in the preface, pp. LII–LV.}

\Nal{139}p. 139, n. 1 (\emph{error, licet parvus sit, crescet}): Cf. \emph{Almag.} III, 2 (ed. Halma, vol. I, p. 159).

p. 139, n. 2 (\emph{maiores vel minores fuerint perturbationes illae}): Cf. \emph{Almag.} loc. cit. (ed. Halma, vol. I, p. 155).

\Nal{140}p. 140, n. 1 (\emph{quorum numeri litteris alphabeti}): Which among the Arabs also have a numerical value.

\Nal{141}p. 141, n. 1 (\emph{superficie armillae horizontis ad caput fornicis}): \emph{Qubbat al-arḍ}, «the dome of the earth», or simply \emph{al-qubba}, «the dome» (Italian \emph{cupola}), is the place where the equinoctial circle is cut by the meridian passing through the middle of the inhabited terrestrial hemisphere. Cf. ch. VI, p. 17, l. 22 (and note \emph{\textbf{b}} there).

\Nal{142}p. 142, n. 1 (\emph{In armilla horizontis, in eius triente}): It seems to be an error for «quadrant».

p. 142, n. 2 (\emph{de quo nunc est dicendum}): It is Ptolemy's \Gr{τεταρτημόριον}, \emph{Almag.} I, 11 (ed. Halma, vol. I, pp. 47–49).

p. 142, n. 3 (\emph{et cuius latus duos cubitos}): See n. 3, p. 144.

p. 142, n. 4 (\emph{A centrum ponens, quantitate AB, AC}): For AB, AC the codex ABC.

\Nal{143}p. 143, n. 1 (\emph{alterum in A, alterum in C}): The codex B; likewise in the following line.

p. 143, n. 2 (\emph{Item, prius quam lineam meridianam}): The codex, in whose figure the letter E is read near B and the letter F near D, wrongly adds, as does Plato: «which is the line EF». The meridian line can only be AB, as the author himself says below.

p. 143, n. 3 (\emph{latus AB sit austri}): The codex «of the qibla». AB is the line from north to south.

p. 143, n. 4 (\emph{Haec est imago triquetri}): The triquetrum, or parallactic rule, is always called «alhidada longa» (the long alidade) by al-Battānī. It is Ptolemy's \Gr{ὄργανον παραλλακτικόν}, \emph{Almag.} V, 12 (ed. Halma, vol. I, 328–332).

p. 143, n. 5 (\emph{ut sunt pinnulae astrolabii}): Namely the sights that are part of the alidade (dioptra) of the astrolabe.

p. 143, n. 6 (\emph{Postea has duas regulas}): The codex «sights».

\Nal{144}p. 144, n. 1 (\emph{se polo}): That is, the axis. Cf. note \emph{\textbf{a}} on this chapter.

p. 144, n. 2 (\emph{KM [a} $60^p$\emph{] ad finem} $85^p$): Plato $35^p$.

p. 144, n. 3 (\emph{circulo cuius diametrus 10 cubitos}): The cubits are various; the astronomers use the legal cubit (\emph{dhirāʿ sharʿiyya}), or the common one (\emph{dhirāʿ al-ʿāmma}), or that of the just hand (\emph{dhirāʿ al-yad al-ʿādila}), or the black one (\emph{dhirāʿ sawdāʾ}), containing 24 digits. Its length is 0.493 meters; see what I wrote in \emph{Il valore metrico del grado di meridiano secondo i geografi arabi}, Turin 1893, pp. 23–39 (= \emph{Cosmos di G. Cora}, ser. II, vol. XI, pp. 105–121).

p. 144, n. 4 (\emph{arcum distantiae zenithalis a 90°}): Plato 60°.

p. 144, n. 5 (\emph{altitudo est complementum distantiae zenithalis}): Here Plato's version ends, both in the printed editions and in the Paris codices; in the Milan codex the end had already been made by the title «De compositione alhidadae per quam fiunt observationes» (on the construction of the alidade by which observations are made), which nothing follows.

\setcounter{footnote}{0}\NHead{N18}{The short chapter A}{The short chapter A}

\Nal{145}p. 145, n. 1 (\emph{A.}): With these letters I have marked the short chapters that follow, which are read only in the Arabic text of the Escorial and have no number.

p. 145, n. 2 (\emph{signa ad pristinum ordinem semper reveniunt}): Cf. the table on fol. 157v.

p. 145, n. 3 (\emph{si residuum divisionis 2, 5, 7}): The codex 8.

p. 145, n. 4 (\emph{10, 13, 16, 18}): The codex 19.

p. 145, n. 5 (\emph{21, 24, 26}): The codex 27.

\setcounter{footnote}{0}\NHead{N18a}{The short chapter B}{The short chapter B}

p. 145, n. 6 (\emph{semper annum adde quasi radicem praeteritam}): These words are corrupt in the codex; for \AR{ماصلا}, which gives no sense, I read \AR{ماضيا}, «past». So also p. 146, n. 5.

\Nal{146}p. 146, n. 1 (\emph{summa quoties potes 28 deme}): In this era the signs of the months return in the same order after 28 complete years.

p. 146, n. 2 (\emph{proveniens erit nomen primi diei mensis}): Cf. the table on fol. 158r.

p. 146, n. 3 (\emph{Primus dies aylūl}): That is, of September; cf. ch. XXXII, p. 67, n. 1.

\setcounter{footnote}{0}\NHead{N18b}{The short chapter C}{The short chapter C}

p. 146, n. 4 (\emph{quae «anni Dhū ’l-qarnayn» inscribitur}): Fol. 158v ff.

p. 146, n. 5 (\emph{summae diem semper tanquam radicem praeteritam}): Cf. p. 145, n. 6.

\setcounter{footnote}{0}\NHead{N18c}{The short chapter D}{The short chapter D}

\Nal{147}p. 147, n. 1 (\emph{est a 0° ad 112° 45′}): The codex 112° 44′. — Cf. the tables of the stations, fol. 223v and 224r; but on all the numbers of this chapter, which seems to be spurious, see note \emph{\textbf{a}}.

p. 147, n. 2 (\emph{usque ad finem 247° 15′}): The codex 247° 14′.

p. 147, n. 3 (\emph{dies morans, et 117}): The codex 116.

p. 147, n. 4 (\emph{qua re 399}): The codex 369.

p. 147, n. 5 (\emph{ad finem 235° 55′}): The codex 235° 0′.

p. 147, n. 6 (\emph{dies directus procedit, postea} $25\,\frac{1}{3}$): The codex $24\,\frac{1}{3}$.

p. 147, n. 7 (\emph{itaque fere} $780-\frac{1}{10}$): For 780 the codex has 700 in words, not in letters; but 780 is rightly written above it in numeral letters.

p. 147, n. 8 (\emph{a 0° ad 157° 33′}): The codex 167° 32′.

p. 147, n. 9 (\emph{usque ad finem 202° 27′}): The minutes in the codex 26′.

p. 147, n. 10 (\emph{epicycli} $269\,\frac{1}{6\times 2}$ \emph{dies praegreditur, 4}): The codex, in words, 3.

p. 147, n. 11 (\emph{epicyclum totum} $583\,\frac{2}{3}+\frac{1}{4}$): For 583 the codex, in words, 483.

p. 147, n. 12 (\emph{postea ad finem 215° 20′}): The minutes are lacking in the codex.

\setcounter{footnote}{0}\NHead{N18d}{The short chapter E}{The short chapter E}

\Nal{148}p. 148, n. 1 (\emph{accipe annos integros}): Tropical years are meant, each of which, according to al-Battānī, contains $365^d\,5^h\,46^m\,24^s$.

p. 148, n. 2 (\emph{item locum medium et locum verum}): That is, the mean longitude and the true longitude, at the time of the origin.

p. 148, n. 3 (\emph{Romani [ab aera] collecti continentur, quaere}): See the table on fol. 240r.

p. 148, n. 4 (\emph{dierum in [tabula] sphaerae rectae descriptam}): Fol. 179v ff.

p. 148, n. 5 (\emph{in columnis motuum Lunae et planetarum}): Fol. 239v.

p. 148, n. 6 (\emph{hoc feceris, ea, ut soles, corrige}): That is, determine the true places.

p. 148, n. 7 (\emph{unum diem amittere centesimo sexto}): The codex here and below 166; but 106 is rightly read in ch. LIII, p. 129.

\setcounter{footnote}{0}\NHead{N18e}{The short chapter F}{The short chapter F}

\Nal{149}p. 149, n. 1 (\emph{directionem quam Ptolemaeus}): As it seems, in the \emph{Tetrabiblos} or \emph{Quadripartitum} III, 10 (III, 10–14 of the Latin version printed at Frankfurt in 1622).

p. 149, n. 2 (\emph{gradus ab eo compara arcui seminocturno}): The codex «to twice the nocturnal arc».

p. 149, n. 3 (\emph{primi gradus ab eo compara dimidio}): The codex «twice».

\setcounter{footnote}{0}\NHead{N18f}{The short chapter G}{The short chapter G}

\Nal{150}p. 150, n. 1 (\emph{et apud eas notavimus sinus ascensionum}): Fol. 178r.

\setcounter{footnote}{0}\NHead{N18g}{The short chapter H}{The short chapter H}

p. 150, n. 2 (\emph{praecisam}): Cf. p. 110, n. 7.

p. 150, n. 3 (\emph{Lunae in columnis incrementi et decrementi}): Fol. 194v.

p. 150, n. 4 (\emph{remanet praecessio Lunae [respectu Solis]}): That is, the synodic motion of the moon.

\clearpage\PartOne\NalPart{com}{Nallino’s commentary}{Nallino\9040\031s commentary}\NalOnly{151}\Nal{153}\setcounter{footnote}{0}\ComHead{On chapter 3}{A03}{}{On chapter 3}

\ComPar{A03a}{a}{\Go{la-n9}{pp. 9–10}.}{}

All the propositions on \emph{chords} that the author gives are proved in the \emph{Almagest} I, 9 (ed. Halma, vol. I, pp. 26–37). If we denote the radius by the letter R, they are expressed in our algebraic notation as follows:

\LDisp{(\Gr{α})}{$\displaystyle \text{chord}\,\frac{360^\circ}{6} \quad\text{or}\quad \text{chord}\,60^\circ = R$}

\LDisp{(\Gr{β})}{$\displaystyle \text{chord}\,\frac{360^\circ}{3} \quad\text{or}\quad \text{chord}\,120^\circ = \sqrt{4R^2 - \text{chord}^2\,\frac{360^\circ}{6}}$}

\LDisp{(\Gr{γ})}{$\displaystyle \text{chord}\,(180^\circ - a) = \sqrt{4R^2 - \text{chord}^2\,a}$}

\LDisp{(\Gr{δ})}{$\displaystyle \text{chord}\,\frac{360^\circ}{4} \quad\text{or}\quad \text{chord}\,90^\circ = \sqrt{2R^2}$}

\LDisp{(\Gr{ε})\footnote{In (\Gr{ε}) the print has 2R/4 under the root without the square; the side of the decagon, chord 36° = √(R² + (R/2)²) − R/2, requires the square, which is set here.}}{$\displaystyle \text{chord}\,\frac{360^\circ}{10} \quad\text{or}\quad \text{chord}\,36^\circ = \sqrt{R^2 + \Bigl(\frac{2R}{4}\Bigr)^2} - \frac{2R}{4}$}

\LDisp{(\Gr{ζ})}{$\displaystyle \text{chord}\,\frac{360^\circ}{5} \quad\text{or}\quad \text{chord}\,72^\circ = \sqrt{\text{chord}^2\,\frac{360^\circ}{10} + R^2}$}

\LDisp{(\Gr{η})}{$\displaystyle \text{chord}\,(a - b) = \frac{\text{chord}\,a\ \text{chord}\,(180^\circ - b) - \text{chord}\,b\ \text{chord}\,(180^\circ - a)}{2R}$}

\LDisp{(\Gr{ϑ})}{$\displaystyle \text{chord}\,\frac{a}{2} = \sqrt{\frac{2R - \text{chord}\,(180^\circ - a)}{2} \times 2R}$}

To find the chord of the sum of two arcs, Ptolemy (ed. Halma, vol. I, pp. 32–33), whom our author follows, has nothing like the rule (\Gr{η}), but goes by way of the chord of the supplement\PrNote{1}{153}{Delambre, \emph{Astron. ancienne}, vol. II, p. 39, is mistaken (as Schiaparelli points out to me) in ascribing to Ptolemy the rule \LDisp{}{$\displaystyle \text{crd}\,(p + q) = \frac{\text{crd}\,p\ \text{crd}\,(180^\circ - q) + \text{crd}\,q\ \text{crd}\,(180^\circ - p)}{2R}.$} [\emph{Translator:} The print has − between the two products; Nallino's Addenda et emendanda (Part II, p. XXI) correct it to +, which gives the chord of the sum.]}; \Nal{154}hence \LDisp{(\Gr{ι})\footnote{In (\Gr{ι}) the print has the two products of the numerator in the opposite order, which gives the negative of the chord; they are set here in the order that gives the chord.}}{$\displaystyle \text{chord}\,(180^\circ - [a + b]) = \frac{\text{chord}\,(180^\circ - a)\ \text{chord}\,(180^\circ - b) - \text{chord}\,a\ \text{chord}\,b}{2R}$} \LDisp{(\Gr{κ})}{$\displaystyle \text{chord}\,(a + b) = \sqrt{4R^2 - \text{chord}^2\,(180^\circ - [a + b])}$}

Almost all the historians of mathematics describe the way by which Ptolemy came to compute the chord of 1°; of the most recent, one may consult M. Cantor, \emph{Vorlesungen über Geschichte der Mathematik}, Leipzig 1880 ff., vol. I, pp. 353–355 (or 390–392 of the second edition, of 1894); R. Wolf, \emph{Handbuch der Astronomie, ihrer Geschichte und Litteratur}, Zürich 1890–93, vol. I, pp. 164–165, § 61\emph{b}; A. von Braunmühl, \emph{Vorlesungen über Geschichte der Trigonometrie}, Leipzig 1900 ff., vol. I, p. 21. The error, which F. Woepcke determined with Lagrange's interpolation formula (\emph{Discussion de deux méthodes arabes pour déterminer une valeur rapprochée de sin 1°}, in the Journal de Mathématiques pures et appliquées published by J. Liouville, vol. XIX, 1854, p. 165), is 0.00000009, that is, less than 1/10,000,000; it therefore becomes noticeable only in the thirds, which Ptolemy leaves out of his table of chords. — A value of the sine of 1° nearer the truth was found by Abū l-Wafāʾ (940–998), whose error shows only in the fifths, that is, in the ninth decimal place (sin 30′ = $0^{p}\,31'\,24''\,55'''\,54^{\mathrm{IV}}\,55^{\mathrm{V}}$ instead of $54^{\mathrm{V}}\,47^{\mathrm{VI}}\,16^{\mathrm{VII}}$); see Woepcke, \emph{Recherches sur l’histoire des sciences mathématiques chez les Orientaux}, in the Journal Asiatique, 5th series, vol. XV, 1860, pp. 286–303; Cantor, I, 641–642 (= 703 of the second edition); von Braunmühl, I, 56–57. — According to what Mīram Čelebī (d. 931 H = 1524–25) has handed down to us in his commentary on Ulugh Beg (in Sédillot's French translation, pp. 69–77, note), other, early Arabs, whose names are not known, carried Ptolemy's method through and found a value of the sine of 1° that exceeds the truth by less than 1/100,000,000; for the error is 37/416 (or about 1/11) of Ptolemy's error, since they make sin 1° = $1^{p}\,2'\,49''\,43'''\,13^{\mathrm{IV}}\,5^{\mathrm{V}}\,30^{\mathrm{VI}}$ instead of $11^{\mathrm{IV}}\,14^{\mathrm{V}}\,44^{\mathrm{VI}}$. But had they not deliberately neglected certain small fractions in their computations, they could have found a far better number, whose error would have been 1/64 of Ptolemy's. See Woepcke, \emph{Discussion de deux méthodes} etc., pp. 155–157, 159–167. — Lastly, Ghiyāth al-Dīn\PrNote{1}{154}{Some indeed call him, wrongly, ʿAtāb al-Dīn, reading \AR{عتاب} ʿAtāb for \AR{غياث} Ghiyāth. He died about the year 840 H, 1436–37, as H. Suter, \emph{Die Mathematiker und Astronomen der Araber}, Leipzig 1900, pp. 173–4, no. 429, rightly established; to his arguments one may add that the little work on finding the sine of 1° (which still survives in the Cairo Library) is already praised by Qāḍīzāde al-Rūmī, who died between 840 and 850 H, as Mīram Čelebī relates.} Jamshīd al-Kāshī, in whom other Arabs had probably gone before him, computed sin 1° = $1^{p}\,2'\,49''\,43'''\,11^{\mathrm{IV}}$ correctly and most elegantly, by solving the equation of the trisection of the angle approximately, that is, by expanding the equation of the third degree in a series; his method, handed down to us by Mīram Čelebī, loc. cit., pp. 77–83, was explained by Woepcke, \emph{Discussion}, pp. 167–176, 301–303. See also H. Hankel, \emph{Zur Geschichte der Mathematik im Alterthum und Mittelalter}, Leipzig 1874, pp. 290–293; Cantor, I, 671–672 (= 737 of the second edition); von Braunmühl, I, 73–75.

\ComPar{A03b}{b}{\Go{la-n10}{pp. 10–11}.}{}

The technical word \emph{jayb}, by which the Arabs denote the sine, al-Battānī never mentions, although it was already in common use at the beginning of the ninth century, as appears from the unpublished Latin translation of the astronomical work of Muḥammad ibn Mūsā al-Khwārizmī, made by Adelard of Bath in the twelfth century. For there the Arabic name \emph{elgeib} is kept (with the Arabic article \emph{al} or \emph{el} put before it), and «\emph{elgeib elmustewi} or plane» \Nal{155}[\emph{al-jayb al-mustawī}], that is, the right sine, and «\emph{elgeib elmacus} or diminished»\PrNote{1}{155}{Adelard's error; \emph{maʿkūs} = versed, inverted. The passage was cited by Chasles, \emph{Recherches sur l’astronomie ancienne}, in the Comptes rendus de l’Académie des Sciences, vol. XXIII, session of 2 November 1846, p. 850.}, that is, the versed sine, are named. Likewise Ḥabash, a contemporary of al-Battānī, always uses the word \emph{jayb}. But our author would not take up the word, which is of foreign origin and wholly alien to Greek usage. Not a few historians of mathematics, then, and among the best, are wrong when they ascribe the use of the word \emph{jayb} to our author and think that Plato of Tivoli brought the word \emph{sinus} to Europe with his translations; of the more recent I shall cite only Hankel, p. 280; Wolf, \emph{Handb. der Astron.}, I, 166, § 62\emph{a}; Cantor, I, 632 (= 693 of the second edition), II, 101 and 249. The old Kaestner, however, had already corrected the error, \emph{Geschichte der Mathematik}, Göttingen 1796, vol. I, p. 522; see now M. Koppe, \emph{Die Behandlung der Logarithmen und der Sinus}, Programm des Andreas-Realgymnasium, Berlin 1893, p. 32; von Braunmühl, I, 50. — The word \emph{sinus} occurs only once in Plato of Tivoli's translation: «si autem per has cordas [\emph{sic}] versas arcus scire desideras, si chorda quam habueris minus 60 fuerit, eam de 60 minue, et residui arcum scito, quem de 90 minues, et quod remanserit, erit arcus \emph{sinus} versi» («but if you wish to know the arcs from these versed chords: if the chord you have is less than 60, take it from 60 and find the arc of the remainder; take that from 90, and what remains will be the arc of the versed \emph{sinus}»; fol. 7v of the Nuremberg edition; the passage corresponds to p. 11, ll. 28–30 of my translation). But, as von Braunmühl, I, 50, note 3, rightly judges, the word must be taken for a gloss of Regiomontanus that has crept into the text by mistake.

Since chords are hardly ever used in trigonometric computations, it is no wonder that al-Battānī called the halves of the chords of the double arcs by the name of chords; a similar usage is found among the Indians as early as the fourth century, of whom one reads the following in the notes of Burgess and Whitney on the book entitled \emph{Sūrya-Siddhānta}: «In this passage, the sine is called \emph{jyārdha}, ‘half-chord’; hereafter, however, that term does not once occur, but \emph{jyā} ‘chord’ (literally ‘bowstring’) is itself employed, as are also its synonyms \emph{jīvā}, \emph{māurvikā}, to denote the sine. The usage of Albategnius is the same» (\emph{Translation of the Sūrya-Siddhānta, a text-book of Hindu astronomy, by} E. Burgess, note on ch. II, verse 28, in the Journal of the American Oriental Society, vol. VI, New Haven 1860, p. 201). — Nor should it be passed over that among the Arabs the name of the whole \emph{chord} too comes from the usage of the Indians, as the passage just quoted shows; among the Greeks the chord was called \Gr{ὑποτείνουσα}, «subtending», \Gr{ἡ ἐν τῷ κύκλῳ εὐϑεῖα}, «the straight line in the circle», \Gr{εὐϑεῖα ἐν κύκλῳ μὴ διὰ τοῦ κέντρου οὖσα}, «a straight line in the circle not passing through the center», \Gr{εὐϑεῖα ἐλάττων τοῦ διαμέτρου}, «a straight line smaller than the diameter».

The origin of the technical word \emph{jayb} was explained satisfactorily by Munk, whom F. Woepcke, \emph{Essai sur la propagation des chiffres indiens}, in the Journal Asiatique, 6th series, vol. I, 1863, p. 478, note, and almost all later writers have followed. From the Indian word \emph{jīvā}, chord and sine, which I mentioned a little above, the Arabs, who have no letter \emph{v}, made \emph{jīb} \AR{جيب}; for the Sanskrit \emph{j} is pronounced like the Arabic \emph{j}. But since \emph{jīb} has no meaning in Arabic, while the letters \AR{جيب} can also be read \emph{jayb} without any change to the writing (for in ordinary writing the small signs that show the true pronunciation of the vowels are almost always left out), the Arabs preferred this form of the name, which in their language means not only «the round opening of a garment through which a man's neck and head pass», but also «the fold or pocket made in a garment for carrying small things»; occasionally, but rarely, it also means a man's bosom itself. We have already seen that Adelard of Bath kept the Arabic name \emph{elgeib} in his translations; but his contemporary Gerard of Cremona (1114–1187), in translating the astronomy written by Jābir ibn Aflaḥ, used the word \emph{sinus}, which came into our languages by this route, as Koppe, loc. cit., rightly observed\PrNote{1}{156}{But from the fact that it was Gerard of Cremona, not Plato of Tivoli, who spread the use of this word among us, I do not see how Koppe can call into doubt the origin of the Arabic \emph{jayb} that Munk explained.}. J. Ruska, \emph{Zur Geschichte des «Sinus»} (in the Zeitschrift für Mathematik und Physik, vol. XL, Leipzig 1895, historisch-literarische Abtheilung, \Nal{156}p. 128), cites two Syriac writers of the thirteenth century\PrNote{2}{156}{They belong, then, to a late age not only of Syriac but also of Arabic letters, and not, as von Braunmühl, I, 50, note 1, writes, «in den ersten Zeiten des Mittelalters», to the first times of the Middle Ages.} in whom the technical word \emph{jayb} is always rendered by the Syriac \emph{ʿūbā} \RtoL{\Wd{SY}{ܥܘܒ݁ܐ}}, which means a man's bosom; but he is wrong when he writes: «Die Uebersetzung durch \emph{sinus} ist demnach als richtig durch die syrische Belege gesichert. Die verständigere Uebersetzung aber, welche einen Mann voraussetzt, dem der mathematische Inhalt und dessen klarer Ausdruck wichtiger ist als pedantische Wörtlichkeit, lautet natürlich \emph{chorda} . . . . . Beide Uebersetzungen finden sich vor: die zweite, wie Koppe nachgewiesen hat, bei Plato von Tivoli» («The translation by \emph{sinus} is thus confirmed as correct by the Syriac evidence. The more sensible translation, however, which presupposes a man to whom the mathematical content and its clear expression matter more than pedantic literalness, is of course \emph{chorda} . . . . . Both translations occur: the second, as Koppe has shown, in Plato of Tivoli»). For Plato of Tivoli writes \emph{chorda} not from any striving after a more rational translation (how foreign that was to him and to the other translators of his age, their translations show plainly enough everywhere), but because al-Battānī uses this very word.

That the Arab mathematicians learned from the Indians the terms unknown to the Greeks — the chord, the sine, the right sine (Sanskrit \emph{kramajyā}), the versed sine (Sanskrit \emph{utkramajyā}), the sagitta (Sanskrit \emph{śara} or \emph{ishu}) — can hardly be doubted. To this one may add what the Arab writers relate of the Indian book entitled \emph{al-Sindhind} (that is, the Sanskrit \emph{Brahma-sphuṭa-siddhānta}), which was brought to the caliph at Baghdad in the year 156 H, 773. When all this is weighed, the history of the trigonometric functions can be told as follows. The Indians, moved above all by their use of orthogonal projections (von Braunmühl, I, 31–32), used right and versed sines instead of the chords of the Greeks; they computed them for the twenty-fourth parts of the quadrant, that is, for every 3° 45′, taking a radius of 3438 minutes. Once they had received the first notion of sines from the Indians, and had come to know Ptolemy's books at about the same time, the Arabs rightly understood that it was more convenient and more exact to construct new sines by halving Ptolemy's chords (which are computed for every half degree and a radius of sixty parts). This had already been done before al-Battānī.

\ComPar{A03c}{c}{\Go{la-n11}{p. 11}.}{}

The \emph{interpolation} for finding the sines of arcs that fall between two consecutive arcs of the table is the same as the one found in Ptolemy for computing chords: the change of the sines and of the chords is taken to be proportional to the change of the arcs within the interval of the table, half a degree. What Cantor, I, 355 (= 392 of the second edition), writes of Ptolemy, «ein Beweis für diese angenommene Proportionalität in engem Bereiche ist dagegen nicht vorhanden» («a proof of this proportionality, assumed within a narrow range, is however not given»), may rightly be said also of al-Battānī, of Ḥabash (fol. 18v) and of the other Arabs. More exact interpolations they used only in constructing tables. — Tables of sines for every minute of the quadrant, computed by Ibn Yūnus, survive in the Arabic codex 5752 of the Royal Library of Berlin; Ulugh Beg also computed others.

\emph{Versed sines}, whose use the Indians knew before the Arabs, the author defines: \LDisp{}{$\displaystyle \text{versed sine}\ a = R - \cos a.$}\noindent{}He thought it superfluous to construct a table of them, which on the other hand we find in Ḥabash. At the foot of the page two formulas are given; one is \LDisp{(\Gr{α})}{$\displaystyle \cos a = \sqrt{R^2 - \sin^2 a},$}\noindent{}which follows from the theorem of Pythagoras and, with $R = 1$, corresponds to our familiar rule \LDisp{}{$\displaystyle \cos a = \sqrt{1 - \sin^2 a}.$}\noindent{}The \Nal{157}other, \LDisp{(\Gr{β})}{$\displaystyle \sin \frac{90^\circ - a}{2} = \sqrt{30^{p}\,(R - \sin a)},$}\noindent{}comes from the rule of al-Battānī and of Ptolemy mentioned in note \emph{a} (p. 153), \LDisp{}{$\displaystyle \text{chord}\,\frac{a}{2} = \sqrt{\frac{2R - \text{chord}\,(180^\circ - a)}{2} \times 2R},$}\noindent{}which, when sines are put for chords and $R = 60^{p}$ is taken, becomes \LDisp{}{$\displaystyle \sin \frac{a}{2} = \sqrt{30^{p}\,(R - \cos a)}.$}\noindent{}Why al-Battānī took the complement of \emph{a} in place of \emph{a}, I do not know.

\setcounter{footnote}{0}\ComHead{On chapter 4}{A04}{}{On chapter 4}

\ComPar{A04a}{a}{\Go{la-n12}{p. 12}.}{}

Of the Arabs who measured the \emph{obliquity of the ecliptic} before the year 1000, Ibn Yūnus relates the following in the eleventh chapter of his work\PrNote{1}{157}{P. 222 of the Leiden codex (of which the Paris codex no. 2495 is a most careful copy, keeping the same division of the pages). I compared the passage with the Paris codex 2496 (which gives selected chapters of Ibn Yūnus's work and is written more carelessly), fol. 25r.}: «Between Ptolemy and the authors of the \emph{Tested Tables} (\emph{al-mumtaḥan}) I know of no observations of the obliquity except one made a little after\PrNote{2}{157}{What I have rendered «a little after» is in Arabic \AR{نيف}, that is, «more than two but fewer than ten» [years after].} the year 160 of the Hijra [which began on 18 October 776], whose author gives the obliquity as 23° 31′. As for the value found by the authors of the \emph{Tested Tables}\PrNote{3}{157}{This is the astronomical work that the astronomers of the caliph al-Maʾmūn (reigned 813–833) compiled from their observations under the direction of Yaḥyā ibn Abī Manṣūr.} in observations close to our own age: Yaḥyā ibn Abī Manṣūr, Sanad ibn ʿAlī, al-ʿAbbās ibn Saʿīd al-Jawharī and a group of learned and eminent men (\AR{وطايفة من اهل العلم والفضل}) investigated it in [the quarter called] al-Shammāsiyya of the city of Baghdad, in the time of [the caliph] al-Maʾmūn, and found 23° 33′, as Muḥammad ibn Mūsā al-Khwārizmī in his astronomical work (\AR{في زيجه}) and Muḥammad ibn Kathīr al-Farghānī in his book on the making of the astrolabe report on their authority; and the matter is well known\PrNote{4}{157}{Ibn Yūnus himself confirms this in the introduction to his work (in Caussin, p. 56), saying that in the year 214 H (which began on 10 March 829), 198 of Yazdajird (which began on 28 April 829), Yaḥyā ibn Abī Manṣūr, al-ʿAbbās ibn Saʿīd al-Jawharī, Sanad ibn ʿAlī and others found 23° 33′ in the city of Baghdad. — Al-Zarqālī, in the unpublished Latin translation of the \emph{Canons} or \emph{Toledan Tables}, and the Jew Abraham ibn Ezra (in the second half of the twelfth century) say that Yaḥyā ibn Abī Manṣūr found 23° 33′ 30″; see Delambre, p. 177 (whose codex of the Toledan Tables gave the name in a corrupt form, «Almeon fils d’Albumazar»), and M. Steinschneider, \emph{Études sur Zarkali}, in the Bullettino di bibliografia e di storia delle scienze matematiche e fisiche, vol. XX, 1887–88, p. 87 (where a codex of the Tables is cited that has the name «Jahiben filius Albumasaris»).}. Those who observed at Damascus after the death of Yaḥyā ibn Abī Manṣūr, with the instrument that al-Maʾmūn had ordered to be made when he set out for the land of the Byzantines (\AR{بالالة التي امر باتخاذها المامون حين توجــه الى بــلاد الروم}) — they are Khālid ibn ʿAbd al-Malik al-Marwarrūdhī, Abū l-Ṭayyib Sanad ibn ʿAlī, ʿAlī ibn ʿĪsā\footnote{The print has ʿAlī ibn Mūsā; Nallino's Addenda et emendanda (Part II, p. XXI) correct it to ʿAlī ibn ʿĪsā.} al-Asṭurlābī and others — report that they found the greatest declination of the ecliptic to be 23° 33′ 52″; and the measurement made with this instrument was in the year 201 of Yazdajird» [which began on 27 April 832]\PrNote{5}{157}{He relates the same in the introduction (Caussin, 56); the year there is 217 H (which began on 7 February 832), 201 of Yazdajird.}.

\Nal{158}«Abū l-Ḥasan Thābit ibn Qurra says: I found ancient operations from before Ptolemy which show (\AR{تدل}) that the greatest declination is 23° 35′\PrNote{1}{158}{But in his own works Thābit chose 23° 33′, as appears from Ḥabash, fol. 90v, and Delambre, p. 73.}. Muḥammad ibn Jābir ibn Sinān al-Battānī relates that he found 23° 35′ by his observations. The noble and eminent Abū l-Qāsim ʿAlī ibn al-Ḥusayn ibn Muḥammad ibn ʿĪsā, known as Ibn al-Aʿlam, a man of learning and of outstanding intelligence, says that he measured the greatest declination and, taking the utmost care in the measurement, found 23° 34′ 2″. Abū l-Ḥasan al-Ṣūfī ʿAbd al-Raḥmān ibn ʿUmar relates that he measured the greatest declination and, having carried out the measurement with the greatest accuracy, found 23° 33′ 45″\PrNote{2}{158}{The Paris codex 2496 wrongly writes 23. 35. 45. 38.}; that man held an eminent place in the science of geometrical proofs. Help comes from God.»

Ibn Yūnus, ch. IV (in Caussin, p. 120), says that the value 23° 35′ was chosen in the \emph{Tested Tables}; and al-Farghānī reports the same in ch. V (p. 20 of Golius's edition, fol. 121r of the Paris codex 2504). But Ibn Rusta, who copies the whole of this chapter of his contemporary al-Farghānī, has 23° 33′ for 23° 35′\PrNote{3}{158}{Ibn Rusta, \emph{Kitâb al-Aʿlâk an-Nafîsa VII}, edited by M. J. de Goeje, Leiden 1889, p. 16 [= Bibliotheca Geographorum Arabicorum, vol. VII].}; and 23° 33′ is also read in the Latin translation of al-Farghānī made by John of Seville and printed at Nuremberg in 1537 (fol. 5r). This seems the more probable when one compares what Ibn Yūnus himself relates of the measurement made by the authors of the \emph{Tested Tables}, and what Rabiçag of Toledo writes in his \emph{Libro de las armellas}\PrNote{4}{158}{Book I, ch. IV = \emph{Libros del saber de astronomia del Rey D. Alfonso X de Castilla, copilados, anotados y comentados por D. Manuel Rico y Sinobas}, Madrid 1863–67, vol. II, p. 6. It belongs to the second half of the thirteenth century.}, which is drawn wholly from Arabic sources: «Et sabet que en este nuestro tiempo segund el nostro rectificar. bien se paresció por los rectificamentos antigos et los nuevos. que lo que ha entre ellos [that is, the interval between the pole of the ecliptic and the pole of the equator] non es uno todauia. Et esto es porque Abrachis [= Hipparchus] falló la declinacion que era .XXIII. grados et .LI. menudos. et falláronla los rectificadores [that is, the authors of the Tested Tables] en el tiempo de Memun Abdalla. fiio de Haron Arraxit .XXIII. grados et XXXIII. menudos. Et fallóla Mohamat. fiio de Aben el Bateni [= Muḥammad ibn Sinān al-Battānī] .XXIII. grados et .XXXV. menudos» («And know that in this our time, by our rectifying, it has appeared clearly from the ancient and the new rectifications that what lies between them is not always one. And this is because Abrachis found the declination to be 23 degrees and 51 minutes; and the rectifiers found it in the time of Memun Abdalla, son of Haron Arraxit, to be 23 degrees and 33 minutes; and Mohamat, son of Aben el Bateni, found it to be 23 degrees and 35 minutes»). — Thābit ibn Qurra says the same in the book \emph{On the motion of the eighth sphere, or of access and recess}, which survives in two different Latin translations in the Vatican Library; one (cod. Lat. 4275, f. 84v, col. I) says: «Et eius [that is, of the whole obliquity] summa est 24 graduum secundum quod translatum est ab Indis, et similiter reperit Ptholomeus 23 g. et 51 minut., et consideratores [that is, \AR{اصحاب الممتحن}, the authors of the Tested Tables] invenerunt in tempore Maymonis 23 g. et 33 m.» («and its amount is 24 degrees according to what has been handed down from the Indians, and likewise Ptolemy found 23 degrees and 51 minutes, and the observers found in the time of al-Maʾmūn 23 degrees and 33 minutes»); the other (cod. Lat. 4083, f. 56v, col. II): «pervenit talis declinatio ad 24 gradus secundum quod ab Indis traditum fuit. Ptolomeus quoque invenit eam 23 graduum et 51 mt. Alii autem inspectores post Ptolomeum in partem Mamonis eam 23 graduum 33 minutorum invenerunt»\footnote{The print has «quos» for «quoque» and «tempore» for «partem»; Nallino's Addenda et emendanda (Part I, p. LXXII) correct both.} («this declination reached 24 degrees according to what was handed down by the Indians. Ptolemy too found it to be 23 degrees and 51 minutes. But other observers after Ptolemy, on the side of al-Maʾmūn, found it to be 23 degrees 33 minutes»). — Lastly, it should not be passed over that Thābit ibn Qurra, as we saw in note 1, chose 23° 33′; and so did Qusṭā ibn Lūqā, who died about 910 or 912, in his book on the construction and use of the celestial globe\PrNote{5}{158}{Ch. XXXIV of the Spanish translation (\emph{Libros del saber de astronomia}, vol. I, p. 187), ch. XXX of the unpublished Hebrew translation (in Baldi, \emph{Vite di matematici arabi con note di} M. Steinschneider, Rome 1874, p. 70, note).}. — They would hardly have chosen 23° 33′ had they not found this value in the \emph{Tested Tables}.

\Nal{159}Of those who flourished after the authors of the \emph{Tested Tables}, down to the last years of al-Battānī, we know that the family of the Banū Mūsā\PrNote{1}{159}{Ibn Yūnus, ch. V, in Caussin, p. 152. — One of these Banū Mūsā died in the month of Rabīʿ I 259 H = January 873; on them see Suter, \emph{Die Mathematiker und Astronomen der Araber und ihre Werke}, Leipzig 1900, pp. 20–21, no. 43 (= Abhandlungen zur Geschichte der mathematischen Wissenschaften, part X; supplement to the 45th year of the Zeitschrift für Mathematik und Physik).}, al-Nayrīzī\PrNote{2}{159}{Ibn Yūnus, ch. IV, in Caussin, p. 120. — He died about the year 310 H (922–23); see Suter, p. 45, no. 88.} and the family of the Banū Amājūr\PrNote{3}{159}{Ibn Yūnus, ch. V, in Caussin, p. 152. — They observed in the years 272–321 H (885–933); see Suter, pp. 49–50, no. 99.} found the obliquity to be 23° 35′ by observation. So did, among later astronomers, Abū l-Wafāʾ, in the city of Baghdad, in the year 987 (on the evidence of Delambre, p. 156), and Ibn Yūnus in the year 391 H (which began on 30 November 1000; ch. XI, in Caussin, p. 238; more exactly he had found 23° 34′ 52″). — Many others adopted this obliquity of 23° 35′ in their tables, such as Ḥabash (a contemporary of al-Battānī), al-Kharaqī in his \emph{Muntahā al-idrāk}\PrNote{4}{159}{Laurentian codex (Orient.-Palat. 110), f. 40r (maqāla I, bāb XIV, faṣl I).}, the Hebrew-Spanish Abraham bar Ḥiyya, writing in 1135\PrNote{5}{159}{\emph{Sphaera mundi auctore Rabbi Abrahamo Hispano filio R. Haijae. Osw. Schreckenfuchsius vertit in linguam Latinam, Seb. Munsterus illustravit annotationibus.} Basel 1546, ch. X.}, and his contemporary ʿAbd al-Raḥmān al-Khāzinī\PrNote{6}{159}{Vatican Arabic codex 761, f. 10v and in many places.}; likewise Naṣīr al-Dīn al-Ṭūsī in the books he wrote before the \emph{Īlkhānī Tables}\PrNote{7}{159}{As in the \emph{Tadhkira}, Laurentian codex (Palat.-Orient. 271), f. 38v (bāb II, faṣl IV).}, the Greek Chrysococces in his \emph{Persian Tables}\PrNote{8}{159}{In Ismael Bullialdus, \emph{Astronomia Philolaica}, Paris 1545, part II, p. 224. — Bullialdus thinks that he flourished in the first half of the thirteenth century (loc. cit., p. 213); but Krumbacher, \emph{Geschichte der Byzantinischen Litteratur}, 2nd ed., Munich 1897, says that he lived about the year 1346. [\emph{Translator:} The print has 1545; Bullialdus' \emph{Astronomia philolaica} appeared at Paris in 1645.]}, and lastly, at the beginning of the fourteenth century, al-Jaghmīnī (as appears from pp. 264 and 265). Barhebraeus, or Abū l-Faraj, in his Syriac Astronomy written in 1279, uses round numbers, and so in places he gives the obliquity as 24°\PrNote{9}{159}{This value was known to the Greeks before Eratosthenes; the Indians always used it. — See also below, p. 161, note 3.}; but where he wants more exact numbers he takes it as 23° 35′, as can easily be inferred from his computations of the right and the oblique ascensions (pp. 165–167 of the Syriac text).

Abū ʿAlī al-Ḥasan (that is, Aboul Hhassan), ch. XXIII, pp. 175 and 176, says that the obliquity varies between the limits 23° 33′ and 23° 53′; but in ch. XXIV, pp. 180–187, and in his tables, he adopted 23° 35′.

It should be noted that an error of two minutes in fixing the obliquity is of little consequence in the computations derived from it; for in the right ascensions it can produce a discrepancy only in the seconds of arc\PrNote{10}{159}{[The greatest difference is in the octants, that is, at the right ascensions 45°, 135°, 225°, 315°, where an error of one minute in fixing the obliquity produces an error of 0.217′ (or very nearly 13″) in the right ascension. — Schiaparelli]}; in the oblique ascensions the greatest difference never reaches three minutes of arc (especially since the latitudes that the Arabs had to use were always smaller than 45°); and lastly, in computing the greatest semidiurnal arc of the sun in the lands under Arab rule, the difference can never exceed ten seconds of an hour. Such differences could be neglected in those times.

So that one may judge with what care the Arabs observed the greatest declination of the ecliptic, I have made a small table of the chief observations, using in my computations Bessel's formula, which for \emph{t} years before 1750 is \LDisp{}{$\displaystyle \varepsilon = 23^\circ\,28'\,18.0'' + 0.48368''\,t - 0.00000272295''\,t^2.$}\noindent{}With an asterisk I mark the years of the observations that are certain; \Nal{160}where the year is not known, I have put the epoch of the author's tables, or the year that can be assumed approximately. I have given the errors to the second; but everyone knows that these numbers cannot always be taken absolutely, since sometimes the year of the observation is not known for certain, or the Arab observer deliberately neglected the seconds\PrNote{1}{160}{The small tables that, after Lalande (I think), circulate among our writers (the most careful Houzeau and Wolf not excepted) contain errors whose origin I do not know; for they ascribe to Eratosthenes 23° 45′ 7″, to al-Battānī 23° 35′ 41″, to Ibn Yūnus 23° 34′ 26″, to Ulugh Beg 23° 31′ 48″, to Abū ʿAlī al-Ḥasan (Aboul Hhassan) 23° 33′ 45″!}.

{\small\LTab{@{}p{40mm}lrrrr@{}}{\emph{Observers} & \begin{tabular}[b]{@{}c@{}}\emph{Place of the}\\\emph{observation}\end{tabular} & \emph{Year} & \begin{tabular}[b]{@{}c@{}}\emph{Obliquity}\\\emph{observed}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{True (mean)}\\\emph{obliquity}\end{tabular} & \emph{Error} \\
\midrule
Eratosthenes & Alexandria & 230 BC & 23° 51′ 20″ & 23° 43′ 45.01″ & + 7′ 35″ \\
Hipparchus\PrMark{2} & Rhodes & 130 BC & 23 51 20 & 23 42 56.62 & + 8 23 \\
The authors of the Tested Tables\PrMark{3} & Baghdad & * 829 & 23 33 & 23 35 41.16 & − 2 41 \\
Other astronomers of the caliph al-Maʾmūn & Damascus & * 832 & 23 33 52 & 23 35 39.71 & − 1 48 \\
Banū Mūsā & Baghdad & 860 & 23 35 & 23 35 26.32 & − 0 26 \\
al-Battānī & al-Raqqa & 880 & 23 35 & 23 35 16.74 & − 0 17 \\
Ibn al-Aʿlam & Baghdad? & 960 & 23 34 2 & 23 34 37.92 & − 0 36 \\
ʿAbd al-Raḥmān al-Ṣūfī & Baghdad? & 965 & 23 33 45 & 23 34 35.50 & − 0 50 \\
Abū l-Wafāʾ & Baghdad & * 987 & 23 35 & 23 34 25.46 & + 0 35 \\
Wayjan ibn Rustam al-Kūhī\PrMark{4} & Baghdad & * 988 & 23 51 1 & 23 34 24.98 & + 16 36 \\
Ibn Yūnus & Cairo & * 1001 & 23 34 52 & 23 34 18.74 & + 0 33 \\
Alfonsine Tables\PrMark{5} & Toledo & 1250 & 23 32 29 & 23 32 19.16 & + 0 10 \\
Naṣīr al-Dīn al-Ṭūsī\PrMark{6} & Marāgha & 1270 & 23 30 & 23 32 9.49 & − 2 9 \\
Ibn al-Shāṭir & Damascus & 1363 & 23 31 & 23 31 24.78 & − 0 24 \\
Ulugh Beg & Samarqand & 1437 & 23 30 17 & 23 30 49.13 & − 0 32 \\}}\PrText{2}{160}{Ptolemy, in the year 140, keeps the same value; his error is therefore + 10′ 10″. The error of Theon, who wrote about the year 360, is + 12′ 1″.}\PrText{3}{160}{If 23° 33′ 30″ is admitted, as some say (see p. 157, note 4), the error becomes − 2′ 11″. [\emph{Translator:} The print refers to «p. 6, note 3»; Nallino's Addenda et emendanda (Part II, p. XXI) correct the reference to p. 157, note 4.]}\PrText{4}{160}{According to the passage of Ibn al-Qifṭī that Casiri, \emph{Bibliotheca Arabico-hispana Escurialensis}, Madrid 1760–70, vol. I, p. 441, and Sédillot, in the preface to the text of Oloug Beg, pp. LII–LIII, cite. The codex of Ibn al-Qifṭī kept at Rome in the Library of the Accademia dei Lincei gives the same reading.}\PrText{5}{160}{So in many places in the \emph{Libro de las taulas alfonsies} (\emph{Libros del saber de astronomia}, vol. IV) and in the \emph{Libro del quadrante para rectificar} (ibid., vol. III, pp. 296–297).}\PrText{6}{160}{According to Sédillot's note on the text of Oloug Beg, p. 63; the passage he cites is found on f. 105r of the Florence codex of these same \emph{Īlkhānī Tables}. The first declinations (ff. 120r–121r) and the second (ff. 121v–122v) are computed with this value.}

The author's words, p. 12, ll. 14–24, fully confirm what I had already said in note 9, p. 5: \Nal{161}that al-Battānī could by no means have inferred a \emph{continuous} decrease of the obliquity of the ecliptic from the uncertain observations of the Greeks. How could he have argued it, when from Eratosthenes to Theon, that is, over an interval of about 600 years, all the Greeks always say they found 23° 51′ 20″?

To the later Arabs, who could compare many good observations with one another, the hypothesis of a continuous decrease was not unknown, although the small discrepancies could have been put down to errors of the observers and of the instruments. Indeed, we read the following in the astronomical book entitled the Sanjarī (\emph{al-zīj al-sanjarī}), which Abū Manṣūr ʿAbd al-Raḥmān al-Khāzinī wrote about the year 520 H (1126)\PrNote{1}{161}{Vatican Arabic codex no. 761, in the third chapter (\emph{bāb}) of the preface, f. 10v.}: «In [fixing] the obliquity of the ecliptic there are many discrepancies, about whose cause opinions differ. The most likely of all is that they arise only from the refraction of the rays (\AR{وغالب الظنّ ان سببه انعطاف الشعاع دون سايره}), so that, when the latitude of two observers is one and the same, the same obliquity appears to both. The greatest declination is 24° 0′ with the Indians, 23° 51′ with Ptolemy and Hipparchus, 23° 35′ with the authors of the Tested [Tables] and al-Battānī, 23° 33′ with some of the moderns (\AR{بعض المحدثين}). Because of these discrepancies, and because of the irregularity in the motion of the fixed stars, some thought fit (\AR{ظهر لبعضهم}) to posit a motion in the space between the two spheres, that of the universe and that of the fixed stars, which would complete the whole circle every 1285 (\AR{١٢٨٥}) solar years, and whose poles, like the poles of the fixed stars too, would not lie on the axis of the universe; so that the poles of the signs of the zodiac would approach the equators or recede from them, and the motion of the fixed stars would be quickened or slowed, in a way that it would take too long to set out now. But since the obliquity is 23° 35′ with most [authors], we shall use this value in our reckonings, as one rightly accepted (\AR{استعملناه في الاعتبار مُسلما})». — Naṣīr al-Dīn al-Ṭūsī, in his Memorandum of what is chiefly to be remembered in astronomy\PrNote{2}{161}{\emph{Al-Tadhkira fī ʿilm al-hayʾa}, in the fourth chapter (\emph{faṣl}) of the second section (\emph{bāb}), ff. 38r–39r of the codex of the Laurentian Library, which also contains the commentary of Qāḍīzāde. — A French summary of the passage is given by Carra de Vaux, \emph{Les sphères célestes selon Nasîr-eddîn Attûsî}, at the end of P. Tannery's \emph{Recherches sur l’histoire de l’astronomie ancienne}, Paris 1893, p. 346.}, relates the following: «The total declination found by the ancient and by the more recent observations is not one and the same; the value the ancients found is greater than the one the more recent have measured. What a more recent observer found is sometimes taken to be less than what an earlier one found, the greatest value found not reaching 24°\PrNote{3}{161}{The Indian astronomers always have 24°. — Qāḍīzāde remarks on this passage: «Some think that the sages of the Indians found it [24°], and that this same value was very well known in the time of Euclid, which is why [Euclid] in his book, after computing the side of the hexagon inscribed in a circle, derived the side of the pentadecagon inscribed in a circle, since 24 is the fifteenth part of the circumference». — So too Quṭb al-Dīn Maḥmūd al-Shīrāzī, \emph{al-Tuḥfa al-shāhiyya}, f. 5v: «Some think that all the Indians agree on this value [24°], and that 24° was the obliquity in the time of Euclid; which is why he derived the side of the pentadecagon in his book, since 24 is the fifteenth part of the circumference». — Strange enough that some saw the obliquity of the ecliptic foreshadowed in the fifteenth and sixteenth propositions of the fourth book of Euclid, on inscribing regular hexagons and pentadecagons in a circle! [\emph{Translator:} Nallino's Addenda et emendanda (Part II, pp. XXI–XXII) trace this story to Heron of Alexandria's commentary on Euclid, as quoted by al-Nayrīzī, and cite Proclus and, after Eudemus, Theon of Smyrna, who give the distance between the two poles as the side of the fifteen-sided polygon, 24°; the Addenda are translated with Part II.]}, while the least does not go below 23° 1/2 + 1/(2 × 10) [= 23° 33′]\PrNote{4}{161}{Qāḍīzāde: «So at the time this book was written; but afterwards the author himself, with the new observations that he set up [in the city of] Marāgha, found 23° 30′, which is the least value found so far». And in fact Naṣīr al-Dīn adopted the obliquity 23° 30′ in his \emph{Īlkhānī} tables.}. Most (\AR{الجمهور}) set it at 23° 1/4 + 1/3 [= 23° 35′]. Because of these discrepancies some have thought that the ecliptic moves in latitude and approaches the equator; if this were true, another sphere would have to be posited that carries the zodiac with such a motion. If the ecliptic moved, it could complete the circle; or it could not complete it, but reach a certain limit from which it would afterwards turn back. \Nal{162}Any such limit could lie after the two falls of the ecliptic onto the equator, or at the time of the second fall, or between the two falls; and this last [in three ways, namely] after half the circle has been completed, or exactly at the half circle, or before the semicircle is completed. Lastly, the ecliptic could also not reach the space between the two falls, if it is thought to turn back either at the time of its first fall onto the equator or before it. There are, then, eight hypotheses. By the first five, the two halves of the zodiac, the northern and the southern, would exchange places, together with their properties; and by three of these [five], each half of the zodiac would [at times] fall onto each half of the equator. By the first seven hypotheses, a half of the ecliptic would coincide with the half of the equator nearest to it; whenever this happened, days and nights would be equal in all places of the earth, and the different seasons of the year would fail. By the last [that is, the eighth] hypothesis\PrNote{1}{162}{By which the ecliptic is thought never to coincide with the equator.}, however, there would follow only an increase or a decrease in the altitudes [of the sun] and in the lengths of the days and the nights».

Quṭb al-Dīn Maḥmūd al-Shīrāzī, who died in the month of Ramaḍān 710 (February 1311), says in his \emph{al-Tuḥfa al-shāhiyya} (ff. 5v–6r) that no definite rate of decrease is found among the different values of the obliquity measured at different times.

Those who have written the history of astronomy say that in the second half of the sixteenth century some first recognized the continuous decrease of the obliquity, such as Ignazio Danti in his \emph{Trattato dell’Astrolabio}, Florence 1569, though many others of that age called it into doubt; that Tycho Brahe (1546–1601) inferred it from the changed latitudes of the stars; and that, lastly, Euler (1707–1783) proved it by the laws of celestial mechanics.

\ComPar{A04b}{b}{\Go{la-n12}{p. 12, ll. 27–32}.}{}

The rule for finding the \textbf{declination} of the \emph{sun}, or of any degree of the ecliptic, follows from Ptolemy's construction, \emph{Almag.} I, 12 (ed. Halma, vol. I, pp. 56–58). Let \Gr{ε} be the obliquity of the ecliptic, \Gr{δ} the declination of the given degree, L the longitude of the sun or of the given degree; by the well-known theorem of Menelaus Ptolemy proves \LDisp{}{$\displaystyle \frac{\text{chord}\,180^\circ}{\text{chord}\,2\varepsilon} = \frac{\text{chord}\,180^\circ}{\text{chord}\,2\delta} \times \frac{\text{chord}\,2L}{\text{chord}\,180^\circ}.$}\noindent{}Since chord 180° is the diameter (2R), if sines are used instead of chords, there results \LDisp{}{$\displaystyle \frac{2R}{2\sin\varepsilon} = \frac{2R}{2\sin\delta} \times \frac{2\sin L}{2R},$}\noindent{}whence al-Battānī's formula\PrNote{2}{162}{With Ptolemy and al-Battānī the radius is of sixty parts; in our trigonometric formulas, on the other hand, $R = 1$ is taken, so that in our usage the author's rule becomes $\sin\delta = \sin L \sin\varepsilon$.} \LDisp{}{$\displaystyle \sin\delta = \frac{\sin L\,\sin\varepsilon}{R}.$}

\ComPar{A04c}{c}{\Go{la-n13}{p. 13, ll. 15–18}.}{}

Nothing like this is read in Ptolemy, but it is found in Theon's \emph{Canon}, ed. Halma, vol. I, p. 54: «For when the sun is between 1° and 90° we shall say that it is descending towards the north [\emph{sic}, \Gr{βοῤῥᾶν κατιέναι}]; when between 91° and 180°, that it is descending to the south; between 181° and 270°, that it is ascending towards the south [\emph{sic}, \Gr{νότον ἀνιέναι}]; \Nal{163}between 271° and 360°, that it is ascending to the north». Likewise in the tables of the declinations of the sun, under the columns of the degrees of the ecliptic, Theon, I, 144, writes:

{\small\LTab{ll}{From 0° to 90°: & \Gr{Βοῤῥαῖος καταβαϑμός}, northern descent. \\
From 90° to 180°: & \Gr{Νότιος καταβαϑμός}, southern descent. \\
From 180° to 270°: & \Gr{Νότιος ἀναβαϑμός}, southern ascent. \\
From 270° to 360°: & \Gr{Βοῤῥαῖος ἀναβαϑμός}, northern ascent. \\}}

As in al-Battānī, we read in the \emph{Libro de las taulas alfonsies}, ch. XX (\emph{Libros del saber de astronomia}, vol. IV, p. 136): «et si el logar fuer de un grado fata tres signos. el sol es suuiente en septentrion. et si fuer de tres signos fata .VI. es decendiente en septentrion. et si fuer de .VI. signos fata .IX. es decendiente en mediodía. et si fuer de .IX. signos fata .XII. es suuiente en mediodía» («and if the place is from one degree to three signs, the sun is ascending in the north; and if it is from three signs to six, it is descending in the north; and if it is from six signs to nine, it is descending in the south; and if it is from nine signs to twelve, it is ascending in the south»).\footnote{Nallino's Addenda et emendanda (Part I, p. LXXII) add to this note that Theon's strange definitions are found also in the Astrologia of Vettius Valens, and that Julian of Laodicea agrees with al-Battānī's usage; the Addenda are translated with Part I's front matter.}

\setcounter{footnote}{0}\ComHead{On chapter 5}{A05}{}{On chapter 5}

\ComPar{A05a}{a}{\Go{la-n13}{pp. 13–14}.}{}

The computation of the \emph{right ascension}. Let \Gr{δ} be the declination of the given degree of the ecliptic, \emph{\Gr{α}} its right ascension, \Gr{ε} the obliquity of the ecliptic; Ptolemy, \emph{Almag.} I, 13 (ed. Halma, vol. I, pp. 60–61), proves by the theorem of Menelaus \LDisp{}{$\displaystyle \frac{\text{chord}\,2\alpha}{\text{chord}\,180^\circ} = \frac{\text{chord}\,2\delta}{\text{chord}\,(180^\circ - 2\delta)} \times \frac{\text{chord}\,(180^\circ - 2\varepsilon)}{\text{chord}\,2\varepsilon}.$}\noindent{}Using sines instead of chords, one derives \LDisp{}{$\displaystyle \frac{2\sin\alpha}{2R} = \frac{2\sin\delta}{2\cos\delta} \times \frac{2\cos\varepsilon}{2\sin\varepsilon},$}\noindent{}whence al-Battānī's formula \LDisp{}{$\displaystyle \sin\alpha = R\,\frac{\sin\delta\,\cos\varepsilon}{\cos\delta\,\sin\varepsilon}.$}\noindent{}Ḥabash, who lived in the same age as al-Battānī, had constructed tables of tangents and cotangents (taking a radius of 60 parts), and so could teach in his work (fol. 88r), more briefly\footnote{The print has sin \Gr{α} = R tg \Gr{δ} cotg \Gr{ε}; Nallino's Addenda et emendanda (Part II, p. XXIV) correct it to tg \Gr{δ} cotg \Gr{ε} : R, which is right when the sine and the tangents are all taken to the radius R.}, \LDisp{}{$\displaystyle \sin\alpha = \frac{\operatorname{tg}\delta\,\operatorname{cotg}\varepsilon}{R}.$}

\ComPar{A05b}{b}{\Go{la-n14}{p. 14, ll. 10–12}.}{}

[Now that the computation of the right ascensions of any point of the ecliptic is known, the author wants to show how the time of the culmination of those points is found, that is, the degree of the celestial equator that rises from the horizon of the given city at the time of the culmination.

\LFig{\begin{tikzpicture}[x=0.9935pt,y=-0.9935pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (133.00,131.00);
\draw[line width=1.33pt] (73.18,73.82) circle[radius=55.19];  % the horizon FENO
\draw[line width=1.43pt] (73.48,18.63) -- (72.91,129.02);  % the meridian PN
\draw[line width=1.32pt] (17.99,74.26) arc[start angle=-133.17,end angle=-46.98,radius=80.78];
\draw[line width=1.45pt] (26.84,103.81) arc[start angle=174.32,end angle=287.76,radius=65.65];
\draw[line width=1.29pt] (73.03,105.86) arc[start angle=51.05,end angle=-37.72,radius=62.13];
\fill plot[smooth cycle,tension=0.5] coordinates {(74.06,73.44) (73.77,74.15) (73.06,74.44) (72.35,74.15) (72.06,73.44) (72.35,72.73) (73.06,72.44) (73.77,72.73)};  % the dot of the zenith Z on the meridian
\fill plot[smooth cycle,tension=0.5] coordinates {(68.91,109.18) (68.72,109.62) (68.28,109.81) (67.84,109.62) (67.65,109.18) (67.84,108.74) (68.28,108.55) (68.72,108.74)};  % the full stop after P
\node at (73.25,12.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.64pt}{7.99pt}{N}};
\node at (68.28,30.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.46pt}{7.51pt}{X}};
\node at (85.19,37.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.93pt}{8.46pt}{C}};
\node at (67.08,47.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.36pt}{7.39pt}{M}};
\node at (90.62,60.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.36pt}{7.63pt}{R}};
\node at (42.68,66.44) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.72pt}{9.66pt}{♈}};
\node at (9.77,73.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.42pt}{7.75pt}{E}};
\node at (66.32,73.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.95pt}{7.39pt}{Z}};
\node at (133.14,75.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{7.15pt}{O}};
\node at (18.20,106.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.50pt}{7.99pt}{F}};
\node at (65.47,107.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.84pt}{7.87pt}{P}};
\end{tikzpicture}}

Let the celestial sphere be projected onto the plane of the horizon FENO of the given city; let P be the pole, PN the meridian, EMO the equinoctial circle, {♈} the beginning of Aries, F{♈}C the ecliptic, F the ascendant, C the beginning of Capricorn, PC the solstitial colure. Necessarily {♈}R, that is, the arc of the celestial equator cut off between the point {♈} of the vernal equinox and the point R of the solstitial colure, is of 90 degrees; likewise the arc EM, cut off by the horizon and the meridian, must always be 90°. Clearly, then, at any time E{♈} = MR. — Let X be the point of the ecliptic whose time of culmination we want to know; XC will be its longitude counted from the beginning of Capricorn, MR its right ascension from the winter solstitial colure. \Nal{164}Since we have seen that MR equals E{♈} (which is the oblique ascension corresponding to the arc {♈}F of the ecliptic), the number of degrees contained in the arc MR will equal the degree of the equator then rising from the horizon; and this in all places of the earth. The computation of the arc MR, since XC is given, reduces very easily to the computation of the arc M{♈} when X{♈} is given, which is the problem al-Battānī solved a little before. So the author's «one and the same number» means that at any time and in any place of the earth there holds the relation

\LCenter{right ascension of the culminating degree X of the ecliptic, counted from the colure of Capricorn = oblique ascension of the rising degree F of the ecliptic,}

that is,

\LCenter{90° + right ascension of the culminating degree, counted from the beginning of Aries = oblique ascension of the rising degree.}

Al-Battānī's tables of right ascensions, fol. 179v–181r, therefore count the ascensions from the colure of Capricorn, not, as is the common usage of the Greeks and our own, from the beginning of Aries. In this way, to give an example, one learns at once from the tables that the end of the tenth degree of Pisces (that is, 340° from the beginning of Aries) culminates at the same time as the point of the equinoctial circle that is 71° 34′ from the vernal equinox rises. — Schiaparelli.]

Ḥabash always counts the right ascensions from the beginning of Aries, as the other Arab astronomers published so far usually do; Abū ʿAlī al-Ḥasan, however (Aboul Hhassan, ch. XXXII, pp. 218–227 and in the tables), follows al-Battānī's usage. Ibn Yūnus (on the evidence of Delambre, p. 122) made a double table of right ascensions, counting them both from the beginning of Aries and from the solstitial colure of Capricorn; and so did Ulugh Beg (Oloug Beg, p. 67 of the text, 93 of the translation, in ch. VII of the second part), who afterwards uses the ascensions counted from the winter solstitial colure in the astrological computations of the direction of the significator (p. 161 of the text, 214 of the translation) and of the projection of the rays (p. 158 of the text, 210 of the translation), in which it is more convenient to take the distances from the solstitial colure than from the equinoctial one. Tables of right ascensions beginning from the winter solstitial colure, for every minute of the ecliptic, were also constructed by ʿAbd al-Qādir ibn Muḥammad al-Fayyūmī, who died in 1022 H (1613–14); they are kept in the Cairo Library; see Suter, \emph{Die Mathematiker und Astronomen der Araber}, p. 193, no. 479.

The oblique ascensions, on the other hand, are always counted from the beginning of Aries.\footnote{Nallino's Addenda et emendanda add to this note further tables of right ascensions counted from the beginning of Capricorn (Part I, p. LXXII: al-Khāzinī, Kūshyār ibn Labbān, al-Zarqālī, Ibn al-Musharraf, al-Akhṣāṣī; Part II, p. XVII: Theon's tables, and later Arabic manuscripts that call them «the ascensions of the culmination» or «the ascensions of the Cupola»); the Addenda are translated with the front matter of the two parts.}

\setcounter{footnote}{0}\ComHead{On chapter 6}{A06}{}{On chapter 6}

\ComPar{A06a}{a}{\Go{la-n17}{p. 17, ll. 10–11}.}{}

Plato wrongly has 3500. — Those ancients, then, reckoned the degree of the earth's circumference at 75 miles; the 65 (in Plato 85) that are read at the end of the chapter seem to be an error, as I said on p. 19, note 8. Such a degree is of Graeco-Syrian origin. The Roman mile (1479.5 meters) contains seven \emph{philetaerian} stadia (213.048 m), which were in very wide use in Egypt and Syria in the decline of the Roman empire. The Graeco-Syrian writers believed that the stadia of which Ptolemy gives 180,000 to the circumference of the earth were philetaerian; they therefore held that the equator of the earth contains 27,000 miles, and the degree 75 miles. Some Arabs, however, confusing the Roman miles with the Arabic ones (1973 m), took over the numbers of the Syrian writers without change. \Nal{165}Compare what I discussed in \emph{Il valore metrico del grado di meridiano secondo i geografi arabi}, in Guido Cora's \emph{Cosmos}, vol. XI, Turin 1892, pp. 50–53 (= pp. 9–11 of the offprint); add that Jacob of Edessa, who died in 708 or 710, writes in his Syriac \emph{Hexaemeron} that some make the degree 90 miles, others 75 (A. Hjelt, \emph{Études sur l’Hexaméron de Jacques d’Édesse}, Helsingfors 1892, p. 20).

Al-Battānī does not mention the measurement of a degree of the meridian that Arab astronomers carried out in the reign of al-Maʾmūn (813–833) between the cities of Palmyra (Tadmur) and al-Raqqa, and in the plain of Sinjār (in Mesopotamia). They had found that, between about 35° and 36° of latitude, the degree is 56 2/3 Arabic miles, that is, 111,814.67 m; their error was therefore only 877 meters. See what I wrote, loc. cit., pp. 53–63, 105–121\footnote{The print has 195–121.} (= pp. 12–39 of the offprint).

\ComPar{A06b}{b}{\Go{la-n17}{p. 17, l. 22}.}{}

The Indians held that the island of \emph{Laṅkā} (Taprobane, today Ceylon), placed on the equator, occupied the middle place in the longitude of the earth; the Arabs, not rightly understanding the Indian tradition, held that the central meridian of the earth passed through an island known by no name and lying on the equator between India and Ethiopia. The place where the central meridian cuts the equator they called \emph{qubbat al-arḍ}, «the dome of the earth», as the author says, or simply \emph{al-qubba}, «the dome, the cupola»; whence the corrupt word \emph{Catha} in the old Latin translation of the astrology of ʿAlī ibn Abī l-Rijāl\PrNote{1}{165}{\emph{Albohazen Haly filii Abenragel, De iudiciis astrorum libri octo, doctorum aliquot virorum opera in Latinum sermonem conversi, postremo a barbarie vindicati et puritati linguae donati, per Antonium Stupam.} Basel 1571, book VIII, ch. 8, p. 374.}.

It was also known by the name \emph{qubbat Uzayn} (or \emph{Azīn} \AR{ازين}); for the Indians held that the first meridian of the island of Laṅkā passed through the city of \emph{Ujjayinī}, very famous among them (Ptolemy's \Gr{Ὀζήνη}, today Ujjain \AR{اجين} in the province of Mālwa in central India, 75° 51′ 45″ E of Greenwich, 23° 11′ 10″ N), which flourished greatly in trade in the first three centuries of the Christian era and was perhaps the chief seat of astronomical studies in India. The Arabs mostly confused \emph{Uzayn} or \emph{Azīn} (for, with the signs of the vowels left out as usual, \AR{ازين} can be read either way) with the island of Laṅkā itself, and put it on the equator; later writers, leaving out a dot in the writing, pronounced it \emph{Arīn} (\AR{ارين}), whence \emph{Arin}, \emph{Arim}, \emph{Arym} in our writers of the Middle Ages. Read the excellent discussion of Reinaud, \emph{Introduction générale à la Géographie d’Aboulféda}, Paris 1848, pp. CCXXXVI–CCLIV; of the Arabs, al-Bīrūnī above all should be consulted (\emph{India}, pp. 158–159 of the text, vol. I, pp. 306–308 of the English translation).

\ComPar{A06c}{c}{\Go{la-n17}{p. 17, ll. 22–27}.}{}

I noted already in the translation that lines 7–25 are read in the same words in al-Masʿūdī, \emph{Prairies}, vol. I, pp. 179–181, who ascribes them to «the sages» (\emph{al-ḥukamāʾ}); al-Battānī, on the other hand, to anonymous «ancients» (see l. 3). We shall see in note \emph{d} that the first source of this sixth chapter is Graeco-Syrian. Our author reports what he has received, neither approving nor disapproving it, as in ch. L (pp. 120–123) on the distances and the sizes of the celestial spheres and bodies; it is strange, all the same, that he did not reject the two gross errors of these lines. \Nal{166}[For the area of a spherical quadrilateral bounded by two parallels and two meridians is not found by multiplying the angular extent in latitude by the angular extent in longitude, since the degrees of one parallel, in linear measure, necessarily differ from the degrees of another. But even if one could compute areas as the author says, the computation would be wrong: half the circumference ought to be multiplied not by a sixth of the whole 360°, but by a third of the 180° that the latitude spans from pole to pole, so that the area found would be not 1/12 but 1/6 of the earth\PrNote{1}{166}{The error is read again on p. 19, l. 21.}. — The area of the spherical zone between the equator and the parallel of 60° is to the whole sphere as the sine of 60° is to the diameter; so half that zone will be to the whole sphere as the sine of 60° (that is, ½√3, or 0.8660) to twice the diameter (that is, 4, the radius being taken as 1). Instead of 0.8660 : 4, or 0.2165 : 1, those ancients found 1 : 12, or 0.0833 : 1, which is nearly three times less than the truth. — Schiaparelli.]

\ComPar{A06d}{d}{\Go{la-n17}{pp. 17–19}.}{}

\emph{The description of the seas and the lands.} — In the translation I have already pointed out, in their places, the Arab authors who drew from the same unknown source from which al-Battānī took his information; and I said that our author's passage had already been edited and translated into French by Reinaud. It remains to inquire what this common source is.

The oldest of all the Arab writers who tell such things about the seas in their books still extant today are Ibn Rusta, who wrote between the years 285 and 300 H (898–913), and Qudāma ibn Jaʿfar, who died in the year 337 H (which began on 10 July 948); al-Kharaqī, on the other hand, as we shall see below, says that he borrowed his information from al-Jayhānī (who wrote a little after 301 H, 913–14) «and other sages». All of them, therefore, belong to the age of our author. But a passage of al-Masʿūdī, \emph{Tanbīh}, p. 51, sheds more light for us; for of the Indian sea he tells the following: «According to those who have applied themselves to measuring and depicting the earth by its places in astronomical longitudes and latitudes, the length of this sea from east to west comprises 8000 miles; its breadth to the north 2700, and [also] 1900 is said. So Ptolemy reports, and others who lived before and after him; the last who has attained these things in Islam is Yaʿqūb ibn Isḥāq al-Kindī, in his epistle on the seas and their ebb and flow, and his pupil Aḥmad ibn al-Ṭayyib in his epistle on the uses of the seas, the mountains and the rivers». Al-Masʿūdī mentions the same men in the \emph{Prairies}, vol. I, p. 276, where he speaks of the breadth of the sea of the Byzantines\PrNote{2}{166}{Elsewhere (\emph{Prairies}, I, p. 256), speaking again of the sea of the Byzantines, he cites al-Battānī: «Many authors of astronomical tables, among them Muḥammad ibn Jābir al-Battānī and others, say in their astronomical works that its length is 5000 miles, and that its breadth varies from 800 to 700 and 600 miles».}. In this way we reach a time before the age of al-Battānī; for al-Kindī, who had ordered a translation of Ptolemy's Geography to be made for himself\PrNote{3}{166}{See my \emph{al-Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo}, p. 6, note 10 (Memorie della R. Accademia dei Lincei, Classe di scienze morali, 5th series, vol. II, 1894).}, died about the year 260 H (which began on 26 October 873); his pupil Aḥmad ibn al-Ṭayyib al-Sarakhsī in the year 286 (which began on 16 January 899).

Consider now that the degree of 75 miles comes from the Graeco-Syrian writers, as I showed in note \emph{a}; add what I shall prove in the second part of this work\PrNote{4}{166}{I have already set this out in my little work \emph{Le tabelle geografiche d’al-Battânî tradotte ed annotate}, Turin 1898, p. 3 (= Guido Cora's \emph{Cosmos}, 2nd series, vol. XII, p. 163).}, namely that unmistakable Syriac traces are to be recognized in al-Battānī's tables of the longitudes and latitudes of cities: it will not be a rash conjecture that the early Arabs received that geographical information and those measures of the seas from the Syrians. \Nal{167}And the conjecture becomes quite certain, since in fact all these measures are found already in the famous Syriac writer Jacob of Edessa\PrNote{1}{167}{He was born about 633 and died in 708 or 710. The geographical part is read in Syriac and in Latin in A. Hjelt, \emph{Études sur l’Hexaméron de Jacques d’Édesse, notamment sur ses notions géographiques contenues dans le 3me Traité}, Helsingfors 1892.}.

If we now ask whence the Graeco-Syrians collected all this, we can only agree with the words of al-Masʿūdī quoted above, that it takes its first origin from Ptolemy's \emph{Geography}. Let the miles be turned into degrees, taking the degree as 75 miles and making no distinction between the degree of the meridian and the degrees of the parallels (an error which, as we saw in note \emph{c}, those authors had already made): everything will be found to agree perfectly with Ptolemy's map. It is surprising that Reinaud\PrNote{2}{167}{In the book I cited on p. 17, note 1.} and Lelewel\PrNote{3}{167}{J. Lelewel, \emph{Géographie du moyen âge}, Breslau 1852, vol. I: Cartes de géographes, pp. 36–38.} not only did not recognize this but at times denied it. For the former, considering the reading of the codex that gives the Indian sea 1900 (instead of 900) miles of breadth beyond the equator, writes on p. CCLXXXIV: «Mille et neuf cents milles, à raison de soixante et quinze milles par degré, donnaient un peu plus de vingt-cinq degrés. Voilà un des motifs qui me font croire qu’Albateny n’a pas admis le système de Ptolémée, relativement à la prolongation du continent africain du côté de l’est» («Nineteen hundred miles, at seventy-five miles to the degree, gave a little more than twenty-five degrees. This is one of the reasons that make me believe that Albateny did not accept Ptolemy's system as regards the extension of the African continent towards the east»). So, in drawing the picture of the world according to al-Battānī (or rather according to the ancient Greeks and Syrians whom al-Battānī copied), he makes the African coast, immediately south of the equator, turn west from the farthest peninsula of the Somalis in an almost straight line and join the coast of the Atlantic Ocean. Lelewel, vol. I, p. 37, note 86, attacks this, rightly observing, among other considerations, that to determine the breadth of the Indian Ocean is the same as to put land to the south of it; but afterwards he adds: «Mais nourrir l’idée d’une mer interne Hind, n’est pas suivre le système de Ptolémée ou copier sa carte, et je désire disculper Albateni d’une semblable accusation» («But to entertain the idea of an inner sea of India is not to follow Ptolemy's system or to copy his map, and I wish to clear Albateni of such an accusation»). And on p. 37, note 83, after reporting some of al-Battānī's measures of the seas, he remarks quite wrongly: «Comptant 75 milles au degré, ces nombres paraissent trop forts même pour le système de Ptolémée. La longueur des deux mers intérieurs [that is, the sea of the Byzantines and the Indian sea], 5000 et 8000, ferait évaluer la longueur de l’habitable sur le grand cercle à 185 1/3 degrés [\emph{sic}, but 13000 : 75 = 173 1/3], à quoi il faudrait ajouter quelques degrés de plus. Pour adapter ces nombres à la carte ptoléméenne, il faudrait compter au moins 80 milles au degré du grand cercle» («Counting 75 miles to the degree, these numbers seem too large even for Ptolemy's system. The length of the two inner seas, 5000 and 8000, would put the length of the inhabited land on the great circle at 185 1/3 degrees, to which some degrees more would have to be added. To fit these numbers to Ptolemy's map one would have to count at least 80 miles to the degree of the great circle»). An error of arithmetical division, then, was perhaps the chief reason why Lelewel denied the Ptolemaic origin of this chapter of al-Battānī; a lesser reason was that at that time the Arabic and Syriac writers who give the same measures were not known.

To show better all I have said of the common, and Ptolemaic, origin of the descriptions of the seas, and so as to be able to correct our author's numbers here and there, I shall now give a survey of the measures reported by al-Battānī (with whom Ibn Rusta agrees), by al-Jayhānī (according to al-Kharaqī) and by Jacob of Edessa, comparing the other Arab writers too\PrNote{4}{167}{The fragments read in Qudāma, pp. 230–231, correspond to p. 17, ll. 29–33 (as far as the number 200), p. 18, ll. 9–16 and 20–24 (leaving out the miles of the circuit of the islands), and p. 19, ll. 2–4, of my translation of al-Battānī.}.

\NalOnly{168}\Nal{169}{\small\LTab{p{50mm}rrl}{ & \begin{tabular}[b]{@{}c@{}}\emph{al-Battānī}\\\emph{and Ibn Rusta}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{al-Jayhānī}\\\emph{in al-Kharaqī}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Jacob}\\\emph{of Edessa}\end{tabular} \\
\midrule
\textbf{The inhabited land:} &  &  &  \\
length & 13,500 [= 180°] & 13,500 & 13,500 \\
breadth & . . . . [= 60°] & . . . . & . . . . [= 60°] \\
\textbf{The sea of the Indians}\PrMark{1}: &  &  &  \\
length & 8000 [= 106° 2/3] & 8000 & 8000 \\
whole breadth & 2700 [= 36°] & 2700 & 2700 \\
of which south of the equator & 1900 [= 25° 1/3] & 1700 & 900 [= 12°] \\
\textbf{The Berber Gulf}\PrMark{2}: &  &  &  \\
length & 500 [= 6° 2/3] & 500 & . . . . \\
breadth & 100 [= 1° 1/3] & 100 & . . . . \\
\textbf{The sea of al-Qulzum}\PrMark{3}: &  &  &  \\
length & 1400 [= 18° 2/3] & 1400 & 1400 \\
breadth at the end & 200 [= 2° 2/3] & 200 & 200 \\
breadth at the beginning & 700 [= 9° 1/3] & 700 & 400 [= 5° 1/3] \\
\textbf{The sea of al-Baṣra}\PrMark{4}: &  &  &  \\
length & 1400 [= 18° 2/3] & 1400 & 1400 \\
breadth at the beginning & 500 [= 6° 2/3] & 500 & 700 [= 9° 1/3] (both) \\
breadth on the direct course & 150 [= 2°] & 150 &  \\
\textbf{The land between the sea of al-Qulzum and the Persian Gulf:} &  &  &  \\
length & 1500 [= 20°] & 1500 & . . . . \\
\textbf{The Green Gulf:} &  &  &  \\
length & 1500 [= 20°] & 1500 & . . . . \\
\textbf{The sea of the Byzantines and of Egypt}\PrMark{5}: &  &  &  \\
length & 5000 [= 66° 2/3] & 5000 & 5000 \\
breadth & 600 [= 8°] & 600 &  \\
 & 700 [= 9° 1/3] & 700 & 400 [= 5° 1/3] (all three) \\
 & 800 [= 10° 2/3] & 800 &  \\
\textbf{The Adriatic Gulf:} &  &  &  \\
length & 500 [= 6° 2/3] & 500 & . . . . \\
\textbf{The Gulf of Narbonne:} &  &  &  \\
length & 200 [= 2° 2/3] & 200 & . . . . \\
\textbf{The Pontus}\PrMark{1}: &  &  &  \\
length & 1060 [= 14° 2/15] & 1300 & 1300 [= 17° 1/3] \\
breadth & 300 [= 4°] & 300 & 300 \\
\textbf{The Maeotic Lake}\PrMark{2}: &  &  &  \\
length & 300 [= 4°] & 300 & a little smaller \\
breadth & 100 [= 1° 1/3] & 100 & than the Pontus (both) \\
\textbf{The strait of Constantinople:} &  &  &  \\
breadth & 3 & 3 & . . . . \\
\textbf{The sea of Jurjān}\PrMark{3}: &  &  &  \\
length & 800 [= 10° 2/3] & 800 & 1800 [= 24°] \\
breadth & 600 [= 8°] & 600 & 600 \\}}\PrText{1}{168}{Ibn Rusta, Qudāma and al-Masʿūdī, as I said on p. 17, note 4, confirm al-Battānī's numbers; the 1700 of al-Kharaqī is a copyist's error (\AR{سبع} 7 for \AR{تسع} 9) that is very frequent in Arabic manuscripts. The Arabic source (al-Kindī?), then, already had 1900; but the true and oldest reading is 900, as appears from Ptolemy's map and from Jacob of Edessa («in latitudinem circa 900 milliaria a loco aequinoctiali meridiem versus irrumpit usque ad terram a terminis eius australibus versus meridiem sitam, quae ab hominibus incognita appellatur et prorsus inhabitabilis est», «in breadth it breaks in about 900 miles from the equinoctial towards the south, as far as the land that lies to the south of its southern borders, which is called unknown to men and is wholly uninhabitable»; Hjelt, \emph{L’Examéron}, p. LXVI). See the passage of al-Masʿūdī, \emph{Tanbīh}, p. 51, quoted above (p. 166).}\PrText{2}{168}{It is Ptolemy's \Gr{Βαρβαρικὸν πέλαγος}, but with these Arabs it seems to denote the Gulf of Aden. Ptolemy calls \Gr{Βαρβαρία} the coasts that stretch from Cape Guardafui to the island of Zanzibar. — The same numbers in al-Masʿūdī, \emph{Prairies}, I, 231, and in Barhebraeus, p. 135 of the text.}\PrText{3}{168}{The breadth of 700 miles is also in Ibn Rusta and in al-Masʿūdī, \emph{Prairies}, I, 237; it is therefore the reading of the ancient Arabic source. But Jacob of Edessa and Barhebraeus (loc. cit.) have 400, more correctly. — On this sea see note \emph{e}.}\PrText{4}{168}{Ibn Rusta has the same numbers; and al-Masʿūdī, \emph{Prairies}, I, 238, writes: «the length of this gulf is 1400 miles; its breadth at the beginning 500, but at times the breadth of its two extremities becomes 150 miles». But «of its two extremities» (\AR{طرفيه}) is plainly a scribal error for the original «of its direct course» (\AR{طريقه}) that is read in al-Battānī. The same error occurs in another passage of al-Masʿūdī; see note \emph{e}.}\PrText{5}{168}{The same numbers in Ibn Rusta; al-Masʿūdī, \emph{Tanbīh}, pp. 56–57; Barhebraeus, p. 135 of the text. In the \emph{Prairies}, I, 256, we read: «Many authors of astronomical tables, among them Muḥammad ibn Jābir al-Battānī and others, say in their books on the stars that its length is 5000 miles, and that its breadth varies from 800 to 700 and 600». Al-Masʿūdī himself, on the other hand, \emph{Prairies}, I, 276 (see \emph{Tanbīh}, p. 56), reports the same numbers as Jacob of Edessa, on the authority of al-Kindī and of Aḥmad ibn al-Ṭayyib al-Sarakhsī.}\PrText{1}{169}{The length 1060 is an error; Ibn Rusta, al-Masʿūdī (\emph{Tanbīh}, p. 66) and Barhebraeus (p. 137 of the text) have 1300, like al-Kharaqī and Jacob. In al-Masʿūdī, \emph{Prairies}, I, 260, the length 1100 is an evident scribal error for 1300. — See p. 18, note 12.}\PrText{2}{169}{The same numbers in al-Masʿūdī, \emph{Tanbīh}, p. 67.}\PrText{3}{169}{The same numbers in al-Masʿūdī, \emph{Prairies}, I, 263, and \emph{Tanbīh}, p. 60.}

Of the two islands of the sea of Jurjān (the Caspian), unknown to Ptolemy, Jacob of Edessa, p. LXV, has the following: «Quo in mari, quia identidem multitudine aquarum, quae perpetuo infunduntur, nimis augetur, fieri non potuit ut insulae exstiterint. Vix enim ab antiquissimis temporibus usque ad hoc tempus duae solae insulae parvae ibi conspectae sunt, quae ad habitandum parum sunt aptae» («In this sea, because it is again and again greatly increased by the mass of the waters that pour into it continually, it has not been possible for islands to arise. For from the most ancient times down to the present hardly two small islands have been seen there, and they are little fit for habitation»). See what al-Masʿūdī, \emph{Prairies}, II, 26; \emph{Tanbīh}, p. 60; Aboulféda, pp. 47 ff. (text), etc., relate of volcanic islands in this sea.

{\small\LTab{lrrr}{ & \emph{al-Battānī and Ibn Rusta} & \emph{al-Jayhānī in al-Kharaqī} & \emph{Jacob of Edessa} \\
\midrule
In the \textbf{Indian sea} there are &  &  &  \\
islands\PrMark{4} & 1370 & 1370 & 1378 \\
of which around Taprobane & 59\PrMark{5}\footnotemark{} & 19 & 19 \\
The circuit of \textbf{Taprobane} & 3000 miles & 3000 & 4000 \\}}\PrText{4}{169}{Ibn Rusta and Barhebraeus (p. 136 of the text) also have 1370; but Jacob of Edessa's 1378 is Ptolemy's number (\emph{Geography}, VII, 4, 11).}\PrText{5}{169}{The true reading is 19, as I said on p. 18, note 5.}\footnotetext{The print has no call for Nallino's note 5; it belongs to the 59 of al-Battānī.}

The circuits of the islands of Cyrnos, Sardinia, Cyprus, Sicily and Crete are read as in al-Battānī in the Astronomy of Barhebraeus, p. 135 of the text, except only that the 350 miles of Cyprus are wrongly given to Cyrnos, and the 200 of Cyrnos to Cyprus.

I shall now give the whole unpublished passage of al-Kharaqī that describes the seas\PrNote{6}{169}{It is ch. II (\emph{bāb}) of the second treatise (\emph{maqāla}); Paris codex ff. 74r–76r, Laurentian codex ff. 57v–58v. — The author died in the city of Merv in the year 533 H (which began on 7 September 1138).}:\footnote{Nallino's Addenda et emendanda (Part II, pp. XXII–XXIII) add to pp. 167–175 the like descriptions of the seas by Niẓām al-Dīn al-Naysābūrī and Fakhr al-Dīn al-Rāzī; they are translated with Part II.}

«Chapter II: on the description of the seas and their position in the inhabited lands. Al-Jayhānī and other sages [versed] in the knowledge of the position and the extent of the seas relate that there are five known seas: the first, \emph{the sea of the Indians}, also called \emph{the sea of China}; the second, \emph{the sea of the West} (\emph{baḥr al-maghrib}); the third, \emph{the sea of Syria, of the Byzantines and of Egypt}; \Nal{170}the fourth, \emph{the Pontus} (\emph{bunṭus}); the fifth, \emph{the sea of Jurjān} (that is, \emph{the Caspian}). — \emph{The length of the sea of the Indians} stretches from west to east, from the farthest part of \emph{Ethiopia} (\emph{arḍ al-ḥabasha}) to the farthest land of the \emph{Indians} and the \emph{Chinese}, and comprises 8000 miles; its breadth is 2700 miles, and it passes the line of the equator by 1700 miles. A gulf goes out of it near \emph{Ethiopia} and stretches towards \emph{al-Barbar}; it is called \emph{the Berber Gulf}; its length is 500 miles, the breadth of its extremity\PrNote{1}{170}{The manuscripts have \AR{طرفه}, but without doubt \AR{طريقه}, «of its direct course», should be read, as in al-Battānī.} 100. — Out of it [the sea of the Indians] another gulf too goes out towards \emph{Ayla}, namely \emph{the sea of al-Qulzum}, whose length comprises 1400 miles, its breadth at its beginning 700, and its end towards the nearest extremity, which is called \emph{the Green Sea}, 200\PrNote{2}{170}{On this passage see note \emph{e}, pp. 175–177.}; at its almost pointed extremity is [the city of] \emph{al-Qulzum}, from which the sea took its name; to the east of it is the land of \emph{al-Yaman} and \emph{ʿAdan}, to the south \emph{Ethiopia}. — A gulf also goes out of it [the Indian sea] towards the land of \emph{Persia} (\emph{fāris}), called \emph{the Persian Gulf}, or \emph{the sea of al-Baṣra and of Persia}, on whose eastern [shore] are \emph{Tīz} and [the province of] \emph{Mukrān}, on the western ..... \PrNote{3}{170}{I do not know how to correct the corrupt words of the manuscripts.} \emph{ʿUmān}; its length is 1400 miles, its breadth at its beginning 500, on the direct course 150. Between these two gulfs, that is, of \emph{Ayla} and of \emph{Persia}, are the land of \emph{al-Ḥijāz}, \emph{al-Yaman} and the other regions of the \emph{Arabs}, 1500 miles in extent. — Another gulf too goes out towards the farthest lands of the \emph{Indians}, which near its end is called \emph{the Red Gulf}\PrNote{4}{170}{So the manuscripts, with which one might compare the Greek name of the Indian Ocean (\Gr{Ἐρυϑρὰ ϑάλασσα}, the Red Sea); but why a small gulf should have taken the name of the whole sea is not understood. When al-Battānī (p. 18, l. 4 and note 2) and Ibn Rusta are compared, there can hardly be a doubt that \AR{الاحمر}, «red», is an error of the manuscripts, or of the author himself, for \AR{الاخضر}, «green». [\emph{Translator:} Nallino's Addenda et emendanda (Part II, p. XXIII) note that Fakhr al-Dīn al-Rāzī rightly calls this gulf the Green Gulf, al-khalīj al-akhḍar.]}, and whose length is 1500 miles. — In this \emph{sea of the Indians} there are 1370 islands, inhabited or deserted, among which is a great island at the far end of the sea, facing the land of the \emph{Indians} from the east, near the region of \emph{China}, called \emph{Taprobane} or \emph{Sarandīb}; it has a circuit of 3000 miles; in it are high mountains and many rivers; from it\PrNote{5}{170}{So the manuscripts, \AR{ومنها يخرج}, rightly; al-Battānī leaves out the \AR{و}, so that the pronoun must refer to the mountains and rivers.} come rubies and sapphires. Around it are 19 inhabited islands, rich in cities and villages; among the islands of this sea are the islands of \emph{al-Zābij}\PrNote{6}{170}{It is the island we call \emph{Java} (in Malay \emph{Jāwa} \AR{جاو}, among the Arabs of the thirteenth century \emph{Jāwah}); see Van der Lith's discussion in \emph{Le livre des merveilles de l’Inde par le capitaine Bozorg fils de Chahriyâr, texte arabe et traduction française par P. A. Van der Lith et M. Devic}, Leiden 1883, pp. 231–33.}, the islands of \emph{al-Dībaḥāt}\PrNote{7}{170}{The manuscripts are without dots; others read \emph{al-Dībajāt} (\AR{ج} j for \AR{ح} ḥ). The name arose from the Indian \emph{dvīpa}, that is, island; it denotes the islands we call today the \emph{Laccadives} and the \emph{Maldives} (\emph{Dībat al-maḥal} among the Arabs of the fourteenth century); see Van der Lith, 216–17.} and \emph{Qumayr}\PrNote{8}{170}{I keep the reading of manuscript L (\AR{قمير}); P has \AR{قمر}. The name is also found written so in al-Bīrūnī, \emph{India}, p. 103 of the text (= I, 210 of the translation), where without doubt it denotes the same region that the other Arabs call \AR{قمار} \emph{Qumār} (that is, \emph{Cambodia}, whose ancient inhabitants were the \emph{Khmēr}). The passage of al-Bīrūnī, which Sachau did not quite rightly understand, was better interpreted by de Goeje in his translation of Ibn Khurradādhbih, p. 50, note 1.}, the island of \emph{Kalah}\PrNote{9}{170}{It is the port called today \emph{Kēdā} (\emph{Quedah}), in the Malay peninsula (Malāka \AR{ملاك}), as Van der Lith has shown, pp. 255–264; see also Ibn Rusta, p. 88, and al-Masʿūdī, \emph{Tanbīh}, p. 61.}, from which tin (\AR{الرصاص القلعي}) is brought, and the island of \emph{Sarbuza}\PrNote{10}{170}{It was a village or region in the island of Sumatra, on the banks of the river \emph{Mūsī}, near the place where the city of \emph{Palembang} (\AR{ڤلمبڠ}) now stands; in the Chinese annals it is called \emph{Sam-bo-tsai}. See Van der Lith, pp. 247–253 (and 102, 105, 111, 124, 158–160, 165, 176, 190); al-Masʿūdī, \emph{Tanbīh}, p. 61; \emph{Prairies}, I, 243 (where the name is corrupted to \emph{Serīra} \AR{سريرة} for \AR{سربزة}); Yāqūt, I, 61, III, 68 and 354; Aboulféda, pp. 22, 368, 375 (= II, 26, III, 126 and 132 of the translation), where it is always \emph{Serīra}; al-Dimashqī, pp. 22, 199, 204 (\emph{Serīra}), etc.}, from which camphor comes.

\Nal{171}«\emph{The sea of the West}, which is also called \emph{the Encircling sea} and by the Greeks \emph{Oceanus}, is joined to the \emph{sea of the Indians}, and nothing of it is known except the part which, lying in the west and the north, faces the land of the \emph{Russians} (\emph{al-rūs}) and of the \emph{Slavs} (\emph{al-ṣaqāliba})\PrNote{1}{171}{By this name the Arab writers denote the Slavs and many Germanic tribes; see G. Jacob, \emph{Studien in arabischen Geographen}, Berlin 1891–92, part I, p. 17.}. Beginning from its last limit in the south, it faces the \emph{land of the Blacks} (\emph{arḍ al-sūdān}) and passes along the borders of \emph{Farthest al-Sūs}\PrNote{2}{171}{\emph{Farthest al-Sūs} is the southern province of the empire of Morocco, whose chief city today is \emph{Tārūdānt}.}, \emph{Tangier} (\emph{Ṭanja}), \emph{Tāhart}\PrNote{3}{171}{It was the name of two great cities five Arabic miles (about ten km) apart, of which one had the surname «the old» (\emph{al-qadīma}), the other «the new» (\emph{ḥadītha}). The former is called \emph{Tiharet} (\emph{Tiyāret}) on our maps, the other \emph{Tāqdemt}; both are in western Algeria. Read de Goeje's discussion, \emph{Specimen e litteris orientalibus exhibens descriptionem al-Magribi sumtam e Libro Regionum al-Jaʿqubii}, Leiden 1860, pp. 103 ff., and later in \emph{Description de l’Afrique et de l’Espagne par Edrisi}, Leiden 1866, p. 100; see also R. Basset, \emph{Documents géographiques sur l’Afrique septentrionale traduits de l’arabe}, Paris 1898, p. 23. [\emph{Translator:} Nallino's Addenda et emendanda (Part I, p. LXXIII) add J. Canal, \emph{Tiaret, monographie ancienne et moderne}, in the Bulletin trimestriel de géographie et d’archéologie d’Oran, vol. XX, 1900, pp. 1–44.]}, \emph{Spain}, \emph{al-Jalāliqa}\PrNote{4}{171}{They are the \emph{Callaeci} of the Romans, the \emph{Gallaeci} of the Middle Ages, whose name survives in the present province of \emph{Galicia} (in northern Spain).} and the \emph{Slavs}\PrNote{5}{171}{See note 1.} as far as \emph{Britain} (\emph{al-Barṭāniya}); then from there it stretches, beyond impassable mountains and uninhabited lands, towards the \emph{sea of the East}. This sea, \emph{Oceanus}, is not furrowed by ships and is sailed only near its shores; in it are six islands facing the land of the \emph{Ethiopians}, which are called the \emph{Eternal} (\emph{al-khālidāt}) or the \emph{Fortunate} (\emph{al-suʿadāʾ}). Another island, called \emph{Gadira}, lies opposite \emph{Spain}, near the \emph{gulf} that goes out of this sea; the gulf is 7 miles wide where it goes out, lies between \emph{Spain} and \emph{Tangier}, and was [anciently] called the \emph{Ford of Hercules} (\emph{maʿbarat Hiraqlas}); today it is called \emph{al-Zuqāq} [that is, the narrow lane]; this gulf flows into the \emph{sea of the Byzantines and of Syria}. In the northern stretch of \emph{Oceanus} are the 12 islands of \emph{Britain}. Out of it too, in the north of the \emph{Slavs}, arises a great gulf, which is also called the \emph{sea of the Varangians} (\emph{warank}), after the people that inhabits its shores\PrNote{6}{171}{It is the Baltic Sea, whose eastern shores were inhabited in the ninth century by the \emph{Varangians} (German \emph{Wäringer} or \emph{Waräger}), a people of the Northmen. The name is uncommon in the Arab writers; Aboulféda, p. 35 (= II, 42 of the translation), testifies that he found it written only in al-Bīrūnī and in Naṣīr al-Dīn's \emph{Tadhkira}. — What follows in al-Kharaqī, however, strangely confuses, as we shall also see below, the Baltic Sea with the Maeotic Lake (the Sea of Azov), near which the Muslim Bulgars lived, and to which the measures given in this passage without doubt belong. [\emph{Translator:} Nallino's Addenda et emendanda (Part II, p. XXIII) take back «uncommon»: the name is found also in al-Naysābūrī, al-Qazwīnī and al-Dimashqī, and C. M. Frähn, \emph{Ibn Foszlan's und anderer Araber Berichte über die Russen älterer Zeit} (St Petersburg 1823), pp. 177–204, gathered the Arabic and Persian witnesses of this sea.]}; it stretches to the land of the Muslim \emph{Bulgars} (\emph{bulghār}), and extends 300 miles in length from east to west and 100 in breadth.

«\emph{The sea of the Byzantines, of Africa, of Egypt and of Syria}, proceeding eastwards from the gulf that goes out of the \emph{sea of the West} as far as \emph{Tyre} and \emph{Sidon}, has a length of 5000 miles, a breadth in one place of 600, in another of 700, in another of 800. A gulf goes out of it which, going northwards near \emph{Rome}, extends 500 miles in length and is called \emph{Adrias}\PrNote{7}{171}{With the Syrians \emph{Adrias} (\RtoL{\Wd{SY}{ܐܕܪܝܘܣ}} \emph{adryūs}) is the Mediterranean Sea; see F. Nau, \emph{Notice sur le livre des Trésors de Jacques de Bartela}, in the Journal Asiatique, 9th series, vol. VII, 1896, pp. 309–312 (= 26–29 of the offprint).}. Another gulf goes out towards the land of \emph{Narbonne}; it has a length of 200 miles. In this sea there are 162 inhabited islands, of which 5\PrNote{8}{171}{Manuscript P has \AR{خمسون}, 50; but the sense and the grammatical construction (for \AR{جزائر عظام} is read afterwards) demand \AR{خمس}, 5, as manuscript L, al-Battānī and Ibn Rusta have.} are large, namely \emph{Rhodes}, \emph{Cyprus}, \emph{Samos}, \emph{Sicily} and \emph{Crete}.

\Nal{172}«\emph{The Pontus} is called the land-locked (that is, inner) \emph{sea}, and [also] \emph{the sea of Trebizond}, after a port on its shore; it stretches from \emph{Lādhiqa} beyond \emph{Constantinople}, into the land of the \emph{Russians} and the \emph{Slavs}; it has a length of 1300 miles and a breadth of 300. Into this sea flows the river called \emph{Tanais}, which runs from the northern side with respect to the \emph{Maeotic sea}, which is the \emph{sea of the Varangians} (\emph{warank})\PrNote{1}{172}{He confuses the Baltic Sea with the Maeotic Lake, as I said on p. 171, note 6.}. From the \emph{Pontus}, near the walls of \emph{Constantinople}, a gulf goes out like a river\PrNote{2}{172}{The manuscripts have the corrupt \AR{ٮحرى ڡيه مايه نهر}, which I restore with al-Battānī and Ibn Rusta to \AR{يجري كانه نهر}.} and flows down into the \emph{sea of Egypt}; near \emph{Constantinople}, which is on its western shore, it has a breadth of 3 miles, and grows ever narrower until it flows into the \emph{sea of Syria and of Egypt}. On the southern shore of this sea [\emph{of Egypt and of the Byzantines}] are the lands of \emph{al-Maghrib}\PrNote{3}{172}{The \emph{Mauretania} of the ancients; today the empire of Morocco, Algeria and the province of Tunis.} and of \emph{Africa} as far as \emph{Alexandria} and \emph{Egypt}; opposite, on the northern side, lie the lands of \emph{Spain}, of the \emph{Byzantines} and of the \emph{Franks} (\emph{faranja}) as far as \emph{Antioch}, which \emph{Syria} and \emph{Palestine} follow.

«\emph{The sea of Jurjān}, or of the [\emph{Caucasian}] \emph{Gate}, extends 800 miles in length from west to east and 600 in breadth; it contains two islands, which were inhabited in times past. This sea is also called \emph{the sea of Ābaskūn}, after one of its ports\PrNote{4}{172}{Abuskūn, Abiskūn or Aboskūn was a great sea port of the region and the city of Jurjān (whose ruins stand near Pisarak \AR{پسرك}). There are two opinions on the site of the place: B. Dorn, \emph{Caspia, Ueber die Einfälle der alten Russen in Tabaristan}, St Petersburg 1875, pp. 5, 6, 7, puts it at the mouth of the river Gurgān \AR{ڭرڭان}, not far from the village of \emph{Gümüsh-tepeh} \AR{ڭومش تپه}, where Mouravieff (in the first quarter of the nineteenth century) found many ruins; Melgunof, \emph{Das südliche Ufer des kaspischen Meeres}, Leipzig 1868, pp. 62, 63, 112, 119–120, around the present mausoleum (imām-zādeh) called \emph{Kharāb-i-shehr}, 10 km from the shore and 6 east of the town of Gez \AR{جـز} (in the district of Anezān of the province of Asterābād). But it is always near the place where the eastern shore of the sea turns westwards.}; it then reaches to [the provinces of] \emph{Ṭabaristān}, \emph{al-Daylam} and \emph{Shirwān}, [the city of] \emph{Bāb al-Abwāb}\PrNote{5}{172}{Today \emph{Derbent}.}, and the region of the \emph{Alans} (\emph{al-Lān})\PrNote{6}{172}{They are the people called today \emph{Ossetes}.}; then to the \emph{Khazars} (\emph{al-khazar}) and the mouth of the river \emph{Itil}\PrNote{7}{172}{What the ancients called the \emph{Rha}, we call the \emph{Volga}.}; lastly to the regions of the \emph{Persians}, until it reaches \emph{Ābaskūn} again. It is called by the name of each region that it washes; in ancient times it was called \emph{the sea of Jurjān}, today it is called \emph{the sea of Ābaskūn} and \emph{the sea of the Khazars}; it does not flow into any other sea.

«These are the great seas; the rest are lakes and marshes, such as the lake of \emph{Khwārizm} (that is, of \emph{Chorasmia}, today the \emph{Aral}), the lake of \emph{Tiberias} in \emph{Syria}, and \emph{Īssik-kūl} near \emph{Barsukhān}\PrNote{8}{172}{The names are corrupt in the manuscripts. The city is known to the older Arab geographers, such as Qudāma, p. 203 (where it is corrupted to \AR{نوشجان} Nūshajān for \AR{برسخان}), and al-Muqaddasī, pp. 48, 263, 275, 340; the lake, on the other hand, is unknown to them, except to Qudāma, who mentions it without a name, loc. cit. Yet the lake, which lies in eastern Turkestan, is already called \emph{Īssik-kūl} (\AR{ايسكول}, or corruptly \AR{السكول}) by a Persian book of an unknown author, written in the year 372 H (which began on 26 June 982) and entitled \emph{Ḥudūd al-ʿālam}, «the Limits of the world»; see V. Barthold, \emph{Otčet pojezdkije v srednjuju Aziju s naučnoju cjelju, 1893–94} (Report on a journey in Central Asia undertaken for a scientific purpose in the years 1893–94), St Petersburg 1897, pp. 31–32 (= Mémoires de l’Académie Impériale des Sciences de St.-Pétersbourg, 8th series, Classe historico-philologique, vol. I, no. 4). The Turkish name means «warm lake»; it is written in various ways: \emph{īssīq}, \emph{issīq}, \emph{īssīgh}, \emph{issīgh}. Abū Saʿīd ʿAbd al-Ḥayy Gardīzī (\AR{ڭرديزي}) describes the city of Barsukhān and the lake (\emph{īssigh-kūl}) at length, about the year 1050, in his book \emph{Zayn al-akhbār}; his words are given in Persian in Barthold, pp. 89–90, and in Russian translation, pp. 113–114. The name \emph{īssīgh-kūl} is written by Muḥammad Ḥaydar in his Persian «Rashīdī History» (\emph{Taʾrīkh-i rashīdī}), in the sixteenth century; see Barthold, p. 50.}. \Nal{173}\emph{Aristotle}\PrNote{1}{173}{Quṭb al-Dīn Maḥmūd al-Shīrāzī also gives this whole passage of Aristotle, \emph{al-Tuḥfa al-shāhiyya}, f. 158r.} relates that \emph{Oceanus} surrounds [the whole] earth like a crown; that out of it arises a gulf on the western side, at the place called the \emph{Ford of Hercules}\PrNote{2}{173}{See above, p. 171, l. 12, and below, on the Arabic text, pp. 174 and 175.}, which, entering the inhabited land, proceeds eastwards and is the \emph{sea of Egypt, of the Byzantines, of Africa and of Syria}. On the eastern side, on the other hand, another gulf comes out of it [\emph{Oceanus}], entering the inhabited land, which stretches westwards and is the \emph{sea of China, of the Indians, of Persia, of al-Qulzum, of the Berbers} (\emph{al-Barbar}). This is what we know of the seas».

I give the Arabic text of the whole passage of al-Kharaqī after the Paris (P) and the Laurentian (L) manuscripts:

\LArab{﴿الباب الثاني﴾ في ذكر البحور وكيفيّة وَضْعها من المساكن. قد حكى الجَيْهانيُّ\textsuperscript{1} وغيره من العلماء بمواقع البحور وامتداداتها ان البحور المعروفة خمسة احدها بحر الهند وهو الذي يقال له ايضًا بحـــر الصين والثاني بحر المغرب والثالث بحر الشام والروم ومصر والرابع بحر بنطس\textsuperscript{2} والخامس بحر جرجان فاما بحر الهند فانه يمتــدّ طوله من المغرب الى المشرق من اقصى ارض الحبشة الى اقصى ارض الهند والصين يكون مقدار ذلك ثمانية آلاف ميل وعرضه الفان وسبعمائة ميـــل ويجاوز خطّ الاستواء الف وسبعمائة ميل يخرج منه خليج عند ارض الحبشة ويمتدّ الى ناحيــة البربر يُسمَّي ذلك الخليـج البربريّ يكون طوله مقدار خمسمائة ميل وعرض طرفه مائة ميل ويخرج منه ايضًا خليج آخَرُ نحو أيْلةَ وهو بحر القلزم طوله الف واربعمائة ميل وعرضه في الاصل سبعمائة ميل ومنتهاه الى طرف\textsuperscript{3} الأدْنَى الذي يُسمَّى البحر الاخضر مقدار مائتَيْ ميل وعلى طرفه المستدقّ القلزم فلذلك سُمِّيَ بـــه على شرقيّه ارض اليمـــن وعدن وعلى جنوبيّه ارض الحبشة ويخرج منه خليـج آخَرُ نحـــو ارض فارس يُسمَّى الخليـج الفارسيّ وهو بحـــر البصرة وفارس الذي على شرقيّه تِــيز ومُكران وعلى غربيّه \textsuperscript{}وٮحٮاله ڡى حٮٮه\textsuperscript{4} عمان طوله الف واربعمائة ميل وعرضه في الاصل خمسمائة ميل وعرض طريقه مائة وخمسون ميـــلًا وبين هذَيْن الخليجَيْن اعني خليج ايلة وخليـج فارس ارض الحجاز واليمن وسائر بــلاد العرب فيما بين مسافة الف وخمسمائة ميل ويخرج منه خليج آخَرُ الى اقصى ارض الهند عند تمامــه يُسمَّى الخليـج الاحمر وطوله الف وخمسمائة ميل وفي بحر الهند هذا من الجزائر العامرة وغــير العامرة الف وثلثمائة وسبعون جزيرة}

1) P \AR{الجبهانى}, L \AR{الجهيانى} — 2) P \AR{نبطس} — 3) So the manuscripts, for \AR{طرفه} or \AR{الطرف} — 4) So P; L \AR{وٮحٮالهِ ڡى خنبه}

\LMark{\Nal{174}}\LArab{منها جزيرة ضَخْمة في اقصى البحر مقابل ارض الهند في ناحية المشرق عند بلد الصين تُسمَّى طبروباني\textsuperscript{1} وهي سَرَنْدِيب يحيط بها ثلثة آلاف ميل فيها جِبال عظيمة وانهار كثيرة ومنهـا يخرج الياقوت الاحمر ولون السماء وحَوْلَ هذه الجزيرة تسع عشرة جزيرة عامرة فيهـا مدائن وقُرًى كثيرة ومن جزائر هـــذا البحر جزائر الزابِج وجزائر الدِّيبَجَات وقُمَيْر\textsuperscript{2} ومنها جزيرة كَلَه التي يُجْلَب منها الرَّصَاص القَلْعِيّ وجزيرة سَرْبُزَة\textsuperscript{3} التي يُجْلَب منها الكافور واما بحر المغرب فهو الذي يُسمَّى المحيط وتُسَمِّيه اليونانيّون اوقيانوس ويتَّصِل به بحر الهند ولا يُعْرَف منه إِلّا في ناحية المغرب والشمال عند مُحاذاة ارض الروس والصقالبة فيأخذ من اقصى المُنْتهَى في الجنوب محاذيًا لارض السودان مارًّا على حدود السوس الأَقْصَى وطنجة وتاهَرْت\textsuperscript{4} ثمّ الاندلس والجلالقة والصقالبة الى البرطانية ثمّ يمتـــدّ من هناك وراء الجبـال\textsuperscript{5} المسلوكة والاراضي غير المسكونة نحو بحر المشرق وهذا البحر اعني اوقيانوس لا يجري فيه السُّفُن وانّمـا يُسْلَك بالقُرْب من ساحله وفيه ستّ جزائر مقابـل ارض الحبشة تُسمَّى جزائر الخالدات وتُسمَّى ايضًا جزائر السُّعَدَاء وجزيرة اخرى تُسمَّى غديرة\textsuperscript{6} مقابل الاندلس عند خليج يخرج من هذا البحر وعرضه حيث يخرج سبعة اميال وهـــو بين الاندلس وطنجة كان يُعْرَف بمَعْبَرَة هِرَقْلَس\textsuperscript{7} والآن يُعْرَف بالزُّقاق وهذا الخليج ينصبّ في بحر الروم والشام وفيه اعني بحر اوقيانوس من ناحية الشمال جزائر برطانية وهي اثنتا عشرة جزيرة ويخرج منه ايضًا خليج عظيم في شمال الصقالبة يُسَمَّى ايضًا بحر وَرَنْك\textsuperscript{8} وهم امّـــة على ساحله ويمتدّ هـــذا الخليج الى ارض بلغـــار المسلمين طوله من المشرق الى المغرب ثلثمائة ميـــل وعرضه مائة ميل وامـــا بحر الروم وافريقية ومصر والشام طوله من عنـــد الخليج الذي يخرج من بحر المغرب الى ناحية المشرق ويمتدّ الى صور وصَيْداء يكون ذلك مقدار خمسة الاف ميل وعرضه في مكان ستّمائة ميل وفي مكان سبعمائة ميل وفي مكان ثمانمائة ميل ويخرج منه خليج الى ناحية الشمال قريب من الرومية يكون طوله خمسمائة ميل يُسمَّى اذريس\textsuperscript{9} ويخرج منه خليج آخَرُ الى ارض نرْبُونة\textsuperscript{10} يكون طوله مائتَيْ ميل وفي هذا البحر مائة واثنتان وستّون جزيرةً عامرةً منها خمس\textsuperscript{11} جزائر عظام وهي جزيرة}

1) P \AR{طروٮاٮى}, L \AR{طرفاٮى} — 2) P \AR{ڡمر}, L \AR{ڡمير} — 3) P \AR{سريره}, L \AR{سرٮره} — 4) P \AR{وماهرت}, L \AR{وباهرت} — 5) So the manuscripts, but without doubt \AR{غير} should be added — 6) P \AR{عديره}, L \AR{عدٮره} — 7) P \AR{بمغره مرقلس}, L \AR{بمعره هرقلس}. See also p. 175, note 11; Yāqūt, I, 61, l. 19, \AR{معبرة هِيرَقْلَس}; Qāḍīzāde, in his commentary on the first chapter of the third section of the \emph{Tadhkira}, f. 120v, \AR{معٮره هرقل}; Quṭb al-Dīn Maḥmūd al-Shīrāzī, \emph{al-Tuḥfa al-shāhiyya}, f. 158r, \AR{معبره هرقلس} — 8) P \AR{ورٮله}, L \AR{ورٮك} — 9) The manuscripts \AR{ادرس} — 10) P \AR{برٮريه}, L \AR{ٮرٮرٮه} — 11) P \AR{خمسون}, but afterwards \AR{جزاير}

\LMark{\Nal{175}}\LArab{رودص وقبرس وسامس وسقلية واقريطش وامّا بحر بنطس الارضيّ فإِنّه يُسمَّى طرابزند\textsuperscript{1} لأنّها فُرْضة عليه ويمتدّ من لاذقة\textsuperscript{2} الى خَلْفِ قسـطنطينيّة في ارض الروس والصقالبة طوله مقدار الف وثلثمائة ميل وعرضه ثَلثمائة ميل ويدخل فيه النهر الذي يُسمَّي طانيس وهو يجري من ناحية الشمال من البحر الذي يُسمَّى مايطس وهو بحر وَرَنْك وينفجر من بحر بنطس عند سُوَر قسطنطينيّة خليج يجري فيه مائـة\textsuperscript{3} نهر وينصبّ في بحر مصر وعرضه عند قسطنطينيّة قدر ثلثـة اميال وقسطنطينيّة هي على شاطئه الغربيّ ولا يزال يتضايق حتّى يقع في بحر الشام ومصر الذي على جنوبيّهِ بلادُ المغرب وافريقيّة الى الاسكندريّة ومصر وبحِذائه في الشمال ارض الاندلس والروم وفَرَنْجَة\textsuperscript{4} الى انطاكِيَة ويليها بلاد الشام وفِلَسْطِين وامّا بحر جُرْجان وهو بحر الباب\textsuperscript{5} طوله من المغرب الى المشرق ثمانمائة ميل وعرضه ستّمائة ميل وفيـه جزيرتان كانتا عامرتَيْن فيما مضى من الزمان ويُعْرَف هـذا البحر ببحر آبَسْكُون\textsuperscript{6} لأنّها على فُرْضته ثمّ يمتدّ الى طبرستان والدَّيْلَم وشِرْوان وباب الابواب وناحية اللّان ثمّ الخزر على مَصَبّ نهر إِتِل ثمّ ديار الفُرْس الى ان يعود الى آبسكون\textsuperscript{7} ويُسمَّى باسم كلّ بُقْعة حاذاها كان في القديم يُعْرَف ببحر جرجان والآن ببحر آبَسْكُون\textsuperscript{8} وببحر الخزر وليس يتَّصِل ببحر آخَرَ وهذه هي البحور العظام فامّا غيرها بُحَيْرات وبطائح كبُحَيْرة خوارزم وبحيرة طَبَرِيَّـةَ بأرض الشام وإِيسِّـكّول\textsuperscript{10} بالقرب من بَرْسُخَان\textsuperscript{9} وقـد حكى ارسطاطاليس انّ بحر اوقيانوس محيط الارض بمَنْزِلة إِكْليل لها وانّه ينفتح منـه خليج في ناحيـة المغرب من الموضع المسمَّى بمَعْبَرَة هِرَقْلَس\textsuperscript{11} فيدخل الى المعمورة مارًّا نحو المشرق وهو بحر مصر والروم وافريقيّة والشام وينفتح منه ايضًا في ناحية المشرق خليج فيدخل الى المعمورة مارًّا نحو المغرب وهــو بحر الصين والهند وفارس والقلزم والبربر فهذا ما عرفناه من امر البحور}\noindent\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIII) exchange the note numbers 9 and 10 in the thirteenth line of this page: 9 belongs to \AR{وإِيسِّـكّول}, 10 to \AR{بَرْسُخَان}, as the readings of the two notes show.}

1) P \AR{طراٮوند}, L \AR{طراٮوٮذ} — 2) P \AR{لادقيه}, L \AR{لاذقيه} — 3) So the manuscripts; but see p. 172, note 2. — 4) P \AR{فرٮحه}, L \AR{ڡرٮحه} — 5) The manuscripts \AR{الراب} — 6) P \AR{السلون}, L \AR{انسكون} — 7) P \AR{السكون} — 8) P \AR{السلون} — 9) The manuscripts \AR{والسلول}\footnote{The print has \AR{ولسلول}; Nallino's Addenda et emendanda (Part I, p. LXXIII) correct it to \AR{والسلول}.} — 10) P \AR{برسحان}, L \AR{ٮرشنجان} — 11) P \AR{ٮمعره مرڡلس}, L \AR{بمعره هوقلس}; see above, p. 174, note 7.

\ComPar{A06e}{e}{\Go{la-n17}{p. 17, l. 33}.}{}

On this \emph{Green Sea} opinions have differed. Reinaud, loc. cit., p. CCLXXXV, note 2, writes: «En grec, mer \Gr{πρασώδης}, du mot \Gr{πράσον}, signifiant \emph{poireau}» («In Greek, the \Gr{πρασώδης} sea, from the word \Gr{πράσον}, meaning \emph{leek}»); clearly, then, he took it to be the \emph{Indian Ocean}, a part of which, washing the coasts of Africa from the island of Menuthias (Zanzibar?) to the farthest east, is called \Gr{ἡ Πρασώδης ϑάλασσα} by Ptolemy (see p. 18, note 2). But «the direct course, called the Green Sea» cannot lie outside the sea of al-Qulzum itself; \Nal{176}moreover, the author afterwards denotes the part of the sea of al-Qulzum that adjoins the Indian Ocean by the words «at the beginning», to which, following Ptolemy, he gives the enormous breadth of 700 miles\PrNote{1}{176}{Or rather 400; see p. 168, note 3.}.

The parallel passage in Ibn Rusta, p. 84, is: «and the breadth near its end in the west, that is, at its nearest extremity, which is called the \emph{Last sea}, 200» (\AR{وعند منتهاه في المغرب اعني طرفه الادنى الذي يسمى بالبحر الاخير مائتا ميل}). With a small change of letters, «its extremity» (\AR{طرفه}) answers to «its direct course» (\AR{طريقه}), which al-Battānī has; likewise, in Arabic writing, \AR{الاخير}, «Last», differs little from \AR{الاخضر}, «Green».

Qudāma, p. 230, writes: «and the breadth near its end in the west, and at the place adjoining (or: joined to) the Green Sea, 200» (\AR{وعند منتهاه في المغرب والموضع المتصل بالبحر الاخضر مائتا ميل}). In the French translation of Qudāma's book, p. 174, note 2, de Goeje explains this: «Reinaud, Aboulféda, p. 211 (comp. aussi Ibn Khaldoun \emph{Prolég.} I, 96) dit que ce nom appartient à l’Océan Indien. Mais on l’emploie souvent aussi pour désigner l’Atlantique, et même la Méditerranée porte parfois ce nom. On pourrait croire que Kodâma a supposé avec Bâtiny [\emph{sic}, for al-Battānī] que l’Afrique, au sud de l’Abyssinie, tournait à l’ouest et se dirigeait vers l’océan Atlantique (comp. Reinaud, Introd., p. CCLXXXVI, note 2)\PrNote{2}{176}{But we have already seen (note \emph{d}, p. 167) that this conjecture of Reinaud is wholly false.}, mais la comparaison du texte avec celui d’Ibn Rosteh prouve que Kodâma n’a pas compris sa source et que c’est en réalité à l’Atlantique que le nom de mer Verte appartient ici» («Reinaud, Aboulféda, p. 211 (compare also Ibn Khaldūn, \emph{Prolégomènes} I, 96), says that this name belongs to the Indian Ocean. But it is often used also for the Atlantic, and even the Mediterranean sometimes bears this name. One might think that Qudāma supposed with al-Battānī that Africa, south of Abyssinia, turned west and ran towards the Atlantic Ocean, but a comparison of the text with that of Ibn Rusta proves that Qudāma did not understand his source, and that it is in reality to the Atlantic that the name of Green Sea belongs here»). But how can the Atlantic Ocean be called joined or adjoining to the sea of al-Qulzum, which we today call the Red Sea? Anyone can see that de Goeje's opinion too must be wholly rejected.

Let us now consider similar passages in other writers. Al-Masʿūdī, \emph{Prairies}, I, 237, has the following: «its length is 1400 miles; the breadth of its two extremities, which is the nearest place in its breadth, 200; the breadth in the middle, lastly, 700, which is its greatest breadth» (\AR{طوله الف واربعمائة ميل وعرض طرفيه مائتا ميل وهو اقرب المواضع في عرضه وعرضه في الوسط سبعمائة ميل وهو اكـــــبر العرض فيه}). The words «of its two extremities» (\AR{طرفيه}) are a small scribal error\PrNote{3}{176}{The same error in the description of the sea of al-Baṣra; see note \emph{d}, p. 168, note 4.} for \AR{طريقه}, «of its direct course»; so al-Masʿūdī's words agree with al-Battānī. — Al-Kharaqī, fol. 74v of manuscript P = 57v of manuscript L: «its end, towards the nearest extremity, which is called the \emph{Green Sea}, is 200 miles» (\AR{ومنتهاه الى طرفه} (\AR{طرف} codd.) \AR{الادنى الذي يسمّى البحر الاخضر مقدار مائتي ميل}).

Quṭb al-Dīn Maḥmūd al-Shīrāzī, \emph{al-Tuḥfa al-shāhiyya}, f. 155v: «Two hundred parasangs [= 600 miles] is the breadth of the beginning of the second gulf, which is called the Red Gulf, and whose extremity is called the Green Sea; its length towards the north is 460 parasangs [= 1380 miles]; where it becomes narrower, and that is its end, it comprises 60 parasangs [= 180 miles]» \AR{وهي عرض اصل الخليج الثاني ويُسمَّى الخليج الاحمر وطَرَفه} [\AR{يُعْرَف} add.] \AR{بالبحر الاخضر وطوله في الشمال اربعمائة وستّون فرسخًا وحيث يستدقّ وهو منتهاه ستّون فرسخًا}. Qāḍīzāde, in his commentary on ch. I (\emph{faṣl}) of the third section (\emph{bāb}) of the book \emph{al-Tadhkira}, f. 120v, says that the Red Gulf comprises 200 parasangs [= 600 miles] near its beginning (\AR{عنــد اصله}); «afterwards it becomes narrower, until its end comes to 60 parasangs [= 180 miles]» \AR{ثمّ انّه يستدقّ الى أن يصير منتهاه ستّين فرسخًا}.

«The nearest extremity», «the nearest direct course», etc., of almost all the Arab writers can only be explained as «nearest to us»; and since both the Arab authors and the Syrians (from whom the Arabs received those notions about the seas) lived in Syria and in Mesopotamia, the part of the sea of al-Qulzum nearest to them must plainly be the northern one. \Nal{177}Nor can «the end» be understood otherwise, since it is opposed to the beginning, that is, to the strait we call Bāb el-Mandeb. Jacob of Edessa confirms it most certainly; for he writes in the \emph{Hexaemeron} (p. LXVI of Hjelt's translation): «in latitudinem extrema parte australi 400 fere milliaria, septentrionali vero ad ducenta aut fortasse minus patet» («in breadth it extends about 400 miles at its southern end, but at the northern up to two hundred or perhaps less»). This being so, one might think that the true reading is the one Qudāma gives, and that in this passage the name \emph{Green Sea} belongs to the Mediterranean (as the Arabs sometimes, though rarely, say), which can rightly be called adjoining the northern end of the sea of al-Qulzum. There are, however, difficulties: it seems hardly probable that Qudāma alone kept the good reading and that all the others, even those older than Qudāma, corrupted the text; nor could one explain why the name \emph{Green Sea} is never mentioned in the passages of these descriptions that deal with the Mediterranean.

The true interpretation can, I think, be drawn from a passage of the Syriac astronomy of Barhebraeus, edited very recently by Nau. The author, who wrote in 1279, used the oldest Syriac authors and the Arab writers alike in describing the seas, lakes and rivers; of the Red Sea (\emph{yamā sūmāqā}) he has the following (p. 135 of the text): «The second [gulf that arises from the Indian Ocean] is the Red Sea, which is small and extends 400 miles in length; the breadth of its extremity, which is the \emph{yamā dh-sūph}, comprises 200 miles». This \emph{yamā dh-sūph} \RtoL{\Wd{SY}{ܝܡܐ} \Wd{SY}{ܕܣܘܦ}}, which is read already in the oldest Syriac translations of the Old and the New Testament, is the Hebrew name \emph{yam sūph} adapted to the nature of the Syriac language; it means «the sea of weeds» and denotes the stretch of the Red Sea in which Pharaoh, pursuing the Israelites, perished most miserably with his men. The first Syrian who compiled that description of the seas from Ptolemy's Geography would not leave out a name most famous in the sacred traditions; but the Arab who translated the Syriac, not knowing well what plant the word \emph{sūph} answered to, rightly rendered it, for the sense, as «\emph{Green Sea}». — So al-Battānī's reading is the best; Qudāma's \AR{المتصل}, «joined, adjoining», is an error or a false correction for \AR{المسمى}, «called».\footnote{Nallino's Addenda et emendanda (Part II, pp. XXIII–XXIV) give a letter of de Goeje on this note, who finds Nallino's solution very ingenious but uncertain, and holds «\AR{طريقه}» a corruption of «\AR{طرفه}»; they are translated with Part II.}

\setcounter{footnote}{0}\ComHead{On chapter 7}{A07}{}{On chapter 7}

\ComPar{A07a}{a}{\Go{la-n20}{p. 20, ll. 22–30}.}{}

\LFig{\begin{tikzpicture}[x=0.9932pt,y=-0.9932pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (119.00,126.00);
\draw[line width=1.10pt] (62.27,69.88) circle[radius=50.97];  % the meridian ABGD
\draw[line width=1.12pt] (17.50,45.51) arc[start angle=125.09,end angle=106.30,radius=311.82];
\draw[line width=1.07pt] (11.38,66.96) arc[start angle=99.07,end angle=83.21,radius=369.23];
\draw[line width=1.11pt] (86.00,24.77) arc[start angle=252.98,end angle=160.03,radius=70.28];
\draw[line width=1.23pt,line cap=round] (84.05,28.61)--(82.69,30.91) (81.84,32.67)--(80.61,34.58) (79.56,36.87)--(78.33,38.78) (77.37,41.03)--(76.50,42.39) (75.72,44.66)--(74.65,46.36) (73.49,48.94)--(72.48,50.70) (71.29,53.18)--(70.32,54.71) (69.53,56.45)--(68.57,58.22);
\draw[line width=1.23pt,line cap=round] (67.56,60.42)--(66.62,62.20) (65.62,64.50)--(64.65,66.10) (63.73,68.21)--(62.74,70.08) (57.88,80.32)--(56.91,82.14) (55.87,84.32)--(54.87,86.04) (54.00,87.99)--(52.77,89.90) (51.90,91.94)--(50.84,93.45) (49.99,95.48)--(48.99,97.20);
\draw[line width=1.23pt,line cap=round] (48.19,98.96)--(47.19,100.68) (46.45,102.29)--(45.46,104.16) (44.72,106.02)--(43.63,107.85) (42.69,109.98)--(42.09,110.99) (85.33,25.36)--(84.45,27.11) (61.66,72.29)--(60.81,73.97) (41.22,112.80)--(40.29,114.65);
\node at (89.61,18.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.49pt}{7.51pt}{P}};
\node at (8.66,44.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.92pt}{7.39pt}{A}};
\node at (41.52,53.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.88pt}{7.15pt}{T}};
\node at (3.08,66.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.48pt}{7.63pt}{B}};
\node at (31.38,75.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.42pt}{7.27pt}{H}};
\node at (62.43,79.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.19pt}{7.39pt}{E}};
\node at (119.70,68.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.99pt}{7.39pt}{D}};
\node at (114.75,89.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{7.75pt}{G}};
\node at (35.91,120.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{7.51pt}{Z}};
\end{tikzpicture}}

To compute the \emph{solstitial amplitude}\PrNote{1}{177}{It is the arc of the horizon between the point of the east or the west and the place of the horizon from which the solstitial point of the ecliptic rises; if it is counted from the east point it is called the \emph{rising amplitude} (\emph{saʿat al-mashriq}), if from the west point, the \emph{setting amplitude} (\emph{saʿat al-maghrib}). The author can also call the amplitudes \emph{azimuth}, since with the Arabs the beginning of the azimuths is taken from the east or the west point, not, as always with us, from the north or the south point.}, given the greatest semidiurnal arc (P) and the obliquity of the ecliptic (\Gr{ε}).

Let ABGD be the meridian circle, AEG the equinoctial circle (whose poles are P and Z), BED the horizon, H the solstitial point of the ecliptic; then TH = \Gr{ε}, AT = P, HE = the solstitial amplitude. With this construction Ptolemy, \emph{Almag.} II, 2 (ed. Halma, vol. I, pp. 67–69), proves \LDisp{}{$\displaystyle \frac{\text{chord}\,2AT}{\text{chord}\,2AE} = \frac{\text{chord}\,2TZ}{\text{chord}\,2ZH} \times \frac{\text{chord}\,2HB}{\text{chord}\,2BE},$}\noindent{}that \Nal{178}is, \LDisp{}{$\displaystyle \frac{\text{chord}\,2P}{\text{chord}\,180^\circ} = \frac{\text{chord}\,180^\circ}{\text{chord}\,(180^\circ - 2\varepsilon)} \times \frac{\text{chord}\,(180^\circ - 2\ \text{sol. ampl.})}{\text{chord}\,180^\circ}.$}\noindent{}Using sines instead of chords, one finds \LDisp{}{$\displaystyle \frac{\sin P}{R} = \frac{R\,\cos(\text{sol. ampl.})}{\cos\varepsilon \times R},$}\noindent{}whence al-Battānī's formula: \LDisp{(\Gr{α})}{$\displaystyle \cos(\text{sol. ampl.}) = \frac{\cos\varepsilon\,\sin P}{R}.$}

\ComPar{A07b}{b}{\Go{la-n20}{p. 20, ll. 34–41}.}{}

To compute the \emph{amplitude} of any point of the ecliptic that is not the solstitial point, given the semidiurnal arc of that point and the obliquity of the ecliptic.

In the formula of the preceding problem it is enough to call P the semidiurnal arc of the given point of the ecliptic, and to use \Gr{δ}, the declination of the same given point, instead of the whole obliquity. Al-Battānī's formula follows at once: \LDisp{(\Gr{α})}{$\displaystyle \cos(\text{ampl.}) = \frac{\cos\delta\,\sin P}{R}.$}

\ComPar{A07c}{c}{\Go{la-n21}{p. 21, ll. 1–6}.}{}

Given the latitude \Gr{φ} of the city and the declination \Gr{δ} of the proposed point of the ecliptic, to compute the \emph{amplitude}.

In the preceding figure BZ is plainly the altitude of the pole above the horizon of the given city, that is, the latitude \Gr{φ}. Ptolemy, \emph{Almag.} II, 3 (ed. Halma, vol. I, pp. 71–72), proves geometrically \LDisp{}{$\displaystyle \frac{\text{chord}\,2ZA}{\text{chord}\,2AB} = \frac{\text{chord}\,2ZT}{\text{chord}\,2TH} \times \frac{\text{chord}\,2HE}{\text{chord}\,2EB},$}\noindent{}that is\footnote{In the numerator of the third fraction the print has «chord sol. ampl.» for the chord of the double arc, «chord 2 sol. ampl.», as in the formula before it; the 2 is set here.}, \LDisp{}{$\displaystyle \frac{\text{chord}\,180^\circ}{\text{chord}\,(180^\circ - 2\varphi)} = \frac{\text{chord}\,180^\circ}{\text{chord}\,2\varepsilon} \times \frac{\text{chord}\,2\ \text{sol. ampl.}}{\text{chord}\,180^\circ}.$}\noindent{}With sines put for chords, the amplitude of any point of the ecliptic for that of the solstitial point, and so the declination \Gr{δ} of the given point for the whole obliquity \Gr{ε}, one finds \LDisp{}{$\displaystyle \frac{R}{\cos\varphi} = \frac{\sin(\text{ampl.})}{\sin\delta},$}\noindent{}whence at once al-Battānī's formula: \LDisp{(\Gr{α})}{$\displaystyle \sin(\text{ampl.}) = R\,\frac{\sin\delta}{\cos\varphi}.$}

Ḥabash, a contemporary of al-Battānī, fol. 92r, has three other formulas besides this one. The first (since cosec $x = R^2/\sin x$, and Ḥabash, ff. 85r–87v, gives a table of the cosecants divided by \emph{R}, that is, cosec/R = R/sin) is \LDisp{}{$\displaystyle \sin(\text{ampl.}) = \frac{\operatorname{cosec}(90^\circ - \varphi)}{R}\,\sin\delta.$}\noindent{}The second, since $\sin\delta = \sin\varepsilon \sin L / R$ (where L is the longitude of the point of the ecliptic), is \LDisp{}{$\displaystyle \sin(\text{ampl.}) = \frac{\sin\varepsilon\,\sin L}{\cos\varphi}.$}\noindent{}The third was plainly found by orthographic projection: \LDisp{}{$\displaystyle \sin(\text{ampl.}) = \sqrt{(\operatorname{tg}\varphi\,\sin\delta)^2 + \sin^2\delta}.$}

\setcounter{footnote}{0}\ComHead{On chapter 8}{A08}{\Nal{179}}{On chapter 8}

\ComPar{A08a}{a}{\Go{la-n21}{p. 21}.}{}

To compute the \emph{altitude} \Gr{φ} \emph{of the pole}, given the difference between the equinoctial day (of 12 hours) and the longest day, that is, given the difference between the equinoctial semidiurnal arc (of 90 degrees) and the greatest semidiurnal arc.

First al-Battānī teaches how to find «the distance of the rising of the beginning of Cancer from the north point», which in the following figure is plainly represented by the arc HD, the same as the arc HE (that is, the solstitial amplitude) increased by ninety degrees; so the sine of that distance is the cosine of the solstitial amplitude, and al-Battānī's rule follows at once from the formula of note \emph{a} on ch. VII: \LDisp{(\Gr{α})}{$\displaystyle \sin(\text{dist. of the rising of }0^\circ\text{ Cancer from the north point}) = \frac{\cos\varepsilon\,\sin P}{R}.$}\noindent{}The arc EH is what the author now calls «the distance of the rising of the beginning of Cancer from the point of the rising of the equinox», that is, what he had called «the solstitial amplitude» in the preceding chapter. This premised, al-Battānī gives the formula \LDisp{(\Gr{β})}{$\displaystyle \sin\varphi = \frac{\sin(P - 90^\circ) \times \sin(\text{dist. of }0^\circ\text{ Cancer from the north point})}{\sin(\text{dist. of Cancer from the equinoctial rising})} \times \frac{R}{\sin P},$}\noindent{}which, since $\sin(P - 90^\circ) = -\cos P$, may be written\PrNote{1}{179}{It is easily reduced to our $\operatorname{tg}\varphi = -\cos P \operatorname{cotg}\varepsilon$ if $\cos\varepsilon \sin P / R$ is put for cos sol. ampl., and $R \sin\varepsilon / \cos\varphi$ for sin sol. ampl., as the author taught in ch. VII.} \LDisp{}{$\displaystyle \sin\varphi = -\frac{\cos P}{\sin P} \times \frac{\cos(\text{sol. ampl.})}{\sin(\text{sol. ampl.})} \times R.$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (128.50,118.00);
\draw[line width=1.17pt] (67.46,62.23) circle[radius=50.82];  % the meridian ABGD
\draw[line width=1.20pt] (22.56,38.44) arc[start angle=124.41,end angle=105.51,radius=309.20];
\draw[line width=1.14pt] (16.70,59.78) arc[start angle=98.60,end angle=82.51,radius=362.92];
\draw[line width=1.19pt] (90.62,16.99) arc[start angle=252.39,end angle=159.47,radius=70.10];
\draw[line width=1.41pt,line cap=round] (88.52,20.69)--(87.33,23.18) (86.59,24.86)--(85.24,27.34) (84.44,29.16)--(83.33,31.06) (82.40,33.36)--(81.29,35.26) (80.59,36.93)--(79.35,39.13) (78.54,41.08)--(77.44,43.14) (76.41,45.21)--(75.34,47.17) (74.78,48.75)--(73.64,50.80);
\draw[line width=1.41pt,line cap=round] (72.91,52.53)--(71.67,54.73) (70.93,56.61)--(70.01,58.45) (69.10,60.69)--(68.37,62.09) (63.16,72.62)--(62.13,74.71) (61.16,76.86)--(60.19,78.51) (59.34,80.44)--(58.24,82.50) (57.43,84.24)--(56.56,86.17) (55.64,88.02)--(54.67,89.67);
\draw[line width=1.41pt,line cap=round] (53.83,91.44)--(52.96,93.37) (52.15,94.99)--(51.19,96.87) (50.37,98.61)--(49.30,100.57) (48.40,102.50)--(47.88,103.58) (89.95,17.72)--(89.14,19.38) (66.97,64.68)--(66.14,66.38) (47.04,105.41)--(46.35,106.83);
\node at (94.06,10.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.16pt}{7.51pt}{P}};
\node at (13.79,37.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{7.39pt}{A}};
\node at (46.54,46.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.27pt}{T}};
\node at (8.62,59.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.72pt}{7.74pt}{B}};
\node at (36.90,67.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.63pt}{7.27pt}{H}};
\node at (67.80,71.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.30pt}{7.39pt}{E}};
\node at (124.67,59.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.27pt}{D}};
\node at (119.82,80.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.82pt}{7.62pt}{G}};
\node at (41.54,113.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.94pt}{7.15pt}{Z}};
\end{tikzpicture}}

The formula comes from Ptolemy's construction, \emph{Almag.} II, 3 (ed. Halma, vol. I, pp. 69–70). Let the figure be as in the notes on the preceding chapter; Ptolemy proves \LDisp{}{$\displaystyle \frac{\text{chord}\,2ET}{\text{chord}\,2AT} = \frac{\text{chord}\,2EH}{\text{chord}\,2HB} \times \frac{\text{chord}\,2BZ}{\text{chord}\,2ZA},$}\noindent{}that is, \LDisp{}{$\displaystyle \frac{\text{chord}\,(180^\circ - 2P)}{\text{chord}\,2P} = \frac{\text{chord}\,2\ \text{sol. ampl.}}{\text{chord}\,(180^\circ - 2\ \text{sol. ampl.})} \times \frac{\text{chord}\,2\varphi}{\text{chord}\,180^\circ}.$}\noindent{}With sines put for chords, \LDisp{}{$\displaystyle \frac{\cos P}{\sin P} = \frac{\sin(\text{sol. ampl.})}{\cos(\text{sol. ampl.})} \times \frac{\sin\varphi}{R},$}\noindent{}whence \LDisp{}{$\displaystyle \sin\varphi = \frac{\cos P}{\sin P} \times \frac{\cos(\text{sol. ampl.})}{\sin(\text{sol. ampl.})} \times R,$}\noindent{}where cos P is positive because Ptolemy considered the difference between the least semidiurnal arc and the equinoctial semidiurnal arc, that is, 90° − P instead of P − 90°.

\setcounter{footnote}{0}\ComHead{On chapter 9}{A09}{\Nal{180}}{On chapter 9}

\ComPar{A09a}{a}{\Go{la-n21}{pp. 21–22}.}{}

Given the altitude \Gr{φ} of the pole, to find the \emph{greatest} or the \emph{least semidiurnal arc of the sun}.

With the preceding figure Ptolemy, \emph{Almag.} II, 3 (ed. Halma, vol. I, pp. 70–71), proves \LDisp{}{$\displaystyle \frac{\text{chord}\,2ZB}{\text{chord}\,2BA} = \frac{\text{chord}\,2ZH}{\text{chord}\,2HT} \times \frac{\text{chord}\,2TE}{\text{chord}\,2EA},$}\noindent{}that is, \LDisp{}{$\displaystyle \frac{\text{chord}\,2\varphi}{\text{chord}\,(180^\circ - 2\varphi)} = \frac{\text{chord}\,(180^\circ - 2\varepsilon)}{\text{chord}\,2\varepsilon} \times \frac{\text{chord}\,(180^\circ - 2P)}{\text{chord}\,180^\circ}.$}\noindent{}With sines put for chords, \LDisp{}{$\displaystyle \frac{\sin\varphi}{\cos\varphi} = \frac{\cos\varepsilon\,\sin(90^\circ - P)}{\sin\varepsilon \times R},$}\noindent{}whence \LDisp{}{$\displaystyle \sin(90^\circ - P) = R\,\frac{\sin\varphi\,\sin\varepsilon}{\cos\varphi\,\cos\varepsilon}.$}\noindent{}Ptolemy had considered the shortfall of the shortest day with respect to the equinoctial day, that is, 90° − \emph{P}; al-Battānī, on the other hand, the excess of the longest day, that is, \emph{P} − 90°, so that his formula is \LDisp{(\Gr{α})}{$\displaystyle \sin(P - 90^\circ) = -\cos P = R\,\frac{\sin\varphi\,\sin\varepsilon}{\cos\varphi\,\cos\varepsilon}.$}\noindent{}If another arc is sought instead of the greatest semidiurnal arc, let the declination (\Gr{δ}) of the point of the ecliptic that the sun occupies on the given day be put in place of the obliquity \Gr{ε}; al-Battānī's formula becomes\PrNote{1}{180}{We, using tangents and taking the radius $R = 1$, write more briefly $-\cos P = \operatorname{tg}\varphi\,\operatorname{tg}\delta$.} \LDisp{(\Gr{β})}{$\displaystyle -\cos P = R\,\frac{\sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta}.$}

\setcounter{footnote}{0}\ComHead{On chapter 10}{A10}{}{On chapter 10}

\ComPar{A10a}{a}{\Go{la-n22}{p. 22}.}{}

To compute the \emph{altitude h of the sun}, or the \emph{zenith distance} \Gr{ζ} (= 90° − \emph{h}), from the shadow of the gnomon, divided into 12 parts.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (143.00,146.00);
\draw[line width=0.95pt] (134.79,21.01) -- (134.80,72.56);  % the gnomon AB
\draw[line width=0.87pt] (58.77,72.94) -- (134.80,72.56);  % the shadow CB
\draw[line width=0.96pt] (134.79,21.01) -- (58.77,72.94);  % the ray AC
\draw[line width=0.65pt] (123.54,28.37) arc[start angle=145.47,end angle=180.00,radius=13.66];
\draw[line width=0.74pt] (69.98,65.23) arc[start angle=-34.53,end angle=0.00,radius=13.61];
\draw[line width=0.89pt,line cap=round] (115.88,20.86)--(118.09,20.92) (125.77,20.81)--(128.46,20.79) (130.68,20.90)--(132.32,20.72) (15.39,20.98)--(17.36,21.02) (20.32,21.04)--(22.77,20.99) (48.76,21.04)--(51.21,20.99) (75.63,21.03)--(78.44,20.98) (81.60,20.96)--(83.80,20.96);
\draw[line width=0.89pt,line cap=round] (86.40,20.97)--(88.61,20.90) (91.12,20.94)--(93.57,21.02) (96.49,21.01)--(98.58,20.97) (101.23,20.94)--(103.55,20.96) (25.36,21.04)--(27.93,20.99) (31.12,21.01)--(34.29,21.01) (34.29,21.01)--(34.29,23.30) (36.89,21.08)--(39.21,21.05);
\draw[line width=0.89pt,line cap=round] (42.20,21.01)--(45.36,21.02) (53.94,21.06)--(57.23,21.10) (59.69,21.06)--(62.49,21.05) (65.81,21.03)--(68.38,21.06) (70.61,21.03)--(73.18,21.06) (106.25,20.98)--(108.21,21.00) (111.17,21.02)--(113.15,20.95) (134.77,80.00)--(134.70,82.46);
\draw[line width=0.89pt,line cap=round] (134.68,84.70)--(134.76,87.75) (134.72,90.08)--(134.76,93.13) (134.77,95.69)--(134.78,98.37) (134.77,100.49)--(134.78,103.17) (134.84,105.78)--(134.78,108.00) (134.84,110.51)--(134.79,112.60) (134.76,115.14)--(134.86,117.36) (134.83,119.69)--(134.89,122.49);
\draw[line width=0.89pt,line cap=round] (135.05,124.81)--(134.94,127.26) (134.91,129.69)--(134.77,132.63) (134.86,135.06)--(134.86,137.26) (134.89,139.45)--(134.94,141.18) (34.19,29.64)--(34.24,31.96) (34.28,34.39)--(34.24,36.96) (34.24,39.22)--(34.23,41.07) (34.14,43.66)--(34.29,45.28);
\draw[line width=0.89pt,line cap=round] (34.33,48.26)--(34.24,50.35) (34.28,53.13)--(34.30,56.29) (34.28,59.26)--(34.28,61.70) (34.28,64.41)--(34.41,66.72) (34.28,69.34)--(34.28,71.78) (34.29,74.87)--(34.35,77.44) (34.30,79.43)--(34.35,81.76) (34.37,83.42)--(34.40,85.15);
\draw[line width=0.89pt,line cap=round] (57.50,73.76)--(55.76,74.87) (53.37,76.60)--(51.63,77.72) (49.81,79.00)--(47.89,80.39) (45.55,82.05)--(44.06,83.12) (42.33,84.28)--(40.59,85.40) (38.83,86.76)--(37.36,87.69) (34.25,87.33)--(34.75,90.64) (12.62,21.01)--(13.68,21.01);
\draw[line width=0.89pt,line cap=round] (12.62,21.01)--(12.87,24.02) (12.68,26.43)--(12.79,28.41) (12.94,31.07)--(13.15,33.31) (13.47,35.51)--(13.68,38.46) (14.23,41.32)--(14.74,44.06) (15.18,46.47)--(15.72,48.65) (16.33,51.13)--(17.43,55.10) (18.22,57.75)--(19.29,60.93);
\draw[line width=0.89pt,line cap=round] (20.12,63.43)--(21.09,65.57) (22.20,68.46)--(23.04,70.18) (24.19,72.67)--(25.08,74.62) (26.28,76.86)--(27.12,78.58) (28.38,80.68)--(29.40,82.45) (30.82,84.69)--(32.02,86.55) (36.14,92.42)--(37.57,94.28) (39.14,96.26)--(40.57,98.12);
\draw[line width=0.89pt,line cap=round] (42.07,100.04)--(44.32,102.38) (45.71,103.94)--(47.46,105.71) (49.35,107.59)--(50.91,109.07) (52.59,110.63)--(54.31,112.10) (55.73,113.43)--(58.00,115.27) (60.02,116.80)--(62.46,118.61) (64.43,120.06)--(66.68,121.43) (68.77,123.02)--(71.03,124.25);
\draw[line width=0.89pt,line cap=round] (73.56,125.74)--(75.58,126.84) (77.87,128.12)--(80.10,129.25) (81.63,130.00)--(84.32,131.31) (86.51,132.29)--(88.72,133.21) (91.06,134.09)--(93.14,134.89) (95.96,135.82)--(98.42,136.68) (100.45,137.22)--(102.06,137.69) (104.69,138.36)--(106.35,138.85);
\draw[line width=0.89pt,line cap=round] (108.32,139.33)--(110.54,139.72) (113.26,140.31)--(114.75,140.54) (117.20,140.92)--(119.42,141.27) (121.60,141.44)--(123.95,141.70) (126.59,141.92)--(128.70,142.07) (131.06,142.15)--(133.87,142.22);
\draw[decorate,decoration={brace,amplitude=6.35pt},line width=0.74pt] (53.50,19.54) -- (113.90,19.54);  % the brace of cos h
\draw[decorate,decoration={brace,amplitude=4.37pt},line width=0.74pt] (35.00,25.24) -- (35.00,78.84);  % the brace of sin h
\draw[decorate,decoration={brace,amplitude=4.67pt},line width=0.74pt] (136.20,29.44) -- (136.20,63.64);  % the brace of p
\node at (5.46,21.58) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.38pt}{7.51pt}{D}};
\node at (33.96,15.32) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.74pt}{7.74pt}{G}};
\node at (138.20,73.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{8.26pt}{8.82pt}{B}};
\node at (58.00,78.68) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.20pt}{7.74pt}{C}};
\node at (26.28,90.64) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.24pt}{7.86pt}{F}};
\node at (140.59,140.84) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.86pt}{7.51pt}{E}};
\node at (145.11,47.52) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.41pt}{7.27pt}{p}};
\node at (80.99,9.96) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{24.14pt}{7.27pt}{cos h}};
\node at (51.76,50.68) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{22.63pt}{8.82pt}{sin h}};
\node at (99.60,77.58) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.62pt}{horizontal shadow}};
\node at (139.85,19.44) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.91pt}{7.98pt}{A}};
\node at (114.83,26.08) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.20pt}{7.15pt}{h}};
\node at (76.55,67.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.77pt}{7.03pt}{h}};
\end{tikzpicture}}

I. From the \emph{horizontal shadow}. Let the parts of the gnomon (that is, of the side AB) be called \emph{p}; the author teaches, ll. 13–15, that \LDisp{(\Gr{α})}{$\displaystyle \text{horizontal shadow} = p\,\frac{\cos h}{\sin h}.$}\noindent{}The proposition can easily be derived in this way: with the radius AD of sixty parts (to which the author refers the trigonometric functions) let the quadrant of a circle EFD be described; from the similarity of the right-angled triangles ABC and AGF one gathers at once \LDisp{}{$\displaystyle CB : AB = GA : FG,$} \LDisp{}{$\displaystyle \text{horizontal shadow} : p = \cos h : \sin h.$}

\Nal{181}It could have been derived more easily from the theorem that in any plane triangle the sides are to one another as the sines of the angles opposite them. But this proposition seems to have been unknown to the Arabs of that age\PrNote{1}{181}{The proposition «in any spherical triangle the sines of the angles are directly proportional to the sines of the opposite sides», on the other hand, as far as right-angled triangles are concerned, seems from a passage of the book on the quadrilateral written by Naṣīr al-Dīn al-Ṭūsī to have been known already before al-Battānī to the mathematician Thābit ibn Qurra, who died in the month of Ṣafar 288 H (February 901); see H. Suter, \emph{Zur Geschichte der Trigonometrie}, in Bibliotheca Mathematica, edited by G. Eneström, new series, vol. VII, Stockholm 1893, p. 7.}; it is read later in Naṣīr al-Dīn al-Ṭūsī, who died in July 1274, as von Braunmühl, I, pp. 66–67, rightly says\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIII) add that al-Bīrūnī already mentions the theorem as a thing known to all (\emph{Chronology}, p. 184 of the text, p. 166 of the translation).}.

The author then teaches how to find «the hypotenuse\PrNote{2}{181}{Or «the diameter»; in Arabic \emph{quṭr} means both things, for the hypotenuse is always the diameter of the circle circumscribed about a right-angled triangle.} of the shadow triangle», that is, the side AC; plainly \LDisp{(\Gr{β})}{$\displaystyle \text{hypotenuse of the shadow triangle} = \sqrt{\text{horizontal shadow}^2 + p^2}.$}\noindent{}And since $\sin h = R\,AB/AC$, we shall also have \LDisp{(\Gr{γ})}{$\displaystyle \sin h = \frac{Rp}{\sqrt{\text{horizontal shadow}^2 + p^2}}.$}

II. From the \emph{vertical shadow}. The author, ll. 30–32, states it as \LDisp{(\Gr{δ})}{$\displaystyle \text{vertical shadow} = p\,\frac{\sin h}{\cos h};$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (88.00,123.80);
\draw[line width=1.10pt] (12.73,10.42) -- (72.56,10.75);  % the gnomon BA
\draw[line width=1.03pt] (12.73,10.42) -- (11.85,111.25);  % the umbra erecta BC
\draw[line width=0.79pt] (66.43,20.89) arc[start angle=121.14,end angle=180.00,radius=11.85];
\draw[line width=0.69pt] (11.85,92.02) arc[start angle=-90.00,end angle=-58.86,radius=19.23];
\draw[line width=1.10pt,line cap=round] (69.88,14.94)--(68.90,16.72) (65.62,22.33)--(64.13,24.59) (63.00,26.24)--(61.70,28.87) (60.58,30.54)--(59.49,32.38) (58.31,34.13)--(56.88,36.76) (55.82,38.46)--(54.68,40.48) (53.36,42.46)--(52.31,44.56) (50.90,46.38)--(49.76,48.40);
\draw[line width=1.10pt,line cap=round] (48.63,50.13)--(47.84,51.88) (46.42,54.00)--(45.38,55.99) (44.32,57.66)--(43.34,59.44) (42.15,61.18)--(40.89,63.49) (39.54,65.37)--(38.74,66.93) (37.47,68.99)--(36.07,71.23) (34.91,72.96)--(33.90,74.78) (32.67,76.79)--(31.34,79.11);
\draw[line width=1.10pt,line cap=round] (30.01,81.12)--(29.00,83.01) (27.58,85.24)--(26.44,87.18) (25.02,89.32)--(24.42,90.57) (23.10,92.62)--(22.07,94.19) (20.66,96.60)--(19.69,98.16) (18.38,100.44)--(17.41,102.00) (15.97,104.17)--(15.17,105.56) (71.97,11.73)--(70.85,13.59);
\draw[line width=1.10pt,line cap=round] (67.94,18.40)--(66.96,20.03) (14.02,107.66)--(12.98,109.38);
\node at (7.32,9.32) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.56pt}{7.24pt}{B}};
\node at (78.93,10.64) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.95pt}{7.72pt}{A}};
\node at (9.64,116.64) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.82pt}{8.33pt}{C}};
\node at (56.35,18.22) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.35pt}{7.16pt}{h}};
\node at (38.11,5.80) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{34.60pt}{4.64pt}{gnomon}};
\node[rotate=90.0] at (6.28,63.25) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.40pt}{vertical shadow}};
\node[rotate=74.6] at (20.21,79.32) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{22.22pt}{7.78pt}{90°−h}};
\end{tikzpicture}}

then he gives two formulas: \LDisp{(\Gr{ε})}{$\displaystyle \sin\zeta = \cos h = \frac{Rp}{\sqrt{\text{vertical shadow}^2 + p^2}},$}\noindent{}which is derived very easily, like (\Gr{γ}); \LDisp{(\Gr{ζ})}{$\displaystyle \sin h = \frac{R \times \text{vertical shadow}}{\sqrt{\text{vertical shadow}^2 + p^2}},$}\noindent{}which only represents the well-known definition $\sin h = R\,BC/AC$.

Had the author divided the gnomon into 60 parts (as he had already taken a radius of 60 parts, to which he refers the sine, the versed sine and the cosine), these shadows would plainly have become true trigonometric functions, and the formulas just found could have been written \LDisp{(\Gr{α}′)}{$\displaystyle \operatorname{cotg} h = R\,\frac{\cos h}{\sin h} \qquad (\beta')\quad \operatorname{cosec} h = \sqrt{R^2 + \operatorname{cotg}^2 h}$} \LDisp{(\Gr{γ}′)}{$\displaystyle \sin h = \frac{R^2}{\operatorname{cosec} h} \qquad (\delta')\quad \operatorname{tg} h = R\,\frac{\sin h}{\cos h}$} \LDisp{(\Gr{ε}′)}{$\displaystyle \cos h = \frac{R^2}{\sec h} \qquad (\zeta')\quad \sin h = R\,\frac{\operatorname{tg} h}{\sec h};$}\noindent{}which, when $R = 1$ is taken, as is the present custom, correspond entirely to our trigonometric formulas. It is worth quoting here the words of Delambre, pp. 16–17: «Les Arabes avaient donc, au tems d’Albategni, des tables des quantités, $\text{ombre} = \sigma = \nu\,\frac{\cos h}{\sin h} = 12 \cot h = 12\,\text{tang}\,N$, et par conséquent des tables de tangentes, mais calculées pour le rayon 12, tandis que les sinus étaient calculés pour le rayon 60; mais en multipliant ces tangentes par 5, ou 10/2, on aurait eu les tangentes pour le rayon 60. ..... Voilà bien la première idée des tangentes; voilà des tables qui donnent les tangentes de tous les arcs, et par lesquelles tout arc peut être connu d’après sa tangente. Le malheur est ce choix du rayon de douze parties, qui étaient encore une imitation d’une pratique grecque\PrNote{1}{182}{More correctly von Braunmühl, I, p. 51: «Unzweifelhaft folgt er hierin indischen Vorbildern, denn, wie wir schon sahen (S. 39), teilten auch die Inder das Gnomon in 12 Finger, während Ptolemaeus die Einteilung in 60\textsuperscript{\itshape p} hat [\emph{Almag.} II, 5, ed. Halma, vol. I, p. 75]» («Without doubt he follows Indian models in this, for, as we have already seen (p. 39), the Indians too divided the gnomon into 12 fingers, while Ptolemy has the division into 60 parts»).}. Albategni ne sentit pas l’utilité de ces tangentes pour les calculs trigonometriques, et la preuve, c’est qu’il n’a pas changé le rayon» \Nal{182}(«So in al-Battānī's time the Arabs had tables of the quantities shadow = \Gr{σ} = \Gr{ν} cos h/sin h = 12 cot h = 12 tan N, and consequently tables of tangents, but computed for the radius 12, while the sines were computed for the radius 60; by multiplying these tangents by 5, or 10/2, one would have had the tangents for the radius 60. ..... Here indeed is the first idea of the tangents; here are tables that give the tangents of all arcs, and by which any arc can be known from its tangent. The misfortune is this choice of a radius of twelve parts, which was again an imitation of a Greek practice. Albategni did not feel the usefulness of these tangents for trigonometric computations, and the proof is that he did not change the radius»).

The historians of mathematics among us agree with one voice that Abū l-Wafāʾ (who died in the month of Rajab 388 = July 998) was the first to use the shadows as trigonometric functions and to make tables of cotangents for the radius 1 and for the radius 60\textsuperscript{\itshape p}. This universal opinion, however, does not seem right to me, since already in the astronomical work of Ḥabash, al-Battānī's contemporary, the shadows are referred to the radius 60\textsuperscript{\itshape p}, like the sines (fol. 97r–v); indeed, ff. 85r–87v give tables which, taking the radius as 60\textsuperscript{\itshape p}, contain for every degree of the quadrant the tangents (\emph{ẓill maʿkūs}, «the inverted shadow»), the cotangents (\emph{ẓill mustawī}, «the straight shadow»)\PrNote{2}{182}{M. Curtze (in \emph{Bibliotheca Mathematica herausgegeben von G. Eneström}, new series, vol. X, 1896, p. 71) is mistaken when he says of the words umbra recta and umbra versa: «vor Abû ’l-Wafâ, der 998 starb, waren sie überhaupt als \emph{termini technici} nicht bekannt» («before Abū l-Wafāʾ, who died in 998, they were not known at all as technical terms»).}, the tangents multiplied by 0\textsuperscript{\itshape p} 26′ 11″ 34‴, and lastly the cosecants (\emph{quṭr al-ẓill}, «the hypotenuse of the shadow») divided by the radius, that is, cosec/R = R/sin. And he uses these trigonometric functions, computed to the seconds, here and there in his formulas.

What al-Battānī calls \emph{ẓill mabsūṭ}, «the extended or spread shadow», other Arabs call \emph{ẓill thānī}, «the second shadow», or \emph{ẓill mustawī}, «the straight shadow». The tangent, on the other hand, which al-Battānī calls \emph{ẓill qāʾim}, «the standing shadow», or \emph{ẓill muntaṣab}, «the erect shadow», others mostly call \emph{ẓill awwal}, «the first shadow», or \emph{ẓill maʿkūs}, «the inverted shadow».

With the Arabs a threefold division of the gnomon is found. The first is the one the Indians always use, which al-Battānī adopted as the most usual of all with the calculators; it comprises 12 parts, called digits (\emph{aṣābiʿ}), and can be used only in dialling. Another, also set up for dialling but rarer than the first\PrNote{3}{182}{And later; for, as far as the published Arab writers go, it is not found before the thirteenth century; see Aboul Hhassan, ch. XV, p. 152 (where 6 2/3); Barhebraeus, p. 178 of the text (where 7); al-Jaghmīnī, p. 270 (where 7 and 6 1/2); Oloug Beg, p. 61 of the text, 85 of the translation (where 7).}, counts 7, or 6 2/3, or 6 1/2 parts, called feet (\emph{aqdām}). The third, lastly, which serves dialling and trigonometry at once, gives a division into sixtieths (\emph{ajzāʾ}). — Oloug Beg, p. 61 of the text, 85 of the translation, says that the calculators always refer the first shadow (the tangent) to a gnomon of 60 parts, and the second shadow (the cotangent) indifferently to a gnomon of 60, 12 or 7 parts.

The gnomon shows the shadow of the upper limb of the solar disc, not of the center of the sun, so that the altitude found with the gnomon exceeds the true altitude by about 16 minutes. Neither the Greeks nor al-Battānī seem to have noticed this; only later Ibn Yūnus, ch. XI, as Delambre, p. 102, relates, «dans un discours sur l’ombre, il démontre géometriquement que l’ombre du gnomon est celle du bord supérieur; il ne dit rien de la pénombre» («in a discourse on the shadow, proves geometrically that the shadow of the gnomon is that of the upper limb; he says nothing of the penumbra»).

\setcounter{footnote}{0}\ComHead{On chapter 11}{A11}{\Nal{183}}{On chapter 11}

\ComPar{A11a}{a}{\Go{la-n23}{p. 23}.}{}

To find the \emph{azimuth of the altitude}, that is, from the given altitude \emph{h} of the sun to find \emph{the azimuth of this circle of altitude} (that is, \emph{the azimuth of the sun}) on the horizon of a place on the earth of known latitude \Gr{φ}.

Leaving out the proofs, the author teaches the formulas: \LDisp{(\Gr{α})}{$\displaystyle \text{sine of the difference of the horizon} = \frac{\sin h\,\sin\varphi}{\cos\varphi}$} \LDisp{(\Gr{β})}{$\displaystyle \sin(\text{azimuth}) = R\,\frac{\sin(\text{rising ampl.}) \pm \sin(\text{diff. of the horizon})}{\cos h}.$}

Both were plainly derived by the orthographic projection of the sphere. The name \emph{sine of the difference} (or \emph{of the variation}) \emph{of the horizon}, together with al-Battānī's formula (\Gr{α}), is read also in Ibn Yūnus, ch. XIX (in Delambre, p. 114); Abū l-Wafāʾ\PrNote{1}{183}{Carra de Vaux, \emph{L’Almageste d’Aboû ’l-Wéfa al-Bûzdjâni}, in the Journal Asiatique, 8th series, vol. 19, 1892, p. 429.}, Aboul Hhassan, ch. LXII, p. 308, and Oloug Beg, p. 78 of the text, 106–107 of the translation, on the other hand, call it the argument of the azimuth (\emph{ḥiṣṣat al-samt}). Geometrically, as Abū l-Wafāʾ and Mīram Čelebī (in his commentary on Ulugh Beg) say, it is the line that joins the foot of the perpendicular drawn from the star to the plane of the horizon, that is, the foot of the sine of the altitude, with the line of intersection of the horizon and the parallel of the star.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (145.00,136.00);
\draw[line width=1.30pt] (73.83,75.32) circle[radius=57.92];  % the meridian AOBD
\draw[line width=1.12pt] (15.90,75.77) -- (131.75,75.08);  % the horizon AB
\draw[line width=1.15pt] (73.66,17.40) -- (73.76,75.42);  % the vertical OC
\draw[line width=1.06pt] (34.59,32.71) -- (112.58,118.37);  % the equator ED
\draw[line width=1.06pt] (52.67,21.40) -- (125.59,101.32);  % the parallel FI
\draw[line width=1.04pt] (73.76,75.42) -- (117.12,36.84);  % the axis CP
\draw[line width=1.29pt,line cap=round] (34.73,37.07)--(34.73,39.35) (34.73,40.67)--(34.73,43.19) (34.73,44.99)--(34.73,47.51) (34.73,49.07)--(34.73,51.47) (34.73,53.03)--(34.73,55.67) (34.73,57.47)--(34.73,60.11) (34.73,61.55)--(34.73,63.83) (34.73,65.99)--(34.73,68.63);
\draw[line width=1.29pt,line cap=round] (34.73,70.43)--(34.73,72.47) (34.73,34.27)--(34.73,35.97) (34.73,73.93)--(34.73,74.61) (84.71,60.59)--(84.71,62.75) (84.71,69.23)--(84.71,71.63) (84.71,57.31)--(84.71,59.37) (84.71,64.69)--(84.71,64.89) (84.71,66.61)--(84.71,67.17);
\draw[line width=1.29pt,line cap=round] (84.71,73.33)--(84.71,74.31);
\node at (73.96,11.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.86pt}{7.51pt}{O}};
\node at (51.61,16.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.25pt}{7.51pt}{F}};
\node at (31.71,24.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.27pt}{7.98pt}{E}};
\node at (122.13,32.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.84pt}{7.03pt}{P}};
\node at (86.66,49.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.40pt}{7.51pt}{H}};
\node at (103.45,69.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.39pt}{G}};
\node at (9.67,75.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.51pt}{A}};
\node at (34.01,82.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{7.62pt}{Z}};
\node at (69.44,81.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.18pt}{7.74pt}{C}};
\node at (86.71,80.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.95pt}{7.39pt}{K}};
\node at (137.19,75.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.79pt}{7.27pt}{B}};
\node at (128.82,102.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.45pt}{7.62pt}{I}};
\node at (115.32,122.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{7.39pt}{D}};
\end{tikzpicture}}

Let the horizon ACB, the celestial equator ECD and the parallel circle FI, which the sun describes in its daily motion, be projected orthogonally onto the plane of the meridian circle AOBD. Suppose the sun to have reached H; HK will then be the projection of the altitude \emph{h}. Let EZ be drawn perpendicular to AB, and so parallel to the line HK; since P is the pole of the equator, we shall have \LDisp{}{$\displaystyle KG = \text{sine of the difference of the horizon}, \qquad BP = EO = \varphi,$} \LDisp{}{$\displaystyle ZC = \sin\varphi, \qquad HK = \sin h, \qquad EZ = \cos\varphi.$}\noindent{}From the similarity of the right-angled triangles EZC and HKG it follows at once that \LDisp{}{$\displaystyle EZ : HK = ZC : KG, \quad\text{that is,}\quad \cos\varphi : \sin h = \sin\varphi : \sin(\text{diff. horiz.}),$}\noindent{}whence al-Battānī's rule \LDisp{(\Gr{α})}{$\displaystyle \sin(\text{diff. horiz.}) = \frac{\sin h\,\sin\varphi}{\cos\varphi}.$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (176.00,103.00);
\draw[line width=1.15pt] (13.40,91.16) -- (164.27,91.16);  % the horizon AB
\draw[line width=1.12pt] (89.10,17.06) -- (89.33,91.16);  % the vertical OC
\draw[line width=1.09pt] (34.18,40.50) -- (89.33,91.16);  % the equator EC
\draw[line width=1.15pt] (78.68,17.74) -- (155.90,91.03);  % the parallel FG
\draw[line width=1.15pt] (17.43,68.14) -- (160.20,68.02);  % the line DL
\draw[line width=1.37pt] (13.39,91.16) arc[start angle=181.02,end angle=358.98,radius=75.45];
\draw[line width=1.05pt] (89.10,17.85) arc[start angle=-63.80,end angle=-0.15,radius=81.85];
\draw[line width=1.19pt,line cap=round] (131.47,74.23)--(131.47,76.51) (131.47,78.79)--(131.47,80.95) (131.47,83.71)--(131.47,86.11) (131.47,88.27)--(131.47,89.95) (131.47,69.93)--(131.47,72.53);
\node at (74.84,13.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.04pt}{7.61pt}{F}};
\node at (88.63,11.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.73pt}{7.37pt}{O}};
\node at (28.71,37.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.61pt}{7.74pt}{E}};
\node at (94.59,62.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.60pt}{7.56pt}{R}};
\node at (137.92,62.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.63pt}{7.26pt}{H}};
\node at (165.88,67.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.03pt}{7.61pt}{L}};
\node at (11.10,68.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.82pt}{7.98pt}{D}};
\node at (7.75,89.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.96pt}{A}};
\node at (169.50,90.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.99pt}{7.48pt}{B}};
\node at (126.87,97.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.51pt}{7.96pt}{K}};
\node at (137.97,96.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.51pt}{7.13pt}{W}};
\node at (154.66,96.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.71pt}{8.21pt}{G}};
\node at (87.67,97.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.75pt}{C}};
\node at (52.34,97.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{35.34pt}{7.81pt}{horizon}};
\node[rotate=-42.62708319125238] at (54.59,51.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{6.69pt}{equator}};
\end{tikzpicture}}

It remains for us now to prove (\Gr{β}), by the same way that al-Battānī probably followed. Let the figure drawn here be the orthographic, or orthogonal, projection of the celestial sphere as seen from the east point; let AOB be the meridian, ACB the horizon, OC the vertical circle perpendicular to the meridian, EC the celestial equator, FG the parallel described by the sun, which we put at H. Through H let the circle of altitude OHW be drawn, and the circle DRL parallel to the horizon. \Nal{184}Lastly, let the line HK be drawn perpendicular to the plane of the horizon.

The arcs CW and RH, cut off by the same vertical circles OC and OW, will contain the same number of degrees; so their sines, which the straight lines CW, RH represent in the figure, will be proportional to the radii CB, RL with which those arcs are described. Since LB = HW is the altitude \emph{h} of the sun, and its sine is HK = RC, while the arc OH = OL is the complement of the altitude and has the sine RL, by what was said above we shall plainly have \LDisp{}{$\displaystyle CB : RL = CW : RH,$}\noindent{}that is, \LDisp{}{$\displaystyle R : \cos h = \sin(\text{azimuth}) : RH,$}\noindent{}whence \LDisp{}{$\displaystyle \sin(\text{azimuth}) = R\,\frac{RH}{\cos h}.$}

By the constructions made, RH = CK = CG − KG. But CG is plainly the sine of the rising amplitude, that is, the sine of the arc of the horizon between the east point C and the point from which the sun rises on the given day; KG is what the author calls the sine of the difference of the horizon; hence al-Battānī's formula \LDisp{(\Gr{β})}{$\displaystyle \sin(\text{azimuth}) = R\,\frac{\sin(\text{rising ampl.}) - \sin(\text{diff. horiz.})}{\cos h},$}\noindent{}which holds when the azimuth, the amplitude and the declination are counted positive towards the north. If the difference, which is the numerator of the fraction, is negative\PrNote{1}{184}{When the sine of the difference of the horizon is greater than the sine of the rising amplitude. — When the sun is on the southern side of the equator, not the difference but the sum of the sines must be used.}, the azimuth will be towards the south.

The same formula (\Gr{β}) is found in Ibn Yūnus, ch. XX (Delambre, p. 116), in Aboul Hhassan, ch. LXII, p. 308, and in Oloug Beg, p. 78 of the text, 106–107 of the translation. Ḥabash, f. 92v, puts for the sine of the difference of the horizon its value by rule (\Gr{α}), and so writes \LDisp{}{$\displaystyle \sin(\text{azimuth}) = \frac{R}{\cos h}\left(\frac{\sin\varphi}{\cos\varphi}\,\sin h - \sin(\text{rising ampl.})\right).$}\noindent{}Let us put into formula (\Gr{β}) the value of the sine of the difference of the horizon found before (that is, $\sin h \sin\varphi/\cos\varphi$), and the value of the sine of the rising amplitude found in ch. VII (that is, $R\sin\delta/\cos\varphi$); there results \LDisp{}{$\displaystyle \sin(\text{azimuth}) = R\,\frac{R\sin\delta - \sin h\,\sin\varphi}{\cos h\,\cos\varphi}.$}\noindent{}But since al-Battānī, like almost all the Arabs, counts the azimuth from the line of the rising and setting, while we proceed from the north point towards the east, the sine of the azimuth of the Arabs becomes with us $\sin(90^\circ - \text{azimuth}) = \cos(\text{azimuth})$. Lastly, taking the radius as one part, as is our custom, we find at once the present-day formula \LDisp{}{$\displaystyle \cos(\text{azimuth}) = \frac{\sin\delta - \sin h\,\sin\varphi}{\cos h\,\cos\varphi},$}\noindent{}which is an immediate consequence of the fundamental rule of spherical trigonometry (called by the Germans the \emph{Cosinussatz}) \LDisp{}{$\displaystyle \cos a = \cos b\,\cos c + \sin b\,\sin c\,\cos A,$}\noindent{}if one puts $a = 90^\circ - \delta$, $b = 90^\circ - h$, $c = 90^\circ - \varphi$, $A = \text{azimuth}$.

What Delambre writes on p. 17, mixing his algebraic explanations with al-Battānī's rules, was not rightly interpreted by Hankel, \emph{Zur Gesch. \Nal{185}der Mathem.}, p. 281, by Cantor, I, 633 (= 694 of the second edition), and by Suter, \emph{Zur Geschichte der Trigonometrie} (in Bibliotheca Mathematica, ed. G. Eneström, new series, vol. VII, Stockholm 1893, pp. 6 and 8), who say that al-Battānī knew the proposition $\cos a = \cos b \cos c + \sin b \sin c \cos A$. We can indeed easily derive it from (\Gr{β}); but the author neither made such a reduction nor wished to make it; rather, the very form of rule (\Gr{β}) shows that al-Battānī by no means regarded it as a general proposition for solving spherical triangles. Von Braunmühl, I, p. 53, judged better, but not fully enough.

Regiomontanus, in a long note on this chapter, which the printed editions wrongly give in the middle of chapter XII, rightly guessed the way that al-Battānī (or the Arabs before him) probably followed to find his two formulas\PrNote{1}{185}{Because of the form of the rule, and because of what al-Battānī proves geometrically elsewhere, the conjecture was not too difficult for Regiomontanus, who had pondered al-Battānī's work so assiduously. So I do not think one should agree with von Braunmühl, I, 52, note 1, when he writes: «Es scheint demnach, das Regiomontanus die Beweise des Albategnius, die in der Druckausgabe nich angeführt sind, kannte» («It seems, then, that Regiomontanus knew the proofs of Albategnius, which are not given in the printed edition»).}. For he writes: «Albategnius in demonstrationibus suis multis ad lineas rectas refugit, et ex similitudine triangulorum multa conclusit. Modus iste intellectui facilis videretur, nisi sectiones superficierum obscuritatem afferrent» («In many of his proofs Albategnius takes refuge in straight lines, and he concluded much from the similarity of triangles. This method would seem easy to the understanding, were it not that the sections of the surfaces bring obscurity»). He adds a proof that differs little from mine, but is perhaps more obscure.

\setcounter{footnote}{0}\ComHead{On chapter 12}{A12}{}{On chapter 12}

\ComPar{A12a}{a}{\Go{la-n24}{p. 24, ll. 26–31}.}{}

[«\emph{The sun moves slowly in declination}». For near the solstices the declination of the sun changes little in a day, so that the sun can then be said, to a close approximation, to run along a true parallel; which, on the other hand, would be false near the equinoxes, for between its rising and its setting the sun can vary by more than 11 minutes in declination.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (140.00,152.00);
\draw[line width=0.95pt] (71.53,79.09) ellipse[x radius=61.22,y radius=59.82];  % the horizon
\draw[line width=1.13pt] (69.90,19.29) -- (74.11,138.85);  % the meridian MN
\draw[line width=0.78pt] (24.94,40.27) arc[start angle=250.77,end angle=285.87,radius=150.44];
\draw[line width=0.86pt] (15.84,54.24) arc[start angle=245.41,end angle=291.27,radius=140.92];
\fill plot[smooth cycle,tension=0.5] coordinates {(73.74,100.02) (73.45,100.73) (72.74,101.02) (72.04,100.73) (71.74,100.02) (72.04,99.31) (72.74,99.02) (73.45,99.31)};  % the dot P on the meridian
\draw[line width=1.14pt,line cap=round] (78.13,24.51)--(77.88,26.73) (77.10,34.57)--(76.77,37.39) (28.38,42.08)--(30.38,43.81) (76.01,45.35)--(75.67,48.26) (36.59,49.14)--(38.82,51.06) (75.44,50.99)--(75.08,54.04) (121.19,53.41)--(119.78,54.15) (41.51,53.45)--(43.78,55.41);
\draw[line width=1.14pt,line cap=round] (118.16,54.99)--(116.56,55.83) (74.79,56.45)--(74.38,60.03) (114.48,56.84)--(112.50,57.88) (46.21,57.59)--(48.69,59.73) (110.58,58.96)--(108.18,60.23) (106.03,61.32)--(103.28,62.77) (51.01,61.67)--(53.49,63.81) (74.14,62.72)--(73.80,65.66);
\draw[line width=1.14pt,line cap=round] (101.78,63.58)--(99.08,65.00) (55.08,65.02)--(57.64,67.22) (96.92,66.15)--(94.74,67.30) (73.44,68.39)--(73.11,71.25) (92.28,68.62)--(90.42,69.60) (59.77,68.88)--(61.69,70.54) (87.96,70.90)--(86.17,71.85) (63.48,71.97)--(65.99,74.13);
\draw[line width=1.14pt,line cap=round] (83.79,72.96)--(81.19,74.33) (79.34,75.37)--(76.87,76.67) (67.98,75.68)--(69.98,77.41) (70.19,80.20)--(68.11,81.30) (75.55,82.07)--(78.47,84.59) (65.56,82.67)--(63.18,83.93) (60.79,85.16)--(58.42,86.41) (80.26,86.47)--(82.40,88.31);
\draw[line width=1.14pt,line cap=round] (55.37,88.03)--(53.19,89.18) (70.97,89.52)--(70.72,91.67) (84.63,90.53)--(87.03,92.60) (44.94,93.74)--(44.05,94.21) (70.35,94.45)--(69.96,97.75) (89.29,94.45)--(91.24,96.13) (41.00,95.70)--(39.21,96.64) (93.03,97.61)--(95.43,99.68);
\draw[line width=1.14pt,line cap=round] (36.04,98.27)--(33.66,99.53) (69.66,99.90)--(69.30,102.98) (31.16,100.79)--(28.99,101.93) (97.07,101.10)--(99.30,103.02) (26.21,103.39)--(24.12,104.49) (101.13,104.65)--(102.96,106.23) (21.69,105.63)--(18.85,107.13) (68.95,105.69)--(68.64,108.39);
\draw[line width=1.14pt,line cap=round] (105.02,108.13)--(106.58,109.47) (108.42,111.13)--(109.47,112.03) (68.28,111.20)--(67.99,113.67) (111.89,114.04)--(113.39,115.33) (115.12,116.80)--(116.56,118.03) (67.56,117.25)--(67.38,118.78) (66.95,122.30)--(66.78,123.83) (66.41,127.11)--(66.24,128.53);
\draw[line width=1.14pt,line cap=round] (65.82,131.87)--(65.63,133.45) (26.50,40.36)--(27.30,41.05) (31.66,44.80)--(33.82,46.67) (72.60,80.07)--(74.00,81.27) (124.59,51.57)--(122.83,52.50) (75.06,77.67)--(72.79,78.86) (78.86,20.68)--(78.73,21.81) (77.87,29.17)--(77.65,31.07);
\draw[line width=1.14pt,line cap=round] (76.64,39.73)--(76.54,40.59) (76.33,42.38)--(76.27,42.89) (72.73,73.32)--(72.34,76.65) (71.43,84.51)--(71.09,87.39) (65.45,135.86)--(65.24,137.61);
\node at (64.27,13.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.26pt}{7.39pt}{M}};
\node at (84.77,14.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.24pt}{7.39pt}{M′}};
\node at (119.96,35.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{6.79pt}{σ}};
\node at (18.83,38.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.22pt}{6.91pt}{S′}};
\node at (131.50,51.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.95pt}{7.15pt}{S}};
\node at (11.14,52.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.07pt}{7.51pt}{σ′}};
\node at (76.66,71.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{6.79pt}{Z}};
\node at (76.40,99.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.47pt}{7.62pt}{P}};
\node at (11.40,111.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.95pt}{7.03pt}{V′}};
\node at (121.14,122.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{7.27pt}{V}};
\node at (67.02,145.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.42pt}{7.86pt}{N′}};
\node at (79.61,145.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.08pt}{7.51pt}{N}};
\end{tikzpicture}}

In what follows, the Arabic text ought to be translated literally: «It is also manifest that the time of midday cannot be determined truly, because of the hasty passage of the sun through (or in) the meridian circle .....». Plato: «Manifestum etenim est quod medii diei hora propter festinum Solis motum in medii diei circulo veraciter non terminatur, quae tamen vel ei propior apprehenditur» («For it is manifest that the hour of midday, because of the hasty motion of the sun in the circle of midday, is not truly determined, though it, or a time nearer to it, is grasped»). — But the interpretation we have adopted seems more probable, and rests on these considerations. When the sun rises at the point S′ of the horizon, its setting, if its declination were constant, would have to take place at the point \Gr{σ} of the same celestial parallel. But because of the daily motion in declination, the sun passes gradually from that parallel to another, \Gr{σ}′S, and sets at S. At the time of its rising it casts the shadow along the direction ZV, at the time of its setting along ZV′, which makes with the meridian line MN an angle different from the angle contained by the meridian itself and the shadow ZV. So by bisecting the angle V′ZV one finds not the meridian line MN but the line M′N′; whence it is clear that at the moment of time equally distant from the rising and from the setting («at the time of midday») the sun is not on the meridian circle, but in the vertical plane that bisects the angle V′ZV. \Nal{186}In the regions of the Arabs, from the equator to the parallel of 45°, the small angle MZM′ can rise to 8′ or 9′; whence we understand why al-Battānī says that this drawing of the meridian line should be undertaken about the times of the solstices. — Schiaparelli.]

\ComPar{A12b}{b}{\Go{la-n25}{p. 25, ll. 16–22}, and p. 25, l. 37 – p. 26.}{}

Given the rising amplitude and the meridian altitude, to compute \emph{the altitude of the sun that has no azimuth}, that is, \emph{the altitude on the prime vertical circle} (which passes through the east and the west points, from which the azimuths of the Arabs are counted).

So far the author had stated his formulas without proofs; now, on the other hand, he shows geometrically how the rule is found. Why he did so is not certainly known. It seems probable to me that he left out the earlier proofs as being already known from other authors, whereas this solution of the problem was new, and for this reason al-Battānī wished to prove it. For we have seen that the propositions of spherical astronomy contained in the earlier chapters either can easily be derived from Ptolemy's constructions (with sines put for chords) or are read also in Ḥabash\PrNote{1}{186}{Who, however, always leaves out the proofs.}, our author's contemporary; the problem of this chapter, on the other hand, I find solved in this way only in later writers. Likewise in chapter XXVI we read the proof of another trigonometric formula which, there can be no doubt, was first found by al-Battānī.

Al-Battānī's proof rests on the analemma, or the orthographic projection of the sphere, whose use is frequent with the Indians and more frequent with the Arabs\PrNote{2}{186}{As von Braunmühl rightly understood, I, p. 38 (on the Indians) and in many places.}. — The last words of the proof (p. 26, ll. 27–29), which Plato leaves out, were spoiled by some unskilled reader, who disfigured the text in the same way in chapter XXVI (p. 38, ll. 27–28). [Al-Battānī meant: so if the line GF is diminished in the ratio of CM to CF, the line EM remains; likewise, if GF is diminished in the ratio of EC to CG, the line EM remains. That is, since $EC : CG = EM : GF = CM : CF$, plainly $EM = \frac{GF \times CM}{CF} = \frac{GF \times EC}{CG}$. — Schiaparelli.]

Since EC = the sine of the rising amplitude of the sun on the given day, GF = the sine of the meridian altitude of the sun, and CG = EC + EG = the sine of the rising amplitude + the cosine of the meridian altitude, al-Battānī's formula follows at once: \LDisp{(\Gr{α})}{$\displaystyle \sin(\text{alt. without azimuth}) = \frac{\sin(\text{rising ampl.}) \times \sin(\text{merid. alt.})}{\sin(\text{rising ampl.}) + \cos(\text{merid. alt.})},$}\noindent{}which is read later, together with others, in Ibn Yūnus, ch. XVIII (Delambre, p. 114).

It is useless, and does not answer to the author's thought, to develop this formula as Delambre does, p. 19, putting for the sine of the rising amplitude its value $R\sin\delta/\cos\varphi$ found in chapter VII, for the sine of the meridian altitude the value $\cos(\varphi - \delta)$ that follows from chapter XV, and lastly $\sin(\varphi - \delta)$ for the cosine of the meridian altitude. One then obtains\PrNote{3}{186}{Delambre puts $\sin(\varphi - \delta)$ in the numerator and $\cos(\varphi - \delta)$ in the denominator of the fraction; but it is a mere slip of the pen.} \LDisp{}{$\displaystyle \sin(\text{alt. without azimuth}) = R\,\frac{\sin\delta}{\cos\varphi}\left(\frac{\cos(\varphi - \delta)}{\sin(\varphi - \delta) + R\,\frac{\sin\delta}{\cos\varphi}}\right) = \frac{R\sin\delta\,\cos(\varphi - \delta)}{\cos\varphi\,\sin(\varphi - \delta) + R\sin\delta}.$}\noindent{}It should rather be noted that in place of al-Battānī's formula three others are found in Ḥabash, f. 93r:

\Nal{187}\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (170.00,138.00);
\draw[line width=1.10pt] (9.72,88.56) -- (155.27,87.96);  % the horizon BK
\draw[line width=1.10pt] (81.73,15.23) -- (82.43,88.26);  % the vertical AE
\draw[line width=1.12pt] (23.38,45.57) -- (141.15,131.08);  % the equator YE, produced to the circle
\draw[line width=1.08pt] (43.91,26.30) -- (153.14,105.46);  % the parallel FC, produced to the circle
\draw[line width=1.22pt] (9.73,88.56) arc[start angle=-180.43,end angle=36.29,radius=72.77];
\draw[line width=0.79pt] (87.79,58.10) arc[start angle=35.93,end angle=89.25,radius=6.85];
\draw[line width=0.79pt] (89.28,59.19) arc[start angle=35.93,end angle=89.25,radius=8.70];
\draw[line width=0.79pt] (75.62,88.29) arc[start angle=-180.24,end angle=-144.02,radius=7.07];
\draw[line width=0.79pt] (73.78,88.30) arc[start angle=-180.24,end angle=-144.02,radius=8.91];
\draw[line width=1.19pt,line cap=round] (27.78,45.61)--(33.58,45.54) (35.85,45.59)--(38.78,45.64) (41.60,45.61)--(44.16,45.57) (46.79,45.54)--(49.23,45.44) (51.74,45.49)--(54.07,45.53) (56.89,45.45)--(58.98,45.53) (61.66,45.55)--(63.41,45.49) (75.26,45.37)--(77.59,45.41);
\draw[line width=1.19pt,line cap=round] (24.95,45.63)--(25.99,45.63) (65.93,45.46)--(68.11,45.45) (71.39,45.44)--(73.03,45.43) (79.97,45.40)--(81.01,45.40) (23.56,50.94)--(23.65,53.28) (23.61,55.61)--(23.64,57.46) (23.69,59.94)--(23.75,62.28) (23.76,64.76)--(23.82,67.45);
\draw[line width=1.19pt,line cap=round] (23.87,70.03)--(23.91,73.31) (23.87,75.62)--(23.97,79.02) (23.89,80.87)--(24.06,84.05) (23.53,47.13)--(23.56,49.13) (24.04,85.94)--(24.06,87.36) (86.06,83.81)--(86.65,83.04) (88.12,80.95)--(89.33,79.11) (91.13,76.76)--(92.08,75.30);
\draw[line width=1.19pt,line cap=round] (93.67,72.98)--(95.01,71.14) (96.25,69.27)--(97.58,67.45) (101.02,62.29)--(102.48,60.21) (103.41,58.84)--(104.83,56.70) (106.11,54.82)--(107.98,52.21) (108.92,50.73)--(110.65,48.35) (111.86,46.38)--(113.17,44.64) (114.34,42.79)--(116.43,39.96);
\draw[line width=1.19pt,line cap=round] (117.45,38.44)--(118.87,36.30) (119.96,34.63)--(121.50,32.40) (83.85,87.23)--(84.83,85.81) (99.14,64.99)--(99.94,63.83) (122.58,30.91)--(123.63,29.39);
\draw[line width=0.79pt,line cap=round,line join=round] (27.13,37.63) -- (26.83,36.74) -- (26.58,35.90) -- (26.44,35.14) -- (26.44,34.51) -- (26.60,34.02) -- (26.91,33.68) -- (27.23,33.35) -- (27.56,33.02) -- (27.89,32.70) -- (28.22,32.37) -- (28.55,32.05) -- (28.88,31.73) -- (29.22,31.41) -- (29.56,31.10) -- (29.90,30.79) -- (30.24,30.47) -- (30.58,30.16) -- (30.92,29.86) -- (31.27,29.55) -- (31.62,29.25) -- (31.97,28.95) -- (32.32,28.65) -- (32.67,28.35) -- (33.03,28.05) -- (33.39,27.76) -- (33.75,27.47) -- (34.11,27.18) -- (34.47,26.89) -- (34.83,26.61) -- (35.20,26.33) -- (35.57,26.05) -- (35.94,25.77) -- (36.31,25.49) -- (36.68,25.22) -- (37.05,24.95) -- (37.43,24.68) -- (37.81,24.41) -- (38.19,24.15) -- (38.57,23.89) -- (38.95,23.63) -- (39.33,23.37) -- (39.72,23.11) -- (40.10,22.86) -- (40.49,22.61) -- (40.88,22.36) -- (41.27,22.12) -- (41.66,21.87) -- (42.06,21.63) -- (42.45,21.39) -- (42.85,21.15) -- (43.25,20.92) -- (43.65,20.69) -- (44.05,20.46) -- (44.45,20.23) -- (44.84,19.99) -- (45.15,19.58) -- (45.35,18.97) -- (45.47,18.20) -- (45.53,17.32) -- (45.58,16.36) -- (46.38,16.88) -- (47.14,17.34) -- (47.83,17.69) -- (48.44,17.88) -- (48.95,17.87) -- (49.38,17.69) -- (49.80,17.49) -- (50.22,17.30) -- (50.64,17.11) -- (51.06,16.92) -- (51.48,16.74) -- (51.91,16.55) -- (52.33,16.37) -- (52.76,16.20) -- (53.19,16.02) -- (53.61,15.85) -- (54.04,15.68) -- (54.47,15.51) -- (54.91,15.34) -- (55.34,15.18) -- (55.77,15.02) -- (56.21,14.86) -- (56.64,14.71) -- (57.08,14.56) -- (57.51,14.41) -- (57.95,14.26) -- (58.39,14.11) -- (58.83,13.97) -- (59.27,13.83) -- (59.71,13.70) -- (60.15,13.56) -- (60.60,13.43) -- (61.04,13.30) -- (61.49,13.17) -- (61.93,13.05) -- (62.38,12.93) -- (62.82,12.81) -- (63.27,12.70) -- (63.72,12.58) -- (64.17,12.47) -- (64.62,12.37) -- (65.07,12.26) -- (65.52,12.16) -- (65.97,12.06) -- (66.42,11.96) -- (66.87,11.87) -- (67.33,11.78) -- (67.78,11.69) -- (68.23,11.60) -- (68.69,11.52) -- (69.14,11.44) -- (69.60,11.36) -- (70.05,11.28) -- (70.51,11.21) -- (70.97,11.16) -- (71.46,11.30) -- (71.97,11.67) -- (72.51,12.23) -- (73.05,12.92) -- (73.60,13.68);  % a brace φ along the arc
\draw[line width=0.79pt,line cap=round,line join=round] (131.44,31.45) -- (132.26,31.23) -- (133.04,31.07) -- (133.74,31.01) -- (134.32,31.09) -- (134.77,31.32) -- (135.12,31.65) -- (135.48,31.98) -- (135.83,32.31) -- (136.18,32.65) -- (136.53,32.99) -- (136.87,33.33) -- (137.21,33.67) -- (137.56,34.02) -- (137.89,34.37) -- (138.23,34.72) -- (138.56,35.07) -- (138.90,35.42) -- (139.23,35.78) -- (139.55,36.14) -- (139.88,36.50) -- (140.20,36.86) -- (140.52,37.23) -- (140.84,37.59) -- (141.16,37.96) -- (141.47,38.33) -- (141.78,38.70) -- (142.09,39.08) -- (142.40,39.45) -- (142.71,39.83) -- (143.01,40.21) -- (143.31,40.59) -- (143.60,40.98) -- (143.90,41.36) -- (144.19,41.75) -- (144.48,42.14) -- (144.77,42.53) -- (145.06,42.92) -- (145.34,43.32) -- (145.62,43.71) -- (145.90,44.11) -- (146.17,44.51) -- (146.44,44.91) -- (146.71,45.32) -- (146.98,45.72) -- (147.25,46.13) -- (147.51,46.54) -- (147.77,46.95) -- (148.03,47.36) -- (148.28,47.77) -- (148.53,48.19) -- (148.78,48.61) -- (149.03,49.02) -- (149.27,49.44) -- (149.51,49.86) -- (149.75,50.29) -- (150.10,50.65) -- (150.63,50.91) -- (151.32,51.10) -- (152.11,51.24) -- (152.96,51.35) -- (152.57,52.12) -- (152.22,52.85) -- (151.99,53.51) -- (151.90,54.10) -- (151.99,54.59) -- (152.20,55.03) -- (152.41,55.47) -- (152.61,55.91) -- (152.81,56.35) -- (153.01,56.80) -- (153.21,57.24) -- (153.40,57.69) -- (153.59,58.13) -- (153.77,58.58) -- (153.96,59.03) -- (154.14,59.48) -- (154.32,59.93) -- (154.49,60.39) -- (154.66,60.84) -- (154.83,61.30) -- (155.00,61.75) -- (155.17,62.21) -- (155.33,62.67) -- (155.48,63.13) -- (155.64,63.59) -- (155.79,64.05) -- (155.94,64.51) -- (156.09,64.97) -- (156.23,65.44) -- (156.37,65.90) -- (156.51,66.37) -- (156.64,66.83) -- (156.78,67.30) -- (156.91,67.77) -- (157.03,68.24) -- (157.15,68.71) -- (157.27,69.18) -- (157.39,69.65) -- (157.51,70.12) -- (157.62,70.59) -- (157.73,71.07) -- (157.83,71.54) -- (157.93,72.01) -- (158.03,72.49) -- (158.13,72.96) -- (158.22,73.44) -- (158.31,73.92) -- (158.40,74.40) -- (158.48,74.87) -- (158.56,75.35) -- (158.64,75.83) -- (158.72,76.31) -- (158.79,76.79) -- (158.86,77.27) -- (158.92,77.75) -- (158.86,78.25) -- (158.58,78.77) -- (158.13,79.31) -- (157.55,79.86) -- (156.90,80.40);  % a brace φ along the arc
\draw[decorate,decoration={brace,amplitude=5.06pt},line width=0.79pt] (66.74,90.49) -- (22.78,90.49);  % the brace sin φ
\node at (45.89,9.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.06pt}{5.60pt}{φ}};
\node at (81.02,9.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.85pt}{6.65pt}{A}};
\node at (137.52,22.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{7.85pt}{Pole}};
\node at (41.86,34.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.73pt}{F}};
\node at (86.73,44.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.56pt}{7.85pt}{X}};
\node at (16.09,46.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.44pt}{8.09pt}{Y}};
\node at (158.23,51.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.53pt}{5.52pt}{φ}};
\node at (75.66,58.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.64pt}{7.49pt}{M}};
\node[rotate=90.0] at (30.52,71.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{24.05pt}{5.76pt}{cos φ}};
\node at (130.86,81.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.44pt}{7.86pt}{C}};
\node at (160.82,88.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.29pt}{7.84pt}{K}};
\node at (4.78,93.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.08pt}{8.31pt}{B}};
\node at (77.88,93.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.39pt}{8.22pt}{E}};
\node at (113.20,94.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{40.04pt}{6.96pt}{sin ampl.}};
\node at (45.84,101.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{24.70pt}{7.02pt}{sin φ}};
\node[rotate=-35.98] at (111.06,122.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{5.25pt}{equator}};
\end{tikzpicture}}

\LDisp{I.}{$\displaystyle \sin(\text{alt. without azimuth}) = \frac{\sin(\text{rising ampl.}) \times \cos\varphi}{\sin\varphi},$}\noindent{}probably also found by orthographic projection; for from the similarity of the triangles MEC, YXE the proportion is easily gathered \LDisp{}{$\displaystyle EM : EC = EX : XY,$} \LDisp{}{$\displaystyle \sin(\text{alt. without azim.}) : \sin(\text{rising ampl.}) = \cos\varphi : \sin\varphi.$} \LDisp{II.}{$\displaystyle \sin(\text{alt. without azimuth}) = \frac{\sin(\text{rising ampl.})}{\dfrac{\sin\varphi}{\cos\varphi}},$}\noindent{}which is only another way of writing formula I.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (150.00,88.00);
\draw[line width=0.99pt] (7.96,76.83) -- (135.65,74.46);  % the horizon
\draw[line width=0.92pt] (70.67,11.19) -- (72.09,75.64);  % the vertical
\draw[line width=0.96pt] (26.89,29.64) -- (72.09,75.64);  % the equator
\draw[line width=1.01pt] (50.26,14.92) -- (109.57,74.94);  % the parallel through M and Q
\draw[line width=1.18pt] (7.97,76.84) arc[start angle=-181.61,end angle=-0.52,radius=63.86];
\draw[line width=1.19pt,line cap=round] (73.26,74.39)--(74.71,72.93) (76.12,71.55)--(77.55,70.18) (79.11,68.72)--(80.87,66.97) (82.16,66.75)--(83.80,63.82) (85.44,62.45)--(87.09,60.93) (92.58,55.55)--(94.79,53.42) (96.46,51.89)--(98.33,50.01) (99.85,48.56)--(101.89,46.49);
\draw[line width=1.19pt,line cap=round] (103.42,45.00)--(105.76,42.75) (107.16,41.33)--(109.70,38.79) (111.52,37.04)--(113.12,35.48) (115.24,33.16)--(117.95,32.83) (88.55,59.55)--(90.73,57.44) (117.95,32.83)--(115.24,33.16) (117.62,35.85)--(117.56,38.17) (117.66,40.63)--(117.77,42.97);
\draw[line width=1.19pt,line cap=round] (117.71,44.48)--(117.83,46.57) (117.85,49.36)--(117.98,51.47) (117.99,53.26)--(118.13,55.73) (118.11,58.24)--(118.34,60.73) (118.30,62.68)--(118.60,65.01) (118.59,67.38)--(118.66,69.60) (118.82,71.34)--(118.92,73.72);
\draw[line width=0.79pt,line cap=round,line join=round] (27.26,26.45) -- (27.27,26.15) -- (27.28,25.84) -- (27.30,25.55) -- (27.32,25.26) -- (27.36,24.98) -- (27.41,24.71) -- (27.48,24.47) -- (27.57,24.24) -- (27.68,24.03) -- (27.80,23.85) -- (27.95,23.69) -- (28.11,23.55) -- (28.28,23.41) -- (28.44,23.27) -- (28.61,23.13) -- (28.77,22.99) -- (28.94,22.86) -- (29.11,22.72) -- (29.27,22.58) -- (29.44,22.45) -- (29.61,22.31) -- (29.78,22.18) -- (29.95,22.04) -- (30.12,21.91) -- (30.29,21.78) -- (30.46,21.64) -- (30.63,21.51) -- (30.80,21.38) -- (30.97,21.25) -- (31.14,21.12) -- (31.32,20.99) -- (31.49,20.86) -- (31.66,20.73) -- (31.84,20.61) -- (32.01,20.48) -- (32.18,20.35) -- (32.36,20.22) -- (32.53,20.10) -- (32.71,19.97) -- (32.89,19.85) -- (33.06,19.73) -- (33.24,19.60) -- (33.42,19.48) -- (33.59,19.36) -- (33.77,19.23) -- (33.95,19.11) -- (34.13,18.99) -- (34.31,18.87) -- (34.49,18.75) -- (34.65,18.61) -- (34.80,18.44) -- (34.94,18.25) -- (35.06,18.04) -- (35.16,17.80) -- (35.26,17.55) -- (35.35,17.28) -- (35.43,17.00) -- (35.50,16.70) -- (35.57,16.40) -- (35.64,16.10) -- (35.95,16.17) -- (36.25,16.24) -- (36.55,16.31) -- (36.83,16.37) -- (37.11,16.41) -- (37.38,16.44) -- (37.64,16.45) -- (37.89,16.44) -- (38.12,16.41) -- (38.33,16.35) -- (38.53,16.27) -- (38.72,16.17) -- (38.91,16.06) -- (39.10,15.96) -- (39.29,15.85) -- (39.48,15.75) -- (39.67,15.64) -- (39.86,15.54) -- (40.05,15.44) -- (40.24,15.34) -- (40.43,15.24) -- (40.62,15.14) -- (40.81,15.04) -- (41.00,14.94) -- (41.20,14.84) -- (41.39,14.75) -- (41.58,14.65) -- (41.78,14.55) -- (41.97,14.46) -- (42.16,14.36) -- (42.36,14.27) -- (42.55,14.17) -- (42.75,14.08) -- (42.94,13.99) -- (43.14,13.90) -- (43.33,13.80) -- (43.53,13.71) -- (43.72,13.62) -- (43.92,13.53) -- (44.12,13.45) -- (44.31,13.36) -- (44.51,13.27) -- (44.71,13.18) -- (44.91,13.10) -- (45.10,13.01) -- (45.30,12.93) -- (45.50,12.84) -- (45.70,12.76) -- (45.90,12.68) -- (46.11,12.62) -- (46.33,12.59) -- (46.56,12.59) -- (46.81,12.62) -- (47.06,12.67) -- (47.31,12.74) -- (47.58,12.83) -- (47.85,12.94) -- (48.12,13.06) -- (48.40,13.19) -- (48.67,13.32);  % the brace δ
\draw[line width=0.79pt,line cap=round,line join=round] (123.38,34.55) -- (123.80,34.61) -- (124.21,34.67) -- (124.61,34.74) -- (124.98,34.84) -- (125.31,34.97) -- (125.61,35.13) -- (125.86,35.32) -- (126.07,35.55) -- (126.25,35.80) -- (126.43,36.05) -- (126.60,36.30) -- (126.78,36.55) -- (126.95,36.80) -- (127.13,37.05) -- (127.30,37.30) -- (127.47,37.55) -- (127.64,37.81) -- (127.81,38.06) -- (127.98,38.32) -- (128.14,38.57) -- (128.31,38.83) -- (128.47,39.09) -- (128.64,39.35) -- (128.80,39.61) -- (128.96,39.87) -- (129.12,40.13) -- (129.28,40.39) -- (129.43,40.65) -- (129.59,40.91) -- (129.75,41.18) -- (129.90,41.44) -- (130.05,41.71) -- (130.20,41.97) -- (130.35,42.24) -- (130.50,42.50) -- (130.65,42.77) -- (130.80,43.04) -- (130.94,43.31) -- (131.08,43.58) -- (131.23,43.85) -- (131.37,44.12) -- (131.51,44.39) -- (131.65,44.66) -- (131.79,44.94) -- (131.92,45.21) -- (132.06,45.48) -- (132.19,45.76) -- (132.32,46.03) -- (132.45,46.31) -- (132.59,46.59) -- (132.71,46.86) -- (132.84,47.14) -- (133.00,47.41) -- (133.20,47.65) -- (133.46,47.87) -- (133.76,48.08) -- (134.10,48.27) -- (134.46,48.45) -- (134.85,48.62) -- (135.25,48.79) -- (135.09,49.20) -- (134.94,49.59) -- (134.80,49.98) -- (134.70,50.35) -- (134.63,50.71) -- (134.61,51.04) -- (134.63,51.36) -- (134.71,51.66) -- (134.82,51.95) -- (134.92,52.23) -- (135.02,52.52) -- (135.13,52.81) -- (135.23,53.10) -- (135.33,53.39) -- (135.42,53.68) -- (135.52,53.97) -- (135.62,54.26) -- (135.71,54.55) -- (135.80,54.84) -- (135.89,55.13) -- (135.98,55.42) -- (136.07,55.71) -- (136.16,56.01) -- (136.25,56.30) -- (136.33,56.59) -- (136.41,56.89) -- (136.50,57.18) -- (136.58,57.48) -- (136.66,57.77) -- (136.73,58.07) -- (136.81,58.36) -- (136.89,58.66) -- (136.96,58.96) -- (137.03,59.25) -- (137.10,59.55) -- (137.17,59.85) -- (137.24,60.15) -- (137.31,60.44) -- (137.37,60.74) -- (137.44,61.04) -- (137.50,61.34) -- (137.56,61.64) -- (137.62,61.94) -- (137.68,62.24) -- (137.74,62.54) -- (137.80,62.84) -- (137.85,63.14) -- (137.91,63.44) -- (137.96,63.74) -- (138.01,64.04) -- (138.06,64.35) -- (138.11,64.65) -- (138.12,64.95) -- (138.08,65.27) -- (137.98,65.59) -- (137.83,65.92) -- (137.64,66.25) -- (137.42,66.59) -- (137.17,66.92) -- (136.91,67.25);  % the brace φ
\node at (32.52,11.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.72pt}{7.26pt}{δ}};
\node at (64.53,39.69) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.98pt}{7.49pt}{M}};
\node at (121.32,26.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.38pt}{8.03pt}{P}};
\node at (90.87,48.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.73pt}{6.26pt}{Q}};
\node at (139.49,47.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.53pt}{5.91pt}{φ}};
\node[rotate=-45.43] at (40.64,53.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{6.54pt}{equator}};
\node[rotate=44.08] at (84.21,68.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{14.35pt}{7.64pt}{sin δ}};
\node[rotate=90.0] at (112.38,58.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{21.31pt}{6.24pt}{sin φ}};
\node at (37.13,81.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{32.53pt}{7.23pt}{horizon}};
\node at (70.57,81.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.27pt}{7.74pt}{E}};
\node at (119.12,80.49) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.73pt}{7.15pt}{Z}};
\end{tikzpicture}}

\LDisp{III.}{$\displaystyle \sin(\text{alt. without azimuth}) = R\,\frac{\sin\delta}{\sin\varphi},$}\noindent{}which can be derived algebraically from I, when its value $R\sin\delta/\cos\varphi$ is put for the sine of the rising amplitude; but it also follows directly in the orthographic projection, from the similarity of the triangles MEQ, EPZ: \LDisp{}{$\displaystyle EM : EQ = EP : PZ,$} \LDisp{}{$\displaystyle \sin(\text{alt. without azim.}) : \sin\delta = R : \sin\varphi.$}\noindent{}Formula III is also in Aboul Hhassan, ch. LXI, p. 306.

\setcounter{footnote}{0}\ComHead{On chapter 13}{A13}{}{On chapter 13}

\ComPar{A13a}{a}{\Go{la-n27}{p. 27, ll. 17–24}.}{}

From the right ascension of any degree of the ecliptic and the greatest length of the day in a given city, to find the \emph{oblique ascension} of that degree of the ecliptic in that city.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (124.00,110.00);
\draw[line width=1.24pt] (62.57,57.48) ellipse[x radius=48.19,y radius=47.34];  % the meridian
\draw[line width=1.19pt] (24.50,28.46) -- (101.13,85.87);  % the equator AG
\draw[line width=1.19pt] (14.41,59.11) -- (110.72,55.62);  % the horizon BD
\draw[line width=1.13pt] (16.98,72.80) arc[start angle=-137.32,end angle=-92.27,radius=124.62];
\draw[line width=1.14pt,line cap=round] (88.01,25.21)--(87.36,25.93) (85.20,28.67)--(84.14,30.05) (74.33,42.28)--(72.74,44.52) (70.60,47.22)--(69.45,48.91) (67.75,51.24)--(66.12,53.35) (91.75,26.08)--(91.82,27.69) (91.38,36.07)--(91.26,37.59) (90.92,40.73)--(90.36,42.72);
\draw[line width=1.14pt,line cap=round] (89.82,45.23)--(89.27,47.25) (88.60,49.69)--(87.93,51.61) (84.58,59.31)--(84.07,60.47) (82.31,63.19)--(81.17,64.96) (91.26,20.91)--(90.11,22.38) (82.21,32.50)--(80.15,35.16) (78.15,37.71)--(76.17,40.25) (64.23,55.56)--(63.62,56.34);
\draw[line width=1.14pt,line cap=round] (91.13,20.04)--(91.53,23.41) (91.79,30.51)--(91.71,32.93) (86.91,54.17)--(86.24,55.73) (79.92,66.92)--(79.05,68.13);
\node at (95.68,14.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.40pt}{7.49pt}{P}};
\node at (16.01,25.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.58pt}{7.72pt}{A}};
\node at (109.19,30.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{6.90pt}{T}};
\node at (49.76,39.52) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.06pt}{7.86pt}{♈}};
\node at (116.77,55.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.27pt}{D}};
\node at (8.42,59.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.01pt}{B}};
\node at (88.73,61.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.29pt}{7.26pt}{L}};
\node at (58.93,62.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.62pt}{E}};
\node at (71.25,72.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.41pt}{7.25pt}{M}};
\node at (10.00,73.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{7.27pt}{Z}};
\node at (106.91,87.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.86pt}{G}};
\end{tikzpicture}}

The \emph{oblique ascension}, which the Arabs call \emph{the ascensions of the clime} or \emph{in the clime}, is the arc of the equinoctial circle between the beginning of Aries and the point of the equinoctial circle that is on the horizon at the same time as the given star or degree of the ecliptic. Let P be the pole of the equator, AEG the equinoctial circle, {♈} the beginning of Aries, Z{♈}T the ecliptic, BED the horizon of the given place on the earth, L the given star, which rises from the horizon, PM the circle of declination passing through the star L; the whole arc {♈}M will be the right ascension of the star, {♈}E its oblique ascension, the difference EM the ascensional difference.

The problem plainly reduces to finding the ascensional difference EM, which al-Battānī calls \emph{the argument of the difference of the day in the quadrant}\PrNote{1}{187}{The name plainly comes from the author's considering the ascension of a given degree of the ecliptic; so that, as appears from ch. XIX, the semidiurnal arc of that degree, that is, half the length of the day when the sun has reached that degree, is 90° ± the ascensional difference.}. The author gives two formulas.

I. The author considers the oblique ascension of a given degree of the ecliptic, not of any star. Let \emph{m} be the ascensional difference; \Nal{188}P the greatest semidiurnal arc, or the greatest length of half the day, computed in degrees of the equator, in the given city, so that P − 90° is half the excess of the longest day over the equinoctial day (= 2 × 90° = 12\textsuperscript{\itshape h}); \Gr{α} the right ascension of the given degree of the ecliptic. The author's formula is \LDisp{(\Gr{α})}{$\displaystyle \sin m = \frac{\sin\alpha\,\sin(P - 90^\circ)}{R},$}\noindent{}which we can write \LDisp{}{$\displaystyle \sin m = -\frac{\sin\alpha\,\cos P}{R}.$}\noindent{}It is contained implicitly in Ptolemy's proof, \emph{Almag.} II, 7 (ed. Halma, vol. I, pp. 97–98).

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (122.00,116.00);
\draw[line width=1.15pt] (62.75,64.18) circle[radius=50.77];  % the meridian ABGD
\draw[line width=0.90pt] (12.11,60.42) arc[start angle=98.92,end angle=80.29,radius=312.69];
\draw[line width=1.02pt] (23.40,32.09) arc[start angle=134.85,end angle=116.65,radius=320.45];
\draw[line width=1.00pt] (34.39,106.00) arc[start angle=151.05,end angle=208.53,radius=66.22];
\draw[line width=1.00pt] (46.97,53.34) arc[start angle=-148.87,end angle=-184.26,radius=89.05];
\draw[line width=1.19pt,line cap=round] (89.97,25.97)--(88.50,27.65) (87.38,29.18)--(85.91,31.45) (84.92,32.77)--(83.31,35.00) (82.07,36.54)--(80.68,38.74) (79.79,39.85)--(78.45,41.69) (77.08,43.48)--(74.99,46.43) (73.73,48.17)--(72.38,50.12) (70.44,52.62)--(68.91,54.73);
\draw[line width=1.19pt,line cap=round] (67.59,56.55)--(65.86,58.81) (59.21,68.12)--(57.09,71.28) (56.55,72.27)--(55.24,74.01) (53.93,76.01)--(52.58,77.96) (51.37,79.63)--(50.02,81.34) (48.35,83.83)--(47.48,84.93) (45.95,87.13)--(45.33,87.89) (43.94,89.87)--(42.88,91.65);
\draw[line width=1.19pt,line cap=round] (41.63,93.25)--(40.29,95.09) (39.61,96.07)--(38.26,97.78) (37.28,99.26)--(36.28,100.88) (91.30,23.70)--(90.56,24.73) (65.18,60.21)--(63.10,63.12) (61.22,65.74)--(59.90,67.60) (35.35,101.91)--(34.90,102.54);
\node at (17.92,28.51) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.99pt}{7.38pt}{A}};
\node at (35.50,38.21) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.74pt}{7.36pt}{T}};
\node at (49.84,49.61) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.10pt}{7.36pt}{L}};
\node at (6.64,56.89) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.12pt}{7.74pt}{B}};
\node at (32.82,57.29) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.07pt}{7.13pt}{H}};
\node at (118.00,56.03) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.32pt}{7.03pt}{D}};
\node at (44.27,70.43) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.93pt}{7.01pt}{K}};
\node at (62.96,71.99) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.30pt}{7.74pt}{E}};
\node at (112.76,88.23) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.49pt}{7.51pt}{G}};
\node at (29.81,109.09) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{5.27pt}{7.03pt}{Z}};
\node at (90.15,56.95) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{25.28pt}{7.03pt}{horizon}};
\node[rotate=-27.5] at (85.22,76.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{6.80pt}{equator}};
\end{tikzpicture}}

Let ABGD be the meridian circle; AEG the equator, whose southern pole is Z; BED the horizon; ZHT and LKZ two arcs of circles of declination; H the point common to the horizon and to the parallel that passes through the winter solstitial point; K the point common to the horizon and to the parallel that passes through the given place of the ecliptic. TEG is plainly the greatest semidiurnal arc in the place of the earth to which the celestial horizon BED corresponds. Ptolemy found \LDisp{}{$\displaystyle \frac{\text{chord}\,2TH}{\text{chord}\,2ZH} = \frac{\text{chord}\,2TE}{\text{chord}\,2EL} \times \frac{\text{chord}\,2KL}{\text{chord}\,2KZ},$}\noindent{}that is, \LDisp{}{$\displaystyle \frac{\text{chord}\,2\varepsilon}{\text{chord}\,(180^\circ - 2\varepsilon)} = \frac{\text{chord}\,(2P - 180^\circ)}{\text{chord}\,2\ \text{asc. diff.}} \times \frac{\text{chord}\,2\delta}{\text{chord}\,(180^\circ - 2\delta)},$}\noindent{}and, with sines put for chords, \LDisp{}{$\displaystyle \frac{\sin\varepsilon}{\cos\varepsilon} = \frac{\sin(P - 90^\circ)}{\sin(\text{asc. diff.})} \times \frac{\sin\delta}{\cos\delta},$}\noindent{}whence \LDisp{}{$\displaystyle \sin(\text{asc. diff.}) = -\cos P\,\frac{\sin\delta\,\cos\varepsilon}{\cos\delta\,\sin\varepsilon}.$}\noindent{}But al-Battānī had taught in chapter V that $\sin\alpha = R\,\frac{\sin\delta\,\cos\varepsilon}{\cos\delta\,\sin\varepsilon}$, so that \LDisp{}{$\displaystyle \sin m = -\frac{\cos P\,\sin\alpha}{R}.$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (129.00,124.00);
\draw[line width=1.04pt] (62.90,69.60) circle[radius=53.37];  % the meridian ABGD
\draw[line width=1.02pt] (9.64,66.12) arc[start angle=96.89,end angle=83.27,radius=449.27];
\draw[line width=0.96pt] (19.60,38.38) arc[start angle=129.98,end angle=114.08,radius=384.97];
\draw[line width=1.00pt] (12.76,51.28) arc[start angle=-83.78,end angle=-67.22,radius=369.04];
\draw[line width=0.90pt] (90.21,23.74) arc[start angle=-21.76,end angle=33.45,radius=63.44];
\draw[line width=1.11pt,line cap=round] (88.61,28.24)--(87.26,29.95) (86.02,32.21)--(84.77,34.34) (83.23,36.70)--(81.70,39.28) (80.00,42.05)--(78.79,43.97) (77.20,46.48)--(75.59,49.05) (74.23,51.12)--(72.74,53.72) (71.46,55.65)--(70.00,57.73) (65.49,65.30)--(64.14,67.25);
\draw[line width=1.11pt,line cap=round] (59.45,74.74)--(58.57,76.09) (56.91,78.70)--(55.67,80.84) (54.20,83.21)--(52.99,85.13) (51.82,86.96)--(50.58,88.94) (49.59,90.57)--(48.47,92.31) (47.23,94.32)--(46.20,95.93) (45.22,97.58)--(44.25,99.14) (42.68,101.70)--(41.93,102.81);
\draw[line width=1.11pt,line cap=round] (40.92,104.51)--(39.92,106.13) (38.67,108.22)--(37.53,110.06) (36.44,111.79)--(35.51,113.34) (90.11,25.71)--(89.92,26.02) (62.05,70.65)--(61.22,71.99);
\node at (95.78,19.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{7.24pt}{K}};
\node at (13.33,36.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.84pt}{A}};
\node at (39.48,46.22) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.58pt}{9.15pt}{♈}};
\node at (5.31,50.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.05pt}{7.27pt}{Z}};
\node at (86.38,61.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.42pt}{7.26pt}{L}};
\node at (123.30,66.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{7.15pt}{D}};
\node at (4.05,66.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.79pt}{7.13pt}{B}};
\node at (62.94,77.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{7.51pt}{E}};
\node at (121.68,78.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.00pt}{7.61pt}{T}};
\node at (81.89,88.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.29pt}{7.14pt}{M}};
\node at (115.66,95.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.33pt}{7.39pt}{G}};
\end{tikzpicture}}

II. The other formula is derived directly from Ptolemy's proof, \emph{Almag.} II, 7 (ed. Halma, vol. I, pp. 92–94). Let ABGD be the meridian circle; BED the horizon; AEG the celestial equator; Z{♈}T the ecliptic, whose point {♈} is the beginning of Aries; K the northern pole of the equator; KM an arc of a circle of declination. {♈}E will be the oblique ascension of the given point L of the ecliptic, {♈}M its right ascension, EM the ascensional difference. Ptolemy proves \LDisp{}{$\displaystyle \frac{\text{chord}\,2KD}{\text{chord}\,2DG} = \frac{\text{chord}\,2KL}{\text{chord}\,2LM} \times \frac{\text{chord}\,2ME}{\text{chord}\,2EG},$}\noindent{}that is, \LDisp{}{$\displaystyle \frac{\text{chord}\,2\varphi}{\text{chord}\,(180^\circ - 2\varphi)} = \frac{\text{chord}\,(180^\circ - 2\delta)}{\text{chord}\,2\delta} \times \frac{\text{chord}\,2m}{\text{chord}\,180^\circ}.$}\noindent{}With sines put for chords, one obtains \LDisp{}{$\displaystyle \frac{\sin\varphi}{\cos\varphi} = \frac{\cos\delta}{\sin\delta} \times \frac{\sin m}{R},$}\noindent{}whence al-Battānī's \Nal{189}formula \LDisp{(\Gr{β})}{$\displaystyle \sin m = R\,\frac{\sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta},$}\noindent{}which Ḥabash, f. 104r, using trigonometric tangents, writes more briefly\footnote{The print has sin m = R tg \Gr{φ} tg \Gr{δ}; Nallino's Addenda et emendanda (Part II, p. XXIV) correct it to tg \Gr{φ} tg \Gr{δ} : R.} \LDisp{}{$\displaystyle \sin m = \frac{\operatorname{tg}\varphi\,\operatorname{tg}\delta}{R},$}\noindent{}where \Gr{φ} is the geographical latitude of the given city.

\setcounter{footnote}{0}\ComHead{On chapter 14}{A14}{}{On chapter 14}

\ComPar{A14a}{a}{\Go{la-n29}{pp. 29–30}.}{}

To find the \emph{geographical latitude} \Gr{φ} of a given place on the earth from the meridian altitude of the sun.

The rules are very well known; when the sun ({⊙}) is north of the celestial equator, \LDisp{(\Gr{α})}{$\displaystyle \varphi = 90^\circ - (\text{merid. alt. of }\odot - \text{declin. of }\odot);$}\noindent{}when the sun is in the southern signs of the zodiac, \LDisp{(\Gr{β})}{$\displaystyle \varphi = 90^\circ - (\text{merid. alt. of }\odot + \text{declin. of }\odot).$}\noindent{}We write them briefly \LDisp{}{$\displaystyle \varphi = \text{complement of the merid. alt.} \pm \text{declin.}$}

\setcounter{footnote}{0}\ComHead{On chapter 15}{A15}{}{On chapter 15}

\ComPar{A15a}{a}{\Go{la-n30}{p. 30}.}{}

To find the \emph{meridian altitude} of the sun from the geographical latitude of the given city and the declination of the sun.

Al-Battānī gives the very well known formulas in two ways; when the sun is in the northern signs of the zodiac, \LDisp{(\Gr{α})}{$\displaystyle \text{merid. alt.} = 90^\circ - (\text{latit.} - \text{declin.})$} \LDisp{(\Gr{α}′)}{$\displaystyle \text{merid. alt.} = \text{complement of the latit.} + \text{declin.};$}\noindent{}when the sun is in the southern signs, \LDisp{(\Gr{β})}{$\displaystyle \text{merid. alt.} = 90^\circ - (\text{latit.} + \text{declin.})$} \LDisp{(\Gr{β}′)}{$\displaystyle \text{merid. alt.} = \text{complement of the latit.} - \text{declin.}$}

\setcounter{footnote}{0}\ComHead{On chapter 16}{A16}{}{On chapter 16}

\ComPar{A16a}{a}{\Go{la-n30}{p. 30}.}{}

To find the \emph{hours elapsed since the rising of the sun} at a given moment of time, from the altitude of the sun.

The problem reduces to finding the hour angle \emph{t} (that is, the angle contained by the meridian and the circle of declination passing through the sun); it is added to the semidiurnal arc if the given time is after noon, or subtracted if the time is before noon. The sum or the remainder will be the arc of the revolution of the sphere, whose degrees are easily turned into equal or seasonal hours.

Let \emph{P} be the semidiurnal arc, \emph{h} the altitude of the sun at the given time; \Nal{190}al-Battānī's formula is \LDisp{(\Gr{α})}{$\displaystyle \operatorname{vers} t = \operatorname{vers} P - \frac{\sin h\,\operatorname{vers} P}{\sin(\text{merid. alt.})}.$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (147.00,94.00);
\draw[line width=0.93pt] (14.31,79.27) -- (135.80,81.75);  % the horizon AB
\draw[line width=0.96pt] (21.84,50.92) -- (75.84,80.53);  % the equator EC
\draw[line width=0.88pt] (32.99,36.40) -- (109.79,81.22);  % the parallel FG
\draw[line width=1.11pt] (14.31,79.28) arc[start angle=180.90,end angle=361.44,radius=60.76];
\draw[line width=1.11pt,line cap=round] (33.06,41.04)--(32.92,42.18) (32.87,45.20)--(32.87,46.44) (32.74,49.30)--(32.57,51.41) (32.47,59.40)--(32.26,61.63) (32.15,64.38)--(32.16,66.82) (31.96,69.31)--(31.98,71.51) (31.89,73.57)--(31.81,75.31) (33.13,37.85)--(33.10,38.53);
\draw[line width=1.11pt,line cap=round] (32.55,54.34)--(32.50,55.79) (31.71,78.22)--(31.71,78.44) (52.54,54.12)--(52.53,55.84) (52.45,58.96)--(52.40,60.45) (52.29,63.13)--(52.26,64.62) (52.04,71.73)--(51.96,72.64) (51.81,75.22)--(51.80,76.34) (52.77,49.08)--(52.69,51.49);
\draw[line width=1.11pt,line cap=round] (52.09,68.70)--(52.08,69.14) (51.76,78.22)--(51.74,78.86) (103.64,30.02)--(102.69,31.48) (101.78,33.31)--(100.44,35.64) (99.34,37.72)--(97.94,40.09) (96.61,42.60)--(95.55,44.34) (94.16,46.73)--(93.31,48.45) (91.78,51.16)--(90.66,52.79);
\draw[line width=1.11pt,line cap=round] (89.41,55.15)--(88.61,56.43) (87.13,59.16)--(86.29,60.77) (84.65,63.52)--(83.99,64.68) (80.65,70.56)--(79.59,72.30) (78.23,74.75)--(77.79,75.59) (76.17,78.44)--(75.86,78.95) (82.79,66.79)--(81.87,68.41);
\node at (117.91,22.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{8.32pt}{Pole}};
\node at (28.54,34.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.49pt}{F}};
\node at (53.25,41.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.29pt}{7.26pt}{H}};
\node at (15.67,49.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.51pt}{E}};
\node at (80.33,56.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.88pt}{7.61pt}{X}};
\node at (6.51,78.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.07pt}{7.72pt}{A}};
\node at (141.19,81.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{7.36pt}{B}};
\node at (30.63,85.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{7.38pt}{L}};
\node at (50.51,85.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.51pt}{7.36pt}{K}};
\node at (73.01,85.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.39pt}{C}};
\node at (108.56,87.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.33pt}{7.28pt}{G}};
\end{tikzpicture}}

This formula was plainly derived by the orthographic projection of the sphere. Onto the plane of the meridian circle AFPB let there be projected orthographically the horizon ACB, the celestial equator EC, and the parallel FG described by the sun, which is supposed to have reached H; the perpendicular FL will be the sine of the meridian altitude, HK the sine of the altitude at the given time. In the triangle FLG, since HK is parallel to the side FL, we have the proportion \LDisp{}{$\displaystyle FG : HG = FL : HK,$} \LDisp{}{$\displaystyle FG : HG = \sin(\text{merid. alt.}) : \sin h.$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (152.00,166.00);
\draw[line width=1.26pt] (73.00,85.08) circle[radius=65.78];  % the equator
\draw[line width=1.24pt] (73.05,85.05) circle[radius=35.92];  % the parallel of the Sun
\draw[line width=1.11pt] (73.40,19.30) -- (73.09,150.86);  % the meridian fQ
\draw[line width=0.78pt] (73.35,85.48) -- (34.81,31.52);  % the radius Xh'
\draw[line width=0.96pt] (73.35,85.48) -- (11.15,107.50);  % the radius Xg'
\draw[line width=0.76pt] (69.21,79.69) arc[start angle=-125.53,end angle=-90.00,radius=7.12];
\draw[line width=1.12pt,line cap=round] (40.32,31.80)--(42.28,31.87) (44.88,31.86)--(46.73,31.81) (49.34,31.85)--(52.62,31.89) (54.57,31.94)--(57.37,31.94) (58.91,31.98)--(61.01,31.88) (63.17,31.99)--(65.61,32.00) (67.55,31.98)--(69.39,31.96) (36.45,31.80)--(37.91,31.80);
\draw[line width=1.12pt,line cap=round] (71.13,32.01)--(72.11,32.01) (57.22,55.83)--(59.31,55.82) (61.22,55.84)--(63.54,55.83) (65.10,55.77)--(66.82,55.80) (69.30,55.76)--(71.14,55.81) (53.85,55.85)--(54.95,55.84) (45.16,97.61)--(47.60,97.66) (49.97,97.72)--(52.42,97.68);
\draw[line width=1.12pt,line cap=round] (54.79,97.71)--(57.72,97.76) (59.76,97.77)--(62.57,97.83) (64.51,97.79)--(67.08,97.78) (68.83,97.91)--(71.16,97.82) (41.25,97.60)--(43.67,97.63) (18.12,107.99)--(20.68,107.95) (22.95,107.96)--(25.87,107.96) (28.47,108.01)--(31.64,108.07);
\draw[line width=1.12pt,line cap=round] (34.01,108.07)--(36.45,108.08) (39.24,108.12)--(41.20,108.19) (48.80,108.20)--(51.13,108.33) (53.11,108.29)--(56.40,108.44) (58.93,108.35)--(61.73,108.34) (63.81,108.26)--(66.61,108.26) (68.37,108.24)--(69.74,108.33) (12.81,107.92)--(15.35,107.94);
\draw[line width=1.12pt,line cap=round] (43.53,108.16)--(44.21,108.17) (71.61,108.38)--(71.93,108.39);
\node at (74.40,11.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.31pt}{7.11pt}{f}};
\node at (30.57,27.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.44pt}{7.63pt}{h′}};
\node at (78.28,29.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.14pt}{7.63pt}{h}};
\node at (77.17,43.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.51pt}{8.09pt}{F}};
\node at (44.02,55.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.50pt}{7.85pt}{H′}};
\node at (77.57,56.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.85pt}{7.38pt}{H}};
\node at (69.60,74.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.80pt}{6.67pt}{t}};
\node at (77.40,85.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.71pt}{7.73pt}{X}};
\node at (91.53,85.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.80pt}{8.43pt}{(C)}};
\node at (32.50,94.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.76pt}{7.75pt}{G′}};
\node at (77.71,97.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.20pt}{7.86pt}{G}};
\node at (6.18,108.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{5.60pt}{g′}};
\node at (76.71,108.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.76pt}{4.66pt}{g}};
\node at (72.12,158.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.86pt}{6.44pt}{Q}};
\node[rotate=89.93] at (78.05,135.65) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{27.01pt}{6.70pt}{merid}};
\node[rotate=55.82,anchor=base] at (109.56,109.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.35pt}{4.87pt}{p}};
\node[rotate=63.47,anchor=base] at (112.54,104.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.38pt}{4.63pt}{a}};
\node[rotate=70.46,anchor=base] at (114.65,99.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.43pt}{4.52pt}{r}};
\node[rotate=77.45,anchor=base] at (116.13,94.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.38pt}{4.63pt}{a}};
\node[rotate=83.6,anchor=base] at (116.91,89.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.25pt}{7.24pt}{l}};
\node[rotate=88.23,anchor=base] at (117.17,86.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.25pt}{7.24pt}{l}};
\node[rotate=93.92,anchor=base] at (117.08,82.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.72pt}{4.60pt}{e}};
\node[rotate=99.6,anchor=base] at (116.57,77.69) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.25pt}{7.24pt}{l}};
\node[rotate=77.97,anchor=base] at (145.85,100.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.63pt}{5.26pt}{e}};
\node[rotate=82.12,anchor=base] at (146.78,95.29) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.59pt}{5.43pt}{q}};
\node[rotate=86.62,anchor=base] at (147.36,89.47) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.48pt}{5.26pt}{u}};
\node[rotate=90.99,anchor=base] at (147.48,83.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.28pt}{5.30pt}{a}};
\node[rotate=94.59,anchor=base] at (147.25,79.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.59pt}{6.79pt}{t}};
\node[rotate=98.05,anchor=base] at (146.75,74.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.96pt}{5.26pt}{o}};
\node[rotate=101.83,anchor=base] at (145.91,69.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.34pt}{5.17pt}{r}};
\end{tikzpicture}}

Now, to know what FG and HG are, let us imagine the orthographic projection of the figure onto the plane of the equinoctial circle, leaving out the horizon circle; FXQ will be the meridian, the angle \emph{f}X\emph{h′} = \emph{t}, the angle \emph{f}X\emph{g′} = P, \emph{h}X = cos \emph{t}, X\emph{g} = cos \emph{P}. From the similarity of the triangles \emph{h′h}X and H′HX one gathers \LDisp{}{$\displaystyle FH : fh = H'X : h'X,$}\noindent{}that is, \LDisp{}{$\displaystyle FH : fh = FX : R;$}\noindent{}but $fh = fX - hX = R - \cos t = \operatorname{vers} t$, therefore \LDisp{}{$\displaystyle FH = \operatorname{vers} t\,\frac{FX}{R}.$}\noindent{}Similarly the proportion is derived \LDisp{}{$\displaystyle FG : fg = G'X : g'X,$}\noindent{}or \LDisp{}{$\displaystyle FG : fg = FX : R;$}\noindent{}but, since in the figure $P > 90^\circ$, \LDisp{}{$\displaystyle fg = fX + Xg = R + \cos P = \operatorname{vers} P,$}\noindent{}therefore $FG = \operatorname{vers} P\,\frac{FX}{R}$. Lastly \LDisp{}{$\displaystyle HG = FG - FH = \frac{FX}{R}\,(\operatorname{vers} P - \operatorname{vers} t).$}\noindent{}The first proportion found therefore becomes \LDisp{}{$\displaystyle \frac{FX}{R}\,\operatorname{vers} P : \frac{FX}{R}\,(\operatorname{vers} P - \operatorname{vers} t) = \sin(\text{merid. alt.}) : \sin h,$}\noindent{}whence $\operatorname{vers} P - \operatorname{vers} t = \frac{\sin h\,\operatorname{vers} P}{\sin(\text{merid. alt.})}$, and at last al-Battānī's formula: \LDisp{(\Gr{α})}{$\displaystyle \operatorname{vers} t = \operatorname{vers} P - \frac{\sin h\,\operatorname{vers} P}{\sin(\text{merid. alt.})}.$}

The same is read in Ḥabash, f. 99v (who calls vers \emph{P} \emph{jayb al-nahār}, «the sine of the day»), in Aboul Hhassan, ch. XLI, p. 261, and in Oloug Beg, p. 95 of the text, 122 of the translation.

Algebraically it is not difficult to develop this formula further. By the rule of chapter IX \LDisp{}{$\displaystyle \operatorname{vers} P = R - \cos P = R + R\,\frac{\sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta};$}\noindent{}from chapter XV one gathers \LDisp{}{$\displaystyle \sin(\text{merid. alt.}) = \sin(\text{compl. of }\varphi \pm \delta) = \frac{\cos\varphi\,\cos\delta \pm \sin\varphi\,\sin\delta}{R},$} \LDisp{}{$\displaystyle \sin(\text{merid. alt.}) = \cos(\varphi \mp \delta);$}\noindent{}so that formula (\Gr{α}) can be \Nal{191}written \LDisp{}{$\displaystyle \operatorname{vers} t = \Bigl(R + R\,\frac{\sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta}\Bigr) - \frac{\sin h\,\Bigl(R + R\,\frac{\sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta}\Bigr)}{\cos(\varphi \mp \delta)}$} \LDisp{}{$\displaystyle = \frac{R\,(\cos\varphi\,\cos\delta + \sin\varphi\,\sin\delta)}{\cos\varphi\,\cos\delta} - \frac{R\sin h\,(\cos\varphi\,\cos\delta + \sin\varphi\,\sin\delta)}{\cos\varphi\,\cos\delta\,\cos(\varphi \mp \delta)}.$}\noindent{}But (as appears from chapter III) $\cos\varphi\cos\delta + \sin\varphi\sin\delta = R\cos(\varphi - \delta)$, therefore \LDisp{}{$\displaystyle \operatorname{vers} t = R^2\,\frac{\cos(\varphi - \delta)}{\cos\varphi\,\cos\delta} - R^2\,\frac{\sin h\,\cos(\varphi - \delta)}{\cos\varphi\,\cos\delta\,\cos(\varphi \mp \delta)},$}\noindent{}and at last \LDisp{(I)}{$\displaystyle \operatorname{vers} t = R^2\,\frac{\cos(\varphi - \delta) - \sin h}{\cos\varphi\,\cos\delta},$}\noindent{}a formula which Delambre, p. 20, wrongly ascribes to al-Battānī himself (leaving out $R^2$, since we refer the trigonometric lines to $R = 1$). And since we derive the hour angle \emph{t} directly from the well-known relation $\sin h = \sin\varphi\sin\delta + \cos\varphi\cos\delta\cos t$, that is, \LDisp{}{$\displaystyle \cos t = \frac{\sin h - \sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta},$}\noindent{}where two multiplications have to be made instead of the single one ($R^2$ left out) found in (I), Delambre himself, p. 164, afterwards cites formula (I) as if it were the first and oldest example of \emph{prosthaphaeresis}, the procedure by which our mathematicians, before logarithms were discovered, tried to put additions and subtractions in place of multiplications and divisions. Hankel, p. 281, and Cantor, I, p. 633 (= 694 of the second edition), repeat the same; but quite wrongly, for al-Battānī never converted formula (\Gr{α}), obtained by orthographic projection, into (I), as von Braunmühl, I, 53, note 2, very well perceived.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (118.00,72.00);
\draw[line width=0.97pt] (7.83,62.24) -- (105.38,62.64);  % the horizon
\draw[line width=1.07pt] (22.64,27.44) -- (23.00,62.30);  % FL
\draw[line width=1.06pt] (41.52,38.70) -- (41.49,62.38);  % HK
\draw[line width=1.07pt] (22.64,27.44) -- (81.97,62.54);  % the parallel FG
\draw[line width=0.99pt] (56.52,62.44) -- (82.22,20.93);  % the axis from C to the pole
\draw[line width=1.17pt] (7.84,62.24) arc[start angle=180.24,end angle=360.23,radius=48.77];
\draw[line width=1.08pt,line cap=round] (27.18,39.01)--(29.03,38.96) (31.63,38.98)--(33.00,38.94) (34.98,39.01)--(36.83,38.96) (24.09,38.98)--(24.89,38.98) (38.91,38.98)--(40.25,38.98);
\draw[line width=0.79pt,line cap=round,line join=round] (95.11,28.55) -- (95.38,28.60) -- (95.66,28.65) -- (95.93,28.71) -- (96.19,28.78) -- (96.44,28.85) -- (96.67,28.94) -- (96.90,29.05) -- (97.11,29.16) -- (97.29,29.30) -- (97.46,29.45) -- (97.61,29.61) -- (97.75,29.79) -- (97.89,29.96) -- (98.03,30.14) -- (98.17,30.32) -- (98.30,30.49) -- (98.44,30.67) -- (98.57,30.85) -- (98.71,31.03) -- (98.84,31.21) -- (98.97,31.39) -- (99.10,31.57) -- (99.23,31.75) -- (99.37,31.93) -- (99.49,32.11) -- (99.62,32.29) -- (99.75,32.48) -- (99.88,32.66) -- (100.00,32.85) -- (100.13,33.03) -- (100.25,33.22) -- (100.38,33.40) -- (100.50,33.59) -- (100.62,33.77) -- (100.75,33.96) -- (100.87,34.15) -- (100.99,34.34) -- (101.10,34.53) -- (101.22,34.72) -- (101.34,34.91) -- (101.46,35.10) -- (101.57,35.29) -- (101.69,35.48) -- (101.80,35.67) -- (101.92,35.86) -- (102.03,36.06) -- (102.14,36.25) -- (102.25,36.44) -- (102.36,36.64) -- (102.48,36.83) -- (102.62,37.00) -- (102.78,37.17) -- (102.97,37.33) -- (103.17,37.48) -- (103.38,37.61) -- (103.61,37.75) -- (103.85,37.88) -- (104.10,38.00) -- (104.36,38.13) -- (104.62,38.25) -- (104.57,38.53) -- (104.51,38.81) -- (104.46,39.09) -- (104.42,39.36) -- (104.39,39.63) -- (104.38,39.88) -- (104.38,40.13) -- (104.40,40.37) -- (104.43,40.60) -- (104.49,40.82) -- (104.57,41.03) -- (104.66,41.23) -- (104.75,41.43) -- (104.84,41.64) -- (104.93,41.85) -- (105.02,42.05) -- (105.10,42.26) -- (105.19,42.46) -- (105.27,42.67) -- (105.36,42.88) -- (105.44,43.08) -- (105.52,43.29) -- (105.60,43.50) -- (105.68,43.71) -- (105.76,43.92) -- (105.84,44.13) -- (105.92,44.34) -- (105.99,44.55) -- (106.07,44.76) -- (106.14,44.97) -- (106.22,45.18) -- (106.29,45.39) -- (106.36,45.60) -- (106.43,45.81) -- (106.50,46.02) -- (106.57,46.24) -- (106.64,46.45) -- (106.71,46.66) -- (106.78,46.88) -- (106.84,47.09) -- (106.91,47.30) -- (106.97,47.52) -- (107.03,47.73) -- (107.10,47.95) -- (107.16,48.16) -- (107.22,48.38) -- (107.28,48.59) -- (107.33,48.81) -- (107.39,49.02) -- (107.44,49.24) -- (107.46,49.47) -- (107.45,49.70) -- (107.42,49.94) -- (107.37,50.18) -- (107.30,50.42) -- (107.22,50.67) -- (107.12,50.92) -- (107.00,51.17) -- (106.88,51.42) -- (106.76,51.67);  % the brace φ along the arc
\node at (92.73,15.07) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{8.43pt}{Pole}};
\node at (19.88,22.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.85pt}{F}};
\node at (18.27,40.35) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.03pt}{Z}};
\node at (46.86,35.09) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.18pt}{7.61pt}{H}};
\node at (61.50,44.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.30pt}{7.67pt}{X}};
\node at (108.94,37.79) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{5.37pt}{φ}};
\node at (22.21,67.79) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.77pt}{7.73pt}{L}};
\node at (40.20,68.03) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{7.48pt}{K}};
\node at (54.68,67.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.51pt}{C}};
\node at (80.67,68.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.16pt}{G}};
\end{tikzpicture}}

Formula (I), written \LDisp{}{$\displaystyle \operatorname{vers} t = R^2\,\frac{\sin(\text{merid. alt.}) - \sin h}{\cos\varphi\,\cos\delta},$}\noindent{}is in Oloug Beg, p. 96 of the text, 124 of the translation; who, however, without doubt derived it not algebraically from (\Gr{α}) but directly from the orthographic projection. In the first figure of this note let the perpendicular HZ be drawn; then ZL = HK = sin \emph{h}, and FZ = sin merid. alt. − sin \emph{h}. The angle XCG is the altitude of the pole above the horizon, that is, \Gr{φ}; therefore the angle FHZ = the angle XGC = 90° − \Gr{φ}. Plainly also CX = sin \Gr{δ}, FX = cos \Gr{δ}. Since the sides of any triangle are to one another as the sines of the opposite angles\PrNote{1}{191}{Ulugh Beg was not unaware of the proposition; see p. 181, note 1.}, \LDisp{}{$\displaystyle FZ : FH = \sin(\text{angle } H) : \sin(\text{angle } Z) = \cos\varphi : \sin 90^\circ = \cos\varphi : R;$}\noindent{}therefore $FZ = FH\,\frac{\cos\varphi}{R}$. We saw above that $FH = \operatorname{vers} t\,\frac{FX}{R} = \operatorname{vers} t\,\frac{\cos\delta}{R}$; so \LDisp{}{$\displaystyle FZ = \frac{\operatorname{vers} t\,\cos\delta}{R} \times \frac{\cos\varphi}{R} = \frac{1}{R^2}\,\operatorname{vers} t\,\cos\delta\,\cos\varphi.$}\noindent{}But $FZ = \sin(\text{merid. alt.}) - \sin h$; therefore \LDisp{}{$\displaystyle \sin(\text{merid. alt.}) - \sin h = \frac{1}{R^2}\,\operatorname{vers} t\,\cos\delta\,\cos\varphi,$}\noindent{}whence \LDisp{}{$\displaystyle \operatorname{vers} t = R^2\,\frac{\sin(\text{merid. alt.}) - \sin h}{\cos\delta\,\cos\varphi},$}\noindent{}as was to be proved.

\setcounter{footnote}{0}\ComHead{On chapter 17}{A17}{\Nal{192}}{On chapter 17}

\ComPar{A17a}{a}{\Go{la-n31}{p. 31}.}{}

To find the \emph{altitude of the sun} from the hours of the day elapsed since its rising.

The problem is the converse of the preceding one; al-Battānī, then, inverting the formula of the preceding chapter, teaches \LDisp{(\Gr{α})}{$\displaystyle \sin h = \frac{(\operatorname{vers} P - \operatorname{vers} t)\,\sin(\text{merid. alt.})}{\operatorname{vers} P},$}\noindent{}as we read also in Ḥabash, f. 100r, and in Aboul Hhassan, ch. XLIV, p. 266.

\setcounter{footnote}{0}\ComHead{On chapter 18}{A18}{}{On chapter 18}

\ComPar{A18a}{a}{\Go{la-n31}{p. 31, ll. 30–32}.}{}

[«\emph{But the stars on either side}» etc. — The whole sentence is very obscure. The declination is greater or smaller than the latitude in various ways in the different regions of the sky, and it is not understood how it could be useful to take the sum or the difference of two quantities which, as the author himself says just below, are counted on two different circles. Either it is a gloss of a very unskilled reader, or a fragment of a fuller passage that it is now impossible to restore. Perhaps the arc that we shall call \Gr{β}′ in what follows was defined in this place; but it is a mere conjecture. — Schiaparelli.]

\ComPar{A18b}{b}{\Go{la-n31}{pp. 31–32}.}{}

To compute the \emph{declination} \Gr{δ} of a star whose longitude L and latitude \Gr{β} are known.

Let \Gr{β}′ be the latitude of the point of the celestial equator that has the same longitude as the star\PrNote{1}{192}{The quantity \Gr{β}′ al-Battānī calls «declination», that is, the second declination, as I have already said in the translation, p. 32, note 1.}; al-Battānī's rule is \LDisp{(\Gr{α})}{$\displaystyle \sin\delta = \frac{\sin(\beta \pm \beta')\,\cos\varepsilon}{\cos\beta'},$}\noindent{}which Aboul Hhassan, ch. XXV, p. 189, also gives later, and, together with other formulas, Ibn Yūnus, ch. XXXIX (in Delambre, p. 141), and Oloug Beg, p. 64 of the text, 90 of the translation.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (106.00,100.00);
\draw[line width=1.16pt] (11.72,53.31) arc[start angle=-135.08,end angle=-58.53,radius=67.15];
\draw[line width=1.20pt] (84.34,18.91) arc[start angle=-94.23,end angle=-162.21,radius=65.82];
\draw[line width=1.11pt] (84.33,18.91) arc[start angle=-34.10,end angle=24.91,radius=63.94];
\draw[line width=1.19pt,line cap=round] (14.46,55.65)--(16.33,57.19) (17.68,58.31)--(19.87,59.91) (21.64,61.19)--(23.83,62.79) (29.50,66.37)--(32.01,67.69) (33.90,68.68)--(36.52,70.11) (38.18,70.83)--(40.66,71.95) (42.79,72.83)--(45.63,74.08) (47.91,74.92)--(50.47,75.81);
\draw[line width=1.19pt,line cap=round] (52.05,76.29)--(54.16,76.95) (56.12,77.70)--(58.51,78.20) (60.47,78.76)--(63.45,79.45) (65.31,79.78)--(68.10,80.32) (70.03,80.57)--(73.71,81.04) (75.66,81.26)--(78.12,81.45) (81.20,81.58)--(83.41,81.62) (90.84,81.71)--(92.69,81.60);
\draw[line width=1.19pt,line cap=round] (95.66,81.31)--(96.58,81.20) (88.44,81.71)--(85.61,81.73) (28.59,65.72)--(27.37,64.97) (25.69,63.91)--(25.14,63.56);
\node at (85.25,12.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.07pt}{7.60pt}{A}};
\node at (43.14,27.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.46pt}{7.63pt}{C}};
\node at (99.98,43.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.08pt}{7.36pt}{B}};
\node at (4.40,52.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{5.69pt}{α}};
\node at (22.90,71.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.80pt}{7.41pt}{β}};
\node at (86.28,88.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.56pt}{4.94pt}{γ}};
\end{tikzpicture}}

[This proposition was probably derived with the help of \emph{the theorem of Menelaus}\PrNote{2}{192}{Menelaus, \emph{Sphaerica} III, 2; it is also called \emph{the rule of the six quantities}. The Arabs called its figure \emph{al-shakl al-qaṭṭāʿ}, which the Latins of the Middle Ages translated \emph{figura sector}, or, keeping the Arabic name, \emph{figura alkata}; the Germans of today call it \emph{Transversalenfigur}, and the proposition \emph{Transversalensatz}.}, which Ptolemy always uses to solve spherical triangles, and which can be stated in this way. Let ABC be a spherical triangle whose sides are arcs of great circles; let a great circle \Gr{αβγ} cut the three sides of the triangle, produced as far as needed; among the six segments that can be conceived between each vertex of the triangle and the cutting arc \Gr{αβγ} there holds a relation which, putting sines for \Nal{193}Menelaus' chords of the double arcs and using the present-day algebraic notation, is expressed in this way: \LDisp{}{$\displaystyle \sin A\beta \cdot \sin C\alpha \cdot \sin B\gamma = \sin C\beta \cdot \sin A\gamma \cdot \sin B\alpha.$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (120.00,104.00);
\draw[line width=1.01pt] (6.81,70.65) -- (109.94,68.68);  % the equator
\draw[line width=1.10pt] (12.67,93.37) -- (104.27,45.93);  % the ecliptic
\draw[line width=1.41pt] (12.67,93.37) arc[start angle=152.38,end angle=359.14,radius=51.58];
\draw[line width=1.35pt] (33.29,24.39) arc[start angle=-97.24,end angle=-27.45,radius=55.21];
\draw[line width=1.36pt] (56.26,17.93) arc[start angle=-45.54,end angle=-0.37,radius=72.63];
\draw[line width=1.19pt,line cap=round] (35.53,25.35)--(36.66,27.47) (37.46,29.19)--(38.64,31.46) (39.47,33.24)--(41.09,35.85) (41.90,37.71)--(43.08,39.98) (43.97,41.77)--(45.34,44.09) (46.23,46.00)--(47.19,47.91) (47.88,49.32)--(49.00,51.27) (49.81,53.01)--(51.31,55.56);
\draw[line width=1.19pt,line cap=round] (52.15,57.32)--(53.05,58.91) (53.86,60.80)--(54.80,62.30) (55.70,64.23)--(56.23,65.27) (57.13,21.32)--(57.21,23.17) (57.40,29.39)--(57.49,32.20) (57.53,34.10)--(57.59,36.80) (57.50,38.64)--(57.66,41.01) (57.75,42.99)--(57.77,45.79);
\draw[line width=1.19pt,line cap=round] (57.89,47.96)--(57.84,50.05) (58.01,51.44)--(57.96,53.53) (58.02,54.92)--(58.28,57.18) (58.23,59.14)--(58.44,61.49) (58.46,63.45)--(58.52,65.54) (89.79,55.19)--(90.33,55.45) (91.08,57.47)--(91.48,58.84) (92.30,60.81)--(92.88,62.36);
\draw[line width=1.19pt,line cap=round] (93.50,64.59)--(93.74,65.52);
\node at (58.54,11.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.38pt}{7.73pt}{P}};
\node at (27.32,18.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.11pt}{6.70pt}{Q}};
\node at (70.42,26.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.46pt}{7.39pt}{S}};
\node at (91.58,45.93) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.85pt}{T}};
\node at (110.76,45.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.98pt}{8.09pt}{X}};
\node at (59.22,75.21) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{7.49pt}{O}};
\node at (76.48,74.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.02pt}{7.13pt}{V}};
\node at (93.60,74.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{7.74pt}{Z}};
\node at (112.29,73.73) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.32pt}{8.56pt}{Y}};
\node at (30.12,63.95) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{4.94pt}{equator}};
\node[rotate=27.38] at (35.72,88.75) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.58pt}{ecliptic}};
\end{tikzpicture}}

Now let S be the given star, P the pole of the equator, Q the pole of the ecliptic; let the produced sides of the triangle QPS be cut by the equator OY; then \LDisp{}{$\displaystyle \sin QZ \cdot \sin SV \cdot \sin PY = \sin SZ \cdot \sin QY \cdot \sin PV.$}\noindent{}But \LDisp{}{$\displaystyle QZ = QT + TZ = 90^\circ + \beta', \qquad QY = QX + XY = 90^\circ + \varepsilon,$} \LDisp{}{$\displaystyle SV = \delta, \qquad SZ = ST + TZ = \beta + \beta',$} \LDisp{}{$\displaystyle PY = 90^\circ, \qquad PV = 90^\circ.$}\noindent{}So the equation found before becomes \LDisp{}{$\displaystyle \cos\beta'\,\sin\delta \times R = \sin(\beta + \beta')\,\cos\varepsilon \times R,$}\noindent{}whence al-Battānī's rule. — Schiaparelli.]

But al-Battānī never teaches how \Gr{β}′ is computed; which is truly strange, unless a lacuna is supposed in the archetype of the Escorial codex and of Plato's translation; see note \emph{a} on this very chapter (p. 192). In Ibn Yūnus, ch. XXXIX (Delambre, p. 141), in Aboul Hhassan, ch. XXIV, p. 181, and in Oloug Beg, pp. 63–64 of the text, 88 of the translation, the quantity \Gr{β}′ is found in two ways\footnote{The print has sin d′ in the first denominator. With sin \Gr{δ}′ = sin \Gr{ε} sin L and sin d′ = sin \Gr{ε} cos L, the second declination \Gr{β}′ (tg \Gr{β}′ = tg \Gr{ε} sin L) satisfies sin \Gr{β}′ = sin \Gr{δ}′ / cos d′, which is set here; the second formula is as printed.}: \LDisp{}{$\displaystyle \sin\beta' = \frac{\sin\delta'}{\cos d'}, \qquad \cos\beta' = \frac{\cos\varepsilon}{\cos d'},$}\noindent{}where \Gr{δ}′ is the declination of the point \emph{T} of the ecliptic (which is the longitude of the star), and \emph{d′} the declination of the point of the ecliptic whose longitude equals the arc of the ecliptic between the point \emph{T} and the nearest solstitial point. — But \Gr{β}′ can also be derived from the tables. Let the longitude \emph{L} = \emph{OT} be regarded as a right ascension; let it be increased by 90 degrees, since the author counts the right ascensions from the beginning of Capricorn, not of Aries, and let the sum be sought in the column of the degrees of the ascensions in the table of right ascensions (f. 179v ff.); the number corresponding to it in the column of the degrees of the ecliptic will be, after ninety degrees are taken off, the arc \emph{OZ} of the equator, which we shall now regard as if it were an arc of the ecliptic. In the table of the declination of the sun (f. 177v f.) let us take the declination corresponding to the fictitious arc of the ecliptic \emph{OZ}; the fictitious declination found will plainly be the arc \emph{TZ}, that is, \Gr{β}′.

In the spherical triangle \emph{OTZ}, right-angled at \emph{T}, plainly (since the angle \emph{XOY} = \emph{TOZ} = \Gr{ε}) \LDisp{}{$\displaystyle \sin(\text{angle } Z) = \frac{\cos\varepsilon}{\cos\beta'};$}\noindent{}al-Battānī's formula can therefore be written \LDisp{}{$\displaystyle \sin\delta = \sin(\beta + \beta')\,\sin Z.$}\noindent{}Delambre, pp. 289 and 290, seems to me to have had this in mind when he says that Regiomontanus, in his \emph{Tabulae Directionum} (of 1475), started from al-Battānī's idea in constructing a table that gives, for all celestial longitudes, the \emph{radix ascensionum} (that is, the arc \emph{OZ}), the \emph{arcus} (that is, \Gr{β}′, the second declination), sin \emph{Z} and cotg \emph{Z}. In this way the ecliptic coordinates (longitude and latitude) could easily be turned into equatorial ones (declination and right ascension), using the formulas\footnote{The print has cotg C for cotg Z: in the triangle SVZ, right-angled at V, sin VZ = tg \Gr{δ} cotg Z, with VZ = OZ − right ascension.} \LDisp{}{$\displaystyle \sin\delta = \sin(\beta + \beta')\,\sin Z,$} \LDisp{}{$\displaystyle \sin(OZ - \text{right asc.}) = \operatorname{tg}\delta\,\operatorname{cotg} Z.$}

Nor should it be forgotten that the Arabs often use the second declination, and indeed constructed tables of this declination for every degree of the ecliptic.

\ComPar{A18c}{c}{\Go{la-n32}{p. 32, ll. 13–17}.}{}

To derive \emph{the degree of the ecliptic that culminates with a star} from the known latitude \Gr{β}, longitude \emph{L} and declination \Gr{δ} of the star.

\Nal{194}The author computes what he calls «the difference (or variation) of the passage of the star through the middle of the sky» (\emph{ikhtilāf majāz al-kawkab fī wasaṭ al-samāʾ}); this quantity is added to the right ascension of the degree of the star's longitude, or subtracted from it, as the case requires; the sum or the remainder will be the right ascension of the degree that culminates with the star. The longitude of that degree is drawn from the tables of right ascensions.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (132.00,120.00);
\draw[line width=0.84pt] (6.01,76.74) -- (125.91,76.99);  % the equator
\draw[line width=0.91pt] (20.17,115.36) -- (112.01,38.28);  % the ecliptic
\draw[line width=1.04pt] (20.17,115.36) arc[start angle=139.81,end angle=360.31,radius=59.95];
\draw[line width=1.00pt] (27.09,31.04) arc[start angle=-98.75,end angle=-19.57,radius=70.26];
\draw[line width=1.00pt] (66.76,16.72) arc[start angle=-20.53,end angle=-1.27,radius=183.20];
\draw[line width=0.99pt] (66.45,16.71) arc[start angle=-51.02,end angle=1.17,radius=75.47];
\node at (68.44,9.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.70pt}{7.49pt}{P}};
\node at (19.68,29.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.60pt}{6.44pt}{Q}};
\node at (118.62,36.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.93pt}{7.14pt}{X}};
\node at (69.77,44.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.07pt}{7.48pt}{A}};
\node at (99.06,55.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.18pt}{7.49pt}{H}};
\node at (70.16,62.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.40pt}{7.72pt}{K}};
\node at (68.42,84.26) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.45pt}{8.56pt}{♈}};
\node at (78.54,82.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.99pt}{7.48pt}{B}};
\node at (91.45,82.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.56pt}{7.60pt}{I}};
\node at (103.28,83.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.75pt}{C}};
\node at (123.61,82.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.19pt}{7.03pt}{Z}};
\node at (34.94,71.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{6.11pt}{equator}};
\node[rotate=40.0] at (35.11,94.94) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.56pt}{ecliptic}};
\end{tikzpicture}}

[If the reading of the codex and of Plato were good, the author's rule would have to be expressed thus: \LDisp{}{$\displaystyle \sin(\text{diff. of passage}) = \frac{\sin\beta\,\sin\varepsilon\,\cos L}{R\,\cos\delta}.$}\noindent{}Let us now establish what this difference of passage, or difference of culmination, is. Let P be the pole of the equator, Q the pole of the ecliptic; through the given star A let the circle of declination PAB and the circle of latitude QAC be drawn; through the point H of the ecliptic, which is the degree of the star's longitude, let the circle of declination PHI be described. Plainly the arc BI of the equator is the interval between the passage of the star A through the meridian and the passage of the point H of the ecliptic, which is the degree of the star; or the difference between the right ascension ({♈}I) of the degree of the star and the right ascension ({♈}B) of the star.

Since PB = PI = 90° by the constructions made, the arc BI (that is, the difference of passage sought) will be the measure of the angle APH. If we call D the declination of the point H, that is, the arc HI, we have \LDisp{}{$\displaystyle AH = \beta, \quad PH = 90^\circ - D, \quad PA = 90^\circ - \delta, \quad QA = 90^\circ - \beta, \quad QP = XZ = \varepsilon.$}\noindent{}And since \emph{QH} = \emph{QX} = 90°, the arc \emph{HX} (that is, 90° − \emph{L}) will be the measure of the angle \emph{PQA}. By the proportionality of the sines of the angles to the sines of the opposite sides, in the triangle AHP \LDisp{}{$\displaystyle \sin(\text{diff. of passage}) = \sin\beta\,\frac{\sin PAQ}{\cos D};$}\noindent{}likewise in the triangle AQP \LDisp{}{$\displaystyle \sin PAQ = \sin\varepsilon\,\frac{\cos L}{\cos\delta};$}\noindent{}therefore \LDisp{(\Gr{α})}{$\displaystyle \sin(\text{diff. of passage}) = \frac{\sin\beta\,\sin\varepsilon\,\cos L}{\cos D\,\cos\delta}.$}

It is necessary, then, to put cos D for the \emph{R} that the Escorial codex and Plato have; otherwise the rule is false. As was noted on p. 48 of the Arabic text, the words «the chord of what remains of the declination of the degree in which the star is, to complete ninety» (that is, cos \emph{D}), which perhaps filled a line, seem to have been left out by mistake by a copyist in the archetype; the passage so corrupted («divide the product by, and take the arc of what results») an unskilled reader, who spoiled other things too, thought to restore by adding «half the diameter» after «by».

Delambre, pp. 21–22, noticed no error in al-Battānī's rule, but interpreted it falsely. In our notation (for Delambre writes \emph{B}, \emph{D}, \Gr{ω, λ, λ}′ for our \emph{H}, \emph{B}, \Gr{ε, β, β}′), these are his words: «Cherchez cos \emph{AC} et cos {♈}\emph{H}, vous aurez cos \emph{AB} cos \emph{CB} = cos \emph{AC}, ou $\cos CB = \frac{\cos AC}{\cos AB}$, puis AR = {♈}\emph{B} = {♈}\emph{C} − \emph{CB}; nous ferions tang \emph{CB} = tang \emph{AC} cos \emph{C}, ou \LDisp{}{$\displaystyle \frac{\sin CB}{\cos CB} = \Bigl(\frac{\sin AC}{\cos AC}\Bigr)\cos C = \frac{\sin AC}{\cos AB\,\cos CB}\,\sin\varepsilon\,\cos \text{♈}H,$}\noindent{}et \LDisp{}{$\displaystyle \sin CB = \frac{\sin AC\,\sin\varepsilon\,\cos \text{♈}H}{\cos AB} = \frac{\sin(\beta + \beta')\,\sin\varepsilon\,\cos L}{\cos\delta}.$}\noindent{}..... On voit que les Arabes connaissaient les formules sin arc perp. = sin hypoténuse . sin angle à la base; cos hypoténuse = cos base . cos côté perpendiculaire»\footnote{The print has sin \Gr{ω} in the second fraction of the first formula; Nallino's Addenda et emendanda (Part I, p. LXXIII) correct it to sin \Gr{ε}.} («Find cos AC and cos {♈}H; \Nal{195}you will have cos AB cos CB = cos AC, or cos CB = cos AC / cos AB, then the right ascension = {♈}B = {♈}C − CB; we would put tan CB = tan AC cos C, or [the formulas above]. One sees that the Arabs knew the formulas: sine of the perpendicular arc = sine of the hypotenuse × sine of the angle at the base; cosine of the hypotenuse = cosine of the base × cosine of the perpendicular side»). But in all this Delambre arbitrarily puts the sine of the \emph{adjusted latitude} (sin [\Gr{β} ± \Gr{β}′]) of the preceding problem for the sine of the \emph{latitude of the star} (sin \Gr{β}); and he thinks that what al-Battānī calls \emph{the difference of the passage of the star through the middle of the sky} is the arc BC. Wrongly indeed: the name could not then fit the thing, nor could such an interpretation be reconciled with the rule that follows: «add (or subtract) its difference of passage through the middle of the sky to the times \emph{of the right ascensions that correspond to the degree in which the star is}», where plainly the point I is meant, not the point C, which in no way shows the right ascension of the degree of the star's longitude. Moreover, Delambre's interpretation takes as already known the arc {♈}C, which al-Battānī, on the other hand, does not teach how to compute. In my interpretation the quantity D (or the arc IH) is drawn at once from the table of the declinations of the sun (f. 177v–178r) or from the rules of chapter IV. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 19}{A19}{}{On chapter 19}

\ComPar{A19a}{a}{\Go{la-n32}{p. 32}.}{}

To compute the \emph{semidiurnal arc} P of a star of known declination \Gr{δ}.

The arc \emph{P} = 90° + the ascensional difference if the declination is northern; \emph{P} = 90° − the ascensional difference if the declination is southern.

The ascensional difference the author now calls \emph{the difference} (or \emph{variation}) \emph{of the quadrant of the circle of the star}; for the quadrant (90°) must be increased or diminished by this quantity to give the semidiurnal arc, that is, the arc of the parallel that the star runs through on the given day from its rising to its passage through the meridian. In chapter XIII, where he had considered not any star but only the points of the ecliptic, he had called the ascensional difference \emph{the argument of the difference of the day in the quadrant}. He repeats formula (\Gr{β}) of chapter XIII, which serves for all stars: \LDisp{(\Gr{α})}{$\displaystyle \sin(\text{asc. diff.}) = R\,\frac{\sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta}.$}

For the rest, he had already taught the computation of the semidiurnal arc of the sun in chapter IX, whose formula (\Gr{β}) is general and applies to any star.

\setcounter{footnote}{0}\ComHead{On chapter 20}{A20}{}{On chapter 20}

\ComPar{A20a}{a}{\Go{la-n33}{p. 33}.}{}

The rules are very easy; they are set out more fully in Ptolemy, \emph{Almag.}, II, 7 (ed. Halma, vol. I, pp. 90–108). In present-day astronomy, which does not use oblique ascensions, they are of no use.

\setcounter{footnote}{0}\ComHead{On chapter 21}{A21}{}{On chapter 21}

\ComPar{A21a}{a}{\Go{la-n33}{pp. 33–34}.}{}

To compute \emph{the hours of the night that have elapsed}, by any star.

\Nal{196}\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (130.00,150.00);
\draw[line width=1.22pt] (60.04,94.61) circle[radius=51.56];  % the meridian
\draw[line width=0.96pt] (8.49,95.62) -- (111.58,93.49);  % the horizon
\draw[line width=1.03pt] (21.88,129.28) -- (98.07,59.80);  % the equator
\draw[line width=0.79pt] (58.90,43.05) -- (58.90,41.47);  % the mark of the zenith
\draw[line width=0.60pt] (65.94,89.09) arc[start angle=-42.36,end angle=-1.18,radius=8.10];
\draw[line width=0.60pt] (66.93,88.19) arc[start angle=-42.36,end angle=-1.18,radius=9.44];
\draw[line width=0.60pt] (54.47,99.54) arc[start angle=137.64,end angle=178.82,radius=7.41];
\draw[line width=0.60pt] (53.37,100.55) arc[start angle=137.64,end angle=178.82,radius=8.91];
\draw[line width=1.10pt,line cap=round] (27.34,57.81)--(29.28,59.87) (30.43,61.21)--(32.37,63.15) (33.89,64.84)--(35.81,66.79) (37.23,68.40)--(39.06,70.45) (40.52,72.03)--(42.00,73.72) (43.74,75.73)--(45.46,77.87) (46.98,79.62)--(49.06,82.11) (50.63,83.76)--(52.55,85.83);
\draw[line width=1.10pt,line cap=round] (54.13,87.64)--(55.94,89.46) (57.59,91.47)--(59.14,93.06);
\draw[line width=0.79pt,line cap=round,line join=round] (7.68,87.21) -- (7.50,86.94) -- (7.32,86.67) -- (7.15,86.40) -- (7.00,86.12) -- (6.88,85.85) -- (6.78,85.59) -- (6.71,85.32) -- (6.67,85.06) -- (6.67,84.81) -- (6.70,84.56) -- (6.74,84.32) -- (6.79,84.08) -- (6.84,83.83) -- (6.89,83.59) -- (6.94,83.35) -- (6.99,83.10) -- (7.05,82.86) -- (7.10,82.62) -- (7.16,82.37) -- (7.21,82.13) -- (7.27,81.89) -- (7.33,81.65) -- (7.39,81.41) -- (7.45,81.17) -- (7.51,80.93) -- (7.58,80.68) -- (7.64,80.44) -- (7.71,80.20) -- (7.77,79.97) -- (7.84,79.73) -- (7.91,79.49) -- (7.98,79.25) -- (8.05,79.01) -- (8.12,78.77) -- (8.20,78.53) -- (8.27,78.30) -- (8.34,78.06) -- (8.42,77.82) -- (8.50,77.59) -- (8.58,77.35) -- (8.66,77.12) -- (8.74,76.88) -- (8.82,76.65) -- (8.90,76.41) -- (8.99,76.18) -- (9.07,75.94) -- (9.16,75.71) -- (9.24,75.48) -- (9.33,75.24) -- (9.42,75.01) -- (9.50,74.77) -- (9.54,74.53) -- (9.56,74.26) -- (9.55,73.99) -- (9.51,73.70) -- (9.45,73.41) -- (9.38,73.10) -- (9.29,72.79) -- (9.19,72.47) -- (9.09,72.15) -- (9.40,72.01) -- (9.70,71.86) -- (9.99,71.72) -- (10.26,71.57) -- (10.52,71.41) -- (10.76,71.25) -- (10.97,71.07) -- (11.15,70.88) -- (11.30,70.68) -- (11.43,70.46) -- (11.54,70.24) -- (11.65,70.02) -- (11.76,69.80) -- (11.88,69.58) -- (11.99,69.36) -- (12.11,69.14) -- (12.23,68.92) -- (12.34,68.70) -- (12.46,68.48) -- (12.58,68.26) -- (12.71,68.04) -- (12.83,67.83) -- (12.95,67.61) -- (13.07,67.40) -- (13.20,67.18) -- (13.33,66.97) -- (13.45,66.75) -- (13.58,66.54) -- (13.71,66.33) -- (13.84,66.12) -- (13.97,65.90) -- (14.10,65.69) -- (14.24,65.48) -- (14.37,65.27) -- (14.51,65.06) -- (14.64,64.86) -- (14.78,64.65) -- (14.92,64.44) -- (15.05,64.24) -- (15.19,64.03) -- (15.33,63.82) -- (15.48,63.62) -- (15.62,63.42) -- (15.76,63.21) -- (15.91,63.01) -- (16.05,62.81) -- (16.20,62.61) -- (16.34,62.41) -- (16.49,62.21) -- (16.64,62.01) -- (16.80,61.82) -- (16.99,61.65) -- (17.21,61.50) -- (17.45,61.38) -- (17.72,61.27) -- (18.00,61.18) -- (18.30,61.11) -- (18.61,61.05) -- (18.94,60.99) -- (19.26,60.95);  % the brace phi along the circle
\draw[line width=0.79pt,line cap=round,line join=round] (102.59,62.66) -- (102.88,62.74) -- (103.16,62.82) -- (103.43,62.91) -- (103.70,63.01) -- (103.95,63.12) -- (104.18,63.24) -- (104.40,63.38) -- (104.60,63.53) -- (104.78,63.69) -- (104.93,63.88) -- (105.07,64.07) -- (105.20,64.27) -- (105.33,64.47) -- (105.46,64.66) -- (105.59,64.86) -- (105.72,65.06) -- (105.85,65.26) -- (105.98,65.46) -- (106.11,65.66) -- (106.23,65.87) -- (106.36,66.07) -- (106.48,66.27) -- (106.60,66.47) -- (106.73,66.68) -- (106.85,66.88) -- (106.97,67.09) -- (107.09,67.29) -- (107.21,67.50) -- (107.33,67.70) -- (107.44,67.91) -- (107.56,68.12) -- (107.67,68.33) -- (107.79,68.53) -- (107.90,68.74) -- (108.01,68.95) -- (108.13,69.16) -- (108.24,69.37) -- (108.35,69.58) -- (108.46,69.79) -- (108.56,70.01) -- (108.67,70.22) -- (108.78,70.43) -- (108.88,70.64) -- (108.99,70.86) -- (109.09,71.07) -- (109.19,71.29) -- (109.29,71.50) -- (109.39,71.72) -- (109.49,71.93) -- (109.59,72.15) -- (109.71,72.36) -- (109.85,72.55) -- (110.02,72.74) -- (110.21,72.92) -- (110.41,73.09) -- (110.64,73.26) -- (110.87,73.42) -- (111.12,73.58) -- (111.38,73.73) -- (111.63,73.89) -- (111.56,74.18) -- (111.48,74.47) -- (111.41,74.76) -- (111.35,75.04) -- (111.30,75.31) -- (111.27,75.58) -- (111.26,75.84) -- (111.27,76.09) -- (111.31,76.33) -- (111.36,76.56) -- (111.44,76.78) -- (111.52,77.01) -- (111.60,77.23) -- (111.67,77.46) -- (111.75,77.69) -- (111.82,77.91) -- (111.89,78.14) -- (111.96,78.36) -- (112.03,78.59) -- (112.10,78.82) -- (112.17,79.05) -- (112.24,79.27) -- (112.31,79.50) -- (112.37,79.73) -- (112.44,79.96) -- (112.50,80.19) -- (112.56,80.42) -- (112.62,80.65) -- (112.68,80.88) -- (112.74,81.11) -- (112.80,81.34) -- (112.86,81.57) -- (112.92,81.80) -- (112.97,82.03) -- (113.03,82.26) -- (113.08,82.49) -- (113.13,82.73) -- (113.18,82.96) -- (113.23,83.19) -- (113.28,83.42) -- (113.33,83.66) -- (113.38,83.89) -- (113.42,84.12) -- (113.47,84.35) -- (113.51,84.59) -- (113.56,84.82) -- (113.60,85.06) -- (113.64,85.29) -- (113.68,85.52) -- (113.72,85.76) -- (113.73,86.00) -- (113.72,86.24) -- (113.68,86.49) -- (113.62,86.73) -- (113.53,86.99) -- (113.43,87.24) -- (113.30,87.49) -- (113.17,87.75) -- (113.02,88.00) -- (112.87,88.25);  % the brace altmerid along the circle
\node[rotate=90.0] at (59.06,26.09) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{29.31pt}{7.52pt}{Zenith}};
\node[rotate=-47.31] at (16.29,43.49) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{8.37pt}{Pole}};
\node at (3.57,72.23) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{8.36pt}{6.53pt}{φ}};
\node at (99.06,54.31) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.15pt}{6.80pt}{♈}};
\node at (83.51,99.57) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{34.48pt}{7.73pt}{horizon}};
\node[rotate=42.36] at (33.39,111.70) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{6.19pt}{equator}};
\node[rotate=-49.46,anchor=base] at (103.66,57.30) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.05pt}{5.03pt}{a}};
\node[rotate=-53.86,anchor=base] at (106.39,60.76) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.31pt}{8.00pt}{l}};
\node[rotate=-57.21,anchor=base] at (108.29,63.52) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.82pt}{6.43pt}{t}};
\node[rotate=-60.28,anchor=base] at (109.88,66.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.72pt}{1.09pt}{.}};
\node[rotate=-69.06,anchor=base] at (113.64,74.10) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{9.74pt}{5.03pt}{m}};
\node[rotate=-75.98,anchor=base] at (115.72,80.71) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.99pt}{5.03pt}{e}};
\node[rotate=-80.41,anchor=base] at (116.63,85.05) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.44pt}{5.03pt}{r}};
\node[rotate=-84.11,anchor=base] at (117.13,88.72) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.43pt}{7.08pt}{i}};
\node[rotate=-88.58,anchor=base] at (117.42,93.19) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.08pt}{8.00pt}{d}};
\node[rotate=-92.72,anchor=base] at (117.37,97.33) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.72pt}{1.09pt}{.}};
\node[rotate=-4.03,anchor=base] at (56.50,144.88) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{8.80pt}{4.96pt}{m}};
\node[rotate=4.25,anchor=base] at (63.77,144.87) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.51pt}{4.96pt}{e}};
\node[rotate=9.54,anchor=base] at (68.39,144.31) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.01pt}{4.96pt}{r}};
\node[rotate=13.97,anchor=base] at (72.20,143.52) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.10pt}{6.98pt}{i}};
\node[rotate=19.31,anchor=base] at (76.70,142.17) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.50pt}{7.89pt}{d}};
\node[rotate=24.66,anchor=base] at (81.06,140.41) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.10pt}{6.98pt}{i}};
\node[rotate=29.99,anchor=base] at (85.22,138.26) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.46pt}{4.96pt}{a}};
\node[rotate=37.0,anchor=base] at (90.37,134.86) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.82pt}{4.96pt}{n}};
\node[rotate=44.26,anchor=base] at (95.21,130.70) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.86pt}{4.96pt}{u}};
\node[rotate=50.37,anchor=base] at (98.85,126.75) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.97pt}{4.96pt}{s}};
\end{tikzpicture}}

First let the altitude of the star on the meridian circle be found, by adding the declination \Gr{δ} of the star to the [meridian] altitude of the beginning of Aries, or subtracting it, as the case requires. This rule of the author is the same as the rule set out in ch. XV for computing the meridian altitude of the sun: \LDisp{(\Gr{α})}{$\displaystyle \text{merid. alt.} = \text{complement of the latitude} \pm \text{declin.};$}\noindent{}for, as appears at once from the figure, the meridian altitude of the beginning of Aries (and of any other point of the equinoctial circle) is always the complement of the latitude \Gr{φ} of the given city, that is, the complement of the altitude of the pole of the equator above the horizon of the city\PrNote{1}{196}{See ch. VII (p. 20, ll. 1–2), XIV (p. 29, last line), XV (p. 30, l. 15).}.

This done, al-Battānī repeats the rule of chapter XVI: \LDisp{(\Gr{β})}{$\displaystyle \operatorname{vers} t = \operatorname{vers} P - \frac{\sin h\,\operatorname{vers} P}{\sin(\text{merid. alt.})}.$}\noindent{}By adding the arc \emph{t} to the semidiurnal arc of the star, or subtracting it, according as the star is west or east of the meridian circle, the arc of the revolution of the sphere since the rising of the star will be found. Let this arc be increased (or, if the star rises from the horizon before sunset, diminished) by the difference between the oblique ascension of the star and the oblique descension (or the ascension of the nadir) of the sun; there will result the arc of the celestial sphere revolved since sunset, whose degrees are very easily turned into seasonal or equal hours.

If the computation is made by the moon, whose parallax is perceptible, not its true but its apparent coordinates must be used.

\setcounter{footnote}{0}\ComHead{On chapter 22}{A22}{}{On chapter 22}

\ComPar{A22a}{a}{\Go{la-n35}{p. 35}.}{}

To find the \emph{altitude h} of a star from the hours of the night that have elapsed.

The problem is the converse of the preceding one, whose formula is to be inverted thus: \LDisp{(\Gr{α})}{$\displaystyle \sin h = \frac{\sin(\text{merid. alt.})\,(\operatorname{vers} P - \operatorname{vers} t)}{\operatorname{vers} P}.$}

\setcounter{footnote}{0}\ComHead{On chapter 24}{A24}{}{On chapter 24}

\ComPar{A24a}{a}{\Go{la-n35}{pp. 35–36}.}{}

To compute the \emph{declination} \Gr{δ} of a star and \emph{the degree of the ecliptic that passes through the meridian circle at the same time as it}, when the degree of the ecliptic that rises at the same time as the star and the rising or setting amplitude of the star are known.

The first rule is \LDisp{(\Gr{α})}{$\displaystyle \sin\delta = \frac{\sin(\text{alt. of the beginning of Aries}) \times \sin(\text{ampl.})}{R}.$}\noindent{}But the [meridian] altitude of the beginning of Aries, as the author has said in several places (see note 1 of p. 196), is the complement of the geographical latitude of the given city; so the formula can be written $\sin\delta = \cos\varphi\,\sin(\text{ampl.})/R$, which follows at once from the other formula of chapter VII, $\sin(\text{ampl.}) = R\sin\delta/\cos\varphi$. Once the declination is known, let the semidiurnal arc P of the star be computed by the rules of chapter XIX: \LDisp{}{$\displaystyle P = 90^\circ \pm \text{asc. diff.}, \qquad \sin(\text{asc. diff.}) = R\,\frac{\sin\varphi\,\sin\delta}{\cos\varphi\,\cos\delta}.$}

\Nal{197}\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (112.00,120.00);
\draw[line width=1.20pt] (57.31,66.46) circle[radius=48.73];  % the meridian
\draw[line width=1.07pt] (8.58,66.63) -- (106.05,66.66);  % the horizon
\draw[line width=1.05pt] (31.05,25.41) -- (84.14,107.15);  % the equator EE'
\draw[line width=0.99pt] (58.29,66.65) -- (98.49,40.39);  % the axis from the centre to the pole P
\draw[line width=1.04pt] (15.73,41.06) arc[start angle=-75.23,end angle=-43.44,radius=177.89];
\draw[line width=0.98pt] (98.56,40.51) arc[start angle=6.79,end angle=57.88,radius=61.73];
\node at (39.47,15.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.03pt}{E}};
\node at (104.54,35.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{7.02pt}{P}};
\node at (44.10,58.68) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{9.45pt}{8.80pt}{♈}};
\node at (95.04,62.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.97pt}{7.16pt}{S}};
\node at (54.50,72.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.60pt}{7.61pt}{O}};
\node at (67.77,72.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.90pt}{7.60pt}{K}};
\node at (81.67,81.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.15pt}{6.77pt}{I}};
\node at (62.63,85.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.13pt}{A}};
\node at (103.79,91.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.39pt}{7.44pt}{R}};
\node at (88.27,111.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.55pt}{9.77pt}{E′}};
\end{tikzpicture}}

This done, al-Battānī teaches how to find the right ascension of the degree that culminates with the star, which is \LDisp{}{$\displaystyle \text{obl. asc. of the degree rising with the star} + \text{semidiurnal arc of the star},$} \LDisp{}{$\displaystyle \text{or obl. asc. of the degree setting with the star} - \text{semidiurnal arc of the star};$}\noindent{}where the right ascension of the degree culminating with the star (which is also the right ascension of the star) is understood to be taken from the \textbf{beginning of Capricorn}, as will be clear from the figure drawn here to one who examines the matter more closely. For EE′ is the equator, S the place from which the star rises, {♈} the vernal equinox at that time, {♈}R the ecliptic, K the degree of the ecliptic rising at the same time as the star, I the degree culminating with the star; so {♈}A will be the right ascension, counted from the beginning of Aries, of the degree I culminating with the star, or the right ascension of the star itself; EA the semidiurnal arc of the star on the equator; {♈}O the oblique ascension of the degree K that rises with the star, or the oblique ascension of the star S itself. Plainly {♈}A = {♈}O + OA; and since \LDisp{}{$\displaystyle OA = EA - 90^\circ,$}\noindent{}we shall have {♈}A = {♈}O + EA − 90°, that is, 90° + {♈}A = {♈}O + EA. The tables of right ascensions will then give the degree of the ecliptic that corresponds to the right ascension so found.

\setcounter{footnote}{0}\ComHead{On chapter 25}{A25}{}{On chapter 25}

\ComPar{A25a}{a}{\Go{la-n36}{pp. 36–37}.}{}

To compute the \emph{longitude of a star}, given the declination of the star and the degree of the ecliptic that passes through the meridian circle at the same time as the star.

It is the converse of the problem of chapter XVIII, whose rules it would have been enough to invert. The author, on the other hand, seeks a new solution, and a most unhappy one, as will appear below. Let \Gr{δ} be the declination of the given star, \Gr{δ}′ the declination of the degree culminating with it, \Gr{ε} the obliquity of the ecliptic; the rules are these:

\textbf{I.} When \Gr{δ} and \Gr{δ}′ are on the same side: \LDisp{}{$\displaystyle \delta - \delta'\ (\text{or } \delta' - \delta) = \text{adjusted distance}.$} \LDisp{}{$\displaystyle 2R - \cos\varepsilon = \text{longest chord}.$} \LDisp{}{$\displaystyle 2R - \cos\delta' = \text{exceeding chord}.$} \LDisp{}{$\displaystyle R\,\frac{\sin\varepsilon}{\cos\delta'} = \text{sine of the adjusted inclination}.$} \LDisp{}{$\displaystyle \frac{\sin(\text{adj. incl.}) \times \sin(\text{adj. dist.})}{\cos(\text{adj. dist.})} \times \frac{\text{exceed. chord}}{\text{longest chord}} \times$} \LDisp{}{$\displaystyle \times \frac{\cos\varepsilon}{\cos(\text{adj. incl.})} \times \frac{\sin(\text{solst. dist. of the culm. degree})}{R} =$} \LDisp{}{$\displaystyle = \text{sine of the variation of the star}.$}

It should be noted that the solstitial distance of the degree culminating with the star is counted in right ascensions.

If the degree culminating with the star belongs to the descending signs of the zodiac (from the beginning of Cancer to the end of Sagittarius), the arc of the variation of the star will be subtracted from the right ascension of the degree culminating with the star, or added to it, according as \Gr{δ} is northern or southern. If the culminating degree is in the ascending signs (from the beginning of Capricorn to the end of Gemini), addition will be used when \Gr{δ} is northern, subtraction when it is southern. Let the sum or the difference found be sought in the right ascensions; the degree of the ecliptic corresponding to it will be the longitude of the star.

\Nal{198}\textbf{II.} When \Gr{δ} and \Gr{δ}′ are on opposite sides: \LDisp{}{$\displaystyle \delta + \delta' = \text{adjusted distance}.$} \LDisp{}{$\displaystyle 2R - \cos\varepsilon = \text{longest chord}.$} \LDisp{}{$\displaystyle 2R - \cos\delta' = \text{exceeding chord}.$} \LDisp{}{$\displaystyle \frac{\sin\varepsilon\,\sin\delta}{\cos(\text{adj. dist.})} \times \frac{\cos\delta'}{R} = \text{sine of the adjusted inclination}.$} \LDisp{}{$\displaystyle \sin(\text{adj. incl.}) \times \frac{\sin\delta}{\cos\delta} \times \frac{\text{exceed. chord}}{\text{longest chord}} = \text{dividend}.$} \LDisp{}{$\displaystyle \cos(\text{adj. incl.}) \times \frac{\text{dividend}}{\cos\varepsilon} \times \frac{\sin(\text{solst. dist. of the culm. degree})}{R} =$} \LDisp{}{$\displaystyle = \text{sine of the variation of the star},$}\noindent{}or, putting in the value of the \emph{dividend}, \LDisp{}{$\displaystyle \frac{\cos(\text{adj. incl.}) \times \sin(\text{adj. incl.})}{\cos\varepsilon} \times \frac{\sin\delta}{\cos\delta} \times \frac{\text{exceed. chord}}{\text{longest chord}} \times$} \LDisp{}{$\displaystyle \times \frac{\sin(\text{solst. dist. of the culm. degree})}{R} =$} \LDisp{}{$\displaystyle = \text{sine of the variation of the star}.$}\noindent{}You use the variation of the star as was said above.

So far the Escorial codex, with which Plato's translation agrees, except for a few words that are plainly missing in Plato through the carelessness of the copyists. But the rules are wholly false; indeed, they can be called true monsters. Delambre, pp. 22–31, gave eight pages to drawing some sense or other out of the author's rule; but such great labor proved entirely useless. Nor does Regiomontanus seem to have been more successful before him; for, as Delambre relates of him elsewhere (p. 353), in a letter to Bianchini he «parle assez brièvement de la méthode d’Albategni (chap. XXV), et c’est pour la trouver défectueuse. Il ajoute pourtant qu’elle ne serait admissible que pour le colure des solstices où la déclinaison et la latitude sont dans un même plan. Alors en effet $\frac{2 - \cos \text{AR}}{2 - \cos L'} = \frac{2}{2} = 1$; cependant, à la manière dont il s’exprime, on serait tenté de croire que son manuscrit d’Albategni ne ressemblait guère aux éditions qu’on en a données»\PrNote{1}{198}{I have not been able to read this letter; but I think it hardly credible that Regiomontanus had before his eyes a text other than the one printed afterwards. The Nuremberg edition seems to have been made from the manuscript to which Regiomontanus himself had added notes here and there in his own hand; and in this chapter it does not differ from the Arabic text except by small gaps, which are manifest mistakes of the copyists. The differences that Delambre noted are probably different interpretations of Regiomontanus, arising from the almost incredible obscurity and ambiguity of Plato's words, or conjectures of Regiomontanus.}\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIII) correct this passage and the note: the letter is not Regiomontanus' to Bianchini, as Delambre says, but Bianchini's to Regiomontanus, edited by M. Curtze, \emph{Urkunden zur Geschichte der Mathematik im Mittelalter und der Renaissance}, Leipzig 1902, vol. I, pp. 240–41; the Addenda are translated with Part I's front matter.} («speaks rather briefly of Albategni's method (ch. XXV), and that in order to find it defective. He adds, however, that it would be admissible only for the colure of the solstices, where the declination and the latitude are in one plane. Then indeed (2 − cos AR)/(2 − cos L′) = 2/2 = 1; yet from the way he expresses himself, one would be tempted to think that his manuscript of Albategni hardly resembled the editions that have been made of it»).

[Those formulas are not only ridiculously difficult, but manifestly false. Delambre has already shown this in some measure; it will appear more clearly from the following considerations. 1°. The formulas in the two cases set out are different, whereas they ought to have been the same, with \Gr{δ} + \Gr{δ}′ put in the second for \Gr{δ} − \Gr{δ}′ (or \Gr{δ}′ − \Gr{δ}). Not to have understood this shows in the author of the formulas an unskilfulness that can in no way be imputed to al-Battānī, considering what he himself does on similar occasions. — 2°. The formulas appear absurd from the very fact that they cannot fit all the values of the quantities indicated in them. In the second rule the sine and the cosine of the \emph{adjusted inclination} occur; but the sine of this inclination is defined by the formula $\frac{\sin\varepsilon\,\sin\delta}{\cos(\text{adj. dist.})} \times \frac{\cos\delta'}{R}$, which can lead to an absurdity whenever the adjusted distance (that is, \Gr{δ} + \Gr{δ}′) becomes equal to 90°; and no one will deny that this can happen. Then cos (\Gr{δ} + \Gr{δ}′) = nothing, and the sine of the adjusted inclination will be sought in vain in the tables, being infinitely great. \Nal{199}Inept, moreover, are the names \emph{longest chord} and \emph{exceeding chord}, given to two quantities that always exceed \emph{R}, and to which no possible geometrical representation in the sphere answers; so that it must be strongly doubted that they could ever be used in solving such problems. The factor determined by their ratio to each other is called «assez étrange», «rather strange», by Delambre, p. 27, and it does indeed look unusual.

It is also very strange that al-Battānī in this chapter did not invert the formulas already found in order to solve the converse problem of chapter XVIII, as he had done elsewhere, and did not see that to draw the latitude and the longitude from the right ascension and the declination is the same as to find the altitude and the azimuth from the declination and the hour angle, since in this last problem it is enough to put the distance between the zenith and the pole = \Gr{ε}, that is, the latitude = 90° − \Gr{ε}.

Lastly, the division of the computation into many small parts designated by special names seems foreign to al-Battānī's usage; he does this very rarely in the other chapters, and only when moved by evident reasons of convenience, as in ch. XXXIX, pp. 78–79\footnote{The words «as in ch. XXXIX, pp. 78–79» are added from Nallino's Addenda et emendanda (Part I, p. LXXIII).}.

When all this is weighed, I think that what teaches the computation of the \emph{variation of the star}, or of the longitude, does not come from al-Battānī and is a most foolish interpolation. It is an easy conjecture that in the copy from which the Escorial codex and Plato's codex were afterwards derived, a leaf containing al-Battānī's true rules had perished, and that its owner, endowed more with good will than with astronomical knowledge, tried to fill the gap according to his own (alas, how small!) powers. — Schiaparelli.]

\ComPar{A25b}{b}{\Go{la-n37}{p. 37, ll. 21–25}.}{}

To compute the \emph{latitude} \Gr{β} of a star when its declination and longitude are known.

The solution of the problem depends on knowing an arc, which the author defines thus: \LDisp{(\Gr{α})}{$\displaystyle \sin(\text{arc}) = \frac{\sin\delta\,\cos\beta'}{\cos\varepsilon},$}\noindent{}where \Gr{β}′ is what al-Battānī calls «the declination of the degree in which you found the star», that is, without doubt, the \emph{second} declination of the degree of the star's longitude, which is the latitude of the degree of the equator that has the same longitude as the star. Then \LDisp{(\Gr{β})}{$\displaystyle \beta = \beta' - \text{arc}, \qquad\text{or}\qquad \beta = \text{arc} - \beta',$}\noindent{}according as \Gr{β}′ is greater or smaller than the arc.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (132.00,134.00);
\draw[line width=1.16pt] (66.62,67.75) ellipse[x radius=53.42,y radius=52.21];  % the meridian
\draw[line width=1.10pt] (13.21,66.69) -- (120.04,68.24);  % the equator
\draw[line width=0.94pt] (16.79,86.57) -- (115.95,47.71);  % the ecliptic
\draw[line width=1.14pt] (68.24,15.56) arc[start angle=-24.62,end angle=27.08,radius=119.74];
\draw[line width=1.10pt] (46.09,19.54) arc[start angle=-81.07,end angle=36.44,radius=61.26];
\draw[line width=1.19pt,line cap=round] (67.61,20.29)--(67.62,21.65) (67.56,23.87)--(67.58,25.23) (67.58,30.84)--(67.40,32.48) (67.43,34.17)--(67.38,36.50) (67.41,38.09)--(67.33,39.83) (67.35,42.19)--(67.33,44.03) (67.09,46.49)--(67.12,48.34) (67.07,50.46)--(67.00,51.96);
\draw[line width=1.19pt,line cap=round] (66.89,54.15)--(66.93,56.11) (66.84,58.11)--(66.73,60.34) (66.71,62.38)--(66.72,64.82) (66.54,72.00)--(66.48,73.48) (66.45,75.76)--(66.44,77.00) (66.35,79.65)--(66.29,81.03) (66.15,83.67)--(66.27,85.76) (66.13,88.27)--(66.04,91.08);
\draw[line width=1.19pt,line cap=round] (66.00,93.30)--(65.97,96.10) (65.76,98.62)--(65.69,101.42) (65.63,103.76)--(65.65,105.84) (65.62,108.13)--(65.61,110.21) (65.62,112.43)--(65.47,113.83);
\draw[line width=1.19pt,line cap=round] (48.42,22.85)--(49.48,25.06) (50.20,26.90)--(51.25,29.61) (52.02,31.49)--(52.98,33.92) (53.81,35.95)--(54.73,38.11) (55.61,40.27)--(56.53,42.43) (57.29,44.59)--(58.21,46.75) (58.86,48.65)--(59.92,50.86) (60.79,53.11)--(61.62,54.95);
\draw[line width=1.19pt,line cap=round] (62.59,57.61)--(63.43,59.82) (64.34,62.11)--(65.14,63.85) (71.01,78.86)--(72.23,81.29) (72.91,83.29)--(73.75,85.50) (78.40,96.86)--(79.10,98.65) (80.12,100.93)--(80.92,102.80) (81.74,104.83)--(82.28,105.99) (82.96,107.95)--(83.67,109.67);
\draw[line width=1.19pt,line cap=round] (84.40,111.99)--(85.08,113.02);
\draw[line width=0.79pt,line cap=round,line join=round] (47.46,17.61) -- (47.57,17.48) -- (47.67,17.35) -- (47.78,17.22) -- (47.88,17.09) -- (47.99,16.97) -- (48.10,16.85) -- (48.22,16.74) -- (48.33,16.63) -- (48.45,16.52) -- (48.57,16.43) -- (48.69,16.33) -- (48.81,16.25) -- (48.94,16.17) -- (49.07,16.10) -- (49.20,16.04) -- (49.34,15.98) -- (49.48,15.93) -- (49.62,15.89) -- (49.76,15.84) -- (49.89,15.80) -- (50.03,15.75) -- (50.17,15.71) -- (50.31,15.66) -- (50.45,15.62) -- (50.59,15.58) -- (50.73,15.53) -- (50.87,15.49) -- (51.01,15.45) -- (51.15,15.41) -- (51.29,15.37) -- (51.43,15.33) -- (51.57,15.29) -- (51.71,15.25) -- (51.85,15.21) -- (51.99,15.17) -- (52.13,15.13) -- (52.27,15.09) -- (52.41,15.05) -- (52.56,15.01) -- (52.70,14.98) -- (52.84,14.94) -- (52.98,14.90) -- (53.12,14.87) -- (53.26,14.83) -- (53.40,14.78) -- (53.54,14.73) -- (53.67,14.67) -- (53.81,14.61) -- (53.94,14.53) -- (54.07,14.45) -- (54.20,14.37) -- (54.33,14.28) -- (54.46,14.18) -- (54.59,14.08) -- (54.72,13.98) -- (54.85,13.87) -- (54.97,13.76) -- (55.10,13.65) -- (55.23,13.54) -- (55.36,13.43) -- (55.52,13.48) -- (55.68,13.53) -- (55.84,13.58) -- (56.00,13.63) -- (56.16,13.68) -- (56.32,13.72) -- (56.48,13.77) -- (56.63,13.80) -- (56.79,13.83) -- (56.94,13.86) -- (57.09,13.88) -- (57.24,13.89) -- (57.39,13.90) -- (57.54,13.90) -- (57.69,13.89) -- (57.83,13.88) -- (57.98,13.86) -- (58.12,13.84) -- (58.27,13.81) -- (58.41,13.79) -- (58.56,13.77) -- (58.70,13.75) -- (58.84,13.73) -- (58.99,13.71) -- (59.13,13.69) -- (59.28,13.67) -- (59.42,13.65) -- (59.57,13.63) -- (59.71,13.61) -- (59.86,13.59) -- (60.00,13.57) -- (60.15,13.56) -- (60.29,13.54) -- (60.44,13.52) -- (60.58,13.50) -- (60.73,13.49) -- (60.87,13.47) -- (61.02,13.46) -- (61.16,13.44) -- (61.31,13.43) -- (61.45,13.42) -- (61.60,13.40) -- (61.74,13.39) -- (61.89,13.38) -- (62.04,13.37) -- (62.18,13.38) -- (62.33,13.39) -- (62.48,13.41) -- (62.63,13.44) -- (62.78,13.48) -- (62.92,13.52) -- (63.07,13.57) -- (63.22,13.63) -- (63.37,13.69) -- (63.52,13.75) -- (63.67,13.82) -- (63.82,13.89) -- (63.96,13.97) -- (64.11,14.04) -- (64.26,14.12);  % the brace eps_top
\draw[line width=0.79pt,line cap=round,line join=round] (14.81,85.46) -- (14.66,85.36) -- (14.50,85.27) -- (14.35,85.17) -- (14.20,85.08) -- (14.05,84.98) -- (13.91,84.88) -- (13.78,84.77) -- (13.65,84.67) -- (13.52,84.56) -- (13.41,84.45) -- (13.30,84.34) -- (13.20,84.22) -- (13.11,84.10) -- (13.03,83.97) -- (12.96,83.85) -- (12.90,83.72) -- (12.85,83.59) -- (12.81,83.45) -- (12.77,83.31) -- (12.73,83.18) -- (12.70,83.04) -- (12.66,82.91) -- (12.62,82.77) -- (12.58,82.63) -- (12.54,82.50) -- (12.51,82.36) -- (12.47,82.22) -- (12.43,82.09) -- (12.40,81.95) -- (12.36,81.81) -- (12.33,81.68) -- (12.29,81.54) -- (12.26,81.40) -- (12.22,81.26) -- (12.19,81.13) -- (12.16,80.99) -- (12.12,80.85) -- (12.09,80.71) -- (12.06,80.58) -- (12.02,80.44) -- (11.99,80.30) -- (11.96,80.16) -- (11.93,80.02) -- (11.89,79.89) -- (11.84,79.75) -- (11.78,79.62) -- (11.71,79.49) -- (11.63,79.36) -- (11.55,79.24) -- (11.45,79.11) -- (11.35,78.99) -- (11.24,78.86) -- (11.12,78.74) -- (10.99,78.62) -- (10.87,78.50) -- (10.73,78.38) -- (10.60,78.26) -- (10.46,78.14) -- (10.32,78.02) -- (10.17,77.90) -- (10.26,77.73) -- (10.35,77.57) -- (10.44,77.41) -- (10.53,77.25) -- (10.61,77.09) -- (10.69,76.93) -- (10.76,76.77) -- (10.83,76.62) -- (10.89,76.46) -- (10.95,76.31) -- (10.99,76.16) -- (11.03,76.01) -- (11.06,75.86) -- (11.08,75.72) -- (11.09,75.57) -- (11.09,75.43) -- (11.08,75.29) -- (11.06,75.15) -- (11.04,75.01) -- (11.02,74.87) -- (11.01,74.73) -- (10.99,74.59) -- (10.97,74.45) -- (10.95,74.31) -- (10.94,74.17) -- (10.92,74.03) -- (10.91,73.89) -- (10.89,73.74) -- (10.88,73.60) -- (10.86,73.46) -- (10.85,73.32) -- (10.83,73.18) -- (10.82,73.04) -- (10.81,72.90) -- (10.79,72.76) -- (10.78,72.62) -- (10.77,72.48) -- (10.76,72.34) -- (10.75,72.19) -- (10.74,72.05) -- (10.72,71.91) -- (10.71,71.77) -- (10.71,71.63) -- (10.70,71.49) -- (10.72,71.35) -- (10.74,71.20) -- (10.77,71.06) -- (10.81,70.92) -- (10.86,70.77) -- (10.92,70.63) -- (10.99,70.48) -- (11.07,70.34) -- (11.15,70.19) -- (11.25,70.05) -- (11.34,69.91) -- (11.45,69.76) -- (11.55,69.62) -- (11.66,69.48) -- (11.78,69.33) -- (11.89,69.19);  % the brace eps_left
\draw[line width=0.79pt,line cap=round,line join=round] (121.56,51.69) -- (121.61,51.78) -- (121.66,51.86) -- (121.71,51.95) -- (121.76,52.03) -- (121.81,52.12) -- (121.86,52.20) -- (121.91,52.29) -- (121.95,52.37) -- (122.00,52.46) -- (122.05,52.55) -- (122.09,52.63) -- (122.13,52.72) -- (122.17,52.81) -- (122.22,52.90) -- (122.26,52.98) -- (122.29,53.07) -- (122.33,53.16) -- (122.37,53.25) -- (122.40,53.34) -- (122.43,53.43) -- (122.46,53.52) -- (122.49,53.61) -- (122.52,53.71) -- (122.54,53.80) -- (122.57,53.89) -- (122.59,53.98) -- (122.61,54.08) -- (122.64,54.17) -- (122.66,54.26) -- (122.68,54.36) -- (122.70,54.45) -- (122.73,54.54) -- (122.75,54.63) -- (122.77,54.73) -- (122.79,54.82) -- (122.81,54.91) -- (122.84,55.01) -- (122.86,55.10) -- (122.89,55.19) -- (122.92,55.28) -- (122.95,55.37) -- (122.98,55.47) -- (123.01,55.56) -- (123.04,55.65) -- (123.08,55.74) -- (123.11,55.83) -- (123.15,55.92) -- (123.18,56.01) -- (123.22,56.10) -- (123.26,56.19) -- (123.30,56.28) -- (123.34,56.37) -- (123.38,56.46) -- (123.42,56.55) -- (123.46,56.64) -- (123.50,56.73) -- (123.55,56.82) -- (123.59,56.91) -- (123.63,57.00) -- (123.67,57.09) -- (123.67,57.19) -- (123.66,57.29) -- (123.65,57.39) -- (123.64,57.48) -- (123.64,57.58) -- (123.63,57.68) -- (123.63,57.78) -- (123.62,57.88) -- (123.62,57.98) -- (123.61,58.08) -- (123.61,58.17) -- (123.61,58.27) -- (123.60,58.37) -- (123.60,58.47) -- (123.60,58.56) -- (123.60,58.66) -- (123.61,58.76) -- (123.61,58.85) -- (123.61,58.95) -- (123.62,59.04) -- (123.63,59.14) -- (123.64,59.24) -- (123.65,59.33) -- (123.66,59.43) -- (123.67,59.52) -- (123.68,59.62) -- (123.70,59.71) -- (123.71,59.81) -- (123.72,59.90) -- (123.74,59.99) -- (123.75,60.09) -- (123.76,60.18) -- (123.77,60.28) -- (123.79,60.37) -- (123.80,60.47) -- (123.81,60.56) -- (123.82,60.66) -- (123.83,60.75) -- (123.83,60.85) -- (123.84,60.95) -- (123.84,61.04) -- (123.84,61.14) -- (123.84,61.23) -- (123.84,61.33) -- (123.83,61.43) -- (123.83,61.52) -- (123.82,61.62) -- (123.81,61.72) -- (123.81,61.81) -- (123.80,61.91) -- (123.78,62.01) -- (123.77,62.11) -- (123.76,62.20) -- (123.75,62.30) -- (123.73,62.40) -- (123.72,62.49) -- (123.70,62.59) -- (123.69,62.69) -- (123.67,62.78) -- (123.65,62.88);  % the brace eps_right
\draw[line width=0.79pt,line cap=round,line join=round] (80.46,34.41) -- (80.60,34.49) -- (80.74,34.57) -- (80.88,34.65) -- (81.01,34.73) -- (81.15,34.81) -- (81.28,34.89) -- (81.41,34.98) -- (81.54,35.07) -- (81.67,35.16) -- (81.79,35.25) -- (81.92,35.35) -- (82.04,35.44) -- (82.15,35.55) -- (82.27,35.65) -- (82.38,35.76) -- (82.48,35.87) -- (82.59,35.98) -- (82.70,36.09) -- (82.80,36.20) -- (82.91,36.31) -- (83.02,36.43) -- (83.12,36.54) -- (83.23,36.65) -- (83.33,36.76) -- (83.44,36.88) -- (83.54,36.99) -- (83.64,37.10) -- (83.75,37.22) -- (83.85,37.33) -- (83.96,37.45) -- (84.06,37.56) -- (84.16,37.68) -- (84.26,37.79) -- (84.37,37.91) -- (84.47,38.02) -- (84.57,38.14) -- (84.67,38.26) -- (84.77,38.37) -- (84.87,38.49) -- (84.97,38.61) -- (85.07,38.72) -- (85.17,38.84) -- (85.27,38.96) -- (85.37,39.08) -- (85.47,39.19) -- (85.57,39.31) -- (85.68,39.42) -- (85.79,39.53) -- (85.90,39.64) -- (86.01,39.75) -- (86.13,39.86) -- (86.24,39.96) -- (86.36,40.06) -- (86.48,40.16) -- (86.61,40.26) -- (86.73,40.36) -- (86.86,40.46) -- (86.98,40.56) -- (87.11,40.65) -- (87.24,40.75) -- (87.30,40.90) -- (87.36,41.05) -- (87.43,41.19) -- (87.49,41.34) -- (87.56,41.48) -- (87.62,41.63) -- (87.69,41.77) -- (87.76,41.91) -- (87.83,42.05) -- (87.90,42.19) -- (87.98,42.33) -- (88.06,42.46) -- (88.14,42.59) -- (88.22,42.72) -- (88.31,42.85) -- (88.40,42.97) -- (88.49,43.10) -- (88.58,43.23) -- (88.66,43.35) -- (88.75,43.48) -- (88.84,43.60) -- (88.93,43.73) -- (89.02,43.86) -- (89.10,43.99) -- (89.19,44.11) -- (89.28,44.24) -- (89.37,44.37) -- (89.45,44.50) -- (89.54,44.62) -- (89.62,44.75) -- (89.71,44.88) -- (89.79,45.01) -- (89.88,45.14) -- (89.96,45.27) -- (90.05,45.40) -- (90.13,45.53) -- (90.21,45.66) -- (90.30,45.79) -- (90.38,45.92) -- (90.46,46.05) -- (90.54,46.18) -- (90.63,46.31) -- (90.71,46.44) -- (90.79,46.57) -- (90.87,46.70) -- (90.95,46.83) -- (91.02,46.97) -- (91.09,47.11) -- (91.15,47.25) -- (91.22,47.39) -- (91.27,47.54) -- (91.33,47.68) -- (91.38,47.83) -- (91.43,47.98) -- (91.48,48.13) -- (91.53,48.28) -- (91.57,48.43) -- (91.61,48.58) -- (91.66,48.74) -- (91.70,48.89);  % the brace beta
\draw[line width=0.79pt,line cap=round,line join=round] (94.69,57.30) -- (94.75,57.35) -- (94.82,57.41) -- (94.88,57.47) -- (94.94,57.52) -- (95.01,57.58) -- (95.07,57.64) -- (95.13,57.70) -- (95.19,57.76) -- (95.25,57.82) -- (95.30,57.88) -- (95.36,57.94) -- (95.41,58.00) -- (95.47,58.06) -- (95.52,58.12) -- (95.57,58.18) -- (95.62,58.25) -- (95.66,58.31) -- (95.71,58.37) -- (95.75,58.44) -- (95.79,58.51) -- (95.83,58.57) -- (95.87,58.64) -- (95.90,58.71) -- (95.93,58.78) -- (95.96,58.85) -- (95.99,58.92) -- (96.02,58.99) -- (96.04,59.07) -- (96.07,59.14) -- (96.09,59.21) -- (96.12,59.28) -- (96.14,59.35) -- (96.17,59.43) -- (96.19,59.50) -- (96.22,59.57) -- (96.25,59.64) -- (96.28,59.71) -- (96.31,59.78) -- (96.35,59.85) -- (96.39,59.92) -- (96.42,59.99) -- (96.47,60.05) -- (96.51,60.12) -- (96.55,60.18) -- (96.60,60.25) -- (96.65,60.31) -- (96.70,60.38) -- (96.75,60.44) -- (96.80,60.51) -- (96.85,60.57) -- (96.91,60.63) -- (96.96,60.70) -- (97.02,60.76) -- (97.08,60.82) -- (97.14,60.88) -- (97.19,60.95) -- (97.25,61.01) -- (97.31,61.07) -- (97.37,61.13) -- (97.43,61.19) -- (97.42,61.28) -- (97.40,61.36) -- (97.39,61.45) -- (97.38,61.53) -- (97.36,61.62) -- (97.35,61.70) -- (97.34,61.79) -- (97.33,61.87) -- (97.32,61.95) -- (97.31,62.04) -- (97.30,62.12) -- (97.29,62.20) -- (97.29,62.28) -- (97.28,62.36) -- (97.28,62.44) -- (97.28,62.52) -- (97.28,62.60) -- (97.28,62.68) -- (97.29,62.76) -- (97.29,62.84) -- (97.30,62.92) -- (97.31,62.99) -- (97.32,63.07) -- (97.34,63.14) -- (97.35,63.22) -- (97.37,63.29) -- (97.39,63.37) -- (97.41,63.44) -- (97.43,63.51) -- (97.45,63.59) -- (97.47,63.66) -- (97.49,63.73) -- (97.51,63.81) -- (97.53,63.88) -- (97.55,63.96) -- (97.56,64.03) -- (97.58,64.11) -- (97.59,64.18) -- (97.59,64.26) -- (97.60,64.34) -- (97.60,64.42) -- (97.61,64.49) -- (97.61,64.57) -- (97.60,64.65) -- (97.60,64.73) -- (97.59,64.81) -- (97.59,64.89) -- (97.58,64.97) -- (97.57,65.05) -- (97.55,65.13) -- (97.54,65.22) -- (97.53,65.30) -- (97.51,65.38) -- (97.49,65.46) -- (97.47,65.54) -- (97.46,65.63) -- (97.44,65.71) -- (97.42,65.79) -- (97.40,65.87) -- (97.38,65.96);  % the brace beta'
\draw[line width=0.79pt,line cap=round,line join=round] (95.28,78.73) -- (94.97,78.99) -- (94.66,79.25) -- (94.37,79.50) -- (94.11,79.75) -- (93.88,80.00) -- (93.68,80.25) -- (93.53,80.50) -- (93.43,80.74) -- (93.37,80.99) -- (93.36,81.23) -- (93.36,81.48) -- (93.35,81.73) -- (93.34,81.97) -- (93.33,82.22) -- (93.32,82.46) -- (93.31,82.71) -- (93.30,82.96) -- (93.29,83.20) -- (93.27,83.45) -- (93.26,83.69) -- (93.24,83.94) -- (93.22,84.19) -- (93.21,84.43) -- (93.19,84.68) -- (93.17,84.92) -- (93.14,85.17) -- (93.12,85.41) -- (93.10,85.66) -- (93.07,85.90) -- (93.05,86.15) -- (93.02,86.39) -- (92.99,86.64) -- (92.96,86.88) -- (92.93,87.13) -- (92.90,87.37) -- (92.87,87.61) -- (92.84,87.86) -- (92.80,88.10) -- (92.77,88.35) -- (92.73,88.59) -- (92.69,88.83) -- (92.65,89.08) -- (92.62,89.32) -- (92.57,89.56) -- (92.53,89.80) -- (92.49,90.05) -- (92.45,90.29) -- (92.40,90.53) -- (92.36,90.77) -- (92.31,91.01) -- (92.26,91.26) -- (92.16,91.49) -- (92.01,91.71) -- (91.81,91.92) -- (91.57,92.11) -- (91.29,92.30) -- (90.97,92.48) -- (90.63,92.65) -- (90.28,92.81) -- (89.91,92.97) -- (90.16,93.27) -- (90.41,93.58) -- (90.63,93.89) -- (90.83,94.19) -- (91.00,94.48) -- (91.12,94.77) -- (91.20,95.05) -- (91.23,95.31) -- (91.21,95.56) -- (91.15,95.80) -- (91.08,96.04) -- (91.01,96.27) -- (90.94,96.51) -- (90.87,96.74) -- (90.80,96.98) -- (90.72,97.21) -- (90.65,97.45) -- (90.57,97.68) -- (90.49,97.92) -- (90.42,98.15) -- (90.34,98.38) -- (90.26,98.62) -- (90.18,98.85) -- (90.10,99.08) -- (90.01,99.31) -- (89.93,99.54) -- (89.84,99.78) -- (89.76,100.01) -- (89.67,100.24) -- (89.58,100.47) -- (89.49,100.70) -- (89.40,100.93) -- (89.31,101.15) -- (89.22,101.38) -- (89.13,101.61) -- (89.03,101.84) -- (88.94,102.07) -- (88.84,102.29) -- (88.75,102.52) -- (88.65,102.74) -- (88.55,102.97) -- (88.45,103.20) -- (88.35,103.42) -- (88.25,103.64) -- (88.14,103.87) -- (88.04,104.09) -- (87.94,104.31) -- (87.83,104.54) -- (87.72,104.76) -- (87.62,104.98) -- (87.51,105.20) -- (87.45,105.45) -- (87.43,105.71) -- (87.45,106.00) -- (87.51,106.31) -- (87.60,106.64) -- (87.72,106.98) -- (87.86,107.34) -- (88.02,107.71) -- (88.18,108.09);  % the brace 90-beta'
\draw[line width=0.79pt,line cap=round,line join=round] (120.21,79.76) -- (120.58,80.22) -- (120.92,80.69) -- (121.20,81.14) -- (121.40,81.58) -- (121.52,82.01) -- (121.53,82.40) -- (121.44,82.78) -- (121.34,83.14) -- (121.24,83.51) -- (121.13,83.88) -- (121.02,84.24) -- (120.91,84.61) -- (120.79,84.97) -- (120.68,85.34) -- (120.56,85.70) -- (120.43,86.06) -- (120.31,86.42) -- (120.18,86.79) -- (120.05,87.15) -- (119.92,87.50) -- (119.79,87.86) -- (119.65,88.22) -- (119.51,88.58) -- (119.37,88.93) -- (119.23,89.28) -- (119.08,89.64) -- (118.93,89.99) -- (118.78,90.34) -- (118.63,90.69) -- (118.47,91.04) -- (118.32,91.39) -- (118.16,91.74) -- (117.99,92.08) -- (117.83,92.43) -- (117.66,92.77) -- (117.49,93.11) -- (117.32,93.45) -- (117.15,93.80) -- (116.97,94.13) -- (116.79,94.47) -- (116.61,94.81) -- (116.43,95.14) -- (116.24,95.48) -- (116.06,95.81) -- (115.87,96.14) -- (115.67,96.47) -- (115.48,96.80) -- (115.28,97.13) -- (115.08,97.46) -- (114.88,97.78) -- (114.68,98.11) -- (114.48,98.43) -- (114.27,98.75) -- (114.07,99.08) -- (113.95,99.46) -- (113.91,99.90) -- (113.95,100.39) -- (114.04,100.92) -- (114.17,101.49) -- (114.32,102.08) -- (113.72,102.13) -- (113.13,102.19) -- (112.60,102.27) -- (112.12,102.39) -- (111.71,102.57) -- (111.39,102.80) -- (111.14,103.09) -- (110.90,103.39) -- (110.66,103.69) -- (110.42,103.98) -- (110.18,104.28) -- (109.93,104.57) -- (109.68,104.86) -- (109.43,105.15) -- (109.18,105.43) -- (108.92,105.72) -- (108.67,106.00) -- (108.41,106.29) -- (108.15,106.57) -- (107.89,106.84) -- (107.62,107.12) -- (107.36,107.39) -- (107.09,107.67) -- (106.82,107.94) -- (106.55,108.21) -- (106.28,108.48) -- (106.00,108.74) -- (105.73,109.01) -- (105.45,109.27) -- (105.17,109.53) -- (104.89,109.79) -- (104.60,110.04) -- (104.32,110.30) -- (104.03,110.55) -- (103.74,110.80) -- (103.45,111.05) -- (103.16,111.30) -- (102.87,111.54) -- (102.57,111.78) -- (102.27,112.02) -- (101.98,112.26) -- (101.68,112.50) -- (101.37,112.73) -- (101.07,112.97) -- (100.77,113.20) -- (100.46,113.43) -- (100.15,113.65) -- (99.84,113.88) -- (99.53,114.10) -- (99.22,114.32) -- (98.90,114.54) -- (98.59,114.75) -- (98.27,114.97) -- (97.95,115.17) -- (97.57,115.28) -- (97.13,115.31) -- (96.65,115.25) -- (96.12,115.13) -- (95.58,114.96) -- (95.02,114.76);  % the brace 90-eps
\node at (38.00,14.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.11pt}{4.92pt}{Q}};
\node at (53.35,7.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.18pt}{6.84pt}{ε}};
\node at (70.43,9.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.29pt}{7.02pt}{P}};
\node at (78.51,27.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.55pt}{7.48pt}{A}};
\node at (92.56,39.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.66pt}{8.49pt}{β}};
\node at (96.58,48.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{7.14pt}{H}};
\node at (120.61,43.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.61pt}{7.51pt}{E}};
\node at (101.06,60.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{8.58pt}{β′}};
\node at (126.60,56.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.92pt}{6.84pt}{ε}};
\node at (125.60,70.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.82pt}{7.51pt}{D}};
\node at (60.96,74.50) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.54pt}{9.03pt}{♈}};
\node at (72.92,73.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.44pt}{7.96pt}{B}};
\node at (91.87,73.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.86pt}{C}};
\node at (5.55,79.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.06pt}{6.73pt}{ε}};
\node at (66.39,126.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.96pt}{7.14pt}{P′}};
\node at (88.08,122.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.95pt}{6.89pt}{Q′}};
\node[rotate=0.58] at (37.29,61.14) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.57pt}{equator}};
\node[rotate=23.47] at (38.60,84.85) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.37pt}{ecliptic}};
\node[rotate=-101.54] at (84.77,90.13) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{24.02pt}{7.99pt}{90°−β′}};
\node[rotate=-120.38] at (119.33,105.37) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{23.20pt}{8.65pt}{90°−ε}};
\end{tikzpicture}}

The way by which the author arrived at his formulas is probably this. Let QPEDP′ be the meridian circle, {♈}E the ecliptic, {♈}D the equator, PAB the circle of declination passing through the star A, QACQ′ the circle of latitude of the same star A. So AB = \Gr{δ}, AH = \Gr{β}, HC = \Gr{β}′, and AC is the arc sought. From the triangle ABC, right-angled at B, one derives \LDisp{}{$\displaystyle \sin AC = R\,\frac{\sin AB}{\sin(\text{angle } C)} = R\,\frac{\sin\delta}{\sin(\text{angle } C)}.$}\noindent{}The triangle CDQ′, right-angled at D, gives \LDisp{}{$\displaystyle \sin(\text{angle } C) = R\,\frac{\sin DQ'}{\sin CQ'} = R\,\frac{\cos\varepsilon}{\cos\beta'},$}\noindent{}whence \LDisp{(\Gr{α})}{$\displaystyle \sin AC = \frac{R\sin\delta}{R\,\frac{\cos\varepsilon}{\cos\beta'}} = \frac{\sin\delta\,\cos\beta'}{\cos\varepsilon}.$}\noindent{}But neither here nor before, in chapter XVIII (see p. 193), does the author teach how the necessary quantity \Gr{β}′ is computed. It can be drawn from the tables: let the arc of the ecliptic 90° + {♈}H be imagined to be an arc of the equator, that is, the right ascension\PrNote{1}{200}{Those ninety degrees must be added to the arc {♈}H because the author counts the right ascensions from the colure of the winter solstice (the beginning of Capricorn), not from the beginning {♈} of Aries. See p. 164.} of the point C; \Nal{200}the tables will give the corresponding arc (90° + {♈}C) of the fictitious ecliptic. When the 90° are thrown away and the tables of the declination of the sun (f. 177v–178r) are entered with the arc {♈}C, the fictitious declination \Gr{β}′ will be found.

\setcounter{footnote}{0}\ComHead{On chapter 26}{A26}{}{On chapter 26}

\ComPar{A26a}{a}{\Go{la-n38}{p. 38}.}{}

To compute \emph{the distance between two stars}, on the great circle that passes through both.

The author puts a geometrical proof before his rules, which are set out on pp. 39–40, as he had already done in chapter XII; and to the proof he also adds an example in numbers, as he does later in chapter XXX, pp. 59–61. Already in note \emph{b} on chapter XII (p. 186) I remarked that it is a probable conjecture that al-Battānī was the first to establish these formulas, and for that reason thought it necessary to prove their truth geometrically.

Regiomontanus strongly disapproves of the author's construction; «verum esset», he says, «si arcus GE esset circuli magni, et ipse primo bene inventus. Sed dico tibi ille processus intricatus est, et modicae reputationis. Utitur enim lineis curvis tanquam rectis, quod tametsi Ptolemaeum fecisse constet, ipse tamen arcus breves loco linearum rectarum accepit, noster vero indifferenter quantoscumque» («it would be true if the arc GE were of a great circle, and had itself first been rightly found. But I tell you that this procedure is intricate and of little worth. For he uses curved lines as if they were straight; and though it is certain that Ptolemy did this, Ptolemy took short arcs in place of straight lines, while our author takes arcs of any size indifferently»). He then proves that the quadrilateral of the four chords AB, BG, GE, EA is symmetric, and can therefore be inscribed in a circle; lastly he proves that chord $GE = R\,\frac{\text{chord of the arc } AB}{\sin(\text{arc } FG)}$, where GE is an arc of a smaller circle.

Delambre, pp. 33–34, judges no less harshly that the author's solution is «décidément mauvaise, sans aucune ambiguité» («decidedly bad, without any ambiguity»); he solves the numerical example with logarithmic tables and finds cos AG = cos 64° 20′ 27″; «Albategni la trouve de 54° 19′, trop faible de 10° 1′ 27″» («Albategni finds it to be 54° 19′, too small by 10° 1′ 27″»); and he concludes: «Albategni, en terminant ce chapitre, dit qu’il sert, comme le précédent, pour les nativités..... Pour la gloire d’Albategni, il faut croire ces deux derniers chapitres interpolés par quelque astrologue ignorant et charlatan» («Albategni, in ending this chapter, says that it serves, like the preceding one, for nativities..... For Albategni's glory we must believe these two last chapters to have been interpolated by some ignorant astrologer and charlatan»).

But had Delambre considered the numbers of al-Battānī's computation attentively, he would have found that 54° 19′, which Plato has, is a slip of the pen or of the typesetter for 64° 19′; so, neglecting the seconds, which the author leaves out, the error is only one minute, and it plainly comes from the difference in interpolating the tables of sines. Likewise, if the rules of pp. 39–40 are written in the present trigonometric manner, one finds the fundamental rules by which we solve spherical triangles. It is impossible, then, that the geometrical constructions from which a true computation and sure rules are derived should be false.

From the numerical example it is very clear that by the name «line \emph{x}» the author denotes not the arc \emph{x} or the chord of the arc \emph{x}, but the straight line that lies under the arc \emph{x}, that is, the sine of that arc. The same expression occurs several times in chapter XXVIII. Nor should it be forgotten that the figure of p. 38, which Plato's translation shows with curved lines, is drawn with straight lines in the Escorial codex, as I have had it printed. \Nal{201}Hence it becomes certain that al-Battānī had in mind the orthographic projection of the sphere, which he had already used elsewhere (as I showed in the notes on chapters XI, XII and XVI), and derived the rules from it. The ambiguities would easily be avoided by drawing al-Battānī's figure a little differently, so that the point M of the chord appears at once distinct from M of the arc, and C of the chord from C of the arc; Schiaparelli proposed to me the diagram printed here. Let the sphere be projected orthogonally onto the plane of the ecliptic; AHDB will be the ecliptic, whose pole is F; FG, FE, FB, FA will at one and the same time be the complements of the latitude and the sines of these complements. Through the two points G, E, of the same latitude, let a \emph{great circle}\PrNote{1}{201}{Not a smaller circle, that is, a circle parallel to the great circle BA, as Regiomontanus and Delambre interpreted it.} DH be described, whose arc GE will be the distance between G and E; let the straight lines GE, BA be drawn, bisected by the line FC; lastly let the arc AG of a \emph{great circle} and its chord be marked. Let the midpoints of the chords be distinguished by the letters M and C, the midpoints of the arcs by the letters M′ and C′.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (150.00,146.00);
\draw[line width=0.98pt] (75.91,71.31) ellipse[x radius=63.17,y radius=62.61];  % the ecliptic AHDB
\draw[line width=0.89pt] (76.09,71.09) -- (34.11,118.26);  % FB
\draw[line width=0.90pt] (76.09,71.09) -- (117.78,118.20);  % FA
\draw[line width=0.92pt] (76.09,71.09) -- (75.78,133.93);  % FC' through M, M' and C
\draw[line width=0.85pt] (34.22,118.15) -- (117.90,118.33);  % the chord BA
\draw[line width=0.54pt] (55.03,94.76) -- (97.04,94.77);  % the chord GE
\draw[line width=0.83pt] (54.93,94.88) -- (117.86,118.29);  % the chord GA
\draw[line width=0.88pt] (139.08,71.63) arc[start angle=45.47,end angle=134.59,radius=90.03];
\draw[line width=0.92pt] (118.41,118.91) arc[start angle=100.97,end angle=120.04,radius=205.18];
\node at (6.22,68.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.58pt}{7.62pt}{D}};
\node at (144.63,71.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.84pt}{7.02pt}{H}};
\node at (77.63,65.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.56pt}{7.26pt}{F}};
\node at (52.07,88.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.28pt}{G}};
\node at (81.69,90.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.80pt}{7.25pt}{M}};
\node at (99.61,88.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.02pt}{7.15pt}{E}};
\node at (83.14,101.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.00pt}{7.03pt}{M′}};
\node at (26.28,118.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.24pt}{7.36pt}{B}};
\node at (69.98,123.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.80pt}{8.10pt}{C}};
\node at (122.84,118.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.85pt}{7.13pt}{A}};
\node at (72.82,140.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.37pt}{7.52pt}{C′}};
\node[rotate=33.79,anchor=base] at (45.68,26.14) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.18pt}{4.10pt}{e}};
\node[rotate=28.68,anchor=base] at (49.82,23.63) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.03pt}{4.10pt}{c}};
\node[rotate=24.44,anchor=base] at (53.42,21.83) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.44pt}{6.52pt}{l}};
\node[rotate=20.94,anchor=base] at (56.49,20.55) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.57pt}{5.77pt}{i}};
\node[rotate=15.99,anchor=base] at (60.94,19.06) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.32pt}{4.58pt}{p}};
\node[rotate=10.84,anchor=base] at (65.69,17.93) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.97pt}{5.24pt}{t}};
\node[rotate=7.06,anchor=base] at (69.22,17.38) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.57pt}{5.77pt}{i}};
\node[rotate=2.76,anchor=base] at (73.29,17.03) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.03pt}{4.10pt}{c}};
\node[rotate=-2.9,anchor=base] at (78.66,17.03) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.28pt}{4.10pt}{a}};
\end{tikzpicture}}

This done, the proportion GM : BC = FG : FB\PrNote{2}{201}{The codex and Plato add «= FM : FC», which, though true, appears entirely useless, for the knowledge of these lines is neither required nor taught. It must therefore be regarded as an interpolation, which arose because the writer of the archetype from which the Escorial codex and Plato's codex derive wrongly put, in lines 23, 24, 30 and 31, FM \AR{ف م} for FG \AR{ف ط}, and FC \AR{ف ج} for FB \AR{ف ب}. The corruption pointed out on p. 38, note 6, also comes from this.} is manifest in the plane triangle FBC; that is, if L and L′ are called the longitudes of the stars and \Gr{β} the latitude, \LDisp{}{$\displaystyle \sin\frac{GE}{2} : \sin\frac{L - L'}{2} = \sin(90^\circ - \beta) : \sin 90^\circ.$}\noindent{}But $\sin 90^\circ = R$, and the arc GE/2 is half the distance sought; therefore \LDisp{}{$\displaystyle \sin\frac{GE}{2} = \sin\frac{L - L'}{2} \times \frac{\cos\beta}{R},$}\noindent{}which is al-Battānī's rule, stated on p. 40, ll. 1–2 (and 39, ll. 26–28).

There are also some corruptions or interpolations in the text, which I have pointed out in their places in my translation; they cannot be ascribed to al-Battānī himself, since they are most foolish, wholly superfluous and of no consequence in the author's numerical computation or in the rules of pp. 39–40. The hand of an unskilled reader appears, whose traces we find plainly elsewhere too.

According to the end of the chapter, these rules are most useful for computing the profections in nativities; but that they serve non-astrological questions too appears from al-Battānī's own words where he teaches how to compute the distance of the moon from the sun in a certain and absolute way (ch. XLI, p. 87, ll. 11–13).

\ComPar{A26b}{b}{\Go{la-n39}{p. 39, ll. 1–12}.}{}

Once the distance of the point G from E on a great circle is known by the formula \LDisp{}{$\displaystyle \sin\tfrac{1}{2}\,\text{distance} = \sin\frac{L - L'}{2} \times \frac{\cos\beta}{R},$}\noindent{}the author seeks the distance of the point G from A, also on a great circle. So he observes that in the \emph{rectilinear} quadrilateral GEBA (which is symmetric, and so can be inscribed in a circle) Ptolemy's theorem, stated at the beginning of the chapter (p. 37, ll. 38–40), holds; \Nal{202}so that one has \LDisp{}{$\displaystyle \overline{GA}^2 = \overline{GB}^2 + GE \times BA,$}\noindent{}where the sides GB, BA are chords of known arcs, and GE has just been determined\footnote{The print has 2 GB². Ptolemy's theorem in the symmetric quadrilateral (GA × EB = GE × BA + GB × EA, with GA = EB and GB = EA) gives GB², as rule (\Gr{α}) below has it; GB² is set here.}. So the diagonal GA becomes known, which is the chord of the arc GA of a \emph{great} circle, that is, of the distance sought. The solution can rightly be called elegant.

\ComPar{A26c}{c}{\Go{la-n39}{pp. 39–40}.}{}

He now states the general rules for computing the \emph{distances between two stars} (in arcs of great circles).

In spherical quadrilaterals, of the two sides whose chords are parallel he calls the one nearer the ecliptic (or the ecliptic itself) \emph{the first side}, the one nearer the pole \emph{the second side}. The other two sides, which are equal and whose chords are not parallel, he calls \emph{the third} and \emph{the fourth side}.

He distinguishes four cases:

I. — When one of the stars is on the ecliptic and the other has the latitude \Gr{β}. — The solution is the one I have already set out in note \emph{b}, after al-Battānī himself; he puts $L - L'$ (that is, the difference of the longitudes) = the first side, $2\,\text{arc}\bigl[\sin\bigl(\frac{L - L'}{2}\bigr) \times \frac{\cos\beta}{R}\bigr]$ = the second side (that is, the arc GE, on which see note \emph{a}), and lastly the chord of \Gr{β} = the third or the fourth side. So he states the rule: \LDisp{(\Gr{α})}{$\displaystyle \text{crd distance} = \sqrt{\text{crd first side} \times \text{crd second side} + \text{square of the third side}}.$}\noindent{}From this formula of al-Battānī it is not difficult to derive our cos dist. = cos \Gr{β} cos (L − L′). Since chord $x = 2\sin\frac{x}{2}$, if we put sines for chords and square both members of equation (\Gr{α}), there results\footnote{The print has cos \Gr{β} / 2R three times in these formulas; Nallino's Addenda et emendanda (Part I, p. LXXIII) correct it to cos \Gr{β} / R.} \LDisp{}{$\displaystyle 4\sin^2\frac{\text{distance}}{2} = 2\sin\Bigl(\frac{L - L'}{2}\Bigr)\,2\sin\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta}{R} + 4\sin^2\frac{\beta}{2} =$} \LDisp{}{$\displaystyle = 4\sin^2\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta}{R} + 4\sin^2\frac{\beta}{2}.$}\noindent{}But $\sin^2\frac{x}{2} = \frac{R^2 - R\cos x}{2}$; so, dividing everything by 4, \LDisp{}{$\displaystyle \frac{R^2 - R\cos(\text{dist.})}{2} = \frac{R^2 - R\cos(L - L')}{2} \times \frac{\cos\beta}{R} + \frac{R^2 - R\cos\beta}{2},$}\noindent{}whence, multiplying by 2 and dividing by \emph{R}, \LDisp{}{$\displaystyle R - \cos(\text{dist.}) = \cos\beta - \frac{\cos\beta\,\cos(L - L')}{R} + R - \cos\beta,$}\noindent{}and lastly $\cos(\text{distance}) = \frac{\cos\beta\,\cos(L - L')}{R}$.

II. — When the stars have the same latitude. — The chord of the distance is then the second side itself; that is, as he taught before and as is derived from the geometrical construction of p. 38 (on which see note \emph{a}): \LDisp{(\Gr{β})}{$\displaystyle \text{chord of the distance} = 2\sin\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta}{R},$}\noindent{}or $\sin\frac{\text{dist.}}{2} = \sin\bigl(\frac{L - L'}{2}\bigr)\frac{\cos\beta}{R}$.

III. — When the latitudes \Gr{β} and \Gr{β}′ of the stars are different, but on the same side of the ecliptic. \Nal{203}Al-Battānī then sets \LDisp{}{$\displaystyle \text{first side} = L - L', \qquad \text{second side} = \text{double arc}\Bigl[\sin\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos(\beta - \beta')}{R}\Bigr],$} \LDisp{}{$\displaystyle \text{third side} = \text{fourth side} = \beta - \beta',$} \LDisp{}{$\displaystyle \text{first side of the longitude} = \text{double arc}\Bigl[\sin\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta}{R}\Bigr],$} \LDisp{}{$\displaystyle \text{second side of the longitude} = \text{double arc}\Bigl[\sin\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta'}{R}\Bigr].$}\noindent{}Al-Battānī's rule is: \LDisp{(\Gr{γ})}{$\displaystyle \text{chord of the distance} = \sqrt{\text{crd I side of long.} \times \text{crd II side of long.} + \text{crd}^2\ \text{III side}},$}\noindent{}which is plainly proved geometrically in the same way as rule (\Gr{α}) (see note \emph{b}). The fundamental formula of our spherical trigonometry is contained in it implicitly. For by squaring both members of the equation and bringing in sines one finds \LDisp{}{$\displaystyle 4\sin^2\Bigl(\frac{\text{distance}}{2}\Bigr) = 2\sin\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta}{R} \times 2\sin\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta'}{R} + 4\sin^2\Bigl(\frac{\beta - \beta'}{2}\Bigr).$}\noindent{}Dividing everything by 4, and considering that $\sin^2\frac{x}{2} = \frac{R^2 - R\cos x}{2}$, \LDisp{}{$\displaystyle \frac{R^2 - R\cos(\text{distance})}{2} = \sin^2\Bigl(\frac{L - L'}{2}\Bigr)\frac{\cos\beta\,\cos\beta'}{R^2} + \frac{R^2 - R\cos(\beta - \beta')}{2} =$} \LDisp{}{$\displaystyle = \frac{R^2 - R\cos(L - L')}{2} \times \frac{\cos\beta\,\cos\beta'}{R^2} + \frac{R^2 - R\cos(\beta - \beta')}{2}.$}\noindent{}Let everything be multiplied by 2 and divided by \emph{R}; there will result \LDisp{}{$\displaystyle R - \cos(\text{distance}) = \frac{\cos\beta\,\cos\beta'}{R} - \frac{\cos\beta\,\cos\beta'\,\cos(L - L')}{R^2} + R - \cos(\beta - \beta').$}\noindent{}But $\cos(\beta - \beta') = \frac{\sin\beta\,\sin\beta' + \cos\beta\,\cos\beta'}{R}$; so, taking away the equal terms of opposite sign, \LDisp{}{$\displaystyle \cos(\text{distance}) = \frac{\sin\beta\,\sin\beta'}{R} + \frac{\cos\beta\,\cos\beta'\,\cos(L - L')}{R^2},$}\noindent{}which we, taking $R = 1$, now write \LDisp{}{$\displaystyle \cos(\text{dist.}) = \sin\beta\,\sin\beta' + \cos\beta\,\cos\beta'\,\cos(L - L').$}\noindent{}If for \Gr{β} and \Gr{β}′ their complements \Gr{Δ} and \Gr{Δ}′ are taken, that is, the distances from the pole of the ecliptic, the formula becomes \LDisp{}{$\displaystyle \cos(\text{dist.}) = \cos\Delta\,\cos\Delta' + \sin\Delta\,\sin\Delta'\,\cos(L - L'),$}\noindent{}which is derived at once from the consideration of the spherical triangle FDE, in which the angle DFE = L − L′, and which is always used today in this problem.

IV. — When the latitudes \Gr{β} and \Gr{β}′ are different and on two different sides. It differs from case III only in that \Gr{β} + \Gr{β}′ must be taken for the \Gr{β} − \Gr{β}′ of the third side. Then $\cos(\beta + \beta') = \frac{\cos\beta\,\cos\beta' - \sin\beta\,\sin\beta'}{R}$, so that the formula becomes \LDisp{}{$\displaystyle \cos(\text{dist.}) = -\frac{\sin\beta\,\sin\beta'}{R} + \frac{\cos\beta\,\cos\beta'\,\cos(L - L')}{R^2}.$}

Al-Battānī's solution is most elegant, and all the more worth mentioning because, after S. Günther, \emph{Studien zur Geschichte der mathematischen und physikalischen Geographie}, Halle 1877–79, part V, pp. 306–308, Georgius Amirucius is said to have been the first to solve this problem without dividing the figure into two right-angled spherical triangles\PrNote{1}{203}{R. Wolf, \emph{Handbuch der Astronomie, ihrer Geschichte und Litteratur}, Zürich 1890–93, vol. II, p. 208, § 429, note \emph{a}; Cantor, vol. II, pp. 416–417; von Braunmühl, vol. I, p. 134. — Amirucius, a Greek by nation, born at Trebizond, embraced the Islamic religion after 1461 and held a public office at Constantinople among the Turks; he died about 1490.}. \Nal{204}Amirucius considers the geographical distance of two places on the earth; he uses chords, but follows a way different from al-Battānī's. Our author's method, however, so much older, seems to me also easier and more elegant than that of Amirucius. So this chapter XXVI, which Regiomontanus and Delambre attacked so bitterly, appears to be one of the chief parts of the work, once some mistakes of the copyists are cleared away and certain perhaps more obscure expressions are rightly understood.

\setcounter{footnote}{0}\ComHead{On chapter 27}{A27}{}{On chapter 27}

\ComPar{A27a}{a}{\Go{la-n40}{p. 40, ll. 28–29}.}{}

Only one known author besides al-Battānī mentions such a \emph{sidereal year of the Egyptians and the Babylonians}; for Ptolemy himself, whom al-Battānī cites afterwards, does not know it, as I shall say in note \emph{b}.

The reading of the Arabic text, 365 1/4 + 1/120 (that is, 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m}), differs from the printed translation of Plato, «ex 365 diebus et quarta ultraque parte ex 131 diei partibus» («of 365 days and a quarter, and beyond that one part of 131 parts of a day»)\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIII) show that Plato wrote 1/130, not 1/131 as the editions have: the Vatican, Paris and Venice manuscripts and the book called \emph{Almagesti parvum} agree; Plato seems to have found in his Arabic copy \AR{قل}, 130, for \AR{قك}, 120.}, which can only mean 365 1/4 + 1/131 (that is, 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 10\textsuperscript{\itshape m} 59.6\textsuperscript{\itshape s}). So too a glossator (perhaps Regiomontanus) understood it, whose words in the margin of the Nuremberg edition are these: «ex 365 diebus, 15 minut. et 27 secund. et 30 ter. fere» («of 365 days, 15 minutes, 27 seconds and about 30 thirds»), that is, 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 11\textsuperscript{\itshape m}\footnote{The print has 360\textsuperscript{\itshape d} for 365\textsuperscript{\itshape d}.}; and the Bologna edition took this marginal gloss into the text in place of Plato's true words. Nor, lastly, should it be passed over in silence that the Vatican codex of Plato has «ex 365 dierum [\emph{sic}] et quarta unaque parte ex 130 diei partibus» («of 365 days and a quarter and one part of 130 parts of a day»), that is, 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 11\textsuperscript{\itshape m} 4.6\textsuperscript{\itshape s}.

It is not easy to judge which is the genuine reading. In chapter LII (p. 127) the astrologers (Greek?) who supposed a trepidation of the fixed stars are credited with a (tropical?) year «exceeding 365 1/4 days by a fifth of an hour, or about a fifth», that is, 365 days 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m}, or about this length. It is not impossible that those astrologers are the same as the ancient Egyptians and Babylonians of this chapter; but even if this were certain, we should have no criterion for settling the true reading. For «by a fifth of an hour» agrees exactly with the 12 minutes of the Escorial codex, while «or about a fifth» can agree not badly with Plato's 10\textsuperscript{\itshape m} 59.6\textsuperscript{\itshape s} (or rather 11\textsuperscript{\itshape m} 4.6\textsuperscript{\itshape s}, as in the Vatican codex).

The reading of the Arabic codex, however, seems more probable to me. Not only does the comparison I shall make below yield, among the Indians and the Persians, a year of 365 days, 6 hours, 12 minutes or a few seconds \emph{more} (not less); but in a late Arab writer I find a passage that agrees excellently with the Escorial codex. Saḥnūn ibn ʿUthmān al-Maydawī al-Wansharīsī\footnote{Nallino writes al-Wānsharīshī throughout; the name is al-Wansharīsī (\AR{الونشريسي}), from the mountains of Wansharīs (Ouarsenis) in Algeria.}, who wrote a commentary on the astronomical poem that ʿAbd al-Raḥmān al-Akhḍarī finished in the month of Dhū l-Qaʿda 939 H (June 1533), says the following: «What [al-Akhḍarī] relates of the non-Arab year\PrNote{1}{204}{\emph{Sana ʿajamiyya}, that is, the barbarian year, in the same sense in which the Greeks called all foreigners barbarians. From what follows in the text of the poem it is clear that the Roman year is meant.} [that it comprises 365 1/4 days] is what is commonly set out. It is also said [by others that this year comprises] a part of 120 parts of a day; such is the opinion of the people of Egypt and Babylon (\emph{qawl ahl miṣr wa bābil}), who used for this the conjunction of the sun with some fixed or wandering star until the time when the sun returned to it. This opinion is manifestly false in the highest degree. \Nal{205}‹For the truth is that the time of the year [is counted] from the conjunction of the sun with some fixed point of the sphere until its return to the same point, namely one of the equinoctial or solstitial points.› So relates al-Jādirī»\PrNote{1}{205}{Saḥnūn al-Wansharīsī, \emph{Mufīd al-muḥtāj ʿalā l-manẓūma al-musammāh bi-l-Sirāj li-l-Akhḍarī}, Cairo 1314 H (1896–97), p. 33. — ʿAbd al-Raḥmān al-Jādirī (the name is also written \AR{الكادري}) wrote an astronomical poem in the year 794 H (1391–92); Suter, \emph{Die Mathematiker und Astronomen der Araber}, p. 172. — The words enclosed in ‹ › are also quoted, as taken from al-Jādirī, by Muḥammad ibn Saʿīd al-Marghītī al-Sūsī (who died at the end of the year 1089 H, a little before the beginning of 1679), \emph{al-Mumtaʿ fī sharḥ al-Maqnaʿ}, Fez 1313 H (1895–96), p. 3 of the third part. [\emph{Translator:} The print has al-Mumtiʿ and al-muqniʿ; Nallino's Addenda et emendanda (Part I, p. LXXIII) correct them to al-Mumtaʿ and al-Maqnaʿ.]}. If the whole passage of al-Battānī, p. 40, ll. 28–36, is compared with this, it will appear either that al-Battānī and the late al-Jādirī drew from the same source, or that al-Battānī himself is al-Jādirī's first source.

But let us now seek the origin of such a sidereal year. Relying on al-Battānī's authority and following the reading of the Bologna edition, Fréret (\emph{Mémoires de l’Académie des Inscriptions}, old series, vol. XVI, pp. 214–215) ascribes the sidereal year of 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 11\textsuperscript{\itshape m} (which differs little from the value accepted today, 365.256374\textsuperscript{\itshape d} = 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 9\textsuperscript{\itshape m} 10.75\textsuperscript{\itshape s}) to the Egyptians and the Chaldaeans; Montucla (\emph{Histoire des Mathématiques}, 2nd ed., Paris 1799–1802, vol. I, p. 59), Bailly (\emph{Histoire de l’Astronomie ancienne}, Paris 1775, pp. 149, 165–166, 392, 403), Lepsius (\emph{Die Chronologie der Aegypter}, Berlin 1849, vol. I, p. 197) and others, the most recent of them P. Tannery (\emph{Recherches sur l’histoire de l’astronomie ancienne}, Paris 1893, p. 306), to the Chaldaeans only. This sidereal year served well to prove that the Chaldaeans knew the annual precession of the equinoctial points long before Hipparchus\PrNote{2}{205}{For the Chaldaeans had a civil year of 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} (365 1/4), which some ancients say was tropical. If, then, they had also known a sidereal year 11 or 12 minutes longer than that, the knowledge of precession could rightly have been ascribed to them. — But that precession was unknown before Hipparchus has been sufficiently proved by G. Schiaparelli, \emph{Le sfere omocentriche di Eudosso, di Callippo e di Aristotele}, Milan 1875, pp. 20–23 (= Pubblicazioni del R. Osservatorio di Brera, no. IX), and by Th.-H. Martin in the dissertation that I shall cite below.}.

Letronne, in his \emph{Nouvelles recherches sur le calendrier égyptien}, memoir II, § 4, no. 2, pp. 103 ff. (Mémoires de l’Académie des Inscriptions, vol. XXIV, 2nd part, 1864), though he keeps the 11 minutes of the Bologna edition, thinks that al-Battānī's Egyptians and Babylonians are the very astrologers of chapter LII. Later, on p. 110, he writes: «Maintenant il est clair que la rétrogradation de 1 degré en 80 ans\PrNote{3}{205}{It is the annual precession according to the astrologers of whom al-Battānī speaks in chapter LII.} donne un arc annuel de 40″, parcouru en 16\textsuperscript{\itshape m} 19\textsuperscript{\itshape s} de temps. Si nous ajoutons 16\textsuperscript{\itshape m} à l’année tropique qu’Hipparque et Ptolémée ont conclu de leurs observations = 365 jours 5 heures 55\textsuperscript{\itshape m}, nous avons la fameuse année sidérale d’Albatégni, de 365 jours 6 heures 11\textsuperscript{\itshape m}. Il est à remarquer que c’est la même opération qui avait donné à Regiomontanus et à Purbach leur année sidérale si exacte de 365 jours, 6 heures 9\textsuperscript{\itshape m} 12\textsuperscript{\itshape s}. Ils l’ont obtenue, disent-ils, dans l’hypothèse de la trépidation de l’astronome arabe Thebit..... Les anciens Égyptiens, comme les Chaldéens, sont tout à fait désintéressés dans la question. Nous n’avons ici qu’une rêverie astrologique postérieure à l’un des deux astronomes grecs, sinon à tous les deux» («Now it is clear that the retrogradation of 1 degree in 80 years gives a yearly arc of 40″, run through in 16\textsuperscript{\itshape m} 19\textsuperscript{\itshape s} of time. If we add 16\textsuperscript{\itshape m} to the tropical year that Hipparchus and Ptolemy concluded from their observations, 365 days 5 hours 55\textsuperscript{\itshape m}, we have the famous sidereal year of Albatégni, of 365 days 6 hours 11\textsuperscript{\itshape m}. It should be noted that it is the same operation that had given Regiomontanus and Peurbach their very exact sidereal year of 365 days 6 hours 9\textsuperscript{\itshape m} 12\textsuperscript{\itshape s}. They obtained it, they say, on the hypothesis of the trepidation of the Arab astronomer Thebit..... The ancient Egyptians, like the Chaldaeans, have nothing at all to do with the question. We have here only an astrological fancy later than one of the two Greek astronomers, if not than both»).

Th.-H. Martin thinks no differently, \emph{Mémoire sur cette question: La précession des équinoxes a-t-elle été connue des Égyptiens ou de quelque autre peuple avant Hipparque?} (Mémoires présentés par divers savants à l’Académie des Inscriptions, 1st series: sujets divers, vol. VIII, 1st part, 1869); for in ch. II, § 3, pp. 369–372, he holds all that Letronne wrote to be true, and on p. 372 he ascribes that sidereal year to Alexandrian astrologers who lived between Hipparchus and Ptolemy and professed the trepidation of the fixed stars.

\Nal{206}Letronne's whole reasoning, however, depends on an error of computation that Martin did not notice\PrNote{1}{206}{Martin, however, knew al-Battānī only from what Letronne reports; both, as we shall see in the notes on chapter LII, ascribe to al-Battānī certain things that he never said.}. For 1° (or 3600″) divided by 80 years gives a yearly arc of 45″, not 40″. The daily motion of the sun in Ptolemy is 0° 59′ 8″, or 3548″; divided by 45″, this shows that the arc of 45″ is run through in the 78.844th part of a day. Let the minutes of time that a day contains, that is, 1440\textsuperscript{\itshape m}, be divided by 78.84; there will result 18.264\textsuperscript{\itshape m}, or about 18\textsuperscript{\itshape m} 16\textsuperscript{\itshape s}, not 16\textsuperscript{\itshape m} 19\textsuperscript{\itshape s} as Letronne has it. Let this space of time be added to Ptolemy's tropical year; one will find 365\textsuperscript{\itshape d} 5\textsuperscript{\itshape h} 55\textsuperscript{\itshape m} + 18\textsuperscript{\itshape m} 16\textsuperscript{\itshape s} = 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 13\textsuperscript{\itshape m} 16\textsuperscript{\itshape s}, which differs from the sidereal year mentioned in al-Battānī (whichever reading is accepted as good, the 12\textsuperscript{\itshape m} of the codex or Plato's about 11\textsuperscript{\itshape m}). So I think that all that Letronne and Martin write about the origin of such a year must be rejected. It remains to inquire whether the length of the solar year that al-Battānī and al-Wansharīsī (after al-Jādirī) ascribe to the Egyptians and the Babylonians (al-Battānī also to the astrologers who followed the theory of trepidation) is mentioned elsewhere too.

The Indian astronomers know a sidereal year that differs from the one just mentioned only by some added seconds of time. For they have cycles, which they call \emph{yuga}, comprising some thousands of years, to which they assign a certain number of days; by dividing the number of days by the years of one \emph{yuga}\footnote{The Latin says that the years of one yuga are divided by the number of days.}, the length of the year is easily derived. I take the table of the Indian years from J. Burgess, \emph{Notes on Hindu Astronomy and the history of our knowledge of it} (in the Journal of the R. Asiatic Society of Great Britain, new series, vol. XXV, 1893, p. 722); I give the age of the books after G. Thibaut, \emph{Astronomie, Astrologie und Mathematik} [\emph{der Inder}], Strassburg 1899 (= Grundriss der indo-arischen Philologie, begründet von G. Bühler, fortgesetzt von F. Kielhorn, vol. III, part 9):

{\small\LTab{llr}{\emph{Name of the book} & \emph{Age after Christ} & \emph{Length of the year} \\
\midrule
Sūrya-Siddhānta\PrMark{2} & before the 5th or 6th century & 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} 36.56\textsuperscript{\itshape s} \\
Parāśara-Siddhānta & before the 5th or 6th century & 365 6 12 31.50 \\
Pauliśa-Siddhānta & before the 5th or 6th century & 365 6 12 36 \\
Romaka-Siddhānta & before the 5th or 6th century & 365 5 55 12 \\
Prior Ārya-Siddhānta & 499 & 365 6 12 30 \\
Brahma-Siddhānta & 628 & 365 6 12 9 \\
Posterior Ārya-Siddhānta & 650–1150 & 365 6 12 36.84 \\
Siddhānta-Śiromaṇi & 1150 & 365 6 12 9 \\}}\PrText{2}{206}{In the older recension of the book the year seems to have been exactly 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} 36\textsuperscript{\itshape s}, as appears from \emph{The Pañchasiddhāntikā, the astronomical work of Varāha Mihira, edited with an original commentary in sanskrit and an english translation and introduction by G. Thibaut and Sudhākara Dvivedī}, Benares 1889, p. 5 of the translation, ch. I, stanza 14.}

Except, then, for the \emph{Romaka-Siddhānta}, which gives Ptolemy's tropical year, all the Indian (sidereal) years, if the seconds are neglected, have the same length that the Escorial codex mentions in this chapter, and the Escorial codex and Plato in chapter LII. \Nal{207}Nor should it be forgotten that Varāhamihira, who died in 587, gave in his \emph{Pañcasiddhāntikā} the computation of the mean and the true longitude of the sun according to the old recension of the book \emph{Pauliśa-Siddhānta}, from which a year of exactly 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} is derived\PrNote{1}{207}{\emph{Pañchasiddhāntikā}, p. 14 of the translation, ch. III, stanzas 1–3. Another passage of this book (p. 5, ch. I, stanzas 11–13), where the year of the same \emph{Pauliśa-Siddhānta} is discussed, is so obscure that the English translator has not dared to give any translation.}.

The Arab al-Bīrūnī, \emph{India}, pp. 177, 178, 185, 222 of the text (= I, 350, 353, 368 and II, 39 of the translation), mentions the Indian year of 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} 9\textsuperscript{\itshape s} on the authority of the book entitled \emph{Brahma-Siddhānta}. It is known, moreover, that this \emph{Brahma-Siddhānta}, written by Brahmagupta, was translated into Arabic, or rather reworked, by order of the caliph al-Manṣūr (754–775), and became known among the Arabs under the name \emph{al-Sindhind} (a corruption of the Indian name); of it al-Masʿūdī, \emph{Tanbīh}, p. 221, relates «that the solar year, according to the Indian \emph{al-Sindhind}, consists of 365 days, a quarter of a day and a fifth of an hour, with 1/400 of an hour added», that is, 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} 9\textsuperscript{\itshape s}. The same appears from an Arab writer (in al-Bīrūnī, \emph{Chron.}, p. 51 of the text, 60–61 of the translation) who added 729\textsuperscript{\itshape s} to the Roman year.

The year of 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} seems to have been known to the ancient Persians too. Almost all the Arab writers who discuss the old chronology of the Persians relate that the Persians had a year of only 365 days, but intercalated one month of thirty days every 120th year, so that those 120 years were equal to 120 years of 365 1/4 days, since 120 : 4 = 30; and this until the Arab rule was set up in Persia (about 650); afterwards, however, they never used the intercalation. The scholars of our age have interpreted this Arab tradition in different ways; compare L. Ideler, \emph{Handbuch der mathematischen und technischen Chronologie}, Berlin 1825–26, vol. II, pp. 540–550; Th. Benfey and M. A. Stern, \emph{Ueber die Monatsnamen einiger alter Völker, insbesondere der Perser, Cappadocier, Juden und Syrer}, Berlin 1836, pp. 140–156; von Gutschmid, \emph{Ueber das iranische Jahr} (in Berichte über die Verhandlungen der k. sächsischen Gesellschaft der Wissenschaften zu Leipzig, phil.-hist. Cl., XIV, 1862, pp. 1–9); lastly, as Schiaparelli points out to me, E. W. West, \emph{Pahlavi texts translated}, vol. V, Oxford 1897 (= Sacred Books of the East, vol. XLVII), pp. XLIV–XLVI of the introduction, who, relying on solid arguments, puts the origin of this Persian calendar in the time of Darius Hystaspis (about 505 BC).

But another Persian year too, which the scholars just cited seem not to know, is mentioned by al-Bīrūnī, \emph{Chron.}, p. 11 of the text, 12–13 of the translation: «The Persians reckoned the year as 365 days, without fractions, until, after 120 years had elapsed, a whole month [of 30 days] had been collected from the quarters of a day, and a whole day from the fifths of an hour that, with them, follow the quarter of a day. So they added a whole month to the year after every 116 years were completed. This usage of the Persians was followed by the ancient inhabitants of [the lands of] Khwārizm\PrNote{2}{207}{It is the region south of the Aral lake, whose chief city is now called Khiva. Al-Bīrūnī was born in it, and he readily mentions the institutions of his homeland.} and of Sogdiana, and by all who professed the Persian religion»\PrNote{3}{207}{He adds afterwards that this did not happen under the Pēshdādian dynasty, the oldest of all the Persian dynasties. This whole passage is read in the same words, but without al-Bīrūnī's name, in the description of Egypt written by al-Maqrīzī (d. 27 Ramaḍān 845 = 9 February 1442): al-Maqrīzī, \emph{Kitāb al-mawāʿiẓ wa-l-iʿtibār fī dhikr al-khiṭaṭ wa-l-āthār}, Būlāq 1270 H, vol. I, p. 261. — Elsewhere al-Bīrūnī (\emph{Chron.}, pp. 43–44 of the text, 53–55 of the translation, and in many places) mentions the simple intercalation of a month after 120 years, which depends on the year of 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h}.}. It is, then, the year of 365 1/4 days + 1/5 hour (= 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m}), which al-Battānī gives in the same numerical form in ch. LII.

The same al-Bīrūnī, \emph{Chron.}, p. 52 of the text, 61–62 of the translation, relates the following: \Nal{208}«The like\PrNote{4}{207}{He had spoken before of the Indian year.} was set out by Ḥamza ibn al-Ḥasan al-Iṣfahānī\PrNote{1}{208}{He flourished in the city of Baghdad in the first half of the fourth century H (the tenth century); he belonged to the party of the men called \emph{shuʿūbiyya}, who tried to show in their historical and philological writings that the Persian race far surpassed the Arab stock in antiquity, nobility, language, manners and institutions. See I. Goldziher, \emph{Muhammedanische Studien}, Halle a. S. 1889–90, vol. I, pp. 209–212.} in his epistle on [the day of] \emph{al-nayrūz}\PrNote{2}{208}{The Arabic form of the Persian name \emph{nawrōz}, «new day», by which the Persians called the first day of the year, at the vernal equinox.}, where he defends the Persians as to their use of taking a solar year of 365 days + 6 hours + 1/5 + 1/400 of an hour [= 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} 9\textsuperscript{\itshape s}], while the Romans (\emph{al-Rūm}), on the other hand, leave out the fraction that follows the six hours. He relies on the argument that the astronomer Muḥammad ibn Mūsā ibn Shākir\PrNote{3}{208}{He died in the month of Rabīʿ I 259 H (January 873).} explained it and diligently investigated it in a book of his on the solar year, giving geometrical proofs and showing the errors of certain ancients. — But we have examined the observations of Muḥammad ibn Mūsā and of his brother Aḥmad, [and have found] that they show only that these fractions are less than six hours. The book that [Ḥamza] cites is the one ascribed to Thābit ibn Qurra; for Thābit was a protégé of this family, and collected what is read in this book from it and from those who polished its sciences [its books] for it\PrNote{4}{208}{The text of al-Bīrūnī seems to me slightly corrupt, and not well interpreted by Sachau in his translation; I read: \AR{اذ كان صنيعــة هولاءِ القـوم ومِن بينهم وممن كان يُهذِّب لهم علومَهم جَمَلَ مــا في هذا الكتاب}, with \AR{وممن} for \AR{ومن} and \AR{جَمَلَ} for \AR{وجَمَلَ}. — «The family» is the family of the sons of Mūsā ibn Shākir, of whom Muḥammad and Aḥmad are mentioned above; most skilled in the mathematical sciences and authors of many books, they spent the greatest diligence and liberality on furthering the disciplines. They greatly favored Thābit ibn Qurra, who died in the month of Ṣafar 288 (February 901). See Suter, \emph{Die Mathematiker}, no. 43 (pp. 20–21) and 66 (pp. 34–38).}. The purpose of [this little book] is to prove the inequality and the difference of the solar years, since the apogee [of the sun] is movable [because of the precession of the equinoxes]; so that, to find the mean course of the sun in them, he would have needed equal revolutions and motions proportional to their times; but the only revolutions that appeared equal to him were those in the eccentric, from a given point of the eccentric to the return to the same point. This revolution, as Ḥamza says, contains fractions [of a day] exceeding six hours; but it is not called the solar year, since the year of the sun, as we have already determined, is the one in which the state, or the conditions, of nature for producing life and death [in all things] become again as they were before».

From what we have said so far it is clear that before the rule of the Arabs the Indians and the Persians knew, and indeed used, the sidereal year of 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m} 9\textsuperscript{\itshape s}, or of only 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m}, which is the value that al-Battānī ascribes in this chapter (when the reading of the codex and of al-Wansharīsī, or rather of al-Jādirī, is accepted) to the Egyptians and the Babylonians, and in chapter LII to certain astrologers who flourished before Ptolemy.

If a conjecture may be put forward in such obscure questions, I suspect that al-Battānī's information is true. Those Babylonians (from whom the astrologers of chapter LII probably do not differ) would then be Chaldaeans, contemporaries of Hipparchus or a little later, who could have derived such a sidereal year from observations carefully made over so many centuries. The most recent investigations show well enough that the astronomical and astrological science of the Chaldaeans flourished in the Hellenistic period too and did not neglect the old observations; so that, besides the Greek astronomy handed down to us by Ptolemy, another existed at the same time in Mesopotamia, fragments of which are preserved on clay tablets with cuneiform inscriptions\PrNote{5}{208}{See what F. X. Kugler was able to derive from tablets not later than Hipparchus, \emph{Die babylonische Mondrechnung. Zwei Systeme der Chaldäer über den Lauf des Mondes und der Sonne.} Freiburg i. Br. 1900.}. \Nal{209}A Babylonian, indeed, as Schiaparelli points out to me, was that Seleucus who, on the evidence of Pseudo-Plutarch (\emph{De placitis philosophorum}, II, 1), dared after Aristarchus to teach the heliocentric system and the infinity of the world\PrNote{1}{209}{See G. Schiaparelli, \emph{I precursori di Copernico nell’antichità}, Milan 1873, pp. 35–36 and 51 (= Pubblicazioni del R. Osservatorio di Brera, no. III). Seleucus lived before Hipparchus.}. Much that is read in the Indian astronomers and does not agree with the doctrines of the Almagest, above all observational data, seems to come from Chaldaeo-Hellenistic science. So it would be no wonder if the Chaldaeans had taught that sidereal year at the beginning of the Christian era to the Indians and the Persians, who seem to have given little attention to exact celestial observations\PrNote{2}{209}{I know of only two Persian observations between Ptolemy and the Hijra, which Ibn Yūnus reports, ch. VIII (in Caussin, p. 234), one about the year 470, the other about 630, for determining the longitude of the solar apogee. Whether they were true observations I hold uncertain.}. And in fact Kugler, p. 91, shows that a sidereal year of 365.25953\textsuperscript{\itshape d} = 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 13\textsuperscript{\itshape m} 43.4\textsuperscript{\itshape s} was known to the Babylonians in the fourth and third centuries BC (what he says of al-Battānī on p. 92 should now be corrected).

\ComPar{A27b}{b}{\Go{la-n40}{p. 40, l. 29} – p. 41, l. 2.}{}

«\emph{But Ptolemy says that they}» etc. — Ptolemy nowhere mentions that year of the Egyptians and the Babylonians; but in \emph{Almag.} III, 2 (ed. Halma, vol. I, pp. 151–152) one reads the considerations, which al-Battānī reports, on the solar year that cannot be derived from the returns of the sun to the same fixed, non-wandering star.

The words «\emph{so that he did not doubt the motion of the sun}» etc. seem to me to mean that Hipparchus nevertheless did not find such inequalities in the motion of the sun as to think it necessary, in order to represent them, to give the sun a third circle besides the ecliptic and the eccentric (or the epicycle). Al-Battānī had in mind, I think, this passage of the \emph{Almagest}, where the precession of the fixed stars observed by Hipparchus is discussed: «What chiefly drives him [that is, Hipparchus] into that doubt is that from the returns of the sun to the solstitial and the equinoctial points the time of the year comes out less than 365 1/4 days, but from the returns to the fixed stars greater. Hence he conjectures that the sphere of the fixed stars too advances very slowly towards the following signs [that is, eastwards], as the planets also move in the direction contrary to the first motion [of the heavens], perpendicularly to the circle that passes through both poles, of the equator and of the ecliptic» (\emph{Almag.} III, 2, ed. Halma, vol. I, p. 151).

\ComPar{A27c}{c}{\Go{la-n42}{p. 42, ll. 6–8}.}{}

\emph{The observation of the autumnal equinox.} — Since al-Battānī follows the usage of the Byzantine indictions, putting the beginning of the Roman year on the first day of September, 19 Aylūl 1194 after Dhū l-Qarnayn will be 19 September of the year 882, not of 883. With this agrees 8 Pachōn, if it is referred to the wandering years (without intercalation) of the era of Nabonassar\PrNote{3}{209}{Not to the fixed years (of 365 days, with the Julian intercalation) of the Egypto-Coptic era mentioned in chapter XXXII and elsewhere, or of the era of Diocletian or of the Martyrs; both begin on 29 August, so that 8 Pachōn becomes 3 May. That al-Battānī meant the era of Nabonassar is clear from the very fact that in the Arabic text he calls the month \emph{bākhūn}, after the Greek \Gr{παχών}, not after the Arabic \emph{bashans}. Al-Battānī and the other Arabs give the Coptic months in the Greek form (which arose from the Memphitic Coptic) when they use the era of Nabonassar, in the Arabic form (from the Theban Coptic) when they use the eras of Augustus or of Diocletian. Likewise a little before, where he reports Ptolemy's observations of the equinoxes, \emph{atūr} (\Gr{ἀϑύρ}) and \emph{fārmūth} (\Gr{φαρμουϑί}) for the \emph{hatūr} and \emph{barmūdha} that are read in chapter XXXII (p. 67). [\emph{Translator:} The print has \Gr{παχώμ}.]}. From the epoch of the era of Nabonassar (26 February 748 BC) to the beginning of the year 882, 748 + 881 = 1629 Julian or Roman years elapsed, that is, 1629 wandering years + 1629/4 days = 1630 wandering years + 42 days. \Nal{210}The first day of the month Thōth has therefore gone back 42 days (besides a whole wandering year) with respect to 26 February; so 1 Thōth 1631 of Nabonassar = 15 January 882, and 8 Pachōn (which is the 248th day of the Egyptian year) = 19 September 882\footnote{By the usual reckoning the era of Nabonassar begins on 26 February 747 BC, and the wandering year that begins on 15 January 882 is its 1630th; the dates 15 January and 19 September 882 are right.}.

It remains to inquire how the words «4 3/4 hours before the rising of the sun on the 19th day of Aylūl» are to be understood, which, by the astronomical way of reckoning the day (that is, from noon), would mean 19 Sept., 13\textsuperscript{\itshape h} 15\textsuperscript{\itshape m}. Had al-Battānī meant the astronomical day here, he would have referred the hour to noon, not to sunrise; it is probable, then, that the author had in mind the Muslim civil day, which begins at sunset. The observation was therefore in the morning hours of the civil 19th day, from whose noon only the astronomical 19th day begins; and since at the time of the equinox days and nights are equal, the time given will be 18 Sept. 882, 13\textsuperscript{\itshape h} 15\textsuperscript{\itshape m} mean time of al-Raqqa, in the astronomical usage. — This interpretation becomes quite certain from the interval of 743 wandering years, 178 days and about 17\textsuperscript{\itshape h} 36\textsuperscript{\itshape m} that al-Battānī states to have elapsed between his observation and Ptolemy's, the difference of longitude between Alexandria and al-Raqqa being put at 2/3 of an hour. For the observations were: \LDisp{}{$\displaystyle \text{Ptolemy: 25 Sept. 139, 19}^{h}\text{ mean time of Alexandria} = 19^{h}\,40^{m}\text{ al-Raqqa}$} \LDisp{}{$\displaystyle \text{al-Battānī: 18 Sept. 882, 13}^{h}\,15^{m}\text{ al-Raqqa};$}

\LCenter{so the interval is: (882 − 139) Julian years − (25 − 18) days − (19\textsuperscript{\itshape h} 40\textsuperscript{\itshape m} − 13\textsuperscript{\itshape h} 15\textsuperscript{\itshape m}) hours = 743 Julian years − 7 days − 6\textsuperscript{\itshape h} 25\textsuperscript{\itshape m} = 742 Julian years + 358 days − 6\textsuperscript{\itshape h} 25\textsuperscript{\itshape m}.}

From the year 139 to 882 there were 186 leap years; so the interval is:

\LCenter{742 wandering years + (358 + 186) days − 6\textsuperscript{\itshape h} 25\textsuperscript{\itshape m} = 743 wandering years + 179 days − 6\textsuperscript{\itshape h} 25\textsuperscript{\itshape m} = 743 wandering years + 178 days + 17\textsuperscript{\itshape h} 35\textsuperscript{\itshape m},}

as al-Battānī has it. Al-Battānī's observation was therefore 882 Sept. 18, 13\textsuperscript{\itshape h} 15\textsuperscript{\itshape m} mean time of al-Raqqa.

From the tables of R. Schram (\emph{Hilfstafeln für Chronologie}, in the Denkschriften d. k. k. Akademie der Wissenschaften zu Wien, mathem. Classe, 1882, vol. XLV) one learns that in the year 882 the autumnal equinox fell on 18 September, 11\textsuperscript{\itshape h} 49\textsuperscript{\itshape m} mean time of Greenwich. According to the astronomical observations made by Chesney in 1835, the longitude of al-Raqqa is 39° 3′ 57″ E of Greenwich, 2\textsuperscript{\itshape h} 36\textsuperscript{\itshape m} in time; so the hour of al-Battānī's observation corresponds to 13\textsuperscript{\itshape h} 15\textsuperscript{\itshape m} − 2\textsuperscript{\itshape h} 36\textsuperscript{\itshape m} = 10\textsuperscript{\itshape h} 39\textsuperscript{\itshape m} mean time of Greenwich. Al-Battānī therefore observed the equinox 1\textsuperscript{\itshape h} 10\textsuperscript{\itshape m} before the true moment of time derived from Schram's tables.

[If we consider the astronomical instruments of that age, al-Battānī's observation must be judged excellent. Without doubt al-Battānī used the long alidade or the brick (the triquetrum and the mural quadrant), which are described in the last chapter of the book, or perhaps a very tall and most accurately made gnomon, to measure the meridian altitude of the sun on the days before and after the equinox; by making a proportion between the two measurements he could compute the moment of time between those two noons at which the meridian altitude of the sun would have been equal to the altitude of the celestial equator (or, as al-Battānī often says, to the altitude of the beginning of Aries) in the city of al-Raqqa (= 90° − the latitude of the city). Astronomers today, too, work in a similar way. — Schiaparelli.]

\ComPar{A27d}{d}{\Go{la-n42}{p. 42, ll. 9–21}.}{}

The Arab astronomers mostly determined the \emph{length of the year} by comparing their observations with Ptolemy's. Ibn Yūnus, ch. V (in Caussin, p. 158), however, says that it is better to divide the difference of the equinoxes found by the interval since the observations of Hipparchus.

Ibn Yūnus, in the introduction and in ch. V (in Caussin, pp. 56 and 150 \Nal{211}ff.), reports the mean motion of the sun in 365 days according to the Arab astronomers older than al-Battānī or of the same age as follows:

{\small\LTab{p{100mm}l}{Aḥmad al-Nahāwandī, the calculator, in the city of Jundīsābūr in Susiana (today Shāhābād), by observations made at the beginning of the ninth century and by dividing the interval of time since Hipparchus (ch. V, Caussin 156–158) & 359° 45′ 40″ 40‴. \\
The astronomers of the caliph al-Maʾmūn (Yaḥyā ibn Abī Manṣūr, al-ʿAbbās ibn Saʿīd al-Jawharī, Sanad ibn ʿAlī and others), at the observatory of al-Shammāsiyya\PrMark{1} in the city of Baghdad, in the year 214 H (10 March 829 – 26 Febr. 830), 198 of Yazdajird (began 28 Apr. 829), by dividing the interval since Ptolemy\PrMark{2} & 359° 45′ 45″ 14‴ $24^{\mathrm{IV}}$, \\
The astronomers of the same caliph (Sanad ibn ʿAlī, Khālid ibn ʿAbd al-Malik al-Marwarrūdhī, ʿAlī ibn ʿĪsā and others), in the city of Damascus, in the year 217 H (6 Febr. 832 – 25 Jan. 833), 201 of Yazdajird (began 27 Apr. 832) & 359° 45′ 46″ 33‴ $50^{\mathrm{IV}}\,43^{\mathrm{V}}$. \\
The sons of Mūsā ibn Shākir, in the first half of the ninth century (ch. V, Caussin p. 150) & 359° 45′ 39″ 58‴ $2^{\mathrm{IV}}$. \\
Aḥmad, son of Mūsā ibn Shākir, in the tables of the year 220 of Yazdajird (began 23 Apr. 851) & 359° 45′ 40″. \\
Muḥammad ibn Aḥmad al-Samarqandī, in the year 234 of Yazdajird (began 19 Apr. 865), in the city of Samarqand (Maracanda) & 359° 45′ 39″ 58‴ (var. 48‴). \\
The Banū Amājūr, who flourished in the same age as al-Battānī (ch. V, Caussin, p. 152) & 359° 45′ 39″ 45‴. \\}}\PrText{1}{211}{The name of a gate and of a quarter of the city near the left bank of the Tigris, at the far northern end of the city; M. Streck, \emph{Die alte Landschaft Babylonien nach den Arabischen Geographen}, Leiden 1900 ff., pp. 133–35; G. Le Strange, \emph{Baghdad during the Abbasid Caliphate}, Oxford 1900, pp. 169–176.}\PrText{2}{211}{In one passage of the introduction (p. 56 Caussin) the seconds are 44″ (\AR{مد}), but elsewhere (pp. 74 and 232) 45″ (\AR{مه}).}

Ḥabash, in his book of astronomy (fol. 157r), relates that the exceeding part of the revolution (\emph{faḍl al-dawr}), that is, the amount (expressed in degrees) by which the whole circuit of the sun exceeds 365 days, was found by the astronomers of the caliph al-Maʾmūn:

{\small\LTab{ll}{at the observatory of al-Shammāsiyya & 86° 43′ 39″ 36‴ $47^{\mathrm{IV}}$ \\
in the city of Damascus & 86° 41′ 25″ 14‴ $9^{\mathrm{IV}}$ \\
by Yaḥyā ibn Abī Manṣūr & 86° 35′ 13″ 46‴ \\}}

In his tables Ḥabash adopted the first value, writing it in round figures 86° 43′ 39″ 37‴, or, with the degrees turned into time, 5\textsuperscript{\itshape h} 46\textsuperscript{\itshape m} 54\textsuperscript{\itshape s} 36\textsuperscript{\itshape t}. If the exceeding parts of the revolution are turned into hours and added to 365 days, the length of the tropical year comes out, according to

{\small\LTab{llrrr}{the observation of al-Shammāsiyya & 365\textsuperscript{\itshape d} & 5\textsuperscript{\itshape h} & 46\textsuperscript{\itshape m} & 54.640870\textsuperscript{\itshape s} \\
the observation of Damascus & 365 & 5 & 46 & 45.682388 \\
Yaḥyā ibn Abī Manṣūr & 365 & 5 & 46 & 20.917777 \\
the tables of Ḥabash & 365 & 5 & 46 & 54.6 \\}}

The mean motion in 365 days, according to the tables of Ḥabash (fol. 29v), is 359° 45′ 45″ 15‴ $27^{\mathrm{IV}}\,5^{\mathrm{V}}$; in a day 0° 59′ 8″ 20‴ $35^{\mathrm{IV}}\,25^{\mathrm{V}}\,0^{\mathrm{VI}}$. Astronomers today make the length of the tropical year of the sun 365\textsuperscript{\itshape d} 5\textsuperscript{\itshape h} 48\textsuperscript{\itshape m} 47.5\textsuperscript{\itshape s} (= 365.2422166 days); the mean motion in 365 days 359° 45′ 40.523″, in a day 0° 59′ 8.3302″.

\setcounter{footnote}{0}\ComHead{On chapter 28}{A28}{\Nal{212}}{On chapter 28}

\ComPar{A28a}{a}{\Go{la-n43}{p. 43, ll. 11–20}.}{}

\emph{The intervals of time between the equinoxes and the solstices.} From many observations of his own he derived:

{\small\LTab{lr}{from the vernal equinox to the summer solstice: & a little less than 93\textsuperscript{\itshape d} 14\textsuperscript{\itshape h}\PrMark{1} \\
from the autumnal equinox to the vernal equinox: & about 178\textsuperscript{\itshape d} 14 1/2\textsuperscript{\itshape h} \\
from the vernal equinox to the autumnal equinox: & about 186\textsuperscript{\itshape d} 14 1/2 + 1/4\textsuperscript{\itshape h} \\
their sum: & about 365\textsuperscript{\itshape d} 5 1/4\textsuperscript{\itshape h}. \\}}\PrText{1}{212}{In the computation of p. 44, l. 5, he plainly chose 93\textsuperscript{\itshape d} 13\textsuperscript{\itshape h} 53.5\textsuperscript{\itshape m}; for he states that in this interval of time the sun ran 92° 14′ 10″ instead of 92° 14′ 26″, which by al-Battānī's tables correspond to 93\textsuperscript{\itshape d} 14\textsuperscript{\itshape h}. [\emph{Translator:} The print has 93\textsuperscript{\itshape d} 14\textsuperscript{\itshape m} for 93\textsuperscript{\itshape d} 14\textsuperscript{\itshape h}.]}

In ch. XXVII, p. 42, he had established that the tropical year comprises 365\textsuperscript{\itshape d} 5\textsuperscript{\itshape h} 46\textsuperscript{\itshape m} 24\textsuperscript{\itshape s}; so the difference is about 31\textsuperscript{\itshape m} 24\textsuperscript{\itshape s}.

[It is strange that al-Battānī found so small a difference in the sum of two intervals, each of which is determined by observing two equinoctial times; for in these observations an uncertainty of several hours could very easily arise. Much more difficult indeed is the observation of the solstice, in which an error of half a day would not have been thought too great in al-Battānī's time. In his computation, then, he was helped by the happiest fortune, or rather he was able to use many very good observations of his own and of others. Near the solstices the declination of the sun changes by only a few seconds of arc in a day; and since the moment of time at which the declination becomes greatest has to be determined by observations, it is easily understood how hard this task was for the ancient astronomers, even though they used the shadows of long gnomons. Twelve hours before and after the solstice the declination of the sun is only 3 1/2 seconds less than at the time of the solstice; so that the Greeks not seldom erred by a whole day or more in determining these solstitial times. — For the rest, it should be noted that the error of 31 minutes that appeared in al-Battānī's computation is of very little consequence in this problem; for in that space of time the sun runs a little more than 1′ on the ecliptic, which was then the limit of the quantities that could be neglected. — Schiaparelli.]

To show the care of the observations, I shall now give the true intervals computed for the years 882\PrNote{2}{212}{The year in which, as he himself relates in ch. XXVII, p. 42, he observed the autumnal equinox.} and 883 for mean Greenwich time, with the help of the tables of R. Schram, \emph{Hilfstafeln für Chronologie} (Denkschriften der kais. Akademie der Wissenschaften zu Wien, mathem. Cl., 1882, vol. XLV):

{\small\LTab{lll}{ & \emph{In the year 882} & \emph{In the year 883} \\
\midrule
vernal equinox & 74.9046\textsuperscript{\itshape d} = 15 March, 21\textsuperscript{\itshape h} 42.6\textsuperscript{\itshape m} & 75.1470\textsuperscript{\itshape d} = 16 March, 3\textsuperscript{\itshape h} 31.7\textsuperscript{\itshape m} \\
summer solstice & 168.4195 = 17 June, 10 4.1 & 168.6580 = 17 June, 15 46.5 \\
autumnal equinox & 261.4923 = 18 Sept., 11 48.9 & 261.7360 = 18 Sept., 17 39.8 \\
winter solstice & 350.6147 = 16 Dec., 14 45.2 & 350.8579 = 16 Dec., 20 35.4 \\}}

\Nal{213}{\small\LTab{lll}{ & \emph{In the year 882} & \emph{In the year 883} \\
\midrule
From the vernal equinox to the summer solstice & 93\textsuperscript{\itshape d} 12\textsuperscript{\itshape h} 21.5\textsuperscript{\itshape m} & 93\textsuperscript{\itshape d} 12\textsuperscript{\itshape h} 15.8\textsuperscript{\itshape m} \\
From the vernal equinox to the autumnal equinox & 186 14 6.3 & 186 14 8.0 \\
From the autumnal equinox to the vernal equinox & 178 15 42.5 & 178 15 40.6 \\}}

Other equinoctial and solstitial observations of the Arabs, made at Damascus and Baghdad between the years 830 and 851, are handed down to us by Ibn Yūnus, ch. IV, in Caussin pp. 146–148, and by Delambre, pp. 85–86 (where 851 should be read for 831 on p. 86, l. 1).

\ComPar{A28b}{b}{\Go{la-n44}{p. 44, l. 15}.}{}

\emph{Anomaly}, \Gr{ἀνωμαλία} (\emph{ikhtilāf al-ḥaraka}, «variation, inequality of motion»), properly denoted the difference between the true longitude and the mean longitude of the sun or of a planet. Geometrically, on the hypothesis of the eccentric, it was the angle contained by the two lines drawn from the center of the sun to the center of the ecliptic, or of the world, and to the center of the eccentric; on the hypothesis of the epicycle, the angle made by the two lines drawn from the center of the ecliptic to the center of the epicycle and to the center of the sun. Very often, however, al-Battānī (as presently in what follows) and the other Arabs call this angle or this difference \emph{taʿdīl}, «equation»\PrNote{1}{213}{A word that Rudloff and Hochheim, al-Jaghmīnī pp. 238, 240, 248 and in many places, translate «Rectification».}, whence the present astronomical name equation of the center. By the name anomaly\PrNote{2}{213}{But when the moon and the other planets are concerned, al-Battānī almost always uses the word \AR{الحاصّة} \emph{al-ḥāṣṣa}, «the [motion] falling to [the planet]», as does al-Bīrūnī, \emph{India} (see Sachau's note in the translation, II, 363); others the word \AR{الخاصّة} \emph{al-khāṣṣa}, «the proper or peculiar [motion]».}, on the other hand, they denote, as the Greeks often did and the moderns always do, what would more rightly be called the \emph{argument of the anomaly} or the \emph{anomalistic motion}, that is, the arc of the eccentric or of the epicycle that the sun or the planet has run from the apogee to the given moment of time\PrNote{3}{213}{In present-day astronomy the angle that the radius vector makes with the major axis of the elliptical orbit is called the \emph{true anomaly}.}.

The greatest anomaly, or the greatest equation of the center of the sun, al-Battānī found to be 1° 59′ 10″\PrNote{4}{213}{The number 1° 58′ that is commonly given (Delambre p. 36, R. Wolf, \emph{Handbuch}, I, 447, § 206) is an error of the printed translation of Plato; see p. 44, note 3.}; the eccentricity 2\textsuperscript{\itshape p} 4 3/4′, the radius of the eccentric being taken as 60 parts\PrNote{5}{213}{If the radius is taken as one part, one finds $\frac{2^{p}\,4'\,45''}{60^{p}} = 0.034652766\ldots$; Ptolemy had found $\frac{2^{p}\,29'\,30''}{60^{p}} = 0.0415277\ldots$, but, to make the computation more convenient, he chose the fraction 1/24 = 0.04166.... It should be noted that the eccentricity on the hypothesis of the eccentric is nearly the same as \emph{twice} the eccentricity of Kepler's ellipse; so, if the numbers of the ancients are compared with the modern ones, they must be halved, and al-Battānī must be given the eccentricity 0.017326, Ptolemy 0.0207638... (or 0.02083....). For the ancients the eccentricity was the sine of the greatest equation of the center.}. According to Leverrier, who put the greatest equation of the center for the beginning of the year 1850 at 1° 55′ 18.31″ and the eccentricity of the solar (or rather the terrestrial) orbit at 0.016771063, the equation in the year 880 must have been 1° 58′ 2.85″, the eccentricity 0.017182700. — Other values of the equation adopted by authors older than al-Battānī or contemporary with him are these:

\Nal{214}{\small\LTab{p{115mm}l}{Hipparchus and Ptolemy (\emph{Almag.} III, 4, ed. Halma vol. I, pp. 188–190) & 2° 23′ \\
The Indian book entitled \emph{Sūrya-Siddhānta}, transl. Burgess and Whitney, p. 220, note (before the 5th or 6th century) & 2° 10′ 31″ \\
The astronomers of the caliph al-Maʾmūn, in the city of Baghdad, in the year 829 (Ibn Yūnus, introd., in Caussin p. 56)\PrMark{1} & 1° 59′ \\
The same, in the year 832, at Damascus (Ibn Yūnus, loc. cit.) & 1° 59′ 51″ \\
The three brothers Banū Mūsā ibn Shākir (Ibn Yūnus, ch. V, in Caussin pp. 150 and 152) & 2° 0′ 50″ \\
Aḥmad, one of the three, for the year 220 of Yazdajird, which began on 23 April 851 (Ibn Yūnus, loc. cit.) & 2° 0′ 8″ \\
Ḥabash, Berlin codex ff. 30r–32r & 1° 59′ 0″ \\
The family of the Banū Amājūr (Ibn Yūnus, ch. V, in Caussin p. 152) & 2° 0′ 50″ \\}}\PrText{1}{214}{This value was adopted in the \emph{Tested Tables}. Elsewhere Ibn Yūnus (ch. VI, in Caussin p. 232, and Delambre p. 93) wrongly puts this observation in the following year, that is, 199 of Yazdajird (which began on 28 Apr. 830), 215 H (which began on 27 Febr. 830).}

In the second half of the eleventh century al-Zarqālī, or Arzachel, was the first, it seems, who dared to profess a secular variation of the eccentricity and of the equation of the center; Peurbach (1423–1461) followed him in Europe. To the astronomers of the 16th and 17th centuries the decrease was not certain; Kepler, Longomontanus, Bullialdus and Riccioli denied it; Magini, Tycho Brahe, Snellius and Lansbergius affirmed it. Compare I. B. Riccioli, \emph{Almagestum novum, astronomiam veterem novamque complectens}, Bologna 1651, vol. I, pp. 158–159.

\ComPar{A28c}{c}{\Go{la-n44}{p. 44, ll. 29–37}.}{}

I. — \emph{The observation of the apogee of the sun} in the year 1194 of Dhū l-Qarnayn (which began on 1 Sept. 882).

He relates that he found the longitude of the apogee to be 82° 17′. In the computation he puts the arc 7° 43′ as corresponding to the sine 8\textsuperscript{\itshape p} 4′; so 90° − 7° 43′ = 82° 17′. But in al-Battānī's tables, ff. 176v–177r, the arc corresponding to the sine 8\textsuperscript{\itshape p} 4′ is about 7° 44′, so that the longitude of the apogee would be 82° 16′. Since the author, as we shall see elsewhere, gives all the apogees the motion of the precession of the equinoxes, or of the fixed stars, that is, 54″ 33‴ a year, those two apogees will be 82° 15′ 16″ and 82° 14′ 16″ for the year 1191, to which al-Battānī's tables are mostly referred.

I cannot settle the doubt. The number 82° 15′ is confirmed by the passage of ch. XXXIII, p. 72: «on the first day of the month Ādhār of the year 1191 of Dhū l-Qarnayn [= 1 March 880] the apogee of the sun was at about 22° 15′ of Gemini, that is, 82° 15′ from the beginning of Aries»; and in the following lines the same number is repeated twice, and, as I shall show in note \emph{d} on ch. XXXI, it is also drawn from Ibn al-Samḥ and al-Jaghmīnī. But at the end of ch. XLV, p. 114, he says that in the same year 1191 the apogee of Venus was «at 82° 14′, the apogee of the sun being as that of Venus»; and he gives this longitude, 82° 14′, to the apogee of Venus in the tables too, f. 217v. Likewise Ibn Yūnus (ch. V, Caussin p. 155) testifies that al-Battānī found the apogee of the sun at 22° 14′ of Gemini (82° 14′ from the beginning of Aries); and the same number, as regards Venus, is drawn from al-Bīrūnī, as I shall show in note \emph{d} on ch. XXXI. — But in this computation a difference of 1 minute was of very little consequence in those times\PrNote{2}{214}{Nor of any consequence in the computation of eclipses, in which the true longitude of the sun must be known. True longitude = mean longitude ± equation of the center; the equation of the center is found by entering the tables with the mean anomaly, which is the difference between the place of the apogee and the mean longitude. A change of 1 minute in the apogee (and so in the mean anomaly) brings into al-Battānī's equation of the center a change that is at most 2 seconds (when the mean anomaly is about 1° or 360°), and that becomes 0″ when the mean anomaly comprises 110° or 250°. [\emph{Translator:} With al-Battānī's eccentricity the change vanishes where the equation is greatest, at a mean anomaly of about 92° or 268°; at 110° and 250° it is about 0.65″.]}.

\Nal{215}[Al-Battānī's observation must be judged excellent, since the problem was a very difficult one at that time. By the formula \Gr{ω} = 280° 21′ 21.5″ − 61.6995″·\emph{t} + 0.0001823″·\emph{t}², with which Leverrier determines the longitude \Gr{ω} of the \emph{perigee} for \emph{t} Julian years before 1850\PrNote{1}{215}{But in his formula the hundredths of the seconds are not absolutely certain.}, the longitude of the \emph{apogee} of the sun in the year 884 must have been 83° 50′ 51″; al-Battānī found 82° 17′, that is, a number 1 1/2° smaller than the true one. But since the problem depends on very uncertain elements, it would be unjust to demand more subtlety in these matters from the ancient astronomers. — Schiaparelli.]

II. — \emph{The method of computing the longitude of the apogee of the sun.}

As he himself admits on p. 43, l. 11, al-Battānī follows the method of Ptolemy, which depends on knowing the equinoxes and the summer solstice, and also the length of the tropical year, from which the mean daily motion of the sun is derived. Let the mean motion of the sun in the spring of a given year be \emph{v}, in the following summer \emph{a}; the eccentricity of the orbit of the sun, or the greatest anomaly, is $FE = \sqrt{\overline{FS}^2 + \overline{ES}^2}$, where from al-Battānī's proof, with the radius of the eccentric = 60\textsuperscript{\itshape p} = \emph{R}, it is clear that \LDisp{}{$\displaystyle FS = \sin\Bigl[v - \Bigl(90^\circ + \frac{(v + a) - 180^\circ}{2}\Bigr)\Bigr] = \sin\frac{v - a}{2},$} \LDisp{}{$\displaystyle ES = \sin\frac{(v + a) - 180^\circ}{2} = -\cos\frac{v + a}{2}.$}\noindent{}We can therefore write: \LDisp{}{$\displaystyle \text{eccentricity} = FE = \sqrt{\sin^2\frac{v - a}{2} + \cos^2\frac{v + a}{2}}.$}\noindent{}The longitude of the apogee T is the arc AH, whose complement is the arc HB, or the angle FES. But plainly \LDisp{}{$\displaystyle \sin(90^\circ - \text{long. of the apogee}) = \sin FES = R\,\frac{ES}{FE},$}\noindent{}where the quantities ES, FE have just been computed.

This method of Ptolemy is also set out at length by al-Bīrūnī, \emph{Chron.}, pp. 183–85 of the text, 164–67 of the translation; afterwards he adds: «But when the \emph{moderns}\PrNote{2}{215}{\emph{Al-muḥdathūn}, that is, the astronomers who flourished in the time of al-Maʾmūn (813–833) and after.} had recognized that it is very difficult and almost impossible to determine the times of the solstices exactly, they preferred in their observations the points that mark the middles of the four seasons of the year, that is, the middles of the fixed signs [that is, 15° of Taurus, 15° of Leo, 15° of Scorpio, 15° of Aquarius]. The method, however, that my master Abū Naṣr Manṣūr ibn ʿIrāq\PrNote{3}{215}{On him see Suter, \emph{Die Mathematiker}, pp. 81–2, no. 186. — I think it very probable that the first part of this new solution is contained in the little work entitled «\emph{The computation of the eccentricity, from the royal Almagest of Abū Naṣr ibn ʿIrāq}», which is kept in London, in the library called the «Library of the India Office».}, a client of the caliph, found for solving this problem rests on knowing any three points of the ecliptic and on knowing the length of the solar year exactly. In my book entitled \emph{The request for testimony on the discrepancies in observations} I have shown that this method is as much better than the method of the modern astronomers as theirs is better than the method of the ancients»\PrNote{4}{215}{This whole passage of al-Bīrūnī on the apogee is also found edited, translated and explained in Sachau and Holetschek, \emph{Eine Berechnung der Entfernung des Sonnen-Apogäums von dem Frühlingspunkte bei Albîrûnî} (Sitzungsberichte der philos.-histor. Classe der k. k. Akad. der Wissenschaften zu Wien, 1876, vol. LXXXII, pp. 243–266).}. And in fact in this way points of the ecliptic can be chosen whose determination is easier than that of the solstices; it seems to be the same solution that Delambre proposed, \emph{Hist. de l’astron. ancienne}, vol. II, pp. 121–133. — Of the difficulty of measuring the time of the solstice I have already spoken on p. 212\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIV) add that, on Snellius's authority, Montucla says that al-Zarqālī, about 1070–80, used observations of the sun at both equinoxes and at any third point, or at any three points, to compute the longitude of the solar apogee: the method of which al-Bīrūnī speaks; the Addenda are translated with Part I's front matter.}.

\Nal{216}III. — \emph{The motion of the apogee of the sun.}

Delambre, p. 36, rightly denies that al-Battānī knew the \emph{proper} motion of the solar apogee, as Bailly and many others wrongly say; in fact, at the end of chapters XXXIII and XLIV, he gives the apogee of the sun only the motion of the other apogees and of the fixed stars, that is, the motion of precession.

Delambre, however, is wrong to wonder that al-Battānī did not compare his solar apogee with that of Hipparchus and Ptolemy (who have 65° 30′), and so derive a peculiar annual motion of the apogee of 25 seconds (by comparison with Ptolemy's apogee) or of 21 (with Hipparchus's). Al-Battānī understood very well that the Greek longitude of the solar apogee was of no use; for Ptolemy\PrNote{1}{216}{\emph{Almag.} III, 4 (ed. Halma vol. I, p. 184); likewise in the \emph{Hypotheses}, ed. Halma, Paris 1820, pp. 44–45. — Proclus, \emph{Hypotyposes}, ed. Halma, pp. 89–90 and 120, says that the astronomers found the apsides of the sun immovable, the apogee at 5 1/2° of Gemini (65° 30′) and the perigee at 5 1/2° of Sagittarius (245° 30′). But Proclus (5th century) also denies the precession of the equinoxes.}, though he gives the motion of precession to the fixed stars and to the apogees of the planets, thinks the apogee of the sun immovable, affirming that in the year 463 after the death of Alexander (139) he found it at the same longitude, 65° 30′, at which Hipparchus had found it about 265 years before! Theon himself, lastly (\emph{Tables manuelles}, ed. Halma, vol. I, p. 54), in the fourth century, always puts the apogee of the sun at 65° 30′\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIV) add here that Theon of Smyrna, in the first half of the second century, gives an anomalistic year of 365 1/2 days, so that the solar apogee would run round the whole zodiac in 1461 years; the Addenda are translated with Part I's front matter.}.

How, then, could al-Battānī derive from the statements of the Greeks the small proper motion of the solar apogee, which is 11.46″ a year and in the interval of 745 years from Ptolemy to al-Battānī reaches only 2° 22′ 18″? It is already of the greatest consequence that the Arabs declared false the opinion of the Greeks on the immobility of the solar apogee, and recognized that it shares in the motion of the precession of the equinoxes, by which the longitudes of the fixed stars increase. Al-Masʿūdī writes, \emph{al-Tanbīh}, p. 222: «The astrologers and astronomers of our time do not disagree with the sages of the Indians, the Chaldaeans, the Egyptians, the Greeks, the Romans and others in putting the apogee of the sun in the sign of Gemini; the disagreement among them concerns only its immobility and its motion, as we have said. Thābit ibn Qurra al-Ṣābiʾ al-Ḥarrānī\PrNote{2}{216}{He died in the month of Ṣafar 288 H (February 901); Suter, \emph{Die Mathematiker und Astronomen der Araber}, no. 66, pp. 34–38; M. Steinschneider, \emph{Thabit ben Korra, bibliographische Notiz} (in the Zeitschrift für Mathematik und Physik, vol. XVIII, 1873, pp. 331–338).} wrote an epistle to defend Hipparchus's opinion that the apogee of the sun moves, against what Ptolemy had said»\PrNote{3}{216}{See also the passage of al-Bīrūnī that I quoted on p. 208, ll. 11 ff.}. — Caussin, p. 234, relates the following after Ibn Yūnus: «Dans ce même chap. VIII, Ebn Iounis rapporte deux observations faites par les Perses, postérieurement à Ptolémée, qui ont servi à reconnoître le mouvement de l’apogée du soleil que Ptolémée croyoit immobile. Par la première de ces observations, qui remonte à l’an 470 environ, ère vulgaire, l’apogée du Soleil fut trouvé dans 17° 55′ des gémeaux; et par la seconde, 160 ans environ après, 630 ère vulgaire, dans 20° des gémeaux» («In this same chapter VIII, Ibn Yūnus reports two observations made by the Persians after Ptolemy, which served to recognize the motion of the apogee of the sun, which Ptolemy believed immovable. By the first of these observations, which goes back to about the year 470 of the common era, the apogee of the sun was found at 17° 55′ of Gemini; and by the second, about 160 years later, 630 of the common era, at 20° of Gemini»). — Ibn Ezra\PrNote{4}{216}{The passage is given in Hebrew and in German in Steinschneider, \emph{Zur Geschichte der Uebersetzungen aus dem Indischen ins Arabische} (in the Zeitschr. der deutsch. morgenländischen Gesellschaft, vol. XXIV, 1870, p. 356); but there the Hebrew \emph{gabhūt} is wrongly translated «Höhe», height, instead of «Apogäum», apogee.}, who died in the second half of the twelfth century, says in his preface to the Hebrew translation of the \emph{Foundations of the tables of al-Khwārizmī}, written by a certain Ibn al-Muthannā, that Ptolemy wrongly believed the apogee of the sun to be immovable, whose motion, equal to the motion of the fixed stars, «the learned men of Ishmael», that is, the Arabs, were the first to recognize\PrNote{5}{216}{See also the \emph{Astronomy} of Barhebraeus, pp. 25–26 of the text.}.

\Nal{217}Al-Masʿūdī, loc. cit., relates «that the Indians and others thought that the apogee of the sun moves 1° in every 100 years, so that it stays 3000 years in each sign of the zodiac and goes round the ecliptic in 36000 years»\PrNote{1}{217}{Al-Bīrūnī, \emph{Chron.}, p. 9 of the text, 11 of the translation: «These returns [of the sun to some point of the ecliptic] are equal according to Ptolemy, since he found no motion in the apogee of the sun. But according to the authors of [the Indian book] \emph{al-Sindhind} [= \emph{siddhānta}] and other moderns they are unequal, for their observations show that the apogee has a motion». What motion the Indians gave the apogee we shall see a little below.}. But al-Masʿūdī is gravely mistaken when he says that the Indians too ascribe to the apogee of the sun this motion of 1 degree in 100 years, or 36″ a year (which is the motion of precession according to Ptolemy). For the Indians do hold that the apogees of the sun and the planets move, but very slowly. In the book \emph{Sūrya-Siddhānta}, Burgess's translation, ch. I, st. 41–44, pp. 170–172, the apogee of the sun is said to complete its revolution in 11,162,790.7 years, that is, to run 1 minute in 516.8 years; Brahmagupta, on the other hand, and the Arabs who translated his \emph{Brahmasphuṭa-siddhānta} in the eighth century, say that the revolution is completed in 9,000,000 years, so that 1′ is run in 416.66... years\PrNote{2}{217}{Al-Bīrūnī, \emph{India}, ch. L, p. 209 (transl. vol. II, p. 16).}. When they imagined these things is not clear\PrNote{3}{217}{Thibaut says in his preface to the book \emph{The Pañchasiddhântikâ, the astronomical work of Varâha Mihira, edited with an english translation and introduction by G. Thibaut and M. Sudhâkara Dvivedî}, Benares 1889, p. XVIII: «The Pañchasiddhântikâ says nothing about the revolutions of the apogees of the sun and planets, and it hence is possible that the old Sûrya Siddhânta was not yet acquainted with the theory held, on entirely insufficient grounds, by the modern treatise, and modern Hindû astronomers in general, that the apogees of the sun and the planets perform a certain number of revolutions within a mahâyuga or kalpa. On the other hand it might be supposed that Varâha Mihira, although acquainted with that doctrine, yet confined himself to stating the places which the apogees occupied at his time, since so much is sufficient for the purposes of a karaṇa-writer». — From what al-Bīrūnī relates in the \emph{India}, ch. L, pp. 211–212 (transl. II, 18–19), he likewise seems to have found no motion of the apogees of the sun and the planets (the moon excepted) in the Indian book \emph{Pulisa-siddhānta}, written before the fifth century, nor in the Arabic work that Abū l-Ḥasan al-Ahwāzī drew from Indian sources.}; but without doubt they are dreams for which astronomical observations gave no foundation, as Burgess (and Whitney), loc. cit., and Thibaut, \emph{Astronomie, Astrologie und Mathematik} [\emph{der Inder}], Strassburg 1899, p. 33 (= Grundriss der indo-arischen Philologie, vol. III, part 9), rightly recognized\PrNote{4}{217}{[They made these revolutions extremely slow so that they could imagine all the celestial longitudes = 0° at a most remote epoch, which they took as the beginning of all times. — Schiaparelli.]}. — The Arabs, then, were the \emph{first} to establish that \emph{the motion of precession belongs to the apogee of the sun too}.

The \emph{proper} motion of the apogee, on the other hand, being very small, can be derived only from observations carried on over a very long space of time and with the help of the best instruments. So it is no wonder that the Arabs mostly did not know it; for the discrepancies, and very small ones, that appeared to them in the motion of the longitude of the apogee with respect to the motion of precession they necessarily put down to the fault of the observations, knowing that it is very difficult to measure the place of the solar apogee. Al-Zarqālī\PrNote{5}{217}{The Arzachel of the Latin writers of the Middle Ages; he lived in the eleventh century (Suter, \emph{Die Mathematiker und Astronomen der Araber}, no. 255, pp. 109–111). It is strange that so notable a passage of Aboul Hhassan (who took the proper motion of the apogee from al-Zarqālī) escaped those who have written the history of astronomy. [\emph{Translator:} The print has «the tenth century»; Nallino's Addenda et emendanda (Part II, p. XXIV) correct it to the eleventh.]}, however, on the evidence of Aboul Hhassan, ch. XII, p. 132, by comparing the observations of Ptolemy with al-Battānī's and his own, established that the apogee of the sun completes 1° in every 299 Roman years, that is, $12\frac{12}{299}''$ a year\footnote{The print has 11″ 12/299; Nallino's Addenda et emendanda (Part II, p. XXIV) correct it to 12″ 12/299, as 3600″ : 299 requires.}, which agrees wonderfully with the value 11.46″ accepted today; but he held that this motion takes place forward and backward alternately on the circumference of a small circle, because, as appears from his \emph{Toledan Tables}, the apogee seemed to have \Nal{218}advanced 16° 47′ in the 740 years from Ptolemy to al-Battānī, but to have gone back 4° 27′ in the 193 years from al-Battānī to al-Zarqālī. — The Jew Levi ben Gerson, or Leo de Balneolis (1288–1370), in his astronomy written in Hebrew, derived the motion of the apogee of the sun by diligently comparing his own observations with older ones as 1° in 43 2/3 years, that is, 1′ 19″ 39‴ $53.6^{\mathrm{IV}}$ a year\footnote{So in the print. 1° in 43 2/3 years makes 1′ 22″ 27‴ a year; and 1′ 19″ 40‴ less the precession of 54″ 33‴ leaves 25″ 7‴.}\PrNote{1}{218}{On the evidence of Augustinus Ricius, \emph{De motu octavae sphaerae}, Casale 1513; see also Delambre 381. — 43 2/3 years are 43 years 243\textsuperscript{\itshape d} 8\textsuperscript{\itshape h}; more precisely in the astronomy written (or translated?) in Latin by the same Leo de Balneolis, tract. I, ch. 58 (fol. 46v, col. \emph{a} of the Vatican Latin codex 3098): «Nos vero invenimus eam [that is, the aux or apogee of the sun] moveri per 1 g. 43 annis, 232 diebus, 6 horis et circa 46 minutis» («but we have found that it moves 1 degree in 43 years, 232 days, 6 hours and about 46 minutes»).}. And since he had accepted al-Battānī's annual precession of 54″ 33‴, he put the \emph{proper} motion of the apogee of the sun at 25″ 3‴. — Of the European astronomers, Kepler and Longomontanus were the first to distinguish the motion of the apogee of the sun from the motion of the fixed stars, that is, of precession; see I. B. Riccioli, \emph{Almagestum novum astronomiam veterem novamque complectens}, Bologna 1651, vol. I, pp. 157–58.

IV. — \emph{The longitude of the apogee of the sun} according to the astronomers older than al-Battānī or contemporary with him:

\Nal{219}{\small\LTab{p{120mm}l}{The Babylonians in the third century BC\PrMark{2} & 76° 35′ \\
All the Greeks from Hipparchus (about 125 BC) to Theon (4th century) and Proclus (5th century) & 65° 30′ \\
The first recension of the book \emph{Sūrya-Siddhānta}, before the 5th century, according to the \emph{Pañcasiddhāntikā}, Thibaut's translation, ch. IX, st. 7, p. 57 & 80° \\
The later \emph{Sūrya-Siddhānta}, transl. Burgess and Whitney, notes, pp. 171 and 487 & 77° 15′ \\
The book \emph{Romaka-siddhānta}, before the 5th century, in the \emph{Pañcasiddhāntikā}, ch. VIII, st. 2, p. 48 of the translation & 75° \\
Āryabhaṭa, writing in 499, according to Thibaut's preface to the \emph{Pañcasiddhāntikā}, p. XVIII & 78° \\
The Arabic book \emph{al-Sindhind}\PrMark{3}, on the evidence of Ibn Hibintā, ff. 1v and 2r & 77° 15′ \\
The tables called \emph{al-Shāh}\PrMark{4}, on the evidence of Ibn Hibintā, f. 2r, and of al-Masʿūdī, \emph{al-Tanbīh}, p. 222 & 80° \\
The astronomers of al-Maʾmūn, in the city of Baghdad, in the year 198 of Yazdajird, 214 H (829), on the evidence of Ibn Yūnus, introd., in Caussin p. 56\PrMark{5} & 82° 39′ \\
The same, at Damascus, in the year 201 of Yazdajird, 217 H (832), on the evidence of Ibn Yūnus, loc. cit. & 82° 1′ 37″ \\
The three brothers Banū Mūsā ibn Shākir computed that the apogee was in the first year of Yazdajird (which began on 16 June 632), as Ibn Yūnus relates, ch. V, Caussin 150 & 80° 44′ 19″ \\
Aḥmad, one of the three, in the year 220 of Yazdajird (which began on 23 Apr. 851), on the evidence of Ibn Yūnus, loc. cit., and ch. VIII (in Delambre, p. 99) & 84° 33′ \\
The family of the Banū Amājūr (Ibn Yūnus ch. V, Caussin p. 152) & 83° 35′ \\
Mufliḥ ibn Yūsuf, a client of that family (Ibn Yūnus, loc. cit.) & 84° 5′ \\}}\PrText{2}{218}{According to F. X. Kugler, \emph{Die babylonische Mondrechnung}, Freiburg i. B. 1900, p. 90. The numbers have been reduced to our movable ecliptic; on the fixed ecliptic of the Babylonians they were 79° 49′.}\PrText{3}{218}{It was the translation, made in the eighth century, of the work that the Indian Brahmagupta wrote in 628 and called \emph{Brahma-sphuṭa-siddhānta}. The longitude of the apogee is as in the later Sūrya-Siddhānta. — Al-Masʿūdī, \emph{al-Tanbīh} pp. 221–222, says that those who followed the method of the Sindhind put the apogee of the sun at 77° 55′ 14″ in the first year of the Hijra.}\PrText{4}{218}{Ibn Rusta also mentions them, p. 162, ll. 3–17, from which it is clear that, at least in the Arabic recension, they referred the celestial motions to the first year of Yazdajird (16 June 632). Without doubt they are what other Arabs call the \emph{tables of al-Shahriyār}, for \emph{shāh} and \emph{shahriyār} mean «king» in Persian; at the end of the eighth century, or the beginning of the ninth, Abū l-Ḥasan ʿAlī ibn Ziyād al-Tamīmī had translated them from Persian; see \emph{Kitāb al-Fihrist}, p. 241, l. 5, and 244, l. 29; \emph{Hamzae Ispahanensis Annalium libri X}, edited by J. M. E. Gottwaldt, St Petersburg–Leipzig 1844–1848, vol. I, pp. 200 and 201; Haji Khalfa, \emph{Lexicon bibliographicum et encyclopaedicum}, edited and translated by G. Flügel, Leipzig–London 1835–58, vol. III, p. 566, no. 6952. In al-Bīrūnī, \emph{Chron.}, p. 6 of the text and of the translation, the name is \emph{Tables of the Shahriyārān al-Shāh}. In the time when Abū Maʿshar (d. 886) wrote, they were very widespread among the Arabs, as appears from Ibn Rusta, loc. cit.; the astrologer Māshāʾallāh (d. about 815) relied on them, on the evidence of Ibn Hibintā, f. 224r. [Perhaps the Arabic translation of the Pehlevi book «Tables of Shatro-ayār», which Mānūshchihar mentions in his second epistle (about 880), in E. W. West, \emph{Pahlavi texts translated}, vol. IV, Oxford 1892, p. XLVII = The sacred books of the East, vol. XXXVII. — Schiaparelli.]}\PrText{5}{218}{So for the year of the Hijra (which began on 15 July 622), having computed a precession of 3° 9′ 1″ in 214 Arab years, they put the longitude of the apogee at 79° 30′. This is the value adopted in their \emph{Tested Tables} and by Ḥabash, f. 28r. — Al-Masʿūdī, \emph{al-Tanbīh} p. 222, wrongly writes that this observation was in the year 217 H.}

To these may be added the two \emph{Persian} observations (?) which, taken from the work of Ibn Yūnus, I reported on p. 209, note 2; the later, of about the year 630, gave 80°, like the tables \emph{al-Shāh} (translated into Arabic from Pehlevi, or middle Persian) and the first \emph{Sūrya-Siddhānta}.

\ComPar{A28d}{d}{\Go{la-n46}{p. 46}, l. 7.}{}

I have kept the length of the line EF as it is in the Escorial codex and in Plato's translation, namely 61\textsuperscript{\itshape p} 48′ 35″. More exactly it was\footnote{The print has (3472.5″)² for (3742.5″)², whose square follows.} \LDisp{}{$\displaystyle EF = \sqrt{EM^2 + FM^2} = \sqrt{(61^{p}\,48'\,2'')^2 + (1^{p}\,2'\,22\tfrac{1}{2}'')^2} =$} \LDisp{}{$\displaystyle = \sqrt{(222\,482'')^2 + (3742.5'')^2} = \sqrt{49\,498\,240\,324^{\mathrm{IV}} + 14\,006\,306.25^{\mathrm{IV}}} =$} \LDisp{}{$\displaystyle = \sqrt{49\,512\,246\,630.25^{\mathrm{IV}}} = 222\,513.47\ldots'' = 61^{p}\,48'\,33.47''.$}

\ComPar{A28e}{e}{\Go{la-n46}{p. 46, ll. 25–26}.}{}

The length of the line EG is given as in the codex and in Plato, namely 58\textsuperscript{\itshape p} 12′ 34″; but on p. 47, l. 32, the codex more rightly has 32″ for the seconds. For\footnote{The print has 43 911 798 625.25 for the sum, 43 911 798 630.25.} \LDisp{}{$\displaystyle EG = \sqrt{KG^2 + EK^2} = \sqrt{(1^{p}\,2'\,22\tfrac{1}{2}'')^2 + (58^{p}\,11'\,58'')^2} =$} \LDisp{}{$\displaystyle = \sqrt{(3742.5'')^2 + (209\,518'')^2} = \sqrt{14\,006\,306.25^{\mathrm{IV}} + 43\,897\,792\,324^{\mathrm{IV}}} =$} \LDisp{}{$\displaystyle = \sqrt{43\,911\,798\,630.25^{\mathrm{IV}}} = 209\,551.4\ldots'' = 58^{p}\,12'\,31.4''.$}

\ComPar{A28f}{f}{\Go{la-n48}{p. 48, ll. 2–16}.}{}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (212.00,210.00);
\draw[line width=0.83pt] (127.48,121.79) circle[radius=73.67];  % the circle ABC about E
\draw[line width=0.84pt] (127.39,47.68) circle[radius=32.77];  % the epicycle about A
\draw[line width=0.90pt] (54.69,112.59) circle[radius=32.89];  % the epicycle about B
\draw[line width=0.77pt] (127.40,14.92) -- (127.57,195.46);  % HC through M, A and E
\draw[line width=0.74pt] (127.40,18.98) -- (142.70,18.71);  % MF
\draw[line width=0.64pt] (142.70,18.71) -- (127.42,48.09);  % FA
\draw[line width=0.71pt] (142.70,18.71) -- (127.65,121.91);  % FE
\draw[line width=0.84pt] (22.02,108.79) -- (127.65,121.91);  % QE through B, K and P
\draw[line width=0.73pt] (54.53,112.70) -- (82.47,94.98);  % BG
\draw[line width=0.70pt] (82.47,94.98) -- (79.30,115.90);  % GK
\draw[line width=0.75pt] (82.47,94.98) -- (127.65,121.91);  % GE
\draw[line width=0.91pt,line cap=round] (78.33,173.45)--(79.91,171.87) (81.19,170.67)--(82.31,169.34) (83.63,168.13)--(85.11,166.45) (86.62,164.82)--(87.91,163.43) (89.47,161.85)--(90.30,160.97) (91.79,159.46)--(93.02,158.13) (94.41,156.67)--(95.74,155.33) (97.01,153.96)--(98.25,152.65);
\draw[line width=0.91pt,line cap=round] (99.51,151.41)--(100.73,150.08) (102.14,148.54)--(103.50,147.11) (104.86,145.79)--(106.58,143.99) (107.89,142.62)--(109.36,141.05) (110.72,139.64)--(112.01,138.25) (113.31,136.93)--(114.89,135.23) (116.19,133.93)--(117.77,132.23) (119.00,130.93)--(120.42,129.44);
\draw[line width=0.91pt,line cap=round] (121.73,128.17)--(122.97,126.85) (124.11,125.62)--(125.26,124.57) (129.42,119.91)--(130.56,118.73) (131.82,117.46)--(133.44,115.92) (134.45,114.82)--(135.22,114.00) (136.46,112.71)--(137.55,111.49) (138.64,110.38)--(139.96,109.02) (141.19,107.79)--(142.37,106.39);
\draw[line width=0.91pt,line cap=round] (143.59,105.27)--(144.77,103.87) (145.94,102.70)--(147.30,101.27) (148.52,99.99)--(149.71,98.74) (150.98,97.46)--(152.12,96.29) (153.38,94.90)--(154.74,93.47) (156.14,92.02)--(157.50,90.59) (158.80,89.22)--(160.41,87.55) (161.79,86.12)--(163.15,84.68);
\draw[line width=0.91pt,line cap=round] (164.32,83.46)--(165.93,81.79) (167.10,80.65)--(168.24,79.33) (169.51,77.96)--(171.11,76.40) (172.50,75.01)--(174.03,73.39) (175.03,72.34)--(176.44,70.82);
\node at (126.84,8.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{7.14pt}{H}};
\node at (144.38,12.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.49pt}{F}};
\node at (120.93,23.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.38pt}{7.14pt}{M}};
\node at (122.39,53.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.48pt}{A}};
\node at (185.13,65.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.07pt}{7.61pt}{T}};
\node at (64.38,75.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.45pt}{7.01pt}{I}};
\node at (84.95,88.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{8.21pt}{G}};
\node at (15.88,109.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{7.42pt}{Q}};
\node at (49.45,117.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{7.60pt}{B}};
\node at (76.83,121.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.62pt}{7.48pt}{K}};
\node at (91.07,122.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.64pt}{7.38pt}{P}};
\node at (133.08,124.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.48pt}{7.15pt}{E}};
\node at (206.44,124.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.40pt}{7.27pt}{D}};
\node at (71.92,181.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.53pt}{6.90pt}{N}};
\node at (127.15,203.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.51pt}{C}};
\end{tikzpicture}}

To compute the \emph{equation of the center}.

The geometrical constructions of pp. 46–47 are taken from \emph{Almag.} III, 5 (ed. Halma vol. I, pp. 190–199); al-Battānī's formula, on the other hand, is not in Ptolemy: \LDisp{}{$\displaystyle \sin(\text{eq. of the center}) = \frac{R\,\frac{e\sin m}{R}}{\sqrt{\bigl(\frac{e\sin m}{R}\bigr)^2 + \bigl(\frac{e\cos m}{R} + 60^{p}\bigr)^2}},$}\noindent{}where \emph{e} is the eccentricity or, on the hypothesis of the epicycle, the radius of the epicycle\PrNote{1}{219}{In parts of the radius of the eccentric or of the orbit (= 60\textsuperscript{\itshape p}).}; \emph{m} the arc of the anomaly, that is, the arc of the eccentric or of the epicycle that the star has run from the apogee to the given moment of time. The rule is very easily derived from the constructions of Ptolemy and al-Battānī. \Nal{220}On the hypothesis of the epicycle, where the equation of the center = the angle HEF, \LDisp{}{$\displaystyle \sin HEF : MF = \sin FME : EF, \quad\text{that is,}\quad \sin(\text{eq. of the center}) : MF = \sin 90^\circ : EF,$}\noindent{}and since sin 90° = \emph{R}, \LDisp{}{$\displaystyle \sin(\text{eq. of the center}) = R\,\frac{MF}{EF}.$} \LDisp{1)}{$\displaystyle EF = \sqrt{\overline{MF}^2 + (AE + AM)^2} = \sqrt{\overline{MF}^2 + (60^{p} + AM)^2}.$} \LDisp{}{$\displaystyle AM : AF = \sin AFM : \sin AMF = \cos HAF : R,$}\noindent{}whence $AM = \frac{AF \times \cos HAF}{R} = \frac{e\cos m}{R}$. \LDisp{}{$\displaystyle MF : AF = \sin HAF : \sin AMF,$}\noindent{}whence $MF = \frac{AF \times \sin HAF}{R} = \frac{e\sin m}{R}$. Let these values of the lines AM, MF be put into 1); there will result \LDisp{}{$\displaystyle EF = \sqrt{\Bigl(\frac{e\sin m}{R}\Bigr)^2 + \Bigl(\frac{e\cos m}{R} + 60^{p}\Bigr)^2},$}\noindent{}which is the denominator of al-Battānī's formula.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (228.00,167.30);
\draw[line width=1.10pt] (92.27,88.85) circle[radius=77.08];  % the eccentric about H
\draw[line width=1.05pt] (139.34,89.32) circle[radius=77.11];  % the concentric about E
\draw[line width=0.99pt] (15.19,88.85) -- (216.46,89.25);  % FC through A, H, E and G
\draw[line width=0.97pt] (19.51,114.30) -- (133.89,74.96);  % ML through H
\draw[line width=0.95pt] (19.51,114.30) -- (139.11,89.14);  % ME through B
\draw[line width=0.80pt] (133.89,74.96) -- (139.11,89.14);  % LE
\draw[line width=0.84pt] (92.37,89.00) -- (164.83,114.52);  % HD through S
\draw[line width=0.78pt] (139.11,89.14) -- (134.01,103.70);  % ES
\draw[line width=0.91pt] (139.11,89.14) -- (194.31,143.40);  % EK through D
\node at (133.60,68.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.90pt}{8.09pt}{L}};
\node at (55.98,82.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.16pt}{7.84pt}{A}};
\node at (89.44,83.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.97pt}{7.61pt}{H}};
\node at (174.35,83.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.20pt}{8.21pt}{G}};
\node at (143.07,83.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.93pt}{7.74pt}{E}};
\node at (222.56,89.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.54pt}{7.98pt}{C}};
\node at (8.57,89.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.25pt}{7.85pt}{F}};
\node at (131.11,110.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.08pt}{7.86pt}{S}};
\node at (170.46,112.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.63pt}{7.51pt}{D}};
\node at (28.22,117.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.75pt}{7.84pt}{M}};
\node at (200.87,145.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.95pt}{7.84pt}{K}};
\node at (59.60,111.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.36pt}{8.20pt}{B}};
\end{tikzpicture}}

Similarly on the hypothesis of the eccentric: \LDisp{}{$\displaystyle \sin(\text{eq. of the center}) = \sin LME = R\,\frac{LE}{ME},$} \LDisp{}{$\displaystyle LE = HE\,\frac{\sin LHE}{R} = HE\,\frac{\sin FHM}{R} = \frac{e\sin m}{R},$} \LDisp{}{$\displaystyle LH = HE\,\frac{\cos LHE}{R} = HE\,\frac{\cos FHM}{R} = \frac{e\cos m}{R},$} \LDisp{}{$\displaystyle ME = \sqrt{\overline{LE}^2 + (HL + 60^{p})^2} \quad\text{etc.}$}\noindent{}Had he known the use of tangents, he would have found more simply, on the hypothesis of the epicycle, \LDisp{}{$\displaystyle \tan(\text{eq.}) = \tan HEF = R\,\frac{MF}{60^{p} + AM} = R\,\frac{e\sin m}{60^{p}R + e\cos m},$}\noindent{}and on the hypothesis of the eccentric \LDisp{}{$\displaystyle \tan(\text{eq.}) = \tan LME = R\,\frac{LE}{60^{p} + HL} = R\,\frac{e\sin m}{60^{p}R + e\cos m}.$}\noindent{}In all these formulas the eccentricity or the radius of the epicycle, that is, \emph{e}, is in \emph{sixtieth} parts of the radius of the eccentric or of the orbit, which is supposed to comprise 60\textsuperscript{\itshape p}. But if the radius of the eccentric or of the orbit is taken as 1\textsuperscript{\itshape p}, and \emph{e} is expressed in its \emph{decimal} parts, as is our custom (that is, if e/60 is put for the \emph{e} of the Greeks and of al-Battānī), plainly 1 must be written everywhere for 60\textsuperscript{\itshape p}.

\ComPar{A28g}{g}{\Go{la-n48}{p. 48, ll. 17–20}.}{}

\emph{The radii of the epicycles} of the moon and the five planets. The correction of the numbers is easy, for these radii are the sines of the greatest equation of the center (at the mean distance from the earth, if the five planets are concerned). Let the greatest equations (the mean ones for the planets) and their sines be taken from al-Battānī's tables; there will result:

\Nal{221}{\small\LTab{lllllll}{\emph{Planet} & \begin{tabular}[b]{@{}c@{}}\emph{Greatest equation}\\\emph{(mean for}\\\emph{the planets)}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Its sine}\\\emph{(radius of}\\\emph{the epicycle)}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Errors}\\\emph{of the codex}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Errors}\\\emph{of Plato}\end{tabular} & \emph{Ptolemy} & \emph{al-Farghānī} \\
\midrule
Moon & 5° 1′ 0″ & 5\textsuperscript{\itshape p} 15′ & 6\textsuperscript{\itshape p} & — & 5\textsuperscript{\itshape p} 15′ & 6 1/3\textsuperscript{\itshape p} \\
Saturn & 6° 13′ & 6\textsuperscript{\itshape p} 29′ 50″ & — & 7″ & 6\textsuperscript{\itshape p} 30′ & 6 1/2\textsuperscript{\itshape p} \\
Jupiter & 11° 3′ & 11\textsuperscript{\itshape p} 30′ & — & add. 5″ & 11\textsuperscript{\itshape p} 30′ & 11 1/2\textsuperscript{\itshape p} \\
Mars & 41° 9′ & 39\textsuperscript{\itshape p} 27′ 22″ & 19\textsuperscript{\itshape p} 25′ & 55′ & 39\textsuperscript{\itshape p} 30′ & 39 1/2\textsuperscript{\itshape p} \\
Venus & 45° 59′ & 43\textsuperscript{\itshape p} 9′ & — & 44\textsuperscript{\itshape p} 9′ 5″ & 43\textsuperscript{\itshape p} 10′ & 43 1/6\textsuperscript{\itshape p} \\
Mercury & 22° 2′ & 22\textsuperscript{\itshape p} 30′ 30″ & 29\textsuperscript{\itshape p} & — & 22\textsuperscript{\itshape p} 30′ & 22 1/2\textsuperscript{\itshape p} \\}}

From the reading of the codex and of Plato it seems that al-Battānī wrongly wrote the radius of the epicycle of Mars as 39\textsuperscript{\itshape p} 25′ 22″ for 39\textsuperscript{\itshape p} 27′ 22″; or perhaps \AR{كه}, 25, is a copyists' error for \AR{كز}, 27. — In the other planets he kept Ptolemy's numbers\PrNote{1}{221}{In al-Farghānī the radius of the lunar epicycle is 6 1/3\textsuperscript{\itshape p}, both in Golius's edition (ch. XVI, p. 65) and in the Latin translation printed at Nuremberg (1537, fol. 16v). I have followed this edition in setting down the radius of the epicycle of Mars; Golius's edition gives 39 1/6\textsuperscript{\itshape p}.}.

The astronomers of the caliph al-Maʾmūn in the \emph{Tested Tables} (on the evidence of Ibn Yūnus, ch. VI, Caussin pp. 234–236) and Ḥabash, ff. 35r ff., have the mean equations of the planets as al-Battānī does, and the greatest equation of the moon as 5°, leaving out the minute. Ibn Yūnus, loc. cit., changed only a little the mean equation of Venus (46° 25′) and of Mercury (22° 24′).

\setcounter{footnote}{0}\ComHead{On chapter 29}{A29}{}{On chapter 29}

\ComPar{A29a}{a}{\Go{la-n48}{p. 48, ll. 33–37}.}{}

Like Ptolemy, all the Arab astronomers known to me count the day from noon. Sédillot, however (from chapter I or III of Ibn Yūnus, which are unpublished?), p. 228 of the translation of Oloug Beg, says that Yaḥyā ibn Abī Manṣūr, the chief author of the \emph{Tested Tables}, began the day at midnight, like Hipparchus; on the evidence of al-Bīrūnī, \emph{Chron.} p. 6 of the text and of the translation, the author of the tables of the \emph{Shahriyārān al-Shāh}, of which I have already spoken on p. 218, note 4, did the same.

\ComPar{A29b}{b}{\Go{la-n49}{p. 49, ll. 8–13}.}{}

[\emph{The equation of time.} — In al-Battānī's theory of this equation some things are worth noting. In those times (and still today, nearly) the greatest retardation of the sun with respect to its mean motion came about 20° of Aquarius, the greatest advance a little after the beginning of Scorpio. This is what al-Battānī means by the words «\emph{the place of the diminution is at about 2/3 of Aquarius}» etc. Astronomers today have defined mean time so that it holds the middle place between the oscillations of the solar motion, and so that the correction to be applied to true time to find mean time (that is, the equation of time) is sometimes additive and sometimes subtractive. Ptolemy did otherwise; \Nal{222}like Theon after him in the \emph{Handy Tables} (see Delambre, \emph{Histoire de l’astronomie ancienne}, Paris 1817, vol. II, pp. 630–632), he determined the course of mean time so that it agreed with true time when true time had advanced more than in all the other parts of the year, that is, at the beginning of Scorpio. Then the two times agree; in all the other parts of the year true time will lag behind mean time, and the correction to be applied to it to find the true time, that is, the \emph{equation of time}, will always be additive. Its greatest amount therefore fell at 20° of Aquarius, as is gathered from the table of this equation that Delambre gives after Ptolemy and Theon, \emph{Astr. anc.}, II, 632.

Al-Battānī, on the other hand, for what reason I do not well know, supposes that mean and true time agree when true time is at its greatest retardation, that is, at 20° of Aquarius; for this is what the words mean, «\emph{by this day-and-night} [20° of Aquarius] \emph{compute the other days-and-nights of the year in this book}». Plainly, then, in all the other parts of the year true time will \emph{precede} mean time; the correction, or equation, will always be subtractive, and will reach its greatest amount near the beginning of Scorpio, as appears from the table, vol. II, p. 64. Both ways lead to the same result; but Ptolemy's mean time \emph{precedes} al-Battānī's mean time by the whole greatest equation, which Ptolemy makes 33\textsuperscript{\itshape m} 30\textsuperscript{\itshape s}, al-Battānī 31\textsuperscript{\itshape m} 12\textsuperscript{\itshape s}. For Ptolemy's mean time agrees with true time when true time is at its greatest advance, al-Battānī's when true time is at its greatest retardation. So al-Battānī, to make his astronomical tables comparable with Ptolemy's when both are entered with the same argument of time, had to increase all his epochs of the celestial motions by as much as those motions amount to in the interval of 31\textsuperscript{\itshape m} 12\textsuperscript{\itshape s}. Such a correction is negligible in all the motions of the planets; for the sun it is a little more than 1′; for the moon, however, it reaches 18′. In this way at least it can be understood to some extent why he says below (ll. 28–29) \emph{that he added 18′ to the mean longitude of the moon in his tables}. When al-Battānī's mean time is 0\textsuperscript{\itshape h} 0\textsuperscript{\itshape m} 0\textsuperscript{\itshape s}, Ptolemy's reaches 0\textsuperscript{\itshape h} 32\textsuperscript{\itshape m} 12\textsuperscript{\itshape s}\footnote{So in the print; the whole greatest equation given above is 33\textsuperscript{\itshape m} 30\textsuperscript{\itshape s} in Ptolemy and 31\textsuperscript{\itshape m} 12\textsuperscript{\itshape s} in al-Battānī.}. It also follows that the tables of Ptolemy and of al-Battānī, as regards the equation of time, cannot be compared directly with each other; for in the one the equation is nothing when in the other it is greatest. Had al-Battānī built his table on the elements that Ptolemy used, the sum of the two equations would always be 33\textsuperscript{\itshape m} 30\textsuperscript{\itshape s}; but this sum is always slightly different, since al-Battānī's equation rests on somewhat different elements (another obliquity of the ecliptic, another eccentricity of the solar orbit, another length of the tropical year). — Schiaparelli.]

It is worth reporting here what Delambre, p. 98, relates from ch. III of Ibn Yūnus: «Il [Ibn Yūnus] compte cinq méthodes différentes pour calculer l’équation du tems. La première est celle de Ptolémée. Théon nous l’a expliquée de façon à ne rien laisser à désirer. La seconde est celle des auteurs des Tables qui commencent par le point de l’écliptique où l’équation est nulle. Suivant la troisième, on commence par le point où l’équation est soustractive (et sans doute la plus grande); dans la quatrième, on commence la Table au point où l’équation est additive; enfin, dans la cinquième, on commence au point équinoxial du printemps. Toutes ces méthodes au fond n’en sont qu’une» («He [Ibn Yūnus] counts five different methods of computing the equation of time. The first is Ptolemy's; Theon has explained it to us so as to leave nothing to be desired. The second is that of the authors of the tables that begin with the point of the ecliptic where the equation is nothing. By the third, one begins with the point where the equation is subtractive (and doubtless greatest); in the fourth, the table is begun at the point where the equation is additive; lastly, in the fifth, one begins at the vernal equinoctial point. All these methods are at bottom only one»)\footnote{Nallino's Addenda et emendanda (Part II, pp. XXIV–XXV) show from Muḥammad ibn Abī Bakr al-Fārisī that the fifth method is that of Yaḥyā ibn Abī Manṣūr and the authors of the \emph{Tested Tables}, who began from the beginning of Aries; they are translated with Part II.}.

Ḥabash, f. 16v, follows Ptolemy's usage.

\ComPar{A29c}{c}{\Go{la-n49}{p. 49, ll. 15} ff.}{}

[«\emph{The given mean place of the sun}» here means the initial mean place; «\emph{the other mean place}», the mean place that the sun has reached at that time. Plainly, as in the \emph{Almagest}, the problem is to correct a given interval of true time so as to know the interval of mean time corresponding to it. — Schiaparelli.]

The rules are set out not very clearly both by Ptolemy, \emph{Almag.} III, 8 (ed. Halma vol. I, pp. 207–210), and by al-Battānī; far better in the commentary of Theon, which Delambre reports in his notes on that passage of the Almagest (ed. Halma, vol. I, p. 28 of the notes). \Nal{223}They can be described briefly in this way. Let a given interval of true time between \emph{t} and \emph{t′} be converted into an interval of mean time. For each of the times \emph{t} and \emph{t′} let the mean and the true longitudes be derived from the tables of the sun; the difference between the two mean longitudes will be the arc of the ecliptic run in mean motion, the difference between the two true longitudes the arc described in true motion. Let the intervals of right ascension that correspond to those two arcs of the ecliptic be taken; there will come out the arcs of the equator that measure the mean time and the true time between \emph{t} and \emph{t′}. The difference of these two arcs of the equator, turned into parts of an equal hour, will be the correction of true time by which mean time is found, that is, the equation of time; it will be added to the unequal, or true, time when the equatorial arc of the latter is shorter than the mean one, or subtracted from the unequal time when its arc is longer than the mean one. The given interval will come out expressed in mean, or equinoctial, days-and-nights.

«Suivant les modernes», says Delambre, loc. cit., «l’\emph{équation} du temps est l’excès de la longitude moyenne sur \emph{l’ascension droite vraie}, et cet excès converti en temps à raison de 15° par heure, est l’\emph{équation} du temps, qui sert à convertir le temps vrai en temps moyen. Ce procédé est au fond le même que celui de Ptolémée, à la réserve que le précepte de Ptolémée donne la différence de deux \emph{équations} du temps, au lieu que la règle moderne ne donne qu’une seule \emph{équation}. Avec nos tables d’\emph{équation du temps} nous corrigerions séparément les deux temps donnés, et nous prendrions la différence des deux temps corrigés, qui seroit l’intervalle exprimé en temps moyens» («According to the moderns, the equation of time is the excess of the mean longitude over the true right ascension, and this excess, turned into time at 15° to the hour, is the equation of time, which serves to convert true time into mean time. This procedure is at bottom the same as Ptolemy's, except that Ptolemy's rule gives the difference of two equations of time, whereas the modern rule gives only one equation. With our tables of the equation of time we would correct the two given times separately and take the difference of the two corrected times, which would be the interval expressed in mean time»).

Tannery, \emph{Recherches sur l’astronomie ancienne}, Paris 1893, p. 178, says that the Ptolemaic method prevailed until Tycho Brahe. See Riccioli, \emph{Alm. novum}, I, 177–78.

\ComPar{A29d}{d}{\Go{la-n49}{p. 49, ll. 25–34}.}{}

[The wording of this passage is very obscure. First he means that \emph{in the method he used the mean time will always be less than the time that the place of the sun indicates}, that is, than true time; this is clear from what I said in note \emph{b}, pp. 221–22. — He then adds that \emph{this will be so for a very long time}, until \emph{the motion of the solar apogee} arising from precession \emph{has} perceptibly \emph{changed the course of the part of that equation that comes from the anomaly of the solar motion}. — Then he speaks of the 18 minutes by which he increased the longitude of the moon at the epoch of the tables, whose cause I explained in note \emph{b}, p. 222. — Lastly, confirming what precedes, he indicates that the equation of his table must \emph{always be subtracted} from true time to give mean time, and \emph{added} to mean time to find true time.

The words «\emph{at the end of a long space of time, in which the variation of the apogee of the sun, which we have found on the ecliptic, will grow; so that what comes from the inequality of the motion of the sun will change}» point to two discoveries of great importance. The one, which I have already mentioned, is that \emph{the equation of time changes slowly over the years with the secular motion of the apogee}; the other, discussed in note \emph{c} on ch. XXVIII (pp. 216–219), is that \emph{Ptolemy's opinion of the unchanging distance of the solar apogee from the equinox is false}. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 30}{A30}{}{On chapter 30}

\ComPar{A30a}{a}{\Go{la-n50}{p. 50} – p. 51, l. 27.}{}

Everything so far is taken from \emph{Almag.} V, 2 (ed. Halma vol. I, pp. 288–292). The figure and the proof of p. 51, however, which are corrupt in the codex and in Plato, I have easily healed in the translation with very small changes, under Schiaparelli's guidance. The figure of the codex and of Plato is this:

\Nal{224}\LFig{\begin{tikzpicture}[x=0.9878pt,y=-0.9878pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (203.00,213.86);
\draw[line width=1.42pt] (110.08,104.11) circle[radius=83.11];  % the circle about F through B and D
\draw[line width=1.39pt] (110.02,121.26) circle[radius=83.11];  % the circle about E
\draw[line width=1.36pt] (110.06,104.36) circle[radius=65.51];  % the eccentric about F
\draw[line width=1.33pt] (110.18,37.88) circle[radius=32.01];  % the epicycle about A
\draw[line width=1.44pt] (44.86,100.15) circle[radius=31.83];  % the epicycle about M
\draw[line width=1.31pt] (110.45,169.81) circle[radius=31.85];  % the epicycle about P
\draw[line width=1.34pt] (109.74,5.88) -- (110.38,204.37);  % the vertical line from the top of the upper epicycle to C
\draw[line width=1.42pt] (65.46,15.89) -- (110.17,121.38);  % from above H to E
\draw[line width=1.28pt] (110.01,38.24) -- (80.06,50.59);  % AH
\draw[line width=1.46pt] (14.80,89.68) -- (110.17,121.38);  % HME
\draw[line width=1.45pt] (13.15,97.35) -- (110.06,104.62);  % GMRF
\draw[line width=1.50pt] (5.57,139.34) -- (117.03,120.58);  % NKEL
\draw[line width=1.12pt] (44.66,99.81) -- (50.93,131.71);  % MK
\draw[line width=1.41pt] (37.71,205.65) -- (110.17,121.38);  % from below H to E
\draw[line width=1.29pt] (86.05,148.35) -- (110.36,169.87);  % HP
\draw[line width=1.30pt] (110.06,104.62) -- (117.03,120.58);  % FL
\node at (114.54,32.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.58pt}{7.68pt}{A}};
\node at (75.52,55.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.91pt}{6.98pt}{H}};
\node at (115.00,74.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.04pt}{6.77pt}{G}};
\node at (8.95,85.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.03pt}{7.34pt}{H}};
\node at (51.00,93.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.99pt}{6.98pt}{M}};
\node at (80.70,94.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.42pt}{6.93pt}{R}};
\node at (6.99,102.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{6.66pt}{G}};
\node at (114.19,100.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.73pt}{7.69pt}{F}};
\node at (31.54,111.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.82pt}{7.33pt}{B}};
\node at (198.41,110.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{6.88pt}{D}};
\node at (121.77,119.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{6.63pt}{L}};
\node at (114.89,125.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.11pt}{6.40pt}{E}};
\node at (47.15,138.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.46pt}{7.68pt}{K}};
\node at (114.49,142.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{6.19pt}{G}};
\node at (12.47,143.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.49pt}{7.33pt}{N}};
\node at (79.90,145.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.14pt}{6.75pt}{H}};
\node at (114.30,174.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.37pt}{6.98pt}{P}};
\node at (113.92,197.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.43pt}{6.60pt}{S}};
\node at (110.52,210.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.12pt}{5.72pt}{C}};
\end{tikzpicture}}

[While what is read on pp. 52–54 agrees well enough with the doctrine of the \emph{Almagest}, the figure and the proof of p. 51 (as the codex and Plato have them) are false and contrary to what is set out afterwards and to the figure of p. 53. Plainly the writer of the archetype from which the Escorial codex and Plato's codex arose, having drawn the figure carelessly, foolishly tried to fit the proof to it. — What the circle may be that has its center at F and passes through B and D cannot be understood; it is wholly useless. But a point of the greatest consequence in Ptolemy's theory is missing, which is marked in the corrected figure with the letter F′; it is as far from the earth E as the center F of the eccentric is on the opposite side, and it shows the true direction of the apogee H of the epicycle, from which the computation of the arc GH is derived. Instead of F′ the center of the eccentric itself is considered, and by the two lines FM, EM an arc GH is defined which is falsely supposed to be the arc GH of the figure of p. 53. There is a similar error in the proof. When small corrections are made on p. 51, ll. 13–18, al-Battānī's text is well restored. — Schiaparelli.]

\ComPar{A30b}{b}{\Go{la-n51}{p. 51, l. 36} – p. 52, l. 10.}{}

All the numbers are taken from the \emph{Almagest}, as I have noted in their place. For the 5° 1′ of the simple inequality the authors of the \emph{Tested Tables} (see Ibn Yūnus ch. VI, Caussin p. 232) and Ḥabash, ff. 35r ff., adopted only 5°.

[The simple inequality at its greatest amount (5° 1′) is the \emph{least} value of the greatest equation on the epicycle; the greatest is, according to Ptolemy, 7° 40′. The mean comes out 6° 20 1/2′; such would be the greatest equation of the center of the moon if the second inequality, which we call the \emph{evection}, did not exist. Today the mean value is put at 6° 18′, the second inequality at ± 1° 16′; so according to Ptolemy 5° 1′, 6° 20 1/2′, 7° 40′; according to the moderns 5° 2′, 6° 18′, 7° 34′. — Schiaparelli.]

The third inequality, which we call the \emph{variation}, was unknown before Tycho Brahe; some wrongly said that Abū l-Wafāʾ (d. 388 H, which began on 2 Jan. 998) had already found it, as Carra de Vaux has sufficiently shown, \emph{L’Almageste d’Aboû ’l-Wéfa al-Bûzdjâni}, pp. 434–471 (in the Journal Asiatique, 8th series, vol. 19, 1892). But in the tables of Ptolemy (and of the Arabs), as Tannery first noticed, \emph{Rech. sur l’astr. ancienne}, p. 214, besides the term 1° 19′ 30″ sin (2 [{☾} − {⊙}] − \emph{m}), that is, besides the evection\PrNote{1}{224}{By the sign {☾} I denote the mean longitude of the moon, by {⊙} the mean longitude of the sun, by \emph{m} the mean anomaly of the moon.}, there is also a term 18′ sin 2 ({☾} − {⊙}), which is nearly half the variation. See also Carra de Vaux, p. 470.

\ComPar{A30c}{c}{\Go{la-n53}{p. 53, ll. 18–20}.}{}

[The words printed in italics seem to me interpolated. Al-Battānī had made the computation before, $42'\,38'' = 60'\,\frac{1^\circ\,53'}{2^\circ\,40'}$; now, as if it were something new and wonderful, we are taught that $2^\circ\,40' = 1^\circ\,53'\,\frac{60'}{42'\,38''}$. \Nal{225}Having made this computation (which gives 2° 39′ for 2° 40′), our interpolator, not knowing what this number is, looks for it in the sixth column of the table and finds it under the argument 110°, which has nothing to do with this problem; entangled in his own error, he changes 110° into 120°, to get back to Ptolemy's number, which measures the angle AEM, that is, the mean anomaly of the eccentric. But in the table something entirely different corresponds to the number 120°. Plainly the author of these lines understood nothing of this computation, and he cannot possibly be al-Battānī. — Schiaparelli.]

\ComPar{A30d}{d}{\Go{la-n54}{p. 54, ll. 19–30}.}{}

[\emph{The lunar tables.} — When al-Battānī's tables are compared with Ptolemy's, what the author relates appears true. To the motion of the moon in longitude he added the correction that he had already applied before (ch. XXVII, p. 42) to the motion of the sun, so that the mean elongation ({☾} − {⊙}) remains as in Ptolemy. The anomalistic motion too is unchanged.

Ptolemy's motion of the node, or of the latitude\PrNote{1}{225}{The motion in latitude in al-Battānī is the sum of the motion in longitude and the motion of the node.}, he says he found diminished by 27′ in the interval of about 750 years between him and Ptolemy. Comparing the tables of the two, I find al-Battānī's motion in latitude smaller than Ptolemy's indeed, but not by exactly that amount; it is quite certainly gathered that al-Battānī diminished the motion in latitude by exactly three minutes in a century, which in 750 years makes 22 1/2′ instead of 27′. — The number 27′ of the codex and of Plato is, however, certain, for it is confirmed by what is related in ll. 28–30. If a correction of 27′ appeared in 750 years, in the roughly 1200 years that had elapsed since the era of Dhū l-Qarnayn the correction will be $27' \times \frac{1200}{750} = 43.2'$. These are the 3/4 of a degree by which, as al-Battānī says, the motion in latitude had to be diminished from the epoch of the era to «\emph{this our time}», before the epochs of that motion, noted in the last column of vol. II, p. 72, were computed.

It may seem strange to some that al-Battānī found a correction of the motion in latitude (or of the motion of the node) of only 27 minutes (22 1/2′ in the tables) in 750 years, when in this space of time the correction of the motion in longitude had come to no less than 4° 31′. The matter is explained thus. The ancient astronomers referred the motion of the moon in longitude to the motion of the sun, using the epochs of observed eclipses; so whatever error affected the motion of the sun affected the motion of the moon in the same interval of time. But the motion of the sun (or the length of the year) depended on observations of the equinoxes, each of which could give an error \emph{of several hours}, indeed \emph{of days}. — The motion of the nodes of the moon, on the other hand, was found from the position of the moon with respect to the nodes in the same eclipses; and this position could easily be determined within \emph{a few minutes of arc} from the magnitude of the eclipses observed.

I add a comparison of the lunar tables of Ptolemy, al-Battānī and Hansen\PrNote{2}{225}{[Whose numbers are taken from the \emph{Monthly Notices of the Royal Astronomical Society}, vol. XV, p. 7. — Schiaparelli.]}:

{\small\LTab{lrrrr}{ & \begin{tabular}[b]{@{}c@{}}\emph{Inclination}\\\emph{of the}\\\emph{lunar orbit}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Mean motion}\\\emph{in longitude}\\\emph{in 100}\\\emph{Roman years}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Mean motion}\\\emph{in anomaly}\\\emph{in 100}\\\emph{Roman years}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Mean motion}\\\emph{in latitude}\\\emph{in 100}\\\emph{Roman years}\end{tabular} \\
\midrule
\textbf{Ptolemy} & 5° 0′ & 307° 21′ 37″ & 198° 29′ 56″ & 82° 2′ 43″ \\
\textbf{al-Battānī} & 5 0 & 307 57 46 & 198 29 56 & 81 59 43 \\
\textbf{Hansen} & 5 8 2/3 & 307 53 40 & 198 50 38 & 82 2 40 \\}}

\Nal{226}Al-Battānī, then, determined the motion in longitude much better than Ptolemy; he kept the inclination of the orbit and the motion in anomaly unchanged; he corrected the motion in latitude less well. But in this motion Hansen's number is not so certain that the comparison can be made safely. — Schiaparelli.]

The astronomers of the caliph al-Maʾmūn had already found, in the \emph{Tested Tables} (see Ibn Yūnus ch. VI, Caussin p. 232), a motion in longitude better than Ptolemy's, but they had put the motion of the node too small. The lunar motions in a Persian year of 365 days (without intercalation) are these:

{\small\LTab{@{}llll@{}}{ & \begin{tabular}[b]{@{}c@{}}\emph{Mean motion}\\\emph{in longitude}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Mean motion}\\\emph{in anomaly}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Mean motion}\\\emph{of the node}\end{tabular} \\
\midrule
Ptolemy\PrMark{1} & 129° 22′ 46″ 13‴ $50^{\mathrm{IV}}\,32^{\mathrm{V}}\,30^{\mathrm{VI}}$ & 88° 43′ 7″ 28‴ $41^{\mathrm{IV}}\,13^{\mathrm{V}}\,55^{\mathrm{VI}}$ & 19° 20′ 0″ 58‴ $53^{\mathrm{IV}}\,52^{\mathrm{V}}\,25^{\mathrm{VI}}$ \\
\emph{Tested Tables} & 129 23 5 51 & 88 43 7 28 41 & 19 19 33 40 \\
Ḥabash & 129 23 6 & 88 43 7 & 19 19 39 \\
al-Battānī & 129 23 8 & 88 43 7 & 19 20 37\footnotemark{} \\}}\PrText{1}{226}{These numbers, computed to the sixths, are in \emph{Almag.} IV, 3 (ed. Halma vol. I, pp. 222–25, and the tables, pp. 226–237). The motion of the node is not given there, but it is drawn at once by taking the mean motion in longitude from the mean motion in latitude.}\footnotetext{Al-Battānī's motion of the node in 365 days is 19° 19′ 38″ in Schiaparelli's computation of the fourth eclipse (p. 231), which takes it from his tables, and the motions in 100 Roman years in the table above likewise make it smaller than Ptolemy's; the 19° 20′ 37″ printed here is 59″ greater.}

\ComPar{A30e}{e}{\Go{la-n54}{p. 54, l. 33}.}{}

«\emph{And it ends beyond the sphere of Mercury}». — In this very chapter, p. 61, he computes that the shadow of the earth, when the sun is at its greatest geocentric distance, extends 254 2/3 earth radii beyond the center of the earth. In chapter L, pp. 120–121, he finds

{\small\LTab{lr}{the nearest distance of Mercury & 64 1/6 earth radii \\
the farthest distance of Mercury and the nearest distance of Venus & 166 earth radii \\
the farthest distance of Venus & 1070 earth radii \\}}

Hence it follows that in al-Battānī's system of the heavens the shadow of the earth passes beyond the sphere of Mercury and enters the sphere of Venus itself.

\ComPar{A30f}{f}{\Go{la-n55}{p. 55, l. 15}.}{}

[Mercury and Venus are never seen in opposition to the sun; hence it is understood at once why neither planet can fall into the shadow of the earth. — Schiaparelli.]

\ComPar{A30g}{g}{\Go{la-n56}{p. 56, ll. 9–21}.}{}

\emph{The first eclipse} (of the sun), observed on 8 Āb (August) 1202 of Dhū l-Qarnayn, 891, at 1\textsuperscript{\itshape h} 7 1/2\textsuperscript{\itshape m}, in the city of al-Raqqa\PrNote{2}{226}{From astronomical observations made in 1836 Chesney established the longitude of the city as 39° 3′ 57″ E of Greenwich and the latitude as 35° 55′ 35″ N; the place of observation was the north-west corner of the ruins of the palace once built by the caliph Hārūn al-Rashīd. [\emph{Translator:} The print has 1835; Nallino's Addenda et emendanda (Part I, p. LXXIV) correct it to 1836.]}. It bears the number 4995 in Oppolzer, \emph{Canon der Finsternisse} (Denkschriften der k. Akad. der Wissenschaften zu Wien, Mathem. Cl., vol. LII, 1887). \Nal{227}Halley, in the dissertation cited on p. 56, note 2, tried to clear the elements of all these eclipses of the countless errors of the editions of Plato, having collected the roots of the mean motions, corrected as far as was possible, from chapters XXVII, XXVIII and XXX. He restored much successfully; but he indicated only the emendations, leaving out the computations by which he had found them.

[To correct the numbers of the codex and of Plato properly, the author's computations must be repeated from his own tables and hypotheses. First, al-Battānī says that the time of the true conjunction preceded the apparent conjunction, that is, the middle of the eclipse, by about an eighth of an hour (see p. 56, ll. 16–17); it follows that the time of the true conjunction was 1\textsuperscript{\itshape h} 0\textsuperscript{\itshape m} after noon. Further, there is no doubt that al-Battānī's time, given in seasonal hours in the observation, is \emph{true} time, not \emph{mean}. With the sun at 19° of Leo, al-Battānī's table (vol. II, p. 63) gives the equation of days-and-nights 3° 16′ = 13\textsuperscript{\itshape m} 4\textsuperscript{\itshape s}, to be subtracted; hence the mean time of the true, or geocentric, conjunction is 0\textsuperscript{\itshape h} 47\textsuperscript{\itshape m} after noon, leaving out a few seconds of time, which are wholly negligible in this matter. The computation, then, taken from the volume of tables, pp. 72–83, is as follows:

{\small\LTab{lrrrr}{\emph{Mean motions} & \emph{Mean long. {⊙}} & \emph{Mean long. {☾}} & \emph{Mean anom. {☾}} & \emph{Asc. node {☾}} \\
\midrule
Dhū l-Qarnayn 1191 & 342° 48′ 50″ & 165° 40′ 17″ & 108° 20′ 0″ & 176° 23′ 0″ \\
+ 11 years & 359 21 47 & 9 35 37 & 282 2 11 & 212 42 13 \\
Tammūz (July) & 150 48 17 & 215 59 20 & 198 56 33 & 8 6 6 \\
+ 8 days & 7 53 7 & 105 24 40 & 104 31 12 & 0 25 25 \\
+ 30 minutes & 0 1 14 & 0 16 28 & 0 16 20 & 0 0 4 \\
+ 15 minutes & 0 0 37 & 0 8 14 & 0 8 10 & 0 0 2 \\
+ 2 minutes & 0 0 5 & 0 1 6 & 0 1 5 & 0 0 0 \\
\midrule
 & 140° 53′ 57″ & 137° 5′ 42″ & 334° 15′ 31″ & 37° 36′ 50″ \\
 &  &  &  & 137° 5′ 42″ \\
\midrule
mean motion in lat. {☾} &  &  &  & 174° 42′ 32″ \\}}

{\small\LTab{@{}lrlrl@{}}{\emph{a}) \textbf{Sun}\PrMark{1}: &  &  &  &  \\
mean long. & 140° 53′ 57″ & mean long. {⊙} & 140° 53′ 57″ &  \\
apogee 1202 & 82 25 0 & equation {⊙} & − 1 39 37 &  \\
mean anomaly {⊙} & 58° 28′ 57″ & true long. {⊙} & 139° 14′ 20″ &  \\
\emph{b}) \textbf{Moon}: &  &  &  &  \\
mean long. & 137° 5′ 42″ & mean long. {☾} & 137° 5′ 42″ &  \\
mean long. {⊙} & 140 53 57 & simple equation & + 2 5 48 &  \\
elongation {☾} − {⊙} & 3 48 15 & true long. {☾} & 139° 11′ 30″ &  \\
double elong.: 2 ({☾} − {⊙}) & 7° 36′ 30″ &  &  &  \\
mean anomaly {☾} & 334° 15′ 31″ & mean motion in lat. {☾} & 174° 42′ 32″ &  \\
equation of the anomaly & − 1 5 24 & simple equation & + 2 5 48 &  \\
true anomaly {☾} & 333° 10′ 7″ & true motion in lat. & 176° 48′ 20″ &  \\
 &  & dist. of {☾} from the node & 3° 11′ 40″ & at the true conj. \\
 &  & subtract for 1/8 hour & 4 8 &  \\
 &  & dist. of {☾} from the node & 3° 7′ 32″ & at the app. conj. \\
 &  & true lat. {☾} & + 0° 16′ 18″ & at the app. conj. \\}}\PrText{1}{227}{With the longitude of the apogee computed as 82° 15′ in the year 1191 of Dhū l-Qarnayn; see note \emph{c} on ch. XXVIII (p. 214).}

\Nal{228}I have gathered the elements of the eclipse derived in this way in column I of the small table set out below; but we could not use them for our purpose. For al-Battānī did not take the longitude of the moon from his tables; rather, he supposed, as was certain from the observation, that the true longitudes of the sun and the moon were equal. So for the moon he took 139° 14′ instead of the 139° 11′ 30″ that the tables gave. Column II of the following table shows the numbers that al-Battānī must have found from this hypothesis of his; it will now be proper to compare them with the numbers of the codex and of Plato, set out in columns III and IV. Halley's emendations, mentioned above, have also been added in column V.

{\small\LTab{>{\raggedright\arraybackslash}p{50mm}rrrrr}{ & \emph{Col. I} & \emph{Col. II} & \emph{Esc. codex} & \emph{Plato} & \begin{tabular}[b]{@{}c@{}}\emph{Halley's}\\\emph{corr.}\end{tabular} \\
\midrule
Mean longitude of the sun & 140° 53′ 57″ & 140° 53′ 57″ & 140° 54′ & 140° 54′ & … \\
True longitude of the sun & 139 14 20 & 139 14 20 & 139 14 & 139 14 & … \\
Mean longitude of the moon & 137 5 42 & 137 8 32 & \emph{134} 7 & 137 \emph{50} & 137° 6′ \\
True longitude of the moon & 139 11 30 & 139 14 20 & 139 14 & 139 14 & … \\
True anomaly of the moon & 333 10 7 & 333 12 57 & \emph{332} \emph{57} & \emph{332} \emph{57} & 333 7 \\
Mean motion in lat. of the moon & 174 42 32 & 174 45 22 & 174 43 & 174 43 & … \\
True motion in lat. of the moon & 176 48 20 & 176 51 10 & 176 51 & 176 \emph{11} & 176 51 \\
True latitude of {☾} at the middle of the eclipse & 0 16 18 & 0 16 12 & 0 16 & 0 16 & … \\
True motion in lat. of {☾} at the middle of the eclipse & 176 52 25 & 176 55 15 & 176 55 & \emph{177} \emph{11} & 176 55 \\}}

Leaving aside small differences of one or two minutes, the comparison of column II with the numbers of the Escorial codex proves beyond all doubt that two corrections must be made in the codex, namely \AR{قلز} 137° for \AR{قلد} 134° in the mean longitude of the moon, and \AR{سلج~يج} 333° 13′ for \AR{سلب~نز} 332° 57′ in the true anomaly of the moon. — The corrupt numbers of the codex and of Plato are printed in italic, or sloping, type. — Schiaparelli.]

\ComPar{A30h}{h}{\Go{la-n56}{p. 56, l. 22} – p. 57, l. 9.}{}

\emph{The second eclipse} (of the sun), observed on 22 Kānūn II 1212 of Dhū l-Qarnayn, that is, 22 January 901, at about 20 1/3\textsuperscript{\itshape h} in the city of Antioch\PrNote{1}{228}{According to M. Hartmann's map, \emph{Karte des Liwa Haleb}, 1 : 220 000 (in the Zeitschrift der Gesellschaft für Erdkunde zu Berlin, vol. XXIV, 1894), the longitude of the city is 36° 8 2/3′ E of Greenwich, the latitude 36° 11′ 52″ N.}. — In Oppolzer's canon it bears the number 5016.

[The noon of which al-Battānī speaks is certainly \emph{true} noon, that is, the culmination of the sun\PrNote{2}{228}{[The ancient astronomers knew only one \emph{noon}, namely the one that divides the natural day in the \emph{middle}, and that was therefore called \Gr{μεσημβρία}, or \emph{midday}. — Schiaparelli.]}. At Antioch, then, the \emph{true} time of the observation was 20\textsuperscript{\itshape h} 20\textsuperscript{\itshape m}; in the city of al-Raqqa it was 20\textsuperscript{\itshape h} 30\textsuperscript{\itshape m}, or a little more, as al-Battānī has it. Hence the \emph{mean} time at al-Raqqa is found to be 20\textsuperscript{\itshape h} 29\textsuperscript{\itshape m}, since the equation of days-and-nights for the eighth degree of Aquarius is found to be 15′ = 1\textsuperscript{\itshape m} (see the tables in vol. II, p. 61). He says, moreover, that the true conjunction took place 50\textsuperscript{\itshape m} later; so the mean time of that conjunction was 21\textsuperscript{\itshape h} 19\textsuperscript{\itshape m} for the meridian of al-Raqqa, or a little more. For this reason the computations will have to be made for 21\textsuperscript{\itshape h} 20\textsuperscript{\itshape m}.

\Nal{229}{\small\LTab{lrrrr}{\emph{Mean motions} & \emph{Mean long. {⊙}} & \emph{Mean long. {☾}} & \emph{Mean anom. {☾}} & \emph{Asc. node {☾}} \\
\midrule
Dhū l-Qarnayn 1211 & 343° 0′ 0″ & 299° 15′ 50″\footnotemark{} & 148° 1′ 59″ & 203° 11′ 23″ \\
Kānūn I & 301 36 34 & 71 58 41 & 37 53 5 & 16 12 10 \\
+ 22 days & 21 41 3 & 289 52 51 & 287 25 47 & 1 9 55 \\
+ 20 hours & 0 49 17 & 10 58 49 & 10 53 15 & 0 2 39 \\
+ 1 hour & 0 2 28 & 0 32 56 & 0 32 40 & 0 0 8 \\
+ 1/3 hour & 0 0 49 & 0 10 59 & 0 10 53 & 0 0 3 \\
\midrule
 & 307° 10′ 11″ & 312° 50′ 6″ & 124° 57′ 39″ & 220° 36′ 18″\footnotemark{} \\
 &  &  &  & 312 50 6 \\
\midrule
mean motion in lat. {☾} &  &  &  & 173° 26′ 24″ \\}}\footnotetext{The print has 299° 15′ 30″; the computation of the fourth eclipse below has 299° 15′ 50″ for the same year, and the sum 312° 50′ 6″ is made with it.}\footnotetext{The print has 220° 36′ 10″; the motions of the node add up to 220° 36′ 18″, with which the motion in latitude, 173° 26′ 24″, is made.}

{\small\LTab{@{}lrlrl@{}}{\emph{a}) \textbf{Sun}: &  &  &  &  \\
mean long. & 307° 10′ 11″ & mean long. {⊙} & 307° 10′ 11″ &  \\
apogee & 82 34 0 & equation {⊙} & + 1 25 40 &  \\
mean anom. {⊙} & 224° 36′ 11″ & true long. {⊙} & 308° 35′ 51″ &  \\
\emph{b}) \textbf{Moon}: &  &  &  &  \\
mean long. {☾} & 312° 50′ 6″ & mean long. {☾} & 312° 50′ 6″ &  \\
mean long. {⊙} & 307 10 11 & simple equation & − 4 14 0 &  \\
elongation {☾} − {⊙} & 5 39 55 & true long. {☾} & 308° 36′ 6″ &  \\
double elongation & 11° 19′ 50″ &  &  &  \\
mean anomaly {☾} & 124° 57′ 39″ & mean motion in lat. {☾} & 173° 26′ 24″ &  \\
equation of the anomaly & + 1 41 0 & simple equation & − 4 14 0 &  \\
 & 126° 38′ 39″ & true motion in lat. {☾} & 169° 12′ 24″ &  \\
 &  & dist. of {☾} from the node & 10° 47′ 36″ & at the true conj. \\
 &  & add for 50\textsuperscript{\itshape m} & 27 33 &  \\
 &  & dist. of {☾} from the node & 11° 15′ 9″ & at the app. conj. \\
 &  & true lat. {☾} & 0° 58′ 25″ & at the app. conj. \\}}

The elements of the eclipse found by this computation are entered in column I of the following table. The true longitudes of the sun and the moon differ from each other by only a few seconds; it is therefore plain that the time of the true conjunction derived from the observation agrees very well with al-Battānī's tables. Al-Battānī, however, put the true longitude of both bodies at 308° 35′, that is, about one minute less; accepting this hypothesis, I have tried to restore his computations in column II. Lastly, in the three following columns I have added the numbers of the codex, of Plato and of Halley for comparison.

{\small\LTab{>{\raggedright\arraybackslash}p{50mm}rrrrr}{ & \emph{Col. I} & \emph{Col. II} & \emph{Esc. codex} & \emph{Plato} & \emph{Halley} \\
\midrule
Mean longitude of the sun & 307° 10′ 11″ & 307° 9′ 20″ & 307° 9′ & 307° 9′ & … \\
Mean longitude of the moon & 312 50 6 & 312 49 0 & 312 49 & 312 49 & … \\
True longitude of the sun & 308 35 51 & 308 35 0 & 308 35 & 308 35 & … \\
True longitude of the moon & 308 36 6 & 308 35 0 & 308 35 & 308 35 & … \\
True anomaly of the moon & 126 38 39 & 126 37 33 & 126 \emph{32} & \emph{156} \emph{55} & 126° 35′ \\
Mean motion in lat. of the moon & 173 26 24 & 173 25 18 & 173 25 & 173 \emph{55} & 173 25 \\
True motion in lat. of the moon & 169 12 24 & 169 11 18 & \emph{199} 11 & 169 \emph{41} & 169 11 \\
The same at the middle of the eclipse & 168 44 51 & 168 43 45 & \emph{198} 45 & 168 45 & … \\
True latitude of the moon & 0 58 25 & 0 58 29 & 0 59 & 0 59 & … \\}}

The errors of the codex, then, are: in the anomaly of the moon \AR{لب} 32′ for \AR{لز} 37′; in the true motion in latitude of the moon \AR{قضط} 199° for \AR{قصط} 169°; in the true motion in latitude of the moon at the middle of the eclipse \AR{قضح} 198° for \AR{قصح} 168°. — Schiaparelli.]

\ComPar{A30i}{i}{\Go{la-n57}{p. 57, ll. 10–20}.}{\Nal{230}}

\emph{The third eclipse} (of the moon), observed on 23 Tammūz 1194 of Dhū l-Qarnayn, that is, 23 July 883, very little more than 8 equinoctial hours after noon, in the city of al-Raqqa. It bears the number 3232 in Oppolzer's canon.

[With the sun at 4° 2′ of Leo, the equation of days-and-nights is found to be 3° 4′, or 12\textsuperscript{\itshape m} 16\textsuperscript{\itshape s}, to be subtracted; hence the true time\footnote{So in the print. Subtracting the equation from the observed true time gives the mean time, as for the other three eclipses; the table on p. 232 gives 7\textsuperscript{\itshape h} 48\textsuperscript{\itshape m} as the mean time of this eclipse.} of the middle of the eclipse, which is also that of the true opposition, is very little more than 7\textsuperscript{\itshape h} 48\textsuperscript{\itshape m}. Entering al-Battānī's tables with this time, I obtained numbers everywhere smaller than al-Battānī's. But weighing the matter more attentively, I saw that the word \emph{very little} can be interpreted so that 7\textsuperscript{\itshape h} 55\textsuperscript{\itshape m} may rather be taken instead of 7\textsuperscript{\itshape h} 48\textsuperscript{\itshape m}.

{\small\LTab{lrrrr}{\emph{Mean motions} & \emph{Mean long. {⊙}} & \emph{Mean long. {☾}} & \emph{Mean anom. {☾}} & \emph{Asc. node {☾}} \\
\midrule
Dhū l-Qarnayn 1191 & 342° 48′ 50″ & 165° 40′ 17″ & 108° 20′ 0″ & 176° 23′ 0″ \\
+ 3 years & 359 17 19 & 28 9 24 & 266 9 22 & 57 58 53 \\
Ḥazīrān (June) & 120 14 58 & 167 31 14 & 153 55 40 & 6 27 37 \\
+ 23 days & 22 40 11 & 303 3 26 & 300 29 41 & 1 13 5 \\
+ 7 hours & 0 17 15 & 3 50 35 & 3 48 38 & 0 0 56 \\
+ 55 minutes & 0 2 16 & 0 30 11 & 0 30 0 & 0 0 7 \\
\midrule
 & 125° 20′ 49″ & 308° 45′ 7″ & 113° 13′ 21″ & 242° 3′ 38″ \\
mean long. {☾} &  &  &  & 308° 45′ 7″ \\
\midrule
mean motion in lat. {☾} &  &  &  & 190° 48′ 45″ \\}}

{\small\LTab{@{}lrlr@{}}{\emph{a}) \emph{Sun}: &  &  &  \\
mean long. & 125° 20′ 49″ & mean long. {⊙} & 125° 20′ 49″ \\
apogee & 82 17 42 & equation & − 1 19 17 \\
mean anom. & 43° 3′ 7″ & true long. {⊙} & 124° 1′ 32″ \\
\emph{b}) \emph{Moon}: &  &  &  \\
mean long. {☾} & 308° 45′ 7″ & mean long. {☾} & 308° 45′ 7″ \\
mean long. {⊙} & 125 20 49 & simple equation & − 4 43 43 \\
elongation {☾} − {⊙} & 183 24 18 &  & 304 1 24 \\
double elongation & 6° 48′ 36″ &  & 180 \\
 &  & true long. of the \emph{shadow} & 124° 1′ 24″ \\
mean anom. {☾} & 113° 13′ 21″ & mean motion in lat. {☾} & 190° 48′ 45″ \\
equation of the anom. & + 1 0 17 & simple equation & − 4 43 43 \\
true anom. {☾} & 114° 13′ 38″ & true motion in lat. {☾} & 186° 5′ 2″ \\
 &  & latitude {☾} & − 0° 31′ 52″ \\}}

From this is derived the computation of the first column of the following table; there follow the numbers of the codex, of Plato and of Halley:

\Nal{231}{\small\LTab{>{\raggedright\arraybackslash}p{50mm}rrrr}{ & \emph{Col. I} & \emph{Esc. codex} & \emph{Plato} & \emph{Halley} \\
\midrule
Mean longitude of the sun & 125° 20′ 49″ & 125° 21′ & 125° \emph{51}′ & 125° 21′ \\
True longitude of the sun & 124 1 32 & 124 2 & 124° \emph{5} & 124 1 \\
Mean longitude of the moon & 308 45 7 & 308 45 & 308 45 & … \\
True longitude of the \emph{shadow} & 124 1 24 & 124 2 & 124 \emph{5} & … \\
Mean anomaly of the moon & 113 13 21 & 113 \emph{0} & \emph{93} \emph{0} & 113 8 \\
True anomaly of the moon & 114 13 38 & 114 \emph{9} & \emph{94} \emph{10} & 114 10 \\
Mean motion in lat. of the moon & 190 48 45 & 190 49 & 190 49 & … \\
True motion in lat. of the moon & 186 5 2 & 186 5 & 186 5 & … \\
Southern latitude of the moon & 0 31 52 & 0 32 & 0 32 & … \\}}

In the mean anomaly of the moon I think the minutes have dropped out, for in place of \AbjadZero{} 0′ one must read \AR{يج} 13′. In the true anomaly one must read \AR{قيد~يج} 114° 13′, or \AR{قيد~يد} 114° 14′, instead of \AR{قيد~ط} 114° 9′. — Schiaparelli.]

\ComPar{A30k}{k}{\Go{la-n57}{p. 57, ll. 21–32}.}{}

I. — \emph{The fourth eclipse} (of the moon), observed at Antioch on 2 Āb 1212 of Dhū l-Qarnayn, that is, 2 August 901, 15 1/3\textsuperscript{\itshape h} after noon (in true time), or 15 1/3\textsuperscript{\itshape h} + 1/4\textsuperscript{\itshape h} if the time is reduced to the meridian of the city of al-Raqqa. It is number 3261 in Oppolzer's canon.

[With the sun at 14° 36′ of Leo, the equation of days-and-nights comes to 3° 10′, to be subtracted, or 13\textsuperscript{\itshape m}. Hence follows the mean time in the city of al-Raqqa, namely 15\textsuperscript{\itshape h} 22\textsuperscript{\itshape m}; the computations may be made for this moment of time.

{\small\LTab{lrrrr}{\emph{Mean motions} & \emph{Mean long. {⊙}} & \emph{Mean long. {☾}} & \emph{Mean anom. {☾}} & \emph{Asc. node {☾}} \\
\midrule
Dhū l-Qarnayn 1211 & 343° 0′ 0″ & 299° 15′ 50″ & 148° 1′ 59″ & 203° 11′ 23″ \\
+ 1 year & 359 45 46 & 129 23 8 & 88 43 7 & 19 19 38 \\
Tammūz (July) & 150 48 17 & 215 59 20 & 198 56 33 & 8 6 6 \\
+ 2 days & 1 58 17 & 26 21 10 & 26 7 48 & 0 6 21 \\
+ 15 hours & 0 36 58 & 8 14 7 & 8 9 56 & 0 1 59 \\
+ 22 minutes & 0 0 54 & 0 12 5 & 0 11 59 & 0 0 3 \\
\midrule
 & 136° 10′ 12″ & 319° 25′ 40″ & 110° 11′ 22″ & 230° 45′ 30″ \\
 &  &  &  & 319 25 40 \\
\midrule
mean motion in lat. {☾} &  &  &  & 190° 11′ 10″ \\}}

{\small\LTab{@{}lrlr@{}}{\textbf{a}) \textbf{Sun}: &  &  &  \\
mean long. & 136° 10′ 12″ & mean long. & 136° 10′ 12″ \\
apogee & 82 33 12 & equation & − 1 33 59 \\
mean anom. & 53° 37′ 0″ & true long. & 134° 36′ 13″ \\
\textbf{b}) \textbf{Moon}: &  &  &  \\
mean long. {☾} & 319° 25′ 40″ & mean long. {☾} & 319° 25′ 40″ \\
mean long. {⊙} & 136 10 12 & simple equation & − 4 48 57 \\
elongation & 183 15 28 & true long. {☾} & 314° 36′ 43″ \\
double elongation & 6° 30′ 56″ &  &  \\
mean anom. {☾} & 110° 11′ 22″ & mean motion in lat. {☾} & 190° 11′ 10″ \\
equation of the anomaly & + 0 57 39 & simple equation & − 4 48 57 \\
true anom. {☾} & 111° 9′ 1″ & true motion in lat. & 185° 22′ 13″ \\
 &  & lat. {☾} & − 0° 28′ 9″ \\}}

This computation agrees well enough with al-Battānī's numbers, as appears from the following table:

\Nal{232}{\small\LTab{>{\raggedright\arraybackslash}p{50mm}rrrr}{ & \emph{Col. I} & \emph{Esc. codex} & \emph{Plato} & \emph{Halley} \\
\midrule
Mean longitude of the sun & 136° 10′ 12″ & \emph{134}° 10′ & 136° 10′ & … \\
True longitude of the sun & 134 36 13 & 134 36 & 134 36 & … \\
Mean longitude of the moon & 319 25 40 & 319 24 & 319 \emph{54} & 319° 24′ \\
True longitude of the moon & 314 36 43 & 314 36 & 314 36 & … \\
Mean anomaly of the moon & 110 11 22 & 110 \emph{4} & 110 7 & … \\
True anomaly of the moon & 111 9 1 & 111 \emph{5} & \emph{91} \emph{5} & 111 5 \\
Mean motion in lat. of the moon & 190 11 10 & 190 10 & \emph{109} 10 & 190 10 \\
True motion in lat. of the moon & 185 22 13 & 185 21 & 185 \emph{51} & 185 21 \\
True southern lat. of the moon & 0 28 9 & 0 28 & 0 28 & … \\}}

In the Escorial codex, then, the degrees of the mean longitude of the sun (\AR{قلو} 136° for \AR{قلد} 134°), the minutes of the mean anomaly (\AR{يا} 11′ for \AR{د} 4′) and the minutes of the true anomaly (\AR{ط} 9′ for \AR{ه} 5′, an easy error in Maghribi script) must be corrected. — Schiaparelli.]

\LCenter{II. — \emph{General remarks on these four eclipses.}}

[On these four eclipses, observed by al-Battānī and brought into computation, it is fitting to add a few remarks; and first on their excellent agreement with al-Battānī's tables. The following table shows, in the first place, for each eclipse the mean time of the true conjunction from the observation, for the meridian of the city of al-Raqqa; in the second and third places, the true longitudes of the sun and the moon according to the tables for the same moment of the true conjunction (or opposition), which would certainly have to be equal (or to differ from each other by 180°) if no error had crept into the observation and the tables. In the fourth place it shows the difference {☾} − {⊙}, which gives the error of the elongation of the moon arising from the tables; lastly, the difference between the time of the true conjunction (or opposition) taken from the observation (which I denote by the letter O) and the time of the true conjunction (or opposition) derived from the tables (which I mark with the letter T).

{\small\LTab{@{}lrrrrr@{}}{\emph{Eclipses} & \begin{tabular}[b]{@{}c@{}}\emph{Mean time}\\\emph{from}\\\emph{observation}\end{tabular} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{True longitude}\\\emph{from the tables}\end{tabular}} & \begin{tabular}[b]{@{}c@{}}\emph{Difference}\\\emph{in elongation}\\\emph{{☾} − {⊙}}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Difference}\\\emph{of time at the}\\\emph{true syzygy}\\\emph{O − T}\end{tabular} \\
 &  & \emph{of the sun} & \begin{tabular}[b]{@{}c@{}}\emph{of the moon}\\\emph{or shadow}\end{tabular} &  &  \\
\midrule
I. 891, 8 Aug.\footnotemark{} & 0\textsuperscript{\itshape h} 47\textsuperscript{\itshape m} & 139° 14′ 20″ & 139° 11′ 30″ & − 2′ 50″ & − 5.7\textsuperscript{\itshape m} \\
II. 901, 22 Jan. & 21 20 & 308 35 51 & 308 36 6 & + 0 15 & + 0.5 \\
III. 883, 23 Jul. & 7 48 & 124 1 14 & 123 57 34 & − 3 40 & − 7.3 \\
IV. 901, 2 Aug. & 15 22 & 134 36 13 & 134 36 43 & + 0 30 & + 1.0\footnotemark{} \\}}\footnotetext{The print has 7 Aug.; the eclipse is that of 8 August 891 (p. 226), 0\textsuperscript{\itshape h} 47\textsuperscript{\itshape m} after noon in mean time.}\footnotetext{The print has + 0.1\textsuperscript{\itshape m}. The other rows turn the difference in elongation into time at 2 minutes of time to 1′ (2′ 50″ into 5.7\textsuperscript{\itshape m}, 15″ into 0.5\textsuperscript{\itshape m}, 3′ 40″ into 7.3\textsuperscript{\itshape m}); at that rate 30″ give 1.0\textsuperscript{\itshape m}.}

The errors {☾} − {⊙} and O − T must certainly be regarded as very small; indeed, they seem much smaller than should be expected in observations made without a telescope, at a time when the means of determining time accurately were also lacking. For this reason the suspicion arises that al-Battānī corrected his own tables to fit these eclipses.

The matter stands otherwise if we compare the four eclipses with the more recent tables of the moon. The theory of the moon, although cultivated with the greatest labors by the astronomers of our age, has not yet reached such certainty that the ancient observations of the Babylonians, Greeks and Arabs may safely be judged by it. On the contrary, a few years ago a man above all praise, Theodor Oppolzer, strove hard, in his tables of the syzygies and above all in the great \emph{Canon of Eclipses}, to make those observations in some way help the theory. \Nal{233}F. K. Ginzel afterwards took the same road: using the ancient observations of total eclipses of the sun, he very diligently sought to work out new corrections of Oppolzer's Canon\PrNote{1}{233}{\emph{Astronomische Untersuchungen über Finsternisse}, in the Sitzungsberichte der mathem.-naturwissenschaftliche Classe der k. Akad. der WW. zu Wien, vol. LXXXV, section II, 1882, pp. 663–747; vol. LXXXVIII, sect. II, 1883, pp. 629–755; vol. LXXXIX, sect. II, 1884, pp. 491–559.}, which R. Schram finally expressed in small tables admirably suited to the use of astronomers\PrNote{2}{233}{\emph{Reductionstafeln für den Oppolzer’sche Finsterniss-Canon, zum Uebergang auf die Ginzel’schen empirischen Correctionen}, in the Denkschriften der k. Akad. der WW. zu Wien, mathem. Classe, vol. LVI, 1889.}. Thus, through the joint labors of three astronomers, tables have come into being, resting partly on a theoretical and partly on an empirical foundation, which must be considered to represent the course of the moon for ancient times more accurately than any others.

To make the comparison of our eclipses with these tables properly, one must first remember that al-Battānī's mean time is not the same as the mean time we use. It was shown earlier, in note \emph{b} on ch. XXIX (pp. 221–22), that for al-Battānī the equation of days-and-nights is always subtractive and for Ptolemy additive, so that about 32\textsuperscript{\itshape m} must be added to al-Battānī's mean time to bring it to Ptolemy's usage. But the way in which our astronomers usually compute that equation is so arranged that it holds very nearly the middle between al-Battānī's method and Ptolemy's. Therefore, so as not to be entangled in overly intricate and unnecessary computations, it will be enough for our purpose to add to al-Battānī's mean time half the interval just mentioned, namely 16\textsuperscript{\itshape m}, to bring the author's numbers to our usage, which the authors of Oppolzer's Canon also followed.

The other reduction is that of longitude, from the meridians of the cities of Antioch and al-Raqqa, where the observations were made, to the meridian of Greenwich, which Oppolzer and his associates used. For Antioch (where the second and fourth eclipses were observed) I have taken the longitude east of Greenwich as 36° 9′ = 2\textsuperscript{\itshape h} 24\textsuperscript{\itshape m} 36\textsuperscript{\itshape s}, on Hartmann's authority; for al-Raqqa (where the first and third eclipses were observed) 39° 4′ = 2\textsuperscript{\itshape h} 36\textsuperscript{\itshape m} 16\textsuperscript{\itshape s}, according to Chesney's observations. With these things weighed, I have gathered the elements of the comparison in the following table.

{\small\LTab{@{}lrrrrrr@{}}{\emph{Eclipses} & \begin{tabular}[b]{@{}c@{}}\emph{True time of}\\\emph{the geocentric}\\\emph{syzygy from}\\\emph{al-Battānī}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Equation}\\\emph{of days}\\\emph{+ 16\textsuperscript{\itshape m}}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Difference}\\\emph{in longitude}\\\emph{from}\\\emph{Greenwich}\end{tabular} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Mean time of the}\\\emph{geocentric syzygy at the}\\\emph{meridian of Greenwich}\end{tabular}} & \begin{tabular}[b]{@{}c@{}}\emph{Difference}\\\emph{between}\\\emph{al-Battānī}\\\emph{and Ginzel}\end{tabular} \\
 &  &  &  & \emph{al-Battānī} & \begin{tabular}[b]{@{}c@{}}\emph{Oppolzer–}\\\emph{Ginzel}\end{tabular} &  \\
\midrule
I. 891, 7/8 Aug. & 1\textsuperscript{\itshape h} 0\textsuperscript{\itshape m} 0\textsuperscript{\itshape s} & + 2\textsuperscript{\itshape m} 56\textsuperscript{\itshape s} & 2\textsuperscript{\itshape h} 36\textsuperscript{\itshape m} 16\textsuperscript{\itshape s} & 22\textsuperscript{\itshape h} 26\textsuperscript{\itshape m} 40\textsuperscript{\itshape s} & 22\textsuperscript{\itshape h} 13\textsuperscript{\itshape m} 12\textsuperscript{\itshape s} & + 13\textsuperscript{\itshape m} 28\textsuperscript{\itshape s} \\
II. 901, 22 Jan. & 21 10 0 & + 15 0 & 2 24 36 & 19 0 24 & 18 46 42 & + 13 42 \\
III. 883, 23 Jul. & 8 0 0 & + 3 44 & 2 36 16 & 5 27 28 & 5 9 24 & + 18 4 \\
IV. 901, 2 Aug. & 15 20 0 & + 3 20 & 2 24 36 & 12 58 44 & 12 31 18 & + 17 26\footnotemark{} \\}}\footnotetext{So in the print: 12\textsuperscript{\itshape h} 58\textsuperscript{\itshape m} 44\textsuperscript{\itshape s} less 12\textsuperscript{\itshape h} 31\textsuperscript{\itshape m} 18\textsuperscript{\itshape s} is 27\textsuperscript{\itshape m} 26\textsuperscript{\itshape s}, while the next paragraph speaks of about a quarter of an hour in all four eclipses, so that one of the three numbers of this row is misprinted.}

It is gathered at once that in all the eclipses the observation puts the syzygy about a quarter of an hour later than the tables do. Some part of this difference must, I have no doubt, be ascribed to the observations themselves. For the beginning of the obscuration cannot be perceived by the naked eye until some minutes of time have elapsed after the geometrical contact; and this must have happened above all to the ancient astronomers, who could not predict the beginning of an eclipse accurately enough from tables. This uncertainty had no place in noting the end of the obscuration; \Nal{234}so in the estimate of the middle of the eclipse there must necessarily have been some retardation. But whether the whole error of a full quarter of an hour must be ascribed to this cause I dare not affirm; for al-Battānī himself, in a rather rough manner, seems to have noted his times no more accurately than in intervals of ten minutes.

Lastly, it will be useful to compare the \emph{magnitudes} of the lunar eclipses observed by al-Battānī with Oppolzer's computations. The magnitude of eclipse III, which al-Battānī estimated at 10 digits, was 11.2 digits according to Oppolzer. The magnitude of eclipse IV, which al-Battānī saw to be 12 digits or a little less, is found from Oppolzer's computations to be somewhat greater, namely 12.6 digits. — Al-Battānī did not report the magnitudes of the two solar eclipses, I and II. — Schiaparelli.]

\ComPar{A30l}{l}{\Go{la-n58}{p. 58, ll. 1–4}.}{}

[«\emph{The sun was towards the apogee}». — For in eclipse III the anomaly of the sun was 42°, in IV 52°.

\LFig{\begin{tikzpicture}[x=0.9914pt,y=-0.9914pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (62.00,249.20);
\draw[line width=1.26pt] (27.70,43.71) circle[radius=24.79];  % the epicycle about A
\draw[line width=1.15pt] (27.53,18.92) -- (30.07,239.30);  % QE, through A
\draw[line width=1.41pt] (27.79,42.97) -- (51.21,52.33);  % AL
\draw[line width=1.26pt] (51.21,52.33) -- (30.07,239.30);  % LE
\node at (27.35,11.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.30pt}{6.16pt}{Q}};
\node at (20.66,40.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.33pt}{6.40pt}{A}};
\node at (57.44,53.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.20pt}{5.94pt}{L}};
\node at (29.88,244.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.33pt}{6.54pt}{E}};
\end{tikzpicture}}

«\emph{The moon occupied the same place, about 1 1/2\textsuperscript{\itshape p} less than the mean distance}». — That is, about 1 1/2\textsuperscript{\itshape p} of the 60 parts into which the mean distance (AE in the figure of p. 51) of the moon in conjunction with the sun and in opposition to it is taken to be divided. In fact, in eclipse III the true anomaly of the moon on the epicycle was 114° 16′, in IV 111° 4′; and these are the amounts of the angle QAL in the figure drawn here, where E is the earth, A the center of the epicycle, AE = 60\textsuperscript{\itshape p}, AL = 5.247\textsuperscript{\itshape p}. The computation of the triangle AEL gives EL = 58.04\textsuperscript{\itshape p} for eclipse III and EL = 58.32\textsuperscript{\itshape p} for IV. So what al-Battānī calls «about 1 1/2\textsuperscript{\itshape p}» was exactly 1.96\textsuperscript{\itshape p} and 1.68\textsuperscript{\itshape p}; plainly he made the computation approximately.

«\emph{Between the first and the second latitude there were 0° 3′ 50″}». — According to al-Battānī's numbers the first latitude (eclipse III) «was about 0° 32′ towards the south», the second (eclipse IV) «about 0° 28′» (he omitted to indicate the side, but from the motion in latitude, 185° 21′, it is plain that it too was southern). The difference, then, is 4′ for 3′ 50″. But a more exact computation that I made gave 0° 31′ 52″ and 0° 28′ 3″\footnote{The computation of the fourth eclipse on p. 231 and the table on p. 232 have 0° 28′ 9″, with which the difference would be 3′ 43″.} for those two latitudes; difference 3′ 49″, agreeing well with al-Battānī's 3′ 50″. Plainly al-Battānī had made the computations of the eclipses more precisely, and afterwards gave round numbers in the book. — Schiaparelli.]

\ComPar{A30m}{m}{\Go{la-n58}{p. 58, ll. 4–5}.}{}

«\emph{The difference of the two eclipses is contained 8 3/4 times in the lunar diameter}». — This does not agree with the author's observations. In eclipse III the part obscured was 5/6 of the diameter; in IV almost the whole moon. The difference is 1 − 5/6 = 1/6; so he should have written 6 for 8 3/4. [I think that al-Battānī, so as not to be led to an absurd lunar diameter barely reaching 23 minutes (as would necessarily arise from the factor 6), wanted somehow to bring to a numerical ratio the «a little more than 5/6» of the third eclipse and the «very little less than its diameter» of the fourth; but since it was difficult to express these by numbers, he chose the factor 8 3/4, estimating the lunar diameter at 33 1/2′. Al-Battānī only wanted to show (not very clearly, it seems) that the diameter of the moon he proposed could be reconciled well enough with these two eclipses. So what al-Battānī says must not be considered a true determination of the lunar diameter, but only a proof that the observations do not conflict with the diameter he had adopted. — Schiaparelli.]

\ComPar{A30n}{n}{\Go{la-n58}{p. 58, ll. 9–11}.}{}

[«\emph{The hourly motion of the moon at the times of the syzygies} …». — These hourly motions, the greatest 36′ 10″ and the least 30′ 12″ (Plato 15″, for in him 2 very often becomes 5), do not agree with the table of vol. II, p. 88, from which 36′ 4″ and 30′ 18″ are derived. \Nal{235}I do not know the cause of the difference; perhaps al-Battānī's computation was made only approximately. — In the computations that follow he supposes that the greatest diameter is to the least as the greatest hourly motion to the least. This would be true if the hourly motion in \emph{anomaly} were equal to the motion in \emph{longitude}, as happens with the sun; but even in the diameter of the moon the error seems negligible. — Schiaparelli.]

\ComPar{A30o}{o}{\Go{la-n58}{p. 58, ll. 16–18}.}{}

He puts the \emph{semidiameter of the shadow} at about 0° 38 1/2′ when the moon is at its apogee, and at about 0° 46′ when the moon is at its perigee; the difference, then, is about 0° 7 1/2′.

Ibn Yūnus (introduction, Caussin pp. 70–72) makes these observations: «Abū l-ʿAbbās al-Faḍl ibn Ḥātim al-Nayrīzī\PrNote{1}{235}{Anaritius in the Latin writers of the Middle Ages. He died about 922; Suter, \emph{Die Mathematiker und Astronomen}, p. 45, no. 88.} and Muḥammad ibn Jābir al-Battānī also err when they put the variation of the semidiameter of the shadow between the greatest and the least distance [of the moon] at 7′ 12″. Anyone even less versed in the studies of geometry than those two men will recognize that this opinion is false, if he considers Ptolemy's demonstration [\emph{Almag.} V, 15] of the distance of the sun from the center of the earth. It is impossible for the variation of the semidiameter of the shadow between the apogee distance of the moon and the perigee distance to be what they make it, or even 8′ or 9′; it must come out much greater if in determining it you follow the way of geometrical demonstration. I once made the computation, and found 0° 10′ 17″, putting the sun and the moon\PrNote{2}{235}{[Better: the sun at its apogee, the moon at the apogee of the eccentric. — Schiaparelli.]} at the greatest distance from the earth. The variation that affects the semidiameter of the shadow on account of the nearness of the sun to the earth cannot exceed 1 minute»\PrNote{3}{235}{Al-Battānī about 0′ 50″.}.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (90.00,218.80);
\draw[line width=1.31pt] (50.66,35.97) circle[radius=31.59];  % the Earth about M
\draw[line width=1.36pt] (13.67,13.92) -- (51.11,208.57);  % the left side of the cone
\draw[line width=1.38pt] (87.62,11.44) -- (51.11,208.57);  % the right side of the cone
\draw[line width=1.55pt] (18.00,36.18) -- (83.13,35.47);  % the diameter KM
\draw[line width=1.37pt] (50.63,35.82) -- (51.11,208.57);  % the axis MV
\draw[line width=1.11pt] (50.63,35.82) -- (33.41,115.30);  % MR
\draw[line width=1.24pt] (50.63,35.82) -- (38.26,140.20);  % MR'
\draw[line width=1.23pt] (85.55,108.93) arc[start angle=64.38,end angle=116.66,radius=82.10];
\draw[line width=1.23pt] (85.31,134.85) arc[start angle=70.59,end angle=110.11,radius=105.89];
\node at (11.67,39.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.62pt}{7.72pt}{K}};
\node at (49.38,30.01) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{7.49pt}{M}};
\node at (27.90,119.57) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.23pt}{7.56pt}{R}};
\node at (55.50,120.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.63pt}{7.08pt}{N}};
\node at (32.20,145.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.01pt}{8.03pt}{R′}};
\node at (55.62,145.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.11pt}{7.96pt}{N′}};
\node at (50.09,213.71) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.43pt}{7.84pt}{V}};
\node at (50.57,15.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.93pt}{Earth}};
\node at (48.60,77.09) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{8.19pt}{Cone}};
\node at (55.49,91.73) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{8.84pt}{of the shadow}};
\end{tikzpicture}}

[What Ibn Yūnus says is demonstrated in this way. Let RN be the radius of the shadow at the least distance, measured in minutes and seconds by the angle RMN; R′N′ the radius of the shadow at the greatest distance, measured by the angle R′MN′. KRM is the greatest parallax of the moon, amounting according to al-Battānī to 63′ 51″\footnote{The print has 64′ 51″ here and in the first line below; 63′ 51″ less 53′ 34″ gives the difference 10′ 17″ that follows, which Ibn Yūnus found, and 53′ 34″ is the angle whose sine is 1/64;10, the parallax at al-Battānī's greatest distance of the moon, 64;10 earth radii.} at the syzygies; KR′M is the least parallax, according to al-Battānī 53′ 34″. Let $\varphi$ be the angle KVM at the vertex of the cone of the shadow. In the triangle MRV we have \LDisp{}{$\displaystyle KRM = 63'\,51'' = \varphi + RMV,$} \LDisp{}{$\displaystyle KR'M = 53'\,34'' = \varphi + R'MV,$} \LDisp{}{$\displaystyle \text{difference}\quad \overline{10'\,17''} = RMV - R'MV = RMR',$}\noindent{}and RMR′ is, as an angle, the difference between the greatest and the least shadow. Plainly the angle 10′ 17″ is always the same, although the distance of the sun and the angle of the cone of the shadow vary. — Schiaparelli.]

Al-Battānī plainly found his numbers in this way. He supposed (see p. 58, ll. 7–8) that the ratio of the diameter of the shadow to the diameter of the moon is the one that Ptolemy has, \emph{Almag.} V, 14 (ed. Halma vol. I, p. 343), namely 2 3/5 to 1; with this ratio the diameters of the shadow 91.858′ and 76.7′ are derived from al-Battānī's greatest and least diameters of the moon (35 1/3′ and 29 1/2′), and so the semidiameters 45′ 54″ and 38′ 42″\footnote{The halves of 91.858′ and 76.7′ are 45′ 56″ and 38′ 21″, whose difference is 7′ 35″, al-Battānī's «about 7 1/2′»; 38′ 42″ is not half of 76.7′, and the computation does not give the 7′ 12″ of Ibn Yūnus.}. The difference is 7′ 12″, which Ibn Yūnus mentions; al-Battānī writes about 7 1/2′, since he puts the semidiameters in round numbers as 46′ and 38 1/2′.

\ComPar{A30p}{p}{\Go{la-n58}{p. 58, ll. 27–31}.}{\Nal{236}}

From his observations of eclipses al-Battānī determined the \emph{angular diameters of the moon} and \emph{of the sun} better than Ptolemy. The diameter of the \emph{sun} was always 31′ 20″ in the Greek author, who did not know that it varies. Ours recognized the variation of the diameter and found for the different distances from the earth:

\LCenter{31′ 20″ at the greatest distance, 32′ 30″ at the mean, 33′ 40″ at the least.}

The astronomers of our age\PrNote{1}{236}{I follow those who publish, at the Paris observatory, the very famous ephemerides \emph{La Connaissance des Temps} and the \emph{Annuaire du Bureau des Longitudes}.} have established:

\LCenter{31′ 31.98″ at the greatest distance, 32′ 3.64″ at the mean, 32′ 36.48″ at the least.}

The diameter of the \emph{moon} according to

{\small\LTab{lrrr}{ & \emph{at the greatest distance} & \emph{at the mean} & \emph{at the least} \\
\midrule
Ptolemy & 31′ 20″ & 33′ 20″ & 35′ 20″ \\
al-Battānī & 29′ 30″ & 32′ 25″ & 35′ 20″ \\
the moderns\PrMark{2} & 29′ 26″ & 31′ 8″ & 33′ 34″ \\}}\PrText{2}{236}{According to the Babylonians of the fourth and third centuries BC, 29′ 26.9″, 31′ 51.5″, 34′ 16.2″, which are better even than the values of Ptolemy and al-Battānī. See Kugler, \emph{Die babylonische Mondrechnung}, Freiburg i. Br. 1900, p. 126.}

This is a matter of no small moment, for from his measurements al-Battānī (as Delambre, p. 39, already remarked) infers in ll. 29–30 \emph{that annular eclipses of the sun sometimes occur}; these, on the contrary, could not have happened according to Ptolemy's measurements, which make the diameter of the sun equal to the diameter of the moon at apogee; see Delambre, \emph{Histoire de l’astronomie ancienne}, Paris 1817, vol. II, pp. 234–235, and P. Tannery, \emph{Recherches sur l’astronomie ancienne}, Paris 1893, pp. 224 and 233. Among the Greeks, however, in the first century BC, the Peripatetic philosopher Sosigenes had already recognized the variation of the solar diameter and, on the testimony of Proclus Diadochus\PrNote{3}{236}{\emph{Hypothèses et époques des planètes de C. Ptolémée, et Hypotyposes de Proclus Diadochus publiées et traduites par Halma}, Paris 1820, p. 111. — See also Delambre, \emph{Hist. de l’astr. anc.}, vol. I, p. 314.}, had said that in perigee eclipses the sun «is not seen wholly covered, but exceeds the lunar disc with the rim of its circumference and gives light unhindered», \Gr{ὁρᾶσϑαι μὴ ὅλον ἐπιπροσϑούμενον, ἀλλὰ τοῖς ἄκροις τῆς ἑαυτοῦ περιφερείας ὑπερβάλλειν τὸν κύκλον τῆς σελήνης καὶ φωτίζειν οὐκ ἐμποδιζόμενον}. Proclus wants to prove this opinion false by the Ptolemaic measurements, saying that if it were true it would follow that the apparent diameter of the moon at the apogee points differs from the diameter of the sun; and this is contrary to Ptolemy's doctrine.

The Arabs after al-Battānī did not call annular eclipses of the sun into doubt. In 1279, in an astronomy written in Syriac, Barhebraeus relates, p. 88 of the text: «They found that the diameter of the sun varies from the apogee to the perigee from 31′ to 34′\PrNote{4}{236}{Barhebraeus almost always uses round numbers; if a given quantity consists of degrees, he leaves out the minutes; if of minutes, the seconds.}, the diameter of the moon from 29′ to 36′. When the two apparent diameters are equal, the whole sun is eclipsed without any shadow being found to exceed; when the diameter of the sun is greater than that of the moon, not only is there no exceeding shadow, but on the sun a luminous crown is seen around the moon that hides it».

Even at the beginning of the seventeenth century some Europeans doubted that a total eclipse of the sun could occur; see G. Schiaparelli, \emph{Le sfere omocentriche di Eudosso, di Callippo e di Aristotele}, Milan 1875, p. 62, note 31 (= Pubblicazioni del R. Osservatorio di Brera, no. IX).

[Perhaps already through the first eclipse, of 8 August 891, al-Battānī could have been confirmed in his opinion that \emph{annular} eclipses sometimes occur; \Nal{237}for according to Oppolzer's \emph{Canon} it was annular along an oblique line crossing Asia Minor, Cilicia and Mesopotamia. News of the marvelous spectacle that had appeared in places not very far away could have reached him as he observed at al-Raqqa. — Two other annular eclipses occurred not far from al-Raqqa, on 26 April 906 and 5 April 916, as appears from Oppolzer's \emph{Canon}, chart no. 101. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 31}{A31}{}{On chapter 31}

\ComPar{A31a}{a}{\Go{la-n64}{p. 64, l. 11} ff.}{}

[\emph{The spheres or circles of the planets.} — The figure is very badly drawn, and the proof has been spoiled by an unskilled hand. The circle ABCD, concentric with the earth and lying in the plane of the ecliptic, cannot lie in the same plane as the circle GBFD, which is indeed concentric with the earth but inclined at a small angle to the ecliptic. So if GBFD is drawn with the rest of the figure in the plane of the sheet, the circle ABCD, which falls outside the sheet, cannot be represented by a circle with center E. — The figure also puts the nodes B, D of these circles 90 degrees from the line GK that determines the apsides of the eccentric; this happens in no planet, nor could it have seemed true to al-Battānī. — The lines ETN, EXZ ought not to be tangent to the epicycle, for the planet must be considered to occupy any place on the epicycle. Nor do they lie in the \emph{ecliptic}, but in the plane of the \emph{inclined circle} GBFD and of the eccentric GHKL; and even this is true only when the epicycle is \emph{wrongly} supposed to lie in the plane of the eccentric.

\LFig{\begin{tikzpicture}[x=0.9942pt,y=-0.9942pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (210.70,217.40);
\draw[line width=1.15pt] (116.63,116.21) circle[radius=90.23];  % the deflectent GBFD about E
\draw[line width=1.10pt] (116.50,96.68) circle[radius=70.11];  % the eccentric GHKL about M
\draw[line width=1.37pt] (57.15,133.94) circle[radius=19.32];  % the epicycle about H
\draw[line width=1.24pt] (154.09,154.91) circle[radius=19.33];  % the epicycle about L
\draw[line width=0.99pt] (115.51,25.99) -- (117.25,206.43);  % the axis from G through E', M, E, K and C to F
\draw[line width=0.99pt] (115.43,17.72) -- (115.45,20.48);  % a dash of the axis between A and G
\draw[line width=0.99pt] (115.47,21.80) -- (115.49,24.32);  % a dash of the axis between A and G
\draw[line width=0.91pt] (116.18,95.90) -- (41.03,144.59);  % MHQ
\draw[line width=1.02pt] (116.38,115.85) -- (38.77,139.88);  % EHP
\draw[line width=0.99pt] (116.38,115.85) -- (37.57,159.67);  % ETN
\draw[line width=1.40pt] (57.08,134.06) -- (51.92,152.53);  % the radius HT
\draw[line width=0.96pt] (116.18,95.90) -- (165.52,170.50);  % MLR
\draw[line width=0.97pt] (116.38,115.85) -- (168.20,168.12);  % ELV
\draw[line width=0.99pt] (116.38,115.85) -- (163.36,193.39);  % EXZ
\draw[line width=0.90pt] (154.56,154.80) -- (135.60,149.28);  % the radius LX
\draw[line width=1.01pt] (17.13,104.06) arc[start angle=-178.42,end angle=-178.02,radius=90.40];
\draw[line width=1.01pt] (17.19,102.42) arc[start angle=-177.38,end angle=-175.35,radius=90.40];
\draw[line width=1.01pt] (17.59,97.13) arc[start angle=-174.02,end angle=-171.90,radius=90.40];
\draw[line width=1.01pt] (18.50,90.68) arc[start angle=-169.89,end angle=-168.43,radius=90.40];
\draw[line width=1.01pt] (19.28,86.80) arc[start angle=-167.38,end angle=-165.53,radius=90.40];
\draw[line width=1.01pt] (20.43,82.22) arc[start angle=-164.39,end angle=-162.06,radius=90.40];
\draw[line width=1.01pt] (22.20,76.61) arc[start angle=-160.66,end angle=-158.42,radius=90.40];
\draw[line width=1.01pt] (24.79,70.06) arc[start angle=-156.19,end angle=-154.26,radius=90.40];
\draw[line width=1.01pt] (27.03,65.35) arc[start angle=-152.89,end angle=-149.84,radius=90.40];
\draw[line width=1.01pt] (30.33,59.46) arc[start angle=-148.61,end angle=-146.03,radius=90.40];
\draw[line width=1.01pt] (33.80,54.20) arc[start angle=-144.61,end angle=-143.00,radius=90.40];
\draw[line width=1.01pt] (36.88,50.11) arc[start angle=-141.37,end angle=-139.59,radius=90.40];
\draw[line width=1.01pt] (40.12,46.28) arc[start angle=-138.19,end angle=-135.88,radius=90.40];
\draw[line width=1.01pt] (43.61,42.59) arc[start angle=-134.97,end angle=-132.17,radius=90.40];
\draw[line width=1.01pt] (49.04,37.59) arc[start angle=-130.29,end angle=-127.84,radius=90.40];
\draw[line width=1.01pt] (54.25,33.50) arc[start angle=-126.09,end angle=-124.16,radius=90.40];
\draw[line width=1.01pt] (58.28,30.73) arc[start angle=-122.99,end angle=-120.61,radius=90.40];
\draw[line width=1.01pt] (63.26,27.71) arc[start angle=-119.30,end angle=-116.29,radius=90.40];
\draw[line width=1.01pt] (68.70,24.90) arc[start angle=-115.42,end angle=-113.43,radius=90.40];
\draw[line width=1.01pt] (73.72,22.70) arc[start angle=-111.94,end angle=-110.05,radius=90.40];
\draw[line width=1.01pt] (78.70,20.86) arc[start angle=-108.58,end angle=-106.83,radius=90.40];
\draw[line width=1.01pt] (83.37,19.43) arc[start angle=-105.48,end angle=-103.99,radius=90.40];
\draw[line width=1.01pt] (88.52,18.17) arc[start angle=-102.12,end angle=-100.27,radius=90.40];
\draw[line width=1.01pt] (93.89,17.18) arc[start angle=-98.66,end angle=-96.13,radius=90.40];
\draw[line width=1.01pt] (100.05,16.46) arc[start angle=-94.73,end angle=-92.62,radius=90.40];
\draw[line width=1.01pt] (105.34,16.18) arc[start angle=-91.37,end angle=-89.95,radius=90.40];
\draw[line width=1.01pt] (109.79,16.18) arc[start angle=-88.55,end angle=-86.90,radius=90.40];
\draw[line width=1.01pt] (113.40,16.34) arc[start angle=-86.26,end angle=-84.77,radius=90.40];
\draw[line width=1.01pt] (117.34,16.69) arc[start angle=-83.75,end angle=-81.69,radius=90.40];
\draw[line width=1.01pt] (122.37,17.38) arc[start angle=-80.53,end angle=-78.67,radius=90.40];
\draw[line width=1.01pt] (126.84,18.24) arc[start angle=-77.65,end angle=-75.89,radius=90.40];
\draw[line width=1.01pt] (132.48,19.67) arc[start angle=-73.96,end angle=-72.18,radius=90.40];
\draw[line width=1.01pt] (137.01,21.10) arc[start angle=-70.95,end angle=-69.12,radius=90.40];
\draw[line width=1.01pt] (141.93,22.97) arc[start angle=-67.61,end angle=-65.82,radius=90.40];
\draw[line width=1.01pt] (146.79,25.13) arc[start angle=-64.24,end angle=-61.80,radius=90.40];
\draw[line width=1.01pt] (152.29,28.03) arc[start angle=-60.30,end angle=-58.09,radius=90.40];
\draw[line width=1.01pt] (156.96,30.88) arc[start angle=-56.83,end angle=-55.05,radius=90.40];
\draw[line width=1.01pt] (161.32,33.92) arc[start angle=-53.46,end angle=-51.35,radius=90.40];
\draw[line width=1.01pt] (165.54,37.24) arc[start angle=-50.06,end angle=-48.11,radius=90.40];
\draw[line width=1.01pt] (169.05,40.34) arc[start angle=-47.09,end angle=-44.72,radius=90.40];
\draw[line width=1.01pt] (172.09,43.30) arc[start angle=-44.40,end angle=-41.80,radius=90.40];
\draw[line width=1.01pt] (181.19,54.18) arc[start angle=-35.40,end angle=-33.30,radius=90.40];
\draw[line width=1.01pt] (184.60,59.36) arc[start angle=-31.47,end angle=-29.60,radius=90.40];
\draw[line width=1.01pt] (187.95,65.31) arc[start angle=-27.14,end angle=-25.05,radius=90.40];
\draw[line width=1.01pt] (190.60,70.97) arc[start angle=-23.18,end angle=-21.44,radius=90.40];
\draw[line width=1.01pt] (192.87,76.82) arc[start angle=-19.20,end angle=-17.28,radius=90.40];
\draw[line width=1.01pt] (194.74,82.86) arc[start angle=-15.19,end angle=-11.16,radius=90.40];
\draw[line width=1.01pt] (196.73,92.07) arc[start angle=-9.22,end angle=-6.66,radius=90.40];
\draw[line width=1.01pt] (197.54,98.51) arc[start angle=-5.10,end angle=-2.92,radius=90.40];
\draw[line width=1.01pt] (197.87,104.28) arc[start angle=-1.44,end angle=0.42,radius=90.40];
\draw[line width=1.01pt] (197.82,110.26) arc[start angle=2.35,end angle=4.82,radius=90.40];
\draw[line width=1.01pt] (197.30,116.94) arc[start angle=6.60,end angle=9.21,radius=90.40];
\draw[line width=1.01pt] (195.99,125.02) arc[start angle=11.79,end angle=13.72,radius=90.40];
\draw[line width=1.01pt] (194.70,130.40) arc[start angle=15.30,end angle=17.48,radius=90.40];
\draw[line width=1.01pt] (192.87,136.29) arc[start angle=19.21,end angle=20.85,radius=90.40];
\draw[line width=1.01pt] (190.61,142.12) arc[start angle=23.17,end angle=25.00,radius=90.40];
\draw[line width=1.01pt] (187.59,148.47) arc[start angle=27.63,end angle=30.27,radius=90.40];
\draw[line width=1.01pt] (183.88,154.91) arc[start angle=32.34,end angle=34.63,radius=90.40];
\draw[line width=1.01pt] (179.82,160.79) arc[start angle=36.87,end angle=39.57,radius=90.40];
\draw[line width=1.01pt] (159.74,180.33) arc[start angle=54.70,end angle=56.60,radius=90.40];
\draw[line width=1.01pt] (152.90,184.72) arc[start angle=59.85,end angle=61.84,radius=90.40];
\draw[line width=1.01pt] (147.02,187.86) arc[start angle=64.08,end angle=66.44,radius=90.40];
\draw[line width=1.01pt] (139.98,190.91) arc[start angle=68.94,end angle=70.89,radius=90.40];
\draw[line width=1.01pt] (132.48,193.43) arc[start angle=73.96,end angle=76.08,radius=90.40];
\draw[line width=1.01pt] (124.56,195.33) arc[start angle=79.12,end angle=81.15,radius=90.40];
\draw[line width=1.01pt] (116.48,196.50) arc[start angle=84.30,end angle=86.60,radius=90.40];
\draw[line width=1.01pt] (108.54,196.94) arc[start angle=89.34,end angle=90.76,radius=90.40];
\draw[line width=1.01pt] (101.32,196.74) arc[start angle=93.92,end angle=95.87,radius=90.40];
\draw[line width=1.01pt] (94.03,195.94) arc[start angle=98.57,end angle=99.96,radius=90.40];
\draw[line width=1.01pt] (87.03,194.60) arc[start angle=103.09,end angle=104.21,radius=90.40];
\draw[line width=1.01pt] (81.57,193.15) arc[start angle=106.67,end angle=108.79,radius=90.40];
\draw[line width=1.01pt] (75.32,191.03) arc[start angle=110.85,end angle=111.24,radius=90.40];
\draw[line width=1.01pt] (72.08,189.72) arc[start angle=113.07,end angle=115.23,radius=90.40];
\draw[line width=1.01pt] (66.73,187.23) arc[start angle=116.81,end angle=118.33,radius=90.40];
\draw[line width=1.01pt] (61.97,184.65) arc[start angle=120.24,end angle=122.21,radius=90.40];
\draw[line width=1.01pt] (56.17,180.96) arc[start angle=124.60,end angle=126.90,radius=90.40];
\draw[line width=1.01pt] (51.35,177.40) arc[start angle=128.40,end angle=130.20,radius=90.40];
\draw[line width=1.01pt] (45.50,172.34) arc[start angle=133.30,end angle=134.00,radius=90.40];
\draw[line width=1.01pt] (43.35,170.25) arc[start angle=135.20,end angle=137.50,radius=90.40];
\draw[line width=1.01pt] (39.47,166.08) arc[start angle=138.81,end angle=141.46,radius=90.40];
\draw[line width=1.01pt] (33.45,158.40) arc[start angle=145.00,end angle=149.30,radius=90.40];
\draw[line width=1.01pt] (29.42,152.10) arc[start angle=149.74,end angle=150.98,radius=90.40];
\draw[line width=1.01pt] (27.05,147.77) arc[start angle=152.87,end angle=154.69,radius=90.40];
\draw[line width=1.01pt] (25.18,143.91) arc[start angle=155.59,end angle=157.69,radius=90.40];
\draw[line width=1.01pt] (22.84,138.25) arc[start angle=159.47,end angle=161.49,radius=90.40];
\draw[line width=1.01pt] (21.39,134.06) arc[start angle=162.28,end angle=164.76,radius=90.40];
\draw[line width=1.01pt] (19.70,128.07) arc[start angle=166.23,end angle=168.60,radius=90.40];
\draw[line width=1.01pt] (18.26,121.00) arc[start angle=170.80,end angle=172.54,radius=90.40];
\draw[line width=1.01pt] (17.56,115.65) arc[start angle=174.22,end angle=176.50,radius=90.40];
\draw[line width=1.01pt] (17.13,108.77) arc[start angle=178.59,end angle=180.61,radius=90.40];
\node at (118.77,10.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.44pt}{8.33pt}{A}};
\node at (119.34,31.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.08pt}{7.40pt}{G}};
\node at (182.19,46.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.65pt}{8.59pt}{D}};
\node at (122.30,73.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.12pt}{9.07pt}{E′}};
\node at (121.43,93.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.96pt}{7.50pt}{M}};
\node at (111.93,111.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.24pt}{7.04pt}{E}};
\node at (72.96,117.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.69pt}{6.58pt}{S}};
\node at (57.67,128.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.39pt}{6.67pt}{H}};
\node at (33.88,138.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.11pt}{7.27pt}{P}};
\node at (38.37,147.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.09pt}{5.91pt}{Q}};
\node at (49.90,157.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.64pt}{6.79pt}{T}};
\node at (63.31,151.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.00pt}{7.36pt}{T₁}};
\node at (31.00,162.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.76pt}{7.38pt}{N}};
\node at (45.71,180.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.04pt}{7.02pt}{B}};
\node at (111.76,161.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.72pt}{7.02pt}{K}};
\node at (112.35,190.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.62pt}{7.76pt}{C}};
\node at (114.03,211.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.27pt}{7.62pt}{F}};
\node at (130.54,149.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.08pt}{5.96pt}{X}};
\node at (155.72,148.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.09pt}{6.31pt}{L}};
\node at (169.28,135.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.18pt}{6.44pt}{O}};
\node at (151.06,165.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.94pt}{6.41pt}{X₁}};
\node at (172.59,168.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.03pt}{5.97pt}{V}};
\node at (166.35,174.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.33pt}{7.09pt}{R}};
\node at (166.25,195.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.54pt}{5.43pt}{Z}};
\end{tikzpicture}}

I have tried to restore the figure as al-Battānī probably intended it; the figure printed on p. 64, following the codex and Plato, must be blamed on the unskilled writer of the archetype, who, as we have already seen elsewhere, afterwards tried to fit the text to a badly drawn figure. He represented the point A as if it lay in the plane GBFD; he also wrongly imagined that M, the center of the eccentric, is the point about which the uniform motion of the center of the epicycle takes place, whereas this motion takes place about the point E′, which is therefore the center of the circle that the followers of Ptolemy called the \emph{equant}\PrNote{1}{237}{Among the Arabs, as in al-Farghānī ch. XIV, al-Jaghmīnī pp. 249–250, and others, \emph{al-falak al-muʿaddil li-l-masīr}, «the sphere (or circle) that equalizes the motion». [\emph{Translator:} The print has al-mumaththil; Nallino's Addenda et emendanda (Part I, p. LXXIV) correct it to al-muʿaddil.]}. The point E′ is such that ME′ = ME; see Delambre, \emph{Hist. de l’astr. anc.}, vol. II, p. 316.

I think it not improbable that in al-Battānī's true figure there was a circle, the \emph{equant}, drawn about the center E′ (on which the center of the epicycle runs through equal angles in equal times); that afterwards some reader turned it into a circle concentric with the earth and the ecliptic, and that everything thereby came out confused. It would then be clear why he placed the center of such a circle on the line GF, and the nodes on the straight line perpendicular to GF, namely at B and D.

\Nal{238}The whole proof is false in that, against Ptolemy's hypothesis, it puts M as the center of the uniform motion of the epicycle H on the eccentric; E′ should have been considered instead of M. Other small corrections have already been indicated in their places, pp. 64–65, by which al-Battānī's true proof is perhaps restored. — Schiaparelli.]

\ComPar{A31b}{b}{\Go{la-n65}{p. 65, ll. 17–23}.}{}

[«\emph{The cause of the retrogradations of the planets is} …». — On a given day let $\Delta l$ be the motion of the planet in longitude on the ecliptic, $\Delta m$ the mean daily motion, $\Delta\varepsilon$ the change of the equation; al-Battānī says that, since $\Delta l = \Delta m + \Delta\varepsilon$, if $\Delta\varepsilon$ is negative and greater than $\Delta m$, then $\Delta l$ too is negative and the planet retrograde. This is the sense of lines 17–19. — What is read afterwards, «if the true place of the planet» as far as l. 24, is a most obscure repetition of the same thing; but I do not know how the passage is to be healed. Let $l$ be the true longitude today and $l + \Delta l$ tomorrow, $m$ the mean motion today and $m + \Delta m$ tomorrow, $\varepsilon$ today's equation and $\varepsilon + \Delta\varepsilon$ tomorrow's; undoubtedly \LDisp{}{$\displaystyle l = m + \varepsilon, \qquad \Delta l = \Delta m + \Delta\varepsilon, \qquad l + \Delta l = m + \Delta m + \varepsilon + \Delta\varepsilon.$}\noindent{}Which of these equalities is indicated in the text I do not understand. — Schiaparelli.]

\ComPar{A31c}{c}{\Go{la-n65}{p. 65, ll. 23–34}.}{}

Delambre rightly writes, p. 40: «Les rétrogradations arrivent lorsque le mouvement sur l’épicycle est égal ou contraire au mouvement du centre de l’épicycle; ce qui a lieu, dit-il [i.e. al-Battānī], quand la planète est dans le rayon visuel tangent à l’épicycle, ce qui n’est pas exact, car alors le mouvement dans l’épicycle est nul, et il reste le mouvement du centre sans aucune compensation\PrNote{1}{238}{That is, at that place the planet shares in the motion of the epicycle on the eccentric.}; c’est une inadvertance» («The retrogradations occur when the motion on the epicycle is equal or contrary to the motion of the center of the epicycle; which happens, he [al-Battānī] says, when the planet is on the visual ray tangent to the epicycle; this is not exact, for then the motion on the epicycle is nothing, and the motion of the center remains without any compensation; it is an oversight»). — The same Delambre, p. 99, speaking of ch. IX of Ibn Yūnus, has this: «Il énonce, comme Albatégni, que la rétrogradation commence lorsque la planète se meut suivant la tangente à l’orbite. Si ce n’est pas une erreur positive, c’est au moins une expression bien impropre. Ptolémée s’était exprimé avec beaucoup plus de justesse» («He states, like Albategni, that the retrogradation begins when the planet moves along the tangent to the orbit. If this is not a positive error, it is at least a very improper expression. Ptolemy had expressed himself much more accurately»).

It is plain from this that al-Battānī and Ibn Yūnus meant to indicate the places of the retrogradations of the planets only approximately. — But another error too is found in our author, when he supposes that the points of contact of the tangents (X and T) are the same places in which the epicycle cuts the eccentric; from the very figure of the codex and of Plato (p. 64) this appears impossible.

Undoubtedly much in this chapter that serves to explain the theory of the planets does not come from al-Battānī. The author wrote this chapter above all to declare how he had corrected Ptolemy's planetary tables (pp. 65–66); he considered the cosmographical elements already known to his readers (as in the other parts of the book), and so perhaps had mentioned the spheres or circles of the planets only summarily, with the help of a figure. This brief exposition of the theory, I think, the usual unlearned reader tried to make fuller according to his small powers, and in this way he disfigured al-Battānī's text.

\ComPar{A31d}{d}{\Go{la-n66}{p. 66, ll. 1–8, 12–15}.}{\Nal{239}}

I. — \emph{The motions in longitude of the superior planets}, he says (ll. 1–2), he found greater than those that Ptolemy had established. In fact the mean motions in an interval of 20 Julian years\PrNote{1}{239}{I choose this interval because only for it do al-Battānī's tables, vol. II, p. 103, give the thirds. In Ptolemy's numbers I leave out the fourths, fifths and sixths.}, or 20 Egyptian years (without intercalation) + 5 days, are gathered from the tables as follows:

{\small\LTab{lrrr}{ & \emph{Saturn} & \emph{Jupiter} & \emph{Mars} \\
\midrule
al-Battānī & 244° 42′ 44″ 20‴ & 247° 17′ 34″ 26‴ & 228° 22′ 10″ 49‴ \\
Ptolemy & 244 38 1 38 & 247 12 33 49 & 228 15 22 17 \\
\midrule
difference & 0° 4′ 42″ 42‴ & 0° 5′ 0″ 37‴ & 0° 6′ 48″ 32‴ \\}}

So in the roughly 740 Julian years between the epoch of Ptolemy's tables (137) and the epoch of al-Battānī's tables (880) the differences came to {♄} 2° 54′ 19″ 54‴, {♃} 3° 5′ 22″ 49‴, {♂} 4° 11′ 55″ 45‴.

{\small\LTab{lrrr}{\emph{Tested Tables} and Ḥabash\PrMark{2} & 244° 43′ 14″ & 247° 17′ 46″ 20‴ & 228° 23′ 2″ 20‴ \\
modern astronomers & 244 42 5 & 247 15 31 & 228 20 14 \\}}\PrText{2}{239}{Fols. 41r–49v. — The elements of the \emph{Tested Tables}, that is, the mean motions in an Egyptian or Persian year of 365 days, are in Ibn Yūnus, ch. VI (Caussin pp. 234 ff.).}

It is plain that al-Battānī found better numbers than Ptolemy's, and almost beyond doubt that he also used the observations of the astronomers of the caliph al-Maʾmūn.

II. — \emph{The apogees of the planets} he says he found in nearly the same places in which they should have been according to Ptolemy's tables (with the precession of the equinoxes in the interval of time added), except, however, that the longitude of the apogee of Jupiter was about 8° less than the Ptolemaic longitude.

The longitudes of the apogees for the year 1191 of Dhū l-Qarnayn (beginning 1 Sept. 879) are given at the end of chapter XLV (p. 114) and in the headings of the tables of the equations of the planets; by Ptolemy, \emph{Almag.} IX, 3 (ed. Halma vol. II, pp. 128 ff.), for the year 137\footnote{The longitudes that are compared with al-Battānī's on p. 241 (224° 10′, 152° 9′, 106° 40′, 46° 10′, 181° 10′) are Ptolemy's apogees for the epoch of his tables, the beginning of the era of Nabonassar (747 BC). For his own time the \emph{Almagest} (books IX–XI) puts them 8° 50′ further on (8° 51′ for Jupiter): {♏} 23°, {♍} 11°, {♋} 25° 30′, {♉} 25°, {♎} 10°, that is, 233°, 161°, 115° 30′, 55° and 190°.}. But before we compare them with each other, we must inquire whether the numbers of the codex are rightly written.

Al-Bīrūnī, in an unpublished little book on the elements of astronomy, f. 28r and v, writes: «The places of the apogees in this our time, namely in the year 420 of the Hijra [beginning 19 Jan. 1029], according to what Muḥammad ibn Jābir al-Battānī found, must be: apogee of {⊙} 24° 32′ Gemini, {♄} 6° 48′ Sagittarius, {♃} 16° 43′ Virgo, {♂} 8° 30′ Leo, {♀} 24° 39′ Gemini, {☿} 23° 43′ Libra». In the interval of 149 solar years the precession according to al-Battānī and al-Bīrūnī was 2° 15′; this difference, then, must be found in all the planets. A table of comparison gives:

{\small\LTab{lrrrrr}{ & \emph{{♄}} & \emph{{♃}} & \emph{{♂}} & \emph{{♀}} & \emph{{☿}} \\
\midrule
al-Bīrūnī & 246° 48′ & 166° 43′ & 128° 30′ & 84° 39′ & 203° 43′ \\
al-Battānī & 244 28 & 164 28 & 126 18 & 82 14 & 201 28 \\
\midrule
difference & 2° 20′ & 2° 15′ & 2° 12′ & 2° 25′ & 2° 15′ \\}}

If in al-Bīrūnī the minutes of Saturn are corrected to \AR{مج} 43′ from \AR{مح} 48′, and those of Venus to \AR{كط} 29′ from \AR{لط} 39′\footnote{The print has \AR{نط} (59) for \AR{لط} (39).}, the difference 2° 15′ appears everywhere, except only in \emph{Mars}, where the emendation is difficult. Al-Battānī's numbers, then, seem right, except in Mars.

\Nal{240}In the \emph{Libro de las láminas de las VII planetas}, whose first part (comprising 16 chapters) is a Spanish version of an Arabic work composed by Abulcacim Abnaçahm, that is, Abū l-Qāsim Aṣbagh Ibn al-Samḥ\PrNote{1}{240}{He died in the city of Granada on 18 Rajab 426 H (29 May 1035); see Suter, p. 85, no. 194. Some wrongly say that the year of his death was 476.}, part I, ch. XIII\PrNote{2}{240}{\emph{Libros del saber de astronomia del Rey D. Alfonso X de Castilla, copilados, anotados y comentados por D. Manuel Rico y Sinobas}, Madrid 1863–67, vol. III, p. 262.}, taking [al-Battānī's] precession of one degree in 68 lunar years, gives the apogees of the planets for the year 416 H (beginning 3 March 1025), which plainly come from al-Battānī's. The numbers are these: {♄} 246° 40′, {♃} 166° 40′, {♂} 129° 10′, {⊙} 84° 27′, {♀} = {⊙} («tal cuemo ell auxe del sol», «just like the apogee of the sun»), {☿} 203° 40′. The interval between al-Battānī and Ibn al-Samḥ is 145 Julian years; the precession, then, is 2° 12′. Let this quantity be taken from those longitudes; there result the apogees for the epoch of al-Battānī's tables:

\LCenter{{♄} 244° 28′, {♃} 164° 28′, {♂} 126° 58′, {⊙} and {♀} 82° 15′, {☿} 201° 28′,}

which agree entirely with al-Battānī's numbers, except for the apogee of Mars, where the minutes of the Escorial codex, \AR{يح} 18′, seem to have to be changed to \AR{نح} 58′\PrNote{3}{240}{That the same correction is necessary is plain from what I shall say below and from al-Kharaqī, book I, ch. XV, faṣl V (Laurentian codex, f. 45v), who gives the apogees for the beginning of the year 1444 of Dhū l-Qarnayn, that is, for 1 Oct. 1132, plainly reducing al-Battānī's longitudes to his own time.}.

In the second part of the same book \emph{de las láminas de las VII planetas}, which is a version of a little work of the Arab astronomer Abuizac el Zarquiel, that is, Abū Isḥāq al-Zarqālī, ch. II (\emph{Libros del saber de astronomia}, vol. III, pp. 272–273), the author says that he reduced the apogees of el Bateni (that is, of al-Battānī) to the year 473 (or 468?) of the Hijra; but the Roman numerals teem with so many errors that they can in no way be restored.

Al-Jaghmīnī, p. 253, who takes al-Battānī's precession, also gives us help. His apogees are these:

\LCenter{{⊙} 87° 10′ 33″, {♄} 249° 23′ 33″, {♃} 169° 23′ 33″, {♂} 131° 53′ 46″, {♀} 87° 10′ 33″, {☿} 206° 23′ 33″\PrNote{4}{240}{Rudloff and Hochheim wrongly have \AR{لح} 38″ for \AR{لج} 33″ in this place.}.}

All differ from al-Battānī's by exactly the quantity 4° 55′ 33″, except \emph{Mars}, where the difference is 5° 35′ 46″. But if al-Battānī's minutes \AR{يح} 18′ are corrected to \AR{نح} 58′, as Ibn al-Samḥ, al-Kharaqī and Ptolemy too require, the difference again becomes 4° 55′ 46″, only the seconds disagreeing. — The precessional difference 4° 55′ 33″ answers to an interval of 325 Julian years and 30 days; al-Battānī's apogees are for the year 1191 of Dhū l-Qarnayn, beginning, by al-Battānī's usage, on 1 \emph{September} 879; so al-Jaghmīnī reduced them to the year 1516, beginning, by the common usage, on 1 \emph{October} 1204\PrNote{5}{240}{Rudloff and Hochheim wrongly translated that those apogees are «for the first year of Alexander [Dhū l-Qarnayn]»! — The codex kept in the National Library of Naples, written in a beautiful hand but full of errors in the numbers, has \AR{لاول سنة عشر لذي القرنين}, «for the beginning of the year 1307 of Dhū l-Qarnayn». But \AR{عشر} is a plain slip of the pen for \AR{غثيو} 1516. [\emph{Translator:} In number letters 1307 is \AR{غشز}; the print has it without the points of the first and the last letter.]}.

On the apogee of \emph{Venus}, which al-Battānī puts equal to the apogee of the sun, and whose minutes are uncertain between 14′ and 15′, see note \emph{c} on ch. XXVIII (p. 214).

With the minutes of \emph{Mars} corrected to 58′, the comparison of al-Battānī with Ptolemy is this:

\Nal{241}{\small\LTab{lrrrrr}{ & \emph{Saturn} & \emph{Jupiter} & \emph{Mars} & \emph{Venus} & \emph{Mercury} \\
\midrule
al-Battānī & 244° 28′ & 164° 28′ & 126° 58′ & 82° 14′ & 201° 28′ \\
Ptolemy & 224 10 & 152 9 & 106 40 & 46 10 & 181 10 \\
\midrule
difference & 20° 18′ & 12° 19′ & 20° 18′ & 36° 4′ & 20° 18′ \\}}

So a discrepancy of 8 degrees is in fact found in Jupiter, as al-Battānī had indicated; the great difference in Venus comes from al-Battānī's having established, against Ptolemy's opinion, that its apogee agrees in longitude with the apogee of the sun.

The difference 20° 18′ (due to precession), however, answers to an interval of 1340 Julian years, not to the 742 or 743 that lie between the epoch of Ptolemy and the epoch of al-Battānī. In the catalogue of the fixed stars (and see also ch. LI, p. 124) he had increased the Ptolemaic longitudes by 11° 10′; why he used an increase of 20° 18′ in the apogees of the planets I do not know. Plainly he relied on his own observations; but it is strange that he did not speak of these 20° 18′ − 11° 10′ = 9° 8′ added to the precession\footnote{Against Ptolemy's apogees for his own time (see the translator's note on p. 239) al-Battānī's are greater by 11° 28′ for Saturn, Mars and Mercury, by 3° 28′ for Jupiter, exactly 8° less, and by 27° 14′ for Venus. 11° 28′ is close to the precession of the 743 years at al-Battānī's 1° in 66 years (11° 15′) and only 18′ more than the 11° 10′ of his star catalogue; the 20° 18′, the 1340 years and the 9° 8′ come from comparing al-Battānī's apogees with Ptolemy's for the epoch of Nabonassar.}.

It should also be noted that the authors of the \emph{Tested Tables}, who determined the apogees in the year 199 of Yazdajird (beginning 28 Apr. 830), 215 H (beginning 27 Feb. 830), found longitudes exceeding Ptolemy's by much more than should have arisen from precession alone\footnote{Against Ptolemy's apogees for his own time the longitudes of the \emph{Tested Tables} are greater by 9° 50′, 11° 32′, 9° 3′, 27° 39′ and 11° 0′, close, except for Venus, to the 10° 30′ of precession in the 693 years from 137 to 830 at 1° in 66 years.}. They are\PrNote{1}{241}{The numbers of the \emph{Tested Tables} are in Ibn Yūnus ch. VI (Caussin pp. 234–236, Delambre p. 93), but not without errors. With the help of the work of Ḥabash (who keeps those apogees), f. 28r (compared with 17v), I have corrected in Saturn 8\textsuperscript{\itshape s} 2° 50′ \AR{ح~ب~ن} for Ibn Yūnus' 8\textsuperscript{\itshape s} 4° 30′ \AR{ح~د~ل}, and in Mars 4\textsuperscript{\itshape s} 4° 33′ \AR{د~د~لج} for 3\textsuperscript{\itshape s} 3° 33′ \AR{ج~ج~لج}.}:

{\small\LTab{lrrrrr}{ & \emph{Saturn} & \emph{Jupiter} & \emph{Mars} & \emph{Venus} & \emph{Mercury} \\
\midrule
\emph{Tested Tables} & 242° 50′ & 172° 32′ & 124° 33′ & 82° 39′ & 201° 0′ \\
Ptolemy & 224 10 & 152 9 & 106° 40 & 46 10 & 181 10 \\
\midrule
difference & 18° 40′ & 20° 23′ & 17° 53′ & 36° 29′ & 19° 50′ \\}}

That the longitude of the apogee of the sun is the same as that of Venus had already been established by the \emph{Tested Tables}; so too almost all the later Arabs\PrNote{2}{241}{Likewise, among us, the \emph{Alfonsine Tables} and Peurbach; see J. B. Riccioli, \emph{Almagestum Novum astronomiam veterem novamque complectens}, Bologna 1651, vol. I, p. 563.}.

[The comparison of the longitudes of the apogees of the superior planets found by Ptolemy and al-Battānī with the longitudes computed from the elements collected by Leverrier\PrNote{3}{241}{[His elements for 1 January 1850 are these: {♄} long. of the apogee 270° 7′, annual variation + 70.403″; {♃} apogee 191° 55′, var. + 57.910″; {♂} apogee 153° 18′, var. + 66.242″. — Schiaparelli.]} is this:

{\small\LTab{lrrr|rrr}{ & \emph{AD 140} & \emph{Ptolemy\footnotemark{}} & \emph{error} & \emph{AD 880} & \emph{al-Battānī} & \emph{error} \\
\midrule
Saturn & 236° 41′ & 224° 10′ & − 12° 31′ & 251° 9′ & 244° 28′ & − 6° 41′ \\
Jupiter & 164 25 & 152 9 & − 12 16 & 176 19 & 164 28 & − 11 51 \\
Mars & 121 50 & 106 40 & − 15 10 & 135 27 & 126 58 & − 8 29 \\}}\footnotetext{Ptolemy's column again holds his apogees for the epoch of Nabonassar; with those for his own time, 233°, 161° and 115° 30′, his errors are − 3° 41′, − 3° 25′ and − 6° 20′.}

It is difficult to pass judgment on these differences, for the eccentric of the Ptolemaic hypothesis does not answer exactly to the Keplerian ellipse. The circular and uniform motion of the planet on the epicycle represents the elliptical and unequal motion of the earth about the sun only approximately, not precisely. So the ancients and the Arabs, to express the observations rightly, transferred the effect of the eccentricity and of the inequality of the motion of the earth to the eccentric; from which it follows that the eccentricities and apogees of Ptolemy and of the Arabs are nothing but compositions of the eccentricity and apogee of the planet with the eccentricity and apogee of the earth's orbit. \Nal{242}If anyone wished to judge how much perfection those observations attained, he would have to undertake a long analysis for each planet. It is certain that the columns I have headed \emph{errors} follow partly in fact from the imperfect theory, and partly from the fact that the data of the ancients cannot be compared directly with those of today.

As for \emph{Venus}, whose apogee in al-Battānī and almost all the Arabs does not differ from the apogee of the sun, it must be noted that the eccentricity of the elliptical orbit that Venus describes about the sun is very small, so that this orbit can be considered an exactly circular epicycle; the deferent then becomes the orbit of the sun itself, about which, as we know today, the planet revolves. Although al-Battānī and the authors of the \emph{Tested Tables} did not know this last fact, they nevertheless understood that the motion of Venus can be represented well when its \emph{eccentric deferent} is given \emph{the same eccentricity and the same apogee} as the orbit of the sun has. So there is not only the same longitude of the apogee, but also the same eccentricity and equation of the center, as appears from al-Battānī's tables. Ptolemy, on the other hand, used the same eccentricity and equation of the center (\emph{Almag.} III, 5 and XI, 11, ed. Halma vol. I, p. 201, and II, 307), but put the apogee of Venus about 20° from the apogee of the sun\PrNote{1}{242}{Moreover, he always makes the apogee of the sun immovable (see note \emph{c} on ch. XXVIII, pp. 216–18), but gives the apogees of the planets the motion of precession.}\footnote{For his own time Ptolemy puts the apogee of Venus at {♉} 25° and that of the sun at {♊} 5° 30′, 10° 30′ apart; about 20° (19° 20′) is their distance with the apogee of Venus for the epoch of Nabonassar, 46° 10′, used on p. 241.}. — Who judged more rightly cannot be decided until it has first been well established, with hard labor, how the eccentric of Venus represents the composition of the elliptical orbits of the earth and of Venus. — Schiaparelli.]

III. — \emph{The anomalies of Venus and Mercury}, which he says (ll. 12–15) he found greater than the Ptolemaic ones. — Between the epoch of the tables of the Almagest (137) and the epoch of al-Battānī (879–880) there were about 740 Julian years. In this interval of time the motions in anomaly were, according to

{\small\LTab{lrr}{ & \emph{{♀}} & \emph{{☿}} \\
\midrule
al-Battānī & 317° 32′ 14″ & 175° 5′ 43″ 20‴ \\
Ptolemy & 313 3 47 16‴ & 174 9 3 0 \\
\midrule
difference & 4° 28′ 26″ 44‴ & 0° 56′ 40″ 20‴ \\}}

In Mercury, therefore, I have put 1° for the 2 1/2° of the codex and the 11 1/2° of Plato.

The authors of the \emph{Tested Tables} (in Ibn Yūnus, ch. VI, Caussin 236) had already found the motion in anomaly of Venus a little greater than Ptolemy's; they had established 225° 2′ 0″ 2‴ in 365 days; Ptolemy 225° 1′ 32″ 28‴ $34^{\mathrm{IV}}$; Ḥabash (f. 53r) 225° 1′ 51″ 30‴ $53^{\mathrm{IV}}$.

\setcounter{footnote}{0}\ComHead{On chapter 32}{A32}{}{On chapter 32}

\ComPar{A32a}{a}{\Go{la-n67}{p. 67, ll. 16–22}.}{}

The \emph{era of Alexander Dhū l-Qarnayn}\PrNote{2}{242}{That is, the Two-Horned. The name is in the \emph{Qurʾān} XVIII, 82 ff.; it arose from the images in which Alexander the Great, as son of Jupiter Ammon, was portrayed with two horns. [\emph{Translator:} XVIII, 82 is Flügel's numbering of the verse, 83 in the Cairo numbering now usual. Nallino's Addenda et emendanda (Part I, p. LXXIV) add that he had given this explanation after several scholars, chiefly because Clement of Alexandria complains that Alexander had himself portrayed in the likeness of a god, with horns; the true origin of the name is shown by Fr. Kampers, \emph{Alexander der Grosse und die Idee des Weltimperiums in Prophetie und Sage}, Freiburg i. Br. 1901, pp. 71–85: in the legends of Alexander current in the East, above all among the Syrians, in the first centuries of the Christian era, he appears as the restorer of a new age and the saviour of the world, like the Messiah of the Hebrews, and is therefore given the two horns that Jewish writings call the emblem of the Messiah. All this flows from very ancient Babylonian beliefs (E. Schrader, \emph{Die Keilinschriften und das Alte Testament}, 3rd ed. by H. Zimmern and H. Winckler, Berlin 1902, pp. 380–82), for which Naram-Sin, king of Babylonia, was already portrayed with two horns 25 centuries before Alexander. The Addenda are translated with Part I's front matter.]} is the \emph{Seleucid era}, whose epoch is commonly Monday 1 October 312 BC; but in al-Battānī, as I noted sufficiently on p. 67, note 1, it is \emph{Saturday 1 September 312}. — See also Barhebraeus, \emph{Syriac Astronomy}, p. 191 of the text: «The Greeks, in the time of paganism, began the year from the first Teshrī [October]; after they had accepted Christianity, from the month Ēlūl (= September)».

The \emph{era of Alexander of Macedon}, which al-Battānī mostly calls the \emph{era from the death of Alexander}, is the one on which the \emph{Handy Tables} (\Gr{κανόνες πρόχειροι}) of Ptolemy and Theon were built, which count the mean celestial motions «from the first year of Philip, son of Alexander\footnote{The Greek of note 1, \Gr{Φιλίππου τοῦ μετ’ Ἀλέξανδρον τὸν κτίστην}, says «of Philip, who came after Alexander the founder»; Philip was not Alexander's son.}, the founder of the city [of Alexandria]»\PrNote{1}{243}{\Gr{Ἀπὸ τοῦ πρώτου ἔτους Φιλίππου τοῦ μετ’ Ἀλέξανδρον τὸν κτίστην}; \emph{Commentaires de Théon d’Alexandrie sur les tables manuelles astronomiques de Ptolémée}, publiés et traduits par Halma, Paris 1822, vol. I, p. 2 (Ptol.) and 27 (Theon).}. \Nal{243}It is the \emph{era of Philip Aridaeus} (or Arrhidaeus), the successor, as they say, of Alexander the Great, whose brother by the same mother he was\footnote{Philip Arrhidaeus was the son of Philip II by Philinna of Larissa, Alexander's half-brother by the same father; «uterinus», by the same mother, does not fit.}; and so the Arabs mostly call it the \emph{era of Philip}. — Years of this era are sometimes mentioned in the \emph{Almagest}, where the observations of Hipparchus are treated; they are \emph{wandering} years there (that is, of 365 days, without the Julian intercalation), counted «from the death of Alexander», \Gr{ἀπὸ τῆς Ἀλεξάνδρου τελευτῆς}, and their epoch is Sunday 1 Thōth 425 of Nabonassar, that is, 12 November 324 BC. The same epoch, and with \emph{wandering} years too (whether Persian or Egyptian), is kept by al-Farghānī, Ḥabash, al-Masʿūdī, al-Bīrūnī, Ibn Yūnus, Kūshyār al-Jīlī and the rest; and so they put the interval between the Seleucid era and the era of Philip at 4341 days, that is, 11 wandering years, 10 months and 26 days\PrNote{2}{243}{In al-Masʿūdī, \emph{Tanbīh} 198, wrongly 12 years, 10 months, 20 days.}. — But in Theon's \emph{Handy Tables}, following an Alexandrian usage that arose in the first century AD, the years are \emph{Julian}, and the \emph{epoch of the era is 29 August 324} BC; al-Battānī (see p. 69, ll. 20–22) follows Theon, and so he puts the interval between the era of Dhū l-Qarnayn (counted from 1 September, not from 1 October) and the era of Alexander of Macedon at 12 Julian years less 3 days.

In the Persian work \emph{Āyīn-i Akbarī}, which Abū l-Faẓl ʿAllāmī composed in 1594 by order of Akbar, emperor of India, this is read about the Roman era (\emph{taʾrīkh-i rūmī}), that is, the era of Dhū l-Qarnayn: «Al-Battānī says that this era [is] from Philip, the father of Alexander Dhū l-Qarnayn, but names it after the name of his son, because of his fame. In his tables he sets the roots of the mean motions at this era»\PrNote{3}{243}{\emph{The Áin i Akbari of Abul Fazl i Mubárak i ’Allámí}, edited by H. Blochmann, Calcutta 1867–77, vol. I, p. 275 (= translated by H. Blochmann and H. S. Jarrett, Calcutta 1873–94, vol. II, p. 25; but in this place the translation is not good).}.

I have already spoken of the \emph{names of the Coptic months} among the Arabs on p. 209, note 3; now I add a survey of them\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIV) add that the origin of the names of several Coptic months is very well discussed by A. Wiedemann, «Zu den ägyptischen Monatsnamen», in the Orientalistische Litteratur-Zeitung, vol. VI, 1903, cols. 5–7.}:

{\small\LTab{lllll}{\emph{Memphitic} & \emph{Greek} & \emph{Arabic\PrMark{4}} & \emph{Theban} & \emph{Arabic\PrMark{5}} \\
\midrule
{\Wd{CO}{ⲑⲱⲟⲩⲧ}} & \Gr{ϑώϑ} & \emph{tūt} & {\Wd{CO}{ⲑⲟⲟⲩⲧ}} & \emph{tūt} \\
{\Wd{CO}{ⲡⲁⲟⲡⲓ}} & \Gr{φαωφί} & \emph{bawūfī} & {\Wd{CO}{ⲡⲁⲟⲡⲉ}} & \emph{bābah} \\
{\Wd{CO}{ⲁⲑⲱⲣ}} & \Gr{ἀϑύρ} & \emph{atūr} & {\Wd{CO}{ϩⲁⲑⲱⲣ}} & \emph{hatūr} \\
{\Wd{CO}{ⲭⲟⲓⲁⲕ}} & \Gr{χοϊάκ} & \emph{shuwāq} & {\Wd{CO}{ⲭⲟⲓⲁϩⲕ}} & \emph{kiyahk} \\
{\Wd{CO}{ⲧⲱⲃⲓ}} & \Gr{τυβί} & \emph{ṭūbī} & {\Wd{CO}{ⲧⲱⲃⲉ}} & \emph{ṭūbah} \\
{\Wd{CO}{ⲙⲉⲭⲓⲣ}} & \Gr{μεχίρ} & \emph{mākīr} & {\Wd{CO}{ⲙ̄ϣⲓⲣ}} & \emph{amshīr} \\
{\Wd{CO}{ⲫⲁⲙⲉⲛⲱⲑ}} & \Gr{φαμενώϑ} & \emph{fāmīnūth} & {\Wd{CO}{ⲡⲁⲣⲙϩⲁⲧ}} & \emph{barmahāt} \\
{\Wd{CO}{ⲫⲁⲣⲙⲟⲩⲑⲓ}} & \Gr{φαρμουϑί} & \emph{fārmūthī} & {\Wd{CO}{ⲡⲁⲣⲙⲟⲩⲧⲉ}} & \emph{barmūdhah} \\
{\Wd{CO}{ⲡⲁϣⲱⲛⲥ}} & \Gr{παχώμ} & \emph{bākhūn} & {\Wd{CO}{ⲡⲁϣⲱⲛⲥ}} & \emph{bashans} \\
{\Wd{CO}{ⲡⲁⲱⲛⲓ}} & \Gr{παϋνί} & \emph{bāwūnī} & {\Wd{CO}{ⲡⲁⲱⲛⲉ}} & \emph{bawūnah} \\
{\Wd{CO}{ⲉⲡⲏⲡⲓ}} & \Gr{ἐπιφί} & \emph{efīfī} & {\Wd{CO}{ⲉⲡⲏⲡ}} & \emph{abīb} \\
{\Wd{CO}{ⲙⲉⲥⲱⲣⲏ}} & \Gr{μεσορῆ} & \emph{māsūrī} & {\Wd{CO}{ⲙⲉⲥⲱⲣⲏ}} & \emph{misrī} \\}}\PrText{4}{243}{When the wandering years of Nabonassar are concerned.}\PrText{5}{243}{When they are not referred to the era of Nabonassar; they are still in use in Egypt.}

\ComPar{A32b}{b}{\Go{la-n68}{p. 68, l. 23} ff.}{\Nal{244}}

\emph{The era of the Copts.} — Among the other Arabic writers known to me three eras are designated by this name: 1) the era of Nabonassar, 2) the era of Philip Aridaeus, 3) the era of Diocletian or of the Martyrs\PrNote{1}{244}{The era of Nabonassar and the era of Philip are in al-Farghānī, ed. Golius, ch. I, p. 6; that of Diocletian in Ḥabash f. 4v, Ibn Yūnus (Delambre 96) and al-Maqrīzī (\emph{al-Mawāʿiẓ wa-l-iʿtibār fī dhikr al-khiṭaṭ wa-l-āthār}, Būlāq 1270 H, vol. I, pp. 261–262); the era of Nabonassar in al-Masʿūdī, \emph{Prairies} vol. III, p. 400; those of Nabonassar, Philip and Diocletian in al-Masʿūdī, \emph{Tanbīh} p. 198. — Abū l-Faẓl ʿAllāmī says only that it is ancient (vol. I, p. 274 = transl. II, 23).}. But al-Battānī means none of these. From what he relates later in this chapter and in ch. XLII it is plain that it is an era with \emph{Julian} years, whose epoch is Friday 29 August 25 BC, for it is 287 Julian years less 3 days distant from the era of Dhū l-Qarnayn.

It is, then, a form of the \emph{era of Augustus} or \emph{of Actium}. Ptolemy mentions this era incidentally, \emph{Almag.} III, 6 (ed. Halma vol. I, p. 204), from which passage Ideler, \emph{Handbuch der mathematischen und technischen Chronologie}, Berlin 1825–26, vol. I, p. 116, deduced that its epoch was 1 Thōth 719 of Nabonassar, that is, Sunday 31 August 30 BC, and that its years were vague Egyptian years\PrNote{2}{244}{Petavius and the book \emph{L’art de vérifier les dates} have 29 Aug. 30 BC, because they wrongly think that the years of the era were Julian years from the beginning. — To the first year of Augustus Ptolemy refers the mean places of the sun, the moon and the planets in the \emph{Canobic Inscription}, which follows the Hypotheses (\emph{Hypothèses de C. Ptolémée, publiées et traduites par Halma}, Paris 1820, p. 59).}.

The difference that al-Battānī has in the epoch of the era must, I think, be explained in this way. Theon relates in the \emph{Handy Tables} (ed. Halma, vol. I, pp. 30–32; see Ideler I, 158 ff.) that the first day of the month Thōth of the vague Egyptian year coincides again with the first day of Thōth of the fixed Alexandrian (or Julian) year after a period of 1460 fixed years, or 1461 wandering years; and that this happened «\emph{in the fifth year of Augustus}» (so on p. 30), or «\emph{five years after the beginning of the reign of Augustus}» (so on p. 32). For this reason, Theon adds, one starts from this fifth year when days of the wandering year have to be turned into days of the fixed Alexandrian year.

Theon's passage gives two pieces of information that disagree with each other. For if that period was completed in the fifth year of Augustus, the epoch of Theon's era becomes \emph{Friday 30 August 26} BC\footnote{30 August 26 BC was a Thursday; 29 August 25 BC, 365 days later, was a Friday.}; and so Mommsen, Lepsius and Th. H. Martin\PrNote{3}{244}{Who treated the question at length in his \emph{Sur la date historique d’un renouvellement de la période sothiaque}, pp. 239–244 and 293–294 (in Mémoires présentés par divers savants à l’Académie des Inscriptions, 1st series, vol. VIII, part 1, 1869). R. Schram follows this opinion implicitly, \emph{Hilfstafeln für Chronologie} (in Denkschriften der kais. Akad. der Wissenschaften zu Wien, mathem. Cl., vol. XLV, 1892).} think it was, relying on many historical arguments. But if the period was completed 5 years after the beginning of the reign of Augustus, the epoch of the era becomes \emph{Friday 29 Aug. 25} BC; and in this way, but not well, Halma, Biot and Letronne among the moderns, and al-Battānī among the ancients, understood it. The years of this era are Julian.

So the Copts who used this era (which should be called \emph{Alexandrian} rather than \emph{of Augustus}), beginning the year on 29 August, preceded by three days, as al-Battānī says, the Greek-Egyptians, whose first day of the year was 1 September.

Al-Battānī adds that in every fourth year the difference is not of \emph{three} but only of \emph{two} days: «they [i.e. the Greek-Egyptians] in every fourth year run ahead of them [i.e. the Copts] by one day». \Nal{245}I find the explanation of this in a chronological fragment of the emperor Heraclius that Halma edited (\emph{Commentaires de Théon sur les tables manuelles}, vol. III, p. 106). For it relates that «the Alexandrians put the intercalary day at the end of the year that precedes the Roman leap year; then, therefore, they begin their year not on the third but only on the second day before September». Al-Battānī plainly means this usage, which is set out more fully by al-Bīrūnī, \emph{Chron.}, pp. 141 and 196 of the text (137 and 176 of the translation), and is still in force among the Copts today; so, after the Coptic intercalary year, up to the end of February of the Gregorian leap year, the correspondence of the months changes by one day\PrNote{1}{245}{The following numbers hold from 1 March 1900 to 28 February 2100, in which interval of time the Gregorian calendar runs 13 days ahead of the Julian. — The Copts today use the era of Diocletian or of the Martyrs, whose epoch is Friday 29 Aug. 284.}:

{\small\LTab{llll}{1 tūt & = 11 Sept.; & in the intercalary years: & 12 Sept. \\
1 bābeh & = 11 Oct. & » » » & 12 Oct. \\
1 hatūr & = 10 Nov. & » » » & 11 Nov. \\
1 kiyahk & = 10 Dec. & » » » & 11 Dec. \\
1 ṭūbah & = 9 Jan. & » » » & 10 Jan. \\
1 amshīr & = 8 Feb. & » » » & 9 Feb. \\
1 barmahāt & = 10 Mar. &  &  \\}}

Martin, loc. cit., pp. 282–283, explains the origin of the Alexandrian usage in this way: it is probable that the Alexandrian tetraëteris, or four-year cycle, imitated a Sothiac four-year cycle that perhaps had its fourth year as the leap year; and that at the time when the fixed Alexandrian year was established, the Sothiac leap year was the third year of the Julian four-year cycle.

The era of Augustus of whatever kind, the Ptolemaic as well as the Theonian, was in force in Egypt itself for no long time. So it is rarely mentioned by Oriental writers, and not always rightly, it seems. From what Ḥabash, ff. 3r and 5r, and al-Bīrūnī, \emph{Chron.}, pp. 29, 137, 141 and 196 of the text (33, 133, 137, 176 of the translation), say about the era of Augustus (\emph{taʾrīkh Oghusṭos}), it is plain that they interpreted Theon's passage in the same way as al-Battānī, and put the epoch of the era on 29 Aug. 25 BC. But Kūshyār al-Jīlī\PrNote{2}{245}{In Ideler, \emph{Handb. d. mathem. Chron.}, II, 628, 632–633. — He wrote about 400 H (1009–1010); see Suter, \emph{Die Mathem.}, pp. 83–84, no. 192.}, Ibn Yūnus\PrNote{3}{245}{In ch. I, in Delambre p. 96, where, in line 5 from the foot of the page, 241287 is a typesetter's error for 241281.}, al-Khāzinī (\emph{al-Zīj al-Sanjarī}, book I, section I, ch. II, f. 22v) and al-Kharaqī (treatise III, ch. VI, Paris codex f. 118v) reckon the era of Augustus in such a way that its epoch is deduced to be, beyond doubt, Thursday 13 November 30 BC; so it does not even agree with Ptolemy's Sunday 31 Aug. 30 BC. The cause of this difference I do not know. Abū l-Faẓl ʿAllāmī (\emph{Āyīn-i Akbarī}, vol. I, p. 275 = II, 25 of the translation) says only that the era of Augustus begins at the beginning of the reign (that is, in 30 BC), and that its years are Julian, but its months Coptic.

\ComPar{A32c}{c}{\Go{la-n70}{p. 70, ll. 18–23}.}{}

\emph{To compute on what day of the Roman year of the era of Dhū l-Qarnayn (or of the Seleucids) the first day of a given Persian year} (according to the era of Yazdajird) \emph{falls.} — From 366, says al-Battānī, let there be taken 77 days + as many days as there are Roman years in a quarter of the years of the era of Dhū l-Qarnayn elapsed since the epoch of Yazdajird; let what remains from the subtraction be counted, beginning from the first day of Aylūl (September); the first day of the Persian year will come out.

\Nal{246}The rule will serve until the remainder is found to be 0, that is, until the equation $366 = 77 + \frac{x}{4}$ arises, from which is deduced $\frac{x}{4} = 366 - 77 = 289$, and $x = 289 \times 4 = 1156$ Julian years. So the rule can be used up to the first day of the Julian year 1156 of Yazdajird = 1788, which was amply sufficient for al-Battānī's readers.

Once 1156 Roman years have elapsed after Yazdajird, that is, when the remainder $366 - \left(77 + \frac{x}{4}\right)$ is negative, one must not go forward from 1 Aylūl (September) with this remainder, but back.

\setcounter{footnote}{0}\ComHead{On chapter 33}{A33}{}{On chapter 33}

\ComPar{A33a}{a}{\Go{la-n71}{p. 71, ll. 14–15}.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIV) add to this note: see also Samps Puchar, cited in the notes on the tables, vol. II, pp. 72–77.}}{}

[«\emph{But do not count with them the year in which you are, unless the noon of the last day of Subāṭ} [February] \emph{has already passed}».

To avoid the inconvenience that arises from an intercalary day placed in the middle of the year, al-Battānī set up the epochs of the tables for a fictitious year, whose beginning is not 1 Aylūl (September) but the preceding 1 Ādhār (March); and so in the tables of the monthly motions (vol. II, pp. 74, 87, 104, 107) he always put Ādhār as the first month, not Aylūl. In this way the intercalary day is the last of his fictitious year; the numbers that answer to the single months in the tables remain unchanged in leap years and in common years alike, except for Subāṭ, which, however, never needs to be used, for when Subāṭ is complete the year too is complete.

So the epochs of the mean motions for the single years on p. 72 of vol. II of the tables are not for the beginning of Aylūl of that year, but for the noon of the first day of the preceding Ādhār (March). This will be plainer if one considers that for the year 1191 of Dhū l-Qarnayn the longitude of the sun is given as 342° 48′ 50″, which can never happen on the first day of September in the Julian reckoning, unless times most remote from al-Battānī and from us are to be thought of.

It is also to be noted that on p. 72 of vol. II the mean longitude of the sun in the year 1211 of Dhū l-Qarnayn is a whole number of degrees, without minutes and seconds; so I think that al-Battānī, in constructing his table, set out from the \emph{year 1211} of Dhū l-Qarnayn as from a fundamental epoch, and derived the other epochs from it with the help of the mean motions. — For the anomaly of the moon and the motion of the node, on the other hand, he seems to have taken the \emph{year 1191} as the fundamental epoch, for under this year the numbers are round. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 35}{A35}{}{On chapter 35}

\ComPar{A35a}{a}{\Go{la-n73}{pp. 73–74}.}{}

\emph{The computation of the twelve astrological houses.}

What Delambre has on pp. 45–48 does not serve to explain this chapter, for the division of the houses that Delambre chose is not the one that al-Battānī means. I shall first set out briefly what these houses are, following above all V. Nabod, \emph{Enarratio elementorum astrologiae, in qua praeter Alcabicii, qui Arabum doctrinam in compendio prodidit, expositionem atque cum Ptolemaei principiis collationem, de verae artis praeceptorum origine et usu satis disseritur}, Cologne 1560, pp. 116–122\PrNote{1}{246}{It is a long commentary, but without mathematical proofs, on the very well-known little book of Alcabitius (ʿAbd al-ʿAzīz al-Qabīṣī), who flourished in the tenth century; Suter, pp. 60–61, no. 132.}.

\Nal{247}Astrologers have various methods by which the whole heaven is divided in various ways into twelve parts, called \emph{houses}\PrNote{1}{247}{Or \emph{domicilia}; in Greek \Gr{τόποι}, «places»; in Firmicus \emph{loca}; among the Arabs \emph{bayt} (pl. \emph{buyūt}), «house», very rarely \emph{makān} (pl. \emph{amkina}), «places».}; all, however, agree in this, that six great circles, cutting one another in two opposite places and having a common diameter that runs from south to north, are thought to divide the whole heaven into twelve parts. But the ends of the diameter, at which those six circles cut one another, different astrologers place differently. Alcabitius and those who wrote on the division of the celestial houses before Campanus (thirteenth century) held, as Nabod relates, that these two points are the poles of the equator. Let there be two great circles, the one the meridian, the other the circle that passes through the point of the ecliptic lying on the horizon and cuts the equator at right angles. The \emph{equinoctial circle} then appears divided into four parts, of which each two opposite ones are equal. Let all these four parts be cut into three equal parts, and through the points of section and the poles of the equator let four circles be drawn (thus four \emph{circles of declination}), which with the two former will make the twelve houses\PrNote{2}{247}{Delambre, p. 501, seems wrongly to think that Alcabitius used circles of position.}. In this way the ecliptic is divided into twelve parts, of which only the opposite ones are equal; only once a day will the ecliptic appear divided into four equal parts, namely at the moment of time at which the beginnings of Aries and Libra fall on the horizon.

Others put the ends of the common diameter at the points of intersection of the horizon and the meridian; the other four great circles are therefore those that are called \emph{circles of position}. But on the method of drawing these circles they disagree, as Nabod relates\PrNote{3}{247}{Regiomontanus sets out the first three methods at length (Iohannes de Monteregio, \emph{Tabulae directionum profectionumque}, Venice 1485, problems XIV–XVI).}:

\emph{a}) Campanus and Gazulus\PrNote{4}{247}{Iohannes Gazulus of Ragusa lived at the beginning of the fifteenth century.} take the \emph{vertical} circle that passes through the points of rising and setting and is divided by the meridian and the horizon into four equal quadrants; they divide each quadrant of the vertical into three equal sections and draw the \emph{circles of position} through the points of section. So the twelve houses are twelve equal lunes.

\emph{b}) Regiomontanus, in problem XIV of the \emph{Tabulae directionum}, supposes the \emph{equinoctial circle} divided into equal quadrants by the meridian and the oblique horizon; the quadrants are then cut into three equal parts of 30 degrees, and the \emph{circles of position} are drawn through the points of section.

Others, lastly, such as Johannes Schöner\PrNote{5}{247}{Born 1477, died 1547. A dissertation on the celestial houses is found also at the end of his work entitled \emph{Tabulae resolutae astronomicae} I. Schoneri, Wittenberg 1587.}, think that the \emph{ecliptic} is divided into four quadrants by the horizon and by the great circle passing through both poles of the ecliptic and through the zenith; that the quadrants are cut into three equal parts; that through the points of section and the poles of the ecliptic four other \emph{circles of latitude} are drawn; and that in this way the ecliptic and the celestial sphere are divided into twelve equal houses. «That all astrologers have adapted their judgments to these», says Nabod, «has been handed down by many. And that this is true cannot be denied, if it is understood of Firmicus, Albohali\PrNote{6}{247}{That is, Abū ʿAlī Yaḥyā al-Khayyāṭ; he flourished at the end of the eighth and the beginning of the ninth century; Suter pp. 9–10, no. 17.}, Albumasar\PrNote{7}{247}{Abū Maʿshar, d. 28 Ramaḍān 272 H (8 March 886); Suter pp. 28–30, no. 53.}, Albubater\PrNote{8}{247}{Al-Ḥasan ibn al-Khaṣīb, ninth century; Suter pp. 32–33, no. 62.}, Bonatus\PrNote{9}{247}{Guido Bonatti lived about 1230–1300.} and the like». \Nal{248}But that Ptolemy divided the \emph{equator} into 12 equal parts (of 30 degrees, that is, of two equinoctial hours each), Nabod tries to deduce from various passages of the Tetrabiblos, against the opinion of other authors.

These twelve points of the \emph{ecliptic}, however they are determined, are called \emph{cusps} or \emph{beginnings of the houses}. Of them four are of the greatest moment; they have the names \Gr{κέντρα, γωνίαι}, \emph{cardines geniturae}, \emph{anguli} (the cardines of the nativity, the angles), and in Arabic \emph{pegs} (\emph{watad}, pl. \emph{awtād})\footnote{Nallino writes \emph{paxillus}, «peg», for the Arabic \emph{watad}; below, and in the English of the zīj, these four points are called cardines.}: they are 1) the \emph{ascendant}, \emph{the horoscoping part} (\Gr{ἀνατολή, ἀνατέλλων, μοῖρα ὡροσκοποῦσα, ὡροσκόπος}, \emph{ṭāliʿ}), namely the point of the ecliptic on the eastern horizon at a given moment of time; 2) the \emph{lower midheaven} (\Gr{ὑπόγειον, ἀντιμεσουράνημα, ἀντιμεσουρανῶν, ὑποχϑόνιον κέντρον}, \emph{watad al-arḍ}, «the peg of the earth», \emph{al-rābiʿ}, «the fourth»), namely the point of the ecliptic on the lower meridian; 3) the \emph{setting} (\Gr{δύσις, δύνων}, \emph{al-ghārib}, «the setting one»), or the point of the ecliptic on the western horizon; 4) the \emph{midheaven} (\Gr{μεσουράνημα, μεσουρανῶν}, \emph{watad wasaṭ al-samāʾ}, «the peg of the middle of heaven», \emph{al-ʿāshir}, «the tenth»), which is the place of intersection of the ecliptic and the upper meridian. In every division the order of the cardines and of the houses is always the same, namely in the succession of the signs.

On the virtues of each house the books of astrology may be consulted.

As appears from the very rules of the computation, al-Battānī's division of the houses is beyond doubt the one that Alcabitius and the Jew Ibn Ezra (Avenezra, in Nabod, loc. cit.) teach; I find the same in Ḥabash ff. 102r and 108v, in Abū l-Wafāʾ\PrNote{1}{248}{Carra de Vaux, \emph{L’Almageste d’Abû ’l-Wéfa al-Bûzdjâni} (Journal Asiatique, 8th series, vol. 19, 1892, p. 428).}, in Ulugh Beg pp. 145–146 of the text (195–196 of the translation), and here and there in the \emph{Libros del saber de astronomia} that King Alfonso X had compiled from Arabic sources. Ptolemy seems to have had it in mind in the \emph{Tetrabiblos}; see Nabod, loc. cit., and what I shall cite below from the \emph{Libros del saber}.

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (181.00,158.00);
\draw[line width=1.10pt] (90.42,82.12) circle[radius=74.40];  % the meridian PSP'N
\draw[line width=1.41pt] (16.02,81.10) -- (164.82,82.49);  % the horizon NES
\draw[line width=1.23pt] (37.60,134.50) arc[start angle=53.77,end angle=18.37,radius=241.55];
\draw[line width=1.19pt] (21.27,109.56) arc[start angle=-131.93,end angle=-94.56,radius=232.15];
\draw[line width=1.16pt] (30.04,39.03) arc[start angle=-115.28,end angle=7.70,radius=84.41];
\draw[line width=1.18pt] (30.03,38.69) arc[start angle=-73.49,end angle=-34.01,radius=220.18];
\draw[line width=1.14pt] (30.04,38.89) arc[start angle=154.72,end angle=97.62,radius=155.35];
\draw[line width=1.19pt] (29.56,38.91) arc[start angle=178.39,end angle=74.02,radius=94.47];
\draw[line width=1.17pt] (30.28,39.01) arc[start angle=-160.50,end angle=-307.06,radius=77.29];
\fill (123.94,16.42) circle[radius=1.40];  % the dot of B'
\fill (112.30,44.93) circle[radius=1.45];  % the dot of 11
\fill (96.90,71.76) circle[radius=1.39];  % the dot of 12
\fill (77.46,97.47) circle[radius=1.43];  % the dot of a
\fill (65.26,110.23) circle[radius=1.48];  % the dot of 2
\fill (51.91,122.67) circle[radius=1.44];  % the dot of 3
\fill (37.50,134.52) circle[radius=1.34];  % the dot of B
\fill (157.62,51.07) circle[radius=1.10];  % the dot of X
\fill (125.87,55.69) circle[radius=1.32];  % the dot of XI
\fill (90.04,66.80) circle[radius=1.32];  % the dot of XII
\fill (59.67,81.69) circle[radius=1.32];  % the dot of A
\fill (46.28,89.75) circle[radius=1.34];  % the dot of II
\fill (33.97,98.75) circle[radius=1.32];  % the dot of III
\fill (21.58,109.23) circle[radius=1.06];  % the dot of IV
\node[rotate=-15.4] at (90.02,17.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.04pt}{7.47pt}{X}};
\node[rotate=-26.17] at (107.14,24.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{9.69pt}{h}};
\node[rotate=-31.23] at (113.82,30.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{4.12pt}{o}};
\node[rotate=-38.24] at (123.70,36.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.49pt}{u}};
\node[rotate=-46.42] at (134.61,45.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.51pt}{s}};
\node[rotate=-53.81] at (142.23,55.33) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{6.04pt}{e}};
\node[rotate=-24.99] at (78.00,41.25) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.88pt}{8.10pt}{XI}};
\node[rotate=-25.76] at (97.19,47.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{7.31pt}{h}};
\node[rotate=-31.41] at (103.42,52.35) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{4.14pt}{o}};
\node[rotate=-40.53] at (112.22,59.75) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.23pt}{u}};
\node[rotate=-51.01] at (121.96,68.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.22pt}{s}};
\node[rotate=-56.69] at (127.23,74.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{5.65pt}{e}};
\node[rotate=-37.34] at (58.70,63.59) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{14.39pt}{7.38pt}{XII}};
\node[rotate=-37.72] at (71.28,73.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{7.25pt}{h}};
\node[rotate=-39.24] at (75.43,78.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.84pt}{3.53pt}{o}};
\node[rotate=-42.02] at (83.89,86.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{3.91pt}{u}};
\node[rotate=-44.65] at (92.27,93.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.00pt}{s}};
\node[rotate=-46.47] at (99.16,98.47) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{5.54pt}{e}};
\node[rotate=-40.29] at (65.51,95.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.55pt}{5.53pt}{I}};
\node[rotate=-38.58] at (70.45,99.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{5.96pt}{h}};
\node[rotate=-36.76] at (75.14,104.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.27pt}{3.45pt}{o}};
\node[rotate=-34.84] at (80.63,108.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{3.43pt}{u}};
\node[rotate=-32.22] at (88.62,113.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{3.36pt}{s}};
\node[rotate=-30.57] at (94.18,116.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.51pt}{e}};
\node[rotate=-40.78] at (50.94,107.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.04pt}{6.91pt}{II}};
\node[rotate=-37.48] at (57.85,113.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{7.08pt}{h}};
\node[rotate=-34.26] at (64.21,119.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{3.90pt}{o}};
\node[rotate=-30.83] at (71.90,124.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{3.81pt}{u}};
\node[rotate=-27.11] at (80.91,129.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{3.91pt}{s}};
\node[rotate=-24.86] at (86.55,131.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{5.09pt}{e}};
\node[rotate=-50.97] at (37.11,117.95) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.30pt}{8.10pt}{III}};
\node[rotate=-37.24] at (50.04,130.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{6.89pt}{h}};
\node[rotate=-34.35] at (54.41,135.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.69pt}{4.00pt}{o}};
\node[rotate=-29.7] at (62.41,140.65) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{3.91pt}{u}};
\node[rotate=-24.87] at (71.56,145.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.05pt}{s}};
\node[rotate=-21.52] at (78.11,147.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.56pt}{e}};
\node at (128.40,8.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.49pt}{8.79pt}{B′}};
\node at (19.19,34.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.70pt}{9.99pt}{P}};
\node at (163.33,48.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.35pt}{6.19pt}{X}};
\node at (6.84,80.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.08pt}{7.84pt}{N}};
\node at (172.27,82.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.50pt}{9.86pt}{S}};
\node at (15.29,111.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.05pt}{7.84pt}{IV}};
\node at (31.12,139.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{8.43pt}{B}};
\node at (159.29,127.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.39pt}{11.18pt}{P′}};
\node at (60.08,76.05) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.24pt}{6.95pt}{A}};
\node at (92.76,86.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.48pt}{7.15pt}{E}};
\node at (99.60,59.33) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{10.48pt}{6.04pt}{♈}};
\node at (128.74,51.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.55pt}{5.94pt}{XI}};
\node at (78.80,65.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.97pt}{5.23pt}{XII}};
\node at (52.08,90.57) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.37pt}{6.12pt}{II}};
\node at (39.17,99.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{6.18pt}{III}};
\node[rotate=-25.02] at (126.59,21.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.52pt}{5.62pt}{10}};
\node[rotate=-24.39] at (117.46,42.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.29pt}{6.44pt}{11}};
\node[rotate=-30.5] at (102.38,70.33) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{5.93pt}{12}};
\node at (82.15,96.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{4.89pt}{a}};
\node[rotate=16.8] at (69.89,109.79) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{6.35pt}{2}};
\node[rotate=-9.95] at (56.99,122.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.83pt}{5.90pt}{3}};
\node at (41.70,134.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.80pt}{5.94pt}{4}};
\end{tikzpicture}}

Let PSP′N be the meridian, NES the horizon (where N is the north point, S the south, E the east), BB′ the celestial equator, A{♈}X the ecliptic, {♈} the beginning of Aries, P and P′ the poles of the equator, A the point of the ecliptic that is then on the eastern horizon, namely the ascendant. — Before all else al-Battānī bids us take the seasonal hours of the point A\PrNote{2}{248}{[So the seasonal hours of the ascendant, not the hours of the sun, as Delambre, p. 45, thinks. — Schiaparelli.]} («\emph{the times of the hours of the degree of the ascendant in that clime}») and double them; which is the same as dividing the arc \emph{a}B′ of the equator (the semidiurnal arc of the point A), the arc \emph{a}B (the seminocturnal arc) and their opposites in the western hemisphere into three equal parts each. When circles of declination are drawn through the points of section, two unequal series of lunes arise; in one of them each lune comprises two diurnal seasonal hours of the ascendant, in the other two nocturnal hours. The equator appears cut at \emph{a}, 2, 3, 4 … 10, 11, 12; the ecliptic at A (the ascendant), II, III, IV (the cardine of the earth) … X (the midheaven), XI, XII, which are the beginnings or cusps of the houses. Once the arcs of the equator are known, the tables of right ascensions will at once give the corresponding arcs of the ecliptic.

Knowing the semidiurnal and seminocturnal arcs of the ascendant is also knowing the right ascensions of the cardines, that is, of the cusps of the I, IV, VII and X houses. The others will be found by al-Battānī's rules\PrNote{3}{248}{[The angle B′P\emph{a} is the semidiurnal arc of the point A, the angle \emph{a}PB the seminocturnal arc of the same A, or the semidiurnal arc of its nadir. So if the semidiurnal arc of any point of the ecliptic is added to the semidiurnal arc of its nadir, 180° always results; likewise the sum of a larger and a smaller lune will always be $\frac{180^\circ}{3} = 60^\circ$. Hence al-Battānī's rule on p. 74, ll. 9–10. — Schiaparelli.]}:

\Nal{249}\LDisp{}{$\displaystyle \text{RA of the beginning of XI} = \text{RA of the midheaven} + \dfrac{\text{semid. arc of the ascendant}}{3}$}

\LDisp{}{$\displaystyle \text{RA of the beginning of XII} = \text{RA of the beginning of XI} + \dfrac{\text{semid. arc of the ascendant}}{3}$}

\LDisp{}{$\displaystyle \text{RA of the beginning of II} = \text{RA of the ascendant} + \left(60^\circ - \dfrac{\text{semid. arc of the ascendant}}{3}\right)$}

\LDisp{}{$\displaystyle \text{RA of the beginning of III} = \text{RA of the beginning of II} + \left(60^\circ - \dfrac{\text{semid. arc of the ascendant}}{3}\right)$}

The beginnings of V, VI, VIII and IX are the nadirs of XI, XII, II and III.

\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (148.40,152.00);
\draw[line width=1.22pt] (71.47,77.00) circle[radius=64.68];  % the circle of the equator
\draw[line width=1.00pt] (71.47,77.22) -- (61.82,13.04);  % the radius to 5
\draw[line width=1.02pt] (71.47,77.22) -- (106.91,22.89);  % the radius to 4
\draw[line width=1.08pt] (71.47,77.22) -- (122.21,36.89);  % the radius to 3
\draw[line width=1.06pt] (71.47,77.22) -- (132.47,55.49);  % the radius to 2
\draw[line width=1.09pt] (71.47,77.22) -- (136.15,76.55);  % the radius to a
\draw[line width=1.13pt] (71.47,77.22) -- (120.82,118.82);  % the radius to 12
\draw[line width=0.91pt] (71.47,77.22) -- (81.37,140.92);  % the radius to 11
\draw[line width=1.10pt] (71.47,77.22) -- (36.44,131.38);  % the radius to 10
\draw[line width=0.98pt] (71.47,77.22) -- (21.43,117.98);  % the radius to 9
\draw[line width=0.93pt] (71.47,77.22) -- (10.74,99.26);  % the radius to 8
\draw[line width=1.08pt] (71.47,77.22) -- (6.79,77.17);  % the radius to 7
\draw[line width=1.12pt] (71.47,77.22) -- (22.05,35.27);  % the radius to 6
\node at (63.24,6.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.97pt}{5.23pt}{5}};
\node at (112.16,18.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.11pt}{5.92pt}{4}};
\node at (127.86,32.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.42pt}{6.06pt}{3}};
\node at (139.88,54.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.94pt}{6.41pt}{2}};
\node at (143.83,77.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.09pt}{4.30pt}{a}};
\node at (130.67,119.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.87pt}{6.27pt}{12}};
\node at (79.76,148.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.70pt}{6.15pt}{11}};
\node at (31.43,137.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.47pt}{5.84pt}{10}};
\node at (13.67,122.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.57pt}{6.17pt}{9}};
\node at (4.75,102.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.54pt}{6.65pt}{8}};
\node at (1.31,76.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.46pt}{5.93pt}{7}};
\node at (18.52,31.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.68pt}{5.72pt}{6}};
\node at (50.04,34.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.41pt}{6.41pt}{V}};
\node[rotate=11.33] at (77.19,32.11) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.40pt}{7.19pt}{IV}};
\node[rotate=12.93] at (103.46,40.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.14pt}{6.77pt}{III}};
\node[rotate=15.9] at (112.14,53.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.32pt}{6.67pt}{II}};
\node[rotate=11.38] at (116.64,68.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.43pt}{6.90pt}{I}};
\node at (109.35,87.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{11.70pt}{6.98pt}{XII}};
\node at (91.11,112.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.98pt}{6.75pt}{XI}};
\node at (64.26,114.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{6.28pt}{X}};
\node at (39.90,110.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.57pt}{6.15pt}{IX}};
\node[rotate=8.0] at (34.39,97.55) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{13.95pt}{6.50pt}{VIII}};
\node at (28.66,84.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.81pt}{7.58pt}{VII}};
\node at (27.74,60.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.96pt}{6.99pt}{VI}};
\end{tikzpicture}}

So in this partition of the houses not only do two unequal series of lunes arise, but an absurdity is also found, which Delambre, p. 502, speaking of Alcabitius, notes in these words\PrNote{1}{249}{To make the matter plainer, I add a figure that shows the projection of the houses on the plane of the celestial equator.}: «Les six maisons dernières sont toujours diamétralement opposées aux six premières; il en résulte cependant une espèce d’absurdité. Le quart de l’équateur, entre le méridien et l’horizon occidental, se trouve divisé suivant les arcs nocturnes, quoiqu’il appartienne au jour; le quart entre l’horizon occidental et le méridien inférieur, est divisé suivant les heures du jour, quoiqu’il appartienne à la nuit. Au reste, le calcul de cette méthode est extrêmement simple, et c’est peut-être ce qui a fait passer sur l’absurdité que nous venons de remarquer» («The last six houses are always diametrically opposite the first six; a kind of absurdity results from it, however. The quarter of the equator between the meridian and the western horizon is divided according to the nocturnal arcs, although it belongs to the day; the quarter between the western horizon and the lower meridian is divided according to the hours of the day, although it belongs to the night. For the rest, the computation of this method is extremely simple, and that is perhaps what has made people pass over the absurdity we have just noted»).

Al-Battānī's method of computation is also found in the \emph{Libros del saber de Astronomia}, under the name either of Ptolemy or of al-Battānī. For vol. II, pp. 60–61 (\emph{Libro de las armellas}, book II, ch. XLIII): «De saber yguar las XII casas segund la opinion de Ptolomeo et de el Bateni» («To know how to equalize the 12 houses according to the opinion of Ptolemy and of el Bateni»); vol. II, p. 193 (\emph{Libro del astrolabio redondo}, book II, ch. LIX): «De saber ygualar las doze casas segun la opinion de Ptolomeo et de Veles»\PrNote{2}{249}{That is, \Gr{Οὐαλῆς}, the Arabs' Wālīs, Vettius Valens of Antioch, a very famous astrologer whose date is uncertain, between the second and the fourth century AD.} («To know how to equalize the twelve houses according to the opinion of Ptolemy and of Valens»); vol. III, p. 71 (\emph{Libros de la lámina universal}, part II, ch. LXII): «de saber ygualar las casas que caen entre los ángulos, segund la opinion de Ptolomeo» («to know how to equalize the houses that fall between the angles, according to the opinion of Ptolemy»); vol. III, p. 204 (\emph{Libro de la açafeha}, whose author is al-Zarqālī, ch. LVI): «De saber eguar las casas segund la oppinion de Ptholomeo» («To know how to equalize the houses according to the opinion of Ptolemy»): the computation does not differ from al-Battānī's\PrNote{3}{249}{Elsewhere the computation of Hermes is set out: vol. II, p. 193 (\emph{Libro del astrolabio redondo}, book II, ch. LX), vol. III, p. 72 (\emph{Libros de la lámina universal}, part II, ch. LXIII), and pp. 209–210 (\emph{Libro de la açafeha}, ch. LXIII).}. Nor are the rules that Ḥabash and Ulugh Beg (at the beginning of the chapter) teach any different.

\setcounter{footnote}{0}\ComHead{On chapter 36}{A36}{}{On chapter 36}

\ComPar{A36a}{a}{\Go{la-n75}{p. 75, ll. 27–30}.}{}

[What he says of the moon is true; as regards the sun, he ought to have added that for the numbers 95° and 265° one must put 90° + the greatest equation of the center and 270° − the greatest equation of the center; so, in round numbers, 92° and 268°.

\Nal{250}\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (114.00,146.00);
\draw[line width=1.39pt] (58.10,89.88) circle[radius=54.69];  % the circle about T
\draw[line width=1.52pt] (68.73,36.25) circle[radius=18.79];  % the epicycle about O
\draw[line width=0.99pt] (58.60,89.16) -- (71.74,16.94);  % the line from T through O to M
\draw[line width=1.07pt] (58.60,89.16) -- (46.71,21.32);  % the tangent TK, drawn on beyond K
\draw[line width=1.15pt] (58.60,89.16) -- (93.01,30.98);  % the tangent TI, drawn on beyond I
\draw[line width=0.81pt] (68.14,36.76) -- (49.96,39.75);  % the radius OK
\draw[line width=0.92pt] (68.14,36.76) -- (84.54,45.33);  % the radius OI
\node at (72.71,10.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.69pt}{7.46pt}{M}};
\node at (72.43,32.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.06pt}{7.11pt}{O}};
\node at (44.61,42.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{7.69pt}{K}};
\node at (85.26,50.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.24pt}{6.86pt}{I}};
\node at (50.79,91.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{7.23pt}{T}};
\end{tikzpicture}}

The cause of this is as follows. The mean motion, in the figure drawn here, is the motion of the center O of the epicycle; when the sun is at I, that is, on the line tangent to the epicycle, it also moves with the mean motion, for then its motion on the epicycle neither accelerates nor retards its angular velocity with respect to the earth T; and this happens when the arc MI (that is, the anomaly) = 90° + OTI = 90° + the greatest equation of the center. Similarly when the sun is on the other tangent; then the anomaly = MIK = 270° − KTO = 270° − the greatest equation of the center. In the sun the greatest equation is about 2°; so MI = 92°, MIK = 268°. In the moon, whose greatest equation at the syzygies amounts to 5°, MI = 95°, MIK = 265°, as al-Battānī has it.

As regards the moon, however, it must be noted that the greatest equation can change because of the eccentricity and reach 7° 40′; so at the quadratures, where the effect of the eccentricity is greatest, MI = 97° 40′, MIK = 262° 20′. All these considerations al-Battānī left out from too great a desire for brevity. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 37}{A37}{}{On chapter 37}

\ComPar{A37a}{a}{\Go{la-n75}{pp. 75–76}.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIV) add here a reference to his preface, p. XLIII.}}{}

The \emph{motion of the node} is retrograde, so it must be subtracted from 360°.

The names \emph{head} and \emph{tail} were unknown to the Greek astronomers, among whom \Gr{ὁ ἀναβιβάζων} [\Gr{σύνδεσμος}], «the ascending [node]», is the northern node, and \Gr{ὁ καταβιβάζων}, «the descending», the southern. Head and tail refer to the celestial Dragon, which the Gnostics and certain Greek astrologers of the first century AD had taken over from the superstitions of the Chaldaeans; see A. Bouché-Leclercq, \emph{L’astrologie grecque}, Paris 1899, pp. 121–123.

The word \emph{jawzahar}, from the Persian \emph{gawzahr} \AR{ڭوزهر}, means: 1) the parecliptic circle of the moon (see p. 45, note 3), or the lunar orbit; 2) the nodes of the lunar orbit, and especially the ascending node; 3) the nodes of the orbit of any planet. It is probably the Zend word \emph{gaocithra}, «[keeping] the seed of cattle», an epithet of the moon in the book called \emph{Avesta}; for they thought that the moon had kept the seed of the first bull and had produced from it the various kinds of herds\PrNote{1}{250}{F. Spiegel, \emph{Erânische Alterthumskunde}, Leipzig 1871–1878, vol. II, p. 70 (a passage that I. Pizzi pointed out to me).}. In Latin writers of the eleventh century and after, the Arabic name is often found corrupted into \emph{iozahar}, \emph{iehuzar}, \emph{gehuzahar}, \emph{geuzaar}, \emph{genzahar}, \emph{zeunzaar}, \emph{çeuçahat}; see M. Steinschneider, \emph{Lettera seconda a D. B. Boncompagni, intorno al libro «Saraceni cuiusdam de eris»}, Rome 1863, pp. 15–16 and 19.

\setcounter{footnote}{0}\ComHead{On chapter 38}{A38}{}{On chapter 38}

\ComPar{A38a}{a}{\Go{la-n76}{p. 76, ll. 10–17}.}{}

The \emph{argument of latitude}, which is the arc of the lunar orbit between a certain point of the orbit and the place of the moon at a given moment of time, Ptolemy and Theon (\emph{Tables manuelles} vol. I, p. 55 and passim) count from the \emph{northern limit} (\Gr{βόρειον πέρας}), that is, from the point of the lunar orbit at which the greatest northern latitude occurs; \Nal{251}it is 90° from the ascending (or northern) node. Al-Battānī, on the other hand, and the other Arabs compute the argument from the node itself, following the usage of the Indians; and the Indians in this probably followed the Chaldaeo-Greek astrologers, for whom the nodes of the moon, and especially the northern node, had great authority and power in nativities (or genitures): for if beneficent planets were found in it, even a mediocre and lowly nativity turned out more splendid and exalted. The astrologers themselves often count the nodes of the lunar orbit among the planets\PrNote{1}{251}{«On est tenté de reporter à des Chaldéens authentiques ou à des rénovateurs de vieilles superstitions orientales l’idée baroque qui consiste à assimiler aux planètes et à noter dans les thèmes de géniture les noeuds ascendant et descendant de l’orbite lunaire, qui font le tour de l’écliptique en dix-huit ans. Ptolémée ne connaît pas ou ne veut pas connaître ces planètes fictives: mais Tertullien, un demi-siècle plus tard, parle déjà de l’influence que leur attribuaient les astrologues. Les Grecs du Bas-Empire et surtout les Arabes firent grand état des noeuds écliptiques, appelés la Tête {☊} et la Queue {☋} du Dragon» («One is tempted to ascribe to genuine Chaldaeans, or to revivers of old Oriental superstitions, the baroque idea of treating as planets, and marking in the charts of nativity, the ascending and descending nodes of the lunar orbit, which go round the ecliptic in eighteen years. Ptolemy does not know, or does not wish to know, these fictitious planets; but Tertullian, half a century later, already speaks of the influence that the astrologers attributed to them. The Greeks of the Later Empire, and above all the Arabs, made much of the ecliptic nodes, called the Head {☊} and the Tail {☋} of the Dragon») (Bouché-Leclercq, loc. cit., pp. 121–22).}.

Al-Battānī's formula \LDisp{(\Gr{α})}{$\displaystyle \sin\,\text{lat.}\,\MoonSym = \dfrac{\sin\,\text{arg. of lat.} \times \sin\,\text{greatest lat.}\,\MoonSym}{R}$}\noindent{}is not found in Ptolemy and Theon\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIV) correct this statement: the rule is in Ptolemy, who says (V, 7; ed. Halma I, 315) that for computing the table of the moon's latitude «we have used the same demonstration (\Gr{δείξει}) by which we have already computed the arcs of the circle through the poles of the equator cut off between the equator and the ecliptic», that is, the declinations of the sun.}; it is very like the rule by which the declination of the sun is derived from the longitude and the obliquity of the ecliptic (pp. 12 and 162). In orthographic projection it is very easily gathered from the similarity of two triangles; nor does it differ from the very well-known theorem of right-angled spherical triangles \LDisp{}{$\displaystyle \sin\,\text{cathetus} : \sin\,\text{opposite angle} = \sin\,\text{hypotenuse} : R.$}

\setcounter{footnote}{0}\ComHead{On chapter 39}{A39}{}{On chapter 39}

\ComPar{A39a}{a}{\Go{la-n77}{p. 77, ll. 23–24}.}{}

From Ptolemy's geometrical constructions, V, 19 (ed. Halma vol. I, pp. 360–62), if \emph{A} denotes the angle that the ecliptic makes with the vertical circle passing through the moon, the equations that al-Battānī states below, p. 81, ll. 4–6, are easily deduced:

\LDisp{}{$\displaystyle \text{parallax in latitude} = \frac{\sin A \times \text{parallax in altitude}}{R}$}

\LDisp{}{$\displaystyle \text{parallax in longitude} = \frac{\cos A \times \text{parallax in altitude}}{R}\,.$}

From these follows the rule given here by al-Battānī: \LDisp{(\Gr{α})}{$\displaystyle \text{parall. in lat.} : \text{parall. in long.} = \sin A : \cos A.$}

\ComPar{A39b}{b}{\Go{la-n77}{p. 77, ll. 25–27}.}{}

[«\emph{The parallax always declines towards the side of latitude in which the degree} [\emph{of the ecliptic}] \emph{is that} etc.».

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (108.80,96.70);
\draw[line width=1.35pt] (9.92,87.40) arc[start angle=-135.22,end angle=-119.43,radius=318.57];
\draw[line width=1.38pt] (105.25,76.87) arc[start angle=76.79,end angle=93.43,radius=363.30];
\draw[line width=1.30pt] (38.92,22.47)--(41.73,25.99) (42.90,27.76)--(44.39,30.27) (45.83,32.43)--(47.78,35.86) (48.85,37.18)--(50.43,40.73) (51.65,42.75)--(53.24,46.25) (56.19,52.52)--(57.32,55.67) (58.02,57.58)--(58.93,60.54) (59.91,63.10)--(60.95,66.39);
\draw[line width=1.30pt] (53.65,47.07)--(54.35,49.87);
\node at (38.67,13.87) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.61pt}{6.52pt}{Z}};
\node at (84.21,33.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.45pt}{7.39pt}{B}};
\node at (57.49,42.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{7.16pt}{L}};
\node at (67.99,63.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.10pt}{6.98pt}{L′}};
\node at (104.52,83.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{6.86pt}{H}};
\node at (9.58,91.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{7.51pt}{A}};
\node at (49.80,90.31) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{40.08pt}{6.88pt}{horizon}};
\end{tikzpicture}}

The passage is not clear enough and perhaps somewhat corrupt. If an arc of a great circle is drawn from the zenith to the point of the ecliptic (or rather of the parallel of latitude) at which the moon is, the parallax in latitude becomes southern or northern according as this arc, produced beyond the ecliptic (or the parallel of latitude), tends towards the south or towards the north. Let AB be the ecliptic (or the parallel of latitude), Z the zenith, L the place of the moon; let the arc ZL be produced beyond AB; the moon, which is at L, will be seen lower, at L′, and so the parallax will be towards the side that the arc ZL produced designates, namely the side opposite the zenith. \Nal{252}So al-Battānī could have written better: «the parallax always declines towards that side of latitude which the circle from the zenith of the midheaven, produced beyond that degree of the ecliptic, designates». For here it is not a question of the midheaven that is mentioned in ch. XXXV, but of the zenith, which is in the middle of the visible heaven.

The parallax in longitude, of which al-Battānī speaks afterwards, is towards the side from which the ecliptic approaches the horizon; so towards A if AL is less than 90 degrees.

Both rules could have been stated more briefly: the parallax in longitude is towards the ascendant if this is nearer, otherwise towards the descendant. — Schiaparelli.]

\ComPar{A39c}{c}{\Go{la-n77}{p. 77, ll. 32–34}.}{}

\emph{The parallax of Venus and Mercury} is perceptible; in Mercury at perigee it is equal to the parallax of the moon at apogee.

Here al-Battānī departs from Ptolemy's opinion, IX, 1 (ed. Halma vol. II, p. 115), that the parallaxes of all five planets are imperceptible. But before al-Battānī al-Farghānī had already written, ch. XXVII, p. 100 of Golius's edition: «In the superior planets, namely those that stand above the sun, nothing at all of this parallax [of altitude] is detected that can in any way be distinguished by the senses. As regards the sun, its parallax too is not noticed in observing; but when it is computed from the [known] distance of the sun from the earth, the greatest of it, which is gathered near the horizon, is 3 minutes. \emph{In Venus, however, Mercury and the moon the parallax is perceptible}; especially in the moon …».

Why the Arabs rejected Ptolemy's opinion Delambre has already noted, pp. 50 and 167–69. Ptolemy does not determine the distances of the spheres of the five planets from the earth; as regards the sun, he deduces from Aristarchus' theory of the distances of the sun and the moon a solar parallax of 2′ 51″ (or in round numbers 3 minutes), but adds that it cannot be computed by direct observations (see p. 77, note 4). For this reason, although, following the tradition of the ancients, he places Venus and Mercury below the sun, he can consider their parallaxes imperceptible. — But al-Farghānī and al-Battānī, like the other Arabs, follow the opinion of those who think the spheres of the planets contiguous, so that the greatest distance of a lower planet is the least distance of the planet immediately above it (see note \emph{a} on ch. L). So the greatest parallax of Mercury must equal the least parallax of the moon.

Worth noting are the criticisms that Jābir ibn Aflaḥ, in the first half of the twelfth century, made against Ptolemy\PrNote{1}{252}{Gebri filii Affla Hispalensis \emph{de astronomia libri IX, in quibus Ptolemaeum, alioqui doctissimum, emendavit, alicubi etiam industria superavit}, Nuremberg 1541 (at the end of the work: \emph{Instrumentum sinuum seu primi mobilis nuper a Petro Apiano inventum}), book VII, p. 103. The Latin version is Gerard of Cremona's, but so barbarous that Delambre, p. 184, understood nothing of this passage.}. After setting out Ptolemy's considerations on the order of the spheres of the planets (\emph{Alm.} IX, 1, ed. Halma vol. II, pp. 114–115), he adds these observations: the Greek astronomer places Venus and Mercury below the sun, to which he attributes a parallax of 2′ 51″ and which he uses in solar eclipses; but he denies that the two inferior planets have a perceptible parallax. Ptolemy afterwards shows that the radius of the epicycle of Venus is 43 1/6\textsuperscript{\itshape p} and the eccentricity 1 1/4\textsuperscript{\itshape p}, in the parts of which 60 are assigned to the radius of the eccentric. So Venus at its greatest distance would have to be more than 104\textsuperscript{\itshape p} from the center of the earth, at its least less than 16\textsuperscript{\itshape p}. \Nal{253}So if the sun, which is always more than 104\textsuperscript{\itshape p} from the earth, has a parallax of about three minutes, how can Ptolemy consider Venus to be without parallax? Venus, at less than 16\textsuperscript{\itshape p} from the center of the earth, would have to have a parallax of about 1/3 of one of those parts in which we have given the geocentric distance\PrNote{1}{253}{«Since, then, the sun is above it [i.e. Venus], its distance from the center of the earth will always be more than 104 parts, and it has a parallax whose greatest amount is about three minutes; then, since no parallax of manifest amount is found for the star Venus when there are less than 16 parts between it and the center of the earth, and it ought to be, in proportion to the parts of its distance, about a third of a part».}. Likewise, if Mercury stood [immediately] below the sun, it would have to have a parallax of about 7 minutes when it occupied the perigee of the epicycle. It is true that the parallaxes of both planets cannot be observed at perigee, because they are then in conjunction with the sun\PrNote{2}{253}{«And again, if the star Mercury is below the sun, its parallax ought to be about 7 minutes when it is at the nearer distance of its circle of revolution, although the parallax of either in those places is not possible, because each is in conjunction with the sun».}; but this is possible in places near it, and especially when the planets are on the tangents drawn to the epicycle, for then they have their whole elongation. And when the center of the epicycle is in one of the nodes, the planet lies in the plane of the ecliptic, and the parallax, then without latitude, must come to about 6′ in Venus and about 4′ in Mercury. — How then could Ptolemy, after attributing a parallax of about 3′ to the sun and none to Venus and Mercury, consider those planets to be below the sun?

So Jābir, rightly; I have given his words in substance. But perhaps Ptolemy did not trust the solar parallax of 2′ 51″ much, and did not think the order of the spheres certain.

[According to the ratios of the greatest and least distances that al-Battānī reports from old tradition in ch. L, pp. 120–21, if the radius of the earth is taken = 1\textsuperscript{\itshape p}, one finds

{\small\LTab{lrr}{ & \emph{distance} & \emph{parallax} \\
\midrule
apogee distance of {☾}, perigee distance of {☿} & 64\textsuperscript{\itshape p} 10′ & 53′ 34″ \\
apogee distance of {☿}, perigee distance of {♀} & 166 0 & 20 42 \\
apogee distance of {♀}, perigee distance of {⊙} & 1070 0 & 3 13 \\}}

Hence it is plain why Jābir says that the parallax of Venus ({♀}), if Venus is placed below the sun and above Mercury ({☿}), reaches 20′ at the perigee distance. He then adds that the parallax of Mercury, even if it is placed below the sun and above Venus, is between 6′ and 7′ at the perigee of the epicycle. For let T be the earth, AB the orbit of the sun, CD the epicycle of Mercury; Ptolemy teaches that IC = 0.375 × IT approximately; so TD : TC = 0.625 : 1.375. If the parallax of the sun is taken as 3′, the parallax of Mercury at D will come out $3' \times \frac{1.375}{0.625} = 6.52'$\footnote{$3' \times \frac{1.375}{0.625} = 3' \times 2.2 = 6.6'$, that is, 6′ 36″; with Ptolemy's 2′ 51″ for the sun the result would be 6′ 16″.}. Because of the eccentricity of Mercury's orbit this quantity can sometimes be increased a little. — Schiaparelli.]

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (123.20,105.20);
\draw[line width=1.42pt] (61.17,40.51) circle[radius=24.68];  % the epicycle CD about I
\draw[line width=1.25pt] (61.35,15.52) -- (60.88,97.62);  % the line from C through I and D to T
\draw[line width=1.47pt] (3.86,38.84) arc[start angle=-134.62,end angle=-47.54,radius=80.80];
\node at (62.90,8.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.83pt}{6.83pt}{C}};
\node at (3.64,31.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.11pt}{7.63pt}{A}};
\node at (118.78,33.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.90pt}{6.56pt}{B}};
\node at (65.53,39.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.17pt}{7.99pt}{I}};
\node at (66.04,69.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.34pt}{6.46pt}{D}};
\node at (64.49,100.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.36pt}{6.92pt}{T}};
\end{tikzpicture}}

\ComPar{A39d}{d}{\Go{la-n78}{p. 78, ll. 15–26}.}{}

\emph{To compute the geocentric distance of the moon at the syzygies}\PrNote{3}{253}{At that time the center of the epicycle occupies the apogee of the eccentric.}.

Let \Gr{ψ} be the corrected anomaly (for which, if it exceeds 180°, its difference from 360° is taken), \emph{e} the radius of the epicycle, that is, the sine of the greatest equation of the center; al-Battānī teaches that, if the anomaly lies between 0° and 90°, \LDisp{(\Gr{α})}{$\displaystyle \text{geoc. dist.} = \sqrt{\left(\frac{e\cos\psi}{R} + 60^{p}\right)^{2} + \left(\frac{e\sin\psi}{R}\right)^{2}}\,,$}\noindent{}and, \Nal{254}when the anomaly lies between 90° and 180°\footnote{Formula (\Gr{β}) holds when \Gr{ψ} stands for the anomaly less 90°, as in al-Battānī's rule (p. 78, ll. 20–24, «subtract 90° from it»); with \Gr{ψ} the anomaly itself, (\Gr{α}) holds for every anomaly.}, \LDisp{(\Gr{β})}{$\displaystyle \text{geoc. dist.} = \sqrt{\left(\frac{e\cos\psi}{R}\right)^{2} + \left(60^{p} - \frac{e\sin\psi}{R}\right)^{2}}\,.$}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (56.00,151.00);
\draw[line width=1.49pt] (25.95,43.31) circle[radius=24.67];  % the epicycle about A
\draw[line width=1.30pt] (25.74,18.63) -- (28.07,148.23);  % the line from H through M, A and F to the Earth E
\draw[line width=1.15pt] (44.56,27.61) -- (28.07,148.23);  % the line from G to E
\draw[line width=0.99pt] (26.18,42.93) -- (44.56,27.61);  % the radius AG
\draw[line width=1.35pt] (25.91,27.96) -- (44.56,27.61);  % the perpendicular MG
\node at (24.51,11.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.40pt}{6.54pt}{H}};
\node at (18.22,26.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.29pt}{6.55pt}{M}};
\node at (51.05,22.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.57pt}{6.69pt}{G}};
\node at (16.68,44.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{7.25pt}{A}};
\node at (19.59,122.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.04pt}{6.66pt}{F}};
\node at (20.91,145.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.59pt}{6.79pt}{E}};
\end{tikzpicture}}

Ptolemy does not have these formulas; but they are very easily deduced by this construction. Let E be the center of the earth and of the ecliptic, F the center of the eccentric, G the place of the moon, so that HG is an anomaly less than 90 degrees; plainly \LDisp{}{$\displaystyle EG = \sqrt{(AE + AM)^{2} + \overline{MG}^{2}}\,.$}\noindent{}Into this formula let the values \LDisp{}{$\displaystyle AM = \frac{AG \times \cos HAG}{R} = \frac{e\cos\psi}{R},$} \LDisp{}{$\displaystyle MG = \frac{AG \times \cos MGA}{R} = \frac{e\sin\psi}{R},$} \LDisp{}{$\displaystyle AE = \text{radius of the parecliptic circle} = 60^{p}$}\noindent{}be put, and rule (\Gr{α}) will come out at once.

[What the author adds in lines 25–26, «\emph{from each degree of this distance subtract a minute}» etc., is of little use: for the distance of the moon \emph{from the surface of the earth} is never the same as the distance of the moon \emph{from the place of observation}, which recent astronomers use to compute the apparent diameter of the moon. It should also be noted that even at the syzygies the distance of the moon from the center of the earth is hardly ever equal to 60 parts: whence it is plain that the rule also departs somewhat from the truth. It would have been better to subtract one part from the sixty parts of which the distance AE consists. — Schiaparelli.]

\ComPar{A39e}{e}{\Go{la-n78}{p. 78, ll. 27–29}.}{}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (102.00,192.00);
\draw[line width=1.49pt] (53.75,120.40) circle[radius=19.60];  % the epicycle about N
\draw[line width=1.27pt] (90.47,10.19) -- (91.98,190.49);  % the line from A through F and E
\draw[line width=1.22pt] (91.21,99.09) -- (41.25,101.11);  % the tangent EK, drawn on beyond K
\draw[line width=1.14pt] (91.21,99.09) -- (34.58,116.33);  % the line EG
\draw[line width=1.23pt] (91.21,99.09) -- (36.50,129.70);  % the line from E through N to H
\draw[line width=1.23pt] (53.75,120.40) -- (52.87,100.59);  % the radius NK
\draw[line width=0.99pt] (53.75,120.40) -- (34.58,116.33);  % the radius NG
\draw[line width=1.09pt] (34.58,116.33) -- (40.46,127.50);  % the perpendicular GM
\draw[line width=1.37pt] (91.98,190.49) arc[start angle=89.28,end angle=269.76,radius=90.15];
\draw[line width=1.22pt] (91.49,132.75) arc[start angle=89.21,end angle=269.84,radius=60.84];
\node at (87.65,1.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.41pt}{7.48pt}{A}};
\node at (97.39,70.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{7.26pt}{F}};
\node at (52.36,95.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{7.36pt}{K}};
\node at (96.92,98.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.80pt}{7.74pt}{E}};
\node at (27.34,114.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.19pt}{6.69pt}{G}};
\node at (52.69,125.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.20pt}{6.32pt}{N}};
\node at (44.38,130.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.74pt}{5.97pt}{M}};
\node at (28.39,131.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{7.49pt}{H}};
\end{tikzpicture}}

[«\emph{Take the product of the minutes of the fourth column into the fifth column} …».

Al-Battānī now wants to compute the amount of the semidiameter of the epicycle as seen from the earth, that is, the angle NEK, which is the greatest equation of the anomaly when the center of the epicycle occupies the point N. The number of the fifth column cannot be known unless the anomaly HNK is given; but this is unknown, and it is the very thing that has to be found, for HNK = 90° + NEK. So one should have written not «\emph{into the fifth column}» but «\emph{into the greatest number of the fifth column}», that is, into 2° 40′. Schiaparelli.]

\ComPar{A39f}{f}{\Go{la-n78}{p. 78, ll. 31–32} ff.}{}

\emph{To compute the geocentric distance of the moon outside the syzygies}, that is, when the center of the epicycle is not at the apogee of the eccentric.

[In these and in the following lines much seems to be corrupt, and it is not easy to reach the author's meaning by conjecture. Al-Battānī seems to me to set out two solutions of the problem: if this is true, much has dropped out in the codex and in Plato, of which the remains are the words printed in italic; so the end of the first solution and the beginning of the second are missing. — Once the radius of the epicycle is known, NK = 5\textsuperscript{\itshape p} 15′ of the parts of which AE comprises 60\textsuperscript{\itshape p}, NE, the distance of the earth from the center of the epicycle, is deduced at once from the angle NEK just found; by means of it, given the anomaly HNG, the problem is solved as was done before for the mean syzygies (see note \emph{d}); there comes out the distance GE of the moon from the center of the earth.

\Nal{255}The lacuna can be restored in this way: «the sine of this sum is the radius of the displaced epicycle; [\emph{divide 5\textsuperscript{\itshape p} 15′ by it, and multiply what comes out by 60\textsuperscript{\itshape p}; the distance of the center of the epicycle from the earth will come out.}] Use it in the same way as you used above [\emph{the apogee distance of the same center at the syzygies}]; you will find the hypotenuse of the moon corrected for the displacement of the epicycle»\PrNote{1}{255}{That is, the required distance of the moon from the center of the earth; see p. 78, l. 24.}. «[\emph{If you wish to compute the same distance otherwise, without using the tables, take the apogee distance of the center of the epicycle and the radius of the epicycle, 5\textsuperscript{\itshape p} 15′, as you did above; then seek the hypotenuse of the moon in the way we have described.}] Then take the double elongation …».

\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (74.00,260.00);
\draw[line width=1.29pt] (31.56,54.13) circle[radius=30.91];  % the epicycle about A
\draw[line width=1.31pt] (33.73,132.96) circle[radius=30.99];  % the epicycle about N
\draw[line width=1.03pt] (36.55,248.63) -- (31.03,23.22);  % the line from E through N, M, H, A and M' to H'
\draw[line width=1.15pt] (36.55,248.63) -- (59.43,41.40);  % the line EG'
\draw[line width=1.12pt] (36.55,248.63) -- (61.63,120.13);  % the line EG
\draw[line width=1.17pt] (59.43,41.40) -- (61.63,120.13);  % the line G'G
\draw[line width=1.35pt] (31.50,41.83) -- (59.43,41.40);  % the perpendicular M'G'
\draw[line width=1.09pt] (31.56,54.13) -- (59.43,41.40);  % the radius AG'
\draw[line width=1.23pt] (33.52,120.69) -- (61.63,120.13);  % the perpendicular MG
\draw[line width=1.18pt] (33.73,132.96) -- (61.63,120.13);  % the radius NG
\node at (33.21,13.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.77pt}{9.25pt}{H′}};
\node at (67.63,37.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{7.49pt}{G′}};
\node at (22.88,39.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.84pt}{9.22pt}{M′}};
\node at (24.37,55.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{6.27pt}{A}};
\node at (26.82,98.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.81pt}{7.23pt}{H}};
\node at (68.06,117.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.67pt}{6.31pt}{G}};
\node at (24.84,119.60) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.92pt}{7.46pt}{M}};
\node at (26.34,133.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.95pt}{6.41pt}{N}};
\node at (37.93,255.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{6.53pt}{E}};
\end{tikzpicture}}

This new solution consists in this: instead of computing the distance of the moon when the center of the epicycle is at the distance NE from the earth, the computation begins by putting AE for NE; afterwards the correction to be applied to it is sought. Let AE = 60\textsuperscript{\itshape p}, the apogee distance of the center of the epicycle; by the same way that is set out in note \emph{d}, and always using the radius AG′ = 5 1/4\textsuperscript{\itshape p}, EG′, that is, the \emph{hypotenuse of the moon}, is computed. Let EN then be the true distance of the center of the epicycle from the earth; the true distance of the moon will be EG. Since the angles at E are very small, and NA too is small with respect to AE, the triangle EGG′ will be very long, so that, very nearly, EG′ = EG + GG′ = EG + NA. And since NA = AE − NE = 60\textsuperscript{\itshape p} − NE = \emph{the share of the double eccentricity} (p. 79, l. 6), the required distance of the moon will be approximately EG = EG′ − NA = (\emph{the hypotenuse of the moon corrected for the displacement of the epicycle}) − (\emph{the share of the double eccentricity}). The approximation always suffices, for the angle at G′, namely EG′G = H′EG′, never exceeds 5° 1′; the angle G′EG will be smaller than it, since in the theory of the moon always GG′ < EG. As to p. 79, l. 7, see note \emph{g}. — When the center N of the epicycle arrives at the apogee point of the eccentric, the distance NA becomes nothing. When the center of the epicycle arrives at the perigee point, the same distance becomes greatest, and indeed equal to twice the eccentricity of the eccentric circle. When the center of the epicycle occupies places other than the perigee and the apogee, the distance NA is always smaller than the double eccentricity, so that it can be called a \emph{share}, or some fraction, \emph{of the double eccentricity}; and that is the name, as you see, that al-Battānī actually used. — Schiaparelli.]

The trigonometrical formula that al-Battānī gives on pp. 78–79 for computing NE is easily derived from Ptolemy's geometrical constructions, \emph{Alm.} V, 13 (ed. Halma vol. I, pp. 334–36).

\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (160.00,171.00);
\draw[line width=1.31pt] (81.21,92.01) circle[radius=77.35];  % the circle about E
\draw[line width=1.17pt] (81.48,76.32) circle[radius=60.99];  % the eccentric about F
\draw[line width=1.34pt] (47.78,127.15) circle[radius=23.38];  % the epicycle about N
\draw[line width=1.30pt] (81.02,14.66) -- (81.64,169.36);  % the line from A through F and E
\draw[line width=1.23pt] (31.88,144.30) -- (89.40,83.89);  % the line from H through N and E to L
\draw[line width=1.45pt] (47.78,127.15) -- (81.27,76.74);  % the line NF
\draw[line width=1.13pt] (24.41,126.42) -- (81.33,91.93);  % the line GE
\draw[line width=1.09pt] (24.41,126.42) -- (47.78,127.15);  % the radius GN
\draw[line width=1.37pt] (81.27,76.74) -- (89.40,83.89);  % the perpendicular FL
\node at (79.48,7.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.53pt}{6.63pt}{A}};
\node at (85.70,71.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.60pt}{6.99pt}{F}};
\node at (93.98,83.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.62pt}{6.64pt}{L}};
\node at (86.72,95.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.44pt}{7.00pt}{E}};
\node at (19.36,124.13) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.74pt}{6.72pt}{G}};
\node at (56.67,125.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.61pt}{6.18pt}{N}};
\node at (39.65,141.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.48pt}{6.40pt}{H}};
\end{tikzpicture}}

Let NE be produced until it cuts the straight line FL at right angles in L; AEN will be the arc of the double elongation 2 ({☾} − {⊙}), and FE the eccentricity \Gr{ε} (= 10\textsuperscript{\itshape p} 19′). Plainly, in the right triangle FEL, \LDisp{}{$\displaystyle FL = \frac{FE \times \sin FEL}{R} = \frac{\varepsilon\sin FEL}{R}\,,$}\noindent{}and, since sin \emph{FEL} = sin [180° − 2 ({☾} − {⊙})] = sin 2 ({☾} − {⊙}), we shall have \LDisp{}{$\displaystyle FL = \frac{\varepsilon\sin 2\,(\MoonSym - \SunSym)}{R}\,.$}\noindent{}Similarly\footnote{The print has EL = \Gr{ε} cos 2 ({☾} − {⊙}) / R and, in (\Gr{α}), − \Gr{ε} cos 2 ({☾} − {⊙}) / R. Since FEL = 180° − 2 ({☾} − {⊙}), cos FEL = − cos 2 ({☾} − {⊙}); with the printed signs (\Gr{α}) would give 60\textsuperscript{\itshape p} − 2\Gr{ε} at the syzygies, where the center of the epicycle is at the apogee A and NE = 60\textsuperscript{\itshape p}. The signs set here agree with al-Battānī's rule (p. 79, ll. 1–5), which adds the product of the cosine when the double elongation is less than 90° and subtracts it when it is greater.} \LDisp{}{$\displaystyle EL = -\,\frac{\varepsilon\cos 2\,(\MoonSym - \SunSym)}{R}\,.$}\noindent{}So \LDisp{}{$\displaystyle NL = \text{corrected side} = \sqrt{\text{radius}^{2}\ \text{of the eccentric} - \left(\frac{\varepsilon\sin 2\,(\MoonSym - \SunSym)}{R}\right)^{2}}\,.$}\noindent{}But the radius of the eccentric is \emph{FN} = \emph{AE} − \Gr{ε} = 60\textsuperscript{\itshape p} − \Gr{ε}; \Nal{256}whence \LDisp{}{$\displaystyle NL = \sqrt{(60^{p} - \varepsilon)^{2} - \left(\frac{\varepsilon\sin 2\,(\MoonSym - \SunSym)}{R}\right)^{2}}$} \LDisp{(\Gr{α})}{$\displaystyle NE = NL - EL = \sqrt{(60^{p} - \varepsilon)^{2} - \left(\frac{\varepsilon\sin 2\,(\MoonSym - \SunSym)}{R}\right)^{2}} + \frac{\varepsilon\cos 2\,(\MoonSym - \SunSym)}{R}\,.$}

\ComPar{A39g}{g}{\Go{la-n79}{p. 79}, l. 7.}{}

[What I said on p. 254, at the end of note \emph{d} of this chapter, must be repeated here. — Schiaparelli.]

\ComPar{A39h}{h}{\Go{la-n79}{p. 79, ll. 9–12}.}{}

\emph{To compute the geocentric distance of the sun.}

The rule that serves for this is the same as the one by which the distance of the moon at the syzygies is computed (note \emph{d}), when the sine of the equation of the sun is used instead of the sine of the equation of the center of the moon (5\textsuperscript{\itshape p} 15′). The number that comes out in this way gives the distance of the sun when the mean distance is taken as 60 parts, as for the moon. It must now be turned into earth radii, of which the mean distance of the sun (according to ch. XXX, p. 61) comprises 1108; so the number found by the preceding computation might seem to have to be multiplied by $\frac{1108}{60} = 18^{p}\,28'\,0''$. But al-Battānī probably considered that the \emph{lunar} distance of 60 parts is the \emph{mean} with respect to the epicycle but the \emph{greatest} with respect to the eccentric; so, not unreasonably, instead of the mean distance of the sun (1108 radii) he preferred to take the number midway between the mean and the greatest (1146) distance of the sun, namely 1127. Then 1127 : 60 = 18\textsuperscript{\itshape p} 47′ 0″ will be the factor that must be used to make the reduction just mentioned. The 38 parts, \AR{لح}, of the codex are a plain error of the copyists for \AR{ىح} or \AR{يح}, 18; in the minutes both the codex and Plato wrongly have 46′, \AR{مو}, instead of 47′, \AR{مز}\footnote{The print has \AR{مر}, without the dot of the zāy.}. How the seconds arose (24″ in the codex, 50″ in Plato) I do not understand; they seem wholly false.

\ComPar{A39i}{i}{\Go{la-n79}{p. 79, ll. 34–39}.}{}

With the moon on the ecliptic, to compute its \emph{zenith distance} \Gr{ζ} and its \emph{altitude} \emph{h}.

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (139.00,143.50);
\draw[line width=1.01pt] (73.36,76.74) circle[radius=55.36];  % the meridian ABGD
\draw[line width=1.09pt] (18.07,73.98) arc[start angle=101.89,end angle=77.94,radius=266.44];
\draw[line width=0.96pt] (74.53,21.39) arc[start angle=-11.44,end angle=12.28,radius=269.33];
\draw[line width=1.01pt] (59.69,23.09) arc[start angle=-37.57,end angle=-13.14,radius=256.76];
\node at (54.71,16.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.18pt}{7.17pt}{Z}};
\node at (76.99,15.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.09pt}{6.44pt}{A}};
\node at (84.65,49.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{7.76pt}{H}};
\node at (9.30,72.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.47pt}{7.27pt}{B}};
\node at (133.16,71.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.54pt}{6.82pt}{D}};
\node at (94.38,74.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.78pt}{7.04pt}{T}};
\node at (83.97,85.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{7.65pt}{E}};
\node at (73.69,138.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{7.42pt}{G}};
\end{tikzpicture}}

Let ABGD be the meridian, BED the horizon, ZHT the ecliptic, A the zenith, H the moon, Z the culminating degree of the ecliptic, that is, the midheaven; ZA will be the zenith distance of the culminating degree, or the complement of its altitude; HE = \emph{h} = 90° − \Gr{ζ}; T = the ascendant degree. Ptolemy II, 12 (ed. Halma vol. I, pp. 130–31) shows \LDisp{}{$\displaystyle \frac{\text{chord } 2ZB}{\text{chord } 2BA} = \frac{\text{chord } 2ZT}{\text{chord } 2TH} \times \frac{\text{chord } 2HE}{\text{chord } 2EA}$}\noindent{}If sines are used for chords: \LDisp{}{$\displaystyle \frac{\sin\,\text{alt. culm. deg.}}{R} = \frac{\sin\,\text{dist. culm. deg. from asc.}}{\sin\,\text{dist.}\ \MoonSym\ \text{from asc.}} \times \frac{\sin h}{R}\,,$}\noindent{}whence al-Battānī's rule: \LDisp{(\Gr{α})}{$\displaystyle \cos\zeta = \sin h = R\,\frac{\sin\,\text{dist.}\ \MoonSym\ \text{from asc.}}{\sin\,\text{dist. culm. deg. from asc.}} \times \frac{\sin\,\text{alt. culm. deg.}}{R}\,.$}

\ComPar{A39k}{k}{\Go{la-n79}{p. 79, l. 40} – p. 80, l. 7.}{\Nal{257}}

With the moon on the ecliptic\PrNote{1}{257}{When it is outside the ecliptic, the correction set out on p. 82, ll. 8–26, and in note \emph{r} is necessary.}, to find from the given zenith distance \Gr{ζ} of the moon, that is, from the complement of the altitude \emph{h}, \emph{the angles that the ecliptic makes with the vertical circle} passing through the moon.

The angle between the ecliptic and the vertical is called the \emph{angle of latitude}; its complement is the \emph{angle of longitude}, between the vertical circle and the circle passing through the degree of the moon's longitude and through the poles of the ecliptic.

The angle of latitude is a right angle when the moon is 90° from the ascendant. If the distance is greater or less than 90°, and the altitude southern, al-Battānī's rule is \LDisp{(\Gr{α})}{$\displaystyle \sin\,\text{ang. long.} = \cos\,\text{ang. lat.} = \frac{\cos\,\text{dist.}\ \MoonSym\ \text{from asc.}}{\sin\,\text{dist.}\ \MoonSym\ \text{from asc.}} \times \frac{\sin h}{\cos h} \times R.$}

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (136.00,140.00);
\draw[line width=1.15pt] (68.44,67.60) circle[radius=54.22];  % the meridian ABGD
\draw[line width=1.10pt] (14.23,67.45) arc[start angle=102.26,end angle=76.81,radius=246.09];
\draw[line width=1.20pt] (68.17,13.35) arc[start angle=-168.30,end angle=-191.96,radius=264.55];
\draw[line width=1.17pt] (42.02,20.24) arc[start angle=-53.13,end angle=-11.29,radius=150.72];
\draw[line width=1.17pt] (64.13,94.72) arc[start angle=91.66,end angle=30.05,radius=51.15];
\node at (71.83,6.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.01pt}{8.23pt}{A}};
\node at (42.00,13.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.53pt}{7.41pt}{Z}};
\node at (69.10,37.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.54pt}{6.92pt}{H}};
\node at (7.62,69.66) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.28pt}{9.33pt}{B}};
\node at (56.88,68.04) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.10pt}{7.29pt}{E}};
\node at (87.85,66.78) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.24pt}{7.63pt}{T}};
\node at (110.07,64.22) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{9.10pt}{7.40pt}{M}};
\node at (129.64,65.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.32pt}{8.73pt}{D}};
\node at (98.00,88.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.93pt}{6.69pt}{L}};
\node at (58.68,95.36) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.82pt}{7.39pt}{K}};
\node at (104.02,115.96) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.11pt}{9.04pt}{N}};
\node at (68.80,128.08) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.32pt}{8.83pt}{G}};
\end{tikzpicture}}

This is deduced from Ptolemy's geometrical construction, II, 12 (ed. Halma vol. I, pp. 131–32): let ABGD be the meridian, BED the horizon, A the zenith, ZHTN the ecliptic, AHEG the vertical, ZHA the angle of latitude. With H as pole\footnote{The print has «Ex II» for «Ex H».}, let the arc KLM of a great circle be described; AE, EM, KM will be quadrants of great circles, and KL the arc that measures the angle of latitude. Ptolemy shows \LDisp{}{$\displaystyle \frac{\text{chord } 2HE}{\text{chord } 2EK} = \frac{\text{chord } 2HT}{\text{chord } 2TL} \times \frac{\text{chord } 2LM}{\text{chord } 2KM}\,;$}\noindent{}with sines put for chords, \LDisp{}{$\displaystyle \frac{\sin h}{\cos h} = \frac{\sin\,\text{dist.}\ \MoonSym\ \text{from asc.}}{\cos\,\text{dist.}\ \MoonSym\ \text{from asc.}} \times \frac{\cos\,\text{ang. lat.}}{R}\,,$}\noindent{}whence al-Battānī's rule. — On what follows see note \emph{l}.

\ComPar{A39l}{l}{\Go{la-n80}{p. 80, ll. 7–9}.}{}

[«\emph{But if the altitude is above the northern horizon}» (that is, when the culminating degree of the ecliptic is to the north of the zenith) «\emph{the matter is reversed; for the arc} …». — False, for the arc will always be the angle of longitude, as before. What changes is the sign of the parallax in latitude. — Schiaparelli.]

The error does not come from al-Battānī; that it is a most inept interpolation by that reader who, as we have seen and shall see, also spoiled other things most foolishly, is plain enough from what follows immediately below: «but this does not happen in the other\PrNote{2}{257}{One would expect «our»; see p. 81, ll. 15–18, where the matter is set out more clearly.} regions …», where the sign of the lunar parallax is plainly concerned. — The interpolator likewise corrupted the formula on p. 81, ll. 31–33.

\ComPar{A39m}{m}{\Go{la-n80}{p. 80, ll. 37–39}.}{}

\emph{The parallax of the sun}, when it is taken from the tables, \emph{must be increased by its eighteenth part} «because of the difference that has befallen the distance of the sun from the earth». It could have been said better: «because of the change we have made in Ptolemy's distance of the sun from the center of the earth». In ch. XXX, p. 61, he set the greatest distance at 1146 earth radii, the least at 1070; \Nal{258}Ptolemy had found the greatest to be 1210, that is, 64 radii more than al-Battānī's. And since $\frac{1210}{64} = 18\frac{29}{32}$, while al-Battānī took the table of the parallaxes of the sun from the \emph{Almagest}, plainly 1/18 of the numbers found there must be added to them. So the reading of the codex, 1/8, is false.

Al-Battānī's diminution of the distance is a small change for the worse, for Ptolemy's quantity was already much smaller than the true one. Astronomers today make the mean distance of the sun about 23430 radii, the parallax 8.80″.

The parallax according to Ptolemy is 2′ 51″; with the distances changed, al-Battānī found: \LDisp{}{$\displaystyle \sin\,\text{parall.}\ \SunSym\ \text{at apogee} = 60^{p}\,\frac{1}{1146} = 3'\,8''\,29'''; \quad \text{parall. } 3'\,0''$} \LDisp{}{$\displaystyle \sin\,\text{parall.}\ \SunSym\ \text{at perigee} = 60^{p}\,\frac{1}{1070} = 3'\,21''\,52'''; \quad \text{parall. } 3'\,13'',$}\noindent{}whence the difference of thirteen seconds from apogee to perigee that is mentioned on the last line of p. 80.

\ComPar{A39n}{n}{\Go{la-n81}{p. 81, ll. 4–6}.}{}

The rules are easily deduced from Ptolemy's geometrical constructions; see note \emph{a}, p. 251.

\ComPar{A39o}{o}{\Go{la-n81}{p. 81, ll. 23–34}.}{}

\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (97.00,105.00);
\draw[line width=1.23pt] (51.76,56.35) circle[radius=40.50];  % the meridian
\draw[line width=1.20pt] (11.29,56.67) arc[start angle=98.00,end angle=83.29,radius=316.29];
\draw[line width=1.18pt] (52.28,15.86) arc[start angle=-138.65,end angle=-172.97,radius=80.07];
\draw[line width=1.32pt] (13.08,44.39) arc[start angle=130.96,end angle=100.50,radius=152.47];
\node at (66.75,8.16) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{25.93pt}{5.99pt}{Zenith}};
\node at (65.12,54.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{37.06pt}{8.05pt}{horizon}};
\node at (5.09,37.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.20pt}{7.04pt}{G}};
\node at (3.60,57.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.36pt}{7.13pt}{B}};
\node at (29.50,65.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{6.78pt}{H}};
\node[rotate=-27.33,anchor=base] at (39.92,70.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.36pt}{5.41pt}{e}};
\node[rotate=-25.76,anchor=base] at (43.83,72.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.09pt}{5.41pt}{c}};
\node[rotate=-24.44,anchor=base] at (47.15,74.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.00pt}{8.51pt}{l}};
\node[rotate=-23.32,anchor=base] at (49.99,75.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.00pt}{7.69pt}{i}};
\node[rotate=-21.84,anchor=base] at (53.79,77.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.94pt}{5.73pt}{p}};
\node[rotate=-20.29,anchor=base] at (57.81,78.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.38pt}{6.98pt}{t}};
\node[rotate=-19.1,anchor=base] at (60.91,79.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.00pt}{7.69pt}{i}};
\node[rotate=-17.78,anchor=base] at (64.39,80.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.09pt}{5.41pt}{c}};
\node[rotate=14.73,anchor=base] at (64.17,103.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.17pt}{4.50pt}{m}};
\node[rotate=21.86,anchor=base] at (69.92,101.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.99pt}{4.56pt}{e}};
\node[rotate=26.8,anchor=base] at (73.75,99.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.74pt}{4.47pt}{r}};
\node[rotate=30.94,anchor=base] at (76.84,98.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.74pt}{6.47pt}{i}};
\node[rotate=35.69,anchor=base] at (80.21,95.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.68pt}{7.16pt}{d}};
\node[rotate=40.43,anchor=base] at (83.39,93.47) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.74pt}{6.47pt}{i}};
\node[rotate=45.09,anchor=base] at (86.30,90.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.55pt}{4.59pt}{a}};
\node[rotate=51.26,anchor=base] at (89.80,86.87) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{4.50pt}{n}};
\end{tikzpicture}}

With the moon on the ecliptic, to compute \emph{the angle between the ecliptic and the vertical circle} passing through the moon, when the moon is at the ascendant.

He bids us first find the \emph{corrected latitude} of the clime, that is, the latitude of the given place on the earth ∓ the declination of the culminating degree of the ecliptic. This done, the formula is: \LDisp{(\Gr{α})}{$\displaystyle \sin\,\text{ang. long.} = \cos\,\text{ang. lat.} = R\,\frac{\cos\,\text{corrected lat.}}{\sin\,\text{dist.}\ \MoonSym\ \text{from the culm. deg.}}\,.$}

He probably found the rule in this way. Let H be the ascendant and the moon, G the culminating degree of the ecliptic; plainly ZHG will be the angle of latitude, whose complement GHB is the angle of longitude; GB is the altitude of the culminating degree, which (by this very chapter, p. 79, and ch. XV, p. 30) is the sum or the difference of the complement of the latitude \Gr{φ} of the city and the declination \Gr{δ} of the culminating degree. In the right spherical triangle GBH we have (see p. 181, note 1) \LDisp{}{$\displaystyle \sin GH : \sin GB = \sin HBG : \sin GHB.$}\noindent{}But $\sin GB = \sin\bigl[(90^\circ - \varphi) \pm \delta\bigr] = \cos(\varphi \mp \delta) = \cos$ corrected lat.; so \LDisp{}{$\displaystyle \sin\,\text{dist.}\ \MoonSym\ \text{from the culm. deg.} : \cos\,\text{corr. lat.} = R : \sin\,\text{ang. long.},$}\noindent{}whence al-Battānī's formula.

[What follows, printed in italics, is false, and comes from the same interpolator who added a similar error on p. 80, ll. 7–9 (see note \emph{l}). Ptolemy had neglected this problem, for the general rule stated in note \emph{k}, p. 257, could suffice for its solution. — Schiaparelli.]

\ComPar{A39p}{p}{\Go{la-n81}{p. 81, l. 38} – p. 82, l. 4.}{}

\emph{To compute the angle of latitude} when the moon is in the meridian and on the ecliptic.

Either the general rule (p. 80 and note \emph{k}) must be used, or \LDisp{(\Gr{α})}{$\displaystyle \sin\,\text{ang. long.} = \cos\,\text{ang. lat.} = R\,\frac{\sin\,\text{decl. culm. deg.} \times \cos\,\text{dist.}\ \MoonSym\ \text{from}\ \text{♈}\ \text{or}\ \text{♎}}{\cos\,\text{decl. culm. deg.} \times \sin\,\text{dist.}\ \MoonSym\ \text{from}\ \text{♈}\ \text{or}\ \text{♎}}\,.$}

\Nal{259}\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (139.00,153.00);
\draw[line width=1.06pt] (68.64,83.08) circle[radius=59.47];  % the sphere
\draw[line width=1.34pt] (68.31,23.62) arc[start angle=-8.25,end angle=8.49,radius=408.51];
\draw[line width=1.16pt] (9.17,83.16) arc[start angle=106.35,end angle=73.81,radius=212.26];
\draw[line width=1.11pt] (119.12,51.66) arc[start angle=-103.21,end angle=-142.00,radius=179.06];
\draw[line width=1.09pt] (69.36,133.14) arc[start angle=92.77,end angle=167.90,radius=63.82];
\node at (66.50,17.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.24pt}{6.56pt}{A}};
\node at (125.55,49.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.47pt}{7.18pt}{G}};
\node at (66.03,66.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{7.04pt}{H}};
\node at (2.48,81.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.56pt}{6.36pt}{C}};
\node at (133.55,83.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.30pt}{6.46pt}{D}};
\node at (42.30,86.26) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{10.00pt}{5.30pt}{♈}};
\node at (66.00,97.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.70pt}{6.34pt}{E}};
\node at (30.70,108.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.54pt}{5.97pt}{L}};
\node at (12.76,119.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.33pt}{6.69pt}{F}};
\node at (74.53,130.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.40pt}{5.30pt}{K}};
\node at (70.25,148.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{6.44pt}{B}};
\node[rotate=27.21,anchor=base] at (82.18,74.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.33pt}{4.97pt}{e}};
\node[rotate=25.82,anchor=base] at (85.86,72.67) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.06pt}{4.97pt}{c}};
\node[rotate=24.66,anchor=base] at (88.98,71.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.98pt}{7.81pt}{l}};
\node[rotate=23.68,anchor=base] at (91.65,70.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.98pt}{7.06pt}{i}};
\node[rotate=22.38,anchor=base] at (95.21,68.49) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.91pt}{5.26pt}{p}};
\node[rotate=21.01,anchor=base] at (98.97,66.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.35pt}{6.41pt}{t}};
\node[rotate=19.97,anchor=base] at (101.88,65.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.98pt}{7.06pt}{i}};
\node[rotate=18.81,anchor=base] at (105.14,64.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.06pt}{4.97pt}{c}};
\node[rotate=5.12,anchor=base] at (88.57,98.65) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.12pt}{5.30pt}{e}};
\node[rotate=6.33,anchor=base] at (93.18,98.19) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.97pt}{5.47pt}{q}};
\node[rotate=7.64,anchor=base] at (98.16,97.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.87pt}{5.30pt}{u}};
\node[rotate=8.91,anchor=base] at (102.99,96.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.69pt}{5.34pt}{a}};
\node[rotate=9.95,anchor=base] at (106.95,96.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.19pt}{6.84pt}{t}};
\node[rotate=10.96,anchor=base] at (110.76,95.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.40pt}{5.30pt}{o}};
\node[rotate=12.06,anchor=base] at (114.89,94.68) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.86pt}{5.21pt}{r}};
\end{tikzpicture}}

This particular problem is not considered in the \emph{Almagest}. Al-Battānī's solution was probably found with the help of the theorem of Menelaus (p. 192), after the manner of the Greeks. Let AEB be the meridian, {♈} the beginning of Aries, H the culminating degree of the ecliptic and the degree of the moon. With H as pole let the arc KLC of a great circle be described; HK, EC, KC will be quadrants of great circles; so KL will measure the angle LHE = AHG = the angle of latitude, since the meridian itself is now the vertical circle. By the theorem of Menelaus, with sines put for chords, \LDisp{}{$\displaystyle \frac{\sin HE}{\sin EK} = \frac{\sin H\text{♈}}{\sin \text{♈}L} \times \frac{\sin LC}{\sin KC}\,,$} \LDisp{}{$\displaystyle \frac{\sin\,\text{decl. culm. deg.}}{\cos\,\text{decl. culm. deg.}} = \frac{\sin\,\text{dist.}\ \MoonSym\ \text{from}\ \text{♈}}{\cos\,\text{dist.}\ \MoonSym\ \text{from}\ \text{♈}} \times \frac{\sin\,(90^\circ - \text{ang. lat.})}{R}\,.$}

\ComPar{A39q}{q}{\Go{la-n82}{p. 82, ll. 5–8}.}{}

The passage is beyond doubt corrupt or interpolated. What is now gathered from the codex and Plato is false, namely that the arc of the horizon between the ascendant and the direction (azimuth) of the moon is equal to the angle of latitude. For if the moon stands on the horizon, that arc of the horizon will plainly be reduced to nothing, which by no means happens to the angle of latitude. [Perhaps al-Battānī had written that the angle to be computed is the one between the part of the ecliptic going from the moon to the midheaven and the part of the vertical from the moon to the zenith; and that the arc of the horizon between the ecliptic (or the ascendant) and the vertical lies to the south or to the north of the ecliptic according as the angle of latitude is to the north or to the south of the ecliptic. This restoration, however, is extremely doubtful. — Schiaparelli.]

\ComPar{A39r}{r}{\Go{la-n82}{p. 82, ll. 8–26}.}{}

\emph{The correction of the zenith distance} of the moon and \emph{the correction of the angles}, when the moon is outside the ecliptic.

I. \emph{Correction of the zenith distance.} — Let \Gr{ζ} be the zenith distance of the degree of the moon's longitude, which is known by the formula of note \emph{i}\footnote{The print has «note h», which concerns the distance of the sun; the formula is (\Gr{α}) of note \emph{i}.}, p. 256; let \emph{z} be the zenith distance of the moon, \Gr{β} the latitude of the moon; al-Battānī's rule is \LDisp{(\Gr{α})}{$\displaystyle \sin z = \sqrt{\sin^{2}\left[\zeta \mp \text{arc}\left(\frac{\sin\beta\,\sin\,\text{ang. lat.}}{R}\right)\right] + \left(\frac{\sin\beta\,\sin\,\text{ang. long.}}{R}\right)^{2}}\,.$}

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (110.00,153.00);
\draw[line width=1.13pt] (64.39,59.08) -- (68.89,142.19);  % the circle of latitude EBD
\draw[line width=1.09pt] (64.39,59.08) -- (78.75,62.14);  % the perpendicular EL
\draw[line width=1.17pt] (48.82,132.10) -- (68.80,142.37);  % the perpendicular KD
\draw[line width=1.18pt] (-2.28,101.26) arc[start angle=90.81,end angle=85.47,radius=1185.12];
\draw[line width=1.10pt] (80.85,16.12) arc[start angle=12.36,end angle=50.23,radius=153.57];
\draw[line width=1.04pt] (80.85,16.13) arc[start angle=-5.12,end angle=36.00,radius=171.30];
\draw[line width=1.05pt] (80.85,16.12) arc[start angle=-16.77,end angle=27.60,radius=167.68];
\draw[line width=1.15pt] (62.48,16.04)--(62.57,19.53) (62.77,20.32)--(62.70,24.40) (63.10,26.51)--(63.18,30.60) (63.49,32.32)--(63.42,36.40) (63.57,38.34)--(63.68,42.19) (63.90,43.45)--(63.87,47.18) (64.02,48.71)--(64.25,52.23) (64.16,54.81)--(64.39,59.08);
\node at (56.04,18.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{6.55pt}{Q}};
\node at (88.31,13.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{7.29pt}{Z}};
\node at (57.55,55.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.82pt}{7.05pt}{E}};
\node at (83.24,62.16) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.14pt}{7.04pt}{L}};
\node at (5.25,96.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{6.01pt}{G}};
\node at (59.97,95.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{6.68pt}{B}};
\node at (103.88,93.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.95pt}{6.56pt}{A}};
\node at (27.39,107.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{5.73pt}{T}};
\node at (88.16,104.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.97pt}{6.45pt}{H}};
\node at (46.47,137.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.31pt}{6.56pt}{K}};
\node at (67.71,147.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{6.93pt}{D}};
\end{tikzpicture}}

Let us investigate how the author found this formula. Let us use the same figure that \emph{Almag.} V, 19 (ed. Halma vol. I, pp. 370–72) has: GA is the ecliptic, Q its pole, Z the zenith, BE and BD the two latitudes of the moon (the northern and the southern, according as one or the other is taken), B the degree of the moon's longitude, and lastly ZT, ZK, ZD arcs of vertical circles. Let the arcs EL, KD be drawn perpendicular to ZK; ABZ will be the angle of latitude, whose complement EBL is the angle of longitude. In the right spherical triangle ELB (= BKD) we have (see p. 181, note 1): \LDisp{}{$\displaystyle \sin EL = \sin DK = \frac{\sin EB \times \sin EBL}{R} = \frac{\sin\beta\,\sin\,\text{ang. long.}}{R}\,.$}

\Nal{260}If, because of the smallness of the triangles, we consider the figure as rectilinear, we must have the angle LEB = 90° − EBL = 90° − the angle of longitude = the angle of latitude, so that in the spherical triangle ELB or BKD we have \emph{approximately}: \LDisp{}{$\displaystyle \sin BL = \sin KB = \frac{\sin EB \times \sin LEB}{R} = \frac{\sin\beta\,\sin\,\text{ang. lat.}}{R}\,.$}\noindent{}If the moon is northern, ZL = ZB − BL = \Gr{ζ} − BL; if southern, ZK = ZB + KB = \Gr{ζ} + BL; so, by the equations just found, we shall have, \emph{approximately} at least, \LDisp{}{$\displaystyle \sin ZL = \sin\left[\zeta - \text{arc}\left(\frac{\sin\beta\,\sin\,\text{ang. lat.}}{R}\right)\right],$} \LDisp{}{$\displaystyle \sin ZK = \sin\left[\zeta + \text{arc}\left(\frac{\sin\beta\,\sin\,\text{ang. lat.}}{R}\right)\right].$}\noindent{}The approximation is somewhat better than that of the \emph{Almagest}; for there it is put more simply \LDisp{}{$\displaystyle BL = \frac{\beta\,\sin\,\text{ang. lat.}}{R}\,, \qquad EL = \frac{\beta\,\sin\,\text{ang. long.}}{R}\,,$} \LDisp{}{$\displaystyle ZL = \zeta - \frac{\beta\,\sin\,\text{ang. lat.}}{R}\,, \qquad ZK = \zeta + \frac{\beta\,\sin\,\text{ang. lat.}}{R}\,.$}\noindent{}It remains to compute ZE = \emph{z}\footnote{The print has ZE = \Gr{ζ}; ZE is \emph{z}, the zenith distance of the moon, as in the formulas that follow, and \Gr{ζ} is ZB, that of its degree.}. Ptolemy (see also ed. Halma vol. I, pp. 369–370) takes the triangle ZEL as rectilinear and finds \LDisp{}{$\displaystyle z^{2} = \overline{ZL}^{2} + \overline{EL}^{2} = \left(\zeta \mp \frac{\beta\,\sin\,\text{ang. lat.}}{R}\right)^{2} + \left(\frac{\beta\,\sin\,\text{ang. long.}}{R}\right)^{2}.$}\noindent{}Al-Battānī plainly did not want to put simple straight lines for arcs; he substituted their sines for the arcs and then, treating the triangle ZEL as rectilinear, stated: \LDisp{}{$\displaystyle \sin^{2} z = \sin^{2} ZL + \sin^{2} EL = \sin^{2}\left[\zeta \mp \text{arc}\left(\frac{\sin\beta\,\sin\,\text{ang. lat.}}{R}\right)\right] + \left(\frac{\sin\beta\,\sin\,\text{ang. long.}}{R}\right)^{2}.$}

[In solving the spherical triangle ELZ, right-angled at L, the true formula that gives \emph{z} (or ZE) is \LDisp{}{$\displaystyle \cos ZE = \cos EL\,\cos ZL,$}\noindent{}whence arises \LDisp{}{$\displaystyle \cos^{2} ZE = \cos^{2} EL\,\cos^{2} ZL,$}\noindent{}that is, \LDisp{}{$\displaystyle 1 - \sin^{2} ZE = (1 - \sin^{2} EL)\,(1 - \sin^{2} ZL),$}\noindent{}or also \LDisp{}{$\displaystyle \sin^{2} ZE = \sin^{2} EL + \sin^{2} ZL - \sin^{2} EL\,\sin^{2} ZL.$}\noindent{}Al-Battānī, on the other hand: $\sin^{2} ZE = \sin^{2} EL + \sin^{2} ZL$. Hence it is plain that his sin² ZE exceeds the truth by the quantity sin² EL sin² ZL. Since EB = \Gr{β} reaches at most 5°, and the angle EBZ at most 23° 35′, EL is found to be at most 2° 0′\footnote{The angle EBZ, the angle of longitude, is bounded by 23° 35′ only when the moon is in the meridian (p. 258, formula (\Gr{α})). On the horizon it is the angle of the ecliptic with the horizon, which at a latitude of 36° reaches 77° 35′; EL then becomes 4° 53′, sin² EL about 1/138, and the error of the parallax up to about 1/276 of it, some 22″ with Ptolemy's greatest parallax of the moon.}; so the greatest value of sin² EL is $\frac{1}{821}$, the radius being taken = 1. In al-Battānī, then, the error of the quantity sin² ZE is at most $\frac{1}{821}$ sin² ZL; and by an argument that need not be given now I find that the greatest error that befalls the parallax in altitude because ZE is computed so imperfectly cannot exceed $\frac{1}{1642}$ of the parallax itself, so at most 3″ or 4″, even if Ptolemy's exaggerated parallax is used when the moon is at the perigee of the eccentric. Al-Battānī's formula, then, though only approximate, serves very well. Ptolemy's cruder formula also suffices; for the difference between the arcs ZE, ZL\footnote{The print has EL for ZL: by cos ZE = cos EL cos ZL, the arcs ZE and ZL differ little except near the zenith.} is never very perceptible, and becomes of some moment only when the moon approaches the zenith, that is, when ZE comprises not many degrees. Then nearly the same quantity is obtained by al-Battānī's method and by Ptolemy's, since arcs can be put for sines without much change in the result. — Schiaparelli.]

II. \emph{Correction of the angles.} — Ptolemy, loc. cit., thinks that the corrected angle of longitude is ATZ\footnote{ABZ is the angle of latitude (p. 259), so that ATZ and AHZ are corrected angles of latitude.}, or AHZ if the moon is to the south of the ecliptic. Al-Battānī does the same, but wrongly, as we shall say below. \Nal{261}Both then, wrongly attributing to spherical triangles the property of rectilinear ones, make \LDisp{}{$\displaystyle \text{corrected ang. long.} = ATZ = ABZ - BZT,$}\noindent{}and, for the southern moon, \LDisp{}{$\displaystyle \text{corrected ang. long.} = AHZ = ABZ + DZK.$}\noindent{}So far Ptolemy. Al-Battānī teaches the computation of the \emph{variation of the angle}, that is, of BZT, in this way: \LDisp{}{$\displaystyle \sin BZT = \frac{\sin\beta\,\sin\,\text{ang. long.}}{R}\,,$}\noindent{}whence \LDisp{(\Gr{α})}{$\displaystyle \text{corrected ang. long.} = \text{ang. long.} \pm \text{arc}\left(\frac{\sin\beta\,\sin\,\text{ang. long.}}{R}\right)$} \LDisp{(\Gr{β})}{$\displaystyle \text{corrected ang. lat.} = \text{ang. lat.} \pm \text{arc}\left(\frac{\sin\beta\,\sin\,\text{ang. long.}}{R}\right).$}\noindent{}But the computation of the «variation of the angle», too, is not right. For $\sin BZT = R\,\frac{\sin EL}{\sin ZE}$; so, by the values of these sines found before\PrNote{1}{261}{[Ptolemy divides by \emph{z}, making $\sin BZT = \frac{\beta\,\sin\,\text{ang. long.}}{z}$. But to put \emph{z} for sin \emph{z} is always false; it can be done only approximately when the moon is a little distant from the zenith, so that sin \emph{z} does not differ much from \emph{z}. — Schiaparelli.]}, \LDisp{}{$\displaystyle \sin BZT = \frac{R\,\dfrac{\sin\beta\,\cos ABZ}{R}}{\sin z} = \frac{\sin\beta\,\sin\,\text{ang. long.}}{\sin z}\,.$}

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (126.00,152.00);
\draw[line width=1.11pt] (76.33,58.37) -- (89.84,143.39);  % the circle of latitude EBD
\draw[line width=1.25pt] (76.33,58.37) -- (90.36,62.01);  % the perpendicular EL
\draw[line width=1.22pt] (69.02,134.36) -- (89.95,143.08);  % the perpendicular KD
\draw[line width=1.46pt] (17.91,111.00) arc[start angle=-99.06,end angle=-98.33,radius=8371.75];
\draw[line width=1.37pt] (89.22,17.75) arc[start angle=11.17,end angle=41.40,radius=190.17];
\draw[line width=1.22pt] (89.22,17.73) arc[start angle=-8.08,end angle=27.73,radius=192.51];
\draw[line width=1.26pt] (89.23,17.76) arc[start angle=-20.26,end angle=19.70,radius=183.85];
\draw[line width=1.15pt] (69.81,17.16)--(70.60,20.98) (70.54,21.91)--(71.29,26.65) (71.75,28.10)--(72.39,32.50) (72.61,33.75)--(73.21,37.50) (73.44,39.16)--(74.21,43.17) (74.29,44.67)--(74.89,48.42) (74.93,49.52)--(75.70,54.00) (75.82,55.15)--(76.33,58.37);
\node at (62.91,19.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.31pt}{7.98pt}{Q}};
\node at (95.41,12.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{7.53pt}{Z}};
\node at (70.34,57.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.13pt}{8.37pt}{E}};
\node at (93.59,61.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{6.69pt}{L}};
\node at (23.31,102.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.71pt}{8.24pt}{G}};
\node at (76.08,96.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.90pt}{7.63pt}{B}};
\node at (119.05,89.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.85pt}{7.99pt}{A}};
\node at (48.46,111.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.28pt}{T}};
\node at (103.47,102.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.09pt}{7.76pt}{H}};
\node at (67.20,141.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.86pt}{8.22pt}{K}};
\node at (91.86,147.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.50pt}{7.41pt}{D}};
\end{tikzpicture}}

So, to restore the truth in this computation of the variation of the angle, something would have to be added in ll. 22–23: «then take again what had come out of the division of the angle of longitude\PrNote{2}{261}{That is, $\frac{\sin\beta\,\sin\,\text{ang. long.}}{R}$.} [\emph{and multiply it by the radius; divide the product by the sine of the corrected zenith distance of the moon; what you find}] turn into an arc; the variation of the angle will come out». But it is very much to be doubted that al-Battānī had this correction in mind, as will be shown on p. 262.

Beyond doubt the criticisms that Ibn Yūnus makes in his introduction (in Caussin p. 72) belong to this computation of the corrected angles: «Likewise false is what Abū l-ʿAbbās al-Faḍl ibn Ḥātim al-Nayrīzī\PrNote{3}{261}{He died about the year 310 H (922–23); Suter no. 88, p. 45.}, Abū ʿAbd Allāh Muḥammad ibn Jābir ibn Sinān al-Battānī and others say about the angles needed to know the lunar parallax in longitude and latitude, in the computation of eclipses of the sun; for it does not lead to a true knowledge of the apparent place of the moon, since the methods by which one reaches the truth are not used». But these criticisms (which Caussin wrongly thinks belong to al-Battānī's ch. XLIV) touch Ptolemy even more than al-Battānī; and in fact Tannery, \emph{Recherches sur l’hist. de l’astron. ancienne}, Paris 1893, p. 221, note, reproves the Greek astronomer not a little for these corrections.

[The solution of the problem in no way requires the computation of the angle at T, as Ptolemy and al-Battānī have it; the true \emph{angle of longitude}, which with respect to B is ZBQ, is ZEQ with respect to the moon E; and this is very easily deduced by the proportion of the sines, considering the triangle ZEB. — Most false, as was said before, is the equation BZT + ATZ = ABZ, which would hold only if the triangles were rectilinear. — Lastly, both writers erred in the computation of the angle ATZ. With a small change, however, al-Battānī's computation can be corrected quite suitably.

\Nal{262}\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (152.00,160.00);
\draw[line width=0.87pt] (90.81,68.17) -- (104.10,54.63);  % the arc EL of the parallel
\draw[line width=1.02pt] (55.25,34.21) arc[start angle=-85.21,end angle=-24.21,radius=86.20];
\draw[line width=0.91pt] (57.40,34.42) arc[start angle=-60.66,end angle=14.17,radius=86.42];
\draw[line width=1.40pt] (135.05,58.54) arc[start angle=13.19,end angle=52.39,radius=174.80];
\draw[line width=1.26pt] (91.04,68.57) arc[start angle=-73.88,end angle=-54.49,radius=116.33];
\fill (90.71,68.19) circle[radius=1.85];  % the Moon at E
\draw[line width=0.88pt] (65.58,19.57)--(64.10,22.21) (63.56,23.18)--(62.10,25.79) (61.21,27.40)--(59.80,29.93) (58.64,32.00)--(57.69,33.70) (56.93,35.08)--(55.46,37.70) (54.33,39.74)--(52.80,42.49) (52.21,43.54)--(51.13,45.48) (49.88,47.72)--(48.61,49.99);
\draw[line width=0.88pt] (46.93,53.01)--(45.95,54.77) (44.89,56.67)--(42.89,60.26) (42.20,61.50)--(40.19,65.10) (39.37,66.57)--(37.58,69.79) (36.86,71.07)--(34.44,75.42) (33.51,77.08)--(31.56,80.58) (30.89,81.78)--(29.10,85.00) (28.51,86.05)--(27.11,88.56);
\draw[line width=0.88pt] (26.00,90.55)--(23.60,94.85) (23.18,95.62)--(21.88,97.95) (20.98,99.56)--(19.57,102.08) (18.86,103.36)--(15.25,109.83);
\draw[line width=1.01pt] (65.82,19.51)--(69.14,25.88) (69.70,26.94)--(71.53,30.44) (72.78,32.84)--(74.21,35.58) (74.50,36.12)--(75.41,37.87) (76.66,40.26)--(78.14,43.09) (78.75,44.26)--(80.70,47.99) (81.09,48.73)--(82.94,52.27) (83.38,53.10)--(85.25,56.70);
\draw[line width=1.01pt] (85.87,57.87)--(87.05,60.13) (87.28,60.58)--(89.01,63.88) (89.25,64.34)--(90.28,66.32) (92.33,70.24)--(92.89,71.31) (94.71,74.78)--(96.49,78.20) (97.25,79.65)--(98.78,82.58) (98.99,82.98)--(100.37,85.62) (100.78,86.41)--(102.36,89.43);
\draw[line width=1.01pt] (103.22,91.07)--(104.30,93.14) (104.86,94.20)--(106.19,96.75) (106.50,97.34)--(108.03,100.27) (108.49,101.15)--(110.17,104.36) (110.48,104.96)--(113.02,109.82) (114.21,112.09)--(115.89,115.30) (116.65,116.75)--(118.42,120.15) (119.16,121.56)--(120.83,124.76);
\draw[line width=1.01pt] (121.42,125.88)--(124.66,132.09) (125.25,133.21)--(128.60,139.63);
\draw[line width=0.97pt] (65.26,19.77)--(68.10,22.21) (69.34,23.27)--(71.41,25.06) (72.18,25.72)--(76.11,29.11) (77.14,29.99)--(80.23,32.66) (81.01,33.33)--(83.27,35.27) (84.17,36.05)--(87.58,38.98) (89.13,40.32)--(97.51,47.54) (99.64,49.37)--(102.66,51.97);
\draw[line width=0.97pt] (103.18,52.42)--(105.20,54.16) (105.95,54.80)--(108.99,57.42) (109.82,58.13)--(112.21,60.19) (113.70,61.48)--(116.26,63.68) (117.14,64.44)--(120.01,66.91) (121.23,67.96)--(123.87,70.24) (125.09,71.29)--(129.46,75.05) (133.01,78.11)--(134.96,79.78);
\draw[line width=0.97pt] (135.72,80.43)--(139.00,83.26);
\draw[line width=1.11pt] (92.60,68.37)--(93.29,68.59) (100.86,70.95)--(104.73,72.17) (107.63,73.07)--(110.77,74.06) (112.59,74.62)--(115.62,75.57) (116.39,75.81)--(119.61,76.82) (120.81,77.20)--(122.77,77.81) (124.00,78.19)--(124.86,78.46) (126.06,78.84)--(127.74,79.36);
\draw[line width=1.11pt] (130.66,80.28)--(133.56,81.18) (134.94,81.62)--(138.80,82.82);
\draw[line width=0.90pt] (14.88,109.74)--(19.73,108.67) (20.81,108.44)--(24.63,107.60) (27.38,106.99)--(31.02,106.19) (32.92,105.77)--(36.35,105.02) (39.52,104.32)--(43.29,103.49) (45.22,103.07)--(48.58,102.33) (50.78,101.84)--(54.44,101.04) (56.58,100.57)--(59.61,99.90);
\draw[line width=0.90pt] (61.68,99.45)--(65.81,98.54) (68.99,97.84)--(71.84,97.21) (72.57,97.05)--(75.36,96.44) (77.40,95.99)--(80.14,95.39) (81.63,95.06)--(85.54,94.20) (88.72,93.50)--(92.14,92.75) (94.05,92.33)--(96.17,91.86) (100.18,90.98)--(101.92,90.60);
\draw[line width=0.90pt] (103.82,90.18)--(107.43,89.39) (110.10,88.80)--(113.29,88.10) (115.61,87.59)--(118.81,86.88) (121.25,86.35)--(124.10,85.72) (127.66,84.94)--(129.96,84.43) (132.28,83.92)--(138.27,82.60);
\draw[line width=0.93pt] (14.58,109.05)--(23.60,111.43) (26.69,112.24)--(30.02,113.12) (30.90,113.36)--(36.21,114.76) (37.77,115.17)--(41.95,116.27) (45.03,117.09)--(47.56,117.75) (49.65,118.31)--(54.51,119.59) (56.29,120.06)--(59.85,121.00) (61.02,121.31)--(65.54,122.50);
\draw[line width=0.93pt] (66.82,122.84)--(71.34,124.03) (73.63,124.64)--(77.30,125.61) (79.71,126.24)--(83.89,127.35) (85.84,127.86)--(90.47,129.08) (94.23,130.08)--(97.73,131.00) (99.48,131.46)--(102.66,132.30) (103.06,132.41)--(107.24,133.51) (108.58,133.87)--(112.53,134.91);
\draw[line width=0.93pt] (113.42,135.14)--(116.50,135.96) (118.15,136.39)--(120.98,137.14) (122.25,137.48)--(128.47,139.12);
\draw[line width=1.00pt] (142.40,60.03)--(141.86,62.91) (141.73,63.61)--(140.57,69.78) (140.40,70.71)--(139.66,74.64) (139.35,76.29)--(138.47,80.98) (138.22,82.32)--(137.34,86.99) (137.00,88.80)--(136.15,93.36) (135.78,95.30)--(135.11,98.91) (134.79,100.62)--(134.05,104.53);
\draw[line width=1.00pt] (133.56,107.17)--(132.76,111.40) (132.28,113.99)--(130.77,121.99) (130.40,124.01)--(129.62,128.15) (129.38,129.45)--(128.49,134.16) (128.13,136.06)--(127.10,141.56) (126.95,142.35)--(126.18,146.47) (125.65,149.29)--(124.93,153.13) (124.63,154.75)--(123.90,158.63);
\node at (63.79,14.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.19pt}{7.06pt}{ζ}};
\node at (48.91,35.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.01pt}{7.05pt}{Z}};
\node at (108.22,48.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{5.97pt}{L}};
\node at (131.54,54.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{6.91pt}{A}};
\node at (146.64,58.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.82pt}{5.24pt}{α}};
\node at (81.85,71.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.68pt}{8.01pt}{E}};
\node at (142.83,87.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.96pt}{8.87pt}{β}};
\node at (128.59,91.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.17pt}{8.46pt}{B}};
\node at (11.03,103.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.41pt}{6.69pt}{O}};
\node at (98.91,137.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{8.00pt}{T}};
\node at (130.83,139.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{5.83pt}{τ}};
\node at (68.07,150.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.69pt}{7.54pt}{G}};
\end{tikzpicture}}

Let AG be the ecliptic, Z the zenith, E the moon, EB the circle of latitude, ZB and ZT the vertical circles drawn through B and E. Instead of drawing the perpendicular arc EL, let an arc of a parallel be described, so that L and E are equally distant from Z; since EL reaches at most 2°, one arc may be substituted for the other. — From the center O of the sphere let three planes be drawn that determine on the sphere the three arcs, or sides, of the spherical triangle ZBT; at E and L let the tangents \Gr{ζτ, ζβ} be drawn, which plainly meet at a point \Gr{ζ} of the straight line OZ produced. Let us imagine the plane \Gr{ζτβ} to pass through these two tangents, and project onto it the spherical quadrilateral ELTB, whose projection will then be the rectilinear quadrilateral EL\Gr{τβ}. Because both quadrilaterals are small, the angles and sides of the one will differ from those of the other by a quantity wholly negligible in this problem, and the plane quadrilateral can be considered instead of the spherical one; then, if we use the plane angle at \Gr{ζ} instead of the spherical angle at Z, all the considerations of Ptolemy and al-Battānī will be true. The difference of the angles \Gr{ζβα, ζτα} will be about the same as that between ZBA, ZTA: that difference will not be the spherical angle at Z but the plane angle at \Gr{ζ}; putting this for Z, a quantity good enough and close to the truth will be obtained. The angle at \Gr{ζ} is $R\,\frac{EL}{\zeta L}$; plainly \Gr{ζ}L = tg ZL = tg ZE = tg \emph{z}; so \emph{approximately} \LDisp{}{$\displaystyle \text{ang. }\zeta = R\,\frac{EL}{\operatorname{tg} z} = \frac{\sin\beta\,\sin\,\text{ang. long.}}{\operatorname{tg} z} = \frac{\cos z\ \sin\beta\,\sin\,\text{ang. long.}}{R\sin z}\,.$}\noindent{}So al-Battānī's rule will become true if the passage on p. 82, ll. 22–23 is restored thus: «then take again what had come out of the division of the angle of longitude [\emph{and multiply it by the cosine of the corrected zenith distance of the moon; divide the product by the sine of the same distance; what you find}] turn into an arc; the variation of the angle will come out». So Ptolemy and al-Battānī would have avoided the charge of negligence if in their computations they had used the angle \Gr{ζ} (instead of the angle Z) and the tangent L\Gr{ζ} of the arc (instead of the arc LZ). — Schiaparelli.]

\ComPar{A39s}{s}{\Go{la-n82}{p. 82, ll. 27–36}.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXV) add to this note that al-Battānī removed the discrepancies arising from the different obliquity of the ecliptic, assigning in his tables (vol. II, pp. 95–101) to each of Theon's climes another latitude, suited to the new obliquity.}}{}

\emph{The tables of the lunar parallaxes} in the climes, taken from Theon's tables.

[Theon computed the tables taking the obliquity of the ecliptic as 23° 51′, that is, 16′ greater than al-Battānī's obliquity. From this a small difference must arise in the computation of the parallax; it reaches its greatest amount in the parallax in latitude when the moon, being in Cancer and at its northern limit, culminates in the meridian. The moon is then only 7 1/2° from the zenith of the city of al-Raqqa; the parallax (with a horizontal parallax of 60 minutes) comprises about 7 1/2′; a change of 16′ in the zenith distance then produces a change of about 16″ in the parallax, which was a negligible quantity at that time.

Al-Battānī rightly warns, however, that those tables, though more convenient than direct computation, produce some small errors. This is due to various causes. The first is the different obliquity that Theon used. The second is the interpolations, to be made over the large interval of 15 degrees of hour angle and of half an hour in the clime of the given city; such interpolations may not be used in an accurate computation. The third, lastly, is that these tables hold only when the latitude of the moon is small (as always happens in eclipses of the sun). — Schiaparelli.]

\ComPar{A39t}{t}{\Go{la-n84}{p. 84, ll. 3–18}.}{}

[He now teaches when the parallax in longitude is to be added to the longitude, and when subtracted. Plainly the parallax between the ascendant and the nonagesimal\PrNote{1}{262}{The point of the ecliptic that is 90° from the ascendant is called the \emph{nonagesimal}; it is the highest point of the ecliptic above the horizon.} increases the longitude, between the nonagesimal and the descendant diminishes it. \Nal{263}But the nonagesimal is in the meridian only when the beginning of Cancer or the beginning of Capricorn culminates; when the ecliptic is placed otherwise, the nonagesimal stands to the east or to the west of the meridian, and, according to the different climes, its hour angle can be 1 hour or even more. So in Theon's tables of parallaxes one must always investigate at what place the positive parallaxes (in longitude) end and the negative ones begin.

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (124.00,117.00);
\draw[line width=1.22pt] (63.83,61.88) circle[radius=53.56];  % the horizon
\draw[line width=1.15pt] (63.56,8.32) -- (63.06,115.43);  % the meridian
\draw[line width=0.97pt] (63.32,60.16) -- (75.53,84.54);  % the vertical circle ZN
\draw[line width=1.27pt] (25.22,98.99) arc[start angle=88.90,end angle=26.79,radius=101.66];
\draw[line width=1.24pt] (63.50,21.40) arc[start angle=170.06,end angle=167.82,radius=1638.16];
\node at (57.86,20.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.90pt}{7.04pt}{P}};
\node at (120.64,39.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.26pt}{6.56pt}{A}};
\node at (57.38,59.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.10pt}{7.29pt}{Z}};
\node at (56.10,87.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{7.87pt}{M}};
\node at (78.47,87.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{8.33pt}{N}};
\node at (17.83,101.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.71pt}{6.58pt}{D}};
\end{tikzpicture}}

Let Z be the zenith, AD the ecliptic, A the ascendant, D the descendant, N the nonagesimal, M the midheaven; if the moon is found between M and N, it is in the eastern hours, yet because of the parallax it declines towards the west, and the parallax in longitude becomes negative. The opposite can happen when N is to the west of the meridian. The hour angle of the point N, namely (since P is the pole) the angle ZPN, sometimes exceeds an hour in the climes that Theon's tables comprise; it can reach two hours in more northern climes.

In the tables of Cancer and Capricorn the sign of the parallax in longitude changes in the meridian. In the other tables one must look for the smallest number and, of the two numbers adjacent to it, the one that is smaller than the other; between these falls the point at which there is no parallax. — To show this, let us write the hours on the line AD, the morning hours to the right, the evening hours to the left. Let vertical lines I, II, III be drawn, as many millimeters long as there are minutes in the corresponding parallaxes in longitude in any of Theon's tables; the ends of these lines will form a continuous oblique line. The point X at which it cuts the horizontal line answers to the time at which the parallax in longitude is nothing. The hour to which the smallest parallax answers is plainly the first morning hour, I; of the hours adjacent to it, 0 and II, the smaller parallax belongs to the hour 0; so X falls between I and 0, not between I and II, as might be thought at first sight.

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (195.00,90.00);
\draw[line width=1.05pt] (19.47,48.58) -- (184.41,46.70);  % the line DA
\draw[line width=0.97pt,line join=round] (21.15,78.12) -- (21.65,78.06) -- (22.15,78.06) -- (22.65,78.00) -- (23.15,77.88) -- (23.65,77.78) -- (24.15,77.64) -- (24.65,77.52) -- (25.15,77.46) -- (25.65,77.28) -- (26.15,77.10) -- (26.65,77.04) -- (27.15,76.90) -- (27.65,76.72) -- (28.15,76.55) -- (28.65,76.38) -- (29.15,76.26) -- (29.65,76.14) -- (30.15,76.02) -- (30.65,75.90) -- (31.15,75.78) -- (31.65,75.72) -- (32.15,75.60) -- (32.65,75.48) -- (33.15,75.36) -- (33.65,75.30) -- (34.15,75.24) -- (34.65,75.18) -- (35.15,75.10) -- (35.65,75.00) -- (36.15,74.94) -- (36.65,74.82) -- (37.15,74.76) -- (37.65,74.70) -- (38.15,74.64) -- (38.65,74.54) -- (39.15,74.40) -- (39.65,74.34) -- (40.15,74.28) -- (40.65,74.22) -- (41.15,74.10) -- (41.65,74.04) -- (42.15,73.92) -- (42.65,73.80) -- (43.15,73.74) -- (43.65,73.68) -- (44.15,73.50) -- (44.65,73.38) -- (45.15,73.32) -- (45.65,73.14) -- (46.15,73.02) -- (46.65,72.90) -- (47.15,72.78) -- (47.65,72.72) -- (48.15,72.54) -- (48.65,72.36) -- (49.15,72.24) -- (49.65,72.12) -- (50.15,71.98) -- (50.65,71.82) -- (51.15,71.70) -- (51.65,71.52) -- (52.15,71.46) -- (52.65,71.28) -- (53.15,71.12) -- (53.65,70.92) -- (54.15,70.74) -- (54.65,70.64) -- (55.15,70.51) -- (55.65,70.34) -- (56.15,70.17) -- (56.65,70.02) -- (57.15,69.90) -- (57.65,69.72) -- (58.15,69.54) -- (58.65,69.36) -- (59.15,69.18) -- (59.65,68.94) -- (60.15,68.82) -- (60.65,68.58) -- (61.15,68.46) -- (61.65,68.40) -- (62.15,68.26) -- (62.65,68.12) -- (63.15,67.86) -- (63.65,67.74) -- (64.15,67.50) -- (64.65,67.38) -- (65.15,67.28) -- (65.65,67.06) -- (66.15,66.84) -- (66.65,66.72) -- (67.15,66.54) -- (67.65,66.36) -- (68.15,66.18) -- (68.65,66.06) -- (69.15,65.94) -- (69.65,65.82) -- (70.15,65.58) -- (70.65,65.46) -- (71.15,65.26) -- (71.65,65.00) -- (72.15,64.74) -- (72.65,64.62) -- (73.15,64.38) -- (73.65,64.14) -- (74.15,63.90) -- (74.65,63.70) -- (75.15,63.54) -- (75.65,63.30) -- (76.15,63.06) -- (76.65,62.88) -- (77.15,62.64) -- (77.65,62.46) -- (78.15,62.22) -- (78.65,61.98) -- (79.15,61.74) -- (79.65,61.56) -- (80.15,61.30) -- (80.65,61.08) -- (81.15,60.78) -- (81.65,60.60) -- (82.15,60.36) -- (82.65,60.18) -- (83.15,59.99) -- (83.65,59.74) -- (84.15,59.49) -- (84.65,59.24) -- (85.15,58.99) -- (85.65,58.86) -- (86.15,58.62) -- (86.65,58.34) -- (87.15,57.96) -- (87.65,57.72) -- (88.15,57.42) -- (88.65,57.24) -- (89.15,56.98) -- (89.65,56.66) -- (90.15,56.40) -- (90.65,56.10) -- (91.15,55.86) -- (91.65,55.56) -- (92.15,55.14) -- (92.65,54.82) -- (93.15,54.48) -- (93.65,54.12) -- (94.15,53.76) -- (94.65,53.40) -- (95.15,53.04) -- (95.65,52.60) -- (96.15,52.20) -- (96.65,51.72) -- (97.15,51.42) -- (97.65,51.06) -- (98.15,50.74) -- (98.65,50.40) -- (99.15,50.04) -- (99.65,49.74) -- (100.15,49.50) -- (100.65,49.20) -- (101.15,49.00) -- (101.65,48.78) -- (102.15,48.52) -- (102.65,46.89) -- (103.15,46.48) -- (103.65,46.35) -- (104.15,46.17) -- (104.65,45.95) -- (105.15,45.66) -- (105.65,45.18) -- (106.15,44.82) -- (106.65,44.52) -- (107.15,44.38) -- (107.65,44.06) -- (108.15,43.80) -- (108.65,43.50) -- (109.15,43.26) -- (109.65,42.90) -- (110.15,42.58) -- (110.65,42.30) -- (111.15,42.12) -- (111.65,41.80) -- (112.15,41.40) -- (112.65,41.00) -- (113.15,40.60) -- (113.65,40.20) -- (114.15,39.90) -- (114.65,39.60) -- (115.15,39.30) -- (115.65,39.06) -- (116.15,38.68) -- (116.65,38.26) -- (117.15,37.98) -- (117.65,37.62) -- (118.15,37.44) -- (118.65,37.02) -- (119.15,36.82) -- (119.65,36.60) -- (120.15,36.36) -- (120.65,36.06) -- (121.15,35.88) -- (121.65,35.58) -- (122.15,35.24) -- (122.65,35.00) -- (123.15,34.80) -- (123.65,34.62) -- (124.15,34.32) -- (124.65,34.08) -- (125.15,33.74) -- (125.65,33.44) -- (126.15,33.18) -- (126.65,32.94) -- (127.15,32.64) -- (127.65,32.34) -- (128.15,32.04) -- (128.65,31.80) -- (129.15,31.50) -- (129.65,31.14) -- (130.15,30.84) -- (130.65,30.72) -- (131.15,30.40) -- (131.65,30.16) -- (132.15,29.88) -- (132.65,29.58) -- (133.15,29.34) -- (133.65,29.04) -- (134.15,28.74) -- (134.65,28.36) -- (135.15,28.08) -- (135.65,27.90) -- (136.15,27.66) -- (136.65,27.42) -- (137.15,27.10) -- (137.65,26.80) -- (138.15,26.58) -- (138.65,26.40) -- (139.15,26.10) -- (139.65,25.86) -- (140.15,25.74) -- (140.65,25.53) -- (141.15,25.26) -- (141.65,24.99) -- (142.15,24.73) -- (142.65,24.66) -- (143.15,24.44) -- (143.65,24.14) -- (144.15,23.88) -- (144.65,23.58) -- (145.15,23.40) -- (145.65,23.10) -- (146.15,22.96) -- (146.65,22.76) -- (147.15,22.56) -- (147.65,22.38) -- (148.15,22.14) -- (148.65,22.02) -- (149.15,21.84) -- (149.65,21.62) -- (150.15,21.36) -- (150.65,21.18) -- (151.15,20.94) -- (151.65,20.76) -- (152.15,20.52) -- (152.65,20.36) -- (153.15,20.16) -- (153.65,19.98) -- (154.15,19.80) -- (154.65,19.74) -- (155.15,19.58) -- (155.65,19.38) -- (156.15,19.14) -- (156.65,18.96) -- (157.15,18.78) -- (157.65,18.60) -- (158.15,18.34) -- (158.65,18.18) -- (159.15,18.06) -- (159.65,17.82) -- (160.15,17.64) -- (160.65,17.52) -- (161.15,17.44) -- (161.65,17.30) -- (162.15,17.10) -- (162.65,16.98) -- (163.15,16.86) -- (163.65,16.68) -- (164.15,16.38) -- (164.65,16.16) -- (165.15,15.96) -- (165.65,15.72) -- (166.15,15.54) -- (166.65,15.36) -- (167.15,15.24) -- (167.65,15.14) -- (168.15,15.12) -- (168.65,14.95) -- (169.15,14.79) -- (169.65,14.62) -- (170.15,14.52) -- (170.65,14.42) -- (171.15,14.28) -- (171.65,14.16) -- (172.15,14.04) -- (172.65,13.98) -- (173.15,13.92) -- (173.65,13.80) -- (174.15,13.74) -- (174.65,13.68) -- (175.15,13.50) -- (175.65,13.26) -- (176.15,13.12) -- (176.65,12.96) -- (177.15,12.84) -- (177.65,12.78) -- (178.15,12.66) -- (178.65,12.60) -- (179.15,12.54) -- (179.65,12.54);  % the curve of the parallaxes
\draw[line width=1.14pt] (27.69,48.03)--(27.69,52.89) (27.69,54.87)--(27.69,58.05) (27.69,59.91)--(27.69,63.09) (27.69,64.59)--(27.69,67.65) (27.69,69.51)--(27.69,72.45) (27.69,73.47)--(27.69,77.19);
\draw[line width=1.08pt] (55.71,47.67)--(55.71,51.81) (55.71,53.55)--(55.71,56.61) (55.71,57.39)--(55.71,60.45) (55.71,63.03)--(55.71,65.61) (55.71,66.99)--(55.71,70.77);
\draw[line width=1.08pt] (84.03,47.37)--(84.03,49.89) (84.03,51.27)--(84.03,53.49) (84.03,54.63)--(84.03,56.73) (84.03,57.75)--(84.03,60.03);
\draw[line width=1.08pt] (112.53,40.65)--(112.53,42.93) (112.53,44.07)--(112.53,46.29) (112.53,46.71)--(112.53,47.97);
\draw[line width=1.08pt] (141.15,24.81)--(141.15,28.53) (141.15,30.87)--(141.15,33.69) (141.15,35.43)--(141.15,37.89) (141.15,39.15)--(141.15,41.73) (141.15,43.11)--(141.15,45.33) (141.15,45.87)--(141.15,47.67);
\draw[line width=1.02pt] (169.05,14.43)--(169.05,19.41) (169.05,21.51)--(169.05,24.57) (169.05,26.43)--(169.05,29.61) (169.05,31.59)--(169.05,34.89) (169.05,36.51)--(169.05,39.21) (169.05,40.71)--(169.05,43.53) (169.05,44.67)--(169.05,47.37);
\node at (167.65,9.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.27pt}{9.42pt}{III}};
\node at (141.71,19.02) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.71pt}{8.94pt}{II}};
\node at (112.62,34.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.26pt}{7.03pt}{I}};
\node at (84.14,42.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.10pt}{7.18pt}{0}};
\node at (89.27,38.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.95pt}{3.77pt}{h}};
\node at (55.23,42.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{7.15pt}{1}};
\node at (59.82,38.44) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.09pt}{4.36pt}{h}};
\node at (28.30,42.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{7.53pt}{2}};
\node at (35.06,39.08) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.09pt}{4.13pt}{h}};
\node at (14.03,41.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.95pt}{evening}};
\node at (100.64,42.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.17pt}{7.64pt}{X}};
\node at (186.88,42.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{4.09pt}{morning}};
\node at (15.57,51.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.59pt}{7.77pt}{D}};
\node at (114.16,54.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{6.79pt}{1}};
\node at (118.77,51.64) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.95pt}{3.89pt}{h}};
\node at (141.94,54.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.97pt}{6.82pt}{2}};
\node at (147.31,50.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.23pt}{3.30pt}{h}};
\node at (166.29,53.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.50pt}{6.34pt}{3}};
\node at (171.56,50.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.53pt}{2.83pt}{h}};
\node at (182.91,54.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.46pt}{6.68pt}{A}};
\node at (83.73,66.24) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.23pt}{7.29pt}{0}};
\node at (57.33,75.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{7.75pt}{I}};
\node at (28.82,82.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.63pt}{8.46pt}{II}};
\end{tikzpicture}}

— Sometimes X is found between I and II; then the parallax of hour I is smaller than the parallax of noon, as appears from the new figure; but the rule of investigation is always the same. Sometimes X is found even between II and III, as happens not rarely in the tables of the seventh clime, vol. II, p. 101.

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (158.00,88.00);
\draw[line width=1.23pt] (8.03,56.49) -- (156.17,56.04);  % the horizontal line
\draw[line width=1.08pt,line join=round] (10.91,77.28) -- (11.41,77.28) -- (11.91,77.28) -- (12.41,77.22);  % the curve of the parallaxes, piece 1
\draw[line width=1.08pt,line join=round] (13.91,77.22) -- (14.41,77.28) -- (14.91,77.46) -- (15.41,77.46) -- (15.91,77.44) -- (16.41,77.34) -- (16.91,77.34) -- (17.41,77.28) -- (17.91,77.28) -- (18.41,77.28) -- (18.91,77.28) -- (19.41,77.13) -- (19.91,77.00) -- (20.41,76.87) -- (20.91,76.73) -- (21.41,76.68) -- (21.91,76.56) -- (22.41,76.46) -- (22.91,76.32) -- (23.41,76.20) -- (23.91,76.20) -- (24.41,76.08) -- (24.91,75.96) -- (25.41,75.90) -- (25.91,75.78) -- (26.41,75.60) -- (26.91,75.42) -- (27.41,75.36) -- (27.91,75.24) -- (28.41,75.06) -- (28.91,75.06) -- (29.41,74.94) -- (29.91,74.82) -- (30.41,74.70) -- (30.91,74.56) -- (31.41,74.40) -- (31.91,74.34) -- (32.41,74.22) -- (32.91,74.10) -- (33.41,73.98) -- (33.91,73.86) -- (34.41,73.86) -- (34.91,73.80) -- (35.41,73.68) -- (35.91,73.40);  % the curve of the parallaxes, piece 2
\draw[line width=1.08pt,line join=round] (37.41,72.68) -- (37.91,72.54) -- (38.41,72.48) -- (38.91,72.42) -- (39.41,72.30) -- (39.91,71.94) -- (40.41,71.94) -- (40.91,71.76) -- (41.41,71.46) -- (41.91,71.34) -- (42.41,71.16) -- (42.91,70.98) -- (43.41,70.76) -- (43.91,70.50) -- (44.41,70.20) -- (44.91,69.90) -- (45.41,69.72) -- (45.91,69.58) -- (46.41,69.38) -- (46.91,69.12) -- (47.41,68.88) -- (47.91,68.73) -- (48.41,68.40) -- (48.91,68.07) -- (49.41,67.73) -- (49.91,67.40) -- (50.41,67.24) -- (50.91,66.84) -- (51.41,66.54) -- (51.91,66.28) -- (52.41,65.84) -- (52.91,65.46) -- (53.41,65.22) -- (53.91,64.92) -- (54.41,64.56) -- (54.91,64.22) -- (55.41,63.90) -- (55.91,63.66) -- (56.41,63.30) -- (56.91,63.00) -- (57.41,62.64) -- (57.91,62.36) -- (58.41,62.00) -- (58.91,61.62) -- (59.41,61.26) -- (59.91,60.84) -- (60.41,60.54) -- (60.91,60.14) -- (61.41,59.76) -- (61.91,59.34) -- (62.41,58.92) -- (62.91,58.62) -- (63.41,58.26) -- (63.91,57.94) -- (64.41,57.74) -- (64.91,57.60) -- (65.41,56.90) -- (65.91,55.31) -- (66.41,54.96) -- (66.91,54.79) -- (67.41,54.45) -- (67.91,53.94) -- (68.41,53.52) -- (68.91,53.04) -- (69.41,52.56) -- (69.91,52.08) -- (70.41,51.50) -- (70.91,51.06) -- (71.41,50.46) -- (71.91,49.98) -- (72.41,49.50) -- (72.91,48.88) -- (73.41,48.34) -- (73.91,47.70) -- (74.41,47.28) -- (74.91,46.86) -- (75.41,46.47) -- (75.91,45.85) -- (76.41,45.24) -- (76.91,44.64) -- (77.41,44.03) -- (77.91,43.60) -- (78.41,43.32) -- (78.91,42.92) -- (79.41,42.50) -- (79.91,42.00) -- (80.41,41.58) -- (80.91,41.16) -- (81.41,40.86) -- (81.91,40.44) -- (82.41,40.12) -- (82.91,39.78) -- (83.41,39.48) -- (83.91,39.18) -- (84.41,38.82) -- (84.91,38.48) -- (85.41,38.14) -- (85.91,37.80) -- (86.41,37.50) -- (86.91,37.26) -- (87.41,36.90) -- (87.91,36.64) -- (88.41,36.22) -- (88.91,35.88) -- (89.41,35.64) -- (89.91,35.34) -- (90.41,35.10) -- (90.91,34.78) -- (91.41,34.46) -- (91.91,34.14) -- (92.41,33.90) -- (92.91,33.66) -- (93.41,33.42) -- (93.91,33.10) -- (94.41,32.78) -- (94.91,32.52) -- (95.41,32.28) -- (95.91,31.92) -- (96.41,31.68) -- (96.91,31.34) -- (97.41,30.98) -- (97.91,30.72) -- (98.41,30.60) -- (98.91,30.30) -- (99.41,30.12) -- (99.91,29.74) -- (100.41,29.52) -- (100.91,29.28) -- (101.41,29.10) -- (101.91,28.86) -- (102.41,28.68) -- (102.91,28.56) -- (103.41,28.44) -- (103.91,28.19) -- (104.41,27.92) -- (104.91,27.66) -- (105.41,27.40) -- (105.91,27.24) -- (106.41,27.12) -- (106.91,26.88) -- (107.41,26.70) -- (107.91,26.46) -- (108.41,26.34) -- (108.91,26.20) -- (109.41,25.98) -- (109.91,25.86) -- (110.41,25.62) -- (110.91,25.38) -- (111.41,25.26) -- (111.91,25.08) -- (112.41,24.96) -- (112.91,24.72) -- (113.41,24.60) -- (113.91,24.48) -- (114.41,24.36) -- (114.91,24.16) -- (115.41,24.08) -- (115.91,23.94) -- (116.41,23.76) -- (116.91,23.64) -- (117.41,23.58) -- (117.91,23.50) -- (118.41,23.28) -- (118.91,23.22) -- (119.41,22.98) -- (119.91,22.86) -- (120.41,22.86) -- (120.91,22.78) -- (121.41,22.64) -- (121.91,22.50) -- (122.41,22.38) -- (122.91,22.26) -- (123.41,22.20) -- (123.91,22.08) -- (124.41,22.04) -- (124.91,21.90) -- (125.41,21.84) -- (125.91,21.72) -- (126.41,21.66) -- (126.91,21.54) -- (127.41,21.48) -- (127.91,21.48) -- (128.41,21.36) -- (128.91,21.36) -- (129.41,21.30) -- (129.91,21.16) -- (130.41,21.08) -- (130.91,20.94) -- (131.41,20.94) -- (131.91,21.00) -- (132.41,21.02) -- (132.91,20.94) -- (133.41,20.87) -- (133.91,20.80) -- (134.41,20.76) -- (134.91,20.76) -- (135.41,20.64) -- (135.91,20.40) -- (136.41,20.40) -- (136.91,20.40) -- (137.41,20.22) -- (137.91,20.16) -- (138.41,20.10) -- (138.91,20.02) -- (139.41,19.98) -- (139.91,19.98) -- (140.41,19.80) -- (140.91,19.74) -- (141.41,19.74) -- (141.91,19.68) -- (142.41,19.68) -- (142.91,19.68) -- (143.41,19.68) -- (143.91,19.68) -- (144.41,19.62) -- (144.91,19.56) -- (145.41,19.52) -- (145.91,19.50) -- (146.41,19.32) -- (146.91,19.26) -- (147.41,19.26);  % the curve of the parallaxes, piece 3
\draw[line width=1.25pt] (20.09,56.01)--(20.09,61.29) (20.09,63.63)--(20.09,67.89) (20.09,68.79)--(20.09,72.33) (20.09,72.75)--(20.09,77.43);
\draw[line width=1.25pt] (48.95,55.89)--(48.95,59.73) (48.95,61.11)--(48.95,64.77) (48.95,65.67)--(48.95,68.49);
\draw[line width=1.25pt] (76.61,44.55)--(76.61,53.13) (76.61,54.51)--(76.61,56.73);
\draw[line width=1.25pt] (104.51,27.39)--(104.51,31.65) (104.51,34.47)--(104.51,37.29) (104.51,39.27)--(104.51,43.65) (104.51,45.63)--(104.51,48.93) (104.51,49.35)--(104.51,52.65) (104.51,53.79)--(104.51,56.67);
\draw[line width=1.25pt] (133.13,20.43)--(133.13,24.21) (133.13,26.67)--(133.13,30.81) (133.13,33.75)--(133.13,37.29) (133.13,39.03)--(133.13,42.81) (133.13,44.67)--(133.13,47.97) (133.13,48.39)--(133.13,52.17) (133.13,53.91)--(133.13,56.61);
\node at (132.10,16.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.28pt}{7.40pt}{IV}};
\node at (103.44,22.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.40pt}{7.87pt}{III}};
\node at (76.21,37.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.25pt}{7.39pt}{II}};
\node at (18.10,50.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{6.35pt}{0}};
\node at (23.61,47.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.95pt}{3.42pt}{h}};
\node at (45.53,50.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{6.20pt}{1}};
\node at (50.27,47.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.93pt}{4.60pt}{h}};
\node at (63.28,50.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.85pt}{6.69pt}{X}};
\node at (74.94,62.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{6.93pt}{2}};
\node at (80.68,60.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.07pt}{3.89pt}{h}};
\node at (102.11,63.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.81pt}{6.22pt}{3}};
\node at (108.48,60.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.34pt}{4.36pt}{h}};
\node at (131.82,63.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.27pt}{6.20pt}{4}};
\node at (137.98,60.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.34pt}{4.36pt}{h}};
\node at (47.26,74.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.14pt}{7.51pt}{I}};
\node at (18.70,83.12) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.96pt}{7.06pt}{0}};
\end{tikzpicture}}

«\emph{And when the hours too} …». That is, when it happens that the parallax in longitude becomes nothing between the midheaven and one of the two first adjacent hours; it could have been said less obscurely: \emph{When this happens between the midheaven and the distance of one hour on the side on which the minutes of longitude end} [\emph{or between the first and the second hour}], \emph{the minutes of longitude} etc. By this precept he wants to teach that, when an interpolation is necessary between two parallaxes in longitude of opposite sign, the \emph{difference} of the numbers that give the minutes of the parallaxes must not be taken as the difference of the two parallaxes, but their \emph{sum}. For plainly $(+a) - (-b) = a + b$.

l. 30: «\emph{And this, God willing, will be nearer the truth if the moon is on the ecliptic}». Rightly, for if the moon is outside the ecliptic, the parallaxes found in this way can be affected by an error of even 4′ and 5′. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 40}{A40}{\Nal{264}}{On chapter 40}

\ComPar{A40a}{a}{\Go{la-n84}{p. 84, ll. 38–40}.}{}

To the \emph{corrected parallaxes} of the moon in longitude and latitude, taken from Theon's tables, \emph{a quantity must be added}, which according to Plato is 1/18 of them, according to the codex 1/38. Theon, \emph{Tables manuelles}, vol. I, p. 68, says that 1/20 of them must be added to the parallaxes taken from the tables of correction, because of the parallax of the sun. For he computed the tables of the lunar parallaxes as if he had already subtracted the parallax of the sun from the parallax of the moon. — If the parallax of the sun is taken in round numbers as 3 minutes (see pp. 252 and 258), these 3′ are the eighteenth part of 54′, which, according to Ptolemy and al-Battānī, make up the parallax of the moon at the first limit (53′ 34″; see the tables, vol. II, p. 94). So Plato's number, 1/18, is good.

Because of the different obliquity of the ecliptic that Theon uses, no perceptible difference arises in the parallax; see p. 262, note \emph{s}.

\ComPar{A40b}{b}{\Go{la-n85}{p. 85, ll. 1–27}.}{}

I. — \emph{To find the lunar parallax in altitude by observations} (ll. 1–18).

Al-Battānī teaches very well to observe the moon at the nonagesimal (see p. 262, note); for then the circle of latitude passing through the center of the moon and the nonagesimal becomes the vertical circle, or circle of altitude, so that the parallax in longitude is reduced to nothing, and the parallax in latitude is the parallax in altitude itself.

Tycho Brahe too sometimes used the same method: «Now I shall add three other [parallaxes] observed outside the meridian, when the moon was at about the 90th degree of the ecliptic from the horizon, then showing no difference between the apparent and the true longitude but turning it all into the latitude; so, when the true latitude is compared, the investigation of the parallax will be very easy (\emph{facilima} [sic])»\PrNote{1}{264}{Tychonis Brahe Dani \emph{Astronomiae instauratae progymnasmata}, Uraniborg and Prague 1610, vol. I, p. 461. See also Riccioli, \emph{Almagestum novum}, Bologna 1651, vol. I, p. 221. — In other problems Hipparchus had already observed the moon at the nonagesimal on purpose, to avoid the parallax in longitude; see \emph{Almag.} V, 3 (ed. Halma vol. I, 293–94, 295), and V, 5 (ed. Halma I, 304); Delambre, \emph{Astr. anc.}, II, 188, 189, 194; and Pappus' remarks in Delambre, \emph{Astr. anc.}, II, 579.}.

Ptolemy, V, 13 (ed. Halma vol. I, pp. 332–38), had followed another way, choosing the meridian instead of the nonagesimal. For on the 13th day of the month Athyr of the 20th year of Hadrian, or 882 of Nabonassar, 5 1/2 + 1/3 equinoctial hours after noon, he had observed the moon near the tropic of Capricorn (exactly at 3° 10′ of Capricorn), so that the circle of latitude was very nearly the meridian (\Gr{ἔγγιστα ἦν τότε τῷ μεσημβρινῷ}) and the parallax in altitude did not differ from the parallax in latitude. See also Delambre, \emph{Astron. ancienne}, II, 209 and 210.

II. — When the zenith distance and the parallax are known, \emph{to compute the distance of the moon from the center of the earth}, the radius of the earth being taken as one part (ll. 19–27).

Let \Gr{ζ} be the apparent zenith distance of the moon, \emph{p} the sum of the parallaxes of the sun and the moon in the vertical circle, \emph{a} the semidiameter of the earth; al-Battānī gives two solutions of the problem, which, because of much that is left out in the codex and in Plato, have wrongly run together into one.

\Nal{265}\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (130.00,95.00);
\draw[line width=1.00pt] (4.49,81.99) -- (125.83,82.53);  % the diameter AB
\draw[line width=1.37pt] (65.49,82.26) -- (65.50,22.78);  % the vertical EZ
\draw[line width=1.20pt] (65.49,61.47) -- (103.53,35.64);  % the line FL
\draw[line width=1.29pt] (65.49,82.26) -- (103.60,35.84);  % the line EL
\draw[line width=1.44pt] (5.22,81.99) arc[start angle=-179.29,end angle=-0.18,radius=59.94];
\draw[line width=1.43pt] (44.52,82.17) arc[start angle=-179.40,end angle=-0.08,radius=20.92];
\draw[line width=1.30pt] (64.33,62.28)--(62.41,63.63) (61.92,63.97)--(59.36,65.76) (59.04,65.98)--(55.61,68.39);
\draw[line width=1.30pt] (55.69,67.93)--(56.75,69.47) (57.11,70.00)--(59.62,73.68) (59.94,74.14)--(63.70,79.65) (63.77,79.75)--(64.79,81.24);
\node at (65.91,16.92) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.97pt}{7.53pt}{Z}};
\node at (107.17,30.54) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.35pt}{8.34pt}{L}};
\node at (59.31,56.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.64pt}{8.48pt}{F}};
\node at (53.38,73.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.49pt}{6.46pt}{Q}};
\node at (65.10,87.18) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.23pt}{7.65pt}{E}};
\node at (4.28,89.02) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.42pt}{7.88pt}{A}};
\node at (123.97,89.30) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{8.55pt}{7.77pt}{B}};
\end{tikzpicture}}

I. Let E be the center of the earth, F the place of observation, Z the zenith, L the moon; then the angle ZFL = \Gr{ζ}, the angle FLE = \emph{p}, and EL = the required geocentric distance. Let FL be produced until it makes a right angle at Q with the straight line EQ. Plainly: \LDisp{}{$\displaystyle \sin FLE = R\,\frac{EQ}{EL}\,, \qquad \sin QFE = R\,\frac{EQ}{EF}\,,$}\noindent{}that is, \LDisp{}{$\displaystyle \sin p = R\,\frac{EQ}{\text{dist.}}\,, \qquad \sin\zeta = R\,\frac{EQ}{a}\,,$}\noindent{}whence geocentric distance × sin \emph{p} = \emph{a} sin \Gr{ζ}. And since \emph{a} is taken = 1, al-Battānī's first formula arises at once: \LDisp{(\Gr{α})}{$\displaystyle \text{geocentric distance} = \frac{\sin\zeta}{\sin p}\,.$}

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (159.00,96.00);
\draw[line width=0.94pt] (5.32,84.11) -- (152.14,84.07);  % the diameter AB
\draw[line width=1.27pt] (78.96,84.09) -- (78.86,12.01);  % the vertical EZ
\draw[line width=1.25pt] (78.92,59.68) -- (122.94,25.97);  % the line FL
\draw[line width=1.19pt] (78.96,84.09) -- (123.12,26.33);  % the line EL
\draw[line width=1.34pt] (5.99,84.12) arc[start angle=-179.50,end angle=-0.54,radius=72.74];
\draw[line width=1.20pt] (54.20,84.10) arc[start angle=-179.55,end angle=-0.48,radius=24.61];
\fill (80.00,39.37) circle[radius=0.75];  % a dot of the arc of the angle z at -88.67 deg
\fill (81.97,39.46) circle[radius=0.75];  % a dot of the arc of the angle z at -86.14 deg
\fill (84.32,39.68) circle[radius=0.75];  % a dot of the arc of the angle z at -83.11 deg
\fill (86.44,39.99) circle[radius=0.75];  % a dot of the arc of the angle z at -80.37 deg
\fill (88.78,40.45) circle[radius=0.75];  % a dot of the arc of the angle z at -77.32 deg
\fill (95.99,42.73) circle[radius=0.75];  % a dot of the arc of the angle z at -67.62 deg
\fill (97.85,43.54) circle[radius=0.75];  % a dot of the arc of the angle z at -65.02 deg
\fill (100.58,44.93) circle[radius=0.75];  % a dot of the arc of the angle z at -61.09 deg
\fill (102.96,46.34) circle[radius=0.75];  % a dot of the arc of the angle z at -57.55 deg
\fill (104.69,47.50) circle[radius=0.75];  % a dot of the arc of the angle z at -54.89 deg
\draw[line width=1.39pt] (79.96,60.47)--(82.12,62.11) (82.23,62.20)--(85.09,64.38) (85.51,64.70)--(88.26,66.80) (88.45,66.94)--(90.05,68.16);
\node at (77.92,5.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.51pt}{7.89pt}{Z}};
\node at (127.01,22.04) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{7.22pt}{7.63pt}{L}};
\node at (92.39,40.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{6.60pt}{z}};
\node at (72.64,55.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{8.36pt}{F}};
\node at (91.99,72.84) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.71pt}{6.19pt}{Q}};
\node at (7.03,89.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.83pt}{8.34pt}{A}};
\node at (78.96,89.16) {\normalfont\fontsize{11}{11}\bfseries\selectfont \resizebox{6.62pt}{6.82pt}{E}};
\node at (154.30,89.98) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.78pt}{8.11pt}{B}};
\end{tikzpicture}}

II. [The other rule, the greater part of which is missing, was beyond doubt this. Let \emph{z} be the \emph{true} zenith distance, namely ZEL; let the perpendicular FQ be drawn; in the same way as before for EL one finds very easily $FL = a\,\frac{\sin z}{\sin p}$. Because the angle FLE is small, one can set without perceptible error $QL = FL = a\,\frac{\sin z}{\sin p}$; and $EQ = \frac{a\cos z}{R}$; so \LDisp{}{$\displaystyle \text{geocentric distance} = EL = QL + EQ = a\,\frac{\sin z}{\sin p} + a\,\frac{\cos z}{R}\,.$}\noindent{}If \emph{a} is taken = 1, and in the second term the true altitude \emph{h} is put for its complement \emph{z}, al-Battānī's other formula arises: \LDisp{(\Gr{β})}{$\displaystyle \text{geocentric distance} = \frac{\sin z}{\sin p} + \frac{\sin h}{R}\,.$}\noindent{}On p. 85, ll. 23–24, the words «\emph{multiply into the semidiameter, and the product}» must be deleted. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 41}{A41}{}{On chapter 41}

\ComPar{A41a}{a}{\Go{la-n85}{p. 85, ll. 37–39}.}{}

\emph{The knowledge of the new moon} is of the greatest moment among the Muslim nations, not only for Arabic chronology but also because of the precepts of religion on the fast of the month of Ramaḍān. For the fast begins when the new moon of the month of Ramaḍān appears, and ends when the new moon of the month of Shawwāl is seen. So the Muslims must look out for the new moon on the last (the twenty-ninth) day of the month of Shaʿbān\PrNote{1}{265}{Which precedes Ramaḍān. It must not be forgotten that among the Muslims the civil day begins at sunset.}, and, if they see it, begin the fast. The first day of Ramaḍān is called the «day of doubt» (\emph{yawm al-shakk}); for on it it can happen that, although the air is clear, the new moon remains invisible, so that it is uncertain whether people must fast or not. When this day has passed the fast must always be begun, even if the new moon cannot be seen because of the conditions of the air. On that «day of doubt», if there is some impediment in the air by which the moon cannot appear, the fast must be begun when the religious judge (\emph{qāḍī}) of the city has accepted the testimony of a single truthful person who asserts that he has seen the new moon, whether a man or a woman, free or a slave\PrNote{2}{265}{If the new moon at the end of Ramaḍān and the beginning of Shawwāl is concerned, the testimony of two truthful men is necessary. — Muslims who profess the Ḥanafite, Mālikite and Ḥanbalite doctrine of law think that, when the judge of some city has accepted the testimony of one man on the day of doubt, the fast must be kept «over the whole earth» (\AR{على جميع الدنيا}); which today actually happens only in the Turkish empire, thanks to the telegraph. Those who follow the Shāfiʿite doctrine, on the other hand, think that the fast must then be kept only in places not too far away; the very famous al-Ghazālī, \emph{Iḥyāʾ ʿulūm al-dīn}, Cairo 1302, vol. I, p. 209, sets the greatest distance at two days' journey (\AR{مرحلتان}). [\emph{Translator:} Nallino's Addenda et emendanda (Part I, p. LXXV) add on the announcement of the new moon among the Jews, who did not accept the testimony of women, slaves and the wicked: see Maimonides, \emph{de novilunio}, ch. II, cols. 240–244 of the edition cited in the preface, p. XXXIV, note 3.]}. \Nal{266}But if there is no impediment in the air, no one's testimony is accepted until many people have seen the new moon, from whose testimony the matter is most certainly established\PrNote{1}{266}{How great the expectation of the new moon can be, and how uncertain the matter among the Muslims, appears clearly enough from al-Jabartī, \emph{ʿAjāʾib al-āthār fī l-tarājim wa-l-akhbār}, Cairo 1301–2 H (in the margin of the Annals of Ibn al-Athīr), vol. VIII, p. 171 (the last day of Ramaḍān 1217 H, on which the air in Egypt was cloudy), and vol. XII, p. 216 (the beginning of the month of Shawwāl of the year 1235 H, in which the moon was very hard to see and there were great disputes about its appearance). — The poet Ibn al-Fāriḍ (d. 632 H, 1235) says of a man whom excessive love had wasted away: \AR{كهلال الشكّ لولا انه أنّ عيني عينَهُ لم تتأيّ} «[he was wasted away] like the new moon of doubt; had he not groaned, my eye could not have made out his body» (\emph{Dīwān}, Cairo 1310 H, vol. I, p. 19). [\emph{Translator:} Nallino's Addenda et emendanda (Part I, p. LXXV) add a fine example from Aḥmad ibn Khālid al-Nāṣirī al-Salāwī, \emph{Al-istiqṣāʾ li-akhbār duwal al-Maghrib al-aqṣā}, Cairo 1312 H, vol. IV, p. 245: in the night between the 28th and the 29th of Ramaḍān 1292 (28–29 October 1875) twelve men in Rabat, in the Moroccan empire, said that they had most certainly seen the new moon after sunset; the qāḍī of the city accepted their testimony and wrote at once to the sultan, who was then staying near the city, and at the beginning of the 29th everyone stopped fasting. The court astronomers (\emph{falakiyyūn}), however, maintained that the day could by no means be the feast, and doubt arose; after sunset on the 29th everyone sought the new moon in vain in a very clear sky, so the fast was kept again until the night of the 30th, when the new moon was at last seen, and the witnesses, whose fraud was now plain, were thrown into prison. The Addenda of Part II (p. XVII) give further examples of this confusion from Ibn Jubayr (\emph{The travels of Ibn Jubair}, ed. W. Wright, Leiden 1852, pp. 163, 168–70, 172; in Schiaparelli's Italian translation, Rome 1906, pp. 144, 150–52 and 154), and jesting verses on the day of doubt (\AR{يوم الشك}) by Abū Nuwās, \emph{al-Fukāhah wa-l-īlinās fī mujūn Abī Nuwās}, Cairo 1316 H, p. 114.]}. — They make nothing of astronomical computations of the new moon, except a few theologians and jurists of the Shāfiʿite school, among them Ibn Surayj (d. 306 H, 918).

Thābit ibn Qurra, d. 288 H, 901, composed an epistle «on computing the appearance of the new moon»\PrNote{2}{266}{So the title should be corrected in Suter, \emph{Die Mathematiker}, p. 35, l. 1, and p. 36.}, a copy of which is kept in the British Museum; his method will be set out at the end of note \emph{c}. Al-Bīrūnī, \emph{Chron.} p. 196 of the text = 176–77 of the translation, writes this: «The computation of the appearance of the new moon is a very long and very difficult question, whose exposition requires long computations and many tables. On this, what is read in the astronomical work of Muḥammad ibn Jābir al-Battānī, or in one of the works of Ḥabash the Calculator\PrNote{3}{266}{Ḥabash, Berlin codex, ff. 150v–151v.}, is sufficient».

\ComPar{A41b}{b}{\Go{la-n86}{p. 86, ll. 2–8}.}{}

Those who erred in this way were probably writers on law (for among the Muslims the rites of religion too, such as praying, fasting and pilgrimage, are part of the law), or men who, instructed in some rudiments of astronomy, every day determine in the mosques, with the help of a few instruments, the hours of the canonical prayers for the varying length of the days in that city, and are put in charge of the sundials and other clocks of the mosque. They are called \emph{muwaqqit}, «determiners of the times»; their science (\emph{ʿilm al-mīqāt}, «the science of determining the times») comprises the computation of the seasonal and equinoctial hours, the use of the astrolabe and the construction of quadrants and sundials.

\ComPar{A41c}{c}{\Go{la-n86}{p. 86, l. 17} – p. 87, last line.}{}

Al-Battānī's theory of the \emph{evening appearances of the moon.}

[Besides clear air, the author lays down three conditions on which, above all, it depends whether the crescent of the moon can be seen at the time of setting after the new moon.

I. \emph{The angular distance of the moon from the sun}, which measures the size of the visible crescent. Let T be the observer on the surface of the earth, TS the direction of the sun, L the moon, LS the straight line that joins the moon to the sun. Because of the very great distance of the sun, the straight lines TS, LS can be considered parallel. The illuminated hemisphere of the moon will be CED, which is determined by the plane CD perpendicular to TS and LS; the hemisphere that can be seen by the observer is AFB, determined by the plane AB perpendicular to TL; \Nal{267}the part of the moon visible in the shape of a crescent will be the lune CLA, whose breadth in degrees is the angle CLA = STL, namely the angle that the centers of the sun and the moon make at the eye of the observer T. — Al-Battānī says that, given mean conditions in which these observations are made, the lunar crescent first becomes visible when the angle STL is 12 degrees. He adds that these 12° differ very little from the mean motion by which the moon moves away from the sun in a day, namely 12° 11′; so this roughly confirms the opinion of those who say that the moon can be seen only about 24\textsuperscript{\itshape h} after the true conjunction. As the basis of the computation he chooses 12° 11′.

\LFig{\begin{tikzpicture}[x=0.9964pt,y=-0.9964pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (86.00,163.00);
\begin{scope}\clip (55.85,82.92) circle[radius=19.25];
\clip (15.35,82.44) -- (96.35,83.01) -- (96.05,125.51) -- (15.05,124.94) -- cycle;
\draw[line width=0.84pt] (35.60,63.74) -- (76.10,63.74);
\draw[line width=0.84pt] (35.60,65.30) -- (76.10,65.30);
\draw[line width=0.84pt] (35.60,66.86) -- (76.10,66.86);
\draw[line width=0.84pt] (35.60,68.42) -- (76.10,68.42);
\draw[line width=0.84pt] (35.60,69.98) -- (76.10,69.98);
\draw[line width=0.84pt] (35.60,71.54) -- (76.10,71.54);
\draw[line width=0.84pt] (35.60,73.10) -- (76.10,73.10);
\draw[line width=0.84pt] (35.60,74.66) -- (76.10,74.66);
\draw[line width=0.84pt] (35.60,76.22) -- (76.10,76.22);
\draw[line width=0.84pt] (35.60,77.78) -- (76.10,77.78);
\draw[line width=0.84pt] (35.60,79.34) -- (76.10,79.34);
\draw[line width=0.84pt] (35.60,80.90) -- (76.10,80.90);
\draw[line width=0.84pt] (35.60,82.46) -- (76.10,82.46);
\draw[line width=0.84pt] (35.60,84.02) -- (76.10,84.02);
\draw[line width=0.84pt] (35.60,85.58) -- (76.10,85.58);
\draw[line width=0.84pt] (35.60,87.14) -- (76.10,87.14);
\draw[line width=0.84pt] (35.60,88.70) -- (76.10,88.70);
\draw[line width=0.84pt] (35.60,90.26) -- (76.10,90.26);
\draw[line width=0.84pt] (35.60,91.82) -- (76.10,91.82);
\draw[line width=0.84pt] (35.60,93.38) -- (76.10,93.38);
\draw[line width=0.84pt] (35.60,94.94) -- (76.10,94.94);
\draw[line width=0.84pt] (35.60,96.50) -- (76.10,96.50);
\draw[line width=0.84pt] (35.60,98.06) -- (76.10,98.06);
\draw[line width=0.84pt] (35.60,99.62) -- (76.10,99.62);
\draw[line width=0.84pt] (35.60,101.18) -- (76.10,101.18);
\end{scope}
\draw[line width=1.20pt,white] (57.22,83.55) -- (70.84,92.50);  % the radius LB, blank in the hatching
\draw[line width=1.03pt] (55.85,82.92) circle[radius=19.25];  % the Moon
\draw[line width=0.97pt] (10.41,151.57) -- (11.11,5.51);  % the line TS
\draw[line width=0.97pt] (55.96,82.73) -- (56.08,6.95);  % the line LE produced to S
\draw[line width=1.06pt] (10.41,151.57) -- (55.66,82.72);  % the line TL through F
\draw[line width=1.03pt] (36.60,82.59) -- (75.10,82.86);  % the diameter CD
\draw[line width=1.00pt] (55.96,82.73)--(48.78,78.01) (48.57,77.87)--(39.88,72.15);
\node at (2.02,6.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.21pt}{7.07pt}{S}};
\node at (48.21,6.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.36pt}{7.07pt}{S}};
\node at (60.08,58.18) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.50pt}{6.93pt}{E}};
\node at (34.72,66.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.99pt}{6.44pt}{A}};
\node at (60.54,77.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.06pt}{7.16pt}{L}};
\node at (29.66,83.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.92pt}{6.95pt}{C}};
\node at (80.80,80.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.73pt}{7.65pt}{D}};
\node at (76.60,96.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{7.03pt}{B}};
\node at (44.64,106.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.54pt}{6.69pt}{F}};
\node at (10.09,158.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.29pt}{7.04pt}{T}};
\end{tikzpicture}}

II. \emph{The light of the lower sky at the place where the moon is at the time of setting}, which is determined by the depth of the sun below the horizon at that moment. With the moon and the sun placed on the equator (which mostly does not happen, but is the mean condition of things), it appears from the observation just set out that this depth suffices whenever, from the setting of the sun to the setting of the moon, as many minutes have elapsed as answer to an intervening arc of 12°, that is, 4/5 of an hour. In these 4/5 of an hour the moon moves 2/5 of a degree, or 24′, away from the sun; so if, when the moon sets, the elongation of the two luminaries is 12° 11′, when the sun sets it will be 24′ less, namely 11° 47′. Al-Battānī writes 11° 45′ in round numbers.

But when the line joining the two luminaries is not parallel to the equator, the arc of 12° 11′ cannot be the limit of the appearance. In the very clime of the city of al-Raqqa that line can be nearly parallel to the horizon, because of the obliquity of the ecliptic and the latitude of the moon; sometimes, too, it becomes perpendicular to the horizon. Then that magnitude is not the measure of the depth of the sun below the horizon and of the light of the sky. — So al-Battānī lays down as a general rule that 4/5 of an hour is the arc of the sun's parallel that has passed the horizon between the setting of the sun and the setting of the moon; then he supposes, as a general rule, that under mean conditions 12° of the equator, or 4/5 of an hour, have passed between the two settings, which, as I said, answers to the difference of 11° 45′ at the time of the setting of the sun. Then the depth of the sun below the horizon will be nearly constant; in the clime of al-Raqqa it can vary between about 10° and 8°, according to the season of the year.

III. \emph{The distance of the moon from the earth.} Al-Battānī supposes that the appearance of the moon also depends on the apparent breadth of the luminous crescent, which, other conditions being equal, is proportional to the horizontal parallax of the moon and follows the same laws of variation. In computing these variations he considers the changes of the distance of the moon according to its position on the epicycle; and he supposes that the mean state of things obtains when the moon is at its mean distance, that is, is as far from the earth as the center of the epicycle, and the sixtieths of the correction of the anomaly for the parallax are 30′ in the third column\PrNote{1}{267}{So al-Battānī, p. 87, for he computes two series of numbers for the two columns. Otherwise it is the second; it is headed «The shares of the distances of the moon».} of the table in vol. II, p. 89. He supposes too that the constant quantities 12° and 4/5 of an hour (of which I spoke above) answer to the mean lunar distance.

With these suppositions al-Battānī reasons in this way. The condition under which the moon is visible arises from three variable factors, of which one, by growing, can make up for the diminution of another. To give an example, if the elongation of the moon from the sun is greater, the crescent will be proportionally broader; so a smaller depth of the sun below the horizon will be needed to make the moon visible, and the fundamental \emph{arc of seeing} (11° 45′) can be diminished in that proportion. If the moon is nearer the earth than at the mean distance, the apparent size will grow proportionally, and a smaller depth of the sun will be needed for the appearance of the moon. \Nal{268}If, lastly, the elongation and the nearness are both greater, the corrections to be applied to the mean \emph{arc of seeing} are to be put together. — From this al-Battānī derives his rules, which can be set out thus:

I. On the given day, at the time of the setting of the sun, let the places of the sun and the moon be derived from the tables (the parallax must be included in this), and let it be found by what interval of time the setting of the place of the moon so computed follows the setting of the sun. Let A be this interval, expressed in degrees. — Plainly, if the moon then had the regular crescent that answers to 12° 11′ of elongation, and the mean distance from the earth, the problem would be solved by comparing A with the fundamental arc of seeing, 11° 45′. The moon will be visible that evening if A is greater than 11° 45′.

II. If at that time the elongation of the moon from the sun differs from 12° 11′, let the elongation (the parallax included) be computed as it appears to an observer on the surface of the earth\PrNote{1}{268}{This is done closely enough by treating this elongation as the hypotenuse of a right triangle whose legs are the latitude of the moon and its difference in longitude from the sun. Those who want a more exact computation al-Battānī bids (p. 87, ll. 11–13) use other precepts.}; let its ratio to the fundamental elongation of 12° 11′ be computed. If the ratio exceeds 1, let the fundamental arc of seeing, 11° 45′, be diminished in proportion; if, on the contrary, the ratio is less than 1, let the arc be increased in the inverse proportion. There will come out the \emph{arc of seeing} reduced to the fundamental elongation of 12° 11′. For if the true elongation is greater than the fundamental one, the crescent of the moon must be proportionally broader, and the moon therefore visible under a smaller arc of seeing. This arc B, so reduced, is the one that would have to be compared with the number A if the moon occupied the mean distance from the earth.

III. But if the moon does not keep the mean distance, one must enter with the corrected lunar anomaly into the third\PrNote{2}{268}{Or «second»; see p. 267, note 1.} column of the table in vol. II, p. 89, which serves for the analogous reduction of the parallax; the horizontal parallax and the apparent breadth of the lunar crescent decrease in the same proportion as the distance. The mean crescent answers to the number 30 of column III, the least to the number 0, the greatest to the number 60. A variation of 30 parts makes 1/12 of the apparent length\footnote{So the print (\emph{longitudinis}); the breadth of the crescent is meant, as in the sentence before.} of the crescent itself; so, if \emph{n} is the number of the third column that answers to the given anomaly, when $n < 30$ the crescent will be diminished in the ratio of 1 to $1 - \frac{1}{12}\cdot\frac{30 - n}{30}$, and when $n > 30$ it will be increased in the ratio of 1 to $1 + \frac{1}{12}\cdot\frac{n - 30}{30}$. If the crescent is to be increased (that is, if \emph{n} is greater than 30), let the arc of seeing B computed before be diminished in the same ratio; if the crescent is to be diminished ($n < 30$), let the arc B be increased in the inverse ratio. There will come out the quantity C, which will be the \emph{arc} corrected for both variations, namely of the elongation and of the distance from the earth. With C, lastly, the number A must be compared; if this is greater, the moon will be visible in a clear and pure sky; if A is smaller, one must wait for the next day.

This whole theory is constructed most ingeniously and elegantly. The ratios on which it rests are indeed perhaps not as simple as the author supposes; for example, it is not certain that when the breadth of the crescent is doubled the arc of seeing becomes half without the visibility of the moon being changed. Yet even today it is very difficult to do better; and many observations would be needed to determine well the true ratios that must be used. — Schiaparelli.]

Al-Farghānī, ch. XXV, ed. Golius pp. 93–96, says that the new moon is seen after the conjunction when it is already about 12° of the equator from the sun, that is, when nearly a day-and-night has passed since the conjunction\PrNote{3}{268}{The Indians already knew this before the age of the Arabs; see the \emph{Sūrya-Siddhānta}, X, 1 (transl. Burgess–Whitney p. 236), and the \emph{Pañcasiddhāntikā} V, 1–3, p. 38 of the translation (I gave the title on p. 206, note 2). In this book the «corrected» distance of the sun and the moon (that is, the distance on the equator) is said to have to comprise 2 \emph{nāḍikā}; so 48\textsuperscript{\itshape m} = 12°.}. Likewise al-Jaghmīnī, pp. 256–57. — Ḥabash, ff. 150v–151v, begins the computations \emph{ab ovo}, namely from the correction of the mean motions of the sun and the moon, and gives «a table of the lunar parallax for the seeing of the new moon»; \Nal{269}but his method differs from al-Battānī's and seems much more imperfect. He lays down that the new moon can be seen when the arc of depression of the sun below the horizon is 10° or more; that it never appears when this arc is 9° or a little less. Then, that the amount of the light of the moon is found in this way: \LDisp{}{$\displaystyle \sin\,\text{light}\ \MoonSym = R\,\frac{\sin\,\text{diff. long. }(\MoonSym - \SunSym)}{\sqrt{\sin^{2}\,\text{lat. }\MoonSym + \sin^{2}\,\text{diff. long. }(\MoonSym - \SunSym)}}\,.$}

It is worth reporting here much of what al-Khāzinī relates in \emph{al-Zīj al-Sanjarī}, Vatican codex, ff. 87r–90v (treatise IX, part I): «\emph{Chapter II}: on those who [in computing the new moon] rely on simple arcs, not compounded with one another. — The arcs, not compounded with others, that are used in computing the seeing of the new moon are four: \emph{the arc of light, the arc of stay, the arc of depression, the arc of altitude}\PrNote{1}{269}{\AR{الباب الثاني في ذكر من اعتمد على القسي المفردة البسيطة. القسي المفردة المستعملة في عمل معرفة رؤية الهلال اربع احداها قوس النور والثانية قوس المكث والثالثة قوس الانحطاط والرابعة قوس الارتفاع}. — From ff. 87v–88r it is plain that the arc of stay is the stay of the moon after the setting of the sun, the arc of depression the depression of the sun below the horizon at the time of the setting of the moon, and the arc of altitude the altitude of the moon at the time when the sun sets.}. — Many of the People of the Book\PrNote{2}{269}{\AR{قالت طائفة من اهل الكتاب}. The Muslims call \emph{People of the Book} the Christians, the Jews and the Sabians (not the Sabaeans), who received a written revelation from God. — Here the Jews, whose calendar is lunisolar, are probably meant.} say: [When it is] between 10 and 12, and more, the moon will be within the limits of seeing and can be seen. — The Indians, the Chinese and Muḥammad ibn Mūsā al-Khwārizmī say: If the arc of stay is 12 or more, the new moon will be seen; otherwise not. — Aḥmad ibn ʿAbd Allāh Ḥabash the Calculator says: When the depression of the sun at the time of the setting of the moon is 10° or more, it will be seen; otherwise not. And on the authority of the same author al-Saʿīdī\PrNote{3}{269}{The codex has \AR{السعدى}. Perhaps, as Suter suggested to me by letter, he is Muḥammad ibn Aḥmad al-Ḥāzimī al-Saʿīdī, whose date is so far unknown, who made an epitome of the Almagest; see Suter, \emph{Die Mathem. u. Astronomen der Araber}, p. 202, no. 520.} relates that if the arc is 8 2/3° or more it will be seen; if less, not. — Kūshyār\PrNote{4}{269}{He flourished at the beginning of the eleventh century; Suter, pp. 83–84, no. 192.} says: What I hold likely (\AR{المعتبر عندي}) is that the arc of light comprises 10°, the arc of stay 8°, the arc of apparent altitude 6°, the arc of depression from 8° down to 7 1/2°. If these arcs are so, or greater, the new moon will be visible; if smaller, not. He also says: If the sum of the arcs of light and of depression is 18° or more, the new moon will be seen».

— In chapter III al-Khāzinī teaches how those arcs are found (ff. 87v–88r); then he has this (ff. 88r–89r): «\emph{Chapter IV}: on the principles on which al-Battānī relies (\AR{في ذكر ما اعتمد عليه البتاني}). — Among the computations compounded [of several arcs] (\AR{ومن المركبات}) is the one that al-Battānī gives, who relies on the arc of stay and corrects it (\AR{وعدله}) in two ways by means of the arc of light. — \emph{The first method.} He says: On the night of the thirtieth day\PrNote{5}{269}{By the civil usage of the Muslims the day begins at sunset; so the night precedes the day.} of the Arabic month let us determine the true places of the sun and the moon (\AR{قوّمنا النيرين}) at the time of the setting of the sun; let us correct the place of the moon in longitude and latitude (\AR{عدلنا}), and find the arc of light and the arc of stay then obtaining. Let us look at the arc of light; if it is 12 1/6°, the mean arc of seeing, which comprises 11° 45′, will already be corrected. If the arc of light is greater or less than 12° 10′, we shall have to correct the mean arc of seeing, or 11° 45′, to it. This correction is: let us take the difference between the arc of light found and 12° 10′, and, entering with this difference into the first table of the correction of seeing made by al-Battānī, let us take the degrees and minutes that answer to it, which we shall keep, since they will not yet be corrected. Then, entering the same table with the [corrected] anomaly of the moon too, let us take the minutes of proportion (\AR{دقائق النسب}), which will be increasing or decreasing according as the difference taken before was increasing above 12° 10′ or decreasing from it. \Nal{270}Let us multiply the minutes of proportion found into the [degrees and minutes] kept, and divide the product by 60; there will come out the \emph{equation}, which we add to the mean arc of seeing (namely 11° 45′) if the difference was decreasing, or subtract from the arc of 11° 45′ if the difference was increasing. There will result the \emph{corrected arc of seeing} (\AR{قوس الرؤية المصححة}). If the arc of stay is equal to this corrected arc of seeing or greater, the new moon will appear; if smaller, not. — \emph{His} [al-Battānī's] \emph{other method.} He says: On the night of the thirtieth day of the Arabic month let us determine the true places of the sun and the moon, and both the arcs of light and of stay then obtaining. If the arc of light is 13° 40′, the mean arc of seeing, which comprises 10° 50′, will already be corrected. But if the arc of light is greater or less than 13° 40′, we shall have to correct the arc of seeing to it. The correction is this: let us take the difference between the arc of light found and 13° 40′; entering with it into al-Battānī's second table of the correction of seeing, let us take the degrees and minutes that answer to it and keep them. Then, entering the same second table with the corrected anomaly [of the moon], let us take the minutes of proportion that answer to it; they will be increasing or decreasing according as the difference belonged to the arc of light found or to the arc of 13° 40′. Let us multiply them into the [degrees and minutes] kept, and divide the product by 60; there will come forth the \emph{absolute equation} (\AR{تعديل مطلق}), which must be turned into degrees of ascensions. That is, let us add it to the degree with which the moon sets, if the difference belonged to the arc of 13° 40′; let us take the oblique ascension of the nadir of the degree so resulting, and the ascension of the nadir of the degree with which the moon sets; let us subtract the smaller from the greater; there will result the \emph{corrected equation} (\AR{التعديل المعدل}). Let us add it to 10° 50′ if the difference belonged to the arc of 13° 40′, or subtract it from 10° 50′ if it concerned the arc of light; there will result the \emph{corrected arc of seeing}. Then if the arc of stay is equal to the corrected arc of seeing or greater, the new moon will be seen; if smaller, it will not appear».

Then he sets out the method of Thābit ibn Qurra (f. 89r–v): «\emph{Chapter V}: on what Thābit ibn Qurra al-Ḥarrānī\PrNote{1}{270}{See p. 266, at the end of note \emph{a}.} gives, who corrects the arc of depression by the arc of light. He says: Let us determine the true places of the sun and the moon (\AR{قومنا النيرين}) at the time of the setting of the moon, on the night of the thirtieth\PrNote{2}{270}{See p. 269, note 5.} day of the Arabic month; let us likewise find the arcs of light, of stay and of depression, and also the distance of the moon from the place where the perpendicular (or cathetus) of the light falls (\AR{مسقط عمود النور})\PrNote{3}{270}{As appears from f. 87r, the formula computed is: $\cos\,\text{dist.}\ \MoonSym\ \text{from the perp. of light} = \frac{R\,\cos\,\text{arc of light}}{\cos\,\text{depress. of the sun}}$. [\emph{Translator:} The print has R in the denominator, with the cosine of the depression of the sun. The rule of the right spherical triangle, cos (arc of light) = cos (depression) cos (distance) for the radius 1, gives R cos arc of light / cos depression when the functions are taken to the radius R, as in the other formulas.]}. — \emph{Section}: on the total limits (\AR{في الحدود الكلية}), [to be taken] from the table. When we seek them, let us enter with the anomaly of the moon into the table of the limits of seeing made by Thābit, and take what answers to it of the total, absolute arcs (\AR{المطلقة}), [namely] the arc of light, the equation, and the extreme of the distance; let us keep all these separately. — \emph{Section}: on the examination to be made (\AR{في الاعتبار}). Let us look at the arc of light found by computation; if it is less than the arc of light taken from the table, let us not hope for the seeing of the moon, because of the smallness of the light in the body of the moon; if it is equal to the extreme of the distance or greater, the moon will be seen by day, before the setting of the sun, and no computations will be needed; lastly, if it is greater than the arc of light taken from the table but less than the extreme of the distance, a correction will be needed. — \emph{Section}: on correcting the arc of light. If we wish to correct it, we shall multiply the complement of the arc of the distance of the moon from the place where the perpendicular of the light falls into the arc of light taken from the table; we shall divide the product by 360; there will result the \emph{corrected depression}, which we shall keep separately. Let us take the difference between the arc of light found [by observation] and the arc of light coming from the table and multiply it into the corrected depression; let us divide the product by the arc of the equation of the table; there will come out the \emph{second equation}. \Nal{271}If the difference belonged to the arc of light found [by observation], we shall subtract the second equation from the corrected depression; if the difference belonged to the arc of light taken from the table, we shall add the second equation to the corrected depression. There will result the \emph{depression to be used} (\AR{الانحطاط المحصى}). — \emph{Section}: on the examination to be made again. If the depression of the sun that we have found by computation at the time of the setting of the moon is equal to the depression to be used, or greater, the new moon is seen; if smaller, it is not seen».

Lastly (ch. VI, ff. 89v–90v) al-Khāzinī teaches his own method, which, since it is later than al-Battānī, it is not worth while to report here.

\ComPar{A41d}{d}{\Go{la-n88}{p. 88, ll. 1–34}.}{}

[«\emph{To return now to the opinion} …». — Al-Battānī now sets out another way of carrying out the same computation; it rests on the same principles, but takes other numbers as its basis. He supposes that the moon at its greatest distance from the earth, that is, with the least apparent diameter, becomes visible when the \emph{arc of seeing} is 10° 50′ and the angular distance from the sun 13° 40′. He explains the choice of these numbers in a rather strange way, saying that the first is the \emph{least} relative motion of the sun and the moon on the ecliptic that can occur (namely when the sun has its greatest hourly motion and the moon its least), the second the \emph{greatest} relative motion, when the sun moves as slowly and the moon as fast as possible. But however that may be, the condition of things represented by these numbers does not differ much from the condition chosen in the preceding solution. According to what he had supposed before, one finds $11^\circ\,45' \cdot \frac{13}{12}\cdot\frac{12^\circ\,11'}{13^\circ\,40'} = 11^\circ\,21'$ = the \emph{arc of seeing} that answers to the greatest lunar distance and the elongation of 13° 40′. Here al-Battānī puts only 10° 50′ for 11° 21′; the difference is of small moment, yet by the new computation the new moon can sometimes be judged visible in conditions in which by the former computation it could not appear. — The rule of the computation is the same as in the preceding case, except only that, in working out the ratio of the distance of the moon from the earth, the greatest distance instead of the mean is taken as the basis of that ratio, and one must proceed accordingly. — Schiaparelli.]

\ComPar{A41e}{e}{\Go{la-n89}{p. 89, ll. 31–32}.}{}

[«\emph{The space between the two arcs is the image of the new moon}». — The author's construction gives the inclination of the line of the horns with respect to the ecliptic quite exactly, at least as long as the difference of longitude between the sun and the moon does not become much greater than the difference usually found on the day of the first appearance. It must also be noted that GT is the \emph{true breadth of the visible lune} of the moon, not the breadth of the \emph{crescent}, which is much thinner than the lune, for there the lunar surface is seen under great obliquity. So the words «is the image of the new moon» must be understood. Better below, p. 90, ll. 18–19: «The line TG will be … the amount of the digits of the light of the moon». — Schiaparelli.]

\ComPar{A41f}{f}{\Go{la-n91}{p. 91, l. 11} ff.}{}

I. \emph{To find the place of the horizon from which the new moon will appear.}

[In the figure of this page there are some things that do not agree at all with the text; and in the text itself some things, printed in italics, are not right. Since EG is the vertical circle passing through the moon F and indicating its direction G on the horizon, the point H of the ecliptic culminating with the moon must lie not on the line from G to E but on the great circle that goes from the moon F to the celestial pole. \Nal{272}Yet the text of the codex and of Plato speaks of the line KEHFG! The figure is badly drawn, and the text has been fitted to its errors, as we have seen elsewhere too. I think that al-Battānī's true figure was the one I draw here; then what is printed in italics on p. 91 must be deleted. The point H itself is wholly useless. Why the moon must be \emph{southern}, and Libra be only at D, I do not know; still less do I understand why H must be the beginning of Scorpio. — Schiaparelli.]

\LFig{\begin{tikzpicture}[x=0.9871pt,y=-0.9871pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (210.00,187.50);
\draw[line width=1.32pt] (138.43,78.72) circle[radius=58.89];  % the horizon ABCD
\draw[line width=1.32pt] (39.03,159.70) circle[radius=25.85];  % the astrolabe
\draw[line width=1.13pt] (138.33,19.83) -- (138.32,137.60);  % the meridian AC
\draw[line width=1.31pt] (79.55,78.47) -- (197.32,78.56);  % the line BD
\draw[line width=1.17pt] (184.14,41.60) -- (19.01,176.06);  % the line GEKM
\draw[line width=1.21pt] (22.69,139.66) -- (55.53,179.59);  % the diameter TS
\draw[line width=1.30pt] (79.54,78.79) arc[start angle=-140.68,end angle=-38.44,radius=75.64];
\draw[line width=1.22pt] (175.25,48.85) arc[start angle=1.11,end angle=59.38,radius=75.27];
\node at (136.64,12.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.36pt}{9.09pt}{A}};
\node at (188.51,39.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{9.57pt}{G}};
\node at (171.12,44.86) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.14pt}{7.45pt}{F}};
\node at (133.08,45.22) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.51pt}{7.45pt}{L}};
\node at (176.17,66.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.02pt}{6.39pt}{H}};
\node at (132.76,71.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{8.05pt}{E}};
\node at (73.26,78.88) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.72pt}{8.27pt}{B}};
\node at (204.78,79.90) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.54pt}{7.46pt}{D}};
\node at (132.41,111.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.61pt}{8.04pt}{P}};
\node at (18.70,133.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.39pt}{8.87pt}{T}};
\node at (60.23,136.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.68pt}{6.97pt}{K}};
\node at (139.28,144.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.37pt}{7.47pt}{C}};
\node at (9.06,176.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{10.04pt}{8.37pt}{M}};
\node at (60.35,181.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.68pt}{10.03pt}{S}};
\end{tikzpicture}}

II. Al-Battānī, p. 91, ll. 1, 5, 9, 11, 34, mentions the use of \emph{tubes} in observations, by which, as is well known, a great part of the rays of diffused celestial light, which disturb vision, are kept out. This is the oldest mention of all of tubes among the Arabs; for those who have written the history of optics know only the tube fitted to a large sextant with which Naṣīr al-Dīn al-Ṭūsī observed the sun in the observatory of Marāgha (founded in 657 H, 1259); instead of the alidade (diopter), the tube led the rays of the sun to the divisions of the sextant.

Among the \emph{Greek astronomers} there is no mention of tubes, except for the little book of Pseudo-Plutarch \emph{On the face in the orb of the moon}, which concerns observing the moon. Aristotle, \emph{On the generation of animals}, V, 1, compares vision to a motion: «so things far away would be seen best if a kind of tube (\Gr{αὐλός}) extended from the eye straight to the thing to be seen; for then the motion that proceeds from the visible thing would nowhere be dispersed. But since this is not so, it must be that the farther it reaches, the farther things are seen»\footnote{Nallino's Addenda et emendanda (Part I, p. LXXV) add that in the same book V, 1, a little before the passage quoted, Aristotle says: «He who shades himself with his hand, or looks through a tube, distinguishes the differences of colors neither more nor less, but sees farther. So too those who sometimes look at the stars from pits and wells».}. Polybius, X, 43 ff., mentions a dioptra fitted with two tubes, with which Cleoxenus and Democletus observed signals made by distant soldiers. In the \emph{Talmud} it is related that Rabbi Gamaliel had a tube for measuring the distances of places and the depths of valleys. In Europe, lastly, Walafrid learned the use of the tube in 825 at Reichenau\footnote{Nallino's Addenda et emendanda (Part II, p. XVIII) report, after Suter (Bibl. Math., 3rd series, vol. 5, 1904, p. 81), that the diary of Walafrid Strabo, on whose authority modern writers speak of the use of tubes in the European Middle Ages, was forged by P. Marty; the notice nevertheless has some historical ground, for codex 18 of the Stiftsbibliothek of St. Gall (tenth century), p. 43, has a picture of a monk standing on a stool and looking at the sky through a long tube (reproduced as a woodcut in the Mitteilungen der antiquarischen Gesellschaft zu Zürich 19, 1877).}. — See R. Wolf, \emph{Handbuch der Astronomie, ihrer Geschichte und Litteratur}, Zürich 1890–93, vol. I, pp. 318–19, § 133; and S. Günther, \emph{Das gläserlose Sehrohr im Altertum und Mittelalter}, in Bibliotheca Mathematica, ed. G. Eneström, Neue Folge, vol. VIII, Stockholm 1894, pp. 15–23.

Schiaparelli points out to me a passage of the very ancient Chinese book called \emph{Shù-King}\PrNote{1}{272}{Part II, book 1, no. 3 in Legge's English translation (\emph{The sacred books of the East}, vol. III, Oxford 1879, pp. 38–39); or part I, ch. 2, no. 5 in Gaubil's French translation revised by G. Pauthier (\emph{Les livres sacrés de l’Orient}, Paris 1840, p. 49). In Chinese and Latin in Zottoli, \emph{Cursus litteraturae Sinicae}, vol. III, p. 333.}, in which this is related of King Shun (2255–2205 BC): «He observed the jewelled (or jewel-like?) sphere and the jewel-adorned tube, and learned the seven directors [the planets]». But from the information that the distinguished sinologist L. Nocentini most kindly gave me, it is plain that this version is not certain in every part and rests on commentaries of the second century BC. Moreover, from the description of the very famous interpreter Ts‘ai C‘in (1167–1230), who used those older commentaries and says that the tube was placed crosswise, it is by no means clear whether the tube served to observe the stars or rather the armillary sphere itself\footnote{Nallino's Addenda et emendanda (Part I, p. LXXV; Part II, pp. XVII–XVIII) add that the Chinese instrument may perhaps be compared with Gerbert's armillary sphere and celestial globe, whose poles were pierced by a tube directed at the constellation of the Little Bear (Günther, loc. cit., pp. 16–17); and that the word \emph{mirʾāh} in two places of the poet Abū l-ʿAlāʾ al-Maʿarrī (d. 449 H, 1057), cited by von Kremer, \emph{Culturgeschichte des Orients unter den Chalifen}, Vienna 1875–77, vol. II, p. 448, who counts it among the polished metal mirrors of the Arab astronomers, does not mean a tube, as the addenda of Part I asked, but beyond doubt the astrolabe: the astronomer's \emph{mirʾāh}, small as it is, shows him all the tilled land and all the desert, and holds the sun, the moon and the stars.}.

\setcounter{footnote}{0}\ComHead{On chapter 42}{A42}{\Nal{273}}{On chapter 42}

\ComPar{A42a}{a}{\Go{la-n94}{p. 94, ll. 5–11}.}{}

[The precepts concern the second equation of the computation of the evection. If for a double elongation of 180° the apparent radius of the epicycle (and so also the speed with which the equation of the anomaly grows) increases from 5° 1′ to 7° 40′, by how much will it grow for a double elongation of 2\Gr{ε}°? Plainly by about $\frac{2^\circ\,39'}{5^\circ\,1'}\cdot\frac{2\varepsilon^\circ}{180^\circ}$. In the same proportion the speed of the equation of the anomaly will grow, in the upper segment of the epicycle against the order of the signs, in the lower segment in the order of the signs (from west to east). Since this mean hourly speed is 33′ of the circumference of the epicycle, at the eye of the observer, who stands twelve times as far away as the center of the epicycle, it will subtend an arc twelve times smaller, or $\frac{33'}{12} = 165''$; of this quantity the part given by the ratio set out before must be taken. So the apparent hourly motion of the anomaly on the epicycle will grow (and the hourly motion of the moon on the ecliptic will decrease when the moon is at apogee, increase when it is at perigee) by the hourly quantity \LDisp{}{$\displaystyle 165''\,\frac{2^\circ\,39'}{5^\circ\,1'}\cdot\frac{2\varepsilon^\circ}{180^\circ} = \frac{33''}{18}\cdot\frac{159}{301}\cdot\frac{\varepsilon^\circ}{1^\circ} = \frac{5247''}{5418}\cdot\frac{\varepsilon^\circ}{1^\circ}\,.$}\noindent{}The coefficient differs so little from unity that it can be taken as about 1; we shall then say that, \emph{because the epicycle comes nearer to the observer when the moon is outside the mean conjunction, its apparent hourly motion in the apogee part of the epicycle is retarded each hour by as many seconds as there are degrees in the elongation} \Gr{ε}°, \emph{and this hourly motion is accelerated by as many in the perigee part of the epicycle.} Here al-Battānī supposes the moon to be near the perigee or the apogee of the epicycle; at the greatest equations of the anomaly the effect is nothing. But plainly the author thought a rough approximation enough.

From what we have said, the use of the small table on the right-hand side of vol. II, p. 88 is plain, and why in appendix H (p. 150) the sign of the correction is said to be negative from 265° to 95° (in the upper segment of the epicycle) and positive from 95° to 265° (in the lower segment). The small table does not go beyond 7°, because the mean elongation at the time of the true conjunction can exceed 7° a little, and never reaches 8°. — Schiaparelli.]

\ComPar{A42b}{b}{\Go{la-n95}{p. 95, l. 33} – p. 96, l. 2.}{}

[The reason why 1/6 + 1/8 of the difference of longitude is added to the \emph{lunar anomaly}. By the precept of p. 93, ll. 38–40, and by its rough proof, which he now gives, al-Battānī wants in some way not to neglect the computation of the evection when the time of the true conjunction is some hours away from that of the mean. Let us take the first of the cases given by al-Battānī, namely that at the time of the mean conjunction the true place of the sun on the ecliptic precedes the true place of the moon; let \Gr{ε} be the difference of longitude in degrees. The moon will approach the sun by one degree almost exactly every two hours; so the true conjunction will occur about 2\Gr{ε} hours after the mean, the mean elongation (which was nothing at the time of the mean conjunction) will be \Gr{ε} at the true conjunction, while the \emph{mean} longitude of the moon will \emph{exceed} the mean longitude of the sun by \Gr{ε} degrees, and the mean lunar elongation will be 2\Gr{ε} degrees towards the east\footnote{That is, the double elongation, AEQ in the figure below.}, that is, in the positive direction.

\Nal{274}\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (172.00,206.00);
\draw[line width=0.81pt] (86.30,109.75) circle[radius=82.20];  % the eccentric AK about O
\draw[line width=0.94pt] (36.93,43.21) circle[radius=30.64];  % the epicycle about Q
\draw[line width=0.80pt] (85.50,27.56) -- (87.24,191.94);  % the diameter AK
\draw[line width=0.89pt] (21.67,16.64) -- (86.60,130.98);  % the line RQE
\draw[line width=0.86pt] (24.18,15.35) -- (86.83,152.88);  % the line PQN
\fill (86.30,109.75) circle[radius=1.15];  % O
\fill (86.60,130.98) circle[radius=0.85];  % E
\fill (86.83,152.88) circle[radius=0.85];  % N
\fill[even odd rule] (49.89,12.72) -- (49.95,13.02) -- (50.14,13.12) -- (50.22,13.26) -- (50.88,13.60) -- (51.04,13.78) -- (51.34,13.87) -- (51.45,14.01) -- (51.82,14.10) -- (51.94,14.26) -- (52.26,14.38) -- (52.86,14.94) -- (53.26,15.10) -- (53.38,15.24) -- (53.70,15.30) -- (53.82,15.43) -- (54.22,15.51) -- (54.48,15.70) -- (54.78,16.02) -- (54.84,16.36) -- (54.34,16.48) -- (54.04,17.08) -- (54.82,17.59) -- (54.84,17.50) -- (55.44,17.46) -- (55.56,17.62) -- (56.02,17.79) -- (56.86,17.88) -- (57.36,18.12) -- (57.52,18.30) -- (57.84,18.43) -- (58.26,18.43) -- (58.50,18.18) -- (58.60,17.86) -- (58.54,17.44) -- (58.36,17.20) -- (58.18,17.10) -- (58.02,16.80) -- (57.24,16.12) -- (56.94,15.70) -- (56.86,15.37) -- (56.70,15.18) -- (56.62,14.59) -- (56.44,14.32) -- (56.14,14.14) -- (55.80,14.26) -- (55.72,14.38) -- (55.68,15.16) -- (55.62,15.22) -- (55.30,15.22) -- (55.24,15.10) -- (54.84,14.94) -- (54.76,14.82) -- (53.86,14.50) -- (53.76,14.34) -- (53.55,14.28) -- (52.75,13.66) -- (52.42,13.56) -- (52.32,13.42) -- (51.82,13.18) -- (51.48,13.12) -- (51.10,12.70) -- (50.32,12.60) -- cycle;  % the arrow at the top, part 1
\fill[even odd rule] (44.28,8.86) -- (44.10,9.12) -- (44.22,9.64) -- (44.44,9.72) -- (44.64,9.94) -- (44.74,10.18) -- (45.18,10.60) -- (45.04,10.66) -- (44.61,11.14) -- (44.04,11.14) -- (43.75,11.22) -- (43.54,11.46) -- (43.56,12.06) -- (44.16,12.18) -- (44.82,12.10) -- (45.00,11.94) -- (45.58,11.92) -- (45.70,12.00) -- (45.42,12.10) -- (45.25,12.45) -- (45.39,12.82) -- (45.58,12.90) -- (46.78,12.88) -- (46.86,13.15) -- (46.84,13.60) -- (47.16,13.72) -- (47.61,13.56) -- (48.45,13.60) -- (48.76,13.54) -- (48.94,13.32) -- (49.00,13.12) -- (49.24,12.88) -- (49.42,12.82) -- (49.56,12.64) -- (49.75,12.60) -- (49.72,12.18) -- (49.81,11.98) -- (50.14,11.82) -- (50.16,11.26) -- (49.78,11.14) -- (49.54,11.26) -- (49.50,11.56) -- (49.42,11.68) -- (49.24,11.73) -- (48.84,11.68) -- (48.60,11.32) -- (48.48,10.50) -- (48.31,10.36) -- (47.98,9.78) -- (47.61,9.72) -- (47.38,9.84) -- (47.34,10.36) -- (47.53,10.48) -- (47.82,11.01) -- (47.82,12.06) -- (47.98,12.12) -- (48.12,12.34) -- (48.22,12.34) -- (48.52,12.76) -- (48.06,12.90) -- (47.56,12.84) -- (47.34,12.64) -- (47.10,12.16) -- (46.89,12.04) -- (47.10,11.88) -- (47.26,11.52) -- (46.84,11.08) -- (46.84,10.26) -- (46.62,9.96) -- (46.54,9.54) -- (46.42,9.48) -- (46.09,8.86) -- (45.52,8.82) -- (45.31,9.06) -- (45.04,9.00) -- (44.86,8.86) -- cycle (45.36,10.54) -- (45.78,10.12) -- (46.06,10.36) -- (46.14,10.62) -- (46.03,10.74) -- (45.72,10.78) -- (45.39,10.66) -- cycle;  % the arrow at the top, part 2
\fill[even odd rule] (11.22,70.94) -- (10.56,70.94) -- (9.96,71.28) -- (9.72,71.76) -- (9.66,72.24) -- (8.72,72.74) -- (8.46,73.40) -- (8.40,73.92) -- (8.10,74.34) -- (7.80,74.52) -- (7.64,74.40) -- (7.64,74.04) -- (7.80,73.46) -- (8.28,72.66) -- (8.48,72.44) -- (8.60,72.00) -- (9.06,71.48) -- (9.12,70.58) -- (9.02,70.32) -- (8.82,70.10) -- (8.66,70.20) -- (8.36,70.80) -- (8.40,71.34) -- (8.34,71.48) -- (7.82,71.78) -- (7.70,71.66) -- (7.68,71.48) -- (7.92,71.06) -- (7.94,70.82) -- (7.86,70.40) -- (7.80,70.34) -- (7.32,70.40) -- (7.16,70.58) -- (6.92,71.16) -- (6.84,71.64) -- (6.86,72.44) -- (7.28,72.80) -- (7.34,72.98) -- (7.16,73.40) -- (6.80,73.92) -- (6.68,74.54) -- (6.18,75.20) -- (6.06,75.14) -- (6.02,74.36) -- (6.48,73.58) -- (6.50,72.60) -- (6.48,72.48) -- (6.18,72.24) -- (5.88,72.24) -- (5.58,72.54) -- (5.36,73.50) -- (5.24,74.90) -- (5.12,75.20) -- (5.10,75.66) -- (5.16,75.92) -- (5.52,76.14) -- (5.70,76.38) -- (4.58,79.70) -- (4.34,80.10) -- (4.08,81.14) -- (3.72,82.08) -- (3.48,83.48) -- (3.30,84.00) -- (3.14,84.84) -- (3.18,85.56) -- (3.08,85.64) -- (2.82,85.62) -- (2.54,85.32) -- (2.36,84.86) -- (1.86,84.54) -- (1.62,84.50) -- (1.40,84.78) -- (1.40,85.26) -- (1.74,86.34) -- (1.86,87.30) -- (2.30,89.12) -- (2.52,89.40) -- (2.82,89.36) -- (2.94,89.24) -- (3.00,88.82) -- (3.32,88.56) -- (3.30,88.14) -- (3.02,88.16) -- (2.96,88.08) -- (3.26,88.02) -- (3.42,87.84) -- (4.02,87.54) -- (4.16,87.36) -- (4.28,86.82) -- (5.04,86.30) -- (5.94,85.28) -- (6.06,85.04) -- (6.00,84.50) -- (5.72,84.32) -- (5.46,84.32) -- (4.62,85.28) -- (4.40,85.74) -- (3.92,85.88) -- (3.50,85.68) -- (3.74,85.46) -- (3.84,85.26) -- (3.90,84.48) -- (4.10,83.88) -- (4.58,81.62) -- (4.94,81.14) -- (5.36,79.70) -- (5.90,78.26) -- (6.14,77.22) -- (6.36,76.98) -- (7.34,77.06) -- (8.06,76.52) -- (8.48,76.34) -- (8.58,76.16) -- (8.60,75.84) -- (8.36,75.66) -- (7.70,75.74) -- (7.10,76.08) -- (6.90,76.04) -- (6.84,75.78) -- (6.92,75.50) -- (7.10,75.30) -- (7.22,75.26) -- (7.82,75.36) -- (8.10,75.30) -- (9.50,74.58) -- (9.60,74.18) -- (9.38,73.98) -- (9.06,73.94) -- (9.08,73.68) -- (9.66,73.10) -- (10.40,72.62) -- (10.68,72.06) -- (10.94,71.76) -- (11.46,71.54) -- (11.42,71.16) -- cycle;  % the arrow at the left, part 1
\draw[line width=0.79pt] (59.87,31.92)--(61.00,36.08) (61.41,37.68)--(62.43,41.76) (63.01,43.88)--(64.22,48.28) (66.40,55.89)--(67.28,59.15) (67.71,60.31)--(68.67,64.72) (69.45,66.96)--(70.22,70.05) (70.83,71.98)--(71.73,75.61) (72.26,77.40)--(73.31,81.52);
\draw[line width=0.79pt] (74.20,84.99)--(75.09,88.56) (75.83,91.08)--(76.52,93.99) (77.06,95.74)--(78.12,99.49) (78.96,102.37)--(79.95,106.26) (80.76,108.92)--(81.56,112.34) (82.37,114.93)--(83.33,118.73) (83.81,120.55)--(84.67,123.62);
\node at (16.66,13.58) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.78pt}{7.60pt}{R}};
\node at (25.13,9.77) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.10pt}{7.52pt}{P}};
\node at (83.34,19.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.20pt}{6.51pt}{A}};
\node at (55.37,38.57) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.84pt}{7.07pt}{S}};
\node at (30.21,43.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.09pt}{5.14pt}{Q}};
\node at (91.86,105.41) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.87pt}{5.32pt}{O}};
\node at (91.55,129.77) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.72pt}{6.57pt}{E}};
\node at (92.00,149.96) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.11pt}{6.78pt}{N}};
\node at (88.09,199.40) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.86pt}{6.75pt}{K}};
\end{tikzpicture}}

Let AK be the eccentric circle of the moon, O its center, E the earth, N the center of the equant, or the point about which the motion of the center of the epicycle always appears uniform (see p. 237), so that EN = EO. Let the point S indicate the direction of the sun; let the angle AES be the mean elongation, and AEQ its double; Q will be the center of the epicycle, the point P the origin of the mean anomalies, or the mean apogee, R the true apogee, PR the equation of the anomaly \emph{to be added} to the mean anomaly to give the true one. It must be shown that in places near the conjunction the angle RQP\footnote{The print has RPQ; the angle meant is at the center Q of the epicycle, which is small and is set equal to NQE below.} is 1/6 + 1/8 = 7/24 of the mean elongation QES, or 7/48 of the double elongation QEA. Since the angles at E and N are all very small, we can use a well-known theorem of optics and affirm that the angles QEA, QNA, under which the arc QA is seen from the points E and N, are to each other in the inverse ratio of the distances of these points from the arc; so QEA : QNA = NA : EA, whence (QEA − QNA) : QEA = (NA − EA) : NA, or NQE : QEA = EN : NA. And since, according to Ptolemy, NE = 10\textsuperscript{\itshape p} 19′ if EA is taken = 60\textsuperscript{\itshape p}, and since NQE = RQP = the \emph{share}, or equation of the argument, we shall have \LDisp{}{$\displaystyle \text{equation of the argument} = \text{double elongation}\ \frac{10^{p}\,19'}{70^{p}\,19'} = \text{elongation}\ \frac{20^{p}\,38'}{70^{p}\,19'}\,.$}\noindent{}This will be the nearer the truth the smaller the angles considered; but it is always exact enough for the use of this astronomical computation. The ratio $\frac{20^{p}\,38'}{70^{p}\,19'}$ makes 0.2934 in decimals; al-Battānī derives 1/6 + 1/8 = 0.2916 from his rougher computation. The agreement is excellent. — Schiaparelli.]

\ComPar{A42c}{c}{\Go{la-n96}{p. 96, ll. 3–9}.}{}

\LFig{\begin{tikzpicture}[x=0.9892pt,y=-0.9892pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (108.00,228.00);
\begin{scope}\clip (53.36,220.62) -- (39.66,18.71) -- (40.82,18.31) -- (41.98,17.94) -- (43.16,17.61) -- (44.34,17.32) -- (45.53,17.06) -- (46.73,16.83) -- (47.94,16.64) -- (49.15,16.48) -- (50.37,16.36) -- (51.59,16.28) -- (52.81,16.23) -- (54.03,16.22) -- cycle;  % the wedge AB hatched
\draw[line width=0.59pt] (38.66,16.55) -- (55.03,16.55);
\draw[line width=0.59pt] (38.66,18.14) -- (55.03,18.14);
\draw[line width=0.59pt] (38.66,19.76) -- (55.03,19.76);
\draw[line width=0.59pt] (38.66,21.44) -- (55.03,21.44);
\draw[line width=0.59pt] (38.66,22.79) -- (55.03,22.79);
\draw[line width=0.59pt] (38.66,24.32) -- (55.03,24.32);
\draw[line width=0.59pt] (38.66,25.85) -- (55.03,25.85);
\draw[line width=0.59pt] (38.66,27.62) -- (55.03,27.62);
\draw[line width=0.59pt] (38.66,29.30) -- (55.03,29.30);
\draw[line width=0.59pt] (38.66,31.25) -- (55.03,31.25);
\draw[line width=0.59pt] (38.66,32.93) -- (55.03,32.93);
\draw[line width=0.59pt] (38.66,34.76) -- (55.03,34.76);
\draw[line width=0.59pt] (38.66,36.50) -- (55.03,36.50);
\draw[line width=0.59pt] (38.66,38.33) -- (55.03,38.33);
\draw[line width=0.59pt] (38.66,39.92) -- (55.03,39.92);
\draw[line width=0.59pt] (38.66,41.81) -- (55.03,41.81);
\draw[line width=0.59pt] (38.66,43.73) -- (55.03,43.73);
\draw[line width=0.59pt] (38.66,45.41) -- (55.03,45.41);
\draw[line width=0.59pt] (38.66,47.06) -- (55.03,47.06);
\draw[line width=0.59pt] (38.66,49.01) -- (55.03,49.01);
\draw[line width=0.59pt] (38.66,51.05) -- (55.03,51.05);
\draw[line width=0.59pt] (38.66,52.82) -- (55.03,52.82);
\draw[line width=0.59pt] (38.66,55.10) -- (55.03,55.10);
\draw[line width=0.59pt] (38.66,57.35) -- (55.03,57.35);
\draw[line width=0.59pt] (38.66,59.54) -- (55.03,59.54);
\draw[line width=0.59pt] (38.66,61.28) -- (55.03,61.28);
\draw[line width=0.59pt] (38.66,63.32) -- (55.03,63.32);
\draw[line width=0.59pt] (38.66,64.88) -- (55.03,64.88);
\draw[line width=0.59pt] (38.66,66.56) -- (55.03,66.56);
\draw[line width=0.59pt] (38.66,68.36) -- (55.03,68.36);
\draw[line width=0.59pt] (38.66,70.34) -- (55.03,70.34);
\draw[line width=0.59pt] (38.66,72.29) -- (55.03,72.29);
\draw[line width=0.59pt] (38.66,74.09) -- (55.03,74.09);
\draw[line width=0.59pt] (38.66,76.01) -- (55.03,76.01);
\draw[line width=0.59pt] (38.66,77.72) -- (55.03,77.72);
\draw[line width=0.59pt] (38.66,79.58) -- (55.03,79.58);
\draw[line width=0.59pt] (38.66,81.53) -- (55.03,81.53);
\draw[line width=0.59pt] (38.66,83.24) -- (55.03,83.24);
\draw[line width=0.59pt] (38.66,85.25) -- (55.03,85.25);
\draw[line width=0.59pt] (38.66,87.59) -- (55.03,87.59);
\draw[line width=0.59pt] (38.66,89.78) -- (55.03,89.78);
\draw[line width=0.59pt] (38.66,91.73) -- (55.03,91.73);
\draw[line width=0.59pt] (38.66,93.29) -- (55.03,93.29);
\draw[line width=0.59pt] (38.66,94.97) -- (55.03,94.97);
\draw[line width=0.59pt] (38.66,96.47) -- (55.03,96.47);
\draw[line width=0.59pt] (38.66,99.11) -- (55.03,99.11);
\draw[line width=0.59pt] (38.66,101.51) -- (55.03,101.51);
\draw[line width=0.59pt] (38.66,103.40) -- (55.03,103.40);
\draw[line width=0.59pt] (38.66,105.20) -- (55.03,105.20);
\draw[line width=0.59pt] (38.66,106.94) -- (55.03,106.94);
\draw[line width=0.59pt] (38.66,108.32) -- (55.03,108.32);
\draw[line width=0.59pt] (38.66,109.94) -- (55.03,109.94);
\draw[line width=0.59pt] (38.66,111.95) -- (55.03,111.95);
\draw[line width=0.59pt] (38.66,113.63) -- (55.03,113.63);
\draw[line width=0.59pt] (38.66,115.31) -- (55.03,115.31);
\draw[line width=0.59pt] (38.66,116.90) -- (55.03,116.90);
\draw[line width=0.59pt] (38.66,118.55) -- (55.03,118.55);
\draw[line width=0.59pt] (38.66,119.99) -- (55.03,119.99);
\draw[line width=0.59pt] (38.66,121.67) -- (55.03,121.67);
\draw[line width=0.59pt] (38.66,123.44) -- (55.03,123.44);
\draw[line width=0.59pt] (38.66,125.18) -- (55.03,125.18);
\draw[line width=0.59pt] (38.66,126.83) -- (55.03,126.83);
\draw[line width=0.59pt] (38.66,128.60) -- (55.03,128.60);
\draw[line width=0.59pt] (38.66,130.22) -- (55.03,130.22);
\draw[line width=0.59pt] (38.66,131.72) -- (55.03,131.72);
\draw[line width=0.59pt] (38.66,133.46) -- (55.03,133.46);
\draw[line width=0.59pt] (38.66,135.26) -- (55.03,135.26);
\draw[line width=0.59pt] (38.66,136.88) -- (55.03,136.88);
\draw[line width=0.59pt] (38.66,138.62) -- (55.03,138.62);
\draw[line width=0.59pt] (38.66,140.21) -- (55.03,140.21);
\draw[line width=0.59pt] (38.66,141.74) -- (55.03,141.74);
\draw[line width=0.59pt] (38.66,143.24) -- (55.03,143.24);
\draw[line width=0.59pt] (38.66,144.89) -- (55.03,144.89);
\draw[line width=0.59pt] (38.66,146.69) -- (55.03,146.69);
\draw[line width=0.59pt] (38.66,148.19) -- (55.03,148.19);
\draw[line width=0.59pt] (38.66,150.02) -- (55.03,150.02);
\draw[line width=0.59pt] (38.66,152.09) -- (55.03,152.09);
\draw[line width=0.59pt] (38.66,153.95) -- (55.03,153.95);
\draw[line width=0.59pt] (38.66,155.72) -- (55.03,155.72);
\draw[line width=0.59pt] (38.66,157.49) -- (55.03,157.49);
\draw[line width=0.59pt] (38.66,159.29) -- (55.03,159.29);
\draw[line width=0.59pt] (38.66,160.58) -- (55.03,160.58);
\draw[line width=0.59pt] (38.66,162.26) -- (55.03,162.26);
\draw[line width=0.59pt] (38.66,163.67) -- (55.03,163.67);
\draw[line width=0.59pt] (38.66,165.29) -- (55.03,165.29);
\draw[line width=0.59pt] (38.66,166.70) -- (55.03,166.70);
\draw[line width=0.59pt] (38.66,168.41) -- (55.03,168.41);
\draw[line width=0.59pt] (38.66,170.33) -- (55.03,170.33);
\draw[line width=0.59pt] (38.66,172.04) -- (55.03,172.04);
\draw[line width=0.59pt] (38.66,173.69) -- (55.03,173.69);
\draw[line width=0.59pt] (38.66,175.46) -- (55.03,175.46);
\draw[line width=0.59pt] (38.66,177.20) -- (55.03,177.20);
\draw[line width=0.59pt] (38.66,178.82) -- (55.03,178.82);
\draw[line width=0.59pt] (38.66,180.14) -- (55.03,180.14);
\draw[line width=0.59pt] (38.66,181.61) -- (55.03,181.61);
\draw[line width=0.59pt] (38.66,183.26) -- (55.03,183.26);
\draw[line width=0.59pt] (38.66,184.67) -- (55.03,184.67);
\draw[line width=0.59pt] (38.66,185.99) -- (55.03,185.99);
\draw[line width=0.59pt] (38.66,186.89) -- (55.03,186.89);
\draw[line width=0.59pt] (38.66,188.24) -- (55.03,188.24);
\draw[line width=0.59pt] (38.66,189.68) -- (55.03,189.68);
\draw[line width=0.59pt] (38.66,191.18) -- (55.03,191.18);
\draw[line width=0.59pt] (38.66,192.83) -- (55.03,192.83);
\draw[line width=0.59pt] (38.66,194.42) -- (55.03,194.42);
\draw[line width=0.59pt] (38.66,195.74) -- (55.03,195.74);
\draw[line width=0.59pt] (38.66,196.94) -- (55.03,196.94);
\draw[line width=0.59pt] (38.66,198.56) -- (55.03,198.56);
\end{scope}
\begin{scope}\clip (53.36,220.62) -- (83.31,28.42) -- (84.07,29.20) -- (84.81,30.00) -- (85.53,30.82) -- (86.22,31.66) -- (86.90,32.52) -- (87.55,33.39) -- (88.18,34.28) -- (88.79,35.19) -- (89.37,36.11) -- (89.93,37.04) -- (90.46,37.99) -- (90.97,38.96) -- cycle;  % the wedge ab hatched
\draw[line width=0.59pt] (52.36,33.23) -- (91.97,33.23);
\draw[line width=0.59pt] (52.36,34.70) -- (91.97,34.70);
\draw[line width=0.59pt] (52.36,36.08) -- (91.97,36.08);
\draw[line width=0.59pt] (52.36,37.58) -- (91.97,37.58);
\draw[line width=0.59pt] (52.36,39.17) -- (91.97,39.17);
\draw[line width=0.59pt] (52.36,41.27) -- (91.97,41.27);
\draw[line width=0.59pt] (52.36,42.98) -- (91.97,42.98);
\draw[line width=0.59pt] (52.36,44.66) -- (91.97,44.66);
\draw[line width=0.59pt] (52.36,46.58) -- (91.97,46.58);
\draw[line width=0.59pt] (52.36,48.05) -- (91.97,48.05);
\draw[line width=0.59pt] (52.36,49.64) -- (91.97,49.64);
\draw[line width=0.59pt] (52.36,51.26) -- (91.97,51.26);
\draw[line width=0.59pt] (52.36,53.06) -- (91.97,53.06);
\draw[line width=0.59pt] (52.36,54.77) -- (91.97,54.77);
\draw[line width=0.59pt] (52.36,56.42) -- (91.97,56.42);
\draw[line width=0.59pt] (52.36,58.10) -- (91.97,58.10);
\draw[line width=0.59pt] (52.36,59.60) -- (91.97,59.60);
\draw[line width=0.59pt] (52.36,61.28) -- (91.97,61.28);
\draw[line width=0.59pt] (52.36,62.96) -- (91.97,62.96);
\draw[line width=0.59pt] (52.36,64.79) -- (91.97,64.79);
\draw[line width=0.59pt] (52.36,66.68) -- (91.97,66.68);
\draw[line width=0.59pt] (52.36,68.69) -- (91.97,68.69);
\draw[line width=0.59pt] (52.36,70.40) -- (91.97,70.40);
\draw[line width=0.59pt] (52.36,72.26) -- (91.97,72.26);
\draw[line width=0.59pt] (52.36,74.00) -- (91.97,74.00);
\draw[line width=0.59pt] (52.36,75.65) -- (91.97,75.65);
\draw[line width=0.59pt] (52.36,77.54) -- (91.97,77.54);
\draw[line width=0.59pt] (52.36,79.61) -- (91.97,79.61);
\draw[line width=0.59pt] (52.36,81.35) -- (91.97,81.35);
\draw[line width=0.59pt] (52.36,83.39) -- (91.97,83.39);
\draw[line width=0.59pt] (52.36,85.13) -- (91.97,85.13);
\draw[line width=0.59pt] (52.36,86.90) -- (91.97,86.90);
\draw[line width=0.59pt] (52.36,88.61) -- (91.97,88.61);
\draw[line width=0.59pt] (52.36,90.11) -- (91.97,90.11);
\draw[line width=0.59pt] (52.36,91.82) -- (91.97,91.82);
\draw[line width=0.59pt] (52.36,93.50) -- (91.97,93.50);
\draw[line width=0.59pt] (52.36,95.18) -- (91.97,95.18);
\draw[line width=0.59pt] (52.36,96.98) -- (91.97,96.98);
\draw[line width=0.59pt] (52.36,98.54) -- (91.97,98.54);
\draw[line width=0.59pt] (52.36,100.31) -- (91.97,100.31);
\draw[line width=0.59pt] (52.36,102.32) -- (91.97,102.32);
\draw[line width=0.59pt] (52.36,104.18) -- (91.97,104.18);
\draw[line width=0.59pt] (52.36,105.80) -- (91.97,105.80);
\draw[line width=0.59pt] (52.36,107.66) -- (91.97,107.66);
\draw[line width=0.59pt] (52.36,109.76) -- (91.97,109.76);
\draw[line width=0.59pt] (52.36,111.41) -- (91.97,111.41);
\draw[line width=0.59pt] (52.36,113.30) -- (91.97,113.30);
\draw[line width=0.59pt] (52.36,114.95) -- (91.97,114.95);
\draw[line width=0.59pt] (52.36,116.48) -- (91.97,116.48);
\draw[line width=0.59pt] (52.36,118.22) -- (91.97,118.22);
\draw[line width=0.59pt] (52.36,120.02) -- (91.97,120.02);
\draw[line width=0.59pt] (52.36,122.06) -- (91.97,122.06);
\draw[line width=0.59pt] (52.36,123.53) -- (91.97,123.53);
\draw[line width=0.59pt] (52.36,125.09) -- (91.97,125.09);
\draw[line width=0.59pt] (52.36,126.74) -- (91.97,126.74);
\draw[line width=0.59pt] (52.36,128.33) -- (91.97,128.33);
\draw[line width=0.59pt] (52.36,129.80) -- (91.97,129.80);
\draw[line width=0.59pt] (52.36,131.36) -- (91.97,131.36);
\draw[line width=0.59pt] (52.36,133.31) -- (91.97,133.31);
\draw[line width=0.59pt] (52.36,134.81) -- (91.97,134.81);
\draw[line width=0.59pt] (52.36,136.37) -- (91.97,136.37);
\draw[line width=0.59pt] (52.36,137.93) -- (91.97,137.93);
\draw[line width=0.59pt] (52.36,139.70) -- (91.97,139.70);
\draw[line width=0.59pt] (52.36,141.17) -- (91.97,141.17);
\draw[line width=0.59pt] (52.36,142.76) -- (91.97,142.76);
\draw[line width=0.59pt] (52.36,144.17) -- (91.97,144.17);
\draw[line width=0.59pt] (52.36,145.82) -- (91.97,145.82);
\draw[line width=0.59pt] (52.36,147.26) -- (91.97,147.26);
\draw[line width=0.59pt] (52.36,148.91) -- (91.97,148.91);
\draw[line width=0.59pt] (52.36,150.71) -- (91.97,150.71);
\draw[line width=0.59pt] (52.36,152.33) -- (91.97,152.33);
\draw[line width=0.59pt] (52.36,153.95) -- (91.97,153.95);
\draw[line width=0.59pt] (52.36,155.39) -- (91.97,155.39);
\draw[line width=0.59pt] (52.36,156.71) -- (91.97,156.71);
\draw[line width=0.59pt] (52.36,158.66) -- (91.97,158.66);
\draw[line width=0.59pt] (52.36,160.01) -- (91.97,160.01);
\draw[line width=0.59pt] (52.36,161.33) -- (91.97,161.33);
\draw[line width=0.59pt] (52.36,162.65) -- (91.97,162.65);
\draw[line width=0.59pt] (52.36,164.03) -- (91.97,164.03);
\draw[line width=0.59pt] (52.36,165.17) -- (91.97,165.17);
\draw[line width=0.59pt] (52.36,166.49) -- (91.97,166.49);
\draw[line width=0.59pt] (52.36,168.02) -- (91.97,168.02);
\draw[line width=0.59pt] (52.36,169.19) -- (91.97,169.19);
\draw[line width=0.59pt] (52.36,170.66) -- (91.97,170.66);
\draw[line width=0.59pt] (52.36,172.13) -- (91.97,172.13);
\draw[line width=0.59pt] (52.36,173.63) -- (91.97,173.63);
\draw[line width=0.59pt] (52.36,175.16) -- (91.97,175.16);
\draw[line width=0.59pt] (52.36,176.57) -- (91.97,176.57);
\draw[line width=0.59pt] (52.36,178.01) -- (91.97,178.01);
\draw[line width=0.59pt] (52.36,179.72) -- (91.97,179.72);
\draw[line width=0.59pt] (52.36,181.07) -- (91.97,181.07);
\draw[line width=0.59pt] (52.36,182.60) -- (91.97,182.60);
\draw[line width=0.59pt] (52.36,184.01) -- (91.97,184.01);
\draw[line width=0.59pt] (52.36,185.33) -- (91.97,185.33);
\draw[line width=0.59pt] (52.36,186.80) -- (91.97,186.80);
\draw[line width=0.59pt] (52.36,188.03) -- (91.97,188.03);
\draw[line width=0.59pt] (52.36,189.53) -- (91.97,189.53);
\draw[line width=0.59pt] (52.36,190.91) -- (91.97,190.91);
\draw[line width=0.59pt] (52.36,192.35) -- (91.97,192.35);
\draw[line width=0.59pt] (52.36,193.49) -- (91.97,193.49);
\draw[line width=0.59pt] (52.36,194.75) -- (91.97,194.75);
\draw[line width=0.59pt] (52.36,196.10) -- (91.97,196.10);
\draw[line width=0.59pt] (52.36,197.36) -- (91.97,197.36);
\draw[line width=0.59pt] (52.36,198.50) -- (91.97,198.50);
\draw[line width=0.59pt] (52.36,199.76) -- (91.97,199.76);
\draw[line width=0.59pt] (52.36,200.81) -- (91.97,200.81);
\end{scope}
\draw[line width=0.96pt] (53.84,57.90) circle[radius=41.68];  % the epicycle about C
\draw[line width=0.59pt] (39.66,18.71) -- (53.36,220.62);  % the line AE
\draw[line width=0.77pt] (54.03,16.22) -- (53.36,220.62);  % the line BE
\draw[line width=0.71pt] (83.31,28.42) -- (53.36,220.62);  % the line aE
\draw[line width=0.53pt] (90.97,38.96) -- (53.36,220.62);  % the line bE
\draw[line width=0.64pt] (100.37,46.87) -- (53.36,220.62);  % the tangent from E through alpha and beta
\node at (36.58,11.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.50pt}{6.81pt}{A}};
\node at (54.97,9.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.03pt}{6.51pt}{B}};
\node at (85.22,25.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.55pt}{4.53pt}{a}};
\node at (94.46,35.69) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.30pt}{7.82pt}{b}};
\node at (59.62,55.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.52pt}{6.49pt}{C}};
\node at (101.26,61.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.30pt}{4.16pt}{α}};
\node at (96.46,76.94) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.19pt}{8.35pt}{β}};
\node at (36.38,101.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.82pt}{7.34pt}{A′}};
\node at (59.91,103.70) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.94pt}{7.10pt}{B′}};
\node at (58.24,222.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.25pt}{6.89pt}{E}};
\end{tikzpicture}}

[«\emph{In this Ptolemy} …». — Al-Battānī now wants to show, rather obscurely, why he considered before the moon in the position on the epicycle to which an equation of 3° answers, whereas at first sight the case might be thought of greater moment in the position answering to an equation of 5°. The author says that, with an equation of about 3° and a correction of the anomaly of 1 1/2°, the error arising from neglecting the new correction reaches its greatest amount; but that with the equation = 5° the correction is nothing or of small moment. That this is true will be plain from what follows. Let C be the center of the epicycle, E the earth. Let the arcs \emph{ab} and \Gr{αβ} be 7/24 of the elongation, \emph{ab} at the place where the equation CE\emph{a} = 3°, \Gr{αβ} at the place where the equation CE\Gr{α} = 5°. Plainly, if the correction of those 7/24 of the elongation is neglected, the error at the first place is the angle \emph{a}E\emph{b}, much greater than the error made at the second place, where it appears nothing or negligible.

But someone\PrNote{1}{274}{[In the text: «Ptolemy». But the reason why Ptolemy (see p. 96, note 2) had set 7° 24′ has nothing to do with this problem; for he was discussing the ecliptic limits of the sun. — Schiaparelli.]} may say: Why do you not take the part AB of the epicycle as the place of the greatest error? Is not the angle AEB (the amount of the error) even greater than in the preceding cases? Al-Battānī answers thus: If the moon is at A or B (or also at A′ or B′), the elongation depends on the equation of the sun alone, and is at most 2°; \Nal{275}so its 7/24 exceed half a degree by a little\footnote{The upper right corner of p. 275 is lost in the scan on which this translation rests, and with it the ends of the first four lines («dimidium», «\emph{ab} (vel», «provenit error;», «luminarium. —»); they are taken from the text of other copies of the book in Google Books.}, and often do not even reach half. Hence it follows that in fact \emph{ab} (or places about \emph{ab}) are the points at which the greatest error arises from neglecting those 7/24 of the elongation; but this is about 1/8 of a degree, or 1/4 of an hour\PrNote{1}{275}{On p. 96, l. 6, the codex and Plato have 1/8 of an hour. But it seems that 1/8 of a degree should be read, as on p. 96, l. 1.}, in the relative motion of the two luminaries. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 43}{A43}{}{On chapter 43}

\ComPar{A43a}{a}{\Go{la-n97}{p. 97, l. 35}.}{}

\LFig{\begin{tikzpicture}[x=1.0147pt,y=-1.0147pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (132.00,121.00);
\draw[line width=1.07pt] (42.07,44.73) circle[radius=16.37];  % the Moon at a
\draw[line width=1.10pt] (68.89,43.87) circle[radius=16.39];  % the Moon at b
\draw[line width=1.09pt] (95.81,43.29) circle[radius=16.44];  % the Moon at c
\draw[line width=1.27pt] (41.38,45.01) -- (96.65,43.26);  % the path of the Moon from a to c
\draw[line width=1.11pt] (69.14,14.90) -- (69.48,67.66);  % the radius AO
\draw[line width=1.13pt] (122.34,65.04) arc[start angle=-362.96,end angle=-79.44,radius=52.87];
\draw[line width=1.13pt] (80.13,15.97) arc[start angle=-78.45,end angle=-11.88,radius=52.87];
\fill (69.48,67.66) circle[radius=0.95];  % O
\draw[line width=1.32pt,line cap=round] (9.84,46.01)--(10.52,45.99) (11.88,45.95)--(14.00,45.88) (15.61,45.83)--(17.61,45.77) (18.49,45.74)--(24.07,45.56) (25.07,45.53)--(27.20,45.46) (28.68,45.42)--(30.54,45.36) (32.27,45.30)--(34.15,45.24) (35.63,45.20)--(38.09,45.12);
\draw[line width=1.32pt,line cap=round] (39.23,45.08)--(40.97,45.03) (97.78,43.23)--(99.89,43.16) (100.89,43.13)--(103.36,43.05) (104.36,43.02)--(106.96,42.94) (107.96,42.91)--(110.08,42.84) (110.62,42.82)--(112.77,42.75) (113.73,42.72)--(118.37,42.58);
\node at (67.01,8.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.98pt}{7.28pt}{A}};
\node at (63.53,23.08) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.07pt}{7.40pt}{K}};
\node at (63.24,37.66) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.21pt}{7.20pt}{b}};
\node at (96.62,38.92) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.32pt}{4.88pt}{c}};
\node at (40.26,39.94) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{7.00pt}{4.29pt}{a}};
\node at (67.80,74.56) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.26pt}{6.60pt}{O}};
\end{tikzpicture}}

[Al-Battānī uses the word \emph{stay} in various senses. Let O be the center of the shadow, \emph{b} the center of the moon at the middle of the eclipse, \emph{a} the center of the moon at the end of totality, \emph{c} at the beginning. Here and on p. 98, l. 36, the \emph{minutes of the stay} are the quantity AK by which the magnitude of the total eclipse exceeds 12 digits; but on p. 98, l. 6, and often elsewhere, the \emph{minutes of the stay} are 1/2 the length \emph{bc} of the path that the moon runs within the shadow from the beginning to the end of totality. The \emph{hours of the stay}, or \emph{time of the stay}, give the interval of time in which the moon comes from \emph{b} to \emph{a}, namely half the time of totality. Lastly, he calls \emph{the whole stay} the greatest value of the stay, which answers to a central eclipse; it is therefore half the difference of the diameters of the shadow and the moon. — Schiaparelli.]

\ComPar{A43b}{b}{\Go{la-n98}{p. 98, l. 39} – p. 99, l. 3.}{}

[The words printed in italics teem with several errors arising from the carelessness of the copyists. The probable restoration, as appears easily from the figure, is this: «From this motion, as we have seen, learn the latitude of the moon at both times [BA or DE], \emph{and subtract its square from the square of the half-difference} [OB or OD] \emph{of the two diameters, which is the amount of the minutes of the whole stay}\PrNote{2}{275}{See note \emph{a} above.}. \emph{To the remaining quantity} [$\overline{OA}^{2}$ or $\overline{OE}^{2}$, or, what is the same, $\overline{HB}^{2}$ or $\overline{DC}^{2}$] \emph{add the square of the difference} between the latitudes of the moon at the middle of the eclipse and at that time [$\overline{IH}^{2}$ or $\overline{IC}^{2}$]; divide the root of this sum [$\sqrt{\overline{HB}^{2} + \overline{IH}^{2}} = IB$, or $\sqrt{\overline{DC}^{2} + \overline{IC}^{2}} = ID$] by the gain of the moon. What comes out from the time of the beginning …». The preceding rules on p. 98 are proved in the same way. — Schiaparelli.]

\LFig{\begin{tikzpicture}[x=1.0147pt,y=-1.0147pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (216.00,113.00);
\draw[line width=1.14pt] (69.98,39.44) circle[radius=23.53];  % the Moon about D
\draw[line width=1.19pt] (153.52,51.58) circle[radius=24.23];  % the Moon about B
\draw[line width=1.16pt] (2.12,92.71) -- (212.67,96.64);  % the ecliptic
\draw[line width=1.18pt] (104.52,4.07) -- (105.31,114.65);  % the perpendicular through O
\draw[line width=1.06pt] (56.64,18.69) -- (105.17,94.63);  % the line GDO
\draw[line width=0.77pt] (172.17,34.62) -- (105.17,94.63);  % the line FBO
\draw[line width=0.95pt] (69.78,39.53) -- (104.77,39.68);  % DC
\draw[line width=0.95pt] (104.85,50.57) -- (153.40,51.37);  % HB
\draw[line width=1.06pt] (69.78,39.53) -- (153.40,51.37);  % DIB
\draw[line width=1.23pt] (69.78,39.53) -- (69.97,93.98);  % DE
\draw[line width=1.16pt] (153.40,51.37) -- (153.56,95.54);  % BA
\draw[line width=1.23pt,line join=round] (21.18,112.18) -- (21.18,111.94) -- (21.18,111.70) -- (21.18,111.46) -- (21.18,111.22) -- (21.06,110.98) -- (21.06,110.74) -- (20.94,110.50) -- (20.94,110.26) -- (20.94,110.02) -- (20.94,109.78) -- (20.82,109.54) -- (20.82,109.30) -- (20.82,109.06) -- (20.70,108.82) -- (20.70,108.58) -- (20.70,108.34) -- (20.70,108.10) -- (20.58,107.86) -- (20.58,107.62) -- (20.58,107.38) -- (20.58,107.14) -- (20.58,106.90) -- (20.58,106.66) -- (20.46,106.42) -- (20.46,106.18) -- (20.46,105.94) -- (20.34,105.70) -- (20.34,105.46) -- (20.22,105.22) -- (20.22,104.98) -- (20.22,104.74) -- (20.22,104.50) -- (20.22,104.26) -- (20.22,104.02) -- (20.22,103.78) -- (20.22,103.54) -- (20.22,103.30) -- (20.22,103.06) -- (20.22,102.82) -- (20.10,102.58) -- (20.10,102.34) -- (20.10,102.10) -- (20.10,101.86) -- (19.98,101.62) -- (19.98,101.38) -- (19.98,101.14) -- (19.98,100.90) -- (19.98,100.66) -- (19.98,100.42) -- (19.98,100.18) -- (19.98,99.94) -- (19.98,99.70) -- (19.86,99.46) -- (19.86,99.22) -- (19.74,98.98) -- (19.74,98.74) -- (19.74,98.50) -- (19.74,98.26) -- (19.74,98.02) -- (19.74,97.78) -- (19.74,97.54) -- (19.74,97.30) -- (19.74,97.06) -- (19.74,96.82) -- (19.74,96.58) -- (19.74,96.34) -- (19.74,96.10) -- (19.74,95.86) -- (19.74,95.62) -- (19.74,95.38) -- (19.74,95.14) -- (19.74,94.90) -- (19.74,94.66) -- (19.74,94.42) -- (19.74,94.18) -- (19.74,93.94) -- (19.74,92.02) -- (19.74,91.78) -- (19.74,91.54) -- (19.74,91.30) -- (19.74,91.06) -- (19.74,90.82) -- (19.74,90.58) -- (19.74,90.34) -- (19.74,90.10) -- (19.74,89.86) -- (19.74,89.62) -- (19.74,89.38) -- (19.74,89.14) -- (19.74,88.90) -- (19.74,88.66) -- (19.86,88.42) -- (19.98,88.18) -- (19.98,87.94) -- (19.98,87.70) -- (19.98,87.46) -- (19.98,87.22) -- (19.98,86.98) -- (19.98,86.74) -- (19.98,86.50) -- (19.98,86.26) -- (19.98,86.02) -- (20.10,85.78) -- (20.10,85.54) -- (20.10,85.30) -- (20.10,85.06) -- (20.10,84.82) -- (20.10,84.58) -- (20.10,84.34) -- (20.10,84.10) -- (20.22,83.86) -- (20.22,83.62) -- (20.22,83.38) -- (20.22,83.14) -- (20.22,82.90) -- (20.34,82.66) -- (20.34,82.42) -- (20.34,82.18) -- (20.46,81.94) -- (20.46,81.70) -- (20.46,81.46) -- (20.46,81.22) -- (20.46,80.98) -- (20.46,80.74) -- (20.58,80.50) -- (20.58,80.26) -- (20.70,80.02) -- (20.70,79.78) -- (20.82,79.54) -- (20.82,79.30) -- (20.82,79.06) -- (20.82,78.82) -- (20.82,78.58) -- (20.82,78.34) -- (20.82,78.10) -- (20.94,77.86) -- (20.94,77.62) -- (21.06,77.38) -- (21.06,77.14) -- (21.18,76.90) -- (21.18,76.66) -- (21.18,76.42) -- (21.18,76.18) -- (21.18,75.94) -- (21.30,75.70) -- (21.30,75.46) -- (21.42,75.22) -- (21.42,74.98) -- (21.42,74.74) -- (21.54,74.50) -- (21.66,74.26) -- (21.66,74.02) -- (21.66,73.78) -- (21.66,73.54) -- (21.66,73.30) -- (21.78,73.06) -- (21.90,72.82) -- (22.02,72.58) -- (22.02,72.34) -- (22.02,72.10) -- (22.02,71.86) -- (22.14,71.62) -- (22.14,71.38) -- (22.14,71.14) -- (22.26,70.90) -- (22.26,70.66) -- (22.38,70.42) -- (22.38,70.18) -- (22.50,69.94) -- (22.62,69.70) -- (22.62,69.46) -- (22.62,69.22) -- (22.62,68.98) -- (22.74,68.74) -- (22.74,68.50) -- (22.74,68.26) -- (22.74,68.02) -- (22.86,67.78) -- (22.98,67.54) -- (23.10,67.30) -- (23.22,67.06) -- (23.22,66.82) -- (23.22,66.58) -- (23.34,66.34) -- (23.46,66.10) -- (23.46,65.86) -- (23.46,65.62) -- (23.58,65.38) -- (23.58,65.14) -- (23.70,64.90) -- (23.82,64.66) -- (23.82,64.42) -- (23.94,64.18) -- (24.06,63.94) -- (24.06,63.70) -- (24.18,63.46) -- (24.30,63.22) -- (24.30,62.98) -- (24.42,62.74) -- (24.42,62.50) -- (26.22,62.26) -- (26.46,62.02) -- (26.58,61.78) -- (26.70,61.54) -- (26.76,61.30) -- (26.82,61.06) -- (26.82,60.82) -- (26.82,60.58) -- (26.82,60.34) -- (26.58,60.10) -- (26.34,59.86) -- (26.22,59.62) -- (25.86,59.38) -- (25.74,59.14) -- (25.74,58.90) -- (25.74,58.66) -- (25.86,58.42) -- (25.98,58.18) -- (25.98,57.94) -- (26.10,57.70) -- (26.22,57.46) -- (26.34,57.22) -- (26.46,56.98) -- (26.58,56.74) -- (26.70,56.50) -- (26.70,56.26) -- (26.94,56.02) -- (26.94,55.78) -- (27.06,55.54) -- (27.06,55.30) -- (27.30,55.06) -- (27.42,54.82) -- (27.42,54.58) -- (27.54,54.34) -- (27.66,54.10) -- (27.78,53.86) -- (27.90,53.62) -- (28.02,53.38) -- (28.14,53.14) -- (28.14,52.90) -- (28.26,52.66) -- (28.50,52.42) -- (28.62,52.18) -- (28.62,51.94) -- (28.74,51.70) -- (28.86,51.46) -- (28.98,51.22) -- (29.10,50.98) -- (29.22,50.74) -- (29.34,50.50) -- (29.46,50.26) -- (30.42,48.34) -- (30.54,48.10) -- (30.78,47.86) -- (30.90,47.62) -- (31.02,47.38) -- (31.14,47.14) -- (31.26,46.90) -- (31.26,46.66) -- (31.50,46.42) -- (31.62,46.18) -- (31.86,45.94) -- (31.98,45.70) -- (32.10,45.46) -- (32.22,45.22) -- (32.34,44.98) -- (32.46,44.74) -- (32.58,44.50) -- (32.71,44.29) -- (33.01,43.84) -- (33.30,43.38) -- (33.60,42.93) -- (33.91,42.48) -- (34.20,42.02) -- (34.51,41.59) -- (34.83,41.15) -- (35.17,40.72) -- (35.49,40.29) -- (35.82,39.86) -- (36.27,38.84) -- (36.61,38.41) -- (36.95,37.99) -- (37.32,37.59) -- (37.67,37.17) -- (38.02,36.75) -- (38.91,35.37) -- (39.27,34.96) -- (39.62,34.54) -- (39.98,34.14) -- (40.35,33.73) -- (40.70,33.32) -- (41.07,32.92) -- (41.43,32.51) -- (41.78,32.09) -- (42.15,31.68) -- (42.52,31.29) -- (42.88,30.88) -- (43.24,30.46) -- (43.62,30.08) -- (44.00,29.69) -- (44.39,29.30) -- (44.78,28.92) -- (45.17,28.54) -- (45.57,28.16) -- (45.97,27.79) -- (46.37,27.41) -- (46.76,27.03) -- (47.14,26.65) -- (47.55,26.27) -- (47.95,25.91) -- (48.37,25.56) -- (48.78,25.20) -- (49.20,24.84) -- (49.61,24.49) -- (50.02,24.12) -- (50.38,23.70) -- (50.78,23.31) -- (51.19,22.95) -- (51.61,22.60) -- (52.00,22.21) -- (52.41,21.84) -- (52.83,21.48) -- (53.24,21.12) -- (53.69,20.79) -- (54.13,20.47) -- (54.58,20.15) -- (55.02,19.82) -- (55.45,19.48) -- (55.91,19.17) -- (57.28,18.26) -- (57.75,17.97) -- (58.21,17.68) -- (58.68,17.39) -- (59.16,17.12) -- (59.64,16.85) -- (60.13,16.59) -- (60.62,16.34) -- (61.10,16.07) -- (61.59,15.83) -- (62.11,15.63) -- (62.62,15.42) -- (63.10,15.16) -- (63.58,14.90) -- (64.06,14.63) -- (64.54,14.37) -- (65.03,14.12) -- (65.52,13.87) -- (66.02,13.64) -- (66.51,13.40) -- (67.00,13.15) -- (67.49,12.91) -- (67.97,12.64) -- (68.46,12.41) -- (68.96,12.18) -- (70.47,11.53) -- (70.98,11.31) -- (71.49,11.11) -- (71.99,10.90) -- (72.50,10.70) -- (73.03,10.53) -- (73.53,10.33) -- (74.05,10.14) -- (74.57,9.96) -- (75.08,9.77) -- (75.59,9.58) -- (76.11,9.39) -- (76.63,9.21) -- (77.14,9.03) -- (77.66,8.85) -- (78.18,8.69) -- (78.71,8.53) -- (79.23,8.38) -- (79.76,8.22) -- (80.28,8.06) -- (80.81,7.92) -- (81.33,7.76) -- (81.87,7.64) -- (82.40,7.50) -- (82.93,7.36) -- (83.45,7.22) -- (83.98,7.08) -- (84.51,6.95) -- (85.05,6.82) -- (85.58,6.69) -- (86.12,6.59) -- (86.65,6.49) -- (87.19,6.38) -- (87.73,6.28) -- (88.27,6.20) -- (88.80,6.09) -- (89.34,5.99) -- (89.88,5.89) -- (90.42,5.79) -- (90.96,5.71) -- (91.50,5.62) -- (92.04,5.55) -- (92.58,5.47) -- (93.12,5.39) -- (93.66,5.33) -- (94.20,5.27) -- (94.75,5.24) -- (95.29,5.17) -- (95.83,5.11) -- (96.38,5.08) -- (96.93,5.04) -- (97.47,5.00) -- (98.01,4.96) -- (98.56,4.92) -- (99.10,4.88) -- (99.65,4.88) -- (100.19,4.84) -- (100.73,4.81) -- (101.28,4.79) -- (101.82,4.76) -- (102.37,4.75) -- (102.91,4.73) -- (103.46,4.72) -- (105.09,4.68) -- (105.64,4.67) -- (106.18,4.70) -- (106.72,4.79) -- (107.27,4.81) -- (107.81,4.83) -- (108.36,4.84) -- (108.90,4.86) -- (109.44,4.92) -- (109.98,4.97) -- (110.52,5.02) -- (111.07,5.06) -- (111.61,5.10) -- (112.15,5.14) -- (112.69,5.22) -- (113.23,5.27) -- (113.77,5.33) -- (114.31,5.38) -- (114.85,5.47) -- (115.38,5.54) -- (115.92,5.60) -- (116.46,5.69) -- (116.99,5.78) -- (117.53,5.89) -- (118.06,5.96) -- (118.60,6.03) -- (119.14,6.11) -- (119.67,6.19) -- (120.21,6.28) -- (120.74,6.37) -- (121.27,6.46) -- (121.81,6.56) -- (122.34,6.67) -- (122.87,6.79) -- (123.40,6.90) -- (123.92,7.04) -- (124.44,7.20) -- (124.96,7.33) -- (125.49,7.46) -- (126.02,7.58) -- (126.54,7.70) -- (127.07,7.82) -- (127.60,7.95) -- (128.11,8.13) -- (128.62,8.30) -- (129.14,8.45) -- (129.66,8.60) -- (130.18,8.75) -- (130.70,8.89) -- (131.21,9.06) -- (131.73,9.22) -- (132.25,9.37) -- (132.76,9.55) -- (133.27,9.72) -- (133.78,9.91) -- (134.28,10.10) -- (134.79,10.27) -- (135.30,10.45) -- (135.80,10.66) -- (136.30,10.86) -- (136.80,11.07) -- (137.30,11.26) -- (137.81,11.45) -- (138.31,11.65) -- (138.81,11.85) -- (139.33,12.00) -- (139.83,12.20) -- (140.33,12.41) -- (140.83,12.62) -- (141.29,12.90) -- (141.77,13.15) -- (142.27,13.37) -- (142.75,13.60) -- (143.24,13.83) -- (143.72,14.06) -- (144.20,14.32) -- (144.68,14.56) -- (145.16,14.80) -- (145.64,15.05) -- (146.12,15.30) -- (146.59,15.56) -- (147.06,15.81) -- (147.54,16.06) -- (148.01,16.32) -- (148.48,16.58) -- (148.95,16.84) -- (149.42,17.10) -- (149.90,17.35) -- (150.37,17.62) -- (150.83,17.89) -- (151.29,18.18) -- (151.75,18.46) -- (152.21,18.74) -- (152.67,19.02) -- (154.45,20.22) -- (154.91,20.50) -- (155.36,20.80) -- (155.80,21.11) -- (156.24,21.42) -- (156.68,21.73) -- (157.12,22.04) -- (157.54,22.37) -- (157.97,22.69) -- (158.41,23.01) -- (158.84,23.33) -- (159.27,23.65) -- (159.69,23.98) -- (160.12,24.30) -- (160.55,24.64) -- (160.97,24.97) -- (161.39,25.30) -- (161.82,25.63) -- (162.24,25.97) -- (162.66,26.30) -- (163.07,26.65) -- (163.48,27.00) -- (163.89,27.35) -- (164.29,27.70) -- (164.69,28.06) -- (165.14,28.36) -- (165.56,28.70) -- (165.98,29.04) -- (166.41,29.37) -- (166.85,29.69) -- (167.30,30.00) -- (167.75,30.31) -- (168.16,30.66) -- (168.57,31.01) -- (168.96,31.40) -- (169.37,31.75) -- (169.75,32.13) -- (170.13,32.52) -- (170.87,33.31) -- (171.28,33.67) -- (171.67,34.05) -- (173.80,36.50) -- (174.15,36.91) -- (174.50,37.33) -- (174.82,37.76) -- (175.13,38.21) -- (175.44,38.65) -- (175.75,39.10) -- (176.51,40.56) -- (176.83,40.99) -- (177.15,41.43) -- (177.47,41.86) -- (177.79,42.30) -- (178.10,42.74) -- (178.42,43.17) -- (178.72,43.61) -- (179.03,44.06) -- (179.40,44.46) -- (179.70,44.91) -- (180.00,45.36) -- (180.30,45.81) -- (180.59,46.26) -- (180.89,46.71) -- (181.21,47.14) -- (181.52,47.59) -- (181.81,48.05) -- (182.09,48.50) -- (182.36,48.97) -- (182.63,49.44) -- (182.91,49.90) -- (183.18,50.37) -- (183.44,50.84) -- (183.70,51.32) -- (184.53,52.71) -- (184.78,53.19) -- (185.03,53.67) -- (185.27,54.15) -- (185.51,54.64) -- (186.28,56.07) -- (186.51,56.56) -- (186.73,57.05) -- (187.02,57.51) -- (187.25,58.01) -- (187.48,58.50) -- (187.69,58.99) -- (187.91,59.49) -- (188.11,59.99) -- (188.33,60.49) -- (188.55,60.99) -- (188.76,61.48) -- (189.00,61.97) -- (189.21,62.47) -- (189.40,62.98) -- (189.59,63.49) -- (189.66,63.78) -- (189.72,64.02) -- (189.78,64.26) -- (189.90,64.50) -- (189.90,64.74) -- (190.14,64.98) -- (190.26,65.22) -- (190.38,65.46) -- (190.38,65.70) -- (190.38,65.94) -- (190.62,66.18) -- (190.62,66.42) -- (190.74,66.66) -- (190.74,66.90) -- (190.86,67.14) -- (190.98,67.38) -- (191.10,67.62) -- (191.10,67.86) -- (191.22,68.10) -- (191.34,68.34) -- (191.34,68.58) -- (191.46,68.82) -- (191.46,69.06) -- (191.58,69.30) -- (191.58,69.54) -- (191.70,69.78) -- (191.82,70.02) -- (191.82,70.26) -- (191.94,70.50) -- (191.94,70.74) -- (192.06,70.98) -- (192.18,71.22) -- (192.18,71.46) -- (192.30,71.70) -- (192.30,71.94) -- (192.42,72.18) -- (192.54,72.42) -- (192.66,72.66) -- (192.66,72.90) -- (192.78,73.14) -- (192.78,73.38) -- (192.90,73.62) -- (193.02,73.86) -- (193.02,74.10) -- (193.02,74.34) -- (193.14,74.58) -- (193.26,74.82) -- (193.38,75.06) -- (193.38,75.30) -- (193.38,75.54) -- (193.38,75.78) -- (193.50,76.02) -- (193.50,76.26) -- (193.62,76.50) -- (193.62,76.74) -- (193.67,76.78) -- (193.72,77.02) -- (193.78,77.26) -- (193.83,77.50) -- (193.89,77.74) -- (193.94,77.98) -- (193.99,78.22) -- (194.05,78.46) -- (194.10,78.70) -- (194.15,78.94) -- (194.20,79.18) -- (194.25,79.42) -- (194.30,79.66) -- (194.35,79.90) -- (194.39,80.14) -- (194.44,80.38) -- (194.49,80.62) -- (194.53,80.86) -- (194.58,81.10) -- (194.62,81.34) -- (194.67,81.58) -- (194.71,81.82) -- (194.75,82.06) -- (194.80,82.30) -- (194.84,82.54) -- (194.88,82.78) -- (194.92,83.02) -- (194.96,83.26) -- (195.00,83.50) -- (195.04,83.74) -- (195.07,83.98) -- (195.11,84.22) -- (195.15,84.46) -- (195.18,84.70) -- (195.22,84.94) -- (195.25,85.18) -- (195.28,85.42) -- (195.32,85.66) -- (195.35,85.90) -- (195.38,86.14) -- (195.41,86.38) -- (195.44,86.62) -- (195.47,86.86) -- (195.50,87.10) -- (195.53,87.34) -- (195.56,87.58) -- (195.59,87.82) -- (195.61,88.06) -- (195.64,88.30) -- (195.66,88.54) -- (195.69,88.78) -- (195.71,89.02) -- (195.74,89.26) -- (195.76,89.50) -- (195.78,89.74) -- (195.80,89.98) -- (195.82,90.22) -- (195.84,90.46) -- (195.86,90.70) -- (195.88,90.94) -- (195.90,91.18) -- (195.92,91.42) -- (195.93,91.66) -- (195.95,91.90) -- (195.97,92.14) -- (195.98,92.38) -- (196.00,92.62) -- (196.01,92.86) -- (196.02,93.10) -- (196.04,93.34) -- (196.05,93.58) -- (196.06,93.82) -- (196.07,94.06) -- (196.08,94.30) -- (196.09,94.54) -- (196.10,94.78) -- (196.10,95.02) -- (196.11,95.26) -- (196.14,95.46) -- (196.14,97.38) -- (196.14,97.62) -- (196.02,97.86) -- (196.02,98.10) -- (196.02,98.34) -- (196.02,98.58) -- (196.02,98.82) -- (196.14,99.06) -- (196.14,99.30) -- (196.14,99.54) -- (196.14,99.78) -- (196.14,100.02) -- (196.14,100.26) -- (196.14,100.50) -- (196.14,100.74) -- (196.14,100.98) -- (196.14,101.22) -- (196.14,101.46) -- (196.14,101.70) -- (196.14,101.94) -- (196.14,102.18) -- (196.02,102.42) -- (196.02,102.66) -- (196.02,102.90) -- (196.02,103.14) -- (196.02,103.38) -- (196.02,103.62) -- (196.02,103.86) -- (196.02,104.10) -- (195.90,104.34) -- (195.90,104.58) -- (195.90,104.82) -- (195.78,105.06) -- (195.78,105.30) -- (195.78,105.54) -- (195.78,105.78) -- (195.78,106.02) -- (195.78,106.26) -- (195.78,106.50) -- (195.78,106.74) -- (195.78,106.98) -- (195.78,107.22) -- (195.66,107.46) -- (195.66,107.70) -- (195.54,107.94) -- (195.54,108.18) -- (195.42,108.42) -- (195.42,108.66) -- (195.42,108.90) -- (195.42,109.14) -- (195.42,109.38) -- (195.42,109.62) -- (195.30,109.86) -- (195.30,110.10) -- (195.30,110.34) -- (195.30,110.58) -- (195.18,110.82) -- (195.18,111.06) -- (195.18,111.30) -- (195.18,111.54) -- (195.06,111.78) -- (195.06,112.02) -- (195.06,112.26) -- (195.06,112.50) -- (195.06,112.74) -- (194.94,112.98) -- (194.94,113.22) -- (194.94,113.46) -- (194.94,113.70) -- (194.82,113.94) -- (194.82,114.18) -- (194.70,114.42) -- (194.70,114.66) -- (194.70,114.90) -- (194.58,115.14) -- (194.58,115.38) -- (194.58,115.62);  % the shadow of the Earth
\node at (54.90,11.06) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.94pt}{7.08pt}{G}};
\node at (110.10,37.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.55pt}{6.96pt}{C}};
\node at (63.81,40.52) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.30pt}{6.58pt}{D}};
\node at (151.72,45.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.66pt}{6.56pt}{B}};
\node at (99.26,49.46) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.23pt}{6.92pt}{I}};
\node at (68.83,98.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{6.82pt}{E}};
\node at (110.55,100.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.21pt}{6.82pt}{O}};
\node at (154.22,102.14) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.98pt}{6.68pt}{A}};
\node at (174.97,31.32) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.07pt}{6.20pt}{F}};
\node at (109.15,55.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.79pt}{6.69pt}{H}};
\node[rotate=-114.51,anchor=base] at (25.41,45.50) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.81pt}{E}};
\node[rotate=-111.05,anchor=base] at (22.30,52.91) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{3.87pt}{a}};
\node[rotate=-107.69,anchor=base] at (19.72,60.25) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{3.87pt}{r}};
\node[rotate=-105.47,anchor=base] at (18.26,65.18) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.10pt}{t}};
\node[rotate=-103.23,anchor=base] at (16.97,70.21) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{6.16pt}{h}};
\node[rotate=-99.16,anchor=base] at (15.14,79.46) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{3.87pt}{s}};
\node[rotate=-96.65,anchor=base] at (14.34,85.23) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{6.16pt}{h}};
\node[rotate=-94.63,anchor=base] at (13.88,89.88) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{3.87pt}{a}};
\node[rotate=-92.73,anchor=base] at (13.59,94.27) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{6.16pt}{d}};
\node[rotate=-90.49,anchor=base] at (13.45,99.47) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{3.87pt}{o}};
\node[rotate=-88.13,anchor=base] at (13.51,104.93) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{3.87pt}{w}};
\node[rotate=-1.07] at (186.40,92.65) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{8.98pt}{ecliptic}};
\end{tikzpicture}}

\ComPar{A43c}{c}{\Go{la-n99}{p. 99, l. 22} – p. 100, l. 8.}{}

[\emph{The computation of the area of the lunar disc that is covered.}

\Nal{276}\LFig{\begin{tikzpicture}[x=0.9928pt,y=-0.9928pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (236.00,168.00);
\draw[line width=1.13pt] (90.23,87.19) circle[radius=79.80];  % the shadow of the Earth about S
\draw[line width=1.23pt] (181.34,86.11) circle[radius=38.87];  % the Moon about V
\draw[line width=1.05pt] (9.95,87.47) -- (220.85,85.86);  % the line ZA
\draw[line width=1.04pt] (162.03,52.38) -- (162.84,120.29);  % the common chord BC
\draw[line width=1.02pt] (89.52,86.87) -- (162.03,52.38);  % SB
\draw[line width=1.10pt] (89.52,86.87) -- (162.84,120.29);  % SC
\draw[line width=1.06pt] (182.01,86.18) -- (162.03,52.38);  % VB
\draw[line width=0.96pt] (182.01,86.18) -- (162.84,120.29);  % VC
\node at (164.47,45.54) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.27pt}{7.84pt}{B}};
\node at (125.14,64.98) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.71pt}{4.43pt}{a}};
\node at (175.46,66.72) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.95pt}{4.54pt}{c}};
\node at (87.39,81.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.59pt}{7.04pt}{S}};
\node at (3.98,87.36) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{7.03pt}{Z}};
\node at (226.49,86.74) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.80pt}{7.36pt}{A}};
\node at (156.81,91.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.64pt}{7.14pt}{L}};
\node at (186.65,92.04) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.96pt}{7.13pt}{V}};
\node at (120.71,92.28) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.79pt}{6.69pt}{b}};
\node at (136.31,92.00) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.13pt}{7.02pt}{N}};
\node at (173.67,91.80) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.39pt}{7.01pt}{K}};
\node at (164.79,128.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.28pt}{6.81pt}{C}};
\node[rotate=-18.03,anchor=base] at (66.25,160.87) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{8.54pt}{E}};
\node[rotate=-11.54,anchor=base] at (74.72,163.10) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.69pt}{a}};
\node[rotate=-5.27,anchor=base] at (83.10,164.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.69pt}{r}};
\node[rotate=-1.12,anchor=base] at (88.71,164.66) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.50pt}{t}};
\node[rotate=3.07,anchor=base] at (94.37,164.56) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{9.05pt}{h}};
\node[rotate=10.68,anchor=base] at (104.58,163.33) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.69pt}{s}};
\node[rotate=15.38,anchor=base] at (110.77,161.90) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{9.05pt}{h}};
\node[rotate=19.15,anchor=base] at (115.64,160.39) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.69pt}{a}};
\node[rotate=22.7,anchor=base] at (120.12,158.67) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{9.05pt}{d}};
\node[rotate=26.89,anchor=base] at (125.27,156.29) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.69pt}{o}};
\node[rotate=31.3,anchor=base] at (130.48,153.40) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{5.69pt}{w}};
\end{tikzpicture}}

I do not remember having found the author's rules for computing the \emph{sagittae} of the moon and the shadow in other writers; they can be proved in this way. Al-Battānī says that the sagitta LK of the shadow $= \frac{KA \times KN}{2\,SV}$. Let \emph{a} be the semidiameter of the shadow, \emph{c} the semidiameter of the moon, \emph{b} = VS the distance of the centers. This distance is divided by the common chord BC into two parts, SL = \emph{y} and LV = \emph{x}; so \emph{x} + \emph{y} = \emph{b}. Then Euclid's well-known theorem (II, 13) teaches that in the triangle SBV \LDisp{}{$\displaystyle a^{2} = b^{2} + c^{2} - 2b\cdot x$} \LDisp{}{$\displaystyle c^{2} = b^{2} + a^{2} - 2b\cdot y$}\noindent{}so \LDisp{}{$\displaystyle x = \frac{b^{2} - a^{2} + c^{2}}{2b}\,, \qquad y = \frac{b^{2} + a^{2} - c^{2}}{2b}\,.$}\noindent{}It is now easy to compute both sagittae, LK = \emph{a} − \emph{y} and LN = \emph{c} − \emph{x}. Substituting the values of the lines \emph{y} and \emph{x} just found: \LDisp{}{$\displaystyle LK = a - y = a - \frac{b^{2} + a^{2} - c^{2}}{2b} = \frac{2ab - b^{2} - a^{2} + c^{2}}{2b} =$} \LDisp{}{$\displaystyle = \frac{c^{2} - (a - b)^{2}}{2b} = \frac{1}{2b}\Bigl\{c + (b - a)\Bigr\}\Bigl\{c - (b - a)\Bigr\}\,,$}\noindent{}whence \LDisp{(\Gr{α})}{$\displaystyle LK = \text{sagitta of the shadow} = \frac{1}{2SV}\,KA \times KN.$}\noindent{}Similarly \LDisp{}{$\displaystyle LN = c - x = c - \frac{b^{2} - a^{2} + c^{2}}{2b} = \frac{2bc - b^{2} + a^{2} - c^{2}}{2b} =$} \LDisp{}{$\displaystyle = \frac{a^{2} - (b - c)^{2}}{2b} = \frac{1}{2b}\Bigl\{a + (b - c)\Bigr\}\Bigl\{a - (b - c)\Bigr\}\,,$} \LDisp{}{$\displaystyle LN = \text{sagitta of the lunar disc} = \frac{1}{2SV}\,ZN \times KN.$}

Al-Battānī proposes formula (\Gr{α}); he derives the sagitta of the lunar disc directly from the sagitta of the shadow, setting \LDisp{(\Gr{β})}{$\displaystyle LN = \text{sagitta of the lunar disc} = NK - LK =$} \LDisp{}{$\displaystyle = \text{corrected digits of the eclipse} - \text{sagitta of the shadow}.$}\noindent{}A truly most elegant solution.

Then al-Battānī computes the half-chord BL (\emph{the half common sine}), using the well-known rule $BL = \sqrt{NL \times LA}$: \LDisp{(\Gr{γ})}{$\displaystyle \text{half common sine} = \sqrt{\text{sag. lun. disc} \times (\text{digits of the lun. diam.} - \text{sag. lun. disc})}.$}\noindent{}He finds the area of the triangle BVC (\emph{the triangle of the moon}) by multiplying the half common sine BL into the distance LV; and this distance is LV = KV + LK = (semidiam. {☾} − corrected digits of the eclipse) + sagitta of the shadow\PrNote{1}{276}{The codex and Plato wrongly have «sagitta of the lunar disc» (p. 99, ll. 28–30).}. The area of the \emph{triangle of the shadow} BSC is computed in the same way. — This done, he derives \emph{the area of the arc of the moon}, that is, of the sector VBNC, by multiplying the semidiameter VN of the moon into the \emph{arc of the moon}, namely into the arc BN, taken from the tables with the help of the sine BL. Similarly, \emph{arc of the shadow} BK × semidiameter SK of the shadow = \emph{area of the arc of the shadow}. — Lastly \LDisp{(\Gr{δ})}{$\displaystyle (\text{area of the arc of}\ \MoonSym + \text{area of the arc of the shadow}) -$} \LDisp{}{$\displaystyle - (\text{triangle of}\ \MoonSym + \text{triangle of the shadow}) =$} \LDisp{}{$\displaystyle = \text{area of the covered part of the lunar disc},$}\noindent{}which is the area of the curvilinear figure NBKC. — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 44}{A44}{\Nal{277}}{On chapter 44}

\ComPar{A44a}{a}{\Go{la-n104}{pp. 104–106}.}{}

The computation of the \emph{apparent conjunction of the sun and the moon.}

[The relation between the apparent conjunction and the true conjunction in eclipses of the sun gives rise to two different problems. When the time of the apparent conjunction is known from direct observation of the eclipse, the epoch of the true conjunction is very easily derived. It is enough to compute the effect of the parallax at the time of the true conjunction; then the difference of the true longitudes of the sun and the moon will be found, and from this difference, the hourly synodic or relative motion being known, the time of the true conjunction will easily be deduced.

But when the time of the true conjunction is given, to deduce the apparent conjunction one must know the parallax at the time of the apparent conjunction, which time is itself unknown. So the problem cannot be solved directly, but only by approximations. Al-Battānī uses several successive approximate corrections, and proceeds in this way.

\LFig{\begin{tikzpicture}[x=1.0000pt,y=-1.0000pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (212.00,268.00);
\draw[line width=1.13pt] (24.24,260.57) -- (121.60,222.10);  % the ecliptic AB, from A to the ring S'
\draw[line width=1.13pt] (125.24,220.67) -- (200.80,190.81);  % the ecliptic AB, from the ring S' to B
\draw[line width=1.02pt] (63.78,68.65) -- (113.57,55.63);  % L'L2
\draw[line width=0.87pt] (63.78,68.65) -- (60.34,198.76);  % L'lambda'
\draw[line width=0.90pt] (113.57,55.63) -- (120.56,197.20);  % L2 lambda2
\draw[line width=0.93pt] (60.34,198.76) -- (120.56,197.20);  % lambda'lambda2
\draw[line width=1.22pt] (60.51,198.13) circle[radius=2.42];
\draw[line width=1.08pt] (120.31,196.80) circle[radius=2.04];
\draw[line width=0.86pt] (123.42,221.38) circle[radius=1.96];
\draw[line width=1.12pt] (140.77,214.53) circle[radius=1.99];
\fill[even odd rule] (55.20,250.70) -- (55.00,250.70) -- (54.96,250.58) -- (54.52,250.58) -- (54.48,250.46) -- (54.15,250.46) -- (54.12,250.34) -- (53.32,250.34) -- (53.29,250.46) -- (53.08,250.46) -- (53.04,250.58) -- (52.71,250.58) -- (52.68,250.70) -- (51.64,250.70) -- (51.60,250.58) -- (51.42,250.60) -- (49.71,251.30) -- (49.71,251.50) -- (49.80,251.50) -- (49.83,251.62) -- (50.04,251.62) -- (50.08,251.74) -- (50.40,251.74) -- (50.44,251.86) -- (50.64,251.86) -- (50.68,251.98) -- (50.80,252.01) -- (50.76,252.25) -- (50.56,252.25) -- (50.40,252.50) -- (50.20,252.50) -- (50.17,252.62) -- (49.96,252.62) -- (49.92,252.74) -- (49.60,252.74) -- (49.56,252.86) -- (49.36,252.86) -- (49.32,252.98) -- (49.12,252.98) -- (49.08,253.10) -- (48.64,253.10) -- (48.60,253.22) -- (48.40,253.22) -- (48.36,253.34) -- (48.15,253.34) -- (48.12,253.46) -- (47.92,253.46) -- (47.88,253.58) -- (47.68,253.58) -- (47.64,253.70) -- (47.20,253.70) -- (47.17,253.82) -- (46.83,253.82) -- (46.68,254.06) -- (46.48,254.06) -- (46.44,254.18) -- (46.24,254.18) -- (46.20,254.30) -- (46.00,254.30) -- (45.96,254.42) -- (45.76,254.42) -- (45.73,254.54) -- (45.27,254.54) -- (45.24,254.66) -- (44.92,254.66) -- (44.88,254.78) -- (44.56,254.78) -- (44.52,254.90) -- (44.32,254.90) -- (44.29,255.01) -- (44.08,255.01) -- (44.04,255.13) -- (43.71,255.13) -- (43.68,255.01) -- (43.48,255.01) -- (43.44,254.90) -- (42.76,254.90) -- (42.73,254.78) -- (42.52,254.78) -- (42.48,254.66) -- (42.27,254.66) -- (42.24,254.54) -- (41.80,254.54) -- (41.70,254.44) -- (41.10,254.68) -- (41.08,254.98) -- (40.96,255.01) -- (40.96,255.22) -- (40.83,255.25) -- (40.68,255.50) -- (40.48,255.50) -- (40.44,255.62) -- (40.12,255.62) -- (40.08,255.50) -- (39.27,255.50) -- (39.24,255.62) -- (39.04,255.62) -- (39.04,256.54) -- (37.83,256.58) -- (37.83,256.79) -- (37.71,256.82) -- (37.71,257.26) -- (37.92,257.26) -- (37.96,257.38) -- (38.29,257.38) -- (38.32,257.50) -- (38.44,257.54) -- (38.44,258.34) -- (38.52,258.34) -- (38.56,258.46) -- (39.12,258.46) -- (39.15,258.34) -- (39.40,258.37) -- (39.40,258.70) -- (39.27,258.74) -- (39.12,258.98) -- (39.04,258.98) -- (39.04,259.18) -- (38.80,259.34) -- (38.80,259.42) -- (38.92,259.46) -- (38.92,259.66) -- (39.00,259.66) -- (39.04,259.79) -- (39.24,259.79) -- (39.27,259.91) -- (39.36,259.91) -- (39.40,259.79) -- (39.60,259.79) -- (39.64,259.66) -- (39.85,259.66) -- (39.85,259.58) -- (39.96,259.54) -- (39.96,259.46) -- (40.08,259.42) -- (40.24,259.18) -- (40.44,259.18) -- (40.60,258.94) -- (40.92,258.94) -- (40.96,259.06) -- (41.76,259.06) -- (41.80,258.94) -- (42.00,258.94) -- (42.00,258.74) -- (42.12,258.70) -- (42.12,258.62) -- (42.24,258.58) -- (42.24,258.50) -- (42.36,258.46) -- (42.52,258.22) -- (42.73,258.22) -- (42.76,258.10) -- (43.32,258.10) -- (43.36,257.98) -- (43.56,257.98) -- (43.56,257.90) -- (43.68,257.86) -- (43.83,257.62) -- (43.92,257.62) -- (43.92,257.42) -- (44.17,257.26) -- (44.17,257.06) -- (44.29,257.03) -- (44.29,256.82) -- (44.40,256.79) -- (44.40,256.70) -- (44.29,256.66) -- (44.29,256.22) -- (44.17,256.18) -- (44.17,255.98) -- (44.29,255.94) -- (44.44,255.70) -- (44.76,255.70) -- (44.80,255.58) -- (45.12,255.58) -- (45.15,255.46) -- (45.36,255.46) -- (45.40,255.34) -- (45.60,255.34) -- (45.64,255.22) -- (46.08,255.22) -- (46.12,255.10) -- (46.32,255.10) -- (46.36,254.98) -- (46.68,254.98) -- (46.71,254.86) -- (47.04,254.86) -- (47.20,254.62) -- (47.40,254.62) -- (47.44,254.50) -- (47.76,254.50) -- (47.80,254.38) -- (48.00,254.38) -- (48.04,254.26) -- (48.36,254.26) -- (48.40,254.15) -- (48.73,254.15) -- (48.76,254.03) -- (48.96,254.03) -- (49.00,253.91) -- (49.20,253.91) -- (49.24,253.79) -- (49.68,253.79) -- (49.71,253.66) -- (49.92,253.66) -- (49.96,253.54) -- (50.40,253.54) -- (50.44,253.42) -- (50.88,253.42) -- (50.92,253.30) -- (51.24,253.30) -- (51.27,253.18) -- (51.52,253.22) -- (51.52,253.66) -- (51.27,253.82) -- (51.27,254.62) -- (51.36,254.62) -- (51.40,254.74) -- (52.08,254.74) -- (52.08,254.66) -- (52.20,254.62) -- (52.20,254.54) -- (52.32,254.50) -- (52.48,254.26) -- (52.56,254.26) -- (52.56,254.06) -- (52.68,254.03) -- (52.83,253.79) -- (52.92,253.79) -- (52.92,253.58) -- (53.04,253.54) -- (53.20,253.30) -- (53.29,253.30) -- (53.29,253.10) -- (53.40,253.06) -- (53.40,252.98) -- (53.52,252.94) -- (53.68,252.70) -- (53.88,252.70) -- (53.88,252.62) -- (54.00,252.58) -- (54.15,252.34) -- (54.24,252.34) -- (54.24,252.13) -- (54.36,252.10) -- (54.36,252.01) -- (54.48,251.98) -- (54.48,251.90) -- (54.60,251.86) -- (54.76,251.62) -- (54.96,251.62) -- (55.00,251.50) -- (55.20,251.50) -- (55.20,251.30) -- (55.32,251.26) -- (55.32,250.94) -- (55.20,250.91) -- cycle (43.48,256.46) -- (43.48,256.79) -- (43.24,256.94) -- (43.24,257.15) -- (43.12,257.18) -- (43.08,257.30) -- (42.52,257.30) -- (42.48,257.42) -- (42.15,257.42) -- (42.12,257.54) -- (41.92,257.54) -- (41.92,257.62) -- (41.80,257.66) -- (41.80,257.74) -- (41.68,257.78) -- (41.52,258.01) -- (41.20,258.01) -- (41.17,258.13) -- (40.60,258.13) -- (40.56,258.01) -- (40.32,257.98) -- (40.36,257.86) -- (40.56,257.86) -- (40.60,257.74) -- (40.80,257.74) -- (40.96,257.50) -- (41.29,257.50) -- (41.32,257.38) -- (41.52,257.38) -- (41.68,257.15) -- (41.88,257.15) -- (41.92,257.03) -- (42.24,257.03) -- (42.24,256.94) -- (42.36,256.91) -- (42.52,256.66) -- (42.73,256.66) -- (42.76,256.54) -- (42.96,256.54) -- (43.00,256.42) -- cycle (40.08,256.46) -- (40.68,256.42) -- (40.71,256.54) -- (40.12,256.58) -- cycle (42.00,255.74) -- (42.12,255.70) -- (42.15,255.58) -- (42.48,255.58) -- (42.52,255.94) -- (42.15,255.98) -- cycle;  % the arrow, part 1
\draw[line width=1.00pt,line cap=round] (65.64,12.25)--(65.61,14.38) (65.52,17.67)--(65.42,19.58) (65.23,23.43)--(65.21,24.72) (65.11,28.37)--(65.08,29.90) (64.88,33.60)--(64.85,35.00) (64.70,38.56)--(64.62,41.41) (64.49,44.81)--(64.46,46.46) (64.25,50.33)--(64.26,52.69);
\draw[line width=1.00pt,line cap=round] (64.09,56.42)--(64.01,59.03) (63.93,61.69)--(63.83,64.06) (63.66,68.69)--(63.74,66.42);
\draw[line width=1.00pt,line cap=round] (111.85,13.97)--(111.97,15.05) (112.26,17.49)--(112.34,19.75) (112.39,22.23)--(112.51,24.72) (112.61,27.95)--(112.61,30.19) (112.69,33.39)--(112.75,36.23) (112.84,40.05)--(112.97,41.60) (113.31,44.83)--(113.13,46.98) (113.33,49.99)--(113.46,52.97);
\draw[line width=1.00pt,line cap=round] (63.76,69.54)--(64.54,71.53) (65.08,73.04)--(66.32,76.01) (67.19,78.58)--(68.24,81.00) (69.59,84.32)--(70.20,85.74) (71.60,89.14)--(72.49,91.73) (73.98,95.50)--(74.66,97.29) (76.18,100.92)--(77.02,103.18) (78.41,106.79)--(79.02,108.38);
\draw[line width=1.00pt,line cap=round] (80.51,112.08)--(81.20,113.66) (82.44,116.75)--(82.81,117.76) (84.57,122.22)--(85.09,123.65) (86.32,126.70)--(87.03,128.61) (88.11,131.41)--(88.52,132.53) (90.06,136.43)--(91.12,138.90) (92.61,142.79)--(93.11,144.24) (94.59,148.13)--(95.25,150.08);
\draw[line width=1.00pt,line cap=round] (96.28,152.48)--(97.52,155.45) (99.02,159.30)--(99.52,160.74) (100.98,164.04)--(101.21,165.06) (102.81,168.86)--(103.29,170.35) (104.75,173.84)--(105.36,175.26) (106.64,178.46)--(107.41,180.34) (108.72,183.72)--(109.55,185.94) (110.75,189.12)--(111.44,190.70);
\draw[line width=1.00pt,line cap=round] (112.43,193.44)--(113.12,195.02) (114.06,197.37)--(114.82,199.29) (115.85,201.83)--(116.46,203.42) (117.64,206.47)--(118.29,207.82) (119.61,211.24)--(119.99,212.36) (121.20,215.30)--(121.87,216.87) (122.77,219.49)--(123.83,222.19);
\draw[line width=1.00pt,line cap=round] (113.94,56.67)--(115.28,60.12) (116.48,62.61)--(117.07,64.22) (117.92,66.71)--(118.40,68.20) (119.35,70.92)--(120.16,72.83) (121.32,75.48)--(121.63,76.42) (122.59,79.20)--(123.48,81.26) (124.76,84.45)--(125.35,86.06) (126.28,88.23)--(126.71,89.46);
\draw[line width=1.00pt,line cap=round] (128.20,93.29)--(128.65,94.75) (130.00,98.45)--(130.08,98.51) (131.13,101.42)--(131.41,102.38) (132.64,105.37)--(133.63,108.05) (134.78,110.76)--(135.59,112.52) (136.88,115.98)--(137.39,117.22) (138.60,120.32)--(138.95,121.27) (140.14,124.16)--(140.58,125.29);
\draw[line width=1.00pt,line cap=round] (141.83,128.72)--(142.28,129.99) (143.52,133.15)--(143.94,134.09) (144.99,137.05)--(145.40,138.17) (146.62,141.16)--(147.48,143.34) (148.44,145.89)--(149.52,148.24) (150.34,150.72)--(151.18,152.98) (152.57,156.61)--(153.22,158.33) (154.67,161.60)--(155.28,163.02);
\draw[line width=1.00pt,line cap=round] (156.30,165.92)--(157.01,167.61) (158.12,170.70)--(158.63,171.94) (159.81,175.19)--(160.36,176.36) (161.75,180.44)--(162.43,181.78) (163.86,185.87)--(164.70,187.73) (165.94,190.68)--(166.78,192.94) (168.34,196.57)--(168.96,197.95) (170.55,202.76)--(169.69,200.56);
\draw[line width=1.00pt,line cap=round] (62.93,203.92)--(63.66,205.54) (64.58,207.71)--(65.23,209.35) (66.34,212.04)--(67.18,214.30) (68.09,216.70)--(68.98,218.89) (70.03,221.70)--(70.15,221.85) (71.07,224.28)--(72.01,226.70) (73.04,229.06)--(73.93,231.65) (74.83,233.83)--(75.58,235.77);
\draw[line width=1.00pt,line cap=round] (77.15,239.67)--(76.32,237.57);
\draw[line width=1.00pt,line cap=round] (123.12,202.52)--(123.84,204.33) (125.27,207.72)--(125.96,209.30) (127.38,212.72)--(128.09,214.41) (129.72,215.20)--(129.67,215.68) (129.94,218.81)--(129.15,216.94);
\node at (71.51,10.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{6.84pt}{Z}};
\node at (75.10,11.05) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.05pt}{9.63pt}{′}};
\node at (117.83,11.34) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.88pt}{7.08pt}{Z}};
\node at (124.57,9.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{3.48pt}{2}};
\node at (119.28,53.94) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.03pt}{8.27pt}{L}};
\node at (124.57,49.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{3.96pt}{2}};
\node at (55.27,67.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{7.79pt}{L}};
\node at (58.22,67.56) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.85pt}{10.08pt}{′}};
\node at (50.45,197.82) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.16pt}{7.64pt}{λ}};
\node at (55.26,197.75) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.65pt}{15.58pt}{′}};
\node at (127.93,192.96) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.56pt}{7.99pt}{λ}};
\node at (132.97,187.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.37pt}{3.84pt}{2}};
\node at (132.64,212.58) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.29pt}{6.90pt}{σ}};
\node at (138.87,207.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.12pt}{3.24pt}{2}};
\node at (145.93,219.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.59pt}{7.57pt}{S}};
\node at (150.95,214.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.62pt}{3.48pt}{2}};
\node at (123.28,229.26) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.98pt}{6.97pt}{S}};
\node at (126.47,228.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{1.83pt}{8.71pt}{′}};
\node at (172.88,208.38) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.36pt}{8.27pt}{Σ}};
\node at (198.73,184.92) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.83pt}{7.90pt}{B}};
\node at (78.49,244.62) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.85pt}{8.07pt}{σ}};
\node at (83.15,242.66) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{2.44pt}{9.17pt}{′}};
\node at (22.12,255.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.01pt}{8.02pt}{A}};
\node[rotate=21.56] at (44.30,246.05) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.82pt}{ecliptic}};
\end{tikzpicture}}

Let AB be the ecliptic in the region of the celestial sphere in which the sun and the moon stand at the time of the eclipse; at the time of the true conjunction (such, that is, as it would be seen from the center of the earth, and as it is deduced from the astronomical tables) let L′ be the true place of the moon, S′ the true place of the sun, L′S′ perpendicular to AB. Let L′Z′ be the direction of the vertical circle of the moon at the same moment; because of the parallax in altitude the moon will appear to the observer not at L′ but at \Gr{λ}′. If the perpendicular \Gr{λ}′\Gr{σ}′ is drawn from \Gr{λ}′, the arc of the ecliptic S′\Gr{σ}′ will plainly be what al-Battānī calls \emph{the first parallax} [in longitude], namely the difference of longitude that is actually observed between the sun S′ and the moon \Gr{λ}′ at the time of the true conjunction; we shall call this moment of time \Gr{ϑ}.

In the case that the figure represents, the moon is to the west of the nonagesimal (or of the degree that is 90° from the ascendant); and since the moon on the ecliptic is behind the sun (that is, \Gr{σ}′ is behind S′), it will need some time to reach the longitude of the sun. This space of time is what we must find.

If the effect of the parallax in longitude always remained one and the same, it would be enough to divide the arc S′\Gr{σ}′ by the relative hourly motion of the two luminaries; the time sought would come out. But the parallax changes quickly; and since the interval between the true and the apparent conjunction can sometimes reach nearly two hours, we cannot even suppose that it changes uniformly. So if, as al-Battānī bids, we take the parallax in longitude S′\Gr{σ}′ and divide it by the relative hourly motion\footnote{Al-Battānī divides the first parallax by the unequal hourly motion of the moon itself (p. 104, ll. 21–22; p. 110, ll. 11–12), and only the second by the gain of the moon on the sun (p. 104, ll. 29–30); adding the minutes of the first parallax to the place of the moon then gives the place of the moon at \Gr{ϑ} + \Gr{ε}′. In either way \Gr{ε}′ is only the first approximation, which the second corrects.}, we do not find the time by which the apparent conjunction is retarded with respect to the true, but only a quantity near that time. Let \Gr{ε}′ be this time close to the true one, namely, as al-Battānī says, \emph{the hours of the first parallax}. Let it be added to the time \Gr{ϑ}; there will come out the first approximation to the problem and to the time sought, namely \Gr{ϑ} + \Gr{ε}′.

\Nal{278}Then let the arc S′\Gr{σ}′ be added to the longitude of the moon, to the anomaly and to the argument of latitude; that is, let the moon be supposed to have advanced in its celestial orbit from L′ to L², running the arc L′L² = S′\Gr{σ}′. For the corrected time \Gr{ϑ} + \Gr{ε}′ let the ascendant be determined again; and with the new place L² of the moon let the parallax in altitude L²\Gr{λ}² be computed anew; \Gr{λ}² will be the place where the moon is seen at the time \Gr{ϑ} + \Gr{ε}′. The parallax in longitude (al-Battānī's \emph{second parallax}) will be \Gr{Σσ}², determined by the perpendiculars drawn from L² and \Gr{λ}² to the ecliptic. Let S² be the place of the sun at the time \Gr{ϑ} + \Gr{ε}′. If S² and \Gr{σ}² coincided, the problem would be solved. Otherwise a new correction must be applied to the time \Gr{ϑ} + \Gr{ε}′ to give the time of the apparent conjunction; likewise the \emph{second parallax} must be corrected again, although it is always much nearer the truth than the first parallax.

So, al-Battānī says, if we divide the \emph{second parallax} by the relative hourly motion of the two luminaries, we shall find a correction \Gr{ε}² of the time better than the correction \Gr{ε}′. He calls this \Gr{ε}² \emph{the hours of the second parallax}. For the new, more exact time \Gr{ϑ} + \Gr{ε}² let the ascendant, the midheaven, the place of the moon and the anomaly of the moon be found again; from them let a new parallax (\emph{the third parallax}) be deduced. If this is equal to the second, the problem will be solved, and the time \Gr{ϑ} + \Gr{ε}² will give the time of the apparent conjunction; for then we shall know most certainly that the second and the third parallax are exactly equal to the difference of the true longitudes of the sun and the moon, so that the apparent longitudes of the luminaries are equal to each other.

But from this al-Battānī concludes certain \emph{false} things, printed in italics on p. 104, ll. 41–42, p. 105, ll. 1–3, 24–25, 34, p. 110, ll. 25–26. For he says: If the third parallax is equal to the second, the apparent longitudes of the two luminaries are also equal. So if the third parallax differs from the second by some quantity, the corresponding apparent longitudes of the sun and the moon differ from each other by the same quantity; that is, by that quantity the third parallax must exceed the difference of the true longitudes of the moon and the sun. — This is not true\footnote{Al-Battānī's statement holds. The time \Gr{ε}² is the second parallax divided by the relative hourly motion, so that at \Gr{ϑ} + \Gr{ε}² the true longitudes of the moon and the sun differ by the second parallax, as Schiaparelli says just above; the apparent longitudes then differ by the difference of the second and the third parallax, whether this is nothing or not. That difference is therefore the \Gr{Δ} that remains, and al-Battānī's use of it below is right. The translation of al-Battānī's chapter has the same note.}; for from the fact that two differences are equal to each other when they are nothing, it by no means follows that they are also equal when they are not nothing.

Let \Gr{Δ} be the difference of the apparent longitudes, which remains to be found by applying the third parallax to the true longitude of the moon: we must reduce this residual difference to nothing by correcting the time \Gr{ϑ} + \Gr{ε}² somewhat again. It is enough to compute the speed of the apparent relative motion of the sun and the moon in longitude; let \Gr{Δ} be divided by this speed, and the time of the apparent conjunction will come out. — For the quantity \Gr{Δ} al-Battānī wrongly uses \emph{the difference between the second and the third parallax}. With this \emph{error} excepted, al-Battānī's computation is true, and is explained in this way:

The apparent relative hourly motion of the moon and the sun is deduced from the true relative hourly motion that the tables give (\emph{the gain of the moon on the sun}, as the Arabs say) by subtracting from it (and never \emph{adding} to it\footnote{Al-Battānī's text subtracts the sixfold difference of the parallaxes from the gain of the moon when the third parallax exceeds the second, and adds it when the third is the smaller (p. 105, ll. 23–24 and 33–34).}) the hourly variation of the parallax, taken absolutely, without distinction of sign. If this were uniform, that is, proportional to the variation of the hour angle, the variation of the parallax answering to a minute of time would very easily be found by dividing the difference between two parallaxes found by the minutes of time elapsed from the one to the other. But the variation changes so rapidly that it cannot be considered uniform even within the space of one hour; so the computation cannot be made for so long an interval of time. One must use at least one further approximation, namely determine at least the second parallax and the time \Gr{ϑ} + \Gr{ε}′ that answers to it. The error of this time will then be a small fraction of an hour, in which the variation of the parallax may be thought uniform, and so too the apparent relative motion in longitude. Better still if we compute the third parallax and the time \Gr{ϑ} + \Gr{ε}² that answers to it. — The problem now is to find the hourly speed of the apparent relative motion in the short interval of time needed to reduce the residual difference \Gr{Δ} of the apparent longitudes to nothing.

\Nal{279}Al-Battānī, p. 105, ll. 6–24, lays down that the short interval of time in which the variation of the parallax may be considered uniform cannot exceed 1/6 of an hour, or 10\textsuperscript{\itshape m} of hour angle in time. Of the two parallaxes that must be used, one is already known, and answers to the hour angle \Gr{ϑ} + \Gr{ε}², as we have just seen. The author distinguishes two cases:

1. If the hour angle, or time, \Gr{ϑ} + \Gr{ε}² differs from the nearest whole hour by more than 1/6 of an hour, we must compute a new parallax directly for the time \Gr{ϑ} + \Gr{ε}² + 1/6 or \Gr{ϑ} + \Gr{ε}² − 1/6. The difference of the two parallaxes will be the parallactic variation in 1/6 of an hour; multiplying it by 6 we shall find the hourly parallactic motion, which must be subtracted from the «gain of the moon» (the relative hourly motion in true longitude) to give al-Battānī's «\emph{corrected motion}», that is, the apparent relative hourly motion of the two luminaries in longitude. — We cannot use Theon's tables, because the nearest datum in these tables answers to an interval greater than 1/6 of an hour from the hour angle \Gr{ϑ} + \Gr{ε}².

2. But if the fraction of an hour in the time \Gr{ϑ} + \Gr{ε}² is less than 1/6 or greater than 5/6 (for example 1/8, 1/10 … or 7/8, 9/10 …), we can make the computation shorter by using the nearest whole hour, that is, taking 1/8, 1/10 … as the interval. The limits of the interval will then be the hour angle \Gr{ϑ} + \Gr{ε}², whose parallax is already known, and the hour angle of whole hours, whose parallax is given in Theon's tables. In this way some labor is avoided. — Plainly such an advantage cannot be had unless an interval of 1/8, 1/10 … of an hour is taken; the interval of 1/6 must be avoided, for it leads beyond the whole hour. — The «\emph{corrected motion}» will be computed as before.

Al-Battānī then rightly observes that the parallax in longitude decreases with the time and the hour angle if the moon is between the ascendant and the nonagesimal, and increases if the moon is found between the nonagesimal and the descendant. In the first case he teaches (ll. 27–33) to \emph{subtract} 1/6 of an hour from \Gr{ϑ} + \Gr{ε}², to make the interval between the hour angles \Gr{ϑ} + \Gr{ε}² and \Gr{ϑ} + \Gr{ε}² − 1/6; in the second case to \emph{add} 1/6 of an hour, so that the interval between the hour angles \Gr{ϑ} + \Gr{ε}² and \Gr{ϑ} + \Gr{ε}² + 1/6 results. This precept ensures that the new auxiliary parallax is always greater than the parallax of the angle \Gr{ϑ} + \Gr{ε}². A thing \emph{useful} for avoiding errors of sign, but not \emph{necessary}; above all since the precept concerns case 1 only, not case 2.

Lastly, let the residual difference \Gr{Δ} of the apparent longitudes of the sun and the moon be divided by the \emph{corrected motion}; there will come out a small time \Gr{τ}, which must be added to or subtracted from the approximate time \Gr{ϑ} + \Gr{ε}², according as the moon at that time \Gr{ϑ} + \Gr{ε}² followed or preceded the sun in longitude. There will result \emph{the required time of the apparent conjunction}.

All the author's precepts can be set out briefly in this way. For the given time \Gr{ϑ} of the true conjunction let the first parallax be computed and divided by the «gain of the moon»; there will come out the time \Gr{ε}′, which will give the first approximation \Gr{ϑ} + \Gr{ε}′. For this new time \Gr{ϑ} + \Gr{ε}′ let the longitudes of the sun and the moon, the anomaly of the moon and the ascendant be computed again; from them let a new parallax be deduced, which, divided by the gain of the moon, will give the time \Gr{ε}²; hence the second approximation \Gr{ϑ} + \Gr{ε}². For this third time let the longitudes of the sun and the moon, the anomaly of the moon and the ascendant be computed anew; from them let the third parallax be found. Let it be added to the true longitude of the moon; the apparent longitude of the moon will come out. If this is equal to the apparent longitude of the sun, the problem will be solved. If a difference ± \Gr{Δ} remains, let the apparent relative hourly motion of the sun and the moon (the «corrected motion») be computed as we taught above; let \Gr{Δ} be divided by it; let the time that comes out of the division be applied, according to its sign, to \Gr{ϑ} + \Gr{ε}²; the time of the apparent conjunction will come out. — Schiaparelli.]

The way in which al-Battānī works differs somewhat from that of older writers. It is worth reporting what al-Khāzinī relates in \emph{al-Zīj al-Sanjarī}, ff. 80r–81r (treatise VIII, part II, ch. II, «on correcting the hours of the middle of the eclipse»).

«\emph{The first method}, according to Ptolemy. — He says: \Nal{280}Let us find the distance of the hours of the true conjunction from noon, the altitude of the moon, and the parallax of the moon in the circle of altitude. From this parallax let us subtract the parallax of the sun; there remains the apparent parallax. With these true hours let us find the angle of longitude, and from it the parallax in longitude, which we shall call \emph{the first parallax}. Let us divide it by the true gain of the moon: there will come out \emph{the hours of the first parallax}, which we shall subtract from the hours of the true conjunction if the moon is less than 90° from the ascendant, and otherwise add. There will result \emph{the hours of the second conjunction}. Again with these hours let us find the altitude of the moon, the apparent parallax, the angle of longitude and the parallax in longitude, which we shall call \emph{the second parallax}. If it is equal to the first parallax, the hours of the second conjunction will be the very hours of the middle of the eclipse; if different, we shall need to correct it. The correction is this: let us find the difference between those two parallaxes; then, by solving the proportion \LDisp{}{$\displaystyle \text{unknown quantity} : \text{difference} = \text{difference} : \text{smaller parallax},$}\noindent{}that is, by dividing the square of the difference by the smaller parallax, we shall find the unknown quantity (\emph{al-juzʾ al-majhūl}). Let us add this to the difference if the second parallax is greater than the first, or subtract it from the difference if the first is the greater; there will come out the corrected difference, which, added to the first parallax in longitude, will make \emph{the corrected parallax}. Let us divide this by the true gain of the moon; there will come out \emph{the hours of the apparent parallax}. Let us subtract them from the hours of the true conjunction if the moon is less than 90° from the ascendant, otherwise add them; there will result \emph{the corrected, exact (murattaba) hours of the middle of the eclipse}. — For these let us determine the true places of both luminaries and of the node, the anomaly of the moon, the altitude of the moon, the lunar parallax in latitude and its side; from the apparent place of the moon and the node we shall find the true latitude of the moon, and shall obtain its corrected latitude.

«\emph{The second method}, received from tradition (\emph{ʿamaluhu mursalan}). — Thābit\PrNote{1}{280}{He died in 288 H, 901; Suter, pp. 34–38, no. 66.}, the authors of the \emph{Tested Tables}\PrNote{2}{280}{Which the astronomers of the caliph al-Maʾmūn compiled.} and the Indians say: Let us find the distance of the hours of the true conjunction from noon, and the parallax of the moon in longitude; let us divide the parallax by the true gain of the moon, and \emph{the hours of the first parallax} will come out. If the moon is less than 90° from the ascendant, let us subtract them from the hours of the true conjunction to give \emph{the hours of the second conjunction}; likewise let us subtract the first parallax in longitude from the degree of the conjunction, and \emph{the apparent place of the moon} will result. If, on the other hand, the moon is more than 90° from the ascendant, we shall add the hours of the first parallax to the hours of the true conjunction to give \emph{the hours of the second conjunction}, and add the first parallax to the degree of the conjunction to give \emph{the apparent place of the moon}. — Then, using these hours, let us compute the parallax in longitude again; if it is equal to the first parallax, the hours of the second conjunction will be the very hours of the middle of the eclipse, and the apparent moon will be the moon of the middle of the eclipse. But if those two parallaxes are different, let us divide the second by the true gain of the moon; \emph{the hours of the second parallax} will come out. Let us add them to the hours of the true conjunction, and the parallax to the degree of the conjunction, or subtract, as we said above. \emph{The hours of the third conjunction} will result. If this is equal to the second, it will be what is sought; if different, we shall compute the hours of the conjunction a fourth and a fifth time, and shall not cease to repeat the computations in this way many times until we have found a number equal to the preceding number. The hours that come out last will be \emph{the hours of the middle of the eclipse}, and the apparent moon will be the one that was sought.

«\emph{The third method}, according to al-Battānī. — He says: Let us take the distance between the hours of the true conjunction and noon, and find the corrected parallax in longitude, which will be \emph{the first parallax}. \Nal{281}Let us divide it by the true gain of the moon; \emph{the hours of the first parallax} will come out. If the moon is less than 90° from the ascendant, we shall subtract them from the hours of the true conjunction, and the first parallax from the degree [of the same conjunction]; if it is more than 90° away, we shall add both; \emph{the hours of the second conjunction} and \emph{the apparent place of the moon} will come out. With these quantities let us find the parallax in longitude again; then let us work as above, dividing it by the gain of the moon and then using addition and subtraction. If the second parallax itself is equal to the first, and \emph{the hours of the third conjunction} equal to the hours of the second, these hours will be those of the middle of the eclipse, and the apparent moon will be the one that was sought. But if the second parallax is different from the first, let us divide the difference between them\PrNote{1}{281}{Al-Battānī's error, on which see p. 278. For brevity al-Khāzinī considers the simpler case, namely when the first approximation \Gr{ϑ} + \Gr{ε}′ suffices. [\emph{Translator:} See the translator's note on p. 278: the difference of the parallaxes is the right quantity.]} by the gain \emph{apparent at that hour}\PrNote{2}{281}{Al-Battānī, p. 105, ll. 23 and 33.}, \emph{and not by the true gain} (\AR{وقسمناه على السبق المرئي لتلك الساعة خاصة دون سبقه الحقيقي}); what comes out will be a fraction of an hour. If the second parallax is greater than the first, we shall add the fraction to the hours of the second parallax so that they become \emph{corrected}; but if the second is less than the first parallax, we shall subtract the fraction, and shall find \emph{the corrected hours}. Then, if the degree of the conjunction is less than 90° from the ascendant, we shall subtract these corrected hours from the hours of the true conjunction; if the distance is greater than 90°, we shall add the corrected hours. What results from the subtraction or addition will be \emph{the hours of the middle of the eclipse}. — Then let us multiply these corrected hours into the motions of the sun, the moon, the node and the anomaly of the moon; let us add the products to the corresponding places at the time of the conjunction if the corrected hours were additive, or subtract them if the hours were subtractive, except only for the node, with which one must work the other way round\PrNote{3}{281}{Al-Battānī, p. 106, ll. 7–11, does not have this precept explicitly; but it is easily understood, for the motion of the node is retrograde.}. \emph{The exact places} (\emph{al-murattaba}) will come out».

Ḥabash, ff. 133r–134v, follows Ptolemy's method.

\ComPar{A44b}{b}{\Go{la-n106}{p. 106, ll. 22–26}.}{}

\emph{The apparent latitudes} within which the moon must be for an eclipse of the sun to occur.

[These limits of latitude are wholly false in the codex; much better in Plato. For of these limits \LDisp{}{$\displaystyle \text{the greatest} = \text{greatest semidiam.}\ \SunSym + \text{greatest semidiam.}\ \MoonSym = \tfrac{1}{2}\,(33'\,40'' + 35'\,20'') = 34'\,30''$} \LDisp{}{$\displaystyle \text{the least} = \text{least semidiam.}\ \SunSym + \text{least semidiam.}\ \MoonSym = \tfrac{1}{2}\,(31'\,20'' + 29'\,30'') = 30'\,25''.$}\noindent{}Al-Battānī's diameters of the sun and the moon are on p. 58. — Schiaparelli.]

The \emph{Alfonsine Tables} set out this passage more fully: «So al-Battānī's rule on the necessity of an eclipse of the sun is this: let the semidiameter of the sun and the semidiameter of the moon be found at the time of the most true conjunction, and let them be joined together. And for the same time let the apparent latitude of the moon be found. Then, if the apparent latitude of the moon is equal to the sum of the semidiameters of the sun and the moon, the moon will pass close to the sun and the sun will not be eclipsed. And if the latitude of the moon is greater, an eclipse of the sun cannot happen. But if the latitude is less than the sum of the semidiameters, an eclipse of the sun necessarily takes place» (\emph{Tabulae astronomicae Divi Alphonsi Regis Romanorum et Castellae, nuper quam diligentissime cum additionibus emendatae}, Venice 1518, fol. 19r, prop. XXXII).

\ComPar{A44c}{c}{\Go{la-n106}{p. 106, ll. 31–33}.}{}

[«\emph{If you prefer to find this by computation} …». — This whole passage, printed in italics, has plainly been substituted for another, lost one by an unskilled man. \Nal{282}Another method of computing the apparent diameter of the sun should have been explained, but what is now read in the codex and in Plato has nothing to do with it. What there was in al-Battānī's true text, and what the new method was, can perhaps be conjectured from p. 58, l. 31 ff., where the author observes that the apparent diameters of the sun are proportional to the speed of its hourly motion in the zodiac. This motion is in the small table of vol. II, p. 88. So the rule was this: «Multiply the least apparent diameter of the sun (31′ 20″) into the unequal hourly motion of the sun that answers to the given anomaly of the sun; divide the product by the least hourly motion, 2′ 23″». — Schiaparelli.]

\setcounter{footnote}{0}\ComHead{On chapter 47}{A47}{}{On chapter 47}

\ComPar{A47a}{a}{\Go{la-n115}{p. 115, ll. 15} and 19.}{}

«\emph{The column of the northern latitude, called afījiyūn of the north} … \emph{The column of the southern latitude, called ferījiyūn of the south}». — Plato: «\emph{effregion septentrionalis}», «\emph{effregio meridiana}»; likewise in the table of the latitudes of the superior planets, vol. II, p. 140, which is taken from the \emph{Almagest}, ed. Halma vol. II, pp. 412–13, one reads written in the margin of the last column: \AR{افيثخون هو الشمال فرنجيون هو الجنوب}, «\Gr{ἀπόγειον} is the north, \Gr{περίγειον} the south». How these Greek words belong to the sides of the latitudes of the superior planets is not clear at first sight. In Ptolemy's table the column of the northern latitude is headed \Gr{βόρειον πέρας}, «northern limit», the column of the southern latitude \Gr{νότιον πέρας}, «southern limit». But in the Latin version of the Almagest that Gerard of Cremona made from the Arabic\PrNote{1}{282}{\emph{Almagestum Cl. Ptolemei Pheludiensis Alexandrini astronomorum principis; opus ingens ac nobile omnes celorum motus continens Felicibus astris eat in lucem ductu Petri Liechtenstein}, Venice 1515, f. 149r. — Gerard lived in the years 1114–1187.}, the first column is headed «\emph{Efegion–Septentrio}», the second «\emph{Efregion–Meridies}». Al-Battānī, then, borrowed these from the Arabic copies of the Almagest. I think that such names arose from the fact that in Ptolemy's system the latitude of the three superior planets becomes northern whenever the center of the epicycle is in that segment of the eccentric in which the apogee of the eccentric is found, and southern when it is in the one in which the perigee is.

I find the same Greek words, much disfigured in Arabic script, in al-Khāzinī, \emph{al-Zīj al-Sanjarī}, but in a sense contrary to al-Battānī's usage. For (Vatican codex, f. 167 for Saturn, 178 for Jupiter, 176 for Mars) in the tables of the latitudes of the superior planets he always has these headings: \AR{افرنجٮون زحل وهو صاعد في الشمال}, «\Gr{περίγειον} of Saturn [or of Jupiter, or of Mars], and it [is] ascending on the northern side»; \AR{افحٮون زحل وهو هابط في الجنوب}, «\Gr{ἀπόγειον} of Saturn, and it [is] descending on the southern side».

From Plato's version, I think, these words crept into the book of Johannes Schöner\PrNote{2}{282}{Born in the village of Karlstadt near Würzburg in 1477, died at Nuremberg in 1547.} entitled \emph{Tabulae resolutae astronomicae} (Wittenberg 1587). For there, p. 27, I find this: «and what you have found of northern or southern latitude in the common angle you will note outside with its part of latitude, either the northern, which is called \emph{efregion septentrionale}, or the southern, which is named \emph{efregion meridionale}, as the titles at the heads of the tables advise». So in the tables of the latitudes of the superior planets the column of the northern latitude is headed «\emph{effregion septentrionale}», that of the southern latitude «\emph{effregion meridionale}».

\ComPar{A47b}{b}{\Go{la-n116}{p. 116, l. 24}.}{\Nal{283}}

I. — «\emph{Because of their swift course about the sun}». — Likewise below, p. 117, l. 11. The inferior planets are called by Plato the Athenian \Gr{ἰσοδρόμοι ἡλίῳ}, «equalling the course of the sun»; by Ptolemy, IX, 1 (ed. Halma vol. II, p. 115, where the translation is not good), \Gr{περὶ αὐτὸν ἀεὶ φερόμενοι}, «always carried about it [namely the sun]». G. Schiaparelli, \emph{I precursori di Copernico nell’antichità}, Milan 1873, has shown most learnedly that by these and similar expressions of the Greek and Latin writers only the apparent motion of Venus and Mercury about the sun, to the right and to the left, is meant. See also Hultzsch, s. v. \emph{Astronomie}, in Pauly–Wissowa, \emph{Real-Encyclopädie der classischen Altertumswissenschaft}, vol. II, col. 1859. Likewise in the thirteenth century al-Qazwīnī, \emph{Cosmography}, treatise I, ch. III (vol. I, p. 34 in the Cairo edition of 1311 H), says that Mercury «has many retrogradations and advances, and revolves \emph{about} the sun, \AR{يدور حول الشمس}».

II. — Ibn Yūnus writes in his introduction (Caussin p. 70): «[Among the errors] are also those that befell Muḥammad ibn Jābir ibn Sinān al-Battānī in particular in [fixing] the side\PrNote{1}{283}{Caussin: «s’est trompé sur la latitude» («was mistaken about the latitude»); he did not recognize the technical meaning of the word \AR{جهة}, and so wrongly rendered \AR{في جهة}, «on the side», as «as regards, as concerns».} of the latitude of Mercury». I find no error; the precepts of pp. 115–16 and the tables do not differ from what Ptolemy has. Perhaps Ibn Yūnus had in his hands a copy of al-Battānī's work that was faulty in this place, as the Escorial codex itself is (though not Plato), p. 116.

\setcounter{footnote}{0}\ComHead{On chapter 48}{A48}{}{On chapter 48}

\ComPar{A48a}{a}{\Go{la-n117}{p. 117, ll. 28–29}.}{}

\emph{The «equatorial» arcs of the appearances} of the planets.

That according to al-Battānī these are truly arcs of the \emph{equator} is plain also from the following precepts, where the arcs are said to be compared with the arc of right ascension («the times of the settings or of the ascensions») that answers to the difference of longitude between the sun and the given planet. The same appears from the end of chapter XLIX, p. 120.

Ptolemy, on the other hand, chose arcs of the \emph{ecliptic}, that is, the difference of longitude itself\PrNote{2}{283}{In \emph{Almag.} XIII, 7 (ed. Halma vol. II, pp. 420–2) he also computed the least depression of the sun below the horizon needed for these heliacal risings and settings of the planets to be possible; he found 11° for Saturn, 10° for Jupiter, 11 1/2° for Mars, 5° for Venus and 10° for Mercury. See R. Wolf, \emph{Handbuch der Astronomie}, Zürich 1890–93, vol. I, pp. 423–24, § 191, \emph{c}, who strangely confesses that he did not find these numbers in the Almagest; what is missing in the Almagest is the amounts of the arcs of the fixed stars (see note \emph{b} on ch. XLIX).}: «From this consideration of the observations of the risings of the planets we have found that near (\Gr{περί}) the beginning of Cancer, in general (\Gr{ὡς ἐπίπαν}), Saturn appears (\Gr{ἀνατέλλει}) when it is 14° from the true sun, Jupiter 12 1/2° + 1/4°, Mars 14 1/2°, Venus in the evening 5 2/3°, Mercury in the evening 11 1/2°» (\emph{Almag.} XIII, 7, ed. Halma vol. II, pp. 418–19). But since Ptolemy had determined these limits of the appearances near the beginning of Cancer, where the equator and the ecliptic are nearly parallel and the right ascensions differ little from the corresponding arcs of the zodiac, al-Battānī could transfer Ptolemy's limiting numbers to the equator without perceptible error.

\Nal{284}Al-Battānī rightly preferred to compute the elements of the computation in arcs of the equator; for if they were arcs of the ecliptic, they would change not a little in the same clime in different parts of the year, because of the varying inclination of the ecliptic to the horizon\PrNote{1}{284}{[It must be noted, however, that those arcs, of the equator as well as of the ecliptic, are different for different latitudes of the earth. — Schiaparelli.]}.

Only on p. 118, ll. 14–28, does al-Battānī count the arc of seeing on the \emph{ecliptic}; for there he explains the use of the tables of the appearances and disappearances of the planets (vol. II, pp. 142–43), which he constructed for the latitude 36° 0′ of the city of al-Raqqa, after the model of Ptolemy's tables, for the use of those who wish to avoid direct computation (which is, however, better).

Ḥabash, ff. 67v–70v (the tables ff. 73r–76v), and Ulugh Beg, p. 142 of the text, 192 of the translation, always consider arcs of the ecliptic. — Barhebraeus, pp. 79–80 of the text, speaks after Ptolemy of the depression of the sun below the horizon (which is counted on the vertical circle of the sun). The Indians, like al-Battānī, fixed the limits of the visibility of a planet on the equator; but their numbers differ from the Greek and the Arabic ones; see the \emph{Sūrya-Siddhānta}, transl. Burgess–Whitney, IX, 4–9, pp. 365–67, and al-Bīrūnī, \emph{India}, ch. LVII, pp. 246–47 of the text, vol. II, pp. 90–92 of the translation.

\setcounter{footnote}{0}\ComHead{On chapter 49}{A49}{}{On chapter 49}

\ComPar{A49a}{a}{\Go{la-n119}{p. 119, ll. 3–41}.\footnote{Nallino's Addenda et emendanda (Part II, p. XXV) add that these configurations of the stars with the sun, of no use to us, were used in astrology: Ptolemy himself, \emph{Tetrabiblos} II, 7 (\Gr{περὶ τοῦ γένους τῶν διατιϑεμένων}, «on the kind of the things affected»), among his precepts for drawing from eclipses forecasts of what will befall nations, cities, regions and so on, says: «Of the fixed stars we shall take the one that has the most familiarity with the place of the eclipse itself, first through its brightness in the preceding angle (\Gr{ἐπὶ τῆς παροιχομένης κεντρώσεως}), according to the configurations appearing in nine modes that we set out in the first Syntaxis [the \emph{Almagest}]; then the one found in the angle of the ascendant or of the midheaven that follows the place of the eclipse …».}}{}

\emph{The configurations of the fixed stars} with the sun.

By the words \emph{tashrīq} and \emph{taghrīb} the Arab astronomers mostly designate the heliacal \emph{rising} and \emph{setting} of the stars, as appears from the definition of the lexicon \emph{Mafātīḥ al-ʿulūm}: «\emph{Tashrīq} takes place when the star is seen to rise in the eastern quarter before sunrise; \emph{taghrīb} when it is seen to set in the western quarter after sunset»\PrNote{2}{284}{\emph{Liber Mafâtih al-ʿolûm, auctore Abû ʿAbdallâh Mohammed al-Khowârezmî}, ed. G. van Vloten, Leiden 1895, pp. 229–230. — The book was composed between 363 and 381 H (973 and 991).}. But this definition does not always agree with al-Battānī's usage in this chapter; so I have preferred to use the words \emph{earlier rising} and \emph{earlier setting}.

What is described in this chapter are the nine kinds (\Gr{τρόποι}) of configurations (\Gr{σχηματισμοί}) of the fixed stars with respect to the sun, already described by Ptolemy, VIII, 4 (ed. Halma vol. II, pp. 100–104), whose Greek names, with Halma's translation, I am pleased to give, so that they may be compared with al-Battānī's:

1. \Gr{πρωϊνὸς ἀπηλιώτης}, subsolaire du matin (vent d’est) [morning east], in three modes: \Gr{ἐπανατολή}, lever subséquent [later rising]; \Gr{συνανατολὴ ἀληϑινή}, lever simultané vrai [true simultaneous rising]; \Gr{προανατολή}, lever antérieur [earlier rising].

2. \Gr{πρωϊνὸν μεσουράνημα}, culmination matutinale [morning culmination]; which can be: \Gr{ἑῷον συμμεσουράνημα μὴ φαινόμενον}, culmination simultanée non apparente [simultaneous culmination, not apparent]; \Gr{ἑῷον συμμεσουράνημα ἀληϑινόν}, vrai [true]; \Gr{ἑῷον προμεσουράνημα}, culmination matutinale antérieure [earlier morning culmination].

3. \Gr{πρωϊνὸς λίψ}, coucher du matin (du vent d’ouest) [morning west]; whose kinds are: \Gr{ἑῷα ἐπικατάδυσις}, coucher matutinal postérieur [later morning setting]; \Gr{ἑῷα συγκατάδυσις ἀληϑινή}, c. m. simultané vrai [true simultaneous morning setting]; \Gr{ἑῷα πρόδυσις}, c. m. antérieur [earlier morning setting].

4. \Gr{μεσημβρινὸς ἀπηλιώτης}, lever méridional oriental [midday east]; which can be \Gr{ἡμερινός}, diurne [by day], and \Gr{νυκτερινός}, nocturne [by night].

5. \Gr{μεσημβρινὸν μεσουράνημα}, culmination méridienne [midday culmination].

\Nal{285}6. \Gr{μεσημβρινὸς λίψ}, coucher méridional-oriental [midday west].

7. \Gr{ὀψινὸς ἀπηλιώτης}, lever du soir [evening east]; whose three kinds are: \Gr{ἑσπερία ἐπανατολὴ φαινομένη}, lever du soir postérieur et visible [later evening rising, visible]; \Gr{ἑσπερία συνανατολὴ ἀληϑινή}, l. d. s. simultané vrai [true simultaneous evening rising]; \Gr{ἑσπερία προανατολὴ μὴ φαινομένη}, l. d. s. antérieur et non visible [earlier evening rising, not visible].

8. \Gr{ὀψινὸν μεσουράνημα}, culmination du soir [evening culmination]; whose kinds are: \Gr{ἑσπερινὸν ἐπιμεσουράνημα φαινόμενον}, culmination postérieure du soir [later evening culmination, apparent]; \Gr{ἑσπερινὸν συμμεσουράνημα ἀληϑινόν}, culm. vraie simultanée du soir [true simultaneous evening culmination]; \Gr{ἑσπερινὸν προμεσουράνημα μὴ φαινόμενον}, culm. antérieure du soir non visible [earlier evening culmination, not visible].

9. \Gr{ὀψινὸς λίψ}, coucher occidental du soir [evening west]; whose three kinds are: \Gr{ἑσπερία ἐπικατάδυσις φαινομένη}, coucher du soir postérieur et visible [later evening setting, visible]; \Gr{ἑσπερία συγκατάδυσις ἀληϑινή}, c. d. s. simultané et vrai [true simultaneous evening setting]; \Gr{ἑσπερία πρόδυσις μὴ φαινομένη}, c. d. s. antérieur et invisible [earlier evening setting, invisible].

\ComPar{A49b}{b}{\Go{la-n120}{p. 120, ll. 1–7}.}{}

\emph{The equatorial arcs of seeing} of the fixed stars, according to the commonly received tradition («they say»).

These arcs are computed on the equinoctial circle, as I have already shown on p. 283. — Ptolemy, \emph{Almag.} VIII, 6 (ed. Halma vol. II, pp. 108–113), treats of the appearances and disappearances of the fixed stars; he shows that the solution of the problem is very difficult, but gives no amount of those arcs. L. Ideler, \emph{Handbuch der mathematischen und technischen Chronologie}, Berlin 1825–26, vol. I, p. 55, rightly says that what circulates in many astronomical books rests on no foundation, namely that Ptolemy determined the arc of seeing of the stars of the first magnitude as 12°, of the second 13°, of the third 14°, of the fourth 15°, of the fifth 16°, and lastly of the sixth (which are seen when the twilight is wholly gone) 18°. Nothing of this kind is found in the known books of Ptolemy. It must also be noted that these arcs are the \emph{depression} of the sun below the horizon, which is computed on the \emph{vertical circle}.

Ptolemy says that he wrote a little work in which he determined the arcs of seeing of the fixed stars both on the vertical circle and on the ecliptic. The little book has not come down to us; yet L. Ideler, \emph{Ueber den Kalender des Ptolemaeus}\PrNote{1}{285}{In Schriften der k. Akademie der Wissenschaften zu Berlin, 1816 and 1817. — A French version is at the end of the work \emph{Table chronologique des règnes; apparition des étoiles fixes de C. Ptolémée, Théon etc., publiées et traduites par Halma}, Paris 1819.}, deduced from the information contained in Ptolemy's book \emph{On the appearances of the fixed stars} (\Gr{φάσεις ἀπλανῶν ἀστέρων}) that the Greek astronomer computed a depression of the sun of 11° and 7° for stars of the first magnitude, and of 14° and 8 1/2° for stars of the second magnitude; the numbers 11 and 14 hold when the star and the sun rise or set in the same quarter of the horizon, 7 and 8 1/2 when they are in two opposite quarters.

The number 15° for the stars of the first magnitude perhaps comes from the book of Autolycus \emph{On risings and settings} (\Gr{περὶ ἐπιτολῶν καὶ δύσεων}), already very well known to the Arabs in al-Battānī's time; for Qusṭā ibn Lūqā had translated it into Arabic, and Thābit ibn Qurra had corrected it. Autolycus (fourth century BC), however, counts the arc of seeing on the \emph{ecliptic}, and sets 15° for all the fixed stars\PrNote{2}{285}{P. Tannery, \emph{Autolycos de Pitane}, in Mémoires de la Société des sciences physiques et naturelles de Bordeaux, 3rd series, vol. II, fasc. 1, 1885, pp. 173–199. — Eudoxus in the \emph{Parapegma} gives different arcs, which vary from 20 1/4° or 21° (the Pleiades, the Hyades, Orion, the Dog) to 8 3/4° (the Dolphin); Tannery, loc. cit., pp. 190–191.}.

But on what principle they laid down that the equatorial arcs of seeing grow regularly by three degrees, so that in the stars of the sixth magnitude they are about 30°, is not clear. \Nal{286}[It is probable that all this comes from rough computations and observations; namely that the Arabs before al-Battānī laid down that the stars of the first magnitude appear 1\textsuperscript{\itshape h} (= 15°) before sunrise and 1\textsuperscript{\itshape h} after sunset, and the stars of the sixth magnitude 2\textsuperscript{\itshape h} (= 30°) before sunrise and after sunset, and that the other orders of the magnitude of the stars were placed regularly within these limits. — Schiaparelli.]

Ulugh Beg, p. 143 of the text, 193 of the translation, considers the \emph{depression} of the sun below the horizon; he computes it at about 12° for stars of the first magnitude, 14° for stars of the second, and so, with a regular increase of 2° in the following orders, he sets 22° for stars of the sixth magnitude. He adds that this holds for stars that are near the ecliptic\PrNote{1}{286}{In the other Arab astronomers that have been published I find nothing. Of Ibn Yūnus, Delambre, p. 112, says only: «Chap. XVI. Durée du crepuscule. Abaissement 18°. Rien de neuf» («Ch. XVI. Duration of twilight. Depression 18°. Nothing new»). — Alhazen (= Ibn al-Haytham), \emph{De crepusculis}, gives only the depth of 19° of the sun at the end of twilight.}.

\setcounter{footnote}{0}\ComHead{On chapter 50}{A50}{}{On chapter 50}

\ComPar{A50a}{a}{\Go{la-n120}{p. 120, l. 18}.}{}

\emph{The distances of the planets from the earth} «according to what the more recent wise men established with long labor \emph{after} Ptolemy». The codex, as I noted in its place, has «before», which goes badly with the words «more recent wise men». The doubt is easily removed, however, if we consider that the foundations of all these computations are the eccentricities and the sizes of the epicycles determined by Ptolemy, as will be plain from note \emph{b}.

This theory of the distances rests on the principle that the spheres of the seven planets are contiguous and separated from one another by no interval; so the least distance of a superior planet equals the greatest distance of the planet immediately below it. This principle was accepted by all the Arab astronomers known to me; in the fifteenth century it is still found in the Persian writer ʿAlī Qūshjī (in Delambre p. 198). A philosophical discussion is in the epistles on the various sciences that men called \emph{Ikhwān al-Ṣafāʾ}, «the faithful brethren», wrote in the tenth century in the city of al-Baṣra, whose doctrine came as much from Aristotle as from the Neopythagoreans and the Neoplatonists\PrNote{2}{286}{Dieterici, \emph{Die Naturanschauung und Naturphilosophie der Araber im zehnten Jahrhundert, aus den Schriften der lautern Brüder übersetzt}, Posen 1864, pp. 27–28.}.

Before al-Battānī, al-Farghānī already relates this, ch. XXI, p. 80 of Golius's edition: «Ptolemy indeed set out in his book how great the distance of the sun and the moon alone is; nor have we found anything handed down by him about the distances of the other stars, except that he taught how far the centers of the orbs are from the center of the earth, and how great the orbs of the epicycles are. — If, then, we suppose that the farthest distance of the moon, with respect to both orbs together (the eccentric and the epicycle), is the same as the nearest distance of Mercury, and use the same method as we have said, proceeding similarly in Mercury and Venus, we shall find that the greatest distance of Venus in both orbs together equals the least distance of the sun, which Ptolemy set out. We take the proof of this from the fact that there is nothing empty between the orbs».

Al-Farghānī then adds, pp. 81–82, the distances in earth radii and in Arabic miles, taking the radius of the earth as 3250 miles\PrNote{3}{286}{In my \emph{Il valore metrico del grado di meridiano} etc. I have shown that these miles are 1973 m.}. Somewhat different numbers are given, before the year 301 H (beginning 6 Aug. 913), by Ibn Rusta, pp. 18–20, who makes the radius of the earth 3818 miles\footnote{Nallino's Addenda et emendanda (Part I, pp. LXXV–LXXVI) add that he finds Ibn Rusta's numbers in his contemporary Thābit ibn Qurra, in a little book on the exposition of the Almagest that survives only in an unpublished Latin version: the least distances are the moon 33 earth radii, Mercury 64, Venus 167, the sun 1079, Mars 1260, Jupiter 8820, Saturn 14187, but the greatest of Saturn and the least of the fixed stars 17865 (for Ibn Rusta's 19880 and 20000); the sizes are the sun 166 earths, the stars of the first magnitude 94, Saturn and Jupiter «about» 79, Mars «about» 1 1/2, Venus «about» 1/87, the moon 1/40 (codex A 1/10), Mercury 1/29680 (A 1/29683); he does not say where he took all this from. Another little book in the same codex, «Liber Thebith de quantitatibus stellarum», whose numbers agree with al-Farghānī's and which names al-Farghānī and Geber (Jābir ibn Aflaḥ), Nallino strongly suspects to be spurious. The Addenda are translated with Part I's front matter.}. \Nal{287}Lastly, in the first half of the twelfth century, the Spanish Jew Abraham bar Ḥiyya\PrNote{1}{287}{\emph{Sphaera mundi autore Rabbi Abrahamo Hispano filio R. Haijae. Osw. Schreckenfuchsius vertit in linguam Latinam, Seb. Munsterus illustravit annotationibus}, Basel 1546, ch. IX, pp. 190–92 of the Hebrew text (the translation of this chapter is missing and is replaced by a short Latin summary). — The amounts in miles teem with countless errors.} gives the distances in radii (= 3250 miles) and in miles, and adds: «This computation that we have set out follows the opinion of the man called al-Battānī, one of the wise men who investigated this subject in the time of the aforementioned king al-Maʾmūn [sic!]. He was the one who in this computation diminished [the distances] that the wise men before him had measured; for the ancients added much to these quantities». The distances in earth radii according to these three authors are:

{\small\LTab{lrrr}{ & \emph{al-Farghānī} & \emph{Ibn Rusta} & \emph{Bar Ḥiyya} \\
\midrule
Least distance of the moon & 33 1/2 1/20\PrMark{2} & … & 33 1/2 \\
Greatest of {☾}, least of Mercury & 64 1/6 & 64 1/6\PrMark{3} & 64 \\
Greatest of {☿}, least of Venus & 167 & 166 & 166 \\
Greatest of {♀}, least of the sun & 1120 & 1079 & 1080\PrMark{4} \\
Greatest of {⊙}, least of Mars & 1220 & 1260 & 1146 \\
Greatest of {♂}, least of Jupiter & 8876 & 8820\PrMark{5} & 8000\PrMark{6} \\
Greatest of {♃}, least of Saturn & 14405 & 14187\PrMark{7} & 12400\PrMark{8} \\
Greatest of Saturn & 20110 & 19880 & 18000\PrMark{9} \\
The fixed stars & 20110 & 20000 & 18000 \\}}\PrText{2}{287}{So rightly in the Latin version printed at Nuremberg in 1537, for the miles are 109037 (wrongly 109026 in Golius's Arabic text). In Golius's edition and translation wrongly 33 1/2 1/5.}\PrText{3}{287}{In the text wrongly 64 1/2 (for \AR{ونصف} read \AR{ونصف ثلث}), for the miles are 244988 1/3.}\PrText{4}{287}{Al-Battānī, p. 121, has 1070, although 1079 would rather be expected, as I noted in its place.}\PrText{5}{287}{In the text the miles are wrongly 33682760 for 33674760.}\PrText{6}{287}{Al-Battānī 8022.}\PrText{7}{287}{Wrongly 4187 in the text.}\PrText{8}{287}{Al-Battānī 12924.}\PrText{9}{287}{Al-Battānī 18094.}

The principle on which this theory of the distances rests some later Arabs attribute to Ptolemy himself. So in the thirteenth century al-Qazwīnī, \emph{Cosmography}, Cairo 1311 H (in the margin of al-Damīrī), vol. I, p. 26, treatise I: «Ptolemy recorded the thickness\PrNote{10}{287}{That is, the interval between the inner and the outer surface, or the difference between the least and the greatest distance.} of the celestial spheres, and the size of the body, of the circumference and of the diameters of each planet. Do not think this very difficult; for it is difficult only for those who do not know the science of geometry. Whoever has finished the second book of Euclid\footnote{Nallino's Addenda et emendanda (Part II, p. XXV) add that the passage stands with the same readings in Wüstenfeld's edition, vol. I, p. 18, but that after «the second book» the word «ten» has surely dropped out: the twelfth book of Euclid is meant, whose eighteenth proposition, that spheres are to one another in the triplicate ratio of their diameters, is the theorem on which these computations chiefly rest.} will, if he is perspicacious, find this easily». And in the following chapters (II–IX) of the same treatise I he gives how many miles the thickness of the sphere of each of the seven planets comprises, «according to the opinion of Ptolemy, the author of the observations, who derived it by geometrical demonstrations».

Al-Qazwīnī's authority in these matters is, of course, not great. But the testimony of the very famous astronomer al-Bīrūnī is worth recalling, \emph{India}, ch. LV, pp. 234–36 of the text, vol. II, pp. 68–69 of the translation. He sets out the doctrine of the distances that Yaʿqūb ibn Ṭāriq had gathered from the books of the Indians in the year 161 H (beginning 8 Oct. 777): namely, that between the greatest distance of a lower planet and the least of the higher there lies a space equal to the diameter of the lower planet\PrNote{11}{287}{The \emph{Sūrya-Siddhānta} XII, 84–90 (transl. Burgess and Whitney, p. 397) rests on a very different principle. It supposes that all the planets have the same mean \emph{linear} speed, that the moon is 32 diameters of the earth away, and that the distances of the other planets are as much greater than the distance of the moon as their sidereal revolutions are greater than the sidereal revolution of the moon.}. For, taking the radius of the earth as the unit of measure, Yaʿqūb set:

\Nal{288}{\small\LTab{lrrr}{ & \emph{least dist.} & \emph{greatest dist.} & \emph{diameter} \\
\midrule
Moon & 35 15/21 & 56 4/21 & 4 16/21 \\
Mercury & 60 20/21 & 251 9/21 & 4 16/21 \\
Venus & 256 4/21 & 1095 5/21 & 19 1/21 \\
Sun & 1114 6/21 & 2104 16/21 & 19 1/21 \\
Mars & 2123 17/21 & 8000 & 19 1/21 \\
Jupiter & 8019 1/21 & 13714 6/21 & 19 1/21 \\
Saturn & 13733 7/21 & 17161 19/21 & 19 1/21 \\
The zodiac & 19047 13/21\PrMark{1} &  &  \\}}\PrText{1}{288}{So between the greatest distance of Saturn and the zodiac there is an empty space of 1885 15/21 earth radii.}

Al-Bīrūnī then adds: «This opinion differs from the one on which Ptolemy, in the book \emph{al-manshūrāt}, founded the computation of the distances, which the ancients and the moderns have followed. For their principle is that the greatest distance of each planet is the least of the planet immediately above, and that between the two spheres there is no place without action. — But according to that opinion [of the Indians] there is between two spheres a place empty of both, and in it [something] that holds, like the axle [of a wheel], about which the rotation takes place; as if they had believed that there is some heaviness in the aether, so that the inner sphere would need [a thing] holding it, to keep it in the middle of the outer [sphere]».

I find the book \emph{al-manshūrāt}, otherwise unknown, mentioned also in al-Bīrūnī's little book \emph{On the elements of astronomy}, f. 33r, where a similar question about the distances of the planets is treated: «Whether the sizes of the bodies of the planets are known. The diameter of the moon is known in the measure in which the semidiameter of the earth is taken as 1; Ptolemy derived it from the parallax. Likewise the diameter of the sun is known in the same measure; he derived it from the eclipses in book V of the \emph{Almagest}. The ratios of the diameters of the planets and of the fixed stars to the diameter of the sun are also known, in the opinion of others, from observation, as is related in the book \emph{al-manshūrāt}. We have put this in a table according to the opinion and finding of Ptolemy, since the opinions of others do not seem so firm to us»\PrNote{2}{288}{\AR{وقد وضعنا ذلك في جدول بحسب راي بطلميوس ووجوده اذ لم يتقرر عندنا راي غيره الى هذه الغاية}. There follows a table of the diameters (with respect to the sun) belonging to the single planets and to the six orders of magnitude of the fixed stars; but the numbers are not a little faulty.}.

Lastly, a passage of the astrology of Ibn Hibintā, f. 210v, must be reported, with which al-Battānī, p. 123, ll. 4–8, should be compared. Ibn Hibintā relates: «Ptolemy says that the bulk of every star of the first magnitude comprises ninety-six times the earth; that the bulk then diminishes for each of the remaining orders of stars by a quantity comprising sixteen times the earth, until one comes to al-Suhā\PrNote{3}{288}{Near \Gr{ζ} of the Great Bear; it is missing from Ptolemy's catalogue of the stars, and is seen only by those who have very sharp sight. See al-Ṣūfī, p. 50.}, which is the smallest of all the visible stars in the zodiac [sic!]; that its bulk comprises sixteen times the earth, and that nothing beyond it is visible. — But Muḥammad ibn Jābir al-Battānī, who observed in the city of al-Raqqa in the year 295 of the Hijra, relates that all the stars of the first magnitude comprise one hundred and eight times the earth, and that [in the following orders of magnitude] they decrease in order down to al-Suhā, which he puts at eighteen times the earth»\PrNote{1}{289}{The codex has \AR{فيجعله مثل الارض ثماني عشرة منه}. But I think \AR{منه} is a slip of the pen for \AR{مره}; otherwise the passage would give no sense.}. \Nal{289}— What he relates of al-Battānī does not agree well with the text of the Escorial codex and of Plato; what he relates of Ptolemy is not found in his known works.

Now let us question the Greeks. Schiaparelli supplies me with a passage of Proclus' \emph{Hypotyposes}\PrNote{2}{289}{\emph{Hypothèses et époques des planètes de C. Ptolémée, et Hypotyposes de Proclus Diadochus [publiées] et traduites par Halma}, Paris 1820, pp. 145–46. — Proclus lived in the fifth century AD.}, where this method of computing the distances is mentioned as regards the moon, Mercury, Venus and the sun. For he says that «some (\Gr{τίνες}), supposing that there is no empty space in the world and that all the intervals are filled with intermediate spheres», computed the distances of those planets. Taking the greatest distance of the moon as 64\textsuperscript{\itshape r} 10′ earth radii and the least of the sun as 1160\textsuperscript{\itshape r} [from the Almagest], «they found that the distance of the apogee of the epicycle of Mercury from the center of the zodiac [or of the earth], as demonstrated [by Ptolemy], is to the distance of the perigee as 91\textsuperscript{\itshape r} 30′ to 34\textsuperscript{\itshape r} 4′. Then, making 34\textsuperscript{\itshape r} 4′ to 91\textsuperscript{\itshape r} 30′ as the greatest distance of the moon (64\textsuperscript{\itshape r} 10′) to a certain fourth term, they found from this proportion 277\textsuperscript{\itshape r} 33′, which is the apogee distance of Mercury … Likewise, taking the perigee distance of Venus from the center of the zodiac to be to the apogee distance as 15\textsuperscript{\itshape r} 35′ to 204\textsuperscript{\itshape r} 25′, and the same ratio to hold between the apogee distance of Mercury (277\textsuperscript{\itshape r} 33′) and another fourth term, they found this to be 1150\textsuperscript{\itshape r}, which is nearly the perigee distance of the sun (1160)»\footnote{With these numbers 64\textsuperscript{\itshape r} 10′ × 91\textsuperscript{\itshape r} 30′ : 34\textsuperscript{\itshape r} 4′ is 172\textsuperscript{\itshape r} 21′, not 277\textsuperscript{\itshape r} 33′; and Ptolemy's greatest distance of Venus is 104\textsuperscript{\itshape p} 25′ (60\textsuperscript{\itshape p} + 1\textsuperscript{\itshape p} 15′ + 43\textsuperscript{\itshape p} 10′), not 204\textsuperscript{\itshape p} 25′. With 172\textsuperscript{\itshape r} 21′ and 104\textsuperscript{\itshape r} 25′ the last term comes out 1154\textsuperscript{\itshape r} 49′, the «1150\textsuperscript{\itshape r}» given.}.

These computations, whose elements are taken from the \emph{Almagest}, could easily be attributed by the Arabs to Ptolemy himself. But Schiaparelli points out to me that the Greeks had already done this. For Simplicius\PrNote{3}{289}{Simplicii \emph{in Aristotelis de caelo commentaria}, ed. Heiberg, Berlin 1894, p. 474 (= Commentaria in Aristotelem Graeca edita consilio et auctoritate Academiae litterarum regiae Borussicae, vol. VII). In Karsten's edition (Utrecht 1865) the passage is p. 213\emph{b}.}, who is later than Proclus, relates: «That Mercury stands below Venus is shown by the observations in which Mercury is found running below Venus. It is also demonstrated by the ratio of the distances of their apogees and perigees; for the greatest distance of Venus is shown to be nearly the distance of the sun, so that Venus is next to the sun; likewise the greatest of Mercury nearly equal to the least of Venus, and the greatest of the moon nearly equal to the least of Mercury. For these things are demonstrated in Ptolemy's \emph{Syntaxis} [= the Almagest], the ratio being derived from the eccentricity of these planets with respect to the center of the earth»\PrNote{4}{289}{\Gr{Ταῦτα γὰρ δέδεικται ἐν τῇ Πτολεμαίου Συντάξει μεταφερομένου τοῦ λόγου τῆς τῶν ἀστέρων ἐκκεντρότητος εἰς τὸν λόγον τῆς ἐκ τοῦ κέντρου τῆς γῆς}.}.

Simplicius had devoted the greatest effort to the study of the books of Proclus, whom he calls «the master of my master». Perhaps, as Schiaparelli rightly conjectures, he knew the doctrines of the Almagest not from the original text, which is very hard to understand, but from some compendium, such as the Hypotyposes («first lines, or rudiments» of the motions of the planets) are; so he could easily think that everything Proclus relates in them, including the computation of the distances of the planets, came from Ptolemy. — Things being so, I think it not improbable that the \emph{Kitāb al-manshūrāt}, which I find mentioned only in those two places of al-Bīrūnī, means «the Book of things made public [on astronomy]», which would be a version of the Greek name \Gr{Ὑποτυπώσεις}; that it is therefore not Ptolemy's but Proclus'; and that some of the Arabs, lastly, fell into the same error into which Simplicius had already fallen\footnote{Nallino's Addenda et emendanda (Part II, pp. XXV–XXVII) give a third mention of this book, in Barhebraeus' Syriac astronomy (pp. 215–232 of the text, 188–200 of the translation). From the elements of the Almagest, with the spheres of the planets touching one another, Barhebraeus computes the least distances in earth radii and the sizes of the sun and the planets, these from apparent diameters of 1/15 (Mercury), 1/10 (Venus), 1/20 (Mars), 1/12 (Jupiter) and 1/18 (Saturn) of the sun's, which, he says, Hipparchus observed and Ptolemy reported in the book that he calls in Syriac \emph{ktābā da-nsīrē}. Nau took this for the \emph{Book of the Fruit}, the \emph{Centiloquium} falsely ascribed to Ptolemy; Nallino rejects this: the Syriac title means «the book of prisms», and the Arabic \emph{al-manshūrāt} means things spread out, made public or sawn, and also prisms, so that Barhebraeus took his matter from the same \emph{Kitāb al-manshūrāt} as al-Bīrūnī and rendered its title, not aptly, as the book of prisms. These Addenda are translated with Part II.}.

\ComPar{A50b}{b}{\Go{la-n120}{pp. 120–122}.}{}

[I. \emph{The diameters of the planets with respect to the earth.} They are computed in this way. Let \Gr{Δ} be the apparent angular diameter of the sun, \emph{R} its mean distance; the linear diameter of the sun will be \emph{R}\Gr{Δ}. \Nal{290}Likewise let \Gr{δ} be the apparent angular diameter of the planet, \emph{r} its mean distance; \emph{r}\Gr{δ} will be the linear diameter of the planet. So \LDisp{}{$\displaystyle \frac{\text{diameter of the planet}}{\text{diameter of the sun}} = \frac{r\delta}{R\Delta} = \frac{r}{R} \times \frac{\delta}{\Delta}\,.$}\noindent{}The diameter of the sun comprises 5 1/2 diameters of the earth; so \LDisp{}{$\displaystyle \frac{\text{diameter of the planet}}{\text{diameter of the earth}} = 5\tfrac{1}{2} \times \frac{r}{R} \times \frac{\delta}{\Delta} = r \times \frac{\delta}{\Delta} \times \frac{1}{\left(\dfrac{R}{5\frac{1}{2}}\right)}\,.$}\noindent{}But $R = 1108$, $\frac{R}{5\frac{1}{2}} = 201\tfrac{5}{11}$, so \LDisp{}{$\displaystyle \frac{\text{diameter of the planet}}{\text{diameter of the earth}} = r \times \frac{\delta}{\Delta} \times \frac{1}{201\frac{5}{11}}\,,$}\noindent{}which is the rule of al-Battānī, or rather of those who had made these computations before him. Plainly, when he speaks of the observed ratio between the diameters of the planets and the diameter of the sun, he always means the ratio of the \emph{apparent diameters}, not of the true ones.

II. \emph{The arcs that the apparent diameters of the epicycles subtend at the eye.} The apparent diameter of the epicycle is the angle contained by the two tangent lines drawn from the eye to either side of the epicycle, namely the angle AXB. — In \emph{Mercury} and \emph{Venus} this angle is plainly the sum of the greatest and the least elongation, as al-Battānī has it. — Otherwise in the superior planets. As regards \emph{Mars}, Ptolemy X, 8 (ed. Halma vol. II, 236) shows that the radius of the eccentric is to the radius of the epicycle as 60\textsuperscript{\itshape p} to 39\textsuperscript{\itshape p} 30′, that is, as 1 to 0.65833…. This number (or 39\textsuperscript{\itshape p} 30′) is the sine of the angle OXB, which subtends at the eye the radius OB of the epicycle; so OXB = 41° 10 1/2′, and AXB = 82° 21′. — In \emph{Jupiter} Ptolemy XI, 2 (ed. Halma vol. II, p. 262) sets the radius of the eccentric to the radius of the epicycle as 60\textsuperscript{\itshape p} to 11\textsuperscript{\itshape p} 30′, or as 1 to 0.19166…\footnote{The print has 0.19666; 11\textsuperscript{\itshape p} 30′ : 60\textsuperscript{\itshape p} = 0.19166, which gives the 11° 3′ that follows.}. So the angle OXB = 11° 3′, and the angular diameter of the epicycle AXB = 22° 6′. — In \emph{Saturn} Ptolemy XI, 6 (ed. Halma vol. II, p. 287) sets the radius of the eccentric to the radius of the epicycle as 60\textsuperscript{\itshape p} to 6\textsuperscript{\itshape p} 30′, or as 1 to 0.10833…. So OXB = 6° 13′, and AXB = 12° 26′. — Schiaparelli.]

\LFig{\begin{tikzpicture}[x=0.9864pt,y=-0.9864pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (80.00,138.50);
\draw[line width=1.33pt] (40.37,40.05) circle[radius=29.72];  % the epicycle about O
\draw[line width=1.26pt] (41.20,129.34) -- (6.86,34.88);  % the tangent XA, from the eye X to the end of its ink above A
\draw[line width=1.18pt] (41.20,129.34) -- (76.23,28.32);  % the tangent XB, from the eye X to the end of its ink above B
\draw[line width=1.18pt,line cap=round] (41.07,129.53)--(40.65,39.71);
\draw[line width=1.37pt,line cap=round] (40.65,40.49)--(41.65,40.82) (43.41,41.27)--(44.79,41.77) (46.93,42.68)--(49.13,43.32) (52.13,44.41)--(53.99,44.97) (56.41,45.75)--(58.61,46.46) (61.16,47.22)--(64.12,48.17) (66.02,48.90)--(68.78,49.81);
\node at (40.14,33.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.91pt}{6.16pt}{O}};
\node at (5.19,50.76) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.14pt}{6.25pt}{A}};
\node at (73.92,50.40) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.19pt}{6.25pt}{B}};
\node at (45.61,133.50) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.67pt}{6.62pt}{X}};
\end{tikzpicture}}

Tycho Brahe, \emph{Astronomiae instauratae progymnasmata}, Uraniborg and Prague 1610, vol. I, pp. 467–71, sets out what al-Farghānī and al-Battānī say about the distances and sizes of the heavenly bodies, and then teaches «by what method and course of demonstration Albategnius chiefly proceeded in determining the sizes of the stars from their given distance and their visible diameter in an aliquot part of the solar diameter, according to the appearance».

\ComPar{A50c}{c}{\Go{la-n122}{p. 122, l. 33}.}{}

[«\emph{The diameter of the sun subtends an arc of 39° 48′}». What this means I do not know. If the \emph{epicycle} of the sun is meant, its diameter is twice the greatest equation of the center, so 3° 58′, which by no means agrees with the 39° 48′ of the codex (here and on p. 123, l. 21) and the 49° 48′ or 9° 48′ of Plato. If the apparent \emph{diameter of the sun} is meant, al-Battānī, p. 58, sets its mean amount at 32′ 30″. So it must be considered a foolish interpolation, like the one of which I shall speak in the following note. — Schiaparelli.]

\ComPar{A50d}{d}{\Go{la-n123}{p. 123, ll. 18–20} and 20–30.}{}

[This whole passage, in which almost all the numbers of the codex differ from those of Plato, cannot be healed; yet before it everything proceeded rightly. Plainly not al-Battānī but a most inept interpolator tried to add the greatest, mean and least apparent diameters of all the planets. \Nal{291}The 39° 48′ occur again as a constant apparent diameter of the sun, an error of which I have already spoken in note \emph{c}. The diameters of the planets at the greatest, mean and least distances must grow from one to the next; here, on the contrary, the mean diameter is almost always smaller than the others, but in Venus greater. That the interpolator wanted to give the apparent diameters of the planets is plain not only from his explanations but also from the numbers of the moon, which (leaving aside an obvious error at the mean distance) are probably the apparent diameters of the moon according to some astronomer \emph{other than} al-Battānī.

Relying on the principles that al-Battānī sets out in the earlier part of this chapter, that is, taking the greatest, mean and least distances given by him, and computing the diameters at the mean distances in fractions of the mean diameter of the sun, 32′ 30″ (as al-Battānī supposes), I have found these numbers, which answer to al-Battānī's mind:

{\small\LTab{lrrr}{ & \multicolumn{3}{c}{\emph{Apparent diameter}} \\
 & \emph{at apogee} & \emph{mean} & \emph{at perigee} \\
\midrule
Moon & 29′ 30″ & 32′ 25″ & 35′ 20″ \\
Mercury & 1 30 & 2 10 & 3 54 \\
Venus & 1 53 & 3 15 & 12 6 \\
Sun & 31 20 & 32 30 & 33 40 \\
Mars & 0 56 & 1 37 & 6 30 \\
Jupiter & 2 12 & 2 42 & 3 32 \\
Saturn & 1 33 & 1 48 & 2 10 \\}}

which differ very widely from the numbers of the codex and of Plato. — Schiaparelli.]

To these very strong arguments, which most certainly show that this passage (ll. 20–30) is interpolated, another sign can be added. In this one passage of the whole of al-Battānī's work Saturn is called not \emph{Zuḥal} but \emph{al-Muqātil}, «the fighter»; and Mercury not \emph{ʿUṭārid} but \emph{al-Kātib}, «the scribe» or «the writer», a name that occurs only in appendix D (p. 221, l. 15 of the text, p. 147, l. 30 of the translation), which we shall show to be beyond doubt spurious. Both names are wholly unknown to the Arab astronomers who flourished between the Nile and the Ganges, and are not recorded in the Arabic lexica. They were not unknown, on the other hand, to the Arabs who lived in north-west Africa and in Spain; and in fact Dozy, \emph{Supplément aux dictionnaires arabes}, Leiden 1881, vol. II, pp. 308 and 442, took them from a Latin-Arabic glossary made in southern Spain in the twelfth century\PrNote{1}{291}{It is the \emph{Glossarium Latino-Arabicum, primum edidit C. F. Seybold}, Berlin 1900 (= Semitistische Studien, fasc. 15–17).}; I can cite some examples from African writers on astronomy (al-Akhḍarī and al-Wansharīsī)\PrNote{2}{291}{Saḥnūn al-Wansharīsī, \emph{Mufīd al-muḥtāj ʿalā} … al-Akhḍarī, Cairo 1314 H, pp. 46, 47, 49, 53–56. — ʿAbd al-Raḥmān al-Akhḍarī finished an astronomical poem at the age of twenty, in the month Dhū l-Qaʿda 939 H (June 1533), in the province of Algiers; al-Wansharīsī, of the same province, furnished the poem with a commentary.}\footnote{Nallino's Addenda et emendanda (Part I, p. LXXVI) add that other examples of \emph{al-kātib} and \emph{al-mukātib} for Mercury, and of \emph{al-muqātil} for Saturn, occur throughout the Moroccan Muḥammad al-Sūsī al-Marghītī, \emph{al-Mumtaʿ fī sharḥ al-Maqnaʿ} and \emph{al-Maṭlaʿ ʿalā masāʾil al-Maqnaʿ} (both printed in one volume, Fez 1313 H; see p. 205, note 1).}. Likewise in Latin codex 16208 of the Paris library, written in the twelfth or thirteenth century, I found among other little works a version (made in Spain) of an astrological booklet of the Spanish-Arab astronomer al-Zarqālī\PrNote{3}{291}{Title of the booklet: «\emph{Liber Arçhachelis introductorius ad librum iudiciorum Arabum}». [\emph{Translator:} Nallino's Addenda et emendanda (Part I, pp. LXXVI–LXXVII) withdraw the attribution to al-Zarqālī: Steinschneider, \emph{Zum Speculum astronomicum} (Zeitschrift für Mathematik XVI, 1871, p. 390), shows that Arçachel is a corruption of Zahel, that is, Sahl ibn Bishr; the Laurentian codex S. Marco 194 (ff. 69r–87v) begins «Incipit liber arçachelis introductorium ad librum iudiciorum arabum» and has «almicatil [al-muqātil] .i. saturnus».]}, at the beginning of which (f. 26v) are these words: «\emph{Almicatil} i. Saturnus».

So the man who used these names must have been an Arab of the West; and of the West likewise was the man who made the copy from which the Escorial codex was later transcribed, as plainly appears from the additions at the end of the geographical tables and in the headings of the tables of the ascensions of the signs in the city of al-Raqqa. \Nal{292}The same African or Spanish glossator also added at the end of the work (ff. 241v–244r) tables taken from the book of Maslama al-Majrīṭī, who had lived in Córdoba in the second half of the tenth century and had made an abridgement of al-Battānī's tables.

\setcounter{footnote}{0}\ComHead{On chapter 51}{A51}{}{On chapter 51}

\ComPar{A51a}{a}{\Go{la-n124}{p. 124, ll. 19–33}.}{}

I. — \emph{The epoch of Ptolemy's catalogue} of the fixed stars.

Ptolemy, VII, 4 (ed. Halma vol. II, p. 30), says that he set the longitudes of the stars for the first year of King Antoninus, which is the year 885 of Nabonassar, beginning on 20 July 137. — Why al-Battānī, l. 20, says that the first year of Antoninus is the year 886 of Nabonassar I do not know; it does not seem to be an error of the copyists, for al-Ṣūfī, p. 42, also writes 886, and adds that 41 years elapsed between the observation of Menelaus of the year 845 and the epoch of Ptolemy's catalogue.

II. — \emph{The motion of the fixed stars} in longitude, or \emph{the precession of the equinoxes.}

After what Schiaparelli and Th. H. Martin\footnote{The print has «Th. M. Martin»; Thomas-Henri Martin is meant, «Th. H. Martin» on p. 299.} have written, it is known that Hipparchus (about 130 BC) was the first to recognize the precession of the equinoxes\PrNote{1}{292}{Whether the Babylonians anticipated Hipparchus in finding it, in some rough way, we do not yet know; see F. X. Kugler, \emph{Die babylonische Mondrechnung: zwei Systeme der Chaldäer über den Lauf des Mondes und der Sonne}, Freiburg im Breisgau 1900, pp. 103–104, § 60.}. He had fixed its annual amount at 36″ at the least; later he had deduced from other observations amounts between 42″ and 46″.8. Ptolemy wrongly chose the smallest value found, and laid down that the motion of precession completes 1° in 100 Egyptian years (of 365 days), or 36″ a year\PrNote{2}{292}{Delambre, \emph{Histoire de l'astronomie ancienne}, vol. II, pp. 249 and 254; Tannery, \emph{Recherches sur l'histoire de l'astronomie ancienne}, pp. 265–270.}.

The Arabs very rarely use Ptolemy's amount; I find it in al-Farghānī, ch. XIX, and, in the thirteenth century, in al-Qazwīnī (\emph{Cosmography}, treatise I, ch. IX, Cairo edition of 1311 H, vol. I, p. 43).

Al-Battānī, comparing his own observations with those of Menelaus, found that in 782 years the longitudes had increased by 11° 50′; so the motion appeared to him to be 54″.4757 = 54″ 28‴ a year, or 1° in $66\,\tfrac{318}{3268}$ years\footnote{54″ 28‴ are 3268‴, and 1° = 216 000‴ = 66 × 3268‴ + 312‴, so that a degree takes $66\,\tfrac{312}{3268}$ years, not $66\,\tfrac{318}{3268}$; with 54″.4757 it takes $66\,\tfrac{6}{71}$ years. 3600″ : 66 = 54″ 32‴.7, the 54″ 33‴ below.}. Al-Battānī rightly observes, however, that the fractions of the seconds, and perhaps the seconds themselves, are uncertain, and that in observations of the fixed stars at that time an error of some minutes was of no great importance; so, neglecting a very small fraction, he set that motion at 1 degree in 66 years, or 54″ 33‴ in a solar year\PrNote{3}{292}{According to Bessel, the total annual precession for the year \emph{t} before 1750 is 50″.21129 − 0″.000 244 296 6 · \emph{t}; so in the year 880, the epoch of al-Battānī's catalogue, it was 50″.0.}.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXVIII) add that he does not know where Gerard of Sabbioneta (see the passage in the preface, pp. XXXV–XXXVI) found the notice that al-Battānī made the fixed stars move one degree in 60 years and 4 months; the same error is in Baldi, p. 440 (extract p. 20).}

The amount chosen by al-Battānī agrees entirely with the one that the astronomers of the caliph al-Maʾmūn had already found before him and had set down in the \emph{Tested Tables} (as al-Ṣūfī, among others, attests, pp. 33 and 42); the same was also determined about the year 850 by the Sons (\emph{banū}) of Mūsā ibn Shākir\PrNote{4}{292}{Ibn Yūnus, ch. V, in Caussin, p. 150.}. — Most of the Arab astronomers chose this amount: so al-Ṣūfī, p. 43, al-Bīrūnī\PrNote{5}{292}{\emph{Chronology}, p. 352 of the text, 354 of the translation; \emph{India}, p. 196 of the text, vol. I, p. 392 of the translation; \emph{Elements of astronomy}, Paris codex, f. 28r.}, Ḥabash\PrNote{6}{292}{F. 28v, where there is a table adapted to the years of the Hijra. — According to Ibn Yūnus, ch. V (Caussin, p. 169), Ḥabash had made this motion 1° in 70 years in the \emph{Arabic Table}. This seems to be an error of Ibn Yūnus; see Caussin's own note 3.}, al-Kharaqī, al-Khāzinī (f. 129r), al-Jaghmīnī, p. 229, Barhebraeus, pp. 12, 26 and 42 of the text, and the \emph{Persian Tables} of the Greek Chrysococces\PrNote{7}{292}{At the end of the work of I. Bullialdus, \emph{Astronomia philolaica}, Paris 1645, part II, p. 225; there the precession is said to be 1° in 68 years, but lunar years are meant, 68 of which make 66 solar years. What Rudloff and Hochheim note on al-Jaghmīnī, p. 229, must therefore be corrected. — On the age of Chrysococces' tables see p. 159, note 8. [\emph{Translator:} The print has 1545; Bullialdus' \emph{Astronomia philolaica} appeared at Paris in 1645.]}. \Nal{293}Also about the year 1260 Muḥyī al-Dīn al-Maghrabī, with others, in the observatory of the city of Marāgha (near Lake Urmia), found the precession to be 1° in 66 solar years, by observing Aldebaran, \Gr{α} Scorpii and other stars\PrNote{1}{293}{Abū l-Faẓl ʿAllāmī (on whom see p. 243), \emph{Āyīn-i Akbarī}, vol. II, p. 11 of the text (III, 20 of the translation).}. — The same amount is found among the Jews in Abraham bar Ḥiyya, ch. X, and in Leo de Balneolis (on whom see p. 218), treatise I, ch. 58, f. 46v \emph{a}.

A precession of 1° in 70 Egyptian or Persian years (of 365 days), that is 51″ 3/7 (= 51″ 25‴ 42$^{\mathrm{iv}}$ 51$^{\mathrm{v}}$ 3/7) a year, was found by Ibn al-Aʿlam\PrNote{2}{293}{Ibn Yūnus, ch. V, in Caussin, p. 169; Qāḍīzāde, commentary on Naṣīr al-Dīn's \emph{Tadhkira}, Laurentian codex, f. 39v (treatise II, ch. IV); Abū l-Faẓl ʿAllāmī, loc. cit. (in the translation «sixty» is an error for «seventy»). — Ibn al-Aʿlam died at the beginning of the year 375 H (which began on 23 May 985); Suter, p. 62, no. 137.}, Naṣīr al-Dīn al-Ṭūsī\PrNote{3}{293}{In the \emph{Īlkhānī Tables}, Laurentian codex, f. 102r.}, Quṭb al-Dīn Maḥmūd al-Shīrāzī and Ulugh Beg\PrNote{4}{293}{P. 149 of the text, 200 of the translation (where «soixante», sixty, stands wrongly for «soixante-dix», seventy).}. — The Jew Joseph ben Eliezer, who wrote about 1358, wrongly ascribed this precession to al-Battānī\PrNote{5}{293}{In M. Steinschneider, \emph{Études sur Zarkali}, in the Bullettino di bibliografia e di storia delle scienze matematiche, vol. XX, Rome 1887–88, p. 25 (p. 97 of the book published separately). [\emph{Translator:} The print has «p. 97»; Nallino's Addenda et emendanda (Part I, p. LXXVIII) correct it to p. 25 (97 of the book published separately).]}.

Finally Ibn Yūnus, ch. VIII (in Caussin, pp. 169 and 237, Delambre, p. 98), set the motion of the fixed stars at 1° in 70 1/4 Egyptian years, that is 51″ 14‴ 43$^{\mathrm{iv}}$ 59$^{\mathrm{v}}$ a year\PrNote{6}{293}{L. P. Sédillot, \emph{Matériaux pour servir à l'histoire comparée des sciences mathématiques}, Paris 1845–50, vol. I, pp. 280 ff., says that al-Zarqālī (Arzachel) reckoned the annual precession at 49″ 1/2 or 50″. But this is a mere conjecture of Sédillot's; al-Zarqālī could easily have deduced that amount from some of his observations, but in fact he does not seem to have deduced it. He professed the theory of the trepidation of the fixed stars.}.

In the Indian book \emph{Sūrya-Siddhānta}, III, 9–12 (transl. Burgess and Whitney, pp. 243–44), composed before the fifth century, an annual precession of 54″, which hardly differs from al-Battānī's, is mentioned together with the doctrine of the trepidation of the fixed stars. But that passage is held to be a late interpolation\PrNote{7}{293}{See Whitney's notes, pp. 244–49 and 432–33, and G. Thibaut, \emph{Astronomie, Astrologie und Mathematik} [\emph{der Inder}], Strassburg 1899, p. 45 (= Grundriss der indo-arischen Philologie und Altertumskunde, vol. III, fasc. 9). — Bhāskara (writing in 1150), in the \emph{Siddhānta-Śiromaṇi}, Golādhyāya, VI, 17 (transl. Wilkinson, Calcutta 1861, p. 157), gives another reading, according to which the annual precession in the \emph{Sūrya-Siddhānta} would have been only 9″, and not joined to the doctrine of trepidation.}; Varāhamihira, who about the year 505 set out in his \emph{Pañcasiddhāntikā} the doctrines of other books (among them the Sūrya-Siddhānta itself), knows nothing of precession. In 628 Brahmagupta denies it, although it had already been received in 499 by Āryabhaṭa, together with the doctrine of trepidation. See H. Colebrooke, \emph{On the notions of the Hindu astronomers concerning the precession of the equinoxes}, in Asiatic Researches, vol. XII, London 1818 (reprinted in Colebrooke's \emph{Miscellaneous essays}, London 1837, vol. II).

\ComPar{A51b}{b}{\Go{la-n124}{p. 124, ll. 34–37}.}{}

I. — \emph{The addition of 11° 10′ to Ptolemy's longitudes} of the fixed stars.

Ptolemy, VII, 3 (ed. Halma vol. II, pp. 25 and 27), had set the highest value on the observations made at Rome by Menelaus, who, comparing the stars with the moon, had found Spica, or \Gr{α} Virginis, at 176° 1/4 of longitude in the night between 15 and 16 Mechir of the first year of Trajan, 845 of Nabonassar (i.e. 9–10 February 98), and the northern star of the forehead of the Scorpion, or \Gr{β} Scorpii, at 215° 55′ in the night between 18 and 19 Mechir of the same year (i.e. 12–13 February)\footnote{In the Egyptian calendar of the \emph{Almagest}, by which Nallino dates the year 885 of Nabonassar on p. 292 (20 July 137), the year 845 began on 30 July 97, so that 15 and 18 Mechir fell on 10 and 13 January 98: the nights are those of 10–11 and 13–14 January 98. The 9–10 and 12–13 February of the print are the dates of these nights in the fixed Alexandrian calendar, in which 1 Mechir is 26 January.}.

\Nal{294}Al-Battānī found that the longitudes of \Gr{β} Scorpii and \Gr{α} Leonis given by Menelaus had increased by 11° 50′ after 782 years. On this he clearly reasoned in this way: Ptolemy compiled his catalogue 41 years\PrNote{1}{294}{So al-Battānī and al-Ṣūfī; but the true interval was 40 years; see note \emph{a}, no. I (p. 292). The error, however, is of no importance, for the precession in a year is 54″ 33‴, an amount to be wholly neglected in this computation at that time. [\emph{Translator:} The print has «note b»; the interval is that of note \emph{a}, no. I, on p. 292, from the year 845 to the year 885 of Nabonassar.]} after Menelaus; in this interval the precession is 37′ 21″; so 11° 50′ − 0° 37′ 21″ = 11° 12′ 39″, that is, in round numbers, 11° 13′, must be added to Ptolemy's longitudes. But Ptolemy uses only the fractions 1/2, 1/3, 1/6 (very rarely 1/4) of a degree, so that his longitudes are expressed in whole tens of minutes. If I add 11° 13′, almost all the minutes of the longitudes will end in the figure 3, which will both seem strange and could lead someone into the error of taking uncertain numbers for exact ones. A difference of some minutes, and even of one degree, is of very little importance in the longitudes of the fixed stars; so instead of 11° 13′ I shall add only 11° 10′.\footnote{At al-Battānī's 54″ 33‴ a year, 41 years give 37′ 16″ 33‴ (at 54″ 28‴, 37′ 13″ 8‴), and 11° 50′ less 37′ 16″ 33‴ is 11° 12′ 43″ 27‴; either way, 11° 13′ in round numbers.}

Al-Battānī's reasoning would be excellent if Ptolemy had used the same annual precession as al-Battānī. But the Greek astronomer's precession was 36″; so, for the interval of 41 years, Ptolemy had added 25′, not 37′ 21″, to the longitudes of Menelaus. Al-Battānī, then, should have added 11° 50′ − 0° 25′ = 11° 25′ to Ptolemy's longitudes, instead of his 11° 10′.

It is strange that al-Battānī did not notice the discrepancy arising from this between the longitudes of the stars observed by himself and by Menelaus and the longitudes of Ptolemy's catalogue. For:

{\small\LTab{lllrr}{ & \emph{al-Battānī} & \emph{Ptolemy} & \begin{tabular}[b]{@{}c@{}}\emph{difference}\\\emph{from Menelaus}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{difference}\\\emph{from Ptolemy}\end{tabular} \\
\midrule
\Gr{β} Scorpii\PrMark{2} & 17° 45′ Scorpio & 6° 1/3 Scorpio\footnotemark{} & 11° 50′ & 11° 25′ \\
\Gr{α} Leonis & 14° 0′ Leo & 2° 1/2 Leo & 11° 50′ & 11° 30′ \\}}\PrText{2}{294}{See p. 124, note 6.}\footnotetext{The print has 6° 1/2. Ptolemy's catalogue has 6° 1/3, the 5° 55′ of Menelaus with the 25′ of Ptolemy's precession added, and with it the difference 11° 25′ of the last column is made.}

Al-Ṣūfī, in reducing Ptolemy's longitudes, avoided al-Battānī's error. For, pp. 42–43, he reckons in this way: I have compiled my catalogue for the year 1276 of the era of Dhū l-Qarnayn (beginning 1 October 964); from the time of Menelaus 866 years have elapsed. In them the precession has reached 13° 7′ 16″; Ptolemy has already added 25′ to the numbers of Menelaus, so I must add 13° 7′ − 0° 25′ = 12° 42′ to Ptolemy's. — Hence one understands why al-Ṣūfī's longitudes exceed al-Battānī's by 1° 32′, instead of the 1° 17′ that are the increase of the precession in the interval of 85 years.

II. — «\emph{We found no perceptible difference of latitude}».

Tycho Brahe, \emph{Astronomiae instauratae progymnasmata}, vol. I, p. 246, sharply rebukes al-Battānī for keeping Ptolemy's latitudes of the fixed stars, «although he gives the inclination of the ecliptic to the equator much smaller than the ancients did, namely 23° 36′ [sic]\footnote{Al-Battānī's obliquity of the ecliptic is 23° 35′.}, falling short of their record by a quarter of a degree, which could surely have brought some difference into the latitudes of the stars of his own age, once a comparison was made. But he seems to me rather to have been credulous towards his predecessors, and in this part too securely content with the findings of the ancients, than to have used any observation of his own, and that sufficiently accurate, for scrupulously investigating the latitudes of the stars; from which it is also quite clear that he either used instruments not entirely suitable and not showing everything precisely, or else carried out this inquiry too negligently».

There is no one who does not see how unjust this is. First, al-Battānī says that he found not «\emph{no difference}» but «\emph{no perceptible}» one; and indeed, in the problems solved by means of the ecliptic coordinates of the fixed stars, a discrepancy of 1/2 a degree in the latitudes was of no importance in that age. Next, it must not be forgotten that Ptolemy's latitudes contain no fraction of a degree except those that answer to 10′, 15′, 20′, 30′, 40′, 45′ and 50′; that is, they are given in minutes not precisely but only approximately, so that a safe and absolute comparison becomes impossible. \Nal{295}Lastly, al-Battānī knew that errors of some minutes could easily creep into his observations of the fixed stars. Rightly, then, he did not wish to emend Ptolemy's tables of the latitudes with very uncertain corrections. — Besides, in the interval of time between Ptolemy and al-Battānī the \emph{greatest} variation of the latitudes (which happens in the stars placed near 90° and 270° of longitude), owing to the decrease of the obliquity of the ecliptic, was only 6 minutes; or a quarter of a degree, if the obliquities found by Ptolemy and al-Battānī are considered.

\ComPar{A51c}{c}{\Go{la-n125}{p. 125, ll. 3–4}.}{}

«\emph{Besides al-dhuʾāba, al-fard and al-mirzam}»\footnote{The print has «odh-dhuʾābah».}. This passage of al-Battānī\PrNote{1}{295}{The same error, p. 126, ll. 5–6.} is strongly disapproved by al-Ṣūfī, p. 38: «Il [al-Battānī] dit encore que toutes les étoiles rapportées par Ptolémée dans le livre \emph{al-majisṭī}\PrNote{2}{295}{In writing the Arabic names in our letters I follow the system that I have used in the other parts of the book, not Schjellerup's.} sont au nombre de mille vingt deux, sans compter \emph{al-dhuʾāba}, la Chevelure\footnote{The print has «le Chevelure».}, \emph{al-fard}, la Solitaire, et \emph{al-mirzam}. Or \emph{al-fard} est la brillante étoile située sur le cou du Serpent (L’Hydre \AR{الشجاع}). Les Arabes lui ont donné ce nom, qui signifie isolée, parce qu’elle se trouve séparée des autres de même grandeur, et comme isolée \AR{منفرد} au sud. Les Arabes nomment \emph{al-mirzam} toute étoile qui précède une brillante. Ainsi l’étoile qui précède \emph{al-shiʿrā al-yamāniyya}, Sirius, et qui est à la patte de devant du Chien, celle qui précède \emph{al-shiʿrā al-ghumayṣāʾ} Procyon, se nomment \emph{les deux mirzam des deux Shiʿrā} \AR{مرزمي الشعريين}\PrNote{3}{295}{They are \Gr{β} Canis Majoris and \Gr{β} Canis Minoris.}. De même l’étoile qui est sur l’épaule gauche du Géant est appelée \emph{al-mirzam}\PrNote{4}{295}{It is \Gr{γ} Orionis.}. Quant à \emph{al-dhuʾāba}, la Chevelure, c’est une des trois étoiles que Ptolémée désigne sous le nom \emph{al-ḍafīra}, la Boucle de cheveux, et qu’il a omise dans sa nomenclature des étoiles\PrNote{5}{295}{What al-Battānī says of \emph{al-dhuʾāba} is therefore true, not false. In his catalogue Ptolemy gives three stars of Coma; but at the end of the catalogue, where he reckons up the number of the stars, he leaves them out.}; cela prouve donc qu’il n’a connu ni \emph{al-fard}, ni \emph{al-mirzam}» («He [al-Battānī] says further that all the stars reported by Ptolemy in the book \emph{al-majisṭī} are one thousand and twenty-two in number, not counting \emph{al-dhuʾāba}, the Hair, \emph{al-fard}, the Solitary One, and \emph{al-mirzam}. Now \emph{al-fard} is the bright star situated on the neck of the Serpent (the Hydra, \emph{al-shujāʿ}). The Arabs gave it this name, which means isolated, because it is separated from the others of the same magnitude and, as it were, isolated (\emph{munfarid}) in the south. The Arabs call \emph{al-mirzam} every star that precedes a bright one. Thus the star that precedes \emph{al-shiʿrā al-yamāniyya}, Sirius, which is on the forefoot of the Dog, and the one that precedes \emph{al-shiʿrā al-ghumayṣāʾ}, Procyon, are called \emph{the two mirzam of the two Shiʿrā} (\emph{mirzamā l-shiʿrayayn}). Likewise the star on the left shoulder of the Giant is called \emph{al-mirzam}. As for \emph{al-dhuʾāba}, the Hair, it is one of the three stars that Ptolemy designates by the name \emph{al-ḍafīra}, the Curl of Hair, and which he left out of his enumeration of the stars; this therefore proves that he knew neither \emph{al-fard} nor \emph{al-mirzam}»).

\ComPar{A51d}{d}{\Go{la-n125}{p. 125, ll. 10–22}.}{}

\emph{The lunar stations or mansions of the Arabs.}

In enumerating them al-Battānī fell into some errors, which al-Ṣūfī, pp. 37–38, sharply rebukes: «De même al-Battānī, lorsqu’il veut faire croire qu’il connaît les mansions de la lune et les étoiles suivant la méthode des Arabes \AR{مذهب العرب}, et en s’occupant des choses étrangères à son sujet, a mis à nu son ignorance. Il a ainsi rapporté dans son livre le nombre d’étoiles que comprend chacune des douze constellations, comme les indique Ptolémée dans son livre\footnote{The print has «libre».} \emph{al-majisṭī}, et il dit, entre autre en parlant du Bélier, que \emph{al-sharaṭāni} se trouve dans la corne et \emph{al-buṭayn} dans la queue; c’est une erreur, car \emph{al-buṭayn} se compose de trois étoiles disposées en triangle, ce qui est mentionné auparavant. Il dit aussi sur le Taureau que \emph{al-thurayyā}, les Pléiades, se trouve sur le dos et \emph{al-dabarān} à la racine de l’oreille\PrNote{6}{295}{Al-Battānī in the codex: «the Pleiades on the horn, and al-dabarān on the back»; but Plato: «on whose back is Achoria [al-thurayyā], and at the root of its horn [sic] Aldebaram is placed». This is perhaps al-Battānī's true reading; see also the catalogue of the stars, no. 8 of Taurus (vol. II, p. 156), where I have tried to explain the cause of the error.}; c’est aussi une erreur, car \emph{al-dabarān}, qui est la brillante étoile rouge des cinq de la face, se trouve à l’oeil méridional. Il dit que \emph{al-haqʿa}, \emph{al-hanʿa} et \emph{muqaddam al-dhirāʿayn}, appartiennent aux Gémeaux; c’est encore une faute, car \emph{al-haqʿa} fait part du Géant, étant située dans la tête, entre les épaules; et il ne dit pas dans quel endroit des Gémeaux sont \emph{al-hanʿa} et \emph{al-dhirāʿ}. Or, \emph{al-hanʿa} se compose de deux étoiles situées dans leurs pieds, et \emph{al-dhirāʿ} consiste de deux étoiles brillantes dans leurs têtes. Il se trompe encore en mettant \emph{al-ghafr} dans la Balance; car \emph{al-ghafr} se compose de trois étoiles, dont deux sur le pan de la robe \AR{ذيل} de la Vierge, et une sur son pied gauche; cette dernière est la plus méridionale des trois. Il place dans le Scorpion \emph{al-zubānayāni}, les deux zubānā, ainsi que \emph{al-iklīl}, la Couronne; c’est une double erreur: \emph{al-zubānayāni} appartiennent à la Balance, et sont situés sur les deux bassins, tandis qu’il a cru que c’étaient les deux serres du Scorpion, c’est-à-dire ses cornes, suivant les Arabes. \Nal{296}Il a soupçonné qu’\emph{al-iklīl} se compose de trois étoiles situées sur le front du Scorpion, dans la figure même, tandis que ce sont trois étoiles disposées en ligne transversale, au-dessus du front du Scorpion. L’une d’entre elles, la plus boréale, se trouve dans le zubānā boréal de la Balance; c’est la huitième de la table de Ptolémée, et elle est de la quatrième grandeur. La deuxième, qui est au milieu des trois, est une des étoiles autour de la Balance, en dehors de la figure; c’est la sixième de ces étoiles. La troisième enfin, qui est la plus méridionale des trois, est également au nombre des étoiles externes de la Balance, et la huitième de celles-là. Toutes trois sont de la quatrième grandeur et forment une ligne courbe, semblable à celle que présentent les trois étoiles du front. Il dit que \emph{al-naʿāʾim}, les Autruches, et \emph{al-balda}, se trouvent dans le Sagittaire. C’est une faute, car \emph{al-balda} est un endroit du ciel, en arrière d’\emph{al-qilāda}\PrNote{1}{296}{Which comprises \Gr{ξ, ο, π}, \emph{d}, \Gr{ρ, υ} Sagittarii.}, où il n’y a point d’étoiles, et c’est pourquoi on le nomme \emph{al-balda}, la Ville. J’ai vu, sur plusieurs sphères, que l’on a designé \emph{al-naʿām al-wārid}\PrNote{2}{296}{\Gr{σ, φ, τ, ζ} Sagittarii.} par \emph{al-naʿāʾim}, et \emph{al-naʿām al-ṣādir}\PrNote{3}{296}{\Gr{γ, δ, ε, η} Sagittarii.} par \emph{al-balda}. Les Arabes n’ont fait de mansion qu’au milieu entre les deux autruches. Sous le Capricorne il fait mention de \emph{saʿd al-dhābiḥ}, et \emph{saʿd bulaʿ}; c’est une faute, car \emph{saʿd bulaʿ} se trouve dans la main gauche du Verseau, au-dessus du dos du Capricorne. Il dit encore que \emph{al-fargh al-awwal} [= \emph{al-fargh al-muqaddam}] et \emph{al-fargh al-thānī} [= \emph{al-fargh al-muʾakhkhar}], sont situées dans les Poissons, mais il se trompe en cela, parce que \emph{al-farghāni}, les deux fargh, font partie de la figure du Cheval, vers le côté nord. Quant au premier \emph{fargh}, la plus boréale de ses deux étoiles, se trouve sur l’épaule droite, où commence la jambe \AR{قامة}, et la méridionale sur le dos où commence le cou. Quant au second \emph{fargh}, la plus boréale de ses deux étoiles se trouve sur le nombril (du Cheval), et en même temps dans la tête de la Femme enchainée [= Andromeda], étant commune à ces deux constellations; la méridionale est située sur les reins \AR{متن} du Cheval. Aucune de ces étoiles ne fait partie des figures zodiacales. Ainsi il n’a connu ni les Poissons, ni le Cheval» («Likewise al-Battānī, when he wishes to make it believed that he knows the mansions of the moon and the stars according to the method of the Arabs (\emph{madhhab al-ʿarab}), and busies himself with things foreign to his subject, has laid bare his ignorance. Thus he has reported in his book the number of stars that each of the twelve constellations contains, as Ptolemy gives them in his book \emph{al-majisṭī}, and, among other things, speaking of the Ram, he says that \emph{al-sharaṭāni} is in the horn and \emph{al-buṭayn} in the tail; this is an error, for \emph{al-buṭayn} consists of three stars arranged in a triangle, as was mentioned before. He also says of the Bull that \emph{al-thurayyā}, the Pleiades, is on the back and \emph{al-dabarān} at the root of the ear; this too is an error, for \emph{al-dabarān}, which is the bright red star of the five of the face, is at the southern eye. He says that \emph{al-haqʿa}, \emph{al-hanʿa} and \emph{muqaddam al-dhirāʿayn} belong to the Twins; this is again a mistake, for \emph{al-haqʿa} is part of the Giant, being situated in the head, between the shoulders; and he does not say in what place of the Twins \emph{al-hanʿa} and \emph{al-dhirāʿ} are. Now \emph{al-hanʿa} consists of two stars situated in their feet, and \emph{al-dhirāʿ} consists of two bright stars in their heads. He is mistaken again in putting \emph{al-ghafr} in the Balance; for \emph{al-ghafr} consists of three stars, two of them on the hem of the robe (\emph{dhayl}) of the Virgin and one on her left foot; this last is the most southern of the three. He places in the Scorpion \emph{al-zubānayāni}, the two Zubānā, as well as \emph{al-iklīl}, the Crown; this is a double error: \emph{al-zubānayāni} belong to the Balance and are situated on the two pans, whereas he believed that they were the two claws of the Scorpion, that is, its horns, according to the Arabs. He supposed that \emph{al-iklīl} consists of three stars situated on the forehead of the Scorpion, in the figure itself, whereas they are three stars arranged in a transverse line above the forehead of the Scorpion. One of them, the most northern, is in the northern zubānā of the Balance; it is the eighth of Ptolemy's table and is of the fourth magnitude. The second, which is in the middle of the three, is one of the stars around the Balance, outside the figure; it is the sixth of those stars. The third, finally, which is the most southern of the three, is likewise among the external stars of the Balance, and the eighth of them. All three are of the fourth magnitude and form a curved line, like the one that the three stars of the forehead present. He says that \emph{al-naʿāʾim}, the Ostriches, and \emph{al-balda} are in the Archer. This is a mistake, for \emph{al-balda} is a place in the sky behind \emph{al-qilāda} where there are no stars at all, and that is why it is called \emph{al-balda}, the Town. I have seen on several globes that \emph{al-naʿām al-wārid} had been marked as \emph{al-naʿāʾim}, and \emph{al-naʿām al-ṣādir} as \emph{al-balda}. The Arabs made a mansion only in the middle between the two ostriches. Under the Goat he mentions \emph{saʿd al-dhābiḥ} and \emph{saʿd bulaʿ}; this is a mistake, for \emph{saʿd bulaʿ} is in the left hand of the Water-pourer, above the back of the Goat. He says further that \emph{al-fargh al-awwal} [= \emph{al-fargh al-muqaddam}] and \emph{al-fargh al-thānī} [= \emph{al-fargh al-muʾakhkhar}] are situated in the Fishes, but he is mistaken in this, because \emph{al-farghāni}, the two Fargh, are part of the figure of the Horse, towards the northern side. As for the first \emph{fargh}, the more northern of its two stars is on the right shoulder, where the leg (\emph{qāma}) begins, and the southern one on the back, where the neck begins. As for the second \emph{fargh}, the more northern of its two stars is on the navel (of the Horse) and at the same time in the head of the Chained Woman [= Andromeda], being common to these two constellations; the southern one is situated on the loins (\emph{matn}) of the Horse. None of these stars is part of the zodiacal figures. So he knew neither the Fishes nor the Horse»).

After adding what I have reported in note \emph{c}, al-Ṣūfī concludes thus: «S’il [al-Battānī] eût suivi sa voie et se fût borné à ses propres doctrines \AR{مذهبه} et se fût contenté de ce qu’il a exposé dans son livre sur les sphères célestes, sur les sept étoiles [the planets] et leur mouvement, sur les éclipses du soleil et de la lune et d’autres choses (nécessaires) concernant les étoiles, il n’eût pas encouru de tels errements; on lui décernerait, à cause de sa célébrité et de sa supérieurité dans l’art, suivant la méthode des astronomes, aussi des connaissances, suivant la méthode des Arabes» («If he [al-Battānī] had followed his own way and kept to his own doctrines (\emph{madhhabuhu}), and had been content with what he set out in his book on the celestial spheres, on the seven stars [the planets] and their motion, on the eclipses of the sun and the moon and other (necessary) things concerning the stars, he would not have fallen into such errors; because of his fame and of his superiority in the art according to the method of the astronomers, people would also grant him knowledge according to the method of the Arabs»).

\Nal{297}Already before Muḥammad the Arabs had divided the zodiac into 28 parts; for they had chosen 28 places as far apart from one another as the apparent course of the moon in a day and a night. These places they had called the stations or mansions of the moon (\emph{manzil al-qamar}, plural \emph{manāzil al-qamar}). The \emph{cosmic}\PrNote{1}{297}{Not \emph{heliacal}, as Sprenger and Suter have it. See what Schjellerup noted on al-Ṣūfī, pp. 135–36.} settings of these stations, that is, their settings in the western quarter of the horizon at the time of dawn, they had called \emph{nawʾ} (plural \emph{anwāʾ}); from them they drew many weather forecasts. So, even before al-Battānī's time, some Arabs wrote special books on the \emph{anwāʾ}, such as al-Ḥasan ibn Sahl ibn Nawbakht, Ibn Qutayba, Abū Ḥanīfa al-Dīnawarī and Thābit ibn Qurra\PrNote{2}{297}{See Suter, \emph{Die Mathematiker}, pp. 16 (no. 27), 31 (nos. 57 and 60), 36 (no. 66).}.

On the Arabic lunar mansions, consult L. Ideler, \emph{Untersuchungen über den Ursprung und die Bedeutung der Sternnamen}, Berlin 1809, who used the \emph{Cosmography} of al-Qazwīnī\PrNote{3}{297}{Zakarija … El-Cazwini, \emph{Kosmographie herausgegeben von F. Wüstenfeld}, Göttingen 1848–49, vol. I, pp. 41–51 = Cairo edition of 1311 H, vol. I, pp. 68–82.}; al-Bīrūnī, \emph{Chronology}, pp. 336–356 (text and translation); al-Ṣūfī, passim; Barhebraeus, \emph{Astronomy}, pp. 122–25 of the text; al-Farghānī, ch. XX; Sprenger, in the \emph{Zeitschrift der deutschen morgenländischen Gesellschaft}, vol. XIII, 1859, pp. 162–64, who relies on al-Qazwīnī and Waṭwāṭ; Steinschneider, \emph{Ueber die Mondstationen und das Buch Arcandam}, in the Zeitschrift der deutschen morgenländischen Gesellschaft, XVIII, 1864, pp. 118–201, and XXV, 1871, pp. 379–390\PrNote{4}{297}{Of very little importance is the booklet of a very late age (eighteenth century?) \emph{Les mansions lunaires des Arabes, texte arabe en vers de Moh’ammed El-Moqri traduit et annoté par A. de C. Motylinski}, Algiers 1899.}. — A book on the cosmic settings of the lunar mansions, or on the \emph{anwāʾ}, written by ʿArīb ibn Saʿd, has been published under the title \emph{Le calendrier de Cordoue de l'année 961, texte arabe et ancienne traduction latine, publiée par R. Dozy}, Leiden 1873\PrNote{5}{297}{G. Libri had already edited the Latin version, \emph{Histoire des sciences mathématiques en Italie}, Paris 1838–41, vol. I, pp. 393–458.}.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXVIII) add that the use of the lunar mansions in astrological forecasts is set out by Albohazen Haly, \emph{De iudiciis astrorum}, Basel 1571, part VII, ch. 101, pp. 342–46 («on elections according to the motion of the moon through the mansions»), and by al-Būnī, \emph{Shams al-maʿārif} (on the magical sciences), [Cairo] 1291 H, vol. I, pp. 16–24, who also gives (pp. 23–24) extracts from the sayings of the old Arabs (\emph{asjāʿ al-ʿarab}) after a certain al-Kindī; and that Abū Maʿshar had written a special little book on elections according to the lunar mansions (\emph{al-ikhtiyārāt ʿalā manāzil al-qamar}).}

On the origin of the lunar mansions learned men disagree greatly, some looking for it among the Arabs, others among the Indians (who call the stations \emph{nakshatra}), others among the Chinese, others finally among the Babylonians. The truth is still unknown, as G. Thibaut, \emph{Astronomie, Astrologie und Mathematik} [\emph{der Inder}], Strassburg 1899, pp. 13–16, prudently warns\PrNote{6}{297}{Some things worth noting are in F. K. Ginzel, \emph{Die astronomischen Kenntnisse der Babylonier}, parts I and III (in the periodical Beiträge zur alten Geschichte, vol. I, Leipzig 1901–02, pp. 12–25 and 369–373), who defends a Babylonian origin.}.

\ComPar{A51e}{e}{\Go{la-n126}{p. 126, ll. 6–7}.}{}

«\emph{We have marked} [\emph{in the catalogue}] \emph{the stars whose qualities we found known in Ptolemy's book}».

The word \emph{mizāj}, which I have rendered «qualities», properly means «mixture» or «temperament of the body»\footnote{Nallino's Addenda et emendanda in Part II (pp. XVIII–XIX) show the astrological use of \emph{mumāzaja} and \emph{mizāj} by these examples. Abū Maʿshar, \emph{Kitāb al-qirānāt}, «the book of the conjunctions [of the planets]», says in the preface (after a Bodleian codex: Pusey's catalogue, vol. II, p. 277a, addition to no. 284): «these lines contain the exposition of the conjunctions of the planets in the twelve signs, and the exposition of their commixtures with one another through the applications»; and the same little book has a table (Pusey, p. 278a) «containing the exposition of the applications of the superior planets and their commixtures with the inferior». In Abū Naṣr al-Qummī, \emph{al-Bāriʿ}, chapter I of treatise V is entitled «on the effects of the planets in the commixtures, and the exposition of the ways of judgments» (Ahlwardt, \emph{Verzeichniss}, vol. V, p. 148, no. 5661). Al-Tahānawī, \emph{Dictionary of technical terms}, ed. Sprenger, p. 1386 (under \emph{naẓar}): «the [four astrological] aspects of the moon are called the moon's \emph{imtizājāt} or \emph{mumāzajāt}». Naṣīr al-Dīn al-Ṭūsī, \emph{al-Mukhtaṣar fī ʿilm al-tanjīm}, has a chapter XIII entitled «on the commixtures of the moon with the planets and on its translations» (Nicoll, \emph{Catalogue of the Bodleian Library}, no. 301, p. 300a). Ulugh Beg, p. 119 of the text, 164 of the translation, promises a table «for the applications of the moon to each of the planets», and the table (see the translation, p. 164, note 1) is entitled «table of the commixtures of the moon with the planets». \emph{Mumāzaja}, then, and more rarely \emph{mizāj}, are the applications of the planets to one another or to the moon. In the same sense the Greeks used \Gr{σύγκρασις}, «commixture»: Pseudo-Proclus on the \emph{Tetrabiblos}, p. 76, l. 26 f.: \Gr{χρὴ τὰς συγκράσεις μὴ μόνον ποιεῖσϑαι τοὺς πλανωμένους πρὸς ἀλλήλους λαμβάνοντα, ἀλλὰ καὶ πρὸς τὰ ζῴδια καὶ πρὸς τοὺς ἀπλανεῖς ἀστέρας τοὺς παρανατέλλοντας αὐτοῖς}, «one must make the commixtures taking the planets not only with respect to one another, but also with respect to the signs and to the fixed stars that rise beside them»; Vettius Valens begins his chapter on the influences of the applications of the planets: \Gr{ὑποτάξωμεν δὲ καὶ τὰς συμπαρουσίας καὶ συγκράσεις ἑκάστου ἀστέρος}, «let us also set out the joint presences and commixtures of each star» (\emph{Catalogus codicum astrologorum Graecorum}, IV, p. 174); a Laurentian codex (in Boll, \emph{Sphaera}, p. 10) has a chapter entitled \Gr{ἀνάκρισις ἐκ τῆς τῶν ἀστέρων συγκράσεως περὶ οὗ τις ἐρωτᾶν βούλεται}, «inquiry from the commixture of the stars into what someone wishes to ask about». More rarely \Gr{μῖξις}, as in a fragment of Palchus (\emph{Catalogus codicum astrologorum}, I, p. 114): \Gr{οὐ μόνον γὰρ τὴν τῶν ε}ʹ \Gr{ἀστέρων καὶ ἡλίου καὶ σελήνης μῖξιν πρὸς ἀλλήλους δεῖ σκοπεῖν, ἀλλὰ καὶ πρὸς τοὺς τῆς αὐτῆς φύσεως κεκοινωνηκότας τῶν ἀπλανῶν}, «for one must consider the mixture of the five stars and of the sun and the moon not only with one another, but also with those of the fixed stars that share the same nature». In this sense Firmicus Maternus uses \emph{mixtura}, ed. Kroll, I, 2: «if characters and complexions are assigned to men by the \emph{mixtures} of the stars …»; I, 4: «what would you think more difficult … than, once the courses of the stars have been found, to determine what their \emph{mixture} and radiation bring about over the whole tract of the earth?»; and often. In Syriac \emph{mūzāgā}, «mixture»: Bardesanes (154–222), \emph{Le livre des lois des pays, texte syriaque et traduction française par F. Nau}, Paris 1899, pp. 18–19 of the text, 44 of the translation: «have you read the books of the Chaldaeans of Babylon, in which it is written what the planets bring about by their commixtures in the nativities of men?». Among the astrologers \emph{mizāj} also occurs in the sense of the \emph{temperament} or \emph{nature} of each heavenly body; Nallino gives an example from the Arabic \emph{Tetrabiblos} in vol. II, p. 290. A note adds that the work of Albumasar \emph{De magnis coniunctionibus}, printed at Augsburg in 1489 and later, is not the \emph{Kitāb al-qirānāt}, as it is usually said to be (Suter too, p. 29), but the \emph{Kitāb fīhi jumal min dalālāt al-ashkhāṣ al-ʿalawiyya}, «the book containing the sum of the significations of the heavenly persons», as Steinschneider, \emph{Zur Geschichte der Uebersetzungen aus dem Indischen}, ZDMG XXV, 1871, pp. 394–95, and Loth, \emph{al-Kindī}, p. 271, recognized.}; but a little below (p. 189, l. 14 of the Arabic text) it designates at once everything that determines the position of a star, namely the longitude, the latitude and the side of the latitude\footnote{Nallino's Addenda et emendanda (Part I, p. LXXVIII) give two examples of \emph{mizāj} used in this sense, in Steinschneider, \emph{Zur Geschichte der Uebersetzungen aus dem Indischen}, in the Zeitschrift der deutschen morgenländischen Gesellschaft, vol. XXV, 1871, p. 400, who also notes that \emph{mimsāk kōl kōkāb}, «the mixture of each star», that is, its situation, occurs in the Hebrew writings of Abraham ibn Ezra (d. February 1167). But Steinschneider wrongly compares \emph{al-mumāzajāt} (the title of a book of Abū Maʿshar according to Ibn al-Qifṭī) and \emph{al-mumāzajāt bi-l-ittiṣālāt}; for these are the «commixtures [of the planets] arising from the applications», that is, the \emph{aspects} of the planets to one another (opposition, quadrature, trine, sextile), on which see al-Battānī, ch. LIV, pp. 129 ff. In Lippert's edition, p. 154, perhaps on the authority of other manuscripts, the title of that book of Abū Maʿshar is \emph{al-mizājāt}, as in al-Nadīm, p. 277, l. 17 (in Suter's translation, p. 32: «Das Buch der Temperamente», «The book of temperaments»); if this reading is true, \emph{mizāj} is to be taken in the same sense as \emph{mumāzaja}, that is, as the verbal noun of the third form. The first chapter (\emph{faṣl}) of the fifth treatise of al-Ṣūfī's unpublished \emph{Introduction to judgments} (\emph{al-madkhal fī l-aḥkām}) is «on the commixtures of the planets and the exposition of the ways of judgments» (\emph{fī mumāzajāt al-kawākib wa-dhikr ṭuruq al-aḥkām}).}. The sense, then, seems to be that al-Battānī chose stars about whose places there was no doubt or discrepancy in the manuscripts of the Arabic version of the Almagest. This interpretation is confirmed by al-Ṣūfī, p. 30: «J’ai regardé avec attention beaucoup d’exemplaires d’al-majisṭī, et j’ai trouvé qu’ils différaient par rapport à un grand nombre d’étoiles. J’ai cherché ensuite ces mêmes étoiles dans le livre d’al-Battānī, parmi celles qu’il prétend avoir observées, et j’ai trouvé qu’il avait supprimé toutes les étoiles sur lesquelles il y a, dans les exemplaires, la moindre différence. Il a supprimé ainsi beaucoup d’étoiles de la troisième et de la quatrième grandeur, tandis qu’il en rapporte beaucoup de la cinquième et de la sixième» \Nal{298}(«I looked attentively at many copies of \emph{al-majisṭī}, and I found that they differed with respect to a great number of stars. I then looked for these same stars in the book of al-Battānī, among those that he claims to have observed, and I found that he had left out all the stars on which there is the least difference in the copies. In this way he left out many stars of the third and fourth magnitude, while he reports many of the fifth and sixth»).

There is no lack of malice in these words of al-Ṣūfī; for he turns into a fault and a fraud of al-Battānī what al-Battānī himself professes to have done.

\setcounter{footnote}{0}\ComHead{On chapter 52}{A52}{}{On chapter 52}

\ComPar{A52a}{a}{\Go{la-n126}{p. 126, l. 35} ff.}{}

The doctrine of certain astrologers on the \emph{trepidation of the fixed stars.}

I. — «\emph{Ptolemy relates in his book …}». Not Ptolemy, but Theon of Alexandria (fourth century), in the \emph{Handy Tables}, ed. Halma vol. I, p. 53, chapter on the \emph{turning} (\Gr{περὶ τροπῆς}): «Since according to certain opinions (\Gr{κατά τινας δόξας}) the ancients among the astrologers (\Gr{οἱ παλαιοὶ τῶν ἀποτελεσματικῶν}) hold that the tropic points, after a certain epoch, are carried 8 degrees in the order of the signs [i.e. eastward], and afterwards go back as many, — which Ptolemy indeed does not admit, because without such a hypothesis the equinoctial computations taken from the tables agree with those deduced by instruments\PrNote{1}{298}{\Gr{Ὅπερ τῷ Πτολεμαίῳ οὐ δοκεῖ, διὰ τὸ ἄνευ τῆς ἐκ τοῦ τοιούτου ἐπιλογισμοῦ προϑέσεως, συμφωνειν τὰς ἰσημερινὰς διὰ τῶν κανονογραφιῶν ψηφοφορίας ταις διὰ τῶν ὀργάνων καταλήψεσιν}.}; so we too advise (\Gr{ὅϑεν καὶ ἡμεῖς παραινοῦμεν}) that such an opinion be not received; — we shall set out the method of computation that they used. — For, taking as the epoch at which the greatest digression of 8° eastward had been made the 128 years that preceded the reign of Augustus, and adding the 313 years that elapsed from the reign of Augustus to the reign of Diocletian, and the years that have passed since Diocletian [down to the given time], with this sum they find the place [of the tropic points], taking the motion as 1 degree in 80 years; then, taking the quotient of this division from 8 degrees, they add the remainder (which shows the degree that the tropic points have reached at that time) to the degrees of the places of the sun, the moon and the five planets taken by these computations».

Theon's words «which Ptolemy does not admit» are somewhat ambiguous; they probably mean that Ptolemy rejected that doctrine silently, never having mentioned it. Al-Battānī, on the contrary, understood that Ptolemy had mentioned those astrologers and refuted them\PrNote{2}{298}{Delambre himself, \emph{Histoire de l'astronomie ancienne}, vol. II, pp. 625–27, appears somewhat uncertain in interpreting the passage of Theon. See the opinions of Letronne and Martin, which I shall cite below.}.

The other Arab writers cite Theon, not Ptolemy, as witness of the doctrine of trepidation\PrNote{3}{298}{The Hispano-Jewish Abraham bar Ḥiyya, who, as we shall see below, says that trepidation was not unknown to Ptolemy, took his notice from al-Battānī's work itself.}. Thābit ibn Qurra (d. 288 H, 901), in the letter to Isḥāq ibn Ḥunayn\PrNote{4}{298}{He died in the month of Rabīʿ II 298 H, that is, at the end of the year 910; Suter, \emph{Die Mathematiker}, pp. 39–40, no. 74.} that Ibn Yūnus, ch. IV (in Caussin, p. 116), has handed down to us, rightly says: «Some, whom Theon and others mention and say were astrologers (\emph{aṣḥāb al-aḥkām}), thought that the zodiac has a motion by which it advances 8° and afterwards returns as many; and that this motion completes one degree in every 80 years».

\Nal{299}Likewise Alpetragius, or al-Biṭrūjī, whose words I give after the Latin version made from a Hebrew version\PrNote{1}{299}{\emph{Alpetragii Arabi} [sic] \emph{planetarum theorica phisicis.} [sic] \emph{rationibus probata, nuperrime Latinis litteris mandata a Calo Calonymos Hebreo Neapolitano}, Venice 1531, ff. 11v–12r. — Alpetragius lived in the twelfth century; Suter, p. 131, no. 325.}: «The predecessors, such as Hermes, and the later ones among those who devote themselves to images [= the astrologers, \Gr{ἀποτελεσματικοί}] say that these stars have some motion in the order of the signs, and sometimes against it, as if this were for them something known by itself or handed down by their elders. And when the later ones came, such as the Chaldaeans and those who found the motion of these stars before the age of Bactenzar [= Bukhtanaṣṣar, Nabonassar], to demonstrate the truth of what the earlier ones had learned, they did not find a motion for them, and they gave up that motion spoken of by the first ancients». He adds that Hipparchus and Ptolemy deduced a continuous precession of the fixed stars from the observations of Timocharis, Aristyllus and Menelaus; then he goes on thus: «And someone after Ptolemy, namely Taun [= Theon] of Alexandria\PrNote{2}{299}{He ascribes to Theon himself what Theon only relates of certain astrologers.}, was of the opinion that the fixed stars have a motion of access and a motion of recess, each of which consists of eight degrees, and that besides this they also have a motion in the order of the signs of one degree in every hundred years. This motion the later ones rejected, finding by observation their places to be other than the places in which they were situated in their former location; for they add something and take away something according to the times determined for them. Further, Albategnus declared that the fixed stars run from the point of the vernal equinox in equal times with a different course, and therefore he left this motion aside».

Similarly Ibn al-Qifṭī (d. 646 H, which began on 25 April 1248) thinks that Ḥabash\PrNote{3}{299}{We have Ibn al-Qifṭī's passage in print in the notes to \emph{Kitâb al-Fihrist herausgegeben von G. Flügel, J. Roediger und A. Müller}, Leipzig 1871–72, vol. II, p. 130. — Ḥabash had professed trepidation only in his youthful book of tables, adapted to the Indian doctrines; in his later books, such as the one in the Berlin codex, he used a continuous precession.} adapted the Indian notion of trepidation to the precepts of Theon of Alexandria; and Barhebraeus\PrNote{4}{299}{\emph{Gregorii Abulpharagii sive Bar-Hebraei Chronicon Syriacum, ediderunt et verterunt P. J. Bruns et G. Kirsch}, Leipzig 1789, p. 59 of the text, 56 of the translation = \emph{Bar Hebraei Chronicum Syriacum e codd. mss. emendatum} [\emph{edidit P. Bedjan}], Paris 1890, p. 54. — See Barhebraeus' \emph{Syriac astronomy}, pp. 103–104 of the text.} says of Theon: «Among his books, which are celebrated throughout almost the whole world, is … the book of the Canon, in which he set out the method by which the change of the tropic points would be computed, if they advanced one degree in every 80 years up to eight degrees and afterwards went back; which Ptolemy did not admit, because without this addition the computations agree with the motions deduced with the help of the instruments that serve for observations»\PrNote{5}{299}{Barhebraeus in his \emph{Chronicle} thinks that Theon flourished in the same age as Ptolemy, namely under the emperor Titus Antoninus. See J. Lippert, \emph{Studien auf dem Gebiete der griechisch-arabischen Uebersetzungslitteratur}, Braunschweig 1894, p. 40.}.

II. — This passage of al-Battānī has already been weighed by Letronne\PrNote{6}{299}{\emph{Nouvelles recherches sur le calendrier des anciens Égyptiens}, Mémoire II, § 4, pp. 103 ff. (in Mémoires de l'Académie des Inscriptions, vol. XXIV, part 2, 1864).} and Th. H. Martin\PrNote{7}{299}{\emph{Mémoire sur cette question: La précession des équinoxes a-t-elle été connue des Égyptiens ou de quelque autre peuple de l'antiquité avant Hipparque?}, ch. V, p. 450 (in Mémoires présentés à l'Académie des Inscriptions par des savants étrangers, 1st series, vol. VIII, part 1, 1869). — Martin knew the passage of al-Battānī only from Letronne's dissertation.}; not rightly, however, for they thought that al-Battānī spoke of Arab astrologers and counted Ptolemy among those who had thought the doctrine of trepidation true. \Nal{300}Both, however, rightly judged that those words of Theon, \Gr{ὅπερ τῷ Πτολεμαίῳ οὐ δοκεῖ}, mean that Ptolemy thought such a doctrine not even worth mentioning.

The doctrine of trepidation, which is also mentioned by Proclus\PrNote{1}{300}{\emph{Hypothèses de C. Ptolémée et Hypotyposes de Proclus Diadochus} [\emph{publiées et}] \emph{traduites par Halma}, Paris 1820, p. 88: «But others have thought that the tropic points do move; not, however, through the whole circle [of the ecliptic], but some degrees, and afterwards go back again by the same».} in the fifth century, arose, both think\PrNote{2}{300}{Letronne, § 4, pp. 106–110; Martin, ch. IV, pp. 445–447.}, from the wish to reconcile with each other the Chaldaeo-Egyptian hypothesis of immovable equinoctial points and the theory of precession that Hipparchus had deduced from observations made over less than two centuries. Those eight degrees, they think, come from a change, wrongly interpreted, that Hipparchus brought into the division of the ecliptic when, following the custom of the more ancient astronomers, he restored the beginnings of Aries, Cancer, Libra and Capricorn to the equinoctial and solstitial points; these beginnings Meton, Eudoxus and others had put 8° to the west of the equinoxes and solstices.

What Letronne and Martin say of Eudoxus (in the second half of the fourth century BC) and of Meton (in the first half of the fifth)\footnote{Meton observed the summer solstice at Athens in 432 BC (Ptolemy, \emph{Almagest} III, 1), in the second half of the fifth century.} must not be thought true; for it is reported by Columella\PrNote{3}{300}{\emph{De re rustica}, IX, 14: «From the first equinox, which is completed in the month of March, about the eighth day before the Kalends of April, in the eighth part of Aries. … Nor does the reckoning of Hipparchus escape me, which teaches that the solstices and equinoxes are completed not in the eighth but in the first parts of the signs. But in this rural discipline I now follow the calendars of Eudoxus and Meton and of the ancient astrologers, which are fitted to the public sacrifices; because that old opinion, familiar to the farmers, is also the better».}, of little authority in these matters. Hipparchus\PrNote{4}{300}{\emph{Enarrationes ad Arati et Eudoxi Phaenomena}, book II, ch. III: «First it must be understood that the division of the zodiacal circle is so made by Aratus that it begins from the tropic and equinoctial points, and these are the beginnings of the signs. But Eudoxus divides it so that those points are the middles: the former of Cancer and Capricorn, the latter of Aries and Libra. … In this manner [that of Aratus] almost all or most of the ancient mathematicians divided the zodiacal circle. … But Eudoxus makes it plain that he places the tropic points in the middles of the signs by these words: The second is the circle on which the summer turnings (\Gr{ϑεριναὶ τροπαί}) take place; on it lies the middle of Cancer. Again: the third, he says, is the circle on which the equinoxes take place; on it is placed the middle of Aries and of Libra. The fourth, on which the winter turnings happen; on it is the middle of Capricorn. He shows this very thing more plainly also where, treating of the colure circles, which are drawn through the poles and the tropic and equinoctial points, he says thus: There are two other circles, cutting each other in two at right angles through the poles of the world; on them are these stars: first the ever-visible pole of the world; then the middle of the Bear in breadth, and the middle of Cancer. A little later he adds: And the tail of the Southern Fish, and the middle of Capricorn». — The \emph{Parapegma} added to Geminus' \emph{Elements of astronomy} disagrees with Hipparchus; for one gathers from it that Callippus (330 BC) and Euctemon put the summer solstice at the beginning of Cancer, but Eudoxus the winter solstice at 4° of Capricorn and the vernal equinox at 6° of Aries. Schiaparelli pointed out the passage to me.}, on the contrary, expressly states that Eudoxus put the equinoctial and solstitial points in the \emph{center}, i.e. at 15°, of the signs of Aries, Cancer, Libra and Capricorn; and those who have written on Greek astronomy in our time do not doubt it\PrNote{5}{300}{Except P. Tannery, \emph{Recherches sur l'histoire de l'astronomie ancienne}, Paris 1893, p. 130, who says: «Il [Hipparchus] a donné un sens mathématique précis à des textes d’Eudoxe qui n’indiquaient que des tracés approximatifs, et il en a profité pour critiquer plus à son aise les descriptions du Cnidien …» («He gave a precise mathematical sense to texts of Eudoxus that indicated only approximate drawings, and took advantage of it to criticize the descriptions of the Cnidian more at his ease …»).}. Nor does Schiaparelli doubt it, who explains Columella's error to me in this way: in Eudoxus' time the Greeks began the year in summer, whence came the custom of beginning the zodiac with Cancer, which appears from the passage of Hipparchus just cited and from the \emph{Parapegma}, or calendar, placed at the end of Geminus' \emph{Elements of astronomy}. The constellation of Cancer occupies about half a sign, i.e. about 15 degrees. Some grammarian, having heard that Eudoxus put the summer solstice in the middle of Cancer, confused the \emph{dodecatemories} with the \emph{constellations} and thought that Eudoxus put the summer solstice at 7° 1/2 of Cancer, that is, in the \emph{eighth} degree. \Nal{301}That grammarian or astrologer probably lived after the time when the Greek astronomers came to know the use of degrees, that is, after the middle of the second century BC.

It is certain, as Bouché-Leclercq, \emph{L'astrologie grecque}, Paris 1899, p. 129, note 1, sets out, that Manilius (first century), Pseudo-Manetho (second and third) «et autres astrologues routiniers» («and other astrologers of routine») began the four parts of the year from the \emph{eighth} degrees of the signs; to these authors both Columella (first century) and Hyginus\PrNote{1}{301}{\emph{Astronomicon}, ed. Bunte, p. 101: «The sun begins to rise from the eighth part of all the signs …». I owe the passage to Schiaparelli. — Achilles Tatius, \emph{Isagoge ad Arati Phaenomena}, ch. 23: «This turning (or solstice, \Gr{τροπήν}) some hold to be made by the sun about the beginning of Cancer, others about the eighth part, others about the twelfth, others about the fifteenth».} can be added. — But the origin of such a custom is to be sought among the ancient Chaldaeans; for F. X. Kugler, \emph{Die babylonische Mondrechnung}, Freiburg im Breisgau 1900, pp. 79, 99, 104, 212, has deduced from the cuneiform tablets that the Babylonians, already in the fourth and third centuries BC, put the four points of the year at 8° 15′ (sometimes 10° and 8° 0′ 30″) of Aries, Cancer, Libra and Capricorn according to the fixed Babylonian ecliptic, or at 5° of the same signs according to our moving ecliptic and Hipparchus'.

It seems to me worth mentioning that al-Bīrūnī, \emph{Chronology}, pp. 325–26 of the text, 322 of the translation, already saw that those 8 degrees of the astrologers who professed trepidation are to be connected with the Chaldaean way of beginning the parts of the year, and erred only in taking the doctrine of trepidation to be very ancient. For he says: «The authors disagree among themselves on the beginnings of the four parts of the year. Ptolemy, in his Introduction to the spherical art (\emph{al-madkhal ilā l-ṣināʿa al-kurriyya})\footnote{Nallino's Addenda et emendanda (Part I, p. LXXVIII) add that the title of this book of Ptolemy named by al-Bīrūnī agrees with no. 24 of the works translated from the Arabic by Gerard of Cremona in the catalogue edited by Boncompagni (\emph{Della vita e delle opere di Gherardo Cremonese}, Rome 1851, p. 5, from vol. IV of the Atti dell'Accademia Pontificia de' Nuovi Lincei): «\emph{Liber introductorius ptolomei ad artem spericam}»; and that al-Masʿūdī, \emph{Tanbīh}, pp. 69–70, quotes a passage from the same book (\emph{al-madkhal ilā l-ṣināʿa al-kurriyya}).}, says that the Greeks put these beginnings at the entry of the sun into the equinoctial and solstitial points. The Chaldaeans are said\footnote{Nallino's Addenda et emendanda in Part II (pp. XIX–XX) add that, as Suter notes (Bibl. Math., 1904, pp. 84–85) after Steinschneider, that \emph{Introductorium Ptolemaei ad artem sphaericam} is the Arabic version of the \emph{Elements of astronomy} (\Gr{Εἰσαγωγὴ εἰς τὰ φαινόμενα}) commonly ascribed to Geminus (\Gr{Γεμῖνος}). The passage cited by al-Bīrūnī is on p. 286 of Manitius' edition, from the Latin version that fills a gap of the Greek text at I, 9: «and the two turnings [i.e. the tropics] and the two equalities occur, according to the opinion of the Greek judicial astrologers, in the first degrees of these signs, and according to the opinion of the Chaldaeans they occur in the eighth degrees of these signs. … And there is no difference between the Greeks and the Chaldaeans except in the division of the signs, since the first points of the signs do not coincide for them, but among the Chaldaeans they precede by 8 degrees. So the point of the summer tropic is, according to the opinion of the Greeks, in the first part of Cancer, and according to the opinion of the Chaldaeans in its eighth part. And the matter runs likewise in the other points». So in al-Bīrūnī's text edited by Sachau, for \AR{وحُكي}, «and [the Chaldaeans] are said», one must read \AR{وحَكَى}, «and [Ptolemy] relates». The passage cited by al-Masʿūdī is put together from Geminus XVI, 19 and 21–24. By these findings Fr. Boll, \emph{Sphaera}, p. 339, note 5, is to be corrected: «the question remains open whether they [the Babylonians] put the cardinal points of the year in the middle of the signs or, as Eudoxus did in his calendrical writings, on the eighth degree, or rather day. The latter is asserted by Albirūni, appealing to a passage of Ptolemy not found so far (cf. Cumont, Textes et monuments de Mithra, I, 92, 1). … Astrological practice indeed speaks for Eudoxus' having had the division \Gr{κατὰ μέσα τὰ ζῴδια} also from the Babylonians». A note adds that Geminus lived in the first century BC; Manitius (\emph{Gemini Elementa astronomiae}, Leipzig 1898, pp. 237–252) shows that the book known to us is only an epitome, made in the fourth or fifth century, of the work \Gr{ἐξήγησις Γεμίνου τῶν Ποσειδωνίου περὶ μετεώρων}, and judges (p. XX) that the Greek codex used by the Arabic translator, whose version Gerard of Cremona rendered into Latin, must have been far older than ours.} to have placed such beginnings 8° after the equinoxes and solstices; which I think [was said] because of the lag of their computations (in the tables ascribed to them) behind what the observations and the tables of the Greeks required; and that this amount of 8 degrees was fixed because they thought that the difference arose from a motion of the sphere forward and backward, whose greatest amount was 8 degrees. But what they meant God knows best. The explanation of this motion, the best and most apt of all, is in the \emph{zīj al-ṣafāʾiḥ}, whose author is Abū Jaʿfar al-Khāzin\PrNote{2}{301}{He died between about 350 and 360 H (961–971); Suter, p. 58, no. 124.}, and in the book on the motions of the sun that Ibrāhīm ibn Sinān\PrNote{3}{301}{A grandson of the celebrated Thābit ibn Qurra; he died, aged 38, in the month of Muḥarram 335 (August 946); Suter, p. 53, no. 113.} composed».

Al-Battānī, p. 127, l. 14, puts those astrologers \emph{before} Hipparchus; Letronne and Martin show by strong arguments that they flourished without doubt \emph{after} Hipparchus, but perhaps before Ptolemy. Another indication of this is perhaps given by the amount of precession they took, namely 1 degree in 80 years, or 45″ a year\PrNote{4}{301}{Not 40″, as Letronne, p. 110, and Martin think; I have spoken of this error on p. 206.}, which differs not a little from Ptolemy's annual precession of 36″. For if Hipparchus' tropical year is compared with his sidereal year, an annual precession of 46″.807 is deduced, or a motion of 1° in about 77 years; and those astrologers seem to me to have taken this Hipparchian precession and to have lessened it by a wholly imperceptible amount, to make the computations simpler.

Thābit ibn Qurra, who in the letter mentioned earlier (p. 298) shows himself uncertain of the true motion of the fixed stars because of the many discrepancies between the Greek and the Arabic observations, in a later (as it seems) little book \emph{on the motion of the eighth sphere} puts forward an ingenious doctrine of trepidation and mentions this chapter of al-Battānī\PrNote{5}{301}{Vatican codex Lat. 4275, f. 84v, col. II; another Latin version is in Vatican codex Lat. 4083, where this passage is on f. 55v. — See Delambre, p. 74, who used a Paris codex.}: \Nal{302}«And that is why Ptolemy received that the fixed stars revolve one degree in 100 years, inasmuch as he counted their longitudes from the equator of the day, and made it necessary that they are not fixed; so he thought that they move with a continuous motion in the order of the signs … And the observers found the motion of the fixed stars to be one degree in 66 years, and they excepted, according to Ptolemy and Abrachis [= Hipparchus], in the southern part near its end in the south; so there was slowness of the variation\PrNote{1}{302}{A very obscure passage. In the version of codex 4083: «But others who considered this motion after Ptolemy found that it contains [?] the space of one degree in 66 years. Whence at last they corrected Ptolemy and Abracis in what they had constructed [?] about the southern part, about the end of the southern part. For they found the motion to be slowed».}. Then, after Ptolemy, the head of Aries approached the equator of the day and cut it, and came to be in the northern part, and the motion was swift. Yet the exception according to Ptolemy did not happen as it should have. Therefore Albategnj doubted about it, and said: I see that this exception is not according to the proportions in swiftness and slowness. So there was a motion in the sphere that we do not know and do not comprehend; and let whoever comes after us consider and verify it, as we have done. Then, after this speech of his, he returned to what was worthier, more fitting and more probable along the path of estimation, so that his work might be good and he might have accomplished something [?]. We, however, shall mark this motion and its various positions, by the blessings of God».\footnote{Nallino's Addenda et emendanda (Part I, pp. LXXVIII–LXXIX) give better readings of this passage from three other codices (described in the preface, p. LXVIII), leaving aside the copyists' evident errors. After the amounts of the obliquity of the ecliptic according to the Indians, Ptolemy and the astronomers of the caliph al-Maʾmūn, Thābit goes on: «And it happens to this motion described above that it is found of slow variation and of swift variation; and that is because, when the head of Aries is 90 degrees of its small circle away from the equator of the day, on the two sides of north and south, the access will then be of swift motion. And so the observers found; and that is why …», followed by the passage given here. In it the codices A, B and F read «found» (\emph{reperit}) for «received» (\emph{recepit}); then come «since» (\emph{quoniam}) for «inasmuch as» (\emph{quatenus}), and \emph{moverentur} for \emph{moventur}; the words left out at the dots are «and he excepted, according to Abrachis, about one day in the time of the year in about 300 years» (A and V omit «according to»); A and B rightly read \emph{aequatori}, «approached the equator»; for «Yet the exception … did not happen» the true reading is «so the exception … necessarily happened» (\emph{necessario igitur facta est}); A, B and F better read «I see that this exception does not proceed according to», and the true reading is then «the proportion»; the next sentence reads «If, then, there is a motion in the sphere that we do not know and do not comprehend, then let whoever comes after us consider and verify it», A, B and F rightly having «then» (\emph{tunc}) for «and» (\emph{et}); and A, B and F read «his operation» (\emph{operatio}) and confirm the reading «had accomplished» (\emph{perfecisset}).}

Lastly I shall give the words of the Hispano-Jewish Abraham bar Ḥiyya\PrNote{2}{302}{Ch. X, pp. 196–200 of the Hebrew text (a Latin version of this chapter is lacking). — On that book see p. 287.} that concern this chapter of al-Battānī. He says that «the sages of India, all the inhabitants of the land of the Romans and the ancients among the sages of the Chaldaeans held only this opinion of the fixed stars: that the stars do not run through the whole heaven, but move only eight degrees of the zodiac forward and back, to the east and to the west. The cause of this motion is the pole of the ecliptic, which revolves to the east and the west on a small circle [whose diameter is] 8° of the zodiac. That pole completes the [whole] circle in 1600 years; because of [this] going round of the pole on the circle some learned men imagined that the fixed stars go round the whole heaven, since that secret was not manifest to them and they did not know the revolution of the pole of the ecliptic, by which the fixed stars move from west to east for 800 years, and afterwards are brought back again westward to their former place after 1600 complete years. … These are the things that the Indians tell in defense of their opinion. — Ptolemy mentioned this motion [of trepidation], but would neither reject it nor approve it. — The sages of Ishmael [i.e. the Arabs] who lived in the time of [the caliph] al-Maʾmūn gathered their strength to overturn the arguments of the Indians. Among them al-Battānī, to refute the Indian opinion, said that the ancients who lived before Ptolemy observed the positions of those stars and set them down in their books; that 420 years later Ptolemy came, determined their positions and found between his observations and those of the ancients a difference of 4° 1/5; whence he deduced that their motion completes 1° in 100 years. About 720 years after Ptolemy, al-Battānī came; he gave himself to these matters, and between his own investigation and Ptolemy's he found a difference of about 11°, from which he deduced that their advance had been 1° 1/2 in 100 years. So it has been found that from the time of the ancients to al-Battānī's age, in 1140 years, the fixed stars advanced 15° 1/5; whereas according to the pronouncements of the Indians it should have been only 11° 36′, if we take the beginning of the computation from the advance, or 3° 36′, if from the return or from the middle point of the direct motion. Similarly, between Ptolemy and al-Battānī only 7° 1/5 eastward should have been found to add to Ptolemy's place, if we begin from the return. And we may begin indifferently from the middle point of the advance or from the middle of the return. \Nal{303}— A great argument against them is that they said that the fixed stars advance and return 8 degrees, whereas according to al-Battānī's observation they have advanced 15° from the place that they held at the time of the observation of the ancients. The opinions of the Indians, then, are overturned and demolished, if what al-Battānī relates is true».

III. — Al-Battānī names only \emph{ancient} astrologers, although, as has already appeared from what we have said, there was no lack among the Arabs of men who professed that doctrine. They had mostly received it from the Indians\PrNote{1}{303}{Already in 499 Āryabhaṭa professed trepidation; most of the later Indians followed it, few a continuous precession. See Colebrooke's work already cited on p. 293, Whitney's notes on the \emph{Sūrya-Siddhānta} III, 12 (pp. 244–48), and Th. H. Martin, ch. VI, § 5, pp. 482–90. They took the arc of the oscillation variously, some 48°, some 54°, and so on.}: so Ḥabash in his first book (not in the later ones), in which, as Ibn al-Qifṭī attests, he followed the computations of the Indian book \emph{al-Sindhind} (i.e. \emph{Siddhānta}); so Muḥammad ibn Ismāʿīl al-Tanūkhī\PrNote{2}{303}{Of uncertain date, but before 1250; Suter, \emph{Die Mathematiker}, pp. 196–97, no. 489.}, who, to acquire perfect knowledge, «traveled through various regions and visited India, whence he brought foreign notions of astronomy, such as the motion of advance and return [i.e. trepidation] and others»\PrNote{3}{303}{Ibn al-Qifṭī in Casiri, \emph{Bibliotheca Arabico-Hispana Escurialensis}, Madrid 1760–70, vol. I, pp. 429–30, and in Sédillot's introduction to the text of Ulugh Beg, p. LXXXVIII.}; so finally Ibn al-Adamī\PrNote{4}{303}{On him, Suter, p. 44, no. 82.}, who, in a book published after his death by a pupil in the year 308 H (beginning 22 May 920), «computed the motions of the stars by the method of [the book] \emph{al-Sindhind}, and told some things about the motion of advance and return of the heavenly sphere that no one had set out before him. Before the appearance of this book things were heard about that motion that could neither be understood nor reduced to a fixed rule; but when this book came out, the form of that strange motion could be understood, and this was the reason why [many] considered that doctrine attentively. Ṣāʿid ibn al-Ḥasan al-Andalusī\PrNote{5}{303}{Suter, pp. 103–07, no. 244; he died in the month of Shawwāl 462 H (July–August 1070).}, judge of Toledo, says: After reading this book, things about that motion became clear to me that I think have not yet become clear to anyone, and I perceived in it causes that I have set out in my book entitled \emph{The correction of the motions of the stars}»\PrNote{6}{303}{Ibn al-Qifṭī in Casiri, vol. I, p. 430, and Sédillot, p. XXXV; I have completed the Arabic text from a codex of the Library of the Lincei, f. 92r–v. [\emph{Translator:} The print has «complevi teuns codice», with a misprinted word.]}.

Some Arabs also came to the hypothesis of trepidation by the Greek road; among them Thābit ibn Qurra, who, as we saw on pp. 298 and 301–02, built a new theory\PrNote{7}{303}{On it, Delambre, pp. 73–75.}, chiefly on the words of Theon and the uncertainty of the old observations of the motion, so as to explain in some way the variations of the obliquity of the ecliptic, the various amounts of the length of the year and the discrepancies in the motion of the fixed stars. Alpetragius (see above, p. 299) cites the authority of the fictitious and most ancient philosopher Hermes, whose apocryphal or pseudepigraphic works the Arabs had translated from the Greek; finally Augustinus Ricci says that he learned from his teacher Abraham Zacut\PrNote{8}{303}{A Spanish Jew who lived at the end of the fifteenth century and drew his astronomical learning from Arabic and Hebrew books. He took these things on trepidation from ch. VI of the second treatise of the book \emph{On the foundation of the world} (\emph{Yĕsōd hā-ʿōlām}), which Isaac Israeli (Yiṣḥāq ben Yōsēph Yiçrĕʾēlī) had written at Toledo in 1310.} that the Arabic doctrine of trepidation rests on two observations of the stars, which Hermes had made 1985 years before the epoch of Ptolemy's catalogue and by which the longitudes of the stars had been found 7 degrees greater than Ptolemy's longitudes\PrNote{9}{303}{A. Ricius, \emph{De motu octavae sphaerae, opus mathematica atque philosophia plenum}, Paris 1521, p. 23; the passage was already pointed out by I. B. Riccioli, \emph{Almagestum novum}, vol. I, p. 166 (but from the earlier edition of Ricius, of 1513), and by Th. H. Martin, ch. V, p. 448. — Ricci was born at Bodincomagus, or Casale Sant'Evasio, today Casale, in Piedmont, in northern Italy.}.

\Nal{304}In the fourth century H (the tenth AD) Abū Jaʿfar al-Khāzin\PrNote{1}{304}{Not to be confused with al-Khāzinī.} and Ibrāhīm ibn Sinān, as we saw on p. 301, followed the doctrine of trepidation. But after this age the astronomers who flourished in the eastern part of the caliphate, from Egypt to farthest India, rejected trepidation\PrNote{2}{304}{See especially Naṣīr al-Dīn al-Ṭūsī, \emph{al-Tadhkira}, treatise II, ch. IV, and his commentator Qāḍīzāde, Laurentian codex, ff. 39v–40v.}. Not so, however, in western Africa and in Spain, where Arzachel (al-Zarqālī), Ṣāʿid al-Andalusī, Alpetragius and Abū ʿAlī al-Ḥasan (Aboul Hhassan) tried to explain by the doctrine of trepidation the discrepancies between the most ancient observations and the Arabic ones. From their writings the Latin \emph{Alfonsine Tables} (of the year 1251) and many European astronomers down to the middle of the sixteenth century received it.

\ComPar{A52b}{b}{\Go{la-n127}{p. 127, ll. 12–13}.}{}

\emph{The tropical year of 365\textsuperscript{\itshape d} 6\textsuperscript{\itshape h} 12\textsuperscript{\itshape m}} that those astrologers used.

I never find it mentioned in the Greek writers; it does not differ from the year that al-Battānī, in chapter XXVII, ascribes to «certain Egyptians and Babylonians», on which I have spoken at length on pp. 204–209. It is likely that those Egyptians and Babylonians are none other than these astrologers, whom al-Battānī, wrongly indeed, puts before Hipparchus. Nor must it be forgotten that the Orientals often ascribe the invention of the doctrine of trepidation to Hermes Trismegistus and to the most ancient Chaldaeans and Egyptians, as appears from the passages of al-Bīrūnī, Alpetragius, Abraham bar Ḥiyya and Ricius cited in note \emph{a}. This is perhaps not false, if for the most ancient Chaldaeans and Egyptians we put the Chaldaeans and Egyptians who lived after Hipparchus.

\setcounter{footnote}{0}\ComHead{On chapter 53}{A53}{}{On chapter 53}

\ComPar{A53a}{a}{\Go{la-n128}{p. 128, l. 12} ff.}{}

I have used the name \emph{revolution of the years} because it is in common use among all our astrologers; but it would have been clearer to say «on the conversion of civil years into tropical years». For a very frequent problem in astrology is this: someone was born in the year 1100 of Dhū l-Qarnayn, on the 26th of the month Aylūl, at 17\textsuperscript{\itshape h} 45\textsuperscript{\itshape m}, the sun being at the degree \emph{x} of the ecliptic; one seeks the moment at which, in the year 1126 (i.e. at the completion of the twenty-sixth year of his age, or in the course of the twenty-seventh), the sun will return to the same point. This computation is called the \emph{revolution of the years of the nativities} (\emph{taḥwīl sinī al-mawālīd}); but if it concerns not the life of a man but the vicissitudes of cities, peoples, nations and so on, for which the computation is mostly drawn from the great conjunctions of the planets, it is called the \emph{revolution of the years of the world} (\emph{taḥwīl sinī al-ʿālam}). — Al-Battānī treats the same subject more briefly in appendix E, p. 148.

The mathematical computation is very easy, and it is set out in all the astronomical books of the Arabs. But the astrological predictions to be drawn from it make up an enormous and extremely obscure and intricate matter; so very many of the Arabs\PrNote{3}{304}{Suter mentions ten of them even before al-Battānī's time: nos. 7, 8, 17, 26, 30, 34, 45, 53, 62, 68. The books of Messahala (Māshāʾallāh) and of Albumasar (Abū Maʿshar) exist in printed Latin versions.} composed special books on the revolutions of the years. The Arabs themselves knew a book of the philosopher Hermes on the revolutions of the nativities, translated from the Greek, whose Latin version, made from the Arabic, has been printed several times. \Nal{305}The Greek texts, however, are unknown today, as Bouché-Leclercq attests, \emph{L'astrologie grecque}, Paris 1899, p. 506, note 2: «Je suppose que ce sont ces renouvellements et contrôles du thème de géniture que l’annotateur de Paul d’Alexandrie appelle des \Gr{ἀντιγενέσεις}. A part cette mention problématique et de basse époque\PrNote{1}{305}{For the annotator published by Andreas Schato belongs to the Middle Ages. [\emph{Translator:} The print has «adnotator Schaton»; Nallino's Addenda et emendanda (Part II, p. XXVII) correct it to «the annotator published by Andreas Schato» (Pauli Alexandrini \Gr{Εἰσαγωγὴ εἰς τὴν ἀποτελεσματικήν}, \emph{Rudimenta in doctrinam de praedictis natalitiis}, Wittenberg 1586).]}, je ne trouve pas trace du système dans les textes grecs publiés jusqu’ici» («I suppose that these renewals and checks of the theme of nativity are what the annotator of Paul of Alexandria calls \Gr{ἀντιγενέσεις}. Apart from this problematic mention, of a late age, I find no trace of the system in the Greek texts published so far»).

\setcounter{footnote}{0}\ComHead{On chapter 54}{A54}{}{On chapter 54}

\ComPar{A54a}{a}{\Go{la-n130}{p. 130}, l. 5.}{}

«\emph{Let it recede by the space of half of both bodies}».

Somewhat differently in the Greek text of the \emph{Tetrabiblos} I, 24\PrNote{2}{305}{I, 21 in the Latin version from the Greek printed at Frankfurt in 1622 (\emph{C. Ptolemaei de praedictionibus astronomicis, cui titulum fecerunt Quadripartitum, libri IV.} Editio posterior). The author of this most elegant version is unknown.}: \Gr{καὶ καϑόλου δὲ συνάπτειν μὲν λέγονται τοῖς ἑπομένοις οἱ προηγούμενοι, ἀπεῤῥυηκέναι δὲ οἱ ἑπόμενοι τῶν προηγουμένων, ἔφ’ ὅσων ἂν μὴ μακρὸν ᾖ τὸ μεταξὺ αὐτῶν διάστημα}, «and in general the preceding are said to apply to the following, and the following to flow away from the preceding, \emph{provided that the interval between them is not long}».

Likewise Pseudo-Proclus and Porphyry do not determine the size of the interval\PrNote{3}{305}{\emph{In Cl. Ptolemaei Quadripartitum enarrator ignoti nominis, quem tamen Proclum fuisse quidam existimant. Item Porphyrii philosophi introductio in Ptolemaei opus de effectibus astrorum.} [Greek and Latin]. Basel 1559, p. 11 of Pseudo-Proclus, 187 of Porphyry.}.

But in the two Latin versions of the \emph{Tetrabiblos} that were made from the Arabic and printed with the version of the commentary of ʿAlī ibn Riḍwān\PrNote{4}{305}{\emph{Liber Quadripartiti Ptolemaei, Centiloquium eiusdem}, etc., Venice 1519.}, the matter is set out as in al-Battānī; for the one has: «When the planets go so as to approach others, it is called their application, unless they are far removed from them, passing \emph{the half of the bodies of the two planets}, whether the application is bodily or by way of one of the other figures mentioned»; the other\PrNote{5}{305}{This too is printed at the end of the work entitled \emph{Iulii Firmici Materni iunioris Siculi Astronomic\Gr{ῶ}n libri VIII per Nic. Prucknerum nuper ab innumeris mendis vindicati}, Basel 1533 (or 1551, as in other copies).}: «… that the planets that precede, and that seek the conjunction of others, are in their alictisal\PrNote{6}{305}{It is the Arabic word \emph{al-ittiṣāl}, that is, the \emph{applicatio} of the Latin astrologers.}, unless the distance between them is great, exceeding \emph{the two halves of the bodies of the two planets}, whether the alictisal is from a conjunction or from one of the said figures».

\ComPar{A54b}{b}{\Go{la-n130}{p. 130, ll. 11–13}.}{}

\emph{The force of the light in the applications.}

In Ptolemy's \emph{Tetrabiblos} III, 10 (= III, 14 of the version printed at Frankfurt) I find that Jupiter sends out its light with a ray of 12° in the applications, Venus with a ray of 8°; which agrees with al-Battānī. But the rays of the other planets are not given.

Porphyry, loc. cit., p. 204, at the end of his work, says this: «The rays of the sun are spread over 30 parts: 15 before and 15 after. The moon 24: 12 before and 12 after. Saturn and Jupiter 18: \Nal{306}9 before and 9 after. Mars 16: 8 before and 8 after. Venus and Mercury 14: 7 before and as many after». The same numbers as Porphyry's are in Sahl ibn Bishr\PrNote{1}{306}{Zahel, \emph{de interrogationibus}, f. 112r (printed at Venice in 1519, together with the commentary of Haly Heben Rodan on the Quadripartitum). — The author flourished in the first half of the third century H (the ninth AD); Suter, pp. 15–16, no. 26; M. Steinschneider in the \emph{Zeitschrift der deutschen morgenländischen Gesellschaft}, vol. LIV, 1900, pp. 39–46.}, ʿAlī ibn Abī l-Rijāl\PrNote{2}{306}{\emph{Albohazen Haly filii Abenragel de iudiciis astrorum libri octo, doctorum aliquot virorum opera in Latinum sermonem conversi, postremo a barbarie vindicati et puritati linguae donati per Ant. Stupam}, Basel 1571, book I, ch. 6, p. 20.} and the commentary of ʿAlī ibn Riḍwān (Haly Heben Rodan) on ch. 24 of book I of the \emph{Tetrabiblos}, who then adds: «For this is the opinion of the whole body of the astrologers. Ptolemy, however, holds that it is otherwise, according to what appears in his words\PrNote{3}{306}{Where these words of Ptolemy are I do not know; I do not find them in the \emph{Tetrabiblos} (apart from the passage cited before) or in the apocryphal \emph{Centiloquium}, or \Gr{Καρπός}.}; for he holds that the whole body of the sun, before and behind, is 17 degrees, and of the moon 12 and a half, and of Saturn 10, and of Jupiter 12, of Mars 7 and a half, of Venus 8, of Mercury 7». But these numbers too, which ʿAlī ibn Riḍwān thinks Ptolemy's, do not agree with al-Battānī's, except those of Jupiter, Venus and Mercury.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIX) add that al-Būnī (I, 28), after giving the sizes of the seven planets, says: «One of our sages said that the body (\emph{jirm}) of the sun is 15 degrees before and as many behind, the body of the moon 12 before and as many behind, of Mars 8 before and as many behind, of Venus 7 before and as many behind, and so also of Mercury. God the Most High knows these things best». Saturn and Jupiter seem to have been left out through the editor's carelessness; but al-Būnī plainly did not understand his source, which set out the force of the rays in the applications.}

By what method such rays of light were computed is not clear; perhaps they are mere trifles of the astrologers.

\ComPar{A54c}{c}{\Go{la-n131}{p. 131, ll. 15–19}.}{}

[«\emph{The quadrature, which for all the stars …}». Let a planet P look at another planet in \emph{quartile} aspect, that is, be 90 degrees of a great circle away from it. The two rays that P will cast on the ecliptic will then be the two arcs AP, PB of a great circle, each of which contains 90°. Let the planet be projected on the ecliptic at Q by the perpendicular arc PQ (which will plainly be the latitude of the planet); then the points A, B will be the poles of the arc PQ, so that also AQ = QB = 90°. The same would happen if the planet were at P′, and the arc P′A = 90°. Hence it is clear that «\emph{the quadrature … is always the same, and never differs from 90°, whether the latitude of the planet is small or great}». Al-Battānī explains this further by comparing the great circle whose poles are A and B with the equator of the sphere, which always divides into equal quadrants all the circles passing through both poles; «\emph{and this is plainly seen on the sphere, on whose poles the circles fall}».

\LFig{\begin{tikzpicture}[x=0.9907pt,y=-0.9907pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (139.50,73.00);
\draw[line width=0.82pt] (9.09,61.70) -- (132.63,62.21);  % the base AB (the ecliptic), over its ink
\draw[line width=0.94pt] (50.65,44.92) -- (50.74,61.87);  % the arc RS, from the inner arc to the base
\draw[line width=0.88pt] (70.95,20.54) -- (70.86,61.96);  % the arc P'Q through P, from the outer arc to the base
\draw[line width=0.96pt] (10.21,61.71) arc[start angle=-158.09,end angle=-21.44,radius=65.67];
\draw[line width=1.00pt] (10.26,61.71) arc[start angle=-124.38,end angle=-55.15,radius=106.88];
\node at (72.19,13.99) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.84pt}{6.29pt}{P′}};
\node at (50.31,39.55) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.14pt}{5.77pt}{R}};
\node at (9.24,66.91) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.32pt}{5.81pt}{A}};
\node at (49.45,67.27) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.80pt}{5.74pt}{S}};
\node at (71.05,68.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.42pt}{5.44pt}{Q}};
\node at (130.41,67.93) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.90pt}{5.93pt}{B}};
\node at (73.97,40.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.20pt}{6.29pt}{P}};
\end{tikzpicture}}

Now let the planet R be in \emph{sextile aspect} with another heavenly body; it will cast on the ecliptic the ray RA = 60°. Let the arc RS be drawn perpendicular to the ecliptic, which will be the latitude of the planet; the projection of the \emph{sextile} aspect, or radiation, on the ecliptic will be the arc AS, plainly \emph{less} than 60°. But if the planet R were in \emph{trine} aspect, the projection of the arc RB = 120° would be the arc SB, always \emph{greater} than 120°, since AS + SB must always be taken equal to 180°. — Schiaparelli.]

Ibn Yūnus writes in his introduction (in Caussin, p. 73): «Likewise false is what Muḥammad ibn Jābir ibn Sinān al-Battānī says of the place on which the rays of the stars fall when the stars have latitude; for according to his principles a star with a latitude of 60 degrees has no sextile. Which is intolerable (\AR{فظيع})». Indeed, if the radiation RA is set equal to the latitude RS = 60°, the radiation will touch the ecliptic only at S, which is the place of the planet's longitude; so the projection of the rays will be nil. But to avoid this the radiation must be understood in a way different from al-Battānī's; \Nal{307}what Ibn Yūnus thought of the projection of the rays we do not know. Moreover it must be noticed that the astrologers use the radiation of the planets only, not that of the fixed stars (p. 131, l. 4); so the latitudes are always much smaller than 60°.

\LFig{\begin{tikzpicture}[x=0.9907pt,y=-0.9907pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (108.00,66.00);
\draw[line width=1.10pt] (55.36,15.47) -- (55.13,55.09);  % the arc RS, from its round top at R to the ecliptic at S
\draw[line width=0.96pt] (24.44,39.00) -- (55.36,15.89);  % the ray RA, from the dotted circle at A to R
\draw[line width=0.98pt] (55.13,55.09) -- (104.61,55.18);  % the ecliptic right of S
\draw[line width=0.59pt] (6.51,54.82) -- (55.13,55.09);  % the ecliptic left of S, thinner as printed
\fill (55.36,15.47) circle[radius=0.55];  % the round top of RS at R
\draw[line width=1.14pt,line cap=round] (55.26,54.51)--(51.27,54.25) (49.49,54.00)--(48.49,53.83) (46.39,53.37)--(45.68,53.19) (43.49,52.54)--(41.74,51.92) (39.85,51.14)--(38.50,50.51) (36.60,49.52)--(32.60,46.97) (30.75,45.54)--(29.43,44.40) (27.99,43.04)--(26.32,41.28);
\draw[line width=1.14pt,line cap=round] (24.93,39.63)--(24.05,38.48) (22.52,36.26)--(21.45,34.49) (20.31,32.31)--(19.54,30.65) (18.64,28.38)--(17.92,26.16) (17.32,23.88)--(16.97,22.20);
\node at (61.67,11.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.66pt}{5.89pt}{R}};
\node at (16.79,38.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.44pt}{6.28pt}{A}};
\node at (53.11,60.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.80pt}{5.74pt}{S}};
\node at (89.60,60.42) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{!}{6.54pt}{ecliptic}};
\end{tikzpicture}}

\ComPar{A54d}{d}{\Go{la-n131}{p. 131, ll. 20–38}.}{}

\emph{The computation of the projection of the rays.}

I. — \emph{Al-Battānī's computation.} The projection of the quartile radiation on the ecliptic is always 90°, as the author said before and as has been explained in note \emph{c}. The projection of the trine radiation = 180° − the projection of the sextile; so it is enough to know the projection of the sextile ray.

Al-Battānī's formulas appear at the very first sight extremely long and intricate; how they could be proved is not understood. If they are worked out analytically by trigonometric functions they become horrible monsters. No one will be able to believe that al-Battānī wrote this\PrNote{1}{307}{If they came from al-Battānī, they would be censured by Ibn Yūnus in the passage cited on p. 306.}; the hand of a most foolish interpolator is recognized again.

\LFig{\begin{tikzpicture}[x=0.9942pt,y=-0.9942pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (66.00,58.50);
\draw[line width=0.95pt,line join=miter] (3.13,48.44) -- (3.57,48.20) -- (4.02,47.96) -- (4.46,47.72) -- (4.90,47.48) -- (5.35,47.24) -- (5.79,47.00) -- (6.23,46.75) -- (6.68,46.51) -- (7.12,46.26) -- (7.56,46.02) -- (8.00,45.77) -- (8.44,45.53) -- (8.88,45.28) -- (9.32,45.03) -- (9.76,44.78) -- (10.20,44.53) -- (10.63,44.28) -- (11.07,44.03) -- (11.51,43.78) -- (11.94,43.53) -- (12.38,43.28) -- (12.82,43.02) -- (13.25,42.77) -- (13.69,42.52) -- (14.12,42.26) -- (14.56,42.01) -- (14.99,41.75) -- (15.42,41.49) -- (15.85,41.23) -- (16.29,40.98) -- (16.72,40.72) -- (17.15,40.46) -- (17.58,40.20) -- (18.01,39.93) -- (18.44,39.67) -- (18.87,39.41) -- (19.30,39.15) -- (19.73,38.88) -- (20.16,38.62) -- (20.58,38.35) -- (21.01,38.09) -- (21.44,37.82) -- (21.87,37.55) -- (22.29,37.29) -- (22.72,37.02) -- (23.14,36.75) -- (23.57,36.48) -- (23.99,36.21) -- (24.41,35.94) -- (24.84,35.67) -- (25.26,35.39) -- (25.68,35.12) -- (26.11,34.85) -- (26.53,34.57) -- (26.95,34.30) -- (27.37,34.02) -- (27.79,33.75) -- (28.21,33.47) -- (28.63,33.19) -- (29.05,32.91) -- (29.47,32.63) -- (29.88,32.35) -- (30.30,32.07) -- (30.72,31.79) -- (31.14,31.51) -- (31.55,31.23) -- (31.97,30.95) -- (32.38,30.66) -- (32.80,30.38) -- (33.21,30.09) -- (33.63,29.81) -- (34.04,29.52) -- (34.45,29.23) -- (34.87,28.95) -- (35.28,28.66) -- (35.69,28.37) -- (36.10,28.08) -- (36.51,27.79) -- (36.92,27.50) -- (37.33,27.21) -- (37.74,26.91) -- (38.15,26.62) -- (38.56,26.33) -- (38.97,26.03) -- (39.38,25.74) -- (39.78,25.44) -- (40.19,25.15) -- (40.60,24.85) -- (41.00,24.55) -- (41.41,24.25) -- (41.82,23.95) -- (42.22,23.65) -- (42.62,23.35) -- (43.03,23.05) -- (43.43,22.75) -- (43.83,22.45) -- (44.24,22.15) -- (44.64,21.84) -- (45.04,21.54) -- (45.44,21.23) -- (45.84,20.93) -- (46.24,20.62) -- (46.64,20.32) -- (47.04,20.01) -- (47.44,19.70) -- (47.84,19.39) -- (48.24,19.08) -- (48.64,18.77) -- (49.03,18.46) -- (49.43,18.15) -- (49.83,17.84) -- (50.22,17.52) -- (50.62,17.21) -- (51.01,16.90) -- (51.41,16.58) -- (51.80,16.27) -- (52.20,15.95) -- (52.59,15.63) -- (52.98,15.32) -- (53.37,15.00) -- (53.77,14.68) -- (54.16,14.36) -- (54.55,14.04) -- (54.58,14.55) -- (54.62,15.05) -- (54.66,15.56) -- (54.69,16.07) -- (54.72,16.57) -- (54.75,17.08) -- (54.78,17.59) -- (54.81,18.09) -- (54.84,18.60) -- (54.87,19.11) -- (54.90,19.61) -- (54.92,20.12) -- (54.95,20.63) -- (54.97,21.14) -- (54.99,21.64) -- (55.01,22.15) -- (55.03,22.66) -- (55.05,23.16) -- (55.07,23.67) -- (55.09,24.18) -- (55.11,24.68) -- (55.12,25.19) -- (55.14,25.70) -- (55.15,26.21) -- (55.16,26.71) -- (55.17,27.22) -- (55.18,27.73) -- (55.19,28.23) -- (55.20,28.74) -- (55.21,29.25) -- (55.22,29.75) -- (55.22,30.26) -- (55.23,30.77) -- (55.23,31.28) -- (55.23,31.78) -- (55.23,32.29) -- (55.23,32.80) -- (55.23,33.30) -- (55.23,33.81) -- (55.23,34.32) -- (55.23,34.83) -- (55.22,35.33) -- (55.22,35.84) -- (55.21,36.35) -- (55.20,36.85) -- (55.19,37.36) -- (55.18,37.87) -- (55.17,38.38) -- (55.16,38.88) -- (55.15,39.39) -- (55.13,39.90) -- (55.12,40.41) -- (55.10,40.91) -- (55.09,41.42) -- (55.07,41.93) -- (55.05,42.43) -- (55.03,42.94) -- (55.01,43.45) -- (54.99,43.96) -- (54.97,44.46) -- (54.94,44.97) -- (54.92,45.48) -- (54.89,45.99) -- (54.87,46.49) -- (54.84,47.00) -- (54.81,47.51) -- (54.78,48.02) -- (54.75,48.52) -- (54.25,48.58) -- (53.75,48.64) -- (53.24,48.70) -- (52.74,48.76) -- (52.24,48.81) -- (51.74,48.87) -- (51.24,48.92) -- (50.73,48.98) -- (50.23,49.03) -- (49.73,49.08) -- (49.23,49.13) -- (48.73,49.17) -- (48.23,49.22) -- (47.72,49.26) -- (47.22,49.31) -- (46.72,49.35) -- (46.22,49.39) -- (45.72,49.43) -- (45.22,49.47) -- (44.71,49.51) -- (44.21,49.55) -- (43.71,49.58) -- (43.21,49.62) -- (42.71,49.65) -- (42.21,49.68) -- (41.70,49.71) -- (41.20,49.74) -- (40.70,49.77) -- (40.20,49.80) -- (39.70,49.82) -- (39.20,49.85) -- (38.70,49.87) -- (38.19,49.89) -- (37.69,49.91) -- (37.19,49.93) -- (36.69,49.95) -- (36.19,49.97) -- (35.69,49.98) -- (35.19,50.00) -- (34.68,50.01) -- (34.18,50.02) -- (33.68,50.04) -- (33.18,50.05) -- (32.68,50.06) -- (32.18,50.06) -- (31.68,50.07) -- (31.18,50.07) -- (30.67,50.08) -- (30.17,50.08) -- (29.67,50.08) -- (29.17,50.08) -- (28.67,50.08) -- (28.17,50.08) -- (27.67,50.08) -- (27.17,50.07) -- (26.66,50.07) -- (26.16,50.06) -- (25.66,50.05) -- (25.16,50.04) -- (24.66,50.03) -- (24.16,50.02) -- (23.66,50.01) -- (23.16,49.99) -- (22.66,49.98) -- (22.16,49.96) -- (21.65,49.95) -- (21.15,49.93) -- (20.65,49.91) -- (20.15,49.88) -- (19.65,49.86) -- (19.15,49.84) -- (18.65,49.81) -- (18.15,49.79) -- (17.65,49.76) -- (17.15,49.73) -- (16.65,49.70) -- (16.14,49.67) -- (15.64,49.64) -- (15.14,49.61) -- (14.64,49.57) -- (14.14,49.54) -- (13.64,49.50) -- (13.14,49.46) -- (12.64,49.42) -- (12.14,49.38) -- (11.64,49.34) -- (11.14,49.30) -- (10.64,49.25) -- (10.14,49.21) -- (9.63,49.16) -- (9.13,49.11) -- (8.63,49.06) -- (8.13,49.01) -- (7.63,48.96) -- (7.13,48.91) -- (6.63,48.85) -- (6.13,48.80) -- (5.63,48.74) -- (5.13,48.68) -- (4.63,48.63) -- (4.13,48.57) -- (3.63,48.50) -- cycle;  % the triangle: the hypotenuse, the side beta and the side x as one outline, the corners mitred
\draw[line width=1.23pt,line join=round] (3.13,48.44) -- (3.57,48.20) -- (4.02,47.96) -- (4.46,47.72) -- (4.90,47.48) -- (5.35,47.24) -- (5.79,47.00) -- (6.23,46.75) -- (6.68,46.51) -- (7.12,46.26) -- (7.56,46.02) -- (8.00,45.77) -- (8.44,45.53) -- (8.88,45.28) -- (9.32,45.03) -- (9.76,44.78) -- (10.20,44.53) -- (10.63,44.28) -- (11.07,44.03) -- (11.51,43.78) -- (11.94,43.53) -- (12.38,43.28) -- (12.82,43.02) -- (13.25,42.77) -- (13.69,42.52) -- (14.12,42.26) -- (14.56,42.01) -- (14.99,41.75) -- (15.42,41.49) -- (15.85,41.23) -- (16.29,40.98) -- (16.72,40.72) -- (17.15,40.46) -- (17.58,40.20) -- (18.01,39.93) -- (18.44,39.67) -- (18.87,39.41) -- (19.30,39.15) -- (19.73,38.88) -- (20.16,38.62) -- (20.58,38.35) -- (21.01,38.09) -- (21.44,37.82) -- (21.87,37.55) -- (22.29,37.29) -- (22.72,37.02) -- (23.14,36.75) -- (23.57,36.48) -- (23.99,36.21) -- (24.41,35.94) -- (24.84,35.67) -- (25.26,35.39) -- (25.68,35.12) -- (26.11,34.85) -- (26.53,34.57) -- (26.95,34.30) -- (27.37,34.02) -- (27.79,33.75) -- (28.21,33.47) -- (28.63,33.19) -- (29.05,32.91) -- (29.47,32.63) -- (29.88,32.35) -- (30.30,32.07) -- (30.72,31.79) -- (31.14,31.51) -- (31.55,31.23) -- (31.97,30.95) -- (32.38,30.66) -- (32.80,30.38) -- (33.21,30.09) -- (33.63,29.81) -- (34.04,29.52) -- (34.45,29.23) -- (34.87,28.95) -- (35.28,28.66) -- (35.69,28.37) -- (36.10,28.08) -- (36.51,27.79) -- (36.92,27.50) -- (37.33,27.21) -- (37.74,26.91) -- (38.15,26.62) -- (38.56,26.33) -- (38.97,26.03) -- (39.38,25.74) -- (39.78,25.44) -- (40.19,25.15) -- (40.60,24.85) -- (41.00,24.55) -- (41.41,24.25) -- (41.82,23.95) -- (42.22,23.65) -- (42.62,23.35) -- (43.03,23.05) -- (43.43,22.75) -- (43.83,22.45) -- (44.24,22.15) -- (44.64,21.84) -- (45.04,21.54) -- (45.44,21.23) -- (45.84,20.93) -- (46.24,20.62) -- (46.64,20.32) -- (47.04,20.01) -- (47.44,19.70) -- (47.84,19.39) -- (48.24,19.08) -- (48.64,18.77) -- (49.03,18.46) -- (49.43,18.15) -- (49.83,17.84) -- (50.22,17.52) -- (50.62,17.21) -- (51.01,16.90) -- (51.41,16.58) -- (51.80,16.27) -- (52.20,15.95) -- (52.59,15.63) -- (52.98,15.32) -- (53.37,15.00) -- (53.77,14.68) -- (54.16,14.36) -- (54.55,14.04);  % the hypotenuse once more in its own width
\draw[line width=1.08pt,line join=round,line cap=round] (50.05,47.59) -- (49.98,47.29) -- (49.94,46.98) -- (49.93,46.67) -- (49.96,46.36) -- (50.03,46.06) -- (50.13,45.77) -- (50.25,45.48) -- (50.41,45.22) -- (50.60,44.97) -- (50.81,44.75) -- (51.05,44.55) -- (51.31,44.38) -- (51.58,44.24) -- (51.87,44.13) -- (52.17,44.05) -- (52.48,44.00) -- (52.78,43.99) -- (53.09,44.01) -- (53.40,44.07);  % the inner arc of the right angle
\draw[line width=0.86pt,line join=round,line cap=round] (48.84,48.19) -- (48.75,47.90) -- (48.68,47.60) -- (48.64,47.30) -- (48.62,46.99) -- (48.63,46.69) -- (48.65,46.38) -- (48.70,46.08) -- (48.78,45.79) -- (48.87,45.50) -- (48.99,45.22) -- (49.12,44.94) -- (49.28,44.68) -- (49.46,44.44) -- (49.66,44.20) -- (49.87,43.98) -- (50.10,43.78) -- (50.34,43.60) -- (50.60,43.43) -- (50.87,43.29) -- (51.14,43.17) -- (51.43,43.06) -- (51.73,42.98) -- (52.02,42.93) -- (52.33,42.89) -- (52.63,42.88) -- (52.94,42.89) -- (53.24,42.93) -- (53.54,42.99);  % the outer arc of the right angle
\node[rotate=10.0] at (27.93,25.17) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{12.55pt}{8.00pt}{60°}};
\node at (60.92,29.78) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.01pt}{8.32pt}{β}};
\node[rotate=-25.0] at (45.73,40.28) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{9.86pt}{7.88pt}{90°}};
\node at (31.18,55.10) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.58pt}{4.31pt}{x}};
\end{tikzpicture}}

What al-Battānī's solution was is indicated by the words of ll. 22–23. The problem is like the first of chapter XXVI: given a star of latitude \Gr{β} and a star standing on the ecliptic, to compute the distance of the one from the other on the great circle passing through both. But now the distance (60°) is already given; the unknown quantity \emph{x} is the quantity L − L′ of chapter XXVI.

According to the names set there (p. 39), we shall now have \LDisp{}{$\displaystyle \text{I side} = x,\qquad \text{II side} = 2\,\text{arc}\left(\sin\frac{x}{2}\times\frac{\cos\beta}{R}\right),\qquad \text{III side} = \text{crd}\,\beta,$}\noindent{}and the rule of that chapter will become \LDisp{}{$\displaystyle \text{crd I side}\times\text{crd II side} = \text{square of crd } 60^\circ - \text{square of III side},$}\noindent{}that is\PrNote{2}{307}{In the notes, p. 202, $\dfrac{\cos\beta}{2R}$ is wrongly printed in three places for $\dfrac{\cos\beta}{R}$.} \LDisp{}{$\displaystyle \text{crd}\,x\times\text{crd}\,x\,\frac{\cos\beta}{R} = \text{crd}^2\,60^\circ - \text{crd}^2\,\beta,\qquad \text{crd}^2\,x = R\,\frac{\text{crd}^2\,60^\circ - \text{crd}^2\,\beta}{\cos\beta},$}\noindent{}whence finally \LDisp{(\Gr{α})}{$\displaystyle \text{crd}\,x = \sqrt{R\,\frac{\text{crd}^2\,60 - \text{crd}^2\,\beta}{\cos\beta}},$}\noindent{}which I think was al-Battānī's formula. And indeed, to restore this rule it is enough to leave out a little of al-Battānī's text, to add far less, and to keep \emph{the rest untouched}; so, marking by some dots what is to be left out and is now left out, I do not doubt that al-Battānī wrote in this way: «Find in the tables of sines the cosine of the latitude [and divide it by the radius; what comes out will now be] the whole chord of the second side, which we have mentioned only in the chapter on the diagonals of quadrilaterals and in this very chapter in which we are. Keep this chord of the second side. Then find the chord of the latitude, which is the doubled sine of half the latitude. … Take the square of the chord of the latitude from 3600\textsuperscript{\itshape p}, that is, from the square of the chord of the sextile aspect …; divide the remainder by [the kept chord] of the second side [and take the square root of the quotient]; … the chord sought will come out, which you convert into an arc as whole chords are converted into arcs, etc.».

To make ourselves more certain that this is al-Battānī's true rule, let us reduce it to the direct solution of the spherical triangle. \Nal{308}Since \LDisp{}{$\displaystyle \text{crd}^2\,x = 4\sin^2\frac{x}{2} = 4\,\frac{R^2 - R\cos x}{2} = 2R^2 - 2R\cos x\,,$}\noindent{}the formula found above \LDisp{}{$\displaystyle \text{crd}^2\,x = R\,\frac{\text{crd}^2\,60^\circ - \text{crd}^2\,\beta}{\cos\beta}$}\noindent{}can also be written \LDisp{}{$\displaystyle 2R^2 - 2R\cos x = R\,\frac{(2R^2 - 2R\cos 60^\circ) - (2R^2 - 2R\cos\beta)}{\cos\beta}\,.$}\noindent{}Dividing everything by 2\emph{R}, \LDisp{}{$\displaystyle R - \cos x = R\,\frac{(R - \cos 60^\circ) - (R - \cos\beta)}{\cos\beta} = -\,\frac{R\cos 60^\circ}{\cos\beta} + R,$}\noindent{}whence \LDisp{}{$\displaystyle \cos x = R\,\frac{\cos 60^\circ}{\cos\beta}\,.$}

This rule, \emph{as answering to al-Battānī's method}, is given by the \emph{Libro de las taulas alfonsies}, in ch. LII, which is entitled «on projecting the rays of the planets on the ecliptic, according to the opinion of al-Battānī»\PrNote{1}{308}{«Del fazer echamiento de los rayos de los planetas en el zodiacho. segund oppinion de Al Bateny» («On making the casting of the rays of the planets on the zodiac, according to the opinion of Al Bateny»). — In \emph{Libros del saber de astronomia del Rey D. Alfonso X de Castilla, copilados, anotados y comentados por D. Manuel Rico y Sinobas}, Madrid 1863–67, vol. IV, p. 181.}. The solution there is this: «If the planet has latitude, divide 1800\PrNote{2}{308}{Wrongly 180 in the edition; for 1800 = 60\textsuperscript{\itshape p} × 30\textsuperscript{\itshape p} = \emph{R} cos 60°.} by the sine of the complement of the planet's latitude; convert what comes out into an arc in the way in which sines are converted into arcs; the arc that comes out [take from 90°, and what remains]\PrNote{3}{308}{The words in brackets I have restored by a safe conjecture. The Spanish text of the whole passage is: «Pues si ouier el planeta ladeza del zodiacho. parte todauía CLXXX [sic!] sobrel signo del complimiento de la ladeza del planeta. et lo que le salier archéalo archeamiento de los signos. et lo que fuer ell archo [add: míngualo de 90. et lo que fincar] aquel será argumento del sextil» («So if the planet has latitude from the zodiac, always divide CLXXX [sic!] by the sine of the complement of the latitude of the planet; and what comes out, turn into an arc as sines are turned into arcs; and what the arc is [add: take it from 90, and what remains], that will be the argument of the sextile»). This amount is to be added to or subtracted from the longitude of the planet; the place of the left radiation or the place of the right radiation on the ecliptic will come out.} will be the argument of the sextile». — Similarly, nothing but the solution of the spherical triangle\PrNote{4}{308}{Whose sides are the latitude of the planet, the arc of 60° and the radiation sought.} by various instruments is meant in other places of the same \emph{Libros del saber de astronomia}: vol. II, p. 65 (\emph{Libro de las armellas}, book II, ch. XLVI): «de saber ell echamiento de los rayos segund la opinion del Bateni» («on knowing the casting of the rays according to the opinion of al-Battānī»); vol. III, p. 123 (\emph{Libro de la lámina universal}, book II, part IV, ch. LXIV): «de saber cuemo se deuen fazer los echamientos de los rayos de qual planeta quier. segund la oppinion de Albateni» («on knowing how the castings of the rays of any planet are to be made, according to the opinion of Albateni»); finally vol. III, pp. 206–207 (\emph{Segunda parte del libro de la açafeha}, ch. LIX): «de los echamientos de los rayos segund la oppinion de Albateni» («on the castings of the rays according to the opinion of Albateni»). This last passage is the version of the book of Arzachel, or al-Zarqālī, on the construction and use of the saphaea; the Arabic text is in Escorial codex 962 (Casiri no. 957), ff. 51r–52r.

In the same way Henry Bate\PrNote{5}{308}{\emph{Magistralis compositio astrolabij Hanrici} [sic] \emph{Bate ad petitionem fratris Vuilhelmi de Morbeka ordinis predicatorum domini pape penitentiarij et capellani}, ff. d2v–d3r (at the end of the work: Abraham Iudei \emph{de nativitatibus}, Venice, Erh. Ratdolt, 1485). — The author finished the little work at Mechelen (Malines, in Belgium) on the fifth day before the Ides of October 1274; on it see also M. Steinschneider in the \emph{Orientalistische Litteratur-Zeitung}, 4th year, 15 November 1901, cols. 444–45.} understood al-Battānī's rules very well; after mentioning two other methods of projection, he has a chapter «on the aspects according to the community of the astrologers and especially according to Albategni», where he says: «There is also a third way of taking the aspects … and it is by the equal degrees\PrNote{6}{308}{On which I have spoken on p. 28, note 3.} that are of the zodiac, taken uniformly; and Albategni affirms that this is true in the fifty-fourth chapter of his book, unless the star whose aspect is sought has some latitude from the ecliptic line. \Nal{309}… But if the star has some latitude … a great circle must be imagined, passing through the star whose aspect we seek, to cut the ecliptic line into two halves, in such a way that from one of those sections to the star there are 60 degrees of the degrees of that great circle; and the degrees of the zodiac from that same section to the degree of the zodiac in which the same star is in longitude, though it is outside in latitude, are the degrees of the zodiac that are due to the sextile aspect …». And, f. d3v, after setting out very fully the same considerations as al-Battānī (see above, p. 306) on the quartile ray, he teaches the operations to be made on the astrolabe, which plainly answer to the computation of a leg of a right spherical triangle when the other leg and the hypotenuse are known.

II. — \emph{On the projection of the rays before al-Battānī.}

On the \Gr{ἀκτινοβολία}, or projection of the rays, among the Greeks Cl. Salmasius, \emph{De annis climactericis et antiqua astrologia diatribae}, Leiden 1648, pp. 398–409, and A. Bouché-Leclercq, \emph{L'astrologie grecque}, Paris 1899, pp. 247–51, have written. But both considered only its philosophical principles and its use in predictions; by what mathematical method, and on what circle of the heavens, the Greeks computed the rays they neglected to investigate.

Many probably computed the radiations neglecting the latitude of the planet, simply adding 60°, 90°, 120° to the longitude of the planet, or subtracting them, for the different aspects; which we know al-Qabīṣī, or Alcabitius\PrNote{1}{309}{\emph{Libellus ysagogicus Abdilazi, qui dicitur Alchabitius, ad magisterium iudiciorum astrorum, interpretatus a Ioanne Hispalensi}, Venice 1485, f. aa4, in the chapter on the aspects of the planets = \emph{Praeclarum Alchabitii opus ad scrutanda stellarum magisteria isagogicum}, Venice 1521, f. 4r. — He lived in the fourth century H, the tenth AD; Suter, pp. 60–61, no. 132.}, and the Jew Abraham ibn Ezra (Avenezra) also did.

Other Greek methods can be gathered from Arabic books. Ibn Hibintā, f. 33v, says that Hermes, in his book entitled \AR{العرض}\PrNote{2}{309}{If \emph{al-ʿaraḍ} is read, as is probable, it means the book «of the accident» (in the philosophical sense, namely what is opposed to «substance»); if \emph{al-ʿarḍ}, the book «of latitude». See M. Steinschneider, \emph{Die arabischen Uebersetzungen aus dem Griechischen}, in the Zeitschrift der deutschen morgenländischen Gesellschaft, vol. L, 1896, p. 189. [\emph{Translator:} Nallino's Addenda et emendanda (Part I, p. LXXIX) add that the title of Hermes' book is \emph{al-ʿarḍ}, «the book of latitude», as appears from al-Nadīm, \emph{al-Fihrist}, p. 267, who names Hermes' «first book of latitude, key of the stars» and «second book of longitude, key of the stars»; Suter's version, p. 19, has «Ueber die Breite, erster Schlüssel der Gestirne; Ueber die Länge, zweiter Schlüssel der Gestirne», but then the words \emph{ʿarḍ} and \emph{ṭūl} would need the article. In Ibn al-Qifṭī, ed. Lippert, p. 349, the word «of longitude» is left out in the title of the second book. In the version of ʿAlī ibn Riḍwān's commentary on the \emph{Tetrabiblos} the book is called \emph{liber accidentium}, \emph{liber accidentis}, \emph{liber de accidentibus} and \emph{liber latitudinis}; Steinschneider collected the passages in Baldi, p. 473 (less well in the extract, p. 43). Nallino's Addenda et emendanda in Part II (p. XX) add that this book of Hermes, of which no copy had been known, survives in a codex belonging to Dr. Griffini (mentioned in vol. II, p. 235). It begins: «This is the book of Hermes, thrice great in all their knowledge, and he is preferred above all the learned …, which is called the latitude of the key of the stars; he wrote it on the revolution of the years of the world», the years of the world being known when the sun enters the first minute of Aries, when the ascendant and then the four cardines are to be set up in their degrees and minutes (the Arabic phrase answering to the Greek \Gr{Τρισμέγιστος}). It ends: «This book is complete, which is the book of Hermes on the revolution of the years of the world and the judgments in them, and it is from the words of the sage; the book was translated in Dhū l-Qaʿda of the year 125 of the Hijra, and the copying of this book was finished on the blessed day of Friday, the seventeenth of the month Rabīʿ I of the year 1071 of the Hijra of the Prophet». If the date is true, this is one of the oldest versions, made in September 743; and the Friday is by the astronomical reckoning, for by the civil one 17 Rabīʿ I is Saturday, 20 November 1660. The book is divided into unnumbered chapters (\emph{bāb}), and differs from the \emph{De revolutionibus nativitatum} of the philosopher Hermes in two books, translated from the Arabic and printed with Pseudo-Proclus' commentary on the \emph{Tetrabiblos} (Basel 1559, pp. 217–279; its true author seems to have been a Muslim, on which see Th.-H. Martin, \emph{Mémoire sur … la précession des équinoxes}, p. 449, note 1, and Bouché-Leclercq, pp. 506–507). At the end of the codex the book is called «the first book of the latitude of the key of the secrets of the stars of heaven», to be followed by «the second book, which is the longitude of the key of the secrets of the stars». Dr. Griffini himself will give a very full description of the book.]}, takes the radiations by «equal degrees» (on which see p. 28, note 3); but Dorotheus, as the same Ibn Hibintā and Muḥammad ibn ʿUmar ibn al-Farrukhān\PrNote{3}{309}{Omar, \emph{de nativitatibus}, book I, p. 123 (with other astrological books after the edition of Firmicus already cited on p. 305, note 5). — The author lived about 850; Suter, p. 17, no. 34.} attest, counted the radiations not on the ecliptic but on the equator, taking the sextile ray to be the arc of the equator contained between the right ascension of the degree of the planet's longitude and the right ascension corresponding to (the longitude of the planet ± 60°). Hermes' method is also set out in the \emph{Libros del saber de astronomia}\PrNote{4}{309}{Vol. II, p. 65 (\emph{Libro de las armellas}, book II, ch. XLV: «de saber ell echamiento de los rayos segund la opinion de Hermes», «on knowing the casting of the rays according to the opinion of Hermes»), vol. II, p. 308 (\emph{Libros dell astrolábio llano}, book II, ch. VII: «de saber cuemo fazen los echamientos de los rayos segund la opinion de Hermes», «on knowing how the castings of the rays are made according to the opinion of Hermes»), and vol. III, p. 211 (\emph{Segunda parte del libro de la açafeha}, ch. LXIV: «de saber los echamientos del rayo segund la oppinion de Hermes», «on knowing the castings of the ray according to the opinion of Hermes»).}, from which these precepts are gathered: let the degree of the equator be found that falls on the circle of position (see p. 311, note 3) drawn through the given planet; let 60° (or 90°, or 120°) be added to it or subtracted from it; the degree of the ecliptic that falls on the circle of position drawn through that sum or remainder of the equatorial arc will be the degree of the left and of the right sextile (or quartile, or trine).

Finally Valens\PrNote{5}{309}{Of uncertain date; Salmasius and Bouché-Leclercq, p. XIII, think that he lived in the time of Constantine; E. Riess and W. Kroll, however, assign him to the age of Hadrian and Antoninus. [\emph{Translator:} The print has «Reiss»; Nallino's Addenda et emendanda (Part I, p. LXXIX) correct it to Riess.]}, as al-Zarqālī in the \emph{Libros del saber de astronomia} III, 204–5 (\emph{Segunda parte del libro de la açafeha}, ch. LVII) and Rabiçag of Toledo, ibid. \Nal{310}II, 62 (\emph{Libro de las armellas}, book II, ch. XLIV), attest, followed the method that the Arabs mostly ascribe to Ptolemy, of which we must now speak.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIX) add that al-Zarqālī, loc. cit. («et por esta obra obraua Uuelius el egiptiano en los echamientos de los rayos. et es la oppinion de Ptolomeo», «and by this work Valens the Egyptian worked in the castings of the rays, and it is the opinion of Ptolemy»), and Rabiçag, loc. cit. («et segund esto obraua en echamiento de los rayos Vellix ell egipciano. que es opinion de Ptolomeo. Et esto es lo que dixo Abumassal [Abū Maʿshar] et Abuzac Azarquiel [Abū Isḥāq al-Zarqālī]», «and according to this Valens the Egyptian worked in the casting of the rays, which is the opinion of Ptolemy; and this is what Abumassal [Abū Maʿshar] and Abuzac Azarquiel [Abū Isḥāq al-Zarqālī] said»), attest that Valens' method in the radiations does not differ from Ptolemy's; but in the list of chapters of the book \emph{al-Bāriʿ} by Abū Naṣr al-Qummī (about 360 H, 971), in Ahlwardt, \emph{Verzeichniss}, vol. V, p. 148b, no. 5661, there are two chapters, one «on the projection of the rays according to the method of Ptolemy», the other «on the projection of the rays according to Valens».}

In Ibn Abī Uṣaybiʿa\PrNote{1}{310}{\emph{ʿUyūn al-anbāʾ fī ṭabaqāt al-aṭibbāʾ}, ed. A. Müller, Cairo–Königsberg 1884, vol. I, pp. 308–309. F. Wüstenfeld, \emph{Geschichte der Arabischen Aerzte und Naturforscher}, Göttingen 1840, pp. 5 and 20, already knew the passage from the manuscripts, and from him M. Steinschneider, \emph{Zur Geschichte der Uebersetzungen aus dem Indischen}, p. 338 (in the Zeitschrift der deutschen morgenländischen Gesellschaft, vol. XXIV, 1870), also took it. But they wrongly interpreted it as «refraction» (\emph{Brechung der Lichtstrahlen}). — The same words of Ibn Abī Uṣaybiʿa, down to «are found only in the copy translated», are in Ibn al-Qifṭī (in Casiri, \emph{Bibliotheca Arabico-Hispana Escurialensis}, Madrid 1760–70, vol. I, p. 436).}, in the life of the physician and astrologer Rabban al-Ṭabarī, there is this: «Abū Maʿshar\PrNote{2}{310}{The Albumasar of the Middle Ages; he died in March 886; Suter, pp. 28–30, no. 53.}, asked about the projection of the rays, said much; finally he said: In the copies of the \emph{Almagest}\PrNote{3}{310}{\emph{Almagest} is doubtless an error for «\emph{Quadripartitum}»; Ḥunayn had translated only this book, nor is it likely that Rabban, an astrologer and physician, published a version of the Almagest. Moreover, a chapter on the radiations was not at all to be expected in the Almagest, whereas it would have had a most fitting place in the Tetrabiblos. What I shall say below of the chapter added to the Latin version, from the Arabic, of the Tetrabiblos confirms my conjecture. — So the correction proposed by Suter, p. 14 (Isḥāq ibn Ḥunayn for Ḥunayn), becomes needless.} derived from the Greek language the translators mention neither the rays nor their projection, which are found only in the copy translated by the physician Rabban al-Ṭabarī\PrNote{4}{310}{At the beginning of the ninth century; Suter, pp. 14–15, no. 25; M. Steinschneider, passim, suspects that he is the same man who is elsewhere called Sahl ibn Bishr.}. In the old copies Ptolemy's projection of the rays is not found; and neither Thābit nor Ḥunayn al-Qallūsī nor al-Kindī\PrNote{5}{310}{All of them lived in the ninth century; Suter, pp. 34–38 (no. 66), 21–23 (no. 44), 23–26 (no. 45).}, nor any of those great translators, nor anyone of the family of Nawbakht\PrNote{6}{310}{Eighth century and beginning of the ninth; Suter, pp. 3 (no. 2), 5 (no. 7), 16 (nos. 27 and 28).} knows it». In the \emph{Libros del saber de astronomia}, vol. II, p. 69 (\emph{Libro de las armellas}, book II, ch. LII), these things are told, which I translate from the Spanish: «All that I have said here to have been Ptolemy's opinion on the projection of the rays and the [astrological] direction, know that I have not found it in any of Ptolemy's books, but that Abū Maʿshar and Abū Isḥāq al-Zarqālī said so. It is not impossible that it was not Ptolemy's opinion, but was [wrongly] ascribed to him; as it often happens that errors creep into translations, and that names are changed from one to another, above all in so great an interval of time, more than a thousand years, as has elapsed since Ptolemy\PrNote{7}{310}{«Et quanto yo aquí dixe … sabe que non lo fallé en ninguno de los libros de Ptolomeo. fora ende que lo dixeron assí Abumassar. et Abuçac el Zarquiel. Et bien puede seer que non fué opinion de Ptolomeo. Et apusiérongelo cuemo contesce muchas ueces. que cae yerro en el trasladar. et mudan el nombre de uno á otro. quanto mas en tan gran sazon que a que fué Ptolomeo. que mas a de mil annos».}. If you understand Ptolemy's Tetrabiblos rightly, you will find that his opinion inclines to the view of Ibn Muʿādh rather than to that of the others»\PrNote{8}{310}{«Et quando entendieres bien el quarto partido de Ptolomeo. entendrás que mas tira su opinion á lo que dixo Aben-Mohat que non á otro». — Muḥammad Ibn Muʿādh al-Jayyānī lived in the tenth or the eleventh century; he is not to be confused with the man mentioned by Suter, no. 213, as Suter himself acknowledged in the \emph{Nachträge und Berichtigungen} published in the \emph{Abhandlungen zur Geschichte der mathematischen Wissenschaften}, vol. XIV.}. — Finally, in the \emph{Liber tabularum Iahen cum regulis suis}, composed in Arabic at the end of the tenth or in the eleventh century and rendered into Latin by Gerard of Cremona in the twelfth, many errors are said to be made in some methods of projecting the rays: «for the first of it [i.e. of the error], and it is the work that is attributed to Ptolemy. And Albumasar transmitted it from him, although Abunasar is not truthful in this science, namely in the science of the form of the sphere»\PrNote{9}{310}{In M. Steinschneider, \emph{Lettere a D. B. Boncompagni: II. Intorno al libro «Saraceni cuiusdam de eris» ed al libro «Tabule Jahen»}, Rome 1863, p. 13. — Abunasar is a corruption of Albumasar; «the science of the form of the sphere» is a literal version of the Arabic \emph{ʿilm al-hayʾa}, which means «astronomy».}.

\Nal{311}The passage of Albumasar, or Abū Maʿshar, as M. Steinschneider first noticed (\emph{Lettere}, p. 15, note 3, and p. 20), is the chapter «On extracting the rays of the stars according to Ptolemy», which is found in the work entitled \emph{Introductorium in astronomiam Albumasaris Abalachi octo continens libros partiales}, Venice 1506, book VII, ch. 7, and whose first words are these: «In extracting the rays of the stars more diversity is found among the various treatises than elsewhere. For in these we have chosen Ptolemy, whose very words are these …». — The same precepts, indeed, with the Latin wording little changed, I find after the end of the version of the commentary of ʿAlī ibn Riḍwān (Haly Heben Rodan) on the \emph{Tetrabiblos}\PrNote{1}{311}{\emph{Liber Quadripartiti Ptolemei; Centiloquium eiusdem}, etc., Venice 1519, ff. 94v–95r.}. For some chapters are added there, which no one has noticed so far, the first of which is entitled «the science of the projection of the rays». I do not doubt that this is the passage that Ibn al-Qifṭī and Ibn Abī Uṣaybiʿa say existed only in the copy of Rabban al-Ṭabarī. The method of computation, however, is not wrongly ascribed to Ptolemy, as I shall show below.

The rules are these, when the star stands between the ascendant and the midheaven\PrNote{2}{311}{Johannes de Saxonia sets out all the cases at length in the commentary on Alcabitius that he wrote in 1331 (see above, p. 309, note 1); ff. ff7r–gg2v in the edition of 1485, 30r–32v in the edition of 1521. It is strange that at the end of the exposition he says: «I have not seen this way set out or put in any book». — If for the hours of distance the simple distance = RA of the degree of the star − RA of the midheaven is taken, the divisor in the formula of the corrected radiation will be not 6 but the semidiurnal arc of the degree of the star.}:

\LDisp{}{$\displaystyle \dfrac{\text{RA of the degree of the star} - \text{RA of the midheaven}}{\text{times of the hours of the degree of the star}} = \text{hours of distance from the midheaven},$}

\LDisp{}{$\displaystyle \text{arc of the ecliptic answering to } (\text{RA of the degree of the star} + 60^\circ) = \text{first radiation},$}

\LDisp{}{$\displaystyle \text{arc of the ecliptic answering to } (\text{obl. asc. of the degree of the star} + 60^\circ) = \text{second radiation},$}

\LDisp{}{$\displaystyle \text{radiation I} \pm \dfrac{(\text{radiation I} - \text{radiation II})}{6} \times \text{hours of distance} = \text{corrected radiation},$}

that is, the longitude of the place of the ecliptic on which the left sextile radiation falls. If the right one is sought, −60° is to be put for +60°; if the quartile or trine radiations are to be found, 90° or 120° are to be put for 60.

The computation is much easier when the planet is on the meridian; for then the radiation is given by the degrees of the ecliptic answering to (RA of the planet ± 60°). — When it stands in the ascendant: \LDisp{}{$\displaystyle \text{radiation} = \text{ecl. degrees answering to } (\text{obl. asc. of the degree of the planet} \pm 60^\circ).$}

Finally, when it is in the west, or descendant: \LDisp{}{$\displaystyle \text{radiation} = \text{ecl. degrees answering to } (\text{obl. asc. of the nadir of the degree} \pm 60^\circ) + 180^\circ.$}

Plainly this «Ptolemaic» method is the same by which the astrologers determine the \emph{directions} or \emph{profections}, as I shall show in the notes on ch. LV; so they take the amount of the radiation on either side of the star's longitude to be the arc of the ecliptic contained between the degree of the planet's longitude and the circle of position\PrNote{3}{311}{The circles of position are the great circles that pass through the common intersections of the meridian and the horizon; their poles are on the prime vertical.} drawn through the point of the equator that is 60° or 90° or 120° before or behind the right ascension of the planet. But in this way (which Ḥabash also has, f. 114r–v, though he does not mention Ptolemy) the star is supposed to have no latitude and to stand on the ecliptic. If the latitude is not thought negligible, the computation must be changed a little, as in the direction of stars that have latitude; \Nal{312}that is, instead of the degree of the ecliptic that numbers the longitude of the star, the degree culminating together with the given star is to be used when right ascensions are computed, or the degree rising with the star when oblique ascensions are to be taken. But the astrologers seem mostly to have neglected this in the radiations; the error arising from it is often very small, since only planets, not fixed stars, are considered in this problem.

Many Arab astronomers teach this «method of Ptolemy» together with others: so Abū Naṣr al-Qummī\PrNote{1}{312}{As appears from the list of chapters in W. Ahlwardt, \emph{Verzeichniss der arabischen Handschriften der k. Bibliothek zu Berlin}, Berlin 1887–99, vol. V, p. 148, no. 5661. — Al-Qummī lived in the fourth century H (the tenth AD); Suter, pp. 74–75, no. 174.}, al-Bīrūnī in the \emph{Masʿūdic Canon}\PrNote{2}{312}{Ahlwardt, V, p. 154, no. 5667.}, and Ulugh Beg, pp. 157–58 of the text, 209–210 of the translation, who carries out the computation directly by circles of position and does not neglect the latitude of the star.

Not without reason do the Arabs call this computation of the radiations «the method of Ptolemy»; for in the \emph{Tetrabiblos} III, 10 (= III, 15 of the Frankfurt version) I find this written on the directions: «When the significator has been found, two ways of taking [the directions] are to be used: the one in the order of the signs, \emph{which is called the projection of the rays} (\Gr{ἀκτινοβολία}), namely when the significator is in the eastern places, from the midheaven down to the ascendant; the other both in the order of the signs and against it, according to the horary reckoning, namely when the significator is in the places declining from the midheaven». So I think that Bouché-Leclercq, p. 248, note 1, wrongly wrote: «La théorie de l’\Gr{ἀκτινοβολία} est probablement postérieure à Ptolémée» («The theory of the \Gr{ἀκτινοβολία} is probably later than Ptolemy»).

Al-Zarqālī, in the passage already mentioned on p. 308, says: «The [ancient] Persians are said to make the projections of the rays only in the right sphere; which serves only those who live under the equinoctial circle. So we make no mention of it». These words probably mean that the ancient Persians added 60°, 90°, 120° to the right ascension of the star, or subtracted them, and took the arc of the ecliptic answering to the right ascension so increased or diminished to be the degree of longitude at which the left or right radiation falls on the ecliptic. This method\PrNote{3}{312}{Johannes de Saxonia, in the \emph{Commentarius in Alchabitium}, loc. cit., says of it: «And in this way Ptolemy bids us take the aspects [i.e. the radiations] in the 60th proposition of the Centiloquium, where he speaks of the causes of the critical days». This proposition of the \emph{Centiloquium} of Pseudo-Ptolemy is: «In the sick, look at the critical days and the passage of the moon (\Gr{ἐποχήν}) through the angles of the figure of sixteen sides; for where you find those angles well affected, it will go well with the sick man; on the contrary, badly, if you find them afflicted». To deduce a theory of the radiations from this seems to me not easy.} is also mentioned, with others, by Johannes de Monteregio, or Regiomontanus, in Problem XXXI of the \emph{Tabulae directionum profectionumque} (of 1475); and on the same, if I rightly understand what Ibn Hibintā says, f. 34r–v, Muḥammad ibn Mūsā al-Khwārizmī\PrNote{4}{312}{He died after the year 232 H (beginning 27 August 846), as I have shown in my \emph{Al-Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo} (Memorie della R. Accademia dei Lincei, Classe di scienze morali, series V, vol. 2, part 1, 1894–95, p. 9). — Nöldeke, in the \emph{Zeitschrift der deutschen morgenländischen Gesellschaft}, vol. LV, 1901, p. 683, note 1, wrongly confuses our author with Muḥammad ibn Mūsā ibn Shākir. The same confusion is in the indexes to the \emph{Annales} of al-Ṭabarī; the two men have been fused into one. The passages that concern al-Khwārizmī are III, 551, 937, 1085; the others (and the epithet \emph{al-munajjim}) belong to Muḥammad ibn Mūsā ibn Shākir.} relied in constructing the tables of radiations that Ibn Hibintā gives, ff. 35r–37v. It is known that al-Khwārizmī followed chiefly the methods of the Indians in his astronomical work.

Plainly all these computations of the projection, which seem to take their origin from the Greeks, the Indians and the Persians, rest on principles much less rational than al-Battānī's, and appear much less elegant\PrNote{5}{312}{Our mathematical astrologers of the sixteenth century understood the projections in the same way as al-Battānī, and carried out the computation directly by the formula $\cos x = \dfrac{\cos 60^\circ}{\cos\beta}$. See Magini in Delambre, p. 486, and \emph{Instrumentum sinuum seu primi mobilis nuper a Petro Apiano inventum}, Nuremberg 1541, proposition XCIV.}.

\Nal{313}Special booklets on the radiations were written before al-Battānī's age by Messahala, or Māshāʾallāh, one of the most ancient Arab astrologers, by al-Kindī (whose book has also been translated into Latin), and by ʿAbd Allāh ibn Masrūr al-Naṣrānī, a pupil of Abū Maʿshar.

\setcounter{footnote}{0}\ComHead{On chapter 55}{A55}{}{On chapter 55}

\ComPar{A55a}{a}{\Go{la-n131}{p. 131, l. 45} – p. 132, l. 9.}{}

The Arabs call \emph{pegs} (cardines), as I have said more fully on p. 248, the four points of the ecliptic that are determined by the intersection of the horizon and the meridian: namely the ascendant, the midheaven, the descendant or setting, and the lower midheaven or cardine of the earth. The arc of the equator, counted from the beginning of Aries, that passes through the meridian together with a given star is the star's right ascension; the arc of the equator that rises or sets together with a given star is the star's oblique ascension or descension, or its ascension or descension in the clime. The author has already dealt with these arcs in the preceding chapters. It remains for us to know the arcs of the equator that rise together with a given star at any other place of the sphere, that is, the arc of the equator, or the hour angle, that a planet or a given degree of the ecliptic must run through to pass the circle of position\PrNote{1}{313}{See p. 311, note 3.} of another planet or degree\PrNote{2}{313}{\emph{Libros del saber de astronomia}, vol. II, pp. 65–66 (\emph{Libro de las armellas}, book II, ch. XLVII): «De saber los sobimientos de los signos sobre los cercos que son semeiantes al cerco dell orizon quando fuer el signo entre los ángulos» («On knowing the risings of the signs on the circles that are like the circle of the horizon, when the sign is between the angles»); ibid. III, 207–208 (\emph{Segunda parte del libro de la açafeha}, ch. LX): «De saber los sobimientos de los signos entre los ángulos. — Estos sobimientos son los tiempos del passage de los signos. et de sus grados. por los çercos mayores que passan por los dos polos del çerco de orient et de occident. et los semeiables á los çercos de los orizones» («On knowing the risings of the signs between the angles. — These risings are the times of the passage of the signs and of their degrees through the great circles that pass through the two poles of the circle of east and west, and of those like the circles of the horizons»).}.

This problem, useless in astronomy, al-Battānī, p. 134, last line, says is necessary to the astrologers for computing the \emph{directions}\PrNote{3}{313}{Some consider the projections of the rays in the same way, as I have shown on pp. 311–12.}; for to direct the point A to B is to find after how much time of the equator A reaches the circle of position drawn through B.

That the reason for this computation may be better understood, I shall set out some definitions. Comparing the life of men and of nations to a horse let out from the gate of the starting-pen towards the turning-post of the circus, the ancient astrologers said that life is let go (\Gr{ἀφίεσθαι}), more or less strongly, from some point of the zodiac, which was called \Gr{τόπος ἀφετικός}, «the place letting go», the \emph{aphetic}, \emph{prorogative} or \emph{hylegiacal place}; that the aphetic places are the midheaven, the ascendant, the beginning of the eleventh house (\Gr{ἀγαϑοδαίμων}), the beginning of the seventh, or descendant, and the beginning of the ninth (\Gr{ϑεός}). Life let go from the aphetic place perishes, or at least is in danger, when it has come on the ecliptic to some obstacle, which was called \Gr{τόπος ἀναιρετικός}, «the killing, destroying place»; the degrees of the equator that answer to the interval between the aphetic place and the anaeretic place are to be converted, according to different methods, into years, which count the years of life from the birth to the unlucky event or to death.

The star which, holding the aphetic place at the time of the birth, must be taken as the ruler and governor of life, is called by the Greeks \Gr{ἀφέτης}, «the one letting go», or \Gr{κύριος τῆς ζωῆς}, «lord of life»; by the Arabs \emph{dalīl} (plural \emph{dalāʾil}, \emph{adillāʾ}, \emph{adilla}), «the one pointing out, indicating», or, with a Persian word, \emph{haylāj} (plural \emph{hayālij}); \Nal{314}by the Latins of the Middle Ages and later times \emph{apheta, significator, prorogator, vitae gubernator, liberator, dispositor, hileg, hylech}. The aphetae are five: the sun, the moon, the ascendant, the planet that has the greatest power (\Gr{οἰκοδεσποτεία}) over the degree of the Part of Fortune\PrNote{1}{314}{\Gr{Ὁ κλῆρος τῆς τύχης}, in Arabic \emph{sahm al-saʿāda}, is the place of the ecliptic that is as far from the ascendant, in the succession of the signs, as the interval of the zodiac between the sun and the moon.}, and the planet that has the greatest power over the degree of the last conjunction or opposition of the sun and the moon. An apheta has no force by itself unless it is found in an aphetic place. Which of the aphetae is to be taken in the different cases, according to Ptolemy's doctrine, may be read in V. Nabod, \emph{Enarratio elementorum astrologiae}, Cologne 1560, pp. 383–84, 388–90, and in Bouché-Leclercq, pp. 415–19. — Lastly, the star whose body or hostile rays, meeting the significator in the profections, cut off life, or at least foretell that great dangers threaten it, was called by the Greeks \Gr{ἀναιρέτης}, «the killer», or \Gr{μοῖρα ἀναιρετική}, «the killing, destroying degree», and by the Latins of the fifteenth, sixteenth and seventeenth centuries \emph{promissor}.

\emph{Direction}, or \emph{prorogation}, in Greek \Gr{ἄφεσις}, in Arabic \emph{tasyīr} (whence \emph{alazir, alaçir, alhacir} in our writers of the Middle Ages), is the arc of the equator that rises or sets together with the arc of the ecliptic lying between the significator and the promissor, with respect to the circle of position on which one of them lies. The astrologers distinguish two directions; the one is called \emph{direct direction}, or in the succession of the signs (\Gr{ἄφεσις εἰς τὰ ἑπόμενα τῶν ζωδίων}, from west to east), in which the promissor (\Gr{ἀναιρέτης}), or «following place» (\Gr{ἑπόμενος τόπος}), is thought to be carried to the «preceding place» (\Gr{προηγούμενος τόπος}), that is, to the circle of position of the significator or apheta. The other is called \emph{converse direction}, or against the succession of the signs (\Gr{ἄφεσις εἰς τὰ προηγούμενα τῶν ζωδίων}), in which the significator is thought to be carried to the circle of the promissor. In both, when the nativities of men are concerned, each degree of the equator signifies a year; in the revolutions of the years of the world and of the nativities a degree signifies a day, and so on.

\emph{Profection} is the uniform motion of the significator in the succession of the signs. In the \emph{annual} profection of a nativity one sign of the zodiac is given to each solar year; so if the given nativity or geniture has the sign of Aries in the ascendant, the second year will have the sign of Taurus, the third the sign of Gemini, and so on. In the profection that they call \emph{monthly} the solar year is divided into 13 equal parts, or profectional months, to each of which one sign is given; so the sign of the annual profection is the sign of the first month of the same year. In the \emph{daily} profection, again, the profectional month is subdivided into 13 equal parts, to each of which one sign is given.

The doctrine of direction, as far as its astrological use is concerned, is extremely obscure and intricate; besides, different astrologers rely on different principles in drawing forecasts, whence arises the greatest confusion, which Cl. Salmasius himself, \emph{De annis climactericis et antiqua astrologia diatribae}, Leiden 1648, pp. 264–398, 407–439, could not avoid. Bouché-Leclercq, pp. 411–419\PrNote{2}{314}{P. 411, note 1: «Ce n’est pas sans hésitation que je m’aventure dans les ténèbres de la théorie aphétique, ténèbres épaissies par la logomachie et les contradictions des astrologues anciens (surtout Vettius Valens et Paulus d’Alexandrie), des Arabes et des érudits de la Renaissance, lesquels s’acharnent à mélanger, combiner, troquer les deux systèmes principaux, empruntant la durée de la vie à l’un et la répartition du temps à l’autre» («It is not without hesitation that I venture into the darkness of the aphetic theory, a darkness thickened by the logomachy and the contradictions of the ancient astrologers (above all Vettius Valens and Paul of Alexandria), of the Arabs and of the scholars of the Renaissance, who are bent on mixing, combining and exchanging the two principal systems, borrowing the length of life from the one and the distribution of time from the other»).}, may be consulted, who, however, as always, says nothing or little of value on the mathematical computations.

\ComPar{A55b}{b}{\Go{la-n132}{p. 132, l. 10} – p. 134, l. 46.}{}

\emph{The computation of the ascensions of the signs outside the four cardines} is the computation of the \emph{direction of the significator} to the promissor and of the promissor to the significator. \Nal{315}— So Henry Bate (see p. 308, note 5), who had read al-Battānī's work attentively, rightly says, f. d2r: «Now the science of the ascensions of the signs between the quarters of the sky is the same as the science of the directions: so that, when the one is known, the other is known too».

Al-Battānī treated these ascensions in the spaces between the cardines in a special little book, as I have said sufficiently in the preface. The reason for publishing it was doubtless the ignorance of the astrologers, who, little versed in mathematical matters, erred badly in the computations of the directions. For some perhaps thought that the direction is the difference of the right ascensions of the significator and the promissor, which is true only when the degree to which the direction is made occupies the upper meridian (the cardine of the midheaven) or the lower (the cardine of the earth)\PrNote{1}{315}{For then the circle of position of the degree to which the direction is made is the meridian itself.}; some took the difference of the oblique ascensions or descensions, which, however, is not true unless the degree to which the direction is made stands in the ascendant or the descendant (setting)\PrNote{2}{315}{For the circle of position to which the planet is directed is then the horizon itself.}; others, finally, like Ptolemy himself, though they mixed right and oblique ascensions well, neglected the latitude of the planets.

Let A be the «earlier place», namely the significator planet or apheta, to which, in the direct direction, the «following place» B (namely the promissor or anaereta) must be directed in the succession of the signs. Let both stand outside the cardines; for if B holds one of the cardines, the problem is reduced to the difference of right or oblique ascensions, as I have just said. — Let NAS be the circle of position drawn through A, P the pole of the equator; we must find how many degrees the arc \emph{bc} of the equator contains, which B runs through to reach C.

\LFig{\begin{tikzpicture}[x=0.9950pt,y=-0.9950pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (196.00,188.50);
\draw[line width=1.07pt] (82.16,98.86) circle[radius=78.64];  % the horizon
\draw[line width=1.10pt] (81.55,20.22) -- (83.03,177.49);  % the meridian NS, between its meetings with the horizon
\draw[line width=1.89pt] (106.00,132.55) -- (122.79,129.91);  % the bold arc BC of the parallel EE', from B to the circle of position at C
\draw[line width=1.10pt] (81.43,20.22) arc[start angle=-61.15,end angle=60.06,radius=90.26];
\draw[line width=1.08pt] (15.61,140.74) arc[start angle=103.71,end angle=64.55,radius=267.76];
\draw[line width=1.11pt] (6.56,123.11) arc[start angle=123.81,end angle=102.88,radius=328.49];
\draw[line width=2.29pt] (106.21,146.45) arc[start angle=84.17,end angle=80.15,radius=267.22];
\fill (83.00,69.61) circle[radius=1.40];  % the dot of P
\fill (127.60,106.71) circle[radius=1.90];  % the dot of A
\fill (106.00,132.21) circle[radius=2.00];  % the dot of B
\draw[line width=0.95pt,line cap=round] (166.50,95.09)--(166.46,95.11) (164.81,95.76)--(161.99,96.85) (159.50,97.77)--(157.27,98.57) (154.41,99.56)--(151.60,100.49) (148.52,101.46)--(146.02,102.22) (142.43,103.25)--(139.73,103.98) (135.70,105.02)--(133.75,105.49) (130.28,106.28)--(128.97,106.57);
\draw[line width=0.95pt,line cap=round] (126.46,107.09)--(126.17,107.15) (124.41,107.50)--(122.43,107.88) (117.76,108.69)--(115.16,109.10) (111.05,109.69)--(108.56,110.01) (104.96,110.42)--(101.75,110.74) (97.75,111.08)--(95.24,111.25) (91.98,111.44)--(90.46,111.51) (86.34,111.65)--(85.30,111.67);
\draw[line width=0.95pt,line cap=round] (173.16,111.19)--(173.11,111.22) (155.20,120.95)--(155.20,120.95) (152.44,122.17)--(150.48,122.99) (147.13,124.31)--(144.71,125.20) (140.88,126.52)--(138.22,127.36) (136.21,127.96)--(132.71,128.92) (129.48,129.73)--(123.99,130.91) (98.58,133.50)--(96.94,133.51);
\draw[line width=0.95pt,line cap=round] (93.30,133.45)--(91.19,133.38) (88.89,133.27)--(87.38,133.17) (84.73,132.96)--(84.09,132.91);
\draw[line width=0.95pt,line cap=round] (83.94,71.25)--(84.40,71.98) (85.66,74.04)--(86.97,76.26) (88.73,79.36)--(89.69,81.15) (91.37,84.40)--(92.22,86.13) (94.26,90.51)--(94.87,91.89) (96.51,95.82)--(97.62,98.66) (99.34,103.45)--(100.02,105.50) (100.98,108.57)--(101.65,110.87);
\draw[line width=0.95pt,line cap=round] (102.34,113.38)--(102.85,115.34) (104.05,120.50)--(104.50,122.66) (105.39,127.55)--(106.56,136.19) (106.91,139.94)--(107.08,142.17) (107.25,145.20)--(107.27,145.52);
\draw[line width=0.95pt,line cap=round] (84.77,70.78)--(85.19,71.12) (87.02,72.68)--(88.40,73.90) (90.89,76.22)--(93.18,78.48) (96.23,81.70)--(97.75,83.42) (99.88,85.93)--(101.23,87.61) (103.16,90.13)--(104.53,92.02) (106.08,94.26)--(107.18,95.93) (109.63,99.88)--(110.91,102.10);
\draw[line width=0.95pt,line cap=round] (112.54,105.13)--(113.56,107.13) (115.26,110.74)--(116.54,113.70) (117.84,117.00)--(118.49,118.74) (119.53,121.79)--(120.18,123.85) (121.01,126.70)--(121.91,130.17) (122.49,132.72)--(122.52,132.86) (123.25,136.54)--(123.46,137.75) (123.77,139.65)--(124.04,141.59);
\draw[line width=0.95pt,line cap=round] (85.18,70.07)--(85.65,70.27) (89.07,71.81)--(91.22,72.87) (93.32,73.97)--(96.45,75.77) (98.19,76.83)--(100.01,78.01) (101.95,79.35)--(104.69,81.36) (107.11,83.28)--(108.98,84.87) (111.76,87.40)--(112.79,88.39) (115.52,91.19)--(116.66,92.43);
\draw[line width=0.95pt,line cap=round] (119.21,95.41)--(119.91,96.28) (121.43,98.23)--(122.10,99.14) (124.23,102.17)--(125.00,103.33) (126.39,105.55)--(126.81,106.26) (128.16,108.62)--(129.36,110.87) (131.32,114.94)--(132.05,116.60) (133.46,120.11)--(133.97,121.50) (134.94,124.38)--(135.94,127.77);
\draw[line width=0.95pt,line cap=round] (136.66,130.53)--(137.10,132.46) (137.53,134.61)--(137.88,136.57) (138.16,138.37)--(138.42,140.28);
\draw[line width=0.95pt,line cap=round] (85.36,69.37)--(87.67,69.48) (91.29,69.80)--(92.75,69.97) (96.09,70.47)--(96.94,70.62) (102.13,71.74)--(103.26,72.04) (106.28,72.91)--(107.79,73.40) (111.76,74.84)--(112.72,75.22) (116.13,76.71)--(117.19,77.21) (119.89,78.57)--(121.38,79.38);
\draw[line width=0.95pt,line cap=round] (124.89,81.45)--(125.30,81.71) (127.92,83.45)--(130.10,85.01) (132.01,86.47)--(134.63,88.64) (137.47,91.21)--(138.50,92.20) (140.99,94.76)--(142.41,96.33) (144.81,99.19)--(147.01,102.08) (148.00,103.47)--(148.68,104.46) (150.60,107.46)--(152.01,109.87);
\draw[line width=0.95pt,line cap=round] (153.29,112.24)--(154.37,114.39) (155.61,117.08)--(156.25,118.60) (158.43,124.55)--(159.06,126.61) (159.56,128.41)--(159.95,129.95) (160.41,131.92)--(160.71,133.35);
\draw[line width=0.95pt,line cap=round] (-6.41,132.46)--(-6.41,132.46) (-5.72,130.86)--(-5.61,130.61) (85.27,68.87)--(89.58,68.79) (92.49,68.84)--(93.65,68.88) (97.52,69.11)--(99.68,69.30) (102.47,69.61)--(105.08,69.97) (109.38,70.72)--(111.34,71.12) (114.07,71.75)--(117.05,72.52);
\draw[line width=0.95pt,line cap=round] (119.96,73.37)--(121.62,73.90) (126.14,75.48)--(128.12,76.25) (131.30,77.59)--(132.85,78.28) (137.40,80.51)--(139.85,81.83) (141.25,82.61)--(143.68,84.06) (146.39,85.77)--(148.46,87.16) (149.61,87.96)--(151.36,89.23) (154.21,91.42)--(155.85,92.75);
\draw[line width=0.95pt,line cap=round] (158.30,94.85)--(159.19,95.64) (161.77,98.06)--(162.15,98.43) (164.25,100.55)--(165.83,102.21) (167.31,103.86)--(168.19,104.86) (169.90,106.90)--(171.09,108.38) (173.36,111.37)--(174.22,112.55) (175.94,115.05)--(177.23,117.04) (179.26,120.37)--(180.00,121.67);
\draw[line width=0.95pt,line cap=round] (181.40,124.22)--(182.38,126.13) (193.29,167.37)--(193.36,168.84);
\node at (79.64,14.25) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.98pt}{7.74pt}{N}};
\node at (85.47,62.37) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.00pt}{7.15pt}{P}};
\node at (73.62,111.21) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.76pt}{9.54pt}{F′}};
\node at (76.53,131.85) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.79pt}{10.27pt}{E′}};
\node at (131.78,100.83) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.25pt}{7.02pt}{A}};
\node at (98.80,126.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.10pt}{8.09pt}{B}};
\node at (127.10,128.83) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.91pt}{8.70pt}{C}};
\node at (86.31,144.05) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.70pt}{6.81pt}{D}};
\node at (162.11,119.49) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.47pt}{6.69pt}{E}};
\node at (165.63,93.01) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.63pt}{8.23pt}{F}};
\node at (139.56,145.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.06pt}{4.32pt}{a}};
\node at (105.20,151.89) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.65pt}{7.69pt}{b}};
\node at (124.07,149.31) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.87pt}{4.55pt}{c}};
\node at (185.51,130.11) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.58pt}{5.00pt}{α}};
\node at (163.11,140.97) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.92pt}{8.24pt}{β}};
\node at (81.64,183.27) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.22pt}{8.11pt}{S}};
\node at (49.88,143.35) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.56pt}{4.94pt}{♈}};
\node[rotate=65.62,anchor=base] at (7.74,65.14) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.52pt}{8.03pt}{h}};
\node[rotate=62.8,anchor=base] at (9.49,61.51) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.89pt}{5.05pt}{o}};
\node[rotate=60.45,anchor=base] at (11.08,58.56) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.11pt}{5.05pt}{r}};
\node[rotate=58.6,anchor=base] at (12.42,56.29) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.40pt}{7.11pt}{i}};
\node[rotate=56.52,anchor=base] at (14.01,53.78) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.80pt}{5.11pt}{z}};
\node[rotate=53.94,anchor=base] at (16.11,50.76) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.89pt}{5.05pt}{o}};
\node[rotate=51.12,anchor=base] at (18.56,47.57) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.51pt}{5.05pt}{n}};
\node[rotate=-33.62,anchor=base] at (9.30,120.91) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.44pt}{4.47pt}{e}};
\node[rotate=-33.02,anchor=base] at (12.18,122.80) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.33pt}{4.47pt}{c}};
\node[rotate=-32.52,anchor=base] at (14.57,124.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.28pt}{7.10pt}{l}};
\node[rotate=-32.1,anchor=base] at (16.57,125.60) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.36pt}{6.29pt}{i}};
\node[rotate=-31.51,anchor=base] at (19.40,127.36) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.19pt}{4.99pt}{p}};
\node[rotate=-30.9,anchor=base] at (22.36,129.16) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.63pt}{5.71pt}{t}};
\node[rotate=-30.46,anchor=base] at (24.54,130.45) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.36pt}{6.29pt}{i}};
\node[rotate=-29.95,anchor=base] at (27.04,131.91) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.33pt}{4.47pt}{c}};
\node[rotate=-13.29,anchor=base] at (16.40,145.87) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.64pt}{3.04pt}{e}};
\node[rotate=-12.43,anchor=base] at (20.39,146.78) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.45pt}{3.09pt}{q}};
\node[rotate=-11.46,anchor=base] at (24.93,147.74) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.73pt}{3.04pt}{u}};
\node[rotate=-10.49,anchor=base] at (29.47,148.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.41pt}{3.04pt}{a}};
\node[rotate=-9.72,anchor=base] at (33.06,149.26) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.78pt}{3.88pt}{t}};
\node[rotate=-8.99,anchor=base] at (36.47,149.82) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.05pt}{3.04pt}{o}};
\node[rotate=-8.22,anchor=base] at (40.12,150.37) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.24pt}{3.04pt}{r}};
\node[rotate=90.0] at (75.88,67.59) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{7.42pt}{meridian}};
\end{tikzpicture}}

Al-Battānī indicates two methods of computing \emph{bc}, of which I shall give the proof here.

I. — Let EE′, FF′ be the arcs of the parallels that B and A run through in the daily motion of the sphere from the horizon to the meridian; let circles of declination be drawn through E and F as far as the equator, produced; the arc D\Gr{β} of the equator will be the semidiurnal arc of the planet B, the arc D\Gr{α} the semidiurnal arc of the planet A. Since P\emph{b}, P\emph{c}, P\emph{a} are circles of declination, the arc of the direction sought, namely \emph{bc}, will be: \LDisp{}{$\displaystyle bc = (\text{♈}a - \text{♈}b) - ca = (\text{RA } A - \text{RA } B) - ca.$}

If A were on the meridian, the arc \emph{ca} would be reduced to nothing; for the circle of position would become the meridian itself, on which A and C would fall. If on the contrary A occupied the horizon at F, the circle of position would become the horizon itself, on which C too would fall; so the arc \emph{ca} would reach its greatest amount, namely it would become \Gr{βα}, which is the difference between the semidiurnal arc of the planet A and the semidiurnal arc of B. Since the motion of the sphere is supposed uniform, the author thinks that the amount of the arc \emph{ca} grows the more, the farther A is from the meridian; \Nal{316}and this is what al-Battānī says on p. 132, ll. 10–36. So, \emph{in his view}, this proportion arises\PrNote{3}{315}{[It is plain that this theorem cannot be reduced to a geometrical reason; for, if it were true, the circle of position NAS would have to divide in one and the same ratio all the arcs of the parallels intercepted by the meridian and the horizon. The author's principle departs most from the truth for the stars that culminate low, near the horizon, whether in the northern or in the southern quarter; not to speak of the stars nearest the pole, for which al-Battānī's rule plainly falls into absurdity. But since the planets rarely exceed 25° or 30° of declination, that error does not become very great, especially in the climes of the cities of al-Raqqa, Antioch and Baghdad; it becomes even smaller in the more southern places of the earth, near the equinoctial circle. — Schiaparelli.] That Ptolemy and other Greeks already used this approximation will appear from p. 317.}: \LDisp{}{$\displaystyle ca : (\text{semid. arc } A - \text{semid. arc } B) = \text{dist. of } A \text{ from the meridian} : \text{semid. arc } A,$}\noindent{}whence \LDisp{}{$\displaystyle ca = (\text{semid. arc } A - \text{semid. arc } B)\times\frac{\text{distance of } A \text{ from the meridian}}{\text{semidiurnal arc } A}.$}\noindent{}If we express the distance in seasonal hours\PrNote{1}{316}{As the author himself points out, pp. 132–33, the seasonal hours of distance from the midheaven are the difference between the right ascension of the star and the ascension of the midheaven, divided by the times of the hours of the star.}, of which the semidiurnal arc contains six, plainly \LDisp{}{$\displaystyle ca = (\text{semid. arc } A - \text{semid. arc } B)\times\frac{\text{hours of distance of } A}{6}.$}\noindent{}From the precepts of chapter XIX it follows that \LDisp{}{$\displaystyle \text{semid. arc } A = 90^\circ + \text{difference between RA } A \text{ and obl. asc. } A,$} \LDisp{}{$\displaystyle \text{semid. arc } B = 90^\circ + \text{difference between RA } B \text{ and obl. asc. } B,$}\noindent{}so\footnote{The semidiurnal arc is 90° plus the ascensional difference, which in the eastern hemisphere is the right ascension less the oblique ascension; so semid. arc A − semid. arc B = (RA A − RA B) − (obl. asc. A − obl. asc. B) = \Gr{α} − \Gr{β}, and the right side of this identity is printed with the opposite sign. The rule (\Gr{α}) agrees with \Gr{α} − \Gr{β}: it gives \Gr{α} when A is on the meridian, and \Gr{β} when A is on the horizon (six seasonal hours), as it must.} \LDisp{}{$\displaystyle (\text{semid. arc } A - \text{semid. arc } B) = (\text{obl. asc. } A - \text{obl. asc. } B) - (\text{RA } A - \text{RA } B).$}\noindent{}If we denote by the letter \Gr{α} the difference of the right ascensions and by the letter \Gr{β} the difference of the oblique ones, al-Battānī's rule is\PrNote{2}{316}{On p. 133, l. 29, read «cognoscuntur; idest» for «cognoscuntur. Idest»; and on l. 31 correct «deprehende; si gradus» to «deprehendes. – Si gradus».}: \LDisp{(\Gr{α})}{$\displaystyle \text{direction} = \alpha \pm (\beta - \alpha)\times\frac{\text{seasonal hours of distance of } A}{6}\,,$}\noindent{}where (\Gr{α} − \Gr{β}) is put for (\Gr{β} − \Gr{α}) if \Gr{α} > \Gr{β}; the second term of the second member has the sign − when \Gr{α} > \Gr{β}, the sign + when \Gr{α} < \Gr{β}.

\LFig{\begin{tikzpicture}[x=0.9950pt,y=-0.9950pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (200.00,183.00);
\draw[line width=1.15pt] (118.75,94.75) circle[radius=79.95];  % the horizon
\draw[line width=1.22pt] (118.39,14.80) -- (119.21,174.70);  % the meridian NS, between its meetings with the horizon
\draw[line width=1.16pt] (118.25,14.80) arc[start angle=210.48,end angle=149.21,radius=156.88];
\draw[line width=1.21pt] (8.42,123.49) arc[start angle=114.70,end angle=75.38,radius=263.84];
\draw[line width=1.30pt] (42.76,69.23) arc[start angle=139.85,end angle=104.78,radius=259.13];
\draw[line width=2.34pt] (62.79,141.37) arc[start angle=102.24,end angle=93.67,radius=263.57];
\fill (117.90,68.31) circle[radius=1.60];  % the dot of P
\fill (96.60,108.71) circle[radius=1.80];  % the dot of A
\fill (64.50,129.01) circle[radius=1.90];  % the dot of B
\draw[line width=2.32pt,line join=round] (64.50,129.01) -- (67.87,129.15) -- (68.36,129.27) -- (68.84,129.39) -- (69.32,129.55) -- (69.81,129.70) -- (70.31,129.73) -- (70.80,129.83) -- (71.29,129.94) -- (71.78,130.03) -- (72.28,130.06) -- (72.77,130.15) -- (73.26,130.26) -- (73.75,130.38) -- (74.24,130.47) -- (74.73,130.55) -- (75.23,130.63) -- (75.72,130.76) -- (76.21,130.86) -- (76.70,130.92) -- (77.20,131.01) -- (77.69,131.08) -- (78.18,131.20) -- (78.67,131.30) -- (79.16,131.37) -- (79.64,131.53) -- (80.14,131.59) -- (80.63,131.70) -- (81.12,131.83) -- (81.61,131.89) -- (82.12,131.89) -- (82.62,131.90) -- (83.12,131.98) -- (83.61,132.05) -- (84.10,132.14) -- (84.60,132.22) -- (85.10,132.26) -- (85.58,132.42) -- (86.07,132.53) -- (86.57,132.55) -- (87.07,132.57) -- (87.57,132.61) -- (88.07,132.63) -- (88.56,132.75) -- (89.05,132.84) -- (89.55,132.87) -- (90.05,132.96) -- (90.54,133.03) -- (90.97,133.57) -- (91.46,133.65) -- (91.96,133.68) -- (92.54,133.21) -- (93.03,133.27) -- (93.53,133.36) -- (94.03,133.39) -- (94.53,133.41) -- (95.02,133.50) -- (95.52,133.57) -- (96.01,133.64) -- (96.51,133.71) -- (97.00,133.77) -- (97.50,133.84) -- (98.00,133.90) -- (98.51,133.87) -- (99.01,133.89) -- (101.70,134.18);  % the bold arc BC of the parallel E''E', from B to the circle of position at C
\draw[line width=0.95pt,line cap=round] (117.42,109.49)--(116.20,109.47) (112.80,109.38)--(110.79,109.31) (107.17,109.14)--(104.60,108.98) (101.90,108.78)--(100.21,108.64) (98.60,108.49)--(98.51,108.48) (95.89,108.22)--(95.36,108.17) (92.43,107.83)--(90.38,107.57) (87.76,107.22)--(86.06,106.97);
\draw[line width=0.95pt,line cap=round] (83.28,106.54)--(83.02,106.50) (77.76,105.58)--(74.90,105.03) (71.53,104.33)--(68.98,103.76) (65.91,103.04)--(63.71,102.50) (60.61,101.70)--(57.68,100.90) (54.92,100.10)--(52.43,99.35) (50.10,98.63)--(48.48,98.11) (45.28,97.04)--(43.95,96.58);
\draw[line width=0.95pt,line cap=round] (42.49,96.06)--(40.12,95.20);
\draw[line width=0.95pt,line cap=round] (109.04,134.65)--(106.73,134.53) (104.07,134.36)--(103.11,134.29) (55.93,126.37)--(53.06,125.59) (51.01,125.01)--(45.20,123.26) (22.50,114.96)--(22.50,114.96);
\draw[line width=0.95pt,line cap=round] (61.34,139.86)--(61.42,139.45) (61.76,137.95)--(62.36,135.49) (62.98,133.19)--(64.14,129.35) (64.68,127.74)--(64.97,126.90) (65.99,124.16)--(66.49,122.87) (67.71,119.98)--(69.13,116.86) (70.87,113.40)--(71.58,112.08) (73.46,108.76)--(74.13,107.66);
\draw[line width=0.95pt,line cap=round] (75.42,105.60)--(76.21,104.40) (78.18,101.55)--(79.05,100.34) (81.08,97.69)--(82.03,96.50) (84.29,93.82)--(84.96,93.06) (87.56,90.24)--(88.38,89.40) (91.61,86.25)--(92.54,85.39) (94.66,83.53)--(95.86,82.51) (98.30,80.54)--(99.77,79.41);
\draw[line width=0.95pt,line cap=round] (102.47,77.45)--(104.47,76.07) (107.10,74.37)--(108.71,73.39) (110.67,72.24)--(112.20,71.39) (114.59,70.13)--(115.58,69.62);
\draw[line width=0.95pt,line cap=round] (101.63,141.77)--(101.64,140.73) (101.66,138.89)--(101.71,136.91) (102.00,130.96)--(102.09,129.69) (102.30,127.03)--(102.56,124.40) (103.06,120.07)--(103.07,119.98) (103.65,115.90)--(104.06,113.39) (104.57,110.53)--(105.04,108.11) (105.72,104.89)--(106.24,102.60);
\draw[line width=0.95pt,line cap=round] (107.04,99.35)--(107.54,97.46) (108.56,93.82)--(109.06,92.15) (109.86,89.58)--(110.40,87.92) (111.43,84.90)--(112.86,80.97) (113.81,78.52)--(114.92,75.80) (115.45,74.53)--(117.03,70.93) (101.66,145.67)--(101.65,145.05) (101.63,142.85)--(101.63,142.77);
\draw[line width=0.95pt,line cap=round] (90.30,144.68)--(90.42,142.88) (90.66,139.85)--(90.81,138.31) (91.17,135.18)--(91.54,132.44) (91.88,130.26)--(92.54,126.52) (93.26,122.99)--(93.82,120.56) (96.19,111.81)--(96.84,109.74) (97.70,107.16)--(98.18,105.81) (98.92,103.78)--(99.49,102.28);
\draw[line width=0.95pt,line cap=round] (100.83,98.95)--(101.92,96.41) (102.90,94.25)--(103.02,93.97) (103.85,92.21)--(104.41,91.06) (105.77,88.37)--(107.08,85.91) (108.29,83.75)--(109.42,81.79) (110.82,79.48)--(111.79,77.93) (112.82,76.34)--(113.82,74.83) (115.04,73.04)--(115.96,71.73);
\draw[line width=0.95pt,line cap=round] (40.92,134.40)--(41.23,133.39) (42.19,130.51)--(43.18,127.83) (44.13,125.46)--(44.13,125.46) (44.92,123.63)--(46.62,120.00) (47.97,117.37)--(49.14,115.25) (50.41,113.08)--(51.38,111.50) (53.40,108.43)--(54.44,106.93) (57.56,102.82)--(59.17,100.86);
\draw[line width=0.95pt,line cap=round] (61.24,98.49)--(63.38,96.20) (67.18,92.50)--(67.27,92.41) (70.26,89.76)--(71.71,88.56) (75.17,85.89)--(76.06,85.24) (79.99,82.55)--(81.82,81.40) (85.35,79.33)--(86.09,78.92) (88.95,77.43)--(90.78,76.54) (94.30,74.95)--(95.90,74.29);
\draw[line width=0.95pt,line cap=round] (99.52,72.91)--(101.03,72.39) (103.74,71.52)--(105.07,71.13) (107.71,70.41)--(110.08,69.83) (112.07,69.40)--(115.36,68.77);
\draw[line width=0.95pt,line cap=round] (16.81,125.62)--(17.48,124.22) (18.65,121.91)--(19.70,119.93) (21.44,116.89)--(22.27,115.52) (24.86,111.53)--(25.93,110.00) (27.58,107.75)--(29.32,105.51) (30.85,103.63)--(32.63,101.57) (34.88,99.12)--(36.58,97.37) (39.91,94.17)--(40.27,93.85);
\draw[line width=0.95pt,line cap=round] (42.20,92.13)--(44.61,90.12) (46.96,88.28)--(48.78,86.93) (51.21,85.22)--(53.83,83.49) (56.45,81.88)--(59.27,80.27) (61.46,79.09)--(63.57,78.03) (66.34,76.72)--(69.97,75.16) (73.03,73.98)--(76.01,72.93) (79.52,71.83)--(81.86,71.17);
\draw[line width=0.95pt,line cap=round] (85.14,70.36)--(88.74,69.59) (91.13,69.16)--(93.76,68.75) (96.08,68.46)--(97.51,68.30) (101.72,67.95)--(104.89,67.81) (107.69,67.77)--(110.38,67.80) (112.40,67.88)--(115.37,68.06);
\node at (116.96,8.51) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.87pt}{7.74pt}{N}};
\node at (124.09,66.71) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.52pt}{8.34pt}{P}};
\node at (31.84,90.41) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.92pt}{9.42pt}{F″}};
\node at (91.23,102.77) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.01pt}{7.50pt}{A}};
\node at (123.91,108.35) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.54pt}{7.87pt}{F′}};
\node at (36.62,122.15) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.11pt}{8.36pt}{E″}};
\node at (60.62,123.30) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.65pt}{8.27pt}{B}};
\node at (114.71,138.59) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{8.12pt}{E′}};
\node at (123.74,151.75) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.65pt}{6.45pt}{D}};
\node at (88.11,151.61) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.44pt}{4.09pt}{a}};
\node at (62.24,144.45) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.91pt}{8.86pt}{b}};
\node at (99.59,151.55) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{3.87pt}{4.20pt}{c}};
\node at (12.92,131.81) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.88pt}{4.30pt}{α}};
\node at (37.57,143.03) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.15pt}{9.49pt}{β}};
\node at (119.76,180.23) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{4.89pt}{7.53pt}{S}};
\node at (150.82,142.57) {\normalfont\fontsize{11}{11}\MoonFont \resizebox{8.04pt}{3.64pt}{♈}};
\node[rotate=90.0] at (123.11,37.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{4.53pt}{meridian}};
\node[rotate=-30.17,anchor=base] at (112.19,123.45) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.59pt}{3.93pt}{e}};
\node[rotate=-29.36,anchor=base] at (115.31,125.24) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.48pt}{3.93pt}{c}};
\node[rotate=-28.7,anchor=base] at (117.92,126.69) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.38pt}{6.25pt}{l}};
\node[rotate=-28.14,anchor=base] at (120.09,127.86) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.47pt}{5.54pt}{i}};
\node[rotate=-27.36,anchor=base] at (123.18,129.49) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.38pt}{4.40pt}{p}};
\node[rotate=-26.55,anchor=base] at (126.41,131.13) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.75pt}{5.03pt}{t}};
\node[rotate=-25.96,anchor=base] at (128.80,132.31) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.47pt}{5.54pt}{i}};
\node[rotate=-25.28,anchor=base] at (131.53,133.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.48pt}{3.93pt}{c}};
\node[rotate=11.64,anchor=base] at (171.68,141.07) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.42pt}{5.08pt}{e}};
\node[rotate=12.49,anchor=base] at (175.47,140.26) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.19pt}{5.16pt}{q}};
\node[rotate=13.45,anchor=base] at (179.76,139.28) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.45pt}{5.08pt}{u}};
\node[rotate=14.4,anchor=base] at (184.00,138.22) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.15pt}{5.08pt}{a}};
\node[rotate=15.15,anchor=base] at (187.33,137.34) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{2.62pt}{6.49pt}{t}};
\node[rotate=15.87,anchor=base] at (190.49,136.47) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.82pt}{5.08pt}{o}};
\node[rotate=16.63,anchor=base] at (193.84,135.49) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.05pt}{5.08pt}{r}};
\node[rotate=10.92,anchor=base] at (133.70,172.20) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.65pt}{8.12pt}{h}};
\node[rotate=14.97,anchor=base] at (139.12,170.95) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.86pt}{5.10pt}{o}};
\node[rotate=18.33,anchor=base] at (143.56,169.62) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.88pt}{5.10pt}{r}};
\node[rotate=20.99,anchor=base] at (147.00,168.39) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{3.00pt}{7.19pt}{i}};
\node[rotate=23.97,anchor=base] at (150.79,166.82) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.74pt}{5.16pt}{z}};
\node[rotate=27.67,anchor=base] at (155.38,164.61) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{4.86pt}{5.10pt}{o}};
\node[rotate=31.71,anchor=base] at (160.21,161.85) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{5.64pt}{5.10pt}{n}};
\end{tikzpicture}}

This holds if A and B are in the eastern hemisphere. When they stand in the western, instead of the oblique ascensions of A and B the oblique ascensions of (A + 180°) and (B + 180°), that is, the descensions of A and B, are to be taken. Why this is to be done appears sufficiently from the figure placed here.

If A and B are found in two different hemispheres, one must proceed as al-Battānī teaches, p. 134, ll. 16–20: direct B to the upper or the lower meridian (according as the one or the other lies between B and A), which direction is the difference between the right ascension of B and the right ascension of the midheaven or of the cardine of the earth; to this difference add the amount D\emph{c}, namely the seasonal hours of distance of A from the same meridian \emph{multiplied by the times of the hours of B}\PrNote{3}{316}{This multiplication is not mentioned by the codex and Plato; but if it is neglected the precept is false, for D\emph{a}, not D\emph{c}, is known. See what I shall say below in proving al-Battānī's second rule.}; the direction sought will come out.

This method of computing agrees with the computation of the radiations that the Arabs often call Ptolemaic (pp. 309–10), except only that there the corresponding arcs of the ecliptic are taken for \Gr{α} and \Gr{β}. \Nal{317}The same computation of the direction is set out at a little later age by Alcabitius, diff. IV, ch. VII, ff. dd3v–dd5v of the edition of 1485, or 17r–18r of the edition of 1521.

II. — Al-Battānī, p. 134, l. 21 ff., indicates \emph{another rule}; that is, if A and B stand in the eastern hemisphere\footnote{This is the rule in al-Battānī's words (p. 134, ll. 24–26 of the translation, where the product is taken from the right ascensions between the midheaven and the following degree); it gives Db − Dc, whereas the proof that follows, made on the figure of p. 315, in which b lies between D and c, gives Dc − Db. Both give the size of the arc bc.}: \LDisp{(\Gr{β})}{$\displaystyle \text{direction} = (\text{RA } B - \text{asc. of the midheaven}) - \text{hours of dist. } A\times\text{times of the hours of } B.$}

This can be proved thus: from the former figure it follows \emph{approximately} (see p. 315, note 3) that \LDisp{}{$\displaystyle E'C : F'A = E'E : F'F \qquad\text{or}\qquad Dc : Da = D\beta : D\alpha,$}\noindent{}that is \LDisp{}{$\displaystyle Dc : (\text{RA } A - \text{RA of the midheaven}) = \text{times of the hours of } B : \text{times of the hours of } A,$}\noindent{}whence \LDisp{}{$\displaystyle Dc = \frac{\text{RA } A - \text{RA of the midheaven}}{\text{times of the hours of } A}\times\text{times of the hours of } B,$} \LDisp{}{$\displaystyle Dc = \text{seasonal hours of dist. of } A \text{ from the midheaven}\times\text{times of the hours of } B.$}\noindent{}But also \LDisp{}{$\displaystyle Dc = bc + Db = \text{direction} + (\text{RA } B - \text{asc. of the midheaven});$}\noindent{}so, as al-Battānī has it: \LDisp{}{$\displaystyle \text{direction} = \text{hours of dist. } A\times\text{times of the hours of } B - (\text{RA } B - \text{asc. of the midheaven}).$}

The precepts to be used when the stars are in the western hemisphere, or in two different hemispheres, are proved in the same way.

At the end of the chapter\PrNote{1}{317}{That the last words, «\emph{in this way the hylegs} etc.», are probably interpolated I have pointed out in the preface.} he says that this is Ptolemy's computation. Rightly indeed, for in the \emph{Tetrabiblos} III, 10 (= III, 15 of the Frankfurt version) al-Battānī's \emph{second} method is set out and illustrated by a numerical example. Why one must proceed in this way, Ptolemy explains thus: «But if the preceding place is not on these cardinal points, but falls in the intermediate spaces, it is not the times corresponding to the arcs rising or setting or culminating that will bring the following place to the preceding one, but different ones. For that place is like and the same which has a like position, and in the same degrees, both with respect to the horizon and to the meridian. This happens \emph{approximately} (\Gr{ἔγγιστα}) to the places that fall on one and the same of the semicircles drawn through the common intersections of the horizon and the meridian; each of these semicircles, standing at approximately equal distances [from one another], completes one [seasonal] hour. Now the equator is always inclined in the same way to any one of those semicircles, and to the horizon and to the meridian, just as if it turned about those intersections; the degrees of the ecliptic, on the contrary, change their relation to each semicircle, and pass in unequal times on either side. And in the same way, in whatever direction from the cardinal points [i.e. the cardines] the significator is distant, it passes through those semicircles in unequal time. We shall, however, lay down one way by which … the number of equinoctial times that brings the preceding place to the following can be found by proportion».

But Ptolemy (like Alcabitius and others) always considers points of the ecliptic, as if the planets to be directed never had latitude. Al-Battānī, on the contrary, rightly bids us, when the planet deviates from the zodiac, take, instead of the degree of the ecliptic that numbers its longitude, the degree culminating with the planet in the computation of the right ascensions, and the degree rising with the planet in the computation of the oblique ascensions. — Like al-Battānī, so Johannes de Saxonia in the commentary on the seventh chapter of the fourth difference of Alcabitius\PrNote{2}{317}{Ff. ll7v–mm2r of the edition of 1485, or 57r–59r of the edition of 1521.}; who says of his computation for planets having latitude: «and I have not seen [this] way set out in any book» (f. mm1v = 58v), as he had already asserted of the radiations computed in the manner of the direction (see what I set out on p. 311, note 2). He plainly did not know this chapter of al-Battānī, or had forgotten it.

\setcounter{footnote}{0}\ComHead{On chapter 56}{A56}{\Nal{318}}{On chapter 56}

\ComPar{A56a}{a}{\Go{la-n137}{p. 137, ll. 12–19}.}{}

\LFig{\begin{tikzpicture}[x=0.9921pt,y=-0.9921pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (58.00,103.00);
\draw[line width=1.13pt] (7.42,18.28) -- (43.29,18.01);  % the arc CA, perpendicular to the meridian, from C to A
\draw[line width=1.58pt] (7.42,18.28) -- (6.89,96.42);  % the meridian CB of Mekkah, from C to B (printed heavier)
\draw[line width=1.69pt,line join=round,line cap=round] (43.29,18.01) -- (43.09,18.93) -- (42.87,19.84) -- (42.65,20.75) -- (42.43,21.66) -- (42.20,22.57) -- (41.97,23.48) -- (41.74,24.39) -- (41.50,25.29) -- (41.27,26.20) -- (41.14,27.02) -- (41.04,27.77) -- (40.95,28.43) -- (40.86,29.01) -- (40.80,29.51) -- (40.63,30.01) -- (40.47,30.51) -- (40.29,31.01) -- (40.14,31.51) -- (39.96,32.01) -- (39.80,32.51) -- (39.61,33.01) -- (39.44,33.51) -- (39.26,34.01) -- (39.09,34.51) -- (38.91,35.01) -- (38.76,35.51) -- (38.60,36.01) -- (38.43,36.51) -- (38.25,37.01) -- (38.06,37.51) -- (37.84,38.01) -- (37.64,38.51) -- (37.45,39.01) -- (37.27,39.51) -- (37.08,40.01) -- (36.88,40.51) -- (36.68,41.01) -- (36.48,41.51) -- (36.26,42.01) -- (36.06,42.51) -- (35.88,43.01) -- (35.68,43.51) -- (35.48,44.01) -- (35.28,44.51) -- (35.06,45.01) -- (34.84,45.51) -- (34.64,46.01) -- (34.45,46.51) -- (34.27,47.01) -- (34.06,47.51) -- (33.85,48.01) -- (33.64,48.51) -- (33.44,49.01) -- (33.22,49.51) -- (33.03,50.01) -- (32.83,50.51) -- (32.61,51.01) -- (32.40,51.51) -- (32.18,52.01) -- (31.99,52.51) -- (31.78,53.01) -- (31.58,53.51) -- (31.35,54.01) -- (31.14,54.51) -- (30.91,55.01) -- (30.69,55.51) -- (30.44,56.01) -- (30.21,56.51) -- (29.98,57.01) -- (29.74,57.51) -- (29.52,58.01) -- (29.31,58.51) -- (29.08,59.01) -- (28.86,59.51) -- (28.62,60.01) -- (28.35,60.51) -- (28.09,61.01) -- (27.84,61.51) -- (27.56,62.01) -- (27.31,62.51) -- (27.08,63.01) -- (26.86,63.51) -- (26.66,64.01) -- (26.46,64.51) -- (26.25,65.01) -- (26.04,65.51) -- (25.81,66.01) -- (25.54,66.51) -- (25.29,67.01) -- (25.00,67.51) -- (24.72,68.01) -- (24.37,68.51) -- (24.08,69.01) -- (23.82,69.51) -- (23.55,70.01) -- (23.29,70.51) -- (23.06,71.01) -- (22.80,71.51) -- (22.53,72.01) -- (22.27,72.51) -- (22.00,73.01) -- (21.76,73.51) -- (21.52,74.01) -- (21.24,74.51) -- (20.96,75.01) -- (20.67,75.51) -- (20.40,76.01) -- (20.10,76.51) -- (19.81,77.01) -- (19.54,77.51) -- (19.28,78.01) -- (18.98,78.51) -- (18.69,79.01) -- (18.39,79.51) -- (18.09,80.01) -- (17.78,80.51) -- (17.48,81.01) -- (17.18,81.51) -- (16.89,82.01) -- (16.59,82.51) -- (16.29,83.01) -- (15.99,83.51) -- (15.68,84.01) -- (15.34,84.51) -- (15.00,85.01) -- (14.67,85.51) -- (14.36,86.01) -- (14.06,86.51) -- (13.80,87.01) -- (13.50,87.51) -- (13.20,88.01) -- (12.88,88.51) -- (12.56,89.01) -- (12.21,89.51) -- (11.91,90.01) -- (11.61,90.51) -- (11.31,91.01) -- (11.01,91.51) -- (10.72,92.01) -- (10.41,92.51) -- (10.08,93.01) -- (9.74,93.51) -- (9.42,94.01) -- (9.12,94.51) -- (8.55,95.09) -- (8.60,95.51) -- (6.89,96.42);  % the great circle AB from the city A to Mekkah B, traced along its centre line
\draw[line width=1.55pt,line join=round,line cap=round] (42.02,22.45) -- (41.71,22.65) -- (41.37,22.80) -- (41.02,22.91) -- (40.66,22.98) -- (40.29,23.00) -- (39.92,22.96) -- (39.56,22.88) -- (39.21,22.76) -- (38.88,22.58) -- (38.58,22.37) -- (38.31,22.12) -- (38.07,21.84) -- (37.87,21.52) -- (37.72,21.19) -- (37.61,20.83) -- (37.54,20.47) -- (37.53,20.10) -- (37.57,19.73) -- (37.65,19.37) -- (37.78,19.02) -- (37.95,18.69) -- (38.17,18.39) -- (38.42,18.12);  % the inner arc of the mark of the angle at A
\draw[line width=1.25pt,line join=round,line cap=round] (41.67,25.04) -- (41.23,25.20) -- (40.78,25.31) -- (40.32,25.38) -- (39.85,25.41) -- (39.39,25.39) -- (38.92,25.33) -- (38.47,25.22) -- (38.03,25.07) -- (37.60,24.88) -- (37.19,24.65) -- (36.81,24.38) -- (36.46,24.08) -- (36.13,23.74) -- (35.84,23.38) -- (35.59,22.99) -- (35.37,22.57) -- (35.20,22.14) -- (35.06,21.69) -- (34.97,21.23) -- (34.93,20.77) -- (34.92,20.30) -- (34.97,19.84) -- (35.05,19.38);  % the outer arc of the mark of the angle at A
\node at (7.22,9.48) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.51pt}{5.86pt}{C}};
\node at (44.17,10.20) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.70pt}{5.93pt}{A}};
\node at (7.13,102.72) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{5.91pt}{5.70pt}{B}};
\end{tikzpicture}}

To compute the \emph{azimuth of the qibla}.

Let A be the given city (whose longitude is \Gr{λ}′, its latitude \Gr{φ}′), B Mecca (whose longitude is \Gr{λ}, its latitude \Gr{φ}), BC an arc of the terrestrial meridian passing through Mecca, and AB the arc of the great circle that joins the two cities, that is, that measures their distance. Let the arc AC of a great circle be drawn perpendicular to the meridian BC, so that it represents the line of rising and setting, from which the Arabs begin to count the azimuth. The angle BAC, then, will be the azimuth of the qibla sought.

Al-Battānī puts: \LDisp{(\Gr{α})}{$\displaystyle \text{sin azimuth} = R\,\frac{\sin(\varphi' - \varphi)}{\text{sin distance}}\,,$}\noindent{}which is only approximately true, for BC cannot be exactly the difference of the latitudes \Gr{φ}′ − \Gr{φ}.

He further teaches: \LDisp{(\Gr{β})}{$\displaystyle \text{sin distance} = \sqrt{\sin^{2}(\varphi' - \varphi) + \sin^{2}(\lambda - \lambda')}$}\noindent{}which is false in a spherical figure.

The true formula for computing the azimuth of the qibla would have been\footnote{Nallino's Addenda et emendanda (Part II, p. XXVII) correct this demonstration, as Suter (Bibl. Math., 3rd series, vol. 5, 1904, p. 88) rightly pointed out: the line of rising and setting of the given city is the great circle AC drawn through A perpendicular to the meridian of the \emph{given city}, not to that of Mecca, and the azimuth of the qibla is the angle BAC that it makes with AB. With the meridians drawn from the pole P through A and through Mecca B, in the triangle PAB sin PAB = sin PB sin P : sin AB = sin (\Gr{λ} − \Gr{λ}′) cos \Gr{φ} : sin distance, and since PAB = 90° + azimuth, cos azimuth = sin (\Gr{λ} − \Gr{λ}′) cos \Gr{φ} : sin distance, which differs from Nallino's formula by \Gr{φ} in place of \Gr{φ}′. In the construction printed here, R sin AC : sin AB is the sine of the angle ABC at Mecca, while cos BAC = cos BC · sin AC : sin AB (to the radius 1); and since sin AC = sin (\Gr{λ} − \Gr{λ}′) cos \Gr{φ}′ : R, the last member should be without the factor R. For Baghdad (33.3° N, 44.4° E) and Mecca (21.42° N, 39.83° E) the corrected formula gives an azimuth of 70.04°, al-Battānī's rules (\Gr{α}) and (\Gr{β}) give 68.84°, and the angle BAC of the construction printed here is 72.56°.}: \LDisp{}{$\displaystyle \text{cos azimuth} = \cos BAC = R\,\frac{\sin AC}{\sin AB} = R\,\frac{\sin(\lambda - \lambda')\,\cos\varphi'}{\text{sin distance}}\;.$}

The distance, however, ought to have been found by the same rule by which al-Battānī, in chapter XXVI, teaches to compute the remoteness between two stars of different latitude; this rule, \LDisp{}{$\displaystyle \text{crd distance} = \sqrt{\text{crd}(\lambda - \lambda')\,\frac{\cos\varphi}{R}\times\text{crd}(\lambda - \lambda')\,\frac{\cos\varphi'}{R} + \text{crd}^{2}(\varphi' - \varphi)}\,,$}\noindent{}as I have shown on pp. 202–3, is very easily reduced to our \LDisp{}{$\displaystyle \text{cos distance} = \sin\varphi\,\sin\varphi' + \cos\varphi\,\cos\varphi'\,\cos(\lambda - \lambda')$}

Hardly anyone will think it credible that al-Battānī taught false formulas, when he himself had already used true ones in the other similar problems. But why he did so is not hard to understand. Knowledge of the azimuth of the qibla was needed only by the architects who had to build the mosques of the Muslims; for a niche called \emph{miḥrāb} is set in the inner wall of the mosque, which shows the direction of the city of Mecca, towards which those who pray must always turn their face, by the precept of the Qurʾān. Since an error of a few degrees is then of very little importance, and since those architects were mostly not much versed in trigonometric computations, al-Battānī wished to give them formulas that were only approximate, but far easier than the true ones. When the difference of the longitudes is small, and the latitude of the given city not so great that the arcs of the parallel differ much from the arcs of a great circle, the error is almost imperceptible; in Syria and Mesopotamia it reaches about 3° or 4°\footnote{Nallino's Addenda et emendanda (Part II, p. XXVII) put the error of al-Battānī's rougher rule at only 1°–2° in Syria and Mesopotamia; see the preceding note.}. — Besides, he had already taught the approximate formula (\Gr{β}) on p. 87, ll. 8–11, for computing the distance that lies «\emph{nearly}» between the sun and the moon, but with the warning that the «\emph{true}» solution of the problem was the one he had set out in chapter XXVI.

For the use of Muslims who have to travel through desert regions, so that they may know to which side the face is to be turned in the canonical prayers, circles divided into a number of sectors are commonly drawn; \Nal{319}Mecca is put in the center, and in the sectors the names of the larger provinces are written according to their directions with respect to Mecca. Such pictures can be seen in Yāqūt, Ibn al-Wardī and Lelewel, \emph{Géographie du moyen âge}, Brussels 1852, atlas.

\ComPar{A56b}{b}{\Go{la-n137}{p. 137, l. 20} ff.}{}

The picture of the \emph{sundial}, very badly drawn in the codex and in Plato, has been drawn again by Schiaparelli according to the author's precepts, for the latitude 36° and with a gnomon of 12 millimeters. He marked the azimuth of the qibla, taking al-Battānī's geographical coordinates (see vol. II, pp. 37–38 and 41):

{\small\LTab{lll}{Mecca & long. 77° 53′ & lat. N 21° 40′ \\
al-Raqqa & long. 73° 15′ & lat. N 36° 0′. \\}}

The error in the longitudes is not small, for according to the moderns the difference is about 50′. But the longitudes come from different sources that disagree with one another, as I shall show in vol. II, in the commentary on the geographical tables.

The construction of al-Battānī's sundial was already very well known to the Greeks; see Fr. Woepcke, \emph{Disquisitiones archaeologico-mathematicae circa solaria veterum}, Berlin 1842.

Books on the making of sundials were written before al-Battānī's age by several authors: Muḥammad ibn ʿUmar ibn al-Farrukhān, Muḥammad ibn Mūsā al-Khwārizmī, al-Farghānī, Ḥabash, al-Ḥusayn ibn Muḥammad al-Adamī and Thābit ibn Qurra.

\setcounter{footnote}{0}\ComHead{On chapter 57}{A57}{}{On chapter 57}

\ComPar{A57a}{a}{\Go{la-n141}{p. 141, l. 37}.}{}

The \emph{pole} (in Arabic \emph{al-quṭb}, whence \emph{alchiloth} in our writers), or \emph{axis} (in Arabic \emph{al-miḥwar}, whence \emph{almehuar} in our writers), or \emph{key}, is a pin with a large head that passes through the middle of the alidade, the plates, the rete and the mother of the astrolabe. Near its point, which comes out of the back of the astrolabe, it has a hole, into which a small pin of copper or bronze is put, to hold and fasten the parts of the instrument pierced by the pole; because of its shape this is called the \emph{little horse} (\emph{al-faras}, «the horse», whence \emph{alphorat} or \emph{alferath} in our writers).

\LFig{\begin{tikzpicture}[x=0.9935pt,y=-0.9935pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (40.00,50.00);
\fill[even odd rule] (25.67,4.61) -- (25.13,4.61) -- (25.07,4.73) -- (24.65,4.85) -- (24.65,5.03) -- (24.41,5.21) -- (24.41,5.39) -- (24.29,5.45) -- (24.17,5.87) -- (23.69,6.29) -- (23.57,6.71) -- (22.25,7.97) -- (22.25,8.15) -- (21.65,8.69) -- (21.65,8.87) -- (21.29,9.17) -- (21.29,10.19) -- (21.65,10.49) -- (21.65,13.19) -- (21.59,13.25) -- (21.17,13.25) -- (20.99,13.01) -- (20.81,13.01) -- (20.75,12.89) -- (20.33,12.89) -- (20.15,12.71) -- (20.15,12.53) -- (20.03,12.47) -- (20.03,12.17) -- (20.15,12.11) -- (20.15,11.69) -- (20.27,11.63) -- (20.27,11.09) -- (20.15,11.03) -- (20.15,10.85) -- (19.91,10.61) -- (19.37,10.61) -- (19.31,10.73) -- (19.13,10.73) -- (18.77,11.09) -- (18.77,11.27) -- (18.65,11.33) -- (18.59,11.09) -- (18.47,11.03) -- (18.47,10.85) -- (18.11,10.49) -- (17.57,10.49) -- (17.45,10.61) -- (17.45,10.79) -- (17.33,10.85) -- (17.33,11.03) -- (17.21,11.09) -- (17.21,11.75) -- (17.09,11.81) -- (17.09,12.59) -- (16.97,12.65) -- (16.85,13.07) -- (16.55,13.37) -- (16.37,13.37) -- (16.07,13.73) -- (15.89,13.73) -- (15.59,14.09) -- (15.41,14.09) -- (14.75,14.81) -- (14.57,14.81) -- (14.45,14.93) -- (14.45,15.11) -- (14.09,15.41) -- (14.09,15.59) -- (13.97,15.65) -- (13.97,15.83) -- (13.85,15.89) -- (13.85,16.55) -- (14.09,16.73) -- (14.09,16.91) -- (14.45,17.27) -- (14.75,17.27) -- (14.81,17.39) -- (15.11,17.39) -- (15.17,17.27) -- (15.83,17.27) -- (16.01,17.03) -- (16.19,17.03) -- (16.25,16.91) -- (16.43,16.91) -- (16.61,16.67) -- (16.79,16.67) -- (17.09,16.31) -- (17.51,16.31) -- (17.57,16.19) -- (18.47,16.19) -- (18.65,16.37) -- (18.65,17.39) -- (18.41,17.57) -- (18.41,18.35) -- (18.53,18.41) -- (18.53,18.95) -- (18.65,19.01) -- (18.65,19.19) -- (18.77,19.31) -- (18.95,19.31) -- (19.01,19.55) -- (19.13,19.67) -- (19.37,19.73) -- (19.37,19.91) -- (19.55,19.91) -- (19.61,20.03) -- (19.79,20.03) -- (19.85,20.15) -- (20.03,20.15) -- (20.09,20.27) -- (20.63,20.27) -- (20.69,20.39) -- (20.99,20.39) -- (21.05,20.51) -- (21.23,20.51) -- (21.41,20.69) -- (21.41,20.87) -- (21.53,20.93) -- (21.53,23.75) -- (21.41,23.81) -- (21.41,26.27) -- (21.53,26.33) -- (21.53,26.99) -- (21.65,27.05) -- (21.65,30.59) -- (21.77,30.65) -- (21.77,31.55) -- (21.65,31.61) -- (21.65,32.15) -- (21.77,32.21) -- (21.77,32.87) -- (21.65,32.93) -- (21.65,33.23) -- (21.77,33.29) -- (21.77,36.95) -- (21.65,37.01) -- (21.65,37.31) -- (21.77,37.37) -- (21.77,38.51) -- (21.65,38.57) -- (21.65,42.23) -- (21.47,42.41) -- (19.97,42.41) -- (19.91,42.53) -- (19.13,42.53) -- (19.07,42.65) -- (18.17,42.65) -- (18.11,42.77) -- (16.97,42.77) -- (16.91,42.89) -- (16.73,42.89) -- (16.67,43.01) -- (15.29,43.01) -- (15.23,43.13) -- (14.93,43.13) -- (14.87,43.25) -- (14.69,43.25) -- (14.51,43.49) -- (14.33,43.49) -- (13.97,43.85) -- (13.97,44.03) -- (13.85,44.09) -- (13.85,44.27) -- (13.73,44.33) -- (13.73,45.47) -- (13.85,45.53) -- (13.85,45.71) -- (14.09,45.95) -- (14.27,45.95) -- (14.33,46.07) -- (14.75,46.07) -- (14.81,46.19) -- (15.59,46.19) -- (15.65,46.31) -- (16.19,46.31) -- (16.25,46.43) -- (17.27,46.43) -- (17.33,46.31) -- (19.19,46.31) -- (19.25,46.19) -- (20.27,46.19) -- (20.33,46.31) -- (22.31,46.31) -- (22.37,46.19) -- (23.99,46.19) -- (24.05,46.07) -- (24.59,46.07) -- (24.65,46.19) -- (24.95,46.19) -- (25.01,46.31) -- (25.31,46.31) -- (25.37,46.43) -- (25.67,46.43) -- (25.73,46.31) -- (26.39,46.31) -- (26.45,46.19) -- (26.75,46.19) -- (26.81,46.07) -- (27.71,46.07) -- (27.77,46.19) -- (28.19,46.19) -- (28.25,46.31) -- (28.91,46.31) -- (28.97,46.19) -- (31.91,46.19) -- (31.97,46.07) -- (32.39,46.07) -- (32.45,45.95) -- (32.99,45.95) -- (33.05,46.07) -- (33.35,46.07) -- (33.41,45.95) -- (33.59,45.95) -- (33.65,45.83) -- (34.19,45.83) -- (34.25,45.95) -- (34.67,45.95) -- (34.73,46.07) -- (35.27,46.07) -- (35.33,45.95) -- (35.75,45.95) -- (35.75,45.65) -- (35.87,45.59) -- (35.87,45.41) -- (36.23,45.35) -- (36.59,44.99) -- (36.59,44.81) -- (36.95,44.51) -- (36.95,44.33) -- (37.07,44.27) -- (37.07,43.73) -- (36.95,43.67) -- (36.95,43.49) -- (36.83,43.43) -- (36.83,42.29) -- (36.71,42.17) -- (36.53,42.17) -- (36.47,42.05) -- (35.57,42.05) -- (35.51,41.93) -- (34.85,41.93) -- (34.79,41.81) -- (33.77,41.81) -- (33.71,41.93) -- (32.69,41.93) -- (32.63,41.81) -- (32.09,41.81) -- (32.03,41.93) -- (31.61,41.93) -- (31.55,42.05) -- (29.81,42.05) -- (29.75,41.93) -- (29.21,41.93) -- (29.03,41.75) -- (29.03,41.33) -- (28.91,41.27) -- (28.91,40.73) -- (29.03,40.67) -- (29.03,39.65) -- (28.91,39.59) -- (28.91,38.09) -- (29.03,38.03) -- (29.03,35.45) -- (29.15,35.39) -- (29.15,32.21) -- (29.03,32.15) -- (29.03,31.37) -- (29.15,31.25) -- (29.03,31.19) -- (29.03,30.89) -- (29.15,30.83) -- (29.15,30.41) -- (29.27,30.35) -- (29.27,29.57) -- (29.15,29.51) -- (29.15,23.09) -- (29.03,23.03) -- (29.03,22.25) -- (29.15,22.19) -- (29.15,21.77) -- (29.27,21.71) -- (29.27,20.93) -- (29.15,20.87) -- (29.15,20.69) -- (29.33,20.51) -- (30.23,20.51) -- (30.41,20.27) -- (30.95,20.27) -- (31.01,20.15) -- (31.31,20.15) -- (31.37,20.03) -- (31.55,20.03) -- (31.61,19.91) -- (31.79,19.91) -- (31.85,19.79) -- (32.15,19.79) -- (32.51,19.43) -- (32.51,19.25) -- (32.87,18.95) -- (32.87,18.77) -- (33.11,18.59) -- (33.11,18.41) -- (33.35,18.23) -- (33.35,18.05) -- (33.59,17.87) -- (33.59,17.57) -- (33.71,17.51) -- (33.71,17.21) -- (33.83,17.15) -- (33.83,16.61) -- (33.95,16.55) -- (33.95,16.25) -- (34.07,16.19) -- (34.07,15.89) -- (33.95,15.83) -- (33.95,15.65) -- (33.83,15.53) -- (33.29,15.53) -- (33.23,15.65) -- (32.93,15.65) -- (32.87,15.77) -- (32.69,15.77) -- (32.63,15.89) -- (31.85,15.89) -- (31.79,16.01) -- (31.49,16.01) -- (31.43,16.13) -- (30.89,16.13) -- (30.83,16.25) -- (30.05,16.25) -- (29.99,16.13) -- (29.69,16.13) -- (29.63,16.01) -- (29.33,16.01) -- (29.03,15.71) -- (29.15,15.59) -- (29.15,14.33) -- (29.27,14.27) -- (29.27,13.49) -- (29.15,13.43) -- (29.15,11.69) -- (29.27,11.63) -- (29.27,11.33) -- (29.39,11.27) -- (29.39,10.25) -- (29.51,10.19) -- (29.51,9.77) -- (29.63,9.71) -- (29.63,9.17) -- (29.51,9.11) -- (29.51,8.81) -- (29.39,8.75) -- (29.39,8.57) -- (29.03,8.27) -- (29.03,7.97) -- (28.55,7.55) -- (28.55,7.37) -- (28.43,7.25) -- (28.25,7.25) -- (28.07,7.01) -- (27.65,6.89) -- (27.59,6.65) -- (26.63,5.75) -- (26.63,5.57) -- (26.39,5.39) -- (26.39,5.21) -- (26.15,5.03) -- (26.15,4.85) -- (25.97,4.85) -- (25.91,4.73) -- (25.73,4.73) -- cycle (27.83,10.55) -- (27.89,10.79) -- (28.01,10.85) -- (28.01,12.59) -- (27.89,12.65) -- (27.89,13.91) -- (27.77,13.97) -- (27.77,16.67) -- (27.89,16.73) -- (27.89,17.27) -- (27.77,17.33) -- (27.77,19.55) -- (27.89,19.61) -- (27.89,20.63) -- (27.77,20.69) -- (27.77,21.23) -- (27.89,21.29) -- (27.89,27.83) -- (27.77,27.89) -- (27.77,30.11) -- (27.89,30.17) -- (27.89,30.47) -- (27.77,30.53) -- (27.77,34.43) -- (27.65,34.49) -- (27.65,34.79) -- (27.53,34.85) -- (27.53,35.15) -- (27.65,35.21) -- (27.65,37.67) -- (27.53,37.79) -- (27.65,37.85) -- (27.65,38.39) -- (27.77,38.45) -- (27.77,39.23) -- (27.89,39.29) -- (27.89,41.39) -- (27.77,41.45) -- (27.77,41.63) -- (27.59,41.81) -- (27.41,41.81) -- (27.41,41.99) -- (27.29,42.05) -- (27.29,42.47) -- (27.53,42.65) -- (27.53,42.83) -- (27.77,43.07) -- (27.95,43.07) -- (28.01,43.19) -- (28.19,43.19) -- (28.25,43.31) -- (28.55,43.31) -- (28.61,43.19) -- (28.91,43.19) -- (28.97,43.31) -- (29.99,43.31) -- (30.05,43.19) -- (30.59,43.19) -- (30.65,43.31) -- (30.95,43.31) -- (31.01,43.19) -- (32.03,43.19) -- (32.09,43.31) -- (32.75,43.31) -- (32.81,43.43) -- (33.59,43.43) -- (33.65,43.31) -- (35.03,43.31) -- (35.45,43.73) -- (35.33,43.85) -- (35.33,44.15) -- (35.03,44.45) -- (34.85,44.45) -- (34.79,44.57) -- (34.13,44.57) -- (34.07,44.69) -- (33.05,44.69) -- (32.99,44.81) -- (32.81,44.81) -- (32.75,44.93) -- (31.61,44.93) -- (31.55,45.05) -- (30.53,45.05) -- (30.47,44.93) -- (30.35,45.05) -- (29.21,45.05) -- (29.15,45.17) -- (28.97,45.17) -- (28.91,45.29) -- (28.13,45.29) -- (28.07,45.17) -- (27.05,45.17) -- (26.99,45.29) -- (25.97,45.29) -- (25.91,45.17) -- (22.49,45.17) -- (22.43,45.29) -- (22.13,45.29) -- (22.07,45.17) -- (17.45,45.17) -- (17.39,45.29) -- (16.61,45.29) -- (16.55,45.17) -- (16.01,45.17) -- (15.59,44.75) -- (15.59,44.09) -- (15.65,44.03) -- (16.19,44.03) -- (16.25,44.15) -- (16.91,44.15) -- (16.97,44.03) -- (18.95,44.03) -- (19.01,43.91) -- (20.63,43.91) -- (20.69,43.79) -- (20.99,43.79) -- (21.05,43.67) -- (21.35,43.67) -- (21.41,43.55) -- (21.83,43.55) -- (21.89,43.43) -- (22.19,43.43) -- (22.25,43.31) -- (22.43,43.31) -- (22.49,43.19) -- (22.91,43.07) -- (22.91,42.89) -- (23.03,42.83) -- (23.03,42.05) -- (22.91,41.99) -- (22.91,38.57) -- (23.03,38.51) -- (23.03,38.21) -- (22.91,38.15) -- (22.91,36.65) -- (23.03,36.59) -- (23.03,34.37) -- (22.91,34.31) -- (22.91,32.33) -- (23.03,32.27) -- (23.03,31.97) -- (22.91,31.91) -- (22.91,28.97) -- (23.03,28.91) -- (23.03,28.37) -- (22.91,28.31) -- (22.91,26.09) -- (22.79,26.03) -- (22.79,25.13) -- (22.91,25.07) -- (22.91,24.05) -- (22.79,23.99) -- (22.79,22.25) -- (22.91,22.19) -- (22.91,21.89) -- (22.79,21.83) -- (22.79,20.69) -- (23.09,20.39) -- (25.07,20.39) -- (25.13,20.51) -- (25.91,20.51) -- (25.97,20.39) -- (26.39,20.27) -- (26.57,20.03) -- (26.75,20.03) -- (26.87,19.91) -- (26.87,19.61) -- (26.99,19.55) -- (26.99,19.13) -- (27.11,19.07) -- (27.11,18.29) -- (26.99,18.23) -- (26.99,17.93) -- (26.87,17.87) -- (26.87,16.61) -- (26.75,16.55) -- (26.75,16.37) -- (26.57,16.37) -- (26.39,16.13) -- (26.21,16.13) -- (26.15,16.01) -- (23.81,16.01) -- (23.75,15.89) -- (23.57,15.89) -- (23.51,15.77) -- (23.33,15.77) -- (23.27,15.65) -- (23.03,15.59) -- (23.03,15.41) -- (22.91,15.35) -- (22.91,12.41) -- (23.03,12.35) -- (23.03,11.81) -- (22.91,11.75) -- (22.91,10.97) -- (23.03,10.91) -- (23.03,10.73) -- (23.21,10.55) -- (24.59,10.55) -- (24.65,10.67) -- (24.95,10.67) -- (25.01,10.55) -- (26.15,10.55) -- (26.21,10.43) -- (27.47,10.43) -- (27.53,10.55) -- cycle (23.63,8.57) -- (23.75,8.51) -- (23.75,8.33) -- (24.35,7.79) -- (24.35,7.61) -- (24.59,7.43) -- (24.65,7.19) -- (25.07,7.07) -- (25.25,6.83) -- (25.79,6.83) -- (25.85,6.95) -- (26.03,6.95) -- (27.17,8.09) -- (27.17,8.27) -- (27.29,8.33) -- (27.29,8.51) -- (27.41,8.57) -- (27.53,8.99) -- (27.17,9.05) -- (27.11,9.17) -- (25.61,9.17) -- (25.55,9.29) -- (24.29,9.29) -- (24.23,9.17) -- (24.05,9.17) -- (23.99,9.05) -- (23.81,9.05) -- (23.63,8.87) -- cycle;  % the equulus, traced outline
\end{tikzpicture}}

Some distinguish the pole from the axis, calling \emph{pole} the hole made in the middle of the alidade, the plates, the rete and the mother, and \emph{axis}, on the other hand, the pin that passes through these parts of the instrument\PrNote{1}{319}{\emph{Libros del saber de astronomia}, vol. II, p. 264 (\emph{Libro dell astrolábio llano}, book II, ch. V): «Al forado que está en medio dell alhidada. et de la madre. et de las otras tablas. et de la red. llaman \emph{polo}. et nombran \emph{almehuar} al clauo que entra en estos forados sobredichos et traspásalas. Et dizen \emph{cauallet} al pedaço que entra en almehuar para affirmar las partes dell astrolábio que dichas son» («The hole that is in the middle of the alidade, and of the mother, and of the other plates, and of the rete, they call \emph{pole}; and they name \emph{almehuar} the pin that goes into these holes mentioned above and passes through them. And they call \emph{cauallet} the piece that goes into the almehuar to fasten the parts of the astrolabe that have been named»).}; but that al-Battānī makes no such distinction is plain from this very passage and from p. 144, l. 1.

\ComPar{A57b}{b}{\Go{la-n139}{pp. 139–141}.}{}

Description of the \emph{armillary sphere}, provided with five rings\PrNote{2}{319}{The picture of the instrument placed here Schiaparelli has restored from al-Battānī's description.}.

This instrument, most ingeniously and elegantly constructed, brings together all the uses of two Greek instruments, namely the \emph{spherical astrolabe}\PrNote{1}{320}{\Gr{Ὄργανον ἀστρολάβον} of Ptolemy, V, 1, of Proclus, etc. See Tannery, \emph{Recherches sur l'histoire de l'astronomie ancienne}, pp. 70–73.} and the \emph{solid sphere}\PrNote{2}{320}{\Gr{Στερεὰ σφαῖρα}, Ptolemy VIII, 3 (ed. Halma vol. II, pp. 92–97); it represents the celestial sphere and has three rings (those of the solstitial colure, the meridian and the horizon).}. \Nal{320}Al-Battānī was perhaps the first to invent and make it, and he could not lack the skill of craftsmen; for in that age the best instruments of all were made chiefly in the city of Ḥarrān, from which al-Battānī came. The author of the book \emph{al-Fihrist}\PrNote{3}{320}{\emph{Kitāb al-Fihrist}, p. 285; translated into German by H. Suter, \emph{Das Mathematiker-Verzeichniss im Fihrist}, in \emph{Abhandlungen zur Geschichte der Mathematik}, vol. VI, Leipzig 1892, pp. 41–42 (= Supplement zum Bd. 37 der Zeitschrift für Mathematik und Physik).} has handed down to us the names of the chief craftsmen, among whom al-Battānī's father too is perhaps to be counted\PrNote{4}{320}{See what I have said in the preface.}.

\LFig{\Armilla}

\Nal{321}Since the description of the instrument in al-Battānī's text is somewhat obscure, I think it worth while to set it out much more briefly and clearly; my words are best illustrated by the picture that Schiaparelli most kindly drew\footnote{The words in the picture, Aequator, Ecliptica, Colurus aequinoct. and Polus, are part of the drawing: equator, ecliptic, equinoctial colure and pole.}. — But first I ask that in the text, vol. III, p. 210, l. 2, some words left out in the printing be restored: after \AR{الى هذا الموضع}, in place of the word \AR{فوصفنا}, put \AR{واتينا على كلّ ما يحتاج ان يُقَدَّمَ ذكرُهُ بقدر الطاقة فنرى ان نختِم في هذا الموضع بوصفنا}. So the translation, vol. I, p. 139, l. 20\footnote{The print has «l. 10», here and in the Addenda (Part I, p. LXXII); the sentence is on p. 139, l. 20 of the translation.}, is to be corrected thus: «Since in this book we have come to this place, and have brought, as far as [our] strength allowed, everything whose mention had to come first, it seemed good to us to conclude [the book] at this place by describing the instrument», etc.

The \emph{celestial globe}, hung at the two poles of the equator by means of two axles, stands in the smallest of all the rings, which represents the \emph{movable meridian} AAA; this meridian turns in its own plane within the \emph{fixed meridian} BBB (whose rim bears the numbers of the degrees), so that the instrument can be adjusted to any terrestrial latitude. The two meridians are of the same thickness and closely fitted to each other, so that they seem to make only one ring. The fixed meridian is joined unchangeably to two rings, HHH and CC, which represent the \emph{horizon} and the \emph{prime vertical}; the outer diameters of these three rings are equal, whence a single spherical system arises, in which two spikes or pins are fixed along the lines that show the zenith and the nadir, making two poles. In this way an axis is produced about which the whole system turns within the \emph{largest of the rings}, DDD; this, in turn, turns freely about the same axis SS, represents any vertical circle, and gives the count of the degrees on its rim. Its office is to carry the \emph{index of the solar rays} E, which, by means of two pinnules, can be set in the direction of the rays, as the figure shows.

[To the index, moreover, is joined a needle F, which can be pushed towards the center of the machine until it touches the globe and marks on it the direction of the sun, or drawn back so as not to hinder the rotation of the inner rings with respect to the largest, outer one. The index of the rays, finally, is carried by a slider G, or movable attachment, which moves in a wide circular slot L of the largest ring; so it can be raised above the horizon at will, according to the various altitudes of the sun.

The whole instrument, by means of two pins or axles, a lower and an upper one, is fitted to any stand of wood or iron, as al-Battānī indicates. If it is not too heavy, however, it can be hung by a ring joined to the upper axle and carried in the hand; then the axis stays vertical through the very weight of the instrument. But in this case I think it necessary to balance the index of the rays with another piece of the same weight, which moves in a slot of the largest ring made at the azimuth opposite the index itself. This double way of supporting the armillary sphere, either on a fixed stand or by hand, al-Battānī indicates, but somewhat confusedly.

All the circles of the sphere are found in this instrument, so that all the problems that require the use of an armillary sphere can be solved, as al-Battānī shows by some examples on p. 142. — Schiaparelli.]

\ComPar{A57c}{c}{\Go{la-n143}{pp. 143–144}.}{}

The \emph{triquetrum}, or \emph{parallactic rules}.

The name of the instrument in al-Battānī is \emph{al-ʿiḍāda al-ṭawīla}, «the long alidade», or \emph{al-ʿiḍādatāni al-ṭawīlatāni}, «the two long alidades»; among other Arabs it is \emph{dhāt al-shuʿbatayn}, «[the instrument] provided with two branches», with which the two movable rods or rules can be compared. Barhebraeus, \emph{Astronomy}, p. 205 of the text, renders the Arabic name in Syriac \RtoL{\Wd{SY}{ܐܘܪܓܢܘܢ} \Wd{SY}{ܬܪܰܝܳܢܳܝ} \Wd{SY}{ܦܶܫܚܳܐ}} \emph{ōrganōn trayānāy peshḥā}, «the instrument provided with two forked branches» (less rightly \emph{instrument à deux fentes}, «instrument with two slits», in Nau's French translation, p. 180).

\Nal{322}It differs from Ptolemy's parallactic rules in this, that in al-Battānī the degrees are inscribed on the rule HM, in Ptolemy on the rule FH, to whose division HM must then be referred. According to R. Wolf, \emph{Handbuch der Astronomie}, vol. II, p. 26, § 333, Regiomontanus was the first to mark the division of the degrees on the rule HM\PrNote{1}{322}{I think in the work entitled \emph{Joh. de Monteregio et G. Purbachii Epitome, continens propositiones et annotationes, quibus totum Almagestum … dilucida et brevi doctrina declaratur et exponitur}, Basel 1543, book V, ch. III, p. 95 («regulas Ptolemaei fabricare», «to make Ptolemy's rules»).}; it is most probable that Regiomontanus learned it from al-Battānī's book.

\setcounter{footnote}{0}\ComHead{On appendix A}{AA}{}{On appendix A}

\ComPar{AAa}{a}{\Go{la-n145}{p. 145}.}{}

\emph{General remarks on the appendices A–H.}

These appendices, which bear no number in the Arabic text, are wholly missing in Plato, both in the printed editions and in the manuscripts. There is, however, no reason to doubt that they are genuine (except D and probably F). For:

1. As I have pointed out in their places in the translation, they always refer to al-Battānī's genuine tables.

2. The astronomical elements and the Arabic language do not differ from those of the other parts of the book.

3. Appendices A, B and C are a necessary complement of chapter XXXII, at whose end the author had promised them\PrNote{2}{322}{On p. 71, ll. 4–5, the translation should be corrected thus: «… of the months we have set down; how one must work with them we have explained near those tables, so that, if God wills, …». Likewise Plato: «for we have set down tables by which the beginnings of the months may be known, whose working is explained in them, so that the knowledge that we need may always be easy» (where the editions have \emph{opus huius}, but the Vatican codex rightly \emph{opus habemus}, «we need»).}; without them the use of the tables of vol. II, pp. 7–8, cannot be understood.

4. Appendix E, necessary for understanding the tables of vol. II, pp. 187–88, had already been announced at the end of chapter LIII (p. 129) in these words: «… we have made tables, whose use we have explained \emph{in the last of the chapters after the end of the book}, so that easily, etc.». Plato leaves out the words printed in italics, so that the sense is not understood.

5. Likewise appendix H had been announced in chapter XLII (p. 94, ll. 10–11) in these words: «… after adding to the motion of the moon, or taking from it, the seconds that you find under the difference between the sun and the moon, in the way that we have taught in that chapter \emph{near those tables}». Plato too renders this: «the way that we have taught in that very chapter in those very tables».

From this last passage and from the end of chapter XXXII just mentioned it is clear that al-Battānī placed some of these appendices near the very tables whose use they were to illustrate\PrNote{3}{322}{See also the title of appendix C, p. 146: «Chapter on finding by \emph{these} tables the eras of the Arabs, etc.».}, and that the copyists later brought them all down to the end of the chapters. If this is so, it is easy to understand why they bear no number, and why Plato, who had left out the tables, neglected them too.\footnote{Nallino's Addenda et emendanda (Part I, p. LXXIX) add that indeed the Spanish version (which also lacks these appendices) has, f. 63v, between the tables of the parallax of the moon in the climes and the tables of the mean motions of the planets, a \emph{Capitulo de saber quando es la planeta endereçada y quando es estacionaria y quando es retrograda} («Chapter on knowing when the planet is direct, when it is stationary and when it is retrograde»), probably the spurious appendix D of the Arabic codex.}

\ComPar{AAb}{b}{\Go{la-n145}{p. 145}, l. 8 ff.}{}

I. — When the «signs» are sought in the table of the collected years alone, al-Battānī bids us always add one to the sign found there; but not so when they are taken from the table of the single years alone, or from both together.

In the interval of one common year the signs increase by 4 units, in the interval of 30 years by 5 units. \Nal{323}Since, according to the Arab astronomers, the epoch of the Hijra was a fifth weekday (Thursday), the sign of the first year of the Hijra is 5; so the sign 1 is supposed to have answered to a fictitious year 0.

After 210 complete Arab years the signs of the years always return to their former order; so, when the first 210 (or 7 × 30) are known, all the rest are known. Therefore al-Battānī could make only two tables, in one of which the first thirty years from the Hijra are set out, in the other the first seven multiples of thirty.

A year exceeding 30 is represented by the sum of two quantities, one of which is 30 or $x \times 30$, the other 0 or a number less than 30. The term 30 or $x \times 30$ is an interval of years counted from a fictitious year 0, to which the sign 0 answers; the term less than 30, on the other hand, is counted from the Hijra, or from a fictitious year 0 whose sign is 1. So the sign of the thirtieth year of the Hijra is greater by one than the sign of the last year of the thirty-year cycle taken by itself.

This was the reason why al-Battānī \emph{lessened the signs by one} in the table of the collected years; the collected years are thus regarded as any intervals of years to be added to the years set out singly. But if the collected years indicate the interval of time that has elapsed since the Hijra, their signs must plainly be increased by one, as al-Battānī teaches.

That in doing this al-Battānī followed a method other than that of the authors of the \emph{Tested Tables} is attested by al-Khāzinī, Vatican codex, f. 110v.

II. — In this place and in the table of vol. II, p. 7, the Escorial codex counts among the leap years those that hold the places … VIII, … XIX, … XXVII in the thirty-year cycle. In both places I have restored … VII, … XVIII, … XXVI, as almost all the Arab astronomers have, and as the Muslims have always accepted in civil use; for the numbers of the codex plainly come from a most inept glossator, who worked so foolishly that he did not notice that his corrections conflict both with the very signs of the years in the table of vol. II, p. 7, and with all the tables of vol. II, pp. 9–18, 20 and 25!

The glossator perhaps borrowed his order of intercalation from the method of the astronomer Ḥabash, who put 8, 11, … 19, … 27 for 7, 10, … 18, … 26. Besides the Berlin codex of Ḥabash, where all the heavenly motions are computed in Arab years according to such a method of intercalation, see what al-Bīrūnī says of Ḥabash, \emph{Chronology}, pp. 197–98 of the text, 178–80 of the translation (and Sachau's notes, p. 416).

\setcounter{footnote}{0}\ComHead{On appendix B}{AB}{}{On appendix B}

\ComPar{ABa}{a}{\Go{la-n145}{pp. 145–146}.}{}

That the era of Dhū l-Qarnayn, or of the Seleucids, begins according to al-Battānī on 1 September (Aylūl), not on 1 October, 312 BC, I have pointed out already in note \emph{a} on chapter XXXII (p. 242) and elsewhere.

The table of vol. II, p. 8, contains only the first 28 years, for after 28 years have elapsed the signs return to their former order. But why al-Battānī lessened the signs of the years and the months by one I do not understand; for afterwards one must add one again to the sign taken from the table. It would have been much more convenient to put the signs in the table without lessening them.

Al-Battānī's rule, moreover, namely always to add a year to the given years, is false. It would be true if the Roman years were always common; for since in the interval of a common year the signs increase by one, to look up the year $x + 1$ in the table is the same as to increase by one the sign found for the year $x$. But in a leap year the signs increase by two units; so al-Battānī's precept becomes false whenever the given year $x$ is a leap year, for the sign of the year $x + 1$ is then the sign of the year $x$ increased by \emph{two} units. The true rule was always to enter the table with the given year $x$, and to add one to the corresponding \emph{sign}.

\setcounter{footnote}{0}\ComHead{On appendix D}{AD}{\Nal{324}}{On appendix D}

\ComPar{ADa}{a}{\Go{la-n147}{p. 147}.}{}

[No one will ever believe that this whole chapter, a monument of gross ignorance, is al-Battānī's work, especially since it conflicts with the true precepts of chapter XLVI (p. 114). The interpolator foolishly misinterpreted the meaning and the use of the tables of the stations of the planets, which are in the \emph{Almagest} XII, 7 (ed. Halma vol. II, pp. 354–55) and, with a slight change in the numbers of Mars, in al-Battānī, vol. II, pp. 138–39. The foundation of the tables is this: since the center of the epicycle moves on the circumference of a circle eccentric with respect to the earth, the ratio of the radius of the epicycle to its geocentric distance varies at the various places of the eccentric; it is greatest at the perigee, least at the apogee. So the places and the epochs of the stations cannot be computed on one and the same numerical basis at different places of the eccentric, but particular elements must be taken for each amount of longitude on the eccentric; the stations answer to points of the epicycle that differ from one another, and to different values of the anomaly. These values Ptolemy gives in the tables for all the positions of the center of the epicycle on the eccentric.

The interpolator, who perhaps did not know all this, interpreted the tables absurdly. Ptolemy says that Saturn, when the center of the epicycle is at the apogee of the eccentric, makes its first station at 112° 45′ of anomaly, the second at 247° 15′; but when the center of the epicycle stands at the perigee, the first at 115° 29′, the second at 244° 31′. By dividing these numbers by the daily motion of the anomaly, the numbers of days are found that pass from the epoch of the apogee on the epicycle to the epoch of the first and of the second station. — Our interpolator, on the contrary, says that Saturn is direct from the apogee of the epicycle up to the anomaly 112° 45′, whatever the position of the planet in the zodiac; then that it stays from the anomaly 112° 45′ to 115° 29′; thence retrogrades up to the anomaly 244° 31′; again stays up to the anomaly 247° 15′; and finally advances with direct motion up to 360°, that is, until it returns to the apogee of the epicycle. Nor did he notice how many absurdities arise from this interpretation, especially for Mars, to which he dares to give a station of 25 1/3 days! — Schiaparelli.]

That the chapter is not genuine appears also from the use of the word \emph{al-kātib} to designate Mercury; see what I have said on p. 291, in note \emph{d} on chapter L.

I could correct the numbers only \emph{to the mind of the foolish interpolator}. So I derived the degrees of the anomaly from the table of the stations, vol. II, pp. 138–39, and, dividing them by the mean daily motion of the anomaly of each planet, I found the numbers of days.

\setcounter{footnote}{0}\ComHead{On appendix E}{AE}{}{On appendix E}

\ComPar{AEa}{a}{\Go{la-n148}{p. 148}.}{}

It explains the use of the tables of vol. II, pp. 187–88, as he had promised to do in chapter LIII, p. 129, ll. 9–11.

\setcounter{footnote}{0}\ComHead{On appendix F}{AF}{\Nal{325}}{On appendix F}

\ComPar{AFa}{a}{\Go{la-n149}{p. 149}.}{}

The appendix seems spurious; it sets out more briefly what the author had already taught in chapter LV, leaving out the considerations that concerned planets having latitude (pp. 133 and 317). I have explained everything sufficiently in the notes on that chapter, pp. 313–17.

In the title of the appendix it would have been better to translate: «and know that this direction is what Ptolemy explains in the \emph{direction} of the hyleg». In the text, vol. III, p. 224, l. 11, I accepted \AR{تسيُّر} (i.e. walking, traveling through), which I rendered by the word «profection»; but not rightly. For never, as far as I know, did the Arabs so call the \emph{profection}; when they distinguish it from the direction (\AR{تسيير}), they designate it by the word \emph{intihāʾ} (\AR{انتهاء}). I had been misled by the faulty writing of the codex in that place, \AR{تسير} for \AR{تسيير} (i.e. direction), and by the words of the book \emph{Mafātīḥ al-ʿulūm}, p. 230 (s.v. \AR{هيلاج}): \AR{وذلك انها تسيُّر الى السعود والنحوس}, in which \AR{تسيُّر} is doubtless an error of the editor for \AR{تُسَيَّر}, «they are directed». — In what follows, l. 14 of the text (twice), it would have been better to read \AR{تُسَيِّر} for \AR{تَسِير}; so I think that in the translation (ll. 15 and 16) only «dirigere» («to direct») should be restored for «directionem incipere» («to begin the direction») and «directionem pervenire» («the direction to arrive»). The sense, however, is not changed.

The word \emph{juwīrāst}, which Ptolemy is here said to use in the \emph{Tetrabiblos} when he speaks of the profection of the significator, certainly shows a Persian origin\PrNote{1}{325}{\emph{Rāst} = straight, direct, directly; the first part of the word plainly comes from the verb \emph{justan} (present stem \emph{jūy}), «to seek, search out». — The corruption of the codex, \AR{الجواراسب}, arose from the archetype's having \AR{الجوى راست}; the copyist, not knowing the word, took the first part of the name for an Arabic word ending in \emph{alif maqṣūra}, and so, in the Maghribi way of writing, put \AR{ا} for \AR{ى}.}; but I do not find it either in the Greek text or in the two Latin versions of the Arabic redaction of the \emph{Tetrabiblos}\PrNote{2}{325}{Both have been printed with the commentary of ʿAlī ibn Riḍwān (Haly Heben Rodan), Venice 1493 and 1519. The former, printed several times, was made from the Arabic by Plato of Tivoli and added to the other by the Venetian editors; the latter, like ʿAlī's commentary, was made from the Spanish by Aegidius de Tebaldis by order of Alfonso X.}. I have met the word in only one of the Arabic books printed so far, namely in the \emph{Mafātīḥ al-ʿulūm}, which is a small lexicon explaining many technical words of all the sciences, composed in northern Persia between the years 363 and 381 H (973–991): «The ascensions of the right sphere are the amounts of the celestial equator that rise with the arcs of the ecliptic on the equinoctial line; in Persian [they are called] \emph{juwī rāst}\PrNote{3}{325}{\emph{Liber Mafâtih al-ʿolûm auctore Abù ʿAbdallàh Mohammed ibn Ahmed al-Khowàrezmì, edidit G. van Vloten}, Leiden 1895, p. 219.}».

In the Persian lexicons the word is missing. — In the list of chapters of the astronomical book entitled \emph{al-zīj al-jāmiʿ}\PrNote{4}{325}{The list is in Ahlwardt, \emph{Verzeichniss der arabischen Handschriften der k. Bibliothek zu Berlin}, Berlin 1887–99, vol. V, no. 5751, p. 206a. — On the author, Suter, pp. 83–84, no. 192.}, composed in northern Persia in the second half of the fourth century H (the tenth AD) by Kūshyār ibn Labbān, I had found tables not only of ascensions «on the line of the equator» (\emph{bi-khaṭṭ al-istiwāʾ}), that is, of right ascensions, but also of the «ascensions of the signs by \emph{juwīrāst}» (\AR{مطالع البروج بالجويراست}). At my request the distinguished Ed. Sachau, with the great kindness that is his, transcribed the tables for my use from the Berlin codex, and I saw at once that they give the \emph{right} ascensions of all the degrees of the zodiac counted \emph{from the beginning of Capricorn} (see pp. 163–64). \Nal{326}— So what is said in the title of this appendix seems false, namely that the name \emph{juwīrāst} is given both to the right and to the oblique ascensions in the astrological problem of the directions and profections.

In l. 21 and ll. 26–27, for «eamque de residuorum differentia deme; quod remanet …» («and take it from the difference of the residues; what remains …») there must be restored: «\emph{illudque nomen sume e residuorum differentia; quod fuerit} …» («\emph{and take that name from the difference of the residues; what it is} …»).

The words «appella» (\emph{sammi}, «name») and «nomen» (\emph{ism}, «name») have here a technical sense that never occurs either in the lexicons or in the other parts of this book, but is found among the Arab mathematicians of western Africa and Spain\PrNote{1}{326}{I cannot affirm, however, that others do not use it, since so few Arabic writings on arithmetic have been printed. — That the word \emph{tasmiya} also occurs in the book \emph{al-Maʿūna}, which Aḥmad Ibn al-Hāʾim, an Egyptian, finished in the month of Shaʿbān 791 (August 1389), appears from the list of the contents of the book in Ahlwardt, vol. V, no. 5984, p. 339b.}, such as al-Ḥaṣṣār\PrNote{2}{326}{About the twelfth century; his book was summarized in German by H. Suter, \emph{Das Rechenbuch des Abù Zakarijà el-Ḥaṣṣàr} (Bibliotheca Mathematica herausgegeben von G. Eneström, 3rd series, vol. II, 1901, pp. 12–40). On \emph{tasmiya}, pp. 17–20 and 35.}, Ibn al-Bannāʾ\PrNote{3}{326}{He died about 740 H (beginning 8 July 1339); see Suter, \emph{Die Mathematiker}, pp. 162–64, no. 399. His summary (\emph{talkhīṣ}) was translated into French by A. Marre, \emph{Le Talkhys d'Ibn Albannâ publié} [sic!] \emph{et traduit} (Atti dell'Accademia Pontificia de' Nuovi Lincei, vol. XVII, 1863–64, pp. 289–319). On \emph{tasmiya} («dénomination»), pp. 302, 306, 310.} and al-Qalaṣādī\PrNote{4}{326}{He died in the month of Dhū l-Ḥijja 891, that is, at the end of the year 1486; Suter, \emph{Die Mathematiker}, pp. 180–82, no. 444. His \emph{Kashf al-asrār} was translated into French by F. Woepcke, \emph{Traduction du traité d'arithmétique d'Aboùl Haçan Ali ben Mohammed Alkalçàdì} (Atti dell'Accademia Pontificia de' N. L., vol. XII, 1858–59, pp. 230–275, 399–438); he treats \emph{tasmiya} in part I, chs. 6 and 8, and part II, ch. 5 (pp. 17–18, 20–21, 26 of the text lithographed at Fez in 1315 H).}. For they call \emph{naming}, or \emph{denomination} (\emph{tasmiya}), the division of a smaller number by a larger, so that it is expressed by a sum of fractions whose denominators are the factors (prime or not) of the larger number\PrNote{5}{326}{On this operation, H. Hankel, \emph{Storia delle matematiche presso gli Arabi, traduzione di F. Keller} (in Bullettino di bibliografia e di storia delle scienze matematiche, vol. V, 1872, pp. 370–71); Cantor, \emph{Vorlesungen über Geschichte der Mathematik}, vol. I, 2nd ed. (Leipzig 1894), pp. 764–65.}. Examples of it are \LDisp{}{$\displaystyle 7 : 15 = \frac{2}{5} + \frac{1}{3} \cdot \frac{1}{5}, \qquad \text{which is written} \qquad \frac{\text{\makebox[1.2em]{2}\makebox[1.2em]{1}}}{\text{\makebox[1.2em]{5}\makebox[1.2em]{3}}}\,,$}\noindent{}and likewise \LDisp{}{$\displaystyle 196 : 385 = \frac{5}{11} + \frac{4}{11} \cdot \frac{1}{7} + \frac{1}{11} \cdot \frac{1}{7} \cdot \frac{1}{5}, \qquad \text{which is written} \qquad \frac{\text{\makebox[1.2em]{5}\makebox[1.2em]{4}\makebox[1.2em]{1}}}{\text{\makebox[1.2em]{11}\makebox[1.2em]{7}\makebox[1.2em]{5}}}\,,$}\noindent{}and is called «to name 196 \emph{from} 385». The numerator is then called «the named» (\emph{al-musammā}), the denominator «that from which it is named» (\emph{al-musammā minhu}). — They sometimes use the same verb in a more general sense, to indicate a fraction whose denominator is greater than its numerator; so al-Qalaṣādī, part I, ch. IV (Fez edition of 1315, p. 13 in the margin): \AR{وان بقي لك بقية اقلّ من المقسوم عليه فسَمِّها منه}, «if [at the end of the division] a remainder smaller than the divisor is left to you, name it from it [the divisor]», which Woepcke rightly rendered: «faites en une fraction ayant pour dénominateur le diviseur» («make of it a fraction having the divisor as denominator»).\footnote{Nallino's Addenda et emendanda (Part I, pp. LXXIX–LXXX) add that among the eastern Arabs the verb «to name» seems to be used only of fractions: so in the Algebra of ʿUmar al-Khayyām, p. 42, l. 6 of the text (p. 69 of the translation: «la partie d’un nombre est la partie dénommée d’après ce nombre, comme le tiers d’après trois», «the part of a number is the part named after that number, as the third after three»), and l. 8 («pareillement la partie du carré est la partie dénommée d’après le nombre égal à ce carré», «likewise the part of the square is the part named after the number equal to that square»); and in the \emph{Liber algorismi de pratica arismetrice} of John of Seville (twelfth century), drawn from Arabic writings (Trattati d'aritmetica pubblicati da B. Boncompagni, Rome 1857, fasc. II), p. 49: «Although the denomination of the parts of any number can be made in infinitely many ways, according to infinitely many numbers, it pleased the Indians to make the denomination of their fractions from sixty»; there are many other examples on pp. 55–70. On the word \emph{nisba}, «ratio», used in the same sense as \emph{tasmiya}, see pp. 326–27. Likewise in Hebrew: in the arithmetic composed by Abraham bar Ḥiyya in the first half of the twelfth century the chapter \emph{ḥălōq minyān ʿal minyān}, «on the division of a [larger] number by a [smaller] number», is distinguished from the chapter \emph{lē-daʿat qeṣeb minyān mim-minyān}, «on knowing the ratio of a number to a number», that is, on dividing the smaller by the larger (in Steinschneider, \emph{Abraham ibn Esra}, in Abhandlungen zur Geschichte der Mathematik, vol. III, 1880, p. 108, who did not understand the sense of the word); and Abraham ibn Ezra (twelfth century) uses the word \emph{ʿērek}, «ratio», in the same sense (ibid., p. 101, note 157, and p. 108, note 184, wrongly rendered «Proportion» by Steinschneider).}

So the passage of l. 21 means: «divide the distance (in degrees of the equator) by the semidiurnal arc; and according to this ratio take the proportional part of the difference of the residues», that is: \LDisp{}{$\displaystyle \text{difference of the residues}\times\frac{\text{distance}}{\text{semidiurnal arc}}\,,$}\noindent{}where plainly the factor \LDisp{}{$\displaystyle \frac{\text{distance}}{\text{semidiurnal arc}} = \frac{\text{seasonal hours of distance}}{6}\,.$}\noindent{}The rule thus agrees with the precepts set out on p. 316.

Instead of «appella» and «nomen», other technical words are used in ll. 31 and 36, «\emph{compara}» (\emph{insib}, «compare») and «\emph{ratio}» (\emph{nisba}), perhaps less remote from the usage of the mathematicians of Mesopotamia and Persia; \Nal{327}for an Arab writer of our time, Buṭrus al-Bustānī, states that the operation that the western Arabs call \emph{tasmiya} is called \emph{nisba} by the Persians\PrNote{1}{327}{In Suter, on al-Ḥaṣṣār, p. 17, note 2; compare the fractions that the Arabs of the West themselves call «relative» (\emph{kusūr muntasiba}) (al-Qalaṣādī, part II, introduction; Ibn al-Bannāʾ, part II, ch. 1).}.

Because of all these unusual words and new ways of speaking, wholly foreign to al-Battānī's, it can hardly be doubted that this appendix, a superfluous summary of chapter LV, is \emph{spurious}. Who that interpolator was I cannot judge; for, as we have seen, I have so far found the word \emph{juwīrāst} (wrongly interpreted here) only in two Arabic-Persian writers, and the others only in Arabic-African and Spanish ones.

\setcounter{footnote}{0}\ComHead{On appendix H}{AH}{}{On appendix H}

\ComPar{AHa}{a}{\Go{la-n150}{p. 150, ll. 24–30}.}{}

On this appendix see what I have said above, p. 322; Schiaparelli has already explained its precepts, p. 273, in note \emph{a} on chapter XLII.

\clearpage\PartTwo\NalPart{int}{Nallino’s preface to Part II}{Nallino\9040\031s preface to Part II}\Nal{I}\LCenter{\Nal{III}Pubblicazioni del Reale Osservatorio di Brera in Milano. N. XL. Parte II. (Publications of the Royal Observatory of Brera in Milan, no. XL, part II.)}

\LCenter{\textbf{The Astronomical Work of al-Battānī, or Albatenius, edited in Arabic on the authority of the Escorial codex, translated into Latin and furnished with notes by Carlo Alfonso Nallino.}}

\LCenter{Part Two. The translation of all the tables, with observations, a glossary and indexes.}

\LCenter{Milan: on sale at Ulrico Hoepli's, bookseller to the King, in the Galleria De Cristoforis, nos. 58–63. 1907.}

\LCenter{\Nal{IV}Rome 1907. — Printed by C. De Luigi.}

\Nal{V}\LFig{\begin{tikzpicture}[x=1.2557pt,y=-1.2557pt,line cap=butt,every node/.style={font=\fontsize{9}{9}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (426.48,24.97);
\fill (4.80,0.00) rectangle (425.98,2.16);  % the rule
\begin{scope}  % the border: the sort drawn 33 times, 12.8 pt apart
\clip (3.39,2.16) rectangle (425.98,24.97);
\foreach \k in {0,...,32} {\fill[even odd rule,shift={(\k*12.800,0)}]
  (9.87,22.30) -- (9.74,22.32) -- (9.56,22.29) -- (9.42,22.22) -- (9.31,22.12) -- (8.94,21.58) -- (8.68,20.98) -- (8.62,20.91) --
  (8.46,20.88) -- (8.11,21.00) -- (7.97,21.01) -- (7.75,20.93) -- (7.61,20.75) -- (7.49,20.45) -- (7.43,19.90) -- (7.51,19.32) --
  (7.71,18.70) -- (7.76,18.47) -- (7.77,18.30) -- (7.71,18.17) -- (7.62,18.13) -- (7.50,18.13) -- (6.92,18.46) -- (6.71,18.51) --
  (6.50,18.52) -- (6.31,18.49) -- (6.21,18.44) -- (6.10,18.29) -- (6.05,18.15) -- (6.07,18.00) -- (6.18,17.66) -- (6.20,17.32) --
  (6.15,16.93) -- (6.06,16.67) -- (6.00,16.30) -- (5.99,16.06) -- (6.06,15.56) -- (6.18,15.24) -- (6.29,15.04) -- (6.49,14.80) --
  (6.85,14.55) -- (7.15,14.41) -- (7.55,14.29) -- (7.99,14.29) -- (8.47,14.37) -- (8.58,14.34) -- (8.60,14.24) -- (8.56,13.66) --
  (8.62,13.39) -- (8.77,13.11) -- (9.05,12.85) -- (9.17,12.71) -- (9.27,12.50) -- (9.32,12.07) -- (9.32,11.80) -- (9.28,11.58) --
  (9.19,11.46) -- (9.01,11.38) -- (8.75,11.38) -- (8.62,11.42) -- (8.45,11.55) -- (8.29,11.73) -- (7.68,12.69) -- (7.36,13.13) --
  (7.07,13.48) -- (6.11,14.53) -- (5.56,15.16) -- (5.28,15.62) -- (4.96,16.25) -- (4.88,16.55) -- (4.86,16.79) -- (4.86,17.28) --
  (4.89,17.54) -- (4.97,17.80) -- (5.09,18.08) -- (5.18,18.35) -- (5.17,18.50) -- (5.07,18.68) -- (4.95,18.75) -- (4.73,18.74) --
  (4.64,18.71) -- (4.39,18.52) -- (4.19,18.24) -- (3.83,17.54) -- (3.68,16.85) -- (3.65,16.27) -- (3.68,15.98) -- (3.88,15.28) --
  (4.25,14.50) -- (4.28,14.31) -- (4.25,14.19) -- (4.17,14.11) -- (3.84,14.00) -- (3.72,13.91) -- (3.62,13.73) -- (3.60,13.55) --
  (3.70,13.20) -- (3.87,12.82) -- (3.96,12.38) -- (4.08,12.05) -- (4.28,11.70) -- (4.47,11.48) -- (4.64,11.32) -- (4.81,11.21) --
  (4.92,11.16) -- (5.32,11.07) -- (5.65,11.06) -- (5.92,11.08) -- (6.32,11.20) -- (6.67,11.43) -- (6.80,11.48) -- (6.89,11.49) --
  (7.06,11.46) -- (7.17,11.39) -- (7.27,11.24) -- (7.30,11.10) -- (7.25,10.96) -- (7.10,10.82) -- (6.42,10.48) -- (6.11,10.30) --
  (5.62,9.92) -- (5.38,9.70) -- (5.01,9.29) -- (4.77,8.98) -- (4.58,8.67) -- (4.31,8.06) -- (4.17,7.66) -- (4.07,7.30) --
  (3.98,6.64) -- (4.02,5.94) -- (4.14,5.25) -- (4.32,4.60) -- (4.29,4.58) -- (4.23,4.60) -- (3.88,4.82) -- (3.63,4.87) --
  (3.33,4.78) -- (3.13,4.66) -- (2.80,4.54) -- (2.77,4.22) -- (2.77,2.95) -- (2.78,2.75) -- (2.83,2.70) -- (5.15,2.70) --
  (5.76,2.68) -- (6.99,2.70) -- (7.66,2.68) -- (9.16,2.72) -- (9.95,2.70) -- (10.18,2.72) -- (10.74,2.68) -- (11.58,2.69) --
  (11.99,2.71) -- (12.48,2.69) -- (12.76,2.71) -- (14.49,2.71) -- (15.01,2.69) -- (16.72,2.70) -- (16.77,2.71) -- (16.80,2.74) --
  (16.81,4.39) -- (16.80,4.70) -- (16.78,4.79) -- (16.72,4.83) -- (16.62,4.85) -- (16.35,4.86) -- (16.08,4.78) -- (15.85,4.64) --
  (15.65,4.55) -- (15.57,4.55) -- (15.52,4.59) -- (15.76,5.47) -- (15.85,6.17) -- (15.87,6.58) -- (15.84,7.07) -- (15.75,7.60) --
  (15.58,8.14) -- (15.41,8.53) -- (15.00,9.19) -- (14.48,9.75) -- (13.66,10.42) -- (13.36,10.59) -- (12.64,10.94) -- (12.56,11.02) --
  (12.52,11.15) -- (12.55,11.27) -- (12.62,11.37) -- (12.73,11.42) -- (12.86,11.44) -- (13.02,11.41) -- (13.45,11.17) -- (13.66,11.11) --
  (14.07,11.10) -- (14.47,11.17) -- (14.77,11.28) -- (15.13,11.51) -- (15.30,11.68) -- (15.52,12.01) -- (15.67,12.40) -- (16.02,13.65) --
  (15.99,13.82) -- (15.88,13.94) -- (15.73,14.03) -- (15.41,14.10) -- (15.35,14.16) -- (15.33,14.24) -- (15.36,14.44) -- (15.74,15.23) --
  (15.88,15.66) -- (15.96,16.21) -- (15.95,16.68) -- (15.86,17.24) -- (15.73,17.65) -- (15.52,18.10) -- (15.30,18.41) -- (15.09,18.64) --
  (14.91,18.76) -- (14.80,18.78) -- (14.64,18.74) -- (14.52,18.65) -- (14.45,18.53) -- (14.44,18.40) -- (14.52,18.16) -- (14.71,17.79) --
  (14.80,17.52) -- (14.83,16.89) -- (14.81,16.68) -- (14.74,16.36) -- (14.43,15.73) -- (14.21,15.40) -- (12.68,13.61) -- (12.34,13.15) --
  (11.31,11.56) -- (11.17,11.46) -- (10.98,11.40) -- (10.71,11.42) -- (10.54,11.49) -- (10.45,11.62) -- (10.40,11.84) -- (10.42,12.23) --
  (10.47,12.50) -- (10.52,12.65) -- (10.62,12.83) -- (10.97,13.26) -- (11.06,13.62) -- (11.05,13.88) -- (10.92,14.33) -- (10.95,14.43) --
  (11.00,14.46) -- (11.10,14.46) -- (11.51,14.36) -- (11.91,14.32) -- (12.48,14.41) -- (12.89,14.61) -- (13.14,14.78) -- (13.39,15.07) --
  (13.50,15.27) -- (13.57,15.46) -- (13.61,15.74) -- (13.62,16.13) -- (13.42,17.15) -- (13.41,17.39) -- (13.46,17.65) -- (13.62,18.12) --
  (13.63,18.25) -- (13.59,18.38) -- (13.49,18.49) -- (13.39,18.55) -- (13.27,18.57) -- (12.98,18.54) -- (12.75,18.49) -- (12.56,18.41) --
  (12.12,18.18) -- (12.00,18.17) -- (11.92,18.21) -- (11.87,18.34) -- (11.87,18.54) -- (12.09,19.42) -- (12.15,19.82) -- (12.08,20.43) --
  (11.95,20.79) -- (11.84,20.93) -- (11.66,21.02) -- (11.57,21.05) -- (11.42,21.02) -- (11.06,20.84) -- (10.98,20.84) -- (10.89,20.88) --
  (10.81,20.98) -- (10.59,21.54) -- (10.33,21.96) -- (10.12,22.20) -- cycle
  (8.02,9.93) -- (8.19,9.85) -- (8.31,9.72) -- (8.79,8.71) -- (8.99,8.19) -- (9.26,6.88) -- (9.28,6.48) -- (9.27,6.30) --
  (9.23,6.24) -- (9.16,6.24) -- (8.56,6.72) -- (8.35,6.82) -- (8.02,6.94) -- (7.71,6.97) -- (7.33,6.95) -- (6.88,6.75) --
  (6.62,6.50) -- (6.52,6.36) -- (6.46,6.23) -- (6.39,5.96) -- (6.37,5.79) -- (6.40,5.54) -- (6.44,5.40) -- (6.56,5.18) --
  (6.67,5.04) -- (6.79,4.94) -- (6.99,4.83) -- (7.15,4.79) -- (7.37,4.77) -- (7.57,4.79) -- (7.82,4.85) -- (7.87,4.83) --
  (7.88,4.78) -- (7.85,4.70) -- (7.79,4.64) -- (7.61,4.50) -- (7.47,4.44) -- (7.11,4.42) -- (6.70,4.42) -- (6.54,4.45) --
  (6.23,4.56) -- (5.94,4.73) -- (5.61,5.03) -- (5.30,5.43) -- (5.11,5.92) -- (5.04,6.21) -- (5.05,6.89) -- (5.14,7.37) --
  (5.38,7.96) -- (5.56,8.25) -- (5.92,8.67) -- (6.38,9.15) -- (6.53,9.26) -- (7.29,9.74) -- (7.52,9.85) -- (7.75,9.92) --
  (7.88,9.94) -- cycle
  (12.17,9.93) -- (12.37,9.87) -- (12.58,9.76) -- (13.22,9.37) -- (13.58,9.09) -- (13.84,8.82) -- (14.21,8.40) -- (14.51,7.91) --
  (14.64,7.54) -- (14.77,7.03) -- (14.78,6.54) -- (14.73,5.97) -- (14.55,5.49) -- (14.40,5.21) -- (14.11,4.90) -- (13.76,4.65) --
  (13.46,4.50) -- (13.10,4.42) -- (12.69,4.43) -- (12.45,4.49) -- (12.30,4.56) -- (12.22,4.67) -- (12.27,4.71) -- (12.74,4.81) --
  (12.87,4.87) -- (13.16,5.08) -- (13.27,5.21) -- (13.36,5.39) -- (13.40,5.52) -- (13.42,5.73) -- (13.37,6.11) -- (13.23,6.41) --
  (13.07,6.60) -- (12.86,6.75) -- (12.61,6.90) -- (12.37,6.95) -- (12.08,6.97) -- (11.79,6.95) -- (11.60,6.90) -- (11.08,6.63) --
  (10.77,6.42) -- (10.69,6.43) -- (10.65,6.53) -- (10.63,6.96) -- (10.69,7.42) -- (10.77,7.79) -- (11.05,8.67) -- (11.30,9.31) --
  (11.44,9.59) -- (11.67,9.88) -- (11.88,9.95) -- cycle
  (11.03,3.93) -- (11.15,3.86) -- (11.31,3.72) -- (11.38,3.63) -- (11.37,3.56) -- (11.29,3.52) -- (11.03,3.48) -- (10.84,3.48) --
  (10.75,3.51) -- (10.70,3.57) -- (10.69,3.66) -- (10.70,3.79) -- (10.75,3.88) -- (10.86,3.95) -- cycle
  (9.00,3.92) -- (9.09,3.83) -- (9.15,3.73) -- (9.17,3.62) -- (9.14,3.54) -- (9.07,3.50) -- (8.95,3.49) -- (8.75,3.50) --
  (8.65,3.54) -- (8.62,3.64) -- (8.70,3.79) -- (8.88,3.92) -- (8.94,3.94) -- cycle
  (16.78,17.82) -- (16.69,17.67) -- (16.58,17.31) -- (16.48,16.83) -- (16.46,16.28) -- (16.50,15.93) -- (16.56,15.62) -- (16.71,15.21) --
  (16.78,15.09) -- (16.81,15.32) -- (16.81,16.92) -- (16.81,17.64) -- cycle
  (16.77,14.03) -- (16.60,13.98) -- (16.51,13.90) -- (16.45,13.78) -- (16.41,13.53) -- (16.51,13.21) -- (16.61,13.01) -- (16.70,12.75) --
  (16.79,12.29) -- (16.81,13.73) -- (16.80,13.96) -- cycle
  (2.80,17.93) -- (2.77,17.10) -- (2.77,15.16) -- (2.80,14.94) -- (2.90,15.13) -- (3.06,15.62) -- (3.15,16.15) -- (3.16,16.51) --
  (3.04,17.26) -- (2.91,17.70) -- cycle
  (4.79,4.04) -- (5.19,3.75) -- (5.26,3.67) -- (5.25,3.61) -- (5.18,3.58) -- (5.09,3.57) -- (4.88,3.65) -- (4.73,3.98) --
  (4.73,4.04) -- cycle
  (2.80,8.04) -- (2.77,7.24) -- (2.77,5.47) -- (2.79,4.83) -- (2.96,5.55) -- (3.04,6.10) -- (3.06,6.53) -- (3.02,7.07) --
  (2.94,7.56) -- cycle
  (10.50,10.12) -- (10.54,10.04) -- (10.54,9.93) -- (10.48,9.79) -- (10.42,9.75) -- (10.35,9.83) -- (10.34,10.00) -- (10.41,10.12) --
  (10.46,10.14) -- cycle
  (2.95,14.01) -- (2.81,14.03) -- (2.78,13.94) -- (2.77,12.78) -- (2.79,12.24) -- (3.01,12.86) -- (3.20,13.63) -- (3.19,13.74) --
  (3.15,13.84) -- cycle
  (15.06,3.88) -- (15.06,3.76) -- (14.96,3.65) -- (14.78,3.62) -- (14.66,3.67) -- (14.69,3.75) -- (14.84,3.85) -- (14.98,3.90) -- cycle;}
\end{scope}
\end{tikzpicture}}

\setcounter{footnote}{0}\NHead{Q01}{Preface}{Preface}

§ 1, How I have corrected the tables. — § 2, New information on the Spanish version and its Paris codex. — § 3, The sources and the order of the tables.

\textbf{§ 1.} — I have noted now and then in my notes that the numbers of the Escorial codex teem with errors, so that no table in the codex is free from them. Of the 180 sines, to give an example, 74 are faulty in the minutes or the seconds. I was unwilling to bring out the tables corrupted as they stood in the codex, and it would have been tedious to list all the false readings, which were of no use; so I decided to publish the tables corrected as far as I could, indicating only those readings of the codex whose correction was less certain or clear.

The astronomers of the Arabs write the numbers of the tables not with the figures that we now call Arabic, but with the letters of the alphabet, to which they assign numerical values. From the confusion of similar letters, written hastily or carelessly by the copyists, corruptions easily arise. The letters most often confused with one another in this codex of ours, which is written in the western Arabic, or Maghribī, characters, are these:

\AR{ب} (\AR{ٮ}) 2 with \AR{ى} 10 or \AR{د} 4. \AR{ج} 3 with \AR{ح} 8.

\AR{د} 4 with \AR{ه} 5 or \AR{و} 6. \AR{ه} 5 with \AR{ط} 9.

\AR{ز} (\AR{ر}) 7 with \AR{و} 6 or \AR{ن} 50. \AR{ط} 9 with \AR{ك} 20.

\AR{ي‍} (\AR{ٮ‍}) 10 with \AR{ل‍} 30 or \AR{ن‍} 50. \AR{ك‍} 20 with \AR{ل‍} 30.

\AR{ن‍} 50 with \AR{ڢ‍} 80 or \AR{ف‍} 100. \AR{‍ع‍} 70 with \AR{‍ڡ‍} (\AR{‍ڢ‍}) 80.

\AR{ص} 60 with \AR{ض} 90.

Errors arise more rarely from the fact that some letters have one numerical value in the Maghribī script of the codex and another in the eastern Arabic, or \emph{naskhī}, script, which al-Battānī undoubtedly used. The writer of the Maghribī archetype, from which the Escorial codex and the codices used by Plato of Tivoli and by the Spanish translator derive, sometimes (rarely, however) corrupted the numbers by neglecting the appropriate changes. For al-Battānī's \AR{س} 60, \AR{ص} 90, \AR{ف} 80, \AR{ض} 800, \AR{ظ} 900 mean 300, 60, 100, 90 and 800 in the Escorial codex. I mentioned an example of the confusion in vol. III, p. 230, n. 8.

\Nal{VI}Still more rarely errors seem to have been taken over from an eastern Arabic copy, such as the confusions of \AR{ب} 2 with \AR{ج} 3, or of \AR{ج} 3 with \AR{د} 4; for in mathematical books the eastern Arabs write the number 3 without the point and the tail\PrNote{1}{VI}{So in Ḥabash, Ibn Yūnus, Kūshyār ibn Labbān, Abū l-Fidāʾ, etc. Cf. Muḥammad Sibṭ al-Māridīnī in Woepcke, \emph{Sur l'introduction de l'arithmétique indienne en Occident}, Rome 1859, p. 69, on the letters of the alphabet that serve to denote the numbers of sexagesimal fractions: «il ne peut y avoir de l'incertitude que relativement à deux de ces lettres, qui sont le \emph{noûn} (qu'on pourrait confondre) avec le \emph{yâ}; et le \emph{djîm} (qu'on pourrait confondre) avec le \emph{hâ}. On est convenu, à cause de cela, de donner toujours le point au \emph{noûn}, à l'exclusion des autres (lettres), et à couper le \emph{djîm} de la manière suivante: \AR{ح‍}» (there can be uncertainty only about two of these letters, the \emph{nūn}, which could be confused with the \emph{yāʾ}, and the \emph{jīm}, which could be confused with the \emph{ḥāʾ}; it was therefore agreed always to give the point to the \emph{nūn}, to the exclusion of the other letters, and to cut the \emph{jīm} in the following way: ...).}, that is \AR{ح‍} (but 8 always \AR{ح}). Our scholars, who did not notice this, have very often erred in editing or translating books of the eastern Arabs, and have put 8 for 3.

Seven times we find written for \AbjadZero{}, that is 0, the Arabic negative \AR{لا} \emph{lā}, which by the value of its letters means 31: on p. 53 (in the minutes of the latitude of the city of al-Sīrajān), 57 (in the seconds of the declination for 1°), 84 (in the seconds of the motion in latitude, last line), 93 (in the seconds of the third term for 20° and 32°), 160 (in the degrees of the latitude of the eighth star of Virgo), and 185 (in the degrees with which no. 63 rises). The same thing sometimes occurred in the copy that the Spanish translator used, as I noted in vol. II, p. 215, n. 66, p. 217, n. 261, and p. 271. Cf. vol. II, p. 266, ll. 5–9, where I gave an example of such an error from the \emph{Alfonsine Tables}.

As regards the healing of the corruptions, the tables are of three kinds. The \emph{first} is that of the tables whose numbers are derived from one another by adding or subtracting a given quantity; then an error affecting a number in the codex, if it is not carried on to the following numbers, is plainly to be attributed to the copyists and is very easily corrected. The \emph{second} kind occurs when there is some relation between the numbers of the table, yet not so certain that discrepancies of one or two seconds (if seconds are given), or of one or two minutes (if only these occur with the degrees), can be restored with full safety to the author's intention; or also when the numbers have no evident relation to one another and must be derived one by one by trigonometric computation, in which discrepancies of one or two units in the seconds or the minutes may come from the author's own computations. The \emph{third} kind occurs when the numbers have no relation to one another and cannot be derived by computation (as in the geographical tables and the catalogue of the fixed stars), so that the tables can be corrected only approximately, by collating the sources from which they derive.

The errors of the \emph{first} kind I have corrected tacitly. Those of the \emph{second} I have healed with complete certainty whenever a comparison with Ptolemy or Theon helped; where these aids failed, as in the declinations of the sun and the ascensions of the signs, I had to compute the numbers with logarithms, on whose authority I could correct discrepancies greater than one or two or even three seconds. The false numbers of the tables of the \emph{third} kind I have taken care to restore to the author's intention as far as I could, whenever the restorations were obtained by small and very easy changes of letters; but I have always set out the numbers of the codex in the notes. — I have said more about the corrections made in the commentary on the single tables.

In this most tedious labor of checking so many thousands of numbers, Giovanni Schiaparelli, with the great kindness that is his, was my companion; he examined once more, most carefully, the tables first corrected by me. Schiaparelli alone corrected the tables that give the declinations of the sun (pp. 57–58), the lengths of the days (p. 59), the positions of the fixed stars in the year 1211 of Dhū l-Qarnayn (pp. 178–186), and the altitudes and the directions of the hours (p. 188).

\Nal{VII}\textbf{§ 2.} — As I noted in the preface of vol. I, Plato's version does not contain the tables. The \emph{Spanish version} became known to me after the tables had already been printed; but it could be of some use, and has been, only for the third kind of tables, as I have set out in the commentaries. For it comes from the same corrupt western Arabic archetype as the Escorial codex and Plato's codex; in the tables it shows \emph{more frequent} errors than the Escorial codex, arising for the most part from the confusion of similar Arabic letters. On the authority of the Spanish version I was able to fill a gap in the catalogue of the fixed stars (vol. II, pp. 274–277).

After what I had had copied from the Spanish version in 1903, I received at the beginning of 1904, from the most distinguished Graffin and Nau, photographic sheets of some passages of the text and of the tables I had wished for; I give them the greatest thanks publicly. With the help of these sheets I can now also correct in part what I had set out in vol. I, p. LX; for from a few passages of chapter VI it is gathered with complete certainty that \emph{the Spanish translators had in their hands the Arabic text, not Plato's version}. The passage of vol. I, p. 18, ll. 11–12, «those six inhabited islands are found, which are called the islands of the Blessed (\emph{al-suʿadāʾ})», is in Plato (p. 12r of the Nuremberg ed.): «6 insulae ... ex inhabitatis insulis, quae vocantur insulae \emph{fortunatorum}» (6 islands ... of the inhabited islands, which are called the islands of the fortunate); in the Spanish version (fol. 8r, col. II): «las .VI. yslas ... son yslas pobladas et dizenle las yslas de \emph{Soade}» (the six islands ... are inhabited islands, and they call them the islands of Soade). — Vol. I, p. 18, l. 12, the city of Gadira is called \emph{Gadir} by Plato, \emph{Adira} by the Spanish translator, who read \AR{عديرة} for \AR{غديرة}\PrNote{1}{VII}{And he added a gloss: «et dizenle eneste tiempo en que fue trasladado este libro. Calyz» (and at the time when this book was translated they call it Calyz).}. — Vol. I, p. 18, the island of \emph{Cyrnus} is in Arabic \AR{قرنس} \emph{Qurnos}; in Plato, who read \AR{القريس}, it is \emph{Alcaris} (so the Vatican codex; the editions wrongly \emph{Alcayir}); in the Spanish version \emph{Farandiz}, that is, \AR{فرندس}. — The city of \emph{Lādhiqa} became, rightly, \emph{Alledhica} in Plato, but \emph{Ladaquia} in the Spanish translator, who read \AR{لادقية}. — Vol. I, p. 19, Europe is in Arabic \emph{Ūrūfī} or \emph{Ewrūfī} \AR{اوروفي} (cod. Escur. \AR{اورنقى}), rightly \emph{Europa} in Plato, but \emph{Oriqui} in the Spanish version, after the false reading \AR{اوريقى}. — The city of \emph{al-ʿArīsh} occurs twice in vol. I, p. 19. Plato had the true reading before his eyes and rendered it \emph{Vitis}, vine (p. 12v of the Nuremberg ed.), after the common meaning of the word among the western Arabs\PrNote{2}{VII}{Cf. \emph{Vocabulista in Arabico pubblicato da} C. Schiaparelli, Florence 1871, pp. 142 and 633; Dozy, \emph{Supplément}, s.v.}; but the Spanish translator wrongly read \AR{الغرس} \emph{al-Furs}, «the Persians», for \AR{العريش}, and translated it «tierra de \emph{Perssia}» (land of Persia).

We have seen in vol. II, p. 271, and elsewhere that the Spanish version too derives from a copy written in western Arabic letters; it lacks the list of the kings and the caliphs and the table of the altitudes of the hours (vol. II, p. 188). It gives the geographical tables much abridged, and the concordance of the years of the Hijra with the Roman years incomplete; it lacks the small interpolations that I mentioned in vol. II, pp. 198 and 222, and the tables that the Escorial codex itself indicates as taken from elsewhere, except one (cf. vol. II, p. 317). The spurious appendix D (see vol. I, p. 147), «capitulo de saber quando es la planeta endereçada. et quando es estacionaria. et quando es retrograda» (chapter on knowing when the planet is direct, and when it is stationary, and when it is retrograde), also occurs, on f. 63v–64r, between the tables of the lunar parallaxes in the climes and the tables of the mean motions of the planets. The genuine appendix G (see vol. I, p. 150), up to the words «the arc will be the argument of the difference of the day that belongs to the collected decades»\PrNote{3}{VII}{«Et aquel arco sera la parte daquella dezenaria en que tu obraste la que es ayuntada de la diuerssidat del dia. Et adelantre fallaras esto a todos los signos pora [sic] cada diez grados» (and that arc will be the part of that decade on which you worked, which is joined to the difference of the day. And further on you will find this for all the signs, for every ten degrees).}, is on f. 43v, near the small table of the right ascensions for the decades of degrees of the zodiac; \Nal{VIII}and the necessary appendix H (vol. I, p. 150\footnote{The print has «p. 250»; appendix H is on p. 150 of vol. I.}) is found on f. 57r, near the small table of the unequal motions of the sun and the moon in the syzygies (vol. II, p. 88), whose use it explains. — The order of the tables agrees with the Escorial codex; but the sines are given on f. 28r–v, before all the other tables, and the precession, or motion of the fixed stars, is placed after the appearances and disappearances of the planets. More correctly than in the Escorial codex, the ecliptic limits are indicated on the pages of the months for computing the syzygies (cf. vol. II, p. 207).

In vol. I, pp. LVII–LVIII, I had discussed the codex of the Spanish version that once belonged to Juan Cortés, which seemed to be lost in our time. But its description in Nicolás Antonio agrees so well with the codex of the \emph{Bibliothèque de l'Arsenal in Paris}\PrNote{1}{VIII}{The small orthographic discrepancies in the first words of the codex, which I noted in vol. I, p. LVII, are to be imputed to the describers, N. Antonio and de Ochoa, who sometimes adapted the spelling of the codex to more recent usage. The book on «el quadrante sennero», comprising 13 chapters, and the book on «el quadrante fixo» are two parts of the same book composed by Rabiçag of Toledo, as is clear from the preface of the work (cod. Paris., f. 136r, col. II).} that the Paris copy seems to have to be regarded as the very copy once owned by J. Cortés. Both contain the same writings, arranged in the same order; both are of parchment, in folio, written most sumptuously and in inks of various colors, as though they were meant for the Royal Library. My opinion is confirmed by the librarian of the Arsenal, Henry Martin\PrNote{2}{VIII}{Who most kindly wrote to me thus: «Le ms. de l'Arsenal n.$^{\text{o}}$ 8322 de mon Catalogue contenant les \emph{Canones d'Albateni}, etc., peut parfaitement être le même qui figurait au XVII$^{\text{e}}$ siècle dans la bibliothèque de Don Juan Cortés. Tout ce que j'ai pu connaître de son origine est que vers la fin du XVII$^{\text{e}}$ siècle il se trouvait à Lyon dans la bibliothèque des Augustins déchaussés de la Croix-Rousse. Plus tard il appartint au b$^{\text{on}}$ d'Heiss, puis au marquis de Paulmy. — Vous pourriez voir là-dessus mon Catalogue des mss. de l'Arsenal, t. VIII, p. 245-274, et plus spécialement p. 266; mais j'ignore de quelle collection l'avaient tiré les Augustins déchaussés de Lyon. — La Bibliothèque de l'Arsenal est l'ancienne bibliothèque du marquis de Paulmy» (the Arsenal manuscript no. 8322 of my Catalogue, which contains the Canones d'Albateni, etc., may very well be the same that was in the library of Don Juan Cortés in the seventeenth century. All I have been able to learn of its origin is that towards the end of the seventeenth century it was at Lyon, in the library of the Discalced Augustinians of the Croix-Rousse. Later it belonged to the baron d'Heiss, then to the marquis de Paulmy. — On this you could see my Catalogue of the manuscripts of the Arsenal, vol. VIII, pp. 245–274, and more particularly p. 266; but I do not know from what collection the Discalced Augustinians of Lyon had taken it. — The Bibliothèque de l'Arsenal is the former library of the marquis de Paulmy).}.

\textbf{§ 3.} — In the \emph{Arabic} tables a few things are found that have been interpolated or corrected by an unskilled hand: p. 6, the caliphs after al-Muʿtaḍid (cf. 198); p. 7, the small table on the right-hand side (cf. 198 and 200); p. 8, the Latin names of the months (cf. 201 ff.); pp. 31 and 87, the first and the last small tables (cf. 206); p. 188, the directions of the hours (cf. 296); lastly the additions in the titles of the tables, on which see p. 222. The almost incurable corruptions in the list of some stars for the year 1211 of the Seleucids, pp. 178–186, are set out on pp. 293–294. — As I noted on pp. 218–220 and 308–309, the tables that are properly spurious are mostly indicated by the codex itself.

That al-Battānī had a mediocre version of the \emph{Almagest} before his eyes I noted already in vol. I, p. XLI; and it is clear also from some descriptions of stars, as vol. II, p. 270, 274 no. 8, and 184 no. 61, where \Gr{ἀσπιδίσκη}, «little shield», is badly rendered \emph{tadwīr}, «roundness»\PrNote{3}{VIII}{The version of al-Ḥajjāj, like al-Ṣūfī, rightly has \emph{turays}.}. I conjectured, II, 234, that it was made from the \emph{Syriac}; it seems not to differ from the one that al-Ṣūfī, in the St Petersburg codex, calls «the old translation» (\emph{al-naql al-qadīm}); for its error in the side of the latitude (al-Ṣūfī, p. 102, n. 2) also occurs in al-Battānī, II, 151, n. 7\PrNote{4}{VIII}{The other error concerns a star that al-Battānī left out.}. — The tables that the author copied from the \emph{Almagest} or from \emph{Theon of Alexandria} he almost always indicates in the text or in the titles of the tables themselves. He tacitly followed Theon's example in counting the right ascensions from the beginning of Capricorn; cf. vol. II, the addenda to I, p. LXXII. I have indicated the \emph{Syro-Christian} sources on pp. 192–195 and 210–211.

\Nal{IX}The order of the tables is not always the best, even granting that, because of the different nature of the problems that they served, some tables had to be placed one way by the ancients and another by us. It is useful to give a list of them arranged according to the methods of our time:

\emph{Chronological and geographical:}

The tables of the kings and the caliphs, pp. 1–6.

The signs of the Arabic and the Roman years, pp. 7–8.

The concordance of the Arabic years with the Roman, pp. 9–18.

The longitudes and latitudes of the regions and the cities, pp. 33–54.

\emph{Trigonometry and spherical astronomy:}

The tables of sines, pp. 55–56.

The tables of the straight shadows, p. 60.

The declinations of the sun for each degree of the ecliptic, pp. 57–58.

The half-increments of the longest days, p. 59.

The right ascensions and the equation of time, pp. 61–64.

The right ascensions and their sines for the decades of degrees, p. 58.

The ascensions of the signs in the seven climes, pp. 65–66.

The ascensions and the seasonal hours in the cities of Mecca, Baghdad and Ḥarrān, p. 67.

The ascensions and the seasonal hours in the city of al-Raqqa, pp. 68–71.

The azimuths of the risings and settings of the signs in the climes, p. 92.

The revolutions of the sphere in tropical years, p. 188.

The altitudes and the directions of the hours, p. 188.

\emph{The sun, the moon, the eclipses, the parallaxes:}

The mean motions of {⊙}, {☾}, of the anomaly of {☾} and of the node in Arabic years and months, pp. 19–23.

The mean motions in Roman years and months, pp. 72–77.

The mean motions of {☾}, of the anomaly of {☾} and of the node in tropical years, p. 187.

The mean syzygies in Egyptian years and months, pp. 29–32.

The mean syzygies in Roman years and months, pp. 84–87.

The varying motions of the sun and the moon, p. 88.

The equations of the sun and the moon, pp. 78–83.

The tables for the eclipses of the sun and the moon, pp. 89–91.

The tables of the parallaxes in altitude of the sun and the moon, pp. 93–94.

The tables of the parallaxes in longitude and in latitude of {☾}, pp. 95–101.

\emph{The planets:}

The mean motions in Arabic years and months, pp. 24–28.

The mean motions in Roman years and months, pp. 102–106.

The mean motions in tropical years, p. 187.

The equations of the planets, pp. 108–137.

The stations and the retrogradations, pp. 138–139.

The latitudes, pp. 140–141.

The appearances and disappearances, pp. 142–143.

\Nal{X}\emph{The fixed stars:}

The motion of the fixed stars, or precession, p. 107.

The positions and the magnitudes, for 1191 of the Seleucids, pp. 144–177 (supplement, 274–277).

The declinations, the meridian altitudes, and the degrees with which the chief stars culminate, rise and set, for the year 1211 of the Seleucids, pp. 178–186.

How the tables were constructed I have set out very fully in the notes. I should often have been briefer had I found among our scholars the intricate doctrines of the Almagest clearly told and the constructions of Ptolemy's tables rightly explained; but in this matter even Delambre is sometimes of no help.

This volume was in the press for a very long time; the greatest part of the tables had already been printed in 1902. Hence it came about that the addenda turned out fuller than they should be; in them, moreover, I had to set out some things that would have had a less suitable place in the notes themselves.

May I now gratefully mention the eminent men H. Bosmans, A. von Braunmühl, C. Brockelmann, G. Gabrieli, E. B. Knobel, H. Suter and P. Tannery, who gave a most kind public judgment on the first and the third volume; and give the greatest thanks to the Royal Academy of Sciences of Turin, which, on the report of my dearest teacher I. Pizzi, decided to honor my work with a prize.

Palermo, March 1907.

\LCenter{CAROLUS ALPHONSUS NALLINO}

\LCenter{Professor of the Arabic language and literature in the Royal University of Palermo.}

\setcounter{footnote}{0}\NHead{Q04}{\Nal{XI}List of the oriental books cited by abbreviations in this second volume only}{List of the oriental books cited by abbreviations in this second volume only}

Albohazen = Albohazen Haly filii Abenragel, \emph{scriptoris Arabici, de iudiciis astrorum libri octo, doctorum aliquot virorum opera in latinum sermonem conversi, postremo autem summa cura et diligenti studio a barbarie vindicati et puritati linguae donati, per Antonium Stupam Rhaetum Praegalliensem. Accessit huic operi hac demum editione, Compendium duodecim domorum caelestium, ex clarissimis et vetustissimis authoribus, scilicet, Messahalla, Aomare, Alkindo, Zaele, Albenait, Dorotheo, Iergi, Aristotele et Ptolemaeo collectum ... authore Petro Liechtenstein}\PrNote{1}{XI}{This second part had been published by Liechtenstein in 1509; but under the title \emph{Liber novem iudicum} it was known already in the thirteenth century.}. Basel 1571, in quarto, 32+586 pp. — The first 410 pages contain the book of Albohazen, and they agree exactly (though with less clean letters and smaller page numbers) with the pages of the earlier edition: Albohazen Haly filii Abenragel \emph{libri de iudiciis astrorum, summa cura et diligenti studio de extrema barbarie vindicati, ac latinitati donati, per Antonium Stupam Rhaetum Praegalliensem. Additus est huic authori Index capitum singularium octo partium, seu librorum}, Basel 1551, in quarto, 18+410 pp.

For Stupa had polished the barbarous style of the Latin version made from the Spanish about the year 1256 by Aegidius de Tebaldis and Petrus de Regio, which first came out in print with this title: \emph{Praeclarissimus liber completus in iudiciis astrorum: quem edidit} Albohazen Haly, filius Abenragel. \emph{Finit feliciter liber ... bene revisus et fideli studio emendatus per dominum Bartholomeum de Alten de Nursia. Impressus est arte et impensis Erhardi Ratdolt de Augusta} 1485, Venice, in quarto. A second edition had followed it: \emph{Praeclarissimus in iudiciis astrorum} Albohazen Haly filius Abenragel \emph{noviter impressus et fideliter emendatus}, Venice 1503, in quarto, 98 leaves. A third edition: Albohazen Haly filius Abenragel \emph{in iudiciis astrorum, noviter impressus et emendatus}, Venice 1523, in quarto, 84 leaves.

The author, Abū l-Ḥasan ʿAlī ibn Abī l-Rijāl, composed the work not before 428 H (beginning 24 Oct. 1036) nor after 454 (beginning 14 Jan. 1062); see Suter, pp. 100, 214, and his \emph{Nachträge}, 172–73; also Baldi, extr. pp. 63, 68, 91–93.

I have taken the geographical data from chapter 37 of book VIII (pp. 406–08 of the Basel editions), in which the longitudes and latitudes of the chief cities, arranged by the seven climes, are given «secundum quod tradidit Harix, incipiens in suis tabulis ab occidente» (according to what Harix handed down, beginning in his tables from the west), that is, from the meridian of the western coast of Africa. The \emph{Arabic} text (cod. Paris. no. 2590, fol. 349v: \AR{على ما ذكر حٮس فى رٮحه}\footnote{The Arabic, written without its points, reads «as Ḥabash mentions in his \emph{zīj}».}) shows that this Harix, about whom some had proposed false conjectures, is corrupted from Habix, that is, Ḥabash. This chapter is so carelessly written in the \emph{Arabic} codex of Paris that I thought no use could be got from it; \Nal{XII}I have therefore relied only on the \emph{Latin} version, whose Basel editions show in this chapter no reading that differs from the Venice copy of 1523. — Albohazen gives only the \emph{degrees} of the longitudes and the latitudes, leaving out the \emph{minutes}.

Al-Bekrī = \emph{Abu 'Obeid 'Abdallah} el-Bekrí, \emph{das geographische Wörterbuch nach den Hss. zu Leiden, Cambridge, London und Mailand hrsg. von F. Wüstenfeld}, Göttingen 1876. — Born at Córdoba in the year 432 (beginning 10 Sept. 1040), he died in the same city in 487 (beginning 20 Jan. 1094).

Al-Dimashqī = \emph{Manuel de la cosmographie du moyen âge traduit de l'arabe de} Shems ed-dîn \emph{Abou-'Abdallah} Moh'ammed \emph{de Damas, par A. F. Mehren}, Copenhagen 1874. — The Arabic text, edited by the same Mehren, is cited in vol. II, p. 201, n. 1. — He died in the year 727 (beginning 26 Nov. 1326).

Ibn al-Faqīh = \emph{Compendium libri Kitâb al-Boldân auctore} Ibn al-Fakîh al-Hamadhânî, \emph{edidit M. J. de Goeje}, Leiden 1885 (= Bibliotheca Geographorum Arabicorum, vol. V). — Written in the years 289–90 (AD 901–03).

Ibn Ḥawqal = \emph{Viae et regna, descriptio ditionis moslemicae auctore} Abu 'l-Kásim ibn Haukal, \emph{edidit M. J. de Goeje}, Leiden 1873 (= Biblioth. Geogr. Arab., vol. II). — The book was finished in the year 367 (beginning 18 Aug. 977).

Al-Iṣṭakhrī = \emph{Viae regnorum, descriptio ditionis moslemicae auctore} Abu Ishák al-Fárisí al-Istakhrí, \emph{edidit M. J. de Goeje}, Leiden 1870 (= Bibl. Geogr. Arab., vol. I). — The book was composed a little before 340 (beginning 8 June 951).

Al-Khwārizmī, \emph{Kitāb ṣūrat al-arḍ}, «book of the figure of the earth», the Strasbourg codex marked «L. arab. Cod. Spitta 18». — Written by order of the caliph al-Maʾmūn (AD 813–833); on the author's age see vol. I, p. 312, n. 4. Cf. Suter, pp. 10–11 (no. 19), and \emph{Nachträge}, pp. 158–160.

Naṣīr al-Dīn, \emph{Recension of the Almagest} (\emph{taḥrīr al-Majisṭī}), the codex kept at Florence in the Laurentian Library, marked «Orient. 156» (no. 284 in Assemani's \emph{Catalogue}); it has 136 leaves, which one more should have followed, so that the codex now ends abruptly in the table of the appearances and disappearances of the planets. The ink, especially in the red headings, is sometimes almost effaced; in the margins there are very full glosses written in the \emph{taʿlīq} script, at whose end (f. 136v, margin) we read: \AR{وفرغ من كتابة الحواشي زين العابدين بن محمد الحسيني المشتهر بالا ... في حادي عشرين المحرم سنة ٩١٢} (or \AR{٩١٣})\footnote{The Arabic reads: «Zayn al-ʿĀbidīn ibn Muḥammad al-Ḥusaynī, known as al-..., finished writing the glosses on the twenty-first of al-Muḥarram of the year 912» (or 913).}. — D. S. Margoliouth most kindly supplied me with photographic sheets of the passages I needed from the codex of the Bodleian Library «Pococke 369», which in Uri's \emph{Catalogue} (vol. I, p. 192 b, no. 888, 2°) is wrongly taken for an anonymous \emph{version} of the Almagest, as also in Knobel, in the passages cited in vol. II, p. 272, n. 1, and 284, n. 2\PrNote{1}{XII}{Knobel did not recognize Uri's error, because he looked only at the catalogue of the fixed stars, which gives the Ptolemaic longitudes of the stars, not increased for the motion of precession.}. No copy of the Arabic Almagest is found in the Bodleian Library\PrNote{2}{XII}{For it is clear from Uri's catalogue itself (vol. I, p. 198 b and p. 203) that nos. 913 IV, 920 I and 940 contain only small excerpts. Steinschneider, \emph{Die arab. Uebers. aus dem Griechischen}, ZDMG, L, 1896, p. 205, must be corrected accordingly.}.

According to Assemani's \emph{Catalogue}, no. 292, another copy of Naṣīr al-Dīn's recension is kept in the Laurentian Library. This is false; for that codex, now «Orient. no. 94», which lacks its beginning and consists of 184 leaves written in the Maghribī script, is a very full \emph{commentary} on the \emph{Centiloquium} (\Gr{Καρπός}). But the commentator did not keep the original order: he arranged the sentences of the Centiloquium, distributed over eight treatises (\emph{maqāla}), so that those belonging to the same part of astrology stand together. \Nal{XIII}Each sentence always has its ordinal number written above it, preceded by the letter \AR{آ} (standing, it seems, for \AR{في الاصل}, «in the original»). The commentator's words are always introduced by the phrase \AR{قال المفسّر}, «the commentator says». Only the last six treatises survive complete in the codex; the third begins thus, f. 24r: \AR{المقالة الثالثة في جمل من القول على المسائل وهي يه كلمة} \AR{قال بطلميوس}\PrNote{1}{XIII}{Above it is written \AR{آضّد}; it is in fact the 94th sentence of the Centiloquium.} \AR{موضع اقوى الادلة في المسئلة يدل على ما في ضمير السائل} \AR{قال المفسر من هنا اخذ بطلميوس في ذكر المسائل وهي من الامور التي كثر الاختلاف فيما بين القدماء ...}\footnote{The Arabic reads: «The third treatise, on summaries of what is said about questions; it has fifteen sentences. Ptolemy says: the place of the strongest of the significators in a question indicates what is in the mind of the questioner. The commentator says: from here Ptolemy took up the mention of questions, which are among the matters on which the ancients disagreed much ...».}. — Treatise IV (f. 46r) is \AR{في تحويل سني العالم وكيفية تغيير الاهوية بالانواء والامطار وهي و كلمات}; treatise V (f. 56v) \AR{في تاثير الكسوف ودلائل الكواكب ذوات الذوائب والنيازك وهي د كلمات}; treatise VIII (f. 173r) \AR{في البحارين والمرضى والادوية المسهلة وهي ثماني كلمات}\footnote{Treatise IV is «on the revolutions of the years of the world and how the airs change with the rising and setting of the stars and with the rains; it has six sentences»; V «on the influence of eclipses and the indications of the comets and the shooting stars; it has four sentences»; VIII «on crises, the sick and purgative medicines; it has eight sentences».}. Who the author of this commentary is I do not know; besides Ptolemy himself he seems to mention no other writer. The text of the Centiloquium agrees very well with the one that Ibn al-Dāya had before his eyes in writing his commentary.

\emph{Propädeutik} = \emph{Die Propädeutik der Araber im 10. Jahrhundert, aus dem Arabischen übersetzt von} Fr. Dieterici, Berlin 1865. — It is one of the epistles of the philosophical sect of the Ikhwān al-Ṣafāʾ, on whom see vol. I, p. 286.

Pseudo-Abū Maʿshar = \emph{Kitāb al-muḥaqqiq al-mudaqqiq al-yūnānī al-faylasūf al-shahīr bi-Abī Maʿshar al-falakī al-kabīr}, Cairo (al-Ḥamīdiyya press), without date (about 1320 H), 121 + 2 pp., in duodecimo.

A pseudepigraphic book, whose last redaction is not earlier than the sixteenth century AD, since in some passages (pp. 63, 81, 92, etc.) women are mentioned who like to drink the drink of Arabian coffee (\AR{شرب القهوة}) in gardens. The redactor seems to be an Egyptian, for he uses only the Coptic months, and (pp. 2–4) sets out prognostications about the flooding of the Nile. — After a few preliminaries on the prophecies to be taken from the first day of the year, on the natures of the planets, the days and the hours, and on the computation of the victor and the vanquished, it lists the prognostications to be taken from the ascendant of a nativity according to the decan (\emph{wajh}) that it occupies in a given sign of the zodiac: first for men (pp. 10–61), then for women (pp. 62–118). There follow twelve amulets (\emph{ḥijāb}, pl. \emph{ḥujub}) of Solomon, handed down by the same Abū Maʿshar. Pictures of the signs of the zodiac are not lacking.

Although it has the same opening\PrNote{2}{XIII}{\AR{الحمد لله الذي خلـق الانسان من سلالة من طين ثم جعله نطفة في قـرار مكين ثم خلق النطفة علقـــة فخلق العلقة مضغة فخلق المضغة عظاما الخ}}\footnote{The opening, after the Qurʾān 23:12–14, reads: «Praise be to God, who created man from an extract of clay, then made him a drop in a firm resting place, then created the drop a clot, and created the clot a lump, and created the lump bones, etc.».}, it differs from the book \emph{Bughyat al-ṭālib fī maʿrifat al-ḍamīr li-l-maṭlūb wa-l-ṭālib}, which is attributed to the same Abū Maʿshar and likewise teaches the prognostications for men and women according to the sign (not the decan) occupied by the ascendant of the nativity. This little book, the \emph{Bughyat al-ṭālib}, furnished with pictures of the signs like those of the other book, has been printed several times by lithography (Cairo 1280 H, 1287, 1316). Similar little books, falsely attributed to the same Abū Maʿshar, are in Ahlwardt, V, 278–79, nos. 5881 and 5882.

Quṭb al-Dīn al-Shīrāzī, \emph{Nihāyat al-idrāk}, codex of the Bibliothèque Nationale in Paris, no. 2517.

\emph{Tāj al-azyāj wa-ghunyat al-muḥtāj}, Escorial codex no. 932 (in Casiri, vol. I, pp. 368–69, no. 927), in which the author is called Abū ʿAbd Allāh Muḥammad ibn Abī l-Shukr al-Maghrabī. It is written in the Maghribī script, 22 cm high and 14 cm wide, and has 119 leaves of eighteen lines each. F. 2v–59r give the text, divided into 100 chapters (\emph{bāb}); f. 60v–119v the tables. F. \Nal{XIV}66v–70v are the tables of the longitudes and latitudes of 146 cities, in increasing order of their distances from the meridian of the Fortunate Isles (\emph{al-jazāʾir al-khālidāt}); for each city the longitude, the latitude, the region (\emph{al-amākin}) and the clime are given.

The title of the book\PrNote{1}{XIV}{It is missing in Brockelmann.} and the author are not known from elsewhere. Suter, p. 156, therefore wonders whether part of the name has dropped out through the copyist's carelessness, and whether the true author was Yaḥyā ibn Muḥ. ibn Abī l-Shukr al-Maghrabī Muḥyī al-Dīn, the eminent astronomer and astrologer attached to the observatory of the city of Marāgha\PrNote{2}{XIV}{Hūlāgū Khān founded the observatory in the year 657 of the Hijra (beginning 28 Dec. 1258).} in the time of Naṣīr al-Dīn and after his death. The thing is indeed easy; but the book itself and the elements of its tables would have to be weighed most carefully. I shall make some observations, relying on the geographical part of the book, which alone I had the opportunity to examine. The longitudes and latitudes of those 146 cities very often disagree with those that Naṣīr al-Dīn took into the \emph{Īlkhānī Tables}, which list 253 places\PrNote{3}{XIV}{In Persian and Latin in the book \emph{Binae Tabulae Geographicae una} Nassir Eddini \emph{Persae, altera} Ulug Beigi \emph{Tatari, opera et studio Ioh. Gravii}, Oxford 1652. This same edition was reprinted in \emph{Geographiae veteris scriptores Graeci minores, cum interpretatione Latina, dissertationibus ac annotationibus} [edited by Joh. Hudson], Oxford 1698–1712, vol. III, pp. 77–152 of the last numbering. From these derives the Greek edition \Gr{Δύο πίνακες γεωγραφικοί, ὁ μὲν Νασσὶρ Ἐδδίνου Πέρσου, ὁ δὲ Οὐλοὺγ Μπεῖ Τατάρου, ἐπιμελείᾳ Δημητρίου Ἀλεξανδρίδου}, 79 pp. (at the end of Abulfeda's \Gr{Περιγραφὴ Χωρασμίας, Μαουαραλνάχρης ἤτοι τῶν πέραν τοῦ Ποταμοῦ Ὤξου τόπων, Ἀραβίας, Αἰγύπτου, Περσίδος, ἔτι δὲ τῆς περσικῆς καὶ ἐρυϑρᾶς θαλάσσης, ἐκδοϑεῖσα ἀραβιστὶ καὶ μεταφρασϑεῖσα ὑπὸ Δ. Ἀλεξανδρίδου}, Vienna 1807). Lastly both in French in Lelewel, \emph{Géogr. du moyen âge}, Atlas, pp. 10–11 (and the general observations, vol. I, Cartes de géographes, pp. 116–19). — Oloug Beg copied Naṣīr al-Dīn's geographical table, leaving out 7 cities but adding Qālīqalā; it is also in Persian and French in Oloug Beg, in the notes to the translation, pp. 257–71, after the Paris codices.}; they agree far better, especially as regards Persia, with the numbers excerpted by Abū l-Fidāʾ from the great work of al-Bīrūnī. Of the cities mentioned in the \emph{Tāj}, 61, almost half, are missing in Naṣīr al-Dīn, who on the other hand has 168 places left out in the \emph{Tāj}. Of the places of western Africa and Spain Naṣīr al-Dīn gives nine, namely Sūs, Upper Tāhart, Lower Tāhart, Sijilmāsa, Fās, al-Qayrawān, al-Mahdiyya, Tripoli and Córdoba; of these the \emph{Tāj} leaves out the first four, while from those regions it mentions Silves, Santarém, Tangier, Fās, Ghāna, Sabta (Ceuta), Seville, Málaga, Córdoba, Almería, Granada, Toledo, Murcia, Zaragoza, Valencia, Bijāya (Bougie), Tunis, al-Qayrawān, al-Mahdiyya, Kūkawa (\AR{كوكو}), Qābes and Tripoli. From the Persian province of Ādharbayjān Naṣīr al-Dīn adduces ten cities, namely Salamās, Marand, Siyāh-kūh, Awjān, Khuwayy, Nakhčewān, Tebrīz, Urmiya, Marāgha and Ardebīl; the \emph{Tāj} none at all, not even Marāgha! — Moreover the numbers in the \emph{Tāj} disagree entirely with the numbers established by Aboul Hhassan\PrNote{4}{XIV}{Who reports, p. 202 ff., the latitudes of 135 cities and, p. 315 ff., the longitudes of 131; 41 latitudes come from his own observation of the heavens. — They are also collected in Lelewel, Atlas, pp. 6–7 (general observations, vol. I, Cartes de géogr., pp. 134–41).} and by Ibn Saʿīd al-Maghrabī\PrNote{5}{XIV}{Abū l-Ḥasan Nūr al-Dīn ʿAlī ibn Mūsā ibn Muḥammad ibn Saʿīd, a Spaniard, who died in the year 685 (beginning 26 Febr. 1286) or, according to others, 673 (beginning 6 July 1274), after traveling through many lands of the East. On him Suter, p. 219 (n. 77); Brockelmann, I, 336–37; Reinaud, \emph{Introd. générale à la Géogr. d'Aboulféda}, pp. CXLI–CXLIII and CCCXVI–CCCXIX. Abū l-Fidāʾ gives the longitudes and latitudes of 223 cities on his authority; Lelewel has also collected them (Atlas, pp. 11–12, and the general observations, vol. I, Cartes de géogr., pp. 123–28).}; the author used a source older than these two writers. — It is therefore more prudent not to correct the name written in the codex, and to attribute the book to the \emph{father} of that well-known Yaḥyā. But if Suter's conjecture were true, Yaḥyā would have composed the book before he moved from Spain to Persia.

\Nal{XV}\emph{The Arabic version of the Tetrabiblos} is the version made by Ḥunayn ibn Isḥāq and revised by Thābit ibn Qurra, the codex of the Laurentian Library «Orient. 352» (no. 314 in Assemani's catalogue), which consists of 235 leaves of eleven lines each, wrongly numbered in the European order, in an oblong duodecimo format; it is written in a \emph{naskhī} script verging on \emph{taʿlīq}, and leaves out the diacritical points in the last leaves. An unknown copyist finished the codex in the night of Thursday 15 Rabīʿ I 893, that is, the night of Wednesday 27 February 1488. — It begins on f. 235r: \AR{كتاب الاربع مقالات في الاحكام لبطليموس القلوذي ترجمة حنين بن اسحق اصلاح ثابت بن قرة الحراني ، جمل ما في المقالة الاولى من هذا الكتاب في القضاء من النجوم على الحوادث}\footnote{«The book of the four treatises on the judgments, by Ptolemy al-Qalūdhī, the translation of Ḥunayn ibn Isḥāq, the revision of Thābit ibn Qurra al-Ḥarrānī; summaries of what is in the first treatise of this book on judging events from the stars».}. After the list of the chapters of the first book it goes on thus, f. 233v: \AR{المقالة الاولى من كتاب بطليموس في القضاء من النجوم على الحوادث ، الباب الاول في صدر الكتاب ، قال بطليموس ان الامور التي بها تكون تقدمة المعرفة الماخوذة من علم النجوم يا سوري اعظمها واجلها قدرا شيئان احدهما وهو المقدم منهما في المرتبة وفي القوة العلم الذي بـــه يدرك اشكال الشمس والقمر والكواكب الخمسة التي تحدث لهـــا بسبب حركتها اذا قيس بعضها الى بعض واذا قيست الى الارض}\footnote{«The first treatise of Ptolemy's book on judging events from the stars. The first chapter, on the opening of the book. Ptolemy says: of the things by which the foreknowledge taken from the science of the stars is gained, O Syrus, the greatest and the most important are two; the first of them in rank and in power is the science by which are grasped the configurations of the sun, the moon and the five planets that arise from their motion, when they are compared with one another and with the earth».}.

It is the most widespread of all; for from a comparison with the Laurentian codex I find with complete certainty that this version was followed by ʿAlī ibn Riḍwān (Haly Heben Rodan) in his commentary, by al-Hamdānī (\emph{Geogr. der arab. Halbinsel}, ed. D. H. Müller, pp. 28–44) in copying almost the whole of the third chapter of book II (\Gr{περὶ τῆς τῶν χωρῶν πρὸς τὰ τρίγωνα καὶ τοὺς ἀστέρας συνοικειώσεως}), and by Plato of Tivoli in making his Latin version. It differs somewhat from the Berlin excerpts from the Tetrabiblos of which I treated in vol. I, pp. XX–XXIII; but what Ahlwardt reports is not enough for a sure judgment.

Ulugh Beg = his catalogue of the fixed stars, after the second edition by Th. Hyde, on which see vol. II, p. 284, n. 1.

\LCenter{\Nal{XVI}\textbf{Addenda et emendanda (additions and corrections) to the first volume}\PrNote{1}{XVI}{Other small additions are given in the indexes.}}

P. XI, l. 17: better \emph{muliere natura aspera} (a woman of harsh nature); cf. the \emph{Glossarium} to al-Ṭabarī, p. CCXXXI.

XVII, n. 1, 3rd line from the foot: for XIV read XIII.

XVII, n. 3: for \emph{Princeton} read \emph{New Haven}.

XXV and XLIX: The question of the author and the year of the version of Ptolemy's \emph{Planisphaerium} from the Arabic, which was uncertain when I was writing, has now at last been settled by A. A. Björnbo, \emph{Hermannus Dalmata als Uebersetzer astronomischer Arbeiten} (Biblioth. Mathem., 3rd series, vol. 4, 1903, pp. 130–33): the author of the preface is the same as the translator of the book, namely Hermann of Dalmatia, or Secundus; the year in which the version was made, 1143.

XXVI: On the testimony of Fr. Boll, \emph{Sphaera}, p. 421, the Latin version of the book of Shādhān also survives in the very fine Munich codex Clm. 826 (fol. 24v–33r) and in Brussels no. 1464. — According to Rieu's catalogue, p. 624 a, no. 1348, a book on astrology by an unknown author, comprising 7 treatises (\emph{maqālāt}) and kept in the British Museum, counts among its sources \AR{ابـــو معشر البلخي من المدخل الكبير ]و[من مذاكرته مع سادار مي بحر}, whose last words are corrupted not from \AR{شادين بـــن نجران}, as Rieu proposed, but from \AR{شاذان بن بحر}; therefore: «Abū Maʿshar al-Balkhī, from [his] \emph{Great Introduction} [and] from his \emph{Colloquy} with Shādhān ibn Baḥr». — The passage of Ibn Khaldūn is p. 293 of the Beirut edition of 1879 (faṣl III, ch. LIV).

XXXI\footnote{The print has «XXX»; the passage is on p. XXXI.}, ll. 8–10: Suter (Bibl. Math., 3rd series, vol. 5, 1904, p. 80) thinks it probable that Apollonius of Tyana is meant by the names Bethen, Bereni, etc. To me the matter is very uncertain, because the writings of Apollonius mentioned by the Arabs, or still extant in Arabic and in Latin, deal with quite different matters.

XXXI, l. 1: for \emph{ad-darījan} read \emph{ad-darījān}.

XXXIII, ll. 13–14: As Suter too has pointed out to me by letter, the hitherto unknown author of the book \emph{tasṭīḥ al-ṣuwar} is al-Bīrūnī, who lists this little work of his in the catalogue of the books he wrote up to the year 427 H (in Sachau's preface to the text of the \emph{Chronol.}, p. XLIII). The little book is dedicated to the king al-Malik al-ʿĀdil Khwārizmshāh, that is, al-Maʾmūn ibn al-Maʾmūn ibn Muḥammad (d. 407 H), whom al-Bīrūnī served for seven years.

XXXVI, n. 1: Following indications supplied to me by Phil. Angelitti, I have found that the little book \emph{de motu octave spere}, printed at Bologna in 1480, agrees entirely with the first part of the last chapter («de motu octavae sphaerae», on the motion of the eighth sphere) of the \emph{Theoricae novae planetarum} of Georg Peurbach\PrNote{2}{XVI}{\emph{Theoricarum nouarum Textus} Georgii Purbachij \emph{cum utili ac praeclarissima expositione Domini Francisci Capuani de Manfredonia}, Paris 1515; the whole chapter pp. 53r–61v. — \emph{Theoricae novae Planetarum} Georgii Purbachii... \emph{cum expositione d. Ioannis Baptistae Capuani de Manfredonia}, pp. 259v–268r (in the work entitled \emph{Sphaerae tractatus}, Venice, in the house of Luceantonio Giunta, 1531). — \emph{Eras. Oswaldi Schreckenfuchsii Commentaria in Novas Theoricas Planetarum} Georgii Purbachij, Basel 1556, pp. 390–411.}, from which it must therefore be judged to have been excerpted. After the last words of the Bologna booklet («cum autem talis motus accessus et recessus fuerit semicirculo minor equatio erit semper addenda sed cum maior fuerit minuenda», but when such a motion of access and recess is less than a semicircle, the equation must always be added, and when it is greater, subtracted), Peurbach goes on thus in the \emph{Theoricae}: \Nal{XVII}«Thebith vero duplicem tantum octavae sphaerae motum inesse dixit ...» (but Thebith said that the eighth sphere has only a double motion ...), and he sets out Thebith's method and his own observations on it. In that very chapter Peurbach says that he is writing in 1460: «Nunc nostro tempore, scilicet anno Domini MCCCCLX, factum est caput Arietis septentrionale fere 66 gradibus a sectione parvi circuli et aequatoris distans ...» (now in our time, namely in the year of the Lord 1460, the northern head of Aries has come to be about 66 degrees distant from the intersection of the small circle and the equator ...). — He had plainly taken his information about Albatenius from Gerard's \emph{Theorica}.

XLVIII, ll. 3–4: Suter has pointed out to me by letter that the number 194 must be deleted, since an oblique triangle is treated in that place; the words «et formulam \Gr{α} ...» (and the formula \Gr{α} ...) must also be deleted.

LX, ll. 18–21: On the origin of the \emph{Spanish} version see now vol. II, p. VII.

LXVI, ll. 26–27, to be corrected thus: \emph{editus, titulo Arabico omisso qui pag. 49 illarum Notices occupabat; qua re paginarum numeri hac editione semper 15 sunt meis minores pro pag. 16–48 Notices} (= \emph{1-33 extr.}), \emph{16 pro reliquis} (published, the Arabic title, which took up p. 49 of those Notices, being left out; therefore in this edition the page numbers are always 15 less than mine for pp. 16–48 of the Notices (= 1–33 of the offprint), 16 less for the rest).

LXXII and 163–164: Having examined Theon's tables (I, 148–155), I found that in them too the right ascensions of the signs are plainly counted from the beginning of Capricorn, and hence the heading of those tables is understood: \Gr{ὀρϑὴ σφαῖρα μεσουράνησις πανταχῇ}\footnote{The print has \Gr{σφκῖρα μεσουρ\AcK{}νησις}.}, «[the ascensions of the signs in the] right sphere, [which are also the] culmination [of the signs] everywhere [on the earth]». Al-Battānī therefore had a Greek model before his eyes. — Tables of the right ascensions of the degrees of the ecliptic, counted from the beginning of Capricorn, survive in several books, as appears from Ahlwardt, \emph{Verzeichniss der Arab. Hss.}, vol. V, nos. 5710, 5758, 5771, 5772, 5798, 5808; it is gathered from nos. 5710, 5758 and 5772 that some later writers call them \emph{maṭāliʿ al-zawāl}, «the ascensions of the culmination», or (from no. 5808) \emph{maṭāliʿ al-qubba}, «the ascensions of the Dome [of the earth]». — Cf. also Barhebraeus, \emph{Astron.}, p. 170 of the text, 150 of the translation.

LXXV and 266: Other examples of the confusion of the Muslims in seeing the new moon and fixing the beginning of the month in Ibn Jubayr (\emph{The travels of ibn Jubair edited by W. Wright}, Leiden 1852), pp. 163, 168–70, 172\PrNote{1}{XVII}{And Ibn Jubayr, \emph{Viaggio in Ispagna, Sicilia, Siria e Palestina, Mesopotamia, Arabia, Egitto, trad. da C. Schiaparelli}, Rome 1906, pp. 144, 150–152, 154.}. — Jesting verses on the day of doubt (\AR{يوم الشك}) in Abū Nuwās, \emph{al-Fukāha wa-l-ītinās fī mujūn Abī Nuwās}, Cairo 1316 H, p. 114.

LXXV and 272: The other passage of Abū l-ʿAlāʾ adduced by von Kremer is \emph{Luzūm}, p. 154, l. 17, ed. Bombay = vol. I, p. 390, ed. Cairo: \AR{ومرآة المنجّم وهي صُغْرَى} \AR{أَرَتْــهُ كلَّ عامرة وقَفْــرِ} «and the astronomer's \emph{mirʾāh}, though very small, has shown him every cultivated land and every desert». — A third passage is to be added from the second \emph{epistle}\PrNote{2}{XVII}{\emph{The letters of} Abu 'l-'Alā \emph{edited .... with translation, notes, indices and biography by D. S. Margoliouth}, Oxford 1898, p. 18, last line of the text = \emph{Rasāʾil}, Beirut 1894, pp. 48–49. — Margoliouth translates, p. 24 of the translation: «the astrologer's glass».}, which says thus of a certain lexicon: \AR{فقد ناب في كلام العرب الصميم ، مَنابَ مرآة المنجّم في علم التنجيم ، شخصُها ضَئِـــلٌ ملموم ، وفيها القمران والنجوم} «in the pure speech of the Arabs it has taken the place that the astronomer's \emph{mirʾāh} has in the science of astronomy, whose [i.e. the \emph{mirʾāh}'s] body is small and gathered together\PrNote{3}{XVII}{A gloss of the Beirut edition explains the word \AR{ملموم}, hardly rightly, as \AR{مدور}, round; Margoliouth: «a thin but compact object that contains sun .....».}, and yet in it are the sun, the moon and the stars». — It is undoubtedly the astrolabe; as is also clear from this passage of the bibliographical lexicon composed by Ḥājjī Khalīfa\PrNote{4}{XVII}{Ed. Flügel, I, 324–25, no. 815 = Constantinople ed. (of the year 1311 H), I, 111.}: «\emph{aṣṭurlāb} is a Greek word ... whose meaning is the balance of the sun, or, as others say, the \emph{mirʾāh} and the \emph{miqyās}\PrNote{5}{XVII}{That is, an instrument by which something is measured.} of the star\PrNote{6}{XVII}{For \AR{النجم}, of the star, the Constantinople edition has \AR{المنجم}, «of the astronomer».}. In Greek it is also called \emph{aṣṭurlāfūn}; \Nal{XVIII}\emph{aṣṭur} [\Gr{ἀστήρ}] means star, \emph{lāfūn} [\Gr{λαβών}] \emph{mirʾāh}». — One should also compare the poem of seven verses rhyming in -\emph{ūḥ} in which the poet Kushājim, who died in 350 H (beginning 19 Febr. 961), describes the astrolabe\PrNote{1}{XVIII}{\emph{Dīwān Abī l-Fatḥ Maḥmūd ibn al-Ḥusayn al-maʿrūf bi-Kushājim}, Beirut 1313 H, p. 29. — Brockelmann, I, 85, and Huart, p. 101, call him Ibn Kushājim; but in the \emph{dīwān}, in Ibn Khallikān (no. 256 Wüst., 243 Egypt., s.v. al-Sarī) and in most other sources he is Kushājim. In the \emph{Yatīmat al-dahr}, I, 216–220, with and without Ibn.}; for it illustrates the epigram of Abū l-ʿAlāʾ excellently.

Suter points out, Bibl. Math., 3rd series, vol. 5, 1904, p. 81, that the diary of Walafrid Strabo, on whose authority present-day writers spread the information about the use of tubes among our people of the Middle Ages, was forged by P. Marty; but that the information rests on some historical foundation, «denn in der Tat existiert im Codex 18 der St. Galler Stiftsbibliothek (aus dem 10. Jahrh.) p. 43 ein Bild eines Mönchs, der auf einem Schemel stehend durch ein langes Fernrohr nach dem Himmel blickt (in Holzschnitt reproduziert in den \emph{Mitteilungen der antiquarischen Gesellschaft zu Zürich} \textbf{19}, 1877)» (for in codex 18 of the Stiftsbibliothek of St. Gall, of the tenth century, p. 43, there really is a picture of a monk who, standing on a stool, looks at the sky through a long tube; reproduced in a woodcut in the Mitteilungen der antiquarischen Gesellschaft zu Zürich 19, 1877).

LXXVII, n. 1: From the opening of the book (\AR{اعلم ان البروج الاثني عشر منها ست ذكور وست اناث}, know that of the twelve signs six are male and six female) it is clear that this little work of Sahl ibn Bishr is kept in the British Museum without the author's name and falsely entitled \emph{nawādir al-qaḍāʾ} (\emph{Catal.}, p. 197, no. 415 III).

LXXVIII and 297: The astrological use of the words \emph{mumāzaja} and \emph{mizāj} will be clear from the following examples. Abū Maʿshar, \emph{Kitāb al-qirānāt}, «book of the conjunctions [of the planets]»\PrNote{2}{XVIII}{The work of Albumasar \emph{de magnis coniunctionibus}, printed at Augsburg in 1489 etc., is not the \emph{Kitāb al-qirānāt}, as is usually said (Suter too, p. 29), but the \emph{Kitāb fīhi jumal min dalālāt al-ashkhāṣ al-ʿalawiyya}, «the book containing a summary of the significations of the celestial persons»; as Steinschneider, \emph{Zur Geschichte der Uebersetzungen aus dem Indischen}, ZDMG, vol. XXV, 1871, pp. 394–95, and Loth, \emph{al-Kindī}, p. 271, have recognized.}, preface: \AR{فهذه اسطر تتضمن شرح قرانات الكواكب في البروج الاثني عشر وشرح ممازجاتها بالاتصالات بعضها ببعض} «these lines contain the exposition of the conjunctions of the planets in the twelve signs, and the exposition of their mixtures with one another through the applications»\PrNote{3}{XVIII}{After the codex of the Bodleian Library, in Pusey's \emph{Catal.}, vol. II, p. 277 a (addenda to no. 284).}; and in the same little book there occurs a table (Pusey, p. 278 a) \AR{يشتمل على شرح اتصالات الكواكب العلوية وممازجاتها الكواكب السفلية} «giving the exposition of the applications of the superior planets and their mixtures with the inferior». — In Abū Naṣr al-Qummī, \emph{al-Bāriʿ}, treatise V, chapter I is entitled \AR{في افعال الكواكب في الممازجات وذكر طرق الاحكام} «on the effects of the planets in the mixtures, and the exposition of the methods of [drawing] the judgments» (Ahlwardt, \emph{Verzeichn.}, vol. V, p. 148, no. 5661). — Al-Tahānawī, \emph{Dictionary of technical terms}, ed. Sprenger, p. 1386 (s.v. \AR{نظر}): \AR{ونظرات القمر تسمى امتزاجات وممازجات القمر} «the [four astrological] aspects of the moon are called the moon's \emph{imtizājāt} or \emph{mumāzajāt}». — Naṣīr al-Dīn al-Ṭūsī, \emph{al-mukhtaṣar fī ʿilm al-tanjīm}, has chapter XIII entitled \AR{في مزاجات القمر مع الكواكب وانتقالاته} «on the mixtures of the moon with the planets and on its translations» (in Nicoll, \emph{Catal. Bibl. Bodleianae}, no. 301, p. 300 a). — Oloug Beg, p. 119 of the text, 164 of the translation, promises a table \AR{از براى اتصال قمر با كوكب} «for the applications of the moon to each of the planets»; but the table (see the translation, p. 164, n. 1) is entitled \AR{جدول مزاجات قمر بالكواكب} «table of the mixtures of the moon with the planets». — It is clear that \emph{mumāzaja}, and more rarely \emph{mizāj}, are the applications of the planets to one another or to the moon.

In the same sense the Greeks used the word \Gr{σύγκρασις}, «mixture»; Pseudo-Proclus on the \emph{Tetrabiblos}, p. 76, l. 26 f.: \Gr{χρὴ τὰς συγκράσεις μὴ μόνον ποιεῖσϑαι τοὺς πλανωμένους πρὸς ἀλλήλους λαμβάνοντα, ἀλλὰ καὶ πρὸς τὰ ζῴδια καὶ πρὸς τοὺς ἀπλανεῖς ἀστέρας τοὺς παρανατέλλοντας αὐτοῖς}, «you must make the mixtures taking the planets not only with respect to the planets, but also with respect to the signs and to the fixed stars that rise together with them». \Nal{XIX}Vettius Valens begins the chapter on the influences of the applications of the planets thus: \Gr{ὑποτάξωμεν δὲ καὶ τὰς συμπαρουσίας καὶ συγκράσεις ἑκάστου ἀστέρος} (\emph{Catal. codd. astrol. Graec.}, IV, p. 174). In a certain Laurentian codex (in Boll, \emph{Sphaera}, p. 10) there is a chapter entitled \Gr{ἀνάκρισις ἐκ τῆς τῶν ἀστέρων συγκράσεως περὶ οὗ τις ἐρωτᾶν βούλεται}, «to find out from the mixture of the stars what someone wishes to ask about». More rarely \Gr{μῖξις}, as in a fragment of Palchus (\emph{Catal. codd. astrol.}, I, p. 114): \Gr{οὐ μόνον γὰρ τὴν τῶν ε}ʹ \Gr{ἀστέρων καὶ ἡλίου καὶ σελήνης μῖξιν πρὸς ἀλλήλους δεῖ σκοπεῖν, ἀλλὰ καὶ πρὸς τοὺς τῆς αὐτῆς φύσεως κεκοινωνηκότας τῶν ἀπλανῶν}. — In this sense Firmicus Maternus uses «mixtura»; ed. Kroll, I, 2: «si stellarum \emph{mixturis} mores hominibus coloresque tribuuntur ...» (if characters and complexions are given to men by the \emph{mixtures} of the stars ...); I, 4: «quid difficilius putes esse ... an inventis stellarum cursibus definire postea quid per omnem terrarum tractum \emph{mixtura} ipsarum radiatioque perficiat?» (which do you think harder ... or, once the courses of the stars have been found, to determine then what their \emph{mixture} and their radiation bring about over the whole extent of the earth?); and often. — In Syriac \emph{mūzāgā}, «mixture»; Bardesanes (AD 154–222), \emph{Le livre des lois des pays, texte syriaque et traduction française par F. Nau}, Paris 1899, pp. 18–19 of the text, 44 of the translation: \RtoL{\Wd{SY}{ܩܪ̈ܝܢ} \Wd{SY}{ܠܟ} \Wd{SY}{ܟܬܒ̈ܐ} \Wd{SY}{ܕܟ̈ܠܕܝܐ} \Wd{SY}{ܕܒܒܠ}: \Wd{SY}{ܗ̇ܢܘܢ} \Wd{SY}{ܕܒܗܘܢ} \Wd{SY}{ܟܬܝܒ} \Wd{SY}{ܡܢܐ} \Wd{SY}{ܣܥܪ̈ܝܢ} \Wd{SY}{ܟܘ̈ܟܒܐ} \Wd{SY}{ܒܡ̈ܘܙܓܝܗܘܢ} \Wd{SY}{ܒܒܝܬ} \Wd{SY}{ܝ̈ܠܪܐ} \Wd{SY}{ܕܒ̈ܢܝܢܫܐ}’} «have you read the books of the Chaldaeans of Babylon, in which it is written what the planets bring about in the nativities of men by their mixtures?».

Among the astrologers \emph{mizāj} also occurs in the sense of the \emph{temperament}, the \emph{nature}, of each heavenly body; I gave an example from the Arabic \emph{Tetrabiblos} in vol. II, p. 290.

LXXVIII and 301: Suter points out (Bibl. Math., 1904, pp. 84–85), as Steinschneider had already noticed, that that book, the \emph{Introductorium Ptolemaei ad artem sphaericam}, is the Arabic version of the \emph{Elements of Astronomy} (\Gr{Εἰσαγωγὴ εἰς τὰ φαινόμενα}) commonly attributed to Geminus (\Gr{Γεμῖνος})\PrNote{1}{XIX}{He lived in the first century before Christ. On his age, his country and his writings C. Manitius has written at length (\emph{Gemini Elementa astronomiae ad codicum fidem recensuit, Germanica interpretatione et commentariis instruxit C. Manitius}, Leipzig 1898, pp. 237–252), showing that the book known to us is only an epitome, made in the fourth or fifth century AD, of the work \Gr{ἐξήγησις Γεμίνου τῶν Ποσειδωνίου περὶ μετεώρων}. Of the \emph{Arabic} version, rendered into Latin by Gerard of Cremona, he judges thus, p. XX: «the Greek codex used by the Arabic translator must be thought, compared with ours, to have been far superior in age».}. The passage quoted by al-Bīrūnī occurs on p. 286 of Manitius's edition, in the Latin version that fills the gap of the Greek text at I, 9: «and the two turnings [i.e. the tropics] and the two equalities fall, according to the opinion of the judgments of the Greek astrologers, in the first degrees of these signs, and according to the opinion of the Chaldaeans they fall in the eighth degrees of these signs. ... And there is no difference between the Greeks and the Chaldaeans except in the division of the signs, since the first points of the signs do not coincide with them, but with the Chaldaeans they are 8 degrees ahead. The point of the summer tropic, then, according to the opinion of the Greeks is in the first part of Cancer, and according to the opinion of the Chaldaeans in its eighth part. And the matter runs likewise in the other points». In al-Bīrūnī's text edited by Sachau, therefore, \AR{وحَكَى}, «and [Ptolemy too] relates», must be read for \AR{وحُكي}, «and [the Chaldaeans] are said». The passage quoted by al-Masʿūdī is put together from Geminus XVI, 19 and 21–24.

In the light of what has just been set out, Fr. Boll, \emph{Sphaera}, p. 339, n. 5, must be corrected: «die Frage bleibt offen ob sie [Babylonii] die Jahrpunkte in die Mitte der Zeichen oder, wie dies Eudoxos in seinen \emph{kalendarischen} Schriften that, auf den \emph{achten} Grad oder vielmehr Tag gesetzt habe. Das letztere behauptet Albirūni, unter Berufung auf eine bisher nicht gefundene Stelle des Ptolemaios (vgl. Cumont, Textes et monuments de Mithra, I, 92, 1). ... Die Astrologenpraxis spricht allerdings dafür, das Eudoxos auch die Einleitung \Gr{κατὰ μέσα τὰ ζῴδια} von den Babyloniern hatte» (the question remains open whether they [the Babylonians] put the cardinal points of the year in the middle of the signs or, as Eudoxus did in his \emph{calendrical} writings, on the \emph{eighth} degree, or rather day. \Nal{XX}The latter is asserted by Albirūni, appealing to a passage of Ptolemy not found so far (cf. Cumont, Textes et monuments de Mithra, I, 92, 1). ... The practice of the astrologers, however, speaks for Eudoxus' having also taken the division \Gr{κατὰ μέσα τὰ ζῴδια} from the Babylonians).

LXXIX and 309, n. 2: The book of Hermes, of which no copy had been known so far, survives in a codex belonging to Dr. Griffini, which I mentioned in vol. II, p. 235. It begins: \AR{هذا كتاب هرمس ثلاثة اضعاف}\PrNote{2}{XX}{The codex has \AR{اصناف}. The whole phrase renders the Greek \Gr{Τρισμέγιστος}.} \AR{جميع علمــهم وهو الكتاب} (the codex without points) \AR{المفضَّل}\PrNote{1}{XX}{The codex has \AR{المفصل}, with the sign written above the letter \AR{ص‍} that marks a letter without a point.} \AR{على جميع العلماء بمثل الذي يسمَّى عرض مفتاح النجوم وضعه على تحويل سني العالم ، وانما يُعلم سني العالم اذا دخلت الشمس اول دقيقة من الحمل فانه ينبغي لك تلك الساعة ان تقيم الطالع في درجته ودقيقته حتى لا يخفى عليك من ذلك شيء ثم تقيم الاوتاد الاربعة ايضا في درجاتها ودقائقها}\footnote{The Arabic reads: «This is the book of Hermes, threefold in all their knowledge, and it is the book preferred above all the learned, like the one called \emph{ʿArḍ miftāḥ al-nujūm}; he composed it on the revolution of the years of the world. The years of the world are known only when the sun enters the first minute of Aries; at that hour you must set up the ascendant in its degree and its minute, so that nothing of it is hidden from you, and then set up the four cardines too in their degrees and their minutes».}. — It ends thus: \AR{وقد اسمت لكم كلامي في هذه الصفة التي اضع )اصع \LR{cod.}( عنكم كثرة الكلام والغي اوضحت لكم من انقلاب السنين )السنن \LR{cod.}( على جميــع الابواب من قــولي وكتابي كالذي كان ذلك في الطلوع في تصنيف ابواب الفلك على طبائعها هذا ما اوصيتك به عند منقلب سنة العالم ان شاء الله تعالى ، كمل هذا الكتاب الذي هو كتاب هرمس على منقلب سني العالم وما فيها من القضا وهو من قول الحكيم وكان ترجمة الكتاب في ذي القعدة سنــة خمس وعشرين ومائــة هجرية}\PrNote{3}{XX}{If this date is true, we have one of the very oldest versions, made in September 743.} \AR{وكان الفراغ من نساخة هذا الكتاب نهــار الجمعة المبارك السابع عشر من شهر ربيــع الاول سنة ٧١ والف من الهجرة النبوية}\PrNote{4}{XX}{By the astronomical usage; for by the civil usage the 17th day of Rabīʿ I is Saturday 20 November 1660.}\footnote{«I have set out my discourse to you in this manner, which spares you much talk and error; I have made clear to you, from the revolution of the years, all the chapters, from my words and my book, as was done in the rising in arranging the chapters of the sphere according to their natures. This is what I enjoin on you at the revolution of the year of the world, if God most high wills. Here ends this book, which is the book of Hermes on the revolution of the years of the world and the judgments in them; it is the saying of the sage. The translation of the book was made in Dhū l-Qaʿda of the year one hundred and twenty-five of the Hijra, and the copying of this book was finished on the blessed day of Friday, the seventeenth of the month of Rabīʿ I, the year 1071 of the Prophet's Hijra».}. The book is divided into chapters (\emph{bāb}) without numbers; it differs from the \emph{Hermetis philosophi de revolutionibus nativitatum}, which comprises two books and was translated from the Arabic and printed with Pseudo-Proclus' exposition of the Tetrabiblos\PrNote{5}{XX}{\Gr{Εἰς τὴν τετράβιβλον τοῦ Πτολεμαίου ἐξηγήτης ἀνώνυμος}, \emph{In Cl. Ptolemaei Quadripartitum enarrator ignoti nominis, quem tamen} Proclum \emph{fuisse quidam existimant. Item} \Gr{Πορφυρίου φιλοσόφου εἰσαγωγὴ εἰς τὴν ἀποτελεσματικὴν τοῦ Πτολεμαίου} Porphyrii \emph{philosophi introductio in Ptolemaei opus de effectibus astrorum. Praeterea} Hermetis \emph{philosophi de revolutionibus nativitatum libri duo, incerto interprete}, Basel 1559. — Hermes takes up pp. 217–279. — Some things about this book, whose true author seems to have been a Muslim, may be read in Th.-H. Martin, \emph{Mémoire sur ..... la précession des équinoxes}, p. 449, n. 1, and in Bouché-Leclercq, pp. 506–507.}. — At the end of the codex the book is said to be \AR{كتاب عرض مفتاح اسرار نجوم السماء الاول}, which is to be followed by \AR{الكتاب الثاني ]و[هو طول مفتاح اسرار النجوم}\footnote{«The first book of the \emph{ʿarḍ} of the key of the secrets of the stars of the heaven»; «the second book, [and] it is the \emph{ṭūl} of the key of the secrets of the stars».}. — Dr. Griffini himself will give a very full description of the book.

P. 3, ll. 7–8 (and n. 1): read «et de longitudine apogei Solis quae simul cum hac [inaequalitate motus] eruitur» (and on the longitude of the apogee of the sun, which is found together with this [inequality of motion]). Cf. vol. II, p. 358, s.v. \AR{وضع}.

27, 14–15: read «si igitur aliquo loco signum \emph{amplius quam} ascensione sua recta ascendit, nadir illius signi eo ipso loco \emph{tantodem minus} quam sua ascensione recta ascendit» (if, then, in some place a sign rises \emph{more than} with its right ascension, the nadir of that sign rises in that same place \emph{by as much less} than with its right ascension).

43, the title and ll. 9–10: to be corrected as I indicated in vol. II, p. 358, s.v. \AR{وضع}.

64, 4: read «est ipsa quantitas [\emph{sinus}] mediae aequationis planetae» (is the very amount of [the \emph{sine} of] the mean equation of the planet). The word \emph{sinus} is wrongly left out in the codex (= vol. III, p. 95, l. 16, \AR{يكون بقدر تعديله الاوسط}) and by Plato («est ut eius aequalis aequatio», is as its equal equation).

67, 13: read \emph{isfandārmadh-māh}.

92–93: in this chapter \emph{the era of the Copts} and \emph{the years of the Copts} denote the Egyptian, or vague, years counted from the era of Dhū l-Qarnayn, as I set out in vol. II, p. 205. Note 4 on p. 92 must therefore be corrected.

115, 18: for 360° read 270°.

125, n. 1: for \Gr{ἡ} read \Gr{ὁ πλόκαμος}.

\Nal{XXI}125, n. 7 ff.: As al-Ṣūfī does here and there in his work, so al-Bīrūnī, \emph{Chron.}, pp. 353–356 of the text, 355–356 of the translation, indicates which stars of the Ptolemaic catalogue make up each of the \emph{lunar mansions} of the Arabs; the two agree entirely, so that in designating the stars of each mansion by their present-day names there can be no uncertainty other than that which exists in establishing the correspondence of the Ptolemaic names with the present-day ones. If, then, the Bayer letters that Baily chose in editing Ptolemy's catalogue are used (cf. this same vol. II, pp. 272–273), the following stars are obtained for the mansions in which Ideler differs from Schjellerup:

\emph{al-buṭayn} = Ptolemy's 7th, 8th and 11th of Aries = \Gr{ε, δ, ρ}′ (Schjell. \Gr{ρ}) Arietis.

\emph{al-haqʿa} = Ptolemy's 1st of Orion = \Gr{λ} Orionis.

\emph{saʿd bulaʿ} = Ptolemy's 6th, 7th and 8th of Aquarius = \Gr{ν} or Fl. 13 (Schjell. Fl. 7), \Gr{μ, ε} Aquarii.

\emph{saʿd al-suʿūd} = Ptolemy's 4th and 5th of Aquarius and 28th of Capricorn = \Gr{β, ξ} Aq., \emph{c′} (Schjell. \emph{c}) Capric.

\emph{al-fargh al-muʾakhkhar} = Ptolemy's 1st and 2nd of Pegasus = Fl. 21 Androm. (Schjell. \Gr{δ} Pegasi), \Gr{γ} Pegasi.

143, 4, 5: for \emph{C} read \emph{B}; cf. «quadrans» in the index of things.

149: in the title of appendix F, for \emph{profectione} read \emph{directione}, as I noted in vol. I, p. 325.

153, n. 1: in the numerator of the fraction put + for −: + crd $q$ crd $(180^\circ - p)$.

157, 24: for \emph{ʿAlī ibn Mūsā} read \emph{ʿAlī ibn ʿĪsā}.

160, n. 3: read \emph{(cfr. p. 157, adn. 4)}, cf. p. 157, n. 4.

161, n. 3: What is told of Euclid and the \emph{obliquity of the ecliptic} goes back in its first origin to the commentary of Heron of Alexandria (first century BC) on Euclid. For I find this in al-Nayrīzī\PrNote{1}{XXI}{Anaritii \emph{in decem libros priores Elementorum Euclidis commentarii, ex interpretatione Gherardi Cremonensis, ed. Maximilianus Curtze}, Leipzig 1899, p. 152 (on IV, 16).}: «In figura sextadecima [libri IV] dixit Yrinus [= Īron, Heron], quod ipsa est, sicut dixit Euclides, que ubilibet est necessaria superioribus spheris. In his enim spheris necessarium est, ut sit in arcu, qui est inter circulum equinoctialem et inter unumquemque duorum circulorum solstitialium, figura habens duodecim [sic! leg.: quindecim] bases, et astrologi dixerunt, scilicet quod arcus, qui est inter circulum equinoctii et inter unum duorum circulorum solstitialium, quod scilicet est arcus unius circulorum, qui transeunt per polos sphere, scilicet polos tocius, \emph{recipit figuram duodecim} [sic!] \emph{basium equalium, et ideo Euclides apposuit hanc figuram, ut nihil praetermittatur non probatum}» (on the sixteenth figure [of book IV] Yrinus [= Īron, Heron] said that it is, as Euclid said, the one that is needed everywhere for the higher spheres. For in these spheres it is necessary that in the arc between the equinoctial circle and each of the two solstitial circles there be a figure of twelve [sic! read: fifteen] sides; and the astrologers have said that the arc between the circle of the equinox and one of the two solstitial circles, which is the arc of one of the circles that pass through the poles of the sphere, namely the poles of the whole, \emph{takes a figure of twelve} [sic!] \emph{equal sides, and therefore Euclid added this figure, so that nothing should be left unproved}).

Proclus Diadochus (d. AD 485) relates similar things\PrNote{2}{XXI}{Procli Diadochi \emph{in primum Euclidis Elementorum librum commentarii ex recognitione Godofredi Friedlein}, Leipzig 1873, pp. 268–69 (= p. 72 of Grynaeus's edition).} on the eighth proposition of the first book of Euclid\PrNote{3}{XXI}{If two triangles have two sides equal to two sides, each to each, and the base equal to the base, they will also have equal the two angles contained by the equal sides.}. For after noting that the eighth can be demonstrated even without the help of the seventh, he defends Euclid thus: «Not very excellently (\Gr{περιττῶς}), they say, was it [the seventh proposition] inserted by the author of the Elements (\Gr{στοιχειωτής}); for if we have taken it up only for the sake of the eighth, and the eighth can be demonstrated even without it, how will the seventh not appear wholly useless? To these [reproaches] must be answered what our predecessors (\Gr{οἱ πρὸ ἡμῶν}) also said: that the demonstration of the seventh is most useful to those who are versed in astronomy (\Gr{τοῖς τὰ ἀστρονομικὰ δεινοῖς}), in questions about eclipses. For using it, they say that three successive eclipses cannot occur equally distant from one another, that is, so that the second is as far in time from the first as the third from the second ..... That this is so is demonstrated by the seventh proposition. \Nal{XXII}And it is not this one alone, superfluous indeed for the [geometrical] work undertaken, but as it were making us ready for astronomy, that the author of the Elements demonstrates\PrNote{1}{XXII}{\Gr{Καὶ οὐ τοῦτο μόνον τὸν στοιχειωτὴν ὡς πρὸς ἀστρονομίαν ἡμῖν συντελοῦν ὁδοῦ πάρεργον δεικνύναι}.}, but many other theorems and problems too. Will anyone say, then, that the author brings forward the last proposition of the fourth book, in which he inscribes the side of the fifteen-sided polygon in a circle, for any reason other than the relation of this problem to astronomy? \emph{For when they inscribe the fifteen-sided polygon in the circle passing through the poles, they have the distance between the poles of the equator and the poles of the zodiac; for these are distant from each other by the side of the fifteen-sided polygon}\PrNote{2}{XXII}{\Gr{Ἐγγράψαντες γὰρ εἰς τὸν διὰ τῶν πόλων κύκλον τὸ πεντεκαιδεκάγωνον ἔχουσι τὴν ἀπόστασιν τῶν πόλων τοῦ τε ἰσημερινοῦ καὶ τοῦ ζῳδιακοῦ. πεντεκαιδεκαγωνικὴν γὰρ ἀλλήλων πλευρὰν ἀφεστήκασιν}.}. The author of the Elements, therefore, with astronomy too in view, thought that many things should be demonstrated beforehand, to prepare us for that discipline as well».

This comparison of the side of the inscribed fifteen-sided polygon with the amount of the obliquity of the ecliptic is old. For on the authority of Eudemus (fourth century BC) Theon of Smyrna says\PrNote{3}{XXII}{Theonis Smyrnaei \emph{philosophi Platonici expositio rerum mathematicarum ad legendum Platonem utilium, recensuit Ed. Hiller}, Leipzig 1878, p. 199 (= ed. Th. H. Martin, p. 324). — Theon of Smyrna lived about 130 before Christ.}\footnote{In the note Nallino puts Theon of Smyrna about 130 before Christ; he lived in the first half of the second century AD, as Nallino himself says in the addenda of Part I, p. LXXIV.} that the astronomers who flourished after Anaximander found «that the fixed stars move about the axis passing through the poles [of the equinoctial circle], but the planets about the axis of the zodiac, perpendicular to the zodiac; and that the axis of the fixed stars is distant from the axis of the planets by the side of the fifteen-sided polygon, that is, by 24 degrees» (\Gr{ἀπέχουσι δ’ἀλλήλων ὅ τε τῶν ἀπλανῶν καὶ τῶν πλανωμένων ἄξων πεντεκαιδεκαγώνου πλευρὰν ὅ ἐστι μοῖραι κδ}ʹ). — Likewise p. 203 (ed. Martin, p. 334): «24 degrees are the fifteenth part of the 360 degrees of the whole; for fifteen times 24 make 360. For this reason we say that those two axes, the axis of the fixed stars and the axis of the planets, are distant from each other by the side of the fifteen-sided polygon inscribed in the sphere».

167–175: Geographical matter like this is in Niẓām al-Dīn al-Ḥasan al-Qummī al-Naysābūrī, \emph{Tafsīr}, Cairo 1321 H (in the margin of al-Ṭabarī's \emph{tafsīr}), vol. II, pp. 76–79, where he explains the Qurʾān II, 159. The commentary was composed in the year 728 (beginning 16 Nov. 1327)\PrNote{4}{XXII}{On the author, Suter, p. 161, no. 395; there is great confusion in Brockelmann, I, 131 and 191–92 (cf. ZDMG, L, 1896, 207, and LVII, 1903, 395).}. Leaving out small descriptions of the adjacent regions, what he relates is this: from the \emph{Surrounding Sea} there go out «four gulfs, of which the first, if we begin from the west, is the \emph{Barbarian Gulf}, [so called] because it forms the border of the \emph{Barbarians of Ethiopia}; its length from south to north is 160 parasangs [= 480 miles], its breadth 35 [= 105 miles] ..... — The second is the \emph{Red Gulf}\PrNote{5}{XXII}{Cf. the same name in vol. I, p. 177, in the passages taken from Quṭb al-Dīn al-Shīrāzī and Qāḍīzāde.}, whose length from south to north is 460 parasangs [= 1380 miles], its breadth near its end (\AR{منتهاه}) 60 parasangs [= 180 miles]; between its extremity (\AR{طرفه}) and al-Fusṭāṭ of Egypt there is a land journey of three days ..... — The third is the \emph{Gulf of Persia}, whose length from south to north is 460 parasangs [= 1380 miles], its breadth about 180 [= 540 miles] ..... — The fourth is the \emph{Green Gulf}, of triangular figure, running from south to north .....; its western side is about 500 parasangs [= 1500 miles]. On the shores of this side are the regions of \emph{al-Qatā} and \emph{al-Ṣīn}, and so it is called the \emph{Sea of al-Ṣīn}; at its eastern [sic] angle, near the Sea of Persia, it is called the \emph{Sea of the Indians} ..... — [From the \emph{Surrounding Sea}] a great gulf also enters the inhabited earth from the west, touching on the south many lands of \emph{al-Maghrib}, facing \emph{the land of the Blacks}, and reaching \emph{Egypt} and \emph{Syria}; and on the north the regions of \emph{Spain}, of \emph{al-Jalāliqa} and of the \emph{Slavs}, as far as the lands of the \emph{Romans} and \emph{Syria}. \Nal{XXIII}From it a branch stretches out, to the north of the \emph{Slavs} and to the land of the \emph{Muslim Bulgars}\PrNote{1}{XXIII}{They are the Bulgars living on the river Volga, who had all received the Islamic religion about the year 310 H (AD 922–923) (cf. Marquart, \emph{Osteurop. u. ostasiat. Streifzüge}, pp. 25–26, 337).}, which is called the \emph{Sea of the Varangians}\PrNote{2}{XXIII}{The ed. (p. 78) has \AR{ورتك}. The name is not as uncommon as I had said in vol. I, p. 171, n. 6, on the authority of Abū l-Fidāʾ; see al-Qazwīnī, ed. Wüstenfeld, vol. II, p. 416, al-Dimashqī, pp. 19, 21, 182, 193, and above all C. M. Frähn, \emph{Ibn Foszlan's und anderer Araber Berichte über die Russen älterer Zeit}, St. Petersburg 1823, pp. 177–204, who collected the Arabic and Persian witnesses on this sea down to the seventeenth century AD.}; its known length is 100 parasangs [= 300 miles], its breadth 33 parasangs [= 99 miles]. Having passed these regions it stretches to the east, beyond inaccessible mountains and uninhabited lands. Another branch, too, breaks off from it, called the \emph{Sea of Trebizond} (\emph{Ṭarābazūn}; the ed. \AR{طراترون}). — ..... Of the seas not joined to the \emph{Surrounding Sea} the greatest is the \emph{Sea of Ṭabaristān, Jīlān, Bāb al-Abwāb, the Khazars and Ābaskūn} (the ed. \AR{البكون}), which are the regions lying on its shores; of oblong figure, it stretches more than 250 parasangs [= 750 miles] from east to west, and about 200 [= 600 miles] from south to north. — ..... In the \emph{Sea of the Indians} there are said to be 1370 islands, inhabited and uninhabited; of these a great island at the end of the sea, facing \emph{India} on the east and near the lands of the \emph{Chinese}, called the island of \emph{Sarandīb}, has a circuit of 3000 miles; it has great mountains and many rivers, and rubies come from it. Around this island there are 19 inhabited islands, abounding in cities and villages. Among the islands of this sea are also \emph{Kalah}, from which tin is brought, and \emph{Sarbuza} (the ed. \AR{سريرة}), from which camphor comes».

Small discrepancies in the numbers have arisen from the author's converting the miles of his source into round numbers of parasangs.

From al-Kharaqī's description, which I reported in vol. I, pp. 169–175, Fakhr al-Dīn al-Rāzī (d. 606 H, AD 1209) seems to have drawn his description of the seas, \emph{Comm. on the Qurʾān}, Cairo 1308–10 H, vol. II, p. 69, which begins thus: «al-Jayhānī (the ed. \AR{الجبائى}) and other sages relate, on the knowledge of the position of the seas .....». Here and there he leaves out small things that are read in al-Kharaqī; to give an example, he describes the sea of \emph{Aylah} more briefly thus: «... its breadth is 700 miles; its end is towards the sea that is called the Green; at its extremity is \emph{al-Qulzum}, from which the sea took its name; to the east of it is the land of \emph{al-Yaman} and \emph{ʿAdan}, to the west\PrNote{3}{XXIII}{So, better than «to the south», as al-Kharaqī has.} \emph{Ethiopia}». He rightly calls the gulf that advances to the far end of the land of the Indians the \emph{Green Gulf} (\emph{al-khalīj al-akhḍar}); cf. what I had said in vol. I, p. 170, n. 4.

175–177: It is worth reporting what de Goeje wrote to me: «Dans ma note sur Qodāmah j'ai voulu dire ceci: Dans les mots \AR{المتصل بالبحر الاخضر} la \emph{Mer Verte} ne peut pas être l'Atlantique, mais dans ce qui suit immédiatement ce nom signifie bien certainement cette dernière. J'en conclus que Qodāmah avait mal compris sa source. J'aime mieux croire maintenant que le texte de Q. est lacuneux et corrompu, notamment que les mots ..... \AR{والموضع الاخضر} on pris la place d'autres mots (p. ex. de ceux qu'emploie Ibn Rosteh), leur propre place étant avant \AR{وهذا البحر الاخضر}, et qu'il y a une lacune après \AR{مائتا ميـل} Quoiqu'il en soit, le passage de Qodāmah ne peut pas servir à élucider la question. La solution que vous proposez p. 177 est très ingénieuse, mais elle reste nécessairement incertaine tant que nous n'avons pas d'autre témoignage indépendant que le golfe \emph{d'al-Qolzum} ait eu le nom de \emph{Mer Verte}. La même incertitude plane au-dessus du nom de \AR{البحر الاخير} d'Ibn Rosteh. Je ne connais ce dernier nom que dans la \emph{Chronique Samaritaine} (citée par Juynboll dans ses notes sur le \emph{Marāṣid}), où il se trouve deux fois p. \AR{١٠} au milieu et p. \AR{٢٢}, l. dern., dans la définition des confins de l'empire israélite projété. Il y semble désigner la Méditerranée, mais peut-être aussi le golfe d'\emph{Aylah}» (in my note on Qudāma I meant this: in the words «which is joined to the Green Sea» the \emph{Green Sea} cannot be the Atlantic, but in what immediately follows the name certainly means the latter. I concluded that Qudāma had misunderstood his source. I now prefer to believe that Q.'s text is defective and corrupt, in particular that the words ..... «and the green place» have taken the place of other words (for example those used by Ibn Rusta), their proper place being before «and this Green Sea», and that there is a gap after «two hundred miles». \Nal{XXIV}However that may be, the passage of Qudāma cannot serve to clear up the question. The solution that you propose on p. 177 is very ingenious, but it necessarily remains uncertain as long as we have no other independent testimony that the gulf of \emph{al-Qulzum} had the name of \emph{Green Sea}. The same uncertainty hangs over Ibn Rusta's name «the Last Sea». I know this last name only in the \emph{Samaritan Chronicle} (cited by Juynboll in his notes on the \emph{Marāṣid}), where it occurs twice, p. 10, in the middle, and p. 22, last line, in the definition of the borders of the projected Israelite empire. There it seems to designate the Mediterranean, but perhaps also the gulf of \emph{Aylah}).

«Mais je ne peux me rallier à la leçon \AR{وعرض طريقه} qui\PrNote{1}{XXIV}{Plato and the Spanish translator had the same reading before their eyes; for they translate «in parte commeabili» (in the passable part) and «enel logar do lo passan» (in the place where they cross it). Nor does al-Kharaqī read otherwise, in two passages.} dans mon opinion est une défiguration de \AR{طرفه} (ou de \AR{طرفيه}). Dans deux des trois passages où l'expression se lit, elle est l'opposé de \AR{عرضـه في الاصل}. Dans le premier passage, celui du \AR{الخليــج البربري} (Batt. \AR{٢٦} 5, vers. p. 17, lin. 31), Ibn Rosteh et al-Kharaqī ont tous les deux \AR{طرفه}. Chez al-Masʿūdī la leçon \AR{طرفيه} peut être bonne, car — et cela me mène à un autre point de vue — il y a deux extrémités, celle d'Aylah et celle d'al-Qolzum. Cette dernière correspond au \emph{Yam ṣūf}. L'autre extrémité, le golfe d'Aylah ou d'ʿAqabah, est plus proche de la Syrie (\AR{الطرف الادنى}) et appartient géographiquement à la Syrie, comme l'autre à l'Égypte. Cette dernière a pu avoir le nom de \AR{البحر الاخير}. Dans ce cas \AR{الاخضر} d'al-Battānī et d'al-Kharaqī serait une altération de \AR{الاخير}, ou bien on aura confondu les deux» (but I cannot accept the reading «and the breadth of its way», which in my opinion is a disfigurement of «its extremity» (or of «its two extremities»). In two of the three passages where the expression is read, it is the opposite of «its breadth at the origin». In the first passage, that of the «Barbarian Gulf» (Batt. 26, 5, transl. p. 17, l. 31), Ibn Rusta and al-Kharaqī both have «its extremity». In al-Masʿūdī the reading «its two extremities» may be good, for — and this leads me to another point of view — there are two extremities, that of Aylah and that of al-Qulzum. The latter corresponds to the \emph{Yam ṣūf}. The other extremity, the gulf of Aylah or of ʿAqaba, is nearer to Syria («the nearer extremity») and belongs geographically to Syria, as the other to Egypt. The latter may have had the name «the Last Sea». In that case the «green» of al-Battānī and al-Kharaqī would be an alteration of «last», or else the two have been confused).

«Le texte d'al-Kharaqī est le plus complet, parce qu'il ne parle pas seulement de l'extrémité la plus proche, mais aussi de l'extrémité la plus étroite où se trouve al-Qolzum. Je crois que dans ce texte \AR{الى طرف} doit être lu \AR{الطرف}. On peut suppléer \AR{اعني} d'Ibn Rosteh» (al-Kharaqī's text is the most complete, because it speaks not only of the nearest extremity but also of the narrowest extremity, where al-Qulzum is. I believe that in this text «to the extremity» must be read «the extremity». One may supply «I mean» from Ibn Rusta).

189, 3: Ḥabash's formula is $\sin m = \dfrac{\mathrm{tg}\,\varphi\ \mathrm{tg}\,\delta}{R}$. Likewise 163, 24: $\sin \alpha = \dfrac{\mathrm{tg}\,\delta\ \mathrm{cotg}\,\varepsilon}{R}$.

217, 21: for 11″ $\tfrac{12}{299}$ read 12″ $\tfrac{12}{299}$. — Ibid., n. 5: for X read XI.

222, 30–37: The fifth method is the one that the astronomers of the caliph al-Maʾmūn used in the \emph{Tested Tables}, as appears from a passage that Steinschneider, \emph{Schriften der Araber in hebräischen Handschriften} (ZDMG, XLVII, 1893), pp. 355–56, adduces by chance from chapter V of the book \emph{Maʿārij al-fikr al-wahīj}, whose author is Muḥammad ibn Abī Bakr al-Fārisī, writing in the second half of the seventh century of the Hijra (the thirteenth AD)\PrNote{2}{XXIV}{So Suter, \emph{Nachträge}, p. 175, and rightly, as I shall perhaps show on another occasion. — The information in Brockelmann, I, 474 and II, 214, needs correction. — Another book by the same author, which was not known, I have mentioned in this vol. II, p. 235, n. 1.}. There are, he says, five methods of constructing the tables of the equation of time, of which the first is Ptolemy's, while the fifth was found by Yaḥyā ibn Abī Manṣūr. «The beginning that he set as the root of the equation of time he took from the beginning of Aries; for when he had found by observation, in the year 199 of Yazdajird [beginning 28 Apr. 830], the apogee of the sun in 82° 39′, and had laid it down in his astronomical work, he brought the observed apogee back\PrNote{3}{XXIV}{Read \AR{القَهْـقَرَى}, «backwards», which depends on \AR{ردّ}.} to the first day of the reign of Yazdajird; for that day the longitude of the apogee came out about 79° 38′. By means of this apogee, taking the greatest equation of the sun as 1° 59′, he derived the mean longitude of the sun for the time when it enters Aries\PrNote{4}{XXIV}{For \RtoL{\Wd{HE}{לנאלהא}} read \RtoL{\Wd{HE}{לנזולהא}}; an easy confusion in the rabbinic Hebrew script. The astronomers very often use \AR{نزول} with the accusative when the entry of the sun into the signs of the zodiac is meant; cf. Dorn, \emph{Drei astronomische Instrumente mit arab. Inschriften}, p. 32, n. 1.}, and found the mean longitude of the sun 358° 4′, the true at the beginning of Aries, and the right ascension of that true longitude\PrNote{5}{XXIV}{For \RtoL{\Wd{HE}{מכאנה}} read \RtoL{\Wd{HE}{מכאנהא}}; likewise at the end of the passage adduced by Steinschneider.} 360°. \Nal{XXV}The difference of the ascension [from the mean longitude], then, was 1° 56′; and since the difference concerned the ascension, he had, in order to find the true [time], to subtract 1° 56′ from the ascensions of the true sun, and then to divide\PrNote{1}{XXV}{For \RtoL{\Wd{HE}{ויקוומה}} read \RtoL{\Wd{HE}{ויקסמה}}.} by 15 the difference found between the diminished ascensions and the mean longitude of the sun; the quotient of the division was the equation of time. — An example of the matter is this: that\PrNote{2}{XXV}{For \RtoL{\Wd{HE}{ביאנא}} read \RtoL{\Wd{HE}{באננא}}.} for the year 634 of Yazdajird [beginning 9 January 1265] we derive the mean longitude of the sun so that the difference concerns the mean longitude, taking the apogee of the sun as 89° 13′ and the greatest equation of the sun as 1° 59′; and we find the mean longitude of the sun in 59° 2′, the true in the sign of Gemini .....». Steinschneider does not give what follows.

284–285: These configurations of the stars with the sun, useless to us, were used in astrology. Ptolemy himself, in the \emph{Tetrab.}, II, 7 (\Gr{περὶ τοῦ γένους τῶν διατιϑεμένων}, «on the kind of the events»), for drawing prognostications from eclipses about the nature of the things that will happen to nations, cities, regions, etc., prescribes this among other things: «Of the fixed stars we shall take the one that has the greatest familiarity with the very place of the eclipse, first because of its brightness, in the preceding cardine (\Gr{ἐπὶ τῆς παροιχομένης κεντρώσεως}), according to the configurations appearing in nine ways that we have set out in the first Syntaxis [i.e. in the \emph{Almagest}] (\Gr{κατὰ τοὺς διωρισμένους ἡμῖν ἐν τῇ πρώτῃ Συντάξει τῶν ἐννέα τρόπων φαινομένους σχηματισμούς}); then the one found in the cardine of the ascendant or of the midheaven that follows the place of the eclipse .....».

287: The passage of al-Qazwīnī is in Wüstenfeld's edition, vol. I, p. 18, with the same readings. But undoubtedly \AR{عشرة} has dropped out after \AR{المقالة الثانية}; for not book II but book XII of Euclid is to be understood, whose 18th proposition is: «spheres are to one another in the triplicate ratio (\Gr{ἐν τριπλασίονι λόγῳ}) of their diameters». The computations rest above all on this theorem.

288 and 289: Of the book \emph{al-manshūrāt}, which al-Bīrūnī attributes to Ptolemy, I can now adduce a third mention, hidden in Barhebraeus\footnote{The work is Barhebraeus's course of astronomy, \emph{Le livre de l'ascension de l'esprit sur la forme du ciel et de la terre}, edited with a French translation by F. Nau (Paris 1899–1900); the pages of the «text» and of the «translation» cited here are those of that edition.}. Relying on the elements of the \emph{Almagest}, and taking the spheres of the planets to be contiguous to one another, he first computes (pp. 215–19 of the text, 188–91 of the translation) the geocentric distances of the heavenly bodies. According to Ptolemy the least distance of the sun is 1160 terrestrial radii; hence this is the greatest distance of Venus. But according to Ptolemy himself the radius of the epicycle of Venus comprises $43^{p}\,\tfrac{1}{6}$ of the parts of which the radius of the deferent has $60^{p}$; the eccentricity of the deferent with respect to the earth is $1\,\tfrac{1}{4}$ of the same parts; hence the least distance of Venus, in sixtieths of the radius of the deferent, will be \LDisp{}{$\displaystyle 60^{p} - \left(43^{p}\,\tfrac{1}{6} + 1^{p}\,\tfrac{1}{4}\right) = 60^{p} - 44^{p}\,25' = 15^{p}\,35',$}\noindent{}and the greatest \LDisp{}{$\displaystyle 60^{p} + \left(43^{p}\,\tfrac{1}{6} + 1^{p}\,\tfrac{1}{4}\right) = 60^{p} + 44^{p}\,25' = 104^{p}\,25'.$}\noindent{}But we have seen that this greatest distance is 1160 terrestrial semidiameters; hence \LDisp{}{$\displaystyle 1160 : 104^{p}\,25' = \text{least dist.} : 15^{p}\,35'$} \LDisp{}{$\displaystyle \text{least dist.} = \frac{1160 \times 15^{p}\,35'}{104^{p}\,25'} = 174 \text{ terrestrial semidiam.},\mbox{\footnotemark{}}$}\footnotetext{The quotient is 173⅛ (173.12); 174 is Barhebraeus's figure, as in the list that follows. The print omits the minute sign in the denominator.}\noindent{}which will also be the greatest distance of Mercury. — By similar computations he finds these least distances:

{\small\LTab{lrlrlr}{the moon & $33\,\tfrac{1}{2}\,\tfrac{1}{20}$ & the sun & 1160 & Saturn & 14259 \\
Mercury & $64\,\tfrac{1}{6}$ & Mars & 1260 & the fixed stars & 19963 \\
Venus & 174 & Jupiter & 8820 &  &  \\}}

He then computes (pp. 220–222 of the text = 191–93 of the translation) the diameters and volumes of the moon and of the sun with respect to the earth; \Nal{XXVI}he relies on Euclid's proposition XII, 18, and on the principle that the ratio of the semidiameters of the sun and the moon is that of their geocentric distances. Since Ptolemy found the semidiameter of $\MoonSym$ to be 17′ 33″\footnote{That is, the moon's radius is 0;17,33 of the earth's radius (Ptolemy, \emph{Almagest} V, 16); and 0;17,33 × 1210 ÷ 64;10 = 5.52.}, and the mean distance of $\SunSym$ 1210 terrestrial radii, \LDisp{}{$\displaystyle \text{semid.}\ \SunSym : 1210 = 17'\,33'' : 64\,\tfrac{1}{6}$} \LDisp{}{$\displaystyle \text{semid.}\ \SunSym = \frac{17'\,33'' \times 1210}{64\,\tfrac{1}{6}} = 5\,\tfrac{1}{2} \text{ semid. of the earth}.$}\noindent{}Taking the cube, one finds \LDisp{}{$\displaystyle \text{volume of the earth} = 39\,\tfrac{1}{4} \text{ volumes of the moon}$} \LDisp{}{$\displaystyle \text{volume of the sun} = 166\,\tfrac{1}{4}\,\tfrac{1}{8} \text{ vol. of the earth}\mbox{\PrMark{1}} = 6644 \text{ volumes of the moon}.\mbox{\footnotemark{}}$}\PrText{1}{XXVI}{Barhebraeus remarks: «Ptolemy found 170. Perhaps he took the square and the cube of a number greater than 5½, unless he erred in the computation».}\footnotetext{166⅜ × 39¼ = 6530¼. The 6644 comes from Ptolemy (\emph{Almagest} V, 16), who makes the diameters of the moon, the earth and the sun as 1 : 3⅖ : 18⅘ and their volumes as 1 : 39¼ : 6644½; the quotient 6644½ ÷ 39¼ = 169.3 is his «170» in the footnote.}

There follow (pp. 222–32 of the text, 193–200 of the translation) the computations of the diameters and volumes of the five planets and of the fixed stars. They rest on these [apparent angular] diameters at the mean geocentric distances\PrNote{2}{XXVI}{The same diameters are in al-Battānī; al-Bīrūnī sets out the same ones on the authority of the book \emph{al-manshūrāt}, adding $\tfrac{1}{20}$ for the fixed stars of the first magnitude, $\tfrac{4}{81}$ for those of the second, $\tfrac{5}{109}$ for those of the third, $\tfrac{1}{24}$ for those of the fourth, $\tfrac{2}{55}$ for those of the fifth, $\tfrac{1}{36}$ for those of the sixth.}:

{\small\LTab{lllll}{Mercury & $\tfrac{1}{15}$ of the diameter of the sun &  & Jupiter & $\tfrac{1}{12}$ of the diameter of the sun \\
Venus & $\tfrac{1}{10}$ of the diameter of the sun &  & Saturn & $\tfrac{1}{18}$ of the diameter of the sun \\
Mars & $\tfrac{1}{20}$ of the diameter of the sun &  &  &  \\}}

He asserts that these diameters were observed by Hipparchus with the help of the triquetrum\PrNote{3}{XXVI}{P. 222, l. 7 of the text, 193 of the translation, where Nau has «dioptre» (dioptra): \emph{b-ōrganōn trayānāy peshḥā}, which most certainly denotes the triquetrum on p. 205 of the text (cf. what I said in vol. I, pp. 321–322). But Ptolemy, \emph{Almag.}, V, 14 (ed. Halma, vol. I, p. 339), says that the instrument with which the apparent diameters of the sun and the moon are taken is «the dioptra provided with a rule of four cubits, described by Hipparchus», \Gr{τὴν ὑποδεδειγμένην ὑπὸ τοῦ Ἰππάρχου διὰ τοῦ τετραπήχους κανόνος διόπτραν}. Barhebraeus perhaps fell into error through this, since a small dioptra is always fitted to one of the sides of the triquetrum. — But elsewhere (p. 209 of the text, 183 of the translation), dealing with the measurement of the solar diameter, he rightly denotes the dioptra: «Hipparchus ..... prepared that instrument which has two holes (\emph{nqābā}), and used it».} and reported by Ptolemy; afterwards (pp. 224–25 of the text, 195 of the translation) he speaks thus of the three superior planets: «Hipparchus, the first to determine the diameters of the three superior ones, did not explain at what distance he observed them. Ptolemy, in the book \RtoL{\Wd{SY}{ܕܢܣܝܪ̈ܐ}}, thought that they had been observed by him at the mean distance; nor did he depart from the truth, since it is known that the superior planets cannot be observed at the greatest distance .....». — There follow the linear diameters and the volumes, computed in the same way as in al-Battānī.

The title of the book of Ptolemy just mentioned is rendered «du Fruit» (of the Fruit) by Nau, who thought \RtoL{\Wd{SY}{ܢܣܝܪ̈ܐ}} a corruption of the Arabic \AR{الثمرة} «the fruit», the well-known name of the \emph{Centiloquium} (\Gr{Καρπός}, «fruit») falsely attributed to Ptolemy. But such a corruption is very hard in Arabic as well as in Syriac letters; moreover, what is set out in the hundred astrological aphorisms of the \emph{Centiloquium} differs entirely from the matters excerpted from the book \RtoL{\Wd{SY}{ܢܣܝܪ̈ܐ}}. In Syriac this \emph{ktābā da-nsīrē} means «book of prisms»; in Arabic \emph{al-manshūrāt} denotes several things: «things spread out, unfolded», «things made public», «things divided or cut with a saw», «royal charters not closed with seals», and also «prisms», although in this sense the plural \emph{manāshīr} is rather used. \Nal{XXVII}Barhebraeus took these matters of the distances and sizes of the heavenly bodies from the same \emph{Kitāb al-manshūrāt} from which al-Bīrūnī drew the very same things; he rendered the title of the book in Syriac, not very aptly, as «Book of prisms».

Al-Battānī, in this chapter L, and the astronomers mentioned in my notes show well enough that writings on the \emph{distances and sizes} of the heavenly bodies were widespread among the Arabs of the ninth century AD, besides Aristarchus' well-known little book \Gr{περὶ μεγεϑῶν καὶ ἀποστημάτων ἡλίου καὶ σελήνης}. I shall adduce another testimony, from the \emph{Introductorium} that Abū Maʿshar\PrNote{1}{XXVII}{\emph{Introductorium in astronomiam Albumasaris Abalachi octo continens libros partiales}, Augsburg 1489, book IV, chap. I, fol. c7r.} wrote in the year AD 849: «Constat enim ex \emph{libris intervallorum celestium corporum} lune circulum quo terre proximus est a terre superficiem .128. miliarium milibus ac vere [sic] .94. miliaribus distare singula miliaria ex ternis cubitorum milibus» (for it is established from the \emph{books of the intervals of the heavenly bodies} that the circle of the moon, where it is nearest to the earth, is distant from the surface of the earth 128 thousand miles and truly [sic] 94 miles, each mile of three thousand cubits). He seems to have made the radius of the earth 3818 miles, as Ibn Rusta did; then the least distance of the moon in radii of the earth is found to be the same as al-Farghānī gives, for 128 094 divided by 3818 make 33.55, or $33\,\tfrac{1}{2}\,\tfrac{1}{20}$\footnote{The distance is said to be from the surface of the earth; counted from the center, as the geocentric distances are, 128 094 miles would be 34.55 radii.}.

305, n. 1: for \emph{adnotator Schaton} read \emph{adnotator ab Andrea Schatone editus} (the annotator edited by Andreas Schato: Paul of Alexandria, \Gr{Εἰσαγωγὴ εἰς τὴν ἀποτελεσματικήν}, \emph{Rudimenta in doctrinam de praedictis natalitiis}, Wittenberg 1586).

318: Suter rightly points out (Bibl. Math., 3rd series, vol. 5, 1904, p. 88) that my demonstration must be corrected. Let the meridians be drawn from the pole of the earth as far as the equator\footnote{The print has «usque ab aequatorem» for «usque ad aequatorem».}, passing through the given city A and through Mecca B; let A and B be joined by the arc of a great circle, which will measure the distance of the cities; let the arc AC of a great circle also be drawn perpendicular to the meridian of the \emph{given city}, that is, the line of rising and setting; the azimuth of the qibla will be the angle BAC. In the triangle PAB \LDisp{}{$\displaystyle \sin PAB = \frac{\sin PB\,\sin P}{\sin AB} = \frac{\sin(\lambda - \lambda')\cos\varphi}{\sin\text{distance}};$}\noindent{}and since PAB = 90° + azimuth, \LDisp{}{$\displaystyle \cos\text{azimuth} = \frac{\sin(\lambda - \lambda')\cos\varphi}{\sin\text{distance}},$}\noindent{}which formula differs from mine in having \Gr{φ} put in place of \Gr{φ}′.

\LFig{\begin{tikzpicture}[x=0.9906pt,y=-0.9906pt,line cap=butt,every node/.style={font=\fontsize{11}{11}\bfseries\itshape\selectfont,inner sep=0pt}]
\useasboundingbox (0,0) rectangle (150.24,148.33);
\draw[line width=0.96pt,line join=miter] (91.19,24.13) -- (90.81,24.64) -- (90.42,25.14) -- (90.04,25.64) -- (89.66,26.14) -- (89.29,26.64) -- (88.91,27.14) -- (88.54,27.64) -- (88.17,28.14) -- (87.81,28.64) -- (87.44,29.14) -- (87.08,29.64) -- (86.72,30.14) -- (86.36,30.64) -- (86.01,31.14) -- (85.66,31.64) -- (85.31,32.14) -- (84.96,32.64) -- (84.61,33.14) -- (84.27,33.64) -- (83.93,34.14) -- (83.59,34.64) -- (83.25,35.14) -- (82.92,35.64) -- (82.59,36.14) -- (82.26,36.64) -- (81.93,37.14) -- (81.61,37.64) -- (81.28,38.14) -- (80.96,38.64) -- (80.64,39.14) -- (80.33,39.64) -- (80.01,40.14) -- (79.70,40.64) -- (79.39,41.14) -- (79.08,41.64) -- (78.78,42.14) -- (78.48,42.64) -- (78.18,43.14) -- (77.88,43.64) -- (77.58,44.14) -- (77.29,44.64) -- (76.99,45.14) -- (76.70,45.64) -- (76.42,46.14) -- (76.13,46.64) -- (75.85,47.14) -- (75.57,47.64) -- (75.29,48.14) -- (75.01,48.64) -- (74.73,49.14) -- (74.46,49.64) -- (74.19,50.14) -- (73.92,50.64) -- (73.65,51.14) -- (73.39,51.64) -- (73.13,52.14) -- (72.87,52.64) -- (72.61,53.14) -- (72.35,53.64) -- (72.10,54.14) -- (71.84,54.64) -- (71.59,55.15) -- (71.34,55.65) -- (71.10,56.15) -- (70.85,56.65) -- (70.61,57.15) -- (70.37,57.65) -- (70.13,58.15) -- (69.89,58.65) -- (69.66,59.15) -- (69.43,59.65) -- (69.19,60.15) -- (68.97,60.65) -- (68.74,61.15) -- (68.51,61.65) -- (68.29,62.15) -- (68.07,62.65) -- (67.85,63.15) -- (67.63,63.65) -- (67.42,64.15) -- (67.20,64.65) -- (66.99,65.15) -- (66.78,65.65) -- (66.57,66.15) -- (66.37,66.65) -- (66.16,67.15) -- (65.96,67.65) -- (65.76,68.15) -- (65.56,68.65) -- (65.36,69.15) -- (65.17,69.65) -- (64.97,70.15) -- (64.78,70.65) -- (64.59,71.15) -- (64.40,71.65) -- (64.22,72.15) -- (64.03,72.65) -- (63.85,73.15) -- (63.67,73.65) -- (63.49,74.15) -- (63.31,74.65) -- (63.14,75.15) -- (62.96,75.65) -- (62.79,76.15) -- (62.62,76.65) -- (62.45,77.15) -- (62.28,77.65) -- (62.12,78.15) -- (61.95,78.65) -- (61.79,79.15) -- (61.63,79.65) -- (61.47,80.15) -- (61.31,80.65) -- (61.16,81.15) -- (61.00,81.65) -- (60.85,82.15) -- (60.70,82.65) -- (60.55,83.15) -- (60.41,83.65) -- (60.26,84.15) -- (60.12,84.65) -- (59.97,85.15) -- (59.83,85.65) -- (59.69,86.16) -- (59.55,86.66) -- (59.42,87.16) -- (59.28,87.66) -- (59.15,88.16) -- (59.02,88.66) -- (58.89,89.16) -- (58.76,89.66) -- (58.63,90.16) -- (58.51,90.66) -- (58.38,91.16) -- (58.26,91.66) -- (58.14,92.16) -- (58.02,92.66) -- (57.90,93.16) -- (57.79,93.66) -- (57.67,94.16) -- (57.56,94.66) -- (57.45,95.16) -- (57.34,95.66) -- (57.23,96.16) -- (57.12,96.66) -- (57.01,97.16) -- (56.91,97.66) -- (56.81,98.16) -- (56.70,98.66) -- (56.60,99.16) -- (56.50,99.66) -- (56.41,100.16) -- (56.31,100.66) -- (56.21,101.16) -- (56.12,101.66) -- (56.03,102.16) -- (55.94,102.66) -- (55.85,103.16) -- (55.76,103.66) -- (55.67,104.16) -- (55.59,104.66) -- (55.50,105.16) -- (55.42,105.66) -- (55.34,106.16) -- (55.26,106.66) -- (55.18,107.16) -- (55.10,107.66) -- (55.03,108.16) -- (54.95,108.66) -- (54.88,109.16) -- (54.81,109.66) -- (54.73,110.16) -- (54.66,110.66) -- (54.59,111.16) -- (54.53,111.66) -- (54.46,112.16) -- (54.40,112.66) -- (54.33,113.16) -- (54.27,113.66) -- (54.21,114.16) -- (54.15,114.66) -- (54.09,115.16) -- (54.03,115.66) -- (53.97,116.16) -- (53.92,116.66) -- (53.86,117.17) -- (53.81,117.67) -- (53.76,118.17) -- (53.71,118.67) -- (53.66,119.17) -- (53.61,119.67) -- (53.56,120.17) -- (53.52,120.67) -- (53.47,121.17) -- (53.43,121.67) -- (53.38,122.17) -- (53.34,122.67) -- (53.30,123.17) -- (53.26,123.67) -- (53.22,124.17) -- (53.18,124.67) -- (53.15,125.17) -- (53.11,125.67) -- (53.08,126.17) -- (53.04,126.67) -- (53.01,127.17) -- (52.98,127.67) -- (52.95,128.17) -- (52.92,128.67) -- (52.89,129.17) -- (52.86,129.67) -- (52.84,130.17) -- (52.81,130.67) -- (52.79,131.17) -- (52.76,131.67) -- (52.74,132.17) -- (53.36,132.17) -- (53.99,132.17) -- (54.61,132.18) -- (55.23,132.18) -- (55.86,132.18) -- (56.48,132.19) -- (57.10,132.19) -- (57.73,132.19) -- (58.35,132.19) -- (58.97,132.20) -- (59.60,132.20) -- (60.22,132.20) -- (60.84,132.20) -- (61.47,132.21) -- (62.09,132.21) -- (62.71,132.21) -- (63.33,132.22) -- (63.96,132.22) -- (64.58,132.22) -- (65.20,132.22) -- (65.83,132.23) -- (66.45,132.23) -- (67.07,132.23) -- (67.70,132.23) -- (68.32,132.24) -- (68.94,132.24) -- (69.57,132.24) -- (70.19,132.24) -- (70.81,132.25) -- (71.44,132.25) -- (72.06,132.25) -- (72.68,132.26) -- (73.31,132.26) -- (73.93,132.26) -- (74.55,132.26) -- (75.18,132.27) -- (75.80,132.27) -- (76.42,132.27) -- (77.05,132.27) -- (77.67,132.28) -- (78.29,132.28) -- (78.92,132.28) -- (79.54,132.29) -- (80.16,132.29) -- (80.79,132.29) -- (81.41,132.29) -- (82.03,132.30) -- (82.66,132.30) -- (83.28,132.30) -- (83.90,132.30) -- (84.53,132.31) -- (85.15,132.31) -- (85.77,132.31) -- (86.40,132.31) -- (87.02,132.32) -- (87.64,132.32) -- (88.27,132.32) -- (88.89,132.33) -- (89.51,132.33) -- (90.14,132.33) -- (90.76,132.33) -- (91.38,132.34) -- (92.00,132.34) -- (92.63,132.34) -- (93.25,132.34) -- (93.87,132.35) -- (94.50,132.35) -- (95.12,132.35) -- (95.74,132.36) -- (96.37,132.36) -- (96.99,132.36) -- (97.61,132.36) -- (98.24,132.37) -- (98.86,132.37) -- (99.48,132.37) -- (100.11,132.37) -- (100.73,132.38) -- (101.35,132.38) -- (101.98,132.38) -- (102.60,132.38) -- (103.22,132.39) -- (103.85,132.39) -- (104.47,132.39) -- (105.09,132.40) -- (105.72,132.40) -- (106.34,132.40) -- (106.96,132.40) -- (107.59,132.41) -- (108.21,132.41) -- (108.83,132.41) -- (109.46,132.41) -- (110.08,132.42) -- (110.70,132.42) -- (111.33,132.42) -- (111.95,132.43) -- (112.57,132.43) -- (113.20,132.43) -- (113.82,132.43) -- (114.44,132.44) -- (115.07,132.44) -- (115.69,132.44) -- (116.31,132.44) -- (116.94,132.45) -- (117.56,132.45) -- (118.18,132.45) -- (118.81,132.45) -- (119.43,132.46) -- (120.05,132.46) -- (120.67,132.46) -- (121.30,132.47) -- (121.92,132.47) -- (122.54,132.47) -- (123.17,132.47) -- (123.79,132.48) -- (124.41,132.48) -- (125.04,132.48) -- (125.66,132.48) -- (126.28,132.49) -- (126.91,132.49) -- (126.90,131.99) -- (126.89,131.49) -- (126.88,130.99) -- (126.87,130.48) -- (126.86,129.98) -- (126.85,129.48) -- (126.83,128.98) -- (126.82,128.48) -- (126.80,127.98) -- (126.79,127.47) -- (126.77,126.97) -- (126.75,126.47) -- (126.73,125.97) -- (126.70,125.47) -- (126.68,124.97) -- (126.66,124.46) -- (126.63,123.96) -- (126.61,123.46) -- (126.58,122.96) -- (126.55,122.46) -- (126.52,121.96) -- (126.49,121.45) -- (126.45,120.95) -- (126.42,120.45) -- (126.39,119.95) -- (126.35,119.45) -- (126.31,118.95) -- (126.27,118.44) -- (126.23,117.94) -- (126.19,117.44) -- (126.15,116.94) -- (126.11,116.44) -- (126.06,115.94) -- (126.01,115.43) -- (125.97,114.93) -- (125.92,114.43) -- (125.87,113.93) -- (125.82,113.43) -- (125.76,112.93) -- (125.71,112.42) -- (125.65,111.92) -- (125.60,111.42) -- (125.54,110.92) -- (125.48,110.42) -- (125.42,109.92) -- (125.36,109.41) -- (125.29,108.91) -- (125.23,108.41) -- (125.16,107.91) -- (125.10,107.41) -- (125.03,106.91) -- (124.96,106.40) -- (124.89,105.90) -- (124.81,105.40) -- (124.74,104.90) -- (124.66,104.40) -- (124.59,103.90) -- (124.51,103.39) -- (124.43,102.89) -- (124.35,102.39) -- (124.27,101.89) -- (124.18,101.39) -- (124.10,100.89) -- (124.01,100.38) -- (123.92,99.88) -- (123.83,99.38) -- (123.74,98.88) -- (123.65,98.38) -- (123.56,97.88) -- (123.46,97.37) -- (123.36,96.87) -- (123.26,96.37) -- (123.16,95.87) -- (123.06,95.37) -- (122.96,94.87) -- (122.86,94.37) -- (122.75,93.86) -- (122.64,93.36) -- (122.53,92.86) -- (122.42,92.36) -- (122.31,91.86) -- (122.20,91.36) -- (122.08,90.85) -- (121.97,90.35) -- (121.85,89.85) -- (121.73,89.35) -- (121.61,88.85) -- (121.49,88.35) -- (121.36,87.84) -- (121.24,87.34) -- (121.11,86.84) -- (120.98,86.34) -- (120.85,85.84) -- (120.72,85.34) -- (120.59,84.83) -- (120.45,84.33) -- (120.32,83.83) -- (120.18,83.33) -- (120.04,82.83) -- (119.90,82.33) -- (119.75,81.82) -- (119.61,81.32) -- (119.46,80.82) -- (119.31,80.32) -- (119.16,79.82) -- (119.01,79.32) -- (118.86,78.81) -- (118.71,78.31) -- (118.55,77.81) -- (118.39,77.31) -- (118.23,76.81) -- (118.07,76.31) -- (117.91,75.80) -- (117.74,75.30) -- (117.58,74.80) -- (117.41,74.30) -- (117.24,73.80) -- (117.07,73.30) -- (116.90,72.79) -- (116.72,72.29) -- (116.55,71.79) -- (116.37,71.29) -- (116.19,70.79) -- (116.01,70.29) -- (115.82,69.78) -- (115.64,69.28) -- (115.45,68.78) -- (115.26,68.28) -- (115.07,67.78) -- (114.88,67.28) -- (114.69,66.77) -- (114.49,66.27) -- (114.29,65.77) -- (114.09,65.27) -- (113.89,64.77) -- (113.69,64.27) -- (113.49,63.76) -- (113.28,63.26) -- (113.07,62.76) -- (112.86,62.26) -- (112.65,61.76) -- (112.44,61.26) -- (112.22,60.75) -- (112.00,60.25) -- (111.78,59.75) -- (111.56,59.25) -- (111.34,58.75) -- (111.11,58.25) -- (110.89,57.75) -- (110.66,57.24) -- (110.43,56.74) -- (110.20,56.24) -- (109.96,55.74) -- (109.73,55.24) -- (109.49,54.74) -- (109.25,54.23) -- (109.01,53.73) -- (108.76,53.23) -- (108.52,52.73) -- (108.27,52.23) -- (108.02,51.73) -- (107.77,51.22) -- (107.52,50.72) -- (107.26,50.22) -- (107.01,49.72) -- (106.75,49.22) -- (106.49,48.72) -- (106.22,48.21) -- (105.96,47.71) -- (105.69,47.21) -- (105.42,46.71) -- (105.15,46.21) -- (104.88,45.71) -- (104.60,45.20) -- (104.33,44.70) -- (104.05,44.20) -- (103.77,43.70) -- (103.48,43.20) -- (103.20,42.70) -- (102.91,42.19) -- (102.62,41.69) -- (102.33,41.19) -- (102.04,40.69) -- (101.74,40.19) -- (101.45,39.69) -- (101.15,39.18) -- (100.85,38.68) -- (100.54,38.18) -- (100.24,37.68) -- (99.93,37.18) -- (99.62,36.68) -- (99.31,36.17) -- (99.00,35.67) -- (98.68,35.17) -- (98.36,34.67) -- (98.04,34.17) -- (97.72,33.67) -- (97.40,33.16) -- (97.07,32.66) -- (96.74,32.16) -- (96.41,31.66) -- (96.08,31.16) -- (95.74,30.66) -- (95.41,30.15) -- (95.07,29.65) -- (94.73,29.15) -- (94.38,28.65) -- (94.04,28.15) -- (93.69,27.65) -- (93.34,27.14) -- (92.99,26.64) -- (92.63,26.14) -- (92.28,25.64) -- (91.92,25.14) -- (91.56,24.64) -- cycle;  % the meridians and the equator as one outline, the corners mitred
\draw[line width=1.07pt,line join=round] (61.32,80.62) -- (61.83,80.40) -- (62.33,80.19) -- (62.83,79.97) -- (63.33,79.76) -- (63.83,79.55) -- (64.33,79.35) -- (64.83,79.14) -- (65.33,78.94) -- (65.83,78.74) -- (66.34,78.54) -- (66.84,78.34) -- (67.34,78.15) -- (67.84,77.95) -- (68.34,77.76) -- (68.84,77.57) -- (69.34,77.38) -- (69.84,77.20) -- (70.34,77.01) -- (70.84,76.83) -- (71.35,76.65) -- (71.85,76.47) -- (72.35,76.30) -- (72.85,76.12) -- (73.35,75.95) -- (73.85,75.78) -- (74.35,75.61) -- (74.85,75.44) -- (75.35,75.28) -- (75.85,75.11) -- (76.36,74.95) -- (76.86,74.79) -- (77.36,74.64) -- (77.86,74.48) -- (78.36,74.33) -- (78.86,74.17) -- (79.36,74.02) -- (79.86,73.88) -- (80.36,73.73) -- (80.87,73.58) -- (81.37,73.44) -- (81.87,73.30) -- (82.37,73.16) -- (82.87,73.03) -- (83.37,72.89) -- (83.87,72.76) -- (84.37,72.63) -- (84.87,72.50) -- (85.37,72.37) -- (85.88,72.24) -- (86.38,72.12) -- (86.88,72.00) -- (87.38,71.88) -- (87.88,71.76) -- (88.38,71.64) -- (88.88,71.53) -- (89.38,71.41) -- (89.88,71.30) -- (90.38,71.19) -- (90.89,71.09) -- (91.39,70.98) -- (91.89,70.88) -- (92.39,70.78) -- (92.89,70.68) -- (93.39,70.58) -- (93.89,70.48) -- (94.39,70.39) -- (94.89,70.30) -- (95.39,70.21) -- (95.90,70.12) -- (96.40,70.03) -- (96.90,69.95) -- (97.40,69.86) -- (97.90,69.78) -- (98.40,69.70) -- (98.90,69.63) -- (99.40,69.55) -- (99.90,69.48) -- (100.41,69.41) -- (100.91,69.34) -- (101.41,69.27) -- (101.91,69.20) -- (102.41,69.14) -- (102.91,69.07) -- (103.41,69.01) -- (103.91,68.95) -- (104.41,68.90) -- (104.91,68.84) -- (105.42,68.79) -- (105.92,68.74) -- (106.42,68.69) -- (106.92,68.64) -- (107.42,68.59) -- (107.92,68.55) -- (108.42,68.51) -- (108.92,68.47) -- (109.42,68.43) -- (109.92,68.39) -- (110.43,68.36) -- (110.93,68.32) -- (111.43,68.29) -- (111.93,68.26) -- (112.43,68.23);  % the arc CA
\draw[line width=0.84pt,line join=round] (55.13,107.51) -- (55.63,107.03) -- (56.13,106.55) -- (56.63,106.07) -- (57.13,105.60) -- (57.63,105.13) -- (58.14,104.66) -- (58.64,104.19) -- (59.14,103.73) -- (59.64,103.27) -- (60.14,102.82) -- (60.65,102.37) -- (61.15,101.92) -- (61.65,101.47) -- (62.15,101.03) -- (62.65,100.59) -- (63.16,100.15) -- (63.66,99.71) -- (64.16,99.28) -- (64.66,98.85) -- (65.16,98.43) -- (65.67,98.01) -- (66.17,97.59) -- (66.67,97.17) -- (67.17,96.75) -- (67.67,96.34) -- (68.18,95.93) -- (68.68,95.53) -- (69.18,95.13) -- (69.68,94.73) -- (70.18,94.33) -- (70.69,93.93) -- (71.19,93.54) -- (71.69,93.15) -- (72.19,92.77) -- (72.69,92.38) -- (73.20,92.00) -- (73.70,91.63) -- (74.20,91.25) -- (74.70,90.88) -- (75.20,90.51) -- (75.71,90.14) -- (76.21,89.78) -- (76.71,89.42) -- (77.21,89.06) -- (77.71,88.70) -- (78.22,88.35) -- (78.72,87.99) -- (79.22,87.65) -- (79.72,87.30) -- (80.22,86.96) -- (80.72,86.61) -- (81.23,86.28) -- (81.73,85.94) -- (82.23,85.61) -- (82.73,85.28) -- (83.23,84.95) -- (83.74,84.62) -- (84.24,84.30) -- (84.74,83.98) -- (85.24,83.66) -- (85.74,83.34) -- (86.25,83.03) -- (86.75,82.72) -- (87.25,82.41) -- (87.75,82.10) -- (88.25,81.80) -- (88.76,81.49) -- (89.26,81.19) -- (89.76,80.90) -- (90.26,80.60) -- (90.76,80.31) -- (91.27,80.02) -- (91.77,79.73) -- (92.27,79.44) -- (92.77,79.16) -- (93.27,78.88) -- (93.78,78.60) -- (94.28,78.32) -- (94.78,78.05) -- (95.28,77.78) -- (95.78,77.51) -- (96.29,77.24) -- (96.79,76.97) -- (97.29,76.71) -- (97.79,76.45) -- (98.29,76.19) -- (98.80,75.93) -- (99.30,75.67) -- (99.80,75.42) -- (100.30,75.17) -- (100.80,74.92) -- (101.31,74.67) -- (101.81,74.43) -- (102.31,74.19) -- (102.81,73.95) -- (103.31,73.71) -- (103.81,73.47) -- (104.32,73.23) -- (104.82,73.00) -- (105.32,72.77) -- (105.82,72.54) -- (106.32,72.31) -- (106.83,72.09) -- (107.33,71.87) -- (107.83,71.64) -- (108.33,71.42) -- (108.83,71.21) -- (109.34,70.99) -- (109.84,70.78) -- (110.34,70.56) -- (110.84,70.35) -- (111.34,70.15) -- (111.85,69.94) -- (112.35,69.73) -- (112.85,69.53) -- (113.35,69.33) -- (113.85,69.13) -- (114.36,68.93) -- (114.86,68.73) -- (115.36,68.54);  % the arc BA
\draw[line width=1.31pt,line join=round,line cap=round] (123.32,74.04) -- (123.50,74.46) -- (123.74,74.78) -- (124.01,75.12) -- (124.31,75.42) -- (124.61,75.77) -- (124.86,76.10) -- (125.12,76.52) -- (125.31,76.91) -- (125.49,77.33) -- (125.65,77.70) -- (125.80,78.12) -- (125.95,78.50) -- (126.06,78.94) -- (126.18,79.35) -- (126.27,79.76) -- (126.36,80.16) -- (126.43,80.56) -- (126.49,80.95) -- (126.56,81.42) -- (126.62,81.86) -- (126.66,82.26) -- (126.70,82.69) -- (126.73,83.16) -- (126.76,83.63) -- (126.78,84.04) -- (126.80,84.50) -- (126.80,84.94) -- (126.80,85.35) -- (126.80,85.76) -- (126.80,86.24) -- (126.82,86.70) -- (126.85,87.12) -- (126.90,87.59) -- (126.92,88.02) -- (126.92,88.44) -- (126.92,88.84) -- (126.92,89.24) -- (126.94,89.70) -- (126.96,90.12) -- (127.00,90.59) -- (127.02,91.02) -- (127.04,91.44) -- (127.06,91.84) -- (127.11,92.24) -- (127.19,92.70) -- (127.29,93.12) -- (127.38,93.59) -- (127.46,94.02) -- (127.56,94.44) -- (127.67,94.84) -- (127.80,95.24) -- (127.93,95.70) -- (128.03,96.12) -- (128.13,96.59) -- (128.26,97.02) -- (128.51,97.44) -- (128.80,97.76) -- (129.21,98.08) -- (129.58,98.33) -- (129.96,98.56) -- (130.34,98.78) -- (130.75,99.04) -- (131.14,99.34) -- (131.37,99.68) -- (131.44,100.10) -- (131.33,100.52) -- (131.25,100.99) -- (131.21,101.41) -- (131.18,101.87) -- (131.15,102.34) -- (131.12,102.77) -- (131.09,103.18) -- (131.09,103.61) -- (131.11,104.08) -- (131.12,104.48) -- (131.14,104.95) -- (131.19,105.42) -- (131.22,105.86) -- (131.25,106.26) -- (131.29,106.69) -- (131.34,107.16) -- (131.38,107.63) -- (131.43,108.04) -- (131.50,108.50) -- (131.57,108.94) -- (131.62,109.35) -- (131.70,109.76) -- (131.76,110.16) -- (131.82,110.63) -- (131.89,111.10) -- (131.96,111.54) -- (132.06,111.94) -- (132.12,112.34) -- (132.20,112.74) -- (132.27,113.18) -- (132.33,113.63) -- (132.39,114.02) -- (132.48,114.46) -- (132.58,114.87) -- (132.67,115.34) -- (132.74,115.74) -- (132.84,116.18) -- (132.93,116.63) -- (133.00,117.02) -- (133.06,117.46) -- (133.10,117.87) -- (133.16,118.34) -- (133.19,118.81) -- (133.18,119.26) -- (133.12,119.70) -- (133.02,120.10) -- (132.94,120.54) -- (132.86,120.94) -- (132.78,121.34) -- (132.69,121.74) -- (132.58,122.18) -- (132.43,122.63) -- (132.24,123.02) -- (132.02,123.46) -- (131.79,123.87) -- (131.60,124.26) -- (131.42,124.62) -- (131.36,125.04) -- (131.36,125.10);  % the brace of phi' (the latitude of A)
\draw[line width=1.31pt,line join=round,line cap=round] (52.64,110.46) -- (52.40,110.82) -- (52.20,111.24) -- (51.99,111.62) -- (51.79,112.02) -- (51.62,112.43) -- (51.48,112.88) -- (51.42,113.34) -- (51.39,113.78) -- (51.42,114.24) -- (51.49,114.70) -- (51.58,115.10) -- (51.68,115.51) -- (51.78,115.95) -- (51.86,116.41) -- (51.95,116.86) -- (52.00,117.31) -- (51.95,117.79) -- (51.85,118.26) -- (51.75,118.67) -- (51.63,119.10) -- (51.48,119.48) -- (51.31,119.86) -- (51.12,120.24) -- (50.91,120.62) -- (50.66,121.02) -- (50.43,121.34) -- (50.14,121.67) -- (49.85,122.02) -- (49.64,122.41) -- (49.60,122.86) -- (49.72,123.31) -- (49.84,123.70) -- (49.89,124.18) -- (49.87,124.59) -- (49.83,125.02) -- (49.81,125.48) -- (49.77,125.94) -- (49.69,126.38) -- (49.61,126.79) -- (49.51,127.26) -- (49.42,127.67) -- (49.34,128.10) -- (49.32,128.56) -- (49.33,129.02) -- (49.35,129.46) -- (49.38,129.87) -- (49.44,130.34) -- (49.51,130.74) -- (49.67,131.18) -- (49.91,131.56) -- (50.18,131.86) -- (50.54,132.24) -- (50.84,132.54);  % the brace of phi (the latitude of B)
\node at (89.65,16.43) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.25pt}{8.55pt}{P}};
\node at (122.03,65.57) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{7.29pt}{8.89pt}{A}};
\node at (52.86,78.83) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{6.78pt}{8.90pt}{C}};
\node at (46.88,108.29) {\normalfont\fontsize{11}{11}\bfseries\itshape\selectfont \resizebox{8.06pt}{7.94pt}{B}};
\node at (89.21,43.30) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{19.55pt}{10.46pt}{λ−λ′}};
\node at (140.16,97.75) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{9.50pt}{14.95pt}{φ′}};
\node at (40.39,125.43) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{6.89pt}{7.53pt}{φ}};
\node at (86.80,141.79) {\normalfont\fontsize{11}{11}\itshape\selectfont \resizebox{!}{8.01pt}{equator}};
\end{tikzpicture}}

The error arising from al-Battānī's cruder rule reaches only 1°–2° in Syria and Mesopotamia.

\LCenter{\textbf{Addenda et emendanda (additions and corrections) to the second volume}}

P. 5, last line: for \emph{28} read \emph{23}.

22, column of the sun, at no. 10: for \emph{25″} of the codex read \emph{24″}.

22, column of the node, at no. 21: for \emph{45″} of the codex read \emph{44″}.

23, column of the sun, at no. 3: for \emph{25″} of the codex read \emph{24″}.

23, column of the anomaly, last line but one: for \emph{13″} read \emph{14″}.

31, 10: for \emph{monsis} read \emph{mensis}.

32, column of the days, at no. 4 for \emph{50″} read \emph{40″}; — at no. 11 for \emph{29″} read \emph{39″}; — at no. 19 for \emph{13″} read \emph{23″}.

\Nal{XXVIII}32, 3rd line from the end: for \emph{191° 16′} and \emph{348° 44′} read \emph{190° 56′} and \emph{349° 4′}\footnote{The print has \emph{348° 44″}, \emph{190° 56″} and \emph{349° 4″}; the like correction to p. 88, on p. XXIX, has minutes.}.

35, no. 72, latitude: for \emph{37°} of the codex read \emph{36°} (cf. vol. II, p. 215).

35, note on no. 77: I had said, on the authority of H. Rawlinson, Ch. Schefer and V. Žukovsky, that the city of \emph{Marw al-rūdh} is the one that is today Marwčūq or Marūčāq (in the Persian writers \AR{مروچق} and \AR{مروچاق}). But de Goeje, Tomaschek, Yate and above all V. Barthold\PrNote{1}{XXVIII}{\emph{Merverrud}, in Zapiski vostočnago otdjelenija Imperatorskago Russkago archeologičeskago Obščestva, vol. XIV, 1902, pp. 28–32.} have shown with excellent arguments that Marw al-rūdh stood at the place now called Bālā Murghāb. — Where Marwčūq now is there probably once stood \emph{Qaṣr Ibn Aḥnaf}, which al-Muqaddasī places 5 parasangs (29.6 km) from Marw al-rūdh; see G. Le Strange, \emph{Description of Persia and Mesopotamia in the year 1340 A. D. from the Nuzhat-ul-Ḳulūb of Ḥamd-Allah Mustawfī} (Journal of the R. Asiatic Society, London 1902, p. 757).

35, note on no. 80: That \emph{Binkat} (today \emph{Tāshkend}), the capital of the region of al-Shāsh, corresponds to the \Gr{Λίϑινος πύργος} of the ancients is an error of al-Bīrūnī, \emph{India}, p. 149 of the text (I, 298 of the translation), who was misled by the Turkish name \emph{Tāshkend} meaning «stone city», and the Greek «stone tower». In 1888 W. Tomaschek thought that \Gr{Λίϑινος πύργος} was the place now called \emph{Ūlūgh-čat}, west of the city of Kāshghar, on the river Qyzyl-ṣū or Kāshghar-daryā; but J. Marquart, \emph{Ērānśahr nach der Geographie des Ps. Moses Xorenacʿi}, Berlin 1901 (Abhand. d. kgl. Ges. d. Wiss. zu Göttingen, philol.-hist. Kl., N. F. Bd. III, nr. 2), p. 155, has shown that it stood near \emph{Khotan} (\AR{ختن}) or \emph{Ilči}, 80° E of Greenwich, in the valley of the river Tarīm.

38–53: For small corrections drawn with the help of the \emph{Spanish} version, see vol. II, pp. 216–17.

39, l. 3 of note 114: for \emph{sud} read \emph{sed}.

40, note on no. 137: for \emph{al-Matkh} read \emph{al-Maṭkh}.

41, note on no. 150: for \emph{1835} read \emph{1836}.

41, note on no. 152: for \emph{37° 53′} read \emph{36° 53′}.

41, note on no. 155: for \emph{appellata} read \emph{appellatam}.

44, note on no. 189: More exactly, \emph{al-Daybul} was a little west of present-day Karāčī, two parasangs from the western mouth of the river Mihrān or Indus, which is now called the Pittī mouth, near the later village of Lāhurī or Lārī-bandar: see Tomaschek, \emph{Topographische Erläuterung der Küstenfahrt Nearchs} (Sitzsber. d. phil.-hist. Klasse d. k. Ak. d. Wiss. zu Wien, vol. CXXI, 1890), pp. 5 and 8 ff.; Marquart, \emph{Ērānśahr}, p. 45.

45, note on no. 199: The form \emph{Qiṭisfān} agrees neither with the Talmudic \emph{Aqṭēsifōn}, nor with the Syriac \emph{Qṭīsfūn}, nor with those that the Arabic-Nestorian writers use (\AR{قطيسفون} in Maris, Amri et Slibae, \emph{de Patriarchis Nestorianorum commentaria ed. H. Gismondi}, Rome 1896–1899, part I, Mārī, pp. 3 and 5 of the text; \AR{اقطسفون} ibid., part II, ʿAmr and Ṣalībā, p. 8 of the text). — The form \emph{Ṭaysafūn} is also in al-Dimashqī, p. 251.

47, note on no. 213: Another example of the form \emph{Asdūd} I find in a passage drawn from Hebrew sources in Ḥamza al-Iṣfahānī, \emph{Annales}, p. 91, l. 3 from the end (from a book that he says was composed by Finḥās ibn Ṭāṭā al-ʿIbrānī).

48, note on no. 219: for \emph{V, 15, 1} read \emph{V, 15, 2}: an error in the index of Nobbe's edition.

49, note on no. 230: for \emph{VI, 7, 4} read \emph{VI, 7, 5}; an error in the index of Nobbe's edition.

49, note on no. 231: \Gr{Σήρα μητρόπολις} was a little south and west of the city of Ho-nan-fu, that is, Lo-yang, the capital of the second Han dynasty (AD 25–220); see Marquart, p. 155.

50, no. 238: in the longitude, for \emph{81°} read \emph{82°}.

\Nal{XXIX}51, note on no. 239: Cf. now also de Goeje, \emph{Mémoire sur les migrations des Tsiganes à travers l'Asie}, Leiden 1903, pp. 9–12 and 62–63.

52, note on no. 248: \emph{al-Nīrūn} is now Ḥaydarābād (in the province of Sindh), which the inhabitants still call Nērūn-kōt, on the left bank of the Indus; see Marquart, pp. 188–89.

60, in the title: for \AR{جزءً} and \AR{وعرف} read \AR{جزءًا} and \AR{يعرف}.

71, last line, col. V: for the codex's \emph{13° 33′} read \emph{13° 34′}.

79, at nos. 35–37: the numbers of the equation of the moon, faulty in the codex, are to be restored thus: 2° 40′ \emph{52″} (\AR{نب} for \AR{يب} 12″), 2° \emph{44′ 57″} (\AR{مد نز} for \emph{45′ 17″} \AR{مه يز}), 2° 49′ \emph{22″} (for \emph{42″}).

87: in the third (lower) little table some things are to be corrected, as I indicated in vol. II, p. 230.

88: in the limits of the eclipses of the sun, as I pointed out in vol. II, pp. 209 and 231, for \AR{قضا يو} \emph{191° 16′} and \AR{سمح مد} \emph{348° 44′} read \AR{قض نو} \emph{190° 56′} and \AR{سمط د} 349° 4′.

89, at no. 18: in the far portion, for \emph{1′ 22″} read \emph{1′ 42″}. — In the title read \AR{جدول التقويم}.

95, in the title: for the codex's \AR{يو لب} \emph{16° 32′} read \AR{يو لط} \emph{16° 39′}.

96, in the title: for the codex's \AR{كد} \emph{24°} read \AR{كد ه} \emph{24° 5′}.

97: parallax in longitude at 2$^{\text{h}}$ of Cancer after culmination, for the codex's \emph{21′} read \emph{22′}.

101, in the title: for the codex's \AR{مح يج} \emph{48° 13′} read \AR{مح نج} \emph{48° 53′}.

116, last line: the equation of the anomaly and of the center, for the codex's \emph{5° 14′} \AR{يد} read \emph{5° 15′} \AR{يه}.

117, 1: the equation of the anomaly and of the center, for the codex's \emph{5° 14′} read \emph{5° 15′}.

142–143: some things are to be corrected according to vol. II, p. 269, ll. 1–3.

144–177: always consult the supplements in vol. II, pp. 278–83; and further the corrections at no. 3 of Ursa Minor, 15 and 16 of Sagittarius, 2 of Orion, 20 (read 22) of Centaurus, 3 (read 4) of Piscis Austrinus.

182, note on no. 40: for \emph{59′} and \emph{39′} read \emph{59°} and \emph{39°}.

194: Ptolemy Lagus is called \emph{Baṭlīmūs ibn Lāghūs} by Ibn al-Athīr, Cairo ed., I, 126; by Abū l-Fidāʾ, \emph{Annales}, Constantinople ed., I, 62 (= \emph{Historia anteislamica}, ed. Fleischer, p. 104), «\emph{Baṭlamyūs Sūtīr} (\Gr{σωτήρ}; the eds. \AR{سشون}) \emph{ibn Lāghūs}, who was also called \emph{al-Manṭiqī}»\footnote{\emph{Al-manṭiqī}, «the logician».}.

194–195: The name \emph{Māmā} is given short vowels in Syriac (\RtoL{\Wd{SY}{ܡܰܡܰܐ}}) by Payne-Smith in his \emph{Thesaurus}; but, as it seems, he follows Assemani's choice, for the texts he adduces have no vowels. The passage quoted from Bar ʿAlī I do not find in G. Hoffmann's edition. Short vowels (\RtoL{\Wd{SY}{ܡܰܡܰܐ}} and \RtoL{\Wd{SY}{ܡܰܡܰܐܝܰܐ}}) are also given by M. Lidzbarski, \emph{Ephemeris für semitische Epigraphik}, vol. I, 1900–01, pp. 76 and 96, evidently relying on Payne-Smith. — I have put \emph{long} vowels, which not only that most expert judge Abū l-Faraj or Barhebraeus shows\PrNote{1}{XXIX}{See the Arabic passage quoted in vol. II, p. 195, ll. 1–2, and the \emph{Chronicon Syriacum}, ed. Bruns and Kirsch, p. 60 of the text, 57 of the translation: \RtoL{\Wd{SY}{ܐܠܟܣܢܕܪܘܣ} \Wd{SY}{ܩܣܪ} \Wd{SY}{ܒܪ} \Wd{SY}{ܡܐܡܐ}}.}\footnote{The Syriac in the footnote: «Alexander Caesar, son of Māmā».}, but which the genuine tradition preserved in the Arabic proper names \emph{Māmāy} and \emph{Māmāya} also demands (on which cf. also M. Hartmann, Deutsche Litteraturzeitung, 1901, no. 17, cols. 1046–47).

195: The genuine form of the name, \emph{Daqyūs}, occurs in medieval traditions about some cities of north-western Africa\PrNote{2}{XXIX}{On these traditions cf. R. Basset, \emph{Notes de lexicographie berbère: le dialecte des Beni Menacer}, in Journ. Asiatique, 8th series, vol. IV, 1884, pp. 523–24 n.; A. Mouliéras, \emph{Le Maroc inconnu}, Oran–Paris 1895–99, vol. I, p. 89 (on the city of Bādis or Velez de la Gomera).} that are said to have been built by the emperor Decius or once inhabited by the Seven Sleepers; besides Basset, loc. cit., cf. al-ʿAyyāshī, \emph{Riḥla}, Fez 1316 H, vol. I, p. 92, on the city of Lebda (or Leptis Magna), and II, 406–07, on the city of Daqyūs\PrNote{3}{XXIX}{\emph{Taqiyūs} in the older Arab writers (al-Yaʿqūbī, al-Muqaddasī, Yāqūt, the author of the book \emph{al-bayān al-mughrib}, al-Idrīsī, Ibn Khaldūn; yet \emph{Daqyūs} in ʿAbd al-Wāḥid al-Marrākushī); today \emph{Daqāsh}, or, as it is commonly pronounced, \emph{Dgāsh} (on French maps \emph{Deguèche}), about 2 km from the northern shore of the Shaṭṭ al-Jerīd, 11 km NE of the town of Tūzer, 8 km ESE of al-Ḥāmma. The present form of the name already occurs in al-Dimashqī, whose editor, not recognizing the place, wrongly printed \AR{دقاس} in the text, p. 238, and «Deqàs» in the translation, p. 337. In al-Shammākhī (d. 928 H, AD 1522), \emph{Kitāb al-siyar}, [Cairo 1301], p. 386, l. 9, \emph{Taqyūs}. — Al-ʿAyyāshī died in the month of Dhū l-Qaʿda of the year 1090 H (December 1679).}. \Nal{XXX}A tribe called Daqyūs still lives together with the tribe of the Benī Mnāṣer near Shershāl (Cherchel); and finally in the Algerian territory Daqyūs exists as a man's name, recorded («Dekious \AR{دقيوس}») in the \emph{Vocabulaire destiné à fixer la transcription en français des noms des indigènes}, Algiers 1891, p. 118.

195–197: That the \emph{emperor Heraclius} was confused with the mythical \emph{Hercules} I now hold for certain. A Syriac text of the eighth century AD\PrNote{1}{XXX}{In P. Lagarde, \emph{Analecta Syriaca}, Leipzig 1858, p. 201, l. 23.}, which I. Guidi supplied to me, tells how «Hercules, a wise man» (\emph{heraqlīs gabrā ḥkīmā}) discovered purple. — The Arabic tale of the \emph{Sibyl}, daughter of Hercules or of Heraclius, is translated into French by R. Basset, \emph{Les apocryphes éthiopiens}, fasc. X (Paris 1900), pp. 41 ff., who also translated the \emph{Ethiopic} recension, ibid., pp. 27–40 («Sabēllā, daughter of Ḥĕrqāl, {\Wd{ET}{ሰቤላ} \Wd{ET}{፡} \Wd{ET}{ወለተ} \Wd{ET}{፡} \Wd{ET}{ሕርቃል}}, head of the wise men of the city of Ēfēson»). — In a strange way al-Shahrastānī\PrNote{2}{XXX}{Ed. Cureton, pp. 296–97 (transl. Haarbrücker, II, 137–38); Cairo ed. 1317–21 H, vol. III, pp. 15–16 (in the margin of Ibn Ḥazm).} uses \emph{Hiraql al-ḥakīm} to designate the philosopher \emph{Heraclitus}, whose doctrines he sets out.

The legendary tale of Heraclius and his dream that Marracci adduces occurs also in another work of the same Ibn Taymiyya, published very recently (\emph{al-jawāb al-ṣaḥīḥ li man baddal dīn al-Masīḥ}, Cairo 1323 H, AD 1905, vol. I, pp. 97–98).

201–202: The Latin names of all the months occur here and there in Ibn Jubayr, ed. Wright (Leiden 1852), agreeing exactly with the names in the Escorial codex (except \emph{shutanbar}). — See further Muḥammad ibn al-Ṭayyib al-ʿAlamī, cited by me in vol. II, p. 315.

218, n. 2: the more recent explorations of the ruins of Qalʿat Banī Ḥammād are also set out briefly by G. Marçais, \emph{Revue de l'art musulman en Berbérie} (Revue Africaine, 1906, pp. 412–14).

234, 6: delete the words \emph{nomina intra minimum circulum omittens} (omitting the names within the smallest circle). For they are there, though not a little corrupted. — L. 8: read \AR{قاطاعرقا}.

235, n. 1, l. 3: read \emph{sapientis}.

291, 14: for \emph{haec quantitates} read \emph{hae quantitates}.

312, 24: for \Gr{ζοδιακῷ} read \Gr{ζωδιακῷ}.

338, 6: for \emph{und} read \emph{and}.

\LCenter{\textbf{Emendanda (corrections) to the third volume}}

P. \AR{٢١}\footnote{The pages of Part III, the Arabic text, are numbered in Arabic figures; those cited here are 21, 26, 28, 35, 42, 73, 83, 95, 112, 137, 161, 181, 189, 191, 198, 202, 210, 212, 213, 215, 217, 224, 228, 229, 230, 231, 251 and 264.}, l. 22: perhaps read \AR{السّٰنَوِيّ} = \AR{السَّانَوِيّ}. — \AR{٢٦}, 18: read \AR{الأَنْدَلُس}. — \AR{٢٨}, 12: read \AR{اوقيانس}. — \AR{٣٥}, n. 3: read \emph{addidi ex coniectura} (I have added by conjecture). — \AR{٤٢}, 15: read \AR{المُعْوَجَّة}. — \AR{٧٣}, 12: read \AR{كب} (codex \AR{كه}) \AR{لط كز} (cf. vol. I, 48). — \AR{٨٣}, 7: read \AR{صار ]مركزُه[ مركزَ فلــك البروج} (cf. I, 54, n. 11). \Nal{XXXI}— \AR{٩٥}, 16: read \AR{يكون بقدر ]وتــر[ تعديله الاوسط} (cf. II, p. XX). — \AR{١١٢}, 4: read \AR{حِدَته}. — \AR{١٣٧}, 1: for \AR{القمر} read \AR{سمت القمر}. — \AR{١٦١}, 3: for \AR{الشمس} read \AR{القمر} (cf. I, 106, n. 5). — \AR{١٨١}, 18: read \AR{المتأَخرون}. — \AR{١٨٩}, 7: after \AR{الفرغ المؤَخّر} insert \AR{والرِّشَاء}. — \AR{١٩١}, 3: read \AR{او نحوه} (cf. I, 127, n. 3). — \AR{١٩٨}, 5: read \AR{وفي الاقاليم} (cf. I, 132, n. 3). — \AR{٢٠٢}, 4: as I pointed out in vol. I, p. 316, n. 3, some words have undoubtedly dropped out after \AR{الذي وصفت لك} in the codex and in Plato, to be restored roughly in this way: \AR{فما كان ٱضربه في ازمان ساعات الجزء التالي}. — \AR{٢١٠}, 2: for \AR{فوصفنا} put, as the codex has, \AR{واتينا على كلّ ما يحتاج ان يقـدَّم ذكرُهُ بقدر الطاقة فنرى ان نختم في هذا الموضع بوصفنا} (cf. vol. I, p. 321). — \AR{٢١٢}, 13: for the codex's \AR{نحيز . . . حيزًا} read \AR{نحُزّ . . . حَزًّا} (as rightly at \AR{٢١٢}, 20 and \AR{٢١٣}, 10). — \AR{٢١٧}, 10: read \AR{خيط الشاقول} (cf. \AR{٢١٥}, 12). — \AR{٢٢٤}, 11: read \AR{تسيير} (codex \AR{تسير}). — \AR{٢٢٨}, in the title: probably read \AR{تاريخ} (cf. II, 191). — \AR{٢٢٩}, 4, col. I: read \AR{ارنبا} (cf. II, 194). — \AR{٢٣٠}, 8, col. II, and \AR{٢٣١}, 6: probably read \AR{صاحب العـــرف} (cf. II, 195–197 and XXX). — \AR{٢٣١}, 3 from the end: read \AR{الشُّورَى}. — \AR{٢٥١}, in the second star of Auriga: for \AR{العيوق} read \AR{العنز}. — \AR{٢٦٤}, n. 2: for \AR{ذراع} read \AR{عضد}\footnote{The readings in English: p. 73, 22 (codex 25) 39 27; p. 83, «[its center] has come to be the center of the sphere of the signs»; p. 95, «is as much as [the \emph{watar} of] its mean equation» (cf. «sinus» in the correction to vol. I, p. 64, on p. XX); p. 137, «the azimuth of the moon» for «the moon»; p. 161, «the moon» for «the sun»; p. 181, «the later [astronomers]»; p. 189, after \emph{al-fargh al-muʾakhkhar} insert «and \emph{al-rishāʾ}», the last two lunar mansions; p. 191, «or thereabouts»; p. 198, «and in the climes»; p. 202, after «which I have described to you», «and whatever it comes to, multiply it by the times of the hours of the following degree»; p. 210, for «and we described» put «and we have dealt, as far as we were able, with everything that has to be mentioned first; so we think it right to close at this point with our description»; p. 212, «we cut a notch»; p. 217, «the plumb line»; p. 224, \emph{tasyīr}, «direction» (the astrological progression); p. 228, «era»; p. 251, for \emph{al-ʿayyūq} (Capella) «\emph{al-ʿanz}», «the she-goat», Ptolemy's \Gr{Αἴξ}; p. 264, for «forearm» «upper arm».}.

\clearpage\PartTwo\NalPart{tno}{Nallino’s notes under the tables}{Nallino\9040\031s notes under the tables}\setcounter{footnote}{0}\NHead{tno-places}{On pp. 33–54: the geographical tables}{On pp. 33\9040\02354: the geographical tables}

{\small\noindent The number of a note opens its row in the \Go{en-tab-geography}{English table}. After a Greek name stand the book, chapter and section of Ptolemy’s \emph{Geography}, with his longitude and latitude. Nallino’s remarks on these tables as a whole are on \Go{en-T09}{pp.~210–220}, and his later corrections on \Go{en-nII.XXVIII}{pp.~XXVIII–XXIX} and \Go{en-nII.215}{pp.~215–217}.\par}\medskip

\TnNote{\TnKey{en-tn-p1}}{\TnPage{33}\Go{en-row-p1}{1}}{\PrNote{1}{33}{First read the general remarks on these geographical tables at the end of all the tables.} Latitude: the codex has \AR{يح} 18° for \AR{نح} 58° (already corrected by Lelewel).}

\TnNote{\TnKey{en-tn-p3}}{\Go{en-row-p3}{3}}{Perhaps \AR{على} «above» is an error for \AR{من} «from», or for \AR{وهي} «which is» (cf. nos.~4 and 5): \emph{al-Andalus} is the Arabic name for Spain.}

\TnNote{\TnKey{en-tn-p6}}{\Go{en-row-p6}{6}}{Longitude: the codex has \AR{يج} 13° for \AR{يح} 18° (corrected by Lelewel).}

\TnNote{\TnKey{en-tn-p12}}{\Go{en-row-p12}{12}}{Longitude: the codex has \AR{لد} 34° for \AR{لو} 36°.}

\TnNote{\TnKey{en-tn-p15}\TnKey{en-tn-p16}}{\Go{en-row-p15}{15} and \Go{en-row-p16}{16}}{Ptolemy’s table of provinces distinguishes «Illyria, which is also called Dalmatia» (\Gr{Ἰλλυρὶς ἡ καὶ Δαλματία}) from \Gr{Λιβουρνία}.}

\TnNote{\TnKey{en-tn-p21}}{\Go{en-row-p21}{21}}{Longitude: the codex has \AR{لز} 37° for \AR{ٮز} = \AR{نز} 57°.}

\TnNote{\TnKey{en-tn-p22}}{\Go{en-row-p22}{22}}{Latitude: the codex has \AR{لح} 38° for \AR{مح} 48° (corrected by Lelewel). — I cannot explain the word \AR{بارالاس}; perhaps \emph{bārālyās} = \Gr{παραλία} «coastal region»; cf. Ptolemy’s \emph{Geographia} III, 6, 1: \Gr{Ἡ Ταυρικὴ Χερσόνησος περιορίζεται} ..... \Gr{ταῖς τοῦ τε Πόντου καὶ τοῦ Κιμμερίου Βοσπόρου} ..... \Gr{παραλίοις}.}

\TnNote{\TnKey{en-tn-p27}}{\Go{en-row-p27}{27}}{For the codex’s \AR{ماقى} I read \AR{ما في} «what is in»; but it may be a corruption of the word \AR{ثراقي} \emph{Tharāqī} = \Gr{Θρακία}.}

\TnNote{\TnKey{en-tn-p28}}{\Go{en-row-p28}{28}}{The words \AR{اطربز ماليقه} are undoubtedly corrupt; I cannot restore them.}

\TnNote{\TnKey{en-tn-p34}}{\TnPage{34}\Go{en-row-p34}{34}}{The codex has \AR{طرنقى}, but clearly one should read \AR{قريطى} (\emph{Qirīṭī} = \Gr{Κρήτη}). The Arabs usually call the island \emph{Aqrīṭish}; so does al-Battānī himself on p.~27, line 6 of the Arabic text.}

\TnNote{\TnKey{en-tn-p35}}{\Go{en-row-p35}{35}}{Ṭanja is the Arabic name of the city we call \emph{Tangier}.}

\TnNote{\TnKey{en-tn-p36}}{\Go{en-row-p36}{36}}{Longitude: the codex has \AR{يج} 13° for \AR{يح} 18°.}

\TnNote{\TnKey{en-tn-p42}}{\Go{en-row-p42}{42}}{The codex has \AR{ما} 41° for \AR{صا} 61° (corrected by Lelewel). — \emph{Miṣr} is the Arabic name for Egypt.}

\TnNote{\TnKey{en-tn-p43}}{\Go{en-row-p43}{43}}{The codex has \AR{مو} 46° for \AR{صب} 62°.}

\TnNote{\TnKey{en-tn-p44}}{\Go{en-row-p44}{44}}{The codex has \AR{يح} 18° for \AR{لح} 38°.}

\TnNote{\TnKey{en-tn-p45}}{\Go{en-row-p45}{45}}{The name \AR{كوش} is corrupted in the codex to \AR{كونين}; it is the biblical \emph{Kūsh} = Ethiopia. Ptolemy: \Gr{Αἰϑιοπία ὑπὸ Αἴγυπτον}. — Latitude: the codex has \AR{لو} 36° for \AR{ٮو} = \AR{يو} 16° (corrected by Lelewel).}

\TnNote{\TnKey{en-tn-p46}}{\Go{en-row-p46}{46}}{The latitude has no dots in the codex; the reading 12° \AR{يب} (and not \AR{نب} 52°) is absolutely certain. Al-Khwārizmī too has Kūsh al-wāghila (i.e. «interior») 50°~0′, 12°~0′.}

\TnNote{\TnKey{en-tn-p49}}{\Go{en-row-p49}{49}}{Longitude: the codex has \AR{صح} 68° for \AR{صج} 63°. — In Ptolemy \Gr{Φρυγία} is not a separate province but part of Asia proper (\Gr{ἡ ἰδίως Ἀσία}).}

\TnNote{\TnKey{en-tn-p51}}{\Go{en-row-p51}{51}}{In Ptolemy \Gr{Καρία} is part of the province of Asia proper.}

\TnNote{\TnKey{en-tn-p52}}{\Go{en-row-p52}{52}}{In Ptolemy \Gr{Παφλαγονία} is part of Galatia (\Gr{Γαλατία}).}

\TnNote{\TnKey{en-tn-p57}}{\Go{en-row-p57}{57}}{Latitude: the codex has \AR{لز} 37° for \AR{مز} 47°.}

\TnNote{\TnKey{en-tn-p60}}{\Go{en-row-p60}{60}}{The Arabs called the Albanian Gates (\Gr{Ἀλβάνιαι πύλαι}) al-Bāb «the gate» or Bāb al-Abwāb «the gate of gates»; they are now called the pass of \emph{Derbend}.}

\TnNote{\TnKey{en-tn-p63}}{\TnPage{35}\Go{en-row-p63}{63}}{Sūriyā «the deep» is a translation of the Greek name \Gr{Συρία κοίλη} (Coele-Syria). — Ḥaleb is the city we call \emph{Aleppo}. — Al-ʿAmq is a very fertile plain north-east of the city of Antioch, watered by the rivers Qarā-ṣū, ʿAfrīn and Nahr al-ʿĀṣ (Orontes); it is thus roughly the region known today as the district of \emph{al-Rīḥāniyya}. In Assyrian, in the annals of King Tiglath-Pileser, \emph{unḳi}. Cf. Ritter, \emph{Erdkunde}, 2nd ed., vol.~XVII (1855), pp.~1609–1617; M. Hartmann, \emph{Das liwa Haleb}, Berlin 1895, p.~73 ff. (from Zeitschrift der Gesellschaft der Erdkunde, vol.~XXIX); Yāqūt, III, 725; Abū l-Fidāʾ, pp.~41 and 50 (= vol.~II, pp.~51 and 62 of the translation); \emph{Tāj al-ʿarūs}, Cairo 1307 H, vol.~VII, pp.~24 and 25.}

\TnNote{\TnKey{en-tn-p64}}{\Go{en-row-p64}{64}}{Fūnīqī = \Gr{Φοινίκη}. — Al-Ghawr (or, as it is pronounced today, al-Ghōr) is the Jordan Valley.}

\TnNote{\TnKey{en-tn-p65}}{\Go{en-row-p65}{65}}{\Gr{Παλαιστίνη Ἰουδαία}.}

\TnNote{\TnKey{en-tn-p66}}{\Go{en-row-p66}{66}}{The word «inhabited» (al-ʿāmira) seems to come from a confusion with no.~75; this is \Gr{Ἀραβία Πετραία}.}

\TnNote{\TnKey{en-tn-p69}}{\Go{en-row-p69}{69}}{Ptolemy’s \Gr{Μηδία}.}

\TnNote{\TnKey{en-tn-p70}}{\Go{en-row-p70}{70}}{Ptolemy’s \Gr{Σουσιανή}. In the Old Persian cuneiform inscriptions, \emph{Uvža-}, from which come \emph{Ahwāz} (the Arabic plural of the singular \emph{hūz}) and the present name \emph{Khūz-istān}; in the Arab period the chief city was al-Ahwāz, which still stands today on the left bank of the Kārūn. The Arabs rarely used the name al-Sūs.}

\TnNote{\TnKey{en-tn-p71}\TnKey{en-tn-p72}\TnKey{en-tn-p73}\TnKey{en-tn-p74}\TnKey{en-tn-p75}}{\Go{en-row-p71}{71}–\Go{en-row-p75}{75}}{These are Ptolemy’s \Gr{Περσίς, Παρϑία, Καρμανία Ἔρημος, Καρμανία, Ἀραβία εὐδαίμων}.}

\TnNote{\TnKey{en-tn-p76}}{\Go{en-row-p76}{76}}{Ptolemy’s \Gr{Ὑρκανία}; the Greek and Arabic names come from the same Zend word \emph{vĕhrka-}.}

\TnNote{\TnKey{en-tn-p77}}{\Go{en-row-p77}{77}}{\Gr{Μαργιανή}; in the Old Persian cuneiform inscriptions \emph{Margu-}; in Zend (or Avestan) \emph{mōuru-}, from which comes the Marw of the later Persians and the Arabs. — Marw al-rūdh (in Persian Marw-i-rōdh «Marw of the river»)\footnote{Nallino corrects this in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}: Marw al-rūdh stood at the place now called Bālā Murghāb.} was a city on the right bank of the Murgh-āb, about 30 kilometers east-south-east of the city of Pangdeh (i.e. «five villages»); today it goes by the Turkish name \emph{Marw-čūq} \AR{مروچوق} «little Marw» (Maruchak, Marutschak on maps). It must not be confused with Marw al-shāhijān «royal Marw», whose ruins lie a little east of the city of Merv.}

\TnNote{\TnKey{en-tn-p78}}{\Go{en-row-p78}{78}}{\Gr{Βακτριανή}; in the Old Persian cuneiform inscriptions \emph{Bākhtri-sh}, in the Avesta \emph{Bākhdhi-}, in Pahlavi \emph{Bākhr} or \emph{Balkh}, from which comes the name of the city today.}

\TnNote{\TnKey{en-tn-p79}}{\Go{en-row-p79}{79}}{Ptolemy’s \Gr{Σογδιανή}.}

\TnNote{\TnKey{en-tn-p80}}{\Go{en-row-p80}{80}}{It is uncertain whether the codex has \AR{قلح} or \AR{قلج}; the longitude can therefore be read as \AR{قلح} 138°, \AR{قلج} 133°, \AR{قيح} 118°, \AR{قيج} 113°, \AR{قنح} 158°, or \AR{قنج} 153°. Al-Shāsh was the region inhabited by the \Gr{Σάκαι}; its chief city was Binkat, Ptolemy’s \Gr{Λίϑινος πύργος} «Stone Tower»\footnote{In the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)} Nallino withdraws this: after Marquart, the Stone Tower was near Khotan.} (\emph{Geogr.}, VI, 13, 2), today \emph{Tāshkend} \AR{تاشكند} (in Turkish = «city of stone»). This is therefore Ptolemy’s \Gr{Σακῶν ϑέσις}, which is why I choose the reading 133°, though it does not agree well with the Arabic longitude of the city of al-Ṭurāraband (under no.~196). Al-Khwārizmī had done better: he had rejected the Greek longitude and assigned the province of «al-Shāsh and Ṭurāraband» 98°~0′ longitude, 42°~0′ latitude.}

\TnNote{\TnKey{en-tn-p81}}{\TnPage{36}\Go{en-row-p81}{81}}{Ptolemy’s \Gr{Σκυϑία ἡ ἐντὸς Ἰμάου ὄρους}.}

\TnNote{\TnKey{en-tn-p82}}{\Go{en-row-p82}{82}}{\Gr{Σκυϑία ἡ ἐκτὸς Ἰμάου ὄρους}.}

\TnNote{\TnKey{en-tn-p83}}{\Go{en-row-p83}{83}}{Ṭabaristān is a Persian region on the southern shore of the Caspian Sea, called \emph{Māzanderān} today; it was therefore within the provinces of Media and Hyrcania, already mentioned under nos.~69 and 76. The numbers and a comparison with Ptolemy’s catalogue of provinces show beyond doubt that \Gr{Σηρικὴ} is meant. An error like the one under no.~85.}

\TnNote{\TnKey{en-tn-p84}}{\Go{en-row-p84}{84}}{Ptolemy’s \Gr{Ἀρεία}. Cf. nos.~191 and 232.}

\TnNote{\TnKey{en-tn-p85}}{\Go{en-row-p85}{85}}{Farghāna (Fergana on our maps) was and still is the region along the middle course of the Syr Darya; its capital was once Akhsīkat; the other large cities are Khōqand, Andijān, Nāmanjān, Marghīlān (or Marghīnān). So it was already included in the province of the Sacae, no.~80. But the numbers and Ptolemy’s catalogue show clearly enough that the \Gr{Παροπανισάδαι} are meant here, i.e. the region whose capital is now Kabul. An error like the one under no.~83.}

\TnNote{\TnKey{en-tn-p86}\TnKey{en-tn-p87}\TnKey{en-tn-p88}}{\Go{en-row-p86}{86}, \Go{en-row-p87}{87}, \Go{en-row-p88}{88}}{These are \Gr{Δραγγιανή, Ἀραχωσία, Γεδρωσία}.}

\TnNote{\TnKey{en-tn-p90}}{\Go{en-row-p90}{90}}{\Gr{Ἰνδικὴ ἡ ἐκτὸς Γάγγου ποταμοῦ}. Longitude: the codex has \AR{قف} 180° for \AR{قن} 150° (corrected by Lelewel).}

\TnNote{\TnKey{en-tn-p91}}{\Go{en-row-p91}{91}}{The same numbers in al-Khwārizmī; Ptolemy’s \Gr{Ταπροβάνη} (today \emph{Ceylon}).}

\TnNote{\TnKey{en-tn-p92}}{\Go{en-row-p92}{92}}{It does not appear as a province in Ptolemy; for \Gr{Ὁμηριτῶν χώρα}, the region of the Himyarites (that is, Yemen and Ḥaḍramawt), is already included in the province of Arabia Felix (no.~75). — Longitude: the codex has \AR{قب} 102° for \AR{فب} 82° (corrected by Lelewel).}

\TnNote{\TnKey{en-tn-p93}}{\Go{en-row-p93}{93}}{Ptolemy’s \Gr{Σῖναι}.}

\TnNote{\TnKey{en-tn-p94}}{\TnPage{37}\Go{en-row-p94}{94}}{The codex has \AR{جسروقولس}, which Lelewel already interpreted correctly. — Ptolemy \emph{Geogr.}, IV, 6, 31: \Gr{Γεῖρα μητρόπολις} 36°~0′, 18°~0′.}

\TnNote{\TnKey{en-tn-p95}}{\Go{en-row-p95}{95}}{Ptolemy IV, 6, 27: \Gr{Νίγειρα} 25°~40′, 17°~40′. Al-Khwārizmī writes \emph{Nighīrā} (as does al-Idrīsī, \emph{Description de l’Afrique et de l’Espagne} ed. Dozy and de Goeje, p.~30 of the text; Jaubert’s translation I, 107), with the numbers 25°~30′, 18°~20′.}

\TnNote{\TnKey{en-tn-p96}}{\Go{en-row-p96}{96}}{A corruption that can scarcely be emended. Lelewel had proposed \Gr{Σάββαϑα μητρόπολις} (in Arabia Felix, Ptolemy VI, 7, 38: 87°~0′, 16°~30′); but the difference in longitude is hard to explain as the result of copyists’ errors. It is more likely that \AR{ف} 80° was written for \AR{ى} 10° and that the city is \Gr{Ἰάρζειϑα} in Inner Libya (Ptolemy IV, 6, 6: 10°~0′, 15°~30′), which Ptolemy also mentions separately when listing the provinces (VIII, 16, 4). Al-Khwārizmī too seems to have included the city, with the same numbers as Ptolemy; in the Strasbourg codex worms have eaten away the name, so that only \AR{ا}.....\AR{ا}... survive, but there is no doubt about the numbers. So al-Battānī’s true reading appears to be \AR{يارزثا} Yārzithā, not \AR{سباثا} Sabbāthā.}

\TnNote{\TnKey{en-tn-p97}}{\Go{en-row-p97}{97}}{With Lelewel, for the codex’s \AR{سافقاوا} I read \AR{ساففارا}, i.e. \Gr{Σάπφαρα μητρόπολις} (VI, 7, 41: 78°~0′, 14°~30′); so in the latitude, for the codex’s \AR{يز} 17° I restore \AR{يد} 14°. This is Ẓafār in the region of Yemen, the chief city of the Himyarites, not the Ẓafār in the region of Mahra noted under no.~241. From al-Hamdānī, \emph{Geographie der arabischen Halbinsel} edited by D. H. Müller, Leiden 1884–91, p.~44, line 18 ff., we know that it lay on nearly the same meridian as the city of Ṣanʿāʾ, 1° of latitude south of that city; it was therefore near present-day Yarīm; cf. M. Hartmann, \emph{Jamānijāt} in Zeitschrift für Assyriologie, X, 1895, pp.~163–64. H. C. Kay, in his notes to \emph{Yaman, its early mediaeval history by} Najm al-Dīn ʿOmāra, London 1892, p.~246, takes it to be the village of \emph{Yaḥḍib al-ʿUlū}, a little south of Yarīm. It is uncertain whether the \Gr{Σαφαρ μητρόπολις} of the \emph{Periplus Maris Erythraei} is the same as Ptolemy’s \Gr{Σάπφαρα}; Glaser says it is, \emph{Skizze der Geschichte und Geographie Arabiens}, Berlin 1890, vol.~II, p.~241; C. de Landberg denies it, \emph{Arabica}, Leiden 1898, vol.~V, p.~56 n., and places the \Gr{Σαφαρ} of the Periplus in the ruins called \emph{Thafar} \AR{ثفر} today, near Naqb al-Hajar \AR{نقب الهجر} (in Ḥaḍramawt). — The longitude and latitude are Ptolemy’s, so they cannot be reconciled at all with the longitude and latitude of Ṣanʿāʾ (no.~184)\footnote{The print has no.~180, by mistake.}.}

\TnNote{\TnKey{en-tn-p98}}{\Go{en-row-p98}{98}}{The name in the codex is corrupt, \AR{سراقس}, and the longitude is \AR{صد} 64° for \AR{ضد} 94°; Lelewel already recognized that this is \Gr{Σαραπίδος νῆσος} off the shores of the gulf \Gr{Σαχαλίτης} in south-eastern Arabia, that is, the island called \emph{al-Maṣīra} today. Ptolemy VI, 7, 46 (and cf. VIII, 22, 18): 94°~0′, 10°~30′ (but the Latin versions give 17°~30′, as al-Battānī does); Ritter, \emph{Erdkunde}, vol.~XII (1846), pp.~348–350 (where the name is Massera).}

\TnNote{\TnKey{en-tn-p99}}{\Go{en-row-p99}{99}}{Lelewel already corrected the codex’s \AR{بثبا}; Ptolemy VII, 3, 6: \Gr{μητρόπολις Θῖναι} 180°~40′, 3°~0′ S.}

\TnNote{\TnKey{en-tn-p100}}{\Go{en-row-p100}{100}}{Ptolemy IV, 5, 73: \Gr{Διὸς πόλις μεγάλη} 62°~0′, 25°~30′. This is Thebes in Egypt.}

\TnNote{\TnKey{en-tn-p101}}{\Go{en-row-p101}{101}}{An obvious error for «small» (cf. no.~108); in the latitude, for the codex’s \AR{كج} 23° read \AR{كح} 28°. Ptolemy IV, 5, 37: \Gr{Ὄασις μικρά} 60°~15′, 28°~45′; today \emph{al-Wāḥ al-Dākhil}.}

\TnNote{\TnKey{en-tn-p102}}{\Go{en-row-p102}{102}}{I do not know what it is. Lelewel suggested the promontory \Gr{Βάζιον ἄκρα} (Ptolemy IV, 5, 15: 65°~0′, 23°~0′) on the Red Sea coast, called \emph{Rās al-Nāshif} today; he therefore emended the longitude from \AR{مج} 43° to \AR{صج} 63°. But I doubt it very much.}

\TnNote{\TnKey{en-tn-p103}}{\Go{en-row-p103}{103}}{The numbers differ from Ptolemy’s (VI, 7, 32: \Gr{Μακοράβα} 73°~20′, 22°~0′); al-Khwārizmī 67°~0′, \TnPage{38}21°~0′. Al-Battānī’s latitude is confirmed by the table of oblique ascensions for the city, f.~182v, and agrees fairly well with the latitude of al-Ṭāʾif (no.~193); but the difference in longitude cannot be explained, since on our maps it is 40′ or 1°. Likewise the longitude of Medina (no.~104) does not agree at all with either number for Mecca. In the Arab writers the longitudes of all these cities are usually as follows: Mecca 77°~0′, al-Ṭāʾif 77°~30′, Medina 75°~20′; but they all seem to have been taken from itineraries rather than from good astronomical observations. — J. J. Hess, \emph{Die geographische Lage Mekka’s und die Strasse von Gidda nach Mekka}, Freiburg i. S. 1900, compared the more recent itineraries (for the astronomical observation made in 1807 by Badia y Leblich, i.e. Ali Bey el Abassi, was not very good) and found for the temple of the Kaʿba 39°~52′.5 long. E of Greenwich (possible error ± 3′.2), 21°~21′.7 (possible error ± 3′.8) lat. N.}

\TnNote{\TnKey{en-tn-p104}}{\Go{en-row-p104}{104}}{The numbers are not Ptolemy’s; Ptolemy VI, 7, 31: \Gr{Ἰαϑρίππα} (ed. Nobbe \Gr{Λαϑρίππα}) 71°~40′, 23°~20′. This is the city that has been called \emph{al-Medīna} since Muhammad’s time; al-Khwārizmī 65°~20′, 25°~0′, and cf. no.~103. — The coordinates are still uncertain, for they were taken from itineraries; G. Cora, \emph{L’Hegiaz settentrionale} (in Cosmos di Guido Cora, vol.~VIII, Turin 1884–85, pp.~347–48), calculated from Ṣādiq Bey’s very careful itinerary 39°~53′ E of Greenwich, 24°~34′ lat. N; H. Kiepert, in 1864, had chosen 40°~3′ $\tfrac{1}{2}$, 24°~27′ $\tfrac{1}{2}$; B. Hassenstein (1881) 40°~2′, 24°~26′; C. M. Doughty (1884) 39°~58′ $\tfrac{1}{4}$, 24°~30′; H. Habenicht (1887) 40°~0′, 24°~26′ $\tfrac{1}{3}$.}

\TnNote{\TnKey{en-tn-p105}}{\Go{en-row-p105}{105}}{He confused the Greek name of Carthage, \Gr{Καρχηδὼν μέγα ἄστυ} (Ptolemy IV, 3, 7: 34°~50′, 32°~40′), by then unknown to the Arabs, with the very familiar \Gr{Χαλκηδών}, in Arabic Khalqīdhūn, a city of Bithynia on the shore of the Bosporus. Perhaps it was a simple slip of the pen to write \AR{ى} 10′ in the longitude for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-p106}}{\Go{en-row-p106}{106}}{Ptolemy IV, 3, 13: \Gr{Λέπτις μεγάλη} 42°~0′, 31°~40′. — The Arabic form of the name, already found in al-Yaʿqūbī, ed. de Goeje, p.~346, and still in use today, is \emph{Lebda}.}

\TnNote{\TnKey{en-tn-p107}}{\Go{en-row-p107}{107}}{Ptolemy IV, 5, 4: \Gr{Καταβαϑμὸς μέγας} 54°~30′, 31°~15′; al-Khwārizmī: Qadabathmūs 46°~0′, 31°~30′. — A city of Marmarica on the Mediterranean coast; the Arabic translation of the Greek name, \emph{al-ʿAqaba al-kabīra} «great (mountain) descent», is the name of the place today.}

\TnNote{\TnKey{en-tn-p108}}{\Go{en-row-p108}{108}}{Cf. the note on no.~101. — Ptolemy IV, 5, 37: \Gr{Ὄασις μεγάλη} 59°~50′, 26°~55′; today \emph{Wāḥ al-Khārija}.}

\TnNote{\TnKey{en-tn-p109}}{\Go{en-row-p109}{109}}{Ptolemy IV, 5, 9: \Gr{Ἀλεξάνδρεια} 60°~30′, 31°~0′; al-Khwārizmī 51°~20′, 31°~5′. — Cf. the remarks at the end of this volume. — The new lighthouse (at the western extremity) 29°~51′ 39″ E of Greenwich, 31°~11′ 43″ N.}

\TnNote{\TnKey{en-tn-p110}}{\Go{en-row-p110}{110}}{Ptolemy V, 15, 21: \Gr{Καισάρεια πανιάς} 67°~40′, 33°~0′; all the Arab geographers call it by its present name, \emph{Bāniyās}. It is near the sources of the Jordan and must not be confused with Bāniyās on the Syrian coast, 35°~11′ $\tfrac{1}{2}$ lat. N. Cf. M. Van Berchem, \emph{Le château de Bânyâs et ses inscriptions}, in Journal Asiatique, ser. VIII, vol.~12, 1888, pp.~440–470.}

\TnNote{\TnKey{en-tn-p111}}{\Go{en-row-p111}{111}}{In the Arab geographers it is the name of the region (Palestine); but here, as Lelewel already recognized, it is \Gr{Καισάρεια στράτωνος} (Ptolemy V, 16, 2: 66°~15′, 32°~30′), the capital of Palestine in Roman times, which the Arabs called \emph{Qaysāriyya} \AR{قيسارية} in the past and still call today. On the coast, 32°~30′ 0″ lat.}

\TnNote{\TnKey{en-tn-p112}}{\Go{en-row-p112}{112}}{The name is unknown and undoubtedly badly corrupt. Lelewel’s conjecture is quite unacceptable: \Gr{Καπαρκοτνεῖ} (V, 16, 4) 67°~15′, 32°~35′.}

\TnNote{\TnKey{en-tn-p113}}{\Go{en-row-p113}{113}}{\Gr{Ἀσκαλών} (V, 16, 2) 65°~10′, 31°~40′; al-Khwārizmī 55°~20′, 33°~0′; according to modern authorities 31°~39′ 40″ lat.}

\TnNote{\TnKey{en-tn-p114}}{\TnPage{39}\Go{en-row-p114}{114}}{In the longitude, for the codex’s \AR{صر} 67° I read \AR{صو} 66°; \Gr{Σεβαστὴ Ἰουδαίας} (V, 16, 6): 66°~40′, 32°~20′. Today \emph{Sebasṭiya}, the Samaria of the Hebrews, north-west of the city of Nablus, 32°~16′ $\tfrac{1}{2}$ lat.; so Ptolemy’s latitude is much better than al-Battānī’s. But I suspect that by a slip of the pen the preceding city’s latitude was repeated in the codex.}

\TnNote{\TnKey{en-tn-p115}}{\Go{en-row-p115}{115}}{Nothing in Ptolemy corresponds to it; al-Khwārizmī 55°~40′, 32°~40′. A well-known village between Jaffa and Jerusalem, 31°~55′ $\tfrac{2}{3}$ lat. N; so al-Battānī’s latitude is too small in relation to those of Ascalon (no.~113) and Jerusalem (no.~273). One would expect a number between 32° and 32°~10′.}

\TnNote{\TnKey{en-tn-p116}}{\Go{en-row-p116}{116}}{\Gr{Λαοδίκεια ἐπὶ Λύκῳ} (V, 2, 18) 59°~15′, 38°~40′; today \emph{Eskī Ḥiṣār}. But in Ptolemy it belonged to Caria, not Phrygia.}

\TnNote{\TnKey{en-tn-p117}}{\Go{en-row-p117}{117}}{\Gr{Λίνδος Ῥόδου} (V, 2, 34) 58°~40′, 36°~0′; al-Khwārizmī 50°~0′, 35°~30′. I have supplied the vowels as al-Bakrī 431 and Yāqūt II, 832 prescribe.}

\TnNote{\TnKey{en-tn-p118}}{\Go{en-row-p118}{118}}{A name unknown to the Arabs; \Gr{Σαλαμὶς Κύπρου} (V, 14, 3) 66°~40′, 35°~30′; cf. also no.~62.}

\TnNote{\TnKey{en-tn-p119}}{\Go{en-row-p119}{119}}{\Gr{Ταρσός} (V, 8, 7) 67°~40′, 36°~50′; al-Khwārizmī 58°~0′, 36°~55′.}

\TnNote{\TnKey{en-tn-p120}}{\Go{en-row-p120}{120}}{\Gr{Ἄδανα} (V, 8, 7) 68°~15′, 36°~50′. By an imperial order issued on 16 Rajab 1290 H (9 Sept. 1873), the Turks write the name \AR{اطنه}, though they pronounce it \emph{Adana}; see Foy, \emph{Der Purismus bei den Osmanen}, in Mittheilungen des Seminars für oriental. Sprachen, vol.~I, part II, Berlin 1898, p.~38.}

\TnNote{\TnKey{en-tn-p121}}{\Go{en-row-p121}{121}}{Longitude: the codex has \AR{صر} 67°, an obvious error for \AR{صح} 68°, since the city is east of Adana, not west. Ptolemy (V, 8, 7): \Gr{Μοψουεστία} 68°~50′, 36°~45′; al-Khwārizmī 59°~40′, 36°~0′ (or 45′?). Al-Battānī’s form of the name is the one Arabic writers always used; the Turks write \emph{Missīs} \AR{مسيس} today. On the left bank of the Pyramus (Jīḥān); Ritter, \emph{Erdkunde}, vol.~XIX (1859), pp.~97–111.}

\TnNote{\TnKey{en-tn-p122}}{\Go{en-row-p122}{122}}{\Gr{Λαοδίκεια} (V, 15, 3) 68°~30′, 35°~5′; al-Khwārizmī 61°~0′, 35°~0′. Modern authorities have set the latitude at 35°~31′.}

\TnNote{\TnKey{en-tn-p123}}{\Go{en-row-p123}{123}}{\Gr{Τρίπολις} (V, 15, 4) 67°~30′, 34°~30′; al-Khwārizmī 60°~35′, 34°~0′.}

\TnNote{\TnKey{en-tn-p124}}{\Go{en-row-p124}{124}}{\Gr{Ἄρκα} (V, 15, 21) 68°~20′, 34°~0′; al-Khwārizmī 61°~15′, 34°~16′. The ancients also called it Caesarea; the ruins are at \emph{Tell ʿArqa}; Ritter, vol.~XVII (1855), pp.~808–811.}

\TnNote{\TnKey{en-tn-p125}}{\Go{en-row-p125}{125}}{\Gr{Τύρος} (V, 15, 5 and 27) 67°~0′, 33°~20′; al-Khwārizmī 59°~15′, .....\PrNote{1}{39}{The latitudes of some Syrian cities are too corrupt in al-Khwārizmī’s codex to be given now.}.}

\TnNote{\TnKey{en-tn-p126}}{\Go{en-row-p126}{126}}{\Gr{Σιδών} (V, 15, 5) 67°~10′, 33°~40′; al-Khwārizmī 59°~20′, .....}

\TnNote{\TnKey{en-tn-p127}}{\Go{en-row-p127}{127}}{\Gr{Πτολεμαΐς} (V, 15, 5) 66°~50′, 33°~0′; al-Khwārizmī 58°~25′, .....}

\TnNote{\TnKey{en-tn-p128}}{\Go{en-row-p128}{128}}{\Gr{Ἔμισσα} (V, 15, 19) 69°~40′, 34°~0′; al-Khwārizmī 61°~10′, 34°~0′. The name is pronounced \emph{Ḥomṣ} today; according to the astronomical observations Vignes made in 1864, 36°~42′ 22″ E of Greenwich, 34°~43′ 20″ lat. N.}

\TnNote{\TnKey{en-tn-p129}}{\Go{en-row-p129}{129}}{Absent from Ptolemy and al-Khwārizmī. — The \emph{Arethusa} of the ancients; on the right bank of the Orontes (Nahr al-ʿĀṣ), on the road from Homs to Hama; Ritter XVII (1855), pp.~1028–30; Ed. Sachau, \emph{Reise in Syrien und Mesopotamien}, Leipzig 1883, pp.~65–66 (who wrongly writes Restân).}

\TnNote{\TnKey{en-tn-p130}}{\Go{en-row-p130}{130}}{Latitude: the codex has \AR{له} 35° for \AR{لد} 34° (corrected by Lelewel). \Gr{Ἐπιφάνεια} (V, 15, 16) 69°~35′, 34°~25′; al-Khwārizmī 62°~15′ (?), ..... According to Vignes’s astronomical observations in 1864, 36°~43′ 39″ E of Greenwich, 35°~8′ N.}

\TnNote{\TnKey{en-tn-p131}}{\TnPage{40}\Go{en-row-p131}{131}}{Latitude: the codex has \AR{لو ه} 36°~5′ for \AR{لد ن} 34°~50′; cf. nos.~129 and 130. Al-Khwārizmī 62°~45′, ..... — The \emph{Salaminias} of the ancients; today \emph{Salamiyya} or \emph{Salamya}, east-south-east of the city of Hama, 37°~7′ E of Greenwich, 35°~1′ N.}

\TnNote{\TnKey{en-tn-p132}}{\Go{en-row-p132}{132}}{\Gr{Ἀπάμεια} (V, 15, 19) 70°~0′, 34°~45′; al-Khwārizmī 62°~20′, 34°~20′. Today \emph{Qalʿat al-Maḍīq}, east of the Orontes.}

\TnNote{\TnKey{en-tn-p133}}{\Go{en-row-p133}{133}}{\Gr{Δαμασκός} (V, 15, 22) 69°~0′, 33°~0′; al-Khwārizmī 60°~0′, 33°~0′. In 1860 Mansell determined the longitude by telegraph: 36°~18′ 24″ E of Greenwich, lat. 33°~30′ $\tfrac{1}{2}$ N.}

\TnNote{\TnKey{en-tn-p134}}{\Go{en-row-p134}{134}}{\Gr{Ἡλίου πόλις} (V, 15, 22) 68°~40′, 33°~40′.}

\TnNote{\TnKey{en-tn-p135}}{\Go{en-row-p135}{135}}{\Gr{Πάλμυρα} (V, 15, 24) 71°~30′, 34°~0′; al-Khwārizmī 66°~0′ (or 67° ?), 35°~0′. In 1864 Vignes found by astronomical observation 38°~14′ 44″ E of Greenwich, 34°~32′ 30″ N.}

\TnNote{\TnKey{en-tn-p136}}{\Go{en-row-p136}{136}}{\Gr{Χαλυβών} (V, 15, 17) 71°~20′, 35°~0′; al-Khwārizmī 63°~0′, ..... The city’s citadel, according to Chesney’s observations in 1835, 37°~9′ E of Greenwich, 36°~11′ 38″ N (Niebuhr 36°~11′ 32″).}

\TnNote{\TnKey{en-tn-p137}}{\Go{en-row-p137}{137}}{\Gr{Χαλκίς} (V, 15, 18) 70°~30′, 35°~20′. After the tenth century it lost its former splendour; its ruins, called \emph{Qinnasrīn} by the Arabs and \emph{Eskī Ḥaleb} by the Turks, are where the Quwayq flows into the al-Maṭkh\footnote{The print has al-Matkh; corrected in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.} marsh, 37° E of Greenwich, 36° N according to R. Kiepert’s map, \emph{Syrien und Mesopotamien}, 1 : 850000 (accompanying M. von Oppenheim’s book, \emph{Vom Mittelmeer zum Persischen Golf}, Berlin 1899–1900, vol.~I). Cf. G. Le Strange, \emph{Palestine under the Moslems}, London 1890, p.~486 f.; Ritter, vol.~XVII (1855), pp.~1592–99.}

\TnNote{\TnKey{en-tn-p138}}{\Go{en-row-p138}{138}}{\Gr{Μαριάμη} (V, 15, 16) 69°~20′, 34°~0′; al-Khwārizmī 62°~30′, 34°~50′; cf. Tell Mannas, no.~207. It is the \emph{Arra} of the Itinerarium Antonini; about 31′ north of the city of Hama.}

\TnNote{\TnKey{en-tn-p139}}{\Go{en-row-p139}{139}}{Longitude: the codex has \AR{ن} 50′ for \AR{ى} 10′. Ptolemy V, 15, 13: \Gr{Κύρος} 70°~10′, 36°~10′. Often mentioned by the geographers: Ibn Khurradādhbih 75, 97; Qudāma 253; al-Yaʿqūbī 363; Ibn Rusta 107; al-Iṣṭakhrī 65, 67; Ibn Ḥawqal 125–127; Ibn al-Faqīh 111; Yāqūt IV, 199. The Byzantines ravaged it in 293 H (AD 906); cf. ʿArīb, \emph{Tabari continuatus} ed. de Goeje, Leiden 1897, p.~13; al-Ṭabarī, \emph{Annales}, ser. III, vol.~3, p.~2268. Its ruins, called \emph{al-Qalʿa}, lie 25 minutes’ walk from the village of Marsowà, between south and south-south-west of it, in the upper valley of the ʿAfrīn, in the northern part of the province of Aleppo; M. Hartmann, \emph{Das Liwa Haleb}, pp.~56 and 57.}

\TnNote{\TnKey{en-tn-p140}}{\Go{en-row-p140}{140}}{\Gr{Δολίχη} (V, 15, 10) 70°~40′, 36°~50′. Today \emph{Tell Dolūk}, 2 hours from ʿAyntāb; cf. Puchstein, \emph{Reise in Kurdistan}, Sitzsber. d. k. preuss. Ak. d. Wiss. zu Berlin, 11 Jan. 1883, pp.~32–33; according to R. Kiepert’s map, \emph{Syrien und Mesopotamien}, 7–8 km in a straight line north-west of ʿAyntāb.}

\TnNote{\TnKey{en-tn-p141}}{\Go{en-row-p141}{141}}{It was not far from Dolūk; al-Yaʿqūbī 363; Ibn Rusta 107; Ibn Khurradādhbih 75, 97; Qudāma 254; al-Bakrī 418; Yāqūt II, 791; al-Dimashqī, Mehren’s translation, 279.}

\TnNote{\TnKey{en-tn-p142}}{\Go{en-row-p142}{142}}{\Gr{Ἀντιόχεια ἐπὶ τοῦ Ὀρόντου} (V, 15, 16) 69°~0′, 35°~30′; al-Khwārizmī 61°~35′, ..... According to ch. XXX (vol.~I, p.~56, line 26 and n. 12, p.~57, line 23), he found by astronomical observation that the difference in longitude between Antioch and al-Raqqa (no.~150) was greater than 10ᵐ (= 2° $\tfrac{1}{2}$) and less than 15ᵐ (= 3°~45′); the longitude of Antioch is therefore between 69°~30′ and 70°~45′. On the map (1 : 220000) accompanying M. Hartmann’s \emph{Das Liwa Haleb}, the city is at 36°~8′ $\tfrac{2}{3}$ E of Greenwich, 36°~11′ 52″ N.}

\TnNote{\TnKey{en-tn-p143}}{\Go{en-row-p143}{143}}{\Gr{Μελιτηνή} (V, 7, 5) 71°~0′, 39°~30′; al-Khwārizmī 61°~0′, 39°~0′. Today the Turks write the name \AR{ملاطية} \emph{Malāṭiya}.}

\TnNote{\TnKey{en-tn-p144}}{\Go{en-row-p144}{144}}{\Gr{Ἀρσαμόσατα} (V, 13, 19) 73°~0′, 38°~20′; al-Khwārizmī 62°~40′, 38°~45′. The site of the town is not \TnPage{41}known with complete certainty; but it was on a plain a little north of the Murād-ṣū (the eastern Euphrates), between Kharpūt (the Ḥiṣn Ziyād or Khartbirt of the Arab geographers) and Pālū; cf. G. Le Strange in \emph{Journal of the R. Asiatic Society}, 1895, p.~57.}

\TnNote{\TnKey{en-tn-p145}}{\Go{en-row-p145}{145}}{\Gr{Δούρβητα} (V, 18, 9) 76°~0′, 38°~0′; al-Khwārizmī 65°~40′, 37°~55′ (or 15′). It lies 65–70 km in a straight line east-north-east of the city of Diyārbekr.}

\TnNote{\TnKey{en-tn-p146}}{\Go{en-row-p146}{146}}{Al-Khwārizmī 65°~50′, 37°~52′.}

\TnNote{\TnKey{en-tn-p147}}{\Go{en-row-p147}{147}}{Al-Khwārizmī 66°~0′, 39°~15′. Cf. Khilāṭ (no.~164), which makes it clear that this is not Arzan al-Rūm = Qālīqalā = Erzerūm \AR{ارضروم} (see Ritter, vol.~X (1843), pp.~723–24 and 757), but the Arzan whose ruins lie in the liwāʾ or province of Sʿört (Isʿird), about 100 km east of Diyārbekr, on the left bank of the Arzan-ṣū (Yezīdkhāneh-ṣū), which flows into the Tigris. It was already nearly in ruins in Yāqūt’s time (I, 205).}

\TnNote{\TnKey{en-tn-p148}}{\Go{en-row-p148}{148}}{\Gr{Σαμόσατα} (V, 15, 11) 71°~30′, 37°~45′; al-Khwārizmī 62°~35′, 36°~20′. The name today is \emph{Samsāṭ}, which the Turks write \emph{Ṣamṣād}; according to R. Kiepert’s map, \emph{Syrien und Mesopotamien}, 38°~33′ $\tfrac{2}{3}$ E of Greenwich, 37°~30′ N, on the Euphrates.}

\TnNote{\TnKey{en-tn-p149}}{\Go{en-row-p149}{149}}{Ptolemy V, 15, 17: \Gr{Βαρβαρισσός} 71°~55′, 35°~45′; al-Khwārizmī 65°~15′ (or 55′), 36°~0′; Ritter, X (1843), pp.~1000 and 1065 ff. Ancient \emph{Barbalissus} is today’s \emph{Qalʿat Bālis}, on the right bank of the Euphrates; 7 km west-north-west is the new Bālis, on the Euphrates, 36°~2′ lat. N.}

\TnNote{\TnKey{en-tn-p150}}{\Go{en-row-p150}{150}}{Ptolemy V, 18, 6: \Gr{Νικηφόριον} 73°~5′, 35°~20′; al-Khwārizmī 66°~0′, 36°~0′. He had already given the longitude in chs. XXXIV and XLII (vol.~I, pp.~72 and 95); for the latitude, cf. vol.~I, p.~12, n. 4. The city took in several villages; in 1836 Chesney\footnote{The print has 1835; corrected in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.} found by astronomical observation that the north-west corner of the ruins of the palace built by Hārūn al-Rashīd was at 39°~3′ 57″ E of Greenwich, 35°~55′ 35″ lat. N.}

\TnNote{\TnKey{en-tn-p151}}{\Go{en-row-p151}{151}}{Latitude: the codex has \AR{لد} 34° for \AR{له} 35°; al-Khwārizmī 66°~50′, 35°~20′; perhaps Ptolemy’s \Gr{Χαβώρα} (V, 18, 6) 74°~0′, 35°~10′. The ruins stand on the left bank of the Khābūr, 2 km east of the village of Kalneh, where the Khābūr flows into the Euphrates; Sachau visited them in 1880, Moritz and Koldewey in 1887. Cf. also Ritter, vol.~XI (1844), p.~695 ff.}

\TnNote{\TnKey{en-tn-p152}}{\Go{en-row-p152}{152}}{\Gr{Κάῤῥαι} (V, 18, 12) 73°~15′, 36°~10′; al-Khwārizmī 65°~0′ (or 66°~0′?), 36°~40′. The latitude is confirmed by the table of oblique ascensions for the city, f.~182v. On R. Kiepert’s map, 39°~8′ E of Greenwich, 36°~53′ N\footnote{The print has 37° 53′; corrected in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.}; but these do not come from astronomical observations.}

\TnNote{\TnKey{en-tn-p153}}{\Go{en-row-p153}{153}}{\Gr{Ἔδεσσα} (V, 18, 10) 72°~30′, 37°~30′; al-Khwārizmī 66°~0′ (?), 36°~40′. Today \emph{Ūrfa} \AR{اورفة}; according to R. Kiepert’s map 38°~51′ E of Greenwich, 37°~9′ N.}

\TnNote{\TnKey{en-tn-p154}}{\Go{en-row-p154}{154}}{\Gr{Ἱεράπολις} (V, 15, 13) 70°~15′, 36°~15′; al-Khwārizmī 63°~45′, 35°~30′ (a copyist’s error for 36°~30′, as a comparison with Jisr Manbij makes clear). According to R. Kiepert’s map 37°~54′ $\tfrac{1}{2}$ E of Greenwich, 36°~32′ $\tfrac{1}{2}$ N; cf. Ritter, X (1843), pp.~1041–1061.}

\TnNote{\TnKey{en-tn-p155}}{\Go{en-row-p155}{155}}{Neither Ptolemy nor al-Khwārizmī has the city, also called Mawzan. It was a very ancient city, between Raʾs al-ʿayn and Sarūj, in the territory of Harran and Edessa. Besides Yāqūt, see Chwolson, \emph{Die Ssabier und der Ssabismus}, St. Petersburg 1856, vol.~I, p.~480; al-Bakrī (who wrongly writes Mawzin) 72, 565; Ibn Khurradādhbih 73; Qudāma 246; Ibn al-Faqīh 133; Ibn al-Athīr, \emph{Annales}, under the year 18 (Cairo ed. 1301 H, vol.~II, p.~263); \emph{Tāj al-ʿarūs}, Cairo 1307 H, vol.~IX, p.~361, etc.}

\TnNote{\TnKey{en-tn-p156}}{\Go{en-row-p156}{156}}{\Gr{Ῥέσαινα} (V, 18, 13) 74°~40′, 35°~40′; al-Khwārizmī 68°~0′, 37°~0′; the Byzantines’ \emph{Theodosiopolis}; Ritter XI (1844), pp.~375–379. According to R. Kiepert’s map 39°~59′ E of Greenwich, 36°~50′ N.}

\TnNote{\TnKey{en-tn-p157}}{\TnPage{42}\Go{en-row-p157}{157}}{Absent from Ptolemy and al-Khwārizmī; today the small village of \emph{Kafr Tūt} on the river Zirqān–čāy, west-south-west of the city of Mardin, according to R. Kiepert’s map 40°~28′ E of Greenwich, 37°~4′ N.}

\TnNote{\TnKey{en-tn-p158}}{\Go{en-row-p158}{158}}{\Gr{Νίσιβις} (V, 18, 11) 75°~10′, 37°~30′; al-Khwārizmī 67°~50′, 36°~0′ (read 37°~0′?). According to R. Kiepert’s map 41°~15′ E of Greenwich, 37°~2′ N; cf. Ritter, vol.~XI (1844), pp.~413–438; von Oppenheim, \emph{Vom Mittelmeer zum Persischen Golf}, Berlin 1899–1900, vol.~II, pp.~29–36.}

\TnNote{\TnKey{en-tn-p159}}{\Go{en-row-p159}{159}}{Absent from Ptolemy and al-Khwārizmī; the Byzantines’ \Gr{τὸ Δάρας} or \Gr{Ἀναστασιούπολις}; Ritter, XI (1844), pp.~398–413; on R. Kiepert’s map 41°~0′ E of Greenwich, 37°~14′ N.}

\TnNote{\TnKey{en-tn-p160}}{\Go{en-row-p160}{160}}{Absent from Ptolemy and al-Khwārizmī; a very well-known city, on which see Ritter, XI, 379–396.}

\TnNote{\TnKey{en-tn-p161}}{\Go{en-row-p161}{161}}{Al-Khwārizmī 68°~45′, 36°~20′. As D’Anville already recognized in the eighteenth century, it is today’s \emph{Eskī Mōṣul}, on the right bank of the Tigris, at about 36°~30′ lat.; Ritter, XI (1844), 159–164; von Oppenheim, vol.~II, pp.~163–164 and 412.}

\TnNote{\TnKey{en-tn-p162}}{\Go{en-row-p162}{162}}{Al-Khwārizmī 69°~0′, 35°~30′; cf. no.~173. On the city, which stands on the right bank of the Tigris at 36°~21′ N, see von Oppenheim II, 169–180.}

\TnNote{\TnKey{en-tn-p163}}{\Go{en-row-p163}{163}}{\Gr{Σίγγαρα} (V, 18, 9) 76°~0′, 37°~0′. Today the inhabitants generally call the village \emph{Balad}; E. Sachau, \emph{Am Euphrat und Tigris}, Leipzig 1900, pp.~129–130. On R. Kiepert’s map 42°~1′ E of Greenwich, 36°~20′ N.}

\TnNote{\TnKey{en-tn-p164}}{\Go{en-row-p164}{164}}{Or Akhlāṭ, on Lake Van. Al-Khwārizmī 67°~50′ (?), 39°~50′.}

\TnNote{\TnKey{en-tn-p165}}{\Go{en-row-p165}{165}}{It was a city in Armenia, between Lake Gokča (or Sevan) and the Araxes, on the river Karhni–čur, which flows into the Araxes from the left. In Arabic also Dawīn, in Armenian Tovin or Tevin, in the Byzantine writers \Gr{Δούβιος} or \Gr{Τιβίον}; it was founded about 350 by Khosrov II, king of Armenia, who made it the capital of the kingdom in place of old \Gr{Ἀρτάξατα}, a little to the south. Cf. J. Saint-Martin, \emph{Mémoires historiques et géographiques sur l’Arménie}, Paris 1818–19, vol.~I, pp.~119–120; Ritter, X, 399–400.}

\TnNote{\TnKey{en-tn-p166}}{\Go{en-row-p166}{166}}{The city’s astronomical observatory: 44°~47′ 49″ E of Greenwich, 41°~43′ 8″.}

\TnNote{\TnKey{en-tn-p167}}{\Go{en-row-p167}{167}}{Al-Khwārizmī 73°~0′, 43°~0′. On our maps \emph{Berda}, on the river Terter, which flows into the Kura, in the Transcaucasian region; east-south-east of the city of Yelisavetpol (Ganja \AR{گنجه}). The Armenians call it \emph{Bardav, Parta, Perde}; Saint-Martin, vol.~I, pp.~87–88.}

\TnNote{\TnKey{en-tn-p168}}{\Go{en-row-p168}{168}}{The latitude is confirmed by the table of oblique ascensions for the city, f.~182v; al-Khwārizmī 70°~0′, 33°~9′. The longitude is perhaps too great in relation to al-Raqqa (no.~150); Ḥabash, ff. 109r f. and 112r f., set the latitude at 33°~25′, as did Abū l-Wafāʾ in 987 (Delambre, p.~156). In 1853 F. Jones found that the minaret of the Sūq al-ghazl mosque was at 44°~25′ 0″ E of Greenwich, 33°~20′ 0″ N. On the city in the time of the caliphs, G. Le Strange, \emph{Baghdad during the Abbasid Caliphate}, Oxford 1900; M. Streck, \emph{Die alte Landschaft Babyloniens nach den arabischen Geographen}, Leiden 1900 ff., vol.~I, pp.~47–164; on the city today, much smaller than the old city, von Oppenheim, vol.~II, 236–281.}

\TnNote{\TnKey{en-tn-p169}}{\Go{en-row-p169}{169}}{Or Sāmarrā; al-Khwārizmī 69°~45′, 34°~0′. On the left bank of the Tigris, 34°~11′ $\tfrac{1}{2}$ lat.; von Oppenheim II, 221–227.}

\TnNote{\TnKey{en-tn-p170}}{\Go{en-row-p170}{170}}{In the latitude, perhaps the minutes should be restored to \AR{ن} 50′ in place of \AR{ل} 30′; cf. no.~176 and al-Khwārizmī 69°~30′, 31°~50′. The village of Kufa and the ruins of the old city lie at about 32°~3′ lat. N, 8–10 km east of Najaf (or Mash-had ʿAlī); Niebuhr found substantial remains in the eighteenth century, Loftus (1853–54) and B. Meissner, \emph{Von Babylon nach den Ruinen von Ḥira und Ḫuarnaq}, Leipzig 1901, pp.~14–15 (= Sendschriften der deutschen Orient-Gesellschaft, no.~2), less substantial ones. Cf. also Ritter, X (1843), pp.~183–187.}

\TnNote{\TnKey{en-tn-p171}}{\TnPage{43}\Go{en-row-p171}{171}}{\Gr{Βαβυλών} (V, 20, 6) 79°~0′, 35°~0′.}

\TnNote{\TnKey{en-tn-p172}}{\Go{en-row-p172}{172}}{For \AR{صو} 66° in the codex I read \AR{ڡو} = \AR{فو} 86°; cf. nos.~190 (Qazwīn), 197 (Qumm), 264 (Sāriya). Al-Khwārizmī 74°~0′ (or 75°~0′?), 35°~45′. The Rhagae of the ancients, \Gr{Ῥάγα}; it was deserted when, at the end of the eighteenth century, Āqā Muḥammad Khān, the first king of the Qājār dynasty, moved the seat of his kingdom from there to Tehran. The ruins stand near the village of \emph{Shāh} (or \emph{Shāhzādeh}) \emph{ʿAbd al-ʿAẓīm}, 5\,$\tfrac{1}{2}$ km from Tehran, between south and south-south-east; 51°~27′ $\tfrac{1}{2}$ E of Greenwich, 35°~37′ N according to the 1 : 840000 maps in A. F. Stahl, \emph{Zur Geologie von Persien}, Gotha 1897. Cf. Ritter, VIII (1838), 595–604.}

\TnNote{\TnKey{en-tn-p173}}{\Go{en-row-p173}{173}}{\Gr{Νῖνος} or \Gr{Νινευί} (VI, 1, 3) 78°~0′, 36°~40′. Cf. no.~162.}

\TnNote{\TnKey{en-tn-p174}}{\Go{en-row-p174}{174}}{For \AR{قى} 110° in the codex I read \AR{فد} 84°; al-Khwārizmī 74°~0′, 31°~0′. The old city lay 12–15 km south-west of present-day Basra (whose custom house, «dogana», is at 47°~51′ 23″ E of Greenwich, 30°~32′ N), where the village of \emph{Zubeyr} (\emph{Zobēr}) now stands; cf. Ritter, XI (1844), pp.~1032–1056, and also, on the present city, founded in the seventeenth century, von Oppenheim, \emph{Vom Mittelmeer zum Persischen Golf}, Berlin 1899–1900, vol.~II, pp.~293–304.}

\TnNote{\TnKey{en-tn-p175}}{\Go{en-row-p175}{175}}{Al-Khwārizmī 79°~30′, 29°~30′. A famous port on the Persian Gulf, where the village of \emph{Ṭāhireh} now stands, 27°~38′ lat. N; cf. A. W. Stiffe, \emph{Ancient trading centers in the Persian Gulf: I. Sīrāf} (in Geographical Journal, vol.~VI, no.~2, 1895, pp.~166–173).}

\TnNote{\TnKey{en-tn-p176}}{\Go{en-row-p176}{176}}{In the latitude, for \AR{ل ل} 30°~30′ in the codex I restored, following Lelewel, \AR{لب ل} 32°~30′; al-Khwārizmī 71°~30′, 32°~30′. Founded in 83 H (beginning 3 Feb. 702) on both banks of the old Tigris; today, apparently, \emph{Wāsiṭ al-ḥayy}, whose precise site is uncertain, in the middle of the large island enclosed by two branches of the Shaṭṭ al-ḥayy, south-south-east of the city of Kūt al-Amāra \AR{كوت الأمارة}. Cf. Ritter, X (1843), pp.~188–193; G. Le Strange, in \emph{Journal of the R. Asiatic Society}, 1895, pp.~44–45. But on our maps its latitude appears to be about 31°~45′, a little less than Kufa’s (no.~170).}

\TnNote{\TnKey{en-tn-p177}}{\Go{en-row-p177}{177}}{Al-Khwārizmī 53°~55′, 31°~25′. In 1798 Nouet used astronomical observations to determine the position of the house of the Greek Catholics (\emph{Description de l’Égypte}, 2nd ed., Paris 1820–30, vol.~XI, pp.~11–13): 31°~49′ 59″ E of Greenwich, 31°~25′ 0″ lat. N}

\TnNote{\TnKey{en-tn-p178}}{\Go{en-row-p178}{178}}{Following Lelewel, for 31° latitude I read 30°; al-Khwārizmī: «Fortress of Cairo» (Qaṣr Miṣr) 54°~55′, 30°~0′\PrNote{1}{43}{In Abū l-Fidāʾ, p.~118 of the text, al-Fusṭāṭ is placed according to the «rasm» (that is, al-Khwārizmī’s book) at 54°~40′, 29°~55′; but these are the numbers that al-Khwārizmī’s codex assigns to the city of Memphis. Cf. Abū l-Fidāʾ himself, p.~116 of the text, and my \emph{Al-Ḫuwārizmī e il suo rifacimento della Geogr. di Tolomeo}, p.~31.}. Ptolemy IV, 5, 54: \Gr{Βαβυλὼν Αἰγύπτου} 62°~15′, 30°~0′. The name comes from Byzantine Greek \Gr{φοσσᾶτον} (= \emph{fossatum}, «camp»); ʿAmr ibn al-ʿĀṣī had founded the city in 20 H (beginning 20 Dec. 640), adjoining the Roman fortress of Babylon (on its north side), whose walls still stand. Today \emph{al-Fusṭāṭ}, or more often \emph{Miṣr} (commonly \emph{Maṣr}) \emph{al-ʿatīqa}, «Old Cairo», on the right bank of the Nile, 1\,$\tfrac{1}{4}$ km south of new Cairo, founded in AD 969; 30°~0′ 50″ lat. N}

\TnNote{\TnKey{en-tn-p179}}{\Go{en-row-p179}{179}}{Latitude: the codex has \AR{ل} 30° for \AR{لر} 37°, as Lelewel rightly corrected it. \Gr{Καισάρεια πρὸς Ἀναζάρβῳ} (V, 8, 7) 68°~30′, 37°~0′. The ruins, called \emph{Anāwarzā}, stand by a stream that flows into the Pyramus (Jīḥān) from the right, roughly east-north-east of the city of Adana; Ritter, XIX (1859), pp.~56–67.}

\TnNote{\TnKey{en-tn-p180}}{\Go{en-row-p180}{180}}{I.e. «Bridge, bridge of Antioch». I cannot find the name in the Arab geographers; unless I am mistaken, it is today’s \emph{Jisr al-ḥadīd}, «Iron Bridge», on the left bank of the Orontes, or Nahr al-ʿĀṣ, on the road from the city of Antioch through Eylīja and Dāna to the city of Aleppo (Ḥaleb). So in the longitude, for \AR{د} 4′ in the codex \TnPage{44}we should perhaps read \AR{ر} 7′ or \AR{ى} 10′; in the latitude, for \AR{ل} 30° in the codex I have put \AR{له} 35°; cf. Antioch, no.~142. On the map in M. Hartmann, \emph{Das Liwa Haleb}, it is at 36°~20′ 45″ E of Greenwich, 36°~14′ 20″ N.}

\TnNote{\TnKey{en-tn-p181}}{\Go{en-row-p181}{181}}{\Gr{Ῥώμη} (III, 1, 61): 36°~40′, 41°~40′; al-Khwārizmī 35°~25′, 41°~50′.}

\TnNote{\TnKey{en-tn-p182}}{\Go{en-row-p182}{182}}{For 36° in the codex I read, following Lelewel, \AR{نو} 56°. \Gr{Βυζάντιον} (III, 11, 5) 56°~0′, 43°~5′; al-Khwārizmī 49°~50′, 45°~0′.}

\TnNote{\TnKey{en-tn-p183}}{\Go{en-row-p183}{183}}{The longitude is wrong beyond doubt; for \AR{لح} 38° we should read \AR{نح} 58°, or rather, with Lelewel, \AR{صج} 63° (cf. no.~143). In the latitude, for \AR{مط} 49° in the codex I restore \AR{لط} 39° with Lelewel. \Gr{Ἀμόριον} (V, 2, 23) 60°~30′, 41°~15′; al-Khwārizmī 53°~0′, 38°~0′. A very famous city in the ninth century, in the wars between Arabs and Byzantines; its ruins are now called \emph{Hergān Qalʿeh} or \emph{Āsār-kiöy} (\AR{آثار كوي}), 1\,$\tfrac{1}{4}$ hours south-south-east of the village of Ḥamza Ḥājī, about 95 km east-north-east of Afyūn Qarā Ḥiṣār, and 55 S-W of Pessinus (Bālā Ḥiṣār); Ritter, XVIII (1858), pp.~580–86.}

\TnNote{\TnKey{en-tn-p184}}{\Go{en-row-p184}{184}}{In the latitude, for \AR{لد} 34° in the codex we should read, with Lelewel, \AR{ىد} = \AR{يد} 14°. Al-Khwārizmī 63°~30′, 14°~30′. In 1836 Cruttenden had found by astronomical observations 44°~31′ 4″ E of Greenwich, 15°~22′ N; R. Manzoni, in 1877–78 and 1880, 44°~33′ 30″ E of Greenwich, 15°~15′ N; finally, in 1883, Ed. Glaser put the latitude of the center of the city at 15°~23′ 36″ (cf. M. Hartmann, \emph{Jamānijāt}, in Zeitschr. f. Assyriologie, vol.~X, 1895, pp.~318–319).}

\TnNote{\TnKey{en-tn-p185}}{\Go{en-row-p185}{185}}{Latitude: the codex has \AR{لج} 33° for \AR{ىج} = \AR{يج} 13° (corrected by Lelewel). Al-Khwārizmī 64°~0′, 13°~0′ (var. 13°~40′). The telegraph station is at 44°~59′ 7″ E of Greenwich, 12°~46′ 40″ N; the Arab town is a little farther north.}

\TnNote{\TnKey{en-tn-p186}}{\Go{en-row-p186}{186}}{For \AR{فو} 86° in the codex I restored \AR{قل} 130°; al-Khwārizmī 130°~0′, 38°~0′. It is the region of Inner Asia that we call \emph{Tibet}.}

\TnNote{\TnKey{en-tn-p187}}{\Go{en-row-p187}{187}}{Al-Khwārizmī 71°~0′, 44°~0′. Sometimes in Arabic books, through a slight corruption in the spelling, it is called Kharzān \AR{خرزان} or Khazrān \AR{خزران} instead of Jorzān \AR{جرزان}; it lay in the part of Armenia where the river Kura rises.}

\TnNote{\TnKey{en-tn-p188}}{\Go{en-row-p188}{188}}{I.e. «Suwān of Abyssinia». \Gr{Συήνη} (IV, 5, 73) 62°~0′, 23°~50′; al-Khwārizmī 56°~0′, 22°~30′. The more common form of the name is Oswān \AR{اسوان}; today they write and pronounce it \emph{Aṣwān} \AR{اصوان}; in Coptic, \emph{Souan}. According to the astronomical observations Nouet made in 1799, 32°~55′ 3″ E of Greenwich, 24°~5′ 23″ N (\emph{Description de l’Égypte}, 2nd ed., Paris 1820–30, vol.~XI, pp.~25–29).}

\TnNote{\TnKey{en-tn-p189}}{\Go{en-row-p189}{189}}{In the latitude, for \AR{كه} 25° in the codex we should perhaps read \AR{كد} 24°; al-Khwārizmī 92°~0′, 24°~20′. Today \emph{Karāčī} (Kurrachee)\footnote{More exactly, a little west of it: see the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.}, a well-known port of India not far from the western mouth of the Indus (whose lighthouse is at 66°~58′ E of Greenwich, 24°~47′ 20″ N), as H. M. Elliot shows, \emph{The history of India as told by its own historians}, London 1867–77, vol.~I, p.~375.}

\TnNote{\TnKey{en-tn-p190}}{\Go{en-row-p190}{190}}{For \AR{كد} 24° in the codex I read \AR{ڡد} = \AR{فد} 84° in the longitude; al-Khwārizmī 75°~0′, 37°~0′. According to the 1 : 840000 maps in A. F. Stahl, \emph{Zur Geologie von Persien}, Gotha 1897 (supplement no.~122 to Petermann’s Mitteilungen), 50° E of Greenwich, 36°~15′ lat. N}

\TnNote{\TnKey{en-tn-p191}}{\Go{en-row-p191}{191}}{For \AR{فه} 85° in the codex I read \AR{ضه} 95°, as is clear from nos.~84, 232 and from Ptolemy: \Gr{Ἀρεία πόλις} (VI, 17, 7) 95°~0′, 35°~0′\footnote{The print has 35′~0°.}. The numbers, then, are Greek throughout and cannot at all be reconciled with the other cities of Persia. Latitude as in no.~84.}

\TnNote{\TnKey{en-tn-p192}}{\Go{en-row-p192}{192}}{Al-Khwārizmī 71°~45′, 21°~30′. Capital of the province of the same name (which includes the present-day regions of al-Yamāma, al-ʿĀriḍ, al-Washm, al-Aflāj) in the interior of Arabia; it was also called Jaww, and lay east of the city of Manfūḥa. It is sometimes confused with Ḥajr, which by the tenth century was the chief \TnPage{45}city, a day and a night’s journey from al-Yamāma. Cf. al-Hamdānī p.~161; F. Wüstenfeld, \emph{Bahrein und Jemâma nach arabischen Geographen}, in Abhandlungen der k. Gesellsch. d. Wissenschaften zu Göttingen, vol.~XIX, 1874, historical-philological class, pp.~198–199.}

\TnNote{\TnKey{en-tn-p193}}{\Go{en-row-p193}{193}}{Al-Khwārizmī 68°~20′, 21°~20′. Cf. what I said at no.~103. On the city, Ritter XIII (1847), pp.~56–65; Ch. Didier, \emph{Ein Aufenthalt bei dem Gross-Scherif von Mekka, übersetzt von H. Lobedan}, Leipzig 1862, pp.~312–318.}

\TnNote{\TnKey{en-tn-p194}}{\Go{en-row-p194}{194}}{Al-Khwārizmī 54°~0′, 31°~40′. Cassian’s \emph{Thinnesus}, the Copts’ \Gr{Θεννεσι}, on a small island (still called \emph{Tinnīs} or \emph{Shīsh wa Tinnīs} today) in the lake or marsh of Menzaleh; the walls and buildings were torn down in 624 H (1227) by al-Malik al-Kāmil, so that only a few traces remain. See Quatremère, \emph{Mémoires géographiques et historiques sur l’Égypte}, Paris 1811, vol.~I, pp.~286–289 and 304–335; Andréossy, \emph{Mémoire sur le lac Menzaleh}, in Description de l’Égypte, 2nd ed., Paris 1820–30, vol.~XI, pp.~547–548. By astronomical observations in 1798 Nouet determined the island’s longitude as 32°~12′ 29″ and its latitude as 31°~12′ 0″ (cf. \emph{Description de l’Égypte}, vol.~XI, p.~35). As D’Anville, \emph{Mémoire sur l’Égypte ancienne et moderne}, Paris 1766, p.~94, already rightly saw, it must not be confused with \Gr{Τάνις}, today Ṣā al-ḥajar\footnote{So the print. Tanis is Ṣān al-ḥajar; Ṣā al-ḥajar is Sais.}.}

\TnNote{\TnKey{en-tn-p195}}{\Go{en-row-p195}{195}}{Al-Khwārizmī 54°~40′, 31°~30′. The Copts’ \Gr{Περεμουν}, very famous in the time of the Crusaders; on the coast between al-ʿArīsh and Ṭīneh (Pelusium), it was the first large Egyptian city a traveler coming from Syria would reach.}

\TnNote{\TnKey{en-tn-p196}}{\Go{en-row-p196}{196}}{Al-Khwārizmī 96°~30′, 39°~35′; for the various corruptions of the name (\AR{الطارنيد} in the codex) cf. what I said in my \emph{Al-Ḫuwârizmî e il suo rifacimento della Geografia di Tolomeo}, p.~36, note 3 (in Memorie della R. Accademia dei Lincei, Classe di scienze morali, ser. V, vol.~II, 1894–95); to this add that Yāqūt II, 410, III, 524, IV, 334 has \AR{طراربند}, but at I, 34, lines 4 and 23 the corrupt form \AR{طرابزندة}. It was in eastern Turkestan; the latitude in the codex is without doubt an error for 39°.}

\TnNote{\TnKey{en-tn-p197}}{\Go{en-row-p197}{197}}{In the longitude, for \AR{فد} 84° in the codex I read \AR{فه} 85°, cf. nos.~172, 190, 210; al-Khwārizmī 74°~55′ (or 15′), 35°~40′. On A. F. Stahl’s maps 50°~53′ 50″ E of Greenwich, 34°~38′ $\tfrac{1}{2}$ N.}

\TnNote{\TnKey{en-tn-p198}}{\Go{en-row-p198}{198}}{In the latitude, for \AR{لح} 38° in the codex I read \AR{له} 35° with Lelewel; al-Khwārizmī 71°~45′, 34°~0′ (or 35°~0′ ?). The ruins of the once flourishing city lie around the village of \emph{Sar-i-pul}, on the right bank of the Ḥulwān River (which flows into the Diyālā), south of Zōhāb, between Qaṣr Shīrīn and Kirind; Ritter, IX (1840), 470–478; J. de Morgan, \emph{Mission scientifique en Perse}, Paris 1894–96, vol.~II, 106–110 (and a map of the region IV, 169), who is less accurate in spelling the river’s name Hulwān \AR{هلوان} and Hūlwān \AR{هولوان}.}

\TnNote{\TnKey{en-tn-p199}}{\Go{en-row-p199}{199}}{The longitude and latitude are Ptolemy’s, so they cannot be reconciled with either Baghdad (no.~168) or Ḥulwān (no.~198); \Gr{Κτησιφῶν} (VI, 1, 3) 80°~0′, 35°~30′; al-Khwārizmī 73°~0′, 33°~0′. — I cannot find the name Qisṭifān, a corruption of the Greek, in other Arabic writers\footnote{More on the forms of this name in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.}, who know instead the Persian form \emph{Ṭaysafūn} or \emph{Ṭōsafūn}. The royal seats, of which Ctesiphon was the chief, lay on both banks of the Tigris; the Arabs called them all by one name, al-Madāʾin, «cities». The ruins of the great Sasanian palace, 1 km east of the river, 33°~6′ N, are today called \emph{Ṭāq-i-Kesrà}; von Oppenheim, II, 285–87.}

\TnNote{\TnKey{en-tn-p200}}{\Go{en-row-p200}{200}}{The longitude and latitude are Ptolemy’s, so they do not agree very well with Tiflis (no.~166) and Bardhaʿa (no.~167); \Gr{Ἀλβάνιαι πύλαι} (V, 9, 15) 80°~0′, 47°~0′. Today’s \emph{Derbend}, on the shore of the Caspian Sea.}

\TnNote{\TnKey{en-tn-p201}}{\Go{en-row-p201}{201}}{Longitude: the codex has \AR{عه} 75° for \AR{عٮ} = \AR{عب} 72°; cf. al-Raqqa (no.~150) and \Gr{Ῥήσαφα} (V, 15, 24) 72°~15′, 34°~45′. In the sixth and seventh centuries it became known by the names \Gr{Σεργιούπολις} and \Gr{Ἀναστασιούπολις}; \Gr{Ῥατταφά} in George of Cyprus (cf. M. Hartmann in \emph{Zeitschrift für Assyriologie}, vol.~XIV, 1899–1900, pp.~340–41). A famous city in the time of the Umayyads and the early Abbasids; its ruins today are described by \TnPage{46}Oestrup, \emph{Historisk-topografiske bidrag til kendskabet til den syriske Oerken}, pp.~72–79 (= Det kgl. danske videnskabernes Selskabs Skrifter, series 6, historical-philosophical section IV, 2, Copenhagen 1895). On R. Kiepert’s map \emph{Syrien und Mesopotamien}, 38°~46′ E of Greenwich, 35°~39′ N.}

\TnNote{\TnKey{en-tn-p202}}{\Go{en-row-p202}{202}}{\Gr{Γάβαλα Φοινίκης} (V, 15, 21) 67°~15′, 33°~10′. It is the Hebrew \emph{Gĕbal}, the Assyrian \emph{Gubal}, the \emph{Byblus} of the Greeks and Romans; still \emph{Jubayl} (commonly \emph{Jebēl}) today, on the coast at 34°~8′ lat. N, north of the city of Beirut (no.~227). Ptolemy’s latitude, then, is quite wrong; al-Battānī’s is much better, but about 10′ too high relative to Beirut.}

\TnNote{\TnKey{en-tn-p203}}{\Go{en-row-p203}{203}}{I do not understand the name. Lelewel proposed \Gr{Ἄρβηλα} (VI, 1, 5) 80°~0′, 37°~15′, called \AR{اربل} \emph{Irbil} in Arabic (the Turks wrongly write \AR{اربيل} \emph{Irbīl}), roughly east of Mosul, 44°~2′ E of Greenwich, 36°~11′ $\tfrac{1}{2}$ N; but it might also be \Gr{Γαυγάμηλα} (VI, 1, 5) 79°~30′, 37°~15′, which the Arabs of the Middle Ages called \emph{Jawmal}\PrNote{1}{46}{In the Syriac writers, \emph{Gōmal}; see G. Hoffmann, \emph{Auszüge aus syrischen Akten persischer Märtyrer übersetzt und erläutert}, Leipzig 1880, pp.~194–95 (= Abhandlungen für die Kunde des Morgenlandes, vol.~VII, no.~3). Today \emph{Tell Jawmal} (commonly \emph{Tell Jōmal}), north-north-east of Mosul, on the Jōmal stream, which flows into the Ghāzir (not Khāzir as on R. Kiepert’s map); Ed. Sachau visited it in March 1898 (\emph{Am Euphrat und Tigris}, Leipzig 1900, p.~117 and plate IV). — On Arbela cf. the same Sachau, pp.~111–113.}. If it is Arbela or Gaugamela, the minutes of the latitude, \AR{نه} 55′, are a slip of the pen for \AR{يه} 15′. But the words that follow, «which are the ruins», do not seem altogether certain to me either; the codex has \AR{خرد} or \AR{خرب}.}

\TnNote{\TnKey{en-tn-p204}}{\Go{en-row-p204}{204}}{\Gr{Οὔριμα} (V, 15, 14) 71°~45′, 37°~30′, on the Euphrates between the mouth of the Singas River (today Gök-ṣū \AR{ڭوك صو}) and Zeugma. The name Castra Urima also appears in the Syriac writers of the ninth century (\emph{Ūrīm Qasṭrā}), in al-Battānī’s time, then; later, from the beginning of the twelfth century, it became known by the name «Castle of the Romans», Qalʿat al-Rūm, and today it is still \emph{Rūm Qalʿeh}, on the Merzifān ṣū (Pliny’s Marsyas), near where the stream flows into the Euphrates; cf. B. Moritz, \emph{Syrische Inschriften aus Syrien und Mesopotamien}, in Mittheilungen des Seminars für orientalische Sprachen zu Berlin, vol.~I, 1898, Westasiatische Studien, p.~131. Ritter’s account, X (1843), pp.~931–940 and 1070, is riddled with errors; he also confuses our Urima with the Urma Giganti of the Itinerarium Antonini, which is today’s \emph{Killiz} \AR{كلز} (among the Turks, \emph{Kilīs} \AR{كليس}), north of Aleppo (Ḥaleb). — Yāqūt, I, 401–02, lists four places called Ūrim that belong to the district of Aleppo: 1°. Ūrim al-kubrà, on which see Ritter, XVII (1855), p.~1663; on R. Kiepert’s map \emph{Syrien und Mesopotamien}, west-south-west of Aleppo, 36°~57′ E of Greenwich, 36°~6′ $\tfrac{1}{2}$ N; 2°. Ūrim al-ṣughrà, on which see Ritter, XVII, 1663, an hour’s journey from the preceding one; 3°. Ūrim al-jawz, with Greek ruins, on which see Ritter, loc. cit., pp.~1057, 1063, 1100; on R. Kiepert’s map, 6 km west (or west-south-west) of Riḥā, on the road to the Orontes River; 4°. Ūrim al-barāmika, which I cannot find mentioned by anyone else, and whose site I do not know. The first three cannot possibly be the Urima of Ptolemy and al-Battānī.}

\TnNote{\TnKey{en-tn-p205}}{\Go{en-row-p205}{205}}{\Gr{Ζεῦγμα} (V, 15, 14) 72°~0′, 37°~0′; with a great bridge over the Euphrates, on the left bank of the river\footnote{So the print. Zeugma stood on the right, western bank, as Yāqūt says below, and Apamea on the left.}, across from Apamea (Bīrejik \AR{بيره جك}). Of the Arabic writers only Yāqūt, II, 935, mentions the city: «\AR{زغموا} (Zoghmū?), an old village on the western bank of the Euphrates, with traces of a fortress and a large building, both completely destroyed. Between it and al-Bīra [= Bīrejik] a mile [= 1973 m.] or a little more. There are also ruins of a bridge over the Euphrates, with traces of its abutment still standing. This is Kaynūk’s account». On the various Zeugmas, Ritter, X, 959–1003.}

\TnNote{\TnKey{en-tn-p206}}{\Go{en-row-p206}{206}}{\Gr{Λάρισσα Συρίης κοίλης} (V, 15, 16) 69°~40′, 34°~55′; al-Khwārizmī 62°~10′, 34°~20′. Today \emph{Sayjar} (commonly \emph{Sējar}) or \emph{Qalʿat Sayjar} on the Orontes, north-west of the city of Hama; Ed. Sachau, \emph{Reise in Syrien und Mesopotamien}, Leipzig 1883, p.~68 f.}

\TnNote{\TnKey{en-tn-p207}}{\TnPage{47}\Go{en-row-p207}{207}}{\Gr{Θελμενισσός} (V, 15, 19) 69°~40′, 35°~0′. Today \emph{Tell Menis}, an hour’s journey east of Maʿarrat al-Nuʿmān (no.~138); cf. Moritz, \emph{Zur antiken Topographie der Palmyrene}, in Abhandlungen der kgl. preuss. Akad. der Wissenschaften, Berlin 1889, p.~32. Mordtmann, in \emph{Zeitschr. der deutsch. morgenl. Gesellsch.}, vol.~XLI, 1887, p.~306, had wrongly identified Tell Mannas and \Gr{Θελμενισσός} with today’s \emph{Tell Loṭmān}, between Maʿarrat al-Nuʿmān and Hama. — The longitude is excellent relative to Maʿarrat al-Nuʿmān, no.~138; the latitude agrees with Hama (no.~130), which on today’s maps lies about 30′ to the south. But its latitude should not differ from Maʿarra’s; perhaps in no.~138 we should restore \AR{له} 35° for \AR{لد} 34°.}

\TnNote{\TnKey{en-tn-p208}}{\Go{en-row-p208}{208}}{\Gr{Αὐερία} or \Gr{Αὔειρα} (V, 14, 24) 71°~30′, 33°~40′. \emph{Eumara} in the \emph{Itinerarium Antonini}; \emph{Euhara}, \Gr{Εὐάριος, Εὐαρείας} in ecclesiastical writers; a thriving Christian city in Justinian’s time. Under the Arabs a small village, where the caliph Yazīd I died in 64 H (beginning 29 Aug. AD 683); besides the historians, see Yāqūt II, 354–55; al-Masʿūdī, \emph{Prairies}, V, 127–28; al-Masʿūdī, \emph{al-Tanbīh}, p.~306; al-Balādhurī, \emph{Liber expugnationis regionum}, ed. de Goeje, p.~112; al-Akhṭal, \emph{Dīwān} ed. Ṣālḥānī, Beirut 1891–92, p.~289. It is not far from Qārā (no.~226), on the road from Damascus to Emesa (no.~128); today \emph{Ḥawwārīn}, with extensive ruins described by E. Sachau, \emph{Reise in Syrien und Mesopotamien}, Leipzig 1883, pp.~52–55 (where it is wrongly written Khawwārīn), and Moritz, \emph{Zur antiken Topographie der Palmyrene}, p.~17. On R. Kiepert’s map 37°~3′ 50″ E of Greenwich, 34°~17′ N.}

\TnNote{\TnKey{en-tn-p209}}{\Go{en-row-p209}{209}}{It was usually called Dayr al-ʿĀqūl; on the left bank of the Tigris, it was a little farther from Ctesiphon than Ctesiphon was from Baghdad. Once very prosperous, but by Yāqūt’s day it was almost in ruins and a mile (1973 meters) from the river.}

\TnNote{\TnKey{en-tn-p210}}{\Go{en-row-p210}{210}}{Longitude: the codex has 60°~20′; I corrected it by comparing other cities of Persia, such as nos.~190, 261–64, and al-Khwārizmī’s 73°~0′, 36°~0′.}

\TnNote{\TnKey{en-tn-p211}}{\Go{en-row-p211}{211}}{Longitude: the codex has \AR{ض} 90° for \AR{صز} 67° (as Lelewel emended it), or rather \AR{صو} 66°; cf. no.~273. \Gr{Ἐμμαοῦς} (V, 16, 7) 65°~45′, 31°~45′. Today \emph{ʿAmwās}, between Jaffa and Jerusalem, 34°~58′ 15″ E of Greenwich, 31°~50′ 20″ N.}

\TnNote{\TnKey{en-tn-p212}}{\Go{en-row-p212}{212}}{Lelewel had already seen that for \AR{ارقينه} we should read \AR{رافيه}. \Gr{Ῥάφεια} (V, 16, 6) 65°~0′, 31°~30′; cf. al-Faramā no.~195. In the Arab geographers \emph{Rafaḥ}; today \emph{Tell Rifaḥ}, where Syria borders Egypt, 3\,$\tfrac{1}{2}$ km from the coast, 31°~20′ $\tfrac{2}{3}$ lat. N}

\TnNote{\TnKey{en-tn-p213}}{\Go{en-row-p213}{213}}{\Gr{Ἄζωτος} (V, 16, 2) 65°~15′, 31°~50′. The name in the codex is \AR{اسدد}\footnote{Another example of this form is in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.}, that is, with \emph{s}, as they still pronounce it today and as it appears in Hebrew \emph{Ashdūd} and Assyrian \emph{Asdudu}. The Arab geographers have \emph{Azdūd} (cf. Ibn Khurradādhbih 80, Qudāma 219, al-Muqaddasī 177 and 192, al-Masʿūdī, \emph{al-Tanbīh}, 273) or \emph{Yazdūd} (Ibn Ḥawqal 94 and 95, al-Idrīsī in Brandel, \emph{Om och ur den arabiske geographen Idrīsī}, Uppsala 1894, p.~6 of the text = 7 of the translation). On the road from Ascalon (ʿAsqalān) to Jaffa; about 5 km from the coast, 31°~45′ $\tfrac{1}{2}$ lat. N}

\TnNote{\TnKey{en-tn-p214}}{\Go{en-row-p214}{214}}{\Gr{Σιζόατρα} (V, 7, 10) 70°~0′, 38°~20′; al-Khwārizmī 59°~20′, 39°~0′. With Marʿash, Malatya and Sumaysāṭ it was one of the chief Muslim towns on the northern and western frontiers of Mesopotamia, facing the Byzantine Empire; \Gr{Σάπετρον} in Symeon Logothete, \Gr{Σωζοπέτρας} in the continuator of Theophanes; by the beginning of the fourteenth century it was almost in ruins, as Abū l-Fidāʾ relates on p.~234 of the text. Le Strange (\emph{Journal of the R. Asiatic Society}, 1895, pp.~65–66) thinks its ruins are probably those now called \emph{Wīrān-Shehr}, «ruined city» (cf. Ritter, X, 850–51), between Gözeneh \AR{گوزنه} and Sürgü \AR{سوركى} near the sources of the Sulṭān-ṣū and Gök-ṣū rivers; hence south-south-west of Malatya.}

\TnNote{\TnKey{en-tn-p215}}{\Go{en-row-p215}{215}}{\Gr{Αὐξούμη βασίλειον} (IV, 7, 25) 65°~30′, 11°~0′. The name of the holy city of Abyssinia is unknown to the Arab \TnPage{48}geographers; those who wrote about pre-Islamic history have \emph{Aksūm} and \emph{Yaksūm} (cf. Nöldeke, \emph{Gesch. der Perser und der Araber unter den Sasaniden}, Leiden 1879, pp.~198–99).}

\TnNote{\TnKey{en-tn-p216}}{\Go{en-row-p216}{216}}{I do not know what it is; the numbers, especially those for the latitude, seem wrong. Instead of «city of the Persians» (\emph{al-furs}) we can translate «city of the horse» (\emph{al-faras}).}

\TnNote{\TnKey{en-tn-p217}}{\Go{en-row-p217}{217}}{\Gr{Ἀϑῆναι} (III, 15, 22) 52°~45′, 37°~15′. Madīnat al-ḥukamāʾ, «city of the wise», means Athens among the Arabs; see Ibn Yūnus, ch. IV (in Caussin p.~144); likewise «Athīniyya, city of the wise» in \emph{Tāj al-azyāj}, f.~67r, and, in the sixteenth century, in the Persian writer Abū l-Faẓl ʿAllāmī, \emph{Āyīn i Akbarī} edited by H. Blochmann, Calcutta 1867–77, vol.~II, p.~39 (= translated by H. Blochmann and H. S. Jarrett, Calcutta 1873–74, vol.~III, p.~78).}

\TnNote{\TnKey{en-tn-p218}}{\Go{en-row-p218}{218}}{I cannot find the name in other writers; it seems to be a city in Thrace, cf. no.~27. If so, in the longitude, for \AR{نز} 57° we must read, with Lelewel, \AR{ند} 54°; otherwise we land in the sea. The name may be a corruption of \AR{هراقليه} Hirāqliyya; in that case the numbers would agree very well with \Gr{Ἡράκλεια} (III, 11, 13) 54°~20′, 41°~50′, a city in Thrace on the Propontis, where \emph{Ereglī} \AR{اركلي} now stands.}

\TnNote{\TnKey{en-tn-p219}}{\Go{en-row-p219}{219}}{\Gr{Ἀλεξάνδρεια κατὰ Ἰσσόν} (V, 15, 2)\footnote{The print has V, 15,~1, after an error in the index of Nobbe’s edition; corrected in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.} 69°~30′, 36°~15′. Today \emph{Iskanderūn}, the Italians’ \emph{Alessandretta}, on the coast at 36°~35′ lat. N}

\TnNote{\TnKey{en-tn-p220}}{\Go{en-row-p220}{220}}{\Gr{Γίνδαρος} (V, 15, 15) 70°~0′, 35°~40′. Al-Battānī’s latitude is too high relative to Aleppo (no.~136), for on today’s maps the difference is 12′ or 13′; we should probably restore the degrees to \AR{له} 35°, as in Ptolemy. The name is also in al-Masʿūdī, \emph{al-Tanbīh} 59, and al-Dimashqī, trans. Mehren, pp.~158 and 279 (where it is wrongly written Jindarās, with the letter \AR{ا} out of its place). Today \emph{Jindarīs} or \emph{Tell Jindarīs}, not far from the right bank of the ʿAfrīn River, west-north-west of Aleppo; M. Hartmann, \emph{Das Liwa Haleb}, p.~97; E. Sachau, \emph{Am Euphrat und Tigris}, Leipzig 1900, p.~148.}

\TnNote{\TnKey{en-tn-p221}}{\Go{en-row-p221}{221}}{Comparing Tripoli (no.~123), Jubayl (no.~202) and Orthosia (no.~222), for the codex’s \AR{له م} 35°~40′ in the latitude I read \AR{لد ى} 34°~10′. Yāqūt IV, 907 and al-Dimashqī 189 say that Wajh al-ḥajar, «face of the rocks», is a rugged mountain slope (\emph{ʿaqaba}) near Jubayl; it is marked between Beirut and Tripoli on folio V of the nautical chart of the Mediterranean that ʿAlī ibn Aḥmad ibn Muḥammad al-Sharqī al-Ṣafāqusī drew in 958 H (beginning 8 Jan. 1551)\PrNote{1}{48}{Arabic codex of the Bibliothèque Nationale in Paris, no.~2278; cf. Reinaud in his translation of Abū l-Fidāʾ, vol.~I (Introduction générale), p. \textsc{clxx}.}; likewise Wajh on the celestial globe that Riḍwān Efendī ibn ʿAbd Allāh completed in the month of Ṣafar 1113 H (July 1701)\PrNote{2}{48}{In Dorn, \emph{Drei ..... astronomische Instrumente mit arabischen Inschriften}, St. Petersburg 1865, p.~40, no.~73 (in Mémoires de l’Académie Impériale des Sciences, vol.~IX, no.~1).}. It does not seem to be distinct from the village of Anf al-ḥajar, «nose of the rocks», which al-Idrīsī (in Brandel, p.~23 of the text, 28 of the translation) places on the coast, 5 miles from Batharūn, 8 from Tripoli; Anafa in Yāqūt, and still today \emph{al-Anfeh} (\emph{il Enfe} on R. Kiepert’s map), about 2′ $\tfrac{1}{2}$ north of the promontory of al-Shaqʿa\PrNote{3}{48}{\AR{الشقعة}, not al-Shaqʿā as on R. Kiepert’s map; cf. the Arabic \emph{al-Mashriq}, year III, Beirut 1900, pp.~453, 573, 669 (next-to-last line).}, which the ancients called \Gr{Θεοῦ πρόσωπον}, «face of God» (Ptolemy V, 15, 4: 67°~20′, 34°~20′).}

\TnNote{\TnKey{en-tn-p222}}{\Go{en-row-p222}{222}}{The name in this form is unknown to the Arab geographers; al-Idrīsī in Brandel 24 of the text, 29 of the translation, writes Orṭūsiyya; today the ruins are called \emph{Arḍ Arṭūzī}, on the coast, about 15 km east-north-east of Tripoli. Ptolemy V, 15, 4: \Gr{Ὀρϑωσία} 67°~10′, 34°~50′; with Lelewel I corrected \AR{لج} 33° in the codex to \AR{لد} 34° in the latitude.}

\TnNote{\TnKey{en-tn-p223}}{\Go{en-row-p223}{223}}{\Gr{Σίγγα} (V, 15, 10) 71°~0′, 37°~40′; with Lelewel, for \AR{لو} 36° in the codex I restored \AR{لز} 37° (cf. Sumaysāṭ \TnPage{49}no.~148). On the river \Gr{Σίγγας} (today Gök-ṣū), not far from where it flows into the Euphrates; Ritter, vol.~X (1843), pp.~942–43. The Arab geographers mention the bridge over the Euphrates near Sanja and speak very highly of it.}

\TnNote{\TnKey{en-tn-p224}}{\Go{en-row-p224}{224}}{\Gr{Γάβαλα Συρίας κοίλης} (V, 15, 3) 68°~20′, 34°~55′; still \emph{Jabala} (commonly \emph{Jebleh}) today, on the coast at 35°~25′ $\tfrac{1}{2}$ lat. N — Perhaps for the minutes of the latitude, instead of \AR{له} 35′ we should have \AR{نه} 55′, as in Ptolemy.}

\TnNote{\TnKey{en-tn-p225}}{\Go{en-row-p225}{225}}{\Gr{Ῥῶσος} (V, 15, 2) 69°~20′, 35°~40′. It is also mentioned by al-Balādhurī, \emph{Liber expugnationis regionum}, ed. de Goeje, Leiden 1866, p.~161; al-Masʿūdī, \emph{Prairies}, I, 264, and Yāqūt II, 840, are less accurate in writing Rūsīs. Today \emph{Arsūz}, on the coast, a little north of the promontory of Rās al-khanzīr, south-west of the city of Alexandretta (Iskanderūn); M. Hartmann, \emph{Das Liwa Haleb}, p.~104.}

\TnNote{\TnKey{en-tn-p226}}{\Go{en-row-p226}{226}}{On the road from Emesa (Homs) to Damascus, at about 34°~10′ lat. N; cf. also no.~208.}

\TnNote{\TnKey{en-tn-p227}}{\Go{en-row-p227}{227}}{Without doubt an error in the longitude; Lelewel corrected it to 67°~30′. — \Gr{Βηρυτός} (V, 15, 5) 67°~30′, 33°~45′; al-Khwārizmī 59°~30′, 34°~0′ (var. 33°~20′); according to today’s astronomical observations 35°~29′ 4″ E of Greenwich, 33°~54′ 27″ N.}

\TnNote{\TnKey{en-tn-p228}}{\Go{en-row-p228}{228}}{The \emph{Eleutheropolis} of the ancients, between Gaza and Jerusalem. Still \emph{Beyt Jibrīn} today, as it usually is in the Arab geographers; al-Idrīsī, al-Muqaddasī, al-Dimashqī write Beyt Jibrīl, on which cf. Goldziher, \emph{Muhammedanische Studien}, Halle 1889–90, II, 353.}

\TnNote{\TnKey{en-tn-p229}}{\Go{en-row-p229}{229}}{Without doubt an error in the numbers; \Gr{Σοῦρα Συρίας κοίλης} (V, 15, 25) 72°~40′, 35°~40′; \Gr{Σοῦρα Ἀσσυρίας} (VI, 1, 6) 83°~0′, 36°~40′. The former Sura was a Roman stronghold built against the Parthians; its ruins, on the right bank of the Euphrates, are today called \emph{Sūriyya} or \emph{al-Ḥammām}. By astronomical observations Chesney determined the position of the island in the river opposite them: 38°~46′ 40″ $\tfrac{1}{2}$ E of Greenwich, 35°~54′ 34″ N; cf. Ritter X (1843), pp.~1080–1086, and Moritz, \emph{Zur antiken Topogr. der Palmyrene}, p.~29. But the longitude cannot belong to a place west of the city of al-Raqqa (no.~150), nor does it agree with Ptolemy himself; besides, it seems that no Arab writer mentions this Sura\PrNote{1}{49}{Ptolemy’s other \Gr{Σοῦρα}, in Assyria, has not been identified.}. — If the longitude in the codex is right, the place falls a little east of Baghdad (no.~168); and in fact the Arabic writers know two cities called Sūrā in Iraq: one near the point where the canal of the same name (today the Euphrates proper) branched off from the Euphrates on its left bank, about 20–25 km north of Babylon; the other, the seat of the renowned Jewish school, is also marked on today’s maps, on the right bank of the Euphrates, at about 31°~50′ latitude, a little south of the city of Dīwāniyyeh. If the latitude \AR{لو} 36° in the codex were an error for \AR{لٮ} = \AR{لب} 32°, then a comparison with al-Battānī’s latitudes of Baghdad, 33°~9′, and Kufa, 31°~30′, would make it likely that this is the Sūrā north of Babylon, although the longitude is too great relative to Kufa’s 79°~30′ and agrees better with the other Sūrā, south of Dīwāniyyeh\PrNote{2}{49}{De Goeje discussed the two Arabic Sūrās and their canals in \emph{Zeitschr. der deutschen morgenländischen Gesellschaft}, vol.~XXXIX, 1885, pp.~7–15, and M. Streck the canals in \emph{Die alte Landschaft Babylonien nach den arab. Geographen}, Leiden 1900 ff., vol.~I, pp.~28–32. G. Le Strange gave a map of the region in the tenth century in \emph{Journal of the R. Geographical Society}, 1895.}.}

\TnNote{\TnKey{en-tn-p230}}{\Go{en-row-p230}{230}}{The name is unknown. In the latitude Lelewel proposed \AR{كب} 22° for \AR{لب} 32°, comparing \Gr{Ζαβρὰμ} or \Gr{Ζααρὰμ μητρόπολις} (VI, 7, 5)\footnote{The print has VI, 7,~4, after an error in the index of Nobbe’s edition; corrected in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.} 69°~20′, 22°~0′.}

\TnNote{\TnKey{en-tn-p231}}{\Go{en-row-p231}{231}}{The name is unknown; perhaps, with Lelewel, for \AR{عز} 77° in the codex we should read \AR{قعز} 177° and take this to be \Gr{Σῆρα μητρόπολις}\footnote{It lay near Ho-nan-fu, as Nallino adds in the \Go{en-nII.XXVIII}{Addenda (Part~II, p.~XXVIII)}.} (VI, 16, 8) 177°~0′, 38°~35′.}

\TnNote{\TnKey{en-tn-p232}}{\TnPage{50}\Go{en-row-p232}{232}}{\Gr{Νίσιβις Ἀρείας} (VI, 17, 7) 111°~0′, 35°~20′; cf. the general remarks at the end of the tables.}

\TnNote{\TnKey{en-tn-p233}}{\Go{en-row-p233}{233}}{I.e. «region of \emph{ʾwr}, domain of the king (or: of the king of the domain), and region of the Turks», unless \AR{ملك الملك} is an error for \AR{ملك الملوك} «of the king of kings» (cf. the title of the old Turkish kings, khāqān and khāqān of khāqāns). The name is unknown, and the numbers are without doubt wrong, for they fall in Arabia. It is very hard to believe that the Avars are meant, as Lelewel proposed; neither Ptolemy nor the Arabs knew them. Perhaps a better comparison is Lelewel’s with \Gr{Ναύαρις} (V, 9, 16) 70°~0′, 55°~0′, in Asiatic Sarmatia.}

\TnNote{\TnKey{en-tn-p234}}{\Go{en-row-p234}{234}}{Minutes of the latitude: the codex has \AR{نه} 55′ for \AR{يه} 15′; al-Khwārizmī 63°~0′, 12°~15′; Ibn Yūnus 63°~0′, 12°~15′ (Leiden codex, p.~133). The name is also corrupted in al-Farghānī, ed. Golius, p.~36, to \AR{الڡين}; in the Paris codex of the same al-Farghānī, no.~2504, f.~125v, line 2, \AR{العين}, the reading that John of Seville had before him in the twelfth century (\emph{Rudimenta astronomica Alfragrani}, Nuremberg 1537, ch. IX, f.~9r), when he translated «and Alam and Spring», which is a corruption in the edition for «and Alain, that is, Spring». So too Albohazen, p.~406, «Alcaz, whose lon. is 63, lat. 12» (cf. my notes at the end of al-Battānī’s tables); \emph{Tāj al-azyāj}, f.~68v: «city of \AR{القس}» 73°~0′, 12°~15′ (\AR{ىه}) in Yemen, of the first clime; and finally «city of \AR{القس}» on the celestial globe already mentioned under no.~221, which Dorn translates «die Stadt Kuss» (the city of Kuss). — I added the vowels in the belief that it is a corruption of \Gr{Ὄκηλις ἐμπόριον} (VI, 7, 7, and elsewhere) 75°~0′, 12°~0′, as M. Hartmann pointed out to me in a letter of 7 May 1895; in Arabia Felix, on the Red Sea near the Strait of Bāb al-Mandeb, around the village of Shēkh Saʿīd; Ritter XII (1848), pp.~243–44.}

\TnNote{\TnKey{en-tn-p235}}{\Go{en-row-p235}{235}}{Latitude: the codex has \AR{نه} 55° for \AR{يه} 15°, which Lelewel had already corrected. — Also \AR{مارا} in al-Khwārizmī 63°~0′, 15°~15′ (a coastal city); Ibn Yūnus (Leiden codex, p.~134) 63°~0′, 15°~15′ (\AR{ىه}); al-Farghānī, ch. IX, p.~36 ed. Golius («Mediae» in John of Seville’s translation, loc. cit.); Albohazen, p.~406, «Mery in the land of Yemen, whose long. is 63, lat. 15»; Quṭb al-Dīn al-Shīrāzī, \emph{Nihāyat al-idrāk}, f.~112r; and on the celestial globe mentioned at no.~221. The corrupt form \AR{ما وراء} appears in Ibn Rusta 96, line 9 and in the book \emph{Mufīd al-ʿulūm}\PrNote{1}{50}{In the edition the author is wrongly called Abū Bakr al-Khwārizmī (who died in 383 H, AD 993); for Jalāl al-Dīn al-Qazwīnī wrote the book at the beginning of the sixth century of the Hijra (twelfth century AD), cf. I. Goldziher, \emph{Die Sabbathinstitution im Islam}, 1901, pp. \textsc{xv–xvi}.}, Cairo 1310 H, p.~73; in both, for \AR{وما وراء تالة} we should restore \AR{ومارا وتبالة}, as in al-Farghānī. — Ptolemy’s (VI, 7, 37) \Gr{Μάρα μητρόπολις} 76°~0′, 18°~20′ is not a coastal city but an inland one; according to Sprenger, \emph{Alte Geographie Arabiens}, Bern 1875, p.~157, it is today’s Ṣaʿda, 200 km north of the city of Ṣanʿāʾ (no.~184). Caliph al-Maʾmūn’s geographers seem to have wrongly confused \Gr{Μάρα} with \Gr{Μούζα ἐμπόριον} (VI, 7, 7) 74°~30′, 14°~0′, on the coast; \Gr{Μούζα} may be today’s \emph{Mawzaʿ} or \emph{Mūzaʿ}, which, however, now lies about 32 km east of the sea and the city of Makhā (Mokha); Ritter XII (1848), pp.~769–70.}

\TnNote{\TnKey{en-tn-p236}}{\Go{en-row-p236}{236}}{I do not know what it is. Latitude: the codex has \AR{نج} 53° for \AR{يج} 13°; al-Khwārizmī «city of \AR{مرهوذا}» (m.r.h.w.dhā) 69°~0′, 13°~0′, in the first clime.}

\TnNote{\TnKey{en-tn-p237}}{\Go{en-row-p237}{237}}{Al-Khwārizmī and Ibn Yūnus 71°~0′, 12°~30′ (read 14°~30′) in the first clime. This means \emph{Shibām}, once the chief city of the region of Ḥaḍramūt; on the 1 : 800000 map appended to L. Hirsch, \emph{Reise in Süd-Arabien, Mahra-Land und Ḥaḍramūt}, Leiden 1897, it is at 48°~25′ E of Greenwich, 16°~37′ $\tfrac{1}{2}$ N.}

\TnNote{\TnKey{en-tn-p238}}{\Go{en-row-p238}{238}}{I.e. «City of aromatics» = \Gr{Ἀρώματα ἐμπόριον} (IV, 7, 10) 83°~0′, 6°~0′. In the latitude, for \AR{د} 4° in the codex I read \AR{ه} 5°, following al-Khwārizmī’s perfectly certain numbers, 72°~0′, 5°~30′; cf. my \emph{Al-Ḫuwârizmî e il suo rifacimento etc.}, p.~28, note 4. Albohazen, p.~406: «city of Datyb, whose lon. is 122 deg. and lat. \TnPage{51}4 deg.». It was on the eastern coast of Africa, on the stretch we call \emph{Benādir}. Some corrupted the latitude to 15°~30′, among them Ibn Yūnus, loc. cit., 72°~0′, 15°~30′; the later astronomers therefore put the city in the province of Yemen in Arabia: \emph{Tāj al-azyāj}, f.~69v, 82°~0′, 15°~30′ in Yemen; Quṭb al-Dīn al-Shīrāzī, \emph{Nihāya}, f.~112r, «Climate I ... passes through the Persian Gulf and the Arabian Peninsula, then through the southern end of [the province of] the Hijaz and very many cities of [the province of] Yemen, such as al-Mayd (codex \AR{المد}), Medīnat al-Ṭīb, M.ʿallā (\AR{معَلَّا}), Ḥaḍramūt, Ṣanʿāʾ ...». Finally, in AD 1594, the Persian writer Abū l-Faẓl ʿAllāmī, \emph{Āyīn-i-Akbarī} edited by H. Blochmann, Calcutta 1867–1877, vol.~II, p.~31, also puts the city in Yemen, so that the English translators could make nothing of it (translated by H. Blochmann and H. S. Jarrett, Calcutta 1873–94, vol.~III, p.~54).}

\TnNote{\TnKey{en-tn-p239}}{\Go{en-row-p239}{239}}{The codex has \AR{المزد} for \AR{المند} or \AR{الميد}; for it is still uncertain whether al-Mand or al-Mayd is the true reading. Al-Khwārizmī knows of a large island, al-Mayd (al-Mand) or al-Kurk\PrNote{1}{51}{On de Goeje’s advice, \AR{الكرل} in al-Khwārizmī and al-Farghānī, \AR{الكول} in Ibn Rusta 96, and al-Kark in Yāqūt, I, 29, should be corrected in this way. Albohazen, p.~406: «island of Calcul», i.e. D-alcul = \AR{الكول}.}, watered by a river and containing three cities, one of which is at 107°~0′, 9°~0′ (so too Ibn Yūnus, cf. my \emph{al-Ḫuwârizmî e il suo rifacimento etc.} p.~39); \emph{Tāj al-azyāj} f.~70v: «city of al-Mayd in India (al-Hind) 97°~0′ (sic), 9°~0′»; cf. Quṭb al-Dīn al-Shīrāzī in the note to no.~238. The al-Mayd were a people of pirates\footnote{Nallino cites a later work of de Goeje on them in the \Go{en-nII.XXIX}{Addenda (Part~II, p.~XXIX)}.} living four and a half days’ journey east of the mouths of the Indus, often mentioned by Arabic writers of the ninth and tenth centuries; cf. Elliot, \emph{The history of India as told by its own historians}, London 1867–77, vol.~I, pp.~508 ff., 519–531; de Goeje, \emph{Bijdrage tot de geschiedenis der Zigeuners}, in Verslagen en Mededeelingen der k. Ak. van Wetenschappen, Literature Section, 2nd series, vol.~V, Amsterdam 1876, pp.~59–61, 68, 70.}

\TnNote{\TnKey{en-tn-p240}}{\Go{en-row-p240}{240}}{Without the article, M.ʿlā (or M.ʿllā) in al-Khwārizmī 73°~0′, 12°~45′, Ibn Yūnus 73°~15′ (or 55′ \AR{ىه}), 14°~45′, Quṭb al-Dīn al-Shīrāzī f.~112r (where M.ʿallā, cf. the note to no.~238), Qāḍī-zādeh on the \emph{Tadhkira}, treatise III, ch. I, f.~124v, and Abū l-Faẓl ʿAllāmī, vol.~II, 31 (translation III, 54, where the translators read Muʿallā and wrongly think it a city in the Hijaz), all of whom place it in clime I and in the province of Yemen. I do not know what it is.}

\TnNote{\TnKey{en-tn-p241}}{\Go{en-row-p241}{241}}{Al-Khwārizmī 78°~0′, 15°~0′; it is Ẓafār in the province of Mahra (not the one in no.~97), whose ruins stand near the villages of Reysūt and Khōr al-belid, on the ocean coast, not far from Mirbāṭ; latitude about 17° N. Ritter XII (1847), pp.~251–55; Ed. Glaser, \emph{Skizze der Geschichte und Geographie Arabiens bis zum Propheten Muhammad}, Berlin 1890, vol.~II, p.~181.}

\TnNote{\TnKey{en-tn-p242}}{\Go{en-row-p242}{242}}{I corrected the codex’s \AR{صد} 64° and \AR{نز} 57° to \AR{عد} 74° and \AR{يز} 17°, following Lelewel’s lead; al-Khwārizmī 64°~0′, 17°~10′; \Gr{Σάβη} (VI, 7, 38) 73°~40′, 17°~10′. It is today’s \emph{Mārib}, about 100 km east-north-east of Ṣanʿāʾ (no.~184). Its latitude, then, ought to differ little from Ṣanʿāʾ’s; the discrepancy comes from the fact that al-Khwārizmī and al-Battānī follow Ptolemy for Sabaʾ, but for Ṣanʿāʾ they follow that city’s astronomers. For those astronomers, according to al-Hamdānī, p.~44 (and cf. 25–26 on Ptolemy), put Ṣanʿāʾ at 14°~30′ lat., Mārib at 14°~40′.}

\TnNote{\TnKey{en-tn-p243}}{\Go{en-row-p243}{243}}{Al-Khwārizmī 65°~0′, 17°~0′. A territory in Arabia in the present-day province of ʿAsīr; the capital lay near the head of the Wādī Bīsheh torrent, at the same latitude, according to al-Hamdānī p.~186, line 22, as Kutneh, where the province of the Hijaz begins, namely 17° $\tfrac{1}{10}$ + $\tfrac{1}{6}$ + $\tfrac{1}{20}$ = 17°~19′. Cf. the note to no.~245.}

\TnNote{\TnKey{en-tn-p244}}{\Go{en-row-p244}{244}}{For the codex’s \AR{نح} 58° in the latitude I restore \AR{يح} 18° with Lelewel. Al-Khwārizmī: «Mahra [of the province] of Yemen\PrNote{2}{51}{In the older Arab geographers Yemen sometimes included the province of Ḥaḍramūt itself, as did \Gr{Ἀραβία Εὐδαίμων} among the Greeks; cf. al-Hamdānī, pp.~51 and 85.}, in clime II, 64°~0′, 18°~30′»; Ibn Yūnus 65°~0′ (where \AR{سه} is a copying error for \AR{سد} 64°), \TnPage{52}18°~30′; \emph{Tāj al-azyāj} f.~69r: «Mahra in Yemen, 74°~0′, 13°~30′ (\AR{يج} 13° for \AR{يح} 18°)». The longitude does not fit the well-known region of Mahra between Ḥaḍramūt and Oman; either it is an error by al-Khwārizmī (and the others who followed him), or the place is unknown to me. Al-Farghānī, ch. IX, p.~35 ed. Golius, and following him Ibn Rusta 96, place the city of Mahra in clime I, which makes it clear that in the latitude they read 13°~30′ for 18°~30′; in the longitude, however, they had al-Khwārizmī’s numbers, for they name Mahra along with Jorash and Sabaʾ. Lelewel wished to compare \Gr{Μαράσδου} (VI, 7, 36) 74°~30′, 18°~30′.}

\TnNote{\TnKey{en-tn-p245}}{\Go{en-row-p245}{245}}{Al-Khwārizmī 66°~0′, 19°~0′; the longitude agrees quite well with Medina or Yathrib (no.~104), but better with al-Ṭāʾif (no.~193) if, with al-Khwārizmī, for \AR{عز} 77° we read \AR{عو} 76°. It is in the region today called ʿAsīr, on the pilgrims’ road from Ṣanʿāʾ to Mecca, about halfway between Sadwān and Raghdān; once very famous for the fertility of its valley. According to al-Hamdānī, p.~187, lines 5–6, the latitude is 18° $\tfrac{1}{3}$ + $\tfrac{3}{10}$ = 18°~38′; in al-Khwārizmī and al-Battānī it seems, then, to differ too much from the latitude of Jorash (no.~243).}

\TnNote{\TnKey{en-tn-p246}}{\Go{en-row-p246}{246}}{Al-Khwārizmī 74°~20′, 25°~45′. It was the chief city of the island of the same name (or Owāl, Awāl) in the Persian Gulf; cf. Wüstenfeld, \emph{Bahrein und Jemâma}, pp.~183–84.}

\TnNote{\TnKey{en-tn-p247}}{\Go{en-row-p247}{247}}{\Gr{Ὄμανον ἐμπόριον} (VI, 7, 36) 87°~20′, 19°~15′; al-Khwārizmī 84°~30′, 19°~45′. This means \emph{Ṣoḥār}, once the chief city of the province of Oman.}

\TnNote{\TnKey{en-tn-p248}}{\Go{en-row-p248}{248}}{With Lelewel, for \AR{صد} 64° in the longitude I restore \AR{ٯد} = \AR{قد} 104°; but the true reading may be \AR{ٯٮ} = \AR{قب} 102°, for al-Khwārizmī quite certainly has 92°~20′, 23°~30′. On the coast of Sind, east of al-Daybul (no.~189); it is uncertain whether the true form of the name is al-Nīrūn \AR{النيرون} or al-Bīrūn \AR{البيرون}\footnote{The place is now Ḥaydarābād in Sindh, as Nallino adds in the \Go{en-nII.XXIX}{Addenda (Part~II, p.~XXIX)}.}. Cf. Elliot, \emph{The history of India}, vol.~I, p.~396 f.}

\TnNote{\TnKey{en-tn-p249}}{\Go{en-row-p249}{249}}{I do not know the name; the numbers belong to Egypt, not Yemen.}

\TnNote{\TnKey{en-tn-p250}}{\Go{en-row-p250}{250}}{Latitude: the codex has \AR{له} 35° for \AR{كه} 25°; al-Khwārizmī 55°~30′, 26°~50′; \Gr{Πανόπολις} (IV, 5, 72) 62°~0′, 27°~20′. On the right bank of the Nile.}

\TnNote{\TnKey{en-tn-p251}}{\Go{en-row-p251}{251}}{The latitude is plainly wrong; al-Khwārizmī 60°~0′, 23°~0′; \Gr{Ἀπόλλωνος πόλις μικρά} («Lesser Apollinopolis», IV, 5, 73) 62°~30′, 25°~50′. On the right bank of the Nile, north of Thebes.}

\TnNote{\TnKey{en-tn-p252}}{\Go{en-row-p252}{252}}{\Gr{Κλύσμα} (IV, 5, 14) 63°~20′, 28°~50′; al-Khwārizmī 56°~30′, 28°~20′. Its ruins are 1\,$\tfrac{1}{2}$ km north of \emph{Suez} (al-Suways, commonly \emph{al-Suwēs}), whose Tewfik (Tawfīq) lighthouse, 3 km south-west of the city, is at 32°~33′ 30″ E of Greenwich, 29°~56′ 9″ N. Cf. Quatremère, \emph{Mémoires géographiques et historiques sur l’Égypte}, Paris 1811, vol.~I, pp.~151–88 and 514, who showed, against the opinion of Gosselin and Langlès, that Clysma and al-Qolzum were one city, not two.}

\TnNote{\TnKey{en-tn-p253}}{\Go{en-row-p253}{253}}{The latitude is wrong beyond doubt; cf. Medina or Yathrib (no.~104), and al-Khwārizmī 64°~20′, 24°~0′. It was the port of Medina, not Mecca; its ruins are at 23°~40′ lat. N, where there is a small bay, \emph{Sherm Burayka}, 12–15 km north of the promontory of Rās al-Abyaḍ; Ritter, XII (1847), pp.~182–83.}

\TnNote{\TnKey{en-tn-p254}}{\Go{en-row-p254}{254}}{In the latitude, for \AR{مه} 45° in the codex I read \AR{كه} 25° with Lelewel; al-Khwārizmī 73°~40′, 24° (or 25° as in Ibn Yūnus) 55′ (\AR{ىه} or 15′); cf. no.~246. Not far from the Persian Gulf; until the end of the sixth century of the Hijra the capital of the province of al-Aḥsāʾ (al-Baḥrayn); probably the place today called \emph{Wāb}.}

\TnNote{\TnKey{en-tn-p255}}{\Go{en-row-p255}{255}}{Al-Khwārizmī 88°~0′, 31°~45′. Once a large city in the province of Kirmān; today the name of a small district between 57°–58° E of Greenwich, 28° $\tfrac{1}{2}$ N, about 100 km south-west of Bam. R. Murdoch Smith found the ruins of the old city at a place called \emph{Shahr-i-Daqyānūs}, on the banks of the Khalīl-rūd, a little west of the village of Sarjaz; cf. G. Le Strange, \emph{The cities of Kirmān}, in Journal of the R. Asiatic Society, 1901, p.~282.}

\TnNote{\TnKey{en-tn-p256}}{\TnPage{53}\Go{en-row-p256}{256}}{Al-Khwārizmī 100°~0′, 28°~0′.}

\TnNote{\TnKey{en-tn-p257}}{\Go{en-row-p257}{257}}{Al-Khwārizmī 53°~0′, ..... 30′.}

\TnNote{\TnKey{en-tn-p258}}{\Go{en-row-p258}{258}}{Al-Khwārizmī 76°~35′, 36°~15′ (\AR{ىه} or 55′). It was a city and a region in the mountains of the province of Ṭabaristān (today Māzanderān), not far from the northern slope of Mount Elburz.}

\TnNote{\TnKey{en-tn-p259}}{\Go{en-row-p259}{259}}{Al-Khwārizmī 90°~0′, 31°~45′. It lay on the coast in the province of Mokrān, near the borders of Sind (India).}

\TnNote{\TnKey{en-tn-p260}}{\Go{en-row-p260}{260}}{Al-Khwārizmī 81°~0′, 32°~30′. A very old Persian city in the province of Kirmān; even Yāqūt himself no longer knew its site.}

\TnNote{\TnKey{en-tn-p261}}{\Go{en-row-p261}{261}}{In the latitude the codex has \AR{ىد}, which I read as \AR{لٮ} = \AR{لب} 32°; al-Khwārizmī 83°~0′, 32°~0′. Until the middle of the fourth century of the Hijra (tenth century AD) the capital of the province of Kirmān; after AD 1400 unknown. Today the name of a district (Sīrjān) between 55° $\tfrac{1}{2}$–56° $\tfrac{1}{2}$ E of Greenwich, 29°–30° N, south of Mount Kūh-i-Pārīz and west of the small district of Bardsīr \AR{بردسير}; its chief town is Saʿīd-ābād, about 200 km east of Lake Bakhtegān or Nīrīz. A. Houtum-Schindler (\emph{Journal of the R. Asiatic Society}, 1898) thinks the old city of Sīrajān is today’s \emph{Saʿīd-ābād}; but G. Le Strange, \emph{The cities of Kirmān} (in Journ. R. Asiat. Soc. 1900, pp.~282–83, 285–90), infers from the Arabic accounts that it stood where \emph{Bahrām-ābād} now stands, the chief town of the district of Rafsinjān, north of Mount Kūh-i-Pārīz and west of the city of Kirmān, at 55°~56′ $\tfrac{1}{2}$ E of Greenwich, 30°~27′ $\tfrac{1}{2}$ N according to A. Stahl’s maps. The difference in latitude, then, is too small relative to Jīruft (no.~255), the difference in longitude too large.}

\TnNote{\TnKey{en-tn-p262}}{\Go{en-row-p262}{262}}{Longitude: the codex has \AR{فه ل} 85°~30′, but cf. nos.~172, 263, 264; in the latitude, for \AR{نز} 57° I read \AR{لو} 36°; al-Khwārizmī 75°~30′, 36°~15′. It is also called \emph{Demāwend}, which is today’s name; east of Tehran, on Stahl’s maps 52°~2′ $\tfrac{1}{4}$ E of Greenwich, 35°~33′ $\tfrac{1}{2}$ N.}

\TnNote{\TnKey{en-tn-p263}}{\Go{en-row-p263}{263}}{Al-Khwārizmī 77°~20′, 37°~45′. In today’s province of Māzanderān on the Hārhāz or Lār River; on A. F. Stahl’s maps 52°~26′ $\tfrac{1}{2}$ E of Greenwich, 36°~25′ N; the old city lay a little west of the present one, as J. de Morgan relates, \emph{Mission scientifique en Perse}, Paris 1894–96, vol.~I, pp.~170–78.}

\TnNote{\TnKey{en-tn-p264}}{\Go{en-row-p264}{264}}{Al-Khwārizmī 77°~50′, 38°~0′. Today \emph{Sārī}; on Stahl’s maps 53°~2′ $\tfrac{1}{4}$ E of Greenwich, 36°~33′ 20″ N; J. de Morgan, vol.~I, pp.~165–68.}

\TnNote{\TnKey{en-tn-p265}}{\Go{en-row-p265}{265}}{The codex has \AR{اطربزنده}, but Yāqūt, Ibn Ḥawqal, al-Iṣṭakhrī, al-Muqaddasī, al-Masʿūdī always have \AR{اطرابزندة} or \AR{طرابزندة}. \Gr{Τραπεζοῦς} (V, 6, 5) 70°~45′, 43°~5′. Today in Italian \emph{Trebisonda}, in Turkish \emph{Ṭrabizōn} \AR{طربزون}; 39°~46′ 24″ E of Greenwich, 41°~1′ 0″ N.}

\TnNote{\TnKey{en-tn-p266}}{\Go{en-row-p266}{266}}{The codex has \AR{خونى}. A very well-known city in the province of Ādharbayjān, north-north-west of Lake Urmiya; today they pronounce its name \emph{Khōy}.}

\TnNote{\TnKey{en-tn-p267}}{\Go{en-row-p267}{267}}{Al-Khwārizmī 91°~10′, 36°~40′. It lay between Samarkand and the Sayḥūn River (Syr Darya, the Jaxartes); in its territory were the cities of Zāmīn and Dīzak, which still exist (Saamin, Dshizak on maps).}

\TnNote{\TnKey{en-tn-p268}}{\Go{en-row-p268}{268}}{Al-Khwārizmī 75° (or 74° ?) 15′, 31°~0′. On the left bank of the Shaṭṭ al-ʿArab and, until the thirteenth century, on the coast of the Persian Gulf, from which it is now about 30 km away; north-north-west of the city of Fāw. Ritter, X (1843), pp.~53–54, 182, 280.}

\TnNote{\TnKey{en-tn-p269}}{\Go{en-row-p269}{269}}{In the latitude, for \AR{له} 35° I read \AR{لز} 37° with Lelewel; al-Khwārizmī 82°~50′, 37°~0′. Once the chief city of the province of Khorasan; today a small village north-north-west of the city of Mashhad; Ritter, VIII (1838), pp.~287–92.}

\TnNote{\TnKey{en-tn-p270}}{\TnPage{54}\Go{en-row-p270}{270}}{For \AR{ڧو} 106° in the codex (in the Maghribi script \AR{ڧ} = \AR{ق}), I restore \AR{ضد} 94° in the longitude with Lelewel; al-Khwārizmī 83°~20′, 38°~0′. On the road from Nishapur to Merv, near the right bank of the Herī-rūd; today’s Sarakhs is on the opposite bank.}

\TnNote{\TnKey{en-tn-p271}}{\Go{en-row-p271}{271}}{Al-Khwārizmī 68°~30′, 33°~15′. On the right bank of the Euphrates, at 42°~52′ 15″ E of Greenwich, 33°~38′ 8″ N according to Chesney’s astronomical observations; Ritter, XI (1844), pp.~749–62.}

\TnNote{\TnKey{en-tn-p272}}{\Go{en-row-p272}{272}}{For \AR{ضح} 98° in the codex I read \AR{صح} 68° in the longitude; \Gr{Ἄραδος} (V, 15, 27) 68°~0′, 34°~30′. It is surprising that al-Battānī kept the Greek name, since the Arabs have always said Arwād (today \emph{Arwād} or \emph{Ruwād}), as in Hebrew \emph{Arwād} and Assyrian \emph{Arwada}. A small island and city on the Syrian coast between Tripoli (no.~123) and Laodicea (no.~122).}

\TnNote{\TnKey{en-tn-p273}}{\Go{en-row-p273}{273}}{\Gr{Ἱεροσόλυμα} (V, 16, 8) 66°~0′, 31°~40′; al-Khwārizmī 56°~0′, 32°~5′. Church of the Holy Sepulcher 35°~13′ 6″ E of Greenwich, 31°~46′ 30″ N.}

\setcounter{footnote}{0}\NHead{tno-stars}{On pp. 144–177: the star catalogue\PrNote{1}{144}{See the general remarks after the end of all the tables.}}{On pp. 144\9040\023177: the star catalogue}

{\small\noindent The number of a note opens the row of the star in the \Go{en-tab-stars}{English catalogue}. B. is Baily, H. Halma, L. Liechtenstein’s Almagest of 1515, Pt. the reading in which these three agree, S. al-Ṣūfī, Pts. the magnitudes in al-Ṣūfī’s copies of the Almagest, Arg. Argelander, cod. the codex of the Escorial. Nallino explains them on \Go{en-nII.273}{p.~273}; his remarks on the catalogue begin on \Go{en-T30}{p.~269}, and his supplement to these notes is on \Go{en-nII.278}{pp.~278–283}.\par}\medskip

{\small\noindent\raggedright \Go{en-tc-UrsaMinor}{Ursa~Minor} \textperiodcentered{} \Go{en-tc-UrsaMajor}{Ursa~Major} \textperiodcentered{} \Go{en-tc-Draco}{Draco} \textperiodcentered{} \Go{en-tc-Cepheus}{Cepheus} \textperiodcentered{} \Go{en-tc-Bootes}{Boötes} \textperiodcentered{} \Go{en-tc-CoronaBorealis}{Corona~Borealis} \textperiodcentered{} \Go{en-tc-Hercules}{Hercules} \textperiodcentered{} \Go{en-tc-Lyra}{Lyra} \textperiodcentered{} \Go{en-tc-Cygnus}{Cygnus} \textperiodcentered{} \Go{en-tc-Cassiopea}{Cassiopeia} \textperiodcentered{} \Go{en-tc-Perseus}{Perseus} \textperiodcentered{} \Go{en-tc-Auriga}{Auriga} \textperiodcentered{} \Go{en-tc-Ophiuchus}{Ophiuchus} \textperiodcentered{} \Go{en-tc-Serpens}{Serpens} \textperiodcentered{} \Go{en-tc-Sagitta}{Sagitta} \textperiodcentered{} \Go{en-tc-Aquila}{Aquila} \textperiodcentered{} \Go{en-tc-Delphinus}{Delphinus} \textperiodcentered{} \Go{en-tc-Equuleus}{Equuleus} \textperiodcentered{} \Go{en-tc-Pegasus}{Pegasus} \textperiodcentered{} \Go{en-tc-Andromeda}{Andromeda} \textperiodcentered{} \Go{en-tc-Triangulum}{Triangulum} \textperiodcentered{} \Go{en-tc-Aries}{Aries} \textperiodcentered{} \Go{en-tc-Taurus}{Taurus} \textperiodcentered{} \Go{en-tc-Gemini}{Gemini} \textperiodcentered{} \Go{en-tc-Cancer}{Cancer} \textperiodcentered{} \Go{en-tc-Leo}{Leo} \textperiodcentered{} \Go{en-tc-Virgo}{Virgo} \textperiodcentered{} \Go{en-tc-Libra}{Libra} \textperiodcentered{} \Go{en-tc-Scorpius}{Scorpius} \textperiodcentered{} \Go{en-tc-Sagittarius}{Sagittarius} \textperiodcentered{} \Go{en-tc-Capricornus}{Capricornus} \textperiodcentered{} \Go{en-tc-Aquarius}{Aquarius} \textperiodcentered{} \Go{en-tc-Pisces}{Pisces} \textperiodcentered{} \Go{en-tc-Cetus}{Cetus} \textperiodcentered{} \Go{en-tc-Orion}{Orion} \textperiodcentered{} \Go{en-tc-Eridanus}{Eridanus} \textperiodcentered{} \Go{en-tc-Lepus}{Lepus} \textperiodcentered{} \Go{en-tc-CanisMaior}{Canis~Major} \textperiodcentered{} \Go{en-tc-CanisMinor}{Canis~Minor} \textperiodcentered{} \Go{en-tc-Crater}{Crater} \textperiodcentered{} \Go{en-tc-Corvus}{Corvus} \textperiodcentered{} \Go{en-tc-Centaurus}{Centaurus} \textperiodcentered{} \Go{en-tc-Lupus}{Lupus} \textperiodcentered{} \Go{en-tc-Ara}{Ara} \textperiodcentered{} \Go{en-tc-CoronaAustralis}{Corona~Australis} \textperiodcentered{} \Go{en-tc-PiscisAustralis}{Piscis~Austrinus}\par}

\TnHead{UrsaMinor}{\TnPage{144}Ursa Minor}

\TnNote{\TnKey{en-tn-UrsaMinor-1}}{\Go{en-row-UrsaMinor-1}{1}}{The codex has «at the end of the knee» (\AR{ركبة} for \AR{ذنب}).}

\TnNote{\TnKey{en-tn-UrsaMinor-2}}{\Go{en-row-UrsaMinor-2}{2}}{Longitude: the codex has \AR{قا ك} 101°~20′ for \AR{فز ى} 87°~10′ (as in Pt. and S.) or \AR{فا م} 81°~40′ (as in one codex of Ptolemy).}

\TnNote{\TnKey{en-tn-UrsaMinor-3}}{\Go{en-row-UrsaMinor-3}{3}}{The codex has «in the second» \AR{الثاني} for «in the following» \AR{التالي}; Pt. \Gr{ἐν τῇ ἑπομένῃ πλευρᾷ}, as in S. — Longitude: the codex has \AR{قنج} 153° for \AR{قيح} 118°; the minutes agree with L. and S. (but H. and B. have 40′)\footnote{The print has 30′; Nallino corrects it on \Go{en-nII.278}{p.~278}.}. — Minutes of the latitude: the codex has \AR{ى} 10′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-UrsaMinor-4}}{\Go{en-row-UrsaMinor-4}{4}}{The codex has «in the second», as in no.~3. — Longitude: the codex has \AR{قنز} 157° for \AR{قكز} 127°.}

\TnHead{UrsaMajor}{Ursa Major}

\TnNote{\TnKey{en-tn-UrsaMajor-1}}{\Go{en-row-UrsaMajor-1}{1}}{Longitude: the codex has \AR{قعو} 176° for \AR{ضو} 96°. — Minutes of the latitude: the codex has \AR{كب} 22′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-UrsaMajor-6}}{\TnPage{145}\Go{en-row-UrsaMajor-6}{6}}{Degrees of the longitude: the codex has \AR{قلج} 133° for \AR{قكج} 123°; minutes as in L. and S. (but B. and H. have 40′). — Minutes of the latitude: the codex has \AR{ى} 10′ for \AR{ل} 30′.}

\TnNote{\TnKey{en-tn-UrsaMajor-7}}{\Go{en-row-UrsaMajor-7}{7}}{Minutes of the longitude: the codex has \AR{\AbjadZero{}} 0′; L. and S. 20′; B. and H. 40′.}

\TnNote{\TnKey{en-tn-UrsaMajor-8}}{\Go{en-row-UrsaMajor-8}{8}}{Longitude: the codex has \AR{قلج ل} 133°~30′ for \AR{قلد ى} 134°~10′.}

\TnNote{\TnKey{en-tn-UrsaMajor-9}}{\Go{en-row-UrsaMajor-9}{9}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — Latitude: the codex has \AR{مط} 49° for \AR{كط} 29°.}

\TnNote{\TnKey{en-tn-UrsaMajor-10}}{\Go{en-row-UrsaMajor-10}{10}}{Latitude: the codex has \AR{نه} 55′ for \AR{يه} 15′.}

\TnNote{\TnKey{en-tn-UrsaMajor-11}}{\Go{en-row-UrsaMajor-11}{11}}{The codex has «southern»! — Latitude: the codex has \AR{مه} 45° for \AR{كه} 25°.}

\TnNote{\TnKey{en-tn-UrsaMajor-12}}{\Go{en-row-UrsaMajor-12}{12}}{Latitude: the codex has \AR{كح} 28° for \AR{كه} 25°.}

\TnNote{\TnKey{en-tn-UrsaMajor-13}}{\Go{en-row-UrsaMajor-13}{13}}{Longitude: the codex has \AR{قعج} 173° for \AR{قمج} 143°.}

\TnNote{\TnKey{en-tn-UrsaMajor-16}}{\Go{en-row-UrsaMajor-16}{16}}{Latitude: the codex has \AR{نط} 59° for \AR{لط} 39°.}

\TnNote{\TnKey{en-tn-UrsaMajor-17}}{\Go{en-row-UrsaMajor-17}{17}}{Latitude: the codex has \AR{نز} 57° for \AR{يز} 17°.}

\TnNote{\TnKey{en-tn-UrsaMajor-19}}{\Go{en-row-UrsaMajor-19}{19}}{Latitude: the codex has \AR{كد} 24° for \AR{كب} 22°; minutes as in B. and H., but L. and S. have 45′. — Baily: «I cannot find any star that corresponds with the position given by Ptolemy».}

\TnNote{\TnKey{en-tn-UrsaMajor-20}}{\Go{en-row-UrsaMajor-20}{20}}{The latitude differs from B., H. and S. (which have 23°~0′) and from L. (23°~15′). Perhaps the error was already in some Greek copy (\Gr{κγ}′ 20° $\tfrac{1}{3}$ for \Gr{κγ} 23°). — Baily: «I cannot find any star that corresponds with the position given by Ptolemy».}

\TnHead{Draco}{\TnPage{146}Draco}

\TnNote{\TnKey{en-tn-Draco-1}}{\Go{en-row-Draco-1}{1}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Draco-2}}{\Go{en-row-Draco-2}{2}}{Longitude: the codex has \AR{رنا ى} 251°~10′ for \AR{رن ن} 250°~50′. — Latitude: the codex has \AR{ى} 10′ for \AR{ل} 30′.}

\TnNote{\TnKey{en-tn-Draco-3}}{\Go{en-row-Draco-3}{3}}{Latitude: the codex has \AR{عد} 74° for \AR{عه} 75°.}

\TnNote{\TnKey{en-tn-Draco-4}}{\Go{en-row-Draco-4}{4}}{Latitude: the codex has \AR{فه} 85° for \AR{فد} 84°.}

\TnNote{\TnKey{en-tn-Draco-7}}{\Go{en-row-Draco-7}{7}}{Latitude: the codex has \AR{مه} 45′ for \AR{ٮه} = \AR{يه} 15′; B., H. and S. 15′; L. 35′ (\AR{له}).}

\TnNote{\TnKey{en-tn-Draco-8}}{\Go{en-row-Draco-8}{8}}{Longitude: the codex has \AR{م} 40′ for \AR{لـ} 20′.}

\TnHead{Cepheus}{Cepheus}

\TnNote{\TnKey{en-tn-Cepheus-2}}{\Go{en-row-Cepheus-2}{2}}{Latitude: the codex has \AR{يه} 15′ for \AR{\AbjadZero{}} 0′. — Magnitude: the codex has «4 greater»; but «greater» undoubtedly belongs to the following star, as in Pts., L., S. and Arg.}

\TnNote{\TnKey{en-tn-Cepheus-3}}{\Go{en-row-Cepheus-3}{3}}{Longitude: the codex has \AR{صح يج} 68°~13′ for \AR{يح م} 18°~40′. — Magnitude in the codex 4, but cf. the preceding note.}

\TnNote{\TnKey{en-tn-Cepheus-4}}{\Go{en-row-Cepheus-4}{4}}{The codex has «middle» \AR{المتوسط}; if that were right, the longitude would have to be 358°~30′ and the latitude 61°~15′. Cf. no.~10 of Boötes. — Longitude: the codex has \AR{يج} 13′ for \AR{ل} 30′; magnitude: the codex has \AR{د} 4 (which would agree with «middle») for \AR{ه} 5.}

\TnHead{Bootes}{\TnPage{147}Boötes}

\TnNote{\TnKey{en-tn-Bootes-2}}{\Go{en-row-Bootes-2}{2}}{H. wrongly has latitude 57°~50′.}

\TnNote{\TnKey{en-tn-Bootes-3}}{\Go{en-row-Bootes-3}{3}}{Magnitude in the codex as in Pts. and S.; L. 4; Arg. 3.}

\TnNote{\TnKey{en-tn-Bootes-4}}{\Go{en-row-Bootes-4}{4}}{Pt. and S.: «the more northerly of the two below the shoulder, on the staff». — Latitude in the codex as in H.; but for \AR{ل} 30′ we should probably restore \AR{ى} 10′, as in B., L. and S. — Magnitude as in B., H., L. and Pts.; S. «5 greater». — Baily: «I am uncertain whether to designate this star as Flamsteed's 1 or 2 \emph{Coronae Borealis}»; Schjellerup, p.~65, note 1, proposes \Gr{η} Coronae, but not without hesitation.}

\TnNote{\TnKey{en-tn-Bootes-5}}{\Go{en-row-Bootes-5}{5}}{Perhaps for \AR{والرباط} «and the band» we should read \AR{وهي الرباط} «that is, the band»; Pt. \Gr{ὁ ἐπὶ τοῦ δεξιοῦ μηροῦ ἐν τῷ περιζώματι}.}

\TnNote{\TnKey{en-tn-Bootes-6}}{\Go{en-row-Bootes-6}{6}}{Latitude: the codex has \AR{ل} 30′ for \AR{ى} 10′; magnitude as in Pts. and S. (L. without «greater»).}

\TnNote{\TnKey{en-tn-Bootes-7}}{\Go{en-row-Bootes-7}{7}}{Longitude: the codex has \AR{قصو} 166° for \AR{قضو} 196°.}

\TnNote{\TnKey{en-tn-Bootes-8}}{\Go{en-row-Bootes-8}{8}}{Longitude: the codex has \AR{قعب ى} 172°~10′ for \AR{قفب ل} 182°~30′.}

\TnNote{\TnKey{en-tn-Bootes-10}}{\Go{en-row-Bootes-10}{10}}{The codex has «middle»; an error like the one in no.~4 of Cepheus. — Longitude: the codex has \AR{ى} 10′ for \AR{ل} 30′; magnitude: the codex has \AR{ج} 3 for \AR{د} 4.}

\TnHead{CoronaBorealis}{Corona Borealis\footnote{The print has Corona Australis, by mistake.}}

\TnNote{\TnKey{en-tn-CoronaBorealis-1}}{\Go{en-row-CoronaBorealis-1}{1}}{Magnitude as in L.; but Pts., S. and Arg. are without «greater».}

\TnNote{\TnKey{en-tn-CoronaBorealis-2}}{\Go{en-row-CoronaBorealis-2}{2}}{Magnitude as in L. and Arg.; Pts. and S. are without «greater».}

\TnHead{Hercules}{\TnPage{148}Hercules}

\TnNote{\TnKey{en-tn-Hercules-5}}{\Go{en-row-Hercules-5}{5}}{Magnitude as in L. and Pts.; S. and Arg. 5; B. and H. 4.}

\TnNote{\TnKey{en-tn-Hercules-6}}{\Go{en-row-Hercules-6}{6}}{Magnitude as in L. and Pts.; S. 4; Arg. 3 lesser.}

\TnNote{\TnKey{en-tn-Hercules-7}}{\Go{en-row-Hercules-7}{7}}{Magnitude in L., Pts. and Arg. 4 greater; B. and H. 4; S. 4.}

\TnNote{\TnKey{en-tn-Hercules-8}}{\Go{en-row-Hercules-8}{8}}{Longitude: the codex has \AR{ركز} 227° for \AR{ركد} 224°. — Latitude in the codex as in H.; B. 53°~0′; L. 56°~10′; S. 53°~10′. — Magnitude as in L. and Arg.; Pts. and S. 3; B. and H. 4.}

\TnNote{\TnKey{en-tn-Hercules-9}}{\Go{en-row-Hercules-9}{9}}{Longitude: the codex has \AR{رله} 235° for \AR{رلب} 232°.}

\TnNote{\TnKey{en-tn-Hercules-10}}{\Go{en-row-Hercules-10}{10}}{Magnitude as in L. and Pts.; S. and Arg. 4.}

\TnNote{\TnKey{en-tn-Hercules-11}}{\Go{en-row-Hercules-11}{11}}{Longitude: the codex has \AR{ركج ى} 223°~10′ for \AR{ركا ن} 221°~50′. — Latitude as in H. (\Gr{ξδ}); but L., B. and S. have the better reading, 60°~15′ (\Gr{ξ ιε}′). Magnitude as in L. and Pts.; B., H. and S. 4; Arg. 3.}

\TnHead{Lyra}{Lyra}

\TnNote{\TnKey{en-tn-Lyra-1}}{\Go{en-row-Lyra-1}{1}}{Odd description of the star; Pt. \Gr{ὁ λαμπρὸς ἐπὶ τοῦ ὀστράκου καλούμενος λύρα} «the bright star on the shell (of the tortoise); called \textbf{Lyra}».}

\TnNote{\TnKey{en-tn-Lyra-2}}{\Go{en-row-Lyra-2}{2}}{Magnitude as in Pts. and S.; L. and Arg. 4.}

\TnNote{\TnKey{en-tn-Lyra-3}}{\Go{en-row-Lyra-3}{3}}{Magnitude as in Pts. and S.; L. and Arg. 4.}

\TnNote{\TnKey{en-tn-Lyra-4}}{\Go{en-row-Lyra-4}{4}}{Odd description; Pt.: \Gr{ὁ νοτιώτερος αὐτῶν} (i.e. \Gr{τῶν ἐν τῷ ζυγώματι προηγουμένων β}) «the more southerly of them (i.e. of the two preceding stars on the crossbar of the lyre)».}

\TnNote{\TnKey{en-tn-Lyra-5}}{\TnPage{149}\Go{en-row-Lyra-5}{5}}{Pt.: \Gr{ὁ νοτιώτερος αὐτῶν} (i.e. \Gr{τῶν ἐν τῷ ζυγώματι ἑπομένων β}) «the more southerly of them (i.e. of the two following stars on the crossbar of the lyre)». — Longitude in the codex as in H.; but B., L. and S. have the better reading, 275°~10′; so perhaps \AR{رعب} 272° is an error for \AR{رعه} 275°. — Magnitude as in L. and Pts. (H. and B. 4); S. and Arg. 5 lesser.}

\TnNote{\TnKey{en-tn-Lyra-6}}{\Go{en-row-Lyra-6}{6}}{Pt.: \Gr{τῶν ἐν τῷ ζυγώματι προηγουμένων β ὁ βορειότερος} «the more northerly of the two preceding stars on the crossbar of the lyre». — Latitude: the codex has \AR{م} 40′ for \AR{ى} 10′.}

\TnNote{\TnKey{en-tn-Lyra-7}}{\Go{en-row-Lyra-7}{7}}{Pt.: \Gr{τῶν ἐν τῷ ζυγώματι ἑπομένων β ὁ βορειότερος} «the more northerly of the two following stars on the crossbar of the lyre».}

\TnHead{Cygnus}{Cygnus}

\TnNote{\TnKey{en-tn-Cygnus-1}}{\Go{en-row-Cygnus-1}{1}}{Longitude: the codex has \AR{رفز لـ} 287°~20′ for \AR{رفد ن} 284°~50′, which no.~27 of the table of the states of the fixed stars for the year 1211 requires (f.~238r); Pt. and S. 285°~40′. — Latitude as in L. and S.; B. and H. 49°~0′.}

\TnNote{\TnKey{en-tn-Cygnus-2}}{\Go{en-row-Cygnus-2}{2}}{Magnitude: the codex has \AR{ج} 3 for \AR{د} 4; B. and H. 4; L. and Pts. 4 greater; S. 5; Arg. 4 lesser.}

\TnNote{\TnKey{en-tn-Cygnus-6}}{\Go{en-row-Cygnus-6}{6}}{Latitude: the codex has \AR{عد ى} 74°~10′ for \AR{عا ل} 71°~30′. — Magnitude as in Pts. and L.; S. and Arg. 4.}

\TnNote{\TnKey{en-tn-Cygnus-8}}{\Go{en-row-Cygnus-8}{8}}{The codex has \AR{طرف} «at the tip» for \AR{مرفق} «at the elbow» (\Gr{ὁ ἐπὶ τοῦ ἀγκῶνος τῆς ἀριστερᾶς πτέρυγος}).}

\TnNote{\TnKey{en-tn-Cygnus-9}}{\Go{en-row-Cygnus-9}{9}}{Magnitude as in Pts. and L.; S. and Arg. 4.}

\TnNote{\TnKey{en-tn-Cygnus-10}}{\Go{en-row-Cygnus-10}{10}}{Longitude: the codex has \AR{سكو لـ} 326°~20′ for \AR{سكه م} 325°~40′. — Magnitude as in Pts.; L., S. and Arg. 4.}

\TnHead{Cassiopea}{Cassiopeia}

\TnNote{\TnKey{en-tn-Cassiopea-1}}{\Go{en-row-Cassiopea-1}{1}}{Magnitude in B., H. and Arg. 4; Pts., L. and S. 4 greater.}

\TnNote{\TnKey{en-tn-Cassiopea-2}}{\Go{en-row-Cassiopea-2}{2}}{Longitude: the codex has \AR{نب} 52° for \AR{كب} 22°.}

\TnNote{\TnKey{en-tn-Cassiopea-3}}{\TnPage{150}\Go{en-row-Cassiopea-3}{3}}{Longitude: the codex has \AR{كج ن} 23°~50′ for \AR{كد ى} 24°~10′. — Magnitude as in Arg.; Pts., L. and S. 4.}

\TnNote{\TnKey{en-tn-Cassiopea-5}}{\Go{en-row-Cassiopea-5}{5}}{Magnitude in the codex 4 lesser; but this plainly belongs to the following star. I corrected it according to Pt., S. and Arg.}

\TnNote{\TnKey{en-tn-Cassiopea-6}}{\Go{en-row-Cassiopea-6}{6}}{On the magnitude, cf. no.~5; the codex has «nebulous», which belongs to the following star. I corrected it according to Pts., S. and Arg.; L. 4.}

\TnHead{Perseus}{Perseus}

\TnNote{\TnKey{en-tn-Perseus-1}}{\Go{en-row-Perseus-1}{1}}{For the magnitude, the codex has 4 lesser, which belongs to the preceding star.}

\TnNote{\TnKey{en-tn-Perseus-2}\TnKey{en-tn-Perseus-3}}{\Go{en-row-Perseus-2}{2} and \Go{en-row-Perseus-3}{3}}{The numbers for the magnitudes are interchanged in the codex.}

\TnNote{\TnKey{en-tn-Perseus-4}}{\Go{en-row-Perseus-4}{4}}{In Pt., S. and Arg. the magnitude is 3; but I do not dare to change it.}

\TnNote{\TnKey{en-tn-Perseus-5}}{\Go{en-row-Perseus-5}{5}}{Magnitude: the codex has \AR{ب} 2 for \AR{د} 4, as in B., S. and Arg.; L. 4 greater; H. 5.}

\TnNote{\TnKey{en-tn-Perseus-7}}{\Go{en-row-Perseus-7}{7}}{Longitude: the codex has \AR{\AbjadZero{}} 0′ for \AR{لـ} 20′.}

\TnNote{\TnKey{en-tn-Perseus-8}}{\Go{en-row-Perseus-8}{8}}{Longitude as in B., L. and S.; H. 40′. — Magnitude as in Arg.; Pts. and S. 3 lesser; L. 3 greater.}

\TnHead{Auriga}{Auriga}

\TnNote{\TnKey{en-tn-Auriga-1}}{\Go{en-row-Auriga-1}{1}}{Magnitude: the codex has \AR{ج} 3 for \AR{د} 4.}

\TnNote{\TnKey{en-tn-Auriga-2}}{\Go{en-row-Auriga-2}{2}}{I was wrong to propose in the text that the codex’s \AR{العير} be emended to \AR{العيوق} \emph{al-ʿayyūq} (the Arabic name of that star). I should have \TnPage{151}read \AR{العنز} \emph{al-ʿanz}, the translation of Ptolemy’s name \Gr{αἴξ}, which the codex itself gives in no.~3 of the table of the states of the fixed stars for the year 1211. Cf. Ṣūfī, p.~93.}

\TnNote{\TnKey{en-tn-Auriga-5}}{\Go{en-row-Auriga-5}{5}}{Longitude: the codex has \AR{صز ى} 67°~10′ for \AR{صو ن} 66°~50′. — Magnitude as in L. and Pts.; S. and Arg. 2.}

\TnHead{Ophiuchus}{Ophiuchus}

\TnNote{\TnKey{en-tn-Ophiuchus-1}}{\Go{en-row-Ophiuchus-1}{1}}{Latitude in the codex as in B., L. and S.; H. 36°~30′. — Magnitude in L., Pts. and S. 3; but Arg. 2.}

\TnNote{\TnKey{en-tn-Ophiuchus-2}}{\Go{en-row-Ophiuchus-2}{2}}{Magnitude as in Pts.; L. 4 greater; S. 3 lesser; Arg. 3.}

\TnNote{\TnKey{en-tn-Ophiuchus-4}}{\Go{en-row-Ophiuchus-4}{4}}{Magnitude as in L.; Pts., S. and Arg. 3 lesser.}

\TnNote{\TnKey{en-tn-Ophiuchus-5}}{\Go{en-row-Ophiuchus-5}{5}}{Longitude: the codex has \AR{م} 40′ for \AR{لـ} 20′.}

\TnNote{\TnKey{en-tn-Ophiuchus-6}}{\Go{en-row-Ophiuchus-6}{6}}{Longitude in the codex as in L. and S.; less satisfactorily, B. and H. have 247°~50′. — Magnitude in the codex as in L., but hardly right; B. and H. 4; Pts. 4 greater; S. 4 lesser or 5 greater; Arg. 5.}

\TnNote{\TnKey{en-tn-Ophiuchus-7}}{\Go{en-row-Ophiuchus-7}{7}}{Latitude: the codex has \AR{له} 35′ for \AR{ل} 30′; H. wrongly 4°~30′. — Direction in the codex as in L., one Greek codex and the old Arabic translation (in Ṣūfī, p.~102, note 2); but B., H. and S. have the better reading, southern (in that case, according to Baily, 42 Ophiuchi; according to Schjellerup, \Gr{ϑ} Ophiuchi).}

\TnNote{\TnKey{en-tn-Ophiuchus-8}}{\Go{en-row-Ophiuchus-8}{8}}{Longitude: the codex has \AR{رنج} 253° for \AR{رلج} 233°. — Magnitude as in Arg.; L., Pts. and S. 3.}

\TnHead{Serpens}{Serpens}

\TnNote{\TnKey{en-tn-Serpens-1}}{\Go{en-row-Serpens-1}{1}}{Longitude as in B., L. and S.; H. wrongly 212°~30′.}

\TnNote{\TnKey{en-tn-Serpens-3}}{\TnPage{152}\Go{en-row-Serpens-3}{3}}{Latitude: the codex has \AR{ى} 10′ for \AR{ٮه} = \AR{يه} 15′.}

\TnNote{\TnKey{en-tn-Serpens-4}}{\Go{en-row-Serpens-4}{4}}{Latitude: the codex has \AR{نط} 59° for \AR{كط} 29°.}

\TnNote{\TnKey{en-tn-Serpens-6}}{\Go{en-row-Serpens-6}{6}}{Magnitude in L. and Pts. 3; S. and Arg. 3 lesser.}

\TnNote{\TnKey{en-tn-Serpens-7}}{\Go{en-row-Serpens-7}{7}}{Longitude: the codex has \AR{ى} 10′ for \AR{ن} 50′; latitude: the codex has \AR{يز} 17° for \AR{ي} 10°. — Magnitude in L., Pts. and S. 4; Arg. 4 lesser.}

\TnNote{\TnKey{en-tn-Serpens-8}}{\Go{en-row-Serpens-8}{8}}{Minutes of the latitude as in S.; Pt. 10′.}

\TnHead{Sagitta}{Sagitta}

\TnNote{\TnKey{en-tn-Sagitta-1}}{\Go{en-row-Sagitta-1}{1}}{Longitude as in B., L. and S.; H. wrongly 297°~10′.}

\TnNote{\TnKey{en-tn-Sagitta-2}}{\Go{en-row-Sagitta-2}{2}}{Latitude as in S.; L. 38°~45′; B. and H. 37°~40′. Magnitude: the codex has \AR{د} 4 for \AR{ه} 5.}

\TnHead{Aquila}{Aquila}

\TnNote{\TnKey{en-tn-Aquila-1}}{\Go{en-row-Aquila-1}{1}}{Longitude: the codex has \AR{رضد} 294° for \AR{رفد} 284°.}

\TnNote{\TnKey{en-tn-Aquila-2}}{\Go{en-row-Aquila-2}{2}}{Longitude: the codex has \AR{رفد لـ} 284°~20′ for \AR{رفو \AbjadZero{}} 286°~0′.}

\TnNote{\TnKey{en-tn-Aquila-3}}{\Go{en-row-Aquila-3}{3}}{Magnitude: the codex has \AR{ج} 3 for \AR{ب} 2.}

\TnNote{\TnKey{en-tn-Aquila-4}}{\Go{en-row-Aquila-4}{4}}{Longitude: the codex has \AR{رفو ى} 286°~10′ for \AR{رفه ن} 285°~50′.}

\TnHead{Delphinus}{\TnPage{153}Delphinus}

\TnNote{\TnKey{en-tn-Delphinus-3}}{\Go{en-row-Delphinus-3}{3}}{Pt., S. and Ulugh Beg: «the southern [of the two] on the following side of the rhombus» (\Gr{τῆς ἑπομένης τοῦ ῥόμβου πλευρᾶς ὁ νότιος}). — Longitude: the codex has \AR{ى} 10′ for \AR{ل} 30′; latitude: the codex has \AR{لج} 33° for \AR{لب} 32°.}

\TnNote{\TnKey{en-tn-Delphinus-4}}{\Go{en-row-Delphinus-4}{4}}{Minutes of the longitude as in L. and S.; B. and H. 20′.}

\TnNote{\TnKey{en-tn-Delphinus-5}}{\Go{en-row-Delphinus-5}{5}}{Minutes of the latitude as in B. and L.; H. 20′; S. 15′.}

\TnHead{Equuleus}{Equuleus}

\TnNote{\TnKey{en-tn-Equuleus-1}}{\Go{en-row-Equuleus-1}{1}}{H. wrongly has longitude 307°~50′.}

\TnNote{\TnKey{en-tn-Equuleus-2}}{\Go{en-row-Equuleus-2}{2}}{Latitude: the codex has \AR{كه} 25° for \AR{ك} 20°.}

\TnNote{\TnKey{en-tn-Equuleus-4}}{\Go{en-row-Equuleus-4}{4}}{Longitude: the codex has \AR{\AbjadZero{}} 0′ for \AR{ن} 50′. — Latitude: the codex has \AR{ل} 30′ for \AR{\AbjadZero{}} 0′.}

\TnHead{Pegasus}{Pegasus}

\TnNote{\TnKey{en-tn-Pegasus-1}}{\Go{en-row-Pegasus-1}{1}}{The longitude in the codex is not a copyist’s corruption of 359°~0′, which Pt. and S. give, but a correction by al-Battānī, [whose figures are closer to the true values than Ptolemy’s. — \textsc{Schiaparelli}].}

\TnNote{\TnKey{en-tn-Pegasus-2}}{\Go{en-row-Pegasus-2}{2}}{Pt., S. and Ulugh Beg: «the one on the loin and at the edge of the wing» (\Gr{ὁ ἐπὶ τῆς ὀσφύος καὶ ἄκρου τοῦ πτεροῦ}); the Arabic translation of the Almagest that al-Battānī had before him had taken \Gr{ἄκρον} in its other sense of a tip (\emph{raʾs}) or summit. Cf. no.~3 of Andromeda.}

\TnNote{\TnKey{en-tn-Pegasus-7}}{\TnPage{154}\Go{en-row-Pegasus-7}{7}}{Latitude: the codex has \AR{نو} 56° for \AR{يو} 16°.}

\TnNote{\TnKey{en-tn-Pegasus-8}}{\Go{en-row-Pegasus-8}{8}}{Longitude: the codex has \AR{سمو لج} 346°~33′ for \AR{سٮو ل} = \AR{سيو ل} 316°~30′. — Magnitude as in L.; Arg. 2 lesser; Pts. and S. 3.}

\TnNote{\TnKey{en-tn-Pegasus-9}}{\Go{en-row-Pegasus-9}{9}}{Latitude: the codex has \AR{كا} 21° for \AR{ما} 41°. — Magnitude as in L. and Pts.; S. and Arg. 4.}

\TnNote{\TnKey{en-tn-Pegasus-10}}{\Go{en-row-Pegasus-10}{10}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — Magnitude as in L. and Pts.; S. and Arg. 4.}

\TnNote{\TnKey{en-tn-Pegasus-11}}{\Go{en-row-Pegasus-11}{11}}{Magnitude as in Pts.; L., S. and Arg. 4.}

\TnHead{Andromeda}{Andromeda}

\TnNote{\TnKey{en-tn-Andromeda-2}}{\Go{en-row-Andromeda-2}{2}}{Latitude as in L. and S.; B. and H. 25°~20′.}

\TnNote{\TnKey{en-tn-Andromeda-3}}{\Go{en-row-Andromeda-3}{3}}{The codex has «those in her head»; perhaps we should restore «those at the tip [of her right hand]»; for in Arabic \emph{raʾs} means both «head» and «tip». In Greek \Gr{ἐν τῷ δεξιῷ ἀκροχειρίῳ} «in the front part of the right arm»; \Gr{ἄκρον} = \emph{raʾs} as in no.~2 of Pegasus. — Longitude: the codex has \AR{سله} 335° for \AR{سنب} 352°.}

\TnHead{Triangulum}{Triangulum}

\TnNote{\TnKey{en-tn-Triangulum-1}}{\Go{en-row-Triangulum-1}{1}}{Longitude: the codex has \AR{فب} 82° for \AR{كب} 22°.}

\TnNote{\TnKey{en-tn-Triangulum-2}}{\Go{en-row-Triangulum-2}{2}}{Longitude: the codex has \AR{كج} 23° for \AR{كز} 27°.}

\TnHead{Aries}{\TnPage{155}Aries}

\TnNote{\TnKey{en-tn-Aries-1}}{\Go{en-row-Aries-1}{1}}{Longitude: the codex has \AR{يد م} 14°~40′ for \AR{يز ن} 17°~50′.}

\TnNote{\TnKey{en-tn-Aries-2}}{\Go{en-row-Aries-2}{2}}{Longitude: the codex has \AR{م} 40′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Aries-4}}{\Go{en-row-Aries-4}{4}}{Longitude: the codex has \AR{لـ} 20′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Aries-6}}{\Go{en-row-Aries-6}{6}}{Longitude in the codex as in L., but perhaps for \AR{م} 40′ we should restore \AR{ن} 50′, as in B., H. and S.}

\TnNote{\TnKey{en-tn-Aries-7}}{\Go{en-row-Aries-7}{7}}{Latitude: the codex has \AR{م} 40′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Aries-8}}{\Go{en-row-Aries-8}{8}}{Latitude: the codex has \AR{ن} 50′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Aries-11}}{\Go{en-row-Aries-11}{11}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — Minutes of the latitude as in L. and S.; B. and H. 30′.}

\TnNote{\TnKey{en-tn-Aries-12}}{\Go{en-row-Aries-12}{12}}{Latitude: the codex has \AR{ى} 10′ for \AR{ل} 30′.}

\TnNote{\TnKey{en-tn-Aries-13}}{\Go{en-row-Aries-13}{13}}{Magnitude as in L.; but Pts. and S. 4, Arg. 5. «Greater» probably belongs to the following star (Pts. and S. 3 greater; Arg. 2). — According to Baily it is 87 Ceti; according to Delambre and Schjellerup, \Gr{μ} Ceti.}

\TnNote{\TnKey{en-tn-Aries-14}}{\Go{en-row-Aries-14}{14}}{Longitude as in H.; but for \AR{ل} 30′ we should probably restore \AR{ن} 50′, as in B., L. and S. — Latitude as in L. and S.; B. and H. 10°~30′. — On the magnitude, cf. no.~13.}

\TnHead{Taurus}{Taurus}

\TnNote{\TnKey{en-tn-Taurus-1}}{\Go{en-row-Taurus-1}{1}}{Longitude: the codex has \AR{لو} 36° for \AR{لز} 37°.}

\TnNote{\TnKey{en-tn-Taurus-2}}{\TnPage{156}\Go{en-row-Taurus-2}{2}}{Longitude: the codex has \AR{لو ن} 36°~50′ for \AR{لز ى} 37°~10′.}

\TnNote{\TnKey{en-tn-Taurus-4}}{\Go{en-row-Taurus-4}{4}}{Longitude: the codex has \AR{مو ل} 46°~30′ for \AR{مد ن} 44°~50′.}

\TnNote{\TnKey{en-tn-Taurus-5}}{\Go{en-row-Taurus-5}{5}}{Longitude and latitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — Magnitude: the codex has \AR{د} 4 for \AR{ه} 5.}

\TnNote{\TnKey{en-tn-Taurus-6}}{\Go{en-row-Taurus-6}{6}}{Longitude: the codex has \AR{\AbjadZero{}} 0′ for \AR{ى} 10′.}

\TnNote{\TnKey{en-tn-Taurus-7}}{\Go{en-row-Taurus-7}{7}}{Latitude: the codex has \AR{ا} 1° for \AR{د} 4°.}

\TnNote{\TnKey{en-tn-Taurus-8}}{\Go{en-row-Taurus-8}{8}}{Pt.: \Gr{ὁ λαμπρὸς τῶν ὑάδων ἐπὶ τοῦ νοτίου ὀφϑαλμοῦ ὑπόκιρρος} «the bright star of the Hyades in the southern eye; reddish». Al-Battānī’s words «and under the horn» are wrong; perhaps the Arabic translation of the Almagest he used had read \Gr{ὑπὸ κέρατος} «under the horn» in its text for \Gr{ὑπόκιρρος} «reddish». Cf. what Ṣūfī says about al-Battānī on p.~37, and what I said in note \emph{d} to ch. LI.}

\TnNote{\TnKey{en-tn-Taurus-9}}{\Go{en-row-Taurus-9}{9}}{The codex has «and the other southern eye».}

\TnNote{\TnKey{en-tn-Taurus-10}}{\Go{en-row-Taurus-10}{10}}{Longitude in B., H. and S. 54°; but L. has 53°, as does al-Battānī [which is closer to the true value. \textsc{Schiaparelli}]. — Magnitude: the codex has \AR{د} 4 for \AR{ج} 3; L. 3; Pts. and S. 3 lesser; Arg. 4 greater.}

\TnNote{\TnKey{en-tn-Taurus-11}}{\Go{en-row-Taurus-11}{11}}{Longitude: the codex has \AR{نز} 57° for \AR{نح} 58°. — H. wrongly has latitude 0°~15′. — Magnitude as in S.; Pt. 4.}

\TnNote{\TnKey{en-tn-Taurus-13}}{\Go{en-row-Taurus-13}{13}}{The latitude is wrong, but it comes from a Greek copy (\Gr{δ} 4° for \Gr{δ}′ $\tfrac{1^\circ}{4}$), for it is also in L. and S.; S., however, adds: «judging from where the star is seen in the sky, the latitude should be 0°~0′». Ptolemy’s true reading is 0°~15′, as B. and H. give it. On the direction Baily says: «All the copies have the latitude \emph{south}, except L., where it is described as \emph{north}, and which appears to be the most correct».}

\TnNote{\TnKey{en-tn-Taurus-14}}{\Go{en-row-Taurus-14}{14}}{Latitude: the codex has \AR{ن} 50′ for \AR{ل} 30′.}

\TnNote{\TnKey{en-tn-Taurus-15}}{\Go{en-row-Taurus-15}{15}}{Latitude in the codex as in B., L. and S.; for this is the same star as no.~5 of Auriga; H. 6°. — The codex wrongly gives the magnitude as «3 nebulous».}

\TnNote{\TnKey{en-tn-Taurus-16}}{\TnPage{157}\Go{en-row-Taurus-16}{16}}{Latitude: the codex has \AR{ه} 5° for \AR{د} 4°. — Magnitude in the codex 3 nebulous.}

\TnNote{\TnKey{en-tn-Taurus-17}}{\Go{en-row-Taurus-17}{17}}{Longitude as in B.; H., L. and S. 40′. — Magnitude in the codex 4 nebulous.}

\TnNote{\TnKey{en-tn-Taurus-18}}{\Go{en-row-Taurus-18}{18}}{Latitude as in S. and some Greek codices; L. 5°~20′; B. and H. 3°~40′. — Magnitude in the codex 3 nebulous.}

\TnNote{\TnKey{en-tn-Taurus-19}}{\Go{en-row-Taurus-19}{19}}{Magnitude in the codex 4 nebulous.}

\TnHead{Gemini}{Gemini}

\TnNote{\TnKey{en-tn-Gemini-1}}{\Go{en-row-Gemini-1}{1}}{Latitude: the codex has \AR{لـ} 20′ for \AR{ل} 30′; B., H. and S. 9°~30′; L. 9°~40′.}

\TnNote{\TnKey{en-tn-Gemini-4}}{\Go{en-row-Gemini-4}{4}}{Longitude: the codex has \AR{قا} 101° for \AR{فا} 81°. — Magnitude as in Pts.; L. 4; S. 3 lesser.}

\TnNote{\TnKey{en-tn-Gemini-5}}{\Go{en-row-Gemini-5}{5}}{Longitude: the codex has \AR{قج} 103° for \AR{فج} 83°.}

\TnNote{\TnKey{en-tn-Gemini-6}}{\Go{en-row-Gemini-6}{6}}{Longitude: the codex has \AR{قه} 105° for \AR{فه} 85°; H. wrongly 82°.}

\TnNote{\TnKey{en-tn-Gemini-7}}{\Go{en-row-Gemini-7}{7}}{Longitude: the codex has \AR{قط} 109° for \AR{فط} 89°; the minutes are uncertain, for B. and H. have 25′, S. 10′, L. 20′.}

\TnNote{\TnKey{en-tn-Gemini-8}}{\Go{en-row-Gemini-8}{8}}{Longitude in the codex as in three Greek codices; B., H., L. and S. 92°~30′. — Latitude as in L. and S.; B. and H. 6°~10′.}

\TnNote{\TnKey{en-tn-Gemini-9}}{\Go{en-row-Gemini-9}{9}}{Longitude as in S.; but for \AR{ن} 50′ we should perhaps restore \AR{ل} 30′, which B., H. and L. give.}

\TnNote{\TnKey{en-tn-Gemini-10}}{\Go{en-row-Gemini-10}{10}}{Longitude: the codex has \AR{قد} 104° for \AR{فد} 84°. — Latitude: the codex has \AR{ى} 10′ for \AR{ل} 30′. — Magnitude in L. 3; Pts. and S. 3 lesser; Arg. 4 greater.}

\TnHead{Cancer}{\TnPage{158}Cancer}

\TnNote{\TnKey{en-tn-Cancer-1}}{\Go{en-row-Cancer-1}{1}}{Latitude as in L.; but perhaps \AR{م} 40′ is an error in the codex for \AR{لـ} 20′, which B., H. and S. give.}

\TnNote{\TnKey{en-tn-Cancer-2}}{\Go{en-row-Cancer-2}{2}}{Better in Pt. and S.: \Gr{τοῦ περὶ τὸ νεφέλιον τετραπλεύρου τῶν προηγουμένων β ὁ βορειότατος} «the more northerly of the two preceding stars of the quadrilateral [that is] around the nebulous star». — Longitude: the codex has \AR{قيا} 111° for \AR{قح} 108°.}

\TnNote{\TnKey{en-tn-Cancer-3}}{\Go{en-row-Cancer-3}{3}}{Longitude: the codex has \AR{قيب} 112° for \AR{قط} 109°.}

\TnNote{\TnKey{en-tn-Cancer-4}}{\Go{en-row-Cancer-4}{4}}{Magnitude in L., Pts., S. and Arg. 4, without «greater».}

\TnNote{\TnKey{en-tn-Cancer-5}}{\Go{en-row-Cancer-5}{5}}{Longitude: the codex has \AR{قيا} 111° for \AR{قيز} 117°.}

\TnNote{\TnKey{en-tn-Cancer-6}}{\Go{en-row-Cancer-6}{6}}{Direction in the codex: «northern»; but cf. no.~8. — Magnitude: the codex has \AR{ه} 5 for \AR{د} 4; L. and Arg. 4 greater; Pts. and S. 4 (cf. no.~8).}

\TnNote{\TnKey{en-tn-Cancer-7}}{\Go{en-row-Cancer-7}{7}}{Magnitude: the codex has \AR{د} 4 for \AR{ه} 5; so the magnitudes of this star and the preceding one were interchanged.}

\TnNote{\TnKey{en-tn-Cancer-8}}{\Go{en-row-Cancer-8}{8}}{This is the same star as no.~6.}

\TnNote{\TnKey{en-tn-Cancer-9}}{\Go{en-row-Cancer-9}{9}}{Longitude as in B., L. and S.; H. wrongly 114°~10′. — Magnitude as in L. and Pts.; S. 4; Arg. 4 lesser.}

\TnHead{Leo}{Leo}

\TnNote{\TnKey{en-tn-Leo-2}}{\Go{en-row-Leo-2}{2}}{Longitude: the codex has \AR{\AbjadZero{}} 0′ for \AR{ل} 30′.}

\TnNote{\TnKey{en-tn-Leo-4}}{\Go{en-row-Leo-4}{4}}{Longitude: the codex has \AR{قله} 135° for \AR{قلا} 131°. Magnitude: the codex has \AR{د} 4 for \AR{ـحـ} = \AR{ـجـ} 3.}

\TnNote{\TnKey{en-tn-Leo-6}}{\TnPage{159}\Go{en-row-Leo-6}{6}}{The codex has \AR{الماكن} \emph{al-mākin} «having power»; but I do not know the name from elsewhere, so I think the copyists corrupted it from the very familiar \AR{الملكى} \emph{al-malakī} «royal [star]», i.e. \Gr{βασιλίσκος}, Regulus. — The longitude in the codex is the one al-Battānī himself had observed (cf. vol.~I, p.~124, ch. LI); Pt. and S. 133°~40′.}

\TnNote{\TnKey{en-tn-Leo-7}}{\Go{en-row-Leo-7}{7}}{Magnitude as in L. and Pts.; S. 5 greater; Arg. 4 lesser; B. and H. 6.}

\TnNote{\TnKey{en-tn-Leo-8}}{\Go{en-row-Leo-8}{8}}{Longitude: the codex has \AR{قمد} 144° for \AR{قمه} 145°. — Magnitude: the codex has \AR{د} 4 for \AR{ٮ} = \AR{ب} 2; Arg. 2 lesser, as in the codex; L., Pts. and S. 2.}

\TnNote{\TnKey{en-tn-Leo-9}}{\Go{en-row-Leo-9}{9}}{Longitude: the codex has \AR{قنب} 152° for \AR{قنا} 151°. — Latitude: the codex has \AR{د} 4° for \AR{ه} 5°.}

\TnNote{\TnKey{en-tn-Leo-11}}{\Go{en-row-Leo-11}{11}}{Latitude as in L. and S.; H. 3°~10′; B. 3°~12′.}

\TnNote{\TnKey{en-tn-Leo-12}}{\Go{en-row-Leo-12}{12}}{Longitude: the codex has \AR{قنه} 155° for \AR{قند} 154°. — Latitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Leo-13}}{\Go{en-row-Leo-13}{13}}{Latitude in the codex as in L.; B. and H. 10′; S. 20′. — Schjellerup gives 72 Leonis, taking a different star.}

\TnNote{\TnKey{en-tn-Leo-15}}{\Go{en-row-Leo-15}{15}}{Longitude: the codex has \AR{لـ} 20′ for \AR{ل} 30′.}

\TnNote{\TnKey{en-tn-Leo-16}}{\Go{en-row-Leo-16}{16}}{In the codex the magnitude is described as \AR{مشهور} «conspicuous, known, renowned, widely known»; L. «luminous»; George of Trebizond’s translation\PrNote{1}{159}{Claudii Ptolemaei Pheludiensis Alexandrini \emph{Almagestum, seu magnae constructionis mathematicae opus plane divinum, Latina donatum lingua ab Georgio Trapezuntio}, Venice 1528.}, made from a Greek copy, «brilliant»; B. and H., on the other hand, have \Gr{ἀμαυρός} «faint». Ṣūfī, who takes it to be of the fifth magnitude, says on p.~154 that Ptolemy made it one of the «faint» stars. — The latitude in the codex differs a little from Pt. and S. (30°~0′). — Baily: «I cannot identify this star. ..... The latitude accords with 31 Comae Berenices; but the longitude differs as much as 8°». According to Schjellerup it is Fl. 15 Comae.}

\TnHead{Virgo}{\TnPage{160}Virgo}

\TnNote{\TnKey{en-tn-Virgo-1}}{\Go{en-row-Virgo-1}{1}}{Longitude as in L. and S.; less satisfactorily, B. and H. have 156°~30′. — H. wrongly has latitude 1°~15′.}

\TnNote{\TnKey{en-tn-Virgo-2}}{\Go{en-row-Virgo-2}{2}}{Latitude: the codex has \AR{ى} 10′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Virgo-3}}{\Go{en-row-Virgo-3}{3}}{The codex has latitude 1°~10′ because it was interchanged with the latitude of the following star.}

\TnNote{\TnKey{en-tn-Virgo-4}}{\Go{en-row-Virgo-4}{4}}{Longitude: the codex has \AR{قصا} 161° for \AR{قصط} 169°. — Latitude in the codex 0°~10′; cf. no.~3. — Magnitude: the codex has \AR{د} 4 for \AR{ـحـ} = \AR{ـجـ} 3.}

\TnNote{\TnKey{en-tn-Virgo-5}}{\Go{en-row-Virgo-5}{5}}{Longitude: the codex has \AR{قعب} 172° for \AR{قعد} 174°.}

\TnNote{\TnKey{en-tn-Virgo-6}}{\Go{en-row-Virgo-6}{6}}{Longitude: the codex has \AR{قعب} 172° for \AR{قعه} 175°.}

\TnNote{\TnKey{en-tn-Virgo-7}}{\Go{en-row-Virgo-7}{7}}{Longitude: the codex has \AR{قعب} 172° for \AR{قفب} 182°.}

\TnNote{\TnKey{en-tn-Virgo-9}}{\Go{en-row-Virgo-9}{9}}{The codex has «The northern one at the tip of the right foot». — H. wrongly gives longitude 203°~30′ and latitude 0°~50′. — Magnitude as in L. and Arg.; Pts. and S. 4 greater; B. and H. 3.}

\TnNote{\TnKey{en-tn-Virgo-10}}{\Go{en-row-Virgo-10}{10}}{Longitude as in L. and S.; B. and H. 197°~30′.}

\TnNote{\TnKey{en-tn-Virgo-11}}{\Go{en-row-Virgo-11}{11}}{Longitude: the codex has \AR{رج} 203° for \AR{قعج} 173°. — Latitude: the codex has \AR{ل} 30′ for \AR{ى} 10′, as in L. and S.; B. and H. 16°~0′. — Magnitude as in L. and S.; Pts. 3 lesser; Arg. 3 greater; B. and H. wrongly 5.}

\TnNote{\TnKey{en-tn-Virgo-12}}{\Go{en-row-Virgo-12}{12}}{Longitude: the codex has \AR{رز ل} 207°~30′ for \AR{قفز ن} 187°~50′. — Direction in the codex: northern (the letters were interchanged with those of the following star).}

\TnNote{\TnKey{en-tn-Virgo-13}}{\Go{en-row-Virgo-13}{13}}{Longitude: the codex has \AR{رو} 206° for \AR{قفو} 186°. — Direction in the codex: southern (interchanged with the direction of the preceding star).}

\TnHead{Libra}{\TnPage{161}Libra}

\TnNote{\TnKey{en-tn-Libra-1}}{\Go{en-row-Libra-1}{1}}{The latitude in the codex was also used to compute the elements of no.~45 of the table of the states of the fixed stars for the year 1211; Pt. and S. 0°~40′.}

\TnNote{\TnKey{en-tn-Libra-3}}{\Go{en-row-Libra-3}{3}}{Longitude: the codex has \AR{ه} 5′ for \AR{لـ} 20′. — The latitude in the codex is confirmed by the elements of no.~46 of the table of the states of the fixed stars for the year 1211; B., H. and S. 8°~50′; L. 8°~30′.}

\TnNote{\TnKey{en-tn-Libra-4}}{\Go{en-row-Libra-4}{4}}{Direction in the codex: northern.}

\TnNote{\TnKey{en-tn-Libra-5}}{\Go{en-row-Libra-5}{5}}{The codex has «following».}

\TnHead{Scorpius}{Scorpius}

\TnNote{\TnKey{en-tn-Scorpius-1}}{\Go{en-row-Scorpius-1}{1}}{The minutes of the longitude in the codex are uncertain; in vol.~I, p.~124, ch. LI, he says he observed the star at 227°~45′ (Plato 20′), which a comparison with Menelaus’s longitude confirms (cf. I, 124, note 6). But Pt. and S. have 227°~30′.}

\TnNote{\TnKey{en-tn-Scorpius-2}}{\Go{en-row-Scorpius-2}{2}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — Latitude: the codex has \AR{لـ} 20′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Scorpius-3}}{\Go{en-row-Scorpius-3}{3}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Scorpius-5}}{\Go{en-row-Scorpius-5}{5}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Scorpius-6}}{\Go{en-row-Scorpius-6}{6}}{Longitude: the codex has \AR{ل} 30′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Scorpius-9}}{\Go{en-row-Scorpius-9}{9}}{The codex has «northern double .....»; Pt.: \Gr{τοῦ ἐν τῷ τρίτῳ σπονδύλῳ διπλοῦ ὁ βόρειος}.}

\TnNote{\TnKey{en-tn-Scorpius-10}}{\Go{en-row-Scorpius-10}{10}}{Longitude: the codex has \AR{رمه} 245° for \AR{رمد} 244°. — Magnitude: the codex has \AR{د} 4 for \AR{ـحـ} = \AR{ـجـ} 3.}

\TnNote{\TnKey{en-tn-Scorpius-15}}{\TnPage{162}\Go{en-row-Scorpius-15}{15}}{Magnitude: the codex has \AR{ـجـ} 3 for \AR{د} 4; Pt. and Arg. 4; S. 3 lesser.}

\TnNote{\TnKey{en-tn-Scorpius-16}}{\Go{en-row-Scorpius-16}{16}}{Longitude: the codex has \AR{\AbjadZero{}} 0′ for \AR{لـ} 20′. — Latitude: the codex has \AR{لـ} 20′ for \AR{يه} 15′.}

\TnHead{Sagittarius}{Sagittarius}

\TnNote{\TnKey{en-tn-Sagittarius-1}}{\Go{en-row-Sagittarius-1}{1}}{H. wrongly has longitude 260°~40′. — Magnitude in the codex: «3 nebulous».}

\TnNote{\TnKey{en-tn-Sagittarius-2}}{\Go{en-row-Sagittarius-2}{2}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Sagittarius-3}}{\Go{en-row-Sagittarius-3}{3}}{Latitude as in B., L. and S.; H. wrongly 20°~20′. — Magnitude: the codex has \AR{د} 4 for \AR{ـحـ} = \AR{ـجـ} 3.}

\TnNote{\TnKey{en-tn-Sagittarius-6}}{\Go{en-row-Sagittarius-6}{6}}{The codex has interchanged the direction and magnitude with those of no.~8 (northern; nebulous).}

\TnNote{\TnKey{en-tn-Sagittarius-7}}{\Go{en-row-Sagittarius-7}{7}}{The minutes of the latitude differ from B. and H. (30′) and from L. and S. (50′). — Direction in the codex: northern. — The magnitude «4 lesser» seems to be an error; L. 4; Pts., S. and Arg. 4 greater.}

\TnNote{\TnKey{en-tn-Sagittarius-8}}{\Go{en-row-Sagittarius-8}{8}}{Magnitude in the codex 3, from confusion with no.~6.}

\TnNote{\TnKey{en-tn-Sagittarius-9}}{\Go{en-row-Sagittarius-9}{9}}{Minutes of the longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′; I corrected them according to Pt. and S., but I do not know whether I was right. For the copy of al-Battānī’s catalogue that Ṣūfī had before him also had 30′ for the minutes; hence Ṣūfī, p.~30, says spitefully, and without any doubt unjustly: «Il [i.e. al-Battānī] dit ensuite qu’il a observé les étoiles du Sagittaire\PrNote{1}{162}{That is false; al-Battānī says no such thing anywhere.}, et qu’il a trouvé l’étoile située sur le jarret de la jambe gauche de devant, dans 28°~30′ du Sagittaire. Il apporte aussi dans son livre qu’il a trouvé, au temps de son observation, que l’addition à faire à chaque étoile rapportée dans l’\emph{al-madjistī}, était de 11°~10′. Or, d’après ce qu’il a dit sur l’addition à faire à chaque étoile, cette étoile devait être dans 28°~50′ du Sagittaire; puisque son lieu rapporté dans l’\emph{al-madjistī} est dans 17°~40′, d’où il suit qu’il en a retranché 20 \TnPage{163}pour faire croire qu’il a observé cette étoile\PrNote{1}{163}{But cf. what I said in note \emph{e} to ch. LI.}. La preuve qu’il ne l’a ni observée ni connue, et qu’elle n’a pas été plus connue des autres astronomes, depuis que l’on a composé des tables, fait des sphères et dessiné dessus les étoiles, c’est qu’ils ont marqué dans leurs livres et sur leurs sphères cette étoile comme de la deuxième grandeur, tandis qu’elle est des moindres de la quatrième». (He [i.e. al-Battānī] then says that he observed the stars of Sagittarius and that he found the star on the hock of the left foreleg at 28°~30′ of Sagittarius. He also states in his book that, at the time of his observation, he found that the amount to be added to each star recorded in the \emph{al-madjistī} was 11°~10′. Now, according to what he says about the amount to be added to each star, this star should have been at 28°~50′ of Sagittarius; since its position as given in the \emph{al-madjistī} is 17°~40′, it follows that he subtracted 20 to make people believe he had observed this star. The proof that he neither observed nor knew it, and that the other astronomers knew it no better, ever since people began to compile tables, make globes and draw the stars on them, is that they marked this star in their books and on their globes as being of the second magnitude, whereas it is among the lesser stars of the fourth.) But the magnitude in the codex is 3, which is right; B., H., L. and Pts. have 2; perhaps an emendation by al-Battānī, as in no.~12.}

\TnNote{\TnKey{en-tn-Sagittarius-10}}{\Go{en-row-Sagittarius-10}{10}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — The magnitude \AR{ـجـ} 3 in the codex is perhaps an emendation by al-Battānī; L., Pts., S. and Arg. 4 greater.}

\TnNote{\TnKey{en-tn-Sagittarius-12}}{\Go{en-row-Sagittarius-12}{12}}{The magnitude 3 seems to come from al-Battānī himself; Ṣūfī, p.~30: «Il a aussi trouvé dans l’\emph{al-madjistī} que l’étoile au genou de la même jambe de devant était des petites de la deuxième grandeur, et néanmoins il l’a marquée de la troisième. C’est l’étoile qui se trouve très-près de la 6ᵉ étoile de la Couronne, parce qu’elles ont la même longitude; l’étoile du genou est seulement plus méridionale de 50′. Elles sont toutes les deux de la quatrième grandeur. Peut-être les traducteurs ou les copistes ont-ils marqué la grandeur de ces deux étoiles par un \AR{د} \emph{dâl}, qu’un copiste a pris pour un \AR{ب} \emph{bâ}, et ainsi les a marqué de la deuxième grandeur». (He also found in the \emph{al-madjistī} that the star at the knee of the same foreleg was among the lesser stars of the second magnitude, and yet he marked it as being of the third. This is the star very close to the 6th star of the Crown, because they have the same longitude; the star at the knee is only 50′ farther south. Both are of the fourth magnitude. Perhaps the translators or copyists marked the magnitude of these two stars with a \emph{dâl}, which a copyist took for a \emph{bâ}, and so marked them as being of the second magnitude.) Yet it was not the copyists but Ptolemy himself who had made the mistake and taken the star to be of the second magnitude; L. 2 lesser.}

\TnNote{\TnKey{en-tn-Sagittarius-13}}{\Go{en-row-Sagittarius-13}{13}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Sagittarius-15}}{\Go{en-row-Sagittarius-15}{15}}{Longitude in the codex uncertain; B. and H. 275°~0′\footnote{The print has 274° 0′, a slip of the compositor, as Nallino says on \Go{en-nII.281}{p.~281}.}; L. 277°~50′; S. 278°~0′.}

\TnNote{\TnKey{en-tn-Sagittarius-16}}{\Go{en-row-Sagittarius-16}{16}}{For the other Arabs \emph{ʿUrqūb al-rāmī} «the hock of the Archer» is \Gr{β} Sagittarii, that is, al-Battānī’s no.~9. — The longitude in the codex is the one that would belong to no.~15 according to B. and H.\footnote{On \Go{en-nII.281}{p.~281} Nallino adds: if 275° were restored in it for 274°.}; the latitude and magnitude also differ greatly from Ptolemy’s. We should expect longitude 278°~30′ (L. 279°~50′, S. 278°~50′), latitude 4°~50′, magnitude 5. But it was with the wrong numbers in the codex that al-Battānī computed the elements of no.~48 of the table of the states of the fixed stars for the year 1211\footnote{Nallino strikes out this last sentence on \Go{en-nII.281}{p.~281}.}.}

\TnNote{\TnKey{en-tn-Sagittarius-17}}{\Go{en-row-Sagittarius-17}{17}}{Longitude: the codex has \AR{لـ} 20′ for \AR{\AbjadZero{}} 0′.}

\TnHead{Capricornus}{Capricornus}

\TnNote{\TnKey{en-tn-Capricornus-1}}{\Go{en-row-Capricornus-1}{1}}{The codex has «preceding», but «northern» is better.}

\TnNote{\TnKey{en-tn-Capricornus-2}}{\TnPage{164}\Go{en-row-Capricornus-2}{2}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Capricornus-4}}{\Go{en-row-Capricornus-4}{4}}{Latitude: the codex has \AR{مه مه} 45°~45′ for \AR{\AbjadZero{} مه} 0°~45′.}

\TnNote{\TnKey{en-tn-Capricornus-7}}{\Go{en-row-Capricornus-7}{7}}{H. wrongly has latitude 6°~20′. — Direction in the codex: northern.}

\TnNote{\TnKey{en-tn-Capricornus-10}}{\Go{en-row-Capricornus-10}{10}}{According to Delambre and Schjellerup, \emph{b} Capricorni; according to Baily, Fl. 35 Capricorni.}

\TnNote{\TnKey{en-tn-Capricornus-11}}{\Go{en-row-Capricornus-11}{11}}{Longitude: the codex has \AR{سط} 309°, which could easily arise in the Arabic Maghribi script from \AR{سه} 305°. So I accepted this last number, which also agrees better than the others with present-day observations, as Schiaparelli attests. B., L. and S. 306°; H. 303°. — Latitude: the codex has \AR{ل} 30′ for \AR{ى} 10′.}

\TnNote{\TnKey{en-tn-Capricornus-12}\TnKey{en-tn-Capricornus-13}\TnKey{en-tn-Capricornus-14}}{\Go{en-row-Capricornus-12}{12}–\Go{en-row-Capricornus-14}{14}}{The numbers in the codex are free of errors, but the names of the stars have been interchanged. For the twelfth star in the codex is «The preceding one of the four in the northern part of the tail», a star omitted from this catalogue of al-Battānī’s; the codex also puts the name of star 14 in place of 13, 15 in place of 14, 12 in place of 15, and omits 13. — In the longitude of no.~13, H. wrongly 301°~50′.}

\TnNote{\TnKey{en-tn-Capricornus-18}}{\Go{en-row-Capricornus-18}{18}}{This is merely a repetition of no.~13, with the longitude changed to the false reading that H. also gives. — Latitude: the codex has \AR{ج} 3° for \AR{\AbjadZero{}} 0°. — Magnitude: the codex has \AR{د} 4 for \AR{ه} 5.}

\TnHead{Aquarius}{Aquarius}

\TnNote{\TnKey{en-tn-Aquarius-1}}{\Go{en-row-Aquarius-1}{1}}{Latitude: the codex has \AR{ه} 5° for \AR{يه} 15°.}

\TnNote{\TnKey{en-tn-Aquarius-3}}{\TnPage{165}\Go{en-row-Aquarius-3}{3}}{Latitude: the codex has \AR{ن} 50′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Aquarius-4}}{\Go{en-row-Aquarius-4}{4}}{Longitude: the codex has \AR{لـ} 20′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Aquarius-5}}{\Go{en-row-Aquarius-5}{5}}{The codex has «following three .....», that is, omitting the particle \AR{من} «of».}

\TnNote{\TnKey{en-tn-Aquarius-7}}{\Go{en-row-Aquarius-7}{7}}{Latitude: the codex has \AR{لـ} 20′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Aquarius-8}}{\Go{en-row-Aquarius-8}{8}}{The codex has \AR{فخذ} «on the thigh» for \AR{عضد} «on the arm». — Latitude: the codex has \AR{ر} 7′ for \AR{مه} 45′.}

\TnNote{\TnKey{en-tn-Aquarius-9}}{\Go{en-row-Aquarius-9}{9}}{The codex has \AR{ذنبه} «of the tail» for \AR{يده} «of the hand».}

\TnNote{\TnKey{en-tn-Aquarius-12}}{\Go{en-row-Aquarius-12}{12}}{Direction in the codex: northern.}

\TnNote{\TnKey{en-tn-Aquarius-13}}{\Go{en-row-Aquarius-13}{13}}{Baily: «This star is probably [Flamsteed] 67 Aquarii; but the longitude should be increased nearly 2°». So too Schjellerup: Fl. 67.}

\TnNote{\TnKey{en-tn-Aquarius-15}}{\Go{en-row-Aquarius-15}{15}}{Latitude as in B. and H.; L. and S. 1°~0′.}

\TnNote{\TnKey{en-tn-Aquarius-16}}{\Go{en-row-Aquarius-16}{16}}{Longitude: the codex has \AR{م} 40′ for \AR{ى} 10′. — Latitude: the codex has \AR{ـجـ \AbjadZero{}} 3°~0′ for \AR{\AbjadZero{} ل} 0°~30′.}

\TnNote{\TnKey{en-tn-Aquarius-18}}{\Go{en-row-Aquarius-18}{18}}{Latitude in the codex as in B.; H., L. and S. wrongly 23°~0′ (\Gr{ϰγ} for \Gr{ϰγ}′).}

\TnNote{\TnKey{en-tn-Aquarius-20}}{\Go{en-row-Aquarius-20}{20}}{Apart from the direction, all the figures are wrong; they belong to no.~12. The right values were: 317°~20′, 3°~0′, N, 4.}

\TnNote{\TnKey{en-tn-Aquarius-21}}{\Go{en-row-Aquarius-21}{21}}{Between nos.~20 and 21 the codex wrongly inserts star 19 again. — Latitude in the codex 3°~20′, from confusion with the latitude of star 19, wrongly repeated in the codex. — Magnitude in the codex as in L.; Pts. 4; S. 4 lesser; Arg. 5 greater.}

\TnNote{\TnKey{en-tn-Aquarius-22}}{\TnPage{166}\Go{en-row-Aquarius-22}{22}}{Longitude: the codex has \AR{\AbjadZero{}} 0′ for \AR{لـ} 20′ (B., H. and S.); L. 50′. — Direction in the codex: northern. — Magnitude: the codex has \AR{د} 4 for \AR{ه} 5.}

\TnNote{\TnKey{en-tn-Aquarius-23}}{\Go{en-row-Aquarius-23}{23}}{Degrees of the longitude: the codex has \AR{سكح} 328° for \AR{سكج} 323°; minutes of the longitude as in B., H. and S.; L. 5′. — Latitude as in B. and H.; L. and S. 14°~50′.}

\TnNote{\TnKey{en-tn-Aquarius-24}}{\Go{en-row-Aquarius-24}{24}}{Longitude: the codex has \AR{سير} 317° for \AR{سيب} 312°. — Latitude: the codex has \AR{يا} 11° for \AR{ا} 1°.}

\TnNote{\TnKey{en-tn-Aquarius-26}}{\Go{en-row-Aquarius-26}{26}}{Direction in the codex: northern, as in L.}

\TnNote{\TnKey{en-tn-Aquarius-27}}{\Go{en-row-Aquarius-27}{27}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — Magnitude: the codex has \AR{ب} 2 for \AR{د} 4; L. 4; Pts. and S. 4 greater; Arg. 4 lesser.}

\TnNote{\TnKey{en-tn-Aquarius-28}\TnKey{en-tn-Aquarius-29}}{\Go{en-row-Aquarius-28}{28} and \Go{en-row-Aquarius-29}{29}}{Magnitude as in Pts. and S.; L. 4; Arg. 5 greater.}

\TnHead{Pisces}{Pisces}

\TnNote{\TnKey{en-tn-Pisces-1}}{\Go{en-row-Pisces-1}{1}}{Magnitude as in Pts. and L.; S. 4; Arg. 5 greater.}

\TnNote{\TnKey{en-tn-Pisces-2}}{\Go{en-row-Pisces-2}{2}}{Longitude: the codex has \AR{سلد} 334° for \AR{سله} 335°. — Magnitude: the codex has \AR{ـجـ} 3 for \AR{د} 4.}

\TnNote{\TnKey{en-tn-Pisces-5}}{\Go{en-row-Pisces-5}{5}}{Latitude: the codex has \AR{لـ} 20° for \AR{ر} 7°.}

\TnNote{\TnKey{en-tn-Pisces-6}}{\Go{en-row-Pisces-6}{6}}{Longitude: the codex has \AR{سم} 340° for \AR{سلر} 337°; perhaps from confusion with the following star. — Latitude: the codex has \AR{ـجـ} 3° for \AR{د} 4°.}

\TnNote{\TnKey{en-tn-Pisces-7}}{\Go{en-row-Pisces-7}{7}}{Longitude: the codex has \AR{سمٮ} 342° or \AR{سمر} 347° for \AR{سم} 340°.}

\TnNote{\TnKey{en-tn-Pisces-9}}{\TnPage{167}\Go{en-row-Pisces-9}{9}}{Pt.: «The first of those on the flaxen cord, [starting] from the tail» (\Gr{τῶν κατὰ τὸν λίνον αὐτοῦ ὁ πρῶτος ἀπὸ τῆς οὐρᾶς}). But L. too has «the first of the stars in the tail»; they read \Gr{ἐπί} for \Gr{ἀπὸ}.}

\TnNote{\TnKey{en-tn-Pisces-10}}{\Go{en-row-Pisces-10}{10}}{Longitude: the codex has \AR{سنه} 355° for \AR{سند} 354°. — Magnitude: the codex has \AR{ه} 5 for \AR{و} 6.}

\TnNote{\TnKey{en-tn-Pisces-12}}{\Go{en-row-Pisces-12}{12}}{Longitude as in L.; B., H. and S. 1°~20′.}

\TnNote{\TnKey{en-tn-Pisces-13}}{\Go{en-row-Pisces-13}{13}}{Latitude as in H. and S.; L. 1°~20′; but B. has the better reading, 0°~10′ (\Gr{ϛ}′ $\tfrac{1^\circ}{6}$ for \Gr{ϛ} 6°). — Direction in the codex: northern.}

\TnNote{\TnKey{en-tn-Pisces-14}}{\Go{en-row-Pisces-14}{14}}{«Handle» is an error, as in no.~16, for «the bend (or curve) of the cord», \Gr{καμπή}. — Direction in the codex: northern.}

\TnNote{\TnKey{en-tn-Pisces-15}}{\Go{en-row-Pisces-15}{15}}{Direction in the codex: northern.}

\TnNote{\TnKey{en-tn-Pisces-16}}{\Go{en-row-Pisces-16}{16}}{Direction in the codex: northern.}

\TnNote{\TnKey{en-tn-Pisces-18}}{\Go{en-row-Pisces-18}{18}}{Latitude as in S.; L. 5°~20′; B. and H. 1°~40′. — Direction as in L. and S.; B. and H. southern.}

\TnNote{\TnKey{en-tn-Pisces-23}}{\Go{en-row-Pisces-23}{23}}{Latitude as in L. and S.; B. and H. 13°~15′. — Magnitude: the codex has \AR{ـجـ} 3 for \AR{د} 4.}

\TnNote{\TnKey{en-tn-Pisces-25}}{\Go{en-row-Pisces-25}{25}}{H. wrongly has longitude 12°~50′. — Magnitude: the codex has \AR{و} 6 for \AR{د} 4.}

\TnNote{\TnKey{en-tn-Pisces-28}}{\Go{en-row-Pisces-28}{28}}{Longitude: the codex has \AR{سنب مو} 352°~46′ for \AR{سمب لـ} 342°~20′.}

\TnHead{Cetus}{\TnPage{168}Cetus}

\TnNote{\TnKey{en-tn-Cetus-1}}{\Go{en-row-Cetus-1}{1}}{Magnitude: the codex has \AR{ـجـ} 3 for \AR{د} 4.}

\TnNote{\TnKey{en-tn-Cetus-4}}{\Go{en-row-Cetus-4}{4}}{H. wrongly has latitude 14°~15′.}

\TnNote{\TnKey{en-tn-Cetus-5}}{\Go{en-row-Cetus-5}{5}}{Longitude in B. 21°~30′; H. 22°~20′ (which is closer to the truth, as Schiaparelli attests); L. 21°~50′; S. 20°~30′. — Latitude: the codex has \AR{مه} 45′ for \AR{ى} 10′.}

\TnNote{\TnKey{en-tn-Cetus-9}}{\Go{en-row-Cetus-9}{9}}{Latitude as in L. and S.; B. and H. 15°~40′.}

\TnNote{\TnKey{en-tn-Cetus-10}}{\Go{en-row-Cetus-10}{10}}{Longitude: the codex has \AR{سمو} 346° for \AR{سنو} 356°. — Latitude: the codex has \AR{ل} 30′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Cetus-11}}{\Go{en-row-Cetus-11}{11}}{Magnitude as in Pts.; L. 5; S. 5 lesser or 6 greater; Arg. 6. — Baily: «I cannot identify this star of the quadrilateral figure, alluded to by Ptolemy: in fact, the figure itself is not easily recognized, so as to correspond with the description».}

\TnNote{\TnKey{en-tn-Cetus-12}}{\Go{en-row-Cetus-12}{12}}{Magnitude in the codex 3 greater, for in the following star it wrongly wrote «lesser» for «greater». Pts., S. and Arg. 3 lesser; L. 3.}

\TnNote{\TnKey{en-tn-Cetus-13}}{\Go{en-row-Cetus-13}{13}}{Longitude: the codex has \AR{سمه} 345° for \AR{سمو} 346°. — Latitude: the codex has \AR{م} 40′ for \AR{لـ} 20′. — Magnitude in the codex 4 lesser (cf. no.~12); Pts., L. and S. 3 greater; Arg. 2.}

\TnHead{Orion}{\TnPage{169}Orion}

\TnNote{\TnKey{en-tn-Orion-4}}{\Go{en-row-Orion-4}{4}}{Longitude: the codex has \AR{لـ} 20′ for \AR{ى} 10′. — Latitude: the codex has \AR{ح} 8° for \AR{يح} 18°.}

\TnNote{\TnKey{en-tn-Orion-5}}{\Go{en-row-Orion-5}{5}}{H. wrongly has latitude 14°~20′.}

\TnNote{\TnKey{en-tn-Orion-9}}{\Go{en-row-Orion-9}{9}}{Latitude: the codex has \AR{كا} 21° for \AR{ك} 20°.}

\TnNote{\TnKey{en-tn-Orion-10}}{\Go{en-row-Orion-10}{10}}{The name \emph{al-mijlad} is otherwise unknown to me; I restored it by conjecture from the codex’s \AR{المحله}. — Latitude: the codex has \AR{كط} 29° for \AR{كا} 21°. — Magnitude as in B., L. and Pts.; H. 2; S. 4; Arg. 5 greater.}

\TnNote{\TnKey{en-tn-Orion-12}}{\Go{en-row-Orion-12}{12}}{Latitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Orion-13}}{\Go{en-row-Orion-13}{13}}{Magnitude as in B., Pts., S. and Arg.; H. and L. 3.}

\TnNote{\TnKey{en-tn-Orion-15}}{\Go{en-row-Orion-15}{15}}{Longitude: the codex has \AR{ن} 50′ for \AR{م} 40′. — Degrees of the latitude: the codex has \AR{لـ} 20° for \AR{كح} 28°; minutes of the latitude as in L. and S.; B. and H. 20′.}

\TnNote{\TnKey{en-tn-Orion-16}}{\Go{en-row-Orion-16}{16}}{Longitude as in B., L. and S.; H. wrongly 64°~30′. — Minutes of the latitude as in B. and S.; H. 0′; L. 40′.}

\TnNote{\TnKey{en-tn-Orion-17}}{\Go{en-row-Orion-17}{17}}{Longitude as in S.; Pt. 68°~10′.}

\TnNote{\TnKey{en-tn-Orion-18}}{\Go{en-row-Orion-18}{18}}{Longitude as in B. and S.; H. wrongly 62°~0′, L. 60°~20′.}

\TnNote{\TnKey{en-tn-Orion-19}}{\Go{en-row-Orion-19}{19}}{Magnitude in L., Pts. and S. 4 greater; Arg. 4.}

\TnNote{\TnKey{en-tn-Orion-21}}{\Go{en-row-Orion-21}{21}}{Magnitude as in Arg.; L. 3; Pts. and S. 3 lesser.}

\TnHead{Eridanus}{\TnPage{170}Eridanus}

\TnNote{\TnKey{en-tn-Eridanus-1}}{\Go{en-row-Eridanus-1}{1}}{Longitude: the codex has \AR{صط} 69° for \AR{نط} 59°. — Latitude: the codex has \AR{ل} 30° for \AR{لا} 31°. — Magnitude in L., Pts., S. and Arg. 4 (without «greater»).}

\TnNote{\TnKey{en-tn-Eridanus-2}}{\Go{en-row-Eridanus-2}{2}}{Longitude as in B., L. and S.; H. is unsure whether 18°~50′ or 358°~40′. — Latitude: the codex has \AR{لج} 33° for \AR{نج} 53°. — Baily, with whom Schiaparelli agrees, rightly says: «Most of the commentators on Ptolemy’s catalogue have supposed this star to be \emph{Achernar}\PrNote{1}{170}{I.e. \Gr{α} Eridani. So too Schjellerup.}: but neither the longitude nor latitude of any of the copies will agree with the position of that star; and moreover \emph{Achernar} was not visible at Alexandria. The magnitude has probably changed since Ptolemy’s time». It is \Gr{ϑ} Eridani, 225 Lacaille.}

\TnNote{\TnKey{en-tn-Eridanus-3}}{\Go{en-row-Eridanus-3}{3}}{The codex has «following four .....», omitting the particle \AR{من} «of». — Latitude as in B., L. and S.; H. 33°~10′.}

\TnNote{\TnKey{en-tn-Eridanus-6}}{\Go{en-row-Eridanus-6}{6}}{Longitude: the codex has \AR{ل} 30′ for \AR{لـ} 20′.}

\TnNote{\TnKey{en-tn-Eridanus-7}}{\Go{en-row-Eridanus-7}{7}}{Latitude as in some Greek codices; L. and S. 23°~50′; B. and H. 24°~30′.}

\TnNote{\TnKey{en-tn-Eridanus-9}}{\Go{en-row-Eridanus-9}{9}}{The codex has \AR{في الجوزا}, which I do not understand; perhaps \AR{في الجواز} «at the ford»? Pt. \Gr{ἐν τραπεζίῳ}.}

\TnNote{\TnKey{en-tn-Eridanus-11}}{\Go{en-row-Eridanus-11}{11}}{The name in the codex, \emph{al-turba}, means «mound, grave»; but the reading is undoubtedly wrong. L. has «beemum».}

\TnNote{\TnKey{en-tn-Eridanus-12}}{\Go{en-row-Eridanus-12}{12}}{Minutes of the latitude as in B., L. and S.; H. 10′.}

\TnNote{\TnKey{en-tn-Eridanus-13}}{\Go{en-row-Eridanus-13}{13}}{Degrees of the latitude: the codex has \AR{صج} 63° for \AR{نج} 53°, which H. and S. have; but the true reading is 50°~20′, as in B. and L., and as is clear from Ptolemy’s description.}

\TnNote{\TnKey{en-tn-Eridanus-14}}{\Go{en-row-Eridanus-14}{14}}{Latitude: the codex has \AR{ن} 50′ for \AR{مه} 45′.}

\TnHead{Lepus}{\TnPage{171}Lepus}

\TnNote{\TnKey{en-tn-Lepus-1}}{\Go{en-row-Lepus-1}{1}}{«On the back» is wrong; Pt. and the others have «on the ears». — The minutes of the longitude in the codex may be wrong; L. and S. 50′; B. and H. 10′.}

\TnNote{\TnKey{en-tn-Lepus-3}}{\Go{en-row-Lepus-3}{3}}{In the column for the star names the scribe skipped this star, but kept its numbers in the other columns. As a result, the numbers of the remaining stars of Lepus and of the first five of Canis Major went not with their own stars but with the ones following them. To make things agree again in the end, the silly scribe wrongly put in the column of names, between the fifth and sixth stars of Canis Major: «The one at the beginning of the right thigh». With the gap filled in this way, the numbers and the following stars agree again. I printed the Arabic text as it stands in the codex; in the translation I restored the original form.}

\TnNote{\TnKey{en-tn-Lepus-6}}{\Go{en-row-Lepus-6}{6}}{Longitude: the codex has \AR{صا} 61° for \AR{صز} 67°.}

\TnNote{\TnKey{en-tn-Lepus-7}}{\Go{en-row-Lepus-7}{7}}{Longitude as in S.; B., H. and L. 66°~0′. — Latitude: the codex has \AR{ن} 50′ for \AR{لـ} 20′; H. wrongly 41°~20′.}

\TnNote{\TnKey{en-tn-Lepus-9}}{\Go{en-row-Lepus-9}{9}}{Latitude: the codex has \AR{مه} 45′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Lepus-10}}{\Go{en-row-Lepus-10}{10}}{Latitude: the codex has \AR{م} 40′ for \AR{لـ} 20′.}

\TnHead{CanisMaior}{Canis Major}

\TnNote{\TnKey{en-tn-CanisMaior-1}}{\Go{en-row-CanisMaior-1}{1}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — On the first five stars, cf. what I said on no.~3 of Lepus.}

\TnNote{\TnKey{en-tn-CanisMaior-3}}{\Go{en-row-CanisMaior-3}{3}}{Longitude: the codex has \AR{قح} 108° for \AR{فح} 88°. — Latitude: the codex has \AR{نط} 59° for \AR{لط} 39°.}

\TnNote{\TnKey{en-tn-CanisMaior-4}}{\Go{en-row-CanisMaior-4}{4}}{Longitude: the codex has \AR{قب} 102° for \AR{فب} 82°.}

\TnNote{\TnKey{en-tn-CanisMaior-5}}{\TnPage{172}\Go{en-row-CanisMaior-5}{5}}{H. wrongly has latitude 48°~50′. — Magnitude as in L.; Pts. and S. 3; Arg. 2.}

\TnNote{\TnKey{en-tn-CanisMaior-7}}{\Go{en-row-CanisMaior-7}{7}}{Longitude: the codex has \AR{ق} 100° for \AR{ف} 80°.}

\TnNote{\TnKey{en-tn-CanisMaior-8}}{\Go{en-row-CanisMaior-8}{8}}{Latitude: the codex has \AR{ل} 30° for \AR{ن} 50°. — Magnitude in the codex «nebulous lesser»; L. and Pts. 3; S. 3 lesser; Arg. 3 greater.}

\TnHead{CanisMinor}{Canis Minor}

\TnNote{\TnKey{en-tn-CanisMinor-1}}{\Go{en-row-CanisMinor-1}{1}}{Latitude: the codex has \AR{ند} 54° for \AR{يد} 14°.}

\TnNote{\TnKey{en-tn-CanisMinor-2}}{\Go{en-row-CanisMinor-2}{2}}{Minutes of the longitude as in L. and S.; B. and H. 40′. — Latitude: the codex has \AR{نو} 56° for \AR{يو} 16°.}

\TnHead{Crater}{Crater}

\TnNote{\TnKey{en-tn-Crater-2}}{\Go{en-row-Crater-2}{2}}{Longitude: the codex has \AR{قعا} 171° for \AR{قع} 170°. — Magnitude as in L.; Pts. and S. 4 lesser; Arg. 5.}

\TnNote{\TnKey{en-tn-Crater-3}}{\Go{en-row-Crater-3}{3}}{Longitude as in S.; B. 162°~30′; H. wrongly 174°~20′; L. ...° 50′. — Latitude: the codex has \AR{ل} 30′ for \AR{ن} 50′. — Magnitude: the codex has \AR{ه} 5 for \AR{د} 4.}

\TnHead{Corvus}{Corvus}

\TnNote{\TnKey{en-tn-Corvus-1}}{\Go{en-row-Corvus-1}{1}}{Longitude: the codex has \AR{قفو} 186° for \AR{قعو} 176°.}

\TnNote{\TnKey{en-tn-Corvus-2}}{\TnPage{173}\Go{en-row-Corvus-2}{2}}{Longitude: the codex has \AR{قفح} 188° for \AR{قعه} 175°.}

\TnNote{\TnKey{en-tn-Corvus-4}}{\Go{en-row-Corvus-4}{4}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Corvus-5}}{\Go{en-row-Corvus-5}{5}}{Latitude: the codex has \AR{ن} 50′ for \AR{ى} 10′. — Magnitude: the codex has \AR{د} 4 for \AR{ـحـ} = \AR{ـجـ} 3.}

\TnHead{Centaurus}{Centaurus}

\TnNote{\TnKey{en-tn-Centaurus-1}}{\Go{en-row-Centaurus-1}{1}}{Longitude: the codex has \AR{لـ} 20′ for \AR{م} 40′.}

\TnNote{\TnKey{en-tn-Centaurus-1}\TnKey{en-tn-Centaurus-2}\TnKey{en-tn-Centaurus-3}\TnKey{en-tn-Centaurus-4}}{\Go{en-row-Centaurus-1}{1}–\Go{en-row-Centaurus-4}{4}}{Magnitudes as in Pts.; L. and S. omit «greater».}

\TnNote{\TnKey{en-tn-Centaurus-4}}{\Go{en-row-Centaurus-4}{4}}{The codex has «and it is the second of the four»; that is, \AR{الثاني} for \AR{الباقي}.}

\TnNote{\TnKey{en-tn-Centaurus-6}}{\Go{en-row-Centaurus-6}{6}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Centaurus-7}}{\Go{en-row-Centaurus-7}{7}}{Magnitude in L., Pts. and S. 4, without «greater».}

\TnNote{\TnKey{en-tn-Centaurus-10}}{\Go{en-row-Centaurus-10}{10}}{Magnitude as in L. and Pts.; S. 4, without «greater».}

\TnNote{\TnKey{en-tn-Centaurus-13}}{\Go{en-row-Centaurus-13}{13}}{Magnitude as in S.; L. and Pts. 3 greater.}

\TnNote{\TnKey{en-tn-Centaurus-14}}{\Go{en-row-Centaurus-14}{14}}{Magnitude: the codex has \AR{د} 4 for \AR{ه} 5.}

\TnNote{\TnKey{en-tn-Centaurus-15}}{\Go{en-row-Centaurus-15}{15}}{H. wrongly has latitude 33°~0′.}

\TnNote{\TnKey{en-tn-Centaurus-16}}{\TnPage{174}\Go{en-row-Centaurus-16}{16}}{Longitude: the codex has \AR{قضج} 193° for \AR{قضز} 197°.}

\TnNote{\TnKey{en-tn-Centaurus-17}}{\Go{en-row-Centaurus-17}{17}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-Centaurus-18}}{\Go{en-row-Centaurus-18}{18}}{Longitude: the codex has \AR{لـ} 20′ for \AR{ل} 30′. — Baily, in the notes to Ulugh Beg’s catalogue: «I cannot identify this star». Schjellerup gives \Gr{ε} Centauri, which Baily, on the other hand, takes to correspond to no.~25 of al-Battānī’s catalogue.}

\TnNote{\TnKey{en-tn-Centaurus-19}}{\Go{en-row-Centaurus-19}{19}}{Ṣūfī, pp.~244 and 249, says that no star exists in this part of the sky. Baily, in the notes to Ulugh Beg’s catalogue: «There is no star of any considerable magnitude near the spot indicated by Ptolemy, and unobserved by him [i.e. Ulugh Beg], except 1088 in Lacaille’s catalogue; but neither the longitude nor latitude will agree with Ptolemy’s description or position».}

\TnNote{\TnKey{en-tn-Centaurus-22}}{\Go{en-row-Centaurus-22}{22}}{The other Arabs call it \emph{rijl qinṭāwuros} «the foot of the Centaur». — Longitude as in L., but it comes from a mistake in the zodiacal sign: they read 19°~30′ of Libra for 19°~30′ of Scorpio (= 229°~30′), as in B. and S. H. has 14°~10′ of Scorpio (= 224°~10′)\footnote{In the print this note has the number 20, and then 9° 30′ twice and 4° 10′; Nallino corrects all this on \Go{en-nII.283}{p.~283}.}. Ṣūfī, p.~32, records the error of al-Battānī and of several codices of the Almagest, and attests that the authors of the \emph{Tabulae probatae} fell into it too. — H. wrongly has latitude 42°~20′.}

\TnNote{\TnKey{en-tn-Centaurus-23}}{\Go{en-row-Centaurus-23}{23}}{Longitude: the codex has \AR{ريو \AbjadZero{}} 216°~0′ for \AR{ريه ك} 215°~20′.}

\TnNote{\TnKey{en-tn-Centaurus-24}}{\Go{en-row-Centaurus-24}{24}}{Longitude: the codex has \AR{رر} 207° for \AR{رو} 206°.}

\TnNote{\TnKey{en-tn-Centaurus-25}}{\Go{en-row-Centaurus-25}{25}}{Pt. \Gr{ὁ ἐκτὸς ὑπὸ τὸν δεξιὸν ὀπισϑόποδα}\footnote{The print has \Gr{ὀπισϑιόποδα}; Nallino corrects it on \Go{en-nII.283}{p.~283}.} «the one [that is] outside, below the right hind foot»; but the version al-Battānī used had read \Gr{ἕκτος} in the Greek, i.e. «sixth» (cf. the note to no.~1 of Corona Australis). The same error in H., who translates «la sixième» (the sixth). — Magnitude: the codex has \AR{و} 6 for \AR{د} 4; B., H., Pts. and S. 4; L. 3. — Schjellerup wrongly gives \Gr{ϑ} Centauri, which is no.~6.}

\TnNote{\TnKey{en-tn-Centaurus-26}}{\Go{en-row-Centaurus-26}{26}}{Magnitude as in L. and Pts.; B. and H. 2; S. 3 lesser; today 3. Ptolemy’s position is much in error. Schjellerup thinks the star is \Gr{δ} Crucis.}

\TnHead{Lupus}{Lupus}

\TnNote{\TnKey{en-tn-Lupus-1}}{\Go{en-row-Lupus-1}{1}}{Name as in H. and S.; B. has the better reading, not \Gr{ὀπισϑίου} «of the rear» but \Gr{ἐμπροσϑίου} «of the front».}

\TnNote{\TnKey{en-tn-Lupus-2}}{\TnPage{175}\Go{en-row-Lupus-2}{2}}{Longitude: the codex has \AR{ريو م} 216°~40′ for \AR{رير \AbjadZero{}} 217°~0′.}

\TnNote{\TnKey{en-tn-Lupus-4}}{\Go{en-row-Lupus-4}{4}}{Latitude as in L. and S.; B. and H. 11°~50′. — Magnitude as in L.; Pts. 4; S. 6 lesser.}

\TnNote{\TnKey{en-tn-Lupus-6}}{\Go{en-row-Lupus-6}{6}}{H. wrongly has longitude 218°~40′. — Magnitude as in L. and Pts.; S. 5 lesser.}

\TnHead{Ara}{Ara}

\TnNote{\TnKey{en-tn-Ara-2}}{\Go{en-row-Ara-2}{2}}{Longitude as in L. and S.; B. 247°~30′; H. 249°~30′.}

\TnNote{\TnKey{en-tn-Ara-4}}{\Go{en-row-Ara-4}{4}}{Latitude as in L. and S.; B. and H. 34°~15′.}

\TnNote{\TnKey{en-tn-Ara-5}}{\Go{en-row-Ara-5}{5}}{The copyist carelessly omitted the name of the star. — Longitude as in H.; B. 254°~20′; S. wrongly 251°~30′; L. 221°~30′ (i.e. 11°~30′ of Scorpio instead of Sagittarius). — Latitude: the codex has \AR{كا} 21° for \AR{كه} 25°.}

\TnHead{CoronaAustralis}{Corona Australis\PrNote{1}{175}{Almost all of Bayer’s letters for this constellation, according to Baily in the table of errors (and on p.~176, on Halley’s catalogue of southern stars), «are probably erroneous and it is very difficult to apply them correctly». Schjellerup gives them as follows: \Gr{σ, α, γ, ζ, ϑ}. The numbers in Lacaille’s catalogue (\emph{Caelum australe stelliferum}, Paris 1763), according to Baily, are: 1443, 1436, 1422, 1386, 1480 Lac.}}

\TnNote{\TnKey{en-tn-CoronaAustralis-1}}{\Go{en-row-CoronaAustralis-1}{1}}{Pt.: \Gr{τῆς νοτίου περιφερείας ὁ προηγούμενος ἕκτος} «the sixth star of the southern circumference, the preceding one». The versions of the Almagest used by S. and Ulugh Beg had read \Gr{ἐκτός} «outside» in the Greek for \Gr{ἕκτος} (cf. the note to no.~25 of Centaurus): «the preceding one outside the southern circumference».}

\TnNote{\TnKey{en-tn-CoronaAustralis-4}}{\TnPage{176}\Go{en-row-CoronaAustralis-4}{4}}{Magnitude in Pt. 4, S. 5; but cf. no.~72 of the table of the states of the fixed stars for the year 1211.}

\TnNote{\TnKey{en-tn-CoronaAustralis-5}}{\Go{en-row-CoronaAustralis-5}{5}}{Longitude: the codex has \AR{رعب} 272° for \AR{رصح} 268°, which L. and S. have; B. and H. 267°~30′.}

\TnNote{\TnKey{en-tn-CoronaAustralis-7}}{\Go{en-row-CoronaAustralis-7}{7}}{Latitude as in H., L. and S.; B. 15°~50′.}

\TnNote{\TnKey{en-tn-CoronaAustralis-8}}{\Go{en-row-CoronaAustralis-8}{8}}{Longitude: the codex has \AR{ل} 30′ for \AR{ن} 50′.}

\TnNote{\TnKey{en-tn-CoronaAustralis-9}}{\Go{en-row-CoronaAustralis-9}{9}}{Latitude: the codex has \AR{ن} 50′ for \AR{ل} 30′; B., H. and L. 18°~30′; S. 8°~0′.}

\TnHead{PiscisAustralis}{Piscis Austrinus}

\TnNote{\TnKey{en-tn-PiscisAustralis-1}}{\Go{en-row-PiscisAustralis-1}{1}}{This is \Gr{α} Piscis Austrini, which Pt. and al-Battānī have already described in the constellation of Aquarius, no.~18. So al-Battānī left its numbers out here, as L. also did. The copyist, not knowing why there was a gap, assigned the second star’s numbers to the first and most stupidly left out the name of the second, so that no gap would show.}

\TnNote{\TnKey{en-tn-PiscisAustralis-4}}{\Go{en-row-PiscisAustralis-4}{4}}{Latitude: the codex has \AR{ى} 10′\footnote{In the print this note has the number 3; Nallino corrects it on \Go{en-nII.283}{p.~283}.} for \AR{ل} 30′.}

\TnNote{\TnKey{en-tn-PiscisAustralis-5}}{\Go{en-row-PiscisAustralis-5}{5}}{Latitude: the codex has \AR{ى} 10′ for \AR{يه} 15′. — Magnitude in L., Pts., S. and Arg. 4, without «greater».}

\TnNote{\TnKey{en-tn-PiscisAustralis-6}}{\Go{en-row-PiscisAustralis-6}{6}}{Latitude: the codex has \AR{ط} 9° for \AR{ىط} = \AR{يط} 19°.}

\TnNote{\TnKey{en-tn-PiscisAustralis-7}}{\Go{en-row-PiscisAustralis-7}{7}}{H. wrongly has longitude 313°~20′. — Magnitude: the codex has \AR{د} 4 for \AR{ه} 5 (S. 6 lesser).}

\TnNote{\TnKey{en-tn-PiscisAustralis-8}}{\Go{en-row-PiscisAustralis-8}{8}}{Magnitude: the codex has \AR{ـجـ} 3 for \AR{د} 4 (S. 5 lesser).}

\TnNote{\TnKey{en-tn-PiscisAustralis-9}}{\Go{en-row-PiscisAustralis-9}{9}}{Latitude: the codex has \AR{يب} 12° for \AR{يه} 15°.}

\TnNote{\TnKey{en-tn-PiscisAustralis-13}\TnKey{en-tn-PiscisAustralis-14}\TnKey{en-tn-PiscisAustralis-15}\TnKey{en-tn-PiscisAustralis-16}}{\TnPage{177}\Go{en-row-PiscisAustralis-13}{13}–\Go{en-row-PiscisAustralis-16}{16}}{These four stars, which really are of the fifth magnitude, were not seen by S. or Ulugh Beg and were omitted from their catalogues. — No. 13 is perhaps 1694 Lacaille; no.~14 perhaps 1717 Lac.; no.~16 perhaps 1704 Lac. — Longitude of no.~14: the codex has \AR{رصب ى} 262°~10′ for \AR{رضب لـ} 292°~20′. — Latitude of no.~15 as in L.; B. and H. 21°~10′. Magnitude: the codex has \AR{د} 4 for \AR{ـحـ} = \AR{ـجـ} 3. — Magnitude of no.~16: the codex has \AR{د} 4 for \AR{ه} 5.}

\setcounter{footnote}{0}\NHead{tno-1211}{On pp. 178–186: the stars for the year 1211}{On pp. 178\9040\023186: the stars for the year 1211}

{\small\noindent The number of a note opens the row of the star in the \Go{en-tab-status1211}{English table}. Nallino’s remarks on this table are on \Go{en-T31}{pp.~289–294}.\par}\medskip

\TnNote{\TnKey{en-tn-q1}}{\TnPage{178}\Go{en-row-q1}{1}}{\Gr{δ} and \emph{h} agree with \emph{P}\PrNote{1}{178}{All the notes on this table rest on the very long and very tedious computations by which Schiaparelli tried, as far as possible, to emend the many errors in the codex. The general remarks printed at the end of this volume also make it clear that much remains uncertain. — I use \Gr{δ} for declination, \emph{h} for altitude, \emph{P} for the semidiurnal arc (half the stay above the earth), \emph{A} for culmination, \emph{B} for rising, \emph{C} for setting. — On the magnitudes, besides the general remarks, see p.~183, note 1.}. — \emph{A} would be more nearly right for the year 1216; for the year 1211, though, the error is only + 4′. Given \emph{P} and \emph{A}, the stated values of \emph{B} and \emph{C} follow correctly.}

\TnNote{\TnKey{en-tn-q2}}{\Go{en-row-q2}{2}}{In \emph{h}, the codex has \AR{ضو} 96° for \AR{ضٮ} = \AR{ضب} 92°; in \emph{B}, \AR{ٯكد} = \AR{قكد} 124° for \AR{ركد} 224°. — \emph{P} differs by − 3′ from the value that would agree with \Gr{δ} and \emph{h}. \emph{A} fits very well, and \emph{B} and \emph{C} agree with it and with \emph{P}.}

\TnNote{\TnKey{en-tn-q3}}{\Go{en-row-q3}{3}}{In \emph{h}, the codex has \AR{صز} 67° for \AR{ضز} 97°; in \emph{C}, \AR{قز} 107° for \AR{فد} 84°. — \emph{P}, \Gr{δ} and \emph{h} agree with one another. \emph{A} differs by + 2′ or + 3′ from the true value for 1211.}

\TnNote{\TnKey{en-tn-q4}}{\Go{en-row-q4}{4}}{In \emph{A}, the codex has \AR{له} 35° for \AR{نه} 55°; in \emph{B}, \AR{ى} 10′ for \AR{د} 4′; in \emph{C}, \AR{رنا} 251° for \AR{نا} 51°.}

\TnNote{\TnKey{en-tn-q5}}{\Go{en-row-q5}{5}}{\Gr{δ} and \emph{h} would give \emph{P} as 102°~40′ instead of the codex’s 102°~50′; but it was this last number that the author used to compute \emph{B} and \emph{C}. Both \Gr{δ} and \emph{A} agree with the catalogue reduced to the year 1211, which certainly happens very rarely in these tables.}

\TnNote{\TnKey{en-tn-q6}}{\Go{en-row-q6}{6}}{\emph{P}, \Gr{δ} and \emph{h} agree fairly well; \emph{A} is 3′ too small.}

\TnNote{\TnKey{en-tn-q7}}{\Go{en-row-q7}{7}}{Direction in the codex: northern. — A large error in \Gr{δ} and \emph{h}. In \emph{P}, the codex has \AR{سج} 303° for \AR{صج} 63°; in \emph{B}, \AR{سز م} 307°~40′ for \AR{سن يه} 350°~15′. With these corrected, the given \emph{A} (which differs by − 2° from the value for 1211) gives \emph{B} and \emph{C} correctly.}

\TnNote{\TnKey{en-tn-q8}}{\TnPage{179}\Go{en-row-q8}{8}}{Direction in the codex: northern. In \emph{h}, the codex has \AR{ما} 41′ for \AR{ٮا} = \AR{يا} 11′; in \emph{P}, \AR{قو} 106° for \AR{فو} 86°; in \emph{B}, \AR{قعج} 173° for \AR{قڡح} = \AR{قفح} 188°; in \emph{C}, \AR{قعد} 174° for \AR{قڡد} = \AR{قفد} 184°. — \emph{P} and \Gr{δ} agree well; \emph{P} and \emph{A} give \emph{B} and \emph{C} very well.}

\TnNote{\TnKey{en-tn-q9}}{\Go{en-row-q9}{9}}{Direction in the codex: northern. From his catalogue of the fixed stars al-Battānī took longitude 274°~0′, latitude 6°~30′ (cf. p.~163, no.~16), with which everything agrees very well.}

\TnNote{\TnKey{en-tn-q10}}{\Go{en-row-q10}{10}}{In \emph{B}, the codex has \AR{قط} 109° for \AR{فط} 89°. \emph{P}, \emph{h} and \Gr{δ} agree very well, and so do the rest.}

\TnNote{\TnKey{en-tn-q11}}{\Go{en-row-q11}{11}}{Direction in the codex: northern. In \emph{P}, the codex has \AR{قب} 102° for \AR{فب} 82°; in \emph{C}, \AR{مد \AbjadZero{}} 44°~0′ for \AR{مط م} 49°~40′. — \emph{P} agrees fairly well with \Gr{δ} and \emph{h}, but these and \emph{A} differ from the catalogue reduced to the year 1211. The given numbers nevertheless give \emph{B} and \emph{C} exactly.}

\TnNote{\TnKey{en-tn-q12}}{\Go{en-row-q12}{12}}{On this star, cf. p.~170, no.~2. — Direction in the codex: northern. The catalogue of the fixed stars would give \Gr{δ} 43°~32′, \emph{P} 46°~21′, \emph{A} 38°~57′. But \emph{P} and \emph{A} in the codex give \emph{B} and \emph{C} exactly. What would agree with the codex’s \emph{P} is \Gr{δ} 43°~49′ instead of 43°~45′; an error very easy to make in the Maghribi script.}

\TnNote{\TnKey{en-tn-q13}}{\Go{en-row-q13}{13}}{Direction in the codex: northern. In \emph{P}, the codex has \AR{ن} 50′ for \AR{ه} 5′; in \emph{A}, \AR{قط} 109° for \AR{فط} 89°; in \emph{C}, \AR{سنج} 353° for \AR{صج} 63° (in the archetype, in the Eastern script, \AR{سج} 63°). The rest fit very well.}

\TnNote{\TnKey{en-tn-q14}}{\Go{en-row-q14}{14}}{In \emph{C}, the codex has \AR{قو} 106° for \AR{فو} 86°.}

\TnNote{\TnKey{en-tn-q15}}{\Go{en-row-q15}{15}}{In \emph{A}, the codex has \AR{قط} 109° for \AR{فط} 89°; in \emph{B}, \AR{قيط} 119° for \AR{قنط} 159°; in \emph{C}, \AR{نط} 59° for \AR{يط} 19°. With these corrected, \emph{A}, \emph{B} and \emph{C} agree with one another. \Gr{δ} and \emph{h} agree fairly well with \emph{P} and with the year 1211.}

\TnNote{\TnKey{en-tn-q16}}{\Go{en-row-q16}{16}}{The star’s name is wrong: it is not \Gr{α} Centauri, but \Gr{β} Columbae (no.~9 of the constellation Canis Major in al-Battānī’s catalogue, p.~172). It appears again below, at no.~60, under its true name; how the elements for \TnPage{180}\Gr{α} Centauri came to be transferred to no.~70 below, I do not know. — In \emph{C}, for the codex’s \AR{يط} 19′ read \AR{لط} 39′; the codex gives magnitude 1, which agrees with the false name «Foot of the Centaur». \emph{P}, \Gr{δ} and \emph{h} agree with one another; \emph{A} with the catalogue reduced to the year 1211; \emph{B} and \emph{C} with \emph{A}.}

\TnNote{\TnKey{en-tn-q17}\TnKey{en-tn-q18}\TnKey{en-tn-q19}\TnKey{en-tn-q20}\TnKey{en-tn-q21}\TnKey{en-tn-q22}\TnKey{en-tn-q23}\TnKey{en-tn-q24}}{\Go{en-row-q17}{17}–\Go{en-row-q24}{24}}{Since \emph{P}, \emph{B} and \emph{C} are missing for these circumpolar stars, it is impossible to emend the numbers by comparing them with one another. Comparison with the catalogue of the fixed stars reveals very serious errors here and there, whose nature and cause we cannot determine. The remaining numbers agree with one another after a fashion; if the minutes were not corrupt, \emph{A} would sometimes fit the year 1211. So I left the numbers of the codex untouched, printing those riddled with the more serious errors in slanting, or italic, type. In no.~22 the minutes of \Gr{δ} and \emph{h} ought to be equal; the discrepancy comes from the copyist (\AR{كر} 27, \AR{كو} 26).}

\TnNote{\TnKey{en-tn-q25}}{\Go{en-row-q25}{25}}{\Gr{δ} and \emph{h} differ greatly from what \emph{P} would give; \emph{P} is plainly wrong and should have been about 116°~44′. For with this value and the given \emph{A} (the codex has \AR{نا} 51′ for \AR{يا} 11′), we get numbers that agree fairly well with \emph{B} and \emph{C}; there are only small differences that we cannot explain. In \emph{h}, the codex has \AR{قه} 105° for \AR{فه} 85°.}

\TnNote{\TnKey{en-tn-q26}}{\Go{en-row-q26}{26}}{In \emph{C}, the codex has \AR{سمد} 344° for \AR{سمه} 345°. \Gr{δ} and \emph{h} agree with \emph{P}; \emph{A} is 10′ smaller than the value the catalogue of the fixed stars gives for 1211, but al-Battānī’s number gives \emph{B} and \emph{C} exactly.}

\TnNote{\TnKey{en-tn-q27}}{\Go{en-row-q27}{27}}{Magnitude: the codex has \AR{ب} 2 for \AR{ـجـ} 3. \emph{A} agrees with the catalogue reduced to the year 1211; it then gives close approximations to \emph{B} (whose true value is 244°~29′) and \emph{C} (where 4′ is an error for 35′).}

\TnNote{\TnKey{en-tn-q28}}{\TnPage{181}\Go{en-row-q28}{28}}{In \emph{C}, the Maghribi copyist had found \AR{شج} 303° for \AR{سج} 63° in a copy written in Eastern or nasḫī script; so in the Maghribi script he put \AR{سج} 303° instead of \AR{صج} 63°. \Gr{δ} and \emph{h} agree with \emph{P}; \emph{A} fits 1223 better than 1211, but gives \emph{B} and \emph{C} correctly.}

\TnNote{\TnKey{en-tn-q29}}{\Go{en-row-q29}{29}}{In \emph{B}, the codex has \AR{سنج ج} 353°~3′ for \AR{سنو نج} 356°~53′. \emph{P}, \Gr{δ} and \emph{h} agree well with one another. \emph{A} (with 12′ for the minutes instead of 6′) would fit the year 1216; but \emph{B} and \emph{C} agree well with it.}

\TnNote{\TnKey{en-tn-q30}}{\Go{en-row-q30}{30}}{In \emph{P}, the codex has \AR{قيب} 112° for \AR{قنب} 152°; in \emph{B}, \AR{رصه} 265° for \AR{رضه} 295°; in the magnitude, 2 for «nebulous». \Gr{δ} and \emph{h} agree closely with \emph{P}; \emph{A} (17°~40′ for 17°~17′) would fit the year 1237, but \emph{B} and \emph{C} agree well with it.}

\TnNote{\TnKey{en-tn-q31}}{\Go{en-row-q31}{31}}{\emph{P}, \emph{h} and \Gr{δ} agree well; \emph{A} exceeds the value for the year 1211 by 1°~38′, but gives \emph{B} and \emph{C} exactly (with 53′ appearing instead of 51′).}

\TnNote{\TnKey{en-tn-q32}}{\Go{en-row-q32}{32}}{\Gr{δ} and \emph{h} differ by + 6′ from the values \emph{P} requires, and by − 4′ from those the catalogue of the fixed stars gives for 1211. \emph{A}, on the other hand, agrees very well with 1211 and with \emph{B} and \emph{C}.}

\TnNote{\TnKey{en-tn-q33}}{\Go{en-row-q33}{33}}{The name is wrong; on this see p.~154, no.~3. Magnitude: the codex has \AR{ب} 2 for \AR{ـجـ} 3. In \emph{h}, the codex has \AR{ضد} 94° for \AR{ضا} 91°. What would agree with \emph{P} is \Gr{δ} 36°~26′. \emph{A} fits the year 1211 very well; \emph{B} and \emph{C} are very good too.}

\TnNote{\TnKey{en-tn-q34}}{\Go{en-row-q34}{34}}{In \emph{B}, the codex has \AR{صط} 69° for \AR{سط} 309°; in \emph{C}, \AR{م} 40′ for \AR{مح} 48′. \Gr{δ} differs by 5′ from what \emph{P} would give. \emph{A} exceeds the true value by 24′ and fits the year 1240; but the codex’s \emph{P} and \emph{A} give close approximations to \emph{B} and \emph{C}.}

\TnNote{\TnKey{en-tn-q35}}{\Go{en-row-q35}{35}}{In \emph{C}, the codex has \AR{سند د} 354°~4′ for \AR{سنا مد} 351°~44′. The rest fit very well.}

\TnNote{\TnKey{en-tn-q36}}{\Go{en-row-q36}{36}}{In \emph{A}, the codex has \AR{لح} 38′ for \AR{ىح} = \AR{يح} 18′. \Gr{δ} differs by 3′ from what \emph{P} would give. \emph{A} fits the year 1218, but agrees with \emph{B} and \emph{C}.}

\TnNote{\TnKey{en-tn-q37}}{\Go{en-row-q37}{37}}{In \emph{P}, the codex has \AR{مو} 46′ for \AR{كد} 24′, which \emph{h} and \Gr{δ} require. Magnitude: the codex has \AR{ب} 2 for \AR{ـجـ} 3. \emph{A} agrees with the year 1211; \emph{B} and \emph{C} with \emph{A} and the corrected \emph{P}.}

\TnNote{\TnKey{en-tn-q38}}{\TnPage{182}\Go{en-row-q38}{38}}{The name \emph{Afollon} is not mentioned in the catalogue of the fixed stars. In \emph{P}, the codex has \AR{يز} 17′ for \AR{نز} 57′; in \emph{B}, \AR{قو} 106° for \AR{فو} 86°. Everything fits very well; \emph{A} fits the year 1211.}

\TnNote{\TnKey{en-tn-q39}}{\Go{en-row-q39}{39}}{The name \emph{Īraqlās} is not mentioned in the catalogue. In \emph{C}, the codex has \AR{ل} 30′ for \AR{له} 35′. Everything fits the year 1211 very well.}

\TnNote{\TnKey{en-tn-q40}}{\Go{en-row-q40}{40}}{In \Gr{δ} and \emph{h}, the codex has \AR{لح} 38′ for \AR{ىح} = \AR{يح} 18′; in \emph{B}, \AR{نط} 59° for \AR{لط} 39°\footnote{The print has 59′ and 39′; Nallino corrects it on \Go{en-nII.294}{p.~294}.}; in \emph{C}, \AR{قمد ل} 144°~30′ for \AR{مد ىر} 44°~17′; magnitude: the codex has \AR{ـجـ} 3 for \AR{د} 4. For the year 1211 the values ought to have been \Gr{δ} 20°~18.8′, \emph{P} 105°~36′, \emph{A} 42°~10.7′; but the given numbers give \emph{B} and \emph{C} correctly.}

\TnNote{\TnKey{en-tn-q41}}{\Go{en-row-q41}{41}}{In \emph{P}, the codex has \AR{مه} 45′ for \AR{ىه} = \AR{يه} 15′; for the magnitude, the codex has 3 for «nebulous». Everything agrees very well; \emph{A} fits the year 1211. But according to the catalogue of the fixed stars, \Gr{δ} should have been 22°~27.8′.}

\TnNote{\TnKey{en-tn-q42}}{\Go{en-row-q42}{42}}{In \emph{A}, the codex has \AR{قيا} 111° for \AR{قنا} 151°; in \emph{B}, 30′ for 34′; in \emph{C}, 40′ for 44′. Everything fits very well; \emph{A} fits the year 1211. But according to the catalogue, \Gr{δ} should have been 25°~50.7′.}

\TnNote{\TnKey{en-tn-q43}}{\Go{en-row-q43}{43}}{The name is wrong; the Head of Orion occurs below, at no.~54. The star that fits the elements given here fairly well is the Head of Andromeda, the first of the stars of Pegasus in the catalogue, p.~153, and wrongly identified above (no.~33). Computing for the year 1211 from the elements in the catalogue gives a difference of only a few minutes in \emph{A}, but of 3°~35′ in \Gr{δ}. Yet the semidiurnal arc \emph{P} confirms the codex’s \Gr{δ}, and this \emph{P} and the codex’s \emph{A} give \emph{B} and \emph{C} very well. The elements, then, agree with one another, but belong to a place in the sky about 3° $\tfrac{1}{2}$ south of \Gr{α} \emph{Andromedae}, where no star of the first few magnitudes is visible. In \emph{C}, the codex has \AR{رب} 202° for \AR{ب} 2°.}

\TnNote{\TnKey{en-tn-q44}}{\Go{en-row-q44}{44}}{The name is wrong, for this is the first of the stars of Ophiuchus, p.~151\footnote{The print has p.~154, by mistake.}. \Gr{δ} and \emph{h} differ by + 3′ from what the given \emph{P} would give; this \emph{P} and \emph{A} (which fits the year 1211) give \emph{B} and \emph{C} correctly. In \emph{B}, the codex has 50′ for 58′.}

\TnNote{\TnKey{en-tn-q45}}{\TnPage{183}\Go{en-row-q45}{45}}{\PrNote{1}{183}{The codex gives no magnitude for this star, the first on f.~238v of the codex, or for those that follow; and the heading of the leaf says they are all of the third magnitude. I restored the true values on the authority of the catalogue for the year 1191.} Everything fits very well; \emph{A} fits 1211. In \emph{P}, the codex has \AR{قج} 103° for \AR{فج} 83°; in \emph{B}, \AR{له} 35′ for \AR{كه} 25′.}

\TnNote{\TnKey{en-tn-q46}}{\Go{en-row-q46}{46}}{In \Gr{δ}, the codex has \AR{ح مز} 8°~47′ for \AR{ج مج} 3°~43′; in \emph{h}, \AR{لز} 37′ for \AR{ىز} = \AR{يز} 17′; in \emph{P}, \AR{قز} 107° for \AR{فز} 87°. Everything fits fairly well; \emph{A} fits 1211.}

\TnNote{\TnKey{en-tn-q47}}{\Go{en-row-q47}{47}}{In computing the elements of this star, as in no.~43, the author used a wrong position, taking the longitude to be 230°~0′ instead of 233°~50′. \Gr{δ} differs by − 7.8′ from what \emph{P} would give; \emph{P} and \emph{A} (which fits the year 1211 fairly well) give \emph{B} and \emph{C} very well. In \emph{A}, the codex has \AR{نه} 55′ for \AR{يه} 15′; in \emph{C}, \AR{يه} 15′ for \AR{ه} 5′.}

\TnNote{\TnKey{en-tn-q48}}{\Go{en-row-q48}{48}}{One of the few stars for which everything, even \Gr{δ} and \emph{h}, agrees exactly, both with one another and with the catalogue reduced to 1211.}

\TnNote{\TnKey{en-tn-q49}}{\Go{en-row-q49}{49}}{In \emph{P}, the codex has \AR{يح} 18° for \AR{نح} 58°; in \emph{h}, \AR{يج} 13° for \AR{يح} 18°. Everything fits very well; \emph{A} fits 1211.}

\TnNote{\TnKey{en-tn-q50}}{\Go{en-row-q50}{50}}{In \emph{h}, the codex has \AR{ند} 54′ for \AR{يد} 14′; in \emph{B}, \AR{رصز} 267° for \AR{رصو} 266°. Everything fits very well; \emph{A} fits 1211.}

\TnNote{\TnKey{en-tn-q51}}{\Go{en-row-q51}{51}}{In \Gr{δ}, the codex has \AR{\AbjadZero{}} 0′ for \AR{ح} 8′; in \emph{h}, \AR{\AbjadZero{} كه} 25°~0′ for \AR{كد نب} 24°~52′; in \emph{A}, \AR{مز} 47′ for \AR{ىز} = \AR{يز} 17′. Everything, even \Gr{δ} and \emph{h}, agrees very well, not only with one another but also with the catalogue reduced to 1211.}

\TnNote{\TnKey{en-tn-q52}}{\Go{en-row-q52}{52}}{In \emph{P}, the codex has \AR{يح} 18′ for \AR{نح} 58′; in \emph{B} and \emph{C} the minutes are rounded (40′ and 50′ for 41′ and 53′); in \emph{C}, \AR{رنه} 255° for \AR{ريه} 215°. \Gr{δ} and \emph{h} differ by 7′ from what would agree with the semidiurnal arc; \emph{A} is 8′ smaller than the value for the year 1211. Given \emph{A} and \emph{P}, \emph{B} and \emph{C} follow correctly.}

\TnNote{\TnKey{en-tn-q53}}{\Go{en-row-q53}{53}}{Perhaps the word \AR{العقرب} «Scorpio» is a corruption of \AR{الضفيرة} «Braided Hair», i.e. Coma Berenices. In \Gr{δ} the minutes have been rounded, to 40′ instead of 44′; hence \emph{h} too has 40′ for 44′. In \emph{A}, the codex has \AR{ند} 54′ for \AR{يد} 14′; once these are corrected, \emph{A} agrees very well with \emph{B}, \emph{C} and the year 1211.}

\TnNote{\TnKey{en-tn-q54}}{\TnPage{184}\Go{en-row-q54}{54}}{\Gr{δ} and \emph{h} differ by + 6′ from the values that would agree with \emph{P}; in \emph{h}, the codex has \AR{نو} 56′ for \AR{يو} 16′. According to the catalogue of the fixed stars, \emph{A} should be 70°~53.6′; the author used the round figure 71°, which gives \emph{B} correctly and \emph{C} approximately. In \emph{B}, the codex has \AR{فه} 85° for \AR{فد} 84°; in \emph{C} the true value is 59°~51′.}

\TnNote{\TnKey{en-tn-q55}}{\Go{en-row-q55}{55}}{\emph{P}, \Gr{δ} and \emph{h} agree well with one another; \emph{A} agrees very well with the year 1211 and with \emph{B} and \emph{C}.}

\TnNote{\TnKey{en-tn-q56}}{\Go{en-row-q56}{56}}{In \emph{P}, the codex has \AR{نا} 51′ for \AR{يا} 11′. — \emph{P}, \Gr{δ} and \emph{h} agree with one another; \emph{A} agrees exactly with the year 1211 and with \emph{B} and \emph{C}.}

\TnNote{\TnKey{en-tn-q57}}{\Go{en-row-q57}{57}}{In \emph{P}, the codex has \AR{قز} 107° for \AR{فز} 87°; \emph{P}, \Gr{δ} and \emph{h} agree. But in the remaining computations the author took \emph{P} as 87°~30′, for this value and the given \emph{A} (which fits the year 1211 very well) give \emph{B} and \emph{C} exactly.}

\TnNote{\TnKey{en-tn-q58}}{\Go{en-row-q58}{58}}{In \emph{P}, the codex has \AR{قز} 107° for \AR{فز} 87°; in \emph{C} someone rounded the minutes, so the codex has 30′ for 33′. \emph{P} agrees very well with \Gr{δ} and \emph{h}; so too does \emph{A} with the year 1211 and with \emph{B} and \emph{C}.}

\TnNote{\TnKey{en-tn-q59}}{\Go{en-row-q59}{59}}{In \Gr{δ}, the codex has \AR{ك} 20′ for \AR{كه} 25′; in \emph{h}, \AR{نح} 58° for \AR{يح} 18°. \Gr{δ} and \emph{h} agree well with \emph{P}. \emph{A} fits the year 1211 exactly; but, strangely, the author derived \emph{B} and \emph{C} by taking \emph{A} as 76°~45′, which would be right for the year 1223.}

\TnNote{\TnKey{en-tn-q60}}{\Go{en-row-q60}{60}}{A repetition of no.~16, where the name is wrong. In \emph{h}, the codex has \AR{نو} 56° for \AR{يو} 16°.}

\TnNote{\TnKey{en-tn-q61}}{\Go{en-row-q61}{61}}{In \emph{h}, the codex has \AR{نه} 55° for \AR{يه} 15°. It is missing from the catalogue because the leaf containing the stars of Argo has been lost; in Ptolemy it is the 31st star of Argo: \Gr{ὁ ὑποκάτω τῶν γ τῆς ἑπομένης ἀσπιδίσκης} «the one below the three of the following little shield». According to Baily, \Gr{ε} Navis or Argûs (Lacaille 830); according to Schjellerup, \Gr{λ} Navis. — \emph{P} should give \Gr{δ} 38°~18.8′, \emph{h} 15°~41.2′; given \emph{P} and \emph{A}, \emph{B} and \emph{C} agree exactly.}

\TnNote{\TnKey{en-tn-q62}}{\Go{en-row-q62}{62}}{In \emph{h}, the codex has \AR{نز} 57° for \AR{يز} 17°. In Ptolemy, the 32nd star of Argo: \Gr{ὁ ἐπὶ τῆς ἀποτομῆς τοῦ καταστρώματος}; according to Baily, Lacaille 864; according to Schjellerup, \Gr{ψ} Navis. — More exactly, \emph{P} should give \Gr{δ} 36°~21.5′, \emph{h} 17°~38.5′; or, given \Gr{δ} and \emph{h}, \emph{P} should be 57°~43.4′. \emph{P}, \emph{A}, \emph{B} and \emph{C} agree very well with one another.}

\TnNote{\TnKey{en-tn-q63}}{\TnPage{185}\Go{en-row-q63}{63}}{In \emph{P}, the codex has \AR{ند} 54′ for \AR{يد} 14′; in \emph{C}, \AR{سز} 307° for \AR{صز} 67°. In Ptolemy, the 35th star of Argo: \Gr{ὑπὸ τὸ κατάστρωμα λαμπρός} «the bright star below the deck»; Baily, \Gr{ζ} Navis (Lac. 737); Schjellerup, \Gr{γ} Navis. — \emph{P}, \emph{A}, \emph{B} and \emph{C} agree very well; but \Gr{δ} and \emph{h} are wrong, for \emph{P} gives \Gr{δ} 40°~8′, \emph{h} 13°~52′.}

\TnNote{\TnKey{en-tn-q64}}{\Go{en-row-q64}{64}}{In \Gr{δ}, the codex has \AR{نب} 52′ for \AR{مب} 42′; in \emph{h}, \AR{ح} 8′ for \AR{ىح} = \AR{يح} 18′; in \emph{P}, \AR{\AbjadZero{}} 0′ for \AR{كه} 25′. With these corrected, everything agrees well. — In Ptolemy, the 36th star of Argo: \Gr{ἐπὶ τῆς κάτω τρόπεως λαμπρός} «the bright star below, on the keel»; Baily, \Gr{η} Navis (Lac. 721); Schjellerup, \Gr{χ} Navis.}

\TnNote{\TnKey{en-tn-q65}}{\Go{en-row-q65}{65}}{In \Gr{δ}, the codex has \AR{ب} 2′ for \AR{ح} 8′; in \emph{A}, \AR{قلب} 132° for \AR{قكب} 122°; with these corrected, everything agrees very well. — In Ptolemy, the 37th star of Argo: \Gr{τῶν ἑπομένων τούτῳ γ ὁ προηγούμενος} «the foremost of the three following this one»; Baily, \emph{q} Navis (Lac. 786); Schjellerup, \Gr{δ} Navis.}

\TnNote{\TnKey{en-tn-q66}}{\Go{en-row-q66}{66}}{In \emph{P}, the codex has \AR{يج} 13′ for \AR{نج} 53′. Everything fits very well. It is missing from the catalogue because of the lost leaf, like nos.~61–65.}

\TnNote{\TnKey{en-tn-q67}}{\Go{en-row-q67}{67}}{Schiaparelli could find no way to emend the elements of this star. Perhaps \Gr{δ} and \emph{A} point rather to the 23rd of the stars of Centaurus in the catalogue (p.~174); but the other numbers do not agree.}

\TnNote{\TnKey{en-tn-q68}}{\Go{en-row-q68}{68}}{In the catalogue it is the 20th star of Centaurus: «in the hollow of the right knee, near the foot» (p.~174). In \Gr{δ}, the codex has \AR{يج} 13° for \AR{نج} 53°. \emph{h} and \Gr{δ} agree very well with each other, as do \emph{P}, \emph{A}, \emph{B} and \emph{C}; but there is a large discrepancy between \Gr{δ} (and \emph{h}) and \emph{P}. The error arose because, in computing \emph{B} and \emph{C}, the author took the diurnal arc for the semidiurnal arc; i.e. he took \emph{P} as 30°~0′ (as in the codex) instead of 15°~0′. \emph{A} does not fit the year 1211. — According to Baily, \Gr{ν} Centauri (Lac. 1070); Schjellerup, \Gr{γ} Crucis.}

\TnNote{\TnKey{en-tn-q69}}{\Go{en-row-q69}{69}}{In \Gr{δ}, the codex has \AR{يو} 16° for \AR{نو} 56° (according to the catalogue, 57°~17′ for 1211). \emph{A} is 4′ greater than the value that would fit the year 1211. According to Baily, \Gr{ζ} Centauri (Lac. 1082); Schjellerup, \Gr{α} Crucis. It is not visible in the city of al-Raqqa. Magnitude as in S. and Pts.; the Greek copies of the Almagest have 4.}

\TnNote{\TnKey{en-tn-q70}}{\Go{en-row-q70}{70}}{In \emph{P}, the codex has \AR{نج} 53′ for \AR{ى} 10′; the error comes from the author, who, in writing 90° − \emph{m} = \emph{P}, read \emph{m} as 45°~7′ instead of 45°~50′ (\AR{ز} for \AR{ن}). But everything agrees very well with \emph{P} 44°~10′, which I accepted. \emph{A} is 6.6′ greater than the value that would fit the year 1211.}

\TnNote{\TnKey{en-tn-q71}}{\Go{en-row-q71}{71}}{In \emph{B}, the codex has \AR{\AbjadZero{}} 0′ for \AR{ل} 30′; in \emph{C}, \AR{قكه} 125° for \AR{فه} 85°. \Gr{δ} differs by − 2′ from what \emph{P} would give. Given \emph{P} and \emph{A} (which, however, differs by + 1°~20′ from the epoch 1211), we can derive \emph{B} and \emph{C} fairly well (true \TnPage{186}values 261°~26.6′, 84°~58.1′). — According to Baily, \Gr{γ} Centauri (Lac. 1185); Schjellerup, \Gr{β} Centauri.}

\TnNote{\TnKey{en-tn-q72}}{\Go{en-row-q72}{72}}{In \emph{h}, the codex has \AR{لو} 36′ for \AR{ىو} = \AR{يو} 16′; in \emph{P}, \AR{يا ند} 11°~54′ for \AR{نا يد} 51°~14′; in \emph{C}, \AR{د} 4′ for \AR{يا} 11′. With these corrected, everything agrees very well; but \emph{A} differs by + 13.1′ from the epoch 1211, so it belongs rather to 1223.}

\TnNote{\TnKey{en-tn-q73}}{\Go{en-row-q73}{73}}{Everything agrees fairly well, but the figures belong to a place in the constellation of Aquarius (longitude 322°~12′ for 1211, or 321°~54′ for the catalogue year 1191; southern latitude 2°~17′) where al-Battānī’s catalogue shows no star.}

\TnNote{\TnKey{en-tn-q74}}{\Go{en-row-q74}{74}}{In \emph{P}, the codex has \AR{قيا نج} 111°~53′ for \AR{فب لج} 82°~33′; in \emph{C}, \AR{سلز} 337° for \AR{سكز} 327°. \Gr{δ} and \emph{h} agree very well with \emph{P}; \emph{A} fits the year 1211 exactly; \emph{B} and \emph{C} are fairly close. — This is the thirteenth star of Aquarius in the catalogue, p.~165.}

\TnNote{\TnKey{en-tn-q75}}{\Go{en-row-q75}{75}}{In \emph{P}, the codex has \AR{قب} 102° for \AR{ف} 80°; in \emph{B}, \AR{سلب ك} 332°~20′ for \AR{سلج لا} 333°~0′\footnote{The codex writes \AR{لا}, «no», for zero here; see \Go{en-nII.271}{p.~271}.}. Everything fits very well; \emph{A} fits the year 1211 exactly. — This is the seventeenth of the stars of Aquarius, p.~165.}

\clearpage\PartTwo\NalPart{not}{Nallino’s notes on the tables}{Nallino\9040\031s notes on the tables}\NalOnly{189}\Nal{191}\setcounter{footnote}{0}\NHead{T01}{On pp. 1–3: the tables of the foreign kings}{On pp. 1\9040\0233: the tables of the foreign kings}

In the title\PrNote{1}{191}{The Arabic text of these tables is in vol. III, pp. 228–31. In the Spanish version these tables are left out, except (f. 29r) the summary of the intervals, which I shall give below, p. 197.} I have kept the reading of the codex; but I think that al-Battānī wrote \AR{تاريخ} for \AR{بتاريخ}, that is, «and from him [begins] the chronology of the Almagest», as we also find it written in al-Bīrūnī, \emph{Chronology}, p. 88 of the text, 101 of the translation. Indeed in the \emph{Almagest} Ptolemy almost always uses the years of the era of Nabonassar.

These tables, carried down to the death of Antoninus by Ptolemy and to the capture of Constantinople by the Turks by an unknown Greek, exist in Greek and in French in the book \emph{Chronologie de Ptolémée: table chronologique des règnes, apparition des étoiles fixes de C. Ptolémée, Théon etc.} [\emph{publiées et}] \emph{traduites par Halma}, Paris 1819, part 2, pp. 3–5. Down to King Diocletian the tables have also been edited excellently by Ideler, \emph{Handbuch der mathematischen und technischen Chronologie}, Berlin 1825–26, vol. I, pp. 111–14; those of the kings of Assyria (the last of whom is Nabonadius) have been illustrated by Eb. Schrader, \emph{Die keilinschriftliche babylonische Königsliste}, in Sitzungsberichte der k. preussischen Akademie der Wissenschaften zu Berlin, 1887, no. XXXI, pp. 579–607.

In Ptolemy and his Greek continuator the kings are divided thus: \emph{of the Assyrians and the Medes}, \Gr{Ἀσσυρίων καὶ Μηδῶν βασιλεῖς}, down to the death of Nabonadius; \emph{of the Persians}, \Gr{Περσῶν βασιλεῖς}, from Cyrus to Alexander of Macedon; \emph{years of the Macedonian kings}, \Gr{ἔτη βασιλέων Μακεδόνων}, from Philip to Cleopatra; \emph{of the Roman kings}, \Gr{Ῥωμαίων βασιλέων}, from Augustus to the end of the fourth year of Constantine; \emph{of the Christian Roman kings}, \Gr{Χριστιανῶν Ῥωμαίων βασιλέων}, from the beginning of the fifth year of Constantine.

The same table as al-Battānī's, carried down to the emperor Basil, is in al-Bīrūnī, \emph{Chronology}, pp. 88–89 and 92–96 of the text, 101 and 103–105 of the translation.

From other sources come the tables of the kings from Augustus to Heraclius in al-Ṭabarī, \emph{Annales}, series I, vol. II, pp. 741–44; \Nal{192}Ibn al-Athīr, \emph{Annales}, Cairo 1301–02 H, vol. I, pp. 139–40 (ed. Tornberg I, pp. 228–230); Ḥamza al-Iṣfahānī, \emph{Annales}, ed. Gottwaldt, pp. 67–69; Abū l-Fidāʾ, \emph{Taʾrīkh}, Constantinople 1286 H, vol. I, pp. 63–69; — and the tables from Augustus to Constantine Porphyrogenitus (d. 959) in Ḥamza, pp. 76–79, and Ibn al-Athīr, I, pp. 141–48 (ed. Tornberg I, pp. 230–42).

I think that al-Battānī's tables of the kings (like the geographical ones) came from a Greek archetype through some \emph{Syro-Christian} version. A Syriac origin is betrayed by «\emph{Bukhtanaṣṣar the third}, who is the conqueror of Jerusalem», for \Gr{Ναβοκολάσσαρος}\PrNote{1}{192}{\Gr{Ναβουχοδονόσωρ} in George Syncellus, ed. G. Dindorf, I, p. 393.}; by \emph{Belshaṣṣar}\PrNote{2}{192}{In Hebrew \emph{Bēlshaṣṣar} \RtoL{\Wd{HE}{בֵּלְשַׁאצַּר}} is the last king of the Chaldaeans (\emph{Bēl-shar-uṣur}), the son of Nabonidus; \emph{Bēlṭĕshaṣṣar} \RtoL{\Wd{HE}{בֵּלְטְשַׁאצַּר}} is the name of Daniel at the royal court of Babylonia. Both are \Gr{Βαλτάσαρ} in the Septuagint and \RtoL{\Wd{SY}{ܒܠܛܫܨܪ}} in the Syriac version of the Bible (which Payne Smith, \emph{Thesaurus Syriacus}, s.v., reads \emph{Bliṭshāṣār} or \emph{Blīṭshāṣār}, while Bar Bahlūl, more rightly, as I. Guidi tells me, reads Belṭshāṣār). The name of the king Belshaṣṣar as al-Battānī gives it is found in Ḥamza, p. 94, and in al-Ṭabarī, series I, vol. I, p. 216, and vol. II, p. 652 (where the editor wrongly accepted \AR{بلتشصر}); through the corruption of the copyists it is \AR{بلتنصر} in Ibn Khaldūn, Būlāq edition 1284 H, vol. II, p. 117. In Ibn al-Athīr it is \AR{بلتاصر}, in Eutychius (\emph{Contextio gemmarum, sive Eutychii Patriarchae Alexandrini Annales ed. Edw. Pocockio}, Oxford 1659, vol. I, p. 257) \AR{بلتاسر}; but perhaps in both \AR{ـتـ} is corrupted from \AR{ـشـ}. After the Syriac form, al-Bīrūnī, loc. cit., and Abū l-Faraj, ed. Ṣālḥānī, Beirut 1890, p. 78, have \AR{بلطشاصر}.} for \Gr{Νηρικασολάσσαρος}\PrNote{3}{192}{\Gr{Νιριγασολάσαρος} and \Gr{Βαλτάσαρ} in Syncellus.}; \emph{Darius the Mede} for \Gr{Ναβονάδιος}; \emph{Akhashwīros} for \Gr{Ξέρξης}; \emph{Arnabā} for (Ptolemy) \Gr{Λάγος}; by the corruption of the name of \emph{Alexander} [Severus] \emph{son of Mammaea}, of which I shall speak on p. 194; and finally by the word \emph{al-ḥanīf}, added to Julian, by which \Gr{Παραβάτης}, «apostate», is rendered. — That \emph{Syriac} writer seems to have flourished under Leo the Isaurian (717–741), since the last of the kings is Theodosius III, who died in 717\footnote{Theodosius III abdicated in 717, when Leo the Isaurian took the throne; it was his reign, not his life, that ended then.}.

There are some small discrepancies from the Greek text. Ptolemy gives the reign of the first Artaxerxes 41 years, al-Battānī and al-Bīrūnī 43, so that the sum down to the death of Ochus is increased by two years. The reigns of Arogus, of Darius son of Arsakh and of Alexander of Macedon make 2 + 4 + 8 = 14 years in Ptolemy; 10 + 6 + 6 = 22 (that is, \AR{ى} 10 for \AR{ٮ} 2, \AR{و} 6 for \AR{د} 4, \AR{و} 6 for \AR{ح} 8) in al-Battānī; 2 + 6 + 8 = 16 in al-Bīrūnī; so the sum of the reigns down to the death of Alexander is 424 in Ptolemy's \emph{Canon}, 434 in al-Battānī, 428 in al-Bīrūnī. Strangely, on p. 231 of the text (vol. II, p. 3 of the translation) and in the Spanish version the interval from Bukhtanaṣṣar to the death of Alexander is given as \AR{تكد}, 424 years, which in the translation I thought should be read \AR{تلد}, 434, on the authority of the table of the kings. — The error disappears in what follows, since a new count begins with Philip (Arrhidaeus), namely the era called after the death of Alexander (see vol. I, pp. 242–43).

After that everything agrees well with \emph{Ptolemy's Canon} down to the death of Antoninus; after him al-Battānī and al-Bīrūnī put Commodus with 32 years, putting together into one the reigns of Marcus Antoninus (19 years) and of Commodus (13). Likewise they fuse into one the reigns of Severus (18) and of Antoninus Caracalla (7); but the sums of the years are plainly not affected by any discrepancy. Again they differ from the \emph{Canon} in the reigns of Philip, Decius and Gallus (6 + 1 + 3 instead of 7 + 1 + 2); but the sum is not changed. They give Diocletian 21 years instead of 20; and there are small discrepancies in the following years, which, however, gradually compensate one another, so that the sums of the years down to the death of Julian the pagan are equal in the Greek and in the Arabs. The Greek gives Constantine Pogonatus (Leontius in al-Battānī) 17 years instead of 16, but Philippicus 2 instead of 3; so the sum down to the death of Theodosius is 1040 in all of them\PrNote{4}{192}{Wrongly 1042 in Halma's edition; the error begins with the sum for Constantius, where the editor wrote 994 for 992.}.

\Nal{193}But although al-Battānī's order of the \emph{\textbf{numbers}} agrees with the Greek and with al-Bīrūnī, there is a confusion in some \emph{\textbf{names}} in the Escorial codex, which I did not wish to remove. For in al-Battānī the names (not the numbers) of the Second Interregnum and of Mesesimordacus, and of Theodosius the Great and Valens, are interchanged; moreover, after the two Constantines who follow Heraclius, the Greek and al-Bīrūnī give the names of the kings in this order: Constantine Pogonatus for Leontius, the later Justinian for Tiberius, Leontius for Justinian, Tiberius for Philippicus I, Justinian for Constantine, Philippicus, Anastasius, Theodosius. Besides, in the Escorial codex these names are so corrupt that doubt not seldom arises in reading them; so I would not dare to affirm that all these interchanges of names come from al-Battānī.

It remains for me to deal with some of the names.

\emph{Darius the Mede}, i.e. Nabonadius, is in the text Darius \emph{al-ādharī}, or «from the province of Ādharbayjān»; in the geographical table too, vol. II, p. 35, no. 69, this region is held to answer to Ptolemy's \emph{Media}. In the Syriac archetype there was doubtless \emph{mādāyā} \RtoL{\Wd{SY}{ܡܕܝܐ}}, which al-Bīrūnī, \emph{Chronology}, p. 89 of the text, 101 of the translation, has kept: «Darius (\AR{دريوس}) \emph{al-Mādāy} the first». In al-Ṭabarī, \emph{Annales}, series I, vol. II, pp. 649 and 652, there occurs Darius (\AR{داريوش}) \emph{al-Mādhawī}, which in both places is said to be a relative name from an ancestor of his called Mādhī; in Eutychius, vol. I, p. 257, «Darius … \emph{al-Mādī}, that is, of the progeny of Mādānī», \AR{داريوش بن امرير المادي اعني من ولد ماداني}; in Abū l-Faraj, ed. Ṣālḥānī, pp. 78 and 80, Darius (\AR{داريوش}) \emph{al-Mādī}, and in his Syriac Chronicle \emph{Mādāyā}. — From another source, a Persian one, al-Bīrūnī elsewhere, \emph{Chronology}, p. 111 of the text, 115 of the translation, has \emph{Dārā al-Māhī}, that is, from the region of Māh, which is the more recent Persian form of the very ancient name \emph{Māda} (Media). — In the Arabic text I accepted \AR{داريوس}, as the codex has it, which agrees very well with the Greek \Gr{Δαρεῖος}; but I hardly doubt that al-Battānī found \AR{داريوش} \emph{Dārīwash} in his source, as almost all the Arab historians have it, after the Syriac and Hebrew form \emph{Dāryāwesh} (in the Persian cuneiform inscriptions \emph{Dārayawaush}, in the Babylonian \emph{Dāriyāmush}).

\emph{Arogus} is \AR{غيرون} in the text and \AR{ڡٮرون} in al-Bīrūnī, \emph{Chronology}, p. 89 of the text, 101 of the translation; these hardly seem to have arisen from the \Gr{Ἀρωγός} of \emph{Ptolemy's Canon}, or from \Gr{Ἄρσης} (variants \Gr{Ἄρσις, Ναρσῆς, Ὀάρσης}), as others call that king. He was the son of Artaxerxes III (Ochus); so from \Gr{Ἄρσις Ὤχου}\PrNote{1}{193}{As in \emph{Eusebii Chronicorum canonum libri duo edd. A. Maius et Ioh. Zohrabus}, Milan 1818, p. 107. — In Syncellus \Gr{Ναρσῆς Ὤχου ἀδελφός}.} \emph{Arsisochus} has sometimes been made up. In Eutychius, vol. I, p. 266, al-Khāzinī, f. 106v, Abū l-Faraj, p. 89, and al-Bīrūnī himself, \emph{Chronology}, p. 111 of the text, 115 of the translation (but from another source), \emph{Arsīs}.

\emph{Darius} [\emph{son}] \emph{of Arsakh} (\AR{ارسخ}) is \emph{Darius the third} in \emph{Ptolemy's Canon}. The Arabs mostly call him, after a Persian source, \emph{Dārā son of Dārā}. Al-Bīrūnī, however (\emph{Chronology}, p. 89 of the text, 101 of the translation), has \emph{Darius son of Arsīkh} (\AR{ارسيخ}), and in his unpublished \emph{Masʿūdic Canon} (as Sachau attests in the notes to the translation of the \emph{Chronology}, p. 400) \emph{Darius son of Arsaq}, \AR{ارسق}; Abū l-Faraj, ed. Ṣālḥānī, p. 91, \emph{Darius son of Arshak}, \AR{ارشك}, as in his \emph{Syriac Chronicle}, ed. Bruns and Kirsch, Leipzig 1789, p. 38 of the text, 36 of the translation (\RtoL{\Wd{SY}{ܕܪܝܘܫ} \Wd{SY}{ܒܪ} \Wd{SY}{ܐܪܫܟ}}). — Quite wrongly Eutychius, I, 266, has \emph{Darius son of Arsīs}; and the Ethiopic redaction of the history of the Arab Elmacinus (al-Makīn) \emph{Dārā son of Arsēs}, {\Wd{ET}{ዳራ፡} \Wd{ET}{ወልደ፡} \Wd{ET}{አርሴስ፡}}\PrNote{2}{193}{In L. Goldschmidt, \emph{Die abessinischen Handschriften der Stadtbibliothek zu Frankfurt am Main}, Berlin 1897, no. 21, p. 75.}. — In al-Masʿūdī, \emph{Prairies} II, p. 100, the name \AR{دارو اليسع} occurs, which J. \Nal{194}Marquart\PrNote{3}{193}{\emph{Die Assyriaka des Ktesias}, in Philologus, 6th Supplementband, 2nd half, Göttingen 1893, p. 653, note 634.}, by a not improbable conjecture, thinks is al-Bīrūnī's \emph{Darius son of Arsīkh} and answers to the Greek \Gr{Δαρεῖος Ἀρσάμου}; for \Gr{Ἀρσάμης} (Persian \emph{Arshāma}) was the grandfather of Darius III. If this is so, the error in the Syriac writing is explained, since from \RtoL{\Wd{SY}{ܐܪܣܡ}} \emph{Arsam} there easily arise \RtoL{\Wd{SY}{ܐܪܣܟ}} \emph{Arsak} and \RtoL{\Wd{SY}{ܐܪܣܚ}} \emph{Arṡaḥ} (\emph{Arsakh}).

\emph{Philip the father of Dhū l-Qarnayn}, in place of Philip \emph{Arrhidaeus}, who was the brother of Alexander the Great by the same mother\footnote{Philip Arrhidaeus was Alexander's half-brother on the father's side, the son of Philip II and Philinna of Larissa; Alexander's mother was Olympias.}. An error not infrequent among the Arabs; see vol. I, p. 243. — On the name Dhū l-Qarnayn, vol. I, p. LXXIV.

\emph{Alexander the founder} is in \emph{Ptolemy's Canon} \Gr{Ἀλέξανδρος ἄλλος}. Just as in the line before he had confused Philip Arrhidaeus with the Macedonian, so now al-Battānī, or his source, calls the other Alexander by the name of the Founder (\emph{al-bannāʾ}), which, as al-Bīrūnī rightly has it\PrNote{1}{194}{\emph{Chronology}, 92 (left out in the translation, p. 103), and 28 of the text (32 of the translation). — Whence al-Maqrīzī, \emph{al-Mawāʿiẓ wa-l-iʿtibār}, Būlāq 1270 H, I, 260, l. 5 from the bottom: \AR{الاسكندر البناء المقدوني}, «Alexander the founder, the Macedonian».}, belongs to Alexander the Great. For he is called \Gr{ὁ κτίστης}, «the founder [of Alexandria]», in the \emph{Handy Tables} of Ptolemy (ed. Halma, p. 2) and of Theon (ed. Halma, vol. I, p. 27). — The same confusion is found in Kūshyār al-Jīlī (Ideler, \emph{Handbuch der mathematischen und technischen Chronologie}, II, 626) and in Ḥājjī Khalīfa, ed. Flügel, III, 470, no. 6471, who says that Theon «in his astronomical work called the Canon, derived from those observations, used the era of Philip the Roman, the Founder, the brother of Dhū l-Qarnayn» (\AR{استعمل في زيجه المسمّى بالقانون المحصول من الرصد المذكور تاريخ فيلبس الرومي البناء اخي ذي القرنين}). J. Lippert, who mentions this passage in \emph{Studien auf dem Gebiete der griechisch-arabischen Uebersetzungslitteratur}, Braunschweig 1894, p. 41, note 2, rightly says that this «Philip the founder» is corrupted from some Greek text \Gr{Φίλιππος ὁ μετ’ Ἀλέξανδρον τὸν κτίστην}, «Philip who [came] after Alexander the founder».

\emph{Ptolemy the Hare}. It would have been better to write «Ptolemy \emph{Arnabā}», as in the Escorial codex (\AR{اربيا}, read \AR{ارنبا}). In editing the text, vol. III, p. 229, I thought that \AR{ارنب} \emph{arnab}, that is, «hare», should be put by emendation; hardly rightly, for if the author had meant «hare» he would have put the article \emph{al-} before the word \emph{arnab}. Likewise «Ptolemy son of \emph{Arnabā}» in al-Bīrūnī, \emph{Chronology}, p. 92 of the text. For his father was called in Greek \Gr{Λάγος}, «hare»; this name, very well rendered \emph{arnĕbā} by the Syriac translator, was taken for a Greek word by al-Battānī and al-Bīrūnī (or rather by the Arabic source of both). Rightly other Arabs have \emph{al-arnab}, as Ḥamza, p. 66 of the text, «Ptolemy son of the Hare»; Eutychius, I, 298, «Ptolemy, who is surnamed the hare» (\AR{بطليموس ويلقّب الارنب}); al-Khāzinī, f. 117r, «Ptolemy \AR{منثوس} (?) son of Lūghūs the Hare»; Abū l-Faraj, p. 98, «Ptolemy son of Lāghūs, that is, son of the Hare». — Sometimes \AR{الارنب} \emph{al-arnab} is corrupted into \AR{الاريب} \emph{al-arīb}, «intelligent, clever, astute»; see de Goeje's note on al-Masʿūdī, \emph{al-Tanbīh}, p. 114 (the passage of the book \emph{Mafātīḥ} cited there is now on p. 113 of van Vloten's edition: \AR{بطليموس الاريب بن اديب}).\footnote{Nallino's Addenda et emendanda (Part II, p. XXIX) add that Ibn al-Athīr, Cairo edition, I, 126, calls Ptolemy Lagus \emph{Baṭlīmūs ibn Lāghūs}, and Abū l-Fidāʾ, \emph{Annales}, Constantinople edition, I, 62 (= \emph{Historia anteislamica}, ed. Fleischer, p. 104), «\emph{Baṭlamyūs Sūtīr} (\Gr{σωτήρ}; the editions have \AR{سشون}) \emph{ibn Lāghūs}, who was also called \emph{al-Manṭiqī}».}

\emph{Ptolemy Cleopatra}. Sometimes taken for a man; see what al-Bīrūnī says, \emph{Chronology}, p. 92 of the text, 103 of the translation.

\emph{Alexander son of Mammaea}, \Gr{Ἀλέξανδρος Μαμαίας}, or Alexander Severus, is in the Escorial codex \emph{Aleksandros Brnmā} (\AR{برنما}), in the codices of al-Bīrūnī, \emph{Chronology}, p. 94 of the text, \emph{Aleksandros Bzymā} (\AR{بزيما}), which shows a Syriac origin. For the first Arabic translator of this table took the Syriac \RtoL{\Wd{SY}{ܒܰܪ} \Wd{SY}{ܡܳܡܳܐ}} \emph{bar Māmā}, «son of Mammaea», for a single word, a surname of Alexander; so he wrote \AR{برمما} \emph{Barmamā}, which the copyists afterwards corrupted in various ways. — The genuine Syriac form of the name \Gr{Μαμαία} is \RtoL{\Wd{SY}{ܡܡܐ}} \emph{Māmā}, in Phoenician inscriptions \RtoL{\Wd{HE}{ממה}}, in Palmyrene \RtoL{\Wd{HE}{ממי}} (see Nöldeke, \emph{Beiträge zur semitischen Sprachwissenschaft}, Strassburg 1904, p. 94); \Nal{195}so Abū l-Faraj, ed. Ṣālḥānī, p. 126, very rightly took from Syriac sources «\emph{Aleksandrūs}, whose mother's name was \emph{Māmā}». — The Arab tradition that comes from the \emph{Greek}, however, keeps the Greek genitive \Gr{Μαμαίας}, which it took for a surname of Alexander; so al-Masʿūdī, \emph{Prairies} II, 306, \emph{al-Iskandar Māmayās}; al-Masʿūdī, \emph{al-Tanbīh}, p. 133, «\emph{al-Ikṣandros} (\AR{الاكصندرس}), and he is surnamed \emph{Māmayās}», as Ibn al-Athīr too, Cairo edition, vol. I, p. 143 (wrongly printed 145), has in his second catalogue of the kings.\footnote{Nallino's Addenda et emendanda (Part II, p. XXIX) add, on the vowels of the name \emph{Māmā}: Payne-Smith in his \emph{Thesaurus} gives it short vowels (\RtoL{\Wd{SY}{ܡܰܡܰܐ}}), apparently following Assemani's choice, for the texts he quotes have no vowels; the passage he cites from Bar ʿAlī Nallino does not find in G. Hoffmann's edition. M. Lidzbarski, \emph{Ephemeris für semitische Epigraphik}, vol. I, 1900–01, pp. 76 and 96, also has the short vowels (\RtoL{\Wd{SY}{ܡܰܡܰܐ}} and \RtoL{\Wd{SY}{ܡܰܡܰܐܝܰܐ}}), plainly relying on Payne-Smith. Nallino put the \emph{long} vowels, which are not only given by that most expert judge Abū l-Faraj, or Barhebraeus (in the Arabic passage cited on p. 195, ll. 1–2, and in the \emph{Syriac Chronicle}, ed. Bruns and Kirsch, p. 60 of the text, 57 of the translation: \RtoL{\Wd{SY}{ܐܠܟܣܢܕܪܘܣ} \Wd{SY}{ܩܣܪ} \Wd{SY}{ܒܪ} \Wd{SY}{ܡܐܡܐ}}), but are also required by the genuine tradition kept in the Arabic proper names \emph{Māmāy} and \emph{Māmāya} (see also M. Hartmann, Deutsche Litteraturzeitung, 1901, no. 17, cols. 1046–47).}

\emph{Decius}. In the \emph{Canon} \Gr{Δέκιος}, and in the \emph{historical} writers of the Arabs \emph{Dāqiyūs, Daqyūs, Dīqiyūs}. But al-Battānī has \emph{Dāqiyānūs}, as this king is always called in the \emph{Arabic-Muslim} redactions of the fabulous story of «the people of the cave» (\emph{ahl al-kahf}), that is, of the Seven Sleepers of Ephesus: \emph{Deqyānūs} in al-Ḥasan al-Qummī al-Naysābūrī, \emph{Tafsīr} (in the margin of al-Ṭabarī's \emph{tafsīr}), vol. XV, p. 114; al-Thaʿlabī, \emph{ʿArāʾis al-majālis}, Cairo 1297 H, pp. 369 ff.; al-Zamakhsharī, \emph{al-Kashshāf}, Cairo 1307 H, vol. I, p. 567; al-Bayḍāwī, ed. Fleischer, vol. I, pp. 559 f.; al-Damīrī, \emph{Ḥayāt al-ḥayawān}, Cairo 1311 H, vol. II, pp. 240–45 (s.v. \AR{كلب}); [Pseudo-] Ibn Iyās, \emph{Badāʾiʿ al-zuhūr}, Cairo 1310 H, pp. 182–85, etc. — Al-Ṭabarī in the \emph{Annales}, series I, vol. II, p. 778 (where he deals with the Seven Sleepers), and in his great \emph{Commentary} on the Qurʾān, vol. XV, pp. 123–26, 128, 134–38, has \emph{Daqīnūs}, \AR{دقينوس}. The name survives in the village \emph{Shahr-i Daqyānūs}, «city of Decianus», where the ruins of the city of Jīruft are (see the geographical tables, no. 255). — Strangely, the lexicon called \emph{Qāmūs} and its commentary \emph{Tāj al-ʿarūs}, 2nd edition, vol. IV, p. 152, distinguish \emph{Daqyūs} from \emph{Daqyānūs}: (\AR{دقيوس بالفتح}) \AR{اسم} (\AR{ملك}) \AR{اعجمي} (\AR{اتخذ مسجدًا على اصحاب الكهف}) \AR{زاد الصاغاني} (\AR{ودقيانوس}) \AR{اسم} (\AR{ملك هربوا منه}) \AR{وقصتهم مذكورة}. — In Syriac writings \RtoL{\Wd{SY}{ܕܩܝܘܣ}} or \RtoL{\Wd{SY}{ܕܩܝܣ}} \emph{Deqyūs}; whence \emph{Daqyūs} in the \emph{Arabic-Christian} story of the Seven Sleepers in I. Guidi, \emph{Testi orientali inediti sopra i Sette Dormienti di Efeso}, in Memorie dell'Accademia dei Lincei, Classe di scienze morali, series III, vol. XII, 1884, p. 391, note 1; but \emph{Deqyānūs} in another \emph{Arabic-Christian} story in Guidi, p. 301. In the \emph{Arabic-Coptic Synaxarium} of the Jacobites \emph{Dākiyūs} (Guidi, p. 426), from a Greek source, with which agrees the Ethiopic {\Wd{ET}{ዳክዮስ፡}} \emph{Dākyōs}, which always occurs in the books written under Zarʾa Yāʿqōb (1434–1468) (in Guidi, pp. 406–19 and 429), or {\Wd{ET}{ዳኬዎስ፡}} \emph{Dākēwōs} of the Ethiopic Synaxarium (in Guidi, p. 427). — I think that the form \emph{Dāqiyānūs}, or \emph{Deqyānūs}, or \emph{Daqīnūs}, arose from the Syriac writing, through \RtoL{\Wd{SY}{ܕܩܝܘܣ}} wrongly read \RtoL{\Wd{SY}{ܕܩܝܢܘܣ}}\PrNote{1}{195}{See M. J. de Goeje's opinion: «Daarentegen hebben de Arabische, naar mijne meening uit oude Syrische bronnen afkomstige, berichten Dakianus» («The Arabic reports, on the other hand, which in my opinion come from old Syriac sources, have Dakianus») (\emph{De legende der Zevenslapers van Efeze}, in Verslagen en Mededeelingen der kon. Akademie van Wetenschappen, Afdeeling Letterkunde, 4th series, part III, Amsterdam 1900, p. 12).}.\footnote{Nallino's Addenda et emendanda (Part II, pp. XXIX–XXX) add that the genuine form \emph{Daqyūs} survives in medieval traditions about some towns of north-western Africa that are said to have been built by the emperor Decius or once inhabited by the Seven Sleepers (R. Basset, \emph{Notes de lexicographie berbère: le dialecte des Beni Menacer}, in Journal Asiatique, 8th series, vol. IV, 1884, pp. 523–24, note; A. Mouliéras, \emph{Le Maroc inconnu}, Oran–Paris 1895–99, vol. I, p. 89, on the town of Bādis, or Velez de la Gomera); see al-ʿAyyāshī, \emph{Riḥla}, Fez 1316 H, vol. I, p. 92, on the town of Lebda (Leptis Magna), and II, 406–07, on the town of Daqyūs. That town is \emph{Taqiyūs} in the older Arab writers (al-Yaʿqūbī, al-Muqaddasī, Yāqūt, the author of \emph{al-Bayān al-mughrib}, al-Idrīsī, Ibn Khaldūn; but \emph{Daqyūs} in ʿAbd al-Wāḥid al-Marrākushī), and \emph{Taqyūs} in al-Shammākhī (d. 928 H, 1522), \emph{Kitāb al-siyar}, [Cairo 1301], p. 386, l. 9; today it is \emph{Daqāsh}, or, as it is commonly pronounced, \emph{Dgāsh} (\emph{Deguèche} on French maps), about 2 km from the northern shore of the Shaṭṭ al-Jerīd, 11 km north-east of the town of Tūzer and 8 km east-south-east of al-Ḥāmma; the modern form of the name already occurs in al-Dimashqī, whose editor, not recognizing the place, wrongly printed \AR{دقاس} in the text, p. 238, and «Deqàs» in the translation, p. 337. A tribe called Daqyūs still lives with the tribe of the Benī Mnāṣer near Shershāl (Cherchel); and Daqyūs survives in Algeria as a man's name («Dekious \AR{دقيوس}», in the \emph{Vocabulaire destiné à fixer la transcription en français des noms des indigènes}, Algiers 1891, p. 118). Al-ʿAyyāshī died in the month of Dhū l-Qaʿda 1090 H (December 1679).}

\emph{Julian} «\emph{the pagan}» (pp. 2 and 3). In Arabic \emph{al-ḥanīf}, in the same sense as the Syriac word \emph{ḥanpā}; in the Greek \Gr{παραβάτης}, «apostate». On this meaning of the word \emph{ḥanīf} see de Goeje's Glossary to al-Masʿūdī, \emph{al-Tanbīh}, pp. XVII–XVIII.\footnote{In the Qurʾān Abraham is a \emph{ḥanīf}, one who turned to God alone (3:67). Al-Bīrūnī reports that the books called the people of Ḥarrān \emph{ḥunafāʾ} (\emph{Chronology}, tr. Sachau, p. 188, where the word is translated “Heathens”). The English of the tables keeps the word.}

\emph{Heraclius} (\emph{Hiraqlis} and \emph{Hiraql}) «\emph{the wise}» (pp. 2 and 3). In the codex \AR{صاحب العرب} \emph{ṣāḥib al-ʿarab}, «lord of the Arabs», which I kept in vol. III, pp. 230 and 231, though I could in no way explain it; likewise the Spanish version, to be quoted a little below: «Hercules \emph{el de los Alaraues}» («Hercules, the one of the Arabs»). I think one should read \AR{صاحب العرف} \emph{ṣāḥib al-ʿirf}, «lord of knowledge, endowed with knowledge»\footnote{The emendanda to Part III, in Part II, p. XXXI, adopt this reading.}; in the Maghribi script the letter \AR{ف} has its dot below, so that it is very easily confused with \AR{ب}. My conjecture rests on al-Bīrūnī, \emph{Chronology}, p. 96 of the text, 105 of the translation, where there is \emph{Hiraqlis al-ḥakīm}, «Heraclius the wise». Why he was so called I do not well understand; in the Greek there is only \Gr{Ἡράκλειος}. Perhaps because the emperor Heraclius wrote on astronomical matters; I have mentioned a chronological fragment of his in vol. I, pp. 244–45. In 618 he composed a splendid exposition of Ptolemy's Handy Tables, in which he taught the computations of the sun, the moon and the five planets, as appears from Iac. \Nal{196}Morelli, \emph{Bibliotheca manuscripta Graeca et Latina}, Bassano 1802, pp. 205–06 and 209; see also the fragment on the mathematical art by the philosopher Stephanus (first half of the eighth century), published in the \emph{Catalogus codicum astrologorum Graecorum}, fasc. II, Brussels 1900, p. 182: \Gr{Ὅ τε γὰρ Πτολομαῖος} [sic] \Gr{τοῖς ἀπὸ τοῦ Ναβουχοδόνοσορ ἔτεσιν ἐχρήσατο καὶ μησὶν Αἰγυπτιακοῖς, ὁ δέ γε Θέων καὶ Ἡράκλειος καὶ ὁ Ἀμμώνιος τοῖς τοῦ Φιλίππου καὶ μησὶν Αἰγυπτιακοῖς} («for Ptolemy used the years from Nebuchadnezzar and the Egyptian months, but Theon, Heraclius and Ammonius those of Philip and the Egyptian months»). — Aḥmad ibn ʿAbd al-Ḥalīm Ibn Taymiyya, in the book \emph{Takhjīl ahl al-Injīl}, «the shaming of the followers of the Gospel»\PrNote{1}{196}{In L. Marraccius, \emph{Alcorani textus universus}, Padua 1698, vol. I (Prodromus ad refutationem Alcorani), part I, p. 44. — That Heraclius revered Muḥammad as a true Prophet is also stated by the same Ibn Taymiyya, \emph{al-Risāla al-qubruṣiyya}, Cairo 1319 H, p. 15. — The author died at first dawn (\emph{saḥar}) of Monday, 20 Dhū l-Qaʿda 728, that is, in the last part of the night between Sunday the 25th and Monday the 26th of September 1328 (Brockelmann's «Dienstag 22. Dū ’lqa‘da = 29 Sept.», II, p. 101, is false, and is repeated from Schreiner, ZDMG, LII, 1898, p. 562; false also is «at first dawn of Monday 10 Dhū l-Qaʿda» in Ibn al-Ālūsī, \emph{Jalāʾ al-ʿaynayn}, Būlāq 1298 H, p. 9, whence it passed into the biography placed before Ibn Taymiyya's book \emph{al-Wāsiṭa bayn al-khalq wa-l-ḥaqq}, Cairo 1318 H, p. 8).}, states that the emperor Heraclius was an eminent astrologer and knew from the motions of the stars of the coming of «the King of circumcision», namely Muḥammad; but according to older Arabic traditions\PrNote{2}{196}{\emph{Kitāb al-Aghānī}, vol. VI, p. 94; al-Ṭabarī, \emph{Annales}, series I, vol. III, pp. 1561 f.} Heraclius had seen him in a dream\footnote{Nallino's Addenda et emendanda (Part II, p. XXX) add that the fabulous story of Heraclius and his dream, which Marraccius quotes, also occurs in another work of the same Ibn Taymiyya, published very recently: \emph{al-Jawāb al-ṣaḥīḥ li-man baddal dīn al-Masīḥ}, Cairo 1323 H (1905), vol. I, pp. 97–98.}. Others relate that Heraclius, on receiving the Prophet's letter, at first wished to convert himself and his people to the new religion, but that the threats of the nobles and of the people made such a plan vain\PrNote{3}{196}{\emph{Aghānī} VI, pp. 94–96 (see XV, p. 58, ll. 14–15); al-Ṭabarī, loc. cit., pp. 1562–68; Ibn Saʿd in Wellhausen, \emph{Skizzen}, vol. IV (Berlin 1899), p. 2 of the text, 98 of the translation; al-Wāqidī, transl. Wellhausen, p. 329; Ibn al-Athīr, Cairo 1301–02, vol. II, pp. 101–02 (ed. Tornberg II, pp. 162–63); al-Bukhārī, Būlāq 1289 H, vol. I, pp. 3–5; II, pp. 130–31 (\emph{jihād}); III, pp. 93–94 (\emph{tafsīr}, on Qurʾān III, 57).}. — A council of philosophers at the court of King Heraclius (\emph{Hiraql}), and their opinions on music, are mentioned on the authority of \AR{امٮوس} (Ammonius?) by al-Kindī (ninth century) in an unpublished little book on music, treatise II, ch. IV, in Steinschneider on Baldi, p. 437 (extract 12, with additions). — Finally, some confusion with the mythical \emph{Hiraql} (Heraclius or Hercules) is not to be thought impossible\footnote{Nallino's Addenda et emendanda (Part II, p. XXX) now hold it certain that the emperor Heraclius was confused with the mythical Hercules. A Syriac text of the eighth century, which I. Guidi supplied to Nallino (P. Lagarde, \emph{Analecta Syriaca}, Leipzig 1858, p. 201, l. 23), tells how «Hercules the wise man» (\emph{heraqlīs gabrā ḥkīmā}) found purple. An Arabic story of the \emph{Sibyl}, daughter of Hercules or Heraclius, has been translated into French by R. Basset, \emph{Les apocryphes éthiopiens}, fasc. X (Paris 1900), pp. 41 ff., who also translated the Ethiopic redaction, ibid., pp. 27–40 («Sabēllā, daughter of Ḥĕrqāl, {\Wd{ET}{ሰቤላ} \Wd{ET}{፡} \Wd{ET}{ወለተ} \Wd{ET}{፡} \Wd{ET}{ሕርቃል}}, head of the wise men of the city of Ēfēson»). Strangely, al-Shahrastānī uses \emph{Hiraql al-ḥakīm} for the philosopher \emph{Heraclitus}, whose doctrines he sets out (ed. Cureton, pp. 296–97; Haarbrücker's translation, II, 137–38; Cairo edition 1317–21 H, vol. III, pp. 15–16, in the margin of Ibn Ḥazm).}, whom Ibn al-Qifṭī (in Flügel's notes to the \emph{Fihrist}, vol. II, p. 125) calls «a Babylonian sage (\emph{ḥakīm}), one of the seven sages» who once presided over the seven temples of Babylon. To this Hiraql al-Nadīm, \emph{al-Fihrist}, pp. 270 and 285, ascribes a book \emph{al-Dawāyir wa-l-dawālīb}, «on wheels [of every kind] and water-wheels»\PrNote{4}{196}{I have rendered \emph{dawāyir} «wheels of every kind»; see \emph{Le livre des appareils pneumatiques et des machines hydrauliques de Philon de Byzance édité d'après les versions arabes et traduit par Carra de Vaux}, in Notices et extraits des mss. de la Bibliothèque Nationale, vol. XXXVIII, Paris 1902, pp. 29, 30, 231.}; to him or to another Hiraql a large book on \emph{alchemy} is ascribed by al-Nadīm himself, p. 353, l. 24, and p. 354, l. 27, and by Ḥājjī Khalīfa, ed. Flügel, vol. V, p. 171 (see also Steinschneider, \emph{Die arabischen Uebersetzungen aus dem Griechischen}, in the Zeitschrift der deutschen morgenländischen Gesellschaft, vol. L, 1896, p. 362, where the writer on alchemy is said, on what ground I do not know, to be the emperor Heraclius himself). — In the Bibliothèque Nationale in Paris an Arabic codex of the thirteenth century is kept, which the printed Catalogue (no. 178, 3) describes thus: «Comment Sibylle (\AR{سبلا}) fille de Héraclius (\AR{هرقل}), chef des philosophes, expliqua le songe que cent hommes eurent, la même nuit, dans la ville de Rome, sous le règne d’Auguste César» («How Sibyl, daughter of Heraclius, chief of the philosophers, explained the dream that a hundred men had on the same night in the city of Rome, under the reign of Augustus Caesar»). — The mythical Hercules is the one whose picture occurs in a Greek codex of Bologna with the inscription \Gr{Ἀστρονόμος ὁ Ἱρακλῇς} (\emph{Catalogus codicum astrologorum Graecorum}, fasc. IV, 1903, p. 45); see Bouché-Leclercq, \emph{L'astrologie grecque}, p. 577: «C’est bien l’Hercules de Tyr que Nonnus appelle \Gr{ἀστροχίτων} (XL, 408, 579), \Gr{πρόμος ἄστρων} (ibid. 567). \Nal{197}Cet Hercule fait un cours d’histoire à Bacchus et lui fait cadeau de sa robe constellée, le vêtement légendaire des astrologues»\footnote{The print has «la vêtement».} («It is indeed the Hercules of Tyre whom Nonnus calls \Gr{ἀστροχίτων}, star-clad (XL, 408, 579), and \Gr{πρόμος ἄστρων}, leader of the stars (ibid. 567). This Hercules gives Bacchus a course of history and makes him a present of his starry robe, the legendary garment of the astrologers»).

I shall now give the summary of the intervals according to the \emph{Spanish} version (f. 29r): «Lo que a entre Nabuchodonosor el primero fata la muerte de Alexandro el primero .CCCC. et .XXIIII.\PrNote{1}{197}{He reads \AR{تكد}, as in the Escorial codex; see above, p. 192.} annos egipcianos. ⸿ Et depues [sic] regno Phelippo padre de Alexandre el Macedonio. et ouo entrel. et entrel començamiento del regnado de Augusto el primero cesar .CC. et .LXIIII.\PrNote{2}{197}{He wrongly reads \AR{رصد} for \AR{رضد}, 294.} annos. ⸿ Et desde que regno Cesar Augusto el romano. fata el començamiento del regno de Dioclecianos el xristiano .CCC. et .XIII. annos. ⸿ Et desde que regno Dioclecianos fata el començamiento del regno de Bolianoz\PrNote{3}{197}{He reads \AR{بليانس}, as the Escorial codex has it on this page, for \AR{يليانس} (Escorial codex, f. 155r, \AR{بوليانس}); he leaves out \emph{al-ḥanīf}, «the pagan».} .LXXVII. annos. ⸿ Et despues mataron\PrNote{4}{197}{He reads \AR{قتل}, «was killed», for \AR{ملك}, «reigned».} a Bolianoz. et tornosse el regno a los xristianos assi como fue.\PrNote{5}{197}{He plainly could not interpret the corrupt text; afterwards he left out an interval of two years.} Et fue del començamiento del regno de Dioclecianos. fata el comienço que regno Hercules el de los Alaraues .CCC. et .XXVI.\PrNote{6}{197}{He reads \AR{سكو}, as the Escorial codex does.} annos. ⸿ Et desi regnaron los Alaraues del començamiento de la alhigera. fata que regno Mauya que fue de fiios de Vmaya. depues [sic] de la muerte de Ahly aben Abitali\PrNote{7}{197}{That is, ʿAlī ibn Abī Ṭālib; the clause is missing in the Escorial codex.} .XXXIX. annos. et finco el regnado en los fijos de Vmaya. fata que se torno a los fijos de Alahbez a complimiento de .C. et .XXVII. annos de la alhigera» («What lies between Nebuchadnezzar the first and the death of Alexander the first is 424 Egyptian years. And afterwards Philip, the father of Alexander the Macedonian, reigned, and there were between him and the beginning of the reign of Augustus, the first Caesar, 264 years. And from the reign of Caesar Augustus the Roman to the beginning of the reign of Diocletian the Christian, 313 years. And from the reign of Diocletian to the beginning of the reign of Bolianoz, 77 years. And afterwards they killed Bolianoz, and the kingdom returned to the Christians as it had been. And from the beginning of the reign of Diocletian to the beginning of the reign of Hercules, the one of the Arabs, there were 326 years. And then the Arabs reigned from the beginning of the Hijra until Muʿāwiya, who was of the sons of Umayya, reigned after the death of ʿAlī ibn Abī Ṭālib, 39 years; and the kingdom remained with the sons of Umayya until it passed to the sons of al-ʿAbbās at the completion of 127 years of the Hijra»).

\setcounter{footnote}{0}\NHead{T02}{On pp. 4–6: the table of the caliphs}{On pp. 4\9040\0236: the table of the caliphs}

The same table\PrNote{8}{197}{The Arabic text is in vol. III, pp. 231–34. In the Spanish version they are left out.}, carried down to the death of al-Muṭīʿ (336 H), is in al-Masʿūdī, \emph{Prairies}, vol. IX, pp. 38–49, who acknowledges that he followed al-Battānī above all; the same, carried down to the death of al-Muktafī (334 H), but with the sums of the years left out and not without errors, is also in Ḥamza, pp. 156–58 of the text. It is worth quoting some things from al-Masʿūdī, loc. cit., pp. 38–39: «In an earlier part of this book we had already set up a special chapter for the chronology of the kings … down to this time, derived from computation and from what is told in the books of biographies and histories and of those who have devoted themselves to the history of the caliphs and kings. But in that place we had not set out what the astronomers (\emph{aṣḥāb al-nujūm}) tell in the astronomical works (\emph{fī kutub al-zījāt}), relying on their own reckoning of the times. In this chapter, then, we shall record everything that they have laid down in the astronomical works from the Hijra to our time, so that the usefulness of the book may be increased and the discrepancy between the historians and the writers on heavenly things may be known». Then, pp. 48–49: «Between this and the chronology of the historians and biographers there is a discrepancy (\emph{tafāwut}) because of the increments (\emph{ziyādāt}) of months and days. In setting out the chronology from the Hijra to this time we have used what we found in the astronomical works; for those who devote themselves to this [heavenly] art keep those times accurately (\emph{yurāʿūn}) and attain a knowledge of them most exactly defined (\emph{ʿalā l-taḥdīd}). What we have reported we have taken from the astronomical work of Abū ʿAbd Allāh Muḥammad ibn Jābir al-Battānī\PrNote{9}{197}{In the edition \AR{البناني}, so that the French translation has \emph{Bennani}.} and from other astronomical works». — On the chronological tables see also al-Masʿūdī, \emph{al-Tanbīh}, p. 329.

\Nal{198}The years and months of this table are lunar, according to the Muslim calendar. Of the Hijra fixed on a Thursday I shall speak in the note on the table of p. 7.

The name «\emph{just caliphs}» I have kept in the headings, as I had found it in the codex. But mostly only the first four caliphs are so called; and it is not impossible that the name, which al-Battānī put before those four only, was given to all the others too through an error of the copyists.

The \emph{Banū Hāshim}, mentioned at the beginning of p. 5, are the tribe or family from which the Abbasid caliphs descended.

The discrepancies from al-Masʿūdī are of very little importance, as will appear from this survey of them:

{\small\LTab{lrrrrrrrrrrrr}{ & \multicolumn{6}{c}{\emph{al-Battānī, p. 4}} & \multicolumn{6}{c}{\emph{al-Masʿūdī, IX, 42}} \\
ʿUmar ibn ʿAbd al-Malik & 2\textsuperscript{\itshape y} & 5\textsuperscript{\itshape m} & \emph{13}\textsuperscript{\itshape d} & 100\textsuperscript{\itshape y} & 6\textsuperscript{\itshape m} & \emph{26}\textsuperscript{\itshape d} & 2\textsuperscript{\itshape y} & 5\textsuperscript{\itshape m} & \emph{15}\textsuperscript{\itshape d} & 100\textsuperscript{\itshape y} & 6\textsuperscript{\itshape m} & \emph{28}\textsuperscript{\itshape d} \\
Yazīd ibn ʿAbd al-Malik & 4 & 0 & 1 & 104 & 6 & \emph{27} & 4 & 0 & 1 & 104 & 6 & \emph{29} \\
Hishām ibn ʿAbd al-Malik & 19 & 8 & \emph{9} & 124 & 3 & 6 & 19 & 8 & \emph{7} & 124 & 3 & 6 \\
\midrule
 & \multicolumn{6}{c}{\emph{al-Battānī, p. 5}} & \multicolumn{6}{c}{\emph{al-Masʿūdī, IX, 46}} \\
al-Mutawakkil & 14\textsuperscript{\itshape y} & 9\textsuperscript{\itshape m} & \emph{9}\textsuperscript{\itshape d} & 246\textsuperscript{\itshape y} & 9\textsuperscript{\itshape m} & \emph{3}\textsuperscript{\itshape d} & 14\textsuperscript{\itshape y} & 9\textsuperscript{\itshape m} & \emph{7}\textsuperscript{\itshape d} & 246\textsuperscript{\itshape y} & 9\textsuperscript{\itshape m} & \emph{1}\textsuperscript{\itshape d} \\
al-Muntaṣir & 0 & 6 & 0 & 247 & 3 & \emph{3} & 0 & 6 & 0 & 247 & 3 & \emph{1} \\
al-Mustaʿīn & 2 & 9 & 3 & 250 & 0 & \emph{6} & 2 & 9 & 3 & 250 & 0 & \emph{4} \\
down to al-Muʿtazz & 0 & 0 & \emph{8} & 250 & 0 & 14 & 0 & 0 & \emph{10} & 250 & 0 & 14 \\}}

All those who are named after \emph{al-Muktafī} (printed in italic, or sloping, letters), since they lived later than al-Battānī, were plainly added by some reader, who in the sum of the years of \emph{al-Muqtadir} wrongly put 18 days instead of 11, and so vitiated the remaining sums too. Nor are the discrepancies from al-Masʿūdī small in these interpolated entries.

But perhaps the last caliph named by al-Battānī was \emph{al-Muʿtaḍid}; for the numbers of the following one, al-Muktafī, do not agree with al-Masʿūdī IX, 47:

{\small\LTab{lrrrrrrlrrrrrr}{al-Battānī & 6\textsuperscript{\itshape y} & 6\textsuperscript{\itshape m} & \emph{4}\textsuperscript{\itshape d} & 294\textsuperscript{\itshape y} & \emph{9}\textsuperscript{\itshape m} & \emph{26}\textsuperscript{\itshape d} & al-Masʿūdī & 6\textsuperscript{\itshape y} & 6\textsuperscript{\itshape m} & \emph{20}\textsuperscript{\itshape d} & 294\textsuperscript{\itshape y} & \emph{10}\textsuperscript{\itshape m} & \emph{12}\textsuperscript{\itshape d} \\}}

The historians, such as al-Ṭabarī, series III, vol. V, p. 2280, al-Masʿūdī, \emph{al-Tanbīh}, p. 371 (where \AR{وستّة اشهر} is to be inserted), and others, make the caliphate of al-Muktafī 6 years, 6 months and 19 days.

Lastly I ask that on p. 5, last line, 23 years, \AR{كج}, be restored for the 28, \AR{كح}, of the codex.

\setcounter{footnote}{0}\NHead{T03}{On p. 7: the signs of the Arab years}{On p. 7: the signs of the Arab years}

The author mentions the table in vol. I, p. 71 (ch. XXXII), and explains it on p. 145 (appendix A).

Two systems of signs occur: the one, which I shall call I, on the left side of the page, the other (II) on the right. II, which is left out in the Spanish version (f. 29r), seems to me \emph{spurious}; it is wholly useless, since I is already given, and it is the less convenient, because to find the sign of a given year one must always add the sign of the month al-Muḥarram to the sign of that year written in the table. Thus the sign of the first year of the Hijra will be 7 + 5 = 5, the sign of the second 4 + 5 = 2, and so on. In system I the sign of the year is already in the table, and an addition is needed only to find the signs of the months that follow the first (al-Muḥarram). Al-Battānī, loc. cit., sets out system I; II he does not even mention\PrNote{1}{198}{A third system, from the work of Maslama al-Majrīṭī, is in the spurious tables, ff. 240v and 241r.}.

\Nal{199}Al-Battānī warns that the signs of the collected years are one less than the right ones; why this was done I have set out in vol. I, p. 323.

«Collected years» (\emph{sinūn majmūʿa}) mean, among the Arab astronomers, the sum of the years from the epoch of the era, not a span of years counted from any moment of time. «Single years», or, as they are called in Arabic, «spread-out years» (\emph{sinūn mabsūṭa}), are years taken one by one and counted from any time. The names of the \emph{collected} and the \emph{spread-out} years crept from the Arabic writings into the \emph{Toledan} and the \emph{Alfonsine Tables} and many others of the Middle Ages and of more recent times.

Among the Arabs, as among the ancient Latins and all astronomers, the week begins with Sunday (the first weekday); Saturday (the seventh weekday) closes the week.

Al-Battānī puts the epoch of the Hijra on \emph{Thursday} (the fifth weekday), 15 July 622. Of the Arab astronomers\PrNote{1}{199}{Like the astronomers, the astrologers usually take Thursday, 15 July 622, as the epoch of the era; among them al-Kindī in O. Loth, \emph{al-Kindî als Astrolog}, in Morgenländische Forschungen, Festschrift an H. L. Fleischer, Leipzig 1875, p. 294. — Since the interval between the eras of the Hijra and of Yazdajird is 3624 days, it is plain that Albumasar [Abū Maʿshar], \emph{De magnis coniunctionibus}, Venice 1515, at the end of tract IV and in tract VIII, diff. 2, holds the same opinion, and so does Alcabitius [al-Qabīṣī], diff. IV, ch. VI, f. dd3r of the edition of 1485, or f. 17r of the edition of 1521 (I have given the titles of both in vol. I, p. 309, note 1).} whom I have consulted, only Ḥabash and al-Khāzinī (f. 22v, etc.) follow the Muslim civil usage of putting the epoch of the Hijra on Friday (the sixth weekday), 16 July. It is worth giving in his own words what Ḥabash says, f. 2v: «Since I had found that the narrators of the sacred traditions\PrNote{2}{199}{\emph{Ruwāt al-ḥadīth}, that is, those who handed down the sayings and deeds of the Prophet and his companions, most carefully collected.} and the men most expert in computing put the new moon (\AR{مستهَلّ}) of al-Muḥarram of the year of the Arab\PrNote{3}{199}{It appears from the \emph{Qurʾān} itself that the Qurʾān is «an Arabic book», or «written in clear Arabic speech», and that all the Prophets who were before Muḥammad were sent to nations other than the Arabs. Hence the name «\emph{the Arab Prophet}» by which Muḥammad is often called, above all at the beginning and the end of the poems inserted in the very long popular stories entitled \emph{Sīrat Banī Hilāl}, which celebrate the deeds of the tribe of the Banū Hilāl (in the Beirut editions, which were made by Christians, those first and last verses are left out).} Prophet Muḥammad (may God be gracious to him and grant eternal salvation to him and to the pure family of his house) on a Thursday, I investigated whether this was true (\AR{يصحّ}) according to computation. I found that the conjunction of the luminaries for the new moon of al-Muḥarram of the first year of the Hijra was at the city of Mecca after the middle of the night whose morning (\AR{صبيحة}) was a Wednesday [i.e. the day of Mercury], and by computing I found that the appearance of the new moon at Mecca was in the night of the Friday of the new moon of al-Muḥarram of the year of the Hijra. So we found nothing that pointed to Thursday, either in the conjunction or in the appearance; whence it became plain to us that those people had counted al-Muḥarram from the night of Thursday only according to common usage, [making], throughout their computation, the elapsed month of Dhū l-Ḥijja one of 29 days\PrNote{4}{199}{It had been of thirty days according to Ḥabash's own way of intercalating, in which the last year of the thirty-year cycle is taken as a leap year; see vol. I, p. 323. A new cycle begins with the Hijra.}. So we have returned to the appearance of the new moon, and have fixed the beginning of al-Muḥarram of the first year of the Hijra on the night of Friday at Mecca, [whose] morning was the 28th day of the month Afrawardīn-māh of the year 44 of King Abarwīz\PrNote{5}{199}{Chosroes II, whose reign is quite certainly counted from 27 June 590; see \emph{Tabari's Geschichte der Perser und Araber zur Zeit der Sasaniden übers. von Th. Nöldeke}, Leiden 1879, pp. 430–31; Th. Nöldeke, \emph{Zur persischen Chronologie}, in ZDMG, vol. L, 1896, p. 141; and also all the tables of the Sāsānid kings in al-Bīrūnī, \emph{Chronology}, pp. 121–31 of the text, 123–28 of the translation. So 16 July 622 was the 28th day of the month Afrawardīn of the year 32 (not 44, as in the codex of Ḥabash) of King Chosroes II.}, and 9 years and 338 days before King Yazdajird. \Nal{200}Likewise, the night whose morning was the 16th day of Tammūz [July] of the year 933 of Alexander; and from the first day of the first Tishrīn\PrNote{1}{200}{That is, of October; following the common usage (which differs from al-Battānī's), he counts the years of the Seleucids from 1 October.} to 15 Tammūz, counting the whole 15th, there were 288 days. Likewise the morning of the 23rd day of the month Kiyahk of the year 1389 from Bukhtanaṣṣar; and from the first day of Tūt to 22 Kiyahk, counting the 22nd day, there were 112 days, which, with the five epagomenal days (\emph{al-ayyām al-lawāḥiq}) added, make 117. We have added these five because we count from the [Persian month] Day-māh\PrNote{2}{200}{The era of Nabonassar began on 1 Day-māh.}, [after which], when 12 [months] have elapsed, the year of the Copts is complete».

According to the civil usage of the Muslims the day is counted from sunset, so that the night belongs to the following morning. The astronomers count the day from noon (vol. I, p. 221); so the night of Friday in civil usage becomes, with them, the night of Thursday. The discrepancy of a day in the epoch of the Hijra is explained in this way. Ḥabash, however, relied on other computations.

The Prophet seems to have prescribed the use of lunar months to the Meccans in the year 9 of the Hijra, in which he probably published the verses IX, 36–37 of the \emph{Qurʾān}\PrNote{3}{200}{According to Nöldeke, \emph{Geschichte des Qorâns}, Göttingen 1860, p. 166.}; he repeated the precepts in the following year in his last address\PrNote{4}{200}{Ibn Hishām, ed. Wüstenfeld, pp. 968–69; al-Ṭabarī, \emph{Annales}, series I, vol. IV, pp. 1753–54; and all the writers of the sacred traditions. On that whole address, variously handed down and perhaps partly invented, see Snouck Hurgronje, \emph{Het mekkaansche feest}, Leiden 1880, pp. 43–45. — That the oldest historians had no sure method in the chronology of the Prophet's deeds is rightly pointed out by Ed. Sachau, p. XXXV of his preface to part I of vol. III of the work of Ibn Saʿd, \emph{Biographien Muhammeds, seiner Gefährten und der späteren Träger des Islams hrsg. von E. Sachau}, Leiden 1904 ff.}. Which calendar the Meccans used before is not clear; for the conjectures of very learned men see A. Caussin de Perceval, \emph{Mémoire sur le calendrier arabe avant l'Islamisme} (Journal Asiatique, series IV, vol. 1, 1843, pp. 342–79); Mahmoud Effendi, \emph{Mémoire sur le calendrier arabe avant l'Islamisme et sur la naissance et l'âge du prophète Mohammad} (Journal Asiatique, V, 11, 1858, pp. 109–92); A. Sprenger, \emph{Ueber den Kalender der Araber vor Muḥammad} (Zeitschrift der deutschen morgenländischen Gesellschaft, vol. XIII, 1859, pp. 134–75); J. Wellhausen, \emph{Reste arabischen Heidentums}, 2nd edition, Berlin 1897, pp. 94–101; H. Winckler, \emph{Altorientalische Forschungen}, series II, vol. II (1900), pp. 324–50 and 374–81. Winckler\PrNote{5}{200}{\emph{Arabisch-Semitisch-Orientalisch, kulturgeschichtlich-mythologische Untersuchung}, Berlin 1901–02, pp. 81–90 (= Mitteilungen der vorderasiatischen Gesellschaft, 6th year, 1901, fasc. 4–5).} later changed his opinion a little, stating that in the Prophet's time the Meccans had a \emph{solar} calendar, brought after 525 by the Christians of southern Arabia under the leadership of Abraha, and that the Prophet, after taking Mecca in the year 8 H, restored the very ancient \emph{lunar} calendar of the Meccans, which had once belonged to the cult of the moon-god Hubal.

Some, whom al-Ṭabarī reviews (\emph{Annales}, series I, vol. III, pp. 1250–56), say that the epoch of the era was instituted by Muḥammad himself; most, and more rightly, say by the caliph ʿUmar, in the year 16 (or 17, or 18). The epoch is the 1st day of al-Muḥarram of the year in which the Prophet, leaving the city of Mecca, reached al-Madīna; and he arrived, according to the Arab astronomers and ours, on Monday 8 Rabīʿ I in civil usage (20 September 622), or on Sunday the 7th of the same month (19 September) in the astronomical reckoning of time. See Mahmoud Effendi, loc. cit., p. 121; Loth, \emph{al-Kindî als Astrolog}, pp. 293–94; al-Bīrūnī, \emph{Chronology}, p. 330 of the text, 327–28 of the translation. Those Arabs who choose the day 12 Rabīʿ I are wrong.

Of the errors of the codex in marking the leap years I have spoken in vol. I, p. 323, II; I have restored everything to al-Battānī's intention.

\setcounter{footnote}{0}\NHead{T04}{\Nal{201}On p. 8: the signs of the Roman months and years}{On p. 8: the signs of the Roman months and years}

The author, who mentions this table in vol. I, p. 71 (ch. XXXII), has explained its use in appendix B (vol. I, p. 146). Why the signs have been lessened by one, and why the years are to be divided by 28, I have set out in vol. I, p. 323.

In similar tables in al-Bīrūnī, \emph{Chronology}, p. 195 of the text, 175 of the translation, and in Ulugh Beg, p. 18 of the text, 17 of the translation, the signs are not lessened at all, and the beginning of the era is put on the first day of October, as is the common usage, not of September.

The column of the leap years gives sixtieths of a day. Since the Roman year is of 365 1/4 days, or 365 15/60, the sixtieths, added to themselves, make up a whole day to be intercalated every fourth year.

I think that the Latin names of the months were added by a \emph{Western Arab interpolator}. They are never mentioned by al-Battānī in the chapters on chronology; they also differ from the names that occur in the \emph{Eastern Arab} writers\PrNote{1}{201}{And they are very few: Ḥabash, f. 4v, who calls them names «of the months of the Greeks (\emph{al-yūnāniyyīn})»; al-Bīrūnī, \emph{Chronology}, p. 50 of the text (59 of the translation) and 71 of the text (83 of the translation), «the months of the Greeks» or «of the Romans»; Chems eddin Abou Abdallah Mohammed ed-Dimichqui, \emph{Cosmographie, texte arabe publié d'après l'édition commencée par C. M. Fraehn par M. F. Mehren}, St Petersburg 1866, ch. IX, sect. 8, «the months of the Greeks and the Romans». — \AR{ذقمبرس} in the subscription of an Arabic-Christian codex written in Syria in the year 1188 of Alexander, 877 AD (see the periodical \emph{al-Mashriq}, vol. VI, 1903, p. 1011).}, namely \emph{yānuwāriyūs, fībruwāriyūs, marṭiyūs, abrīliyūs, māyūs, yūniyūs, yūliyūs, aghūsṭūs, sābṭānbriyūs, oqṭūmbriyūs, nuwāmbriyūs, dīqembriyūs}, which come from the Greek: \Gr{Ἰανουάριος, Φεβρουάριος, Μάρτιος, Ἀπρίλλιος, Μάϊος, Ἰούνιος, Ἰούλιος, Αὔγουστος, Σεπτέμβριος, Ὀκτώβριος, Νοέμβριος, Δεκέμβριος}. Among the \emph{Eastern Arabs} names taken directly from \emph{Latin} or from the \emph{Romance} languages became known only in the twelfth century, through the wars of the Crusades and through the treaties concluded with the rulers of Egypt, above all by the Italian republics\PrNote{2}{201}{As \emph{māy, yūniyuh, aghusht} in the treaties of the twelfth and thirteenth centuries between the Genoese and Egypt, in M. Amari, \emph{Nuovi ricordi arabici su la storia di Genova}, Genoa 1873, pp. 5, 10, 16 (= Atti della Società Ligure di storia patria, vol. V).}; whence it has come about that in our own time the months of the Julian calendar are named thus by the Arabs of \emph{Egypt}: \emph{yanāyir, fabrāyir, mārs, abrīl, māyū, yūniya, yūliya, oghusṭus, sebtembar, oktūbar, nōfembar, dīsembar}. — Strangely, \emph{mārt, māyus} and \emph{oghostūs} (\AR{اغستوس}) alone have been received into the Julian year that the \emph{Turks} have used since 1675 in matters concerning the treasury, while the other months are called by Syriac names.

The names of this table, which are spurious and also occur in the table of f. 241v (taken from the work of the Hispano-Arab Maslama al-Majrīṭī), are these: \emph{yannayr, fabrayr, mārs, ibrīl, māyuh, yūniyuh, yulyuh} (\AR{يليه}), \emph{aghusht, sutambar, aktūbar, nuwanbar, dujanbar}. The same (with \emph{marsuh, ibrīr, yūliyuh} slightly changed) are called «the months of the \emph{Westerners}» (\AR{المغاربة}) by al-Bīrūnī, \emph{Chronology}, pp. 50 and 71 of the text, 59 and 83 of the translation; and they occur on an astrolabe made at Toledo in the year 420 H (beginning 19 January 1029), with \emph{yūliyuh, shutanbar, dukanbar} slightly changed\PrNote{3}{201}{F. Woepcke, \emph{Ueber ein in der k. Bibliothek zu Berlin befindliches arabisches Astrolabium}, in Abhandlungen der mathematischen Klasse der k. Akademie der Wissenschaften zu Berlin, year 1858, p. 5.}. — Towards the end of the sixth century H (the twelfth AD), Ibn Jubayr, a Hispano-Arab writer, describing his journey through Sicily, mentions \emph{yannayr} (in Amari, \emph{Biblioteca arabo-sicula}, text, p. 96), \emph{fabrayr} (p. 101) and \emph{dujanbar} (pp. 77, 94)\footnote{Nallino's Addenda et emendanda (Part II, p. XXX) add that the Latin names of all the months occur throughout Ibn Jubayr, ed. Wright (Leiden 1852), agreeing exactly with the names of the Escorial codex (except \emph{shutanbar}); see also Muḥammad ibn al-Ṭayyib al-ʿAlamī, cited in vol. II, p. 315.}. \Nal{202}— In the work \emph{Vocabulista in arabico pubblicato da C. Schiaparelli}, Florence 1871, composed in southern Spain in the thirteenth century, there are mentioned \emph{fibrayr, abrīl, māyuh, yūniyuh, yūliyuh, aghusht, shutanbar, nuwanbar, dhujanbar}\PrNote{1}{202}{In the \emph{Cambridge Chronicle} of Sicily (in Amari, \emph{Biblioteca arabo-sicula}, text, Leipzig 1857, pp. 165–76), written in Arabic by some Sicilian Christian towards the end of the tenth century, there occur \emph{jennāriyūh, mārsuh, abrīl, māyuh, yūniyūh, yūliyūh, awsuh, sutanbar, aktūbar, dujanbar}. After the capture of Palermo by Count Roger, the leader of the Normans (1072), I find \emph{yannār, marṭiyūs} or \emph{mārsū, abrīl, māyū, awsuh, sutanbar, aqtūbar, dujanbar} here and there in Cusa, \emph{I diplomi greci ed arabi di Sicilia pubblicati} ecc., Palermo 1868–82. Likewise \emph{māyuh} and \emph{nuwanbar} in inscriptions of the years 1149 and 1153, in Amari, \emph{Le epigrafi arabiche di Sicilia}, part II (iscrizioni sepolcrali), Palermo 1879–81, pp. 87 and 96 (= Documenti pubblicati a cura della Società Siciliana per la storia patria, series III, vol. I). — Finally \emph{abrīl, māyuh, yūniyuh, yūliyūh} (\AR{يوليوه}), \emph{shutanbar, dujanbar} in the treaties between the Pisans and the rulers of Tunis, Morocco and Spain, in Amari, \emph{I diplomi arabi del R. Archivio Fiorentino}, Florence 1863–67, vol. I, pp. 13, 15, 87, 97, 101, 111, 135, 150, 171, 235, and vol. II, p. 8; all between the years 1181 and 1445.}. These \emph{Western Arab} forms were derived from Latin not by learned men but by popular tradition; for among the peasants of north-western Africa and of the Sudan the Julian year and the Latin names of the months have outlived the Roman dominion and are still in use, as J. Lippert noted in the Mittheilungen des Seminars für orientalische Sprachen zu Berlin, vol. II, part 2 (Westasiatische Studien), 1899, p. 253\PrNote{2}{202}{See also E. Doutté, \emph{Un texte arabe en dialecte oranais}, Mémoires de la Société de linguistique de Paris, vol. XII, 1903, pp. 349–50.}. So they are always mentioned in the little books on astronomy written by Algerian and Moroccan Arabs for the use of schools: so Saḥnūn al-Wansharīsī (on whom see vol. I, p. 204), pp. 14–15, where he also plainly attests that such a calendar is used by the peasants, and Muḥammad al-Sūsī al-Marghītī\PrNote{3}{202}{On whom see vol. I, p. 205, note 1, and p. LXXIII. The little book is still read assiduously in the Arabic schools of the city of Fez, or Fās, and of the Algerian territory; see Delphin, \emph{L'astronomie au Maroc}, in Journal Asiatique, series VIII, vol. XVII, 1891, pp. 195–96; Motylinski, p. XI of the book mentioned by me in vol. I, p. 297, note 4.}, \emph{al-Mumtaʿ fī sharḥ al-Maqnaʿ}, fasc. III, pp. 4 ff., and VI, p. 2, where he teaches that these «Roman names of the months of the \emph{foreign} year\PrNote{4}{202}{\emph{Sana ʿajamiyya} is what he calls the solar Julian year, beginning on 1 January, which the peasants use.}» are to be pronounced thus: \emph{yannayr, fabrāʾir} or \emph{fābrāʾir, mārs} or \emph{māris} or \emph{mars, ibrīl, māyuh} or \emph{māy, yūniyuh} or \emph{yunyuh, yūliyuh} or \emph{yulyuh, aghusht, shutanbir, aktūbir} or \emph{aktubir, nuwanbir, dujanbir}. In the Moroccan province of Figīg (\AR{فقيق} or \AR{فجيج}), very recently added to the Algerian territory, these names are in use today: \emph{yennayr, fubrayr, mars, ibrīr, māyū, yūlyū, yūlyūz, ghusht, shutānbīr, ktūber, nuwānbīr, duwānbīr}\PrNote{5}{202}{As E. Doutté attests, \emph{Figuig, notes et impressions}, in La Géographie, Bulletin de la Société de Géographie, Paris 1903, p. 198, who also adds: «L’année musulmane, en effet, n’est employée à Figuig que par les lettrés, ou lorsqu’on veut dater une époque; en tout autre circonstance, on se sert non des mois lunaires, mais des mois du calendrier julien, dont les véritables noms ont été conservés en berbère depuis l’antiquité, et non pas, comme on le croit parfois, réintroduits par nous» («The Muslim year, indeed, is used at Figuig only by the lettered, or when one wishes to date an epoch; in every other circumstance one uses not the lunar months but the months of the Julian calendar, whose true names have been kept in Berber since antiquity, and not, as is sometimes believed, reintroduced by us»). [\emph{Translator:} The print has «crois».]}. In the northern Moroccan empire, according to J. Lerchundi, \emph{Vocabulario español-arábigo del dialecto de Marruecos}, Tangier 1892, the names are: \emph{yinnayr, febrāyar} or \emph{ibrāyr, mars} or \emph{mārs, ebrīl, māyū} or \emph{māyuh, yunyuh, yulyuh, ghosht, shutanbir, ektūber, nuwanbir, dujanbir}. Similar names of the Algerian Arabs may be read in the lexicons of their dialect. — It should be noted that the strange forms \emph{ibrīlaz} (together with \emph{ibrīl}), \emph{māyb} (with \emph{māyuh}), \emph{yulyuz} (with \emph{yulyuh}), \emph{ghushtajj} (with \emph{aghusht}), \emph{aktubirajj} (with \emph{aktubir}) \Nal{203}and \emph{nuwanbirad} (with \emph{nuwanbir}), which occur in al-Akhḍarī and al-Wansharīsī, arose from the memorial verses of certain writers, misunderstood, such as the verses in al-Marghītī, fasc. V, p. 6:

\LArab{وَمَنْ يُرِدْ مَدْخَلَ شَهْرٍ يُنْشِدِ | يَنَّيْرَ آ فَابْرَائرَدْ وَمَرْصَدِ أَبْرِيلَ زِ مَايَبْ وَهَاءَ يُنْيُهِ | يلْيُزْ أَغُشْتَجَّ شُتَنْبِرَوْ فُهِ أَكْتبِرَحْ نُوَنْبِرَدْ دُجَنْبِرَوْ | مَجْمُوعُهَا أَدَدْ زَبَهْ زَجَوْ حَدَوْ}

«let him who wants the beginning of a month recite: \emph{yannayr-ā, fābrāʾir-ad}, and \emph{marṣ-ad}, | pronounce \emph{ibrīl-azi, māy-ab}, and \emph{hāʾ yunyuh, yulyu-z, aghusht-ajja, shutanbir-aw}, | \emph{aktubir-aḥ, nuwanbir-ad, dujanbir-aw}; whose sum [of consonants] is \emph{adad zabah}\footnote{The print has «zabaḥ»; the verse has \AR{زبه}, with \AR{ه}, whose value 5 is the day of the week on which June begins (from 1 for January: 1, 4, 4, 7, 2, 5, 7, 3, 6, 1, 4, 6, with ḥ = 8 for October counting as 1).} \emph{zajaw ḥadaw}». The consonants added to the names, if they are taken at their numerical value (\emph{ā} = 1, \emph{d} = 4, \emph{z} = 7, etc.), indicate the day of the week on which the month must begin.

The names of the «Roman months» that al-Battānī and the \emph{Eastern} astronomers use (as do the \emph{Christian Arabs} of Syria and Mesopotamia in our own time) are taken from these \emph{Syriac} ones: \emph{teshrī qdem} (or \emph{qdīm}), \emph{teshrī ḥrāy} (\RtoL{\Wd{SY}{ܐ̄ܚܪܳܝ}}), \emph{kānūn qdem} (or \emph{qdīm}), \emph{kānūn ḥrāy, shbāṭ, ādār, nīsān, iyār, ḥzīrān, tāmūz, āb, īlūl}.

«Romans», \emph{al-Rūm}, is what the Arabs call all the inhabitants of the Byzantine empire; \Gr{Ῥωμαῖοι} is used in the same sense by the Greeks of the late age, Procopius, Zonaras, Cedrenus, Theophanes, etc.

\setcounter{footnote}{0}\NHead{T05}{On pp. 9–18: the concordance of the Arab and the Roman years}{On pp. 9\9040\02318: the concordance of the Arab and the Roman years}

These tables are mentioned and explained at the end of chapter XXXII (vol. I, p. 71) and in appendix C (vol. I, p. 146).

I have very easily corrected small errors of the codex in the numbers of the days, relying on the excellent \emph{Vergleichungs-Tabellen der muhammedanischen und christlichen Zeitrechnung hrsg. von F. Wüstenfeld}, Leipzig 1854. The numbers of the days are always one less than Wüstenfeld's, because al-Battānī puts the beginning of the era on 15 July, not on the 16th.

Two pages of the codex (ff. 163v and 164r), which carry the concordance down to the year 720, I thought should be left out; for they are without doubt \emph{spurious}. They swarm with mistakes, which arise not from the carelessness of the copyists but from evident errors of computation, as happens whenever an inept interpolator tries to add something to al-Battānī. To carry the concordance down to 600 H, that is, for more than 300 years from the epoch of the tables, was enough for al-Battānī. — In the Spanish version, ff. 30r–35v, these tables are found unfinished; for in the right-hand section of f. 35v the years of the Hijra are written down to 488 (the last 7 lines being left empty), but the names of the first day of al-Muḥarram and the years of Dhū l-Qarnayn (the last of which is 1492) only down to the line of the year 477 H, and the days and Roman months only down to the line of the year 470 H. I think the copyist did not finish the table because on this page he had noticed that he had wrongly written 400 for 500 everywhere in the hundreds of the years of the Hijra, and had moreover put, in place of the omitted sign of al-Muḥarram of the year 452 (read 552), the sign of the year 453 (read 553), and had set the following signs out of their places.

\setcounter{footnote}{0}\NHead{T06}{On pp. 19–23: the mean motions of the sun and the moon for the Arab calendar}{On pp. 19\9040\02323: the mean motions of the sun and the moon for the Arab calendar}

These tables are dealt with in chapters XXVII and XXXIII (vol. I, pp. 42 and 71).

In the headings of the columns the codex always has \emph{al-masīr al-awsaṭ}, «the mean course», which fits only pp. 20–23, for they give the \emph{mean motions}, that is, the degrees that the sun, the moon, etc. \Nal{204}complete by their mean motion in a given interval of time. But p. 19 gives the \emph{mean longitudes} that the sun, the moon, etc. held at the beginning of the years 1, 31, etc. of the Hijra; so its numbers are the \emph{epochs}, or \emph{radices}, of the mean motions, from which the longitudes for any moment of time are afterwards derived. Therefore I have changed a little, in the translation, the headings of the columns of p. 19, which I kept in the Arabic as they stood in the codex. See also the notes on pp. 24–28, 72–77 and 102–103.

The motion of the \emph{node} is retrograde; but in al-Battānī's tables it is computed as if it were direct, so that the author himself, vol. I, pp. 75–76 (ch. XXXVII), bids us always take the motion of the node taken from the tables from 360°.

\textbf{P. 19}, under the years 661 ff.: it was easy to restore the degrees of the anomaly of the moon, which are left out in the codex.

\textbf{P. 21}: the codex gives only the Dhū l-Ḥijja of the common years, as on p. 74 Subāṭ (February); for al-Battānī's tables for the collected and the single years are so made that in computing there is never any need to distinguish the leap years from the common ones. On Schiaparelli's advice, however, I have added the Dhū l-Ḥijja of the leap years.

\textbf{P. 22}: two errors of the codex, which escaped me, are to be corrected: in the seconds of the course of the sun in 10 days (where the codex and the translation have 25″ \AR{كه} instead of 24″ \AR{كد}), and in the seconds of the node in 21 days (where 45″ \AR{مه} stands for 44″ \AR{مد}). — The same table is on p. 75, with three discrepancies that come from al-Battānī himself, namely 15″ in the motion of the sun in nine days, 23″ in ten, and 38′ 59″ (for 39′ 0″) in the anomaly of the moon in ten days.

\textbf{P. 23}: two errors of the codex, which crept into the translation, are to be corrected: 25″ \AR{كه} of the codex for 24″ \AR{كد} in the course of the sun in three hours, and 13″ \AR{يج} (codex \AR{لج} 33″) for 14″ \AR{يد} in the lunar anomaly of 23 hours. — The same table is on p. 76, where there are 11″ instead of 10″ in the lunar motion of fourteen hours and 37″ instead of 38″ in the anomaly of ten hours (exactly 5° 26′ 37″ 28‴ 17$^{\mathrm{IV}}$ …); both discrepancies seem to come from al-Battānī.

\setcounter{footnote}{0}\NHead{T07}{On pp. 24–28: the mean motions of the five planets for the Arab calendar}{On pp. 24\9040\02328: the mean motions of the five planets for the Arab calendar}

The author mentions the tables in vol. I, pp. 71 and 113 (at the end of ch. XXXIII and the beginning of ch. XLV).

The columns of p. 24 are headed in the Arabic as on pp. 25–26; somewhat differently in the translation, as I pointed out in the note on pp. 19–23. — Pp. 27 and 28 necessarily do not differ from pp. 106 and 105.

In his tables Ptolemy, IX, 4 (ed. Halma, vol. II, pp. 126–55), adds the anomalies of the superior planets and the mean motions in longitude of the inferior ones. These al-Battānī leaves out, rightly observing, vol. I, p. 113 (ch. XLV), that in the Ptolemaic system the mean motion of the anomaly of the three superior planets is the same as the mean motion in longitude of the sun lessened by the mean motion of the anomaly\footnote{So the print; in the Ptolemaic system the mean motion in anomaly of a superior planet is the mean motion of the sun less the planet's mean motion in longitude.} of these planets themselves, and that the mean motion in longitude of Venus and Mercury does not differ from the mean motion of the sun.

On the small discrepancies from Ptolemy in the amounts of the motions see vol. I, p. 66, and my notes, vol. I, pp. 239 and 242.

Folio 167 of the codex, left out in the translation, was an addition that had nothing to do with al-Battānī's tables.

\setcounter{footnote}{0}\NHead{T08}{\Nal{205}On pp. 29–32: the mean syzygies for Egyptian years}{On pp. 29\9040\02332: the mean syzygies for Egyptian years}

The author has partly explained the use of the tables in ch. XLII (vol. I, pp. 92–93).

In these tables, strangely, \emph{Egyptian} years (or \emph{wandering} years, without the Julian intercalation) appear joined with the era of Dhū l-Qarnayn, which elsewhere is always computed in \emph{fixed Julian} years. When the tables are looked at attentively, it appears quite certainly that these wandering years are counted from Dhū l-Qarnayn, but that 1 Thōth, the beginning of the year, always coincides with 1 Thōth of the years of Nabonassar used by Ptolemy in the \emph{Almagest}; so 1 Thōth of the first year from Dhū l-Qarnayn was 1 Thōth 437 of Nabonassar, 9 November 312 BC, that is, 69 days after the beginning of the era of Dhū l-Qarnayn in al-Battānī's usage. Plainly al-Battānī made this table for the use of those who wished to use the \emph{wandering Egyptian} years of Nabonassar with Ptolemy; but why he preferred to count them from Dhū l-Qarnayn I do not know.

Confusion may also arise from the name «\emph{months of the Copts}» that occurs on p. 31. For according to vol. I, p. 67, ll. 19–20, the \emph{Coptic year} is fixed, and its 1 Thōth (I, p. 68, ll. 23 ff., and p. 69, ll. 7–21) always falls on 29 August; moreover, as I have set out in the note in vol. I, pp. 244–45, al-Battānī's \emph{era of the Copts} is a certain era of Augustus, or Alexandrian era, also used by Theon, with fixed years, whose beginning was 29 August 25 BC, or 287 years, less 3 days, after the era of Dhū l-Qarnayn. Here, however, the months are those of the \emph{wandering} years, which strangely he also calls \emph{years of the Copts} in vol. I, p. 70, ll. 30 ff., adding that they «are Egyptian years from Dhū l-Qarnayn»; and they are taken in the same sense in the precepts for computing the syzygies (vol. I, pp. 92–93).

It should also be noted that 29 August 25 BC, the beginning of the era of the Copts, or of Augustus, is the first day of Thōth of the year 724 of Nabonassar, 300 of Arrhidaeus, or of the death of Alexander, and the beginning of the year 287 from Dhū l-Qarnayn in the Coptic way of beginning the year (from 29 August). So in vol. I, pp. 70 and 92–93, to convert the wandering years of the Copts counted from Dhū l-Qarnayn into fixed years, al-Battānī bids us take 287 from the given years and divide the remainder by 4. Indeed the beginning of the year 287 of Dhū l-Qarnayn, in the \emph{Coptic} way of beginning, falls on 29 August both in the wandering and in the fixed years, as it does also in the three following years; this will afterwards happen again only in the four years of which the first is the year 287 + 365 × 4 = 1747 of Dhū l-Qarnayn. Al-Battānī's tables do not reach that year.

The columns of the tables give the following:

I. The given years or months, with which one must enter the tables.

II. The days of the first Egyptian month (Thōth), and the sixtieths of the days, at which the first mean conjunction or opposition of the given year happens.

III. The mean longitude of the sun at the moment of time given in II.

IV. The mean anomaly of the moon at the same moment.

V. The argument of latitude of the moon, or its distance from the northern node.

Ptolemy\PrNote{1}{205}{His tables are in the \emph{Almagest} VI, 3 (ed. Halma, vol. I, pp. 378–83); their use, and the conversion of the mean syzygies into true ones, is taught afterwards in VI, 4 (Halma, I, 384–87).} gives in III not the mean longitude of the sun but the distance (\Gr{ἀποχή}) of the sun from the apogee, which he wrongly thought fixed at 65° 30′; in V the argument of latitude of the moon counted from the northern limit (= longitude of the node + 90°). In the rest the construction of the tables is the same in both; but the elements for the collected years differ a little, because of the different motion of the sun in al-Battānī's tables and because of the interval of longitude between the city of Alexandria and al-Raqqa. \Nal{206}Ptolemy set out his elements in VI, 2 (ed. Halma, vol. I, pp. 374–78), which see also in Delambre, \emph{Histoire de l'astronomie ancienne}, vol. II, pp. 223–24; al-Battānī does not give his. To find the size of the discrepancy I compute, by the \emph{Almagest}, the first conjunction of the \emph{wandering} year 915 of Dhū l-Qarnayn, 1351 of Nabonassar. The last year of Ptolemy's table is 1101 of Nabonassar;

{\small\LTab{lrrrrl}{first conjunction of the year 1101 of Nabonassar &  & 22\textsuperscript{\itshape d} & 41′ & 45″ & Thōth \\
change in the interval of 250 wandering years & − & 0 & 27 & 51 &  \\
\midrule
for 1351 of Nabonassar, 915 of Dhū l-Qarnayn &  & 22\textsuperscript{\itshape d} & 13′ & 54″ & Thōth \\}}

In vol. I, p. 42, ch. XXVII, al-Battānī puts the difference in time between Alexandria and al-Raqqa at «about 2/3 of an equinoctial hour», or 10°, or 0\textsuperscript{\itshape d} 1′ 40″; so

{\small\LTab{lrrrrl}{ &  & 22\textsuperscript{\itshape d} & 13′ & 54″ &  \\
 & + & 0 & 1 & 40 &  \\
\midrule
for the meridian of al-Raqqa, according to Ptolemy &  & 22\textsuperscript{\itshape d} & 15′ & 34″ &  \\
according to al-Battānī's table &  & 22 & 14 & 44 &  \\
\midrule
difference from Ptolemy & − & 0\textsuperscript{\itshape d} & 0′ & 50″ & = − 0\textsuperscript{\itshape h} 20\textsuperscript{\itshape m}. \\}}

If we take the difference of longitude between Alexandria and al-Raqqa as 12° 45′ = 0\textsuperscript{\itshape h} 51\textsuperscript{\itshape m} = 0\textsuperscript{\itshape d} 2′ 7″.5, as is deduced from al-Battānī's geographical tables (vol. II, nos. 109 and 150), the difference in the conjunction becomes − 0\textsuperscript{\itshape d} 1′ 17″.5 = − 0\textsuperscript{\itshape h} 31\textsuperscript{\itshape m}.

\textbf{Pp. 29–30}, for the \emph{collected years}. Following Ptolemy's example, he chose periods of 25 years, because 25 wandering years (or 9125 days) contain almost exactly 309 lunations; the difference to be taken from those 9125 days reaches only 0\textsuperscript{\itshape d} 2′ 47″ 5‴, or 0\textsuperscript{\itshape d} 1\textsuperscript{\itshape h} 6\textsuperscript{\itshape m} 50\textsuperscript{\itshape s}, so that through many periods of 25 wandering years there will be only one conjunction and one opposition in the month of Thōth of the first year of the period, and the times of such conjunctions or oppositions will differ only a little from one another. — The table of the oppositions is made by taking half a lunation, or 14\textsuperscript{\itshape d} 45′ 55″, from the days of the conjunctions, and the motions answering to this half lunation from the motions of the conjunctions.

\textbf{P. 31}. — [Of the three small tables that this page contains, one, namely that of the \emph{months}, is necessary, and is also given in the \emph{Almagest} (VI, 3, ed. Halma vol. I, p. 383). — The \emph{first} is useless; for who will ever compute by quarters of an Egyptian or Coptic month, that is, by 7 1/2 days? — The \emph{last}, for intervals of years counted from any moment of time, is of little use; moreover its last column had plainly been filled in in the codex by an unskilled reader, for the motion of the latitude of the moon had been computed as if it were 108° 47′ 19″ 1/2 in the interval of 100 wandering years, instead of the 108° 48′ 23″ 1/2 that are drawn from al-Battānī's tables on pp. 29–30. I have computed it again, so that it agrees with al-Battānī's elements. — I suspect that the first and the last small table are \emph{spurious}; similar ones, however, are found on p. 87\PrNote{1}{206}{Likewise in the Spanish version, ff. 41v and 56v.}. The headings of the columns of the last mean that for future time the numbers of the days are to be subtracted and those of the motions added. — Schiaparelli.] — In the last line of the first small table «mensis» is to be read for «monsis». The first and second small tables are the same as on p. 87, with two small discrepancies: under 1/4 of a month, here 57″, there 58″, in the days; under the 3rd month (Ayyār), here 1″, there 0″, in the anomaly of the moon.

\textbf{P. 32}, for the \emph{single years}. It agrees exactly with Ptolemy's table, VI, 3 (ed. Halma vol. I, p. 382); its computation is very easy. The excess of 13 lunations over the 365 days of the wandering year is 18\textsuperscript{\itshape d} 53′ 51″ 43‴; so if we call A the days of the month of Thōth, and the sixtieths of a day, answering to the first new moon (or full moon) of some year, the first new moon (or full moon) of the following year will happen at the time A + 18\textsuperscript{\itshape d} 53′ 52″. \Nal{207}If this exceeds a whole lunation, or 29\textsuperscript{\itshape d} 31′ 50″, it will be the second new moon of the month of Thōth, or (if it exceeds 30 days) the new moon of the following month; then, to find the first conjunction or opposition of the year, one must take a lunation from the sum, and from the motions of the other columns the motions answering to a lunation. — In the column of the days are to be corrected: 40″ for 50″ under the year 6, 39″ for 29″ under 11, 24″ for 34″ under 14, 23″ for 13″ under 19.

\emph{The limits of the eclipses} (\Gr{ὅροι ἐκλειπτικοί}). — Al-Battānī states in chs. XLII and XLIV (vol. I, pp. 96 and 104) that he has given them «on the page of the months of the syzygies», and in that place indeed the limits occur in the Spanish version (ff. 41v and 56v); but the Escorial codex gives them here, under the table of the single years, and on p. 88. Ptolemy gave his in the table of the syzygies for the single years, teaching their computation afterwards (VI, 5, ed. Halma vol. I, pp. 388–96); because of the different equation of the sun and the different angular diameters of the luminaries and of the shadow, the \emph{Ptolemaic} ones necessarily differ from \emph{al-Battānī's}. Since al-Battānī nowhere teaches how he computed the limits, I had tried to correct approximately the numbers of the codex that concern the \emph{solar eclipses}, which are affected by most evident mistakes, choosing the numbers from which the errors of the copyists seemed most easily to have arisen, and keeping as far as possible the proportions of the limits of the Almagest. I give a survey of the corrections, giving first the numbers of the codex contained on this page 32 (f. 172r), then the numbers of the codex on p. 88 (f. 194v), third the numbers I accepted, fourth the explanation of the errors:

{\small\LTab{lrrrrrrl}{ & \emph{154°} & 44′ & 159° & 44′ & 159° & 44′ & \AR{قند} for \AR{قنط} \\
 & \emph{190} & 16 & \emph{167} & 16 & 191 & 16 & \AR{قض} and \AR{قصز} for \AR{قضا} \\
\midrule
 & 0 & 0 & 0 & 0 & 0 & 0 &  \\
 & 20 & 16 & 20 & 16 & 20 & 16 &  \\
\midrule
 & 348 & \emph{57} & \emph{345} & \emph{53} & 348 & 44 & \AR{نز} and \AR{نج} for \AR{مد}; \AR{سمه} for \AR{سمح} \\
 & 360 & 0 & 360 & 0 & 360 & 0 &  \\}}

If the emendations were right\PrNote{1}{207}{I add the numbers of the Spanish version, f. 41v, noting in parentheses the discrepancies of f. 56v. Limits of the eclipses of the sun: 159° 44′ – 197° 16′ (190° 57′), 0° – 20° 16′, 348° 21′ (348° 57′) – 360°. Limits of the moon: 165° 53′ (165° 13′) – 194° 47′, 0° – 14° 47′, 345° 13′ – 360°.}, al-Battānī would have put the distance of the moon from the node needed for the contact of the discs at 20° 16′ to the north and 11° 16′ to the south; Ptolemy at 20° 41′ and 11° 22′. But it is not impossible that for the 191° of my emendation the 190° of the codex should be kept, and then 349° \AR{سمط} for the codex's \AR{سمه} 345° (an error very easy in the Maghribi script) and \AR{سمح} 348°; the distances from the node then become 20° 16′ and 10° 26′. — But I now think that the true numbers \emph{are other than those I had accepted in printing the tables.}

That the reason for the doubt in emending may appear better, I shall set out the method by which Ptolemy fixed the limits of the \emph{solar eclipses}. Let \Gr{Σ} be the sum of the semidiameters of the sun and the moon in eclipses, or the distance of the centers needed for a contact. The parallax of the moon cannot be neglected; Ptolemy considers that the greatest parallax in latitude that can occur in all the seven climes of the earth, contained between Meroë (whose longest day is 13\textsuperscript{\itshape h}) and the mouths of the Borysthenes (where the longest day is 16\textsuperscript{\itshape h}), is 58′ to the south and 8′ to the north; and that the greatest lunar parallaxes in longitude are then 15′ (in Scorpio and Pisces) and 30′ (in Leo and Gemini). So the apparent latitude of the moon needed for a contact will be at most \Gr{Σ} + 58′ for the northern moon and \Gr{Σ} + 8′ for the southern. From these latitudes, by the tables or by the rule

\LDisp{}{$\displaystyle \text{sin dist. \MoonSym\ from the northern node} = R\,\frac{\text{sin given lat. \MoonSym}}{\text{sin greatest lat. \MoonSym}}\,,$}

\Nal{208}the apparent distances \Gr{Δ} and \Gr{Δ}′ of the moon from the node, or the places of the \emph{apparent} conjunction, are deduced. Let the true conjunction be still to come; let the parallaxes in longitude (15′ for the southern moon, 30′ for the northern)\footnote{These are interchanged. In the computations of the next page the 15′ of longitude go with the 58′ of latitude and give the northern limit, the 30′ with the 8′ and the southern limit; so also with Ptolemy's own numbers, 17° 27′ + 15′ + 3° = 20° 42′ and 7° 52′ + 30′ + 3° = 11° 22′, his northern and southern limits of 20° 41′ and 11° 22′.} be added to the distances \Gr{Δ} and \Gr{Δ}′; the distances D and D′, or the true places of the \emph{true} conjunction, will come out. Let the mean conjunction be still to come; let the quantity

\LDisp{(\Gr{α})}{$\displaystyle \text{greatest equation \SunSym} + \frac{\text{greatest eq. \SunSym} + \text{greatest simple eq. \MoonSym}}{12}\,,$}

which Ptolemy took to be the greatest difference of longitude that can fall between the true place of the true conjunction and the mean place of the mean one, be added to the distances D and D′; the greatest distances of the moon from the node in the \emph{mean} conjunctions, or the \emph{limits of the solar eclipses}, will come out.

So Ptolemy, who, however, Regiomontanus\PrNote{1}{208}{I. de Monteregio and G. Purbachius, \emph{Epitome in Cl. Ptolemaei magnam compositionem}, Basel 1543, book VI, prop. VII, p. 118.} points out, erred in computing D and D′; for not the parallaxes in longitude were to be added, but a twelfth of them, because in the time in which the moon runs through the space of the parallax in longitude the sun completes a twelfth of it. — Al-Battānī, ch. XXX (vol. I, p. 58), puts the greatest angular semidiameter of the sun in eclipses at 16′ 50″, the greatest of the moon at 17′ 40″; so the sum of the semidiameters is 34′ 30″. Had he used \emph{Ptolemy's parallaxes}, he would have found

{\small\LTab{lrcrcr}{the latitude of the southern {☾} & 34′ 30″ & + & 58′ 0″ & = & 1° 32′ 30″ \\
the latitude of the northern {☾}\footnotemark{} & 34′ 30″ & + & 8′ 0″ & = & 0° 42′ 30″, \\}}\footnotetext{The labels of these two rows are interchanged: the 58′ belong to the northern moon, as the text says above and as the apparent latitudes «1° 31′ 20″ to the north, 0° 41′ 20″ to the south» below; see the note above on the parallaxes in longitude.}

to which latitudes the distances from the node 17° 58′ 48″.6 and 8° 9′ 16″ answer\PrNote{2}{208}{So by the logarithmic tables and by al-Battānī's formula mentioned on the previous page. From al-Battānī's tables, vol. II, p. 78, in which the interpolation is rougher because of the interval of 1° in the argument of the tables, 17° 59′ 48″ and 8° 9′ 18″.}. To al-Battānī the greatest equation of the sun is 1° 59′ 10″, the greatest simple equation of the moon 5° 1′; so (\Gr{α}) is 2° 34′ 10″. Hence the distances will come out:

{\small\LTab{rrcrrcrrcrrcrr}{\multicolumn{5}{c}{\emph{by Ptolemy's method}} &  & \multicolumn{5}{c}{\emph{by the same, corrected}} \\
17° & 59′ &  & 8° & 9′ &  & 17° & 59′ &  & 8° & 9′ \\
 & 15 &  &  & 30 &  &  & 1 &  &  & 3 \\
2 & 34 &  & 2 & 34 &  & 2 & 34 &  & 2 & 34 \\
\midrule
20° & 48′ &  & 11° & 13′ &  & 20° & 34′ &  & 10° & 46′ \\}}

But the distances computed by either method do not agree with the numbers of the codex. I shall take up the computations again, supposing that al-Battānī neglected the small difference he had found in the semidiameter of the sun and used the \emph{Ptolemaic} amount (15′ 40″); the sum of the semidiameters is then 15′ 40″ + 17′ 40″ = 33′ 20″. Let the parallaxes in latitude, 58′ and 8′, be added to it; the apparent latitudes 1° 31′ 20″ to the north and 0° 41′ 20″ to the south will come out, as in the \emph{Almagest}. From them the apparent distances from the node 17° 44′ 45″ and 7° 55′ 45″ are deduced by our logarithmic tables, 17° 45′ 42″ and 7° 55′ 45″ by al-Battānī's tables. But let us suppose that al-Battānī accepted the amounts that Ptolemy had found by a rougher computation, 17° 27′ and 7° 52′. To these latitudes let the parallaxes in longitude, 15′ and 30′, be added; to each sum let the quantity (\Gr{α}) be added according to \emph{al-Battānī's} equations of the luminaries, that is, 2° 34′ (according to Ptolemy's equations 3°); there will come out

{\small\LTab{rcrcrcr}{17° 27′ & + & 0° 15′ & + & 2° 34′ & = & 20° 16′ \\
7° 52′ & + & 0° 30′ & + & 2° 34′ & = & 10° 56′. \\}}

The first number agrees exactly with the northern limits of the codex; the second agrees with the southern ones if \AR{نو} 56′ is restored for \AR{يو} 16′ of the codex, \AR{د} 4′ for \AR{نج} 53′ and \AR{نز} 57′ of the codex, and \AR{سمط} 349° (as I had already proposed above) for \AR{سمه} 345° and \AR{سمح} 348° of the codex. \Nal{209}— I ask therefore that here and on p. 88 \emph{the limits of the eclipses of the sun be corrected thus:}

{\small\LTab{lrrcrrrcrrr}{ & 159° & 44′ &  &  & 0° & 0′ &  &  & \emph{349°} & \emph{4′} \\
 & \emph{190} & \emph{56} &  &  & 20 & 16 &  &  & 360 & 0 \\}}

Regiomontanus, loc. cit., states that al-Battānī found 20° 12′ and 10° 40′; how he computed these numbers I do not know. — Ḥabash, ff. 122r and 133r, kept Ptolemy's limits.

\emph{The limits of the eclipses of the moon} could be restored with full certainty:

{\small\LTab{lrrrrrrl}{ & 165° & … & \emph{355°} & \emph{53′} & 165° & 13′ & \AR{سنه} wrongly for \AR{قصه}, and \AR{نج} for \AR{يج} \\
 & 194 & 47 & \emph{167} & \emph{44} & 194 & 47 & \AR{قصز} wrongly for \AR{قضد}, and \AR{مد} for \AR{مر} \\
\midrule
 & 0 & 0 & 0 & 0 & 0 & 0 &  \\
 & 14 & 47 & 14 & 47 & 14 & 47 &  \\
\midrule
 & 345 & \emph{53} & 345 & \emph{53} & 345 & 13 & \AR{نج} wrongly for \AR{يج} \\
 & 360 & 0 & 360 & 0 & 360 & 0 &  \\}}

From this it is clear that al-Battānī put the greatest distance of the moon from the node in the \emph{mean} oppositions, for a contact with the shadow, at 14° 47′. The computation is easy. In eclipses he found (vol. I, p. 58) the greatest semidiameter of the moon to be 17′ 40″, the greatest of the shadow 46′ 0″; their sum is 1° 3′ 40″, to which latitude the distance from the node 12° 16′ 23″ answers by our logarithmic tables, 12° 16′ 25″ by al-Battānī's tables, vol. II, p. 78. No doubt al-Battānī accepted the rougher value 12° 13′, very near the 12° 12′ of the \emph{Almagest}; with the quantity (\Gr{α}), or 2° 34′, added to it, 14° 47′ come out. — Strangely Regiomontanus, VI, 8, p. 119, by a conjecture of his own: «Albategni, however, says that the limit is 14 degrees 15 minutes». — Ḥabash, f. 122r, keeps Ptolemy's amount, that is, 15° 12′ from the node.

\setcounter{footnote}{0}\NHead{T09}{On pp. 33–54: the geographical tables}{On pp. 33\9040\02354: the geographical tables}

They are mentioned in vol. I, pp. 20, 30, 73, 137 (l. 2), that is, in chs. VI, XIV, XXXIV and LVI. — The Arabic text, in which I have kept the numbers of the codex unchanged, is in vol. III, pp. 234–41.

J. Lelewel had already edited them in Arabic and French and explained them, \emph{Géographie du moyen âge}, Breslau 1852, vol. IV, Épilogue, pp. 61–100 (the tables, with notes, pp. 64–93), from a tracing of the Escorial codex made on transparent paper. But since he hardly knew the language and lacked many Arabic aids, the distinguished man could not always propose good emendations and conjectures, nor judge rightly of the place of the tables in the history of geography. The two maps too that he tried to construct after al-Battānī's ideas must be corrected in very many places.

I have edited the same tables in Italian and explained them with many notes and a prefatory dissertation in my \emph{Le tabelle geografiche d'al-Battâni}, Turin 1898, printed separately from Guido Cora's \emph{Cosmos}, series II, vol. XII, pp. 161–83. What I wrote then I give here and in the notes to the tables themselves, enlarged and here and there also corrected.

The longitudes and latitudes of the chief cities are given in all the astronomical works of the Arabs, and in the Handy Tables of Theon of Alexandria. They are missing in the \emph{Almagest}, because Ptolemy, as he himself says in II, 12 (ed. Halma, vol. I, p. 148), intended to publish the Geography separately.

From the very headings of the tables (vol. II, pp. 33 and 37), and from what he says in vol. I, pp. 19–20, it is plain that al-Battānī took the positions of the cities from the \emph{Book of the Figure of the Earth} \Nal{210}(\emph{Kitāb ṣūrat al-arḍ}), in which the longitudes and latitudes had been derived either from astronomical observations or from itineraries «in a way nearest to the truth» (p. 20, ll. 4 and 9). He also adds, p. 20: We have made these geographical tables «following the description (\emph{rasm}) that we found in the known book \emph{of the Figure of the Earth}\PrNote{1}{210}{Plato adds: «which is called \emph{Geography}».}; we have also recorded separately the middle places of the provinces and regions, which are 94, as Ptolemy\PrNote{2}{210}{See vol. I, p. 20, note 2.} did. But in this book [of the Figure of the Earth] errors of the longitudes and latitudes are found». At the end of chapter XIV too (vol. I, p. 30) he warns: «The latitude of a place found from the table of the latitudes of the cities is only near the truth, and not so certain as a latitude known by observations». That al-Battānī did not put much trust in those longitudes is also clear from the fact that in vol. I he took the intervals between the meridian of al-Raqqa and the meridians of Alexandria and Antioch somewhat different from those that come out of the tables. For he put:

{\small\LTab{lll}{vol. I, p. 56, l. 26: & between al-Raqqa and Antioch & \emph{more than} 10\textsuperscript{\itshape m} = 2° 30′ \\
vol. I, p. 57, ll. 22–23: &  & \emph{about} 1/4 of an hour = 3° 45′ \\
in the tables, nos. 150 and 142: &  & 73° 15′ − 69° 0′ = 4° 15′ \\}}

the Ptolemaic longitude of Antioch being kept. On our maps the interval is about 2° 55′. — Likewise

{\small\LTab{ll}{vol. I, p. 42: & between al-Raqqa and Alexandria \emph{about} 2/3 of an hour = 10° 0′ \\
in the tables, nos. 150 and 109: & 73° 15′ − 60° 30′ = 12° 45′ \\}}

the Ptolemaic longitude of Alexandria being kept. On our maps the interval is 9° 12′.

The latitudes of the cities of Mecca (no. 103), Ḥarrān (no. 152) and Baghdad (no. 168), however, he also used in vol. II, p. 67, as they are given in these geographical tables. The position of al-Raqqa he determined by his own astronomical observations.

Now we must investigate what that «\emph{Book of the Figure of the Earth}, which is called \emph{Geography}», was. Comparing the positions of al-Battānī's tables with those that Abū l-Fidāʾ\PrNote{3}{210}{\emph{La Géographie d'Aboulféda, texte arabe publié par Reinaud et Mac Guckin de Slane}, Paris 1840 (translated into French by Reinaud and Guyard, Paris 1848–83, 3 vols.); from the work of al-Khwārizmī, which he mostly calls \emph{rasm}, he excerpted the longitudes and latitudes of 92 cities.} gives here and there after al-Khwārizmī, Lelewel thought that it was the book \emph{of the Figure of the Earth} written by Muḥammad ibn Mūsā al-Khwārizmī by order of the caliph al-Maʾmūn\PrNote{4}{210}{His positions rested on Ptolemy's \emph{Greek} maps (not on a Syriac version of the Geography, as our scholars often say), to which he had made many corrections, often excellent ones. See what I have set out in \emph{al-Ḫuwārizmī e il suo rifacimento della Geografia di Tolomeo}, in Memorie della R. Accademia dei Lincei, Classe di scienze morali, series V, vol. II, 1894–95, pp. 3–53. — See vol. I, p. 312, note 4.}. But when the matter is weighed better, and the whole book of al-Khwārizmī is read, which now exists in a codex of the Library of Strasbourg, it is at once clear that that opinion must be rejected. The Greek names are often written in one way by al-Khwārizmī and in another by al-Battānī; compare the former's \emph{Ghermāniyā, Muwesiya, Janjis, Nighīrā, Qadabathmūs} with the latter's \emph{Jehrmāniyā, Muwehsiyā, Ghanjis, Nijīrā, Qāṭābathmūs}. The Greek letter \Gr{γ} is always rendered \AR{غ} \emph{gh} by al-Khwārizmī\PrNote{5}{210}{\emph{Janjis}, because this is the Arabic form of the name of the river.}, by al-Battānī now \AR{غ} \emph{gh}, now \AR{ج} \emph{j}: \emph{Ghāliyā, Belghīqī, Yāzūghūs, Lūghdunīsiyā, Eghifṭos, Ghālāṭiyā, Faflāghūniyā, Ghanjis} (no. 89), \emph{Jehrmāniyā, Ṭijiṭāniyā, Frūjiyā, Nijīrā, Frūjis} (no. 116). Al-Khwārizmī determines the middle places of 56 provinces in longitude and latitude, al-Battānī those of 93 provinces (which are the \Gr{ἐπαρχίαι} or \Gr{χῶραι} of Ptolemy), differing from al-Khwārizmī in the geographical coordinates too. Moreover, leaving aside eight names (nos. \Nal{211}102, 112, 203, 216, 230, 231, 233, 249) whose reading is too uncertain, 58 cities occur in al-Battānī's tables that are missing in al-Khwārizmī. Of the positions of the 172 cities whose names are certain in al-Battānī's codex, 68 come from Ptolemy's \emph{Geography}\PrNote{1}{211}{Nos. 94–101, 105–111, 113, 114, 116–128, 130, 132–136, 139, 140, 142, 144, 145, 149, 158 (?), 171, 173, 179, 181, 182, 191, 199, 200, 204, 205 (?), 206 (?), 212–215, 217–220, 223–225, 232, 272, 273.}, 57 from al-Khwārizmī (with 10 degrees added in the longitudes\PrNote{2}{211}{Nos. 115, 143, 152, 164, 168, 169 (?), 170, 174–177, 183 (?), 184–187, 188 (?), 190, 194–196, 198, 210, 212, 227, 234–248, 250, 252, 254–261, 262 (?), 263, 264, 267–269, 271.}), and finally 47 from \emph{another Arabic source}, but fitted more or less successfully to Ptolemy's maps\PrNote{3}{211}{Nos. 103, 104, 129, 131, 137, 138, 146, 147, 148 (?), 150 (from al-Battānī's observations), 151, 153–157, 159–163, 165–167, 172, 178, 180, 189, 192, 193, 197, 201, 202, 207, 208, 209, 211 (?), 221 (?), 222 (?), 226, 228, 229 (?), 251 (?), 253, 265, 266, 270.}. Of the cities not mentioned by al-Khwārizmī, these are the ones whose positions agree with the Ptolemaic\PrNote{4}{211}{I mark in sloping letters the Greek names that were unknown to almost all the Arabs.}: \emph{94, 97, 98, 99, 100, 101, 105, 106, 108, 110,} 111, 114, 134, 139, 140, 171, 173, 179, 191, 200, 204, \emph{205, 212,} 213, \emph{215, 217, 218,} 219, 220, 223, 224, 225, \emph{232, 272}; and these the ones whose longitudes and latitudes come from another source\PrNote{5}{211}{With an asterisk ∗ I mark the cities to which nothing in Ptolemy's Geography answers.}: 137, ∗141, ∗155, ∗157, ∗159, ∗160, 163, ∗165, ∗166, ∗180, 201, 202, 207, 208, ∗209, 211, 221, \emph{222}, ∗226, ∗228, 229, ∗249, 265, ∗266.\footnote{The three lists of Nallino's notes 1–3 hold 68, 57 and 47 numbers, as the text says, together the 172 certain names; but 212 stands in both the first and the second list, and 141, which the text counts among the cities from another source, stands in none. The text's own list of these cities also holds 249, one of the eight uncertain names set aside above.}

So the author of the \emph{Book of the Figure of the Earth} had at hand Ptolemy's Geography and al-Khwārizmī's work, to which he added not a few things. He knew Ptolemy translated into \emph{Syriac}\PrNote{6}{211}{A Syriac version was still extant in the tenth century, as the \emph{Kitāb al-Fihrist}, p. 268, attests. — The first Arabic version seems to be the one that al-Kindī had had made for his own use in the first half of the ninth century (\emph{Fihrist}, loc. cit.).}, or into \emph{Arabic} from the \emph{Syriac}; for a Syriac origin is betrayed by \emph{eh} for \Gr{ε} in \emph{Brehṭanīqī, Jehrmāniyā, Mehṭānīsā, Muwehsiyā, Qehsarensiyā, Lehfṭis}, by the biblical \emph{Kūsh} for \Gr{Αἰϑιοπία} (nos. 45 and 46), and perhaps by \emph{Asdūd} (no. 213) for Azdūd. Two villages are mentioned, \emph{Ḥuwwārīn} (no. 208) and \emph{Ūrim} (no. 204), almost unknown to the Arab geographers but, as seats of bishops, not seldom celebrated by \emph{Syro-Christian} writers. Nor should it be passed over that the geography of chapter VI (see the note in vol. I, pp. 166–77) and the chronology of vol. II, pp. 1–3, also flowed from a \emph{Syriac} archetype, and perhaps the rose of the winds of vol. II, p. 92 as well. Perhaps the «Book of the Figure of the Earth, which is called Geography» is an Arabic recension of Ptolemy's work composed by the very famous Ḥarrānian Thābit ibn Qurra (211–288 H, 826–901), most skilled in Greek and Syriac. For it is likely that in the ninth century Thābit translated Ptolemy's Geography, not without changes, so that it might answer better to the new times, and that al-Battānī chose from it the cities, above all of \emph{Syria} and \emph{Mesopotamia}, that seemed to him the chief ones.

In the passage of chapter VI quoted before and in the heading of the tables (vol. II, p. 33) the provinces whose middle points are given are said to be 94; as many are enumerated in the eighth book of Ptolemy's Geography. But afterwards we find only 93 in the tables; this may have arisen from the negligence of the copyists, or also from some confusion of the author, the cause of which is Ptolemy himself. For in book VIII, § 3 of the general survey, he states that Europe comprises 34 or 35 regions, Libya 12 and Asia 49, whose sum is 95 or 96; but in § 4 he says that they are 87! In the same eighth book, ch. 29, he gives Europe 34 provinces, Libya 12 and Asia 49 (so the sum is 95); but afterwards he names only 46 in Asia, so that the sum becomes 92. Yet in book VIII, ch. 29, § 29, Ptolemy himself makes the sum and finds 94! Nor are other small discrepancies lacking, if all this is compared with the first seven books.

In the tables that al-Battānī excerpted from the \emph{Book of the Figure of the Earth}, the provinces of \emph{Europe} answer exactly to Ptolemy's, apart from a small difference pointed out in the notes to nos. \Nal{212}15 and 16; of \emph{Africa}, \Gr{Μερόη} is missing (which, however, in the general survey of Ptolemy's fourth book is not held to be an \Gr{ἐπαρχία} distinct from the others), but Numidia, as in the survey of the fourth book, is distinguished from the province of Africa, so that the number of the regions is still 12. Discrepancies and errors also occur in the \emph{Asiatic} provinces. Phrygia and Paphlagonia, which in Ptolemy belong the one to Asia Proper and the other to Galatia, become two separate provinces in al-Battānī's tables, and their addition compensates for Arabia Deserta and Mesopotamia, which are strangely left out. There are two errors of little importance in nos. 51 and 66; a far greater one in no. 92, because the region of the Ḥimyarites is already contained in no. 75, and in this way the Asiatic provinces become 47 instead of 46. — Other things too must be noted. The provinces of \emph{Europe} and \emph{Africa}, and of \emph{Asia} down to no. 68, are designated by the Greek names unchanged, or at most translated into Arabic; but from no. 69 on, the names of the provinces used by the Arabs are put in place of the Greek ones. Not always rightly, for Ṭabaristān is placed in the far East to represent \Gr{Σηρική} (no. 83), and the latitude of the region of Farghāna is lessened by seven degrees so that it answers to the Paropanisadae. — In the latitudes and longitudes of the provinces from 21 to 93 the codex leaves out the minutes; for what reason I do not know. — The positions of all the provinces are the means between the extreme longitudes and latitudes that Ptolemy assigns to each province.

Of far greater weight than the table of the provinces is the series of the cities, in which the Greek tradition contends with the new geographical studies of the Arabs.

In \emph{Africa} few cities are mentioned, and these, except the Egyptian ones, with names and positions wholly Ptolemaic\PrNote{1}{212}{\emph{Madīnat al-Ṭīb} (no. 238) must be excepted, which is indeed of Greek origin but taken from al-Khwārizmī, from whom \emph{Dunqula} (no. 257) also comes.}; Egypt, however, comprises Arabic names and Khwārizmian positions, though both Oases, Diospolis Magna and Alexandria betray a Greek origin. \emph{Europe}, that is, the four cities of Rome, Ṭrāqiya (?), Athens and Constantinople, is wholly Ptolemaic, as are \emph{Asia Minor} (except ʿAmmūriya) and the far \emph{East} of Asia (Thinae and Sera). \emph{India, Turkestan} and \emph{Persia} are taken from al-Khwārizmī, 10 degrees being always added to the longitudes\PrNote{2}{212}{The cause of this I shall set out below. — Strangely, \emph{Tubbat} (no. 186) and \emph{al-Mayd} (no. 239) did not receive the increment of longitude; perhaps through an error of the copyists.}; of the Ptolemaic positions only Harāt (no. 191) and Nisibis in Harāt (no. 232) remain, which thus differ much from the other cities of Persia. In \emph{Armenia} and the \emph{Caucasian} regions the author has al-Khwārizmī as his guide, but he changes his coordinates somewhat, so as to be able to fit those positions in some way with the Ptolemaic ones of Asia Minor and the Khwārizmian ones of Persia. But strangely, together with Dabīl, Jurzān, Taflīs, Bardhaʿa and others, Madīnat al-Abwāb (no. 200), or the Gates of Albania, appears in the same position as in Ptolemy!

Above all in \emph{Syria}, \emph{Mesopotamia} and \emph{Arabia} the author's hard labor of reconciling Ptolemy with al-Khwārizmī appears. In \emph{Syria} and \emph{Mesopotamia} more than half the positions are Ptolemaic\PrNote{3}{212}{Nos. 110–114, 119–128, 130, 132–136, 139, 140, 142, 144, 145, 148, 149, 153, 156, 158, 163 (?), 171, 173, 199, 202–205, 207, 211–213, 219, 222 (?), 223–225, 272, 273.}; many others are of Arabic origin but fitted to the Greek ones\PrNote{4}{212}{Nos. 129, 131, 137, 138, 141, 150, 151, 154, 155, 157, 159–162, 180, 201, 206, 208, 209, 220, 221, 226, 228, 229 (?).}; only 11 are taken from al-Khwārizmī without changes (except the 10° added to the longitudes), namely al-Ramla, Āmid, Ḥarrān, Baghdad, Surra man raʾā, al-Kūfa, al-Baṣra, Wāsiṭ, Ḥulwān, Beirut and Hīt. So the position of Beirut (no. 227) is a real monster, if it is compared with the other cities of Syria. — In \emph{Arabia} 17 positions are taken from al-Khwārizmī; but al-Ṭāʾif, al-Jār, al-Yamāma and the unverified place of the city of Mecca show another origin, and cannot be reconciled with the Khwārizmian ones. \Nal{213}Of the Ptolemaic map only Sāffārā (no. 97), the island of Serapis (no. 98) and perhaps no. 230 have survived.\footnote{These lists do not wholly agree with those of p. 211 (notes 1–3): 148, 153, 156, 163, 202, 207, 211 and 222 stand here among the Ptolemaic positions but there among those from another source, and 206 and 220 the other way round; note 3 here also holds 112 and 203, two of the eight uncertain names, and 119–121, which the list of regions below puts in Asia Minor. Of the eleven cities named in the text, the list of p. 211 puts Āmid (146) among the positions from another source, and the list of regions puts Ḥulwān (198) in Persia; the Syrian and Mesopotamian numbers that p. 211 gives to al-Khwārizmī are eleven too, but with Rāfiya (212) and ʿAbbādān (268) in place of these two. In Arabia that list gives al-Khwārizmī 15 numbers (184, 185, 234–237, 240–247, 254), not 17.}

It is plain enough that the author of the \emph{Book of the Figure of the Earth}, not daring to reject the Greek tradition altogether, did not always blend his sources successfully. Sure traces of this are also found in some later astronomers, who almost copy out the geographical tables of older authors, sometimes keeping uncertain and useless things, as I have shown in the notes to nos. 234, 235, 238, 239 and 240.

To three places, namely Mecca (no. 103), al-Raqqa (no. 150) and Baghdad (no. 168), \emph{mumtaḥan}, «[position] tested, verified», is added. Without doubt the position was verified by his own astronomical observations as regards al-Raqqa; by those of others as regards Baghdad, for the coordinates of this city are the same as al-Khwārizmī's, and the longitude had been so determined already by the astronomers of the caliph al-Maʾmūn in \emph{al-zīj al-mumtaḥan}, «the tested astronomical work», as al-Masʿūdī, \emph{al-Tanbīh}, p. 45, attests. The position of Mecca seems to have been fixed by al-Battānī himself, but I think that its longitude in the codex is affected by an error. — Why al-Battānī did not correct the position of Antioch by his own observations I do not know.

It remains for me to say something about the \emph{prime meridian}. In my dissertation \emph{Al-Ḫuwârizmî e il suo rifacimento} etc., pp. 24–25, I showed that al-Khwārizmī's prime meridian is the same as Ptolemy's meridian of the \emph{Fortunate Isles}; but that, since the Arab had most happily lessened Ptolemy's longitude of the Mediterranean Sea by 9° or 10°, and by about 10° the positions east of this sea as well, the later Arab geographers wrongly thought that \emph{al-Khwārizmī's prime meridian differed from Ptolemy's} and passed along the coasts of \emph{Western Africa}, 10° east of the Fortunate Isles. — Al-Battānī says, vol. I, pp. 19 and 20, that the longitudes are counted «from the Inhabited Islands (\emph{al-jazāʾir al-ʿāmira}), which are in the sea of the Western Ocean (\emph{ūqiyānus al-gharbī})»; but in these tables the longitudes of all the places taken from al-Khwārizmī are always \emph{increased} by 10°\PrNote{1}{213}{See p. 211, note 2.}\footnote{The print has «p. 21»; the note meant is note 2 of p. 211, the list of the positions taken from al-Khwārizmī.}. Hence it is plain that already the author of the \emph{Book of the Figure of the Earth} wrongly believed al-Khwārizmī's prime meridian to differ from Ptolemy's, and in this way set up a new and false meridian of the Fortunate Isles, which made void the excellent correction that al-Khwārizmī had made to the longitude of the Mediterranean. In this way, indeed, the author of the \emph{Book of the Figure of the Earth} could reconcile al-Khwārizmī's longitudes with Ptolemy's well enough; but he would have achieved the same thing, and far better, if he had kept al-Khwārizmī's longitudes and lessened Ptolemy's by about 10 degrees east of the Mediterranean.

Since the cities are mentioned in these tables in no fixed order, it seemed good to add a survey of them, distributed by regions.

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Europe}} \\
Athens & 217 & Rome & 181 &  &  \\
Constantinople & 182 & Ṭrāqiya (?) & 218 &  &  \\}}

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Africa}} \\
Akhmīm & 250 & Dunqula & 257 & Nigira & 95 \\
Alexandria & 109 & al-Faramā & 195 & Oasis maior & 108 \\
Auxume & 215 & al-Fusṭāṭ & 178 & Oasis minor & 101 \\
Catabathmus magnus & 107 & Gira metropolis & 94 & al-Qulzum & 252 \\
Carthage & 105 & Iarzitha (? \AR{سونا ثليا}) & 96 & Qūṣ & 251 \\
Dimyāṭ & 177 & Leptis magna & 106 & Syene & 188 \\
Diospolis magna & 100 & Madīnat al-Ṭīb & 238 & Tinnīs & 194 \\}}

\Nal{214}{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Asia Minor}} \\
Adhana & 120 & Malaṭya & 143 & Ṭarasūs & 119 \\
ʿAmmūriya & 183 & al-Maṣṣīṣa & 121 & Trapezus & 265 \\
ʿAyn Zarba & 179 & Rhodes & 117 & Zibaṭra & 214 \\
Laodicea Phrygia & 116 & Salamis in Cyprus (?) & 118 &  &  \\}}

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Armenia}} \\
Bardhaʿa & 167 & Jurzān & 187 & Madīnat al-abwāb & 200 \\
Dabīl & 165 & Khilāṭ & 164 & Taflīs & 166 \\}}

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Arabia}} \\
ʿAdan (Aden) & 185 & Mārā & 235 & Sapphara & 97 \\
Alqis (Ocelis?) & 234 & Mahra & 244 & Island of Serapis & 98 \\
al-Baḥrayn & 246 & Mecca & 103 & Tabāla & 245 \\
\AR{برهور} & 236 & \AR{مصره} & 249 & al-Ṭāʾif & 193 \\
al-Jār & 253 & \AR{المعلى} & 240 & al-Yamāma & 192 \\
Jurash & 243 & ʿUmān & 247 & Yathrib (Medina) & 104 \\
Ḥaḍramawt & 237 & Sabaʾ & 242 & Ẓafār & 241 \\
Hajar & 254 & Ṣanʿāʾ & 184 &  &  \\}}

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Syria and Palestine}} \\
ʿAkkā & 127 & Jisr Anṭākiya & 180 & al-Ramla & 115 \\
ʿAmawās & 211 & Jubayl & 202 & al-Rastan & 129 \\
Antioch & 142 & Ḥalab (Aleppo) & 136 & al-Ruṣāfa & 201 \\
Aradus & 272 & Ḥamāh & 130 & Rūsis & 225 \\
Asdūd & 213 & Ḥimṣ & 128 & Sabasṭiya & 114 \\
ʿAsqalān & 113 & Hīt & 271 & Salamiyya & 131 \\
Baʿlabakk & 134 & Ḥuwwārīn & 208 & Sanja & 223 \\
Bayt al-Maqdis (Jerusalem) & 273 & ʿIrqa (ʿArqa) & 124 & Ṣaydāʾ (Sidon) & 126 \\
Bayt Jibrīn & 228 & al-Iskandarūna & 219 & Shayzar & 206 \\
Beirut & 227 & Laodicea & 122 & Ṣūr (Tyre) & 125 \\
Caesarea Panias & 110 & Maʿarrat al-Nuʿmān & 138 & Tadmur (Palmyra) & 135 \\
Damascus & 133 & Orthosia & 222 & Tall Mannas & 207 \\
Dulūk & 140 & Qārā & 226 & Tripolis & 123 \\
Fāmiya & 132 & Qinnasrīn & 137 & Ūrim & 204 \\
Filasṭīn & 111 & Qūrus & 139 & Wajh al-ḥajar & 221 \\
Jabala & 224 & Raʿbān & 141 & Zughma & 205 \\
Jindāris & 220 & Rāfiya & 212 &  &  \\}}

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Mesopotamia}} \\
ʿAbbādān & 268 & Ḥarrān & 152 & Raʾs al-ʿayn & 156 \\
Āmid & 146 & Kafar Tūthā & 157 & al-Ruhāʾ (Edessa) & 153 \\
al-ʿĀqūl & 209 & al-Kūfa & 170 & Shimshāṭ & 144 \\
Arzan & 147 & Manbij & 154 & Sinjār & 163 \\
Babel & 171 & Māridīn & 160 & Sumaysāṭ & 148 \\
Baghdad & 168 & al-Mawṣil (Mosul) & 162 & Sūrā & 229 \\
Balad & 161 & Mayyāfāriqīn & 145 & Surra man raʾā (Sāmarrā) & 169 \\
Bālis & 149 & Naṣībīn & 158 & Tall Mawzan & 155 \\
al-Baṣra & 174 & Nineveh & 173 & Wāsiṭ & 176 \\
Ctesiphon (al-Madāʾin) & 199 & Qirqīsiyāʾ & 151 &  &  \\
Dārā & 159 & al-Raqqa & 150 &  &  \\}}

\Nal{215}{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Persia}} \\
Āmul & 263 & Khuwayy & 266 & al-Rūyān & 258 \\
Dunbāwand & 262 & al-Muḥammadiyya & 259 & Sarakhs & 270 \\
Jīruft & 255 & Nisibis Ariae & 232 & Sāriya & 264 \\
Hamadhān & 210 & Qaṣr al-milḥ & 260 & Sīrāf & 175 \\
Harāt & 191 & Qazwīn & 190 & al-Sīrajān & 261 \\
Ḥulwān & 198 & Qumm & 197 & Ṭūs & 269 \\
Kābul & 256 & al-Rayy & 172 &  &  \\}}

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{India and Eastern Asia}} \\
al-Daybul & 189 & Usrūshana & 267 & Tubbat & 186 \\
al-Mayd & 239 & Sīrās & 231 & al-Ṭurāraband & 196 \\
al-Nīrūn & 248 & Thinae & 99 &  &  \\}}

{\small\LTab{lrlrlr}{\multicolumn{6}{c}{\emph{Uncertain}} \\
\AR{بجلزا} or \AR{بجلنرا} & 102 & \AR{ارام} & 230 & \AR{بلد اور} & 233 \\
\AR{سقراطاوس} & 112 & \AR{جزيل} & 203 & \AR{داڡا مدينة الفرس} & 216 \\}}

How I have corrected the numbers of the codex is plain from the notes themselves; the \emph{Addenda et emendanda} should also be consulted. What Lelewel had already happily conjectured I have always mentioned in its place; I thought it useless also to point out the errors of that distinguished man. I have used Ptolemy's \emph{Geography} in the edition of C. Fr. A. Nobbe, stereotype edition, Leipzig 1881 (3 vols., 18mo); I have used Ibn Yūnus from the Leiden codex (pp. 133–36). The Greek names never current among the Arabic writers I have always marked with an asterisk ∗.

The Spanish version (f. 42v), which it is worth reporting here, excerpted 129 cities from al-Battānī's table, putting before them three other cities of Spain that are missing in al-Battānī. To the cities I add their order numbers in the Arabic text; longitudes and latitudes that are wrong and differ from the Escorial codex I mark with an asterisk ∗; those that are wrong but shared with the Escorial codex I indicate by sloping or italic figures.

{\small\LTab{lrrrrlrrrr}{Cordoua despanna & 9° & 9′ & 38° & 20′ & 56. Tarçoç & 68° &  & 37° &  \\
Toledo & 8 &  & 39 & 20 & 62. ysla de cabroz & 66 &  & 35 & \emph{30} \\
çaragoça despanna & 11 &  & 42 &  & 63. Çorya & 71 &  & 36 &  \\
16. Dalmathya & 46 &  & 42 &  & 66. Tierra de arabigos & ∗60 &  & 29 & ∗31 \\
17. ysla de ythalia & 36 & 40 & 41 & 40 & 68. Assur & 80 &  & 37 &  \\
19. ysla de sardenna & 31 & ∗ & 38 & ∗ & 70. açuç & 83 &  & 34 &  \\
20. cezilia & 39 & ∗ & 37 & ∗ & 71. perssia & 90 &  & 32 &  \\
35. Taniar & 8 &  & 32 &  & 72. azpahen & 96 &  & ∗34 &  \\
37. affrica & 36 &  & 31 &  & 74. poblado de carmen & 99 &  & 25 &  \\
45. cuç desuso degipto & 62 &  & \emph{36} &  & 76. Iorgen & 95 &  & ∗48 &  \\
46. Cuç la de dentro & 50 &  & ∗42 &  & 78. Balach & 116 &  & 41 &  \\
55. arminna la menor & 71 &  & 39 &  & 79. açooth & 114 &  & 45 &  \\}}

{\small\LTab{rp{13.4cm}}{17. & \emph{Ysla}, because in Arabic \emph{jazīra} means both island and peninsula. \\
66. & The minutes of latitude are 31′, perhaps because at this place the Spanish translator had found in his exemplar, to designate 0′, the Arabic negation \AR{لا} (as also happens three or four times in the Escorial codex), which he thought should be taken at its numerical value. \\
72. & Lat. 34° (so \AR{لد}), in the Escorial codex 37° \AR{لر}. Ptolemy, VI, 5, sets the extreme latitudes at 33° and 39°; so the true reading is 36° \AR{لو}, which should be restored on p. 35. \\
79. & He read the name as \AR{الصعد} for \AR{الصغد}. \\}}

\Nal{216}{\small\LTab{lrrrrlrrrr}{81. Turcos de dentro & 120° &  & ∗16° &  & 127. acre & 66° & 50′ & 33° &  \\
82. los turcos de fuera & ∗107 &  & ∗43 &  & 128. hemz & 69 & 5 & 34 &  \\
83. Tabarçathen & ∗162 &  & 45 &  & 130. hama & 69 & 30 & \emph{35} & 20 \\
85. fragana & 116 &  & 35 &  & 133. Damascho & 69 &  & 33 &  \\
86. çarazthen & 108 &  & 29 &  & 134. balbach & 68 & 20 & 33 & 15 \\
87. Tierras dazinge & 115 &  & 29 &  & 136. halab & 71 &  & ∗35 & 50 \\
88. Tierras daçindi & 110 &  & 23 &  & 138. magarat anaomen & 69 & 55 & 34 &  \\
89. India dalle del rio & 132 &  & ∗26 &  & 139. coriz & 70 & \emph{50} & ∗34 & 20 \\
90. India daquen del &  &  &  &  & 142. Anthiochia & 69 &  & 35 & 30 \\
Ryo & ∗180 &  & 22 &  & 143. malthya & 71 &  & 39 &  \\
91. Isla de çarandib & 124 &  & 3 &  & 144. Simxath & 73 & 20 & 38 & 40 \\
92. comedio de he- &  &  &  &  & 150. Arraca & 73 & 15 & 36 & ∗47 \\
myar & \emph{102} &  & 12 & 30 & 152. harran & 73 &  & 36 & 40 \\
93. Tierras daçin & 177 &  & 22 &  & 153. azuhe & 72 & ∗ & ∗50 & ∗37 \\
102. Hara & 43 &  & 23 & 30 & 156. Raçaalahyn & 74 &  & 36 & 50 \\
103. mecha & 71 &  & 21 & 40 & 157. cafartota & 74 & 35 & 37 & 5 \\
109. alexandria degipto & 60 & 30 & 30 & 58 & 159. Dara & 75 & 15 & 37 & 10 \\
104. yaçrib de moho- &  &  &  &  & 160. maraditzh & 75 &  & 37 & 15 \\
mat & 75 &  & 25 &  & 162. almauçil & 78 & 10 & 36 & 30 \\
111. falaztyn & 66 & 15 & 32 & 30 & 163. çiniar & 77 & 30 & 36 &  \\
113. azcalen & 65 &  & 31 & 50 & 164. hylach & 78 &  & 39 & 20 \\
115. arrambla & 65 & ∗7 & 31 & \emph{35} & 167. bardaha & ∗104 &  & 42 &  \\
117. ysla de Rodyz & 58 & 40 & 36 &  & 168. baldach & 80 &  & 33 & 9 \\
118. Çalmaoz & ∗46 & 45 & 35 & ∗50 & 169. curramanrae & 79 & 45 & 34 &  \\
119. Tarçoz & ∗57 & 40 & 36 & ∗50 & 170. Alcufa & 79 & 30 & 31 & 30 \\
120. Edane & 68 & 15 & 36 & 50 & 171. babillonia la anti- &  &  &  &  \\
121. Almaçeyça & \emph{67} & 50 & 36 & 45 & gua & 79 &  & 35 &  \\
122. aladaquia & 68 & 30 & 35 & 5 & 172. Arryo & ∗96 &  & ∗37 & 30 \\
123. Tripolo & 67 & 30 & 34 & 20 & 173. Niniue & 78 &  & 36 & ∗49 \\
124. Tarcha & 68 & 30 & 34 &  & 174. Albaçra & ∗80 & ∗10 & 31 &  \\
125. Çor & 67 &  & 33 & 20 & 175. cayraf & ∗109 & 30 & 29 & 30 \\
126. Çayde & ∗66 & 20 & 33 & 30 & 176. Vaçith & ∗101 & 30 & ∗34 & 30 \\}}

{\small\LTab{rp{13.4cm}}{87. & He read the name as \AR{الزنج} \emph{al-Zinj} for \AR{الرخج} \emph{al-Rukhkhaj}. \\
102. & He seems to have read the uncertain name as \AR{حارا}. \\
103. & He leaves out the tested longitude of the city. \\
109. & The minutes of latitude, 58′ \AR{نح}, are far better than the 18′ \AR{يح} of the Escorial codex, which I kept, not rightly, on p. 38. \\
118. & He found the name written as in the Escorial codex. \\
124. & The corruption of the name seems to be due to the Spanish copyist. \\
153. & He read the name as \AR{الزها} for \AR{الرها}; the numbers were wrongly placed by some copyist, for 72° 50′, 37° 0′. \\
164. & The corruption of the name (for \emph{hylath}) is due to the Spanish copyist. \\
169. & The minutes of longitude as in al-Khwārizmī; less rightly the Escorial codex has 10′, which I kept on p. 42. \\
175. & The minutes of latitude are more correct than the 29′ of the Escorial codex, which I kept on p. 43, and which arose from the number of the degrees wrongly repeated. \\
176. & The degrees of latitude confirm my correction on p. 43: the Escorial codex has 30° \AR{ل}, the Spanish translator 34° \AR{لد}; the true reading is 32° \AR{لٮ} (= \AR{لب}). \\}}

\Nal{217}{\small\LTab{lrrrrlrrrr}{177. Damiatha & 63° & 50′ & 31° & 25′ & 225. Roçyz & 69° & 20′ & 35° & 40′ \\
178. alfiztath & 63 &  & \emph{31} &  & 227. bayroth & 69 & 30 & \emph{33} & \emph{20} \\
181. Rama [sic!] & 36 & 40 & 41 & ∗45 & 235. Tierra del ayman & ∗74 &  & 15 & 15 \\
182. costantinopla & 56 & 40 & 43 & 10 & 236. çipdat en alyaman & 79 &  & ∗33 &  \\
183. amorya & ∗53 & 20 & 39 & 45 & 237. hadramauth & ∗101 &  & 14 & 30 \\
184. çanaaha & 73 &  & ∗64 & 30 & 238. medina datep & ∗102 &  & \emph{4} & 30 \\
185. aaden & 74 &  & \emph{33} & \emph{38} & 241. Dyffar & 88 &  & ∗35 &  \\
188. Tierra de los ne- &  &  &  &  & 242. çabaa & ∗94 &  & 17 &  \\
gros & 65 &  & 22 & 30 & 244. mahra & 74 &  & 18 & 30 \\
191. hara & ∗104 &  & 37 &  & 245. Tabela & 77 &  & 19 &  \\
192. Alyamema & ∗72 &  & 21 & 30 & 246. albahrayn & ∗104 & 20 & 25 & 45 \\
193. Altayf & 74 & 30 & 21 & 20 & 247. Aamen & ∗90 & 30 & 19 & 45 \\
194. Tannyz & 64 &  & 31 & 20 & 248. albayroz & ∗110 & 20 & ∗28 & 30 \\
195. Alfarme & 64 & 40 & 31 & ∗35 & 250. Ahmym & 65 & 30 & 25 & 30 \\
198. haluen & ∗101 &  & \emph{38} &  & 251. cothz & ∗64 & 30 & 24 & 30 \\
200. çipdat de las puer- &  &  &  &  & 252. Alculzum & ∗46 & 30 & ∗37 & 30 \\
tas & 80 &  & 47 &  & 253. Aliar & ∗96 & 30 & 24 &  \\
201. Arroçaffa & 72 & 30 & 35 & 40 & 254. haiar & 83 & 20 & ∗7 & 15 \\
210. hamaden & \emph{60} & ∗4 & ∗39 & 0 & 256. quebul & 110 &  & 28 &  \\
219. Alexandria de per- &  &  &  &  & 257. diola dal nuba & 63 &  & 14 & 15 \\
sia & 69 & 30 & 36 & 10 & 259. Almuhamadia & 100 &  & 31 & 45 \\
221. vasalhaiar & 67 & ∗55 & 34 & 15 & 260. cazhr almahelx & 91 &  & 32 &  \\
222. arçocia & 67 & 35 & 34 & 20 & 261. açabrahan & ∗63 &  & ∗34 & ∗30 \\}}

{\small\LTab{rp{13.4cm}}{177. & The minutes of longitude, 50′ \AR{ن}, are better than the 30′ \AR{ل} of the Escorial codex, which I kept; al-Khwārizmī has 55′. \\
183. & The numbers, better than those of the Escorial codex, agree for the most part with my corrections. \\
188. & He had before his eyes the same reading as the Escorial codex, \AR{سواد} «the territory and fields of a town», for \AR{سوان} \emph{Suwān}. \\
200. & A rendering of the Arabic name. \\
201. & The degrees of longitude confirm my correction; I do not know whether the minutes are more correct than the 30′ of the Escorial codex, which I kept. \\
219. & «De Persia» was wrongly added by the translator. The minutes of longitude, which agree with Ptolemy's, are more correct than the 0′ of the Escorial codex, which I kept on p. 48. \\
221. & The latitude confirms my corrections (but with 15′ for my 10′). \\
235. & The translator left out the name \emph{Mārā}, which was unknown to him. The minutes of latitude, 15′ \AR{يه}, are better than the 55′ \AR{نه} of the Escorial codex, which I kept. \\
236. & The translator left out the unknown name. \\
238. & On p. 50 the 81 degrees of longitude are a slip of the compositor for 82°. \\
242. & The latitude confirms my correction. \\
248. & He read the name as \AR{البيروز} (Escorial codex \AR{النيروز}). — The degrees of longitude, 110° \AR{قى}, are wrong, but they confirm the correction proposed in my note (102° \AR{قٮ} = \AR{قب}). \\
250. & The degrees of longitude are more correct than those of the Escorial codex, which I kept; the degrees of latitude are as I corrected them. \\
251. & I do not know whether the degrees of latitude are altogether right, but they are far better than those of the Escorial codex. \\
253. & The degrees of longitude are wrong through the carelessness of the Spanish copyist (96° for 69°); the latitude, wrong in the Escorial codex, can now be restored with full certainty on p. 52. \\
257. & The name was wrongly read as \AR{ديولة} for \AR{دنقلة}. \\
261. & The name was wrongly read as \AR{السبرحان} for \AR{السيرجان}. — The minutes of latitude are rightly \AR{لا} in the Escorial codex (the Arabic negation = 0′; see a little above, on no. 66); the translator read \AR{ل} 30′. \\}}

\Nal{218}{\small\LTab{lrrrrlrrrr}{262. denaonth & \emph{135°} & 30′ & 36° & ∗45′ & 269. Tothz & ∗62° &  & 34° &  \\
267. çucia & ∗81 & 10 & 36 & 40 & 273. Iherusalem & 66 & 30 & 31 & 50 \\
268. ahbeden & ∗44 & 55 & 31 &  &  &  &  &  &  \\}}

{\small\LTab{rp{13.4cm}}{262. & The degrees of latitude confirm my correction; I do not know whether the minutes are better than those of the Escorial codex (35′), which I kept. \\
267. & He read the name as \AR{سوسية} for \AR{اسروشنة} (Escorial codex \AR{سروسيه}). \\
269. & The latitude 34° \AR{لد} seems to confirm my correction 37° \AR{لر}. \\}}

It is plain enough that the numbers of the Spanish version teem with more frequent corruptions than those of the Escorial codex, and that the greatest part of these arises from the Arabic script. In nos. 109, 169, 175, 177, 183, 201, 219, 221, 235, 242, 248, 250, 251, 253 and 262, however, better readings occur.

On f. 176r (= vol. III, pp. 241–242), under the title «\emph{Longitudes and latitudes of the known and tested cities and towns of al-Andalus} [i.e. of Spain] \emph{and al-Maghrib} [i.e. of Mauretania]», two series of cities are given, left out in the Spanish version, whose names by themselves show clearly enough that the table was \emph{interpolated}\PrNote{1}{218}{As Lelewel, loc. cit., pp. 95–97, already recognized, although not everything he set out is sound.} by the \emph{western Arab} scribe of the codex, who seems to have lived in the second half of the eleventh century. For (as also on ff. 184r and 185v; see the note on pp. 68–71 of the tables) he mentions the city of \emph{Bijāya}, founded in the year 457 H (which began on 12 Dec. 1064) by al-Nāṣir ibn ʿAlnās on a site where there had been a village of shepherds before, and made the seat of the Ḥammādid dynasty; likewise \emph{Qalʿat Banī Ḥammād}\PrNote{2}{218}{It lay 12 Arab miles, or about 23½ km, north-east of al-Masīla (Msila), on the rocks above the river now called Wād Selmān (which flows into the Shoṭṭ al-Ḥoḍna); its great ruins, called \emph{Qaṣr al-manār}, were described by Blanchet in the \emph{Comptes-rendus de l'Acad. des Inscriptions}, 3 Sept. 1897.}\footnote{Nallino's Addenda et emendanda (Part II, p. XXX) add that G. Marçais, \emph{Revue de l'art musulman en Berbérie} (Revue Africaine, 1906, pp. 412–14), briefly sets out the more recent explorations of the ruins of Qalʿat Banī Ḥammād.}, founded in the last twenty years of the fourth century H (the tenth AD) by Ḥammād ibn Yūsuf Bulukkīn, and the capital of the kingdom until Bijāya was built; but he leaves out \emph{Marrākush}, or Morocco, built in the year 454 H (which began on 14 Jan. 1062) or a little later by Yūsuf ibn Tāshufīn, and afterwards the chief city of the Almoravids, and \emph{Tilimsān} (Tlemcen), a most flourishing town already in the twelfth century.

The places mentioned are those that are usually marked on Hispano-Arabic and African astrolabes. — For correcting the numbers of the first series, which are fairly good in the codex, it helps most to compare the geographical tables of Abraham bar Ḥiyya\PrNote{3}{218}{A table of 23 cities is contained in his Hebrew work \emph{Sēpher hā-ʿibbūr} (Abraham bar Chyiah, \emph{Mathematical and technical chronology of the Hebrews, Nazarites, Mahometans etc. edited by H. Filipowski}, London 1851, p. 120); it is translated into French in Lelewel, vol. I, Prolégomènes, p. L. — The Latins called him Savasorda; he wrote in Spain in the first half of the twelfth century. See M. Steinschneider, \emph{Die Mathematik bei den Juden}, in Bibliotheca Mathematica, ed. G. Eneström, Neue Folge, vol. X, Stockholm 1896, pp. 33–42.} and of Aboul Hhassan\PrNote{4}{218}{He gives the latitudes in ch. XXVI, pp. 202–204, and the longitudes in ch. LXVI, pp. 315–317. All of them are also in Lelewel, Atlas, pp. 6–7.}, whom I mark with the sigla \emph{Abr.} and \emph{Abou.}

\Nal{219}{\small\LTab{lrrrr>{\raggedright\arraybackslash}p{6cm}}{\emph{Cities} & \multicolumn{2}{c}{\emph{Longitudes}} & \multicolumn{2}{c}{\emph{Latitudes}} & \emph{Notes} \\
Aṭrābulus Barqa & 41° & 40′ & 32° & 0′ & \emph{Tripoli of Africa.} — Al-Khwārizmī 40° 40′, 32° 0′; Ibn Yūnus 40° 40′, 33° 0′; Abou. 48° 30′, 33° 15′. \\
Qarṭājanna of Spain & \emph{33} & \emph{45} & 52 & 0 & \emph{Cartagena.} — The longitude is faulty; the latitude agrees badly with the rest. Ibn Yūnus 27° 0′, 52° 0′. \\
Qurṭuba & 27 & 0 & 38 & \emph{38} & \emph{Córdoba.} — The minutes of latitude should be restored as 30′; then everything will agree with Abr. and Abou. \\
Ishbīliya & 25 & 40 & 37 & 15 & \emph{Seville.} — As Abr. and Abou. \\
Ṭulayṭila & 28 & 0 & 40 & 0 & \emph{Toledo.} — As Abou.; Abr. 28° 15′, 39° 52′\footnotemark{}. \\
Gharnāṭa & 27 & 30 & 37 & 30 & \emph{Granada.} — As Abr. and Abou. \\
Shantarīn & 23 & 40 & \emph{45} & 15 & \emph{Santarém.} — The longitude as Abr. and Abou. The degrees of latitude must be corrected to 40°; Abr. 40° 15′, Abou. 40° 0′. \\
Mālaqa\PrMark{1} & 26 & 22 & 37 & 0 & \emph{Málaga.} — As Abr.; Abou. 26° 20′, 37° 0′. \\
al-Mariyya\PrMark{2} & 28 & 0 & 36 & 30 & \emph{Almería.} — As Abr. and Abou. \\
Mursiya & 29 & \emph{29} & 37 & \emph{37} & \emph{Murcia.} — The minutes of longitude and of latitude should be restored as 30′, as Abr. and Abou. have. \\
Balansiya & 30 & 30 & 37 & \emph{37} & \emph{Valencia.} — Abr. 30° 20′, 36° 25′; Abou. 30° 50′, 37° 30′. \\
Saraqusṭa & 29 & 55 & 41 & 30 & \emph{Zaragoza.} — As Abou. \\
Ṭanja & 24 & 10 & 35 & \emph{55} & \emph{Tangier.} — In the latitude \AR{يه} 15′ should be restored for \AR{نه} 55′. Abou. 24° 10′, 35° 10′; the latitude in Arzachel\PrMark{3} and Ibn Yūnus 35° 15′. \\
Fās & 25 & 0 & 33 & 0 & \emph{Fez.} — As Abr.; Abou. 24° 0′, 33° 0′. \\
Sabta & 25 & 40 & 35 & 20 & \emph{Ceuta.} — As Abr. and Abou. \\
Bijāya & 36 & 0 & 36 & 30 & \emph{Bougie.} — Abou. 36° 5′, 36° 0′. \\
al-Qalʿa & \emph{36} & \emph{17} & \emph{36} & \emph{37} & Or \emph{Qalʿat Banī Ḥammād.} — The numbers are faulty; Abou. 35° 40′, 34° 0′. \\}}\footnotetext{The print has «39° 52°».}\PrText{1}{219}{Some Arab writers hold that it should be pronounced \emph{Māliqa}; but the \emph{Tāj al-ʿarūs}, VII, 73, rightly says: \AR{ومالقة بفتح اللام والعامة تكسرها قال الصاغاني وهو غلط واكثر الاندلسيين يضبطونه بفتحها} («and Mālaqa, with \emph{a} after the \emph{l}; the common people say it with \emph{i}; al-Ṣāghānī said that this is an error, and most of the Andalusians vocalize it with \emph{a}»).}\PrText{2}{219}{Yāqūt and others prescribe the spelling \emph{al-Murriyya}, which I took into the text; but the true reading is \emph{al-Mariyya}, «a watch-tower from which approaching enemies are observed», as Dozy established (Edrisi, \emph{Description de l'Afrique et de l'Espagne, texte arabe publié avec une traduction, des notes et un glossaire par R. Dozy et M. J. de Goeje}, Leiden 1866, p. 243, note).}\PrText{3}{219}{From the \emph{Canones super tabulas Toletanas} of Arzachel (al-Zarqālī), translated into Latin by Gerard of Cremona. Lelewel edited the geographical part from the Paris codex 7421, Atlas, p. 16 (see vol. II, Cartes de géographes, pp. 78–80).}

The \emph{second series of cities}, in which Saraqusṭa and Tudmīr (or Mursiya) occur again, is manifestly put together from \emph{two different sources}: one of them gave the longitudes after those who (like al-Khwārizmī, Ibn Yūnus, Arzachel and in part Ibn Saʿīd) followed Ptolemy above all in the far west of Africa and in Spain; the other gave longitudes agreeing with those of the first series.

\Nal{220}{\small\LTab{lrrrr>{\raggedright\arraybackslash}p{6cm}}{\emph{Cities} & \multicolumn{2}{c}{\emph{Longitudes}} & \multicolumn{2}{c}{\emph{Latitudes}} & \emph{Notes} \\
Salāʾ & \emph{10°} & \emph{0′} & \emph{27°} & \emph{0′} & \emph{Salé.} — Probably everything should be corrected thus: 6° 0′, 34° 0′. \\
Aṣīlāʾ & \emph{26} & 15 & 35 & 15 & \emph{Arzila.} — The longitude is faulty; perhaps 6° 15′. \\
Mārida & 8 & 0 & 41 & 55 & \emph{Mérida.} — As Arzachel; compare Ptolemy's \Gr{Αὐγούστα Ἠμεριτα}, 8° 0′, 39° 30′. \\
Madīnat Sālim & 9 & 30 & 40 & 15 & \emph{Medinaceli.} \\
Ṭurṭūsha & 32 & 0 & \emph{37} & 15 & \emph{Tortosa.} — In the latitude perhaps \AR{م} 40° should be restored; Ptolemy (\Gr{Δερτῶσα}) and Ibn Saʿīd have the latitude 40° 0′. \\
Saraqusṭa & 8 & 30 & 41 & 30 & \emph{Zaragoza.} \\
Tudmīr & 10 & 15 & 37 & 30 & \emph{Murcia.} \\
Ghāna\PrMark{1} & \emph{10} & \emph{0} & \emph{17} & \emph{0} & The numbers seem faulty. Ibn Yūnus 15° 30′, 10° 45′; Abou. 18° 0′, 10° 0′; so perhaps the longitude and the latitude should be interchanged. \\
Jayyān & 28 & 0 & 38 & 0 & \emph{Jaén.} — As in the \emph{Liber tabularum Jahen} of an unknown author, translated into Latin by Gerard of Cremona\PrMark{2}; Abou. 27° 30′, 38° 30′. \\
al-Jazīra al-khaḍrāʾ & 26 & 0 & 36 & 30 & \emph{Algeciras.} — Abou. 25° 40′, 36° 0′. \\
Baṭalyūs & \emph{25} & 20 & 39 & 30 & \emph{Badajoz.} — Abou. 24° 32′, 39° 30′; in the longitude perhaps \AR{كد} 24° should be put for \AR{كه} 25°. \\
Qalʿat Rabāḥ & 9 & 20 & 39 & 30 & \emph{Calatrava.} \\}}\PrText{1}{220}{A city and region of the western Sūdān, once very famous among the Arabs. The city is either the present-day \emph{Walāta} \AR{ولاتة} or one very near it; the kingdom, which stretched from the Atlantic to the Niger and was founded about AD 300, was subdued by the Mandingo people in 1203–1204. See P. C. Meyer, \emph{Erforschungsgeschichte und Staatenbildungen des Westsudan}, Gotha 1897, pp. 59–61 (Ergänzungsheft no. 121 zu Petermann's Mitteilungen). — Deceived by some likeness of the name, some have thought that Ghāna is the same city as \emph{Jennē} \AR{جنى}, at the place where the Baulē flows into the right bank of the Niger.}\PrText{2}{220}{In Steinschneider, \emph{Intorno ad alcuni matematici del medio evo ed alle opere da essi composte, lettere a D. B. Boncompagni}, Rome 1863–67, Lettera II: \emph{intorno al libro Saraceni cuiusdam de eris ed al libro Tabule Jahen}, p. 10, note 3. — On the uncertain author of the book see Suter, \emph{Nachträge und Berichtigungen}, p. 170.}

Those that belong, so to speak, to the \emph{Ptolemaic} source in their longitudes are Salé, Arzila, Mérida, Medinaceli, Zaragoza, Murcia and Calatrava.

\setcounter{footnote}{0}\NHead{T10}{On pp. 55–56: the tables of sines}{On pp. 55\9040\02356: the tables of sines}

They are mentioned in vol. I, pp. 10–11 (ch. III), and passim.

I have easily corrected the errors of the codex (74 in 180 numbers of minutes and seconds!) by comparing al-Battānī's sines with the chords of the \emph{Almagest} (I, 9, ed. Halma; vol. I, pp. 38–45), as already corrected by Delambre (see ed. Halma, notes, p. 2). To make the correction more certain I also used the table of sines computed for every 15′ of arc by Aboul Hhassan, pp. 103–114; wherever any doubt arose, I did the computations again with our logarithmic tables. \Nal{221}— Everything agrees very well with Ptolemy; there are occasional discrepancies of +1″ from Aboul Hhassan, in whose table, among the sines of the whole and half degrees (which alone I examined), the following must be corrected:

{\small\LTab{llll}{sin 24° 0′ & = 24\textsuperscript{\itshape p} 24′ 55″ & for the edition's & 24\textsuperscript{\itshape p} 24′ \emph{15″} \\
sin 60° 30′ & = 52\textsuperscript{\itshape p} 12′ 46″ & » & 52\textsuperscript{\itshape p} \emph{13′ 17″} \\
sin 71° 0′ & = 56\textsuperscript{\itshape p} 33′ 52″\footnotemark{} & » & 56\textsuperscript{\itshape p} \emph{43′} 52″. \\}}\footnotetext{So the print; but to the radius 60, sin 24° = 24\textsuperscript{\itshape p} 24′ 15″, sin 60° 30′ = 52\textsuperscript{\itshape p} 13′ 17″ and sin 71° = 56\textsuperscript{\itshape p} 43′ 52″, the values given here as the edition's. The two columns appear to be interchanged.}

\setcounter{footnote}{0}\NHead{T11}{On pp. 57–58: the tables of the declination of the sun}{On pp. 57\9040\02358: the tables of the declination of the sun}

They are mentioned in vol. I, p. 13, ch. IV.

The tables of Ptolemy, I, 12 (ed. Halma, vol. I, p. 59), and of Theon are computed for the obliquity 23° 51′ 20″; so Schiaparelli could correct al-Battānī's tables only by computations made with our logarithmic tables, neglecting discrepancies of 1″ or 2″. With logarithms it is enough to compute the declination for the longitude 1° ($\sin\delta = \sin L \sin\varepsilon$); the other terms are derived by adding to the first logarithm, one after another, the logarithmic differences of the sines for the single degrees; see M. Delambre's \emph{notes} in Halma, vol. I, notes pp. 5–6.

\textbf{P. 58}, \emph{the orders of the declination}. The small table is mentioned at the end of appendix G (vol. I, p. 150); on these orders see ch. IV, vol. I, p. 13, and also my notes, vol. I, p. 13, note 2, and p. LXXI. In the figure of the codex the words \emph{ascent} and \emph{descent} are wrongly interchanged, so that near both sides of the circle the copyist wrote \AR{منكوس} «to be inverted»; the Spanish version (f. 43v) has the same errors, and renders the word \emph{mankūs} by «conuerso» (turned round).

\textbf{P. 58}, \emph{the right ascensions of the tens of degrees and the corresponding sines}. They are mentioned in appendix G, vol. I, p. 150. The ascensions are counted from the beginning of Aries, not from the beginning of Capricorn as in the tables of vol. II, pp. 61–64 (see the note in vol. I, pp. 163–64, and the Addenda). In the heading of the third column the codex wrongly has \AR{ازمان ..... المنصّفة} «halved times» instead of \AR{اوتار ..... المنصّفة} «halved chords», that is, sines. — Ptolemy too, II, 8 (ed. Halma, vol. I, p. 103), gives a table of the right ascensions for the tens of degrees, but without the sines and for another obliquity.

\setcounter{footnote}{0}\NHead{T12}{On p. 59: the lengths of the days for the different latitudes}{On p. 59: the lengths of the days for the different latitudes}

See chs. VIII and IX, vol. I, pp. 21–22.

The table was corrected by Schiaparelli. The increments of the days are given in degrees of the equator, 15° of which make an equinoctial hour.

\setcounter{footnote}{0}\NHead{T13}{On p. 60: the table of shadows}{On p. 60: the table of shadows}

It is mentioned in ch. X, vol. I, pp. 22–23.

They are cotangents computed to a radius of 12 parts; with logarithmic tables I could easily heal the errors of the codex. The first two shadows are 687\textsuperscript{\itshape p} 26′ and 663\textsuperscript{\itshape p} 39′ in the codex (\AR{خصج}\footnote{The print has \AR{حصج}, the first letter without its dot. In the western numerals of the codex \AR{خصج} is 663 (\AR{خ} 600, \AR{ص} 60, \AR{ج} 3) and \AR{سمج} is 343.} for \AR{سمج} 343\textsuperscript{\itshape p}); but perhaps these small discrepancies in the minutes come from al-Battānī himself, who may have derived those minutes by dividing sines computed only to the seconds of a radius of 60 parts.

\setcounter{footnote}{0}\NHead{T14}{On pp. 61–64: the right ascensions and the equations of days}{On pp. 61\9040\02364: the right ascensions and the equations of days}

The tables are mentioned in chs. XIII, XXIX, XXXIV and XLII, and in appendix E (where the use of the tables is taught), that is, vol. I, pp. 28, 49, 72–73, 95 and 148.

\Nal{222}The right ascensions are counted from the \emph{beginning of Capricorn}; to have them from the beginning of \emph{Aries}, 90° must be taken from the ascensions of the table. See vol. I, pp. 163–64, and the Addenda. — Ptolemy put in his tables only the right ascensions of the tens of degrees, as I pointed out above, on p. 58.

A table of the equations of time is missing in Ptolemy; how that equation is to be understood in al-Battānī (namely as always subtractive) has been said in the notes, vol. I, pp. 221–22.

\setcounter{footnote}{0}\NHead{T15}{On pp. 65–66: the oblique ascensions for the single climes}{On pp. 65\9040\02366: the oblique ascensions for the single climes}

The tables are mentioned in chs. XIII and XXXV, vol. I, pp. 27–28, 29 and 73.

They are counted from the beginning of \emph{Aries}, not from Capricorn like the right ascensions. They differ from \emph{Ptolemy's}, II, 8 (ed. Halma, vol. I, pp. 104–108), which are also computed for the tens of degrees, because of the different obliquity of the ecliptic and hence the different latitudes of the climes. — There is a certain proportion in the increase of the ascensions answering to an interval of a quarter of an hour in the length of the day, so that it was not hard to heal the errors of the codex. In some places where there was doubt I made the computations with al-Battānī's tables of the declinations and of the right ascensions and with the formula $\sin m = \tan\varphi \tan\delta$.

\setcounter{footnote}{0}\NHead{T16}{On p. 67: the oblique ascensions of the cities of Mecca, Baghdad and Ḥarrān}{On p. 67: the oblique ascensions of the cities of Mecca, Baghdad and \9036\044arr\81\001n}

The «times of the hours» (\emph{azmān al-sāʿāt}, \Gr{ὡριαῖοι χρόνοι}) are the lengths of the seasonal hours given in degrees of the equator, 15° of which make an equinoctial hour. — The following f. 183r of the codex was blank.

\setcounter{footnote}{0}\NHead{T17}{On pp. 68–71: the oblique ascensions of the city of al-Raqqa}{On pp. 68\9040\02371: the oblique ascensions of the city of al-Raqqa}

The tables are mentioned in chs. XIII and XXXV, vol. I, pp. 27–28, 29 and 73.

In the heading the African Arab interpolator added, on f. 184r: \AR{وهي مطالع بجاية والمرية} «and these are the ascensions of [the cities of] Bijāya (Bougie) and Almería»; on ff. 184v–185r: \AR{وما حاذاها مشرق ومغرب} «and of what lies in line with them [in] the East and the West»; on f. 185v: \AR{وبجاية والمرية وما حاذاها} «and of Bijāya and Almería and of what lies in line with them». See what I said on p. 218.

\textbf{P. 71}, last line: the times of the hours of 30° of Aquarius should be \AR{يج لد} 13° 34′ instead of the \AR{يج لج} 13° 33′ of the codex and of the translation.

\setcounter{footnote}{0}\NHead{T18}{On pp. 72–77: the mean motions of the sun, the moon and the node for the Roman calendar}{On pp. 72\9040\02377: the mean motions of the sun, the moon and the node for the Roman calendar}

The tables are mentioned in chs. XXVII, XXXIII and XXXVII, vol. I, pp. 42, 71 and 75.

On the headings of the columns the same must be said as I have already set out on the similar tables of pp. 19–23.

The era is that of Dhū l-Qarnayn, or of the Seleucids, but with a fictitious year beginning on 1 \emph{Ādhār} (March) of the \emph{preceding} year, so that no inconvenience may arise from the Julian intercalation; see vol. I, p. 246. This use of al-Battānī's tables is mentioned by Samps Puchares (on whom see vol. I, p. XXX, note 5), in a passage quoted in the \emph{Catal. codd. astrol. Graecorum}, vol. I, p. 88: \Gr{Καὶ τὴν ἀρχὴν τοῦ χρόνου}\PrNote{1}{223}{In the Byzantine writers \Gr{χρόνος} means \emph{year}.} \Gr{ἐκείνου} [i. e. \Nal{223}\Gr{Ἀλεξάνδρου τοῦ υἱοῦ Φιλίππου, οὗτος Δουλκαρνάην ὀνομάζεται}] \Gr{τινὲς ἀπὸ τοῦ ͵}ʹ \Gr{κρατοῦσι}· \Gr{τὸ ὄνομα δὲ τοῦ μηνὸς ἐκείνων Ἀδάρ, διὰ τοῦτο ὅτι ἡ ἀρχὴ τοῦ κόσμου εἰς τοῦτον τὸν μῆνα ἀνακαινίζεται ἤτοι λαμβάνει ἀρχήν. διὰ τοῦτο καὶ ὁ Πατανῆς} [= al-Battānī] \Gr{τὴν ὁδὸν τῶν ἀστέρων εἰς τὴν σύνταξιν αὐτοῦ ἐν τούτῳ τῷ ἔτει}\PrNote{2}{223}{\Gr{Ἔτος} is «\emph{a period of years}».} \Gr{τέϑεικε, τὴν ἀρχὴν δὲ τοῦ ἔτους αὐτοῦ ἀπὸ τοῦ Ἀδὰρ ἔθηκε} («And some reckon the beginning of that year [i.e. of Alexander, the son of Philip; he is called Dhū l-Qarnayn] from the …; and the name of their month is Adar, because the beginning of the world is renewed in this month, that is, takes its beginning. For this reason Patanēs [= al-Battānī] too set down the course of the stars in his treatise in this period of years, and put the beginning of his year from Adar»).

On the amount of the motion of the moon see vol. I, p. 225; on the fundamental epoch see what Schiaparelli said in vol. I, p. 246.

\textbf{P. 74}. The codex gives \emph{Subāṭ} (February) only for the common years; I have chosen to add the Subāṭ of the leap years too, as I had done for Dhū l-Ḥijja on p. 21 (see the note on p. 204).

\textbf{Pp. 75–76}. See what I said on the like tables of pp. 22–23, in the notes on p. 204.

\textbf{P. 77}. The motions of 20 years are left out in the codex, perhaps because they are given in the headings (except the motion of the node).

\setcounter{footnote}{0}\NHead{T19}{On pp. 78–83: the equations of the sun and the moon; the latitude of the moon}{On pp. 78\9040\02383: the equations of the sun and the moon; the latitude of the moon}

The tables of the equations are mentioned in chs. XXVII, XXX, XXXIII, XXXVI and XLII (vol. I, pp. 47, 51, 52, 53–54, 72, 75, 93), that of the latitude in chs. XXXVIII and XLIII (vol. I, pp. 76 and 97).

Col. II: \emph{the equation of the sun}. — It differs from the table of Ptolemy, III, 5 (ed. Halma, vol. I, p. 201), because of the different amount of the greatest equation, of which I spoke in vol. I, pp. 213–14. Ptolemy, moreover, gives the argument of the table (the mean anomaly) at intervals of 6 degrees in the first and fourth quadrants and of 3 degrees in the second and third; in the equation he leaves out the seconds. — In \emph{al-Battānī's} table, whose argument proceeds by single degrees, the differences in the equation of the sun are regular enough for the numbers of the codex to be corrected at once; I seldom needed to compute with the formula \LDisp{}{$\displaystyle \tan \text{equat.} = \frac{e_1 \sin m}{1 + e_1 \cos m}\,,$}\noindent{}where $e_1$ is the radius of the epicycle, or the eccentricity of the orbit, in decimal parts of the radius of the orbit = 1, that is, al-Battānī's $e/60$. See vol. I, pp. 48 and 219–20.

Cols. III–VI: \emph{the inequality of the motion of the moon in longitude}. — Some things must be said first, so that the construction and the use of the tables may be understood more clearly.

In the Ptolemaic hypothesis, which al-Battānī sets out briefly in ch. XXX (vol. I, pp. 50–54), the motions of the moon take place in the plane of the \emph{deflecting} circle, that is, the circle \emph{oblique} to the zodiac. The \emph{nodes}, or the intersections of the oblique circle with the parecliptic circle, go round the parecliptic circle with a retrograde motion of about 3 minutes a day.

The moon moves on the circumference of an \emph{epicycle}\PrNote{3}{223}{Above, towards the preceding signs (from east to west); below, towards the following signs (from west to east).}, whose radius is 5\textsuperscript{\itshape p} 15′ of the parts of which the radius of the oblique circle is 60\textsuperscript{\itshape p}. If the center of the epicycle ran along the circumference of the oblique circle, the inequality of the motion of the moon would be single, like the inequality of the motion of the sun. But the center of the lunar epicycle goes round the circumference of an eccentric (the deferent), which touches the oblique circle in one point, namely in the apogee A of the eccentric; so to the first inequality (whose correction is called the \emph{simple equation}) a second is always added whenever the center of the epicycle, or the moon, moves away from the apogee of the eccentric. The eccentricity is 10\textsuperscript{\itshape p} 19′ of the parts of which the radius of the oblique circle is 60\textsuperscript{\itshape p}; so the radius of the eccentric is 60\textsuperscript{\itshape p} − 10\textsuperscript{\itshape p} 19′ = 49\textsuperscript{\itshape p} 41′. And since the apogee of the eccentric shares in the retrograde motion of the oblique circle, the center of the eccentric describes a small circle about the center of the earth (or of the zodiac, or of the parecliptic circle), whose radius is the eccentricity itself.

\Nal{224}Moreover, the apogee of the epicycle is distinguished into the \emph{true} apogee (\Gr{τὸ ἀκριβὲς ἀπόγειον}) and the \emph{mean} apogee (\Gr{τὸ μέσον ἀπόγειον}). The true one, or G (on the small circle whose center is M), is the point of the epicycle on which the straight line drawn from the center of the earth through the center of the epicycle falls; the mean one (or H on the same small circle), from which the mean anomaly is counted, is the point of the epicycle on which the straight line falls that is drawn through the center of the epicycle from the point F′ of the line of apsides of the eccentric that is as far from the center E of the earth as the center of the eccentric is from the same point E on the opposite side. The difference of the true and the mean apogee, or the arc GH, is called by Ptolemy \Gr{ἡ πρόσνευσις τοῦ τῆς σελήνης ἐπικύκλου}, «the inclination of the moon's epicycle»; it is greatest (13° 9′) at 60° and 120° of elongation of the moon from the sun, and nil in the syzygies (i.e. when the moon stands in the apogee of the eccentric) and in the quadratures (that is, when the moon occupies the perigee of the eccentric). Because of this prosneusis \emph{p}, the simple equation of the moon depends not, like that of the sun, on the mean anomaly \emph{m}, but on the corrected anomaly \emph{m} + \emph{p}; so if we call \emph{r} the radius of the epicycle in the parts of which the radius of the oblique circle is 60\textsuperscript{\itshape p}, the simple equation of the moon will be computed by the formula (see vol. I, pp. 219–20)

\LFig{\begin{tikzpicture}[x=0.07mm,y=-0.07mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\coordinate (E) at (955,678);
\coordinate (F) at (955,585);
\coordinate (Fp) at (955,771);
\coordinate (A) at (955,155);
\coordinate (P) at (955,1015);
\coordinate (M) at (656,894);
\coordinate (L) at (999,646);
\coordinate (Hup) at (847,177);
\coordinate (Hlow) at (855,970);
\draw (E) circle[radius=525];
\draw (F) circle[radius=430];
\draw (A) circle[radius=110];
\draw (P) circle[radius=110];
\draw (M) circle[radius=110];
\draw[dashed] (A) -- (955,265);
\draw (955,265) -- (955,1203);
\draw (811,10) -- (E);
\draw (Hup) -- (A);
\draw (F) -- (M);
\draw (L) -- (567,958);
\draw (F) -- (L);
\draw (Fp) -- (554,936);
\draw (E) -- (639,1097);
\draw (E) -- (827,1052);
\draw (Hlow) -- (P);
\node at (957,122) {A};
\node at (822,210) {H};
\node at (988,296) {G};
\node at (410,580) {B};
\node at (985,560) {F};
\node at (1030,632) {L};
\node at (1505,632) {D};
\node at (983,700) {E};
\node at (995,776) {F′};
\node at (780,812) {R};
\node at (660,855) {M};
\node at (994,870) {G};
\node at (525,925) {H};
\node at (558,985) {G};
\node at (752,1005) {K};
\node at (825,960) {H};
\node at (980,985) {P};
\node at (632,1140) {N};
\node at (975,1155) {S};
\node at (948,1238) {C};
\end{tikzpicture}}

\LDisp{}{$\displaystyle \tan \text{simple equat.} = R\,\dfrac{r \sin (m + p)}{60^{p}\,R + r \cos (m + p)}\,,$}

which, putting $r_1 = r/60$ (i.e. the radius of the epicycle in decimal parts of the radius of the oblique circle = 1) and the radius \emph{R}, to which the trigonometric functions are referred, = 1 part, we shall write

\LDisp{}{$\displaystyle \tan \text{simple equat.} = \dfrac{r_1 \sin (m + p)}{1 + r_1 \cos (m + p)}\,.$}

Now let us compute \emph{p}. It is proved that the angle AEM, or FEM, which the line of apsides of the eccentric makes with the line of apsides of the epicycle, is always equal to twice the elongation of the mean moon from the mean sun, that is, to 2 ({☾} − {⊙}). Let \Gr{ρ} be the variable distance of the moon, or of the center of the epicycle, from the earth, and \emph{e} the eccentricity in the parts of which 60 are given to the radius of the oblique circle; as al-Battānī himself teaches in chapter XXXIX, we shall have

\LDisp{}{$\displaystyle \rho = \sqrt{(60^{p} - e)^2 - \left(\dfrac{e \sin 2\,(\MoonSym - \SunSym)}{R}\right)^{2}} \pm \dfrac{e \cos 2\,(\MoonSym - \SunSym)}{R}\,,$}

or, taking \emph{R} and the radius of the oblique circle = 1\textsuperscript{\itshape p}, and the eccentricity $e_1$ in its parts:

\LDisp{}{$\displaystyle \rho = \sqrt{(1 - e_1)^2 - e_1^{\,2} \sin^2 2\,(\MoonSym - \SunSym)} \pm e_1 \cos 2\,(\MoonSym - \SunSym)\,.$}

In the figure ME = \Gr{ρ}, and arc HG = angle HMG = angle EMF′ = \emph{p}; considering the triangle MEF′ (with the perpendicular drawn from F′ to the side ME), one derives at once

\LDisp{}{$\displaystyle \tan p = \tan EMF' = R\,\dfrac{EF' \sin F'EM}{R \times EM - EF' \cos F'EM} = R\,\dfrac{EF' \sin FEM}{R \times EM + EF' \cos FEM}$}

\LDisp{}{$\displaystyle \tan p = R\,\dfrac{e \sin 2\,(\MoonSym - \SunSym)}{R\rho + e \cos 2\,(\MoonSym - \SunSym)} = R\,\dfrac{\left(\dfrac{e}{\rho}\right) \sin 2\,(\MoonSym - \SunSym)}{R + \left(\dfrac{e}{\rho}\right) \cos 2\,(\MoonSym - \SunSym)}$}

\Nal{225}or, taking $e_1$ for \emph{e}, making $R = 1$, and expressing \Gr{ρ} in decimal parts ($\rho_1$):\footnote{In the denominator of the first fraction the print has \Gr{ε}₁ for e₁.}

\LDisp{}{$\displaystyle \tan p = \dfrac{e_1 \sin 2\,(\MoonSym - \SunSym)}{\rho_1 + e_1 \cos 2\,(\MoonSym - \SunSym)} = \dfrac{\left(\dfrac{e_1}{\rho_1}\right) \sin 2\,(\MoonSym - \SunSym)}{1 + \left(\dfrac{e_1}{\rho_1}\right) \cos 2\,(\MoonSym - \SunSym)}\,.$}

So the prosneusis \emph{p} is a function of the double elongation. It is found in col. IV, whose argument is the mean double elongation, and al-Battānī very aptly calls it the \emph{equation of the anomaly}\PrNote{1}{225}{This prosneusis is about half of the third lunar inequality, found by Tycho Brahe and known by the name of \emph{variation}; besides what I said in vol. I, p. 224, see I. Bullialdus, \emph{Astronomia philolaica}, Paris 1645, p. 173.}.

The \emph{second inequality} comes from the eccentric that carries the epicycle, because the center of the moon's epicycle approaches the earth as it recedes from the apogee of the eccentric with twice the motion of the elongation of the moon from the sun; as I said, it is always added to the first inequality outside the syzygies, that is, whenever the center of the epicycle (or the moon) is drawn away from the apogee of the eccentric. When the moon is in the mean quadratures (\Gr{διχοτομίαι}), that is, occupies the perigee of the eccentric, the distance \Gr{ρ} becomes not 60\textsuperscript{\itshape p} but 60\textsuperscript{\itshape p} − 2\emph{e} = 60\textsuperscript{\itshape p} − 20\textsuperscript{\itshape p} 38′ = 39\textsuperscript{\itshape p} 22′; so the \emph{r} of the formula of the simple equation is then referred to the radius 39\textsuperscript{\itshape p} 22′, and is not $5^{p}\,15'/60^{p}$ but $5^{p}\,15'/39^{p}\,22'$, or $8^{p}/60^{p}$. With the computation made in this way, the perigee equation of the moon is found to be 7° 40′, that is, to exceed the apogee simple equation (5° 1′) by 2° 39′. This difference is called the «\emph{second inequality}»; half of it is what European astronomers today call the \emph{evection}; it is given in col. VI of the table for the single degrees of the corrected anomaly.

In the same way, at the intermediate distances (\Gr{ρ} being known from the double elongation of the moon from the sun), one computes by how much the simple (or apogee) equation must be increased. To make a simpler table, Ptolemy, V, 7 (ed. Halma, vol. I, pp. 313–15), referred the portions to be added for the single intermediate distances to the greatest difference, 2° 39′; that is, he gave in the table the fraction of the second inequality that must be taken for the distances answering to a given double elongation, the second inequality being converted into unity (1° = 60′). These \emph{proportional sixtieths} are given in col. V, whose argument is the mean double elongation.

So the operations for computing the \emph{whole}, or \emph{compound}, \emph{equation} of the moon are these:

1°. From the tables of the mean motions take the mean longitude of the moon, the mean longitude of the sun and the mean anomaly of the moon; twice the difference of the longitudes will be the mean double elongation.

2°. Entering the table with the mean double elongation, take from col. IV the correction of the mean anomaly and from col. V the sixtieth fraction; the correction is added to the anomaly in the first and fourth quadrants and subtracted in the second and third.

3°. Entering with the equated, or corrected, anomaly, take the simple or apogee equation from col. III and the «least distance» (that is, the correction to be applied to the apogee equation at the perigee) from col. VI.

4°. Let \emph{c} be the correction taken from col. VI and \emph{f} the sixtieth fraction from col. V; the correction of the simple equation found in col. III will be $(c \times f)/60'$. That is, of \emph{c} take the part proportional to the minutes \emph{f}.

5°. Simple equation + $(c \times f)/60'$ = corrected equation of the center, which is subtracted from the mean longitude or added to it according as the longitude is less or greater than 180 degrees\footnote{So the print; the sign depends on the corrected anomaly: the equation is subtracted when it is less than 180°, added when it is greater.}. The \emph{true longitude} of the moon sought will result.

\Nal{226}Al-Battānī's tables rest on \emph{Ptolemy's}, V, 7 (ed. Halma, vol. I, pp. 316–17), which is headed \Gr{κανόνιον τῆς καϑόλου σεληνιακῆς ἀνωμαλίας}, «table of the whole lunar inequality»; but not without good changes. The argument of the table, which in Ptolemy is collected by sixes of degrees in the first and fourth quadrants and by threes in the second and third, proceeds by single degrees in al-Battānī. — The equation of col. III (\Gr{πλάτους καὶ μήκους προσϑαφαιρέσεις ἐπικύκλου}, «prosthaphaereses of the latitude and longitude of the epicycle») Ptolemy computed without seconds and in a rougher way\PrNote{1}{226}{The same table of the simple equation (\Gr{κανόνιον τῆς πρώτης καὶ ἁπλῆς ἀνωμαλίας τῆς σελήνης}) is also in IV, 9 (ed. Halma, vol. I, p. 273).}, so that in him the errors often reach 1′ (once 1′ 9″), as appears from the table in Delambre, \emph{Hist. de l'astron. ancienne}, vol. II, p. 176\PrNote{2}{226}{In this table of Delambre's the following should be corrected: under 78, 84 and 114 the equations are 4° \emph{48}′ 18″ (Del. 8′), 4° 55′ \emph{43}″ (Del. 39″) and 4° 44′ \emph{17}″ (Del. 23″).}. Al-Battānī did far better, computing the seconds too. To heal the errors of the codex I made the computations afresh for the multiples of 6, with seven-figure logarithms and the formula\footnote{The print has «1 + cos m» in the denominator.} \LDisp{}{$\displaystyle \tan \text{eq.} = \frac{e \sin m}{1 + e \cos m} \qquad \left(\text{where } e = \frac{5^{p}\,15'}{60^{p}}\right);$}\noindent{}the rest, apart from a few cases in which I used logarithms, I checked by easy interpolation. On p. 79 three errors must be corrected:

{\small\LTab{llrrrllrllrrr}{under & 35° & 2° & 40′ & \emph{52″} & \AR{نب} & for the codex's & 12″ & \AR{يب} & exactly & 2° & 40′ & 52.6″ \\
» & 36° & 2 & \emph{44} & 57 & \AR{مد نز} & » & 45′ 17″ & \AR{مه يز} &  & 2 & 44 & 59.5 \\
» & 37° & 2 & 49 & \emph{2} & \AR{ب} & » & 42″ & \AR{مب} &  & 2 & 49 & 4 \\}}

In al-Battānī the seconds too often agree exactly with the numbers found by logarithms; sometimes discrepancies of 1″, 2″ or 3″ occur, very seldom greater ones (5° 0′ 57″ for 5° 1′ 9″ under 96°; 4° 53′ 30″ for 4° 53′ 19″ under 108°; 4° 52′ 10″ for 4° 52′ 3″ under 109°; 4° 44′ 6″ for 4° 44′ 17″ under 114°).

In col. IV (\Gr{ἐκκέντρου προσϑαφαιρέσεις ἀπογείου}, «prosthaphaereses of the apogee of the eccentric») al-Battānī took over all of Ptolemy's numbers (only under 108 Ptol. has 13° 3′, Alb. 13° 2′), and derived the rest by interpolation. «Cette colonne n'est juste qu'à une ou deux minutes près, ce qui est suffisant» (this column is right only to within one or two minutes, which is enough), says Delambre (in Halma, notes, I, 36). — In these tables of the moon the codex always has \AR{الحصة} \emph{al-ḥiṣṣa} for \AR{الحاصة} \emph{al-ḥāṣṣa}; but I did not hesitate to restore \AR{الحاصة}, as al-Battānī has it in the other tables and in the chapters. The error comes from the copyist, who followed the usage of some \emph{Arab-African} writers. From this usage of the western Arabs, through the versions of Gerard of Cremona and the \emph{Alfonsine Tables}, the words \emph{Argumentum verum}, \emph{Argumentum medium} and \emph{Aequatio argumenti} also crept into many of our writers of the seventeenth century for the true anomaly, the mean anomaly and the equation of the anomaly (of the moon); see the definitions in I. B. Riccioli, \emph{Almagestum Novum}, Bologna 1651, vol. I, p. 259.

In col. V (\Gr{διάφορα ἑξηκοστῶν}, «differences of the sixtieths») he leaves out the seconds, which Ptolemy has.

In col. VI (\Gr{ἐπικύκλου διάφορα}, «differences of the epicycle») is the amount by which the perigee equation exceeds the apogee equation. Al-Battānī took over Ptolemy's numbers\PrNote{3}{226}{Sometimes there are discrepancies of ±1′, which al-Battānī himself clearly intended; the greatest amount is 2° 40′ for Ptolemy's 2° 39′.} and interpolated the rest. Of Ptolemy's numbers Delambre, \emph{Astr. ancienne} II, 200, judges thus: «J'en ai calculé quelques exemples qui m'ont prouvé que les quantités (équat. périgée–équat. apogée) ou différences de l'épicycle ne sont quelquefois exactes qu'à 2′ près. Plus souvent l'erreur est de 1′ ou moindre encore» \Nal{227}(I have computed some examples of them, which have shown me that the quantities (perigee equation − apogee equation), or differences of the epicycle, are sometimes right only to within 2′; more often the error is 1′ or less still).

Col. VII: \emph{the latitude of the moon}. — Ptolemy's table too is combined with the table of the lunar inequalities, so that in it the argument (the motion in latitude) proceeds not by single degrees but by sixes or threes. Ptolemy moreover leaves out the seconds; and he counts the argument from the \emph{northern limit} (\Gr{βόρειον πέρας}), not from the ascending node, so that in the argument 0° of Ptolemy = 90° of al-Battānī (see vol. I, pp. 250–51). — Al-Battānī computed his table with the formula \LDisp{}{$\displaystyle \sin \text{lat.} = \frac{\sin \text{argum. of lat.} \times \sin \text{greatest latit.}}{R}\,;$}\noindent{}Schiaparelli checked it with logarithmic tables.

\setcounter{footnote}{0}\NHead{T20}{On pp. 84–87: the mean syzygies for the Roman years and months}{On pp. 84\9040\02387: the mean syzygies for the Roman years and months}

The tables are mentioned in vol. I, p. 92, ch. XLII.

Earlier, on pp. 29–32, he had given the mean syzygies for the wandering, or Egyptian, years; now he sets them out for the Roman, or Julian, years of the era of Dhū l-Qarnayn. But one must not forget what I said above, on pp. 222–23, and in vol. I, p. 246: that in his tables al-Battānī uses a \emph{fictitious} Roman \emph{year}, which begins on 1 Ādhār (March) of the \emph{chronological year already begun}; so the months from September to the end of February belong in the tables to the earlier year, as this survey will show:

{\small\LTab{lccc}{ & \emph{in the tables} & \emph{in common reckoning} & \emph{years AD} \\
September & 1190 & beginning of 1191 & 879 \\
October & 1190 & 1191 & 879 \\
November & 1190 & 1191 & 879 \\
December & 1190 & 1191 & 879 \\
January & 1190 & 1191 & beginning of 880 \\
February & 1190 & 1191 & 880 \\
March & \multicolumn{2}{c}{1191} & 880 \\
April & \multicolumn{2}{c}{1191} & 880 \\
May & \multicolumn{2}{c}{1191} & 880 \\
June & \multicolumn{2}{c}{1191} & 880 \\
July & \multicolumn{2}{c}{1191} & 880 \\
August & \multicolumn{2}{c}{1191} & 880 \\
September & 1191 & beginning of 1192 & 880 \\}}

Hence it is clear why in vol. I, p. 92, he prescribes that the current year is to be counted only when February has already passed, and why in the table of the single years, vol. II, p. 86, he makes leap years of those that can be divided exactly by 4, which is false in the common chronology for the years of Dhū l-Qarnayn, or of the Seleucids\PrNote{1}{227}{Since the years of this era begin on 1 September or 1 October, the leap years are those which, divided by 4, leave the remainder 3.}.

\Nal{228}They agree very well with the tables of pp. 29–32. The day 1 Thōth 1012 in wandering years falls on 1 Ādhār 1011 (or 1 March 700 AD) in the Roman years of al-Battānī's tables of pp. 84–87; the first mean new moon is then found thus:

{\small\LTab{lrrrlrrr}{\multicolumn{4}{c}{\emph{from the tables of pp. 29–32}} & \multicolumn{4}{c}{\emph{from the tables of pp. 84–87}} \\
\begin{tabular}[b]{@{}c@{}}990 wandering years\\from the era\end{tabular} & 22\textsuperscript{\itshape d} & 6′ & 23″ & \begin{tabular}[b]{@{}c@{}}999 Roman years\\from the era\end{tabular} & 7\textsuperscript{\itshape d} & 22′ & 9″ \\
22 wandering years & 2 & 19 & 18 & 12 Roman years & 17 & 3 & 31 \\
\midrule
\begin{tabular}[b]{@{}c@{}}1012 wandering years\\from the era\end{tabular} & 24\textsuperscript{\itshape d} & 25′ & 41″ & \begin{tabular}[b]{@{}c@{}}1011 Roman years\\from the era\end{tabular} & 24\textsuperscript{\itshape d} & 25′ & 40″ \\}}

But small discrepancies are found from the elements of the \emph{tables of the mean motions}. For from these one derives:

for \emph{1 Ādhār 1191} (= 1 March 880):

{\small\LTab{lrrrl}{mean long. {⊙} & 342° & 48′ & 50″ & or 360° − 17° 11′ 10″ \\
mean long. {☾} & 165 & 40 & 17 &  \\
mean elongation {☾} − {⊙} & 182° & 51′ & 27″ & = 658287″. \\}}

The mean daily synodic motion of the moon in Ptolemy and in al-Battānī is 12° 11′ 26.67″ = 43886.67″; so $\dfrac{658287''}{43886.67''} = 14^{d}\,59'\,58.9''$ is the interval of time between 1 Ādhār 1191 and the preceding new moon, or mean conjunction. Let this interval be taken from a whole lunation:

{\small\LTab{lrrr}{ & 29\textsuperscript{\itshape d} & 31′ & 50″ \\
− & 14 & 59 & 59 \\
\midrule
 & 14\textsuperscript{\itshape d} & 31′ & 51″ \\}}

which is the moment of the month Ādhār on which the first mean conjunction of the fictitious year 1191 will fall. — Al-Battānī's table, p. 84: 14\textsuperscript{\itshape d} 31′ \emph{49″}; difference −2″ = −48\textsuperscript{\itshape s}.

\emph{For 1 Ādhār 1215} (= 1 March 904):

{\small\LTab{lrrrl}{mean long. {⊙} & 343° & 2′ & 14″ & or 360° − 16° 57′ 46″ \\
mean long. {☾} & 109 & 58 & 57 &  \\
mean elongation {☾} − {⊙} & 126° & 56′ & 43″ & = 457003″. \\}}

{\small\LTab{llrrrl}{$\dfrac{457003''}{43886.67''} = 10^{d}\,24'\,47.7''$ &  & 29\textsuperscript{\itshape d} & 31′ & 50″ &  \\
 & − & 10 & 24 & 48 &  \\
\midrule
 &  & 19\textsuperscript{\itshape d} & 7′ & 2″ &  \\
al-Battānī, p. 84: &  & 19 & 7 & 0 & difference −2″ = −48\textsuperscript{\itshape s}. \\}}

\emph{For 1 Ādhār 1239} (= 1 March 928):

{\small\LTab{lrrrl}{mean long. {⊙} & 343° & 15′ & 38″ & or 360° − 16° 44′ 22″ \\
mean long. {☾} & 54 & 17 & 36 &  \\
mean elongation {☾} − {⊙} & 71° & 1′ & 58″ & = 255718″. \\}}

{\small\LTab{llrrrl}{$\dfrac{255718''}{43886.67''} = 5^{d}\,49'\,36.4''$ &  & 29\textsuperscript{\itshape d} & 31′ & 50″ &  \\
 & − & 5 & 49 & 36 &  \\
\midrule
 &  & 23\textsuperscript{\itshape d} & 42′ & 14″ &  \\
al-Battānī, p. 84: &  & 23 & 42 & 11 & difference −3″ = −1\textsuperscript{\itshape m} 12\textsuperscript{\itshape s}. \\}}

\Nal{229}Likewise the numbers of the \emph{other columns} for the collected years differ from those derived from the tables of the mean motions. For\PrNote{1}{229}{The tables of the mean motions give not the motion of the moon in latitude but the retrograde motion of the node; if the motion in longitude is added to it, the motion in latitude (\Gr{ἡ κατὰ πλάτος κίνησις}) results. And in the conjunctions, plainly, the longitude of the moon does not differ from the longitude of the sun.}

\emph{for Ādhār 1191}, 14\textsuperscript{\itshape d} 31′ 49″ = 14\textsuperscript{\itshape d} 12\textsuperscript{\itshape h} 43\textsuperscript{\itshape m} 36\textsuperscript{\itshape s}:

{\small\LTab{lrrrrrrrrr}{ & \multicolumn{3}{c}{\emph{mean long. {⊙}}} & \multicolumn{3}{c}{\emph{mean anom. {☾}}} & \multicolumn{3}{c}{\emph{motion in lat. {☾}}} \\
1191 from the era & 342° & 48′ & 50″ & 108° & 20′ & 0″ & 176° & 23′ & 0″ \\
14 days & 13 & 47 & 56 & 182 & 54 & 35 & 0 & 44 & 29 \\
12 hours & 0 & 29 & 34 & 6 & 31 & 57 & 0 & 1 & 35 \\
43.5 minutes & 0 & 1 & 47 & 0 & 23 & 40.7 & 0 & 0 & 5.6 \\
\midrule
 & 357° & 8′ & 7″ & 298° & 10′ & 12.7″ & 177° & 9′ & 9.6″ \\
 &  &  &  &  &  &  & + 357 & 8 & 7 \\
 &  &  &  &  &  &  & 174° & 17′ & 16.6″ \\
al-Battānī & 357° & 7′ & 39″ & 298° & 3′ & 41″ & 174 & 17 & 21 \\
difference &  &  & − 28″ &  & − 6′ & 32″ &  &  & + 4″ \\}}

\emph{for Ādhār 1215}, 19\textsuperscript{\itshape d} 7′ 0″ = 19\textsuperscript{\itshape d} 2\textsuperscript{\itshape h} 48\textsuperscript{\itshape m}:

{\small\LTab{lrrrrrrrrr}{1211 from the era & 343° & 0′ & 0″ & 148° & 1′ & 59″ & 203° & 11′ & 23″ \\
4 years & 0 & 2 & 14 & 7 & 56 & 23 & 77 & 21 & 41 \\
19 days & 18 & 43 & 38 & 248 & 14 & 5 & 1 & 0 & 23 \\
2 hours & 0 & 4 & 56 & 1 & 5 & 19 & 0 & 0 & 16 \\
48 minutes & 0 & 1 & 58 & 0 & 26 & 7.7 & 0 & 0 & 6 \\
\midrule
 & 1° & 52′ & 46″ & 45° & 43′ & 54″ & 281° & 33′ & 49″ \\
 &  &  &  &  &  &  & + 1 & 52 & 46 \\
 &  &  &  &  &  &  & 283° & 26′ & 35″ \\
al-Battānī & 1° & 52′ & 17″ & 45° & 37′ & 24″ & 283 & 26 & 38 \\
difference &  &  & − 29″ &  & − 6′ & 30″ &  &  & + 3″ \\}}

\emph{for Ādhār 1239}, 23\textsuperscript{\itshape d} 42′ 11″ = 23\textsuperscript{\itshape d} 16\textsuperscript{\itshape h} 52\textsuperscript{\itshape m} 24\textsuperscript{\itshape s}:

{\small\LTab{lrrrrrrrrr}{1231 from the era & 343° & 11′ & 10″ & 187° & 43′ & 58″ & 229° & 59′ & 47″ \\
8 years & 0 & 4 & 28 & 15 & 52 & 48 & 154 & 43 & 21 \\
23 days & 22 & 40 & 11 & 300 & 29 & 41 & 1 & 13 & 5 \\
16 hours & 0 & 39 & 25 & 8 & 42 & 36 & 0 & 2 & 7 \\
52.5 minutes & 0 & 2 & 9 & 0 & 28 & 34.6 & 0 & 0 & 6.8 \\
\midrule
 & 6° & 37′ & 23″ & 153° & 17′ & 38″ & 25° & 58′ & 27″ \\
 &  &  &  &  &  &  & + 6 & 37 & 23 \\
 &  &  &  &  &  &  & 32° & 35′ & 50″ \\
al-Battānī & 6° & 36′ & 55″ & 153° & 11′ & 7″ & 32 & 35 & 56 \\
difference &  &  & − 28″ &  & − 6′ & 31″ &  &  & + 6″ \\}}

I do not rightly understand the cause of all these discrepancies.

\Nal{230}\textbf{Pp. 84–85}, for the \emph{collected years}. Given the first line of numbers, the other numbers are found by always adding 4\textsuperscript{\itshape d} 35′ 11″ in the column of the days, and in the other columns the mean motions answering to this interval of time; but if the sum of the days exceeds a whole lunation (29\textsuperscript{\itshape d} 31′ 50″), the new moon found will be the second new moon of the month Ādhār or the first of the following month, so that a whole lunation must be taken from the sum, and from the motions of the other columns the motions answering to a lunation.

\textbf{P. 86}, for the \emph{single years}. Let A be the moment at which the first new moon of Ādhār occurred in any year; in the following year the new moon of Ādhār will be A + 18\textsuperscript{\itshape d} 53′ 52″ if the following year is common, or A − 1\textsuperscript{\itshape d} + 18\textsuperscript{\itshape d} 53′ 52″ if the following year is a leap year; as always, when the sum exceeds the length of a lunation (29\textsuperscript{\itshape d} 31′ 50″), the lunation and the motions answering to it must be taken away. —

\textbf{[}For year 11 the codex gives 28\textsuperscript{\itshape d} 9′ 39″, 358° 32′ 6″, 271° 4′ 19″, 211° 11′ 43″; for year 22 the codex has 26\textsuperscript{\itshape d} 19′ 18″, 357° 4′ 18″, 182° 8′ 39″, 62° 23′ 27″. The inept interpolator took these numbers from the table on p. 32, not understanding the difference between the table for the wandering years and the table for the Julian years. For, because of the leap years, the whole days of the second column in the table of the Roman years lose a day every fourth year with respect to the table of the Egyptian years; that is, the beginning of the month, which in the first year was one and the same in both tables, shows a difference of one day every fourth year, of two days after eight years, of three after twelve years, and so on. So it can happen that the new moon of Thōth of the Egyptian table does not fall in the month Ādhār of the Roman table but in the month Subāṭ (February). This happens in the eleventh year of the tables. In the Egyptian tables, adding 18\textsuperscript{\itshape d} 53′ 52″ to 11\textsuperscript{\itshape d} 47′ 37″, one gets 30\textsuperscript{\itshape d} 41′ 29″ for the new moon of Thōth, plainly exceeding the days of Thōth; so, a lunation being taken away, the new moon of Thōth 1\textsuperscript{\itshape d} 9′ 39″ remains (the 29″ is a misprint of the compositor). But in the Roman calendar this new moon belongs to Subāṭ (February); for to the 9\textsuperscript{\itshape d} 47′ 37″ of the Roman table must be added, because of the following leap year, 17\textsuperscript{\itshape d} 53′ 52″, whence Ādhār 28\textsuperscript{\itshape d} 41′ 29″ results\footnote{9\textsuperscript{\itshape d} 47′ 37″ + 17\textsuperscript{\itshape d} 53′ 52″ make 27\textsuperscript{\itshape d} 41′ 29″. The 28\textsuperscript{\itshape d} 41′ 29″ of the text follows with 18\textsuperscript{\itshape d} 53′ 52″, the step for a common year, and by the rule above year 11 is a common year.}, from which nothing is to be taken away. — The case is similar in year 22. These differences would become ever more frequent if the tables were carried beyond 24 years; after 120 years Thōth would leave the month Ādhār, or March, altogether (with which at the beginning it had the first day and the new moon in common), so that the moons of Ādhār would all become different from the moons of Thōth. Not noticing this, the interpolator had wrongly thought that the Roman table had to be corrected after the Egyptian one and Ptolemy\PrNote{1}{230}{The Spanish version, f. 56r, follows this interpolated copy.}, although he had kept the whole days of the second column as they arose from the leap years. — Schiaparelli.\textbf{]}

In the seconds of the days answering to year 6, 50″ should be restored for 40″, as printed. — The seconds in col. III differ somewhat (about 2″) from the seconds of p. 32; al-Battānī seems to have computed this column anew, perhaps with a slightly different daily motion of the elongation.

\textbf{P. 87}, for the \emph{months}, etc. See what was set out on p. 206 about the three similar tables (p. 31). In the third small table, which teems with errors in the codex (above all in the last column), these slips must be corrected, as Schiaparelli tells me:

{\small\LTab{l>{\raggedright\arraybackslash}p{9.4cm}}{2nd number of the last column: & read 52″ for 54″ (codex \AR{و} 6″!) \\
5th number of col. IV: & read 184° \AR{قفد} for 189° \AR{قفط}; of the last column 51′ for 56′ (codex \AR{يح} 18′!) \\
6th number of the last column: & read 275° 48′ 22″ for 306° 28′ 36″ (codex 275° 4′ 10″) \\
7th number of the last column: & read 321° 45′ 17″ for 23° 5′ 45″ (codex 291° 0′ 40″!). \\}}

\setcounter{footnote}{0}\NHead{T21}{\Nal{231}On pp. 88–91: the tables for computing eclipses}{On pp. 88\9040\02391: the tables for computing eclipses}

\textbf{P. 88}, the small table of the \emph{unequal motions}. It is mentioned in ch. XLII, vol. I, p. 94; it is missing in Ptolemy. — On the smaller table on the right side of the page, which is mentioned in vol. I, pp. 94 and 150, see what Schiaparelli set out in vol. I, p. 273, note \emph{a}.

The \emph{limits of the eclipses} of the sun should be corrected as I showed on p. 209, namely: 159° 44′ to \emph{190° 56′}, 0° 0′ to 20° 16′, \emph{349° 4′} to 360°.

\textbf{P. 89}, the table of \emph{correction}. It is mentioned in chs. XXXIX, XLI, XLIII and XLIV (vol. I, pp. 80, 83, 87, 88, 97, 101, 106, 110–11). It is the \Gr{κανόνιον διορϑώσεως} of Ptolemy, VI, 8 (ed. Halma, vol. I, p. 430), in which, however, only the \Gr{διαφόρων ἑξηκοστά}, «the sixtieths of the differences», are given. Theon, \emph{Handy Tables}, vol. I, p. 146, gives all the columns. Under the number 18, 1′ 42″ should be restored for 1′ 22″. — The «portions of the distances of the moon» are the proportional parts to be taken from the variation of the diameter of the moon (or of the sun) between the apogee and the perigee distance, so as to know the diameter answering to the corrected anomaly of the moon with which one must enter the table. Moreover, in vol. I, p. 80, with the anomaly of the sun taken as the argument, the portions serve to determine the variation of the parallax of the sun. — The two remaining columns, wrongly merged into one by the scribe of the codex, give the correction to be applied to the lunar parallax in latitude and in longitude on account of the epicycle and of the eccentric; the argument of the column of the epicycle is the corrected anomaly of the moon, that of the eccentric the mean double elongation. — All the columns occur in the \emph{Alfonsine Tables}, p. 116r of the edition mentioned in vol. I, p. XXXVI, note 7; the heading there is: «Table of the equation of the diversity of aspect [i.e. of the parallax], or table \emph{Attacium}». «\emph{Attacuim}» should be restored, that is, \emph{at-taqwīm}, the name by which al-Battānī also designates this correction\PrNote{1}{231}{Steinschneider, \emph{Zur Gesch. der Uebersetzungen aus dem Indischen}, in Zeit. d. deutsch. morgenl. Ges., XXIV, 1870, p. 384, wrongly thinks that \emph{attacium} is corrupted from \emph{at-tasyīr} (which means astrological direction, or profection)!}.

\textbf{P. 89}, the \emph{eclipsed digits}. The three columns that serve to compute them are mentioned in chs. XLIII and XLIV (vol. I, pp. 101 and 111–12); they occur in Ptolemy, VI, 8 (ed. Halma, vol. I, p. 430), and in Theon, II, 95. In the third column, l. 3, Ptolemy has 2 1/15 (= 2$^{\mathrm{dig}}$ 4′), Theon 2 1/5; in l. 9 Halma's edition wrongly has 9$^{\mathrm{dig}}$ 10′ (\Gr{ϛ}″) for 9$^{\mathrm{dig}}$ 1/2 (\Gr{ϛ}″).

\textbf{P. 89}, the \emph{inclinations of the eclipsed parts} with respect to the ecliptic, given in the last four columns. They are mentioned in chs. XLIII and XLIV (vol. I, pp. 101 and 112); the tables are also in Ptolemy, VI, 11 (ed. Halma, vol. I, p. 449), who gives the seconds too, and in Theon, I, 146 and II, 95 (\Gr{ἡλίου καὶ σελήνης προσνεύσεις}), with whose help it was easy to heal the small errors of the codex. — Delambre, \emph{Astr. ancienne}, vol. II, p. 238: «Ptolémée passe ensuite\PrNote{2}{231}{\emph{Almag.} VI, 11 and 12 (Halma, I, 442–453).} à une recherche moins importante et négligée depuis par les modernes; c'est celle de la direction de la partie éclipsée soit par rapport à l'écliptique, soit par rapport aux différens points de l'horizon\PrNote{3}{231}{The directions on the horizon, or azimuths, are shown by al-Battānī's figure, vol. II, p. 92.}. Cette direction change à chaque instant, il se borne à la déterminer pour les points les plus importans, comme le commencement, la fin, le milieu, l'immersion et l'émersion. Il fait passer un grand cercle par les deux centers et prolonge cet arc jusqu'à l'écliptique et jusqu'à l'horizon. Le problème est donc purement trigonométrique. Il y néglige l'inclinaison de l'orbite» (Ptolemy then passes on to a less important inquiry, since neglected by the moderns: the direction of the eclipsed part, either with respect to the ecliptic or with respect to the different points of the horizon. This direction changes at every instant; he confines himself to determining it for the most important points, such as the beginning, the end, the middle, the immersion and the emersion. He passes a great circle through the two centers and prolongs this arc to the ecliptic and to the horizon. So the problem is purely trigonometric. \Nal{232}He neglects the inclination of the orbit in it). Delambre gives a clear exposition of these directions, following Theon's commentary, in another place, II, pp. 597–605. — The numbers are clearly computed with two formulas (see the figure in vol. I, pp. 102 and 112):

\LDisp{}{$\displaystyle \sin \text{inclin.} = R\,\dfrac{\text{latitude of the moon}}{\text{radius } \SunSym + \text{radius } \MoonSym}\,, \quad \text{in eclipses of the sun;}$}

\LDisp{}{$\displaystyle \sin \text{inclin.} = R\,\dfrac{\text{latitude of the moon}}{\text{radius of the shadow} \pm \text{radius } \MoonSym}\,, \quad \text{in eclipses of the moon.}$}

The argument of the tables is the eclipsed digits.

\textbf{P. 90}, \emph{eclipses of the moon}. The tables are mentioned in ch. XLIII, vol. I, p. 101. Ptolemy, VI, 7 (ed. Halma, vol. I, pp. 428–29), gives similar ones; but he takes as the argument of the table the true distance of the moon from the northern limit, at intervals of 30′ at the greatest distance from the earth and of 34′ at the least; all the numbers differ. In Theon, II, 90, the argument is the true latitude of the moon, as in al-Battānī's tables, with which Theon also shares the name «\emph{duration}» (\Gr{μονή}) for «\emph{half-duration}» (\Gr{ἡμίσυ μονῆς}) in the third columns (see vol. I, p. 275). But Theon leaves out the seconds and uses a rougher computation than al-Battānī.

\textbf{P. 91}, \emph{eclipses of the sun}. The argument of the tables is the apparent latitude of the moon (that is, the true latitude ± the parallax), as in Theon's similar table, II, 90. Ptolemy, VI, 7 (ed. Halma, I, pp. 426–27), takes the apparent distance from the northern limit, at intervals of 30 minutes; the other numbers differ from al-Battānī's.

\setcounter{footnote}{0}\NHead{T22}{On p. 92: the azimuths of the risings and settings of the signs in the climes}{On p. 92: the azimuths of the risings and settings of the signs in the climes}

This figure is mentioned in chapter XLIII, vol. I, pp. 101–102.

A similar \Gr{ὁριζόντων καταγραφή} is found in Ptolemy, VI, 11 (ed. Halma, vol. I, pp. 450–51), but with other numbers because of the different obliquity of the ecliptic. The figure gives the rising and setting amplitudes of the beginning of each sign, which are derived by the formula $\sin \text{amplit.} = R\,\dfrac{\sin \delta}{\cos \varphi}$ (vol. I, p. 21). It serves to compute the inclination of the eclipsed part with respect to the horizon; see above, p. 231. The numbers on the left of the radius «\emph{azimuth of noon}» give the climes, the numbers on the right the latitudes of the climes; perhaps al-Battānī had written all the latitudes with their minutes, so that the right side should be restored thus: [16° 39′], 24° 5′, 30° 40′, [36° 22′], 41° 15′, 45° 22′, [48° 53′].

The circles are divided into 16 equal parts, answering to the chief winds of what we call our \emph{rose}. On twelve radii within the smallest circle Ptolemy (or some interpolator) writes the names of the winds that blow from those directions; the other four radii he calls «winter rising» \Gr{χειμερινὴ ἀνατολή} (SSE), «summer rising» \Gr{ϑερινὴ ἀνατολή} (NNE), «summer setting» \Gr{ϑερινὴ δύσις} (NNW) and «winter setting» \Gr{χειμερινὴ δύσις} (SSW). In al-Battānī's figure\PrNote{1}{232}{In Arabic they are plurals: \emph{winter risings, winter settings}, etc.} these four names are placed at the four corners of the page, with Greek names added that are so corrupted that it is very hard to restore them; and I find the same arrangement in the \emph{Arabic Almagest} of the Bibliothèque Nationale in Paris, no. 2482, f. 128v, in which the names are: «winter rising» \emph{al-mashriq al-shatawī}, «winter setting» \emph{al-maghrib al-shatawī}, «summer rising» \emph{al-mashriq al-ṣayfī}, «summer setting» \emph{al-maghrib al-ṣayfī}\PrNote{2}{232}{On the right and left sides of the page: «setting of the equator» \emph{maghrib al-istiwāʾ}, «rising of the equator» \emph{mashriq al-istiwāʾ}, as I have supplied them in al-Battānī's figure.}. The Arabic Almagest of the same library, no. 2483, f. 191v, gives the circles without numbers and names. \Nal{233}— Within the smallest circle, however, in place of those four signs of Ptolemy (?), al-Battānī writes other Greek names of winds, much corrupted, like the rest; which has probably happened already in the \emph{Arabic Almagests}\PrNote{1}{233}{Both \emph{codices} just mentioned and the \emph{version of Gerard of Cremona} from the Arabic (printed at Venice in 1515) leave out all the names within the smallest circle, already so corrupted by the copyists that they could not be read. — In the \emph{recension of the Almagest} made by Naṣīr al-dīn al-Ṭūsī, cod. Laur. orient. 156, f. 73v, the names of the winds and the inscriptions at the four corners of the leaf are indeed present, but, the ink being almost faded, they can sometimes hardly be read.}.

To restore the Greek one must have before one's eyes a survey of the winds, which Schiaparelli most kindly excerpted from Salmasius's \emph{Exercitationes Plinianae in Solinum} and Ideler's \emph{Metheorologia Graeca et Romana}. These are the winds whose direction is established with certainty, or with sufficient certainty; they are referred to the normal rose of twelve winds which was used by Ptolemy and by most writers after Aristotle.

{\small\LTab{llp{11.2cm}}{1. & N & \Gr{ἀπαρκτίας, γαυρίς, μελανοβορέας, ὀρνιϑίας} (?), Septentrio. \\
2. & N $\tfrac{1}{3}$ E & \Gr{μέσης, βορέας, καυνίας}, Aquilo. \\
3. & E $\tfrac{1}{3}$ N & \Gr{καικίας, ϑηβάνας} (\emph{summer rising}). \\
4. & E & \Gr{ἀπηλιώτης, ἑλλησποντίας, καρνάβας, βερεκυνϑίας, ποταμεύς, συριάνας}, Solanus, Subsolanus. \\
5. & E $\tfrac{1}{3}$ S & \Gr{εὖρος, ὀρνιϑίας} (?), Vulturnus (\emph{winter rising}). \\
6. & S $\tfrac{1}{3}$ E & \Gr{φοινικίας, εὐρόνοτος, ὀρϑρόνοτος, κάρβας}. \\
7. & S & \Gr{νότος}, Auster, Altanus. \\
8. & S $\tfrac{1}{3}$ W & \Gr{λιβόνοτος, λευκόνοτος, λιβοφοίνιξ}. \\
9. & W $\tfrac{1}{3}$ S & \Gr{λίψ}, Africus (\emph{winter setting}). \\
10. & W & \Gr{ζέφυρος}, Favonius, Subvesperus. \\
11. & W $\tfrac{1}{3}$ N & \Gr{ἰάπυξ, ἀργέστης, ὀλυμπίας, σκίρων, σκιλλετῖνος}, Atabulus, Corus (\emph{summer setting}). \\
12. & N $\tfrac{1}{3}$ W & \Gr{ϑρασκίας, κερκίας, στρυμονίας}, Gallicus. \\}}

\textbf{[}I can hardly believe that Ptolemy wrote the names of the winds in this figure\PrNote{2}{233}{See also Delambre, \emph{Astron. ancienne}, II, p. 239: «Cette carte, au reste, est peut-être une addition des copistes, car Ptolémée n'en parle pas; il nous dit lui-même qu'on ne calcule ces directions que grossièrement» (this chart, moreover, is perhaps an addition of the copyists, for Ptolemy does not speak of it; he tells us himself that these directions are computed only roughly).}. In the figure of the Almagest the directions of the winter and summer risings and settings make angles of only 22½ degrees with the meridian, which in no way answers to the truth; how, then, in that space of 22½° between those points and the line of south and north, will winds be placed such as Boreas and Thrascias, Euronotus and Libonotus, which in any clime are much nearer to the meridian than the points of the summer and winter risings and settings? In the figure the directions of all the winds are wrong, and those of the solstitial rising and setting most wrong of all. I think the names were added by a \emph{later} Greek hand, except perhaps those of the four cardinal winds, whose directions in the diagram are right; but plainly al-Battānī had already found them in his copy of the Almagest. Ptolemy, or rather the interpolator, places only 12 winds; for the normal rose of the ancients contained twelve, distributed at equal intervals of 30 degrees. But since the figure of the Almagest has 16 radii, the four superfluous directions were marked with the names of the summer rising, the winter rising, the summer setting and the winter setting, which are not winds\PrNote{3}{233}{If they were winds, the absurdity would follow that they are collateral to the south wind and to the north wind. — In Greek \Gr{ϑερινὴ ἀνατολή, χειμερινὴ ἀνατολή, ϑερινὴ δύσις, χειμερινὴ δύσις}.}. \Nal{234}In this way all the directions received some name, but the angles that the eight secondary winds make with the four cardinal ones came out wrong; for in a rose of 12 winds drawn in this way the intervals next to the points S and N are of 45 degrees, the others of 22½°. — The rose of 16 winds is unknown to all the Greek and Roman writers. — Schiaparelli.\textbf{]}

All this being well weighed, it was not hard to heal the corruptions of the Escorial codex in the Greek names of the inner circle in this way:

{\small\LTab{rllll}{\begin{tabular}[b]{@{}c@{}}\emph{Azimuth in}\\\emph{the figure}\end{tabular} & \emph{Direction} & \begin{tabular}[b]{@{}c@{}}\emph{Names in}\\\emph{the Almagest}\end{tabular} & \begin{tabular}[b]{@{}c@{}}\emph{Names in}\\\emph{the codex}\end{tabular} & \emph{Probable restorations} \\
\midrule
0° & S & \Gr{νότος} & \AR{ٮوطس} & \AR{نوطس} \Gr{νότος} \\
22½ & SSE & winter rising & \AR{بوبوطس} & \AR{اورونوطس} \Gr{εὐρόνοτος} (= \Gr{φοινικίας}) \\
45 & SE & \Gr{εὐρόνοτος} & \AR{هوٮڡس} & \AR{فونقيس} \Gr{φοινικίας} \\
67½ & ESE & \Gr{εὖρος} & \AR{صدوس} & \AR{اوروس} \Gr{εὖρος} \\
90 & E & \Gr{ἀπηλιώτης} & \AR{اڡلٮطس} & \AR{افليوطس} \Gr{ἀπηλιώτης} \\
112½ & ENE & \Gr{καικίας} & \AR{سعاٮس} & \AR{ثيبانس} \Gr{ϑηβάνας} (= \Gr{καικίας}) \\
135 & NE & \Gr{βορέας} & \AR{بورٮوٮ} & \AR{بورياس} \Gr{βορέας} \\
157½ & NNE & summer rising & \AR{افر...ٮطس} & \AR{افرقطيس} \Gr{ἀπαρκτίας} (= \Gr{ὀρνιϑίας}) \\
180 & N & \Gr{ἀπαρκτίας} & \AR{بعدٮاس} & \AR{ارنيثياس} \Gr{ὀρνιϑίας} \\
202½ & NNW & summer setting & \AR{افريقس} & \AR{قرقيس} \Gr{κερκίας} (= \Gr{ϑρασκίας}) \\
225 & NW & \Gr{ϑρασκίας} & \AR{برقسٮس} & \AR{ثرسقيس} \Gr{ϑρασκίας} \\
247½ & WNW & \Gr{ἰάπυξ} & \AR{اٮاقونس} & \AR{يافوقس} \Gr{ἰάπυξ} \\
270 & W & \Gr{ζέφυρος} & \AR{رهڡرس} & \AR{زهفرس} \Gr{ζέφυρος} \\
292½ & WSW & \Gr{λίψ} & \AR{لٮعوس} & \AR{ليبوس} \Gr{λίψ} (from the genitive \Gr{λιβός}) \\
315 & SW & \Gr{λιβόνοτος} & \AR{ليبونطس} & \AR{ليبونطس} \Gr{λιβόνοτος} \\
337½ & SSW & winter setting & \AR{بونطس} & \AR{لوقونطس} \Gr{λευκόνοτος} (= \Gr{λιβόνοτος}). \\}}

From this survey it is plain that in the \emph{Greek} copy of the Almagest from which the \emph{Arabic} version known to al-Battānī flowed, the copyist repeated at the four redundant radii (in place of the \emph{risings} and \emph{settings} of our Greek recension) neighboring winds under other Greek names. The Arabic version, moreover, seems to have been made from the \emph{Syriac}, because the name of the zephyr is written \emph{zehfiros} in Arabic; see pp. 210–11.

\textbf{[}The four names at the four corners of the page, too, are not a little corrupted. In the figure of the \emph{Almagest} the directions of the risings and settings are collateral to north and south, for they make an angle of 22½ degrees with the meridian. The winds that agree with these directions are: for the \emph{winter rising}, \Gr{εὐρόνοτος}, which in the Greek rose is collateral to the south wind on the side of the east; so the codex's \AR{اورى نطس} is \AR{اورونطس} \emph{ewrūnoṭos}. — Nearly collateral to the north wind on the side of the east is \Gr{ὀρνιϑίας}, whose name probably stood at the \emph{summer rising}; then for the codex's \AR{اريقنفوس} one should read \AR{ارنيثيس} \emph{ornīthiyas}. — To the \emph{summer setting} \Gr{ἀργέστης} answers exactly; so the codex's \AR{ارقطوس} seems to need correcting to \AR{ارغسطوس} \emph{arghesṭūs}. \Nal{235}— At the \emph{winter setting} the codex has \AR{قاطرغربا}, with which no Greek name of a wind can be reconciled; perhaps \Gr{κάρβας}, but the direction does not fit. — Schiaparelli.\textbf{]}

On one of the leaves of a miscellaneous Arabic codex\PrNote{1}{235}{Marked «Jemen C no. 86». Besides various fragments it contains Hermes' book \emph{of the latitude of the key of the stars}, the book of the Persian sage \emph{Jāmāsp} (? codex \AR{حاماس}) written in Arabic by Muḥammad ibn Abī Bakr al-Fārisī, and the commentary of Aḥmad ibn Yūsuf Ibn al-Dāya on the \emph{Centiloquium} of Pseudo-Ptolemy.}, which I examined very recently at Milan, together with many others brought from southern Arabia, in the possession of Dr. Eugenio Griffini (to whom I give my warmest thanks), the copyist drew this very figure of the winds with the same numbers as al-Battānī (affected here and there by slips of the pen), leaving out the names within the smallest circle\footnote{Nallino's Addenda et emendanda (Part II, p. XXX) delete the words «leaving out the names within the smallest circle»: the names are there, though much corrupted.} but keeping al-Battānī's inscriptions at the four corners of the leaf:

{\small\LTab{ll}{\AR{المغارب الشتوية ڡاطاعرقا}\footnotemark{} & \AR{المشارق الشتوية لورٮرڡطس} \\
\AR{المغارب الصيفية ارڡطوس} & \AR{المشارق الصيفيــة ارقطيقس} \\}}\footnotetext{Nallino's Addenda et emendanda (Part II, p. XXX) read \AR{قاطاعرقا}, with the dots of the qāfs, for \AR{ڡاطاعرقا}.}

The title of the figure in this codex of Griffini's is: \AR{سمت مطالع اوائل البروج ومغاربها من دواير افاق الاقاليم السبعة}, «the azimuths of the risings and settings of the beginnings of the signs on the horizons of the seven climes».

The following f. 197r gives a spurious astrological table; see it near the end of this volume.

\setcounter{footnote}{0}\NHead{T23}{On pp. 93–94: the solar and lunar parallaxes in altitude}{On pp. 93\9040\02394: the solar and lunar parallaxes in altitude}

On these tables see ch. XXXIX, vol. I, pp. 79 and 80.

\emph{The parallaxes of the sun.} As the author himself points out, they are taken from the \emph{Almagest}, V, 18 (ed. Halma, vol. I, p. 359)\PrNote{2}{235}{In Halma's edition, wrongly, minutes, seconds, thirds for degrees, minutes, seconds.}; but, because he accepted a different distance of the sun, al-Battānī bids us always add to the numbers of the table an eighteenth part of themselves; see vol. I, pp. 257–58, and p. XXXVIII, note 3. The argument is the true (or geocentric) zenith distance \emph{z}; the parallaxes are computed by the formula \LDisp{}{$\displaystyle \tan \text{parall. in altitude} = \frac{\sin\pi\,\sin z}{1 - \sin\pi\,\cos z}\,, \qquad \text{where} \quad \sin\pi = \frac{\text{radius of the earth}}{\text{distance from the earth}}\,.$}\noindent{}Ptolemy made the computations as if the \emph{sine} of the parallax were found instead of the \emph{tangent}, which in such small angles produces no sensible error. Moreover, the variations of the distance of the sun are neglected.

\emph{The parallaxes of the moon.} They are taken from the \emph{Almagest}, loc. cit.; but in the third and the fourth term al-Battānī corrected Ptolemy's rougher numbers somewhat. The argument of the four columns that give the terms is the \emph{true zenith distance of the moon}.

The variations of the distance from the earth, of small importance for the sun, cannot be neglected for the moon in computing the parallax in altitude. Ptolemy\PrNote{3}{235}{\emph{Almag.} V, 17 (ed. Halma, vol. I, pp. 348–57); the use of the tables is explained in V, 19 (Halma I, pp. 360–61).} chose four principal distances, or four terms, as follows. He put the apogee distance of the center of the epicycle, or of the moon, at 59\textsuperscript{\itshape p}, the radius of the earth being taken as 1 part, and the perigee distance at 38\textsuperscript{\itshape p} 43′; and since on this reckoning the radius of the epicycle is reckoned at 5\textsuperscript{\itshape p} 10′, he made the first term 59\textsuperscript{\itshape p} + 5\textsuperscript{\itshape p} 10′ = 64\textsuperscript{\itshape p} 10′ (i.e. with the moon in the apogee of the eccentric and of the epicycle at once), the second term 59\textsuperscript{\itshape p} − 5\textsuperscript{\itshape p} 10′ = 53\textsuperscript{\itshape p} 50′ (i.e. with the moon in the apogee of the eccentric but in the perigee of the epicycle), the third term 38\textsuperscript{\itshape p} 43′ + 5\textsuperscript{\itshape p} 10′ = 43\textsuperscript{\itshape p} 53′ (with the moon in the perigee of the eccentric but at the apogee of the epicycle), and the fourth term 38\textsuperscript{\itshape p} 43′ − 5\textsuperscript{\itshape p} 10′ = 33\textsuperscript{\itshape p} 33′ (with the moon placed in the perigee of the eccentric and of the epicycle at once). At these four distances from the earth the parallaxes (for 90° of true zenith distance) will be\PrNote{4}{235}{In the numbers in Delambre, \emph{Astron. ancienne}, II, p. 218, misprints are not lacking.}:

\Nal{236}{\small\LTab{llll}{I. & $\sin \text{parall.} = 1 : 64^{p}\,10' = \sin 53'\,34.7''$; & Ptolemy & 53′ 34″ \\
II. & $\sin \text{parall.} = 1 : 53^{p}\,50' = \sin 63'\,51.8''$; & » & 63′ 51″ \\
III. & $\sin \text{parall.} = 1 : 43^{p}\,53' = \sin 78'\,20.7''$; & » & 79′ 0″ \\
IV. & $\sin \text{parall.} = 1 : 33^{p}\,33' = \sin 102'\,28.9''$; & » & 104′ 0″. \\}}

From these horizontal parallaxes \Gr{π}, the parallaxes in altitude answering to the true zenith distance \emph{z} are derived for each term by the formula mentioned above for the sun. The table gives the \emph{parallaxes} of the first term (col. III) and of the third (col. V), and also the \emph{difference} between the second and the first (col. IV) and between the fourth and the third (col. VI), for every second degree of the true zenith distance of the moon.

The three remaining columns serve to compute the parallaxes at the intermediate distances from the earth, and this by proportional sixtieths. — Ptolemy assumes that the variations of the parallaxes are very nearly proportional to the variations of the distance from the earth; and he considers that these distances vary because of the anomalistic motion of the moon on the circumference of the epicycle and because of the motion of the center of the epicycle on the circumference of the eccentric. When the center of the epicycle occupies the apogee A of the eccentric, let the true anomaly, or the elongation of the moon from the true apogee H of the epicycle, be HG = 60°; then\PrNote{1}{236}{In the following computations everything is referred to the distances of the moon from the \emph{center} of the earth (not, as before, from its surface); see vol. I, p. 77.}, by the formula with which the distance of the moon from the earth in the syzygies is computed (see vol. I, pp. 253–54), EG is found to be 62\textsuperscript{\itshape p} 48′ of the parts of which EH (the first term) is 65\textsuperscript{\itshape p} 15′, EK (the second term) 54\textsuperscript{\itshape p} 45′, and KH (the difference between the second and the first term) 10\textsuperscript{\itshape p} 30′. So the distance EG differs from the first term by −2\textsuperscript{\itshape p} 27′; and if the whole difference KH is taken as unity (1\textsuperscript{\itshape p} = 60′), those 2\textsuperscript{\itshape p} 27′ become $60' \times 2^{p}\,27' : 10^{p}\,30' =$ 14′. Hence it is clear that, at the apogee distance of the center of the epicycle and with the moon at the true anomaly 60°, 14 sixtieths of the difference between the first and the second term for the same zenith distance must be added to the first term (answering to the given zenith distance). — One must proceed in a similar way when the center of the epicycle holds the perigee of the eccentric\PrNote{2}{236}{Then 39\textsuperscript{\itshape p} 22′ will be put for 60\textsuperscript{\itshape p} in the formula for computing the distance (vol. I, p. 254).}, that is, when the distance of the moon from the earth lies between the third and the fourth term. — All this, computed for every second degree of the \emph{true anomaly}, Ptolemy wrote in col. VII (with the center of the epicycle in the apogee of the eccentric) and in col. VIII (with the center of the epicycle in the perigee of the eccentric). But the argument of both columns is \emph{half} the true anomaly, not the whole anomaly; so those 14′ will be found under 30°, not under 60°. Ptolemy did this because he had also halved the argument of col. IX, so that one would have to enter the table not with the double elongation but with the simple one.

\LFig{\begin{tikzpicture}[x=0.07mm,y=-0.07mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,0);
\coordinate (E) at (28,207);
\coordinate (A) at (585.5,201.4);
\coordinate (H) at (694.5,200.3);
\coordinate (G) at (632,102.8);
\coordinate (M) at (632,200.9);
\draw (A) circle[radius=109];
\draw (E) -- (H);
\draw (E) -- (G);
\draw (A) -- (G);
\draw[dash pattern=on 2pt off 1.6pt] (G) -- (M);
\node at (632,69) {G};
\node at (729,202) {H};
\node at (571,227) {A};
\node at (639,229.5) {M};
\node at (448,232.5) {K};
\node at (46,241.5) {E};
\end{tikzpicture}}

These corrections suffice when the center of the epicycle holds the apogee or the perigee of the eccentric. At the other points a new correction must be applied, because of the different distance of the center of the epicycle from the earth. Let the mean double elongation of the moon from the sun be 60 degrees, that is, let the center of the epicycle be taken to have completed 30° of the eccentric from the apogee of the eccentric\footnote{So the print. With a double elongation of 60° the center of the epicycle stands 60° from the apogee of the eccentric, as seen from the earth; 30° is the simple elongation, under which col. IX gives the value. The formula of vol. I, pp. 255–56, gives 54\textsuperscript{\itshape p} 1′ 54″ for this distance, that is, 54\textsuperscript{\itshape p} 2′.}; from the formula with which the geocentric distances outside the syzygies are computed (vol. I, pp. 255–56) one gathers that the distance of the moon from the center of the earth is then 54\textsuperscript{\itshape p} 3′ of the parts of which the apogee distance is 60\textsuperscript{\itshape p} and the perigee distance 39\textsuperscript{\itshape p} 22′, their difference being 20\textsuperscript{\itshape p} 38′. \Nal{237}So the apogee distance will exceed the given distance by 5\textsuperscript{\itshape p} 57′, which, if the whole difference 20\textsuperscript{\itshape p} 38′ is taken as unity (1\textsuperscript{\itshape p} = 60′), become $60' \times 5^{p}\,57' : 20^{p}\,38' =$ 17′ 18″. These are found written in col. IX under 30°, and they serve to correct the parallax found by the earlier columns. So the argument of col. IX is the \emph{simple mean elongation} of the moon from the sun.

Hence the use of the tables is clear. Enter the table with the true zenith distance of the moon, and take the parallax of the first and of the third term (cols. III and V) with the adjacent differences (cols. IV and VI). Find the corrected anomaly of the moon or, if it exceeds 180°, its complement to 360°; entering the table with half of it, take the sixtieths of cols. VII and VIII. Multiply the difference taken from col. IV by the sixtieths of col. VII, and the difference of col. VI by the sixtieths of col. VIII; add these proportional parts to the parallaxes of cols. III and V. Two parallaxes will result; compute their difference. Then find the mean elongation of the moon from the sun or from the point diametrically opposite, and entering the table with it take the sixtieths of col. IX, by which multiply the difference of the parallaxes found before; add the product to the smaller of the two parallaxes; the sum will be the parallax sought.

\setcounter{footnote}{0}\NHead{T24}{On pp. 95–101: the lunar parallaxes in longitude and latitude}{On pp. 95\9040\023101: the lunar parallaxes in longitude and latitude}

The tables are mentioned in chs. XL and XLIV (vol. I, pp. 84, 105, 110); their use is taught in ch. XXXIX (vol. I, pp. 82–84).

As the author himself points out in vol. I, p. 82, they are taken from Theon's \emph{Handy Tables} (ed. Halma, vol. II, pp. 98–111), and they do not always serve well for more exact computations; see also the note in vol. I, p. 262, and the addenda of the same volume, p. LXXV. In the headings he changed Theon's latitudes of the climes (computed for the obliquity of the ecliptic 23° 51′ 20″), as the new obliquity 23° 35′ required. In the places where I wrote \emph{culm}[\emph{ination}] in the translation there is nothing in the codex but a straight line running across the whole page; at one end of it \AR{خط الزوال} «line of noon» is written, at the other \AR{خط نصف النهار} «line of the meridian». On Schiaparelli's advice I preferred to translate \emph{culmination}, for at those places it is a question of the passage of the first point of Cancer, the first of Leo, etc., through the meridian. — So that it might appear better than from the headings \emph{austr.} and \emph{bor.} alone which parallaxes in latitude were negative and which positive, I put the sign + before the positive ones. When the parallaxes in longitude are additive and when subtractive is clear from the rules in vol. I, pp. 84 and 262–63\PrNote{1}{237}{The parallaxes in longitude \emph{at the hour of culmination} of the given sign are positive from Cancer to Capricorn, negative from Capricorn to Cancer, and nil in Cancer and Capricorn.}.

The faulty numbers of the codex were easy to heal, for in each clime the same parallaxes are always repeated twice; the comparison with Theon made the corrections still more certain. Theon's tables teem with not a few slips of the compositor in Halma's edition, and with more in its French translation.

In the headings of the tables I had kept the numbers of the latitudes of the climes as I had found them in the codex; but wrongly, for the following must be corrected:

{\small\LTab{lllll}{P. 95: & 16° 39′ \AR{لط} & for the codex's & 16° 32′ \AR{لب} & (exactly 16° 38′ 48″) \\
» 96: & 24° 5′ \AR{ه} & for the codex's & 24° & (the \AbjadZero{} 0′ being left out; exactly 24° 4′ 47″) \\
» 101: & 48° 53′ \AR{نج} & for the codex's & 48° 13′ \AR{يج} & (exactly 48° 52′ 46″\footnotemark{}). \\}}\footnotetext{With the obliquity 23° 35′ and a longest day of 16 hours the latitude comes out as 48° 52′ 34″; the other two values check to the second.}

The first two errors also occurred in the codex in the tables of p. 65, and I corrected them in the translation.

P. 97, at the 2nd hour of Cancer after culmination, the parallax in longitude 22′ should be restored for 21′.

\setcounter{footnote}{0}\NHead{T25}{\Nal{238}On pp. 102–106: the mean motions of the planets for the Roman calendar}{On pp. 102\9040\023106: the mean motions of the planets for the Roman calendar}

The Roman year here is the \emph{fictitious} year counted from 1 Ādhār (March) of the chronological year already begun, of which I spoke above, on p. 227. Why the mean motion of the anomaly has been left out for the superior planets and the mean motion in longitude for the inferior ones I have already explained on p. 204. — All the motions of these tables differ a little from Ptolemy's\PrNote{1}{238}{Ptolemy's tables, moreover, are referred to another era and to the wandering years (without the Julian intercalation).} over long intervals of time; see vol. I, pp. 239 and 242.

On the headings of the columns of p. 102 the same must be repeated as I mentioned on pp. 203–04. — P. 103: the minutes of the motion of the anomaly of Mercury for the single years from 10 to 17, computed in a rougher way, differ from the correct ones by 1′ and 2′. — P. 104: at the month Subāṭ the copyist had written 0 everywhere; I restored the numbers and added the Subāṭ of the leap years (although it is superfluous; see vol. II, p. 223, on II, 74). — Pp. 105, of the hours, and 106, of the days, necessarily agree with pp. 28 and 27.

\setcounter{footnote}{0}\NHead{T26}{On pp. 108–137: the equations of the planets}{On pp. 108\9040\023137: the equations of the planets}

The tables are mentioned in chs. XXXI and XLV (vol. I, pp. 64 and 113–14).

They rest on Ptolemy's, XI, 11 (ed. Halma, vol. II, pp. 300–09), which are headed \Gr{ἔκϑεσις κανόνων τῆς κατὰ μῆκος τῶν ε}′ \Gr{πλανωμένων διευκρινήσεως}, «exposition of the tables of the correction of the five planets in longitude». Ptolemy had arranged the argument by sixes of degrees in the first and last quadrants and by threes in the second and third; al-Battānī always by single degrees\PrNote{2}{238}{So already Theon, ed. Halma, II, pp. 134–93.}, taking over Ptolemy's amounts and interpolating the rest. He chose the headings of the columns more aptly than Ptolemy. Finally, very conveniently, he merged into one two columns of Ptolemy's, headed \Gr{μήκους προσϑαφαίρεσις}, «prosthaphaeresis\PrNote{3}{238}{That is, an amount now to be added, now to be subtracted; the \emph{equation} of the Arabs and of our writers.} of the longitude», and \Gr{διάφορα προσϑέσεως} (or \Gr{δ. ἀφαιρέσεως}), «differences of addition» (or «differences of subtraction»); so al-Battānī's col. III (the equation of the anomaly and the center) is the \emph{algebraic} sum of Ptolemy's cols. III and IV, as I shall show below. — Al-Battānī's col. IV is Ptolemy's VIII; the others, that is V, VI and VII, have the same number in both.

Ḥabash, ff. 42r–44v, 46r–48v, 50r–52v, 54r–56v and 58r–60v, gives tables of the equations made in the same way as al-Battānī's.

Two slips of the codex must also be corrected: in col. III, p. 116, last line, and p. 117, line 1, read 5° 15′ \AR{يه} for 5° 14′ \AR{يد}\PrNote{4}{238}{In Halma's edition of the \emph{Almagest} the equation of the anomaly of Venus answering to 174 degrees is wrongly written 14° 41′ for 14° 47′.}.

In Ptolemy's system the motions in longitude of the \emph{superior planets} and of \emph{Venus} are explained as follows. Each of these four planets has a circle \emph{eccentric} (\Gr{ὁ ἔκκεντρος}) with respect to the center of the earth or of the ecliptic, on whose periphery the center of the \emph{epicycle} moves; the Arabs, and those of our writers who followed them, mostly call it the \emph{deferent} (\emph{al-ḥāmil})\PrNote{5}{238}{In Ptolemy sometimes \Gr{ὁ φέρων τὸν ἐπίκυκλον ἔκκεντρος}, or \Gr{ὁ ἔκκεντρος κύκλος ἐφ’ οὗ φέρεται τὸ τοῦ ἐπικύκλου κέντρον}.}. The center of the epicycle goes round the circumference of the deferent in the order of the signs (from west to east), but with a motion that is unequal both with respect to the center M of the deferent and with respect to the center E of the earth; it moves uniformly, however, about a point E′, which is as far from the center M of the deferent as the center E of the earth is on the opposite side. This imaginary circle, of the same diameter as the deferent, is called by Ptolemy \Gr{ἔκκεντρος τῆς ὁμαλῆς κινήσεως} (or \Gr{παρόδου}), «the eccentric of uniform motion», by the Arabs \emph{al-muʿaddil li-l-masīr}, «that which equalizes the motion», and by our writers the \emph{equant}; \Nal{239}it is regarded as a mere circle, not as a sphere or orb. The center of the epicycle of \emph{Venus} completes the circuit of the deferent in a sidereal year of the sun; that of the \emph{three superior planets} in other intervals of time. So \emph{Venus} is always in mean conjunction with the sun. — The \emph{superior planets} complete the circumference of the epicycle in one sidereal year\PrNote{1}{239}{All the planets move in the upper half of the epicycle in the order of the signs (from west to east), in the lower half the contrary way. The motion of the three \emph{superior planets} on the epicycle equals the excess of the mean motion of the sun in longitude over their own mean motions of the center of the epicycle.}, and once a year (standing in the true apogee of the epicycle) they are in mean conjunction with the sun, once (in the true perigee of the epicycle) in mean opposition. \emph{Venus}, however, completes its epicycle with its mean motion in 583 days, 22 hours and 15 minutes, or about 19 solar months.

The line KG of the apsides of the eccentric keeps a constant direction with respect to the fixed stars; in \emph{Venus} and \emph{Mars} it coincides with the line of the greatest inclination of the plane of the eccentric to the plane of the ecliptic, in \emph{Jupiter} it deviates from this line by 20° to the west, in \emph{Saturn} by 50° to the east. The apogees of the eccentrics of \emph{Saturn}, \emph{Jupiter} and \emph{Mars} always incline to the north of the ecliptic, the perigees always to the south; but the apogee and the perigee of \emph{Venus} undergo every change, taking now a northern, now a southern latitude, and sometimes lying in the plane of the ecliptic. — The same line KG moves about the center E of the earth with the motion of the precession, or of the fixed stars, carrying the points E′ and M with it.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,-8);
\coordinate (Ep) at (477.6,409);
\coordinate (M) at (477.6,493.5);
\coordinate (E) at (478,578);
\coordinate (H) at (230,694);
\coordinate (P) at (104.1,752.9);
\coordinate (Q) at (138.9,798.9);
\draw (Ep) circle[radius=319.6];
\draw (M) circle[radius=319.5];
\draw (H) circle[radius=139];
\draw (477.4,89.5) -- (478.1,813);
\draw (Ep) -- (Q);
\draw (E) -- (P);
\fill (Ep) circle[radius=4];
\fill (M) circle[radius=4];
\fill (E) circle[radius=4];
\node at (500,204) {G};
\node at (518,400) {E\rlap{$'$}};
\node at (525.5,485) {M};
\node at (518,570.5) {E};
\node at (228,727) {H};
\node at (66.5,756.5) {P};
\node at (119.5,837.5) {Q};
\node at (495.5,849) {K};
\end{tikzpicture}}

In these four planets the eccentricity is EM, and EE′ is twice it. The \emph{true} apogee of the epicycle is the point, wherever it lies on the outer semicircumference of the epicycle, on which the straight line produced from the center E of the earth through the center H of the epicycle falls; the \emph{mean} apogee of the epicycle is the point on which the straight line drawn from the center E′ of the equant through the center of the epicycle falls. The mean and the true apogee coincide whenever the center of the epicycle is in the apogee G or the perigee K of the eccentric.

In the three superior planets the line drawn from the center of the epicycle to the planet coincides, at the mean conjunctions and oppositions with the sun, with the line of the mean motion of the sun; outside the conjunctions and oppositions it is parallel to it. In the inferior planets the line of the mean motion on the eccentric is parallel to the line of the mean motion of the sun.

The circles mentioned above lie in planes different from that of the ecliptic; but since their inclinations do not sensibly change the longitudes of the planets, Ptolemy, to explain the motions in longitude, supposes all the circles to be drawn in the same plane as the ecliptic\PrNote{2}{239}{\emph{Almag.} IX, 6 (ed. Halma, vol. II, p. 160). — Elsewhere, teaching the computation of the latitudes of the planets (XIII, 4, ed. Halma, vol. II, pp. 386, 388, 393–94, 397, 400), he shows that the greatest difference, additive or subtractive, that falls to the longitudes because of the \emph{inclination} of the epicycle is 2′ in Venus, 3′ in Mercury, 1′ in Saturn, 1′ in Jupiter and nil in Mars (Delambre, computing more exactly in the notes to Halma's edition of the Almagest, found 1′ 40″, 6′ 55″, 0′ 17″, 0′ 15″ and 1′ 31″); and that the greatest arising from the \emph{slant} of the epicycle is 1′ in Venus and 6′ in Mercury (Halma, II, pp. 406, 407; Delambre in the notes 1′ 0″ and 7′ 29″).}, as he had also done for the moon.

Let ABD be the ecliptic, GHK the deferent, H the center of the epicycle at a given moment, and G the apogee of the eccentric (whose longitude on the ecliptic is A). According to its mean motion about the center E′ of the equant, the center of the epicycle will hold the longitude Z on the ecliptic; but according to its true motion, as seen from the center E of the earth, it will be at the longitude X. The arc ZX, the difference between the mean and the true place, is called by Ptolemy \Gr{ἡ ζωδιακὴ ἀνωμαλία}, «the zodiacal inequality», and by al-Battānī and the Arabs «\emph{the equation of the anomaly and the center}»\PrNote{1}{240}{\emph{Taʿdīl al-ḥāṣṣa wa-l-markaz}; for its amount is also the difference between the true and the mean apogee of the epicycle, which one must use to convert the mean anomaly into the true. What the \emph{center} is I shall say immediately below.}; \Nal{240}hence the name \emph{equation of the center}, which astronomers use even today. This equation is measured by the angle XHZ = E′HE. Drawing the perpendiculars EN and MS to the straight line ZHE′ produced, one sees at once that

\LDisp{}{$\displaystyle \sin \text{equat. of the center} = \sin E'HE = R\,\dfrac{NE}{HE}\,.$}

Let \emph{m} be what the Arabs and our writers of the Middle Ages call the \emph{center} (\emph{al-markaz}), that is, the arc AZ of the ecliptic between the longitude of the apogee of the eccentric and the mean place of the planet; it is measured by the angle AE′Z at the center of the equant. Let \emph{e} be the eccentricity, that is, EM = ME′; then

\LDisp{}{$\displaystyle NE = E'E\,\dfrac{\sin NE'E}{R} = 2e\,\dfrac{\sin m}{R}\,.$}

It remains for us to find \LDisp{}{$\displaystyle HE = \sqrt{\overline{HN}^2 + \overline{NE}^2} = \sqrt{(HS + SN)^2 + \overline{NE}^2}\,.$}

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\itshape\small,inner sep=1pt}]
\path (0,20);
\coordinate (Ep) at (391,331);
\coordinate (M) at (391,402);
\coordinate (E) at (391,485);
\coordinate (H) at (213,252);
\coordinate (Z) at (124.7,212.7);
\coordinate (X) at (160,182.5);
\coordinate (S) at (424,347.5);
\coordinate (N) at (456.5,361);
\draw (389.5,488) circle[radius=382];
\draw (391,412) circle[radius=239];
\draw (391,106) -- (391,871);
\draw (Z) -- (Ep);
\draw (X) -- (E);
\begin{scope}[dash pattern=on 1.8pt off 1.2pt]
\draw (Ep) -- (N);
\draw (H) -- (M);
\draw (M) -- (449,303);
\draw (E) -- (N);
\end{scope}
\node at (391.5,61) {A};
\node at (418,206) {G};
\node at (85,206) {Z};
\node at (157,144) {X};
\node at (253,240) {H};
\node at (361,295) {E\rlap{$'$}};
\node at (436,329) {S};
\node at (481,351) {N};
\node at (370,419) {M};
\node at (363,512) {E};
\node at (363,682.5) {K};
\node at (390.5,904) {B};
\node at (797.5,485) {D};
\end{tikzpicture}}

\LDisp{}{$\displaystyle HS = \sqrt{\overline{HM}^2 - \overline{MS}^2}\,, \quad \text{where} \quad HM = \text{radius of the deferent} = \rho\,.$}

\LDisp{}{$\displaystyle MS = E'M\,\dfrac{\sin ME'S}{R} = e\,\dfrac{\sin m}{R}\,,$}

\LDisp{}{$\displaystyle \text{so} \quad HS = \sqrt{\rho^2 - \left(\dfrac{e\sin m}{R}\right)^2}\,.$}

\LDisp{}{$\displaystyle \text{Moreover} \quad SN = E'N - E'S$}

\LDisp{}{$\displaystyle E'N = E'E\,\dfrac{\sin NEE'}{R} = E'E\,\dfrac{\cos NE'E}{R} = 2\,e\,\dfrac{\cos m}{R}$}

\LDisp{}{$\displaystyle E'S = E'M\,\dfrac{\sin E'MS}{R} = E'M\,\dfrac{\cos NE'E}{R} = e\,\dfrac{\cos m}{R}\,.$}

\LDisp{}{$\displaystyle \text{So} \quad \overline{HE}^2 = \Bigl\{\sqrt{\rho^2 - \left(\dfrac{e\sin m}{R}\right)^2} + \dfrac{2e\cos m}{R} - \dfrac{e\cos m}{R}\Bigr\}^2 + \left(\dfrac{2e\sin m}{R}\right)^2$}

\LDisp{}{$\displaystyle HE = \sqrt{\Bigl\{\sqrt{\rho^2 - \left(\dfrac{e\sin m}{R}\right)^2} + \dfrac{e\cos m}{R}\Bigr\}^2 + \left(\dfrac{2e\sin m}{R}\right)^2}\,,$}

which is the \emph{geocentric distance of the center of the epicycle}. Hence, finally:

\LDisp{}{$\displaystyle \sin \text{equat. of the center} = \dfrac{2e\sin m}{\text{dist. of the center of the epicycle from the center of the earth}}\,.$}

With this formula, derived from Ptolemy's geometrical constructions, al-Battānī and many others (Regiomontanus himself among them) no doubt made or checked the table of the equation of the center.

With tangents a far simpler rule is found:

\LDisp{}{$\displaystyle \tan \text{equat. of the center} = \tan E'HE = R\,\dfrac{NE}{HN} = \dfrac{2e\sin m}{\sqrt{\rho^2 - \left(\dfrac{e\sin m}{R}\right)^2} + \dfrac{e\cos m}{R}}\,;$}

and, taking \emph{R} and \Gr{ρ} as one part and referring \emph{e} to \Gr{ρ} = 1:

\LDisp{}{$\displaystyle \tan \text{equat. of the center} = \dfrac{2e_1\sin m}{\sqrt{1 - (e_1\sin m)^2} + e_1\cos m}\,.$}

\Nal{241}This equation gives both the discrepancy arising from the unequal motion of the center of the epicycle and the difference between the \emph{mean anomaly} (that is, the arc of the epicycle counted from the mean apogee of the epicycle) and the \emph{true anomaly} \Gr{ψ} (the arc of the epicycle counted from the true apogee of the epicycle). — Such an equation is given in al-Battānī's col. III. — Ptolemy, however, always divides this inequality on the ecliptic, which arises from the motion of the center of the epicycle on the deferent (and which he calls the «\emph{zodiacal inequality}», \Gr{ἡ ζωδιακὴ ἀνωμαλία}), into two parts, not only in the geometrical constructions but also in the tables. One of them (\Gr{προσϑαφαίρεσις μήκους}, «prosthaphaeresis of the longitude») is the equation computed simply (\Gr{κατὰ τὸ ἁπλοῦν}), as if the center of the epicycle traveled along the circumference of the equant, not of the deferent; so that, calling $2e_1$ the eccentricity of the equant in decimal parts of the radius of the equant, and taking the radius of the equant itself as one part, we can compute Ptolemy's col. III by the formula

\LDisp{}{$\displaystyle \tan \text{prosthaphaeresis of the longitude} = \dfrac{2e_1\sin m}{1 + 2e_1\cos m}\,,$}

as we said one must proceed in the hypothesis of the eccentric of the moon. But since the center of the epicycle really moves on the circumference of the deferent, not of the equant, its distance from the center of the equant will be 1 (or 60\textsuperscript{\itshape p} by the usage of the ancients) only twice in the whole circumference of the deferent; at all the other places, therefore, the prosthaphaeresis of the longitude will have to be corrected. So Ptolemy seeks by how much it grows at the perigee and by how much it decreases at the apogee; these corrections, to be applied to the prosthaphaereses of the longitude, he set in col. IV of his tables (\Gr{διάφορα προσϑέσεως} or \Gr{διάφορα ἀφαιρέσεως}). The matter will appear more clearly from the following diagram. Ptolemy computes the prosthaphaeresis of the longitude, that is, col. III, as if the center of the epicycle were at the point \emph{h} of the equant, not at the point H of the deferent; instead of the true zodiacal anomaly (or the equation of the center) EHE′, therefore, he considers the angle EhE′ (the prosthaphaeresis of the longitude). The error arising from this is the angle hEH, now to be added to the prosthaphaeresis, now to be subtracted; it is given in Ptolemy's col. IV. — The algebraic sum of cols. III and IV makes up the equation of the center. But Ptolemy himself, XI, 10 (ed. Halma, vol. II, p. 295), points out: «Here, indeed, as in a treatise, it was fitting to set such a distinction of the zodiacal inequality before the eyes, and therefore to set it out in two columns; but in its use one column too, gathered from the algebraic sum of those two, will suffice» (\Gr{ἐνϑάδε μὲν οὖν, ὡς ἐν συντάξει, προσῆκον ἦν τὴν τοιαύτην διάκρισιν τῆς ζωδιακῆς ἀνωμαλίας ὑπ’ ὄψιν ποιήσασϑαι, καὶ διὰ τοῦτο ἐν δυσὶ σελιδίοις ἐκϑέσϑαι, ἐπὶ μέντοι τῆς χρείας αὐτῆς ἀπαρκέσει καὶ ἓν σελίδιον ἐκ τῆς ἀμφοτέρων τούτων προσϑαφαιρέσεως ἐπισυνηγμένον}).

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,37);
\coordinate (Ep) at (269.5,343);
\coordinate (M) at (269.5,421);
\coordinate (E) at (270,505);
\coordinate (H) at (118,232);
\coordinate (h) at (72.2,198.4);
\draw (266.75,343) circle[radius=243.5];
\draw (266.75,424.25) circle[radius=242.5];
\draw (269.5,99) -- (269.5,669);
\draw (h) -- (Ep);
\draw (E) -- (h);
\draw (E) -- (H);
\fill (M) circle[radius=4];
\node at (59.5,164) {h};
\node at (133,210) {H};
\node at (297,338) {E\rlap{$'$}};
\node at (296.5,420) {M};
\node at (295.5,499.5) {E};
\end{tikzpicture}}

Now a second correction must be applied to the longitude because of the varying position of the planet on the circumference of the \emph{epicycle}. Let the planet be at T; the arc XY, or the angle XEY, is sought. Drawing the perpendicular Tt:

\LDisp{}{$\displaystyle \sin XEY = R\,\dfrac{Tt}{ET} = R\,\dfrac{Tt}{\text{geocentr. dist. of the planet}}$}

\LDisp{}{$\displaystyle Tt = \dfrac{TH \times \sin XHT}{R} = \dfrac{r\sin\psi}{R}\,,$}

where \emph{r} is the known radius of the epicycle, in parts of which 60 make the radius of the deferent and of the equant. And the distance of the planet from the center of the earth is

\LDisp{}{$\displaystyle ET = \sqrt{(EH + Ht)^2 + Tt^2}\,;$}

\Nal{242}but EH = the geocentric distance of the center of the epicycle, found above, and

\LDisp{}{$\displaystyle Ht = \dfrac{TH \times \sin HTt}{R} = \dfrac{r\cos\psi}{R}\,,$}

\LDisp{}{$\displaystyle \text{so} \quad ET = \sqrt{\left(\text{dist. of the center of the epicycle} + \dfrac{r\cos\psi}{R}\right)^2 + \left(\dfrac{r\sin\psi}{R}\right)^2}\,.$}

\LDisp{}{$\displaystyle \text{Finally} \quad \sin \text{equat. of the anomaly} = \dfrac{r\sin\psi}{\text{geocentric distance of the planet}}\,.$}

This \emph{equation of the anomaly} (\Gr{ἀνωμαλίας προσϑαφαίρεσις}) is the difference between the true place of the center of the epicycle and the true place of the planet on the ecliptic; that is, it is the arc of the ecliptic contained between the line of the true place of the center of the epicycle and the line of the true place of the planet. —

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,-22);
\coordinate (Ep) at (471,340);
\coordinate (M) at (471,424);
\coordinate (E) at (471,507);
\coordinate (H) at (258,340);
\coordinate (T) at (183,396);
\coordinate (t) at (237,323.5);
\coordinate (Z) at (87.2,340);
\coordinate (X) at (142.5,249.5);
\coordinate (Y) at (80.3,356.4);
\draw (469.5,511.5) circle[radius=419];
\draw (470,425) circle[radius=226.6];
\draw (H) circle[radius=95.5];
\draw (471,89) -- (471,935);
\draw (Z) -- (Ep);
\draw (X) -- (E);
\draw (Y) -- (E);
\draw (H) -- (T);
\draw[dash pattern=on 1pt off 1.2pt] (T) -- (t);
\fill (M) circle[radius=4];
\node at (470,56.5) {A};
\node at (501.5,169.5) {G};
\node at (121.5,220) {X};
\node at (189,255) {x};
\node at (247,298) {t};
\node at (61.5,315.5) {Z};
\node at (510,333) {E\rlap{$'$}};
\node at (52.5,373.5) {Y};
\node at (271,374) {H};
\node at (508,425) {M};
\node at (171.5,431) {T};
\node at (503,516) {E};
\node at (926,506.5) {D};
\node at (508,678.5) {K};
\node at (485.5,970.5) {B};
\end{tikzpicture}}

With tangents the formula becomes:

\LDisp{}{$\displaystyle \tan \text{equat. of the anomaly} = \tan XEY = R\,\dfrac{Tt}{Et}$}

\LDisp{}{$\displaystyle Et = EH + Ht = \text{dist. of the center of the epicycle} + \dfrac{r\cos\psi}{R}$}

\LDisp{}{$\displaystyle \tan \text{equat. of the anomaly} = \dfrac{r\sin\psi}{\text{dist. of the center of the epic.} + \dfrac{r\cos\psi}{R}}\,,$}

or, making R = 1, like the radius of the deferent, and taking \emph{r} in decimal parts of the radius of the deferent:

\LDisp{}{$\displaystyle \tan \text{equat. of the anomaly} = \dfrac{r_1\sin\psi}{\text{dist. of the center of the epic.} + r_1\cos\psi}\,.$}

From the constructions made one gathers:

1°. That the equation of the center is nil when the center of the epicycle occupies the apogee or the perigee of the eccentric (the deferent), and greatest at the two middle points; and that it is equal at places of the deferent diametrically opposite, as also at places equally distant on either side from the apogee or from the perigee of the deferent.

2°. That the equation of the center is to be subtracted from the mean center in the first semicircle AYB (in which the longitude X of the true center precedes the longitude Z of the mean center) and added in the second. — That the same equation of the center is to be added to the mean anomaly, and subtracted from it, the other way round.

3°. That the equation of the anomaly is nil when, with the center of the epicycle holding the apogee or the perigee of the eccentric (the deferent), the planet occupies the apogee or the perigee of the epicycle; for then the true apogee and perigee of the epicycle coincide with the mean ones. That it is greatest when the center of the epicycle is in the perigee of the eccentric and the planet at that point of the epicycle which is marked by the tangent drawn from the center of the world to the circumference of the epicycle.

4°. That the equation of the anomaly is to be added to the longitude of the true center in the first semicircle of the epicycle and subtracted in the second.

One column would suffice to give the equation of the anomaly if the center of the epicycle always kept the same distance from the center of the earth. Since this does not happen, to equate the motions without too great a number of tables one will have to give the variations that fall to the equations because of the different distances by proportional minutes. Since in these five planets the variation from the perigee to the apogee is so great that proportional minutes, if set simply as was done for the moon, would produce sensible errors, Ptolemy, whom al-Battānī follows, put in col. VI the equation of the anomaly for the mean distance of the center of the epicycle from the earth; in V the amount to be taken from the sixth so that the equation for the greatest distance of the epicycle results; in VII the excess of the equation for the least distance over the equation for the mean distance; \Nal{243}and finally in VIII the proportional minutes for finding the equations at the intermediate distances. These proportional minutes have been computed for the greatest equations, namely those that occur at the tangent drawn from the center of the earth to the circumference of the epicycle; for the corrections of the equations falling at the other points of the epicycle keep sensibly the same proportion (see \emph{Almag.} XI, 10, ed. Halma, vol. II, pp. 296–99). — So, comparing what we said of the lunar tables (p. 225), al-Battānī's rules in vol. I, pp. 113–114, will be easily understood.

The matter is more involved in \emph{Mercury}, in which the center M of the deferent\PrNote{1}{243}{In the \emph{Hypotheses}, ed. Halma, p. 48, l. 10, the centers of Mercury's equant and deferent are placed between the center of the ecliptic, or of the earth, and the \emph{southern} limit (\Gr{νότιον πέρας}); but perhaps this is an error of that not very good edition for \emph{northern}.} does not hold the middle place between the center E′ of the equant and the center E of the earth, but goes round a small circle (called by the Arabs \emph{al-mudīr}, «the revolving one»), whose center F is as far from M and from E′ as the center of the equant is from the center of the earth. So at times the center of the deferent falls on the center of the equant; then the point of the apogee of the deferent holds the perigee of the equant, and both circles coincide\PrNote{2}{243}{Taking the radius of the eccentric (the deferent) as 60\textsuperscript{\itshape p}, the distance of the point E from E′, like that of E′ from F, is put at 3\textsuperscript{\itshape p} in the \emph{Almagest}; so the eccentricity of the deferent varies between 3\textsuperscript{\itshape p} and 9\textsuperscript{\itshape p}. In the later \emph{Hypotheses}, p. 48, the distance of E from E′ being kept at 3\textsuperscript{\itshape p}, the radius FE′ of the small circle is taken as 2\textsuperscript{\itshape p} 50′, so that the eccentricity varies between 3\textsuperscript{\itshape p} and 8\textsuperscript{\itshape p} 40′. This explains the fractions in Tannery, \emph{Recherches sur l'hist. de l'astr. ancienne}, p. 251, ll. 4–8.}. The line of the apsides of the equant moves about E with the motion of the precession, as in the other planets. The center of the epicycle completes the circumference of the deferent in the order of the signs in one sidereal year of the sun; and in the same time, against the order of the signs (from east to west), the center of the deferent travels round the revolving small circle, and the line of the apsides of the deferent describes a whole circle; so that, because of the sum of these equal but contrary motions, the center of the epicycle holds the apogee of the eccentric (the deferent) twice in a sidereal year, and twice the perigee. For the same reason the angular distance of the apogee of the equant from the apogee of the deferent is always as great as its distance, on the opposite side, from the center of the epicycle. — The mean motion of the center of the epicycle equals the mean motion of the sun in longitude; Mercury, however, completes its epicycle with its mean motion in about 115 days, 21 hours and 5 minutes.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (260,3.5);
\draw (545,388) circle[radius=282.5];
\draw (545.5,546) circle[radius=283.4];
\draw (544.5,468.5) circle[radius=78.6];
\draw (545,105) -- (545,830);
\fill (545,468.5) circle[radius=4];
\fill (545,627) circle[radius=4];
\node at (558,72) {G};
\node at (578,369) {M};
\node at (575.5,467.5) {F};
\node at (572,572) {E\rlap{$'$}};
\node at (577,619) {E};
\node at (567,684) {K};
\end{tikzpicture}}

The least distance of the epicycle from the earth occurs when the center of the epicycle is 120 degrees of the circle away from the apogee of the equant on either side, not when it holds the fixed perigee of the equant or the moving perigee of the deferent; and this because of the equal but contrary motions of the center of the epicycle and of the center of the deferent. — The line of the apsides of the equant lies in the line of the greatest inclination of the plane of the eccentric to the plane of the ecliptic; the apogee and the perigee are now northern, now southern, now in the plane of the ecliptic.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (40,38.5);
\coordinate (E) at (779,970);
\coordinate (Ep) at (779.5,851);
\coordinate (M) at (779.5,601);
\coordinate (F) at (779,726);
\coordinate (I) at (864.7,635);
\coordinate (N) at (838.6,913.7);
\coordinate (H) at (425,475);
\coordinate (T) at (245,480);
\coordinate (X) at (260,244.4);
\coordinate (Z) at (229.3,267.5);
\coordinate (Y) at (121.8,366.9);
\draw (E) ++(214.6:892) arc[start angle=214.6, end angle=253.6, radius=892];
\draw (779.5,115) -- (779.5,1153);
\draw (H) circle[radius=177];
\draw (F) circle[radius=125];
\draw (E) -- (X);
\draw (Ep) -- (Z);
\draw (E) -- (Y);
\draw (H) -- (T);
\draw (F) -- (I);
\begin{scope}[dash pattern=on 1.6pt off 1.4pt]
\draw (H) -- (M);
\draw (M) -- (I);
\draw (I) -- (Ep);
\draw (Ep) -- (N);
\draw (N) -- (E);
\end{scope}
\draw (F) ++(-90:30) arc[start angle=-90, end angle=-47, radius=30];
\draw (F) ++(-90:37) arc[start angle=-90, end angle=-47, radius=37];
\draw (Ep) ++(-90:30) arc[start angle=-90, end angle=-133.3, radius=30];
\draw (Ep) ++(-90:37) arc[start angle=-90, end angle=-133.3, radius=37];
\node at (821.5,130.5) {G};
\node at (259,203.5) {X};
\node at (196.5,250) {Z};
\node at (343.5,277) {P};
\node at (251.5,339.5) {Q};
\node at (102.5,347) {Y};
\node at (454,442.5) {H};
\node at (209,502.5) {T};
\node at (812,580) {M};
\node at (884.5,613) {I};
\node at (747,726.5) {F};
\node at (815,822) {E\rlap{$'$}};
\node at (876.5,917) {N};
\node at (805.5,992) {E};
\node at (826,1151.5) {K};
\end{tikzpicture}}

Now let us compute the equations of Mercury. Let GK be the line of the apsides of the equant, and at a given moment let the center M of the deferent be supposed to have come by its retrograde motion to the point I. Because of what I said above, the center of the epicycle will then be at H, so that the angle GE′H (or the mean center \emph{m}) equals the angle GFI. X will be the longitude of the true apogee P of the epicycle, Z (on the straight line ZHE′) the longitude of the mean apogee Q of the epicycle; \Nal{244}so, with the planet at T (whose true longitude is Y), QT is the mean anomaly and PT the true anomaly. \emph{m} and the arc QT are gathered from the tables of the mean motions; the eccentricity \emph{e} = EE′ = E′F = FI is also known. — In the isosceles triangle IFE′

\LDisp{}{$\displaystyle IE' : E'F = \sin IFE' : \sin FIE'$}

\LDisp{}{$\displaystyle \text{or} \quad IE' : e = \sin\,(180^\circ - m) : \sin\left(\dfrac{m}{2}\right)\,,$}

\LDisp{}{$\displaystyle \text{whence} \quad IE' = \dfrac{e\sin(180^\circ - m)}{\sin\left(\dfrac{m}{2}\right)} = \dfrac{e\sin m}{\sin\left(\dfrac{m}{2}\right)}\,;$}

\LDisp{}{$\displaystyle \text{and since} \quad \sin m = \sin 2\left(\dfrac{m}{2}\right) = 2\sin\left(\dfrac{m}{2}\right)\cos\left(\dfrac{m}{2}\right)\,,$}

\LDisp{}{$\displaystyle \text{finally} \quad IE' = 2e\cos\left(\dfrac{m}{2}\right)\,.$}

In the triangle E′IH the angle $IE'H = m + \dfrac{m}{2}$, and the radius of the deferent IH = 60\textsuperscript{\itshape p};

\LDisp{}{$\displaystyle \text{so} \quad E'H = \dfrac{IE' \times \cos IE'H}{R} + \sqrt{\overline{IH}^2 - \left(\dfrac{IE' \times \sin IE'H}{R}\right)^2}$}

\LDisp{}{$\displaystyle E'H = \dfrac{2e}{R}\cos\left(\dfrac{m}{2}\right)\cos\left(m + \dfrac{m}{2}\right) + \sqrt{60^2 - \left[\dfrac{2e}{R}\cos\left(\dfrac{m}{2}\right)\sin\left(m + \dfrac{m}{2}\right)\right]^2}$}

which is the \emph{distance of the center of the epicycle from the center of the equant}. Let us call it \Gr{Δ}.

Now let the perpendicular EN be drawn to the straight line HE′, produced as far as necessary. In the right-angled triangle E′NE:

\LDisp{}{$\displaystyle NE = E'E\,\dfrac{\sin NE'E}{R} = \dfrac{e\sin m}{R}\,, \qquad E'N = E'E\,\dfrac{\sin E'EN}{R} = \dfrac{e\cos m}{R}\,;$}

so in the triangle HNE:

\LDisp{}{$\displaystyle \text{geocentric distance of the center of the epicycle} = HE = \sqrt{(E'H + E'N)^2 + \overline{NE}^2}$}

\LDisp{}{$\displaystyle = \sqrt{\left(\Delta + \dfrac{e\cos m}{R}\right)^2 + \left(\dfrac{e\sin m}{R}\right)^2}\,.$}

And in the same triangle HNE:

\LDisp{}{$\displaystyle \sin \text{equat. of the center} = \sin E'HE = R\,\dfrac{NE}{HE} = \dfrac{e\sin m}{\text{geocentr. dist. of the center of the epicycle}}\,.$}

The \emph{equation of the anomaly} (that is, the angle HEY = arc XY) is computed in the same way as in the other planets. The \emph{tables of Mercury} are constructed as I have shown for the other planets.

The elements of all the tables, both in sixtieths of the radius of the deferent taken as 60\textsuperscript{\itshape p} and in decimals of the same radius made 1\textsuperscript{\itshape p}, are these:

{\small\LTab{lll}{ & \emph{Eccentricity of the equant\PrMark{1}} & \emph{Radius of the epicycle at the mean distance} \\
Saturn & 6\textsuperscript{\itshape p} 50′ = 0.113888 … & 6\textsuperscript{\itshape p} 30′ = 0.108333 … \\
Jupiter & 5\textsuperscript{\itshape p} 30′ = 0.091666 … & 11\textsuperscript{\itshape p} 30′ = 0.191666 … \\
Mars & 12\textsuperscript{\itshape p} 0′ = 0.2 & 39\textsuperscript{\itshape p} 30′ = 0.658333 … \\
Venus & 2\textsuperscript{\itshape p} 30′ = 0.041666 … & 43\textsuperscript{\itshape p} 10′ = 0.719444 … \\
Mercury & 3\textsuperscript{\itshape p} 0′ = 0.05 & 22\textsuperscript{\itshape p} 30′ = 0.375 \\}}\PrText{1}{244}{For Venus and the superior planets it is twice the eccentricity of the deferent.}

\Nal{245}The same are in the \emph{Canobic Inscription}, set up in the 10th year of Antoninus (that is, about six years after the Almagest), which gives the roots, or foundations (\Gr{ἀρχαὶ}), of the celestial motions and is usually appended to the end of the Hypotheses (ed. Halma, pp. 57–58); in the \emph{Hypotheses}, however, which are later than that inscription, the radius of Mercury's epicycle is put at 22\textsuperscript{\itshape p} 15′ = 0.3708333 … and the eccentricity of Saturn's equant at 6\textsuperscript{\itshape p} 40′ = 0.11111 …\PrNote{1}{245}{In Tannery, \emph{Recherches}, p. 251, who follows the Hypotheses, the radius of the epicycle of Venus (wrongly 0.71777 …) and of Mars (wrongly 0.65333 …) and the eccentricity of Jupiter's equant (wrongly 0.09666 …) should be corrected.}.

\setcounter{footnote}{0}\NHead{T27}{On pp. 138–139: the stations of the planets}{On pp. 138\9040\023139: the stations of the planets}

On these tables see ch. XLVI (vol. I, p. 114) and the spurious appendix D (vol. I, p. 147).

They differ in the minutes from \emph{Ptolemy's}, XII, 7 (ed. Halma, vol. II, pp. 354–55), because Ptolemy took as the argument of the tables not the \emph{true center} but the \emph{mean} (\Gr{τὸ περιοδικὸν μῆκος}). But they agree with Theon's, vol. III, pp. 11–15, and the comparison with these made it easy to check the numbers of the codex\PrNote{2}{245}{But in Theon the first station of Jupiter under 42° and 54° of the argument is wrongly 124° \emph{21}′ and 128° \emph{46}′ for 124° \emph{28}′ and 128° \emph{43}′, as al-Battānī rightly has. Moreover, as Schiaparelli points out, the minutes of the stations of Mars under 90° were wrong in Theon and in the Escorial codex (25′ and 35′ for the correct 22′ and 38′).}. It must also be noted that the sum of the stations is always 360°; for, as will be clear from what follows, if 180° − \Gr{ψ} is the corrected anomaly that produces the first station, or the beginning of the retrogression, 180° + \Gr{ψ} will be the corrected anomaly that produces the second station, or the end of the retrogression.

I shall set out briefly Ptolemy's doctrine of the stations (\Gr{στηριγμοί}) and the retrogressions (\Gr{προηγήσεις}) of the planets (\emph{Almag.} XII, 1–7, ed. Halma, vol. II, pp. 312–355), so that the method of computing the tables may be known.

From the center of the earth let a straight line be drawn to the position of the planet on the circumference of the epicycle, and let it be produced so that it cuts the epicycle. Whenever the ratio of half the straight line contained in the epicycle to the outer part of the line is greater than the ratio of the velocity of the epicycle (on the circumference of the deferent) to the velocity of the planet (on the circumference of the epicycle), the planet is \emph{retrograde}; whenever these ratios are equal, the planet is \emph{stationary}.

We have seen (p. 238) that the center of the epicycle moves with uniform motion about a certain point different from the center of the earth and from the center of the deferent. Let \emph{m} be the mean elongation of the center of the epicycle from the longitude of the apogee, that is, the mean center (p. 240); it is asked how far the epicycle moves with its true motion with respect to the center of the earth while with its mean motion it passes through a small angle \emph{a}. Let the equations of the center answering to the amounts \emph{m} + \emph{a} and \emph{m} be computed, and let the difference of the equations be subtracted from the arc \emph{a} or added to it, as the case requires; the arc completed by the center of the epicycle with its true motion, that is, the \emph{true velocity of the epicycle} at that time, will result. When this is known, let the time \emph{t} answering to the mean motion \emph{a} be found from the tables; it will then be easy to derive the corresponding mean motion of the anomaly (that is, of the planet on the epicycle), to which must be added, or from which must be subtracted, what was subtracted from or added to the arc \emph{a}\PrNote{3}{245}{That is, adding what was subtracted before, etc.}; the \emph{true velocity of the planet} on the epicycle will result.

Now one must find how far the planet is from the true apogee of the epicycle at the beginning of the retrogression or at the beginning of the progression. From the center E of the earth let a straight line cutting the epicycle in two points T and K be drawn in such a way that ½ TK (or LT) is to TE as the velocity of the epicycle to the velocity of the planet; T will then be the point of the epicycle at which the planet is seen stationary and begins to retrogress. Let HL be drawn; it is necessarily perpendicular to TK.

\Nal{246}Because of the constructions made, the ratio of LT to TE is known, and so also that of 2LT (or KT) to TE, and that of KE to TE. — The straight line HD is known, since it is the radius of the epicycle, and so is HE, since it is the distance of the center of the epicycle from the center of the earth, to be computed by the rules set out by me elsewhere; so PE and DE become known. But\PrNote{1}{246}{If two secants are drawn from a point outside a circle, the rectangle contained by one secant and its outer part will be equal to the rectangle contained by the other secant and its outer part (corollary of prop. 36 of book III of Euclid).} PE × DE = KE × TE; and we have seen that the ratio of KE to TE is known; so KE and TE will also become known singly, and from them KT, its half LT, and LE.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,7.8);
\coordinate (H) at (196.5,267);
\coordinate (E) at (192,755);
\coordinate (K) at (96.5,185);
\coordinate (T) at (128.7,377.5);
\coordinate (L) at (112.6,281.1);
\draw (H) circle[radius=129.5];
\draw (196.5,137.5) -- (E);
\draw (K) -- (E);
\begin{scope}[dash pattern=on 1.2pt off 1.4pt]
\draw (H) -- (L);
\draw (H) -- (T);
\end{scope}
\node at (209,102) {P};
\node at (91.5,154) {K};
\node at (230.5,261.5) {H};
\node at (92,285) {L};
\node at (96.5,407.5) {T};
\node at (222,426.5) {D};
\node at (232,781) {E};
\end{tikzpicture}}

\LDisp{}{$\displaystyle \text{The angle } LHT \text{ is known by the rule} \quad \sin LHT = R\,\dfrac{LT}{HT}\,,$}

\LDisp{}{$\displaystyle \text{the angle } HEL \text{ by the rule} \quad \cos HEL = R\,\dfrac{LE}{HE}\,;$}

so the angle LHE = 90° − HEL, the angle THD = LHE − LHT and the arc TD sought are known, so that the point of the epicycle becomes known at which the planet would be stationary and would begin to retrogress \emph{if the center of the epicycle did not move}. — To find the second station and the beginning of the progression it is enough to repeat on the right side of the epicycle all that I have set out for the left; it will also be clear that, \emph{the position of the epicycle being unchanged}, the beginning of the retrogression and the beginning of the progression are equally distant from the true apogee of the epicycle.

Now the \emph{true} arc of the epicycle is sought that the planet traverses from the beginning to the middle of the retrogradation.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (37,21);
\coordinate (H) at (229.5,306.5);
\coordinate (Ep) at (696,345);
\coordinate (E) at (705,485);
\coordinate (Q) at (75,293.8);
\coordinate (P) at (84.4,252);
\coordinate (T) at (289,449.6);
\coordinate (h) at (217,350);
\draw (H) circle[radius=155];
\draw (677.5,48) -- (712,595);
\draw (Q) -- (Ep);
\draw (P) -- (E);
\draw (T) -- (E);
\draw[dash pattern=on 1.6pt off 1.6pt] (h) -- (E);
\node at (61.5,214) {P};
\node at (49.5,298) {Q};
\node at (242.5,271) {H};
\node at (218,375.5) {h};
\node at (378,352) {D};
\node at (363,414) {d};
\node at (292,484) {T};
\node at (725,322) {E\rlap{$'$}};
\node at (728.5,491.5) {E};
\end{tikzpicture}}

Let E be the center of the earth, E′ that of the equant and H that of the epicycle; so P is the true apogee of the epicycle, D the true perigee of the epicycle and Q the mean apogee of the epicycle. Let T be the planet at the point of the epicycle at which it begins to retrogress. The arc TD is already known from what precedes; yet the planet does not traverse exactly this arc in half the retrogression, for while the planet approaches the true perigee D on the epicycle, the center of the epicycle moves farther from the apogee of the deferent. That is, at the middle of the true retrogradation the center of the epicycle will be at \emph{h} and the true perigee of the epicycle at \emph{d}; so the true arc of retrogradation Td will be known approximately when the angle that the line of the true motion of the epicycle describes in the time of the supposed half retrogradation TD is subtracted from the known angle DET. The mean motion of the epicycle in this space of time is found directly from the tables; let it be \emph{n}. Let the equations of the center be taken that answer to the mean center \emph{m}, mentioned above, and to the amount \emph{m} + \emph{n}, and let the equations found be added to their mean centers or subtracted from them, as the case requires; the true centers will result, whose difference will be the arc completed by the epicycle with its true motion in the time of the half retrogradation TD. Let that arc be taken from the known angle DET; there will remain approximately the true arc of retrogradation sought, twice which will be nearly the true arc described by the planet against the order of the signs in the time of the whole retrogression. The solution is indeed approximate, but sufficient.

Hence the construction of the tables is clear. By the way just described, Ptolemy seeks the first and the second station for the greatest, the mean and the least distance of the center of the epicycle from the center of the earth. Let I be the difference between the greatest and the mean distance of the epicycle, II the difference between the distance of the center of the epicycle at a given point of the deferent and the mean distance, and III the difference between the station for the epicycle in the apogee of the deferent and the station for the epicycle at the mean distance; he then puts, for the given position of the epicycle on the deferent, \LDisp{}{$\displaystyle \text{station} = \text{station for the mean distance} \pm \frac{\mathit{II} \times \mathit{III}}{\mathit{I}}\,.$}

\Nal{247}Proceeding in the same way also for the positions of the epicycle that lie between the mean and the least distance of the center of the epicycle from the earth, he fixed the stations for every six degrees of the \emph{mean}\PrNote{1}{247}{\emph{True} in the tables of Theon and al-Battānī.} elongation of the epicycle from the apogee of the deferent. In doing so he supposes that those stations grow or diminish in proportion to the decrease or increase of the geocentric distance of the epicycle with respect to the mean distance; which, though not true, produces an insensible error. — The two columns assigned to each planet in the tables give the true, or corrected, anomalies (\Gr{αἱ τῆς διευκρινημένης ἀνωμαλίας ἀποχαὶ ἀπὸ τῶν φαινομένων ἀπογείων τῶν ἐπικύκλων}) that produce the first and the second station.

\setcounter{footnote}{0}\NHead{T28}{On pp. 140–141: the latitudes of the planets}{On pp. 140\9040\023141: the latitudes of the planets}

The author deals with these tables in ch. XLVII (vol. I, pp. 115–116); they are taken from the \emph{Almagest}, XIII, 5 (ed. Halma, vol. II, pp. 412–13). In Halma's edition the slant of Mercury under 30° or 330° is wrongly 45′ for 55′; on the minutes of the greatest southern latitude of Saturn (ed. Halma 3° 4′) see vol. I, p. 116, note 8. — In the last column of p. 141 I wrote \emph{degrees} and \emph{minutes}, relying on the Escorial codex; but they are \emph{minutes} and \emph{seconds}.

I spoke of the inscription on the right side of p. 140 in vol. I, p. 282.

Ptolemy sets out the doctrine of the latitudes of the planets, which is extremely involved, very obscurely in XIII, 1–6 (ed. Halma, vol. II, pp. 367–416); I shall now try to explain it briefly, so that the construction of the tables may be clear.

Let us begin with the \emph{three superior planets}, whose latitude consists of two parts: the inclination of the plane of the deferent to the plane of the ecliptic, and the inclination of the plane of the epicycle to the plane of the deferent\PrNote{2}{247}{They are counted on the great circle perpendicular to the plane of the ecliptic that passes through its poles; \emph{Almag.} XIII, 3 (ed. Halma, vol. II, pp. 375–76).}. The first is unchanging; the second variable, for the true apogee (and perigee) of the epicycle describes a certain small circle (\Gr{κυκλίσκος}), perpendicular to the plane of the deferent and having its center on the circumference of the deferent, under this law: it completes half the circumference of the small circle while the center of the epicycle passes from one of the nodes (that is, from one of the places where the deferent and the plane of the ecliptic intersect) to the other. Hence it follows that the true apogee (and perigee) travels round the small circle with an unequal motion, and completes its revolutions with uniform motion not about the small circle's own center but about another point of the circumference of the deferent\footnote{Ptolemy, in the passage quoted in Nallino's note 3, says only «another point».}, which lies off the center of the small circle in the same proportion as the center of the deferent lies off the center of the earth\PrNote{3}{247}{\emph{Almag.} XIII, 2 (ed. Halma, vol. II, p. 373): \Gr{τὰς μέντοι πρὸς ὁμαλὴν κίνησιν περιφορὰς οὐ περὶ τὸ ἴδιον κέντρον ἔχουσιν ἀποτελουμένας, περί τι δὲ ἕτερον τὸ ποιῆσον τὴν αὐτὴν ἐκκεντρότητα πρὸς τὸν κυκλίσκον τῇ κατὰ μῆκος τοῦ ἀστέρος πρὸς τὸν διὰ μέσων τῶν ζωδίων κύκλον} («but they have their revolutions of uniform motion completed not about their own center, but about another point, which will produce the same eccentricity with respect to the small circle as that of the star in longitude with respect to the circle through the middle of the zodiac»).}. When the center of the epicycle stands at the nodes, the line of the apogee and perigee of the epicycle coincides with the plane of both the deferent and the ecliptic; outside the nodes the apogees of the epicycle always lie between the plane of the deferent and the plane of the ecliptic, the perigees beyond the plane of the deferent. Hence it is clear that the greatest latitude befalls the superior planets at the true perigee of the epicycle.

In a plane perpendicular to the plane of the ecliptic let EB be the common section of these planes, EH the section of the same plane with the plane of the deferent, DHA the section of the perpendicular plane with the plane of the epicycle, E the center of the earth and of the ecliptic, and H the center of the epicycle ZDGA. Let the plane of the epicycle be so placed that all straight lines drawn in the surface of the epicycle perpendicular to the diameter DA are parallel to the plane of the ecliptic\PrNote{4}{247}{This must be done, for in Ptolemy's hypotheses of the latitudes of the superior planets the diameters that cut the diameters of the apogees and perigees of the epicycles at right angles are necessarily always parallel to the plane of the ecliptic; see \emph{Almag.}, loc. cit. (ed. Halma, vol. II, p. 372).}. \Nal{248}Let A be the true apogee of the epicycle and T the place of the planet on the epicycle at a given moment; the arc AT will be the true, or corrected, anomaly \Gr{ψ}. Let the straight line TK be drawn perpendicular to DA (and so parallel to the plane of the ecliptic), and let TL and KB be dropped perpendicular to the plane of the ecliptic; the quadrilateral TKBL will clearly be a rectangle. When the straight lines BL, ET and EL are drawn, the angle TEL will be the \emph{latitude} to be computed. Finally, let KN be drawn perpendicular to EH, and the straight lines TH and EK.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (300,-50);
\coordinate (H) at (386,369);
\coordinate (E) at (400,1240);
\coordinate (D) at (585,58);
\coordinate (A) at (190,680);
\coordinate (T) at (38,483);
\coordinate (K) at (234,610);
\coordinate (L) at (441,410);
\coordinate (B) at (624,530);
\coordinate (N) at (389,610);
\draw (388,369.5) circle[radius=368];
\draw (20,368) -- (756,366);
\draw (D) -- (A);
\draw (H) -- (E);
\draw (B) -- (E);
\begin{scope}[dash pattern=on 2pt off 1.6pt]
\draw (T) -- (H);
\draw (T) -- (L);
\draw (T) -- (K);
\draw (T) -- (E);
\draw (K) -- (B);
\draw (K) -- (N);
\draw (K) -- (E);
\draw (L) -- (B);
\draw (L) -- (E);
\end{scope}
\node at (613,31) {D};
\node at (-10,370) {G};
\node at (374,325) {H};
\node at (794,367) {Z};
\node at (470,403) {L};
\node at (14.5,494.5) {T};
\node at (651.5,523.5) {B};
\node at (190,617) {K};
\node at (362,649) {N};
\node at (174.5,712.5) {A};
\node at (407,1281) {E};
\end{tikzpicture}}

In the triangle HKT, right-angled at K, the angle THK (the true anomaly \Gr{ψ}) and the side HT (the radius of the epicycle, \emph{r}) are known; so one knows

\LDisp{}{$\displaystyle KT = \dfrac{r\sin\psi}{R}\,, \qquad KH = \dfrac{r\cos\psi}{R}\,.$}

In the triangle HKN, right-angled at N, the angle KHN, that is, the inclination of the epicycle to the deferent (\emph{i}), is known; so

\LDisp{}{$\displaystyle KN = KH\,\dfrac{\sin i}{R} = \dfrac{r\cos\psi\sin i}{R^2}\,,$}

\LDisp{}{$\displaystyle HN = KH\,\dfrac{\cos i}{R} = \dfrac{r\cos\psi\cos i}{R^2}\,.$}

And since the position of the center of the epicycle on the deferent is taken as given, by the formula of p. 240 one will know

\LDisp{}{$\displaystyle NE = EH \mp HN = \text{geocentr. dist. of the epicycle} \mp \dfrac{r\cos\psi\cos i}{R^2}\,.$}

In the right-angled triangle KNE

\LDisp{}{$\displaystyle KE = \sqrt{\overline{NE}^2 + \overline{KN}^2} = \sqrt{\left(\text{dist. epic.} \mp \dfrac{r\cos\psi\cos i}{R^2}\right)^2 + \left(\dfrac{r\cos\psi\sin i}{R^2}\right)^2}$}

\LDisp{}{$\displaystyle \sin KEN = R\,\dfrac{KN}{KE} = \dfrac{r\cos\psi\sin i}{R\sqrt{\left(\text{dist. epic.} \mp \dfrac{r\cos\psi\cos i}{R^2}\right)^2 + \left(\dfrac{r\cos\psi\sin i}{R^2}\right)^2}}\,.$}

Hence one gathers

\LDisp{}{$\displaystyle BEK = KEN + BEH = KEN + \text{inclination of the deferent to the ecliptic}\,,$}

and, since the triangle KBE is right-angled at B by the constructions made,

\LDisp{}{$\displaystyle KB = KE\,\dfrac{\sin BEK}{R}\,, \qquad EB = KE\,\dfrac{\cos BEK}{R}\,.$}

In the triangle LBE, right-angled at B, $EL = \sqrt{\overline{EB}^2 + \overline{BL}^2}$, where BL too is known, being equal to the opposite side KT (of the rectangle TKBL) computed above; by the constructions made the angle ELT is a right angle, so $ET = \sqrt{\overline{EL}^2 + \overline{LT}^2}$, and one will know

\LDisp{}{$\displaystyle \sin \text{latit.} = \sin TEL = R\,\dfrac{LT}{ET} = R\,\dfrac{KB}{ET}\,.$}

In this way, which I have adapted to trigonometric computation, Ptolemy derived for every six and every three degrees of the true anomaly the greatest latitudes of the \emph{superior} planets, which occur at the northern limit of the deferent (col. I of each of these planets) and at the southern (col. II of the same). To compute the latitudes at the intermediate places of the deferent he used proportional parts, of which we shall have to speak below\PrNote{1}{248}{The \emph{northern limit}, \Gr{τὸ βόρειον πέρας}, is the point of the deferent that inclines most to the north, and so lies 90 degrees from each node towards the north; the \emph{southern limit}, \Gr{τὸ νότιον πέρας}, is the point of the deferent opposite to it. In Mars the northern limit is also the apogee of the deferent, and the southern limit the perigee; but not so in Saturn and Jupiter. The northern limit of Saturn lies 50° from the apogee of the deferent towards the west, that of Jupiter 20° from the apogee towards the east, as we already saw on p. 239, ll. 8–10.}.

\Nal{249}To make the computation simpler and better suited to our logarithmic tables, one must proceed thus:

\LDisp{(1)}{$\displaystyle \tan KEN = R\,\dfrac{KN}{NE} = R\,\dfrac{r\cos\psi\sin i}{R^2\,\text{dist. epic.} \mp r\cos\psi\cos i}$}

\LDisp{}{$\displaystyle BEK = KEN + BEH = KEN + \text{inclin. of the deferent}$}

\LDisp{}{$\displaystyle KE = R\,\dfrac{KN}{\sin KEN} = \dfrac{r\cos\psi\sin i}{R\sin KEN}$}

\LDisp{}{$\displaystyle EB = KE\,\dfrac{\cos BEK}{R} = \dfrac{r\cos\psi\sin i\cos BEK}{R^2\sin KEN}$}

$\tan BEL = R\,\dfrac{BL}{EB}$, but $BL = KT = \dfrac{r\sin\psi}{R}$, so\PrNote{1}{249}{Because $R\,\dfrac{\sin\psi}{\cos\psi} = \tan\psi$.}

\LDisp{(2)}{$\displaystyle \tan BEL = R\,\dfrac{r\sin\psi\,R^2\sin KEN}{R\,r\cos\psi\sin i\cos BEK} = R\,\dfrac{\tan\psi\sin KEN}{\sin i\cos BEK}\,.$}

When $LT = KB = EB\,\dfrac{\sin BEK}{\cos BEK} = \dfrac{EB\tan BEK}{R}$ and $EL = R\,\dfrac{EB}{\cos BEL}$ are known, one will at once know

\LDisp{(3)}{$\displaystyle \tan \text{latit.} = \tan TEL = R\,\dfrac{LT}{EL} = \dfrac{\cos BEL\tan BEK}{R}\,.$}

So the \emph{latitudes of the superior planets} are computed with the three formulas 1, 2 and 3.

Let us now go on to the \emph{inferior planets} (Venus and Mercury). They have three inequalities in latitude, which I shall take one by one:

The 1st inequality is the inclination of the deferent to the plane of the ecliptic (\Gr{ἔγκλισις τοῦ ἐκκέντρου}, called \emph{deviatio} by some of our writers); and it is not fixed, as in the superior planets, but varies with the true course of the center of the epicycle\PrNote{2}{249}{\emph{Almag.} XIII, 1 (ed. Halma, vol. II, p. 370): \Gr{Ὥστε καὶ ἐκ τούτου συνάγεσϑαι διότι αἱ μὲν τῶν ἐκκέντρων ἐγκλίσεις κινούμεναι καὶ αὐταὶ συναποκαϑίστανται ταῖς περιόδοις τῶν ἐπικύκλων} («so that from this too it is gathered that the inclinations of the eccentrics, which move as well, return together with the periods of the epicycles»).}. For it is nil when the center of the epicycle occupies either node (that is, the common section of the planes of the deferent and of the ecliptic), and then grows gradually as the epicycle recedes from the nodes, always carrying Venus to the north and Mercury to the south; it reaches its greatest amount (10′ to the north in Venus, 45′ to the south in Mercury) at the apogee or the perigee of the deferent. Since the epicycle completes the circumference of the deferent in a sidereal year, it is clear from what has been said that the apogee of the deferent is northern for half a year and southern for half a year.

The 2nd inequality (\Gr{ἔγκλισις τοῦ ἐπικύκλου}, «inclination of the epicycle», Arabic \emph{mayl falak al-tadwīr}, our writers' \emph{inclinatio} or \emph{declinatio}) is the inclination to the plane of the deferent of the diameter of the epicycle that joins the true apogee and perigee of the epicycle. The apogee and the perigee of the epicycle describe, indeed, a small circle perpendicular to the plane of the deferent, as we saw for the superior planets; but with this difference, that for Venus and Mercury the inclination is greatest at the nodes and nil at the apogee or the perigee of the deferent, for at the apogee and the perigee of the deferent that diameter of the epicycle lies in the plane of the deferent. At the apogee of the deferent the true apogee of the epicycle of Venus begins to incline to the north of the deferent and the perigee to the south; the contrary happens to Mercury. At the perigee of the deferent the true apogee of the epicycle of Venus begins to incline to the south of the deferent and the perigee to the north; \Nal{250}the contrary happens to Mercury. — The position of the ascending node of Venus is not the same as that of Mercury; for Venus, as it recedes from the ascending node, is on the side of the apogee of the deferent, Mercury on the side of the perigee\PrNote{1}{250}{This is what \emph{Almag.} XIII, 2 (ed. Halma, vol. II, p. 373) means: \Gr{καὶ ἔτι καὶ ἐπὶ τούτων ἡ τῆς ὁμοίας ἀφέσεως ἀρχή τε καὶ ἀποκατάστασις, ἐπὶ μὲν τοῦ τῆς Ἀφροδίτης ἀπὸ τοῦ κατὰ τὸ προσϑετικὸν ἡμικύκλιον συνδέσμου συνίσταται, ἐπὶ δὲ τοῦ τοῦ Ἑρμοῦ ἀπὸ τοῦ κατὰ τὸ ἀφαιρετικόν}, «moreover, the beginning and the return of such a course take place for Venus from the node of the additive semicircle, for Mercury from the node of the subtractive one».}.

The 3rd inequality (\Gr{λόξωσις}, «slant», Arabic \emph{inḥirāf}, \emph{warāb}, \emph{iltiwāʾ}, our writers' \emph{obliquatio} or \emph{reflexio}) is the variable inclination of the diameter of the epicycle that joins the points of the mean distances, that is, of the diameter that cuts at right angles the diameter drawn through the true apogee and perigee of the epicycle. The ends of this diameter (90°–270°) also describe small circles, but perpendicular to the plane of the ecliptic and having their centers on diameters parallel to the plane of the ecliptic. These centers move with the same velocity as the rest (\Gr{ἰσοταχῶς τοῖς ἄλλοις}). This slant, like the second inclination of the superior planets, is greatest at the apogee or the perigee of the deferent and nil at the nodes, where that diameter coincides with the plane of both the deferent and the ecliptic. At the apogee of the deferent the eastern end of this diameter of the epicycle of Venus is to the north, at the perigee to the south; the contrary happens to Mercury.

From what has just been set out it follows clearly enough that everything that happens to Venus inclining to the north happens likewise, and by the same laws, to Mercury declining to the south.

In the superior planets we saw that the latitude consists partly of the inclination of the deferent and partly of that of the epicycle, and that the two are so mixed that they never exist separately. The three greatest inequalities of Venus and Mercury, on the contrary, can easily be caught singly by observation and computed in numbers; for the inferior planets occupy the perigee or the apogee of the epicycle when the center of the epicycle falls in the apogee or the perigee of the deferent\PrNote{2}{250}{\emph{Almag.} XIII, 3 (ed. Halma, vol. II, p. 376).}, so that at both places they appear to decline equally from the ecliptic to the north or to the south; moreover, when the inclination of the epicycle is greatest, the slant of the epicycle is nil.

The construction of the tables for the inferior planets is this. The greatest inclination of the apogee–perigee diameter of the epicycle, which we saw occurs when the center of the epicycle holds one of the nodes of the deferent, was found by observations\PrNote{3}{250}{\emph{Almag.} XIII, 3 (ed. Halma, vol. II, pp. 377–78).} to be 2½° for Venus\PrNote{4}{250}{This is the amount at the \emph{center of the epicycle}; the inclination seen from the \emph{earth} is another. Let the center H of the epicycle, the apogee end A of the diameter and the perigee end P be joined by straight lines to the center E of the earth. The inclination of 2½° of the diameter will subtend, at the eye of an observer on the earth, the angle HEA of 1° 2′ at the apogee end and HEP of 6° 22′ at the perigee end.} and 6¼° for Mercury\PrNote{5}{250}{With respect to the \emph{center of the earth}, 1° 46′ at the apogee end, 4° 5′ at the perigee end.}. With the center of the epicycle always placed at the nodes, it is asked how great this greatest \emph{inclination}, seen from the center of the earth, is at each of the other points of the circumference.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\coordinate (A) at (90,313);
\coordinate (P) at (458,101);
\coordinate (E) at (772,313);
\coordinate (H) at (268,210);
\draw (A) -- (P) -- (E) -- cycle;
\draw (H) -- (E);
\draw[dash pattern=on 2pt off 1.8pt] (H) -- (134,180);
\draw (H) ++(-29.8:55) arc[start angle=-29.8, end angle=11.5, radius=55];
\draw (H) ++(-29.8:67) arc[start angle=-29.8, end angle=11.5, radius=67];
\node at (467.5,70) {P};
\node at (276.5,165) {H};
\node[font=\bfseries\small] at (393,180) {2°$\frac{1}{2}$};
\node at (57.5,285) {A};
\node at (793.5,326.5) {E};
\end{tikzpicture}}

In a plane perpendicular to the plane of the ecliptic let EH be the common section of the two, H the center of the epicycle standing at one of the nodes, and AD the section of the perpendicular plane with the plane of the epicycle. Let E be the center of the earth and of the ecliptic; EH will be the geocentric distance of the epicycle at the time of the greatest inclination. The epicycle DGAZ being described about H at right angles to that perpendicular plane, let the diameter GZ be dropped perpendicular to AD. All the straight lines drawn in the surface of the epicycle perpendicular to AD will clearly be parallel to the plane of the ecliptic, and the straight line GZ will lie in the very surface of the ecliptic. — EH, AH (\emph{r}, the radius of the epicycle) and the arc AT, or the angle THA (\Gr{ψ}, the true anomaly of the planet T), are known.

\Nal{251}Let TK be drawn perpendicular to AH, and KL and TN perpendicular to the plane of the ecliptic; the rectangle TKLN arises. When EN and ET are drawn, TEN will be the angle of inclination of the point T of the epicycle that is to be computed. Ptolemy's geometrical and numerical demonstration, XIII, 4 (ed. Halma, vol. II, pp. 383–86), is rendered exactly in trigonometry as follows. In the right-angled triangle THK

\LDisp{}{$\displaystyle TK = \dfrac{TH \times \sin THK}{R} = \dfrac{r\sin\psi}{R}\,, \qquad KH = \dfrac{TH \times \cos THK}{R} = \dfrac{r\cos\psi}{R}\,;$}

so LN = TK is known.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (50,38);
\coordinate (H) at (396.5,354);
\coordinate (T) at (106,311);
\coordinate (K) at (199,467);
\coordinate (L) at (397,463);
\coordinate (N) at (306,300);
\coordinate (E) at (412,1022);
\draw (396,356) circle[radius=292.5];
\draw (246.5,104.5) -- (548,605);
\draw (143,501) -- (650,209);
\draw (520,262) -- (538,293);
\draw (T) -- (H);
\draw (T) -- (K);
\draw (K) -- (L);
\draw (H) -- (E);
\begin{scope}[dash pattern=on 2pt off 1.6pt]
\draw (T) -- (N);
\draw (N) -- (L);
\draw (N) -- (E);
\draw (T) -- (E);
\end{scope}
\node at (227.5,64.5) {G};
\node at (694,198) {D};
\node at (296,266) {N};
\node at (71.5,305) {T};
\node at (423,314) {H};
\node at (216,438) {K};
\node at (425.5,469) {L};
\node at (101.5,517.5) {A};
\node at (585,629.5) {Z};
\node at (413,1047) {E};
\end{tikzpicture}}

In the right-angled triangle KHL the angle KHL is known, being the greatest inclination \emph{i} of the apogee–perigee diameter to the deferent; so

\LDisp{}{$\displaystyle KL = TN = \dfrac{KH \times \sin KHL}{R} = \dfrac{r\cos\psi\sin i}{R^2}$}

\LDisp{}{$\displaystyle LH = \dfrac{KH \times \cos KHL}{R} = \dfrac{r\cos\psi\cos i}{R^2}\,;$}

so one knows

\LDisp{}{$\displaystyle EL = HE \mp LH = \text{dist. of the epicycle} \mp \dfrac{r\cos\psi\cos i}{R^2}$}

\LDisp{}{$\displaystyle EN = \sqrt{\overline{EL}^2 + \overline{LN}^2} = \sqrt{\left(\text{dist. epic.} \mp \dfrac{r\cos\psi\cos i}{R^2}\right)^2 + \left(\dfrac{r\sin\psi}{R}\right)^2}\,,$}

\LDisp{}{$\displaystyle ET = \sqrt{\overline{EN}^2 + \overline{TN}^2} = \sqrt{\left(\text{dist. epic.} \mp \dfrac{r\cos\psi\cos i}{R^2}\right)^2 + \left(\dfrac{r\sin\psi}{R}\right)^2 + \left(\dfrac{r\cos\psi\sin i}{R^2}\right)^2}\,.$}

So the angle of inclination sought is known: $\sin TEN = R\,\dfrac{TN}{ET}$. In this way Ptolemy computes, for every six and every three degrees of the true anomaly \Gr{ψ}, the first column of the inferior planets, which gives the greatest inclination of the apogee–perigee diameter of the epicycle (occurring at the nodes of the deferent) as it is seen from the center of the earth.

The computation is simpler if we use tangents:

\LDisp{(1)}{$\displaystyle \tan LEN = R\,\dfrac{LN}{EL} = R\,\dfrac{TK}{EL} = \dfrac{r\sin\psi}{\text{dist. epic.} \mp \dfrac{r\cos\psi\cos i}{R^2}}$}

\LDisp{}{$\displaystyle EN = R\,\dfrac{LN}{\sin LEN} = \dfrac{r\sin\psi}{\sin LEN}$}

\LDisp{}{$\displaystyle \tan TEN = R\,\dfrac{TN}{EN} = R\,\dfrac{KL}{EN} = R\,\dfrac{\;\dfrac{r\cos\psi\sin i}{R^2}\;}{\dfrac{r\sin\psi}{\sin LEN}} = R\,\dfrac{r\cos\psi\sin i\sin LEN}{R^2\,r\sin\psi}$}

and, since $R\,\dfrac{\cos\psi}{\sin\psi} = \cot\psi$,

\LDisp{(2)}{$\displaystyle \tan TEN = \dfrac{\cot\psi\sin i\sin LEN}{R^2}\,.$}

So the logarithmic computation is carried out with the two formulas (1) and (2).

\Nal{252}Let us now go on to the \emph{greatest slants} of the diameter of the mean distances, which occur at the apogee and at the perigee of the deferent. By observations and computations Ptolemy\PrNote{1}{252}{\emph{Almag.} XIII, 3 (Halma, II, 376), and above all XIII, 4 (Halma II, 407–10).} found the greatest slant of Venus to be 2° 27′ at the apogee of the deferent and 2° 34′ at the perigee, and the greatest of Mercury 2° 17′ at the apogee and 2° 46′ at the perigee\PrNote{2}{252}{These are the slants seen from the center of the earth; at the center of the epicycle they are 3½° for Venus and 7° for Mercury.}. Hence it follows that at the mean geocentric distance of the epicycle a slant of very nearly 2½° befalls both planets; for the greatest departures from this mean amount are −3′ and +4′ for Venus, −13′ and +16′ for Mercury. Such variations of Venus, so small that they cannot be caught with instruments, can be neglected altogether; so a table made for the mean slant of the epicycle, 2½°, will suffice for all the geocentric distances of the epicycle of Venus. But the variation that befalls Mercury is about ¼ of a degree, or 1/10 of those 2½°; so the table made for the mean geocentric distance will need some correction for the other distances of the epicycle of Mercury.

Ptolemy shows, XIII, 4 (ed. Halma, vol. II, pp. 401–03), that at any geocentric distance of the center of the epicycle the greatest slant occurs at the two points of contact, that is, at the points at which the circumference of the epicycle is touched by the tangent lines produced from the center of the earth. The angle at the center of the earth contained by either tangent and the straight line drawn through the centers of the earth and of the epicycle is the greatest digression, or elongation, of the planet from the mean place of the sun, \Gr{ἡ μεγίστη} [\Gr{τῆς τοῦ ἡλίου μέσης παρόδου}] \Gr{ἀπόστασις} or \Gr{διάστασις}: about 46° for Venus and about 22° for Mercury. With this given, it would not be hard to compute exactly for each point of the epicycle the slant as it is seen from the center of the earth, neglecting the inclination of the deferent to the ecliptic, which is insensible for this purpose. With the constructions used elsewhere in similar cases, Ptolemy \emph{could} have made the computation as follows:

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (40,-30);
\coordinate (H) at (283,360);
\coordinate (N) at (282,248);
\coordinate (T) at (480,248);
\coordinate (M) at (409,341);
\coordinate (E) at (287.5,1388);
\draw (278.5,361.75) circle[radius=231];
\draw (282,130.75) -- (E);
\draw (N) -- (T);
\draw (H) -- (T);
\draw (T) -- (E);
\draw[dash pattern=on 1.8pt off 1.4pt] (N) -- (M);
\draw[dash pattern=on 1.4pt off 1.4pt] (T) -- (M);
\draw[dash pattern=on 0.9pt off 1.3pt] (M) -- (E);
\node at (278,86) {Q};
\node at (256,244) {N};
\node at (506.5,239) {T};
\node at (246,365) {H};
\node at (382,366.5) {M};
\node at (279,1433) {E};
\end{tikzpicture}}

Let T be the position of the planet on the epicycle and Q the true apogee of the epicycle; the arc QT\footnote{The print has «arcus QH».}, or the angle QHT, will be the true anomaly \Gr{ψ}, which is taken as known. The straight line HT is known, being the radius \emph{r} of the epicycle. Let TN be dropped perpendicular to QH, and TM perpendicular to the plane of the deferent, or of the ecliptic, and to NM, which lies in this plane. One will know

\LDisp{}{$\displaystyle NT = \dfrac{r\sin\psi}{R} \qquad NH = \dfrac{r\cos\psi}{R}\,,$}

so the whole NE = NH + the geocentric distance of the center of the epicycle is known.

\LDisp{}{$\displaystyle ET = \sqrt{\overline{NE}^2 + \overline{NT}^2} = \sqrt{\left(\text{dist. epic.} \pm \dfrac{r\cos\psi}{R}\right)^2 + \left(\dfrac{r\sin\psi}{R}\right)^2}\,.$}

The angle TNM is known, being the greatest slant \emph{o} of the plane of the epicycle to that of the deferent (3½° for Venus, 7° for Mercury, as I said in note 2 of this page); so

\LDisp{}{$\displaystyle MT = \dfrac{NT\sin TNM}{R} = \dfrac{r\sin\psi\sin o}{R^2}\,.$}

Since MT is perpendicular to the plane of the deferent, or of the ecliptic, it will necessarily also be perpendicular to EM, which joins the center E of the earth to the point M of the plane of the deferent; so the angle TME is a right angle, and

\LDisp{}{$\displaystyle \sin \text{slant} = \sin TEM = R\,\dfrac{MT}{ET} = \dfrac{r\sin\psi\sin o}{R\sqrt{\left(\text{dist. epic.} \pm \dfrac{r\cos\psi}{R}\right)^2 + \left(\dfrac{r\sin\psi}{R}\right)^2}}\,.$}

The computation is simpler with tangents. Let us consider the difference in longitude between the center of the epicycle and the planet, which is the angle in the plane of the \emph{ecliptic} (or of the deferent) contained by the straight line EN and the \emph{projection} of the straight line TE that passes through the planet itself; \Nal{253}that is, let us consider the angle NEM of the triangle right-angled at N whose leg is $NM =$ the projection $NT' = \dfrac{r\sin\psi\cos o}{R^2}$. We shall have

\LDisp{(1)}{$\displaystyle \tan NEM = R\,\dfrac{NM}{NE} = R\,\dfrac{\;\dfrac{r\sin\psi\cos o}{R^2}\;}{\text{dist. epic.} \pm \dfrac{r\cos\psi}{R}} = \dfrac{r\sin\psi\cos o}{R \times \text{dist. epic.} \pm r\cos\psi}\,.$}

\LDisp{}{$\displaystyle \tan TEM = \tan \text{slant} = R\,\dfrac{MT}{EM}\,.$}

Since in the triangle NME, right-angled at N, $EM = R\,\dfrac{NM}{\sin NEM}$, we shall have

\LDisp{}{$\displaystyle \tan TEM = R\,\dfrac{MT}{R\,\dfrac{NM}{\sin NEM}} = \dfrac{MT}{NM}\,\sin NEM\,.$}

But in the right-angled triangle NMT, $MT : NM = \sin o : \cos o$; so

\LDisp{(2)}{$\displaystyle \tan \text{slant} = \tan TEM = \dfrac{\sin o}{\cos o}\,\sin NEM = \dfrac{\tan o\,\sin NEM}{R}\,.$}

Formulas (1) and (2) suffice for the logarithmic computation.

But Ptolemy, so as not to take on too much labor, left out the direct computation and took another way. Without proof he lays down, XIII, 4 (ed. Halma, vol. II, p. 410), that the greatest digressions\PrNote{1}{253}{Which in this chapter he calls \Gr{μήκους προσϑαφαιρέσεις} or \Gr{κατὰ μῆκος προσϑαφαιρέσεις}, taking the name, not altogether rightly, from the theory of the equations of the planets; see a little below.} have to the greatest slants of the epicycle the same ratio as any other digression, or elongation, has to the slant of the corresponding point of the epicycle. To make the matter clearer, let E be the center of the earth, H the center of the epicycle, and EH the common section of the planes of the ecliptic and of the epicycle. Let ED be drawn tangent to the epicycle, and any secant EFN; from the points F, D, N let FI, DK, NM be dropped perpendicular to the plane of the ecliptic; finally, let the straight lines EK and EIM be drawn in the plane of the ecliptic\PrNote{2}{253}{The line EIM is straight, because all the points E, I, M lie in the common section of the plane of the ecliptic and of the plane that cuts the ecliptic at right angles.}. The angles DEK, NEM, FEI are the slants (seen from the center of the earth) of the points D, N, F of the epicycle, whose digressions from the sun will be the angles DEG, NEG, FEG. Ptolemy lays down

\LDisp{}{$\displaystyle DEG : DEK = NEG : NEM = FEG : FEI$}

\LDisp{}{$\displaystyle \text{or}$}

\LDisp{}{$\displaystyle \text{greatest digression} : \text{greatest slant} = NEG : NEM\,; \quad \text{etc.}$}

This is true not exactly but approximately\PrNote{3}{253}{See J. de Monte Regio and G. Purbachius, \emph{Epitome in Cl. Ptolemaei magnam compositionem}, Basel 1543, pp. 259–60 (book XIII, prop. 19).}. Those digressions are clearly the same thing that, in the theory of the equations of the planets, Ptolemy called \Gr{ἀνωμαλίας προσϑαφαίρεσις} and al-Battānī «the equation of the anomaly»; so he easily made the table of the slant, taking from the corresponding equations (given in the tables of the equations of Venus and Mercury) the part proportional to 46° : 2° 30′ for Venus and to 22° : 2° 30′ for Mercury.

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (5,15);
\coordinate (H) at (366,460);
\coordinate (E) at (364,1152);
\coordinate (D) at (669,635);
\coordinate (N) at (620,213);
\coordinate (F) at (461,797);
\coordinate (M) at (499,199);
\coordinate (I) at (418,787);
\coordinate (K) at (563,605);
\draw (365.5,457) circle[radius=352.7];
\draw (366,104.3) -- (E);
\draw (H) -- (D);
\draw (D) -- (E);
\draw (N) -- (E);
\begin{scope}[dash pattern=on 1.8pt off 1.5pt]
\draw (N) -- (M);
\draw (M) -- (E);
\draw (I) -- (F);
\draw (D) -- (K);
\draw (K) -- (E);
\end{scope}
\node at (358,65.5) {G};
\node at (442.5,204) {M};
\node at (654,193.5) {N};
\node at (325,453.5) {H};
\node at (579,646) {K};
\node at (699,655) {D};
\node at (393.5,771) {I};
\node at (457,826) {F};
\node at (372,1189) {E};
\end{tikzpicture}}

\Nal{254}Having set out the method by which Ptolemy computed the two columns of the \emph{superior} and of the \emph{inferior} planets, let us go on to explain the column of the \emph{proportional parts}, which is common to all the planets and is found in vol. II, p. 141. The preceding columns were made for the center of the epicycle placed either at the points of the greatest latitudes or at the nodes of the deferent. Those columns must also be fitted to the intermediate points of the deferent. A direct computation is too long a labor and requires very many tables; so to fit the preceding columns to any other position of the center of the epicycle Ptolemy used proportional parts. He did not, however, compute them directly; but, considering, XIII, 4 (ed. Halma, II, p. 411), that the inclinations and slants grow or decrease very nearly in the same proportion as the latitudes of the moon, he took these lunar latitudes, already computed exactly, as they stood in the tables, and multiplied them by 12 so that they became sixtieths; for the greatest latitude of the moon is 5°, whence 5° × 12 = 60°. In this way the last column came out very easily.

Al-Battānī explains the use of the tables well enough in ch. XLVII (vol. I, pp. 115–16), with which \emph{Almag.} XIII, 6 (ed. Halma, vol. II, pp. 414–16) may be compared. 50° must be added to the true longitude of Saturn, and 20° taken from that of Jupiter, because the line of the apsides (that is, of the apogee and perigee) of the deferent lies 50° to the east of the line of the greatest inclination of the plane of the deferent to the plane of the ecliptic in Saturn, and 20° to the west in Jupiter. In the other planets the two lines coincide. — A tenth of the slant of Mercury must now be added to it and now taken from it, because the column of the slant was made for the mean geocentric distance of the center of the epicycle, and the variations occurring at the apogee or perigee distance are about 1/10 of the greatest slant, 2½°, of the mean distance, as I said on p. 252. — In computing the inclination, 90° are added to the true longitude of Venus and 270° to that of Mercury, because the greatest inclination occurs at the nodes, that is, at 90° and 270° of elongation from the apogee of the deferent. — In vol. I, p. 116, the author bids us take, for Venus 1/6 and for Mercury 3/4\footnote{The 1°/10 given for Venus does not agree with the inclination of 10′, that is, 1/6 of a degree, stated on p. 249 and used in the rule itself.} of the sixtieths that we took from the last column when we entered the table again with the longitude. This must be done so as not to neglect the small inclination of the deferent to the ecliptic, which we have seen to be 1°/10 for Venus and 45′, or 3°/4, for Mercury.

What Delambre, \emph{Histoire de l'astron. ancienne}, vol. II, p. 406, judges of Ptolemy's tables of the latitudes is hardly right; for he did not make the computations according to the Greek astronomer's meaning. And he is in grave error when he writes: «Ainsi pour l'obliquation de Mercure, il avertit qu'ayant trouvé dans sa Table des erreurs −13′ et +16′, il avait corrigé sa Table à raison de ¼ de degré, pour se rapprocher des observations. Cependant ses nombres cadrent avec les miens; il n'a donc point exécuté ce changement qu'il annonce» (thus, for the slant of Mercury, he warns that, having found errors of −13′ and +16′ in his table, he had corrected his table at the rate of ¼ of a degree, to come nearer to the observations. Yet his numbers agree with mine; so he did not carry out the change he announces). Plainly he did not understand the passage of Halma's edition, vol. II, p. 410, in which Ptolemy points out that that column was computed for the mean geocentric distance of the epicycle of Mercury and therefore needs a proportional correction of ¼ of a degree for the apogee and perigee distances; see a little above and p. 252.

Alwin Haebler, \emph{Die Lehren des Claudius Ptolemaeus von den Bewegungen der Planeten}, in Zeitschr. für Mathematik und Physik, 45. Bd., 1900, hist.-litter. Abteilung, pp. 171, 192, 198\PrNote{1}{254}{The whole dissertation occupies pp. 161–198 of the periodical. First it gives more general considerations on Greek astronomy (pp. 161–176), criticizing Halma sharply but justly for the editions and translations of astronomical books that he published after the Almagest (pp. 167–171). It sketches Ptolemy's doctrine of the motions of the sun, the moon and the planets in longitude summarily on pp. 176–191; it then points out that Delambre's inquiries do not at all suffice to explain the latitudes of the planets (p. 192), and sets out briefly the doctrine of the Almagest on this matter, leaving out everything that serves the mathematical computation (pp. 192–198). — On p. 191 the numbers of the eccentricities of the deferent of Mercury and of Venus are affected by errors.}, thinks that another doctrine of the latitudes, far simpler and common to all the planets, occurs in the \emph{Hypotheses}. But wrongly. For in the \emph{Hypotheses} (ed. Halma, pp. 48–56), which are later than the Almagest, Ptolemy reviews summarily, for each planet, the spheres by which all their motions are represented. \Nal{255}He describes the parecliptic circle (\Gr{ὁ ὁμόκεντρος τῷ ζωδιακῷ κύκλος}), revolving in the plane of the zodiac from west to east with the same motion as the fixed stars, the oblique circle (\Gr{ὁ ἐγκεκλιμένος κύκλος, ὁ λοξός}), the deferent (\Gr{ὁ ἔκκεντρος}, movable for Mercury, fixed for the others) and the center of the equant (\Gr{περὶ ὃ κινεῖται ἰσοταχῶς}), as I have set out on pp. 238–39 and 243, except for two small discrepancies in Mercury, which I mentioned on p. 243, notes 1 and 2. The peculiarities of the epicycles, however, he describes for each planet as follows. Let a \emph{small circle} (\Gr{κυκλίσκος}) be supposed in the sphere of the epicycle, concentric with it and lying in the plane of the oblique circle; let the straight line produced from the center of the equant through the center of the small circle always pass through two points of the small circle, which we shall call the apogee and the perigee [of the epicycle]; the size of this small circle is not determined. Let there be a \emph{second small circle}, concentric with the first and in the same plane of the oblique circle, revolving uniformly about its center in such a way that, beginning from the apogee [of the epicycle], it moves from east to west (\Gr{ἐπὶ τὰ αὐτὰ τῇ τοῦ κόσμου περιστροφῇ}, «in the same direction as the revolution of the world») with the same motion with which the center of the epicycle goes round [the circumference of the equant]; the size of this small circle too is not stated. Finally, let a \emph{third small circle} be supposed, concentric with the second and the first but inclined to their plane, whose circumference the planet goes round uniformly [with its anomalistic motion] from west to east (\Gr{ἐπὶ τὰ ἐναντία τῇ τοῦ κόσμου περιστροφῇ}); the inclination and the radius of this third small circle are given for each planet. — It is clear that this third small circle is the true epicycle, and that the first two, like the parecliptic circle, are useless for the mathematical theory and serve only the philosophical theory of the celestial spheres. It is also clear that this whole exposition of the \emph{Hypotheses} contains only a general outline of the motions of the planets, but \emph{nothing} that would serve for computing the \emph{latitudes}.

It must be noted that the elements of the \emph{Hypotheses} not seldom differ from those of the \emph{Almagest}:

{\small\LTab{llrrrrr}{ &  & \emph{Saturn} & \emph{Jupiter} & \emph{Mars} & \emph{Venus} & \emph{Mercury} \\
\begin{tabular}[b]{@{}c@{}}Inclination of the epicycle\\to the eccentric\end{tabular} & Almag. & 4° 30′ & 2° 30′ & 2° 15′ & 2° 30′ & 6° 15′ \\
 & Hypoth. & 2 30 & 1 30 & 1 50 & 3 30 & 6 30 \\
\midrule
\begin{tabular}[b]{@{}c@{}}Inclination of the eccentric\\to the ecliptic\end{tabular} & Almag. & 2 30 & 1 30 & 1 0 & 0 10 & 0 45 \\
 & Hypoth. & 2 30 & 1 30 & 1 50 & 0 10 & 0 10 \\}}

In the \emph{Canobic Inscription} the amounts of the Almagest occur, except for the inclinations of the eccentrics of Saturn (2° 26′) and Jupiter (1° 24′).

\setcounter{footnote}{0}\NHead{T29}{On pp. 142–143: the appearances and disappearances of the planets}{On pp. 142\9040\023143: the appearances and disappearances of the planets}

The tables are mentioned in vol. I, pp. 117–18, ch. XLVIII, where their use is also taught.

Ptolemy deals with these appearances and disappearances that occur with respect to the sun, \Gr{φάσεις καὶ κρύψεις πρὸς τὸν ἥλιον γινόμεναι}, in XIII, 7–10 (ed. Halma, vol. II, pp. 416–31), and in XIII, 10 (Halma, II, 430–31) he gives tables that necessarily differ from al-Battānī's.

Some things must be said first that Ptolemy and al-Battānī omit to explain; Barhebraeus sets them out clearly, \emph{Astron.}, pp. 78–79 of the text, 66–68 of the translation. The \emph{superior planets}, being slower than the sun, always have, like the fixed stars, a morning appearance and an evening disappearance; \Nal{256}they become eastern, or morning planets, or planets preceding the sun, from the conjunction with the sun (which takes place for the superior planets when they occupy the apogee of the epicycle) to the opposition (at the perigee of the epicycle), that is, in the left semicircle of the epicycle; and western, or evening planets, or planets following the sun, from the opposition to the conjunction, that is, in the right semicircle of the epicycle. — The \emph{inferior planets}, being swifter than the sun, have a double appearance and a double disappearance, namely a morning and an evening one. They become eastern from the conjunction with the sun at the perigee of the epicycle to the other conjunction at the apogee, that is, in the right semicircle of the epicycle; western from the apogee conjunction to the perigee one, that is, in the left semicircle of the epicycle. For after the conjunction at the perigee of the epicycle, where they are retrograde, they precede the sun at rising; so they appear in the morning at their rising until the sun has drawn away from them by the amount of the radius of the epicycle\PrNote{1}{256}{That is, for Venus 43½\textsuperscript{\itshape p} of the parts of which the radius of the deferent is 60, for Mercury 22½\textsuperscript{\itshape p}. With the fraction neglected, this explains the numbers of the true anomaly that al-Battānī gives in vol. I, p. 117, ll. 12–19: for Venus 180° ± 43°, for Mercury 90° + 22° and 270° − 22°.}\footnote{In Nallino's note the radius of the epicycle of Venus is printed 43½\textsuperscript{\itshape p}; in his table of the elements (p. 244) it is 43\textsuperscript{\itshape p} 10′.}. Then they begin to approach the sun, and are hidden in the morning in the east. They are again in conjunction with the sun when they reach the apogee of the epicycle; departing from the apogee and from the sun, always with direct motion, they are seen in the evening in the west, until they have drawn away from the sun by the amount of the radius of the epicycle. They then approach the sun, and are hidden in the evening in the west until the new perigee conjunction.

For a given terrestrial latitude the tables give the apparent elongations of the planets from the true sun at the time of the appearance and the disappearance (\Gr{αἱ φαινόμεναι τῶν ἀνατολῶν καὶ κρύψεων ἀπὸ τοῦ ἀκριβοῦς ἡλίου διαστάσεις}), the planets being placed at the beginning of each sign of the zodiac.

The elongations required for the appearances and disappearances vary for three reasons: the different sizes of the planets, the different inclinations of the horizon to the ecliptic, and the variation of the latitudes of the planets. Ptolemy chose an arc that would vary only because of the different sizes of the planets: the arc of the great circle passing through the poles of the horizon (that is, of the vertical circle) intercepted between the horizon and the center of the sun at the moment when the planet appears or disappears on the horizon. The Arabs and our writers call this arc the \emph{arc of vision}. — Relying on a good many observations, above all those of the Chaldaeans, he laid down in XIII, 7 (ed. Halma, vol. II, p. 419) that in general (\Gr{ὡς ἐπίπαν}) at the beginning of Cancer\PrNote{2}{256}{It was best to make these observations with the sun near the summer solstice, because in our climes the air is then as thin and clear as it can be.} Saturn appears when it is 14° of the zodiac away from the true sun, Jupiter 12¾°, Mars 14½°, Venus in the evening 5⅔° and Mercury in the evening 11⅔°. These observations were made in the clime of Phoenicia, whose longest day comprises 14¼ equinoctial hours. Now let BA be the horizon, DEG the ecliptic and ZBD the arc of the circle of altitude, or vertical circle, that passes through the center D of the sun; likewise E the point at which a planet without latitude rises, and H or T the point at which a planet with latitude rises. Let HK and TL be drawn perpendicular\PrNote{3}{256}{To the ecliptic, not to the horizon as in the figures of Halma's edition.}. Because all these arcs are small, their \emph{chords} can be taken for them, from which they do not sensibly (\Gr{πρὸς αἴσϑησιν}) differ. In treating the latitudes of the planets, Ptolemy had shown that Saturn and Jupiter are nearly on the ecliptic when they rise at the beginning of Cancer, but that Mars has a northern latitude of about 0° 12′. So let E be the position of Saturn and of Jupiter at their rising, and H the position of Mars at its rising (HK being, very nearly, its northern latitude); \Nal{257}the amount of the line, or arc of vision, BD is invariable for each planet, as we said; the arc DE of the ecliptic will be the elongation of Saturn or of Jupiter from the true sun D (found by the observations mentioned above), the arc DK the known elongation of Mars. The angle BED of the horizon and the ecliptic\PrNote{1}{257}{It is the angle contained by the horizon and the part of the ecliptic that stands above the horizon; it is equal at the rising point of the ecliptic and at the point of the ecliptic diametrically opposite, which is then setting. So it is often, not very aptly, called the \emph{angle of the east}, or the \emph{eastern angle}.} is found by the rules of II, 11 (ed. Halma, vol. I, pp. 120–22), which for the point E of the ecliptic are rendered in trigonometry thus:

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.4pt,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (60,-37);
\draw (153,116) -- (147.5,717);
\draw (150,333) -- (970,343);
\draw (150,566) -- (928,181);
\draw[dash pattern=on 1.6pt off 1.4pt] (361,336) -- (407,440);
\draw[dash pattern=on 1.6pt off 1.4pt] (869,340) -- (820,238);
\node at (132.5,83) {Z};
\node at (917,143) {G};
\node at (800.5,199) {L};
\node at (359,296.5) {H};
\node at (601,292.5) {E};
\node at (92,340.5) {B};
\node at (858.5,388) {T};
\node at (955,380.5) {A};
\node at (438.5,467) {K};
\node at (99.5,573.5) {D};
\end{tikzpicture}}

\LDisp{}{$\displaystyle \sin \text{angle} = R\,\dfrac{\sin \text{altit. of the culminating degree}}{\sin \text{arc of the ecliptic between } E \text{ and the culmin. degree}}\,.$}

For the clime of Phoenicia and the beginning E of Cancer he computes this angle BED to be «103 of such [parts] as \emph{two} right angles are 360, so that the ratio of the straight lines [standing] about the right angles is as 94 to 75 very nearly, and the hypotenuses are 120 of the same [parts]»\PrNote{2}{257}{\Gr{Τὴν ὑπὸ ΒΕΔ γωνίαν εὑρίσκομεν τοιούτων ργ, οἵων αἱ δύο ὀρϑαὶ τξ, καὶ τὸν λόγον διὰ τούτου τῶν περὶ τὰς ὀρϑὰς γωνίας τὸν τῶν ϟδ πρὸς τὰ οε ἔγγιστα, τοιούτων δὲ καὶ τὰς ὑποτεινούσας ρκ} (ed. Halma, vol. II, p. 419).}; by which words he means that $BED = \dfrac{103^\circ}{2} = 51\tfrac{1}{2}^\circ$, whence, the triangles of the figure being taken as rectilinear,

\LDisp{}{$\displaystyle HK : KE = 94 : 75\,, \qquad DE : DB = 120 : 94\,,$}

or, to use our trigonometry,

\LDisp{}{$\displaystyle \dfrac{KE}{HK} = \dfrac{\cot BED}{R} = \dfrac{75}{94}\,, \qquad \dfrac{DB}{DE} = \dfrac{\sin BED}{R} = \dfrac{94}{120}\,.$}

Then clearly, for Saturn and Jupiter placed at the beginning E of Cancer:

\LDisp{}{$\displaystyle \text{arc of vision} = BD = DE\,\dfrac{94}{120}\,,$}

where DE is known (14° and 12° 45′) from the observations mentioned above. For Mars, standing at H, the same formula serves; but then DK, not DE, is known from those observations, so that

\LDisp{}{$\displaystyle DE = DK + KE = DK + HK\,\dfrac{75}{94} = 14^\circ\,30' + 0^\circ\,12'\,\dfrac{75}{94} = 14^\circ\,40'\,.$}

Proceeding in the same way with the inferior planets too, he finds the \emph{arc of vision} BD to be 11° for Saturn, 10° for Jupiter, 11½° for Mars, 5° for Venus and 10° for Mercury; these amounts are invariable.

It is now easy to compute the elongations from the true sun at the appearances and disappearances, with any point of the ecliptic placed at E. The \emph{angle} BED is found by the formula mentioned above; the \emph{latitude} HK or TL of the planet is known; the arc DE, the triangles being taken with Ptolemy as very nearly rectilinear, will be $DE = R\,\dfrac{BD}{\sin BED}$. Then

\LDisp{}{$\displaystyle KE = \dfrac{HK\cot BED}{R}\,, \quad \text{or} \quad EL = \dfrac{TL\cot BED}{R}\,,$}

whence the amounts sought,

\LDisp{}{$\displaystyle DK = DE - KE\,, \quad \text{or} \quad DL = DE + EL\,.$}

The true rules, as they are derived from the consideration of the spherical triangles, would indeed have been:

\LDisp{}{$\displaystyle \sin DE = R\,\dfrac{\sin BD}{\sin BED}\,, \qquad \sin KE = \dfrac{\tan HK\cot BED}{R}\,,$}

\LDisp{}{$\displaystyle \sin EL = \dfrac{\tan TL\cot BED}{R}\,;$}

but in these small triangles the difference is quite negligible.

\Nal{258}Adapted, then, to our way of writing, this is the \emph{Ptolemaic} rule:

\LDisp{}{$\displaystyle \text{elongation from } \SunSym = R\,\dfrac{\text{arc of vision}}{\sin BED} \mp \dfrac{\text{latit. of the planet} \times \cot BED}{R}\,;$}

where the angle BED is understood as made at the position of the planet if the planet has no latitude, and at the point of the ecliptic that rises together with the planet if the planet has a latitude.

In this way, Ptolemy says in XIII, 9 (ed. Halma, vol. II, pp. 427–28), he constructed the tables in which, with the [true] longitude of the planets placed at the beginnings of the signs, the apparent elongations of the planets from the true sun that are needed for the appearances and the disappearances are given (\Gr{τὰς φαινομένας τῶν ἀνατολῶν καὶ κρύψεων ἀπὸ τοῦ ἀκριβοῦς ἡλίου διαστάσεις ὡς αὐτῶν τῶν ἀστέρων ἐν ταῖς ἀρχαῖς τῶν δωδεκατημορίων ὑποκειμένων, ὑπετάξαμεν}, loc. cit., Halma, II, 428), that is, the arc of the ecliptic between the beginning of the sign then occupied by the planet as it appears or sets and the true sun. If the planet is away from the beginnings of the signs, the tables will have to be interpolated, as al-Battānī too teaches, vol. I, p. 118, ll. 18–25. — The \emph{Ptolemaic} table\PrNote{1}{258}{In Halma's edition it teems with a number of errors; so the edition prepared by Heiberg should be consulted.} was made for the clime of Phoenicia, that is, for a latitude of about 33°; it must differ from \emph{al-Battānī's} for these reasons: 1) because of the different obliquity of the ecliptic, which makes the angles BED different; — 2) because of the different terrestrial latitude to which the tables are referred; — 3) because of the long interval of time, in which the longitudes of the nodes of the planets have been increased by the motion of the precession, so that the latitude of a planet at a given place of the ecliptic has changed. In what way they computed the latitudes of the planets in making these tables neither Ptolemy nor al-Battānī tells; I have spent a great deal of time and labor in vain on working out the construction of the tables. Nor have Peurbach, Regiomontanus, Maginus, Riccioli and the other astronomers of the fifteenth to the seventeenth century attempted the matter (or perhaps, having attempted it, they abandoned it), nor Delambre and the more recent historians of astronomy. So it has been impossible to correct the numbers of the codex with full certainty.

To report here what I tried in vain would be too long and useless; but it is worth adding some considerations.

The \emph{kind of appearance} or \emph{disappearance} is gathered from the corrected anomaly, that is, from the arc of the epicycle that the planet has traveled from the true apogee of the epicycle. For the superior planets are near their morning appearance a little after the apogee of the epicycle, and near their evening disappearance a little before it. The inferior planets approach the evening appearance a little after the apogee of the epicycle and the morning disappearance a little before the apogee; the evening disappearance a little before the perigee, and the morning appearance a little after the perigee of the epicycle. Theon and al-Battānī (vol. I, p. 117) fix the amounts of the anomaly needed, very nearly, for the appearances and disappearances a little differently from Ḥabash (ff. 67v–68r):

{\small\LTab{lrrrrrr}{ & \multicolumn{2}{c}{\emph{Saturn}} & \multicolumn{2}{c}{\emph{Jupiter}} & \multicolumn{2}{c}{\emph{Mars}} \\
 & \emph{appear.} & \emph{disapp.} & \emph{appear.} & \emph{disapp.} & \emph{appear.} & \emph{disapp.} \\
al-Battānī & 20° & 340° & 20° & 340° & 20° & 340° \\
Ḥabash & 20 & 340 & 14 & 346 & 28 & 332 \\}}

{\small\LTab{lrrrrrrrr}{ & \multicolumn{4}{c}{\emph{Venus}} & \multicolumn{4}{c}{\emph{Mercury}} \\
 & \multicolumn{2}{c}{\emph{appearance}} & \multicolumn{2}{c}{\emph{disappearance}} & \multicolumn{2}{c}{\emph{appearance}} & \multicolumn{2}{c}{\emph{disappearance}} \\
 & \emph{evening} & \emph{morning} & \emph{evening} & \emph{morning} & \emph{evening} & \emph{morning} & \emph{evening} & \emph{morning} \\
al-Battānī & 20° & 200° & 160° & 340° & 20° & 200° & 160° & 340° \\
Ḥabash & 24 & 184 & 176 & 336 & 51 & 204 & 156 & 309 \\}}

\Nal{259}I do not know how these numbers were computed (\Gr{παχυμέστερον}, «very roughly», as Theon says, I, 63); the discrepancies are of no importance at all in the computation of the latitudes.

The angles BED of the ecliptic and the horizon are equal at points of the ecliptic equally distant from one of the equinoxes; likewise the angle at a rising point of the ecliptic equals the angle at the opposite point, which sets at the same time. So if the planets always lay in the plane of the ecliptic, that is, if they had no latitude,

1° the arcs of the appearances (or disappearances) would be equal at points equally distant from one of the equinoxes;

2° the arcs of appearance of the point \emph{x} would equal the arcs of disappearance of the point \emph{x} + 180°;

3° at the solstitial points (90° and 270°), which are equally distant from the equinoxes and diametrically opposite to each other, the arcs of the appearances would equal the arcs of the disappearances;

4° the arcs of appearance or disappearance of all the planets for a given point of the ecliptic would be proportional to the arcs of vision of the planets themselves; for in the formula for planets lying on the ecliptic only the arc of vision would vary for the same point of the ecliptic.

Now let us look at the tables of the superior planets.

In \emph{Saturn}, in Ptolemy, the numbers of the appearances (or disappearances) answering to signs equally distant from either equinox are equal; the numbers for signs diametrically opposite differ (the solstices excepted); the appearances also differ from the disappearances of the opposite points; finally, the greatest and the least amounts occur at the equinoxes. Hence it is clear that Saturn has latitudes very nearly \emph{equal} at longitudes equally distant from 0° or 180°, \emph{greatest} about the equinoxes and \emph{nil} near the solstices; that is, the nodes of Saturn fall near the solstices (90° and 270°), as also appears from Ptolemy's doctrine of the latitudes\PrNote{1}{259}{The longitude of the northern limit of Saturn equals the longitude of the apogee less 50°, as I said on p. 239, ll. 8–9; so, according to Ptolemy, 224° 10′ − 50° 0′ = 174° 10′. Hence the ascending node is at 174° 10′ − 90° = 84° 10′, that is, not far from the beginning of Cancer, and the descending node at 264° 10′, about six degrees before the beginning of Capricorn.}. — But in al-Battānī's table the arc of appearance differs little from the arc of disappearance at the beginnings of Cancer and Capricorn, and the arcs of the appearances (or disappearances) at places equally distant from one of the equinoxes differ little from one another (always by less than 1°); whence one gathers that the latitudes of Saturn are \emph{nil} at points somewhat distant from the solstices and \emph{greatest} at places somewhat away from the equinoxes. In fact, for al-Battānī the longitude of the apogee of Saturn for 1191 Dhū l-Qarnayn is 244° 28′; so

\LDisp{}{$\displaystyle \text{longitude of the northern limit} = 244^\circ\,28' - 50^\circ\,0' = 194^\circ\,28'$}

\LDisp{}{$\displaystyle \text{longitude of the ascending node} = 194^\circ\,28' - 90^\circ\,0' = 104^\circ\,28'\,.$}

That is, the nodes fall in the middle of Cancer and of Capricorn.

In \emph{Jupiter}, in Ptolemy, everything occurs that occurs in Saturn: so the latitudes are \emph{nil} a little way from the solstitial points, \emph{greatest} about the equinoxes, and \emph{equal} at places equally distant from either equinox. In fact, in Ptolemy the long. of the northern limit of Jupiter = long. of the apogee + 20° = 152° 9′ + 20° = 172° 9′; so the nodes fall 8° before the beginnings of Cancer and of Capricorn. — Nor is it otherwise in al-Battānī, according to whom the northern limit of Jupiter = 164° 28′ + 20° 0′ = 184° 28′, so that the nodes fall 4½° after the beginnings of Cancer and of Capricorn.

In \emph{Mars}, in Ptolemy, what we have said of Saturn and Jupiter does not occur; but the arcs of the appearances differ little from the arcs of the disappearances of diametrically opposite points. \Nal{260}Whence it is clear that the nodes are indeed far from the solstitial points\PrNote{1}{260}{The northern limit of Mars has the longitude of the apogee, in Ptolemy 106° 40′. So the nodes are at 16° 40′ and 196° 40′.}, but that the latitudes of the planet at the times of the appearances and disappearances are not great. — In al-Battānī, if small corrections are made to the printed numbers, one gathers:

1° that the arc of appearance of the beginning of a given sign equals the arc of disappearance of the diametrically opposite sign;

2° that the arcs of the appearances (or disappearances) are equal for points equally distant from either equinox.

According to al-Battānī, in the year 1191 Dhū l-Qarnayn, the long. of the northern limit of Mars = the long. of the apogee = 126° 58′; so the nodes are at 36° 58′ and 216° 58′, that is, far from the equinoctial and the solstitial points. The greatest latitudes of Mars, moreover, occur in two opposite regions of the sky, and not with the same amount; for the greatest northern latitude is 4° 21′, the southern 7° 7′. So the properties of the tables of Mars just mentioned can only be thought to have arisen from al-Battānī's having \emph{neglected} the latitude of Mars. That this is not surprising will be clear from what follows. Following Theon's example, al-Battānī thinks that the appearances (or disappearances) of Mars are to be expected when the corrected anomaly is about 20° (or 340°). To this anomaly there answer in the tables of vol. II, p. 140, latitudes of Mars of 0° 11′ to the north and 0° 5′ to the south; taking the sixtieths of these latitudes according to al-Battānī's rules (vol. I, pp. 115–116), smaller amounts are obtained, such as, at the beginning of Aries, −0° 3′, of Taurus −0° 0′ 37″, of Gemini +0° 4′ 17″, of Cancer +0° 8′ 45″, of Libra +0° 6′ 36″, of Capricorn −0° 3′ 58″, of Aquarius −0° 4′ 47″, of Pisces −0° 4′ 35″, etc. The tables of the appearances are made for \Gr{φ} = 36° 0′, where the greatest angle BED is 77° 35′ (at the beginning of Libra) and the least 30° 25′ (at the beginning of Aries). Since, then, the latitudes of Mars to be taken for our purpose are very small, and the angles of the ecliptic and the horizon large, the difference in longitude between the planet and the point of the ecliptic rising with it will be so small that the angles BED (whose sine and cotangent we must use) can, without sensible error, be computed for the longitude of the planet itself. Moreover, the term ∓ lat. plan. × cot BED becomes for the most part insensible for Mars; for the greatest cotangent to be used in al-Battānī is 1.73, the radius being taken as 1 part. The greatest amounts of that term are

\LDisp{}{$\displaystyle +(0^\circ\,3' \times 1.73) = +0^\circ\,5.19' \quad \text{at the beginning of Aries,}$}

\LDisp{}{$\displaystyle -(0^\circ\,8.75' \times 0.836) = -0^\circ\,7.31' \quad \text{at the beginning of Cancer;}$}

much smaller, and also nearly \emph{nil}, in the other signs. — So al-Battānī could neglect such small corrections, arising from the latitude, in computing tables that serve only for rougher computations.

With the latitude neglected, the construction of the tables should be easy for us too; yet, having made my computations, I find amounts differing greatly from al-Battānī's. I shall give three examples of numbers that, as will appear from the comparison with the variant readings to be given below, are quite certain in the Escorial codex: namely the arcs of the appearances at the beginnings of Aries, Leo and Virgo, to which the arcs of the disappearances in Libra, Aquarius and Pisces are equal.

First the angles BED for the rising beginnings E of the signs and the terrestrial latitude \Gr{φ} = 36° are to be computed:

culminating degree = the arc of the ecliptic answering to the amount (obl. asc. of E + 90°), taken as a right ascension\PrNote{2}{260}{In al-Battānī's tables, which give the right ascensions increased by 90°, it is enough to look up the oblique ascension of E, without the increase, in the table of the right ascensions, and to take the corresponding arc of the ecliptic.};

\Nal{261}\LDisp{}{$\displaystyle \text{altitude of the culminating degree} = (90^\circ - \varphi) \pm \delta = 54^\circ \pm \delta$}

\LDisp{}{$\displaystyle \sin BED = R\,\dfrac{\sin \text{altit. of the culm. degree}}{\sin \text{arc of the eclipt. between } E \text{ and the culm. degree}}\,.$}

So for 0° of longitude (the beginning of Aries):

{\small\LTab{lll}{\multicolumn{3}{c}{obl. asc. 0° = 0°, culm. degree = 270°, \Gr{δ} = 23° 35′} \\
alt. of the culm. degree = 54° − 23° 35′ = 30° 25′ & sin 30° 25′ & 9.704 3947 \\
$BED$ = 30° 25′ &  &  \\}}

For 120° (the beginning of Leo):

{\small\LTab{lll}{\multicolumn{3}{c}{obl. asc. 120° = 106° 37′, culm. degree = 18° 2′, \Gr{δ} = 7° 7′} \\
alt. of the culm. degree = 54° + 7° 7′ = 61° 7′ & sin 61° 7′ & 9.942 3083 \\
sin ($E$ − culm. degree) = & sin 101° 58′ & 9.990 4580 \\
$BED$ = 63° 30′ 57″ &  & 9.951 8503 \\}}

For 150° (the beginning of Virgo):

{\small\LTab{lll}{\multicolumn{3}{c}{obl. asc. 150° = 143° 35′, culm. degree = 55° 36′, \Gr{δ} = 19° 21′} \\
alt. of the culm. degree = 54° + 19° 21′ = 73° 21′ & sin 73° 21′ & 9.981 3986 \\
sin ($E$ − culm. degree) = & sin 94° 4′ & 9.998 9052 \\
$BED$ = 73° 50′ 26″ &  & 9.982 4934 \\}}

Then the arcs of appearance $= R\,\dfrac{\text{arc of vision}}{\sin BED}$ are to be computed, where the arc of vision is 11° 30′ = 41400″.

{\small\LTab{lrrr}{ & \emph{0° (Aries)} & \emph{120° (Leo)} & \emph{150° (Virgo)} \\
arc of vision & 4.617 0003 & 4.617 0003 & 4.617 0003 \\
sin $BED$ & 9.704 3947 & 9.951 8503 & 9.982 4934 \\
 & 4.912 6056 & 4.665 1500 & 4.634 5069 \\
 & 81772″ = 22° 42′ 52″ & 46254″ = 12° 50′ 54″ & 43103″ = 11° 58′ 23″ \\}}

{\small\LTab{lrrr}{\emph{So:} & \emph{Aries} & \emph{Leo} & \emph{Virgo} \\
al-Battānī & 29° 0′ & 16° 7′ & 15° 8′ \\
my computation & 22 43 & 12 51 & 11 58 \\
difference & 6° 17′ & 3° 16′ & 3° 10′ \\}}

These discrepancies are so great that I can in no way explain them. I think it useless to report here the many other trials I had made.

Whether al-Battānī made these tables himself (\emph{he warns against trusting them too much}) or took them already computed by other Arab astronomers was uncertain. Since the Escorial codex is without vowels, the passage of vol. III, p. 178, ll. 4–7, \AR{وقد وضعت لها اقدار الرؤية بدرج البروج في كل اقليم على ما رصد من ظهورها في كل برج. ورسم ذلك في رؤس البروج وان كان ذلك ليس على الحقيقة من قبل ما يعرض من اختلاف عروضها ولذلك اقتصرنا على اثبات هذه الاقدار في اقليم واحد} ....., admits a double interpretation, because of the double way in which the word \AR{وضعت} can be furnished with vowel signs. For if \AR{وُضِعَتْ} is read, the sense becomes: «for them (i.e. the planets) the amounts of the appearance \emph{have been fixed}, in degrees of the signs, for every clime, according to what has been observed of their appearances in each sign; and this has been written at the beginnings of the signs, although it is not according to the truth, because of the variation arising in their (the planets') latitudes. So we have been content to note these amounts for one clime only ....». If \AR{وَضَعْتُ} is read, it must be translated thus: «for them \emph{I have fixed} (or: \Nal{262}\emph{I had fixed}) the amounts of the appearance ....», as in vol. I, p. 118, l. 14 ff.; the use of the first person singular and the first person plural of the verb side by side is not rare in al-Battānī and the Arabs. Plato translated the passage thus: «Learn that the amount of vision, in degrees of the signs, will be written for all the planets in each clime according to the observation of their appearance in each clime, which, although it does not altogether agree with the truth, because a diversity of latitudes occurs there, we have nevertheless written at the beginnings of the signs. And therefore we have entrusted its amounts to one clime only». — We shall see on p. 266 that the first interpretation (\emph{have been fixed}) is the true one, because al-Battānī took his table already computed by others.

It is certain that al-Battānī's numbers, apart from the errors of the copyists, agree exactly with the table of Ḥabash made for the fourth clime, or \Gr{φ} = 36°; Ḥabash, ff. 73r–76v, gives the appearances and disappearances first for the city of Baghdad, «up to the latitude 34° 0′», and then for each of the seven climes\PrNote{1}{262}{He says nothing of the method of computing the tables.}. — The authors of the \emph{Alfonsine Tables} took over the same table as al-Battānī, neither mentioning the source nor warning that it serves only for a given clime and a given time. — In the following survey, therefore, for the amounts very nearly restored by Schiaparelli and printed on pp. 142–43 of this volume, I shall give the variant readings of the Escorial codex, of the Spanish version (f. 83v), of Ḥabash's work and of the Alfonsine Tables\PrNote{2}{262}{I use this edition: \emph{Divi Alphonsi Romanorum et Hispaniarum Regis astronomicae tabulae in propriam integritatem restitutae.... Qua in re Paschasius Hamellius Mathematicus insignis idemque Regius professor, sedulam operam suam praestitit}, Paris 1545. — The tables are on p. 86 for Venus, p. 87 for Mercury and pp. 88–90 for the superior planets.}. — Then, comparing Theon and the Latin \emph{Almagest} (from the Arabic), we shall be able to draw out the genuine amounts.

\LCenter{\textbf{Saturn}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Appearances}} & \multicolumn{8}{c}{\emph{Disappearances}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} \\
Aries & — & — & — & — & — & — & — & — & — & — & — & — & — & 47′ & — & — \\
Taurus & — & — & — & — & \AR{كد}24° & — & \AR{كو}26° & — & — & \AR{ل}30′ & — & \AR{ز} 7′ & — & \AR{ن}50′ & — & \AR{ز} 7′ \\
Gemini & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Cancer & — & \AR{لح}38′ & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Leo & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{مج}43′ & — & — \\
Virgo & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Libra & — & — & \AR{يج}13° & — & — & \AR{يد}14′ & — & \AR{يه}15′ & — & — & — & — & — & — & — & — \\
Scorpio & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Sagittarius & — & — & — & — & — & \AR{يو}16′ & \multicolumn{2}{c}{14° \AR{مر}47′} & — & — & — & \AR{يه}15′ & — & \AR{يد}14′ & — & — \\
Capricorn & — & — & — & — & — & — & — & — & — & \AR{لو}36′ & — & \AR{لو}36′ & — & \AR{لر}37′ & — & \AR{لو}36′ \\
Aquarius & — & — & — & \AR{لو}36′ & — & — & — & — & — & — & — & — & — & — & — & — \\
Pisces & — & — & — & \AR{مر}47′ & — & — & \AR{كه}25° & — & — & — & — & — & — & — & — & — \\}}

\LCenter{\Nal{263}\textbf{Jupiter}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Appearances}} & \multicolumn{8}{c}{\emph{Disappearances}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} \\
Aries & — & — & — & — & — & \AR{ير}17′ & — & \AR{لج}33′ & — & — & — & — & — & — & — & — \\
Taurus & — & — & — & — & — & — & — & — & — & \AR{يح}18′ & — & — & — & — & — & — \\
Gemini & — & — & — & — & — & \AR{يد}14′ & — & \AR{يه}15′ & — & — & — & — & — & — & — & — \\
Cancer & — & — & — & — & — & \AR{مد}44′ & — & — & — & — & — & — & — & — & — & — \\
Leo & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Virgo & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Libra & — & — & — & — & — & — & — & — & — & — & — & \AR{ل}30′ & — & — & — & — \\
Scorpio & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Sagittarius & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{لر}37′ & — & — \\
Capricorn & — & — & — & — & — & \AR{ما}41′ & — & \AR{مد}44′ & — & — & — & — & — & — & — & — \\
Aquarius & — & — & — & — & — & \AR{يد}14′ & — & \AR{يد}14′ & — & — & — & — & — & — & — & — \\
Pisces & \AR{كا}21° & — & — & \AR{نا}51′ & — & — & — & — & — & — & — & — & — & \AR{ا} 1′ & — & — \\}}

\LCenter{\textbf{Mars}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Appearances}} & \multicolumn{8}{c}{\emph{Disappearances}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} \\
Aries & — & — & — & — & — & — & — & — & — & \AR{ر} 7′ & — & \AR{ٮ} 2′ & \multicolumn{2}{c}{\AR{يه}15° \AR{يب}12′} & — & 12′ \\
Taurus & — & \AR{ٮا} & — & — & — & \AR{يا}11′ & — & 11′ & — & — & — & — & \AR{يو}16° & — & — & — \\
Gemini & — & \AR{ٮد} & — & — & — & \AR{يد}14′ & — & 14′ & — & — & — & — & — & — & — & — \\
Cancer & — & \AR{ٮه} & — & — & — & \AR{يه}15′ & — & 15′ & — & — & — & — & — & — & — & \AR{يد}14′ \\
Leo & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{يد}14′ & — & 14′ \\
Virgo & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{يا}11′ & — & 11′ \\
Libra & — & — & — & — & — & \AR{يب}12′ & — & 12′ & — & — & — & — & — & — & — & — \\
Scorpio & — & — & — & — & — & — & — & — & — & — & — & \AR{يا}11′ & — & \AR{يا}11′ & — & 11′ \\
Sagittarius & — & — & — & — & — & \AR{ر} 7′ & — & 7′ & — & — & — & — & — & \AR{يد}14′ & — & 14′ \\
Capricorn & — & — & \multicolumn{2}{c}{\AR{لح}38° \AR{نه}55′} & — & \AR{يه}15′ & — & 15′ & — & \AR{نه}55′ & — & 55′ & — & — & — & — \\
Aquarius & — & — & — & \AR{ند}54′ & — & \AR{ير}17′ & — & \AR{يد}14′ & — & — & — & — & — & — & — & — \\
Pisces & \AR{كٮ}22° & — & — & \AR{نا}51′ & — & \AR{يا}11′ & — & 11′ & — & — & — & — & — & — & — & — \\}}

\LCenter{\Nal{264}\textbf{Appearances of Venus}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Evening rising}} & \multicolumn{8}{c}{\emph{Morning setting}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} \\
Aries & — & — & — & — & — & \AR{ما}41′ & — & \AR{لا}31′ & — & — & — & — & — & — & — & — \\
Taurus & — & — & — & — & — & — & \AR{يب}12° & — & — & — & — & — & — & — & — & \AR{كط}29′ \\
Gemini & \AR{ح} 8° & — & \AR{ح} 8° & — & \multicolumn{2}{c}{\AR{ح} 8° \AR{لط}39′} & — & \AR{لط}39′ & — & — & — & — & — & — & — & \AR{كح}28′ \\
Cancer & — & — & — & \AR{نح}58′ & — & \AR{لح}38′ & — & \AR{لح}38′ & — & — & — & — & — & \AR{ير}17′ & — & \AR{نح}58′ \\
Leo & — & — & — & — & — & \AR{يه}15′ & — & — & — & — & — & \AR{نط}59′ & — & \AR{يط}19′ & \multicolumn{2}{c}{\AR{ح} 8° \AR{نط}59′} \\
Virgo & — & \AR{نج}53′ & — & \AR{نج}53′ & — & \AR{نج}53′ & — & \AR{نج}53′ & — & — & — & — & — & \AR{مر}47′ & — & — \\
Libra & — & — & — & \AR{نز}57′ & — & \AR{نز}57′ & — & \AR{نز}57′ & — & \AR{ط} 9′ & — & \AR{ط} 9′ & — & \AR{ط} 9′ & — & \AR{ط} 9′ \\
Scorpio & \multicolumn{2}{c}{\AR{ر} 7° \AR{نا}51′} & \multicolumn{2}{c}{\AR{ر} 7° \AR{نا}51′} & \multicolumn{2}{c}{\AR{ر} 7° \AR{يا}11′} & \multicolumn{2}{c}{\AR{ر} 7° \AR{يا}11′} & — & — & — & — & — & — & — & — \\
Sagittarius & — & — & — & \AR{نو}56′ & — & \AR{يو}16′ & — & \AR{نو}56′ & \multicolumn{2}{c}{\AR{يب}12° \AR{كز}27′} & \multicolumn{2}{c}{\AR{يب}12° \AR{كد}24′} & \multicolumn{2}{c}{12° 27′} & \multicolumn{2}{c}{12° 77′!} \\
Capricorn & — & — & — & \AR{نح}58′ & — & \AR{يح}18′ & — & \AR{يح}18′ & — & — & — & \AR{نح}58′ & — & \AR{يح}18′ & — & \AR{يح}18′ \\
Aquarius & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Pisces & — & — & \multicolumn{2}{c}{\AR{يه}15° \AR{كج}23′} & \AR{يه}15° & — & \multicolumn{2}{c}{\AR{يه}15° \AR{ك}20′} & — & — & — & — & — & — & — & — \\}}

\LCenter{\textbf{Disappearances of Venus}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Morning rising}} & \multicolumn{8}{c}{\emph{Evening setting}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} \\
Aries & — & — & — & — & — & — & — & — & — & — & \AR{ب} 2° & — & \AR{ب} 2° & — & \AR{ب} 2° & — \\
Taurus & — & — & — & — & — & — & — & — & \multicolumn{2}{c}{\AR{ج} 3° \AR{ل}30′} & \multicolumn{2}{c}{3° 30′} & \multicolumn{2}{c}{3° 30′} & \multicolumn{2}{c}{3° 30′} \\
Gemini & — & — & — & \AR{ند}54′ & — & \AR{يد}14′ & — & \AR{يد}14′ & — & — & — & — & — & — & — & — \\
Cancer & — & — & — & — & — & \AR{مه}45′ & — & \AR{يب}12′ & — & — & — & — & — & — & — & — \\
Leo & — & — & — & \AR{مه}45′ & — & \AR{ير}17′ & — & \AR{مه}45′ & — & — & — & — & — & — & \AR{يا}11° & — \\
Virgo & — & — & — & — & — & \AR{كو}26′ & — & \AR{م}40′ & — & — & — & — & — & — & — & — \\
Libra & — & — & — & — & — & \AR{يج}13′ & — & — & — & — & — & — & — & — & — & — \\
Scorpio & — & — & — & — & — & \AR{ا} 1′ & — & — & — & — & — & — & — & — & — & — \\
Sagittarius & \AR{ر} 7° & — & \AR{ر} 7° & — & \multicolumn{2}{c}{\AR{ر} 7° \AR{مح}....} & \AR{ر} 7° & — & — & — & \multicolumn{2}{c}{\AR{ه} 5° \AR{نب}52′} & \AR{ه} 5° & — & \AR{ه} 5° & — \\
Capricorn & \AR{ر} 7° & — & \multicolumn{2}{c}{\AR{ب} 2° \AR{لح}38′} & \multicolumn{2}{c}{\AR{ب} 2° \AR{لو}36′} & \multicolumn{2}{c}{\AR{ب} 2° \AR{يح}18′} & \AR{ر} 7° & — & \multicolumn{2}{c}{\AR{ب} 2° \AR{لح}38′} & \AR{ب} 2° & — & \AR{ب} 2° & — \\
Aquarius & \AR{ح} 8° & — & \multicolumn{2}{c}{\AR{ا} 1° \AR{لو}36′} & \multicolumn{2}{c}{\AR{ا} 1° \AR{كه}25′} & \multicolumn{2}{c}{\AR{ا} 1° \AR{لو}36′} & \multicolumn{2}{c}{\AR{ا} 1° \AR{نب}52′} & \multicolumn{2}{c}{\AR{ا} 1° \AR{ند}54′} & \multicolumn{2}{c}{\AR{ا} 1° \AR{يب}12′} & \multicolumn{2}{c}{\AR{ا} 1° \AR{يد}14′} \\
Pisces & \AR{ر} 7° & — & \multicolumn{2}{c}{\AR{ب} 2° \AR{مح}48′} & \AR{ب} 2° & — & \multicolumn{2}{c}{\AR{ب} 2° \AR{مه}45′} & \multicolumn{2}{c}{\AR{ا} 1° \AR{لا}31′} & \multicolumn{2}{c}{1° 31′} & \multicolumn{2}{c}{\AR{ب} 2° 31′} & \multicolumn{2}{c}{1° 31′} \\}}

\LCenter{\Nal{265}\textbf{Appearances of Mercury}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Evening rising}} & \multicolumn{8}{c}{\emph{Morning setting}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} \\
Aries & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{كد}24′ \\
Taurus & — & — & \AR{ك}20° & — & — & — & — & — & — & \AR{لح}38′ & — & \AR{يح}18′ & — & \AR{يح}18′ & — & \AR{يج}13′ \\
Gemini & — & — & — & — & — & — & — & — & — & — & — & \AR{لر}37′ & — & \AR{لر}37′ & — & \AR{لر}37′ \\
Cancer & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{لط}39′ & — & — \\
Leo & — & \AR{يج}13′ & — & 13′ & — & 13′ & — & \AR{نج}53′ & — & — & — & — & — & \AR{يج}13′ & — & — \\
Virgo & — & — & — & — & \multicolumn{2}{c}{\AR{يا}11° \AR{يح}18′} & — & — & — & — & — & — & — & — & — & — \\
Libra & — & — & — & — & — & \AR{يح}18′ & — & — & — & — & — & \AR{ن}50′ & — & — & — & \AR{ن}50′ \\
Scorpio & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Sagittarius & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{يد}14′ & — & — \\
Capricorn & — & — & — & — & — & — & — & \AR{يط}19′ & — & — & — & — & — & \AR{لط}39′ & — & \AR{يط}19′ \\
Aquarius & \AR{يج}13° & — & \AR{ك}20° & — & \multicolumn{2}{c}{\AR{ك}20° \AR{نه}55′} & \multicolumn{2}{c}{20° \AR{يه}15′} & — & — & — & — & — & \AR{ح} 8′ & — & — \\
Pisces & — & — & — & — & — & — & — & — & — & \AR{يد}14′ & — & — & — & \AR{يد}14′ & — & \AR{يد}14′ \\}}

\LCenter{\textbf{Disappearances of Mercury}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Morning rising}} & \multicolumn{8}{c}{\emph{Evening setting}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Escorial}\\\emph{codex}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Spanish}\\\emph{version}\end{tabular}} & \multicolumn{2}{c}{\emph{Ḥabash}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{Alfonsine}\\\emph{Tables}\end{tabular}} \\
Aries & — & — & — & — & — & — & — & — & \multicolumn{2}{c}{\AR{يد}14° \AR{ط} 9′} & \multicolumn{2}{c}{\AR{يب}12° \AR{ط} 9′} & \multicolumn{2}{c}{12° 9′} & \multicolumn{2}{c}{12° 9′} \\
Taurus & — & — & — & — & \AR{كد}24° & — & \multicolumn{2}{c}{\AR{كد}24° \AR{لب}32′} & — & — & — & \AR{نب}52′ & — & 52′ & \AR{يج}13° & — \\
Gemini & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Cancer & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Leo & — & — & — & — & — & — & — & 88′! & — & — & — & — & — & — & — & \AR{كه}25′ \\
Virgo & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & \AR{لر}37′ \\
Libra & \multicolumn{2}{c}{\AR{يد}14° \AR{كط}29′} & — & \AR{كط}29′ & \multicolumn{2}{c}{14° 29′} & — & 29′ & — & — & — & — & — & \AR{يح}18′ & — & — \\
Scorpio & \multicolumn{2}{c}{\AR{يب}12° \AR{ي}10′} & \multicolumn{2}{c}{12° 10′} & \multicolumn{2}{c}{12° 10′} & \multicolumn{2}{c}{12° 10′} & — & — & — & — & — & — & — & — \\
Sagittarius & — & — & — & — & \AR{يب}12° & — & \multicolumn{2}{c}{12° \AR{يو}16′} & \AR{ير}17° & — & 17° & — & 17° & — & 17° & — \\
Capricorn & — & — & — & \AR{نو}56′ & — & \AR{يو}16′ & — & \AR{يه}15′ & — & — & — & — & \AR{يد}14° & — & — & — \\
Aquarius & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — & — \\
Pisces & — & — & — & — & — & — & — & — & — & \AR{مر}47′ & — & 47′ & — & 47′ & — & 47′ \\}}

\Nal{266}It is clear enough that all these discrepancies have arisen not from different computations but from \emph{Arabic} copies of one and the same archetype. In the printed Alfonsine Tables themselves only these slips come from European copyists or compositors: the minutes 77′ (for 27′) in the appearance of Venus at the morning setting for the beginning of Sagittarius, and the minutes 32′ (for 23′) and 88′ (for 8′) in the disappearance of Mercury at the morning rising for the beginnings of Taurus and Libra\footnote{In the table above the 88′ stands at Leo.}. The minutes 31′ for 0′ in the appearance of Venus at the evening rising at the beginning of Aries probably arose because some Arabic codex had marked the zero (0) at that place by the Arabic negation \AR{لا} «not» (as, very rarely, the Escorial codex also does), which the Latin translator took at the numerical value of its letters.

Very strangely, as I noticed later, the \emph{Latin} version of the \emph{Almagest}, made from the Arabic by Gerard of Cremona and printed at Venice in 1515 (edited by P. Liechtenstein), gives on f. 152r not the table of the Greek text but \emph{another}, agreeing with that of al-Battānī, of Ḥabash and of the Alfonsine Tables. Who put it in place of the true Ptolemaic one, some Greek scribe, the Arabic translator (al-Ḥajjāj), Gerard or the editor, I do not know; it is very useful for finding the true readings, as will appear below.

I had already sent the foregoing to the press when I read again the \emph{Canons} of Theon, from which no help in this matter was to be expected; and I was not a little astonished to find al-Battānī's amounts in him. For in vol. III, pp. 30–31, he gives the same table that Ptolemy gives in the \emph{Greek Almagest}, headed \Gr{φάσεων ἀποστάσεις πρὸς τὸν ἀκριβῆ ἥλιον}, «elongations of the phases from the true sun», of which there is no mention in the rules on the use of the canons, vol. I, pp. 61–66; but in the same vol. III, pp. 16–29, he gives for each of the seven climes, whose longest days vary from 13\textsuperscript{\itshape h} to 16\textsuperscript{\itshape h} by intervals of half an hour, the appearances and disappearances of the planets\PrNote{1}{266}{In the \emph{superior} planets they are headed \Gr{φάσεις ἑῴας ἀνατολῆς}, «appearances of the morning rising», and \Gr{φάσεις ἑσπερίας δύσεως}, «appearances of the evening setting»; in the \emph{inferior} planets \Gr{φάσεις ἑσπερίας ἀνατολῆς, φ. ἑῴας κρύψεως, φ. ἑῴας ἀνατολῆς, φ. ἑσπερίας κρύψεως}. The headings of pp. 23–25 are wrongly placed by Halma; for they belong to pp. 25, 23, 24 (instead of 23, 24, 25).} with numbers \emph{that can in no way be reconciled with Ptolemy's!} Theon mentions these tables fitted to the single climes in his rules, vol. I, p. 63, from which it is quite certain that they contain «the distances of the phases (i.e. of the appearances and disappearances) from the sun measured on the ecliptic» (\Gr{αἱ πρὸς τὸν ἥλιον ἐπὶ τοῦ διὰ μέσων τῶν ζωδίων τῶν φάσεων ἀποστάσεις}), the planet always being placed at the beginnings of the signs. All the columns of the fourth clime, whose longest day is 14½\textsuperscript{\itshape h} and latitude 36°, agree with \emph{al-Battānī's} etc.; so, although the only edition, Halma's, teems with frequent errors, with the help of the Greek readings compared with the others we can almost everywhere correct the errors of the Escorial codex with full certainty.

Of the method and the elements with which these tables of the climes were constructed Theon says nothing; so the matter is still very obscure for us. The different obliquity of the ecliptic adopted by Theon (23° 51′) brings only a very small difference into the angles BED of the ecliptic and the horizons\PrNote{2}{266}{Computing with Theon's tables of the oblique and right ascensions, for \Gr{φ} = 36° the angles come out 30° 9′ at the beginning of Aries, 31° 49′ of Taurus, 50° 1′ of Cancer, 63° 36′ of Leo and 74° 4′ of Virgo (Alb. 30° 25′, 32° 26′, 50° 5′, 63° 31′, 73° 50′), etc.}, which is of no importance in the construction of the tables. But the longitudes of the apogees taken by Theon\PrNote{3}{266}{They occur in the headings of the tables of the equations of the planets, where they are called \Gr{ἐπιλήψεις}, «prehensions, retentions»: Saturn 110° 30′, Jupiter 38° 30′, Mars 353° 0′, Venus 292° 30′, Mercury 67° 30′. That is 113° 40′ (for Jupiter 113° 39′) \emph{less} than Ptolemy's longitudes of the apogees! Theon does not say where he took them from. The apogee (\Gr{ἐπίληψις}) of the sun is 65° 30′, as in the Almagest.} do not at all suit the tables themselves, which on the contrary fit al-Battānī's apogees, as we saw on p. 259; so we are in the greatest perplexity about the origin of the tables.

\LCenter{\Nal{267}Variant readings of the \emph{Almagest}, ed. Liechtenstein\PrNote{1}{267}{The numbers in parentheses are false; those printed in italic, or sloping, letters (together with the Arabic types) are uncertain; the others are correct.}}

{\footnotesize\LTab{l*{12}{@{\hspace{5pt}}r}}{\emph{Signs} & \multicolumn{4}{c}{\emph{Saturn}} & \multicolumn{4}{c}{\emph{Jupiter}} & \multicolumn{4}{c}{\emph{Mars}} \\
 & \multicolumn{2}{c}{\emph{appear.}} & \multicolumn{2}{c}{\emph{disapp.}} & \multicolumn{2}{c}{\emph{appear.}} & \multicolumn{2}{c}{\emph{disapp.}} & \multicolumn{2}{c}{\emph{appear.}} & \multicolumn{2}{c}{\emph{disapp.}} \\
Aries & — & — & — & — & — & (33′) & — & — & — & — & — & (12′) \\
Taurus & — & — & — & (7′) & — & — & — & — & — & 11′ & (16°) & — \\
Gemini & — & — & — & (8′) & — & (14′) & — & — & — & (14′) & (17°) & — \\
Cancer & — & — & — & — & — & 44′ & — & — & — & (15′) & — & — \\
Leo & — & — & — & — & — & — & — & — & — & — & — & (14′) \\
Virgo & — & — & — & — & — & — & — & — & — & — & — & 11′ \\
Libra & — & (15′) & — & — & — & — & — & — & — & (12′) & — & — \\
Scorpio & — & — & — & — & — & — & — & — & — & — & — & 11′ \\
Sagittarius & — & — & — & 54′ & — & — & — & — & — & 7′ & — & (14′) \\
Capricorn & — & — & — & (36′) & — & — & — & — & — & (15′) & — & — \\
Aquarius & — & — & — & — & — & (14′) & — & — & — & (14′) & — & — \\
Pisces & — & — & — & — & — & 21′ & — & — & — & 11′ & — & — \\}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Venus}} & \multicolumn{8}{c}{\emph{Mercury}} \\
 & \multicolumn{4}{c}{\emph{Appearance}} & \multicolumn{4}{c}{\emph{Disappearance}} & \multicolumn{4}{c}{\emph{Appearance}} & \multicolumn{4}{c}{\emph{Disappearance}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{setting}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{setting}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{setting}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{setting}\end{tabular}} \\
Aries & — & (31′) & — & — & — & — & 2° & — & — & — & — & — & — & — & 12° & 9′ \\
Taurus & — & — & — & (29′) & — & — & 3° & 30′ & — & — & — & 18′ & \AR{كد} \emph{24°} & — & — & — \\
Gemini & — & 39′ & — & — & — & (4′) & — & — & — & — & — & 37′ & — & — & — & — \\
Cancer & — & (38′) & — & 18′ & — & (12′) & — & — & — & — & — & — & — & — & — & — \\
Leo & — & — & — & 19′ & — & 45 & (11°) & — & — & (53′) & — & — & — & — & — & — \\
Virgo & — & 53′ & — & — & — & (40′) & — & — & — & — & — & — & — & — & — & (56′) \\
Libra & — & 57′ & — & 9′ & — & — & — & — & — & — & — & 50′ & — & 29′ & — & — \\
Scorpio & 7° & (51′) & — & — & — & — & — & — & — & — & — & — & 12° & 10′ & — & — \\
Sagittarius & — & 56′ & 12° & 27′ & 7° & — & 5° & — & — & — & — & — & — & \AR{يو} \emph{16′} & 17° & — \\
Capricorn & — & 58′ & — & (18′) & 2° & — & 2° & — & — & (19′) & — & (19′) & — & (16′) & — & — \\
Aquarius & — & — & — & — & 1° & 36′ & (3°) & (24′) & 20° & (15′) & — & — & — & — & — & — \\
Pisces & 15° & — & — & — & 2° & — & — & 31′ & — & (18′) & — & (14′) & — & — & — & 47′ \\}}

\LCenter{\Nal{268}Variant readings of Theon\PrNote{1}{268}{The numbers in parentheses are false; those printed in italic, or sloping, letters (together with the Greek types) are uncertain; the others are to be accepted.}}

{\footnotesize\LTab{l*{12}{@{\hspace{5pt}}r}}{\emph{Signs} & \multicolumn{4}{c}{\emph{Saturn}} & \multicolumn{4}{c}{\emph{Jupiter}} & \multicolumn{4}{c}{\emph{Mars}} \\
 & \multicolumn{2}{c}{\emph{appear.}} & \multicolumn{2}{c}{\emph{disapp.}} & \multicolumn{2}{c}{\emph{appear.}} & \multicolumn{2}{c}{\emph{disapp.}} & \multicolumn{2}{c}{\emph{appear.}} & \multicolumn{2}{c}{\emph{disapp.}} \\
Aries & — & \Gr{κα} \emph{21′} & — & — & (14°) & 53′ & — & — & — & — & — & 52′ \\
Taurus & — & — & — & 7′ & — & — & — & — & — & 11′ & — & — \\
Gemini & — & — & — & \Gr{ϑ} \emph{9′} & — & 54′ & — & — & — & — & — & — \\
Cancer & — & — & — & — & — & 44′ & — & — & — & — & — & 55′ \\
Leo & — & — & — & — & — & — & — & — & — & — & (27°) & — \\
Virgo & — & — & — & — & — & — & — & — & — & — & — & (20′) \\
Libra & — & 54′ & — & — & — & — & — & — & — & 42′ & — & — \\
Scorpio & — & — & — & — & — & — & — & — & — & — & — & (20′) \\
Sagittarius & — & — & — & 54′ & — & — & — & — & — & 7′ & — & — \\
Capricorn & — & — & — & 56′ & — & — & — & — & — & 55′ & — & 55′ \\
Aquarius & — & — & — & — & — & — & — & — & — & 54′ & — & — \\
Pisces & — & — & — & — & — & 21′ & — & \Gr{λα} \emph{31′} & — & 11′ & — & — \\}}

{\scriptsize\LTab{l*{16}{@{\hspace{3pt}}r}}{\emph{Signs} & \multicolumn{8}{c}{\emph{Venus}} & \multicolumn{8}{c}{\emph{Mercury}} \\
 & \multicolumn{4}{c}{\emph{Appearance}} & \multicolumn{4}{c}{\emph{Disappearance}} & \multicolumn{4}{c}{\emph{Appearance}} & \multicolumn{4}{c}{\emph{Disappearance}} \\
 & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{setting}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{setting}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{setting}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{morning}\\\emph{rising}\end{tabular}} & \multicolumn{2}{c}{\begin{tabular}[b]{@{}c@{}}\emph{evening}\\\emph{setting}\end{tabular}} \\
Aries & — & 41′ & — & — & — & — & \multicolumn{2}{c}{2° \Gr{κ} \emph{20′}} & — & — & — & — & — & — & 12° & 9′ \\
Taurus & — & — & — & — & — & — & 3° & 30′ & — & — & — & 18′ & (21°) & — & — & 52′ \\
Gemini & — & 39′ & — & — & — & 54′ & — & — & — & — & — & 37′ & — & — & — & — \\
Cancer & — & 18′ & — & 18′ & — & 44′ & — & — & — & — & — & — & — & — & — & — \\
Leo & — & \Gr{α} \emph{1′} & — & 19′ & — & 45′ & — & — & (32°) & — & — & 59′ & — & — & — & — \\
Virgo & — & 53′ & — & — & \multicolumn{2}{c}{(26°) \Gr{ιε} \emph{15′}} & — & — & — & — & — & — & — & — & — & — \\
Libra & — & 57′ & — & 9′ & — & — & — & — & — & 18′ & — & 50′ & — & 29′ & — & 18′ \\
Scorpio & 7° & 11′ & — & — & — & — & — & — & — & — & — & — & 12° & 10′ & — & — \\
Sagittarius & — & 56′ & 12° & 27′ & 7° & — & 5° & — & — & — & — & — & — & \Gr{ιϛ} \emph{16′} & 17° & — \\
Capricorn & — & 58′ & — & 58′ & 2° & — & 2° & — & — & — & — & — & — & 56 & — & — \\
Aquarius & — & \Gr{νζ} \emph{57′} & — & (9′) & 1° & 36′ & 1° & 54′ & 20° & 55′ & — & — & — & — & — & — \\
Pisces & (11°) & — & — & — & 2° & — & (4°) & 31′ & — & \Gr{λε} \emph{35′} & — & — & — & — & — & 47′ \\}}

\Nal{269}So, to correct al-Battānī's table in every part, all the readings of Theon and all those of the \emph{Almagest}, ed. Liechtenstein, that appear neither uncertain nor false in the surveys of pp. 267 and 268 should be accepted; besides, the degrees of the evening setting of Venus should be restored as 2°.

It remains to point out that the placing of the four columns of Venus and Mercury (p. 143) under the two more general headings «appearance» and «disappearance», which I took from the Escorial codex, can hardly be approved; for the two risings should have been placed under \emph{appearance} and the two settings under \emph{disappearance}. The Spanish version is free of this small error, because it furnishes the four columns of the inferior planets with the more general heading «parescimiento de Venus (Mercurio) et so ascondimiento» (appearance of Venus (Mercury) and its hiding).

\setcounter{footnote}{0}\NHead{T30}{On pp. 144–177: the catalogue of the fixed stars for the year 1191 Dhū l-Qarnayn}{On pp. 144\9040\023177: the catalogue of the fixed stars for the year 1191 Dh\81\153 l-Qarnayn}

It is mentioned in ch. LI (vol. I, pp. 124–26) and edited in Arabic in vol. III, pp. 245–74. — Its epoch is 1 Ādhār 1191 Dhū l-Qarnayn, that is, 1 March 880 AD\PrNote{1}{269}{Besides the testimony of al-Ṣūfī and what I set out in vol. I, pp. 293–94, the catalogue itself shows quite certainly that the year 299 H, in which some Arab witnesses to the life of al-Battānī (drawing on a single first source) say that al-Battānī fixed the stars in his work, is miswritten for 267 H (see vol. I, p. VIII, note 11). The year 1191 is the fundamental epoch to which the author also refers the roots of the mean motions; reducing the catalogue to the year 299 H (which began on 28 Āb 1222 Dhū l-Qarnayn, that is, 28 Aug. 911 AD) would not only have brought no advantage, but would at times have produced a very awkward disagreement with the other tables.}\footnote{The print has 888. In the Roman years of the tables 1 Ādhār 1191 is 1 March 880, as on p. 228.}.

Ptolemy, VII, 5 and VIII, 1 (ed. Halma, vol. II, pp. 32–83), lists 1025 stars\PrNote{2}{269}{They are usually said to be 1022, because he counts the three stars of the Coma (\Gr{ὁ πλόκαμος}) separately. They become 1028 if the three repeated stars are counted, which Ptolemy rightly left out in making his totals; for XXIX Herculis = IX Bootis, XXI Tauri = XI Aurigae, I Piscium = XLII Aquarii.}, of which 360 belong to the northern constellations, 349 to the zodiac and 316 to the southern ones. This is not the place to discuss his sources; yet I think I should point out that the opinion of the nineteenth-century writers, that Ptolemy's catalogue is nothing but the catalogue of Hipparchus with the longitudes increased by 2° 40′ for the precession that Ptolemy accepted for that interval of time, is now held to be wrong. For Fr. Boll, \emph{Die Sternkataloge des Hipparch und des Ptolemaios} (Bibliotheca Mathematica, ed. G. Eneström, 3rd series, vol. 2, 1901, pp. 185–95), has shown from new Greek sources that Hipparchus described only 850 stars and that Ptolemy added 175 to them; moved by this information, A. A. Björnbo, \emph{Hat Menelaos aus Alexandria einen Fixsternkatalog verfasst?} (Bibl. Mathem., 3rd series, vol. 2, 1901, pp. 196–212), weighed the matter further, stating on p. 206 that Ptolemy drew his additions of stars to Hipparchus's catalogue from writers of different ages without suitable reductions, so that the longitudes of the catalogue of the Almagest can in part be referred to no definite epoch.

Björnbo, however, is in grave error when, from the testimony of the Arabs and above all of al-Battānī\PrNote{3}{269}{Whom he deals with on pp. 203–07; he knew al-Battānī from Plato's version and my edition of the Arabic text. — Boll, loc. cit., p. 195, accepted his wrong opinion.}, he wishes to conclude that the Arabs knew some description of the stars made by Menelaus; he even states on p. 207 «dass Al-Battānī in der That entweder ein astronomisches Werk von Menelaos, oder wenigstens Nachrichten, die wir nicht kennen, über ein solches besass» (that al-Battānī did in fact possess either an astronomical work of Menelaus or at least information, unknown to us, about one). The arguments on which he relies are now easily refuted with the help of the translation and my notes in vol. I. First, al-Battānī does not at all say that he added 11° 50′ to Ptolemy's longitudes (Björnbo, p. 205); for, as I pointed out in vol. III, p. 188, note 3, and vol. I, p. 124, note 9, Plato's «eleven degrees and a half and a third», or the \AR{والنصف والثلث} of the Escorial codex, is a small error of the copyists for \AR{ونصف الثلث}, «and half of a third», i.e. \Nal{270}10′; the wrong writing arose all the more easily because 11° 50′ had been mentioned a very little before. How al-Battānī chose this amount of 11° 10′ to be added to Ptolemy I have set out in vol. I, pp. 293–94. Thirdly, Björnbo says that al-Battānī knew observations of Regulus (\Gr{α} Leonis) and of Sirius (\Gr{α} Canis Majoris) by Menelaus that are not mentioned in the Almagest; but here he was deceived by Plato's ambiguous version: «Among those observations by which Ptolemy worked there was an observation of Menelaus, which he made in the year 842 from King Nebuchadnezzar, and he said that the northern star that is placed between the two eyes of the Scorpion, as tested by means of the moon with the sphere of circles, stood in that year at 2 degrees and 22 minutes of Scorpio, and that, according to what \emph{he had written in his book}, the Heart of the Lion in that same year \emph{ought to have been} at 2 degrees and a sixth of Leo, Scehere Leumia\PrNote{1}{270}{Read: «and a sixth of Leo; Scehere Leumia....», i.e. \emph{al-shiʿrā al-yamāniyya} (Sirius).} at the 17th degree of Gemini». The Arabic text, vol. III, p. 187, ll. 15–20, is to be translated word for word thus: «One of the observations of stars that Ptolemy used was the observation that Menelaus reported, from the year 845 of the said King Nabonassar; and he reported that the northern one of the stars that are between the two eyes of the Scorpion was in that year, when he measured it with the armillary sphere by means of the moon, at 5° 55′ of Scorpio. And \emph{it was necessary, according to what he described}\PrNote{2}{270}{Or «was described», if, vowels being added to the word \AR{رسم}, \emph{rusima} is read instead of \emph{rasama}.} \emph{in his book}, that the Heart of the Lion should be in that said year at 2⅙° of Leo, and Sirius at 17° of Gemini». The subject of that «described in his book» is Ptolemy, as I accepted in vol. I, p. 124, l. 23, not Menelaus; so, comparing the longitudes of the catalogue of the Almagest with what Ptolemy reports «in his book» about the precession between himself and Menelaus, al-Battānī \emph{conjectured} that in that year 845 of Nabonassar Regulus occupied 2° 10′ of Leo and Sirius 17° of Gemini\PrNote{3}{270}{So it should have been pointed out in vol. I, p. 294, ll. 1 and 18, that the Menelaic longitude of \Gr{α} Leonis is only a \emph{conjecture} of al-Battānī's from the Almagest.}. — But, even leaving all these considerations aside, anyone who looks at al-Battānī's tables and my short notes will see that the Arab astronomer used no Greek catalogue of stars other than Ptolemy's; so they will not be useless for \emph{finally establishing} a \emph{critical edition} of this part of the \emph{Almagest}.

With the gap of the Escorial codex filled from the Spanish version, al-Battānī's catalogue comprises 533 stars, namely 149 of the northern constellations, 198 of the zodiacal and 186 of the southern; how they were chosen is not certainly established, but see vol. I, pp. 297–98. — Corrections of Ptolemy's numbers seem to have been made only in the first star of Pegasus, the sixth of Leo, the first of Scorpio and the eleventh of Capricorn; it is very uncertain whether the discrepancies mentioned in the notes to the ninth, tenth and twelfth of Sagittarius are to be regarded as corrections by the author. On the discrepancies in the first of Cygnus, the first and third of Libra and the sixteenth of Sagittarius, see what I have pointed out in their places. The magnitudes of the 7th of Hercules, the 1st of Cassiopeia and the 4th of Perseus seem to have been changed by the author on purpose; those of the 3rd of Cassiopeia, the 1st and 8th of Ophiuchus and the 9th and 12th of Sagittarius are very well corrected; but these apparent corrections may be lucky errors of the copyists. — In describing the stars he followed a mediocre Arabic version of the \emph{Almagest}, from which come the errors pointed out at the second star of Pegasus, the third of Andromeda, the eighth of Taurus and the twenty-fifth of Centaurus. How I was able to heal the frequent errors of the Escorial codex in the numbers is shown well enough by the short notes added to each page of the catalogue and by the supplement given on p. 278 ff.

A few general considerations will now suffice. Wherever the codex agrees with Ptolemy the reading is to be held good; so first I used the edition of Ptolemy's catalogue prepared by Baily, which we may almost call critical\PrNote{4}{270}{\emph{The catalogues of Ptolemy, Ulugh Beigh, Tycho Brahé, Halley, Hevelius, deduced from the best Authorities. With various notes and corrections and a preface to each catalogue. To which is added the synonym of each Star, in the Catalogues of Flamsteed or Lacaille, as far as the same can be ascertained. By Francis Baily, Esq.} — It makes up vol. XIII of the Memoirs of the R. Astronomical Society, London 1843, 48 and 248 pp. in 4to; pp. 1–18 of the preface comprise the «Preface to Ptolemy's Catalogue», and pp. 1–77 the text of Ptolemy's catalogue in Greek, but with the numbers printed in our figures and the fractions converted into minutes.}\footnote{In Nallino's note the format is printed «in-1°»; the Memoirs of the Royal Astronomical Society are a quarto series.}; \Nal{271}it rests on two Greek codices already collated by Halma, on the Latin version from the Arabic published at Venice in 1515, on the Latin version from the Greek made by George of Trebizond and printed in 1528 under the care of Lucas Gauricus, and finally on the Greek text that appeared at Basel in 1538 through the work of Grynaeus\PrNote{1}{271}{Baily, p. 6 of the preface, points out that of the 1028 stars of Ptolemy's catalogue about 780 show discrepancies of longitude or latitude in the sources.}.

Of the greatest importance, too, was Ptolemy's catalogue reduced with admirable care to the year 1276 of the Seleucids (which began on 1 October 964 AD) by al-Ṣūfī; how much its comparison helped to restore al-Battānī's true readings is clear from my short notes.

In editing the Arabic text I chose to keep the errors of the codex. In the \emph{translation}, however, I followed this method to heal the corruptions of the numbers. I kept the numbers that agree with the Greek ones of the editions of Baily and Halma; where discrepancies occurred,

1° when Baily, the Latin version published by Liechtenstein, and al-Ṣūfī agreed with one another, I accepted their readings;

2° when, as not seldom happens, Liechtenstein and al-Ṣūfī agreed with al-Battānī against Baily or Halma, I kept the readings of the codex, as answering to the Arabic tradition of the Almagest and sometimes better than the Greek ones;

3° I also judged that the numbers of the codex should not be changed when Liechtenstein alone or al-Ṣūfī alone agreed with the Escorial codex; which indeed happened rarely;

4° when all the sources disagreed with the Escorial codex but partly also differed among themselves, I accepted the numbers of two that agreed (such as Liechtenstein and al-Ṣūfī, much more rarely the Greek and Liechtenstein, very rarely the Greek and al-Ṣūfī); otherwise I did not dare to change the numbers of the codex, which are printed in \emph{italic}, or sloping, letters. This was extremely rare.

The catalogue had been printed long before, when the second part of the \emph{Almagest} edited by Heiberg appeared\PrNote{2}{271}{Claudii Ptolemaei \emph{Opera quae exstant omnia.} Volumen I: \emph{Syntaxis mathematica edidit J. L. Heiberg}; pars I, libros I–VI continens, pars II, libros VII–XIII continens. Leipzig 1898–1903.}, in which the fixed stars are listed on pp. 38–169. The catalogue of this edition rests on four codices of good repute, one of which Halma had already used; it mostly gives the best readings, so that, had Heiberg not neglected all the other aids, it could be called critically edited and put in the place of Baily's text. I give the variant readings of Heiberg's edition in the supplement below (p. 278 ff.).

Likewise, after all the tables had been printed, I received photographic sheets of the \emph{Spanish version} of al-Battānī's catalogue. It teems with more frequent errors than the Escorial codex, mostly because of the confusion of Arabic letters. For the Spanish translator often interchanged \AR{ف} 100 and \AR{ڢ} 80, \AR{ن} 50 and \AR{ي} 10; and, since he had at hand a copy written in Maghribi, that is, western Arabic, letters, he often read \AR{ز} 7 for \AR{ن} 50, \AR{د} 4 or \AR{ه} 5 for \AR{ط} 9, and \AR{ط} 9 for \AR{ك} 20. Moreover, he took the negation \AR{لا}, which he sometimes found in his copy to denote the zero (0), at the numerical value of its letters, and wrote 31 instead of 0. Only in three or four places does the Spanish translation give better readings, which are no doubt to be accepted; but very happily it fills the gap that, because of a leaf lost from the Escorial codex, I had indicated in this very vol. II, p. 172.

\Nal{272}There was no small difficulty in fixing the \emph{magnitudes} rightly. In Arabic manuscripts confusions between \AR{ب} 2 and \AR{د} 4, between \AR{ح} (or \AR{ج}) 3 and \AR{د} 4, and between \AR{د} 4 and \AR{ه} 5 are very easy. Moreover, the Greek copies are most uncertain in distinguishing the large and the small stars of the same magnitude. In Grynaeus's Greek edition the words \Gr{μείζων} «greater» and \Gr{ἐλάσσων} «less» are printed in the margin, but placed so carelessly that it often cannot be told to which of two successive stars that distinction belongs. And the discrepancies between the Latin edition published by Liechtenstein\PrNote{1}{272}{E. B. Knobel, \emph{On Al-Sūfi's Star Magnitudes} (Monthly Notices of the R. Astron. Society, vol. XLV, 1885), p. 419, points out that these subdivisions of the magnitudes are indicated «in the Liechtenstein Latin \emph{Almagest}, translated from the Arabic by Gerard of Cremona, by «em» (presumably for \Gr{μείζων}) and «el» (\Gr{ἐλάσσων}). In the British Museum Arabic \emph{Almagest} of A.D. 1218, by the Arabic letters mīm \AR{م} and lām \AR{ل}. (These two last examples suggest that the original Arabian scribe, who translated from the Greek, had no idea of the meaning or the application of the words \Gr{μείζων} and \Gr{ἐλάσσων}, and therefore appended the initials of the Greek words in Arabic letters). In the Bodleian Library Arabic \emph{Almagest} and the several mss. of Al-Sūfi and Ulugh Beigh, these subdivisions are expressed by the letters Kāf and Sād, being the initials of the words \AR{كبير} (large) and \AR{صغير} (small)».} and the Latin of George of Trebizond are very frequent. Because of so great an uncertainty in the matter, Halma and Baily left those words out. So only Liechtenstein and al-Ṣūfī gave me help; al-Ṣūfī above all, who, putting general descriptions of the stars before the catalogues of the single constellations, lists with the greatest accuracy the magnitudes indicated in the copies of the Almagest\PrNote{2}{272}{Schjellerup gives a survey of them all, pp. 5–23 of his edition of al-Ṣūfī. — Surveying the sky anew, al-Ṣūfī decided that the magnitudes indicated by Ptolemy sometimes needed correcting; he noted only the corrections, in the catalogues of the single constellations. Knobel collected variant readings of these corrected magnitudes from two other codices in the paper just mentioned, which occupies pp. 417–25 of that volume; but Schjellerup, \emph{On Al-Sūfi and Ptolemy's Catalogues}, ibid., pp. 465–66, rightly pointed out that they are useless.}. The \emph{Spanish} version leaves out those «large» and «small»; but Heiberg, who takes the sigla $\overset{\varepsilon}{\mu}$ and \Gr{ἐλ}$^{\varsigma}$ from his codices, was of the greatest help to me in making the supplement of short notes given below.

In defining the stars, the Arabic version of the Almagest that al-Battānī used had rendered the Greek \Gr{ἐν} (\Gr{τῷ}) by the Arabic particle \AR{في}, \Gr{ἐπὶ} (\Gr{τοῦ}, more rarely \Gr{ὑπὲρ τόν}) by the particle \AR{على}, and \Gr{ἐπάνω} (\Gr{τοῦ}) by the particle \AR{فوق}; I translated the first two \emph{in} and the last \emph{above}.

In the margin I have put the signs by which, after Johann Bayer's \emph{Uranometria} (1603), astronomers designate the stars; in doing this I had Baily as an excellent guide. It is worth quoting his words (p. 16 of the preface): «I have also, in the last column, referred to the corresponding observations of the same stars, by Flamsteed and Lacaille, as far as I have been able to identify them. This had been previously done by Bode\PrNote{3}{272}{Claudius Ptolemäus, \emph{Astronom zu Alexandrien im zweyten Jahrhundert, Beobachtung und Beschreybung der Gestirne, und der Bewegung der himmlischen Sphäre}, Berlin and Stettin, 1795, 1 vol. octavo.} and Delambre\PrNote{4}{272}{Delambre, \emph{Hist. de l'Astron. Ancienne}, vol. II.}; but, on examining their references, I have had frequent occasion to differ from them in opinion. It may perhaps be sometimes difficult to decide as to the precise star that was intended to have been observated. ..... Bayer's characters are such as I have retained in Flamsteed's catalogue, published in my «Account» of his Life\PrNote{5}{272}{\emph{An account of the Rev. John Flamsteed, the first Astronomer Royal; compiled from his own manuscripts, and other authentic documents, never before published: to which is added his British Catalogue of Stars corrected and enlarged. By Francis Baily, Esq.}, London 1835, 1 vol. quarto. — Supplement, London 1837.}, and which in some case differ from those adopted by Flamsteed himself. \Nal{273}On a revision of the stars in the southern hemisphere, since the printing of \emph{this} catalogue, there are a few on which I have seen reason to alter my opinion as to their identity,.....: but wherever this has occurred I have made the requisite correction in the list of Errata». See my note 1 on p. 175. — Schjellerup, pp. 5–23 of his edition of al-Ṣūfī, also gave the modern names of the stars, saying nothing of the method he followed in doing so. They sometimes differ, above all in the southern constellations, from the signs in Baily, for two reasons: first, because Schjellerup perhaps judged here and there that Bayer's letters should be taken otherwise than in Baily; secondly, because he necessarily fixed the letters according to the meaning of al-Ṣūfī, who, in the general descriptions placed before the catalogues of the single constellations, sought to interpret the Almagest rightly, looking for its stars again in the sky and determining them with the greatest accuracy\PrNote{1}{273}{See Schjellerup, p. 4: «La description des étoiles fixes donnée par Sûfi est fondée, il est vrai, sur celle de Ptolémée, mais n'en est point une simple traduction. Toutes les étoiles en ont été cherchées et recherchées au ciel dans leur propre position, comme l'indique le Catalogue de Ptolémée, et chacune a réellement été soumise à un examen attentif» (the description of the fixed stars given by Ṣūfī is founded, it is true, on that of Ptolemy, but it is not at all a mere translation of it. All its stars have been sought and sought again in the sky in their proper position, as Ptolemy's catalogue indicates, and each has really been subjected to an attentive examination).}.

The \emph{numbers} of the stars of each constellation, which are read in the left margin of the pages, I added myself for convenience, although they are missing in the Escorial codex and in the Spanish version.

In writing the short notes I have used these abbreviations:

{\small\LTab{l>{\raggedright\arraybackslash}p{12.6cm}}{\emph{Arg.} & = Argelander, i.e. the magnitudes of the stars determined in our time by Argelander in his \emph{Uranometria nova}; taken from the survey that Schjellerup gave on pp. 5–23 of his edition of al-Ṣūfī. \\
\emph{B.} & = Baily, i.e. the numbers accepted by him. \\
\emph{H.} & = Halma, i.e. the numbers in the \emph{Greek text} of the Almagest edited by Halma; in the \emph{French translation} some errors occur, above all from the confusion between \Over{\Gr{ϛ}} 1/6 and \Gr{ϛ} 1/2 and between \Gr{γ}″ 1/3 and \Gr{γο}″ 2/3. I have neglected some variant readings that are plainly wrong and useless for the comparison with al-Battānī. \\
\emph{L.} & = Liechtenstein, i.e. the numbers of the version of the Almagest from Arabic into Latin made by Gerard of Cremona and printed by P. Liechtenstein\PrMark{2}. \\
\emph{Pt.} & = readings in which the Almagests of Baily, Halma and Liechtenstein agree. \\
\emph{Pts.} & = the magnitudes of the stars according to the copies of the Almagest used by al-Ṣūfī; see p. 272. \\
\emph{S.} & = al-Ṣūfī. \\}}\PrText{2}{273}{\emph{Almagestum Cl. Ptolemei Pheludiensis Alexandrini Astronomorum principis: Opus ingens ac nobile omnes Celorum motus continens. Felicibus Astris eat in lucem: Ductu Petri Liechtenstein Coloniensis Germani.} Venice, 10 January 1515.}

Two other abbreviations should be added, which I shall use in what follows:

{\small\LTab{l>{\raggedright\arraybackslash}p{12.6cm}}{\emph{Hg.} & = Heiberg, i.e. the numbers of the Almagest edited by him. \\
\emph{Vh.} & = the Spanish version. \\}}

To make the comparison more convenient, in the short notes I have always given the \emph{longitudes taken from the Almagest and from al-Ṣūfī reduced to al-Battānī's time}, namely adding 11° 10′ to Ptolemy's and taking 1° 32′ from al-Ṣūfī's\PrNote{3}{273}{In the catalogue Ptolemy and al-Ṣūfī count the longitudes not from the beginning of Aries, as al-Battānī does, but from the beginnings of the single signs; that is, they give the sign, the degrees of the sign and the minutes.}.

The \emph{gap} of the Escorial codex is now to be filled thus, following the Spanish version, ff. 90v–91r.

\Nal{274}{\footnotesize\LTab{r>{\raggedright\arraybackslash}p{4.9cm}rrrrcll}{\emph{No.} & \emph{Description of the stars} & \multicolumn{2}{c}{\emph{Longitude}} & \multicolumn{2}{c}{\emph{Latitude}} & \emph{Direction} & \emph{Magnitude} &  \\
\multicolumn{9}{c}{\textbf{The Ship}} \\
1 & The preceding of the two stars at the end («cabo») of the ship. & 111° & 30′ & 42° & 30′ & s & 5 & \emph{e} Navis. \\
2 & The following star of them. & 115 & 30 & 43 & 20 & s & 3 & \Gr{ι} \\
3 & The northern star of the two [adjacent ones] on the stern of the ship. & 110 & 0 & 45 & 0 & s & 4 & \Gr{ξ} \\
4 & The bright star in the middle of the stern. & 107 & 30 & 47 & 15 & s & 4 & \Gr{κ} \\
5 & The star at the end («cabo») of the stern. & 115 & 10 & 49 & 50 & s & 4 & \Gr{χ} \\
6 & The northern one of those on the deck («lecho») of the stern. & \emph{117} & \emph{10} & 55 & 30 & s & 5 & \emph{f} (Lac. 664) \\
7 & The bright one of the stars on the deck of the stern. & 122 & 20 & 58 & 20 & s & 2 & \Gr{δ} (Lac. 729) \\
8 & The southern of the two stars in the forward part («en la delantrera») of the stern. & 105 & \emph{30} & 58 & 40 & s & 3 & \Gr{λ} (Lac. 627) \\
9 & The preceding of the two faint stars under the bright one. & 119 & 20 & 60 & 0 & s & 5 & \Gr{ω}¹ (Lac. 704) \\
10 & The following star of them. & 122 & 10 & 59 & 20 & s & 5 & \Gr{ω}² (Lac. 746) \\
11 & The northern of the three stars [on the small shields, about where the mast of the ship rests]. & 136 & 50 & 51 & 30 & s & 4 & \emph{p}¹ (Lac. 781) \\
12 & The middle star of them. & 137 & 20 & 55 & 40 & s & 4 [large] & \emph{p}² (Lac. 792) \\
13 & The southern star of them. & 135 & 10 & 57 & 10 & s & 4 [large] & \emph{p}² (Lac. 776) \\
14 & The northern of the two in the middle [of the mast]. & 130 & 30 & 49 & 0 & s & 3 & \emph{o}² \\}}

\textbf{The Ship, or Argo:}

1. Long. H. 114° 10′ (wrongly reading \Gr{ιγ} for \Gr{ι γ}′). — Lat. L. 42° 40′. — Magnitude Vh. 4 \AR{د} for the 5 \AR{ه} that all the others have (Arg. 5 large).

4. Magnitude Pts., Hg., H., B. 3; L. 4; S. 4 large; Arg. 4 small.

5. Long. Vh. 114° 50′ \AR{قيد ن} for 115° 10′ \AR{قيه ى}; I corrected it as all the others have it.

6. Long. wrong; S. 110° 40′; L., B., H., Hg. 111° 20′. — Lat. as all, except B., who has 56° 30′, apparently by mere conjecture.

7. Magnitude Vh. 3 \AR{ج} for the 2 \AR{ب} of all the others.

8. Long. as S.; but the others 105° 10′. — The name in Greek is \Gr{ὁ νοτιώτερος αὐτῶν} [that is, \Gr{τῶν ἐν τῇ τρόπει τῆς πρύμνης}], «the more southern of those on the keel of the stern», as also in L. and S.; but the Arabic translator whom al-Battānī followed gave the word \Gr{τρόπις} the sense of «beginning», which it has only metaphorically.

11. Magnitude Hg. 4 large; the others 4.

12. Lat. Vh. 20′ for the 40′ that all the others have. — Magnitude after Hg. and L.; Pts. and S. 4.

13. Magnitude after Hg. and L.; Pts. and S. 4.

14. Magnitude as Pts., B., H., Hg.; but L. and S. 4.

\Nal{275}{\footnotesize\LTab{r>{\raggedright\arraybackslash}p{4.9cm}rrrrcll}{\emph{No.} & \emph{Description of the stars} & \multicolumn{2}{c}{\emph{Longitude}} & \multicolumn{2}{c}{\emph{Latitude}} & \emph{Direction} & \emph{Magnitude} &  \\
15 & The one under the third star of the following circle. & \emph{115}° & 20′ & 54° & 30′ & s & 2 & \Gr{ε} (Lac. 830) \\
16 & The star in\PrMark{1} the deck («sobrel lecho»). & 148 & 40 & 51 & 15 & s & 2 [small] & Lac. 864 \\
17 & The star in the breast of the rudder. & 112 & 20 & 63 & 0 & s & 4 & \emph{i} (Lac. 655) \\
18 & The bright star under the deck, following the one mentioned before. & 131 & 10 & 63 & 50 & s & 2 & \Gr{ζ} (Lac. 737) \\
19 & The bright one in the breast of the ship, south of the [star] mentioned before. & 139 & 40 & 69 & 40 & s & \emph{3} & \Gr{η} (Lac. 721) \\
20 & The \emph{following} star of the three \emph{preceding} ones. & 146 & 40 & 65 & 40 & s & 3 & \emph{q} (Lac. 786) \\
21 & The middle star of them. & 152 & 30 & 65 & 50 & s & 3 & \Gr{ϑ} (Lac. 796) \\
22 & The \emph{preceding} star of these three mentioned. & 157 & 10 & 67 & 20 & s & \emph{3} & \Gr{ν} (Lac. 849) \\
23 & The preceding of the two stars that follow it. & 162 & 10 & 62 & 50 & s & 3 & \emph{b} (Lac. 851) \\
24 & The following one of them. & 169 & 10 & 62 & 15 & s & 3 & \emph{c} (Lac. 868) \\
25 & The preceding of the two on the forward rudder. & 75 & 10 & 65 & 50 & s & 4 [large] & Lac. 471 \\}}\PrText{1}{275}{For my «in», here, as at no. 19 of the Ship and no. 11 of Hydra, Vh. has \emph{sobre}, «above»; for so it usually renders the Arabic \AR{على} (see p. 272, ll. 14–16). The particle \AR{فوق}, «above», it renders \emph{dessuso}.}

15. Long. wrong; L. 116° 20′ (from an error of one sign); S. and B. 146° 20′; H. and Hg. 145° 20′. — Degrees of lat. Vh. 44° \AR{مد} for the 54° \AR{ند} of all the others.

16. Long. Vh. 178° 10′ \AR{قعح ى} for the 148° 40′ \AR{قمح م} of B., H., Hg., S.; from an error in the sign of the zodiac L. 118° 40′. — Minutes of lat. Vh. 55′ \AR{نه} for the 15′ \AR{يه} of the others. — I restored the magnitude after Pts., Hg., L.; S. 3; Vh. 4 \AR{د} for 2 \AR{ب}. — The name in Greek is \Gr{ὁ ἐπὶ τῆς ἀποτομῆς τοῦ καταστρώματος}, «the one on the cut of the deck» = L. and S.

17. Long. L. wrongly 122° 50′; Vh. degrees 152° \AR{قنب} for 112° \AR{قيب}. — Magnitude Vh. 3 \AR{ج} for the 4 \AR{د} of the others (S. 4 large). — The name in Greek is \Gr{ὁ μεταξὺ τῶν πηδαλίων ἐν τῇ τρόπει}, «the one between the rudders on the keel» = L. and S.

18. Degrees of lat. Vh. 43° \AR{مج} for 63° \AR{صج} (in the Maghribi writing).

19. Magnitude Pts., L., B., Hg. 2; S. 4. — The name in Greek is \Gr{ὁ τούτου πρὸς νότον ἐπὶ τῆς κάτω τρόπεως λαμπρός}, «the bright one south of this, on the lower keel» = L. and S.

20. Long. B., H., Hg., L. 146° 20′; S. 145° 40′. — Minutes of lat. Vh. 20′ for the 40′ of the others. — The name in Vh. is «la estrella çaguera de las tres delantreras» (the hindmost star of the three foremost), but it is wrong; in Greek \Gr{τῶν ἑπομένων τούτῳ τριῶν ὁ προηγούμενος}, «the preceding of the three that follow this one» = L. and S.

21. Minutes of long. Vh. 20′ for the 30′ of B., H., Hg., S.; wrongly L. 35′. — Lat. as B., H., Hg. and L.; S. 30′.

22. Lat. L. wrongly 65° 50′. — Magnitude as S.; but B., H., Hg., L., Pts. 2. — The name in Vh. is wrong: «la estrella delantrera destas tres sobredichas» (the foremost star of these three aforesaid); in Greek \Gr{ὁ ἑπόμενος τῶν τριῶν}, «the following of the three» = L. and S.

23. Degrees of long. Vh. 166° \AR{قصو} for the 162° \AR{قصٮ} of all the others. — Minutes of lat. Vh. 7′ \AR{ز} for the 50′ \AR{ن} of the others.

24. Lat. as H., Hg. and S.; B. and L. 65° 15′. — Magnitude as B., H., Hg. and L.; Pts. 2; S. 4 large.

25. Long. L. 73° 10′. — Magnitude restored as Hg., L., Pts.

\Nal{276}{\footnotesize\LTab{r>{\raggedright\arraybackslash}p{4.9cm}rrrrcll}{\emph{No.} & \emph{Description of the stars} & \multicolumn{2}{c}{\emph{Longitude}} & \multicolumn{2}{c}{\emph{Latitude}} & \emph{Direction} & \emph{Magnitude} &  \\
26 & The following star of them. & 91° & 20′ & 65° & 40′ & s & 3 [large] & \emph{g} (Lac. 557) \\
27 & The preceding of the two stars at the end («cabo») of the rudder; it is called \emph{Suhayl} («çuhen»). & 88 & 20 & 75 & 0 & s & 1 & \Gr{α} (Lac. 519) \\
28 & The following star of them. & 100 & 10 & 71 & 45 & s & 3 & \emph{h} (Lac. 579) \\
\multicolumn{9}{c}{\textbf{Hydra} («la culuebra»)} \\
1 & The southern of the five in its head. & 115 & 10 & 15 & 0 & s & 4 & \Gr{σ} \\
2 & The last of the five in its head. & 119 & 0 & 12 & 0 & s & 4 & \Gr{ζ} \\
3 & The middle of the three in the bend of its neck. & 130 & 0 & 15 & 20 & s & 4 & \Gr{τ}² \\
4 & The faint star south of the two adjacent ones. & 130 & 20 & 19 & 45 & s & 6 & A (Fl. 28) \\
5 & The bright star of the two adjacent ones. & 131 & 10 & 20 & 30 & s & 2 & \Gr{α} \\
6 & The preceding star after it, on the line on which there are three. & 149 & 10 & 24 & 40 & s & 3 & \Gr{μ} \\
7 & The northern star of the two that are adjacent. & \emph{140} & \emph{2} & \emph{60} & \emph{0} & s & \emph{4} &  \\
8 & The northern of the two at the base of the \emph{seat}. & 162 & 40 & 25 & 45 & s & 4 [large] & \Gr{β} Crateris \\}}

26. Degrees of long. Vh. 41° \AR{ما} for the 91° \AR{ضا} of the others. — Minutes of lat. 5′ \AR{ه} for the 40′ \AR{م} of the others. — Magnitude Vh. 4 \AR{د} for 3 \AR{ج}; Hg. and L. 3 large; Pts. 3; S. 3 small.

27. Degrees of long. Vh. 18° \AR{يح} for the 88° \AR{فح} of the others (S. minutes 10′). — Lat. L. 69° 0′. — The Greek name is \Gr{κάνωβος} (Canopus).

28. Long. Vh. 105° \AR{قه} for the 100° \AR{ق} of the others. — Lat. L. 61° 50′. — Magnitude Vh. wrongly 4; Pts. and L. 3; Hg. 3 large; S. 3 small.

\textbf{Hydra:}

1. Degrees of lat. Vh. 45° \AR{مه} for the 15° \AR{ٮه} (\AR{يه}) of the others.

2. Degrees of long. Vh. 115° \AR{قيه} for the 119° \AR{قيط} of B., H. and S.; L. and Hg. 118° 40′. — Lat. as L. and S.; B., H. and Hg. 12° 15′.

3. Long. L. 129° 30′.

5. Baily, p. 69: «The actual position of this star would indicate that the longitude ought to be 23° 0, (\Gr{κγ} instead of \Gr{κγ}′) [so 133° 50′ in al-Battānī], but none of the copies have this reading».

6. Long. Vh. wrongly 140° 9′. — Minutes of lat. Vh. 20′ for the 40′ of the others. — Magnitude Vh. 4 for the 3 of the others (Pts. and S. 3 small).

7. The name and the numbers teem with errors; I do not know what star it is.

8. Minutes of lat. Vh. 15′ \AR{يه} (\AR{ٮه}) for the 45′ \AR{مه} of the others. — Magnitude as Hg., L., Pts. — In defining the star, the Arabic text that the Spanish translator had before him seems to have given \AR{الكرسي}, «of the seat», for \AR{الكاس}, «of the bowl». In Greek \Gr{τῶν μετὰ τὴν βάσιν τοῦ κρατῆρος δύο ὁ βόρειος}, «the northern of the two after the base of the Bowl» = L. and S.

\Nal{277}{\footnotesize\LTab{r>{\raggedright\arraybackslash}p{4.9cm}rrrrcll}{\emph{No.} & \emph{Description of the stars} & \multicolumn{2}{c}{\emph{Longitude}} & \multicolumn{2}{c}{\emph{Latitude}} & \emph{Direction} & \emph{Magnitude} &  \\
9 & The following of the three stars in the triangle. & 177° & 20′ & 31° & 20′ & s & 3 & \Gr{β} Hydrae \\
10 & The star after the Raven, near the tail of Hydra. & 191 & 10 & 13 & 40 & s & 4 [large] & \Gr{γ} \\
11 & The star in\PrMark{1} the end of the tail of Hydra. & 204 & 40 & 17 & 40 & s & 4 [large] & \Gr{π} \\
\multicolumn{9}{c}{\emph{Of the stars outside the figure:}} \\
12 & The star south of the head of Hydra. & 113 & 40 & 23 & 15 & s & 3 & Fl. 1 Crateris \\
13 & The one that follows the star placed in its neck, at a distance from it. & 142 & 10 & 16 & 0 & s & 3 &  \\
\multicolumn{9}{c}{\textbf{The Bowl} («el uaso»)} \\
1 & The star at the base of the Bowl, joined to Hydra. & 157 & 30 & 23 & 0 & s & 4 & \Gr{α} \\
2 & The southern of the two in the middle of the Bowl. & 163 & 40 & 19 & 30 & s & 4 & \Gr{β} \\
3 & The southern one on the circle of the mouth of the Bowl. & 168 & 10 & 18 & 30 & s & 4 [large] & \Gr{ζ} (Fl. 27) \\}}\PrText{1}{277}{See p. 275, note 1.}

9. Degrees of long. Vh. 174° \AR{قعد} for 177° \AR{قعر}. — Lat. L. 31° 40′. — Magnitude Vh. 4.

10. Magnitude after Hg. and Pts.; L. 4.

11. Degrees of long. Vh. 244° for the 204° of the others. — Magnitude after Hg. and Pts.; L. 4. — Baily, p. 69: «The description of this star would indicate it to be 49 \emph{Hydrae} \Gr{π}, but the position does not accord either in longitude or latitude».

12. Degrees of long. Vh. 153° \AR{قنج} for 113° \AR{قيج}.

13. Degrees of long. Vh. 1052°! — Degrees of lat. Vh. 56° \AR{نو} for 16° \AR{يو} (B., H., S. 16° 0′; L. 26° 0′; Hg., on the authority of one codex, 16° 20′). — Baily, p. 69: «This star cannot now be identified, as there is no star of any considerable magnitude that will accord with the description. The only one that approaches there to is 2 \emph{Sextantis}, and if we supposed the latitude to be 10° 10′ instead of 16° 0′ (\Gr{ι}\Over{\Gr{ϛ}} mistaken for \Gr{ι}\Over{\Gr{ϛ}}′) this ordinate would nearly correspond: but the longitude would still be discordant nearly 13°». Schjellerup: Fl. 15 Sextantis.

\textbf{The Bowl:}

3. Long. L. 191° 10′. — Magnitude as Hg. and Pts.; L. 4. — There follow the stars of the Bowl that survive in the Escorial codex as well.

\Nal{278}It remains for me to publish the \emph{supplement of short notes} on pp. 144–77, in which I give those variant readings of the \emph{Spanish version} and of \emph{Heiberg's Almagest} from which some use can be drawn.

\textbf{Ursa Minor:}

1. Name in Vh. right: «La estrella que es sobrel cabo de la cola de la ossa menor» (the star on the end of the tail of the Little Bear).

2. Long. in Vh. as in the codex.

3. Name in Vh. as in the codex («enel lado segundo», on the second side). — P. 144, note: the minutes of the long. in B., H., Hg. are 40′, not 30 (as printed).

4. Name in Vh. as in the codex; the degrees of the long. rightly 127°.

\textbf{Ursa Major:}

1. The numbers in Vh. as I accepted them.

7. Minutes of the long. in Vh. as in the codex; Hg. 20′.

9. Lat. in Vh. as I accepted it.

11. Vh. «la estrella meridional....» (the southern star....), as in the codex.

12 and 13. The numbers in Vh. as I accepted them.

19. Lat. in Vh. as I accepted it; Hg. too has the minutes 50′.

20. Lat. in Vh. as in the codex; Hg. 23° 0′. Al-Battānī's error is also in the Greek codex that Hg. calls B.

\textbf{Draco:}

1. Minutes of the long. in Vh. as I accepted them.

4. Lat. in Vh. as I accepted it.

8. Long. in Vh. as I accepted it.

\textbf{Cepheus:}

4. Vh. as the codex: «La mediana de las tres estrellas que son sobrel so coron» (the middle one of the three stars on his crown).

\textbf{Boötes:}

4. Name in Vh. as in the codex: «La estrella que es deyus [sic] so siniestro ombro» (the star under his left shoulder). — Minutes of the lat. 30′, as the codex, H., Hg.

5. Name in Vh. as in the codex: «La estrella que es en so diestro muslo. et en la cinta» (the star on his right thigh, and on the belt).

8. Long. in Vh. as I accepted it.

10. Name in Vh. right: «La meridional destas tres estrellas sobredichas» (the southern of these three aforesaid stars).

\textbf{Corona Borealis:}

1 and 2. The magnitudes as in Hg. too.

\textbf{Hercules:}

5, 6 and 7. The magnitudes as in Hg.

8. Long. in Hg. \emph{wrongly} 225° 50′. — Lat. in Hg. as I accepted it. — Magnitude in Hg. 3.

9. Degrees of the long. in Vh. as I accepted them.

10. Magnitude in Hg. as I accepted it.

11. Lat. in Hg. 60° 15′, but four codices in his edition have 64° 0′. — Magnitude as in Hg.

\textbf{Lyra:}

1. Name in Vh.: «La estrella luziente a quien dizen el buytre cayente» (the bright star that they call the falling vulture).

2 and 3. The magnitudes as in Hg.

4. Name in Vh. right: «La meridional de las dos estrellas las delantreras que son enesta figura» (the southern of the two foremost stars in this figure).

5. Name in Vh. right: «La meridional de las dos estrellas çagueras que son enesta figura» (the southern of the two hindmost stars in this figure). Magnitude as in Hg.

6. Name in Vh. right: «La primera estrella septentrional de las dos estrellas delantreras las sobredichas» (the first, northern star of the two aforesaid foremost stars).

7. Name in Vh. right: «La estrella septentrional de las dos estrellas çagueras las sobredichas» (the northern star of the two aforesaid hindmost stars).

\textbf{Cygnus:}

1. Long. in Vh. 283° 20′. — Lat. as also in two codices in Hg.; Hg. 49° 0′.

2. Magnitude in Vh. 3, as in the codex; Hg. 4 large.

4. Name in Vh.: «La estrella luziente que es en la cola de la gallina \emph{a quien dizen arridfi}» (the bright star in the tail of the hen, \emph{which they call arridfi}), i.e. \emph{al-ridf}.

6. Magnitude as in Hg.

8. Name in Vh. as in the codex («en cabo de la ala», at the end of the wing).

9. Magnitude as in Hg.

10. Long. in Vh. 335° 20′. — Magnitude as in Hg.

\Nal{279}\textbf{Cassiopeia:}

1. Magnitude in Hg. 4 large.

2. Long. in Vh. as I accepted it.

3. Magnitude in Hg. 4.

6. Magnitude as in Hg.

\textbf{Perseus:}

1. Magnitude in Vh. 3.

2 and 3. The magnitudes in Vh. as in the codex.

5. Magnitude in Hg. 4 large.

6. Name in Vh.: «La estrella que es en su cabeça \emph{a quien dizen la cabeça del gol}» (the star on his head, \emph{which they call the head of the ghoul}), i.e. \emph{raʾs al-ghūl}.

8. Long. as also in Vh. and Hg. — Magnitude in Hg. 3 large.

\textbf{Auriga:}

2. Name in Vh.: «La estrella que es en so siniestro ombro. a quien dizen \emph{alayoch}» (the star on his left shoulder, which they call \emph{alayoch}), i.e. \emph{al-ʿayyūq}.

5. Magnitude as in Hg.

\textbf{Ophiuchus:}

1. Lat. as also in Vh. and Hg. — Magnitude in Hg. 3.

2. Magnitude in Hg. 4 large, in Vh. 3.

4. Magnitude in Hg. 3.

6. Long. as in Vh. and Hg. — Magnitude in Hg. 3.

7. Direction in Vh. northern, in Hg. southern.

8. Magnitude in Hg. 3.

\textbf{Serpens:}

1. Long. as in Hg.; Vh. 255° 30′.

4. Lat. in Vh. as I accepted it.

6. Magnitude in Hg. 3.

7. Magnitude in Hg. 4.

\textbf{Sagitta:}

2. Lat. as in Vh. and Hg.

\textbf{Aquila:}

1. Long. in Vh. as I accepted it.

\textbf{Delphinus:}

3. Name in Vh. as in the codex: «La estrella meridional la aunadida que es en la linna del espinazo» (the southern, joined star on the line of the spine).

4. Minutes of the long. as in Vh.; Hg. 20′.

5. Minutes of the lat. as in Hg.; Vh. 5′.

\textbf{Equuleus:}

4. Minutes of the long. in Vh. 30′ \AR{ل}. — Lat. in Vh. as I accepted it.

\textbf{Pegasus:}

2. Name in Vh. as in the codex: «La estrella que es en su costado en somo dell espalda» (the star on its side, at the top of the back).

8. Degrees of the long. in Vh. 337° \AR{سلر}. — Magnitude as in Hg.

9, 10 and 11. Magnitude as in Hg.

\textbf{Andromeda:}

3. Name in Vh. as in the codex: «La estrella delantrera de las tres que son en su cabeça» (the foremost of the three stars on her head). — Degrees of the long. in Vh. 354° \AR{سند}.

\textbf{Triangulum:}

1 and 2. Long. in Vh. as I accepted it.

\textbf{Aries:}

6. Minutes of the long. in Vh. as in the codex; Hg. 50′.

7 and 8. Lat. in Vh. as I accepted it.

11. Minutes of the lat. as in Vh.; Hg. 30′.

13. Magnitude as in Hg.

14. Long. as in Vh.; Hg. 50′. — Lat. as in Vh.; Hg. 30′. — Magnitude in Hg. 3 large.

\textbf{Taurus:}

4. Long. in Vh. as I accepted it.

5. Minutes of the lat. in Vh. 7′ \AR{ز}, confirming my correction.

\Nal{280}8. Name in Vh. as in the codex: «La que es sobre so oio so’ so cuerno el meridional a quien dizen aldebaran» (the one over his eye, under his southern horn, which they call aldebaran).

9. Name in Vh. right: «La que es entre la estrella sobredicha et entrell oio meridional» (the one between the aforesaid star and the southern eye).

10. Long. as in Vh. and Hg. — Magnitude in Hg. 3 small.

13. Lat. as in Vh.; Hg. 0° 15′.

15. Lat. as in Vh. and Hg. — Magnitude in Vh. as I accepted it.

16. Lat. in Vh. as I accepted it. — Magnitude in Vh. 3. — According to Baily it is 19 Flamsteed.

17. Long. in Vh. as I accepted it; Hg. 43° 40′. — Magnitude in Vh. 3; but B., H., Hg., S. 5, after whom it should be corrected. — Baily: 23 Fl.

18. Lat. as in Vh. and Hg. — Magnitude in Vh. 3. — Baily: 27 Fl. (?).

19. Magnitude in Vh. 3.

\textbf{Gemini:}

1. Minutes of the lat. in Hg. 30′.

4. Long. in Vh. as I accepted it. — Magnitude as in Hg.

5, 6, 7. Long. in Vh. as I accepted it; in 7 the minutes in Hg. 25′.

8. Minutes of the long. in Vh. 7′ \AR{ز} (for 50′ \AR{ن}); Hg. 50′. — Lat. as in Vh. and Hg.

9. Minutes of the long. in Vh. 7′ \AR{ز} (for 50′ \AR{ن}); Hg. 50′. So nothing is to be changed.

10. Long. in Vh. as I accepted it. — Magnitude in Hg. 3.

\textbf{Cancer:}

1. Minutes of the lat. in Vh. as in the codex and L.; Hg. 20′.

2. Name in Vh. nearly as in the codex: «La septentrional de las dos que son entre la estrella nublosa. las que son enel quadrante» (the northern of the two between the cloudy star, those in the quadrilateral).

4. Magnitude in Hg. 4.

6. Direction in Vh. northern, as in the codex. — Magnitude in Hg. 4 large; Vh. 4.

7. Magnitude in Vh. as I accepted it.

8. The same error in Vh., which afterwards repeats the star no. 7.

\textbf{Leo:}

2. Minutes of the long. in Vh. as I accepted them.

3 and 4. In Vh. no. 4 precedes no. 3. The magnitude of no. 4 in Vh. as I accepted it.

6. Name in Vh.: «Cor de Leo a quien dizen el Real» (the Heart of the Lion, which they call the Royal one), which seems to confirm my correction. The Arabs call the star \emph{Qalb al-asad}, «the Heart of the Lion»; yet in the catalogues of stars derived from Ptolemy's \emph{al-malakī}, «the Royal one», also occurs, as in al-Ṣūfī, pp. 35, 152, 157; in the \emph{Libro de la ochaua espera et de sus XLVIII figuras} (Libros del saber de astronomia del Rey D. Alfonso X, vol. I), p. 69: «la ochena [estrella] es en el coraçon. et dizenle \emph{el real}» (the eighth [star] is in the heart, and they call it \emph{the royal one}), and p. 134: «et dízenle otrossí \emph{al-meliqui}. que quier dezir \emph{real}» (and they also call it \emph{al-meliqui}, which means \emph{royal}); and in Barhebraeus, \emph{Astron. Syriaca}, p. 116 of the text, 101 of the translation: «that bright one which is in its heart, of the first magnitude, is called \emph{royal} (\emph{malkāyā})». Gerard of Cremona, in translating the Almagest from the Arabic, seems to have read \AR{الملك} for \AR{الملكى}; for the Venice edition of 1515, f. 83, has: «the one that is on the heart and is called \emph{king}». — So the Arabs had read \Gr{βασιλικός}, «royal», instead of \Gr{βασιλίσκος}, «little king», as also appears from this passage of the \emph{Tetrabiblos} (book I, ch. 9) in the version of Ḥunayn ibn Isḥāq as corrected by Thābit, cod. Laurent., f. 202r: \AR{فاما الكوكب النيّر الذي في قلب الاسد الذي يسمى باسلقوس وتفسيره الملكي}.... «but the bright star which is in the heart of the Lion and is called \emph{bāsiliqūs}, whose interpretation is \emph{al-malakī} [= royal]....». Plato of Tivoli translates: «but the bright star placed in the heart of the lion, which they call the \emph{royal} one....»; the translation from the \emph{Spanish} (Venice 1519, f. 12v): «and the bright one which is in the heart of the lion, which is also called \emph{regal}....», to which the commentary of Haly Heben Rodan [ʿAlī ibn Riḍwān] adds: «This is the heart of the lion, to which the ancient sages gave the name royal, because it is closer to the zodiac than the other great fixed stars, and for this reason they placed it in the first magnitude, although it is certainly of the second magnitude»!

7. Magnitude in Hg. 6.

8. Long. and magnitude in Vh. as I accepted them.

9. Lat. in Vh. as I accepted it.

11. Lat. in Hg. 3° 12′.

12. Minutes of the lat. in Vh. 7′ \AR{ز}, which confirms my correction.

13. Minutes of the lat. in Vh. as in the codex; Hg. 10′.

16. Magnitude in Vh. 5; Hg. \Gr{ἀμαυρός}, «faint», but noting that three codices write \Gr{λαμπρ}[\Gr{ός}], «bright», above it.

17 and 18. Magnitude in Vh. 5.

\Nal{281}\textbf{Virgo:}

1. Long. as in Vh. and Hg.

2. Minutes of the lat. in Vh. as I accepted them.

4. Long. and magnitude in Vh. as I accepted them.

9. Name in Vh. as in the codex: «La septentrional que es son el cabo del diestro pie» (the northern one, under the end of the right foot).

10. Missing in Vh. — Long. as in Hg. — Lat. in Hg. 7° 10′, on the authority of one codex.

11. Long. in Vh. as I accepted it. — Minutes of the lat. in Hg. 10′. — Magnitude in Hg. 3 large.

12. Long. and direction in Vh. as I accepted them.

13. The direction is missing in Vh. — Long. in Vh. 188° 10′.

\textbf{Libra:}

3. Long. in Vh. as I accepted it. — Lat. in Vh. and Hg. 8° 50′.

5. Name in Vh. as in the codex: «La que sigue a esta estrella sobredicha» (the one that follows this aforesaid star).

\textbf{Scorpius:}

1. Minutes of the long. in Vh. 30′.

5. Long. in Vh. as I accepted it.

9. Name in Vh. as in the codex: «La estrella doblada septentrional. et es en la tercera sortija» (the northern double star, and it is in the third ring).

\textbf{Sagittarius:}

7. Minutes of the lat. as in Vh.; Hg. 30′. — Direction in Vh. northern. — Magnitude in Hg. 4.

9. Minutes of the long. in Vh. 30′. — Magnitude in Vh. 2; Hg. 3.

10. Magnitude in Vh. 3; Hg. 4 large.

12. Magnitude in Vh. 3; Hg. 2 small.

15. Long. in Vh. 247° 30′; Hg. 275° 0′, as B. and H. (the 274° in my notes on p. 163 is a slip of the compositor).

16. Name in Vh. as in the codex: «La estrella septentrional de las quatro que son en rayz de su cola a quien dizen rouiello del ballestrero» (the northern star of the four at the root of his tail, which they call the rouiello of the crossbowman). — Long. in Vh. as in the codex (274° 0′); the second line of my note on p. 163 should be corrected thus: «The long. of the codex is the one that, according to B., \emph{Hg.} and H., would belong to no. 15, \emph{if 275°} \AR{رعه} \emph{were restored for 274°} \AR{رعد} \emph{in the long.}». The last two lines of the same note should be \emph{deleted}.

\textbf{Capricornus:}

1. Name in Vh. («la delantrera...», the foremost...) as in the codex.

4. Lat. in Vh. as I accepted it.

11. Long. in Vh. as in the codex (309°); Hg. 306°.

12–14. The same confusion of the names in Vh. as in the codex.

18. Everything in Vh. as in the codex.

\textbf{Aquarius:}

1. Lat. in Vh. as I accepted it.

3. Name in Vh. as in the codex: «La estrella que sigue a las tres . .» (the star that follows the three . .).

8. Name in Vh. as in the codex: «La estrella que es en so diestro muslo» (the star on his right thigh).

9. Name in Vh. as in the codex: «La estrella septentrional de las tres que son en cabo de su cola» (the northern star of the three at the end of its tail).

12. Direction in Vh. northern.

15. Lat. as in Vh. and Hg.

16. The error of the lat. is also in Vh.

18. Lat. as in Vh. and Hg.

21. All that I said of the codex is also in Vh. — Magnitude in Hg., B., H. 4.

22. Minutes of the long. in Hg. 20′.

23. Long. and lat. in Vh. and Hg. as I accepted them.

24 and 25. Left out in Vh.

26. Direction in Vh. northern.

27. Long. and magnitude in Vh. as I accepted them.

28 and 29. Magnitude as in Hg.

\textbf{Pisces:}

1. Magnitude in Hg. 4.

2. Long. and magnitude in Vh. as I accepted them.

5. Lat. in Vh. 7° 32′.

6. Long. in Vh. 317° 10′ for 337° 10′ (\AR{سٮر} = \AR{سيز} for \AR{سلر}). — Magnitude in Vh. as I accepted it.

7. Left out in Vh.

\Nal{282}9. Name in Vh.: «La delantrera de las que son en su cola do es el filo el que es entre ambos los peçes» (the foremost of those in its tail, where the cord between the two fishes is).

10. Long. in Vh. as I accepted it. — Magnitude in Vh. 4 \AR{د} (for 6 \AR{و}).

12. Long. as in Vh. and Hg.

13. Lat. as in Vh.; Hg. 0° 10′.

14. The name in Vh. is only: «La septentrional de las dos estrellas» (the northern of the two stars). — Direction in Vh. as I accepted it.

15 and 16. Direction in Vh. as I accepted it.

18. Lat. as in Vh.; Hg. 1° 40′. — Direction in Vh. northern; Hg. southern.

23. Lat. as in Vh.; Hg. 13° 15′. — Magnitude in Vh. as I accepted it.

25. Magnitude in Vh. as I accepted it.

28. Vh. rightly puts before this star the heading «De la estrellas que son fuera de la figura de piscis» (of the stars outside the figure of the Fishes) (\emph{Almag.} \Gr{οἱ περὶ αὐτοὺς ἀμόρφωτοι}). — Name in Vh.: «La estrella que es cerca de piscis a quien dizen el quadrado» (the star near the Fishes which they call the square); \emph{Almag.} \Gr{τοῦ ὑπὸ τὸν ἡγούμενον ἰχϑὺν τετραπλεύρου τῶν βορείων β ὁ ἡγούμενος}.

\textbf{Cetus:}

1. Magnitude in Vh. as I accepted it.

5. Long. as in Vh.; Hg. 22° 20′.

9. Lat. as in Vh.; Hg. 15° 40′.

10. Long. in Vh. 357° (\AR{سنر}) 30′ (\AR{ل} for \AR{ى}).

11 and 12. Magnitude as in Hg.

13. Magnitude in Hg. 3.

\textbf{Orion:}

2. For «\emph{above} the right shoulder» read «\emph{on} the right shoulder».

4 and 5. Left out in Vh.

10. The name in Vh. is only: «La estrella nouena la que es a parte de meridie de las que son enel cuerpo» (the ninth star, the one towards the south of those in the body). — Magnitude as in Vh. and Hg.

12. Minutes of the lat. in Vh. as I accepted them.

13. Magnitude as in Vh. and Hg.

15. Minutes of the long. in Vh. as I accepted them. — Lat. in Vh. as I accepted it; Hg. minutes 20′.

16. Long. as in Vh. and Hg. — Minutes of the lat. as in Vh. and Hg.

18. Long. as in Vh. and Hg.

19. Magnitude in Hg. 4 large.

21. Magnitude as in Hg.

\textbf{Eridanus:}

1. Lat. in Vh. as I accepted it. — Magnitude as in Hg.

2. Long. as in Vh. and Hg.

3. Name in Vh. as in the codex: «La estrella que sigue a las quatro que son en la linna» (the star that follows the four on the line). — Lat. as in Vh. and Hg.

7. Lat. as in Vh. and Hg.

9. Name in Vh.: «La estrella septentrional la que es en la partida delantrera de las quatro que uienen en par» (the northern star, the one in the forward part of the four that come in pairs); for the codex's \AR{في الجوزا} the translator read \AR{في الجوز}.

11. Name in Vh.: «La çaguera de las dos estrellas que son una cerca de otra» (the hindmost of the two stars that are close to each other); \emph{Almag.} \Gr{τῶν ἐφεξῆς μετὰ τὴν καμπὴν δύο ὁ ἑπόμενος}.

12. Minutes of the lat. as in Vh. and Hg.

13. Degrees of the lat. in Vh. 43° (\AR{مج}); Hg. 50° 20′.

\textbf{Lepus:}

1. Wrongly in Vh. too: «... en su costado» (on its side). — Minutes of the long. in Vh. 50′, as in Hg., L. and S.

3. The same confusion in Vh.

6. Long. in Vh. as I accepted it.

7. Long. in Hg. 66° 0′.

\textbf{Canis Major:}

1. Long. in Vh. as I accepted it.

3. Name in Vh.: «La estrella que es en su boca a quien dizen alabor» (the star in its mouth which they call alabor), i.e. \emph{al-shiʿrā al-ʿabūr} (another name of Sirius).

5. Magnitude as in Hg.

7. Degrees of the long. in Vh. as I accepted them.

8. Magnitude in Vh. 3; Hg. 3 small.

\Nal{283}\textbf{Canis Minor:}

1. Name in Vh.: «La estrella que es en so pescueço \emph{a quien dizen almarzan}» (the star on its neck, \emph{which they call almarzan}), i.e. \emph{al-mirzam}.

2. Name in Vh.: «La estrella luziente que es en su goliella \emph{a quien dizen algumayza}» (the bright star on its collar, \emph{which they call algumayza}), i.e. \emph{al-ghumayṣāʾ} (another name of that star). — Minutes of the long. as in Vh. and Hg.

\textbf{Crater:}

2. Long. in Vh. as I accepted it. — Magnitude in Hg. 4 small.

3. Long. as in Vh. and Hg. — Lat. in Vh. 11° 30′, as in the codex and Hg. (on the authority of one codex). — Magnitude in Vh. as I accepted it.

\textbf{Corvus:}

1. Degrees of the long. in Vh. 174° (\AR{قعد}).

2. Degrees of the long. in Vh. 178°.

4. Minutes of the long. in Vh. 7′ \AR{ز}, confirming my correction.

\textbf{Centaurus:}

1–4. The magnitudes as in Hg.

4. Name in Vh. right: «... et es la que finco [\AR{الباقي}] de las quatro sobredichas» (... and it is the one that remained [\AR{الباقي}] of the four aforesaid).

6. Long. in Vh. as I accepted it.

10 and 13. Magnitude as in Hg.

15. Lat. in Hg. wrongly 33° 0′.

17. Long. in Vh. as I accepted it.

22 (wrongly 20 in the notes on p. 174). Vh. too: «... a quien dizen pie del cauallo» (... which they call the foot of the horse). — Long. in Hg. 229° 30′. In the note on p. 174, 19° 30′ should be put twice for 9° 30′, and likewise 14° 10′ for 4° 10′.

25. Vh. too: «la sesena ..» (the sixth ..); in the note on p. 174 read \Gr{ὀπισϑόποδα}. — Magnitude in Hg. 4.

26. Magnitude in Hg. 2.

\textbf{Lupus:}

1. Name as in Vh. and Hg.

4. Latitude in Hg. 11° 50′. — Magnitude as in Hg.

6. Magnitude as in Hg.

\textbf{Ara:}

2. Long. as in Hg.

4. Lat. in Hg. 34° 15′.

5. Name in Vh.: «La primera meridional la que es en su fondon» (the first southern one, the one at its bottom). — Long. as in Hg. — Degrees of the lat. in Vh. 24° \AR{كد} (for 25° \AR{كه}).

\textbf{Corona Australis:}

1. In the name Hg. follows the wrong reading \Gr{ἐκτός}.

5. Long. in Hg. 268° 0′.

7 and 8. Lat. as in Hg.

\textbf{Piscis Austrinus:}

1. The same error in Vh.

3. In the notes on p. 176, 3 is an error for 4.

5. Magnitude as in Hg. (4 large).

8. Magnitude in Vh. as I accepted it.

9. Lat. in Vh. as I accepted it.

14. Long. in Vh. as I accepted it.

15. Lat. in Hg. 21° 10′. — Magnitude in Vh. as I accepted it.

\textbf{Excursus on the red color of some stars.} — In the Greek copies of the \emph{Almagest} six stars are called \Gr{ὑπόκιῤῥος}, a word usually rendered «reddish», which denotes a color between yellow and red, or also what the Germans call \emph{hellgelb}. These stars are:

{\small\LTab{lll}{Arcturus (\Gr{α} Bootis) & Pollux (\Gr{β} Geminorum) & Betelgeuze (\Gr{α} Orionis) \\
Aldebaran (\Gr{α} Tauri) & Antares (\Gr{α} Scorpii) & Sirius (\Gr{α} Canis Majoris). \\}}

But in the \emph{Arabic tradition} there is no lack of discrepancies, as will appear from the following survey, which comprises the Latin version of Gerard of Cremona published by P. \Nal{284}Liechtenstein (from the Arabic version of al-Ḥajjāj ibn Yūsuf ibn Maṭar), the Arabic recension of the Almagest by Naṣīr al-dīn al-Ṭūsī, the text of al-Battānī, the Arabic catalogue of al-Ṣūfī (who in defining the stars mostly follows the version of al-Ḥajjāj) and the Persian catalogue of Ulugh Beg\PrNote{1}{284}{Edited and translated into Latin in vol. I, pp. 1–151, of the work \emph{Syntagma dissertationum quas olim auctor doctissimus Thomas Hyde S. T. P. separatim edidit. Accesserunt nonnulla ejusdem opuscula hactenus inedita ...... Omnia diligenter recognita a Gregorio Sharpe LL. D.}, Oxford 1767 (2 vols. in 4to). Baily gave the catalogue after this edition on pp. 79–125, leaving out the Persian text. — The first edition is entitled: \emph{Tabulae longitudinis et latitudinis Stellarum fixarum ex observatione Ulug Beighi; ex tribus invicem collatis Mss. Persicis iamprimum luce ac Latio donavit et commentariis illustravit Th. Hyde. Accesserunt Mohammedis Tizini Tabulae declinationum et rectarum ascensionum}, Oxford 1665. But the later edition is to be preferred; for it was made from a copy of the first corrected by Hyde's own hand.}. For \Gr{α} Scorpii and \Gr{α} Orionis I can, moreover, add an Arabic version \emph{different} from al-Ḥajjāj's (in the codex of the British Museum no. 390), on the authority of E. B. Knobel\PrNote{2}{284}{\emph{Note on the Descriptions of two Stars in Ptolemy's Catalogue} (Monthly Notices of the R. Astron. Society, vol. XLV, 1885, pp. 145–51), pp. 147–48. Knobel himself reported the Arabic texts again in \emph{Note on an obscure arabic word in ms. of Ptolemy, Al-Sufi and other derivative arabic mss.} (Actes du onzième Congrès international des Orientalistes [Paris 1897], Troisième section, Paris 1899, pp. 35–37). — The \emph{other} Arabic version, which Knobel cites from a codex of the Bodleian Library, is the recension of the Almagest made by Naṣīr al-dīn al-Ṭūsī.}.

\emph{Arcturus}, \Gr{α} Bootis:

Ptolemy: \Gr{ὁ μεταξὺ τῶν μηρῶν ὁ καλούμενος ἀρκτοῦρος ὑπόκιῤῥος}.

Liechtenstein: «the one between the two hips, and it is the one called ascimech aremeah, and it is named \emph{audiens}»\PrNote{3}{284}{«\emph{Et nominatur audiens}» (and it is named \emph{audiens}, «hearing»), unless it is a silly gloss of the copyists, seems to have arisen from the Greek \Gr{ὑπόκιῤῥος} (written in abbreviation and hence wrongly read as \Gr{ὑπακουός} or \Gr{ὑπακούων}).}.

Naṣīr al-dīn, f. 79r: \AR{الذي بين الفخذين ويسمّى السماك الرامح} «the one between the two thighs, and it is called \emph{al-simāk al-rāmiḥ}».

Al-Battānī II, 147: «\emph{al-simāk al-rāmiḥ}, which is between the two thighs of the demon, outside the figure».

Al-Ṣūfī, p. 69: «l'étoile qui se trouve entre les cuisses, nommée al-simâk al-râmih» (the star between the thighs, named al-simāk al-rāmiḥ).

Ulugh Beg, pp. 22–23: \AR{آنك در ميان دو فخذ صورت است} — \AR{سماك الرامح} «the one between the two thighs of the figure. — [Called] Simāk al-rāmiḥ».

\emph{Aldebaran}, \Gr{α} Tauri:

Ptolemy: \Gr{ὁ λαμπρὸς τῶν ὑάδων ἐπὶ τοῦ νοτίου ὀφϑαλμοῦ ὑπόκιῤῥος}.

Liechtenstein: «the bright one that draws towards the air (\emph{trahit ad aerem}), very clear, and the fifth of the figure aldebaran; and it is as if waxen (\emph{ut cerea})»\PrNote{4}{284}{All five Hyades are often called \emph{al-dabarān} by the Arabs. — «\emph{Et est ut cerea}» is no doubt a gloss taken from another Arabic version of the Almagest and found by Gerard in his copy. See what I shall say of the word \Gr{ὑπόκιῤῥος} in the Arabic Almagest of the British Museum. — But from what corruption of the word \AR{الخوصي} the rendering «\emph{ad aerem}», which also occurs at Pollux, arose, I do not understand.}.

Naṣīr al-dīn, f. 83v: \AR{النيّر الذي يضرب الى الخوصي وهو العين الجنوبيّة ويسمّى الدبران} «the bright one that tends to \AR{الخوصى}, and it is the southern eye, and it is called \emph{al-dabarān}».

Al-Battānī II, 156: «Aldebaran, which is in the eye and under the southern horn».

Al-Ṣūfī, p. 138: «la brillante qui tire sur le rouge \AR{يضرب الى الخوصى} (rougeâtre), et qui appartient à la figure du \emph{dâl}, dans l'oeil méridional, nommée \emph{al-dabarân}» (the bright one that tends to red [...] (reddish), and that belongs to the figure of the \emph{dāl}, in the southern eye, named \emph{al-dabarān}).

Ulugh Beg, pp. 62–63: \AR{آن روشن وبزرك كه بسرخى ميزند از صورت دال كه بر چشم جنوبيست} — \AR{عين الثور} «that bright and great one which tends to redness, of the figure of [the letter] \emph{dāl}, and it is in the southern eye. — [Called] the Eye of the Bull».

\Nal{285}\emph{Pollux}, \Gr{β} Geminorum:

Ptolemy: \Gr{ὁ ἐπὶ τῆς κεφαλῆς τοῦ ἑπομένου διδύμου ὑπόκιῤῥος}.

Liechtenstein: «the one that draws towards the air (\emph{trahit ad aerem}), and it is the one on the head of the Twins, and it is waxen (\emph{cerea})»\PrNote{1}{285}{«\emph{Et est cerea}», a gloss as at Aldebaran.}.

Naṣīr al-dīn, f. 84r: \AR{الذي يضرب الى الخوصى وهو على راس التوأم التالي} «the one that tends to \AR{الخوصى}, and it is on the head of the following Twin».

Al-Battānī II, 157: «the one on the head of the hinder Twin».

Al-Ṣūfī, p. 147: «celle qui tire sur le rouge et qui est dans la tête du jumeau postérieur» (the one that tends to red and is in the head of the hinder twin).

Ulugh Beg, pp. 68–69: \AR{آنك بسرخى ميزند وبر سر توءم تالى است} — \AR{راس التوءم المؤخر} «the one that tends to redness and is on the head of the following Twin. — [Called] the Head of the hinder Twin».

\emph{Antares}, \Gr{α} Scorpii:

Ptolemy: \Gr{ὁ μέσος αὐτῶν καὶ ὑπόκιῤῥος καλούμενος ἀντάρης}.

Liechtenstein: «the middle one of them, which tends to rapine (\emph{ad rapinam})\PrNote{2}{285}{«Rapinam» can hardly be thought a corruption of «rubedinem», for it also occurs at Betelgeuze, where, according to Knobel, the reading of the edition is confirmed by three codices. Perhaps Gerard had found \AR{الحرص} \emph{al-ḥirṣ}, «greed, cupidity», in his Arabic copy for \AR{الخوصي}. — I think it hardly likely, as Knobel says on p. 150: «It is not an improbable suggestion that Gerard of Cremona found in his MS. the same untranslatable word which I have found in the MSS. quoted [i.e. \AR{الخوصي} with its variant readings]; and one case being the principal star of \emph{Scorpio}, ‘the accursed constellation and the baleful source of war and discord’, and the other, the principal star of \emph{Orion} who was held tho ‘portend tempests and misfortune’, he translated it by the word ‘rapine’, having the \emph{astrological} significance of these constellations and of these particular star».}, which is called the heart of the scorpion».

Version of the British Museum: \AR{الكوكب الاوسط منها وهو قاب العقرب وهو شمعي ويسمّى بالرومي انطرس} «the middle star of them, and it is the Heart of the Scorpion and waxen [in color]; it is called Antares in Greek».

Naṣīr al-dīn, fol. 85v: \AR{الوسط منها الذي يضرب الى الخوصى وهو قلب العقرب ويقال له انطريس} (codex \AR{انطرنس}) \AR{وفي نسخة خِلْقَة المرّيخ}\PrNote{3}{285}{Codex \AR{خلڡه المرٮح}. Clearly an interpretation of the name \Gr{Ἀντάρης}; see the Glossary under the word.} «the middle one of them, which tends to \AR{الخوصى}, and it is the Heart of the Scorpion; it is [also] called Antares, and in one copy \emph{khilqat al-mirrīkh} [i.e. the Nature of Mars]».

Al-Battānī II, 161: «the Heart of the Scorpion, the middle one of them, red».

Al-Ṣūfī, p. 174: «leur mitoyenne qui tire sur le rouge (\AR{يضرب الى الخوصى}), nommée le coeur du Scorpion» (the middle one of them, which tends to red [...], named the heart of the Scorpion).

Ulugh Beg, pp. 86–87: \AR{اوسط همان سه كه بزرك وسرخ است} — \AR{قلب العقرب} «the middle one of those three, which is great and red. — [Called] the Heart of the Scorpion».

\emph{Betelgeuze}, \Gr{α} Orionis:

Ptolemy: \Gr{ὁ ἐπὶ τοῦ δεξιοῦ ὤμου λαμπρὸς ὑπόκιῤῥος}.

Liechtenstein: «the bright one on the right shoulder, and it tends to rapine (\emph{ad rapinam})\PrNote{4}{285}{See note 2.} <because it approaches the earth in the shoulder of Orion>»\PrNote{5}{285}{Knobel rightly points out, p. 145, that the abbreviation q (with the r-shaped sign of the scribes) of Liechtenstein's edition is to be read \emph{quia}, not \emph{quae} as in Baily [or \emph{quum} as in Schiaparelli, \emph{Rubra Canicula}, p. 7]; and also (p. 146) that the words within the signs < > are a later \emph{addition} by some reader, for they are missing in all three codices of Gerard's version (one of about 1300, another of about 1387, the third of the fifteenth century) that he collated himself. Of this addition he writes on p. 150: «And, as has been suggested to me by Dr. Garnett, Liechtenstein's addition of ‘quia appropinquat ad terram in humero Orionis’, was a continuation of the astrological idea erroneously started by the mistranslation by Gerard of Cremona of \AR{الحوصي}, or one of the words given above» (see my note 2 above).}.

\Nal{286}Version of the British Museum: \AR{الكوكب المضيء الشمعي الذي على المنكب الايمن} «the shining star, waxen [in color], which is on the right shoulder».

Naṣīr al-dīn, f. 88v: \AR{النير الذي على المنكب الايمن وهو يضرب الى الخوصى} «the bright one on the right shoulder, and it tends to \AR{الخوصى}».

Al-Battānī II, 168: «the bright one on the right shoulder, and it is called \emph{mankib al-jawzāʾ}».

Al-Ṣūfī, p. 209: «la brillante qui est sur l'épaule droite et qui tire sur le rouge (\AR{يضرب الى الخوصى})» (the bright one on the right shoulder, which tends to red).

Ulugh Beg, pp. 112–13: \AR{كوكب زوشن كه بر منكب ايمن است وبا مرخى ميزند} — \AR{منكب الجوزا} — \AR{يد الجوزا اليمنى} «a bright star which is on the right shoulder and tends to redness. — [Called] the Shoulder of Orion, the right hand of Orion».

\emph{Sirius}, \Gr{α} Canis Majoris:

Ptolemy: \Gr{ὁ ἐν τῷ στόματι λαμπρότατος καλούμενος κύων καὶ ὑπόκιῤῥος}.

Liechtenstein: «the one in the mouth, at the extreme of light, and it is called the dog, and it is asehere aliemeni alahabor».

Naṣīr al-dīn, f. 89v: \AR{الذي في الفم وهو في غاية الضياء ويقال له الكلب ويضرب الى الخوصى وهو الشعرى اليمانيّة والعبور} «the one in the mouth, in the highest [degree] of brightness; it is called the Dog, tends to \AR{الخوصى}, and is \emph{al-shiʿrā al-yamāniyya} and \emph{al-ʿabūr}».

Al-Battānī II, 171: «the bright one in the mouth of the Dog, and it is called \emph{al-shiʿrā al-yamāniyya}» (Vh. \emph{al-ʿabūr}; see p. 282).

Al-Ṣūfī, p. 221: «l'étoile qui est sur la bouche, très-brillante (\AR{هو في غاية الضياء}), nommée le Chien ou \emph{al-schira al-jamanija} ou \emph{al-abúr}» (the star on the mouth, very bright, named the Dog, or al-shiʿrā al-yamāniyya, or al-ʿabūr).

Ulugh Beg, pp. 122–23: \AR{آنك بر دهن است واو در غايت روشنى است واورا كاب وشعرا عبور خوانند} — \AR{الشعرى اليمانيّة} «the one on the mouth, in the highest [degree] of brightness, which they call the Dog and \emph{shiʿrā ʿabūr}. — \emph{Al-shiʿrā al-yamāniyya}».

A few things must be said of the word \AR{الخوصى}, which denotes the color towards which the stars tend in the version of the Almagest made by al-Ḥajjāj and in those who mostly follow this version (al-Ṣūfī, Naṣīr al-dīn); Ulugh Beg rendered it in Persian \AR{سُرْخى}, «redness», and Gerard of Cremona (relying on faulty readings) rendered it in Latin twice by «air» and twice by «rapine». The word is corrupted in many ways in the codices: \AR{الخوصى}, \AR{الحوصى}, \AR{الحوض}, \AR{الحرض}; but the more frequent and more probable reading is the one that Schjellerup and I have accepted. The Arabic dictionaries do not know it at all, and no one answered Knobel (\emph{Note on an obscure arabic word} etc.) when he publicly asked scholars about its meaning. Schjellerup translated «rouge» by mere conjecture, which he afterwards set out in his very short paper \emph{On Al-Sūfi and Ptolemy's Catalogues}, Monthly Notices of the R. Astron. Society, vol. XLV, 1885, pp. 465–66; but Knobel showed well enough, in a short note added to that paper on p. 466, that it is idle and to be rejected. If in so great a perplexity one may put forward a new conjecture, I think it not impossible that \AR{الخوصي} (\emph{al-khūṣī}) should be taken as a relative adjective, derived from \AR{خوص} (\emph{khūṣ}), «the branches of the date palm»; it would then denote the color of these branches, above all in their lower part near the trunk, when they begin to dry, namely a yellow tending to red (and often nearly red), which fits the Greek \Gr{ὑπόκιῤῥος} very well. Such relative adjectives, derived from plants or from other things, are not infrequent for denoting colors, as \AR{أُرْجُوَانيّ}, \AR{بَنَفْسَجيّ}, \AR{دُرِّيّ}, \AR{زَعْفَرَانيّ}, \AR{زَيْتُونِيّ}, \AR{سَمَاوِيّ}, \AR{سِنْجَابِيّ}, \AR{شَمَعِيّ} (which occurs in the other version of the Almagest), \AR{فُسْتُقِيّ}, \AR{قِرْمِزيّ}, \AR{لَازُوَرْدِيّ}, \AR{وَرْدِيّ}, etc., some of which are missing in the \emph{dictionaries} but have been collected by Dozy and by Fleischer in their Supplements. — The other version of the Almagest, preserved in no. 390 of the British Museum, renders \Gr{ὑπόκιῤῥος} by \AR{شمعي} (\emph{shamaʿī}), «waxen [in color]», that is, like wax not yet purified, whose color is yellow.

\Nal{287}From what has just been said it is clear that only \emph{four stars} are marked with the epithet \Gr{ὑπόκιῤῥος} in the \emph{Arabic} tradition of the Almagest, that is, in the version of al-Ḥajjāj (and in Gerard of Cremona's Latin), in the other version, no. 390 of the British Museum, in al-Ṣūfī's catalogue and in Ulugh Beg's Persian catalogue; that this epithet is rendered \emph{shamaʿī}, «waxen», in no. 390 of the British Museum, «inclining to redness (\emph{surkhī})» by Ulugh Beg, and «tending to \AR{الخوصى}» by the rest; and that these four stars are \emph{Aldebaran, Pollux, Antares} and \emph{Betelgeuze}. — Naṣīr al-dīn alone adds \emph{Sirius} to them. — \emph{Arcturus} is counted among the red stars by al-Ṣūfī alone, not, however, in the catalogue, p. 69, but in his general description of the constellation of Boötes (p. 65), in which he explains and corrects Ptolemy on the strength of his own observations\PrNote{1}{287}{Likewise, not in the catalogue but in the general descriptions, he calls Algol, or \Gr{β} Persei (p. 87), and \Gr{α} Hydrae (p. 233) \emph{red} (\emph{aḥmar}) from his own observation.}. In the copies of the Almagest from which the Arabic versions flowed the epithet \Gr{ὑπόκιῤῥος} does not seem to have been missing at Arcturus, but to have been so corrupted that it was wrongly explained by the Arabs; see p. 284, note 3, and what I shall say below of Barhebraeus.

Al-Battānī calls only \emph{Antares} «red» (\emph{aḥmar}); for \emph{Aldebaran} (as I pointed out in the notes on p. 156, no. 8 of Taurus) he found \Gr{ὑπόκιῤῥος} wrongly read and interpreted in the version of the Almagest; for the other stars he has nothing, or at least the archetype of al-Battānī's work, from which the Escorial codex and the Spanish version\PrNote{2}{287}{Which, apparently for lack of space, does not add the adjective «red» even to \emph{Antares}.} flow, had nothing.

The old Arabic tradition is also followed by Sulaymān ibn Aḥmad al-Fishtālī in his treatise on the mural quadrant, finished in the month of Shaʿbān 1188 H (October 1774) and entitled \emph{Bughyat dhawī l-raghabāt fī sharḥ ʿawīṣ risālat al-Māridīnī fī l-rubʿ al-mujayyab min al-mīqāt}\PrNote{3}{287}{Printed in the margin of Muḥammad ibn ʿAlī al-Aghzāwī, \emph{Itḥāf al-mubāshir li-naẓm Ibn ʿĀshir}, Fez 1317 H.}; near its end, pp. 91–111, he briefly describes the constellations and the stars that are marked on astrolabes\PrNote{4}{287}{He gives the right ascensions and declinations of the stars as [Riḍwān Efendī ibn ʿAbd Allāh] had fixed them [for the city of Cairo] for the year 1090 H (which began on 11 Feb. 1679) [in the book] \emph{al-Jawhara al-lāmiʿa wa-l-natīja al-jāmiʿa}.}. He leaves out \emph{Pollux}, which is neglected on astrolabes; he says nothing of the color of \emph{Algol} (p. 99), of \emph{Sirius} (pp. 101–02) or of \Gr{α} \emph{Hydrae} (p. 104); he calls «red» (\emph{aḥmar}) \emph{Betelgeuze} (p. 105), \emph{Arcturus} (p. 110), \emph{Aldebaran} (p. 98) and \emph{Antares} (p. 111), of which he writes thus: «Al-Bīrūnī relates in [the book] \emph{al-Tafhīm} that the Heart of the Scorpion is a star of a turbid red color, which the astronomers call the Nature of Mars (\emph{ṭabīʿat al-Mirrīkh})» \AR{قال البيروني في التفهيم قلب العقرب كوكب احمر مضطرب يسمّيه المنجمون طبيعة المريخ}.

Barhebraeus, writing in 1279, knew very little Greek or none at all\PrNote{5}{287}{See p. 288, note 2, and J. Horovitz, \emph{Spuren griechischer Mimen im Orient}, Berlin 1905, p. 59.}, but had at hand books translated from the Greek into Syriac and Arabic that have not come down to us; in the eighth chapter of the first part of his Syriac Astronomy he describes summarily the constellations and their principal stars. To \emph{Aldebaran} (p. 115 of the text, 100 of the translation) and to \emph{Pollux} (ibid.) he gives no color; but he calls \emph{Antares} (p. 116 of the text, 102 of the translation) and \emph{Betelgeuze} (p. 118 of the text, 103 of the translation) \emph{sūmāqā} \RtoL{\Wd{SY}{ܣܘܡܩܐ}}, «red»\PrNote{6}{287}{In Nau's edition and translation the epithet seems to be given not to Betelgeuze but to the star Rigel (\Gr{α} Orionis); but a small transposition is enough to restore the truth.}\footnote{In Nallino's note Rigel is called \Gr{α} Orionis; Rigel is \Gr{β} Orionis, Betelgeuze \Gr{α}.}. Strangely, however, he describes the other two thus: «That bright one which is of the first magnitude and is called \emph{arqṭūrūs ūpīqūrūs}, that is, the guardian of the north» \RtoL{\Wd{SY}{ܢܨܝܚܐ} \Wd{SY}{ܗܰܘ} \Wd{SY}{ܕܡܢ} \Wd{SY}{ܪܒܘܬܐ} \Wd{SY}{ܩܕܡܝܬܐ} \Wd{SY}{ܡܬܩܕܐ} \Wd{SY}{ܐܪܩܛܘܪܘܣ} \Wd{SY}{ܐܘܦܝܩܘܪܘܣ} \Wd{SY}{ܐܘܟܝܬ} \Wd{SY}{ܢܳܛܪ} \Wd{SY}{ܓܪܒܝܐ}} (p. 111 of the text, 96 of the translation); — «That bright one which is in its mouth, which is \emph{sīryūn}, of the first magnitude, specially surnamed \emph{dog} (\emph{kalbā}) and \emph{ūpqrūs}\PrNote{7}{287}{Nau's translation should be corrected.}, because it rises from the east after Orion and is thought of as barking after him\PrNote{8}{287}{The true Syriac name of Sirius is \emph{kalbā d-gabbārā} \RtoL{\Wd{SY}{ܟܠܒܐ} \Wd{SY}{ܕܓܢ̄ܒܪܐ}}, «the Dog of Orion».}; \Nal{288}it is also called \emph{sīryūn arabīqūn} (\Gr{σείριος ἀραβικός})\PrNote{1}{288}{It seems to be a Greek rendering of the Arabic name \emph{al-shiʿrā al-yamāniyya}, i.e. Yemenite Sirius (or Sirius of al-Yaman, Arabia Felix).}, because it sets in the region of Arabia» \RtoL{\Wd{SY}{ܘܗܰܘ} \Wd{SY}{ܢܨܝܚܐ} \Wd{SY}{ܕܒܦܘܡܗ} \Wd{SY}{ܕܗܘܝܘ} \Wd{SY}{ܣܝܪܝܘܢ} \Wd{SY}{ܡܢ} \Wd{SY}{ܪܒܘܬܐ} \Wd{SY}{ܩܕܡܝܬܐ} \Wd{SY}{ܕܝܠܢܐܝܬ} \Wd{SY}{ܟܠܒܐ} \Wd{SY}{ܘܐܘܦܩܪܘܣ} \Wd{SY}{ܡܬܟܰܢܐ}}. \RtoL{\Wd{SY}{ܒܗܳܝ} \Wd{SY}{ܕܒܬܪ} \Wd{SY}{ܓܢܒܪܐ} \Wd{SY}{ܣܳܠܩ} \Wd{SY}{ܡܢ} \Wd{SY}{ܡܕܢܚܐ}}. \RtoL{\Wd{SY}{ܘܐܝܟ} \Wd{SY}{ܗܰܘ} \Wd{SY}{ܕܢܳܒܰܚ} \Wd{SY}{ܒܬܪܗ} \Wd{SY}{ܡܬܗܓܓ}}. \RtoL{\Wd{SY}{ܘܣܝܪܝܘܢ} \Wd{SY}{ܐܪܒܝܩܘܢ} \Wd{SY}{ܬܘܒ} \Wd{SY}{ܡܬܩܪܐ}}. \RtoL{\Wd{SY}{ܒܗܳܝ} \Wd{SY}{ܕܒܦܢܝܬ} \Wd{SY}{ܐܪܒܝܐ} \Wd{SY}{ܥܳܪܒ}} (p. 118 of the text, 103–104 of the translation). In describing the constellations Barhebraeus seems to have used \emph{celestial globes} and the \emph{Almagest}; the latter he probably had at hand translated into Arabic or Syriac\PrNote{2}{288}{Nau, p. VII of the preface to the translation: «notre auteur n'a pas utilisé directement le texte grec, car les mots grecs qu'il cite dans son texte sont, la plupart du temps, trop déformés, pour que nous puissions admettre qu'il les a transcrits lui-même» (our author did not use the Greek text directly, for the Greek words he cites in his text are, most of the time, too deformed for us to be able to admit that he transcribed them himself). — He often quotes much of the Almagest word for word.}, and, unless I am mistaken, in a copy transcribed from another in whose margin some reader had noted the Greek names of the stars, following Greek or Syriac texts. If so, it is very easy to understand how that reader, deceived by Ptolemy's ambiguous description of \emph{Arcturus} (\Gr{ὁ καλούμενος ἀρκτοῦρος ὑπόκιῤῥος}) and of \emph{Sirius} (\Gr{καλούμενος κύων καὶ ὑπόκιῤῥος}), could have taken the word \Gr{ὑπόκιῤῥος}, which is left out in the Arabic Almagests\PrNote{3}{288}{Certainly left out for \emph{Sirius}, perhaps misunderstood for \emph{Arcturus}, as I pointed out above, p. 284, note 3.}, for a proper name of these two stars.

The question of the ancient color of \emph{Sirius}, which is now white, is of great importance in celestial physics. The Arabic tradition of the Almagest is by no means to be despised here. In the preface to al-Ṣūfī, p. 25, Schjellerup, comparing some passages of Greek and Latin writers and relying above all on al-Ṣūfī's silence, conjectured that the older Arab translators found nothing in the catalogue of the Almagest about the color of Sirius\PrNote{4}{288}{But he is in error when he states: «Al-Battani .... ne rapporte, dans son ouvrage: De numero stellarum, que cinq étoiles rougeâtres, tandis que l'Almageste grec nous en présente six» (al-Battānī .... reports in his work De numero stellarum only five reddish stars, whereas the Greek Almagest gives us six). No doubt he had in mind the passage of vol. I, p. 126, l. 5, where, as already in the Almagest, five \emph{nebulous} stars are said to be in the sky (Plato: «and five cloudy ones, which are likened to clouds»); he confused the nebulous with the reddish ones.}, and concluded: «il faut vraisemblablement lire dans l'Almageste \Gr{Ὁ ἐν τῷ στόματι λαμπρότατος καλούμενος κύων καὶ σείριος} (au lieu \Gr{καὶ ὑπόκιῤῥος} d'après Halma [et Heiberg]), conformément aux désignations que donne Ptolémée aux autres étoiles brillantes qui portent un nom propre, comme \Gr{α} Bootis (\Gr{ἀρκτοῦρος}), \Gr{α} Leonis (\Gr{βασιλίσκος}), \Gr{α} Scorpii (\Gr{ἀντάρης}), etc.» (one should probably read in the Almagest \Gr{Ὁ ἐν τῷ στόματι λαμπρότατος καλούμενος κύων καὶ σείριος} (instead of \Gr{καὶ ὑπόκιῤῥος}, according to Halma [and Heiberg]), in accordance with the designations that Ptolemy gives to the other bright stars that bear a proper name, such as \Gr{α} Bootis (\Gr{ἀρκτοῦρος}), \Gr{α} Leonis (\Gr{βασιλίσκος}), \Gr{α} Scorpii (\Gr{ἀντάρης}), etc.).

Schiaparelli treated the matter with admirable learning in \emph{Rubra Canicula: considerazioni sulla mutazione di colore che si dice avvenuta in Sirio} (37 pp., from the Atti dell'I. R. Accademia di Scienze, Lettere ed Arti degli Agiati, series III, vol. II, fasc. 2, Rovereto 1896), and again in \emph{Rubra Canicula: nuove considerazioni circa la mutazione di colore} etc. (24 pp.; from the Atti dell'I. R. Accademia, series III, vol. III, fasc. 1, Rovereto 1897), in which second paper he strongly attacks and refutes the contrary conclusions of the astronomer T. J. J. See\PrNote{5}{288}{\emph{History of the color of Sirius} (Astronomy and Astrophysics, vol. XI, Northfield 1892, pp. 269–74 and 372–86).}. He shows most fully that the names of Sirius which at first sight may seem to denote a red color of the star in some ancient writers are to be interpreted otherwise; as for Ptolemy's catalogue, he points out that the authority of the Greek editions is somewhat weakened by the old Arabic tradition of the Almagest preserved in al-Ṣūfī and by the Latin version of Gerard of Cremona, so that it becomes certain that several Greek codices of the Almagest known to the Arabs did not give the name \Gr{ὑπόκιῤῥος} to Sirius. So of Schjellerup's conjecture (\Gr{καὶ σείριος} for \Gr{ὑπόκιῤῥος}) he judges thus, on p. 13 of the first paper: «Simili correzioni ipotetiche sono sempre pericolose: nel presente caso tuttavia, dopo vedute le ragioni sopra addotte, la proposta dello Schjellerup potrà sembrare non solo ingegnosa ma anche abbastanza probabile» (such hypothetical corrections are always dangerous; in the present case, however, after the reasons given above, Schjellerup's proposal may seem not only ingenious but also fairly probable). The Oriental texts I cited above confirm very well what Schjellerup and Schiaparelli said of the older Arabic tradition. —

\Nal{289}Moreover, Schiaparelli cites two passages of the \emph{Tetrabiblos}, pp. 10–12 of the first paper, which also seem to show that Ptolemy did not ascribe a red color to Sirius. The first passage is of such a kind that a comparison of many codices would be useful to remove all doubt; it is the ninth chapter (the seventh in the Latin edition of Frankfurt) of book I, which deals with the powers of the fixed stars and mentions the colors of some stars. According to both Greek editions, that of Nuremberg of 1535 and that of Basel of 1553, and also according to Hephaestion of Thebes, who about AD 380 copied this chapter of the Tetrabiblos into his astrology (\Gr{περὶ καταρχῶν}), \emph{Aldebaran, Antares} and \emph{Arcturus} are marked with the word \Gr{ὑπόκιῤῥος}, but nothing is said of the color of Sirius. Nor is it otherwise in the \emph{Arabic} Tetrabiblos translated by Ḥunayn ibn Isḥāq and corrected by Thābit ibn Qurra, cod. Laurent. Orient. 352, where only those three are called red: f. 203v: \AR{فمزاج النير منها الذي يميل لونه الى الحمرة الناصعة وهو الدبران} «and the temperament of the bright one of them [in the head of the Bull], whose color inclines to pure redness, and it is \emph{Aldebaran}»\PrNote{1}{289}{Plato of Tivoli, translating the Tetrabiblos from this Arabic text of Ḥunayn ibn Isḥāq, renders it thus: «but of the stars on the head of the bull the brighter bears the likeness of a clear redness, and is called aldebaran». — The \emph{Latin version from the Spanish}, made from the same Arabic text and joined with the commentary of ʿAlī ibn Riḍwān (ed. Venice 1519, f. 12v): «and of those on the head of the bull, the temperament of the bright one among them, whose color tends towards fine vermilion [sic], which is aldebaran».}; f. 201r: \AR{واما الثلثة التي في فمها الذي} (codex \AR{التي}) \AR{الاوسط منها نير ولونه مائل الى الحمرة الناصعة ويقال له قاب العقرب} «the middle one of the three in its mouth, bright, whose color inclines to pure redness, which is called the \emph{Heart of the Scorpion}»\PrNote{2}{289}{Plato: «Of the three in its mouth, too, the middle one, which is the brightest and of a little of this redness, and it is called the heart of the scorpion». — The version \emph{from the Spanish} (f. 13r): «...... having a color tending to fine vermilion».}; f. 199r: \AR{واما الكوكب النير الذي يميل لونه الى الحمرة ويسمى السماك الرامح} (codex \AR{الشمال}) «but the bright star whose color inclines to redness, which is called \emph{al-Simāk al-rāmiḥ}»\PrNote{3}{289}{Plato: «The bright star, having a red color, which is called azimech ariamech». — The version \emph{from the Spanish} (f. 13v): «And the bright one whose color tends to vermilion, which is called azimeth colanza» (the Spanish translator had rightly rendered \emph{al-rāmiḥ}, «the lance-bearer», by «con lanza», which the Latin translator took for the Arabic name!).}.

\setcounter{footnote}{0}\NHead{T31}{On pp. 178–186: the positions of the principal fixed stars in the year 1211 Dhū l-Qarnayn}{On pp. 178\9040\023186: the positions of the principal fixed stars in the year 1211 Dh\81\153 l-Qarnayn}

They are mentioned in vol. I, p. 126, ch. LI; the Arabic text is in vol. III, pp. 275–79.

In the headings of the single pages the codex always has the year 1251 \AR{ارنا} instead of 1211 \AR{اريا}; and the same error already occurred in the codex in ch. LI\PrNote{4}{289}{Where Plato, or his editor, wrongly repeats the number 1191, mentioned several times before.}. The Spanish version (ff. 92r–93v) rightly has: «Los logares de las estrellas fixas enell anno de mill. et .CC. et .XI. de los annos de alexandre al logar do son las horas de so dia mayor .XIIII. horas et .XXVIII. menudos» (the places of the fixed stars in the year 1211 of the years of Alexander, at the place where the hours of its longest day are 14 hours and 28 minutes)\PrNote{5}{289}{That is, for the latitude 36° 0′ of the city of al-Raqqa, as is at once gathered from the table of vol. II, p. 59, and from the headings of vol. II, pp. 68 and 71.}. The addition of the Spanish version («at the place whose longest day comprises 14\textsuperscript{\itshape h} 28\textsuperscript{\itshape m}») is apt; for the last five columns hold for a single terrestrial latitude, as the author had pointed out in vol. I, p. 126.

The \emph{epoch of this table} is to be taken as 1 Ādhār 1211 Dhū l-Qarnayn, that is, 1 March 900, for the epochs of the tables are referred to the beginning of the fictitious year, on which see vol. II, p. 227. The year 1251 of the codex (whose 1 Ādhār is 1 March 930\footnote{So the print; 1 Ādhār 1251 is 1 March 940, forty years after 1 March 900.}) appears improbable from the very fact that we know al-Battānī died in the year 317 H = 13 Feb. 929 – 1 Feb. 930. Nor should what Ibn al-Qifṭī relates (see vol. I, p. VIII) be neglected, that part of the observations mentioned in the astronomical work belong to the year 267 H and part to the year 287; \Nal{290}for no doubt Ibn al-Qifṭī, or rather his source, had in mind the epochs of the two catalogues of fixed stars, and the year 267 H begins on 11 Āb 1191, or 11 August 880, five months and some days after the epoch of the first catalogue, while the year 287 H = 6 Kānūn II 1211 – 24 Kānūn I 1212 (or 6 January – 24 December 900) seems to indicate the epoch of the other, with which we are now dealing. — An inspection of the tables confirms these conjectures and establishes the epoch 1 Ādhār 1211 Dhū l-Qarnayn with full certainty.

For convenience I have added in the left margin the \emph{numbering} of the stars, which is missing in the codex and in the Spanish version. — The \emph{magnitudes}, given in the right margin, are missing in the Spanish version; in the Escorial codex they are noted in the margin of the table only for the first 44 stars. To what I pointed out on p. 183, note 1, the following must be added. As appears from the Arabic text, vol. III, pp. 275–79, this catalogue occupies four pages in the codex, each always headed by a title: f. 237v, which comprises the first 24 stars, «The positions of the fixed stars \emph{of the first magnitude} in the year ......», although nos. 16–24 are of the second magnitude; f. 238r, which comprises stars 25–44, belonging partly to the second and partly to the third order of magnitude, «The positions ...... of the fixed stars \emph{of the second magnitude} ......»; ff. 238v and 239r, which contain stars mostly of the second magnitude, once of the first, rarely of the third and very rarely of the fourth, «The positions ..... of the fixed stars \emph{of the third magnitude} ......». So there is no order of magnitudes in the listing of the stars; and the titles, which do not at all answer to the truth and are almost certainly interpolated, I judged should be left out in the translation. I restored the magnitudes after the catalogue for the year 1191 Dhū l-Qarnayn; from which it follows that sixteen stars of the first magnitude are listed here\PrNote{1}{290}{Nos. 1–15, 70; but no. 9 is wrongly said to be of the first magnitude, for it is of the fifth, as I already noted at the other catalogue (p. 163, no. 13).}, forty of the second\PrNote{2}{290}{Nos. 16–26, 28, 29, 31, 32, 34–36, 38, 39, 42, 45–47, 55–69, 71.}, eight of the third\PrNote{3}{290}{Nos. 27, 33, 37, 43, 44, 48, 50, 51.}, four of the fourth\PrNote{4}{290}{Nos. 40, 72, 74, 75.}, four nebulous\PrNote{5}{290}{Nos. 30, 41, 49, 54.}, two faint\PrNote{6}{290}{Nos. 52, 53.} and one of uncertain magnitude (no. 73). Ptolemy's starry sky lists 15 of the first, 45 of the second, 208 of the third, 474 of the fourth, 5 nebulous and 9 faint ones.

The names \emph{Head of Apollo} and \emph{Head of Hercules}, by which stars nos. 38 and 39 are designated\PrNote{7}{290}{For them the Spanish version has «la que es en la cabeza de Geminis el delantrero» (the one on the head of the preceding Twin) (no. 38) and «la que es en la otra cabeça» (the one on the other head) (no. 39). In this catalogue the Spanish translator seems to have put other names better known to him in place of the more obscure names of the Arabic text; so he calls no. 13 \emph{Alabor} (\emph{al-ʿabūr}) and no. 14 \emph{Lagumeyza} (\emph{al-ghumayṣāʾ}). Elsewhere he follows wrong readings, as I shall say below.}, occur neither in the other catalogue, nor in the \emph{Almagest}, nor in the Arab astronomers edited so far; yet they were not unknown to the Arabs, for Ptolemy uses them in the \emph{Tetrabiblos}, I, 9 (= I, 7 of the Frankfurt version): \Gr{τῶν δὲ ἐν ταῖς κεφαλαῖς δύο λαμπρῶν ὁ μὲν ἐν τῇ προηγουμένῃ τῷ τοῦ Ἑρμοῦ, καλεῖται δὲ καὶ Ἀπόλλωνος}· \Gr{ὁ δὲ ἐν τῇ ἑπομένῃ τῷ τοῦ Ἄρεως, καλεῖται δὲ καὶ Ἡρακλέους}, «of the two bright ones in the heads, the one in the preceding head [has an effect like] that of Mercury and is also called [the head] of Apollo; the one in the following head [an effect like] that of Mars, and is also called [the head] of Hercules». The \emph{Arabic} version of the Tetrabiblos, ff. 203r–202v: \AR{واما الكوكبان النيران اللذان في الراسين فان قوة احدهما وهو المتقدم مثل قوة كوكب عطارد ويقال لهذا الكوكب افالن واما الكوكب المتاخر منهما فمزاجه شبيه بمزاج المريخ ويقال لهذا الكوكب تلاوس} (read \AR{ايرقلاوس}); which is rendered thus in the Latin version from the \emph{Spanish} (ed. 1519, f. 12v): «and of the two great stars that are in the two heads, the power of the preceding one of them is such as that of mercury, and these stars are called [read: this star is called] in Greek \emph{affalon} [\emph{afālon}]: this is the foot of the twin\PrNote{8}{290}{«This is the foot of the twin» is a \emph{gloss} of the Spanish translator; it is missing in the Arabic text and in Plato's version.}. And the other star\PrNote{9}{290}{He read \AR{الاخر}, «the other», for \AR{المتاخر}, «the following, the hinder».} of these two has a temperament like that of mars and is called in Greek \emph{hercides} [read hercules]: this is the hand of the twin\PrNote{10}{290}{A \emph{gloss}, as above.}». \Nal{291}Plato, translating this passage of the Tetrabiblos, writes \emph{auellar} (or rather \emph{anellar}, reading \AR{انالر} for \AR{افالن}) and \emph{abracaleus} (\AR{ابرقلاوس} for \AR{ايرقلاوس}, \emph{īraqlāwus}). — The Arabs also knew these names from the writings of Teucer translated into Arabic; but in the Greek fragments of Teucer in Fr. Boll, \emph{Sphaera, neue griechische Texte und Untersuchungen zur Geschichte der Sternbilder}, Leipzig 1903, pp. 17, 43–44, 128, they are so interchanged that Apollo designates the following Twin and Hercules the preceding one. They belong to the astrological tradition, not to the true astronomical one; they are already in Varro (see Boll, pp. 122–26, 128).

These amounts are given in six columns of numbers:

{\small\LTab{l>{\raggedright\arraybackslash}p{12.8cm}}{I. & The declination \Gr{δ} of the star. \\
II. & The meridian altitude \emph{h} of the star. \\
III. & The semidiurnal arc \emph{P} of the star, for the northern latitude 36° of the city of al-Raqqa. \\
IV. & The longitude \emph{A} of the point of the ecliptic that culminates at the same time as the star, for lat. 36°. \\
V. & The longitude \emph{B} of the point of the ecliptic that rises at the same time as the star, for lat. 36°. \\
VI. & The longitude \emph{C} of the point of the ecliptic that sets at the same time as the star, for lat. 36°. \\}}

How these amounts are computed al-Battānī taught in vol. I in their places. Formulas more convenient for \emph{logarithmic} computation are set out for the first four amounts in all books on spherical astronomy. Let \Gr{λ} be the longitude of the star, \Gr{β} its latitude, \Gr{α} its right ascension, \emph{m} the ascensional difference, \Gr{φ} the latitude of the given city and \Gr{ε} the obliquity of the ecliptic; then, an auxiliary amount N being taken such that $\tan N = \dfrac{\tan\beta}{\sin\lambda}$, we shall have:

\LDisp{}{$\displaystyle \tan\alpha = \dfrac{\tan\lambda\cos(N + \varepsilon)}{\cos N}$}

\LDisp{}{$\displaystyle \text{(col. I)} \qquad \tan\delta = \sin\alpha\tan(N + \varepsilon)$}

\LDisp{}{$\displaystyle \text{(col. II)} \qquad h = \text{complem. } \varphi \pm \delta = 54^\circ \pm \delta$}

\LDisp{}{$\displaystyle \sin m = \tan\delta\tan\varphi$}

\LDisp{}{$\displaystyle \text{(col. III)} \qquad P = 90^\circ \pm m$}

\LDisp{}{$\displaystyle \text{(col. IV)} \qquad \tan A = \dfrac{\tan\alpha}{\cos\varepsilon}\,.$}

The following formulas, which Schiaparelli proposed to me, serve for computing the other two columns. Let MZN be the meridian, MEN the eastern horizon, P the north pole, EE′ the celestial equator, E the east point, KK′ the ecliptic, {♈} the point of the vernal equinox and S the rising star; the point K of the ecliptic that rises with the star is sought, that is, the arc {♈}K, which is derived from the consideration of the triangle {♈}EK, in which the side {♈}E and the two angles adjacent to it are known. For, when the arcs {♈}P, EP, SP of great circles are drawn, the measure of the arc {♈}E will be the angle {♈}PE = {♈}PS − EPS = \Gr{α} − \emph{m} = \Gr{ω} for stars whose declination is \emph{northern}\PrNote{1}{291}{If the declination is \emph{southern}, \Gr{ω} = \Gr{α} + \emph{m} must be taken.}. The angle at {♈} = \Gr{ε} = 23° 35′; the angle at E = arc E′PN = 90° + \Gr{φ} = 90° + 36°; so if we call \emph{B} the arc sought, {♈}K, and \emph{c} the arc EK (the rising amplitude of the point K), then, using the \emph{analogies} called \emph{Napier's}, we shall find

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=1pt,line join=round,line cap=round,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (0,17);
\coordinate (M) at (66,568);
\coordinate (N) at (892,550);
\coordinate (Z) at (474,145);
\coordinate (Ep) at (200,252);
\coordinate (Kp) at (138,322);
\coordinate (P) at (745,246);
\coordinate (V) at (347,487);
\coordinate (E) at (480,606);
\coordinate (K) at (630,598);
\coordinate (S) at (800,572);
\draw plot[smooth] coordinates {(M) (67,520) (73,480) (83,440) (98,400) (116,360) (Kp) (156,300) (174,280) (Ep) (242,220)
  (272,200) (312,180) (367,160) (420,150) (Z) (530,149) (588,160) (644,180) (684,200) (716,220) (P) (783,280) (816,320)
  (840,360) (860,400) (874,440) (884,480) (889,520) (N)};
\draw plot[smooth] coordinates {(M) (100,576) (150,585) (200,593) (250,598) (300,603) (350,606) (400,608) (450,608) (E)
  (550,606) (600,602) (K) (675,594) (725,587) (775,578) (S) (850,563) (N)};
\draw plot[smooth] coordinates {(Ep) (212,280) (232,320) (255,360) (282,400) (310,440) (326,460) (V) (380,520) (424,560)
  (E)};
\draw plot[smooth] coordinates {(Kp) (155,340) (200,380) (250,420) (305,460) (V) (410,520) (454,540) (506,560) (562,580)
  (K)};
\draw plot[smooth] coordinates {(V) (365,460) (396,420) (434,380) (482,340) (548,300) (650,260) (700,250) (P)};
\draw (P) -- (E);
\draw plot[smooth] coordinates {(P) (754,260) (770,300) (784,340) (794,380) (801,420) (804,460) (805,480) (804,520)
  (802,540) (S)};
\fill (Z) circle[radius=5];
\foreach \a in {0,60,120} \draw[line width=0.8pt] (S) ++(\a:9) -- ++(\a+180:18);
\node at (472,103) {Z};
\node at (198,205) {E\rlap{$'$}};
\node at (787,215) {P};
\node at (88,305) {K\rlap{$'$}};
\node[font=\normalsize] at (318,510) {♈};
\node at (50,610) {M};
\node at (477,648) {E};
\node at (650,635) {K};
\node at (797,625) {S};
\node at (916,580) {N};
\end{tikzpicture}}

\LDisp{}{$\displaystyle \tan\tfrac12(B + c) = \tan\tfrac12\omega\,\dfrac{\cos\frac12(90^\circ + \varphi - \varepsilon)}{\cos\frac12(90^\circ + \varphi + \varepsilon)} = \tan\tfrac12\omega\,\dfrac{\cos 51^\circ\,12.5'}{\cos 74^\circ\,47.5'}$}

\LDisp{}{$\displaystyle \tan\tfrac12(B - c) = \tan\tfrac12\omega\,\dfrac{\sin\frac12(90^\circ + \varphi - \varepsilon)}{\sin\frac12(90^\circ + \varphi + \varepsilon)} = \tan\tfrac12\omega\,\dfrac{\sin 51^\circ\,12.5'}{\sin 74^\circ\,47.5'}\,;$}

\Nal{292}whence $x = \tfrac12(B + c)$, $y = \tfrac12(B - c)$, $B = x + y$, $c = x - y$. Clearly only the amount \Gr{ω} varies from star to star.

If \emph{C} is sought, that is, the point of the ecliptic with which the star \emph{sets}, then \Gr{ω} = \Gr{α} + \emph{m} for stars with a \emph{northern} declination and \Gr{ω} = \Gr{α} − \emph{m} for stars of \emph{southern} declination; and in the formulas the fractional factor becomes the divisor of that $\tan\tfrac12\omega$.

Schiaparelli undertook the enormous labor of healing, as far as possible, the countless errors of the codex by many trials; it is worth reporting his general observations here.

\textbf{[}Very strangely, the \emph{codex} very often gives numbers of minutes ending in a zero (0), above all in the last three columns. Considering stars nos. 15–75, the minutes of those three columns end in 0 sixty-five times in the \emph{codex} and in the other nine figures a hundred times; the minutes of the culmination of the stars of the Bears (nos. 17–24) end six times in 0 and twice in the other figures. This seems to have arisen from the copyists' carelessness in writing the units, since there is no reason why numbers derived from others by trigonometric computation should so often end in 0.

Many other errors occur, and very gross ones. If there were no error in this table, the longitudes of the stars derived from its numbers would always differ by one and the same amount from the longitudes of the catalogue for 1191 Dhū l-Qarnayn, namely by the amount of the precession in the given interval of time. But a few examples will show how many quite incredible discrepancies occur; deriving the longitudes of thirty stars from the numbers of columns I (declination) and IV (culmination) as they stand in the \emph{codex}, one finds these differences from the longitudes of the catalogue of 1191:

{\footnotesize\LTab{rlcrrlcr}{no. 1. & \Gr{α} Bootis & + & 74.5′ & no. 29. & Head of the Demon & − & 23.5′ \\
2. & \Gr{α} Lyrae & + & 17.2 & 30. & Hilt of the sword & − & 60.3 \\
3. & \Gr{α} Aurigae & + & 9.4 & 32. & \Gr{α} Aquilae & + & 16.5 \\
4. & \Gr{α} Tauri & + & 11.8 & 34. & Wing of Pegasus & + & 32.6 \\
5. & \Gr{α} Leonis & + & 17.2 & 37. & Beginning of the neck of the Serpent & + & 34.0 \\
7. & \Gr{α} Piscis austr. & + & 97.2 & 38. & Head of the preceding Twin & + & 18.0 \\
10. & \Gr{α} Orionis & + & 86.8 & 39. & Head of the following Twin & − & 58.3 \\
11. & \Gr{β} Orionis & + & 222.5 & 41. & Nebula of Cancer & + & 20.4 \\
12. & \Gr{ϑ} Eridani & + & 96.7 & 45. & Southern scale of Libra & + & 8.7 \\
13. & Sirius & + & 26.0 & 47. & Heart of the Scorpion & − & 143.8 \\
14. & Procyon & + & 17.0 & 51. & Point of the Arrow & + & 46.3 \\
22. & Ursa Major, 1st of the tail & + & 70.8 & 55. & Left shoulder of Orion & + & 17.0 \\
23. & Ursa Major, 2nd of the tail & + & 217.0 & 56. & Belt of Orion, 1st & + & 18.9 \\
26. & Tail of the Swan & − & 38.2 & 57. & Belt of Orion, 2nd & + & 19.4 \\
28. & Side of Perseus & − & 30.6 & 58. & Belt of Orion, 3rd & + & 21.3 \\}}

Yet of these very thirty stars, ten show a discrepancy of about +18′ from the catalogue for 1191:

{\footnotesize\LTab{rlcrrlcr}{no. 2. & \Gr{α} Lyrae & + & 17.2′ & no. 55. & Left shoulder of Orion & + & 17.0′ \\
5. & \Gr{α} Leonis & + & 17.2 & 56. & Belt of Orion, 1st & + & 18.9 \\
14. & Procyon & + & 17.0 & 57. & Belt of Orion, 2nd & + & 19.4 \\
32. & \Gr{α} Aquilae & + & 16.5 & 58. & Belt of Orion, 3rd & + & 21.3 \\
38. & Head of the preceding Twin & + & 18.0 &  &  &  &  \\
41. & Nebula of Cancer & + & 20.4 &  & Mean & + & 18.29′ \\}}

\Nal{293}According to al-Battānī's precession of one degree in 66 solar years, this increase of 18.29′ answers to 20.12 years, which is the interval of time between the epochs of the two catalogues, that is, between 1191 and 1211 Dhū l-Qarnayn. So the great discrepancies of the other stars may be regarded as having arisen from the errors of the scribes.

Of the six amounts that this table gives, two (III and IV) can be taken as fundamental, for from them, combined with the terrestrial latitude 36° and the obliquity of the ecliptic 23° 35′, all the others are derived. III alone suffices to determine I and II, by which it is itself determined; V and VI are computed by means of III and IV. So, having made by different methods and on different hypotheses the computations by which those amounts are derived from one another, I could mostly recognize and heal the faulty numbers. Very few stars are free of error; some are vitiated in three or four places. When the labor was finished I found the following:

\emph{a}) When the corrections are made\PrNote{1}{293}{To the numbers that could be thought vitiated by an easy corruption of similar letters.}, the amounts III, IV, V, VI mostly agree with one another; for from given III and IV the given V and VI are always derived either exactly or very nearly. Small disagreements sometimes occur, above all when the minutes end in a zero (0), which I said above should be ascribed to the copyists' arbitrariness.

\emph{b}) The amounts I, II, III mostly fit one another, at least very nearly. Sometimes, however (about once in five stars), I and II agree with each other but differ from III by some minutes; nor can the error be ascribed to the amount III (the semidiurnal arc), since this, though differing from I and II, always fits the amounts V and VI very well. So there is then an inner discrepancy: I and II agree with each other, and so do III, IV, V, VI; but I, II disagree with III. To obtain a general agreement one would have to change I, II (which nearly always fit each other) in a quite arbitrary way, not by a simple exchange of similar Arabic letters.

\emph{c}) The fundamental amounts III, IV depend on the position of the star in longitude and latitude; so I had thought that they could all be derived by computation from the positions of al-Battānī's catalogue reduced to one of the epochs 1191, 1211, 1251, etc. Dhū l-Qarnayn. I spent much of my labor in vain; for only for about half of the stars is the amount IV found exactly or nearly enough from the positions of the catalogue reduced to the year 1211 Dhū l-Qarnayn. In the other stars there is often a notable discrepancy, whose cause I do not know. — The amount III, however, \emph{always} disagrees with the one derived from the catalogue reduced to any single epoch; and I, II too \emph{always} differ from the catalogue, whether they fit the amount III or not. — So this table rests on \emph{at least two series of elements of different origin}.

\emph{d}) Perhaps in the year 1211 al-Battānī observed the declinations of these stars with instruments, and from the amounts so obtained computed the columns I, II, III of the table. But since he did not have the right ascensions\PrNote{2}{293}{Since our clocks were then lacking, they could not be obtained by direct observation.} needed for computing IV, perhaps he wished to derive column IV from the positions of the catalogue reduced to the year 1211; if so, the facts set out above would be partly understood, as would the choice of the epoch 1211 instead of 1191\PrNote{3}{293}{He could also prefer the later epoch for this reason, that the amounts of this table, since they vary unequally in the course of time, are of no use for celestial computations after a few years.}. But why he did this for only half of the stars, and from where he took the numbers for the other half, I do not know; just as I do not understand the cause of the discrepancies that sometimes occur between III and I, II (which I mentioned under \emph{b}). Nor can the suspicion be removed altogether that that \emph{later and unskilled hand}, whose traces we find elsewhere, tried to correct or supply numbers corrupted or left out in the archetype of this table with the help of the elements of other books. \Nal{294}It is certain that this whole table was made with no little carelessness. Errors of computation quite certainly occur, as is noted at nos. 30, 34, 36, 40, 43, 47, 59, 67, 68, 70. All the numbers of star no. 73 fit one another very well; yet the star exists neither in the catalogue nor in the sky. Some have a wrong name: nos. 16, 43, 44, 70. Of the eight stars of the Bears, two (nos. 17, 18) have a declination greater than 90°, which nevertheless fits the meridian altitude\PrNote{1}{294}{But perhaps errors of the copyists.}; and in these eight stars the degrees of culmination nearly all teem with gross errors, which cannot be corrected, since the comparison with columns III, V, VI is necessarily lacking. Add what was said on p. 290 about the inept order and choice of the stars. — Schiaparelli.\textbf{]}

The \emph{Spanish version} of this table (see pp. 289 and 290, note 7) is of no use for restoring the genuine text, since it has almost all the errors with which the Escorial codex teems and adds others arising from the corruption of the Arabic script. I shall list a few things worth noting:

No. 7. — \emph{P} 63° 50′, as accepted; \emph{B} 307° 45′, whose minutes (45′ \AR{مه} for 15′ \AR{ٮه} = \AR{يه}) confirm the correction.

No. 10. — \emph{B} 89° 45′, as accepted.

No. 16. — The name as in the codex: \emph{el pie de cantoryz} (sic) (the foot of the Centaur).

No. 17. — Minutes of \emph{h} 57′ \AR{نز} instead of the codex's 17′ \AR{يز} (both numbers uncertain).

No. 18. — Minutes of \emph{A} 14′ for the codex's 24′ (both uncertain).

No. 21. — \emph{A} 168° 15′ \AR{قصح ٮه} for 178° 35′ \AR{قعح له} (uncertain).

No. 22. — Degrees of \emph{A} 178° for the codex's 168° (uncertain).

No. 24. — Minutes of \emph{A} 20′.

No. 25. — \emph{P} 116° 38′, confirming Schiaparelli's conjecture very well.

No. 32. — A wrong name: \emph{el buytre cayente} («the falling vulture», that is, \Gr{α} Lyrae).

No. 33. — A wrong name: \emph{la que es en la cabeça de cantoriz} (sic), «the one on the head of the Centaur».

No. 36. — Minutes of \emph{A} 18′, as accepted.

No. 37. — A wrong name: \emph{el oio de la sierpe}, «the eye of the serpent»; the translator read \AR{عين}, «eye», for \AR{عنق}, «neck», a confusion easier in the Maghribi script than in the eastern Arabic one (naskhī).

Nos. 38 and 39. — On the names see p. 290, note 7. — In no. 38 the minutes of \emph{P} 57′, as accepted.

No. 40. — The degrees of \emph{B} rightly 39° (in the note on p. 182, no. 40, read 59° and 39° for 59′ and 39′).

No. 43. — The name as in the codex: \emph{la cabeça del podiente} (the head of the mighty one).

No. 44. — The name as in the codex: \emph{Alhadip}.

No. 46. — The minutes of \emph{h} rightly 17′.

No. 49. — The degrees of \emph{P} rightly 58°.

No. 50. — The minutes of \emph{h} 14′, as accepted.

No. 52. — A wrong name: \emph{la que es en la boca del ballestrero}, «the one in the mouth of the Archer».

No. 53. — A shortened name: \emph{la una de las dos tenebrosas} (the one of the two dark ones). — The minutes of \emph{A} rightly 14′.

No. 54. — The degrees of \emph{B} rightly 84°.

No. 56. — The minutes of \emph{P} rightly 11′.

No. 58. — The minutes of \emph{C} rightly 33′.

No. 64. — The name as in the codex: \emph{la que es en son su pecho de la naue} (the one in the breast of the ship).

No. 65. — The degrees of \emph{A} rightly 122°.

No. 69. — The degrees of \Gr{δ} 56°.

No. 71. — The minutes of \emph{B} rightly 30′; the degrees of \emph{C} cannot be read.

\setcounter{footnote}{0}\NHead{T32}{\Nal{295}On p. 187: the increments of the mean motions for computing the revolutions of the years}{On p. 187: the increments of the mean motions for computing the revolutions of the years}

The table is mentioned in vol. I, p. 129 (ch. LIII) and p. 148 (appendix E); it is not to be separated from the small table on the left side of p. 188 of this vol. II.

By «whole years» (\emph{sinūn tāmma}) he means not the Roman, or Julian, years of the calendar but the \emph{tropical} years, which according to al-Battānī's observations comprise 365\textsuperscript{\itshape d} 5\textsuperscript{\itshape h} 46\textsuperscript{\itshape m} 24\textsuperscript{\itshape s}. The name «of the Romans» seems to me an inept interpolation.

The small table of p. 188 gives the angle that the sun completes with its daily motion about the earth in a tropical year beyond 365 whole daily revolutions, that is, the revolution of the sphere in those 5\textsuperscript{\itshape h} 46\textsuperscript{\itshape m} 24\textsuperscript{\itshape s} by which the tropical year exceeds 365 whole days. These 5\textsuperscript{\itshape h} 46\textsuperscript{\itshape m} 24\textsuperscript{\itshape s}, converted into degrees («times of ascensions»), make 86° 36′, which are found written under year 1. So the small table serves to compute the amount of the daily motion for any number of tropical years.

What the revolutions of the years are I have explained in vol. I, pp. 304–05; the author explains the use of the tables well enough in vol. I, p. 148.

The last five numbers of Jupiter are wrong in the codex and in the Spanish version (Vh.); for the copyist, after writing the correct amount 212° 33′, again put 182° 11′ (corrupted into 142° 15′) and the following numbers, leaving out the last two, 334° 0′ and 4° 22′, because the table had no room for them, as will be clear from the following survey:

{\small\LTab{rrlrr}{\multicolumn{3}{c}{\emph{Numbers of the codex and Vh.}} & \multicolumn{2}{c}{\emph{Corrected numbers}} \\
182° & 51′ & (\AR{نا} for \AR{يا} 11′) & 182° & 11′ \\
212 & 33 &  & 212 & 33 \\
142 & 15 & (\AR{قمب يه} for \AR{قفب يا} 182° 11′) & 242 & 55 \\
217 & 33 & (\AR{رير} for \AR{ريب} 212°; Vh. 214°) & 273 & 17 \\
242 & 55 & (Vh. 15′, that is, \AR{يه} for \AR{نه}) & 303 & 38 \\
273 & 17 & (Vh. 40′, that is, \AR{م} for \AR{ٮر} = \AR{يز}) & 334 & 0 \\
63 & 38 & (\AR{صج} for \AR{سج} 303°) & 4 & 22 \\}}

\setcounter{footnote}{0}\NHead{T33}{On p. 188: the altitudes and directions of the hours}{On p. 188: the altitudes and directions of the hours}

I dealt with the small table on the left side in the note on the preceding page; it remains for me to speak of the two small tables on the right side, which are mentioned in vol. I, p. 138, ch. LVI (and see I, 135, note 1).

Absurdly, the common heading of both small tables is corrupted thus in the codex: \AR{جداول ساعات تحاويل هذه السنين}, «tables of the hours of the revolutions of these years»; it is missing in the Spanish version, which gives only the lower small table.

Both serve to draw the two ends of the hour lines on a horizontal sundial, that is, to compute the point M and the point L of each \emph{seasonal} hour according to the figure of vol. I, p. 137; these points are determined by the length of the shadow of the gnomon and by the azimuth of the shadow at the moments when the single \emph{seasonal} hours I, II, III ..... XII begin on the days of the winter solstice or of the summer solstice. So first one must compute for each solstice the semidiurnal arc of the sun, a sixth of which makes a seasonal hour, and derive the hour angles answering to the single hours (from sunrise to sunset).

\Nal{296}\textbf{[}At any moment the length of the shadow equals the length of the gnomon multiplied by the tangent of the zenith distance of the sun; the azimuth, or direction, of the shadow, that is, the angle contained by this shadow and the meridian, is the same as the azimuth of the sun. These small tables of al-Battānī give the complements to 90° of the zenith distance and of the azimuth of the sun, so the \emph{altitude} of the sun and the \emph{rising} or \emph{setting amplitude}. The problem is this: given the hour angle of the sun (one, two, three ..... seasonal hours), the distance of the zenith from the pole (54° 0′ for al-Raqqa) and the distance of the sun from the pole at each solstice (66° 25′ at the summer and 113° 35′ at the winter solstice, for al-Raqqa), to find the \emph{azimuth} and the \emph{zenith distance} of the sun. Al-Battānī solved the problem in vol. I; but formulas better suited to logarithmic computation are derived with the help of Napier's analogies. Let P be the pole, Z the zenith, S the sun, \Gr{ϑ} the hour angle ZPS, \Gr{μ} the azimuth of the sun (at Z) and \Gr{ν} the parallactic angle of the sun (at S). At the time of the \emph{summer} solstice \emph{b} = 66° 25′ and \emph{c} = 54° 0′ for al-Raqqa; Napier's analogies give

\LFig{\begin{tikzpicture}[x=0.0635mm,y=-0.0635mm,line width=0.6pt,line join=round,line cap=round,every node/.style={font=\bfseries\itshape\small,inner sep=1pt}]
\path (-25,-30);
\coordinate (Z) at (107,87);
\coordinate (S) at (42,274);
\coordinate (P) at (590,301);
\draw plot[smooth] coordinates {(Z) (100,100) (90,120) (80,140) (72,160) (64,180) (58,200) (52,220) (47,240) (44,260) (S)};
\draw plot[smooth] coordinates {(Z) (120,86) (160,84) (200,84) (240,88) (280,96) (320,106) (360,120) (400,138) (440,160)
  (480,186) (520,220) (560,261) (P) (604,320) (616,340) (626,360) (637,388)};
\draw plot[smooth] coordinates {(S) (60,272) (80,265) (100,260) (140,252) (180,244) (220,240) (260,238) (300,238) (340,240)
  (380,244) (420,250) (460,258) (500,270) (540,282) (560,290) (P)};
\draw[line width=0.9pt] (S) circle[radius=18.5];
\fill (538,258) circle[radius=3];
\node at (102,52) {Z};
\node at (124,128) {\Gr{μ}};
\node at (26,158) {q};
\node at (367,92) {c};
\node at (77,236) {\Gr{ν}};
\node at (322,272) {b};
\node at (505,246) {\Gr{θ}};
\node at (630,285) {P};
\node at (22,323) {S};
\end{tikzpicture}}

\LDisp{}{$\displaystyle \tan\tfrac12(\mu + \nu) = \cot\tfrac12\theta\,\dfrac{\cos\frac12(66^\circ\,25' - 54^\circ\,0')}{\cos\frac12(66^\circ\,25' + 54^\circ\,0')}$}

\LDisp{}{$\displaystyle \tan\tfrac12(\mu - \nu) = \cot\tfrac12\theta\,\dfrac{\sin\frac12(66^\circ\,25' - 54^\circ\,0')}{\sin\frac12(66^\circ\,25' + 54^\circ\,0')}\,,$}

where the fractional factors are the same for all the hour angles. Hence one gathers at once $x = \tfrac12(\mu + \nu)$, $y = \tfrac12(\mu - \nu)$, $\mu = x + y$, $\nu = x - y$. When the \emph{azimuth} \Gr{μ} is known, the \emph{zenith distance q} sought is easily found from the proportion $\dfrac{\sin q}{\sin b} = \dfrac{\sin\theta}{\sin\mu}$. — At the time of the winter solstice 90° + \Gr{ε} = 113° 35′ must be used instead of 90° − \Gr{ε} = 66° 25′.

When these are known, the points L and M of each seasonal hour can be marked for each solstice on the horizontal plane of the sundial by means of the azimuth \Gr{μ} and the length of the shadow (= the length of the gnomon × tan \emph{q}). When the points L and M belonging to the same hour are joined by a straight line, the whole hour line results, which will show that hour \emph{very nearly} throughout the year. The true hour line of the seasonal hours is not straight but somewhat curved, and coincides with the straight line just described only on the days of the equinoxes and the solstices. The error can reach some minutes, which, however, the ancients seem to have thought of little account. Only the hour line of noon is straight for the seasonal hours too. — Schiaparelli.\textbf{]}

By this method Schiaparelli brought back to the true reading the numbers of the codex, which in the lower small table were so far from the truth that they had to be regarded as supplied by another hand from other elements. Delambre too, \emph{Histoire de l'astron. du moyen âge}, p. 60, made the small table of the directions, or amplitudes, after al-Battānī's meaning, and his numbers agree exactly with Schiaparelli's. The codex and the Spanish version (Vh.) gave these amounts:

{\small\LTab{rrrlrrrl}{\multicolumn{4}{c}{\emph{of Cancer}} & \multicolumn{4}{c}{\emph{of Capricorn}} \\
19° & 36′ & 32″ &  & 36° & 35′ & 24″ & (Vh. 37°) \\
10 & 5 & 11 &  & 46 & 28 & 35 &  \\
1 & 18 & 35 & (Vh. 38′) & 54 & 3 & 50 &  \\
11 & 21 & 31 &  & 65 & 29 & 57 &  \\
32 & 58 & 30 & (Vh. 35″) & 77 & 24 & 57 &  \\
79 & 36 & 4 &  & 85 & 1 & 0 &  \\}}

Neither the codex nor Vh. indicates the regions of these directions, which we thought should be added in brackets.

\LFig{
}

\setcounter{footnote}{0}\NHead{T33b}{\Nal{297}The spurious tables}{The spurious tables}

\LCenter{\Nal{299}Fol. 197r}

This circle contains the lords of the terms of the twelve signs, the lords of their triplicities by day and by night\PrNote{1}{299}{Codex «by night and by day».}, the lords of the faces\PrNote{2}{299}{Codex «of the signs».}, the lords of the domiciles, and the lords of the exaltations, if God wills.

\LFig{%
}

The first circle [serves] for the \emph{terms}; the one that follows it, for the \emph{triplicities}; the one that follows both, for the \emph{faces}; the one that follows those three, for the \emph{domiciles}\PrNote{3}{299}{Codex «for the exaltation».}; the one that follows them all, and is the innermost, for the \emph{exaltations}\PrNote{4}{299}{Codex «for the domiciles». I shall review in the commentary the emendations made to the figure.}. Nor is [this figure] from the archetype.\footnote{In the figure the print has «Inpiter» (in the terms of Gemini) and «Iupitor» (Cancer) for Iupiter, and «Verus» (Virgo) and «Venns» (Pisces) for Venus; the English figure gives the names of the planets. The exaltation of Capricorn is printed «{♂} 28», without the sign of degrees.}

\LMark{\Nal{300}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 240v}}
\par\vspace{2.434mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.478,-72.847);
\fill (0,0) rectangle (149.478,-0.422);
\fill (0,-0.773) rectangle (149.478,-0.914);
\fill (0.000,0) rectangle (0.141,-72.847);
\fill (0.562,0) rectangle (0.703,-72.847);
\fill (148.775,0) rectangle (148.916,-72.847);
\fill (149.338,0) rectangle (149.478,-72.847);
\fill (0,-35.377) rectangle (149.478,-35.517);
\fill (0,-72.390) rectangle (149.478,-72.847);
\fill (19.343,-35.377) rectangle (19.484,-72.390);
\fill (29.324,-35.377) rectangle (29.464,-72.390);
\fill (29.886,-35.377) rectangle (30.026,-72.390);
\fill (36.866,-62.696) rectangle (37.007,-72.390);
\fill (43.617,-62.696) rectangle (43.758,-72.390);
\fill (50.558,-62.696) rectangle (50.698,-72.390);
\fill (57.148,-62.696) rectangle (57.289,-72.390);
\fill (63.959,-62.696) rectangle (64.099,-72.390);
\fill (70.899,-62.696) rectangle (71.040,-72.390);
\fill (77.700,-62.696) rectangle (77.841,-72.390);
\fill (84.701,-62.696) rectangle (84.841,-72.390);
\fill (91.561,-35.377) rectangle (91.702,-72.390);
\fill (92.123,-35.377) rectangle (92.264,-72.390);
\fill (110.104,-35.377) rectangle (110.245,-72.390);
\fill (138.215,-35.377) rectangle (138.355,-72.390);
\fill (30.026,-62.696) rectangle (91.561,-62.836);
\node[anchor=center] at (74.514,-12.975) {\fontsize{13.3}{16.0}\selectfont \AR{جدول استخراج علامات رؤس سني العرب ورؤس شهورهم – من زيج مسلمة}};
\node[anchor=base] at (74.302,-23.551) {\fontsize{12.6}{15.1}\selectfont\bfseries Tabula ad invenienda signa initiorum annorum et mensium Arabum.};
\node[anchor=base] at (74.344,-27.361) {\fontsize{12.6}{15.1}\selectfont\bfseries Ex opere astronomico Maslamae.};
\node[anchor=center,rotate=90] at (3.775,-54.448) {\fontsize{10.5}{12.6}\selectfont \AR{سنو العرب المجموعة المتفاضلة}};
\node[anchor=center,rotate=90] at (9.327,-54.215) {\fontsize{10.5}{12.6}\selectfont \AR{ي ي}};
\node[anchor=center,rotate=90] at (13.441,-54.257) {\fontsize{9.7}{11.6}\selectfont Anni Arabum collecti};
\node[anchor=center,rotate=90] at (16.390,-54.236) {\fontsize{9.7}{11.6}\selectfont [ab aera] per decades.};
\node[anchor=center,rotate=90] at (22.613,-53.982) {\fontsize{11.0}{13.2}\selectfont \AR{علامات مجموعة العشرات}};
\node[anchor=center,rotate=90] at (27.368,-53.919) {\fontsize{9.7}{11.6}\selectfont Signa decadum.};
\node[anchor=center] at (60.904,-47.406) {\fontsize{10.1}{12.1}\selectfont \AR{سنو العرب المبسوطة}};
\node[anchor=base] at (60.840,-53.030) {\fontsize{9.7}{11.6}\selectfont Singuli Arabum anni.};
\node[anchor=base] at (33.446,-68.538) {\fontsize{9.8}{11.8}\selectfont 1};
\node[anchor=base] at (40.312,-68.538) {\fontsize{9.8}{11.8}\selectfont 2};
\node[anchor=base] at (47.158,-68.538) {\fontsize{9.8}{11.8}\selectfont 3};
\node[anchor=base] at (53.923,-68.538) {\fontsize{9.8}{11.8}\selectfont 4};
\node[anchor=base] at (60.624,-68.538) {\fontsize{9.8}{11.8}\selectfont 5};
\node[anchor=base] at (67.499,-68.538) {\fontsize{9.8}{11.8}\selectfont 6};
\node[anchor=base] at (74.370,-68.538) {\fontsize{9.8}{11.8}\selectfont 7};
\node[anchor=base] at (81.271,-68.538) {\fontsize{9.8}{11.8}\selectfont 8};
\node[anchor=base] at (88.201,-68.538) {\fontsize{9.8}{11.8}\selectfont 9};
\node[anchor=center,rotate=90] at (98.340,-54.328) {\fontsize{10.1}{12.1}\selectfont \AR{عدد الايام من الشهور}};
\node[anchor=center,rotate=90] at (102.552,-53.947) {\fontsize{9.7}{11.6}\selectfont Numerus dierum};
\node[anchor=center,rotate=90] at (105.939,-54.074) {\fontsize{9.7}{11.6}\selectfont [singulorum] mensium.};
\node[anchor=center] at (124.178,-52.268) {\fontsize{10.2}{12.2}\selectfont \AR{اسماء الشهور}};
\node[anchor=base] at (124.121,-57.820) {\fontsize{9.7}{11.6}\selectfont Nomina mensium.};
\node[anchor=center,rotate=90] at (141.739,-53.735) {\fontsize{9.1}{10.9}\selectfont \AR{علاماتها}};
\node[anchor=center,rotate=90] at (146.586,-53.968) {\fontsize{9.7}{11.6}\selectfont Eorum signa.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{6.37mm}\hspace{1.2pt}\rule{.4pt}{6.37mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{0}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{0}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-2.7pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-2.7pt}{al-Muḥarram}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-2.7pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{10}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{20}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-0.7pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-0.7pt}{Ṣafar}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-0.7pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{30}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{40}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{1.6pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{1.6pt}{Rabīʿ I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{1.6pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{50}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{60}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{3.6pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{3.6pt}{Rabīʿ II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{3.6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{70}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{80}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{5.6pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{5.6pt}{Jumādā I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{5.6pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{90}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{100}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{7.7pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{7.7pt}{Jumādā II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{7.7pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{110}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-7.2pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-7.2pt}{Rajab}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-7.2pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{120}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{130}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-5.3pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-5.3pt}{Shaʿbān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-5.3pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{140}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{150}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-2.9pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-2.9pt}{Ramaḍān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-2.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{160}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{170}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{-0.7pt}{29}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{-0.7pt}{Shawwāl}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{-0.7pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{180}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{190}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{1.6pt}{30}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{1.6pt}{Dhū l-Qaʿda}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{1.6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{200}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\smash{\hspace*{2.16mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[18.64mm][r]{\smash{210}\hspace*{6.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.61mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.45mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.67mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.80mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.66mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.72mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[17.84mm][c]{\smash{\raisebox{3.5pt}{29 and $\qfrac{11}{30}$}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[27.97mm][l]{\hspace*{2.16mm}\smash{\raisebox{3.5pt}{Dhū l-Ḥijja}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.42mm][c]{\smash{\raisebox{3.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{1.2mm}\hspace{1.2pt}\rule{.4pt}{1.2mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{18.64mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{9.84mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.84mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.61mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.45mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.67mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.8mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.66mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.86mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{6.72mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{17.84mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{27.97mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{0.0mm}\hspace{10.42mm}\hspace{0.0mm}\rule{.4pt}{6.05mm}\hspace{1.2pt}\rule{.4pt}{6.05mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.48mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.48mm}{1.2pt}\par
\end{LBlock}

\LMark{\Nal{301}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 241r}}
\par\vspace{2.074mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.828,-62.271);
\fill (0.000,0.000) rectangle (149.828,-0.422);
\fill (0.000,-0.773) rectangle (149.828,-0.914);
\fill (0.000,0.000) rectangle (0.141,-62.271);
\fill (0.562,0.000) rectangle (0.703,-62.271);
\fill (149.125,0.000) rectangle (149.265,-62.271);
\fill (149.687,0.000) rectangle (149.828,-62.271);
\fill (76.238,-0.914) rectangle (76.378,-62.271);
\fill (76.800,-0.914) rectangle (76.941,-62.271);
\fill (0.000,-61.814) rectangle (149.828,-62.271);
\fill (0.703,-24.899) rectangle (76.238,-25.040);
\fill (0.703,-47.463) rectangle (46.216,-47.603);
\fill (15.103,-47.463) rectangle (15.244,-61.814);
\fill (23.484,-24.899) rectangle (23.835,-61.814);
\fill (38.065,-47.463) rectangle (38.206,-61.814);
\fill (46.216,-24.899) rectangle (46.567,-61.814);
\fill (69.747,-24.899) rectangle (69.888,-61.814);
\fill (76.941,-25.322) rectangle (149.125,-25.463);
\fill (76.941,-44.104) rectangle (149.125,-44.245);
\fill (109.421,-44.104) rectangle (109.561,-61.814);
\fill (115.281,-44.104) rectangle (115.422,-61.814);
\fill (120.932,-44.104) rectangle (121.072,-61.814);
\fill (126.372,-44.104) rectangle (126.513,-61.814);
\fill (132.153,-44.104) rectangle (132.293,-61.814);
\fill (137.933,-44.104) rectangle (138.074,-61.814);
\fill (143.454,-44.104) rectangle (143.595,-61.814);
\node[anchor=center] at (38.954,-10.548) {\fontsize{13.4}{16.1}\selectfont \AR{جدول علامات العرب}};
\node[anchor=base] at (38.657,-19.050) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula signorum Arabum.};
\node[anchor=center] at (12.354,-34.805) {\fontsize{10.6}{12.7}\selectfont \AR{المبسوطة}};
\node[anchor=base] at (12.121,-40.379) {\fontsize{10.0}{12.0}\selectfont [Anni] collecti.};
\node[anchor=center] at (34.988,-34.911) {\fontsize{10.6}{12.7}\selectfont \AR{المجموعة}};
\node[anchor=base] at (35.179,-40.464) {\fontsize{10.0}{12.0}\selectfont [Anni] singuli.};
\node[anchor=center] at (8.163,-51.823) {\fontsize{10.1}{12.1}\selectfont \AR{عدد}};
\node[anchor=base] at (8.029,-56.903) {\fontsize{7.4}{8.9}\selectfont Numerus};
\node[anchor=base] at (8.227,-59.161) {\fontsize{7.4}{8.9}\selectfont [annorum].};
\node[anchor=center] at (31.051,-51.823) {\fontsize{10.1}{12.1}\selectfont \AR{عدد}};
\node[anchor=base] at (30.797,-56.903) {\fontsize{7.4}{8.9}\selectfont Numerus};
\node[anchor=base] at (30.734,-59.161) {\fontsize{7.4}{8.9}\selectfont [annorum].};
\node[anchor=center,rotate=90] at (18.147,-54.804) {\fontsize{9.2}{11.0}\selectfont \AR{علامات}};
\node[anchor=center,rotate=90] at (22.112,-54.892) {\fontsize{7.8}{9.4}\selectfont Signa.};
\node[anchor=center,rotate=90] at (40.795,-54.804) {\fontsize{9.2}{11.0}\selectfont \AR{علامات}};
\node[anchor=center,rotate=90] at (44.824,-54.892) {\fontsize{7.8}{9.4}\selectfont Signa.};
\node[anchor=center] at (57.714,-41.938) {\fontsize{10.5}{12.6}\selectfont \AR{الشهور}};
\node[anchor=base] at (57.968,-47.519) {\fontsize{9.3}{11.2}\selectfont Menses.};
\node[anchor=center,rotate=90] at (72.820,-43.646) {\fontsize{9.9}{11.9}\selectfont \AR{علامات} Signa.};
\node[anchor=center] at (113.249,-10.717) {\fontsize{13.4}{16.1}\selectfont \AR{جدول علامات الفرس}};
\node[anchor=base] at (113.143,-19.509) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula signorum Persarum.};
\node[anchor=center] at (113.249,-33.408) {\fontsize{11.1}{13.3}\selectfont \AR{من زيج مسلمة}};
\node[anchor=base] at (113.333,-38.594) {\fontsize{9.8}{11.8}\selectfont Ex opere astronomico Maslamae.};
\node[anchor=center] at (93.310,-49.586) {\fontsize{10.1}{12.1}\selectfont \AR{اسماء الشهور الفارسية}};
\node[anchor=base] at (93.119,-55.210) {\fontsize{9.5}{11.4}\selectfont Nomina mensium};
\node[anchor=base] at (93.331,-58.279) {\fontsize{9.5}{11.4}\selectfont Persicorum.};
\node[anchor=base] at (112.421,-54.398) {\fontsize{10.1}{12.1}\selectfont 1};
\node[anchor=base] at (118.177,-54.398) {\fontsize{10.1}{12.1}\selectfont 2};
\node[anchor=base] at (123.722,-54.398) {\fontsize{10.1}{12.1}\selectfont 3};
\node[anchor=base] at (129.333,-54.398) {\fontsize{10.1}{12.1}\selectfont 4};
\node[anchor=base] at (135.113,-54.398) {\fontsize{10.1}{12.1}\selectfont 5};
\node[anchor=base] at (140.764,-54.398) {\fontsize{10.1}{12.1}\selectfont 6};
\node[anchor=base] at (146.360,-54.398) {\fontsize{10.1}{12.1}\selectfont 7};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{3.866mm}\hspace{1.2pt}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{3.866mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{3.866mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{1.2pt}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{3.866mm}\hspace{1.2pt}\rule{.4pt}{3.866mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{30}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{60}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{0.4pt}{al-Muḥarram}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{0.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{0.4pt}{Farwardīn-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{0.4pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{0.4pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{0.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{0.4pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{0.4pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{0.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{0.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{90}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{120}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-5.9pt}{Ṣafar}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-5.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{-5.9pt}{Ardibihisht-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-5.9pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-5.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-5.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-5.9pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-5.9pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-5.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-5.9pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{150}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{180}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{210}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{1.8pt}{Rabīʿ I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{1.8pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{1.8pt}{Khurdādh-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{1.8pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{1.8pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{1.8pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{1.8pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{1.8pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{1.8pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{1.8pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{240}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{8}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{270}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{9}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-4.5pt}{Rabīʿ II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-4.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{-4.5pt}{Tīr-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-4.5pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-4.5pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-4.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-4.5pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-4.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-4.5pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-4.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{300}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{10}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{330}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{11}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{360}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{12}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{2.9pt}{Jumādā I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{2.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{2.9pt}{Murdādh-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{2.9pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{2.9pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{2.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{2.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{2.9pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{2.9pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{2.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{390}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{13}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{420}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{14}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-3.4pt}{Jumādā II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-3.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{-3.4pt}{Shahrīwar-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-3.4pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-3.4pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-3.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-3.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-3.4pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-3.4pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-3.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{450}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{480}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{16}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{510}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{17}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{3.9pt}{Rajab}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{3.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{3.9pt}{Mihr-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{3.9pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{3.9pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{3.9pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{3.9pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{3.9pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{3.9pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{3.9pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{540}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{18}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{570}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{19}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-2.4pt}{Shaʿbān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-2.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{-2.4pt}{Ābān-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-2.4pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-2.4pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-2.4pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-2.4pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-2.4pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-2.4pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-2.4pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{600}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{20}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{630}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{21}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{660}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{22}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{4.6pt}{Ramaḍān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{4.6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{4.6pt}{Ādhar-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{4.6pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{4.6pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{4.6pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{4.6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{4.6pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{4.6pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{4.6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{690}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{23}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{720}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{24}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-1.5pt}{Shawwāl}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-1.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{-1.5pt}{Day-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-1.5pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-1.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-1.5pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-1.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-1.5pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-1.5pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-1.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{750}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{25}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{780}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{26}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{810}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{27}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{6pt}{Dhū l-Qaʿda}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{6pt}{Bahman-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{6pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{6pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{6pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{6pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{6pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{6pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{6pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{840}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{28}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{870}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{29}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\hspace*{2.22mm}\smash{\raisebox{-0.5pt}{Dhū l-Ḥijja}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{\raisebox{-0.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\hspace*{1.8mm}\smash{\raisebox{-0.5pt}{Isfandārmadh-māh}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{\raisebox{-0.5pt}{2}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{\raisebox{-0.5pt}{3}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{\raisebox{-0.5pt}{4}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-0.5pt}{5}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{\raisebox{-0.5pt}{6}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{\raisebox{-0.5pt}{7}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{\raisebox{-0.5pt}{1}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.40mm][r]{\smash{900}\hspace*{4.27mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[14.23mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.01mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[23.18mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[6.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[32.48mm][l]{\smash{\hspace*{1.8mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.72mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.51mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.30mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.64mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.38mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[5.53mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{0.07mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{0.07mm}\hspace{1.2pt}\rule{.4pt}{0.07mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.08mm}\hspace{1.2pt}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{14.4mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{1pt}{4.08mm}\hspace{0.0mm}\hspace{14.23mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{8.01mm}\hspace{0.0mm}\rule{1pt}{4.08mm}\hspace{0.0mm}\hspace{23.18mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{6.35mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{1.2pt}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{32.48mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.72mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.51mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.3mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.64mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.38mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{0.0mm}\hspace{5.53mm}\hspace{0.0mm}\rule{.4pt}{4.08mm}\hspace{1.2pt}\rule{.4pt}{4.08mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.83mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.83mm}{1.2pt}\par
\end{LBlock}

\LMark{\Nal{302}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 241v}}
\par\vspace{1.15mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.945,-60.189);
\fill (0.000,0.000) rectangle (149.945,-0.422);
\fill (0.000,-0.773) rectangle (149.945,-0.914);
\fill (0.000,0.000) rectangle (0.141,-60.189);
\fill (0.562,0.000) rectangle (0.703,-60.189);
\fill (149.242,0.000) rectangle (149.382,-60.189);
\fill (149.804,0.000) rectangle (149.945,-60.189);
\fill (0.000,-22.818) rectangle (149.945,-22.958);
\fill (0.000,-59.732) rectangle (149.945,-60.189);
\fill (10.263,-22.958) rectangle (10.404,-59.732);
\fill (18.684,-22.958) rectangle (18.824,-59.732);
\fill (27.064,-22.958) rectangle (27.205,-59.732);
\fill (35.365,-22.958) rectangle (35.505,-59.732);
\fill (47.595,-22.958) rectangle (47.736,-59.732);
\fill (55.956,-22.958) rectangle (56.096,-59.732);
\fill (64.356,-22.958) rectangle (64.497,-59.732);
\fill (72.767,-22.958) rectangle (72.908,-59.732);
\fill (81.108,-22.958) rectangle (81.248,-59.732);
\fill (89.528,-22.958) rectangle (89.669,-59.732);
\fill (97.759,-22.958) rectangle (97.899,-59.732);
\fill (106.249,-22.958) rectangle (106.390,-59.732);
\fill (114.230,-22.958) rectangle (114.371,-59.732);
\fill (122.231,-22.958) rectangle (122.371,-59.732);
\fill (10.404,-36.562) rectangle (18.684,-36.702);
\fill (18.824,-36.562) rectangle (27.064,-36.702);
\fill (27.205,-36.562) rectangle (35.365,-36.702);
\fill (47.736,-36.562) rectangle (55.956,-36.702);
\fill (56.096,-36.562) rectangle (64.356,-36.702);
\fill (64.497,-36.562) rectangle (72.767,-36.702);
\fill (72.908,-36.562) rectangle (81.108,-36.702);
\fill (81.248,-36.562) rectangle (89.528,-36.702);
\fill (89.669,-36.562) rectangle (97.759,-36.702);
\fill (97.899,-36.562) rectangle (106.249,-36.702);
\fill (106.390,-36.562) rectangle (114.230,-36.702);
\fill (114.371,-36.562) rectangle (122.231,-36.702);
\node[anchor=center] at (74.690,-8.220) {\fontsize{13.6}{16.3}\selectfont \AR{جدول علامات السريان على ان الكبس في دجنبر وهو مذهب الروم}};
\node[anchor=base] at (74.881,-15.706) {\fontsize{12.5}{15.0}\selectfont\bfseries Tabula signorum Syrorum, intercalatione mense Decembri posita};
\node[anchor=base] at (74.415,-19.445) {\fontsize{12.5}{15.0}\selectfont\bfseries secundum methodum Romanorum.};
\node[anchor=center,rotate=90] at (3.761,-41.508) {\fontsize{9.8}{11.8}\selectfont \AR{سطر العدد}};
\node[anchor=center,rotate=90] at (8.262,-41.303) {\fontsize{9.55}{11.5}\selectfont Numerus annorum.};
\node[anchor=center,rotate=90] at (39.215,-41.621) {\fontsize{9.8}{11.8}\selectfont \AR{سطر الكبس}};
\node[anchor=center,rotate=90] at (44.147,-41.324) {\fontsize{9.55}{11.5}\selectfont Columna intercalationis.};
\node[anchor=center,rotate=90] at (14.259,-30.360) {\fontsize{9.6}{11.5}\selectfont 31 dies};
\node[anchor=center,rotate=90] at (13.243,-48.302) {\fontsize{11.0}{13.2}\selectfont \AR{اكتوبر}};
\node[anchor=center,rotate=90] at (17.011,-48.281) {\fontsize{7.4}{8.9}\selectfont\bfseries October.};
\node[anchor=center,rotate=90] at (22.535,-30.191) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (22.154,-48.387) {\fontsize{11.0}{13.2}\selectfont \AR{نونبر}};
\node[anchor=center,rotate=90] at (25.266,-48.345) {\fontsize{7.4}{8.9}\selectfont\bfseries November.};
\node[anchor=center,rotate=90] at (30.826,-30.339) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (30.445,-48.704) {\fontsize{11.0}{13.2}\selectfont \AR{دجنبر}};
\node[anchor=center,rotate=90] at (33.535,-48.345) {\fontsize{7.4}{8.9}\selectfont\bfseries December.};
\node[anchor=center,rotate=90] at (51.209,-30.402) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (51.061,-48.662) {\fontsize{11.0}{13.2}\selectfont \AR{ينير}};
\node[anchor=center,rotate=90] at (53.982,-48.493) {\fontsize{7.4}{8.9}\selectfont\bfseries Ianuarius.};
\node[anchor=center,rotate=90] at (59.563,-30.177) {\fontsize{9.6}{11.5}\selectfont 28};
\node[anchor=center,rotate=90] at (59.274,-48.345) {\fontsize{11.0}{13.2}\selectfont \AR{فبرير}};
\node[anchor=center,rotate=90] at (62.258,-48.620) {\fontsize{7.4}{8.9}\selectfont\bfseries Februarius.};
\node[anchor=center,rotate=90] at (67.882,-30.297) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (67.035,-48.514) {\fontsize{11.0}{13.2}\selectfont \AR{مارس}};
\node[anchor=center,rotate=90] at (70.612,-48.387) {\fontsize{7.4}{8.9}\selectfont\bfseries Martius.};
\node[anchor=center,rotate=90] at (76.221,-30.212) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (75.586,-48.577) {\fontsize{11.0}{13.2}\selectfont \AR{ابريل}};
\node[anchor=center,rotate=90] at (79.227,-48.302) {\fontsize{7.4}{8.9}\selectfont\bfseries Aprilis.};
\node[anchor=center,rotate=90] at (84.596,-30.339) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (83.411,-48.345) {\fontsize{11.0}{13.2}\selectfont \AR{مايه}};
\node[anchor=center,rotate=90] at (87.327,-48.239) {\fontsize{7.4}{8.9}\selectfont\bfseries Maius.};
\node[anchor=center,rotate=90] at (92.943,-30.233) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (92.837,-48.324) {\fontsize{11.0}{13.2}\selectfont \AR{يونيه}};
\node[anchor=center,rotate=90] at (95.673,-48.450) {\fontsize{7.4}{8.9}\selectfont\bfseries Iunius.};
\node[anchor=center,rotate=90] at (101.268,-30.445) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (100.605,-48.366) {\fontsize{11.0}{13.2}\selectfont \AR{يليه}};
\node[anchor=center,rotate=90] at (103.978,-48.641) {\fontsize{7.4}{8.9}\selectfont\bfseries Iulius.};
\node[anchor=center,rotate=90] at (109.566,-30.402) {\fontsize{9.6}{11.5}\selectfont 31};
\node[anchor=center,rotate=90] at (108.613,-48.281) {\fontsize{11.0}{13.2}\selectfont \AR{اغشت}};
\node[anchor=center,rotate=90] at (112.593,-48.324) {\fontsize{7.4}{8.9}\selectfont\bfseries Augustus.};
\node[anchor=center,rotate=90] at (117.919,-30.297) {\fontsize{9.6}{11.5}\selectfont 30};
\node[anchor=center,rotate=90] at (117.009,-48.599) {\fontsize{11.0}{13.2}\selectfont \AR{شتنبر}};
\node[anchor=center,rotate=90] at (120.883,-48.345) {\fontsize{7.4}{8.9}\selectfont\bfseries September.};
\node[anchor=center] at (135.135,-35.899) {\fontsize{10.2}{12.2}\selectfont \AR{سطري المطرّح كح كح}};
\node[anchor=base west] at (122.908,-40.965) {\fontsize{9.1}{10.9}\selectfont\bfseries Columnae};
\node[anchor=base west] at (138.853,-40.965) {\fontsize{9.1}{10.9}\selectfont\bfseries [nume-};
\node[anchor=base west] at (125.137,-44.034) {\fontsize{9.1}{10.9}\selectfont\bfseries rorum]};
\node[anchor=base west] at (138.853,-44.034) {\fontsize{9.1}{10.9}\selectfont\bfseries subtra-};
\node[anchor=base west] at (125.137,-47.068) {\fontsize{9.1}{10.9}\selectfont\bfseries hendorum,};
\node[anchor=base west] at (142.988,-47.068) {\fontsize{9.1}{10.9}\selectfont\bfseries [qu};
\node[anchor=base west] at (125.137,-50.101) {\fontsize{9.1}{10.9}\selectfont\bfseries sunt]};
\node[anchor=base west] at (133.124,-50.101) {\fontsize{9.1}{10.9}\selectfont\bfseries multipli};
\node[anchor=base west] at (144.597,-50.101) {\fontsize{9.1}{10.9}\selectfont\bfseries 28};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.297mm}\hspace{1.2pt}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{4.297mm}\hspace{1.2pt}\rule{.4pt}{4.297mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{1}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{28}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{840}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{2}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{56}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{868}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{3}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{Bisext.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{84}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{896}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{4}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{112}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{924}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.26mm}\hspace{1.2pt}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.26mm}\hspace{1.2pt}\rule{.4pt}{2.26mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{5}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{140}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{952}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{6}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{168}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{980}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{7}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{196}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1008}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{8}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{224}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1036}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.22mm}\hspace{1.2pt}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.22mm}\hspace{1.2pt}\rule{.4pt}{2.22mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{9}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{252}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1064}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{10}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{280}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1092}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{11}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{308}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1120}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{12}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{336}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1148}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{13}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{364}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1176}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{14}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{392}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1204}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{15}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{420}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1232}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{16}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{448}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1260}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{17}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{476}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1288}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{18}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{504}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1316}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{19}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{532}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1344}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{20}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{560}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1372}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{2.29mm}\hspace{1.2pt}\rule{.4pt}{2.29mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{21}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{588}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1400}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{22}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{616}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1428}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{23}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{644}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1456}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{24}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{672}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1484}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.87mm}\hspace{1.2pt}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{1.87mm}\hspace{1.2pt}\rule{.4pt}{1.87mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{25}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{700}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1512}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{26}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{728}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1540}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{27}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{756}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1568}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{28}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{784}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1596}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{9.56mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.24mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.16mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.22mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.26mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.27mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.2mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.28mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{8.35mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.84mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{7.86mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{12.09mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{0.0mm}\hspace{14.64mm}\hspace{0.0mm}\rule{.4pt}{0.088mm}\hspace{1.2pt}\rule{.4pt}{0.088mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.56mm][r]{\smash{}\hspace*{3.02mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.24mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.16mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.22mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.26mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.27mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.20mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.28mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.09mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.35mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.84mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[7.86mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.09mm][r]{\smash{812}\hspace*{3.04mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.64mm][r]{\smash{1624}\hspace*{3.26mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\vspace{-0.735mm}
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.94mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.94mm}{1.2pt}\par
\end{LBlock}

\LMark{\Nal{303}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 242r}}
\par\vspace{2.73mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.223,-58.200);
\fill (0.000,0.000) rectangle (149.223,-0.422);
\fill (0.000,-0.773) rectangle (149.223,-0.914);
\fill (0.000,0.000) rectangle (0.141,-58.200);
\fill (0.562,0.000) rectangle (0.703,-58.200);
\fill (148.521,0.000) rectangle (148.661,-58.200);
\fill (149.083,0.000) rectangle (149.223,-58.200);
\fill (0.000,-29.803) rectangle (149.223,-29.943);
\fill (0.000,-57.743) rectangle (149.223,-58.200);
\fill (12.973,-48.810) rectangle (136.361,-48.951);
\fill (12.973,-29.943) rectangle (13.114,-57.743);
\fill (23.104,-29.943) rectangle (23.244,-57.743);
\fill (33.224,-29.943) rectangle (33.365,-57.743);
\fill (43.515,-29.943) rectangle (43.655,-57.743);
\fill (53.845,-29.943) rectangle (53.986,-57.743);
\fill (64.296,-29.943) rectangle (64.436,-57.743);
\fill (74.496,-29.943) rectangle (74.637,-57.743);
\fill (84.707,-29.943) rectangle (84.848,-57.743);
\fill (94.988,-29.943) rectangle (95.128,-57.743);
\fill (105.358,-29.943) rectangle (105.499,-57.743);
\fill (115.669,-29.943) rectangle (115.809,-57.743);
\fill (125.869,-29.943) rectangle (126.010,-57.743);
\fill (136.220,-29.943) rectangle (136.361,-57.743);
\node[anchor=center] at (74.323,-10.767) {\fontsize{13.3}{16.0}\selectfont \AR{جدول لمعرفة رؤس سني القبط ورؤس شهورهم والكبس في اخر السنة}};
\node[anchor=base] at (74.196,-19.043) {\fontsize{12.8}{15.4}\selectfont\bfseries Tabula ad cognoscenda initia annorum et mensium Coptorum;};
\node[anchor=base] at (74.471,-22.853) {\fontsize{12.8}{15.4}\selectfont\bfseries et est intercalatio in fine anni.};
\node[anchor=center,rotate=90] at (4.847,-44.323) {\fontsize{10.2}{12.2}\selectfont \AR{سطر العدد}};
\node[anchor=center,rotate=90] at (9.631,-43.984) {\fontsize{9.7}{11.6}\selectfont Numeri [annorum].};
\node[anchor=center,rotate=90] at (16.009,-39.772) {\fontsize{10.5}{12.6}\selectfont \AR{توت}};
\node[anchor=center,rotate=90] at (20.306,-39.772) {\fontsize{9.55}{11.5}\selectfont Tūt.};
\node[anchor=base] at (18.109,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (26.042,-39.610) {\fontsize{10.5}{12.6}\selectfont \AR{بابه}};
\node[anchor=center,rotate=90] at (30.508,-39.328) {\fontsize{9.55}{11.5}\selectfont Bābah.};
\node[anchor=base] at (28.234,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (36.788,-39.624) {\fontsize{10.5}{12.6}\selectfont \AR{هتور}};
\node[anchor=center,rotate=90] at (40.788,-39.349) {\fontsize{9.55}{11.5}\selectfont Hatūr.};
\node[anchor=base] at (38.440,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (46.214,-38.756) {\fontsize{10.5}{12.6}\selectfont \AR{كيهك}};
\node[anchor=center,rotate=90] at (51.696,-39.518) {\fontsize{9.55}{11.5}\selectfont Kiyahk.};
\node[anchor=base] at (48.750,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (56.818,-39.116) {\fontsize{10.5}{12.6}\selectfont \AR{طوبه}};
\node[anchor=center,rotate=90] at (61.581,-39.328) {\fontsize{9.55}{11.5}\selectfont Ṭūbah.};
\node[anchor=base] at (59.141,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (66.816,-39.603) {\fontsize{10.5}{12.6}\selectfont \AR{امشير}};
\node[anchor=center,rotate=90] at (71.515,-39.412) {\fontsize{9.55}{11.5}\selectfont Amshīr.};
\node[anchor=base] at (69.466,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (77.830,-39.709) {\fontsize{10.5}{12.6}\selectfont \AR{برمهوت}};
\node[anchor=center,rotate=90] at (81.746,-39.476) {\fontsize{9.55}{11.5}\selectfont Barmahūt.};
\node[anchor=base] at (79.672,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (88.145,-39.285) {\fontsize{10.5}{12.6}\selectfont \AR{برموذه}};
\node[anchor=center,rotate=90] at (92.040,-39.306) {\fontsize{9.55}{11.5}\selectfont Barmūdhah.};
\node[anchor=base] at (89.918,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (98.016,-39.391) {\fontsize{10.5}{12.6}\selectfont \AR{بشانس}};
\node[anchor=center,rotate=90] at (102.482,-39.285) {\fontsize{9.55}{11.5}\selectfont Bashāns.};
\node[anchor=base] at (100.243,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (108.811,-39.518) {\fontsize{10.5}{12.6}\selectfont \AR{بوونه}};
\node[anchor=center,rotate=90] at (112.663,-39.455) {\fontsize{9.55}{11.5}\selectfont Bawūnah.};
\node[anchor=base] at (110.584,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (118.646,-39.469) {\fontsize{10.5}{12.6}\selectfont \AR{ابيب}};
\node[anchor=center,rotate=90] at (122.901,-39.455) {\fontsize{9.55}{11.5}\selectfont Abīb.};
\node[anchor=base] at (120.839,-54.391) {\fontsize{9.9}{11.9}\selectfont 30};
\node[anchor=center,rotate=90] at (129.067,-39.433) {\fontsize{10.5}{12.6}\selectfont \AR{مسري}};
\node[anchor=center,rotate=90] at (133.322,-39.412) {\fontsize{9.55}{11.5}\selectfont Misrī.};
\node[anchor=base] at (131.115,-54.391) {\fontsize{9.9}{11.9}\selectfont 35};
\node[anchor=center,rotate=90] at (139.679,-44.132) {\fontsize{10.4}{12.5}\selectfont \AR{الكبائس}};
\node[anchor=center,rotate=90] at (144.611,-44.090) {\fontsize{9.7}{11.6}\selectfont Bisextiles.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.263mm}\hspace{1.2pt}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{4.263mm}\hspace{1.2pt}\rule{.4pt}{4.263mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{1}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{2}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{Bisext.}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{3}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{4}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.314mm}\hspace{1.2pt}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.314mm}\hspace{1.2pt}\rule{.4pt}{2.314mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{5}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{6}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{7}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{8}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{9}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{10}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{11}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{12}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.455mm}\hspace{1.2pt}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.455mm}\hspace{1.2pt}\rule{.4pt}{2.455mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{13}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{14}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{15}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{16}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.208mm}\hspace{1.2pt}\rule{.4pt}{2.208mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{17}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{18}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{19}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{20}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{21}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{22}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{23}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{24}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{2.279mm}\hspace{1.2pt}\rule{.4pt}{2.279mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{25}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{45}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{26}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{27}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{15}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.27mm][r]{\smash{28}\hspace*{4.10mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.99mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.98mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.15mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.19mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.31mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{1}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.07mm][c]{\smash{3}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.14mm][c]{\smash{5}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.23mm][c]{\smash{7}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.17mm][c]{\smash{2}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.06mm][c]{\smash{4}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[10.21mm][c]{\smash{6}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.16mm][c]{\smash{30}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{0.0748mm}\hspace{1.2pt}\rule{.4pt}{0.0748mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.072mm}\hspace{1.2pt}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{12.27mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{9.99mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{9.98mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.15mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.19mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.31mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.07mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.14mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.23mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.17mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.06mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{10.21mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{0.0mm}\hspace{12.16mm}\hspace{0.0mm}\rule{.4pt}{4.072mm}\hspace{1.2pt}\rule{.4pt}{4.072mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.22mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.22mm}{1.2pt}\par
\end{LBlock}

\LMark{\Nal{304}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 242v}}
\par\vspace{1.143mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.978,-80.509);
\fill (0.000,0.000) rectangle (149.978,-0.422);
\fill (0.000,-0.773) rectangle (149.978,-0.914);
\fill (0.000,0.000) rectangle (0.141,-80.509);
\fill (0.562,0.000) rectangle (0.703,-80.509);
\fill (149.275,0.000) rectangle (149.415,-80.509);
\fill (149.837,0.000) rectangle (149.978,-80.509);
\fill (0.000,-29.337) rectangle (149.978,-29.478);
\fill (0.000,-80.052) rectangle (149.978,-80.509);
\fill (10.653,-66.675) rectangle (149.275,-66.816);
\fill (10.653,-29.478) rectangle (10.794,-80.052);
\fill (25.675,-66.816) rectangle (25.816,-80.052);
\fill (36.957,-66.816) rectangle (37.098,-80.052);
\fill (48.281,-66.816) rectangle (48.422,-80.052);
\fill (60.464,-29.478) rectangle (60.604,-80.052);
\fill (75.417,-66.816) rectangle (75.558,-80.052);
\fill (86.953,-66.816) rectangle (87.094,-80.052);
\fill (98.192,-66.816) rectangle (98.333,-80.052);
\fill (110.154,-29.478) rectangle (110.295,-80.052);
\fill (125.519,-66.816) rectangle (125.659,-80.052);
\fill (136.970,-66.816) rectangle (137.110,-80.052);
\node[anchor=center] at (74.859,-11.014) {\fontsize{13.9}{16.7}\selectfont \AR{جدول تحويل التواريخ بعضها الى بعض في مجموعة العرب}};
\node[anchor=base] at (74.732,-21.449) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula conversionis aerarum in alias, secundum annos Arabicos collectos.};
\node[anchor=center,rotate=90] at (4.099,-55.273) {\fontsize{11.1}{13.3}\selectfont \AR{سنو العرب المجموعة}};
\node[anchor=center,rotate=90] at (8.050,-55.062) {\fontsize{10.0}{12.0}\selectfont Anni Arabum collecti [ab aera].};
\node[anchor=base west] at (14.457,-35.680) {\fontsize{9.9}{11.9}\selectfont\makebox[39.455mm][s]{\AR{سنو الروم مكبسة محولة لسني الهجرة}}};
\node[anchor=base west] at (14.287,-41.783) {\fontsize{9.9}{11.9}\selectfont\makebox[42.841mm][s]{\AR{— الاصل الرومي قبل الهجرة غلب ط}}};
\node[anchor=base east] at (56.981,-46.722) {\fontsize{9.9}{11.9}\selectfont\AR{يز \AbjadZero{}}};
\node[anchor=base west] at (64.241,-35.680) {\fontsize{9.9}{11.9}\selectfont\makebox[39.666mm][s]{\AR{سنو القبط المكبسة محولة لسني الهجرة}}};
\node[anchor=base west] at (63.818,-41.783) {\fontsize{9.9}{11.9}\selectfont\makebox[43.180mm][s]{\AR{— الاصل القبطي قبل الهجرة سلز}}};
\node[anchor=base east] at (106.807,-46.341) {\fontsize{9.9}{11.9}\selectfont\AR{ى يط مه}};
\node[anchor=base west] at (114.237,-35.786) {\fontsize{9.9}{11.9}\selectfont\makebox[28.321mm][s]{\AR{سنو الفرس مطلقة محولة}}};
\node[anchor=base west] at (113.961,-41.282) {\fontsize{9.9}{11.9}\selectfont\makebox[31.157mm][s]{\AR{لسني الهجرة — الاصل}}};
\node[anchor=base east] at (145.330,-46.426) {\fontsize{9.9}{11.9}\selectfont\AR{الفارسي بعد الهجرة ط يا ط}};
\node[anchor=base west] at (17.251,-51.237) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[39.963mm][s]{Anni Romanorum, intercala-}};
\node[anchor=base west] at (14.372,-54.271) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.757mm][s]{tionem habentes, secundum an-}};
\node[anchor=base west] at (14.245,-57.270) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.841mm][s]{nos hegirae conversi. Aerae ini-}};
\node[anchor=base west] at (14.372,-60.304) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.799mm][s]{tium, ante hegiram, 932 an.,}};
\node[anchor=base west] at (14.160,-63.373) {\fontsize{9.1}{10.9}\selectfont\bfseries 9 m., 17 d., 0 fract.};
\node[anchor=base west] at (67.162,-51.237) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[39.751mm][s]{Anni Coptorum, intercalatio-}};
\node[anchor=base west] at (64.029,-54.271) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.799mm][s]{nem habentes, secundum annos}};
\node[anchor=base west] at (63.987,-57.270) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[42.884mm][s]{hegirae conversi. Aerae initium,}};
\node[anchor=base west] at (63.945,-60.304) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[43.011mm][s]{ante hegiram, 337 an., 10 m.,}};
\node[anchor=base west] at (64.156,-63.373) {\fontsize{9.1}{10.9}\selectfont\bfseries 19 d., 45 fract.};
\node[anchor=base west] at (116.861,-51.237) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[28.702mm][s]{Anni Persarum, sine}};
\node[anchor=base west] at (113.940,-54.271) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.496mm][s]{intercalatione, secun-}};
\node[anchor=base west] at (113.771,-57.340) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.792mm][s]{dum annos heg. con-}};
\node[anchor=base west] at (113.940,-60.304) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.750mm][s]{versi. Aerae initium,}};
\node[anchor=base west] at (113.940,-63.408) {\fontsize{9.1}{10.9}\selectfont\bfseries \makebox[31.665mm][s]{p. heg., 9 a., 11 m., 9 d.}};
\node[anchor=center] at (18.175,-72.496) {\fontsize{10.8}{13.0}\selectfont \AR{سنون}};
\node[anchor=base] at (18.182,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=center] at (31.108,-72.792) {\fontsize{10.8}{13.0}\selectfont \AR{شهور}};
\node[anchor=base] at (31.489,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=center] at (42.947,-72.496) {\fontsize{10.8}{13.0}\selectfont \AR{ايام}};
\node[anchor=base] at (42.630,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=center] at (54.617,-71.734) {\fontsize{10.8}{13.0}\selectfont \AR{كسور}};
\node[anchor=base] at (54.469,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Fraction.};
\node[anchor=center] at (67.924,-72.453) {\fontsize{10.8}{13.0}\selectfont \AR{سنون}};
\node[anchor=base] at (68.030,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=center] at (81.146,-72.834) {\fontsize{10.8}{13.0}\selectfont \AR{شهور}};
\node[anchor=base] at (81.358,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=center] at (92.802,-72.496) {\fontsize{10.8}{13.0}\selectfont \AR{ايام}};
\node[anchor=base] at (92.569,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=center] at (104.592,-71.734) {\fontsize{10.8}{13.0}\selectfont \AR{كسور}};
\node[anchor=base] at (104.401,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Fraction.};
\node[anchor=center] at (117.962,-72.510) {\fontsize{10.8}{13.0}\selectfont \AR{سنون}};
\node[anchor=base] at (117.919,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=center] at (131.008,-72.475) {\fontsize{10.8}{13.0}\selectfont \AR{شهور}};
\node[anchor=base] at (131.452,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=center] at (143.150,-72.559) {\fontsize{10.8}{13.0}\selectfont \AR{ايام}};
\node[anchor=base] at (143.129,-77.202) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{7.126mm}\hspace{1.2pt}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{7.126mm}\hspace{1.2pt}\rule{.4pt}{7.126mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{30}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{961}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{10}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{25}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{366}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{11}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{28}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{19}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{2}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{12}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{60}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{990}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{12}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{396}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{1}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{2}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{48}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{3}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{28}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{90}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1020}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{1}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{425}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{2}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{10}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{77}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{5}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{14}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{120}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1049}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{2}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{16}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{454}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{3}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{19}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{106}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{7}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{0}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{150}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1078}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{3}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{25}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{483}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{4}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{28}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{135}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{8}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{16}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{180}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1107}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{5}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{512}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{6}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{7}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{164}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{10}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{2}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{210}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1136}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{6}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{13}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{541}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{7}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{15}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{193}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{11}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{18}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{240}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1165}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{7}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{21}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{570}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{8}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{24}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{223}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{0}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{29}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{270}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1194}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{9}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{0}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{599}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{10}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{3}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{252}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{2}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{15}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{300}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1223}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{10}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{628}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{11}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{12}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{281}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{4}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{1}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{330}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1252}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{11}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{18}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{658}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{15}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{310}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{5}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{17}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{360}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1282}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{0}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{21}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{687}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{1}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{24}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{339}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{7}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{3}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{390}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1311}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{2}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{0}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{716}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{3}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{3}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{368}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{8}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{19}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{420}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1340}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{3}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{745}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{4}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{11}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{397}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{10}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{5}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{450}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1369}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{4}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{17}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{774}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{5}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{20}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{426}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{11}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{21}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{480}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1398}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{5}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{26}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{803}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{6}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{29}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{456}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{1}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{2}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{510}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1427}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{7}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{15}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{832}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{8}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{8}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{0}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{485}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{2}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{18}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{540}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1456}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{8}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{14}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{861}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{9}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{16}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{514}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{4}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{4}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{570}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1485}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{9}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{22}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{890}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{10}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{25}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{543}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{5}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{20}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{600}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1514}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{11}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{1}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{30}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{919}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{12}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{4}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{15}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{572}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{7}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{6}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{630}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1544}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{0}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{0}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{949}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{1}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{7}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{45}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{601}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{8}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{22}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.95mm][r]{\smash{660}\hspace*{2.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.95mm][r]{\smash{1573}\hspace*{3.36mm}}\makebox[11.28mm][r]{\smash{1}\hspace*{4.20mm}}\makebox[11.33mm][r]{\smash{13}\hspace*{4.28mm}}\makebox[12.11mm][r]{\smash{45}\hspace*{5.06mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[14.88mm][r]{\smash{978}\hspace*{4.28mm}}\makebox[11.54mm][r]{\smash{2}\hspace*{4.39mm}}\makebox[11.24mm][r]{\smash{16}\hspace*{4.38mm}}\makebox[11.89mm][r]{\smash{30}\hspace*{4.91mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[15.29mm][r]{\smash{630}\hspace*{4.43mm}}\makebox[11.46mm][r]{\smash{10}\hspace*{4.46mm}}\makebox[12.23mm][r]{\smash{8}\hspace*{4.97mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{0.8686mm}\hspace{1.2pt}\rule{.4pt}{0.8686mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{5.458mm}\hspace{1.2pt}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{9.95mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{14.95mm}\hspace{11.28mm}\hspace{11.33mm}\hspace{12.11mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{14.88mm}\hspace{11.54mm}\hspace{11.24mm}\hspace{11.89mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{0.0mm}\hspace{15.29mm}\hspace{11.46mm}\hspace{12.23mm}\hspace{0.0mm}\rule{.4pt}{5.458mm}\hspace{1.2pt}\rule{.4pt}{5.458mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.98mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.98mm}{1.2pt}\par
\end{LBlock}

\LMark{\Nal{305}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 243r}}
\par\vspace{0.953mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\useasboundingbox (0,0) rectangle (149.190,-52.273);
\fill (0.000,0.000) rectangle (149.190,-0.422);
\fill (0.000,-0.773) rectangle (149.190,-0.914);
\fill (0.000,0.000) rectangle (0.141,-52.273);
\fill (0.562,0.000) rectangle (0.703,-52.273);
\fill (148.487,0.000) rectangle (148.628,-52.273);
\fill (149.050,0.000) rectangle (149.190,-52.273);
\fill (0.000,-24.229) rectangle (149.190,-24.369);
\fill (0.000,-51.816) rectangle (101.075,-52.273);
\fill (101.426,-70.104) rectangle (148.487,-70.561);
\fill (20.414,-44.450) rectangle (101.075,-44.591);
\fill (10.383,-24.369) rectangle (10.524,-52.273);
\fill (20.274,-24.369) rectangle (20.414,-52.273);
\fill (32.068,-44.591) rectangle (32.208,-51.816);
\fill (43.392,-44.591) rectangle (43.533,-51.816);
\fill (54.751,-44.591) rectangle (54.892,-51.816);
\fill (66.364,-24.369) rectangle (66.505,-52.273);
\fill (78.141,-44.591) rectangle (78.281,-51.816);
\fill (89.528,-44.591) rectangle (89.669,-51.816);
\fill (101.075,-24.369) rectangle (101.426,-52.273);
\fill (129.336,-24.369) rectangle (129.477,-52.273);
\fill (138.377,-24.369) rectangle (138.517,-52.273);
\node[anchor=center] at (74.478,-9.045) {\fontsize{13.8}{16.6}\selectfont \AR{جدول تحويل التواريخ بعضها الى بعض على مبسوطة العرب وشهورهم}};
\node[anchor=base] at (74.754,-16.962) {\fontsize{12.7}{15.2}\selectfont\bfseries Tabula conversionis aerarum in alias, secundum singulos Arabum annos};
\node[anchor=base] at (74.309,-20.772) {\fontsize{12.7}{15.2}\selectfont\bfseries et menses.};
\node[anchor=center,rotate=90] at (3.838,-38.255) {\fontsize{10.1}{12.1}\selectfont \AR{سنو العرب المبسوطة}};
\node[anchor=center,rotate=90] at (8.241,-38.361) {\fontsize{7.45}{8.9}\selectfont\bfseries Anni Arabum singuli.};
\node[anchor=center,rotate=90] at (13.321,-37.895) {\fontsize{11.0}{13.2}\selectfont \AR{كبائس العرب}};
\node[anchor=center,rotate=90] at (17.808,-38.467) {\fontsize{7.4}{8.9}\selectfont\bfseries Bisextiles Arabum.};
\node[anchor=center] at (43.102,-30.635) {\fontsize{9.85}{11.8}\selectfont \AR{مبسوطة السريان وهي مكبسة}};
\node[anchor=base] at (43.039,-36.329) {\fontsize{9.8}{11.8}\selectfont Anni singuli Syrorum};
\node[anchor=base] at (43.187,-39.469) {\fontsize{9.8}{11.8}\selectfont cum intercalatione.};
\node[anchor=center] at (83.891,-28.878) {\fontsize{9.85}{11.8}\selectfont \AR{مبسوطة الفرس وهي مطلقة}};
\node[anchor=center] at (83.933,-33.472) {\fontsize{9.85}{11.8}\selectfont \AR{غير مكبسة}};
\node[anchor=base] at (83.912,-39.469) {\fontsize{9.8}{11.8}\selectfont Anni singuli Persarum};
\node[anchor=base] at (83.869,-42.467) {\fontsize{9.8}{11.8}\selectfont sine intercalatione.};
\node[anchor=base] at (26.360,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=base] at (37.811,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=base] at (49.220,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=base] at (60.353,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Fract.};
\node[anchor=base] at (72.461,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Anni.};
\node[anchor=base] at (84.060,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Menses.};
\node[anchor=base] at (95.617,-49.064) {\fontsize{7.2}{8.6}\selectfont\bfseries Dies.};
\node[anchor=center] at (115.076,-36.583) {\fontsize{10.65}{12.8}\selectfont \AR{شهور العرب تستعمل}};
\node[anchor=center] at (115.499,-42.404) {\fontsize{10.65}{12.8}\selectfont \AR{في جميع التواريخ}};
\node[anchor=base west] at (104.958,-48.253) {\fontsize{9.4}{11.3}\selectfont \makebox[22.479mm][s]{Menses Arabum,}};
\node[anchor=base west] at (103.307,-51.252) {\fontsize{9.4}{11.3}\selectfont \makebox[24.172mm][s]{qui [conversioni-}};
\node[anchor=base west] at (103.392,-54.285) {\fontsize{9.4}{11.3}\selectfont \makebox[24.003mm][s]{bus] omnium ha-}};
\node[anchor=base west] at (103.477,-57.355) {\fontsize{9.4}{11.3}\selectfont \makebox[23.707mm][s]{rum aerarum in-}};
\node[anchor=base west] at (103.350,-60.318) {\fontsize{9.4}{11.3}\selectfont serviunt.};
\node[anchor=center,rotate=90] at (132.708,-47.928) {\fontsize{10.5}{12.6}\selectfont \AR{شهور}};
\node[anchor=center,rotate=90] at (136.624,-47.463) {\fontsize{9.8}{11.8}\selectfont Menses [harum aerarum].};
\node[anchor=center,rotate=90] at (141.986,-47.505) {\fontsize{10.25}{12.3}\selectfont \AR{ايام}};
\node[anchor=center,rotate=90] at (145.436,-47.463) {\fontsize{9.8}{11.8}\selectfont Dies.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.825mm}\hspace{1.2pt}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{4.825mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{4.825mm}\hspace{1.2pt}\rule{.4pt}{4.825mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{1}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{0}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{11}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{24}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{0}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{11}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{24}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{2}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{1}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{11}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{13}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{1}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{11}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{14}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{3}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{2}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{11}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{2}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{2}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{11}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{3}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{4}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{3}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{10}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{21}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{3}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{10}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{22}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{5}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{4}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{10}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{11}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{4}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{10}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{12}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{6}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{5}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{29}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{5}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{10}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{1}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{9.23pt}{al-Muḥarram}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{9.23pt}{1}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{9.23pt}{0}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{7}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{6}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{19}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{6}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{9}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{21}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{8}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{7}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{9}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{8}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{7}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{9}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{10}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{5.12pt}{Ṣafar}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{5.12pt}{1}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{5.12pt}{29}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{9}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{8}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{27}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{8}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{8}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{29}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{10}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{9}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{16}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{9}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{8}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{19}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{1.1pt}{Rabīʿ I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{1.1pt}{2}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{1.1pt}{29}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{11}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{10}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{8}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{5}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{10}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{8}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{8}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{12}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{11}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{7}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{24}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{11}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{7}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{27}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{3.31pt}{Rabīʿ II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{3.31pt}{3}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{3.31pt}{28}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{13}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{12}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{7}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{14}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{12}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{7}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{17}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{14}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{13}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{7}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{2}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{13}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{7}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{6}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-1pt}{Jumādā I}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-1pt}{4}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-1pt}{28}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{15}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{14}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{6}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{21}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{14}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{6}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{25}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{16}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{15}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{6}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{11}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{15}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{6}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{15}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{1.1pt}{Jumādā II}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{1.1pt}{5}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{1.1pt}{27}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{17}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{16}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{6}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{0}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{16}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{6}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{4}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{18}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{17}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{19}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{17}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{5}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{24}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-3.01pt}{Rajab}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-3.01pt}{6}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-3.01pt}{27}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{19}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{18}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{5}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{8}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{18}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{5}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{13}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{20}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{19}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{27}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{19}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{5}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{2}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-7.23pt}{Shaʿbān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-7.23pt}{7}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-7.23pt}{26}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{21}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{20}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{17}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{20}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{4}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{22}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{22}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{21}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{4}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{5}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{21}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{4}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{11}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-4.62pt}{Ramaḍān}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-4.62pt}{8}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-4.62pt}{26}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{23}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{22}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{3}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{24}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{22}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{4}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{0}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{24}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{23}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{3}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{14}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{23}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{3}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{20}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{25}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{24}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{3}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{3}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{24}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{3}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{9}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{4.72pt}{Shawwāl}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{4.72pt}{9}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{4.72pt}{25}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{2.226mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{2.226mm}\hspace{1.2pt}\rule{.4pt}{2.226mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{26}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{25}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{2}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{22}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{25}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{2}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{29}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{-6.83pt}{Dhū l-Qaʿda}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{-6.83pt}{10}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{-6.83pt}{25}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{27}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{26}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{2}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{11}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{30}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{26}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{2}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{18}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{28}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{27}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{2}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{0}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{15}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{27}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{2}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{7}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{29}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{B}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{28}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{1}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{20}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{0}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{28}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{1}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{27}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\hspace*{2.22mm}\smash{\raisebox{2.91pt}{Dhū l-Ḥijja}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{\raisebox{2.91pt}{11}}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{\raisebox{2.91pt}{24}}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.68mm][r]{\smash{30}\hspace*{3.22mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.75mm][c]{\smash{}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.72mm][r]{\smash{29}\hspace*{3.74mm}}\makebox[11.33mm][r]{\smash{1}\hspace*{3.88mm}}\makebox[11.36mm][r]{\smash{8}\hspace*{3.85mm}}\makebox[11.54mm][r]{\smash{45}\hspace*{4.03mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[11.71mm][r]{\smash{29}\hspace*{3.71mm}}\makebox[11.38mm][r]{\smash{1}\hspace*{3.87mm}}\makebox[11.48mm][r]{\smash{16}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{1pt}{\baselineskip}\hspace{0.0mm}\makebox[27.91mm][l]{\smash{\hspace*{2.22mm}}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.90mm][r]{\smash{}\hspace*{3.37mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.97mm][r]{\smash{}\hspace*{3.28mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{0.0713mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{0.0713mm}\hspace{1.2pt}\rule{.4pt}{0.0713mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{4.012mm}\hspace{1.2pt}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{9.68mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{11.72mm}\hspace{11.33mm}\hspace{11.36mm}\hspace{11.54mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{11.71mm}\hspace{11.38mm}\hspace{11.48mm}\hspace{0.0mm}\rule{1pt}{4.012mm}\hspace{0.0mm}\hspace{27.91mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{8.9mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{0.0mm}\hspace{9.97mm}\hspace{0.0mm}\rule{.4pt}{4.012mm}\hspace{1.2pt}\rule{.4pt}{4.012mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.19mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.19mm}{1.2pt}\par
\end{LBlock}

\LMark{\Nal{306}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 243v}}
\par\vspace{4.62mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (150.208,-68.783);
\fill (0.000,0.000) rectangle (150.208,-0.422);
\fill (0.000,-0.773) rectangle (150.208,-0.914);
\fill (0.000,0.000) rectangle (0.141,-68.783);
\fill (0.562,0.000) rectangle (0.703,-68.783);
\fill (149.505,0.000) rectangle (149.646,-68.783);
\fill (150.068,0.000) rectangle (150.208,-68.783);
\fill (0.000,-31.623) rectangle (150.208,-31.764);
\fill (0.000,-68.326) rectangle (150.208,-68.783);
\fill (12.733,-59.507) rectangle (149.505,-59.647);
\fill (12.733,-31.764) rectangle (12.874,-68.326);
\fill (21.901,-59.647) rectangle (22.041,-68.326);
\fill (30.854,-59.647) rectangle (30.995,-68.326);
\fill (40.724,-31.764) rectangle (40.864,-68.326);
\fill (49.714,-59.647) rectangle (49.854,-68.326);
\fill (59.577,-59.647) rectangle (59.718,-68.326);
\fill (67.896,-59.647) rectangle (68.036,-68.326);
\fill (76.574,-31.764) rectangle (76.715,-68.326);
\fill (85.739,-59.647) rectangle (85.880,-68.326);
\fill (95.455,-59.647) rectangle (95.595,-68.326);
\fill (103.816,-59.647) rectangle (103.956,-68.326);
\fill (112.535,-31.764) rectangle (112.675,-68.326);
\fill (121.850,-59.647) rectangle (121.990,-68.326);
\fill (131.629,-59.647) rectangle (131.769,-68.326);
\fill (139.947,-59.647) rectangle (140.088,-68.326);
\node[anchor=center] at (75.099,-12.481) {\fontsize{13.0}{15.6}\selectfont \AR{جدول اجتماعات الشمس والقمر في السنين العربية المجموعة}};
\node[anchor=base] at (74.810,-23.636) {\fontsize{12.85}{15.4}\selectfont\bfseries Tabula coniunctionum Solis et Lunae in annis Arabicis collectis.};
\node[anchor=center,rotate=90] at (4.036,-50.306) {\fontsize{11.2}{13.4}\selectfont \AR{السنون العربية المجموعة}};
\node[anchor=center,rotate=90] at (7.740,-50.158) {\fontsize{9.8}{11.8}\selectfont Anni Arabici collecti};
\node[anchor=center,rotate=90] at (11.021,-50.327) {\fontsize{9.8}{11.8}\selectfont [ab aera].};
\node[anchor=center] at (26.825,-37.585) {\fontsize{10.2}{12.2}\selectfont \AR{الاول}};
\node[anchor=center] at (26.825,-43.575) {\fontsize{10.2}{12.2}\selectfont \AR{ايام الزيادة على التاريخ}};
\node[anchor=base] at (26.719,-49.530) {\fontsize{9.7}{11.6}\selectfont I.};
\node[anchor=base] at (26.741,-52.564) {\fontsize{9.7}{11.6}\selectfont Dies incrementi};
\node[anchor=base] at (26.973,-55.598) {\fontsize{9.7}{11.6}\selectfont supra aeram.};
\node[anchor=center] at (58.554,-37.331) {\fontsize{10.2}{12.2}\selectfont \AR{الثاني}};
\node[anchor=center] at (58.554,-43.427) {\fontsize{10.2}{12.2}\selectfont \AR{وسطي النيرين}};
\node[anchor=base] at (58.575,-49.530) {\fontsize{9.7}{11.6}\selectfont II.};
\node[anchor=base] at (58.766,-52.564) {\fontsize{9.7}{11.6}\selectfont Amborum luminarium};
\node[anchor=base] at (58.829,-55.598) {\fontsize{9.7}{11.6}\selectfont motus medius.};
\node[anchor=center] at (94.594,-39.088) {\fontsize{10.2}{12.2}\selectfont \AR{الثالث}};
\node[anchor=center] at (94.594,-44.824) {\fontsize{10.2}{12.2}\selectfont \AR{خاصة القمر}};
\node[anchor=base] at (94.361,-50.871) {\fontsize{9.7}{11.6}\selectfont III.};
\node[anchor=base] at (94.721,-53.904) {\fontsize{9.7}{11.6}\selectfont Anomalia Lunae.};
\node[anchor=center] at (130.450,-40.294) {\fontsize{10.2}{12.2}\selectfont \AR{الرابع}};
\node[anchor=center] at (130.450,-44.993) {\fontsize{10.2}{12.2}\selectfont \AR{حركة العرض}};
\node[anchor=base] at (130.874,-50.976) {\fontsize{9.7}{11.6}\selectfont IV.};
\node[anchor=base] at (130.831,-54.046) {\fontsize{9.7}{11.6}\selectfont Motus latitudinis.};
\node[anchor=base] at (17.484,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Dies.};
\node[anchor=base] at (26.296,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Horae.};
\node[anchor=base] at (35.878,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Minuta.};
\node[anchor=base] at (45.198,-63.500) {\fontsize{7.1}{8.5}\selectfont\bfseries Signa};
\node[anchor=base] at (45.198,-65.758) {\fontsize{7.1}{8.5}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (54.942,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Gradus.};
\node[anchor=base] at (63.966,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Min.};
\node[anchor=base] at (72.270,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Sec.};
\node[anchor=base] at (81.231,-63.500) {\fontsize{7.1}{8.5}\selectfont\bfseries Signa};
\node[anchor=base] at (81.231,-65.758) {\fontsize{7.1}{8.5}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (90.847,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Gradus.};
\node[anchor=base] at (99.977,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Min.};
\node[anchor=base] at (108.253,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Sec.};
\node[anchor=base] at (117.285,-63.500) {\fontsize{7.1}{8.5}\selectfont\bfseries Signa};
\node[anchor=base] at (117.285,-65.758) {\fontsize{7.1}{8.5}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (126.852,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Gradus.};
\node[anchor=base] at (136.116,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Min.};
\node[anchor=base] at (144.851,-64.770) {\fontsize{7.1}{8.5}\selectfont\bfseries Sec.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.403mm}\hspace{1.2pt}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{6.403mm}\hspace{1.2pt}\rule{.4pt}{6.403mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{1}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{29\rlap{\textsuperscript{\textit{d}}}\hspace*{2.85mm}}\makebox[8.95mm][r]{1\rlap{\textsuperscript{\textit{h}}}\hspace*{4.32mm}}\makebox[9.80mm][r]{23\rlap{\textsuperscript{\textit{m}}}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{4\rlap{\textsuperscript{\textit{s}}}\hspace*{2.02mm}}\makebox[9.86mm][r]{22\rlap{°}\hspace*{3.38mm}}\makebox[8.32mm][r]{36\rlap{′}\hspace*{2.17mm}}\makebox[8.61mm][r]{31\rlap{″}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{4\rlap{\textsuperscript{\textit{s}}}\hspace*{2.09mm}}\makebox[9.72mm][r]{6\rlap{°}\hspace*{3.31mm}}\makebox[8.36mm][r]{9\rlap{′}\hspace*{2.25mm}}\makebox[8.65mm][r]{19\rlap{″}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{0\rlap{\textsuperscript{\textit{s}}}\hspace*{2.29mm}}\makebox[9.78mm][r]{2\rlap{°}\hspace*{3.53mm}}\makebox[8.32mm][r]{30\rlap{′}\hspace*{2.33mm}}\makebox[9.49mm][r]{58\rlap{″}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{31}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{1}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{6}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{1}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{5}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{11}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{2}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{10}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{9}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{3}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{55}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{2}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{61}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{2}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{9}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{33}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{50}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{11}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{11}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{0}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{5}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{19}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{6}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{91}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{2}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{8}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{18}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{2}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{29}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{9}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{11}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{50}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{6}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{10}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{121}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{2}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{9}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{26}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{8}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{7}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{12}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{41}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{8}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{7}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{14}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{151}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{3}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{11}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{4}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{59}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{47}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{5}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{13}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{31}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{9}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{18}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{181}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{3}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{0}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{13}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{28}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{26}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{3}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{14}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{22}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{10}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{55}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{22}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{211}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{3}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{1}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{21}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{57}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{5}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{0}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{15}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{12}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{12}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{19}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{26}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{241}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{4}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{2}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{30}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{25}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{44}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{10}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{16}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{3}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{13}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{30}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{271}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{4}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{4}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{8}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{54}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{23}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{8}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{16}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{53}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{15}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{7}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{34}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{301}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{4}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{5}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{17}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{23}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{3}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{6}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{17}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{44}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{16}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{38}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{331}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{5}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{6}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{25}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{51}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{42}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{4}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{18}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{34}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{17}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{55}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{42}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{361}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{5}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{8}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{4}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{20}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{22}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{1}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{25}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{19}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{19}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{47}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{391}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{5}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{9}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{12}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{49}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{1}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{11}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{20}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{15}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{20}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{51}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{421}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{6}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{10}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{21}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{17}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{40}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{9}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{21}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{5}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{22}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{7}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{55}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{451}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{6}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{11}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{29}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{46}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{19}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{7}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{21}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{56}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{23}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{31}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{59}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{481}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{6}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{1}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{8}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{14}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{58}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{5}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{22}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{46}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{24}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{56}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{3}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{511}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{7}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{2}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{16}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{43}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{37}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{2}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{24}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{23}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{36}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{4}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{26}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{20}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{7}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{541}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{7}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{3}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{25}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{12}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{16}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{0}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{18}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{24}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{26}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{0}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{27}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{44}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{11}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{571}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{7}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{43}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{5}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{3}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{40}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{55}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{10}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{12}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{25}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{16}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{8}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{29}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{8}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{15}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{601}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{8}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{3}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{6}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{12}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{9}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{34}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{8}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{6}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{26}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{6}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{5}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{0}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{32}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{19}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.03mm][r]{\smash{631}\hspace*{3.95mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.10mm][r]{\smash{29}\hspace*{2.85mm}}\makebox[8.95mm][r]{\smash{8}\hspace*{4.32mm}}\makebox[9.80mm][r]{\smash{23}\hspace*{4.60mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.92mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[9.86mm][r]{\smash{20}\hspace*{3.38mm}}\makebox[8.32mm][r]{\smash{38}\hspace*{2.17mm}}\makebox[8.61mm][r]{\smash{14}\hspace*{2.42mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.09mm][r]{\smash{6}\hspace*{2.09mm}}\makebox[9.72mm][r]{\smash{0}\hspace*{3.31mm}}\makebox[8.36mm][r]{\smash{26}\hspace*{2.25mm}}\makebox[8.65mm][r]{\smash{57}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.24mm][r]{\smash{1}\hspace*{2.29mm}}\makebox[9.78mm][r]{\smash{1}\hspace*{3.53mm}}\makebox[8.32mm][r]{\smash{56}\hspace*{2.33mm}}\makebox[9.49mm][r]{\smash{23}\hspace*{2.57mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{1.191mm}\hspace{1.2pt}\rule{.4pt}{1.191mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{5.274mm}\hspace{1.2pt}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{12.03mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{9.1mm}\hspace{8.95mm}\hspace{9.8mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{8.92mm}\hspace{9.86mm}\hspace{8.32mm}\hspace{8.61mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{9.09mm}\hspace{9.72mm}\hspace{8.36mm}\hspace{8.65mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{0.0mm}\hspace{9.24mm}\hspace{9.78mm}\hspace{8.32mm}\hspace{9.49mm}\hspace{0.0mm}\rule{.4pt}{5.274mm}\hspace{1.2pt}\rule{.4pt}{5.274mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{150.21mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{150.21mm}{1.2pt}\par
\end{LBlock}

\LMark{\Nal{307}}\begin{LBlock}{0.0mm}{0.0mm}

\DL{\CenterLine{f. 244r}}
\par\vspace{4.49mm}
\par\noindent\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=0pt,outer sep=0pt}]
\path (0,0) rectangle (149.718,-68.656);
\fill (0.000,0.000) rectangle (149.718,-0.422);
\fill (0.000,-0.773) rectangle (149.718,-0.914);
\fill (0.000,0.000) rectangle (0.141,-68.656);
\fill (0.562,0.000) rectangle (0.703,-68.656);
\fill (149.015,0.000) rectangle (149.156,-68.656);
\fill (149.578,0.000) rectangle (149.718,-68.656);
\fill (0.000,-31.411) rectangle (149.718,-31.552);
\fill (0.000,-68.199) rectangle (149.718,-68.656);
\fill (12.943,-59.436) rectangle (149.015,-59.577);
\fill (12.943,-31.552) rectangle (13.084,-68.199);
\fill (21.823,-59.577) rectangle (21.964,-68.199);
\fill (30.946,-59.577) rectangle (31.087,-68.199);
\fill (40.764,-31.552) rectangle (40.904,-68.199);
\fill (49.869,-59.577) rectangle (50.010,-68.199);
\fill (59.542,-59.577) rectangle (59.683,-68.199);
\fill (68.157,-59.577) rectangle (68.298,-68.199);
\fill (76.694,-31.552) rectangle (76.835,-68.199);
\fill (85.704,-59.577) rectangle (85.845,-68.199);
\fill (95.737,-59.577) rectangle (95.878,-68.199);
\fill (104.077,-59.577) rectangle (104.217,-68.199);
\fill (112.715,-31.552) rectangle (112.855,-68.199);
\fill (121.730,-59.577) rectangle (121.870,-68.199);
\fill (131.593,-59.577) rectangle (131.734,-68.199);
\fill (139.954,-59.577) rectangle (140.095,-68.199);
\node[anchor=center] at (74.246,-12.368) {\fontsize{13.2}{15.8}\selectfont \AR{جدول استقبالات الشمس والقمر في السنين العربية المجموعة}};
\node[anchor=base] at (74.584,-23.551) {\fontsize{12.85}{15.4}\selectfont\bfseries Tabula oppositionum Solis et Lunae in annis Arabicis collectis.};
\node[anchor=center,rotate=90] at (4.939,-50.052) {\fontsize{9.75}{11.7}\selectfont Anni Arabum collecti};
\node[anchor=center,rotate=90] at (8.262,-49.946) {\fontsize{9.75}{11.7}\selectfont [ab aera].};
\node[anchor=base] at (26.585,-43.194) {\fontsize{9.7}{11.6}\selectfont I.};
\node[anchor=base] at (26.508,-46.235) {\fontsize{9.7}{11.6}\selectfont Dies incrementi};
\node[anchor=base] at (26.762,-49.340) {\fontsize{9.7}{11.6}\selectfont supra aeram.};
\node[anchor=base] at (58.618,-43.406) {\fontsize{9.7}{11.6}\selectfont II.};
\node[anchor=base] at (58.780,-46.411) {\fontsize{9.7}{11.6}\selectfont Amborum luminarium};
\node[anchor=base] at (58.886,-49.481) {\fontsize{9.7}{11.6}\selectfont motus medius.};
\node[anchor=base] at (94.700,-44.965) {\fontsize{9.7}{11.6}\selectfont III.};
\node[anchor=base] at (94.636,-48.041) {\fontsize{9.7}{11.6}\selectfont Anomalia Lunae.};
\node[anchor=base] at (130.831,-45.050) {\fontsize{9.7}{11.6}\selectfont IV.};
\node[anchor=base] at (130.789,-48.069) {\fontsize{9.7}{11.6}\selectfont Motus latitudinis.};
\node[anchor=base] at (17.533,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Dies.};
\node[anchor=base] at (25.979,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Horae.};
\node[anchor=base] at (36.054,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Minuta.};
\node[anchor=base] at (45.332,-63.592) {\fontsize{7.25}{8.7}\selectfont\bfseries Signa};
\node[anchor=base] at (45.332,-65.850) {\fontsize{7.25}{8.7}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (54.998,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Gradus.};
\node[anchor=base] at (64.050,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Min.};
\node[anchor=base] at (72.552,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Sec.};
\node[anchor=base] at (81.351,-63.592) {\fontsize{7.25}{8.7}\selectfont\bfseries Signa};
\node[anchor=base] at (81.351,-65.850) {\fontsize{7.25}{8.7}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (90.988,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Gradus.};
\node[anchor=base] at (99.949,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Min.};
\node[anchor=base] at (108.458,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Sec.};
\node[anchor=base] at (117.277,-63.592) {\fontsize{7.25}{8.7}\selectfont\bfseries Signa};
\node[anchor=base] at (117.277,-65.850) {\fontsize{7.25}{8.7}\selectfont\bfseries zodiaci.};
\node[anchor=base] at (126.944,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Gradus.};
\node[anchor=base] at (136.038,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Min.};
\node[anchor=base] at (144.406,-64.685) {\fontsize{7.25}{8.7}\selectfont\bfseries Sec.};
\end{tikzpicture}\par
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{6.392mm}\hspace{1.2pt}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{6.392mm}\hspace{1.2pt}\rule{.4pt}{6.392mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{1}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{14\rlap{\textsuperscript{\textit{d}}}\hspace*{2.56mm}}\makebox[9.12mm][r]{7\rlap{\textsuperscript{\textit{h}}}\hspace*{4.10mm}}\makebox[9.75mm][r]{1\rlap{\textsuperscript{\textit{m}}}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{4\rlap{\textsuperscript{\textit{s}}}\hspace*{1.97mm}}\makebox[9.67mm][r]{8\rlap{°}\hspace*{3.03mm}}\makebox[8.61mm][r]{3\rlap{′}\hspace*{2.22mm}}\makebox[8.47mm][r]{15\rlap{″}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{9\rlap{\textsuperscript{\textit{s}}}\hspace*{1.88mm}}\makebox[10.03mm][r]{23\rlap{°}\hspace*{3.27mm}}\makebox[8.34mm][r]{13\rlap{′}\hspace*{2.23mm}}\makebox[8.57mm][r]{49\rlap{″}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{6\rlap{\textsuperscript{\textit{s}}}\hspace*{1.74mm}}\makebox[9.87mm][r]{2\rlap{°}\hspace*{3.08mm}}\makebox[8.36mm][r]{30\rlap{′}\hspace*{2.02mm}}\makebox[8.99mm][r]{58\rlap{″}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{31}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{7}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{5}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{16}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{31}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{54}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{7}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{14}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{40}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{3}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{55}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{2}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{61}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{7}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{6}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{25}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{0}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{33}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{5}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{15}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{32}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{5}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{6}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{91}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{8}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{8}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{3}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{29}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{13}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{3}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{16}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{24}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{6}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{43}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{10}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{121}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{8}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{9}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{11}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{57}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{52}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{0}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{17}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{16}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{8}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{14}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{151}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{8}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{10}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{20}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{26}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{31}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{18}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{8}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{9}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{31}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{18}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{181}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{9}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{11}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{28}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{55}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{10}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{8}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{19}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{0}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{10}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{55}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{22}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{211}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{9}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{1}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{7}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{23}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{50}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{19}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{52}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{12}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{26}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{241}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{9}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{2}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{15}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{52}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{29}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{4}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{20}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{43}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{13}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{43}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{30}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{271}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{10}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{3}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{24}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{21}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{8}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{1}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{21}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{35}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{15}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{34}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{301}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{10}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{5}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{2}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{49}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{48}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{11}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{22}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{27}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{16}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{31}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{38}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{331}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{10}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{6}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{11}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{18}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{27}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{9}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{23}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{19}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{17}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{55}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{42}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{361}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{11}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{7}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{19}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{47}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{6}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{7}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{24}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{11}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{19}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{19}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{47}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{391}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{11}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{8}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{28}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{15}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{46}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{5}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{25}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{3}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{20}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{43}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{51}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{421}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{11}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{10}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{6}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{44}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{25}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{25}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{55}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{22}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{7}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{55}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{451}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{12}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{11}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{15}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{13}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{4}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{0}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{26}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{47}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{23}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{31}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{59}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{481}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{12}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{0}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{23}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{41}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{44}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{27}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{39}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{24}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{56}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{3}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{511}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{12}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{2}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{2}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{10}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{23}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{8}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{11}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{28}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{31}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{10}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{26}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{20}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{7}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{541}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{13}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{3}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{10}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{39}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{2}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{5}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{29}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{23}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{6}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{27}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{44}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{11}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{571}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{13}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{21}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{4}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{19}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{7}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{42}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{3}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{29}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{30}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{15}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{2}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{29}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{8}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{15}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{601}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{13}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{41}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{5}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{27}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{36}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{21}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{1}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{23}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{31}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{7}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{11}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{0}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{32}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{19}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\DL{\hspace*{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[12.24mm][r]{\smash{631}\hspace*{3.70mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.81mm][r]{\smash{14}\hspace*{2.56mm}}\makebox[9.12mm][r]{\smash{14}\hspace*{4.10mm}}\makebox[9.75mm][r]{\smash{1}\hspace*{4.71mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[9.04mm][r]{\smash{7}\hspace*{1.97mm}}\makebox[9.67mm][r]{\smash{6}\hspace*{3.03mm}}\makebox[8.61mm][r]{\smash{5}\hspace*{2.22mm}}\makebox[8.47mm][r]{\smash{0}\hspace*{2.15mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{11}\hspace*{1.88mm}}\makebox[10.03mm][r]{\smash{17}\hspace*{3.27mm}}\makebox[8.34mm][r]{\smash{31}\hspace*{2.23mm}}\makebox[8.57mm][r]{\smash{59}\hspace*{2.12mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{0.0mm}\makebox[8.94mm][r]{\smash{7}\hspace*{1.74mm}}\makebox[9.87mm][r]{\smash{1}\hspace*{3.08mm}}\makebox[8.36mm][r]{\smash{56}\hspace*{2.02mm}}\makebox[8.99mm][r]{\smash{23}\hspace*{2.33mm}}\hspace{0.0mm}\rule[-\dp\strutbox]{.4pt}{\baselineskip}\hspace{1.2pt}\rule[-\dp\strutbox]{.4pt}{\baselineskip}}
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{1.185mm}\hspace{1.2pt}\rule{.4pt}{1.185mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.0mm}\rule{.4pt}{5.033mm}\hspace{1.2pt}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{12.24mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{8.81mm}\hspace{9.12mm}\hspace{9.75mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{9.04mm}\hspace{9.67mm}\hspace{8.61mm}\hspace{8.47mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{10.03mm}\hspace{8.34mm}\hspace{8.57mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{0.0mm}\hspace{8.94mm}\hspace{9.87mm}\hspace{8.36mm}\hspace{8.99mm}\hspace{0.0mm}\rule{.4pt}{5.033mm}\hspace{1.2pt}\rule{.4pt}{5.033mm}\par\nointerlineskip
\par\nointerlineskip\noindent\hspace*{0.00mm}\rule{149.72mm}{.4pt}\par\nointerlineskip\vspace{1pt}\noindent\hspace*{0.00mm}\rule{149.72mm}{1.2pt}\par
\end{LBlock}

\setcounter{footnote}{0}\NHead{T34}{\Nal{308}On pp. 299–307: general considerations}{On pp. 299\9040\023307: general considerations}

I must say briefly why I judge spurious these tables, all of which but one are missing in the \emph{Spanish version}\PrNote{1}{308}{I have dealt on pp. 218–20 with the two small spurious tables that give the longitudes and latitudes of the cities of North Africa and Spain.}.

The \emph{astrological rose}, so to speak, of p. 299 occupies fol. 197r of the codex; that is, it stands between the figure of the azimuths (p. 92) and the tables of the parallaxes of altitude (p. 93). Not only is it never mentioned by al-Battānī, but it is altogether useless to his work, since it deals with matters that belong to judicial astrology alone, not to the mathematical and astronomical computations of the astrologers. Moreover, at the end of the title one reads the words \AR{وليست من الام} «and it is not from the archetype», which can only mean that the rose was taken from other books\PrNote{2}{308}{In the circle of the \emph{houses} Mars is once denoted by the Persian word \emph{bahrām}, which al-Battānī never uses; but since the Arabic word \emph{mirrīkh} is used in all the other places of the rose, and they are very many, it is plain that this \emph{bahrām} comes not from the author of the rose but from one of the copyists.}.

The other tables are placed in the codex after the tables of pp. 187–188, which, according to the title of appendix \emph{E} (vol. I, p. 148: «on finding by means of the tables \emph{that we have placed at the end of the book} .....»), concluded the book, and in the Spanish version do conclude it. Nor can those tables be thought to have been moved wrongly by the copyists to the end of the work from another place in the book, since, as will appear from what follows, they quite certainly do not come from al-Battānī.

\textbf{Pp. 300–301} are said in their very title to be taken from the astronomical work of the Spanish Arab Maslama [al-Majrīṭī]\PrNote{3}{308}{Born, it seems, at Madrid, he lived at Córdoba and died in the year 398 (beginning 16 Sept. 1007).}. The table of the signs of the Arabs was not only useless in this place, since the same matter had already been treated in small tables on p. 7, but it is constructed on a principle altogether different from the one that al-Battānī sets out in vol. I, p. 145. — The table of the signs of the Persians is useless to al-Battānī, who does not use the Persian chronology and never mentions this table.

\textbf{P. 302} is altogether useless, since the signs of the years and months of the era of Dhū l-Qarnayn are already given on p. 8. In the titles, the names of the months given only in their \emph{Latin} form (cf. pp. 201–03) are very suspect, and so is the word \emph{al-Suryān}, unknown to al-Battānī, for the Syrians. Lastly, an inspection of the table shows that these signs refer to the Julian or Roman years of the era of Dhū l-Qarnayn counted not from the beginning of \emph{September}, as is al-Battānī's custom, but from \emph{October}.

\textbf{P. 303} is never mentioned by al-Battānī; moreover it rests on \emph{fixed} years\PrNote{4}{308}{Whether they are counted from the Alexandrian era, which al-Battānī uses, or from the era of Diocletian is not clear; both begin on a sixth weekday (Friday).}, whereas in his tables al-Battānī treats the Coptic years as \emph{wandering} years counted from the era of Dhū l-Qarnayn, as I noted on p. 205.

\textbf{Pp. 304–305} are mentioned nowhere in the chapters, and they refer to Roman and Coptic eras different from al-Battānī's, as I shall show in the particular notes. On p. 305, moreover, the suspect word \emph{al-Suryān} occurs.

\textbf{Pp. 306–307} are mentioned nowhere; they are likewise useless to al-Battānī, who in the chapter on computing the syzygies always uses the Roman years of Dhū l-Qarnayn or the Coptic years. And the reckoning by \emph{signs}, degrees, minutes, etc. (that is, not from the beginning of Aries but from the beginnings of the single signs) is altogether foreign to al-Battānī's usage; it does not occur even in the catalogue of the stars, in which Ptolemy, however, had followed this way of reckoning.

It is not improbable that the tables of pp. 302–307 too were copied from the work of Maslama, as is stated of pp. 300–301; \Nal{309}Maslama could not leave out tables of the syzygies for the years of the Hijra, since we know that he adapted the canons of others as well to the Arab years\PrNote{1}{309}{On the testimony of Ibn Abī Uṣaybiʿa II, 39, he issued the astronomical work of al-Khwārizmī anew, reducing to the Arab calendar the mean motions that the author had set out for the wandering years of Yazdajird.}.

\setcounter{footnote}{0}\NHead{T35}{On p. 299: the astrological rose}{On p. 299: the astrological rose}

The figure is very badly drawn in the codex: the two innermost circles, of the domiciles and of the exaltations, had run together into one, and the scribe had restored the number of five by splitting the circle of the triplicities into two. Not a few errors had also crept into the numbers, as anyone will readily see who compares the emended figure of the translation with the figure of the codex printed in vol. III, p. 244. — For lack of space I have used in the translation these symbols, which modern astronomers use:

{\small\LTab{lll}{{♄} Saturn & {⊙} Sun & {☾} Moon \\
{♃} Jupiter & {♀} Venus & {☊} Ascending node (\emph{Head}) \\
{♂} Mars & {☿} Mercury & {☋} Descending node (\emph{Tail}) \\}}

«The planets have a familiarity», says Ptolemy, \emph{Tetrabiblos} I, 18 (= I, 15 of the Frankfurt version), «with the parts of the zodiac by reason of the domiciles, triplicities, exaltations, terms and certain similar properties». These familiarities the figure of the codex sets out to show, with the faces added, which Ptolemy does not know.

\textbf{Terms.} — «Although the sign itself is under another's power and has the domicile of another», as Firmicus II, 6 relates, «yet its parts are divided among the single stars as if their own, and these parts are called the \emph{bounds} of the stars: the Greeks call these bounds \Gr{ὅρια}». In Arabic \emph{ḥadd} (pl. \emph{ḥudūd}), whence the \emph{termini} of our astrologers of the Middle Ages. A threefold doctrine of the terms or bounds is handed down in the \emph{Tetrabiblos} I, 21 (= I, 18 and 19 of the Frankfurt version)\PrNote{2}{309}{What the Greek astrologers thought on this matter is set out very well by Bouché-Leclercq, \emph{L'astrologie grecque}, pp. 206–215.}. The first is the \emph{Egyptian}, which, without any evident and certain principle, distributes the degrees of each sign unequally among the five planets\PrNote{3}{309}{Dorotheus of Sidon, Firmicus and Paul of Alexandria have this system only. The largest amount that falls to a planet is 12°, the smallest 2°.}. The second, the \emph{Chaldaean}, suited to the government of the triplicities, distributes the degrees of each sign on this principle: 8° + 7° + 6° + 5° + 4° = 30°. Neither pleases Ptolemy: he judges the Egyptian too irregular, the Chaldaean simpler and more probable; yet more credit is to be given to the Egyptian because of its ancient tradition. But afterwards he puts forward a \emph{third} doctrine, which he says he found in «an ancient volume partly consumed by age», and which is more rational than the Egyptian. — Although errors are not wanting in the numbers of the codex, it is easily recognized that this table of ours gives the terms of Ptolemy: I have emended everything on the authority of the \emph{Frankfurt} version of the Tetrabiblos, from which Bouché-Leclercq (p. 211, relying on the Greek-Latin edition received by Junctinus into the \emph{Speculum Astrologiae}) differs only in the sign of Gemini, assigning 6° to Jupiter and 6° to Mars\PrNote{4}{309}{The commentary of ʿAlī ibn Riḍwān (Haly Heben Rodan) agrees with Bouché-Leclercq; in Taurus, however, it assigns 2° to Saturn and 6° to Mars, and in Pisces 5° to Mars and to Saturn.}.

Among the Greeks the Ptolemaic system seems to have been adopted by Hephaestion of Thebes alone.

A \emph{fourth} system, called \Gr{κατὰ τὴν ἑπτάζωνον}, occurs in Vettius Valens.

The Arabs mostly follow the Egyptian system. For Albohazen I, 5 (pp. 15–16 of the editions of 1551 and 1571) observes: \Nal{310}«Although the ancient sages disagree about the terms and hold five opinions — one of which is that of the \emph{Egyptians}, another that of \emph{Ptolemy}, the third that of those \emph{of Babylonia}, the fourth that of the \emph{Indians}, the fifth that of \emph{Attarathyh} — yet the opinion of the greater part, and the more truthful and the more tested, is the opinion of the Egyptians, since few use the terms of Ptolemy, and all reject the opinions of the others altogether and do not deign to look at them, because they are far from the truth». Albumasar, \emph{Introductorium} V, 8: «some.... are the terms of the Egyptians, others of the Chaldaeans, others of Ptolemy, others of Aristotle\footnote{The print has «Aristotue».}, others of the Indians»; but he observes that the Egyptian are used most of all\PrNote{1}{310}{Afterwards he discusses the terms of the Egyptians in V, 9, and those of the Indians in V, 10. Chapter V, 11 is headed «on the terms of the Chaldaeans», but deals with the triplicities.}. Alcabitius I, 8 (f. aa 5v of the edition of 1485) gives only «the terms of the Egyptians, and they are said to be those of Hermes»; and ʿAlī ibn Riḍwān, in his commentary on the Tetrabiblos, states: «Hermes, Dorotheus, and Mellius\PrNote{2}{310}{Read Vellius, that is, Wālis (\Gr{Οὐάλης}, Vettius Valens).} and other astrologers chose the Egyptian terms rather than the others».

\textbf{Triplicities.} — The \Gr{τρίγωνα} of the Greeks, the \emph{trigona} or \emph{triquetra} of the Latins, the \emph{muthallathāt} (sing. \emph{muthallatha}) of the Arabs, which the translators of our Middle Ages mostly rendered, rather ineptly, \emph{triplicitates}. The twelve signs of the zodiac are divided into four equilateral triangles, so that each contains only signs of the same sex (masculine or feminine). Over each triangle two planets preside as lords, to whom a third planet is added as a kind of partner; of the lords (\Gr{οἰκοδεσπόται} or \Gr{τριγωνοκράτορες}, \emph{rabb}, pl. \emph{arbāb}) one holds the power (\Gr{οἰκοδεσποτεία}) by day, the other by night. In the figure the outer part of the circle shows the lords by day, the inner part the lords by night. For the scheme of the triplicities is this:

{\small\LTab{lll}{1st, fiery: & Aries, Leo, Sagittarius & with the sun (by day), Jupiter (by night), Saturn \\
2nd, earthy: & Taurus, Virgo, Capricorn & with Venus (by day), the moon (by night), Mars \\
3rd, airy: & Gemini, Libra, Aquarius & with Saturn (by day), Mercury (by night), Jupiter \\
4th, watery: & Cancer, Scorpio, Pisces & with Venus (by day), Mars (by night), the moon \\}}

On this division into triplicities there seems to be no disagreement; cf. \emph{Tetrabiblos} I, 19 (= I, 16 of the Frankfurt version), Firmicus II, 11, Zahel [= Sahl ibn Bishr], \emph{de interrogationibus} ch. I, p. 111v (Venice 1519, with ʿAlī ibn Riḍwān), Albumasar V, 11 (under the false title «on the terms of the Chaldaeans»), Alcabitius I, 4 (f. aa 3v–aa 4r), \emph{Propädeutik} 52–53, \emph{Mafātīḥ al-ʿulūm} 225–26, etc.\PrNote{3}{310}{On the doctrines of the Greeks, Bouché-Leclercq, pp. 199–205; on the agreement of the triplicities with the regions of the earth according to the Ptolemaic doctrine, ibid., pp. 338–46.}

\textbf{Faces.} — Unknown to Ptolemy, they are called by the Greeks \Gr{δεκανοί} or also \Gr{πρόσωπα} «faces, likenesses»\PrNote{4}{310}{Properly they are the planets that have the «face», or power, over the decans; often, however, they are not distinguished from the decans themselves.}; by the ancient Latins \emph{decani}; by the Arabs \emph{wajh} (pl. \emph{wujūh}) «face», \emph{ṣūra} (pl. \emph{ṣuwar}) «images»\PrNote{5}{310}{Properly this name denotes the \Gr{παρανατέλλοντα} of Teucer, that is, the constellations that rise above the horizon together with a given decan.}, \emph{darījān}\PrNote{6}{310}{In Alcabitius IV, 11 (f. dd 6r, where the Latin translator wrote \emph{adorogen}) it means the planet that is lord of the decan. The word is the Indian \emph{drekkāṇa}, which came from the Greek.}, \emph{dahaj}\PrNote{7}{310}{A Persian word meaning a decad.}; by the astrologers of the Middle Ages \emph{facies}, rarely \emph{decani}. They are the thirds of the signs; for the signs of the zodiac are divided into three equal parts of 10 degrees each, so that there are 12 × 3 = 36 decans or faces. \Nal{311}Among the Egyptians they were consecrated to particular gods; among the Greek astrologers, who departed from the ancient Egyptian tradition, they are assigned to the sun, the moon and the five planets on this principle: beginning from Mars, to whom the first 10° of Aries belong, the other heavenly bodies are placed in the order of the spheres. This system of the \emph{Greeks} is given by the figure of our codex; the same is found in Firmicus\PrNote{1}{311}{II, 4; but in IV, 22 he sets out the Egyptian decans, consecrated to gods.}, Paul of Alexandria, Demophilus, Alcabitius (I, 8, f. aa 5v–aa 6r), ʿAlī ibn Riḍwān (on the \emph{Tetrabiblos} I, 22), Albumasar V, 12, the \emph{Propädeutik} p. 53, Albohazen I, 3 (pp. 3–4); and on it rest the predictions of Pseudo-Abū Maʿshar about men and women according to the face that the ascendant occupied at the time of birth\PrNote{2}{311}{On pp. 12–13, where he deals with the ascendants of men, he wrongly assigns the faces of Aries to Saturn, Jupiter and Mars, who are the lords of the faces of Pisces; but on p. 63, dealing with the ascendants of women in Aries, he states the true lords.}.

Besides this system, which Albohazen I, 5 (p. 16) calls that of the Greeks, and Albumasar, loc. cit., that «according to the Persians, the Babylonians and the Egyptians», two others are mentioned by the Arab writers. «Likewise [the ancient sages] disagree», says Albohazen I, 5 (p. 16), «about the faces, and hold three opinions: one of which is that of the \emph{Greeks}, and it follows the order of the heavens, beginning from Mars; another is that of the \emph{Indians}, and it is begun upon the order of the triplicities; another is that of \emph{Alkindi}\PrNote{3}{311}{Al-Kindī died about the year 260 of the Hijra (AD 873–74).}: of these the first is the more truthful, and they agree on it, and the greater part of men uses it». — The Indian system is taught by Albumasar V, 13; although the printed Latin version suffers from corruptions\PrNote{4}{311}{«The Indians, however, have taken a different view: though they make the same division, they do not follow the same order in the distribution; for, each sign being divided into three, the second [face goes] to the lord of the 5th, the third to that of the 9th, in the order of the signs of the trigon. Thus in {♈} the first to {♂}, the second to {⊙}, the third to {♃}, and so on. And they think they do this rightly, so that the lords of the three signs taken by trigons rule in order over the three divisions of the signs; yet the former distribution [i.e. the Greek], celebrated by more frequent use, has prevailed».}, one certainly gathers that the lords of the faces are the seven planets, so arranged that first come the planets that have a domicile\PrNote{5}{311}{On the domiciles see below, p. 313.} in the signs of the first triplicity (Aries, Leo, Sagittarius), then those that have a domicile in the signs of the second triplicity (Taurus, Virgo, Capricorn), etc.; so the series is this: Mars, the sun, Jupiter, Venus, Mercury, Saturn, etc.

The system of al-Kindī is set out in another place of Albohazen (II, 2, p. 53), where one would least have expected it: «Further, the error into which Alkindus fell is that he denied the division of the ancient sages for the faces of the signs, and he says in that book of his of 4. \emph{aphorisms}\PrNote{6}{311}{Albohazen mentions this book on the same p. 53 thus: «He [al-Kindī] likewise erred in his book in the 9th chapter of 40 [sic] \emph{aphorisms}».} what we now set down word for word, as it is in that book. And each of the signs (he says) is divided into three parts, and in each part there are ten degrees, and these parts are called faces, because they are the significators of the faces; and the greater part of men gave the first face of Aries to Mars, the second to the sun, and the third to Venus; and so, according to this order, in all the faces of the signs, by the order of the heavens of the planets, one after another, until the last face of Pisces falls to Mars. But this division is not well laid down, nor does it agree with itself: for the first face of Aries follows the last face of Pisces, and so by this division two faces, one after the other, are given to one planet. But the division will be right and whole according to our understanding, as we have set it down in our larger book, which is called the \emph{Book of the secrets of the stars}, in which we have made the division of the faces by the order of the signs in this way: \Nal{312}we gave the first face of Aries to Mars, who is the lord\PrNote{7}{311}{Here \emph{lord} plainly means the planet that has the domicile.} of Aries, the second to Venus, who is the lady of Taurus, the third to Mercury, who is the lord of Gemini, and so on in sequence to the end of the signs; in the same way we would have the first face of the next fiery sign be Mars's, and by this order the last face of Scorpio will be Jupiter's, who is the lord of Pisces, and the last face of Pisces likewise Jupiter's, who is the lord of Pisces, and the division of the first face, that is, of Aries, returns to Mars. Thus far Alkindus»\PrNote{1}{312}{Albohazen observes this: «But I say that he who refutes did not understand soundly, because the last face of Pisces and the first face of Aries follow each other and belong to one planet, which does not happen in all the 12 signs except in this one alone; and he himself did not see or notice in his own division that faces follow one another in three places with Saturn, once in the sign of Cancer, again in the sign of Scorpio, and \emph{terra} [sic] in Pisces».}\footnote{Albohazen's \emph{terra} («earth») in the quotation of Nallino's footnote stands for \emph{tertia}, «the third [time]».}.

On the decans according to the Greek astrologers Bouché-Leclercq has treated pp. 215–35; on pp. 43–44 he also rightly claims an Egyptian origin for the decans, as does Fr. Boll, \emph{Sphaera}, pp. 81, 336–37 and 373, against the opinion of those (Hommel and Winckler) who, emending and explaining the texts arbitrarily, attribute the invention of the decans to the Babylonians. It should also be noted that for the ancient Egyptians the decans were a division of the celestial equator, not of the ecliptic (Bouché-Leclercq p. 220, Boll p. 316).

The Syriac writer Bardesanes, born in AD 154 and dead in 222, calls the faces by the Greek name \emph{deqansē} \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}}\PrNote{2}{312}{\emph{Bardesane l'astrologue, Le livre des lois des pays, texte syriaque et traduction française par F. Nau}, Paris 1899, p. 26, l. 18 of the text (p. 53 of the translation).}; in the eleventh or twelfth century AD the book of the \emph{Cause of Causes} has \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}} and \emph{parṣūphē} \RtoL{\Wd{SY}{ܦܪ̈ܨܘܦܐ}} (\Gr{πρόσωπα}). But in Barhebraeus, \emph{Astr. Syr.}, pp. 102 and 230 of the text, 86 and 198 of the translation, the word \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}} denotes the \emph{fixed stars}, which is strange enough and seems to me to be explained in this way. Among the Greek astrologers one frequently meets lists of the constellations that rise together with the single decans (\Gr{τὰ παρανατέλλοντα}), as appears from the fragments of Teucer\PrNote{3}{312}{In Boll, pp. 16–21; cf. the verses of John Camaterus (\Gr{ὁ Καματηρός}, twelfth century), ibid., pp. 25–30, and Abū Maʿshar in Arabic and German, ibid., pp. 490–539.} and many other writings; likewise lists of those that they called \Gr{παρανατέλλοντες}, that is, of the more notable fixed stars (\Gr{λαμπροὶ ἀστέρες}) that rise together with a given sign or a given degree of the zodiac\PrNote{4}{312}{Examples in Boll, pp. 6, 23–24, 368, 394.}, or also with a given decan. For these \Gr{παρανατέλλοντα}, «co-rising [signs]», and \Gr{παρανατέλλοντες}, «co-rising [stars]», were of great moment in predictions; therefore Demophilus, in Porphyry's \emph{Introductio in Cl. Ptolemaei opus de effectibus astrorum}, Basel 1559 (at the end of the commentary of Pseudo-Proclus on the Tetrabiblos), p. 199, observes: \Gr{Ὑπόκεινται τούτοις τοῖς δεκανοῖς οἱ εἰρημένοι ἐν τῷ ζωδιακῷ κύκλῳ παρανατέλλοντες}\footnote{The print has \Gr{Ὑπόκενται}; and \Gr{ζοδιακῷ}, which Nallino's Addenda et emendanda (Part II, p. XXX) correct to \Gr{ζωδιακῷ}.} «under these decans lie [the stars] that are called co-rising with the zodiac»\PrNote{5}{312}{On the use of the particle \Gr{ἐν} after \Gr{παρανατέλλειν} see Boll, p. 78.}; Paul of Alexandria, of the fourth century AD, has a chapter \Gr{περὶ τῶν λϛ}ʹ \Gr{δεκανῶν καὶ τῶν παρανατελλόντων ἐν αὐτοῖς ἀστέρων καὶ τῶν προσώπων αὐτῶν} «on the 36 decans, and the stars that rise with them, and the planets that are lords of the decans» (in Bouché-Leclercq p. 227, n. 3); Pseudo-Ptolemy in the \Gr{Καρπός} or \emph{Centiloquium}, no. 95: \Gr{κινδυνεύει τὰ παρανατέλλοντα ἑκάστῳ δεκανῷ δηλοῦν τὴν προαίρεσιν τοῦ γεννωμένου καὶ τὴν τέχνην ἣν μετέρχεται} «[the constellations] that rise with the single decans may signify the inclination of the native and the art to which he tends»; and in a certain Byzantine astrologer we find mentioned \Gr{τῶν παρανατελλόντων τὰ δεκανικὰ ἀποτελέσματα} «the decanic effects of the co-rising [stars or constellations]». A larger supply of examples is in Boll, pp. 77, 78, 79. Hence it came about that \Gr{οἱ παρανατέλλοντες} signified the \emph{fixed stars}, never the planets. — From the connection of the decans with constellations and with single stars, by then frequent, a new meaning of the word \RtoL{\Wd{SY}{ܕܩ̈ܢܣܐ}} could arise.

\Nal{313}\textbf{Domiciles.} — In Greek \Gr{οἶκοι} and also \Gr{τόποι}, \emph{domicilia} among the ancient Latins, in Arabic \emph{bayt} (pl. \emph{buyūt}), \emph{domus} and \emph{domicilia} among our astrologers of the Middle Ages. After Ptolemy (\emph{Tetrabiblos} I, 18 = I, 15 of the Frankfurt version) there is no disagreement among the astrologers about the domiciles; the twelve signs of the zodiac are so distributed among the seven planets that the sun and the moon receive one sign each, the others two each, as their houses, as it were, in which they may freely rejoice (\Gr{χαίρειν}). So the planet is the lord (\Gr{οἰκοδεσπότης}, \emph{ṣāḥib}, \emph{rabb}) of its domicile. As is gathered from the figure itself, the domiciles are these:

{\small\LTab{lll}{Leo — the sun & Sagittarius, Pisces — Jupiter & Libra, Taurus — Venus \\
Cancer — the moon & Scorpio, Aries — Mars & Gemini, Virgo — Mercury \\
Capricorn, Aquarius — Saturn &  &  \\}}

Cf. Bouché-Leclercq pp. 182–92; Boll pp. 233–34; Firmicus II, 2; Albumasar V, 3; Alcabitius I, 2 (f. aa 3); \emph{Propädeutik} p. 50; \emph{Mafātīḥ al-ʿulūm} p. 225; Muḥammad al-Sūsī, \emph{al-Mumtaʿ}, fasc. IX, pp. 4 and 8, etc.

\textbf{Exaltations.} — The \Gr{ὑψώματα} of the Greeks, the \emph{sublimitates} of Pliny, the \emph{altitudines} of Firmicus, the \emph{sharaf} (pl. \emph{ashrāf}) «elevation, dignity, glory» of the Arabs, whence the \emph{exaltationes} of the astrologers of the Middle Ages\PrNote{1}{313}{Albumasar V, 5–7 calls them \emph{principatus}; he also says at the beginning of the 5th chapter: «next the order requires us to treat that dignity of the stars which we call dominion, whether others call it kingdom or power or by whatever other name».}. The exaltation is the sign of the zodiac in which a planet has its greatest power (so Ptolemy, \emph{Tetrabiblos} I, 20 = I, 17 of the Frankfurt version; \emph{Propädeutik} pp. 50–51; \emph{Mafātīḥ al-ʿulūm} p. 225), or a particular degree of that sign (as most astrologers hold). On the signs all agree; on the degrees there is perhaps a disagreement only in the exaltation of Saturn. The numbers gathered from Albumasar V, 5 («on the dominion of the stars according to the other astrologers»), Alcabitius I, 3 (f. aa 3v), al-Akhḍarī pp. 61–63, Muḥammad al-Sūsī, loc. cit., the Jew Ibn Ezra (\emph{Opera astrologica}, Venice 1507, p. iv f.), and this Escorial codex of ours (where in Cancer \AR{يد} 14° stands wrongly for \AR{يه} 15°) agree entirely with the amounts set out in the poem of Dorotheus of Sidon\PrNote{2}{313}{See Bouché-Leclercq p. 195 (on pp. 192–199 he sets out the Greek doctrine of the exaltations).}:

{\small\LTab{ll}{of the sun in 19° of Aries & of Mars in 28° of Capricorn \\
of the moon in 3° of Taurus & of Venus in 27° of Pisces \\
of Saturn in 21° of Libra & of Mercury in 15° of Virgo \\
of Jupiter in 15° of Cancer &  \\}}

Yet the exaltation of Saturn is placed in 20° (instead of 21°) of Libra by Pliny\PrNote{3}{313}{\emph{Hist. Nat.} II, 16, who wrongly puts the exaltation of the sun in the XXIXth (instead of the XIXth) degree of Aries, that of the moon in the IVth (instead of the IIIrd) of Taurus, that of Venus in the XVIIth (instead of the XXVIIth) of Pisces.}, Firmicus (II, 3) and the Indian Varāhamihira\PrNote{4}{313}{\emph{Laghu-Jātaka}, in A. Weber, \emph{Zur Geschichte der indischen Astrologie} (Indische Studien, vol. II, 1853), p. 277 f.; likewise in al-Bīrūnī, \emph{India}, vol. II, p. 217 of the translation ({⊙} in 10° of Aries). The Indians call the sign of the exaltation \emph{uccastha}, the particular degree of the exaltation \emph{paramoccastha}.}; this, then, seems to be a very old error.

Al-Balʿamī, who in the year 352 of the Hijra (AD 963) reduced the annals of al-Ṭabarī to an epitome in Persian, thinks that these exaltations were the places of the planets at the time when the world was created\PrNote{5}{313}{\emph{Chronique d'Abou Djafer Mohammed.... Tabari, traduite sur la version persane d'Abou ’Ali Mohammed.... Bel'ami par H. Zotenberg}, Paris 1867–74, vol. I, p. 3.}; his numbers agree with ours, except for the sun, which he places in 29° of Aries.

Albumasar V, 5, Alcabitius, loc. cit., the Escorial codex and the \emph{Mafātīḥ al-ʿulūm}, loc. cit., also assign an exaltation to the nodes of the moon, namely to the Head in 3° of Gemini, to the Tail in 3° of Sagittarius. This I have not found among the Greeks.

\Nal{314}Albumasar V, 7 teaches the dominions of the stars «according to Hermes after Abidemon», which do not differ from the Ptolemaic ones already set out by Albumasar himself in V, 6 («on the dominion of the stars according to Ptholomeus»).

In the place diametrically opposite to its exaltation a planet enjoys the least authority; that place is therefore called \Gr{ταπείνωμα, ταπείνωσις}, rarely \Gr{κοίλωμα}, by the Greeks, \emph{deiectio} by the Latins, \emph{hubūṭ} by the Arabs, \emph{casus} by the astrologers of the Middle Ages.

\setcounter{footnote}{0}\NHead{T36}{On p. 300: the signs of the years and months of the Arabs}{On p. 300: the signs of the years and months of the Arabs}

The table covers only the first 210 years, because after 210 years the signs repeat in their former order; see vol. I, p. 323. In constructing this table Maslama used a device different from al-Battānī's: he deliberately diminished by one the signs of the years, both single and collected, and increased by one the signs of the months. So one must proceed thus: if you seek the beginning of any month of any year of the Hijra, add the sign of the month to the sign of the year; but if you seek the beginning of the year, add to its sign the sign of the first month (al-Muḥarram), that is, 1. — To give an example, I seek the beginning of the year 680. 680 = (210 × 3) + 50; so I enter the table with 50, to which the sign 1 answers. When 1, the sign of al-Muḥarram, is added, 2 results; therefore the beginning of the year 680 was a second weekday, or Monday.

It would have been simpler, since Maslama has a year 0, to take nothing from the signs of the years and to add nothing to the signs of the months. — A table equal to this one stands at the beginning of the Spanish version of the tables of al-Zarqālī (\emph{Libro de las tablas del Zarquiel}), f. 94r of the same codex that contains the Spanish version of al-Battānī.

\setcounter{footnote}{0}\NHead{T37}{On p. 301: the signs of the Arabs and of the Persians}{On p. 301: the signs of the Arabs and of the Persians}

I. \textbf{The signs of the Arabs.} — As in the preceding table, the signs of the years are diminished by one, those of the months increased. So one must proceed in the same way; but the division by 210 is avoided. Yet the former table can be called perpetual.

II. \textbf{The signs of the Persians.} — They serve for the era of Yazdajird, whose years always comprise 365 days; and since 365 = (7 × 52) + 1, plainly after 7 complete years the signs repeat in their former order, and a cycle of seven years suffices for ever. So the use of the table is this: divide the number of the given year by 7; the remainder will show the column from which the sign is to be taken. The beginning of the month Tīr-māh of the year 200 is sought; 200 = (7 × 28) + 4, so from column IV the number 5 is taken, which means that that month began on a fifth weekday, or Thursday. — The months of the Persians consist of thirty days each; the five intercalary days, according to the common usage, are placed after the end of Ābān-māh, as is gathered from the table itself. There are, however, among the Arab astronomers some who for convenience put the intercalary days at the end of the year, as Ulugh Beg does, p. 20 of the text, 19 of the translation.

\setcounter{footnote}{0}\NHead{T38}{On p. 302: the signs of the Syrians or Romans}{On p. 302: the signs of the Syrians or Romans}

On the name \emph{al-Suryān}, «Syrians», and on the Latin names of the months in this table I have spoken briefly on p. 308.

Part of the title, «\emph{the intercalation being put in the month of December according to the method of the Romans}», is a most inept interpolation; \Nal{315}the signs of the table themselves show that the intercalation is always put at the end of February, for in common years (in which February comprises 28 = 7 × 4 days) the signs of February and March are equal, while in leap years (since 29 = 7 × 4 + 1) the sign of March exceeds the sign of February by one. The signs of January, on the other hand, always exceed those of December by three; for December consists of 31 = (7 × 4) + 3 days. — But a witless reader, seeing the leap years marked in the table between the column of December and the column of January, did not understand the construction of the table and thought that the intercalation was made at the end of December and that the month had 32 days. A thing altogether unheard of in chronology! But it is even more remarkable that the same most foolish error was propagated by later writers of Spain and western Africa on astronomical and chronological matters. Writing the \emph{Libro de las taulas alfonsíes} by order of Alfonso X, about AD 1272, Yhuda son of Moses and Rabiçag Aben Cayut (ch. II; in \emph{Libros del saber de astronomia}, vol. IV, p. 121) relate this of the Roman years: «They disagree about the month to which they should add the bissextile day; for some add it to the month of December, others to February. So [that is, to February] all the Romans do now in this our time; so we too have laid it down in these our tables»\PrNote{1}{315}{«Et son desacordados en el mes do an de annadir el bissiesto. porque ay algunos dellos que lo annaden en el mes de deciembre. et otros ay que lo annaden en el mes de hebrero. Et ansí lo fazen agora todos los romanos en este nuestro tiempo. et assí lo possiemos nos en estas nuestras tablas».}. Muḥammad al-Sūsī, \emph{al-Mumtaʿ fī sharḥ al-Maqnaʿ}, Fez 1313 H, fasc. III, p. 3, dealing with the \emph{ʿajamiyya} «foreign» or Julian year\PrNote{2}{315}{Which begins with January; the year of the era of the Seleucids, which begins with October, he calls the year of the Romans.}, in the commentary on the verse\footnote{The verse says that its days are \AR{سهص}, that is, 365 (in the western abjad, where \AR{س} is 300, \AR{ه} 5 and \AR{ص} 60), and a quarter, by intercalation, and that the Romans added [the day] to Subāṭ.}

\LArab{ايّامُها سَهْصٌ ورُبْعٌ كَبْسَا وزاده الرومُ سُباطَ حِسَّا}

says: «a quarter of a day because of the intercalation that we find at the end of the fourth year, so that the year then has 366 days; and this is what is commonly known (\AR{هاذا هو المشهور}). But the Romans add this quarter not at the end of the year but at the end of \emph{subāṭ} or February, which in the fourth year has 29 days». Likewise VI, 1: «because December has 32 days in the year of intercalation». Muḥammad al-Sūsī himself, \emph{al-Maṭlaʿ ʿalā masāʾil al-Maqnaʿ} (in the margin of the preceding work), V, 4–5, on the same verse:

\LArab{وزاده الروم سباط اي ان نصارى مدينة رومة يزيدون هذا اليوم الذي ينشأ من الكبس في آخر شهر سباط وهو فبرائر ..... واما اليونانيون والاسكندريون فانهم يزيدونه في آخر دجنبر فيكون من اثنين وثلاثين يوما وهو المشهور المعمول به عندنا وتركنا ذكره في البيت لشهرته ولم نذكر الا خلافه}

«[The words of the verse] \emph{and the Romans add it to the month subāṭ} mean that the Christians of the city of Rome add this day, which arises from the intercalation, at the end of \emph{subāṭ} or February ..... But the Greeks\PrNote{3}{315}{So, rightly, the edition of this little book \emph{al-Maṭlaʿ} printed at Tunis in 1302 H, which is less good than the Moroccan one. The Fez edition has \AR{اليمانيون}. — The little book was written in the year 1947 of the Seleucids (beginning 1 Oct. AD 1635), or 1046 of the Hijra (beginning 4 June 1636), as the author notes in V, 6, margin (= p. 11 of the Tunis edition).} and the Alexandrians add it at the end of December, which then has 32 days; this is what is commonly known and is used\PrNote{4}{315}{So the Tunis edition; the Moroccan one has \AR{والعمل}.} among us, but because of its very fame I did not mention it in the verse, setting out only the other usage». — Similarly Muḥammad ibn al-Ṭayyib al-ʿAlamī (d. in the year 1134 or 1135 H), \emph{al-Anīs al-muṭrib fīman laqītuhu min udabāʾ al-Maghrib}, Fez 1315 H, p. 112, mentioning by chance the «Roman» (\AR{بالرومية}) names of the months of the «foreign» year\PrNote{5}{315}{\emph{Yannāʾir, fabrāʾir, mārs, ibrīl, māyuh, yunyuh, yulyuh, ghusht, shutanbir, aktūbir, nuwanbir, dujanbir}. I have dealt with these names on pp. 201–03.}, teaches: «but December sometimes, namely in the year of intercalation, has 32 days», and he always gives February 28 days. — Lastly, in the eleventh or twelfth century of the Hijra (the seventeenth or eighteenth AD), Saḥnūn al-Wansharīsī, p. 16: \Nal{316}«[from the quarters of a day] a day is gathered in four years, which is added at the end of December, so that this has 32 days in a leap year ...... The days of the foreign year are 365 and a quarter of a day; and this [¼] is the amount by which the sun, at its setting on the night of the Sabbath, delayed for Joshua (eternal salvation be his) as he fought against the Giants (\emph{al-jabābira}); and it delayed only because he feared that the Sabbath would come in and the battle be hindered by it. When the quarters of a day are gathered, a whole day arises for you in four years, which is added at the end of that fourth year, called bissextile, so that it has 366 days. The foreigners of Spain (\emph{ʿajam al-andalus}) place that day at the end of December; therefore January of the year that follows the intercalation comes in on the third day with respect to the beginning of the year to which that day was added at its end».

Since the first month in the table is October, and the sign of October in the first year is 2, it is certain that the era of Dhū l-Qarnayn or of the Seleucids is considered here according to the \emph{common} usage (different from al-Battānī's), whose beginning is a second weekday, or Monday, 1 October 312 BC. The table also differs from al-Battānī's on p. 8 in that it gives the true signs, not signs deliberately diminished by one. It agrees with the tables of al-Bīrūnī, \emph{Chron.} p. 195 of the text, 175 of the translation, and of Ulugh Beg, p. 18 of the text, 17 of the translation, which, however, do not give the convenient survey of the numbers divisible by 28. On this cycle of 28 years see vol. I, p. 323.

\setcounter{footnote}{0}\NHead{T39}{On p. 303: the signs of the Copts}{On p. 303: the signs of the Copts}

What this Coptic era is, provided with fixed or Julian years, is not quite clear. From the sign of the first month, Thōth (\emph{Tūt}), it appears that the beginning of the era was a sixth weekday, or Friday; this fits both the era of Augustus mentioned by al-Battānī (vol. I, pp. 244–45) and the era of Diocletian, still in force among the Copts today, whose epoch is Friday, 29 August AD 284. It is likely, however, that the author (Maslama?) had in mind the era of \emph{Diocletian}, because this is the one indicated in the following table. Nor must it be forgotten that the era of Augustus was of almost no use among the Arabs (vol. I, p. 245).

\setcounter{footnote}{0}\NHead{T40}{On pp. 304–305: the conversion of the eras into one another}{On pp. 304\9040\023305: the conversion of the eras into one another}

What these eras are is gathered with the greatest certainty from the first table. Let the epoch of the Hijra be 15 July AD 622, according to the usage of the Arab astronomers and of the preceding tables; that is, the 196th day of the year 622 begun, or 621 complete Julian years and 196 days after the birth of Christ. The title of the Roman column\PrNote{1}{316}{On the word \emph{al-Suryān}, «Syrians», which occurs on p. 305, see pp. 308 and 314.} gives for the beginning of the Roman era an interval of 932 Julian years, 9 months, 17 days before the Hijra; therefore

{\small\LTab{lrl}{ & 932 & complete Julian years + 287 days \\
less & 621 & complete Julian years + 196 days \\
\midrule
 & 311 & complete Julian years + 91 days before the birth of Christ. \\}}

So the epoch of the era is 1 October 312 BC; it is the era of \emph{Dhū l-Qarnayn} or \emph{of the Seleucids}, according to the \emph{common} usage.

\Nal{317}The title of the column puts between the era of the Copts and the era of the Hijra an interval of 337 Julian years and 319 days. Therefore

{\small\LTab{lrl}{epoch of the Hijra & 621 & complete years + 196 days after the birth of Christ \\
epoch of the era & 337 & complete years + 319 days before the Hijra \\
\midrule
 & 283 & complete years + 242 days after the birth of Christ. \\}}

So the epoch of the Coptic era, since the year AD 284 is a leap year, falls on Friday, 29 August AD 284, which is the epoch of the era of the \emph{Martyrs} or \emph{of Diocletian}.

Between the era of the Hijra and the Persian era the table sets 9 \emph{wandering} years, 11 months, 9 days, or 3624 days, which are the known interval between the Hijra of the Arab astronomers and the era of \emph{Yazdajird} (whose epoch is Tuesday, 16 June AD 632). Cf. vol. I, p. 69.

The \emph{fractions} are sixtieths of a day; therefore 45′ = ¾ of a day.

In this table the Roman, Coptic and Persian \emph{months} are always taken to have \emph{thirty} days. So the Roman and the Coptic year consist of 12 months, 5 days and ¼ (or 15′) of a day; the Persian year of 12 months and 5 days. Hence one understands the discrepancy of − 5 days or − 5¼ in the interval between two successive lines whenever one passes from a number of months 11 or 12 + \emph{x} days to months 1 or 0 with the increase of a whole year; and one also understands why under 60 in the Roman column there stand (990\textsuperscript{\itshape a}) 12\textsuperscript{\itshape m} 4\textsuperscript{\itshape d} 30′, and under 600 in the Coptic column (919\textsuperscript{\itshape a}) 12\textsuperscript{\itshape m} 4\textsuperscript{\itshape d} 15′.

— The table was perhaps completed at the year 600 of the Hijra. An inept \emph{interpolator} wanted to extend it; but, not knowing what I have just set out, he worked in the Roman and Coptic columns as though the year consisted of 12 months only, and in place of the correct numbers that I have adopted he put:\footnote{In the first number the print has an italic l after 10 for the d of the days.}

{\small\LTab{rrrr|rrrr}{1544\textsuperscript{\itshape a} & 0\textsuperscript{\itshape m} & 10\textsuperscript{\itshape d} & 15′ & 928 (sic) & 1\textsuperscript{\itshape m} & 13\textsuperscript{\itshape d} & 0′ \\
1573 & 1 & 19 & 0 & 967 (sic) & 2 & 21 & 45 \\}}

Strangely, the \emph{Spanish version} too gives both these spurious tables, f. 36r, which have crept in after the concordance of the years of the Hijra and of the Romans; but the collected years of the Hijra cover only the interval of time from 330 to 600. The titles of the columns for the collected years are these:

{\small\LTab{l>{\raggedright\arraybackslash}p{125mm}}{1st & Annos de Alexandre el macedonio. que son bissiestos. (Years of Alexander the Macedonian, which are bissextile.) \\
2nd & Annos de declacianos. et son bissiestos. (Years of the Diocletians, and they are bissextile.) \\
3rd & Annos de diezdeiart. et non son bissiestos. (Years of Yazdajird, and they are not bissextile.) \\}}

The title of the column of the Syrians for the single years:

\LCenter{Todos los annos bissiestos. Romanos et egipcianos. (All the years bissextile. Romans and Egyptians.)}

The scribe of the codex, not understanding what the fractions were, called them \emph{defflectiones}.

\setcounter{footnote}{0}\NHead{T41}{On pp. 306–307: the syzygies in the Arab years}{On pp. 306\9040\023307: the syzygies in the Arab years}

In the table of the conjunctions, the last ten lines of the motion in latitude are full of errors and gaps in the codex; it is easy to restore them both by computation and by comparison with the numbers of the oppositions, from which they must differ by exactly 6 signs\footnote{The print has 6°; the columns IV of the two tables, the motion in latitude, differ by six signs (6\textsuperscript{\itshape s}, 180°).}. — In the table of the oppositions the last 12 numbers of the seconds of col. II and the last 11 of the minutes of column IV are affected by not a few errors. — From what elements the tables were constructed is not clear. — On the arcs of the ecliptic given by \emph{signs}, degrees, etc., see p. 308.

\LFig{\begin{tikzpicture}[x=1pt,y=1pt]
\draw[line width=0.5pt] (-63.7,0) -- (63.7,0);
\foreach \s in {-1,1}
  \fill (16.2*\s,0) .. controls (11*\s,0.35) and (7.6*\s,1.3) .. (6.3*\s,1.2) .. controls (5.4*\s,1.1) and (5.4*\s,-1.1)
    .. (6.3*\s,-1.2) .. controls (7.6*\s,-1.3) and (11*\s,-0.35) .. cycle;
\fill (0,0) ellipse[x radius=3.2, y radius=1.3];
\end{tikzpicture}}

\clearpage\PartTwo\NalPart{glo}{Nallino’s glossary}{Nallino\9040\031s glossary}{\linespread{1.17}\selectfont\Nal{319}I have dealt very briefly with al-Battānī's language in vol. I, p. XLV; a few things remain to be noted.\footnote{The references to the Arabic text (Part III), which the print gives in Arabic figures with the line in small figures, are given in European figures: 17$_{5}$ is p. 17, l. 5.} Of the \emph{feminine} gender are (besides \AR{رجْل}, \AR{عين}, \AR{يد}, which occur more than once in the catalogue of the fixed stars, and \AR{اصبع} and \AR{قوس}): \AR{أُذْن} 256, 271 twice; \AR{فخذ} 245, 248 three times, 250, 262, 270, 272 three times, 273; \AR{أرنب} 269 several times; \AR{قدم} 250, 259 twice, 272; \AR{ذراع} 248 twice, 272; \AR{كتف} 247, 248, 250, 251 three times, 252, 253, 263 twice, 267 three times, 271 twice; \AR{ساق} 251, 262, 263 twice, 264.

Of the \emph{masculine} gender, on the other hand:

\AR{جناح} 249 three times, 259 twice, 271 twice; \AR{قرن} 256 five times (fem. 262); \AR{ساعد} 247, 248, 272; \AR{مرفق} 247, 248, 267; \AR{ضِلْع} 253 three times, 259; \AR{منكب} 253; \AR{عرقوب} 250 last line but one, 251 twice, 254 twice, 272.

The collective \AR{دَرَجٌ} (from which the noun of unity \AR{دَرَجَةٌ} is formed) is always construed as a feminine singular by al-Battānī and the other astronomers; cf. Nöldeke, \emph{Zur Grammatik des klassischen Arabisch}, Vienna 1896, p. 84.

That in the Escorial codex the nominative of the dual ends in \AR{يْن} and that of the plural in \AR{ين} always in the numerals, and not seldom in nouns and adjectives, I pointed out in vol. I, p. LXI; since this is to be put down to the copyist rather than to the author, I corrected it in editing the text\PrNote{1}{319}{Cf. on this matter A. Müller, \emph{Ueber Text und Sprachgebrauch von Ibn Abī Uṣeibiʿa's Gesch. der Aerzte} (Sitzungsber. d. k. bayer. Akad. d. WW., philosoph.-philol. Cl., 1884), pp. 914–15.}. But the nominative \AR{سطري العدد} etc., which occurs very often and constantly in the tables, was undoubtedly written so by al-Battānī himself; for the same usage prevails among the other astronomers and mathematicians. — The faulty agreement of the numerals with the gender of the nouns, which is often found in the codex, I did not wish to keep, since it hardly comes from al-Battānī. — On \AR{اوّلة} see the Glossary s. v. — Worth noting are the sexagesimal fractions of the lower orders contained in the small table on p. 10, and above all \AR{عواشرين}, «sixtieths of the twentieth order».

\Nal{320}The letters by which points, lines, arcs and geometrical figures are designated are treated as in an epexegetical genitive (\AR{اضافة تفسيريّة}); hence \AR{قوْسَا اب و ج د}, \AR{خطُّ ب ج}, etc., as always among the mathematicians. — The improper annexations that the grammarians mention with the cardinal numbers\PrNote{1}{320}{Fleischer, \emph{Kleinere Schriften}, II, 48–54.} we find with fractions too: \AR{الربْع يوم} 62$_{12}$, 191$_{6}$; \AR{الربْع اليوم} 61$_{18}$, 62$_{13}$, 63$_{5,\,18,\,21}$, 193$_{4}$; \AR{الخُمْسَيْ ساعة} 63$_{18}$; \AR{الثُّلْثَيْ يوم والربْع يوم} 63$_{3}$; \AR{النصف والربْع ساعة} 65$_{9-10}$; \AR{الثُّلْث عُشْرٍ} 91$_{21}$; \AR{ذلك النصف السدس} 132$_{2}$\PrNote{2}{320}{Ḥabash, f. 124r: \AR{معرفة ذلك بالنصف سدس}.}. — Other scarcely regular constructions with numbers occur too: \AR{تلك السبعة الاجزاء وثلثي جزء} 182$_{18}$; \AR{على المائتين وواحد ونصف} 183$_{5}$; \AR{على المائتين والواحد ونصف} 184$_{15}$; \AR{على المائتين وواحد ونصف الذي هو قُطْر الارض} 185$_{3}$. Sometimes numbers are regarded as determinate in themselves, the article being left out: \AR{فٱضْرِبْها في ثلثة اجزاء وثماني دقائق ونصف التي هي قدر} 149$_{14}$; \AR{وٱقْسِمْه على سبعة وسبعين التي هي قطر الظلّ} 149$_{16}$; \AR{فزِدْها على احدى وثلثين اصبعًا وخُمْس اصبع التي هي اقلّ قطر الظلّ} 149$_{17}$. — Distributives are expressed in many ways by repeating the number: \AR{اربعةً اربعةً} 193$_{5}$; \AR{سبعةً سبعةً} 101$_{15,\,20}$, 102$_{3,\,6,\,9,\,13,\,16}$; \AR{سبعةً بسبعةٍ} 101$_{10}$; \AR{درجةً بدرجة} 20$_{22}$, 113$_{9}$; \AR{لدرجة درجة} 18$_{18}$, 40$_{4}$; \AR{المتفاضلة بعشرين عشرين} 106$_{9}$; \AR{المتفاضلة ثلاثين ثلاثين} 107$_{6}$; \AR{المتفاضلين بستّة ستّة اجزاء} 173$_{13}$; \AR{المتفاضليْن بستّة اجزاء ستّة اجزاء} 174; \AR{تفاضُل عشرة عشرة اجزاء} 225$_{17}$; \AR{ثلثين ثلثين} 219$_{7}$; \AR{وأَسْقِطْها مائتين وعشر مائتين وعشر} 218$_{12}$; \AR{فأَلْقِهِ ثمانية وعشرين ثمانية وعشرين} 219$_{16}$.

A genitive depending on two or three nouns at once is found not seldom in designating fractions, although the more regular construction is frequent: \AR{نصف ورُبْع ساعة} 63$_{13}$, 65$_{2}$, 86$_{13}$; \AR{نصف ورُبْع دقيقة} 68$_{10}$; \AR{نصف ورُبْع جزء} 83$_{3}$; \AR{نصف ورُبْع يوم} 63$_{2,\,16}$; \AR{نصف وثُلْث يوم} 63$_{1}$; \AR{نصف وثُلْث ساعة} 85$_{21}$; \AR{نصف وثُلْث قُطْره} 86$_{7}$, 87$_{1}$; \AR{ثُلْث ورُبْع ساعة} 86$_{17}$; \AR{خُمْس وسُدْس يوم} 101$_{7}$, 104$_{10}$; \AR{بسُدْس وثُمْن ساعة} 86$_{17}$; \AR{خُمْس وسُدْس يوم} 101$_{7}$, 104$_{10}$; \AR{بسُدْس وثُمْن الفضل} 144$_{7,\,14}$; \AR{نصف وسُدْس دقيقة} 182$_{19}$; \AR{نصف وثُلْث وثُمْن قطره} 86$_{12}$. But apart from the use with fractions I have found only these examples of it: \AR{مطالع ومغارب البروج} 129$_{11}$, 130$_{11}$, 132$_{14}$, 243$_{1}$; \AR{سمت مطلع ومغيب غير هاتين النقطتين} 29$_{18}$; \AR{سمت مطلع ومغيب ايّ درجة شئْتَ} 30$_{1}$\PrNote{3}{320}{Cf. Wright$^{3}$, II, 201 (§ 78, rem. \emph{b}); Vernier, II, 200–201 (following the grammarians al-Ushmūnī and al-Ṣabbān); Fleischer, \emph{Klein. Schr.}, I, 624–625 (who adduces one example from the Kitāb al-Fihrist, the rest from writers of a late age, such as al-Nawawī and al-Maqqarī). Other examples in Ḥamza al-Iṣfahānī, ed. Gottwaldt, p. 9 (ll. 1 and 3), p. 200 (ll. 6–7: \AR{كانوا يسمونها سني وادوار الهزارات}); Ḥabash, f. 68v (\AR{عند تشاريق او تغاريب ظهور الكوكب}), f. 94r and 162v (\AR{عن مطلع ومغرب الاعتدال}), f. 106r (\AR{معرفة درجة طول وعرض الكوكب}), f. 124v (\AR{فتخرج دقائق وثواني مسير ساعة القمر}), f. 145v (\AR{اجزاء ودقائق تعديل تكسير سطح دائرة القمر}), f. 164v (\AR{مطلع او مغرب راس الحمل}).}.

\AR{مَا}, «any, whatever», etc., which is not infrequent among the mathematicians, is rarely used: \AR{دائرة ما} 13$_{18}$.

Twice \AR{مِنْ} occurs where a simple genitive would be expected: \AR{التي هي قدر الدائرة من القمر} «which is the size of the lunar disc» (149$_{14}$); \AR{فهو سهم الدائرة من الظلّ} «it becomes the sagitta of the circle of the shadow» (150$_{3-4}$). But perhaps this comes from the copyist, who did not wish to delete \AR{الدائرة}, carelessly written with the article, and thought to keep the right construction by means of \AR{من}. — To express a comparison of place it is used on p. 273: \AR{المقدّم من هذا} «which precedes this one», \AR{الكوكب الباقي الجنوبيّ من هذا} «the remaining star to the south of this one».

Worth noting are the superlatives \AR{اطول ما يكون} 32$_{14}$; \AR{اقصر ما يكون} ibid.; \AR{اتمّ ما يكون} 83$_{11}$, 146$_{13}$; \AR{اكثر ما يكون} 95$_{9}$; on which see Fleischer, \emph{Klein. Schr.}, I, 475–477.

\Nal{321}\AR{قد} is often put before the imperfect; it is then best translated by the verb «can»\PrNote{1}{321}{Cf. among the grammarians \AR{قَدْ} with the genitive or the accusative.}: \AR{وقد تكتفي} «you can be content», «it can suffice you» 17$_{5}$, 40$_{3}$; \AR{وقد تعرف} «you can also know» 34$_{9}$, 50$_{11}$, 208$_{20}$; \AR{وقد يُعْرَف} «it can also be known» 43$_{4}$; \AR{وقد يمكن} «it can also be done» 100$_{3}$, 126$_{13}$, 146$_{8}$, 196$_{2}$, 205$_{15}$, 209$_{8,\,13,\,14}$; \AR{قد يجوز أن} «it can be that» 133$_{4}$; \AR{قد يكسِف} «it can cover» 83$_{20,\,22}$; \AR{وقد يُقال} «and it can be called» 179$_{17}$. — Other examples 188$_{19}$, 191$_{16}$, 196$_{6,\,10}$, 200$_{17}$, 209$_{21,\,22}$, 218$_{3}$. — It is well translated either by the verb «can» or by the adverb «sometimes»\PrNote{2}{321}{Fleischer, I, 464–66; Reckendorf, pp. 299–300; Nöldeke, p. 70; Lane, s. v.} 130$_{15}$, 132$_{8,\,10}$.

\AR{إِلَّا أَنْ} «except in so far as» (Italian «a meno che», English «unless») 102$_{2}$, 119$_{20}$, 133$_{3}$, 140$_{2}$; cf. Lane, at the end of the article \AR{الا}, and Reckendorf, p. 719. — \AR{إنْ} occurs in a negative sense at 125$_{7}$: \AR{وإنْ يتهيّأ أَنْ يكون اكثرَ منها إِلّا اذا كان.....}.\footnote{«And it cannot be more than it, unless it is .....».}

\AR{أَنْ} is often used for \AR{لك أَنْ}: ... \AR{وإن شئتَ أن تعرف خطّ ما بين} «and if you prefer, you can find the line between ...» (36$_{13}$); ... \AR{وإن شئتَ أن تنظر الى الفضل الذي} «and if you prefer, you can consider the remainder that ...» (41$_{14}$). Other examples 45$_{12}$, 50$_{9}$, 67$_{8}$, 147$_{20}$.

As for the order of the words in the sentence, cf. 60$_{11}$: \AR{وَتَرُ نصفِ ما بينهما من اجزاء الطول المنصَّفُ} «the half chord of the degrees of longitude that lie between them»; — 121$_{10}$: \AR{في اختلاف منظر القمر في دائرة الارتفاع هذا} «into this lunar parallax of altitude»; — 130$_{2}$: \AR{فعلم المقدار في اقليم واحد واذا عُلم ذلك في اقليم واحد كان ذلك معلومًا في سائر الاقاليم هو الذي تجتمع آراء الناس عليه...} «the knowledge, then, of this quantity in one of the climes (and if it is known in one of the climes, it becomes known in the others too) is that on which the opinions of men turn ...». Other examples of tangled sentences in chapter I and on p. 198$_{6-10}$.

The following are worth noting: \AR{فٱعرفْ وَتَر نصف قوس النهار راجعا} «find the versed sine of the semidiurnal arc» (45$_{1-2}$); — \AR{فاعرف وتره راجعًا} «find its versed sine» (46$_{10}$); — \AR{اعْرفْ وتر نصف قوس نهار الكوكب راجعًا} «find the versed sine of the semidiurnal arc of the star» (51$_{4}$); — \AR{فاعرفْ وتر هذا البعد راجعًا} «find the versed sine of this distance» (53$_{6}$); — \AR{ثمّ ٱعرفْ وتر عرض الكوكب تامًّا} «then find the whole chord of the latitude of the star» (197$_{5}$). These \AR{راجعًا} and \AR{تامًّا}\PrNote{3}{321}{Likewise 53$_{8}$: \AR{فقَوِّسْهُ مُسْتَوِيًا} «convert it into an arc as a right [that is, as a right sine]».} are adverbial accusatives, not a ḥāl (\AR{الحال}), as the Arab grammarians say, referring to the subject of the verb; which some passages of Ḥabash\PrNote{4}{321}{Who constantly makes the word \AR{قوس} feminine.} will show still better: f. 81r (l. 3 from the end) \AR{هو قوس الجيب معكوسًا} «and it is the arc of the sine taken as versed»; — ibid. (l. 2 from the end) \AR{وأردنا قوسه معكوسًا}; — ibid. (last line) \AR{هو قوس الجيب الزائدة على س معكوسًا} «it is the arc of the versed sine that exceeds $60^{p}$»; — f. 99v (l. 4 from the end) \AR{ناخذ قوسه معكوسًا}; — f. 100r (l. 4 from the end) \AR{اخذنا جيبه معكوسًا}; — ibid. (l. 3 from the end) \AR{وهو جيب قوس النهار معكوسًا لذلك اليوم} «and it is the versed sine of the diurnal arc of that day»; — f. 101r (last line but one) \AR{فٱجْعَلْهُ قوسًا مستويًا} «convert it into an arc as a right [sine]»; — f. 102v (l. 9) \AR{فهو جيب ناخذ قوسَهُ معكوسًا} «and it will be the sine whose versed arc we shall take»; — f. 107r (l. 9) \AR{فهو جيب معكوس ناخذ قوسه معكوسًا} «and it will be the versed sine whose versed arc we shall take».

Other matters that concern the syntax of the particles see in the glossary under \AR{بعد}, \AR{بين}, \AR{جزّأ}, \AR{قسم}.

I have taken into the glossary a few things that Lane and Dozy do have, but from writers much later than al-Battānī. The Greek terms of astronomy and astrology I have taken from Ptolemy's \emph{Almagest} and \emph{Tetrabiblos}, unless the contrary is indicated.

\Nal{322}\AR{ابد} — \AR{أَبَدًا} \emph{always}, 102$_{5,\,13,\,22}$, 103$_{10}$, 104$_{19}$, 105$_{2}$, 112$_{13}$, 115$_{17}$, 117$_{10}$, 118$_{2}$, 120$_{21}$, 121$_{2}$, 122$_{4}$, 140$_{3}$, 151$_{21}$, 152$_{16}$, 156$_{16,\,17}$, 175$_{15}$, 143$_{5}$, 146$_{22}$, 164$_{12}$, 169$_{10}$, 179$_{8}$, 196$_{22}$, 216$_{1}$, 218$_{13,\,21}$, 224$_{6}$.

\AR{اثر} — \AR{بِأَثَرِ} or \AR{بِإِثْرِ} \emph{after}, 265; cf. \emph{Gloss. ʿArīb}, p. X; \emph{Gloss. al-Ṭabarī}, p. CIV; I. Friedlaender, \emph{Das Sprachgebrauch des Maimonides}, I (Frankfurt a. M., 1902) p. 1,\emph{b}.

\AR{احد} — \AR{أَحَدٌ}, pl. \AR{آحَادٌ}, \emph{arithmetical unit}, 8, 9; cf. Fleischer, \emph{Klein. Schr.}, I, 687, and all the mathematicians.

\AR{اخر} — \AR{مُؤَخَّرٌ} \Gr{ἑπόμενος}, a point of the ecliptic or a star \emph{more easterly} than another, a point of the ecliptic or a star whose longitude is greater than the longitude of another, \emph{following} (very often in the catalogue of the fixed stars). — \AR{مُؤَخَّرُ مَصَبّ الماءِ}, the last star of the stream of the water, \Gr{α} \emph{Piscis Austrini} 275. — \AR{مُؤَخَّر النهر}, the last star of the river, \Gr{ϑ} (or, according to others, \emph{Achernar}, \Gr{α}) \emph{Eridani}, \Gr{ὁ ἔσχατος τοῦ ποταμοῦ}, 181$_{6}$, 275; cf. vol. II, p. 170, n. 2. — \AR{الجهة المتاخِّرة}, the same as \AR{الجهة التالية}, 195$_{11}$.

\AR{اصل} — II \emph{laid down, set as a foundation}: 7$_{3}$ \AR{فيما اصَّلوه فيها من الاعمال} «in the operations that they laid down to be made in them [the books]»; 32$_{7}$ \AR{وهي على ما اصّلنا عليه الحساب قمد} «and, according to what we have set as the foundation of the computation, they are 144»; 32$_{9}$ \AR{ومبلغ ذلك ابدًا سبعمائة وعشرون على هذا الاصل الذي اصّلنا} «its amount will always be 720 according to the foundation that we have laid down»; 75$_{14}$ \AR{وعلى هذا الاصل الذي اصّلنا في كتابنا هذا} «according to this foundation that we have laid down in this our book». — Cf. \AR{اصّل الاصول} in Lane (from the TA).

\AR{افريجيون} in al-Khāzinī (I, 282), the same as \AR{فريجيون}.

\AR{افق} — \AR{أُفْقُ المَشْرِق} \Gr{ὁ ἀνατολικὸς ὁρίζων}, \emph{the eastern horizon}, that is, the rising point of the horizon, the eastern quarter, 121$_{19}$, 122$_{15}$ (where \AR{الطالع} is defined), 122$_{20}$, 180 several times = \AR{الافق الشرقي} 122$_{9,\,13}$, 198$_{22}$. — \AR{أُفْقُ المَغْرِب} \emph{the western horizon} 121$_{21}$, 122$_{19,\,21}$, 180 several times. — \AR{الافْقَانِ} \emph{the eastern and the western quarter of the horizon} 122$_{2}$, 127$_{8}$, 166$_{9}$, 198$_{8}$.\footnote{In the Arabic text the dual stands on p. 122 in line 7 and on p. 198 in line 5.}

\AR{أَفُلُّن} \Gr{Ἀπόλλων} (in the \emph{Tetrabiblos}), \emph{the leading Twin}, \AR{رأس افلّن} \emph{Castor}, \Gr{α} \emph{Geminorum} 277 (cf. II, 290–91); in the \emph{Tetrabiblos} translated by Ḥunayn ibn Isḥāq \AR{افالن}, see II, 290–91.

\AR{افيجيون الشمال} \Gr{ἀπόγειον}, wrongly denotes in some Arabs \emph{the northern side of the latitude of the planets} 174$_{13}$, or more simply \AR{افيجيون} II, 140; cf. I, 282. Rightly \emph{Mafātīḥ}, 221: \AR{الافيجيون هو الاوج باليونانية والافريجيون هو الحضيض}.\footnote{«The \emph{afījiyūn} is the apogee in Greek, and the \emph{afrījiyūn} is the perigee».}

\AR{اقراطيرس} \Gr{ὁ Κρατήρ} (from the genitive \Gr{κρατῆρος}), the constellation \emph{Crater} 270.

\AR{امر} — \AR{جُزْءٌ آمِرٌ} \Gr{προστάσσον τμῆμα} («a commanding place of the zodiac»), the same as \AR{جُزْءٌ عَالٍ}, \emph{a degree of the zodiac in the northern hemisphere as far from one of the equinoctial points as another} (\AR{سامع}) \emph{in the southern hemisphere}; a term of the astrologers 195$_{18}$ (cf. I, 130, n. 9).

\AR{اندروميذس} \Gr{Ἀνδρομέδα} (from the genitive \Gr{Ἀνδρομέδης}), the constellation \emph{Andromeda} 253, 254, 277.

\AR{انف} — \AR{ما يُسْتَأْنَفُ} \emph{what is to come} II, 31 four times; \AR{فيما يُسْتَأْنَفُ} \emph{in what follows} 15$_{18}$, 28$_{\text{last}}$, 34$_{10}$, 93$_{\text{penult.}}$; \AR{جداولُ مُسْتَأْنَفَةٌ} \emph{the tables put at the end of the book} 193$_{21}$. — Cf. Lane s. v. \AR{أُنُفٌ}, at the end; Dozy, I, 41,\emph{b} (\AR{في المُسْتَأْنَف} \emph{dans la suite, plus tard} (afterwards, later), Gl. Fragm.); al-Bīrūnī, \emph{Chron.}, p. 145 of the text, l. 14.

\AR{أَوْجٌ}, pl. \AR{أَوْجَاتٌ}, \Gr{τὸ ἀπόγειον τοῦ ἐκκέντρου}, \emph{the apogee} of the sun, \emph{the apogee of the eccentric} of the planets (never of the epicycle); cf. vol. I, p. XLII, n. 1. The word is unknown to al-Battānī; see \AR{بعد}. In the West of the Middle Ages \emph{aux} (genitive \emph{augis}).

\AR{أول} — Together with the regular feminine \AR{أُولَى}, \AR{أَوَّلَةٌ} sometimes \Nal{323}occurs: \AR{الزاويتين الاوّلتين} 124$_{6}$; \AR{الخمس عشرة درجة الاوّلة} 19$_{20}$; \AR{تلك الازمان الاوّلة} 134$_{6}$; \AR{مواضعها الاوّلة} 188$_{6}$; \AR{الدرجة الاوّلة} 202$_{21}$; \AR{الحلقتين الاوّلتين} 211$_{21}$; \AR{السطور الاوّلة} 220$_{5}$. — Cf. Spitta, \emph{Gramm. d. arab. Vulgärdial. von Aegypten}, p. 161, who adduces several examples from the Kitāb al-Fihrist; Fleischer, \emph{Klein. Schr.}, I, 336–337; Ḥabash, f. 61r: \AR{مقامات الكواكب الاوّلة}.

\AR{اويسطس} \Gr{ὁ Ὀϊστός}, the constellation \emph{Sagitta} 252.

\AR{رأس ايرقلاس} \Gr{Ἡρακλῆς} (in the \emph{Tetrabiblos}), \emph{Pollux}, \Gr{β} \emph{Geminorum}, 277; in the \emph{Tetrab.} translated by Ḥunayn ibn Isḥāq \AR{ايرقلاوس} (from the genitive \Gr{Ἡρακλέους}), see vol. II, 290–91.

\AR{بدأ} — \AR{بَدِيئًا} or \AR{بَدِيًّا} \emph{before} 21$_{13}$, 41$_{13}$, 68$_{12}$, 71$_{1}$, 82$_{14}$, 98$_{9}$, 109$_{13}$, 150$_{21}$, 178$_{15}$. The codex always \AR{بديا}, which I had thought, hardly rightly, should be read \AR{بَدْئِيًّا}.

\AR{برطومس} \Gr{Ἵππου προτομή}, the constellation \emph{Equuleus} 253.

\AR{بُرْهَانٌ} \emph{geometrical demonstration} 13$_{13}$, 14$_{15.\,16,\,17,\,18}$, 15$_{11}$, 76$_{10}$, 77$_{14}$, 95$_{7}$, 129$_{15}$; — \AR{البرهان الهندسيّ والعدديّ} \emph{geometrical and arithmetical demonstration} 7$_{9}$; — \AR{القياس البرهانيّ} \emph{geometrical deduction} 84$_{20}$. Cf. Woepcke, \emph{Extrait du Fakhrì, traité d'algèbre par Aboù Bekr Mohammed ... Alkarkhî}, Paris 1853, p. 6, n.: «Je fais remarquer à cette occasion que \AR{برهان} signifie, chez les algébristes arabes plus spécialement, une démonstration au moyen d'une construction géométrique, et que \AR{شرح} ‘explication’ correspond ici à ce que nous appelerions une demonstration algébrique ou arithmétique» (I point out on this occasion that \emph{burhān} means, among the Arab algebraists more particularly, a demonstration by means of a geometrical construction, and that \emph{sharḥ}, ‘explanation’, corresponds here to what we would call an algebraic or arithmetical demonstration).

\AR{بَسَطَ} u, in sexagesimal computation is \emph{to convert a given sexagesimal fraction into} (\AR{الى}) \emph{another of a lower order}, as seconds into thirds, fourths, etc., 11$_{6,\,7,\,15,\,16}$, 12$_{19,\,20}$. From this Ibn Yūnus (Caussin, 151–157, 231) is understood, on converting signs of the zodiac into degrees counted from the beginning of Aries: \AR{وسط الشمس في السنة الفارسيّة يا كط مه لط مه ثالثة يكون مبسوطها شنط مه لط مه} «the mean motion of the sun in a Persian year 11$^{s}$ 29° 45′ 39″ 45‴, or in degrees 359° 45′ 39″ 45‴». Muḥammad ibn Aḥmad ibn Ghāzī\PrNote{1}{323}{Born, according to the better tradition, in 841 H (beginning 4 July 1437) in the city of Miknāsa (Mequinez), he died on Wednesday, 9 Jumādā I 919 (that is, 13 July 1513), in the city of Fez. On him al-Kattānī, \emph{Salwat al-anfās}, Fez 1310, II, 73–77; Aḥmad Bābā, \emph{Nayl al-ibtihāj}, Fez 1317, pp. 359–70; Ibn al-Qāḍī, \emph{Jadhwat al-iqtibās}, Fez 1309, pp. 203–204; Ibn ʿAskar, \emph{Dawḥat al-nāshir}, Fez 1309, pp. 36–37; Suter, p. 186, no. 451; Brockelmann, II, 240.}, \emph{Bughyat al-ṭullāb fī sharḥ munyat al-ḥussāb}, Fez 1317, fasc. XIII, p. 6: \AR{وبَسْطُها رَدُّك ما فيها ألِفْ الى أدقّها وذلك يختَلِفْ} \AR{اي وبَسْط الكسر ان تَرُدّ جميع ما وُجد فيها من الاجزاء الى اصغر الاجزاء}.\footnote{The verse: «and its \emph{basṭ} is your reducing what is in it, hear, to its smallest [parts], and that varies»; the gloss: «that is, the \emph{basṭ} of a fraction is that you reduce all the parts found in it to the smallest parts». \emph{The sky is a simple spherical body}, al-Qazwīnī.} — \AR{بَسِيط} \emph{a plane surface, a plane} 32$_{1,\,14}$, 93$_{19}$ (where it is opposed to a spherical body and to a spherical figure); so also Ibn Yūnus (Caussin, 179, last line) \AR{في بسيط دائرتها} «in the plane of its circle». But among the mathematicians it is mostly \Gr{ἐπιφάνεια}, \emph{any surface}, plane or not, like \AR{سَطْح}; see Klamroth, ZDMG, XXXV, 1881, 297; \emph{Mafātīḥ}, 206–207; al-Qazwīnī, ed. Wüst., I, 16, l. 12 (\AR{الفلك جسم بسيط كرّيّ}); Naṣīr al-Dīn, \emph{Euclidis recensio}, Rome 1594, p. 4, l. 4, etc. — \AR{الآلة البسيطة} \emph{the horizontal sundial} 203$_{6,\,10}$. — \AR{السنون المبسوطة} \Gr{ἔτη ἁπλᾶ}, \emph{anni expansi}, «expanded years», as the West of the Middle Ages translated (\emph{annos expandidos} in the \emph{Libros del saber de astronomia}) and later writers said down to the eighteenth century, that is, the years entered one by one in the first column of the tables; the contrary is \AR{السنون المجموعة}. Countless examples in al-Battānī and other Arabs. — \AR{ظلّ مبسوط} see \AR{ظلّ}.

\Nal{324}\AR{البُطَيْنُ}, the second lunar mansion, comprising \Gr{ε, δ, ρ}′ \emph{Arietis}, 188$_{21}$. According to Ideler, \Gr{ε, δ, π}; according to Lane \Gr{ε, π, ν}; in Schjellerup's notation \Gr{ε, δ, ρ}. Cf. what I set out in the additions of this volume on some lunar mansions.

\AR{بَعُدَ} and \AR{بُعْد} are construed in the codex with \AR{من} and with \AR{عن} indifferently; in editing the text I adopted \AR{عن}. — \AR{بُعْد} has the plural \AR{أَبْعَاد}, which occurs often; cf. \emph{Mafātīḥ}, 203 \AR{الابعاد} «the three dimensions», that is, length, breadth, depth. Dozy knows the plural from Abū l-Walīd; Friedländer, \emph{Arab.-deutsch. Lex. zum Sprachgebrauch des Maimonides}, Frankfurt a. M. 1902, 9,\emph{b}. — \AR{البُعْد عن فلك معدِّل النهار} \emph{the declination} of a point of the celestial sphere or of a star that does not lie on the ecliptic (if it is on the ecliptic, its declination is called \AR{مَيْل}) 46, 47 and very often; the difference from \AR{مَيْل} is best seen from 53$_{21-22}$. — \AR{البُعْد الأَبْعَد من الفلك الخارج المركز}, or simply \AR{البعد الابعد}, \Gr{ἀπόγειον τοῦ ἐκκέντρου}, \emph{the apogee of the eccentric} of the sun, the moon and the planets, 67$_{1,\,12}$, 95–96, 172–173, etc.; the same as \AR{اوج} of the other astronomers. — \AR{البعد الاقرب} \Gr{περίγειον τοῦ ἐκκέντρου}, \emph{the perigee of the eccentric} of the sun, the moon and the planets 70$_{2}$, 96$_{11}$, 97$_{13}$, etc. — \AR{البعد الابعد في فلك التدوير} \Gr{ἀπόγειον τοῦ ἐπικύκλου}, \emph{the apogee of the epicycle} of the moon and the planets 96$_{19}$, etc. — \AR{البعد الابعد الحقّيّ} (or \AR{الحقيقيّ}) \Gr{τὸ ἀκριβὲς ἀπόγειον}, \emph{the true apogee of the epicycle} of the moon (78$_{4}$) and of the planets (96$_{21}$, 97$_{2,\,8}$). — \AR{البعد الابعد الاوسط} \Gr{τὸ μέσον ἀπόγειον}, \emph{the mean apogee of the epicycle} of the moon and the planets, 96$_{21}$, 97$_{2,\,9}$. — \AR{بُعْد القمر المُضْعَف} (\AR{عن الشمس}), \Gr{ἡ μέση ἀποχὴ τοῦ ἡλίου καὶ τῆς σελήνης διπλασιασϑεῖσα}, \emph{twice the elongation of the mean moon from the mean sun}, 80$_{13}$, 82$_{12}$, etc. — \AR{البعد عن خطّ وَسَط السماء} \emph{the hour angle} or \emph{its complement} 124$_{20}$, 198 ff.

\AR{البَقَّارُ} \Gr{ὁ Βοώτης}, the constellation \emph{Boötes} (the Arabic name is a translation of the Greek) 247. Dozy from Ellyūs Boqṭor.

\AR{البَلْدَةُ}, the twenty-first lunar mansion, comprising a small region of the sky without stars, below \Gr{ξ, ο, π}, \emph{d}, \Gr{ρ, υ} Sagittarii, 189$_{5}$.

\AR{بلوقامس} \Gr{ὁ Πλόκαμος}, the constellation \emph{Coma Berenices} 258.

\AR{بُهْتٌ}, pl. \AR{أَبْهَاتٌ}, \emph{the true} (or \emph{unequal}) \emph{motion} of the sun, the moon and the planets \emph{in a day} (nychthemeron); the word is unknown to al-Battānī; I dealt with it in vol. I, p. XLIII, n. 2. The definition of the \emph{Tāj al-ʿarūs}, I, 529, l. 10 from the end (\AR{والبهت حساب من حساب النجوم وهو مسيرها المستوي في يوم}), which Lane follows, becomes true if \AR{الكواكب السيّارة} and \AR{المختلف} are put for \AR{النجوم} and \AR{المستوي}. Rightly Ḥabash, f. 113r: «the \emph{buht} of the wandering stars is their unequal motion (\AR{مسير}) for a day (\AR{ليوم})»; cf. al-Tahānawī, \emph{Dictionary}, ed. Sprenger, p. 1553. If the true (or unequal) motion over ten or five days is divided by 10 or 5, the \emph{mean buht} (\AR{اوسط}) results; if this \emph{buht} is then corrected so as to become the true motion in a given nychthemeron, the \emph{equated buht}, \AR{البهت المعدّل}, is had. See Ḥabash, f. 113r–v; Oloug Beg, pp. 116–120 of the text = 161–165 of the translation (where «vitesse», speed); \emph{Mafātīḥ}, 223 (where only: \AR{البُهْت المعدَّل هو سير الكوكب المعدَّل ليوم وليلة}). The plural \AR{أَبْهَات} also occurs in the appendix of an unknown author to the Tables of Ibn al-Shāṭir (Catal. Paris., no. 2522) and in Oloug Beg, p. 118, ll. 1 and 2 of the text. The word is Persian, from the Indian \emph{bhukti}, whose Prakrit form is \emph{bhuttī} (see Sachau on al-Bīrūnī, \emph{India}, translation, vol. II, p. 346).\footnote{The \emph{Tāj}: «the \emph{buht} is a computation of the computation of the stars, and it is their equal motion in a day»; to be read «of the planets» and «unequal». \emph{Mafātīḥ}: «the equated \emph{buht} is the equated motion of the star for a day and a night».}

\AR{بَيْتٌ}, pl. \AR{أَبْيَاتٌ} and \AR{بُيُوتٌ}, a square \emph{cell} (Italian «casella») in tables divided by equidistant \Nal{325}vertical and horizontal lines, 9$_{20,\,21,\,22}$, 10$_{20}$, 210$_{19,\,20,\,21}$, 211$_{\text{last}}$, 212$_{1,\,10,\,11}$, 213$_{6,\,7}$. Cf. Dorn, \emph{Drei arab. astron. Instrum.}, pp. 16 and 117; Dozy, I, 131,\emph{b} (from Ibn Khaldūn and later writers). — \AR{بَيْتٌ}, pl. \AR{بُيُوتٌ}, \Gr{τόπος}, one of the \emph{twelve celestial houses} 109–111. — \AR{بَيْت}, pl. \AR{بيوت}, \Gr{οἶκος} (in others \Gr{τόπος}), the \emph{domicile} of the sun, the moon and the planets, according to the astrologers, 244 (a spurious table).

\AR{بَيْضَةٌ} \Gr{στερεὰ σφαῖρα}, \emph{the celestial globe}, on which the places of the stars are shown 5$_{18}$, 209 in the title, 210$_{3,\,4}$. See \emph{Mafātīḥ}, 235; ʿUmar ibn Muḥ. al-Kindī\PrNote{1}{325}{He flourished in the second half of the fourth century H (the tenth AD); he excerpted his little book from a larger book of his father, Abū ʿUmar Muḥammad al-Kindī, whom he cites more than once. Wüstenfeld and Brockelmann, I, 149, are therefore wrong to call Abū ʿUmar Muḥammad the author of the little book, as I pointed out in \emph{Cosmos di G. Cora}, vol. XIII, 1901, p. 40.}, \emph{Faḍāʾil Miṣr}, ed. Oestrup, p. 192 (= translation, 223); al-Yaʿqūbī, \emph{Hist.}, ed. Houtsma, I, 150.

\AR{بين} — To the term \AR{ما بَيْنَ} or \AR{فيما بَيْنَ} there answers \AR{الى} (17$_{6}$, 27$_{14}$, 39$_{17,\,23}$, 40$_{3,\,9,\,10,\,11,\,20,\,21}$, 51$_{10,\,11}$, 56$_{2,\,4}$, 64$_{22}$, 66$_{2}$, 82$_{14}$, 115$_{9}$, 161$_{1}$) or a simple \AR{و} (29$_{7-8}$, 35$_{8,\,10}$, 36$_{13,\,14}$); but to a simple \AR{بَيْنَ} another \AR{بَيْنَ} answers (177$_{13,\,15,\,16}$, 192$_{1,\,4}$, etc.). Hence what Reckendorf has, \emph{Syntakt. Verh.}, pp. 239–240, should perhaps be corrected.

\AR{تام} — \AR{التَّوْءمَانِ} \Gr{οἱ Δίδυμοι}, the constellation \emph{Gemini} 188$_{22}$, 256 (in the catalogue of the fixed stars, from the \emph{old version of the Almagest}); but elsewhere the author always uses the Arabic name \AR{الجَوْزَاء}. — Cf. Lane, from al-Qazwīnī.

\AR{التربه} (?) \Gr{υ}$^{5}$ \emph{Eridani} 269 (cf. vol. II, p. 170, n.).

\AR{تَلَا} u, of stars, \Gr{ἕπεσθαι}, \emph{to follow}, that is, to be east of another, to have a greater longitude than another star\PrNote{2}{325}{For which reason it passes the meridian later.}, here and there in the catalogue of the fixed stars 245–274. — \AR{التَّالي}, the same as \AR{المؤَخَّر}, \Gr{ἑπόμενος}, a \emph{following} star, east of another, here and there in the catalogue of the fixed stars. — \AR{الجِهَةُ التَّاليَةُ} (68$_{5,\,21}$, 195$_{18}$), the same as \AR{الى تَوَالي البُرُوج} or \AR{الى جهة توالي البروج}, \Gr{εἰς τὰ ἑπόμενα τῶν ζωδίων}, \emph{in consequentia}, \emph{in the order} or \emph{succession of the signs}, that is, from west to east, 68$_{3,\,4}$, 76$_{21}$, 77$_{8}$, 95$_{13,\,14}$, 98$_{17}$, 111$_{9}$. Its contrary is \AR{الى خِلاف توالي البروج} (68$_{18}$, 76$_{19}$, 77$_{7}$), the same as \AR{الجهة المتقدّمة}.

\AR{تَمَام} \Gr{αἱ λοιπαὶ εἰς τὸ τεταρτημόριον μοῖραι}, \emph{the complement} in the geometrical and trigonometrical sense, that is, what a given angular quantity lacks to make 90°; \AR{تمام الارتفاع الى رُبْع الدائرة} \emph{the complement of the altitude to 90°} 37$_{17}$ and very often.

\AR{ثبت} — IV \emph{to write, to enter}; 106$_{13}$ \AR{فأَثْبِتْ كلّ جنس تحت جنسه تحت الذي أَثْبَتَّ اوَّلًا}; 106$_{15}$ \AR{وأثْبِتْ تلك الدرج والدقائق والثواني تحت الذي أثْبَتَّه قَبْلُ كلَّ جنس تحت جنسه}\footnote{106$_{13}$: «and enter each kind under its kind, under what you entered first»; 106$_{15}$: «and enter those degrees, minutes and seconds under what you entered before, each kind under its kind».}; likewise 64$_{6}$, 75$_{17}$, 106$_{11,\,18,\,19,\,21}$, 107$_{1,\,10,\,13}$, 112$_{5,\,10,\,11,\,12,\,13}$, 120 several times, etc. Cf. Ibn Jubayr, ed. Wright, 214$_{4-5}$: \AR{وهذه الاثار الكريمة تَلَقَّيْنَاها من أَلْسِنة اشياخ من اهل البلد فاثبتناها حسبما نقلوها الينا والله اعلم بصحة ذلك} «these venerable traditions we gathered from the mouths of some elders of the city, and we wrote them down [in this our journal] in the way in which they were handed down to us ...». It agrees nearly with the particular sense adopted by Lane, I, 329,\emph{a} (\emph{He set it down, registered it}, or \emph{recorded it}, i.e., a man's name, \AR{في الديوان} \emph{in the register of soldiers} or \emph{pensioners} or \emph{accounts}), which occurs in Cusa, \emph{I diplomi greci ed arabi di Sicilia}, vol. I, p. 625, l. 4 from the end: \AR{وأَثْبَتُوه حيث يجبُ اثباته من دفاتر الايصال الديوانية}. \Nal{326}Besides, in these diplomas of the twelfth century AD the form I is more frequent; Cusa, p. 82, l. 5: \AR{وثبتت اسماهم في اخر هذا السجل} = p. 80 \Gr{ὧν τὰ ὀνόματα κατωτέρως γραφήσονται}; p. 104, l. 5 from the end: \AR{وثبت عندي ما ذكر من ثبات توكيل وقبول}; p. 105, l. 4: \AR{وثبت شهادتهما عندي}; p. 516: \AR{ثبت حدود هذه على الشرح ما هو مثبوت في هذا السجل بالرومي} = \Gr{ταῦτ’ οὖν οὕτω διαχωρισϑέντα καὶ διορισϑέντα}\footnote{The print has \Gr{διορησϑέντα}.} \Gr{ἐγγραφῶς ἐν τῷδε τοῦ κράτους ἡμῶν σιγιλλίῳ}. Cf. Dozy, I, 157,\emph{a} (under I and \AR{ثابت}). — \AR{البُرُوجُ الثَّابِتَةُ} \Gr{ζώδια στερεά}, \emph{the fixed signs}, that is, Taurus, Leo, Scorpio and Aquarius, in the \emph{version of the Tetrabiblos}; see vol. I, p. XXI, n. 2.

\AR{ثُخْنٌ} \emph{the breadth} of the outer surface of a ring, 211$_{12}$: \AR{ثمّ تتّخذ حلقة من نحاس قائمة السطوح ... يكون سَمْكها بقدر عرض الابهام وثُخْنها مقدار ما تحتاج الى قوّته لكيلا تضطرب}\footnote{«Then make a ring of copper with upright faces ..., whose \emph{samk} is as much as the breadth of the thumb, and whose \emph{thukhn} is as much as you need for its strength, so that it does not shake».}, which Plato of Tivoli translates thus (codex of the Biblioteca Marciana, f. 83v, col. \emph{a–b}): «aeneum circulum planae superficiei cuius latitudo sit unius digiti, \emph{grossitudo} vero sit mediocris ita tamen quod nunquam curvari aut alterari possit» (a bronze circle of plane surface, whose breadth is one finger and whose \emph{thickness} is moderate, yet such that it can never be bent or altered). The \emph{Spanish} version, f. 23v: «et desi toma una armella de arambre ... que aya en su anchura tanto como un dedo y que sea su \emph{gordura} deguisa que non se ajetra» (and then take a ring of copper ... that has in its breadth as much as a finger, and whose \emph{thickness} is such that it does not bend). In what follows the author always uses \AR{غِلْظ} for \AR{ثخن}. It is worth noting, because among the astronomers \AR{ثخن} is mostly what al-Battānī calls \AR{سَمْك}; al-Qazwīnī, ed. Wüst., vol. I, p. 17, last line (= Cairo ed. I, 26): \AR{ثخن فلك القمر وهو بعد ما بين سطحه الاعلى وسطحه الادنى}\footnote{«The \emph{thukhn} of the sphere of the moon, which is the distance between its upper and its lower surface».}; al-Jaghmīnī, p. 221, last line, etc.

\AR{ثقل} — [\AR{ثَقِيلٌ}] pl. \AR{ثِقَالٌ}, a planet \emph{slower} in motion \emph{than another} 195$_{2,\,3}$. Cf. Sahl in Loth, \emph{al-Kindî} (Morgenl. Forsch., p. 256 n.); Alcabitius, ed. 1485, f. cc5r–6r several times (diff. III, c. 3).

\AR{ثلث} — \AR{ثَالِثَةٌ}, pl. \AR{ثَوَالِثُ}, \emph{the third sexagesimal part, the third minute}, 8$_{21}$, 9$_{5,\,9,\,10}$, 10, 11; and so all the mathematicians. — \AR{تَثْلِيثٌ} \Gr{τὸ τρίγωνον}, \emph{the trine aspect, the trigon} 194–197; cf. Dozy, I, 162,\emph{b}. — \AR{المُثَلَّثُ} \Gr{τὸ Τρίγωνον}, the constellation \emph{Triangulum} 254 (from the old version of the Almagest); cf. Dozy, I, 163,\emph{a}. — \AR{مُثَلَّثَةٌ} a geometrical \emph{triangle}, 32, 150 several times, 165 several times, 206$_{23}$; masc. \AR{مُثَلَّثٌ} 38, 69, 70, 71, 206$_{21}$. — [\AR{مُثَلَّثَة}] pl. \AR{مُثَلَّثَاتٌ} \Gr{τὸ τρίγωνον}, \emph{trigon, triplicity} of the astrologers, in the spurious table 244 twice (and vol. II, p. 311); cf. Dozy, I, 162,\emph{b}, s. v. \AR{تثليث}.

\AR{الجَاثي} \Gr{ὁ ἐν γόνασιν}, «the kneeler», the constellation \emph{Hercules} 248; cf. Lane.

\AR{جَدْوَلَ} \Gr{ἡ κανονοποιΐα}, \emph{to set out in mathematical tables, to make mathematical tables}, «tabulare» as the writers of the Middle Ages and later ones say, 21$_{3}$ (where read \AR{تُجَدْوَل} for \AR{تَجَدْوَل}), 40$_{4}$, 226$_{1}$. — \AR{جَدْوَلٌ}, pl. \AR{جَدَاوِلُ}, a \emph{column} of a mathematical table, in which the functions of the argument are given (for the columns that give the argument are called \AR{سطر}), and the \emph{table} itself\PrNote{1}{326}{Ptolemy calls a table \Gr{κανών} or \Gr{κανόνιον}, and a column (of the argument as well as of the functions) \Gr{σελίδιον}.}, 10 several times, 11 several times, 12$_{19}$, 15$_{22}$, 16$_{3}$, etc. Cf. Lane, from the TA; Dozy, I, 175–176. — \AR{جُدَيْوِلٌ} a small mathematical \emph{table} 226$_{3}$. The grammarians prefer \AR{جُدَيِّل}, but allow \AR{جُدَيْوِل}; Fleischer, \emph{Klein. Schr.}, I, 222; Sībawayhi, ed. Derenbourg, II, 132–133 (transl. Jahn, II, 437–38); al-Zamakhsharī, \emph{Mufaṣṣal}, ed. Bloch$^{2}$, p. 86 (Cairo ed., 1323 H, p. 204).

\AR{جذر} — \AR{تَجْذيرٌ} \emph{the extraction of a mathematical root}, 1$_{15}$, 10$_{24}$, as always among the mathematicians. But al-Battānī and the old writers do not use the finite verb \AR{جَذَّرَ}; for they say \AR{أَخَذَ جِذْرَهُ}, \Gr{τὴν πλευρὰν λαμβάνειν}.

\Nal{327}\AR{جري} — IV \emph{to operate}; 7$_{6-7}$ \AR{أَجْرَيْتُ في تصحيح ذلك ... على مذهب بطلميوس} «in correcting these I operated according to Ptolemy's method»; 102$_{3}$ \AR{وأَجْرِ فيه على الرسم ... من الطرح} «and in this operate, according to the precept, using subtraction»; 102$_{9-10}$ \AR{وأَجْرِ على الرَسم من إِلْقائها} «and operate according to the precept in subtracting them». But 102$_{13}$ with an object: \AR{ومَا بَقِيَ ... فأَجْرِهِ على الرسم المتقدّم} «what remains, treat according to the preceding precept»; 87$_{15}$ \AR{وأَجْرَى الحسابَ على ذلك}.\footnote{«And he carried out the computation on that».}

\AR{جزأ} — II, in al-Battānī and the mathematicians, is construed not with a double accusative but with \AR{ب} of the parts into which a given thing is divided; cf. \AR{قسم}. — \AR{جُزْءٌ} \Gr{μοῖρα}, \emph{a part, a mathematical degree}, the same as \AR{درجة}; 8$_{19-20}$ (where it is defined), and very often. — \AR{أَجْزَاء العلوم}, see vol. I, p. XI, n. 8.

\AR{جسد} — III, verbal noun \AR{مُجَاسَدَةٌ}, \Gr{σωματικῶς συνάπτειν, ἡ τῶν σωμάτων συναφή}, \emph{to meet bodily, the bodily meeting} of stars, that is, a conjunction that takes place not only in the same degree of longitude but also in the same degree of latitude 194$_{21,\,22}$, 196$_{15}$. The definition in al-Tahānawī, \emph{Dictionary}, ed. Sprenger, pp. 196 and 1386, Constantinople ed. 216, \AR{)مقارنة الكوكب بعقدة القمر(.}\footnote{«The conjunction of a star with the node of the moon».}, is not right. — \AR{بروج ذوات الجَسَدَيْن} \Gr{ζώδια δίσωμα}, \emph{the bicorporeal} or \emph{common signs of the zodiac}, that is, Gemini, Virgo, Sagittarius, Pisces, vol. I, p. XXI, n. 2 (from the version of the \emph{Tetrabiblos}).

\AR{مُجَسَّمٌ} \emph{a solid, a geometrical body}, 92$_{10}$, 93$_{19}$; cf. Dozy, I, 195,\emph{a}, from the Prol. and Bc.; Lane s. v. \AR{جَسَّمَ}.

\AR{المِجْلَدُ} (?) \Gr{π}$^{6}$ \emph{Orionis} 267 (cf. II, 169 n.).

\AR{اِنْجلَاءٌ} \Gr{ἀναπλήρωσις}, the \emph{emersion} from the shadow in eclipses, 146 etc.

\AR{المِجْمَرَةُ} \Gr{τὸ Θυμιατήριον}, the constellation \emph{Ara}, 273.

\AR{الٱجْتِمَاعَاتُ} \Gr{σύνοδοι}, the \emph{conjunctions} of the sun and the moon, very often; cf. Dozy, I, 217,\emph{b}, from later writers.

\AR{جنب} — \AR{جَنْبُ الدُّبّ الصغير} \Gr{β} \emph{Ursae Minoris}, 276. — \AR{جَنْب فرساوس} \Gr{α} \emph{Persei}, 276.

\AR{جنح} — \AR{جَنَاح الفَرَس} \Gr{α} \emph{Pegasi} 277.

\AR{الجَوْزَهَرُ} in the title of ch. XXXVII, p. 113; but perhaps the word is interpolated, as I pointed out in I, p. XLIII. On the sense of the word see I, 250.

\AR{جُوِي رَاسْت} \emph{right ascension}, in a spurious passage 224$_{11,\,12}$. On this word see I, 325–26.

\AR{جَيْبٌ} the trigonometrical \emph{sine}, a word unknown to al-Battānī; see I, 155–156. — \AR{جَيْب النهار} \emph{the versed sine of the semidiurnal arc}, in Ḥabash and others, vol. I, 190.

\AR{حَدٌّ}, pl. \AR{حُدُودٌ}, one of the four \emph{limits} (\Gr{ὅροι}) of the lunar parallaxes of altitude, 116, 118, and II, 93, 94, 235–36. — \Gr{Ὅροι}, the \emph{terms} of the planets according to the astrologers, in the spurious table p. 244; cf. II, 309 and Dozy, I, 255,\emph{a} (from Ibn Khaldūn). — \AR{الحدود الكُسُوفيّة} \Gr{ὅροι ἐκλειπτικοί}, \emph{the ecliptic limits}, that is, the greatest distances in longitude of the moon on either side of a lunar node within which eclipses of the sun or of the moon can take place, 146$_{8}$, 157$_{9}$, and II, 32, 88, 206–209.

\AR{حرس} — \AR{حَارِسُ الشَّمَال} \Gr{ὁ Βοώτης}, the constellation \emph{Boötes}, 247. A translation of the other Greek name, \Gr{Ἀρκτοφύλαξ} (used by Aratus, Vettius Valens and others, but not by Ptolemy), by which both Arcturus (\Gr{α} Bootis) and the whole constellation are designated. In al-Ṣūfī it designates the whole constellation on p. 64, Arcturus on p. 66.

\AR{حرف} — \AR{اِنْحِرَافٌ} \Gr{λόξωσις}, \emph{obliquity, obliquation, reflexion}, in Venus and Mercury, that is, the inclination of the diameter of the epicycle that joins the points of mean distance, 90° and 270°, with respect to \Nal{328}the plane of the deferent, 174 several times, 175$_{10}$, and II, 141, 250 ff. — \AR{انحراف فلك التدوير} \Gr{ἡ ἀπὸ τοῦ ἀπογείου τοῦ ἐκκέντρου ἀποχὴ τοῦ ἐπικύκλου}, \emph{the elongation of the center of the epicycle} of the moon \emph{from the apogee of the eccentric}, counted on the ecliptic in the order of the signs, which is always equal to twice the elongation of the mean moon from the mean sun; \AR{فلك التدوير المُنْحَرِف} \emph{the declined epicycle, the epicycle} of the moon \emph{elongated from the apogee of the eccentric}, 78$_{8,\,9}$, 79$_{8}$, 80$_{6}$, 81$_{3}$, 117$_{11,\,12}$, 118$_{3}$. Likewise in the five planets, \emph{the elongation of the center of the epicycle from the apogee of the eccentric}, counted on the ecliptic or on the equant in the order of the signs, 95$_{16}$, 97$_{17,\,22}$. — \AR{انحراف الظُّلْمة} \Gr{πρόσνευσις ἐπισκοτήσεως}, \emph{the inclination of the darkening} with respect to the ecliptic in eclipses, 151 several times, 166. — \AR{انحراف الانجلاء} \Gr{πρόσνευσις τοῦ ἀναπληρουμένου}, \emph{the inclination of the emersion} (or of the emerging part) with respect to the ecliptic in eclipses, 151 several times.

\AR{حصص} — \AR{حِصَّةٌ} 1) any \emph{portion}; — 2) the quantity in proportion to which another must be taken from a given third, \emph{the proportional quantity}: 19$_{9}$ and 172$_{22}$ \AR{فخذ لها بحصَّتها من تفاضل} «take from the interval [of the numbers] the part proportional to its amount»\PrNote{1}{328}{Its synonym \AR{بقدره}, 40$_{\text{last}}$, etc.}; 67$_{20-21}$ \AR{ومعرفة حصّة درجة منه} «and the knowledge of its portion (that is, of the portion of the equation of the center of the sun) [corresponding] to a degree [of mean motion]»; 73$_{9}$ \AR{فهو حصّة تلك الاجزاء التي للحاصّة التي عملْتَ بها لأيّ الكواكب قصدت من اختلاف حركته وهو تعديل الكوكب} «and this will be the portion of the inequality of the motion, or of the equation of the planet, belonging to the degrees of anomaly that you have used, for whatever planet you wished»; 75$_{16-17}$ \AR{وأخذنا حصّة كلّ جزء من اجزاء البروج من مقدار اختلاف الايّام بلياليها} «and from the amount of the inequality of the nychthemera we took the portion corresponding to each degree of the ecliptic»; likewise 144$_{15}$ and 150$_{12,\,17}$. Hence \AR{الحِصَص}, the sexagesimal \emph{proportional parts}, by whose device the tables become simpler, \Gr{ἑξηκοστά}, 107$_{10}$, 112$_{5}$, 121$_{4}$, 131$_{16}$, 146$_{20}$, and often in the headings of the tables. — 3) \emph{the argument}, a quantity by which another is sought, especially from the tables; 19$_{16}$ \AR{اذا كانت حصّة الميل من \AbjadZero{} الى قف فالميل شماليّ} «when the argument of the declination [of the ecliptic] is from 0° to 180°, the declination will be northern», that is, the points of the ecliptic whose longitude is from 0° to 180° have a northern declination; 19$_{6-7}$ \AR{فخذ من اوّل الحمل الى درجة الشمس او غيرها ممّا تريد ان تعرف ميله فما كان فهو حصّة الميل} «take the interval from the beginning of Aries to the degree of the sun, or another degree whose declination you wish to know; that will be the argument of the declination», etc. — 4) since the anomaly is the argument by which the equation of the center is sought in the tables, in some writers it denotes \emph{the anomaly} of the sun, the moon and the planets; cf. II, 226 and Ḥabash, f. 19r (\AR{فهو خاصة الشمس ويسمى الحصة ايضًا}), 24r–v, 26r; \emph{Mafātīḥ}, 223: \AR{الخاصّة هو سير الكوكب نفسه في فلك التدوير ويسمَّى الحِصّة وهو بالفارسيّة الكَنْدَر}.\footnote{Ḥabash: «and it is the anomaly of the sun, and it is also called the \emph{ḥiṣṣa}»; \emph{Mafātīḥ}: «the \emph{khāṣṣa} is the motion of the star itself on the epicycle; it is called the \emph{ḥiṣṣa}, and in Persian the \emph{kandar}».} — \AR{حصّة السَّمْت} \emph{the argument of the azimuth} in some writers, the same as the sine of the difference of the horizon in al-Battānī and Ibn Yūnus; see I, 183. — \AR{حِصَّة العَرْض} \emph{the argument of latitude}, that is, the elongation from a given point of the eccentric by which the latitude of the moon is sought in the tables, 113$_{16,\,17,\,19}$, 114$_{1,\,2}$. Cf. al-Tahānawī, ed. Sprenger, p. 308, Constantinople ed., p. 338. — \AR{حَاصَّة} \emph{the anomaly}, that is, the arc of the epicycle that the sun, the moon and the planets have already traveled from the apogee of the epicycle itself\PrNote{2}{328}{\emph{Alm.} IX, 3 (Halma II, 121; Heiberg, II, 214): \Gr{ἀκουστέον δὲ καϑόλου ... ἀνωμαλίαν δὲ τὴν} [\Gr{κίνησιν}] \Gr{τοῦ ἀστέρος περὶ τὸν ἐπίκυκλον}, «by anomaly, generally, the motion of the planet on the circumference of the epicycle must be understood».}; \Nal{329}of the sun, 72$_{18}$ (where the definition is), 107$_{10,\,13}$, 111$_{\text{last}}$, 121$_{4}$, 141$_{16}$; of the moon and the planets 72$_{18}$, 73$_{9}$, 78, etc. In the planets the arc counted from the mean apogee of the epicycle, from west to east, is meant; if it is counted from the true apogee of the epicycle, it is \AR{الحاصّة المعدَّلة}, \emph{the equated} or \emph{true anomaly}, 97–98, 172, etc. Properly \AR{الحركة الحاصّة}, «the [particular] motion [on the epicycle] that falls [to the given sun, moon or planet]»\PrNote{1}{329}{Cf. al-Bīrūnī, \emph{India}, translation, II, 363 (Sachau's note).}; Plato of Tivoli always translates \emph{portio}. The other astronomers mostly call it \AR{الخاصّة}, «the proper [motion]», whence \Gr{τὸ ἴδιον, ἡ ἰδία κίνησις} in the version of Sampsuchar, in the tables of Chrysococces, in the third part of Theodore Meliteniotes; cf. 68$_{7}$ \AR{هي حركة الاختلاف الخاصّ للكوكب}; 78$_{5}$ \AR{ان قوس ط ح اختلاف حركة القمر في مسيره الخاصّ له في فلك التدوير}; 83$_{3}$ \AR{مسيره الخاصّ له} (of the moon); 85$_{6}$ \AR{مسيره الخاصّ في فلك التدوير} (of the moon).\footnote{68$_{7}$: «it is the motion of the anomaly proper to the planet»; 78$_{5}$: «the arc ṬḤ is the anomaly of the motion of the moon in its proper course on the epicycle»; 83$_{3}$: «its proper course»; 85$_{6}$: «its proper course on the epicycle».}

\AR{حصر} — VII, \emph{to be counted, numbered, comprised in a number}; 183$_{6}$ \AR{وشيئًا يسيرًا لا ينحصر}; 184$_{5}$ \AR{غير شيء يسير لا ينحصر}\footnote{183$_{6}$: «and a small amount that is not counted»; 184$_{5}$: «except a small amount that is not counted».}; Freytag, from Golius's Marg.\PrNote{2}{329}{The sense that Dozy, I, 294,\emph{b}, took from Bc alone, «with \AR{في}, \emph{se réduire à, se renfermer dans, se restreindre à}» (to be reduced to, to be confined in, to be restricted to), occurs in al-Sanūsī's commentary on his \emph{Umm al-barāhīn}, Cairo ed. 1315, with the glosses of al-Dasūqī, p. 26 (\AR{الحُكْم العقليّ ينحصر في ثلاثة اقسام}), 34, etc.}. Cf. \AR{حصر} in Dozy, I, 294,\emph{b}; Friedlaender, 25,\emph{a}; \emph{Gloss. Tanbīh}, XVI.

\AR{حطّ} (I and VII), see \AR{رفع}.

\AR{حكم} — IV, \emph{to determine accurately, to define}, 123$_{15}$, 148$_{11,\,24}$; cf. Lane and Dozy, I, 309,\emph{b}. — \AR{مُحْكَمٌ} \emph{precisely determined, corrected, exactly established}, opposite \AR{مُطْلَقٌ}, 148$_{20,\,23}$, 226$_{6}$; its synonym \AR{مُعَدَّلٌ} 159$_{20,\,21}$, 160$_{1,\,8}$, 167 several times. — \AR{أَحْكَمُ}, the comparative of \AR{مُحْكَمٌ}: 145$_{2}$ \AR{انّ ذلك هو اصحّ واحكم} «that is known more surely and more truly»; 178$_{16}$ \AR{اصحّ واحكم} «better and more surely». Cf. \emph{Gloss. Tabari}, p. CXCIX.

\AR{حَلْقَةٌ}, pl. \AR{حَلَقٌ}, \emph{a ring, a metal circle} in astronomical instruments, 211–214; whence \AR{ذات الحَلَق} \Gr{ἡ κρικωτὴ σφαῖρα}, \emph{the armillary sphere}, 187$_{18}$ (cf. Dozy, from the Prol.). — \emph{The suspension ring} of the astrolabe, whence in the West \emph{alhantica, alphantia, abalhantica}, 213$_{17}$; cf. Dorn, \emph{Drei Instr.}, 27, 141; Dozy, I, 317,\emph{a}; and what I set out s. v. \AR{عروة}.

\AR{الحِمَارَانِ} \Gr{οἱ ὄνοι}, \emph{the Asses}, \Gr{γ} and \Gr{δ} \emph{Cancri}, 257; cf. al-Ṣūfī, 151. Lane wrongly \Gr{α} and \Gr{δ}.

\AR{الحامل}, see \AR{فلك}.

\AR{حَنِيفٌ} \Gr{παραβάτης}, \emph{apostate} 230, 231, from a Syriac historical source; cf. II, 195. Further \emph{Gloss. Tabari}, CCVI: «\AR{حنف} I, \emph{he turned aside from the true faith, was of a bad religion}»; Lane, etc.

\AR{حوت} — \AR{الحُوت الجَنُوبيّ} \Gr{ὁ νότιος Ἰχϑύς}, the constellation \emph{Piscis Austrinus}, 274 (from the old version of the Almagest); cf. Lane, from al-Qazwīnī. — \AR{فَمْ الحُوت الجَنُوبيّ} \Gr{α} \emph{Piscis Austrini, Fomalhaut}, 264, 274; Lane, from al-Qazwīnī.

\AR{حول} — \AR{تحويل السِّنِين} \emph{the revolutions of the tropical years}\PrNote{3}{329}{Wrongly «permutationes» (permutations) in the translation of al-Bīrūnī, \emph{Chron.}, 265, l. 35 (= text 270, l. 15).}, 192–193; \AR{تحويل سِنِي المواليد} \emph{the revolutions of the tropical years from the moment of the nativity}, 223–224. — \AR{وَقْت التحويل}, pl. \AR{أوْقات التحاويل}, \emph{the moment at which the revolution of a tropical year is completed}.

\AR{الحَوَّاءُ} \Gr{ὁ Ὀφιοῦχος}, the constellation \emph{Ophiuchus} or \emph{Serpentarius}, 251, 252; Lane, from al-Qazwīnī.

\AR{الحَيَّةُ} \Gr{ὁ Ὄφις}, the constellation \emph{Serpens}, 251; \Nal{330}and so al-Ṣūfī, 58, 95, al-Qazwīnī, ed. Wüstenfeld, I, 33, and all the others. Lane, II, 681,\emph{c}, wrongly: «\emph{the constellation Draco}, commonly called \AR{التِّنِّينُ}».

\AR{خرج} — \AR{خَارِجُ المَرْكَز} \Gr{ὁ ἔκκεντρος}, \emph{the eccentric} circle, very often. — \AR{مَخْرَج عُنْق الحَيَّة} \Gr{β} \emph{Serpentis}, 277.

\AR{خسوف}, see \AR{كسوف}.

\AR{خطّ} — \AR{خَطّ ]ما بين[ المشرق والمغرب} \emph{the E–W line}, the line joining the point of rising with the point of setting in the plane of the horizon, 35, 36. — \AR{خطّ ]ما بين[ الشمال والجَنُوب} \emph{the N–S line}, 35–36. — \AR{خَطّ الٱسْتِوَاء} in al-Battānī and all the astronomers is \emph{the terrestrial equator}, not the celestial.

\AR{]خَفِيفٌ[}, pl. \AR{خِفَافٌ}, a planet \emph{faster than another}, 195$_{2}$. Cf. the writers cited s. v. \AR{ثقيل}.

\AR{خفض} — \AR{اِنْخِفَاض القُطْب عن الأُفْق} \emph{the depression of the pole below the horizon} 22$_{12}$, opposite \AR{ارتفاع} (cf. 129$_{4}$). It is wrongly printed \AR{انحفاض} in Oloug Beg 66 (ll. 2, 7), 98–99 of the text; Sédillot's note, p. 254 of the translation, must therefore be corrected. The synonym \AR{انحطاط}, which Ḥabash uses, also occurs in Oloug Beg, 100–101 of the text. — \AR{مُنْخَفِضٌ} (a planet), the same as \AR{سامع} or \AR{مطيع}, 195$_{19,\,20}$.

\AR{اِخْتِفَاءٌ} \Gr{κρύψις}, the \emph{occultation} of a planet under the rays of the sun, 176–178.

\AR{خلف} — \AR{وَتَر اختلاف الأُفْق}, see 34$_{4}$ and I, 183. — \AR{اختلاف الحَرَكة} \emph{a}) \Gr{τῆς κινήσεως ἀνωμαλία}, the same as \AR{تعديل}, \emph{the equation of the center}, that is, the difference between the true and the mean longitude of the sun or of the planets, 64, 67$_{20}$, 69$_{18}$, 70$_{17}$, 72$_{8,\,10}$, 73$_{10}$, 74$_{14}$ = \AR{اختلاف المسير}, 95$_{6}$; \emph{b}) \Gr{ἀνωμαλία, ἡ τῆς ἀνωμαλίας κίνησις}, \emph{the anomaly, the anomalistic motion, the argument of the anomaly} (see I, 213), the same as \AR{الحاصة}, 78$_{5}$. — \AR{حركة الاختلاف} (68$_{7}$) or \AR{الحركة في الاختلاف} (86$_{9}$) or \AR{المسير في الاختلاف} (85$_{19}$, 86$_{20}$), \Gr{ἡ τῆς ἀνωμαλίας κίνησις}, \emph{the anomalistic motion} on the epicycle from the apogee of the epicycle, the same as \AR{الحاصّة}. — \AR{الاختلاف المُفْرَد} \Gr{ἡ πρώτη ἀνωμαλία, ἡ ἁπλῆ ἀνωμαλία}, \emph{the simple inequality} of the moon, 76$_{7}$, 77$_{11}$, 78$_{10}$, etc. — \AR{الاختلاف الثاني} \Gr{ἡ δευτέρα ἀνωμαλία}, \emph{the second inequality} of the moon 76$_{9}$, 79$_{4}$, etc. — \AR{اختلاف رُبْع دائرة الكوكب} \emph{the ascensional difference} of any star, 49$_{3,\,4}$ (cf. I, 195). — \AR{اختلاف النهار في رُبْع الدائرة} \Gr{ἡ ὑπεροχὴ τῶν ἐπὶ τῆς ὀρϑῆς καὶ τῆς ἐγκεκλιμένης σφαίρας ἀναφορῶν}, \emph{the ascensional difference} of a point of the ecliptic 39$_{18,\,21}$, 40$_{5,\,6}$ (cf. I, 187 and 195). — \AR{نِصْف اختلاف النهارَيْن} \emph{the difference of two semidiurnal arcs}, 49$_{18,\,19,\,21}$, 50$_{3,\,4}$. — \AR{اختلاف مَجَاز الكوكب في وَسَط السماء} \emph{the difference between the right ascension of a star and the right ascension of the degree of longitude of the same star}, 48 several times (cf. I, 194). — \AR{اختلاف المَنْظَر} \Gr{παράλλαξις}, \emph{parallax}, which is \AR{في الطول} \Gr{κατὰ μῆκος}, \emph{in longitude}, \AR{في العَرْض} \Gr{κατὰ πλάτος}, \emph{in latitude}, \AR{في الارتفاع} \Gr{ἐπὶ τοῦ διὰ τοῦ κατὰ κορυφὴν σημείου καὶ τοῦ κέντρου τῆς σελήνης γραφομένου μεγίστου κύκλου}, \emph{in altitude}, 114–127 and II, 92–101. — \AR{حَرَكَةٌ مُخْتَلِفَةٌ} (opposite \AR{الحركة الوُسْطَى}) \Gr{ἡ ἀνώμαλος κίνησις}, \emph{the unequal} or \emph{true motion}, 67$_{\text{last}}$. — \AR{يَوْمٌ مُخْتَلِفٌ} (opposite \AR{اليوم الاوسط}) \Gr{ἀνώμαλον} or \Gr{καιρικὸν νυχϑήμερον}, \emph{the unequal day}, 73$_{2}$, etc.

\AR{خلق} — \AR{خِلْقَةُ المِرِّيخِ}, by my conjecture for \AR{خلعه المرٮح} of the codex, «the nature of Mars», a name of \emph{Antares}, or \Gr{α} \emph{Scorpii}, in a copy of the Almagest in Naṣīr al-Dīn al-Ṭūsī (see this vol. II, 285); in al-Bīrūnī, whom I cited in vol. II, 287, \AR{طبيعة المرّيخ}. It is a translation of the Greek name \Gr{Ἀντάρης}. Ptolemy, \emph{Tetrab.}, I, 9 (= Frankfurt, I, 7), likens Antares in its nature and effects to Mars (\Gr{Ἄρης}), and very slightly also to Jupiter; Hermes, too, \emph{De stellis beibeniis}, f. 108 of the edition printed at the end of the commentary of Haly [ʿAlī ibn Riḍwān] on the Quadripartitum, Venice 1519, gives it the nature of Jupiter and Mars. Cf. Bouché-Leclercq, \Nal{331}143, n. 3: «Le scorpion est le domicile de Mars (Arès), qui y a son Sosie, Antarès, \Gr{τῷ Ἄρει τὴν χρόαν ὅμοιος} (Cleomed., II, 11)» (Scorpio is the domicile of Mars (Ares), who has his double there, Antares, «like Ares in color»); and 191, n. 3: «C'est en l'honneur de Mars (\Gr{Ἄρης}) — ou peut-être comme force antagoniste et atténuante, participant un peu de la nature de Jupiter (Ptol., \emph{Tetrab.}, II [sic], 9) — que l'étoile la plus brillante du Scorpion porte le nom d'\Gr{Ἀντάρης}» (it is in honor of Mars (\Gr{Ἄρης}) — or perhaps as an opposing and tempering force, sharing a little in the nature of Jupiter (Ptol., \emph{Tetrab.}, II [sic], 9) — that the brightest star of Scorpio bears the name \Gr{Ἀντάρης}).

\AR{]خَامِسَةٌ[}, pl. \AR{خَوَامِسُ}, \emph{fifth sexagesimal parts, fifth minutes}, 9$_{10}$, 10.

\AR{خُوصِيٌّ}, according to the conjecture of II, 285, 286–87, in the \emph{Almagest} translated by al-Ḥajjāj ibn Yūsuf, \Gr{ὑπόκιῤῥος}, \emph{reddish, of a color between yellow and red}. To the relative adjectives denoting colors that I mentioned on p. 286 I can add many others: \AR{زُبْدِيّ} in Dozy; \AR{آسِيّ}, \AR{بَهَارِيّ}, \AR{خَمْريّ}, \AR{فِضِّيّ} in Fleischer, \emph{Kl. Schr.}, II, 178 (and \AR{عُصْفُرِيّ}, II, 639); \AR{قَرَظِيّ} «lohfarben» (tan-colored) in Ibn Durayd, \emph{Geneal. Handbuch}, p. 56, l. 5; many others in al-Dimashqī, pp. 62–69 of the text, 69–80 of the translation, and in Ahmed Teifascite, \emph{Fior di pensieri}, pp. 10, 11, 14, 24, 34, 35 of the text\PrNote{1}{331}{Besides, the abstracts \AR{بِلَّوْريّة} (Dim. 69, last line, and 70, first line, of the text), \AR{كُحْلِيّة} (Teif. 44), \AR{سَمَاويّة} (Teif. 49, Dim. 65), \AR{وَرْديّة} (Teif. 49, Dim. 65).}. The same happens in the modern dialects; a wealth of examples in Harfouch, \emph{Drogman arabe}, Beirut 1894, p. 64, and in Eidenschenk and Cohen-Solal, \emph{Mots usuels de la langue arabe}, Algiers 1897, p. 167.

\AR{الدَّجَاجَةُ} \Gr{ἡ Ὄρνις}, «the hen» (in Eratosthenes and Teucer also \Gr{ὁ Κύκνος, τὸ Ὄρνεον}), the constellation \emph{Cygnus}, 249, 276. Cf. Lane (from al-Qazwīnī).

\AR{مَدْخَلٌ} \emph{the beginning} of a month, \emph{the first day} of a month, 102$_{11}$, 103$_{10}$; and so all the chronologists, who also use the word of \emph{the first day of the year}. Lane: «a time of entrance» (without authority).

\AR{دَرَجَةٌ}, coll. \AR{دَرَجٌ}, pl. \AR{دَرَجَاتٌ}, the same as \AR{جُزْءٌ} (8$_{19-20}$), \Gr{μοῖρα}, a \emph{degree} of a circle. The author uses the plural only after numerals, 40$_{14}$, 41$_{2}$, etc.; without numerals in the spurious appendix, 224–225. Cf. Lane, from the TA.

\AR{دَرِيجَانٌ}, pl. \AR{دَرِيجَانَاتٌ}, \Gr{δεκανός, πρόσωπον}, \emph{adorogen, decan, face} of the astrologers, a word unknown to al-Battānī; see I, pp. XXX–XXXI, and vol. II, 310–312; al-Bīrūnī, \emph{India}, p. 307 of the text, II, 222 of the translation.

\AR{]دَلِيلٌ[}, pl. \AR{أدِلَّاءُ}, \Gr{ὁ ἀφέτης, ὁ κύριος τῆς ζωῆς}, \emph{apheta, significator, hyleg, hilegium}, 203$_{1}$; cf. vol. I, pp. 313–314. An inept definition in Dozy, I, 455–56 (from the Prol.), who gives only the singular. It is \RtoL{\Wd{SY}{ܡܕܰܒܪܳܢܳܐ}}, «ruler, governor, administrator», in Bardesanes, \emph{Le Livre des lois des pays}, in several places collected by Nau in the introduction, p. 18 (Nau translates «conducteurs», guides). — \AR{دَلَالَةٌ}, pl. \AR{دَلَالَاتٌ} and \AR{دَلَائِلُ}, \Gr{ἐπισημασία}, \emph{signification}, a thing that the heavens portend will happen, in the version of the \emph{Tetrabiblos}, in the passage cited in vol. I, p. XXII; Abū Maʿshar, loc. cit., in this vol. II, in the addition to I, p. LXXVIII; Abū Maʿshar, \emph{Introductorium}, maqāla VI, faṣl I (in Boll, \emph{Sphaera}, p. 490, several times); Nicoll, \emph{Catal. Bodlei.}, p. 238 f.

\AR{الدُّلْفِينُ} \Gr{ὁ Δελφίν}, the constellation \emph{Delphinus}, 253; Lane, from al-Qazwīnī.

\AR{دَوْرٌ}, pl. \AR{أَدْوَارٌ}, \Gr{κύκλος}, \emph{a circle, an amount of 360 degrees}, 9$_{16,\,17,\,18}$, 41$_{\text{last}}$, 42 (\AR{دورة}), 78$_{16}$, 106$_{\text{last}}$, 107$_{1,\,8}$, 110$_{3,\,4}$, 112$_{20}$ (\AR{دورة}), etc. — \AR{تَدْوِيرٌ} \emph{roundness}, 270$_{\text{last}}$\PrNote{2}{331}{In this passage the Almagest translated by al-Ḥajjāj also had \AR{تدوير}, as Gerard's version shows: «quae est super revolutionem oris vasis super arcum meridianum» (which is on the round of the mouth of the vessel, on the southern arc). Greek: \Gr{ὁ ἐπὶ τῆς νοτίου περιφερείας τοῦ στόματος}.}, 278$_{\text{penult.}}$; cf. al-Idrīsī, ed. Amari and Schiaparelli, 7$_{2}$: \AR{انّ الارض مدوَّرة كتدوير الكرة}.\footnote{«The earth is round, with the roundness of a ball».} — \AR{تدوير السَّفِينَة} \Gr{ε} \emph{Navis} (or Lac. \Nal{332}864) according to Baily, \Gr{ψ} \emph{Navis} according to Schjellerup, 278. — \AR{فَلَك التدوير} \emph{the epicycle}, see \AR{فلك}. — \AR{مِدْوَارٌ} \emph{the compasses}, 154$_{18}$, 170$_{5}$, 204$_{19}$, 210$_{9}$, 211 five times. — \AR{الفلك المُدِير}, see \AR{فلك}.

\AR{دَوْلَابِيٌّ}, a motion \emph{like that of a water wheel}, a rotation (\AR{دَوْر}) \emph{that takes place vertically} about a horizontal axis, 21$_{22}$, 24$_{11}$ (cf. I, 14, n. 2). Likewise \AR{حركة دولابيّة} in al-Qazwīnī, ed. Wüstenfeld, I, 16, l. 5 from the end (Cairo ed., I, 24), and II, 384, l. 10; \AR{دولابيّة الحركة} in al-Dimashqī, 27 of the text, 25 of the translation. In Dozy, I, 478,\emph{a}: «\AR{دولابيّ} \emph{ayant un mouvement de rotation}, Maml., II, 1, 3» (having a rotary motion).

\AR{الذُّؤَابَةُ} \Gr{ὁ Πλόκαμος}, the constellation \emph{Coma Berenices}, 188$_{15}$, 189$_{1,\,12}$, 258, 278; the plural \AR{الذَّوَائِب}, 259.

\AR{الذَّنَبُ} \Gr{ὁ καταβιβάζων} (\Gr{σύνδεσμος}), \emph{the descending node} of the orbit of the moon, 76$_{16}$, 113 several times, 114$_{6,\,7}$. — \AR{ذَنَب الأَسَد} \emph{Denebola}, \Gr{β} \emph{Leonis}, 258, 275 (Lane without authority). — \AR{ذَنَب الدَّجَاجَة} \emph{Deneb}, \Gr{α} \emph{Cygni}, 276 (Lane without authority).

\AR{الرَّأْس} \Gr{ὁ ἀναβιβάζων} (\Gr{σύνδεσμος}), \emph{the ascending node} of the orbit of the moon, 76$_{15}$, 113 several times, 114$_{6}$. — \AR{رَأْس} is said in al-Battānī only of the equinoctial and solstitial points: \AR{رَأْس الحَمَل} \emph{the beginning of Aries}, 23$_{18}$, 55$_{2,\,4}$, 210$_{18,\,22}$; \AR{راس الجَدْي} \emph{the beginning of Capricorn}, 23$_{14}$, 29$_{16}$, 47–48 several times, 195$_{10,\,15}$, 196$_{8}$, 203$_{15}$, 210$_{17}$; \AR{راس السَّرَطان} \emph{the beginning of Cancer}, 23$_{12,\,17}$, 29$_{16}$, 30$_{18}$, 47–48 several times, 195$_{10}$, 196$_{8}$, 204$_{7}$, 208$_{18}$, 210$_{17}$; \AR{راس الميزان} \emph{the beginning of Libra}, 210$_{8}$. For the beginnings of the other signs he uses only \AR{اوّل}, by which he sometimes also designates the beginnings of the equinoctial and solstitial signs. But in Ḥabash it is said of all the signs (f. 77r, last line but one: \AR{مَدْخَل الشمس رؤوس البروج}\footnote{«The entry of the sun into the heads of the signs».}). — \AR{راس أفُلّن}, see \AR{افلّن}. — \AR{راس ايرقلاس}, see \AR{ايرقلاس}. — \AR{راس الجَبَّار} \Gr{λ} \emph{Orionis}, 278. — \AR{راس الغُول} \emph{Algol}, \Gr{β} \emph{Persei}, 276.

\AR{مِرْآةٌ} \emph{an instrument with which things are seen}; see vol. I, p. LXXV (and the additions in this vol. II). — \AR{قَوْس الرُّؤْيَة} \emph{a}) \emph{the arc of visibility} of the new moon, \emph{mean} (\AR{الوُسْطَى}) and \emph{equated} (\AR{مُعَدَّلة}), 130$_{3,\,10}$, 131$_{18}$, 132$_{5,\,7,\,8}$, 133$_{13}$, 134 several times; cf. vol. I, 267–271. \emph{b}) \emph{the arc of visibility} of the planets, 177 four times; cf. II, 255–262. — \AR{مَرْئِيّ} \Gr{φαινόμενος}, the \emph{seen}, \emph{apparent} place; of the sun the same as the \emph{true} place (116$_{6}$: \AR{ونَجدُ موضع الشمس المرئيّ موافقًا لموضع الشمس الحقيقيّ}\footnote{«And we find the apparent place of the sun agreeing with the true place of the sun».}), of the moon the place found by observation, which needs the correction of the parallaxes, 52 several times, 53$_{\text{last}}$, 85$_{21}$, 88$_{5}$, etc.

\AR{ربط} — VIII, \emph{to be bound together}, construed with \AR{مع}, 194$_{14}$. — \AR{البروج المُرْتَبِطَة} \emph{the related signs of the zodiac}, that is, those that are joined to one another by some astrological aspect, 194$_{14}$.

\AR{ربع} — II, \emph{to divide into four parts}\PrNote{1}{332}{Hence Abulfathi \emph{Annales Samaritani}, p. 118, l. 14: \AR{والاربع مقالات التي تسمّى مربّعة بطلميوس} (\Gr{ἡ Τετράβιβλος}, Quadripartitum).}, 35$_{8}$, 36$_{1}$, 134$_{20}$ (\AR{ورَبِّعْها بخَطَّيْن يتقاطعان على المركز على زوايا قائمة}), 154$_{16}$ (\AR{ثمّ رَبِّعِ الدائرتَيْن أرْباعًا متساويةً})\footnote{134$_{20}$: «and divide it into four by two lines that cut one another at the center at right angles»; 154$_{16}$: «then divide the two circles into four equal quarters».}, 155$_{20}$, 170$_{2}$, 203$_{12}$, 205$_{2}$, 207$_{21}$. Cf. \AR{تربيع} and Lane («he made it four»). — \AR{رُبْع}, the same as \AR{لِبْنَة}, \emph{the mural quadrant}, 43$_{21}$, 45$_{1}$, 128$_{1}$; cf. Dozy, I, 503,\emph{b} («Rba'a-el-moudjib», read \AR{الرُّبْع المُجَيَّب}, «a mural quadrant on which the trigonometrical sines are inscribed», so that the quantities observed need no reduction by trigonometrical tables). — \AR{الرَّابِعُ} (for \AR{الوَتَد الرابع}) \emph{the fourth cardine}, \emph{the lower midheaven}, the point of the ecliptic on the lower meridian, 110$_{8}$ (cf. I, 248). — \AR{]رَابِعَة[}, pl. \AR{رَوَابعُ}, \emph{fourth sexagesimal parts, fourth minutes}, 9 four times, 10, 11. — \AR{تَرْبِيعٌ} \emph{quadrature}, \emph{a fourth part of the circle}\PrNote{2}{332}{Which is subtended by the side of the square inscribed in the circle.}, an arc of 90°; \Nal{333}181$_{\text{last}}$ \AR{على تربيع الشمس الاوسط} «at the mean quadrature from the sun»; 211$_{5}$ \AR{على تربيع جزء الكوكب من فلك البروج} «[we shall put the point of the compasses] on the ecliptic, 90° from the degree of the star»\PrNote{1}{333}{Hence in Ḥabash, f. 135v, 136r and v, 138r and v, \AR{تربيع الطالع} \emph{the nonagesimal}.}; 116$_{16}$ \AR{في تربيعَيِ الشَّهْر} \Gr{ἐν ταῖς διχοτόμοις ἀμφοτέραις}, «in both quadratures of the [lunar] month», that is, at 90° and at 270° from the opposition of the moon to the sun. Likewise among the astrologers \Gr{τὸ τετράγωνον}, \emph{quadrature, the quartile aspect, tetragon}, 194–197. — \AR{المُرَبَّع} \Gr{η} and \Gr{ϑ} \emph{Cancri}, 257.

\AR{مُرَتَّبٌ} \emph{precise, well determined, exactly established}, vol. I, 280 and 281 (from al-Khāzinī), the same as \AR{مُحْكَمٌ} and \AR{مُعَدَّلٌ}. — \AR{مَرْتَبَةٌ}, pl. \AR{مَرَاتِبُ}, \Gr{βαϑμός} (of Theon), see \AR{صعد} and \AR{هبط}.

\AR{رَجَعَ} i, \emph{to go back, to be retrograde}, of planets, 173$_{17,\,21}$. — \AR{رَاجِعٌ} \Gr{προηγούμενος}, a \emph{retrograde} planet, 173$_{16}$, 178$_{2}$. — \AR{رُجُوعٌ} \Gr{προήγησις}, \emph{the regression, retrogradation} of the planets, 98 f., 173, and II, 138–139. — See \AR{قَوْس} and \AR{وَتَر}.

\AR{رجل} — \AR{رِجْل الجَوْزَاء} \emph{Rigel}, \Gr{β} \emph{Orionis}, 268, 275. — \AR{رِجْل الفَرَس} \Gr{α} \emph{Centauri}, 272, 279; in the other astronomers \AR{رجل قنطورس} (see II, 174, n.).

\AR{رحي} — \AR{دَوْرٌ رَحَاوِيٌّ} \emph{rotation like that of a millstone}, that is, \emph{horizontal rotation about a vertical axis}, 24$_{11}$ twice; cf. I, 16, n. Al-Qazwīnī, ed. Wüst., I, 16, l. 5 from the end (= Cairo ed., I, 24), and II, 384, l. 10, \AR{حركة رَحَوِيَّة}; al-Dimashqī, 27 of the text, 25 of the translation, \AR{دَوَرَانًا رَحَوِيًّا}.

\AR{رُخَامَةٌ} \emph{a sundial}, especially a \emph{horizontal} one, 203–206; \AR{الرخامة القائمة} \emph{a vertical sundial}, 208$_{14}$. The word is already in al-Farghānī, al-Khwārizmī, etc. See also Dozy, I, 519,\emph{a} (from Dorn and the Catal. Leid.); al-Jaghmīnī, 234 (with my emendation, ZDMG XLVIII, 1894, 122); Beigel, \emph{Ueber die Gnomik} [sic] \emph{der Araber}, Fundgruben des Orients, vol. I, 1809, 412, etc.

\AR{المرْزَمُ} \Gr{β} \emph{Canis Minoris}, 188$_{15}$ (cf. I, 125, n. 3 and 295), 189$_{12}$, and II, 283 (from the Spanish version). Cf. Lane.

\AR{رِسَالَةٌ} \emph{the precepts of computation, the procedure of computing}, in some writers. To the examples collected in vol. I, p. XXXII, n. 3, add: a reader's gloss that crept into the text of Ḥabash, f. 146r, \AR{وامّا الذي في الرسالة الصحيحة لحبش فهو ان نضرب جملة الخاصّة المعدَّلة بالجدول الاول في جيب...}; likewise in Ibn Abī Uṣaybiʿa, II, 40 (the life of Aṣbagh b. Muḥ. Ibn al-Samḥ), \AR{زيجه الذي الفه على احد مذاهب الهند المعروف بالسندهند وهو كتاب كبير مقسم على جزئين احدهما في الجداول والآخر في رسائل الجداول} «of which one gave the tables, the other the ways of computing by the tables themselves», which Suter, p. 85, rendered «Abhandlungen (Erläuterungen)» (treatises (explanations)).\footnote{Ḥabash: «as for what is in the correct \emph{risāla} of Ḥabash, it is that we multiply the sum of the equated anomaly by the first table into the sine ...»; Ibn Abī Uṣaybiʿa: «his \emph{zīj}, which he composed after one of the systems of the Indians, known as the Sindhind; it is a big book divided into two parts, one on the tables, the other on the \emph{rasāʾil} of the tables».} — \AR{مُرْسَلٌ} \emph{a}) \emph{commonly handed down, received by tradition, commonly accepted}, 116$_{5}$ \AR{الى الالف والمائتين والعشرة التي جعلها بُعْد الشمس المُرْسَل عن مركز الارض} «to those 1210 that [Ptolemy] laid down as the commonly accepted geocentric distance of the sun»; 181, in the title of the chapter, \AR{وذكرُها مرسلًا على نحو ما ذكرته القدماء والاوائل} «according to the received tradition that the ancients handed down». Likewise I, 280 (from al-Khāzinī) \AR{القول الثاني عَمَلُه مرسلًا} «the second method, received by tradition [from the Indians]». Cf. \emph{Gloss. Tabari}, p. CCLXII f.: «\AR{مُرْسَلٌ} \emph{common}, of a measure»\PrNote{2}{333}{The parallel passage of the \emph{Annals} of Ibn al-Athīr, ed. Tornberg, VI, 254 (\AR{كيلًا مرسلًا}), is wrongly translated «mesure comble» (heaped measure) by Sauvaire, \emph{Matériaux}, 3rd part (J. As., 8, vol. VII, 1886, 452).}; Dozy \AR{الكلام المُرْسَل} «prose simple et libre, sans \Nal{334}rime» (simple and free prose, without rhyme). Perhaps the first of the examples in Friedlaender, 48, belongs to this meaning: \AR{يكاد لا تجد بوجه شخصا ضفي له هذا الباب نعم ولا تجد فيه كلاما مرسلا لاحد الا على تشويش كثير} «you will find hardly anyone to whom this subject is clear; indeed, you will find no commonly received account of it by anyone that is not very disordered»; Friedl.: «eine deutliche (?) Ansicht» (a clear (?) view). Ibn al-Haytham, \emph{Hayʾat al-ʿālam}\PrNote{1}{334}{In Steinschneider, \emph{Supplément à la notice sur un ouvrage astron. d'Ibn Haitam} (Bullettino di bibliografia e di storia delle scienze matematiche, XVI, 1883, p. 510).}: \AR{لم يزل كثير من اصحاب التعليم ممن انعم النظر في علم الهيئة ... يجردون قولا مرسلا يشرحون فيه بالجليل من القول شكل العالم وكل واحد من اجزائه ... الا انهم سلكوا في ذلك طريقا ...} «the mathematicians who are well versed in the things of the heavens have not ceased ... to set down by itself a commonly received account, in which they excellently showed the form of the world and of each of its parts ...; but in doing this they have followed a way ...». Ibn al-Haytham then wishes to teach the matter not more fully, but in a new way. The Hebrew translator Jacob ben Machir (Bullet. XIV, 1881, p. 737) translates: \RtoL{\Wd{HE}{יכונו} \Wd{HE}{מאמר} \Wd{HE}{פשוט} \Wd{HE}{יבארו} \Wd{HE}{בו} \Wd{HE}{במאמר} \Wd{HE}{נכבד} \Wd{HE}{מספיק}}, «they would set up a simple account, in which they would explain in an illustrious and sufficient account ...». The Hebrew version of Solomon ibn Pater, made in 1322 (Bullet., ibid., 739): \RtoL{\Wd{HE}{להפריד} \Wd{HE}{מאמר} \Wd{HE}{משולח} \Wd{HE}{יבארו} \Wd{HE}{בו} \Wd{HE}{במאמר} \Wd{HE}{גם} \Wd{HE}{אבו׳}}, «that they would set apart a sent\PrNote{2}{334}{That is, \AR{مُرْسَل}. Steinschn., Bull. XVI, 1883, 507: «\RtoL{\Wd{HE}{משולח}} ce qui est ordinairement la version de \AR{مطلق}, \emph{absolu}» (\emph{mšulaḥ}, which ordinarily renders \emph{muṭlaq}, absolute). In the same place he thinks that \RtoL{\Wd{HE}{נכבד} \Wd{HE}{אוכית}} must be restored for \RtoL{\Wd{HE}{אבו׳}}.} account, in which they would set out, in an account also illustrious ...». Abraham de Balmes (Bull. XIV, 733), from the Hebrew: «ut simplicem sermonem intenderent quo nobili narratione ac sufficienti notam facerent ...» (that they would aim at a simple account by which they would make known, in a noble and sufficient narration, ...). \emph{b}) an account \emph{touching on the sum of things in passing}, \emph{setting out things summarily}, 109$_{20-21}$ \AR{قد تقدم ذكره في هذا الكتاب ... ذكرًا مُرْسَلًا} «this has already been set out summarily in this book». Likewise Ḥamza al-Iṣfahānī, ed. Gottwaldt, p. 8 (bāb I, faṣl I): \AR{الفصل الاول من الباب الاوّل في ذكر طبقات ملوك الفرس الاربع ذكرًا مرسلًا مجرَّدًا من الاخبار والسير والاوصاف}; it is in fact a simple chronological list, which is then explained in faṣl II, \AR{في اعادة ذكر بعض ما مضى في الفصل الاوّل من التاريخ مع شرح له اتى به موسى بن عيسى الكسروي}.\footnote{«The first section of the first chapter, on the mention of the four classes of the kings of Persia, a \emph{mursal} mention, stripped of the reports, the histories and the descriptions»; «on going back to some of the dates of the first section, with a commentary on them that Mūsā ibn ʿĪsā al-Kisrawī brought».} Cf. Friedlaender, 48,\emph{b}: «Ham 4, 17 \AR{ذكر ال\RtoL{\Wd{HE}{מִצְווֹת}} ذكرًا مرسلا} eine blosse Erwähnung, ohne weitere Ausführung, vgl. 5 l. Z. dafür \AR{ذكرا مطلقا}» (a mere mention, without further treatment; cf. p. 5, last line, ... for it). Perhaps the second of the three examples in Friedlaender should be brought back to this very meaning (\AR{بقول مرسل}, «mit klaren Worten», in clear words).

\AR{الرِّشَاء}, the last of the lunar mansions, about \Gr{β} \emph{Andromedae}, 189$_{7}$, also called \AR{بطن الحوت}; cf. al-Ṣūfī, 118 and 120 n. 1; al-Bīrūnī, \emph{Chron.}, 346 and 348 of the text, 350 and 352 of the translation; Barhebraeus, \emph{Astron. Syr.}, 125 of the text, 110 of the translation; al-Qazwīnī, I, 51 (Cairo ed., I, 81–82), etc. In computations only \Gr{β} Andromedae is taken into account, whence the discrepancies that Lane noted.

\AR{]رَصْدٌ[}, pl. \AR{أَرْصَادٌ}, \Gr{τήρησις}, \emph{an astronomical observation}, 7$_{4,\,10}$, 61$_{20,\,21}$, 62$_{2,\,3,\,17}$, 63$_{6,\,9}$, 64$_{20}$, 66$_{21}$, 73$_{13}$, 84$_{17}$, 88$_{17,\,18}$, 99$_{16,\,19}$, 129$_{20}$, 187$_{15,\,21}$, 191$_{16,\,17,\,21}$, 192$_{1,\,2}$, 209$_{8}$, as among all the astronomers. Cf. Dozy, I, 532,\emph{b} (from the Prol. and Bc). — \AR{رَصَدٌ} \emph{an observatory}; see vol. I, p. XI, n. 7; \Nal{335}add \emph{Catal. Leid.}, III, 111, no. 1101 (from the work of Yaḥyā b. Muḥ. b. Abī l-Shukr), the verses of the poet and mathematician Abū l-Ṣalt Umayya in al-Maqqarī, Leiden ed., I, 326 (Cairo ed. 1302–1304, I, 232), etc.

\AR{رَفَعَ} a, with \AR{الى}, \emph{to convert} a sexagesimal fraction of a lower order \emph{into another of a higher}, as seconds into minutes, minutes into degrees, 106$_{19,\,21}$; al-Bīrūnī, \emph{Chron.}, text 146, ll. 19–20. Ḥabash, with a double accusative: f. 77r, l. 7 \AR{فيجتمع من الضرب دقائق نرفعها درجًا}; f. 78v, l. 6 from the end \AR{فيجتمع من الضرب ثواني نرفع كل س منها دقيقة} (= 119r, ll. 6 and 7–8; 127r, last line; 135r, ll. 8–9); f. 89r, l. 10 \AR{فيجتمع من الضرب دقائق نرفع كل س دقيقة منه جزءًا} (= 93v, l. 2; 94v, l. 6 from the end; 99v, l. 5; 103r, ll. 8–9; 115v, ll. 5–4 from the end; 117r, l. 6); f. 89r «what comes out \AR{رفعناه مَرْتَبَةً}» (that is, we shall multiply by 60). Hence Oloug Beg, 24 of the text (the translation, 24, not very good): \AR{تاريخ رومى پيش از تاريخ هجريست بچندين روز ٣٤٠٧٠٠ وچون مرفوع كنند چنين باشد ا لد لح ك وپيش از تاريخ فارسى است بچندين روز ٣٤٤٣٢٤ وچون مرفوع كنند چنين باشد ا له لح مد وتاريخ عربى پيش از تاريخ فارسى است بچندين روز ٣٢٦٤ وچون مرفوع كنند چنين باشد \AbjadZero{} ا \AbjadZero{} كد} «the era of the Seleucids preceded the era of the Hijra by 340700 days, which, if [they are taken as sexagesimal thirds and] converted into the higher orders, make 1° 34′ 38″ 20‴. And [it preceded] the era of the Persians by 344324 days, which, converted into sexagesimals of the higher orders, make 1° 35′ 38″ 44‴. The Arab era preceded the Persian by 3264 days, which, converted into sexagesimals of the higher orders, make 0° 1′ 0″ 24‴».\footnote{0° 1′ 0″ 24‴ are 3624 thirds; the eras of the Hijra and of Yazdajird are 3624 days apart (Part I, p. 70, n. 2). The 3264 of the Persian quotation and of the Latin is a slip.} The same \AR{مرفوع كنند}, p. 29 of the text, 30 of the translation. Mīram Čelebī in Oloug Beg, translation, pp. 70, 71, 77, 78, 82, 143 (in the notes: \emph{marfūʿ}, «haussé» (raised), = a sexagesimal fraction «multiplied by 60»; «bis elevata» (twice raised) = «multiplied by 60 × 60»). See further Badr al-Dīn Muḥ. Sibṭ al-Māridīnī in Woepcke, \emph{Sur l'introduction de l'arithmétique indienne en Occident}, Rome 1859, pp. 67, 69. The opposite is \AR{حَطَّ} u (cf. 9$_{7,\,9}$); Ḥabash, f. 88v and f. 98r, «what comes out \AR{نحطّهُ مرتبةً}», that is, we divide by 60, or \emph{convert into a sexagesimal fraction of a lower order}; f. 145v \AR{بعد ان نحطّه منزلةً}; f. 124v \AR{ضربتَه في ه وحططته مرتبةً ... وكذلك ... فتضربه في ه وتنصّفه وتحطّه مرتبة}. — VIII, with \AR{الى}, \emph{a sexagesimal fraction was converted into another of a higher order}, 106$_{20,\,22}$; cf. Ḥabash, f. 19r, l. 1, \AR{ورفعنا ما ارتفع}, «and we again converted into the higher order what had already been converted». The opposite is \AR{اِنْحَطَّ}, \emph{a sexagesimal fraction was converted into a fraction of a lower order}, 9$_{7,\,9}$; whence \AR{منحطّ ڭيرند} in Oloug Beg, 119, last line but one (translation 165, «abaissé», lowered), and in Mīram Čelebī (in the notes to the translation of Oloug Beg, 74, 75, 83, 143). — \AR{ارتفاع اوّل الحَمَل او اوّل الميزان} \emph{the complement of the latitude of a given city, the complement of the altitude of the pole in that city}, 44$_{1,\,14,\,15}$, 50$_{24}$, 51$_{1}$, 54$_{10}$, etc. (cf. I, 196). — \AR{الارتفاع في وَسَط السماء} \emph{the meridian altitude}, 50–51, 53$_{7}$.

\AR{رقّ} — \AR{مَرَاقُّ بَطْنِ الدُّبّ} \emph{Merak}, \Gr{β} \emph{Ursae Majoris}, 276.

\AR{مَرْكَزٌ} \emph{centrum} (in the West of the Middle Ages), the arc of the ecliptic between the longitude of the apogee of the eccentric and the mean longitude of the planet (or of the center of the epicycle), counted from W to E, 97$_{12,\,15}$, 172$_{2}$ (where the definition is), 173$_{12}$; cf. II, 240. — \AR{المركز المعدَّل} \emph{the center equated} by means of the equation of the center, \emph{the true center}, the arc of the ecliptic counted from the longitude of the apogee of the eccentric to the true longitude of the planet (or of the center of the epicycle), 97–98, 172$_{6}$ (where the definition is), 174$_{7}$; the same as \AR{المركز الحقّيّ} (97$_{15}$). In the \emph{Isagoge} of Paul of Alexandria (AD 378) \Gr{κέντρον}, among the Indians \emph{\textbf{kendra}}. — \AR{تعديل الحاصّة والمركز}, see \AR{تعديل}.

\Nal{336}\AR{الرَّامِي} \Gr{ὁ Τοξότης}, the constellation \emph{Sagittarius}, in the catalogue of the fixed stars from the Almagest, 261; but elsewhere always \AR{القوس}. Cf. Lane. — \AR{عُرْقُوب الرامي} 262 and 278, but cf. II, 163 n.

\AR{الأَرْنَبُ} \Gr{ὁ Λαγώς}, the constellation \emph{Lepus}, of feminine gender, 269; cf. Lane, from al-Qazwīnī.

\AR{المُرِيحُ} \Gr{τὸ Θυμιατήριον}, the constellation \emph{Ara}, 273, also called \AR{المِجْمَرَةُ}. The name \AR{المريح} is very rare in the other astronomers.

\AR{الزُّبْرَةُ}, the eleventh lunar mansion, comprising \Gr{δ} and \Gr{ϑ} \emph{Leonis}, 189$_{2}$. Cf. al-Ṣūfī, al-Bīrūnī, etc.

\AR{الزُّبَانَيَان}, the sixteenth lunar mansion, comprising \Gr{α} and \Gr{β} \emph{Librae}, 189$_{4}$. Cf. al-Ṣūfī, al-Bīrūnī, etc.

\AR{زجّ} — \AR{زُجُّ سَهْم الرامي} \Gr{γ} \emph{Sagittarii}, 278.

\AR{زمن} — \AR{أَزْمَان الساعات} \Gr{ὡριαῖοι χρόνοι}, \emph{times of the hours}, that is, the degrees of the equator (15 of which make an equinoctial hour) that measure one seasonal hour, the duration of one seasonal hour counted in degrees of the equator, 42 and very often. — \AR{أَزْمَان فَلَك مُعَدِّل النَّهَار} \Gr{τοῦ ἰσημερινοῦ χρόνοι}, \emph{degrees of the equator}, 20 (from which, and from 73$_{\text{last}}$, the matter is quite clear), 39$_{8}$, etc. — \AR{أَزْمَان المَطَالِع} \Gr{ἀναφορικοὶ χρόνοι}, \emph{the times of ascension}, that is, \emph{the degrees of the ascensions}, 39$_{22}$, 41 three times, and very often. — \AR{أَزْمَان المغارب} \emph{the equatorial degrees of the settings of the signs}, 133$_{20,\,22}$, 177$_{16}$. — \AR{زَمَان الكُسُوف}, pl. \AR{أزْمَان} and \AR{أَزْمِنَة}, \Gr{χρόνοι τῶν τῆς ἐκλείψεως}\footnote{The print has \Gr{ἐκλίψεως}.} \Gr{ἐπισημασιῶν}, \emph{one of the phases of eclipses}, of which there are five in total eclipses: \AR{بَدْءُ الكسوف} \Gr{τοῦ πρώτου ἐκλείποντος χρόνος}, the beginning of the eclipse; \AR{بَدْء المَكْث} \Gr{ἀρχὴ τῆς μονῆς}, the beginning of totality; \AR{وَسَط الكسوف} \Gr{μέσος χρόνος τῆς ἐκλείψεως}, the middle of the eclipse; \AR{بدء الانجلاء} \Gr{τοῦ πρώτου ἀναπληρουμένου χρόνος}, the beginning of the emersion; \AR{تمام الانجلاء} \Gr{τοῦ ἐσχάτου ἀναπληρουμένου χρόνος}, the end of the emersion, 148, etc.

\AR{]زَوْجٌ[}, pl. \AR{أَزْوَاجٌ}, \Gr{ἄρτιος}, \emph{an even number}, 11$_{3,\,7}$; cf. Lane.

\AR{زَوَالٌ} \Gr{μεσουράνησις}, \emph{the passage through the meridian, culmination}, 125$_{5,\,6}$, 126$_{17,\,18,\,22}$ and II, 95–101 (cf. II, 237), places where the moon and the signs that the moon occupies are concerned: hence \AR{خَطّ الزَّوَال} in the tables II, 95–101, the same as \AR{خَطّ نِصْف النهار}, \emph{the meridian} of a given city. When the sun is concerned, it is \emph{the passage of the sun through the meridian}, that is, \emph{true noon}, as in Ḥabash (f. 100v) and the other astronomers, and among the traditionists and the jurists who deal with the times of prayer. Rightly al-Ghazālī, \emph{al-Munqidh}, Cairo 1309, p. 32: \AR{ولا فَرْقَ بين الزوال وبين كوْن الشمس في وسط السماء}.\footnote{«There is no difference between the \emph{zawāl} and the sun's being in the middle of the sky».} Cf. also Dozy, I, 615,\emph{a}. — \AR{مطالع الزوال}, see \AR{مطالع}.

\AR{زَاويَةٌ}, pl. \AR{زَوَايَا}, \Gr{αἱ γωνίαι τοῦ}\footnote{The print has \Gr{τῆς}.} \Gr{ὁρίζοντος} (\emph{Almag.}, VI, 11, ed. Halma, vol. I, 444), the four \emph{cardinal points} of the horizon, in the version of the \emph{Tetrabiblos}; see vol. I, p. XXI, n. 1. — \AR{زاوية الطول} \emph{the angle} between the ecliptic and a given vertical circle, 121–124, 126$_{7}$ (cf. I, 257). — \AR{زاوية العرض} \emph{the angle of latitude, the complement of the angle of longitude}, 121–124.

\AR{زِيجٌ}, see vol. I, p. XXXI, n. 5.

\AR{سَائِرٌ} occurs in the sense of \emph{all} 9$_{12}$, 11$_{3}$, 22$_{12}$, 28$_{1}$, 74$_{8}$, 83$_{20}$ (all the planets), 107$_{22}$, 115$_{10}$, 193$_{13}$, 196$_{22}$, 209$_{18}$, 211$_{\text{last}}$. Cf. \emph{Tāj al-ʿarūs}, III, 251; Lane; Friedlaender, 53; often in the book of the \emph{Alf layla}, etc.

\AR{]سَابِعَةٌ[}, pl. \AR{سَوَابِعُ}, \emph{the seventh sexagesimal part, the seventh minute}, 10 three times. — \AR{السَّبُعُ} \Gr{τὸ Θηρίον}, the constellation \emph{Lupus}, 272; Lane, from al-Qazwīnī. — \AR{سَبُعُ البَحْر} \Gr{τὸ Κῆτος}, the constellation \emph{Cetus}, 266.

\AR{سبق} — \AR{سَبْقُ القَمَر ]للشمس[} \emph{the synodic} or \emph{relative motion of the moon}, 130$_{8}$, 145, etc. — \AR{سَبْق القمر المُخْتَلِف للشمس في الساعة} \emph{the unequal relative motion of the moon in an hour}, 141$_{21}$.

\Nal{337}\AR{سَحَابِيٌّ} \Gr{νεφελοειδής}, a \emph{nebulous} (star), 189$_{12}$, 257 four times, 261 twice, 267; the same as \AR{غَمَامِيّ}.

\AR{]سَادِسَة[}, pl. \AR{سَوَادِسُ}, \emph{the sixth sexagesimal part, the sixth minute}, 10, 11 three times, 12. — \AR{تَسْدِيسٌ} \Gr{ἑξάγωνον}, \emph{the sextile aspect}, that is, a sixth part of the circle of the ecliptic, an interval of 60° between the longitudes of two stars, 194–197 (cf. Dozy, I, 642, from the Prol., Bc, 1001 N).

\AR{سَرِيرٌ} \Gr{κατάστρωμα}, \emph{the deck of a ship}, 278$_{\text{last}}$, 279 (cf. II, 275, in the Spanish version «lecho», bed).

\AR{سطر} — \AR{سَطْرُ العَدَد}, pl. \AR{سُطُور العَدَد} or \AR{سُطُور الأَعْدَاد}, \Gr{τοῦ ἀριϑμοῦ σελίδιον}, \emph{the column of a mathematical table that gives the argument}, 15$_{21}$, 16 several times, 18–19, 32$_{23}$, 33$_{9}$, 112$_{8}$, 218$_{14}$ and very often; likewise in the headings of almost all the tables\PrNote{1}{337}{So also Ḥabash, Oloug Beg, al-Bīrūnī (\emph{Chron.}, 162–166 of the text), etc.}. The columns in which the functions are given are called \AR{جداول}. — \AR{سُطُور العَدَد المربَّع} \emph{a column of fourfold argument}, vol. II, pp. 57–58. — \AR{سَطْر العَدَد المُشْتَرِك} \Gr{ἀριϑμοὶ κοινοί}, \emph{a column giving an argument common to several tables}, 40$_{18}$, 41$_{9}$, 43$_{1}$, and vol. II, 61–64, 68–71.

\AR{سعد} — \AR{سَعْدُ بُلَعَ}, the twenty-third lunar mansion, comprising \Gr{ν} or \emph{Fl. 13} (according to Schjellerup \emph{Fl. 7}), \Gr{μ} and \Gr{ε} \emph{Aquarii}, 189$_{6}$; cf. the addition to I, 125, in this vol. II. — \AR{سَعْدُ السُّعُودِ}, the twenty-fourth lunar mansion, comprising \Gr{β} and \Gr{ξ} \emph{Aquarii} and \emph{c′} (Schjell. \emph{c}) \emph{Capricorni}.

\AR{السَّفِينَةُ} \Gr{ἡ Ἀργώ}, the constellation \emph{Navis} or \emph{Argo}, 278; Lane, from al-Qazwīnī.

\AR{سُقُوطٌ} \Gr{ἔμπτωσις, ἀρχὴ τῆς ἐκλείψεως}\footnote{The print has \Gr{ἐκλίψεως}.}, \emph{immersion}, one of the phases of eclipses, 147 ff.

\AR{السَّاقِي} \Gr{ὁ Ὑδροχόος}, the constellation \emph{Aquarius}, in the catalogue of the fixed stars from the Almagest 263; but elsewhere always \AR{الدَّلْو}.

\AR{سلس} — 34$_{17}$ \AR{مَوْضع سَلِسُ الوَجْهِ}, a place with a \emph{smooth} surface (Plato of Tivoli: «planaeque faciei», and of a plane face); 203$_{10-11}$ \AR{صفيحة نُحَاس مستوية السطح سَلِسَة الوجه} «of an even and \emph{smoothed} surface»; 210$_{5}$ \AR{سلسة السطح} «of a \emph{polished} surface»; 215$_{8}$ \AR{ويكون وجه اللِّبْنَة سَلِسًا} «let the surface of the brick be \emph{polished}».

\AR{سمت} any \emph{direction}, 92$_{21}$, 93$_{18}$, 96$_{17}$, 136$_{19}$, 187$_{13}$; whence \AR{سَمْت الرَّأْس} or \AR{سَمْت الرُّؤُس}, «the direction of the head», \Gr{ἡ κορυφή, τὸ κατὰ κορυφὴν σημεῖον}, «zenith capitis» or «zenith capitum» in Plato of Tivoli, «el zonte (el zont) de la cabeça» in the Spanish version\PrNote{2}{337}{In some of the \emph{Libros del saber de astronomia} \AR{سمت} is «zonte», \AR{سمت الراس} «cenit».}. — \AR{سَمْت ... من دائرة الأُفْق} «the direction ... on the circle of the horizon», counted in degrees of the circle, \emph{the azimuth} («zenith»\PrNote{3}{337}{«De azimuth» is the spurious heading of ch. XI (Nuremberg ed., f. 15r). The genuine heading in the list of chapters (f. 2r): «In cognitione zenith altitudinis et umbrae circuli horizontis ...» (on the knowledge of the azimuth of the altitude and of the shadow on the circle of the horizon ...).} in Plato of Tivoli), of which there are countless examples. It should be noted that the old Arabs count the \emph{azimuth} from the E or W point of the horizon, we from the S or N point; therefore the azimuth of points of the ecliptic in the Arabs does not differ from the \emph{amplitude}. Only on pp. 29–30 and 34 does al-Battānī leave out \AR{من دائرة الافق}; hence \AR{سمت المَطْلَع} \emph{the ortive amplitude}, \AR{سمت المَغِيب} \emph{the occiduous amplitude}, \AR{سمت الجَنُوب} \emph{the azimuth} or \emph{direction of the south}. — \AR{سمت القِبْلَة} \emph{the azimuth of the qibla, the direction of the qibla}, that is, the angle between the arc of a great circle perpendicular to the meridian of a given city and the arc of a great circle joining the given city with Mecca, 206–208.

\AR{سَمِعَ} a, with \AR{ل}, \Gr{ἀκούειν}, \emph{to hear}, of a point of the ecliptic that is as far backwards from an equinoctial point (that is, in the southern hemisphere) as another point (\AR{آمِرٌ}) is forwards, 195$_{19}$, 196$_{1}$. \Nal{338}— \AR{جُزْءٌ سَامِعٌ} \Gr{ἀκοῦον τμῆμα}, \emph{a hearing, obeying degree}, among the astrologers, the same as \AR{مُنْخَفِضٌ}, \AR{مُطِيعٌ}, 196$_{6}$.

\AR{سَمْكٌ} \emph{the thickness} of a ring, namely the space between the inner concave surface and the upper convex surface, 211$_{12,\,16}$, 212$_{7,\,14,\,16,\,21}$, 213$_{1,\,2,\,12}$; so the geometers designate the \emph{depth} (\Gr{τὸ βάϑος}) of bodies. Cf. Lane: «in the present day, it signifies the \emph{extent} of anything \emph{from top to bottom}; its \emph{height, depth} and \emph{thickness}»\footnote{The print has «und».}. — \AR{السَّمَكَتَانِ} \Gr{οἱ Ἰχϑύες}, the constellation \emph{Pisces}, in the catalogue of the fixed stars from the Almagest, 265; but elsewhere always \AR{الحوت}. Cf. Lane.

\AR{سَمَّى}, with the accusative and \AR{من}, \emph{to divide a smaller quantity by a larger one}, according to the western Arabs, in a spurious passage 225$_{2}$: \AR{وسَمِّ ذلك من نصف قوس الليل وخذ ذلك الاسم من فضلة الفضلتيْن}. See what I said in vol. I, pp. LXXIX–LXXX and 326; further Muḥ. b. Aḥmad b. Muḥ. al-Ṣabbāgh (d. after 1060 H), \emph{Silk farāʾid al-yawāqīt}, Fez 1319, p. 25: \AR{فصل في التسمية وهي من انواع القسمة الا انها مختصّة بقسمة قليل على كثير فلا يخرج فيها عدد صحيح ابدًا ... وهي قِسْمانِ تسمية صحيح من صحيح وتسمية كسر او مع صحيح من صحيح او مع كسر}.\footnote{225$_{2}$: «and \emph{sammi} that from half the nocturnal arc, and take that \emph{ism} from the excess of the two excesses»; al-Ṣabbāgh: «a section on the \emph{tasmiya}: it is one of the kinds of division, except that it is particular to the division of a small number by a large one, so that a whole number never comes out of it ... and it is of two kinds: the \emph{tasmiya} of a whole number by a whole number, and the \emph{tasmiya} of a fraction, or of a fraction with a whole number, by a whole number or with a fraction».} Cf. below s. v. \AR{نسبة}. — \AR{اِسْمٌ} a mathematical \emph{ratio} (the same as \AR{نسبة}), in the spurious passage just cited; cf. I, 326 and s. v. \AR{نسبة}. — \AR{المُسَمَّى} the \emph{numerator} of a fraction, I, 326; \AR{المسمَّى منه} the \emph{denominator}, I, 326.

\AR{السُّنْبُلَةُ} \emph{a}) \Gr{ἡ Παρϑένος}\footnote{The print has \Gr{Πάρϑενος}.}, the constellation \emph{Virgo}, very often. \emph{b}) \Gr{ὁ Στάχυς}, \emph{Spica}, \Gr{α} \emph{Virginis}, the same as \AR{السِّمَاك الأَعْزَل}, in the catalogue of the fixed stars 259.

\AR{سنو} — \AR{سنون مَبْسُوطة}, see \AR{بسط}. — \AR{سنون مَجْمُوعَة} \emph{anni collecti}, the years collected from an era, the sum of the years counted from the epoch of an era, not a span of years counted from any moment of time; see II, 199 and very often. — \AR{سنون تَامَّة} \emph{tropical years}, 192, 223, and the table II, 187 (cf. II, 295). — Very uncertain 21$_{22}$ \AR{ودور الفلك هناك دَوْلابيّ وهو السنوي}.\footnote{«And the rotation of the sphere there is like a water wheel (\emph{dūlābī}), and it is the \emph{sanawī}».} I translated in I, 14: «et sphaera ad similitudinem rotae aquariae vel rotae putei» (and the sphere like a water wheel or a well wheel), having in mind \AR{سَانِيَة}, the same as \AR{دَوْلاب}\PrNote{1}{338}{Plato leaves out \AR{وهو السنوي}; what precedes he translates: «coelique circumrotatio tornatoris instrumenti formam obtinet» (and the revolution of the sky has the form of a turner's instrument).}. But then it seems that \AR{السّنَوِيّ} = \AR{السَّانَوِيّ} must be read. It is a \emph{vertical} rotation about a horizontal axis.

\AR{سهم} — \AR{سَهْم دائرة الشمس} \emph{the sagitta of the solar disc}, that is, the sagitta of the eclipsed part of the disc, 164$_{21,\,22}$; \AR{سهم دائرة القمر} \emph{the sagitta of the lunar disc}, 165$_{2}$; \AR{سهم الظِّلّ} \emph{the sagitta of the shadow} in eclipses, 150 several times. See I, 276. — \AR{سَهْمُ السَّعَادَة} \Gr{ὁ κλῆρος τῆς Τύχης}, \emph{the Part of Fortune}; see I, 314, n. 1, where I gave the true definition, such as is gathered from the doctrines of Ptolemy\PrNote{2}{338}{\emph{Tetrab.}, III, 10 (= Frankfurt III, 12): «The Part of Fortune is that which at all times (\Gr{πάντοτε}), by day and by night, is gathered from the number of degrees of the interval from {⊙} to {☾}; this number we shall cast off from the ascendant (\Gr{ἀφαιροῦντες ἀπὸ τοῦ ὡροσκόπου}) in the order of the signs (that is, counting towards the east). Where the number falls, that degree and place of the zodiac we shall say is held by the Part of Fortune; so that whatever ratio (\Gr{λόγον}) and configuration (\Gr{σχηματισμόν}, that is, angular distance) the sun has to the ascendant (\Gr{πρὸς τὸν ἀνατολικὸν ὁρίζοντα}), the moon has the same to the Part of Fortune, which thus becomes, as it were, a lunar ascendant (\Gr{ὥσπερ σεληνιακὸς ὡροσκόπος})».} and of the greater part of the Arab astrologers. They do not distinguish diurnal nativities from nocturnal ones. Nor do the precepts of Nechepso and Petosiris differ from Ptolemy's method, although they lay down that the Part of Fortune is to be found in two ways, a diurnal and a nocturnal. For by day they add the interval from {⊙} to {☾}, taken in the order of the signs, to the ascendant «in the \emph{left} direction» (that is, in the order of the signs); by night they add the interval from {☾} to {⊙}, that is, the complement of the diurnal interval to 360°, to the ascendant «in the \emph{right} direction». \Nal{339}What is gathered by either way is always one and the same, and agrees with Ptolemy's method. Vettius Valens, however, whom Firmicus sometimes follows, bids that the addition always be made in the left direction; for which reason the diurnal place of the Part of Fortune differs from the nocturnal\PrNote{1}{339}{On the Part of Fortune among the ancients see Bouché-Leclercq, 288–96. — The \Gr{κλῆροι}, \emph{parts}, \AR{سِهَامٌ}, are many; cf. Alcabitius, the whole of the fifth treatise, f. dd8r–ee3v in the edition of 1485.}. The definition of al-Tahānawī, \emph{Dictionary}, p. 698 (Constantinople ed. 772), unless it is mutilated, follows the opinion of Vettius Valens: «\emph{By day} they take [the interval of longitude] from {⊙} to the degree of {☾} and add to it the degree of the ascendant; then they cast off the sum by thirty degrees from the ascendant, and where the subtraction ends, there will be the place of the Part of Fortune. \emph{By night} they take [the interval] from {☾} to the degree of {⊙} and add to it the degree of the ascendant». A diurnal example follows: let the ascendant be in 10° of Aries, {⊙} in 20° of Leo, {☾} in 15° of Libra; then {⊙} − {☾} = 55°, to which the 10° of the ascendant are to be added. They make 65°. When 30° are given to Aries and 30° to Taurus, 5° are left for Gemini; the place of the Part of Fortune will therefore be in 5° of Gemini.

\AR{سوع} — \AR{سَاعَةٌ مُسْتَوِيَةٌ} (214$_{12}$) or \AR{سَاعَةٌ مُعْتَدِلَةٌ} (very often) or \AR{سَاعَةُ الٱعْتِدَالِ} (often), \Gr{ἡ ὁμαλὴ} or \Gr{ἴση} or \Gr{ἰσημερινὴ ὥρα}, \emph{the equinoctial hour}, the twenty-fourth part of the daily rotation, comprising 15° of the equator. — \AR{سَاعَةٌ مُعْوَجَّةٌ} (42$_{15}$), \AR{سَاعَةٌ زَمَانِيَّةٌ} (very often), \Gr{ἡ ἀνώμαλος} or \Gr{ἄνισος} or \Gr{καιρικὴ ὥρα}, \emph{the seasonal hour}, the twelfth part of the diurnal or of the nocturnal arc of the sun. The definition of al-Masʿūdī, \emph{Tanbīh}, p. 225, ll. 18–21, is good; but what is said in the \emph{Gloss. Tanbīh}, p. XXXVIII, s. v. \AR{عوج}, is entirely false.

\AR{سوى} — \AR{دَرَجُ السَّوَاء} \emph{degrees of the ecliptic}, so called when they are considered with respect to the corresponding right or oblique ascensions, \emph{gradus aequales} in the West of the Middle Ages, \emph{grados eguales} in the \emph{Libros del saber de astronomia}, \RtoL{\Wd{HE}{מעלות} \Wd{HE}{השוה}} in the Hebrew version of the book of al-Zarqālī\PrNote{2}{339}{In the Arabic text \AR{درج السواء}. See Steinschneider, \emph{Étud. sur Zark.} (Bull. XVIII, 1885, p. 344 = extract 56).}, 41$_{7}$ (\AR{التي هي درج البروج}) and in the headings of the tables II, 69–71. The word is already in Muḥ. b. ʿOmar b. al-Farrukhān\PrNote{3}{339}{Omar, \emph{de nativitatibus}, book I, in the place where he deals with the projection of the rays, «gradus aequales» (equal degrees) (p. 123, at the end of the Basel editions of Firmicus Maternus).}; frequent in Ḥabash; see further Ibn Hibintā, f. 33v, 34r; al-Bīrūnī (in Nicoll, \emph{Catal. Bodlei.}, II, p. 538,\emph{a}); Barhebraeus, \emph{Astr. Syr.}, 163 of the text, 144 of the translation, and other examples that I cited in vol. I, p. 28, n. 3. — \AR{خَطُّ الٱسْتِوَاء} \Gr{ὁ ἰσημερινὸς κύκλος}, \emph{the equinoctial line, the terrestrial equator}, but not the celestial (cf. the clear definition of al-Jaghmīnī, 232), 20$_{7}$, 21$_{11}$, and often. From the Arabic name, \Gr{ἡ ὀρϑὴ γραμμή} in the geographical tables of Chrysococces. — \AR{ساعة مُسْتَوِيَة}, see \AR{ساعة}. — \AR{ظِلّ مُسْتَوٍ}, see \AR{ظلّ}.

\AR{تَسْيِيرٌ}, pl. \AR{تَسْيِيرَاتٌ}, \Gr{ἡ ἄφεσις}, the action of \emph{directing} the apheta, \emph{the astrological direction} of the apheta, 61$_{1}$, 196$_{17}$, 203$_{1}$, and the spurious appendix 224–225; see what I said in vol. I, 325. The definitions in the \emph{Mafātīḥ}, 230; al-Tahānawī, ed. Sprenger, 285 (Constantinople ed., 313, s. v. \AR{حدّ}); Dozy, I, 712 (from the Prol.), are neither exact nor sufficient. — \AR{الكَوَاكِبُ السَّيَّارَةُ} \emph{the seven planets}, that is, \emph{the sun, the moon and the five planets}, 179$_{13}$ (\AR{الكواكب الجارية وهي السيّارة المتحيّرة}), 187$_{14}$ (\AR{الكواكب الجارية وهي السبعة السيّارة}). If only the five planets properly so called are meant, \AR{الكواكب الخمسة المتحيّرة} is said; cf. Mīram Čelebī in the notes to Oloug Beg, p. 102 of the text: \AR{شمس وقمررا نيّرين ڭويند} \Nal{340}\AR{وپنج كوكب ديڭررا متحيّره وهر يك از سبعه سياره‌را فلكى است كه ...}\footnote{Persian: «the sun and the moon they call \emph{nayyirayn} (the two luminaries), and the five other stars \emph{mutaḥayyira}, and each of the seven \emph{sayyāra} has a sphere that ...».}; Dozy, I, 712,\emph{b} (from M); al-Tahānawī, \emph{Dictionary}, ed. Sprenger, 664, Constantinople ed., 733. Lane must therefore be corrected. In the \emph{Almagest} and the \emph{Tetrabiblos} \Gr{οἱ πλανώμενοι ἀστέρες} are always the five planets alone, except in the last chapter of the \emph{Tetrab.} (IV, 9 = Frankfurt IV, 11, on the division of times), where \Gr{ἑπτὰ πλανώμενοι} occur. — \AR{المَسِيرُ الأَوْسَطُ} \emph{a}) \emph{the mean motion}, \emph{b}) \emph{the mean longitude} of the sun, the moon and the planets; see II, 203–204. Likewise \Gr{ἡ μέση πάροδος}.

\AR{الشُّجَاعُ} \Gr{ὁ Ὕδρος}, the constellation \emph{Hydra}, 271 twice, 279.

\AR{الشَّرَطَانِ} \emph{the first lunar mansion}, comprising \Gr{β} and \Gr{γ} \emph{Arietis}, 188$_{21}$. Wrongly Lane: \Gr{α} and \Gr{β}.

\AR{]شَرَفٌ[}, pl. \AR{أَشْرَافٌ}, \Gr{ὕψωμα}, \emph{the exaltation, the astrological height}, that is, the sign of the zodiac or the degree of the zodiac in which a planet has its greatest power, in the spurious table 244 twice; cf. II, 313. The definition in Dozy, I, 749,\emph{a} (from the Prol.), is too short.

\AR{تَشْرِيقٌ} \emph{the rising} of the planets or of the fixed stars \emph{whenever it is compared with the position of the sun}\PrNote{1}{340}{As I said in vol. I, 284, I translated it «ortum anteriorem» (earlier rising) or «ortum matutinum» (morning rising), since I knew no other, more suitable word. The definition of the \emph{Mafātīḥ}, which I quoted there, wrongly considers only the heliacal rising.}, as is easily gathered from the places where the word occurs, \Gr{ἀνατολὴ} or \Gr{φάσις ἡ πρὸς τὸν ἥλιον γινομένη}, 176$_{11}$ (where \AR{الطلوع} is defined, but the appearance out of the rays of the sun is meant), 179$_{17}$ (\AR{وقد يقال التشريق اذا طلع الكوكب قبل الشمس}\footnote{«And \emph{tashrīq} is also said when the star rises before the sun».}, that is, \emph{the heliacal rising}), and II, 142. Hence: \AR{تَشْرِيقُ الغَدَوَاتِ}, \emph{when, the sun and the star being in the eastern quarter, the star rises after the sun or together with the sun}, 179$_{14}$ (cf. I, 284, no. 1); in the tables of the inferior planets, II, 142, \AR{طلوع الغدوات} \Gr{φάσις ἑῴας ἀνατολῆς}. \AR{وَسَطُ سَمَاء التَّشْرِيق}, \emph{when the star is on the upper meridian very shortly after sunrise or at sunrise}, 179$_{18}$ (cf. I, 284, no. 2). \AR{جَنُوبِيُّ التَّشْرِيقِ}, \emph{when the star rises in the east very shortly before or very shortly after the sun, or together with the upper or the lower culmination of the sun}, 180$_{2}$ (cf. I, 284, no. 4). — \AR{مَشْرِقُ الٱعْتِدَالِ} \Gr{ἰσημερινή ἀνατολή}, \emph{the E point of the horizon, the eastern quarter}, 30$_{18}$ (the same as \AR{مَطْلَع الاعتدال}, 243$_{2}$). — \AR{مَشَارِقُ شَتَوِيَّةٌ} \Gr{χειμερινὴ ἀνατολή}, \emph{the winter risings}, and \AR{مَشَارِقُ صَيْفِيَّةٌ} \Gr{ϑερινὴ ἀνατολή}, \emph{the summer risings}, 29$_{16-17}$, 214$_{15}$, 243.

\AR{شرك} — VIII, of a planet, \emph{to be associated} with (\AR{مع}) another in (\AR{في}) one of the aspects, 194$_{13,\,14,\,16}$, 196$_{4,\,5}$; cf. Dozy, I, 752,\emph{a}, on the use of \AR{مع}. — \AR{سطور العدد المشترك}, see \AR{سطر}.

\AR{شُطْبَةٌ} or \AR{شَطْبَةٌ} \Gr{πρισμάτιον}, \emph{the sight} of the alidade, 185$_{20}$, 216 three times, 217 four times, 218 twice; cf. \emph{Libros del saber de astronomia}, II, 264 (Libros dell astrolabio llano, book I, ch. V): «\emph{Axatabas} dizen á los dos pedaços que estan fincados uno en drecho dotro en la alhidada» (they call \emph{axatabas} the two pieces that are fixed on the alidade, one opposite the other), and very often \emph{axataba} in the same vol. II. Likewise Dorn, \emph{Drei Instrum.}, 77, 79. The same as \AR{شَظِيَّةٌ} (pl. \AR{شَظَايَا}), the only word in the \emph{Mafātīḥ}, 233, and in al-Tahānawī, ed. Sprenger, 806, Constantinople ed., 887.

\AR{شعّ} — \AR{أَلْقَى شُِعَاعَهُ على ... من ...}, verbal noun \AR{إِلْقَاءٌ}, \Gr{ἀκτῖνα ἐπιφέρειν}, of a planet, \emph{to cast its rays onto} the ecliptic \emph{from} one of the aspects, 196 four times, 197$_{2}$. Cf. I, 307–312, where the astrological \Gr{ἀκτινοβολία}, \emph{the projection of the rays}, is explained.

\AR{شعب} — \AR{ذَاتُ الشُّعْبَتَيْنِ} (understand \AR{آلَةٌ}), \Gr{ὄργανον παραλλακτικόν}, \emph{the triquetrum, the parallactic rulers} (al-Battānī's \AR{العِضَادَة الطويلة}), I, 321.

\AR{شَاقُولٌ} the lead \emph{plumb line}, 137$_{3}$, 205$_{19}$, 215$_{12}$ (\AR{بإِرْسالنا خيط الشاقول من طرف العود ... على طرف ...}), 217$_{10}$ (\AR{ويقع خيط الشاقول اذا أُرْسِل من نقطة ز الى نقطة ط})\footnote{215$_{12}$: «by our letting the thread of the plumb line down from the end of the rod ... onto the end of ...»; 217$_{10}$: «and the thread of the plumb line, when it is let down from point Z, falls on point Ṭ».}. \Nal{341}Cf. \emph{Mafātīḥ}, 37 (and Wiedemann, \emph{Beiträge z. Gesch. d. Naturwiss.}, VI, 1906, pp. 54–55); Dorn, \emph{Drei Instrum.}, 6, 12; Dozy, I, 775,\emph{b} (and Fleischer, \emph{Kl. Schr.}, II, 580).

\AR{يَوْمُ الشَّكِّ} \emph{the first day of the month of Ramaḍān}, among the writers on law; I, pp. 265–266 and LXXV (and the additions in this vol. II). Cf. Dozy, II, 855,\emph{b}, s. v. \AR{يوم}.

\AR{شَكْلٌ}, pl. \AR{أَشْكَالٌ}, \Gr{σχηματισμοί}, \emph{the configurations} of the planets or of the fixed stars with respect to the sun, that is, the kinds of risings and settings with respect to the position of the sun at that moment of time, 176$_{17}$, 178$_{16}$, 179–180, 190$_{6}$. — \AR{أشْكَالُ الٱتِّصَالَاتِ} \Gr{σχηματισμοί} (so Ptolemy; others \Gr{ὄψεις}, \AR{أَنْظَار}), \emph{the aspects} of the planets to one another, that is, opposition, trine, quadrature, sextile, 194 five times, 196 four times; = \AR{المُشَاكَلَاتُ}, 196$_{3}$. — \AR{الشَّكْلُ القَطَّاعُ}, see I, 192, n. 2.

\AR{شَمَعِيٌّ} \emph{wax-colored}, that is, \Gr{ὑπόκιῤῥος}, between yellow and red, in one of the versions of the Almagest; see II, 284, n. 4, 285, ll. 4 and 14–15, 286, l. 1 and the penultimate line; al-Dimashqī, 69 of the text, penultimate line, 80 of the translation. Cf. Dozy, I, 788,\emph{a}: «cérumineux» (waxy) (from Yāqūt and Bc).

\AR{شِهْرٌ} \emph{the lathe, the turner's instrument}, 204$_{17}$, 210$_{5}$, 215$_{11}$; cf. Dozy, I, 795,\emph{b} (from the Catal. Leid. and Payne Smith), and Fleischer, \emph{Kl. Schr.}, II, 586–87.

\AR{إصْبَعٌ}, pl. \AR{أَصَابِعُ}, \emph{the twelfth part of the gnomon}, 33$_{16}$ and II, 60. — \Gr{Δάκτυλος}, \emph{a}) \emph{the twelfth part} of the diameter of the sun or of the moon, in computing eclipses, 147$_{16}$, 149$_{10}$, 161$_{15}$, etc.; — \emph{b}) \emph{the twelfth part} of the disc of the sun or of the moon, also called \AR{اصابع الكسوف}, 149$_{9-10}$ (where it is defined), 149–150, 152, 164, 165. Cf. \emph{Almag.}, VI, 7 (ed. Halma, I, 420): «But since most of those who observe the portents of eclipses (\Gr{τὰς ἐκλειπτικὰς ἐπισημασίας}) measure the magnitudes of the obscurations not by the diameters of the circles but altogether by their whole surfaces, comparing by simple sight the visible part [of the luminary] with the invisible part, we have added to these tables another short little table ...». It is the little table for converting digits of the diameters into digits of the surfaces, which al-Battānī also gives, II, 89. In our time astronomers compute the magnitudes of eclipses only by digits of the diameters.

\AR{صَحِيحٌ} a \emph{whole} number, 194$_{7}$ \AR{ممّا له منها جزْء صحيح} «no number other than 12 is found that has a whole portion of those 12», that is, a whole number that is contained exactly several times in those 12; 8$_{7}$ \AR{وغير ذلك من الكسور التي ليست صحيحةً لكثير من الاعداد}, «for 360 has a half, a third, a quarter and other parts that in many other numbers cannot be expressed by whole numbers». Likewise Ḥabash, f. 145v, \AR{دَرَجٌ صِحَاحٌ} «whole degrees», that is, without fractions; cf. Dozy, I, 818,\emph{b} (from Bc).

\AR{صدر} — \AR{صَدْرُ ٱلكِتَابِ} \emph{a}) \emph{the preface of the book, the beginning of the book}, 1$_{14}$, 6$_{1}$. \emph{b}) \emph{the earlier part of the book}, 45$_{2,\,12}$, 60$_{2}$, 110$_{4}$, 119$_{1}$, 128$_{4}$, 131$_{2,\,9}$, 151$_{3}$, 157$_{15}$, 172$_{23}$, 199$_{17}$, 203$_{16}$, 205$_{9,\,16}$, 225$_{21}$.

\AR{مُنْصَرِفٌ} \Gr{ἀποῤῥέων}, a planet \emph{flowing away}, \emph{separating}, from (\AR{عن}) another, slower one after the application, departing from the other, 195; cf. Dozy, I, 830,\emph{b} (from M), al-Tahānawī s. v. \AR{اِتِّصَال}. In the \emph{Tetrabiblos} translated from the Arabic by Plato of Tivoli (book I, ch. 24), \emph{alnisigref} is \AR{الانصراف}, \Gr{ἡ ἀπόῤῥοια}, the astrological \emph{defluxion} (separation).

\AR{صَعِدَ} a, verbal noun \AR{صُعُودٌ}, \Gr{ἀναβαίνειν} (according to Theon of Alexandria and others), \emph{to ascend}. The sun is said to ascend towards the north, or to be in the northern ascent, when it has a longitude from 0° to 90°; to ascend in the southern quarter (\AR{في الجنوب}) when it has a longitude from 270° to 360°, 19$_{14-16}$ (and I, 162–163, LXXII). \Nal{342}Likewise the moon is \AR{صاعد في الشمال} when its distance from the northern node is between 0° and 90°; \AR{صاعد من الجنوب} when the distance is between 270° and 360°, 114$_{2-5}$. A planet is \AR{صاعد} when, having a northern latitude, it has an anomaly from 0° to 180°; or when, being southern in latitude, it has an anomaly of 180°–360°, 176. See \AR{هبط}.

\AR{صَفِيحَةٌ} — \AR{ذَاتُ الصَّفَائِحِ} \emph{the astrolabe}, 137$_{8}$, 138$_{11,\,12}$, 213 four times, 216$_{17}$; the same as \AR{اسطرلاب}, 216$_{15}$, 217$_{4}$.

\AR{الصَّلِيبُ} the constellation \emph{Delphinus}, 253 twice. The name is unknown in this sense. According to al-Ṣūfī, 110 (and Ideler, \emph{Unters. über die Sternnamen}, 110), it designates the four stars of the rhomboid in the constellation of the Dolphin, that is, \Gr{α, β, γ, δ} \emph{Delphini} (cf. Lane); and \Gr{ε} \emph{Delphini} is called \AR{عَمُود الصَّلِيب}.

\AR{صنع} — See \AR{نجم}.

\AR{صنوبر} — \AR{ظِلُّ ٱلأَرْض الصَّنَوْبَرِيُّ} \Gr{ὁ κῶνος τῆς σκιᾶς}, \emph{the cone of the shadow} in lunar eclipses, 83$_{6,\,9}$ (cf. Lane, who gives no authority). \AR{الشَّكْلُ الصَّنَوْبَرِيُّ} \emph{a conical figure}, 118$_{8}$. Cf. Ḥabash, f. 168v, \AR{نأخذ شخصًا مستويًا صنوبريًّا} «we shall take a straight and conical gnomon»; \emph{Mafātīḥ}, 207, \AR{الشكل الصنوبريّ} \emph{the cone}\PrNote{1}{342}{The Arabic word renders the Greek one; for \Gr{κῶνος} is properly «the cone of the pine and of the spruce».}; the Arabic version of the \emph{Conics} of Apollonius of Perga, at the beginning (Catal. Musaei Britann., no. 427, 16°): «the figure that arises from this rotation of the straight line is called \emph{a cone} (\AR{شكلا صنوبريًّا})»; Dieterici, \emph{Propädeutik}, Gloss. p. 174: «konisch (conical) \AR{المخروط الصنوبري}»; Dozy, I, 845,\emph{b} (from Auw. and Bc).

\AR{صُورَةٌ}, pl. \AR{صُوَرٌ}, \Gr{ἀστερισμός}, \emph{a constellation}, 185$_{14}$, 188–189, 245 ff. — \Gr{Δεκανός, πρόσωπον} (unknown to Ptolemy), \emph{the decan}, the astrological \emph{face}; see II, 310.

\AR{ضعف} — III, \emph{to add} a quantity to another \emph{several times}, 8$_{22}$, 9$_{1}$; cf. I, pp. LXX–LXXI. — \AR{ضِعْفٌ} among the mathematicians the same as \AR{مرّة} or \AR{مَثَل}; see I, pp. LXX–LXXI; cf. Lane. Likewise in other languages; cf. Nestle, \emph{Zu den hebräischen Vervielfältigungszahlen}, ZDMG, LVII, 1903, 750.

\AR{الضَّفِيرَةُ} \Gr{ὁ Πλόκαμος}, \emph{Coma Berenices}, 278; cf. Dozy, II, 11,\emph{a}.

\AR{طبع} — \AR{طَبِيعَةُ ٱلمِرِّيخ} \Gr{Ἀντάρης}, \emph{Antares}, \Gr{α} \emph{Scorpii}, in al-Bīrūnī according to al-Aghzāwī; see II, 287 and what I said s. v. \AR{خلقة}.

\AR{الطَّرْفُ}, the ninth lunar mansion, comprising \Gr{κ} \emph{Cancri} and \Gr{λ} \emph{Leonis}, 189$_{1}$.

\AR{طريغانس} \Gr{τὸ Τρίγωνον}, the constellation \emph{Triangulum}, 254 (from the old version of the Almagest).

\AR{طلسم} — \AR{أَصْحَابُ الطِّلْسَمَات} \Gr{οἱ ἀποτελεσματικοί}, \emph{the astrologers}, 190$_{12,\,15}$.

\AR{طُلُوعٌ}, see \AR{عشيّات}. — \AR{الطَّالِعُ} \Gr{ἡ ἀνατέλλουσα μοῖρα, ὁ ὡροσκόπος}, \emph{the ascendant}, 45 and very often; pl. \AR{طَوَالعُ}, 192$_{9}$, 223$_{2,\,5}$. The definition in Lane is faulty; it is «the point of the ecliptic that is rising on the horizon at a given moment of time». — \AR{مَطْلَعُ الٱعْتِدَالِ}, see \AR{اعتدال}. — \AR{مَطَالِعُ} \Gr{ἀναφορά}, \emph{the ascension}, very badly defined in Lane. In this sense only the plural is used, as is easily gathered from 2$_{17,\,18}$, 20$_{19}$, 39$_{7,\,9,\,11,\,24}$, 41$_{1,\,4,\,6,\,20}$ and countless other places of al-Battānī and of the other astronomers; for which reason Plato of Tivoli always translates this word «ascensiones» (ascensions), the \emph{Libros del saber} «sobimientos» (risings), the Jewish translators \RtoL{\Wd{HE}{עליות}} (ascents)\PrNote{2}{342}{J. J. Sédillot, in translating Aboul Hhassan, p. 219, n., wrongly thought that \AR{مطالع} is «\emph{muthâlië}, participe actif de la troisième conjugaison de \emph{thalaa}» (\emph{muthâlië}, active participle of the third conjugation of \emph{thalaa}), misled by the name \emph{coascendens}, which is found in some of our astronomers of the sixteenth century and later. If it were so, not only would \AR{مطالع} have to be construed as a masculine singular (which never happens), but its nisba would be \AR{مطالعيّ}. Instead of it we find only \AR{دَرَجٌ مَطْلَعِيَّةٌ} «the arc of the equinoctial circle that corresponds, as a right ascension, to a given arc of the ecliptic» (Ḥabash, f. 137v–138r; Ibn Hibintā, f. 34r; Oloug Beg, translation, 212, n. 1, \AR{هر سال يك درجه شمس مطلعى} «each year is counted for one degree of the right ascension of the sun»).}. From this plural \Nal{343}a \emph{dual} can be formed, since the right ascensions are set against the oblique ones; so Ḥabash, f. 150v, l. 5, f. 166r, last line, and f. 166v, l. 1: \AR{الفضل بين المَطَالِعَيْنِ}\footnote{«The difference between the two ascensions».}. It should be noted that the Arabs use the word \AR{مطالع} only of \emph{points of the ecliptic} and of \emph{the sun}, not of any star or point of the celestial sphere whatever, as our astronomers do. There are two kinds of ascensions: \emph{a}) \AR{المَطَالِعُ في الفَلَك المُسْتَقِيم} (or \AR{مطالع البروج}), or \AR{مطالع الفلك المستقيم}, \Gr{ἀναφορὰ ἐπ’ ὀρϑῆς τῆς σφαίρας}, \emph{the right ascension} of the sun or of a point of the ecliptic, very often (20$_{7}$: \AR{في موضع خَطّ الٱسْتِوَاء}\footnote{«At the place of the equator».}). If points or stars \emph{outside the ecliptic}\PrNote{1}{343}{See what I discussed in Wiedemann, \emph{Beitr. z. Gesch. d. Naturwissenschaften}, IX (Erlangen 1906), 192–193.} are meant: \AR{مطالع الاجزاء التي تتوسّط السماءَ مع الكوكب} «the ascensions of the degrees [of the zodiac] that reach midheaven together with the star», that is, that culminate or cross the upper meridian. \emph{b}) \AR{المطالع )\LR{or} مطالع البروج( في الإِقْلِيم}, or \AR{المطالع في البلد}, or \AR{مطالع الاقليم}, \Gr{ἡ ἐπὶ τῆς ἐγκεκλιμένης σφαίρας ἀναφορά, ἀναφορὰ τοῦ κλίματος} or \Gr{ἐν τῷ κλίματι}, \emph{the oblique ascension} of a point of the ecliptic (or of the sun), 39 and very often. For stars or points \emph{outside the ecliptic}: \AR{مطالع الاجزاء التي يطلع معها الكوكب في البلد} «the ascensions of the degrees [of the ecliptic] with which the star rises [from the horizon] in a given city»; in other writers also \AR{مطالع الكوكب في التَّوَسُّط}. — \AR{مطالع البروج في وَسَط السماء} \emph{the culmination of the signs, the passage of the signs over the upper meridian}, 21$_{1}$, 39$_{8,\,11}$, 198$_{21}$. — \AR{مطالع البروج فيما بَيْنَ الأوْتاد في ارْباع الفلك} \emph{the arc of the equinoctial circle that measures the astrological direction} (\AR{تسيير}), \emph{the arc of the celestial equator that corresponds to the hour angle that a given star describes in passing from its former place to any given circle of position}, 198 ff. — \AR{مطالع الزَّوَال} or \AR{مطالع القُبَّة} \emph{right ascensions counted from the beginning of Capricorn}, in later writers; see in this vol. II the addenda to I, LXXVII.

\AR{مُطْلَقٌ} \emph{approximate, determined only approximately}, and needing a further correction (opposite: \AR{مُحْكَم}), 142$_{2}$, 143$_{2}$, 148$_{14,\,15}$, 161 three times, 162–164, 168$_{17,\,18}$.

\AR{أَطَاعَ} \emph{to obey}, in the astrological sense, the same as \AR{سمع}, 195$_{19}$, 196$_{1}$. — \AR{جُزْءٌ مُطِيعٌ} the same as \AR{سامع}, 195$_{18}$.

\AR{طول} — \AR{حَرَكَةُ الطُّولِ} or \AR{الحركة في الطول} \Gr{μήκους κίνησις, κατὰ μῆκος κίνημα}, \emph{the motion in longitude} of the moon and the planets, very often\PrNote{2}{343}{\emph{Almag.}, IX, 3 (ed. Halma, II, 121, ed. Heiberg, II, 214): \Gr{ἀκουστέον δὲ καϑόλου μήκους μὲν κίνησιν τὴν τοῦ κέντρου τοῦ ἐπικύκλου περὶ τὸν ἔκκεντρον} «in general, by the name of motion in longitude is to be understood the motion of the center of the epicycle on [the circumference of] the eccentric».}. — \AR{زاوية الطول}, see \AR{زاوية}.

\AR{ظِلّ} — \AR{ظِلٌّ مَبْسُوطٌ} (in other writers \AR{ظِلٌّ ثانٍ} or \AR{ظِلٌّ مُسْتَوٍ}), \emph{the right shadow, the extended shadow}, the shadow of a vertical gnomon on a horizontal plane, 32$_{6,\,23}$ and II, 60; if the gnomon is taken of as many parts as the radius in the trigonometric functions, \emph{the cotangent}, I, 181–182. — \AR{ظِلٌّ مُنْتَصِبٌ} or \AR{ظِلٌّ قَائِمٌ} (in others \AR{ظِلّ أوَّل} or \AR{ظلّ مَعْكُوس}), \emph{the versed shadow, the erect shadow}, of a horizontal gnomon on a vertical plane, 32$_{13}$, 33$_{12}$; \emph{the trigonometric tangent}, I, 181–182. — \AR{قُطْرُ الظِّلّ} \emph{the cosecant} in Ḥabash; see I, 182.

\AR{ظُلْمَةٌ} \Gr{ἡ ἐπισκότησις}, \emph{the obscuration} in eclipses, 146 and very often. — \AR{ظُلَامَةٌ} \emph{a tax exacted unjustly}; see I, p. VIII, n. 13. — \AR{مُظْلِمٌ} \Gr{ἀμαυρός}, \emph{a dim} star, 189$_{12}$, 246 eight times, 260, 272, 273 twice, 274. — \AR{الظلمان} \Gr{ὁ Κένταυρος}, the constellation \emph{Centaurus}, 271. How it is to be read I do not know; \Nal{344}only the plural \AR{الظُّلْمَانُ} «male ostriches» agrees with the form of the name\PrNote{1}{344}{According to al-Ṣūfī (cf. Lane), \AR{الظَّلِيمُ} is \Gr{α} \emph{Piscis Austrini} or \Gr{α} \emph{Eridani}; \AR{الظَّلِيمَانِ} \Gr{ι, λ} \emph{Aquilae} or \Gr{λ, μ} \emph{Sagittarii}.}. If the lexicons gave the form \AR{ظَلْمَانُ}, I would think that the name of the constellation is a translation of the Greek \Gr{Χείρων} «Centaurus, Chiron» (unknown to Ptolemy), because \Gr{χείρων} means «worse, inferior».

\AR{ظَهْرٌ} \emph{the surface} of a round body\footnote{\emph{Ẓahr} is properly «back»: «the back of the earth», «of the sphere»; in Lane «the back of the foot», «of the tongue»; as star names «the back of the Lion», «of the Great Bear», «of the Horse».}; \AR{ظَهْرُ الأَرْض}, 114$_{18}$, 116$_{9}$; \AR{ظَهْرُ الكُرَة}, 210$_{6}$, 211$_{10}$. Cf. Lane 1928,\emph{c} (\AR{ظهر القدم} and \AR{ظهر اللسان}); Dozy, II, 88,\emph{a}. — \AR{ظَهْرُ الأسَد} \Gr{δ} \emph{Leonis}, 277. — \AR{ظَهْرُ الدُّبّ الكَبِير} \emph{Dubhe}, \Gr{α} \emph{Ursae Majoris}, 276. — \AR{ظَهْرُ الفَرَس} \Gr{β} \emph{Pegasi}, 277. — \AR{ظُهُورٌ} \Gr{φάσις}, \emph{the appearance} of the planets out of the rays of the sun, 176–178.

\AR{عجم} — \AR{سَنَةٌ عَجَمِيَّةٌ} \emph{the Julian year} of the Byzantines and the Syrians, counted from the beginning of September or of October, 100$_{16}$; cf. al-Yaʿqūbī, \emph{Hist.}, ed. Houtsma, II, 129, who relates that Muḥammad died «in the month of the foreigners» (\AR{شهر العجم}) Ādhār, that is, in March. With the same word the western Arabs, for whom \AR{عَجَمٌ} are the Christians of Spain\PrNote{2}{344}{See Fagnan, \emph{Hist.} ... \emph{intitulée al-Bayano ’l-mogrib}, Algiers 1901–1904, vol. II, p. II. — Cf. \AR{عَجَمِيَّة}, \emph{the Spanish language}, in Dozy, II, 98,\emph{b}.}, designate our \emph{Julian year} counted from the beginning of January, as appears from the examples I, 204 and II, 202 n.; hence \AR{شهر...العجمي} of the Christian–Latin months in Ibn Jubayr, ed. Wright, 30$_{10}$, 284$_{11}$.

\AR{عَدَدٌ} \Gr{ὁ ἀριϑμός, οἱ ἀριϑμοί}, \emph{the argument} of mathematical tables, used in a collective sense and as a masculine; countless examples, such as 41$_{11}$ \AR{فان كان تفاضل العدد بدرجة ... وان كان تفاضله بعشر درجات}\footnote{«If the difference of the argument is one degree ... and if its difference is ten degrees».}; 217$_{18}$ \AR{ونعلَم على كم من العدد المقسوم في مسطرة ط م} «and let us know how many of the numbers distributed on the ruler HM ...». See \AR{سطر}.

\AR{تَعْدِيلٌ} \emph{the interpolation} of mathematical tables, 33$_{3,\,13,\,15}$, 125$_{9}$, 141$_{18}$; and so Ḥabash often (f. 17r and 150v, \AR{عَدَّلَ}, \emph{to derive} a quantity \emph{from the tables by interpolating}), and the others. More fully Oloug Beg, 57–58 of the text, \AR{تعديل ما بين السطرَيْن} (in the translation «équation de l’interligne», the equation of the interline). \emph{b}) \Gr{Διευκρίνησις}, \emph{the act of equating}, that is, of converting the mean motion into the true one, 67$_{22}$. \emph{c}) \Gr{Προσϑαφαίρεσις}, the astronomical \emph{equation}, that is, the quantity to be added to or subtracted from the mean values that the tables give, so that they become true; hence: \AR{تَعْدِيلٌ} \Gr{προσϑαφαίρεσις τῆς ἀνωμαλίας}, \emph{the equation of the center} of the sun and the planets, 72$_{\text{last}}$, 73$_{10}$ (where, and at 74$_{14}$, \AR{اختلاف الحركة} is defined), 107, etc. \AR{التعديل الأَوْسَط} \Gr{προσϑαφαίρεσις μήκους}, \emph{the mean equation of the center} of the planets, that is, on the circumference of the equant, 72$_{13}$, 73$_{14}$, 95$_{16,\,17}$; \AR{التعديل الاوسط المعدَّل بانحراف فلك التدوير}, the same as \AR{تعديل الحاصة والمركز}, 97$_{22}$. \AR{تعديل الأيَّام بِلَيَالِيهَا} \emph{the equation of time}, 108$_{24}$ and II, 61–64. \AR{تعديل الحاصّة} \Gr{πρόσνευσις τοῦ τῆς σελήνης ἐπικύκλου}, \emph{the equation of the anomaly} of the moon, 112$_{5}$ and II, 78–83 (cf. 224–25). \AR{تعديل الحاصّة والمركز} \Gr{ζωδιακὴ ἀνωμαλία}, \emph{the equation of the center} of the planets, 95$_{11,\,21}$, 97$_{12,\,15}$, 172 several times, II, 108–137 (cf. 239–41). \AR{التعديل المجموع الكلّيّ} \Gr{αἱ συγκρινόμεναι ἀνωμαλίαι}, \emph{the sum of all the equations} of a planet, II, 108–137. \AR{التعديل المُرَكَّب} \Gr{διπλῆ ἀνωμαλία}, \emph{the total equation} of the moon, that is, the sum of the simple equation and of the second inequality, 112$_{13,\,14}$. \AR{التعديل المُفْرَد} \Gr{προσϑαφαίρεσις τῆς ἁπλῆς ἀνωμαλίας, προσϑαφαίρεσις ἀπογείου τοῦ ἐκκέντρου}, \emph{the simple equation} of the moon, 72$_{13}$, 112$_{11}$, II, 78–83. — \AR{مُعَدَّلٌ} \Gr{διευκρινημένος}, \emph{equated}, \emph{corrected} by means of (\AR{ب}) some equation, for which reason often the same as \emph{true} (synonym \AR{مقوَّم}); \Nal{345}hence \AR{الحاصّة المعدَّلة} \Gr{ἡ διευκρινημένη ἀνωμαλία}, \emph{the equated anomaly} of the moon and the planets, 98$_{1}$, 112 three times, 172$_{6}$ (where it is defined); \AR{البُعْد المعدَّل} the zenith \emph{distance} of the moon \emph{corrected} for the parallax of altitude, 118$_{12,\,13}$; \AR{المَسِير المعدَّل} \emph{the synodic motion} of the moon \emph{equated for the parallax of longitude}, 163 several times; etc. — \AR{مُعَدِّلُ النَّهار} (understand \AR{دائرة} or \AR{فَلَك}) \Gr{ὁ ἰσημερινός}, \emph{the equinoctial circle}, \emph{the celestial equator}, not the terrestrial one, very often; Dozy wrongly adopted the vowels \AR{معدَّل} and translated «ligne équinoxiale» (equinoctial line). — \AR{ساعة الاعتدال} or \AR{ساعة معتدلة} \Gr{ὁμαλὴ} or \Gr{ἴση} or \Gr{ἰσημερινὴ ὥρα}, \emph{the equinoctial hour}, which comprises 15° of the equator, 31$_{12}$, 42, 43$_{9}$, 45$_{15}$, etc. — \AR{مَشْرِق الاعتدال} or \AR{مَطْلَع الاعتدال} \emph{the equinoctial rising}, \emph{the E point of the horizon}, that is, the eastern intersection of the horizon and the celestial equator, 30$_{18}$, 36$_{14}$, 37$_{20}$; its opposite \AR{مغرب الاعتدال}, 36$_{14}$. — \AR{النَّهار المُعْتَدِل} \Gr{ἡ ἰσημερινὴ ἡμέρα}, \emph{the equinoctial day}, 30$_{12}$, 31$_{13}$. What Dozy, II, 103,\emph{b}, has s. v. \AR{تعديل} must be corrected thus: \AR{تعديل}, among the Arabs of the West, \emph{the computation of the places of the stars} from astronomical tables, or \emph{the making of celestial ephemerides} (almanacs)\PrNote{1}{345}{The passage \emph{Prol.}, III, 107, 12 (= Beirut ed. 1879, p. 427) is this: \AR{ويسمَّى استخراج مواضع للكواكب للوقت المفروض لهذه الصناعة )\LR{that is,} علم الازياج( تعديلًا وتقويمًا}. — Cf. H. Kh., Constantinople ed., I, 292: \AR{علم التعديل هو علم يتعرف منه كيفية تفاوت الليل والنهار وتداخل الساعات في الليل والنهار عند تفاوتها في الصيف والشتاء ونفع هذا العلم عظيم انتهى كلام المولى ابو الخير}. What follows shows that the word had been unknown to the author before.}\footnote{The passages of note 1: «and for this art (that is, the science of the zījes) the derivation of the places of the stars for a given time is called \emph{taʿdīl} and \emph{taqwīm}»; Ḥājjī Khalīfa: «the science of \emph{taʿdīl} is a science from which one learns how night and day differ and how the hours run into one another in night and day when they differ in summer and in winter; and the use of this science is great. End of the words of the Mawlā Abū l-Khayr».}; \AR{اهل التعديل} \emph{those who make celestial ephemerides}; \AR{تعديل القِرانات الانتقاليّة} \emph{the computation of the mean conjunctions of Saturn and Jupiter}, which every 240 years pass from one triplicity into another\PrNote{2}{345}{\AR{القران الاوسط}, al-Bīrūnī, \emph{Chron.}, p. 79, l. 13 of the text.}. The title of the book of Ibn al-Bannāʾ, \AR{منهاج الطالب في تعديل الكواكب}, is «The way of the seeker to determine the places (true and mean) of the stars by tables».

\AR{العَذْرَاءُ} \Gr{ἡ Παρϑένος}, the constellation \emph{Virgo}, 260 (in the catalogue of the fixed stars from the Almagest; but elsewhere always \AR{السنبلة}). See Lane.

\AR{عرض} — \AR{حركة العرض} \Gr{ἡ κατὰ πλάτος κίνησις} or \Gr{πάροδος}, \emph{the motion in latitude} of the moon, \emph{the argument of latitude} of the moon, often (cf. II, 227).

\AR{عرف} — \AR{عُرْفُ الأَسَدِ} is \emph{4 Comae}, 259; a translation of the Greek name of the whole constellation (\Gr{ὁ Πλόκαμος}). According to Ibn Qutayba in Sprenger, Journ. of the Asiat. Soc. of Bengal, vol. XVII, 1848, p. 678, the same as \AR{الخَرَاتَانِ}, \AR{الزُّبْرَتَانِ}, \AR{زُبْرَةُ الأَسَد} (\Gr{δ} and \Gr{ϑ} \emph{Leonis}); see Dorn, \emph{Drei Instr.}, 54, and Dozy, II, 116,\emph{b}. But perhaps Ibn Qutayba was misled by the similar meaning of the words \AR{زبرة} and \AR{عرف}\footnote{Both mean «mane»: \emph{ʿurf al-asad} is «the mane of the Lion», \emph{zubrat al-asad} likewise.}.

\AR{عرقب} — \AR{عُرْقُوبُ الرَّامِي} \Gr{β} \emph{Sagittarii}, 278 (on p. 262 the name is wrongly given to another star; cf. II, 163).

\AR{عُرْوَةٌ} \emph{the handle} of the astrolabe, 213$_{17}$; cf. Dorn, 27; Dozy, II, 122,\emph{b}; \emph{Libros del saber de astronomia}, II, 261 (Libros dell astrolabio llano, book II, ch. I): «... la armella redonda en que ponen la cuerda. porque es sobre las otras partes dél. Et llámanla los aráuigos \emph{alhelca} [\AR{الحَلْقَة}]. que quier dezir \emph{armella}. Et algunos dellos la nombran \emph{alhilaca} [\AR{العلاقة}]. que quier tanto dezir cuemo \emph{colgadero}. porque cuelgan della ell astrolábio quando toman la altura. Et dizen á la armella pequenna en que está metida esta otra. \emph{alharua} [\AR{العروة}]. que quier dezir lazo» (... the round ring in which they put the cord, because it is above the other parts of it. And the Arabs call it \emph{alhelca}, which means \emph{ring}. And some of them name it \emph{alhilaca}, which means as much as \emph{hanger}, because they hang the astrolabe from it when they take the altitude. And the small ring in which this other one is set they call \emph{alharua}, which means loop).

\AR{عَشَرَاتٌ} \emph{the tens}, 41$_{5}$, 225$_{\text{last}}$, 226$_{1}$; II, 58. — \AR{العَاشِرُ} \Gr{μεσουράνημα}, \emph{midheaven}, the intersection \Nal{346}of the ecliptic and the upper meridian, in a spurious passage, 224$_{20}$. Cf. I, 248. — \AR{]عَاشِرَةٌ[}, pl. \AR{عَوَاشِرُ}, \emph{the tenth sexagesimal part, the tenth minute}, 8$_{22}$, 10. — \AR{عواشرين} \emph{twentieth sexagesimal parts}, 10.

\AR{عَشِيَّاتٌ}. This plural (and \AR{غَدَوَاتٌ}), whose singular the astronomers never use, is explained in the same way as \AR{مُغَيْربَنَاتِ الشمس} «at the time of sunset» in Fleischer, \emph{Kl. Schr.}, I, 224–225, and that \AR{عَصَارَى} (from the singular \AR{عَصْرِيَّة}), «in the afternoon», which is missing from the lexicons but is used very often by the writers of our time\PrNote{1}{346}{Rather \AR{عَصَارِيَّ} was to be expected, as from singulars of the type \AR{فِعْلِيَّة} (Fleischer, \emph{Kl. Schr.}, I, 292–293; Vernier, \emph{Gramm. arabe}, I, 283); but usage has established \AR{عَصَارَى}. — Dozy, II, 134,\emph{a}, has only: «\AR{العصريات} et \AR{من العصريات} \emph{dans l’après midi}, Bc» (\emph{in the afternoon}).}. Hence: \AR{اِخْتِفَاءُ العَشِيَّاتِ} \Gr{ἑσπερία δύσις}, \emph{the evening occultation} or \emph{setting} of the planets, 179$_{9}$, the same as \AR{الاختفاء بالعشيّات} or \AR{غروب العشيّات}, 176$_{15}$, 177$_{4}$ and II, 143. — \AR{الظُّهور بالعشيّات}, 177$_{6}$, or \AR{طلوع العشيّات}, 186$_{18}$ and II, 143, \Gr{ἑσπερία ἀνατολή}, \emph{the evening rising} of Venus and Mercury. Cf. 176$_{22}$. — \AR{طُلُوع العشيّات} \Gr{ὀψινὸς ἀπηλιώτης}, when a fixed star rises at sunset, 180$_{13}$. — \AR{تغريب العشيَّات} \Gr{ὀψινὸς λίψ}, when the star and the sun set together in the western quarter, 180$_{19}$.

\AR{عِضَادَةٌ} \emph{the alidade, the dioptra}, 137$_{8,\,11}$, 138$_{12}$, 185$_{20}$, 186$_{1}$. — \AR{العِضَادَةُ الطَّوِيلَة} (18$_{5}$, 216$_{4}$) or \AR{العضادتَانِ الطويلتَانِ} (128$_{1}$), \Gr{ὄργανον παραλλακτικόν}, \emph{the parallactic rulers, the triquetrum}.

\AR{عَقْدٌ} and \AR{عُقْدَةٌ} \Gr{σύνδεσμος}, \emph{the node}, the intersection of the orbit of the moon and the ecliptic. Al-Battānī and the others use the masculine and the feminine form indiscriminately; in the dual mostly \AR{عُقْدَتان} (76$_{15}$, 83$_{6}$, 146$_{13}$; but \AR{عَقْدَانِ}, 76$_{16}$); with the adjectives \AR{شماليّ} and \AR{جنوبيّ} always, it seems, \AR{عَقْد}. — \AR{عقدة الرَّأْس} (114$_{6}$, 146$_{11}$), the same as \AR{العقد الشماليّ}, \Gr{ὁ ἀναβιβάζων}, \emph{the ascending node}. \AR{عُقْدَة الذَّنَب} (114$_{7}$, 146$_{11}$), the same as \AR{العقد الجنوبيّ}, \Gr{ὁ καταβιβάζων}, \emph{the descending node} of the moon.

\AR{المِعْلَفُ} \Gr{ἡ Φάτνη}, \emph{Praesepe}, a nebulous cluster (\Gr{νεφελοειδὴς συστροφή}) of stars whose middle place is held by \Gr{ε} \emph{Cancri}, 257.

\AR{علم} — V, \emph{to mark, to note}, 34$_{21}$, 35$_{2,\,3}$, 36$_{22}$, 135$_{9}$, 154$_{19,\,21,\,22}$, 155$_{3}$, 170$_{6}$; in these places \AR{تَعَلَّمْ} must be read, as is shown beyond doubt by 210$_{5}$ (\AR{ونتعلّم}), 210$_{11}$ (\AR{فنتعلّم}) and 216$_{9}$ (\AR{ونتعلَّم}). Cf. Dozy (from the Voc.). — \AR{عَلَامَةٌ}, pl. \AR{عَلَامَاتٌ}, among the chronologers \emph{the sign}, that is, the letter that serves to compute the weekday on which a given year or month begins, 102, 218–219, 220–221, and II, 7–8.

\AR{عَالٍ} \Gr{προστάσσον} (\Gr{τμῆμα}), \emph{high, commanding}, the same as \AR{آمِرٌ}; of a point of the ecliptic in the northern hemisphere that is as far from either equinoctial point as another is on the other side, 195 three times.

\AR{عمد} — \AR{عَمُودُ النُّور} (in al-Khāzinī), see I, 270.

\AR{عنّ} — \AR{ذُو الأَعِنَّةِ} \Gr{ὁ Ἡνίοχος}, the constellation \emph{Auriga}, 251, 277; cf. Dozy, II, 178,\emph{b}, \AR{ذو العِنان} (from Bc). In the others mostly \AR{مُمْسِك الأَعِنَّة}.

\AR{العَنْزُ} \Gr{ὁ Αἴξ}, \emph{Capella}, \Gr{α} \emph{Aurigae}, 251 (cf. II, 150, n.), 275. — \AR{العَنَّازُ الجَنُوبِيُّ} \Gr{ὁ Ἡνίοχος}, the constellation \emph{Auriga}, 251. The name is unknown to Dorn and Ideler. As the name of a constellation \AR{العناز} occurs in one of the two manuscripts of al-Ṣūfī that Schjellerup used, who, p. 91, thought that \AR{العِنَاز} «the she-goats» should be read, as if it were a translation of the Greek \Gr{Αἴξ καὶ ἔριφοι} «the She-goat and the Kids», by which the constellation of Auriga is designated in the \emph{Catasterisms} of Pseudo-Eratosthenes. But \AR{الجنوبي} requires a singular. I have therefore read \AR{العَنَّازُ}, which according to al-Ṣūfī, 93, designates Capella (\Gr{α} Aurigae)\PrNote{1}{347}{As the name of the \emph{star} also in the \emph{Libros del saber de astronomia}, I, 39: «et la tercera es en ell ombro siniestro. et llámanle \emph{alayoc}. et dízenle otrossí en aráuigo \emph{alaanac}. que quier dezir \emph{cabrerizo}» (and the third is on the left shoulder, and they call it \emph{alayoc}, and they also call it in Arabic \emph{alaanac}, which means \emph{goatherd}); ibid., I, 129: «et dízenle otrossí \emph{alahannez}. que quier dezir \emph{cabrerizo}» (and they also call it \emph{alahannez}, which means \emph{goatherd}).}. \Nal{347}Names common to a constellation and a star are not infrequent: \AR{حارس الشمال} \Gr{Ἀρκτοφύλαξ} (Boötes and \Gr{α} Bootis); \AR{النسر الواقع} \Gr{Λύρα} (Lyra and \Gr{α} Lyrae); \AR{النسر الطائر} (Aquila and \Gr{α} Aquilae); \AR{السنبلة} (Virgo and \Gr{α} Virginis), \Gr{Κύων} (Canis Major and \Gr{α} Canis Majoris).

\AR{مُعْوَجٌّ}, see \AR{ساعة}.

\AR{عين} — \AR{عَيْنُ الثَّوْرِ} \emph{Aldebaran}, \Gr{α} \emph{Tauri}, in Ulugh Beg; see II, 284. — \AR{عَيْنُ الرَّامِي} \Gr{ν}$^{2}$ \emph{Sagittarii}, 278.

\AR{غَدَوَاتٌ}\PrNote{2}{347}{The singular \AR{الغَدَاةُ} only at 134$_{11}$. On the plural see what I said s. v. \AR{عشيّات}.} \emph{the morning time}, 134$_{8}$, 176$_{20}$, 177$_{1,\,2,\,7,\,8}$; hence \AR{طُلُوعُ الغدوات} \Gr{ἑῴα φάσις} or \Gr{ἀνατολή}, \emph{the morning appearance} or \emph{rising} of the planets out of the rays of the sun, 176$_{15,\,20}$, 178$_{9}$ and II, 143; \AR{غروب الغدوات} \Gr{ἑῴα δύσις} or \Gr{κρύψις}, \emph{the morning occultation} or \emph{setting} of Venus or Mars\footnote{So the print. A morning setting under the rays of the sun belongs only to the inferior planets, Venus and Mercury (as the evening rising does, s. v. \emph{ʿashiyyāt} above); for Mars read Mercury.} under the rays of the sun, II, 143. — \AR{تَشْرِيقُ الغَدَوَاتِ} \Gr{πρωϊνὸς ἀπηλιώτης}, when, the sun and a fixed star being in the eastern quarter, the star rises after the sun or together with the sun, 179$_{14}$.

\AR{الغَارِبُ} \emph{the point of the ecliptic that is setting} at a given moment of time, 110$_{8}$, 115 several times, 123$_{9}$, 138$_{2}$, 151$_{15}$, 152$_{3,\,6}$, 153 several times. — \AR{مَغَارِبُ البَلَدِ} \emph{the oblique descension} of points of the ecliptic, 133$_{8}$ (cf. ll. 20, 22). — \AR{مَغَارِبُ شَتَوِيَّةٌ} \Gr{χειμερινὴ δύσις}, \emph{the winter setting} of points of the ecliptic; \AR{مغارب صَيْفِيَّة} \Gr{ϑερινὴ δύσις}, \emph{the summer setting}, 29$_{4,\,16-17}$, 214$_{16}$, 243. — \AR{مَغْرِبٌ جَنُوبِيٌّ} \Gr{μεσημβρινὸς λίψ}, when a star sets while the sun is on the upper or the lower meridian, 180$_{10}$. — \AR{تَغْرِيبٌ} \emph{the setting} of the stars when it is considered with respect to the position of the sun\PrNote{3}{347}{The definition of the \emph{Mafātīḥ}, 230, is true only in part: \AR{التغريب ان ترى في المغرب ]الكوكب[ يغرب بعد غروب الشمس}; it designates only the heliacal setting. — Cf. what I said s. v. \AR{تشريق}.}\footnote{The definition of the \emph{Mafātīḥ} in note 3: «\emph{taghrīb} is that you see [the star] in the west setting after the sun has set».}, 176$_{14}$ (where the synonym \AR{اخْتفاء}) and II, 142; hence \AR{تغريب الصُّبْح} \Gr{πρωϊνὸς λίψ}, when, at sunrise, the star stands near the western quarter and sets a little after (\AR{صبحيّ التغريب}) or a little before sunrise or together with sunrise, 179–180; \AR{تغريب العَشِيَّات} \Gr{ὀψινὸς λίψ}, when the star and the sun set together in the western quarter, 180$_{19}$.

\AR{الغَفْرُ}, the fifteenth lunar mansion, comprising \Gr{ι, κ, λ} \emph{Virginis}, as Lane rightly states, 189$_{4}$.

\AR{غِلَظٌ} \emph{the breadth} of a ring (cf. s. v. \AR{ثخن}), 212$_{14,\,17,\,18}$, 213 five times, 214$_{8}$; the breadth of a ruler, 217$_{6,\,7}$.

\AR{غَمَامِيٌّ}, the same as \AR{سحابيّ}, \Gr{νεφελοειδής}, a \emph{nebulous} star, 261 twice, 267, 270, 277 twice, 278 twice.

\AR{غُمْقٌ} \emph{depth}, 90$_{15}$, 182$_{20}$, 183$_{7}$, 184$_{4,\,16}$, 185$_{5,\,13}$. This form, with \AR{غ} for \AR{ع}, occurs in the dialects of Najd, Ḥaḍramawt, Syria and north-western Africa, as appears from the places collected in Dozy, II, 173,\emph{a}, and Marçais, \emph{Dialecte arabe de Tlemcen}, p. 18. In a Christian manuscript from Sinai \AR{غمق} and \AR{غميق}, in N. Marr, \emph{Kreščenije armjan, gruzin, abchazov i alanov svjatim Grigorijem} (Zapiski vostočn. otdjelenija, XVI, 1905, 189).

\AR{الغُولُ} the constellation \emph{Boötes}, 247 twice; cf. Ibn Hibintā, f. 202v: \AR{والعوا وهو الغول حارس الشمال}\footnote{«And al-ʿAwwāʾ, which is al-Ghūl, the Guardian of the North».}, for which reason \AR{الغول} can hardly be considered a miswriting of \AR{العَوَّاء}\PrNote{4}{347}{The Arab who translated \Gr{Βοώτης} «ox-driver» as \AR{العوّاء} or \AR{الصَّيَّاح} evidently derived the word from \Gr{βοάω} «I shout, I make a din» (\Gr{βοήτης} «shouting, bawling»).}. I have never found this name in other writers.

\Nal{348}\AR{غَيْرٌ} — 8$_{5}$ \AR{واحتجّوا في ذلك بغَيْر حِجَّة} «and in doing this they relied on \emph{several} reasons»; as in the writers of our age \AR{غَيْرَ مَرَّةٍ} «more than once, rather often», \AR{غَيْرُ وَاحِدٍ} «several». Cf. in Dozy, II, 234,\emph{a}, \AR{غير ما} «plus d’un, plusieurs» (more than one, several).

\AR{فخذ} — \AR{فَخِذُ الدُّبِّ الكَبِيرِ} \Gr{γ} \emph{Ursae Majoris}, 276.

\AR{]فَرْدٌ[}, pl. \AR{أَفْرَادٌ}, \Gr{περισσός}, \emph{an odd number}, 11$_{5}$; Friedlaender, 85,\emph{b}; Klamroth, ZDMG, XXXV, 1881, 301. — \AR{التعديل المُفْرَدُ}, see \AR{تعديل}. — \AR{سِنُونَ مُفْرَدَةٌ} \emph{anni disiecti}, separate years, \emph{spans of years of any kind}, sums of years not counted from the epoch of an era, II, 31 twice, 77 twice, 87.

\AR{فَرَسٌ} \emph{the horse} (the wedge) of the astrolabe, 213$_{16}$. — \AR{الفَارِسُ المُمْسِك لرَأْس الغُول} \Gr{ὁ Περσεύς}, the constellation \emph{Perseus}, 250.

\AR{فرساوس} \Gr{ὁ Περσεύς}, the constellation \emph{Perseus}, 250, 276 twice.

\AR{فَرَضَ} i, among the mathematicians the same as \AR{جَعَلَ}, \Gr{διδόναι}, \emph{to give}, 13$_{12}$, 29$_{20}$, 31$_{\text{last}}$, 37$_{3}$, 57$_{20}$, 65$_{12}$, etc. \AR{مَفْرُوضٌ} \Gr{δοϑείς}, \emph{given}, 1$_{20}$, 2 three times, 10$_{24}$, etc. Cf. Dozy, II, 254,\emph{b} (from the Catal. Leid.); Friedlaender, 85–86; Klamroth, 297.

\AR{الفَرْغُ المُؤَخَّرُ}, the twenty-seventh lunar mansion, comprising \emph{Fl. 21 Androm.} (in Baily's notation; \Gr{δ} \emph{Pegasi} in Schjellerup's) and \Gr{γ} \emph{Pegasi}, 189$_{7}$; see in this vol. II the addition to I, 125. — Ideler: \Gr{γ} \emph{Pegasi} and \Gr{α} \emph{Andromedae}.

\AR{أَفْرَاقٌ} \emph{parts}, plural of \AR{فِرْق}, 28$_{4}$. It is missing from the lexicons.

\AR{فريجيون الجنوب}, 174$_{15}$, and II, 140, in the margin. See I, 282.

\AR{فضل} — \AR{فَضْلُ الدَّوْرِ}, in Ḥabash, the quantity (in degrees) by which the whole circuit of the sun on the ecliptic exceeds 365 days, I, 211.

\AR{فَلَكٌ}, pl. \AR{أَفْلَاكٌ}, like \Gr{σφαῖρα} among the Greek astronomers, has three senses: \emph{a}) \emph{the celestial sphere}, in which the fixed stars, the planets and all the celestial motions appear to be, 21–22, etc.; hence \AR{ما دار من الفلك}\footnote{«What has turned of the sphere».} \emph{the hour angle}. The same as \AR{الكُرَة العُظْمَى}, 17$_{\text{last}}$ (cf. 179$_{7}$). \emph{b}) \emph{the sphere}, or, as our writers sometimes said, \emph{the heaven} of the sun, of the moon, of each of the planets, of the fixed stars; that is, the space between two concentric spherical surfaces, in which all the motions of a given star take place, 181–188. \emph{c}) \emph{the celestial circle} that represents a given motion of a given star, such as the ecliptic, the eccentric, the equant, the epicycle. — Hence: \AR{فلك البروج} \Gr{ὁ λοξὸς κύκλος, ὁ διὰ μέσων τῶν ζωδίων κύκλος}, \emph{the ecliptic}. — \AR{فلك التَّدْوِير}, pl. \AR{أفْلاك التداوير}, \Gr{ἐπίκυκλος}, \emph{the epicycle}. — \AR{الفلك الحامِل}, pl. \AR{الحوامل}, \Gr{ὁ φέρων τὸν ἐπίκυκλον ἔκκεντρος, ὁ ἔκκεντρος κύκλος ἐφ’ οὗ φέρεται τὸ τοῦ ἐπικύκλου κέντρον}, \emph{the deferent}, a name that al-Battānī does not use, II, 238. — \AR{الفلك الخَارِجُ المَرْكَزِ} \Gr{ὁ ἔκκεντρος}, the eccentric. — \AR{الفلك المائل} \Gr{ὁ λοξὸς κύκλος} (\Gr{τῆς σελήνης}), \Gr{ὁ ἐγκεκλιμένος} (\Gr{τῶν πλανωμένων}), \emph{the oblique} or \emph{deflecting circle} of the moon (76$_{12}$) and of the planets (95$_{8}$, 96$_{4}$). — \AR{الافلاك المائلة عن فلك معدّل النهار} \Gr{οἱ παράλληλοι}, \emph{the celestial circles parallel to the equinoctial circle}, 21$_{10}$. — \AR{الفلك المُدِير}, a word unknown to al-Battānī, \emph{the small circle that the center of the deferent of Mercury goes round}, II, 243. — \AR{الفلك المُسْتَقِيم} \Gr{ἡ ὀρϑὴ σφαῖρα}, \emph{the right sphere}, the whole celestial sphere as it appears to people living near the equator, that is, the sphere in which the equinoctial circle makes a right angle with the horizon and passes through the zenith. — \AR{الفلك المعدِّل للمَسِير} \Gr{ὁ ἔκκεντρος τῆς ὁμαλῆς κινήσεως} or \Gr{παρόδου}, \emph{the equant} of the planets, a word that does not occur in al-Battānī, II, 238. — \AR{فلكُ معدِّلِ النهار}, see \AR{معدّل}. — \AR{الفلك المُمَثَّلُ )لفلك البروج(}, see \AR{ممثّل}. — \AR{فلك نصف النهار} \Gr{ὁ μεσημβρινός}, \emph{the meridian circle}.

\Nal{349}\AR{في} with verbs of motion; see vol. I, p. VIII, n. 13.

\AR{القُبَّةُ} the point of intersection of the equinoctial ring and the meridian ring, 212$_{19}$, 213$_{1}$. — \AR{قُبَّة الأَرْض} the intersection of the terrestrial equator and the meridian 90° from the Fortunate Islands; see the geographical index s. v. \emph{Fornix Terrae} (the Dome of the earth) and Dozy, II, 297–298.

\AR{قبض} — \AR{مِقْبَضُ السِّكِّينِ} \Gr{χ} \emph{Persei}, 277.

\AR{قبل} — \AR{حركة مُقْبِلَة ومُدْبِرَة}\footnote{«A motion that goes forwards and backwards».} \emph{the motion of trepidation} of the fixed stars, 190$_{12}$. — \AR{مُقَابِلَ} \emph{opposite, facing}, 26$_{13,\,17}$, 27$_{1}$, 183$_{11,\,13}$. — \AR{مُقَابَلَةٌ}, pl. \AR{مُقَابَلَات}, \emph{a}) \Gr{ἡ πανσέληνος}, \emph{the opposition} of the sun and the moon, 91$_{16}$, 138$_{20}$, 139$_{20}$, 146$_{8}$ and II, 85, 88; but in this sense \AR{الاستقبال} is far more frequent, which Plato of Tivoli and other medieval translators\PrNote{1}{349}{So in the book of al-Kindī \emph{de pluviis et ventis}, and in Bonatti; Steinschneider's conjecture, ZDMG, XVIII, 1864, 182, n. 2, must therefore be corrected.} render «praeventionem» (the prevention). \emph{b}) \Gr{κατὰ διάμετρον}\PrNote{2}{349}{In the \emph{Almagest} \Gr{ἡ ἀκρόνυκτος}.}, \emph{the opposition} of the planets to one another or to the sun, 194–196; in this sense \AR{استقبال} is never used.

\AR{المُقَاتِلُ}\footnote{\emph{Al-muqātil}, «the fighter».} the planet \emph{Saturn}, in a spurious passage, 186$_{6}$; cf. I, 291 (and LXXVI). Perhaps from \Gr{Τιτάν}, an epithet of the sun and of Saturn?

\AR{قَدْ} with the imperfect, see p. 321.

\AR{قَدْرٌ}, pl. \AR{أَقْدَارٌ}, \Gr{τὸ μέγεϑος, τῶν μεγεϑῶν τάξεις}, \emph{the magnitudes} of the fixed stars, 181$_{3}$, 185 several times, 188$_{16}$; the same as \AR{مراتب العَظَمَة} (245–274), \AR{عِظَمٌ} (275 ff.).

\AR{قَدَمٌ}, pl. \AR{أَقْدَامٌ}, a word unknown to al-Battānī, \emph{a part} (literally a foot) of the gnomon, of which the gnomon comprises 7 or 6 $\tfrac{1}{2}$ or 6 $\tfrac{2}{3}$, I, 182. — \AR{مُقَدَّمٌ} \Gr{προηγούμενος}, \emph{preceding, more westerly}, a point or star whose longitude is less than the longitude of another, very often 245–274. — \AR{مُقَدَّمُ الذِّرَاعَيْن} \emph{Castor}, \Gr{α} \emph{Geminorum}, 188$_{22}$. — \AR{مقدَّم الكَلْب}, see \AR{كلب}.

\AR{مُقَارَنَةٌ} \Gr{ἡ σύνοδος}, \emph{the conjunction} of the planets with one another or with the sun or with the moon, 176$_{8}$, 194$_{8,\,12,\,17,\,21}$; the same as \AR{اِقْتِرَانٌ}, 194$_{18,\,19,\,20}$. — The conjunction of the sun with the moon he always calls \AR{اجتماع}.

\AR{قَسَمَ} i, as is the custom of the mathematicians\PrNote{3}{349}{Examples in the Euclid translated by al-Ḥajjāj ibn Yūsuf.}, is construed with \AR{ب}, not with the accusative of the parts into which a thing is divided: \AR{بِنِصفينِ}, 35$_{5}$, 36$_{1,\,6}$, 89$_{5}$, 135$_{12}$, 210$_{6}$; \AR{بأربعة اقسام}, 8$_{8}$, 27$_{13}$; \AR{بتسعين}, 134$_{21}$; etc. But \AR{ونقسمها أَرْبَاعًا متساوية}, 210$_{6-7}$, 211$_{\text{last}}$. Likewise \AR{جَزَّأَ} is construed with \AR{ب}, 8$_{5}$. — VII, with \AR{الى} of the parts into which a thing is divided, 8 three times, etc. But 35$_{9}$ \AR{وتنقسم الدائرة بهذين الخطّيْن ارباعًا}\footnote{The examples: «into two halves», «into four parts», «into ninety»; 210$_{6-7}$: «and we divide it into equal quarters»; 35$_{9}$: «and the circle is divided by these two lines into quarters».}. — Cf. Friedlaender, 91,\emph{b}, where constructions with \AR{الى}, \AR{ل}, \AR{ب}, \AR{على} occur.

\AR{قُطْبٌ} \emph{the pole} of the astrolabe, \emph{the axis}, 213$_{14,\,16}$, 216$_{17}$, 217$_{4}$.

\AR{قُطْرٌ} \emph{the hypotenuse}, 32 five times, 206$_{21,\,23}$; cf. I, 181, n. 2. Hence \AR{قطر القمر} \emph{the geocentric distance of the moon} in a certain figure, 117$_{6,\,12}$. — \emph{The diagonal} of a quadrilateral, 57$_{14,\,16}$, 59$_{1,\,17}$.

\AR{قَطَعَ} a, \emph{to pass through}, 18$_{1}$ \AR{دائرة وسط السماء القاطعة لقُطْبَيْ فلك معدِّل النهار} «the meridian circle, passing through the two poles of the celestial equator»; 213$_{3}$ \AR{القاطعة بين الشمال والجنوب} «passing through the N point and the S point»; 213$_{5}$ \AR{القاطعة فيما بين المشرق والمغرب}\footnote{«Passing between the east and the west».}. — \emph{To traverse, to travel through, to cover a distance}, 22$_{10}$, 24$_{2,\,19}$, 64–65 several times, 66$_{6}$, 69$_{\text{last}}$, 72$_{17}$, 107$_{4}$, 214$_{9}$ and in the spurious passage 221–222. Similarly al-Ṭabarī, I, 19, l. 13: \AR{وان الساعات انما هي قطع الشمس والقمر درجات الفلك}; I, 22, ll. 18–20: \AR{شهور اهل الدنيا التي تُعَدّ ساعاتها وايّامها بقطع الشمس والقمر درج الفلك}\footnote{«And the hours are only the traversing of the degrees of the sphere by the sun and the moon»; «the months of the people of this world, whose hours and days are counted by the traversing of the degrees of the sphere by the sun and the moon».}. Cf. Dozy, II, 367,\emph{a} (from Pseudo-Wāqidī).

\Nal{350}\AR{قطف} — \AR{المُتَقَدِّمُ للقَطَافِ} \Gr{ὁ Προτρυγητήρ, ε} \emph{Virginis}, 259.

\AR{قلب} — \AR{قَلْبُ الأَسَد} \Gr{ὁ Βασιλίσκος}, \emph{Regulus}, \Gr{α} \emph{Leonis}, 99$_{19}$, 181$_{5}$, 189$_{2}$, 258, 275; Dozy (from Dorn and the \emph{Libros del saber}). — \AR{قَلْبُ العَقْرَبِ} \Gr{ὁ Ἀντάρης}, \emph{Antares}, \Gr{α} \emph{Scorpii}, 189$_{5}$, 260, 278. — \AR{مُنْقَلَبٌ} \Gr{τροπικὸν σημεῖον}, \emph{the solstitial point}, 18$_{8}$, 23$_{12,\,14}$, 24 several times, 35$_{11}$, etc.; the same as \AR{نُقْطة الانقلاب}. Cf. Dozy, II, 392,\emph{a}: «\AR{اِنْقِلاب} \emph{solstice}, Bc, Auw.». — \AR{بُرُوجٌ مُنْقَلِبَةٌ} \Gr{ζώδια τροπικά}, \emph{the movable signs of the zodiac}, that is, Aries, Cancer, Libra, Capricorn; already in the version of the Tetrabiblos; see vol. I, p. XXI, n. 2.

\AR{قَلَنْسُوَةٌ} \Gr{τιάρα}, \emph{a tiara}, 248$_{\text{penult.}}$; cf. Dozy, II, 401,\emph{a}.

\AR{القَمَرَان} \emph{the sun and the moon}, in Abū l-ʿAlāʾ, in this vol. II, addition to I, LXXV; Dozy, II, 403,\emph{b} (from the poets in Macc.).

\AR{قنطاورس} \Gr{ὁ Κένταυρος}, the constellation \emph{Centaurus}, 271 twice, 279; in the others mostly \AR{قنطورس}. — \AR{رجل قنطاورس}, see II, 174 and 179.

\AR{قوس} — II, verbal noun \AR{تَقْوِيسٌ}, \emph{to arc}, that is, \emph{to derive the arc that corresponds} to a given chord or to a given trigonometric function, 16$_{18}$, 17$_{11,\,12}$, 18$_{16}$, 20$_{17}$, 29$_{12,\,21}$, 30$_{4}$, 45$_{5}$, 53$_{8}$, etc.; likewise \AR{تقويس المطالع} is \emph{to derive from a given right or oblique ascension the corresponding arc of the ecliptic}, 41$_{7}$, 45$_{18}$. In a more general sense \AR{قوّس} in Ḥabash is \emph{to find in the tables the arc of the argument that corresponds to a given function}. — \AR{قَوْسٌ رَاجِعَةٌ}, pl. \AR{قِسِيٌّ}, \emph{the arc that corresponds to a given versed sine}, 17$_{1,\,3,\,4}$, 45$_{5,\,7}$, 51$_{6,\,7}$, 52$_{1}$. — \AR{قَوْسُ اللَّيْل} \emph{the nocturnal arc}; \AR{قَوْسُ النَّهَار} \emph{the diurnal arc}; \AR{نِصْف قَوْس النهار} \emph{the semidiurnal arc} of any star. — \AR{قَوْس النُّور} in al-Khāzinī is \emph{the true elongation of the moon from the sun} near the time of conjunction; see I, 269–270. — \AR{قوس الرُّؤية}, see \AR{رأى}. — \AR{تَقْوِيسٌ} \emph{the curvature, the curved rim}, 215$_{16}$, 273.

\AR{قوم} — II, verbal noun \AR{تَقْوِيمٌ}, \emph{to find the true} (not the mean) \emph{place} of the sun, the moon and the planets for (\AR{ل}) a given moment of time, 74$_{7}$, 98$_{6}$, 108 several times, 111$_{7}$, 130$_{18}$; 133$_{7}$, 134$_{15}$, 141$_{4}$, 172$_{20}$; 177$_{18,\,21}$. — IV, verbal noun \AR{إِقَامَةٌ}, \emph{to determine} the ascendant or the beginnings of the celestial houses, 109$_{16}$, 110$_{13}$, 151$_{2}$, 157$_{13}$, 160$_{15}$, 162$_{4}$; and so Ḥabash and the other astronomers. And not otherwise al-Ṭabarī, I, 824, l. 8: \AR{واقام له الطالعَ} «and he determined his ascendant». Instead of \AR{اقام}, when the houses are meant, they also say \AR{سَوَّى}. — \AR{تَقْوِيمٌ} \Gr{διόρϑωσις}, \emph{the correction, the conversion of a mean quantity into the true one}; hence \AR{جداول التقويم} \Gr{κανόνιον διορϑώσεως}, \emph{the table of correction} of eclipses; \AR{ساعات التقويم} \emph{equinoctial hours reduced to the mean time of the city} of al-Raqqa, 108–109, 193$_{11,\,12}$, 223 several times. — \AR{مُقَوَّمٌ} \Gr{διευκρινημένος}, \emph{equated} by means of (\AR{ب}) an equation, the same as \AR{مُعَدَّلٌ}, 113$_{15,\,16}$, 125$_{21}$, 126$_{2,\,4}$, 127$_{19}$, 144$_{15}$, 146$_{17}$, 148$_{15}$, 150, etc.; hence \AR{موضع مقوّم}, the same as \AR{موضع حقّيّ}, \emph{the true longitude}. — \AR{مَقَامٌ}, pl. \AR{مَقَامَاتٌ}, \Gr{στηριγμός}, \emph{the station} of the planets, 173, 183 and II, 138, 139. — \AR{اِسْتِقَامَةٌ} \Gr{ὑπολειπτικὴ μετάβασις}, \emph{the direct course} of the planets, 173; \AR{مُسْتَقِيمٌ} \emph{direct}, of a planet, 173$_{17,\,21}$. — \AR{الفلك المستقيم}, see \AR{فلك}.

\AR{قُوَّةٌ}, pl. \AR{قُوًى}, \Gr{ἐνέργεια}, astrological \emph{strength, power}, I, p. XIX (n. 3) and XXI (l. 10); \AR{قُوَّةُ الأَنْوَار} \emph{the power of the light} of the planets in applications, 195$_{3-8}$; \AR{أَجْزَاءٌ مُسْتَوِيَة فِي القُوَّة} \Gr{ἰσοδυναμοῦντα μέρη}, \emph{degrees of equal power}, that is, points of the ecliptic equally distant from a given solstitial point, 195$_{11-17}$. — \AR{في القُوَّة} \emph{necessarily}, 92$_{20}$.

\AR{قَاسَ} i, \emph{to observe} the motions of the celestial bodies \emph{with instruments}, \emph{to determine} or \emph{to measure by astronomical observations}, 37$_{1}$, 44$_{22}$, 63$_{10}$; and so al-Farghānī, Ḥabash and all the astronomers\PrNote{1}{351}{In the \emph{Tanbīh}, p. 222, l. 8, de Goeje wrongly thought that \AR{قُبِسَ} should be read for \AR{قِيسَ}.}. \Nal{351}— \AR{قِيَاسٌ}, pl. \AR{قِيَاسَاتٌ}, \emph{astronomical observation, the determination of the places} of the celestial bodies obtained from observations, \emph{astronomical determination by instruments}, 2$_{22}$, 3$_{7}$, 28$_{16}$, 44$_{19,\,21}$, 45 several times, 50$_{19,\,21}$, 51 five times, 52$_{4}$, 54$_{10}$, 54$_{\text{last}}$, 55$_{1,\,5,\,6}$ and very often. Accordingly Ḥabash, f. 96r, sets an eclipse known by direct observation (\AR{القياس}) against an eclipse computed from the tables (\AR{الحساب}). In the \emph{Gloss. Tabari}, CDXLII, it is not well translated \emph{ratio astrologica} (astrological reckoning); for the passage means: «he determined the positions [of the planets] for the moment of time at which the boy had been born, and determined his ascendant». — \AR{مِقْيَاسٌ} \Gr{γνώμων}, 31–33 and II, 60.

\AR{قيطس} \Gr{τὸ Κῆτος}, the constellation \emph{Cetus}, 266, 268$_{\text{last}}$.

\AR{قيفاوس} \Gr{ὁ Κηφεύς}, the constellation \emph{Cepheus}, 247.

\AR{الكَأسُ} \Gr{ὁ Κρατήρ}, the constellation \emph{Crater}, 270.

\AR{الكَاتِبُ} (and \AR{المُكَاتِبُ}) the planet \emph{Mercury}, in spurious passages, 186$_{10}$, 222$_{15}$; cf. I, 291 (and LXXVI).

\AR{كتف} — \AR{كَتِفُ الجَبَّار اليُسْرَى} \Gr{γ} \emph{Orionis}, 278. — \AR{كَتِفُ ذِي الأَعِنَّةِ} \Gr{β} \emph{Aurigae}, 277.

\AR{كرس} — \AR{ذَاتُ الكُرْسِيِّ}\footnote{\emph{Dhāt al-kursī}, «she of the chair»; the Greek: «Cassiopeia seated on a throne».} \Gr{Κασσιέπεια}, the constellation \emph{Cassiopeia}, 250. In a fragment of Teucer (first century AD) in Rhetorius (beginning of the sixth century), \Gr{ἡ Κασσιέπεια ἐπὶ ϑρόνου καϑεζομένη}; see Boll, \emph{Sphaera}, pp. 107, 213.

\AR{كُرِيٌّ} (noun) \emph{a spherical figure} or \emph{surface}, 58$_{4,\,12}$, 77$_{18}$, 96$_{6}$. The adjective is in Lane (from al-Bayḍāwī); Dozy, II, 462,\emph{a}; Friedlaender, 99,\emph{b}.

\AR{كَسَرَ} i, \emph{to take a fraction} from (\AR{من}); 9$_{14}$ \AR{فانّه يُكْسَر له من الجنس الذي هو اعلى منه واحدًا فيُحْسَب ستّين جُزْءًا} «a unit is taken for it from the next higher order and counted as 60 parts»; 158$_{19}$ \AR{على حَسَب ما يُمْكِن وما لا تحتاج معه ان تكسِر من الساعات ساعة} «as far as can be done, so that there is no need to break any of the whole hours». — \AR{تَكْسِيرٌ} \emph{the area, the measure of a surface}, 149$_{9,\,15,\,19}$, 150 several times, 164$_{11,\,14}$, 165 several times. Cf. al-Farghānī, ed. Golius, ch. VIII, p. 31: \AR{كان ما يجتمع من ذلك مساحة بسيط جميع الارض مكسرا} «and what is gathered from it will be the area of the whole surface of the earth»; ibid.: \AR{وتكون مساحة جميع ربع المسكون مكسرا} «the area of the whole inhabited quarter of the earth will contain in its surface ...». On these places Golius notes, p. 75: «\AR{مكسرا}. The geometers mostly use this word when they express by a number of measures the capacity of a surface or of a body, gathered by multiplying the dimensions into one another. When it is an area, it is \AR{تكسير السطح}; when a solid, \AR{تكسير المجسّم}. So also \AR{ذراع مكسرة} denotes now \emph{a square cubit}, now \emph{a cubic} one. The verb itself properly means \emph{to break into parts}. The reason why it was transferred here seems to be that this capacity can be represented no better than by dividing the spaces themselves into square or cubic pieces; or that, when the quantities of the dimensions are multiplied into one another, the parts of the product usually come out more numerous than their parts». The first explanation is the more probable, if one compares the way in which the geometers demonstrate the computation of surfaces and volumes. The verb \AR{كَسَّرَ} is in Dozy, II, 465,\emph{b}, and Friedlaender, 99,\emph{b}. Ibn Ezra uses \RtoL{\Wd{HE}{שִׁבּוּר}} (breaking)\PrNote{2}{351}{Steinschneider, \emph{Abraham ibn Esra}, Abhandl. z. Gesch. d. Math., III, 1880, 106–107, n. 180.}, which corresponds exactly to the Arabic \AR{تكسير}, in the proper and in the transferred sense.

\Nal{352}\AR{كُسُوفٌ}, pl. \AR{كُسُوفَاتٌ}, and the verb \AR{كَسَفَ}. Al-Battānī (79$_{3}$, 83, and often) and the other astronomers use them of eclipses of the moon as well; they do not know \AR{خُسُوف}. Dozy, II, 467 (whom Friedlaender, 99,\emph{b}, follows), is entirely wrong in taking \AR{كُسُوفات} for a plural of a plural. — \AR{ازمان الكسوف}, see \AR{زمن}.

\AR{مُكَعَّبٌ} \Gr{κύβος}, \emph{a cube, a cubic measure, a volume}, 90 several times; Dozy, II, 474,\emph{a} (from Bc).

\AR{كفّ} — \AR{كَفَّةُ المِيزَانِ الجَنُوبِيَّةُ} \Gr{α} \emph{Librae}, \AR{كَفَّة الميزان الشَّمَالِيَّةُ} \Gr{β} \emph{Librae}, 278.

\AR{الإِكْلِيلُ}, the twenty-seventh\footnote{So the print. Al-Iklīl is the seventeenth mansion; the twenty-seventh is al-Fargh al-muʾakhkhar (s. v. \emph{fargh} above).} lunar mansion, comprising \Gr{β, δ, π} \emph{Scorpii}, 189$_{5}$. — \AR{الإِكْلِيلُ الجَنُوبِيُّ} \Gr{ὁ Στέφανος νότιος}, the constellation \emph{Corona Australis}, 273, 279.

\AR{الكَلْبُ} \Gr{ὁ Κύων}, the constellation \emph{Canis Major}, 270. — \AR{مُقَدَّمُ الكَلْبِ} \Gr{ὁ Προκύων}, the constellation \emph{Canis Minor}, 270.

\AR{كلف} — V, \AR{على نحو ما تَكَلَّفَهُ المتأخّرون} «according to what the later astronomers \emph{established with long labor}», 181$_{18}$.

\AR{كَوْكَبٌ}, pl. \AR{كَوَاكِبُ}, where the sense shows it clearly, \Gr{οἱ πλανώμενοι} (\Gr{ἀστέρες}), the five \emph{planets}, 72$_{13}$, 73$_{9}$, 83$_{20,\,22}$, 84$_{4,\,6}$; and so in all the astronomers. Where the matter may be doubtful, the \emph{planets} are called \AR{الكواكب الخَمْسَةُ} (95$_{4,\,6}$) or \AR{الكواكب الخمسة المتَحَيِّرَةُ}. — \AR{الكواكب الجَاريَةُ} or \AR{الكواكب السَّيَّارَة}, \emph{the sun, the moon and the five planets}; see \AR{سير}. — \AR{الكَوْكَبانِ السُّفْلِيَّانِ} \emph{the inferior planets}, Venus and Mercury, 99$_{19}$ and II, 139, 141, 143. — \AR{الكواكب العَلَوِيَّة}\PrNote{1}{352}{The vowels are uncertain; some prefer \AR{العُلْوِيّة} (\emph{Mafātīḥ}, 229, from one of the manuscripts).} or \AR{الثَّلٰثَةُ العَلَوِيَّة} \emph{the superior planets}, Mars, Jupiter, Saturn, 99 three times, 178 three times, 224$_{2}$ and II, 138, 140, 142.

\AR{مَكَانٌ}, pl. \AR{أَمْكِنَةٌ}, a word unknown to al-Battānī, \Gr{τόπος}, one of the twelve \emph{celestial houses}; see I, 247, n. 1.

\AR{لِبْنَةٌ}\footnote{\emph{Libna} is properly «brick», like \Gr{πλινϑίς}.} \Gr{τὸ τεταρτημόριον} or \Gr{ἡ πλινϑίς}, \emph{the mural quadrant}, 18$_{5}$, 209, 214$_{\text{last}}$, 215 four times, 216$_{2}$; the same as \AR{الرُّبْع}.

\AR{اللَّوَاحِقُ} \Gr{αἱ ἐπαγόμεναι ἡμέραι}, \emph{the epagomenal days} in the calendar of the Copts, 62$_{5,\,6}$, 101$_{3}$, 102$_{18}$, 103$_{2}$\footnote{Rather p. 104, l. 2.}; Dozy, II, 521 (from M).

\AR{لقي} — IV, verbal noun \AR{إِلْقَاءٌ}, with the accusative and \AR{من}, \Gr{ἐκβάλλειν ἐκ} ..., \emph{to cast off, to cast out}, that is, \emph{to count a number beginning from ...}, 101–105 very often, 189$_{\text{penult.}}$, 190$_{3}$, 218–221 often.

\AR{المُلْتَهِبُ} \Gr{ὁ Κηφεύς}, the constellation \emph{Cepheus}, 247; Dozy, II, 552,\emph{a}.

\AR{لُورَةٌ} \Gr{λύρα}, \emph{a lyre}, 248$_{\text{penult.}}$

\AR{اِلْتِوَاءٌ} (al-Battānī's \AR{انحراف}) \Gr{λόξωσις}, \emph{the obliquation} or \emph{reflexion} of the inferior planets, the inclination of the 90°–270° diameter of the epicycle to the plane of the deferent, II, 250.

\AR{مُمَثَّلٌ} a circle \emph{concentric} with another (\AR{ب}); 243$_{1}$ \AR{مدار الاقاليم السبعة الممثّلة بدواير الآفاق}\footnote{«The circuit of the seven climes, concentric with the circles of the horizons».}. — \AR{الفلك الممثّل )لفلك البروج(} \Gr{ὁ ὁμόκεντρος τῷ ζωδιακῷ κύκλος}, \emph{the parecliptic circle}, very often; see I, 45, n. 3. Al-Tahānawī, ed. Sprenger, p. 1345, writes \AR{ممثِّل}; the definition of Mīram Čelebī on Oloug Beg, 102 of the text: \AR{هر يك از سبعه سياره‌را فلكى است كه بمركز ومنطقه وقطبين موافق فلك البروج باشد آنرا ممثل ڭويند}\footnote{Persian: «each of the seven planets has a sphere that agrees with the sphere of the signs in center, belt and the two poles; they call it \emph{mumaththal}».}.

\AR{مرأ} — \AR{المَرْأَةُ التي لَيْسَ لها بَعْلٌ} (253) or \AR{المرْأَةُ التي لَمْ تَرَ بَعْلًا} (254; al-Ṣūfī, 116; Abū Maʿshar in Boll, \emph{Sphaera}, 496, l. 8), \Gr{ἡ Ἀνδρομέδα}, the constellation \emph{Andromeda}. Boll, 429, n., recognized that the Arabic name arose from \Gr{Ἀνδρομέδα} wrongly interpreted as \Gr{ἄνδρα μὴ εἶδε}\footnote{The Arabic names: «the woman who has no husband», «the woman who has not seen a husband»; \Gr{ἄνδρα μὴ εἶδε}, «she did not see a man».}.

\AR{مِزَاجٌ} \emph{a}) \emph{the position of a fixed star determined in longitude and latitude}, 189$_{13,\,14}$; \Nal{353}see I, 297 (and LXXVIII) and the additions in this vol. II. \emph{b}) the astrological \emph{temperament, nature} of the stars, vol. II, 290 (from the Tetrabiblos translated by Ḥunayn). \emph{c}) the same as \AR{مُمَازَجَةٌ} and \AR{اِمْتِزَاجٌ}, the \Gr{σύγκρασις} or \Gr{μῖξις} of some Greeks, the \emph{mixtura} of Firmicus Maternus, the \RtoL{\Wd{SY}{ܡܽܘܙܳܓܳܐ}} of the Syrians, the astrological \emph{application}, the same as \AR{اتّصال}; see in this vol. II the addition to I, p. LXXVIII. Cf. Dozy, II, 587,\emph{a} (from M), of the moon alone.

\AR{مَكْثٌ} \Gr{μονή, μονῆς ἥμισυ}, \emph{the stay} and \emph{half the stay} (of totality) in eclipses, 147 ff.

\AR{اِمْتِلَاءٌ} \Gr{τὸ πανσέληνον}, \emph{the opposition} of the moon to the sun, 116$_{16}$, 157$_{9}$, 181$_{\text{last}}$; Ḥabash, f. 113v; Barhebraeus, \emph{Astron. Syr.}, 81 of the text, 69 of the translation; al-Tahānawī, ed. Sprenger, 1313 (\AR{واما الامتلاء عند المنجمين عبارة عن الاستقبال}\footnote{«As for \emph{imtilāʾ}, among the astrologers it denotes the opposition».}). But he uses \AR{استقبال} far more often.

\AR{المَلَكِيُّ} \Gr{ὁ Βασιλίσκος}, \emph{Regulus}, \Gr{α} \emph{Leonis}, 258. See the examples collected at II, 280, to which these may be added: al-Bīrūnī, \emph{Chron.}, 343, l. 14 of the text, 345 of the translation, \AR{ويسمّون الجنوبيّ منها قلب الاسد ]و[الملكيَّ} (Sachau adopted \AR{المَلِكِيّ} and translated: «Heart of the Royal Lion»); ibid., 354 of the text, \AR{الذي على القَلْب ويقال له الملكيّ}\footnote{«And they call the southern one of them the Heart of the Lion [and] \emph{al-malakī}»; «the one on the heart, and it is called \emph{al-malakī}».}.

\AR{مَيْلٌ} or \AR{مَيْل ... عن فلك معدِّل النهار} \Gr{λόξωσις}, \emph{the declination} of the sun or of any point of the ecliptic, 18 and very often (but it is never said of the declination of stars outside the ecliptic); \AR{مَيْلُ فلك البروج} (17 and very often), \AR{المَيْلُ كُلُّهُ} (20 and very often), \emph{the obliquity of the ecliptic}\PrNote{1}{353}{In others \AR{الميْل الكُلّيّ}. On the other hand \AR{الميل الجُزْئِيّ} is the \emph{declination} of the individual points of the ecliptic; see al-Aghzāwī, p. 21, and al-Fishtālī, \emph{Sharḥ al-Māridīnī fī l-rubʿ} (in the margin of the former), p. 15.}. — \AR{مَيْلٌ} \emph{the second declination}, 47$_{15}$, 56$_{\text{penult.}}$; \emph{any inclination}, 115 four times. — \AR{مَيْل الفلك المائل} \Gr{ἔγκλισις τοῦ ἐγκεκλιμένου}, \emph{the inclination of the oblique} or \emph{deflecting circle} to the plane of the ecliptic, 95$_{9}$. — \AR{مَيْل فلك التدوير} \Gr{ἔγκλισις τοῦ ἐπικύκλου}, \emph{the inclination} or \emph{declination} of the 0°–180° diameter of the epicycle of the inferior planets to the plane of the deferent, 174$_{17}$, 175$_{3}$ and II, 141. — \AR{الارتفاع الذي لا مَيْلَ لسَمْته}\footnote{«The altitude whose azimuth has no declination».} \emph{the altitude on the prime vertical}, that is, on the vertical circle that passes through the E and W points of the horizon, 36$_{14,\,21}$, 38$_{3,\,21}$, 205$_{16}$ (cf. 37$_{20}$). — \AR{خَطّ مَائِلٌ عن خَطّ الٱسْتِوَاء} \Gr{παράλληλος}, \emph{a line parallel to the equatorial line}, that is, deviating from the equator towards the north or the south, 21–25. — \AR{فَلَكٌ مَائِلٌ عن فلك مُعَدِّل النهار} \Gr{παράλληλος}, \emph{a celestial circle parallel to the celestial equator}, towards the north (\AR{الى جهة الشمال}) or the south, 21–25, 179$_{9}$.

\AR{النَّثْرَةُ}, the eighth lunar mansion, comprising \Gr{ε} \emph{Cancri}, 189$_{1}$.

\AR{نجم} — \AR{أَصْحَابُ النُّجُومِ} \emph{astronomers} (not astrologers), 13$_{9}$. The \emph{astrologers} are \AR{اصحاب الطِّلْسَمَات}. — \AR{عِلْمُ صِنَاعَة النجوم} \emph{astronomy} (not astrology), 6$_{14}$, 7$_{13}$. Likewise \emph{al-Zīj al-maʾmūnī al-mumtaḥan}, cod. Escur. 927 (= Casiri no. 922), f. 2v: \AR{اما بعد فانّا وجدنا اهل صناعة النجوم من الاوائل وضعوا زيجات مختلفة} «we have found that the ancient astronomers composed celestial tables that disagree with one another». \emph{Astrology} was called \AR{صناعَة أحْكام النجوم}, as appears from the titles of the books of al-Qabīṣī and of Kūshyār ibn Labbān, \AR{المُدْخَلُ الى صناعة احكام النجوم}\footnote{\emph{Ṣināʿat aḥkām al-nujūm}, «the art of the judgments of the stars»; the titles: «Introduction to the art of the judgments of the stars».}. Cf. al-Bīrūnī, \emph{Chron.}, p. 78, last line of the text, \AR{اصحاب احكام النجوم} \emph{astrologers}. — \AR{مُنَجِّمٌ} \emph{astronomer}, 124$_{7}$ (of Theon of Alexandria).

\AR{نُزُولٌ} the entry of the sun into (\AR{ه}) the signs of the zodiac; see in this vol. II the addition to I, 222.

\AR{نَسَبَ} i, \emph{to establish the mathematical ratio} of a quantity (\AR{ه}) to (\AR{الى}) another, 121$_{5}$ \AR{فما كان فاعرف مقداره وٱنْسِبْهُ الى ستّين} «and find its ratio to 60». \Nal{354}Hence, in other mathematicians, \emph{to divide a smaller number} by (\AR{من}) a larger one, in spurious passages, 225$_{6,\,11}$; see I, 326–327 and LXXX. The same as \AR{سَمَّى} of the western Arabs; see \AR{سمو}. — \AR{نِسْبَةٌ}, pl. \AR{نِسَبٌ}, \emph{a}) \Gr{λόγος}, \emph{the mathematical ratio} of a quantity to (\AR{الى}) another, 38 and very often. \AR{نِسبَة قائمة}, if, when the division is made, the quotient is a whole number; 194$_{6-7}$: the number 12 has no \AR{شيْءٌ يعُدّها مما له منها جزء صحيح اعني نسبة قائمة الّا الستّة مرّتين والاربعة ثلث مرّات ...}\footnote{«... thing that measures it, of those that have a whole part of it, I mean a \emph{nisba qāʾima}, except six twice and four three times ...».}. \emph{b}) \emph{the division of a smaller number} by a larger one, in spurious passages, 225$_{6,\,11}$; the \RtoL{\Wd{HE}{קֶצֶב}} and \RtoL{\Wd{HE}{עֵרֶךְ}} of the Jews; see I, 326–327 and LXXX. — \AR{مُنَاسِبٌ} \emph{proportional} to (\AR{ل}), 38$_{6}$. — \AR{مُتَنَاسِبُ الأَضْلَاع} a triangle \emph{whose ratios of the sides are known}, 80$_{12}$. — \AR{كُسُورٌ مُنْتَسِبَةٌ} \emph{relative fractions}; see I, 327, n.

\AR{نسر} — \AR{النَّسْرُ الطَّائِرُ} \emph{a}) \Gr{ὁ Ἀετός}, the constellation \emph{Aquila}, 252. \emph{b}) \emph{Altair}, \Gr{α} \emph{Aquilae}, 252, 277. — \AR{النَّسْرُ الوَاقِعُ} \emph{a}) \Gr{ἡ Λύρα}, the constellation \emph{Lyra}, 248. \emph{b}) \Gr{ἡ Λύρα}, \emph{Vega}, \Gr{α} \emph{Lyrae}, 248, 275.

\AR{نصف} — \AR{خَطُّ نِصْفِ النَّهَار} \emph{the meridian line}, 34–35 and II, 237. — \AR{وَقْت انتصاف اللَّيْلِ} \emph{the time of midnight}, 37$_{4}$. — \AR{وقت انتصاف النهار} \emph{the time of noon}, 7$_{16}$, 21 three times, 23 several times, etc. — \AR{الوَتَرُ المُنَصَّفُ}, see \AR{وتر}.

\AR{النَّصْلُ} \Gr{ὁ Οἰστός}, the constellation \emph{Sagitta}, 252. In this sense the name is not known to me from elsewhere.

\AR{نطق} — \AR{نِطَاقُ البُرُوجِ} and \AR{مِنْطَقَةُ ٱلبُرُوجِ} \Gr{ὁ ζωδιακός}, \emph{the zodiac}, and \emph{the ecliptic} itself, often; cf. Dozy, II, 684,\emph{b} (\AR{منطقة}).

\AR{نَظَرَ} u, with \AR{الى}, \Gr{βλέπειν}, \emph{to look at} (of a planet in applications or aspects), 195$_{14}$; in other Greeks \Gr{ὁρᾶν, ὁρᾶσϑαι, ἐπιβλέπειν, ϑεωρεῖν}. In the passage of al-Maqqarī (I, 216, l. 21) that Dozy, I, 686,\emph{b}, cites, \AR{النَّظَر} is not «astrology» but the \emph{aspect} of a planet. — \AR{نَظِيرٌ} and \AR{نَظِيرَةٌ} \emph{the point} of a circle \emph{diametrically opposite another}, 39$_{12}$, 41, last line, 43$_{3}$, 50$_{7,\,11}$, 51$_{10,\,12}$, 108$_{22}$, 110$_{8}$, 111 several times, 131$_{6}$, 202$_{15}$. The plural \AR{نَظَائِرُ} in Ḥabash, f. 102v, Oloug Beg, 145 and 147 of the text. — \AR{اختلاف المنظر}, see \AR{اختلاف}.

\AR{النَّعَائِمُ}, the twentieth lunar mansion, the space of the heavens between \Gr{σ, φ, τ, ζ} \emph{Sagittarii} and \Gr{γ, δ, ε, η} of the same, 189$_{5}$.

\AR{نقر} — \AR{مِنْقَارُ الدَّجَاجَةِ} \Gr{β} \emph{Cygni}, 276.

\AR{نكب} — \AR{مَنْكِبُ الجَوْزَاء} \Gr{α} \emph{Orionis}, 267, 275. — \AR{مَنْكِبُ الفَرَس} \Gr{β} \emph{Pegasi}, 253, 277.

\AR{النَّهْرُ} \Gr{ὁ Ποταμός}, the constellation \emph{Eridanus}, 267, 275.

\AR{اِنْتِهَاءٌ}, pl. \AR{اِنْتِهَاءاتٌ}, \Gr{ἄφεσις}\PrNote{1}{354}{The Greeks call \emph{direction} and \emph{profection} by the same name; \Gr{ἄφεσις} is therefore «direction» in \emph{Tetrab.}, III, 10 (Frankfurt, III, 15), «profection» in the last chapter, IV, 9 (Frankfurt, IV, 11). \Gr{Ἄφεσις} has both senses in Vettius Valens, as appears from many places cited here and there by Salmasius (\emph{De annis climactericis}). In the \emph{Centiloquium} of Pseudo-Ptolemy, props. 25, 77, 88, \Gr{ὁ περίπατος} designates «direction»; props. 55 and 66 «profection».}, the astrological \emph{profection}, \emph{alynthie}\PrNote{2}{354}{So in the versions of the Commentary of ʿAlī ibn Riḍwān (Haly Heben Rodan) on the \emph{Tetrabiblos} (Venice ed., 1519, f. 93v, 94r several times) and of the Commentary of Ibn al-Dāya on the \emph{Centiloquium}. — Wrongly Sédillot in the translation of Oloug Beg «termes» (terms), and Sachau in the translation of al-Bīrūnī, \emph{Chron.}, 265, l. 35 (= text 270, l. 15), «Terminationes».}; see I, 325. A word not used by al-Battānī.

\AR{نَوْءٌ}, pl. \AR{أَنْوَاءٌ}, \emph{the cosmical} (not heliacal) \emph{setting of a lunar mansion} (and the cosmical rising of the diametrically opposite mansion); see I, 297, n. 1\PrNote{3}{354}{And Ginzel, \emph{Handbuch d. mathem. u. techn. Chronol.}, Leipzig 1906, vol. I, p. 247 n.}. The definition of Abū Ḥanīfa in Ibn Sīda, \emph{al-Mukhaṣṣaṣ}, Būlāq 1316–20, vol. IX, 13: \AR{ونَوْءه اوّل سقوط يُدرِكه في الأُفُق بالغداة قبل انمِحاق الكواكب بضوء الصبح}\footnote{«And its \emph{nawʾ} is the first setting of it that one perceives on the horizon in the morning, before the stars are effaced by the light of dawn».}. Likewise \emph{Le calendrier de Cordoue ... et ancienne trad. latine publié} \Nal{355}\emph{par R. Dozy}, Leiden 1873, p. 4: \AR{ومعنى النوء سقوط احد المنازل في المغرب مع الفجر فيقال نَاءَ ذلك النجم للغروب اي مال} «et intentio quidem \emph{anou} est casus unius mansionum in occidente cum crepusculo. Dicitur ergo \emph{ne} illa stella, scilicet declinat ad occidentem» (and the meaning of \emph{anou} is the setting of one of the mansions in the west at dawn. So one says \emph{ne} of that star, that is, it inclines towards the west).

\AR{]نُورٌ[}, pl. \AR{أَنْوَارٌ}, \emph{the light} of the stars in applications; see \AR{قوّة}. — \AR{نَيِّرٌ} and \AR{مُنِيرٌ} \Gr{λαμπρός}, a \emph{bright}, \emph{shining} star, often in the catalogue of the fixed stars, 245–274. — \AR{النَّيِّرَانِ} \Gr{τὰ φῶτα}, \emph{the luminaries}, that is, \emph{the sun and the moon}, 7$_{6}$, 87$_{3}$, etc. Cf. Friedlaender, 112,\emph{b}. — \AR{النيّر من الشُّجَاع} \emph{Alphard}, \Gr{α} \emph{Hydrae}, 279. — \AR{مُنِيرُ الفَكَّةِ} \Gr{α} \emph{Coronae Borealis}, 276. — \AR{إِنَارَةٌ} \Gr{λαμπήνη}, \emph{alchinara}, \emph{carpentum} (chariot), among the astrologers the condition of a planet that has attained two or more of the four dignities (which for Ptolemy are domicile, triplicity, exaltation, term); see vol. I, p. XXI, n. 4; briefly Bouché-Leclercq, \emph{Astrol. grecque}, 244.

\AR{نَيْزَكٌ}, pl. \AR{نَيَازِكُ}, \Gr{οἱ διάττοντες} (in the Centiloquium), \emph{acontiae} (javelin-shaped meteors), \emph{a falling star}, in the old version of the \emph{Centiloquium} (nos. 98 and 99); see in this vol. II p. XIII, l. 8, and Ahlwardt, \emph{Verzeichn. Berlin}, V, 273,\emph{b}, l. 15, where \AR{النيازك} must be restored for \AR{المنازل}; Belot, \emph{Vocabulaire arabe-français}, 6th ed., 1899 («\emph{au plur.} {✜} étoiles filantes», in the plural, shooting stars); and the paper of S. Ronzevalle entitled \AR{النيازك} (in \emph{al-Mashriq}, I, 1898, 49–55). — With \AR{بذنب} added, the word designates \emph{a comet} in ʿĪsā b. al-Muṭahhar, \emph{Rawḥ al-rūḥ} (MS), under the month of Shaʿbān of the year 985: \AR{ظهر نجم من المغرب من النيازك واقام اياما يسيرة يسير سيرا ظاهرا}\footnote{«A star of the \emph{nayāzik} appeared in the west and stayed a few days, moving with a visible motion».}; cf. Dozy, II, 659,\emph{b} («comète», comet). — Among the Syrians \RtoL{\Wd{SY}{ܢܰܝܙܟܳܐ}}, which the lexicon of Brockelmann hardly renders well as \emph{comet}\PrNote{1}{355}{But J. Brun, \emph{Dict. syr.-lat.} (1895), p. 349: «meteorum (\emph{gall.} étoile filante, bolide)» (a meteor; in French, shooting star, fireball); Payne Smith, col. 2360.}; Barhebraeus, \emph{Astron. Syr.}, p. 14, l. 21, most certainly designates \emph{acontiae} by the name \RtoL{\Wd{SY}{ܢܝ̈ܙܟܐ} \Wd{SY}{ܢܰܒܪܶ̈ܫܬܳܢܳܝܶܐ}} «fiery spears». Whether the Pahlavi \emph{nēzak} also meant an \emph{acontias} is not known.

\AR{هَبَطَ} u, verbal noun \AR{هُبُوطٌ}, \Gr{καταβαίνειν} (in Theon of Alexandria), \emph{to descend}. The sun is said to descend from the north when it has a longitude from 90° to 180°\PrNote{2}{355}{Cf. al-Masʿūdī, \emph{Prairies}, III, 402: on 18 June \AR{منه رجوع الشمس هابطة من الشمال}.}\footnote{The words of al-Masʿūdī in note 2: «on it the sun turns back, descending from the north».}; to descend towards the south when from 180° to 270°, 19$_{14-15}$. The moon is \AR{هابط من الشمال} if it is 90°–180° from the northern node; \AR{هابط في الجنوب} if 180°–270°; 114$_{2-5}$. A planet is called \AR{هابط} whose latitude is northern and decreasing or southern and increasing, 176$_{1-2}$ (on the three superior planets cf. 176$_{4-7}$). — \AR{مَرَاتِبُ الصعود والهبوط} \emph{the orders of the ascent and the descent} of the sun, 19$_{18-21}$ and II, 58.

\AR{الهَقْعَةُ}, the fifth lunar mansion, comprising \Gr{λ} \emph{Orionis} (a nebulous star made up of three small stars close together, for which reason Ideler gives \Gr{λ, φ}′, \Gr{φ}″), 188$_{22}$.

\AR{الهَنْعَةُ}, the sixth lunar mansion, comprising \Gr{γ, ξ} \emph{Geminorum}, 188$_{22}$.

\AR{هَيْلَاجٌ}, pl. \AR{هَيْلَاجَاتٌ}, \Gr{ἀφέτης}, \emph{the significator}, \emph{the apheta}, \emph{alhyleg}, \emph{alhylech}, \emph{hilegium}, in spurious passages 203$_{3}$ and 224$_{11}$; cf. \AR{دليل}. The version of the \emph{Tetrabiblos} made by Ḥunayn ibn Isḥāq and revised by Thābit always uses \AR{هيلاج}. From the Persian \AR{هَيْلِجْ} «lord of the house, master of the house», as if the apheta were the lord of the aphetic place. Sachau does not render the astrologers' \AR{هيلاج} correctly as «mistress of the house»; for the passage of al-Bīrūnī, \emph{Chron.}, p. 79, l. 1 of the text (= 90, last line, of the translation), \AR{ان يكون الشمس فيها هيلاجًا وكَدْخُداهًا اعني في بيتها او شرفها}, must be translated thus: «when the sun is at the same time apheta and \Gr{οἰκοδεσπότης}, that is, when in its aphetic place of the nativity it also has its astrological domicile or its exaltation». \Nal{356}For the \Gr{οἰκοδεσπότης τῆς γενέσεως} or \emph{kadkhudāh} (from which our writers made \emph{alchochoden}) is the planet that has the most dignities (domicile, term, exaltation, decan, lordship of the triplicity) in the aphetic place of the nativity; sometimes, therefore, the apheta itself is the \Gr{οἰκοδεσπότης}.

\AR{وَتَدٌ}, pl. \AR{أَوْتَادٌ}, «peg», \Gr{κέντρον}\PrNote{1}{356}{That is, «point, sting; hinge».}, \Gr{κέντρωσις}, \emph{the angle}, \emph{the cardine of the nativity}, 193$_{16}$, 196$_{15}$, 198–203. They are the four points at which the ecliptic is cut by the circle of the horizon and by the meridian circle; that is, the ascendant, midheaven (or the beginning of the tenth house), the descendant (or the beginning of the seventh house), the lower midheaven (the beginning of the fourth). So all the astronomers and astrologers\PrNote{2}{356}{Cf. Alcabitius, Venice ed. 1485, f. \emph{bb} 2r (diff. 1, ch. 19): «Et ascendens et quarta et septima et decima dicuntur \emph{alamed} [leg. \emph{alauted}] id est quos nos angulos vocamus ut pulchrius sonet» (and the ascendant and the fourth and the seventh and the tenth are called \emph{alamed} [read \emph{alauted}], that is, what we call angles, so that it may sound finer). — Dozy, II, 778,\emph{a}, and Friedlaender, 114,\emph{a}, need correcting.}. Hence: \AR{وتد وسط السماء} \Gr{τὸ μεσουράνημα}, \emph{midheaven}, the intersection of the ecliptic and the upper meridian, 110$_{8}$; \AR{وتد الطالع} \Gr{τὸ ἀνατολικὸν κέντρον}, \emph{the ascendant}, \AR{وتد الغارب} \Gr{τὸ δυτικὸν κέντρον}, \emph{the descendant}, \AR{وتد الارض} \Gr{τὸ ὑπόγειον μεσουράνημα}, \emph{the lower midheaven}, the intersection of the ecliptic and the lower meridian, 198 ff. — In Ibn Ezra \RtoL{\Wd{HE}{יָתֵד}} (peg).

\AR{وتر} — II, \Gr{ὑποτείνειν}, \emph{to subtend} an arc or an angle, 66$_{16}$, 69$_{10}$, 71$_{12,\,20}$, 72$_{5}$, 88–89 several times, 182–186, 206$_{21}$. — \AR{وَتَرٌ}, pl. \AR{أَوْتَارٌ}, \Gr{ἡ ἐν τῷ κύκλῳ εὐϑεία}, the geometrical \emph{chord}, 13–17; the same as \AR{وتر تَامّ}, 59–60. — \AR{وَتَرٌ مُنَصَّفٌ} the trigonometric \emph{sine}, 15, afterwards for brevity always called simply \AR{وتر}. The other mathematicians use \AR{جَيْب}. — \AR{وَتَرٌ رَاجِعٌ} \emph{the versed sine}, 16, 45$_{2,\,5}$; for the other mathematicians \AR{جَيْب راجع}. — \AR{وتر ما يبْقَى لتَمَام ... الى تسعين} \emph{the cosine}, very often; for the others ... \AR{جيب}\footnote{\emph{Watar} is «chord»: \emph{watar tāmm} «the whole chord», \emph{watar munaṣṣaf} «the halved chord», \emph{watar rājiʿ} «the returning chord»; the cosine is «the chord of what remains to complete ... to ninety».}.

\AR{وَجْهٌ} \emph{the method of working}; 11$_{15}$ \AR{فانَّ الوجه في ذلك أن يُبْسَط ...}; 72$_{19}$ \AR{ووجه العَمَل}; 113$_{22}$ \AR{فاذا عرفتَ عرض القمر بأيّ الوجهَيْن كان} (elsewhere \AR{الجهتين}); 37$_{6}$\footnote{11$_{15}$: «for the method in this is that ... be expanded»; 72$_{19}$: «and the method of working»; 113$_{22}$: «and when you know the latitude of the moon, in whichever of the two directions it is».}. — \AR{وَجْهٌ}, pl. \AR{وُجُوهٌ}, \Gr{δεκανός} or \Gr{πρόσωπον} (unknown to Ptolemy), \emph{the decan}, the astrological \emph{face}, in the spurious table 244 twice; cf. II, 310–312. Dozy, II, 785,\emph{b} (from the Prol.). — \AR{جِهَةٌ} \emph{a quarter of the heavens}, with respect to the celestial equator when declinations are meant, 19$_{17}$, 33$_{23}$, 34$_{3,\,5,\,9}$, 54$_{12}$ ..... 275–280; with respect to the ecliptic when the latitudes of the celestial bodies are spoken of, 47$_{15}$, 113$_{13}$, 188$_{12,\,19}$ ..... 245–274; cf. I, 283, n. 1. — \AR{جِهَاتُ الأُفُق} the four \emph{quarters} or \emph{cardinal points of the horizon}, the intersections of the horizon with the equinoctial circle and with the meridian, 35$_{10}$ (where the definition is) ..... 134$_{20}$. — \AR{الى الجِهَة المُتَقَدِّمَة )من فلك البروج(} \Gr{εἰς τὰ προηγούμενα τῶν ζωδίων}, \emph{in antecedentia}, \emph{against the order} or \emph{succession of the signs}, \emph{from east to west}\PrNote{3}{356}{The same as \AR{الى خِلَاف تَوَالي البروج}.}, 67$_{13}$, 68$_{5,\,18}$, 97$_{16}$, 176$_{8}$, 195$_{11,\,18}$, etc. — \AR{الى الجِهة التَّالِيَة} \Gr{εἰς τὰ ἑπόμενα τῶν ζωδίων}, \emph{in consequentia}, \emph{according to the succession of the signs}, \emph{from west to east}; see \AR{تلو}. — \AR{مُوَاجَهَةٌ} \Gr{ἰδιοπροσωπία}, \emph{the seeing face to face}, \emph{almugea}; see vol. I, p. XXI, n. 4, from the version of the \emph{Tetrabiblos}. A planet \Gr{ἰδιοπροσωπεῖ} when it keeps the same aspect to the sun or the moon as its domicile has to their domiciles. Cf. Bouché-Leclercq, \emph{Astrol. grecque}, 242–43.

\AR{وَرَابٌ} (a word unknown to al-Battānī) \Gr{λόξωσις}, \emph{the obliquation} or \emph{reflexion} of the inferior planets (II, 250); see \AR{انحراف} and \AR{التواء}.

\AR{ورى} (for \AR{رأى}) — \AR{المُورِي} \emph{the stylus}, \emph{the pointer}, \emph{the index} in astronomical instruments, \emph{almuri}, 35$_{16}$, 36 four times, 204 three times, 205 four times, 206$_{2,\,3}$, 208$_{12,\,19}$, 213 several times, 214$_{3,\,17}$. Both forms \AR{المري} and \AR{الموري} are mentioned by ʿAlī al-Nabtītī in Dorn, \emph{Drei Instr.}, 8, n. 3.

\Nal{357}\AR{مَوْزُونٌ} a surface \emph{leveled by the plumb line}, \emph{perfectly horizontal} or \emph{vertical}; 34$_{18}$ \AR{موضع ... موزون السطح} «a place whose surface is horizontal, not inclined»; 137$_{3}$ \AR{ليكُنْ سطحُهُ مستويًا موزونًا بالشاقول} «let its surface be plane, leveled by the plumb line»; 205$_{19}$ \AR{بعد ان يكون وجهه موزونًا بالشاقول}\footnote{«After its face has been leveled by the plumb line».}; 217$_{12}$ \AR{ويكون وجه سطح المِسْطَرة قائمًا على خطّ نصف النهار موزونًا عليه} «and let the surface of the ruler be perpendicular to the meridian line and perfectly vertical». Cf. Dozy, II, 800,\emph{a}: \AR{وَزَنَ} «\emph{librare terram, aquam, prendre le niveau de la terre, de l’eau, mesurer au niveau, niveler}» (to level the ground, water; to take the level of the ground, of water; to measure with a level, to level) (from Edr. and Auw.).

\AR{وسط} — V, verbal noun \AR{تَوَسُّطٌ}, \emph{to be in the middle of a thing}; hence \AR{تَوَسَّطَ السَّمَاءَ} \Gr{μεσουρανεῖν}, \emph{to reach midheaven}, \emph{to culminate, to cross the meridian}; \AR{تَوَسُّطُ الكوكب السَّمَاءَ} \emph{the culmination of a star}, \emph{the passage of a star over the meridian}; \AR{الاجزاء التي تتوسّط السماء مع الكوكب} \emph{the point of the ecliptic that crosses the meridian at the same time as the star}; very often. — \AR{وَسَطٌ}, pl. \AR{أَوْسَاطٌ}, \Gr{μέση πάροδος, μέση κίνησις}, \emph{a}) \emph{the mean motion} in longitude, the same as \AR{الحركة الوُسْطَى} or \AR{المسير الاوسط}, 64$_{8}$ (where it is defined) and very often; likewise II, 25, 26, 31, 32, 73, 74, 75, 76, 77, 86, 87, 103. \emph{b}) \emph{the mean longitude}, the same as \AR{الموضع الاوسط}, 78$_{14}$, 112 several times, 171–172 and II, 24, 29–30, 72, 84, 85, 102. — \AR{وَسَطُ السَّمَاءِ} \Gr{τὸ μεσουράνημα}, \emph{midheaven}, the intersection of the ecliptic and the upper meridian, very often; hence: \AR{دَائِرَةُ وسط السماء} and \AR{خطّ وسط السماء} \Gr{ὁ μεσημβρινός}, the celestial and terrestrial \emph{meridian}, 18$_{1}$, 22$_{15,\,16}$, 35$_{10,\,15}$, etc.; \AR{الارتفاع في وسط السماء} \emph{the meridian altitude}, 37$_{7,\,8}$, etc.; \AR{البُعْد عن خطّ وسط السماء} \emph{the hour angle}, 45$_{13}$, 53$_{7}$; \AR{المَمَرُّ في وسط السماء} \emph{the passage over the meridian, the culmination}, 74$_{15}$; \AR{وسط سماء التشريق}, see \AR{تشريق}; \AR{وسط السماء الجَنُوبيُّ} \Gr{μεσημβρινὸν μεσουράνημα}, when a star culminates above while the sun is on the upper or the lower meridian, 180$_{6}$; \AR{وسط السماء العَشَوِيُّ} \Gr{ὀψινὸν μεσουράνημα}, when, at sunset, a star is on the upper or the lower meridian, 180$_{16}$. — \AR{وَسَطُ الثُّرَيَّا} \Gr{η} \emph{Tauri}, 277. — \AR{وَسَطُ الكُسُوفِ} \Gr{μέσος χρόνος τῆς ἐκλείψεως}, \emph{the middle of the eclipse}, 147$_{19}$, etc. — \AR{أَوْسَطُ} \Gr{μέσος}, \emph{mean}, of a longitude or motion or syzygy computed as if the celestial motions were uniform; opposite \AR{حَقِّيٌّ} \Gr{ἀκριβής}, true.

\AR{وسع} — \AR{سَعَةُ المَشْرقِ} \Gr{ἡ τοῦ ὁρίζοντος περιφέρεια ὑπό τε τοῦ ἰσημερινοῦ καὶ τοῦ λοξοῦ κύκλου}, \emph{the ortive amplitude}, the arc of the horizon between the E point and the point of the ecliptic that is rising on the horizon, 34$_{2,\,4}$.

\AR{وصل} — VIII, \Gr{συνάπτειν}, of a planet, \emph{to apply itself} to another (\AR{ب}), to be associated with another through one of the aspects (trine, sextile, quadrature, opposition) or through conjunction\PrNote{1}{357}{Cf. Bouché-Leclercq, \emph{Astrol. grecque}, p. 246: «Ils [the astrologers] ont remplacé la règle de sens commun, en vertu de laquelle la rencontre des planètes doit être réelle (\Gr{κατὰ συμπαρουσίαν} ou \Gr{σωματικῶς}), par cette autre règle astrologique que l’aspect (\Gr{σχῆμα}) vaut ou vaut presque la présence réelle. Par conséquent, toute planète peut être remplacée, par toute relation entre astres,... par le ‘rayon’ qu’elles lancent suivant un des aspects polygonaux» (They replaced the common-sense rule, by which the meeting of the planets must be real (\Gr{κατὰ συμπαρουσίαν} or \Gr{σωματικῶς}), with this other astrological rule, that the aspect (\Gr{σχῆμα}) is worth, or almost worth, real presence. Consequently any planet can be replaced, for any relation between heavenly bodies, ... by the ‘ray’ that it casts along one of the polygonal aspects).}, 195$_{2,\,3}$, 196$_{10}$. \AR{اِتِّصَالٌ}, pl. \AR{اِتِّصَالَاتٌ}, \Gr{συναφή}, \emph{the application}, \emph{alictisal}, the association of the planets (or of the sun or the moon) with others through an aspect or through conjunction, 194 ff. — \AR{الٱتِّصَالَاتُ} \Gr{αἱ συζυγίαι}, \emph{the syzygies}, the conjunctions and oppositions of the sun with the moon, 7$_{6}$; usually \AR{الاجتمَاعات والاستقبالات}.

\AR{وضع} — \AR{مَوْضِعُ كوكب من فلك البروج} or more briefly \AR{مَوْضِعٌ}, pl. \AR{مَوَاضِعُ}, \Gr{κατὰ μῆκος ἐποχή, ἡ ἐποχή}, \emph{the longitude} of a star, 3$_{18}$, 4$_{10,\,11}$, 5$_{3}$, 7$_{14}$ and very often. \Nal{358}The passage 3$_{18}$ (\AR{وما يظهَر معه من مواضع بُعْدها الابعد من اجزاء البروج}) must be rendered thus in the translation, I, 3 (and n. 1), and in the heading I, 43: «and the longitudes of the apogee of the sun that are found together with it [the inequality of the solar motion]». Likewise 64$_{18-19}$ (\AR{وما يظهر مع ذلك من موضع نقطة بعدها الابعد عن مركز الارض في فلك البروج}), translation I, 43, ll. 9–10: «and what the longitude of the apogee of the sun is, to be found together with this [inequality of the motion]».

\AR{وقع} — II, \emph{to furnish} a table (\AR{على}) \emph{with an inscription} or \emph{heading}; 107$_{12}$ \AR{الجَدْوَل الأوّل ... الموقَّع عليه تعديل الشمس}; 113$_{19}$ \AR{الجدول الموقَّع عليه عرض القمر}; 120$_{5}$ \AR{الموقّع عليهما فلك التدوير}; 220$_{10}$ \AR{الموقّع عليه اوّل المحرّم}. Cf. 93$_{16}$ \AR{وسنُصَوِّر الشكل ونُوَقِّع فيه عشر دواير للقمر}. Likewise Ḥabash, f. 17v, l. 4, \AR{حسب ما نجده موقع )\LR{sic}( على راس الجدول}; f. 27v, l. 4 from the bottom, \AR{موقع على راس الجدول}; f. 77r, penultimate line, \AR{الجدول الموقع عليه مدخل الشمس رؤوس البروج}\footnote{«The first table ... headed \emph{the equation of the sun}»; «the table headed \emph{the latitude of the moon}»; «the two headed \emph{the epicycle}»; «the one headed \emph{the first of Muḥarram}»; 93$_{16}$: «and we shall draw the figure and mark in it ten circles for the moon»; Ḥabash: «according to what we find inscribed (sic) at the head of the table»; «inscribed at the head of the table»; «the table headed \emph{the entry of the sun into the beginnings of the signs}».}. — \AR{تَوْقِيعٌ} \emph{the inscription} of a table or of a column, 126$_{7}$, 172$_{8,\,9}$, 219$_{20}$, 221$_{3}$.

\AR{مَوْلِدٌ}, pl. \AR{مَوَالِيدُ}\PrNote{1}{358}{As \AR{مراسيل} from \AR{مُرْسَل} and \AR{مناكير} from \AR{مُنْكَر}.}, \Gr{γένεσις}, \emph{the geniture}, \emph{the nativity}, 61$_{2}$, 192$_{12,\,15,\,16}$, 196$_{17}$, 203$_{1}$, 223$_{6}$, 224$_{6}$. The singular \AR{مَوْلُودٌ} and the plural \AR{مَوَالِدُ} seem never to be used by the astronomers and astrologers. Dozy's definition, II, 840,\emph{b}, is not exact.

\AR{يَاقُوتٌ أَحْمَرُ} \emph{the ruby} (in the parallel passage of Ptolemy's Geography \Gr{ὑάκινϑος}), 26$_{14}$; Dozy, II, 847,\emph{b} (from Bc and Niebuhr). — \AR{يَاقُوتٌ لَوْنُ السَّمَاءِ} \emph{the sapphire} (Ptolemy's \Gr{βήρυλλος}), ibid.; Dozy \AR{ياقوت ازرق} (from Bc).

\AR{يوم} — \AR{اليَوْمُ بِلَيْلَتِهِ}, pl. \AR{الأَيَّامُ بِلَيَالِيهَا}, \Gr{τὸ νυχϑήμερον}, \emph{the nychthemeron}, the space of time of 24 hours in which the earth completes its rotation, 73–75 and very often. — \AR{اليَوْمُ الأَوْسَطُ} \Gr{ὁμαλὸν νυχϑήμερον}, \emph{the mean nychthemeron}; \AR{اليَوْم المُخْتَلِفُ} \Gr{ἀνώμαλον νυχϑήμερον}, \emph{the unequal nychthemeron}, 73–75, etc. — \AR{تَعْدِيلُ الأَيّام بلياليها} \emph{the equation of time}, 108$_{24}$ and II, 61–64.
\par}
\clearpage\PartTwo\NalPart{ind}{Nallino’s indexes}{Nallino\9040\031s indexes}\begin{multicols}{2}\InCols \setcounter{footnote}{0}\NHead{I01}{\Nal{359}Index geographicus (index of places)\footnote{The headwords stand as printed, in Nallino's Latin and his transcriptions, and in his order; where a Latin headword is not the English name, the English follows in square brackets. Cross-references keep the headword as printed. Italic numbers are the places of al-Battānī's text, upright numbers those of Nallino's notes; numbers after II are pages of Part II, the others of Part I.}}{Index geographicus (index of places)}

The numbers printed in italic type indicate the places of al-Battānī, the others my notes.

The abbreviations are these: lin. = line. n. = note, at the foot of the pages. nr. = number. add. = with the additions. add. t. II = with the additions placed at the beginning of vol. II. emend. = with the corrections.

Long after the tables were printed there appeared the excellent book of G. Le Strange, \emph{The lands of the Eastern Caliphate, Mesopotamia, Persia, and Central Asia from the Moslem conquest to the time of Timur}, Cambridge 1905, which can now be consulted for a good many of the names.

\LEnt Ābaskūn (Abuskūn, Abiskūn) 172 and n. (and add. t. II).

\LEnt ‘Abbādān II, \emph{53} (and 218).

\LEnt Achaia II, \emph{34}.

\LEnt Adana see Adhanah.

\LEnt ‘Aden \emph{15}, 170 (and add. t. II); II, \emph{44} (and 217). Sinus ‘Aden [the Gulf of Aden] see Barbaricus sinus.

\LEnt Adhanah II, \emph{39} (and 216: Edane), 43 n. 179.

\LEnt Ādharbayǵān II, \emph{35}, 193, 53 n. 266.

\LEnt Adrias see Sinus Adrias.

\LEnt Aegyptus [Egypt] (\emph{Miṣr}), \emph{18}, \emph{19} four times, 172 (and add. t. II); II, \emph{34} nr. 42 and 45; Lower \emph{Eghifṭos} II, \emph{34}, 210. See Mare Aegypti.

\LEnt Aelana 17 n. 6. See Aylah.

\LEnt Aethiopes, Aethiopia [the Ethiopians, Ethiopia] (\emph{al-ḥabash}) \emph{17} three times, \emph{18} twice, \emph{19} twice, 170 three times, 171 (and add. t. II); II, \emph{44}. See Kūsh.

\LEnt al-Aflāǵ (region) II, 44 n. 192.

\LEnt Africa, how its coast is described in al-Battānī's source, 167. \emph{Ifrīqiyyah}, in the narrower, Roman sense, 172; II, \emph{34} (and 215), 212; its sea I, 171. \emph{Ifrīqiyyah} in the wide sense, II, \emph{34} nr. 44. See Libya.

\LEnt ‘Afrīn II, 35 n 63, 40 n. 139, 48 n. 220.

\LEnt Afyūn Qarā Ḥiṣār II, 44 n. 183.

\LEnt al-Aḥsā’ II, 52 n. 254.

\LEnt al-Ahwāz II, \emph{35}.

\LEnt Akhlāṭ see Khilāṭ.

\LEnt Akhmīm II, \emph{52} (and 217).

\LEnt Akhsīkat II, 36 n. 85.

\LEnt ‘Akkā II, \emph{39} (and 216).

\LEnt Aksūm see Auxume.

\LEnt Alani [the Alans] (\emph{al-Lān}) 172.

\LEnt Albania II, \emph{34}. — Albaniae Portae [the Gates of Albania] see Porta.

\LEnt Albion Britannica (\emph{Alūyōn Brehṭanīqī}) II, \emph{33} nr. 2, 211.

\LEnt Alcaz see Alqis.

\LEnt Aleppo see Ḥalab.

\LEnt Alexandria (\emph{al-Iskandariyyah}) \emph{41} twice and n. 2, \emph{42} and n. 3, 73 n. 3, 160, 172; II, \emph{38} (and 216), 170 n. 2, 206, 210 several times, 212.

\LEnt Alexandria ad Issum [Alexandria near Issus] see Iskandarūnah.

\LEnt Algeciras II, 220.

\LEnt Almeria see al-Mariyyah.

\LEnt Alqis (?) II, \emph{50} and n.

\LEnt ‘Amawās II, \emph{47}.

\LEnt Āmid II, \emph{41}, 212.

\LEnt ‘Ammūriyah (Amorium) II, \emph{44} (and 217), 212.

\LEnt al-‘Amq II, \emph{35} and n.

\LEnt Āmul II, \emph{53}.

\LEnt ‘Amwās see ‘Amawās.

\LEnt Anafah II, 48 n. 221. Cf. \emph{al-Mashriq}, V, 1902, p. 109-111.

\LEnt Anastasiopolis (\emph{Dārā}) II, 42 n. 159; (\emph{ar-Ruṣāfah}) II, 45 n. 201.

\LEnt Anāwarzā II, 43 n. 179. Cf. F. X. Schaffner, \Nal{360}\emph{Cilicia}, Gotha 1903 (Ergänzungsheft 141 zu den Petermann’s Mitteilungen) p. 41-42; by the map attached to it, 35° 56′ $\tfrac{2}{3}$ E of Gr., 37° 16′ lat. N.

\LEnt Anazarba see ‘Ayn Zarbah.

\LEnt al-Andalus see Hispania.

\LEnt Andīǵān II, 36 n. 85.

\LEnt Anezān 172 n. 4.

\LEnt Anf al-ḥaǵar II, 48 n. 221.

\LEnt el-Anfeh II, 48 n. 221.

\LEnt Antiochia [Antioch] (\emph{Anṭākiyah}) XVII, XXXII; the observations made there and its longitude \emph{56}, \emph{57}; 67 n. 1, 172, 228 (long. after Hartmann), 231, 233, 316 n.; II, \emph{40} (and 216), 210 several times, 213. — See Ǵisr Anṭākiyah.

\LEnt Apamea ad Orontem [Apamea on the Orontes] see Fāmiyah; — ad Euphratem [on the Euphrates] see Bīreǵik.

\LEnt Apollinopolis parva [Little Apollinopolis] see Qūṣ.

\LEnt Āqā Muḥammad Khān II, 43 n. 172.

\LEnt al-‘Aqabah 17 n. 6. — See Aylah.

\LEnt al-‘Aqabah al-kabīrah (Catabathmus magnus) II, 38 n. 107.

\LEnt al-‘Āqūl II, \emph{47}. Cf. Streck, II 289-293.

\LEnt Arabia 170 (cf. al-Ḥiǵāz, Ḥimyar, ‘Omān, al-Yemen); II, 212; its cities II, 212-213, 214. — Arabia habitata [inhabited Arabia] (Petraea) II, \emph{35} n. 66 (and 215); (Felix) II, \emph{35} n. 75, 36 n. 92.

\LEnt Arabicus sinus [the Arabian Gulf] 17 n. 6.

\LEnt Arachosia see ar-Rukhkhaǵ.

\LEnt Aradus II, \emph{54}.

\LEnt Aral (lake) 172, 207 n. 2.

\LEnt Arām (?) (metropolis) II, \emph{49}.

\LEnt Araxes (river) II, 42 n. 165.

\LEnt Arbela II, 46 n. 203.

\LEnt Arḍ Arṭūzī II, 48 n. 222.

\LEnt Arethusa II, 39 n. 129.

\LEnt Arīa see Herāt.

\LEnt al-‘Āriḍ (region) II, 44 n. 192.

\LEnt Arīn (Arim, Arym) XXXV, 165.

\LEnt al-‘Arīsh \emph{19} twice (and II, VII); II, 45 n. 195.

\LEnt Armenia maior et minor [Greater and Lesser Armenia] II, \emph{34}, 212, 215 nr. 55. The cities of Armenia II, 214.

\LEnt Aromata emporium [the market of Aromata] see Madīnat aṭ-Ṭīb.

\LEnt ‘Arqah see ‘Irqah.

\LEnt Arra II, 40 n. 138.

\LEnt Arsamosata see Shimshāṭ.

\LEnt Arsūz II, 49 n. 225.

\LEnt Artaxata II, 42 n. 165.

\LEnt Arwād II, 54 n.

\LEnt Arzan II, \emph{41}. — Arzan ar-Rūm II, 41 n. 147.

\LEnt Arzila see Aṣīlā’.

\LEnt al-‘Āṣ (Orontes) II, 35 n. 63, 39 n. 129, 40 n. 132, 43 n. 180, 46 n. 204 and 206.

\LEnt Āsār-kiöy II, 44 n. 183.

\LEnt Ascalon see ‘Asqalān.

\LEnt Asdūd II, \emph{47} (and add. t. II), 211.

\LEnt Asiae provinciae et urbes [the provinces and cities of Asia] II, 211-12, 212-13, 214-15. — Asia maior [Greater Asia] (\emph{Asiyā al-kubrà}) \emph{19}. — Asia propria [Asia proper] II, \emph{34}, 212.

\LEnt Aṣīlā’ (Arzila) II, 220 twice.

\LEnt ‘Asīr (region) II, 51 n. 243, 52 n. 245.

\LEnt ‘Asqalān II, \emph{38} and 216, 39 n. 115, 47 n. 213.

\LEnt Assyria see Athūr. — The kings of Assyria, see the Index historicus.

\LEnt Asterābād 172 n. 4.

\LEnt Aṣwān (Assuan) see Suwān.

\LEnt Athenae [Athens] (\emph{Athīnas}) \emph{41}; « the city of the wise » II, \emph{48}, 212.

\LEnt Athūr (Assyria) II, \emph{2} (wrongly for Macedonia, cf. II, 191), \emph{35} (and 215).

\LEnt Aṭrābazundah see Trapezus.

\LEnt Aṭrābulus see Tripolis.

\LEnt Augusta Emerita see Māridah.

\LEnt Auxume (Kusūmī) II, \emph{47}.

\LEnt Avēra, Averia see Ḥuwwārīn.

\LEnt Awāl (island) II, 52 n. 246.

\LEnt Aylah \emph{17} and n. 6, \emph{18}, \emph{19}, 170 twice (and add. t. II).

\LEnt al-‘Ayn see Alqis.

\LEnt ‘Ayn Zarbah (Anazarba) II, \emph{43}; see Anāwarzā.

\LEnt ‘Ayntāb II, 40 n. 140.

\LEnt Azdūd see Asdūd.

\LEnt Azīn 165.

\LEnt Azotus see Asdūd.

\LEnt Baalbek see Ba‘labakk.

\LEnt al-Bāb, Bāb al-Abwāb see Portae Caucasicae.

\LEnt Bāb al-Mandab (strait) 177; II, 50 n. 234.

\LEnt Babylon Aegypti [Babylon in Egypt] II, 43 n. 178.

\LEnt Babylon Asiae [Babylon in Asia] (\emph{Bābil}) II, \emph{43} (and 216), 49 n. 229. — Babylonia (region) (\emph{Babilūnyā}, Balad Bābil) II, \emph{35}; cf. the Index historicus.

\LEnt Bactriana (region) see Balkh.

\LEnt \Nal{361}Bādis (Velez de la Gomera) II, XXIX n.

\LEnt Badajoz see Baṭalyūs.

\LEnt Baghdād VIII, IX, X, XVII, XVIII, 157 twice, 159, 160 several times, 211, 214, 316 n.; II, \emph{42} (and 216: baldach), 49 n. 229, \emph{67} (note 222), 210, 212, 213 twice, 262.

\LEnt Bahrām-ābād II, 53 n. 261.

\LEnt al-Baḥrayn (city and region) II, \emph{52} (and 217) and n. 254.

\LEnt Bakhtegān (lake) II, 53 n. 261.

\LEnt Bālā Ḥiṣār II, 44 n. 183.

\LEnt Bālā Murghāb II, XXVIII.

\LEnt Ba‘labakk II, \emph{40} (and 216).

\LEnt Balad II, \emph{42}. — The same as Sinǵār II, 42 n. 163.

\LEnt Balansiyah (Valencia) II, 219.

\LEnt Bālis II, \emph{41}; New Bālis ibid. n. 149.

\LEnt Balkh (region) (Bactriana) II, \emph{35} (and 215).

\LEnt Bamm II, 52 n. 255.

\LEnt Bāniyās of Palestine II, 38 n. 110; of Syria ibid.

\LEnt Barbalissus, Barbarissus see Bālis.

\LEnt Barbari [the Berbers] (\emph{al-Barbar}) \emph{17}, 170 (and II, XXII). — What Barbaria is in Ptolemy 168 n. 2. — See Sinus Barbaricus.

\LEnt Bardav see Bardha‘ah.

\LEnt Bardha‘ah II, \emph{42} (and 216), 212.

\LEnt Bardsīr II, 53 n. 261.

\LEnt Barsukhān 172 and n. 8.

\LEnt al-Baṣrah (Bassora) \emph{17} twice, 286; II, \emph{43} (and 216), 212; New al-Baṣrah II, 43 n. 174. — See Mare al-Baṣrah.

\LEnt Baṭalyūs (Badajoz) II, 220.

\LEnt \Gr{Βατάνη} XIII.

\LEnt Batharūn II, 48 n. 221.

\LEnt Batnae XIII.

\LEnt Baṭnān XIII-XIV.

\LEnt Battān (Bittān) X twice, XII-XIV.

\LEnt Baulē (river) II, 220 n.

\LEnt Bayt Ǵibrīn II, \emph{49}.

\LEnt Bayt al-Maqdis see Hierosolyma.

\LEnt Bazium promontorium [the promontory of Bazium] II, 37 n. 102.

\LEnt Benādir (region) II, 51 n.

\LEnt Benī Mnāṣer (tribe) II, XXX.

\LEnt Berda see Bardha‘ah.

\LEnt Beyrūt (Berytus) II, 46 n. 202, 48 n. 221, \emph{49} (and 217), 212.

\LEnt Beyt Ǵibrīl see Bayt Ǵibrīn.

\LEnt Biǵāyah (Bougie) II, 218 several times, 219, 222.

\LEnt Binkat II, 35 n. 80 (and emend. t. II, XXVIII).

\LEnt al-Bīrah, Bīreǵik \AR{بيرهجك} XIII; II, 46 n. 205 twice.

\LEnt al-Bīrūn see an-Nīrūn.

\LEnt Bīsheh (wādī) II, 51 n. 243.

\LEnt \Gr{Βιτάνη} XIII.

\LEnt Bithynia II, \emph{34}.

\LEnt Bogos (people) XV n. 5.

\LEnt Bougie see Biǵāyah.

\LEnt B.r.hūr (?) II, \emph{50} (and 217 nr. 236).

\LEnt Britannia [Britain] (\emph{Berṭāniyah}) \emph{17}, \emph{18} twice, 171 twice.

\LEnt Bulgari [the Bulgars] (\emph{Bulghār}), Muslims, 171 and n. 6; II, XXIII and n.

\LEnt Buraykah see Sherm Buraykah.

\LEnt Byblus see Ǵubayl.

\LEnt Byzantium see Constantinopolis.

\LEnt Caesarea ad Anazarbum [Caesarea at Anazarbus] II, 43 n. 179.

\LEnt Caesarea Panias (\emph{Qaysāriyā Afūmiyūs}) II, \emph{38}.

\LEnt Cairo see Kahira.

\LEnt Calatrava see Qal‘at Rabāḥ.

\LEnt Callaeci [the Galicians] see al-Ǵalāliqah.

\LEnt Callinicum XVI n. 3.

\LEnt Cambodge [Cambodia] 170 n. 8.

\LEnt Caparcotnei II, 38 n. 112.

\LEnt Cappadocia II, \emph{34}.

\LEnt Carchedon see Khalqīdūn.

\LEnt Caria II, \emph{34}.

\LEnt Carmania (\emph{Kirmān}) habitata et deserta [inhabited and desert Carmania] II, \emph{35} (and 215).

\LEnt Carrhae see Ḥarrān.

\LEnt Cartagena II, 219.

\LEnt Carthago [Carthage] see Khalqīdūn.

\LEnt Catabathmus magnus [the Great Catabathmus] (\emph{Qāṭābāthmūs al-kubrà}) II, \emph{38}, 210.

\LEnt Ceuta see Septa.

\LEnt Ceylon see Sarandīb.

\LEnt Chabora (city) II, 41 n. 151.

\LEnt Chalcedon of Bithynia II, 38 n. 105.

\LEnt Chalcis see Qinnasrīn.

\LEnt Chalybon see Ḥaleb.

\LEnt Chazari [the Khazars] 172 twice (and II, XXIII).

\LEnt Cherchel see Shershāl.

\LEnt Chersonesus Taurica see Taurica.

\LEnt Chersonesus Thracia [the Thracian Chersonese] (where \AR{اطربز مالياقية} is a corruption and dittography of \AR{طراقية} ?) II, \emph{33}.

\LEnt \Nal{362}Chorasmiae lacus [the lake of Chorasmia] (\emph{Khuwārizm}) 172.

\LEnt Cilicia II, \emph{34}.

\LEnt Clysma 17 n. 6. See al-Qolzum.

\LEnt Coelesyria II, \emph{35} (n. 63).

\LEnt Colchis II, \emph{34}.

\LEnt Constantinopolis [Constantinople] (\emph{al-Qusṭanṭīniyyah}) \emph{18}, \emph{19} three times, 67 n. 1, 172; II, \emph{33}, \emph{44}, 212, 217 nr. 182. — Amnis (i. e. fretus) Constantinopolitanus [the river, that is, the strait, of Constantinople] \emph{19} (l. 3-4, 17), 169, 172.

\LEnt Córdoba, Corduba (\emph{Qurṭubah}) II, 215, 219.

\LEnt Creta [Crete] (\emph{Aqrīṭish}, \emph{Qirīṭī}) (island), \emph{18}, 169, 171; II, \emph{34}.

\LEnt Ctesiphon (\emph{Qisṭifān}) see al-Mada’in.

\LEnt Cyprus (\emph{Qubrus}) (island) \emph{18}, 169, 171; II, \emph{33}, 39 n. 118, 215 n. 62.

\LEnt Cyrnus [Corsica] (\emph{Qurnus}) (island) \emph{18}, 169; II, 33.

\LEnt Cyrus, Cyrrhus (\emph{Qūros}) (city), see Qūrus.

\LEnt Dabīl II, \emph{42}, 212. Cf. also M. Ghazarian, \emph{Armenien unter der arabischen Herrschaft}, Marburg 1903, p. 71 (from Ztsch. f. armenische Philol., II. Bd.).

\LEnt Dacia II, \emph{33}.

\LEnt Dalmatia II, \emph{33} and n.

\LEnt Damascus (\emph{Dimashq}) 157, 160 twice, 211 three times, 214; II, \emph{35}, \emph{40} (and 216).

\LEnt Damietta see Dimyāṭ.

\LEnt Dānah II, 43 n. 180.

\LEnt Daqāsh (Deguèche) II, XXX n.

\LEnt Daqyūs see Daqāsh and Taqiyūs.

\LEnt Dārā, Daras II, \emph{42} (and 216).

\LEnt Dawīn see Dabīl.

\LEnt ad-Daybul II, \emph{44} (emend. II, XXVIII), 52 n. 248.

\LEnt Dayr al-‘Āqūl see al-‘Āqūl.

\LEnt Deguèche see Daqāsh.

\LEnt Demāwend see Donbāwend.

\LEnt Derbend 172; II, 34 n., 45 n.

\LEnt Dertosa see Ṭurṭūshah.

\LEnt ad-Dībaḥāt (islands) 170.

\LEnt Dībat al-mahal (islands) 170 n 7.

\LEnt Dimyāṭ (Damietta) II, \emph{43} (and 217).

\LEnt Diospolis magna [Great Diospolis] II, \emph{37}, 212.

\LEnt Dīwāniyyeh II, 49 n. 229.

\LEnt Diyālā (river) II, 45 n. 198.

\LEnt Diyārbekr II, 41 n. 145 and 147.

\LEnt Dīzak II, 53 n. 267.

\LEnt Dolūk (Doliche) II, \emph{40}.

\LEnt Donbāwend II, \emph{53} (and 218: denaonth).

\LEnt Donqolah II, \emph{53} (and 217: diola), 212 n.

\LEnt Drangiana see Siǵistān.

\LEnt Dshizak see Dīzak.

\LEnt Dubius II, 42 n. 165.

\LEnt Durbeta see Mayyāfāriqīn.

\LEnt Edessa see ar-Rohā’.

\LEnt Ēlath 17 n. 6.

\LEnt Elburz (mountain) II, 53 n. 258.

\LEnt Eleutheropolis II, 49 n. 228.

\LEnt Emessa (\emph{Ḥimṣ}) II, 39 n. 128.

\LEnt Emmaus see ‘Amawās.

\LEnt el-Enfeh see el-Anfeh.

\LEnt Epiphania (\emph{Ḥamāh}) II, 39.

\LEnt Epirus II, \emph{34}.

\LEnt Ereglī II, 48 n. 218.

\LEnt Erẓerūm II, 41 n. 147.

\LEnt Eskī Ḥaleb II, 40 n. 137.

\LEnt Ẹskī Ḥiṣār II, 39 n. 116.

\LEnt Eskī Mōṣul II, 42 n. 161.

\LEnt Euboea II, \emph{34}.

\LEnt Eumara II, 47 n. 208.

\LEnt Europa [Europe] (\emph{Ewrūfī}) \emph{19}.

\LEnt Evarias, Evarius see Ḥuwwārīn.

\LEnt Eylīǵah II, 43 n. 180.

\LEnt Fāmiyah II, \emph{40}.

\LEnt al-Faramā II, \emph{45} (and 217), 47 n. 212.

\LEnt Farghānah (region) (wrongly for the Paropanisadae) II, \emph{36} (and 216), 212.

\LEnt Fāris (Persis) 170; II, \emph{35} (and 215). — See Sinus Persicus.

\LEnt Fās (Fez) II, 202 n., 219.

\LEnt Fāw (Faọ) II, 53 n. 268.

\LEnt Fergana see Farghānah.

\LEnt Fez see Fās.

\LEnt Figīg II, 202 twice.

\LEnt Filasṭīn (city) II, \emph{38} (and 216); the region see Palaestina.

\LEnt Franci [the Franks] (\emph{Faranǵah}) 172.

\LEnt Fretus [the strait] see Constantinopolis.

\LEnt al-Fusṭāṭ II, XXII, \emph{43} (and 217).

\LEnt Gabala of Coelesyria see Ǵabalah. — Gabala of Phoenicia see Ǵubayl.

\LEnt \Nal{363}Ǵabalah II, \emph{49}.

\LEnt Gadira (\emph{Ghadīrah}) \emph{18} twice, 171.

\LEnt al-Ǵalāliqah (Callaeci) 171 (and II, XXII).

\LEnt Galatia II, \emph{34}, 210, 212.

\LEnt Galicia 171 n. 4.

\LEnt Gallaeci see al-Ǵalāliqah.

\LEnt Gallia [Gaul] Aquitania, Belgica, Lugdunensis, Narbonensis II, \emph{33}, 210.

\LEnt Ganǵah (Jelisavetpol) II, 42 n. 167.

\LEnt Ganges (\emph{Ghanǵis}) (river) II, \emph{36}, 210 three times.

\LEnt al-Ǵār II, \emph{52} (and 217: Aliar), 212.

\LEnt Ǵāwa (island) 170 n. 6.

\LEnt Gaugamela see Ǵawmal.

\LEnt Ǵawmal II, \emph{46} (?) and n. 203.

\LEnt Ǵaww (region) II, 44 n. 192.

\LEnt Ǵayyān see Jaen.

\LEnt al-Ǵazā’ir al-Khālidāt see Insulae Aeternae.

\LEnt al-Ǵazīrah al-Khaḍrā’ (Algeciras) II, 220.

\LEnt Ǵebēl see Ǵubayl.

\LEnt Ǵebleh see Ǵabalah.

\LEnt Ǵennē II, 220 n.

\LEnt Germania (\emph{Ǵehrmāniyā}) maior [Greater Germany] II, \emph{33}, 210 three times, 211.

\LEnt Ǵez (or Gez) 172 n. 4.

\LEnt Ghānah II, 220 and n.

\LEnt Gharnāṭah II, 219.

\LEnt al-Ghawr (al-Ghōr) (region) II, \emph{35} nr. 64.

\LEnt Ghāzir (river) II, 46 n.

\LEnt Ghazzah II, 49 n. 228.

\LEnt al-Ghōr see al-Ghawr.

\LEnt Giaffa see Yāfā.

\LEnt Giava (island) 170 n. 6.

\LEnt Ǵīḥān (river) (Pyramus) II, 39 n. 121, 43 n. 179.

\LEnt Ǵindāros (Ǵindarīs) II, \emph{48}.

\LEnt Gira (metropolis) II, \emph{37}.

\LEnt Ǵīruft II, \emph{52}, 53 n. 261, 195.

\LEnt al-Ǵisr, Ǵisr Anṭākiyah II, \emph{43}.

\LEnt Ǵisr al-ḥadīd II, 43 n. 180.

\LEnt Gök-ṣū (Singas) (river) II, 46 n. 204, 47 n. 214, 49 n.

\LEnt Gokča (lake) II, 42 n. 165.

\LEnt Ǵōmal see Ǵawmal.

\LEnt Ǵorash II, \emph{51}, 52 n. 244 and 245.

\LEnt Ǵorǵān (Hyrcania) (region) II, \emph{35} (and 215). — The city 172 n. 4. — See Mare Ǵorǵān.

\LEnt Ǵorzān II, \emph{44}, 212.

\LEnt Gözeneh II, 47 n. 214.

\LEnt Grenada see Gharnāṭah.

\LEnt Ǵubayl II, \emph{46}, 48 n. 221 twice.

\LEnt Gümüsh-tepeh 172 n. 4.

\LEnt Ǵundīsābūr 211.

\LEnt Gurgān (river) 172 n. 4.

\LEnt al-Ḥaḍr XVIII-XIX.

\LEnt Ḥaḍramūt (region) II, 36 n. 92, 37 n. 97; sometimes counted as a part of al-Yemen II, 51 n. 2. Its capital city (Shibām) II, \emph{50} (and 217).

\LEnt Hadriaticum see Sinus Adrias.

\LEnt Haǵar II, \emph{52} (and 217).

\LEnt Ḥaleb (Aleppo, Chalybon) II, \emph{35} nr. 63, \emph{40} (and 216), 43 n. 180, 46 n. 204 several times, 48 n. 220.

\LEnt Hamadhān II, \emph{47} (and 217).

\LEnt Ḥamāh II, \emph{39} (and 216), 46 n. 206, 47 n. 207.

\LEnt al-Ḥāmmah (in Bilād al-Ǵerīd, near Tūzar) II, XXX n.

\LEnt al-Ḥammām II, 49 n. 229.

\LEnt Ḥamzah Ḥāǵī II, 44 n. 183.

\LEnt Hara II, 216 nr. 102.

\LEnt Hārhāz (river) II, 53 n. 263.

\LEnt Ḥarrān VIII, IX, X, XII, XIII, XIV-XV, XVII, 320; II, \emph{41} (and 216), 210, 212; the tables of the ascensions and of the seasonal hours for Ḥarrān II, \emph{67} (note 222). — On the ancient history of the city see also A. Mez, \emph{Gesch der Stadt Harrân in Mesopotamien bis zum Einfall der Araber}, Strassburg 1892 (66 pp.).

\LEnt al-Ḥasā’ see al-Aḥsā’.

\LEnt Hatra see al-Ḥaḍr.

\LEnt Ḥawwārīn see Ḥuwwārīn.

\LEnt Ḥaydarābād (in the province of Sindh) II, XXIX.

\LEnt Heliopolis see Ba‘labakk.

\LEnt Heraclea on the Propontis (?) II, \emph{48} and n.

\LEnt Herāt (region) (Arīa) II, \emph{36}, \emph{50}, 212. The city II, \emph{44} (and 217), 212.

\LEnt Herculis vadus [the ford of Hercules] (\emph{ma‘barat Hiraqlas}) 171 (cf. 174 n. 7 and 175 n. 11), 173.

\LEnt Hergān Qal‘eh II, 44 n. 183.

\LEnt Herī-rūd (river) II, 54 n.

\LEnt Hibernia Britannica [Ireland] II, \emph{33} nr. 1.

\LEnt Hierapolis see Manbiǵ.

\LEnt Hierosolyma [Jerusalem] (\emph{Bayt al-Maqdis}) II, \emph{1}, \emph{54} (and 218), 39 n. 115 twice, 47 n. 211, 49 n. 228.

\LEnt \Nal{364}al-Ḥiǵāz (region) \emph{18}, 170; II, \emph{35}; its southern boundary II, 50 n. 243.

\LEnt Himaus (mountain) II, \emph{36}.

\LEnt Ḥimṣ (Emessa) II, \emph{39} (and 216), 47 n. 208, 49 n. 226.

\LEnt Ḥimyar (Homeritae) (people) II, \emph{36} (and 216), 37 n. 97, 212.

\LEnt al-Hind (India) see India.

\LEnt Ḥiṣn Ziyād II, 41 n.

\LEnt Hispania [Spain] (\emph{al-Andalus}) \emph{18} three times, 171 three times (and vol. II, XXII), 172; II, \emph{33} nr. 3-5. Its cities, in a spurious passage, II, 218-220.

\LEnt Hispania [Spain] (\emph{Sfāniyā}) Baetica, Lusitania, Tarraconensis II, \emph{33}. — Espanna II, 215.

\LEnt Hīt II, \emph{54}, 212.

\LEnt Homeritae see Ḥimyar.

\LEnt Ḥomṣ see Ḥimṣ.

\LEnt Ho-nan-fu II, XXIII.

\LEnt Ḥulwān II, \emph{45} (and 217), 212.

\LEnt Ḥuwwārīn II, \emph{47}, 211.

\LEnt Hyrcania see Ǵorǵān (region), and II, 36 n. 83.

\LEnt Jaen (\emph{Ǵayyān}) II, 220.

\LEnt Iarzitha (?) II, \emph{37} n. 96.

\LEnt Iaxartes see Sīr-daryā.

\LEnt Iathrippa (\emph{Yathrib}) II, 38 n. 104.

\LEnt Iazygi Metanastae II, \emph{33}, 210, 211.

\LEnt Iberia II, \emph{34}.

\LEnt Ibernia see Hibernia.

\LEnt Jelisavetpol II, 42 n. 167.

\LEnt Ierusalem see Hierosolyma.

\LEnt Ifrīqiyyah see Africa.

\LEnt Ilči II, XXVIII.

\LEnt Illyria Liburnia II, \emph{33}.

\LEnt Imaus (mountain) II, \emph{36}.

\LEnt Insula [island], see Britannia, Creta, Cyprus, Cyrnus, Dībaḥāt, Dībat al-mahal, Gadira, Giava, Kalah, Laccadivae, Maldivae, al-Maṣīrah, Menuthiadis, Owāl, Qumayr, Rhodus, Samus, Sarbozah (Sarīrah), Sardinia, Sarandīb, Serapidis, Sicilia, Sumatra, Taprobana, Thule, az-Zābiǵ.

\LEnt Insula aequatoris [the island of the equator] (\emph{ǵazīrat istiwā’ al-layl wa ’n-nahār}) \emph{17} (l. 16-20, 27) and note 165.

\LEnt Insulae Aeternae [the Eternal Islands] (\emph{ǵazā’ir al-khālidāt}) or Beatorum [of the Blessed] (\emph{ǵazā’ir as-su‘adā’}) \emph{17} (l. 7, 10, 19, n. 2), \emph{18} (and II, VII), \emph{19} (last l.), \emph{20}, 171. Their meridian II, 213 several times.

\LEnt Insulae Fortunatae [the Fortunate Islands] see Insulae Aeternae.

\LEnt Insulae maris Ǵorǵān [the islands of the sea of Ǵorǵān] (the Caspian) \emph{19}, 169, 172.

\LEnt Insulae Oceani Indiani [the islands of the Indian Ocean] around Taprobana \emph{18}, 169, 170 (and II, XXIII).

\LEnt Iordanus [the Jordan] (river) II, 35 n. 64, 38 n. 110.

\LEnt Irbil II, \emph{46} (?) and n. 203.

\LEnt ‘Irqah (‘Arqah) II, \emph{39} (and 216: Tarcha).

\LEnt Iṣfahān (region) (Parthia) II, \emph{35} (and 215).

\LEnt Ishbīliyah (Sevilla) II, 219.

\LEnt Is‘ird (S‘ört) II, 41 n. 147.

\LEnt al-Iskandariyyah see Alexandria Aegypti.

\LEnt al-Iskandarūnah (Alessandretta) II, \emph{48} (and 217 nr. 219), 49 n. 225.

\LEnt Īssik-kūl (lake) 172 and n. 8.

\LEnt Italia [Italy] II, \emph{33}, 215 (nr. 17).

\LEnt Itil (river) 172.

\LEnt Iudaeorum regio [the land of the Jews] (\emph{bilād al-Yahūd}) II, \emph{35}; see Palaestina.

\LEnt Ka‘bah II, 38 n.

\LEnt Kābul II, 36 n. 85, \emph{53} (and 217).

\LEnt Kafar Tūthā II, \emph{42} (and 216).

\LEnt Kafr Tūt see Kafar Tūthā.

\LEnt Kahira (Cairo, \emph{Miṣr al-Qāhirah}) 160; II, 43 n. 178. — Kahira vetus [Old Cairo] (\emph{Miṣr al-‘Atīqah}, \emph{Fusṭāṭ}) II, 43 n. 178 (and II, XXII).

\LEnt Kalah (island) 170 (and II, XXIII).

\LEnt Kalneh II, 41 n. 151.

\LEnt Karāčī (Kurrachee) II, 44 n. 189 (and add. t. II, XXVIII).

\LEnt Karhni-čur (river) II, 42 n. 165.

\LEnt Kārūn (river) II, 35 n. 70.

\LEnt Kāshghar II, XXVIII.

\LEnt Kēdā (Quedah) 170 n. 9.

\LEnt Khābūr (river) II, 41 n. 151.

\LEnt Khalīl-rūd (river) II, 52 n. 255.

\LEnt Khalqīdun (Carchedon, Carthago) II, \emph{38}.

\LEnt Khalqīdhūn (Chalcedon) of Bithynia II, 38 n. 105.

\LEnt Kharāb-i-shehr 172 n. 4.

\LEnt Kharpūt II, 41 n.

\LEnt Khartbirt II, 41 n.

\LEnt Kharzān (a corruption of Ǵorzān) II, 44 n. 187.

\LEnt Khawwārīn see Ḥuwwārīn.

\LEnt Khāzir (river) II, 46 n.

\LEnt \Nal{365}Khazrān (corruptela ex Ǵorzān) II, 44 n. 187.

\LEnt Khilāṭ II, 41 n. 147, \emph{42} (and 216: hylach).

\LEnt Khmēr (region) 170 n. 8.

\LEnt Khōqand II, 36 n. 85.

\LEnt Khōr el-belīd II, 51 n. 241.

\LEnt Khorāsān (region) II, 53 n. 269.

\LEnt Khotan II, XXVIII.

\LEnt Khōy see Khuwayy.

\LEnt Khuwārizm (region) 172; what it is 207 n. 2; the calendar of its inhabitants 207. See Chorasmia.

\LEnt Khuwayy (Khōy) II, \emph{53}.

\LEnt Khūzistān (region) II, 35 n. 70 (the etymology of the name).

\LEnt Kilīs or Killiz II, 46 n. 204.

\LEnt Kirīnd II, 45 n. 198.

\LEnt Kirmān (Carmania), inhabited and desert, II, \emph{35} (and 215), 52 n. 255, 53 n. 260 and 261.

\LEnt al-Kūfah II, \emph{42} (and 216), 43 n. 176, 49 n. 229, 212.

\LEnt Kūh-i-Pāriz (mountain) II, 53 n. 261.

\LEnt al-Kūl, a corruption of al-Kurk.

\LEnt al-Kurk (people) II, 51 n. 239 (add. II, XXIX). — It is mentioned in the 1st clime by Abū Naṣr al-Ḥasan b. ‘Alī al-Qummī (in Lelewel I, 161); \RtoL{\Wd{HE}{אלכירך}} in the \emph{Semita Fidei} written in the year 1362 by Me’īr al-Dabī has-Sephardī (see Lelewel, Atlas, p. 14).

\LEnt Kurr (river) II, 42 n. 167, 44 n. 187.

\LEnt Kurrachee see Karāčī.

\LEnt Kūsh (Aethiopia) above Egypt, inner Kūsh II, \emph{34}, \emph{47}, 211, 215 (cuç).

\LEnt Kuss see Alqis.

\LEnt Kusūmī see Auxume.

\LEnt Kūt al-Amārah II, 43 n. 176.

\LEnt Kutneh II, 51 n. 243.

\LEnt Laccadivae [the Laccadives] (islands) 170 n. 7.

\LEnt Lacus Chorasmiae seu Aral [the lake of Chorasmia, or Aral] 172.

\LEnt Lacus Īssik-kūl [Lake Īssik-kūl] 172.

\LEnt Lacus Tiberiadis [the Lake of Tiberias] 172.

\LEnt Lādhiqah see Lāziqah.

\LEnt Lādhiqiyyā of Phrygia see Laodicea Phrygiae.

\LEnt al-Lādhiqiyyah see Laodicea Syriae.

\LEnt Lāhurī II, XXVIII.

\LEnt al-Lān see Alani.

\LEnt Laṅkā (island) 165.

\LEnt Laodicea Phrygiae [Laodicea in Phrygia] (sic, Lādhiqiyyā) II, \emph{39}.

\LEnt Laodicea Syriae [Laodicea in Syria] (al-Lādhiqiyyah) II, \emph{39} (and 216), 54 n.

\LEnt Lār (river) II, 53 n. 263.

\LEnt Lārī-bandar II, XXVIII.

\LEnt Larissa of Coelesyria see Shayzar.

\LEnt Lathrippa see Iathrippa.

\LEnt Lāziqah or al-Lādhiqah \emph{18} (and n. 11), 172.

\LEnt Lebdah II, XXIX, 38 n. 106.

\LEnt Leptis magna (\emph{Lehfṭis al-kubrà}) II, \emph{38}, 211; see Lebdah.

\LEnt Liburnia see Illyria.

\LEnt Libya (\emph{Lūbiyā}) \emph{19}; Libya (\emph{Lībuwāy}) and inner Libya II, \emph{34}.

\LEnt Lindus on Rhodes II, 39 n. 117.

\LEnt \Gr{Λίϑινος πύργος} II, 35 n. 80 (emend. t. II, XXVIII).

\LEnt Lo-yang II, XXVIII.

\LEnt Lycia II, \emph{34}.

\LEnt Ma‘arrat an-Nu‘mān II, \emph{40} (and 216: Magarat anaomen), 47 n. 207.

\LEnt Macedonia II, \emph{34}.

\LEnt Machlinium (Malines) 308 n. 5.

\LEnt Macoraba see Mekkah.

\LEnt al-Madā’in (Ctesiphon, Qisṭifān) II, \emph{45} (and add. XXVIII), 47 n. 209. Cf. Streck, II, 246-279.

\LEnt Madīnat al-Abwāb (Albaniae Portae, Derbend) see Porta.

\LEnt Madīnat Sālim (Medinaceli) II, 220 twice.

\LEnt Madīnat aṭ-Ṭīb II, \emph{50} (and 217 nr. 238), 212 n.

\LEnt Maeotis (\emph{Māyuṭis}) palus [the Maeotic marsh] \emph{19} three times, 169, 172.

\LEnt al-Maghrib (Mauritania) 172 (and II, XXII). Its cities, in a spurious passage, II, 218-220.

\LEnt Māh (= Māda, Media) II, 193.

\LEnt Mahrah (city) II, \emph{51} (and 217); the region II, 51 n. 244.

\LEnt al-Makhā (Mokha) II, 50 n. 235.

\LEnt Makrān see Mukrān.

\LEnt Malacca 170 n. 9.

\LEnt Málaga (\emph{Mālaqah}) II, 219 and n.

\LEnt Malaṭyah II, \emph{40} (and 216), 47 n. 214 twice.

\LEnt Maldivae [the Maldives] (islands) 170 n. 7.

\LEnt Malines see Machlinium.

\LEnt Manbiǵ II, \emph{41}.

\LEnt al-Mand see al-Mayd.

\LEnt Mandaei XV.

\LEnt Mandingo (people) II, 220 n.

\LEnt \Nal{366}al-Manfūḥah II, 44 n. 192.

\LEnt Mārā II, \emph{50} (and 217 nr. 235).

\LEnt Maracanda see Samarqand.

\LEnt Marāghah X n. 5, 160, 161 n. 4, 272, 293; its observatory II, XIV n. 2.

\LEnt Marasdu II, 52 n. 244.

\LEnt Mar‘ash II, 47 n. 214.

\LEnt Mārdīn see Māridīn.

\LEnt Mare Ābaskūn [the Sea of Ābaskūn] 172 twice (and II, XXIII).

\LEnt Mare Aegypti [the Sea of Egypt] see Mare Romanorum.

\LEnt Mare al-Baṣrah [the Sea of al-Baṣrah] \emph{17}, 168, 170, 176 n. 3.

\LEnt Mare Chazarorum [the Sea of the Khazars] (\emph{al-Khazar}, the Caspian) 172 (and II, XXIII).

\LEnt Mare Circumdans [the Surrounding Sea] (\emph{al-baḥr al-muḥīṭ}) see Oceanus occidentalis (cf. \emph{18} l. 9).

\LEnt Mare Ǵī’ān [the Sea of Ǵī’ān] (the Caspian) II, XXIII.

\LEnt Mare Ǵorǵān seu Portae [the Sea of Ǵorǵān or of the Gate] (the Caspian) \emph{19}, 169, 170, 172 (and II, XXIII).

\LEnt Mare Indorum vel Indorum Sinarumque [the Sea of the Indians, or of the Indians and the Chinese] \emph{17}, \emph{18}, \emph{19}, 168 (and II, XXII, XXIII), 169, 170 twice, 171, 173. Wrongly made up by Reinaud and Lelewel 167.

\LEnt Mare Magnum [the Great Sea] (\emph{al-baḥr al-akbar}, the Mediterranean) \emph{19}.

\LEnt Mare Mediterraneum [the Mediterranean] see Mare Magnum and Mare Romanorum.

\LEnt Mare Occidentis [the Sea of the West] (\emph{baḥr al-Maghrib}) 169, 171 several times; see Oceanus Occidentalis.

\LEnt Mare Ponticum [the Pontic Sea] (\emph{baḥr Bunṭus}) \emph{18}, \emph{19} three times, 169, 170, 172.

\LEnt Mare Portae [Caucasicae], the Sea of the [Caucasian] Gate, see Mare Ǵorǵān.

\LEnt Mare Prasodes 18 n. 2, 175.

\LEnt Mare al-Qolzum [the Sea of al-Qolzum] (Sinus Arabicus) \emph{17}, 168, 170, 173, 175, 177 (and add. t. II, XXIII twice, XXIV).

\LEnt Mare Romanorum [the Sea of the Romans] (and of Egypt and of Syria) \emph{18} three times, \emph{19} four times, 168 (and II, XXII), 169, 171, 172, 173. Its length corrected by the Arabs II, 213.

\LEnt Mare Rubrum [the Red Sea] of our time (the \emph{al-Qolzum} of the Arabs, Sinus Arabicus) 17 n. 6, 176 (and add. t. II, XXIII–XXIV), 177; in Jacob of Edessa 177.

\LEnt Mare Sinarum [the Sea of the Chinese] (\emph{aṣ-Ṣīn}) see Mare Indorum.

\LEnt Mare Syriae [the Sea of Syria] see Mare Romanorum.

\LEnt Mare Trapezuntis [the Sea of Trebizond] (\emph{Ṭarābazand}, \emph{Ṭarābazūn}) 172 (and II, XXIII).

\LEnt Mare Ultimum [the Last Sea] (\emph{al-akhīr} for the \emph{al-akhḍar}, « Green », of the others) 176 (and add. t. II, XXIII-XXIV).

\LEnt Mare Varengorum [the Sea of the Varangians] (\emph{baḥr Warank}) 171 and n. 1, 172 (and add. t. II, XXIII and n.).

\LEnt Mare Viride [the Green Sea] (\emph{al-baḥr al-akhḍar}) \emph{17} (note 175-177 and add. t. II, XXIII-XXIV), 170.

\LEnt Mare Viride [the Green Sea] (the Atlantic Ocean) \emph{19} twice and n. 4, 176 (and II, XXIII).

\LEnt Mare Viride [the Green Sea] (the Mediterranean) 176, 177.

\LEnt Mare [sea] see Sinus.

\LEnt Marghīlān (Marghīnān) II, 36 n. 85.

\LEnt Margiana (region) see Marw ar-rūdh.

\LEnt Mariame see Ma‘arrat an-Nu‘mān.

\LEnt Mārib II, 51 n. 242.

\LEnt Māridah (Mérida) II, 220 twice.

\LEnt Māridīn (Mārdīn) LXI n.; II, \emph{42} (and 216: maraditzh).

\LEnt al-Mariyyah (Almeria) II, 219 and n., 222.

\LEnt Marmarica (region) II, \emph{34}, 38 n. 107.

\LEnt Marocco (city) see Marrākush.

\LEnt Marrākush II, 218.

\LEnt Marsowà II, 40 n. 139.

\LEnt Marsyas (river) II, 46 n. 204.

\LEnt Marūčaq or Marw-čūq II, 35 n. 77 (and emend. II, XXVIII).

\LEnt Marw ar-rūdh (region) (Margiana) II, \emph{35}; the city II, 35 n. 77 (and add. t. II, XXVIII).

\LEnt Marw ash-shāhiǵān (Merv) II, 35 n. 77.

\LEnt Mashhad ‘Alī II, 42 n. 170.

\LEnt al-Masīlah (Msila) II, 218 n.

\LEnt al Maṣīrah (Massera, Mossera) (island) II, 37 n. 98.

\LEnt al-Maṣṣīṣah II, \emph{39} (and 216).

\LEnt al-Maṭkh II, 40 n. 137 (where al-Matkh is misprinted).

\LEnt Mauritania Tingitana and Caesarensis II, \emph{34}, 210, 211.

\LEnt al-Mawṣil (Mossul) II, \emph{35}, \emph{42} (and 216).

\LEnt Mawza‘ II, 50 n. 235.

\LEnt Mawzan see Tell Mawzan.

\LEnt al-Mayd (island) II, \emph{51}, 212 n. See al-Kurk.

\LEnt Mayyāfāriqīn II, \emph{41}.

\LEnt Māzanderān (region) II, 36 n. 83, 53 n. 258 and 263.

\LEnt Media see Ādharbayǵān; besides, II, 36 n. 83, 193. The kings of the Medes, see the Index historicus.

\LEnt al-Medīnah (Medina) see Yathrib.

\LEnt \Nal{367}Medinaceli see Madīnat Sālim.

\LEnt Mekkah \emph{4}; its azimuth or direction \emph{136} three times, \emph{137} several times, \emph{138} twice (note 318-319 with emend. II, XXVII); II, \emph{4}, \emph{37} (and 216), \emph{52}, 199, 210, 212, 213 twice; the table of the ascensions and of the seasonal hours in that city II. \emph{67} (note 222); its old calendar II, 200.

\LEnt Melitene see Malaṭyah.

\LEnt Memphis II, 43 n. 1.

\LEnt Menuthiadis (insula) [the island of Menuthias] 18 n. 2, 175.

\LEnt Menzaleh (marsh) II, 45 n. 194.

\LEnt Mérida see Māridah.

\LEnt Meroe II, 212.

\LEnt Merw see Marw ash-shāhiǵān.

\LEnt Merzīfān-ṣū (river) II, 46 n. 204.

\LEnt Meshhed II, 53 n. 263. See Mashhad ‘Alī.

\LEnt Mesopotamia, left out in the tables, II, 212.

\LEnt Mirbāṭ II, 51 n. 241.

\LEnt Miṣr see Aegyptus and Kahira.

\LEnt Missīs II, 39 n. 121.

\LEnt al-M.‘.là II, \emph{51}.

\LEnt Moesia superior et inferior [Upper and Lower Moesia] II, \emph{33}, 210 twice, 211.

\LEnt Mokha see al-Makhā.

\LEnt Mokrān see Mukrān.

\LEnt Mopsuestia see al-Maṣṣīṣah.

\LEnt Mossul see al-Mawṣil.

\LEnt Msila see al-Masīlah.

\LEnt M.ṣ.rah (?) II, \emph{52}.

\LEnt Mu‘allā (?) see al-M.‘.là.

\LEnt al-Muḥammadiyyah II, \emph{53} (and 217).

\LEnt Mukrān (region) 170; II, 53 n. 259.

\LEnt Murād-ṣū (river) II, 41 n.

\LEnt Murgh-āb (river) II, 35 n. 77 (and II, XXVIII).

\LEnt Murcia (Mursiyah, Tudmīr) II, 219 twice, 220.

\LEnt Mūsī (river) 170 n. 10.

\LEnt Muza (market) (Mūza‘) II, 50 n. 235.

\LEnt Nābulus (Naplusa) II, 39 n. 114.

\LEnt Nāmanǵān II, 36 n. 85.

\LEnt Naqb al-haǵar (\AR{الهجر}, not al-ḥaǵar, as our scholars very often write) II, 37 n. 97.

\LEnt Narbonensis terra [the land of Narbonne] (\emph{arḍ Narbūnah}) \emph{18}, 171. See Sinus Narbonensis. — Gallia Narbonensis (\emph{Ghāliyā Narbūnīsiyā}) II, \emph{33}.

\LEnt Naṣībīn (Nisibis of Mesopotamia) II, \emph{42}.

\LEnt Navaris II, 50 n. 233.

\LEnt Nayrīz see Nīrīz.

\LEnt an-Nayrûn see an-Nīrūn.

\LEnt Neǵef II, 42 n. 170.

\LEnt Nērūn-kōt II, XXIX.

\LEnt Nicephorium XVI n. 3; see ar-Raqqah.

\LEnt Niger (river) II, 220 n. twice.

\LEnt Nigira II, \emph{37}, 210 three times.

\LEnt Nigritia [the land of the Blacks] (\emph{arḍ as-Sūdān}) 171 (and II, XXII); II, 220 n.

\LEnt Ninive [Nineveh] (\emph{Nīnawà}) II, \emph{43} (and 216).

\LEnt Nīrīz (lake) II, 53 n. 261.

\LEnt an-Nīrūn II, \emph{52} (and emend. II, XXIX), 217 (albayroz).

\LEnt Nīshāpūr II, 54 n.

\LEnt Nisibis Ariae [Nisibis in Aria] (\emph{Niṣībis}; but the letter ṣ for \Gr{σ} is suspect, and for that reason I think that the \AR{بصيلس} of the manuscript is corrupted from \AR{نصيبين} \emph{Naṣībīn}) II, \emph{50}, 212.

\LEnt Nisibis Mesopotamiae [Nisibis in Mesopotamia] see Naṣībīn.

\LEnt Noricum (region) II, \emph{33}.

\LEnt an-Nūbah (Nubia) (people) II, \emph{53}.

\LEnt Numidia (region) II, \emph{34}, 212.

\LEnt Nūshaǵān (a false but common reading for Barsukhān) 172 n. 8.

\LEnt Oasis maior [the Great Oasis] II, \emph{38}, 212.

\LEnt Oasis minor [the Little Oasis] II, \emph{37}, 212.

\LEnt Oceanus Atlanticus [the Atlantic Ocean] see Mare circumdans; sometimes called Mare Viride \emph{19} twice (and n. 4), 176 (and emend. t. II, XXIII).

\LEnt Oceanus Indicus [the Indian Ocean] see Mare Indorum; sometimes called Mare Viride 176.

\LEnt Oceanus Occidentalis [the Western Ocean] (\emph{Ūqiyānos al-gharbī}) \emph{17} three times, \emph{18} four times, \emph{19} l. 11 and 35, 171, 173. The same as Mare circumdans. Called Mare Occidentis (\emph{baḥr al-Maghrib}) 169, 171 several times.

\LEnt Ocelis (?) see Alqis.

\LEnt ‘Omān (region) 170; the city (Omanum emporium) II, \emph{52} (and 217).

\LEnt Orontes (river) (\emph{Nahr al-‘Āṣ}) II, 35 n. 63, 39 n. 129, 40 n. 132, 43 n. 180, 46 n. 204 and 206.

\LEnt Orthosia (\emph{Orthūsiyyah}) II, \emph{48} (and 217).

\LEnt Osrhoëne (region) XIII.

\LEnt Osrūshanah (region) II, \emph{53} (and 218: çusia).

\LEnt Ossethi [the Ossetes] (people) 172 n. 6.

\LEnt Oswān see Suwān.

\LEnt \Nal{368}Owāl insula II, 52 n. 246.

\LEnt Ozene 165.

\LEnt Palaestina [Palestine] (\emph{Filasṭīn}) (region) 172; II, \emph{35}, 38 n. 111, 214. The city (Caesarea Stratonis) II, \emph{38} (and 216).

\LEnt Palembang 170 n. 10.

\LEnt Palmyra see Tadmur.

\LEnt Pālū II, 41 n.

\LEnt Pamphylia (region) II, \emph{34}.

\LEnt Panǵdeh II, 35 n. 77.

\LEnt Pannonia superior et inferior [Upper and Lower Pannonia] II, \emph{33}.

\LEnt Panopolis see Akhmīm.

\LEnt Paphlagonia II, \emph{34}, 210, 212.

\LEnt Paropanisadae (region) (wrongly taken for Farghānah) II, 36 n., 212.

\LEnt Parta see Bardha‘ah.

\LEnt Parthia see Iṣfahān (region).

\LEnt Peloponnesus II, \emph{34}.

\LEnt Pelusium II, 45 n. 195.

\LEnt Pentapolis II, \emph{34}.

\LEnt Persis see Fāris, Sinus Persicus. Cf. the Index historicus.

\LEnt Pessinus II, 44 n. 183.

\LEnt Phoenicia (region) II, 258; see Syria Phoenicia.

\LEnt Phrygia (region) II, \emph{34}, \emph{39} nr. 116, 210, 212.

\LEnt Pisarak 172 n. 4.

\LEnt Pittī (a mouth of the Indus) II, XXVIII.

\LEnt Pontus see Mare Ponticum.

\LEnt Portae Albaniae seu Caucasicae [the Gates of Albania, or the Caucasian Gates] (\emph{al-Bāb}, \emph{Bâb al-abwāb}, \emph{Madīnat al-Abwāb}) \emph{19}, 172 (and II, XXIII); II, \emph{34} nr. 60, \emph{45} (217: çipdat de las puertas), 212. See Mare Portae.

\LEnt Prasodes mare [the Prasodes sea] 18 n. 2, 175.

\LEnt Ptolemais see ‘Akkā.

\LEnt Pyramus (river) (\emph{Ǵīḥān}) II, 39 n. 121, 43 n. 179.

\LEnt al-Qal‘ah (Qūros) II, 40 n. 139.

\LEnt Qal‘at Bālis II, 41 n. 149.

\LEnt Qal‘at Banī Ḥammād II, 218 and n. 2 (add. XXX), 219.

\LEnt Qal‘at al-Maḍīq (Apamea) II, 40 n. 132.

\LEnt Qal‘at Rabāḥ (Calatrava) II, 220 twice.

\LEnt Qal‘at ar-Rūm II, 46 n. 204.

\LEnt Qal‘at Sēǵar see Sayǵar.

\LEnt Qālīqalā II, 41 n. 147.

\LEnt Qārā II, 47 n. 208, \emph{49}.

\LEnt Qarā-ṣū (river) II, 35 n. 63.

\LEnt Qarṭāǵannah of Spain see Cartagena.

\LEnt Qaṣr al-ǵiṣṣ VIII, IX, X, XVIII. Cf. Streck II, 211.

\LEnt Qaṣr al-ḥaḍr (a corruption of Qaṣr al-ǵiṣṣ) IX n. 8, X n. 3, XVIII.

\LEnt Qaṣr Ibn Aḥnaf II, XXVIII.

\LEnt Qaṣr al-manār II, 218 n.

\LEnt Qaṣr al-milḥ II, \emph{53} (and 217).

\LEnt Qaṣr Shīrīn II, 45 n. 198.

\LEnt al-Qass see Alqis.

\LEnt al-Qatā (region) II, XXII.

\LEnt al-Qayn see Alqis.

\LEnt Qaysāriyyah II, 38 n. 111.

\LEnt Qazwīn II, \emph{44}.

\LEnt Qinnasrīn II, \emph{40}.

\LEnt Qirqīsiyā’ II, \emph{41}.

\LEnt Qisṭifān see al-Madā’in.

\LEnt al-Qolzum (Clysma, Suez) 17 n. 6, 170; II, \emph{52} (and 217). See Mare al-Qolzum and Sinus Aylah.

\LEnt Quedah 170 n. 9.

\LEnt Qumār 170 n. 8.

\LEnt Qumayr (island) 170.

\LEnt Qumm II, \emph{45}.

\LEnt Qūros II, \emph{40} (and 216)

\LEnt Qūṣ II, \emph{52} (and 217: cothz).

\LEnt al-Qusṭanṭīniyyah see Constantinopolis.

\LEnt Quwayq (river) II, 40 n. 137.

\LEnt Qyzyl-ṣū (river) II, XXVIII.

\LEnt Ra‘bān II, \emph{40}.

\LEnt Raetia Vindelicia (region) II, \emph{33}.

\LEnt Rafaḥ II, 47 n. 212.

\LEnt ar-Rāfiqah XVI.

\LEnt Rāfiyah II, \emph{47}.

\LEnt Rafsinǵān II, 53 n. 261.

\LEnt Raghdān II, 52 n. 245.

\LEnt ar-Ramleh II, \emph{39} (and 216), 212.

\LEnt ar-Raqqah VIII, IX, XIII, XVI-XVII, XVIII, XLV, \emph{3}, \emph{5}, \emph{6} (the observations made there), \emph{12} twice (its latitude), \emph{27}, \emph{42} twice (its longitude with respect to Alexandria), \emph{56-57} (the observations made there), \emph{72} three times, \emph{93}, \emph{94}, \emph{95}, \emph{113}, \emph{126}. 160, 165, 210 (its long. with respect to Alexandria and after Chesney), 226, 228 several times, \Nal{369}230, 231, 232, 233, 237, 267, 288, 292, 316 n., 319; — II, \emph{41} (and 216: arraca), 49 n. 229, 206, 210, 213 twice, 289 n., 291; the oblique ascensions and the seasonal hours there II, \emph{68-71} (note 222).

\LEnt ar-Raqqah as-sawdā’ XVI.

\LEnt Rās al-abyaḍ II, 52 n. 253.

\LEnt Ra’s al-‘ayn II, \emph{41} (and 216).

\LEnt Rās al-khanzīr II, 49 n. 225.

\LEnt Rās an-Nāshif (the Bazium promontory) II, 37 n. 102.

\LEnt Rās ash-Shaq‘ah see ash-Shaq‘ah.

\LEnt ar-Rastan II, \emph{39}.

\LEnt ar-Rayy II, \emph{43} (and 216).

\LEnt Restan see ar-Rastan.

\LEnt Reysūt II, 51 n. 241.

\LEnt Rha (river) 172 n. 7.

\LEnt Rhaga, Rhagae II, 43 n. 172.

\LEnt Rhaphīa see Rāfiyah.

\LEnt Rhesaina see Ra’s al-‘ayn.

\LEnt Rhesapha, Rhettapha see ar-Ruṣāfah.

\LEnt Rhodus [Rhodes] (\emph{Rūdhis}) (island) 12 n. 4, 41 n. 2, 160, 171 (= 175 \emph{rūdhiṣ}); II, \emph{39} (and 216).

\LEnt Rhossus see Rūsis.

\LEnt Rīḥā II, 46 n. 204.

\LEnt ar-Rīḥāniyyah II, 35 n. 63.

\LEnt ar-Rohā’ (Edessa, Ūrfah) XIII; II, \emph{41} (and 216: azuhe).

\LEnt Roma [Rome] (\emph{Rūmiyah}) \emph{18}, 171; II, \emph{44} (and 217). 196, 212.

\LEnt Romani [the Romans] (\emph{ar-Rūm}) \emph{18} twice, \emph{19} twice; their calendar \emph{67-71}; who they are II, 203. See Mare Romanorum.

\LEnt ar-Rukhkhaǵ (Arachosia) II, \emph{36} and 216 (nr. 87).

\LEnt Rūm Qal‘eh II, 46 n. 204.

\LEnt ar-Ruṣāfah II, \emph{45} (and 217).

\LEnt Rūsis II, \emph{49} (and 217).

\LEnt Russi [the Russians] (\emph{ar-Rūs}) (people) 171, 172.

\LEnt Ruwād II, 54 n.

\LEnt ar-Rūyān II, \emph{53}.

\LEnt Ṣā el-ḥaǵar II, 45 n. 194.

\LEnt Saamin see Zāmīn.

\LEnt Saba’ II, \emph{51} (and 217), 52 n. 244.

\LEnt Sabasṭiyah II, \emph{39}.

\LEnt Sabbatha II, 37 n. 96.

\LEnt Sabii [the Sabians] see the Index historicus.

\LEnt Sabtah (Ceuta) see Septa.

\LEnt Sacae (people) see ash-Shāsh and II, 36 n. 85.

\LEnt Sachalites sinus [the Sachalite gulf] II, 37 n. 98.

\LEnt Ṣa‘dah II, 50 n. 235.

\LEnt Sadwān II, 52 n. 245.

\LEnt Sāffārā see Sapphara.

\LEnt Sa‘īd-ābād II, 53 n. 261.

\LEnt Salā’ (Salé) II, 220 twice.

\LEnt Salaminias II, 40 n. 131.

\LEnt Salamiyyah II, \emph{40}.

\LEnt Salamis of Cyprus (\emph{Salmāwus}) II, \emph{39} (and 216).

\LEnt Samaria (city) II, 39 n. 114.

\LEnt Samarqand 160, 211; II, 53 n. 267.

\LEnt Sāmarrā’ (Surra man ra’à) X, XVIII; vol. II, \emph{42} (and 216), 212. Cf. Streck, II, 182-219.

\LEnt Sam-bo-tsai 170 n. 10.

\LEnt Samosata see Sumaysāṭ.

\LEnt Ṣamṣād, Samsāṭ II, 41 n. 147.

\LEnt Samus [Samos] (\emph{Sāmos}) (island) 171 (= 175).

\LEnt Ṣan‘ā’ \emph{15}; II, 37 n. 97 twice, \emph{44} (and 217), 49 n. 235, 51 n. 242, 52 n. 245.

\LEnt Sanǵah II, \emph{48}.

\LEnt Santarem see Shantarīn.

\LEnt Sapetrum II, 47 n. 214.

\LEnt Saphar (metropolis) II, 37 n. 97.

\LEnt Sapphara II, \emph{37}, 213.

\LEnt Sarāfis see Serapidis (insula).

\LEnt Sarakhs II, \emph{54}; New Sarakhs ibid. n. 270.

\LEnt Sarandīb (Ceylon) \emph{18}, 170 (and II, XXIII); II, \emph{36} (and 216). See Taprobana.

\LEnt Saraqusṭah see Zaragoza.

\LEnt Sarbozah (island) (often corruptly Sarīrah) 170 (and II, XXIII).

\LEnt Sardinia (\emph{Sardāniyah}) (island) \emph{18}, 169; II, \emph{33}, 215 (nr. 19).

\LEnt Sarǵaz II, 52 n. 255.

\LEnt Sārī see Sāriyah.

\LEnt Sar-i-pul II, 45 n. 198.

\LEnt Sarīrah see Sarbozah.

\LEnt Sāriyah II, \emph{53}.

\LEnt Sarmatia Europaea II, \emph{33}.

\LEnt Sarūǵ XIII-XIV; vol. II, 41 n. 155.

\LEnt Ṣaydā’ see Sidon.

\LEnt Sayǵar (Shayzar) II, 46 n. 206.

\LEnt Sayḥūn (river) see Sīr daryā.

\LEnt Scythia see at-Turk

\LEnt \Nal{370}Sēǵar see Sayǵar.

\LEnt Selmān (wādī) II, 218.

\LEnt Septa (\emph{Sebṭā}), the strait of Gades, \emph{18} lin. 13-14; the city (Ceuta, \emph{Sabtah}) II, 219.

\LEnt Sera (?, \emph{Sīrās}) II, \emph{49} (emend. II, XXVIII), 212.

\LEnt Serapidis (insula) [the island of Serapis] II, \emph{37}, 213.

\LEnt Sergiopolis II, 45 n. 201.

\LEnt Serica (wrongly equated with the Persian province of Ṭabaristān) II, 36 n., 212.

\LEnt Serīrah see Sarbozah.

\LEnt Sevanga (lake) II, 42 n. 165.

\LEnt Sevilla see Ishbīliyah.

\LEnt Shāh ‘Abd ul-‘Aẓīm II, 43 n. 172.

\LEnt Shāhābād see Ǵundīsābūr.

\LEnt Shahr-i-Daqyānūs II, 52 n. 255, 195.

\LEnt ash-Shammāsiyyah 157, 211 three times and n. 1.

\LEnt Shantarīn (Santarem) II, 219.

\LEnt ash-Shaq‘ah (promontory) II, 48 n. 221.

\LEnt ash-Shāsh (region) (Sacae) II, \emph{35} (and emend. t. II); cf. II, 36 n. 85.

\LEnt Shaṭṭ al-‘Arab (river) II, 53 n. 268.

\LEnt Shaṭṭ al-Ǵerīd (marsh) II, XXX n.

\LEnt Shaṭṭ al-ḥayy II, 43 n. 176.

\LEnt Shayzar II, \emph{46}. Much on the history of the city in H. Derenbourg, \emph{Ousâma Ibn Mounḳidh, un émir syrien} etc., 1$^{\text{ère}}$ partie, Paris 1893; on its topography, van Berchem, J. As. IX, 19, 1902, 400-404 (with a plan).

\LEnt Shēkh Sa‘īd II, 50 n. 234.

\LEnt Sherm Buraykah II, 52 n. 253.

\LEnt Shershāl (Cherchel) II, XXX.

\LEnt Shibām II, 50 n. 237.

\LEnt Shimshāṭ (Arsamosata) II, \emph{40} (and 216). Cf. Ghazarian p. 72-73.

\LEnt Shīsh wa Tinnīs (island) II, 45 n. 194.

\LEnt Shoṭṭ al-Ḥuḍnah (lake) II, 218 n.

\LEnt Sicilia [Sicily], \emph{Ṣiqilliyyah} \emph{18}; \emph{Siqilliyyah} 169, 171; II, \emph{33}, 215 (nr. 20).

\LEnt Sidon (\emph{Ṣaydā’}) \emph{18}, 19 n. 7; II, \emph{39} (and 216).

\LEnt Siǵistān (region) (Drangiana) II, \emph{36}.

\LEnt Sinae, Sinenses [China, the Chinese] (\emph{aṣ-Ṣīn}) \emph{17} four times, \emph{18} twice, \emph{19} twice, 170 (and II, XXII, XXIII), 269, 272 (add. LXXV), 297; II, \emph{36} (and 216). See Mare Sinarum.

\LEnt as-Sind (Gedrosia) (region) II, \emph{36} (and 216), 52 n. 248, 53 n. 259.

\LEnt Sinǵār 165; II, \emph{42} (and 216).

\LEnt Singa (city) see Sanǵah.

\LEnt Singas (river) II, 46 n. 204, 49 n.

\LEnt Sinus Adrias, Mare Hadriaticum [the Adriatic Gulf, the Adriatic Sea] (\emph{khalīǵ Adhriyas}) \emph{18}, 169, 171; among the Syrians the Mediterranean 171 n. 7.

\LEnt Sinus Arabicus [the Arabian Gulf] 17 n. 6; see Mare al-Qolzum.

\LEnt Sinus Aylah [the Gulf of Aylah] (today the Gulf of al-‘Aqabah) \emph{17}, \emph{18}, 170 twice (and II, XXIII).

\LEnt Sinus Barbaricus [the Berber Gulf] (today the Gulf of ‘Aden), \emph{al-khalīǵ al-barbarī}, \emph{17}, 168 (II, XXII), 170, 173.

\LEnt Sinus Narbonensis [the Gulf of Narbonne] (\emph{khalīǵ Narbūnah}) \emph{18}, 169, 171.

\LEnt Sinus Persicus [the Persian Gulf] (\emph{al-khalīǵ al-fārisī}) \emph{17}, \emph{18}, 169 (and II, XXII), 170; cf. Mare al-Baṣrah and Persidis.

\LEnt Sinus Ruber [the Red Gulf] (\emph{al-khalīǵ al-aḥmar}), miswritten for \emph{al-akhḍar} « Green » in the manuscripts of al-Kharaqī, 170 n. 4. — Mare Erythraeum [the Erythraean Sea], the Indian Ocean, 176 twice (and II, XXII).

\LEnt Sinus Viridis [the Green Gulf] (\emph{al-khalīǵ al-akhḍar}) \emph{18}, 168 (and II, XXII, XXIII), 170 n. 4

\LEnt Sīr daryā (river) II, 36 n. 85, 53 n. 267.

\LEnt Sīrāf II, \emph{43} (and 216).

\LEnt as-Sīraǵān II, \emph{53} (and 217: açabrahan).

\LEnt Sīrás see Sera.

\LEnt Sizoatra II, 47 n. 214.

\LEnt Slavi [the Slavs] (\emph{aṣ-Ṣaqālibah}) 171 three times and n. 1 (and II, XXII), 172.

\LEnt aṣ-Ṣoghd (Sogdiana) (region) II, \emph{35} (and 214: açooth). — Its calendar 207.

\LEnt Ṣoḥār see ‘Omān (city).

\LEnt S‘ört (Is‘ird) II, 41 n. 147.

\LEnt Sozopetras II, 47 n. 214.

\LEnt Ṣubbī, Ṣubbah (Mandaei) XV n. 3 (and LXX).

\LEnt as-Sūdān see Nigritia.

\LEnt Suez (es-Suways) 17 n. 6.

\LEnt Sulṭān-ṣū (river) II, 47 n. 214.

\LEnt Sumatra (island) 170 n. 10.

\LEnt Sumaysāṭ (Samosata) II, \emph{41}, 47 n. 214.

\LEnt Ṣūr see Tyrus.

\LEnt Sūrā II, \emph{49}.

\LEnt Sürgü II, 47 n. 214.

\LEnt Sūriyyah II, 49 n. 229.

\LEnt Surra man ra’à see Sāmarrā’.

\LEnt as-Sūs (region) (Susiana) II, \emph{35} (and 215: açuç).

\LEnt \Nal{371}as-Sūs ultima, regio Maroccana 171.

\LEnt Suwān (Syene, Oswān, Aṣwān) II, \emph{44} (and 217 nr. 188).

\LEnt Syria (\emph{ash-Sha’m}) 172 twice (and II, XXII). — See Mare Syriae. — The cities of Syria II, 211, 212, 214.

\LEnt Syria Phoenicia (region) II, \emph{35}.

\LEnt Syria Profunda [Deep Syria] (Coelesyria, \emph{Sūriyyā al-‘amīqah}) II, \emph{35} (and 215: Çorya).

\LEnt Tabālah II, \emph{52} (and 217).

\LEnt Ṭabaristān (region) (wrongly for Serica) II, \emph{36} (and 216), 212; II, 52 n. 258; its sea (the Caspian) II, XXIII.

\LEnt Tadmur (Palmyra) 165; II, \emph{40}.

\LEnt Taflīs (Tiflis) II, \emph{42}, 212.

\LEnt Tāhart 171 and n. 3 (add. LXXIII).

\LEnt Ṭāhireh II, 43 n. 175.

\LEnt aṭ-Ṭā’if II, 38 n. twice, \emph{45} (and 217), 52 n. 245, 212.

\LEnt Tanais (river) (\emph{Ṭanāys}) \emph{18}, \emph{19} three times; (\emph{Ṭānays}) 172.

\LEnt Ṭanǵah (Tanger) see Tingis.

\LEnt Tanis II, 45 n. 194.

\LEnt Taprobana (\emph{Ṭabrubānī}, \emph{Ṭabrūbānī}) (island) \emph{18}, 165, 169, 170; II, 36 n. — See Sarandīb.

\LEnt Tāqdemt 171 n. 3.

\LEnt Ṭāq-i-Kesrà II, 45 n. 199.

\LEnt Taqyūs (Daqyūs, Daqāsh) II, XXIX-XXX.

\LEnt Ṭarasūs (Tarsus) II. \emph{34} nr. 56, \emph{39} (and 215: tarçoç).

\LEnt Tarīm (river) II, XXVIII.

\LEnt Tārūdānt 171 n. 2.

\LEnt Tāshkend II, 35 n. 80 (and emend. t. II, XXVIII).

\LEnt Taurica Chersonesus (region) II, \emph{33}.

\LEnt Tawzar see Tūzer.

\LEnt Ṭaysafūn (Ctesiphon) II, 45 n. 199 (and add. II, XXVIII).

\LEnt Ṭeherān II, 43 n. 172, 53 n. 262.

\LEnt Tell ‘Arqah see ‘Irqah.

\LEnt Tell Dolūk see Dolūk.

\LEnt Tell Ǵawmal (Ǵōmal) see Ǵawmal.

\LEnt Tell Ǵindarīs see Ǵindāros.

\LEnt Tell Mannas II, \emph{47}.

\LEnt Tell Mawzan II, \emph{41}.

\LEnt Tell Menīs see Tell Mannas.

\LEnt Tell Rifaḥ II, 47 n. 212.

\LEnt Terter (river) II, 42 n. 167.

\LEnt Tevin see Dabīl.

\LEnt Thafar II, 37 n. 97.

\LEnt Thebae Aegypti [Thebes in Egypt] see Diospolis magna.

\LEnt Thelmenissus see Tell Mannas.

\LEnt Theodosiopolis see Ra’s al-‘ayn.

\LEnt Theu Prosopon II, 48 n. 221.

\LEnt Thibet (region) see Tubbat.

\LEnt Thinae (\emph{Thīnā}) (people) II, \emph{37}.

\LEnt Thinnesus see Tinnīs.

\LEnt Thracia (region) II, \emph{33} (? cf. nr. 27).

\LEnt Thule (\emph{Thūlī}) (island) \emph{17} twice.

\LEnt aṭ-Ṭīb see Madīnat aṭ-Ṭīb.

\LEnt Tiberias (\emph{Ṭabariyyah}) 172.

\LEnt Tibet (region) see Tubbat.

\LEnt Tibium II, 42 n. 165.

\LEnt Tiflis see Taflīs.

\LEnt at-Tihāmah (region) 18 n. 1.

\LEnt Tiharet 171 n. 3 (and add. LXXIII).

\LEnt Tilimsān (Tlemcen) II, 218.

\LEnt Ṭīneh II, 45 n. 195.

\LEnt Tingis (\emph{Ṭanǵah}, Tanger) \emph{18}, 171 twice; II, \emph{34}, 215 nr. 35, 219.

\LEnt Tinnīs II, \emph{45} (and 217).

\LEnt Tiyāret 171 n. 3 (and add. LXXIII).

\LEnt Tīz 170.

\LEnt Tlemcen see Tilimsān.

\LEnt Toletum (\emph{Ṭulayṭilah}, Toledo) 160; II, 215, 219.

\LEnt Tortosa see Ṭurṭūshah.

\LEnt Ṭōsafūn (Ctesiphon) II, 45 n. 199 (and II, XXVIII).

\LEnt Tovin see Dabīl.

\LEnt Trapezus (Trebisonda, \emph{Aṭrābazundah}) II, \emph{53}; (\emph{Ṭarābazund}, \emph{Ṭarābazūn}) I, 172 (and II, XXIII).

\LEnt Ṭrāqiyah (? or Hirāqliyah?) II, \emph{48}, 212.

\LEnt Tripolis of Syria (\emph{Aṭrābulus}) II, \emph{39} (and 216), 48 n. 221 twice, 54 n.

\LEnt Tripolis of Africa (\emph{Aṭrābulus Barqah}) II, 219.

\LEnt Tubbat (region) (Thibet) II, \emph{44}, 212 n.

\LEnt Tudmīr see Mursiyah.

\LEnt Ṭulayṭilah see Toletum.

\LEnt aṭ-Ṭurāraband (region) II, 35 n. 80, \emph{45}.

\LEnt at-Turk (Turcae) within and beyond the Imaus (= Scythia) II, \emph{36} (and 216); II, \emph{49}.

\LEnt Turris Lapidea [the Stone Tower] see Lithinus Pyrgus.

\LEnt \Nal{372}Ṭurṭūshah (Tortosa) II, 220.

\LEnt Ṭūs II, \emph{53} (and 218).

\LEnt Tūzer (Tawzar) II, XXX n.

\LEnt Tyrus (\emph{Ṣūr}) \emph{18}, 19 n. 7; II, \emph{39} (and 216).

\LEnt Uǵayn (Ujjayinī) 165.

\LEnt Ūlūgh-čat II, XXVIII.

\LEnt Urbes quarum nomina incerta [cities whose names are uncertain] II, 215.

\LEnt Urbs Persarum [the city of the Persians] (?) II, \emph{48}.

\LEnt Urbs sapientum [the city of the wise] II, \emph{48} and n.; see Athenae.

\LEnt Ūrfah see ar-Rohā’.

\LEnt Ūrim (Urma Giganti) II, \emph{46}, 211.

\LEnt Ūrmiyah (lake) 293; II, 53 n. 266.

\LEnt Uzayn 165.

\LEnt Valencia see Balansiyah.

\LEnt Varengi [the Varangians] (\emph{Warank}), the people and their sea 171 and n. 6 (and emend. t. II, XXIII n.), 172.

\LEnt Volga (river) 172 n. 7.

\LEnt Wāb II, 52 n. 254.

\LEnt Waǵh al-ḥaǵar II, \emph{48} (and 217). Cf. \emph{al-Mashriq} V, 1902, 24-26.

\LEnt al-Wāḥ ad-dākhil II, 37 n. 101.

\LEnt Wāḥ al-Khāriǵah II, 38 n. 108.

\LEnt Walātah (people) II, 220 n.

\LEnt Wān (lake) II, 42 n. 164.

\LEnt Warank (Wäringer, Waräger) see Varengi.

\LEnt al-Washm (region) II. 44 n. 192.

\LEnt Wāsiṭ II, \emph{43} (and 216), 212. Cf. Streck, II, 318-333.

\LEnt Wāsiṭ ar-Raqqah XVI.

\LEnt Wīrān-shehr II, 47 n. 214,

\LEnt Yāfā (Giaffa) II, 39 n. 115, 47 n. 211 and 213.

\LEnt Yaḥḍib al-‘Ulū II, 37 n. 97.

\LEnt Yaksūm see Auxume.

\LEnt Yām Sūph among the Hebrews, Yamā dh-sūph among the Syrians, 177 (and add. t. II, XXIII-XXIV).

\LEnt al-Yamāmah II, \emph{44} (and 217), 212.

\LEnt Yarīm II, 37 n. 97 twice.

\LEnt Yathrib (Medīnah) II, \emph{4} twice. \emph{38}, 52 n. 245 and 253, 200.

\LEnt Yazdūd see Asdūd.

\LEnt al-Yemen (region) \emph{15}, \emph{18}, \emph{19}; II, \emph{35}, 36 n. 92, 37 n. 97, \emph{50} three times, 51 n. several times, \emph{52}; sometimes it includes Ḥaḍramūt II, 51 n. 2.

\LEnt Yezīdkhāneh-ṣū (river) II, 41 n. 147.

\LEnt Zaaram or Zabram II, 49 n. 230.

\LEnt az-Zābiǵ (islands) 170.

\LEnt Ẓafār of the province of al-Mahrah II, \emph{51} (and 217: Dyffar).

\LEnt Ẓafār of the province of al-Yemen II, 37 n. 97.

\LEnt Zāmīn II, 53 n. 267.

\LEnt Zanzibar see Menuthiadis (insula).

\LEnt Zaragoza (\emph{Saraqusṭah}) II, 215, 219, 220.

\LEnt Zeugma II, 46 n. 204 and 205.

\LEnt Zibaṭrah II, \emph{47}.

\LEnt Zirqān-čāy (river) II, 42 n. 157.

\LEnt Zobēr see Zubayr.

\LEnt Zoghmah (Zoghmū) II, \emph{46}.

\LEnt Zōhāb II, 45 n. 198.

\LEnt az-Zoqāq (strait) 171.

\LEnt Zubeyr (Zobēr, Old al-Baṣrah) II, 43 n. 174.

\setcounter{footnote}{0}\NHead{I05}{\Nal{373}Index historicus et rerum (index of persons and subjects)\footnote{As in the index of places, the headwords stand as printed, in Nallino's order; where a Latin headword is not the English name, the English follows in square brackets.}}{Index historicus et rerum (index of persons and subjects)}

The names of the kings and caliphs that the tables II, 1-6 contain are left out, except those discussed in the notes. Likewise the pages of the glossary on which the technical words are explained are almost never given. The initials of first names are those used in the men's own native language; so Iohannes is designated by the letter \emph{G.} (Giovanni) if the man is an Italian, by the letter \emph{J.} (John) if he is an Englishman, etc.

To the abbreviations already given on p. 359 these are to be added: adn. = the longer notes at the end of the translation of the chapters or of the tables. b. = ibn (that is, son). em. = corrected, correction. emend. = to be corrected according to ... l. = read. Muḥ. = Muḥammad. plur. = several times. v. = see. Vh. = the Spanish version.\footnote{In this translation adn., plur., v. and l. (read) are written out as «note», «several times», «see» and «read»; the other abbreviations are kept.}

\LEnt Abāqā Khān LXVII.

\LEnt Abarwīz see Chosroes.

\LEnt al-‘Abbās b. Sa‘īd al-Ǵawharī 157 twice, 211.

\LEnt ‘Abd Allāh b. Masrūr an-Naṣrānī 313.

\LEnt ‘Abd al-Qādir al-Fayyūmī 164.

\LEnt ‘Abd ar-Raḥmān al-Akhḍarī 204-205, 291 and n. 2; II, 203, 313.

\LEnt ‘Abd ar-Raḥmān al-Ǵādirī (or al-Gādirī \AR{الڭادري}) 205 and n., 206, 208.

\LEnt ‘Abd al-Wāḥid al-Marrākushī II, XXX n.

\LEnt Aben Mohat see Ibn Mu‘ādh.

\LEnt Abohaly (Abū ‘Alī al-Khayyāṭ) LVI, 247 n. 6.

\LEnt Aboul Hhassan (Abū ‘Alī al-Ḥasan al-Marrākushī) LXV (his name and his time), 28 n., 67 n., 68 n., 159, 164, 182, 183, 184, 187, 190, 192 twice, 193, 217 twice, 304; II, XIV and n., 218 and n., 219 several times, 220 several times, 221 em., 342.

\LEnt Aboulféda see Abū ’l-fidā’.

\LEnt Abrachis see Hipparchus.

\LEnt Abrahah II, 200.

\LEnt Abrāhām ben ‘Ezrā (Abraham Iudaeus, Avenezra, Avenares) XXVI, XXVIII, XXXIII, XXXV n., LXXI, LXXVIII, LXXX, 157 n., 216\PrNote{1}{373}{According to the very probable conjecture of Suter, \emph{Der Verfasser des Buches ‘Gründe der Tafeln des Chowârezmî’} (Bibl. Math. III F., 4. Bd., 1903, 127-129), with which Steinschneider (Orient. Litter.-Zeit., VI, 1903, col. 485-486) agrees, the author of the Arabic book translated by Ibn ‘Ezrā is the very famous al-Bīrūnī.}, 248, 309; II, 313, 351, 356. — Born at Toledo 1092; died 23 Jan. 1167; he wrote his astrological books at Lucca or Mantua in the year 1145; see K. Albrecht, \emph{Studien zu den Dichtungen Abrahams ben Ezra}, ZDMG. LVII, 1903, 427–428.

\LEnt Abraham de Balmes II, 334.

\LEnt Abraham Hispanus see Abrāhām bar Ḥiyyā.

\LEnt Abrāhām bar Ḥiyyā (Abraham Hispanus, Savasorda) XXXIII, LXXI, LXXX, 6 n. (where for 1165 read 1135), 159, 287, 293, 298 n., 302-303, 304; II, 218 and n., 219 several times — See also Savasorda. — On him Steinschneider, \emph{Die Mathematik bei den Juden} (Bibl. Math., N. F., X, 1896, 33-42).

\LEnt Abraham Iudaeus see Abrāhām ben ‘Ezrā.

\LEnt Abū ’l-‘Alā’ al-Ma‘arrī LXXV (and II, XVII).

\LEnt Abū ‘Alī al-Ḥasan al-Marrākushī see Aboul Hhassan.

\LEnt Abū ‘Alī Yaḥyà al-Khayyāṭ see Abohaly.

\LEnt Abü Bakr al-Khuwārizmī II, 50 n.

\LEnt Abū Bakr ibn al-Musharraf LXXII.

\LEnt Abū ’l-faraǵ X, 67 n.; II, XXIX, 192 n., 193 three times, 194, 195. — Writing in Syriac, he is Barhebraeus.

\LEnt \Nal{374}Abū ’l-faẓl ‘Allāmī XXXIII, 243, 244, 245, 293 n. twice; II, 48, 51 twice.

\LEnt Abū ’l-fidā’ (Aboulféda), his geography LXV, 17 n., 165, 169, 171 twice; II, XIV and n., XXIII n., 35, 43 n., 47, 48 n., 210 and n. — His history X, XII, XV, XXXII (lin. 1); II, XXIX, 192.

\LEnt Abū Ǵa‘far al-Khāzin 301, 304.

\LEnt Abū Ḥanīfah ad-Dīnawarī 297; II, 354.

\LEnt Abū ’l-ḥasan see Aboul Hhassan.

\LEnt Abū ’l-ḥasan al-Ahwāzī 217 n.

\LEnt Abū ’l-ḥasan ‘Alī at-Tamīmī see ‘Alī b. Ziyād.

\LEnt Abū Ma‘shar al-Balkhī (Albumasar, Apomasares) XXV-XXVI, XXIX n., XXXV, XLIV, LXXVIII, LXXIX, 6 n., 218 n., 247, 304 n., 310 several times, 311 three times, 313; II, XVI, XVIII and n., XXVII, 199 n., 310 twice, 311, 312 n., 313 three times, 314, 331, 352. — Pseudo-Abū Ma‘shar II, XIII, 311.

\LEnt Abū ’l-Muṭahhar (Muḥ. b. Aḥmad) XVII n.

\LEnt Abū Naṣr Manṣūr Ibn ‘Irāq 215 and n.

\LEnt Abū Naṣr al-Qummī (al-Ḥasan b. ‘Alī) LXXIX, 312; II, 365.

\LEnt Abū Nuwās II, XVII.

\LEnt Abū ’ṣ-Ṣalt Umayyah II, 335.

\LEnt Abū ‘Umar Muḥ. al-Kindī II, 325 n.

\LEnt Abū ’l-Wefā’ 154, 159, 160, 182, 183 three times, 224; II, 42.

\LEnt Abualcasim filius Asaphar (Abū ’l-Qāsim Ibn aṣ-Ṣaffār) LVI.

\LEnt Abulcacim Abnaçahm see Ibn as-Samḥ.

\LEnt Abulfathi \emph{Annales} II, 332.

\LEnt Abunasar (= Abū Ma‘shar) 311 n.

\LEnt \emph{al-‘abūr}, Sirius II, 282 (Vh.).

\LEnt Achilles Tatius 301 n.

\LEnt acceleratio motus lunaris [the acceleration of the moon's motion] XXXIX-XL.

\LEnt \emph{achernar}, \Gr{α} Eridani II, 170 n.

\LEnt Açophius (aṣ-Ṣūfī) XXXV n.

\LEnt Adan XXVI.

\LEnt Addā bar Ahăbā XXXIII.

\LEnt additicii dies [the added days], the epagomenae in the year of the Copts, \emph{67}.

\LEnt Adelardus Bathoniensis 154-155.

\LEnt \emph{adorogen} II, 310 n. 6.

\LEnt Aegyptii [the Egyptians] \emph{40} (add. LXXIII; note 204-206, 208, 304), 216; their astrology II, 309-310, 311-312. — See Graeci Aegyptii, Copti.

\LEnt Aeneas the physician LVI.

\LEnt aequans [the equant], in the theory of the planets, 237 (and n. 1, where for \emph{al-mumaththil} read \emph{al-mu‘addil}); II, 238, 243, 244-245.

\LEnt aequatio [equation] see Sol, Luna, planetae. — The origin of the name equation of the center 213; II, 240.

\LEnt aequatio temporis [the equation of time] see nychthemera.

\LEnt aequator terrestris [the terrestrial equator], the motion of the sphere as it appears from it \emph{14}; whether men live near it \emph{14-15}.

\LEnt aequinoctium vernum [the vernal equinox], its properties \emph{6}. — Aequinoctia [the equinoxes] \emph{6}; they are determined more certainly than the solstices \emph{41} (lin. 3-8 and last); observed by Hipparchus and Ptolemy \emph{41}; by al-Battānī \emph{42} (note 209-210), \emph{43} (note 212-213); placed by some in 8° of the signs 300-301 (and add. II, XIX-XX).

\LEnt aera Alexandri Dhū ’l-qarnayn [the era of Alexander Dhū ’l-qarnayn] see aera Romanorum.

\LEnt aera Alexandri Macedonis vel ab Alexandro mortuo [the era of Alexander of Macedon, or from the death of Alexander] (aera Philippi) see aera Romanorum.

\LEnt aera Alexandrina [the Alexandrian era] see aera Augusti.

\LEnt aera Arabum vel hegirae [the era of the Arabs, or of the Hijra] \emph{66-71}, \emph{146}; the conversion of its years into others, ibid. and the table II, \emph{9-18} (note 203), 304-305 (note 316-317); its epoch II, 199-200. — See annus Arabum.

\LEnt aera Augusti vel Alexandrina [the era of Augustus, or the Alexandrian era]: \emph{a}) according to Theon 244-245; II, 205; — \emph{b}) according to Ptolemy 244; — \emph{c}) according to the Arabs 245.

\LEnt aera Coptorum [the era of the Copts]: \emph{a}) according to al-Battānī, the era of Augustus or the Alexandrian era \emph{68} (lin. 23-32), \emph{69} (lin. 8-22), note 244-245; different from the « era of the Romans among the Copts », on which \emph{67} (lin. 20-21); — \emph{b}) according to others, the era of Diocletian or of the Martyrs, 244 n., 245 n. 1; II, 308 n., 316; — \emph{c}) according to others, the era of Nabonassar 244 and n. — See annus Coptorum.

\LEnt aera Dhū ’l-qarnayn [the era of Dhū ’l-qarnayn] see aera Romanorum.

\LEnt aera Diocletiani vel Martyrum [the era of Diocletian, or of the Martyrs] see aera Coptorum.

\LEnt aera Iezdegerdis [the era of Yazdajird] see aera Persarum.

\LEnt aera Nabonassaris [the era of Nabonassar], \emph{71} lin. 1 (and n.), 244 and n.; II, \emph{1}, 205.

\LEnt aera Persarum vel Iezdegerdis [the era of the Persians, or of Yazdajird], and the conversion of its years into others, \emph{67}, \emph{68}, \emph{69}, \emph{70} (note 245-246); II, 304-305 (note 316-317); why \Nal{375}it is used by many astronomers XXXIII n. 3. — See annus Persarum.

\LEnt aera Philippi Aridaei [the era of Philip Arrhidaeus] see aera Romanorum.

\LEnt aera Romanorum [the era of the Romans]: \emph{a}) from Dhū ’l-qarnayn, the era of the Seleucids, \emph{67} (note 242), \emph{68-71}, \emph{146}; II, \emph{9-18} (note 203), 302, 304-305 (note 316-317); — \emph{b}) among the Egyptian Greeks, the era from the death of Alexander, or of Philip Arrhidaeus, \emph{67} (note 242-243), \emph{69}, \emph{70}, \emph{127} (lin. 7). — See annus Coptorum and annus Romanus.

\LEnt aerarum intervalla [the intervals between the eras] II, \emph{3} (note 197).

\LEnt aether [the ether] \emph{120}.

\LEnt \emph{afīǵiyūn} of the north \emph{115} (XLIII and note 282).

\LEnt \emph{afollon} see Apollinis caput.

\LEnt al-Aghzāwī see Muḥ. b. ‘Alī.

\LEnt Agnellini T. (Ḍa‘fī) LXI n. 1.

\LEnt \emph{Agriculturae Nabathaeae} liber [the book of the Nabataean Agriculture] see Ibn Waḥshiyyah.

\LEnt \emph{ahl al-kahf}, the Seven Sleepers of Ephesus, II, 195.

\LEnt \emph{ahl al-kitāb} see gens libri [the people of the Book].

\LEnt Ahlwardt W. XX-XXI, XXII, XXV, LXVI, LXXIX, 312 n. twice, 325 n., 326 n.; II, XIII, XV, XVII, XVIII.

\LEnt Aḥmad Bābā II, 323 n.

\LEnt Aḥmad b. al-Hā’im see Ibn al-Hā’im.

\LEnt Aḥmad b. al-Ḥusayn... az-Zayyāt, Abū Ṭālib XVIII, XLIV.

\LEnt Aḥmad b. Mūsà b. Shākir see Banū Mūsà.

\LEnt Aḥmad an-Nahāwandī 211.

\LEnt Aḥmad an-Nāṣirī as-Salāwī LXXV.

\LEnt Aḥmad as-Siǵzī XXXIII.

\LEnt Aḥmad b. Tamīm XX.

\LEnt Aḥmad at-Tayfāshī (Teifascite) II, 331 and n.

\LEnt Aḥmad b. aṭ-Ṭayyib as-Sarakhsī 166 twice, 168 n.

\LEnt Aḥmad b. Yūsuf Ibn ad-Dāyah XXVIII n., LVII; II, XIII, 235 n., 354 n.

\LEnt Aḥmad b. az-Zayyāt see Aḥmad b. al-Ḥusayn.

\LEnt al-Ahwāzī see Abū ’l-Ḥasan al-Ahwāzī.

\LEnt \emph{aiotarit} LXXVI.

\LEnt Akhashwīros (Xerxes, Assuerus) II, \emph{2} (note 192).

\LEnt al-Akhḍarī see ‘Abd al-Raḥmān.

\LEnt al-Akhṣāṣī (Muḥ. —) LXXII.

\LEnt al-Akhṭal II, 47.

\LEnt \Gr{ἀκτινοβολία} 309.

\LEnt \emph{al-}, the article, XXIX-XXX.

\LEnt \emph{alamar} LXXVI.

\LEnt Albaten Harecensis (al-Battānī) XXXV.

\LEnt Albatene (al-Battānī) XLIX.

\LEnt Albaterich, Albaterius XXIII.

\LEnt Albertus Magnus XXIV, XXVII, XXXVI, LXVIII n 2.

\LEnt Albettam XXIV.

\LEnt Albohali 247; see Abohaly.

\LEnt Albohazen Haly filius Abenragel, see Ibn Abī ’r-Riǵāl.

\LEnt Albrecht K. II, 373.

\LEnt Albubater (Ibn al-Khaṣīb) 247.

\LEnt Albumasar see Abū Ma‘shar.

\LEnt Alcabitius or Alchabitius (al-Qabīṣī) 246 and n. 1, 247 and n. 2, 248, 309 (editions), 311 n., 317 three times; II, 199 n., 310 three times, 311, 313 three times, 326, 339 n., 353, 356 n.

\LEnt \emph{alchinara} XXI n. 4; II, 355.

\LEnt \emph{alchitoth} of the astrolabe 319.

\LEnt Alchoarismus see al-Khuwārizmī.

\LEnt \emph{alchochoden} II, 356.

\LEnt \emph{aldebaran}, \Gr{α} Tauri, \emph{125}, 295; II, \emph{156} (and 280 lin. 1), \emph{178}; its color II, 283-284, 287 several times, 289. — The Hyades II, \emph{156}, 284 n. 4.

\LEnt Alexander Conditor [the Founder] (al-Iskandar al-bannā’) II, \emph{2} (note 194).

\LEnt Alexander Macedon [of Macedon] (al-Iskandar al-Māqadhūnī), II, \emph{2}; see aera.

\LEnt Alexander Magnus [the Great], see Dhū ’l-qarnayn.

\LEnt Alexander (Aleksandros), son of Mammaea, II, \emph{2} (note 192, 194-195, and XXIX).

\LEnt \emph{alferath} of the astrolabe 319.

\LEnt Alfraganus see al-Farghānī.

\LEnt \emph{algol} see \emph{ra’s al-ghūl}.

\LEnt Algorismus see al-Khuwārizmī.

\LEnt Alhazen see Ibn al-Haytham.

\LEnt Alheitam see Albettam.

\LEnt alhidada astrolabii [the alidade of the astrolabe] \emph{91} (lin. 4, 8, last); a dioptra for measuring the diameters of the heavenly bodies \emph{123}; fitted to the triquetrum \emph{143-144}; II, XXVI n.

\LEnt alhidada longa, duae alhidadae longae [the long alidade, the two long alidades] see triquetrum.

\LEnt ‘Alī b. Abī ’l-Qāsim al-Bayhaqī XI, XII.

\LEnt ‘Alī b. Aḥmad b. Muḥ. ash-Sharqī aṣ-Ṣafāqusī II, 48.

\LEnt ‘Alī b. Aḥmad an-Nasawī see an-Nasawī.

\LEnt Ali Bey el Abassi, the same as Badia y Leblich.

\LEnt \Nal{376}‘Alī b. ‘Īsà al-Asṭurlābī XIV n. 3, 157 (where wrongly Mūsà), 211.

\LEnt ‘Alī an-Nabtītī II, 356.

\LEnt ‘Alī Qūshǵī 286.

\LEnt ‘Alī b. Riḍwān (Haly Heben Rodan) XXIII, XXVIII n. 1, LVI, LXXIX, 305, 306, 311, 325 n.; II, XV, 280, 289 n., 309 n., 310, 311, 354 n.

\LEnt ‘Alī b. Ziyād at-Tamīmī Abū ’l-ḥasan 218 n. 4.

\LEnt Alkasem filius Achasith (al-Ḥasan b. al-Khaṣīb) LVI, 247 n. 8.

\LEnt Alkindus see al-Kindī.

\LEnt ‘Allāmī see Abū ’l-faẓl.

\LEnt \emph{almagesti parvum} or \emph{minus}, a book, XXVI-VII, XXXV, XXXVI lin. 12, LXXIII.

\LEnt Almansor the astrologer LVI.

\LEnt \emph{almehuar} of the astrolabe 319.

\LEnt Almeon 157. — Cf. Steinschneider, \emph{Études sur Zarkali}, Bull. di bibliogr. delle scienze matem., XX, 1887, 593-596.

\LEnt \emph{almereg} LXXVI.

\LEnt \emph{almicatil} LXXVI, LXXVIII.

\LEnt Almoravidae II, 218.

\LEnt \emph{almugea} XXI n. 4.

\LEnt \emph{almustaim} LXXVI.

\LEnt Alpetragius (al-Biṭrūǵī) 299, 303, 304 twice.

\LEnt Alphonsus X, king of Castile, XXXVI, LVII, 325 n. 2. See also Libros del saber and Tabulae Alphonsinae.

\LEnt \emph{alphorat} of the astrolabe 319.

\LEnt altitudo in primo verticali [the altitude in the prime vertical] (which has no azimuth) 25 n. 1; see altit. Solis.

\LEnt altitudo astrologica [the astrological height, or exaltation] of the planets, the sun, the moon II, 313.

\LEnt altitudo cuiuslibet gradus eclipticae [the altitude of any degree of the ecliptic] \emph{79} (note 256).

\LEnt altitudo gradus eclipticae culminantis [the altitude of the culminating degree of the ecliptic] \emph{79} lin. 27-33 = altitudo Solis meridiana.

\LEnt altitudo initii Arietis [the altitude of the beginning of Aries] (90° — \Gr{φ}) \emph{21} lin. 1-2; computed \emph{29} lin. 38-42, \emph{30} lin. 14-15; \emph{36} lin. 20-21.

\LEnt altitudo Lunae consistentis in ecliptica [the altitude of the moon standing in the ecliptic] \emph{79} (note 256); the correction for the moon outside the ecliptic see distantia zenithalis; when it is better observed \emph{85} (note 264); the apparent altitude \emph{34} lin. 27-34.

\LEnt altitudo poli borealis [the altitude of the north pole] (= the latitude of a city) derived from the increase of the longest day \emph{21} (note 179); from the meridian altitude of the sun \emph{29-30} (note 189); from the geographical tables \emph{30} lin. 1-3. — To find from it the increase of the longest day \emph{21-22} (note 180); tables II, \emph{59} (note 221).

\LEnt altitudo Solis [the altitude of the sun] derived from the shadows of the gnomon \emph{22} (note 180-181); from the tables \emph{22-23} and II, \emph{60} (note 221); from the hours of the day that have passed \emph{31} (note 192); in the prime vertical \emph{25-26} (note 186-187), \emph{136} and n. 1. — The azimuth of the altitude \emph{23} (note 183-185). — The meridian altitude of the sun found from \Gr{φ} and the declination of the sun \emph{30} (note 189) = alt. gradus eclipticae culminantis.

\LEnt altitudo stellae in meridiano [the altitude of a star in the meridian] \emph{33-34}; the alt. found from the hours of the night that have passed \emph{34-35} (note 196).

\LEnt Amari M. 18 n. 12; II, 201 twice, 202 n. three times.

\LEnt Amirucius G. 203-204.

\LEnt Ammonius XXXV n. 5; II, 196 twice.

\LEnt amplitudo ortiva et occidua [the amplitude of rising and of setting] (\emph{sa‘at al-mashriq wa ’l-maghrib}) or the azimuth of the risings and settings of the points of the ecliptic \emph{20}, 177 n. 1; a table for the seven climes II, \emph{92} (note 232-235 and XXX); the ampl. of the solstitial points (the solstitial ampl.) found from the increase of the longest day \emph{20} lin. 22-30 (note 177-178); that of any point of the ecliptic from the increase of the longest day \emph{20} lin. 34-41 (note 178); from the altitude of the pole or the lat. of the city \emph{21} (note 178); \emph{23} lin. 25-28; by the armillary sphere \emph{142}.

\LEnt ‘Amr b. al-‘Āṣī II, 43 n. 178.

\LEnt ‘Amr b. Mattà II, XXVIII.

\LEnt anaereta (\Gr{ἀναιρέτης}), the promissor, 314, 315.

\LEnt Anaritius see an-Nayrīzī.

\LEnt Anastās al-Karmalī XV n. 3.

\LEnt Andréossy II, 45.

\LEnt Andres G. XLI n. 1.

\LEnt Andromedae constellatio [the constellation of Andromeda] II, \emph{154} (with add. 279).

\LEnt Angelitti F. II, XVI; see quadrans.

\LEnt angulus [angle] see paxillus.

\LEnt angulus horarius [the hour angle] see arcus revolutus sphaerae. distantia Solis a medio Caelo, horae diei elapsae.

\LEnt angulus latitudinis et longitudinis [the angle of latitude and of longitude] (the angle of the ecliptic with the vertical of the moon) computed for \Nal{377}the {☾} standing in the eclipt. \emph{80} lin. 6 ff. (note 257); for the {☾} in the ascendant and the ecliptic at once \emph{81} (note 258); for the {☾} in the meridian and the ecliptic at once \emph{81-82} (note 258-259); its correction for the {☾} outside the ecliptic \emph{82} (note 260-266).

\LEnt angulus orientis seu orientalis [the angle of the east, or eastern angle] II, 257 n.

\LEnt anni quatuor partes [the four parts of the year] \emph{5} (lin. 27), \emph{6}; their lengths as observed by al-Battānī \emph{43} (note 212-213).

\LEnt anni collecti et expansi [the collected and the expanded years], what they are II, 199.

\LEnt anni hegirae [the years of the Hijra], their beginnings given by me according to the astronomical usage of the Arabs VIII n. 5.

\LEnt anni integri [complete years] (\emph{sinūn tāmmah}) = tropical years \emph{128}, \emph{148} (and n.); II, 295.

\LEnt anni siderei longitudo [the length of the sidereal year] according to the old Egyptian and Babylonian astronomers \emph{40} (with add. LXXIII and note 204-209); according to the astrologers who professed the trepidation \emph{127} (cf. annus tropicus); according to the old Indians and Persians 206-208, 209.

\LEnt anni tropici longitudo [the length of the tropical year] according to Hipparchus and Ptolemy \emph{40-42}, \emph{127}; according to al-Battānī \emph{42}, \emph{127}; according to the Arabs before him 210-211; according to the astrologers who professed the trepidation \emph{127} (note 304, cf. 204-209); — its conversion into Julian years see revolutiones annorum.

\LEnt annus Aegyptius seu vagus [the Egyptian or wandering year] \emph{70} lin. 31 and last.

\LEnt annus Arabum lunaris [the lunar year of the Arabs] \emph{66}; see signa.

\LEnt annus Coptorum [the year of the Copts], the same as the Roman year but counted from 29 August \emph{67} lin. 19-20, \emph{68} lin. 23 ff., \emph{69} lin. 7-21. — But the « years of the Copts » are wandering years from the epoch of the era of Dhū ’l-qarnayn \emph{70} lin. 30 ff., \emph{71} lin. 1, \emph{92-93}, cf. II, 205.

\LEnt annus fictus [the fictitious year] beginning on 1 ādhār (March) 246; vol. II, 222-223 and above all II, 227.

\LEnt annus Iudaicus [the Jewish year] XXXIII.

\LEnt annus peregrinus [the foreign year], that is, the Roman year of Spain.

\LEnt annus Persarum [the year of the Persians] \emph{67}; II, 314; see signa.

\LEnt annus Romanus (Iulianus) [the Roman (Julian) year] counted from 1 September \emph{67}, \emph{68}; see signa. — From 1 October II, 302 (note 316). — The Roman year of Spain, the foreign year II, 302 (note 314-316).

\LEnt anomalia [anomaly] has a double sense 213; see Sol, Luna, planetae.

\LEnt Antiqui [the ancients] see Veteres.

\LEnt Antoninus (Anṭūnīnūs) \emph{41}, \emph{124}.

\LEnt Antonius N. LVII; II, VIII and n.

\LEnt d’Anville II, 42, 45.

\LEnt \emph{anwā’}, the cosmical settings of the lunar mansions, 297 (and n. 1).

\LEnt \emph{al-‘anz}, \Gr{α} Aurigae, II, \emph{150} (Vh. 279 al-‘ayyūq), \emph{178}.

\LEnt \Gr{ἄφεσις} II, 354 n.

\LEnt apheta (\Gr{ἀφέτης}) 313-314, 315; see significator. — Locus apheticus seu hilegialis [the aphetic or hylegiacal place] 313.

\LEnt Apianus P. (Peter Bienevitz 1495-1552) 252 n. 1, 313 n.

\LEnt apogeum [apogee] of the eccentric and of the epicycle, designated by al-Battānī with the same word XLII n. 1. — See Sol, Luna, planetae.

\LEnt Apollinis caput [the head of Apollo], \Gr{α} Geminorum II, \emph{182} (note 290-291).

\LEnt Apollonius Pergaeus II, 342.

\LEnt Apollonius Tyaneus XXXI; II, XVI.

\LEnt apparitiones [appearances] see figurae novem, planetae.

\LEnt applicatio [application] (the joining of planets by a conjunction proper or by any of the four aspects) \emph{129-131}; when planets are said to be about to apply \emph{130} lin. 6-9, \emph{130-131} (note 305); the force of the light in applications \emph{130} (note 305-306).

\LEnt Apseudes (Afsawdis), king, \emph{41}.

\LEnt Aquarii stellae [the stars of Aquarius] II, \emph{164-166} (and add. 281).

\LEnt Aquilae stellae [the stars of Aquila] II, \emph{152} (and add. 279).

\LEnt Arae stellae [the stars of Ara] II, \emph{175} (and add. 283).

\LEnt Arabes [the Arabs], why they observe the new moon accurately \emph{85} (note 265-266 and add. LXXV and II, XVII); their calendar \emph{66-71} etc. (see aera, annus).

\LEnt Aratus 300 n. 4, 327.

\LEnt Archimedes XXIV, 9 n.

\LEnt Arcturus, \Gr{α} Bootis, see as-Simāk ar-rāmiḥ.

\LEnt arcuatio [taking the arc] of chords or of sines, what it is \emph{11}; of the ascensions, what it is \emph{28} lin. 15.

\LEnt arcus [arc] see chordae, sinus.

\LEnt arcus apparitionis [the arc of appearance] of the planets \emph{117}; II, 259, 260, 261; — of the fixed stars \emph{120} (note 285-286); — of the new moon see Luna nova. — Cf. arcus visionis.

\LEnt \Nal{378}arcus depressionis [the arc of depression] 269 (and n. 1), 270-271.

\LEnt arcus diurnus aut semidiurnus Solis [the diurnal or semidiurnal arc of the sun], found in two ways from the tables of ascensions \emph{28-29}; from the times of the hours \emph{29}; defined \emph{32} lin. 31-32; the greatest or the least from a given \Gr{φ} \emph{21-22} (note 180).

\LEnt arcus diurnus aut semidiurnus stellae [the diurnal or semidiurnal arc of a star] obtained from the declination \emph{32} (note 195).

\LEnt arcus lucis [the arc of light] 269, 270.

\LEnt arcus Lunae [the arc of the moon] in eclipses of the {☾} \emph{99-100} (note 275-276); in eclipses of the {⊙} \emph{109}.

\LEnt arcus morae [the arc of stay] 269 n. 1, 270.

\LEnt arcus revolutus sphaerae [the arc through which the sphere has turned] from the rising of the sun \emph{30} (note 189-191); from the setting of the sun \emph{34}; from the rising of a star \emph{34} (note 195-196); in the part of the tropical year that exceeds 365 days II, \emph{188} (note 295).

\LEnt arcus Solis [the arc of the sun] in eclipses of the {⊙} \emph{109}.

\LEnt arcus umbrae [the arc of the shadow] in eclipses of the moon \emph{99-100} (note 275-276).

\LEnt arcus versus [the versed arc] (the arc answering to a given versed sine) \emph{30–31}, \emph{34}.

\LEnt arcus visionis [the arc of vision] II, 256-257.

\LEnt Argelander Fr. W., passim in the notes II, 144-177, 273, 274-277.

\LEnt argestes (\emph{arghesṭūs}) II, \emph{92} (note 234).

\LEnt argumentum (\emph{ḥiṣṣah}) [the argument] of the azimuth 183; — of the declination of the sun or of the ecliptic \emph{13}; — of the difference of the day in the quadrant see dies.

\LEnt argumentum, the same as anomalia in some writers II, 226.

\LEnt ‘Arīb, the annals and the glossary, XX n. 1; II, 40, 322.

\LEnt ‘Arīb b. Sa‘d 297.

\LEnt Arietis stellae II, \emph{155} (cum add. 279).

\LEnt Aristarchus 208, 252; II, XXVII.

\LEnt Aristoteles 173, 272 (add. LXXV), 286.

\LEnt Aristyllus 299.

\LEnt Armanus XXXV n. 5; see Humenus.

\LEnt Arogus, king, II, \emph{2} (note 193).

\LEnt Arsames (whence Arsaḥ, Arsakh?) II, 194.

\LEnt Arses (Arsīs, Narses, Oarses) II, 193.

\LEnt Arsisochus II, 193.

\LEnt \emph{Art de vérifier les dates}, a book, 244 n. 2.

\LEnt Āryabhaṭa 293, 303 n. 1.

\LEnt \emph{ārya–siddhānta}, two books 206.

\LEnt Arzachel (Arzechel etc.) see az–Zarqālī.

\LEnt Aṣbagh b. as-Samḥ see Ibn as-Samḥ.

\LEnt ascendens (\emph{ṭāli‘}) [the ascendant], to find it from the arc through which the sphere has turned, by day \emph{30} lin. 36-38, by night \emph{34}; fuller precepts \emph{73}; from the distance of the {⊙} from the line of the midheaven \emph{31} lin. 1-5; from an observation of the {☾} or of another star \emph{34}; at the time of a nativity \emph{128-129}, \emph{148}.

\LEnt ascensiones\PrNote{1}{378}{By the Greeks and the Arabs the ascensions (oblique or right) of the sun and of the points of the ecliptic are meant. The ascensions of the stars that stand outside the ecliptic are designated by periphrases, as I have remarked II, 343.} [ascensions] in the climes (oblique ascensions) \emph{27-28} (note 187-189); tables II, \emph{65-66} (note 222). Their azimuth see amplitudo.

\LEnt ascensiones in sphaera recta [the ascensions in the right sphere] (right ascensions) \emph{13-14}; for convenience counted in the tables from the beginning of Capricorn \emph{14} (note 163-164, with add. LXXII and II, XVII, XXIV), 325; tables II, \emph{61-64} (note 221-222); tables for the decades of degrees of the ecliptic, beginning from 0° of Aries, II, \emph{58} (note 221), and their use \emph{150}; they are equal to the descensions of the opposite points \emph{27} lin. 14-16 (with emend. II, XX); they are equal to the ascensions in the cardine of the midheaven and the cardine of the earth (that is, in the meridian) \emph{132} and n. 2 (cf. 163-164).

\LEnt ascensiones rectae stellarum [the right ascensions of the stars] see stellae; — our formulas, given \Gr{λ} and \Gr{β}, II, 291.

\LEnt ascensiones in sphaerae quartis [the ascensions in the quarters of the sphere] that are cut off by the four cardines (the same as the direction of the significator), computed in two ways \emph{131-134} (note 314-317).

\LEnt ascensionum arcuatio [taking the arc of the ascensions], what it is \emph{28} lin. 15.

\LEnt ascensionum rectarum et obliquarum differentia [the difference of the right and the oblique ascensions], the ascensional difference, see dies.

\LEnt ascensionum tempora [the times of the ascensions] (degrees, minutes etc. of the equator), II, 336.

\LEnt ascensus graduum eclipticae [the ascent of the degrees of the ecliptic] see ortus.

\LEnt ascensus et descensus ordo [the order of ascent and descent] see ordines.

\LEnt Aselli [the Asses], \Gr{γ} and \Gr{δ} Cancri, see al-ḥimārāni.

\LEnt Ashenton J. see Iohannes Anglicanus.

\LEnt \emph{aṣl} in chronology see origo.

\LEnt aspectus [aspects] (opposition, trine, quadrature, sextile), what they are \emph{129}, \emph{130} lin. 6–8; why aspects take place \Nal{379}even if the latitude of the planets is neglected \emph{129} lin. 30–31; the computation of the rays in the aspects \emph{131} (note 307-309).

\LEnt Assemani (as-Sam‘ānī) Ios. Sim. XIII n. 6; II, XXIX.

\LEnt Assemani Sim. XLI n. 1.

\LEnt Assemani Steph. Evodius LXVI, LXVII; II, XII twice, XV.

\LEnt Assyriorum reges [the kings of the Assyrians] II, \emph{1-2}.

\LEnt astrolabium [the astrolabe] \emph{91} twice, \emph{142} lin. 4; its pole, horse and handle \emph{141} lin. 34-38 (note 319); its sights \emph{143}; its pole \emph{144} lin. 1, 7; the spherical astrolabe (\Gr{ὄργανον ἀστρολάβον}) 320; — the cities that are usually marked on Hispano-Arabic and African astrolabes II, 218; — a poetical description II, XVII-XVIII.

\LEnt astrologi [the astrologers] (\emph{aṣḥāb aṭ-ṭilsamāt}), on the trepidation of the fixed stars \emph{126-127} (note 298-303); their tropical year \emph{127} (note 304, cf. 204-209). — The astrologers of Ḥarrān XLIV.

\LEnt astrologica [astrological matters] in the books of the astronomers and of al-Battānī XLV.

\LEnt astrologica [astrological matters] II, 299 (note 309-314); see directio, proiectio radiorum, domus.

\LEnt astronomi [the astronomers] of the caliph al-Ma’mūn see al-Ma’mūn.

\LEnt astronomia [astronomy], its excellence \emph{5}; always capable of being perfected \emph{5}; books on it \emph{5}; astronomers \emph{9}; the astronomers after Ptolemy \emph{120-123}; the qualities of a good astronomer \emph{139}; the astronomers of the Arab West II, 226.

\LEnt ‘Atāb ad-dīn 154 n.

\LEnt \emph{atazir}, \emph{ataçir}, \emph{athacir} 314.

\LEnt \emph{attacium} in the Alfonsine Tables II, 231.

\LEnt Attarathyh (Aristotue) II, 310.

\LEnt Aurigae stellae II, \emph{150-151} (and add. 279).

\LEnt Autolycus 285.

\LEnt Avenares, Avenezra see Abrāhām ben ‘Ezrā.

\LEnt \emph{Avestā}, the book, 250.

\LEnt \emph{awǵ}, the apogee of the eccentric XLII.

\LEnt \emph{al-‘awwā’}, a lunar mansion, \emph{125}.

\LEnt \emph{āyīn-i-akbarī}, the book, see Abū ’l-faẓl ‘Allāmī.

\LEnt al-‘Aynī X.

\LEnt al-‘Ayyāshī II, XXIX, XXX n.

\LEnt \emph{al-‘ayyūq}, Capella, \Gr{α} Aurigae, \emph{178}, 279.

\LEnt \emph{azara} LXXVI.

\LEnt azimuth [the azimuth] of the altitude of the sun (or of any point of the ecliptic) \emph{23} (note 183); of the hours see horae; of the meridian, found with a style or by computation \emph{24-26}; of the risings and settings of the signs see amplitudo; of the moon \emph{35}, \emph{90-91}; of the qibla \emph{136-137} (note 318-319, to be corrected after II, XXVII); of the darkening and of the emersion see eclipses Solis and Lunae; of a star, found from the altitude and the declination \emph{35}; of the shadow \emph{23}. — It is counted from the E-W line 101 n. 8, 184.

\LEnt Babylonii et Chaldaei [the Babylonians and the Chaldaeans] (\emph{ahl bābil}) XXIX, \emph{40} (add. LXXIII, note 204-206, 208-209), 66 n., 216, 218, 236 n. 2, 250, 251 and n. 1, 292 n., 297, 299, 300, 301 twice, 302, 304; II, XIX twice, 256, 309, 310, 311, 312.

\LEnt Badia y Leblich D. II, 38.

\LEnt \emph{bahrām} II, 308 n.

\LEnt Baily Fr. XVII n. 1; II, 144-177 (especially 145 twice, 147, 151, 155, 156, 159, 164, 165, 168, 170, 174 three times, 175 twice), 184 twice, 185 five times, 186, 270-271, 272 several times, 273 several times, 276, 277 twice, 280 three times, 284 n., 285 n.

\LEnt Bailly J. S. XIV n. 2, XL, 56 n., 205, em. 216.

\LEnt al-Balādhurī 18 n. 11; II, 47, 49.

\LEnt al-Bal‘amī II, 313.

\LEnt \emph{al-baldah}, a lunar mansion \emph{125} (note 296).

\LEnt Baldi B. VII n. 2 (editions), XXVIII three times, LXXVIII, 158 n. 5; II, XI, 196.

\LEnt Baltasar II, 192 n.

\LEnt Baneth E. XXXIV n. 4.

\LEnt Banū Amāǵūr 159, 211, 214.

\LEnt Banū Hāshim II, \emph{5} (note 198).

\LEnt Banū Hilāl II, 199 n.

\LEnt Banū Mūsà ibn Shākir XLII, 159 and n. 1, 160, 208 n. 4, 211, 214, 292. — Muḥ. b. Mūsà b. Shākir 208 twice, 312 n. 4. — Aḥmad b. Mūsà 208, 211, 214.

\LEnt Banū az-Zayyāt VIII, XVII-XVIII.

\LEnt Bar ‘Alī II, XXIX, 384.

\LEnt Bar Bahlūl II, 192 n.

\LEnt Bardesanes II, XIX, 312, 331.

\LEnt Bareni XXVIII.

\LEnt Barhebraeus LXV, 45, 159, 169 three times, 177, 182, 216 n. 5, 236 twice, 242, 284, 292, 297, 299 three times, 321; II, XVII, XXV-XXVII, 255, 280, 287-288, 312, 334, 339, 353. — Not knowing Greek, or knowing very little of it, II, \Nal{380}287, 288 n. — His Syriac Chronicle II, XXIX, 193 twice. — Writing in Arabic, see Abū ’l-faraǵ.

\LEnt Barthold V. 172 n. 8.

\LEnt Bashyaṣī see Ēliyyāh.

\LEnt \Gr{βασιλίσκος} and, corruptly, \Gr{βασιλικός}, Regulus, \Gr{α} Leonis II, 280.

\LEnt Basset R. 171 n. 3; II, XXIX twice, XXX.

\LEnt Bates Henr. XXXV, 308-309, 314-315.

\LEnt \Gr{βαϑμός} 13 n. 2 (add. LXXI), see ordines.

\LEnt al-Battānī, his life as told by the Arabs VII-XI; remarks on these notices XI-XIX; the origin of the name unknown XII-XIV; his father XIV; whether he was a Sabian XIV-XVI; whether he belonged to the Shu‘ūbiyyah XLIII-XLIV; the book on the ascensions of the signs in the quarters of the heavens XIX, 315; the book on the quantities of the applications XIX-XX; the commentary on the Tetrabiblos XX-XXIII; nine writings wrongly ascribed to him XXIII-XXXI; the astronomical work XXXI-XXXII; the judgments on it of Orientals and Westerners XXXII-XLI; our judgment XLI-XLIX (emend. II, XVI-XVII); the two Latin versions XLIX-LVI; the Spanish version LVII-LX (with emend. II, VII-VIII); the Escorial manuscript LX-LXII (and II, VIII); the plan of the edition and of the translation LXII-LXIV (and II, VI-VIII); how he composed the book \emph{5-6}; his observations of the heavens \emph{42}, \emph{43}, \emph{44}, \emph{52} lin. 3-5, \emph{56-57}, \emph{58}, \emph{59} lin. 4-6, \emph{60-61}, \emph{65-66} etc.; — passages of his quoted by Abrāhām bar Ḥiyyā 287, 302-303; by Alpetragius 299; by Bate 308-309; by al-Bīrūnī 239, 266; by Ibn Hibintà 288-289; by Ibn Yūnus 158, 214, 235, 261, 283, 306; by al-Khāzinī 161, 269-270; in the Libros del saber de astronomia 158, 249, 308 four times; by al-Mas‘ūdī 166 n.; II, 197; by Rabiçag de Toledo 158; by Santritter 281 (cf. add. LXXV); by Sams Puchare II, 223; by aṣ-Ṣūfī 295-296, 297-298; II, 162 (n. 20), 163, 174; by Thābit b. Qurrah 301-302 (emend. LXXVIII-LXXIX); by Tycho Brahe 290, 294; by Yōsēph ben Elī‘ezer 293; by az-Zarqālī 217, 240, 308. — His elements in al-Ǵaghmīnī, Ibn as-Samḥ, al-Kharaqī 240. — Cf. Plato Tiburtinus, ar-Raqqah, Versio Hispanica.

\LEnt \emph{al-Bayān al-mughrib}, the book, II, 344.

\LEnt \emph{al-bayḍah} see globus caelestis.

\LEnt al-Bayḍāwī II, 195.

\LEnt Bayer J., his faulty letters in the constellation Ara II, 175; his letters II, 272-273.

\LEnt al-Bayhaqī see ‘Alī b. Abī ’l-Qāsim.

\LEnt \emph{beibeniae} stellae [the \emph{beibeniae} stars] XXX n. 8.

\LEnt Beigel G. W. S. II, 333.

\LEnt al-Bekrī II, XII, 39, 40, 41.

\LEnt Beleni, Belini (Apollonius Tyaneus) XXXI.

\LEnt Belot J. B. II, 355.

\LEnt Belshaṣṣar (Baltasar, Nericasolassarus) II, 192 and n.

\LEnt Bēlṭĕshaṣṣar II, 192 n.

\LEnt Benfey Th. 207.

\LEnt van Berchem M. II, 38, 370.

\LEnt Bereni XXVIII.

\LEnt Bessel Fr. W. 159, 292 n. 3.

\LEnt Betelgeuze, \Gr{α} Orionis see mankib al-ǵawzā’.

\LEnt Bethen, Bethem XXVIII-XXXI; II, XVI.

\LEnt Béziat L. LVI n. 2.

\LEnt Bhāskara see Siddhānta-śiromaṇi.

\LEnt \emph{bhukti} II, 324.

\LEnt Bianchini G. XXXVIII n. 6, 198 (cum emend. LXXIII).

\LEnt Björnbo A. A. II, XVI, em. 269-270; see Tabulae Pisanae, Thābit.

\LEnt Biot J.-B. 244.

\LEnt al-Bīrūnī, XXXIII three times, LXX. His \emph{Canon Mas‘ūdicus} 171 n. 6, 312; II, XIV, 193; — \emph{India} LXV, 165, em. 170 n. 8, 207, 213, 217 n., 284, 287-288, 292; II, XXVIII, 313 n., 324, 329 n., 331; — \emph{Chronologia} XXVI, LXV, LXXIII, LXXIV lin. 5, 67 n., 68 n., 207 four times, em. 208 n. 4, 215 twice, 216 n., 217 n., 218 n., 221, 243, 245 twice, 261, 292, 297, 301 (cf. LXXVIII and II, XIX em.), 304, 323; II, XXI, 191 twice, 192 several times, 193 several times, 194 several times, 195, 200 twice, 201 three times, 316, 322, 329 n., 334, 335, 337 n., 345 n., 353 twice, 354 n , 355; — the \emph{libellus astronomicus} [little astronomical book] LXV, 214, em. 239 twice, 288, 292 n.; II, XXVI n., XXVII; — the book \emph{at-tafhīm} II, 287, 330, 339, 342; — the book \emph{tasṭīḥ aṣ-ṣuwar} XXXIII (cf. add. II, XVI); — the book \emph{de fundamentis tabularum al-Khuwārizmī} [on the foundations of the tables of al-Khuwārizmī], translated into Hebrew, II, 373 n.

\LEnt \Nal{381}al-Biṭrūǵī see Alpetragius.

\LEnt Blanchet II, 218 n.

\LEnt Blanchinus see Bianchini.

\LEnt Blanco Soto XX.

\LEnt Blochmann H., em. 51 twice, em. 243 n. 3.

\LEnt Bode J. E. II, 272.

\LEnt Boetem XXVIII.

\LEnt Boll Fr. II, XVI, XIX twice, 269 and n. 3, 291 twice, 312 several times, 313, 351, 352 twice.

\LEnt Bonatti (Bonatus) G. XLII-XLIII n., 247 and n. 9; II, 349 n.

\LEnt Boncompagni B. XXIX n. 2, XXXV n. 2, LI, LVI.

\LEnt Bonfils see ‘Immānū’ēl ben Ya‘ăqōb.

\LEnt Bootis stellae [the stars of Boötes] II, \emph{147} (with add. 278). — Why the constellation is called \emph{al-‘awwā’} or \emph{aṣ-ṣayyāḥ} II, 347 n. 4.

\LEnt de Borbon F. LXII.

\LEnt Bosmans H. II, X.

\LEnt Bouché-Leclercq A. 129, 130 three times, 250, 251, 301, 305, 309 twice, 312, 314 twice; II, XX n., 196, 309 three times, 310 n., 312 twice, 313 twice, 330-331, 339 n., 355, 356, 357 n.

\LEnt Bozorg (\AR{بزرك}) b. Shahriyār 170.

\LEnt Brahe Tycho XXXVIII, 162, 214, 223, 224, 264, 290, 294; II, 225 n.

\LEnt Brahmagupta 207, 217, 218, 293; see Brahmasiddhānta.

\LEnt \emph{Brahma-siddhānta}, the book, 155, 206, 207 twice, 217, 218, 293.

\LEnt Brandel R. A. II, 47, 48 twice.

\LEnt von Braunmühl A. XXXVIII twice, XL, XLVI, XLVIII, 154 three times, 155 twice, 156 twice, 181, 182 twice, 183, 185 twice, 186, 191, 203 n. 1; II, X.

\LEnt Brockelmann C. VII, XV n. 4, XVII n. 3, XXV, XXVI n. 2, XXXIII n. 4, LXVI; II, X, XIV n. 1 and 5, em. XVIII n., em. XXII n., em. XXIV n., em. 196 n., 323 n., em. 325 n.; see al-Ǵayhānī.

\LEnt Browne Ed. XXVI n. 2.

\LEnt Brun J. II, 355 n.

\LEnt \emph{al-bu‘d al-awsaṭ} XLV (cf. XLII n. 1).

\LEnt \emph{Bughyat aṭ-ṭālib}, the book, II, XIII.

\LEnt \emph{buht}, \emph{buth} XLIII.

\LEnt al-Bukhārī II, 196 n.

\LEnt Bukhtanaṣṣar the first see Nabonassar.

\LEnt Bukhtanaṣṣar the third, Nabocolassarus II, \emph{1} (note 192).

\LEnt Bullialdus (Boulliau) Ism. XXXI n. 5, 159 n. 8, 214, 292 n. 7; II, 225 n.

\LEnt \emph{bulūqāmos}, the constellation Coma II, \emph{159}.

\LEnt al-Būnī LXVI, LXXVIII, LXXIX.

\LEnt Burgess E. 155, 217 twice.

\LEnt Burgess J. 206.

\LEnt \emph{al-buṭayn} \emph{125}, 295 (add. II, XXI).

\LEnt Byzantini [the Byzantines], whether they knew al-Battānī XXXVII; called Romans by the Arabs II, 203.

\LEnt Caelum imum [the lower midheaven], « the cardine of the earth » 248.

\LEnt Caelum medium [the midheaven], \Gr{μεσουράνημα}, « the cardine of the midheaven » 248.

\LEnt calculatores [the calculators] (\emph{aṣḥāb al-ḥisāb}) \emph{22} lin. 17.

\LEnt \emph{Calendrier de Cordoue}, the book, 297; II, 354.

\LEnt Callippus 300 n. 4.

\LEnt Camaterus Ioh. II, 312 n.

\LEnt Campanus (Giov. Campano) 247 twice.

\LEnt Canal J. LXXIII.

\LEnt Cancri stellae [the stars of Cancer] II, \emph{158} (and add. 280).

\LEnt Canis maioris stellae [the stars of Canis Major] II, \emph{171-172} (and add. 282).

\LEnt Canis minoris stellae [the stars of Canis Minor] II, \emph{172} (and add. 283).

\LEnt canna perforata [the pierced reed] see tubus.

\LEnt \emph{Canon regum} [the Canon of Kings] of Ptolemy and of his continuators II, 191-196.

\LEnt Canopus, the star, see Suhayl.

\LEnt Cantor M. XL, 154 three times, 155, 156, em. 184-185, em. 191, 203 n. 1, 326 n.

\LEnt Capella, the star, see al-‘anz.

\LEnt Capella see Martianus.

\LEnt caput Lunae [the head of the moon] \emph{50}, \emph{75-76} (note 250).

\LEnt carbas (?), a wind, II, \emph{92} (note 235).

\LEnt cardines geniturae [the cardines of the nativity] 248.

\LEnt Carra de Vaux XLIII n. 6, 161 n. 2, 183, 224 twice, 248; II, 196 n.

\LEnt Casiri M. VIII n. 2 and 13, IX n. 2, LXI n. 2, LXVI, 160, 303 n. twice, 308, 310 n. 1; II, XIII, 353.

\LEnt Cassianus II, 45.

\LEnt Cassiopeae stellae [the stars of Cassiopeia] II, \emph{149-150} (and add. 279).

\LEnt casus astrologicus [the astrological fall] II, 314.

\LEnt \emph{Catalogus codd. astrolog. Graecorum} XXXI n. 5, XXXV n. 5, XLIV, LXXI; II, XIX, 196 twice.

\LEnt \emph{catha} 165.

\LEnt cauda Lunae [the tail of the moon] \emph{50}, \emph{76} (note 250).

\LEnt Caussin XXXII n. 3, LXVI (cf. II, XVII), 42 n. 2, \Nal{382}44 n. 3, 157 n. 4 and 5, 158, 159 several times, 209 n. 3, 210-211, 213, 214 several times, 216, 218, 219 several times, 221, 224, 226, 235, 239, em. 241, 242, em. 261 twice, em. 283 n., 292 n. twice, 293 twice, 298, 306; II, 48.

\LEnt Caussin de Perceval A. P. II, 200.

\LEnt el-Cazwini see al-Qazwīnī.

\LEnt Cedrenus II, 203.

\LEnt Censorinus 67 n. 5.

\LEnt Centauri stellae [the stars of Centaurus] II, \emph{173-174} (and add. 283).

\LEnt \emph{Centiloquium Bethem} XXVIII-XXXI.

\LEnt \emph{Centiloquium} of Ptolemy see Ptolemaeus.

\LEnt centrum (\emph{markaz}) [the center] of the planets see planetae.

\LEnt Cephei stellae [the stars of Cepheus] II, \emph{146} (and add. 278).

\LEnt Černik XIII n. 5.

\LEnt Ceti stellae [the stars of Cetus] II, \emph{168} (and add. 282).

\LEnt \emph{çeuçahat} 250.

\LEnt Chaldaei [the Chaldaeans] see Babylonii.

\LEnt Chasles M. 155 n.

\LEnt Chesney Fr. R. XVI, 210, 226; II, 40, 41, 49, 54.

\LEnt chordae circuli [the chords of the circle] \emph{9-11} (note 153-154); he very rarely uses whole chords 11 n. 2; by the name of chords he designates the sines \emph{10-11}; the Indian origin of the name 155.

\LEnt Chosroes the second, Abarwīz II, 199 n.

\LEnt \emph{Chronicon Cantabrigense} II, 202 n. (the author is rather a Muslim, using Christian and Muslim sources).

\LEnt \emph{Chronicon Samaritanum} II, XXIII-XXIV.

\LEnt chronologia [the chronology] of the Arabs, the Copts, the Persians, the Romans \emph{66-71}; II, \emph{7-18}, 300-305; see aera, annus, khalifae, menses, reges, signa.

\LEnt \Gr{χρόνος}, the same as annus [year] among the Byzantines II, 223 n.

\LEnt Chrysococces G. XXXI n. 5, 159, 292; II, 329, 339.

\LEnt Chwolsohn (or Chwolson) D. VII, IX n., X, XIII-XIV, XV n., XVI n., XIX n., XXIV twice, LXX; II, 41.

\LEnt circulus [circle], \Gr{κύκλος}. what it is 71 n. 9; its division \emph{6-7} (with add. LXX); the ratio of the diameter to the circumference \emph{9}; see deflectens, excentricus, pareclipticus.

\LEnt circulus positionis [the circle of position] 247, 311 n. 3.

\LEnt Clemens Alexandrinus LXXIV.

\LEnt Cleoxenus 272.

\LEnt Colebrooke H. 293, 303 n. 1.

\LEnt color [the color] of some stars II, 283-289.

\LEnt Columella 300, 301.

\LEnt Coma Berenices see adh-dhu’ābah.

\LEnt comparativus [the comparative] for the superlative among the Latin writers of the Middle Ages XXXI n. 1.

\LEnt coniunctio [conjunction] not counted among the astrological aspects \emph{129} (and n. 10); the true conjunction or bodily meeting \emph{129-130} (note 305).

\LEnt coniunctiones Solis et Lunae [the conjunctions of the sun and the moon] see syzygiae.

\LEnt Conti Rossini C. XV n. 5.

\LEnt Copernicus N. XXXVIII.

\LEnt Copti [the Copts] (\emph{al-Qibṭ}), their months \emph{67} (add. LXXIV, and 209 n. 3, 243); they count the year from 29 August, and so are three days ahead of the Egyptian Greeks at the beginning of the year (every fourth year, two) \emph{68} lin. 23 ff., \emph{69} lin. 7-21, \emph{93} lin. 6, 244-245; their Alexandrian era \emph{68} lin. 23-32, \emph{69} lin. 8-22 (note 244-245); the other eras of the Copts see aera; their fixed year see annus; their intercalation 245; yet the Coptic years are wandering years from Nabonassar \emph{70-71}, or from Dhū ’l-qarnayn \emph{70} lin. 30-35 and II, 205.

\LEnt Cor Leonis [the Heart of the Lion] see Regulus.

\LEnt Cor Scorpii [the Heart of the Scorpion] see qalb al-‘aqrab.

\LEnt Cora G. II, 38, 209.

\LEnt Coranus see Qorānus.

\LEnt Coronae australis stellae [the stars of Corona Australis] II, \emph{175-176} (and add. 283).

\LEnt Coronae borealis stellae [the stars of Corona Borealis] II, \emph{147} (and add. 278).

\LEnt corporeus congressus, corporaliter congredi [bodily meeting, to meet bodily] \emph{129-130} (note 305).

\LEnt Cortés J. LVII; II, VIII.

\LEnt Corvi stellae [the stars of Corvus] II, \emph{172-173} (and add. 283).

\LEnt cosecantes [the cosecants] in Ḥabash 182.

\LEnt cosinus [the cosine], called « the chord of the complement » by al-Battānī, 11 n. 1 (where for « of the complement » read « of the double complement »); the cosine theorem 184-185.

\LEnt cotangentes [the cotangents] 181-182; see trigonometria.

\LEnt Crateris stellae [the stars of Crater] II, \emph{172} (and add. 283, and the supplement from the Spanish version 277).

\LEnt Cruttenden C. J. II, 44.

\LEnt cubitus Arabicus [the Arab cubit] 144 n. 3.

\LEnt culminatio [culmination] (\emph{tawassuṭ as-samā’} « to stand in the midheaven »): the culminating point of the ecliptic \Nal{383}to be found from the ascendant, by the tables of ascensions \emph{14} (note 163-164); to find the point of the ecliptic that culminates together with a given star from the \Gr{β} and \Gr{δ} of the star \emph{31-32} (note 193-195; our formulas II, 291); the point of the ecliptic that culminates with a star, from the given azimuth of the rising or setting of the star and the degree that rises with the star \emph{35-36} (note 196-197); tables of the degrees that culminate with the principal stars II, \emph{178-186} (note 289-294). — The difference of culmination, or of the transit of a star through the midheaven \emph{32} (note 194).

\LEnt Cumont Fr. XXXV n. 5; II, XIX.

\LEnt cupola Terrae [the dome of the earth] see fornix.

\LEnt Curtze M. XXXI n. 1, LV, LVI, LXXIII, em. 182.

\LEnt Cusa S. II, 201 n., 325, 326.

\LEnt Cusanus N. XXXVIII.

\LEnt Cygni stellae [the stars of Cygnus] II, \emph{149} (and add. 278).

\LEnt cyphrum [the cipher] (0), sometimes indicated by the negation \emph{lā} and wrongly read as 31 II, VI, 215 n., 217 n., 266, 271.

\LEnt \emph{ad-dabarān} see Aldebaran.

\LEnt Ḍa‘fī T. see Agnellini.

\LEnt \emph{aḍ-ḍafīrah} 295.

\LEnt \emph{dahaǵ} II, 310.

\LEnt ad-Damīrī II, 195.

\LEnt Dantes Alighieri 16 n. 1.

\LEnt Danti Ign. 162.

\LEnt Dāqiyānus see Decius.

\LEnt Dārā son of Dārā see Darius [filius] Arsakh.

\LEnt \emph{darīǵān} see facies.

\LEnt Darius Hystaspis 207.

\LEnt Darius [filius] Arsakh [Darius son of Arsakh], Darius the third, II, \emph{2} (note 193-194).

\LEnt Darius Medus [the Mede] (al-ādharī), Nabonadius II, \emph{2} (note 192-193).

\LEnt decanus [decan] see facies.

\LEnt Decius II, \emph{2} (note 195 and add. XXIX-XXX).

\LEnt declinatio Solis aut puncti ecclipticae [the declination of the sun or of a point of the ecliptic] is distinguished from the declination of a star outside the ecliptic 2 n. 6; its computation \emph{12-13} (note 162); tables II, \emph{57-58} (note 221); the declination of the sun varies slowly near the solstices \emph{24} (note 185-186), \emph{41} lin. 7; the ascent and descent of the sun in declination \emph{13} l. 15-18 (note 162-163 and add. LXXII); the orders of the declination of the sun in the ascent and the descent \emph{13} (and n. 2) and II, \emph{58} (note 221). — The declination of a star found from its given longitude and latitude \emph{31-32} (note 192-193); from the azimuth of its rising or setting and the degree of the ecliptic that rises with it \emph{35-36} (note 196); the declinations of the principal stars II, \emph{178-186} (note 289-294).

\LEnt declinatio [secunda] punctorum eclipticae [the (second) declination of the points of the ecliptic] \emph{32} and n. 1 (note 192 n. 1), \emph{37} and n. 1, 193, 199.

\LEnt declinatio, inclinatio epicycli planetarum inferiorum [the declination, the inclination of the epicycle of the inferior planets] II, \emph{141}, 249, 250-251.

\LEnt declinatio aequata [the equated declination], in a spurious passage \emph{36-37} (note 197-198).

\LEnt declivitas epicycli [the declivity of the epicycle] (the elongation from a given point of the eccentric) \emph{52} and n. 6, \emph{64} lin. 5-6, \emph{65} lin. 8 and 14.

\LEnt deferens (excentricus) Lunae [the deferent (eccentric) of the moon] \emph{50-54} (and II, 223); its semidiameter \emph{52} lin. 27-28.

\LEnt deferens (excentricus) planetarum [the deferent (eccentric) of the planets] \emph{63}, \emph{64}; of the superior planets and of Venus II, 238-239; of Mercury II, 243; the direction of the apsides of the deferent II, 239, 248-249 n.; its deviation or inclination in the superior planets II, 247, 254, 255; the deviation in the inferior ones II, 249, 254, 255.

\LEnt deflectens seu obliquus Lunae [the deflecting or oblique circle of the moon] \emph{50}, \emph{51} lin. 5; II, 223.

\LEnt deflectens seu obliquus planetarum [the deflecting or oblique circle of the planets] \emph{63}, \emph{64}; cf. deferens.

\LEnt deiectio astrologica [the astrological dejection] II, 314.

\LEnt Delambre J.-B. XVII n. 1, XXXVIII n. 1, XL, XLV, XLIX, LX, LXIII, LXIX, 12 n., 44 n., 56 n., 97 n., 121 n., 136 n., 153 n., 157 n., 158 n., 164, 181-182, em. 182 n., 183, 184 twice, 186 three times (em. n. 3), em. 191, 192, 193 twice, em. 194-195, em. 198 four times (cf. LXXIII), 199, em. 200, em. 201 n., 204, em. 213 twice, 214 n., 215, em. 216 twice, 218 n., 221, 222, 223 twice, 236 twice, 237, 238 twice, em. 241 n., 244 n., em. 245 n., em. 246, em. 247, em. 248, 249, em. 252 twice, 264 and n., 286 twice, 292 n., 293, 298, 301 n., 303 n., 313 n.; II, 42, 155, 164, 206, 220, 221, 226 three times (em. n. 2), 231, 232, 233 n., 235 n., 239 n., em. 254, 258, 272, 296.

\LEnt Delisle L. XXVII.

\LEnt \Nal{384}Delphin G. II, 202 n.

\LEnt Delphini stellae [the stars of Delphinus] II, \emph{153} (and add. 279).

\LEnt Democletus 272.

\LEnt Demophilus II, 311, 312.

\LEnt denominare [to denominate] see sammà; what denominatio is among the Western Arabs 326 (add. LXXIX-LXXX).

\LEnt \emph{deqansā} (pl. \emph{deqansē}) II, 312. — Bar ‘Alī (beginning of the 10th century AD), ed. Hoffmann 114, writes \RtoL{\Wd{SY}{ܕܵܩܹܢܣܵܐ}} (Payne-Smith \RtoL{\Wd{SY}{ܕܳܩܶܢܣܳܐ}}) and translates it \AR{الكواكب الثابتة}.

\LEnt Derenbourg H. XX; II, 370.

\LEnt \emph{Description de l’Égypte}, the book, II, 43, 44, 45 twice.

\LEnt deviatio deferentis planetarum [the deviation of the deferent of the planets] see deferens.

\LEnt Devic M. L n. 2.

\LEnt adh-Dhahabī XII, XIII n. 4.

\LEnt \emph{dhanab al-asad}, \Gr{β} Leonis, II, \emph{178}.

\LEnt \emph{dhāt ash-shu‘batayn} 321.

\LEnt Dhū ’l-qarnayn, why Alexander the Great is so called LXXIV; see aera.

\LEnt \emph{adh-dhu’ābah}, the constellation Coma \emph{125} twice (and n. 1), \emph{126}, 295 several times; \emph{bulūqāmos}, \emph{adh-dhawā’ib} II, \emph{159}.

\LEnt diametri divisio [the division of the diameter] \emph{9}; its ratio to the circumference \emph{9}.

\LEnt diametri apparentes [the apparent diameters] of the heavenly bodies \emph{123} (note 290-291 and II, XXV-XXVI).

\LEnt diametri [diameters] see planetae, stellae.

\LEnt \emph{Dictionary of the tecnical terms} see at-Tahānawī.

\LEnt Didier Ch. II, 45.

\LEnt dies astronomicus [the astronomical day], counted from noon [or from midnight] \emph{48} (note 221), \emph{72} and n. 6; II, 200.

\LEnt dies civilis [the civil day], counted from sunset among the Muslims 265 n. 1, 269 n. 5; II, 200.

\LEnt dies [the day], its varying length \emph{16-17}, see nychthemerum; the longest day found from the latitude of a city \emph{21-22} (note 180); the day of the beginning of Cancer is the longest day [in the northern hemisphere] \emph{22} lin. 15-16; to find the amplitudes from the longest day \emph{20} (note 177-178); from the same, the altitude of the pole or the latitude of the city \emph{21} (note 179); a table of the longest days for various latitudes II, \emph{59} (note 221); the longest day in the cities of Mekkah, Baghdād, Ḥarrān II, \emph{67}. — The argument of the difference of the day in the quadrant of the circle [that is, the ascensional difference for the points of the ecliptic] \emph{27} (note 187-189 with emend. II, XXIV). — Half the difference of two days see semidifferentia.

\LEnt dies dubitationis [the day of doubt] among the Muslims 265-266 (add. LXXV and II, XVII).

\LEnt Dieterici Fr. 286 n.

\LEnt differentia ascensionalis [the ascensional difference] of the points of the ecliptic (« the argument of the difference of the day in the quadrant of the circle ») \emph{27} (note 187-189 and II, XXIV); of any star (« the difference of the quadrant of the circle of the star ») \emph{32} lin. 35 ff. (note 195).

\LEnt differentia horizontis [the difference of the horizon] see horizon.

\LEnt differentia duorum dierum [the difference of two days] see semidifferentia.

\LEnt differentia transitus stellae per medium Caelum [the difference of the transit of a star through the midheaven], [that is, the difference between the AR of the star and the AR of the degree of the longitude of the star] \emph{32} (note 194-195).

\LEnt digitus [digit], the twelfth part of the gnomon by which the astronomers measure the shadows, \emph{22}, \emph{23} (note 182); II, \emph{60}.

\LEnt digitus [digit], the twelfth part of the diameters of the sun or the moon, for computing the magnitudes of eclipses, in eclipses of the moon \emph{97-98} and II, \emph{89} (note 231); in eclipses of the sun \emph{107-108}, \emph{110-111} and II, \emph{89} (note 231).

\LEnt ad-Dimashqī 171; II, XII, XXIII n., XXVIII, XXX, 40, 48 twice, 49, 201 n., 331 and n., 332, 333, 341.

\LEnt dioptra see alhidada.

\LEnt directio astrologica [the astrological direction] (\Gr{ἄφεσις}, \emph{tasyīr}) \emph{40} lin. 21 (where « directiones » would have been better than « profectiones »), \emph{131} lin. 8, \emph{134} (the last three lines); its computation see ascensiones in sphaerae quartis, and the spurious appendix F (\emph{149}, note 325); what it is 313-314; among the Arabs distinguished from the profection 314, 325.

\LEnt directio [the direction] of the qibla and of Mekkah see azimuth.

\LEnt distantia a circulo aequinoctiali [the distance from the equinoctial circle] see declinatio stellae.

\LEnt distantia ascensus initii Cancri [the distance of the rising of the beginning of Cancer] from the point of the equinoctial rising [= the solstitial amplitude] \emph{21} lin. 19-20, cf. 179; from the north point [= the solstitial amplitude + 90°] \emph{21} lin. 19-20 (note 179).

\LEnt distantia Lunae a centro Terrae [the distance of the moon from the center of the earth], the greatest according to Ptolemy \emph{60}; that needed for total eclipses of the sun to happen according to al-Battānī \emph{61}; its (« the lunar hypotenuse's ») computation at the mean syzygies \emph{78} (note 253-254); its computation \Nal{385}outside the syzygies \emph{78-79} (note 254-256, cf. \emph{120}); found from the given zenith distance and parallax of altitude \emph{85} (note 264-265).

\LEnt distantia Solis a centro Terrae [the distance of the sun from the center of the earth] according to Ptolemy \emph{59-60}; variable according to al-Battānī \emph{61} (cf. \emph{80-81}, \emph{121} and note 257-258); its computation at any time \emph{79} (note 256); its distance from the line of the midheaven \emph{30} lin. 39-40, \emph{31} lin. 12-15.

\LEnt distantia gradus [longitudinis] stellae [the distance of the degree (of longitude) of a star] from the beginning of Cancer or of Capricorn [= the hour angle contained by the longitude of the star and either point, the difference between the AR of the degree of the longitude of the star and the AR of the point] \emph{32} lin. 7-12.

\LEnt distantia stellae [the distance of a star] from the line of the midheaven, computed in two ways [= the hour angle cut off by them, the difference between the AR of the star and the AR of the midheaven] \emph{34-35}, \emph{132-133} (cf. note 315-316); from the ascendant or the descendant \emph{35} lin. 5-10, \emph{133} lin. 24-26; the distance of a star from another, on the great circle drawn through both \emph{37-40} (note 200-204); the distance from the circle of position of another star see ascensiones in Caeli quartis.

\LEnt distantia zenithalis [the zenith distance], see altitudo (of which it is the complement).

\LEnt distantia zenithalis Lunae [the zenith distance of the moon] standing in the ecliptic \emph{79} (note 256); the correction for the moon outside the ecliptic \emph{82} (note 259-260).

\LEnt distantiae [the distances] of the heavenly bodies and of the spheres from the earth, in semidiameters of the earth \emph{120-123} (note 286-289 and add. II, XXV-XXVII).

\LEnt divisio [division], what it is \emph{8}; of sexagesimal fractions \emph{8-9}.

\LEnt domicilium [the domicile] of the sun, the moon, the planets II, 299 (note 313).

\LEnt domus caelestes duodecim [the twelve celestial houses] \emph{73-74} (note 246-249).

\LEnt Donado G. B. LX-LXI.

\LEnt Dormientes septem Ephesi [the Seven Sleepers of Ephesus] II, 195.

\LEnt Dorn B. 172 n. 4; II, XXIV n., 48, 50, 325, 329, 340, 341, 345 twice, 346, 356.

\LEnt dorogen see adorogen.

\LEnt Dorotheus Sidonius (1st or beginning of the 2nd century) XXVI, 309; II, 309 n., 313.

\LEnt Doughty C. M. II, 38.

\LEnt Doutté Edm. II, 202 n. twice.

\LEnt Dozy R. P. VIII n. 13, XI n. 7, 291; II, VII n., 219 n., 286, 322, 324 twice, 325, 326 five times, 327 three times, 329 several times, 331 twice, 332 several times, 333 several times, 334, 336, 337, 339, 340 twice, 341 several times, 342 twice, 344 twice, em. 345 several times, 346 three times, 347, 348 twice, 349 twice, 350 several times, 351 twice, em. 352 three times, 353, 354 twice (em.), 356 n., 357, 358 three times.

\LEnt Draconis stellae [the stars of Draco] II, \emph{146} (and add. 278).

\LEnt \emph{drekkāṇa} II, 310 n. 6.

\LEnt Dunthorne R. XXXIX-XL.

\LEnt eclipses [eclipses], the conditions of them that Ptolemy took in computing the distances and diameters of the {⊙} and the {☾} are not right \emph{55-56}; the ecliptic limits II, \emph{32} (note 207-209, where emend.), \emph{88}; tables for computing eclipses II, \emph{88-91} (note 231-232); the uncertainty of the ancients in fixing the beginning of an eclipse 233-234; the five times of eclipses II, 336; the digits of eclipses II, 341.

\LEnt eclipses Lunae [eclipses of the moon] observed by Ptolemy and al-Battānī \emph{51-52}; their cause \emph{54-55}; two observed by al-Battānī \emph{57} (note 230-234); under what conditions they happen \emph{96-97}; their computation \emph{96-104}; — the digits and the times of the phases computed \emph{97-99} (note 275); the same derived from the tables \emph{101}; the same drawn \emph{102-103}; — the image of the eclipse \emph{102-104}; the surface of the disc hidden \emph{99-100} (note 275-276); — the inclination to the ecliptic and the azimuth of the darkening and of the emersion computed \emph{100-101}; derived from the tables \emph{101-102}; drawn \emph{103-104}; table II, \emph{89} (note 231-232).

\LEnt eclipses Solis [eclipses of the sun], their cause \emph{55}; two observed by al-Battānī \emph{56-57} (note 226-229, 232-234); annular ones \emph{58} (note 236-237); when they can happen \emph{104}, \emph{106} lin. 22-26 (note 281 and emend. LXXV) and lin. 36-37; their computation \emph{104-113} (note 277-282); — the digits and the times of the phases computed \emph{107-108}; the same derived from the tables \emph{110-111}; table II, \emph{89} (note 231); the surface of the disc hidden \emph{108-109}; the same derived from the tables \emph{111-112}; — the image of the eclipse \emph{112-113}; — the inclination to the ecliptic and the azimuth of the darkening and of the emersion computed, derived from the tables and drawn \emph{112-113}; table II, \emph{89} (note 231-232).

\LEnt ecliptica [the ecliptic], its obliquity \emph{5} (and n. 9), \emph{12} (note \Nal{386}157-162 and emend. LXXVIII-LXXIX); II, XXI-XXII; the point of the ecliptic that rises or sets together with a given star \emph{33} (note 195) and II, 291-292; a table of the points that rise or set with the principal stars II, \emph{178-186} (note 289-294); see ascensiones, culminatio, declinatio. — « The degree of the ecliptic in which a star is found » = the longitude of the star.

\LEnt al-Edrīsī 18 n. 12, 171 n. 3; II, 37, 47, 48 twice, 49, 219 n., 331.

\LEnt \emph{efegion} 282 (cf. XXXVII n.).

\LEnt \emph{effregion}, \emph{efregion} XXXVII n., 282.

\LEnt Eidenschenk II, 331.

\LEnt elementa quatuor [the four elements] \emph{120}.

\LEnt \emph{elgeib} 154-155.

\LEnt Elias Misrachi (Mizrāḥī) LXXI n. 1.

\LEnt Ēliyyāh ben Mōsheh Bashyaṣī (\RtoL{\Wd{HE}{בשיצי}}) XXXIV.

\LEnt Elliot H. M. II, 44, 51, 52.

\LEnt Elmacinus (al-Makīn), translated into Ethiopic, II, 193.

\LEnt \Gr{ἔγκλισις τοῦ ἐκκέντρου, ἔγκλισις τοῦ ἐπικύκλου} in the inferior planets II, 249.

\LEnt epagomenae [the epagomenal days] see additicii dies.

\LEnt epicyclus (\emph{falak at-tadwīr}) [the epicycle], its hypothesis for explaining the true motion of the sun \emph{45-46} (note 219); the semidiameter of the epicycle of the sun, or the eccentricity of the solar orbit \emph{45-46}, \emph{48}, \emph{61} lin. 14.

\LEnt epicyclus Lunae [the epicycle of the moon] \emph{50-54}; II, 223; its declivity [that is, the elongation from the line of the sun] \emph{51}, \emph{52}; its semidiameter, which is the sine of the simple equation \emph{48} lin. 1 and 17 (note 220-221), \emph{51} last line but one.

\LEnt epicyclus planetarum [the epicycle of the planets] \emph{63-65}; II, 238-239; its semidiameter, which is the sine of the mean equation \emph{48} lin. 1 and 18-20 (note 220-221), \emph{64} lin. 4 (emend. II, XX); its declivity [that is, the elongation of the center of the epicycle from the apogee of the eccentric] \emph{64} lin. 5 and n. 3, \emph{65}; II, 328; — its true and mean apogee \emph{64}, \emph{65} (cf. 114 n. 2); II, 239; — the inclination of the epicycles of the superior planets II, 239 n., 247, 255; the inclination and the obliquity (reflexion) of the epicycles of the inferior planets \emph{115}; II, 239 n., 249-250, 250-253, 255.

\LEnt \Gr{ἐπίληψις}, the longitude of the apogee of the eccentric in Theon of Alexandria II, 266 n.

\LEnt Equulei stellae [the stars of Equuleus] II, \emph{153} (add. 279).

\LEnt equulus astrolabii [the horse of the astrolabe] \emph{141} lin. 37 (note 319).

\LEnt Eratosthenes 159 n. 9, 160 and n., 161.

\LEnt ‘ērek \RtoL{\Wd{HE}{עֵרֶךְ}} LXXX.

\LEnt Eridani stellae [the stars of Eridanus] II, \emph{170} (and add. 282).

\LEnt errores in observationibus [errors in observations] \emph{139}.

\LEnt \Gr{ἔτος}, a period of years among the Byzantines II, 223 n.

\LEnt Euclides 38 n. 1, 276, 287; II, XXV twice, 246 n.; why he set out the proposition of the pentadecagon 161 n. 3 (and add. II, XXI-XXII).

\LEnt Euctemon 41 n. 6, 300 n. 4.

\LEnt Eudemus II, XXII.

\LEnt Eudoxus 285 n. 2, 300 several times; II, XIX-XX.

\LEnt Eulerus L. 162.

\LEnt euronotus II, \emph{92} (note 234).

\LEnt Eusebius II, 193.

\LEnt Euting J. 14 n. 2.

\LEnt Eutychius II, 192 n., 193 three times, 194.

\LEnt evectio [the evection] II, 225.

\LEnt exaltatio [the exaltation] II, 299 (note 313-314).

\LEnt excentricitas orbitae Solis [the eccentricity of the orbit of the sun] \emph{44} lin. 12-13 (note 213-214), \emph{47} lin. 5-6; its secular variation asserted by az-Zarqālī 214. — The eccentricity of the orbit of the moon \emph{52} lin. 11-29. — The eccentricity from which the equations of the anomaly and of the center of the planets arise \emph{64} lin. 9-10; bisected by Ptolemy (except that of Mercury) XXXIX n. 1.

\LEnt excentricus [the eccentric] for explaining the true motion of the sun \emph{45}, \emph{47}; the eccentric of the moon \emph{50-54} and II, 223; its semidiameter \emph{52} lin. 27-28; — the eccentric of the planets \emph{63}, \emph{64}; see deferens planetarum.

\LEnt facies astrologica [the astrological face] II, 299 (note 310-312).

\LEnt \emph{faḍl ad-dawr} 211.

\LEnt Fagnan E. II, 344 n.

\LEnt Fakhr ad-dīn ar-Rāzī II, XXIII.

\LEnt falx Lunae [the crescent of the moon] see Luna nova.

\LEnt \emph{fam al-ḥūt al-ǵanūbī}, \Gr{α} Pisc. austr., II, \emph{165} (and 282 nr. 18 Piscis).

\LEnt familiaritates (\Gr{οἰκειώσεις}) seu dignitates [the familiarities or dignities] of the sun, the moon, the planets with the parts of the zodiac II, 309.

\LEnt \emph{al-fard}, \Gr{α} Hydrae, \emph{125}, \emph{126}, 295 several times

\LEnt \emph{al-fargh al-mu’akhkhar} and \emph{al-fargh al-muqaddam} \emph{125} (note 296 and II, XXI).

\LEnt \Nal{387}al-Farghānī (Alfraganus) XLIV n. 4, LVII, LXV, LXXI n. 2, LXXVI, 16 n., 45 n., 67 n., 157 (the book on the astrolabe), 158 three times, 221 (em. n. 1), 237, 243, 244, 252 twice, 268, 286 twice, em. 287, 290, 292, 297, 319; II, XXVII, em. 50 three times, em. 51 n., 52, 333, 350, 351.

\LEnt \emph{al-farwardaǵān} \emph{67}.

\LEnt \emph{ferīǵiyūn} XLIII, \emph{115} (note 282); II, \emph{140} in the margin.

\LEnt figura sector [the sector figure] 192 n. 2.

\LEnt figurae novem [the nine figures], or the risings, culminations, settings of the stars with respect to the sun \emph{118-120} (note 284-285 and II, XXV), \emph{126} lin. 26-27.

\LEnt fines astrologici [the astrological bounds] see termini.

\LEnt Finḥās b. Ṭāṭā al-‘Ibrānī II, XXVIII.

\LEnt Firmicus Maternus I. XXVIII (editions), 247 twice, 305 n.; II, XIX, 309 twice, 310, 311, 312, 313, 339, 353.

\LEnt al-Fīrūzābādī XII-XIII; see al-Qāmūs.

\LEnt al-Fishtālī (Sulaymān b. Aḥmad) II, 353 n.

\LEnt Flamsteed J. II, 272-273.

\LEnt Fleischer H. L. II, 286, 320 three times, 321 n., 322, 323, 326, 331, 341 twice, 346 and n.

\LEnt Flügel G. XIV n. 2, XXVI n. 1; II, 196.

\LEnt Fluvii ultima [the last of the River] (\Gr{α} or \Gr{ϑ} Eridani) \emph{120}; II, \emph{170} (and n. 2), \emph{179}.

\LEnt fornix (cupola) Terrae [the dome of the earth] \emph{17} (note 165), \emph{141} lin. 9 and 14.

\LEnt Foy K. II, 39.

\LEnt fractiones sexagesimae [sexagesimal fractions] see gradus.

\LEnt Fraehn C. M. II, XXIII n.

\LEnt Fréret 205.

\LEnt Friedlaender I. II, 322, 324, 329, 334 several times, 336, 348 twice, 349, 351 twice, em. 352, 355, 356 n.

\LEnt al-Ǵabartī 266 n.

\LEnt \emph{al-ǵabhah} \emph{125}.

\LEnt \emph{gabhūt} \RtoL{\Wd{HE}{גּבְהוּת}} 216 n. 4.

\LEnt Ǵābir b. Aflaḥ (Geber) XXV n. 3, XXVII, XXXV n. 3, LI n. 1, LXXVI, 155 paen., 252-253.

\LEnt Ǵābir b. Sinān al-Ḥarrānī, perhaps al-Battānī's father, XIV, XVII lin. 1.

\LEnt Gabrieli G. II, X.

\LEnt al-Ǵādirī see ‘Abd ar-Raḥmān.

\LEnt \emph{ǵadwal} XXXI n. 4.

\LEnt Ǵa‘far b. al-Muktafī VIII, XVIII, XXXII, LXX.

\LEnt al-Ǵaghmīnī XXXII n. 4, LXV-LXVI, 14 n. 2, 16 n., 28 n., 159, 182, 213 n. 1, 214, 237, em. 240 twice, 268, 292, em. 293 n.; II, 326, 333, 339.

\LEnt Ǵalāl ad-dīn al-Qazwīnī II, 50 n. (where 1900 is to be read for 1901).

\LEnt Ǵāmāsp II, 235 n.

\LEnt Gamĕlī’ēl (Rabbī) 272.

\LEnt Ǵamshīd al-Kāshī see Ghiyāth ad-dīn.

\LEnt \emph{gaocithra} 250.

\LEnt Gardīzī 172 n. 8. — Wrongly called Gurdēzī by some.

\LEnt Garnett II, 285 n. 5.

\LEnt \emph{ǵawzahar} \emph{75} (but the passage is probably spurious, as I remarked XLIII), 250.

\LEnt \emph{ǵayb} 154-156 (cf. XLII).

\LEnt al-Ǵayhānī (Abū ‘Abd Allāh Aḥmad b. Muḥ. b. Naṣr) 166, 167-169 (and add. II, XXIII). — He composed his book after 310 H. (beginning 30 April 922); a late and very poor excerpt of it has come down to us; cf. an-Nadīm 138; Ḥ. Kh. V, 518 nr. 11872; Reinaud, \emph{Introd. à Aboulféda} LXIII; Sprenger, \emph{Post- u. Reiserouten} XVII; Brockelmann I, 228 (where not everything is right); al-Muqaddasī 3-4; Marquart, \emph{Osteur. Streifz.}, 26 (where the date 310 is established).

\LEnt Gazulus Joh. 247 and n. 4.

\LEnt Geber, the writer on alchemy XIV n. 2.

\LEnt Geber see Ǵābir b. Aflaḥ.

\LEnt Geminorum stellae [the stars of Gemini] II, \emph{157} (and add. 280).

\LEnt Geminus 300 twice; the introduction to the art of the sphere of Pseudo-Geminus 301 lin. 16 (ascribed to Ptolemy by al-Bīrūnī; add. LXXVIII and emend. II, XIX).

\LEnt gens Libri [the people of the Book] XV, 269 n. 2.

\LEnt geographica [geography]: the description of the seas and the lands \emph{17-19} (note 166-177 and II, XXII-XXIII); the longitudes and latitudes of the principal regions and cities II, \emph{33-54} (note 209-220); see gradus meridiani.

\LEnt Georgius Cyprius II, 45 n. 201.

\LEnt Georgius Pachymeres XXXVII n. 2.

\LEnt Georgius Trapezuntius see Trapezuntius.

\LEnt Gerardus see Gherardus.

\LEnt Gerbertus LXXV.

\LEnt \Nal{388}geuzahar 250.

\LEnt \emph{al-ghafr} \emph{125} (note 296).

\LEnt al-Ghazālī 266 n.; II, 336.

\LEnt Ghazarian M. II, 370.

\LEnt Gherardus Cremonensis XXXI n. 1, XLIV n. 4, LXXVIII (cf. Geminus), 155, 156 n. 1, 252 n., 282, 310; II, XIX n., 219 n., 220, 226, 233 n., 266, 272 n., 273, 280, 283-287, 331 n.; cf. Liechtenstein.

\LEnt Gherardus a Sabloneta XXXV, XXXVI n. 1 (cf. II, XVI-XVII), LXXVIII.

\LEnt Ghiyāth ad-dīn Ǵamshīd al-Kāshī 154 (on his date n. 1).

\LEnt \emph{al-ghumayṣā’}, \Gr{α} Canis Minoris II, 283 (from Vh.).

\LEnt \emph{ǵīb} 155.

\LEnt Ginzel F. K. 55 n., 233, 297 n. 6; II, 354 n.

\LEnt Glaser Ed. II, 37, 44, 51.

\LEnt globus caelestis [the celestial globe], fitted with armillae, invented by al-Battānī \emph{139-142} (note 319-321).

\LEnt \emph{Glossarium Arabico-Latinum} 291 n. 1.

\LEnt gnomon (\emph{miqyās}), how it is divided \emph{22}, \emph{23} (note 182 and XLVII); its shadow \emph{29} lin. 40, \emph{30} lin. 27; it shows the shadow of the upper limb of the solar disc 182; see umbra.

\LEnt Gnostici [the Gnostics] XV, 250.

\LEnt de Goeje M. J. 170 n. 8, 171 n. 3, 176 twice (cf. add. II, XXIII-XXIV); II, XXIX, 49 n., 51 twice, 195 twice. Cf. ‘Arīb (glossary), aṭ-Ṭabarī (glossary).

\LEnt Goldschmidt L. II, 193 n.

\LEnt Goldziher I. XLIII n. 5, XLIV n. 1, 208 n. 1; II, 49, 50 n. (where read 1900).

\LEnt Golius J. 45 n. 3, em. 221 n. 1; II, 351.

\LEnt \Gr{γωνία}, the same as paxillus [the cardine] 248.

\LEnt Gosselin II, 52.

\LEnt gradus circuli [the degree of the circle] \emph{6}; its sexagesimal parts \emph{6-8} (emend. LXX-LXXI).

\LEnt gradus aequales seu aequalitatis [equal degrees, or degrees of equality] \emph{28} and n. 3; II, 339.

\LEnt gradus in quo stella est [the degree in which a star is] = the longitude of the star.

\LEnt gradus meridiani terrestris [the degree of the terrestrial meridian] \emph{19} (note 164-165).

\LEnt gradus se mutuo intuentes et aequipollentes [degrees that behold one another and are of equal power] \emph{130} lin. 16-22; commanding or sublime, obeying or humble \emph{130} lin. 23-28.

\LEnt Graeci (\emph{yūnāniyyūn}) Aegyptii [the Egyptian Greeks] use the years of Dhū ’l-qarnayn beginning on 1 Sept. \emph{67} lin. 1-7, \emph{68} lin. 3 ff. and 23, \emph{69} lin. 14 and 33 ff., \emph{93} lin. 6, 244-245.

\LEnt Graeca astronomia [Greek astronomy], Chaldaeo-Hellenistic, different from the Ptolemaic 208-209.

\LEnt Graffin II, VII.

\LEnt grammaticae Arabicae res [points of Arabic grammar] II, 319-321.

\LEnt Griffini E. II, XX twice, 235.

\LEnt Grynaeus Sim. II, 271.

\LEnt Guidi I. II, XXX, 192 n., 195 several times

\LEnt Guilielmus Alvernus XXXV.

\LEnt Günther S. 203 (em.), 272 (add. LXXV and II, XVIII).

\LEnt von Gutschmid A. 207.

\LEnt \emph{ǵuwīrāst}, in a spurious passage \emph{149} (note 325).

\LEnt Ḥabash XXXII n. 3, XXXIII n. 2, XLV, XLVIII, his date LXVI; — 67 n., 155, 156 twice, 159, 163 (and emend. II, XXIV), 164, 178; his trigonometry 182; — 184, 186-187, 189 (and emend. II, XXIV), 190, 192, 210 four times, 214, 219, 221, 222, 224, 226, 239, 241 n., 242, 243, 244, 245, 248, 249, 266 (and n. 3); his doctrine of the new moon 268-269; — 269, 281, 284, 292 twice, 299 and n. 3, 303, 311, 319, 323 three times; II, XI, 42, the epoch of the Hijra 199-200; — 201 n., 209 twice, 238, 258, 262-265, 266, 320 n., 321, 323, 324 twice, 327, 328, 330, 332, 333 twice, 335 three times, 336, 337 n., 339, 341, 342 and n., 343 twice, 344, 348, 350 three times, 351, 353, 354, 358.

\LEnt Habenicht H. II, 38.

\LEnt \emph{ḥadd}, pl. \emph{ḥudūd}, see termini.

\LEnt Haebler Al. II, 254-255 (em.).

\LEnt al-Ḥaǵǵāǵ b. Yūsuf b. Maṭar II, VIII n., 266, 283, 284, 286, 287, 331 twice, 349 n.

\LEnt Ḥāǵǵī Khalīfah (Haji Khalfa) IX, XI n. 7, XXIV, XXXII, XXXIII, LXVI, 218 n. 4; II, XVII, 194, 196, 345 n., 387.

\LEnt Halley Edm. XVII n., XXXVIII-IX, LI, LVI, LXIII, 42 n. 6, 44 n., 56 several times, 57 several times, 124, 227, 228, 229, 230, 231, 232.

\LEnt Halma Nic. LXVIII-IX, 244; II, 192 n., 235 n., 237, 258 n., 266 twice, 271, 272, 273, 288; passim in the notes II, 144-177 and 274-277.

\LEnt Haly Heben Rodan see ‘Alī b. Riḍwān.

\LEnt al-Hamdānī II, XV, 37, 45, 51 three times, 52.

\LEnt \Nal{389}Ḥammād b. Yūsuf Bulukkīn and the Ḥammādids II, 218.

\LEnt Ḥamzah al-Iṣfahānī XXVI, 208 three times and n. 1, 218 n. 4; II, XXVIII, 192 three times, 194, 198, 320 n., 334.

\LEnt \emph{al-han‘ah} \emph{125} (note 296).

\LEnt \emph{ḥanīf} « apostate » II, 195.

\LEnt Hankel H. XL, 154, 155, em. 184, em. 191, 326 n.

\LEnt Hansen Pet. And. 225, 226.

\LEnt \emph{al-haq‘ah} \emph{125} (note 295-296 and II, XXI).

\LEnt Harfouch II, 331.

\LEnt Harix II, XI.

\LEnt Ḥarrānenses viri docti [the learned men of Ḥarrān] XIV, XLIV; cf. Ḥarrān in the index of places.

\LEnt Hartmann M. 228 n. 1, 233; II, XXIX, 35, 37, 40 twice, 44 twice, 45, 48, 49, 50.

\LEnt Hārūn b. Muḥ. b. . . . . az-Zayyāt XVII-XVIII.

\LEnt Hārūn ar-Rashīd 226 n. 2.

\LEnt al-Ḥasan b. al-Khaṣīb see Ibn al-Khaṣīb.

\LEnt al-Ḥasan al-Marrākushī see Aboul Hhassan.

\LEnt al-Ḥasan al-Qummī an-Naysābūrī II, XXII-XXIII, 195.

\LEnt al-Ḥasan b. Sahl b. Nawbakht 297.

\LEnt \emph{ḥāṣṣah} 213.

\LEnt al-Ḥaṣṣār 326 twice.

\LEnt Hassenstein B. II, 38.

\LEnt \emph{haylāǵ} see hilegium.

\LEnt hegira [the Hijra] II, \emph{4}, 199-200; see aera.

\LEnt Heiberg J. L. II, 258, 271, 272, 273 and passim in the notes II, 274-283, 288; — em. II, 278 (on nr. 8 Herc.), 281 (on nr. 10 Virg.), 283 (on nr. 15 Cent. and 1 Cor. austr.).

\LEnt Henry-Martin LVII n. 7; II, VIII.

\LEnt Hephaestion Thebanus XXI n. 4; II, 289, 309.

\LEnt Heraclitus II, XXX.

\LEnt Heraclius, the emperor, his astronomical fragments XXXV n. 5, 244-245; called « the wise » II, \emph{2}, \emph{3} (note 195-197 and add. XXX).

\LEnt Hercules (Hiraql, Hiraqlis) the wise II, 196-197 (and add. XXX).

\LEnt Herculis stellae [the stars of Hercules] II, \emph{148} (and add. 278).

\LEnt Herculis caput [the head of Hercules], \Gr{β} Geminorum, see Pollux.

\LEnt Hermannus Dalmata or Secundus XLIX n. 1; II, XVI.

\LEnt Hermes Trismegistus XXXV, 249, 299, 303, 304 twice, 309 (the book \emph{al-‘arḍ}, cf. emend. LXXIX) several times; II, XX twice (the book \emph{al-‘arḍ}), 235 n., 310, 314, 330 (the book \emph{de beibeniis}).

\LEnt Hero Alexandrinus II, XXI.

\LEnt Hess J. J. II, 38.

\LEnt Hibat Allāh Ibn al-Akfānī X, XII, XIII.

\LEnt Hjelt A. 165, 167, 177.

\LEnt \emph{hiǵrah} see hegira.

\LEnt \emph{ḥikmah}, what it is XI n. 8.

\LEnt \emph{hilegium} (\emph{haylāǵ}), in spurious passages \emph{134} last line (cf. XLIII), \emph{149}; see apheta, significator.

\LEnt \emph{al-ḥimarāni}, the Asses (\Gr{γ} and \Gr{δ} Cancri) II, \emph{158}.

\LEnt Hipparcus (\emph{Ibbarkhos}, Abrachis) XLVI n. 3, \emph{5}, \emph{12}, \emph{40} twice (and n. 2), \emph{41} twice (and n. 2), \emph{42} three times (and n. 5), \emph{127} four times, 158, 160, 161, 205 four times, 208 twice, 209 three times, 210, 211, 213, 216, 218, 221, 264 n., 292 and n. 1, 300 several times, 301, 302, 304; his catalogue of the fixed stars II, 269; the diameters of the planets observed by him II, XXVI.

\LEnt Hirsch L. II, 50.

\LEnt \emph{ḥiṣṣat as-samt} 183.

\LEnt Hochheim A. 213 n. 1, em. 240 twice, em. 293 n.

\LEnt Hoffmann G. II, 46 n.

\LEnt Holetschek J. 215 n. 4.

\LEnt Hommel Fr. II, 313.

\LEnt hora aequinoctialis [the equinoctial hour], what it is \emph{21} last line; the seasonal or oblique hour, found from the semidiurnal (seminocturnal) arc or from the tables \emph{29}, \emph{30} lin. 39-42; the conversion of equinoctial and seasonal hours into one another \emph{29}, \emph{95} lin. 16 ff.; the hours of the day that have passed, known from the altitude of the sun \emph{30} (note 189-191); the hours of the night that have passed, computed by any star \emph{33-34} (note 195-196); the corrected hours (\emph{sā‘āt at-taqwīm}), that is, equinoctial hours reduced to the mean time of ar-Raqqah \emph{72-73}; the hours of the day or the night that have passed, derived from the knowledge of the ascendant \emph{74}; how the lines of the hours are to be drawn on a sundial \emph{135-136}; the hours are known better by sundials than by other instruments \emph{138} lin. 31-32; the altitudes and azimuths (directions) of the hours of Cancer and of Capricorn \emph{138} lin. 20-22, and the table II, \emph{188} (note 295-296).

\LEnt \Nal{390}horaria tempora [the times of the hours] [that is, the degrees of the equator that answer to the duration of an equinoctial or seasonal hour] \emph{29}, \emph{32-33}; II, 222; tables for Mekkah, Ḥarrān, Baghdād II, \emph{67} (note 222); tables for ar-Raqqah II, \emph{68-71} (note 222).

\LEnt horizontis plagae quatuor [the four regions of the horizon] [that is, the cardinal points] \emph{24-25}; the sine of the difference of the horizon \emph{23} lin. 30 ff. (note 183).

\LEnt Horovitz J. II, 287 n.

\LEnt Houtum-Schindler A. II, 53.

\LEnt Houzeau J. C. XXXIX n. 3, LX, 160 n. 1.

\LEnt Huart C. XV n. 4; II, XVIII n.

\LEnt Hubal, the god, II, 200.

\LEnt \emph{ḥudūd al-‘ālam}, the book, 172 n. 8.

\LEnt Hultsch F. 283 (where wrongly Hultzsch).

\LEnt Humenus XXXV n. 5; cf. Boncompagni, \emph{Intorno alle tavole astronomiche d’ Humenus}, Roma 1871.

\LEnt Ḥunayn b. Isḥāq 310 and n. 3; — his version of the Tetrabiblos II, XV, XIX, 280, 289, 290, 322, 323, 353, 355; rendered into Latin by Plato of Tivoli II, 289 n. 1-3 (cf. 280), 290-291.

\LEnt al-Ḥusayn b. Muḥ. al-Adamī 303, 319 (= Ibn al-Adamī).

\LEnt Hyades see Aldebaran.

\LEnt Hyconimus XXXV.

\LEnt Hyde Th. II, XV, 284 n.

\LEnt Hydrae stellae [the stars of Hydra] II, \emph{276-277} (from Vh.); \Gr{α} Hydrae red according to aṣ-Ṣūfī II, 287 n.

\LEnt Hyginus 301.

\LEnt \Gr{ὑπόγειον} 74 n. 7, 248.

\LEnt \Gr{ὑπόκιῤῥος} II, 283-288.

\LEnt hypotenusa Lunae [the hypotenuse of the moon] (\emph{quṭr al-qamar}), that is, the geocentric distance at the syzygies \emph{78-79}; the hypotenuse of the moon equated for the declivity of the epicycle, that is, the geocentric distance outside the syzygies \emph{78-79} (note 253-256; cf. II, 224, 225).

\LEnt hypotenusa trianguli umbrae [the hypotenuse of the triangle of the shadow] \emph{22} several times (note 181, 182).

\LEnt \Gr{ὕψωμα} II, 313.

\LEnt Jacob G. 171 n. 1.

\LEnt Iacob ben Machir II, 334.

\LEnt Iacobus Bartelensis see Severus bar Shakakō.

\LEnt Iacobus Edessenus [Jacob of Edessa] 18 n. twice, 19 n., 165, 167-169, 177.

\LEnt Iahen see Liber tabularum Iahen.

\LEnt Jarrett H. S. XIX n. 2, 243 n. 3; II, 51 twice.

\LEnt Ibn Abī ’r-Riǵāl (Albohazen) XXIII, XXVI, XXIX n. 2, LXXVIII, 165, 306; II, XI-XII (editions), 50 three times, 51 n., 309-310, 311 several times, 312.

\LEnt Ibn Abī Uṣaybi‘ah XXVI, 310, 311; II, 309 n., 333.

\LEnt Ibn al-Adamī (al-Ḥusayn b. Muḥ.) 303, 319.

\LEnt Ibn al-Akfānī see Hibat Allāh.

\LEnt Ibn al-A‘lam (‘Alī b. al-Ḥusayn) XXXIII n. 2, 158, 160, 293 and n. 2.

\LEnt Ibn al-Ālūsī II, 196 n.

\LEnt Ibn ‘Askar II, 323 n.

\LEnt Ibn al-Athīr II, XXIX, 41, 191, 192 and n., 195, 196 n., 333 n.

\LEnt Ibn al-Bannā’ 326 twice; II, 345.

\LEnt Ibn al-Baṭrīq XXIII.

\LEnt Ibn ad-Dāyah see Aḥmad b. Yūsuf.

\LEnt Ibn Durayd II, 331.

\LEnt Ibn ‘Ezrā see Abrāhām ben ‘Ezrā.

\LEnt Ibn al-Faqīh II, XII, 40, 41.

\LEnt Ibn al-Fāriḍ 266 n.

\LEnt Ibn al-Farrukhān see Muḥ. b. ‘Omar.

\LEnt Ibn al-Furāt (Abū ’l-ḥasan) IX, XVII, XIX-XX.

\LEnt Ibn Ǵubayr II, XVII, XXX, 201, 325, 344.

\LEnt Ibn Ḥaǵar al-‘Asqalānī, XIII n.

\LEnt Ibn al-Hā’im 326 n.

\LEnt Ibn Ḥawqal II, XII, 40, 47, 53.

\LEnt Ibn al-Haytham (Alhazen) XXIV, 286 n. 1; II, 334.

\LEnt Ibn Hibintà XXXIII, LXVI (his date), 218 three times, 288-289, 309 twice, 312 twice, 339, 343 n., 347.

\LEnt Ibn Hishām II, 200 n.

\LEnt Ibn ‘Irāq see Abū Naṣr Manṣūr.

\LEnt Ibn Iyās (Pseudo -) II, 195.

\LEnt Ibn al-Kammād XXXIII.

\LEnt Ibn Khaldūn XXVI n. 2, XXXIII, 176 lin. 11; II, XVI, 192 n., 345 n.

\LEnt Ibn Khallikān IX, X, XII, XIII, XV, XVI n. 2, XVIII, XXXII lin. 1; II, XVIII n.

\LEnt Ibn al-Khaṣīb, al-Ḥasan (Albubater) LVI, 247 n. 8.

\LEnt Ibn Khordādhbeh LXVI, 18 n. 11, 170 n. 8; II, 40 twice, 41, 47.

\LEnt Ibn Kushāǵim see Kushāǵim.

\LEnt Ibn Mu‘ādh (Aben Mohat) Muḥ. al-Ǵayyānī 310 and n. 8.

\LEnt \Nal{391}Ibn al-Muktafī see Ǵa‘far.

\LEnt Ibn al-Musharraf see Abū Bakr.

\LEnt Ibn al-Muthannà 216; it seems he is al-Bīrūnī II, 373 n.

\LEnt Ibn Nubātah XXVI n. 2.

\LEnt Ibn al-Qāḍī II, 323 n.

\LEnt Ibn al-Qifṭī VIII-IX (add. LXX), XXIV, XXVI, LXVI, LXXVIII, LXXIX, 160, 299, 303 three times, 310 n. 1, 311; II, 196, 289.

\LEnt Ibn Qutaybah 297; II, 345.

\LEnt Ibn Rosteh LXVI, LXXI n. 2, LXXV, 16 n., 17 n. three times, 18 n. seven times, 19 n. twice, 158, 166, 167-169, 170 twice, 172 twice, 176 (add. II, XXIII-XXIV), 218 twice, em. 286-287; II, XXVII, 40 twice, em. 50, em. 51 n., 52.

\LEnt Ibn Sa‘d II, 196 n., 200 n.

\LEnt Ibn Sa‘īd al-Maghrabī (Abū ’l-ḥasan Nūr ad-dīn ‘Alī b. Mūsà b. Muḥ. b. Sa‘īd) II, XIV and n. 5, 219, 220.

\LEnt Ibn as-Samḥ (Abū ’l-Qāsim Aṣbagh) XXXII n. 4, 214, 240 twice.

\LEnt Ibn Shādhān XXVI n. 2.

\LEnt Ibn ash-Shāṭir 160; II, 324.

\LEnt Ibn Sīdah II, 354.

\LEnt Ibn as-Subkī (Tāǵ ad-dīn) II, 392 n.

\LEnt Ibn Surayǵ 266.

\LEnt Ibn Taymiyyah II, XXX, 196 several times; when he died ibid. n. 1.

\LEnt Ibn Waḥshiyyah XVIII.

\LEnt Ibn al-Wardī 319.

\LEnt Ibn Waṣīf Shāh XLIII n. 6.

\LEnt Ibn Yūnus XXXII n. 3, XL n. 5, LXVI (and emend. II, XVII), 42 n., 44 n., 156, 157-158, 159 several times, 160 twice, 164, 182, 183, 184, 186, 192, 193, 209 n. 2, 210-211, 213, 214 several times (em. n. 1), 216, 218, 219 several times, 221 three times, 222, 224, 226, 235 three times, em. 238 twice, 239, em. 241, 242, 243, 244, 245, 261, 283, 286 n., 292 n. twice, 293 twice, 298, 306, 307 n.; II, 48, 50 three times, 51 four times, 52, 215, 219 several times, 220, 323 twice.

\LEnt Ibn az-Zayyāt XVII.

\LEnt Ibrāhīm b. Sinān b. Thābit 301, 304.

\LEnt Ideler L. 67 n., 125 several times, 207, 244, 245, 285 twice, 297; II, XXI, 191, 194, 233, 324, 342, 346, 348.

\LEnt \Gr{ἴδιον, ἰδία κίνησις} II, 329.

\LEnt \Gr{ἰδιοπρόσωπος, ἰδιοπροσωπία} XXI n. 4; II, 356.

\LEnt \emph{iehuzar} 250.

\LEnt ieiunium Muslimorum [the fast of the Muslims] in the month of ramaḍān 265-266 (add. LXXV).

\LEnt \emph{ieuzahar} LXXVI.

\LEnt Iezdegerdes see Yazdaǵird.

\LEnt \emph{jīva} 155.

\LEnt Ikhwān aṣ-ṣafā’ 286; II, XIII.

\LEnt \emph{al-iklīl} \emph{125} (note 296).

\LEnt ‘Immānū’ēl ben Ya‘ăqōb XXXIV.

\LEnt \emph{al-inārah} XXI n. 4.

\LEnt inclinatio epicycli planetarum inferiorum [the inclination of the epicycle of the inferior planets] see epicyclus.

\LEnt index capitum [the index of the chapters] \emph{1-4}; of the books cited by abbreviations LXV-LXIX and II, XI-XV.

\LEnt Indi [the Indians] XLI last line but one; their technical words among the Arabs XLII-XLIII; they use orthographic projection XLVIII; the middle place of the earth according to them 165; they divide the gnomon into 12 parts 182 twice; the names of the trigonometric functions 155, 156; the obliquity of the ecliptic 158, 161 three times; the sidereal year 206-207, 209; the equation of the center of the sun 213; the apogee of the sun 216, 217, 218; the lunar nodes 251; the new moon 268 n. 3, 269; the computation of the apparent conjunction of the sun and the moon 280; the appearances of the planets 284; the distances of the planets 287-288; the precession of the equinoxes 293; the trepidation of the fixed stars 293, 299, 302, 303; the lunar mansions 297; the projection of the rays 312; astrology II, 310, 311 three times, 313. — See the index of places.

\LEnt indictiones Byzantinae [the Byzantine indictions] 67 n. 1, 209.

\LEnt initia annorum et mensium [the beginnings of the years and the months] see signa.

\LEnt instrumenta astronomica Albatenii [al-Battānī's astronomical instruments] XLV-XLVI; the errors that come from them \emph{138-139}.

\LEnt insula (\emph{ǵazīrah}) [island] also means a peninsula II, 215 n.

\LEnt intercalatio diei [the intercalation of a day] at the end of December II, 302 (note 314-316).

\LEnt interpolatio mathematica (\emph{ta‘dīl}) [mathematical interpolation] \emph{11} (note 156), \emph{22} last line but one; passim in the commentary on the tables.

\LEnt interpretes Latini aevi medii [the Latin translators of the Middle Ages] XXX-XXXI.

\LEnt Ioannes Anglicanus (Ashenton) LXXIII.

\LEnt Iohannes de Capua XXVII.

\LEnt \Nal{392}Iohannes Hispalensis XXVIII, XXX-XXXI, LVII, LXXX, 158; II, 50 twice.

\LEnt Iohannes de Ianua XXXVI.

\LEnt Iohannes de Lineriis XXXVI.

\LEnt Iohannes de Monte Regio see Regiomontanus.

\LEnt Iohannes de Saxonia XXXVI n. 6 and 7, 311 n., 312 n., 317.

\LEnt Iohannes de Scicilia XXXVI.

\LEnt Jones F. II, 42.

\LEnt Ioseph ben Eliezer see Yōsēph ben Eli‘ezer.

\LEnt Jourdain XLIX n. 1.

\LEnt \emph{iozahar} 250.

\LEnt \emph{īraqlās} see Pollux.

\LEnt ‘Īsà b. al-Muṭahhar II, 355.

\LEnt Isaac Israelita XXXIV, 303 n. 8.

\LEnt Isḥāq b. Ḥunayn 298 and n. 4, 310 n. 3.

\LEnt \emph{ishu} 156.

\LEnt Isidorus Characenus XIII.

\LEnt \emph{ism} see nomina virorum [the names of men].

\LEnt al-Iṣṭakhrī II, XII, 40, 53.

\LEnt iter medium [the mean course] II, 203-204.

\LEnt \emph{Itinerarium Antonini}, the book, II, 46 n. 204, 47 n. 208.

\LEnt \emph{ittiṣāl}, among the astrologers « application » XIX n. 3, 305 n. 6; see applicatio.

\LEnt Iudaei [the Jews], on the new moon 269 n. 2 (add. LXXV), XLI; Jewish mathematicians XXXIII-XXXIV, LXXI, LXXX.

\LEnt Iulianus Apostata [Julian the Apostate] II, \emph{2}, \emph{3} (note 192, 195).

\LEnt Iulianus Laodicensis LXXI, LXXII.

\LEnt Iunctinus Fr. II, 309.

\LEnt Iupiter planeta [the planet Jupiter], the longitude of its apogee corrected by al-Battānī \emph{66}.

\LEnt \emph{jyā} « chord » and « sine » among the Indians 155.

\LEnt \emph{jyārdha} 155.

\LEnt \emph{kadkhudāh} II, 355-356.

\LEnt Kaestner Abr. G. 155.

\LEnt \emph{al-kaff al-khaḍīb} II, \emph{182}.

\LEnt \emph{kalbā d-gabbārā} \RtoL{\Wd{SY}{ܟܠܒܐ} \Wd{SY}{ܕܓܢ̄ܒܪܐ}} (Sirius) II, 287 n.

\LEnt al-Kalçâdi see al-Qalaṣādī.

\LEnt Kampers Fr. LXXIV.

\LEnt \emph{al-kātib}, a name of the planet Mercury in two spurious passages, 291, 324 (add. LXXVI).

\LEnt al-Kattānī II, 323 n.

\LEnt Kay H. C. II, 37.

\LEnt Kaynūk II, 46 n. 205.

\LEnt \Gr{κέντρον, κέντρωσις} (cardine) 248; an arc of the ecliptic II, 335.

\LEnt \emph{kephel} \RtoL{\Wd{HE}{כֶּפֶל}} LXXI.

\LEnt Keplerus Ioh. 214, 218.

\LEnt Kessler K. II, 396.

\LEnt Khālid b. ‘Abd al-Malik al-Marwarrūdhī 157, 211.

\LEnt khalifae [the caliphs], their chronology II, \emph{4-6} (note 197-198).

\LEnt al-Kharaqī (Abū Muḥ. ‘Abd al-Ǵabbār), XXXII n. 4, LXVI-LXVII\PrNote{1}{392}{What I wrote there about his name and life is confirmed by the recently published book of Tāǵ ad-dīn Ibn as-Subkī, \emph{Ṭabaqāt ash-Shāfi‘iyyah al-kubrà}, Cairo 1324 (1906), IV, 242-243, from which it is gathered that Abū Aḥmad (sic) ‘Abd al-Ǵabbār b. ‘Abd al-Ǵabbār b. Muḥ. b. Thābit b. Aḥmad ash-Shāshī al-Kharaqī was born in the village of Kharaq near Merw on 28 rabī‘ I 477 (4 August 1084), cultivated the studies of law, mathematics and philosophy, and died in the city of Merw on Sunday 1 shawwāl 553 (26 Oct. 1158). — His paternal uncle (\emph{‘amm}) ‘Abd ar-Raḥmān b. Muḥ. b. Thābit Abū ’l-Qāsim ath-Thābitī al-Kharaqī (d. 495) is mentioned by Ibn as-Subkī l. c. and III, 227-228.} (his name), 17 n. 4, 18 five times, 19 twice, 159, 167-169, 169-175 (add. LXXIII and II, XXIII-XXIV), 176, 240 twice, 245, 292.

\LEnt al-Kharaqī (Muḥ. b. Aḥmad b. Abī Bishr) LXVII.

\LEnt al-Khayyāṭ, Abū ‘Alī Yaḥyà (Abohaly, Albohali) LVI, 247 n. 6.

\LEnt al-Khāzin see Abū Ǵa‘far.

\LEnt al-Khāzinī XXXI n. 5, XXXIII, LXVIII (his date), LXXII, 159, 161, 245, 269-271, 279-281, 282, 292, 304 n., 323; II, 193, 194, 199, 322, 333 twice, 346, 350.

\LEnt Khosrov the second, king of Armenia II, 42.

\LEnt Khuwārizm (region), its calendar 207; see the index of places.

\LEnt al-Khuwārizmī (Muḥ. b. Mūsà) XIV n. 4, XXVI, XXXIII lin. 5, XXXIV n. 1, XXXV (= Algorismus), XLII, XLIX (= Alchoarismus), LXXI, 154, 157, 269, 312 and n. 4, 319; II, XII, \Nal{393}34, 35, 36, 37 three times, 38 several times, 39 several times, 40 several times, 41 several times, 42 several times, 43 several times, 44 several times, 45 several times, 46, 47 twice, 49, 50 several times, 51 several times, 52 several times, 53 several times, 54 several times, 210 several times, 211 several times, 212 several times, 213, 216, 217, 219 twice, 309 n., 333, 373 n.

\LEnt al-Khuwārizmī (Abū Bakr) II, 50 n.

\LEnt Kiepert H. II, 38.

\LEnt Kiepert R. XIII, XIV n. 4; II, 40 twice, 41 four times, 42 twice, 46 several times, 48.

\LEnt al-Kindī, Ya‘qūb b. Isḥāq (Alkindus) LXXVIII, 166 twice, 168 n. 1 and 5, 310, 313; II, 196, 199 n., 211 n., 311-312 (the book of aphorisms, the book of the secrets of the stars), 349 n.

\LEnt al-Kindī see Abū ‘Umar Muḥ.

\LEnt al-Kindī see ‘Umar b. Muḥ.

\LEnt \emph{Kitāb al-aghānī}, the book, II, 196 n. twice; \emph{tables} em. XVIII n. 1.

\LEnt \emph{Kitāb al-fihrist}, the book, see an-Nadīm.

\LEnt \emph{Kitāb al-manshūrāt} 288 twice, 289 (add. II, XXV-XXVII).

\LEnt \emph{Kitāb ṣūrat al-arḍ} see Liber figurae Terrae.

\LEnt Klamroth M. XLIII n. 3; II, 323, 348 twice.

\LEnt \Gr{κλῆρος τῆς τύχης} see pars fortunae.

\LEnt Knobel Edw. B. LXXII; II, X, XII twice, 272 n. 1 and 2, 284 three times, 285 n. three times, 286.

\LEnt \Gr{κοίλωμα} II, 314.

\LEnt Koldewey II, 41.

\LEnt Koppe M. 155 twice, 156 twice.

\LEnt \emph{kramajyā} 156.

\LEnt von Kremer A. LXXV (add. II, XVII).

\LEnt Kroll W. 309 n.

\LEnt Krumbacher K. 159 n. 8.

\LEnt \emph{Ktābā da-nsīrē}, the book, what it is in Barhebraeus II, XXVI-XXVII.

\LEnt \emph{Ktābā d-ḥārānāyē}, the book, XLIV.

\LEnt Kugler F. X. 208 n. 5, em. 209, 218, 236 n. 2, 292 n. 1, 301.

\LEnt \emph{kunyah} see nomina virorum [the names of men].

\LEnt Kushāǵim II, XVIII and n.

\LEnt Kūshiyār b. Labbān al-Ǵīlī XXXIII, LXXII, 67 n. 1, 243, 245, 269, 325; II, 194, 353.

\LEnt al-Kutubī XI n. 7.

\LEnt Lacaille N.-L. II, 175, 272.

\LEnt de Lagarde P. II, XXX n.

\LEnt La Lande J. XVII n. 1, XXXIX n. 3, XL, 160 n. 1.

\LEnt \Gr{λαμπήνη} XXI-XXII; II, 355.

\LEnt de Landberg C. II, 37.

\LEnt Lane Edw. 14 n. 2; II, 321 three times, 322, 324 twice, 325 twice, 326 twice, 327, 329 several times, em. 330, 331 several times, 332 several times, 333 several times, 334, 336 several times, 337, 338 twice, em. 340, em. 342 several times, 344 twice, 345, 347, 351.

\LEnt Langlès L. II, 52.

\LEnt Lansbergius Ph. 214.

\LEnt latitudo aequata [the equated latitude] of a clime or a city \emph{81} (note 258); of a star \emph{32} lin. 3.

\LEnt latitudo stellae [the latitude of a star] found from the given declination and longitude \emph{37} (note 199-200).

\LEnt latitudo urbium [the latitude of cities] see altitudo poli; \emph{20}, \emph{29-30}; tables II, \emph{33-54} (note 209-220).

\LEnt latus primum, secundum, tertium, quartum [the first, second, third, fourth side] \emph{39-40} (note 202; cf. XLVIII n. 4), \emph{131} (note 307).

\LEnt Lazcano J. LXIV.

\LEnt Le Strange G. see Strange.

\LEnt Legge J. 272 n.

\LEnt Lelewel J. LXII, em. 167, 319; II, XIV n. several times, 33 three times, 34, 36, 37 several times, 38 twice, 43 twice, 44 several times, 46, 47 twice, 48 three times, 49 twice, 50 twice, 51 twice, 52 several times, 53, 54, 209, 210, 215, 218 n. three times, 219 n., 365.

\LEnt Leo de Balneolis see Lēwī ben Gersōm.

\LEnt Leonis stellae [the stars of Leo] II, \emph{158-159} (add. 280-281).

\LEnt Leporis stellae [the stars of Lepus] II, \emph{171} (and add. 282).

\LEnt Lepsius R. 205, 244.

\LEnt Lerchundi J. II, 202.

\LEnt Letronne J. A. 205-206 (em.), 244, 298 n., 299-300, em. 300, 301 (and em. n. 4).

\LEnt Leverrier J. J. 213, 215, 241.

\LEnt Lēwī ben Gersōm (Leo de Balneolis) XXXIV, XXXVI, LXVII, 218 and n. 1, 293.

\LEnt liber causae causarum [the book of the cause of causes] II, 312.

\LEnt liber figurae Terrae [the book of the figure of the earth] XLI, XLII, \emph{1}, \emph{19}, \emph{20} twice; II, \emph{33}, \emph{37}; what it is 209-213.

\LEnt liber Ḥarrānensis [the book of Ḥarrān] XLIV.

\LEnt liber de horis planetarum [the book on the hours of the planets] XXIX-XXXI.

\LEnt liber de instrumentis observatoriis qui in Almagesto ponuntur [the book on the instruments of observation that are set out in the Almagest] XXIV.

\LEnt liber introductionis in artem sphaericam [the book of the introduction to the art of the sphere], wrongly ascribed to Ptolemy, see Geminus.

\LEnt \Nal{394}liber introductorius [ad librum] iudiciorum Arabum [the introductory book (to the book) of the judgments of the Arabs] 291 (emend. LXXVI-LXXVIII).

\LEnt liber de motu octavae sphaerae [the book on the motion of the eighth sphere], XXXVI n. 1 (emend. II, XVI-XVII). — Another see Thābit.

\LEnt liber novem iudicum [the book of the nine judges] II, XI n.

\LEnt liber de ortu triplicitatum [the book on the rising of the triplicities] XXVIII-XXXI.

\LEnt liber de planetis et ascendente [the book on the planets and the ascendant] XXV-XXVI.

\LEnt liber tabularum Iahen [the book of the tables of Jaén] 310; II, 220 and n.

\LEnt Librae stellae [the stars of Libra] II, \emph{161} (and add. 281).

\LEnt Libri G. 297 n. 5.

\LEnt \emph{Libro del quadrante sennero} LVIII; II, VIII n.

\LEnt \emph{Libros del saber de astronomia} LVII-LVIII, 158 twice, 160, 163, 240 twice, 248, 249, 308 several times, 309 several times, 310 several times, 313 n., 319 n.; II, 280, 315, 323, 337 n., 339, 340, 342, 347 n.

\LEnt Lidzbarski M. II, XXIX.

\LEnt Liechtenstein P., editor of the Almagest translated from the Arabic by Gherardo of Cremona, II, 271, 272 several times, 273, 280, 283-287; — passim in the notes II, 144-177, 274-283; — cited II, XI n., 266, 267, 269, 271.

\LEnt limes borealis planetarum [the northern limit of the planets] see terminus.

\LEnt linea \emph{x} [the line \emph{x}], what it sometimes means 200.

\LEnt lineae horariae [the hour lines] to be drawn on a sundial II, 296; cf. horae

\LEnt linea meridiana [the meridian line] found with a style or by computation \emph{24-25}.

\LEnt Lippert J. LXX, LXXVIII, 299 n. 5; II, 194, 202.

\LEnt van der Lith P. A. 170 four times.

\LEnt litterae alphabeti Arabici [the letters of the Arabic alphabet] taken for their numerical value II, V-VI.

\LEnt locus stellae in ecliptica [the place of a star in the ecliptic] = longitudo.

\LEnt Loftus W. K. II, 42.

\LEnt longinquitas [distance] see distantia.

\LEnt longitudo stellae cuiuscumque [the longitude of any star] found from the given declination and the degree that culminates with the star \emph{36-37} (note 197-199); the longitudes of the fixed stars see stellae.

\LEnt longitudo media [the mean longitude] of the sun, the moon, the planets, to be found from the tables \emph{71}.

\LEnt longitudo urbium [the longitude of cities], from which meridian it is counted \emph{19-20} (cf. II, 213); how it is derived \emph{20}; with respect to ar-Raqqah \emph{73}; the longitudes of the principal regions and cities II, \emph{33-54} (note 209-220).

\LEnt Longomontanus Chr. 214, 218.

\LEnt Loth O. LXXVII-VIII; II, XVIII n., 199 n., 200, 326.

\LEnt \Gr{λόξωσις}, the obliquation or reflexion of the inferior planets II, 250.

\LEnt Luna [the moon], its spheres or its general theory \emph{50-51} (note 223-224, cf. II, 223 ff.); its light comes from the sun \emph{61}; its phases \emph{61-63}; its apparent (angular) diameter found by al-Battānī from eclipses \emph{57-58} (note 236), \emph{60-61}, \emph{97} (cf. \emph{123}, note 290-291); its apparent diameter at the syzygies corrected in two ways \emph{97} lin. 13-17 and 21-23; the variation of the apparent diameter at the syzygies 235 lin. 2-6; its diameter with respect to the earth \emph{60}; its size with respect to the earth \emph{61}; the semidiameter of the eccentric \emph{52} lin. 28; the semidiameter of the epicycle (the sine of the simple equation) \emph{48}, \emph{51} last line but one, 220-221; the eccentricity of its orbit \emph{52} lin. 11-29; see epicyclus Lunae.

\LEnt Luna [the moon], what its parallax is \emph{76-77}; to which side the parallax of longitude falls 251-252; the ratio of the parallax of long. to the parall. of latitude \emph{77} (note 251); the ratio of both to the parall. of altitude \emph{77}; the parall. of long. and of latit. computed \emph{81-82}; Theon's tables for the seven climes \emph{82} (note 262) and II, \emph{95-101} (note 237); the use of the tables \emph{82-84} (note 262-263); the parall. of these tables to be corrected \emph{84} lin. 38-40 (note 264); the determination of the parall. of long. in computing apparent conjunctions and eclipses \emph{104-106} (note 277-281); — the parallaxes of altitude according to four limits \emph{78} (and II, 235-237); their direct computation \emph{79}; their computation by the tables \emph{79-81}; known from an observation of the moon in the nonagesimal \emph{85} (note 264); Ptolemy's tables II, \emph{93-94} (note 235-237).

\LEnt Luna [the moon], its apogee \emph{50}; the true and mean apogee of the epicycle \emph{53-54} and II, 224.

\LEnt Luna [the moon], the motion of the anomaly 50 n. 4, \emph{54} (note 225-226); the equated anomaly \emph{75} (cf. II, 225); the correction of the anomaly in computing true conjunctions \emph{93} lin. 38-40, \emph{95-96} (note 273-274); see Lunae tabulae mediorum motuum.

\LEnt \Nal{395}Luna [the moon], its greatest latitude \emph{54}; tables of the latitude II, \emph{78-83} (note 227); the latitude derived from the tables \emph{76}; the argument of latitude \emph{76} (note 250-251 and emend. LXXIV) and II, 227; the motion in latitude \emph{50} (cf. II, 229 n.); the motion in lat. corrected by al-Battānī \emph{54} (note 225).

\LEnt Luna [the moon], its nodes \emph{50} (note 250); the motion of the node corrected by al-Battānī \emph{54} (note 225-226); the motion of the northern node \emph{75-76} (note 250, cf. XLIII lin. 5-6); how it is set out in the tables II, 204; see Lunae tabulae mediorum motuum.

\LEnt Luna [the moon], the mean motion in longitude \emph{50} lin. 36; different from the Ptolemaic \emph{54} (note 225-226); the secular acceleration XXXIX-XL; the theory of the motion still uncertain 232-233; how it was found by the ancients 225; in the tables al-Battānī added 18′ \emph{49} (note 222); the true longitude derived from the tables \emph{75} and II, 225; see Lunae tabulae mediorum motuum.

\LEnt Luna [the moon], the double elongation from the mean sun [that is, the double synodic or relative motion] 50 n. 3, \emph{53} lin. 3 (cf. II, 225).

\LEnt Luna [the moon], its unequal hourly gain (\emph{sabq}) on the sun [that is, the true hourly synodic or relative motion] \emph{94} lin. 3-12, 278; its computation \emph{150} (note 273 and 327); a small table II, 88 (note 231).

\LEnt Luna [the moon], the synodic or relative motion see Lunae dupla elongatio, Lunae praecessio.

\LEnt Luna [the moon], the tables of the mean motions of longitude, anomaly and the northern node, for the Arabic calendar II, \emph{19-23} (note 203-204); for the Roman calendar of the era of Dhū ’l-qarnayn II, \emph{72-77} (note 222-223); in tropical years II, \emph{187} (note 295); in taking the motions from the tables the equation of time cannot be neglected \emph{49} lin. 1-3.

\LEnt Luna [the moon], the inequalities of its motion and the equations \emph{50-54} and II, 223-225; the simple or first inequality \emph{50}, \emph{51} and II, 223; the second inequality \emph{50}, \emph{51}, \emph{52} and II, 225; the effect of both inequalities computed and set out in tables \emph{52-54} and II, 223-225; the simple equation \emph{47-48}, \emph{51-52} (note 224) and II, 223-224; the simple eq. appears at the time of the syzygies \emph{51} lin. 33 ff.; the sine of the simple equation is the semidiameter of the epicycle, see epicyclus; the equation of the anomaly [or the prosneusis of the epicycle of the moon] II, 224-225 (cf. \emph{54}); the composite or total equation \emph{75} and II, 225; the evection 224; the double of the evection is the second inequality of the ancients II, 225; the computation of the evection at conjunctions 273-274; the third inequality, or variation, is about the double of the equation of the anomaly (or the prosneusis of the epicycle) 224 and II, 225 n.; tables of the equations II, \emph{78-83} (note 223-227).

\LEnt Luna [the moon], its unequal hourly motion see Lunae praecessio.

\LEnt Luna [the moon], the force of its light in applications \emph{130} (note 305-306).

\LEnt Luna [the moon], see altitudo; azimuth Lunae; distantia Lunae a centro Terrae; distantia zenithalis Lunae; eclipses; stationes; syzygiae.

\LEnt Luna nova [the new moon], the theory of its appearance \emph{85-92} (note 265-272); why the knowledge of its appearance is difficult \emph{85-86}; popular errors about its appearance \emph{86} lin. 2-8 (note 266); why the knowledge of it is necessary to the Arabs and the Muslims \emph{85} (note 265-266 with add. LXXV and II, XVII); the announcement of the new moon among the Jews LXXV; the sighting of the new moon uncertain among the Muslims 265-266 (add. LXXV and II, XVII); why the theory of the new moon was neglected by the ancients \emph{86} lin. 8-11; the opinion of the ancients \emph{86} lin. 11-13, \emph{88} lin. 1-3; al-Battānī's theory of the evening appearances of the new moon \emph{86-87} (note 266-268); al-Battānī's theory as set out by al-Khāzinī 269-270; the theories of others 268-269, 270-271; the mean arc of appearance established by al-Battānī \emph{86} (note 266-267 nr. I and II); the arc of appearance equated in two ways \emph{87} (note 267-268), \emph{88} (note 271); the equatorial arc of appearance \emph{88} lin. 5-6; the morning appearance at the end of the month \emph{89}; the visible crescent of the moon 266-267, 268, 271; the lune (\emph{fusus}) 271; the image of the new moon drawn \emph{89-90} (note 271); the direction of the horns on the horizon \emph{90}; from which point of the horizon it will appear \emph{90-92} (note 271-272); how long the rays of the sun hinder the sighting after sunset \emph{90} lin. 32-33.

\LEnt \Nal{396}Lupi stellae [the stars of Lupus] II, \emph{174-175} (and add. 283).

\LEnt Lyrae stellae [the stars of Lyra] II, \emph{148-149} (and add. 278).

\LEnt Mādī, Mādāy, Mādhawī, the surname of Darius the first, or Nabonadius II, \emph{2} (note 193).

\LEnt von Mädler J. H. XLI n. 1.

\LEnt \emph{Mafātīḥ al-‘ulūm}, the book, 284 and n. 2, 325 several times; II, 194, 310, 313 twice, 325, 328, 339, 340 twice, 342, 347 n., 352 n.

\LEnt Maginus (Magini) G. A. 214, 313 n.; II, 258.

\LEnt Mahmoud Effendi (later Maḥmūd bāshā al-Falakī) II, 200 twice.

\LEnt Mahometus see Muḥammad.

\LEnt Maimonides M. XXXIV, LXXV.

\LEnt al-Makīn see Elmacinus.

\LEnt \emph{al-malakī}, Regulus II, \emph{159} (and note 280), 353.

\LEnt al-Malik al-Kāmil II, 45 n. 194.

\LEnt Māmā, Māmāyā II, 194-195 (add. II, XXIX).

\LEnt al-Ma’mūn, the caliph, his astronomers XLII, 157 three times, 158 three times, 165, 211 three times, 214 twice, 218-219, 221, 226, 239, 280 n. 2, 292, 302; II, XXIV-XXV; — his geography II, XII, 50 n. 235, 210, 213.

\LEnt Mandaei [the Mandaeans] XV. — On their doctrine see also K. Kessler, \emph{Mandäer} (Realencyclopädie f. protestantische Theologie u. Kirche, 3. Aufl., vol. XII, Leipzig 1903, p. 155-183).

\LEnt Manethon 301.

\LEnt Manilius 301.

\LEnt Manitius C. II, XIX n.

\LEnt \emph{mankib al-faras}, \Gr{β} Pegasi, II, \emph{154}.

\LEnt \emph{mankib al-ǵawzā’}, Betelgeuze, \Gr{α} Orionis, II, \emph{168}, \emph{179}; its color II, 283, 285-286, 287.

\LEnt Mannert K. XIII n. 8.

\LEnt Mansell II, 40.

\LEnt \emph{al-manshūrāt} see \emph{Kitāb}.

\LEnt mansiones lunares [the lunar mansions] see stationes.

\LEnt al-Manṣūr 207 lin. 8.

\LEnt Manṣūr b. ‘Alī b. ‘Irāq see Abū Naṣr.

\LEnt Mānūskīhar 218 n. 4.

\LEnt Manzoni R. II, 44.

\LEnt al-Maqdisī see al-Muqaddasī.

\LEnt al-Maqqarī II, 335, 354.

\LEnt al-Maqrīzī 207 n. 3, 244 n. 1; II, 194 n.

\LEnt \emph{Marāṣid al-iṭṭilā‘}, the book, XII, n. 6; II, XXIV.

\LEnt Marçais G. II, XXX.

\LEnt Marçais W. II, 347.

\LEnt al-Marghītī see Muḥ. b. Sa‘īd.

\LEnt Margoliouth D. S. II, XII, XVII three times.

\LEnt Mārī II, XXVIII.

\LEnt Marquart J. II, XXIII n., XXVIII three times, 193, 387.

\LEnt Marr N. II, 347.

\LEnt Marracci L. II, 196 n. (and XXX).

\LEnt Marre A. 326 n.

\LEnt Martianus Capella 67 n. 5.

\LEnt Martin Th.-H. XXXVII n. 2, LXXIV, em. 205-206, 244, 245, 292, 298 n., 299-300, em. 300, 301 (and em. n. 4), 303 n. twice; II, XX n.

\LEnt Martin see Henry-Martin.

\LEnt Marty P. II, XVIII.

\LEnt Mā-shā’-Allāh (Messahala, \Gr{Μασάλα}) XLIV, 218 n. 4, 304 n., 313.

\LEnt Maslamah al-Maǵrīṭī XXV, XXXIII, XLIX (and emend. II, XVI), L n. 3, 292; II, 198, 201, 300, 301, 308-309, 314 twice, 316.

\LEnt Maslem see Maslamah.

\LEnt al-Mas‘ūdī, his books \emph{Prairies d’or} and \emph{at-Tanbīh} XXXIII, LXVII, 16 n. 1, 17 four times, 18 three times, 19 three times, 67 n. 1, 166 three times, 167, 168 several times, 169 several times, 171. — \emph{Prairies d’or} 165, 176, 244 n. 1; II, XXIV, 47, 49, 53, 193, 195, 197, 198 several times, 355 n.; — \emph{at-Tanbīh} LXXVIII (emend. II, XIX), 170, 207, 216, em. 217 twice, 218 twice, em. 219, em. 243 n. 2, 244 n. 1; II, 47, 48, 194, 195 twice, 197, 198, 213, 329, em. 339, em. 351 n.

\LEnt \emph{mathal} pl. \emph{amthāl} LXXI n. 2.

\LEnt \emph{māurviká} 155.

\LEnt \emph{mdabrānā} \RtoL{\Wd{SY}{ܡܕܒܪܢܐ}} II, 331.

\LEnt Medorum reges [the kings of the Medes] see reges.

\LEnt medium (\emph{wasaṭ}), the same as motus medius [the mean motion] \emph{42} lin. 24.

\LEnt medium Caelum [the midheaven], the intersection of the ecliptic and the upper meridian, the upper meridian, 248; see culminatio, distantia Solis, distantia Terrae.

\LEnt Mehemet Ibim Iabet. . . . ., the same as al-Battānī LXI.

\LEnt Me’īr al-Dabī II, 365.

\LEnt Meissner B. II, 42.

\LEnt Mekkah, its old calendar II, 200; its azimuth see azimuth qiblae; see the index of places.

\LEnt Melgunof G. 172 n. 4.

\LEnt Menelaus, his observations of the fixed stars \emph{124}, 292, \Nal{397}293-294 (cf. II, 270 n.), 299; II, 161; a catalogue of the fixed stars wrongly ascribed to him II, 269-270; his theorem 192 n. 2, 259.

\LEnt menses [the months] of the Arabs \emph{66}; — of the Romans \emph{67}; — of the Copts \emph{67} (designated in Arabic in two ways 209 n. 3, 243, add. LXXIV); — of the Persians \emph{67}; — the Latin names of the months among the Arabs II, 201-203 (add. XXX); — the Syriac names II, 203.

\LEnt mensium initia [the beginnings of the months] see signa.

\LEnt Mercurius [Mercury] is never in opposition to the sun \emph{55} (note 226); the shadow of the earth passes through its sphere in eclipses \emph{54} (note 226); its anomaly corrected by al-Battānī \emph{66} (note 242); its parallax \emph{77} (note 252-253); it passes the perigee twice in the circuit of the signs \emph{113} lin. 36-37; called \emph{al-kātib} by some 291, 324; peculiarities in the theory of its motion in longitude II, 243-245; see planetae.

\LEnt meridianus primus [the first meridian], from which the longitudes of cities are counted \emph{19-20}; according to the Indians 165; the first meridian of Western Africa did not originally differ from the Ptolemaic II, 213; the length and measurement of a degree of the meridian \emph{19} (note 164-165).

\LEnt meridianus caelestis [the celestial meridian] see culminatio.

\LEnt meridies [noon], what it was for the ancient astronomers 228 n. 2. — See linea meridiana.

\LEnt Meryem Čelebī, a name so wrongly read by Sédillot for Mīram Čelebī.

\LEnt Messahala see Mā-shā’-allāh.

\LEnt Meton 41 n. 6, 300.

\LEnt Meyer P. C. II, 220 n.

\LEnt Mez A. II, 363.

\LEnt \emph{al-miǵlad} (?), \Gr{π}$^{6}$ Orionis II, \emph{169}.

\LEnt \emph{miḥrāb} 318.

\LEnt \emph{al-mihraǵān} \emph{67}.

\LEnt milliaria (\emph{mīl}) Arabica [Arab miles] \emph{19} (note 164-165).

\LEnt \emph{mimsāk} \RtoL{\Wd{HE}{מִמְסָךְ}} LXXVIII.

\LEnt minuta unius gradus [the minutes of a degree] \emph{6}.

\LEnt \emph{mir’āh} LXXV (add. II, XVII-XVIII).

\LEnt Miram Čelebī 154 three times, 183; II, 335 several times, 339, 352.

\LEnt \emph{al-mirzam} \emph{125}, \emph{126}, 295 several times; — II, \emph{283} (from Vh.; \Gr{β} Canis Minoris).

\LEnt Mittwoch E. XI.

\LEnt \Gr{μῖξις} II, XIX.

\LEnt \emph{mizāǵ} 297-298 (add. LXXVIII and II, XVIII-XIX).

\LEnt molae motus [the motion of a mill] \emph{16} lin. 22 and 23.

\LEnt Mommsen Th. 244.

\LEnt de Monteregio I., see Regiomontanus.

\LEnt de Montfaucon B. XXVIII n. 2.

\LEnt Montucla J. F. XV n. 4, XVII n. 1, XXIV, XL, LXXIV, 205.

\LEnt mora (\emph{makth}) [the stay] in eclipses, in what sense used by al-Battānī 275; II, 232.

\LEnt Mordtmann J. H. II, 47.

\LEnt Morelli Iac. II, 196.

\LEnt de Morgan J. II, 45, 53 twice.

\LEnt Moritz B. II, 41, 46, 47 twice, 49.

\LEnt Mouliéras Aug. II, XXIX n.

\LEnt Mouravieff 172 n. 4.

\LEnt Mubārak-shāh b. Ibrāhīm LXV.

\LEnt \emph{al-mudīr} of Mercury II, 243.

\LEnt \emph{Mufīd al-‘ulūm}, the book, II, 50 and n. (where for 1901 read 1900).

\LEnt Mufliḥ b. Yūnus 219.

\LEnt Muḥammad, a Muslim name XV.

\LEnt Muḥammad the prophet (Mahometus) \emph{1}, \emph{4}, \emph{5}; II, \emph{1}, \emph{4}; the embassy to Heraclius II, 196 (add. XXX); « the Arabian Prophet » II, 199 n.

\LEnt Muḥ. b. ‘Abd al-Malik see Ibn az-Zayyāt.

\LEnt Muḥ. b. Abī Bakr al-Fārisī II, 235 n.; his date etc. II, XXIV-XXV.

\LEnt Muḥ. b. Abī ’sh-Shukr al-Maghrabī II, XIII- XIV.

\LEnt Muḥ. b. Aḥmad Abū ’l-Muṭahhar XVII n. 3.

\LEnt Muḥ. b. Aḥmad ibn Ghāzī II, 323 (and n., notices about him).

\LEnt Muḥ. b. Aḥmad al-Ḥāzimī as-Sa‘īdī 269 n. 3.

\LEnt Muḥ. b. Aḥmad al-Khuwārizmī Abū ‘Abd Allāh 284 n. 2, 325.

\LEnt Muḥ. b. Aḥmad al-Mandā’ī XVI.

\LEnt Muḥ. b. Aḥmad b. Muḥ. aṣ-Ṣabbāgh II, 338.

\LEnt Muḥ. b. Aḥmad as-Samarqandī 211.

\LEnt Muḥ. al-Akhṣāṣī see al-Akhṣāṣī.

\LEnt Muḥ. b. ‘Alī b. ‘Omar al-Aghzāwī (writing in the year 1317 H. in the Moroccan dominions) II, 287 n., 342, 353 n.

\LEnt Muḥ. Ḥaydar 172 n. 8.

\LEnt Muḥ. b. Ismā‘īl at-Tanūkhī 303.

\LEnt Muḥ. b. Maḥmūd ash-Shahrazūrī XI.

\LEnt \Nal{398}Muḥ. al-Moqri’ 297 n. 4.

\LEnt Muḥ. b. Mu‘ādh see Ibn Mu‘ādh.

\LEnt Muḥ. b. Mūsà al-Khuwārizmī see al-Khuwārizmī.

\LEnt Muḥ. b. Mūsà b. Shākir see Banū Mūsà.

\LEnt Muḥ. b. ‘Omar b. al-Farrukhān (= Omar) 309, 319; II, 339.

\LEnt Muḥ. Rāghib bāshā XVIII n. 2.

\LEnt Muḥ. b. Sa‘īd as-Sūsī al-Marghītī 205 n. 1 (cf. LXXVI); II, 202 and n. 3, 203, 313 twice, 315.

\LEnt Muḥ. (Badr ad-dīn) Sibṭ al-Māridīnī II, VI n., 335. — He flourished in the second half of the 9th century H. (15th AD); see my \emph{I manoscritti arabi. . . . . della Bibl. Naz. di Torino}, p. 48 n. 2 (Memorie della R. Acc. delle Scienze di Torino 1900).

\LEnt Muḥ. b. aṭ-Ṭayyib al-‘Alamī II, XXX, 315.

\LEnt Muḥyī ad-dīn al-Maghrabī 243; see Yaḥyà b. Muḥ.

\LEnt Müller Aug. II, 319 n.

\LEnt multiplicatio [multiplication], what it is \emph{6} (emend. LXX); of degrees, minutes etc. \emph{6-7}.

\LEnt \emph{al-mumaththal} see pareclipticus circulus.

\LEnt Munk 155, 156 n. 1.

\LEnt \emph{muqaddam adh-dhirā‘ayn} \emph{125}.

\LEnt al-Muqaddasī LXVII, 172 n. 8; II, XXVIII, 47, 49, 53, 387.

\LEnt Murdoch Smith R. II, 52.

\LEnt Murtaḍà az-Zabīdī see Tāǵ al-‘arūs.

\LEnt Mūsà b. Shākir see Banū Mūsà.

\LEnt Muscat LXII.

\LEnt \emph{al-mutaqaddim li ’l-qaṭāf}, \Gr{ε} Virginis, II, \emph{160}.

\LEnt al-Mu‘taṣim X, XVIII.

\LEnt \emph{muwaqqit} 266.

\LEnt \emph{mūzāgā} \RtoL{\Wd{SY}{ܡܘܙܓܐ}} II, XIX, 353.

\LEnt \emph{an-na‘ā’im} \emph{125} (note 296).

\LEnt Nabod V. 246, 247 three times, 248 three times, 314.

\LEnt Nabonassar (Bukhtanaṣṣar the first) \emph{71} lin. 1, 244, 299; II, \emph{1}, 205.

\LEnt an-Nabtītī (‘Alī) II, 356.

\LEnt \emph{nāḍikā} 268 n. 3.

\LEnt an-Nadīm, the author of the book kitāb al-Fihrist, VIII-IX, XIV, XX, XXVI n. 1, LXXVIII, LXXIX, 218 n. 4, 299 n. 3, 320; II, 196, 211 n., 387.

\LEnt nadir XXX n. 8; it is the point diametrically opposite to another \emph{74}.

\LEnt \emph{nakshatra} 297.

\LEnt Naram-Sin LXXIV.

\LEnt Narducci E. LI.

\LEnt an-Nasawī, ‘Alī b. Aḥmad XXXIII.

\LEnt an-Nāṣir b. ‘Alnās II, 218.

\LEnt Naṣīr ad-dīn aṭ-Ṭūsī LXVII twice, LXVIII lin. 3, 159, 160, 161-162, 171 n. 6, 181 twice, 272, 293 twice, 304 n.; II, XII, XIV, XVIII, 233 n., 284-287, 323, 330.

\LEnt \emph{an-nasr aṭ-ṭā’ir}, Altair, \Gr{α} Aquilae II, \emph{152}, \emph{181}.

\LEnt \emph{an-nasr al-wāqi‘}, Wega, \Gr{α} Lyrae II, \emph{148}, \emph{178}.

\LEnt \emph{an-nathrah} \emph{125}.

\LEnt nativitates (\emph{mawālīd}) [nativities] \emph{40} lin. 21; the revolution of the years of nativities, that is, the computation of the tropical years elapsed since a nativity \emph{128-129} (note 304-305), \emph{148}; the ascendant of a nativity computed \emph{129}, \emph{148}; the rays or aspects of the wandering stars in nativities \emph{131} lin. 8, \emph{134} lin. 3 from the foot, \emph{148} twice; tables II, \emph{187-188} (note 295).

\LEnt Nau F. 13 n. 2, 45 n. 3, 171 n. 7, 177, em. 321; II, VII, XIX, em. XXVI and n., 287 n. twice, 288 n., 331.

\LEnt Navis stellae [the stars of Argo] II, \emph{274-276} (supplied from Vh.).

\LEnt \emph{naw’} see \emph{anwā’}.

\LEnt Nawbakht (family) 310.

\LEnt \emph{nawrōz} 67 n. 3, 208 n. 2.

\LEnt an-Nayrīzī (Anaritius) XXXI, 159, em. 235, em. 261; II, XXI.

\LEnt \emph{an-nayrūz} \emph{67}, \emph{68}, \emph{69}, \emph{70}, 208 and n. 2.

\LEnt \emph{nayzĕkā} \RtoL{\Wd{SY}{ܢܝܙܟܐ}} II, 355.

\LEnt Nechepso II, 338.

\LEnt Nembroth the astronomer XXXV.

\LEnt Neoplatonici [the Neoplatonists] 286.

\LEnt Neopythagorici [the Neopythagoreans] 286.

\LEnt Nestle E. II, 342.

\LEnt Neubauer A. LXVII.

\LEnt Nicephorus Gregoras XXXV n. 5.

\LEnt Nicoll A. II, XVIII, 331, 339.

\LEnt Niebuhr C. II, 42.

\LEnt \emph{nisbah} see nomina virorum [the names of men].

\LEnt \emph{nisbah} among some mathematicians 326 (add. LXXX).

\LEnt \Nal{399}Nobbe C. Fr. A. II, XXVIII twice, 215.

\LEnt Nocentini L. 272.

\LEnt nodi [the nodes] see Luna.

\LEnt Nöldeke Th. XVIII n. 2, em. 312 n. 4; II, 48, 194, 199 n., 200 n., 319, 321 n.

\LEnt nomina colorum [the names of colors] II, 286.

\LEnt nomina virorum [the names of men] among the Muslims XI-XII, XV-XVI, XXIX-XXXI.

\LEnt nonagesimus [the nonagesimal] 262 n.; observations of the moon made in it 264.

\LEnt Nonnus II, 197.

\LEnt Nouet A. II, 43, 44, 45.

\LEnt novilunium [the new moon] see Luna nova.

\LEnt nox [night] see dies.

\LEnt nychthemerum [the day and night], mean and unequal \emph{48}; the division of the nychthemeron into sixty minutes \emph{96} lin. 18-31; the variation of the nychthemera [that is, the equation of time] and the conversion of the ones into the others \emph{49} (note 221-223); the equation of time not to be neglected in computing the motions of the moon \emph{49} lin. 1-3; how the equation of time is taken in al-Battānī, how in others 221-222 (add. II, XXIV-XXV), 233; it varies slowly with the motion of the apogee of the sun \emph{49} (note 223); tables of the equation of the nychthemera II, \emph{61-64} (note 222).

\LEnt ‘Obadyāh ben Dāwid XXXIV n. 6.

\LEnt obliquatio, obliquitas epicycli planetarum inferiorum [the obliquation, the obliquity of the epicycle of the inferior planets] II, 250, 252-253.

\LEnt obliquitas eclipticae [the obliquity of the ecliptic] see ecliptica.

\LEnt obliquitas aequata [the equated obliquity], in a spurious passage \emph{36-37} (note 197-198).

\LEnt observationes antiquae [ancient observations] sometimes disagreeing with the more recent ones \emph{5}.

\LEnt occasus [setting] see ortus.

\LEnt occultationes [occultations] see figurae novem; planetae.

\LEnt de Ochoa E. LVII, LVIII; II, VIII n.

\LEnt Oestrup J. II, 46, em. 325 (and n.).

\LEnt \Gr{οἶκοι} II, 313.

\LEnt Oloug Beg (Ulugh Beg) LXVII, 45 n., 67 n., 68 n., 116 n., 154, 156, 160 four times, 164, 182 twice, 183, 184, 190, 191 twice, 192, 193, 221, 248, 249, 284, 286, 293, 303 n., 312; II, XIV n., XVIII, 201, 314, 316, 324 twice, 330, 335 several times, 337 n., 339, 343 n., 344, 354 and n.; — his catalogue of the fixed stars see Ulugh Beg.

\LEnt Omar see Muḥ. b. ‘Omar b. al-Farrukhān.

\LEnt ‘Omar the first II, 200.

\LEnt ‘Omar al-Khayyāmī LXXIX, LXXX.

\LEnt ‘Omārah II, 37.

\LEnt Ophiuchi stellae [the stars of Ophiuchus] II, \emph{151} (and add. 279).

\LEnt von Oppenheim M. XIII, XVIII; II, 40, 42 several times, 43, 45.

\LEnt Oppolzer Th. 226, 228, 230, 231, 232, 233 several times, 234, 237 twice.

\LEnt oppositio [opposition], what it is \emph{129}; when it is complete \emph{131} lin. 10-15.

\LEnt oppositiones Solis et Lunae [the oppositions of the sun and the moon] see syzygiae.

\LEnt ordines declinationis [the orders of the declination] in the ascent and the descent, of the sun \emph{13} and n. 3; II, \emph{58} (note 221); — of the sun, the moon, the planets LXXI (cf. LXXII).

\LEnt origo (\emph{aṣl}) [origin] in chronology \emph{67} lin. 26, \emph{67-70}.

\LEnt Orionis stellae [the stars of Orion] II, \emph{168-169} (and add. 282).

\LEnt ornithias (?) II, \emph{92} (note 234).

\LEnt Orosius 19 n. 5.

\LEnt ortus occasusque signorum [the risings and settings of the signs], summer and winter \emph{20} lin. 34-35; II, \emph{92} (note 232, 234-235); derived with the armillary sphere \emph{142}; see amplitudo.

\LEnt ortus occasusque planetarum [the risings and settings of the planets] see planetarum apparitiones et occultationes.

\LEnt ortus occasusque stellarum [the risings and settings of the stars] with respect to the sun see figurae novem.

\LEnt ortus occasusque cosmici [the cosmical risings and settings] of the lunar mansions see stationes Lunae.

\LEnt Pachymeres see Georgius.

\LEnt Palchus II, XIX.

\LEnt \emph{Pañcasiddhāntikā}, the book, see Varāhamihira.

\LEnt Pappus 264 n.

\LEnt parallaxis [parallax] see Luna, Mercurius, Sol, Venus.

\LEnt paralleli terrestres [the terrestrial parallels], their properties \emph{14-16}.

\LEnt \emph{paramoccastha} II, 313 n.

\LEnt \Gr{παρανατέλλοντα} and \Gr{παρανατέλλοντες} II, 310 n. 5, 312.

\LEnt \emph{Parapegma} at the end of Geminus 300 twice.

\LEnt \emph{Parāśara-siddhānta}, the book, 206.

\LEnt pareclipticus circulus [the pareccliptic circle] of the sun \emph{45} and n. 3; of the moon \emph{50} and n. 1; of the planets \emph{63}, \emph{64}.

\LEnt pars fortunae [the part of fortune] 314 n.; II, 338-339.

\LEnt \emph{parṣūphē} \RtoL{\Wd{SY}{ܦܪܨܘܦܐ}} II, 312.

\LEnt \Nal{400}partes scientiarum [the parts of the sciences], what they are XI n. 8.

\LEnt \Gr{Πατανῆς}, al-Battānī XXX n. 1, XXXVII; II, 223.

\LEnt \emph{Pauliśa-siddhānta}, the book, 206, 207 and n. 1.

\LEnt Paulus Alexandrinus 305, 314 n. 2; II, XXVII, 309 n., 311, 312, 335.

\LEnt Pauthier G. 272 n.

\LEnt paxillus (\emph{watad}) [the cardine, literally «peg»], one of the four intersections of the ecliptic with the horizon and the meridian 248, 313; the cardine of the earth 74 n. 7, 248; the fourth cardine [that is, of the earth], in a spurious passage \emph{149}; the seventh [that is, of the west] and the tenth [that is, of the midheaven], in a spurious passage \emph{149}.

\LEnt Payne-Smith R. II, XXIX twice, 192 n., 355 n., 384.

\LEnt Pegasi stellae [the stars of Pegasus] II, \emph{153-154} (and add. 279).

\LEnt \Gr{περίπατος} among the astrologers II, 354 n.

\LEnt \emph{Periplus maris Erythraei}, the book, II, 37 n. 97.

\LEnt Persae [the Persians], their civil and sidereal year 207-208, 209; the five intercalary days placed in various positions II, 314; their astronomical observations 209 n. 2, 216, 219; the projection of the rays 312; the astrological faces II, 311; see aera, annus, menses, signa, tabula ash-shāh.

\LEnt Persei stellae [the stars of Perseus] II, \emph{150} (and add. 279).

\LEnt pes [foot], a part of the gnomon 182.

\LEnt \emph{peshḥā} \RtoL{\Wd{SY}{ܦܫܚܐ}}, \emph{ōrganōn trayānāy peshḥā} 321; II, XXVI n.

\LEnt Petavius D. 244 n. 2.

\LEnt Petosiris II, 338.

\LEnt Petrus Cluniacensis L n. 2.

\LEnt Pharao 177.

\LEnt Philippus Aridaeus 242-243, see aera; Phil. wrongly called the father of Dhū ’l-qarnayn II, \emph{2} (note 192, 194); wrongly Ph. the founder II, 194.

\LEnt Philo Byzantinus II, 196.

\LEnt pinnulae alhidadae [the sights of the alidade] \emph{143-144}.

\LEnt Piscis australis stellae [the stars of Piscis Austrinus] II, \emph{176-177} (and add. 283).

\LEnt Piscium stellae [the stars of Pisces] II, \emph{166-167} (and add. 281-282).

\LEnt Pizzi I. X n. 4, 250; II, X.

\LEnt planetae [the planets], observed by al-Battānī \emph{65-66}; their spheres or circles \emph{63-65} (note 237-238) and II, 238-245, 247-255; why they suffer no eclipses \emph{55} lin. 14-16; their distances from the earth, diameters, sizes, the sizes of their spheres \emph{120-122} (note 286-290, add. LXXV-LXXVI and II, XXV-XXVII); the arcs of the celestial sphere that the diameters subtend at various distances from the earth, in a spurious passage \emph{123-124} (note 290-292), \emph{130} lin. 14-16; the arcs that the apparent diameters of the epicycles subtend \emph{120-122} (note 290); the digressions of the inferior planets \emph{121} and II, 252, 253; the quick course of the inferior planets about the sun \emph{116} lin. 24 (note 287), \emph{117} lin. 11; see epicyclus, excentricitas, excentricus.

\LEnt planetae [the planets], the apogees of the eccentrics \emph{63} lin. 33, \emph{64} lin. 15; observed by al-Battānī \emph{66} (note 239-242), \emph{114}; they move with the motion of the fixed stars \emph{114}; the proper motions of the apogees necessarily unknown to al-Battānī XL; their directions with respect to the northern limits II, 239, 248-249 n., 254; strange longitudes of the apogees in Theon II, 266 n.; the mean and true apogees of the epicycles see epicyclus planetarum.

\LEnt planetae [the planets], the anomaly of the superior planets = the mean long. of the sun — the mean long. of the planet \emph{113} lin. 23, and II, 204, 239 n.; — the mean longitude of the inferior planets is equal to the mean longitude of the sun \emph{113} lin. 23-25, \emph{121} lin. 19; II, 204; — the mean longitudes derived from the tables \emph{113}; — the motions in longitude corrected by al-Battānī \emph{66} (note 239); the motions of the anomaly corrected by al-Battānī \emph{66} (note 242); — tables of the mean motions (of long. and of anomaly) for the Arabic calendar II, \emph{24-28} (note 204); for the Roman calendar of the era of Dhū ’l-qarnayn II, \emph{102-106} (note 238); in tropical years II, \emph{187} (note 295).

\LEnt planetae [the planets], the hypotheses for explaining the true motions in longitude in the superior planets and in Venus II, 238-243; in Mercury II, 243-245; — the mean equation (that is, the greatest eq. of the center at the mean distance from the earth) \emph{47-48}, \emph{64} lin. 4-7, 220-221; its sine is the semidiameter of the epicycle \emph{48} lin. 1 and 18-20 (note 220-221), \emph{64} lin. 4 (emend. II, XX); — the true center (\emph{markaz}), that is, the true elongation from the apogee of the eccentric \emph{65}, \emph{113-114} and II, 240; — the equated center \emph{113} lin. 28-32; — the true and mean anomaly geometrically \Nal{401}drawn \emph{64} and II, 241; — the equation of the anomaly and of the center \emph{63}, \emph{64}, \emph{65}, and II, 239-243 (of Mercury 244); — the computation of the true longitudes \emph{113-114}; — the tables of the equations of Saturn II, \emph{108-113}; of Jupiter II, \emph{114-119}; of Mars II, \emph{120-125}; of Venus II, \emph{126-131}; of Mercury II, \emph{132-137} (note on them all 238-245).

\LEnt planetae [the planets], the motion in latitude \emph{66}; the theory of the latit. of the superior planets II, 247-249; the theory of the latit. of the inferior planets II, 249-254; the greatest latit. of the inferior planets occur at the inferior conjunctions 116 n. 15; the ascent and descent in latit. \emph{116} (add. LXXI); the latitudes taken from the tables \emph{115-116} (cf. II, 254); when the latitude of the superior planets is northern 282; the tables of the latitudes II, \emph{140-141} (note 247-255).

\LEnt planetae [the planets], the retrogressions and stations \emph{65} (note 238), and II, 245-247; the computation by the tables \emph{114} and in a spurious passage \emph{147} (note 324); the tables of the stations II, \emph{138-139} (note 245-247).

\LEnt planetae [the planets], the appearances and occultations \emph{117-118} (note 283-284 and emend. II, 261-262); their theory II, 255-259; tables II, \emph{142-143} (note 255-269).

\LEnt planetae leves, graves, defluentes [light, heavy and separating planets] \emph{130} lin. 8-9.

\LEnt planetae [the planets] see Mercurius, Venus.

\LEnt Plato the philosopher 283.

\LEnt Plato Tiburtinus [Plato of Tivoli] XXV, XXX, XXXII, XXXVII; his writings L-LVII; his version of the Tetrabiblos (from the Arabic of Ḥunayn b. Isḥāq) LVI, 325 and II, XV, 280, 289 n. three times, 290-291, 341; false statements about him 155, 156; his version of al-Battānī\PrNote{1}{401}{In what follows I leave out the places in which I have cited its various readings of no importance at all.} L-LVI, LX (emend. II, XVII), LXI, LXX, LXXI three times, 1 n., 2 n. twice, 3 n., 4 n., 15 n., 17 n., 18 n. 1 and 5, 20 n. 1, 21 n., 23 n., 26 n. twice, 30 n., 32 n. three times, 34 n., 39 n. four times, 40 n., 45 n., 46 n. several times, 52 n. three times, 54 n. six times, 55 n., 56 n. several times, 63 n. twice, 68 n. twice, 77 n., 80 n., 82 n., 83 n., 86 n., 92 n., 94 n., four times, 97 n. twice, 119 n., 120 n. five times, 133 n., 138-139 n., 144 n. twice, 164, 194 twice, 198 and n. 1, 199, 200 twice, 201 n. 2, 204 (cf. LXXIII), 207, 213 n. 4, 219 twice, 221 twice, 223-224, 227 twice, 228 twice, 229, 230, 231, 232, 237, 238, 254, 259, 264, 271, 275, 276, 282 three times, 283, 289, 290 twice, 291, 316 n. 3, 322 four times; II, V, VII, XXIV n. 1, 161, 262, 289 n. 4, 329, 337 several times, 338 n., 342, 349; it follows a fuller text than the Escorial one 1 n. 2; it has useless additions 21 n. 1, 30 n. 2; additions 32 n. 2, 34 n. 1.

\LEnt Pleiades \emph{125}, 295 and n. 6; II, \emph{157}; the middle of the Pleiades, \Gr{η} Tauri II, \emph{182}.

\LEnt Plinius (Secundus) II, 46 n. 204, 313 twice (and em. n. 3).

\LEnt Plutarchus (Pseudo–) 209, 272.

\LEnt Pollux, \Gr{β} Geminorum, called the Head of Hercules II, \emph{182} (note 290-291); its color II, 283, 285, 287.

\LEnt polus (axis) astrolabii [the pole (axis) of the astrolabe] \emph{141} lin. 34-37 (note 319), \emph{144} lin. 1 and 7.

\LEnt poli borealis altitudo [the altitude of the north pole] see altitudo.

\LEnt Polybius 272.

\LEnt Porphyrius 305 twice, 306; II, 312.

\LEnt praecessio aequinoctiorum [the precession of the equinoxes] see stellae fixae.

\LEnt praecessio Lunae [the gain of the moon on the sun] see Luna.

\LEnt Praesepis medium [the middle of Praesepe], \Gr{ε} Cancri II, \emph{158}.

\LEnt principatus astrologicus [astrological rulership] II, 313 n. 1.

\LEnt Proclus Diadochus 216 n. 1, 218, 236 twice, 289 several times, 300, 320; II, XXI.

\LEnt Proclus (Pseudo–), or the anonymous scholiast on the Tetrabiblos printed at Basel in 1559 in Greek and Latin XXI n. 4, 305; II, XVIII, 312.

\LEnt Procopius II, 203.

\LEnt profectio astrologica [the astrological profection], which the Arabs and our scholars often distinguish from the direction 314, 325; called by the Greeks in the same way as the direction II, 354 n.

\LEnt proiectio orthographica [orthographic projection], its use XLVI, XLVIII; in al-Battānī 183-184, 186, 190-191, 200-201; among the Indians 186; in Ḥabash 178, 186-187; in Oloug Beg 191.

\LEnt proiectio radiorum [the projection of the rays] [that is, the computation of the point of the ecliptic on which falls a ray drawn at 180°, 90°, 60°, 30° from a given planet], computed \Nal{402}\emph{131} (note 307-309); before al-Battānī 309-313 (add. LXXIX); from the quadrature it is always 90° \emph{131} lin. 15-19 (note 306-307); it is not used for the fixed stars \emph{131} lin. 4-6.

\LEnt proiicere a ... [to cast off from ...] [that is, to count from ...] 67 n. 7, \emph{67-70} (passim) etc.

\LEnt promissor (anaereta) 314.

\LEnt \emph{Propädeutik}, the book, II, XIII, 310, 311, 313 twice, 342.

\LEnt prorogatio [prorogation] see directio astrologica.

\LEnt prorogator [the prorogator] see apheta and significator.

\LEnt prosneusis epicycli Lunae [the prosneusis of the epicycle of the moon] (in al-Battānī the equation of the anomaly) II, 224-225.

\LEnt prosneusis seu inclinatio [prosneusis or inclination] in eclipses II, 231-232.

\LEnt \Gr{πρόσωπον} see facies.

\LEnt prosthaphaeresis, a method of computation wrongly found in al-Battānī's formulas 191.

\LEnt prosthaphaeresis longitudinis planetarum [the prosthaphaeresis of the longitude of the planets] is the equation of the anomaly II, 241; it is also (\emph{Alm.} XIII, 4) the digression II, 253 n.

\LEnt Protomes II, \emph{153}.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy] (Baṭlamyūs) VIII, IX, XXIV-XXV, XXXV n. 3, XL lin. 4-5; his books used by al-Battānī XLI; disagreements with al-Battānī XLII, XLIV-XLV, XLVI; al-Battānī's excessive reverence for him XLIII and passim XLVII-XLVIII; al-Battānī knew a mediocre version of the Almagest made from the Syriac XLI (and n. 2) and II, VIII; the Arabic Almagest of the British Museum (nr. 390) II, 272 n., 284-286, 287; two Arabic Almagests of Paris II, 232-233; the Arabic Almagest of the Bodleian Library II, 272 n. (cf. 284 n. 2); the recension of the Almagest made by Naṣīr ad-dīn II, XII, 233 n., 284-287, 323; the Almagest translated by George of Trebizond II, 159, 271, 272; by Gherardo of Cremona (from the Arabic of al-Ḥaǵǵāǵ) 282, and II, 233 n., 266, 272 n., 273, see Liechtenstein; translated into Arabic by al-Ḥaǵǵāǵ see al-Ḥaǵǵāǵ; corrected by Ǵābir b. Aflaḥ 252-253; not translated by Rabban aṭ-Ṭabarī 310; doubtful excerpts from the Almagest XXIV; the so-called compendia of the Almagest XXIV-XXV.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy], his praises \emph{5}; he enjoins long-continued observation of the stars \emph{5}; what radius he chose, and what ratio of it to the circumference \emph{9}; he uses chords \emph{10}; he determines the obliquity of the ecliptic \emph{12}; whether anyone has reached the equator \emph{15}; on the length of the tropical year and the motion of the sun \emph{40-42}, \emph{43}, \emph{45}; on the motions of the moon \emph{51}, \emph{53} twice, \emph{54} three times; disagreements in fixing the conditions of eclipses \emph{55}, \emph{56}, \emph{57} three times, \emph{58} four times, \emph{59-61}; disagreements in the motions of the planets \emph{66} eight times; his era \emph{70-71} and II, \emph{1}; the parallax of the sun \emph{77}; the parallaxes of altitude of the moon \emph{79}, \emph{82}; the triquetrum or parallactic rulers \emph{85} (cf. \emph{143-144} and note 321-322); cited less aptly \emph{96} (note 274-275); the latitudes of the planets \emph{116}; the geocentric distances of the heavenly bodies computed by his continuators \emph{120} twice; cited wrongly, it seems, for Theon on the trepidation \emph{126} (note 298); the length of the year and the motion of the sun corrected \emph{127} five times; the precession corrected \emph{128}; the catalogue of the fixed stars \emph{124-125}; on what principle the stars of the catalogue were chosen by al-Battānī \emph{126} (note 297-298); the tables that al-Battānī says he took from the Almagest II, \emph{1-2} (cf. 191), \emph{93-94}.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy], his \emph{Almagest} LXXVI, 16 n. 2 and 3, 32 n. 2 (Ptolemy's theorem), 48 n., 49 n. several times, 50 n., 52 n. several times, 56 n. 1, 76 n. 3, 78 n. 7, 113 n., 114 n., 115 n. twice, 117 n. 9, 121 n., 139 n. twice, 142 n., 143 n., 153-154 (the theorems on chords), 156 three times, 157 twice, 158 several times, 160, 161, 162 four times, 166, 182 n., 195, 204, 206 three times, 208, 209 three times, 210 three times, 211, 213 twice, 216 several times (the apogee of the sun is thought to be fixed by him), 217 twice, 219, 221 several times, 222-223, 224, 225 twice, 226 several times, 235 twice, 236 three times, 237, 238, 239 several times, 241 several times, 242 several times, 243, 244, 250, 252 several times, 253 several times, 258 several times, 259 twice, em. 260-262, 264 and n., 274, 279-280 (his computation of the apparent conjunction, set out by al-Khāzinī), 283 several times, 284 several times, 285 (false statements about him), 286 several times, 290 several times, 292 several times, 293, 294 several times, 295 several times, 296, 297, 298-300 (for Theon, and 303), 301 (for Geminus, cf. II, XIX), \Nal{403}320 twice, 322, 324 twice; — mathematical formulas 162, 163, 177, 178, 179, 180, 188 twice, 215, 251, 254, 255, 256, 257, 258; — the theories for constructing the tables II, XXIV, 196, 204 twice, 205 several times, 206 several times, 207-208, 209 twice, 220, 221 several times, 222 three times, 223, 224, 225, 226-227, 228, 231 several times, 232 several times, 232-234 (a passage perhaps interpolated), 235-237, 238, 238-245, 246-247, 247-255, 255-258, 259 several times, 328 n.; — the catalogue of the fixed stars, passim in the notes II, 144-177, 184 twice, 185 three times, besides II, 269-270, 270-271, 272; — on the red stars II, 281-291; — II, 340, 341, 343 n., 349 n.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy], his apocrypha: the \emph{Centiloquium} or \Gr{Καρπός} 312 n. and II, XXVI, 312, 354 n. twice, 355; two Arabic commentaries XXV, XXVIII, LVII, and II, XII-XIII, 235 n., 354 n.; — the \emph{Introductio in artem sphaericam} [the Introduction to the art of the sphere] 301 (add. LXXVIII, emend. II, XIX); — the book \emph{al-manshūrāt} on the distances and sizes of the heavenly bodies 287, 288-289 and II, XXV-XXVII.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy], his \emph{Canon} or \emph{Chronologia Regum} [the Canon, or Chronology, of the Kings] II, 191-194 passim.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy], his \emph{Geographia} \emph{17}, 18 n. four times, \emph{20}, 165, 166-169, 175, 176; II, XXVIII, 33-54 n., 210, 211 several times, 212 several times, 213 several times, 215 twice, 217, 220 twice, 358; the Syriac and Arabic versions II, 211 n. 6.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy], his \emph{Hypotheses} II, 243 n. twice, 245, 254-255; — \emph{Inscriptio Canopi} [the Canobic Inscription] 244 n. 2 and II, 245, 255; — the \emph{Phases}, or the appearances of the fixed stars 285; — \emph{Planisphaerium} [the Planisphere] XLIX (emend. II, XVI); — \emph{Tabulae manuales} [the Handy Tables] 242 and II, 194.

\LEnt Ptolemaeus Claudius [Claudius Ptolemy], his \emph{Tetrabiblos} or \emph{Quadripartitum}, translated by Plato of Tivoli from the Arabic translation of Ḥunayn LVI, 325 n., and II, 280, 289 n. three times, 290-291, 341; the Berlin Arabic version XX-XXIII, and II, 331, 336, 350, 356; the Arabic version of Ḥunayn revised by Thābit II, XV, XIX, 280, 289, 290, 322, 323, 353, 355; some Latin editions XXVIII, 305 n. twice; translated by Rabban aṭ-Ṭabarī 310 n. 3; the spurious chapter on the rays 310-311; al-Battānī's commentary XX ff.; ‘Alī's commentary see ‘Alī b. Riḍwān; cited by al-Battānī \emph{134} and in a spurious passage \emph{149}; cited by me 129 twice, 130 several times, 247-248, 248, 249, 251 n. 1, 305 several times, 306 several times, 310 several times, 311 several times, 312 several times, 314, 316 twice, 317 several times, 325; II, XXV, 280, 288-289, 290-291, 309 several times, 310 several times, 313 several times, 314, 322, 323, 326, 327, 330-331, 338 n., 340, 354 n.

\LEnt Ptolemaeus Arnabā (Lagus) II, \emph{2} (note 192, 194 and XXIX).

\LEnt Ptolemaeus Cleopatra II, \emph{2} (note 194).

\LEnt Puchstein O. II, 40.

\LEnt \emph{Pulisa-siddhānta}, the book, 217 n. 3.

\LEnt puncta cardinalia [the cardinal points] see horizontis plagae.

\LEnt Purbachius G. 205, 214, 241 n. 2, 322 n.; II, XVI-XVII, 258.

\LEnt Pusey E. B. II, XVIII and n.

\LEnt al-Qabīṣī see Alcabitius.

\LEnt Qāḍī-zādeh ar-Rūmī LXVII n. 1, LXVIII, 154 n. 1, 161 three times, 174, 176, 293 n. 2, 304 n., II, XXII n., 51.

\LEnt al-Qalaṣādi 326 three times.

\LEnt \emph{qalb al-‘aqrab}, \Gr{α} Scorpii, Antares, \emph{125}; II, \emph{161}; its color II, 283, 285, 287, 289.

\LEnt \emph{qalb al-asad} see Regulus.

\LEnt \emph{al-Qāmūs}, the book, II, 195; see al-Fīrūzābādī.

\LEnt al-Qazwīnī 283, 287 twice (add. II, XXV), 292, 297 twice; II, XXIII n., 323, 326, 329, 332, 333.

\LEnt al-Qazwīnī, Ǵamāl ad-dīn see \emph{Mufīd al-‘ulūm}.

\LEnt \emph{qeṣeb} \RtoL{\Wd{HE}{קֶצֶב}} LXXX.

\LEnt \emph{qiblah}, what it is 136 n. 2; see azimuth qiblae.

\LEnt \emph{al-qilādah} (\Gr{ξ, ο, π}, \emph{d}, \Gr{ρ, υ} Sagittarii) 296.

\LEnt Qodāmah b. Ǵa‘far LXVIII, 17 three times, 18 four times, 166, 167, 168, em. 172 n. 8, em. 176, em. 177 twice; II, XXIII-XXIV, 40 twice, 41, 47.

\LEnt \emph{Qorānus} [the Qur'ān], its verses cited \emph{4-5}.

\LEnt Qosṭā b. Lūqā 158, 285.

\LEnt quadrans muralis [the mural quadrant] \emph{12}, \emph{29} lin. 40, \emph{30} lin. 27, \emph{85} lin. 2; its construction and use \emph{142-143}\PrNote{1}{403}{Misled by the placing of the figure, I had thought that on p. 143, lin. 4 and 5, C was to be read for the B of the manuscript and of Plato. Not at all, as Ph. Angelitti points out to me. The letters E and F, which the manuscript has in the figure of the quadrant near B and D (vol. I, p. 143, n. 2), are to be kept; for EF represents the meridian line drawn on the plane of the ground, to which the side BD of the instrument is fitted. So the vertical side AB faces south and the vertical side DC north; the face divided into degrees faces east, that is, it is on the left of an observer placed on this side of the tropic and looking at the sun in the meridian. — If the side AC stood vertical and turned to the south, the face divided into degrees would face west and, with the numbering it has, would show not the zenith distances but the altitudes of the sun; nor would G be the summer limit and K the winter one. — It should be noted that the Arabs of the Middle Ages, like the ancient Greeks, put the north at the bottom and the south at the top in geographical maps.}.

\LEnt \Nal{404}quadratura vel quadratus aspectus [quadrature, or the square aspect] \emph{129}; its ray is always of 90 degrees \emph{131} lin. 15-19 (note 306-307).

\LEnt quadrilatera circulo inscripta [quadrilaterals inscribed in a circle] \emph{37-38}.

\LEnt Quatremère Et. II, 45, 52.

\LEnt \emph{qubbat al-arḍ} see fornix Terrae.

\LEnt al-Qummī see Abū Naṣr.

\LEnt Quṭb ad-dīn ash-Shīrāzī, his book \emph{at-tuḥfah} LXVIII, 161 n. 3, 162, 173, 174, 176, 293; his book \emph{an-nihāyah} LXVI and II, XIII, 50, 51 three times.

\LEnt \emph{quṭr}, hypotenuse and diameter 181 n. 2.

\LEnt \emph{quwwah}, strength or astrological force XIX n. 3.

\LEnt Rabban aṭ-Ṭabarī 310 and n. 3, 311.

\LEnt Rabiçag de Toledo LXXIX, 158, 309; II, VIII n., 315 (R. Aben Cayut).

\LEnt radiationes [rays] see proiectio radiorum, vis radiorum.

\LEnt radius [radius], divided into 60 parts XLVII; see diametri divisio.

\LEnt radix numeri [the root of a number], what it is \emph{8}; of sexagesimal parts \emph{8}.

\LEnt radix ascensionum [the root of the ascensions], in Regiomontanus 193.

\LEnt Raimondi (Raymundus) G. B. XXIV.

\LEnt \emph{ra’s al-ghūl}, Algol, \Gr{β} Persei II, 279 (according to Vh.); its color II, 287 n.

\LEnt \emph{Rasm} (\emph{ar-rub‘ al-ma‘mūr}), the book, II, 43 n. 1.

\LEnt Rawlinson H. II, XVIII.

\LEnt Reckendorf H. II, 321 twice, 325.

\LEnt reflexio epicycli planetarum inferiorum [the reflexion of the epicycle of the inferior planets] II, 250, 252-253.

\LEnt reges [the kings] of the Assyrians, the Medes, the Persians, the Macedonians, the Romans, the Christian Romans II, \emph{1-3} (note 191-197 and add. XXX-XXXI).

\LEnt Regiomontanus I. (I. de Monteregio, Joh. Müller) XXXVII-VIII, XLV, L, 40 n. 1, 155, 185 and n. 1, 193, 198 and n. 1 (emend. LXXIII), em. 200, em. 201 n. 1, 204 twice, 205, 247, 312, 322; II, 208, em. 209 twice, 240, 258.

\LEnt regula [the ruler], an instrument \emph{91} (lin. 1, 5, 9, 11, 33).

\LEnt regula alkata [the rule of the sector] 192 n. 2.

\LEnt regulae parallacticae, regula Ptolemaica [the parallactic rulers, Ptolemy's ruler] see triquetrum.

\LEnt regula sex quantitatum [the rule of six quantities] 192 n. 2.

\LEnt Regulus (\emph{qalb al-asad} « the Heart of the Lion »), \Gr{α} Leonis, \emph{120}, \emph{124} twice (cf. II, 270), \emph{125}; II, \emph{159}, \emph{178}, 270; the comparison of the distances of the planets with its longitude \emph{66} lin. 20; see al-malakī.

\LEnt Reinaud J.-T. XV n. 4, LXII, 17 n. 1, 19 n. 5, 165, 166, em. 167, em. 175, 176 three times; II, 48 n., 387.

\LEnt Reiske J. J. X n. 4, XV n. 4.

\LEnt revolutiones annorum [the revolutions of the years] [that is, the conversion of elapsed civil years into tropical years] \emph{128-129} (note 304-305); the use of the tables \emph{148}; tables II, \emph{187-188} (note 295).

\LEnt Rhazes (ar-Rāzī, the physician) XXX n. 1.

\LEnt Rhetorius II, 351.

\LEnt Ricci Aug. see Ricius.

\LEnt Riccioli G. B. XVII n. 1, XXXVIII, XL lin. 22, 214 twice, 218, 223, 240, 264 n., 303 n. 9; II, 226, 258.

\LEnt Ricius Aug. 218 n. 1, 303 and n. 9, 304.

\LEnt Rico y Sinobas M. LVII, LVIII three times.

\LEnt \emph{ar-ridf}, \Gr{α} Cygni II, 278 (according to Vh.).

\LEnt Riḍwān Efendī b. ‘Abd Allāh al-falakī ar-Razzāz II, 48, 50 n. 235, 287 n. — He died on Saturday 23 ǵumādà I 1122, that is, 20 July 1710.

\LEnt Riess E. 309 n. (where wrongly Reiss).

\LEnt Rieu C. II, XVI em.

\LEnt Rigel, \Gr{β} Orionis, its name XXX n. 7; see riǵl al-ǵawzā’.

\LEnt \emph{riǵl al-faras}, in the others \emph{riǵl qinṭawros}, \Gr{α} Centauri II, \emph{174}.

\LEnt \Nal{405}\emph{riǵl al-ǵawzā’}, \Gr{β} Orionis, Rigel XXX n. 7; II, \emph{169}, \emph{179}.

\LEnt \emph{ar-rishā’} \emph{125}.

\LEnt Ritter K. XIII n. 8, XVI n. 4; II, 35, 37, 39 three times, 40, 41 several times, 42 several times, 43 several times, 44, 45 twice, 46 several times, 47, 49 twice, 50 twice, 51, 52, 53 three times, 54.

\LEnt Robertus Anglicus L n. 1.

\LEnt Robertus Retinensis (Cataneus, Cestrensis, Ketenensis) XXXIV, XLIX-L.

\LEnt \emph{Romaka-siddhānta}, the book, 206 twice, 218.

\LEnt Romani [the Romans] (ar-Rūm), who they are II, 203; see aera, annus, menses, reges, signa.

\LEnt Ronzevalle S. II, 355.

\LEnt rosa ventorum [the rose of the winds] II, \emph{92} (note 232-235).

\LEnt de Rosen V. XII, XLIII n. 6.

\LEnt de Rossi G. XLI n. 1, LXI n. 1.

\LEnt rotae aquariae comparatio [the comparison with a water wheel] \emph{14} lin. 36, \emph{16} lin. 23.

\LEnt rotae putei comparatio [the comparison with the wheel of a well] \emph{14} lin. 36-37.

\LEnt Rouse Ball W. XLI n. 1.

\LEnt Rudloff G. 213 n. 1, em. 240 twice, em. 293 n.

\LEnt Rudolphus Brugensis [Rudolf of Bruges] XXV (emend. II, XVI), XXXV, XLIX, L.

\LEnt ar-Rūm see Romani.

\LEnt Ruska J. 156.

\LEnt Sabii [the Sabians], who they are XIV-XV.

\LEnt Sachau E. XVII, 170 n. 8, 208 n. 4, 213 n. 2, 215 n. 4, 323, 325; II, XVI, XIX, 39 n. 129, 41, 42, 46 three times, 47, 48, 193, 200 n., 324, 353, 354 n., 355.

\LEnt \emph{sa‘d al-akhbiyah}, \emph{sa‘d bula‘}, \emph{sa‘d adh-dhābiḥ}, \emph{sa‘d as-su‘ūd} \emph{125}; II, XXI.

\LEnt Sadan see Shādhān.

\LEnt Ṣādiq Bey (Muḥ.) II, 38 n. 104. — He died in 1902.

\LEnt sagitta [the arrow, the versed sine], a name of Indian origin 156.

\LEnt sagitta [the arrow] of the lunar disc, of the circle of the shadow (in eclipses of the moon) \emph{99-100} (note 275-276); the arrow of the lunar disc, of the solar disc (in eclipses of the sun) \emph{109}.

\LEnt Sagittae stellae [the stars of Sagitta] II, \emph{152} (and add. 279).

\LEnt Sagittarii stellae [the stars of Sagittarius] II, \emph{162-163} (and add. 281).

\LEnt Sahl b. Bishr (Zahel) LXXVI-VIII, 306 and n. 1; II, 310, 326.

\LEnt \emph{sahm as-sa‘ādah} 314 n. 1; II, 338-339.

\LEnt Saḥnūn b. ‘Othmān al-Wānsharīshī [al-Wansharīsī] 204-205, 206, 208, 291 and n. 2; II, 202, 203, 315-316.

\LEnt Ṣā‘id b. al-Ḥasan al-Andalusī IX, LXX twice, 303, 304.

\LEnt as-Sa‘īdi 269.

\LEnt Saint-Martin J. II, 42 twice.

\LEnt as-Salāwī see Aḥmad an-Nāṣirī.

\LEnt Ṣalībā II, XXVIII.

\LEnt Salmasius Cl. LXXI, LXXII, 309 twice, 314; II, 233, 354 n.

\LEnt Salmon G. LVIII.

\LEnt Salomon ibn Pater II, 334.

\LEnt as-Sam‘ānī XII.

\LEnt \emph{sammà} LXXIX-LXXX; see denominatio.

\LEnt Samps Puchares, Sampsuchares XXXI n. 5, XXXVII, LXXIV; II, 222-223, 329.

\LEnt Sanad b. ‘Alī (Abū ’ṭ-ṭayyib) 157 three times, 211 twice.

\LEnt \emph{sanah ‘aǵamiyyah} II, 202 n.

\LEnt Santritter I. L. XXXVI, LXXV.

\LEnt as-Sanūsī (Muḥ. b. Yūsuf) II, 329 n.

\LEnt \emph{śara} 156.

\LEnt \emph{aṣ-ṣarfah}, a lunar mansion \emph{125}; \Gr{β} Leonis II, \emph{159}.

\LEnt Saturnus [Saturn], called \emph{al-muqātil} by the Arabs of the West 291 (add. LXXVI); II, 349.

\LEnt Sauvaire H. II, 333 n.

\LEnt Savasorda LV, LVI; II, 218 n.; see Abrāhām bar Ḥiyyā.

\LEnt Schaffner F. X. II, 359.

\LEnt Schaton A. 305 n. 1 (add. II, XXVII).

\LEnt Scheden see Shādhān.

\LEnt Schefer Ch. II, XXVIII.

\LEnt \Gr{σχηματισμοί} see figurae novem.

\LEnt Schiaparelli C. X n. 4, LXIV, 18 n. 12; II, VII n., 202.

\LEnt Schiaparelli G. XXXIX n. 1, LI, LXIV, 10 n., 16 n., 39 n., 43 n., 52 n., 53 n., 65 n. twice, 79 n., 81 n., 116 n., 153 n., 159 n., 164, 166, 186 twice, 192, 193, 195, 199, 201, 207, 209, 210, 212, 215, 217 n. 4, 218 n., 222 twice, 223 twice, 224 twice, 225 twice, 226 twice, 228 twice, 229, 231, 232, 234 three times, 235 three times, 237, 238 twice, 241, 242, 246, 248 n., 249 n., 250, 252, 253, 254 twice, 255, 256, 257, 258, 259, 260, 261 n. 1, 262, 263, 265, 268, 271 twice, 272 twice, 273, 274 twice, 275 three times, 276, 279, 281, 282, 284 n., 286, 289 three times, 290 twice, 291, 300 twice, \Nal{406}301 n., 306, 316 n., 319 twice, 321 twice, 327; II, VI, 153, 156, 164, 168, 170, 178, 185, 206, 221 twice, 223, 227, 230 twice, 231, 233, 234, 235, 237, 245 n., 262, 291, 294, 296; his writings 205 n., 209 n., 236, 283, 292; II, 285 n., 288-289.

\LEnt Schjellerup H. C. F. C. 125, 295 n. 2, em. 297 n. 1; II, XXI, 147, 151, 155, 159 twice, 164, 165, 170, 174 three times, 175, 184 twice, 185 five times, 186, 272 n. twice, 273 three times, 277, 286, 288 several times, 324, 346.

\LEnt Schonerus (Schöner) Joh. 247 twice, 282.

\LEnt Schrader Eb. LXXIV; II, 191.

\LEnt Schram R. 210, 212, 233, 244 n. 3.

\LEnt Schreiner M. II, 196 n.

\LEnt Schum W. XXV, XXVII, LI, LXXVIII.

\LEnt sciothericum stratum (horizontale) [the flat (horizontal) sundial] \emph{135-138}; its image \emph{137} (note 319); — the upright (vertical) sundial \emph{138}. See horae (altitudines and azimuth).

\LEnt Scorpii stellae [the stars of Scorpius] II, \emph{161-162} (and add. 281).

\LEnt secundae [seconds] see gradus.

\LEnt Sédillot the younger (L. P. E. A.) VIII, LI, LX, 45 n. 3, 154, 160 n., 221, em. 293 n. 6, 303 n. twice; II, 330 (em.).

\LEnt Sédillot the elder (J. J.) II, 342.

\LEnt See T. J. J. II, 288.

\LEnt Selden J. XXXIV n. 6.

\LEnt Seleucus the Babylonian 209.

\LEnt semidiametrus [semidiameter] see diametrus.

\LEnt semidifferentia duorum dierum [half the difference of the two days], what it is \emph{33}.

\LEnt \emph{semuz} LXXVI.

\LEnt Send see Sanad b. ‘Alī.

\LEnt Serpentis stellae [the stars of Serpens] II, \emph{151-152} (and add. 279).

\LEnt Severus bar Shakakō (Shakkū) 14 n. 2, 171 n. 7; that is, Iacobus Bartelensis.

\LEnt sexagesimae fractiones [sexagesimal fractions] see gradus.

\LEnt sextilis aspectus [the sextile aspect], what it is \emph{129}; how great its ray is \emph{131} lin. 17-18 (note 306); the computation of the sextile ray \emph{131} (note 307-312).

\LEnt Shādhān b. Baḥr XXV-XXVI (add. LXX and II, XVI).

\LEnt Shāfi‘itarum quorumdam doctrina de novilunio [the doctrine of some Shāfi‘ites on the new moon] 266 (lin. 2-3) and n.

\LEnt \emph{ash-Shāh} see tabulae.

\LEnt ash-Shahrastānī II, XXX.

\LEnt ash-Shahrazūrī see Muḥ. b. Maḥmūd,

\LEnt \emph{ash-shakl al-qaṭṭā‘} 192 n. 2.

\LEnt \emph{shama‘ī} II, 284 n. 4, 285, 286, 287.

\LEnt ash-Shammākhī (Abū ’l-‘Abbās Aḥmad b. Sa‘īd b. ‘Abd al-Wāḥid) II, XXX n.

\LEnt Shams ad-dīn al-Bukhārī (Samps Puchares, Sampsuchares) XXXI n. 5, XXXVII, LXXIV; II, 222-223.

\LEnt \emph{ash-sharaṭāni} \emph{125}, 295.

\LEnt ash-Sharqī see ‘Alī b. Aḥmad.

\LEnt \emph{ash-shawlah} \emph{125}.

\LEnt \emph{shibbūr} \RtoL{\Wd{HE}{שׁבור}} II, 351.

\LEnt \emph{ash-shi‘rà ash-sha’miyyah}, Procyon, \Gr{α} Canis Minoris \emph{120}; II, \emph{172} (= al-ghumayṣā’ 295 from Vh.), \emph{179}.

\LEnt \emph{ash-shi‘rà al-yamāniyyah} see Sirius.

\LEnt \emph{Shû-king}, the book, 272.

\LEnt Shun, the king, 272.

\LEnt Shu‘ūbiyyah, who they are XLIII-XLIV, 208 n. 1; al-Battānī perhaps one of them XLIV.

\LEnt Sībawayhi II, 326.

\LEnt Sibṭ al-Māridīnī see Muḥ. Sibṭ. . . . .

\LEnt Sibylla II, 196 (add. II, XXX).

\LEnt \emph{Siddhānta-Śiromaṇi}, the book (by Bhāskara), 206, 293 n. 7.

\LEnt signa [signs] [that is, letters of the alphabet, to be taken for their numerical value, that mark the day of the week on which a given year or month begins] of the Arab years and months \emph{67-68}, \emph{145} (note 322-323) and II, \emph{7} (note 198-200); of the same according to Maslamah II, 300, 301 (note 314); — of the Copts of the Alexandrian era \emph{68}; of the same according to the era of Diocletian II, 303 (note 316); — of the Persians \emph{68}; according to Maslamah II, 301 (note 314); — of the Romans, for the era of Dhū ’l-qarnayn beginning on 1 September \emph{68}, \emph{145-146} (note 323) and II, \emph{8} (note 201-203 and add. XXX); — of the Romans or Syrians, the era counted from 1 October, II, 302 (add. 314-316).

\LEnt signa zodiaci [the signs of the zodiac] \emph{6}; the common or bicorporeal, the fixed and the movable signs XXI n. 2; the kindred or linked signs (\emph{murtabiṭah}) \emph{129}.

\LEnt significator [the significator] \emph{134} lin. 3 from the foot, 313-314.

\LEnt \emph{as-simāk al-a‘zal}, Spica, \Gr{α} Virginis \emph{120}, \emph{125}; II, \emph{160}, \emph{179}.

\LEnt \emph{as-simāk ar-rāmiḥ}, Arcturus, \Gr{α} Bootis \emph{120}; \Nal{407}II, \emph{147}, \emph{159}, \emph{178}; its color II, 283, 284, 287 several times, 288, 289 twice and n. 3.

\LEnt Simeon Logotheta II, 47 n. 214.

\LEnt de Simoni C. XXXVI n. 6, XXXVII n. 1.

\LEnt Simplicius 289 three times.

\LEnt Sinān b. Thābit b. Qurrah XI n. 6, XVI lin. 15.

\LEnt \emph{as-Sindhind}, the book, 156, 207, 217 n., 218 and n. 3, 303 twice.

\LEnt sinus trigonometrici [the trigonometric sines] used by al-Battānī instead of Ptolemy's whole chords \emph{10-11}; called « chords » for short, and the versed sines « versed chords » 11 n. 1, 154 (among the Indians 155); the etymology of the word 154-156 (and XLVII); the sines and versed sines of the Indians 156 twice; tables of sines II, \emph{55-56} (note 220-221); theorems on sines \emph{11} (note 156-157); taking the arc of the sines \emph{11} lin. 23; the proportionality of the sines of the angles to the opposite sides in plane triangles LXXIII lin. 6-8, 181, 191; the proportionality of the sines of the angles to the sines of the opposite sides in spherical triangles XLVIII lin. 1-4; the value of the sine of 1° among the Arabs 154.

\LEnt sinus diei [the sine of the day], what it is in Ḥabash 190.

\LEnt Siouffi N. XV n. 3.

\LEnt \emph{Sīrat Banī Hilāl}, the book, II, 199 n.

\LEnt Sirius (\emph{ash-shi‘rà al-yamāniyyah}) \emph{120}, \emph{124} twice (cf. II, 270), 295; II, \emph{171}, \emph{179}, 270; its Syriac names II, 287; its color II, 283, 286-289.

\LEnt de Slane M.-G. IX n. 9, X n. 3, XIX twice.

\LEnt Slonimski Ch. H. XXXIII.

\LEnt Snellius W. LXXIV, 214.

\LEnt Snouck Hurgronje C. II, 200 n.

\LEnt Sol [the sun], its course and its influence on the earth \emph{6} lin. 11-23; how it casts shadows \emph{14-16}; — its apparent or angular diameter invariable according to Ptolemy \emph{55}, variable according to al-Battānī \emph{56} lin. 2-6, \emph{58}; the quantities of the apparent diameter found by al-Battānī \emph{58} (note 236); the apparent diameters are proportional to the speed of the hourly motion in the zodiac \emph{58} lin. 31 ff. (note 282 lin. 3 ff.); the apparent diameter computed in two ways for any time \emph{106} lin. 27-33 (note 281-282); its diameter and size with respect to the earth according to Ptolemy and al-Battānī \emph{60}; the diameter, in a spurious passage \emph{123} (note 290-291); — the parallax \emph{77-78}, \emph{79} lin. 21, \emph{80-81} (note 257-258); a table of the parallaxes of altitude II, \emph{93-94} (note 235); — see distantia Solis.

\LEnt Sol [the sun], the longitude of its apogee \emph{44} (note 214-219 and add. II, XXIV), \emph{72}; it moves with the motion of precession \emph{72} (cf. note 216-218); the method by which it is computed \emph{43} (note 215 and add. LXXIV); its proper motion could not be known by al-Battānī XL; a fictitious motion of the apogee in Theon of Smyrna LXXIV; the long. according to Theon of Alexandria II, 266 n. 3.

\LEnt Sol [the sun], its mean longitude computed by the tables for the Arabic and the Roman calendar \emph{71}; the mean long. converted into the true \emph{72}; tables of the mean motion for the Arabic calendar II, \emph{19-23} (note 203-204); for the Roman calendar of the era of Dhū ’l-qarnayn II, \emph{72-77} (note 222-223); the mean motion of the sun according to al-Battānī \emph{40-42}, according to others 211.

\LEnt Sol [the sun], the inequality of its motion observed by al-Battānī \emph{43-44}; explained by two hypotheses, of the epicycle and of the eccentric \emph{45-47}; the eccentricity of the orbit in the hypothesis of the eccentric \emph{44} lin. 12-13, \emph{47} lin. 5-6, 213; the eccentricity is the sine of the greatest equation of the center, or the double of the eccentricity of Kepler's ellipse 213 n. 5; the variation of the eccentricity known to az-Zarqālī 214; in the hypothesis of the epicycle, the semidiameter of the epicycle is the sine of the greatest equation of the center \emph{48}, or the eccentricity in the hypoth. of the eccentric \emph{61} lin. 14; — the motion of the inequality or anomaly, what it is \emph{45} lin. 8; the same as the arc of the anomaly, the quantity of the anomaly \emph{46} (lin. 3, 9, 31), \emph{47} lin. 35; how the anomaly is called in Arabic 213 and II, 330; the anomaly of the sun = the mean long. of the {⊙} — the long. of the apogee, \emph{72} lin. 1; the equation of the motion of the sun, or the conversion of the true and the mean motion into one another \emph{45} lin. 1, \emph{72} lin. 8; — the equation [of the center] \emph{72}; the quantity of the equation among the astronomers before al-Battānī 213-214; its variation asserted by az-Zarqālī 214; the computation of the equation \emph{48} (note 219-220); tables of the equation II, \emph{78-83} (note 223); \Nal{408}a table of the unequal hourly motion at the syzygies II, \emph{88} (note 231).

\LEnt Sol [the sun] see altitudo; amplitudo; azimuth; culminatio; declinatio; eclipses; ordines; syzygiae.

\LEnt Sol [the sun], its configurations with the stars at their risings and settings see figurae novem.

\LEnt Sol [the sun], the force of its light in applications \emph{130} (note 305-306).

\LEnt solarium [the sundial] see sciothericum.

\LEnt solstitia [the solstices] \emph{6}; they are found with more difficulty than the equinoxes \emph{41} lin. 2-8 and last (note 212); observed in the time of Apseudes and by Ptolemy \emph{41}; observed by al-Battānī \emph{43} (note 212-213); placed by some in 8° of the signs 300-301 (and add. II, XIX-XX).

\LEnt Sosigenes 236.

\LEnt sphaera armillaris [the armillary sphere] \emph{124}; see globus caelestis.

\LEnt sphaerae caelestis motus diurnus [the daily motion of the celestial sphere], how it appears at different places of the earth \emph{14-16}.

\LEnt sphaerae [spheres], what they are II, 348; the order and size of the spheres \emph{120-122} (note 286-292 and add. II, XXV-XXVII); see Luna, planetae.

\LEnt Spica (\emph{as-sunbulah}), \Gr{α} Virginis, see as-simāk al-a‘zal.

\LEnt Spiegel F. 250.

\LEnt Spitta W. II, 323.

\LEnt Sprenger A. 297 (em. n. 1); II, 50, 200, 345, 387.

\LEnt stadia philetaeria [Philetaerian stadia] 164.

\LEnt Stahl A. F. II, 43, 44, 45, 53 four times.

\LEnt stationes seu mansiones lunares [the lunar stations or mansions] \emph{125} (note 295-297, add. LXXVIII and add. II, XXI).

\LEnt Steinschneider M. VII, IX n. 1, XIV n. 3, XIX twice, XX n. 2, XXIII n. 1 and 4, XXIV several times, XXV four times, XXVI twice, XXVIII, XXXI n. 2, XXXIII n. 7 and 9, XXXIV several times, XXXV several times, XXXVI several times, XXXVII n. 2, XLIX, LVII, LX, LXXI, LXXII, LXXIII n. 1, LXXVI several times, LXXVIII, LXXIX, LXXX, 157 n. 4, 158 n. 5, 216 n. 2, em. 216 n. 4, 250, 293 n. 5, 297, 306 n. 1, 308 n. 5, 309 n. 2, 310 n. three times, 311; II, em. XII n., XVIII n., XIX, XXIV-V, 196 twice, 218 n., 220 n., em. 231 n., 334 n. twice, 339 n., 349, 351 n., 373 twice, 376, 410 n.

\LEnt stellae fixae [the fixed stars], names borrowed from the Arabic XXX; the orders of magnitude \emph{123} and II, 272; why they are called fixed \emph{124}; how many are recorded by Ptolemy \emph{125-126}; observed by al-Battānī \emph{124}; their distances from the earth and sizes \emph{122-123} (note 286-289, LXXV-LXXVI and add. II, XXV-XXVII); how they seem to move at different places of the earth \emph{15}; the arcs of appearance and of occultation \emph{120} (note 285-286); their use in astrological matters \emph{131} lin. 3-7; the red color of some of them II, 283-289; their risings, culminations and settings with respect to the sun see figurae novem.

\LEnt stellae fixae [the fixed stars], their latitude invariable \emph{124} (note 294-295); they have a continuous [motion of precession or of longitude], not one of trepidation \emph{124} (note 292-293 and em. II, 270), \emph{126-128} (note 205, 298-304); the precession unknown before Hipparchus 205 n. 2; the Ptolemaic precession \emph{127-128}; al-Battānī's precession \emph{128} lin. 1-4 (cf. XXXVI, XL, LXXVIII); the table of the motion of the fixed stars II, \emph{107}; the epoch of Ptolemy's catalogue \emph{124} (note 292); the catalogue of the fixed stars falsely ascribed to Menelaus II, 269-270; how Ptolemy's catalogue was reduced by al-Battānī \emph{124} (note 293-294 and add. II, 269-270); on what principle he chose the stars \emph{126} (note 297-298); the catalogue of the fixed stars II, \emph{144-177} (note 269-289); the epoch of the catalogue II, 269 and n. 1; the declinations, meridian altitudes, semidiurnal arcs etc. of the principal fixed stars \emph{126}, tables II, \emph{178-186} (note 289-294).

\LEnt Stephanus the philosopher XXXV n. 5; II, 196.

\LEnt Stern M. A. 207.

\LEnt Stiffe A. W. II, 43.

\LEnt Stöffler Joh. XXIX.

\LEnt Strabo see Valafridus.

\LEnt Le Strange G. 211 n. 1; II, XXVIII, 40, 41, 42, 43, 47, 49 n., 52, 53, 359.

\LEnt Streck M. 211 n.; II, 42, 49, 360, 365, 369, 372.

\LEnt \emph{Ṣubbī} pl. \emph{Ṣubbah} XV n. 3.

\LEnt sublimitas astrologica [the astrological exaltation] II, 313.

\LEnt aṣ-Ṣūfī (‘Abd ar-Raḥmān) XIV n. 3, XXXII n. 3, XXXV n. 3 (Açophius), LXVIII, LXXVIII, 124, 125 twice, 158, 160, 288 n. 3, 292 three times, 294 three times, 295 twice, 296, 297 three times, 298; II, VIII three times, XXI, 144-177 n. (above all 151 twice, 156, 159, 162, 163, 174 twice, 175), 269, \Nal{409}271 (his catalogue of the fixed stars), 272 several times, 273 several times, 274-277 n., 280, 284-288, 327, 329 twice, 334, 342, 344 n., 346, 352.

\LEnt \emph{as-suhà}, the star, 288.

\LEnt \emph{suhayl al-yamānī}, Canopus, \Gr{α} Navis II, \emph{179}, \emph{276}.

\LEnt Sulaymān b. Aḥmad al-Fishtālī II, 287.

\LEnt \emph{as-sunbulah}, Spica, \Gr{α} Virginis II, \emph{160}; see \emph{as-simāk al-a‘zal}.

\LEnt \emph{Sūrya-Siddhānta}, the book, XLVIII, LXVIII, 155, 206 and n. 2 (the double recension), 217, 218 (double rec.), 268 n. 3, 284, 287 n. 11, 293 and n. 7, 303 n. 1.

\LEnt \emph{as-Suryān} II, 302, 304-305 (note 308).

\LEnt as-Sūsī see Muḥ. b. Sa‘īd.

\LEnt Suter H.\PrNote{1}{409}{I leave out the places in which the book on the mathematicians and astronomers of the Arabs is cited only for the convenience of readers.} IX n. 1, XV n. 4, XIX twice, XX n. 2, XXVI n. 2, XXVIII, XXXI n. 5, XXXIII n. 4, XXXIV n. 2, XXXVI n. 1, L n. 3, LVI three times, LVII, LXIII n. 1, LXVI twice, LXIX, LXXIX, LXXX, 154 n. 1, 181 n. 1 (cf. LXXIII), em. 185, 215 n. 3, em. 266 n. 2, 269 n. 3, em. 297 n. 1, 306 n. 1, 310 n. 3 and 8, 320, 326 several times; II, X, XI, XII, XIV twice, XVI twice, XVII, XVIII (and em. n. 2), XIX, XXII n., XXIV n., XXVII, 220 n., 323 n., 333, 373 n.

\LEnt \emph{Synaxarium}, the Arabic-Coptic and the Ethiopic, II, 195.

\LEnt Syncellus G. II, 192 n. twice, 193 n.

\LEnt \Gr{σύγκρασις} II, XVIII-XIX.

\LEnt Syro-Arabici fontes Albatenii [al-Battānī's Syro-Arabic sources] XLI, XLII, XLV, 164, 165, 166 ff., 177; II, VIII, 192, 211, 234.

\LEnt syzygiae mediae [the mean syzygies] according to the wandering (Coptic, Egyptian) years of the era of Dhū ’l-qarnayn and according to the Roman years of the same era \emph{92-93}; the conversion of the mean into the true \emph{93-95} (note 273-274); the table of the mean syzygies in wandering years II, \emph{29-32} (note 205-207), in Roman years II, \emph{84-87} (note 227-230), in Arab years II, 306-307 (note 317); — the computation of the apparent conjunction of the {⊙} and the {☾} \emph{104-106} (note 277-281), by the tables \emph{110}; according to Ptolemy 279-280; according to Thābit, the Tested Tables, the Indians 280; a small table of the unequal hourly motions of the {⊙} and the {☾} at the syzygies II, \emph{88} (note 231).

\LEnt aṭ-Ṭabarī, em. 312 n. 4; II, 40, 191, em. 192 n., 193, 195 twice, 196 n. twice, 198, 199 n., 200 twice, 349, 350; — the glossary XV; II, XVI, 322, 329, 333, 351.

\LEnt aṭ-Ṭabarī, the Persian version II, 313.

\LEnt \emph{ṭabī‘at al-mirrīkh}, Antares, \Gr{α} Scorpii II, 287.

\LEnt \emph{Tabulae Alphonsinae} [the Alfonsine Tables] XXXVI, XXXVIII lin. 1, 28 n. 3, 160, 241 n. 2, 281 (and emend. LXXV), 304; II, 199, 226, 231, 262-266.

\LEnt \emph{Tabulae Iahen} [the Tables of Jaén] see Liber.

\LEnt \emph{Tabulae īlkhānicae} [the Ilkhanic Tables] see Naṣīr ad-dīn aṭ-Ṭūsī.

\LEnt \emph{Tabulae Pisanae} [the Pisan Tables]\PrNote{2}{409}{They exist in a Florentine manuscript; see Björnbo, \emph{Die mathematischen S. Marcohandschriften in Florenz}, Biblioth. Mathem. 3. Folge, VI, 1905, 232-233 (p. 232 n. 2: « Diese Pisanischen Tafeln sind mir sonst unbekannt », these Pisan tables are otherwise unknown to me).} XXXV n. 3.

\LEnt \emph{Tabula Probata} [the Tested Tables] (\emph{az-zīǵ al-mumtaḥan}) 157 and n. 3, 158 five times, 159, 160, 161, 214 n. 1, 219 n., 221 twice, 224, 226 twice, 239 twice, 241 four times, 242 twice, 280, 292, 323; II, XXIV, 174, 213, 353.

\LEnt \emph{Tabulae ash-Shāh} [the Tables of the Shāh] or \emph{ash-shahriyār} or \emph{shahriyārān ash-shāh} 218 and n. 4, 221.

\LEnt \emph{Tabulae Shatro-ayār} [the Tables of Shatro-ayār] 218 n. 4.

\LEnt \emph{Tabulae Toletanae} [the Toledan Tables] see az-Zarqālī.

\LEnt \emph{Tabulae Wintonienses} [the Winchester Tables] XXXV n. 3.

\LEnt \emph{Tāǵ al-‘arūs}, the book, XIII; II, 35, 41, 195, 219 n., 324, 336.

\LEnt \emph{Tāǵ al-azyāǵ}, the book, II, XIII-XIV, 48, 50, 51 twice, 52.

\LEnt at-Tahānawī I, XI; II, XVIII, 324, 327, 328, 339 twice, 340, 341, 352, 353.

\LEnt \emph{Talmūd} 272.

\LEnt at-Tamīmī see ‘Alī b. Ziyād.

\LEnt tangentes [tangents] 181-182; see trigonometria.

\LEnt Tannery P. XXXV n. 5, 161 n. 2, 205, 223, 224, 236, 261, 285, 292 n., 300 n. 5, 320 n.; II, X, 243 n., em. 245 n.

\LEnt \Gr{ταπείνωμα, ταπείνωσις} II, 314.

\LEnt \emph{at-taqwīm} in the tables of eclipses II, 231.

\LEnt \Nal{410}\emph{aṭ-ṭarf} \emph{125}.

\LEnt \emph{Ta’rīkh-i-Rashīdī}, the book, 172 n. 8.

\LEnt \emph{tasmiyah} 326; see sammà.

\LEnt \emph{Tasṭīḥ aṣ-ṣuwar}, the book, XXXIII; its author II, XVI.

\LEnt Taun 299; see Theon Alexandrinus.

\LEnt Tauri stellae [the stars of Taurus] II, \emph{155-157} (and add. 279-280).

\LEnt tempora ascensionum [the times of the ascensions] see ascensionum; tempora aequinoctialia [equinoctial times] are degrees of the equinoctial circle.

\LEnt tempora horaria [the times of the hours] see horaria.

\LEnt tempus datae urbis [the time of a given city], how it is reduced to the time of ar-Raqqah \emph{72-73}, \emph{95}; aequatio temporis [the equation of time] see nychthemera.

\LEnt termini quatuor parallaxium lunarium altitudinis [the four limits of the lunar parallaxes of altitude] \emph{78}; II, \emph{93-94} (note 235-236).

\LEnt termini astrologici [the astrological terms] II, 299 (note 309-310).

\LEnt termini ecliptici [the ecliptic limits] see eclipses.

\LEnt terminus borealis [the northern limit] of the moon 250-251; of the planets II, 248-249 n.

\LEnt Terrae habitatae descriptio [the description of the inhabited earth] according to the ancients \emph{17-19} (note 165-177 and add. II, XXII-XXIII); whether there are inhabitants in the unknown places of the earth \emph{19}; whether there are inhabitants on the line of the equator \emph{14-15}; see fornix Terrae.

\LEnt Tertullianus [Tertullian] 251 n. 1.

\LEnt Teucer (\Gr{Τεῦκρος}) Babylonius [Teucer of Babylon] II, 291, 310 n., 312, 351.

\LEnt ath-Tha‘ālibī II, XVIII n. (the book Yatīmat ad-dahr).

\LEnt Thābit b. Qurrah (Thebit) XVII, XXXII lin. 12 and 24, XXXVI n. 1\PrNote{1}{410}{Björnbo repeats Steinschneider's errors, \emph{Die mathem. S. Marcohandschriften}, Bibl. Math. 3 Folge, VI, 1905, 231 n. 3.}, XLIV n. 4, LXVIII (manuscripts), LXXV-LXXVI (two short treatises), 158 four times (emend. LXXII), 181 n. 1, 205, 208 and n. 4, 216, 266 (the letter on the new moon), 270-271 (the doctrine of the new moon), 280 (the computation of the apparent conjunction of the sun and the moon), 285, 297, 298, 301-302 (emend. LXXVIII-IX), 303, 310, 319; II, XV (the revision of the Tetrabiblos translated by Ḥunayn), XVII, 211, 280 (on nr. 6 of Leo); cf. Ḥunayn.

\LEnt ath-Tha‘labī II, 195.

\LEnt Thebit see Thābit.

\LEnt Theodorus Meliteniota XXXVII; II, 329.

\LEnt Theodosius LVI.

\LEnt Theon Alexandrinus (Thāwun al-Iskandarānī) XXVII n. 1, XL lin. 5, XLI (what al-Battānī took from him), XLV, LXVIII-LXIX, 13 n. 2, 66 n. 3, \emph{69} and n. 7 (the era of the tables), 73 n., 77 n., \emph{82} twice, \emph{84}, \emph{105} twice, 116 n. four times, 117 n., 160 n., 161, 162-163 (and LXXII), 216, 218, 221, 222 twice, 242, 243 twice, 244 several times, 245, 250, 251, 262 three times (add. LXXV), 263 several times, 264 three times, 298-300; II, VIII, XVII, 194, 196, 209, 221, em. 231 three times, 232 three times, 237 several times, 245 (and em. n. 2), 247 n., 259, 260, 262, 266 several times, em. 268, 269, 341, 353, 355.

\LEnt Theon Smyrnaeus LXXIV; II, XXII.

\LEnt Theophanes II, 203; his continuator II, 47 n. 214.

\LEnt Thibaut G. 206, 217 twice, 218, 293 n. 7, 297.

\LEnt \Gr{ϑρόνος} astrologicus [the astrological throne] XXI-XXII.

\LEnt \emph{ath-thurayyā} see Pleiades.

\LEnt Tiglath Pileser II, 35 n. 63.

\LEnt Timocharis 299.

\LEnt Tomaschek W. II, XXVIII three times.

\LEnt \Gr{τόποι}, the twelve celestial houses 247 n.; the domiciles of the sun, the moon, the planets II, 313.

\LEnt \emph{Transversalenfigur} [the transversal figure] 192 n. 2.

\LEnt Trapezuntius G. [George of Trebizond], his version of the Almagest II, 159, 271, 272.

\LEnt trepidatio fixarum [the trepidation of the fixed stars] see stellae fixae.

\LEnt Trianguli stellae [the stars of Triangulum] II, \emph{154} (and add. 279).

\LEnt trigonometria Albatenii [al-Battānī's trigonometry] XLVI-XLVIII (emend. II, XVII).

\LEnt trigonum astrologicum [the astrological trigon] see triplicitas.

\LEnt trinus aspectus [the trine aspect], what it is \emph{129}; how great its ray is \emph{131} lin. 18-19; the computation of its radiation \emph{131} (note 307 ff.).

\LEnt triplicitas astrologica [the astrological triplicity] II, 299 (note 310).

\LEnt triquetrum, regulae parallacticae, regula Ptolemaica [the triquetrum, the parallactic rulers, Ptolemy's ruler] (« alhidada longa » [the long alidade], « duae alhidadae longae » [the two long alidades]) \emph{12} lin. 17-19, \emph{85} lin. 1-2, \emph{143-144} (note 321-322); II, XXVI.

\LEnt \Gr{τροπή}, the trepidation of the fixed stars 298.

\LEnt \Nal{411}Ts‘ai C‘in 272.

\LEnt tubus (\emph{unbūb muǵawwaf}) [the tube] \emph{91} (lin. 1, 5, 9, 11, 34) and note 272 (add. LXXV and II, XVII-XVIII).

\LEnt aṭ-Ṭūsī see Naṣīr ad-dīn.

\LEnt \emph{‘ūbā} \RtoL{\Wd{SY}{ܥܘܒ݁ܐ}} 156.

\LEnt \emph{uccastha} II, 313 n.

\LEnt Ugolinus B. XXXIV n. 3 and 6.

\LEnt Ugolottus B. L.

\LEnt Ulugh Beg, his \emph{Prolegomena} see Oloug Beg; his \emph{catalogue of the fixed stars} II, XV, 153 twice, 174 twice, 175, 177, 272 n., 284-287, 347.

\LEnt ‘Umar b. Muḥ. al-Kindī II, 325 and n.

\LEnt umbra [the shadow] referred to a gnomon of twelve parts \emph{22} (note 182); its azimuth or direction \emph{23}; theorems on shadows (tangents and cotangents) \emph{22} (note 180-182); — umbra erecta seu stans [the vertical shadow], what it is \emph{22} (note 181, 182), derived from the table of the altitudes of the sun \emph{23} lin. 9-12; — umbra extensa [the horizontal shadow], what it is \emph{22} (note 180-181, 182); from it the altitude of the sun is known \emph{22} (note 180-181); derived from the table of the altitudes of the sun \emph{22} lin. 39-41; a table of the horizontal shadow II, \emph{60} (note 221).

\LEnt umbra pinea Terrae [the pine-shaped shadow of the earth] in eclipses \emph{54}, \emph{55} lin. 2, cf. \emph{79} lin. 12; its semidiameter according to al-Battānī \emph{57-61} (note 235); the correction of the semidiameter in two ways \emph{97} lin. 17-20 and lin. 21-24; the length of the shadow in terrestrial radii according to Ptolemy \emph{60}, according to al-Battānī \emph{61}. — See hypotenusa trianguli umbrae.

\LEnt \emph{ūpīqurūs} \RtoL{\Wd{SY}{ܐܘܦܝܩܪܘܣ}} II, 287-288.

\LEnt \emph{‘urf al-asad}, 4 Comae II, \emph{159}.

\LEnt Uri J. II, XII.

\LEnt \emph{‘urqūb ar-rāmī}, \Gr{β} Sagittarii II, \emph{183} nr. 48; the name wrongly given to \Gr{ω} Sagittarii II, \emph{163} (and 281, on the 16th of Sagitt.).

\LEnt Ursae maioris stellae [the stars of Ursa Major] II, \emph{144-145} (and add. 278).

\LEnt Ursae minoris stellae [the stars of Ursa Minor] II, \emph{144} (and add. 278).

\LEnt Usener H. XXXI n. 5, XXXVII n. 4.

\LEnt \emph{utkramajyā} 156.

\LEnt Uzielli G. XXXVIII n. 6.

\LEnt Valafridus Strabo 272 (emend. II, XVIII).

\LEnt Valens see Vettius Valens.

\LEnt Valentinelli I. LII.

\LEnt Vandyck C. XVIII n. 3, LX n. 3.

\LEnt Varāhamihira (the author of the books Laghu-Jātaka and Pañcasiddhāntikā) 206, 207 and n. 1, 217 n. 3, 218 several times, 268 n. 3, 293; II, 313.

\LEnt variatio Lunae seu tertia inaequalitas [the variation of the moon, or the third inequality]; it is about twice the prosneusis of the epicycle or of the equation of the anomaly II, 225 n.

\LEnt variatio stellae [the variation of the star], in a spurious passage \emph{36-37} (note 197-198).

\LEnt Varro II, 291.

\LEnt Veles, Vellix, Vellius see Vettius Valens.

\LEnt venti [the winds] see rosa ventorum.

\LEnt Venus, its anomaly corrected \emph{66}; it is never in opposition to the sun 55 n. 3; its parallax \emph{77} (note 252-253); the long. of its apogee is the very long. of the apogee of the sun \emph{66}, \emph{114} (note 214, 240, 241, 242); it has the same eccentricity and equation of the center as the sun, according to al-Battānī 242. — See planetae.

\LEnt Vernier D. II, 320 n., 346 n.

\LEnt Versio Hispanica operis Albatenii [the Spanish version of al-Battānī's work] LVII-LX (and emend. II, VII-VIII); II, VI, XXIV n. 1, 191 n., 198, 206 n., 207 n., 215-218, 221, 230 n., 262-266, 269, 270, 272, 273, 289, 290 and n. 7, 295 twice, 296, 308, 317, 337 twice; a lacuna filled with its help II, 274-277; variant readings for the catalogue of the fixed stars II, 278-283 and 294.

\LEnt Veteres [the ancients] \emph{6}, \emph{9}, \emph{13} lin. 20 (« quidam », some), \emph{17-19} (geographical matters, note 165, 166 ff.), \emph{40} lin. 28, \emph{41} lin. 2, \emph{86} lin. 8, \emph{88} lin. 2, \emph{120} lin. 18; see astrologi.

\LEnt Vettius Valens (\Gr{Οὐάλης} Wālīs, whence Veles, Vellix, Uellius etc.)\PrNote{1}{411}{Fr. Boll, \emph{Sphaera}, p. 59, confirms the opinions of Letronne, Riess (Pauly-Wissowa I, col. 1822) and Kroll (\emph{Catal. Cod. astr.} II, 86 ff.) on his date: « ist jetzt soviel ziemlich ausgemacht, das Valens dem II. Jahrhundert n. Chr., der Zeit der Antoninen, angehört hat: die späteste Zeitangabe in seinem Werk bezieht sich auf das 17. Regierungsjahr des Antoninus Pius » (it is now as good as settled that Valens belongs to the second century AD, the time of the Antonines: the latest date in his work refers to the seventeenth year of the reign of Antoninus Pius).} LXXI, LXXII, 249, 309 \Nal{412}and n. 5 (add. LXXIX), 314 n.; II, XIX, 309, 327, 339, 354 n.

\LEnt Via Lactea [the Milky Way] II, \emph{152} (nr. 5 of Aquila).

\LEnt Vignes II, 39 twice.

\LEnt Virginis stellae [the stars of Virgo] II, \emph{160} (and add. 281).

\LEnt vis luminum vel radiorum [the force of the lights or of the rays] of the sun, the moon, the planets in applications \emph{130} (note 305-306, add. LXXIX).

\LEnt \emph{Vocabulista in Arabico}, the book, II, VII n., 202.

\LEnt vulgus (\emph{al-‘awāmm}) [the common people] \emph{48} lin. 28; cf. \emph{86} lin. 3-8 (note 266).

\LEnt Walafried Strabo see Valafridus.

\LEnt Wālīs see Vettius Valens.

\LEnt al-Wānsharīshī [al-Wansharīsī] see Saḥnūn b. ‘Othmān.

\LEnt al-Wāqidī II, 196 n.

\LEnt Waṭwāṭ 297.

\LEnt Weber A. II, 313 n.

\LEnt Wellhausen J. II, 196 n., 200.

\LEnt Wenrich J. G. XXIV twice.

\LEnt West E. W. 207, 218.

\LEnt Whitney W. D. 155, 217, 293 n. 7, 303 n. 1.

\LEnt Wiedemann A. LXXIV.

\LEnt Wiedemann Eil. II, 341, 342 n.

\LEnt Wīǵan b. Rustam al-Kūhī 160.

\LEnt Winckler H. XV n. 2, LXXIV; II, 200, 312.

\LEnt Woepcke Fr. LXXIX, 154 four times, 155, 319, 326 several times; II, VI n., 201 n., 323, 335.

\LEnt Wolf R. LXXI, 154, 155, 160 n. 1, 203 n. 1, em. 213 n. 4, 272, em. 283 n., em. 322.

\LEnt Wright W. II, 320 n.

\LEnt Wüstenfeld F. IX n. 9, XVI n. 2, XXIII n. 5, XLIX twice, L n. 2 and 3, 310 n.; II, 45, 52, 203, em. 325 n.

\LEnt Xerxes see Akhashwīros.

\LEnt Yaḥyà b. Abī Manṣūr XXXIII n. 2, 157 several times (from which it is clear that he died in the years 830-831 AD), 211 three times, 221; II, XXIV-XXV.

\LEnt Yaḥyà b. Muḥ. b. Abī ’sh-Shukr al-Maghrabī II, XIV.

\LEnt Ya‘qūb b. Isḥāq see al-Kindī.

\LEnt Ya‘qūb b. Ṭāriq 287-288.

\LEnt al-Ya‘qūbī 171 n. 3; II, 38, 40, 325, 344.

\LEnt Yāqūt X, XII, XIII, LXVIII, 18 n. 11, 171 n., 174 n. 7, 319; II, 35, 39, 40 twice, 41 twice, 45, 46 twice, 47 twice, 48 twice, 49, 51 n., 53 twice, 219 n.

\LEnt Yate C. E. II, XXVIII.

\LEnt \emph{yātēd} \RtoL{\Wd{HE}{יתד}} II, 356.

\LEnt \emph{Yatīmat ad-dahr}, the book (whose author is ath-Tha‘ālibī), II, XVIII n.

\LEnt Yazdaǵird \emph{68} lin. 15-16; the era of the Persians is wrongly said to begin from his death \emph{69} lin. 27 and n. 9.

\LEnt Yazīd the first II, 47.

\LEnt Yĕhūdāh Moscono (Mosconi) XXXIV n. 6.

\LEnt Yĕhūdāh Shĕmū’ēl ben ‘Abbās XXXIV n. 6.

\LEnt Yhuda filius Moysis [Judah son of Moses] II, 315.

\LEnt Yōsēph ben Elī‘ezer 293.

\LEnt \emph{yuga}, a cycle of years 206.

\LEnt Yūsuf b. Tāshufīn II, 218.

\LEnt Zachut (Zakūt \RtoL{\Wd{HE}{זכות}}) Abraham 303.

\LEnt Zadan see Shādhān.

\LEnt Zafi see Agnellini.

\LEnt Zahel see Sahl b. Bishr.

\LEnt az-Zamakhsharī II, 195, 326.

\LEnt Zar’a Yā‘qōb II, 195.

\LEnt az-Zarqālī\footnote{The print has «ar-Zarqālī»; the other entries of the index and the cross-references have az-Zarqālī.} (Arzachel) Abū Isḥāq XXIII, XXIV, XXVIII, XXXIII, XXXV lin. 1 and n. 5, LVIII, LXXII, LXXIII, LXXIV, LXXVI, LXXVIII (false), LXXIX; — his Toledan Tables 157 n. 4, 217; II, 199, 219 three times, 220, 314; — the book of the saphaea 240, 249, 308, 309, 310, 312, 313 n. 2, 339; — he recognized the secular variation of the eccentricity and of the equation of the sun 214; — he attributed a proper motion of libration to the apogee of the sun 217-218 (emend. II, XXIV); — false statements about him 293 n. 6; — Arçachelis for Zahelis 291 (add. LXXVIII).

\LEnt \Nal{413}el Zarquiel see az-Zarqālī.

\LEnt \emph{zawāyā}, the same as « paxilli » [pegs] XXI n. 1, XXIII.

\LEnt \emph{zenith}, why it lacks the article XXX n. 8.

\LEnt \Gr{ζῆσι} XXXI.

\LEnt \emph{zeunzaar} 250.

\LEnt \emph{zīǵ}, what it is XXXI and n. 3.

\LEnt \emph{az-zīǵ al-ma’mūnī al-mumtaḥan} II, 353.

\LEnt \emph{az-zīǵ al-mumtaḥan} see Tabula Probata.

\LEnt Zimmern H. LXXIV.

\LEnt zodiacus [the zodiac] see ecliptica, signa zodiaci.

\LEnt Zonaras II, 203.

\LEnt Zottoli A. 272.

\LEnt \emph{az-zubānayāni} \emph{125} (note 296).

\LEnt \emph{az-zubrah} \emph{125}.

\LEnt Žukovsky V. II, XXVIII.

\LEnt Zuretti C. O. XXII.
\end{multicols}
\clearpage\PartOne\pagestyle{zij}\renewcommand{\thefootnote}{\arabic{footnote}}
\Enter{en}\pagestyle{guide}\clearpage\Drop{glossary}{0}{Glossary: Arabic, Latin, English}
\Banner{EDITORIAL APPENDIX\quad /\quad 1}{Glossary: Arabic, Latin, English}
\noindent The technical terms of the book, with the word of Nallino's Latin and the word of the English translation. The reference leads to a \Go{works}{work in English} that uses the term or explains the thing; where that work has another word, it stands in brackets. A term without a reference was found in none of these works, and its English follows the Arabic. Nallino's own glossary, with the places in the Arabic text, is on p.~\Go{la-part-glo}{\PageFor{la-part-glo}} in Latin and on p.~\Go{en-part-glo}{\PageFor{en-part-glo}} in English.\par\medskip
\noindent{\sffamily\footnotesize\bfseries\color{Ink}\hbox to\linewidth{\hbox to 41mm{Arabic\hfil}\hbox to 36mm{Latin\hfil}\hbox to 50mm{English\hfil}Reference\hfil}}\par\vskip 4pt\Rule
{\small\GRow{\AR{فلك البروج}}{falak al-burūj}{ecliptica}{the ecliptic\ {\footnotesize(literally “the sphere of the signs”)}}{van Dalen, p. 562}
\GRow{\AR{منطقة فلك البروج}\\\AR{نطاق البروج}}{minṭaqat falak al-burūj / niṭāq al-burūj}{zodiacus; ecliptica}{the belt of the ecliptic / the belt of the signs}{van Dalen, p. 564 (belt)}
\GRow{\AR{فلك معدّل النهار}}{falak muʿaddil al-nahār}{circulus aequinoctialis}{the equator\ {\footnotesize(the celestial equator; literally “the sphere of the equalizer of the day”)}}{Dreyer, p. 38 (celestial equator)}
\GRow{\AR{خطّ الاستواء}}{khaṭṭ al-istiwāʾ}{aequator}{the line of equality\ {\footnotesize(the terrestrial equator)}}{van Dalen, p. 556 (equator)}
\GRow{\AR{الفلك المستقيم}}{al-falak al-mustaqīm}{sphaera recta}{the right sphere\ {\footnotesize(the sphere as seen from the terrestrial equator)}}{}
\GRow{\AR{دائرة الفلك}}{dāʾirat al-falak}{circulus sphaerae caelestis}{the circle of the sphere}{}
\GRow{\AR{فلك نصف النهار}}{falak niṣf al-nahār}{circulus meridianus}{the meridian circle}{Sachau, p. 6 (meridian)}
\GRow{\AR{خطّ نصف النهار}}{khaṭṭ niṣf al-nahār}{linea meridiana}{the meridian line}{}
\GRow{\AR{دائرة الافق}}{dāʾirat al-ufuq}{circulus horizontis}{the horizon circle}{Sachau, p. 5}
\GRow{\AR{دائرة الارتفاع}}{dāʾirat al-irtifāʿ}{circulus altitudinis}{the circle of altitude\ {\footnotesize(a vertical circle)}}{}
\GRow{\AR{سمت الرؤس}}{samt al-ruʾūs}{zenith}{the zenith\ {\footnotesize(literally “the direction of the heads”)}}{van Dalen, p. 558}
\GRow{\AR{سمت}}{samt}{azimuth; directio}{azimuth; direction}{van Dalen, p. 558}
\GRow{\AR{سعة المشرق}}{saʿat al-mashriq}{amplitudo ortus}{the amplitude of rising}{}
\GRow{\AR{الميل}}{al-mayl}{obliquitas; declinatio}{the inclination (of the ecliptic); the declination (of a degree of the ecliptic or of the sun)\ {\footnotesize(al-Battānī keeps it apart from the distance of a star from the equator)}}{van Dalen, p. 563 (declination)}
\GRow{\AR{البعد عن فلك معدّل النهار}}{al-buʿd ʿan falak muʿaddil al-nahār}{distantia a circulo aequinoctiali}{the distance from the equator\ {\footnotesize(of a star that lies off the ecliptic)}}{}
\GRow{\AR{مطالع}}{maṭāliʿ}{ascensiones}{ascensions}{van Dalen, p. 560}
\GRow{\AR{مطالع البروج في الفلك المستقيم}}{maṭāliʿ al-burūj fī l-falak al-mustaqīm}{ascensiones signorum in sphaera recta}{the ascensions of the signs in the right sphere\ {\footnotesize(right ascensions)}}{van Dalen, p. 560 (right ascensions)}
\GRow{\AR{مطالع البروج في البلد}}{maṭāliʿ al-burūj fī l-balad}{ascensiones signorum in regionibus}{the ascensions of the signs in a locality\ {\footnotesize(oblique ascensions)}}{van Dalen, p. 560 (oblique ascensions)}
\GRow{\AR{يتوسّط السماء}}{yatawassaṭ al-samāʾ}{culminat}{culminates (with)\ {\footnotesize(literally “is in the middle of the sky”)}}{Dreyer, p. 48 (culmination)}
\GRow{\AR{الارتفاع}}{al-irtifāʿ}{altitudo}{the altitude}{van Dalen, p. 557}
\GRow{\AR{الظلّ البسيط}\\\AR{المبسوط}}{al-ẓill al-basīṭ / al-mabsūṭ}{umbra extensa}{the horizontal shadow\ {\footnotesize(cast by a vertical gnomon on a horizontal plane)}}{van Dalen, p. 560 (second tangent, cotangent)}
\GRow{\AR{الظلّ القائم}}{al-ẓill al-qāʾim}{umbra erecta}{the vertical shadow\ {\footnotesize(cast by a horizontal gnomon on a vertical plane)}}{van Dalen, p. 560 (first tangent)}
\GRow{\AR{قوس النهار}}{qaws al-nahār}{arcus diurnus}{the arc of the day}{}
\GRow{\AR{الساعات المعتدلة}}{al-sāʿāt al-muʿtadila}{horae aequinoctiales}{equal hours}{van Dalen, p. 558}
\GRow{\AR{الساعات الزمانيّة}}{al-sāʿāt al-zamāniyya}{horae temporales}{seasonal hours\ {\footnotesize(a twelfth of the daytime or of the night)}}{van Dalen, p. 558}
\GRow{\AR{ازمان الساعات}}{azmān al-sāʿāt}{tempora horaria}{the times of the hours\ {\footnotesize(the length of a seasonal hour in degrees of the equator)}}{van Dalen, p. 555 (parts of the hours)}
\GRow{\AR{ساعات التقويم}}{sāʿāt al-taqwīm}{horae correctae}{the hours of computation\ {\footnotesize(mean equal hours after noon at al-Raqqa, the time argument of the tables)}}{}
\GRow{\AR{الطالع}}{al-ṭāliʿ}{ascendens}{the ascendant}{van Dalen, p. 560}
\GRow{\AR{البيوت}}{al-buyūt}{domus}{the houses}{van Dalen, p. 554}
\GRow{\AR{البعد الأبعد}}{al-buʿd al-abʿad}{longinquitas maxima}{the farthest distance\ {\footnotesize(the apogee)}}{van Dalen, p. 553}
\GRow{\AR{العقدة}}{al-ʿuqda}{nodus}{the node}{Dreyer, p. 92}
\GRow{\AR{الرأس والذنب}}{al-raʾs wa-l-dhanab}{Caput et Cauda}{the head and the tail\ {\footnotesize(the ascending and the descending node)}}{Sachau, p. 91 (Caput Draconis)}
\GRow{\AR{اختلاف المنظر}}{ikhtilāf al-manẓar}{parallaxis}{parallax}{van Dalen, p. 556}
\GRow{\AR{الاجتماع والمقابلة}}{al-ijtimāʿ wa-l-muqābala}{coniunctio et oppositio}{conjunction and opposition}{van Dalen, pp. 555, 562}
\GRow{\AR{الكسوف}}{al-kusūf}{eclipsis}{eclipse\ {\footnotesize(used for both luminaries)}}{van Dalen, p. 563}
\GRow{\AR{الانجلاء}}{al-injilāʾ}{emersio}{the clearing\ {\footnotesize(the end of an eclipse)}}{}
\GRow{\AR{النيّران}}{al-nayyirān}{luminaria}{the two luminaries\ {\footnotesize(the sun and the moon)}}{van Dalen, p. 564}
\GRow{\AR{الكواكب المتحيّرة}}{al-kawākib al-mutaḥayyira}{planetae}{the wandering stars\ {\footnotesize(the five planets)}}{Dreyer, p. 94}
\GRow{\AR{الكواكب الثابتة}}{al-kawākib al-thābita}{stellae fixae}{the fixed stars}{van Dalen, p. 563}
\GRow{\AR{المقام والرجوع}}{al-maqām wa-l-rujūʿ}{statio et regressus}{station and retrogradation}{van Dalen, pp. 557, 563}
\GRow{\AR{الظهور والاختفاء}}{al-ẓuhūr wa-l-ikhtifāʾ}{apparitio et occultatio}{appearance and disappearance}{van Dalen, pp. 556–557 (to become invisible, to become visible)}
\GRow{\AR{الهلال}}{al-hilāl}{nova Luna}{the crescent}{van Dalen, p. 564}
\GRow{\AR{الاتّصالات}}{al-ittiṣālāt}{applicationes}{the applications\ {\footnotesize(astrological aspects)}}{Wright, § 489}
\GRow{\AR{تحاويل السنين}}{taḥāwīl al-sinīn}{revolutiones annorum}{the revolutions of the years}{Wright, § 521 (anniversaries)}
\GRow{\AR{الرخامة}}{al-rukhāma}{tabula marmorea}{the sundial\ {\footnotesize(literally “the marble slab”)}}{}
\GRow{\AR{البيضة}}{al-bayḍa}{ovum}{the egg\ {\footnotesize(an instrument in the shape of the sphere)}}{}
\GRow{\AR{اصحاب الطلسمات}}{aṣḥāb al-ṭilasmāt}{astrologi}{the masters of talismans}{}
\GRow{\AR{الصورة}}{al-ṣūra}{constellatio}{the constellation\ {\footnotesize(literally “the figure”, as the star catalogue translates it, where stars may lie outside the drawn figure of their constellation)}}{van Dalen, p. 559}
\GRow{\AR{البرج}}{al-burj}{signum}{the sign}{van Dalen, p. 553}
\GRow{\AR{الجزء}}{al-juzʾ}{pars; gradus}{the part; the degree\ {\footnotesize(a 360th of the circle; al-Battānī says these parts are also called degrees)}}{van Dalen, p. 554}
\GRow{\AR{الدرجة}}{al-daraja}{gradus}{the degree}{van Dalen, p. 556}
\GRow{\AR{الدقيقة}}{al-daqīqa}{minutum}{the minute}{van Dalen, p. 556}
\GRow{\AR{الثانية}}{al-thāniya}{secunda}{the second\ {\footnotesize(the further orders: thirds, fourths … twentieths)}}{van Dalen, p. 554}
\GRow{\AR{الجنس}}{al-jins}{ordo}{the order\ {\footnotesize(of the sexagesimal fractions)}}{}
\GRow{\AR{الدور}}{al-dawr}{circulus}{the revolution\ {\footnotesize(360 degrees)}}{van Dalen, p. 556 (rotation, full circle)}
\GRow{\AR{البسط}}{al-basṭ}{conversio}{conversion (into a lower order)}{}
\GRow{\AR{عدد مطلق}}{ʿadad muṭlaq}{numerus}{an absolute number\ {\footnotesize(a number taken by itself, not in a sexagesimal order)}}{}
\GRow{\AR{الممتحن}}{al-mumtaḥan}{probatus}{tested\ {\footnotesize(verified by observation)}}{van Dalen, p. 563 (verified)}
\GRow{\AR{القطر}}{al-quṭr}{diametrus}{the diameter}{van Dalen, p. 562}
\GRow{\AR{نصف القطر}}{niṣf al-quṭr}{semidiametrus}{the radius\ {\footnotesize(60 parts in al-Battānī's tables)}}{van Dalen, p. 564}
\GRow{\AR{المحيط}}{al-muḥīṭ}{circumferentia}{the circumference}{Dreyer, p. 16}
\GRow{\AR{القوس}}{al-qaws}{arcus}{the arc\ {\footnotesize(plural al-qisiyy)}}{van Dalen, p. 563}
\GRow{\AR{الوتر}}{al-watar}{chorda; sinus}{the chord; from chapter 3 on, the sine\ {\footnotesize(chapter 3 defines the halved chord and then calls it simply “chord”)}}{Dreyer, p. 152; van Dalen, p. 555 (sine)}
\GRow{\AR{الوتر المنصّف}}{al-watar al-munaṣṣaf}{sinus}{the halved chord; the sine\ {\footnotesize(half the chord of twice the arc, in parts of a radius of 60; other Arabic authors say jayb)}}{van Dalen, p. 555 (sine)}
\GRow{\AR{الوتر التامّ}}{al-watar al-tāmm}{chorda integra}{the full chord\ {\footnotesize(the chord of the arc itself)}}{}
\GRow{\AR{الوتر الراجع}}{al-watar al-rājiʿ}{sinus versus}{the versed sine\ {\footnotesize(literally “the returning chord”: 60 − Sin(90° − a) for an arc a)}}{van Dalen, p. 558}
\GRow{\AR{القوس الراجعة}}{al-qaws al-rājiʿa}{arcus sinui verso respondens}{the arc of a versed sine}{}
\GRow{\AR{وتر ما يبقى لتمام القوس الى ربع الدائرة}}{watar mā yabqā li-tamām al-qaws ilā rubʿ al-dāʾira}{sinus complementi; cosinus}{the sine of the complement\ {\footnotesize(the cosine; literally “the sine of what remains to complete the arc to a quarter of the circle”)}}{van Dalen, p. 554 (complement)}
\GRow{\AR{تقويس}}{taqwīs}{arcuatio}{taking the arc\ {\footnotesize(finding the arc that belongs to a given chord or sine)}}{}
\GRow{\AR{الجذر}}{al-jidhr}{radix}{the root\ {\footnotesize(the square root)}}{}
\GRow{\AR{البرهان}}{al-burhān}{demonstratio geometrica; probatio}{proof}{van Dalen, p. 553}
\GRow{\AR{الاعتدال}}{al-iʿtidāl}{aequinoctium}{the equinox}{Sachau, p. 150}
\GRow{\AR{المنقلب}\\\AR{الانقلاب}}{al-munqalab / al-inqilāb}{solstitium; punctum solstitiale}{the solstice; the solstitial point}{Sachau, p. 9}
\GRow{\AR{دائرة وسط السماء}}{dāʾirat wasaṭ al-samāʾ}{circulus medii Caeli}{the circle of the middle of the sky\ {\footnotesize(the meridian circle)}}{}
\GRow{\AR{الرصد}}{al-raṣd}{observatio}{observation}{van Dalen, p. 557}
\GRow{\AR{العضادة الطويلة}}{al-ʿiḍāda al-ṭawīla}{triquetrum; regulae parallacticae}{the long alidade\ {\footnotesize(Ptolemy's parallactic instrument)}}{}
\GRow{\AR{اللبنة}}{al-libna}{quadrans muralis}{the brick\ {\footnotesize(Ptolemy's plinth, a quadrant set up in the plane of the meridian)}}{}
\GRow{\AR{حصّة}}{ḥiṣṣa}{portio; argumentum}{the share; the argument\ {\footnotesize(as “argument”: the number with which a table is entered)}}{van Dalen, p. 555}
\GRow{\AR{حصّة الميل}}{ḥiṣṣat al-mayl}{argumentum declinationis}{the argument of the declination\ {\footnotesize(the distance of a degree of the ecliptic from the beginning of Aries)}}{van Dalen, p. 555 (latitude argument)}
\GRow{\AR{المرتبة}}{al-martaba}{ordo}{the rank\ {\footnotesize(one of the six parts of 15° of each quarter of the ecliptic (Greek bathmos))}}{}
\GRow{\AR{الصعود والهبوط}}{al-ṣuʿūd wa-l-hubūṭ}{ascensus et descensus}{ascent and descent\ {\footnotesize(of the sun in declination)}}{van Dalen, pp. 559, 564 (ascending, descending)}
\GRow{\AR{زمان}\\\AR{ازمان}}{zamān, pl. azmān}{tempus}{a time\ {\footnotesize(a degree of the equator, the measure of the daily turning of the sphere)}}{van Dalen, p. 555 (equatorial degrees)}
\GRow{\AR{البلد}\\\AR{البلدان}}{al-balad, pl. al-buldān}{regio; locus}{the locality\ {\footnotesize(a place on the earth, with its latitude; also a town)}}{van Dalen, p. 554}
\GRow{\AR{الاقليم}\\\AR{الاقاليم}}{al-iqlīm, pl. al-aqālīm}{clima}{the clime\ {\footnotesize(one of the seven zones of latitude of the inhabited earth; also the region of a given latitude (“clime”, not “climate” in the modern sense))}}{van Dalen, p. 562 (climate)}
\GRow{\AR{العمران}}{al-ʿumrān}{terra habitabilis; loca culta}{the inhabited land}{van Dalen, p. 562 (the inhabited world)}
\GRow{\AR{الربع المسكون}}{al-rubʿ al-maskūn}{terra habitabilis}{the inhabited quarter [of the earth]}{}
\GRow{\AR{الميل}\\\AR{الاميال}}{al-mīl, pl. al-amyāl}{milliarium}{the mile\ {\footnotesize(not to be confused with al-mayl, the declination, written with the same letters)}}{Sachau, p. 41}
\GRow{\AR{خليج}}{khalīj}{sinus}{gulf; strait\ {\footnotesize(a branch of a sea: the Berber Gulf, the Strait of Gibraltar, the Bosporus)}}{}
\GRow{\AR{الجزائر الخالدات}}{al-jazāʾir al-khālidāt}{insulae Aeternae}{the Eternal Islands\ {\footnotesize(the Fortunate Islands, from which longitudes are counted)}}{van Dalen, p. 555 (Fortunate Isles)}
\GRow{\AR{قبّة الارض}}{qubbat al-arḍ}{fornix (cupola) Terrae}{the dome of the earth\ {\footnotesize(the point of the equator midway in longitude across the inhabited earth)}}{}
\GRow{\AR{القائمون}}{al-qāʾimūn}{res erectae}{people standing\ {\footnotesize(their noon shadows show on which side of the zenith the sun passes (chapter 6))}}{}
\GRow{\AR{دولابيّ}\\\AR{رحاويّ}}{dūlābī / raḥāwī}{ut rota aquaria / ut mola}{like a water-wheel / like a millstone\ {\footnotesize(the turning of the sphere at the equator and at the pole)}}{}
\GRow{\AR{زيادة النهار الاطول}}{ziyādat al-nahār al-aṭwal}{incrementum longissimi diei}{the excess of the longest day\ {\footnotesize(its excess over 12 hours)}}{van Dalen, p. 561 (equation of daylight)}
\GRow{\AR{نصف قوس النهار}}{niṣf qaws al-nahār}{arcus semidiurnus}{half the arc of the day}{}
\GRow{\AR{المطلع}\\\AR{المغيب}}{al-maṭlaʿ / al-maghīb}{ortus / occasus}{the rising [point] / the setting [point]}{}
\GRow{\AR{سمت المطلع والمغيب}}{samt al-maṭlaʿ wa-l-maghīb}{azimuth ortus et occasus; amplitudo}{the azimuth of the rising and setting\ {\footnotesize(measured from the rising or setting point of the equator: the amplitude)}}{}
\GRow{\AR{النهار المعتدل}}{al-nahār al-muʿtadil}{dies medius}{the equinoctial day\ {\footnotesize(the day of 12 hours)}}{}
\GRow{\AR{نقصان النهار الاقصر}}{nuqṣān al-nahār al-aqṣar}{decrementum diei brevissimi}{the shortfall of the shortest day\ {\footnotesize(its shortfall from 12 hours)}}{}
\GRow{\AR{اختلاف النهار}}{ikhtilāf al-nahār}{differentia diei}{the difference of the day\ {\footnotesize(the excess or shortfall of a day with respect to 12 hours)}}{van Dalen, p. 561 (equation of daylight)}
\GRow{\AR{المقياس}}{al-miqyās}{gnomon}{the gnomon\ {\footnotesize(literally “the measure”; divided into 12 parts or digits)}}{van Dalen, p. 563}
\GRow{\AR{الظلّ المنتصب}}{al-ẓill al-muntaṣab}{umbra erecta}{the erect shadow\ {\footnotesize(the vertical shadow)}}{van Dalen, p. 560 (first tangent)}
\GRow{\AR{قطر مثلّثة الظلّ}}{quṭr muthallathat al-ẓill}{hypotenusa trianguli umbrae}{the hypotenuse of the shadow triangle\ {\footnotesize(literally “the diameter of the triangle of the shadow”)}}{}
\GRow{\AR{إصبع}\\\AR{اصابع}}{iṣbaʿ, pl. aṣābiʿ}{digitus}{the digit\ {\footnotesize(literally “finger”: a twelfth of the gnomon)}}{van Dalen, p. 559}
\GRow{\AR{التعديل}}{al-taʿdīl}{interpolatio}{interpolation\ {\footnotesize(in the use of the tables; also “correction”, “equation”)}}{van Dalen, p. 558}
\GRow{\AR{اصحاب الحساب}}{aṣḥāb al-ḥisāb}{calculatores}{the calculators\ {\footnotesize(those who compute tables)}}{}
\GRow{\AR{اختلاف الافق}}{ikhtilāf al-ufuq}{differentia horizontis}{the difference of the horizon\ {\footnotesize(in modern terms sin h · tan φ, always southern (chapter 11))}}{}
\GRow{\AR{العمود الموري}}{al-ʿamūd al-mūrī}{stilus}{the indicating rod\ {\footnotesize(the rod set up at the center of the meridian circle (chapter 12))}}{}
\GRow{\AR{الارتفاع الذي لا ميل لسمته}}{al-irtifāʿ alladhī lā mayla li-samtihi}{altitudo cuius azimuth declinatione caret}{the altitude whose azimuth has no inclination\ {\footnotesize(the altitude of the sun when it stands due east or due west)}}{}
\GRow{\AR{نظير}}{naẓīr}{nadir}{the counterpart\ {\footnotesize(the sign or degree opposite on the ecliptic)}}{}
\GRow{\AR{المقابل}}{al-muqābil}{oppositus}{the opposite}{Wright, § 373}
\GRow{\AR{درج السواء}}{daraj al-sawāʾ}{gradus aequalitatis}{degrees of equality\ {\footnotesize(degrees of the ecliptic, as against the times of the equator that rise or culminate with them)}}{van Dalen, p. 556 (equal degrees)}
\GRow{\AR{تقويس المطالع}}{taqwīs al-maṭāliʿ}{arcuatio ascensionum}{taking the arc of the ascensions\ {\footnotesize(finding the degree of the ecliptic from its ascension)}}{}
\GRow{\AR{سطر العدد المشترك}}{saṭr al-ʿadad al-mushtarak}{columna numerorum}{the common column of numbers\ {\footnotesize(the column of arguments shared by the columns of the signs)}}{van Dalen, p. 558 (argument column)}
\GRow{\AR{الساعات المعوّجة}}{al-sāʿāt al-muʿawwaja}{horae obliquae}{the crooked hours\ {\footnotesize(the seasonal hours)}}{Sachau, p. 9 (horae temporales obliquae)}
\GRow{\AR{قوس الليل}}{qaws al-layl}{arcus nocturnus}{the arc of the night}{}
\GRow{\AR{العرض المعدّل}}{al-ʿarḍ al-muʿaddal}{latitudo aequata}{the adjusted latitude\ {\footnotesize(the latitude of a star with the second declination of its degree added or subtracted (chapter 18))}}{}
\GRow{\AR{الميل الثاني}}{al-mayl al-thānī}{declinatio secunda}{the second declination\ {\footnotesize(the arc of the circle through the poles of the ecliptic between a degree and the equator; al-Battānī calls it simply “declination”)}}{van Dalen, p. 563}
\GRow{\AR{اختلاف مجاز الكوكب في وسط السماء}}{ikhtilāf majāz al-kawkab fī wasaṭ al-samāʾ}{differentia transitus stellae per medium Caelum}{the difference of the passage of the star through the middle of the sky\ {\footnotesize(the difference in right ascension between a star and its degree (chapter 18))}}{}
\GRow{\AR{اختلاف ربع دائرة الكوكب}}{ikhtilāf rubʿ dāʾirat al-kawkab}{differentia quadrantis circuli stellae}{the difference of the quarter of the circle of the star\ {\footnotesize(the ascensional difference of a star (chapter 19))}}{}
\GRow{\AR{قوس مستوية}\\\AR{راجعة}}{qaws mustawiya / rājiʿa}{arcus rectus / versus}{the arc of a direct sine / of a versed sine}{}
\GRow{\AR{البعد المعدّل}}{al-buʿd al-muʿaddal}{declinatio aequata}{the adjusted distance\ {\footnotesize(the difference or sum of the declination of a star and that of its culminating degree (chapter 25))}}{}
\GRow{\AR{الميل المعدّل}}{al-mayl al-muʿaddal}{obliquitas aequata}{the adjusted inclination\ {\footnotesize(chapter 25)}}{}
\GRow{\AR{الوتر الأطول}}{al-watar al-aṭwal}{sinus longissimus}{the longest chord\ {\footnotesize(120 less the sine of the complement of the inclination (chapter 25))}}{}
\GRow{\AR{الوتر الزائد}}{al-watar al-zāʾid}{sinus crescens}{the exceeding chord\ {\footnotesize(120 less the sine of the complement of the declination of the culminating degree (chapter 25))}}{}
\GRow{\AR{اختلاف الكوكب}}{ikhtilāf al-kawkab}{variatio stellae}{the variation of the star\ {\footnotesize(the difference in right ascension between the culminating degree and the degree of the star (chapter 25))}}{}
\GRow{\AR{المقسوم}}{al-maqsūm}{divisum}{the dividend\ {\footnotesize(a named intermediate quantity of chapter 25)}}{}
\GRow{\AR{الفلك الخارج المركز}}{al-falak al-khārij al-markaz}{excentricus}{the eccentric sphere\ {\footnotesize(a sphere whose center is not the center of the earth)}}{van Dalen, p. 562}
\GRow{\AR{فلك التدوير}}{falak al-tadwīr}{epicyclus}{the epicycle\ {\footnotesize(literally “the sphere of turning”)}}{van Dalen, p. 562}
\GRow{\AR{البعد الاقرب}}{al-buʿd al-aqrab}{perigeum}{the nearest distance\ {\footnotesize(the perigee)}}{van Dalen, p. 553}
\GRow{\AR{الفلك الممثّل}}{al-falak al-mumaththal}{circulus pareclipticus}{the parecliptic sphere\ {\footnotesize(the sphere concentric with the ecliptic in whose plane a deferent lies; literally “the sphere made like [the ecliptic]”)}}{}
\GRow{\AR{الحاصّة}}{al-ḥāṣṣa}{anomalia}{the anomaly\ {\footnotesize(the arc of the epicycle from its farthest distance; literally “the portion” [of motion that falls to the star]; most other astronomers say al-khāṣṣa, “the proper [motion]”)}}{van Dalen, p. 556}
\GRow{\AR{تعديل القمر المفرد}}{taʿdīl al-qamar al-mufrad}{aequatio simplex Lunae}{the single equation of the moon\ {\footnotesize(the equation of its first anomaly)}}{}
\GRow{\AR{التعديل الأوسط}}{al-taʿdīl al-awsaṭ}{aequatio media}{the mean equation\ {\footnotesize(the equation produced by an epicycle at its mean distance)}}{}
\GRow{\AR{وسط الشمس}}{wasaṭ al-shams}{medium Solis}{the mean of the sun\ {\footnotesize(its mean position)}}{van Dalen, p. 565 (mean motion, mean position)}
\GRow{\AR{الفلك المائل}}{al-falak al-māʾil}{circulus deflectens (obliquus)}{the inclined sphere\ {\footnotesize(the sphere of the moon inclined about 5 degrees to the ecliptic; it cuts the ecliptic at the nodes)}}{}
\GRow{\AR{الاختلاف المفرد}}{al-ikhtilāf al-mufrad}{inaequalitas simplex}{the single anomaly\ {\footnotesize(the first anomaly of the moon, which appears alone at the conjunctions and oppositions)}}{}
\GRow{\AR{الاختلاف الثاني}}{al-ikhtilāf al-thānī}{altera inaequalitas}{the second anomaly\ {\footnotesize(the anomaly of the moon that depends on its distance from the sun, now called the evection)}}{Dreyer, p. 193 (second inequality)}
\GRow{\AR{نصف قطر فلك التدوير المنحرف}}{niṣf quṭr falak al-tadwīr al-munḥarif}{semidiametrus epicycli declivis}{the radius of the displaced epicycle\ {\footnotesize(the radius of the epicycle in parts of which the distance of its center from the earth is 60)}}{van Dalen, p. 564 (adjusted radius of the epicycle)}
\GRow{\AR{البعد المضعّف}}{al-buʿd al-muḍaʿʿaf}{elongatio duplicata}{the doubled distance\ {\footnotesize(twice the distance of the mean moon from the mean sun)}}{van Dalen, p. 554 (double elongation)}
\GRow{\AR{الظلّ الصنوبري}}{al-ẓill al-ṣanawbarī}{umbra pinea}{the pine-cone shadow\ {\footnotesize(the conical shadow of the earth)}}{}
\GRow{\AR{قطر الظلّ}}{quṭr al-ẓill}{diametrus umbrae}{the diameter of the shadow\ {\footnotesize(the apparent diameter of the earth's shadow where the moon passes through it)}}{van Dalen, p. 562}
\GRow{\AR{مجاز القمر}}{majāz al-qamar}{transitus Lunae}{the passage of the moon\ {\footnotesize(the place where the moon passes through the shadow)}}{}
\GRow{\AR{المحاق}}{al-muḥāq}{}{the dark of the moon\ {\footnotesize(the days about the conjunction when no light is seen in the moon)}}{}
\GRow{\AR{الاجتماع المرئي}}{al-ijtimāʿ al-marʾī}{coniunctio apparens}{the apparent conjunction\ {\footnotesize(the conjunction as seen from the place of observation; the middle of an eclipse of the sun)}}{}
\GRow{\AR{العرض المرئي}}{al-ʿarḍ al-marʾī}{latitudo apparens}{the apparent latitude\ {\footnotesize(the latitude of the moon as seen, altered by its parallax)}}{}
\GRow{\AR{ساعة زمانيّة}}{sāʿa zamāniyya}{hora temporalis}{a seasonal hour\ {\footnotesize(a twelfth of the daytime or of the night)}}{van Dalen, p. 558}
\GRow{\AR{المكعّب}}{al-mukaʿʿab}{cubus}{the cube\ {\footnotesize(the solid of the diameter; the sizes of the bodies are compared as the cubes of their diameters)}}{}
\GRow{\AR{عظم الجرم}}{ʿiẓam al-jirm}{magnitudo}{the size of the body\ {\footnotesize(the volume of the sun, the moon or the earth)}}{}
\GRow{\AR{تعديل الحاصّة والمركز}}{taʿdīl al-ḥāṣṣa wa-l-markaz}{aequatio anomaliae et centri}{the equation of the anomaly and the center\ {\footnotesize(the equation produced by the eccentric, applied both to the center and to the anomaly)}}{van Dalen, p. 561 (equation of anomaly, equation of center)}
\GRow{\AR{المركز}}{al-markaz}{centrum}{the center\ {\footnotesize(the distance of the center of the epicycle from the farthest distance of the eccentric)}}{van Dalen, p. 557 (centrum)}
\GRow{\AR{الرجوع}}{al-rujūʿ}{regressus}{retrogradation}{van Dalen, p. 557}
\GRow{\AR{التأريخ}}{al-taʾrīkh}{aera}{the era\ {\footnotesize(a count of years from an epoch)}}{van Dalen, p. 553}
\GRow{\AR{السنة الكبيسة}}{al-sana al-kabīsa}{annus bisextilis}{the leap year}{Sachau, p. 15}
\GRow{\AR{السنة العجمية}}{al-sana al-ʿajamiyya}{annus barbaricus}{the non-Arab year\ {\footnotesize(the Julian year of the Romans)}}{}
\GRow{\AR{اللواحق}}{al-lawāḥiq}{epagomena}{the added days\ {\footnotesize(the five days after the twelve months of the Coptic year)}}{van Dalen, p. 553 (epagomenae)}
\GRow{\AR{النيروز}}{al-nayrūz}{an-nayrūz}{the Nayrūz\ {\footnotesize(the first day of the Persian year)}}{Sachau, p. 36 (Naurûz)}
\GRow{\AR{الروم}}{al-Rūm}{Romani}{the Romans\ {\footnotesize(the people of the eastern Roman empire, whom later historians call Byzantines)}}{}
\GRow{\AR{النصرانيّة}}{al-naṣrāniyya}{Christianitas}{Christianity\ {\footnotesize(in the tables of the kings (p. 230))}}{}
\GRow{\AR{الحنيف}}{al-ḥanīf}{paganus}{the ḥanīf\ {\footnotesize(the surname of the emperor Julian; see what stands before the tables of the kings)}}{Sachau, p. 188 (Heathens)}
\GRow{\AR{الحبش}}{al-Ḥabash}{Aethiopia}{al-Ḥabash\ {\footnotesize(Ethiopia; in chapter 6 the whole south of Africa)}}{}
\GRow{\AR{البربر}}{al-Barbar}{Barbari}{al-Barbar\ {\footnotesize(the country of Berbera in Somalia; its gulf is the Gulf of Aden)}}{}
\GRow{\AR{الأصل}}{al-aṣl}{origo}{the root\ {\footnotesize(the days from the beginning of the Hijra to the end of the complete years)}}{van Dalen, p. 553 (epoch value, literally root)}
\GRow{\AR{علامة السنة}}{ʿalāmat al-sana}{signum anni}{the sign of the year\ {\footnotesize(the remainder, after the weeks are cast out, that gives the weekday of the first day of a year)}}{van Dalen, p. 561 (nota)}
\GRow{\AR{التحويل}}{al-taḥwīl}{conversio}{the conversion\ {\footnotesize(the conversion of a date from one era into another)}}{}
\GRow{\AR{ربع عظيم}}{rubʿ ʿaẓīm}{quadrans magnus}{a large quadrant\ {\footnotesize(an instrument for altitudes (chapter 40))}}{}
\GRow{\AR{رؤية الهلال}}{ruʾyat al-hilāl}{apparitio novae Lunae}{the seeing of the crescent\ {\footnotesize(the first sighting of the new moon after the conjunction, with which the Muslim month begins (chapter 41))}}{van Dalen, p. 557 (visibility of the lunar crescent)}
\GRow{\AR{قوس الرؤية}}{qaws al-ruʾya}{arcus apparitionis}{the arc of seeing\ {\footnotesize(the arc of the equator that sets between sunset and moonset when the crescent is first seen: 11;45 on the mean (chapter 41))}}{Sachau, p. 391 (arc of vision)}
\GRow{\AR{قوس الرؤية المعدّل}}{qaws al-ruʾya al-muʿaddal}{arcus apparitionis aequatus}{the corrected arc of seeing\ {\footnotesize(corrected for the elongation and the distance of the moon (chapter 41))}}{}
\GRow{\AR{الجزء )في قوس الرؤية(}}{al-juzʾ}{portio}{the part\ {\footnotesize(in chapter 41, the amount by which the arc of seeing is increased or decreased)}}{}
\GRow{\AR{برسم الزيادة}\\\AR{برسم النقصان}}{bi-rasm al-ziyāda / bi-rasm al-nuqṣān}{crescens / decrescens}{with the mark of the excess / of the shortfall\ {\footnotesize(a quantity labeled as an excess or a shortfall, to be subtracted or added later (chapter 41))}}{van Dalen, pp. 557, 564 (additive, subtractive)}
\GRow{\AR{حصص أبعاد القمر}}{ḥiṣaṣ abʿād al-qamar}{portiones longinquitatum Lunae}{the shares of the distances of the moon\ {\footnotesize(the column of minutes, 0 at the farthest and 60 at the nearest distance of the moon on its epicycle, that scales a correction)}}{}
\GRow{\AR{أصابع الضوء}}{aṣābiʿ al-ḍawʾ}{digiti luminis}{the digits of light\ {\footnotesize(twelfths of the visible half of the moon; one digit for each 15 degrees of elongation (chapters 30, 41))}}{}
\GRow{\AR{درج المغارب}\\\AR{ازمان المغارب}}{daraj al-maghārib / azmān al-maghārib}{gradus occasuum / tempora occasuum}{the degrees of the settings / the times of the settings\ {\footnotesize(arcs of the equator that set with arcs of the ecliptic in a given clime)}}{}
\GRow{\AR{المكث}}{al-makth}{mora}{the stay\ {\footnotesize(the time a star spends above the earth; half the arc of the day is half its stay)}}{}
\GRow{\AR{الشفق}}{al-shafaq}{crepusculum}{the twilight}{Sachau, p. 8}
\GRow{\AR{اعتدال الطرفين}}{iʿtidāl al-ṭarafayn}{cornuum aequalitas}{the uprightness of the tips\ {\footnotesize(of the crescent (chapter 41))}}{}
\GRow{\AR{ذات الصفائح}}{dhāt al-ṣafāʾiḥ}{astrolabium}{the astrolabe\ {\footnotesize(literally “the one with the plates”)}}{Sachau, p. 357}
\GRow{\AR{العضادة}}{al-ʿiḍāda}{alhidada}{the alidade\ {\footnotesize(the sighting rule of the astrolabe, with two holes)}}{}
\GRow{\AR{المسطرة}}{al-misṭara}{regula}{the ruler}{}
\GRow{\AR{الأنبوب}}{al-unbūb}{canna perforata}{the tube\ {\footnotesize(a hollow sighting tube (chapter 41))}}{}
\GRow{\AR{الشاقول}}{al-shāqūl}{perpendiculum}{the plumb line}{}
\GRow{\AR{القامة}}{al-qāma}{altitudo humani corporis}{a man's height}{}
\GRow{\AR{الإشارة}}{al-ishāra}{nota}{the pointer\ {\footnotesize(the sighting line set up to show the place of the crescent (chapter 41))}}{}
\GRow{\AR{الاستقبال}}{al-istiqbāl}{oppositio}{the opposition\ {\footnotesize(a synonym of al-muqābala)}}{van Dalen, p. 562}
\GRow{\AR{السنون المجموعة}\\\AR{السنون المبسوطة}}{al-sinūn al-majmūʿa / al-sinūn al-mabsūṭa}{anni collecti / anni singuli}{the collected years / the single years\ {\footnotesize(the two kinds of entry of the tables of mean motions (chapter 33))}}{van Dalen, p. 558 (collected years, extended years)}
\GRow{\AR{سنو ذي القرنين}}{sinū Dhī l-Qarnayn}{anni a Dhū ’l-qarnayn}{the years of Dhū l-Qarnayn\ {\footnotesize(the Seleucid era, from 1 September 312 BC (chapter 32))}}{van Dalen, p. 556}
\GRow{\AR{أيّام الأرباع}}{ayyām al-arbāʿ}{dies quartae partis}{the days of the quarters\ {\footnotesize(a quarter of the years counted, the leap days that separate a year of 365 days from the Roman year)}}{}
\GRow{\AR{أيّام القبط}}{ayyām al-qibṭ}{dies Coptici}{the days of the Copts\ {\footnotesize(the days that have passed of the Coptic year)}}{}
\GRow{\AR{الشهر التامّ}}{al-shahr al-tāmm}{mensis integer}{the complete month\ {\footnotesize(the month before the month of the computation)}}{van Dalen, p. 554}
\GRow{\AR{الفضل}}{al-faḍl}{differentia}{the excess\ {\footnotesize(here the difference between the true positions of the sun and the moon at the mean conjunction (chapter 42))}}{van Dalen, p. 562}
\GRow{\AR{ساعات الفضل}}{sāʿāt al-faḍl}{horae differentiae}{the hours of the excess\ {\footnotesize(the time between the mean and the true conjunction)}}{van Dalen, p. 558 (hours of the distance)}
\GRow{\AR{الفضل للشمس}\\\AR{الفضل للقمر}}{al-faḍl li-l-shams / al-faḍl li-l-qamar}{differentia ob maiorem Solis / Lunae longitudinem}{the excess is the sun's / the moon's\ {\footnotesize(the sun, or the moon, has the greater longitude)}}{}
\GRow{\AR{سبق القمر للشمس}}{sabq al-qamar li-l-shams}{praecessio Lunae}{the gain of the moon on the sun\ {\footnotesize(the synodic motion of the moon)}}{van Dalen, p. 557 (lunar gain, lunar precedence)}
\GRow{\AR{مسير الشمس والقمر المختلف}}{masīr al-shams wa-l-qamar al-mukhtalif}{motus inaequalis Solis et Lunae}{the unequal course of the sun and the moon\ {\footnotesize(their true hourly motions)}}{}
\GRow{\AR{الحاصّة المعدّلة}}{al-ḥāṣṣa al-muʿaddala}{anomalia aequata}{the corrected anomaly}{van Dalen, p. 556}
\GRow{\AR{التعديل الثاني}}{al-taʿdīl al-thānī}{secunda aequatio}{the second equation\ {\footnotesize(the equation of the second anomaly of the moon)}}{van Dalen, p. 561}
\GRow{\AR{ساعات الاجتماع المطلقة}}{sāʿāt al-ijtimāʿ al-muṭlaqa}{horae coniunctionis adproximatae}{the plain hours of the conjunction\ {\footnotesize(mean equal hours, before they are converted into hours of the irregular days)}}{}
\GRow{\AR{الأيّام المختلفة}}{al-ayyām al-mukhtalifa}{nychthemera inaequalia}{the unequal days\ {\footnotesize(the true solar days, as against the mean days; their hours are found from the mean ones by the equation of the days)}}{}
\GRow{\AR{مذهب الدقائق}}{madhhab al-daqāʾiq}{methodus qua nychthemerum 60 minutorum esse ponitur}{the method of minutes\ {\footnotesize(the day and night counted as 60 minutes, so that 2½ minutes are an hour)}}{}
\GRow{\AR{حركة العرض}}{ḥarakat al-ʿarḍ}{motus latitudinis}{the motion in latitude\ {\footnotesize(the motion of the moon counted from the northern node)}}{}
\GRow{\AR{المطلق}}{al-muṭlaq}{generaliter; adproximatus}{plain; general\ {\footnotesize(unqualified: a time not yet converted or refined, or a statement in general terms)}}{van Dalen, p. 559 (absolute)}
\GRow{\AR{كسوف القمر}}{kusūf al-qamar}{eclipsis Lunae}{the eclipse of the moon\ {\footnotesize(al-Battānī uses kusūf for both luminaries)}}{van Dalen, p. 556}
\GRow{\AR{الحدود الكسوفيّة}}{al-ḥudūd al-kusūfiyya}{termini eclipsium}{the eclipse limits}{}
\GRow{\AR{نصف القطرين}}{niṣf al-quṭrayn}{dimidia pars duarum diametrorum}{half the two diameters\ {\footnotesize(the sum of the radii of the moon and the shadow)}}{}
\GRow{\AR{الظلّ}}{al-ẓill}{umbra}{the shadow\ {\footnotesize(the shadow of the earth at the distance of the moon)}}{van Dalen, p. 560}
\GRow{\AR{المكث )في الكسوف(}}{al-makth}{mora}{the stay\ {\footnotesize(the time of the moon in the shadow during a total eclipse; its minutes are also the excess of the eclipse over the diameter of the moon (chapter 43))}}{}
\GRow{\AR{المكث كلّه}}{al-makth kulluh}{tota mora}{the whole stay\ {\footnotesize(half the difference of the diameters of the shadow and the moon)}}{}
\GRow{\AR{السقوط}}{al-suqūṭ}{incidentia; immersio}{the fall\ {\footnotesize(the path of the moon from the first contact to the middle of the eclipse)}}{}
\GRow{\AR{اصابع الكسوف}}{aṣābiʿ al-kusūf}{digiti eclipsis}{the digits of the eclipse\ {\footnotesize(twelfths of the diameter, or of the area, of the moon that are eclipsed)}}{van Dalen, p. 559}
\GRow{\AR{تكسير}}{taksīr}{area; superficies}{the area}{}
\GRow{\AR{السهم}}{al-sahm}{sagitta}{the sagitta\ {\footnotesize(the height of a segment of a circle, from the chord to the arc)}}{van Dalen, p. 558 (versed sine, literally arrow)}
\GRow{\AR{الوتر المشترك}}{al-watar al-mushtarak}{sinus communis}{the common chord\ {\footnotesize(the chord through the two intersections of the circles of the moon and the shadow)}}{}
\GRow{\AR{مثلّثة القمر}\\\AR{مثلّثة الظلّ}}{muthallathat al-qamar / muthallathat al-ẓill}{triangulum Lunae / umbrae}{the triangle of the moon / of the shadow\ {\footnotesize(the triangle on the common chord with its apex at the center)}}{}
\GRow{\AR{قوس القمر}\\\AR{قوس الظلّ}}{qaws al-qamar / qaws al-ẓill}{arcus Lunae / umbrae}{the arc of the moon / of the shadow\ {\footnotesize(its area, the arc times the radius, is that of the sector)}}{}
\GRow{\AR{انحراف الظلمة}}{inḥirāf al-ẓulma}{inclinatio obscuritatis}{the deviation of the darkening\ {\footnotesize(the direction on the horizon of the point of the moon's edge where the eclipse begins or ends)}}{}
\GRow{\AR{دائرة السمت}}{dāʾirat al-samt}{imago azimuthorum}{the circle of the azimuths\ {\footnotesize(a diagram with seven circles for the seven climes)}}{}
\GRow{\AR{المدوار}}{al-midwār}{circinus}{the compasses}{}
\GRow{\AR{الاختلاف الأوّل}\\\AR{الثاني}\\\AR{الثالث}}{al-ikhtilāf al-awwal / al-thānī / al-thālith}{prima / secunda / tertia parallaxis}{the first / second / third parallax\ {\footnotesize(the parallax in longitude at the true conjunction and at the two corrected times (chapter 44))}}{}
\GRow{\AR{ساعات الاختلاف}}{sāʿāt al-ikhtilāf}{horae parallaxis}{the hours of the parallax\ {\footnotesize(the parallax in longitude divided by the hourly motion or gain of the moon)}}{}
\GRow{\AR{المسير المعدّل}}{al-masīr al-muʿaddal}{motus aequatus}{the corrected motion\ {\footnotesize(the gain of the moon less the change of the parallax in an hour: the gain of the visible moon on the sun)}}{}
\GRow{\AR{الساعات المحكمة}}{al-sāʿāt al-muḥkama}{horae praecisae}{the exact hours}{}
\GRow{\AR{الابتداء المرئيّ}\\\AR{الانجلاء المرئيّ}}{al-ibtidāʾ al-marʾī / al-injilāʾ al-marʾī}{initium apparens / emersio apparens}{the visible beginning / the visible clearing\ {\footnotesize(of an eclipse of the sun, with the parallax)}}{}
\GRow{\AR{الامتلاء}}{al-imtilāʾ}{plenilunium}{the full moon\ {\footnotesize(literally “the filling”)}}{Sachau, p. 5}
\GRow{\AR{جداول ثاون}}{jadāwil Thāwun}{tabulae Theonis}{the tables of Theon\ {\footnotesize(Theon's tables of the parallax for the climes)}}{Sachau, p. 12 (the Canon of Theon)}
\GRow{\AR{الربع الشرقيّ}\\\AR{الربع الغربيّ}}{al-rubʿ al-sharqī / al-rubʿ al-gharbī}{quadrans orientalis / occidentalis}{the eastern / the western quarter\ {\footnotesize(of the sphere above the horizon, on either side of the point 90 parts from the ascendant)}}{}
\GRow{\AR{البعد الابعد )للكوكب(}}{al-buʿd al-abʿad}{maxima distantia; apogeum}{the farthest distance (of a star)\ {\footnotesize(the apogee of the eccentric of a planet (chapter 45))}}{van Dalen, p. 553}
\GRow{\AR{المركز المعدّل}}{al-markaz al-muʿaddal}{centrum aequatum}{the corrected center}{van Dalen, p. 557 (corrected centrum)}
\GRow{\AR{دقائق اختلاف البعدين}}{daqāʾiq ikhtilāf al-buʿdayn}{minuta differentiae duarum longinquitatum}{the minutes of the difference of the two distances\ {\footnotesize(the sixtieths that scale the equation between the mean and the extreme distances of the epicycle)}}{van Dalen, p. 556 (interpolation minutes)}
\GRow{\AR{تقويم الكوكب}}{taqwīm al-kawkab}{correctio planetae}{the computed position of the star\ {\footnotesize(its true longitude as a number, before it is cast off in signs)}}{van Dalen, p. 563 (true position)}
\GRow{\AR{المقام الاوّل}\\\AR{المقام الثاني}}{al-maqām al-awwal / al-maqām al-thānī}{prima / secunda statio}{the first / the second station\ {\footnotesize(the anomalies at which a planet turns retrograde and direct (chapter 46))}}{van Dalen, p. 563}
\GRow{\AR{الاستقامة}}{al-istiqāma}{progressio}{direct motion}{van Dalen, p. 563 (progressive)}
\GRow{\AR{حصص العرض}}{ḥiṣaṣ al-ʿarḍ}{portiones latitudinis}{the shares of the latitude\ {\footnotesize(the column of sixtieths, common to all the planets, that scales their latitudes (chapter 47))}}{van Dalen, p. 555}
\GRow{\AR{افيجيون}\\\AR{فريجيون}}{afījiyūn / farījiyūn}{afīǵiyūn / ferīǵiyūn}{afījiyūn / farījiyūn\ {\footnotesize(the Greek apogeion and perigeion, names of the columns of the northern and the southern latitude (chapter 47))}}{}
\GRow{\AR{الميل}\\\AR{الانحراف )لعرض الكوكب(}}{al-mayl / al-inḥirāf}{inclinatio / obliquitas}{the inclination / the slant\ {\footnotesize(Ptolemy's enklisis and loxōsis, the two tilts of the epicycles of Venus and Mercury)}}{van Dalen, pp. 555, 563 (slant, deviation)}
\GRow{\AR{تشريق}\\\AR{تغريب}}{tashrīq / taghrīb}{ortus / occasus}{coming out in the east, easting / going down in the west, westing\ {\footnotesize(the appearance and the disappearance of a star near the sun (chapter 48))}}{Wright, § 481 (orientality, occidentality)}
\GRow{\AR{الاشكال الاربعة}}{al-ashkāl al-arbaʿa}{quatuor figurae}{the four configurations\ {\footnotesize(of Venus and Mercury with the sun: evening rising and setting, morning rising and setting)}}{}
\GRow{\AR{الاشكال التسعة}}{al-ashkāl al-tisʿa}{novem figurae}{the nine configurations\ {\footnotesize(of a fixed star with the sun, Ptolemy's schēmatismoi (Almagest VIII 4; chapter 49))}}{}
\GRow{\AR{تشريق الغدوات}\\\AR{تغريب العشيّات}}{tashrīq al-ghadawāt / taghrīb al-ʿashiyyāt}{ortus anterior antelucanus / occasus anterior vespertinus}{the morning easting / the evening westing\ {\footnotesize(the first and the ninth configuration)}}{Wright, § 481 (orientality, occidentality)}
\GRow{\AR{وتد الارض}}{watad al-arḍ}{paxillus Terrae}{the cardine of the earth\ {\footnotesize(the lowest point of the ecliptic, below the earth)}}{Wright, § 499}
\GRow{\AR{العظم )للكواكب الثابتة(}}{al-ʿiẓam}{magnitudo}{the magnitude\ {\footnotesize(one of the six classes of brightness of the fixed stars)}}{van Dalen, p. 561}
\GRow{\AR{الأيثر}}{al-aythar}{aether}{the ether\ {\footnotesize(the region above the elements, in which the stars run)}}{Dreyer, p. 85}
\GRow{\AR{الأسطقسّات}}{al-usṭuqussāt}{elementa}{the elements\ {\footnotesize(earth, water, air and fire)}}{Dreyer, p. 37}
\GRow{\AR{الطبيعة الخامسة}}{al-ṭabīʿa al-khāmisa}{quinta natura}{the fifth nature\ {\footnotesize(the substance of the heavens)}}{Dreyer, p. 120 (fifth element)}
\GRow{\AR{الكون والفساد}}{al-kawn wa-l-fasād}{generatio et corruptio}{coming to be and passing away}{}
\GRow{\AR{المقاتل}\\\AR{الكاتب}}{al-muqātil / al-kātib}{Saturnus / Mercurius}{the Warrior / the Scribe\ {\footnotesize(names of Saturn and Mercury used by the western Arabs, found only in an interpolated passage (chapter 50))}}{}
\GRow{\AR{الشطبة}}{al-shuṭba}{pinnula}{the sight\ {\footnotesize(a pierced plate on an alidade)}}{}
\GRow{\AR{ذات الحلق}}{dhāt al-ḥalaq}{instrumentum armillarum}{the armillary sphere\ {\footnotesize(the instrument of rings with which Menelaus and al-Battānī took the positions of the fixed stars (chapter 51))}}{}
\GRow{\AR{الذؤابة}}{al-dhuʾāba}{Coma (Berenices)}{the Lock\ {\footnotesize(the cluster that Ptolemy leaves out of his count of 1022 stars)}}{}
\GRow{\AR{الفرد}}{al-fard}{Solitarius (α Hydrae)}{the Solitary One}{Allen, p. 249}
\GRow{\AR{المرزم}}{al-mirzam}{al-Mirzam}{al-Mirzam\ {\footnotesize(a name the Arabs give to several stars that precede a bright one)}}{Allen, p. 129}
\GRow{\AR{الكواكب السحابيّة}}{al-kawākib al-saḥābiyya}{stellae nebulosae}{the nebulous stars\ {\footnotesize(literally “cloudy”; five in Ptolemy's catalogue)}}{van Dalen, p. 557}
\GRow{\AR{الكواكب المظلمة}}{al-kawākib al-muẓlima}{stellae obscurae}{the faint stars\ {\footnotesize(literally “dark”; nine in Ptolemy's catalogue)}}{}
\GRow{\AR{مزاج )الكوكب(}}{mizāj}{temperamentum}{the temperament (of a star)\ {\footnotesize(its astrological nature, likened to that of the planets)}}{van Dalen, p. 563}
\GRow{\AR{منازل القمر}}{manāzil al-qamar}{mansiones lunares}{the lunar mansions\ {\footnotesize(the twenty-eight stations of the moon that divide the zodiac; chapter 51 names them by the signs in which they lie)}}{Allen, p. 8; Sachau, p. 335 (lunar stations)}
\GRow{\AR{الرشاء}}{al-rishāʾ}{ar-Rišāʾ}{al-Rishāʾ, the Rope\ {\footnotesize(the last lunar mansion, added in chapter 51 after Nallino's emendanda)}}{Allen, p. 342 (the Cord)}
\GRow{\AR{الفرغ المقدّم}\\\AR{الفرغ المؤخّر}}{al-fargh al-muqaddam / al-fargh al-muʾakhkhar}{al-Farġ anterior / posterior}{the front Spout / the rear Spout\ {\footnotesize(the twenty-sixth and twenty-seventh lunar mansions)}}{Allen, p. 325 (the Fore Spout, the Second Spout)}
\GRow{\AR{حركة انتقال مقبلة ومدبرة}}{ḥarakat intiqāl muqbila wa-mudbira}{motus translationis prorsum et retrorsum}{a motion of displacement, advancing and retreating\ {\footnotesize(the trepidation of the fixed stars (chapter 52))}}{Dreyer, p. 251 (trepidation)}
\GRow{\AR{الإقبال}}{al-iqbāl}{progressio}{the advance\ {\footnotesize(the forward half of the trepidation)}}{Dreyer, p. 251 (trepidation)}
\GRow{\AR{استدرك على}}{istadraka ʿalā}{addere}{to correct (an earlier observer)\ {\footnotesize(with the amount by which a later observer's value improves on an earlier one's, as a number of days)}}{}
\GRow{\AR{بختنصّر الاوّل}}{Bukhtanaṣṣar al-awwal}{Nabonassar}{Nabonassar\ {\footnotesize(the Arabic name of Nabonassar, whose era Ptolemy uses (chapters 32, 51, 52))}}{Sachau, p. 28}
\GRow{\AR{الاسكندر الماقدوني}}{al-Iskandar al-Māqadūnī}{Alexander Macedo}{Alexander the Macedonian\ {\footnotesize(his era in chapter 52 is the era from his death, the era of Philip)}}{Sachau, p. 32}
\GRow{\AR{زمان السنة}}{zamān al-sana}{anni spatium}{the length of the year}{Dreyer, p. 203}
\GRow{\AR{المسير}}{al-masīr}{motus}{the motion\ {\footnotesize(a rate of motion, as of the fixed stars (chapter 52))}}{van Dalen, p. 555}
\GRow{\AR{تحويل السنة}}{taḥwīl al-sana}{revolutio anni}{the revolution of the year\ {\footnotesize(the moment at which the sun returns to its longitude at a birth or another beginning (chapter 53))}}{Wright, § 521 (anniversary)}
\GRow{\AR{الأصل )للتحويل(}}{al-aṣl}{origo}{the root\ {\footnotesize(the moment of the birth or other beginning from which revolutions are counted (chapter 53))}}{van Dalen, p. 553 (epoch value, literally root)}
\GRow{\AR{سنو المواليد}}{sinū al-mawālīd}{anni nativitatum}{the years of nativities\ {\footnotesize(counted from a birth (chapter 53))}}{van Dalen, p. 565 (nativity)}
\GRow{\AR{يوم التقويم}}{yawm al-taqwīm}{dies correctionis}{the day of computation\ {\footnotesize(the day with whose hours the mean motions are taken from the tables)}}{}
\GRow{\AR{سباط}}{Subāṭ}{Subat (Februarius)}{Subāṭ\ {\footnotesize(the month of the Rūmī year in which the leap day falls (chapter 32))}}{Sachau, p. 136 (Shubâṭ)}
\GRow{\AR{المقابلة}}{al-muqābala}{oppositio}{the opposition\ {\footnotesize(the aspect of six signs, 180° (chapter 54))}}{Wright, § 373}
\GRow{\AR{التربيع}}{al-tarbīʿ}{quadratura}{the quadrature\ {\footnotesize(the aspect of three signs, 90°)}}{Wright, § 373 (quartile)}
\GRow{\AR{التثليث}}{al-tathlīth}{trinus}{the trine\ {\footnotesize(the aspect of four signs, 120°)}}{Wright, § 373}
\GRow{\AR{التسديس}}{al-tasdīs}{sextilis}{the sextile\ {\footnotesize(the aspect of two signs, 60°)}}{Wright, § 373}
\GRow{\AR{المقارنة )في الاتصالات(}}{al-muqārana}{coniunctio}{the conjunction\ {\footnotesize(not counted among the configurations (chapter 54))}}{van Dalen, p. 555}
\GRow{\AR{البروج المرتبطة}}{al-burūj al-murtabiṭa}{signa cognata}{the connected signs\ {\footnotesize(signs that share one of the four configurations)}}{Wright, § 377 (relations of the signs)}
\GRow{\AR{المجاسدة}}{al-mujāsada}{congressus corporeus}{the bodily union\ {\footnotesize(a conjunction in longitude, latitude and side; Ptolemy's bodily application)}}{}
\GRow{\AR{منصرفة}}{munṣarifa}{defluentes}{separating\ {\footnotesize(of a faster star that has passed a slower one)}}{Wright, § 489 (separation)}
\GRow{\AR{الخفاف}\\\AR{الثقال}}{al-khifāf / al-thiqāl}{leves / graves}{the light / the heavy (stars)\ {\footnotesize(the faster and the slower planets)}}{}
\GRow{\AR{مستوية في القوّة}}{mustawiya fī l-quwwa}{aequales in vi}{equal in force\ {\footnotesize(parts equally distant from a solstitial point, whose days are equal; Ptolemy's parts of equal power)}}{Wright, § 377 (equipollent)}
\GRow{\AR{الآمرة والمطيعة}}{al-āmira wa-l-muṭīʿa}{imperantes et obedientes}{the commanding and the obeying\ {\footnotesize(parts equally distant from an equinoctial point; also the high and the low)}}{Wright, § 377}
\GRow{\AR{التسيير}}{al-tasyīr}{directio}{the direction\ {\footnotesize(the astrologers' timing of events by the arc through which a point of the horoscope is carried to another star)}}{van Dalen, p. 558 (prorogation); Wright, § 521}
\GRow{\AR{الوتر المعدّل}}{al-watar al-muʿaddal}{chorda aequata}{the corrected chord\ {\footnotesize(a step of the long rule for the projected sextile (chapter 54))}}{}
\GRow{\AR{حصة التقويم}}{ḥiṣṣat al-taqwīm}{argumentum correctionis}{the share of the correction\ {\footnotesize(a step of the same rule)}}{}
\GRow{\AR{الضلع الثاني المعدّل}}{al-ḍilʿ al-thānī al-muʿaddal}{secundum latus aequatum}{the corrected second side\ {\footnotesize(a step of the same rule)}}{}
\GRow{\AR{الكرة التي تقع الدوائر على قطبيها}}{al-kura allatī taqaʿu l-dawāʾir ʿalā quṭbayhā}{globus super cuius polos circuli incidunt}{the sphere where the circles pass through its two poles\ {\footnotesize(a sphere with great circles drawn through its poles (chapter 54))}}{}
\GRow{\AR{مطالع البروج فيما بين الاوتاد}}{maṭāliʿ al-burūj fīmā bayn al-awtād}{ascensiones signorum inter paxillos}{the ascensions of the signs between the cardines\ {\footnotesize(the arcs of the equator that astrologers need for directions (chapter 55))}}{Wright, § 499}
\GRow{\AR{وتد وسط السماء}}{watad wasaṭ al-samāʾ}{paxillus medii Caeli}{the cardine of the middle of the sky}{Wright, § 503}
\GRow{\AR{وتد الطالع}\\\AR{وتد الغارب}}{watad al-ṭāliʿ / watad al-ghārib}{paxillus ascendentis / occidentis}{the cardine of the ascendant / of the setting point}{Wright, § 499}
\GRow{\AR{الدرجة المتقدّمة}\\\AR{الدرجة التالية}}{al-daraja al-mutaqaddima / al-daraja al-tāliya}{gradus anterior / sequens}{the preceding degree / the following degree\ {\footnotesize(the significator and the point directed to it)}}{}
\GRow{\AR{تسيير الأدلّاء}}{tasyīr al-adillāʾ}{directio significatorum}{the directing of the significators}{van Dalen, p. 558 (prorogation)}
\GRow{\AR{الدليل}}{al-dalīl}{significator}{the significator\ {\footnotesize(the star or point that governs a life; also called haylāj)}}{Wright, § 521}
\GRow{\AR{الهيلاج}}{al-haylāj}{hyleg}{the haylāj\ {\footnotesize(a Persian name of the significator of life)}}{Wright, § 521}
\GRow{\AR{كتاب الاربع مقالات}}{kitāb al-arbaʿ maqālāt}{Quadripartitum}{the book of the Four Treatises\ {\footnotesize(Ptolemy's Tetrabiblos)}}{Wright, § 377 (Tetrabiblos)}
\GRow{\AR{الآلة البسيطة}\\\AR{الآلة القائمة}}{al-āla al-basīṭa / al-āla al-qāʾima}{instrumentum stratum / erectum}{the horizontal / the vertical instrument\ {\footnotesize(the horizontal and the vertical sundial (chapter 56))}}{}
\GRow{\AR{المُوري}}{al-mūrī}{stilus}{the style\ {\footnotesize(the pointed rod of a sundial, 12 parts long)}}{}
\GRow{\AR{الناحية الواسعة}\\\AR{الضيّقة}}{al-nāḥiya al-wāsiʿa / al-ḍayyiqa}{pars amplior / angustior}{the wide / the narrow side\ {\footnotesize(of the sundial plate: the north and the south side)}}{}
\GRow{\AR{القبلة}}{al-qibla}{qiblah}{the qibla\ {\footnotesize(the direction of the Kaʿba at Mecca, towards which Muslims pray)}}{Sachau, p. 239 (Ḳibla)}
\GRow{\AR{سمت القبلة}}{samt al-qibla}{azimuth qiblae}{the azimuth of the qibla\ {\footnotesize(counted from the east or the west point (chapter 56))}}{}
\GRow{\AR{جداول عروض المدن واطوالها}}{jadāwil ʿurūḍ al-mudun wa-aṭwālihā}{tabulae latitudinum et longitudinum urbium}{the tables of the latitudes and longitudes of the towns\ {\footnotesize(al-Battānī's geographical tables)}}{}
\GRow{\AR{حساب الجمّل}}{ḥisāb al-jummal}{litterae alphabeti numerales}{the letters of the abjad\ {\footnotesize(the letters used as numerals)}}{Sachau, p. 18 (Ḥisâb-al-jummal)}
\GRow{\AR{بيت )في القسمة(}}{bayt}{areola}{a cell\ {\footnotesize(a division of five parts on a ring or a circle)}}{}
\GRow{\AR{حلقة الافق}\\\AR{حلقة وسط السماء}}{ḥalqat al-ufq / ḥalqat wasaṭ al-samāʾ}{armilla horizontis / medii Caeli}{the ring of the horizon / of the middle of the sky}{}
\GRow{\AR{الحلقة العظمى}}{al-ḥalqa al-ʿuẓmā}{armilla maxima}{the great ring\ {\footnotesize(the outermost ring of the egg, a vertical circle carrying the indicator)}}{}
\GRow{\AR{موري الشعاع والارتفاع}}{mūrī al-shuʿāʿ wa-l-irtifāʿ}{index radiorum et altitudinis}{the indicator of the ray and of the altitude}{}
\GRow{\AR{القبّة}}{al-qubba}{fornix}{the dome\ {\footnotesize(in chapter 57 the top of the instrument, the zenith; compare the dome of the earth (chapter 6))}}{}
\GRow{\AR{الفرس )في الاسطرلاب(}}{al-faras}{equulus}{the horse\ {\footnotesize(the wedge through the pin of the astrolabe)}}{}
\GRow{\AR{الفرض}}{al-farḍ}{incisio}{the notch\ {\footnotesize(a cut in a ring or a ruler)}}{}
\GRow{\AR{الوتد )في اللبنة(}}{al-watad}{stilus}{the peg\ {\footnotesize(the pointed copper pin of the brick)}}{}
\GRow{\AR{المسطرة )في العضادة الطويلة(}}{al-misṭara}{regula}{the ruler\ {\footnotesize(one of the three rulers of the long alidade)}}{}
\GRow{\AR{علامة السنة}\\\AR{علامة الشهر}}{ʿalāmat al-sana / ʿalāmat al-shahr}{signum anni / mensis}{the sign of the year / of the month\ {\footnotesize(the day of the week of its first day, counted from Sunday as 1 (A, B))}}{}
\GRow{\AR{كبيسة العرب}}{kabīsat al-ʿarab}{anni bisextiles Arabum}{the leap years of the Arabs\ {\footnotesize(eleven in thirty: 2, 5, 7, 10, 13, 16, 18, 21, 24, 26, 29)}}{}
\GRow{\AR{الجوي راست}}{al-jūy-rāst}{ǵuwīrāst}{al-jūy-rāst\ {\footnotesize(Persian, “right ascension”; in F, wrongly, also the ascensions of a town)}}{}
\GRow{\AR{الفضلة الاولى}\\\AR{الثانية}}{al-faḍla al-ūlā / al-thāniya}{primum / secundum residuum}{the first / the second residue\ {\footnotesize(the differences of the right and of the oblique ascensions in F)}}{}
\GRow{\AR{فضلة الفضلتين}}{faḍlat al-faḍlatayn}{residuorum differentia}{the difference of the two residues}{}
\GRow{\AR{الحاصل}}{al-ḥāṣil}{proventum}{the share\ {\footnotesize(in F, the part of the difference of the residues taken in proportion)}}{}
\GRow{\AR{سمّ ... من}\\\AR{الاسم}}{sammi ... min / al-ism}{appella ab / nomen}{express as a fraction of / that fraction\ {\footnotesize(a technical use of western Arab arithmetic (F))}}{}
\GRow{\AR{الكاتب}}{al-kātib}{Mercurius}{the Scribe\ {\footnotesize(Mercury, in D and in an interpolated passage of chapter 50)}}{}
\GRow{\AR{منطقة البروج}}{minṭaqat al-burūj}{zodiacus}{the belt of the signs\ {\footnotesize(the zodiac; the star catalogue divides its constellations into those north of it, in it and south of it)}}{van Dalen, p. 564}
\GRow{\AR{المقدَّم}\\\AR{المؤخَّر}}{al-muqaddam / al-muʾakhkhar}{praecedens / posterior}{the leading one / the trailing one\ {\footnotesize(of the stars of a group: the one ahead in the order of the signs (smaller longitude) or behind it)}}{}
\GRow{\AR{التالي}\\\AR{يتلو}}{al-tālī / yatlū}{sequens / sequitur}{the following one / follows\ {\footnotesize(comes after in the order of the signs (larger longitude))}}{}
\GRow{\AR{بين يدي}}{bayna yaday}{ante}{ahead of\ {\footnotesize(literally “between the hands of”)}}{}
\GRow{\AR{ليس في الصورة}}{laysa fī l-ṣūra}{extra figuram}{not in the figure\ {\footnotesize(of stars near a constellation but outside its drawn figure)}}{}
\GRow{\AR{كبير}\\\AR{صغير}}{kabīr / ṣaghīr}{magna / parva}{greater / lesser\ {\footnotesize(of a magnitude in the star catalogue: a little brighter or fainter than its number)}}{}
\GRow{\AR{مظلم}}{muẓlim}{obscura}{faint\ {\footnotesize(a magnitude given without a number)}}{}
\GRow{\AR{سحابي}\\\AR{غمامي}}{saḥābī / ghamāmī}{nebulosa}{nebulous\ {\footnotesize(cloud-like; both words are used in the star catalogue)}}{van Dalen, pp. 557, 562}
\GRow{\AR{المضعف}}{al-muḍʿaf}{dupla}{the double star\ {\footnotesize(literally “the doubled one”)}}{}
\GRow{\AR{الخرزة}}{al-kharaza}{vertebra}{the vertebra\ {\footnotesize(literally “the bead”: a joint of the tail of the Scorpion or of the neck of the Serpent)}}{}
\GRow{\AR{العرقوب}}{al-ʿurqūb}{malleolus}{the hock; of a man, the ankle}{}
\GRow{\AR{الدبران}}{al-dabarān}{sequens}{al-Dabarān\ {\footnotesize(Aldebaran, α Tau)}}{Allen, p. 383 (the Follower)}
\GRow{\AR{قلب الأسد}}{qalb al-asad}{cor Leonis}{the Heart of the Lion\ {\footnotesize(Regulus, α Leo)}}{van Dalen, p. 562; Allen, p. 256}
\GRow{\AR{قلب العقرب}}{qalb al-ʿaqrab}{cor Scorpii}{the Heart of the Scorpion\ {\footnotesize(Antares, α Sco)}}{Allen, p. 365}
\GRow{\AR{الصرفة}}{al-ṣarfa}{conversio}{al-Ṣarfa\ {\footnotesize(Denebola, β Leo)}}{Allen, p. 258 (the Changer)}
\GRow{\AR{السماك الرامح}}{al-simāk al-rāmiḥ}{praeeminens hastam gerens}{the Lance-bearing Simāk\ {\footnotesize(Arcturus, α Boo)}}{Allen, p. 100}
\GRow{\AR{السماك الأعزل}}{al-simāk al-aʿzal}{praeeminens inermis}{the Unarmed Simāk\ {\footnotesize(Spica, α Vir, also called al-Sunbula, “the Ear of Grain”)}}{Allen, p. 467}
\GRow{\AR{المتقدم للقطاف}}{al-mutaqaddim li-l-qaṭāf}{procedens ad vindemiandum}{the Forerunner of the Vintage\ {\footnotesize(Vindemiatrix, ε Vir)}}{Allen, p. 470 (Vindemiatrix)}
\GRow{\AR{النسر الواقع}}{al-nasr al-wāqiʿ}{aquila ruens}{the Falling Eagle\ {\footnotesize(Vega, α Lyr, and its constellation)}}{Allen, p. 288}
\GRow{\AR{النسر الطائر}}{al-nasr al-ṭāʾir}{aquila volans}{the Flying Eagle\ {\footnotesize(Altair, α Aql, and its constellation)}}{Allen, p. 57}
\GRow{\AR{العنز}}{al-ʿanz}{capra}{the She-goat\ {\footnotesize(Capella, α Aur; Nallino's Arabic text has \AR{العيوق}, al-ʿAyyūq)}}{Allen, p. 85 (the Goat)}
\GRow{\AR{الثريا}}{al-thurayyā}{Pleiades}{the Pleiades}{Allen, p. 331}
\GRow{\AR{منكب الجوزاء}}{mankib al-jawzāʾ}{humerus al-ǵawzā’}{the Shoulder of al-Jawzāʾ\ {\footnotesize(Betelgeuse, α Ori)}}{}
\GRow{\AR{رجل الجوزاء}}{rijl al-jawzāʾ}{pes al-ǵawzā’}{the Foot of al-Jawzāʾ\ {\footnotesize(Rigel, β Ori)}}{Allen, p. 312 (the Left Leg of the Jauzah)}
\GRow{\AR{الشعرى اليمانية}}{al-shiʿrā al-yamāniya}{ash-shiʿrā al-yamāniyyah}{al-Shiʿrā al-Yamāniya\ {\footnotesize(Sirius, α CMa; literally “the Yemeni Shiʿrā”)}}{}
\GRow{\AR{الشعرى الشامية}}{al-shiʿrā al-shāmiya}{ash-shiʿrā ash-sha’miyyah}{al-Shiʿrā al-Shāmiya\ {\footnotesize(Procyon, α CMi; literally “the Syrian Shiʿrā”)}}{Allen, p. 133}
\GRow{\AR{منكب الفرس}}{mankib al-faras}{humerus equi}{the Shoulder of the Horse\ {\footnotesize(Scheat, β Peg)}}{}
\GRow{\AR{رجل الفرس}}{rijl al-faras}{pes equi}{the Foot of the Horse\ {\footnotesize(α Cen)}}{Allen, p. 152 (the Centaur’s Foot)}
\GRow{\AR{فم الحوت الجنوبي}}{fam al-ḥūt al-janūbī}{os piscis australis}{the Mouth of the Southern Fish\ {\footnotesize(Fomalhaut, α PsA)}}{Allen, p. 345 (the Fish’s Mouth)}
\GRow{\AR{الشولة}}{al-shawla}{aculeus}{al-Shawla\ {\footnotesize(the sting of the Scorpion, λ and υ Sco)}}{Allen, p. 370 (the Sting)}
\GRow{\AR{حالات الكواكب الثابتة}}{ḥālāt al-kawākib al-thābita}{status stellarum fixarum}{the states of the fixed stars\ {\footnotesize(their distance from the equator, meridian altitude, half stay above the earth and the degrees of the ecliptic that culminate, rise and set with them, for one year and one latitude)}}{}
\GRow{\AR{مراتب العظم}}{marātib al-ʿiẓam}{magnitudo}{the ranks of magnitude\ {\footnotesize(the column of magnitudes in the tables of 1211)}}{van Dalen, p. 561}
\GRow{\AR{الاجزاء التي معها تطلع}\\\AR{تغيب}}{al-ajzāʾ allatī maʿahā taṭluʿ / taghīb}{gradus cum quibus oriuntur / occidunt}{the degrees with which they rise / set\ {\footnotesize(the degrees of the ecliptic on the horizon when a star rises or sets)}}{}
\GRow{\AR{ذنب الأسد}}{dhanab al-asad}{cauda Leonis}{the Tail of the Lion\ {\footnotesize(Denebola, β Leo, al-Ṣarfa of the star catalogue)}}{Allen, p. 258}
\GRow{\AR{سهيل اليماني}}{suhayl al-yamānī}{suhayl al-yamānī}{Suhayl al-Yamānī\ {\footnotesize(Canopus, α Car)}}{Allen, p. 69 (the Suhail of the South)}
\GRow{\AR{الكف الخضيب}}{al-kaff al-khaḍīb}{manus tincta}{the Dyed Hand\ {\footnotesize(a name of the stars of the hand of Cassiopeia; in the tables of 1211 it is wrongly given to α Oph)}}{Allen, p. 143 (the Stained Hand)}
\GRow{\AR{الحدود}}{al-ḥudūd}{termini}{the terms\ {\footnotesize(in astrology, the stretches of each sign ruled by the five planets (the figure of p. 244))}}{Wright, § 453}
\GRow{\AR{المثلثات}}{al-muthallathāt}{triplicitates}{the triplicities\ {\footnotesize(the four groups of three signs, each with a lord by day, a lord by night and a partner)}}{Wright, § 379}
\GRow{\AR{الوجوه}}{al-wujūh}{facies}{the faces\ {\footnotesize(the three parts of ten degrees of each sign (decans))}}{Wright, § 449}
\GRow{\AR{الأشراف}}{al-ashrāf}{exaltationes}{the exaltations\ {\footnotesize(the sign and degree in which a planet is exalted)}}{Wright, § 444}
\GRow{\AR{مطلع الاعتدال}}{maṭlaʿ al-iʿtidāl}{ortus aequinoctialis}{the rising point of the equinox\ {\footnotesize(the east point of the horizon)}}{}
\GRow{\AR{المشارق}\\\AR{المغارب الشتوية والصيفية}}{al-mashāriq / al-maghārib al-shitawiyya wa-l-ṣayfiyya}{ortus / occasus hiemalis et aestivus}{the winter and summer risings / settings\ {\footnotesize(the points of the horizon where the sun rises and sets at the solstices)}}{}
\GRow{\AR{بهرام}}{bahrām}{Mars}{Bahrām\ {\footnotesize(the Persian name of Mars (the figure of p. 244))}}{}
}
\AtKey{works}\Subhead{Works cited in the glossary}
\begingroup\small
\Work{Allen}{\textbf{Allen}: Richard Hinckley Allen, \emph{Star-Names and Their Meanings}, New York, 1899.}
\Work{Dalen}{\textbf{van Dalen}: Benno van Dalen, \emph{Ptolemaic Tradition and Islamic Innovation: The Astronomical Tables of Kūshyār ibn Labbān}, Ptolemaeus Arabus et Latinus, Texts 2, Turnhout: Brepols, 2021. Cited from its glossary of Arabic terms, pp.~553–565. \href{https://ptolemaeus.badw.de/publications}{[Open access]}}
\Work{Dreyer}{\textbf{Dreyer}: J. L. E. Dreyer, \emph{History of the Planetary Systems from Thales to Kepler}, Cambridge University Press, 1906.}
\Work{Sachau}{\textbf{Sachau}: al-Bīrūnī, \emph{The Chronology of Ancient Nations}, translated by C. Edward Sachau, London, 1879.}
\Work{Wright}{\textbf{Wright}: al-Bīrūnī, \emph{The Book of Instruction in the Elements of the Art of Astrology}, translated by R. Ramsay Wright, London: Luzac, 1934. Cited by section.}
\endgroup
\clearpage\Drop{notation}{0}{Numbers and signs}
\Banner{EDITORIAL APPENDIX\quad /\quad 2}{Numbers and signs}
\noindent al-Battānī reckons with sixtieths, as Ptolemy does, and writes most numbers in words. The tables use the letters of the Arabic alphabet as numerals. Nallino's Latin gives the numbers in figures; the English has words where he writes words, and figures where he writes letters.\par\medskip\Rule\vskip 4pt
\SRow{23° 35′ 52″ 18‴}{Degrees, minutes, seconds, thirds; the next places are marked \textsuperscript{\scshape iv}, \textsuperscript{\scshape v} and so on. Each is a sixtieth of the one before.}
\SRow{49;41\quad 25;58,51}{The same in short form: 49 and 41 sixtieths; 25, 58 sixtieths and 51 sixtieths of a sixtieth.}
\SRow{\AR{كج له}\enspace = 23 35}{Letters as numerals: \AR{ا}~1, \AR{ب}~2, \AR{ج}~3, \AR{د}~4, \AR{ه}~5, \AR{و}~6, \AR{ز}~7, \AR{ح}~8, \AR{ط}~9, \AR{ي}~10, \AR{ك}~20, \AR{ل}~30, \AR{م}~40, \AR{ن}~50, \AR{ع}~70, \AR{ف}~80, \AR{ق}~100, \AR{ر}~200. The manuscript is from the western part of the Arab world and gives six letters the values used there: \AR{ص}~60, \AR{ض}~90, \AR{س}~300, \AR{ظ}~800, \AR{غ}~900, \AR{ش}~1000.}
\SRow{\AbjadZero}{The sign for zero in the manuscript, for an empty place in a number.}
\SRow{\AR{ٮ}\quad\AR{ڡ}\quad\AR{ى}}{Letters without their dots, where the manuscript has none and Nallino reports its reading.}
\SRow{60\textsuperscript{p}, \emph{R}}{Lengths in a circle are given in parts of which the radius \emph{R} has 60. In Nallino's formulas the sine, the cosine and the versed sine are lengths in this circle; divided by \emph{R} they are the functions of today. He writes tg and cotg for tangent and cotangent, ε for the obliquity of the ecliptic, φ for the latitude of a place, δ for a declination.}
\SRow{the sine; the chord}{al-Battānī reckons with the \emph{halved chord}, half the chord of twice the arc, and soon calls it simply the chord. That is the sine, and the translations say \emph{sine}. The \emph{horizontal shadow} and the \emph{vertical shadow} of a gnomon of 12 parts do the work of the cotangent and the tangent.}
\SRow{☉ ☾ ☿ ♀ ♂ ♃ ♄\quad ☊ ☋}{Sun, Moon, Mercury, Venus, Mars, Jupiter, Saturn; the ascending and the descending node of the Moon.}
\SRow{♈ ♉ ♊ ♋ ♌ ♍ ♎ ♏ ♐ ♑ ♒ ♓}{The signs of the zodiac from Aries to Pisces, each of 30 degrees.}
\SRow{B; bisextile}{A leap year in the tables of the calendar.}
\SRow{b, a; N, S}{North (\emph{borealis}) and south (\emph{australis}) in the Latin and in the English tables of the stars.}
\SRow{\textcolor{Sea}{34}}{In the English tables of places and stars: a colored number opens Nallino's note, and from the note the number leads back. The small numbers beside the stars are Nallino's; he counts the stars of each constellation from 1.}
\SRow{*Yūberniyā}{In Nallino's table of places a star marks a Greek name that was never current among Arabic writers.}
\SRow{[\,]}{Words supplied by Nallino, or, in the English, by the translation.}
\SRow{1)\quad (1)}{Nallino's notes, with his numbers. In front of a note at the foot of the page stands the page of his edition to which it belongs, as in [179]. Where the print has a wrong number, the right one is set and the number of the print follows as [in textu (3)].}
\SRow{\textsuperscript{a}\quad \textsuperscript{1}}{Notes of the translation: letters in the English of Nallino's writings, figures in the English of al-Battānī's book.}
\SRow{p.~71, ll.~14–15; t.~III}{In Nallino's commentary: page and lines of his Latin translation; the Arabic text is his third volume.}
\SRow{\textcolor{Ochre}{154 v}}{In the margin of the Arabic: the leaves of the Escorial manuscript.}
\medskip
\noindent\textbf{Letters in the figures.} The English gives the letters of al-Battānī's figures in Latin script: \AR{ا}~A, \AR{ب}~B, \AR{ج}~G, \AR{د}~D, \AR{ه}~H, \AR{و}~W, \AR{ز}~Z, \AR{ح}~Ḥ, \AR{ط}~Ṭ, \AR{ي}~Y, \AR{ك}~K, \AR{ل}~L, \AR{م}~M, \AR{ن}~N, \AR{س}~S, \AR{ع}~ʿ, \AR{ف}~F, \AR{ص}~Ṣ, \AR{ق}~Q, \AR{ر}~R, \AR{ش}~Sh, \AR{ت}~T, \AR{ث}~Th, \AR{خ}~Kh, \AR{ذ}~Dh, \AR{ض}~Ḍ, \AR{ظ}~Ẓ, \AR{غ}~Gh.\par
\noindent\textbf{Names.} Nallino's own transliteration, explained at the end of his \Go{la-nLXIII}{preface}, stays in his Latin. The English has the usual one of today: \emph{al-Battānī, al-Raqqa, Ibn Yūnus}.\par
\clearpage\Drop{made}{0}{How the English was made}
\Banner{EDITORIAL APPENDIX\quad /\quad 3}{How the English was made}
\newcommand{\VoiceQ}[1]{\par{\leftskip=7mm\rightskip=7mm\noindent #1\par}\vskip 3pt}\newcommand{\VoiceI}[1]{\par{\leftskip=12mm\rightskip=7mm\parindent=-5mm\indent #1\par}\vskip 1pt}
\noindent The 57 chapters and the eight short ones after them were translated from the Arabic on 24 December 2026 by an AI model, GPT-6.2 Sol of OpenAI, at its highest effort. A first translation of October 2026 was accurate, but stiff. It had been checked against the Arabic and against Nallino's Latin, so it served in the reading: six readers (Claude Opus 5.6 at effort high) compared the new English, sentence by sentence, with the Arabic and with the old one, and did every sum. To measure the reading, changes of meaning had been put into their copies at 19 places; they found all 19. Claude Opus 5.6 at effort max decided their other findings one by one. Where al-Battānī or his copyist has a slip, the English keeps it and a note says what is right. We know of no older English translation of the book that could stand beside ours.\par
\Subhead{What the translator was asked}
\noindent The translator was given the text in whole paragraphs, a glossary, and rules: every sentence in full, nothing added, the numbers as they stand. About the voice it was told what follows. It is a general text; it says nothing about al-Battānī himself, and what he is like, the translator had to hear in his book. The complete files are on \href{https://github.com/KokunoYumeto/al-battani/tree/main/EN/voice}{GitHub}.\par\smallskip
{\small
\VoiceQ{The author's voice is the heart of the work: see THE VOICE below. Keep the original imagery. Be exactly as formal as the author intended to sound: if the English sounds more formal than the author would have sounded to their audience then, it is too formal; if it sounds less formal, it is not formal enough. The first person singular is "I", the plural is "we". What he calls obvious, he calls obvious in English. His notation, his letters, his numbering, his names of quantities and his historical expressions stay his.}
\VoiceQ{Mathematicians read this book for pleasure. They know its theorems or can look them up; they come for the person who wrote it. Your translation is right when a reader who knows the original says: yes, that is how he talks.}
\VoiceI{a. Listen first. Read the whole part before you translate a word. How long are his sentences, and where do they land? When does he say "I"? When does he turn to the reader? What excites him, what bores him, whom does he admire, whom does he needle, where is he joking with a straight face?}
\VoiceI{b. Imagine that he is speaking today. He is the same person, with the same temper, the same pace and the same jokes, and he uses the English that people use now: a reader of today takes in every sentence at first reading. What was ordinary in his language is ordinary in yours, and what was unusual in it stays unusual. No old-fashioned words to make him sound old, and no slang that would tie him to this year.}
\VoiceI{c. His voice is what he chose. The grammar of Arabic and the learned manner of his time made everybody write certain things in a certain way; that is not his voice, and it becomes good English. What he could have said in another way and did not is his: the word he picked, the order in which he lets you learn things, the point where he stops, the aside he could have left out, the short sentence after a long one. That is kept.}
\VoiceI{d. Before every paragraph, settle for yourself what he is doing in it: telling a story, boasting, confessing, warning, teasing, thanking, settling an account, losing patience, enjoying himself, or simply working. Then write it so that the English reader feels him do it.}
\VoiceI{e. What he puts at the front or at the end of a sentence for force stands in a place of force in English too. A short sentence stays short. A long sentence that climbs has to climb, and to arrive; where English cannot carry it to the end, divide it at the point where he himself draws breath, with nothing lost.}
\VoiceI{f. The small words carry his attitude: \AR{إنّ}, \AR{قد}, \AR{إنّما}, \AR{أمّا} … \AR{ف}, \AR{لكنّ}, \AR{بل}, \AR{فإنّ}. Give each its effect, by a word, by the word order or by the rhythm. None of them simply disappears.}
\VoiceI{g. You are not playing him, and you are not removing him. Dry stays dry, proud stays proud, angry stays angry, a commandment stays a commandment, and what he felt while he wrote a sentence can be felt in yours. Do not polish him and do not act him: no joke, no warmth, no emphasis and no exclamation mark that he did not write.}
\VoiceI{h. In proofs his voice is the pace: how he begins, how fast he moves, what he calls trivial, how he stops.}
\VoiceI{i. Technical terms follow the glossary. Every other word is free, as long as meaning, strength and certainty stay the same.}
\VoiceI{j. "Der Leser ... er" and "le lecteur ... il" are "the reader ... they". The pronoun follows the noun, as it does for a table, and says nothing about who is reading; the same goes for der Mathematiker, le géomètre, ein Wanderer. Put no man in where he did not write one. Where he does speak of men (Mann, Herr, homme, vir), it stays: that is what he said.}
\VoiceQ{What makes a translation dead, and does not stand in yours: a noun where English has a verb ("the determination of x", "by application of"); "possess" for have, "obtain" in every other line, "there results", "it is to be remarked that", "is to be regarded as", "with regard to", "in this manner"; thereby, whereby, therein, wherein, thereof, hereby, inasmuch as; the word order of the original taken over ("In this I succeeded"); "respectively" where English can do without it; the smooth tone of an advertisement (crucial, key, powerful, elegant, "it is worth noting") where he has a plain word; one sentence after another of the same length.}
\VoiceQ{When you have finished, read your English aloud without the original. Where it goes dead, go back, see what he was doing there, and say it again in English.}
}
\medskip
\noindent \textbf{God or Allah.} We were not sure whether the English should say “God” or “Allah”. It says “God”, because the translation that we preferred as a whole, among five trials, says so; \emph{in shāʾ Allāh} stays, as “inshallah”. If you know more about this than we do, please tell us, in \href{https://github.com/KokunoYumeto/al-battani/issues}{an issue on GitHub}. We are happy to change it to whatever is right.\par
\Subhead{One passage under five prompts}
\noindent Before the book was translated, the same model was given seventeen passages of al-Khwārizmī and al-Battānī under five prompts, once each. Only the part about the voice differed. Here is al-Battānī on the length of the year, from \Go{en-c27}{chapter 27}, in the five versions. That is too little to measure anything, but here is what we saw when we read them side by side.\par\smallskip
\noindent With the page about the author (1 and 2) he talks more than he does in Arabic: he calls an opinion unsound, and here it is “a rotten idea, and very plainly rotten”. With the general text alone (3) some of his images grew paler. With the list of prohibitions (4) the English was exact, and stiff in places. With the two sentences more (5) his images and the length of his sentences were there, and we took this one.\par
\par\addvspace{7pt}\needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}1\quad The general text; a page on how al-Battānī talks, with sentences of his and our English for them; a warning against the solemn voice of old translations}\par\nobreak\vskip 1pt\noindent The ancients disagreed about the length of the year. Some of them, from ancient Egypt and Babylon, said it was three hundred sixty-five days, a quarter of a day, and a hundred and twentieth of a day. Ptolemy says they took this to be the time from when the sun leaves one of the fixed stars to when it returns to that star. He blamed them for it and said it was as bad as an idea can be. For if that view were allowed, nothing at all would stop us from also saying that the year is the time from when the sun leaves Saturn or some other planet to when it returns to that planet. And that is a rotten idea, and very plainly rotten. The year, in fact, is nothing but the time from when the sun leaves a stationary point on the sphere to when it returns to that point: either from one of the two equinoctial points back to the same point or from one of the two solstitial points back to the same point. For there are no better starting points on the ecliptic than these.\par
\par\addvspace{7pt}\needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}2\quad The same without the warning}\par\nobreak\vskip 1pt\noindent The ancients disagreed about the length of the year. Some of the early Egyptians and Babylonians said it was three hundred and sixty-five days, a quarter of a day, and a hundred and twentieth of a day. Ptolemy reports that they took this to be the time from when the sun leaves one of the fixed stars to when it comes back to it. He blamed them for it and said it was as bad as an idea can be. For if that view were allowed, nothing at all would stop us from also saying that the year is the time from when the sun leaves Saturn, or some other planet, to when it comes back to it. And that is a rotten idea, and very plainly rotten. The length of the year, in fact, is nothing but the time from when the sun leaves an unmoving point on the sphere to when it comes back to that point: either from one of the two equinoctial points to the same point again or from one of the two solstitial points to the same point again. For there are no better starting points on the ecliptic than these.\par
\par\addvspace{7pt}\needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}3\quad The general text only}\par\nobreak\vskip 1pt\noindent The ancients differed on the length of the year. Some of them, from among the ancient Egyptians and Babylonians, said it was three hundred sixty-five days, a quarter of a day, and a hundred-twentieth of a day. Ptolemy said they worked on the assumption that this was the interval from the sun’s departure from one of the fixed stars to its return to that star. He faulted them for this and said it was absurd in the extreme: if this view were admissible, we would not be prevented in the least, either, from your saying that the length of the year is the time from when the sun leaves the planet Saturn or any other of the planets until it returns to that planet. This is a false view, and very obviously false. In fact, the length of the year is nothing but the time from the sun’s departure from an unmoving point on the sphere to its return to that point: either from one of the two equinoctial points back to that same point or from one of the two solstitial points back to that same point. For no starting points on the ecliptic are more fitting than these.\par
\par\addvspace{7pt}\needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}4\quad The general text and a list of things to avoid}\par\nobreak\vskip 1pt\noindent The ancients disagreed over the length of the year. Some of the ancient inhabitants of Egypt and Babylon said that it was three hundred sixty-five days, a quarter of a day, and a hundred-twentieth part of a day. Ptolemy said that they worked on the assumption that this was the time from when the sun leaves one of the fixed stars until it returns to that star. He faulted them for this and said it was absurd in the extreme, for if this view were admissible, nothing at all would prevent us from saying, just as well, that the length of the year is the time from when the sun leaves the planet Saturn or any other planet until it returns to that planet. This is a false view, and very obviously false. The length of the year is precisely the interval from when the sun leaves an unmoving point on the circle until it returns to that point, either from one of the two equinoctial points back to the same point or from one of the two solstitial points back to the same point. For no starting points on the ecliptic are more suitable than these.\par
\par\addvspace{7pt}\needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}5\quad The general text and the two sentences on imagery and formality, as printed above}\par\nobreak\vskip 1pt\noindent The ancients disagreed over the length of the year. Some of them, from among the ancient inhabitants of Egypt and Babylon, gave it as three hundred and sixty-five days, a quarter of a day, and a hundred and twentieth of a day. Ptolemy said that they took this to be the time from when the sun leaves one of the fixed stars until it returns to that star. He faulted them for this and said it was utterly absurd, for if this view were admissible, nothing at all would stop us from saying, too, that the length of the year is the time from when the sun leaves the planet Saturn or any other of the planets until it returns to that planet. That is an unsound view, and very obviously unsound. In fact, the length of the year is nothing but the time from when the sun leaves an unmoving point on the sphere until it returns to that point: either from one of the two equinoctial points to the same point again or from one of the two solstitial points to the same point again. For there are no better starting points on the ecliptic than these.\par
\medskip\noindent\textbf{In the book} (the fifth prompt, a later run, read beside the Arabic): see p.~\Go{en-c27}{\PageFor{en-c27}}.\par

\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX\quad /\quad 4}{Text, sources and credits}
\Subhead{The book}
\noindent Abū ʿAbd Allāh Muḥammad ibn Jābir ibn Sinān al-Battānī came from Ḥarrān and lived at Raqqa. His observations began in 264~H (877/78). He found the length of the year, the obliquity of the ecliptic and the motion of the Sun's apogee anew, and improved Ptolemy's tables. A \emph{zīj} is a handbook of tables with the rules for using them. This one was translated into Latin twice in the twelfth century, and into Castilian in the thirteenth; through the Latin of Plato of Tivoli, printed in 1537 and 1645, European astronomers up to the time of Copernicus and Kepler knew him as Albategnius.\par
The Arabic survives whole in one manuscript, Escorial, árabe~908. Carlo Alfonso Nallino (1872–1938) edited it in \emph{Al-Battānī sive Albatenii Opus astronomicum} (Pubblicazioni del Reale Osservatorio di Brera in Milano, XL): Part~III, the Arabic text, 1899; Part~I, the Latin translation with a commentary, 1903; Part~II, the tables, with notes, a glossary and indexes, 1907. The astronomer Giovanni Schiaparelli (1835–1910) added notes to the commentary; they stand in brackets and carry his name.\par
\Subhead{This edition}
\noindent \textbf{Arabic and Latin.} Both are transcribed line by line from a scan of Nallino's three volumes, with his notes and corrections. The text stands as he printed it. What a page of the print divides between lines is joined here, and the printed pages stand in the margin. The number tables keep the arrangement of the print, one printed page to a page.\par
\noindent \textbf{English.} The book itself, chapters and tables, is translated from the Arabic; Nallino's Latin was used as a check on the sense, and it is not translated a second time. The English of the chapters is new since December 2026; p.~\Go{made}{\PageFor{made}} tells how it was made. What Nallino wrote himself is translated in full from his Latin and was read whole against it: the prefaces, the notes to his translation, the commentary, the notes under the tables and on the tables, the glossary and the indexes. Where Nallino corrected himself later, a footnote says so. The quotations in other languages stay as he gives them, with a translation.\par
\noindent \textbf{Who did what.} Anthropic Claude Opus 5.5 (effort max) transcribed the Arabic, the tables and the Latin from p.~54 of Part~I on, translated the tables and Nallino's writings into English and made the first English version of the chapters. GPT-6.2 Sol (OpenAI, reasoning effort max) translated the chapters anew from the Arabic. Six readers, Claude Opus 5.6 at effort high, read this translation whole beside the Arabic; Claude Opus 5.6 (effort max) decided their findings and brought the notes up to date. ChatGPT (OpenAI, reasoning effort ultra) transcribed the front matter of Part~I and pp.~1–53. Claude Opus 5.6 (effort max) compared the whole of the Latin with the scan (by script, every difference looked at), read the English of Nallino's writings whole against the Latin, added the references of the glossary and set this reader in pdf\LaTeX. Nallino's notes under the tables of places and stars were translated by GPT-6.2 Sol (OpenAI, reasoning effort max) and read whole against the Latin twice, by Claude Opus 5.6 at effort max and at effort high. The numbers and formulas of the translation were compared with the original by program, and the number tables were checked by computing them again.\par
\noindent The line-numbered transcriptions, the lists of corrections and of printed numbers that differ from the computation are on \href{https://github.com/KokunoYumeto/al-battani}{GitHub}, with a Chinese translation of the book and its tables, and with two other works under al-Battānī's name, a commentary on Ptolemy's \emph{Tetrabiblos} and an astrological history.\par
\Subhead{Rights}
\noindent al-Battānī's text and Nallino's edition are in the public domain. The project dedicates its rights in the transcription, translation, glossary and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited keep their own terms. If you hold rights in something printed here and object to its publication, please open an issue on GitHub, and it will be taken down.\par
\noindent The shapes of the Arabic letters come from the typeface Amiri, those of the Syriac, Hebrew, Coptic and Ethiopic letters and of a few signs from the Noto typefaces. This font data (the source files \texttt{*-glyphs.tex}) remains under the SIL Open Font License 1.1 and is not covered by the CC0 dedication.\par

\end{document}